\documentclass[11pt]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[LGR,T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{textalpha}
\usepackage{lmodern}
\input{t1lmr.fd}\DeclareFontShape{T1}{lmr}{bx}{sc}{<->ssub*cmr/bx/sc}{}\DeclareFontShape{T1}{lmr}{m}{scit}{<->ssub*lmr/m/sc}{}
\usepackage{textcomp}
\usepackage[french,english]{babel}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{array}
\usepackage{graphicx}
\usepackage{multicol}
\usepackage{needspace}
\usepackage{pifont}
\usepackage{tikz}\usetikzlibrary{arrows.meta,decorations.pathreplacing,decorations.pathmorphing}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\usepackage{bookmark}
\usepackage{etoolbox}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\hypersetup{pdflinkmargin=0pt,pdftitle={James Joseph Sylvester, Collected Mathematical Papers, Volumes I to IV (1837--1897). AI-transcribed text, the French papers with an AI translation into English},
pdfsubject={The four volumes of 1904 to 1912 without the additions of their editor. Generated under the coordination of Floris Alderliefste.},
pdfauthor={James Joseph Sylvester},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdftrailerid{}
\newcommand{\Vol}{0}\newcommand{\VolName}{}

\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{\Vol:#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{\Vol:#1}{abspage}{--}}
\AtBeginDocument{\dimen\footins=690pt\relax}
\makeatletter\let\OneMakefntext\@makefntext\AtBeginDocument{\let\OneFootnotetext\@footnotetext\ifdefined\H@@footnotetext\let\OneHFootnotetext\H@@footnotetext\fi}\makeatother % for Volume I: the notes as they were before the next two lines
\newcommand{\NoteDisplays}{\abovedisplayskip=5pt plus 2pt\belowdisplayskip=5pt plus 2pt\abovedisplayshortskip=2pt plus 2pt\belowdisplayshortskip=3pt plus 2pt\relax}
\makeatletter\AtBeginDocument{\patchcmd{\@footnotetext}{\footnotesize}{\footnotesize\NoteDisplays}{\typeout{NOTES: displays set}}{\patchcmd{\H@@footnotetext}{\footnotesize}{\footnotesize\NoteDisplays}{\typeout{NOTES: displays set (hyperref)}}{\typeout{NOTES: displays NOT set}}}}\makeatother
\makeatletter\AtBeginDocument{\patchcmd{\@footnotetext}{\floatingpenalty\@MM}{\floatingpenalty900 }{\typeout{NOTES: floating penalty changed}}{\patchcmd{\H@@footnotetext}{\floatingpenalty\@MM}{\floatingpenalty900 }{\typeout{NOTES: floating penalty changed (hyperref)}}{\typeout{NOTES: floating penalty NOT changed}}}}\makeatother
\makeatother
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\BookmarkAt{#1}{#2}{#3}}
\newcommand{\BookmarkAt}[3]{\begingroup\edef\X{\endgroup\noexpand\bookmark[dest=Sylvester-\Vol-#1,level=\the\numexpr#2+1\relax]}\X{#3}}
\newcommand{\ToFront}{{\renewcommand{\Vol}{0}\Go{front}{All four volumes}}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\Needspace{5\baselineskip}\noindent{\large\bfseries\color{Ink}#1}\par\nobreak\smallskip}
\newcommand{\ContentsFoot}{}
\newmarks\UnitMarks
\newmarks\PaperMarks                                                % Volume I has marks of its own
\newcommand{\TopID}{\firstmarks\UnitMarks}
\newcommand{\Here}{en}
\newcommand{\Other}{fr}
\newcommand{\HereName}{English}
\newcommand{\OtherName}{French original}
\newcommand{\EnterLanguage}[4]{\renewcommand{\Here}{#1}\renewcommand{\Other}{#2}\renewcommand{\HereName}{#3}\renewcommand{\OtherName}{#4}\setcounter{footnote}{0}}
\makeatletter
\newcommand{\HeadLinks}{\Go{list-1}{Contents}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}}
\newcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}\edef\Current{\TopID}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries Sylvester \VolName}\quad\ifx\Current\@empty\else\UName{\Current}\fi
 \hfil\ifx\Current\@empty\else\IfKey{\Other-\Current}{\Go{\Other-\Current}{\OtherName\ \(\rightarrow\)}\qquad}{}\fi\HeadLinks}\kern4pt\Rule}\endgroup}
\newcommand{\GuideHeader}{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries Sylvester \VolName}\quad Editorial appendix\hfil
 \HeadLinks\quad\Go{edition}{Edition}}\kern4pt\Rule}}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\GuideHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\newcommand{\THead}{\noindent\hbox to\linewidth{\sffamily\footnotesize\bfseries\color{Ink}\makebox[11mm][l]{No.}Title and first publication\hfil\makebox[18mm][r]{Print}\makebox[14mm][r]{Page}}\par\vskip 6pt\Rule}
\newcommand{\PlacePrint}[5]{\csgappto{PrintSide@#4}{\put(192mm,\dimexpr#5sp-\paperheight\relax){%
 \makebox[13mm][l]{\normalfont\sffamily\footnotesize\IfKey{#1-f-#2-#3}{\Go{#1-f-#2-#3}{#3}}{\textcolor{Ochre}{#3}}}}}}
\AddToHook{shipout/foreground}{\csname PrintSide@\number\c@page\endcsname}
\newcommand{\PlacePrintOne}[5]{\csgappto{PrintSideOne@#4}{\put(192mm,\dimexpr#5sp-\paperheight\relax){%
 \makebox[13mm][l]{\normalfont\sffamily\footnotesize\IfKey{#1-f-#2-#3}{\Go{#1-f-#2-#3}{#3}}{\color{Sea}#3}}}}}
\AddToHook{shipout/foreground}{\csname PrintSideOne@\number\c@page\endcsname}
\newcommand{\NFolio}[2]{\AtKey{\Here-f-#1-#2}\pdfsavepos
 \begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{#2}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}}}\X}
\makeatother
\input{sylvester}

\usepackage{onepass}
\begin{document}
\AtKey{front}\BookmarkAt{front}{-1}{The four volumes}
\noindent\Series{READING EDITION}\hfill{\sffamily\small\color{Sea}1837--1897}\par
\vspace*{13mm}
\noindent{\LARGE\color{Ink}James Joseph Sylvester}\par
\vskip 6mm
\noindent{\fontsize{29}{35}\selectfont\color{Ink}\raggedright Collected Mathematical Papers\par}
\vskip 5mm
\noindent{\Large\color{Ink}Volumes I to IV}\par
\vskip 7mm\Rule\vskip 6mm
\noindent{\large Three hundred and forty-two papers. Sylvester published 105 of them in French. These stand in English at their place, and in the original after the last paper of each volume.\par}
\vskip 11mm
\begingroup
\newcommand{\VolumeChoice}[4]{\par\vskip 10pt\noindent{\renewcommand{\Vol}{#1}%
 \Go{cover}{\hbox to\linewidth{\vtop{\hsize=126mm\noindent\fontsize{21}{25}\selectfont Volume #2, #3\endgraf\vskip 5pt\normalsize\color{Ink}\raggedright #4\endgraf}\hfil\vtop{\hbox{\large\sffamily PDF p.~\PageFor{cover}\enspace{\Large\(\longrightarrow\)}}}}}}\par\vskip 10pt\Rule}
\noindent\Series{THE FOUR VOLUMES}\par\vskip 7pt\Rule
\VolumeChoice{1}{I}{1837--1853}{Elimination and determinants, the beginnings of the theory of invariants, Sturm's theorem, conics and quadratic forms}
\VolumeChoice{2}{II}{1854--1873}{Partitions, Newton's rule for imaginary roots, tactic, six lines in involution, rigid bodies, the address at Exeter}
\VolumeChoice{3}{III}{1870--1883}{Linkages, the tables of irreducible invariants, cubic curves and sums of two cubes, cyclotomic functions, prime numbers}
\VolumeChoice{4}{IV}{1882--1897}{The constructive theory of partitions, matrices and quaternions, the lectures on reciprocants, perfect numbers, prime numbers}
\endgroup
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small The text is that of the volumes edited by H.~F. Baker from 1904 to 1912. Each volume has its own contents, a guide to the notation, a list of the misprints, and a page on the text, its sources and the credits.\par
\end{minipage}
\vskip 6mm\Rule\vskip 4mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

% ---- Volume I
\begingroup
% Volume I: the commands that have another form there than in the other volumes. This file is read inside a group.
\renewcommand{\Vol}{1}\renewcommand{\VolName}{I}
\makeatletter\let\OneNew\newcommand\def\newcommand#1{\let#1\relax\OneNew{#1}}
\let\@footnotetext\OneFootnotetext\ifdefined\OneHFootnotetext\let\H@@footnotetext\OneHFootnotetext\fi
\ifdefined\@makefntextORI\let\@makefntextORI\OneMakefntext\else\let\@makefntext\OneMakefntext\fi\pretocmd{\@makefntext}{\noindent}{}{}
\makeatother
\dimen\footins=8in\predisplaypenalty=1000\binoppenalty=700\relpenalty=500\lineskiplimit=.6pt\lineskip=2.5pt\jot=5pt\allowdisplaybreaks
\abovedisplayskip=8pt plus 3pt minus 4pt\belowdisplayskip=8pt plus 3pt minus 4pt\abovedisplayshortskip=3pt plus 3pt\belowdisplayshortskip=6pt plus 3pt minus 2pt\relax
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\needspace{5\baselineskip}\noindent{\large\bfseries\color{Ink}#1}\par\nobreak\smallskip}
\newcommand{\TopID}{\firstmarks\PaperMarks}
\newcommand{\OtherName}{French original}
\newcommand{\HereName}{English}
\newcommand{\Here}{en}
\newcommand{\Other}{fr}
\newcommand{\UnitWord}[1]{\ifnum#1=0 Prefatory note\else\ifnum#1=69 Editor's note\else Paper #1\fi\fi}
\newcommand{\THead}{\noindent{\sffamily\footnotesize\bfseries\color{Ink}\makebox[.075\linewidth][l]{NO.}TITLE AND FIRST PUBLICATION\hfill\makebox[.12\linewidth][r]{PRINT}\makebox[.09\linewidth][r]{PDF}}\par\vskip 6pt\Rule}
\newcommand{\TRow}[5]{\par\vfil
\noindent\hbox to\linewidth{\vtop{\hsize=.075\linewidth\raggedright\noindent\strut\sffamily\color{Ochre}\bfseries \ifnum#1=0 \else\ifnum#1=69 \else#1\fi\fi\par\vskip 1pt{\normalfont\sffamily\footnotesize\color{Ink}#2\par}}%
\parbox[t]{.70\linewidth}{\raggedright\Go{en-#1}{\strut#3}\if\relax\detokenize{#4}\relax\else\par\vskip 1pt{\small\color{Ink}#4\strut}\fi\IfKey{fr-#1}{\par{\small\Go{fr-#1}{French original, PDF p.~\PageFor{fr-#1}}\strut}}{}}%
\hfill\makebox[.12\linewidth][r]{\sffamily\small #5}\makebox[.09\linewidth][r]{\sffamily\bfseries\Go{en-#1}{\PageFor{en-#1}}}}\par\vfil\Rule}
\newcommand{\ContentsFoot}{\vskip 12pt\par\noindent{\sffamily\small\Go{cover}{Title}\hfill\Go{list-1}{1–14}\quad\Go{list-2}{15–28}\quad\Go{list-3}{29–42}\quad\Go{list-4}{43–56}\quad\Go{list-5}{57–68}\hfill\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}\hfill\thepage}\par}
\newcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}%
 \edef\Current{\TopID}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries Sylvester I}\quad\HereName\enspace\textcolor{Hairline}{/}\enspace\ifx\Current\empty\else\UnitWord{\Current}\fi%
 \hfil\IfKey{\Other-\Current}{\Go{\Other-\Current}{\OtherName\enspace\(\rightarrow\)}\qquad}{}\Go{list-1}{Contents}\quad\Go{en-f-S-580}{Sylvester's glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}}\kern4pt\Rule}\endgroup}
\makeatletter
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\vbox{\hbox to\textwidth{\sffamily\footnotesize\Go{cover}{\bfseries Sylvester I}\quad\textcolor{Ink}{Editorial appendix}\hfil
 \Go{list-1}{Contents}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}}\kern4pt\Rule}}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\makeatother
\newcommand{\PaperStart}[3]{%
 \par\addvspace{21pt plus 2pt minus 3pt}\Needspace{13\baselineskip}%
 \marks\PaperMarks{#1}\nobreak
 \Drop{\Here-#1}{1}{\ifnum#1=0 \else\ifnum#1=69 \else#1. \fi\fi#3}\nobreak
 \noindent\hbox to\linewidth{\sffamily\small\color{Ochre}\bfseries
 \ifnum#1=0 PREFATORY NOTE\else\ifnum#1=69 EDITOR'S NOTE\else PAPER\enspace #1\fi\fi\quad\textcolor{Hairline}{/}\quad #2\hfil
 \normalfont\small\sffamily\IfKey{\Other-#1}{\Go{\Other-#1}{\OtherName\enspace\PageFor{\Other-#1}\enspace\(\rightarrow\)}}{}}\par\nobreak
 \vskip 4pt\Rule\nobreak\ignorespaces}
\makeatletter
\newcommand{\NFolio}[2]{\AtKey{\Here-f-#1-#2}\pdfsavepos
 \begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrintOne{\Other}{#1}{#2}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}}}\X}
\makeatother
\newcommand{\PaperTitle}[1]{\par\nobreak\vskip 16pt{\centering\LARGE\color{Ink}\interlinepenalty=10000 #1\par}\nobreak\vskip 7pt\nobreak}
\newcommand{\SourceLine}[1]{{\centering\sffamily\footnotesize\color{Sea}#1\par}\nobreak\vskip 5pt\nobreak}
% Commands of the papers.
\makeatletter\let\over\@@over\makeatother
\newcommand{\PD}{\mathit{PD}}\newcommand{\SPD}{\mathit{SPD}}\newcommand{\QDP}{\mathit{QDP}}\newcommand{\SR}{\mathit{SR}}
\newcommand{\cosec}{\operatorname{cosec}}\newcommand{\eps}{\varepsilon}\newcommand{\arb}{\mathfrak{S}}\newcommand{\zprod}{\zeta}\newcommand{\Syz}{\vartheta}
\newcommand{\dotter}[1]{\dot{#1}}\newcommand{\tagtext}[1]{\tag{#1}}\newcommand{\dd}{\,d}\newcommand{\braced}[1]{\left\{#1\right\}}
\newcommand{\letterspace}[2][]{\textls[#1]{#2}}
\newcommand{\pgram}[1]{\left(\overline{\underline{#1}}\right)}
\newcommand{\rowpair}[2]{\left\{\begin{matrix}#1\\#2\end{matrix}\right\}}\newcommand{\bd}[2]{\left\{\begin{matrix}#1\\#2\end{matrix}\right\}}
\newcommand{\bds}[2]{\left\{\begin{smallmatrix}#1\\#2\end{smallmatrix}\right\}}
\newcommand{\rowparen}[2]{\left(\begin{matrix}#1\\#2\end{matrix}\right)}\newcommand{\tworow}[2]{\left(\begin{matrix}#1\\#2\end{matrix}\right)}
\newcommand{\sdet}[1]{\left|\begin{smallmatrix}#1\end{smallmatrix}\right|}\newcommand{\matdet}[1]{\left|\begin{matrix}#1\end{matrix}\right|}
\newcommand{\sbrk}[2]{\left[\begin{array}{c}#1\\#2\end{array}\right]\rule[-15.5pt]{0pt}{36pt}}\newcommand{\sbrkt}[2]{\left[\begin{array}{c}\scriptstyle #1\\[-0.2em]\scriptstyle #2\end{array}\right]}
\newcommand{\vdet}[2]{\left|\begin{array}{c}#1\\#2\end{array}\right|}\newcommand{\vvdet}[4]{\left|\begin{array}{cc}#1&#2\\#3&#4\end{array}\right|}
\newcommand{\Bezoutiant}{\reflectbox{$B$}}\newcommand{\Dreversed}{\reflectbox{$D$}}
\makeatletter
% marks of notes in parentheses, so that they are not read as exponents
\def\@makefnmark{\hbox{\kern.06em\@textsuperscript{\normalfont\sffamily\color{Sea}(\@thefnmark)}}}
% headings inside a paper, kept with the text that follows
\newcommand{\Cen}[1]{\par\if@nobreak\else\addvspace{12pt plus 2pt minus 2pt}\needspace{4\baselineskip}\fi{\centering\interlinepenalty=10000 #1\par}\nobreak\vskip 6pt plus 1pt minus 1pt\nobreak\@afterindenttrue\@afterheading}
\newcommand{\Sub}[1]{\par\if@nobreak\else\addvspace{17pt plus 3pt minus 2pt}\needspace{5\baselineskip}\fi{\centering\interlinepenalty=10000\large\color{Ink}#1\par}\nobreak\vskip 7pt plus 1pt minus 1pt\nobreak\@afterindenttrue\@afterheading}
\newcommand{\Art}[2]{\par\addvspace{4pt plus 1pt}#2Art.~(#1).\quad\ignorespaces}
\newcommand{\corhead}[1]{\textsc{Cor. #1.}}
\newcommand{\Orn}{\par\addvspace{10pt}{\centering\color{Hairline}\rule{34mm}{.5pt}\par}\addvspace{8pt}}
\newcommand{\Signed}[1]{\par\addvspace{4pt}{\raggedleft #1\par}}
\newcommand{\RefP}[2]{\Go{en-f-S-#1}{#2}}
% drawings: \DefFig{name}{TikZ code}, \Fig{name}{caption}
\tikzset{sylf/.style={line cap=round,line join=round,line width=.55pt,every node/.style={inner sep=0pt}}}\newcommand{\SylL}[1]{{\sffamily\small #1}}
\newcommand{\DefFig}[2]{\@namedef{Fig@#1}{#2}}
\newcommand{\Fig}[2]{\begin{tabular}[b]{@{}c@{}}\@nameuse{Fig@#1}\if\relax\detokenize{#2}\relax\else\\[7pt]{\small #2}\fi\end{tabular}}
\newcommand{\FigLine}[1]{\par\addvspace{9pt}\noindent\hbox to\linewidth{\hfil#1\hfil}\par\addvspace{9pt}}
% misprints of the print: a small circle that leads to the list
\newcommand{\SicMark}[1]{\kern.1em\hyperlink{sic-#1}{\textcolor{Ochre}{\raisebox{.75ex}{\scalebox{.62}{\(\circ\)}}}}}
\DeclareRobustCommand{\Sic}[1]{\ifmmode\mathclose{}\hbox{\SicMark{#1}}\else\SicMark{#1}\fi}
\newcommand{\Mis}[5]{\par\noindent\begin{minipage}{\linewidth}\vskip 2.1pt\small\AtKey{sic-#1}\parbox[t]{.075\linewidth}{\sffamily\Go{en-f-S-#2}{p.~#2}}\parbox[t]{.30\linewidth}{\raggedright\strut #3\strut}\hspace{.01\linewidth}\parbox[t]{.31\linewidth}{\raggedright\strut #4\strut}\hfill\parbox[t]{.28\linewidth}{\raggedright\footnotesize\strut #5\strut}\vskip 2.1pt\end{minipage}\par\nointerlineskip\Rule}
\newcommand{\KSym}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}\raggedright
 \noindent{\color{Ink}\large #2}\hfill{\sffamily\small\Go{en-f-S-#1}{p.~#1}}\par\smallskip #3\par\vskip 6pt\Rule\end{minipage}\par}
\makeatother
% a scheme on a line, with hands pointing outwards (pp. 124, 125, 127)
\newcommand{\HandMark}[1]{\sbox2{$#1$}\rlap{\hbox to\wd2{\hss\raisebox{-9pt}[0pt][9pt]{\rule{.4pt}{4pt}}\hss}}\box2}
\newcommand{\HandScheme}[4]{\hbox{\sbox0{$-\infty$\ \reflectbox{\ding{43}}\ #1\qquad\HandMark{A}\quad #2\qquad\HandMark{B}\quad #3\qquad\HandMark{C}\quad #4\ \ding{43}\ $+\infty$}\rlap{\raisebox{-5pt}[0pt][5pt]{\rule{\wd0}{.4pt}}}\box0}}
\let\newcommand\OneNew
% The drawings of the print, one for each figure: \DefFig{name}{TikZ code}
\DefFig{9}{%
\begin{tikzpicture}[sylf,x=0.01012cm,y=-0.01012cm]
\draw (33,302)..controls(135.8,210.4)and(244.4,120.8)..(363,52);
\draw (33,302)..controls(93.07,279)and(154.2,251)..(216,228.5)..controls(277.4,207.8)and(340.8,184.6)..(404,172);
\draw (33,302)..controls(245.4,277.4)and(467.6,284.8)..(679,324);
\draw (582,182)..controls(495.3,246.8)and(428.4,338.6)..(378,435);
\draw (582,182)..controls(605.2,273)and(616.6,367.4)..(616,460);
\node at (377,55) {\SylL{P}};
\node at (417,176) {\SylL{F}};
\node at (587,167) {\SylL{O}};
\node at (476,315) {\SylL{G}};
\node at (588,327) {\SylL{H}};
\node at (36,322) {\SylL{I}};
\node at (393,434) {\SylL{A}};
\node at (634,454) {\SylL{C}};
\end{tikzpicture}}
\DefFig{13}{%
\begin{tikzpicture}[sylf,x=0.01307cm,y=-0.01307cm]
\draw (26,33)..controls(114.3,47.09)and(205,72.86)..(289,105);
\draw (289,105)..controls(370.1,133.1)and(452,172.7)..(527,217);
\draw (527,217)..controls(479.1,281.2)and(420.8,340.7)..(367,397);
\draw (367,397)..controls(289.8,469.5)and(205.2,533.8)..(116,591);
\draw (26,33)..controls(20.25,119.5)and(22.17,210.2)..(30,295);
\draw (30,295)..controls(40.43,395.9)and(70.27,498.8)..(116,591);
\draw (289,105)..controls(237.7,125.1)and(191.7,152.3)..(148.4,185.4)..controls(107.5,218)and(62.03,255.3)..(30,295);
\draw (289,105)..controls(201.6,255.8)and(149,421)..(116,591);
\draw (289,105)..controls(332.6,195.9)and(360.8,297.3)..(367,397);
\node at (30,19) {\SylL{F}};
\node at (293,91) {\SylL{E}};
\node at (526,202) {\SylL{G}};
\node at (20,298) {\SylL{I}};
\node at (377,403) {\SylL{K}};
\node at (120,604) {\SylL{P}};
\end{tikzpicture}}
\DefFig{16a}{%
\begin{tikzpicture}[sylf,x=0.00766cm,y=-0.00766cm]
\draw (186,80)..controls(245.8,59.31)and(316.1,66.03)..(378,73);
\draw (186,80)..controls(215.5,90.56)and(241.9,96.86)..(269.2,112.7)..controls(296.2,125.4)and(321.1,145.5)..(346,158);
\draw (166,157)..controls(224.5,146.2)and(287.3,151.3)..(346,158);
\draw (186,80)..controls(135.3,143.9)and(112.6,233.1)..(87.88,310.1)..controls(66.85,386.9)and(48.18,467.7)..(45,548);
\draw (186,80)..controls(174.9,103.1)and(174.4,134.3)..(166,157);
\draw (166,157)..controls(151.8,293.5)and(147.7,436.7)..(186,570);
\node at (163,75) {$p$};
\node at (395,70) {$r$};
\node at (363,162) {$q$};
\node at (193,172) {$m$};
\node at (45,570) {$a$};
\node at (188,597) {$b$};
\end{tikzpicture}}
\DefFig{16b}{%
\begin{tikzpicture}[sylf,x=0.00694cm,y=-0.00694cm]
\draw (45,419)..controls(87.57,341.5)and(163.6,275.8)..(231.9,220.1)..controls(303.4,168.9)and(388.3,119)..(473,96);
\draw (473,96)..controls(594.8,171.1)and(678.1,298.3)..(675,445);
\draw (473,96)..controls(480,220.2)and(471.6,347.3)..(440,466);
\draw (45,419)..controls(169.6,459)and(309.4,464.4)..(440,466);
\draw (440,466)..controls(520.2,464.3)and(597.8,459.7)..(675,445);
\node at (484,74) {\SylL{O$'$}};
\node at (54,447) {\SylL{R$'$}};
\node at (440,487) {\SylL{N}};
\node at (672,472) {\SylL{Q$'$}};
\end{tikzpicture}}
\DefFig{20}{%
\begin{tikzpicture}[sylf,x=0.00782cm,y=-0.00782cm]
\draw (42,62)--(464,56)--(601,150)--(329,561)--(42,62)--(494,144)--(329,561);
\draw (464,56)--(263,177)--(329,561)--(464,56);
\node at (47,40) {\SylL{L}};
\node at (471,39) {\SylL{T}};
\node at (513,150) {\SylL{P}};
\node at (625,156) {\SylL{Q}};
\node at (239,180) {\SylL{R}};
\node at (331,585) {\SylL{O}};
\end{tikzpicture}}
\DefFig{22a}{%
\begin{tikzpicture}[sylf,x=0.01054cm,y=-0.01054cm]
\draw (41,356)..controls(97.39,235.7)and(202.3,118.4)..(318,53);
\draw (318,53)..controls(443.3,96.07)and(562.6,164.5)..(651,265);
\draw (318,53)..controls(301.5,94.91)and(296.2,136.9)..(293,183);
\draw (293,183)..controls(288.5,256.3)and(297.1,330.3)..(320,399);
\draw (41,356)..controls(131,385.6)and(225.7,403.2)..(320,399);
\draw (320,399)..controls(399.3,400.8)and(477.7,382)..(549,349);
\draw (549,349)..controls(588.6,329.9)and(627.7,300.1)..(651,265);
\draw (293,183)..controls(254.4,203.2)and(219.8,233.2)..(193.5,267.8)..controls(172.3,297.7)and(136.2,341.3)..(128,380);
\draw (293,183)..controls(397.3,197.8)and(486,270.5)..(549,349);
\draw[dashed] (85,276)--(651,266);
\node at (324,32) {$r$};
\node at (309,169) {$n$};
\node at (71,272) {\SylL{V}};
\node at (405,289) {\SylL{T}};
\node at (668,270) {\SylL{R$'$}};
\node at (35,373) {\SylL{R}};
\node at (120,401) {\SylL{N}};
\node at (323,419) {\SylL{M}};
\node at (558,367) {\SylL{N$'$}};
\end{tikzpicture}}
\DefFig{22b}{%
\begin{tikzpicture}[sylf,x=0.00923cm,y=-0.00923cm]
\draw (22,207)..controls(83.45,161.1)and(162.6,133.4)..(234.3,107.1)..controls(307.5,82.37)and(385.3,60.82)..(462,55);
\draw (462,55)..controls(531.2,93.48)and(611.8,147.1)..(656,216);
\draw (462,55)..controls(423.5,79.2)and(383.8,114.9)..(348.9,147.3)..controls(316,181.4)and(276.5,215.7)..(254,257);
\draw (462,55)..controls(498.3,111.2)and(515.9,181.1)..(527,246);
\draw (22,207)..controls(94.96,242.2)and(176.3,248.3)..(254,257);
\draw (254,257)..controls(345.7,261.4)and(436.7,258.3)..(527,246);
\draw (527,246)..controls(571.3,239.6)and(615,230.4)..(656,216);
\node at (464,40) {$r$};
\node at (25,231) {\SylL{R}};
\node at (252,275) {\SylL{N}};
\node at (532,267) {\SylL{R$'$}};
\node at (665,235) {\SylL{D}};
\end{tikzpicture}}
\DefFig{36}{%
\begin{tikzpicture}[sylf,x=0.01012cm,y=-0.01012cm]
\draw (42,55)--(42,542)--(673,542);
\draw (42,507)--(570,507);
\draw (225,128)--(225,542);
\draw (570,55)--(570,542);
\draw (409,92)--(409,542);
\draw (448,87)--(448,542);
\draw (395.7,237.5) ellipse[x radius=193.2,y radius=125.4,rotate=-143.8];
\node at (26,66) {$y$};
\node at (409,76) {\SylL{P}};
\node at (449,68) {\SylL{Q}};
\node at (586,181) {\SylL{B}};
\node at (209,303) {\SylL{A}};
\node at (392,398) {$p$};
\node at (462,368) {$q$};
\node at (25,497) {\SylL{O$'$}};
\node at (245,492) {\SylL{C$'$}};
\node at (394,491) {\SylL{L$'$}};
\node at (473,491) {\SylL{M$'$}};
\node at (589,491) {\SylL{D$'$}};
\node at (47,559) {\SylL{O}};
\node at (228,559) {\SylL{C}};
\node at (410,559) {\SylL{L}};
\node at (448,559) {\SylL{M}};
\node at (569,559) {\SylL{D}};
\node at (663,553) {$x$};
\end{tikzpicture}}
\DefFig{38}{%
\begin{tikzpicture}[sylf,x=0.01022cm,y=-0.01022cm]
\draw (40,17)--(40,476)--(672,476);
\draw (40,82)--(496,82)--(496,476);
\draw (40,93)--(530,93)--(530,476);
\draw (40,135)--(304,135)--(304,476);
\draw (40,158)--(280,158)--(280,476);
\draw (40,216)--(577,216)--(577,476);
\draw (40,238)--(567,238)--(567,476);
\draw (40,284)--(228,284)--(228,476);
\draw (40,308)--(239,308)--(239,476);
\draw (406.4,215.8) ellipse[x radius=191.5,y radius=124,rotate=-154.2];
\draw[-{Straight Barb[length=4pt,width=5pt]}] (318,144)--(387,108);
\draw[-{Straight Barb[length=4pt,width=5pt]}] (467,349)--(386,375);
\node at (22,30) {$y$};
\node at (666,488) {$x$};
\node at (41,497) {\SylL{O}};
\node at (295,111) {\SylL{P}$_1$};
\node at (541,69) {\SylL{P}$_2$};
\node at (598,222) {\SylL{P}$_3$};
\node at (252,288) {\SylL{P}$_4$};
\end{tikzpicture}}
\DefFig{158}{%
\begin{tikzpicture}[sylf,x=0.00751cm,y=-0.00751cm]
\draw (60,239)..controls(138.7,158.2)and(254.6,91.08)..(365,63);
\draw (365,63)..controls(445.7,89.21)and(520.3,126.7)..(588,176);
\draw (60,239)..controls(226.6,169.6)and(409.5,151.3)..(588,176);
\draw (60,239)..controls(170.5,255)and(282.8,269)..(394,283);
\draw (394,283)..controls(463.7,257.4)and(531.2,224)..(588,176);
\draw (394,283)..controls(401,378.3)and(385.3,470.5)..(346,556);
\draw (588,176)..controls(565,245.8)and(527.1,316)..(488.2,379.9)..controls(448.2,444.9)and(396.8,502.2)..(346,556);
\draw (588,176)..controls(606.8,247.5)and(617.3,321.2)..(617,398);
\draw (617,398)..controls(539.8,466.1)and(445.1,523.3)..(346,556);
\node at (369,43) {$r$};
\node at (38,242) {\SylL{Q}};
\node at (606,174) {\SylL{P}};
\node at (372,303) {\SylL{R}};
\node at (640,398) {\SylL{R$'$}};
\node at (326,566) {\SylL{Q$'$}};
\end{tikzpicture}}
\DefFig{392}{%
\begin{tikzpicture}[sylf,x=0.01057cm,y=-0.01057cm]
\draw (309,192)--(432,47)--(674,246)--(92,160)--(569,161)--(362,129);
\draw (674,246)--(340,159)--(618,201);
\draw (309,192)--(569,161);
\node at (431,33) {\SylL{C}};
\node at (351,126) {\SylL{F}};
\node at (341,175) {\SylL{E}};
\node at (582,153) {\SylL{D}};
\node at (98,175) {\SylL{K}};
\node at (309,207) {\SylL{A}};
\node at (417,195) {\SylL{H}};
\node at (633,197) {\SylL{G}};
\node at (673,261) {\SylL{B}};
\end{tikzpicture}}
\pagestyle{empty}\setcounter{footnote}{0}\setcounter{equation}{0}

\AtKey{cover}\BookmarkAt{cover}{-1}{Volume I, 1837--1853}
\noindent\Series{READING EDITION}\hfill{\sffamily\small\color{Sea}1837\enspace–\enspace1853}\par
\vspace*{15mm}
\noindent{\LARGE\color{Ink}James Joseph Sylvester}\par
\vskip 6mm
\noindent{\fontsize{29}{35}\selectfont\color{Ink}\raggedright Collected Mathematical Papers\par}
\vskip 5mm
\noindent{\Large\color{Ink}Volume I, 1837–1853}\par
\vskip 7mm\Rule\vskip 6mm
\noindent{\large Sixty-eight papers on elimination, determinants, invariants, Sturm's theorem and the roots of equations, conics and quadratic forms, combinatorial analysis and the optical theory of crystals.\par}
\vskip 12mm
\begingroup
\newcommand{\ReadingChoice}[3]{\par\vskip 12pt\noindent
 \Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{21}{25}\selectfont #2}\kern 5pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 12pt\Rule}
\noindent\Series{READ THE TEXTS}\par\vskip 7pt\Rule
\ReadingChoice{en-1}{The papers in English}{AI-transcribed; Papers 44, 55 and 56 translated by AI}
\ReadingChoice{fr-44}{Papers 44, 55 and 56 in French}{AI-transcribed original texts}
\endgroup
\vskip 11mm
\noindent\begin{minipage}[t]{.49\linewidth}
\Series{CONTENTS}\par\vskip 7pt
\large\raggedright
\Go{list-1}{Papers 1–14}, 1837–1841\par\smallskip
\Go{list-2}{Papers 15–28}, 1841–1850\par\smallskip
\Go{list-3}{Papers 29–42}, 1851–1852\par\smallskip
\Go{list-4}{Papers 43–56}, 1852–1853\par\smallskip
\Go{list-5}{Papers 57–68}, 1853\par
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}
\Series{EDITORIAL APPENDIX}\par\vskip 7pt
\large\raggedright
\Go{en-f-S-580}{Sylvester's glossary}\par\smallskip
\Go{symbols}{Notation}\par\smallskip
\Go{misprints}{Misprints of the print}\par\smallskip
\Go{edition}{Text, sources and credits}\par
\end{minipage}\par
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small The numbers 1–68 are those of the volume edited by H.~F. Baker in 1904. Select a title or a page number in the contents to open the paper.\par
\end{minipage}
\vskip 6mm\Rule\vskip 4mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\hfill{\sffamily\small\ToFront}\par
\clearpage

\Drop{list-1}{0}{Papers 1–14}
\Banner{CONTENTS\quad / \quad 1}{Papers 1–14}
\THead

\TRow{1}{1837}{Analytical Development of Fresnel's Optical Theory of Crystals}{Philosophical Magazine, XI. (1837), pp.~461--469, 537--541; XII. (1838), pp.~73--83, 341--345}{1–27}
\TRow{2}{1838}{On the Motion and Rest of Fluids}{Philosophical Magazine, XIII. (1838), pp. 449--453}{28–32}
\TRow{3}{1839}{On the Motion and Rest of Rigid Bodies}{Philosophical Magazine, XIV. (1839), pp. 188--190}{33–35}
\TRow{4}{1839}{On Definite Double Integration, Supplementary to a Former Paper on the Motion and Rest of Fluids}{Philosophical Magazine, XIV. (1839), pp. 298--300}{36–38}
\TRow{5}{1838}{On an Extension of Sir John Wilson's Theorem to All Numbers Whatever}{Philosophical Magazine, XIII. (1838), p. 454}{39}
\TRow{6}{1839}{Note to the Foregoing}{Philosophical Magazine, XIV. (1839), pp. 47, 48}{39}
\TRow{7}{1839}{On Rational Derivation from Equations of Coexistence, that is to say, a New and Extended Theory of Elimination. Part I}{Philosophical Magazine, XV. (1839), pp.~428--435}{40–46}
\TRow{8}{1840}{On Derivation of Coexistence. Part II. Being the Theory of Simultaneous Simple Homogeneous Equations}{Philosophical Magazine, XVI. (1840), pp.~37--43}{47–53}
\TRow{9}{1840}{A Method of Determining by Mere Inspection the Derivatives from Two Equations of any Degree}{Philosophical Magazine, XVI. (1840), pp.~132--135}{54–57}
\TRow{10}{1840}{Note on Elimination}{Philosophical Magazine, XVII. (1840), pp.~379, 380}{58}
\TRow{11}{1841}{On the Relation of Sturm's Auxiliary Functions to the Roots of an Algebraic Equation}{Plymouth British Association Report 1841, (Pt II.), pp.~23, 24}{59, 60}
\TRow{12}{1841}{Examples of the Dialytic Method of Elimination as Applied to Ternary Systems of Equations}{Cambridge Mathematical Journal, II. (1841), pp.~232--236}{61–65}
\TRow{13}{1841}{Introduction to an Essay on the Amount and Distribution of the Multiplicity of the Roots of an Algebraic Equation}{Philosophical Magazine, XVIII. (1841), pp.~136--139}{66–68}
\TRow{14}{1841}{A New and More General Theory of Multiple Roots}{Philosophical Magazine, XVIII. (1841), pp.~249--254}{69–74}
\ContentsFoot\clearpage
\Drop{list-2}{0}{Papers 15–28}
\Banner{CONTENTS\quad / \quad 2}{Papers 15–28}
\THead
\TRow{15}{1841}{On a Linear Method of Eliminating between Double, \emph{Treble}, and other Systems of Algebraic Equations}{Philosophical Magazine, XVIII. (1841), pp.~425--435}{75–85}
\TRow{16}{1842}{Memoir on the Dialytic Method of Elimination. Part I}{Philosophical Magazine, XXI. (1842), pp.~534--539}{86–90}
\TRow{17}{1844}{Elementary Researches in the Analysis of Combinatorial Aggregation}{Philosophical Magazine, XXIV. (1844), pp.~285--296}{91–102}
\TRow{18}{1844}{On the Existence of Absolute Criteria for Determining the Roots of Numerical Equations}{Philosophical Magazine, XXV. (1844), pp.~442--445}{103–106}
\TRow{19}{1847}{An Account of a Discovery in the Theory of Numbers Relative to the Equation $Ax^3+By^3+Cz^3=Dxyz$}{Philosophical Magazine, XXXI. (1847), pp.~189--191}{107–109}
\TRow{20}{1847}{On the Equation in Numbers $Ax^3+By^3+Cz^3=Dxyz$, and its Associate System of Equations}{Philosophical Magazine, XXXI. (1847), pp.~293--296}{110–113}
\TRow{21}{1847}{On the \emph{General} Solution (in Certain Cases) of the Equation $x^3+y^3+Az^3=Mxyz$, \&c.}{Philosophical Magazine, XXXI. (1847), pp.~467--471}{114–118}
\TRow{22}{1850}{On the Intersections, Contacts, and Other Correlations of Two Conics Expressed by Indeterminate Coordinates}{Cambridge and Dublin Mathematical Journal, v. (1850), pp.~262--282}{119–137}
\TRow{23}{1850}{An Instantaneous Demonstration of Pascal's Theorem by the Method of Indeterminate Coordinates}{Philosophical Magazine, XXXVII. (1850), p.~212}{138}
\TRow{24}{1850}{On a New Class of Theorems in Elimination Between Quadratic Functions}{Philosophical Magazine, XXXVII. (1850), pp.~213--218}{139–144}
\TRow{25}{1850}{Additions to the Articles, ``On a New Class of Theorems,'' and ``On Pascal's Theorem''}{Philosophical Magazine, XXXVII. (1850), pp.~363--370}{145–151}
\TRow{26}{1850}{On the Solution of a System of Equations in which Three Homogeneous Quadratic Functions of Three Unknown Quantities are Respectively Equated to Numerical Multiples of a Fourth Non-Homogeneous Function of the Same}{Philosophical Magazine, xxxvii. (1850), pp.~370--373}{152–154}
\TRow{27}{1850}{On a Porismatic Property of Two Conics Having with One Another a Contact of the Third Order}{Philosophical Magazine, xxxvii. (1850), pp.~438, 439}{155, 156}
\TRow{28}{1850}{On the Rotation of a Rigid Body about a Fixed Point}{Philosophical Magazine, xxxvii. (1850), pp.~440--444}{157–161}
\ContentsFoot\clearpage
\Drop{list-3}{0}{Papers 29–42}
\Banner{CONTENTS\quad / \quad 3}{Papers 29–42}
\THead
\TRow{29}{1851}{On the Intersections of Two Conics}{Cambridge and Dublin Mathematical Journal, vi. (1851), pp.~18--20}{162–164}
\TRow{30}{1851}{On Certain General Properties of Homogeneous Functions}{Cambridge and Dublin Mathematical Journal, vi. (1851), pp.~1--17}{165–180}
\TRow{31}{1851}{Reply to Professor Boole's Observations on a Theorem contained in the last November Number of the Journal}{Cambridge and Dublin Mathematical Journal, VI. (1851), pp.~171--174}{181–183}
\TRow{32}{1851}{Sketch of a Memoir on Elimination, Transformation, and Canonical Forms}{Cambridge and Dublin Mathematical Journal, VI. (1851), pp.~186--200}{184–197}
\TRow{33}{1851}{On the General Theory of Associated Algebraical Forms}{Cambridge and Dublin Mathematical Journal, VI. (1851), pp.~289--293}{198–202}
\TRow{34}{1851}{An Essay on Canonical Forms, Supplement to a Sketch of a Memoir on Elimination, Transformation and Canonical Forms}{George Bell, Fleet Street, 1851}{203–216}
\TRow{35}{1851}{Explanation of the Coincidence of a Theorem Given by Mr Sylvester in the December Number of this Journal, with One Stated by Professor Donkin in the June Number of the Same}{Philosophical Magazine, (Fourth Series) I. (1851), pp.~44--46}{217, 218}
\TRow{36}{1851}{An Enumeration of the Contacts of Lines and Surfaces of the Second Order}{Philosophical Magazine, I. (1851), pp.~119--140}{219–240}
\TRow{37}{1851}{On the Relation between the Minor Determinants of Linearly Equivalent Quadratic Functions}{Philosophical Magazine, I. (1851), pp.~295--305}{241–250}
\TRow{38}{1851}{Note on Quadratic Functions and Hyper-determinants}{Philosophical Magazine, I. (1851), p.~415}{251}
\TRow{39}{1851}{On a Certain Fundamental Theorem of Determinants}{Philosophical Magazine, II. (1851), pp.~142--145}{252–255}
\TRow{40}{1851}{On Extensions of the Dialytic Method of Elimination}{Philosophical Magazine, II. (1851), pp.~221--230}{256–264}
\TRow{41}{1851}{On a Remarkable Discovery in the Theory of Canonical Forms and of Hyperdeterminants}{Philosophical Magazine, II. (1851), pp.~391--410}{265–283}
\TRow{42}{1852}{On the Principles of the Calculus of Forms}{Cambridge and Dublin Mathematical Journal, VII. (1852), pp.~52--97}{284–327}
\ContentsFoot\clearpage
\Drop{list-4}{0}{Papers 43–56}
\Banner{CONTENTS\quad / \quad 4}{Papers 43–56}
\THead
\TRow{43}{1852}{On the Principles of the Calculus of Forms}{Cambridge and Dublin Mathematical Journal, VII. (1852), pp.~179--217}{328–363}
\TRow{44}{1852}{On a New Property of the Equation which Serves to Determine the Secular Inequalities of the Planets}{Nouvelles Annales de Mathématiques, XI. (1852), pp.~438--440}{364–366}
\TRow{45}{1852}{On a Remarkable Theorem in the Theory of Equal Roots and Multiple Points}{Philosophical Magazine, III. (1852), pp.~375--378}{367–369}
\TRow{46}{1852}{Observations on a New Theory of Multiplicity}{Philosophical Magazine, III. (1852), pp.~460--467}{370–377}
\TRow{47}{1852}{A Demonstration of the Theorem that Every Homogeneous Quadratic Polynomial is Reducible by Real Orthogonal Substitutions to the Form of a Sum of Positive and Negative Squares}{Philosophical Magazine, IV. (1852), pp.~138--142}{378–381}
\TRow{48}{1852}{On Staudt's Theorems concerning the Contents of Polygons and Polyhedrons, with a Note on a New and Resembling Class of Theorems}{Philosophical Magazine, IV. (1852), pp.~335--345}{382–391}
\TRow{49}{1852}{On a Simple Geometrical Problem illustrating a Conjectured Principle in the Theory of Geometrical Method}{Philosophical Magazine, IV. (1852), pp.~366--369}{392–395}
\TRow{50}{1853}{On the Expressions for the Quotients which Appear in the Application of Sturm's Method to the Discovery of the Real Roots of an Equation}{Hull British Association Report (1853), Part II., pp.~1--3}{396–398}
\TRow{51}{1853}{On a Theorem concerning the Combination of Determinants}{Cambridge and Dublin Mathematical Journal, VIII. (1853), pp.~60--62}{399–401}
\TRow{52}{1853}{Note on the Calculus of Forms}{Cambridge and Dublin Mathematical Journal, VIII. (1853), pp.~62--64}{402, 403}
\TRow{53}{1853}{On the Relation between the Volume of a Tetrahedron and the Product of the {\normalfont\itshape Sixteen} Algebraical Values of its Superficies}{Cambridge and Dublin Mathematical Journal, VIII. (1853), pp.~171--178}{404–410}
\TRow{54}{1853}{On the Calculus of Forms, otherwise the Theory of Invariants}{Cambridge and Dublin Mathematical Journal, VIII. (1853), pp.~256--269}{411–422}
\TRow{55}{1853}{Theorem on the Limits of the Real Roots of Algebraic Equations}{Nouvelles Annales de Mathématiques, XII. (1853), pp.~286--287}{423}
\TRow{56}{1853}{A New Method for Finding an Upper and a Lower Limit of the Real Roots of Any Algebraic Equation}{Nouvelles Annales de Mathématiques, XII. (1853), pp.~329--336}{424–428}
\ContentsFoot\clearpage
\Drop{list-5}{0}{Papers 57–68}
\Banner{CONTENTS\quad / \quad 5}{Papers 57–68}
\THead
\TRow{57}{1853}{On a Theory of the Syzygetic Relations of Two Rational Integral Functions, comprising an Application to the Theory of Sturm's Functions, and that of the Greatest Algebraical Common Measure}{Philosophical Transactions of the Royal Society of London, CXLIII. (1853), Part III., pp.~407--548}{429–586}
\TRow{58}{1853}{On the Conditions Necessary and Sufficient to be Satisfied in order that a Function of any Number of Variables may be Linearly Equivalent to a Function of any Less Number of Variables}{Philosophical Magazine, V. (1853), pp.~119--126}{587–594}
\TRow{59}{1853}{On Mr Cayley's Impromptu Demonstration of the Rule for Determining at Sight the Degree of any Symmetrical Function of the Roots of an Equation Expressed in Terms of the Coefficients}{Philosophical Magazine, V. (1853), pp.~199--202}{595–598}
\TRow{60}{1853}{A Proof that all the Invariants to a Cubic Ternary Form are Rational Functions of Aronhold's Invariants and of a Cognate Theorem for Biquadratic Binary Forms}{Philosophical Magazine, V. (1853), pp.~299--303, 367--372}{599–608}
\TRow{61}{1853}{On a remarkable Modification of Sturm's Theorem}{Philosophical Magazine, V. (1853), pp.~446--456}{609–619}
\TRow{62}{1853}{Note on a Remarkable Modification of Sturm's Theorem, and on a New Rule for Finding Superior and Inferior Limits to the Roots of an Equation}{Philosophical Magazine, VI. (1853), pp.~14--20}{620–626}
\TRow{63}{1853}{On the New Rule for Finding Superior and Inferior Limits to the Real Roots of any Algebraical Equation}{Philosophical Magazine, VI. (1853), pp.~138--140}{627–629}
\TRow{64}{1853}{Note on the New Rule of Limits}{Philosophical Magazine, VI. (1853), pp.~210--213}{630–633}
\TRow{65}{1853}{The Algebraical Theory of the Secular-Inequality Determinantive Equation Generalized}{Philosophical Magazine, VI. (1853), pp.~214--216}{634–636}
\TRow{66}{1853}{On the Explicit Values of Sturm's Quotients}{Philosophical Magazine, VI. (1853), pp.~293--296}{637–640}
\TRow{67}{1853}{On a Fundamental Rule in the Algorithm of Continued Fractions}{Philosophical Magazine, VI. (1853), pp.~297--299}{641–644}
\TRow{68}{1853}{On a Generalization of the Lagrangian Theorem of Interpolation}{Philosophical Magazine, VI. (1853), pp.~374--376}{645, 646}

\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\renewcommand{\Here}{en}\renewcommand{\Other}{fr}\renewcommand{\HereName}{English}\renewcommand{\OtherName}{French original}
\BookmarkAt{en-1}{0}{The papers in English}
\selectlanguage{english}\frenchspacing

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{1}{1837}{Analytical Development of Fresnel’s Optical Theory of Crystals}
\PaperTitle{\NFolio{S}{1}Analytical Development of Fresnel's Optical Theory of Crystals}\SourceLine{Philosophical Magazine, XI. (1837), pp.~461--469, 537--541; XII. (1838), pp.~73--83, 341--345}

\textsc{The} following is, I believe, the first successful attempt to obtain the full development of Fresnel's Theory of Crystals by direct geometrical methods. Hitherto little has been done beyond finding and investigating the properties of the wave surface, a subject certainly curious and interesting, but not of chief importance for ordinary practical purposes. Mr Kelland, in a most valuable contribution to the \emph{Cambridge Philosophical Transactions}\footnote{See \emph{Lond. and Edinb. Phil. Mag.} Vol.~x. p.~336.}, has incidentally obtained the difference of the squares of the velocities of a plane front in terms of the angles made by it with the optic axes. I have obtained each of the velocities \emph{separately}, and in a form precisely the same for biaxal as for uniaxal crystals.

I have also assigned in my last proposition the place of the lines of vibration in terms of the like quantities, and \emph{that} in a shape remarkably convenient for determining the \emph{plane} of polarization when the ray is given. For at first sight there appears to be some ambiguity in selecting \emph{which} of the \emph{two} lines of vibration is to be chosen when the front is known. If $p$ be the perpendicular from the centre of the surface of elasticity let fall upon the front, $\iota_1,\iota_2$ the angles made by the front with the optic planes, $\varepsilon_1,\varepsilon_2$ the angles between its \emph{due} line of vibration and the optic axes, I have shown that
\[
\cos \varepsilon_1=
\sqrt{\left(\frac{b^2-p^2}{a^2-c^2}\cdot\frac{\sin\iota_1}{\sin\iota_2}\right)},
\qquad
\cos \varepsilon_2=
\sqrt{\left(\frac{b^2-p^2}{a^2-c^2}\cdot\frac{\sin\iota_2}{\sin\iota_1}\right)},
\]
so that all doubt is completely removed. The equation preparatory to obtaining the wave surface is found in Prop.~6 by common algebra, without any use of the properties of maxima and minima, and various other curious relations are discussed.

Without the most careful attention to preserve pure symmetry, the expressions could never have been reduced to their present simple forms.

\Sub{\NFolio{S}{2}Analytical Reduction of Fresnel's Optical Theory of Crystals.}

\Cen{\itshape Index of Contents.}

In Proposition 1, a plane front within a crystal being given, the two lines of vibration are investigated.

In Proposition 2 it is shown that the product of the cosines of the inclinations of one of the axes of elasticity to the two lines of vibration, is to the same for either other axis of elasticity in a constant ratio for the same crystal; and the two lines of vibration are proved to be perpendicular to each other.

In Proposition 3, a line of vibration being given, the front to which it belongs is determined; and it is proved that there is only one such, and consequently any line of vibration has but one other line conjugate to it.

In Proposition 4, certain relations are instituted between the positions of, and velocities due to, conjugate lines.

In Proposition 5, the angles made by the front with the planes of elasticity are found in terms of the velocities only.

In Proposition 6, the above is reversed.

In Proposition 7, the position of the planes in which the two velocities are equal (viz. the optic planes) is determined.

In Proposition 8, the position of a front in respect to the optic axes is expressed in terms of the velocities.

In Proposition 9, the problem is reversed, and it is shown that if $v_1,v_2$ be the two normal velocities with which any front can move perpendicular to itself, and $\iota_1,\iota_2$ the angles which it makes with the optic planes, then
\[
 v_1^2=a^2\left(\sin\frac{\iota_1+\iota_2}{2}\right)^2
       +c^2\left(\cos\frac{\iota_1+\iota_2}{2}\right)^2,
\]
\[
 v_2^2=a^2\left(\sin\frac{\iota_1-\iota_2}{2}\right)^2
       +c^2\left(\cos\frac{\iota_1-\iota_2}{2}\right)^2.
\]

In the 10th the angle made by a line of vibration with the axes of elasticity is expressed in terms of the two velocities of the front to which it belongs.

In the 11th Proposition the velocity due to any line of vibration is expressed in terms of the angles which it makes with the optic axes, viz.
\[
 v^2-b^2=(a^2-c^2)\cos\varepsilon_1\cos\varepsilon_2\Sic{1}.
\]

In the 12th Proposition $\varepsilon_1,\varepsilon_2$ are separately expressed in terms of $\iota_1,\iota_2$.

In the Appendix I have given the polar or rather radio-angular equation to the wave surface, from which the celebrated proposition of the ray flows as an immediate consequence.

\Cen{\NFolio{S}{3}\textsc{Proposition 1.}}

\emph{If}
\begin{equation}
 lx+my+nz=0 \tagtext{$a$}
\end{equation}
\emph{be the equation to a given front, to determine the lines of vibration therein.}

It is clear that if $x,y,z$ be any point in one of these lines, the force acting on a particle placed there when resolved into the plane must tend to the centre. Consequently the line of force at $x,y,z$ must meet the perpendicular drawn upon the front from the origin. Now the equation to this perpendicular is
\begin{equation}
 \frac{X}{l}=\frac{Y}{m}=\frac{Z}{n} \tag{1}
\end{equation}
and the forces acting at $x,y,z$ are $a^2x,b^2y,c^2z$ parallel to $x,y,z$, so that the equation to the line of force is
\begin{equation}
 \frac{X-x}{a^2x}=\frac{Y-y}{b^2y}=\frac{Z-z}{c^2z}. \tag{2}
\end{equation}
From (2) we obtain
\begin{align}
 b^2yX-a^2xY&=(b^2-a^2)xy \tag{3}\\
 c^2zY-b^2yZ&=(c^2-b^2)yz \tag{4}\\
 a^2xZ-c^2zX&=(a^2-c^2)zx. \tag{5}
\end{align}
Hence
\begin{multline*}
(b^2-a^2)xyn+(c^2-b^2)yzl+(a^2-c^2)zxm\\
= b^2y(nX-lZ)+c^2z(lY-mX)+a^2x(mZ-nY);
\end{multline*}
but by equations (1)
\[
 lZ-nX=0,\qquad mX-lY=0,\qquad nY-mZ=0
\]
therefore
\begin{equation}
 (b^2-a^2)\frac{n}{z}+(c^2-b^2)\frac{l}{x}+(a^2-c^2)\frac{m}{y}=0. \tagtext{$b$}
\end{equation}

Also we have
\begin{equation}
 nz+lx+my=0 \tagtext{$a$}
\end{equation}
therefore
\[
(b^2-a^2)n^2+(c^2-b^2)l^2+nl\left((c^2-b^2)\frac{z}{x}+(b^2-a^2)\frac{x}{z}\right)=(a^2-c^2)m^2
\]
or
\[
(c^2-b^2)\left(\frac{z}{x}\right)^2
+\frac{1}{nl}\left\{(c^2-b^2)l^2+(b^2-a^2)n^2-(a^2-c^2)m^2\right\}\frac{z}{x}
+(b^2-a^2)=0.
\]
And in like manner interchanging $b,y,m$ with $c,z,n$
\[
(b^2-c^2)\left(\frac{y}{x}\right)^2
+\frac{1}{ml}\left\{(b^2-c^2)l^2+(c^2-a^2)m^2-(a^2-b^2)n^2\right\}\frac{y}{x}
+(c^2-a^2)=0.
\]

\NFolio{S}{4}Hence if $\left(\dfrac{y_1}{x_1},\dfrac{z_1}{x_1}\right)\left(\dfrac{y_2}{x_2},\dfrac{z_2}{x_2}\right)$ be the two systems of values of $\dfrac{y}{x},\dfrac{z}{x}$, then
\[
\left(\frac{Y}{X}=\frac{y_1}{x_1},\ \frac{Z}{X}=\frac{z_1}{x_1}\right)
\left(\frac{Y}{X}=\frac{y_2}{x_2},\ \frac{Z}{X}=\frac{z_2}{x_2}\right)
\]
are the two lines of vibration required.

\Cen{\textsc{Proposition 2.}}

By last proposition it appears that
\begin{equation}
 \frac{y_1y_2}{x_1x_2}=\frac{c^2-a^2}{b^2-c^2} \tagtext{$c$}
\end{equation}
and
\begin{equation}
 \frac{z_1z_2}{x_1x_2}=\frac{b^2-a^2}{c^2-b^2} \tagtext{$d$}
\end{equation}
therefore
\[
 \frac{y_1y_2+z_1z_2}{x_1x_2}=\frac{c^2-b^2}{b^2-c^2}=-1
\]
therefore
\[
 x_1x_2+y_1y_2+z_1z_2=0.
\]
And therefore the two lines of vibration are perpendicular to each other.

N.B. Equations ($c$) and ($d$) must not be overlooked.

\Cen{\textsc{Proposition 3.}}

\emph{A line of vibration is given (that is $\dfrac{y_1}{x_1},\dfrac{z_1}{x_1}$ are given) and the position of the front is to be determined.}

Let $lx+my+nz=0$ be the front required, then $lx_1+my_1+nz_1=0$, and
\[
 (b^2-c^2)\frac{l}{x_1}+(c^2-a^2)\frac{m}{y_1}+(a^2-b^2)\frac{n}{z_1}=0.
\]

Eliminating $n$ we get
\[
 l\left((a^2-b^2)\frac{x_1}{z_1}-(b^2-c^2)\frac{z_1}{x_1}\right)
+m\left((a^2-b^2)\frac{y_1}{z_1}-(c^2-a^2)\frac{z_1}{y_1}\right)=0
\]
therefore
\begin{align*}
\frac{l}{m}
&=\frac{x_1}{y_1}\,
\frac{(a^2-b^2)y_1^2-(c^2-a^2)z_1^2}{(b^2-c^2)z_1^2-(a^2-b^2)x_1^2}\\
&=\frac{x_1}{y_1}\,
\frac{a^2(x_1^2+y_1^2+z_1^2)-(a^2x_1^2+b^2y_1^2+c^2z_1^2)}
{b^2(x_1^2+y_1^2+z_1^2)-(a^2x_1^2+b^2y_1^2+c^2z_1^2)}.
\end{align*}

\NFolio{S}{5}If now we make $x_1^2+y_1^2+z_1^2=1$
\[
 a^2x_1^2+b^2y_1^2+c^2z_1^2=v_1^2
\]
and therefore
\[
 \frac{l}{m}=\frac{x_1}{y_1}\cdot\frac{a^2-v_1^2}{b^2-v_1^2}
\]
and in like manner
\[
 \frac{l}{n}=\frac{x_1}{z_1}\cdot\frac{a^2-v_1^2}{c^2-v_1^2};
\]
therefore
\[
 (a^2-v_1^2)x_1x+(b^2-v_1^2)y_1y+(c^2-v_1^2)z_1z=0
\]
is the equation required.

\Cen{\textsc{Proposition 4.}}

$\dfrac{l}{m},\dfrac{l}{n}$ having each only one value, shows that only one front corresponds to the given line of vibration. Let $x_2,y_2,z_2,v_2$ correspond to $x_1,y_1,z_1,v_1$ for the conjugate line of vibration, then the equation to the front may be expressed likewise by
\[
 (a^2-v_2^2)x_2x+(b^2-v_2^2)y_2y+(c^2-v_2^2)z_2z=0,
\]
so that
\[
 \frac{(a^2-v_1^2)x_1}{(a^2-v_2^2)x_2}
 =\frac{(b^2-v_1^2)y_1}{(b^2-v_2^2)y_2}
 =\frac{(c^2-v_1^2)z_1}{(c^2-v_2^2)z_2}.
\]

\Cen{\textsc{Proposition 5.}}

\emph{To find $\omega,\phi,\psi$, the angles made by the front with the planes of elasticity in terms of $v_1,v_2$.}

By the last proposition
\begin{align*}
(\cos\omega)^2
&=\frac{(a^2-v_1^2)^2x_1^2}{(a^2-v_1^2)^2x_1^2+(b^2-v_1^2)^2y_1^2+(c^2-v_1^2)^2z_1^2}\\
&=\frac{(a^2-v_1^2)(a^2-v_2^2)x_1x_2}
{(a^2-v_1^2)(a^2-v_2^2)x_1x_2+(b^2-v_1^2)(b^2-v_2^2)y_1y_2+(c^2-v_1^2)(c^2-v_2^2)z_1z_2}.
\end{align*}

Now, by Proposition 2,
\[
 \frac{x_1x_2}{c^2-b^2}=\frac{y_1y_2}{a^2-c^2}=\frac{z_1z_2}{b^2-a^2}
\]
\NFolio{S}{6}therefore $(\cos\omega)^2$
\begin{align*}
&=\frac{(a^2-v_1^2)(a^2-v_2^2)(c^2-b^2)}
{(a^2-v_1^2)(a^2-v_2^2)(c^2-b^2)+(b^2-v_1^2)(b^2-v_2^2)(a^2-c^2)+(c^2-v_1^2)(c^2-v_2^2)(b^2-a^2)}\\
&=\frac{(a^2-v_1^2)(a^2-v_2^2)(c^2-b^2)}{a^4(c^2-b^2)+b^4(a^2-c^2)+c^4(a^2-b^2)}\Sic{2}\\
&=\frac{(a^2-v_1^2)(a^2-v_2^2)}{(a^2-b^2)(a^2-c^2)}.
\end{align*}
Similarly,
\[
 (\cos\phi)^2=\frac{(b^2-v_1^2)(b^2-v_2^2)}{(b^2-a^2)(b^2-c^2)},
\]
\[
 (\cos\psi)^2=\frac{(c^2-v_1^2)(c^2-v_2^2)}{(c^2-a^2)(c^2-b^2)}.
\]

\Cen{\textsc{Proposition 6.}}

\emph{To find $v_1,v_2$ in terms of $\omega,\phi,\psi$.}

By the last proposition
\begin{align*}
\frac{(\cos\omega)^2}{a^2-v_1^2}
&=\frac{a^2}{(a^2-b^2)(a^2-c^2)}
-v_2^2\cdot\frac{1}{(a^2-b^2)(a^2-c^2)}\\
\frac{(\cos\phi)^2}{b^2-v_1^2}
&=\frac{b^2}{(b^2-a^2)(b^2-c^2)}
-v_2^2\cdot\frac{1}{(b^2-a^2)(b^2-c^2)}\\
\frac{(\cos\psi)^2}{c^2-v_1^2}
&=\frac{c^2}{(c^2-b^2)(c^2-a^2)}
-v_2^2\cdot\frac{1}{(c^2-a^2)(c^2-b^2)}
\end{align*}
therefore
\[
 \frac{(\cos\omega)^2}{a^2-v_1^2}
+\frac{(\cos\phi)^2}{b^2-v_1^2}
+\frac{(\cos\psi)^2}{c^2-v_1^2}=0.
\]

Just in the same way
\[
 \frac{(\cos\omega)^2}{a^2-v_2^2}
+\frac{(\cos\phi)^2}{b^2-v_2^2}
+\frac{(\cos\psi)^2}{c^2-v_2^2}=0,
\]
so that $v_1^2,v_2^2$ are the two roots of the equation
\[
 \frac{(\cos\omega)^2}{a^2-v^2}
+\frac{(\cos\phi)^2}{b^2-v^2}
+\frac{(\cos\psi)^2}{c^2-v^2}=0.
\]

\textsc{Cor.} Hence the equation to the wave surface may be obtained by making
\[
 (\cos\omega)x+(\cos\phi)y+(\cos\psi)z=v,
\]
\NFolio{S}{7}or if we please to apply Prop.~5, we may make
\begin{multline*}
\sqrt{\frac{(a^2-v_1^2)(a^2-v_2^2)}{(a^2-b^2)(a^2-c^2)}}\cdot x
+\sqrt{\frac{(b^2-v_1^2)(b^2-v_2^2)}{(b^2-a^2)(b^2-c^2)}}\cdot y\\
+\sqrt{\frac{(c^2-v_1^2)(c^2-v_2^2)}{(c^2-a^2)(c^2-b^2)}}\cdot z=v_1,
\end{multline*}
or, if we please,
\begin{multline*}
\sqrt{\frac{(a^2u^2-1)(a^2-v^2)}{(a^2-b^2)(a^2-c^2)}}\cdot x
+\sqrt{\frac{(b^2u^2-1)(b^2-v^2)}{(b^2-a^2)(b^2-c^2)}}\cdot y\\
+\sqrt{\frac{(c^2u^2-1)(c^2-v^2)}{(c^2-a^2)(c^2-b^2)}}\cdot z=1.
\end{multline*}

\Cen{\textsc{Proposition 7.}}

\emph{To find when $v_1=v_2$.}

By Prop.~4,
\begin{equation}
 \frac{x_1(v_1^2-a^2)}{x_2(v_2^2-a^2)}
=\frac{y_1(v_1^2-b^2)}{y_2(v_2^2-b^2)}
=\frac{z_1(v_1^2-c^2)}{z_2(v_2^2-c^2)}. \tagtext{$\theta$}
\end{equation}

Hence when $v_1=v_2$ we have, generally speaking,
\[
 \frac{x_1}{x_2}=\frac{y_1}{y_2}=\frac{z_1}{z_2}.
\]

Now
\[
 x_1x_2+y_1y_2+z_1z_2=0;
\]
therefore $x_1^2+y_1^2+z_1^2$ would $=0$, which is absurd.

The only case therefore when $v_1$ can $=v_2$ is when one of those terms of equation ($\theta$) becomes $\dfrac{0}{0}$: thus suppose $v_1=b$, then we have $\dfrac{x_1}{x_2}=\dfrac{z_1}{z_2}=\dfrac{0}{0}$, and we can no longer infer $\dfrac{x_1}{x_2}=\dfrac{y_1}{y_2}$.

Let now $(\omega_1,\phi_1,\psi_1)(\omega_2,\phi_2,\psi_2)$ be the two systems of values which $\omega,\phi,\psi$ assume when $v_1=v_2=b$, then applying the equation of Prop.~5 we have
\[
\begin{array}{cc}
\displaystyle \cos\omega_1=\sqrt{\frac{a^2-b^2}{a^2-c^2}} &
\displaystyle \cos\omega_2=\sqrt{\frac{a^2-b^2}{a^2-c^2}}\\[1.0em]
\cos\phi_1=0 & \cos\phi_2=0\\[1.0em]
\displaystyle \cos\psi_1=\sqrt{\frac{b^2-c^2}{a^2-c^2}} &
\displaystyle \cos\psi_2=\sqrt{\frac{b^2-c^2}{a^2-c^2}},
\end{array}
\]
so that $b$ must correspond to the mean axis.

\Cen{\NFolio{S}{8}\textsc{Proposition 8.}}

\emph{$\iota_1,\iota_2$ being the angles made by the front with the optic planes, to find $\iota_1,\iota_2$ in terms of $v_1,v_2$.}

By analytical geometry
\begin{align*}
\cos\iota_1
&=\cos\omega\cdot\cos\omega_1+\cos\phi\cdot\cos\phi_1+\cos\psi\cdot\cos\psi_1\\
&=\sqrt{\frac{(v_1^2-a^2)(v_2^2-a^2)}{(a^2-b^2)(a^2-c^2)}}\cdot\sqrt{\frac{a^2-b^2}{a^2-c^2}}\\
&\quad+\sqrt{\frac{(v_1^2-c^2)(v_2^2-c^2)}{(c^2-a^2)(c^2-b^2)}}\cdot\sqrt{\frac{c^2-b^2}{c^2-a^2}}\\
&=\frac{\sqrt{\{(v_1^2-a^2)(v_2^2-a^2)\}}+\sqrt{\{(v_1^2-c^2)(v_2^2-c^2)\}}}{a^2-c^2},
\end{align*}
and similarly
\begin{align*}
\cos\iota_2
&=\cos\omega\cdot\cos\omega_2+\cos\phi\cdot\cos\phi_2+\cos\psi\cdot\cos\psi_2\\
&=\frac{\sqrt{\{(v_1^2-a^2)(v_2^2-a^2)\}}-\sqrt{\{(v_1^2-c^2)(v_2^2-c^2)\}}}{a^2-c^2}.
\end{align*}

\Cen{\textsc{Proposition 9.}}

\emph{To find $v_1,v_2$ in terms of $\iota_1,\iota_2$.}

By the last proposition
\begin{align*}
\cos\iota_1\cdot\cos\iota_2
&=\frac{(v_1^2-a^2)(v_2^2-a^2)-(v_1^2-c^2)(v_2^2-c^2)}{(a^2-c^2)^2}\\
&=\frac{(a^4-c^4)-(a^2-c^2)(v_1^2+v_2^2)}{(a^2-c^2)^2}\\
&=\frac{(a^2+c^2)-(v_1^2+v_2^2)}{(a^2-c^2)}
\end{align*}
therefore
\[
 v_1^2+v_2^2=a^2+c^2-(a^2-c^2)\cos\iota_1\cos\iota_2.
\]

Again,
\begin{align*}
(\sin\iota_1)^2\cdot(\sin\iota_2)^2
&=1-(\cos\iota_1)^2-(\cos\iota_2)^2+(\cos\iota_1)^2(\cos\iota_2)^2\\
&=1-2\cdot\frac{(v_1^2-a^2)(v_2^2-a^2)+(v_1^2-c^2)(v_2^2-c^2)}{(a^2-c^2)^2}\\
&\quad+\frac{(a^2+c^2)^2-2(a^2+c^2)(v_1^2+v_2^2)+(v_1^2+v_2^2)^2}{(a^2-c^2)^2}\\
&=\frac{v_1^4-2v_1^2v_2^2+v_2^4}{(a^2-c^2)^2}
\end{align*}
\NFolio{S}{9}therefore
\[
 v_1^2-v_2^2=(a^2-c^2)\sin\iota_1\cdot\sin\iota_2
\]
but
\[
 v_1^2+v_2^2=(a^2+c^2)-(a^2-c^2)\cos\iota_1\cos\iota_2
\]
therefore
\begin{align*}
 v_1^2
&=\frac{a^2+c^2}{2}-\frac{a^2-c^2}{2}\cos(\iota_1+\iota_2)\\
&=a^2\left(\sin\frac{\iota_1+\iota_2}{2}\right)^2
+c^2\left(\cos\frac{\iota_1+\iota_2}{2}\right)^2
\end{align*}
\begin{align*}
 v_2^2
&=\frac{a^2+c^2}{2}-\frac{a^2-c^2}{2}\cos(\iota_1-\iota_2)\\
&=a^2\left(\sin\frac{\iota_1-\iota_2}{2}\right)^2
+c^2\left(\cos\frac{\iota_1-\iota_2}{2}\right)^2.
\end{align*}
Thus for uniaxal crystals where $\iota_1+\iota_2=180^\circ$
\[
 v_1^2=a^2
\]
\[
 v_2^2=a^2(\cos\iota)^2+c^2(\sin\iota)^2.
\]

\textsc{Cor.} Hence we may reduce the discovery of the two fronts into which a plane front is refracted on entering a crystal to the following trigonometrical problem.

\FigLine{\Fig{9}{Fig. 1.}}

Let a sphere be described about any point in the line in which the air front intersects the plane of incidence. Let the great circle $PI$ denote the latter plane, $IF$ the former, $OA,OC$ also great circles, the planes of single velocity. Suppose $IGH$ to be one of the refracted fronts intersecting $OA,OC$ in $G$ and $H$, then
\[
 \frac{(a^2+c^2)-(a^2-c^2)\cos(G+H)}{2(\operatorname{vel.\ in\ air})^2}
=\frac{(\sin PIF)^2}{(\sin PIGH)^2}.
\]
The double sign will give rise to two positions of the refracted front $IGH$.

The propositions which follow are perhaps more curious than immediately useful.

\Cen{\NFolio{S}{10}\textsc{Proposition 10.}}

\emph{To determine the portion of a line of vibration\Sic{3} in terms of the two velocities of its corresponding front.}

We have here to determine the quantities $\dfrac{y_1}{x_1},\dfrac{z_1}{x_1}$ (of Prop.~1) in terms of $v_1,v_2$, or on putting $x_1^2+y_1^2+z_1^2=1$, $x_1,y_1,z_1$ are to be found in terms of $v_1,v_2$.

By Prop.~3
\[
 x_1:y_1:z_1::\frac{l}{a^2-v_1^2}:\frac{m}{b^2-v_1^2}:\frac{n}{c^2-v_1^2}
\]
and by Prop.~5
\begin{align*}
 l^2:m^2:n^2&::(b^2-c^2)(a^2-v_1^2)(a^2-v_2^2)\\
&\quad:(c^2-a^2)(b^2-v_1^2)(b^2-v_2^2)\\
&\quad:(a^2-b^2)(c^2-v_1^2)(c^2-v_2^2);
\end{align*}
therefore
\begin{multline*}
 x_1^2:y_1^2:z_1^2\\
::(b^2-c^2)\frac{a^2-v_2^2}{a^2-v_1^2}:
(c^2-a^2)\frac{b^2-v_2^2}{b^2-v_1^2}:
(a^2-b^2)\frac{c^2-v_2^2}{c^2-v_1^2}.
\end{multline*}

Let $\alpha,\beta,\gamma$ be the angles made by the given line of vibration with the elastic axes, then
\begin{align*}
(\cos\alpha)^2&=\frac{x_1^2}{x_1^2+y_1^2+z_1^2}\\
&=(b^2-c^2)(a^2-v_2^2)(b^2-v_1^2)(c^2-v_1^2)
\end{align*}
divided by
\begin{multline*}
(b^2-c^2)(a^2-v_2^2)(b^2-v_1^2)(c^2-v_1^2)
+(c^2-a^2)(b^2-v_2^2)(c^2-v_1^2)(a^2-v_1^2)\\
+(a^2-b^2)(c^2-v_2^2)(a^2-v_1^2)(b^2-v_1^2)
\end{multline*}
and therefore
\[
=\frac{(b^2-c^2)(a^2-v_2^2)(b^2-v_1^2)(c^2-v_1^2)}{(v_1^2-v_2^2)(a^2-b^2)(b^2-c^2)(c^2-a^2)}
\]
(where it is to be observed that the reduction of the denominator is simply the effect of a vast heap of terms disappearing under the influence of contact with the magic circuit $(a^2-b^2),(b^2-c^2),(c^2-a^2)$, a simpler instance of which was seen in Proposition 5).

In fact the coefficient of $v^4\cdot v^2$\Sic{4}
\[
 =(b^2-c^2)+(c^2-a^2)+(a^2-b^2)
\]
\[
=0
\]
\NFolio{S}{11}that of $v_1^2\cdot v_2^2$
\begin{align*}
&=(c^2+b^2)\cdot(c^2-b^2)\\
&\quad+(a^2+c^2)\cdot(a^2-c^2)\\
&\quad+(b^2+a^2)\cdot(b^2-a^2)\\
&=(c^4-b^4)+(a^4-c^4)+(b^4-a^4)\\
&=0.
\end{align*}

The term in which neither $v_1$ nor $v_2$ enters
\[
=a^2b^2c^2\{(b^2-c^2)+(c^2-a^2)+(a^2-b^2)\}
\]
\[
=0.
\]

The coefficient of
\[
 -v_1^2=a^2\cdot(b^4-c^4)+b^2\cdot(c^4-a^4)+c^2\cdot(a^4-b^4)
\]
and that of
\[
 v_2^2=b^2c^2\cdot(c^2-b^2)+c^2a^2\cdot(a^2-c^2)+a^2b^2\cdot(b^2-a^2)
\]
each of which
\[
=(a^2-b^2)\cdot(b^2-c^2)\cdot(c^2-a^2).
\]

Hence
\[
 (\cos\alpha)^2=\frac{v_1^2-b^2}{v_1^2-v_2^2}\cdot
\frac{(a^2-v_2^2)(c^2-v_1^2)}{(a^2-b^2)(a^2-c^2)},
\]
in like manner $(\cos\beta)^2=\&c.$
and
\[
 (\cos\gamma)^2=\frac{v_1^2-b^2}{v_1^2-v_2^2}\cdot
\frac{(c^2-v_2^2)(a^2-v_1^2)}{(c^2-b^2)(c^2-a^2)}.
\]

\Cen{\textsc{Proposition 11.}}

\emph{$\varepsilon_1,\varepsilon_2$ being the angles between any line of vibration and the optic axes, required the velocity due to that line in terms of $\varepsilon_1,\varepsilon_2$.}

By analytical geometry,
\[
 \cos\varepsilon_1=\cos\alpha\cdot\cos\phi_1+\cos\gamma\cdot\cos\psi_1\Sic{5}
\]
\[
 \cos\varepsilon_2=\cos\alpha\cdot\cos\phi_1-\cos\gamma\cdot\cos\psi_1
\]
therefore
\begin{align*}
\cos\varepsilon_1\cdot\cos\varepsilon_2
&=(\cos\alpha)^2(\cos\phi_1)^2-(\cos\gamma)^2(\cos\psi_1)^2\\
&=\frac{v_1^2-b^2}{v_1^2-v_2^2}\cdot
\left\{\frac{(a^2-v_2^2)\cdot(c^2-v_1^2)-(c^2-v_2^2)\cdot(a^2-v_1^2)}{(a^2-c^2)^2}\right\}\\
&=\frac{v_1^2-b^2}{v_1^2-v_2^2}\cdot
\frac{(a^2-c^2)(v_2^2-v_1^2)}{(a^2-c^2)^2}\\
&=\frac{b^2-v_1^2}{a^2-c^2}.
\end{align*}

Hence
\[
 v_1^2=b^2-(a^2-c^2)\cos\varepsilon_1\cos\varepsilon_2,
\]
and in like manner, for the \emph{conjugate} line of vibration
\[
 v_2^2=b^2-(a^2-c^2)\cos\varepsilon_1'\cos\varepsilon_2'.
\]

\Cen{\NFolio{S}{12}\textsc{Proposition 12.}}

\emph{To find $\varepsilon_1,\varepsilon_2$ in terms of $\iota_1,\iota_2$.}

\begin{align*}
(\cos\varepsilon_1)^2+(\cos\varepsilon_2)^2
&=2(\cos\alpha)^2\cdot(\cos\phi_1)^2+2(\cos\gamma)^2\cdot(\cos\psi_1)^2\\
&=2\frac{v_1^2-b^2}{v_1^2-v_2^2}\left\{
\frac{(a^2-v_2^2)\cdot(c^2-v_1^2)+(c^2-v_2^2)\cdot(a^2-v_1^2)}{(a^2-c^2)^2}\right\}
\end{align*}
but by Prop.~9
\[
 v_1^2=a^2\left(\sin\frac{\iota_1+\iota_2}{2}\right)^2+c^2\left(\cos\frac{\iota_1+\iota_2}{2}\right)^2
\]
\[
 v_2^2=a^2\left(\sin\frac{\iota_1-\iota_2}{2}\right)^2+c^2\left(\cos\frac{\iota_1-\iota_2}{2}\right)^2
\]
therefore
\begin{align*}
(\cos\varepsilon_1)^2+(\cos\varepsilon_2)^2
&=\frac{b^2-v_1^2}{(a^2-c^2)\sin\iota_1\cdot\sin\iota_2}\quad \text{multiplied by}\\
&\quad \frac{2(a^2-c^2)^2\left[\left(\cos\frac{\iota_1+\iota_2}{2}\right)^2\left(\sin\frac{\iota_1-\iota_2}{2}\right)^2
+\left(\cos\frac{\iota_1-\iota_2}{2}\right)^2\left(\sin\frac{\iota_1+\iota_2}{2}\right)^2\right]}{(a^2-c^2)^2}\\
&=\frac{b^2-v_1^2}{(a^2-c^2)\sin\iota_1\cdot\sin\iota_2}\{(\sin\iota_1)^2+(\sin\iota_2)^2\}
\end{align*}
and we have seen that
\[
 \cos\varepsilon_1\cos\varepsilon_2=\frac{b^2-v_1^2}{a^2-c^2}
\]
therefore
\[
 \cos\varepsilon_1+\cos\varepsilon_2
=\sqrt{\left(\frac{b^2-v_1^2}{a^2-c^2}\right)}\cdot\frac{\sin\iota_1+\sin\iota_2}{\sqrt{(\sin\iota_1\cdot\sin\iota_2)}}
\]
\[
 \cos\varepsilon_1-\cos\varepsilon_2
=\sqrt{\left(\frac{b^2-v_1^2}{a^2-c^2}\right)}\cdot\frac{\sin\iota_1-\sin\iota_2}{\sqrt{(\sin\iota_1\cdot\sin\iota_2)}}
\]
therefore
\[
 \cos\varepsilon_1=\sqrt{\left\{\frac{b^2-v_1^2}{a^2-c^2}\cdot\frac{\sin\iota_1}{\sin\iota_2}\right\}}
\]
\[
 \cos\varepsilon_2=\sqrt{\left\{\frac{b^2-v_1^2}{a^2-c^2}\cdot\frac{\sin\iota_2}{\sin\iota_1}\right\}}
\]
and in like manner
\[
 \cos\varepsilon_1'=\sqrt{\left\{\frac{b^2-v_2^2}{a^2-c^2}\cdot\frac{\sin\iota_1}{\sin\iota_2}\right\}}
\]
\[
 \cos\varepsilon_2'=\sqrt{\left\{\frac{b^2-v_2^2}{a^2-c^2}\cdot\frac{\sin\iota_2}{\sin\iota_1}\right\}}
\]
where $v_1,v_2$ for the sake of neatness are left \emph{unexpressed} in terms of $\iota_1,\iota_2$.

\NFolio{S}{13}This is the simplest form by which the position of the lines of vibration can be denoted.

\textsc{Cor.} From the last proposition it appears that
\[
 \frac{\cos\varepsilon_1}{\cos\varepsilon_2}=\frac{\sin\iota_1}{\sin\iota_2}.
\]

Hence we may construct geometrically for the two planes of polarization.

\FigLine{\Fig{13}{Fig. 2.}}

Let $I,K$ be the projections of the two optic axes on a sphere, $E$ the projection of the normal to the front, $P$ the projection of one line of vibration; then
\[
 \frac{\cos PK}{\cos PI}=\frac{\sin KE}{\sin IE}.
\]

Draw $FEG$ the circle of which $P$ is the pole, meeting $PK,PI$ produced in $G$ and $F$.

Then
\[
 \cos PK=\sin KG,
\]
and
\[
 \cos PI=\sin IF,
\]
therefore
\[
 \frac{\sin KG}{\sin FI}=\frac{\sin KE}{\sin IE}
\]
therefore
\[
 \frac{\sin KG}{\sin KE}=\frac{\sin IF}{\sin IE}
\]
therefore
\[
 \sin KEG=\sin IEF
\]
therefore $KEG=IEF$ or $180^\circ-IEF$. But $PEF=PEG$, therefore $EP$ bisects either the angle $IEK$ or the supplement to it.

These two positions of $EP$ give the two planes of polarization. The construction is the same as that given in Mr Airy's tracts, and originally proposed, I believe, by Mr MacCullagh.

\Cen{\NFolio{S}{14}{\large\scshape Addendum.}}

If in the equation of Prop.~6, viz.
\[
 \frac{(\cos\omega)^2}{a^2-v^2}+\frac{(\cos\phi)^2}{b^2-v^2}+\frac{(\cos\psi)^2}{c^2-v^2}=0
\]
we change $a,b,c,v$ into $\dfrac1a,\dfrac1b,\dfrac1c,\dfrac1v$, and consider $v$ to be the length of a line drawn perpendicular to the plane
\[
 \cos\omega\cdot x+\cos\phi\cdot y+\cos\psi\cdot z=0,
\]
the equation to the extremity thereof must be
\[
 \frac{a^2r^2(\cos\omega)^2}{a^2-r^2}
 +\frac{b^2r^2(\cos\phi)^2}{b^2-r^2}
 +\frac{c^2r^2(\cos\psi)^2}{c^2-r^2}\Sic{6}
\]
where $\omega,\phi,\psi$ denote the angles between the radius vector $r$, and the axes of $x,y,z$, so that the equation may be written
\[
 \frac{a^2x^2}{a^2-r^2}+\frac{b^2y^2}{b^2-r^2}+\frac{c^2z^2}{c^2-r^2}=0,
\]
which is that of the wave surface.

But we have seen that
\[
 v^2=c^2\left\{\cos\left(\frac{\iota_1\pm\iota_2}{2}\right)\right\}^2
    +a^2\left\{\sin\left(\frac{\iota_1\pm\iota_2}{2}\right)\right\}^2,
\]
therefore the equation to the wave surface may be written
\[
 \frac1{r^2}=\frac{\left(\cos\frac{\iota_1\pm\iota_2}{2}\right)^2}{c^2}
 +\frac{\left(\sin\frac{\iota_1\pm\iota_2}{2}\right)^2}{a^2},
\]
where $\iota_1,\iota_2$ denote the angles between the radius vector $v$\Sic{7} and the two lines which would be the optic axes if $a,b,c$ were changed into $\dfrac1a,\dfrac1b,\dfrac1c$ so that if $e$ be the inclination of either to the mean axis of elasticity
\[
 \cos e=\sqrt{\left(\frac{\frac1{a^2}-\frac1{b^2}}{\frac1{a^2}-\frac1{c^2}}\right)}
       =\frac cb\sqrt{\left(\frac{a^2-b^2}{a^2-c^2}\right)}
\]
\[
 \sin e=\sqrt{\left(\frac{\frac1{b^2}-\frac1{c^2}}{\frac1{a^2}-\frac1{c^2}}\right)}
       =\frac ab\sqrt{\left(\frac{b^2-c^2}{a^2-c^2}\right)}.
\]
These lines I shall call by way of distinction the prime radii\footnote{Upon the authority of Professor Airy I have appropriated the term optic axes to the lines normal to the fronts of single velocity.}.

\NFolio{S}{15}\textsc{Cor.}~1. If $r_1,r_2$ be the two values of $r$ corresponding to the same values of $\iota_1,\iota_2$ we have
\begin{align*}
 \frac1{r_1^2}-\frac1{r_2^2}
 &={1\over c^2}\left\{\left(\cos{\iota_1-\iota_2\over2}\right)^2-\left(\cos{\iota_1+\iota_2\over2}\right)^2\right\}\\
 &\quad +{1\over a^2}\left\{\left(\sin{\iota_1-\iota_2\over2}\right)^2-\left(\sin{\iota_1+\iota_2\over2}\right)^2\right\}\\
 &=\left({1\over c^2}-{1\over a^2}\right)\sin\iota_1\cdot\sin\iota_2,
\end{align*}
which proves the celebrated problem of \emph{two rays} having a common direction in a crystal.

\textsc{Cor.}~2. The intersection of any concentric sphere with the wave surface is found by making $r$ constant. Hence $\iota_1\pm\iota_2$ becomes constant, and therefore $r\iota_1\pm r\iota_2=\mathrm{constant}$. Hence the curve of intersection is the locus of points, the sum or difference of whose distances from two poles when measured by the arcs of great circles is constant; the poles being the points in which the prime radii pierce the sphere.

In three cases these spherico-ellipses or spherico-hyperbolas become great circles:

(1) When $\iota_1\pm\iota_2=$ the angle between the two poles, in which case the curve of intersection is the great circle which comprises the two poles.

(2) When $\iota_1-\iota_2=0$, when the locus is a great circle perpendicular to the former and bisecting the angle between the optic axes.

(3) When $\iota_1+\iota_2=180^\circ$, when the locus is a great circle perpendicular to the two above, and bisecting the supplemental angle between the two axes.

Various other properties may be with the greatest simplicity deduced from the radio-angular equation. The hurry of the press leaves me time only to subjoin the following

\Cen{{\scshape Proposition.}}

\emph{To find the inclination of the radius vector to the tangent plane, in terms of the angles which the radius vector makes with the prime radii.}

Let $O$ be the centre of the wave surface, $OA,OB$ the two prime radii, $OP$ any radius vector. Let $OP=v$\Sic{8}, $POA=\iota_1$, $POB=\iota_2$, and let the inclination of the planes $POA,POB=\mu$; then
\[
 {1\over r^2}=\frac{\left(\sin{\iota_1+\iota_2\over2}\right)^2}{a^2}
 +\frac{\left(\cos{\iota_1+\iota_2\over2}\right)^2}{c^2},
\]
(taking only the positive sign for the sake of brevity).

\NFolio{S}{16}Let $OQ,OR$ be the two adjacent radii vectores, so assumed that
\[
 QOA=POA,
 \qquad QOB=POB+\delta\iota_2,
\]
\[
 ROB=POB,
 \qquad ROA=POA+\delta\iota_1,
\]
and let $p,q,r,a,b$ be the projections of $P,Q,R,A,B$ on a sphere of which $O$ is the centre, then it is clear that
\[
 qpa=90^\circ,
 \qquad rpb=90^\circ,
\]
draw $qm$ perpendicular to $pb$, then $pm=\delta\iota_2$, and therefore
\[
 pq={pm\over\sin pqm}={pm\over\sin apb}={\delta\iota_2\over\sin\mu}.
\]

In like manner
\[
 pr={\delta\iota_1\over\sin\mu}.
\]

\FigLine{\Fig{16a}{Fig. 3.}}

Now the angle $QPO$
\[
 =\tan^{-1}\cdot{r\cdot POQ\over OQ-OP}
 =\tan^{-1}\cdot{r\cdot pq\over {dr\over d\iota_2}\cdot\delta\iota_2};
\]
also
\begin{align*}
 {d\cdot{1\over r^2}\over d\iota_2}
 &= d\iota_2\Sic{9}\left\{\left({1\over c^2}-{1\over a^2}\right)
       \left(\cos{\iota_1+\iota_2\over2}\right)^2\right\}\\
 &=-\left({1\over c^2}-{1\over a^2}\right)
       \left(\sin{\iota_1+\iota_2\over2}\right)
       \left(\cos{\iota_1+\iota_2\over2}\right);
\end{align*}
therefore
\[
 {dr\over r\,d\iota_2}={1\over4}r^2\left({1\over c^2}-{1\over a^2}\right)\sin(\iota_1+\iota_2),
\]
therefore
\[
 \cot QPO={r^2\over4}\left({1\over c^2}-{1\over a^2}\right)\sin(\iota_1+\iota_2)\sin\mu.
\]

In like manner
\[
 \cot RPO={r^2\over4}\left({1\over c^2}-{1\over a^2}\right)\sin(\iota_1+\iota_2)\sin\mu,
\]
therefore
\[
 QPO=RPO.
\]

Also it is clear that $rpq=apb=\mu$. And to find the inclination of $OP$ to $RPQ$, we have only to describe a sphere of which $P$ is the centre, and intersecting $PQ,PR,PO$ in $Q',R',O'$.

Then $R'O'Q'=\mu$, and
\[
 O'Q'=O'R'=\cot^{-1}\left\{ {r^2\over4}\left({1\over c^2}-{1\over a^2}\right)
 \sin(\iota_1+\iota_2)\sin\mu\right\}.
\]

\FigLine{\Fig{16b}{Fig. 4.}}

\NFolio{S}{17}Draw $O'N$ perpendicular to $R'Q'$, then $O'N$ measures the inclination of the radius vector to the tangent plane\footnote{$O'$ is the projection of the ray and $R'O'$ of the tangent plane. Therefore $O'N$ being perpendicular to $R'Q'$ represents their inclination.}.

And
\[
 Q'O'N={\mu\over2},
\]
therefore
\[
 \cos{\mu\over2}=\tan O'N\cdot \cot O'Q',
\]
therefore
\[
 \cot O'N={\cot O'Q'\over \cos{\mu\over2}},
\]
and therefore
\[
 \cot O'N={1\over2}r^2\cdot\left({1\over a^2}-{1\over c^2}\right)
 \sin{\mu\over2}\cdot \sin(\iota_1+\iota_2)\Sic{10}.
\]
Let $AOB$ the angle between the optic axes $=2e$, then by mere trigonometry
\[
 \sin{\mu\over2}=\sqrt{\frac{
 \sin\left(e+{\iota_1-\iota_2\over2}\right)
 \sin\left(e-{\iota_1-\iota_2\over2}\right)}
 {\sin\iota_1\cdot\sin\iota_2}},
\]
therefore the tangent of the inclination between the radius vector and the normal
\[
={1\over2}r^2\cdot\left({1\over a^2}-{1\over c^2}\right)\sin(\iota_1+\iota_2)\cdot
 \sqrt{\frac{
 \sin\left(e+{\iota_1-\iota_2\over2}\right)
 \sin\left(e-{\iota_1-\iota_2\over2}\right)}
 {\sin\iota_1\cdot\sin\iota_2}}.
\]

In like manner the tangent of the inclination between the same radius vector and the normal at the other point of the wave-surface pierced by it
\[
 ={1\over2}(r_1)^2\left({1\over a^2}-{1\over c^2}\right)\sin(\iota_1-\iota_2)\cdot
 \sqrt{\frac{
 \sin\left(e+{\iota_1+\iota_2\over2}\right)
 \sin\left(e-{\iota_1+\iota_2\over2}\right)}
 {\sin\iota_1\cdot\sin\iota_2}}.
\]

We may, in the same way, find the inclination of the tangent plane to either of the prime radii, and to the plane which contains them both, in terms of $\iota_1$ and $\iota_2$; the former by a remarkably elegant construction; but the final expressions do not present themselves under the same simple aspect.

If we call $\phi$ the angle between the ray and the front, we may still further reduce by substituting for $r^2$ its values in terms of $\iota_1,\iota_2$ and we shall obtain
\[
 \cot\phi=\frac{2(c^2-a^2)}{c^2\tan{\iota_1\mp\iota_2\over2}+a^2\cot{\iota_1\mp\iota_2\over2}}
\]
\[
 \times \sqrt{\left\{\sin\left(e+{\iota_1\pm\iota_2\over2}\right)
 \sin\left(e-{\iota_1\pm\iota_2\over2}\right)\cdot\cosec\iota_1\cdot\cosec\iota_2\right\}}.
\]
\NFolio{S}{18}And if $\pi_1,\pi_2$ be the inclinations of the normal to the two prime radii, it may be shown that
\[
 \cos\pi_1=\cos\phi\sin\iota_1\mp\sin\phi\cos\iota_1\sin{\mu\over2},
\]
\[
 \cos\pi_2=\cos\phi\sin\iota_2\pm\sin\phi\cos\iota_2\sin{\mu\over2}.
\]

\textsc{Cor.}~1. For uniaxal crystals $\dfrac{\mu}{2}=90^\circ$ and $\iota_1+\iota_2=180^\circ$, so that the tangent of the inclination of normal to radius vector
\[
 ={1\over2}r^2\cdot\left({1\over a^2}-{1\over c^2}\right)\sin 2\iota
 \quad\hbox{for one point,}
\]
and
\[
 =0\quad\hbox{for the other.}
\]

\textsc{Cor.}~2. For every point in the circular section which passes through the poles $\sin\dfrac{\mu}{2}=0$, and for the other two circular sections $\iota_1\pm\iota_2=0$ or $180^\circ$.

Therefore every point in the three circular sections is an apse.

\textsc{Cor.}~3. When $a$ nearly $=c$, $\dfrac1{a^2}-\dfrac1{c^2}$ is very small; and therefore the normal and radius vector very nearly coincide.

\textsc{Cor.}~4. Referring to fig.~4 we see that $O'N$ bisects the angle $R'O'Q'$. Now $R'O,Q'O$ are respectively perpendicular to the planes passing through $O'$ and the optic axes; and therefore the meridian plane as we may term it, that is, the plane containing both the ray and the normal, always bisects the angle formed by the two planes drawn through the ray and the two optic axes.

\textsc{Cor.}~5. When
\[
 \iota_1\hbox{ or }\iota_2=0,
\]
\[
 \iota_2\hbox{ or }\iota_1=e.
\]

And therefore $\phi$ assumes the form $\dfrac00$, which indicates that the extremities of the four prime radii are singular points.

In concluding for the present it behoves me to state that one step has been omitted in the foregoing paper, viz. the actual performance of the eliminations which lead to the rectilinear equation to the wave-surface. But Mr Archibald Smith's elegant and brief Memoir in the \emph{Cambridge Philosophical Transactions} of last year leaves nothing to be desired further on that head.

\NFolio{S}{19}That I have not exhibited it in its proper place (Prop.~6) arises only from my respect to the principle of literary propriety. With this important blank supplied the Analytical Theory may be pronounced to be complete.

For all errors and imperfections in what precedes my excuse must be press of time and a total want of the materials to be derived from consulting works of reference.

\bigskip\hrule\bigskip

Since writing the above I have had an opportunity of reading the paper of our living Laplace inserted as part of the Third Supplement to his System of Rays in the \emph{Transactions} of the Royal Irish Academy, in which the principal foregoing results are obtained by aid of a more refined and transcendental analysis.

The nature of the four singular points is there discussed and the existence of four circles of plane contact demonstrated.

The former may be very easily shown thus: when $\iota_1$ is very small $\iota_2=2e-\iota_1\cos\psi$ very nearly, $\psi$ denoting the inclination of the plane in which $e$ is reckoned to the plane in which $\iota_1$ is reckoned.

Hence
\begin{align*}
 \left({1\over r}\right)^2
 &= {1\over2}\left({1\over a^2}+{1\over c^2}\right)
 -{1\over2}\left({1\over a^2}-{1\over c^2}\right)
 \cos\{2e-\iota_1(\cos\psi\pm1)\}\\
 &= {1\over2}\left({1\over a^2}+{1\over c^2}\right)
 -{1\over2}\left({1\over a^2}-{1\over c^2}\right)\cos 2e
 -{1\over2}\left({1\over a^2}-{1\over c^2}\right)\sin 2e(\cos\psi\pm1)\iota_1\\
 &= {1\over b^2}-{1\over b^2ac}\sqrt{\{(a^2-b^2)(b^2-c^2)\}}\,(\cos\psi\pm1)\iota_1,
\end{align*}
therefore
\[
 r=b\left\{1+{1\over2}(\cos\psi\pm1)\left(1-{b^2\over a^2}\right)^{1/2}
 \left({b^2\over c^2}-1\right)^{1/2}\iota_1\right\}.
\]
Take $\psi$ constant and let the abscissæ and ordinates be reckoned respectively along and perpendicular to the prime ray.

Then
\[
 \iota_1={y\over x}\quad\hbox{nearly, and}\quad r=\sqrt{(y^2+x^2)}=x,
\]
or, if we change the origin to the other extremity of the prime ray,
\[
 \iota_1={y\over b},\quad r=b-x,
\]
so that the equation becomes
\[
 -{x\over y}={1\over2}(\cos\psi\pm1)\sqrt{\left\{\left(1-{b^2\over a^2}\right)\left({b^2\over c^2}-1\right)\right\}}.
\]
\NFolio{S}{20}Hence at each singular point the surface is touched by a cone, the equation to the generating line of which is given by the above, the extreme angle between it and the prime ray being
\[
 \cot^{-1}\left[\sqrt{\left\{\left(1-{b^2\over a^2}\right)\left({b^2\over c^2}-1\right)\right\}}\right].
\]

When $b=a$, $\psi$ always $={\pi\over2}$ and the cone returns into a plane.

Again, let us suppose that the position of any perpendicular from the centre is given, and that of the corresponding radius vector required.

Let $OA,OB$\footnote{$OA,OB$ are not expressed in the figure.} denote what we have termed the optic axes, but which it will be more agreeable to analogy to term the prime perpendiculars from centre, and let $OP$ be the given normal. Take $OQ,OR$ contiguous perpendiculars from centre in planes $POQ,ROP$, perpendicular to $POA,POB$ respectively, then the inclination of the two former will be the same as that of the two latter, and may be termed $\mu$.

Let $\iota_1,\iota_2$ now denote the angles $POA,POB$ respectively, then
\[
 QOA=\iota_1,\qquad QOB=\iota_2+\delta\iota_2,
\]
\[
 ROA=\iota_1+\delta\iota_1,
\qquad ROB=\iota_2.
\]

The ray will be found by joining $O$ with the intersection of three planes drawn at $P,Q,R$, perpendicular to $OP,OQ,OR$, respectively.

Now from Prop.~9 it appears that
\[
 OP=\sqrt{\left\{a^2\left(\sin{\iota_1+\iota_2\over2}\right)^2
 +c^2\left(\cos{\iota_1+\iota_2\over2}\right)^2\right\}},
\]
using only one sign for the sake of simplicity, which we may do by throwing the ambiguity upon the \emph{way} in which $\iota_1$ or $\iota_2$ is measured, also
\[
 OQ=OP+{d\cdot OP\over d\iota_2}\delta\iota_2,
\]
\[
 OR=OP+{d\cdot OP\over d\iota_1}\delta\iota_1.
\]

\FigLine{\Fig{20}{Fig. 5.}}

Let $\delta\iota_1=\delta\iota_2$, then it is clear that $OQ=OR$, and the intersection of the two planes perpendicular to $OQ,OR$ is therefore a line perpendicular to the plane $QOR$, and to the line which bisects the angle $QOR$.

In fact if we draw $QT,RT$ perpendicular to $OQ,OR$ respectively in the plane $QOR$, the intersection in question passes through $T$ and is perpendicular to $OT$; also
\[
 OT=OQ\cdot \sec\left({1\over2}ROQ\right)=OQ
\]
to the first order of smallness.

\NFolio{S}{21}Now it is easy to see (just as on p.~16) that
\[
 ROP={\delta\iota_1\over\sin\mu},
\]
and also
\[
 QOP={\delta\iota_2\over\sin\mu},
\]
therefore $ROP=QOP$ and therefore $POT$ is perpendicular to $QOR$.

Hence the problem is reduced to finding $L$ the intersection of two lines $TL,PL$ drawn in the \emph{same} plane $POT$.

Now because $OTL,OPL$ are each right angles, a circle may be made to pass through $L,T,P,O$.

Hence the angle
\[
 PLO=PTO=\tan^{-1}{OP\times POT\over OT-OP}
\]
\[
 =\tan^{-1}{OP\times POR\cdot\cos {1\over2}\mu\over {d\cdot OP\over d\iota_2}\delta\iota_2}
 =\tan^{-1}{OP\times {\delta\iota_2\over\sin\mu}\cos {1\over2}\mu\over {d\cdot OP\over d\iota_2}\delta\iota_2},
\]
and
\[
 OL=OP\cdot \sec POL.
\]

Also the position of the plane $POL$ is known, and therefore the radius is completely determined in magnitude and position.

It may be worth while also to remark that the above constructions enable us to form a series of equations between the magnitude of the radius and its inclinations to the two prime perpendiculars.

In fact, if we call $\pi_1,\pi_2$ the two inclinations in question
\[
 \cos\pi_1=\cos POL\cos\iota_1\pm\sin POL\sin\iota_1\cdot\sin{\mu\over2},
\]
\[
 \cos\pi_2=\cos POL\cos\iota_2\mp\sin POL\sin\iota_2\cdot\sin{\mu\over2},
\]
and of course if we call the angle between the two prime normals $2E$
\[
 \sin{\mu\over2}=\sqrt{\frac{
 \sin\left(E+{\iota_1+\iota_2\over2}\right)
 \sin\left(E-{\iota_1+\iota_2\over2}\right)}
 {\sin\iota_1\sin\iota_2}}.
\]

\textsc{Cor.}~1. When $\iota_1$ or $\iota_2=0$, $\tan POL$ assumes the form $\dfrac00$ which may be interpreted analogously to the method used in the reverse problem, but may be more elegantly illustrated by

\textsc{Cor.}~2. Which is that the meridian plane $POT$ (that is, the plane in which both normal and radius lie) bisects the angle formed by $ROP,QOP$, and therefore
\NFolio{S}{22}that formed by the planes drawn through the normal and the two prime normals to which these two are perpendicular.

Now we have found (Cor.~4, page 18), that it also bisects the angle formed by the two planes passing through the radius and the two prime radii. Hence when the ray is given, we may find by the easiest geometry the normal and the tangent plane, and \emph{vice versâ}.

Thus suppose $(N,N')(R,R')$ to be the projections of the prime perpendiculars and prime radii on a sphere concentric with the wave surface.

Let $n$ be the projection of any given perpendicular on the same sphere; join $nN,nN'$; bisect $NnN'$ by $nM$, which will be the meridian plane.

Draw from $R',R'TV$ perpendicular to $nM$ and make $R'T=TV$. Produce $RV$ to meet $Mn$ in $r$, then $RrM=R'rM$, and therefore $r$ is the projection of the radius. Just in the same way when $r$ is given we may find $n$.

\FigLine{\Fig{22a}{Fig. 6.}}

\FigLine{\Fig{22b}{Fig. 7.}}

Now suppose $n$ to come to $N$, then the position of the meridian plane $nM$ becomes indeterminate, and $r$ from a point becomes a locus, subject to the condition that $R'rN=RrN$. From $r$ draw $rD$ perpendicular to $rN$.

Then it is clear that because $rN$ bisects $RrR'$
\[
 {\sin RD\over\sin R'D}={\sin Rr\over\sin R'r}={\sin RN\over\sin R'N},
\]
and therefore $D$ is a fixed point and $ND$ a fixed length, and
\[
 \cos rND=\tan rN\cdot \cot ND;
\]
therefore the projection of the locus of $r$ upon a plane drawn at $N$ perpendicular to the line joining $N$ with the centre $O$ is given by the equation
\[
 \rho=ON\cdot\cot ND\cdot\cos\theta,
\]
$N$ being the origin and the projection of $ND$ the prime radius; which is the equation to a circle passing through $N$, and whose diameter $=ON\cot ND$.

Hence at the extremity of each prime perpendicular the tangent plane meets the surface in a circle passing through that extremity and whose radius $={1\over2}b\cot a$, $a$ being to be found from the equation
\[
 {\sin(2E+a)\over\sin a}={\sin(E+e)\over\sin(E-e)},
\]
that is
\[
 \tan(E+a)=(\tan E)^2\cot e.
\]

\NFolio{S}{23}Just in the same way it may be shown that the trace of the perpendiculars to the tangent planes of the surface at the point where it is pierced by any prime radius upon a plane perpendicular to that radius at its extremity, is also a circle passing through it, and curved in an opposite direction from the circle of plane contact nearest to it.

Hence the enveloping cone at these points may be described as being perpendicular to the circular cone, formed by drawing lines from the centre to the above described circle; that is every generating line of the one will be perpendicular to the generating line which it meets of the other.

More generally it easily appears from fig.~6 that if a series of great circles (representing meridian planes) be taken intersecting the great circle $NRR'N'$ in a fixed point, a plane perpendicular to the radius passing through that point, will intersect the cone of rays as well as the cone of perpendiculars corresponding to those meridian planes, in two \emph{circles}. So that there exist an indefinite number of \emph{circular} cones of rays corresponding to \emph{circular} cones of perpendiculars touching each other in a line lying in the plane containing the extreme axes, and having their circular sections perpendicular to that line.

The cusps are explained by the cone of \emph{rays} degenerating into a right line, and the circles of plane contact by the cone of perpendiculars so degenerating.

Furthermore I observe in conclusion that when a ray is given it follows from the general geometrical construction above that there will be two meridian planes according as we take $R$ with $R'$, or with a point $180^\circ$ from $R'$, and consequently these two planes will be perpendicular to each other.

And similarly when a \emph{normal} is given there will be two meridian planes perpendicular to each other.

Thus the planes passing through any radius and the two normals at the points where it pierces the wave surface, are \emph{perpendicular} to each other, as are also the two planes passing through any normal and \emph{its} two corresponding radii.

Moreover a glance at fig.~2 will show that the two lines of vibration corresponding to any front lie respectively in the two meridian planes passing through the perpendicular to that front or, in other words, the intersection of a plane drawn through either ray belonging to a front perpendicular thereunto is \emph{always} a line of vibration in that front.

This has been noticed, I think, by Sir William Hamilton for the particular case of the singular points.

As two fronts belong to every ray, so two rays pertain to every front. And from what has been said above it appears that the two lines of vibration in any front are the projections of its two rays upon its own plane.

\Cen{\NFolio{S}{24}{\scshape Note 1.}}

In the paper above, it is shown that the meridian plane, that is, the plane containing the ray and normal, always passes through a line of vibration in the corresponding point. Now the line of force called into action by a displacement in the line of vibration clearly lies in this very plane; for the resolved part of it lies in the line of vibration itself.

Harmony and analogy concur in suggesting that as two of these four lines are perpendicular to each other, so are also the other two, or in other words, that the ray is always perpendicular to the direction of unresolved force.

The following investigation verifies this conjecture.

Let $x,y,z$ be the coordinates of a point taken at distance unity from the origin and in any line of vibration; then the cosines of the angles made by the line of force with the axes are as $a^2x:b^2y:c^2z$ respectively.

Let $a$ be the inclination between the line of vibration and the line of force\Sic{11}, then
\[
 \cos\omega=\frac{a^2x\cdot x+b^2y\cdot y+c^2z\cdot z}
 {\sqrt{\{(a^4x^2+b^4y^2+c^4z^2)(x^2+y^2+z^2)\}}}
 =\frac{a^2x^2+b^2y^2+c^2z^2}{\sqrt{(a^4x^2+b^4y^2+c^4z^2)}}.
\]

Let
\[
 \sqrt{(a^4x^2+b^4y^2+c^4z^2)}=P,
\]
then
\[
 P^2=v^4(\sec\omega)^2.
\]

Now let $\alpha,\beta,\gamma$ be the angles of inclination between the coordinate planes and the front in which the line of vibration lies, and $\lambda$ some quantity to be determined. I have shown in Prop.~3 that if
\[
 \lambda\cos\alpha=(a^2-v^2)x,
\]
then will
\[
 \lambda\cos\beta=(b^2-v^2)y,
\]
and
\[
 \lambda\cos\gamma=(c^2-v^2)z;
\]
therefore
\[
 \lambda^2=a^4x^2+b^4y^2+c^4z^2-2v^2(a^2x^2+b^2y^2+c^2z^2)+v^4=P^2-v^4.
\]

Again,
\[
 \lambda^2\cdot\left(\frac{(\cos\alpha)^2}{(a^2-v^2)^2}
 +\frac{(\cos\beta)^2}{(b^2-v^2)^2}
 +\frac{(\cos\gamma)^2}{(c^2-v^2)^2}\right)=x^2+y^2+z^2=1;
\]
therefore
\[
 {1\over P^2-v^4}=\frac{(\cos\alpha)^2}{(a^2-v^2)^2}
 +\frac{(\cos\beta)^2}{(b^2-v^2)^2}
 +\frac{(\cos\gamma)^2}{(c^2-v^2)^2}.
\]

Now
\[
 {1\over P^2-v^4}={1\over v^4(\sec\omega)^2-v^4}={1\over v^4}(\cot\omega)^2.
\]

\NFolio{S}{25}And in Mr Smith's investigation of the form of the wave surface (already alluded to\footnote{See above, p.~18.}) by great good fortune I find ready to my hand
\[
 \frac{(\cos\alpha)^2}{(a^2-v^2)^2}
 +\frac{(\cos\beta)^2}{(b^2-v^2)^2}
 +\frac{(\cos\gamma)^2}{(c^2-v^2)^2}
 ={1\over v^2(r^2-v^2)},
\]
$r$ being the radius vector to the point whose tangent plane is parallel to the point in question.

Hence
\[
 (\cot\omega)^2={v^4\over v^2(r^2-v^2)}={v^2\over r^2-v^2}={p^2\over r^2-p^2},
\]
$p$ being the length of the perpendicular from the centre upon the tangent plane, for $p=v$.

Hence $(\cot\omega)^2=$ the square of the cotangent of the angle between radius vector and normal.

Or, in other words, the line of force is as much inclined to the line of vibration as the ray is to the normal.

Now the normal is perpendicular to the line of vibration, and all four lines lie in one plane.

Therefore the ray is perpendicular to the line of force. \textsc{q.~e.~d.}

I may be allowed to conclude this long paper with a summary of some of the most remarkable consequences which I have extricated from Fresnel's hypothesis.

(1) The two meridian planes corresponding to any given radius are perpendicular to each other\footnote{I have defined the meridian plane to be that which contains radius vector and normal belonging to the same point.}.

(2) So are the two corresponding to any given normal.

(3) Every meridian plane bisects the angle formed by two planes drawn through the radius and the two prime radii.

(4) It also bisects the angle formed by two planes drawn through the normal and the two prime normals.

(5) Each meridian plane contains one line of vibration and the corresponding line of force.

(6) The ray is perpendicular to the line of force.

All these conclusions, except the fourth, are, I believe, original.

\NFolio{S}{26}The theory of external and internal conical refraction follows immediately as a particular consequence from the third and fourth combined as already shown; the same propositions also enable us to draw a tangent plane to any point of the wave surface by mere Euclidean geometry. May not some of these conclusions serve to suggest to physical inquirers the question, Has the theory been started from the most natural point of view?

\Cen{{\scshape Note 2. \quad \emph{Investigation}\footnote{This investigation supplies the step which Mr Tovey was desirous should appear in the \emph{Magazine}.} \emph{of the Wave Surface.}}}

Since the appearance of the preceding parts, I have succeeded in completing the self-sufficiency of my method by deducing the equation to the wave surface from the expressions given in Prop.~5 for the angles between a front and the principal planes in terms of its two velocities. If these angles be $\omega,\phi,\psi$, and the two velocities $v_1,v_2$ we found
\[
 \cos\omega=\sqrt{\frac{(a^2-v_1^2)(a^2-v_2^2)}{(a^2-b^2)(a^2-c^2)}},
\]
\[
 \cos\phi=\sqrt{\frac{(b^2-v_1^2)(b^2-v_2^2)}{(b^2-a^2)(b^2-c^2)}},
\]
\[
 \cos\psi=\sqrt{\frac{(c^2-v_1^2)(c^2-v_2^2)}{(c^2-a^2)(c^2-b^2)}}.
\]

Let the tangent plane to the wave surface be written
\[
 {\cos\omega\over v_1}\cdot x+{\cos\phi\over v_1}\cdot y+{\cos\psi\over v_1}\cdot z=1,\tag{$\alpha$}\footnotemark
\]
\footnotetext{In lieu of $v_1$ we might write $v_2$ in the denominator without affecting the result.}
then
\[
 \frac{d{\cos\omega\over v_1}\footnotemark}{d\left({1\over v_1}\right)^2}x
 +\frac{d{\cos\phi\over v_1}}{d\left({1\over v_1}\right)^2}y
 +\frac{d{\cos\psi\over v_1}}{d\left({1\over v_1}\right)^2}z=0,\tag{$\beta$}
\]
\footnotetext{Observe, that $\dfrac{\cos\omega}{v_1}=\dfrac{\sqrt{\left\{\left({a^2\over v_1^2}-1\right)(a^2-v_2^2)\right\}}}{\sqrt{\{(a^2-b^2)(a^2-c^2)\}}}$, and so on for the rest.}
\[
 {d\cos\omega\over d(v_2)^2}x+{d\cos\phi\over d(v_2)^2}y+{d\cos\psi\over d(v_2)^2}z=0.\tag{$\gamma$}
\]

Let
\[
 {1\over v_1}\sqrt{\frac{(a^2-v_1^2)}{(a^2-v_2^2)}}=\xi,
 \qquad
 \sqrt{\{(a^2-b^2)(a^2-c^2)\}}={1\over A},
\]
\[
 {1\over v_1}\sqrt{\frac{(b^2-v_1^2)}{(b^2-v_2^2)}}=\eta,
 \qquad
 \sqrt{\{(b^2-a^2)(b^2-c^2)\}}={1\over B},
\]
\[
 {1\over v_1}\sqrt{\frac{(c^2-v_1^2)}{(c^2-v_2^2)}}=\zeta,
 \qquad
 \sqrt{\{(c^2-a^2)(c^2-b^2)\}}={1\over C},
\]
\NFolio{S}{27}then equation $(\gamma)$ becomes
\[
 A\xi x+B\eta y+C\zeta z=0, \tag{1}
\]
and equation $(\beta)$
\[
 {Aa^2\over \xi}x+{Bb^2\over \eta}y+{Cc^2\over \zeta}z=0, \tag{2}
\]
and equation $(\alpha)$ may be written under two forms, viz.
\[
 (a^2-v_2^2)A\xi x+(b^2-v_2^2)B\eta y+(c^2-v_2^2)C\zeta z=1, \tag{3}
\]
or
\[
 \left({a^2\over v_1^2}-1\right){A\over\xi}x
 +\left({b^2\over v_1^2}-1\right){B\over\eta}y
 +\left({c^2\over v_1^2}-1\right){C\over\zeta}z=1. \tag{4}
\]

From (1)
\[
 A\xi x+B\eta y=-C\zeta z. \tag{5}
\]

From (2)
\[
 {Aa^2\over\xi}x+{Bb^2\over\eta}y=-{Cc^2\over\zeta}z. \tag{6}
\]

From (3) and (1)
\[
 A(a^2-c^2)\xi x+B(b^2-c^2)\eta y=1. \tag{7}
\]

From (2) and (4)
\[
 A(a^2-c^2){x\over\xi}+B(b^2-c^2){y\over\eta}=c^2. \tag{8}
\]

From (5) and (6)
\[
 C^2c^2z^2-B^2b^2y^2-A^2a^2x^2
 =ABxy\left(a^2{\eta\over\xi}+b^2{\xi\over\eta}\right). \tag{9}
\]

From (7) and (8)
\[
 c^2-B^2(b^2-c^2)^2y^2-A^2(a^2-c^2)^2x^2
 =ABxy\left({\eta\over\xi}+{\xi\over\eta}\right)\times(a^2-c^2)(b^2-c^2). \tag{10}
\]

From (9) and (10)
\begin{align*}
 &AB(a^2-b^2)(a^2-c^2)(b^2-c^2)xy{\xi\over\eta} \\
 &\quad= a^2c^2-(a^2-c^2)(b^2-c^2)C^2c^2z^2\\
 &\qquad -\{a^2(b^2-c^2)^2-b^2(a^2-c^2)(b^2-c^2)\}B^2y^2\\
 &\qquad -\{a^2(a^2-c^2)^2-a^2(a^2-c^2)(b^2-c^2)\}A^2x^2\\
 &\quad= a^2c^2-c^2z^2-c^2y^2-a^2x^2. \tag{11}
\end{align*}

From (11), interchanging $(a,x,\xi)$ with $(b,y,\eta)$ we have
\[
 AB(b^2-a^2)(b^2-c^2)(a^2-c^2)xy{\eta\over\xi}
 =b^2c^2-c^2z^2-c^2x^2-b^2y^2. \tag{12}
\]

Finally, from (11) and (12) we have
\[
 \{a^2c^2-(a^2-c^2)x^2-c^2(x^2+y^2+z^2)\}
 \{b^2c^2-(b^2-c^2)y^2-c^2(x^2+y^2+z^2)\}
\]
\[
 =(a^2-c^2)(b^2-c^2)x^2y^2,
\]
that is
\[
 (x^2+y^2+z^2)(a^2x^2+b^2y^2+c^2z^2)-a^2(b^2+c^2)x^2
\]
\[
 {}-b^2(a^2+c^2)y^2-c^2(b^2+a^2)z^2+a^2b^2c^2=0
\]
the equation required.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{2}{1838}{On the Motion and Rest of Fluids}
\PaperTitle{\NFolio{S}{28}On the Motion and Rest of Fluids}\SourceLine{Philosophical Magazine, XIII. (1838), pp. 449--453}

M. \textsc{Ostrogradsky's} memoir on this subject inserted in the \emph{Scientific Memoirs} seems to have excited much attention, and has been made the occasion of some annotations by a distinguished writer in the \emph{Philosophical Magazine}. Mr Ivory's recent papers in the same periodical must still more tend to invest with a new interest all such speculations. It seems to me desirable therefore to present the theory of fluids in all the simplicity of which it is susceptible.

I consider a fluid as a collection of particles subject to some law of relative position other than that of rigidity. These particles by their mutual actions maintain the connections of the system. As to the law of force between them we know nothing; but I assume it is a general principle of nature, that for each instant of time the sum of the internal actions (reckoned by the product of each particle into the square of the space due to the internal force acting on it) is a minimum. This in fact is Gauss's principle of least restraint. We may if we please split this principle into two parts; that is to say, assume that the internal system of forces is always such as if acting alone would keep the fluid at rest; and then again assume that any equilibrating system of forces must be subject to the law of virtual velocities. I say \emph{assume}, because it is impossible \emph{à priori} to prove this.

Lagrange's so-called demonstration is unworthy of his name, and (albeit sanctioned by the powerful oral authority of an ex-Cambridge Professor) contrary alike to sense and honesty. It is better therefore at once to proceed upon Gauss's principle. It might easily be shown that this is in effect tantamount in all cases to D'Alembert's and Lagrange's principles combined.

Before entering upon the investigation I may call attention to one point of great analytical interest, and relating to the difficult subject of the algebraical sign, viz. that if the density of a point $(x,y)$ in any circumscribed space be expressed by the quantity $\frac{du}{dx}+\frac{dv}{dy}$ so that the mass is
\[
\iint dx\,dy\left(\frac{du}{dx}\right)+\iint dx\,dy\left(\frac{dv}{dy}\right),
\]
\NFolio{S}{29}that is not equivalent to
\[
\int (u\,dy+v\,dx),
\]
that is if we please
\[
\int\left(u\frac{dy}{ds}+v\frac{dx}{ds}\right)ds,
\]
(where $s$ is for clearness' sake and to avoid double limits taken an element of the bounding curve) as at first sight it might appear to be, but is in fact equal to
\[
\int\left(u\frac{dy}{ds}-v\frac{dx}{ds}\right)ds.
\]

I shall demonstrate this point in the next number of the \emph{Magazine}. It at first caused me some trouble in conducting the annexed inquiry. I shall also take occasion at some other time to revert to a new species (as I believe) of partial differential equations; that is to say, where there are fewer of them than of the principal variables, which may be called therefore Indeterminate Partial Differential Equations. A complete solution of one of these appears in the subjoined

\Cen{\itshape Investigation.}

For the sake of simplicity I take an incompressible fluid. The method is nowise different for a fluid of varying density.

Let $\Delta x$, $\Delta y$, $\Delta z$ be any displacement undergone by a particle at the point $x,y,z$ parallel to the axes $x,y,z$ respectively; it is easily shown that to satisfy the condition of invariability of mass we must have
\begin{equation}
\frac{d\Delta x}{dx}+\frac{d\Delta y}{dy}+\frac{d\Delta z}{dz}=0. \tagtext{$\alpha$}
\end{equation}
One relation between $u,v,w$ the velocities parallel to $x,y,z$ is obtained immediately by putting $u\delta t$, $v\delta t$, $w\delta t$, for $\Delta x$, $\Delta y$, $\Delta z$, which gives
\begin{equation}
\frac{du}{dx}+\frac{dv}{dy}+\frac{dw}{dz}=0, \tag{1}
\end{equation}
as usual.

Again, if $X,Y,Z$ be the impressed forces, and $X_1,Y_1,Z_1$ the internal forces acting on any particle parallel to the axes, we have
\begin{align}
X_1+X&=\frac{du}{dt}+\frac{du}{dx}u+\frac{du}{dy}v+\frac{du}{dz}w, \tag{2}\\
Y_1+Y&=\frac{dv}{dt}+\frac{dv}{dx}u+\frac{dv}{dy}v+\frac{dv}{dz}w, \tag{3}\\
Z_1+Z&=\frac{dw}{dt}+\frac{dw}{dx}u+\frac{dw}{dy}v+\frac{dw}{dz}w, \tag{4}
\end{align}
from the mere geometry of the question.

\NFolio{S}{30}Finally, Gauss's principle teaches us that
\begin{equation}
\iiint dx\,dy\,dz\{X_1\Delta X_1+Y_1\Delta Y_1+Z_1\Delta Z_1\}=0. \tagtext{$\beta$}
\end{equation}

Now
\[
\frac{d(X+X_1)}{dx}+\frac{d(Y+Y_1)}{dy}+\frac{d(Z+Z_1)}{dz}
\]
\[
=\left(\frac{du}{dx}\right)^2+\left(\frac{dv}{dy}\right)^2+\left(\frac{dw}{dz}\right)^2
+2\left\{\frac{dv}{dz}\frac{dw}{dy}+\frac{dw}{dx}\frac{du}{dz}+\frac{du}{dy}\frac{dv}{dx}\right\},
\]
as appears from the equations (1), (2), (3), (4); and hence
\[
\frac{d\Delta X_1}{dx}+\frac{d\Delta Y_1}{dy}+\frac{d\Delta Z_1}{dz}=0,
\]
the complete solution of which, free from the sign of integration, is
\begin{align*}
\Delta X_1&=\frac{d\psi}{dy}-\frac{d\phi}{dz},\\
\Delta Y_1&=\frac{d\omega}{dz}-\frac{d\psi}{dx},\\
\Delta Z_1&=\frac{d\phi}{dx}-\frac{d\omega}{dy},
\end{align*}
$\omega,\phi,\psi$ being any three independent functions of $x,y,z$.

On substituting these values in equation $(\beta)$ we obtain
\begin{multline*}
\iiint dx\,dy\,dz\left\{X_1\frac{d\psi}{dy}-Y_1\frac{d\psi}{dx}\right\}
+\iiint dx\,dy\,dz\left\{Y_1\frac{d\omega}{dz}-Z_1\frac{d\omega}{dy}\right\}\\
+\iiint dx\,dy\,dz\left\{Z_1\frac{d\phi}{dx}-X_1\frac{d\phi}{dz}\right\}=0.
\end{multline*}

This may be put under the form
\begin{align*}
&\int dz\iint dx\,dy\left\{\frac{d}{dy}(\psi X_1)-\frac{d}{dx}(\psi Y_1)\right\}\\
&+\int dx\iint dy\,dz\left\{\frac{d}{dz}(\omega Y_1)-\frac{d}{dy}(\omega Z_1)\right\}\\
&+\int dy\iint dz\,dx\left\{\frac{d}{dx}(\phi Z_1)-\frac{d}{dz}(\phi X_1)\right\}\\
&-\iiint dx\,dy\,dz\cdot\psi\left(\frac{dX_1}{dy}-\frac{dY_1}{dx}\right)\\
&-\iiint dx\,dy\,dz\cdot\omega\left(\frac{dY_1}{dz}-\frac{dZ_1}{dy}\right)\\
&-\iiint dx\,dy\,dz\cdot\phi\left(\frac{dZ_1}{dx}-\frac{dX_1}{dz}\right)=0.
\end{align*}
\NFolio{S}{31}Here it must be remembered that $\omega,\phi,\psi$ are perfectly independent of each other. Also the values of the three first written quantities depend upon the values of $X_1,Y_1,Z_1$ at the bounding surface; the values of the three last-written depend upon the general values of $X_1,Y_1,Z_1$. It is clear therefore that each system of three equations and each member of each system must be separately zero.

The three latter equations give
\begin{equation}
\left.
\begin{aligned}
\frac{dX_1}{dy}-\frac{dY_1}{dx}&=0\\
\frac{dY_1}{dz}-\frac{dZ_1}{dy}&=0\\
\frac{dZ_1}{dx}-\frac{dX_1}{dz}&=0
\end{aligned}
\right\}.\tagtext{$\gamma$}
\end{equation}

The three former require that for each section of the surface parallel to the plane $xy$
\begin{equation}
\left.
\begin{aligned}
&\int \psi(X_1\,dx+Y_1\,dy)=0,\\[0.4em]
&\text{for each section parallel to $yz$}\\[0.4em]
&\int \omega(Y_1\,dy+Z_1\,dz)=0,\\[0.4em]
&\text{for each section parallel to $zx$}\\[0.4em]
&\int \phi(Z_1\,dz+X_1\,dx)=0
\end{aligned}
\right\},\tagtext{$\delta$}\footnotemark
\end{equation}
\footnotetext{See remark at introduction.}
and these equations are to hold good whatever $\psi,\phi,\omega$ may be. From the equations $(\gamma)$ we derive
\begin{equation}
X_1\,dx+Y_1\,dy+Z_1\,dz=df, \tag{5}
\end{equation}
from equations $(\delta)$ we obtain
\begin{quote}
$f=$ constant for all points in any section of the bounding surface parallel to the plane of $xy$,\par
$f=$ constant for all points in any section of the bounding surface parallel to the plane of $yz$,\par
$f=$ constant for all points in any section of the bounding surface parallel to the plane of $zx$.
\end{quote}

Now by drawing through all the points in a plane parallel to $xy$, planes parallel to $yz$, we may cover the whole surface; hence $f$ is constant all over the surface bounding the fluid.

\NFolio{S}{32}Therefore
\begin{equation}
X_1\,dx+Y_1\,dy+Z_1\,dz=0, \tag{6}
\end{equation}
for all variations of $dx,dy,dz$ taken upon the surface.

The equations (1, 2, 3, 4, 5, 6) are coincident with those obtained by the usual method; with this difference, that $X_1,Y_1,Z_1$ here take the place of
\[
-\frac{dp}{dx},\quad -\frac{dp}{dy},\quad -\frac{dp}{dz}.
\]

Thus then we have obtained all the conditions requisite for determining the motion of fluids from the universal principle of least constraint conjoined with the specific character of the system in question.

\Cen{\itshape General Remarks.}

In the case of equilibrium, that is in the case where no particle moves, we have $X_1+X=0$, $Y_1+Y=0$, $Z_1+Z=0$. Hence $X\,dx+Y\,dy+Z\,dz$ is a complete differential always and zero for the surface.

The above results have been obtained upon the principles of the differential calculus, and the continuity of the forces has been tacitly assumed. If now we were to suppose forces of finite magnitude (as compared with the \emph{whole sum} acting upon the entire system) to be applied to a layer of single particles or to a layer of a thickness of the same order of magnitude as the distances between the particles themselves, (which has been treated as an infinitesimal) it would appear that our results would be no longer applicable, just in the same manner as it would be erroneous to apply the principle of \emph{vis-viva} (for example) without modification, to the case of impulsive forces, because we had deduced it by the calculus in the case of the motion being continuous. Hence the above equations ought not strictly to apply to the motion or rest of a fluid \emph{contained between physical surfaces}; for the pressure afforded by these surfaces, whatever its actual value may be, we know \emph{à priori} is commensurable with the whole amount of force acting on the fluid; but the immediate application of this pressure (\emph{alias} repulsive force) is confined to the bounding layer of fluid particles, or at most extends to a distance bearing a low ratio to the distances between the particles themselves.

Accordingly, to the non-applicability of the equations for free fluids to the case of fluids confined at the boundaries, and to an independent investigation upon the minimum principle for this class of problems, it is, that I look for the true explanation of the phenomena of capillary attraction (vulgarly so called).

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{3}{1839}{On the Motion and Rest of Rigid Bodies}
\PaperTitle{\NFolio{S}{33}On the Motion and Rest of Rigid Bodies}\SourceLine{Philosophical Magazine, XIV. (1839), pp. 188--190}

\textsc{In} the subjoined investigation, which, as far as I know, is my own, I apply the same method to rigid as in the preceding paper I applied to fluid systems.

Let $x,y,z$ be the coordinates of any particle in a rigid body; $x',y',z'$ the coordinates of some other particle, and let
\[
x'=x+h,\qquad y'=y+k,\qquad z'=z+l.
\]

Call $\Delta x,\Delta y,\Delta z$ the increments which $x,y,z$ receive after the lapse of a small interval of time; so that terms in which they enter in two or more dimensions may be neglected.

Then
\begin{align*}
\Delta(x')&=\Delta x+\frac{d\Delta x}{dx}h+\frac{d\Delta x}{dy}k+\frac{d\Delta x}{dz}l+P,\\
\Delta(y')&=\Delta y+\frac{d\Delta y}{dx}h+\frac{d\Delta y}{dy}k+\frac{d\Delta y}{dz}l+Q,\\
\Delta(z')&=\Delta z+\frac{d\Delta z}{dx}h+\frac{d\Delta z}{dy}k+\frac{d\Delta z}{dz}l+R,
\end{align*}
$P,Q,R$ containing binary and higher combinations of $h,k,l$, which we shall have no occasion to express.

At the commencement of the interval the squared distance of the two particles was $(x'-x)^2+(y'-y)^2+(z'-z)^2$; at the end of the interval the distance squared is
\[
(x'-x+\Delta(x')-\Delta x)^2+(y'-y+\Delta(y')-\Delta y)^2+(z'-z+\Delta(z')-\Delta z)^2,
\]
and these two expressions must be the same by the conditions of rigidity whatever $h,k$, and $l$ may be; that is
\begin{multline*}
h^2+k^2+l^2=\left(h+\frac{d\Delta x}{dx}h+\frac{d\Delta x}{dy}k+\frac{d\Delta x}{dz}l+P\right)^2\\
+\left(k+\frac{d\Delta y}{dx}h+\frac{d\Delta y}{dy}k+\frac{d\Delta y}{dz}l+Q\right)^2\\
+\left(l+\frac{d\Delta z}{dx}h+\frac{d\Delta z}{dy}k+\frac{d\Delta z}{dz}l+R\right)^2,
\end{multline*}
for all values of $h,k$, and $l$.

\NFolio{S}{34}Hence rejecting infinitesimals of the second order and equating to zero separately the coefficients of $h^2$, $k^2$, $l^2$, and of $kl$, $lh$, $hk$, we have
\[
\begin{array}{l@{\qquad}l@{\qquad\qquad}l@{\qquad}l}
\dfrac{d\Delta x}{dx}=0.&(a)&\dfrac{d\Delta y}{dz}+\dfrac{d\Delta z}{dy}=0.&(d)\\[1em]
\dfrac{d\Delta y}{dy}=0.&(b)&\dfrac{d\Delta z}{dx}+\dfrac{d\Delta x}{dz}=0.&(e)\\[1em]
\dfrac{d\Delta z}{dz}=0.&(c)&\dfrac{d\Delta x}{dy}+\dfrac{d\Delta y}{dx}=0.&(f)
\end{array}
\]

By differentiating $(d),(e),(f)$ with respect to $z,x,y$ respectively, and substituting from $(a),(b),(c)$, we obtain
\[
\frac{d^2\Delta y}{dz^2}=0,\qquad \frac{d^2\Delta z}{dx^2}=0,\qquad \frac{d^2\Delta x}{dy^2}=0.
\]

By differentiating the same with respect to $y,z,x$ respectively, and proceeding as before, we have
\[
\frac{d^2\Delta z}{dy^2}=0,\qquad \frac{d^2\Delta x}{dz^2}=0,\qquad \frac{d^2\Delta y}{dx^2}=0.
\]

Thus, then, we have
\begin{align*}
\frac{d\Delta x}{dx}=0,\quad &\frac{d^2\Delta x}{dy^2}=0,\quad \frac{d^2\Delta x}{dz^2}=0,\\
\frac{d\Delta y}{dy}=0,\quad &\frac{d^2\Delta y}{dz^2}=0,\quad \frac{d^2\Delta y}{dx^2}=0,\\
\frac{d\Delta z}{dz}=0,\quad &\frac{d^2\Delta z}{dx^2}=0,\quad \frac{d^2\Delta z}{dy^2}=0,
\end{align*}
therefore
\begin{align}
\Delta x&=A+By+Cz, \tagtext{$o$}\\
\Delta y&=D+Ez+Fx, \tagtext{$p$}\\
\Delta z&=G+Hx+Ky, \tagtext{$q$}
\end{align}
$A,B,C,D,E,F$, being constant for a \emph{given instant} of time; between which by virtue of the equations $(d),(e),(f)$, we have the relations
\[
E+K=0,\qquad H+C=0,\qquad B+F=0.
\]

If we call $u,v,w$ the three component velocities of the particles at $x,y,z$ parallel to the three axes, and $X_1,Y_1,Z_1$, the three internal forces, it is at once seen that $u,v,w$, as also $\Delta X_1,\Delta Y_1,\Delta Z_1$ must be subject to the same equations as limit $\Delta x,\Delta y,\Delta z$; so that
\begin{align}
u&=a+\gamma y-\beta z, \tag{1}\\
v&=b+\alpha z-\gamma x, \tag{2}\\
w&=c+\beta x-\alpha y, \tag{3}\\
\Delta X_1&=a_1+\gamma_1 y-\beta_1 z, \tagtext{$h$}\\
\Delta Y_1&=b_1+\alpha_1 z-\gamma_1 x, \tagtext{$j$}\\
\Delta Z_1&=c_1+\beta_1 x-\alpha_1 y. \tagtext{$k$}
\end{align}

\NFolio{S}{35}Also if $X,Y,Z$ be the impressed forces, we have
\begin{align}
X_1+X&=\frac{du}{dt}, \tag{4}\\
Y_1+Y&=\frac{dv}{dt}, \tag{5}\\
Z_1+Z&=\frac{dw}{dt}. \tag{6}
\end{align}

And by Gauss's principle, calling $m$ the mass of the particle at $x,y,z$,
\[
\Delta\sum m(X_1^2+Y_1^2+Z_1^2)=0.
\]

Hence equating separately to zero the coefficients of $a_1,b_1,c_1$ and of $\alpha_1,\beta_1,\gamma_1$ in the quantity $\sum m(X_1\Delta X_1+Y_1\Delta Y_1+Z_1\Delta Z_1)$ we have
\begin{equation}
\left.
\begin{aligned}
\sum mX_1&=0\\
\sum mY_1&=0\\
\sum mZ_1&=0\\
\sum m(Z_1y-Y_1z)&=0\\
\sum m(X_1z-Z_1x)&=0\\
\sum m(Y_1x-X_1y)&=0
\end{aligned}
\right\}.\tag{7--12}
\end{equation}

Lastly, we have the equations
\begin{align}
u&=\frac{dx}{dt}, \tag{13}\\
v&=\frac{dy}{dt}, \tag{14}\\
w&=\frac{dz}{dt}. \tag{15}
\end{align}

From the fifteen equations marked (1) to (15), the motion may be determined by assigning the position of each particle at the end of the time $t$ in terms of its three initial coordinates, its three initial velocities, and the initial values of the nine quantities
\[
\begin{array}{ccc}
\sum mx,&\sum myz,&\sum mx^2,\\
\sum my,&\sum mzx,&\sum my^2,\\
\sum mz,&\sum mxy,&\sum mz^2.
\end{array}
\]

In the case of rest $X_1=-X$, $Y_1=-Y$, $Z_1=-Z$, and the equations (7) to (12) inclusively taken, express the conditions of equilibrium.

The equations $(o),(p),(q)$, which have been obtained from conditions \emph{purely geometrical}, establish the well-known but interesting and \emph{not obvious} fact, that any \emph{small} motion of a rigid body may be conceived as made up of a motion of translation and a motion about \emph{one} axis.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{4}{1839}{On Definite Double Integration, Supplementary to a Former Paper on the Motion and Rest of Fluids}
\PaperTitle{\NFolio{S}{36}On Definite Double Integration, Supplementary to a Former Paper on the Motion and Rest of Fluids}\SourceLine{Philosophical Magazine, XIV. (1839), pp. 298--300}

\textsc{In} a paper on Fluids which appeared in the December Number of this \emph{Magazine}, I had occasion to remark, that the mass of an area having at the point $(x,y)$ a density $\frac{du}{dx}+\frac{dv}{dy}$ could be expressed by the simple formula
\[
\int_l^0\left\{u\frac{dy}{ds}-v\frac{dx}{ds}\right\}ds;
\]
$l$ being the length, and $ds$ an element of the bounding curve: this may be thought to require some explanation.

(1) Let $APBq$ represent any oval; $PpL$, $QqM$ any two contiguous ordinates cutting the curve in $Pp$, $Qq$ respectively, $AC$, $BD$ the two extreme tangents parallel to $Oy$, and $\rho$ the density at any point $(x,y)$. The expression $\iint\rho dxdy$ will serve to denote the mass of the oval area $APBq$, and the limits may be twice taken, that is, (i) the two values of $y$ corresponding to any one of $x$; and (ii) the two values of $x$ corresponding to $C$ and $D$. This method is in fact tantamount to taking the sum of the columns $PpqQ$; but this is not necessary, for $APBq$ may be considered as the \emph{algebraical} sum of the mixtilinear area $APQBDC$, and the mixtilinear area $BDCApq$, or (if any line $O'C'D'$ be drawn parallel to $OCLMD$) of $APQBD'C'$ and $BD'C'Apq$.

\FigLine{\Fig{36}{Fig. 1.}}

Thus then the mass $=\int dx\,(\int\rho dy)$, $\int\rho dy$ being left indeterminate, and the extremity of $x$ travelled round from $C$ to $D$, and back again from $D$ to $C$.

\NFolio{S}{37}This will be better expressed by transforming the variable, and summing with respect to some quantity, such as the arc of the curve, which continuously increases, or if we please, with respect to $\theta$, the angle subtending any point taken within the curve.

The mass is then
\[
=\pm\int_{2\pi}^{0} d\theta\left\{\left(\int\rho dy\right)\frac{dx}{d\theta}\right\};
\]
always remembering that \emph{no} constant need be added to $\int\rho dy$, and that the doubtful sign arises from the choice of ways in which $\theta$ may be measured round. If the area be not included by one line; but by several, as for example, by a curve and a right line, the above integral, if broken up into as many parts as there are breaches of continuity, will still apply.

(2) Let us suppose that we have two areas exactly coinciding with, and overlapping one another; but the density of the one at $(x,y)$ to be $\rho$, and of the other $\rho'$.

Let the mass of the first be treated as the sum of columns parallel to $Oy$, and that of the second as the sum of columns parallel to $Ox$.

The one will be represented by
\[
\pm\int_{2\pi}^{0}d\theta\left(\int\rho dy\right)\frac{dx}{d\theta},
\]
the other will be represented by
\[
\pm\int_{2\pi}^{0}d\theta\left(\int\rho' dx\right)\frac{dy}{d\theta},
\]
and the sum of the two, or the joint mass, by
\[
\pm\int_{2\pi}^{0}d\theta\left\{\int\rho dy\right\}\frac{dx}{d\theta}
\pm\int_{2\pi}^{0}d\theta\left\{\int\rho' dx\right\}\frac{dy}{d\theta}.
\]

So long as these two operations are performed separately, the doubtful signs may be preserved in each term, because $s$ need not be travelled round in the same direction for the two summations; but if we perform the second integration conjointly for the two masses, their sum
\[
=\pm\int_{2\pi}^{0}d\theta\left\{\left(\int\rho dy\right)\frac{dx}{d\theta}\pm ?\left(\int\rho' dx\right)\frac{dy}{d\theta}\right\},
\]
the mark of interrogation denoting that \emph{one or the other}, but not \emph{either} of the signs $\pm$ must be used, and the question is, which?

This will be answered by taking different points in the bounding line which may be continuous or not. Now every line returning into itself, whether continuous or not, will naturally divide with respect of any given
\NFolio{S}{38}system of axes, into at most four parts, or sets of parts; two in which $dx$ and $dy$ both increase or both decrease, and two in which one increases and the other decreases.

Take $P_1,P_2,P_3,P_4$, any points in the four quadrants respectively, it will be observed that,

\FigLine{\Fig{38}{Fig. 2.}}

At $P_1$ the $\rho$ column enters additively, and the $\rho'$ column subtractively.

At $P_2$ both columns are additive.

At $P_3$ the $\rho'$ column is additive and the $\rho$ column subtractive.

At $P_4$ both columns enter subtractively.

Again, reckoning round in the direction of the arrows,
\begin{quote}
At $P_1$, $x$ and $y$ are both increasing.\par
At $P_2$, $x$ is increasing and $y$ decreasing.\par
At $P_3$, $x$ and $y$ both decrease.\par
At $P_4$, $x$ is decreasing and $y$ increasing.
\end{quote}

Thus when $\int\rho dy$ and $\int\rho' dx$ are affected with the same signs, $dx$ and $dy$ are of opposite signs; and when $\int\rho dy$, $\int\rho' dx$ are of opposite signs, $dx$ and $dy$ are of the same sign.

Hence it appears that the mass of the area, whose density at $(x,y)$ is $\rho+\rho'$, is capable of being represented by
\[
\pm\int_{2\pi}^{0}d\theta\left\{\left(\int\rho dy\right)\frac{dx}{d\theta}-\left(\int\rho' dx\right)\frac{dy}{d\theta}\right\}.
\]

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{5}{1838}{On an Extension of Sir John Wilson’s Theorem to All Numbers Whatever}
\PaperTitle{\NFolio{S}{39}On an Extension of Sir John Wilson's Theorem to All Numbers Whatever}\SourceLine{Philosophical Magazine, XIII. (1838), p. 454}

\textsc{The} annexed original theorem in numbers will serve as a pendant to the elegant discovery announced by the ever-to-be-lamented and commemorated Horner\footnote{Horner's proof is highly valuable as a novel and highly ingenious form of reasoning, but his theorem may be deduced with infinitely more ease and brevity from Fermat's than he seems to have been aware of.}, with his dying voice, in your valued pages.

\Cen{\scshape Theorem.}

If $N$ be any number whatever and
\[
p_1,p_2,p_3\ldots p_c
\]
be all the numbers less than $N$ and prime to it, then either
\[
p_1\cdot p_2\cdot p_3\ldots p_c+1,
\]
or else
\[
p_1\cdot p_2\cdot p_3\ldots p_c-1,
\]
is a multiple of $N$.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{6}{1839}{Note to the Foregoing}
\PaperTitle{Note to the Foregoing}\SourceLine{Philosophical Magazine, XIV. (1839), pp. 47, 48}

I \textsc{have} to apologize for calling ``original'' (in the last Number of the \emph{Magazine}) the theorem of numbers which I termed ``a pendant to Horner's theorem.'' This Mr Ivory has done me the honour to inform me may be found in Gauss's \emph{Disquisitiones Arithmeticæ}, p. 76. As Horner's extension of Fermat's theorem suggested this extension of Sir John Wilson's to me, so I concluded that had this extension of Wilson's been known to the world it would naturally have suggested his to Horner. No acknowledgment of this kind having been made, I took it for granted that the theorem I gave was new. Undoubtedly had Mr Horner been aware of Gauss's theorem he would have made mention of it.

I take this opportunity of adding that my acquaintance with Gauss's principle has not been derived from the study of his works, but from a casual statement of it in an English work, \emph{Dynamics}, by Mr Earnshaw, of St John's College, Cambridge.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{7}{1839}{On Rational Derivation from Equations of Coexistence, that is to say, a New and Extended Theory of Elimination. Part I}
\PaperTitle{On Rational Derivation from Equations of Coexistence, that is to say, a New and Extended Theory of Elimination. Part I}\SourceLine{Philosophical Magazine, XV. (1839), pp.~428--435}

\NFolio{S}{40}\textsc{Any} number of equations existing at the same time and having the same quantities repeated, may be termed equations of coexistence: in the \emph{present} paper we consider only the case of \emph{two} algebraical equations:
\[
 x^m+a_1x^{m-1}+a_2x^{m-2}+\cdots+a_m=0,
\]
\[
 x^n+b_1x^{n-1}+b_2x^{n-2}+\cdots+b_n=0.
\]
The above being ``equations of coexistence,'' $x$ is called ``the repeating term.''

If we suppose the equation
\[
 c_0x^r+c_1x^{r-1}+c_2x^{r-2}+\cdots+c_r=0
\]
to be capable of being deduced from the two above, and, therefore, necessarily implied by them, this will be called ``a Particular Derivative'' from the equations of coexistence, of the $r$th degree, ($r$ being supposed less than $m$ and $n$\footnote{This restriction upon the value of $r$ is not essentially requisite, and is only introduced to keep the attention fixed upon the particular objects of this first Part.}, and the coefficients being \emph{rational} functions of the coefficients of the equations of coexistence).

There will be an \emph{indefinite} number in general of such derivatives, and the form involving arbitrary quantities which includes them \emph{all} is called ``the general derivative of the $r$th degree.''

Any ``Particular Derivative,'' in which the terms are all integral, numerically as well as literally speaking, is called an ``Integral Derivative.''

That ``Integral Derivative'' of any given degree in which the literal parts of the coefficients are of the \emph{lowest possible dimensions}\footnote{Of course the dimensions of the coefficients in the equations of coexistence are to be understood as denoted by the indices subscribed.}, and the numerical parts as low as they can be made, is called the ``Prime Derivative''
\NFolio{S}{41}of that degree. So that there is nothing left ambiguous in the prime derivative save the sign.

The ``Derivative by succession'' is that particular derivative which is obtained by performing upon the equations of coexistence the process commonly employed for the discovery of the greatest common measure, and equating the \emph{successive remainders} to zero.

To express the product of the sums formed by adding each of one row of quantities to each of another row, we simply write the one row above the other; a notation clearly capable of extension to any number of rows, which would not be the case if we spoke of \emph{differences} instead of \emph{sums}\footnote{The wider views which I have attained since writing the above, and which will be developed in a future paper, lead me to request that this notation may be considered only as temporary. It would have been more in accordance with these views to have used the two rows to denote products of differences than of sums. But a change now in the text would be very apt to cause errors in printing.}.

\Cen{\textsc{Theorem 1.}}

Let $h_1,h_2,\ldots,h_m$, be the roots of one equation of coexistence, $k_1,k_2,\ldots,k_n$, the roots of the other. The general derivative of the $r$th degree is represented by
\[
 \Sigma\left(\SR(h_1,h_2,h_3\ldots h_r)\{(x-h_1)(x-h_2)\cdots(x-h_r)\}
 \times \rowpair{h_{r+1},h_{r+2}\ldots h_m}{-k_1,-k_2\ldots -k_n}\right)=0,
\]
$\SR(h_1,h_2,h_3\ldots h_r)$ denoting any \emph{symmetrical rational} (integral or fractional) function of $h_1,h_2\ldots h_r$;
\[
 \rowpair{h_{r+1},h_{r+2}\ldots h_m}{-k_1,-k_2\ldots -k_n}
\]
being to be interpreted as above explained, and $\Sigma$ of course including as many terms as there are ways of putting $n$ things $r$ and $r$ together\footnote{The general derivative may clearly be expressed also by the sum of any two particular derivatives affected respectively with arbitrary rational coefficients. The equivalency of an arbitrary \emph{function} to two arbitrary \emph{multipliers} is very remarkable, and analogous to what occurs in the solution of certain differential equations.}.

A form tantamount to the above, and which may be substituted for it, is its analogue,
\[
 \Sigma\left(\SR(k_1,k_2\ldots k_r)\{(x-k_1)(x-k_2)\cdots(x-k_r)\}
 \times \rowpair{k_{r+1},k_{r+2}\ldots k_n}{-h_1,-h_2\ldots -h_m}\right)=0.
\]
When $r=0$ the theorem gives simply
\[
 \rowpair{h_1,h_2\ldots h_m}{-k_1,-k_2\ldots -k_n}=0,
\]
and is coincident with that given by Bezout in his Theory of \emph{Elimination}.

\Cen{\NFolio{S}{42}\itshape Subsidiary Theorem (A).}

If $h_1,h_2\ldots h_m$ be the roots of the equation
\[
 x^m+a_1x^{m-1}+a_2x^{m-2}+\cdots+a_m=0,
\]
and if
\[
 e^m+a_1e^{m-1}+a_2e^{m-2}+\cdots+a_m-u=0,
\]
then
\[
 \Sigma\frac{h_1^r}{(h_1-h_2)(h_1-h_3)\cdots(h_1-h_m)}
 =\frac{1}{r+1}\frac{d}{du}\Sigma(e^{r+1}),
\]
$u$ being made zero after differentiation.

\textsc{Cor.}\quad If $R(h_1)$ denote any integral rational function of $h_1$, then
\[
 \Sigma\frac{R(h_1)}{(h_1-h_2)(h_1-h_3)\cdots(h_1-h_m)}
\]
is \emph{always} integral and is \emph{zero} when the dimensions of $R(h_1)$ fall short of $(m-1)$.

\Cen{\itshape Subsidiary Theorem (B).}
\[
 \Sigma\frac{\SR(h_1,h_2\ldots h_r)}{
 \rowpair{h_1,h_2\ldots h_r}{-h_{r+1},-h_{r+2}\ldots -h_m}}
\]
can be expressed by the sum of terms, each of which is the product of series of the form
\[
 \Sigma\frac{R(h_1)}{(h_1-h_2)(h_1-h_3)\cdots(h_1-h_m)},
\]
it is \emph{always} integral, and when the dimensions of the numerator fall short of $(m-r)r$ it vanishes\footnote{It may be remarked also in passing, that any term in the numerator which contains \emph{any} one power not greater than $m-2r$ may be neglected and thrown out of calculation. Moreover, an analogous proposition may be stated of fractions in the denominators of which \emph{any number} of rows are written one under the other; see the first note, page 41.}.

\Cen{\itshape Subsidiary Theorem (C).}

The \emph{only} modes of satisfying the equation
\[
 \Sigma\{f(h_1,h_2\ldots h_r)\times \SR(h_1,h_2\ldots h_r)\}=0,
\]
for all forms of the latter factors short of $(m-r)(n-r)$ dimensions, are to put $f(h_1,h_2\ldots h_r)=0$, or else
\[
 f(h_1,h_2\ldots h_r)=\frac{\text{constant}}{
 \rowparen{h_1,h_2\ldots h_r}{-h_{r+1},-h_{r+2}\ldots -h_m}}.
\]

\Cen{\NFolio{S}{43}\textsc{Theorem 2.}}

By virtue of the subsidiary theorem (B), the two equations
\[
 \pm\Sigma\left(
 (x-h_1)(x-h_2)\cdots(x-h_r)\times
 \frac{\rowpair{h_{r+1},h_{r+2}\ldots h_m}{-k_1,-k_2\ldots -k_n}}
 {\rowpair{h_{r+1},h_{r+2}\ldots h_m}{-h_1,-h_2\ldots -h_r}}
 \right)=0,
\]
\[
 \pm\Sigma\left(
 (x-k_1)(x-k_2)\cdots(x-k_r)\times
 \frac{\rowpair{k_{r+1},k_{r+2}\ldots k_n}{-h_1,-h_2\ldots -h_m}}
 {\rowpair{k_{r+1},k_{r+2}\ldots k_n}{-k_1,-k_2\ldots -k_r}}
 \right)=0,
\]
are each integer derivatives of the $r$th degree.

\Cen{\textsc{Theorem 3.}}

And by virtue of the subsidiary theorem (C), the two above equations are the ``Prime Integer Derivatives,'' and are exactly identical with each other.

\corhead{1.}\quad The leading coefficient of the ``prime derivative'' of the $r$th degree is always of $(m-r)(n-r)$ dimensions.

\corhead{2.}\quad If $P_r$ be the prime derivative of the $r$th degree and if $(X=0,Y=0)$ be the two equations of coexistence, and $\lambda_r,\mu_r$ the two ``prime constituents of multiplication'' to the said derivative, that is if $\lambda_r$ and $\mu_r$ satisfy the equation $\lambda_rX+\mu_rY=P_r$, then the coefficient of the leading terms in $\lambda_r$ and in $\mu_r$ is of $(m-r-1)(n-r-1)$ dimensions.

\Cen{\textsc{Theorem 4.}}

The ``Prime Derivative'' of any given degree is an exact factor of the ``derivative by succession,'' of the same degree. The quotient resulting from striking out this factor is called ``the quotient of succession.''

\Cen{\textsc{Theorem 5.}}

If $L_1,L_2,L_3$, \&c., be the leading coefficients of the derivatives occurring first, second, third, \&c., in order after the equations of coexistence, and if $Q_1,Q_2,Q_3$, \&c., represent the first, second, third, ``quotients of succession'' reckoned in the same order, then
\[
 Q_1=1,
\qquad
 Q_2=\frac{1}{L_1^2},
\qquad
 Q_3=\frac{L_1^4}{L_2^2},
\qquad
 Q_4=\frac{L_2^4}{L_1^4L_3^2},
\]
\NFolio{S}{44}and in general
\[
 Q_{2n}=\frac{L_2^4L_4^4\cdots L_{2n-4}^4L_{2n-2}^4}{L_1^4L_3^4\cdots L_{2n-3}^4L_{2n-1}^2}\,\footnotemark,
\]
\footnotetext{That the appearance of the index 4 may not startle, let my reader bear in mind that there are what may be termed secondary derivatives of succession for every degree appearing in the process of successive division.}
\[
 Q_{2n+1}=\frac{L_1^4L_3^4\cdots L_{2n-3}^4L_{2n-1}^4}{L_2^4L_4^4\cdots L_{2n-2}^4L_{2n}^2}\,\footnotemark.
\]
\footnotetext{The prime derivatives must be capable of yielding an \emph{internal} evidence of the truth of Sturm's theorem. In fact, for the case of all the roots being possible, a little consideration will serve to show that the leading term of each prime derivative of the equation $\left\{fx\dfrac{dfx}{dx}\right\}=0$ will consist of a series of fractions, each of which fractions is, \emph{numerically} speaking, of the \emph{same sign}.}

\textsc{Cor.}\quad Hence, in place of Sturm's auxiliary functions, we may substitute the functions derived from the equations of coexistence \(\left(fx=0,\ \dfrac{dfx}{dx}=0\right)\) according to Theorem 2, due regard being had to the sign.

\emph{Scholium.}\quad Hitherto it has been supposed that the values of the coefficients in the equations of coexistence are independent of one another, but particular relations may be supposed to exist which shall cause the leading terms given by Theorem 2 to vanish, giving rise to anormal or singular primes, as they may be called, of the degree $r$ of fewer than $(m-r)(n-r)$ dimensions. The theory of this, the failing case (so to say), is highly interesting, and I have already discovered the law of formation for the quotients of succession on the supposition of \emph{any number} of primes vanishing consecutively; but I forbear to vex the patience of my reader further, the more so, as I hope soon to be able to present a complete memoir, with all the steps here indicated filled up, and numerous important additions, (the perfect image of which this is but a rough mould), as homage to the learned and illustrious society which has lately done me the honour of admitting me into its ranks.

Why this has not already been done must be excused, by the fact of the theory having suggested itself abroad in the intervals of sickness\footnote{The reflections which Sturm's memorable theorem had originally excited, were revived by happening to be present at a sitting of the French Institute, where a letter was read from the Minister of Public Instruction, requesting an opinion upon the expediency of forming tables of elimination between two equations as high as the 5th or 6th degree containing one repeating term. The offer was rejected, on the ground of the excessive labour that would be required. I think that this has been very much overrated; and probably many will be of the same opinion who have dwelt upon the fact that no numerical quantity will occur in the result higher than the highest index of the repeating term. Would it not redound to the honour of British science that some painstaking ingenious person should gird himself to the task? and would not this be a proper object to meet with encouragement from the Scientific Association of Great Britain?}. Yet thus much will I add in general terms, namely, that as many primes as vanish consecutively, so many units must be added to the index 2 of the accessions
\NFolio{S}{45}received in the numerator and denominator of the subsequent quotient; and in the quotient after that, it is not the square of the leading term of the penultimate prime,--but the product of this term by the leading term of that anormal prime of the same degree which has the lowest dimensions,--that finds its way into the numerator. The rest of the formation remaining undisturbed, \emph{unless} and \emph{until} a new failure have taken place.

\Cen{\scshape Note on Sturm's Theorem.}

When one of the equations of coexistence is the differential coefficient with respect to the repeated term of the other, the prime derivatives given in Theorem 2 which coincide in this case with Sturm's auxiliary functions \emph{reduced} to their lowest terms, may be exhibited under an integral \emph{aspect}.

Let $\SPD$ intimate that the squared product of the differences is to be taken of the quantities which follow it.

Let $S_1$ indicate the sum of the quantities to which it is prefixed.

\hspace{2em}$S_2$ the sum of the binary products.

\hspace{2em}$S_3$ the sum of the ternary products, and so on

Let $h_1,h_2\ldots h_n$ be the roots of any equation.

Then Sturm's last auxiliary function may be \emph{replaced} by
\[
 \SPD(h_1,h_2\ldots h_n).
\]

The last but one may be replaced by
\[
 \Sigma\SPD(h_1,h_2\ldots h_{n-1})x+
 \Sigma S_1(h_2,h_3\ldots h_{n-1})\SPD(h_1,h_2\ldots h_{n-1})\Sic{12}.
\]

The one preceding by
\begin{multline*}
 \Sigma\SPD(h_1,h_2\ldots h_{n-2})x^2
 +\Sigma S_1(h_1,h_2\ldots h_{n-2})\SPD(h_1,h_2\ldots h_{n-2})x\\
 +\Sigma S_2(h_1,h_2\ldots h_{n-2})\SPD(h_1,h_2\ldots h_{n-2}),
\end{multline*}
and so on.

Thus then Sturm's rule for determining the absolute number of real roots in an equation is based wholly and solely upon the following

\Cen{\scshape Algebraical Proposition.}

If there be $n$ quantities, real and imaginary, the imaginary ones entering in pairs, as many changes of sign as there are in the terms
\[
\begin{gathered}
\Sigma\SPD(h_1,h_2),\\
\Sigma\SPD(h_1,h_2,h_3),\\
\cdots\cdots\cdots\cdots\cdots\\
\Sigma\SPD(h_1,h_2\ldots h_{n-1}),\\
\Sigma\SPD(h_1,h_2\ldots h_n),
\end{gathered}
\]
so many in number are these pairs.

\NFolio{S}{46}Query (1).\quad Is there no proposition applicable to any $n$ quantities \emph{whatever}?

Query (2).\quad Is there no faintly analogous proposition applicable to higher powers than the squares?

Query (3).\quad Seeing that in forming the coefficients in the equation of the squares of the differences, we pass from $n$ functions of the roots to $n\frac{n-1}{2}$ and not $n$ functions, of their squared differences, does not a natural passage to the former lie through $n$ functions of the squared differences?

In other words, may not the quantities $\Sigma\SPD(h_1,h_2\ldots h_n)$, \&c., serve as natural and valuable intermediaries between the coefficients of an equation involving simple quantities and the coefficients of the equation involving the squares of their differences?

P.S. In the next part I trust to be able to present the readers of this \emph{Magazine} with a \emph{direct} and \emph{symmetrical} method of eliminating any number of unknown quantities between any number of equations of any degree, by a newly invented process of symbolical multiplication, and the use of \emph{compound} symbols of notation.

I must not omit to state that the constituents of multiplication $\lambda_r$ and $\mu_r$ explained in Cor.~2 to Theorem~3 are equal to the expression
\[
 \Sigma (x-k_1)(x-k_2)\cdots(x-k_{n-r-1})
 \frac{\rowparen{k_1,k_2\ldots k_{n-r-1}}{-h_1,-h_2\ldots -h_m}}
 {\rowparen{k_1,k_2\ldots k_{n-r-1}}{-k_{n-r}\ldots -k_n}},
\]
and its analogue respectively.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{8}{1840}{On Derivation of Coexistence. Part II. Being the Theory of Simultaneous Simple Homogeneous Equations}
\PaperTitle{On Derivation of Coexistence. Part II. Being the Theory of Simultaneous Simple Homogeneous Equations}\SourceLine{Philosophical Magazine, XVI. (1840), pp.~37--43}

\Art{1}{\NFolio{S}{47}}We shall have constant occasion in this paper to denote different quantities by the same letter affected with different subscribed numerical indices.

Such a letter is to be termed a ``Base.''

Every character consisting of a base and an inferior index, this index is called an argument of the base, namely, the first, second, or $n$th argument, according as 1, 2, or in general $n$, be the number subscribed.

\Art{2}{}I use the symbol $\PD$ to denote the product of the differences of the quantities to which it is prefixed (each being to be subtracted \emph{from} each that follows); thus
\[
 \PD(a,b,c) \text{ indicates } (b-a)(c-a)(c-b).
\]
\[
 \PD(0,a,b,c) \text{ indicates } abc(b-a)(c-a)(c-b).
\]
\[
 \PD(0,a,b,c\ldots l) \text{ indicates } abc\ldots l\times \PD(a,b,c\ldots l).
\]

\Art{3}{}For want of a better symbol I use the Greek letter $\zeta$ to denote that the product of factors to which it is prefixed is to be effected after a certain symbolical manner. This I shall distinguish as the zeta-ic product.

The symbol $\zeta$ will never be prefixed except to factors, each of which is made up of one or more terms, consisting solely of linear arguments of different bases, that is, characters bearing indices below but none above.

I am thereby enabled to give this short rule for zeta-ic multiplication: ``Imagine all the inferior indices to become superior, so that each argument is transformed into a \emph{power} of its base; multiply according to the rules of ordinary algebra; after the multiplication has been \emph{done fully out} depress all the indices into their original position; the result is the zeta-ic product\footnote{It is scarcely necessary to add that an analogous interpretation may be extended to any zeta-ic function whatever. Thus \(\zeta(a_1+b_1)^2=a_2+2a_1b_1+b_2\), \(\zeta\cos(a_1)=1-\dfrac{a_2}{1\cdot2}+\dfrac{a_4}{1\cdot2\cdot3\cdot4}\), \&c.}.''

\NFolio{S}{48}Thus for example $\zeta(a_r,b_s)$ is the same as simply $a_rb_s$, but $\zeta(a_r,a_s)$ represents not $a_ra_s$ but $a_{r+s}$.

So in like manner
\[
 \zeta\{(a_h-b_k)(a_l-b_m)\}=a_{h+l}-a_hb_m-b_ka_l+b_{m+k},
\]
\[
 \zeta\{(a_1-b_1)(a_1-c_1)(b_1-c_1)\}
\]
\[
 =\text{the \emph{depressed product} of }(a-b)(a-c)(b-c)
\]
\[
 =\text{the \emph{depressed} value of }a^2(b-c)+b^2(c-a)+c^2(a-b),
\]
that is,
\[
 =a_2b_1-a_2c_1+b_2c_1-b_2a_1+c_2a_1-c_2b_1.
\]

\Art{4}{}We shall have occasion in this part to combine the two symbols $\zeta,\PD$: thus we shall use
\[
 \zeta\PD(a_1b_1) \text{ to denote } \zeta(b_1-a_1),
\]
\[
 \zeta\PD(a_1b_1c_1) \text{ to denote } \zeta\{(b_1-a_1)(c_1-a_1)(c_1-b_1)\}.
\]

\Art{5}{}For the sake of elegance of diction I shall in future sometimes omit to insert the inferior index when it is unity; but the reader must always bear in mind that it is to be \emph{understood} though not expressed.

I shall thus be able to speak of the zeta-ic product of such and such bases mentioned by name.

\Art{6}{}We are not yet come to the limit of the powers of our notation. The zeta-ic product of the sum of arguments will consist of the sum of products of arguments, each argument being (as I have defined) made up of a base and an inferior index. Now we may imagine each index of every term of the zeta-ic product \emph{after it is fully expanded} to be increased or diminished by unity, or each at the same time to be increased or diminished by 2, or each in general to be increased or diminished by $r$. I shall denote this alteration by affixing an $r$ with the positive or negative sign to the $\zeta$. Thus
\[
 \zeta(a_1-b_1)(a_1-c_1)\text{ being equal to }a_2-a_1c_1+b_1c_1-b_1a_1,
\]
\[
 \zeta_{+1}(a_1-b_1)(a_1-c_1)\text{ is equal to }a_3-a_2c_2+b_2c_2-b_2a_2,
\]
\[
 \zeta_{-1}(a_1-b_1)(a_1-c_1)\text{ is equal to }a_1-a_0c_0+b_0c_0-b_0a_0.
\]

In like manner $\zeta\PD(a,b,c)$ indicating
\[
 b_2a_1-b_2c_1+c_2b_1-c_2a_1+a_2c_1-a_2b_1,
\]
$\zeta_{\pm r}\PD(a,b,c)$ indicates
\[
 b_{2\pm r}a_{1\pm r}-b_{2\pm r}c_{1\pm r}+c_{2\pm r}b_{1\pm r}-c_{2\pm r}a_{1\pm r}+a_{2\pm r}c_{1\pm r}-a_{2\pm r}b_{1\pm r}.
\]

I shall in general denote $\zeta_{+r}\PD(a,b,c\ldots l)$ \emph{actually expanded} as the zeta-ic product of $a,b,c,\ldots l$ in its $r$th \emph{phase}.

\Art{7}{\NFolio{S}{49}}\emph{General Properties of Zeta-ic Products of Differences.}

If there be made one interchange in the order of the bases to which $\zeta$ is prefixed, the zeta-ic product, in whatever phase it be taken, remains unaltered in magnitude, but changes its sign.

If in any \emph{phase} of a zeta-ic product two of the bases be made to coincide, the expansion vanishes.

Let ${\textstyle\int_{1}}$ be used, agreeably to the ordinary notation, to denote the sum of the quantities to which it is prefixed, ${\textstyle\int_{2}}$ to denote the sum of the binary products, ${\textstyle\int_{3}}$ of the ternary ones, and so on.

Thus let ${\textstyle\int_{1}}(a_1b_1c_1)$ or ${\textstyle\int_{1}}(a,b,c)$ indicate $a_1+b_1+c_1$,
\[
 \text{and }{\textstyle\int_{2}}(a_1b_1c_1)\text{ or }{\textstyle\int_{2}}(a,b,c)\text{ indicate }a_1b_1+a_1c_1+b_1c_1,
\]
\[
 \text{and }{\textstyle\int_{3}}(a_1b_1c_1)\text{ or }{\textstyle\int_{3}}(a,b,c)\text{ indicate }a_1b_1c_1,
\]
we shall be able now to state the following remarkable proposition connecting the several phases of certain the same zeta-ic products.

\Art{8}{}Let $a,b,c,\ldots l$, denote any number of independent bases, say $(n-1)$; but let the arguments of each base be periodic, and the number of terms in each period the same for every base, namely $n$, so that
\[
\begin{gathered}
 a_r=a_{r+n}=a_{r-n},\qquad a_n=a_0=a_{-n},\\
 b_r=b_{r+n}=b_{r-n},\qquad b_n=b_0=b_{-n},\\
 c_r=c_{r+n}=c_{r-n},\qquad c_n=c_0=c_{-n},\\
 \cdots\cdots\cdots\qquad\cdots\cdots\cdots,\\
 l_r=l_{r+n}=l_{r-n},\qquad l_n=l_0=l_{-n},
\end{gathered}
\]
$r$ being any number whatever. Then
\[
 \zeta_{-1}\PD(0,a,b,c\ldots l)=\zeta\{{\textstyle\int_{1}}(a,b,c\ldots l)\ \zeta\PD(0,a,b,c\ldots l)\},
\]
\[
 \zeta_{-2}\PD(0,a,b,c\ldots l)=\zeta\{{\textstyle\int_{2}}(a,b,c\ldots l)\ \zeta\PD(0,a,b,c\ldots l)\},
\]
\[
 \cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots
\]
\[
 \zeta_{-r}\PD(0,a,b,c\ldots l)=\zeta\{{\textstyle\int_{r}}(a,b,c\ldots l)\ \zeta\PD(0,a,b,c\ldots l)\}.
\]
This proposition admits of a great generalization\footnote{See the Postscript to this paper for \emph{one} specimen.}, but we have now all that is requisite for enabling us to arrive at a proposition exhibiting under one \emph{coup d'œil} every combination and every effect of every combination that can possibly be made with any number of coexisting equations of the first degree, containing any number of \emph{repeated}, or to use the ordinary language of analysts, (variable or) unknown quantities.

\NFolio{S}{50}For the sake of symmetry I make every equation homogeneous; so that to eliminate $n$ repeated terms, no more than $n$ equations will be required.

In like manner the problem of determining $n$ quantities from $n$ equations will be here represented by the case in which we have to determine the \emph{ratios} of $(n+1)$ quantities from $n$ equations.

\Art{9}{}\emph{Statement of the Equations of Coexistence.}

Let there be any number of bases $(a,b,c\ldots l)$, and as many repeated terms $(x,y,z\ldots t)$, and let the number of equations be any whatever, say $n$. The system may be represented by the \emph{type} equation
\[
 a_rx+b_ry+c_rz+\cdots+l_rt=0,
\]
in which $r$ can take up all integer values from $-\infty$ to $+\infty$. The specific number of equations given will be represented by making the arguments of each base \emph{periodic}, so that
\[
 a_r=a_{\mu n+r},\quad b_r=b_{\mu n+r},\quad c_r=c_{\mu n+r},\ldots\quad l_r=l_{\mu n+r},
\]
$\mu$ being any integer whatever.

\Art{10}{}\emph{Combination of the given Equations.--Leading Theorem.}

Take $f,g,\ldots k$ as the \emph{arbitrary} bases of new and absolutely independent but periodic arguments, having the same index of periodicity $(n)$ as $a,b,c\ldots l$, and being in number $(n-1)$, that is, one fewer than there are units in that index.

The number of \emph{differing} arbitrary constants thus \emph{manufactured} is $n(n-1)$.

Let $Ax+By+Cz+\cdots+Lt=0$ be the general \emph{prime} derivative from the given equations, then we may make
\[
\begin{gathered}
 A=\zeta\PD(0,a,f,g\ldots k),\\
 B=\zeta\PD(0,b,f,g\ldots k),\\
 C=\zeta\PD(0,c,f,g\ldots k),\\
 \cdots\cdots\cdots\cdots\cdots\\
 L=\zeta\PD(0,l,f,g\ldots k).
\end{gathered}
\]

\Art{11}{}\corhead{1.} \emph{Inferences from the Leading Theorem.}

Let the number of equations, or, which is the same thing, the index of periodicity $(n)$, be the same as the number of repeated terms $(x,y,z\ldots t)$, then one relation exists between the coefficients: this is found by making the $(n-1)$ new bases coincide with $(n-1)$ out of the old bases. We get accordingly, as the result of elimination,
\[
 \zeta\PD(0,a,b,c\ldots l)=0.
\]

\Art{11}{\NFolio{S}{51}}\corhead{2.}\quad Let the number of equations be one more than that of the given bases, there will then be two equations of condition. These are represented by preserving one new arbitrary base, as $\lambda$. The result of elimination being in this case
\[
 \zeta\PD(0,a,b,c\ldots l,\lambda)=0.
\]

\emph{Example.}\quad The result of eliminating between
\[
 a_1x+b_1y=0,
\]
\[
 a_2x+b_2y=0,
\]
\[
 a_3x+b_3y=0,
\]
is $\zeta\PD(0,a,b,\lambda)=0$, that is
\[
 \lambda_3b_2a_1-\lambda_3b_1a_2+\lambda_1b_3a_2-\lambda_1b_2a_3+\lambda_2b_1a_3-\lambda_2b_3a_1=0,
\]
from which we infer, seeing that $\lambda_3,\lambda_2,\lambda_1$ are independent,
\[
 b_2a_1-b_1a_2=0,
\]
\[
 b_3a_2-b_2a_3=0,
\]
\[
 b_1a_3-b_3a_1=0,
\]
any \emph{two} of which imply the third.

In like manner, in general, if the number of equations exceed in any manner the number of bases or repeated terms, the rule is to introduce so many \emph{new} and \emph{arbitrary} bases as together with the old bases shall make up the number of equations, and then equate the zeta-ic product of the differences of zero, the old bases and the new bases, to nothing.

\Art{12}{}\corhead{3.}\quad Let the number of equations be \emph{one} fewer than the number $(n)$ of bases or repeated terms; the number of introduced bases in the general theorem is here $(n-2)$. Make these $(n-2)$ bases equal severally to the bases which in the type equation are affixed to $z,u\ldots t$, then
\[
 C=0,
\qquad
 D=0,
\qquad
 \cdots,
\qquad
 L=0,
\]
and we have left simply
\[
 \zeta\PD(0,a,c,d\ldots kl)x+\zeta\PD(0,b,c,d\ldots kl)y=0.
\]

In like manner we may make to vanish all but $A$ and $C$, and thus get
\[
 \zeta\PD(0,a,b,d\ldots kl)x+\zeta\PD(0,c,b,d\ldots kl)z=0,
\]
\NFolio{S}{52}and similarly
\[
 \zeta\PD(0,a,b\ldots k)x+\zeta\PD(0,b,c\ldots l)t=0.
\]

Hence
\[
\left.\begin{array}{c}
 x\\ y\\ z\\ \cdot\\ \cdot\\ \cdot\\ t
\end{array}\right\}
\text{ are severally as }
\left\{\begin{array}{c}
 \zeta\PD(0,b,c\ldots l)\\
 \zeta\PD(a,0,c\ldots l)\\
 \zeta\PD(a,b,0\ldots l)\\
 \cdots\cdots\cdots\cdots\\
 \cdots\cdots\cdots\cdots\\
 \cdots\cdots\cdots\cdots\\
 \zeta\PD(a,b,c\ldots0).
\end{array}\right.
\]

This is the symbolical representation as a \emph{formula} of the remarkable \emph{method} discovered by Cramer, perfected by Bezout and demonstrated by Laplace for the solution of simultaneous simple equations.

\Art{13}{}\corhead{4.}\quad In like manner if the number of repeated terms be two greater than the number of equations, we have for the relation between any \emph{three} of them, taken at pleasure, for instance, $x,y,z$,
\[
 \zeta\PD(0,a,d\ldots l)x+\zeta\PD(0,b,d\ldots l)y+\zeta\PD(0,c,d\ldots l)z=0.
\]

And in like manner we may proceed, however much in excess the number of repeated terms (unknown quantities) is over the number of equations.

\Cen{Art.~(14).\quad \itshape Subcorollary to Corollary 3.}

If there be any number of bases $(a,b,c\ldots l)$, and any other two fewer in number $(f,g\ldots k)$
\[
\left.
\begin{aligned}
&\zeta\PD(a,f,g\ldots k)\times\zeta\PD(b,c\ldots l)\\
&+\zeta\PD(b,f,g\ldots k)\times\zeta\PD(a,c\ldots l)\\
&+\zeta\PD(c,f,g\ldots k)\times\zeta\PD(b,c\ldots l)\\
&\quad\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\\
&+\zeta\PD(l,f,g\ldots k)\times\zeta\PD(a,b,c\ldots\quad)=0
\end{aligned}
\right\}\Sic{13}\footnotemark,
\]
\footnotetext{The cross is used to denote \emph{ordinary} algebraical multiplication.}
a formula that from its very nature suggests and \emph{proves} a wide extension of itself.

In conclusion I feel myself bound to state that the principal substance of \emph{Corollaries} (1), (2) and (3) may be found in Garnier's \emph{Analyse Alg\'ebrique}, in the chapter headed ``D\'ev\'eloppement\Sic{14} de la Th\'eorie donn\'ee par M. Laplace, \&c.'' But I am not aware of having been anticipated either in the fertile notation which serves to express them nor in the general theorems to which it has given birth.

P.S. I shall content myself for the present with barely enunciating a theorem, one of a class destined it seems to the author to play no secondary part in the development of some of the most curious and interesting points of analysis.

\NFolio{S}{53}Let there be $(n-1)$ bases $a,b,c\ldots l$, and let the arguments of each be ``recurrents of the $n$th order\footnote{I am indebted for this term to Professor De Morgan, whose pupil I may boast to have been. I have the sanction also of his authority, and that of another profound analyst, my colleague Mr Graves, for the use of the arbitrary terms zeta-ic, zeta-ically. I take this opportunity of retracting the symbol $\SPD$ used in my last paper, the letter $S$ having no meaning except for English readers. I substitute for it $\QDP$, where $Q$ represents the Latin word Quadratus. On some future occasion I shall enlarge upon a new method of notation, whereby the language of analysis may be rendered much more expressive, depending essentially upon the use of similar figures inserted within one another, and containing numbers or letters, according as quantities or operations are to be denoted. This system to be carried out would require special but very simple printing types to be founded for the purpose.\par In the next part of this paper an easy and \emph{symmetrical} mode will be given of representing any polynomial either in its developable or expanded form.},'' that is to say let
\[
 a_\iota=\phi\left(\cos\frac{2\pi\iota}{n}\right),\quad
 b_\iota=\psi\left(\cos\frac{2\pi\iota}{n}\right),\quad
 c_\iota=\chi\left(\cos\frac{2\pi\iota}{n}\right),\ldots\quad
 l_\iota=\omega\left(\cos\frac{2\pi\iota}{n}\right).
\]

Let $R_r$ denote that any symmetrical function of the $r$th degree is to be taken of the quantities in a parenthesis which come after it, and let $\vartheta$ indicate any function whatever. Then the zeta-ic product
\[
 \zeta\{\zeta R_r(a,b,c\ldots l)\times \zeta_{\rho}\vartheta\PD(0,a,b,c\ldots l)\}
\]
is equal to the product of the \emph{number}
\[
\begin{aligned}
 R_r\bigg\{&\left(\cos\frac{2\pi}{n}+\sqrt{(-1)}\sin\frac{2\pi}{n}\right),
 \left(\cos\frac{4\pi}{n}+\sqrt{(-1)}\sin\frac{4\pi}{n}\right),\\
&\left(\cos\frac{6\pi}{n}+\sqrt{(-1)}\sin\frac{6\pi}{n}\right),
 \ldots,
 \left(\cos\frac{2(n-1)\pi}{n}+\sqrt{(-1)}\sin\frac{2(n-1)\pi}{n}\right)\bigg\},
\end{aligned}
\]
multiplied by the zeta-ic phase
\[
 \zeta_{\rho-r}\vartheta\PD(0,a,b,c\ldots l)!!
\]

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{9}{1840}{A Method of Determining by Mere Inspection the Derivatives from Two Equations of any Degree}
\PaperTitle{\NFolio{S}{54}A Method of Determining by Mere Inspection the Derivatives from Two Equations of any Degree}\SourceLine{Philosophical Magazine, XVI. (1840), pp.~132--135}

\textsc{Let} there be two equations, one of the $n$th, the other of the $m$th degree in $x$; let the coefficients of the first equation be $a_n,a_{n-1},a_{n-2}\ldots a_0$, \emph{each} power of $x$ having a coefficient attached to it, $a_n$ belonging to $x^n$ and $a_0$ to the constant term.

In like manner let $b_m,b_{m-1}\ldots b_0$ be the coefficients of the second equation.

I begin with

\Cen{\itshape A Rule for absolutely eliminating $x$.}

Form out of the $(a)$ progression of coefficients $m$ lines, and in like manner out of the $(b)$ progression of coefficients form $n$ lines in the following manner:

1. $(a)$ Attach $(m-1)$ zeros all to the \emph{right} of the terms in the $(a)$ progression; next attach $(m-2)$ zeros to the right and carry over to the left; next attach $(m-3)$ zeros to the right and carry over 2 to the left. Proceed in like manner until all the $(m-1)$ zeros are carried over to the left and none remain on the right.

The $m$ lines thus formed are to be written under one another.

1. $(b)$ Proceed in like manner to form $n$ lines out of the $(b)$ progression by scattering $(n-1)$ zeros between the right and left.

2. If we write these $n$ lines under the $m$ lines last obtained, we shall have a solid square $(m+n)$ terms \emph{deep} and $(m+n)$ terms \emph{broad}.

3. Denote the lines of this square by arbitrary characters, which write down in vertical order and permute in every possible way, but separate the permutations that can be derived from one another by an even number of interchanges (effected between \emph{contiguous} terms) from the rest; there will thus be half of one kind and half of another.

\NFolio{S}{55}4. Now arrange the $(m+n)$ lines accordingly, so as to obtain
\[
 \tfrac12\{(m+n)(m+n-1)\cdots 2\cdot1\}
\]
squares of one kind which shall be called positive squares, and an equal number of the opposite kind which shall be called negative.

Draw diagonals in the same direction in all the squares; multiply the coefficients that stand in any diagonal line together: take the sum of the diagonal products of the \emph{positive} squares, and the sum of the diagonal products of the \emph{negative} squares; the difference between these two sums is the prime derivative of the zero degree, that is, is the result of elimination between the two given equations reduced to its ultimate state of simplicity, there will be no irrelevant factors to reject, and no terms which mutually destroy.

\emph{Example.}\quad To \emph{eliminate} between
\[
 ax^2+bx+c=0,
\qquad
 lx^2+mx+n=0,
\]
I write down
\[
\begin{array}{cccccc}
 a,&b,&c,&0,&&(1)\\
 0,&a,&b,&c,&&(2)\\
 l,&m,&n,&0,&&(3)\\
 0,&l,&m,&n.&&(4)
\end{array}
\]

I permute the four characters (1), (2), (3), (4), distinguishing them into positive and negative; thus I write together

\Cen{\itshape Positive Permutations.}
\[
\begin{array}{|*{12}{c|}}
\hline
1&2&3&1&2&3&2&1&3&4&4&4\\
2&3&1&4&4&4&1&3&2&2&1&3\\
3&1&2&2&3&1&4&4&4&1&3&2\\
4&4&4&3&1&2&3&2&1&3&2&1\\
\hline
\end{array}
\]
and again

\Cen{\itshape Negative Permutations.}
\[
\begin{array}{|*{12}{c|}}
\hline
1&2&3&4&4&4&2&1&3&2&1&3\\
2&3&1&1&2&3&4&4&4&1&3&2\\
4&4&4&2&3&1&1&3&2&3&2&1\\
3&1&2&3&1&2&3&2&1&4&4&4\\
\hline
\end{array}
\]

\NFolio{S}{56}I reject from the permutations of each species all those where 1 or 3 appear in the fourth place, and also those where 2 or 4 appear in the first place, for these will be presently seen to give rise to diagonal products which are zero.

The permutations remaining are

\Cen{\itshape Positive effectual permutations.}
\[
\begin{array}{|*{4}{c|}}
\hline
1&3&3&1\\
2&1&4&3\\
3&2&1&4\\
4&4&2&2\\
\hline
\end{array}
\]
\Cen{\itshape Negative effectual permutations.}
\[
\begin{array}{|*{4}{c|}}
\hline
3&1&1&3\\
1&4&3&2\\
4&3&2&1\\
2&2&4&4\\
\hline
\end{array}
\]

I now accordingly form four positive squares, which are
\[
%
\]

Drawing diagonal lines from left to right, and taking the sum of the diagonal products, I obtain $a^2n^2+lb^2n+l^2c^2+am^2c$. Again, the four negative squares
\[
%
\end{array}
\]
give as the sum of the diagonal products
\[
 lbmc+alnc+ambn+lacn,
\]
that is,
\[
 lbmc+ambn+2acln.
\]

Thus the result of eliminating between
\[
 ax^2+bx+c=0,
\qquad
 lx^2+mx+n=0,
\]
ought to be, and is
\[
 a^2n^2+l^2c^2-2acln+lb^2n+am^2c-lbmc-ambn=0.
\]

\Cen{\NFolio{S}{57}\itshape Rule for finding the prime derivative of the first degree, which is\\ of the form $Ax-B$.}

Begin as before, only attach one zero less to each progression; we shall thus obtain \emph{not} a square, but an oblong broader than it is deep, containing $(m+n-2)$ rows, and $(m+n-1)$ terms in each row: in a word, $(m+n-2)$ rows, and $(m+n-1)$ \emph{columns}.

To find $A$ reject the column at the extreme right, we thus recover a square arrangement $(m+n-2)$ terms broad and deep.

Proceed with this new square as with the former one; the difference between the sums of the positive and negative diagonal products will give $A$.

To find $B$, do just the same thing, with the exception of striking off not the last column, but the last but \emph{one}.

\Cen{\itshape Rule for finding the prime derivative of any degree, say the $r$th, namely,\\ $A_rx^r-A_{r-1}x^{r-1}+\cdots\pm A_0$.}

Begin with adding zeros as before, but the number to be added to the $(a)$ progression is $(m-r)$ and to the $(b)$ progression $(n-r)$.

There will thus be formed an oblong containing $(m+n-2r)$ rows, and $(m+n-r)$ terms in each row, and therefore the same number of \emph{columns}.

To find any coefficient as $A_s$, strike off all the last $(r+1)$ columns except that which is $(s)$ places distant from the extreme right, and proceed with the resulting squares as before.

\bigskip
\Orn 
\bigskip

Through the well-known ingenuity and kindly proferred help of a distinguished friend, I trust to be able to get a machine made for working Sturm's theorem, and indeed all problems of derivation, after the method here expounded; on which subject I have a great deal more yet to say, than can be inferred from this or my preceding papers.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{10}{1840}{Note on Elimination}
\PaperTitle{\NFolio{S}{58}Note on Elimination}\SourceLine{Philosophical Magazine, XVII. (1840), pp.~379, 380}

\textsc{The} object of this brief note is to generalise Theorem 2 in my paper on Elimination which appeared in the last December number of this \emph{Magazine}. The theorem so generalised presents a symmetry which before was wanting. Here, as in so many other instances, the whole occupies in the memory a \emph{less} space than the part.

To avoid the ill-looking and slippery negative symbols, I warn my reader that I now use two rows of quantities written one over the other, to denote the product of the terms resulting from \emph{taking away} each quantity in the under from each in the upper row.

Let $h_1,h_2\ldots h_m$ be the roots of one equation of coexistence,
\[
 k_1,k_2\ldots k_n \text{ of the other,}
\]
and let the prime derivative of the degree $r$ be required. Take \emph{any} two integers $p$ and $q$, such that $p+q=r$. The derivative in question may be written
\[
\Sigma\left\{(x-h_1)\cdots(x-h_p)(x-k_1)\cdots(x-k_q)
\frac{
\rowparen{h_1h_2\cdots h_p}{k_1k_2\cdots k_q}\cdot
\rowparen{h_{p+1}h_{p+2}\cdots h_m}{k_{q+1}k_{q+2}\cdots k_n}}
{\rowparen{h_1\ h_2\ \cdots\ h_p}{h_{p+1}h_{p+2}\cdots h_m}\cdot
\rowparen{k_1\ k_2\ \cdots\ k_q}{k_{q+1}k_{q+2}\cdots k_n}}
\right\}.
\]

N.B. Whatever $p$ and $q$ be taken, so long only as $p+q=r$, the above expression changes nothing but its sign; which, therefore, upon transcendental grounds, it is easy to see is of one name or another, according as $p$ is odd or even.

In the original paper, I asserted this theorem only for the case of $p=0$, or $q=0$.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{11}{1841}{On the Relation of Sturm’s Auxiliary Functions to the Roots of an Algebraic Equation}
\PaperTitle{\NFolio{S}{59}On the Relation of Sturm's Auxiliary Functions to the Roots of an Algebraic Equation}\SourceLine{Plymouth British Association Report 1841, (Pt II.), pp.~23, 24}

\textsc{The} author availed himself of the present meeting of the British Association to bring under the more general notice of mathematicians his discovery, made in the year 1839, of the real nature and constitution of the auxiliary functions (so-called) which Sturm makes use of in \emph{locating} the roots of an equation: these are obtained by proceeding with the left-hand side of the equation and its first differential coefficient as if it were our object to obtain their greatest common factor; the successive remainders, with their signs \emph{alternately} changed and preserved, constitute the functions in question. Each of these may be put under the form of a fraction, the denominator of which is a perfect square, or in fact the product of \emph{many}: likewise the numerator contains a huge heap of factors of a similar form.

These therefore, as well as the denominator, since they cannot influence the series of \emph{signs}, may be rejected; and furthermore we may, if we please, again make every other function, beginning from the last but one, change its sign, if we consent to use changes wherever Sturm speaks of continuations of sign, and \emph{vice vers\^a}.

The functions of Sturm, thus modified and purged of irrelevancy, the author, by way of distinction, and still to attribute honour where it is really most due, proposes to call ``Sturm's Determinators''; and he proceeds to lay bare the internal anatomy of these remarkable forms.

He uses the Greek letter ``$\zeta$'' to indicate that the squared product of the differences of the letters before which it is prefixed is to be taken.

Let the roots of the equation be called respectively $a,b,c,e\ldots l$, the determinators taken in the inverse order are as follows:---
\[
\zeta(a,b,c,e\ldots l).
\]
\[
\Sigma\zeta(b,c,e\ldots l)x-\Sigma a\zeta(b,c,e\ldots l).
\]
\[
\Sigma\zeta(c,e\ldots l)x^2-\Sigma(a+b)\cdot\zeta(c,e\ldots l)x+
        \Sigma ab\cdot \zeta(c,e\ldots l).
\]
\[
\ast\qquad\ast\qquad\ast\qquad\ast\qquad\ast\qquad\ast\qquad\ast
\]
\[
\Sigma\{\zeta(k,l)(x-a)(x-b)(x-c)(x-e)\cdots(x-h)\}.
\]

\NFolio{S}{60}It may be here remarked, that the work of assigning the total number of real and of imaginary roots falls exclusively upon the coefficients of the leading terms, which the author proposes to call ``Sturm's Superiors'': these superiors are only \emph{partial} symmetric functions of the \emph{squared differences}, but \emph{complete} symmetric functions of the \emph{roots themselves}, differing in the former respect from those other (at first sight similar-looking) functions of the squared differences of the roots, in which, from the time of Waring downwards, the conditions of reality have been sought for. It seems to have escaped observation, that the series of terms constituting any one of the coefficients in the equation of the squares of the differences (with the exception of the first and last) each admit of being separated and classified into various subordinate groups in such a way, that instead of being treated as a single symmetric function of the \emph{roots}, they ought to be viewed as aggregates of many. In fact, Sturm's superior No.~1 is identical with Waring's coefficient No.~1; Sturm's superior No.~2 is a \emph{part} of Waring's coefficient No.~3; Sturm's superior No.~3 is a \emph{part} of Waring's coefficient No.~6; and so forth till we come to Sturm's final superior, which is again coextensive and identical with the last coefficient in the equation of the squares of the differences. The theory of symmetric functions of forms which are themselves symmetric functions of simple letters, or even of other forms, the author states his belief is here for the first time shadowed forth, but would be beside his present object to enter further into. He would conclude by calling attention to the importance to the general interests of algebraical and arithmetical science that a searching investigation should be instituted for showing, \emph{à priori}, how, when a set of quantities is known to be made up partly of possible and partly of \emph{pairs} of impossible values, symmetrical functions of these, one less in number than the quantities themselves, may be formed, from the signs of the ratios of which to unity and to one another the respective amounts of possible and impossible quantities may at once be inferred: in short, we ought not to rest satisfied, until, from the very \emph{form} of Sturm's Determinators, without caring to know how they have been obtained, we are able to pronounce upon the uses to which they may be applied.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{12}{1841}{Examples of the Dialytic Method of Elimination as Applied to Ternary Systems of Equations}
\PaperTitle{\NFolio{S}{61}Examples of the Dialytic Method of Elimination as Applied to Ternary Systems of Equations}\SourceLine{Cambridge Mathematical Journal, II. (1841), pp.~232--236}

\textsc{This} method is of universal application, and at once enables us to reduce any case of elimination to the form of a problem, where that operation is to be effected between quantities linearly involved in the equations which contain them.

As applied to a binary system, $fx=0$, $\phi x=0$, the method furnishes a rule by which we may unfailingly arrive at \emph{the determinant}, free from every species of irrelevancy, whether of a linear, factorial, or numerical kind.

The rule itself is given in the \emph{Philosophical Magazine} (London and Edinburgh, Dec.~1840). The principle of the rule will be found correctly stated by Professor Richelot, of K\"onigsberg, in a late number of \emph{Crelle's Journal}, at the commencement of a memoir in Latin bordering on the same subject (``Nota ad Eliminationem pertinens'').

My object at present is to supply a few instances of its application to ternary systems of equations.

\medskip
Ex.~1. \quad To eliminate $x,y,z$, between the three homogeneous equations
\begin{align}
 A y^2-2C'xy+B x^2&=0,\tag{1}\\
 B z^2-2A'yz+C y^2&=0,\tag{2}\\
 C x^2-2B'zx+A z^2&=0.\tag{3}
\end{align}

Multiply the equations in order by $-z^2,x^2,y^2$, add together, and divide out by $2xy$; we obtain
\begin{equation}
 C' z^2+Cxy-A'xz-B'yz=0.\tag{4}
\end{equation}
By similar processes we obtain
\begin{align}
 A' x^2+Ayz-B'yx-C'zx&=0,\tag{5}\\
 B' y^2+Bzx-C'zy-A'xy&=0.\tag{6}
\end{align}

\NFolio{S}{62}Between these six, treated as simple equations, the six functions of $x,y,z$, namely, $x^2,y^2,z^2,xy,xz,yz$, treated as \emph{independent} of each other, may be eliminated; the results may be seen, by mere inspection, to come out
\[
ABC(ABC-AB'^2-BC'^2-CA'^2+2A'B'C')=0,
\]
or rejecting the special (N.B. not \emph{irrelevant}) factor $ABC$, we obtain
\[
ABC-AB'^2-BC'^2-CA'^2+2A'B'C'=0.
\]

I may remark, that the equations (1), (2), (3), or (4), (5), (6), express the condition of
\[
Ax^2+By^2+Cz^2+2A'yz+2B'zx+2C'xy,
\]
having a factor $\lambda x+\mu y+\nu z$; a general symbolical formula of which I am in possession for determining in general the condition of any polynomial of any degree having a factor, furnishes me at once with either of the two systems indifferently. The aversion I felt to reject \emph{either}, led me to employ both, and thus was the occasion of the Dialytic Principle of Solution manifesting itself.

\medskip
Ex.~2. 
\begin{align}
 A x^2+ayz+bzx+cxy&=0,\tag{1}\\
 M y^2+lyz+mzx+nxy&=0,\tag{2}\\
 R z^2+pyz+qzx+rxy&=0.\tag{3}
\end{align}

Multiply equation (1) by $\beta y+\gamma z$, equations (2) and (3) by $\nu z$ and $\kappa y$ respectively, and add the products together, we obtain terms of which $y^2z$ and $yz^2$ are the only two into which $x$ does not enter.

Make now the coefficients of each of these zero, and we have
\[
 a\gamma+l\nu+R\kappa=0,
 \qquad
 a\beta+M\nu+p\kappa=0.
\]

Let $\nu=a$, $\kappa=a$, then $\gamma=-(l+R)$, $\beta=-(M+p)$.
Hence, multiplying as directed, and then dividing out by $x$, we obtain
\[
(m\nu+b\gamma)z^2+(r\kappa+c\beta)y^2+(b\beta+c\gamma+n\nu+q\kappa)yz+A\beta xy+A\gamma xz=0,
\]
or by substitution,
\begin{multline}
\{ra-c(M+p)\}y^2+\{ma-b(l+R)\}z^2+
\{an+aq-b(M+p)-c(l+R)\}yz\\
-A(M+p)xy-A(M+p)xz\Sic{15}=0.\tag{4}
\end{multline}

Similarly, by preparing the equations so as to admit in turn of $y$ and $z$ as a divisor, we obtain
\begin{multline}
\{ma-l(R+b)\}z^2+\{mr-n(A+q)\}x^2+
\{mc+mp-n(R+b)-l(A+y)\Sic{16}\}xz\\
-M(R+b)yz-A(A+q)xy\Sic{17}=0,\tag{5}
\end{multline}
\begin{multline}
\{rm-q(A+n)\}x^2+\{ra-p(M+c)\}y^2+
\{rl+rb-p(A+n)-q(M+c)\}xy\\
-R(A+n)xz-R(M+c)yz=0.\tag{6}
\end{multline}

\NFolio{S}{63}Between the six equations (1), (2), (3), (4), (5), (6), $x^2,y^2,z^2,xy,xz,yz$, may be eliminated; the result will be a function of nine letters \{three out of each equation (1), (2), (3)\} equated to zero. \emph{Perhaps} the determinant may be found to contain a special factor of three letters; and if so, may be replaced by a simpler function of six letters only.

\medskip
Ex.~3. \quad To eliminate between the three general equations
\begin{align*}
 Ax^2+By^2+Cz^2+2Dyz+2Ezx+2Fxy&=0,\\
 Lx^2+My^2+Nz^2+2Pyz+2Qzx+2Rxy&=0,\\
 fx+gy+hz&=0.
\end{align*}

By virtue of \emph{one} of the two canons which limit the forms in which the letters can appear combined in the determinant of a general system of equations, we know that the determinant in this case (freed of irrelevant factors) ought to be made up in every term of eight letters (powers being counted as repetitions), namely, $(A,B,C,D,E,F)$ must enter in binary combinations, $(L,M,N,P,Q,R)$ the same, whereas $f,g,h$ must enter in \emph{quaternary} combinations.

To obtain the determinant, write
\begin{align}
 Ax^2+By^2+Cz^2+Dyz+Ezx+Fxy&=0,\tag{1}\\
 Lx^2+My^2+Nz^2+Pyz+Qzx+Rxy&=0,\tag{2}\\
 fx^2+gyx+hzx&=0,\tag{3}\\
 fxy+gy^2+hzy&=0,\tag{4}\\
 fxz+gyz+hz^2&=0.\tag{5}
\end{align}

We want one equation more of \emph{three} letters between $x^2,y^2,z^2,xy,xz,yz$. To obtain this, write
\begin{align*}
(Ax+Ez+Fy)x_1+(By+Fx+Dz)y_1+(Cz+Dy+Ex)z_1&=0,\\
(Lx+Qz+Ry)x_1+(My+Rx+Pz)y_1+(Nz+Py+Qx)z_1&=0,\\
fx_1+gy_1+hz_1&=0.
\end{align*}

Forget that $x_1=x$, $y_1=y$, $z_1=z$, and eliminate $x_1,y_1,z_1$, we obtain
\[
\begin{aligned}
&h\left\{\begin{array}{l}
(Ax+Ez+Fy)(My+Rx+Pz)\\[-1mm]
-(By+Fx+Dz)(Lx+Qz+Ry)
\end{array}\right\}\\
&+g\left\{\begin{array}{l}
(Cz+Dy+Ex)(Lx+Qz+Ry)\\[-1mm]
-(Nz+Py+Qx)(Ax+Ez+Fy)
\end{array}\right\}\\
&+f\left\{\begin{array}{l}
(Nz+Py+Qx)(By+Fx+Dz)\\[-1mm]
-(Cz+Dy+Ex)(My+Rx+Pz)
\end{array}\right\}=0.
\end{aligned}
\]

\NFolio{S}{64}This may be put under the form
\begin{equation}
 \alpha x^2+\beta y^2+\gamma z^2+\alpha'yz+\beta'zx+\gamma'xy=0,\tag{6}
\end{equation}
where the coefficients are of the first order in respect to $f,g,h,L,M,N,P,Q,R,A,B,C,D,E,F$; in all of the third order.

Between the equations marked from (1) to (6), the process of linear elimination being gone through, we obtain as equated to zero a function of $5+3$, or of eight letters, two belonging to the first equation, two to the second, and four to the third; so that the determinant is clear of all factorial irrelevancy.

\medskip
Ex.~4. \quad To eliminate $x,y,z$ between the three equations
\begin{align*}
 Ax^2+By^2+Cz^2+2A'yz+2B'zx+2C'xy&=0,\\
 Lx^2+My^2+Nz^2+2L'yz+2M'zx+2N'xy&=0,\\
 Px^2+Qy^2+Rz^2+2P'yz+2Q'zx+2R'xy&=0.
\end{align*}
Call these three equations $U=0$, $V=0$, $W=0$, respectively. Write
\[
\begin{array}{lll}
xU=0,\quad(1)& yU=0,\quad(2)& zU=0,\quad(3)\\
xV=0,\quad(4)& yV=0,\quad(5)& zV=0,\quad(6)\\
xW=0,\quad(7)& yW=0,\quad(8)& zW=0.\quad(9)
\end{array}
\]

We have here nine unilateral equations: one more is wanted to enable us to eliminate \emph{linearly} the ten quantities
\[
 x^3,
y^3,
z^3,
x^2y,
x^2z,
xy^2,
xz^2,
xyz,
y^2z,
yz^2.
\]
This tenth may be found by eliminating $x,y,z$ between the three equations
\begin{align*}
 x(Ax+B'z+C'y)+y(By+C'x+A'z)+z(Cz+A'y+B'x)&=0,\\
 x(Lx+M'z+N'y)+y(My+N'x+L'z)+z(Nz+L'y+M'x)&=0,\\
 x(Px+Q'z+R'y)+y(Qy+R'x+P'z)+z(Rz+P'y+Q'x)&=0;
\end{align*}
for, by forgetting the relations between the bracketed and unbracketed letters, we obtain
\[
(Ax+B'z+C'y)
\left\{\begin{array}{l}
(My+N'x+L'z)(Rz+P'y+Q'x)\\[-1mm]
-(Qy+R'x+P'z)(Nz+L'y+M'x)
\end{array}\right\}+\&c.+\&c.=0,
\]
which may be put under the form
\begin{equation}
 \alpha x^3+\beta y^3+\gamma z^3+\delta x^2y+\cdots=0\footnotemark.\tag{10}
\end{equation}
\footnotetext{We might dispense with a 10th equation, using the nine above given, to determine the ratios of the ten quantities involved to one another; and then by means of any such relations as $x^3y\times xy^3=x^2y^2\times x^2y^2$, or $x^3\times y^3=x^2y\times xy^2$, \&c. obtain a determinant. But it is easy to see that this would be made up of terms, each containing literal combinations of the 18th order.\par Again, we might use five out of the nine equations to obtain a new equation free from $y^3,y^2z,yz^2,z^3$; that is, containing $x$ in every term: which being divided by $x$, and multiplied}

\NFolio{S}{65}By eliminating linearly between the equations marked from (1) to (10), we obtain as zero a quantity of the twelfth order in all, being of the fourth order in respect to the coefficients of each of the three equations, which is therefore the determinant in its simplest form.

I have purposely, in this brief paper, avoided discussing any theoretical question. I may take some other opportunity of enlarging upon several points which have hitherto been little considered in the theory of elimination, such as the Canons of Form,---the Doctrine of Special Factors,---the Method of Multipliers as extended to a system of any order,---the Connexion between the method of Multipliers and the Dialytic Process,---the Idea of Derivations and of Prime Derivatives extended to ultra-binary Systems. For the present I conclude with the expression of my best wishes for the continued success of this valuable Journal.

\footnotetext{by $y$, or by $z$, would furnish a 10th equation no longer linearly involved in the 9 already found. The determinant, however, found in this way, would consist of 14-ary combinations of letters.\par Finally, we might, instead of a system of ten equations, employ a system of 15, obtained by multiplying each of the given three by any 5 out of the 6 quantities $x^2,y^2,z^2,xy,xz,yz$; but the determinant, besides being not \emph{totally} symmetrical, would contain combinations of the 15th order.\par I may take this opportunity of just adverting to the fact, that the method in the text does in fact contain a solution of the equation
\[
  \lambda U+\mu V+\nu W=x^ry^sz^t,
\]
where $r+s+t=4$, and $\lambda,\mu,\nu$ are functions of the second degree in regard to $x,y,z$ to be determined.}

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{13}{1841}{Introduction to an Essay on the Amount and Distribution of the Multiplicity of the Roots of an Algebraic Equation}
\PaperTitle{\NFolio{S}{66}Introduction to an Essay on the Amount and Distribution of the Multiplicity of the Roots of an Algebraic Equation}\SourceLine{Philosophical Magazine, XVIII. (1841), pp.~136--139}

I \textsc{use} the word \emph{multiplicity} to denote a number, and distinguish between the total and partial multiplicities of the roots of an algebraic equation.

There may be $r$ different roots repeated respectively $h_1,h_2\ldots h_r$ times.

$r$ is the index of distribution.

$h_1,h_2\ldots h_r$ are the partial multiplicities, and if $h=h_1+h_2+\cdots+h_r$

$h$ is the \emph{total} multiplicity.

The total multiplicity it is clear may be defined as the difference between the index of the equation and the number of its roots distinguishable from one another.

In this Introduction, I propose merely to consider how existing methods may be applied to determine the amount and distribution of multiplicity in a given equation, and conversely, how equations of condition can be formed which shall imply a \emph{given} distribution and amount.

Let the greatest common factor between $fx$ (the argument of the proposed equation) and $\dfrac{dfx}{dx}$ be called $f_1x$.

And in like manner, let the greatest common factor of $f_1x$ and $\dfrac{df_1x}{dx}$ be called $f_2x$ and so on, till in the end we come to $f_rx$, which has no common factor with $\dfrac{df_rx}{dx}$.

Let $k_1,k_2\ldots k_r$ denote the degrees in $x$ of $fx,f_1x\ldots f_rx$ respectively.

It is easy to see that
\[
\begin{array}{rl}
k_1-k_2, & \hbox{partial multiplicities, are less than }2,\hbox{ that is, are each units.}\\
k_2-k_3, & \hbox{partial multiplicities, will be less than }3,\hbox{ and therefore either }1\hbox{ or }2\\
& \hbox{in value respectively, and so on till we come to}\\
k_{r-1}-k_r & \hbox{which will severally be between zero and }r-1,\hbox{ and}\\
k_r-0 & \hbox{of values intermediate between zero and }r.
\end{array}
\]

\NFolio{S}{67}Hence there will be
\[
\begin{array}{rcl}
k_1-2k_2+k_3&\hbox{ multiplicities each of the value }&1,\\
k_2-2k_3+k_4&\hbox{ ,,\hspace{4em},,\hspace{4em},, }&2,\\
\cdots\cdots\cdots\cdots\cdots\cdots\cdots&\cdots\cdots\cdots\cdots\cdots\cdots\cdots&\cdots\\
k_{r-1}-2k_r&\ldots\hbox{ of the value }&r-1,\\
\hbox{and}\qquad k_r&\ldots\ldots\ldots\hbox{ of the value }&r.
\end{array}
\]

In place of $fx$ with $\dfrac{dfx}{dx}$ we might employ $\dfrac{dfx}{dx}$ with $\dfrac{d^2fx}{dx^2}$ and so on for the rest; the values of $k_2,k_3\ldots k_r$ will remain unaffected by this change; but the former method would be more expeditious in practice.

The total multiplicity is, of course, $=k_1$.

Suppose now that we propose to ourselves the converse problem to determine the conditions that an algebraic equation may have a given amount of multiplicity distributed in a given manner.

If $h_1,h_2,h_3\ldots h_r$ be used to denote the given number of partial multiplicities which are respectively of the values $1,2,3\ldots r$, it is easy to see that the quantities derived above by $k_1,k_2\ldots k_r$ are respectively equal to
\[
\begin{array}{c}
h_1+2h_2+\cdots+rh_r,\\
h_2+2h_3+\cdots+rh_{r-1}\Sic{18},\\
h_3+2h_4+\cdots+rh_{r-2},\\
\cdots\cdots\cdots\cdots\cdots\\
h_r.
\end{array}
\]

Now from $\dfrac{dfx}{dx}$ having a factor of the degree $k_1$ common with $fx$ we obtain $k_1$ conditions, from $\dfrac{df_1x}{dx}$ having a factor of the degree $k_2$ common with $f_1x$ we obtain $k_2$ more, and so on. So that altogether we obtain in this way
\[
 k_1+k_2+\cdots+k_r \hbox{ conditions.}
\]

But it may easily be seen that the total multiplicity being $k_1$, the number of conditions \emph{need} never to exceed $k_1$ in number, no matter what its distribution may be. Hence, besides the enormous labour of the process, and the extreme complexity of the results, we obtain by this method more equations by far than are necessary, and it requires some caution to know which to reject.

In my forthcoming paper (to appear in \emph{Philosophical Magazine} of next month) I shall show, by a most simple means, how without the use of derived or other subsidiary functions, to obtain the simplest equations of condition which correspond to a given distribution of a given amount of multiplicity.

The total multiplicity, say $m$, being given in as many ways as that number can be broken into parts, so many different systems of $m$ equations can be formed differing each from the other in the dimensions of the terms.

\NFolio{S}{68}These systems may be arranged in order so that each in the series shall imply all those that follow it, and be implied in all those that go before, without the converse being satisfied.

The subject of the unreciprocal implication of systems of equations is a very curious one, upon which the limits assigned to me prevent me from enlarging at present. It is closely connected with a part of the theory of elimination, which, as far as I am aware, has either been overlooked, or has not met with the attention which it deserves; I mean the theory of \emph{Special Factors}.

An \emph{example} may make what I mean by these clear.

Let $C$ be a function (if my reader please) void of $x$, which equivalent to zero implies two given equations in $x$ having a common root.

Let $C$ be rid of all irrelevant factors, that is, let $C$ be the simplest form of the determinant, when the coefficients of the two equations are perfectly independent qualities. Now suppose, as is \emph{quite possible in a variety of ways}, that such relations are instituted between the coefficients alluded to as make $C$ split up into factors, so that $C=L\times M\times N=0$.

Only one of the factors $L,M,N$ will satisfy the condition of the coexistence of the two given equations: the others are clearly, however, not to be confounded with factors of solution, or irrelevant factors, as they are termed, but are of quite a different nature, and enjoy remarkable properties, which point to an enlarged theory of elimination, and constitute what I call special or singular factors.

I shall feel much obliged to any of the readers of your widely circulated Journal, interested in the subject of this paper, who would do me the honour of communicating with me upon it, and especially if they would (between now and the next coming out of the \emph{Magazine}) inform me whether anything, and if so how much, different from what is here stated has been done in the matter of determining the relations between the coefficients of an equation corresponding to a given amount and distribution of multiplicity in its roots.

I ought to add, that my method enables me not merely to determine the conditions of multiplicity, but also to decompose the equations containing multiple roots into others free of multiplicity, that is, to find, \emph{\`a priori}, the values of the several quantities
\[
 \frac{fx\,f_2x}{(f_1x)^2},\quad
 \frac{f_1x\,f_3x}{(f_2x)^2},\quad \ldots,\quad
 \frac{f_{r-1}x}{(f_rx)^2},\quad f_rx.
\]
Moreover, other decompositions, not necessary to be enlarged upon in this place, may be obtained with equal facility.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{14}{1841}{A New and More General Theory of Multiple Roots}
\PaperTitle{\NFolio{S}{69}A New and More General Theory of Multiple Roots}\SourceLine{Philosophical Magazine, XVIII. (1841), pp.~249--254}

I \textsc{shall} begin with developing the theory of polynomials containing perfect \emph{square factors}, one or more.

First, let us proceed to determine the relations which must exist between the coefficients of such polynomials, and afterwards show how they may be broken up into others of an inferior degree.

A parallelogram filled with letters standing in \emph{one} row is intended to express the product of the squared difference of the quantities contained. Thus $\pgram{ab}$ indicates $(a-b)^2$, $\pgram{abc}$ is used to indicate $(a-b)^2(a-c)^2(b-c)^2$, and so forth.

Suppose now that two of the roots $e_1,e_2\ldots e_n$ belonging to the equation $fx=0$ are equal to one another, it is clear that $\pgram{e_1,e_2\ldots e_n}=0$; and moreover is a symmetric function, and can be calculated in terms of the coefficients of $fx$.

Next let us suppose that we have two couples of equals (as for instance $a$ and $b$, two of the roots equal, as also $c$ and $d$ two others), it is clear, that on leaving any one of the roots out, the $(n-1)$ that are left will still contain one equality, and therefore we have
\[
\pgram{e_2,e_3\ldots e_n}=0,\quad
\pgram{e_1,e_3\ldots e_n}=0\ldots
\pgram{e_1,e_2\ldots e_{n-1}}=0.
\]
None of the parallelogrammatic functions above taken \emph{singly}, are symmetric functions of the coefficients, but their sum is; so also is the sum of the product of each into the quantity left out.

Now in general, suppose that the polynomial $fx$ contains $r$ perfect square factors, so that we have $r$ couples of equal roots belonging to the equation $fx=0$, it is clear that $\pgram{e_r,e_{r+1}\ldots e_n}$ and all the other
\[
 \frac{n(n-1)\cdots(n-r+2)}{1\cdot2\cdots(r-1)}
\]
functions of which it is the type are severally zero. Moreover, the sum of
\NFolio{S}{70}these or the sum of the products of each by \emph{any} symmetrical function of the $(r-1)$ letters left out will be a symmetrical function of the coefficients of the powers of $x$ in $fx$. To express now the \emph{affirmative}\footnote{The importance of the restriction hinted at by the use of the word affirmative will appear hereafter.} conditions corresponding to the case of there being $r$ pairs of equal roots, we \emph{might} employ the $r$ equations,
\[
\begin{array}{rcl}
\pgram{e_1,e_2\ldots e_n}&=&0,\\
\Sigma\pgram{e_2,e_1\ldots e_n}\Sic{19}&=&0,\\
\Sigma\pgram{e_3\ldots e_n}&=&0,\\
\cdots\cdots\cdots&&\\
\Sigma\pgram{e_r,e_{r+1}\ldots e_n}&=&0.
\end{array}
\]
But these, except the last, are not the \emph{simplest} that can be employed; that is to say, we can write down $r$ others, the terms of which shall be of lower dimensions in respect to the roots.

Let ${\textstyle\int_{\mu}}$ denote that any rational symmetrical function of the $\mu$th degree is to be taken of the quantities which it precedes.

Then the $r$ equations in question are all contained in the general equation
\[
\Sigma\{{\textstyle\int_{\mu}}(e_1,e_2\ldots e_{r-1})\times
\pgram{e_r,e_{r+1}\ldots e_n}\}=0;
\]
$\mu$ being taken from $0$ up to $(r-1)$ we obtain $r$ equations, which in respect to the roots are respectively of all degrees between
\[
 \frac{n(n-1)\cdots(n-r+2)}{1\cdot2\cdots(r-1)}
 \quad\hbox{and}\quad
 \frac{n(n-1)\cdots(n-r+2)}{1\cdot2\cdots(r-1)}+(r-1)
\]
reckoned inclusively.

Now at this stage it is important to remark that the above $r$ equations, although \emph{necessary}, are not \emph{sufficient}; and indeed, no mere affirmations of equality can be sufficient to ensure there being $r$ pairs of equal roots.

To make this manifest, suppose $r=2$. Then in order that an equation \emph{may} have two pairs of equal roots, we must have by the above formula
\[
 \Sigma\pgram{e_2,e_3\ldots e_n}=0,
 \qquad
 \Sigma\{e_1\pgram{e_2,e_3\ldots e_n}\}=0.
\]

But if instead of there being two perfect square factors there be one perfect \emph{cube} factor in $fx$, it may be shown by the same reasoning as above, that the very same two equations apply. In fact, it may be shown in general that no such equations as those given above can be \emph{affirmed} in consequence of there being an amount $r$ of multiplicity consisting of unit parts which may not be affirmed with equal truth as necessary consequences of the same
\NFolio{S}{71}amount distributed \emph{in any other manner} whatever. How to obtain affirmative equations sufficient as well as necessary (under certain limitations) will appear at the close of this present paper.

It is worthy of being remarked, that if we make ${\textstyle\int_{\mu}}$ denote the sum of the products of the quantities to which it is prefixed, taken $\mu$ and $\mu$ together, the equations of affirmation become identical with those obtained by eliminating between $fx$ and $\dfrac{dfx}{dx}$\footnote{See my note on Sturm's Theorem, \emph{Phil. Mag.}, December, 1839.}.

It can scarcely be doubted that the illustrious Lagrange, had he chosen to perfect the incomplete theory of equal roots given in the \emph{R\'esolution Num\'erique}, by applying to it his own favourite engine of symmetric functions, could scarcely have failed of stumbling by a back passage upon Sturm's memorable theorem.

Let us now proceed to show how a polynomial known to contain one or more perfect square factors may be decomposed.

Let us begin with supposing that it contains but one such factor; so that $fx=\phi x(x-a)^2$.

I shall show how to obtain the equations
\[
 C(x-a)=0,\qquad D\phi x(x-a)=0,\qquad E(x-a)^2=0,\qquad F(\phi x)=0,
\]
each in its lowest terms.

1. To form the equation $Lx+M=0$, where $x=a$, it is easy to see that if we write down in general the expression $(x-e_1)\pgram{e_2,e_3\ldots e_n}$ this will become zero whenever the root $e_1$ left out is not one of the equal roots $(a)$: so that in fact (calling the two equal roots $e_1,e_2$ respectively)
\[
\Sigma\{(x-e_1)\times\pgram{e_2,e_3\ldots e_n}\}
=(x-e_1)\times\pgram{e_2,e_3\ldots e_n}+(x-e_2)\times\pgram{e_1,e_3\ldots e_n},
\]
or simply
\[
=2(x-a)\pgram{e_2,e_3\ldots e_n}.
\]
Hence by making
\[
 x\Sigma\pgram{e_2,e_3\ldots e_n}-
 \Sigma\{e_1\times\pgram{e_2,e_3\ldots e_n}\}=0,
\]
we have an equation for finding the equal roots $e_1,e_2$.

Again, it is easily seen upon the same hypothesis, that
\[
\Sigma\{(x-e_2)(x-e_3)(x-e_4)\cdots(x-e_n)\times\pgram{e_2,e_3\ldots e_n}\}
=2(x-e_2)(x-e_3)\cdots(x-e_n)\times\pgram{e_2,e_3\ldots e_n}.
\]
\NFolio{S}{72}Hence, to form the equation having the same roots as $(x-a)\phi x$, we have only to make
\[
 x^{n-1}\Sigma\pgram{e_2,e_3\ldots e_n}
 -x^{n-2}\Sigma\{(e_2+e_3+\cdots e_n)\times\pgram{e_2,e_3\ldots e_n}\}
 \cdots\cdots
\]
\[
 \pm\Sigma\{(e_2e_3\cdots e_n)\times\pgram{e_2,e_3\ldots e_n}\}=0.
\]

Suppose now in general that we have $r$ perfect square factors, so that
\[
 fx=\phi x(x-a_1)^2(x-a_2)^2\cdots(x-a_r)^2.
\]

To form the equation $C(x-a_1)(x-a_2)\cdots(x-a_r)=0$, we have only to make
\[
 \Sigma\{(x-e_1)(x-e_2)\cdots(x-e_r)\times\pgram{e_{r+1},e_{r+2}\ldots e_n}\}=0.
\]
And to obtain
\[
 D\phi x\times(x-a_1)(x-a_2)\cdots(x-a_r)=0,
\]
we must make
\[
 \Sigma\{(x-e_{r+1})(x-e_{r+2})\cdots(x-e_n)
 \times\pgram{e_{r+1},e_{r+2}\ldots e_n}\}=0.
\]

The theory of perfect square factors is not yet complete until it has been shown how to obtain constructively $\phi x$, and, as analogy suggests, the complementary part $D'(x-a_1)^2(x-a_2)^2\cdots(x-a_r)^2$, each in its lowest terms. To effect the latter it might be said that it is only necessary to take the square of $C(x-a_1)(x-a_2)\cdots(x-a_r)$. It is true the polynomial so formed would contain every pair of equal factors, but not in the lowest terms as regards the coefficients (as we shall presently show).

To solve this last part of the problem, let it be agreed that two rows of letters inclosed in a parenthesis shall indicate the product of the squares of the differences got by subtracting each in the row from each in the other, so that
\[
 \rowparen{a}{b}=(a-b)^2,
 \quad
 \rowparen{a}{b,c}=(a-b)^2(a-c)^2,
 \quad
 \rowparen{a,b}{c,d}=(a-c)^2(a-d)^2(b-c)^2(b-d)^2.
\]

Let us begin with supposing that $fx$ has one pair only of equal roots; to form the simplest quadratic equation containing this pair, write down
\[
 (x-e_1)(x-e_2)\times\pgram{e_3,e_4\ldots e_n}
 \times\rowparen{e_1,e_2}{e_3,e_4\ldots e_n}.
\]

Now if $e_1$ and $e_2$ are the two equal roots in question neither of the multipliers of $(x-e_1)(x-e_2)$ vanishes.

If $e_1$ and $e_2$ are neither of them equal roots $\pgram{e_3,e_4\ldots e_n}=0$.

If one of the two only belong to the pair of equal roots
\[
 \rowparen{e_1,e_2}{e_3,e_4\ldots e_n}=0.
\]

\NFolio{S}{73}Hence it is clear that
\[
\Sigma\left\{(x-e_1)(x-e_2)\times\pgram{e_3,e_4\ldots e_n}
 \times\rowparen{e_1,e_2}{e_3,e_4\ldots e_n}\right\}=0
\]
is the equation desired.

In like manner if there be $r$ pairs of equal roots the equation of the $(2r)$th degree which contains them all may be written
\[
\Sigma\left\{(x-e_1)(x-e_2)\cdots(x-e_{2r})
\times\pgram{e_{2r+1}\ldots e_n}
\times\rowparen{e_1,e_2,\ldots,e_{2r}}{e_{2r+1},\ldots,e_n}\right\}=0.
\]

The coefficient of $x^{2r}$ in this equation is clearly of
\[
 (n-2r)(n-2r-1)+4r(n-2r),
\]
that is, of $(n+2r-1)(n-2r)$ dimensions. The coefficient of $x^r$ in the equation which contains the $r$ equal roots unyoked together is of $(n-r)(n-r-1)$ dimensions, and consequently the coefficient of $x^{2r}$ in the square of this equation would be of $2(n-r)(n-r-1)$ dimensions, that is, would be $n^2+6r^2-(4r+1)n$ dimensions higher than needful.

Finally, to obtain an equation clear of \emph{simple} as well as double appearances of the equal roots, we have only to write the complementary form
\[
\Sigma\left\{(x-e_{2r+1})(x-e_{2r+2})\cdots(x-e_n)
\times\pgram{e_{2r+1}+e_n}
\times\rowparen{e_1,e_2,\ldots,e_{2r}}{e_{2r+1},\ldots,e_n}\right\}\Sic{20}=0.
\]

Let us, now that we are more familiarized with the notation essential to this method, revert to the question with which we set out, and endeavour to obtain $r$ such equations as shall imply \emph{unambiguously} the existence of $r$ pairs of equal roots.

The existence of $r$ such pairs enables us to assert the following disjunctive proposition, which cannot be asserted when the \emph{same amount} of multiplicity is distributed in any other way.

To wit, on selecting any $r$ roots out of the entire number, either these $r$ will all be found again in those that are left, \emph{or} those that are left will contain \emph{inter se}, one repetition at least; so that except on the latter supposition any $(r-1)$ may be absolutely sunk out of those that are left, and there will still be \emph{one} root common to the $(n-2r+1)$ remaining, and to the $r$ originally selected to be left out.

Wherefore calling the roots $e_1,e_2\ldots e_n$, and giving $\mu$ any value whatever, we have
\[
\Sigma\left\{{\textstyle\int_{\mu}}(e_1,e_2\ldots e_r)
 \times \pgram{e_{r+1},e_{r+2}\ldots e_n}
 \times \Sigma\rowparen{e_1,e_2\ldots e_r}{e_{2r},e_{2r+1}\ldots e_n}
 \right\}=0.
\]

\NFolio{S}{74}Hence the simplest distinctive equations indicative of the existence of $r$ pairs of equal roots are to be found by putting $\mu$ equal in succession to all values from $0$ up to $(r-1)$.

For instance, if we require that an equation of the seventh degree shall have three pairs of equal roots, we need only to call the seven roots respectively $a,b,c,d,e,f,g$, and then our type equation becomes
\[
\begin{aligned}
\Sigma\biggl\{ {\textstyle\int_{\mu}}(a,b,c)\times \pgram{d,e,f,g}\times
\biggl\{&\rowparen{d,e}{a,b,c}+\rowparen{d,f}{a,b,c}+\rowparen{d,g}{a,b,c}\\
&+\rowparen{e,f}{a,b,c}+\rowparen{e,g}{a,b,c}+\rowparen{f,g}{a,b,c}\biggr\}\biggr\}=0.
\end{aligned}
\]

From this it appears that the $r$ distinctive equations for $r$ pairs of equal roots are of different dimensions from the $r$ general or overlying ones corresponding to the multiples $r$, anyhow distributed; the lowest of the latter being of $(n-r+1)(n-r)$, the lowest of the former of
\[
 (n-r)(n-r-1)+2r(n-2r+1),
\]
that is, of $n(n-1)-3r(n-1)$\Sic{21} dimensions. In general we shall find that the more unequally distributed the multiplicity may be the lower are the dimensions of the distinctive equations, and are accordingly lowest when the multiplicity is absolutely undistributed\footnote{It must not, however, be overlooked, that the equations above given, although decisive as to the existence of $r$ pairs of equal roots \emph{when} the multiplicity is known to be not greater than $r$, do not enable us to affirm with certainty their existence when this limitation is absent: for should the multiplicity exceed $r$, then inevitably (no matter how it may be distributed) $\pgram{e_{r+1},e_{r+2}\ldots e_n}$ is always zero, and consequently nullifies each term of every one of the equations in question. In fact (repugnant as it may appear to be to the ordinary assumptions of analytical reasoning), it is not possible to express with \emph{absolute} unambiguity the conditions of there being a multiplicity $(r)$ distributed in any assigned manner by means of $r$ \emph{affirmative equations alone}.}.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{15}{1841}{On a Linear Method of Eliminating between Double, Treble, and other Systems of Algebraic Equations}
\PaperTitle{On a Linear Method of Eliminating between Double, \emph{Treble}, and other Systems of Algebraic Equations}\SourceLine{Philosophical Magazine, XVIII. (1841), pp.~425--435}

\Cen{\NFolio{S}{75}\scshape Part I.\quad Binary Systems.}

\textsc{Let} $U$ and $V$ be two integer complete homogeneous functions of $x$ and $y$, one of the $m$th, the other of the $n$th degree; and let it be required to express the condition of the coexistence of the two equations $U=0$, $V=0$ by means of the equation $C=0$, where $C$ is free from all appearances of $x$ or $y$.

This equation, according to the system of notation developed in a preceding paper, and which has been since adopted and sanctioned by the high authority of M.~Cauchy, I call the final derivative: the quantity $C$ is designated the final derivee: and it is our present object to show how this may be obtained in a \emph{prime} form, that is to say, divested of irrelevant factors: in this state it must consist of terms, each containing $m+n$ letters, of which $n$ belong to the coefficients of $U$, and $m$ to those of $V$.

Of course in applying this rule it is to be understood that every combination of powers in $U$ or $V$ has a single letter prefixed for its coefficient, and that in the final derivee powers are represented by repetitions of the same character.

Every term in $U$ or $V$ being of the form $Cx^py^q$, $x^py^q$ is called an argument, $C$ its prefix.

Assume two integer positive numbers $r$ and $r'$, and also two others $s$ and $s'$, such that $r+r'=n-1$, $s+s'=m-1$, and form from $U=0$, $V=0$ two new equations,
\[
 x^r y^{r'}U=0,\qquad x^s y^{s'}V=0.
\]
Such equations are termed the augmentatives of the two given ones respectively; also $x^r y^{r'}U$ and its fellow are termed the augmentees of $U$ and $V$.

\NFolio{S}{76}$r$ and $r'$ are termed the indices of augmentation belonging to $U$, $s$ and $s'$ the same belonging to $V$.

Finally, it will be useful hereafter to call the given polynomials $U$ and $V$ themselves the proposees, and the given equations which assert their nullity, the propositive equations, or, briefly, the propositives.

Now as many augmentees of either proposee can be formed as there are ways of stowing away between two lockers (vacancies admissible) a number of things equal to the index of the other\footnote{``Tot Augmenta utriusvis ex \ae quationibus propositis formari possunt quot modi sint inter duo receptacula (utrivis vel ambobus omnino vacare licet) rerum, quarum numerus indicem alterius \ae quat, distributionem faciendi.''}; hence we shall have $n$ augmentees of $U$, and $m$ of $V$: thus there will be $m+n$ augmentatives each of the degree $m+n-1$, and the number of arguments is clearly $m+n$ also, so that they can be eliminated linearly, and the final derivee thus found, containing $m+n$ letters (properly aggregated) in each term, will be in its prime form, that is, incapable of further reduction, and void of irrelevant factors.

It is worthy of remark, that the final derivee obtained by arranging in square battalion the prefixes of the augmentees, permuting the rows or columns, and reading off diagonal products, affected each with the proper sign (according to the well known rule of Duality), will not only be free from factorial irrelevancy, but also of linear redundancy, which latter term I use to signify the reappearance of the same combination of prefixes, sometimes with positive and sometimes with negative signs: furthermore, it follows obviously from the nature of the process that no numerical quantity in the final derivee will be greater than the higher of the indices of the two given polynomials.

\Cen{\scshape Part II.\quad Ternary Systems.}

\Cen{\scshape Case A.\quad \emph{Indices all equal.}}

\Cen{\itshape Method 1.}

Let there be now three proposees, $U$, $V$, $W$, integer complete homogeneous functions of $x,y,z$, each of the degree $n$: let
\[
 r+r'+r''=n-1,
 \qquad s+s'+s''=n-1,
 \qquad t+t'+t''=n-1,
\]
\[
 x^r y^{r'}z^{r''}U,
 \qquad x^s y^{s'}z^{s''}V,
 \qquad x^t y^{t'}z^{t''}W,
\]
will, as above, be called the augmentees of $U$, $V$, $W$, and every other part of the notation previously described is to be preserved.

\NFolio{S}{77}Suppose now
\[
 U=0,\qquad V=0,\qquad W=0,
\]
we shall have as many augmentative equations formed from each proposee as there are ways of stowing away $n$ things between \emph{three} lockers (vacancies admissible)\footnote{See for Latin translation the preceding note.}, that is, $n\dfrac{n+1}{2}$ of each kind; in all, therefore, $3\dfrac{n(n+1)}{2}$, and every one of these will be of the degree $2n-1$, so that the number of arguments to be eliminated is equal to the number of ways of stowing away $2n-1$ things between three lockers (empty ones counting), that is
\[
 \frac{2n(2n+1)}{2}.
\]

As yet, then, we have not \emph{enough} equations for eliminating these linearly.

Make, however,
\[
 \alpha+\beta+\gamma=n+1,
\]
and write
\[
\begin{aligned}
 U&=x^\alpha F+y^\beta F'+z^\gamma F''=0,\\
 V&=x^\alpha G+y^\beta G'+z^\gamma G''=0,\\
 W&=x^\alpha H+y^\beta H'+z^\gamma H''=0,
\end{aligned}
\]
it will always be possible to make the multipliers of $x^\alpha$, $y^\beta$, $z^\gamma$ integer functions: for if we look to any argument in $U$, $V$, or $W$, it is of the form $x^a y^b z^c$, and one of the letters $a,b,c$ must be \emph{not less} than its correspondent $\alpha,\beta,\gamma$, for otherwise $a+b+c$ would be not greater than $\alpha+\beta+\gamma-3$, that is, $n$ would be not greater than $(n+1)-3$, or $n-2$, which is absurd: if now any one, as $a$, be equal to or greater than $\alpha$, it may be made to supply an integer part to the multiplier of $x^\alpha$.

Here it may be asked what is to be done with such terms as $Kx^a y^b z^c$, when two letters $a,b$ are each not less than their correspondents $\alpha,\beta$: the answer is, such terms may be made to enter under the multiplier of $x^\alpha$, or of $x^\beta$\Sic{22}, or to supply a part to both in any proportion at pleasure\footnote{The prefixes of any such terms (say $K$) may be conceived as made up of two parts, an arbitrary constant, as $e$ and $(K-e)$; $e$ will disappear spontaneously from the final derivee.}.

From the equations above we get, by linear elimination,
\[
 FG'H''+GH'F''+HF'G''-GF'H''-HG'F''-FH'G''=0.
\]
This may be denoted thus: $\Pi(\alpha,\beta,\gamma)=0$, which equation I call a \emph{secondary} derivative, and the left side of it a \emph{secondary} derivee; $\alpha,\beta,\gamma$ may likewise be termed the indices of derivation (as $r,s,t$, \&c. are of augmentation).

Now since $\alpha+\beta+\gamma=n+1$, it is clear that the index of $\Pi(\alpha,\beta,\gamma)$ is always $n+n+n-(n+1)$; that is, $2n-1$.

\NFolio{S}{78}1st. Let any two of the indices of derivation be taken zero, then it is easily seen that all the terms in $\Pi(\alpha,\beta,\gamma)$ vanish, and consequently the secondary derivative equations obtained upon this hypothesis become mere identities, and are of no use.

2nd. Let any \emph{one} of them become zero.

It is manifest, from the doctrine of simple equations, that $\Pi(\alpha,\beta,\gamma)$ may be made equal to
\[
 \left\{\lambda U+\mu V+\nu W\right\}\frac{1}{x^\alpha},
\]
or
\[
 \left\{\lambda' U+\mu' V+\nu' W\right\}\frac{1}{x^\beta},
\]
or
\[
 \left\{\lambda'' U+\mu'' V+\nu'' W\right\}\frac{1}{x^\gamma}\Sic{23},
\]
upon the understanding that
\[
\begin{array}{lll}
 \lambda=G'H''-G''H',& \mu=H'F''-H''F',& \nu=F'G''-F''G',\\[0.25em]
 \lambda'=G''H-GH'',& \mu'=H''F-HF'',& \nu'=F''G-FG'',\\[0.25em]
 \lambda''=GH'-G'H,& \mu''=HF'-H'F,& \nu''=FG'-F'G.
\end{array}
\]

The three rows of coefficients will be respectively of the degrees
\[
 (n-\beta)+(n-\gamma),\qquad (n-\gamma)+(n-\alpha),\qquad (n-\alpha)+(n-\beta).
\]

Thus if any one of the indices $\alpha,\beta,\gamma$ be zero, $\Pi(\alpha,\beta,\gamma)$ becomes identical with $\lambda^{?} U+\mu^{?} V+\nu^{?} W$\Sic{24}, where the multipliers of $U,V,W$ are of $2n-(\alpha+\beta+\gamma)$ dimensions, that is of $(n-1)$ dimensions, and may accordingly be put under the form
\[
 \Sigma A x^r y^{r'}z^{r''}U+
 \Sigma B x^s y^{s'}z^{s''}V+
 \Sigma C x^t y^{t'}z^{t''}W,
\]
that is to say, becomes a \emph{linear function} of the augmentatives, and therefore if combined with them in the process of linear elimination would \emph{give rise} to the identity $0=0$.

Hence we must reject all such secondary derivatives as have zero for one of the indices of derivation. But all others, it may be shown, will be \emph{linearly} independent of one another, and of the augmentees previously found. Hence, besides $3\dfrac{n(n+1)}{2}$ equations of augment of the degree $2n-1$, we shall have of the same degree so many equations of derivation as there are ways of stowing away between three lockers $(n+1)$ things, under the condition that no locker shall ever be left \emph{empty}, that is $\dfrac{n(n-1)}{2}$\footnote{Vide page 76 for the Latin version.}.

Thus, then, in all we have
\[
 n\frac{n-1}{2}+3\frac{n(n+1)}{2}=\frac{2n(2n+1)}{2}
\]
equations, which is exactly equal to the number of arguments to be eliminated. Hence
\NFolio{S}{79}the final derivee can be obtained by the usual explicit rule of permutation, and moreover will be \emph{its lowest form}, for it will contain in each term $\dfrac{n(n+1)}{2}$ prefixes belonging to the augmentatives of $U$, and a like number pertaining to those of $V$ and of $W$, as well as $n\dfrac{n-1}{2}$ belonging to the secondary derivatives, each prefix in any one of which is triliteral, containing a prefix drawn out of those belonging to each of the proposees.

Thus every member containing $n\dfrac{n+1}{2}+n\dfrac{n-1}{2}$, that is $n^2$ of the original prefixes belonging to $U,V,W$, singly and respectively, the final derivee evolved by this process will be in its lowest terms; as was to be proved.

\Cen{\scshape Case A.\quad \emph{Indices all equal.}}

\Cen{\itshape Method 2.}

It is remarkable that we may vary the method just given by making
\[
 r+r'+r''=n-2,
 \qquad s+s'+s''=n-2,
 \qquad t+t'+t''=n-2.
\]

The augmentatives will thus be of the degree $2n-2$.

Furthermore, we must make $\alpha+\beta+\gamma=n+2$. It will still be possible to satisfy by integer multipliers the equations
\[
\begin{aligned}
 U&=x^\alpha F+y^\beta F'+z^\gamma F'',\\
 V&=x^\alpha G+y^\beta G'+z^\gamma G'',\\
 W&=x^\alpha H+y^\beta H'+z^\gamma H'',
\end{aligned}
\]
[these it will be useful in future to term the \emph{equations}, $x^\alpha$, $y^\beta$, $z^\gamma$ being the \emph{arguments}, and $F,G,H$, \&c. the \emph{factors} of decomposition] for otherwise calling the indices of $x,y,z$ in any original argument $a,b,c$, their sum or $n$ would be not greater than $(n+2)-3$, that is $(n-1)$, which is absurd.

For the same reasons as in the last case no index of augmentation must be made zero: the degree of each will be $(n-\alpha)+(n-\beta)+(n-\gamma)$, that is $(2n-2)$, and their number $\dfrac{(n+1)n}{2}$; the number of augmentatives will be $\dfrac{3(n-1)n}{2}$ linearly uninvolved, each of the degree $2n-2$, and therefore containing $\dfrac{(2n-1)2n}{2}$ arguments.

Now
\[
 \frac{(n+1)n}{2}+\frac{3(n-1)n}{2}=\frac{(2n-1)2n}{2}.
\]

\NFolio{S}{80}Hence the final derivee may be found, and it will be in its \emph{lowest terms}, for every member will contain $\dfrac{3(n-1)n}{2}$ letters due to the augmentative, and $\dfrac{3(n+1)n}{2}$ due to the partial derivative equations; in all then there will be $3n^2$ letters in each term.

This second method being applied to three quadratic equations of the most general form, leads to the problem of eliminating between six simple equations which lies within the limits of practical feasibility, and it is my intention to register the final derivee upon the pages of some one of our scientific Transactions as a standing monument for the guidance of hereafter coming explorers\footnote{Elimination between \emph{two} quadratics leads to a final derivee made up of \emph{seven} terms only; the final derivee of \emph{three} quadratics is made up of at least several \emph{thousand}; nay, I believe I may safely say, several \emph{myriads} of terms!}.

\Cen{\scshape Scholium to Case A.}

If we attempt to carry forward these processes to quaternary systems, it becomes necessary to make
\[
 \alpha+\beta+\gamma+\delta=(r-2)n+1
\]
or else
\[
 \alpha+\beta+\gamma+\delta=(r-2)n+2,
\]
where $r$ is the number of proposees.

Now if the factors in the equations of decomposition are all integer, one of the indices of derivation must be not greater than the corresponding index in any of the original arguments, which may easily be shown to be always impossible for a system of equations, \emph{complete} in \emph{all} their terms, whenever their number $r$ is greater than three, if $\alpha+\beta+\gamma+\delta=(r-2)n+2$; but if $\alpha+\beta+\gamma+\delta=(r-2)n+1$ only possible for the case of $n=2$.

\Cen{\scshape Particular method applicable to \emph{four Quadratics}.}

Let $U=0$, $V=0$, $W=0$, $Z=0$, be four quadratic equations existing between $x,y,z,t$.

Make
\[
\begin{array}{llll}
 xU=0,& xV=0,& xW=0,& xZ=0,\\
 yU=0,& yV=0,& yW=0,& yZ=0,\\
 zU=0,& zV=0,& zW=0,& zZ=0,\\
 tU=0,& tV=0,& tW=0,& tZ=0.
\end{array}
\]

\NFolio{S}{81}Also write
\[
\begin{aligned}
 U&=x^2F+yF'+zF''+tF'''=0,\\
 V&=x^2G+yG'+zG''+tG'''=0,\\
 W&=x^2H+yH'+zH''+tH'''=0,\\
 Z&=x^2K+yK'+zK''+tK'''=0.
\end{aligned}
\]

By eliminating linearly we get
\[
 \Sigma\{F\Sigma G'(H''K'''-H'''K'')\}=0,
\]
which will be of the third degree, since the factors represented by the \emph{unmarked} letters $F,G,H,K$ are of zero, and all the rest of \emph{unit} dimensions.

Similarly we may obtain other equations, so that besides the \emph{sixteen} augmentatives already written down, we have four secondary derivatives, namely,
\[
 \Pi(2\,111)=0,
 \qquad \Pi(12\,11)=0,
 \qquad \Pi(11\,21)=0,
 \qquad \Pi(111\,2)=0.
\]
Thus we have \emph{twenty} equations and as many arguments to eliminate, since a perfect cubic function of four letters contains twenty terms.

The final derivee will contain $16+4\cdot4$ letters, that is 32, 8 or $2^3$ belonging to each system of original prefixes in each member, and will therefore be in its lowest terms: for one of the canons of form teaches us, \emph{\`a priori}, that every member of the derivee deduced from any number of assumed equations must contain in each member as many prefixes belonging to one equation of the system as there are units in the product of the indices of all the rest taken together.

\Cen{\scshape Corollary to Case A.}

Either of the two methods given as applicable to this case enables us to determine integer values of $X,Y,Z$, which shall satisfy the equation
\[
 XU+YV+ZW=Fx^p y^q z^r,
\]
where $F$ is the final derivee and $p+q+r=3n-2$. For by the doctrine of simple equations we know how to express $F$ in terms of the linear functions, out of which it is obtained by permutation, that is we are able to assign values of $A,B,C$, and their antitypes, as also of $L$ and its antitype, which shall satisfy the equation
\[
\begin{aligned}
 &\Sigma(Ax^r y^{r'}z^{r''}U)+\Sigma(Bx^s y^{s'}z^{s''}V)+\Sigma(Cx^t y^{t'}z^{t''}W)\\
 &\hspace{5em}+\Sigma\{L\Pi(\alpha,\beta,\gamma)\}=Fx^f y^g z^h,
\end{aligned}\tag{1}
\]
where $A,B,C$, as well as $L$ and all the quantities formed after them, are made up of integer combinations of the original prefixes.

Now the functions $\Pi(\alpha,\beta,\gamma)$ may be expressed in three ways in terms of $U,V,W$, as has been already shown.

\NFolio{S}{82}We may therefore suppose these functions to be divided into three groups, and make
\[
 \Sigma L\Pi(\alpha\beta\gamma)=
 \Sigma\frac{QU+Q'V+Q''W}{x^\alpha}
 +\Sigma\frac{RU+R'V+R''W}{x^\beta}
 +\Sigma\frac{SU+S'V+S''W}{x^\gamma}\Sic{25}. \tag{2}
\]
And it is evident that the equations (1) and (2) lead immediately to the equation
\[
 XU+YV+ZW=Fx^{a+f}y^{b+g}z^{c+h},
\]
if we call $a,b,c$ the \emph{greatest values} attributed respectively to $\alpha,\beta,\gamma$.

Now if we suppose the first method to be followed,
\[
 f+g+h=2n-1.
\]
And it will always be possible to make $a,b,c$ of what values we please \emph{subject} to the condition of $a+b+c=n-1$; for \emph{one} at least of the indices of derivation in $\Pi(\alpha,\beta,\gamma)$ must be not greater than its correspondent among $a,b,c$; otherwise $\alpha+\beta+\gamma$ would be not less than $(a+b+c)+3$; but
\[
 \alpha+\beta+\gamma=n+1
 \qquad
 a+b+c=n-1,
\]
which is absurd.

Hence we can satisfy $XU+YV+ZW=Fx^p y^q z^r$, $p,q,r$ being subject to the condition of $p+q+r=3n-2$, but otherwise arbitrary.

Moreover, we can \emph{not} do so if $p+q+r$ be \emph{less} than $3n-2$, for that would require $a+b+c$ to be less than $n-1$. Now if two of the indices of derivation, as $\alpha$ and $\beta$, be made equal to $a+1$, $b+1$ respectively, the third $\gamma=(n+1)-(a+b+2)=(n-1)-(a+b)$, and is therefore greater than $c$: so that $\alpha+\beta+\gamma$ for this case becomes greater than $a+b+c$, and the method falls to the ground.

In fact, I have discovered a theorem which lets me know this, \emph{\`a priori}, a law which serves as a staff to guide my feet from falling into error in devising linear methods of solution, and the importance of which all candid judges who have studied the general theory of elimination cannot fail to recognize. To wit, if $X_1,X_2,X_3\ldots X_n$ be $n$ integer complete polynomial functions of $n$ letters $x_1,x_2\ldots x_n$, and severally of the degree $b_1,b_2,b_3\ldots b_n$; then it is always possible to satisfy the identity
\[
 P_1X_1+P_2X_2+P_3X_3+\cdots+P_nX_n=F x_1^{\alpha_1}x_2^{\alpha_2}x_3^{\alpha_3}\cdots x_n^{\alpha_n},
\]
\NFolio{S}{83}if $\alpha_1+\alpha_2+\alpha_3+\cdots+\alpha_n$ be equal to or greater than $b_1+b_2+b_3+\cdots+b_n-n+1$, but otherwise \emph{not}\footnote{Hence it is apparent, that in applying the method of multipliers, a curious and important distinction exists between the cases of there being two equations, and there being a greater number to eliminate from: for in the first case the element of arbitrariness needs never to appear; in the \emph{latter} it cannot possibly be excluded from appearing in the multipliers.

This will explain how it comes to pass that the method of the text may be employed to give \emph{various} solutions of the $XU+YV+ZW=Fx^p y^q z^r$; thus not only can $p,q$ and $r$ be variously made up of $(f+a)$, $(g+b)$, $(h+c)$, but also $\Pi(\alpha,\beta,\gamma)$ when two of the indices ($\alpha,\beta$ suppose) are each not greater than the assigned greatest values $a,b$ may be made to figure indifferently either under the form
\[
\frac{\lambda U+\mu V+\nu W}{x^\alpha}\quad\text{or that of}\quad
\frac{\lambda' U+\mu' V+\nu' W}{x^\beta}\Sic{26}.
\]}.

This again is founded immediately upon a simple proposition, of which I have obtained a very interesting and instructive demonstration, shortly to appear, and which may be enumerated thus: ``\emph{The number of augmentees of the same degree that can be formed, linearly independent of one another, out of any number of polynomial functions of as many variables, may be either equal to or less than the number of distinct arguments contained in such augmentees, but \emph{never} greater. The latter will be the case when the index of the augmentees diminished by unity is less than the sum of the indices of the original unaugmented polynomials each so diminished; the former, when the aforesaid index is equal to or greater than the aforesaid sum.}''

To return to the particular case of finding $X,Y,Z$ to satisfy
\[
 XU+YV+ZW=Fx^p y^q z^r.
\]

This has been already done according to the first method; if we employ the \emph{second} method of elimination we shall have
\[
 f+g+h=2n-2.
\]
But, now since $\alpha+\beta+\gamma=n+2$, we shall easily see by the same method as above, that the least value of $a+b+c$ \{where $a,b,c$ denote respectively the greatest values of $\alpha,\beta,\gamma$, appearing in the denominator of the fractional \emph{forms} used to express $\Pi(\alpha,\beta,\gamma)$\}, will be one greater than before, or $n$; so that $f+g+h+a+b+c$ will still be equal to $3n-2$, as we might, \emph{\`a priori}, by virtue of our rule, have been assured.

\Cen{\scshape Ternary Systems.}

\Cen{\scshape Case B.\quad \emph{Two of the indices equal; the third \emph{less} by a unit.}}

Let $U=0$, $V=0$, $W=0$, be the three given equations severally of the degree $n,n,(n-1)$.

\NFolio{S}{84}Make
\[
 r+r'+r''=n-2,
 \qquad s+s'+s''=n-2,
 \qquad t+t'+t''=n-1,
\]
by multiplying $U$ into $x^r y^{r'}z^{r''}$, $V$ into $x^s y^{s'}z^{s''}$, $W$ into $x^t y^{t'}z^{t''}$, we obtain augmentees each of the same, namely, the $(2n-2)$th degree.

The number of these is
\[
 \frac{(n-1)n}{2}+\frac{(n-1)n}{2}+\frac{n(n+1)}{2}.
\]

Again, make
\[
 \alpha+\beta+\gamma=n+1.
\]

It will still be possible, as before, to form equations of decomposition in which $x^\alpha$, $y^\beta$, $z^\gamma$ are the arguments, and affected with \emph{integer} factors. For if we look to $W$ \emph{even}, all its arguments are of the form $x^a y^b z^c$, where $a+b+c=(n-1)$, and each of these cannot be less than its correspondent, for that would be to say that $(n-1)$ is not greater $(n+1)-3$, \emph{\`a fortiori}, $U$ and $V$ can be decomposed in the manner described. Thus, then, we shall obtain as many secondary derivees as in the last case (Method 1), that is, $\dfrac{n(n-1)}{2}$ \{since $\alpha+\beta+\gamma$ is still equal to $(n+1)$\}, as before. Moreover, each of these will be of $(n-\alpha)+(n-\beta)+(n-1-\gamma)$, that is of $2n-2$ dimensions.

Altogether, therefore, we have
\[
 \left\{\frac{(n-1)n}{2}+\frac{(n-1)n}{2}+\frac{n(n+1)}{2}\right\}+\frac{(n-1)n}{2}
\]
linear independent equations of the degree $2n-2$, and the number of arguments to eliminate is $\dfrac{(2n-1)2n}{2}$. Now these two numbers are equal.
Thus we obtain a final derivee containing of $U$'s coefficients $\dfrac{(n-1)n}{2}+\dfrac{(n-1)n}{2}$, an equal number of $V$'s, but of $W$'s $\dfrac{n(n+1)}{2}+\dfrac{(n-1)n}{2}$; now $n(n-1)$, $n(n-1)$ and $n^2$ exactly express the number that ought to appear of each of these respectively: hence the final derivee is clear \emph{of irrelevant factors}.

\Cen{\scshape Ternary Systems.}

\Cen{\scshape Case C.\quad \emph{Two of the indices equal; the third one \emph{greater} by a unit.}}

Here, calling $n$ the highest index, the augmentees must each be made of the degree $(2n-3)$, their number will evidently be
\[
 \frac{(n-2)(n-1)}{2}+\frac{(n-1)n}{2}+\frac{(n-1)n}{2},
\]
\NFolio{S}{85}making the sum of the indices of derivation now, as before, equal to $(n+1)$; it will be still possible to form integer equations of decomposition, which will give rise to augmentatives of the degree $(n-\alpha)+(n-1)-\beta+(n-1)-\gamma$, that is, of $(2n-3)$ dimensions. The total number of equations, what with augmentatives and secondary derivatives, will be
\[
\begin{aligned}
&\left\{\frac{(n-2)(n-1)}{2}+\frac{(n-1)n}{2}+\frac{(n-1)n}{2}\right\}
+\frac{n(n-1)}{2}\\
&\qquad=\frac{4n^2-4n+2}{2}\Sic{27}
=\frac{(2n-2)(2n-1)}{2},
\end{aligned}
\]
that is, is equal to the exact number of distinct arguments contained between them.

Also the final derivative will contain in each member
\[
 \frac{(n-2)(n-1)}{2}+\frac{n(n-1)}{2},
\]
that is, $(n-1)(n-1)$, letters belonging to the first equation, and
\[
 \frac{(n-1)n}{2}+\frac{n(n-1)}{2},
\]
that is, $n(n-1)$ belonging to those of the second and of the third, and will therefore be in its \emph{lowest terms}.

\Cen{\scshape Corollary to Cases B and C.}

It is not necessary, after all that has been already said, to do more than just point out that the processes applicable to these cases enable us to determine $X,Y,Z$, which satisfy the equation
\[
 XU+YV+ZW=Fx^f y^g z^h,
\]
where
\[
 f+g+h=3n-3 \quad\text{for Case B,}
\]
and
\[
 f+g+h=3n-4 \quad\text{for Case C.}
\]

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{16}{1842}{Memoir on the Dialytic Method of Elimination. Part I}
\PaperTitle{Memoir on the Dialytic Method of Elimination. Part I}\SourceLine{Philosophical Magazine, XXI. (1842), pp.~534--539\footnotemark{}}

\footnotetext{Reprinted from \emph{Proc. Roy. Irish Acad.}, Vol.~\textsc{ii}. (1840--1844), p.~130.}

\NFolio{S}{86}\textsc{The} author confines himself in this part to the treatment of two equations, the final and other derivees of which form the subject of investigation.

The author was led to reconsider his former labours in this department of the general theory by finding certain results announced by M.~Cauchy in \emph{L'Institut}, March Number of the present year, which flow as obvious and immediate consequences from Mr Sylvester's own previously published principles and method.

Let there be two equations in $x$,
\[
\begin{aligned}
 U&=ax^n+bx^{n-1}+cx^{n-2}+ex^{n-3}+\&c.=0,\\
 V&=\alpha x^m+\beta x^{m-1}+\gamma x^{m-2}+\&c.=0,
\end{aligned}
\]
and let $n=m+\iota$, where $\iota$ is zero or any positive value (as may be).

Let any such quantities as $x^rU$, $x^sV$, be termed augmentatives of $U$ or $V$.

To obtain the derivee of a degree $s$ units lower than $V$, we must join $s$ augmentatives of $U$ with $s+\iota$ of $V$. Then out of $2s+\iota$ equations
\[
\begin{gathered}
 x^0U=0,\quad x^1U=0,\quad x^2U=0,\ldots\ldots x^{s-1}U=0,\\
 x^0V=0,\quad x^1V=0,\quad x^2V=0,\ldots\ldots x^{\iota+s-1}V=0,
\end{gathered}
\]
we may eliminate linearly $2s+\iota-1$ quantities.

Now these equations contain no power of $x$ higher than $m+\iota+s-1$; accordingly, all powers of $x$, superior to $m-s$, may be eliminated, and the derivee of the degree $(m-s)$ obtained in its prime form.

Thus to obtain the final derivee (which is the derivee of the degree zero), we take $m$ augmentatives of $U$ with $n$ of $V$, and eliminate $(m+n-1)$ quantities, namely,
\[
 x,\quad x^2,x^3,\ldots\ldots\ \text{up to }x^{m+n-1}.
\]

\NFolio{S}{87}This process, founded upon the dialytic principle, admits of a very simple modification. Let us begin with the case where $\iota=0$, or $m=n$. Let the augmentatives of $U$ be termed $U_0,U_1,U_2,U_3,\ldots$ and of $V$, $V_0,V_1,V_2,V_3,\ldots$, the equations themselves being written
\[
\begin{aligned}
 U&=ax^n+bx^{n-1}+cx^{n-2}+\&c.\\
 V&=a'x^n+b'x^{n-1}+c'x^{n-2}+\&c.
\end{aligned}
\]
It will readily be seen that
\[
\begin{gathered}
 a'U_0-aV_0,\\
 (b'U_0-bV_0)+(a'U_1-aV_1),\\
 (c'U_0-cV_0)+(b'U_1-bV_1)+(a'U_2-aV_2),\ \&c.
\end{gathered}
\]
will be each linearly independent functions of $x,x^2,\ldots x^{m-1}$, no \emph{higher} power of $x$ remaining. Whence it follows, that to obtain a derivee of the degree $(m-s)$ in its prime form, we have only to employ the $s$ of those which occur first in order, and amongst them eliminate $x^{m-1}$, $x^{m-2},\ldots x^{m-s+1}$. Thus, to obtain the \emph{final} derivee, we must make use of $n$, that is, the entire number of them.

Now, let us suppose that $\iota$ is not zero, but $m=n-\iota$. The equation $V$ may be conceived to be of $n$ instead of $m$ dimensions, if we write it under the form
\[
 0x^n+0x^{n-1}+0x^{n-2}+\cdots+0x^{m+1}+\alpha x^m+\beta x^{m-1}+\&c.=0,
\]
and we are able to apply the same method as above; but as the first $\iota$ of the coefficients in the equation above written are zero, the first $\iota$ of the quantities
\[
 (a'U_0-aV_0),\qquad (b'U_0-bV_0)+(a'U_1-aV_1),\quad \&c.
\]
may be read simply
\[
 -aV_0,\qquad -bV_0-aV_1,
 \qquad -cV_0-bV_1-aV_2,\quad \&c.
\]
and evidently their office can be supplied by the simple augmentatives themselves,
\[
 V_0=0,\qquad V_1=0,\qquad V_2=0\ldots V_{\iota-1}=0;
\]
and thus $\iota$ letters, which otherwise would be \emph{irrelevant}, fall out of the several derivees.

The author then proceeds with remarks upon the general theory of simple equations, and shows how by virtue of that theory his method contains a solution of the identity
\[
 X_rU+Y_rV=D_r,
\]
where $D_r$ is a derivee of the $r$th degree of $U$ and $V$, and accordingly, $X_r$ of the form
\[
 \lambda+\mu x+\nu x^2+\cdots+\theta x^{m-r-1},
\]
and $Y_r$ of the form
\[
 l+mx+\cdots+tx^{n-r-1},
\]
\NFolio{S}{88}and accounts \emph{\`a priori} for the fact of not more than $(n-r)$ simple equations being required for the determination of the $(m+n-2r)$ quantities $\lambda,\mu,\nu$, \&c. $l,m,n$, \&c., by exhibiting these latter as \emph{known} linear functions of no more than $(n-r)$ unknown quantities left to be determined.

Upon this remarkable relation may be constructed a method well adapted for the expeditious computation of numerical values of the different derivees.

He next, as a point of curiosity, exhibits the values of the secondary functions,
\[
\begin{gathered}
 a'U_0-aV_0,\\
 b'U_0-bV_0+a'U_1-aV_1,\\
 c'U_0-cV_0+b'U_1-bV_1+a'U_2-aV_2,\quad \&c.
\end{gathered}
\]
under the form of symmetric functions of the roots of the equations $U=0$, $V=0$, by aid of the theorems developed in the London and Edinburgh \emph{Philosophical Magazine}, December 1839, and afterwards proceeds to a more close examination of the final derivee resulting from two equations each of the same (any given) degree.

He conceives a number of cubic blocks each of which has two numbers, termed its \emph{characteristics}, inscribed upon one of its faces, upon which the value of such a block (itself called an \emph{element}) depends.

For instance, the value of the \emph{element}, whose \emph{characteristics} are $r,s$, is the difference between two products: the one of the coefficient $r$th in order occurring in the polynomial $U$, by that which comes $s$th in order in $V$; the other product is that of the coefficient $s$th in order of the polynomial $U$, by that $r$th in order of $V$; so that if the degree of each equation be $n$, there will be altogether $\frac12 n(n+1)$ such elements.

The blocks are formed into squares or flats (\emph{plafonds}) of which the number is $\dfrac{n}{2}$ or $\dfrac{n+1}{2}$, according as $n$ is even or odd. The first of these contains $n$ blanks in a side, the next $(n-2)$, the next $(n-4)$, till finally we reach a square of four blocks or of one, according as $n$ is even or odd. These flats are laid upon one another so as to form a regularly ascending pyramid, of which the two diagonal planes are termed the planes of separation and symmetry respectively. The former divides the pyramid into two halves, such that no element on the one side of it is the same as that of any block in the other. The plane of symmetry, as the name denotes, divides the pyramid into two exactly \emph{similar} parts; it being a rule, that \emph{all elements lying in any given line of a square (plafond) parallel to the plane of separation are identical}; moreover, the sum of the characteristics is the same, for \emph{all} elements lying \emph{anywhere} in a \emph{plane} parallel to that of separation.

\NFolio{S}{89}All the terms in the final derivee are made up by multiplying $n$ elements of the pile together, under the sole restriction, that no two or more terms of the said product shall lie in any one plane out of the two \emph{sets} of planes perpendicular to the sides of the squares. The \emph{sign} of any such product is determined by the places of either set of planes parallel to a side of the squares and to one another, in which the elements composing it may be conceived to lie.

The author then enters into a disquisition relating to the \emph{number} of terms which will appear in the final derivee, and concludes this first part with the statement of two general canons, each of which affords as many tests for determining whether a prepared combination of coefficients can enter into the final derivee of any number of equations as there are units in that number, but so connected as together only to afford double that number, \emph{less} one, of independent conditions.

The first of these canons refers simply to the number of letters drawn out of \emph{each of the given equations} (supposed homogeneous); the second to what he proposes to call the \emph{weight} of every term in the derivee in respect to \emph{each of the variables} which are to be eliminated.

The author subjoins, for the purpose of conveying a more accurate conception of his Pyramid of derivation, examples of the mode in which it is constructed.

\begin{center}
\begin{minipage}[t]{.44\linewidth}
\centering
When $n=1$ there is one flat, viz.\par\medskip
\begin{tabular}{|c|}\hline
$1,\ 2$\\ \hline
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{.52\linewidth}
\centering
When $n=2$ there is one flat, viz\Sic{28}.\par\medskip
\begin{tabular}{|c|c|}\hline
$2,\ 3$&$2,\ 4$\\ \hline
$2,\ 4$&$3,\ 4$\\ \hline
\end{tabular}
\end{minipage}\par\bigskip
\begin{minipage}[t]{.44\linewidth}
\centering
Let $n=3$, there will be two flats:\par\medskip
\begin{tabular}{|c|}\hline
$2,\ 3$\\ \hline
\end{tabular}\par\medskip
\begin{tabular}{|c|c|c|}\hline
$1,\ 2$&$1,\ 3$&$1,\ 4$\\ \hline
$1,\ 3$&$1,\ 4$&$2,\ 4$\\ \hline
$1,\ 4$&$2,\ 4$&$3,\ 4$\\ \hline
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{.52\linewidth}
\centering
Let $n=4$, there will still be two flats only:\par\medskip
\begin{tabular}{|c|c|}\hline
$2,\ 3$&$2,\ 4$\\ \hline
$2,\ 4$&$3,\ 4$\\ \hline
\end{tabular}\par\medskip
\begin{tabular}{|c|c|c|c|}\hline
$1,\ 2$&$1,\ 3$&$1,\ 4$&$1,\ 5$\\ \hline
$1,\ 3$&$1,\ 4$&$1,\ 5$&$2,\ 5$\\ \hline
$1,\ 4$&$1,\ 5$&$2,\ 5$&$3,\ 5$\\ \hline
$1,\ 5$&$2,\ 5$&$3,\ 5$&$4,\ 5$\\ \hline
\end{tabular}
\end{minipage}
\end{center}

\NFolio{S}{90}Let $n=5$, there will be three flats:
\[
%
\]

Let $n=6$, there will be three flats:
\begingroup\[
%
\]
\endgroup

Thus the work of computation reduces itself merely to calculating $n\dfrac{n+1}{2}$ elements, or the $n(n+1)$ cross-products out of which they are constituted, and combining them factorially after that law of the pyramid, to which allusion has been already made.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{17}{1844}{Elementary Researches in the Analysis of Combinatorial Aggregation}
\PaperTitle{\NFolio{S}{91}Elementary Researches in the Analysis of Combinatorial Aggregation}\SourceLine{Philosophical Magazine, XXIV. (1844), pp.~285--296}

\textsc{The} ensuing inquiries will be found to relate to combination-systems, that is, to combinations viewed in an aggregative capacity, whose species being given, we shall have to discover rules for ranging or evolving them in classes amenable to certain prescribed conditions. The question of numerical amount will only appear incidentally, and never be made the primary object of investigation\footnote{The present theory may be considered as belonging to a part of mathematics which bears to the combinatorial analysis much the same relation as the geometry of position to that of measure, or the theory of numbers to computative arithmetic; number, place, and combination (as it seems to the author of this paper) being the three intersecting but distinct spheres of thought to which all mathematical ideas admit of being referred.}.

The number of things combined will be termed the modulus of the system to which they belong. The elements taken singly, or combined in twos, threes, \&c., will be denominated accordingly the monadic, duadic, triadic elements, or simply the monads, duads, or triads of the system.

Let us agree to denote by the word syntheme\footnote{From $\sigma\grave{\upsilon}\nu$ and $\tau\acute{\iota}\theta\eta\mu\iota$.} any aggregate of combinations in which all the monads of a given system appear once, and once only.

It is manifest that many such synthemes totally diverse in every term may be obtained for a given system to any modulus, and for any order of combination.

Let us begin with considering the case of duad synthemes. Take the modulus 4 and call the elements $a,b,c,d$.

\[(ab,cd),\qquad (ac,bd),\qquad (ad,cb)\]
constitute three perfectly independent synthemes, and these three synthemes include between them all the duad elements, so that no more independent synthemes can be obtained from them.
\NFolio{S}{92}Again, let $a,b,c,d,e,f$ be the monads; we can write down five independent synthemes, to wit,
\[
\left.\begin{array}{lll}
ab,& cd,& ef\\
ad,& cf,& eb\\
ac,& de,& fb\\
af,& bd,& ce\\
ae,& df,& bc
\end{array}\right\}.
\]

We can write no more than these without repeating duads which have already appeared\footnote{Such an \emph{aggregate} of synthemes may be therefore termed a Total.}.

We propose to ourselves this problem:---\emph{A system to any even}\footnote{The modulus must be even, as otherwise it is manifest no single syntheme can be formed. We shall before long extend the scope of our inquiry so as to take in the case of odd moduli.} \emph{modulus being given, to arrange the whole of its duads}\footnote{Triadic systems will be treated of hereafter.} \emph{in the form of synthemes}; or in other words, \emph{to evolve a Total of duad synthemes to any given even modulus}\footnote{It is scarcely necessary to advert here to the fact of the problem being in general indeterminate and admitting of a great variety of solutions.

When the modulus is four there is only one synthematic arrangement possible, and there is no indeterminateness of any kind; from this we can infer, \emph{à priori}, the reducibility of a biquadratic equation; for using $\phi,f,F$ to denote rational symmetrical forms of function, it follows that
\[
F\left\{\begin{array}{l}
f\{\phi(a,b),\phi(c,d)\}\\
f\{\phi(a,c),\phi(b,d)\}\\
f\{\phi(a,d),\phi(b,c)\}
\end{array}\right\}
\]
is itself a rational symmetric function of $a,b,c,d$.
Whence it follows that if $a,b,c,d$ be the roots of a biquadratic equation, $f\{\phi(a,b),\phi(c,d)\}$ can be found by the solution of a cubic: for instance, $(a+b)\times(c+d)$ can be thus determined, whence immediately the sum of any two of the roots comes out from a quadratic equation.

To the modulus 6 there are fifteen different synthemes capable of being constructed; at first sight it might be supposed that these could be classed in natural families of three or of five each, on which supposition the equation of the sixth degree could be depressed; but on inquiry this hope will prove to be futile, not but what natural affinities do exist between the totals; but in order to separate them into families each will have to be taken twice over, or in other words, the fifteen synthemes to modulus 6 being reduplicated subdivide into six natural families of five each. Again, it is true that the triads to modulus 6 (just like the duads to modulus 4) admit of being thrown into but one synthematic total, but then this will contain ten synthemes, a number greater than the modulus itself.}.

When the modulus is odd, as before remarked, the formation of a duad syntheme is of course impossible, for any number of duads must necessarily contain an even number of monadic elements; but there is nothing to prevent us from forming in \emph{all} cases what may be termed a bisyntheme or diplotheme, that is, an aggregate of combinations, where each element occurs twice and no more.

For instance, if the elements be called after the letters of the alphabet, we have
\[
\tworow{ab,\ bc,\ cd,\ de,\ ea}{ac,\ ce,\ eb,\ bd,\ da},
\]
the bisynthematic total to modulus 5; and in
\NFolio{S}{93}like manner
\[
\left.\begin{array}{lllllll}
ab,&bc,&cd,&de,&ef,&fg,&ga\\
ac,&ce,&eg,&gb,&bd,&df,&fa\\
ad,&dg,&gc,&cf,&fb,&be,&ea
\end{array}\right\}\text{ the total to modulus }7.
\]

In general, if $n$ be the modulus, the number of duads is $n\dfrac{n-1}{2}$; $n$ being even, $\dfrac{n}{2}$ duads go to each syntheme, and therefore the total contains $(n-1)$ of these. If $n$ be odd, then, since always $n$ duads go to a bisyntheme, the number of such in the total is $\dfrac{n-1}{2}$.

Before proceeding to the solution of the problem first proposed, let us investigate the theory of diplothematic arrangement. Here we shall find another term convenient to employ. By a cyclotheme, I designate a fixed arrangement of the elements in one or more circles, in which, although for typographical purposes they are written out in a straight line, the last term is to be viewed as contiguous and antecedent to the first; the recurrence may be denoted by laying a dot upon the two opened ends of the circle; $\dotter a.b.c.d.\dotter e$ will thus denote a cyclotheme to modulus 5; $\dotter a.b.c.d.e.f.g.h.\dotter k$ the same to modulus 9; so also is $\dotter a.b.c,\ \dotter d.e.f,\ \dotter g.h.\dotter k$ a cyclotheme of another species to the same modulus. In general the number of terms will be alike in each division of a cyclotheme.

Now it is evident that every cyclotheme, on taking together the elements that lie in conjunction, may be developed into a diplotheme. Thus
\[
\dotter1.2.\dotter3 = 12,23,31,
\]
\[
\dotter1.2.3.\dotter4 = 12,23,34,41,
\]
\[
(\dotter1.2.\dotter3;\ \dotter4.5.\dotter6;\ \dotter7.8.\dotter9)
=
\left(\begin{array}{lll}
12,&23,&31\\
45,&56,&64\\
78,&89,&97
\end{array}\right).
\]
Hence we shall derive a rule for throwing the duads of any system into bisynthemes.

Let $m=3$, we have simply $\dotter a b\dotter c$,
\[
\begin{array}{rcl}
m=5,\ \text{we write}&& \dotter a.b.c.d.\dotter e,\\
&& \dotter a.c.e.b.d,
\end{array}
\]
the second being derived from the first by omitting every alternate term; similarly below, the lines are derived each from its antecedent.
\[
\begin{array}{rcl}
m=7,\ \text{we have}&& \dotter a.b.c.d.e.f.\dotter g,\\
&& \dotter a.c.e.g.b.d.\dotter f,\\
&& \dotter a.e.b.f.c.g.\dotter d.
\end{array}
\]

\NFolio{S}{94}A very little consideration will serve to prove that in this way, $m$ being a \emph{prime number}, $\dfrac{m-1}{2}$ cyclothemes may be formed, such that no element will ever be found more than once in contact on either side with any other; whence the rule for obtaining the diplothematic total to any prime-number modulus is apparent.

For example, to modulus 7 the total reads thus:---
\[
\left.\begin{array}{rlllllll}
\text{1st.}&ab,&bc,&cd,&de,&ef,&fg,&ga\\
\text{2nd.}&ac,&ce,&eg,&gb,&bd,&df,&fa\\
\text{3rd.}&ae,&eb,&bf,&fc,&cg,&gd,&da
\end{array}\right\},
\]
and no more remains to be said on this special case.

Let us now return to the theory of even moduli, and show how to apply what has been just done to constructing a synthematic total to a modulus which is the double of a prime number.

Suppose the modulus to be six, the number of synthemes is five. Let the six elements, $a,b,c,d,e,f$, be taken in three parts, so that each part contains two of them; let these parts be called $A,B,C$, where $A$ denotes $ab$, $B,cd$, and $C,ef$.

Now the duads will evidently admit of a distinction into two classes, those that lie in one part, and those that lie between two; thus $ab,cd,ef$ will be each \emph{unipartite} duads, the rest will be \emph{bipartite}.

The unipartite duads may be conveniently formed into a syntheme by themselves; it only remains to form the four remaining bipartite duad synthemes.

Write the parts in cyclothematic order, as below:
\[
\dotter A B\dotter C.
\]
It will be observed that each part may be written in two positions; thus
\[
\begin{array}{rclcccl}
A&\text{ may be expressed by }&\begin{matrix}a\\ b\end{matrix}&\text{ or by }&\begin{matrix}b\\ a\end{matrix},\\[0.7em]
B&\text{,,\qquad,,}&\begin{matrix}c\\ d\end{matrix}&\text{,,}&\begin{matrix}d\\ c\end{matrix},\\[0.7em]
C&\text{,,\qquad,,}&\begin{matrix}e\\ f\end{matrix}&\text{,,}&\begin{matrix}f\\ e\end{matrix}.
\end{array}
\]
Now we may form a cyclic table of positions as below:
\[
\begin{array}{ccc}
\dotter A& B& \dotter C\\ \hline
1&1&1\\
1&2&2\\
2&1&2\\
2&2&1
\end{array}
\]
\NFolio{S}{95}Here the numbers in each horizontal line denote the synchronic positions of the parts.

On inspection it will be discovered that $A$ will be found in each of its two positions, with $B$ in each of its two; similarly $B$ with $C$, and $C$ with $A$. In fact the four permutations, 11, 12, 21, 22, occur, though in different orders, in any two assigned vertical columns.

Now develope the preceding table, and we have
\[
\begin{array}{llll}
\dotter ac\dotter e&\dotter ad\dotter f&\dotter bc\dotter f&\dotter bd\dotter e,\\
bdf&bce&ade&acf;
\end{array}
\]
and these being read off (the \emph{superior} of each antecedent with the \emph{inferior} of each consequent\footnote{Any other \emph{fixed} order of successive conjunction would answer equally well.}) must manifestly give the four independent bipartite synthemes which we were in quest of, \emph{videlicet}
\[
(ad,cf,eb),\qquad (ac,de,fb),\qquad (bd,ce,fa),\qquad (bc,df,ea);
\]
these four, together with the syntheme first described $(ab,cd,ef)$, constitute a duad synthematic total to modulus 6.

Before proceeding further let us take occasion to remark that the foregoing table of positions may evidently be extended to any odd number of terms by repetition of the second and third places, as seen in the annexed tables of position.
\[
\begin{array}{l@{\qquad}l}
\dotter1.1.1.1.\dotter1&\dotter1.1.1.1.1.1.\dotter1,\\
\dotter1.2.2.2.\dotter2&\dotter1.2.2.2.2.2.\dotter2\footnotemark,\\
\dotter2.1.2.1.\dotter2&\dotter2.1.2.1.2.1.\dotter2,\\
\dotter2.2.1.2.\dotter1&\dotter2.2.1.2.1.2.\dotter1.
\end{array}
\]
\footnotetext{It will not fail to be borne in mind that in operating with these tables only \emph{contiguous} elements are taken in conjunction: the first with the second, the second with the third, the third with the fourth, \&c., and the last with the first; no two terms but such as lie together are in any manner conjugated with one another.}

Now let 10 be the modulus.

As before divide the elements into five parts, which call $A,B,C,D,E$.

The unipartite duads fall into a single syntheme; the eight remaining bipartite synthemes may be found as follows:---

Arrange in cyclothemes $\left(\dfrac{n-1}{2}\text{ in number}\right)$ the odd modulus system $A,B,C,D,E$. We have thus
\[
\dotter A B C D\dotter E,
\qquad
\dotter A C E B\dotter D.
\]

\NFolio{S}{96}Let each cyclotheme be taken in the four positions given in the table above, we have thus $2\times4$, that is, eight arguments.
\[
\begin{array}{llll}
\dotter a b c d\dotter e\,.& \dotter a\beta\gamma\delta\dotter\epsilon\,.& \dotter\alpha b\gamma d\dotter\epsilon\,.& \dotter\alpha\beta c\delta\dotter e,\\
\alpha\beta\gamma\delta\epsilon,& \alpha bcde,& a\beta c\delta e,& ab\gamma d\epsilon,\\
\dotter a c e b\dotter d\,.& \dotter a\gamma\epsilon\beta\dotter\delta\,.& \dotter\alpha c\epsilon b\dotter\delta\,.& \dotter\alpha\gamma e\beta\dotter d,\\
\alpha\gamma\epsilon\beta\delta,& \alpha cebd,& a\gamma e\beta d,& ac\epsilon b\delta.
\end{array}
\]
And each of these arguments will furnish one bipartite syntheme, by reading off, as before, the \emph{superior} of each antecedent with the \emph{inferior} of each consequent; and the least reflection will serve to show that the same duad can never appear in two distinct arguments.

In like manner, if the modulus be 14 and seven parts be taken, the bipartite synthemes, twelve in number, may be expressed symbolically thus:
\[
\left\{\begin{array}{l}
\dotter1.1.1.1.1.1.\dotter1\\
+\dotter1.2.2.2.2.2.\dotter2\\
+\dotter2.1.2.1.2.1.\dotter2\\
+\dotter2.2.1.2.1.2.\dotter1
\end{array}\right\}
\times
\left\{\begin{array}{l}
\dotter A.B.C.D.E.F.\dotter G\\
+\dotter A.C.E.G.B.D.\dotter F\\
+\dotter A.E.B.F.C.G.\dotter D
\end{array}\right\}.
\]
Nay more, from the above table, if we agree to name the elements
\[
\begin{array}{cc}
A_1&B_1\\ A_2&B_2
\end{array},\quad \&c.,
\]
we can at once proceed to calculate each of the twelve synthemes in question by an easy algorithm. For instance,
\[
(\dotter1.2.2.2.2.2.\dotter2)\times(\dotter A.C.E.G.B.D.\dotter F)
=(A_1C_1,C_2E_1,E_2G_1,G_2B_1,B_2D_1,D_2F_1,F_2A_2).
\]
And again
\[
(\dotter2.1.2.1.2.1.\dotter2)\times(\dotter A.E.B.F.C.G.\dotter D)
= A_2E_2,E_1B_1,B_2F_2,F_1C_1,C_2G_2,G_1D_1,D_2A_1;
\]
each figure occurring once unchanged as an antecedent and once changed as a consequent.

If it were thought worth while it would not be difficult, by using numbers instead of letters, to obtain a general analytical formula, from which all similarly constituted synthemes to any modulus might be evolved.

But the rule of proceeding must be now sufficiently obvious; the modulus being $2p$, we divide the elements into $p$ classes; these may be arranged into $\dfrac{p-1}{2}$ distinct forms of cyclothematic arrangement, and each of the cyclothemes taken in four positions, thus giving $4\times\dfrac{p-1}{2}$, that is, $2p-2$ bipartite synthemes, the whole number that can be formed to the given modulus $2p$.

\NFolio{S}{97}I shall now proceed to the theory of bipartite synthemes to the modulus $2m\times p$, by which it is to be understood that we have $p$ parts each containing $2m$ terms, and $p$ is at present supposed to be a prime number; the total number of synthemes to the modulus $2mp$ being $2mp-1$, and $2m-1$ of these evidently being capable of being made unipartite; the remainder, $2mp-2m$, that is, $(p-1)2m$, will be the number of bipartites to be obtained\footnote{In general, if there be $\pi$ parts of $\mu$ terms each, and $\mu\pi$ be even, the number of bipartite synthemes is $(\pi-1)\mu$, as is easily shown from dividing the whole number of bipartite duads by the semi-modulus.}:
\[
2m(p-1)=\frac{p-1}{2}\times 4m;
\]
$\dfrac{p-1}{2}$ denotes the total number of cyclothemes to modulus $p$; $4m$, as will be presently shown, the number of lines or syzygies in the \emph{Table of position}.

To fix our ideas let the modulus be $4\times3$, and let $A,B,C$ be three parts:
\[
\left.\begin{array}{llll}
a_1&a_2&a_3&a_4\\
b_1&b_2&b_3&b_4\\
c_1&c_2&c_3&c_4
\end{array}\right\}\text{ their constituents respectively.}
\]
Give a \emph{fixed} order to the constituents of each part, then each of them may be taken in four positions; thus $A$ may be written
\[
\begin{array}{llll}
a_1&a_2&a_3&a_4,\\
a_2&a_3&a_4&a_1,\\
a_3&a_4&a_1&a_2,\\
a_4&a_1&a_2&a_3.
\end{array}
\]
Assume some particular position for each, as, for instance,
\[
\begin{array}{lll}
a_1&b_1&c_1,\\
a_2&b_2&c_2,\\
a_3&b_3&c_3,\\
a_4&b_4&c_4,
\end{array}
\]
and read off by coupling the first and third vertical places of each antecedent with the second and fourth respectively of each consequent; we have accordingly,
\[
a_1b_2,\ b_1c_2,\ c_1a_2,
\qquad
 a_3b_4,\ b_3c_4,\ c_3a_4.
\]
It is apparent that the same combinations will recur if any two contiguous parts revolve simultaneously through two steps; or in other words, that $A_rB_s=A_{r+2}B_{s+2}$, where $\mu$ is any number, odd or even\Sic{29}.

\NFolio{S}{98}Symbolically speaking, therefore, as regards our table of position,
\[
r:s=r+2:s+2,
\]
or more generally,
\[
=r+2\pm4i:s+2\pm4i.
\]
So that
\[
\begin{array}{ll@{\qquad}ll}
1:1=3:3,&2:1=4:3,\\
1:2=3:4,&2.2=4:4,\\
1:3=3.1,&2.3=4:1,\\
1:4=3.2,&2.4=4:2.
\end{array}
\]
There are therefore no more than eight independent unequivalent permutations to every pair of parts. Now inspect the following table of position:---
\[
\begin{array}{cc}
\dotter1.1.\dotter1,&\dotter2.1.\dotter2,\\
1.2.3,&2.2.4,\\
1.3.2,&2.3.1,\\
1.4.4,&2.4.3.
\end{array}
\]

It will be seen that in the first and second, second and third, third and first places, all the eight independent permutations occur under different \emph{names}; the law of formation of such and similar tables will be explained in due time; enough for our present object to see how, by means of this table, we are able to obtain the bipartite synthemes to the given modulus $4\times3$; the number according to our formula is $2\times4\times\dfrac{3-1}{2}=8$, and they may be denoted symbolically as follows:---
\[
(\dotter A.B.\dotter C)
\left(\begin{array}{l}
1.1.1+1.2.3+1.3.2+1.4.4\\
+2.1.2+2.2.4+2.3.1+2.4.3
\end{array}\right).
\]
Each of the eight terms connected by the sign of $+$ gives a distinct syntheme; for example, let us operate on
\[
\dotter A.B.\dotter C\times(2.3.1).
\]
$2.3.1$ denotes $2.3,\ 3.1,\ 1.2$.
\[
\begin{array}{l}
2.3\text{ gives rise to }2(3+1)+(2+2).(3+3)=2.4+4.2.\\
3.1\text{ gives rise to }3(1+1)+(3+2).(1+3)=3.2+1.4.\\
1.2\text{ gives rise to }1(2+1)+(1+2).(2+3)=1.3+3.1.
\end{array}
\]

The syntheme in question is therefore
\[
A_2B_4,\ A_4B_2,\ B_3C_2,\ B_1C_4,\ C_1A_3,\ C_3A_1,
\]
and so on for all the rest, the rule being that
\[
r:s=r(s+1)+(r+2)(s+3).
\]

\NFolio{S}{99}Now, as before, it is evident that if we look only to contiguous terms, the above table of position may be extended to any number of odd terms, simply by repetition of the second and third figures in each syzygy; and hence the rule for obtaining the bipartite synthemes to the modulus $4\times p$ is apparent. For instance, let $p=7$, there will be $8\times\dfrac{7-1}{2}$, that is, $8\times3$ of them denoted as follows:---
\[
\left\{\begin{array}{l}
\dotter A.B.C.D.E.F.\dotter G\\
+\dotter A.C.E.G.B.D.\dotter F\\
+\dotter A.E.B.F.C.G.\dotter D
\end{array}\right\}
\times
\left\{\begin{array}{l}
1.1.1.1.1.1.1+2.1.2.1.2.1.2\\
+1.2.3.2.3.2.3+2.2.4.2.4.2.4\\
+1.3.2.3.2.3.2+2.3.1.3.1.3.1\\
+1.4.4.4.4.4.4+2.4.3.4.3.4.3
\end{array}\right\}.
\]
As an example of the mode of development, let us take the term
\[
\dotter A.E.B.F.C.G.\dotter D\times \dotter2.4.3.4.3.4.\dotter3,
\]
\[
\dotter2.4.3.4.3.4.\dotter3=(2:4,\ 4:3,\ 3:4,\ 4:3,\ 3:4,\ 4:3,\ 3:2)
\]
\[
=\left(\left.\begin{array}{r}2.1\\+4.3\end{array}\right\}
\left.\begin{array}{r}4.4\\+2.2\end{array}\right\}
\left.\begin{array}{r}3.1\\+1.3\end{array}\right\}
\left.\begin{array}{r}4.4\\+2.2\end{array}\right\}
\left.\begin{array}{r}3.1\\+1.3\end{array}\right\}
\left.\begin{array}{r}4.4\\+2.2\end{array}\right\}
\left.\begin{array}{r}3.3\\+1.1\end{array}\right\}\right),
\]
\[
\dotter A.E.B.F.C.G.\dotter D=A.E,\ E.B,\ B.F,\ F.C,\ C.G,\ G.D,\ D.A,
\]
and the product
\[
=\left(\begin{array}{lllllll}
A_2E_1,&E_4B_4,&B_3F_1,&F_4C_4,&C_3G_1,&G_4D_4,&D_3A_3\\
A_4E_3,&E_2B_2,&B_1F_3,&F_2C_2,&C_1G_3,&G_2D_2,&D_1A_1
\end{array}\right).
\]

Let the modulus be $6\times3$; as before, give a \emph{fixed} cyclic order to the constituents of each part, and each will admit of being exhibited in six positions.

Write similarly as before,
\[
\begin{array}{lll}
\dotter a_1&b_1&\dotter c_1,\\
a_2&b_2&c_2,\\
a_3&b_3&c_3,\\
a_4&b_4&c_4,\\
a_5&b_5&c_5,\\
a_6&b_6&c_6,
\end{array}
\]
and take the odd places of each antecedent with the even places of each consequent; it will now be seen that
\[
r:s=r+2:s+2=r+4:s+4,
\]
and the number of independent permutations is $\dfrac{6.6}{3}=2.6$; and so in general, if there be $2m$ constituents in a part, the number of independent permutations is
\[
\frac{2m.2m}{\dfrac{m}{2}}=4m\Sic{30}.
\]

\NFolio{S}{100}The rule for the formation of the table will be apparent on inspection. I suppose only three parts, as the rule may always be extended to any number by reiteration of the second and third terms. The table will be found to resolve itself naturally into four parts, each containing $m$ lines.

Let $m=1$, we have
\[
\begin{array}{cc}
1.1.1&2.1.2\\
1.2.2&2.2.1
\end{array}
\]
$m=2$, we have
\[
\begin{array}{cc}
1.1.1&2.1.2\\
1.2.3&2.2.4\\
1.3.2&2.3.1\\
1.4.4&2.4.3
\end{array}
\]
$m=3$, we have
\[
\begin{array}{cc}
1.1.1&2.1.2\\
1.2.3&2.2.4\\
1.3.5&2.3.6\\
1.4.2&2.4.1\\
1.5.4&2.5.3\\
1.6.6&2.6.5
\end{array}
\]
$m=4$, we have
\[
\begin{array}{cc}
1.1.1&2.1.2\\
1.2.3&2.2.4\\
1.3.5&2.3.6\\
1.4.7&2.4.8\\
1.5.2&2.5.1\\
1.6.4&2.6.3\\
1.7.6&2.7.5\\
1.8.8&2.8.7
\end{array}
\]
So that $x$, going through all its values from 1 to $m$, the general expression for the four parts is
\[
\Sigma\left\{\begin{array}{l}
1.x(2x-1)+1(m+x)2x\\
+2.x.2x+2(m+x)(2x-1)
\end{array}\right\}.
\]
To show the use of this formula, let us suppose that we have seven parts, each containing ten terms, the general expression for the bipartite duad synthemes is
\[
\left\{\begin{array}{l}
\dotter A.B.C.D.E.F.\dotter G\\
+A.C.E.G.B.D.F\\
+A.E.B.F.C.G.D
\end{array}\right\}
\times \Sigma
\left\{\begin{array}{l}
1.x(2x-1)x(2x-1)x(2x-1)\\
+2.x.2x.x.2x.x.2x\\
+1(5+x)2x(5+x)2x(5+x)2x\\
+2(5+x)(2x-1)(5+x)(2x-1)(5+x)(2x-1)
\end{array}\right\}.
\]

\NFolio{S}{101}Make, for example, $x=3$, one of the synthemes in question out of the twelve corresponding to this value will be
\[
A.C.E.G.B.D.F\times 2.3.6.3.6.3.6.
\]
Here
\[
A.C.E.G.B.D.F = AC,\ CE,\ EG,\ GB,\ BD,\ DF,\ FA,
\]
\[
\dotter2.3.6.3.6.3.\dotter6=
\]
\[
\left.\begin{array}{r}=2.4\\+4.6\\+6.8\\+8.10\\+10.2\end{array}\right\}
\left.\begin{array}{r}3.7\\+5.9\\+7.1\\+9.3\\+1.5\end{array}\right\}
\left.\begin{array}{r}6.4\\+8.6\\+10.8\\+2.10\\+4.2\end{array}\right\}
\left.\begin{array}{r}3.7\\+5.9\\+7.1\\+9.3\\+1.5\end{array}\right\}
\left.\begin{array}{r}6.4\\+8.6\\+10.8\\+2.10\\+4.2\end{array}\right\}
\left.\begin{array}{r}3.7\\+5.9\\+7.1\\+9.3\\+1.5\end{array}\right\}
\left.\begin{array}{r}6.3\\+8.5\\+10.7\\+2.9\\+4.1\end{array}\right\}
\]
and the product
\[
\begin{array}{lllllll}
= A_2C_4,&C_3E_7,&E_6G_4,&G_3B_7,&B_6D_4,&D_3F_7,&F_6A_3\\
\quad A_4C_6,&C_5E_9,&E_8G_6,&G_5B_9,&B_8D_6,&D_5F_9,&F_8A_5,\\
&\&c.&&\&c.&&\&c.
\end{array}
\]

To \emph{prove} the rule for the table of formation, it will be sufficient to show that no two contiguous duads ever contain the same or \emph{equivalent} permutations; the equation of equivalence it will be remembered is
\[
r:s=r+2i\pm2m:s+2i\pm2m.
\]
Now, as regards the first and second terms, it is manifest that $1:x$ cannot be equivalent, either to $1:x'$ nor to $2:x$, nor to $2:x'$, where $x'$ is any number differing from $x$.

Similarly, as regards the last and first terms, $x:1$ cannot be equivalent to $x':1$, nor to $x:2$, nor to $x':2$; therefore there is no danger as far as the first term is concerned, either as antecedent or consequent.

Again, it is clear that $x:(2x-1)$ cannot interfere with $x':2x'$, nor $(m+x):2x$ with $(m+x'):(2x'-1)$; neither can $(2x-1):x$ with $2x':x'$, nor $2x:(m+x)$ with $(2x'-1):(m+x')$.

Again, if possible, let
\[
x:(2x-1)=(m+x'):(2x'-1);
\]
then
\[
m+x'-x=2i,
\]
and
\[
2x'-2x=2i,
\]
therefore
\[
2m=2i,
\]
or
\[
m=i,
\]
which is impossible, since $+i$ is\Sic{31} the difference between two indices, each less than $m$.

\NFolio{S}{102}Similarly,
\[
m+x:2x\text{ cannot }=x':2x',
\]
and \emph{vice vers\^a} with the terms changed
\[
2x:(m+x)\text{ cannot }=2x':x',
\]
and
\[
(2x-1):x\text{ cannot }=(2x'-1):(m+x'),
\]
which proves the rule for the table of formation.

So much for the bipartite duad synthemes. As regards the unipartite synthemes little need be said, for every part may be treated as a separate system, and as each will produce an equal number of synthemes, these being taken one with another, will furnish just as many unipartite synthemes of the whole system as there are synthemes due to each part. Thus then the synthematic resolution of the modulus $2m\times p$ may be made to depend on the synthematization of $2m$ and the cyclothematization of $p$. This has been already shown (whatever $m$ may be) for the case of $p$ being a prime number; but I proceed now to extend the rule to the more general case of $p$ being any number whatever.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{18}{1844}{On the Existence of Absolute Criteria for Determining the Roots of Numerical Equations}
\PaperTitle{\NFolio{S}{103}On the Existence of Absolute Criteria for Determining the Roots of Numerical Equations}\SourceLine{Philosophical Magazine, XXV. (1844), pp.~442--445}

I \textsc{wish} to indicate in this brief notice a fact which I believe has escaped observation hitherto, that there exist, certainly in some cases, and probably in all, infallible criteria for determining whether a given equation has all its roots rational or not.

In the equation of the second degree it is enough, in order that this may be the case, that the expression for the square of the difference of the roots shall be a perfect square; in other words, if $x^2-px+q=0$ have its roots \emph{rational}, $p^2-4q$ must be not only a \emph{positive} number (the condition of the roots being real), but that number must also be a complete square. In this case it is further evident that $p$ must be either prime to $q$, or if not, the greatest common measure of $p^2$ and $q$ must be a perfect square; but this condition is contained in the former, which is a sufficient criterion in itself.

If we now consider the equation of the third degree,
\[
x^3-px^2+qx-r=0,
\]
one condition is, that the product of the squared differences shall be a perfect square; in other words, the equation cannot have all its roots rational unless
\[
p^2q^2-4q^3-18pqr-4p^3r-27r^2\Sic{32}
\]
be a positive square number.

This remark is made at the end of the second supplement of Legendre's \emph{Theory of Numbers}, and is indeed self-evident; and in like manner one condition may be obtained for an equation of any degree which is to have all its roots rational; but this is far from being the sole condition required.

\NFolio{S}{104}In the equation of the third degree, however, one other condition, conjoined with that above expressed, will serve to determine infallibly whether all the roots are rational or not.

To obtain this condition, let us suppose that by making $3x=y+p$ we obtain the equation
\[
y^3-Qx-R=0\Sic{33}.
\]

Calling the three roots of this new equation $\alpha,\beta,\gamma$ (all of which it is evident must be rational if those of the first equation are so), we have
\[
\alpha+\beta+\gamma=0,
\]
\[
Q=-(\alpha\beta+\alpha\gamma+\beta\gamma)=\alpha^2+\alpha\beta+\beta^2,
\]
\[
R=\alpha\beta\gamma.
\]

From the last two equations it is easily seen that if $k$ be any prime factor common to $Q$ and $R$, $k^2$ will be contained in $Q$, and $k^3$ in $R$; or, in other words, $k$ will be a common measure of $\alpha,\beta,\gamma$.

We have therefore a \emph{second condition}, that $9q-3p^2$ shall be a negative quantity, which is either prime to $2p^3-9qp+27r$, or else so related to it, that the greatest common measure of the cube of the first and the square of the second is a perfect sixth power.

I now proceed to show the converse, that if these two conditions be both satisfied (and it will appear in the course of the inquiry that the first does \emph{not} involve the second), the roots cannot help being all rational.

It is evident that the two conditions in question are tantamount to supposing that the roots of the proposed equation are linearly connected with those of another $z^3-Qz-R=0$ (by virtue of the assumption $3x=kz+p$), where $Q$ may be considered as \emph{prime} to $R$; and where $4Q^3-27R^2$ is a perfect square.

Let now $4Q^3-27R^2=D^2$, then $D^2+27R^2=4Q^3$, or $D^2+3(3R)^2=4Q^3$.

Here, as $Q$ is prime to $R$, $D$ can have no common measure but 3, with $3R$.

Firstly, let $Q$ be prime to $3R$.

Then putting $f^2+3g^2=Q^3$, the complete solution of the equation immediately preceding is contained in the two systems:
\[
\begin{array}{ll}
\text{1st.}&D=2f,\quad 3R=2g.\\
\text{2nd.}&D=(f\pm3g),\quad 3R=f\mp g,
\end{array}
\]
and for both systems,
\[
f\pm g\sqrt{(-3)}=\{h\pm3k\sqrt{(-3)}\}^3.
\]

\NFolio{S}{105}The second system must therefore be rejected, for $g$ evidently contains 3, and therefore $f=3R\pm g$ will contain 3, and therefore $D$ and therefore $Q$ will do the same, contrary to supposition.

Hence
\[
\begin{aligned}
\sqrt[3]{\left[\frac{R}{2}\pm\sqrt{\left\{-\left(\frac{Q^3}{27}-\frac{R^2}{4}\right)\right\}}\right]}
&=\sqrt[3]{\left\{\frac{R}{2}\pm\frac{D}{2}\sqrt{\left(-\frac{1}{27}\right)}\right\}}\\
&=\sqrt[3]{\left\{\frac{g}{3}+f\sqrt{\left(-\frac{1}{27}\right)}\right\}}\Sic{34}\\
&=\mp\frac{1}{3\sqrt{(-3)}}\sqrt[3]{\{f\pm g\sqrt{(-3)}\}}\\
&=-K\pm\frac{h}{3\sqrt{(-3)}}=\lambda\pm\mu\sqrt{(-3)};
\end{aligned}
\]
and the three roots of the equation being
\[
\left\{\begin{array}{l}
\{\lambda+\mu\sqrt{(-3)}\}+\{\lambda-\mu\sqrt{(-3)}\},\\[9pt]
\dfrac{1\pm\sqrt{(-3)}}{2}\{\lambda+\mu\sqrt{(-3)}\}+\dfrac{1\mp\sqrt{(-3)}}{2}\{\lambda-\mu\sqrt{(-3)}\},
\end{array}\right.
\]
will evidently be all rational, which of course includes the necessity of their being also integer.

Again, secondly, if we suppose that $Q$ does contain 3, $D^2$ will contain 27, and consequently $D$ will contain 9; and we shall have
\[
R^2+3\left(\frac{D}{9}\right)^2=4\left(\frac{Q}{3}\right)^3.
\]

Here $R$ being prime to $\dfrac{D}{9}$, it may be shown, as in the last case, that the complete solution is
\[
\frac{R}{2}\pm\frac{D}{18}\sqrt{(-3)}=\{h\pm k\sqrt{(-3)}\}^3,
\]
consequently
\[
\sqrt[3]{\left\{\frac{R}{2}\pm\sqrt{\left(\frac{R^2}{4}-\frac{Q^3}{27}\right)}\right\}}=h\pm k\sqrt{(-3)};
\]
and the three roots of the equation are
\[
2h,\qquad h-3k,\qquad h+3k
\]
respectively, and are therefore all rational.

Here it may be observed that the condition of $R$ being an even number, which we know, \emph{\`a priori}, is the case when all the roots are rational, is
\NFolio{S}{106}involved in the two more general conditions already expressed. It will now be evident that the first condition by no means involves the second, as it is perfectly easy to satisfy the equation $f^2+3g^2=Q^3$ without supposing anything relative to $k$, the common measure of $f,g,Q$, except that it be itself of the form $\lambda^2+3\mu^2$, which will give
\[
\left(\frac{f}{k}\right)^2+3\left(\frac{g}{k}\right)^2=(\lambda^2+3\mu^2)(r^2+3s^2)^3,
\]
an equation which can be solved in rational terms for all values of $\lambda,\mu,r,s$; and consequently the product of the squares of the differences of the roots may be a square, and at the same time the roots themselves may be irrational\footnote{Thus then it appears that the \emph{total} rationality of the roots of the equation $x^3-qx-r=0$ may be determined by a direct method without having recourse to the method of divisors to determine the roots themselves; the two conditions being that $4q^3-27r^2$ shall be a perfect \emph{square}, and the greatest common measure of $q^3$ and $r^2$ a perfect \emph{sixth} power.}.

I believe it will be found on inquiry that the equation $x^n-qx+r=0$ will always have two \emph{rational} roots if
\[
(n-1)^{n-1}\cdot q^n-n^n\cdot r^{n-1}
\]
be a complete square, provided that $q$ be prime to $r$.

Furthermore, viewing the striking analogy of the general nature of the conditions of rationality already obtained, to those which serve to determine the reality of the roots of equations, I am strongly of opinion that a theorem remains to be discovered, which will enable us to pronounce on the existence of integer, as Sturm's theorem on that of possible roots of a complete equation of any degree: the analogy of the two cases fails however in this respect, that while imaginary roots enter an equation in pairs, irrational roots are limited to entering in groups, each containing \emph{two} or \textsc{more}.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{19}{1847}{An Account of a Discovery in the Theory of Numbers Relative to the Equation Ax3+By3+Cz3=Dxyz}
\PaperTitle{An Account of a Discovery in the Theory of Numbers Relative to the Equation $Ax^3+By^3+Cz^3=Dxyz$}\SourceLine{Philosophical Magazine, XXXI. (1847), pp.~189--191}

\Cen{{\scshape First General Theorem of Transformation.}}

\NFolio{S}{107}\textsc{If} in the equation
\[
Ax^3+By^3+Cz^3=Dxyz, \tag{1}
\]
$A$ and $B$ are equal, or in the ratio of two cube numbers to one another, and if $27ABC-D^3$ (which I shall call the Determinant) is free from all single or square prime positive factors of the form $6n+1$, but without exclusion of \emph{cubic} factors of such form, and if $A$ and $B$ are each odd, and $C$ the double or quadruple of an odd number, or if $A$ and $B$ are each even and $C$ odd, then, I say, the given equation may be made to depend upon another of the form
\[
A'u^3+B'v^3+C'w^3=D'uvw;
\]
where
\[
A'B'C'=ABC,\qquad D'=D,\qquad uvw=\text{some factor of }z.
\]

The following are some of the consequences which I deduce from the above theorem. In stating them it will be convenient to use the term Pure Factorial to designate any number into the composition of which no single or square prime positive factor of the form $6n+1$ enters.

The equations
\[
x^3+y^3+2z^3=Dxyz,
\qquad
x^3+y^3+4z^3=Dxyz,
\qquad
2x^3+2y^3+z^3=Dxyz,
\]
are insoluble in integer numbers, provided that the Determinant in each case is a Pure Factorial.

\NFolio{S}{108}The equation
\[
x^3+y^3+Az^3=9Bxyz
\]
is insoluble in integer numbers, provided that the Determinant, for which in this case we may substitute $A-27B^3$, is a pure factorial whenever $A$ is of the form $9n\pm1$, and equal to $2p^{3i\pm1}$ or $4p^{3i\pm1}$, $p$ being any prime number whatever.

I wish however to limit my assertion as to the insolubility of the equations above given. The theorem from which this conclusion is deduced does not preclude the possibility of two of the three quantities $x,y,z$ being taken positive or negative \emph{units}, either in the given equation itself or in one or the other of those into which it may admit of being transformed. Should such values of two of the variables afford a particular solution, then instead of affirming that the equations are insoluble, I should affirm that the \emph{general solution} can be obtained by equations in finite differences\footnote{Take for instance the equation $x^3+y^3+2z^3=9xyz$. The Determinant $27.25$ is a Pure Factorial: consequently if the solution be possible, since in this case the transformed must be identical with the given equation, this latter must be capable of being satisfied by making $x$ and $y$ positive or negative units. Upon trial we find that $x=1$, $y=1$, $z=2$ will satisfy the equation. I believe, but have not fully gone through the work of verification, that these are the only possible values (prime to one another) which will satisfy the equation. Should they not be so, my method will infallibly enable me to discover and to give the law for the formation of all the others.

Here, then, under any circumstances, is an example, the first on record, of the complete resolution of a numerical equation of the third degree between three variables.}.

\Cen{{\scshape Second General Theorem of Transformation.}}

The equation
\[
f^3x^3+g^3y^3+h^3z^3=Kxyz \tag{2}
\]
may always be made to depend upon an equation of the form
\[
Au^3+Bv^3+Cw^3=Duvw,
\]
where
\[
ABC=R^3-S^3,
\qquad
D=3R;
\]
and $uvw=\text{some factor of }fx+gy+hz$.
\[
R\quad\text{representing }K+6fgh,
\qquad
S\qquad\text{,,}\qquad K-3fgh.
\]

\NFolio{S}{109}I have not leisure to show the consequences of this theorem of transformation in connexion with the one first given, but shall content myself with a single numerical example of its applications:
\[
x^3+y^3+z^3=-6xyz
\]
may be made to depend on the equation
\[
u^3+v^3+w^3=0,
\]
and is therefore insoluble.

It is moreover apparent that the Determinant of equation (2) transformed is in general $-27R^3$, and is therefore always a Pure Factorial, and consequently the equation
\[
f^3x^3+g^3y^3+h^3z^3=Kxyz
\]
will be itself insoluble, being convertible into an insoluble form, provided that $K+6fgh$ is divisible by 9, and provided further that $(K+6fgh)^3-(K-3fgh)^3$ belongs to the form $m^3Q$, where $Q$ is of the form $9n\pm1$, and also of one or the other of the two forms $2p^{3i\pm1},4p^{3i\pm1}$, $p$ being any prime number whatever.

Pressing avocations prevent me from entering into further developments or simplifications at this present time.

It remains for me to state my reasons for putting forward these discoveries in so imperfect a shape. They occurred to me in the course of a rapid tour on the continent, and the results were communicated by me to my illustrious friend M. Sturm in Paris, who kindly undertook to make them known on my part to the Institute.

Unfortunately, in the heat of invention I got confused about the law of oddness and evenness, to which the coefficients of the given equation are in the first theorem \emph{generally} (in order for the successful application of my method as far as it is yet developed) required to be subject. I stated this law erroneously, and consequently drew erroneous conclusions from my Theorems of Transformation, which I am very anxious to seize the earliest opportunity of correcting. I venture to flatter myself that as opening out a new field in connexion with Fermat's renowned Last Theorem, and as breaking ground in the solution of equations of the third degree, these results will be generally allowed to constitute an important and substantial accession to our knowledge of the Theory of Numbers.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{20}{1847}{On the Equation in Numbers Ax3+By3+Cz3=Dxyz, and its Associate System of Equations}
\PaperTitle{\NFolio{S}{110}On the Equation in Numbers $Ax^3+By^3+Cz^3=Dxyz$, and its Associate System of Equations}\SourceLine{Philosophical Magazine, XXXI. (1847), pp.~293--296}

\textsc{In} the last Number of this \emph{Magazine} I gave an account of a remarkable transformation to which the equation
\[
Ax^3+By^3+Cz^3=Dxyz
\]
is subject when certain conditions between the coefficients $A,B,C,D$ are satisfied; which conditions I shall begin by expressing with more generality and precision than I was enabled to do in my former communication.

1. Two of the quantities $A,B,C$ are to be to one another in the ratio of two cubes.

2. $27ABC-D^3$ must contain no positive prime factor whatever of the form $6n+1$. I erred in my former communication in not excluding cubic factors of this form.

3. If $2^m$ is the highest power of 2 which enters into $ABC$, and $2^n$ the highest power of 2 which enters into $D$, then either $m$ must be of the form $3n\pm1$, or if not, then $m$ must be greater than $3n$.

These three conditions being satisfied, the given equation can always be transformed into another,
\[
A'u^3+B'v^3+C'w^3=D'uvw,
\]
where
\[
A'B'C'=ABC,\qquad D'=D,\qquad uvw=\text{a factor of }z.
\]

The consequence of this is, as stated in my former paper, that wherever $A,B,C,D$, besides satisfying the conditions above stated, are taken so as likewise to satisfy the condition,---firstly, of $ABC$ being equal to $2^{3m\pm1}$, or secondly, of $ABC$ being equal to $2^{3m\pm1}\cdot p^{3n\pm1}$, provided in the second case that $ABC$ is of the form $9m\pm1$, and that $D$ is divisible by 9, $p$ being in
\NFolio{S}{111}both cases a prime, then the given equation will be \emph{generally} insoluble. And I am now enabled to add that the \emph{only} solution of which it will in any case admit, is the solitary one found by making two of the terms $Ax^3,By^3,Cz^3$ equal to one another; so that, for instance, if the given equation should be of the form
\[
x^3+y^3+ABCz^3=Dxyz,
\]
then the above conditions being satisfied, the one solitary solution of which the equation can possibly admit, is $x=1,y=1$,
\[
Az^3-Dz+2=0,
\]
which may or may not have possible roots. I call this a \emph{solitary} or singular solution, because it exists alone and no other solution can be deduced from it; whereas in general I shall show that any one solution of the equation
\[
Ax^3+By^3+Cz^3=Dxyz
\]
can be made to furnish an infinity of other solutions independent of the one supposed given, that is, not reducible thereto by expelling a common factor from the new system of values of $x,y,z$ deduced from the given system.

The following is the Theorem of Derivation in question:

Let
\[
A\alpha^3+B\beta^3+C\gamma^3=D\alpha\beta\gamma.
\]
Then if we write
\[
F=A\alpha^3,\qquad G=B\beta^3,\qquad H=C\gamma^3,
\]
and make
\[
x=F^2G+G^2H+H^2F-3FGH,
\qquad
y=FG^2+GH^2+HF^2-3FGH,
\]
\[
z=\frac{1}{D}\{F^3+G^3+H^3-3FGH\},
\]
or
\[
=\alpha\beta\gamma\{F^2+G^2+H^2-FG-FH-GH\},
\]
we shall have
\[
x^3+y^3+ABCz^3=Dxyz.
\]

I am hence enabled to show that whenever $x^3+y^3+Az^3=Dxyz$ is insoluble, there will be a whole family of allied equations equally insoluble. For instance, because $x^3+y^3+z^3=0$ is insoluble in integer numbers, I know likewise that
\[
x^6+y^6+z^6=x^3y^3+x^3z^3+y^3z^3
\]
\[
x^6+y^6+z^6=x^3y^3+x^3z^3-2y^3z^3
\]
are each equally insoluble.

\NFolio{S}{112}In fact
\[
\begin{aligned}
&(x^3+y^3+z^3)\times(x^6+y^6+z^6-x^3y^3-x^3z^3-y^3z^3)\\
&\quad\times(x^6+y^6+z^6-x^3y^3-x^3z^3+2y^3z^3)\\
&\quad\times(x^6+y^6+z^6-y^3z^3-y^3x^3+2x^3z^3)\\
&\quad\times(x^6+y^6+z^6-x^3z^3-z^3y^3+2y^3x^3)\\
&=u^3+v^3+w^3,
\end{aligned}
\]
where $u,v,w$ are rational integral functions of $x,y,z$.

Hence each of the factors must be incapable of becoming zero\footnote{It is however sufficiently evident from their intrinsic form, which may be reduced to $\frac14(M^2+3N^2)$, that this impossibility exists for all the factors except the first.}.

As a particular instance of my general theory of transformation and elevation, take the equation
\[
x^3+y^3+2z^3=Mxyz.
\]
Then, with the exception of the singular or solitary solution $x=1,y=1$, of which I take no account, I am able to affirm that for all values of $M$ between $7$ and $-6$, both inclusive, with the exception of $M=-2$, the equation is insoluble in integer numbers.

Take now the equation where $M=-2$, namely
\[
x^3+y^3+2z^3+2xyz=0.
\]
One particular solution of this is
\[
x=1,\qquad y=-1,\qquad z=1.
\]
Another, which I shall call the second\footnote{See Postscript.}, is
\[
x=1,\qquad y=3,\qquad z=-2.
\]
From the first solution I can deduce in succession the following:
\[
\begin{array}{rrr}
x=11,& y=5,& z=-7,\\
x=-793269121,& y=1179490001,& z=-1189735855,\\
\&c.& \&c.& \&c.
\end{array}
\]
From the second,
\[
\begin{array}{rrr}
x=-10085,& y=8921,& z=-8442,\\
x=\&c.& y=\&c.& z=\&c.
\end{array}
\]
As another example, take the equation
\[
x^3+y^3+6z^3=6xyz.
\]
\NFolio{S}{113}One solution of the transformed equation
\[
u^3+2v^3+3w^3=6uvw
\]
is evidently
\[
u=1,\qquad v=1,\qquad w=1.
\]
Hence I can deduce an infinite series of solutions of the given equation, of which the first in order of ascent will be
\[
x=5,\qquad y=7,\qquad z=3.
\]
Again, the lowest possible solution in integers of the equation
\[
x^3+y^3+6z^3=0
\]
will be
\[
x=17,\qquad y=37,\qquad z=-21.
\]
The equation
\[
x^3+y^3+9z^3=0
\]
admits of the solutions
\[
\begin{array}{rrr}
x=1,& y=2,& z=-1,\\
x=-271,& y=919,& z=-438.
\end{array}
\]

I trust that my readers will do me the justice to believe that I am in possession of a strict demonstration of all that has been here advanced without proof. Certain of the writer's friends on the continent have, in their comments upon one of his former papers which appeared in this \emph{Magazine}, complimented his powers of divination at the expense of his judgment, in rather gratuitously assuming that the author of the Theory of Elimination was unprovided with the demonstrations, which he was too inert or too beset with worldly cares and distractions to present to the public in a sufficiently digested form. The proof of whatever has been here advanced exists not merely as a conception of the author's mind, but fairly drawn out in writing, and in a form fit for publication.

P.S. It must not be supposed that the two primary or basic solutions above given of the equation
\[
x^3+y^3+2z^3+2xyz=0,
\]
namely,
\[
\begin{array}{rrr}
x=1,& y=-1,& z=1,\\
x=1,& y=3,& z=-2,
\end{array}
\]
are independent of one another. The second may be derived from the first, as I shall show in a future communication. In fact there exist \emph{three} independent processes, by combining which together, one particular solution may be made to give rise to an infinite series of infinite series of infinite series of correlated solutions, which it may possibly be discovered contain between them the \emph{general} complete solution of the equation
\[
x^3+y^3+Az^3=Dxyz.
\]

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{21}{1847}{On the General Solution (in Certain Cases) of the Equation x3+y3+Az3=Mxyz, &c}
\PaperTitle{\NFolio{S}{114}On the \emph{General} Solution (in Certain Cases) of the Equation $x^3+y^3+Az^3=Mxyz$, \&c}\SourceLine{Philosophical Magazine, XXXI. (1847), pp.~467--471}

I \textsc{shall} restrict the enunciation of the proposition I am about to advance to much narrower limits than I believe are necessary to the truth, with a view to avoid making any statement which I may hereafter have occasion to modify. Let us then suppose in the equation
\[
x^3+y^3+Az^3=Mxyz
\]
that $A$ is a \emph{prime} number, and that $27A-M^3$ is \emph{positive}, but exempt from positive prime factors of the form $6i+1$. Then I say, and have succeeded in demonstrating, that all the possible solutions in integer numbers of the given equation may be obtained by explicit processes from one particular solution or system of values of $x,y,z$, which may be called the Primitive system.

This system of roots or of values of $x,y,z$ is that system in which the value of the greatest of the three terms $x,y,A^{\frac{1}{3}}\cdot z$ (which may be called the Dominant) is the least possible of all such dominants. I believe that in general the system of the least \emph{Dominant} is identical with the system of the least \emph{Content}, meaning by the latter term the product of the three terms out of which the \emph{Dominant} is elected. I proceed to show the law of derivation.

To express this simply, I must premise that I shall have to employ such an expression as $S'=\phi(S)$ to indicate, not that a certain quantity, $S'$, is a function of $S$, but that a certain system of quantities disconnected from one another, denoted by $S'$, are severally functions of a certain other system of quantities denoted by $S$; and, as usual, I shall denote $\phi\phi S$ by $\phi^2S$, $\phi\phi^2S$ by $\phi^3S$, and so forth.

Let now $P$ be the Primitive system of solution of the equation
\[
x^3+y^3+Az^3=Mxyz,
\]
$P$ denoting a certain system of values of and written in the order of the
\NFolio{S}{115}letters $x,y,z$, which may always be found by a limited number of trials (provided that the equation admits of any solution). That this is the case is obvious, since we have only to give the Dominant every possible value from the integer next greatest to $A^{\frac{1}{3}}$ upwards, and combine the values of $x^3,y^3,Az^3$ so that none shall ever exceed at each step the cube of such dominant, and we must at last, if there \emph{exist any solution}, arrive at the System of the Least Dominant.

Now, every system of solution is of one or the other of two characters. Either $x$ and $y$ must be odd and $z$ even, or $x$ and $y$ must be one odd and the other even and $z$ odd. That all three should be odd is inconsistent with the given conditions as to $A$ being odd and $M$ even; and if all three were even, by driving out the common factor we should revert to one or the other of the foregoing cases.

The systems of solution where $z$ is even may be termed Reducible, those where $z$ is odd Irreducible. Let $\phi$ denote a certain symbol of transformation hereafter to be explained.

Then the Reducible systems of the first order may be expressed by
\[
\phi P,\ \phi^2P,\ \phi^3P,\ ad\ infinitum;
\]
or in general by $\phi^{n_1}P$, $n_1$ being absolutely arbitrary. I will anticipate by stating that the function $\phi$ involves no \emph{variable} constants; that is to say, $\phi(S)$ may be found explicitly from $S$ without any reference to the particular equation to which $S$ belongs. Let now $\psi$ denote another symbol of transformation, also hereafter to be defined, and differing from $\phi$ insofar as it does involve as \emph{constants} the three values of $x,y,z$ contained in $P$: then the general representations of Irreducible systems of the first order will be denoted by $\psi\phi^{n_1}P$.

It is proper to state here that the symbol $\psi$ is ambiguous; and $\psi\phi^{n_1}P$, when $P$ and $n_1$ are given, will have two values, according to the way in which the terms represented by $P$ are compared with $x,y,z$ in the given equation
\[
x^3+y^3+Az^3=Mxyz;
\]
for it is obvious that if $x=a,y=b,z=c$ satisfies the equation, so likewise will
\[
x=b,\qquad y=a,\qquad z=c.
\]
Each however of these values of $\psi\phi^{n_1}P$ gives a solution of the kind above designated.

Proceeding in like manner as before, the Reducible system of the second order may be designated by $\phi^{n_2}\cdot\psi\phi^{n_1}\cdot P$, the Irreducible by $\psi\phi^{n_2}\cdot\psi\phi^{n_1}\cdot P$; and in general \emph{every possible system} of values of $x,y,z$ satisfying the proposed equation, in which $z$ is even, is comprised under the form
\[
\phi^{n_r}\cdot\psi\phi^{n_{r-1}}\cdot\psi\ldots\phi^{n_2}\cdot\psi\phi^{n_1}\cdot P;
\]
\NFolio{S}{116}and every possible system of such values, in which $z$ is odd, is comprised under the form
\[
\psi\phi^{n_r}\cdot\psi\phi^{n_{r-1}}\cdot\psi\ldots\psi\phi^{n_1}\cdot P:
\]
the quantities $n_1,n_2\ldots n_r$ being of course all independent of one another, and unlimited in number and value.

Thus then we may be said to have the general solution of the given equation in the same sense as an arbitrary sum of terms, each of a certain form, is in certain cases accepted as the complete solution of a partial differential equation.

As regards the value of the symbols $\psi$ and $\phi$, $\phi$ indicates the process by which $a,b,c$ becomes transformed into $\alpha,\beta,\gamma$, the relations between the two sets of elements being contained in the following equations:
\[
a'=a^3,\qquad b'=b^3,\qquad c'=Ac^3,
\]
\[
\alpha=a'^2b'+b'^2c'+c'^2a'-3a'b'c',
\]
\[
\beta=a'b'^2+b'c'^2+c'a'^2-3a'b'c',
\]
\[
\gamma=abc\{a'^2+b'^2+c'^2-a'b'-a'c'-b'c'\}.
\]

Next, as to the effect of the Duplex symbol $\psi$. Let $e,g,\iota$ be the elements of the Primitive system $P$: $\iota$ being the value of $z$ and $e,g$ of $x$ and $y$ taken in either mode of combination, each with each, which satisfy the proposed equation
\[
x^3+y^3+Az^3=Mxyz.
\]

Let $l,m,n$ represent any system $S$,
\[
\lambda,\mu,\nu\text{ represent any system }\psi(S),
\]
$\psi S$ has two values, which we may denote by $\psi'S$, ${}'\!\psi S$ respectively, and accentuating the elements $\lambda,\mu,\nu$ accordingly to correspond, we shall have
\[
\lambda'=3gm(gl-em)+3A\iota n(\iota l-en)-M(g\iota l^2-e^2lm),
\]
\[
\mu'=3A\iota n(\iota m-gl)+3el(em-gl)-M(e\iota m^2-g^2lm),
\]
\[
\nu'=3el(en-\iota l)+3gm(gn-\iota m)-M(egn^2-\iota^2lm):
\]
we have then
\[
\psi'S\equiv\lambda',\mu',\nu',
\]
and in like manner
\[
{}'\!\psi S\equiv{} '\!\lambda,{} '\!\mu,{} '\!\nu,
\]
${}'\!\psi S$ being derived from $\psi'S$ by the mere interchange of $e$ and $g$ one with the other.

\NFolio{S}{117}I have stated that every possible solution of the proposed equation comes under one or the other of the orders, infinite in number and infinite to the power of infinity in variety of degree, above given: this is not strictly true, unless we understand that all systems of solution are considered to be equivalent which differ only in a multiplier common to all three terms of each; that is to say, which may be rendered identical by the expulsion of a common factor. So that $m\alpha,m\beta,m\gamma$ as a system is treated as identical with $\alpha,\beta,\gamma$, which of course substantially it is; and it should be remarked that there is nothing to prevent the operations denoted by $\phi$ and $\psi$ introducing a common factor into the systems which they serve to generate, and the latter in particular will have a strong tendency so to do.

I believe that this theorem may be extended with scarcely any modification to the case where $A$, instead of being a prime, is any power of the same, and to suppositions still more general. I believe also that, subject to certain very limited restrictions, the theorem \emph{may} prove to apply to the case where the determinant $27A-M^3$ becomes negative.

The peculiarity of this case which distinguishes it from the former, is that it admits of all the three variables $x,y,z$ in the equation
\[
x^3+y^3+Az^3=Mxyz
\]
having the same sign, which is impossible when the determinant is positive; or in other words, the curve of the third degree represented by the equation
\[
Y^3+X^3+1=\frac{M}{A^{\frac{1}{3}}}XY
\]
(in which I call the coefficient of $XY$ the characteristic), which, as long as the quantity last named is less than 3, is a single continuous curve extending on both sides to infinity, as soon as the characteristic becomes equal to 3 assumes to itself an isolated point, the germ of an oval or closed branch, which continues to swell out (always lying apart from the infinite branch) as the characteristic continues indefinitely to increase.

I ought not to omit to call attention to the fact that the theorem above detailed is always applicable to the case of the equation
\[
x^3+y^3+Az^3=0,
\]
when $A$ is \emph{any} power of a prime number \emph{not} of the form $6i+1$; in other words, the above always belongs to the class of equations having Monogenous solutions, which for the sake of brevity may be termed themselves Monogenous Equations\footnote{Thus the equation $x^3+y^3+9z^3=0$ alluded to by Legendre is Monogenous, and the Primitive system of solution is $x=1,y=2,z=-1$, from which every other possible solution in Integers may be deduced.}.

\NFolio{S}{118}On the probable existence of such a class of equations I hazarded a conjecture at the conclusion of my last communication to this \emph{Magazine}. As I hope shortly to bring out a paper on this subject in a more complete form, I shall content myself at this time with merely stating a theorem of much importance to the completion of the theory of insoluble and of Monogenous equations of the third degree; to wit, that the equation in integers
\[
a(x^3+y^3+z^3)+c(x^2y+y^2z+z^2x+xy^2+yz^2+zx^2)+exyz=0
\]
may always be transformed so as to depend upon the equation
\[
fu^3+gv^3+hw^3=(6a-e)uvw,
\]
wherein
\[
fgh=ae^2-(c^2+3a^2)e+9a^2-3ac^2-2c^3\Sic{35}.
\]

By means of the above theorem, among other and more remarkable consequences, we are enabled to give a theory of the irresoluble and monogenous cases of the equation
\[
x^3+y^3+m^3z^3=Mxyz,
\]
when $m$ is some power of 2, or of certain other numbers.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{22}{1850}{On the Intersections, Contacts, and Other Correlations of Two Conics Expressed by Indeterminate Coordinates}
\PaperTitle{\NFolio{S}{119}On the Intersections, Contacts, and Other Correlations of Two Conics Expressed by Indeterminate Coordinates}\SourceLine{Cambridge and Dublin Mathematical Journal, v. (1850), pp.~262--282}

\textsc{Let} $U=0$, $V=0$ be two homogeneous equations of the second degree with real coefficients, between the same three variables $\xi,\eta,\zeta$.

The direct and most general mode of determining the intersections of the conics expressed by these equations would be to make
\[
a\xi+b\eta+c\zeta=t,\qquad
a'\xi+b'\eta+c'\zeta=u:
\]
eliminating $\xi,\eta,\zeta$ between the four equations in which they appear, there results a biquadratic equation between $t$ and $u$. The nature of the intersections will depend upon the nature of the roots of this biquadratic; and thus the conditions may be expressed analytically, which will represent the several cases of all the intersections being real or all imaginary, or one pair real and the other imaginary. These analytical conditions will depend upon the signs of certain functions of the coefficients of the given and the \emph{assumed} equations being of an assigned character; my endeavour has been to obtain conditions of a character perfectly symmetrical and free from the coefficients arbitrarily introduced.

In this research I have only partially succeeded, but the method employed, and some of the collateral results, will, I think, be found of sufficient interest to justify their appearance in the pages of this \emph{Journal}.

Adopting Mr Cayley's excellent designation, let the four points of intersection of the two conics be called a quadrangle. This quadrangle will have three pairs of sides; the intersections of each pair, from principles of analogy, I call the vertices of the quadrangle. Then, inasmuch as the four
\NFolio{S}{120}sets of ratios $\xi:\eta:\zeta$, corresponding with the four sets of the ratio $t:u$, must be so related that we may always make
\[
\begin{aligned}
\frac{\xi_1}{\zeta_1}&=a+b\sqrt{(-1)},&
\frac{\eta_1}{\zeta_1}&=c+d\sqrt{(-1)},\\
\frac{\xi_2}{\zeta_2}&=a-b\sqrt{(-1)},&
\frac{\eta_2}{\zeta_2}&=c-d\sqrt{(-1)},\\
\frac{\xi_3}{\zeta_3}&=\alpha+\beta\sqrt{(-1)},&
\frac{\eta_3}{\zeta_3}&=\gamma+\delta\sqrt{(-1)},\\
\frac{\xi_4}{\zeta_4}&=\alpha-\beta\sqrt{(-1)},&
\frac{\eta_4}{\zeta_4}&=\gamma-\delta\sqrt{(-1)},
\end{aligned}
\]
we may easily draw the following conclusions.

If all the four points of the quadrangle of intersection are real, the three vertices and the three pairs of sides are all real. If only two points of the quadrangle are real, one vertex and one of the three pairs of sides will be real; the other two vertices and two pairs of sides being imaginary. If all four points of the quadrangle are unreal, one pair of sides will be real and the other two pairs imaginary, as in the last case; but all the three vertices will remain real, as in the first case. Hence we have a direct and simple criterion for distinguishing the case of \emph{mixed} intersection from intersection wholly real or wholly imaginary; namely, that the cubic equation of the roots of which the coordinates of the vertices are real linear functions shall have \emph{a pair of imaginary roots}. This is the sole and unequivocal condition required.

The equation in question is, or ought to be, well known to be the determinant in respect to $\xi,\eta,\zeta$ of $\lambda U+\mu V$. In fact, if we write
\[
\begin{aligned}
U&=a\xi^2+b\eta^2+c\zeta^2+2a'\eta\zeta+2b'\zeta\xi+2c'\xi\eta,\\
V&=\alpha\xi^2+\beta\eta^2+\gamma\zeta^2+2\alpha'\eta\zeta+2\beta'\zeta\xi+2\gamma'\xi\eta,\\
\lambda U+\mu V&=(a\lambda+\alpha\mu)\xi^2+\&c.\\
&=A\xi^2+B\eta^2+C\zeta^2+2A'\eta\zeta+2B'\zeta\xi+2C'\xi\eta,
\end{aligned}
\]
the ratios of the coordinates $\xi,\eta,\zeta$ of the vertex of $\lambda U+\mu V$ may easily be shown to be identical with
\[
AB-C^2:C'A'-B'B\Sic{36}:B'C'-A'A,
\]
and will be real or imaginary as $\lambda:\mu$ is one or the other.

If then the cubic equation in $\lambda:\mu$, namely, $\Box_{\xi\eta\zeta}(\lambda U+\mu V)=0$, has a pair of imaginary roots, that is, if
\[
\Box_{\lambda\mu}\Box_{\xi\eta\zeta}(\lambda U+\mu V)
\]
is a positive quantity, the intersections of $U$ and $V$ are of a mixed kind, that is, the two conics have two real points in common.

\NFolio{S}{121}I may remark here, \emph{en passant}, that if we form the biquadratic equation in $t$ and $u$, $\phi(t,u)=0$ from the equations
\[
U=0,\qquad V=0,\qquad
a\xi+b\eta+c\zeta=t,\qquad
a'\xi+b'\eta+c'\zeta=u,
\]
and if any reducing cubic of this equation be $P(\theta,\omega)=0$, the determinant of $P(\theta,\omega)$ must, from what has been shown above, be identical with
\[
\Box_{\lambda\mu}\Box_{\xi\eta\zeta}(\lambda U+\mu V)
\]
multiplied by some \emph{squared function} of the extraneous coefficients
\[
a,b,c;\quad a',b',c'.
\]

If $\Box\Box(\lambda U+\mu V)$ is a negative quantity, it remains to distinguish between the cases of the conics intersecting really in four points or not at all.

The most obvious mode of proceeding to distinguish between purely real and purely imaginary intersections would be as follows. Let $\lambda_1,\mu_1;\lambda_2,\mu_2;\lambda_3,\mu_3$, be the three sets of values of $\lambda,\mu$ which satisfy the equation
\[
\Box(\lambda U+\mu V)=0
\]
and make
\[
\begin{aligned}
A_1&=a\lambda_1+\alpha\mu_1,&
A_2&=a\lambda_2+\alpha\mu_2,&
A_3&=a\lambda_3+\alpha\mu_3,\\
C_1&=c\lambda_1+\gamma\mu_1,&
C_2&=c\lambda_2+\gamma\mu_2,&
C_3&=c\lambda_3+\gamma\mu_3,\\
B_1'&=b'\lambda_1+\beta'\mu_1,&
B_2'&=b'\lambda_2+\beta'\mu_2,&
B_3'&=b'\lambda_3+\beta'\mu_3,\\
A_1C_1-B_1'^2&=e_1,&
A_2C_2-B_2'^2&=e_2,&
A_3C_3-B_3'^2&=e_3.
\end{aligned}
\]
Now if the equation
\[
A\xi^2+B\eta^2+C\zeta^2+2A'\eta\zeta+2B'\zeta\xi+2C'\xi\eta=0
\]
represent a pair of straight lines, it may be thrown into the form
\[
Au^2+\frac{AC-B'^2}{A}\,v^2=0,
\]
where $u$ and $v$ are linear functions of $\xi,\eta,\zeta$, and the straight lines will be real or imaginary, according as $B'^2-AC$ is positive or negative; hence one or else all of the quantities $e_1,e_2,e_3$ will be necessarily negative, and the intersections will be all real or all imaginary, according as all three are negative or only one is so. A cubic equation in $e$ may be formed containing $e_1,e_2,e_3$ as its roots by eliminating between the equations
\[
e=AC-B'^2;\qquad \Box(\lambda U+\mu V)=0,
\]
and the conditions for the reality of the intersections will be that all four coefficients of this cubic shall be of the same sign, which in reality amount only to two, since the first and last must in all cases have the same sign.

\NFolio{S}{122}The same objection however of want of symmetry and consequent irrelevancy and complexity attaches to this as much as to the method originally proposed. The following treatment of the question relieves the objection of want of symmetry as far as the coefficients of the same equation are concerned, but in its practical application necessitates an arbitrary and therefore unsymmetrical election to be made between the two sets of coefficients appertaining to the two equations. It is however, I think, too curious and suggestive to be suppressed.

I observe that if the four intersections are all real, an imaginary conic cannot be drawn through them; for the equation to an imaginary conic may always be reduced to the form $Ax^2+By^2+Cz^2=0$, where $A,B,C$ are all positive and can therefore have at utmost one real point. Consequently the case of total non-intersection is distinguishable from that of complete intersection by the peculiarity that in the one case $\mu$ may be so taken that $U+\mu V=0$ shall represent an imaginary conic, that is, $U+\mu V$ will be a function whose sign never changes for real values of $\xi,\eta,\zeta$, whereas in the latter case no value of $\mu$ will make $U+\mu V=0$ the equation to an imaginary conic, and therefore $U+\mu V$ will have values on both sides of zero. On the other hand, it is obvious that an infinite number of real as well as unreal conics may be drawn through four imaginary points of intersection. Consequently if we make $U+\mu V=0$ (supposing the intersections of $U$ and $V$ to be imaginary), there will be a range or ranges of values of $\mu$ consistent, and another range or ranges of values of $\mu$ inconsistent with real values of $\xi,\eta,\zeta$; in other words, $U\pm\mu V=0$ treated as an equation between the four variables $\xi,\eta,\zeta,\mu$, will give one or more maxima or minima values of $\mu$ in the case supposed, but no such values when the intersections are two or all of them real.

To determine these values of $\mu$, let $d\mu=0$; then we have
\[
\frac{d}{d\xi}(U-\mu V)=0,\qquad
\frac{d}{d\eta}(U-\mu V)=0,\qquad
\frac{d}{d\zeta}(U-\mu V)=0,
\]
that is
\[
\Box_{\xi\eta\zeta}(U-\mu V)=0.
\]

In order that any value of $\mu$ found from this equation may be a maximum or minimum, Lagrange's condition requires that
\[
\left(h\frac{d}{d\xi}+k\frac{d}{d\eta}+l\frac{d}{d\zeta}\right)^2\mu
\]
may be a function of unchangeable sign.

\NFolio{S}{123}Now
\[
\frac{dU}{d\xi}=\mu\frac{dV}{d\xi}+V\frac{d\mu}{d\xi},
\]
therefore since $d\mu=0$,
\[
\frac{d^2U}{d\xi^2}=\mu\frac{d^2V}{d\xi^2}+V\frac{d^2\mu}{d\xi^2}.
\]

Hence
\[
\frac{d^2\mu}{d\xi^2}=\frac{1}{V}\left(\frac{d}{d\xi}\right)^2\{U-\mu V\};
\]
similarly
\[
\frac{d}{d\xi}\cdot\frac{d}{d\eta}\Sic{37}
=\frac{1}{V}\frac{d}{d\xi}\cdot\frac{d}{d\eta}\{U-\mu V\},
\]
\[
\&c.\qquad \&c.\qquad \&c.
\]

Making now as before
\[
U=a\xi^2+b\eta^2+\&c.,\qquad
V=\alpha\xi^2+\beta\eta^2+\&c.,
\]
\[
a-\mu\alpha=A,\qquad b-\mu\beta=B,\qquad \&c.,
\]
the condition for $\mu$, a root of $\Box\{U-\mu V\}=0$, giving $\mu$ a maximum or minimum, may be expressed by saying that
\[
Ah^2+Bk^2+Cl^2+2A'kl+2B'hl+2C'hk
\]
shall be unchangeable in sign for all real values of $h,k,l$.

The above quantity, by virtue of the equation $\Box=0$, is always the product of two linear functions. Hence we see, as above indicated, that if all these pairs are real, that is, if all the points of intersection of $U$ and $V$ are real, there is no maximum or minimum value of $\mu$; but if only one pair be real and the other two pairs be imaginary, that is, if all the four intersections are imaginary, then two of the values of $\mu$, namely those corresponding to the imaginary pairs, are real maxima or minima values of $\mu$, but the third is illusory.

Now I shall show that if $V=0$ is a \emph{real} conic, but the intersections of $U$ and $V$ are all unreal, the value of $\mu$ which makes $U+\mu V$ the product of real linear functions of $\xi,\eta,\zeta$, is always one or the other \emph{extreme} of the three values of $\mu$ which satisfy the equation
\[
\Box(U-\mu V)=0.
\]

Assume as the three axes of coordinates the three lines joining the vertices of the quadrangle each with each, the two non-intersecting conics may evidently be written under the form
\[
U=c(x^2+y^2)-e(y^2+z^2)=0,\qquad
V=-\gamma(x^2+y^2)+\epsilon(y^2+z^2)=0;
\]
\NFolio{S}{124}these equations being only other modes of writing
\[
U=Ax^2+By^2+Cz^2,\qquad
V=A'x^2+B'y^2+C'z^2,
\]
in which $A,B,C;A',B',C'$ will be real, because by hypothesis $\Box(U+\mu V)=0$ has all its roots real.

Hence $x,y,z$ are linear functions of $\xi,\eta,\zeta$, and consequently, by a simple inference from a theorem of Prof. Boole\footnote{See Postscript.}, the roots of $\Box_{\xi\eta\zeta}\{U+\mu V\}$ are identical with those of
\[
\Box_{xyz}\{U+\mu V\}=0.
\]

These latter are evidently
\[
\frac{c}{\gamma},\qquad \frac{e}{\epsilon},\qquad \frac{c-e}{\gamma-\epsilon};
\]
the third of which is the one which makes $U+\mu V$ the product of two \emph{real} linears, for we have
\[
\gamma U+cV=(c\epsilon-\gamma e)(y^2+z^2),
\]
\[
\epsilon U+eV=(\epsilon c-e\gamma)(x^2+y^2),
\]
\[
(\gamma-\epsilon)U+(c-e)V=(c\epsilon-e\gamma)(z^2-x^2)\footnotemark.
\]
\footnotetext{$z^2-x^2=0$ of course represents a \emph{real} pair of lines.}
Now
\[
\frac{c}{\gamma}-\frac{c-e}{\gamma-\epsilon}
=\frac{e\gamma-c\epsilon}{\gamma(\gamma-\epsilon)},\qquad
\frac{e}{\epsilon}-\frac{c-e}{\gamma-\epsilon}
=\frac{e\gamma-c\epsilon}{\epsilon(\gamma-\epsilon)};
\]
and $\epsilon,\gamma$ are supposed to have the same sign, as otherwise $V$ would be an unreal conic; hence the ascending or descending order of magnitudes of the three values of $\lambda$ follows the scale
\[
\frac{c}{\gamma},\quad \frac{e}{\epsilon},\quad \frac{c-e}{\gamma-\epsilon},
\]
as was to be shown.

Imagine now lengths reckoned on a line corresponding to all values of $\mu$ from $-\infty$ to $+\infty$, and mark off upon this line by the letters $A,B,C$, the lengths corresponding with the three roots of $\Box(U+\mu V)=0$. Then observing that when $\mu=\pm\infty$, $U+\mu V$ is of the same nature as $V$, and is therefore a possible conic by hypothesis, and agreeing to understand by a possible and impossible region of $\mu$, a range of values for which $U+\mu V$ corresponds to a possible and impossible conic respectively, one or the other of the annexed schemes will represent the circumstances of the case supposed:
\[
\HandScheme{Poss. Reg.}{Imposs. Reg.}{Poss. Reg.}{Poss. Reg.}
\]
\[
\HandScheme{Poss. Reg.}{Poss. Reg.}{Imposs. Reg.}{Poss. Reg.}
\]
But in either scheme it is essential to observe that the \emph{middle} root of $\Box(U+\mu V)=0$ divides a possible from an impossible region; and therefore
\NFolio{S}{125}if we can find $n,\nu$, any two values lying between the first and second and second and third roots of the above equation arranged in order of their magnitude, one of the two equations $U+\nu V=0$, $U+nV=0$, will represent a possible and the other an impossible conic: one such couple of values may always be found by taking the roots of the quadratic equation
\[
\frac{d}{d\mu}\Box\{U+\mu V\}=0.
\]

Hence calling the two roots thereof $m$ and $M$, we see (which is in itself a theorem) that one at least of the conics $U+mV=0$, $U+MV=0$, must be a possible conic, provided only that $V=0$ be a possible conic: if both $U+mV$ and $U+MV$ are possible conics, the intersections of $U$ and $V$ are all real, and if not, not\footnote{It must be well observed however that the possibility of the conics $U+mV$ and of $U+MV$ does not imply the reality of the intersections unless the conic $V$ is known to be possible.

For if $V$ be impossible $\epsilon$ and $\gamma$ have opposite signs, and therefore $\frac{c-e}{\gamma-\epsilon}$ is intermediate between $\frac{c}{e}$ and $\frac{\gamma}{\epsilon}$\Sic{38}, and the scheme for $\mu$ will be as here annexed:
\[
\HandScheme{Impossible.}{Possible.}{Possible.}{Impossible.}
\]
so that $U+mV$ and $U+MV$ will both represent possible conics.}. The criteria for distinguishing possible from impossible conics being well known need not be stated in this place.

We may of course proceed analogously by forming the two conics $lU+V$, $LU+V$, where $l$ and $L$ are roots of
\[
\frac{d}{d\lambda}\Box\{\lambda U+V\}=0
\]
upon the supposition of $U=0$ being a possible conic.

If either of the two $U$ and $V$ be not possible, their intersections are of course impossible, and the question is already decided.

It will be seen as pre-indicated that this method only fails in symmetry because of the choice between the couples $m,M$, and $l,L$. But moreover a perfect method for the discrimination of the two cases of \emph{unmixed} intersection one from the other should (perhaps?) require the application of only a single test (in lieu of the two conditions which the above method supposes), over and above the condition which expresses the fact of the intersections being so unmixed. Such more perfect method I have not yet been able to achieve.

Another interesting question of intersections remains to be discussed, namely, supposing the two conics are known to be non-intersecting, how are we to ascertain if they are external to one another, or if one contains the other? In order to settle this point we must first establish a criterion for determining whether a given \emph{point} is internal or external to a given conic; the point being in general said to be external when two real tangents can be drawn from it to the curve, and internal when this cannot be done.

\NFolio{S}{126}Let now
\[
\phi(x,y,z)=ax^2+by^2+cz^2+2a'yz+2b'zx+2c'xy=0,
\]
be the equation to any conic: $l,m,n$ the coordinates of any point. Let
\[
\begin{aligned}
A&=bc-a'^2,& B&=ca-b'^2,& C&=ab-c'^2,\\
A'&=aa'-b'c',& B'&=bb'-c'a',& C'&=cc'-a'b'.
\end{aligned}
\]
Then the reciprocal equation to the conic is
\[
A\xi^2+B\eta^2+C\zeta^2+2A'\eta\zeta+2B'\zeta\xi+2C'\xi\eta=0,
\]
and in making $l\xi+m\eta+n\zeta=0$, the ratios of $\xi,\eta,\zeta$ must be real if the tangents drawn from $l,m,n$ are real: this will be found to imply that the determinant
\[
\begin{vmatrix}
A&C'&B'&l\\
C'&B&A'&m\\
B'&A'&C&n\\
l&m&n&0
\end{vmatrix}
\]
shall be negative\footnote{See theorem of the ``Diminished Determinant'' in Postscript to this paper.}. This determinant may be shown\footnote{As we know \emph{\`a priori} by virtue of a theorem given by M. Cauchy, and which is included as a particular case in a theorem of my own, relating to Compound Determinants, that is, Determinants of Determinants, which will take its place as an immediate consequence of my fundamental Theorem given in a Memoir about to appear. The well-known rule for the multiplication of Determinants is also a direct and simple consequence from my theorem on Compound Determinants, which indeed comprises, I believe, in one glance, all the heretofore existing Doctrine of Determinants.} to be equal to the product of the determinant
\[
\begin{vmatrix}
a&c'&b'\\
c'&b&a'\\
b'&a'&c
\end{vmatrix}
\]
by the quantity
\[
al^2+bm^2+cn^2-2a'mn-2b'ln-2c'lm\Sic{39},
\]
that is, equal to $\phi(l,m,n)\times\Box$.

Hence $l,m,n$ is internal or external to $\phi(x,y,z)$ according as $\phi(l,m,n)$ and $\Box\phi$ have the same or contrary sign.

If $\phi(l,m,n)=0$, the point lies on the conic, and the point is neither internal nor external; if $\Box\phi=0$, the conic becomes a pair of straight lines, and no point can be said either to be within or without such a system. Hence our criterion fails, as it \emph{ought to do}, just in the very two cases where the distinction vanishes. I believe that this criterion is here given for the first time.

\NFolio{S}{127}To return to the two non-intersecting conics. Let us again throw them under the form
\[
U=(x^2+y^2)-e^2(z^2+y^2),\qquad
V=k(x^2+y^2)-k\epsilon^2(z^2+y^2),
\]
$e$ and $\epsilon$ being real, that is, $U$ and $V$ being both functions corresponding to possible conics. Suppose $U$ external to $V$; then \emph{any point} in $U$ is an external point to $V$.

Take in $U$ either of the two points represented by the equations $y=0$, $x^2=e^2z^2$; substituting these values of $y$ and $x$, $V$ becomes $k(e^2-\epsilon^2)z^2$, and $\Box V$ becomes $-k^3\epsilon^2(1-\epsilon^2)$; therefore $(1-\epsilon^2)(e^2-\epsilon^2)$ must be positive, that is, $\epsilon^2$ must be one of the extremes of the three values $1,e^2,\epsilon^2$. In like manner, if $V$ is external to $U$, $e$ will be also one of the extremes of the same three quantities; and hence, if the two conics are mutually external, unity will be the middle magnitude of the group $e^2,1,\epsilon^2$.

Now the three roots of $\Box(V+\lambda U)=0$, are
\[
\lambda=-k,\qquad
\lambda=-k\frac{\epsilon^2}{e^2},\qquad
\lambda=-k\frac{1-\epsilon^2}{1-e^2}.
\]

Hence if $U$ and $V$ be without one another, or, as it may be termed, are extra-spatial, the third value of $\lambda$ will be of a different sign from the first two; but if the two conics be co-spatial, that is, if one includes the other, all the three values of $\lambda$ will have the same sign. Hence we have the following elegant criterion of co-spatiality of two possible conics expressed by the equations $U=0$, $V=0$, between indeterminate coordinates $\xi,\eta,\zeta$; the coefficients of the cubic function $\Box_{\xi\eta\zeta}(\lambda U+\mu V)$ must give only changes or only continuations of sign.

If this test be not satisfied, it will remain to determine which of the two conics contains, and which is contained by the other. Let $U$ contain $V$, then the order of magnitudes will be $1,e^2,\epsilon^2$; therefore $k\frac{1-\epsilon^2}{1-e^2}$ is greater than $k$, and therefore $k\frac{1-\epsilon^2}{1-e^2}$, which is that root of the equation $\Box(V+\lambda U)=0$ which is always one or the other of the extremes, is the \emph{greatest} of the three. Hence the scheme for the impossible and possible regions of $\lambda$ will be as below:
\[
\HandScheme{Poss.}{Imposs.}{Poss.}{Poss.}
\]

Hence if the two roots of $\frac{d}{d\lambda}\{V+\lambda U\}=0$ be $l$ and $L$, and of the two conics $V+lU=0$, $V+LU=0$, the former be the possible, and the latter the impossible one, $U$ contains $V$ or is contained in it according as $l$ is greater or less than $L$.

\NFolio{S}{128}Observe that if $U$ and $V$ be non-cospatial, so that the three values of $\mu$ in $\Box(U+\mu V)=0$ have not all the same sign and consequently zero lies between the greatest and least of them, it will not be necessary to make trial of the characters of the two curves $U+mV=0$, and $U+MV=0$, in order to ascertain whether $U$ and $V$ intersect or not; for it will be sufficient to find which of the two quantities $m$ and $M$ substituted for $\mu$ in $\Box(U+\mu V)$ causes it to have the opposite sign to $\Box(U+0V)$, that is, $\Box U$, and this one of the two it is, if either, which will make $U+\mu V$ an impossible conic, and will thus alone serve to determine whether the intersections of $U$ and $V$ are unreal, or the contrary.

It might be a curious question to consider whether, in a certain sense, conics not both possible may not be said to lie one within or without the other. Upon general logical grounds, I think it not improbable that two impossible conics might be discovered \emph{each to contain the other}; but this is an inquiry which I have not had leisure to enter upon.

I have thus far supposed the roots of $\Box(\lambda U+V)=0$ to be all distinct from one another. I now approach the discussion of the contact of two conics, in which event two or more of the roots will be equal. The condition for simple contact is evidently
\[
\Box_{\lambda\mu}\Box_{\xi\eta\zeta}(\lambda U+\mu V)=0.
\]

The unpaired value of $\lambda$ in $\Box(\lambda U+V)$ makes $\lambda U+V$ an impossible pair of lines, and therefore, in the scheme for $\lambda$ drawn as above, will separate the possible from the impossible region.

Whether the conics intersect in two real or two unreal points, besides the point of contact, will be known at once by ascertaining whether $U+\mu V=0$ represents two real or two imaginary lines. If the latter, the two curves lie \emph{dos-\`a-dos} or one within the other, according as the successions of sign in $\Box(\lambda U+V)$ are all of the same kind or not; if they be all of the same kind, one will include the other, namely, $U$ will include $V$ if the equal roots are greater, and be included in it if they be less than the unequal one. This last conclusion however, it should be observed, is inferred upon the principle of continuity, by making two values of $\lambda$ approach indefinitely near to one another, but cannot be strictly deduced from the equations given for $U$ and $V$ applicable to the general case, in which the axes of coordinates are the three axes joining the vertices; since these latter, in the case supposed, reduce to two only, and consequently such representation of $U$ and $V$ becomes illusory.

If all three values of $\lambda$ are equal, the three vertices come together, and hence the two conics will have three consecutive points in common, that is, will have the same circle of curvature. On this supposition the two curves cut at the point of contact, and all four points of intersection are of course real.

\NFolio{S}{129}The classification of contacts between two conics may be stated as follows:

Simple contact = one case.

Second degree contact = two cases, namely, common curvature or double contact.

Third degree contact = one case, namely, contact in four consecutive points.

These four cases of course correspond to the several suppositions of there being two equal roots, three equal roots, two pairs of equal roots, or four equal roots in the biquadratic equation obtained between two variables by elimination performed in any manner between the given equations in the two conics.

The first species and the first case of the second species have been already disposed of. I proceed to assign the conditions appertaining to the second case of the second species, when $U$ and $V$ have a double contact.

Let $A,A',B,B'$ be the two pairs of coincident points in which the conics are supposed to meet; either pair of lines $AB,A'B'$, and $AB',A'B$, becomes a coincident pair. Hence such a value of $\mu$ can be found as will make $U+\mu V$ the \emph{square of a linear function of $\xi,\eta,\zeta$}. If therefore we make $U+\mu V=W$, and form the determinant
\[
\begin{vmatrix}
\dfrac{d^2W}{d\xi^2},&\dfrac{d^2W}{d\xi d\eta},&\dfrac{d^2W}{d\xi d\zeta},&p\\[0.7em]
\dfrac{d^2W}{d\eta d\xi},&\dfrac{d^2W}{d\eta^2},&\dfrac{d^2W}{d\eta d\zeta},&q\\[0.7em]
\dfrac{d^2W}{d\zeta d\xi},&\dfrac{d^2W}{d\zeta d\eta},&\dfrac{d^2W}{d\zeta^2},&r\\[0.7em]
p,&q,&r,&0
\end{vmatrix}
\]
\[
=Ap^2+Bq^2+Cr^2+2Fqr+2Grp+2Hpq,
\]
where all the coefficients are quadratic functions of $\mu$, and make
\[
A=0,\quad B=0,\quad C=0,\quad F=0,\quad G=0,\quad H=0,
\]
each of these six equations in $\mu$ will have one and the same root in common.

It is, however, enough to select any three; if these vanish together for any value of $\mu$, the remaining three must also vanish. This is a simple application of a general law\footnote{For statement of this law called the Homaloidal Law, see \emph{Philosophical Magazine} of this month ``On Certain Additions, \&c.''} which will appear in a forthcoming memoir on ``Determinants and Quadratic Forms,'' of which this paper is to be considered as an accidental episode.

\NFolio{S}{130}Take now any three of the six equations which for the sake of generality call $P=0$, $Q=0$, $R=0$. The hypothesis of double contact requires that $P$ and $Q$, $Q$ and $R$, $R$ and $P$ shall have a factor in common; but these conditions are not sufficiently explicit for our present object, since $P,Q,R$ might be of the form
\[
\kappa(\lambda-a)(\lambda-b),\qquad
\kappa'(\lambda-b)(\lambda-c),\qquad
\kappa''(\lambda-c)(\lambda-a),
\]
and would thus satisfy the conditions above stated, without $P,Q,R$ having a common factor. A sufficient criterion is that $fQ+gR$ and $P$ shall have a common factor for all values of $f$ and $g$.

Let then the resultant of $fQ+gR$ and $P$ be
\[
Lf^2+Mfg+Ng^2,
\]
we must have
\[
L=0,\qquad M=0,\qquad N=0,
\]
where
\[
\begin{array}{l}
L\text{ is the resultant of }P\text{ and }Q,\\
N\quad\text{,,}\qquad\text{,,}\qquad\text{,,}\quad R\text{ and }Q;
\end{array}
\]
and $M$ is a new function, which if we call $Q=\phi(\lambda)$, $R=\psi(\lambda)$, and suppose $a$ and $b$ to be the two roots of $P=0$, is easily seen to be equal to
\[
\phi a\cdot\psi b+\phi b\cdot\psi a.
\]
This I call the connective of $P\cdot Q$ and $P\cdot R$.

$L,M,N$ may conveniently be denoted by the forms
\[
P\cdot Q,\qquad P\cdot R,\qquad Q\cdot P\cdot R.
\]

We may now take more generally
\[
aP+bQ+cR,\qquad
\alpha P+\beta Q+\gamma R,
\]
which will have a factor in common for all values of $a,b,c,\alpha,\beta,\gamma$.

I am indebted to Mr Cayley for the remark that the resultant of these two functions is a new quadratic function, which, according to my notation just given, may be put under the form
\[
\begin{aligned}
&PQ(a\beta-b\alpha)^2+QR(b\gamma-c\beta)^2+RP(c\alpha-a\gamma)^2\\
&\quad+PRQ(b\gamma-c\beta)(c\alpha-a\gamma)
+QPR(c\alpha-a\gamma)(a\beta-b\alpha)\\
&\quad+RQP(a\beta-b\alpha)(b\gamma-c\beta).
\end{aligned}
\]

Ternary systems of the six coefficients formed upon the type of $(PQ,PQR,QR)$, I call \emph{complete} systems, because the three functions included in such a system equated severally to zero, imply that the remaining three coefficients are all zero. Such a system as $(PQ,QR,RP)$ I term an \emph{incomplete} ternary system as not drawing with it the like implication. Probably (?) we should find on investigation that $PRQ,QPR,RQP$, would also be an
\NFolio{S}{131}incomplete system, but that systems formed after the type of $PRQ,RQ,RQP$ are complete. This however is only matter of conjecture, as I have been too much occupied with other things to enter upon the inquiry. The distinct types of ternary systems are altogether six in number, namely, four of a symmetrical species,
\[
\begin{gathered}
PQ,\quad QR,\quad RP,\\
PRQ,\quad QPR,\quad RQP,\\
PQ,\quad PQR,\quad QR,\\
PRQ,\quad RQ,\quad RQP;
\end{gathered}
\]
and two of an unsymmetrical species, namely,
\[
\begin{gathered}
PQ,\quad PQR,\quad PR,\\
PRQ,\quad RQ,\quad QPR.\footnotemark
\end{gathered}
\]
\footnotetext{$PQ,QR,RP$, may be compared in a general way with the angles, and $PRQ,QPR,RQP$, with the sides of a triangle.}

If instead of confining ourselves to three out of the six original quantities, $A,B,C;F,G,H$, we take them all into account, and write down the resultant of
\[
aA+bB+cC+fF+gG+hH,
\]
\[
\alpha A+\beta B+\gamma C+\phi F+\chi G+\eta H;
\]
we shall obtain a quadratic function of 15 variables (not however all independent) having 120 coefficients, all of which must be zero. It would be extremely interesting to determine how many \emph{complete} ternary groups can be formed out of these 120 terms.

It will be recollected that we have assigned as the condition of contact in three consecutive points, that a certain cubic equation shall have all its roots real\Sic{40}. Now, as well remarked by Mr Cayley, we cannot express this fact by less than three equations in integral terms of the coefficients. Thus if the cubic be written
\[
a\lambda^3+3b\lambda^2+3c\lambda+d=0,
\]
we have as one of such ternary systems,
\[
U=ac-b^2=0,\qquad V=bd-c^2=0,\qquad W=bc-ad=0.
\]

The significant parts of these equations are of course, however, capable of being connected by integral multipliers $U',V',W'$, such that
\[
U'U+V'V+W'W=0.
\]

\NFolio{S}{132}Any number of functions $U,V,W$ so related, I call \emph{syzygetic} functions, and $U',V',W'$ I term the \emph{syzygetic multipliers}\footnote{There will be in general various such systems of multipliers.}. These in the case supposed are $c,a,b$, respectively.

In like manner it is evident that the members of any group of functions, more than two in number, whose nullity is implied in the relation of double contact, whether such group form a complete system or not, must be in syzygy.

Thus $PQ,PQR,QR$, must form a syzygy; nor is there any difficulty in assigning a system of multipliers to exhibit such syzygy. Calling $P=\phi(\lambda)$, $R=\psi(\lambda)$, $a$ and $b$ the two roots of $Q=0$, I have found that
\[
\{(\psi a)^2+(\psi b)^2\}PQ-(\phi a\cdot\psi a+\phi b\cdot\psi b)PQR+\{(\phi a)^2+(\phi b)^2\}QR=0.
\]

Again, if we take the \emph{incomplete} system
\[
(PQ),\qquad (QR),\qquad (RP),
\]
it will be found that
\[
L(QR)+M(RP)+N(PQ)=0,
\]
provided that, calling $a,b;c,d;e,f$, the roots of $P=0$, $Q=0$, $R=0$, respectively, we make
\[
\begin{aligned}
L={}&(k_0+k_1a+k_2a^2+k_3a^3+k_4a^4)
\frac{(a-c)(a-d)(a-e)(a-f)}{a-b}\\
&+(k_0+k_1b+k_2b^2+k_3b^3+k_4b^4)
\frac{(b-c)(b-d)(b-e)(b-f)}{b-a},\\
M={}&(k_0+k_1c+k_2c^2+k_3c^3+k_4c^4)
\frac{(c-a)(c-b)(c-d)(c-e)(c-f)}{c-d}\Sic{41}\\
&+(k_0+k_1d+k_2d^2+k_3d^3+k_4d^4)
\frac{(d-a)(d-b)(d-c)(d-e)(d-f)}{d-c},\\
N={}&(k_0+k_1e+k_2e^2+k_3e^3+k_4e^4)
\frac{(e-a)(e-b)(e-c)(e-d)}{e-f}\\
&+(k_0+k_1f+k_2f^2+k_3f^3+k_4f^4)
\frac{(f-a)(f-b)(f-c)(f-d)}{f-e};
\end{aligned}
\]
$k_0,k_1,k_2,k_3,k_4$ being quite arbitrary, and $L,M,N$, although presented in a fractional form, being essentially integral.

This fact of $L,M,N$ constituting a system of multipliers to the syzygy $QR,RP,PQ$, is easily demonstrated; for
\[
QR=(c-e)(c-f)(d-e)(d-f),
\]
\[
RP=(e-a)(e-b)(f-a)(f-b),
\]
\[
PQ=(a-c)(a-d)(b-c)(b-d).
\]

\NFolio{S}{133}Hence
\[
\begin{aligned}
&L(QR)+M(RP)+N(PQ)\\
&=(a-c)(a-d)(a-e)(a-f)(b-c)(b-d)(b-e)(b-f)(c-e)(c-f)(d-e)(d-f)\\
&\qquad{}\times
\sum \frac{k_0+k_1a+k_2a^2+k_3a^3+k_4a^4}
{(a-b)(a-c)(a-d)(a-e)(a-f)}=0.
\end{aligned}
\]

My theory of elimination enables me to explain exactly the nature of $L,M,N$, and the \emph{reason} of their appearance as syzygetic factors.

Let $L_r,M_r,N_r$ signify what $L,M,N$ become, when all the $k$'s except $k_r$ are taken zero. Then the theory given by me in the \emph{Philosophical Magazine} for the year 1838, or thereabouts, shows that $L_0\lambda+L_1$ is the \emph{prime derivee} of the first degree between the two equations $P$ and $Q\times R$, or, in other words, will be the remainder integralized of
\[
\frac{QR}{P}.
\]

In like manner $M_0\lambda+M_1$, $N_0\lambda+N_1$ are the integralized remainders of
\[
\frac{RP}{Q}\quad\hbox{and of}\quad \frac{PQ}{R}
\]
respectively.

If now the resultant of $P,Q$ and of $Q,R$ are each zero, but the resultant of $P$ and $R$ is not zero, it will be evident that $P,Q,R$ must be of the form
\[
f(\lambda+a)(\lambda+c),\qquad
g(\lambda+c)(\lambda+d),\qquad
h(\lambda+d)(\lambda+b);
\]
and therefore $P\times R$ will contain $Q$, and consequently we must have
\[
M_0=0,\qquad M_1=0.
\]
More generally, if we write
\[
Q=0,\qquad
\lambda Q=0,\qquad
\lambda^2 Q=0,\qquad
P\times R=0,
\]
and eliminate dialytically, that is, treating $\lambda^4,\lambda^3,\lambda^2,\lambda$ as distinct quantities, we shall obtain\footnote{This cannot be obtained directly from what is stated in the paper referred to, although contained in the general theory of derivation there given. The arbitrary functions which enter into the expression for the general derivees have been in that paper evaluated only for the prime derivees, which however are only particular phenomena, with reference to the general results of Dialytic Elimination. Hereafter I may give a more general exposition of this remarkable, although ignored or neglected theory. The prime derivees of $fx$ and $f'x$ are Sturm's Functions, cleared of quadratic factors, and are expressed by virtue of the general theorems there laid down as functions of $x$ and of symmetrical functions of the roots of $fx$.}
\[
\lambda^4:\lambda^3:\lambda^2:\lambda:1::M_4:M_3:M_2:M_1:M_0;
\]
and therefore when $P\times R$ contains $Q$,
\[
M_0=0,\quad M_1=0,\quad M_2=0,\quad M_3=0,\quad M_4=0.
\]

\NFolio{S}{134}In like manner, when $Q\times P$ contains $R$,
\[
N_0=0,\quad N_1=0,\quad N_2=0,\quad N_3=0,\quad N_4=0;
\]
and when $R\times Q$ contains $P$,
\[
L_0=0,\quad L_1=0,\quad L_2=0,\quad L_3=0,\quad L_4=0.
\]
Accordingly, we see from the equation
\[
L(QR)+M(RP)+N(PQ)=0,
\]
that if $QR=0$, $RP=0$; but $PQ$ \emph{not} $=0$, then $N=0$; and therefore
\[
N_0=0,\quad N_1=0,\quad N_2=0,\quad N_3=0,\quad N_4=0,
\]
and so in like manner for the remaining corresponding two suppositions\footnote{Since we are able to assign the values of the syzygetic multipliers in the equations
\[
\begin{aligned}
L(PQ)+M(QR)+N(RP)&=0,\\
L'(PQ)+M'(PQR)+N'(QR)&=0,\\
L''(QR)+M''(QRP)+N''(RP)&=0,\\
L'''(RP)+M'''(RPQ)+N'''(PQ)&=0,
\end{aligned}
\]
it follows that we may eliminate between these four equations any three of the six quantities $(PQ),(PRQ),\&c.$, and thus express any one of them in terms of any two others: this method, however, is not practically convenient. I may probably hereafter return to this subject.}.

Before proceeding to consider the remaining case of the highest species of contact, I must observe that besides the equations involved in the condition that $A,B,C;F,G,H$, or, which is the same thing, that any three of them shall all have a factor in common, we must have $\Box(U+\lambda V)$ containing the square of such common factor. In the memoir before adverted to a general theorem will be given and proved, which shows that this latter condition is involved in the former one; in fact, more generally (but still only as a particular case) that when $U$ and $V$ are quadratic functions of $n$ letters, but $U+\epsilon V$ admits of being represented as a complete function of $(n-2)$ quantities only, which are themselves linear functions of the $n$ letters, then $\Box(U+\lambda V)$, which is of course a function of $\lambda$ of the $n$th degree, will contain the factor $(\lambda-\epsilon)^2$.

When the two conics have four consecutive points in common, the characters of double-point contact and of contact in three consecutive points must exist simultaneously; and consequently the factor common to $A,B,C;F,G,H$, will enter not as a binary but as a ternary factor into $\Box(U+\lambda V)$. This gives the extra condition required. As an example take the two conics,
\[
U=\frac{y^2}{1-k}+x^2-z^2=0,
\]
\[
V=y^2+x^2-2kxz+(2k-1)z^2=0,
\]
\[
U+\lambda V=\left(\frac{1}{1-k}+\lambda\right)y^2+(1+\lambda)x^2-\{1+\lambda(1-2k)\}z^2-2k\lambda xz.
\]

\NFolio{S}{135}The complete determinant of $U+\lambda V$ is then
\[
\frac{-1}{1-k}\{1+(1-k)\lambda\}\{(1+\lambda)^2-2k\lambda(1+\lambda)+k^2\lambda^2\}
=-\frac{1}{1-k}\{1+(1-k)\lambda\}^3.
\]
$A,B,C$ are the determinants of $U+\lambda V$, when $x=0,y=0,z=0$, respectively. Thus
\[
A=\left(\frac{1}{1-k}+\lambda\right)(1+\lambda),
\]
\[
B=\left(\frac{1}{1-k}+\lambda\right)\{1+\lambda(1-2k)\},
\]
\[
C=k^2\lambda^2-(1+\lambda)\{1+\lambda(1-2k)\}
=\lambda^2(1-k)^2-2\lambda(1-k)-1;
\]
\[
\lambda=-\frac{1}{1-k}
\]
makes $A=0$, $B=0$, $C=0$, and the factor $\lambda+\frac{1}{1-k}$ enters cubed into $\Box(U+\lambda V)$.

Hence the two conics have a contact of the third order.

This is easily verified; for if we pass from general to Cartesian and rectangular coordinates, and make $z$ unity; $U=0$ will represent an ellipse with centre at the origin, eccentricity $\sqrt{k}$, and mean focal distance 1, and $V=0$ the circle of curvature at the extremity of the axis major\footnote{We have thus discussed all the four cases of biconical contact: for an exactly parallel discussion of the theory of contact of a plane with the curve of double curvature in which two surfaces of the second order intersect, see the paper in the \emph{Philosophical Magazine} for this month, before referred to.}.

I had intended to have added some other remarks connected with the present discussion, and also to have appended an \emph{\`a posteriori} proof of the propositions relative to the reality and otherwise of the vertices and chordal pairs of intersection which I have, at the commencement of this paper, deduced quite legitimately, but in a manner not at first sight perhaps easily intelligible, from the general principles of conjugate forms; but this discussion has run on already to a length so much greater than I had anticipated and than the importance of the inquiry may seem to justify, that I must reserve for a future number of the \emph{Journal} what further matter I may have to communicate concerning it.

\textsc{Postscript}.---As I have alluded to Professor Boole's theorem relative to Linear Transformations, it may be proper to mention my theorem on the subject, which is of a much more general character, and includes Mr Boole's (so far as it refers to \emph{Quadratic} Functions) as a corollary to a particular case. The demonstration will be given in the forthcoming memoir above alluded to.

Let $U$ be a quadratic function of any number of letters $x_1,x_2\ldots x_n$, and let any number $r$ of linear equations of the general form
\[
{}_{1}a_r x_1+{}_{2}a_r x_2+\cdots+{}_{n}a_r x_n=0,
\]
\NFolio{S}{136}be instituted between them: and by means of these equations let $U$ be expressed as a function of any $(n-r)$ of the given letters, say of $x_{r+1},x_{r+2}\ldots x_n$, and let $U$, so expressed, be called $M$. Let
\[
{}_{1}a_r x_1+{}_{2}a_r x_2+\cdots+{}_{n}a_r x_n
\]
be called $L_r$. Then the determinant of $M$ in respect to the $(n-r)$ letters above given is equal to the determinant of
\[
U+L_1x_{n+1}+L_2x_{n+2}+\cdots+L_rx_{n+r},
\]
considered as a function of the $(n+r)$ letters
\[
x_1x_2\ldots x_{n+r},
\]
divided by the square of the determinant
\[
\begin{vmatrix}
{}_{1}a_1&{}_{2}a_1&\cdots&{}_{r}a_1\\
{}_{1}a_2&{}_{2}a_2&\cdots&{}_{r}a_2\\
\cdots&\cdots&\cdots&\cdots\\
{}_{1}a_r&{}_{2}a_r&\cdots&{}_{r}a_r
\end{vmatrix}.
\]
This I call the theorem of Diminished Determinants.

If now we have $U$ a function of $r$ letters, and $V$ of $r$ other letters, and $V$ is derived from $U$ by linear transformations, that is, by $r$ equations connecting the $2r$ letters; then, since $U$ may be considered as a function of \emph{all the} $2r$ letters with abortive coefficients for all the terms where any of the second set of $r$ letters enter, we may apply our theorem of diminished determinants to the question so considered, and the result may be found to represent Mr Boole's theorem in a form rather more general and symmetrical, but substantially identical with that given by Mr Boole.

Thus suppose $\frac12 ax^2+bxy+\frac12 cy^2$ say $P$, and $\frac12\alpha u^2+\beta uv+\frac12\gamma v^2$ say $Q$, are mutually transformable by virtue of the linear equations
\[
lx+my=\lambda u+\mu v,\qquad
l'x+m'y=\lambda'u+\mu'v,
\]
$P$ may be considered as a function of $x,y,u,v$, and $Q$ as the value of $P$, when we eliminate $x$ and $y$ by virtue of the two linear equations
\[
L_1=lx+my-\lambda u-\mu v=0,\qquad
L_2=l'x+m'y-\lambda'u-\mu'v=0;
\]
we have therefore by our theorem the determinant of $Q$ equal to the squared reciprocal of the determinant
\[
\begin{vmatrix}l&m\\ l'&m'\end{vmatrix}
\]
multiplied by the determinant
\[
\begin{vmatrix}
a&b&0&0&l&l'\\
b&c&0&0&m&m'\\
0&0&0&0&-\lambda&-\lambda'\\
0&0&0&0&-\mu&-\mu'\\
l&m&-\lambda&-\mu&0&0\\
l'&m'&-\lambda'&-\mu'&0&0
\end{vmatrix},
\]
\NFolio{S}{137}which last determinant is evidently equal to the determinant of $P$ multiplied by the square of the determinant
\[
\begin{vmatrix}\lambda&\mu\\ \lambda'&\mu'\end{vmatrix}.
\]
Whence we see that the determinant of $Q$ divided by the square of
\[
\begin{vmatrix}\lambda&\mu\\ \lambda'&\mu'\end{vmatrix},
\]
is equal to the determinant of $P$ divided by the square of
\[
\begin{vmatrix}l&m\\ l'&m'\end{vmatrix}\Sic{42}.
\]
There is also another way more simple, but less direct, by means of which the theorem of diminished determinants may be made to yield Mr Boole's theorem of transformation\footnote{Namely, by considering $P$ and $Q$ as \emph{each} derived from some common function of $x,y,u,v,w$, by means of the equations $L_1=0,L_2=0$; the law of Diminished Determinants will then indicate the determinants of $P$ and $Q$, each under the form of fractions having the \emph{same numerator}, but whose denominators will be $\begin{vmatrix}\lambda&\mu\\ \lambda'&\mu'\end{vmatrix}^2$ and $\begin{vmatrix}l&m\\ l'&m'\end{vmatrix}$ respectively.}. Some unavowed use has been made in the foregoing pages of this former theorem, one of the highest importance in the analytical and geometrical theory of quadratic functions. It has been nearly a year in my possession, and I trust and believe that I am committing no act of involuntary misappropriation in announcing it as a result of my own researches.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{23}{1850}{An Instantaneous Demonstration of Pascal’s Theorem by the Method of Indeterminate Coordinates}
\PaperTitle{\NFolio{S}{138}An Instantaneous Demonstration of Pascal's Theorem by the Method of Indeterminate Coordinates}\SourceLine{Philosophical Magazine, XXXVII. (1850), p.~212}

\textsc{The} new analytical geometry consists essentially of two parts---the one determinate, the other indeterminate.

The determinate analysis comprehends that class of questions in which it is necessary to assume \emph{independent} linear coordinates, or else to take cognizance of the equations by which they are connected if they are not independent. The indeterminate analysis assumes at will any number of coordinates, and leaves the relations which connect them more or less indefinite, and reasons chiefly through the medium of the general properties of algebraic forms, and their correspondencies with the objects of geometrical speculation. Pascal's theorem of the mystic hexagon, and the annexed demonstration of its fundamental property, belong to this branch of the subject, and afford an instructive and striking example of the application of the pure method of indeterminate coordinates.

Let $x,y,z,t,u,v$ be the sides of a hexagon inscribed in the conic $U$. Let the hexagon be divided by a new line $\phi$ in any manner into two quadrilaterals, say $xyz\phi$, $tuv\phi$.

Then
\[
ay\phi+bxz=U=\alpha u\phi+\beta t v;
\]
therefore
\[
(ay-\alpha u)\phi=\beta t v-bxz;
\]
therefore $ay-\alpha u$ and $\phi$ are the diagonals of the quadrilateral $txvz$.

By construction, $\phi$ is the diagonal joining $x,v$ (that is, the intersection of $x$ and $v$) with $z,t$; and thus we see that $ay-\alpha u$ is the line joining $t,x$ with $v,z$; but this line passes through $y,u$. Therefore $x,t;\ y,u;\ z,v$ lie in one and the same right line. \textsc{q.e.d.}

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{24}{1850}{On a New Class of Theorems in Elimination Between Quadratic Functions}
\PaperTitle{\NFolio{S}{139}On a New Class of Theorems in Elimination Between Quadratic Functions}\SourceLine{Philosophical Magazine, XXXVII. (1850), pp.~213--218}

\textsc{In} a forthcoming memoir on determinants and quadratic functions, I have demonstrated the following remarkable theorem as a particular case of one much more general, also there given and demonstrated.

Let $U$ and $V$ be respectively quadratic functions of the same $2n$ letters, and let it be supposed possible to institute $n$ such linear equations between these letters as shall make $U$ and $V$ both simultaneously become identically zero\footnote{In the more general theorem above alluded to, the number of letters is any number $m$, the number of linear equations being any number not exceeding $\frac{m}{2}$.}. Then the determinant of $\lambda U+\mu V$, which is of course a function of $\lambda$ and $\mu$ of the $2n$th degree, will become the \emph{square} of a function of $\lambda$ and $\mu$ of the $n$th degree; and conversely, if this determinant be a perfect square, $U$ and $V$ may be made to vanish simultaneously by the institution of $n$ linear equations between the $2n$ letters\footnote{When $n=1$, we obtain a theorem of elimination between two quadratics, which has been already given by Professor Boole.}.

Let now $P$ and $Q$ be respectively quadratic functions of three letters only, say $x,y,z$; and let
\[
U=P+(lx+my+nz)t,
\]
\[
V=Q+k(lx+my+nz)t.
\]

The determinant of $\lambda U+\mu V$ in respect to $x,y,z,t$ is easily seen to be $(\lambda+k\mu)^2\times$ the determinant of
\[
\lambda P+\mu Q+(lx+my+nz)t
\]
in respect to $x,y,z,t$. Hence if we call
\[
\lambda P+\mu Q+(lx+my+nz)t=W,
\]
and make $\Box_{xyzt}W$ a squared function of $\lambda,\mu$ or which is the same thing, if
\[
\Box_{\lambda\mu}\Box_{xyzt}\{W\}=0,
\]
\NFolio{S}{140}$U$ and $V$ will vanish simultaneously when two linear relations are instituted between the quantities (all or some of them) $x,y,z,t$.

In order that this may be the case, it will be seen to be sufficient that
\[
P=0,\qquad Q=0,\qquad (lx+my+nz)=0,
\]
shall coexist; for then two equations between $x,y,z$ of which $lx+my+nz=0$ will be one, will suffice to make $U$ and $V$ each identically zero. Hence we have the following theorem:
\[
\Box_{\lambda\mu}\Box_{xyzt}\{\lambda U+\mu V+(lx+my+nz)t\}
\]
is a factor of the resultant of
\[
P=0,\qquad Q=0,\qquad lx+my+nz=0.
\]

A comparison of the orders of the resultant and the determinant shows that they must be identical, \emph{\`a-ci-pr\`es}, of a numerical factor, which, if the resultant be taken in its \emph{general} lowest terms, may no doubt be easily shown to be unity.

As an illustration of our theorem, let
\[
P=xy+yz+zx,\qquad
Q=cxy+ayz+bzx.
\]
Then
\[
\Box_{xyzt}\{\lambda P+\mu Q+(lx+my+nz)t\}
=
\begin{vmatrix}
0&\lambda+c\mu&\lambda+b\mu&l\\
\lambda+c\mu&0&\lambda+a\mu&m\\
\lambda+b\mu&\lambda+a\mu&0&n\\
l&m&n&0
\end{vmatrix}
\]
\[
\begin{aligned}
={}&n^2(\lambda+c\mu)^2+m^2(\lambda+b\mu)^2+l^2(\lambda+a\mu)^2\\
&-2lm(\lambda+b\mu)(\lambda+a\mu)
-2mn(\lambda+c\mu)(\lambda+b\mu)\\
&-2nl(\lambda+a\mu)(\lambda+c\mu)\\
={}&\lambda^2\{n^2+m^2+l^2-2lm-2mn-2nl\}\\
&+2\lambda\mu\{cn^2+bm^2+al^2-lm(a+b)-mn(b+c)-nl(c+a)\}\\
&+\mu^2\{c^2n^2+b^2m^2+a^2l^2-2ablm-2bcmn-2canl\}.
\end{aligned}
\]
And we thus obtain, finally,
\[
\begin{aligned}
&\Box_{\lambda\mu}\Box_{xyzt}\{\lambda P+\mu Q+(lx+my+nz)t\}\\
={}&(n^2+m^2+l^2-2lm-2mn-2nl)\\
&\quad\times(c^2n^2+b^2m^2+a^2l^2-2ablm-2bcmn-2canl)\\
&-\{(cn^2+bm^2+al^2-lm(a+b)-mn(b+c)-nl(c+a)\}^2\Sic{43}\\
={}&-4lmn\{(a-b)(a-c)l+(b-a)(b-c)m+(c-a)(c-b)n\}.
\end{aligned}
\]
\NFolio{S}{141}Now to obtain the resultant of
\[
xy+yz+zx=0,\qquad
cxy+azy+bxz=0,\qquad
lx+my+nz=0,
\]
we need only find the four systems \emph{in their lowest terms} of $x:y:z$, which satisfy the first two equations, and multiply the four linear functions obtained by substituting these values of $x,y,z$ in the fourth\Sic{44}: the product will contain the resultant of the system affected with some numerical factor. In the present case, the four systems of $x,y,z$ are
\[
x=0,\quad y=0,\quad z=1,
\]
\[
y=0,\quad z=0,\quad x=1,
\]
\[
z=0,\quad x=0,\quad y=1,
\]
\[
x=(a-b)(a-c),\quad y=(b-a)(b-c),\quad z=(c-a)(c-b),
\]
and accordingly the product of
\[
\begin{gathered}
lx_1+my_1+nz_1,\\
lx_2+my_2+nz_2,\\
lx_3+my_3+nz_3,\\
lx_4+my_4+nz_4,
\end{gathered}
\]
becomes
\[
lmn\{(a-b)(a-c)l+(b-a)(b-c)m+(c-a)(c-b)n\},
\]
agreeing with the result obtained by my theorem,---a \emph{special} numerical factor 4, arising from the peculiar form of the equations, having disappeared from the resultant.

A geometrical demonstration may be given of the theorem which is instructive in itself, and will suggest a remarkable extension of it to functions containing more than three letters; the equation
\[
\Box_{xyzt}\{\lambda U+\mu V+(lx+my+nz)t\}=0,
\]
which is a quadratic equation in $\lambda:\mu$, may easily be shown to imply that the conic $\lambda U+\mu V$ is touched by the straight line
\[
lx+my+nz=0.
\]

And we thus see that in general two conics,
\[
\lambda U+\mu V=0,
\]
passing through the intersections of two given conics,
\[
U=0,\qquad V=0,
\]
\NFolio{S}{142}may be drawn to touch a given line. If, however, the given line passes through any of the four points of intersection, in such case only one conic can be drawn to touch it; accordingly
\[
\Box\Box\{\lambda U+\mu V+(lx+my+nz)t\}
\]
must be zero when $l,m,n$ are so taken as to satisfy this condition, that is, if
\[
lx_1+my_1+nz_1=0,
\]
or
\[
lx_2+my_2+nz_2=0,
\]
or
\[
lx_3+my_3+nz_3=0,
\]
or
\[
lx_4+my_4+nz_4=0,
\]
whence the theorem.

Now suppose $U$ and $V$ to be each functions of four letters, $x,y,z,t$; when
\[
\Box_{xyztu}\{\lambda U+\mu V+(lx+my+nz+pt)u\}=0,
\]
the conoid $\lambda U+\mu V$ touches the plane
\[
lx+my+nz+pt=0;
\]
and $\Box=0$ being a cubic equation, in general three such conoids can be drawn.

Considerations of analogy make it obvious to the intuition, that in the particular case of two of these becoming coincident, the given plane
\[
lx+my+nz+pt
\]
must be a tangent plane to those two coincident conoids at one of the points where it meets the intersections of $U=0,V=0$; that is
\[
lx+my+nz+pt=0
\]
will pass through a tangent line to, or in other words, may be termed a tangent plane to the intersections. Hence the following analytical theorem, derived from supposing $q,r,s,t$ to be proportional to the areas of the triangular faces of the pyramid cut out of space by the four coordinate planes to which $x,y,z,t$ refer. As these planes are left indefinite, $q,r,s,t$ are perfectly arbitrary.

\emph{Theorem.} The resultant of
\[
\left.\begin{array}{ll}
1.&U=0\\
2.&V=0
\end{array}\right\},
\quad \hbox{where $U$ and $V$ are functions of $x,y,z,t$;}
\]
\[
3.\qquad lx+my+nz+pt=0;
\]
\[
4.\qquad
\begin{vmatrix}
\dfrac{dU}{dx}&\dfrac{dU}{dy}&\dfrac{dU}{dz}&\dfrac{dU}{dt}\\[0.6em]
\dfrac{dV}{dx}&\dfrac{dV}{dy}&\dfrac{dV}{dz}&\dfrac{dV}{dt}\\[0.6em]
l&m&n&p\\[9pt]
q&r&s&t
\end{vmatrix}=0;
\]
\NFolio{S}{143}which system, it will be observed, consists of three quadratic functions, and one linear function of $x,y,z,t$, \emph{contains} the factor
\[
\Box_{\lambda\mu}\Box_{xyzt}\{\lambda U+\mu V+(lx+my+nz+pt)u\}.
\]

This last quantity is of the $4\times3$th, that is, the 12th order in respect of the coefficients in $U$ and $V$ combined; of the $4\times2$th, that is, the 8th order in respect of $l,m,n,p$; and of the zero order in respect of $q,r,s,t$.

The resultant which contains it is of the $(4+4+2\cdot4)$th, that is, 16th order in respect to the coefficients in $U$ and $V$; of the $(4+8)$th, that is, the 12th, in respect of $l,m,n,p$; and of the 4th in respect of $q,r,s,t$. Hence the special (and, as far as the geometry of the question is concerned, the unnecessary, I may not say extraneous or irrelevant) factor which enters into the resultant is of the 4th order in respect to the combined coefficients of $U$ and $V$\footnote{And consequently of the second in respect to the separate coefficients of each.}; and of the same order in respect to $l,m,n,p$, and in respect to $q,r,s,t$.

I have not yet succeeded in divining its general value.

In the very particular example, of the system,
\[
\alpha x^2+\beta y^2=0,
\]
\[
cz^2+dt^2=0,
\]
\[
lx+my+nz+pt=0,
\]
\[
\begin{vmatrix}
\alpha x&\beta y&0&0\\
0&0&cz&dt\\
l&m&n&p\\
q&0&0&0
\end{vmatrix}=0,
\]
I find that the double determinant is
\[
c^2d^2\alpha^2\beta^2(cp^2+dn^2)^2(m^2\alpha+l^2\beta)^2,
\]
and the resultant is
\[
q^4c^2d^2\alpha^2\beta^4(cp^2+dn^2)^4(m^2\alpha+l^2\beta)^2,
\]
giving as the special factor
\[
q^4\beta^2(cp^3+dn^2)^2\Sic{45}.
\]

I believe that the theorem which I have here given for determining the condition that $lx+my+nz+pt$ shall be a tangent plane to the intersection of two conoids $U$ and $V$, namely, that the determinant of
\[
\lambda U+\mu V+(lx+my+nz+pt)u
\]
shall have two equal roots, is altogether novel.

\NFolio{S}{144}What is the meaning of all three roots of this determinant becoming equal, that is, of only one conoid being capable of being drawn through the intersection of $U$ and $V$ to touch the plane
\[
lx+my+nz+pt?
\]
Evidently (\emph{ex vi analogi\ae}) that this plane shall pass through three consecutive points of the curve of intersection, that is, that it shall be the osculating plane to the curve.

If we return to the intersection of two co-planar conics, and if we suppose a line to be drawn through two of the points of intersection, the conics capable of being drawn through the four points of intersection to touch the line, besides becoming coincident, evidently degenerate each into a pair of right lines. It would seem, therefore, by analogy, that if a plane be drawn including any two tangent lines to the curve of intersection of two surfaces of the second degree, this should be touched by two coincident cones drawn through the curve of intersection, and consequently every such double tangent plane to the intersection of two conoids (and it is evident that one or more of these can be taken at every point of the curve) must pass through one of the vertices of the four cones in which the intersection may also be considered to lie; and it would appear from this, that in general four double tangent planes admit of being drawn to the curve, which is the intersection of two conoids, at each point thereof. At particular points a tangent plane may be drawn passing through more than one of the vertices, and then of course the number of double tangent planes that can be drawn will be lessened. These results, indicated by analogy, become immediately apparent on considering the curve in question as traced upon any one of the four containing cones. For the plane drawn through a tangent at any point, and the vertex of the cone being a tangent plane to the cone, must evidently touch the curve again where it meets it. We thus have an additional confirmation of the analogy between a point of intersection of two curves and the tangent at any point of the intersection of two surfaces.

I might extend the analytical theorems which have been established for functions of three and four to functions of a greater number of variables; but enough has been done to point out the path to a new and interesting class of theorems at once in elimination and in geometry, which is all that I have at present leisure or the disposition to undertake.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{25}{1850}{Additions to the Articles, “On a New Class of Theorems,” and “On Pascal’s Theorem”}
\PaperTitle{\NFolio{S}{145}Additions to the Articles, ``On a New Class of Theorems,'' and ``On Pascal's Theorem''}\SourceLine{Philosophical Magazine, XXXVII. (1850), pp.~363--370}

\textsc{First} \emph{addition.}---I have alluded in the second of the above articles to a more general theorem, comprising, as a particular case, the theorem there given for the simultaneous evanescence of two quadratic functions of $2n$ letters, on $n$ linear equations becoming instituted between the letters.

In order to make this generalization intelligible, I must premise a few words on the Theory of Orders, a term which I have invented with particular reference to quadratic functions, although obviously admitting of a more extended application. A linear function of all the letters entering into a function or system of functions under consideration I call an order of the letters, or simply an order. Now it is clear that we may always consider a function of any number of letters as a function of as many orders as there are letters; but in certain cases a function may be expressed in terms of a fewer number of orders than it has letters, as when the general characteristic function of a conic becomes that of a pair of crossing lines or a pair of coincident lines, in which event it loses respectively one and two orders, and so for the characteristic of a conoid becoming that of a cone, a pair of planes or two coincident planes, in which several events, a function of four letters becomes that of only three orders, or two orders, or one order, respectively. When a function may be expressed by means of $r$ orders less than it contains letters, I call it a function minus $r$ orders. I now proceed to state my theorem.

Let $U$ and $V$ be functions each of the same $m$ letters, and suppose that the determinant in respect of those letters of $U+\mu V$ contains $i$ pairs of
\NFolio{S}{146}equal linear factors of $\mu$; then it is possible, by means of $i$ linear equations instituted between the letters, to make $U$ and $V$ each become functions of \emph{the same} $m-2i$ orders; and conversely, if by $i$ equations between the letters $U$ and $V$ may be made functions of \emph{the same} $m-2i$ orders, the determinant of $U+\mu V$ considered as a function of $\mu$ will contain $i$ square factors.

Thus when $m=2n$ and $i=n$, $U$ and $V$ will each become functions of zero orders, that is, will both disappear, provided that on the institution of a certain system of $n$ linear equations, among the letters of which $U$ and $V$ are functions, the determinant of $(U+\mu V)$ is a perfect square,---which is the theorem given in the article referred to.

So for example if $U$ and $V$ be quadratic functions of four letters, and therefore the characteristics of two conoids, $\Box(U+\mu V)$ being a perfect square, expresses that these conoids have a straight line in common lying upon each of their surfaces.

If $U$ and $V$ be quadratic functions of three letters only, and admit therefore of being considered as the characteristics of two conics, $\Box(U+\mu V)$ containing a square factor, is indicative of these conics having a common tangent at a common point, that is, of their touching each other at some point; for it is easily shown that the disappearance of two orders from any quadratic function by virtue of one linear function of its letters being zero, indicates that the line, plane, \&c. of which the linear function is the characteristic is a tangent to the curve, surface, \&c. of which the quadratic function is the characteristic.

I pass now to a generalization of the theorem which shows how to express, under the form of a double determinant, the resultant of one linear and two quadratic homogeneous functions of three letters (which I should have given in the original paper, had I not there been more intent upon developing an ascending scale than of expatiating upon a superficial ramification of analogies), and which constitutes my \emph{Second addition} to that paper, to wit---

If $U$ and $V$ be homogeneous quadratic, and $L_1,L_2\ldots L_n$ homogeneous linear functions of $(n+2)$ letters $x_1,x_2\ldots x_{n+2}$, the determinant of the entire system of $n+2$ functions is equal to
\[
\Box_{\lambda,\mu}\Box_{x_1,x_2\ldots x_{n+2}\,t_1,t_2\ldots t_n}
\{\lambda U+\mu V+L_1t_1+L_2t_2+\cdots+L_nt_n\};
\]
the demonstration is precisely similar to the analytical one given in the September Number for the particular case of $n=1$.

When $n=0$, we revert to Mr Boole's theorem of elimination between $U$ and $V$ already adverted to. The proof, it will be easily recognized, does not require the application of the more general theorem relative to the simultaneous
\NFolio{S}{147}depression of orders of two quadratic functions, but only the limited one before given, which supplies the conditions of their simultaneous disparition. I now proceed to develope more particularly certain analogies between the theory of the mutual contacts of two conics, and that of the tangencies to the intersection of two conoids.

But here again I must anticipate some of the results which will be given in my forthcoming memoir on Determinants and Quadratic Functions, by explaining what is to be understood by minor determinants, and the relation in which they stand to the complete determinant in which they are included. This preliminary explanation, and the statement of the analogies above alluded to, will constitute my \emph{Third} and last \emph{addition}.

Imagine any determinant set out under the form of a square array of terms. This square may be considered as divisible into lines and columns. Now conceive any one line and any one column to be struck out, we get in this way a square, one term less in breadth and depth than the original square; and by varying in every possible manner the selection of the line and column excluded, we obtain, supposing the original square to consist of $n$ lines and $n$ columns, $n^2$ such minor squares, each of which will represent what I term a First Minor Determinant relative to the principal or complete determinant. Now suppose two lines and two columns struck out from the original square, we shall obtain a system of
\[
\left\{\frac{n(n-1)}{2}\right\}^2
\]
squares, each two terms lower than the principal square, and representing a determinant of one lower order than those above referred to. These constitute what I term a system of Second Minor Determinants; and so in general we can form a system of $r$th minor determinants by the exclusion of $r$ lines and $r$ columns, and such system \emph{in general} will contain
\[
\left\{\frac{n(n-1)\cdots(n-r+1)}{1\cdot2\cdots r}\right\}^2
\]
distinct determinants.

I say ``\emph{in general}''; because if the principal determinant be totally or partially symmetrical in respect to either or each of its diagonals, the number of distinct determinants appertaining to each system of minors will undergo a material diminution, which is easily calculable.

Now I have established the following law:---

The whole of a system of $r$th minors being zero, implies only $(r+1)^2$ equations, that is, by making $(r+1)^2$ of these minors zero, all will become zero; and this is true, no matter what may be the dimensions or form of the complete determinant. But furthermore, if the complete determinant be formed from a quadratic function, so as to be symmetrical about one of its diagonals, then $\frac12(r+1)(r+2)$ only of the $r$th minors being zero, will serve
\NFolio{S}{148}to imply that all these minors are zero. Of course, in applying these theorems, care must be taken that the $(r+1)^2$ or $\frac12(r+1)(r+2)$ selected equations must be mutually non-implicative, and shall constitute independent conditions.

In the application I am about to make of these principles, we shall have only to deal with a system of \emph{first} minors and of a \emph{symmetrical} determinant. If three of these properly selected be zero, from the foregoing it appears that all must be zero.

Now let $U$ and $V$ be characteristics of two conics, that is, let each be a function of only three letters, it may be shown (see my paper in the \emph{Cambridge and Dublin Mathematical Journal} for November, 1850) that the different species of contacts between these two conics will correspond to peculiar properties of the compound characteristic $U+\mu V$.

If the determinant of this function have two equal roots, the conics simply touch; if it have three equal roots, the conics have a single contact of a higher order, that is, the same curvature; if its six first minors become zero simultaneously for the same value of $\mu$, the conics have a double contact. If the same value of $\mu$, which makes all these first minors zero, be at the same time not merely a double root (as of analytical necessity it always must be) but a treble root of
\[
\Box(U+\mu V)=0,
\]
then the conics have a single contact of the highest possible order short of absolute coincidence, that is, they meet in four consecutive points.

The parallelism between this theory and that of two quadratic functions $P,Q$, and one linear function $L$\footnote{Observe that $P=0,Q=0,L=0$ now express the equations to two conoids and a plane respectively.} of four letters, say $x,y,z,t$, is exact\footnote{This parallelism may be easily shown analytically to imply, and be implied, in the geometrical fact, that the contact of the plane $L$ with the intersection of the two surfaces $P$ and $Q$, is of exactly the same kind as the contact (which must exist) between the two conics which are the intersections of $P$ and $Q$ respectively with the plane $L$.}. For let $P+Lu+\mu Q$ be now taken as our compound characteristic (a function, it will be observed, of five letters, $x,y,z,t,u$); if its determinant have two equal roots, $L$ has two consecutive points in common with the intersection of $P$ and $Q$, that is, passes through a tangent to that intersection; if it have three equal roots, $L$ has three consecutive points in common with the said intersection, that is, is an osculating plane thereto; if its fifteen first minors admit of all being made simultaneously zero, $L$ has a double contact with the intersection of $P$ and $Q$, that is, it is a tangent plane to some one of the four cones of the second order containing this intersection;
\NFolio{S}{149}if the same linear function of $\mu$ which enters into all these first minors be contained cubically in the complete determinant, then the plane $L$ passes through four consecutive points of the intersection of $P$ and $Q$, and the points where it meets the curve will be points of contrary plane flexure; and, as it seems to me, at such points the tangential direction of the curve must point to the summit of one or other of the four cones above alluded to\footnote{If this be so, then we have the following geometrical theorem:---``\emph{The summit of one of the four cones of the second degree which contain the intersections of two surfaces of the second order drawn in any manner respectively through two given conics lying in the same plane, and having with one another a contact of the third degree, will always be found in the same right line, namely, in the tangent line to the two given conics at the point of contact.}''}. In assigning the conditions for $L$ being a double tangent plane to the intersection of $P$ and $Q$, we may take any three independent minors at pleasure equal to zero. One of these may be selected so as to be clear of the coefficients of $L$; in fact, the determinant of $P+\mu Q$ will be a first minor of $P+\mu Q+Lu$; $\mu$ may thus be determined by a biquadratic equation; and then, by properly selecting the two other minors, we may obtain two equations in which only the first powers of the coefficients of $x,y,z,t$ in $L$ appear, and may consequently obtain $L$ under the form of
\[
(ae+\alpha)x+(be+\beta)y+(ce+\gamma)z+(de+\delta)t,
\]
where $a,\alpha;\ b,\beta;\ c,\gamma;\ d,\delta$ will be known functions of any one of the four values of $\mu$. The point of contact being given will then serve to determine $e$, and we shall thus have the equation to each of the four double tangent planes at any given point fully determined.

In the foregoing discussions I have freely employed the word \emph{characteristic} without previously defining its meaning, trusting to that being apparent from the mode of its use. It is a term of exceeding value for its significance and brevity. The characteristic of a geometrical figure\footnote{More generally, the \emph{characteristic} of any fact or existence is the function which, equated to zero, expresses the condition of the actuality of such fact or existence.

Perhaps the most important pervading principle of modern analysis, but which has never hitherto been articulately expressed, is \emph{that}, according to which we infer, that when one fact of whatever kind is implied in another, the characteristic of the first must contain as a factor the characteristic of the second; and that when two facts are mutually involved, their characteristics will be powers of the same integral function.

The doctrine of characteristics, applied to dependent \emph{systems} of facts, admits of a wide development, logical and analytical.} is the function which, equated to zero, constitutes the equation to such figure. Pl\"ucker, I think, somewhere calls it the line or surface function, as the case may be. Geometry, analytically considered, resolves itself into a system of rules for the construction and interpretation of characteristics. One more remark, and I have done. A very comprehensive theorem has been given at the commencement of this commentary, for interpreting the effect of a complete determinant of a linear function of two quadratic functions $(U+\mu V)$, having
\NFolio{S}{150}one or more pairs of equal factors $(e+\epsilon\mu)$. But here a far wider theory presents itself, of which the aim should be to determine the effect and meaning of this determinant, having any amount and distribution of multiplicity whatsoever among its roots. Nor must our investigations end at that point; but we must be able to determine the meaning and effect of common factors, one or more entering into the successive systems of \emph{minor} determinants derived from the complete determinant of $U+\mu V$.

Nor are we necessarily confined to two, but may take several quadratic functions simultaneously into account.

Aspiring to these wide generalizations, the analysis of quadratic functions soars to a pitch from whence it may look proudly down on the feeble and vain attempts of geometry proper to rise to its level or to emulate it in its flights.

The law which I have stated for assigning the number of independent, or to speak more accurately, non-coevanescent determinants belonging to a given system of minors, I call the Homaloidal law, because it is a corollary to a proposition which represents analytically the indefinite extension of a property common to lines and surfaces to all loci (whether in ordinary or transcendental space) of the first order, all of which loci may, by an abstraction derived from the idea of levelness common to straight lines and planes, be called Homaloids. The property in question is, that neither two straight lines nor two planes can have a common segment; in other words, if $n$ independent relations of rectilinearity or of coplanarity, as the case may be, exist between triadic groups of a series of $n+2$, or between tetradic groups of a series of $n+3$ points respectively, then every triad or tetrad of the series, according to the respective suppositions made, will be in rectilinear or in plane order. So, too, if $n$ independent relations of \emph{coincidence} exist between the duads formed out of $n+1$ points, every duad will constitute a coincidence.

This homaloidal law has not been stated in the above commentary in its form of greatest generality. For this purpose we must commence, not with a square, but with an oblong arrangement of terms consisting, suppose, of $m$ lines and $n$ columns. This will not in itself represent a determinant, but is, as it were, a Matrix out of which we may form various systems of determinants by fixing upon a number $p$, and selecting at will $p$ lines and $p$ columns, the squares corresponding to which may be termed determinants of the $p$th order. We have, then, the following proposition. The number of uncoevanescent determinants constituting a system of the $p$th order derived from a given matrix, $n$ terms broad and $m$ terms deep, may equal, but can never exceed the number
\[
(n-p+1)(m-p+1).
\]

\Cen{\emph{Remark on} \textsc{Pascal's} \emph{and} \textsc{Brianchon's} \emph{Theorems}.}

\NFolio{S}{151}I omitted to state, in the September Number of the \emph{Journal}, that the demonstration there given by me for Pascal's, applied equally to Brianchon's theorem. This remark is of the more importance, because the fault of the analytical demonstrations hitherto given of these theorems has been, that they make Brianchon's consequence of Pascal's, instead of causing the two to flow simultaneously from the application of the same principles. No demonstration can be held valid in \emph{method}, or as touching the essence of the subject-matter, in which the indifference of the duadic law is departed from. Until these recent times, the analytic method of geometry, as given by Descartes, had been suffered to go on halting as it were on one foot. To Pl\"ucker was reserved the honour of setting it firmly on its two equal supports by supplying the complementary system of coordinates. This invention, however, had become inevitable, after the profound views promulgated by Steiner, in the introduction to his Geometry, had once taken hold of the minds of mathematicians. To make the demonstration in the article referred to apply, \emph{totidem literis}, to Brianchon's theorem (recourse being had to the correlative system of coordinates), it is only needful to consider $U$ as the characteristic of the tangential envelope of the conic, $x,y,z,t,u,v$ as the characteristics of the six points of the \emph{circumscribed} hexagon, $\phi$ the characteristic of the point in which the line $x,v$ meets the line $z,t$; $ay-\alpha u$ will then be shown to characterize the point in which $t,x$ meets $v,z$; and thus we see that $y,u;\ t,x;\ v,z$, the three pairs of opposite sides of the hexagon, will meet in one and the same point, which is Brianchon's theorem.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{26}{1850}{On the Solution of a System of Equations in which Three Homogeneous Quadratic Functions of Three Unknown Quantities are Respectively Equated to Numerical Multiples of a Fourth Non-Homogeneous Function of the Same}
\PaperTitle{\NFolio{S}{152}On the Solution of a System of Equations in which Three Homogeneous Quadratic Functions of Three Unknown Quantities are Respectively Equated to Numerical Multiples of a Fourth Non-Homogeneous Function of the Same}\SourceLine{Philosophical Magazine, xxxvii. (1850), pp.~370--373}

\textsc{Let} $U,V,W$ be three homogeneous quadratic functions of $x,y,z$, and let $\omega$ be any function of $x,y,z$ of the $n$th degree, and suppose that there is given for solution the system of equations
\[
 U=A\omega,\qquad V=B\omega,\qquad W=C\omega.
\]

\emph{Theorem.} The above system can be solved by the solution of a cubic equation, and an equation of the $n$th degree.

For let $D$ be the determinant in respect to $x,y,z$ of
\[
 fU+gV+hW,
\]
then $D$ is a cubic function of $f,g,h$. Now make
\[
 D=0,\qquad Af+Bg+Ch=0;
\]
the ratios of $f:g:h$ which satisfy the last two equations can be determined by the solution of a cubic equation, and there will accordingly be three systems of $f,g,h$ which satisfy the same, as
\[
\begin{array}{ccc}
 f_1,&g_1,&h_1,\\
 f_2,&g_2,&h_2,\\
 f_3,&g_3,&h_3.
\end{array}
\]

Now $D=0$ implies that $fU+gV+hW$ breaks up into two linear factors; accordingly we shall find
\[
\begin{array}{rcl}
(l_1x+m_1y+n_1z)(\lambda_1x+\mu_1y+\nu_1z)&=&0,\\
(l_2x+m_2y+n_2z)(\lambda_2x+\mu_2y+\nu_2z)&=&0,\\
(l_3x+m_3y+n_3z)(\lambda_3x+\mu_3y+\nu_3z)&=&0,
\end{array}
\]
\NFolio{S}{153}in which the several sets of $l,m,n;\lambda,\mu,\nu$ can be expressed without difficulty in terms of the several values of $\sqrt f,\sqrt g,\sqrt h$.

Let the above equations be written under the form
\[
 PP'=0,\qquad QQ'=0,\qquad RR'=0.
\]

Since the given equations are perfectly general, it is readily seen that the equations
\[
(P=0,P'=0),\quad (Q=0,Q'=0),\quad (R=0,R'=0),
\]
will severally represent pairs of opposite sides of a quadrangle expressed by general coordinates $x,y,z$; so that one of the two functions $R,R'$ will be a linear function of $P$ and $Q$ and also of $P'$ and $Q'$, and the other will be a linear function of $P$ and $Q'$ and also of $P'$ and $Q$\footnote{Were it not for this being the case, the number of solutions would be $n$ times the number of ways of obtaining duads out of three sets of two things, excluding the duads forming the sets, that is, the number of solutions would be $12n$ in place of $4n$, the true number.}.

In order to solve the equations, we need only consider two such pairs as $PP'=0$, $QQ'=0$; we then make
\[
\begin{array}{rclcrcl}
P&=&0,&& Q&=&0,\\
\hbox{or}\qquad P&=&0,&& Q'&=&0,\\
\hbox{or}\qquad P'&=&0,&& Q&=&0,\\
\hbox{or}\qquad P'&=&0,&& Q'&=&0.
\end{array}
\]
Any one of these four systems will give the ratios of $x:y:z$; and then, by substitution in any one of the given equations, we obtain the values of $x,y,z$ by the solution of an ordinary equation of the $n$th degree. The number of systems $x,y,z$ is therefore always $4n$.

The equations connected with the solution of Malfatti's celebrated problem, ``In a given triangle to inscribe three circles such that each circle touches the remaining two circles and also two sides of the triangle,'' given by Mr Cayley in the November Number for 1849 of the \emph{Cambridge and Dublin Mathematical Journal}, to wit,
\[
\begin{aligned}
 by^2+cz^2+2fyz&=\theta^2a(bc-f^2)=A,\\
 cz^2+ax^2+2gzx&=\theta^2b(ca-g^2)=B,\\
 ax^2+by^2+2hxy&=\theta^2c(ab-h^2)=C,
\end{aligned}
\]
come under the general form which has just been solved. It so \emph{happens}, however, that in this particular case
\[
\left.
\begin{array}{ccc}
f_1,&g_1,&h_1\\
f_2,&g_2,&h_2\\
f_3,&g_3,&h_3
\end{array}
\right\},
\]
\NFolio{S}{154}become respectively
\[
\left.
\begin{array}{ccc}
0,&\dfrac1B,&-\dfrac1C\\[9pt]
-\dfrac1B,&0,&\dfrac1C\\[9pt]
-\dfrac1C,&\dfrac1B,&0
\end{array}
\right\}\Sic{46},
\]
and the cubic equation is resolved without extraction of roots.

It follows from my theorem that the eight intersections of three concentric surfaces of the second order can be found by the solution of one cubic and one quadratic equation; and in general, if we have $\phi,\psi,\theta$ any three quadratic functions of $x,y,z$, and $\phi=0$, $\psi=0$, $\theta=0$ be the system of equations to be solved, provided that we can by linear transformations express $\phi,\psi,\theta$ under the form of
\[
 U-aw,\qquad V-bw,\qquad W-cw,
\]
$U,V,W$ being homogeneous functions, and $w$ a non-homogeneous function of three new variables, $x',y',z'$, we can find the eight points of intersection of the three surfaces, of which $U,V,W$ are the characteristics, by the solution of one cubic and one quadratic. But (as I am indebted to Mr Cayley for remarking to me) that this may be possible, implies the coincidence of the vertices of one cone of each of the systems of four cones in which the intersections of the three surfaces taken two and two are contained.

I may perhaps enter further hereafter into the discussion of this elegant little theory. At present I shall only remark, that a somewhat analogous mode of solution is applicable to two equations,
\[
 U=aP^2,\qquad V=bP^2,
\]
in which $U,V$ are homogeneous quadratic functions, and $P$ some non-homogeneous function of $x,y$.

We have only to make the determinant of $fU+gV$ equal to zero, and we shall obtain two systems of values of $f,g$, wherefrom we derive
\[
 l_1x+m_1y=\pm\sqrt{(af_1+bg_1)}\,P,
 \qquad
 l_2x+m_2y=\pm\sqrt{(af_2+bg_2)}\,P,
\]
from which $x$ and $y$ may be determined.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{27}{1850}{On a Porismatic Property of Two Conics Having with One Another a Contact of the Third Order}
\PaperTitle{\NFolio{S}{155}On a Porismatic Property of Two Conics Having with One Another a Contact of the Third Order}\SourceLine{Philosophical Magazine, xxxvii. (1850), pp.~438, 439}

\textsc{If} two conics have with one another a contact of the third order, that is, if they intersect in four consecutive points, it will easily be seen that their \emph{characteristics} referred to coordinate axes in the plane containing them must be of the relative forms $x^2+yz$, $k(y^2+x^2+yz)$ respectively, $y$ characterizing their common tangent at the point of contact\footnote{These relative or conjugate forms are taken from a table which I shall publish in a future number of this \emph{Magazine}, exhibiting the conjugate characteristics in their simplest forms, correspondent to all the various species of contacts possible between lines and surfaces of the second degree. This table is as important to the geometer as the fundamental trigonometrical formul\ae{} to the analyst, or the multiplication table to the arithmetician; and it is surprising that no one has hitherto thought of constructing such.}.

Hence if we take planes of reference in space, and call $t$ the characteristic of the plane of the conics, the equations to any two conoids drawn through them respectively will be of the relative forms
\[
 U=x^2+yz+tu=0,
 \qquad
 V=y^2+x^2+yz+tv=0.
\]

Using $W$ to denote $V-U$, and $(W)$ to denote what $W$ becomes when $ey$ is substituted for $t$, we see that $W$ and $(W)$ are of the respective forms $y^2+tw$ and $y\theta$; showing that the former is the characteristic of a cone which will be cut by any plane $t-ey$ drawn through the line $(t,y)$ in a pair of right lines; or, in other words, that one of the cones containing the intersection of the two variable conoids ($V$ and $U$) will have its vertex in the \emph{invariable line} which is the common tangent to the two fixed conics: this proves the theorem stated by me hypothetically in a foot-note in one of my papers in the last number of the \emph{Magazine}. The steps of the geometrical proof there hinted at are as follows.

\NFolio{S}{156}The four consecutive points in which the two conics intersect will be consecutive points in the curve of intersection of the two variable conoids. This curve lies in each of four cones of the second degree. Every double tangent plane to it passes through the vertex of one amongst these. The plane containing four, that is, two (consecutive) pairs of consecutive points, is a double tangent plane, and will therefore pass through a vertex; but four consecutive points of a curve of the fourth order described upon a cone, and lying in one tangent plane thereto, can only be \emph{conceived} generally as disposed in the form of an $\int$, of which the belly part will point to the vertex; or, in other words, at any point where two consecutive osculating planes coincide so that the \emph{spherical} curvature vanishes, the linear curvature will also vanish, that is, there will be a point of inflexion at which, of course, the tangent line must pass through the vertex of the cone. This is the assumption felt to be true, but stated by me hypothetically in the paper referred to, because a ready demonstration did not at the moment occur to me. The legitimacy of this inference is now vindicated by the above analytical demonstration.

The methods of general and correlative coordinates and of determinants combined possess a perfectly irresistible force (to which I can only compare that of the steam-hammer in the physical world) for bringing under the grasp of intuitive perception the most complicated and refractory forms of geometrical truth.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{28}{1850}{On the Rotation of a Rigid Body about a Fixed Point}
\PaperTitle{\NFolio{S}{157}On the Rotation of a Rigid Body about a Fixed Point}\SourceLine{Philosophical Magazine, xxxvii. (1850), pp.~440--444}

\textsc{In} the \emph{Cambridge and Dublin Mathematical Journal} for March 1848, an article by Professor Stokes, of the University of Cambridge, is ushered in with the words following:---
\begin{quotation}
``The most general \emph{instantaneous}\footnote{The italics do not exist in the original.} motion of a rigid body moveable in all directions about a fixed point consists in a motion of rotation about an axis passing through that point. This elementary proposition is sometimes assumed as self-evident, and sometimes deduced as the result of an analytical process. It ought hardly \emph{perhaps} to be assumed, but it does not seem desirable to refer to a long algebraical process for the demonstration of a theorem so simple. Yet I am not aware of a geometrical proof anywhere published which might be referred to.''
\end{quotation}

The learned and ingenious professor is indubitably right, and might have trusted himself to assert less hesitatingly the necessity of demonstrating this proposition, which possesses none of the characters of a self-evident truth; but it is to be regretted that he should have stated it in such a form as naturally to lead the incautious reader to mistake the nature and grounds of its existence, which consist in this fact---that any kind of displacement of a body moveable about a fixed axis, whether instantaneous and infinitesimal, or secular and finite, is capable of being effected by a single rotation about a single axis.

The annexed simple proof of this capital law has the advantage of affording a rule for compounding into one any two (and therefore any number of) rotations given in direction, magnitude and \emph{order of succession}.

\NFolio{S}{158}It will somewhat conduce to simplicity if we fix our attention upon a spherical surface rigidly connected with the rotating body, and having its centre at the fixed point thereof. When the positions of two points in this are given, the position of the body is completely determined.

Now evidently two points $A,B$ may be brought respectively to $A'B'$ (if $AB=A'B'$) by two rotations; the first taking place about a pole situated anywhere in the great circle bisecting $AA'$ at right angles, the second about $A'$, the position into which it is brought by the first rotation. This view leads us to consider the effect of two rotations taking place successively about two axes fixed in \emph{the rotating body}. Or again, we may make the plane $A'B'$ revolve into the position $AB$ round a pole taken at the node in which the two planes intersect, and then the points $A,B$ swing into their new positions $A',B'$ by means of a rotation about the pole of the great circle, of which $A'B'$ forms a part. This mode of effecting the displacement naturally suggests the consideration of the effect of rotations taking place successively about two axes fixed in \emph{space}.

First, then, let us study the effect of the combination of a rotation $(\alpha)$ having $P$ for its pole, followed by another $(\beta)$, of which $Q$ is the pole, $P$ and $Q$ being points in the surface of the revolving sphere.

\FigLine{\Fig{158}{}}

In drawing the annexed figure, I have supposed that the two rotations are of the same kind, each tending, when a spectator is standing with his head to the respective poles and his feet to the centre, to make a point at his right-hand pass \emph{in front of his face} towards his left-hand. Let now $PQ$ revolve through $\frac{\alpha}{2}$ positively into the position of $PR$, and through $\frac{\beta}{2}$ negatively into that of $QR$.

Then I say that the two impressed rotations $\alpha$ and $\beta$ about $P$ and $Q$ will be equivalent to a single rotation about $R$, equal to twice the acute angle between $QR,RP$.

Let the first rotation about $P$ bring $Q$ to $Q'$ and $R$ to $R'$; it is clear that $QPR,Q'PR,Q'PR'$ are all equal triangles. Therefore $R'Q'R=2PQR=\beta$. Consequently the positive rotation $\beta$ about $Q'$ (the new position of $Q$) will carry $R'$ back again to $R$, its original position. Hence the actual motion which results from the successive rotations combined being consistent with $R$ remaining at rest, must be equivalent to a single rotation about $R$.

To find its magnitude, let the second rotation carry $P$ to $P'$\footnote{The reader is requested to fill in the point $P'$ and join $P'R$.}; then the angular displacement $PRP'$ (which is the required rotation of the whole \NFolio{S}{159}body) is equal to twice the acute angle between $Q'R,RP$, which is the same as that between $QR,RP$, as was to be shown. Thus we see that the semi-rotations about three poles (considered as the angular points of a spherical triangle), which, taken in order, would bring the sphere back to its first undisturbed position, are equal to the included angles at such poles respectively.

If in our figure the order of the rotations had been reversed, $PQr,QPr$ would have been taken respectively equal to $PQR,QPR$, but on the opposite side of $PQ$, and $r$ would have been the resultant pole, the resultant rotation remaining in amount the same as before.

If either of the rotations had been negative, the resultant pole would be found in $QR$ produced, namely, at the intersection of $rQ$ or $rP$ with $PQ$.

Calling the resultant rotation $\gamma$, we have always
\[
 \sin\frac{\alpha}{2}:\sin\frac{\beta}{2}:\sin\frac{\gamma}{2}
 ::\sin QR:\sin RP:\sin PQ.
\]
When the component rotations are infinitesimal in amount, $R$ and $r$ will come together in $QP$; the order of succession of the rotations will be indifferent, and we shall have
\[
 \alpha:\beta:\gamma::\sin\frac{\alpha}{2}:\sin\frac{\beta}{2}:\sin\frac{\gamma}{2}
 ::\sin QR:\sin RP:\sin PQ,
\]
which gives the rule for the parallelogrammatic composition of two simultaneously impressed rotations\footnote{Compare Mr Airy's \emph{Tracts}, Art. ``On Precession and Nutation.''}.

If, next, we consider the effect of rotations about two poles, $P$ and $Q$, fixed in space (supposing, as above, that they take place first about $P$ and then about $Q$), we must take $QPr$ equal to half the \emph{contrary} of the rotation about $P$, and $PQr$ to half the \emph{direct} rotation about $Q$ (the angle being now taken positive which was on the first supposition negative, and \emph{vice vers\^a}); so that, retaining the original figure, the first rotation will bring $r$ to $R$, and the second carry $R$ back to $r$; showing that $r$ is the resultant pole, and that\footnote{$P'$ is not expressed in the figure given.} $P'rP$, the resultant rotation, will be double the acute angle between $Qr,rP$, as in the former case.

To popular apprehension the important doctrine of uniaxial rotation may be made intelligible by the following mode of statement. Take a pocket-globe, open the case and roll about the sphere within it in any manner whatever; then closing the case, there will unavoidably remain two points on the terrestrial surface touching the same two points on the celestial surface as they were in apposition with before the sphere was so turned about in its case.

\NFolio{S}{160}It is right to bear in mind that the whole of this doctrine is comprised in, and convertible with, the following easy geometrical proposition relative to arcs of great circles on any spherical surface, including the plane as an extreme case.

``The arcs joining the extremities (each with each in \emph{either} order) of two other equal arcs, subtend equal angles at either of the points of intersection of two great circles bisecting at right angles the first-named connecting arcs\footnote{This proposition will be seen to be immediately demonstrable, by the comparison of equal triangles, when viewed as the converse of this other. ``The arcs (or right lines) joining the correspondent extremities of the bases of two similar isosceles spherical (or plane) triangles having a common vertex, are equal to each other.''}.''

The spherico-triangular mode of compounding rotations given in the above simple disquisition may easily be made the parent of a whole brood of geometrical consequences, which, however, I must leave to the ingenuity and care of those who have a turn for this kind of invention.

But I ought not to omit to invite attention to a remarkable form, which may be imparted to the theorems above stated for the composition of finite rotations, or rather to a theorem which may be derived from them by an obvious process of inference.

Let $P,Q,R\ldots X,Z$ be any number of points on a sphere capable of moving about its centre, joined together by arcs of great circles so as to form a spherical polygon. Imagine any number of rotations to take place about these points in succession as poles. It matters not which is considered the first pole of rotation, but the \emph{order} of the circulation must be supposed given, as, for instance, $PQR\ldots XZ$, or $QR\ldots XZP$, or $R\ldots XZPQ$, \&c. This will be one order; the reverse order would be $PZX\ldots RQ$, or $QPZX\ldots R$, \&c.

I shall suppose the circulation to be of the kind first above written. Now we may make two hypotheses:---
\[
\begin{array}{ll}
1.& \text{That the poles are fixed in space.}\\
2.& \text{That they are fixed in the rotating body.}
\end{array}
\]

In the first case, let the rotations about the given poles $P,Q,R,S\ldots X,Z$ be double the amounts which would serve to transport $PQ$ to $QR$, $QR$ to $RS\ldots XZ$ to $ZP$ respectively.

In the second case, let the rotations be double the amounts which would carry $PZ$ to $ZX\ldots SR$ to $RQ$, $RQ$ to $QP$ respectively. Then, on either supposition, the sum of the combined rotations is zero; or, to use a more convenient and suggestive form of expression, if the poles of rotation form a closed spherical polygon whose angles are respectively equal to the semi-rotations about the poles, the resultant rotation is zero.

\NFolio{S}{161}This proposition is immediately derivable from the fundamental one relative to three poles, given above, by dividing the polygon into triangles by arcs, joining any one of the poles with all the rest, or (as pointed out to me by my eminent friend Prof. W. Thomson) it becomes apparent as a particular case of a more general proposition, on representing the motion about the successive axes as effected by two equal pyramids having a common vertex at the centre of motion, of which the one is fixed in space, and the other is fixed in the revolving body and rolls over the first, so that the corresponding equal faces are successively brought into coincident apposition.

P.S. To find the pole of rotation whereby $PQ$ may be brought into the position $P'Q'$, we may use the following simple construction.

Measure off from $O$ the node of the great circles (or right lines) containing $PQ$ and $P'Q'$, two distances in the proper direction upon each (four distinct assumptions may be made), say $OR$ and $OS$ equal to one another and to the difference between $OP$ and $OP'$, then the pole of rotation required, say $E$, is the centre of the circle described about $ROS$, and the amount of rotation is the angle subtended by $OR$ or $OS$ at $E$. The writer of this paper suggests that \emph{axis of displacement} would be a convenient term for designating the line whereby any finite change in the position of a body moveable about a fixed centre may be brought about; a geometrical theory of rotation leading to the investigation of a very curious species of correlation, now opens upon the view, the general object of which may be stated as follows:

``Given upon a sphere or plane any curve considered as the locus of successive poles of instantaneous rotation, and the ratio of the rotation about each pole to its distance from the one that follows\footnote{Which by analogy may be termed the ``density of rotation.''}, to construct the curve of the poles of displacement, and to determine the amount of rotation corresponding to each such pole.''

The discussion of this question offers a fine field for the exercise of geometrical taste and skill.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{29}{1851}{On the Intersections of Two Conics}
\PaperTitle{\NFolio{S}{162}On the Intersections of Two Conics}\SourceLine{Cambridge and Dublin Mathematical Journal, vi. (1851), pp.~18--20}

\textsc{Let} the two conics be written
\[
\begin{aligned}
 U&=ax^2+by^2+cz^2+2a'yz+2b'zx+2c'xy=0,\\
 V&=\alpha x^2+\beta y^2+\gamma z^2+2\alpha'yz+2\beta'zx+2\gamma'xy=0,
\end{aligned}
\]
and make
\[
 U+\lambda V=Ax^2+By^2+Cz^2+2A'yz+2B'zx+2C'xy.
\]

In my paper in the last number of the \emph{Journal}, I showed that the case of intersection of the two conics in two points was distinguishable from all other cases by the equation $\square(U+\lambda V)=0$ having two imaginary roots. When all the roots are real, the curves either intersect in four points or not at all.

On the former supposition,
\[
 -C'^2+AB,
 \qquad -A'^2+BC,
 \qquad -B'^2+CA,
\]
which are quadratic functions of $\lambda$, will be negative for all three values of $\lambda$. On the contrary supposition, one value of $\lambda$ will make all these three quantities negative, but the other two values with each make them\Sic{47} all three positive.

Hence we obtain a symmetrical criterion (which I strangely omitted to state in my former paper) by forming the quantity
\[
 A'^2+B'^2+C'^2-AB-AC-BC.
\]

A cubic equation
\[
 Ly^3+My^2+Ny+P=0
\]
may be then constructed, of which the three values of the above function corresponding to three values of $\lambda$ will be the roots.

The condition for \emph{real} intersection is that $L,M,N,P$ should be all of the same sign. The conics being supposed real, $L$ and $P$ are necessarily in both cases of the same sign. The condition is therefore satisfied if either $L,M$, \NFolio{S}{163}$N$, or $M,N,P$ be of the same sign, and is consequently equivalent to the condition that $\frac ML$ and $\frac NL$ shall be both positive, or $\frac NP$ and $\frac MP$ both positive. It does not appear to be possible in the nature of the question to find a criterion for distinguishing between the two cases, dependent on the sign of one single function of the coefficients.

The case of double contact, abstraction being made of binary intersection, is a sort of intermediary state between intersection in four points and non-intersection; and accordingly, as shown in my former paper for this case, the two equal values of $\lambda$ will make the three quantities
\[
 AB-C'^2,\qquad BC-A'^2,\qquad CA-B'^2
\]
all real; so that two of the values of $y$ corresponding to the equal values of $\lambda$ are zero, and the criterion becomes nugatory as it ought to do.

Again, when the two conics do not intersect, I distinguished two cases according as they lie each without, or one within the other, that is, according as they have four common tangents or none.

But, as Mr Cayley has well remarked to me, a similar distinction exists when the conics intersect in four points; in that case also they may have four common tangents or not any: when they intersect in two points they have necessarily two and only two common tangents. There is no difficulty in separating these four cases.

Let the conics be written
\[
 (U)=\xi^2+\eta^2-\zeta^2,
 \qquad
 (V)=A\xi^2+B\eta^2-C\zeta^2,
\]
$(U)$ and $(V)$ being what $U$ and $V$ become when the coordinates are changed from $x,y,z$ to $\xi,\eta,\zeta$.

$A,B,C$ are the three values of $\lambda$ in the equation
\[
 \square(V-\lambda U)=0.
\]

If the curves intersect $A-C$, $B-C$ must have different signs, that is, $C$ must be an intermediary quantity between $A$ and $B$.

Again, the tangential equations to the conics expressed by the correlative system of coordinates will be
\[
 \xi_1^2+\eta_1^2-\zeta_1^2=0,
 \qquad
 \frac{\xi_1^2}{A}+\frac{\eta_1^2}{B}-\frac{\zeta_1^2}{C}=0;
\]
and that these may have four real systems of roots,
\[
 \frac1A-\frac1C,
 \qquad
 \frac1C-\frac1B
\]
must have the same sign; and consequently, as $A-C$ and $C-B$ are \NFolio{S}{164}supposed to have the same sign, $A$ and $B$, and therefore all three $A,B,C$, have the same sign. We have therefore the following rule:

Let the equation in $\lambda$, namely, $\square(U+\lambda V)=0$, be called $\theta=0$, and the equation in $y$, above given, $\omega=0$. By an equation being congruent or incongruent, understand that its roots have all the same sign or not all the same sign.

Then $\omega$ congruent, $\theta$ congruent, implies that the intersections and common tangents are both real; $\omega$ congruent, $\theta$ incongruent, implies that the intersections are real, but the common tangents imaginary; $\omega$ incongruent, $\theta$ congruent, implies that the intersections and common tangents are both imaginary; $\omega$ incongruent, $\theta$ incongruent, implies that the intersections are imaginary, but the common tangents real.

In like manner, as the cases of contact of lines are limiting cases to those which relate to the relative configurations of their points of intersection, so the cases of contact of surfaces are limiting cases in which the characters which usually separate the different forms of their curve of intersection exist blended and indistinguishable. The first step therefore to the study of the particular species of the curve of the fourth degree\footnote{I have found that the 16 points of spherical flexure in this curve are the four sets of four points in which it meets the four faces of the pyramid whose summits are the vertices of the four cones of the second degree in which the curve is completely contained, which 16 points reduce to 4 when the two surfaces have an ordinary contact, and to 1 when they have a cuspidal contact: of course in the case of contact the pyramid above described in a manner folds up and vanishes, as there are no longer 4 distinct vertices. I have found also that when the factors of $\square(U+\lambda V)$, ($U$ and $V$ being the characteristics of the two surfaces) are all unreal, the points of flexure are all unreal. When two factors are real and two imaginary, two of the faces of the pyramid (namely, its two real faces) will each contain one (and only one) pair of real points of flexure, and the other two planes none; and lastly, when the factors of $\square(U+\lambda V)$ are all real, then either all the points of flexure are imaginary, or else all the eight contained in a certain two of the pyramidal faces are real: and these two cases admit of being distinguished by a method analogous in its general features to that whereby I have shown in the text above how to distinguish between the cases of 4 real and 4 imaginary points of intersection of two conics. Where the two surfaces have an ordinary contact, the curve of intersection, it is well known, has a double point; and where the surfaces have a higher contact, the curve has a cusp. Thus in the fact of the 16 flexures reducing to 4 and to 1 in these respective cases, we see a beautiful analogy to what takes place with the 9 flexures of a plane curve of the third degree, which contract to 3 and 1, according as the curve has a double point or a cusp.}, in which two surfaces of the second degree intersect, is to obtain the analytical and geometrical characters of their various species of contact. Accordingly I have made an enumeration of these different species, no less than 12 in number, many of them highly curious and I believe unsuspected, which the reader may consult in the \emph{Philosophical Magazine} for February, 1851.

By the aid of these landmarks, I have little doubt, should time and leisure permit, of mapping out a natural arrangement of the principal distinctions of form between that class at least of lines in space of the fourth order which admit of being considered the complete intersection of two surfaces.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{30}{1851}{On Certain General Properties of Homogeneous Functions}
\PaperTitle{\NFolio{S}{165}On Certain General Properties of Homogeneous Functions}\SourceLine{Cambridge and Dublin Mathematical Journal, vi. (1851), pp.~1--17}

\textsc{Let} $\chi$ denote the operation
\[
 x_1\frac{d}{da_1}+x_2\frac{d}{da_2}+\cdots+x_n\frac{d}{da_n},
\]
and $A$ the operation
\[
 a_1\frac{d}{dx_1}+a_2\frac{d}{dx_2}+\cdots+a_n\frac{d}{dx_n}:
\]
and now suppose that $\omega$, a homogeneous function of $\iota$ dimensions of $a_1,a_2\ldots a_n$, and not of any of the quantities $x_1,x_2\ldots x_n$, is subjected to the successive operations indicated by $A^s\chi^r$.

We have
\[
 A^s\chi^r\omega=A^{s-1}A\chi^r\omega,
\]
\[
\begin{aligned}
A\chi^r\omega
&=\left(a_1\frac{d}{dx_1}+a_2\frac{d}{dx_2}+\cdots+a_n\frac{d}{dx_n}\right)
  \left(x_1\frac{d}{da_1}+x_2\frac{d}{da_2}+\cdots+x_n\frac{d}{da_n}\right)^r\omega\\
&=r\left(a_1\frac{d}{da_1}+a_2\frac{d}{da_2}+\cdots+a_n\frac{d}{da_n}\right)\chi^{r-1}\omega\\
&=r(\iota-r+1)\chi^{r-1}\omega,
\end{aligned}
\]
for $\chi^{r-1}\omega$ is of $(r-1)$ dimensions, lower than $\omega$ (which is of $\iota$ dimensions) in $a_1,a_2\ldots a_n$.

Hence
\[
\begin{aligned}
A^s\chi^r\omega&=r(\iota-r+1)A^{s-1}\chi^{r-1}\omega\\
&=\&c.\\
&=\{r(r-1)\cdots(r-s+1)\}\{(\iota-r+1)(\iota-r+2)\cdots(\iota-r+s)\}\chi^{r-s}\omega.
\end{aligned}\tag{1}
\]

\NFolio{S}{166}Now in the expression
\[
 \chi^r\omega(a_1,a_2\ldots a_n),
\]
suppose that we write
\[
\begin{array}{rcl}
x_1&=&u_1+a_1\eps,\\
x_2&=&u_2+a_2\eps,\\
\multicolumn{3}{c}{\cdots\cdots\cdots}\\
x_n&=&u_n+a_n\eps,
\end{array}
\]
we have, by Taylor's theorem,
\[
\chi^r\omega=U^r\omega+AU^r\omega\,\eps+A^2U^r\omega\frac{\eps^2}{1\cdot2}+\cdots+A^rU^r\omega\frac{\eps^r}{1\cdot2\cdot3\cdots r},
\]
where $U^r\omega$ denotes what $\chi^r\omega$ becomes, on substituting $u$'s for $x$'s, and $A$ now represents
\[
 u_1\frac{d}{da_1}+u_2\frac{d}{da_2}+\cdots+u_n\frac{d}{da_n}.
\]

This expansion stops spontaneously at the $(r+1)$th term, because $\chi^r\omega$ is only of $r$ dimensions in $x_1,x_2\ldots x_n$.

Applying now theorem (1), we obtain
\[
\begin{aligned}
\chi^r\omega={}&U^r\omega+r(\iota-r+1)U^{r-1}\omega\eps
+\tfrac12 r(r-1)\{(\iota-r+1)(\iota-r+2)\}U^{r-2}\omega\eps^2\\
&+\cdots+\{(\iota-r+1)(\iota-r+2)\cdots\iota\}\omega\eps^r.\qquad(2)
\end{aligned}
\]

In using this theorem in the course of the ensuing pages, it will be found convenient to assign to $\eps$ a specific value, and I shall suppose it equal to $\dfrac{x_n}{a_n}$; this gives
\[
 u_1=x_1-\frac{a_1}{a_n}x_n,
 \quad
 u_2=x_2-\frac{a_2}{a_n}x_n,
 \quad\cdots\quad
 u_n=x_n-\frac{a_n}{a_n}x_n=0.
\]
And inasmuch as the $U$ symbol now contains $a_1,a_2,\ldots,a_n$, so that $UU^r$ no longer equals $U^{r+1}$, I shall write $U_r$ for $U^r$. Theorem (2) will thus assume the form
\[
\begin{aligned}
\chi^r\omega={}&U_r\omega+r(\iota-r+1)U_{r-1}\omega\frac{x_n}{a_n}
+\tfrac12 r(r-1)(\iota-r+1)(\iota-r+2)U_{r-2}\omega\left(\frac{x_n}{a_n}\right)^2\\
&+\cdots+\{(\iota-r+1)\cdots\iota\}\omega\left(\frac{x_n}{a_n}\right)^r,\qquad(3)
\end{aligned}
\]
\NFolio{S}{167}where $U_r$ for all values of $r$ denotes what
\[
\left(x_1\frac{d}{da_1}+x_2\frac{d}{da_2}+\cdots+x_{n-1}\frac{d}{da_{n-1}}\right)^r\omega
\]
becomes, on substituting $u_1,u_2,\ldots,u_{n-1}$ for $x_1,x_2,\ldots,x_{n-1}$, \emph{after} the processes of derivation have been completed: this it is essential to observe, because $u_1,u_2,\ldots,u_{n-1}$ now involve $a_1,a_2,\ldots,a_{n-1},a_n$. The term $x_n\frac{d}{da_n}$ is omitted from the symbol of linear derivation, because in the substitutions $x_n$ will be replaced by zero.

As an example of this last theorem, take
\[
 \omega=a^3+b^3+c^3+kabc;
\]
then
\[
\begin{aligned}
\chi\omega&=3a^2x+3b^2y+3c^2z+kbcx+kcay+kabz,\\
\chi^2\omega&=6ax^2+6by^2+6cz^2+2kcxy+2kayz+2kbzx,\\
\chi^3\omega&=6x^3+6y^3+6z^3+6kxyz.
\end{aligned}
\]
\[
\begin{aligned}
U_1\omega={}&3a^2\left(x-\frac{az}{c}\right)+3b^2\left(y-\frac{bz}{c}\right)
+kbc\left(x-\frac{az}{c}\right)+kca\left(y-\frac{bz}{c}\right),\\
U_2\omega={}&6a\left(x-\frac{az}{c}\right)^2+6b\left(y-\frac{bz}{c}\right)^2
+2kc\left(x-\frac{az}{c}\right)\left(y-\frac{bz}{c}\right),\\
U_3\omega={}&6\left(x-\frac{az}{c}\right)^3+6\left(y-\frac{bz}{c}\right)^3,
\end{aligned}
\]
and it will be found that the equations given by theorem (3) are satisfied, namely
\[
\begin{aligned}
\chi\omega&=U\omega+3\frac{z}{c}\omega,\\
\chi^2\omega&=U_2\omega+2\cdot2\frac{z}{c}U\omega+2\cdot3\frac{z^2}{c^2}\omega,\\
\chi^3\omega&=U_3\omega+3\frac{z}{c}U_2\omega+3\cdot1\cdot2\frac{z^2}{c^2}U\omega+1\cdot2\cdot3\frac{z^3}{c^3}\omega.
\end{aligned}
\]

Probably, as this theorem is of rather a novel character, the annexed sketch of a somewhat different course of demonstration may be not unacceptable to my readers.

We have
\[
 \chi\omega=\left(x_1\frac{d}{da_1}+x_2\frac{d}{da_2}+\cdots+x_n\frac{d}{da_n}\right)\omega;
\]
and by the well-known law for homogeneous functions,
\[
 \iota\omega=\left(a_1\frac{d}{da_1}+a_2\frac{d}{da_2}+\cdots+a_n\frac{d}{da_n}\right)\omega.
\]

\NFolio{S}{168}Hence
\[
\left(\chi-\iota\frac{x_n}{a_n}\right)\omega
=\left(u_1\frac{d}{da_1}+u_2\frac{d}{da_2}+\cdots+u_{n-1}\frac{d}{da_{n-1}}\right)\omega=U\omega.
\]

Hence
\[
\begin{aligned}
\chi\omega&=\left(U+\iota\frac{x_n}{a_n}\right)\omega,\\
\chi^2\omega&=\left\{U+(\iota-1)\frac{x_n}{a_n}\right\}\left(U+\iota\frac{x_n}{a_n}\right)\omega,\\
\chi^3\omega&=\left\{U+(\iota-2)\frac{x_n}{a_n}\right\}\left\{U+(\iota-1)\frac{x_n}{a_n}\right\}\left(U+\iota\frac{x_n}{a_n}\right)\omega,\\
\&c.&=\&c.
\end{aligned}
\]

But in performing the process indicated by the several factors it must be carefully borne in mind that $UU_r$ is not $=U_{r+1}$; this would be the case were it not for the terms $-\frac{a_1}{a_n}x_n$, $-\frac{a_2}{a_n}x_n$, \&c., which enter into $u_1,u_2\ldots u_{n-1}$. But on account of these terms, we have
\[
\begin{aligned}
UU_r\omega={}&\left(u_1\frac{d}{da_1}+u_2\frac{d}{da_2}+\cdots+u_{n-1}\frac{d}{da_{n-1}}\right)
\left(u_1\frac{d}{da_1}+u_2\frac{d}{da_2}+\cdots+u_{n-1}\frac{d}{da_{n-1}}\right)^r\Sic{48}\\
={}&U_{r+1}\omega-r\frac{x_n}{a_n}\left\{u_1\frac{d}{da_1}+u_2\frac{d}{da_2}+\cdots+u_{n-1}\frac{d}{da_{n-1}}\right\}^{r-1}\omega\Sic{49},
\end{aligned}
\]
for
\[
 \frac{d}{da_1}u_1=\frac{d}{da_2}u_2=\cdots=\frac{d}{da_{n-1}}u_{n-1}=-\frac{x_n}{a_n}.
\]
Hence
\[
 UU_r\omega=U_{r+1}\omega-r\frac{x_n}{a_n}U_r\omega.
\]

Let $\frac{x_n}{a_n}$ be called $\eps$; we find
\[
\begin{aligned}
\chi&=U+\iota\eps,\\
\chi^2&=\{U+(\iota-1)\eps\}(U+\iota\eps)\\
&=UU+(2\iota-1)\eps U+(\iota-1)\iota\eps^2\\
&=U_2+2(\iota-1)\eps U+(\iota-1)\iota\eps^2;\\
\chi^3&=\{U+(\iota-2)\eps\}\chi^2\\
&=UU_2+2(\iota-1)\eps UU+(\iota-1)\iota\eps^2U\\
&\quad+(\iota-2)\eps U_2+2(\iota-2)(\iota-1)\eps^2U+(\iota-2)(\iota-1)\iota\eps^3\\
&=U_3+3(\iota-2)\eps U_2+3(\iota-2)(\iota-1)\eps^2U+(\iota-2)(\iota-1)\iota\eps^3.
\end{aligned}
\]

\NFolio{S}{169}The same process being continued will lead to results identical with those previously obtained and expressed in theorem (3).

The expansion of $\chi^r$, treated according to this second method, appears to require the solution of the partial equation in differences
\[
 a_{r+1,s+1}=a_{r,s+1}+(\iota-2r)a_{r,s},
\]
$a_{0,s}$ being given as unity for $s=1$ and as zero for all other values of $s$.

It is probable however that the solution of this equation might be evaded by some artifice peculiar to the particular case to be dealt with. I do not propose to dwell upon this inquiry, which would be foreign to the object of my present research. It may however not be out of place to make the passing remark, that the equations expressing $\chi^r$ in terms of powers of $U$ admit easily of being reverted, as indeed may the more general form
\[
 \chi_r=u_r+\eps_r u_{r-1}+\frac{1}{1\cdot2}\eps_r\eps_{r-1}u_{r-2}+\&c.
\]
which becomes the equation of formula (3), on making
\[
 \eps_r=r(\iota+1-r)\frac{x_n}{a_n},\qquad \chi_r=\chi^r\omega,
 \quad\text{and}\quad u_r=U_r\omega;
\]
for let
\[
 u_r=\eps_1\eps_2\cdots\eps_r v_r,
 \qquad
 \chi_r=\eps_1\eps_2\cdots\eps_r y_r,
\]
then
\[
 y_r=v_r+v_{r-1}+\frac{v_{r-2}}{1\cdot2}+\frac{v_{r-3}}{1\cdot2\cdot3}+\&c.;
\]
whence
\[
 v_r=e^{-\frac{d}{dr}}y_r
 =y_r-y_{r-1}+\frac{y_{r-2}}{1\cdot2}-\frac{y_{r-3}}{1\cdot2\cdot3}+\&c.:
\]
and therefore
\[
 u_r=\chi_r-\eps_r\chi_{r-1}+\tfrac12\eps_r\eps_{r-1}\chi_{r-2}+\&c.
\]
Thus we obtain, from equation (3),
\[
 U_r\omega=\chi^r\omega-r(\iota-r+1)\chi^{r-1}\omega\frac{x_n}{a_n}+\&c.
\]

As a first application of theorem (3), I shall proceed to show how Joachimsthal's equation to the surface drawn from a given point $(\alpha,\beta,\gamma,\delta)$ through the intersection of two surfaces $\phi(x,y,z,t)=0$, $\theta(x,y,z,t)=0$, may be expressed under the \emph{explicit} form of the equation to a cone.

The equation in question is obtained by eliminating $\lambda$ between
\[
 \phi\lambda^m+\chi\phi\lambda^{m-1}+\frac{1}{1\cdot2}\chi^2\phi\lambda^{m-2}+\&c.=0,
\]
\[
 \theta\lambda^m+\chi\theta\lambda^{m-1}\Sic{50}+\frac{1}{1\cdot2}\chi^2\theta\lambda^{m-2}
 +\frac{1}{1\cdot2\cdot3}\chi^3\theta\lambda^{m-3}+\&c.=0,
\]
\NFolio{S}{170}where
\[
 \phi=\phi(\alpha,\beta,\gamma,\delta),\qquad
 \theta=\theta(\alpha,\beta,\gamma,\delta),\qquad
 \chi=x\frac{d}{d\alpha}+y\frac{d}{d\beta}+z\frac{d}{d\gamma}+t\frac{d}{d\delta}.
\]

By theorem (3), these two equations, on writing $\frac{x_n}{a_n}=\eps$, become
\[
\begin{aligned}
&\phi\lambda^m+\{U\phi+m\phi\eps\}\lambda^{m-1}
+\{U^2\phi+2(m-1)U\phi\eps+(m-1)m\phi\eps^2\}\frac{\lambda^{m-2}}{1\cdot2}+\&c.=0,\\
&\theta\lambda^n+\{U\theta+n\theta\eps\}\lambda^{n-1}
+(U^2\theta+\&c.)\frac{\lambda^{n-2}}{1\cdot2}\\
&\quad+\{U^3\theta+3(n-2)U^2\theta\eps+3(n-2)(n-1)U\theta\eps^2+(n-2)(n-1)n\eps^3\Sic{51}\}\frac{\lambda^{n-3}}{1\cdot2\cdot3}+\&c.
\end{aligned}
\]

Now on writing $\lambda=\mu-\eps$, these equations take the forms
\[
 \phi\mu^m+U\phi\mu^{m-1}+U^2\phi\frac{\mu^{m-2}}{1\cdot2}+\&c.=0,
\]
\[
 \theta\mu^n+U\theta\mu^{n-1}+U^2\theta\frac{\mu^{n-2}}{1\cdot2}+\&c.=0,
\]
as is easily seen by substituting back $\lambda+\eps$ in place of $\mu$. Consequently $\eps$ no longer appears in the coefficients of the terms of the equations between which the elimination is to be performed, and the resultant will accordingly come out as a function only of $\phi,U\phi,U^2\phi$, \&c., that is, of $\alpha,\beta,\gamma,\delta$, and of
\[
 x-\frac{\alpha}{\delta}t,
 \qquad
 y-\frac{\beta}{\delta}t,
 \qquad
 z-\frac{\gamma}{\delta}t,
\]
showing that the equation in $x,y,z,t$, is of the form of that to a cone, as we know \emph{\`a priori} it ought to be. Precisely a similar method may be applied to the elucidation of the corresponding theorem for a system of rays drawn from a given point through the locus of the intersection of two curves.

Before entering upon some further and more interesting applications of theorem (3), it will be convenient to explain a nomenclature which has been employed by me on another occasion, and which is almost indispensable in inquiries of the nature we are now engaged upon. Homogeneous functions may be characterized by their degree, by the number of letters which enter into them, and lastly, by the lowest number of linear functions of the letters which may be introduced in place of the letters to represent such functions. Any such linear function I designate as an order, and am now able to discriminate between the number of letters and the number of orders which enter into a given function. The latter number, \emph{generally} speaking, is the same as the former; it can never exceed it, but \emph{may} be any number of units less than it.

\NFolio{S}{171}I need scarcely observe that a pair of points becoming coincident, a conic becoming a pair of lines, a conoid becoming a cone, and so forth, for the higher realms of space, will be expressed by the homogeneous function of the second order which characterizes such loci\footnote{If $U=0$ is the equation to any locus, $U$ may be said to \emph{characterize} the same, or to be its characteristic.}, losing one order, that is, having an order less than the number of letters entering therein. Calling such characteristic $\phi(x,y,z\ldots t)$, it is well known that the condition of such loss of an order is the vanishing of the determinant
\[
\left|
\begin{array}{cccc}
\dfrac{d^2\phi}{dx^2}&\dfrac{d^2\phi}{dxdy}&\cdots&\dfrac{d^2\phi}{dxdt}\\[0.7em]
\dfrac{d^2\phi}{dydx}&\dfrac{d^2\phi}{dy^2}&\cdots&\dfrac{d^2\phi}{dydt}\\[0.7em]
\cdots&\cdots&\cdots&\cdots\\[9pt]
\dfrac{d^2\phi}{dtdx}&\dfrac{d^2\phi}{dtdy}&\cdots&\dfrac{d^2\phi}{dt^2}
\end{array}
\right|.
\]

A conoid becoming a pair of planes, a cone becoming a pair of coincident lines, a pair of points becoming indeterminate, will, in like manner, be denoted by their characteristic losing two orders, and so forth, for the higher degrees of degradation. In like manner, in general, a homogeneous function of three letters of any degree losing an order, typifies that the locus to which it is the characteristic will break up into a system of right lines.

Now let $\omega$ be a homogeneous function of $\alpha,\beta,\gamma\ldots\delta$, and suppose that we have the equations $\omega=0$, $\chi\omega=0$, $\chi^2\omega=0$, where $\chi$ as above
\[
 =x\frac{d}{d\alpha}+y\frac{d}{d\beta}+z\frac{d}{d\gamma}+\cdots+t\frac{d}{d\delta}.
\]
I say that on eliminating any of the variables $x,y,z\ldots t$ between the second and third of the above equations, the resulting equation will be of one order less than the number of letters, that is, the expulsion of one letter will be attended by the expulsion of \emph{two} orders.

For we have, by theorem (3),
\[
 \chi\omega=U\omega+2\frac{x_n}{a_n}\omega=0,
\]
\[
 \chi^2\omega=U_2\omega+2\frac{x_n}{a_n}U\omega+2\left(\frac{x_n}{a_n}\right)^2\omega=0,
\]
and by hypothesis
\[
 \omega=0.
\]
Hence we have also
\[
 U\omega=0,
 \qquad
 U_2\omega=0;
\]
and since $U\omega,U_2\omega$ contain one order less than the number of letters in \NFolio{S}{172}$\omega$, the resultant of the elimination between them will contain two orders less than the number of letters in $\omega$; and consequently, whichever of the letters $x,y,z\ldots t$ we eliminate between $\chi\omega=0$ and $\chi^2\omega=0$, provided that $\omega=0$, the resultant equation will contain one order less than the number of letters remaining.

Thus we see how it is that the tangent line to a conic meets it in two coincident points, the tangent plane to a conoid in two intersecting lines, and so forth, for the higher regions of space\footnote{Thus a tangential section of a hyperlocus of the second degree at any point cuts it in two cones.}. For instance, if we take $\omega(x,y,z,t)=0$, the equation to a conoid, and $\alpha,\beta,\gamma,\delta$, the coordinates to any point therein, we shall have $\omega(\alpha,\beta,\gamma,\delta)=0$,
\[
 \left(x\frac{d}{d\alpha}+y\frac{d}{d\beta}+z\frac{d}{d\gamma}+t\frac{d}{d\delta}\right)\omega,
 \quad\text{that is, }\chi\omega=0,
\]
and $\omega(x,y,z,t)$, that is, $\chi^2\omega=0$, $x,y,z,t$ representing the coordinates of any point in the intersection of the conoid by the tangent plane.

Consequently, by what has been shown above, on eliminating any one of the four letters $x,y,z,t$, the resultant function of three letters will contain only two orders, and will thus represent a pair of lines, real or imaginary, intersecting one another at $\alpha,\beta,\gamma,\delta$.

The fact which has just been demonstrated (that the resultant of $\chi\omega=0$, $\chi^2\omega=0$, loses an order if $\omega=0$), indicates that on expressing one of the quantities $x,y,z\ldots t$ in terms of the others, by means of the first equation, and then substituting this value in the second, the determinant of the equation so obtained must be zero.

Now by virtue of a theorem which was given by me in a note to my paper in the preceding number of this \emph{Journal}, this determinant will be equal to the squared reciprocal of the coefficient in the equation $\chi\omega=0$ of the letter eliminated multiplied by the determinant in respect to $x,y,z\ldots t,\lambda$ of
\[
 \chi^2\omega+\chi\omega\lambda.
\]

This latter determinant is therefore zero; but this determinant is the resultant of the equations
\[
\left.\begin{array}{c}
\dfrac{d}{dx}\left(x\dfrac{d}{da}+y\dfrac{d}{db}+\&c.\right)^2\omega
+\dfrac{d}{dx}\left(x\dfrac{d}{da}+y\dfrac{d}{db}+\cdots\right)\omega=0,\\[0.8em]
\dfrac{d}{dy}\left(x\dfrac{d}{da}+y\dfrac{d}{db}+\&c.\right)^2\omega
+\dfrac{d}{dy}\left(x\dfrac{d}{da}+y\dfrac{d}{db}+\cdots\right)\omega=0,\\[9pt]
\&c.\qquad\&c.\qquad\&c.\qquad\&c.,\\[9pt]
\chi\omega=0,\quad\text{that is,}\quad \left(x\dfrac{d}{da}+y\dfrac{d}{db}+\cdots\right)\omega=0,
\end{array}\right\}\Sic{52}.
\]

\NFolio{S}{173}Thus we obtain the singular law, that the symmetrical determinant
\[
\left|
\begin{array}{ccccc}
\dfrac{d}{da}\dfrac{d}{da}\omega&\dfrac{d}{da}\dfrac{d}{db}\omega&\cdots&\dfrac{d}{da}\dfrac{d}{dl}\omega&\dfrac{d}{da}\omega\\[0.6em]
\dfrac{d}{db}\dfrac{d}{da}\omega&\dfrac{d}{db}\dfrac{d}{db}\omega&\cdots&\dfrac{d}{db}\dfrac{d}{dl}\omega&\dfrac{d}{db}\omega\\[0.6em]
\dfrac{d}{dc}\dfrac{d}{da}\omega&\dfrac{d}{dc}\dfrac{d}{db}\omega&\cdots&\dfrac{d}{dc}\dfrac{d}{dl}\omega&\dfrac{d}{dc}\omega\\[0.6em]
\multicolumn{5}{c}{\dotfill}\\[-0.3em]
\dfrac{d}{dl}\dfrac{d}{da}\omega&\dfrac{d}{dl}\dfrac{d}{db}\omega&\cdots&\dfrac{d}{dl}\dfrac{d}{dl}\omega&\dfrac{d}{dl}\omega\\[0.6em]
\dfrac{d}{da}\omega&\dfrac{d}{db}\omega&\cdots&\dfrac{d}{dl}\omega&0
\end{array}
\right|
\]
is zero when $\omega$ is zero.

This is easily shown independently by means of a remarkable and I believe novel theorem, relative to homogeneous functions.

If $\omega$ be any homogeneous function of $\iota$ dimensions of $a,b,c\ldots l$, we have (by Euler's theorem already repeatedly applied), remembering that $\frac{d\omega}{da},\frac{d\omega}{db}\ldots\frac{d\omega}{dl}$ are all homogeneous,
\[
 -\iota\omega+\left(a\frac{d}{da}+b\frac{d}{db}+\cdots+l\frac{d}{dl}\right)\omega=0,
\]
\[
 -(\iota-1)\frac{d\omega}{da}+\left(a\frac{d}{da}\frac{d}{da}+b\frac{d}{da}\frac{d}{db}+\cdots+l\frac{d}{da}\frac{d}{dl}\right)\omega=0,
\]
\[
 -(\iota-1)\frac{d\omega}{db}+\left(a\frac{d}{db}\frac{d}{da}+\cdots+l\frac{d}{db}\frac{d}{dl}\right)\omega=0,
\]
\[
 \&c.\qquad\&c.\qquad\&c.
\]
\[
 -(\iota-1)\frac{d\omega}{dl}+\left(a\frac{d}{dl}\frac{d}{da}+\cdots+l\frac{d}{dl}\frac{d}{dl}\right)\omega=0.
\]
Between these equations we may eliminate \emph{all the letters}, $a,b,c\ldots l$, and we obtain the equation
\[
\left|
\begin{array}{ccccc}
\dfrac{d}{da}\dfrac{d}{da}\omega&\dfrac{d}{da}\dfrac{d}{db}\omega&\cdots&\dfrac{d}{da}\dfrac{d}{dl}\omega&\dfrac{d}{da}\omega\\[9pt]
\dfrac{d}{db}\dfrac{d}{da}\omega&\dfrac{d}{db}\dfrac{d}{db}\omega&\cdots&\dfrac{d}{db}\dfrac{d}{dl}\omega&\dfrac{d}{db}\omega\\[9pt]
\dfrac{d}{dc}\dfrac{d}{da}\omega&\dfrac{d}{dc}\dfrac{d}{db}\omega&\cdots&\dfrac{d}{dc}\dfrac{d}{dl}\omega&\dfrac{d}{dc}\omega\\
\multicolumn{5}{c}{\dotfill}\\[-0.3em]
\dfrac{d}{dl}\dfrac{d}{da}\omega&\dfrac{d}{dl}\dfrac{d}{db}\omega&\cdots&\dfrac{d}{dl}\dfrac{d}{dl}\omega&\dfrac{d}{dl}\omega\\[9pt]
\dfrac{d}{da}\omega&\dfrac{d}{db}\omega&\cdots&\dfrac{d}{dl}\omega&\frac{\iota}{\iota-1}\omega
\end{array}
\right|=0.
\]

\NFolio{S}{174}As a corollary to this theorem, we see that if $\omega=0$ the determinant obtained in the previous investigation becomes zero, agreeing with what has been already shown; in fact the last-named determinant is always equal to
\[
 \frac{\iota-1}{\iota}\omega\times\Sic{53}
\left|
\begin{array}{cccc}
\dfrac{d}{da}\dfrac{d}{da}\omega&\dfrac{d}{da}\dfrac{d}{db}\omega&\cdots&\dfrac{d}{da}\dfrac{d}{dl}\omega\\
\multicolumn{4}{c}{\dotfill}\\
\multicolumn{4}{c}{\dotfill}\\[9pt]
\dfrac{d}{dl}\dfrac{d}{da}\omega&\dfrac{d}{dl}\dfrac{d}{db}\omega&\cdots&\dfrac{d}{dl}\dfrac{d}{dl}\omega
\end{array}
\right|.
\]
This remarkable theorem, which I have communicated to friends nearly a twelvemonth back, is here, I believe, published for the first time\footnote{Thus let $z$ be a homogeneous function in $x$ and $y$ of $\iota$ dimensions, and let
\[
\frac{dz}{dx},\quad \frac{dz}{dy},\quad \frac{d^2z}{dx^2},\quad \frac{d^2z}{dxdy},\quad \frac{d^2z}{dy^2}
\]
be called $p,q,r,s,t$; we shall find
\[
\left|\begin{array}{ccc}r&s&p\\[4pt]s&t&q\\[4pt]p&q&\frac{\iota}{\iota-1}\omega\end{array}\right|=0,
\]
that is,
\[
 \omega=\frac{\iota-1}{\iota}\frac{rq^2-2pqs+tp^2}{rt-s^2}.
\]}

Suppose next that $\omega(x,y,z)$ is the characteristic of a line of any degree, to which a tangent is drawn at the point $\alpha,\beta,\gamma$, using $U$ in a manner correspondent to its previous signification to denote
\[
 \left(x-\frac{\alpha}{\gamma}z\right)\frac{d}{d\alpha}
 +\left(y-\frac{\beta}{\gamma}z\right)\frac{d}{d\beta},
\]
and understanding $\omega(\alpha,\beta,\gamma)$ by $\omega$, we have for determining the point of intersection, $\omega=0$, $\chi\omega=0$, $\chi^n\omega=0$; and consequently, by aid of our theorem (3), we shall obtain
\[
 \omega=0,
 \qquad
 U\omega=0,
 \qquad
 U_n\omega+n\frac{z}{\gamma}U_{n-1}\omega+\cdots=0.
\]
By means of the two latter equations, we obtain
\[
 \left(x-\frac{\alpha z}{\gamma}\right)^2F\left(x-\frac{\alpha z}{\gamma}\right)=0,
\]
\[
 \left(y-\frac{\beta z}{\gamma}\right)^2G\left(y-\frac{\beta z}{\gamma}\right)=0,
\]
\NFolio{S}{175}where $F$ and $G$ are each of only $(n-2)$ dimensions, and serve to determine the intersections of the tangent with the curve, extraneous to the two coincident ones at the point of contact.

Again, suppose that $\omega$ is a function of any degree of any number of letters $\alpha,\beta,\gamma$, \&c., and that we have given $\omega=0$, $\chi\omega=0$, $\chi^2\omega=0,\ldots\chi^m\omega=0$; it is evident from our fundamental theorem that these equations may be replaced by
\[
 \omega=0,
 \quad
 U_1\omega=0,
 \quad
 U_2\omega=0,
 \quad\ldots\quad
 U_m\omega=0;
\]
and consequently that the expulsion of $(m-1)$ letters, by aid of the last $m$ of the given equations, will be attended by the disappearance of $m$ orders, or, in other words, the resultant will be minus an order, that is, will have one order less than the number of letters remaining in it.

In applying to space conceptions the preceding theorem, it will be convenient to use a general nomenclature for geometrical species of various dimensions.

Thus we may call a line a monotheme, a surface a ditheme, the species beyond a tritheme, and so on, \emph{ad infinitum}.

A system of points according to the same system of nomenclature would be called a kenotheme.

An $n$-theme has for its characteristic a homogeneous function of $(n+2)$ letters.

Again, it will be convenient to give a general name to all themes expressed by equations of the first degree. Right lines and planes agree in conveying an idea of levelness and uniformity; they may both be said to be homalous. I shall therefore employ the word homaloid to signify in general any theme of the first degree.

Now let $\omega(x,y,z\ldots t)$ be the characteristic to an $n$-theme of the $n$th degree.

The number of letters $x,y,z\ldots t$ is $(n+2)$.

As usual, let $\omega$ represent $\omega(\alpha,\beta,\gamma\ldots\delta)$, and suppose
\[
 \omega=0,\quad \chi\omega=0,
 \quad \chi^2\omega=0\cdots \chi^n\omega=0,
\]
and consequently
\[
 U_1\omega=0,
 \quad U_2\omega=0\cdots U_n\omega=0.
\]

On eliminating $(n-1)$ letters between the $n$ last equations, the resulting function will be of three letters but of only two orders, and of the $1\cdot2\cdot3\cdots n$ degree. Hence we see that at every point of an $n$-theme of the $n$th degree, \NFolio{S}{176}and lying in the tangent homaloid thereto, $1\cdot2\cdots n$ right lines may be drawn coinciding throughout with the $n$-theme.

Thus one right line can be drawn at each point of a line of the first order lying on the line; two right lines at each point of a surface of the second order lying on the surface; six right lines at each point of a hyperlocus of the third degree, and so forth.

It is obvious that a surface may be treated as the homaloidal section of a tritheme, just as a plane curve may be regarded as a section of a surface. I shall proceed to show upon this view, how we may obtain a theorem given by Mr Salmon for surfaces of the third degree of a particular character from the law just laid down, according to which a tritheme of the third degree admits of six right lines being drawn upon it at every point\footnote{The reduction of any equation of the sixth degree to depend upon one of the fifth may be shown by Mr Jerrard's method to be equivalent to drawing a straight line upon a tritheme of the third degree, just as the reduction of the equation of the fifth degree to a trinomial form may be shown to be dependent upon our being able to draw a straight line upon a ditheme of the second degree. Now at every point of a tritheme straight lines may be drawn, but as they keep together in groups of sixes they cannot be found \emph{in general} at a given point without solving an equation of the sixth degree.}.

Let $\omega(x,y,z,t,u)$ be the characteristic of any tritheme of the third degree; $\alpha,\beta,\gamma,\delta,\epsilon$, coordinates to any point in the same. Then $\omega(\alpha,\beta,\gamma,\delta,\epsilon)=0$, and the equation to the tangent homaloid will be $\chi\omega(\alpha,\beta,\gamma,\delta,\epsilon)=0$, and the equation to the polar of the second degree to the given tritheme in relation to the assumed point as origin, (that is, the infinite system of homaloids that may be drawn from the point to touch the tritheme), will be $\chi^2\omega(\alpha,\beta,\gamma,\delta,\epsilon)=0$.

But the section of any polar through its origin is the polar of the section to the same origin; hence the polar to the intersection of $\omega(x,y,z,t,u)=0$, with $\chi\omega(\alpha,\beta,\gamma,\delta,\epsilon)=0$, is the intersection of $\chi\omega=0$ with $\chi^2\omega=0$.

The projections of these intersections upon the space $x,y,z,t$ will be found by eliminating $u$, and getting the correspondent two equations between $x,y,z,t$. Hence we see that the projection of the latter intersection upon any space $x,y,z,t$ is a cone; or, in other words, this intersection itself, that is, the polar to the intersection of the tritheme with its tangent homaloid, is a cone; that is to say, the surface of the third degree formed by cutting a tritheme of the third degree by any tangent homaloid has a conical point at the point of contact; so that every surface of the third degree with a conical point may be considered as the intersection of a tritheme of the third degree with any tangent homaloid thereto\footnote{So in like manner a surface of the third degree with more than one conical point may be generated by the intersection of the tritheme with a pluri-tangent plane; and so too we may get other varieties by taking homaloidal sections of trithemes whose characteristics are minus one or more orders.}.

\NFolio{S}{177}Hence then we see, as an instantaneous deduction from our general theorem, that at any conical point (when one exists) of a surface of the third degree \emph{six} right lines may be drawn lying completely upon it. This theorem is thus brought into an immediate and natural connexion with the well-known one, that at \emph{every} point in a surface of the second degree, \emph{two} right lines can be drawn lying wholly upon the surface\footnote{If we have an indeterminate system of algebraical equations consisting of one quadratic and another $n^c$ function of three variables, this may be completely resolved by considering the first as an equation to a surface of the second degree, finding at any point thereof the two lines which lie upon the surface, and determining their respective intersections with the surface represented by the second equation. This will require therefore the solution only of a quadratic and an $n^c$ equation. In like manner an indeterminate system of two equations of four variables, one of the third and the other of the $n$th degree, may be completely resolved (with the aid of the theorem in the text) by means of two equations, one of the sixth and the other of the $n$th degree.}.

The last geometrical application of the theorem (3) which I shall make, refers to the equations employed by Mr Salmon in No.~\textsc{xxi}. (New Series) of this \emph{Journal}, to obtain the locus of the points on any surface at which tangent lines can be drawn passing through four consecutive points. I may remark in passing that these equations may be obtained by rather simpler considerations than Mr Salmon has employed so to do, and without any reference to Joachimsthal's theorem; for if we take $\xi,\eta,\zeta,\theta$, as the coordinates of any point in one of the tangent lines above described, and if we take the first polar to the surface with this point as origin, three out of the four original points will be found in such polar consecutive but distinct; and consequently in the second polar, referred to the same origin, two will continue consecutive but distinct, and consequently one will remain over in the third polar.

Hence writing the equation to the surface $\omega(x,y,z,t)=0$, and using $D$ to denote $\xi\frac{d}{dx}+\eta\frac{d}{dy}+\zeta\frac{d}{dz}+\theta\frac{d}{dt}$, we shall evidently have
\begin{align*}
 \omega&=0,\tag{1}\\
 D\omega&=0,\tag{2}\\
 D^2\omega&=0,\tag{3}\\
 D^3\omega&=0,\tag{4}
\end{align*}
as obtained by Mr Salmon. And the same kind of reasoning precisely applies to the theory of points of inflexion in curves; three consecutive points in a right line in this case corresponding to four such in the case above considered.

If now we make
\[
 \xi-\frac{x}{t}\theta=u,
 \qquad
 \eta-\frac{y}{t}\theta=v,
 \qquad
 \zeta-\frac{z}{t}\theta=w,
\]
\NFolio{S}{178}the equations (2), (3), (4), by our theorem, may be expressed in terms of $u,v,w$, which being eliminated we obtain an equation between $x,y,z,t$, which will express the surface whose intersection with the given surface $\omega=0$ serves to determine the locus of the points in question.

Hence if we proceed in the ordinary manner to eliminate two of the four letters, as $\xi$ and $\eta$, between the equations (2), (3), (4), the resultant will be of the form $M\times\phi(\zeta,\theta)$, where $M$ does not contain $\xi,\eta,\zeta$ or $\theta$, and where by the general laws of elimination $\phi(\zeta,\theta)$ will be an integral function of the sixth degree in respect to $\zeta,\theta$: and it is manifest that $M\times\phi(\zeta,\theta)$ will be identical with the resultant of (2), (3), (4) expressed in terms of $u,v,w$, when $u$ and $v$ are eliminated \emph{cy-pr\`es} of an integralizing factor, showing that $\phi(\zeta,\theta)$ is $w^6$ integralized, that is, is equal to $(t\zeta-z\theta)^6$. Consequently as $M\phi$ is of the order $(n-1)2\cdot3+(n-2)1\cdot3+(n-3)1\cdot2$, that is, $11n-18$ in respect to $x,y,z,t$, it follows that $M=0$, the equation to the second surface spoken of above, will be of the order $11n-24$, agreeable to Mr Salmon's showing.

I shall conclude this paper by showing the application of our theorem to the subject propounded by Mr Jerrard and Sir William Hamilton, of systems of equations containing a sufficient number of variable letters for effecting the solution without elevation of degree.

If we have $n$ homogeneous equations containing a sufficient number of letters $a_1,a_2\ldots a_m$ to enable us to express the solution of $(n-1)$ of the equations under the form
\[
 a_1=\alpha_1+\lambda\beta_1,
 \qquad
 a_2=\alpha_2+\lambda\beta_2,
 \quad\cdots\quad
 a_m=\alpha_m+\lambda\beta_m,
\]
where $\alpha_1,\alpha_2\ldots\alpha_m$, $\beta_1,\beta_2\ldots\beta_m$ are supposed known, and $\lambda$ is indeterminate, it is evident that by substituting these values in the $n$th equation, $\lambda$ may be found by solving an equation of the same degree as that equation contains dimensions of $a_1,a_2\ldots a_m$.

Let us then propose this question: how many letters $a_1,a_2\ldots a_r$ are needed to obtain a linear solution of a system of $n$ equations
\[
 \phi_1=0,
 \quad \phi_2=0,
 \quad\ldots\quad
 \phi_n=0,
\]
of the several degrees $\iota_1,\iota_2\ldots\iota_n$, without elevation of degree; by a linear solution being understood a solution under the form
\[
 a_1=\alpha_1+\lambda\beta_1,
 \qquad
 a_2=\alpha_2+\lambda\beta_2,
 \quad\cdots\quad
 a_r=\alpha_r+\lambda\beta_r,
\]
where $\lambda$ is left indeterminate.

\NFolio{S}{179}Let us suppose that $\alpha_1,\alpha_2\ldots\alpha_r$, substituted respectively for $a_1,a_2\ldots a_r$, satisfy the given system of equations. The determination of these values without elevation of degree will, from what has been said before, depend upon the linear solution of a system of equations differing from the given system by the omission of any one of them at pleasure.

Now make
\[
 D=\alpha_1\frac{d}{da_1}+\alpha_2\frac{d}{da_2}+\cdots+\alpha_r\frac{d}{da_r},
\]
and then write
\[
\left.
\begin{array}{l}
D\phi_1=0,\\ D^2\phi_1=0\ldots D^{\iota_1}\phi_1=0\\
D\phi_2=0,
\quad D^2\phi_2=0\ldots D^{\iota_2}\phi_2=0\\
\cdots\cdots\cdots\cdots\\
D\phi_n=0,
\quad D^2\phi_n=0\ldots D^{\iota_n}\phi_n=0
\end{array}
\right\}.\qquad(\theta)
\]

The values of $a_1,a_2\ldots a_r$ derived from this system, say $(a)_1,(a)_2\ldots(a)_r$, give
\[
 a_1=\alpha_1+\lambda(a)_1,
 \quad a_2=\alpha_2+\lambda(a)_2,
 \ldots
 a_r=\alpha_r+\lambda(a)_r,
\]
a solution under the required form, where $\lambda$ is left indeterminate.

The solution of this new system without elevation of degree depends on the \emph{linear solution} of all but one of them; this excepted one may be taken the one whose dimensions $\iota_r$ are the highest or as high as any of the quantities $\iota_1,\iota_2\ldots\iota_n$.

Consequently, if we use the symbol $(k_1,k_2\ldots k_r)$ to denote the number of letters required for the linear solution (without elevation of degree) of $k_1$ equations of the first degree, $k_2$ of the second, $k_3$ of the third, $\ldots$, $k_r$ of the $r$th, it would at first sight appear from the preceding reduction that we must have
\[
 (k_1,k_2\ldots k_r)=\{K_1,K_2\ldots K_{r-1},K'_r\},
\]
where
\[
\begin{aligned}
K_1&=k_1+k_2+\cdots+k_{r-1}+k_r,\\
K_2&=k_2+\cdots+k_{r-1}+k_r,\\
&\cdots\cdots\cdots\cdots\\
K_{r-1}&=k_{r-1}+k_r,\\
K'_r&=k_r-1.
\end{aligned}
\]

But now steps in our theorem (3), and shows that the system $(\theta)$ may be superseded by another, in which the variables, instead of being $a_1,a_2\ldots a_n$, will be
\[
 a_1-\frac{\alpha_1}{\alpha_n}a_n,
 \quad
 a_2-\frac{\alpha_2}{\alpha_n}a_n,
 \ldots
 a_{n-1}-\frac{\alpha_{n-1}}{\alpha_n}a_n;
\]
consequently the number of really independent variables is only $(n-1)$; we must therefore have
\[
 (k_1,k_2\ldots k_r)=1+\{K_1,K_2\ldots K'_r\}.
\]

\NFolio{S}{180}Since the introduction of a new simple equation is equivalent to the requirement of one more disposable letter, we may write the above more symmetrically under the form
\[
 (k_1,k_2\ldots k_r)=({}'\!K_1,K_2\ldots K_{r-1},K'_r),
\]
where
\[
 {}'\!K_1=1+k_1+k_2+\cdots+k_r,
 \qquad
 K'_r=k_r-1.
\]

By means of this formula of reduction $(k_1,k_2\ldots k_r)$ may be finally brought down to the form $(L)$, and the value of $(L)$ being the number of letters required for the linear solution of a system of $L$ linear equations is evidently $L+2$.

Thus, to determine the number of letters required for the linear solution of a single quadratic, we write
\[
 (0,1)=(2)=4.
\]
For two quadratics, we write
\[
 (0,2)=(3,1)=(5)=7;
\]
for a quadratic and a cubic,
\[
 (0,1,1)=(3,2)=(6,1)=(8)=10;
\]
for two cubics,
\[
 (0,0,2)=(3,2,1)=(7,3)=(11,2)=(14,1)=(16)=18.
\]

These results coincide with those obtained by Sir William Hamilton in his Report on Mr Jerrard's Transformation of the Equation of the Fifth Degree in the \emph{Transactions} of the British Association. I have much more to say on the subject of the linear solution of a system of indeterminate equations, and am, I believe, able to present the subject in a more general light than has hitherto been done; but my observations on this matter must be deferred until a subsequent communication.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{31}{1851}{Reply to Professor Boole’s Observations on a Theorem contained in the last November Number of the Journal}
\PaperTitle{\NFolio{S}{181}Reply to Professor Boole's Observations on a Theorem contained in the last November Number of the Journal}\SourceLine{Cambridge and Dublin Mathematical Journal, VI. (1851), pp.~171--174}

\textsc{The} restricted space that can be spared for discussion in these pages, necessitates me to compress within the narrowest limit the remarks which I feel bound to make on Mr Boole's extraordinary observations in the February number of this \emph{Journal}, on my theorem contained in the antecedent number thereof, which statements I cannot, in the interests of truth and honesty, suffer to pass unchallenged. The object of that theorem was to show how the determinant of the quadratic function resulting from the elimination of any set of the variables between a given quadratic function and a number of linear functions of the same variables, could be represented \emph{without performing} the actual elimination by a fraction, of which the numerator would be constant whichever set of the variables might be selected for elimination, and the denominator the square of the determinant corresponding to the coefficients of the variables so eliminated. The numerator itself is a determinant, obtained by forming the square corresponding to the determinant of the given quadratic function, and bordering it horizontally and vertically with the lines and columns corresponding to the coefficients of all the variables in the given linear equations. An \emph{immediate corollary} from this theorem leads to Mr Boole's. Conversely upon the principle that ``tout est dans tout'' Mr Boole devotes a page and a half of close print merely to indicate the steps of a method by which from his theorem mine is capable of being deduced, ending with the announcement, that the numerator in question is equal to the quantity
\[
 \phi_1\phi_2\cdots\phi_r\,\theta(Q),
\]
(the symbols above employed being Mr Boole's own), and concludes with assuring his readers that ``he has ascertained that Mr Sylvester's result is reducible to the above form.'' Mr Sylvester would be very sorry to put his
\NFolio{S}{182}result under any such form. Mr Boole could scarcely have reflected upon the effect of his words when he indulged in the remark which follows---``\emph{there cannot be a doubt} that for the discovery of the actual relation in question, the above theorem is far more convenient than Mr Sylvester's.'' Of the value to be attached to this assertion the annexed comparison of results is submitted as a specimen.

Let the quadratic function be
\[
 ax^2+by^2+cz^2+dt^2+2exy+2\varepsilon zt+2gxz+2\gamma yt+2hyz+2\eta xt,
\]
and the linear functions (taken two in number)
\[
 lx+my+nz+pt,\qquad l'x+m'y+n'z+p't.
\]
My numerator will be the determinant (hereinafter cited as the \emph{extended} determinant),
\[
\left|
\begin{array}{cccccc}
a&e&g&\eta&l&l'\\
e&b&h&\gamma&m&m'\\
g&h&c&\varepsilon&n&n'\\
\eta&\gamma&\varepsilon&d&p&p'\\
l&m&n&p&0&0\\
l'&m'&n'&p'&0&0
\end{array}
\right|.
\]

To find the numerator of Mr Boole's fraction, we must form the symbolical operator
\[
\begin{aligned}
&\left\{
 l^2\frac{d}{da}+m^2\frac{d}{db}+n^2\frac{d}{dc}+p^2\frac{d}{dd}
 +2lm\frac{d}{de}+2np\frac{d}{d\varepsilon}+2ln\frac{d}{dg}\right.\\
&\qquad\left.
 +2mp\frac{d}{d\gamma}+2lp\frac{d}{dh}+2mn\frac{d}{d\eta}
\right\}\Sic{54}\\
&\quad{}\times
\left\{
 l'^2\frac{d}{da}+m'^2\frac{d}{db}+n'^2\frac{d}{dc}+p'^2\frac{d}{dd}
 +2l'm'\frac{d}{de}+2n'p'\frac{d}{d\varepsilon}+2l'n'\frac{d}{dg}\right.\\
&\qquad\left.
 +2m'p'\frac{d}{d\gamma}+2l'p'\frac{d}{dh}+2m'n'\frac{d}{d\eta}
\right\},
\end{aligned}
\]
and after expanding the determinant hereunder written
\[
\left|
\begin{array}{cccc}
a&e&g&\eta\\
e&b&h&\gamma\\
g&h&c&\varepsilon\\
\eta&\gamma&\varepsilon&d
\end{array}
\right|,
\]
perform the operations above indicated upon the result so obtained.

These are the operations and processes which, on Professor Boole's authority, we are to accept ``\emph{as without doubt far more convenient}'' than the one simple process of forming, and when necessary, calculating the
\NFolio{S}{183}extended determinant above given. Here for the present I leave the case between Mr Boole and myself to the judgment of the readers of this \emph{Journal}.

In the April Number of the \emph{Philosophical Magazine}, I have shown that the extended determinant serves, not only to represent the full and complete determinant of the reduced quadratic function, but likewise all the minor determinants thereof; the last \emph{set} of which will be evidently no other than the coefficients themselves. For instance, in the example above given, if we wish to find the coefficient of $x^2$ after $z$ and $t$ have been eliminated, we have only to strike out the line and column $e\ b\ h\ \gamma\ m\ m'$ from the extended determinant; if we wish to find the coefficient of $y^2$, we must strike out the line and column $a\ e\ g\ \eta\ l\ l'$; to find the coefficient of $xy$, we must strike out the line $a\ e\ g\ \eta\ l\ l'$ and the column $e\ b\ h\ \gamma\ m\ m'$, or \emph{vice vers\^a}.

In each of these cases the determinant so obtained is the numerator of the equivalent fraction; the denominator remaining always the same function of the coefficients of transformation as in the original theorem.

Again, if there be taken only one linear equation, and by aid of it $x$ is supposed to be eliminated; and if the reduced quadratic function be called
\[
 Ly^2+Mz^2+Nt^2+2Pzt+2Qyt+2Rzy,
\]
the same extended determinant as before given will serve, when stripped of its outer border, consisting of the line and column $l'\ m'\ n'\ p'$, to produce the various equivalent fractions: thus form the square
\[
\begin{array}{ccc}
L&R&Q\\
R&M&P\\
Q&P&N
\end{array}.
\]

The numerator of the fraction equivalent to
\[
\left|\begin{array}{cc}L&R\\ R&M\end{array}\right|,
\quad\hbox{that is, to }LM-R^2,
\]
may be found by striking out from the form of the extended determinant the line and column $\eta\ \gamma\ \varepsilon\ d\ p$; that corresponding to
\[
\left|\begin{array}{cc}L&Q\\ R&P\end{array}\right|,
\quad\hbox{that is, }LP-RQ,
\]
will be found by striking out the line $g\ h\ c\ \varepsilon\ n$ and the column $\eta\ \gamma\ \varepsilon\ d\ p$, or \emph{vice vers\^a}; and so forth for all the first minor determinants; and similarly the second minors, that is, $L,M,N,P,Q,R$, may be obtained by striking out in each case a correspondent pair of lines and pair of columns. Thus, to find the numerator of $L$ the same pair of lines and columns, namely, $(g\ h\ c\ \varepsilon\ n)$, $(\eta\ \gamma\ \varepsilon\ d\ p)$, must be elided. To find the numerator of $R$, the pair of lines $(g\ h\ c\ \varepsilon\ n)$, $(\eta\ \gamma\ \varepsilon\ d\ p)$, and the pair of columns $(e\ b\ h\ \gamma\ m)$, $(\eta\ \gamma\ \varepsilon\ d\ p)$, or \emph{vice vers\^a}, will have to be elided; and so forth for the remaining second minors. I may conclude with observing, that the theorem contested by Mr Boole is an immediate corollary from the general Theory of Relative Determinants alluded to in the ``Sketch'' inserted in the present number of the \emph{Journal}.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{32}{1851}{Sketch of a Memoir on Elimination, Transformation, and Canonical Forms}
\PaperTitle{\NFolio{S}{184}Sketch of a Memoir on Elimination, Transformation, and Canonical Forms}\SourceLine{Cambridge and Dublin Mathematical Journal, VI. (1851), pp.~186--200}

\textsc{There} exists a peculiar system of analytical logic, founded upon the properties of zero, whereby, from dependencies of equations, transition may be made to the relations of functional forms, and \emph{vice vers\^a}: this I call the logic of characteristics.

The resultant of a given system of homogeneous equations of as many variables, is the function whose nullity implies and is implied by the possibility of their coexistence, that is, is the characteristic of such possibility; but inasmuch as any numerical product of any power of a characteristic is itself an equivalent characteristic, in order to give definiteness to the notion of a resultant, it must further be restricted to signify the characteristic taken in the \emph{lowest form} of which it \emph{in general} admits.

The following very general and important proposition for the change of the independent variables in the process of elimination, is an immediate consequence of the doctrine of characteristics.

Let there be two sets of homogeneous forms of function;

the 1st,
\[
 \phi_1,\quad \phi_2\ldots \phi_n,
\]
the 2nd,
\[
 \psi_1,\quad \psi_2\ldots \psi_n.
\]

Let the results of applying these forms to any sets of $n$ variables be called
\[
 (\phi_1),\quad(\phi_2)\ldots(\phi_n),
\]
\[
 (\psi_1),\quad(\psi_2)\ldots(\psi_n);
\]
then will the resultant (in respect to those variables) of
\[
\begin{gathered}
\phi_1\{(\psi_1),(\psi_2)\ldots(\psi_n)\},\\
\phi_2\{(\psi_1),(\psi_2)\ldots(\psi_n)\},\\
\cdots\cdots\cdots\cdots\cdots\\
\phi_n\{(\psi_1),(\psi_2)\ldots(\psi_n)\},
\end{gathered}
\]
\NFolio{S}{185}be the product of powers (assignable by the law of homogeneity) of the separate resultants of the two systems,
\[
 \{(\phi_1),(\phi_2)\ldots(\phi_n)\},\qquad
 \{(\psi_1),(\psi_2)\ldots(\psi_n)\}.
\]

By means of the doctrine of characteristics the following general problem may be resolved.

Given any number of functions of as many letters, and an inferior number of functions of the same inferior number of letters, obtained by combining, \emph{inter se}, in a known manner, the given functions, to determine the factor by which, the resultant of the reduced system being divided, the resultant of the original system may be obtained.

If in the theorem for the change of the independent variables both sets of forms of functions be taken linear, we obtain the common rule for the multiplication of determinants: if we take one set linear and the other not, we deduce two rules, namely, That the resultant of a given set of functional forms of a given set of variables, enters as a factor into the resultant,

1st, of linear functions of the given functions of the given variables;

2nd, of the given functions of linear functions of the given variables:

\noindent the extraneous factor in each case being a power of what may be conveniently termed the \emph{modulus of transformation}, that is, the resultant of the imported linear forms of functions.

From the second of these rules we obtain the law first stated I believe for functions beyond the second degree by Mr Boole, to wit, that the determinant of any homogeneous algebraical function (meaning thereby the resultant of its first partial differential coefficients) is unaltered by any linear transformations of the variables, except so far as regards the introduction of a power of the modulus of transformation. This is also abundantly apparent from the fact, that the nullity of such determinant implies an immutable, that is, a fixed and inherent, property of a certain corresponding geometrical locus.

There exist (as is now well known) other functions besides the determinant, called by their discoverer (Mr Cayley) hyperdeterminants, gifted with a similar property of immutability. I have discovered a process for finding hyperdeterminants of functions of any degree of any number of letters, by means of a process of Compound Permutation. All Mr Cayley's forms for functions of two letters may be obtained in this manner by the aid of one of the two processes (to wit, that one which will hereafter be called the derivational process), for passing from immutable constants to immutable forms. Such constants and forms, derived from given forms, may be best
\NFolio{S}{186}termed adjunctive; a term slightly varied from that employed by M. Hermite in a more restricted sense.

The two processes alluded to may be termed respectively appositional and derivational. The appositional is founded upon the properties of the binary function $x\xi+y\eta+z\zeta+\cdots$; in which, whether we substitute linear functions of $x,y,z,\&c.$, or linear functions of $\xi,\eta,\zeta,\&c.$, in place of $x,y,z,\&c.$, or $\xi,\eta,\zeta,\&c.$, the result is the same.

Consequently, if we apply the form $\phi$ to $\xi,\eta\ldots\zeta$, and take any constant (in respect to $\xi,\eta\ldots\zeta$) adjunctive to
\[
 \phi(\xi,\eta\ldots\zeta)+(x\xi+y\eta+\cdots+z\zeta+kt)\,t^{n-1},
\]
calling this quantity $\psi(x,y\ldots z,t)$, the form $\psi$ is evidently adjunctive to the form $\phi$: and if we expand so as to obtain
\[
 \psi(x,y\ldots z,t)=\psi_1(x,y\ldots z)t^\alpha+\psi_2(x,y\ldots z)t^\beta+\&c.,
\]
it is evident $\psi_1,\psi_2,\&c.$ will be each separately adjunctive to $\phi$. These forms, when $\psi$ is obtained by finding the determinant in respect to $\xi,\eta\ldots\zeta$ of $S$, are, in fact, identical with Hermite's ``formes adjointes.''

The derivational mode of generating forms from constants depends upon the property of the operative symbol
\[
 \chi=\xi\frac{d}{dx}+\eta\frac{d}{dy}+\cdots+\zeta\frac{d}{dz},
\]
applied to $\phi$ a function of $x,y\ldots z$; namely, that if in $\phi$, in place of these letters, we write linear functions thereof, to wit $x',y'\ldots z'$, we may write
\[
 \chi=\xi'\frac{d}{dx'}+\eta'\frac{d}{dy'}+\cdots+\zeta'\frac{d}{dz'},
\]
where $\xi',\eta'\ldots\zeta'$ will be the same functions of $\xi,\eta\ldots\zeta$ that $x',y'\ldots z'$ are of $x,y\ldots z$.

Suppose now, in the first place, that in regard to $\xi,\eta\ldots\zeta$, $\psi(x,y\ldots z)$ is adjunctive to $\chi^r\phi(x,y\ldots z)$; then is the form $\psi$ adjunctive to the form $\phi$, for on changing $x,y\ldots z$ to $x',y'\ldots z'$,
\[
 \left(\xi\frac{d}{dx}+\eta\frac{d}{dy}+\cdots+\zeta\frac{d}{dz}\right)^r
 \phi(x',y'\ldots z')
\]
becomes
\[
 \left(\xi'\frac{d}{dx'}+\eta'\frac{d}{dy'}+\cdots+\zeta'\frac{d}{dz'}\right)\Sic{55}
 \phi(x',y'\ldots z');
\]
and consequently $\psi(x,y\ldots z)$ becomes $\psi(x',y'\ldots z')$, multiplied by a power of the modulus of transformation, the modulus of that transformation, be it well observed, whereby $x',y'\ldots z'$ would be replaced by $x,y\ldots z$, and not as in the appositional mode of that converse transformation according to which
\NFolio{S}{187}$x,y\ldots z$ would be replaced by $x',y'\ldots z'$. It is on account of this converseness of the modes of transformation that the appositional and derivational modes of generating forms cannot except for a certain class of \emph{restricted} linear transformations be combined in a single process. More generally, if instead of a single function $\chi^r\phi(x,y\ldots z)$, we take as many such with different indices to $\chi$ as there are variables, and form either the resultant in respect to $\xi,\eta\ldots\zeta$, or any other immutable constant in regard to those variables, (presuming in extension of the hyperdeterminant theory and as no doubt is the case, that such exist), every such resultant or other constant will give a form of function of $x,y\ldots z$ adjunctive to the given form $\phi$.

It may be shown that every such resultant so formed will contain $\phi$ as a factor.

Again, in the former more available determinant mode of generation, if we take the determinant in respect to $\xi,\eta\ldots\zeta$, it may be shown that all the adjunctive functions so obtained will be algebraical derivees of the partial differential coefficients of $\phi$ in respect to $x,y\ldots z$; that is to say, if these be respectively zero, all such adjunctive functions so derived, as last aforesaid, will be zero, or in other words, each such adjunctive is a syzygetic function of the partial differential coefficients of the primitive function.

To Mr Boole is due the high praise of discovering and announcing, under a somewhat different and more qualified form and mode of statement, this marvel-working process of derivational generation of adjunctive forms. I was led back to it, in ignorance of what Mr Boole had done, by the necessity which I felt to exist of combining Hesse's so-called functional determinant, under a common point of view with the common constant determinant of a function; under pressure of which sense of necessity, it was not long before I perceived that they formed the two ends of a chain of which Hesse's end exists for all homogeneous functions, but the other only when such functions are algebraical.

In fact, if we give to $r$ every value from 2 upwards, the successive determinants in respect to $\xi,\eta\ldots\zeta$ of
\[
 \left(\xi\frac{d}{dx}+\eta\frac{d}{dy}+\cdots+\zeta\frac{d}{dz}\right)^r
 \phi(x,y,z),
\]
will produce the chain in question, which, when $\phi$ is algebraical and of $n$ dimensions, comes to a natural termination when $r=n-1$. The last member of and the number of terms in this chain are identical with the last member of and the number of terms in Sturm's auxiliary functions, when the variables are reduced to two. There is some reason to anticipate that this chain of functions may be made available in superseding Sturm's chain of auxiliaries; and if so, then the fatal hindrance to progress, arising from the unsymmetrical nature of the latter, is overcome, and we shall be
\NFolio{S}{188}able to pass from Sturm's theorem, which relates to the theory of Kenothemes, or Point-systems, to certain corresponding but much higher theories for lines, surfaces, and $n$-themes generally.

The restriction of space allowed to me in the present number of the \emph{Journal} will permit me only to allude in the briefest terms to the theory of Relative Determinants, which, as it will be seen, plays an important part in the effectuation of the reductions of the higher algebraical functions to their simplest forms. Nor can the effect of the processes to be indicated be correctly appreciated without a knowledge of the circumstances under which the resultant of a \emph{given} system of equations can sink in degree below the resultant of the \emph{general} type of such system. Abstracting from the case when the equations separately, or in combination, subdivide into factors, this lowering of degree, as may be shown by the doctrine of characteristics, can only happen in one of two ways. Either the particular resultant obtained is a rational root of the general resultant, or the general resultant becomes zero for the case supposed, and the particular resultant is of a distinct character from the general resultant, being in fact the characteristic of the possibility not of the given system of equations being merely able to coexist (for that is already supposed), but of their being able to coexist for a certain system of values \emph{other than} a given system or given systems. Such a resultant may be termed a Sub-resultant; the lowest resultant in the former case may be termed a Reduced-resultant. The theory of Sub-resultants is one altogether remaining to be constructed, and is well worthy equally of the attention of geometers and of analysts.

As to the theory of Relative Determinants, the object of this theory is to obtain the determinant resulting from eliminating as many variables as can be eliminated, chosen at pleasure from a set of variables greater in number than the equations containing them; and the mode of effecting this object is through the method of the indeterminate multiplier. To avoid the discussion of the theory of sub-resultants and other particularities, I shall content myself with giving the rule applicable to the case (the only one of which as yet a practical application has offered itself to me in the course of my present inquiries) when all but one of the functions are linear.

If $U,L_1,L_2\ldots L_m$ be the first an $n^c$ and the others linear functions of $n$ variables, and it be desired to find the determinant of the resultant arising from the elimination of any $m$ out of the $n$ variables, the following is the rule:

Find the determinant, that is, the resultant of the partial differential coefficients in respect to the given variables, and of $\lambda_1,\lambda_2\ldots\lambda_m$ of
\[
 U+L_1\lambda_1+L_2\lambda_2+\cdots+L_m\lambda_m.
\]
\NFolio{S}{189}This resultant, in its lowest form, will be always a rational $(n-1)$th root of the resultant of the homogeneous system of equations to which the system above given can be referred as its type; and this reduced resultant divided by a power (determinable by the law of homogeneity) of the resultant of $L_1,L_2\ldots L_m$, when all but the selected variables are made zero, will be the resultant determinant required\footnote{The same method applies not only to the Final or Constant Determinant, but likewise to all the Functional Determinants in the chain above described, extending upwards from this to the Hessian, or as it ought to be termed, the first Boolian Determinant.}. As regards what has been said concerning the reducibility of the general typical resultant in the case before us, this is a consequence of, and may be brought into connexion with, the following theorem, which is easily demonstrable by the theory of characteristics. If $Q_1,Q_2\ldots Q_m$ be $m$ homogeneous functions of $m$ variables of the same degree, $r$ of which enter in each equation only as simple powers uncombined with any of the other variables, then the degree of the reduced resultant is equal to the number of the equations multiplied by the $(m-r-1)$th power of the number of units in the degree of each, subject to the obvious exception that when $r$ is $m$, (there being in fact but \emph{one} step from $r=m-2$ to $r=m$), instead of $r$, $(r-1)$ must be employed in the above formula. As an example of a sub-resultant as distinguished from a reduced-resultant, I instance the case of three quadratics $U,V,W$, functions of $x,y,z$, in each of which no squared power of $z$ is supposed to enter: it may easily be shown by my dialytic method that instead of six equations, between which to eliminate $x^2,y^2,z^2,xy,xz,yz$, we shall have only 5, the three original ones and two instead of three auxiliaries between which to eliminate $x^2,y^2,xy,xz,yz$, the \emph{apparent} resultant is accordingly of the 9th instead of the 12th degree. But this is not the true characteristic of the possibility of the coexistence of the given systems, which in fact is zero, as is evidenced by the fact that they always \emph{do} coexist, since they are always satisfiable by only \emph{two} relations between the variables, to wit $x=0,\ y=0$. The apparent resultant is then something different, and what has been termed by the above a Sub-resultant.

I take this opportunity of entering my simple protest against the appropriation of my method of finding the resultant of any set of three equations of degrees equal or differing only by a unit, one from those of the other two, by Dr Hesse, so far as regards quadratic functions, without acknowledgment, four years after the publication of my memoir in the \emph{Philosophical Magazine}: the fundamental idea of Dr Hesse's partial method is identical with that of my general one. Still more unjustifiable is the subsequent use of the \emph{dialytic} principle, by the same author, equally without acknowledgment, and in cases where there is no peculiarity of form of procedure to give even a plausible ground for evading such acknowledgment. It is capable of moral proof that
\NFolio{S}{190}what I had written on the matter was sufficiently known in Berlin and at K\"onigsberg, at each epoch of Dr Hesse's use of the method.

I now proceed to the consideration of the more peculiar branch of my inquiry, which is as to the mode of reducing Algebraical Functions to their simplest and most symmetrical, or as my admirable friend M. Hermite well proposes to call them, their Canonical forms. Every quadratic function of any number of variables may always be linearly transformed into any other quadratic functions of the same, and that too in an infinite variety of ways; but in every other instance there will be only a limited number of ways, whereby, when possible, one form will admit of being transmuted into any other: and with the sole exception of a cubic function of two letters, such transmutation will never be possible, unless a certain condition, or certain conditions, be satisfied between the constants of the forms proposed for transmutation. The number of such conditions is the number of parameters entering into the canonical form, and is of course equal to the number of terms in the general form of the function diminished by the square of the number of letters. Thus there is one parameter in the canonical form for the biquadratic function of two and the cubic function of three letters, and no parameter in the cubic function of two letters. Hitherto no canonical forms have been studied beyond the cases above cited, but I have succeeded, as will presently be shown, in obtaining methods for reducing to their canonical forms functions with \emph{two} and \emph{four} parameters respectively. Owing to what has been remarked above, the theory of quadratic functions is a theory apart. Simultaneous transformation gives definiteness to that theory, but has no existence for any useful purpose for functions of the higher degrees. Where the theory of simultaneous transformation ends, that of canonical forms properly begins; and in what follows, the case of quadratic forms is to be understood as entirely excluded. Such exclusion being understood, there is no difficulty in assigning the canonical, that is, the simplest and most symmetrical general, form to which every function of two letters admits of being reduced by linear transformations. If the degree be odd, say $2m+1$, the canonical form will be
\[
 u_1^{2m+1}+u_2^{2m+1}+\cdots+u_{m+1}^{2m+1};
\]
if the degree be even, say $2m$, the canonical form will be
\[
 u_1^{2m}+u_2^{2m}+\cdots+u_m^{2m}+K(u_1u_2\cdots u_m)^2,
\]
all the $u$'s being linear functions of the two given variables. It is easy to extend an analogous mode of representation to functions of any number of letters. From the above we see that for cubic, biquadratic, and quintic functions of two letters, the canonical forms will be respectively
\[
 u^3+v^3,\qquad u^4+v^4+Ku^2v^2,\qquad u^5+v^5+w^5,
\]
with a linear relation in the last-named case between $u,v,w$.

\NFolio{S}{191}First as to the reduction of any $4^c$ function to Cayley's form
\[
 u^4+v^4+Ku^2v^2.
\]
This may be effected in a great variety of ways, of which the following is not the simplest as regards the calculations required, but the most obvious. Let the modulus of transformation, whereby the given biquadratic function, say $F(x,y)$, becomes transmuted into its canonical form, be called $M$; let the determinant of $F$ be called $D_1$, and the determinant of the determinant in respect to $\xi$ and $\eta$ of
\[
 \left(\xi\frac{d}{dx}+\eta\frac{d}{dy}\right)^2F(x,y),
\]
which latter, for brevity's sake, may be termed the Hessian of $F$, (although in stricter justice the Boolian would be the more proper designation), be called $D_2$. Then, by examining the canonical form itself (which is as it were the very \emph{palpitating heart} of the function laid bare to inspection), we shall obtain without difficulty the two equations
\[
 (1-9m^2)^2=M^{12}D_1\,\frac{1}{4^6},
\]
\[
 m^2(1-9m^2)^2(m^2-1)^2=M^{24}D_2\,\frac{1}{12^{12}4^4}.
\]
Eliminating the unknown quantity $M$, we obtain
\[
 \frac{m^2(m^2-1)^2}{(1-9m^2)^2}=c,
 \qquad\hbox{or}\qquad
 \frac{m^3-m}{1-9m^2}=c^{1/2},
\]
where $c$ is a known quantity.

This \emph{cubic} equation for finding $m$ is of a peculiar form; it being easy to show \emph{\`a priori}, by going back to the canonical form, that its three roots are $m,\theta(m),\theta^2(m)$, where
\[
 \theta(m)=\frac{m-1}{3m+1},
\]
$\theta$ being a periodical form of function such that $\theta^3(m)=m$.

This it is which accounts for the simple expression for $m$, that may be obtained by solving the cubic above given. A better practical mode is to take, instead of the determinant of the given function and its Hessian, the two hyperdeterminants and eliminate as before: a cubic equation having precisely the same properties, and in fact virtually identical with the former, will result. When $m$ and consequently $M$ are found, there is no difficulty whatever, calling the given function $F$ and its Hessian $H(F)$, in forming linear functions of the two, as
\[
 \left.
 \begin{array}{l}
 \phi(m)F+\psi(m)H(F)\\
 \phi_1(m)F+\psi_1(m)H(F)
 \end{array}
 \right\},
\]
which shall be equal to, that is, identical with, $(u^2+v^2)^2$ and $u^2v^2$, whence $u$ and $v$ are completely determined.

\NFolio{S}{192}Another and interesting mode of solution is to take, besides the given function $F$ and its Hessian, either the \emph{second} Hessian or the post-Hessian of the given function, by the post-Hessian understanding the determinant in respect of $\xi$ and $\eta$ of
\[
 \left(\xi\frac{d}{dx}+\eta\frac{d}{dy}\right)^3F:
\]
any three of the four functions will be linearly related, and it may be shown that, calling either the second Hessian (that is, the Hessian of the Hessian) or the post-Hessian $H'$, we shall have
\[
 H'(F)+aH(F)+bF=0,
\]
where $a$ and $b$ will be \emph{rational} and \emph{integer} functions of the coefficients of $F$, and numerical multiples of two quantities $R$ and $S$, such that the determinant of $F$ will be equal $R^3+S^2$; and this, be it observed, without any previous knowledge of the existence of these hyperdeterminants $R$ and $S$.

If now we go to Hesse's form for a cubic function of three letters, we shall find that precisely similar modes of investigation apply step for step. Calling the function $F$ and its Hessian $H(F)$, and the post-Hessian or second Hessian at choice $H'(F)$, we shall find
\[
 H'(F)+mS H(F)+nR^2F=0,
\]
where $m$ and $n$ are numerical quantities and $R^3+S^2$ equal the determinant of $F$. It is interesting to contrast this equation with the one previously mentioned as applicable to the $4^c$ functions of two letters, namely,
\[
 H'(F)+mR H(F)+nSF=0.
\]

In both instances there is no difficulty in assigning the relations between the original $R$ and $S$, and the $R$ and $S$ of any adjunctive form. All Aronhold's results may be thus obtained and further extended without the slightest difficulty. As regards the equation for finding the parameter in Hesse's canonical form for the cubic of three letters, this will be of the 4th degree in respect to the cube of the parameter, and the roots will be functionally representable as
\[
 x;\qquad \theta(x);\qquad \phi(x);\qquad \psi(x),
\]
where
\[
 \theta^2(x)=\phi^2(x)=\psi^2(x)=x;
\]
\[
 \theta\phi(x)=\phi\theta(x)=\psi(x),
\]
\[
 \phi\psi(x)=\psi\phi(x)=\theta(x),
\]
\[
 \psi\theta(x)=\theta\psi(x)=\phi(x);
\]
owing to which property the equation is soluble under the peculiar form observed by Aronhold.

\NFolio{S}{193}I pass on now to a brief account of the method, or rather of a method (for I doubt not of being able to discover others more practical), of reducing a function of the 5th degree of two letters (say of $x$ and $y$) to its canonical form $u^5+v^5+w^5$, subject to the linear relation $au+bv+cw=0$, where the ratios $a:b:c$, and the linear relations between $u,v,w$ and the two given variables are the objects of research. Here I have found great aid from the method of Relative Determinants; and I may notice that the successful application of more compendious methods to the question would be greatly facilitated were there in existence a theory of Relative Hyperdeterminants, which is still all to form, but which I little doubt, with the blessing of God, to be able to accomplish. It may some little facilitate the comprehension of what follows, if $c$ be considered as representing unity.

Calling as before the given quintic function $F$, the modulus of transformation $M$, the Hessian and post-Hessian of $F$, $H$ and $H'$, and its ordinary or constant determinant $D$, we shall find
\[
 a^2v^3w^3+b^2w^3u^3+c^2u^3v^3=M^2H,
\]
and
\[
 P_1P_2P_3P_4=M^6H',
\]
where
\[
\begin{aligned}
P_1&=a^{3/2}vw+b^{3/2}wu+c^{3/2}uv,\\
P_2&=a^{3/2}vw-b^{3/2}wu-c^{3/2}uv,\\
P_3&=-a^{3/2}vw+b^{3/2}wu-c^{3/2}uv,\\
P_4&=-a^{3/2}vw-b^{3/2}wu+c^{3/2}uv;
\end{aligned}
\]
also $D=M^{20}$ multiplied by the product of the sixteen values of
\[
 a^{5/4}+b^{5/4}(1)^{1/4}+c^{5/4}(1)^{1/4}.
\]
From the above equations it may be shown that $H'$ (a known function of the 8th degree of the given variables $x,y$) must be capable of being thrown under the form
\[
\begin{aligned}
L\{&(x-a_1y)(x-a_2y)\times(x-a_3y)(x-a_4y)\\
&\times(x-a_5y)(x-a_6y)\times(x-a_7y)(x-a_8y)\},
\end{aligned}
\]
where
\[
 (a_1-a_2)^2\times(a_3-a_4)^2\times(a_5-a_6)^2\times(a_7-a_8)^2
 =\frac{D}{L^2}=K,
\]
so that $K$ is a known quantity\footnote{Or in other words, the post-Hessian determinant of a given function in two letters of the second degree, may be divided into four quadratic factors in such a way that the product of the determinants of these several factors shall be equal to the determinant of the given function.}. Accordingly the said equation of the 8th degree, considered as an algebraical equation in $\frac{x}{y}$, may by known methods be
\NFolio{S}{194}found by means of equations not exceeding the 4th or even the 3rd degree: in fact, to do this it is only necessary to form the equation to the squares of the differences of the roots of $\frac{x}{y}$ in the equation $H'\div y^8=0$, which new equation will be of the 28th degree. If we then form two other equations of the 378th degree, one having its roots equal to $\sqrt K$ multiplied by the binary products of the twenty-eight roots of the equation last named, the other to $\sqrt K$ multiplied by the reciprocal of such binary products, the left-hand members of these two equations expressed under the usual form will have a factor in common, which may be found by the process of common measure and will be of the 6th degree, whose roots consisting of three pairs of reciprocals may be found by the solution of cubics only.

In this way, by means of cubics and quadratics,
\[
 (a_1-a_2)^2,\quad (a_3-a_4)^2,\quad (a_5-a_6)^2,\quad (a_7-a_8)^2,
\]
can be found, which being known,
\[
 a_1a_2,\quad a_3a_4,\quad a_5a_6,\quad a_7a_8,
\]
can be determined in pairs by means of quadratics from the equation $H'\div y^8=0$. This being supposed to be done, we have
\[
 P_1=fL_1,\qquad P_2=gL_2,\qquad P_3=hL_3,\qquad P_4=kL_4,
\]
where $L_1,L_2,L_3,L_4$, are \emph{known} quadratic functions of $x$ and $y$. To determine the ratios of $f,g,h,k$, we have three equations\footnote{For we must have the coefficients of $x^2,xy$ and $y^2$ in $fL_1+gL_2+hL_3+kL_4$, of all them zero.} obtained from the identity
\[
 fL_1+gL_2+hL_3+kL_4(=P_1+P_2+P_3+P_4)=0;
\]
$f:g:h:k$ being known, $fL_1:gL_2:hL_3:kL_4$ are known ratios.

But
\[
 P_1+P_2=2a^{3/2}vw,\qquad
 P_1+P_3=2b^{3/2}wu,\qquad
 P_1+P_4=2c^{3/2}uv.
\]
Hence
\[
 a^{3/2}vw=\lambda P,\qquad
 b^{3/2}wu=\lambda Q,\qquad
 c^{3/2}uv=\lambda R,
\]
where $P,Q,R$ are known quadratic functions of $x,y$.

\NFolio{S}{195}Hence $a:b:c$ may be found by means of the identical equation
\[
 a^2w^3v^3+b^2u^3w^3+c^2v^3u^3=H(F),
\]
whereby the ratios $a^{-5/2}:b^{-5/2}:c^{-5/2}$ can be obtained without any further extraction of roots, showing that there is but one single true system of ratios $a^5:b^5:c^5$ applicable to the problem; $a:b:c$ being thus found, $\lambda$ is easily determined, and thus finally $u,v,w$ are found in terms of $x$ and $y$\footnote{The problem thus solved may be stated as consisting in reducing the general function $ax^5+bx^4y+cx^3y^2+dx^2y^3+exy^4+fy^5$ to the form
\[
 (lx+my)^5+(l'x+m'y)^5+(l''x+m''y)^5.
\]}.

I have little doubt that a more expeditious mode of solution than the foregoing\footnote{The coefficients in the reducing recurrent equation of the 6th degree in the process above detailed may rise to be of 541632 dimensions in respect to the original coefficients in $F$.} will be afforded by an examination of the properties and relations of the \emph{quadratic and cubic forms}, adjunctive to the general quintic functions, and indeed to every $(4n+1)^c$ function of two letters hereinbefore adverted to.

Sufficient space does not remain for detailing the steps whereby the general cubic function of \emph{four} letters may, by aid of equations \emph{not transcending the fifth degree}, be reduced to its canonical form $u^3+v^3+w^3+p^3+q^3$, wherein $u,v,w,p,q$ are connected by a linear equation
\[
 au+bv+cw+dp+eq=0;
\]
the four ratios of whose coefficients $a:b:c:d:e$ give the necessary number
\[
 \frac{4\cdot5\cdot6}{1\cdot2\cdot3}-4^2
\]
parameters furnished by the general rule. Suffice it for the present to say, that the analytical mode of solution depends upon a circumstance capable of the following geometrical statement: Every surface of the 4th degree represented by a function which is the Hessian to any given cubic function whatever of four letters, has lying upon it ten straight lines meeting three and three in ten points, and these ten points are the only points which enjoy the following property in respect to the surface of the 3rd degree denoted by equating to zero the cubical function in question, to wit, that the cone drawn from any one of them as vertex to envelop the surface, will meet it not in a continuous double curve of the 6th degree, but in two curves each of the 3rd degree, lying in \emph{planes} which intersect in the ten lines respectively above named; so that to each of the ten points corresponds one of the ten lines: these ten points and lines are the intersections taken respectively three with three, and two with two, of \emph{a single and unique system} of five principal planes appurtenant to every surface of the 3rd degree, and these planes are no other than those denoted by
\[
 u=0,\qquad v=0,\qquad w=0,\qquad p=0,\qquad q=0.
\]

\NFolio{S}{196}I have found also by the theory of Sub-resultants, that the analogy between lines and surfaces of the third degree, in regard to the existence of double and conical points, is preserved in this wise: that in the same way as a double point on a curve of the 3rd degree commands the existence of a double point on its Hessian, so does a conical point in a surface of the 3rd degree command over and above the 10 necessary, and so to speak natural conical points, at least one extra, that is to say an 11th conical point on \emph{its} Hessian. And here for the present I must quit my brief and imperfect notice of this subject, composed amidst the interruptions and distractions of an official and professional life.

\emph{Observation.} It may be somewhat interesting and instructive to my readers, to have a table of the successive scalar\footnote{By which I mean the determinants in respect to $\xi,\eta$ of
\[
 \left(\xi\frac{d}{dx}+\eta\frac{d}{dy}\right)^r F(xy).
\]} determinants of a quintic function of two letters presented to them at a single glance. Preserving the notation above [page 193], we have the following expressions:
\[
 \hbox{The given function}=u^5+v^5+w^5,
\]
\[
 \hbox{its Hessian}=M^2(a^2v^3w^3+b^2w^3u^3+c^2u^3v^3),
\]
\[
 \hbox{its post-Hessian}=M^6\times\hbox{the product of the \emph{four} forms of}
\]
\[
 a^{3/2}vw+b^{3/2}(1)^{1/2}wu+c^{3/2}(1)^{1/2}uv;
\]
\[
 \hbox{its pr\ae ter-post-Hessian}=M^{12}\times\hbox{the product of the \emph{nine} forms of}
\]
\[
 a^{4/3}v^{1/3}w^{1/3}+b^{4/3}(1)^{1/3}w^{1/3}u^{1/3}
 +c^{4/3}(1)^{1/3}u^{1/3}v^{1/3},
\]
\[
 \hbox{and the final determinant}=M^{20}\times\hbox{the product of the \emph{sixteen} forms of}
\]
\[
 a^{5/4}+(1)^{1/4}b^{5/4}+(1)^{1/4}c^{5/4}.
\]

The success of the method applied depends (as above shown) upon the fact of a certain function of the roots of the post-Hessian (which is an octavic function of the variables) being known, which fact \emph{hinges} upon the circumstance that
\[
 (M^6)^2\times(M^2)^4=M^{20}.
\]

P.S. I have much pleasure in subjoining the cubical hyperdeterminant of the 12th degree function of two letters, worked out upon the principle of Compound Permutation hinted at in the foregoing pages, for which I am indebted to the kindness and skill of my friend Mr Spottiswoode.

\NFolio{S}{197}The function being called
\[
 ax^{12}+12bx^{11}y+\frac{12\cdot11}{2}cx^{10}y^2+\&c.\ldots+ly^{12}\Sic{56},
\]
the following is its cubical hyperdeterminant:
\[
\begin{aligned}
&agm-6ahl+15aik+10aj^2-6bfm,\\
&-24bhk+30bgl+20bij-24cfl+114cgk,\\
&-145ci^2+50chj+15cem+20cgi+20ch^2,\\
&-400dgj+280dhi+20del+50dfe+10d^2k\Sic{57},\\
&+385egi-135e^2k-290eh^2+705fgh,\\
&-330f^2i-50g^3.
\end{aligned}
\]

Mr Spottiswoode will I hope publish the work itself in the next number of the \emph{Journal}, in which I shall also show how the hyperdeterminants of the cubical function of three letters, Aronhold's $S$ and $T$, may be similarly obtained.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{33}{1851}{On the General Theory of Associated Algebraical Forms}
\PaperTitle{\NFolio{S}{198}On the General Theory of Associated Algebraical Forms}\SourceLine{Cambridge and Dublin Mathematical Journal, VI. (1851), pp.~289--293}

\textsc{The} following brief exposition of the general theory of Associated Forms, as far as it has been as yet developed by the labours or genius of mathematicians, is intended as elucidatory and, to a certain extent, emendative of some of the statements in my paper on Linear Transformations, in the preceding number of the \emph{Journal}.

In the first place, let a linear equivalent of any given homogeneous function be understood to mean what the function becomes when linear functions of the variables are substituted in place of the variables themselves, subject to the condition of the modulus of transformation (that is, the value of the determinant formed by the coefficients of transformation) being unity.

Secondly, let two square arrays of terms (the determinants corresponding to each of which are unity) be said to be complementary when each term in the one square is equal to the value of what the determinant represented by the other square becomes when the corresponding term itself is taken unity, but all the other terms in the same line and column with it are taken zero. This relation between the two squares is well known to be reciprocal. Thus, for instance,
\[
\left|\begin{array}{ccc}
a&b&c\\
a'&b'&c'\\
a''&b''&c''
\end{array}\right|
\quad\hbox{and}\quad
\left|\begin{array}{ccc}
\alpha&\beta&\gamma\\
\alpha'&\beta'&\gamma'\\
\alpha''&\beta''&\gamma''
\end{array}\right|
\]
will be said to be reciprocally complementary to one another when the two determinants which they represent are each unity, and when we have
\NFolio{S}{199}\[
\begin{array}{ll}
a=\left|\begin{array}{ccc}1&0&0\\0&\beta'&\gamma'\\0&\beta''&\gamma''\end{array}\right|,
&
\alpha=\left|\begin{array}{ccc}1&0&0\\0&b'&c'\\0&b''&c''\end{array}\right|,\\[2.0em]
b=\left|\begin{array}{ccc}0&1&0\\\alpha'&0&\gamma'\\\alpha''&0&\gamma''\end{array}\right|,
&
\beta=\left|\begin{array}{ccc}0&1&0\\a'&0&c'\\a''&0&c''\end{array}\right|,\\[2.0em]
b'=\left|\begin{array}{ccc}\alpha&0&\gamma\\0&1&0\\\alpha''&0&\gamma''\end{array}\right|,
&
\beta'=\left|\begin{array}{ccc}a&0&c\\0&1&0\\a''&0&c''\end{array}\right|,
\end{array}
\]
\[
 \&c.\qquad\qquad \&c.
\]

Accordingly, two transformations, say of $F(x,y,z)$ and $G(u,v,w)$ respectively, may be said to be concurrent when in $F$ for $x,y,z$, we write
\[
\begin{gathered}
 ax+by+cz,\\
 a'x+b'y+c'z,\\
 a''x+b''y+c''z;
\end{gathered}
\]
and in $G$ for $u,v,w$, we write
\[
\begin{gathered}
 au+bv+cw,\\
 a'u+b'v+c'w,\\
 a''u+b''v+c''w;
\end{gathered}
\]
but complementary when for $u,v,w$, we write
\[
\begin{gathered}
 \alpha u+\beta v+\gamma w,\\
 \alpha'u+\beta'v+\gamma'w,\\
 \alpha''u+\beta''v+\gamma''w;
\end{gathered}
\]
$a,b,c,\&c.,\alpha,\beta,\gamma,\&c.$ being related in the manner antecedently explained.

Two forms, each of the same number of variables, may be said to be associate forms when the coefficients of the one are functions of those of the other; and when it happens that the coefficients of the first are all explicit functions of those of the second, the latter may be termed the originant and the former the derivant.

If now all the linear equivalents of one or of two associated forms are similarly related to corresponding linear equivalents of the other, so that each may be derived from each by the same law, the forms so associated will be said to be concomitant each to the other. This concomitance may be of two kinds, and very probably, in the nature of things, only of the two kinds about to be described.

\NFolio{S}{200}The first species of concomitance is defined by the corresponding equivalents of the two associated forms being deduced by precisely similar, or, as we have expressed it, concurrent transformations or substitutions, each from its given primitive. The second species of concomitance is defined by the corresponding equivalents being deduced not by similar but by contrary, that is, reciprocal or complementary substitutions. Concomitants of the first kind may be called covariants; concomitants of the second kind may be called contravariants. When of the two associated forms one is a constant, the distinction between co- and contra-variants disappears, and the constant may be termed an invariant of the form with which it is associated\footnote{Accordingly an invariant to a given form may be defined to be such a function of the coefficients of the form, as remains absolutely unaltered when instead of the given form any linear equivalent thereto is substituted. Of course if the determinant of the coefficients of the transformations correspondent to the respective equivalents be not taken unity as supposed in this definition, the effect will be merely to introduce as a multiplier some power of the determinant formed by the coefficients of transformation.}. It follows readily from these definitions that a covariant of a covariant and a contravariant of a contravariant are each of them covariants; but a covariant of a contravariant and a contravariant of a covariant are each of them contravariants; and also that an invariant, whether of a covariant or of a contravariant, is an invariant of the original function\footnote{It may likewise be shown that linear equivalents of covariants and contravariants are themselves related to one another as covariants and contravariants respectively, the transformations by which the equivalents are obtained being taken concurrent in the one case and contrary or reciprocal in the other; and of course any algebraic function of any number of covariants is a covariant and of contravariants a contravariant.}.

It will also readily be seen that as regards functions of two letters a contravariant becomes a covariant by the simple interchange of $x,y$ with $-y,x$, respectively. Covariants are Mr Cayley's hyperdeterminants; contravariants include, but are not coincident with, M. Hermite's formes-adjointes, if we understand by the last-named term such forms as may be derived by the process described by M. Hermite in the third of his letters to M. Jacobi, ``Sur diff\'erents objets de la Th\'eorie des Nombres,'' (which process is an extension of that employed for determining the polar reciprocal of an algebraical locus\footnote{This has been further generalized by me in the theorem\textsuperscript{\S} given in the last number of this \emph{Journal}, where I have shown in effect that any invariant in respect to $\xi,\eta\ldots\theta$ of
\[
 f(\xi,\eta\ldots\theta)+(x\xi+y\eta+\cdots+t\theta+\rho)\rho^{n-1},
\]
($f$ being supposed to be of the degree $n$) is a contravariant of $f(x,y\ldots t)$. When this invariant is the determinant of $f$, it may be shown that we obtain M. Hermite's theorem. It is somewhat remarkable that contravariants should have been in use among mathematicians as well in geometry as the theory of numbers (although their character as such was not recognized) before covariants had ever made their appearance. Invariants of course first came up with the theory of the equation to the squares of the differences of the roots of equations, the last term in such equation being an invariant. I believe that I am correct in saying that covariants first made their appearance in one of Mr Boole's papers, in this \emph{Journal}; but Hesse's brilliant application of one from among the infinite variety of these forms to the discovery of the points of inflexion in a curve of the third order, in other words, to the Canonical Reduction of the Cubic Function of Three Letters, appears to have been the first occasion of their being turned to practical account.}). M. Hermite appears, however, elsewhere to have used
\NFolio{S}{201}the term forme-adjointe in a sense as wide as that in which I employ contravariants. For instance, he has given a most remarkable theorem, which admits of being stated as follows:

If we have a function of any number of letters, say of $x,y,z$, as
\[
 ax^m+mbx^{m-1}y+mcx^{m-1}z+\frac{m(m-1)}{2}dx^{m-2}y^2+\&c.,
\]
and if $I$ be any invariant of this function, then will
\[
 \left(
 x^m\frac{d}{da}+x^{m-1}y\frac{d}{db}
 +x^{m-1}z\frac{d}{dc}
 +x^{m-2}y^2\frac{d}{dd}\ \&c.
 \right)^r\Sic{58} I
\]
be a ``\emph{forme-adjointe}'' of the given function. It is perfectly true and admits of being very easily proved, as I shall show in your next number, that this is a contravariant of the given function\footnote{This is also true if $I$ be taken any \emph{covariant} instead of an invariant of the function.}; but it is not (as far as I can see) a forme-adjointe in the sense in which the use of that word is restricted in the letter alluded to. If, however, we adopt as the \emph{definition} of \emph{formes-adjointes} generally, that property in regard to their transform\'ees which M. Hermite has demonstrated of the particular class treated of by him in the letter alluded to, then his formes-adjointes become coincident with my contravariants. It will thus be seen that covariants and contravariants form two distinct and coextensive species of associated forms, which divide between them the wide and fertile empire of linear transformations so far as its provinces have been as yet laid open by the researches of analysts. In your next number I propose to enter much more largely into the subject generally. More particularly I shall describe the new method of Permutants, including the theory of Intermutants and Commutants (which latter are a species of the former, but embrace Determinants as a particular case), and their application to the theory of Invariants. I shall also exhibit the connexion between the theory of Invariants and that of Symmetrical Functions, and some remarkable theorems on Relative Invariants\footnote{It will be readily apprehended that the definitions and conceptions above stated, respecting covariants and contravariants of two single functions, may be extended so as to comprehend systems of functions covariantive or contravariantive to one another.}.

Some of your readers may like to be informed that a Supplement to my last paper, under the title of ``An Essay on Canonical Forms,'' has been since published\footnote{By Mr George Bell, University Bookseller, Fleet Street.}; and that I have there given a much simpler method of solution of the problem of the reduction of quintic functions to their canonical form than in the original memoir, and extended the method successfully to the
\NFolio{S}{202}reduction of all odd-degreed functions to their canonical form. I may take this occasion to state that the Lemma given in Note (B) of the Supplement, upon which this method of reduction is based, is an immediate deduction from the well-known theorem for the multiplication of Determinants.

There is a numerical error in ``The Cubical Hyperdeterminant of the Twelfth Degree,'' worked out after the method of commutants by Mr Spottiswoode, given at the end of my paper in the May Number. The correct result will be stated in the next number of the \emph{Journal}, where I hope also to be able to fix the number of distinct solutions of the problem of reducing a Sextic Function to its canonical form
\[
 u^6+v^6+w^6+mu^2v^2w^2.
\]
For odd-degreed functions there is never more than one solution possible, as shown in the Supplement referred to.

P.S. Since the above was sent to press, I have discovered an uniform mode of solution for the canonical reduction of functions, whether of odd or even degrees. The canonical form however, except for the fourth and eighth degrees, requires to be varied from that assumed in my previous paper. Thus, for the sixth degree the canonical form will be
\[
 au^6+bv^6+cw^6+muvw(v-w)(w-u)(u-v),
\]
where $u,v,w$ are supposed to be connected by the identical equation $u+v+w=0$. And there will be only \emph{two} solutions---a remarkable and most unexpected discovery. For functions of the eighth degree there are five distinct solutions, and in general there is the strongest reason for believing (indeed it may be positively affirmed) that \emph{when the canonical form has been rightly assumed} for a function of the even degree $n$, the number of solutions will be $\frac12(n+2)$ when $\frac12 n$ is even, but $\frac14(n+2)$ when $\frac12 n$ is odd. It turns out therefore that the theory for functions of the sixth degree is in some respects simpler than for those of the fourth. The investigation into canonical forms here referred to has led me to the discovery of a most unexpected theorem for finding all the invariants of a certain class, belonging to functions of two letters of an even degree.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{34}{1851}{An Essay on Canonical Forms, Supplement to a Sketch of a Memoir on Elimination, Transformation and Canonical Forms}
\PaperTitle{\NFolio{S}{203}An Essay on Canonical Forms, Supplement to a Sketch of a Memoir on Elimination, Transformation and Canonical Forms}\SourceLine{George Bell, Fleet Street, 1851}

\textsc{Since} the above paper was in print I have succeeded in obtaining a canonical representation of the quadratic and cubic functions adjunctive to the general quintic (5th degreed) functions of two letters.

Let $F$ the quintic function of $x,y$,
\[
 =u^5+v^5+w^5,
\]
and
\[
 au+bv+cw=0,
\]
$M$ being the modulus of the transformation, whereby transition is made from $x,y$ to $u,v$. Then the quadratic adjunctive is
\[
 \frac{M^4}{c^4}\{a^4vw+b^4wu+c^4uv\};
\]
and the cubic adjunctive is simply
\[
 \frac{1}{c^3}M^6(abc)^2uvw\footnote{The knowledge of the existence of these \emph{lower} adjunctive forms is mainly a consequence of Mr Cayley's splendid discovery of hyperdeterminant constants. In fact, they are respectively the quadratic and cubic hyperdeterminants in respect to $\xi$ and $\eta$ of
\[
 \frac{1}{1\cdot2\cdot3\cdot4\cdot5}
 \left(\xi\frac{d}{dx}+\eta\frac{d}{dy}\right)^4F;
\]
$x$ and $y$ being treated as constants.

The fortunate proclaimer of a new outlying planet has been justly rewarded by the offer of a baronetcy and a national pension, which the writer of this wishes him long life and health to enjoy. In the meanwhile, what has been done in honour of the discoverer of a new and inexhaustible region of exquisite analysis?}.
\]
Hence we can, in accordance with what I ventured to predict in the preceding sketch, find $u,v,w$, by means of a simple and practical co-process. To wit, call
\[
 F=lx^5+5mx^4y+10nx^3y^2+10px^2y^3+5qxy^4+ry^5.
\]
\NFolio{S}{204}Form the determinant
\[
\left|
\begin{array}{ccc}
lx+my&mx+ny&nx+py\\
mx+ny&nx+py&px+qy\\
nx+py&px+qy&qx+ry
\end{array}\right|.
\]

Let this cubic function, by solving it as a cubic equation, be made equal to
\[
 L(x+fy)(x+gy)(x+hy),
\]
then
\[
 u=k(x+fy),\qquad v=l(x+gy),\qquad w=m(x+hy).
\]
By means of the identity, $F=u^5+v^5+w^5$, $l^5,m^5,n^5$\Sic{59}, are known by the solution of linear equations, and thus $u,v,w$, are determined by solving a cubic equation instead of one of the eighth degree, as in the method first given, and the process of canonising a quintic function is rendered \emph{practically} possible.

For brevity sake let $c$ represent unity. The constant determinant of the cubic adjunctive will be found to be
\[
 3M^{30}(abc)^{10}.
\]

Calling, then, the cubic adjunctive of $F$, $C(F)$, we have the remarkable equation
\[
 uvw=\frac{C(F)}{\sqrt[5]{\left\{\frac13\,\Box C(F)\right\}}}.
\]
It may also be shown that if we call the Hessian of $F$, $H(F)$, we shall have the following equally remarkable equation:
\[
 \Box H(F)=\frac13\,\Box F\times\Box C(F).
\]

Again, calling the quadratic adjunctive of $F$, $Q(F)$, we shall easily find
\[
 \Box Q(F)=M^{10}
 \left\{
 \begin{array}{c}
 (a^{5/2}+b^{5/2}+c^{5/2})\\
 (a^{5/2}+b^{5/2}-c^{5/2})\\
 (a^{5/2}-b^{5/2}+c^{5/2})\\
 (a^{5/2}-b^{5/2}-c^{5/2})
 \end{array}
 \right\},
\]
or, if we please,
\[
 =M^{10}\left\{a^{10}+b^{10}+c^{10}-2a^5b^5-2a^5c^5-2b^5c^5\right\}.
\]
When $u,v,w$ are known, $a,b,c$, which are the resultants of $v,w;\ w,u;\ u,v$ respectively are known. But their ratios, or, if we please to say so, the ratios of $a^5:b^5:c^5$, may be found independently and very elegantly as follows:---

Let
\[
\begin{aligned}
&M^{10}\times\hbox{ product of the 4 forms of }
 a^{5/2}+1^{1/2}b^{5/2}+1^{1/2}c^{5/2}=A,\\
&M^{20}\times\hbox{ product of the 16 forms of }
 a^{5/4}+1^{1/4}b^{5/4}+1^{1/4}c^{5/4}=B,\\
&M^{30}\times a^{10}\cdot b^{10}\cdot c^{10}=C.
\end{aligned}
\]
\NFolio{S}{205}$A,B,C$ are known quantities, being respectively what we have called $\Box Q(F)$, $\Box(F)$\footnote{More strictly speaking (and this correction should be supplied throughout in the ``Sketch''), $B$ is the negative determinant of $\frac15 F$. After finding, by the method of characteristics, or any special artifices, the algebraic part of the value of a resultant or determinant, a process frequently of some complexity remains over in assigning its numerical multiplier; this part of the operation being analogous to that which occurs in the Integral Calculus, of determining the constant to be added after the general form of an integral has been determined. In the ``Sketch,'' a correction for the numerical multiplier remains also to be applied to the expressions given for the successive Hessian determinants.}, $\frac13\Box C(F)$.

It may easily be shown that
\[
 B-A^2=128M^{20}a^5b^5c^5(a^5+b^5+c^5).
\]
Hence $M^5a^5$, $M^5b^5$, $M^5c^5$ are the roots of $\rho$ in the cubic equation
\[
 \rho^3+\frac{B-A^2}{2^7C^{1/2}}\rho^2
 +\frac14\left\{\frac{(B-A^2)^2}{2^{14}C}-A\right\}\rho
 +C^{1/2}=0.
\]

$A,B,C$, it will be observed, are independent and, as they may be termed, prime or radical adjunctive constants. Hitherto much mystery and uncertainty have attached to the theory of hyperdeterminants, from its having been tacitly assumed that they were always either of lower dimensions than the ordinary determinant, or else algebraical functions of such, and of the determinant. Whereas we now see that, whilst the determinant of a function in two letters of the fifth degree is of eight dimensions, one of its radical or primitive hyperdeterminants is of four, but the other of twelve dimensions. This is a most valuable consequence, and would seem to indicate that the number of radical hyperdeterminants to a function, over and above the common determinant, is always equal to the number of parameters entering into its canonical form. The importance of this ascertainment of an unsuspected third \emph{radical} constant, adjunctive to a quintic function of two letters, in making to march the theory of hyperdeterminants, can hardly be over-estimated.

From the equation last given we are enabled to assign the conditions in order that two functions of the fifth degree may be capable of being linearly transformed either into the other. For if we call $F$ and $F'$ two such linearly equivalent quintic functions, they must be capable each of being thrown under the same form $u^5+v^5+(lu+mv)^5$, where $l$ and $m$ shall be the same for each. Consequently we must have the roots of $\rho$ in the same ratio for $F$ and $F'$, which conditions may be expressed by means of the two equations
\[
 \frac{B-A^2}{C^{2/3}}=\frac{B'-A'^2}{C'^{2/3}},
\]
\[
 \frac{(B-A^2)^2-2^{14}AC}{C^{4/3}}
 =
 \frac{(B'-A'^2)^2-2^{14}A'C'}{C'^{4/3}},
\]
\NFolio{S}{206}$A',B',C'$, of course representing the same functions of the coefficients of $F'$ as $A,B,C$, respectively of $F$.

The two conditions required in their simplest form are accordingly
\[
 \frac{A}{C^{1/3}}=\frac{A'}{C'^{1/3}},
 \qquad
 \frac{B}{C^{2/3}}=\frac{B'}{C'^{2/3}},
\]
or
\[
 A^3:B^2:C::A'^3:B'^2:C',
\]
that is to say, \emph{all quintic functions of two letters of which the determinant is to the subduplicate power of the radical hyperdeterminant of the twelfth order and to the sesquiduplicate power of the radical hyperdeterminant of the fourth order in given ratios, are mutually convertible}.

So for the quartic (that is, biquadratic) function of two letters, calling $R$ and $S$ the radical adjunctive constants of the second and third orders, the condition of convertibility between different forms of the same is, that $R^3:S^2$ shall be a given ratio. And, in general, we may infer that the condition of convertibility between different functions of any degree is, that the several radical adjunctive constants of each raised respectively to such powers as will make them of like dimensions, shall be to one another in given ratios. Of course all cubic functions of two letters, according to this rule, are mutually convertible without any condition, they having but one radical adjunctive constant; and in fact all such functions, being representable as the sum of two cubes of new variables linearly related to those given, are necessarily convertible.

I have further succeeded in obtaining the canonical form of the \emph{quadratic} adjunctive to \emph{any odd degreed} function of two letters, which presents a wonderful analogy to the theory of relative determinants of \emph{quadratic functions of any number} of letters, and constitutes an important step towards the construction of the theory of relative hyperdeterminants.

Let a function of two letters of the odd degree $m(=2n-1)$ be thrown under its canonical form,
\[
 u_1^m+u_2^m+\cdots+u_n^m,
\]
and let there exist the $n-2$ equations,
\[
\begin{array}{rcll}
a_1u_1+a_2u_2+\cdots+a_nu_n&=&0, &(1)\\
b_1u_1+b_2u_2+\cdots+b_nu_n&=&0, &(2)\\
\multicolumn{3}{c}{\dotfill}\\
l_1u_1+l_2u_2+\cdots+l_nu_n&=&0. &(n-2)
\end{array}
\]
Then, if $M$ be the modulus of the transformation which converts $u_1,u_2$ into
\NFolio{S}{207}$x,y$, and if, on making $\theta_1,\theta_2\ldots\theta_n$ disjunctively equal to $1,2\ldots n$ we use $(\theta_{n-1},\theta_n)$ to denote in general the determinant
\[
\left|
\begin{array}{cccc}
a_{\theta_1}&a_{\theta_2}&\cdots&a_{\theta_{n-2}}\\
b_{\theta_1}&b_{\theta_2}&\cdots&b_{\theta_{n-2}}\\
\cdots&\cdots&\cdots&\cdots\\
l_{\theta_1}&l_{\theta_2}&\cdots&l_{\theta_{n-2}}
\end{array}
\right|,
\]
the quadratic adjunctive of $\dfrac{1}{m(m-1)\cdots2}F$ will be
\[
 \frac{M^{m-1}}{(1,2)^{m-1}}
 \sum\left\{(\theta_r,\theta_s)^{m-1}(u_r.u_s)\right\}\footnotemark.
\]
\footnotetext{The condition $m=2n-1$ is only necessary in order that $\Sigma_n'(u^m)$ may be a canonical, because a possible and determinate, form for any given function of the $m$th degree. But the theorem in the text, so far as it serves to obtain the quadratic adjunctive of $\Sigma_n'(u^m)$, is true for \emph{all} odd values of $m$, whether greater or less than $2n-1$.}
N.B. By means of this formula, and of the theorem for finding relative determinants of quadratic functions, we can obtain the general canonical form for one set of the biquadratic adjunctive constants (hyperdeterminants of the fourth order in Mr Cayley's language) of any odd degreed function of two letters\footnote{See Note (A) of Appendix.}.

Thus, for the fifth degree, preserving the notation of the ``Sketch,'' we have the biquadratic adjunctive constant
\[
 =
 \left|
 \begin{array}{cccc}
 0&c^4&b^4&a\\
 c^4&0&a^4&b\\
 b^4&a^4&0&c\\
 a&b&c&0
 \end{array}
 \right|
 \times \frac{M^{10}}{c^{10}}.
\]

For the seventh degree, if we suppose the function to be equal to
\[
 u^7+v^7+w^7+\theta^7,
\]
and
\[
 au+bv+cw+d\theta=0,\qquad
 a'u+b'v+c'w+d'\theta=0;
\]
the biquadratic adjunctive constant will be
\[
 \frac{M^{14}}{(cd'-c'd)^{14}}
\]
multiplied by the determinant
\[
\left|
\begin{array}{cccccc}
0&(ab'-a'b)^6&(ac'-a'c)^6&(ad'-a'd)^6&a&a'\\
(ba'-b'a)^6&0&(bc'-b'c)^6&(bd'-b'd)^6&b&b'\\
(ca'-c'a)^6&(cb'-c'b)^6&0&(cd'-c'd)^6&c&c'\\
(da'-d'a)^6&(db'-d'b)^6&(dc'-d'c)^6&0&d&d'\\
a&b&c&d&0&0\\
a'&b'&c'&d'&0&0
\end{array}
\right|.
\]

\NFolio{S}{208}The determinants of the Hessian, the post-Hessian, and the pr\ae ter-post-Hessian of $F$ will be found (in the case of the quintic function) to be always multiples of powers of the determinant of the given function, and of its cubic adjunctive; and I believe that in general for a function of two letters of any degree the determinants of all the derived forms in the Hessian scale\footnote{I use the term Hessian (more properly speaking the Boolian) Scale, to denote the \emph{determinants} in respect of $\xi$ and $\eta$ of $\left(\xi\frac{d}{dx}+\eta\frac{d}{dy}+\&c.\right)^2F$.

Neither Hesse, however, nor any other writer up to the present time, had thought of constructing, and still less of turning to account, the functions (the first only excepted) which figure in this scale.}, will be necessarily algebraical functions of any two of them.

I hope very shortly to accomplish the reduction of functions, as high as the seventh degree of two letters, to their canonical form, and also to present a complete theory of the failing or singular cases of canonical forms.

\Orn 

Since the above was in print I have discovered the following

\Cen{{\scshape General Theorem}

\emph{for reducing a function of two letters of any odd degree to its canonical form.}}

Let the degree of the function be $(2n-1)$; then its canonical form is
\[
 u_1^{2n-1}+u_2^{2n-1}+\cdots+u_n^{2n-1},
\]
with $(n-2)$ linear relations between $u_1,u_2,\ldots u_n$.

To find $u_1,u_2,\ldots u_n$, proceed as follows. Let the given function of the $(2n-1)$th degree be supposed to be
\[
 a_1x^{2n-1}+(2n-1)a_2x^{2n-2}y+(2n-1)\frac{2n-2}{2}a_3x^{2n-3}y^2+\cdots+a_{2n}y^{2n-1}.
\]
Form the determinant
\[
\left|
\begin{array}{ccccc}
a_1x+a_2y&a_2x+a_3y&a_3x+a_4y&\cdots&a_nx+a_{n+1}y\\
a_2x+a_3y&a_3x+a_4y&\multicolumn{2}{c}{\dotfill}&a_{n+1}x+a_{n+2}y\\
\multicolumn{5}{c}{\dotfill}\\
\multicolumn{5}{c}{\dotfill}\\
a_nx+a_{n+1}y&a_{n+1}x+a_{n+2}y&\multicolumn{2}{c}{\dotfill}&a_{2n-1}x+a_{2n}y
\end{array}
\right|.
\]
This determinant is a function of $x$ and $y$ of the $n$th degree, and by resolving an equation of the $n$th degree, may be decomposed into $n$ factors, say
\[
 (l_1x+m_1y)(l_2x+m_2y)\cdots(l_nx+m_ny);
\]
\NFolio{S}{209}we shall then have
\[
\begin{aligned}
u_1&=p_1(l_1x+m_1y),\\
u_2&=p_2(l_2x+m_2y),\\
&\ \vdots\\
u_n&=p_n(l_nx+m_ny),
\end{aligned}
\]
where the $l$'s and $m$'s are known, and the $(2n-1)$th powers of the $p$'s may be found linearly, by means of the identical equation $\Sigma u^{2n-1}=F(x,y)$. Thus for example a function of the seventh degree of two letters may be reduced to its canonical form
\[
 (lx+my)^7+(l'x+m'y)^7+(l''x+m''y)^7+(l'''x+m'''y)^7,
\]
by the resolution of a biquadratic equation. My demonstration of this extraordinary and unexpected consequence rests upon the following lemma\footnote{See Note (B) of Appendix.}, itself a very beautiful and striking theorem (no doubt capable of much generalisation) in the theory of determinants. Form the rectangular matrix consisting of $n$ rows and $(n+1)$ columns
\[
\begin{array}{ccccc}
T_1&T_2&T_3&\cdots&T_{n+1}\\
T_2&T_3&T_4&\cdots&T_{n+2}\\
T_3&T_4&T_5&\cdots&T_{n+3}\\
\cdots&\cdots&\cdots&\cdots&\cdots\\
T_n&T_{n+1}&T_{n+2}&\cdots&T_{2n}
\end{array},
\]
where
\[
 T_i=a_1^{\,r-i}b_1^{\,s+i}+a_2^{\,r-i}b_2^{\,s+i}+\cdots+a_{n-1}^{\,r-i}b_{n-1}^{\,s+i}.
\]
Then all the $n+1$ determinants that can be formed by rejecting any \emph{one} column at pleasure out of this matrix are identically zero.

In order the better to realise the proof, suppose
\[
 n=4,\quad \hbox{so that}\quad 2n-1=7.
\]
Let
\[
\begin{aligned}
F(x,y)={}&a_1x^7+7a_2x^6y+21a_3x^5y^2+35a_4x^4y^3+35a_5x^3y^4\\
&+21a_6x^2y^5+7a_7xy^6+a_8y^7.
\end{aligned}
\]
Suppose
\[
 t^7+u^7+v^7+w^7=F(x,y)=G(u,v),
\]
\[
 at+bu=v,\qquad a't+b'u=w.
\]
Then, if $M$ is the modulus of transition from $x,y$ to $u,v$ the hyperdeterminant,
\NFolio{S}{210}or, to adopt my new expression, the permutant $P_4$ (meaning thereby)
\[
\left|
\begin{array}{cccc}
a_1x+a_2y&a_2x+a_3y&a_3x+a_4y&a_4x+a_5y\\
a_2x+a_3y&a_3x+a_4y&a_4x+a_5y&a_5x+a_6y\\
a_3x+a_4y&a_4x+a_5y&a_5x+a_6y&a_6x+a_7y\\
a_4x+a_5y&a_5x+a_6y&a_6x+a_7y&a_7x+a_8y
\end{array}\right|,
\]
which is a constant adjunctive in respect to $\xi$ and $\eta$ of $\left(\xi\frac{d}{dx}+\eta\frac{d}{dy}\right)^6F$, will, according to the principles laid down in the preceding ``Sketch,'' be the product of a power of $M$ multiplied by the corresponding adjunctive constant of $\left(\xi\frac{d}{du}+\eta\frac{d}{dv}\right)^6G(u,v)$, and is therefore a multiple of the determinant
\[
\left|
\begin{array}{cccc}
(1+A_1)t+A_2u&A_2t+A_3u&A_3t+A_4u&A_4t+A_5u\\
A_2t+A_3u&A_3t+A_4u&A_4t+A_5u&A_5t+A_6u\\
A_3t+A_4u&A_4t+A_5u&A_5t+A_6u&A_6t+A_7u\\
A_4t+A_5u&A_5t+A_6u&A_6t+A_7u&A_7t+(1+A_8)u
\end{array}\right|,
\]
where
\[
 A_1=a^7+a'^7,\quad
 A_2=a^6b+a'^6b',\quad
 A_3=a^5b^2+a'^5b'^2\ldots
 A_8=b^7+b'^7.
\]
In this determinant the coefficient of $u^4$ is
\[
\left|
\begin{array}{cccc}
A_2&A_3&A_4&A_5\\
A_3&A_4&A_5&A_6\\
A_4&A_5&A_6&A_7\\
A_5&A_6&A_7&1+A_8
\end{array}\right|
\]
which is numerically equal to
\[
\begin{aligned}
& A_5\left|\begin{array}{ccc}A_3&A_4&A_5\\A_4&A_5&A_6\\A_5&A_6&A_7\end{array}\right|
-A_6\left|\begin{array}{ccc}A_2&A_4&A_5\\A_3&A_5&A_6\\A_4&A_6&A_7\end{array}\right|\\
&\quad
+A_7\left|\begin{array}{ccc}A_2&A_3&A_5\\A_3&A_4&A_6\\A_4&A_5&A_7\end{array}\right|
-(1+A_8)\left|\begin{array}{ccc}A_2&A_3&A_4\\A_3&A_4&A_5\\A_4&A_5&A_6\end{array}\right|=0,
\end{aligned}
\]
because the second factors of the products are all zero by the lemma. Hence the permutant $P_4$ vanishes when $t=0$, and consequently it contains $t$ as a factor, and in like manner it may be proved to contain $u,v,w$.

Hence $t,u,v,w$ are the algebraical factors of $P_4$, and precisely the same proof applies to show in the case of a function in $x$ and $y$, say $F_{2n-1}$, of any
\NFolio{S}{211}odd degree $(2n-1)$ whatever, that the corresponding permutant $P_n$ will contain the factors $u_1,u_2\ldots u_n$ linear functions of $x,y$, such that
\[
 u_1^{2n-1}+u_2^{2n-1}+\cdots+u_n^{2n-1}=F_{2n-1}
\]
as was to be shown.

Whenever $P_n$ has equal roots, this will denote either (which is the more general case) that the usual canonical form fails and gives place to a singular form, (owing to some of the coefficients of transformation becoming infinite), or, which is the more special supposition, that the canonical form becomes catalectic by one or more of the linear roots\footnote{$u_1,u_2\ldots u_n$ may be termed the linear roots of the form $F_{2n-1}$.} disappearing. Thus in the cubic function, if $P_2$ has equal roots, and consequently its determinant (which is coincident with that of the function itself) vanish, then the canonical form in general fails; so that, for example, $ax^3+bx^2y$ cannot in general be exhibited as the sum of two cubes: if, however, certain further relations obtain between the coefficients of $F$, the canonical form reappears catalectically, the function becoming in fact representable as a single cube. So, again, for the quintic function (referring back to the notation above [page 205]), if $P_3$ have equal roots, that is if $C=0$, the canonical form fails, unless at the same time $B-A^2=0$, in which case the function becomes the sum of two fifth powers; but if furthermore $A=0$, then this catalectic form again gives place to a singular form, which, on the satisfaction of a further condition between the coefficients, again in its turn gives way before a (bicatalectic, that is) doubly catalectic form, namely, a single fifth power.

It is remarkable, that the form to which Mr Jerrard's method reduces the function of the fifth degree, expressed homogeneously as $ax^5+bxy^4+cy^5$, is a singular form, being incapable of being exhibited as the sum of three cubes\Sic{60}; such, however, is not the case with the form $ax^5+bx^3y^2+cy^5$. It may further be remarked, that although the singly catalectic form of the quintic function is expressible by two conditions only, namely, $C=0$, $B-A^2=0$, it will be indicated by $P_3$ (which being a cubic function of $x$ and $y$ contains four terms) completely disappearing, so that apparently four conditions would appear to be required or implied. But of course these must be capable of being shown to be non-independent, and to be merely tantamount to the two independent ones, $C=0$, $B-A^2=0$. The theory of the catalectic forms of functions of the higher degrees of two variables presents many strong points of resemblance and of contrast to that of the catalectic forms of quadratic functions of several variables.

One important and immediate corollary from the General Theorem is, that the constants which enter into the linear functions appurtenant to the canonical form of any function of an odd degree form a single and unique system; or, in other words, the canonical forms for such functions are void of
\NFolio{S}{212}multiplicity, a result contrary to what might have been anticipated, and to what we know is the case for the canonical forms of functions of an even degree.

It may further be shown that if we have the $(n-2)$ equations
\[
\begin{array}{c}
a_1u_1+a_2u_2+\cdots+a_nu_n=0,\\
b_1u_1+b_2u_2+\cdots+b_nu_n=0,\\
\dotfill\\
l_1u_1+l_2u_2+\cdots+l_nu_n=0,
\end{array}
\]
and call $M$ the modulus of transformation in respect to $u_1,u_2$, and if we make
\[
 P_n=Ku_1u_2\cdots u_n,
\]
then
\[
\left|
\begin{array}{c}
a_3,\ a_4\cdots a_n\\
b_3,\ b_4\cdots b_n\\
\dotfill\\
l_3,\ l_4\cdots l_n
\end{array}
\right.^{\frac12 n(n-1)}\Sic{61}K
\]
is equal to the product of the $\frac12 n(n-1)$ factors of the form
\[
\left|
\begin{array}{cccc}
a_{\theta_1}&a_{\theta_2}&\cdots&a_{\theta_{n-2}}\\
b_{\theta_1}&b_{\theta_2}&\cdots&b_{\theta_{n-2}}\\
\cdots&\cdots&\cdots&\cdots\\
l_{\theta_1}&l_{\theta_2}&\cdots&l_{\theta_{n-2}}
\end{array}
\right|,
\]
$\theta_1,\theta_2\ldots\theta_{n-2}$ being any $(n-2)$ numbers out of the $n$ numbers $1,2,3\ldots n$.

It may hence be shown that
\[
 u_1u_2\cdots u_n=
 \frac{P_n}{\left(\frac1m\,\Box_{x,y}P_n\right)^{1/(2n-1)}}\footnote{$\Box_{x,y}$ means the determinant in respect to $x$ and $y$.},
\]
$m$ being a number which is a function of $n$, and which may be shown to be equal to $\Box_{x,y}(x^{n-1}y+xy^{n-1})\div$ product of the squared differences of the roots of $l^{\,n-2}=1$, that is
\[
 m=\left\{\frac{(n-1)^2-1}{-(n-2)}\right\}^{n-2}=(-n)^{n-2},
\]
and thus
\[
 u_1u_2\cdots u_n=
 \frac{P_n}{\sqrt[2n-1]{\left\{(-n)^{-(n-2)}.\Box_{x,y}P_n\right\}}}.
\]

\NFolio{S}{213}As an example of the mode of finding $u_1,u_2\ldots u_n$, let
\[
 F=3x^5+20x^3y^2+10xy^4,
\]
then
\[
 P_3=
 \left|
 \begin{array}{ccc}
 3x&2y&2x\\
 2y&2x&2y\\
 2x&2y&2x
 \end{array}\right|
 =4x^3-4y^2x.
\]
Hence
\[
 u=fx,\qquad v=g(x+y),\qquad w=h(x-y).
\]

To find $f,g,h$, we have $u^5+v^5+w^5=F$, hence
\[
 f^5+g^5+h^5=3;\qquad g^5+h^5=2;\qquad g^5-h^5=1;
\]
whence we have
\[
 F=x^5+(x+y)^5+(x-y)^5.
\]

Again, we find
\[
 \Box(4x^3-4y^2x)=-4^4\times12,
\]
\[
 \left(\frac{1}{(-3)}\Box P_3\right)^{1/5}=4,
\]
and accordingly
\[
 x(x+y)(x-y)=
 \frac{P_3}{\{(-3)^{-1}\cdot\Box P_3\}^{1/5}},
\]
according to the general formula above given.

As a second example let
\[
 F=3x^7+42x^5y^2+70x^3y^4+14xy^6+y^7;
\]
then
\[
P_4=
\left|
\begin{array}{cccc}
3x&2y&2x&2y\\
2y&2x&2y&2x\\
2x&2y&2x&2y\\
2y&2x&2y&2x+y
\end{array}\right|
=4(x^3y-xy^3)=4xy(x-y)(x+y),
\]
and accordingly we shall find
\[
 x^7+y^7+(x-y)^7+(x+y)^7=F.
\]
Moreover
\[
 \Box(4x^3y-4xy^3)=4^9,
\]
and
\[
 4^{4-2}=4^2.
\]

Thus
\[
 \frac{P_4}{tuvw}=\sqrt[7]{\frac{\Box P_4}{4^{4-2}}},
\]
agreeable to the general formula.

\NFolio{S}{214}As a corollary to our general proposition, it may be remarked, that if $F_{2n-1}$ be a symmetrical function of $x,y$ of the $(2n-1)$th degree, $P_n(F_{2n-1})$ will be also a symmetrical function of $x$ and $y$, and may therefore be resolved into its factors by solving a \emph{recurring} equation of the $n$th degree, which may, by well-known methods, be made to depend on the solution of an equation of the $\frac12 n$th or $\frac12(n-1)$th degree, according as $n$ is even or odd.

Hence the reduction of a function of two letters of the degree $4m\pm1$ to its canonical form as the sum of powers may be made to depend on the solution of an equation of the $m$th degree; so that, for example, a symmetrical function of $x,y$, as high as the fifteenth or seventeenth degree, may be reduced by means of a biquadratic equation only.

In a short time I hope to present to the public a complete solution of the canonical forms of functions of two letters of even degrees, and possibly to exhibit some important applications of the principles of the method to the theory of numbers.

\Orn 

\Cen{{\scshape Appendix.}

\smallskip
{\scshape Note (A).}}

The permutants (meaning, in Mr Cayley's language, the hyperdeterminants) of $F_{2n+1}(x,y)$ of the fourth dimension in respect to the coefficients of $F$, may be all obtained by taking the quadratic permutant in respect to $x$ and $y$ of the quadratic permutant in respect of $\xi$ and $\eta$ of
\[
 \left(\xi\frac{d}{dx}+\eta\frac{d}{dy}\right)^{2l}F_{2n+1}(x,y),
\]
$l$ having any integer value from $1$ to $n$.

In extension of a theorem in the foregoing Supplement, which applies only to the case of $l=n$, I am able to state the following more general theorem, in which the same notation is preserved as above [page 207]. The quadratic permutant in respect to $\xi$ and $\eta$ of
\[
 \frac{1}{(2n+1)2n\cdots(2n-2l+2)}
 \left(\xi\frac{d}{dx}+\eta\frac{d}{dy}\right)^{2l}F_{2n+1}(x,y),
\]
is equal to
\[
 \frac{M^{2l}}{(1,2)^{2l}}\sum\{(\theta_r,\theta_s)^{2l}(u_r.u_s)^{2n+1-2l}\}.
\]

If now we proceed to form the quadratic permutant of the above sum in respect to $x$ and $y$, we know \emph{\`a priori}, by reason of Mr Cayley's invaluable researches, that we shall not get radically distinct results for all values, but only for certain periodically changing values of $l$.

\NFolio{S}{215}I have not yet had leisure to seek for an explicit demonstration of this remarkable law, founded upon the above given canonical representation.

\Cen{{\scshape Note (B).}}

The lemma, upon which the general method for reducing odd degreed functions to their canonical form is founded, may be stated rather more simply and more generally as follows:---

The determinant
\[
 \left|
 \begin{array}{cccc}
 T_{r_1}&T_{r_2}&\cdots&T_{r_n}\\
 T_{r_1+l_1}&T_{r_2+l_1}&\cdots&T_{r_n+l_1}\\
 T_{r_1+l_2}&T_{r_2+l_2}&\cdots&T_{r_n+l_2}\\
 \cdots&\cdots&\cdots&\cdots\\
 T_{r_1+l_{n-1}}&T_{r_2+l_{n-1}}&\cdots&T_{r_n+l_{n-1}}
 \end{array}
 \right|,
\]
where $T_\theta$ denotes $A_1a_1^\theta+A_2a_2^\theta+\cdots+A_ma_m^\theta$ \emph{provided that $m$ is less than $n$}, is identically zero. In the theorem, as thus stated, there is no substantial loss of generality arising from the omission of the $b$'s.

Thus stated the theorem and its extensions evidently repose upon the same or the like basis as the theory of partial fractions.

\Cen{{\scshape Note (C),} \emph{referring to the original ``Sketch.''}}

The Boolo-Hessian scale of determinants furnishes a very pretty general theorem of geometrical reciprocity in connexion with the doctrine of successive polars. Let $F(x,y,z)$, a cubic homogeneous function of $x,y,z$ equated to zero, express in general a curve of the third degree; then
\[
 \left(a\frac{d}{dx}+b\frac{d}{dy}+c\frac{d}{dz}\right)F
\]
will express its first polar in respect to the point $a,b,c$, that is, the conic which passes through the six points in which the tangents drawn from $a,b,c$ to touch the given curve meet the same.

Again, if we take $l,m,n$ the coordinates of any new point,
\[
 \left(l\frac{d}{dx}+m\frac{d}{dy}+n\frac{d}{dz}\right)
 \left(a\frac{d}{dx}+b\frac{d}{dy}+c\frac{d}{dz}\right)F
\]
will express the polar, that is the chord of contact of the above conic, in respect to the last named point. If now we eliminate $l,m,n$ between the three equations
\[
\begin{aligned}
&\left(l\frac{d}{dx}+m\frac{d}{dy}+n\frac{d}{dz}\right)
 \left(a\frac{d}{dx}+b\frac{d}{dy}+c\frac{d}{dz}\right)F=0,\\
&\left(l\frac{d}{dx}+m\frac{d}{dy}+n\frac{d}{dz}\right)
 \left(a'\frac{d}{dx}+b'\frac{d}{dy}+c'\frac{d}{dz}\right)F=0,\\
&\left(l\frac{d}{dx}+m\frac{d}{dy}+n\frac{d}{dz}\right)
 \left(a''\frac{d}{dx}+b''\frac{d}{dy}+c''\frac{d}{dz}\right)F=0,
\end{aligned}
\]
\NFolio{S}{216}it is easily seen that the resultant of the elimination is the square of the determinant
\[
 \left|
 \begin{array}{ccc}
 a&b&c\\
 a'&b'&c'\\
 a''&b''&c''
 \end{array}
 \right|,
\]
multiplied by the Hessian of the given function. And, moreover, that if we eliminate $x,y,z$ we shall obtain precisely the same result with the letters $l,m,n$ substituted for $x,y,z$. Hence it follows, that if we take the doubly infinite system of first polars to a given curve of the third degree, in respect to all the points lying in its plane, and then from any point in the \emph{Hessian} to the given curve, draw pairs of tangents to each conic of the system so generated, then all the chords of contact will meet in one and the same point, which will itself be also a point situated upon the Hessian and conjugate to the former.

So, in general, for a function of any degree of any number of letters, viewed with relation to the doctrine of successive polars, the determinants of the Boolo-Hessian scale take one another up in pairs; namely the first takes up the last but one, the second the last but two, and so on; and consequently, if the degree of the function be odd, that function which (making abstraction of the constant determinant at the end) lies in the middle of the scale pairs with itself, and, in a sense analogous to that above exhibited for a function of the third degree, may be said to be always its own reciprocal.

P.S. I have just discovered the method of reducing functions of two letters of \emph{even degrees} to their canonical form, which will shortly be published in a second Supplement.

At present I offer the annexed theorem (which strikingly contrasts with the law of uniqueness demonstrated of functions of an odd degree) as a foretaste of the enchanting developments with which I hope shortly to present my readers:---

\emph{If a given homogeneous function of $x$ and $y$ of the degree $2n$ be supposed to be thrown under its canonical form,}
\[
 u_1^{2n}+u_2^{2n}+\cdots+u_n^{2n}+K(u_1u_2\cdots u_n)^2,
\]
\emph{then will $K^n$ have $n^2-1$ in general distinct values, to each of which will correspond a single distinct system of the linear functions of $x$ and $y$,}
\[
 1^{1/n}u_1,\qquad 1^{1/n}u_2,\qquad \ldots\qquad 1^{1/n}u_n.
\]

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{35}{1851}{Explanation of the Coincidence of a Theorem Given by Mr Sylvester in the December Number of this Journal, with One Stated by Professor Donkin in the June Number of the Same}
\PaperTitle{\NFolio{S}{217}Explanation of the Coincidence of a Theorem Given by Mr Sylvester in the December Number of this Journal, with One Stated by Professor Donkin in the June Number of the Same}\SourceLine{Philosophical Magazine, (Fourth Series) I. (1851), pp.~44--46}

I \textsc{wish} to state, without loss of time, that in the theorem given by me for the composition of two successive rotations about different axes, I have been anticipated by Prof. Donkin in the June Number of your \emph{Journal}.

To my shame I must confess, that, although an occasional contributor to, I am not invariably a constant reader of your valuable miscellany, otherwise I should not have introduced the theorem in question without due acknowledgment of Professor Donkin's claims to whatever merit may attach to the priority of publication. The fact is, that I made out the theorem for myself nine years ago, and had some communication on the subject with Professor De Morgan, who was then writing the seventeenth chapter of his \emph{Differential Calculus}. A recent conversation with this gentleman has brought back to my mind a vivid recollection of the course of that communication. I brought under Professor De Morgan's notice the analytical memoir of Sr Gabrio Pola on the subject in the Memoirs of the Italian Society of Modena, and satisfied myself of the existence of the single axis of displacement by compounding the two rotations in the manner given in my paper, which, for the case of two axes fixed in space, is the same as Professor Donkin's, and for two axes fixed in the rotating body is materially, although not formally the same.

It then occurred to me that a more simple demonstration ought to be deducible from the possibility of always \emph{finding} the point on a sphere, by revolution about which, as a pole, one equal arc could actually be shown to be transportable into the place of another. But in proceeding to work out this idea I fell into a remarkable blunder, in which I have since been followed by more than one able friend to whom I have proposed the question. The
\NFolio{S}{218}blunder was of this kind:---Two arcs have to be drawn, bisecting at right angles the arcs joining the extremities of two equal arcs; the point of intersection of the two bisecting arcs \emph{must} in all cases fall outside the quadrilateral formed by the equal and joining arcs. I supposed it to fall inside. There appears to be a fatal tendency to do so in all who take the subject in hand. In consequence of this error, the cause of which I did not at the moment perceive, I was driven to deny and admit in one breath the same proposition. Mr De Morgan sent me the correct proof after this method (the same as that given by him at page 489 of his \emph{Calculus}), I am inclined to think after I had myself detected my error; but of this I cannot feel certain.

This is the method alluded to by me in the words ``it is right to bear in mind, \&c.,'' at the time of writing which all recollection of the same thing having been published by Mr De Morgan had vanished from my memory.

The proof of the triangle of rotations is so simple, that, as Professor Donkin states (in a letter which he has done me the favour of addressing me on the subject) was the case with himself, I thought it incredible that it should not have appeared in some elementary work, and I was therefore at no pains to publish it as my own; nor should I have written at all on the subject, had it not been for the surprise occasioned to my mind by falling in with Professor Stokes's article in the \emph{Cambridge and Dublin Mathematical Journal}, to demonstrate the existence of an instantaneous axis, which proceeds in apparent unconsciousness of the so simply demonstrable law, that any number of rotations of any kind (and therefore those that take place in an instant of time) are representable by a single rotation about a single axis. I shall feel obliged by the early insertion of this explanation, more in justice to myself than to Professor Donkin, whose high and worthily earned reputation, not to speak of the disinterested love of truth for its own sake, apart from personal considerations, which animates the labours of the genuine votary of science, must make him indifferent to whatever credit might be supposed to result from the first authorship or publication of the very simple (however important) theorem in question.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{36}{1851}{An Enumeration of the Contacts of Lines and Surfaces of the Second Order}
\PaperTitle{\NFolio{S}{219}An Enumeration of the Contacts of Lines and Surfaces of the Second Order}\SourceLine{Philosophical Magazine, I. (1851), pp.~119--140}

\textsc{It} is well known that in general any two homogeneous quadratic functions of the same system of variables may be simultaneously transformed, so as to be expressed each of them as pure quadratic functions of a new system of variables equal in number and linearly connected with the original ones; a pure quadratic function meaning one in which only the squares of the variables are retained.

Every homogeneous quadratic function may be treated as the characteristic\footnote{According to the definition stated by me in a previous paper, the characteristic of a locus is the function which, equated to zero, constitutes the equation thereto.} of a locus of the second degree: if the function be of two letters, the locus is a binary system of points in a line wherein the distances of two fixed points from either point of the given system or given multiples of such distances correspond to the variables; if of three letters, the locus is a conic, the distances or given multiples of the distances of every point in which from three given lines in the plane of the conic are represented by the variables; if of four letters, the locus is a surface of the second order, the coordinates being the distances or multiples of the distances of any point therein from four planes drawn in the space in which the surface is contained, and so on for loci of four and higher dimensions.

I propose, however, in the present paper to restrict myself to the theory of the contacts of loci not transcending the limits of vulgar space, by which I mean the space cognizable through the senses\footnote{If the impressions of outward objects came only through the sight, and there were no sense of touch or resistance, would not space of three dimensions have been physically inconceivable? The geometry of three dimensions in ordinary parlance would then have been called transcendental. But in very truth the distinction is vain and futile. Geometry, to be properly understood, must be studied under a universal point of view; every (even the most elementary) proposition must be regarded as a fact, and but as a single specimen of an infinite series of homologous facts.

In this way only (discarding as but the transient outward form of a limited portion of an infinite system of ideas, all notion of extension as essential to the conception of geometry, however useful as a suggestive element) we may hope to see accomplished an organic and vital development of the science.}, and shall accordingly be
\NFolio{S}{220}almost exclusively concerned in determining the singular cases of conjugate systems of quadratic forms of two, three, and four letters respectively.

In order that the reduction of any such system, say $U$ and $V$, to a pure quadratic form may be possible (as it generally is), it is necessary that none of the roots of the complete determinant of $U+\lambda V$ shall be equal; if any relation of equality exist between these roots, the \emph{general} reduction is \emph{generally} no longer possible; under peculiar conditions, however, as will hereafter appear, in spite of the equality of certain of the roots, the irreducibility in its turn will cease, and the ordinary reduction be capable of being effected. It is easily seen, that to every relation of equality between the roots of the determinant of $U+\lambda V$ must correspond a particular species of contact between the loci which $U$ and $V$ characterize. But we should make a great mistake were we to suppose that every such relation of equality corresponded with but one species of contact; for instance, the characteristics of $U$ and $V$ of two conics are functions of three letters, and $\Box(U+\lambda V)$ will be a cubic function of $\lambda$. Such a function may have two roots, or all its roots equal: this would seem to give but two species of contact, whereas we well know that there are no less than four species of contact possible between two conics. Accordingly we shall find, that, in order to determine the distinctive characters of each species of contact, we must look beyond the complete determinant, and examine into the relations (in themselves and to one another) of the several systems of minor determinants that can be formed from $U+\lambda V$.

By pursuing this method, we may assign \emph{à priori} all the possible species of contact between any two loci of the second degree. How important this method is will be apparent from the fact, that not only have the distinctive characters of the various contacts possible between surfaces of the second order never been determined, but their number and the nature of certain of them have remained until this hour unknown and unsuspected.

The method which we shall pursue is an exhaustive one, and will conduct us by a natural order to a systematic arrangement of all the different modes and gradations of such contacts.

In a paper in this \emph{Magazine} for November 1850, I explained the decline of minor determinants, and stated a law, called the homaloidal law, concerning them.

If $U$ and $V$ be characteristics of the two loci whose contacts are to be considered, $U+\lambda V$ will be the function, the properties of whose complete determinant, and of the minor systems of determinants belonging to it, will serve to specify the nature of the contact.

It will be remembered, that, whatever be the number of variable letters in any quadratic function $U$, three of its first minor determinants being zero,
\NFolio{S}{221}makes all the first minors zero; six of its second minors being zero, makes all the second minors zero; and so on for the third, fourth, \&c. minor systems according to the progression of the triangular numbers.

It is well known that whatever linear transformations be applied to a quadratic function $W$, the complete determinant thereof will remain unaltered, except by a multiplier depending upon the coefficients introduced into the equations of transformation; consequently the roots of $\lambda$ in the equation obtained by making the determinant of $U+\lambda V$ zero remain unaffected by such transformation; and any relation or relations of equality among the roots of the equation $\Box(U+\lambda V)=0$ is an immutable property of the system $U,V$, which is unaffected by linear transformations. Another and more general kind of immutable property (comprehending the above as a particular case), to which I shall have occasion to refer, is the following.

Suppose all the minors of any order of $U+\lambda V$ have a factor $\lambda+\eps$ in common; this factor will continue common to the same system of minors when $U$ and $V$ are simultaneously transformed. This is a very important proposition, and easily demonstrated; for if $\lambda+\eps$ be a common factor to all the $r$th minors of $U+\lambda V$, $(U-\eps V)$ will have its $r$th minors zero, and therefore, as explained by me in the paper above referred to, $U-\eps V$ will be degraded $r$ orders below $U$ or $V$. This is clearly a property independent of linear transformation, consequently $\lambda+\eps$ will remain a factor of the transformed $r$th minors.

In like manner it is demonstrable that any number of \emph{distinct} factors $\lambda+\eps_1$, $\lambda+\eps_2\ldots$ common to the $r$th minors of one form of $U+\lambda V$, will remain common factors of any other linearly derived form of the same. It is consequently necessary that each $r$th minor of one form of any quadratic function $W$ shall be a syzygetic\footnote{If $A=pL+qM+rN+\&c.$, where $p,q,r\ldots$ do not any of them become infinite when $L,M,N\ldots$ or any of them become zero, $A$ may be termed a syzygetic function of $L,M,N\ldots$.

In the theorem above alluded to, it will be shown (as might be expected) that the syzygy in the case concerned is of the simplest kind, that is, that each $r$th minor of a quadratic function of any number of letters is a homogeneous linear function of all the $r$th minors of the same quadratic function linearly transformed.} function of \emph{all} the $r$th minors of any other form of the same; and consequently a function of $\lambda$ of any degree, whether all its factors be or \emph{be not distinct}, which is common to the $r$th minors of one form of $U+\lambda V$, will remain so to the $r$th minors of any other form of the same.

The law exhibiting the connexion of each $r$th minor of one form of $W$ (any homogeneous quadratic function) with all the $r$th minors of any other form of $W$, will form the subject of a distinct communication.

Finally, to fully comprehend the annexed discussion, the following principle must be apprehended.

\NFolio{S}{222}If any factor $K^e$ enter into all the $r$th minors of $W$, and if $K^i$ be the highest power of $K$ common to all the $(r+1)$th minors, then $K^{2e-i}$ will be a common factor to all the $(r-1)$th minors.

Let $r$ be taken unity; it is easily proved\footnote{This will appear in my promised paper on Determinants and Quadratic Functions.} that the complete determinant of \emph{any} square matrix may be expressed by the difference between two products\footnote{When the matrix is symmetrical about one of its diagonals (as it is in the case which we are concerned with), one of these products becomes a square. I may take this occasion of hinting, that the theory of quadratic functions merges in a larger theory of binary functions, consisting of the sum of the multiples of binary products formed by combining each of one set of quantities, $x,y,z\ldots$ with each of the same number of quantities of another set, as $x',y',z'\ldots$. For instance,
\[
 axx'+bxy'+cxz'
 +a'yx'+b'yy'+c'yz'
 +a''zx'+b''zy'+c''zz'
\]
would be a binary function, and its determinant (no longer, as in a quadratic function, symmetrical about either diagonal) would correspond to the square matrix
\[
 \begin{array}{ccc}
 a&b&c\\
 a'&b'&c'\\
 a''&b''&c''
 \end{array}.
\]
Almost all the properties of quadratic apply, with slight modifications, to binary functions.}, each of two first minor determinants divided by a certain second minor determinant. The proposition is therefore demonstrated for this case, and thereby in fact implicitly for every case, inasmuch as the first minors of every $r$th minor are $(r+1)$th minors of the original matrix. Hence it follows, that if any system of $r$th minor determinants have a common factor $\varepsilon^i$, the complete determinant must contain \emph{at lowest} the factor $\varepsilon^{(r+1)i}$, and any system of $(r-s)$th minor determinants thereunto will contain \emph{at lowest} the factor $\varepsilon^{(s+1)i}$.

I now proceed to apply these principles to the determination of the relative forms of conjugate quadratic functions representing geometrical loci of the second order. I shall begin with two binary systems of points in a right line.

The general characteristics $U$ and $V$ of two such systems may be thrown under the form
\[
\left.\begin{aligned}
U&=x^2+y^2\\
V&=ax^2+by^2
\end{aligned}\right\}.
\]

When $\Box(V+\lambda U)=0$ has its two roots equal, these systems have a point in common. The above forms cease to be applicable, and convert into
\[
\left.\begin{aligned}
U&=xy\\
V&=ax^2+bxy
\end{aligned}\right\}
\]
where $x=0$ represents the common point.

\NFolio{S}{223}Let $U$ and $V$ now represent two conics. When there is no contact, we have as the types of their characteristics
\[
U=x^2+y^2+z^2,
\qquad
V=ax^2+by^2+cz^2.
\]
The three roots of $\Box(V+\lambda U)=0$ are
\[
\lambda=-a,
\qquad
\lambda=-b,
\qquad
\lambda=-c,
\]
showing that there are three distinct pairs of lines in which the intersections of $U$ and $V$ are contained, the equations to three pairs being respectively
\[
\begin{aligned}
(b-a)y^2+(c-a)z^2&=0,\\
(c-b)z^2+(a-b)x^2&=0,\\
(a-c)x^2+(b-c)y^2&=0;
\end{aligned}
\]
the four points of the intersection being defined by the equations corresponding to the proportions
\[
x:y:z::\sqrt{(b-c)}:\sqrt{(c-a)}:\sqrt{(a-b)}.
\]

Now let $\Box(U+\lambda V)$ have two equal roots; the characteristics assume the form
\[
\begin{aligned}
U&=x^2+y^2+xz,\\
V&=ax^2+by^2+cxz\footnotemark.
\end{aligned}
\]
\footnotetext{We may if we please make $a=b$; for it may be shown that the equations, in their present forms, contain an arbitrariness of 10 degrees; namely, 9 on account of $x,y,z$ being arbitrary linears of $\zeta,\eta,\theta$; 2 on account of the ratios $a:b:c$; together 11 reduced by one degree on account of $x,y,z$, changed into $lx,ly,lz$, leaving $U=0$, $V=0$ unaffected. Now the degrees of arbitrariness in two conics, subject to satisfy only one condition, is $2\times5-1$ or 9. Hence there is one degree of arbitrariness to spare. In fact, on making $a=b$, the axis $z$ becomes the line joining the two points of intersection distinct from the point of contact; $x$ remaining the tangent at the point of contact, and $y$, strange to say, still arbitrary, subject only to passing through the point of contact; if, however, $y$ be made to pass through the point of contact, and either one of the distinct intersections, this form,
\[
\begin{aligned}
U&=x^2+y^2+xz,\\
V&=ax^2+ay^2+cxz,
\end{aligned}
\]
becomes no longer tenable, but gives place to
\[
\begin{aligned}
U&=y^2+yx+xz,\\
V&=ay^2+ayx+cxz,
\end{aligned}
\]
where $x$ is the tangent at the point of contact, $z$ the line joining the two intersections with one another, and $x$, $x+y$ respectively the lines joining either of them with the point of contact; if the multiplier of $yx$ in $V$ in the above be made $b$ instead of $a$, $x$ remains the tangent as before, $y$ becomes any line through the point of contact, and $z$ any line through one of the distinct intersections. A systematic view of similar modulations of form and the study of the laws of arbitrariness connected with them, as applicable to the general subject-matter of this paper, must be deferred to a subsequent occasion.}
Two of the pairs of lines become identical, that is, two of the four points of intersection coincide.

\NFolio{S}{224}This may be termed ``Simple Contact.'' The tangent at the point of contact is $x=0$; this equation making $U$ and $V$ each become of only one order.

The intersections are
\[
\begin{array}{rcll}
x&=&0,\quad y=0, &(1)\\
x&=&0,\quad y=0, &(2)\\
\sqrt{(a-c)}x+\sqrt{(b-c)}y&=&0,\quad z=0, &(3)\\
\sqrt{(a-c)}x-\sqrt{(b-c)}y&=&0,\quad z=0. &(4)
\end{array}
\]
These are obtained by making $V-aU=0$, which gives $x=0$ or $z=0$.

$x=0$ gives $y^2=0$, that is, $y=0$ twice over, and $z=0$ gives
\[
(a-c)x^2+(b-c)y^2=0.
\]
The number of conditions to be satisfied in this case is one only.

Next let $\Box(U+\lambda V)$ have all its roots equal. This condition will be satisfied (still leaving $U$ and $V$ as general as they can remain consistent with these conditions) by making
\[
U=x^2+yz+yx,
\qquad
V=ax^2+ayz+byx.
\]

Here only one \emph{distinct} pair of lines can be drawn to contain the intersections, showing that three out of the four points come together.

This may be termed ``Proximal Contact.'' The number of affirmative conditions to be satisfied is two, and the contact is therefore entitled of the second degree.

The tangent at the point of contact is $y=0$, and the four intersections become
\[
\begin{array}{cc}
x=0,& y=0,\\
x=0,& y=0,\\
x=0,& y=0,\\
x=0,& z=0.
\end{array}
\]

These may be obtained from the equation $V-aU=0$, which gives $y=0$ or $z=0$; the former implying concurrently with itself $x^2=0$, and the latter $yz=0$.

Thus we obtain three systems,
\[
x=0,\quad y=0,
\]
and one
\[
x=0,\quad z=0,
\]
corresponding to three consecutive points and the single distinct one.

\NFolio{S}{225}The determinant of $U+\lambda V$ being only of the third degree in $\lambda$, we have exhausted the singularities of the system $U,V$ dependent on the form of the complete determinant of $U+\lambda V$.

Let now the first minors of $U+\lambda V$ have a factor in common; this will indicate that $U+\lambda V$ may be made to lose \emph{two} orders by rightly assigning $\lambda$, in other words, that the intersections of $U$ and $V$ are contained upon a pair of \emph{coincident} lines. Here it is remarkable that the original forms of $U$ and $V$ reappear, but with a special relation of equality between the coefficients: we shall have, in fact,
\[
U=x^2+y^2+z^2,
\qquad
V=ax^2+ay^2+bz^2.
\]
This gives the law for double, or, as I prefer to call it, diploidal contact\footnote{See my remarks\textsuperscript{\dag} on the conditions which express double contact in the \emph{Cambridge Journal}, Nov. 1850. If $n$ functions, being all zero, be the condition of a fact, but $r$ independent syzygetic equations admit of being formed between these functions, the number of affirmative conditions required is not $n$, but $(n-r)$; because the fact may be expressed by affirming $(n-r)$ equations and denying certain others. Thus if $P=0$, $Q=0$, $R=0$, $S=0$ express a fact, and
\[
PP'+QQ'+RR'+SS'=0,
\]
\[
PP''+QQ''+RR''+SS''=0,
\]
the fact is expressible by affirming $P=0$, $Q=0$, and denying $R'S''-R''S'=0$, for then $P=0$, $Q=0$ will imply $R=0$, $S=0$; or, in like manner, by affirming any other two out of the four necessary equations, and denying the other equations. Observe, however, that all the required equations \emph{may} coexist in the absence of such right of denial.}.
By virtue of the Homaloidal law, we know that if three first minors of $U+\lambda V$ be zero, all are zero; we have therefore to express that three quadratic functions of $\lambda$ have a root in common. This implies the existence of two \emph{affirmative} conditions; the contact of the two conics taken collectively may therefore be still entitled of the second degree, although the contact at each of the two points where it takes place is simple, or of the first degree.

These points are evidently defined by the equation
\[
\begin{gathered}
\{x+\sqrt{(-1)}\,y=0,\ z=0\},\\
\{x-\sqrt{(-1)}\,y=0,\ z=0\},
\end{gathered}
\]
and the ordinary algebraical solution of the equations $U=0$, $V=0$ would naturally lead to the four systems
\[
\begin{array}{cc}
x+\sqrt{(-1)}\,y=0,&z=0,\\
x+\sqrt{(-1)}\,y=0,&z=0,\\
x-\sqrt{(-1)}\,y=0,&z=0,\\
x-\sqrt{(-1)}\,y=0,&z=0;
\end{array}
\]
the two tangents at the point of contact are $x+\sqrt{(-1)}\,y=0$, $x-\sqrt{(-1)}\,y=0$, and the coincident pair of lines containing the intersections is $z^2=0$.

\NFolio{S}{226}It may at first view appear strange, that whilst no condition is required in order that $U$ and $V$ may be simultaneously metamorphosed into the forms of $x^2+y^2+z^2$, $ax^2+by^2+cz^2$, $a,b$ and $c$ being all unequal, for this metamorphosis to be possible when any two become equal, not one but two conditions must be satisfied. The reason of this is, that the coefficients of transformation, which, as well as $a,b,c$, are functions of the coefficients of the given quadratic functions, become infinite on constituting between the said coefficients such relations as are necessary for satisfying the equation $a=b$, or $a=c$, or $b=c$, except upon the assumption of some further particular relations between them over and above that implied in such equality.

In the ordinary case of diploidal contact, the first minors having a factor in common, this factor will enter twice into the complete determinant of $U+\lambda V$, but it \emph{may} enter three times: this will indicate, that not only do the four intersections lie on a coincident pair of lines, but furthermore, that there is but one pair of lines of any kind on which they lie.

In the ordinary case of diploidal contact, it will be observed that this latter condition does not obtain; the four intersections lie on a coincident pair of lines; but they lie also on a crossing pair, namely, in the two tangents at the points of contact. In this higher species of diploidal contact, it is clear that the two points of contact, which are ordinarily distinct, come together, and that all four intersections coincide.

This I call \emph{confluent} contact; the forms of $U$ and $V$ corresponding thereto will be
\[
U=x^2+y^2+xz,
\qquad
V=ay^2+axz;
\]
the common tangent at the point of contact being $x=0$, and the four coincident points $x^2=0$, $y^2=0$.

The number of affirmative conditions to be satisfied being three, the contact is to be entitled of the third degree.

Observe, that it is of no use to descend below the first minors in this case; because the second minors, being linear functions of $\lambda$, could not have a factor in common, unless $V:U$ becomes a numerical ratio, which would imply that the conics coincided\footnote{No-contact and complete coincidence may be conceived as the two extreme cases in the scale of relative conjugate forms.}.

Fortified by the successful application of our general principles to the preceding more familiar cases of contact, we are now in a condition to apply with greater confidence the same \emph{à priori} method to the exhaustion and characterization of all the varied species of contact possible between surfaces
\NFolio{S}{227}of the second order; a portion of the subject comparatively unexplored, and never before thought susceptible of reduction to a systematic arrangement.

When there is no contact, we may write
\[
U=x^2+y^2+z^2+t^2,
\qquad
V=ax^2+by^2+cz^2+dt^2,
\]
and the intersection of the surfaces will lie in each of the four cones,
\[
\begin{aligned}
(a-d)x^2+(b-d)y^2+(c-d)z^2&=0,\\
(a-b)x^2+(c-b)z^2+(d-b)t^2&=0,\\
(a-c)x^2+(b-c)y^2+(d-c)t^2&=0,\\
(b-a)y^2+(c-a)z^2+(d-a)t^2&=0.
\end{aligned}
\]

Whenever the surfaces are in contact, certain of these cones will coincide with certain others, so that their number will be always less than four. Also, as we shall find in such event, they may degenerate into pairs of intersecting or coincident planes.

Let us begin with considering the cases of contact for which the first minors (and consequently \emph{à fortiori} the minors inferior to the first) have no factor in common.

Here $\Box(V+\lambda U)$ is a biquadratic function.

If $\lambda$ have all its roots unequal, we have $U$ and $V$ as above given.

If two roots are equal, the characteristics assume the form
\[
\left.\begin{aligned}
U&=x^2+y^2+z^2+xt\\
V&=ax^2+by^2+cz^2+dxt
\end{aligned}\right\}.
\]
The touching plane is $x=0$; the point of contact is $x=0$, $y=0$, $z=0$; the curve of intersection is one of the fourth degree, with a double point at the point of contact.

There is but one condition to be satisfied, and the contact may be entitled ``simple'' and of the first degree.

Next let $\lambda$ have three equal values, the equations become
\[
U=x^2+yz+t^2+xy,
\qquad
V=x^2+yz+at^2+bxy.
\]
The tangent plane at the point of contact $y=0$, and the point itself $x=0$, $y=0$, $t=0$. The curve of intersection is a curve of the fourth order, with a cusp at the point of contact. The number of affirmative conditions to be satisfied is two; the contact is of the second degree, and may be termed ``proximal'' or cuspidal.

\NFolio{S}{228}Next let $\Box(U+\lambda V)$ have two pairs of equal roots, we shall find
\[
U=x^2+xy+zt,
\qquad
V=ayz+bxy+czt.
\]
The line $x=0$, $z=0$ will be common to both surfaces. The curve of intersection will therefore break up into a right line and a line of the third order.

The former will meet the latter in two points, which will be each of them points of contact. The contact is therefore diploidal; but as there is another species of diploidal contact to which we shall presently come, it will be expedient to characterize each of them by the nature of the intersections of the two surfaces; accordingly this may be termed unilinear-intersection contact, or more briefly, unilinear contact.

The number of affirmative conditions to be satisfied being two, it may be said to be collectively of the second degree, but (obviously?) the contact at each of the two points is of the nature of simple contact.

Lastly, let us suppose that all four roots of $U+\lambda V$ are equal; we shall find, as the most simple expressions of the most general forms of the two surfaces,
\[
U=x^2+xy+yz+zt,
\qquad
V=axy+bz^2+azt.
\]

In this case the two points of intersection of the curve of the third degree, and the right line on which the surfaces intersect, come together, so that the right line becomes a tangent to the curve. The number of conditions to be satisfied is three: there is but one point of contact which may be considered as the union of two which have coalesced, and the species may be defined as confluent-unilinear contact.

If we throw the equations to the conoids having an unilinear contact into the form
\[
x(x+y)+zt=0,
\qquad
xy+z(y+ct)=0,
\]
we obtain
\[
(x+y)(y+ct)-yt=0,
\]
which last equation is no longer satisfied by $x=0$, $z=0$, these systems of roots having been made to disappear by the process of elimination.

The curve of the third degree, in which the two given conoids intersect, may thus be defined as their common intersection with the new conical surface defined by the third of the above equations.

\NFolio{S}{229}More generally, it is apparent that the three conoids,
\[
\left.\begin{aligned}
xu-yt&=0\\
yv-zu&=0\\
zt-xv&=0
\end{aligned}\right\},
\]
in which $x,y,z,t,u,v$ may any of them be considered as a homogeneous linear function of four others, intersect in the same line of the third degree. \emph{Besides} which, the first and second intersect in the right line $y,u$; the second and third in $z,v$; the third and first in $x,t$; each of which lines it is evident is a chord of the common curve of intersection. For instance, $y=0$, $u=0$ may be satisfied concurrently with all the above three equations by satisfying the equation $zt-xv=0$, which, as two linear relations exist originally between the six letters, and two more have been thrown in, becomes a quadratic equation between any two of the letters.

The only case of exception to this reasoning is, when $y=0$, $u=0$ can be satisfied concurrently with $z=0$, $v=0$, and with $x=0$, $t=0$; but in this case the surfaces all become cones; and as there is no longer a curve of the third degree, ``Cadit qu\ae stio.'' Even here, however, the intersection of any two of the surfaces becomes a conic, and two coincident generating lines on the two cones; so that if we take one of these and the conic to represent a degenerate form of a line of the third degree, the remaining straight line passes through a double point of such degenerate form, and the case passes into that of confluent-unilinear contact.

The two double points in the intersection of the two conoids
\[
U=x(x+y)+zt=0,
\qquad
V=xy+z(y+ct)=0,
\]
by which I mean the points of intersection of the conic with the right line common to them, are found by making $x=0$, $z=0$, and substituting in the derived equation
\[
(x+y)(y+ct)-ty=0,
\]
which gives $y=0$, or $y+(c-1)t=0$; so that the two points required are
\[
x=0,
\quad y=0,
\quad z=0,
\]
\[
x=0,
\quad y=(1-c)t,
\quad z=0.
\]
It appears also that the entire intersection is contained in each of the two cones,
\[
U-V,\quad \text{that is,}\quad x^2+z\{(1-c)t-y\}
\]
and
\[
cU-V,\quad \text{that is,}\quad cx^2+y\{(c-1)x-z\},
\]
the respective vertices of which are at the points above determined.

\NFolio{S}{230}The equations for confluent-unilinear contact,
\[
x(x+y)+z(y+t)=0,
\]
\[
xy+z(cz+t)=0,
\]
give
\[
(x+y)(cz+t)-(y+t)y=0;
\]
which, on making $x=0$, $z=0$, is satisfied by $y^2=0$; showing that the \emph{confluence} takes place at the point
\[
x=0,
\quad y=0,
\quad z=0.
\]

The number of terms in the two equations for ordinary unilinear contact being six, and in those given for confluent unilinears seven, and the empirical rule in all other cases being that the terms tend to diminish and never increase in number as the degree of the contact (expressed by the number of conditions to be satisfied) rises, I am led to suspect that the conjugate system for the latter species of contact may admit of being reduced to some more simple form.

I must state here once for all, that all the \emph{distinct} systems of (at least consecutive) conjugate forms that have been, and will be given, are \emph{mutually} untransformable. This it is which distinguishes \emph{singular} from \emph{particular} forms.

A particular form is included in its primitive; but a singular form is one, which, while it responds to the same conditions as some other \emph{more general} form, is incapable of being expressed as a particular case of the latter, on account of the \emph{additional} condition or conditions which attach to it.

I pass now to the singularities which arise from the first minor determinants of $U+\lambda V$ having a factor in common, the second minors being supposed to be still without a common factor.

When this common factor is linear in respect to $\lambda$, let it be supposed to enter not more than twice (twice, we know, by the general principle enunciated at the commencement of this paper, it must enter) into the complete determinant.

Two of the cones containing the intersection of $U$ and $V$ then become coincident, and degenerate each into the same pair of crossing planes. This may be termed biplanar-contact. The characteristics of such contact are
\[
U=x^2+y^2+z^2+t^2,
\qquad
V=ax^2+ay^2+bz^2+ct^2;
\]
the points of contact are two in number, being at the intersection of the two plane conics into which the curve of intersection breaks up. The two planes
\NFolio{S}{231}in which these lie are given by the equation $(b-a)z^2+(c-a)t^2=0$; these intersect in the right line $z=0$, $t=0$, which meets both surfaces in the same two points,
\[
z=0,
\quad t=0,
\quad x+\sqrt{(-1)}\,y=0,
\]
\[
z=0,
\quad t=0,
\quad x-\sqrt{(-1)}\,y=0,
\]
the two common tangent planes at these points being
\[
x+\sqrt{(-1)}\,y=0,
\qquad
x-\sqrt{(-1)}\,y=0
\]
respectively.

This, then, is another species of double contact between two conoids, and, as far as I know, the only kind hitherto recognized as such. The number of conditions to be satisfied remains two, as in the former species.

Next suppose that the common factor of the first minor enters three times into the complete determinant instead of \emph{twice} only, as in the last case.

The corresponding characteristics will be found to be
\[
U=x^2+zt+y^2+z^2,
\qquad
V=ax^2+azt+by^2+cz^2.
\]

The intersection of $U,V$ still lies in two planes,
\[
(b-a)y^2+(c-a)z^2=0;
\]
but the intersection of these two planes,
\[
y=0,
\quad z=0,
\]
meets the surfaces in the two coincident points,
\[
y=0,
\quad z=0,
\quad x^2=0.
\]

This, therefore, I call confluent-biplanar contact; the two conics constituting the complete intersection, instead of cutting, touch and at their point of contact the two conoids have a contact of a superior order. The conditions to be satisfied for this case are three in number.

Next suppose that the common factor of the first minors enters only twice into the complete determinant, but that the remaining two factors become equal.

Here the analytical characters of unilinear and biplanar contact are blended; in fact, the intersection consists of a conic and a pair of right lines meeting one another and the conic. The characteristics are
\[
U=x^2+y^2+z^2+zt,
\qquad
V=ax^2+ay^2+bz^2+czt.
\]

\NFolio{S}{232}The intersection is contained in the two planes
\[
z=0,
\qquad
(b-a)z+(c-a)t=0,
\]
and consists of the two lines $z=0$, $x^2+y^2=0$, lying in the common tangent plane $z=0$, and the conic
\[
\left.\begin{aligned}
(b-a)z+(c-a)t&=0\\
(a-c)x^2+(a-c)y^2+(b-c)z^2&=0
\end{aligned}\right\}.
\]

There are \emph{three} points of contact, namely, the point $x=0$, $y=0$, $z=0$, where the two right lines cut, and $x^2+y^2=0$, $t=0$, $z=0$, where these lines meet the conic. This, then, is a case of triple contact. I distinguish it by the name of bilinear-contact. The number of conditions is still three.

Now all else remaining as before, let the two pairs of equal roots in the complete determinant become identical, or, in other words, let the common factor of the first minors be contained four times in the complete determinant. The characteristics become
\[
U=xz+xt+y^2+z^2,
\qquad
V=axz+bxt+by^2+bz^2.
\]
The intersection becomes the two right lines
\[
x=0,
\quad y^2+z^2=0,
\]
and the conic
\[
z=0,
\quad x^2+y^2=0.
\]
All these meet in the same point,
\[
x=0,
\quad y=0,
\quad z=0;
\]
so that instead of contact in three points, the contact takes place about one only, in which the \emph{three} may be conceived as merging. This I call confluent-bilinear contact. It requires the satisfaction of four conditions.

Next let us suppose that the two distinct factors are common to each of the first minors. This will imply the existence of four affirmative conditions.

The complete determinant will of necessity contain each of these factors twice, so that no additional singularity can enter through this determinant. The characteristics assume the form
\[
U=x^2+y^2+z^2+t^2,
\qquad
V=ax^2+ay^2+bz^2+bt^2.
\]
The two surfaces will meet in four straight lines, forming a wry quadrilateral, whose equations are
\[
x\pm\sqrt{(-1)}\,y=0,
\qquad
z\pm\sqrt{(-1)}\,t=0.
\]
\NFolio{S}{233}These intersect each other in the four points
\[
x=0,
\quad y=0,
\quad z^2+t^2=0,
\]
\[
z=0,
\quad t=0,
\quad x^2+y^2=0,
\]
each of which will be a distinct point. This I term quadrilinear contact.

Now let the two factors common to each of the first minors become identical; so that a \emph{squared} function, instead of an ordinary \emph{quadratic} function of $\lambda$, is now their common measure.

The factor which enters twice into each of the first minors will enter four times into the complete determinant; the number of conditions to be satisfied is one more than in the preceding case, namely five, and the characteristics become
\[
U=x^2+y^2+xz+yt,
\qquad
V=ax^2+by^2+cxz+cyt.
\]

Here arises a singularity of form in the intersections utterly unlike anything which has been remarked in the preceding cases. For it will not fail to have been observed, that the intersection in the nine preceding cases was always a line or system of lines of the fourth degree, so as to be cut by any plane in four points.

But in this case, the fact of the first minors having a factor in common, shows that the intersection is contained in two planes (which is of course to be viewed as a degenerate species of cone); and the fact of the complete determinant having all its roots equal, shows that there is but one system of a pair of planes in which the intersection is contained, and no more.

So that the two pairs of planes, into which the wry quadrilateral was divisible in the case immediately preceding, now become a single pair. This can only be explained by two of the opposite sides of the quadrilateral becoming indefinitely near to one another, but still not coinciding in the same planes; so that the actual \emph{visible} or quasi-visible\footnote{I use the term quasi-visible, because the intersection may become in part or whole imaginary.} intersection will be in three right lines, of which the middle one meets each of the two others.

This will further appear by proceeding regularly to solve the equations
\[
U=0,
\qquad
V=0.
\]
$V-cU=0$ gives $y=\pm kx$, where $k=\sqrt{\left(\dfrac{a-c}{c-b}\right)}$, and therefore $xz+kxt=0$, or $xz-kxt=0$; whence we see that the complete intersection is represented by the lines
\[
\begin{array}{ll}
(x=0,\ y=0); & (z+kt=0,\ y-kx=0),\\
(x=0,\ y=0); & (z-kt=0,\ y+kx=0),
\end{array}
\]
\NFolio{S}{234}showing that there are but three physically distinct lines, as already premised.

This, then, may be considered as derived from the preceding case of a wry quadrilateral intersection, by conceiving two opposite sides of the quadrilateral to come indefinitely near, but without coinciding.

Let these two lines be called $P$ and $P'$; take any point in $P$ and any two points in $P'$ indefinitely near to one another and the point first taken, then this indefinitely small plane will be common to both surfaces, and consequently they ought to touch along \emph{every point in the line} $P$. This is again confirmed by the forms given to $U$ and $V$. For at any point where the coordinates are $0,0,\zeta,\theta$ the equations to the tangent planes to the two surfaces respectively are
\[
\zeta x+\theta y=0,
\qquad
c\zeta x+c\theta y=0,
\]
that is to say, are identical.

Whilst, therefore, certain grounds of geometrical, and still stronger grounds of analytical analogy, might seem to justify this species of contact taking the name of confluent quadrilinear, yet as, in fact, the intersection is trilinear, and as, moreover, the two indefinitely proximate lines must be considered, not as coincident, but as turned away from one another through an indefinitely small angle and out of the same plane, I prefer to take advantage of this striking property of contact \emph{at every point} along a line (a property entirely distinct from any that we have yet considered), and confer upon the species of contact we have been considering the designation of unilinear-indefinite contact.

Where the line of indefinite contact meets the two other lines of the intersection, the contact is of course of a higher order; thus offering a parallel to what takes place in ordinary unilinear contact, in which there is no contact, except only \emph{at two points} of the right line forming part of the complete intersection.

I believe that this kind of contact, which forms a natural family with two others about to be described, and which will close the list, has never before been imagined, and would at first sight have been rejected as impossible.

Having now exhausted the cases of the first class, in which the minors have no factor in common, and the two sections of the second class, in which the second minors have no common factor, but the first minors of $U+\lambda V$ a linear or quadratic function of $\lambda$ in common, I descend to the third class, in which the second minors, which are quadratic functions of $\lambda$, are supposed to have a common factor.

This common factor must enter twice into each of the first minors by virtue of the law previously indicated, and cannot enter more than twice, as
\NFolio{S}{235}otherwise the first minors of $U+\lambda V$ could only differ from one another by a numerical multiplier, which is obviously impossible, except when $U+\lambda V$ is of the form $(k+\lambda)U$, that is, when the two surfaces coincide.

Again, the common factor of the first minor must enter three times into the complete determinant; but there is no reason why it may not enter four times, and thus two cases arise. In the first, the characteristics take the form
\[
U=x^2+y^2+z^2+t^2,
\qquad
V=ax^2+ay^2+az^2+bt^2.
\]
The second determinant having a factor in common, shows that the intersection $U,V$ is contained in a pair of coincident planes; but the complete determinant, having two distinct factors, evidences that these plane intersections, viewed as indefinitely near but still distinct, lie in the same cone, which will be a cone enveloping both the surfaces $U$ and $V$ all along their mutual intersections. This is also seen easily from the forms of $U$ and $V$; for we have $V-aU=(b-a)t^2$, which proves that the intersection lies in the coincident, or, to speak more strictly, consecutive planes $t^2=0$; and at any point $x=\xi$, $y=\eta$, $z=\zeta$, the tangent plane to each surface becomes
\[
\xi x+\eta y+\zeta z=0.
\]

As there are six independent, that is, non-necessarily co-evanescent second minors, that the second minor systems shall all have a common factor, implies the satisfaction of five conditions. This species of contact I call curvilineo-indefinite; it is, I believe, the only kind of indefinite contact between two surfaces of the second order hitherto taken account of.

There is still, however, a higher species of contact, \emph{videlicet}, when all the four roots of the complete determinant of $U+\lambda V$ are identical with the root common to each of its second minors. In this case the common enveloping cone becomes identical with the plane (considered as a coincident pair of planes) in which the surfaces intersect.

The characteristics take the form
\[
U=x^2+xy+zt,
\qquad
V=xy+zt.
\]

The intersection is contained completely in the common tangent plane $x=0$, and consists of the \emph{two} right lines,
\[
(x=0,\quad z=0),
\]
\[
(x=0,\quad t=0).
\]

This, the highest and crowning species of contact, I call bilineo-indefinite. It is defined by six conditions.

At each point of the two lines of intersection of $U$ and $V$ there is contact, and a very peculiar species of contact at the intersection of these two lines themselves.

\NFolio{S}{236}To form a distinct idea of this, let the physical visible or quasi-visible intersection of $U,V$ take place along the two lines $L,M$; the \emph{rational} intersection must be conceived as made up of the wry quadrilateral, $L,M; L',M'$, in which $L$ is indefinitely near to $L'$, and $M$ to $M'$. It follows, therefore, that there is contact at the four angles of the quadrilateral; but as there is nothing to fix the relative directions of the diagonal joining the intersection of $L$ and $M$ to that of $L'$ and $M'$, because there is nothing to restrict the position of the latter point, except that it shall lie upon either surface\footnote{This will be better seen by reference to the analogy presented by the case when the two conoids touch all along a curve. The rational intersection is made up of this curve and another indefinitely near it. The two curves, whatever be the position of their node, will lie in the same enveloping cone, so that the position of the node is indeterminate.}, it appears that not only is there contact at the junction of the two lines constituting the complete intersection of the two surfaces, but that these surfaces continue to touch at consecutive points taken all round this first, and indefinitely near to it in any direction\footnote{As the two surfaces jut one close into the other at this point, it would perhaps be not improper to designate the contact at such point as umbilical.}.

Bilineo-indefinite (the highest) contact for two conoids is strictly analogous to confluence, the highest species of contact between conics. For this latter may be conceived as an intersection made up of two coincident pairs of coincident points; and the former, as an intersection made up of two coincident pairs of crossing right lines; and a pair of crossing lines is to a plane locus of the second degree what a coincident pair of points is to a rectilinear locus of the same degree.

In the subjoined table I have brought under one point of view the characters and algebraic forms which I call the \emph{condensed forms} corresponding to each species of contact above detailed.

\begin{center}
\begin{tabular}{@{}ll@{\quad}l@{}}
\multicolumn{3}{c}{A.\quad \emph{Quadratic loci in a right line.}}\\[0.3em]
Simple contact. & One condition. & $\left\{\begin{array}{l}xy\\ x^2+xy\end{array}\right.$\\[0.6em]
\multicolumn{3}{c}{B.\quad \emph{Quadratic loci in a plane.}}\\[0.3em]
\multicolumn{3}{@{}l}{1st Class.}\\
Simple contact. & One condition. & $\left\{\begin{array}{l}x^2+y^2+xz\\ ax^2+by^2+cxz\end{array}\right.$\\[0.8em]
Proximal contact. & Two conditions. & $\left\{\begin{array}{l}x^2+yx+yz\\ ax^2+byx+ayz\end{array}\right.$\\[0.8em]
\multicolumn{3}{@{}l}{2nd Class.}\\
Diploidal contact. & Two conditions. & $\left\{\begin{array}{l}x^2+y^2+z^2\\ ax^2+ay^2+bz^2\end{array}\right.$\\[0.8em]
Confluent contact. & Three conditions. & $\left\{\begin{array}{l}x^2+y^2+xz\\ y^2+xz\end{array}\right.$
\end{tabular}
\end{center}

\begin{center}\NFolio{S}{237}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.2in}>{\raggedright\arraybackslash}p{1.25in}l@{}}
\multicolumn{3}{c}{C.\quad \emph{Quadratic loci in space.}}\\[0.3em]
\multicolumn{3}{@{}l}{1st Class.}\\[0.2em]
Simple contact. & One condition. & $\left\{\begin{array}{l}x^2+y^2+z^2+xt\\ ax^2+by^2+cz^2+dxt\end{array}\right\}$\\[0.9em]
Proximal contact. & Two conditions. & $\left\{\begin{array}{l}x^2+y^2+xt+zt\\ ax^2+by^2+cxt+azt\end{array}\right\}$\\[0.9em]
Unilinear contact.\newline 1st species of diploidal. & Two conditions. & $\left\{\begin{array}{l}x^2+xy+zt\\ ayz+bxy+czt\end{array}\right\}$\\[0.9em]
Confluent-unilinear, or triple contact. & Three conditions. & $\left\{\begin{array}{l}x^2+yz+xy+zt\\ az^2+bxy+bzt\end{array}\right\}$\\[0.9em]
\multicolumn{3}{@{}l}{2nd Class, 1st Section.}\\[0.2em]
Biplanar contact.\newline 2nd species of diploidal. & Two conditions. & $\left\{\begin{array}{l}x^2+y^2+z^2+t^2\\ ax^2+ay^2+bz^2+ct^2\end{array}\right\}$\\
\end{tabular}
\end{center}

\NFolio{S}{238}Another (and, in a physical sense, more) natural mode of grouping the twelve species of conoidal contact, which, without observing the same lines of demarcation, leaves intact the sequence of the species, is into the three families. The first, or definite-continuous, for which the surfaces touch in a single point, and intersect in an unbroken curve, comprises simple and cuspidal contact.

The second definite-discontinuous, for which the surfaces touch in one, two, three or four points, but intersect in a curve more or less broken up into distinct parts, comprises all the species from the third to the ninth inclusive. The third natural family is that of indefinite contact, and comprises the three last species. It will of course be observed that there are five species of single contact, that is, contact at one point, namely, simple, cuspidal, and the three confluent species, two of double, one of treble, one of quadruple, and three of indefinite contact; the last being distinguishable \emph{inter se}---lineo-indefinite as being special at two points, curvilineo-indefinite as having no speciality, and bilineo-indefinite as being special at one point only.

I might now proceed to discuss more particularly the nature of the contact taken, not collectively, but with reference to each single point where it exists. This, however, must be reserved for a future communication; as also, among other important and curious matter, the ascertainment of the singular forms of quadratic conjugate functions of five or more letters. At present I shall content myself with stating the following general proposition, which naturally suggests itself from a consideration of the cases already considered.

In a conjugate quadratic system of any number of letters, the lowest and also the highest degree of singularity will be always unique; the conditions to be satisfied in the former case being only one in number, and, in the latter $\frac12 r(r-1)$, where $r$ denotes the number of the letters. The first part of this proposition is self-apparent, the latter part may be inferred from the homaloidal law; for the $(r-2)$nd minors will be quadratic functions, and the highest degree of contact will correspond to those having a factor in common, which would involve the satisfaction of $\frac12 r(r-1)-1$ conditions only; but over and above this, that the complete determinant, instead of containing this common factor, as it needs must, $(r-1)$ times, shall contain it $r$ times: this gives one condition more, making up the entire number to $\frac12 r(r-1)$.

The total number of different species of singularity for conjugate functions of a given number of letters, can only be expressed by aid of formul\ae\ containing expressions for the number of various ways in which numbers admit of being broken up into a given number of parts.

The computation of this number in particular cases, upon the principle of the foregoing method, is attended with no difficulty.

\NFolio{S}{239}We have seen that this number for two, three and four letters, is respectively one, four, twelve.

I have found that for five letters the number is twenty-four, for six letters fifty, for seven letters a hundred, and (subject to further examination) for eight letters one hundred and ninety-three. The series, therefore, as far as I have yet traced it, is 1, 4, 12, 24, 50, 100, 193. The last number must not be relied upon at present.

It will be observed, that the foregoing table for the contacts of surfaces of the second order contains no form corresponding to a complete intersection in two non-intersecting lines and an undegenerated conic. In fact, if two such lines form part of the intersection, \emph{at least} one other right line intersecting them both, must go to make up the remaining part. This is easily verified; for it is readily seen that the most general representation of two conoids intersecting in two non-meeting lines will be
\[
U=xy+zt,
\qquad
V=axy+bzt+cxt+eyz,
\]
where the two lines in question are
\[
(x=0,\quad z=0),
\qquad
(y=0,\quad t=0).
\]

Now it will be found that the first minors of $V+\lambda U$ formed from the above equation will all contain the common factor $(a+\lambda)(b+\lambda)-ce$, showing that the contact is quadrilinear or linear-indefinite, that is bilinear, according as the roots of
\[
\lambda^2+(a+b)\lambda+ab-ce=0
\]
are distinct or equal; which explains how it is that only one species of bilinear contact (that is to say, the case corresponding to the two conoids agreeing in the two right lines in which each is cut by a common tangent plane) comes to find a place in the preceding enumeration.

It may not be uninteresting, under an euristic point of view, to state that the above theory, which, as well in what it accomplishes as in what it suggests (the author cannot but feel conscious), constitutes a substantial accession to analytical science, arose out of a theorem which occurred to him as likely to be true, in the act of reviewing for the press his paper ``On Certain Additions'' in the last November Number of this \emph{Magazine}, and which he had only then time to throw into a foot-note as a probable conjecture.

Wishing to subject it to an analytical test, he found it necessary to obtain the \emph{condensed forms} which serve to characterize the confluent contact of
\NFolio{S}{240}conics. In this way he became aware of the great utility of these condensed forms, and of the desideratum to be supplied in obtaining a complete list of them applicable to all varieties of contact. The happy thought then occurred to him of inverting the process which he had applied in the treatment of the contacts of conics, in the November Number of the \emph{Cambridge and Dublin Mathematical Journal}; for whereas the nature of the contacts was there assumed and translated into the language of determinants, he soon discovered that it was the more easy and secure course to assume the relations of every possible \emph{immutable} kind that could exist between the complete and minor determinants corresponding to the characteristics, by aid of these relations to construct the characteristics, and from the characteristics so obtained, determine the geometrical character of each resulting species of contact. Thus he has been able to effect the very results stated by himself as desiderata at the close of the paper in this \emph{Magazine} above referred to.

\emph{Note.}---It is proper to remark, that all the condensed forms given in this paper have actually been obtained by the author in the way above pointed out. The limits imposed by the objects to which the \emph{Magazine} is devoted have restricted him from exhibiting the method at full; but any of his readers will be able without difficulty to make it out for himself.

The process consists in finding $U+\lambda V$ by means of solving for each case a problem of position (a kind of chess-board problem) on a square table, containing three places in length and breadth for conics, four places by four for surfaces, and so on (if need be) according to the number of variable letters involved. $U+\lambda V$ being thus determined in form, $U$ and $V$ become readily cognizable. It is right also to add, that some of the condensed forms here set forth have been incidentally noticed and employed by previous authors, as Plücker and Mr Cayley.

The conditions in each case to which the position-problem is subject are immediately deducible from the laws which the complete determinant, and the successive minor systems of determinants of $U+\lambda V$, are required to satisfy.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{37}{1851}{On the Relation between the Minor Determinants of Linearly Equivalent Quadratic Functions}
\PaperTitle{\NFolio{S}{241}On the Relation between the Minor Determinants of Linearly Equivalent Quadratic Functions}\SourceLine{Philosophical Magazine, I. (1851), pp.~295--305}

I \textsc{showed} in the preliminary part of my paper on Contacts in the February Number of this \emph{Magazine}, by \emph{\`a priori} reasoning, that if a quadratic function $(U)$ be linearly converted into another $(V)$, any minor determinant of any order of $V$ must be a syzygetic function of all the minor determinants of $U$ of the same order.

The object of my present communication is to exhibit the syzygy in question, which, as I indicated, is linear; by which I mean that a determinant of the one function is equal to the sum of the pari-ordinal determinants of the other affected respectively with multipliers formed exclusively out of the coefficients of the equations of transformation. In order that a clear enunciation of the theorem in view may be possible, it is necessary to premise a new but simple, and, as experience has proved to me, a most powerful, because natural, method of notation applicable to all questions concerning determinants.

Every determinant is obtained by operating upon a square array of quantities, which, according to the ordinary method, might be denoted as follows:
\[
\begin{matrix}
a_{1,1},&a_{1,2}&\cdots&a_{1,n},\\
a_{2,1},&a_{2,2}&\cdots&a_{2,n},\\
a_{3,1},&a_{3,2}&\cdots&a_{3,n},\\
\cdots&\cdots&&\cdots\\
a_{n,1},&a_{n,2}&\cdots&a_{n,n}.
\end{matrix}
\]

My method consists in expressing the same quantities biliterally as below:
\[
\begin{matrix}
a_1\alpha_1,&a_1\alpha_2&\cdots&a_1\alpha_n,\\
a_2\alpha_1,&a_2\alpha_2&\cdots&a_2\alpha_n,\\
\cdots&\cdots&&\cdots\\
a_n\alpha_1,&a_n\alpha_2&\cdots&a_n\alpha_n,
\end{matrix}
\]
\NFolio{S}{242}where of course, whenever desirable, instead of $a_1,a_2\ldots a_n$ and $\alpha_1,\alpha_2\ldots\alpha_n$, we may write simply $a,b\ldots l$, and $\alpha,\beta\ldots\lambda$ respectively. Each quantity is now represented by two letters; the letters themselves, taken separately, being symbols neither of quantity nor of operation, but mere umbr\ae\ or ideal \emph{elements} of quantitative symbols. We have now a means of representing the determinant above given in a compact form; for this purpose we need but to write one set of umbr\ae\ over the other as follows: $\rowparen{a_1,a_2\ldots a_n}{\alpha_1,\alpha_2\ldots\alpha_n}$. If we now wish to obtain the algebraic value of this determinant, it is only necessary to take $\alpha_1,\alpha_2\ldots\alpha_n$ in all its $1,2,3\ldots n$ different positions, and we shall have
\[
 \bd{a_1,a_2\ldots a_n}{\alpha_1,\alpha_2\ldots\alpha_n}
 = \sum \pm\{a_1\alpha_{\theta_1}\times a_2\alpha_{\theta_2}\times\cdots\times a_n\alpha_{\theta_n}\},
\]
in which expression $\theta_1,\theta_2\ldots\theta_n$ represents some order of the numbers $1,2\ldots n$, and the positive or negative sign is to be taken according to the well-known dichotomous law. Thus, for example,
\[
\bd{abc}{\alpha\beta\gamma}\quad\hbox{will represent}\quad
\left.
\begin{aligned}
&a\alpha\times b\beta\times c\gamma\\
&+a\beta\times b\gamma\times c\alpha\\
&+a\gamma\times b\alpha\times c\beta\\
&-a\beta\times b\alpha\times c\gamma\\
&-a\alpha\times b\gamma\times c\beta\\
&-a\gamma\times b\beta\times c\alpha
\end{aligned}
\right\}.
\]

Although not necessary for our immediate object, it may not be inopportune to observe how readily this notation lends itself to a further natural extension of its application.
\[
\bd{\overline{ab}\quad \overline{cd}}{\alpha\beta\quad\gamma\delta}
\quad\hbox{will naturally denote}\quad
\begin{matrix}ab\\ \alpha\beta\end{matrix}\times\begin{matrix}cd\\ \gamma\delta\end{matrix}-\begin{matrix}ab\\ \gamma\delta\end{matrix}\times\begin{matrix}cd\\ \alpha\beta\end{matrix};
\]
that is
\[
\left\{\begin{matrix}(a\alpha\times b\beta)\\-(a\beta\times b\alpha)\end{matrix}\right\}
\times
\left\{\begin{matrix}(c\gamma\times d\delta)\\-(c\delta\times d\gamma)\end{matrix}\right\}
-
\left\{\begin{matrix}(a\gamma\times b\delta)\\-(a\delta\times b\gamma)\end{matrix}\right\}
\times
\left\{\begin{matrix}(c\alpha\times d\beta)\\-(c\beta\times d\alpha)\end{matrix}\right\}.
\]
And in general the compound determinant
\[
\left\{\begin{matrix}\overline{a_1,b_1\ldots l_1},&\overline{a_2,b_2\ldots l_2}&\cdots&\overline{a_r,b_r\ldots l_r}\\
\alpha_1,\beta_1\ldots\lambda_1,&\alpha_2,\beta_2\ldots\lambda_2&&\alpha_r,\beta_r\ldots\lambda_r\end{matrix}\right\}
\]
will denote
\[
\sum \pm
 \bd{a_1,b_1\ldots l_1}{\alpha_{\theta_1},\beta_{\theta_1}\ldots\lambda_{\theta_1}}
 \times
 \bd{a_2,b_2\ldots l_2}{\alpha_{\theta_2},\beta_{\theta_2}\ldots\lambda_{\theta_2}}
 \times\cdots\times
 \bd{a_r,b_r\ldots l_r}{\alpha_{\theta_r},\beta_{\theta_r}\ldots\lambda_{\theta_r}},
\]
\NFolio{S}{243}where, as before, we have the disjunctive equation
\[
\theta_1,\theta_2\ldots\theta_r=1,2\ldots r.
\]

As an example of the power of this notation, I will content myself with stating the following remarkable theorem in compound determinants, one of the most prolific in results of any with which I am acquainted, but which is derived from a more particular case of another vastly more general. The theorem is contained in the annexed equation
\[
\begin{aligned}
&\left\{\begin{matrix}\overline{a_1,a_2\ldots a_r,a_{r+1}},&\overline{a_1,a_2\ldots a_r,a_{r+2}}&\cdots&\overline{a_1,a_2\ldots a_r,a_{r+s}}\\
\alpha_1,\alpha_2\ldots\alpha_r,\alpha_{r+1},&\alpha_1,\alpha_2\ldots\alpha_r,\alpha_{r+2}&&\alpha_1,\alpha_2\ldots\alpha_r,\alpha_{r+s}\end{matrix}\right\} \\
&\qquad =
\bd{a_1,a_2\ldots a_r}{\alpha_1,\alpha_2\ldots\alpha_r}^{s-1}
\times
\bd{a_1,a_2\ldots a_r,a_{r+1},a_{r+2}\ldots a_{r+s}}{\alpha_1,\alpha_2\ldots\alpha_r,\alpha_{r+1},\alpha_{r+2}\ldots\alpha_{r+s}}.
\end{aligned}\tag{1}
\]

It is obvious, that, without the aid of my system of umbral or biliteral notation, this important theorem could not be made the subject of statement without an enormous periphrasis, and could never have been made the object of distinct contemplation or proof.

To return to the more immediate object of this communication, suppose that we have any binary function of two sets of quantities, $x_1,x_2\ldots x_n$; $\xi_1,\xi_2\ldots\xi_n$, of which the general term will be of the form $c_{r,s}\times x_r\xi_s$; according to the principles of notation above laid down, nothing can be more natural than to represent $c_{r,s}$ by the biliteral group $a_r\alpha_s$; the function in question will then take the form
\[
 \sum a_r\alpha_s\cdot x_r\xi_s;
\]
the $x$'s and $\xi$'s denoting quantities, but the $a$'s and $\alpha$'s mere umbr\ae. The function may then be thrown under the convenient symbolical form
\[
(a_1x_1+a_2x_2+\cdots+a_nx_n)\times(\alpha_1\xi_1+\alpha_2\xi_2+\cdots+\alpha_n\xi_n).
\]

So if we confine ourselves to quadratic functions, for which $x_1,x_2\ldots x_n$; $\xi_1,\xi_2\ldots\xi_n$ become respectively identical, the general symbolical representation of any such will be
\[
(a_1x_1+a_2x_2+\cdots+a_nx_n)^2.
\]
The complete determinant will be denoted by
\[
\bd{a_1,a_2\ldots a_n}{\alpha_1,\alpha_2\ldots\alpha_n},
\]
and any minor determinant of the $r$th order by
\[
\bd{a_1,a_2\ldots a_r}{\alpha_{\theta_1},\alpha_{\theta_2}\ldots\alpha_{\theta_r}},
\]
\NFolio{S}{244}where $\theta_1,\theta_2\ldots\theta_r$ are some certain $r$ distinct numbers taken out of the series $1,2,3\ldots r$\Sic{62}. Suppose now that we have
\[
U=(a_1x_1+a_2x_2+\cdots+a_nx_n)^2
\]
linearly transformable into
\[
V=(b_1y_1+b_2y_2+\cdots+b_ny_n)^2,
\]
by means of the $n$ equations
\[
\left.
\begin{aligned}
x_1&=a_1b_1\cdot y_1+a_1b_2\cdot y_2+\cdots+a_1b_n\cdot y_n\\
x_2&=a_2b_1\cdot y_1+a_2b_2\cdot y_2+\cdots+a_2b_n\cdot y_n\\
&\cdots\cdots\cdots\cdots\\
x_n&=a_nb_1\cdot y_1+a_nb_2\cdot y_2+\cdots+a_nb_n\cdot y_n
\end{aligned}
\right\};
\]
in which equations, be it observed, each coefficient $a_rb_s$ is a single quantity, perfectly independent of the quantities denoted generally by $a_ra_s$, $b_rb_s$ which enter into $U$ and $V$. Our object is to be able to express the minor determinant
\[
\bd{b_{k_1},b_{k_2}\ldots b_{k_r}}{b_{l_1},b_{l_2}\ldots b_{l_r}},
\]
in which the one group of distinct numbers, $k_1,k_2\ldots k_r$ may either differ wholly from, or agree wholly or in part with the other group of distinct numbers $l_1,l_2\ldots l_r$, under the form of
\[
\sum\left\{\rowparen{a_{\theta_1},a_{\theta_2}\ldots a_{\theta_r}}{b_{\phi_1},b_{\phi_2}\ldots b_{\phi_r}}\times Q\right\}\Sic{63}.
\]
The particular value of $Q$ corresponding to each double group,
$\left(\begin{smallmatrix}\theta_1,\theta_2\ldots\theta_r\\ \phi_1,\phi_2\ldots\phi_r\end{smallmatrix}\right)$,
may be denoted by $Q\left(\begin{smallmatrix}\theta_1,\theta_2\ldots\theta_r\\ \phi_1,\phi_2\ldots\phi_r\end{smallmatrix}\right)$; so that our problem consists in determining the value of $Q\left(\begin{smallmatrix}\theta_1,\theta_2\ldots\theta_r\\ \phi_1,\phi_2\ldots\phi_r\end{smallmatrix}\right)$ in the equation
\[
\bd{b_{k_1},b_{k_2}\ldots b_{k_r}}{b_{l_1},b_{l_2}\ldots b_{l_r}}
=
\sum\left\{Q\left(\begin{matrix}\theta_1,\theta_2\ldots\theta_r\\ \phi_1,\phi_2\ldots\phi_r\end{matrix}\right)
\times \rowparen{a_{\theta_1},a_{\theta_2}\ldots a_{\theta_r}}{a_{\phi_1},a_{\phi_2}\ldots a_{\phi_r}}\right\}.
\]
Accordingly I enunciate that
\[
\begin{aligned}
Q\left(\begin{matrix}\theta_1,\theta_2\ldots\theta_r\\ \phi_1,\phi_2\ldots\phi_r\end{matrix}\right)
&=\bd{a_{k_1},a_{k_2}\ldots a_{k_r}}{b_{\theta_1},b_{\theta_2}\ldots b_{\theta_r}}
\times
\bd{a_{l_1},a_{l_2}\ldots a_{l_r}}{b_{\phi_1},b_{\phi_2}\ldots b_{\phi_r}}\\
&\quad+
\bd{a_{l_1},a_{l_2}\ldots a_{l_r}}{b_{\theta_1},b_{\theta_2}\ldots b_{\theta_r}}
\times
\bd{a_{k_1},a_{k_2}\ldots a_{k_r}}{b_{\phi_1},b_{\phi_2}\ldots b_{\phi_r}},
\end{aligned}\tag{2}
\]
subject to one sole exception in the case of $\theta_1,\theta_2\ldots\theta_r$ being identical with $\phi_1,\phi_2\ldots\phi_r$; namely, that for the terms (for such case) of the form
\NFolio{S}{245}\[
Q\left(\begin{matrix}\theta_1,\theta_2\ldots\theta_r\\ \theta_1,\theta_2\ldots\theta_r\end{matrix}\right),
\]
the value to be taken is not that which the general formula would give, namely,
\[
2\bd{a_{k_1},a_{k_2}\ldots a_{k_r}}{b_{\theta_1},b_{\theta_2}\ldots b_{\theta_r}}^2,
\]
but the half of this, that is simply the square of
\[
\bd{a_{k_1},a_{k_2}\ldots a_{k_r}}{a_{\theta_1},a_{\theta_2}\ldots a_{\theta_r}}\Sic{64}.
\]

The value of $Q\left(\begin{smallmatrix}\theta_1,\theta_2\ldots\theta_r\\ \phi_1,\phi_2\ldots\phi_r\end{smallmatrix}\right)$, it is obvious, contains only \emph{quantities} of the form $a_r\cdot b_s$, which are coefficients in the equations of transformation, but none of the form $a_r\cdot a_s$ or $b_r\cdot b_s$; showing that the syzygetic connexion between the minor determinants of $U$ and $V$ of the same order is linear, as has been already anticipatively announced.

The problem which I have treated above is only a particular case of a more general one, which may be stated as follows: given
\[
U=(a_1x_1+a_2x_2+\cdots+a_nx_n)^2,
\]
and supposing $m$ linear equations to be instituted between $x_1,x_2\ldots x_n$, so that $U$ may be made a function of $(n-m)$ letters only, to express any minor determinant of the reduced form of $U$ without performing the process of elimination between the given equations. Let the given equations be written under the form
\[
\begin{aligned}
a_1a_{n+1}x_1+a_2a_{n+1}x_2+\cdots+a_na_{n+1}x_n&=0,\\
a_1a_{n+2}x_1+a_2a_{n+2}x_2+\cdots+a_na_{n+2}x_n&=0,\\
&\cdots\cdots\cdots\cdots\\
a_1a_{n+m}x_1+a_2a_{n+m}x_2+\cdots+a_na_{n+m}x_n&=0,
\end{aligned}
\]
and let it be convened (which takes nothing away from the generality of these equations) that $a_{n+r}a_{n+s}$ shall signify zero for all values of $r$ and $s$ \emph{concurrently} greater than zero. Suppose that $x_1,x_2\ldots x_m$, being eliminated, $U$ becomes of the form
\[
(b_{m+1}x_{m+1}+b_{m+2}x_{m+2}+\cdots+b_nx_n)^2;
\]
and suppose that we wish to determine the value of the complete determinant of this last function; it will be found to be
\[
\rowparen{b_{m+1},b_{m+2}\ldots b_n}{b_{m+1},b_{m+2}\ldots b_n}
=
\bd{a_1,a_2\ldots a_n,a_{n+1}\ldots a_{n+m}}{a_1,a_2\ldots a_n,a_{n+1}\ldots a_{n+m}}
\div
\rowparen{a_1,a_2\ldots a_m}{a_{n+1},a_{n+2}\ldots a_{n+m}}^2,
\]
the squared divisor being, as is obvious, a function only of the coefficients of the transforming equations, and depending for its value upon the particular
\NFolio{S}{246}$m$ quantities selected for elimination. The dividend, on the contrary, is independent of this selection, but involves the coefficients of the function combined with the coefficients of transformation. This is the symbolical representation of the theorem given by me in the postscript to my paper in the \emph{Cambridge and Dublin Mathematical Journal} for November 1850.

Suppose, now, more generally that we wish to find any minor determinant. The solution is given by the equation
\[
\bd{b_{\theta_{m+1}},b_{\theta_{m+2}}\ldots b_{\theta_{m+s}}}{b_{\phi_{m+1}},b_{\phi_{m+2}}\ldots b_{\phi_{m+s}}}
\]
(wherein the two groups $\theta_{m+1},\theta_{m+2},\ldots\theta_{m+s}$; $\phi_{m+1},\phi_{m+2}\ldots\phi_{m+s}$ are each of them $s$ differing, or wholly or in part agreeing individuals arbitrarily selected out of the $(n-m)$ numbers $m+1$, $m+2,\ldots n$)
\[
=
\bd{a_{\theta_1},a_{\theta_2}\ldots a_{\theta_m},a_{\theta_{m+1}},a_{\theta_{m+2}}\ldots a_{\theta_{m+s}}}{a_{\phi_1},a_{\phi_2}\ldots a_{\phi_m},a_{\phi_{m+1}},a_{\phi_{m+2}}\ldots a_{\phi_{m+s}}}
\div
\bd{a_1,a_2\ldots a_m}{a_{n+1},a_{n+2}\ldots a_{n+m}}^2.
\tag{3}
\]

If we make $n=2\gamma$ and $m=\gamma$, and $a_{\gamma+r}a_{\gamma+s}=0$ for all positive values of either $r$ or $s$, and $a_{\gamma-i}a_{n+e}=0$ for all values of $i$ and $e$ differing from one another, and for equal values $a_{\gamma-e}a_{\gamma+e}=-1$, it will readily be seen that this last theorem reduces to the one first considered; and on careful inspection it will be found, that the solution given of the general question includes within it that presented for the particular case in question. Such inclusion, however, I ought in fairness to state is far from being obvious; and to demonstrate it exactly, and in general terms, requires the aid of methods which my readers would probably find to exceed their existing degree of knowledge or familiarity with the subject.

The theorem above enunciated was in part suggested in the course of a conversation with Mr Cayley (to whom I am indebted for my restoration to the enjoyment of mathematical life) on the subject of one of the preliminary theorems in my paper on Contacts in this \emph{Magazine}.

It is wonderful that a theory so purely analytical should originate in a geometrical speculation. My friend M. Hermite has pointed out to me, that some faint indications of the same theory may be found in the \emph{Recherches Arithmétiques} of Gauss. The notation which I have employed for determinants is very similar to that of Vandermonde, with which I have become acquainted since writing the above, in Mr Spottiswoode's valuable treatise \emph{On the Elementary Theorems of Determinants}. Vandermonde was evidently on the right road. I do not hesitate to affirm, that the superiority of his and my notation over that in use in the ordinary methods is as great and almost as important to the progress of analysis, as the superiority of the notation of the differential calculus over that of the fluxional system. For what is the theory of determinants? It is an algebra upon algebra; a
\NFolio{S}{247}calculus which enables us to combine and foretell the results of algebraical operations, in the same way as algebra itself enables us to dispense with the performance of the special operations of arithmetic. All analysis must ultimately clothe itself under this form\footnote{Perhaps the most remarkable indirect question to which the method of determinants has been hitherto applied is Hesse's problem of reducing a cubic function of 3 letters to another consisting only of 4 terms by linear substitutions---a problem which appears to set at defiance all the processes and artifices of common algebra. I have succeeded in applying a method founded upon this calculus to the linear reduction of a biquadratic function of two letters to Cayley's form $x^4+mx^2y^2+y^4$, and of a $5^c$ function of two letters to the new form $x^5+y^5+(ax+by)^5$. This last reduction is effected by means of the properties of a certain other function of the 8th degree connected with the given function of the 5th degree. See a paper on this subject in the forthcoming May Number of the \emph{Cambridge and Dublin Mathematical Journal}.}.

I have in previous papers defined a ``Matrix'' as a rectangular array of terms, out of which different systems of determinants may be engendered, as from the womb of a common parent; these cognate determinants being by no means isolated in their relations to one another, but subject to certain simple laws of mutual dependence and simultaneous deperition. The condensed representation of any such Matrix, according to my improved Vandermondian notation, will be
\[
\bd{a_1,a_2\ldots a_n}{\alpha_1,\alpha_2\ldots\alpha_m}.
\]

To return to the theorems of the text. Theorem (2) admits of being presented in a more convenient form for the purposes of analytical operation, so as to become relieved from all cases of exception appertaining to particular terms.

The limitation to the generality of the expression for $Q$ arises from our treating
\[
\bd{a_{\theta_1},a_{\theta_2}\ldots a_{\theta_r}}{a_{\phi_1},a_{\phi_2}\ldots a_{\phi_r}}
\]
as \emph{identical} with its \emph{equal},
\[
\bd{a_{\phi_1},a_{\phi_2}\ldots a_{\phi_r}}{a_{\theta_1},a_{\theta_2}\ldots a_{\theta_r}}.
\]
If, however, we now convene to treat these two forms as distinct, so that in theorem (2)
\[
\sum\left\{Q\left(\begin{matrix}\theta_1,\theta_2\ldots\theta_r\\ \phi_1,\phi_2\ldots\phi_r\end{matrix}\right)\times
\rowparen{a_{\theta_1},a_{\theta_2}\ldots a_{\theta_r}}{a_{\phi_1},a_{\phi_2}\ldots a_{\phi_r}}
\right\}
\]
will contain
\[
\left\{\frac{n(n-1)\cdots(n-r+1)}{1\cdot2\cdots r}\right\}^2
\]
terms, then we may write simply
\[
Q\left(\begin{matrix}\theta_1,\theta_2\ldots\theta_r\\ \phi_1,\phi_2\ldots\phi_r\end{matrix}\right)
=
\bd{a_{k_1},a_{k_2}\ldots a_{k_r}}{b_{\theta_1},b_{\theta_2}\ldots b_{\theta_r}}
\times
\bd{a_{l_1},a_{l_2}\ldots a_{l_r}}{b_{\phi_1},b_{\phi_2}\ldots b_{\phi_r}},
\]
\NFolio{S}{248}which equation is subject to no exception for the case of the $\theta$'s and $\phi$'s becoming identical. As regards this theorem, it will not fail to strike the reader that it ought to admit of verification; for that $U$ may be derived from $V$ in the same manner as $V$ from $U$ if we express $y_1,y_2\ldots y_n$ in terms of $x_1,x_2\ldots x_n$, by solving the system of equations (2), which there is no difficulty in doing. In fact, if we write
\[
\begin{aligned}
y_1&=\alpha_1\beta_1x_1+\alpha_1\beta_2x_2+\cdots+\alpha_1\beta_nx_n,\\
y_2&=\alpha_2\beta_1x_1+\alpha_2\beta_2x_2+\cdots+\alpha_2\beta_nx_n,\\
&\cdots\cdots\cdots\cdots\\
y_n&=\alpha_n\beta_1x_1+\alpha_n\beta_2x_2+\cdots+\alpha_n\beta_nx_n,
\end{aligned}
\]
we shall obtain
\[
\alpha_r\beta_s=
\bd{a_1,a_2\ldots a_{r-1},a_{r+1},a_{r+2}\ldots a_n}{b_1,b_2\ldots b_{s-1},b_{s+1},b_{s+2}\ldots b_n}
\div
\bd{a_1,a_2\ldots a_n}{b_1,b_2\ldots b_n}.
\]
Accordingly we shall find
\[
\bd{a_{m_1},a_{m_2}\ldots a_{m_r}}{a_{p_1},a_{p_2}\ldots a_{p_r}}
=
\sum\left\{Q\left(\begin{matrix}\psi_1,\psi_2\ldots\psi_r\\ \omega_1,\omega_2\ldots\omega_r\end{matrix}\right)
\times
\rowparen{b_{\psi_1},b_{\psi_2}\ldots b_{\psi_r}}{b_{\omega_1},b_{\omega_2}\ldots b_{\omega_r}}
\right\},
\]
and
\[
Q\left(\begin{matrix}\psi_1,\psi_2\ldots\psi_r\\ \omega_1,\omega_2\ldots\omega_r\end{matrix}\right)
=\rowparen{\alpha_{m_1},\alpha_{m_2}\ldots\alpha_{m_r}}{\beta_{\psi_1},\beta_{\psi_2}\ldots\beta_{\psi_r}}
\times
\rowparen{\alpha_{p_1},\alpha_{p_2}\ldots\alpha_{p_r}}{\beta_{\omega_1},\beta_{\omega_2}\ldots\beta_{\omega_r}};
\]
substituting for the $\alpha$'s and $\beta$'s their symbolical equivalents given above, and applying the theorem given below, we shall easily obtain
\[
\begin{aligned}
Q\left(\begin{matrix}\psi_1,\psi_2\ldots\psi_r\\ \omega_1,\omega_2\ldots\omega_r\end{matrix}\right)
&=
\rowparen{a_{m_{r+1}},a_{m_{r+2}}\ldots a_{m_n}}{b_{\psi_{r+1}},b_{\psi_{r+2}}\ldots b_{\psi_n}}
\times
\rowparen{\alpha_{p_{r+1}},\alpha_{p_{r+2}}\ldots\alpha_{p_n}}{\beta_{p_{r+1}},\beta_{p_{r+2}}\ldots \beta_{p_n}}\Sic{65}\\
&\quad\div \bd{a_1,a_2\ldots a_n}{b_1,b_2\ldots b_n}^2.
\end{aligned}
\]
If, now, in the expression
\[
\bd{b_{k_1},b_{k_2}\ldots b_{k_r}}{b_{l_1},b_{l_2}\ldots b_{l_r}}
=
\sum\left\{\rowparen{a_{k_1},a_{k_2}\ldots a_{k_r}}{b_{\theta_1},b_{\theta_2}\ldots b_{\theta_r}}
\rowparen{a_{l_1},a_{l_2}\ldots a_{l_r}}{b_{\phi_1},b_{\phi_2}\ldots b_{\phi_r}}
\rowparen{a_{\theta_1},a_{\theta_2}\ldots a_{\theta_r}}{a_{\phi_1},a_{\phi_2}\ldots a_{\phi_r}}
\right\},
\]
we resubstitute for $\bd{a_{\theta_1},a_{\theta_2}\ldots a_{\theta_r}}{a_{\phi_1},a_{\phi_2}\ldots a_{\phi_r}}$ its value in the form of
\[
\sum\left\{\rowparen{b_{\omega_1},b_{\omega_2}\ldots b_{\omega_r}}{b_{\psi_1},b_{\psi_2}\ldots b_{\psi_r}}Q\right\},
\]
we shall obtain $\rowparen{b_{k_1},b_{k_2}\ldots b_{k_r}}{b_{l_1},b_{l_2}\ldots b_{l_r}}$ under the form of
\[
\sum\left\{R\left(\begin{matrix}\omega_1,\omega_2\ldots\omega_r\\ \psi_1,\psi_2\ldots\psi_r\end{matrix}\right)
\times \rowparen{b_{\omega_1},b_{\omega_2}\ldots b_{\omega_r}}{b_{\psi_1},b_{\psi_2}\ldots b_{\psi_r}}\right\};
\]
\NFolio{S}{249}and $R\left(\begin{smallmatrix}\omega_1,\omega_2\ldots\omega_r\\ \psi_1,\psi_2\ldots\psi_r\end{smallmatrix}\right)$ must $=0$, except for the case of $\omega_1,\omega_2\ldots\omega_r$; $\psi_1,\psi_2\ldots\psi_r$ being respectively identical with $k_1,k_2\ldots k_r$; $l_1,l_2\ldots l_r$, for which case
$R\left(\begin{smallmatrix}k_1,k_2\ldots k_r\\ l_1,l_2\ldots l_r\end{smallmatrix}\right)$ must be unity. I have gone through this calculation and verified the result; in order to effect which, however, the following important generalization of theorem (1) must be apprehended.

Suppose two sets of umbr\ae,
\[
 a_1,a_2\ldots a_{m+n},\qquad b_1,b_2\ldots b_{m+n},
\]
and let $r$ be any number less than $m$, and let any $r$-ary combination of the $m$ numbers $1,2,3\ldots m$ be expressed by ${}^{q}\theta_1,{}^{q}\theta_2\ldots{}^{q}\theta_m$, where $q$ goes through all the values intermediate between 1 and $\mu$, $\mu$ being
\[
\frac{m(m-1)\cdots(m-r+1)}{1\cdot2\cdots r};
\]
then I say that the compound determinant,
\[
\begin{gathered}
\begin{matrix}\overline{a_{{}^{1}\theta_1},a_{{}^{1}\theta_2}\ldots a_{{}^{1}\theta_m},\ a_{m+1},a_{m+2}\ldots a_{m+n}}\bigr|\\
b_{{}^{1}\theta_1},b_{{}^{1}\theta_2}\ldots b_{{}^{1}\theta_m},\ b_{m+1},b_{m+2}\ldots b_{m+n}
\end{matrix}\quad
\begin{matrix}\overline{a_{{}^{2}\theta_1},a_{{}^{2}\theta_2}\ldots a_{{}^{2}\theta_m},\ a_{m+1},a_{m+2}\ldots a_{m+n}}\bigr|\\
b_{{}^{2}\theta_1},b_{{}^{2}\theta_2}\ldots b_{{}^{2}\theta_m},\ b_{m+1},b_{m+2}\ldots b_{m+n}
\end{matrix}\\
\cdots\cdots
\begin{matrix}\overline{a_{{}^{\mu}\theta_1},a_{{}^{\mu}\theta_2}\ldots a_{{}^{\mu}\theta_m},\ a_{m+1},a_{m+2}\ldots a_{m+n}}\bigr|\\
b_{{}^{\mu}\theta_1},b_{{}^{\mu}\theta_2}\ldots b_{{}^{\mu}\theta_m},\ b_{m+1},b_{m+2}\ldots b_{m+n},
\end{matrix}
\end{gathered}
\]
is equal to the following product,
\[
\begin{matrix}\overline{a_{m+1},a_{m+2}\ldots a_{m+n}}\bigr|^{\mu'}\\ b_{m+1},b_{m+2}\ldots b_{m+n}\end{matrix},\quad
\begin{matrix}\overline{a_1,a_2\ldots a_{m+n}}\bigr|^{\mu''}\\ b_1,b_2\ldots b_{m+n}\end{matrix}\tag{4}
\]
where
\[
\mu''=\frac{(m-1)(m-2)\cdots(m-r+1)}{1\cdot2\cdots(r-1)},
\quad\text{and}\quad
\mu'=\frac{(m-1)(m-2)\cdots(m-r)}{1\cdot2\cdots r};
\]
when $r=1$, we have the case already given in theorem (2)\Sic{66}, and of course $\mu''$ is to be taken unity.

This very general theorem is itself several degrees removed from my still unpublished Fundamental Theorem which is a theorem for the expansion of the products of determinants.

\NFolio{S}{250}\emph{Obs.} The analogy upon which the extension of the Vandermondian notation from simple to compound determinants is grounded, would be better apprehended if the biliteral symbols of simple quantities were written with the umbral elements disposed vertically, as $\begin{smallmatrix}a\\b\end{smallmatrix}$, instead of horizontally, as $ab$; which latter is the method for the purposes of typographical uniformity adopted in the text above. The other mode is, however, much to be preferred, and is what I propose hereafter to adhere to. For my two general umbr\ae, $a,b$, Vandermonde uses two \emph{numbers}, one set a-cock upon the other, as $5^4$. The objection to the use of numbers is apparent as soon as it becomes necessary to treat of the mutual relations of diverse systems of determinants, and his mode of writing the umbr\ae\ militates against the perception of the most valuable algebraical analogies. The one important point in which Vandermonde has anticipated me, consists in expressing a simple determinant by two horizontal rows of umbr\ae\ one over the other. But the idea upon which this depends is so simple and natural, that it was sure to reappear in any well-constructed system of notation.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{38}{1851}{Note on Quadratic Functions and Hyper-determinants}
\PaperTitle{\NFolio{S}{251}Note on Quadratic Functions and Hyper-determinants}\SourceLine{Philosophical Magazine, I. (1851), p.~415}

\textsc{Permit} me to correct an error of transcription in the MS. of my paper ``On Linearly Equivalent Quadratic Functions'' in the last number of the \emph{Magazine}. The theorem marked (3), should read as follows:---
\[
\begin{aligned}
\bd{b_{\theta_{m+1}},b_{\theta_{m+2}}\ldots b_{\theta_{m+s}}}{b_{\phi_{m+1}},b_{\phi_{m+2}}\ldots b_{\phi_{m+s}}}
&=
\bd{a_1,a_2\ldots a_m,\ a_{\theta_{m+1}},a_{\theta_{m+2}}\ldots a_{\theta_{m+s}},\ a_{n+1},a_{n+2}\ldots a_{n+m}}{a_1,a_2\ldots a_m,\ a_{\phi_{m+1}},a_{\phi_{m+2}}\ldots a_{\phi_{m+s}},\ a_{n+1},a_{n+2}\ldots a_{n+m}}\\
&\quad\div
\bd{a_1,a_2\ldots a_m}{a_{n+1},a_{n+2}\ldots a_{n+m}}^2.
\end{aligned}
\]

I may take this opportunity of mentioning, that by extending to algebraical functions generally a multiliteral system of umbral notation, analogous to the biliteral system explained in the paper above referred to as applicable to quadratic functions, I have succeeded in reducing to a mechanical method of compound permutation the process for the discovery of those memorable forms invented by Mr Cayley, and named by him hyper-determinants, which have attracted the notice and just admiration of analysts all over Europe, and which will remain a perpetual memorial, as long as the name of algebra survives, of the penetration and sagacity of their author.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{39}{1851}{On a Certain Fundamental Theorem of Determinants}
\PaperTitle{\NFolio{S}{252}On a Certain Fundamental Theorem of Determinants}\SourceLine{Philosophical Magazine, II. (1851), pp.~142--145}

\textsc{The} subjoined theorem, which is one susceptible of great extension and generalization, appears to me, and indeed from use and acquaintance (it having been long in my possession) I know to be so important and fundamental, as to induce me to extract it from a mass of memoranda on the same subject; and as an act of duty to my fellow-labourers in the theory of determinants, more or less forestall time (the sure discoverer of truth) by placing it without further delay on record in the pages of this \emph{Magazine}. Its developments and applications must be reserved for a more convenient occasion, when the interest in the New Algebra (for such, truly, it is the office of the theory of determinants to establish), and the number of its disciples in this country, shall have received their destined augmentation. In a recent letter to me, M. Hermite well alludes to the theory of determinants as ``That vast theory, transcendental in point of difficulty, elementary in regard to its being the basis of researches in the higher arithmetic and in analytical geometry.''

The theorem is as follows:---Suppose that there are two determinants of the ordinary kind, each expressed by a square array of terms made up of $n$ lines and $n$ columns, so that in each square there are $n^2$ terms. Now let $n$ be broken up in any given manner into two parts $p$ and $q$, so that $p+q=n$. Let, firstly, one of the two given squares be divided in a given \emph{definite} manner into two parts, one containing $p$ of the $n$ given lines, and the other part $q$ of the same; and secondly, let the other of the two given squares be divided \emph{in every possible way} into two parts, consisting of $q$ and $p$ lines respectively, so that on tacking on the part containing $q$ lines of the second square to the part containing $p$ lines of the first square, and the part containing $p$ lines of the second square to the part containing $q$ of the first, we
\NFolio{S}{253}get back a new couple of squares, each denoting a determinant different from the two given determinants; the number of such new couples will evidently be
\[
\frac{n(n-1)\cdots(n-p+1)}{1\cdot2\cdots p};
\]
and my theorem is, that \emph{the product of the given couple of determinants is equal to the sum of the products (affected with the proper algebraical sign) of each of the new couples formed as above described}. Analytically the theorem may be stated as follows.

Let
\[
\bd{a_1,a_2\ldots a_n}{b_1,b_2\ldots b_n},
\qquad
\bd{\alpha_1,\alpha_2\ldots\alpha_n}{\beta_1,\beta_2\ldots\beta_n},
\]
according to the notation heretofore employed by me in the preceding numbers of this \emph{Magazine}, denote any two common determinants, each of the $n$th order, and let the numbers $\theta_1,\theta_2\ldots\theta_n$ be disjunctively equal to the numbers $1,2\ldots n$ and $p+q=n$; then will
\[
\bd{a_1,a_2\ldots a_n}{b_1,b_2\ldots b_n}
\times
\bd{\alpha_1,\alpha_2\ldots\alpha_n}{\beta_1,\beta_2\ldots\beta_n}
\]
\[
=\sum\pm
\bd{a_1,a_2\quad\ldots\quad a_n}{b_1,b_2\ldots b_p,\ \beta_{\theta_{p+1}},\beta_{\theta_{p+2}}\ldots\beta_{\theta_n}}
\times
\bd{\alpha_1,\alpha_2\quad\ldots\quad\alpha_n}{\beta_{\theta_1},\beta_{\theta_2}\ldots\beta_{\theta_p},\ b_{p+1},b_{p+2}\ldots b_n}.
\]

The general term under the sign of summation may be represented by aid of the disjunctive equations
\[
\phi_1,\phi_2\ldots\phi_n=1,2\ldots n,
\qquad
\psi_1,\psi_2\ldots\psi_n=1,2\ldots n,
\]
under the form of
\[
\begin{aligned}
& (a_{\phi_1}.b_1\times a_{\phi_2}.b_2\times\cdots\times a_{\phi_p}.b_p)
(a_{\psi_{p+1}}.b_{p+1}\times a_{\psi_{p+2}}.b_{p+2}\times\cdots\times a_{\psi_n}.b_n)\\
&\quad\times(\alpha_{\phi_{p+1}}.\beta_{\theta_{p+1}}\times \alpha_{\phi_{p+2}}.\beta_{\theta_{p+2}}\times\cdots\times \alpha_{\phi_n}.\beta_{\theta_n})
(\alpha_{\psi_1}.\beta_{\theta_1}\times \alpha_{\psi_2}.\beta_{\theta_2}\times\cdots\times \alpha_{\psi_p}.\beta_{\theta_p}).
\end{aligned}
\]

1st. When $\phi_1,\phi_2\ldots\phi_p=\psi_1,\psi_2\ldots\psi_p$, it will readily be seen, that for given values of $\phi_1,\phi_2\ldots\phi_p$, the product of the third and fourth factors becomes \emph{substantially} identical with the general term of the determinant
\[
\bd{\alpha_1,\alpha_2\ldots\alpha_n}{\beta_1,\beta_2\ldots\beta_n},
\]
and consequently, making the system $\phi_1,\phi_2\ldots\phi_p$ (or, which is the same thing, its equivalent $\psi_1,\psi_2\ldots\psi_p$) go through all its values, we get back for the sum of the terms corresponding to the equation
\[
\phi_1,\phi_2\ldots\phi_p=\psi_1,\psi_2\ldots\psi_p,
\]
\NFolio{S}{254}the product of the determinants
\[
\bd{a_1,a_2\ldots a_n}{b_1,b_2\ldots b_n}
\quad\hbox{and}\quad
\bd{\alpha_1,\alpha_2\ldots\alpha_n}{\beta_1,\beta_2\ldots\beta_n}.
\]

2nd. When we have not the equality above supposed between the $\phi$'s and the $\psi$'s, let
\[
\phi_{p-h}=\psi_{p+k}
\quad\hbox{and}\quad
\phi_{p+\eta}=\psi_{p-\zeta};
\]
the corresponding term included under the $\Sigma$ will contain the factor
\[
 \alpha_{\phi_{p+\eta}}.\beta_{\theta_{p+\eta}}\times \alpha_{\psi_{p-\zeta}}.\beta_{\theta_{p-\zeta}}.
\]

Now leaving $\phi_1,\phi_2\ldots\phi_p$, and $\psi_1,\psi_2\ldots\psi_p$ unaltered, we may take a system of values $\theta'_1,\theta'_2\ldots\theta'_n$, such that
\[
\theta'_{p+\eta}=\theta_{p-\zeta},
\quad\text{and}\quad
\theta'_{p-\zeta}=\theta_{p+\eta},
\]
and for all other values of $q$ except $p+\eta$, or $p-\zeta$, $\theta'_q=\theta_q$. The corresponding new value of the general term so formed by the substitution of the $\theta'$ for the $\theta$ series, will be identical with that of the term first spoken of, but will have the contrary algebraical sign, because the $\theta'$ arrangement of the figures $1,2,3\ldots p$ is deducible by a single interchange from the $\theta$ arrangement of the same, the rule for the imposition of the algebraical sign plus or minus being understood to be, that the term in which
\[
\beta_{\theta_{p+1}},\beta_{\theta_{p+2}}\ldots\beta_{\theta_n};\quad \beta_{\theta_1},\beta_{\theta_2}\ldots\beta_{\theta_p}
\]
enter into the symbolical forms of the respective derived couples of determinants, has the same sign as, or the contrary sign to, that in which
\[
\beta_{\theta'_{p+1}},\beta_{\theta'_{p+2}}\ldots\beta_{\theta'_n};\quad \beta_{\theta'_1},\beta_{\theta'_2}\ldots\beta_{\theta'_p}
\]
so enter, according as an odd or an even number of interchanges is required to transform the arrangement
\[
\theta_{p+1},\theta_{p+2}\ldots\theta_n;\quad\theta_1,\theta_2\ldots\theta_p
\]
into the arrangement
\[
\theta'_{p+1},\theta'_{p+2}\ldots\theta'_n;\quad\theta'_1,\theta'_2\ldots\theta'_p.
\]

I have therefore shown that all the terms arising from the expansion of the products included under the sign of summation, for which the disjunctive identity $\phi_1,\phi_2\ldots\phi_p=\psi_1,\psi_2\ldots\psi_p$ does not exist, enter into the final sum in pairs, equal in quantity and differing in sign, which consequently mutually destroy, and that the terms for which the said identity does exist together make up the sum
\[
\bd{a_1,a_2\ldots a_n}{b_1,b_2\ldots b_n}\times
\bd{\alpha_1,\alpha_2\ldots\alpha_n}{\beta_1,\beta_2\ldots\beta_n};
\]
\NFolio{S}{255}which proves, upon first principles drawn direct from that notion of polar dichotomy of permutation systems which rests at the bottom of the whole theory of the subject, the fundamental, and, as I believe, perfectly new theorem, which it is the object of this communication to establish.

In applying the theorem thus analytically formulized, it is of course to be understood that, under the sign $\Sigma$, \emph{permutations} within the separate parts of a given arrangement,
\[
\theta_{p+1},\theta_{p+2}\ldots\theta_n;\quad\theta_1,\theta_2\ldots\theta_p,
\]
are inadmissible, the total number of terms so included being restricted to
\[
\frac{n(n-1)\cdots(n-p+1)}{1\cdot2\cdots p}.
\]

The theorem may be extended so as to become a theorem for the expansion of the product of any number of determinants, and adapted so as to take in that far more general class of functions known to Mr Cayley and myself under the new name of commutants, of which determinants present only a particular, and that the most limited instance.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{40}{1851}{On Extensions of the Dialytic Method of Elimination}
\PaperTitle{\NFolio{S}{256}On Extensions of the Dialytic Method of Elimination}\SourceLine{Philosophical Magazine, II. (1851), pp.~221--230}

\textsc{The} theory about to be described is a natural extension of the method of elimination presented by me ten years ago (in June, 1841) in the pages of this \emph{Magazine}, which I have been induced to review in consequence of the flattering interest recently expressed in the subject by my friend M. Terquem, and some other continental mathematicians, and because of the importance of the geometrical and other applications of which it admits, and of the inquiries to which it indirectly gives rise. We shall be concerned in the following discussion with systems of homogeneous rational integral functions of a peculiar form, to which for present purposes I propose to give the name of aggregative functions, consisting of ordinary homogeneous functions of the same variables but of different degrees, brought together into one sum made homogeneous by means of powers of new variables entering factorially.

Thus if $F,G,H\ldots L$ be any number of functions of any number of letters $x,y\ldots t$ of the degrees $m,m-\iota,m-\iota'\ldots m-(\iota)$ respectively,
\[
F+G\lambda^\iota+H\mu^{\iota'}+\cdots+L\theta^{(\iota)}
\]
will be an aggregative function of the variables entering into $F,G$, \&c. and of $\lambda,\mu\ldots\theta$. I shall further call such a function binary, ternary, quaternary, and so forth, according to the number of variables contained in the functions $F,G,H$, \&c. thus brought into coalition.

It will be convenient to recall the attention of the reader to the meaning of some of the terms employed by me in the paper above referred to.

If $F$ be any homogeneous function of $x,y,z\ldots t$, the term augmentative of $F$ denotes any function obtained from $F$ of the form
\[
 x^\alpha y^\beta z^\gamma\cdots t^\delta\times F.
\]
Again, if we have any number of such functions $F,G,H\ldots K$ of as many
\NFolio{S}{257}variables $x,y,z\ldots t$, and we decompose $F,G,H\ldots K$ in any manner so as to obtain the equations
\[
\begin{aligned}
F&=x^aP_1+y^bP_2+z^cP_3+\&c.\cdots+t^d(P),\\
G&=x^aQ_1+y^bQ_2+z^cQ_3+\&c.\cdots+t^d(Q),\\
H&=x^aR_1+y^bR_2+z^cR_3+\&c.\cdots+t^d(R),\\
&\cdots\cdots\cdots\cdots\\
K&=x^aS_1+y^bS_2+z^cS_3+\&c.\cdots+t^d(S),
\end{aligned}
\]
and then form the determinant
\[
\begin{vmatrix}
P_1&P_2&P_3&\cdots&(P)\\
Q_1&Q_2&Q_3&\cdots&(Q)\\
R_1&R_2&R_3&\cdots&(R)\\
\cdots&\cdots&\cdots&&\cdots\\
S_1&S_2&S_3&\cdots&(S)
\end{vmatrix},
\]
this determinant, expressed as a function of $x,y,z\ldots t$, is what, in the paper referred to, I called a secondary derivee, but which for the future I shall cite by the more concise and expressive name of a \emph{connective} of the system of functions $F,G,H\ldots K$ from which it is obtained. One prevailing principle regulates all the cases treated of in this and the antecedent memoir, namely that of forming linearly independent systems of augmentatives or connectives, or both, of the given system whose resultant is to be found, of the same degree one with the other, and equal in number (when this admits of being done) to the number of distinct terms in the functions thus formed. The resultant of these functions, treated as linear functions of the several combinations of powers of the variables in each term, will then be the resultant of the given system clear of all irrelevant factors. If the number of terms to be eliminated exceed the number of the functions, the elimination of course cannot be executed. If the contrary be the case, but the equality is restored by the rejection of a certain number of the equations, the resultant so obtained will vary according to the choice of the equations retained for the purpose of the elimination. The true resultant will not then coincide with any of the resultants so obtained, but will enter as a common factor into them all.

The following simple arithmetical principles will be found applicable and useful for quotation in the sequel:---

(\emph{a}) The number of terms in a homogeneous function of $p$ letters of the $m$th degree is
\[
\frac{m(m+1)\cdots(m+p-1)}{1\cdot2\cdots p}\Sic{67}.
\]

\NFolio{S}{258}(\emph{b}) The number of augmentatives of the $(m+n)$th degree belonging to a function of $p$ letters of the $m$th degree is
\[
\frac{(n+1)(n+2)\cdots(n+p-1)}{1\cdot2\cdots p}\Sic{68}.
\]

(\emph{c}) The number of solutions in integers (excluding zeros) of the equation $a_1+a_2+\cdots+a_p=k$ is
\[
\frac{(k-1)(k-2)\cdots(k-p+1)}{1\cdot2\cdots(p-1)}.
\]

To begin with the case of binary aggregatives. Let
\[
\left.
\begin{aligned}
&F_m(x,y)+F_{m-\iota}(x,y)\lambda^\iota+F_{m-\iota'}(x,y)\mu^{\iota'}+\&c.\cdots+F_{m-(\iota)}(x,y)\theta^{(\iota)}\\
&G_n(x,y)+G_{n-\iota}(x,y)\lambda^\iota+G_{n-\iota'}(x,y)\mu^{\iota'}+\&c.\cdots+G_{n-(\iota)}(x,y)\theta^{(\iota)}\\
&\cdots\cdots\cdots\cdots\cdots\cdots\\
&K_p(x,y)+K_{p-\iota}(x,y)\lambda^\iota+K_{p-\iota'}(x,y)\mu^{\iota'}+\&c.\cdots+K_{p-(\iota)}(x,y)\theta^{(\iota)}
\end{aligned}
\right\}\tag{A}
\]
be a system of functions (whose Resultant it is proposed to determine) equal in number to the variables $x,y,\lambda,\mu\ldots\theta$, and similarly aggregative, that is having only the same powers of $\lambda,\mu$, \&c. entering into them, but of any degrees equal or unequal $m,n\ldots p$. Let the number of the functions be $r$. Raise each of the given functions by augmentation to the degree $s$, where
\[
s=(m+n+\cdots+p)-(\iota+\iota'+\cdots+(\iota))-1,
\]
the number of augmentatives of the several functions will be
\[
(s+1)-m,
\qquad (s+1)-n,
\qquad \cdots,
\qquad (s+1)-p,
\]
and the total number will therefore be
\[
r(s+1)-(m+n+\cdots+p),
\]
which
\[
=(r-1)(m+n+\cdots+p)-r(\iota+\iota'+\cdots+(\iota)).
\]

Again, the number of terms to be eliminated will be the sum of the numbers of terms in functions respectively of the $s$th, $(s-\iota)$th, $(s-\iota')$th, \ldots $(s-(\iota))$th degrees, which are respectively
\[
s+1,
\quad s+1-\iota,
\quad s+1-\iota',
\quad \cdots,
\quad s+1-(\iota),
\]
\NFolio{S}{259}and the number of these partial functions is $r-1$. Hence the number of terms to be eliminated is
\[
\begin{aligned}
&(r-1)\{m+n+\&c.+p-(\iota+\iota'+\&c.+(\iota))\}-(\iota+\iota'+\&c.+(\iota))\\
&\qquad=(r-1)(m+n+\&c.+p)-r(\iota+\iota'+\cdots+(\iota)),
\end{aligned}
\]
which is exactly equal to the number of the augmentative functions. Hence the Resultant\footnote{The Resultant of a system of functions means in general the same thing as the left-hand side of the final equation (clear of extraneous factors) resulting from the elimination of the variables between the equations formed by equating the said functions severally to zero.} of the given functions can be found dialytically by linear elimination, and the exponent of its dimensions in respect to the coefficients of the given functions will be the number
\[
(r-1)\Sigma m-r\Sigma\iota,
\]
as above found.

The method above given may be replaced by another more compendious, and analogous to that known by the name of Bezout's abridged method for ordinary functions of two letters. As the method is precisely the same whatever the number of the functions employed may be, I shall for the sake of greater simplicity restrict the demonstration to the case of three functions, $U,V,W$, whose degrees (if unequal, written in ascending order of magnitude) are $m,n,p$ respectively. Let
\[
U=F_m(x,y)+F_{m-\iota}(x,y)z^\iota,
\]
\[
V=G_n(x,y)+G_{n-\iota}(x,y)z^\iota,
\]
\[
W=H_p(x,y)+H_{p-\iota}(x,y)z^\iota.
\]

Let $\theta,\omega$ be taken any two numbers which satisfy in integers greater than zero the equation $\theta+\omega=m+1$, and let
\[
\begin{aligned}
F_m(x,y)&=\phi_{m-\theta}\cdot x^\theta+\phi_{m-\omega}\cdot y^\omega,\\
G_n(x,y)&=\gamma_{n-\theta}\cdot x^\theta+\gamma_{n-\omega}\cdot y^\omega,\\
H_p(x,y)&=\eta_{p-\theta}\cdot x^\theta+\eta_{p-\omega}\cdot y^\omega,
\end{aligned}
\]
where the $\phi$'s, $\gamma$'s, $\eta$'s may be always considered rational integer functions of $x$ and $y$; for every term in each of the functions $F_m,G_n,H_p$ must either contain $x^\theta$ or $y^\alpha$\Sic{69}, since, if not, its dimensions in $x$ and $y$ would not exceed
\[
(\theta-1)+(\omega-1),
\]
that is $m-1$, whereas each term is of $m$ conjoined dimensions, at least, in $x$ and $y$. Hence from the equations
\[
U=0,
\qquad V=0,
\qquad W=0,
\]
\NFolio{S}{260}by eliminating $x^\omega,y^\theta$\Sic{70} and $z^\iota$ we obtain the connective determinant
\[
\begin{vmatrix}
\phi_{m-\theta}&\phi_{m-\omega}&F_{m-\iota}\\
\gamma_{n-\theta}&\gamma_{n-\omega}&G_{n-\iota}\\
\eta_{p-\theta}&\eta_{p-\omega}&H_{p-\iota}
\end{vmatrix},
\]
which will be of the degree
\[
m+n+p-(\theta+\omega+\iota),
\]
that is of the degree $(n+p-\iota-1)$ in $x$ and $y$; and the number of such connectives by principle $(c)$ is $p$.

Again, by augmentation we can raise each of the functions $U,V,W$ to the same degree as the connectives, and by principle $(b)$ the number of such will be
\[
n+p-m-\iota,
\qquad p-\iota,
\qquad n-\iota,
\]
from $U,V,W$ respectively, together making up the number
\[
2n+2p-m-3\iota.
\]

Hence in all we have $2n+2p-3\iota$ equations; and the number of terms to be eliminated will be, $n+p-\iota$ arising from $F_m,G_n,H_p$, and $n+p-2\iota$ from $F_{m-\iota},G_{n-\iota},H_{p-\iota}$; together making up the proper number $2n+2p-3\iota$.

Each connective contains ternary combinations of the coefficients, namely one of the coefficients belonging to that part of $U,V,W$ which contains $z^\iota$, and two coefficients from the other part: the dimensions of the resultant in respect of the coefficients of the former will hence be readily seen to be equal to the number of connectives $+$ the number of terms in the augmentatives into which $z^\iota$ enters, that is, will equal $m+n+p-2\iota$; the total dimensions of the resultant in respect to all the coefficients of $U,V,W$ will be
\[
3m+(2n+2p-m-3\iota),
\]
that is,
\[
2m+2n+2p-3\iota;
\]
and consequently, in respect to the coefficients of $F_m;G_n;H_p$, will be of
\[
(2m+2n+2p-3\iota)-(m+n+p-2\iota),
\]
that is, of $m+n+p-\iota$ dimensions. This result, which is of considerable importance, may be generalized as follows.

Returning to the general system (A), for which we have proved that the total dimensions of the resultant are
\[
(r-1)(m+n+\cdots+p)-r(\iota+\iota'+\cdots+(\iota)),
\]
\NFolio{S}{261}let the coefficients of the column of partial functions
\[
F_m,
\quad G_n,
\quad \vdots,
\quad K_p,
\]
be called the first set; the coefficients of the column
\[
F_{m-\iota},
\quad G_{n-\iota},
\quad \vdots,
\quad K_{p-\iota},
\]
the second set, and so forth; then the dimensions in respect of the 1st, 2nd \ldots $(r-1)$th sets respectively are $s,s-\iota,s-\iota'\ldots s-(\iota)$, where
\[
s=m+n+\&c.+p-(\iota+\iota'+\&c.+(\iota)).
\]

The important observation remains to be made, that all the above results remain good although any one or more of the indices of dimension of the partial functions in the system (A), as $m-\iota,m-\iota',n-\iota$, \&c., should become negative, provided that the terms in which such negative indices occur be taken zero, as will be apparent on reviewing the processes already indicated upon this supposition. If we take
\[
m=n=\cdots=p,
\quad\text{and}\quad
\iota=\iota'=\&c.=(\iota)=m-\epsilon,
\]
the exponent of the total dimensions of the resultant becomes
\[
(r-1)rm-r(r-2)(m-\epsilon)=rm+r(r-2)\epsilon,
\]
when $\epsilon=0$, this becomes $mr$, which is made up of $2m$ units of dimension belonging to the coefficients of the first column, and of $m$ belonging to each of the $(r-2)$ remaining columns. Consequently, if we have
\[
\begin{aligned}
F_m(x,y)+\xi\lambda+\xi'\lambda'&=0,\\
G_m(x,y)+\eta\lambda+\eta'\lambda'&=0,\\
H_m(x,y)+\zeta\lambda+\zeta'\lambda'&=0,\\
K_m(x,y)+\theta\lambda+\theta'\lambda'&=0,
\end{aligned}
\]
or any other number of equations similarly formed, the result of the elimination is always of $m$ dimensions only in respect of $\xi,\eta,\zeta,\theta$, or of $\xi',\eta',\zeta',\theta'$, and of $2m$ in respect of the coefficients in $F,G,H,K$.

I now proceed to state and to explain some seeming paradoxes connected with the degree of the resultant of such systems of defective functions as have been previously treated of in this memoir, as compared with the degree
\NFolio{S}{262}of the general resultant of a corresponding system of \emph{complete} functions of the same number of variables.

In order to fix our ideas, let us take a system of only three equations of the form
\[
\left.
\begin{aligned}
F_m(x,y)+F_{m-\iota}(x,y)z^\iota&=0\\
G_n(x,y)+G_{n-\iota}(x,y)z^\iota&=0\\
H_p(x,y)+H_{p-\iota}(x,y)z^\iota&=0
\end{aligned}
\right\}.\tag{B}
\]
The resultant of this system found by the preceding method is in all of $2m+2n+2p-3\iota$ dimensions. But in general, the resultant of three equations of the degrees $m,n,p$ is of $mn+mp+np$ dimensions.

Now in order to reason firmly and validly upon the doctrine of elimination, nothing is so necessary as to have a clear and precise notion, never to be let go from the mind's grasp, of the proposition that every system of $n$ homogeneous functions of $n$ variables has a single and invariable Resultant. The meaning of this proposition is, that a function of the coefficients of the given functions can be found, such that, \emph{whenever} it becomes zero, and \emph{never except} when it becomes zero, the functions may be simultaneously made zero for some certain system of ratios between the variables. The function so found, which is sufficient and necessary to condition the possibility of the coexistence of the equality to zero of each of the given functions, is their resultant, and by analogy they may be termed its components. It follows that if $R$ be a resultant of a given system of functions, any numerical multiple of any power of $R$ or of any root of $R$ when (upon certain relations being supposed to be instituted between the coefficients of its components) $R$ breaks up into equal factors, will also be a resultant. This is just what happens in system (B) when $m=n=p=\iota$; the resultant found by the method in the text is of the degree $3m$; the general resultant of the system of three equations to which it belongs is of the degree $3m^2$; the fact being, that the latter resultant becomes a perfect $m$th power for the particular values of the coefficients which cause its components to take the form of the functions in system (B).

Suppose, however, that we have still $m=n=p$, but $\iota$ less than $m$, $6m-3\iota$ will express the degree of the resultant of system (B); but this is no longer in general an aliquot part of $3m^2$, and consequently the resultant of system (B) that we have found is no longer capable in general of being a root of the general resultant. The truth is, that on this supposition the general resultant is zero; as it evidently should be, because the values
\[
\frac{x}{z}=0,
\qquad
\frac{y}{z}=0
\]
satisfy the equations in system (B), except for the case of $m=\iota$; consequently the resultant furnished in the text, although found by the same process, is something of a different nature from an ordinary resultant; it
\NFolio{S}{263}expresses, not that the system of equations (B) may be capable of coexisting, but that they may be capable of coexisting for values of $\frac{x}{z},\frac{y}{z}$ other than $0$ and $0$. This is what I have elsewhere termed a sub-resultant. But there is yet a further case, to which neither of the above considerations will apply. This is when $m,n,p$ are not equal, but $p-\iota=0$.

On this supposition the degree of the resultant of (B) becomes $2m+2n-p$, which in general will not be a factor of $mn+mp+np$; and in this case it will no longer be true that the values $\frac{x}{z}=0$, $\frac{y}{z}=0$ will satisfy the system (B), inasmuch as the last equation therein cannot so be satisfied. Now, calling the general resultant $R$ and the particular resultant $R'$, if $R'$ should break up into factors so as to become equal to $(r')^a\times(s')^b\cdots(t')^\nu$, it might be the case that $R$ should equal $(r')^\alpha\cdot(s')^\beta\cdots(t')^\gamma$, and there would be nothing in this fact which would be inconsistent with the theory of the resultant as above set forth; but suppose that $R'$ is indecomposable into factors, then it is evident that we must have $R=R'\cdot R''$, and consequently that the existence of such a particular resultant as $R'$ will argue the necessity of the existence of another resultant $R''$; in other words, the resultant so found cannot be in a strict sense the true and complete resultant for the particular case assumed, and yet the process employed appears to give the complete resultant, or at least it is difficult to see how the wanting factor escapes detection. To make this matter more clear, take a particular and a very simple case, where $m=2$, $n=2$, $p=\iota=1$, so as to form the system of equations
\[
\left.
\begin{aligned}
Ax^2+Bxy+Cy^2+(Dx+Ey)z&=0\\
A'x^2+B'xy+C'y^2+(D'x+E'y)z&=0\\
lx+my+nz&=0
\end{aligned}
\right\}.\tag{C}
\]

By virtue of my theorem, the degree of the resultant $R'$ is
\[
2(2+2+1)-3\cdot1=7,
\]
but the resultant $R$ of the system
\[
\left.
\begin{aligned}
Ax^2+Bxy+Cy^2+(Dx+Ey)z+Fz^2&=0\\
A'x^2+B'xy+C'y^2+(D'x+E'y)z+F'z^2&=0\\
lx+my+nz&=0
\end{aligned}
\right\},\tag{D}
\]
which becomes identical with the former when $F=0$, $F'=0$ is of
\[
2\times2+2\times1+2\times1,
\]
that is, of 8 dimensions. Hence it is evident that when $F=0$, $F'=0$, $R$ must become $R'\times R''$.

\NFolio{S}{264}It will be found in fact, that on the supposition of $F=0$, $F'=0$, $R$ becomes equal to $N\times R'$; and accordingly, besides the portion $R'$ of the resultant of system (C), found by the method in the text, there is another portion $N$ which has dropped through; but it may be asked, is $N$ truly a relevant factor? were it not so, the theory of the resultant would be completely invalidated; but in truth \emph{it is}; for $N=0$ will make the equations in system (C), \emph{considered as a particular case} of system (D), capable of coexisting; the peculiarity, which at first sight prevents this from being obvious, consisting in the fact that the values of $\frac{x}{z},\frac{y}{z}$ which satisfy the three equations when $N=0$ become \emph{infinite}.

Thus, finally, we have arrived at a clear and complete view of the relation of the particular to the general resultant.

The general resultant may be zero, in which case the particular resultant is something altogether different from an ordinary resultant; or the particular resultant may be a root of the general resultant, or it may be more generally the product of powers of the simple factors, which enter into the composition of the general resultant; or lastly, it may be an incomplete resultant, the factors wanting to make it complete being such as when equated to zero, will enable the components of the resultant to coexist, but not for other than infinite values of certain of the ratios existing between the variables.

Without for the present further enlarging on the hitherto unexplored and highly interesting theory of Particular Resultants, I will content myself with stating one beautiful and general theorem relating to them; to wit, ``if $F=0$, $G=0$, \&c. be a given system of equations with the coefficients left general, and $R$ be the resultant of $F,G$, \&c., and if now the coefficients in $F,G$ be so taken that $R$ comes to contain as a factor or be coincident with $R'^m$, then will $R'=0$ indicate that (when the coefficients are so taken as above supposed) $F=0$, $G=0$, \&c. will be capable of being satisfied, not, as in general, by one only, but by $m$ distinct systems of values of the variables in $F,G$, \&c., subject of course to the possibility, in special cases, of certain of the systems becoming multiple coincident systems.''

I pass on now to the more recondite and interesting theory of the resultant of Ternary Aggregative Functions, that is to say, functions of the form
\[
F_m(x,y,z)+F_{m-\iota}(x,y,z)t^\iota+\&c.\cdots+F_{m-(\iota)}(x,y,z)t^{(\iota)},
\]
which will be seen to admit of some remarkable applications to the theory of reciprocal polars.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{41}{1851}{On a Remarkable Discovery in the Theory of Canonical Forms and of Hyperdeterminants}
\PaperTitle{\NFolio{S}{265}On a Remarkable Discovery in the Theory of Canonical Forms and of Hyperdeterminants}\SourceLine{Philosophical Magazine, II. (1851), pp.~391--410}

\textsc{In} a recently printed continuation of a paper which appeared in the \emph{Cambridge and Dublin Mathematical Journal}, I published a complete solution of the following problem. A homogeneous function of $x,y$ of the degree $2n+1$ being given, required to represent it as the sum of $n+1$ powers of linear functions of $x,y$. I shall prepare the way for the more remarkable investigations which form the proper object of this paper, by giving a new and more simple solution of this linear transformation.

Let the given function be
\[
a_0x^{2n+1}+(2n+1)a_1x^{2n}y+\tfrac12(2n+1)(2n)a_2x^{2n-1}y^2+\cdots+a_{2n+1}y^{2n+1},
\]
and suppose that this is identical with
\[
(p_1x+q_1y)^{2n+1}+(p_2x+q_2y)^{2n+1}+\&c.+(p_{n+1}x+q_{n+1}y)^{2n+1}.
\]

The problem is evidently possible and definite, there being $2n+2$ equations to be satisfied, and $(2n+2)$ quantities $p_1,q_1$, \&c. for satisfying the same.

In order to effect the solution, let
\[
q_1=p_1\lambda_1,
\qquad
q_2=p_2\lambda_2,
\qquad
\&c.=\&c.,
\qquad
q_{n+1}=p_{n+1}\lambda_{n+1},
\]
\NFolio{S}{266}we have then
\[
\begin{aligned}
p_1^{2n+1}+p_2^{2n+1}+\cdots+p_{n+1}^{2n+1}&=a_0,\\
p_1^{2n+1}\lambda_1+p_2^{2n+1}\lambda_2+\cdots+p_{n+1}^{2n+1}\lambda_{n+1}&=a_1,\\
p_1^{2n+1}\lambda_1^2+p_2^{2n+1}\lambda_2^2+\cdots+p_{n+1}^{2n+1}\lambda_{n+1}^2&=a_2,\\
&\cdots\cdots\cdots\cdots\\
p_1^{2n+1}\lambda_1^n+p_2^{2n+1}\lambda_2^n+\cdots+p_{n+1}^{2n+1}\lambda_{n+1}^n&=a_n,\\
p_1^{2n+1}\lambda_1^{n+1}+p_2^{2n+1}\lambda_2^{n+1}+\cdots+p_{n+1}^{2n+1}\lambda_{n+1}^{n+1}&=a_{n+1},\\
&\cdots\cdots\cdots\cdots\\
p_1^{2n+1}\lambda_1^{2n+1}+p_2^{2n+1}\lambda_2^{2n+1}+\cdots+p_{n+1}^{2n+1}\lambda_{n+1}^{2n+1}&=a_{2n+1}.
\end{aligned}
\]

Eliminate $p_1,p_2\ldots p_{n+1}$ between the 1st, 2nd, 3rd \ldots $(n+2)$th equations, and it is easily seen that we obtain
\[
a_{n+1}-a_n\Sigma\lambda_1+a_{n-1}\Sigma\lambda_1\lambda_2\cdots\pm a_0\lambda_1\lambda_2\cdots\lambda_{n+1}=0.
\]

Again, eliminating in like manner $p_1^{2n+1}\lambda_1,p_2^{2n+1}\lambda_2\ldots p_{n+1}^{2n+1}\lambda_{n+1}$ between the 2nd, 3rd \ldots $(n+3)$th equations, we obtain
\[
a_{n+2}-a_{n+1}\Sigma\lambda_1+\cdots\mp a_1\lambda_1\lambda_2\cdots\lambda_{n+1}=0;
\]
and proceeding in the same way until we come to the combination of the $(n+1)$th \ldots $(2n+2)$th equations, and writing
\[
\Sigma\lambda_1=s_1,
\qquad
\Sigma\lambda_1\lambda_2=s_2,
\qquad
\cdots,
\qquad
\lambda_1\lambda_2\cdots\lambda_{n+1}=s_{n+1},
\]
we find
\[
\begin{aligned}
a_{n+1}-a_ns_1+a_{n-1}s_2\cdots\pm a_0s_{n+1}&=0,\\
a_{n+2}-a_{n+1}s_1+a_ns_2\cdots\mp a_1s_{n+1}&=0,\\
a_{n+3}-a_{n+2}s_1+a_{n+1}s_2\cdots\pm a_2s_{n+1}&=0,\\
&\cdots\cdots\cdots\cdots\\
a_{2n+1}-a_{2n}s_1+a_{2n-1}s_2\cdots+a_ns_{n+1}&=0\footnotemark.
\end{aligned}
\]
\footnotetext{These equations in their simplified form arise from the ordinary result of elimination, in this case containing as a factor the product of the differences of the quantities $\lambda_1,\lambda_2,\ldots\lambda_{n+1}$.}
Hence it is obvious that
\[
(x+\lambda_1y)(x+\lambda_2y)\cdots(x+\lambda_{n+1}y)
\]
is a constant multiple of the determinant
\[
.
\]
\NFolio{S}{267}Hence $\lambda_1,\lambda_2\ldots\lambda_{n+1}$ are known, and consequently
\[
p_1,p_2\ldots p_{n+1},\quad q_1,q_2\ldots q_{n+1}
\]
are known, by the solution of an equation of the $(n+1)$th degree.

Thus suppose the given function to be
\[
\begin{aligned}
F&=ax^5+5bx^4y+10cx^3y^2+10dx^2y^3+5exy^4+10fy^5\Sic{71}\\
&=(p_1x+q_1y)^5+(p_2x+q_2y)^5+(p_3x+q_3y)^5,
\end{aligned}
\]
we shall have, by an easy inference from what has preceded,
\[
(p_1x+q_1y)(p_2x+q_2y)(p_3x+q_3y)
\]
equal to a numerical multiple of the determinant
\[
%
.
\]

The solution of the problem given by me in the paper before alluded to presents itself under an \emph{apparently} different and rather less simple form. Thus, in the case in question, we shall find according to that solution,
\[
(p_1x+q_1y)(p_2x+q_2y)(p_3x+q_3y)
\]
equal to a numerical multiple of the determinant
\[
%
.
\]

The two determinants, however, are in fact identical, as is easily verified, for the coefficients of $x^3$ and $y^3$ are manifestly alike; and the coefficient of $x^2y$ in the second form will be made up of the three determinants,
\[
%
,
\]
of which the latter two vanish, and the first is identical with the coefficient of $x^2y$ in the first solution. The same thing is obviously true in regard of the coefficients of $xy^2$ in the two forms, and a like method may be applied to show that in all cases the determinant above given is identical with the determinant of my former paper, namely
\[
%
.
\]

\NFolio{S}{268}Thus, then, we see that for odd-degreed functions, the reduction to their canonical form of the sum of $(n+1)$ powers depends upon the solution of one single equation of the $(n+1)$th degree, and can never be effected in more than one way.

This new form of the resolving determinant affords a beautiful criterion for a function of $x,y$ of the degree $2n+1$ being composed of $n$ instead of, as in general, $(n+1)$ powers. In order that this may be the case, it is obvious that two conditions must be satisfied; but I pointed out in my supplemental paper on canonical forms, that all the coefficients of the resolving determinant must vanish, which appears to give far too many conditions. Thus, suppose we have
\[
ax^7+7bx^6y+21cx^5y^2+35dx^4y^3+35ex^3y^4+21fx^2y^5+7gxy^6+hy^7.
\]

The conditions of catalecticism, that is, of its being expressible under the form of the sum of three (instead of, as in general, four) seventh powers, requires that all the coefficients of the different powers of $x$ and $y$ must vanish in the determinant
\[
\begin{vmatrix}
y^4&-y^3x&y^2x^2&-yx^3&x^4\\
a&b&c&d&e\\
b&c&d&e&f\\
c&d&e&f&g\\
d&e&f&g&h
\end{vmatrix};
\]
in other words, we must have five determinants,
\[
\begin{vmatrix}a&b&c&d\\ b&c&d&e\\ c&d&e&f\\ d&e&f&g\end{vmatrix},\quad
\begin{vmatrix}a&c&d&e\\ b&d&e&f\\ c&e&f&g\\ d&f&g&h\end{vmatrix},\quad
\begin{vmatrix}a&b&c&e\\ b&c&d&f\\ c&d&e&g\\ d&e&f&h\end{vmatrix},
\]
\[
\begin{vmatrix}a&b&d&e\\ b&c&e&f\\ c&d&f&g\\ d&e&g&h\end{vmatrix},\quad
\begin{vmatrix}b&c&d&e\\ c&d&e&f\\ d&e&f&g\\ e&f&g&h\end{vmatrix},
\]
all separately zero. But by my homaloidal law, all these five equations amount only to $(5-4)(5-3)$, that is, to 2. I may notice here, that a theorem substantially identical with this law, and another absolutely identical with the theorem of compound determinants given by me in this \emph{Magazine}, and afterwards generalized in a paper also published in this \emph{Magazine}, entitled
\NFolio{S}{269}``On the Relations between the Minor Determinants of Linearly Equivalent Quadratic Forms,'' have been subsequently published as original in a recent number of M. Liouville's journal.

The general condition of mere singularity, as distinguished from catalecticism, that is, of the function of the degree $2n+1$, being incapable of being expressed as the sum of $n+1$ powers, is that the resolving resultant shall have two equal roots; in other words, that its determinant shall be zero.

Mr Cayley has pointed out to me a very elegant mode of identifying the two forms of the resolving resultant, which I have much pleasure in subjoining. Take as the example a function of the fifth degree, we have by the multiplication of determinants,
\[
\left|\begin{array}{rrrr}
y^3&-y^2x&yx^2&-x^3\\
a&b&c&d\\
b&c&d&e\\
c&d&e&f
\end{array}\right|
\times
\left|\begin{array}{rrrr}
1&0&0&0\\
x&y&0&0\\
0&x&y&0\\
0&0&x&y
\end{array}\right|
=
\left|\begin{array}{rrrr}
y^3&a&b&c\\
0&ax+by&bx+cy&cx+dy\\
0&bx+cy&cx+dy&dx+ey\\
0&cx+dy&dx+ey&ex+fy
\end{array}\right|,
\]
which dividing out each side of the equation by $y^3$, immediately gives the identity required, and the method is obviously general.

Turn we now to consider the mode of reducing a biquadratic function of two letters to its canonical form, \emph{videlicet}
\[
(fx+gy)^4+(hx+ky)^4+6m(fx+gy)^2(hx+ky)^2.
\]
Let the given function be written
\[
ax^4+4bx^3y+6cx^2y^2+4dxy^3+ey^4.
\]
Let
\[
g=f\lambda_1,\quad k=h\lambda_2,\quad mf^2h^2=\mu,\quad
\lambda_1+\lambda_2=s_1,\quad \lambda_1\lambda_2=s_2,
\]
then we have
\[
\begin{aligned}
f^4+h^4+6\mu&=a,\\
4f^4\lambda_1+4h^4\lambda_2+6\mu(2s_1)&=4b,\\
6f^4\lambda_1^2+6h^4\lambda_2^2+6\mu(s_1^2+2s_2)&=6c,\\
4f^4\lambda_1^3+4h^4\lambda_2^3+6\mu(2s_1s_2)&=4d,\\
f^4\lambda_1^4+h^4\lambda_2^4+6\mu s_2^2&=e.
\end{aligned}
\]
\NFolio{S}{270}Eliminating $f$ and $h$ between the first, second and third; the second, third and fourth; and the third, fourth and fifth equations successively, we obtain
\[
\begin{aligned}
as_2-bs_1+c-\mu(8s_2-2s_1^2)&=0,\\
bs_2-cs_1+d-\mu(4s_1s_2-s_1^3)&=0,\\
cs_2-ds_1+e-\mu(8s_2^2-2s_1^2s_2)&=0.
\end{aligned}
\]
Let now
\[
(2s_1^2-8s_2)\mu=\nu,
\]
and we shall have
\[
\begin{aligned}
as_2-bs_1+(c+\nu)&=0,\\
bs_2-\left(c-\frac{\nu}{2}\right)s_1+d&=0,\\
(c+\nu)s_2-ds_1+e&=0.
\end{aligned}
\]
Hence $\nu$ will be found from the cubic equation
\[
\left|\begin{array}{ccc}
a&b&c+\nu\\
2b&2c-\nu&2d\\
c+\nu&d&e
\end{array}\right|=0,
\]
that is,
\[
\nu^3-\nu(ae-4bd+3c^2)+
\left|\begin{array}{ccc}
a&b&c\\
b&c&d\\
c&d&e
\end{array}\right|=0,
\]
in which equation it will not fail to be noticed that the coefficient of $\nu^2$ is zero, and the remaining coefficients are the two well-known hyperdeterminants, or, as I propose henceforth to call them, the two Invariants of the form
\[
ax^4+4bx^3y+6cx^2y^2+4dxy^3+ey^4;
\]
be it also further remarked that
\[
\nu=8\left(\frac14s_1^2-s_2\right)\mu,
\]
in which equation the coefficient of $8\mu$ is the Determinant or Invariant of
\[
x^2+s_1xy+s_2y^2.
\]
When $\nu$ is thus found, $s_1$, $s_2$, and $\mu$, being given by the equations in terms of $\nu$, are known, and by the solution of a quadratic $\lambda_1,\lambda_2$ become known in terms of $s_1,s_2$, and $f,h$ in terms of $\lambda_1,\lambda_2,\mu$, and the problem is completely determined. The most symmetrical mode of stating this method of solution is to suppose the given function thrown under the form
\[
(fx+gy)^4+(f_1x+g_1y)^4+6\varepsilon(fx+gy)^2(f_1x+g_1y)^2.
\]
Then writing
\[
(fx+gy)(f_1x+g_1y)=Lx^2+Mxy+Ny^2,
\]
\NFolio{S}{271}$-\nu$, the quantity to be found by the solution of the cubic last given, becomes
\[
8\varepsilon\left(LN-\frac{M^2}{4}\right).
\]

I shall now proceed to apply the same method to the reduction of the function
\[
a_0x^8+8a_1x^7y+28a_2x^6y^2+56a_3x^5y^3+70a_4x^4y^4+56a_5x^3y^5
+28a_6x^2y^6+8a_7xy^7+a_8y^8,
\]
under the form of
\[
\begin{aligned}
&(p_1x+q_1y)^8+(p_2x+q_2y)^8+(p_3x+q_3y)^8+(p_4x+q_4y)^8\\
&\quad +70\varepsilon(p_1x+q_1y)^2(p_2x+q_2y)^2(p_3x+q_3y)^2(p_4x+q_4y)^2.
\end{aligned}
\]
It will be convenient to begin, as in the last case, by taking
\[
q_1=p_1\lambda_1,\quad q_2=p_2\lambda_2,\quad q_3=p_3\lambda_3,\quad q_4=p_4\lambda_4,\qquad
\varepsilon p_1^2p_2^2p_3^2p_4^2=m,
\]
and
\[
(x+\lambda_1y)(x+\lambda_2y)(x+\lambda_3y)(x+\lambda_4y)
=x^4+s_1x^3y+s_2x^2y^2+s_3xy^3+s_4y^4=U,
\]
we shall then have nine equations for determining the nine unknown quantities of the general form
\[
p_1^8\lambda_1^\iota+p_2^8\lambda_2^\iota+p_3^8\lambda_3^\iota+p_4^8\lambda_4^\iota+M_\iota m=a_\iota,
\]
where $\iota$ has all values from 0 to 8 inclusive, and where
\[
M_\iota=70\cdot\frac{1\cdot2\cdots\iota\cdot1\cdot2\cdots(8-\iota)}{1\cdot2\cdots8}
\]
multiplied into the coefficient of $y^\iota x^{8-\iota}$ in $U^2$.

Taking these nine equations in consecutive fives, beginning with the first, second, third, fourth, fifth, and ending with the fifth, sixth, seventh, eighth, ninth, we obtain the five equations following:---
\[
\begin{aligned}
a_0s_4-a_1s_3+a_2s_2-a_3s_1+a_4s_0-mN_1&=0,\\
a_1s_4-a_2s_3+a_3s_2-a_4s_1+a_5s_0-mN_2&=0,\\
a_2s_4-a_3s_3+a_4s_2-a_5s_1+a_6s_0-mN_3&=0,\\
a_3s_4-a_4s_3+a_5s_2-a_6s_1+a_7s_0-mN_4&=0,\\
a_4s_4-a_5s_3+a_6s_2-a_7s_1+a_8s_0-mN_5&=0,
\end{aligned}
\]
where
\[
\begin{aligned}
N_1&=M_0s_4-M_1s_3+M_2s_2-M_3s_1+M_4,\\
N_2&=M_1s_4-M_2s_3+M_3s_2-M_4s_1+M_5,\\
N_3&=M_2s_4-M_3s_3+M_4s_2-M_5s_1+M_6,\\
N_4&=M_3s_4-M_4s_3+M_5s_2-M_6s_1+M_7,\\
N_5&=M_4s_4-M_5s_3+M_6s_2-M_7s_1+M_8.
\end{aligned}
\]
\NFolio{S}{272}Developing now $U^2$, we have
\[
\begin{gathered}
M_0=70,\quad M_1=\frac{35}{2}s_1,\quad
M_2=5s_2+\frac52s_1^2,\quad
M_3=\frac52s_3+\frac52s_1s_2,\\
M_4=2s_4+2s_1s_3+s_2^2,\quad
M_5=\frac52s_1s_4+\frac52s_2s_3,\quad
M_6=5s_2s_4+\frac52s_3^2,\\
M_7=\frac{35}{2}s_3s_4,\quad M_8=70s_4^2.
\end{gathered}
\]
Hence
\[
\begin{aligned}
N_1&=72s_4-18s_1s_3+6s_2^2,\\
N_2&=18s_1s_4-\frac92s_1^2s_3+\frac32s_1s_2^2,\\
N_3&=12s_2s_4-3s_1s_2s_3+s_2^3,\\
N_4&=18s_3s_4-\frac92s_1s_3^2+\frac32s_2^2s_3,\\
N_5&=72s_4^2-18s_1s_3s_4+6s_2^2s_4.
\end{aligned}
\]
Hence we have
\[
N_1=72I,\quad N_2=72I\frac{s_1}{4},\quad N_3=72I\frac{s_2}{6},\quad N_4=72I\frac{s_3}{4},\quad N_5=72Is_4,
\]
where it will be observed that $I$ is the quadratic invariant of $U$.

Making now
\[
72mI=\nu,
\]
we shall have the five following equations:---
\[
\begin{aligned}
a_0s_4-a_1s_3+a_2s_2-a_3s_1+(a_4-\nu)&=0,\\
a_1s_4-a_2s_3+a_3s_2-\left(a_4+\frac{\nu}{4}\right)s_1+a_5&=0,\\
a_2s_4-a_3s_3+\left(a_4-\frac{\nu}{6}\right)s_2-a_5s_1+a_6&=0,\\
a_3s_4-\left(a_4+\frac{\nu}{4}\right)s_3+a_5s_2-a_6s_1+a_7&=0,\\
(a_4-\nu)s_4+a_5s_3-a_6s_2-a_7s_1+a_8&=0\Sic{72};
\end{aligned}
\]
so that the problem reduces itself to finding $\nu$, which is found from the equation of the fifth degree:---
\[
\left|\begin{array}{ccccc}
a_0&a_1&a_2&a_3&a_4-\nu\\[4pt]
a_1&a_2&a_3&a_4+\frac{\nu}{4}&a_5\\[4pt]
a_2&a_3&a_4-\frac{\nu}{6}&a_5&a_6\\[4pt]
a_3&a_4+\frac{\nu}{4}&a_5&a_6&a_7\\[4pt]
a_4-\nu&a_5&a_6&a_7&a_8
\end{array}\right|=0,
\]
\NFolio{S}{273}$\nu$, it will be observed, being 72 times the quadratic invariant of
\[
(p_1x+q_1y)(p_2x+q_2y)(p_3x+q_3y)(p_4x+q_4y),
\]
the function being supposed to be thrown under the form of
\[
\Sigma(p_1x+q_1y)^8+70\varepsilon(p_1x+q_1y)^2(p_2x+q_2y)^2(p_3x+q_3y)^2(p_4x+q_4y)^2.
\]
It is obvious that in the equation for finding $\nu$, all the coefficients being functions of the invariable quantities $p_1,q_1$, \&c., and $\varepsilon$, must be themselves invariants of the given function; so that the determinant last given will present under one point of view four out of the six invariants belonging to a function of the eighth degree, and these four will be of the degrees 2, 3, 4, 5 respectively\footnote{The reasoning in this paragraph seems of doubtful conclusiveness. It may be accepted, however, as a fact of observation confirmed and generalized by the subsequent theorem, that the coefficients are invariants.}.

I shall now proceed to generalize this remarkable law, and to demonstrate the existence and mode of finding $2n$ consecutively-degreed independent invariants of any homogeneous function of the degree $4n$, and of $n+1$ consecutively-even-degreed independent invariants of any homogeneous function of the degree $4n+2$; a result, whether we look to the fact of such invariants existing, or to the simplicity of the formula for obtaining them, equally unexpected and important, and tending to clear up some of the most obscure, and at the same time interesting points in this great theory of algebraical transformations.

In the first place, let me recall to my readers in the simplest form what is meant by an invariant\footnote{\emph{Olim}, Hyperdeterminant, Constant derivative.} of a homogeneous function, say of two variables $x$ and $y$. If the coefficients of the function $f(x,y)$ be called $a,b,c\ldots l$, and if when for $x$ we put $lx+my$, and for $y$, $nx+py$, where $lp-mn=1$, the coefficients of the corresponding terms become $a',b'\ldots l'$; and if
\[
I(a,b\ldots l)=I(a',b'\ldots l'),
\]
then $I$ is defined to be an invariant of $f$.

Let now $f(x,y)$ be a homogeneous function in $x,y$ of the $2\iota$th degree, and write
\[
\left(\xi\frac{d}{dx}+\eta\frac{d}{dy}\right)^\iota f(x,y)+\lambda(\eta x-\xi y)^\iota=P,
\]
\[
\left(\xi\frac{d}{dx}+\eta\frac{d}{dy}\right)^\iota f(lx+my,nx+py)+\lambda(\eta x-\xi y)^\iota=P',
\]
where $\xi$ and $\eta$ are independent of $x,y$, and $lp-mn=1$.

Let
\[
x'=lx+my,\qquad y'=nx+py,
\]
then
\[
\xi\frac{d}{dx}+\eta\frac{d}{dy}
=\xi\frac{dx'}{dx}\frac{d}{dx'}+\xi\frac{dy'}{dx}\frac{d}{dy'}
+\eta\frac{dx'}{dy}\frac{d}{dx'}+\eta\frac{dy'}{dy}\frac{d}{dy'},
\]
\NFolio{S}{274}and if we now write
\[
l\xi+m\eta=\xi',\qquad n\xi+p\eta=\eta',
\]
we find
\[
\xi\frac{d}{dx}+\eta\frac{d}{dy}
=\xi'\frac{d}{dx'}+\eta'\frac{d}{dy'}.
\]

Again, from the equations between $x',y',x,y$, we find
\[
x=\frac{px'-my'}{pl-mn}=px'-my',
\qquad
y=\frac{ly'-nx'}{pl-mn}=ly'-nx';
\]
therefore
\[
\eta x-\xi y=(p\eta+n\xi)x'-(m\eta+l\xi)y'=\eta'x'-\xi'y'.
\]
Hence
\[
P'=\left(\xi'\frac{d}{dx'}+\eta'\frac{d}{dy'}\right)^\iota f(x',y')+\lambda(\eta'x'-\xi'y')^\iota.
\]

Again,
\[
\frac{d}{d\xi}=l\frac{d}{d\xi'}+n\frac{d}{d\eta'},\qquad
\frac{d}{d\eta}=m\frac{d}{d\xi'}+p\frac{d}{d\eta'}.
\]
Hence
\[
\begin{aligned}
\left(\frac{d}{d\xi}\right)^\iota P'
&=l^\iota\left(\frac{d}{d\xi'}\right)^\iota P'
+\iota l^{\iota-1}n\left(\frac{d}{d\xi'}\right)^{\iota-1}\frac{d}{d\eta'}P'
+\&c.+n^\iota\left(\frac{d}{d\eta'}\right)^\iota P',\\
\left(\frac{d}{d\xi}\right)^{\iota-1}\frac{d}{d\eta}P'
&=l^{\iota-1}m\left(\frac{d}{d\xi'}\right)^\iota P'
+\{l^{\iota-1}p+(\iota-1)l^{\iota-2}mn\}
\left(\frac{d}{d\xi'}\right)^{\iota-1}\frac{d}{d\eta'}P'\\
&\quad+\&c.
+n^{\iota-1}p\left(\frac{d}{d\eta'}\right)^\iota P',
\end{aligned}
\]
\[
\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots
\]
\[
\left(\frac{d}{d\eta}\right)^\iota P'
=m^\iota\left(\frac{d}{d\xi'}\right)^\iota P'
+\iota m^{\iota-1}p\left(\frac{d}{d\xi'}\right)^{\iota-1}\frac{d}{d\eta'}P
+\&c\Sic{73}.+p^\iota\left(\frac{d}{d\eta'}\right)^\iota P'.
\]

But $P'$ being of $\iota$ dimensions in $\xi'$ and $\eta'$, and also in $x$ and $y$, each of the equations above written will be of $\iota$ dimensions in $x$ and $y$, and of no dimensions in $\xi',\eta'$; in fact, the successive terms of the right-hand members of the above $\iota+1$ equations will be multiples of the $(\iota+1)$ quantities
\[
(x')^\iota,\quad (x')^{\iota-1}y',\quad (x')^{\iota-2}y'^\iota\Sic{74}\ldots (y')^\iota.
\]
Consequently a linear resultant may be taken of
\[
\left(\frac{d}{d\xi}\right)^\iota P',\quad
\left(\frac{d}{d\xi}\right)^{\iota-1}\frac{d}{d\eta}P'\ldots
\left(\frac{d}{d\eta}\right)^\iota P',
\]
treating $x'^\iota,x'^{\iota-1}y'\ldots y'^\iota$ as independent, and as quantities to be eliminated; and this, according to a well-known principle of elimination, will prove
\NFolio{S}{275}the linear resultant of the foregoing equations to be equal to the linear resultant of
\[
\left(\frac{d}{d\xi'}\right)^\iota P',\quad
\left(\frac{d}{d\xi'}\right)^{\iota-1}\frac{d}{d\eta'}P'\ldots
\left(\frac{d}{d\eta'}\right)^\iota P',
\]
multiplied by the determinant
\[
\left|\begin{array}{ccccc}
l^\iota&\iota nl^{\iota-1}&\frac12\iota(\iota-1)n^\iota l^{\iota-2}&\cdots&n^\iota\\[4pt]
l^{\iota-1}m&l^{\iota-1}p+(\iota-1)mnl^{\iota-2}& &\cdots&n^{\iota-1}p\\[4pt]
\cdots&\cdots&\cdots&\cdots&\cdots\\[4pt]
m^\iota&\iota m^{\iota-1}p&\frac12\iota(\iota-1)m^\iota p^{\iota-2}&\cdots&p^\iota
\end{array}\right|\Sic{75}\Sic{76}.
\]

This last written determinant may be shown from the method of its formation to be equal to $(lp-mn)^{\frac{\iota(\iota+1)}2}$, that is, to unity, because $lp-mn=1$. Again, since
\[
x'^\iota=l^\iota x^\iota+\iota l^{\iota-1}mx^{\iota-1}y+\&c.+m^\iota y^\iota,
\]
\[
x'^{\iota-1}y'=l^{\iota-1}nx^\iota+(l^{\iota-1}n+(\iota-1)l^{\iota-2}mn)x^{\iota-1}y\Sic{77}+\&c.+m^{\iota-1}py^\iota,
\]
\[
\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots
\]
\[
y'^\iota=n^\iota x^\iota+\iota n^{\iota-1}px^{\iota-1}y+\cdots+p^\iota y^\iota,
\]
the resultant of
\[
\left(\frac{d}{d\xi}\right)^\iota P'\ldots
\left(\frac{d}{d\eta}\right)^\iota P',
\]
obtained by treating $x^\iota,x^{\iota-1}y\ldots y^\iota$ as the eliminables, will be equal to the resultant of the same functions when $x'^\iota,x'^{\iota-1}y'\ldots y'^\iota$ are taken as the eliminables\footnote{For the statement of the general principle of the change of the variables of elimination, see my paper in the March Number, 1851, of the \emph{Camb. and Dub. Math. Jour.}.} multiplied by a power of the determinant
\[
\left|\begin{array}{cccc}
l^\iota&\cdots&m^\iota\\
l^{\iota-1}n&\cdots&m^{\iota-1}p\\
\cdots&\cdots&\cdots\\
n^\iota&\cdots&p^\iota
\end{array}\right|,
\]
which determinant, like the last, is unity. Thus, then, we have succeeded in showing that the resultant obtained by eliminating $x^\iota,x^{\iota-1}y\ldots y^\iota$ between
\[
\left(\frac{d}{d\xi}\right)^\iota P',\quad
\left(\frac{d}{d\xi}\right)^{\iota-1}\frac{d}{d\eta}P'\ldots
\left(\frac{d}{d\eta}\right)^\iota P'
\]
is equal to the resultant obtained by eliminating $(x')^\iota,x'^{\iota-1}y'\ldots y'^\iota$ between
\[
\left(\frac{d}{d\xi'}\right)^\iota P',\quad
\left(\frac{d}{d\xi'}\right)^{\iota-1}\frac{d}{d\eta'}P'\ldots
\left(\frac{d}{d\eta'}\right)^\iota P';
\]
\NFolio{S}{276}or, which is evidently the same thing, the resultant obtained by eliminating $x^\iota,x^{\iota-1}y\ldots y^\iota$ between
\[
\left(\frac{d}{d\xi}\right)^\iota P,\quad
\left(\frac{d}{d\xi}\right)^{\iota-1}\frac{d}{d\eta}P\ldots
\left(\frac{d}{d\eta}\right)^\iota P;
\]
that is to say, this last resultant remains absolutely unaltered in value when for $x,y$ we write respectively
\[
lx+my,\qquad nx+py,
\]
provided that $lp-mn=1$.

Hence by definition this resultant is an invariant $f(x,y)$\Sic{78}, and $\lambda$ being arbitrary, all the separate coefficients of the powers of $\lambda$ in this resultant must also be invariants. I proceed to express this resultant in terms of $\lambda$ and the coefficients of $(x,y)$. Let $\varpi=1\cdot2\cdot3\cdots\iota$ and
\[
\begin{aligned}
\frac1\varpi\left(\frac{d}{d\xi}\right)^\iota P
&=\left(\frac{d}{dx}\right)^\iota f+\lambda(-y)^\iota=E_1,\\
\frac1\varpi\left(\frac{d}{d\xi}\right)^{\iota-1}\frac{d}{d\eta}P
&=\left(\frac{d}{dx}\right)^{\iota-1}\frac{d}{dy}f+\lambda(-y)^{\iota-1}x=E_2,\\
\frac1\varpi\left(\frac{d}{d\xi}\right)^{\iota-2}\left(\frac{d}{d\eta}\right)^2P
&=\left(\frac{d}{dx}\right)^{\iota-2}\left(\frac{d}{dy}\right)^2f+\lambda(-y)^{\iota-2}x^2=E_3,\\
&\cdots\cdots\cdots\cdots\\
\frac1\varpi\left(\frac{d}{d\eta}\right)^\iota P
&=\left(\frac{d}{dy}\right)^\iota f+\lambda x^\iota=E_{\iota+1};
\end{aligned}
\]
and
\[
f(x,y)=a_0x^{2\iota}+2\iota a_1x^{2\iota-1}y+\frac12(2\iota)(2\iota-1)a_2x^{2\iota-2}y^2+\&c.+a_{2\iota}y^{2\iota}.
\]
We find, writing $\sigma\lambda$ for $\lambda$, where $\sigma=2\iota(2\iota-1)\cdots(\iota+1)$,
\[
\begin{aligned}
\frac1\sigma E_1&=a_0x^\iota+\iota a_1x^{\iota-1}y+\frac12\iota(\iota-1)a_2x^{\iota-2}y^2\ldots\\
&\quad+\frac12\iota(\iota-1)a_{\iota-2}x^2y^{\iota-2}+\iota a_{\iota-1}xy^{\iota-1}+a_\iota y^\iota+\lambda(-y)^\iota,\\
\frac1\sigma E_2&=a_1x^\iota+\iota a_2x^{\iota-1}y+\frac12\iota(\iota-1)a_3x^{\iota-2}y^2\ldots\\
&\quad+\frac12\iota(\iota-1)a_{\iota-1}x^2y^{\iota-2}+\iota a_\iota xy^{\iota-1}+a_{\iota+1}y^\iota+\lambda(-y)^{\iota-1}x,\\
\frac1\sigma E_3&=a_2x^\iota+\iota a_3x^{\iota-1}y\ldots\\
&\quad+\frac12\iota(\iota-1)a_\iota x^2y^{\iota-2}+\iota a_{\iota+1}xy^{\iota-1}+a_{\iota+2}y^\iota+\lambda(-y)^{\iota-2}x^2,\\
&\cdots\cdots\cdots\cdots\\
\frac1\sigma E_{\iota+1}&=a_\iota x^\iota+\&c.+\lambda x^\iota;
\end{aligned}
\]
\NFolio{S}{277}accordingly, by eliminating
\[
x^\iota,\quad \iota x^{\iota-1}y,\quad \frac12\iota(\iota-1)x^{\iota-2}y^2\ldots y^\iota,
\]
we obtain as the required resultant\footnotemark,
\[
\left|\begin{array}{ccccc}
a_\iota\pm\lambda&a_{\iota-1}&a_{\iota-2}&\cdots&a_0\\[4pt]
a_{\iota+1}&a_\iota\mp\frac{\lambda}{\iota}&a_{\iota-1}&\cdots&a_1\\[4pt]
a_{\iota+2}&a_{\iota+1}&a_\iota\pm\frac{\lambda}{\frac12\iota(\iota-1)}&\cdots&a_2\\[4pt]
\cdots&\cdots&\cdots&\cdots&\cdots\\[4pt]
a_{2\iota}&a_{2\iota-1}&\cdots&\cdots&a_\iota+\lambda
\end{array}\right|.
\]
\footnotetext{Mr Cayley has made the valuable observation, that $\lambda$ (given by equating to zero the above determinant) may be defined by means of the equation
\[
\left(\frac{d}{dx}\frac{d}{d\eta}-\frac{d}{dy}\frac{d}{d\xi}\right)^\iota
\{f(x,y)\times\phi(\xi,\eta)\}=\lambda\phi(x,y),
\]
$\phi$ being itself a certain rational integral form of a function of the $\iota$th degree, the ratio of whose coefficients would be given by virtue of the above equations as functions of $\lambda$ and the coefficients of $f(x,y)$.}
Inasmuch as all the coefficients of $\lambda$ in this expression are invariants of $f(x,y)$, and there are no invariants of the first order, it is clear that the coefficient of $\lambda^\iota$ must be always zero, which is easily verified.

Again, if $\iota$ is odd, the determinant remains unaltered if we write $-\lambda$ for $\lambda$; hence when $f(x,y)$ is of the degree $4\varepsilon+2$, all the coefficients of the odd powers of $\lambda$ disappear. Thus, then, our theorem at once demonstrates that a function of $x,y$ of the degree $4\varepsilon$ has $2\varepsilon$ invariants of all degrees from 2 up to $2\varepsilon+1$ inclusive, and that a function of $x,y$ of the degree $4\varepsilon+2$ has $\varepsilon+1$ invariants whose degrees correspond to all the even numbers in the series from 2 to $2\varepsilon+2$.

But in order that the proposition, as above stated, may be understood in its full import and value, it is necessary to show that these invariants are independent of one another, which is usually a most troublesome and difficult task in inquiries of this description, but which the peculiar form of our grand determinant enables us to accomplish with extraordinary facility. In order to make the spirit of the demonstration more apparent, take the case of a function of the twelfth degree, whose coefficients, divided by the successive binomial numbers $1,12,\frac{12\cdot11}{2}$, \&c. may be called
\[
a,b,c,d,e,f,g,h,i,j,k,l,m.
\]
\NFolio{S}{278}Our grand determinant then takes the form
\[
\left|\begin{array}{ccccccc}
g+\lambda&f&e&d&c&b&a\\[4pt]
h&g-\frac{\lambda}{6}&f&e&d&c&b\\[4pt]
i&h&g+\frac{\lambda}{15}&f&e&d&c\\[4pt]
j&i&h&g-\frac{\lambda}{20}&f&e&d\\[4pt]
k&j&i&h&g+\frac{\lambda}{15}&f&e\\[4pt]
l&k&j&i&h&g-\frac{\lambda}{6}&f\\[4pt]
m&l&k&j&i&h&g+\lambda
\end{array}\right|.
\]
Here it will be observed that
\[
\begin{array}{rcl}
a\text{ and }m&\text{appear only}&1\text{ time.}\\
b\text{ and }l&\cdots&2\text{ times.}\\
c\text{ and }k&\cdots&3\text{ \ldots}\\
d\text{ and }j&\cdots&4\text{ \ldots}\\
e\text{ and }i&\cdots&5\text{ \ldots}\\
f\text{ and }h&\cdots&6\text{ \ldots}\\
g&\cdots&7\text{ \ldots}
\end{array}
\]
Let now the coefficients be called
\[
H_2,\ H_3,\ H_4,\ H_5,\ H_6,\ H_7,
\]
$H_2$ and $H_3$ manifestly are independent.

Again, if possible, let $H_4=pH_2^2$, then $a$ and $m$ would appear twice in $H_4$, contrary to the rule.

Hence $H_4$ is independent of $H_2,H_3$.

For a similar reason $H_5$ cannot depend on $H_2,H_3$.

Again, if possible, let
\[
H_6=pH_2^3+qH_2H_4+rH_3^2,
\]
$H_2^3$ will contain $b^6l^6$, which by the rule cannot appear in $H_2H_4$ or in $H_3^2$.

Hence $p=0$.

Also $H_4$ will contain $b^2l^2\times$ the coefficient of $\lambda^3$ in
\[
\left(g+\frac{\lambda}{15}\right)\left(g-\frac{\lambda}{20}\right)\left(g+\frac{\lambda}{15}\right),
\]
\NFolio{S}{279}which is not zero. And $H_2$ also contains $bl$; hence $H_2H_4$ will contain $b^3l^3$. But $H_3$ will evidently not contain $b^3$ or $l^3$, or $b^2l$ or $bl^2$, nor can $H_6$ contain $b^3l^3$; hence $q=0$. Finally, $H_3^2$ will contain $c^6$ and $k^6$, but $H_6$ can only contain as to these letters the combination $c^3k^3$; hence $r=0$.

Consequently $H_6$ does not depend on $H_2,H_4,H_3$. As regards $H_2,H_3,H_4,H_5,H_6$ not vanishing, this may be made at once apparent by making all the letters but $g$ vanish; the $H$'s then become identical with the coefficients of
\[
(g+\lambda)^2\left(g-\frac{\lambda}{6}\right)^2
\left(g+\frac{\lambda}{15}\right)^2\left(g-\frac{\lambda}{20}\right),
\]
none of which are zero except that of $\lambda^6$. The same or a similar demonstration may be extended to $H_7$ and easily generalized; hence, then, this most unexpected and surprising law is fully made out.\footnote{This demonstration, however, does not extend to show that the coefficients of the powers of $\lambda$ may not possibly be dependents, that is, explicit functions of one another combined with other invariants not included among their number, or of these latter alone. For example, in the case of the 12th degree, we know by Mr Cayley's law that there must be two invariants of the 4th order. Our determinant gives only one of these. Call the other one $K_4$; by the above reasoning it is not disproved but that we may have
\[
H_6=pH_2^3+qH_2H_4+rH_3^2+sH_2K_4.
\]

I believe, however, that the $H$'s may be demonstrated without much difficulty to be primitive or fundamental invariants. The law of Mr Cayley here adverted to admits of being stated in the following terms:---The number of independent invariants of the 4th order belonging to a function of $x,y$ of the $n$th degree is equal to the number of solutions in integers (not less than zero) of the equation $2x+3y=n-3$. \emph{Vide} his memorable paper (in which several numerical errors occur against which the reader should be cautioned) ``On Linear Transformations,'' vol.~I. \emph{Cambridge and Dublin Mathematical Journal}, new series. There is no great difficulty in showing, by aid of the doctrine of symmetrical functions, that there can never be \emph{more} than one quadratic or one cubic invariant, and in what cases there is one or the other, or each, to any given function of two variables. The general law, however, for the number of invariants of any order other than 2, 3, 4 remains to be made out, and is a great desideratum in the theory of linear transformations.}

To return to the subject of canonical forms, I have not found the method so signally successful in its application to the 4th and 8th degrees, conduct to the solution of other degrees, such as the 6th, 12th, or 16th, of all of which I have made trial; possibly another canonical form must be substituted to meet the exigency of these cases\footnote{See the Postscript for a verification of this conjecture.}; and it may be remarked in general, that if we have a function of the $(2n)$th degree, the canonical form assumed may be taken,
\[
\Sigma(p_1x+q_1y)^{2n}+V;
\]
where $V$, in lieu of being the squared product of
\[
(p_1x+q_1y),(p_2x+q_2y),\ldots,(p_nx+q_ny),
\]
\NFolio{S}{280}may be any hyperdeterminant, or (as I shall in future call such functions) covariant of this product, understanding $P(x,y)$ to be a covariant of $f(x,y)$ when $P(lx+my,nx+py)$ stands in precisely the same relation to $f(lx+my,nx+py)$ as $P(x,y)$ to $f(x,y)$, provided only that $lp-mn=1$. For the relation and distinction between covariants and contravariants, see a short article of mine in the \emph{Cambridge and Dublin Mathematical Journal} for this month. In endeavouring to apply the method of the text to the Sextic Function
\[
ax^6+6bx^5y+15cx^4y^2+20dx^3y^3+15ex^2y^4+6fxy^5+gy^6,
\]
thrown under the form
\[
\Sigma(px+qy)^6+20\varepsilon U^2,
\]
where
\[
U=(p_1x+q_1y)(p_2x+q_2y)(p_3x+q_3y)
=s_0x^3+s_1x^2y+s_2xy^2+s_3y^3,
\]
I obtain the following equations:
\[
\begin{aligned}
as_3-bs_2+cs_1-ds_0&=\varepsilon(162s_0^2s_3-54s_0s_1s_2+12s_1^3),\\
bs_3-cs_2+ds_1-es_0&=\varepsilon(54s_0s_1s_3+6s_1^2s_2-36s_0s_2^2),\\
cs_3-ds_2+es_1-fs_0&=\varepsilon(-54s_0s_2s_3-6s_1s_2^2+36s_3s_1^2),\\
ds_3-es_2+fs_1-gs_0&=\varepsilon(-162s_0s_3^2+54s_1s_2s_3+12s_2^3).
\end{aligned}
\]
In these equations, if we call the quantities multiplied by $\varepsilon$ respectively $L,M,N,P$, we shall find
\[
s_3L-\frac13s_2M-\frac13s_1N+s_0P=0,
\]
and
\[
s_3L-s_2M-s_1N+s_0P=I;
\]
where $I$ denotes the determinant, or, as I shall in future call such function (in order to avoid the obscurity and confusion arising from employing the same word in two different senses), the Discriminant\footnote{``Discriminant,'' because it affords the \emph{discrimen} or test for ascertaining whether or not equal factors enter into a function of two variables, or more generally of the existence or otherwise of multiple points in the locus represented or characterized by any algebraical function, the most obvious and first observed species of singularity in such function or locus. Progress in these researches is impossible without the aid of clear expression; and the first condition of a good nomenclature is that different things shall be called by different names. The innovations in mathematical language here and elsewhere (not without high sanction) introduced by the author, have been never adopted except under actual experience of the embarrassment arising from the want of them, and will require no vindication to those who have reached that point where the necessity of some such additions becomes felt.}, which is the biquadratic (and of course sole) invariant of the cubic function
\[
s_0x^3+s_1x^2y+s_2xy^2+s_3y^3.
\]

The reduction of the function of the fourth degree to its canonical form may be effected very easily by means of the properties of the invariants of
\NFolio{S}{281}the canonical form, as I have shown in the \emph{Cambridge and Dublin Mathematical Journal}. Accordingly I have endeavoured to ascertain whether the reduction of the sixth degree might not be effected by a similar method.

If we start with the form $ax^6+by^6+cz^6+90mx^2y^2z^2$, where $x+y+z=0$, which is only another mode of representing the canonical form previously given, we shall find that there are four independent invariants, of the second, fourth, sixth and tenth degrees. Calling these $H_2,H_4,H_6,H_{10}$, and writing $s_1,s_2,s_3$ for $a+b+c,ab+ac+bc,abc$ it will be found, after performing some extremely elaborate computations, that
\[
\begin{aligned}
H_2&=s_2-270m^2,\\
H_4&=6ms_3+45m^2s_2+216m^3s_1+891m^4,\\
H_6&=4s_3^2+120s_2s_3m-\{684s_2^2+432s_1s_3\}m^2\\
&\quad +(13\cdot27\cdot64s_3-64\cdot81s_1s_2)m^3+8\cdot81\cdot169s_2m^4\\
&\quad +7\cdot128\cdot729s_1m^5+16\cdot729\cdot239m^6.
\end{aligned}
\]

$H_{10}$ is too enormously long to attempt to compute; but we can easily prove its independent existence by making $m=0$, in which case the (determinant, or, to use the new term proposed, the) discriminant of $ax^6+by^6+cz^6$ becomes the product of the twenty-five forms of the expression
\[
(ab)^{\frac15}+(ac)^{\frac15}\cdot1^{\frac15}+(bc)^{\frac15}\cdot1^{\frac15}\footnotemark.
\]
\footnotetext{Such a product in the language of the most modern continental analysis is, I believe, termed a Norm. If we suppose the general function of $x,y$ of the 4th degree thrown under the form $Au^4+Bv^4+Cw^4$, where $u+v+w=0$, and the general function of $x,y,z$ of the 3rd degree thrown under the form $Au^3+Bv^3+Cw^3+D\theta^3$, where $u+v+w+\theta=0$, the theory of norms will afford an instantaneous and, so to speak, intuitive demonstration of the respective related theorems, and the discriminant (\emph{aliter} determinant) of each such function is decomposable into the sum of a square and a cube. Each of these forms is indeterminate, in either case there being but two relations fixed between the coefficients $A,B,C; A,B,C,D$; and we may easily establish the following singular species of algebraical porism. In the first case
\[
(ABC)^2:(AB+AC+BC)^3,
\]
and in the second case
\[
(ABCD)^3:(\Sigma A^2B^2C^2-2ABCD\Sigma AB)^2
\]
are \emph{invariable ratios}.}
Now in general the value of such a product for $\alpha^{\frac15}+\beta^{\frac15}\cdot1^{\frac15}+\gamma^{\frac15}\cdot1^{\frac15}$ is obviously of the form
\[
(\alpha+\beta+\gamma)^5+\alpha\beta\gamma\{f(\alpha+\beta+\gamma)^2+g(\alpha\beta+\alpha\gamma+\beta\gamma)\};
\]
for when $\alpha=0$ or $\beta=0$ or $\gamma=0$, the product must become respectively $(\beta+\gamma)^5,(\gamma+\alpha)^5$ and $(\alpha+\beta)^5$. Moreover, without caring to calculate $f,g$,\footnote{$f=-625,\ g=3125$.} it is enough for our present purpose to satisfy ourselves that $g$ cannot be zero, as then the product would have a factor $(\alpha+\beta+\gamma)^2$. Hence, then, on putting
\NFolio{S}{282}$\alpha=bc,\ \beta=ac,\ \gamma=ab$, we see that the discriminant, when $m$ is 0, will be of the form
\[
s_2^5+fs_2^2s_3^2+gs_3^3s_1.
\]
But when $m$ is 0, $H_4$ vanishes, and there is no term $s_1$ or $s_3$ in $H_2$. Hence evidently the discriminant $H_{10}$ just found cannot be dependent on $H_2,H_4$, or $H_6$; nor is it possible to make
\[
H_{10}+pH_2^5+qH_2^2H_6,
\]
that is,
\[
(p+1)s_2^5+fs_2^2s_3^2+gs_3^3s_1
\]
a perfect square on account of $g$ not vanishing; so there is no $H_5$ upon which $H_{10}$ can depend. Hence, admitting, as there seems every reason to do, that the number of invariants of a function of $x,y$ of the degree $m$ is $m-2$, we find that the four invariants in the case of the first degree\Sic{79} are respectively of the second, fourth, sixth, and tenth dimensions, a determination in itself, as a step to the completion of the theory of invariants, of no minor importance.

But it seems hopeless by means of these forms to arrive at the desired canonical reduction. The forms, however, of $H_2,H_4,H_6$ are very remarkable as not rising above the first, first and second degrees respectively in $s_1,s_2,s_3$. Also $H_4$ vanishes when $m=0$ and $H_4$ has been obtained by putting
\[
ax^6+by^6+cz^6+90mx^2y^2z^2
\]
under the form of
\[
Ax^6+6Bx^5y+15Cx^4y^2+20Dx^3y^3+15Ex^2y^4+6Fxy^5+Gy^6,
\]
and taking the determinant
\[
\left|\begin{array}{cccc}
A&B&C&D\\
B&C&D&E\\
C&D&E&F\\
D&E&F&G
\end{array}\right|.
\]
Consequently \emph{in general} the vanishing of the above-written determinant will express the condition that a function of the sixth degree may be decomposable into three sixth powers. This also is true more generally. If $F(x,y)$ be a function of $2i$ dimensions, the vanishing of the resultant in respect to
\[
x^i,\ x^{i-1}y\ldots y^i
\]
(taken dialytically) of
\[
\left(\frac{d}{dx}\right)^iF,\quad
\left(\frac{d}{dx}\right)^{i-1}\frac{d}{dy}F\ldots
\left(\frac{d}{dy}\right)^iF
\]
will indicate that $F$ admits of being decomposed into $i$ powers of linear functions of $x,y$.\footnote{Such a function so decomposable may be termed meio-catalectic. Meio-catalecticism for even-degreed functions is the analogue of singularity for odd-degreed functions.}

\bigskip
\centerline{\rule{1.4in}{0.4pt}}
\bigskip

In consequence of the greater interest, at least to the author, of the preceding investigations, I have delayed the insertion of the promised continuation of my paper on extensions of the dialytic method, which will
\NFolio{S}{283}appear in a subsequent Number. I take this opportunity of correcting a trifling slip of the pen which occurs towards the end of the paper alluded to. The values of $\frac{x}{z}$ and $\frac{y}{z}$ become zero, and not infinite, when $N=0$; and the antepenultimate paragraph should end with the words ``an incomplete resultant.'' The theorem also, in the last paragraph but one, should be stated more distinctly as subject to an important exception as follows.

Whenever the resultant of a system of equations $F=0,G=0$, \&c. contains a factor $R'^m$, this will indicate that, on making $R'=0$, the given system of equations will admit of being satisfied by $m$ algebraically distinct systems of values of the variables, except in those cases where there is a singularity in the forms of $F,G$, \&c., taken either separately, or in partial combination with one another. An example will serve to make the meaning of the exception apparent. Let $F,G,H$ denote three quadratic equations in $x$ and $y$, so that $F=0,\ G=0,\ H=0$ may be conceived as representing three conic sections. Let $R$ be the resultant of $F,G,H$, and suppose the relations of the coefficients in $F,G,H$ to be such that $R=R'^2$; then $R'=0$ will imply the existence of one or the other of the three following conditions: namely, either that the three conics have a chord in common, which is the most general inference; or, which is less general, that two of the conics touch one another; or, which is the most special case of all, that one of the conics is a pair of right lines.

So, again, if we have two equations in $x$, and their resultant contains $F^2$, this may arise either from one of the functions containing a square factor, or from their being susceptible, on instituting one further condition, namely of $F=0$, of having a quadratic factor in common between them.

P.S. The conjecture made in the preceding pages has been since confirmed by the discovery of a modification in the canonical form applicable to functions of the sixth degree, which simplifies the theory in a remarkable manner. Assume $f(x,y)$, a function of the sixth degree, as equal to
\[
au^6+bv^6+cw^6\pm muvw(u-v)(v-w)(w-u),
\]
where $u,v,w$, linear functions of $x$ and $y$, satisfy the equation
\[
u+v+w=0;
\]
then will the product of $uvw$ be capable of being determined by means of the solution of a quadratic equation, of the square root of whose roots the coefficients of $uvw$ will be known linear functions. Thus by an affected quadratic, a pure quadratic, and a cubic equation, the values of $u,v,w$ may be completely ascertained. The discussion of this theory, and of a general inverse method for assigning the true (in the sense of the most manageable) Canonical Form for functions of any even degree, will form the subject of a subsequent communication.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{42}{1852}{On the Principles of the Calculus of Forms}
\PaperTitle{On the Principles of the Calculus of Forms}\SourceLine{Cambridge and Dublin Mathematical Journal, VII. (1852), pp.~52--97}

\Cen{\NFolio{S}{284}{\scshape Part I. Generation of Forms}\footnote{It may be well at the outset to give notice to my readers of the exact meaning to be attached to the following terms:

1. The linear-transformations are supposed to be always taken such that the modulus, that is, the determinant of the coefficients of transformation, is unity; or, as it may be phrased, the transformations are uni-modular.

2. The word Determinant is restricted in all cases to signify the alternate function formed in the usual manner from a group of quantities arranged in square order.

3. The word \emph{Discriminant} (typified by the prefix-symbol $\Box$) is used to denote the determinant (usually but most perplexingly so called) of a homogeneous function of variables.

4. The resultant of two or more homogeneous functions of as many variables is the left-hand side of the final equation (in its \emph{complete form} and free from extraneous factors) which results from eliminating the variables between the equations obtained by making each of the functions zero.}.\par\medskip
{\scshape Section I.} \emph{On Simple Concomitance.}}

\textsc{The} primary object of the Calculus of Forms is the determination of the properties of Rational Integral Homogeneous Functions or systems of functions: this is effected by means of transformation; but to effect such transformation experience has shown that forms or form-systems must be contemplated not merely as they are in themselves, but with reference to the ensemble of forms capable of being derived from them, and which constitute as it were an unseen atmosphere around them. The first part of this essay will therefore be devoted to the theory of the external relations of forms or form-systems; the second part to the analysis of forms: that is to say, the first part will treat of the Generation and affinities, and the second part of the Reduction and equivalences of forms.

In its most crude and absolute, or, so to speak, archetypal condition a Rational Integral Homogeneous Function may be regarded as a linear function of several distinct and perfectly independent classes of variables.
\NFolio{S}{285}The first step towards the limitation of this very general but necessary conception consists in imagining the total number of classes to become segregated into groups, and certain correspondences to obtain between the variables of a class in any group with some the variables in each other class\Sic{80} of the same group. The investigations in this and the subsequent section will be confined exclusively to the theory of functions where the several classes of variables, if more than one, all belong to a single group, so that the variables in one class have each their respective correspondents in the remaining classes. Such a group may again be conceived to become subdivided into sets each of the same number of variables, and the corresponding variables in the different sets to become absolutely identical. This leads to the conception of a homogeneous function of related classes of variables of various degrees of exponency in respect to the several classes. The relation of the different classes, if containing the same number of variables (in which case the relation may be termed Simple) will be understood to be defined by their being simultaneously subject to similar or contrary operations of linear substitution; so that, for example, if $x,y,z;\ \xi,\eta,\zeta$ are two such classes, when $x,y,z$ are replaced by $ax+by+cz$, $a'x+b'y+c'z$, $a''x+b''y+c''z$, respectively, $\xi,\eta,\zeta$ will be, according to the \emph{species} of the relation, subject to be at the same time replaced either by
\[
a\xi+b\eta+c\zeta,
\quad a'\xi+b'\eta+c'\zeta,
\quad a''\xi+b''\eta+c''\zeta,
\]
or otherwise by
\[
\alpha\xi+\beta\eta+\gamma\zeta,
\quad \alpha'\xi+\beta'\eta+\gamma'\zeta,
\quad \alpha''\xi+\beta''\eta+\gamma''\zeta,
\]
where
\[
\begin{array}{ccc}
\alpha=\left|\begin{array}{ccc}1&0&0\\0&b'&c'\\0&b''&c''\end{array}\right|&
\beta=\left|\begin{array}{ccc}0&1&0\\a'&0&c'\\a''&0&c''\end{array}\right|&
\gamma=\left|\begin{array}{ccc}0&0&1\\a'&b'&0\\a''&b''&0\end{array}\right|\\
\&c.&\&c.&\&c.\footnotemark
\end{array}
\]
\footnotetext{See my paper in the previous number of this \emph{Journal}}
On the former supposition the related classes $x,y,z,\ \xi,\eta,\zeta$ will be said to be cogredient, and on the latter supposition contragredient\footnote{The germ of the notion of contragredience will be found in the immortal \emph{Arithmetic} of the great and venerable Gauss.}. If now we have one or more functions of classes of variables so related\footnote{The relation here spoken of will be observed to be of a \emph{dynamical} character, not referring to the systems as they are in themselves, but to the movements to which they are simultaneously subject.}, such function or system of functions may have associated with it a concomitant, also made up of distinct but related classes of variables, such classes being capable of being either greater or fewer in number than the classes of the given function or system of functions.

In the primitive function or system, as also in the concomitant, the related classes may be all of the same species, or some of one and the others of the contrary species. Even if we limit ourselves to the conception of a
\NFolio{S}{286}primitive function or system of functions with only one class of variables, its concomitant may be composed of various classes of variables, in respect to some of which it will be covariant with, and in respect to the others contravariant to, the primitive function or system.\footnote{And of course the concomitant may be an invariant to its originant in respect of one or more systems of variables entering into the former.} This is an immense and most important extension of the conception of a concomitant given in my preceding paper in this \emph{Journal}, and will be shown to have the effect of reducing the whole existing theory under subjection to certain simple abstract and universal laws of operation.

The relation of concomitance is purely of form. $A$ being a given form, $B$ is its concomitant, when $A'$ being derived from $A$ by simultaneous substitutions impressed upon the class of variables or upon each of the classes (if there be more than one) in $A$, and $B'$ from $B$ by corresponding (coincident or contrary) substitutions impressed upon the class or classes of variables in $B$, $B'$ is capable of being derived from $A'$ after the same law as $B$ from $A$; or, as it may be otherwise expressed, ``functions are concomitant when their correlated linear derivatives are homogeneous in point of form\footnote{Or, more generally, it may be said that concomitance consists in the persistence of morphological affinity.}.''

This definition implies that one at least of the forms must be the most general possible of its kind: in a secondary but very important sense, however, functions obtained by impressing particular values or relations upon the quantities entering into the primitive and its associate form, will still be called concomitant. Thus $x^3-y^3$ will be termed a concomitant to $x^3+y^3$, not that we can affirm that $(ax+by)^3-(cx+dy)^3$: that is
\[
(a^3-c^3)x^3+3(a^2b-c^2d)x^2y+3(ab^2-cd^2)xy^2+(b^3-d^3)y^3,
\]
treated as a function of $x$ and $y$, can be derived from $(ax+by)^3+(cx+dy)^3$, that is
\[
(a^3+c^3)x^3+3(a^2b+c^2d)x^2y+3(ab^2+cd^2)xy^2+(b^3+d^3)y^3,
\]
when $ad-bc=1$ by the same law as $(x^3-y^3)$ from $(x^3+y^3)$, for the elements for forming such comparison are wanting, but because $x^3+y^3$ and $x^3-y^3$ are the correspondent particular values respectively assumed by
\[
ax^3+3bx^2y+3cxy^2+dy^3,
\]
and its concomitant
\[
\begin{aligned}
&(ad^2+2c^3-3bcd)x^3-(6b^2d-3c^2b-3acd)x^2y\\
&\quad +(6ac^2-3cb^2-3cba)xy^2\Sic{81}-(a^2d+2b^3-3bca)y^3,
\end{aligned}
\]
when
\[
a=1,\qquad b=0,\qquad c=0,\qquad d=1.
\]
With the aid of this extended signification of the term concomitant (whether it be a covariant or contravariant) we can in all cases speak (as otherwise we in general could not) of the concomitant of a concomitant. The relation
\NFolio{S}{287}between systems of variables has been stated to be Simple (whether they be cogredient or contragredient) when each variable in one system corresponds with some one in each other. Compound relation arises as follows:---Suppose $x,y;\ \xi,\eta$ two independent systems of two variables each, and that the system of four variables $u,v,w,t$ is subject to linear variations imitating, in the way of cogredience or contragredience, those to which $x\xi,x\eta,y\xi,y\eta$ are subject; then $u,v,w,t$ may be said to be cogredient or contragredient to the continued systems $x,y;\ \xi,\eta$. If $x,y;\ \xi,\eta$ be themselves cogredient, then a system of only three variables $u,v,w$, may be cogredient or contragredient in respect to $x\xi,x\eta+y\xi,y\eta$, and if $x,y;\ \xi,\eta$ be coincident, $u,v,w$ may be similarly related to $x^2,xy,y^2$. The illustration may easily be generalized, and it will be seen in the sequel that its conception of compound-relation between systems of a differing number of variables will greatly extend the power and application of the methods about to be developed. Without having recourse to a formal definition, it is obvious that the notion of a concomitant conveyed in my former paper in this \emph{Journal} lends itself without difficulty to the most general supposition which can be made of functions between which any number of systems of related variables are distributed, whatever such relation be, whether simple or compound, and whether of cogredience or of contragredience. The proposition stated in my last paper relative to a concomitant of the concomitant of a function being a concomitant of the original still applies to concomitants in the wider sense in which we now understand that term, and the species of each system of variables in the second concomitant with respect to the species or either species (if there be systems of both kinds in the primitive) will be determined upon the general principle which determines the effect of concurrence and contrariety being made to operate each upon itself or one in either order upon the other.

The highest law and the most powerful in its applications which I have yet discovered in the theory of concomitants may be expressed by affirming that when several related classes of variables are present in any concomitant, a new concomitant, \emph{derived from the former by treating one or any number of these classes as independent of the remaining classes}, will still be a concomitant of the primitive. I shall quote this hereafter as the Law of Succession. This law, to which I have been led up inductively, requires an extended examination and a rigorous proof. It is the keystone of the subject, and any one who should suppose that it is a self-evident proposition (as from the simplicity of the enunciation it might be supposed to be) will commit no slight error.

If $\phi(x,y\ldots z)$ be any homogeneous form of function of $x,y,\ldots z$, every homogeneous sum in the expansion by Taylor's theorem of
\[
\phi(u+u',\ v+v'\ldots w+w'),
\]
\NFolio{S}{288}which in fact, on making $u'=x$, $v'=y\ldots w'=z$, becomes identical (to a numerical factor \emph{pr\`es}) with
\[
\left(u\frac{d}{dx}+v\frac{d}{dy}+w\frac{d}{dz}\right)^\iota\phi,
\]
is what I have elsewhere termed an Emanant, and by a partial method I had demonstrated that every invariant of such an emanant in respect to $u,v\ldots w$, in which $x,y\ldots z$ are treated as constants, or \emph{vice vers\^a}, would give a covariant of $\phi$. The reason of this is now apparent. For it may easily be shown\footnote{To demonstrate this it is only necessary to observe that if $u,v,\ldots w,u',v',\ldots w'$ be cogredient with themselves and with $x,y,\ldots z$,
\[
\phi(u+\lambda u',\ v+\lambda v',\ldots w+\lambda w')
\]
will evidently be a concomitant of $\phi(x,y,\ldots z)$; and, $\lambda$ being arbitrary, the coefficients of the different powers of $\lambda$ must be separately concomitants of $\phi(x,y,\ldots z)$, but these coefficients are the emanants of $\phi$. \textsc{q.~e.~d.}} that every emanant is in fact itself a covariant of the function to which it belongs with respect to each of the related classes of variables which enter into it, or is as it may be termed a double covariant. The law of Succession shows therefore that a concomitant to an emanant from which one of the classes has disappeared will be a covariant of the primitive in respect to the remaining class.

In applying the law of Succession, great use can be made of a function of two classes of letters which may be termed a Universal Mixed Concomitant; this is $x\xi+y\eta+\cdots+z\zeta$, which has the property of remaining unaltered when any linear substitution (for which the modulus is unity) is impressed upon $x,y\ldots z$, and the contrary one upon $\xi,\eta\ldots\zeta$\footnote{Thus, if
\[
\begin{gathered}
x=ax'+by'+cz',\quad y=fx'+gy'+hz',\quad z=lx'+my'+nz',\\
\xi=(gn-hm)\xi'+(hl-fn)\eta'+(fm-gl)\zeta',\\
\eta=(-nb+mc)\xi'+(-lc+na)\eta'+(-ma+lb)\zeta',\\
\zeta=(bh-cg)\xi'+(cf-ah)\eta'+(ag-bf)\zeta',
\end{gathered}
\]
then
\[
x\xi+y\eta+z\zeta=\left(\begin{array}{ccc}a&b&c\\ f&g&h\\ l&m&n\end{array}\right)\times(x'\xi'+y'\eta'+z'\zeta')=x'\xi'+y'\eta'+z'\zeta'.
\]
When the coefficients of transformation correspond to the direction-cosines between one system of rectangular axes and another, the reciprocal system is identical with the direct system; so that $x,y,z;\ \xi,\eta,\zeta$, on this particular supposition, may be regarded indifferently as contragredient or as cogredient; accordingly they may be made identical, and then $x^2+y^2+z^2$ remains invariable, which is the well-known characteristic of orthogonal transformation. It may be observed here that there exists a special theory of concomitance limited to such species of linear transformations, which may be termed Conditional Concomitance, and I have found in several cases that the invariants of conditional concomitants turn out to be absolute invariants of the primitive. Much more important is the remark that there exists a theory of universal concomitants for an indefinite number instead of merely two systems of variables, as used in the text. In the sequel it will be seen that the application of this universal concomitant (like the touch of an enchanter's wand) serves to transmute covariants into contravariants, and back again, and causes single invariants to germinate and fructify into complete connected systems of forms.}.

If $f(x,y)$ be any function of $x,y$, of the degree $m$, $f+\lambda(x\xi+y\eta)^m$ will
\NFolio{S}{289}be a mixed concomitant of $f$, it being evident that every function of concomitants of a function is itself a concomitant of the same.

Suppose now
\[
f=ax^m+mbx^{m-1}y+\frac12m(m-1)cx^{m-2}y^2+\&c.,
\]
the concomitant becomes
\[
(a+\lambda\xi^m)x^m+m(b+\lambda\xi^{m-1}\eta)x^{m-1}y+\frac12m(m-1)(c+\lambda\xi^{m-2}\eta^2)+\&c\Sic{82}.
\]
Consequently if $P$ be any concomitant of $f$, $P'$ obtained from $P$ by writing $a+\lambda\xi^m$, $b+\lambda\xi^{m-1}\eta$, \&c. for $a,b$, \&c., will still be a concomitant of $f$; and by Taylor's theorem $P'$ evidently equals
\[
P+\left(\xi^m\frac{d}{da}+\xi^{m-1}\eta\frac{d}{db}+\&c.\right)P
+\frac1{1\cdot2}\left(\xi^m\frac{d}{da}+\xi^{m-1}\eta\frac{d}{db}+\&c.\right)^2P+\&c.
\]

If we take $P$ an invariant of $f$, we have M. Hermite's theorem\footnote{This theorem was first stated to me by Mr Cayley, who, I understand, derived it from M. Eisenstein, under the form of a theorem of covariants, which of course it becomes on interchanging $x,y$ with $-y,x$. But as a theorem of covariants it could not be extended to functions of more than two variables. M. Hermite appears to have discovered this theorem, under its more eligible form, subsequently to, but independently of, M. Eisenstein.} for $f(x,y)$, and precisely the same demonstration applies to the general case of $f(x,y\ldots z)$. $P'$ is, by virtue of the general rule, a contravariant of $f$ in respect to $\xi,\eta\ldots\zeta$: if $P$ be taken a function containing one single system, and is also a contravariant to $f$ in respect to that system, $P'$ will be a double contravariant; and if we make the two systems in $P'$ identical, we have the extension of M. Hermite's theorem alluded to by me in one of the notes to my last paper, wherein I have stated that ``$I$ may be taken any \emph{covariant} of the function'': as regards the purpose of that statement, the word covariant was used in error for contravariant.

The preceding method may be viewed as a particular application of the general principle, that if $U_1,U_2\ldots U_m$ be any $m$ functions (whether concomitants any of them of the others or not), then any concomitant of $\lambda_1U_1+\lambda_2U_2+\cdots+\lambda_mU_m$ being expressed as a function of $\lambda_1,\lambda_2\ldots\lambda_m$, every coefficient in such expression will be a concomitant of the system $U_1,U_2\ldots U_m$. Thus, for example, if $U$ and $V$ be two quadratic functions of $n$ variables $x,y\ldots z$, the \emph{discriminant} $\Box(\lambda U+\mu V)$ will contain $n+1$ terms, of which the coefficients of the first and last will be $\Box U$ and $\Box V$; and every one of the $(n+1)$ coefficients will be a concomitant (of course an invariant) of $U$ and $V$. These $(n+1)$ invariants will in fact constitute the fundamental scale of invariants to the system $U$ and $V$, and every other invariant of $U$
\NFolio{S}{290}and $V$ will be an explicit rational function of the $(n+1)$ terms of the scale. In connexion with this principle may be stated another relative to any system of homogeneous functions of a greater number of variables of the same class, namely, that if any set of the variables one less in number than the number of the functions be selected at will, and any invariant of a given kind be taken of the resultant of the functions in respect to the variables selected, all such invariants so formed will have an integral factor in common, and this common factor will be an invariant of the given system of functions.

It will be convenient to speak hereafter of systems for which the march of the linear substitutions is coincident as cogredient, and those for which the march is contrary as contragredient systems.

Suppose $m$ cogredient classes of $m$ variables, the determinant formed by writing the $m\times m$ quantities in square order will evidently be a universal covariant. Thus, take the two systems $x,y;\ \xi,\eta$. $x\eta-y\xi$ is a universal covariant, and evidently therefore $F$, which I use to denote
\[
\phi(x,y)\times\phi(\xi,\eta)+\lambda(x\eta-y\xi)^m,
\]
will be a covariant to $\phi(x,y)$. Let $\phi(x,y)$ be of $m$ dimensions; any invariant of $F$ will be an invariant of $\phi$; thus, let the two systems $x,y;\ \xi,\eta$ be treated as perfectly independent, and take the discriminant of $F$ (viewed as a function of $x,y;\ \xi,\eta$), that is the resultant of the four functions
\[
\frac{dF}{dx},\quad \frac{dF}{dy},\quad \frac{dF}{d\xi},\quad \frac{dF}{d\eta};
\]
this resultant will be an invariant of $\phi$; and $\lambda$ being arbitrary, all the coefficients of its different powers will be invariants of $\phi$. We thus fall upon another theorem of M. Hermite, namely that if
\[
\lambda=\frac{\phi(x,y)\times\phi(\xi,\eta)}{(x\xi-y\eta)^m}\Sic{83},
\]
the coefficients of the equation which will give the minimum values of $\lambda$ are invariants of $\phi$. So more generally, any invariant of $f(x,y,\xi,\eta)-\lambda(x\xi-y\eta)^m$\Sic{84}, $f$ being of the degree $m$ in $x,y$ and in $\xi,\eta$, will be an invariant of $f$; and among other invariants may be taken the discriminant obtained by treating $x,\xi,y,\eta$ as absolutely unrelated.

If $f$ be a function of various classes each containing $n$ covariables, and if not less than $n$ of these classes be covariable classes, and after selecting at will any $n$ of such systems, as $x_1,y_1\ldots z_1;\ x_2,y_2\ldots z_2;\ldots x_n,y_n\ldots z_n$, the symbolical determinant
\[
\left|\begin{array}{cccc}
\dfrac{d}{dx_1}&\dfrac{d}{dy_1}&\cdots&\dfrac{d}{dz_1}\\[9pt]
\dfrac{d}{dx_2}&\dfrac{d}{dy_2}&\cdots&\dfrac{d}{dz_2}\\[9pt]
\cdots&\cdots&\cdots&\cdots\\[9pt]
\cdots&\cdots&\cdots&\cdots\\[9pt]
\dfrac{d}{dx_n}&\dfrac{d}{dy_n}&\cdots&\dfrac{d}{dz_n}
\end{array}\right|
\]
\NFolio{S}{291}be expanded and written equal to $D$, then $D^\iota f$ will be a concomitant of $f$; and, more generally, by selecting different combinations of the covariable systems $n$ and $n$ together in every way possible, and forming corresponding symbols of operation $E,F\ldots H$, we shall have $D^\iota\cdot E^{\iota'}\ldots H^{(\iota)}\cdot f$, for all values of $\iota,\iota'\ldots(\iota)$, a covariant of $f$ in respect to the classes so combined. This explains and contains the whole pith and marrow of Mr Cayley's simple but admirable method of obtaining covariants and invariants (or, as termed by their author, hyperdeterminants) to a function $\phi_1$ of a single system $x_1,y_1\ldots z_1$; he forms similar functions $\phi_2\ldots\phi_\mu$ of $x_2,y_2\ldots z_2;\ldots x_\mu,y_\mu\ldots z_\mu$, and uses the product $\phi_1\times\phi_2\times\cdots\times\phi_\mu$ as a function $f$ of $\mu$ systems: the multiple covariant obtained by operating thereupon becomes a simple covariant on identifying the different classes of covariables introduced in the procedure.

\Cen{{\scshape Section II.} \emph{On Complex Concomitance.}}

We have hitherto been engaged in considering only a particular case of concomitance, the true idea of which relates not to an individual associated form (as such), but to a complex of forms capable of degenerating into an individual form. Such a complex may be called a Plexus. A plexus of forms is concomitant to a given form or combination of forms under the following circumstances.

If $(O)$ be the originant, meaning thereby the primitive form or system of forms, and $P$ the concomitant plexus made up of the $\mu$ forms $P_1,P_2\ldots P_\mu$, and if, when by duly related linear substitutions, $O$ becomes $O'$, the plexus $P$ becomes $P'$, made up of the forms $P'_1,P'_2\ldots P'_\mu$, and if the plexus $'P$ formed from $O'$ after the same law as $P$ from $O$ be made up of the forms $'P_1,'P_2\ldots 'P_\mu$, then will each form in either of the plexuses $'P,P'$ be a linear function of all the forms in the other plexus, and the connecting constants in every such linear function will be functions of the coefficients of the substitution whereby $O$ and $P$ have become transformed into $O'$ and $P'$.

A function forming part of a concomitant plexus may be termed a concomitantive. Concomitantives therefore usually have a joint relation to a common plexus and a concomitant is only another name for an unique concomitantive. Every plexus contains a definite number of concomitantives; in place of any one of these may be substituted an arbitrary linear function of all the rest, but the total number of independent forms \emph{sufficient and necessary} to make the complete plexus respond to the requirements of the definition will remain constant.

If now we combine together the whole number of functions contained in one or more plexuses concomitant to any given originant, all of the same degree relative to any given selected system or systems of variables, and if the number of the concomitantives so combined be exactly equal to the
\NFolio{S}{292}number of terms in each, arranged as a function of the selected class or classes of variables, then the dialytic resultant (obtained by treating each combination of the selected variables as an independent variable, and forming a determinant in the usual manner), will be a concomitant to the given originant. This, which is only the partial expansion of some much higher law, may be termed the ``Law of Synthesis.''

Let $f$ be any function of a single class of variables $x_1,x_2\ldots x_n$. Let $\chi$ represent any product of these variables or of their several powers of any given degree $r$; the number of different values of $\chi$ will be $\mu$, where
\[
\mu=\frac{n(n+1)\cdots(n+r-1)}{1\cdot2\cdots r},
\]
and $\chi_1f,\chi_2f\ldots\chi_\mu f$ will form a covariantive plexus to $f$.

Again, let $\vartheta$ represent any product of the degree $r$ of the symbols
\[
\frac{d}{dx_1},\quad \frac{d}{dx_2}\ldots\frac{d}{dx_n};
\]
$\vartheta_1f,\vartheta_2f\ldots\vartheta_\mu f$ will also form a covariant plexus to $f$.

The coefficients of connexion between the forms of either plexus depend in an analogous manner upon the coefficients of the substitution supposed to be impressed upon the variables, with the sole difference that every coefficient taken from the line $r$ and column $s$ of the determinant of substitution which appears in any coefficient of connexion of the one plexus is replaced by the coefficient taken from the line $s$ and the column $r$ in the corresponding coefficient of connexion for the other plexus.

Let $f(x,y)$ be any function of $x,y$ of the degree $2m$; then
\[
\left(\frac{d}{dx}\right)^m,
\quad
\left(\frac{d}{dx}\right)^{m-1}\frac{d}{dy},
\ldots
\left(\frac{d}{dy}\right)^m
\]
will form a covariantive plexus; thus, suppose
\[
f(x,y)=a_1x^{2m}+2ma_2x^{2m-1}y+\cdots+a_{2m+1}y^{2m};
\]
omitting numerical factors, the plexus will be composed of the $(m+1)$ lines following:
\[
\begin{array}{cccc}
a_1x^m&+ma_2x^{m-1}y&+\cdots&+a_{m+1}y^m,\\
a_2x^m&+ma_3x^{m-1}y&+\cdots&+a_{m+2}y^m,\\
\cdots&\cdots&\cdots&\cdots\\
a_{m+1}x^m&+ma_{m+2}x^{m-1}y&+\cdots&+a_{2m+1}y^m,
\end{array}
\]
and consequently, by the law of synthesis, the determinant
\[
\left|\begin{array}{cccc}
a_1,&a_2&\cdots&a_{m+1}\\
a_2,&a_3&\cdots&a_{m+2}\\
\cdots&\cdots&\cdots&\cdots\\
a_{m+1},&a_{m+2}&\cdots&a_{2m+1}
\end{array}\right|
\]
is an invariant of $f$.
\NFolio{S}{293}When this determinant is zero, I have proved in my paper on Canonical Forms, in the \emph{Philosophical Magazine} for November last, that $f$ is resoluble into the sum of $m$ powers of linear functions of $x$ and $y$. I shall hereafter refer to a determinant formed in this manner from the coefficients of $f$ as its catalecticant. Mr Cayley was, I believe, the first to observe that all catalecticants\footnote{But the catalecticant of the biquadratic function of $x,y$ was first brought into notice as an invariant by Mr Boole; and the discriminant of the quadratic function of $x,y$ is identical with its catalecticant, as also with its Hessian. Meicatalecticizant would more completely express the meaning of that which, for the sake of brevity, I denominate the catalecticant.} are invariants.

Again, more generally, let $f(x,y,\xi,\eta)$ be a function of the $m$th degree of $x,y$, and of a like degree in respect of $\xi,\eta$, which are supposed to be cogredient with $x$ and $y$; then
\[
f(x,y,\xi,\eta)+\lambda(x\eta-y\xi)^m
\]
(say $F$) will be a concomitant of $f$; and therefore if we take the system
\[
\left(\frac{d}{dx}\right)^mF,
\quad
\left(\frac{d}{dx}\right)^{m-1}\frac{d}{dy}F\ldots
\left(\frac{d}{dy}\right)^mF,
\]
which will be functions of $\xi$ and $\eta$ alone, and take their resultant, this resultant will be an invariant of $f$. As a particular case of this theorem, let
\[
f=\left(\xi\frac{d}{dx}+\eta\frac{d}{dy}\right)^m\phi,
\]
where $\phi$ is supposed to be a function of $x$ and $y$ only and of $2m$ dimensions, $f$ is a concomitant of $\phi$, and therefore the invariant of $f$, obtained in the manner just explained, will be an invariant of $\phi$. Thus then we have an instantaneous demonstration of the theorem given by me in the paper of the \emph{Philosophical Magazine} before named, namely, if
\[
\phi(x,y)=a_1x^{2m}+2ma_2x^{2m-1}y+\cdots+a_{2m+1}y^{2m},
\]
say, in order to fix the ideas,
\[
=ax^6+6bx^5y+15cx^4y^2+\cdots+gy^6;
\]
then the determinant
\[
\left|\begin{array}{cccc}
a&b&c&d+\lambda\\[4pt]
b&c&d-\frac13\lambda&e\\[4pt]
c&d+\frac13\lambda&e&f\\[4pt]
d-\lambda&e&f&g
\end{array}\right|,
\]
(and the analogously formed determinant for the general case) will be an invariant of $\phi$. The general determinant so formed is peculiarly interesting, because it furnishes when equated to zero the one sole equation necessary to be solved in order to be able to effect the reduction of $\phi(x,y)$ to its canonical form, and gives the means, irrespective of any other view of the theory of invariants, of determining completely and absolutely the condition
\NFolio{S}{294}of the possibility of two given functions of the same degree of $x,y$ being linearly transformable one into the other. This theorem will be obtained in a more general manner in the following section. I only pause now to make the very important observation, that not only is the determinant an invariant, but every minor system\footnote{These minor systems mean as follows:---the system of $r$th minors comprises all the distinct determinants that can be got by striking out from the square array (which I call the Matrix) from which the complete determinant is formed, any $r$ lines and any $r$ columns selected at will. The last, or $m$th minor, is of course a system consisting of the coefficients of $\phi(x,y)$, and it is evident that if $\phi(x,y\ldots z)$ be any function of any number of variables $x,y\ldots z$, the coefficients will form an invariantive plexus to $\phi$.

The following remark as to the changes undergone by the coefficients of $\phi$ when the variables undergo any substitution, is not without interest and importance for the theory.

Let
\[
\begin{gathered}
x\text{ become }fx+f'y+\cdots+(f)z,\\
y\ \ldots\ldots\ gx+g'y+\cdots+(g)z,\\
\cdots\cdots\cdots\cdots\\
z\ \ldots\ldots\ hx+h'y+\cdots+(h)z.
\end{gathered}
\]
Then the coefficient of the highest power of $x$ becomes $\phi(f,g\ldots h)$, and the coefficient of the term containing $y^r\ldots z^s$ becomes
\[
\left(f'\frac{d}{df}+g'\frac{d}{dg}+\cdots+h'\frac{d}{dh}\right)^r\times\&c.\times
\left\{(f)\frac{d}{df}+(g)\frac{d}{dg}+\cdots+(h)\frac{d}{dh}\right\}^s\phi(f,g\ldots h).
\]}
of determinants that can be formed from it (there are of course $m$ such systems) is an invariantive plexus to the given function $\phi$.

The form under which this theorem presents itself suggests a theorem vastly more general and of peculiar interest, as showing a connexion between the theory of functions of a certain degree and of a certain number of variables with other functions of a lower degree but of a greater number of variables. Here again, under a different aspect, is reproduced the great principle of dialysis, which, originally discovered in the theory of elimination, in one shape or another pervades the whole theory of concomitance and invariants.

Let $\phi$ represent any function of the degree $pq$ (of any number, or, to fix the ideas, say of three variables $x,y,z$); let the general term of $\phi$ be represented by
\[
\frac{pq(pq-1)\cdots1}{(1\cdot2\cdots\alpha)(1\cdot2\cdots\beta)(1\cdot2\cdots\gamma)}(\alpha,\beta,\gamma)x^\alpha y^\beta z^\gamma,
\]
where $\alpha+\beta+\gamma=pq$, and $(\alpha,\beta,\gamma)$ represents a portion of the coefficient of $x^\alpha y^\beta z^\gamma$.

Let
\[
\frac{1\cdot2\cdots p}{(1\cdot2\cdots r)(1\cdot2\cdots s)(1\cdot2\cdots t)}x^ry^sz^t=\theta_{r,s,t},
\]
where $r+s+t=p$, so that there are as many $\theta$'s as there are modes of
\NFolio{S}{295}subdividing $p$ into three integral parts (zeros being admissible); that is $\frac16(p+1)(p+2)(p+3)$\Sic{85}. Then any product such as $x^\alpha y^\beta z^\gamma$ may be divided in a variety of ways into the product of $q$ of these $\theta$'s, and it may be shown that the entire quantity
\[
\frac{pq(pq-1)\cdots1}{(1\cdot2\cdots\alpha)(1\cdot2\cdots\beta)(1\cdot2\cdots\gamma)}(x^\alpha y^\beta z^\gamma)
\]
\[
=\Sigma\left\{\frac{1\cdot2\cdots q}{(1\cdot2\cdots m_1)(1\cdot2\cdots m_2)\cdots(1\cdot2\cdots m_r)}
(\theta_{\mu_1}^{m_1}\theta_{\mu_2}^{m_2}\cdots\theta_{\mu_r}^{m_r})\right\},
\]
where $m_1+m_2+\cdots+m_r=q$. Consequently $\phi$ may be represented under the form of a function of the degree $q$ of $\frac16(p+1)(p+2)(p+3)$ (say $\iota$) variables $\theta_1,\theta_2\ldots\theta_\iota$, and its general term will be of the form
\[
\frac{1\cdot2\cdots q}{(1\cdot2\cdots m_1)(1\cdot2\cdots m_2)\cdots(1\cdot2\cdots m_r)}(\alpha,\beta,\gamma)
\{\theta^{m_1}\theta^{m_2}\cdots\theta^{m_r}\}\Sic{86},
\]
where $\alpha,\beta,\gamma$ are the indices respectively of $x,y,z$, when the last factor is expressed as a function of these variables\footnote{See Note (1) in Appendix.}. Now if $\vartheta$ be used to denote this new representation of $\phi$ when $\theta_1,\theta_2\ldots\theta_\iota$ are treated as absolutely independent variables, and if we attach to it any universal concomitant, as $(x\xi+y\eta+z\zeta)^p$ admitting of being written under the form $\omega(\theta_1,\theta_2\ldots\theta_\iota)$, wherein the coefficients will be functions of $\xi,\eta,\zeta$; then any invariant to $\vartheta$ and $\omega$, treated as two systems of $\iota$ variables, will be a concomitant to $\phi$, the original function in $x,y,z$\footnote{In fact $\vartheta$ is a concomitant to $\phi$, and $\omega$ to a power of the universal concomitant; the $\theta$'s forming a system of variables cogredient with the compound system $x^{r_1}y^{s_1}z^{t_1}$, $x^{r_2}y^{s_2}z^{t_2}$, \&c.: and it must be well observed that the same substitutions which render $\vartheta$ and $\omega$ respectively identical with $\phi$ and a power of the universal concomitant, would render an infinite number of other functions also coincident with the same; but none of these other functions would be concomitants. Herein we see the importance of the definition and conception of compound relation; the $\theta$ system being compound by relation with the $x,y,z$ system, after the manner of cogredience.}. $\vartheta$ and $\omega$ may be termed respectively, for facility of reference, the Particular and Absolute functions. Thus, for example, we take $\phi$ a function of $x,y$ of the degree $4n$, say
\[
a_1x^{4n}+4na_2x^{4n-1}y+\&c.+a_{4n+1}y^{4n},
\]
and make $p=2n$, $q=2$, so that $\vartheta$ becomes a quadratic function of $(2n+1)$ variables obtained by making $x^{2n}=\theta_1$, $x^{2n-1}y=\theta_2\ldots y^{2n}=\theta_{2n+1}$\footnote{A slight variation upon the method as above explained for the general case has been here introduced inadvertently by writing $x^{2n-1}y=\theta_2$, \&c., in lieu of $2nx^{2n-1}y=\theta_2$, \&c., which, as it does not in any degree affect the reasoning, I have not deemed it worth while to alter.}, and the concomitant $\omega$, formed from $(\xi x+\eta y)^{2n}$, becomes
\[
\theta_1\xi^{2n}+2n\theta_2\xi^{2n-1}\eta+\cdots+\theta_{2n+1}\eta^{2n};
\]
then if we take $R$ the quadratic invariant of $\omega$, that is
\[
R=\theta_1\theta_{2n+1}-2n\theta_2\theta_{2n}\&c.\ \pm
\frac{1\cdot2\cdot3\cdots(2n)}{(1\cdot2\cdots n)^2}\frac12(\theta_{n+1})^2,
\]
\NFolio{S}{296}it will readily be seen that the determinant of $\vartheta+\lambda R$, treated as a quadratic function of $(2n+1)$ variables, will give an invariant of $\phi$, and this will be the same as that obtained by the particular method above given. Thus, suppose
\[
\phi(x,y)=ax^4+4bx^3y+6cx^2y^2+4dxy^3+ey^4.
\]

Let
\[
x^2=\theta_1,\quad 2xy=\theta_2,\quad y^2=\theta_3,
\]
\[
\vartheta=a\theta_1^2+2b\theta_1\theta_2+c\theta_2^2+2c\theta_1\theta_3+2d\theta_2\theta_3+e\theta_3^2,
\]
\[
\omega=(x\xi+y\eta)^2=x^2\theta_1+xy\theta_2+y^2\theta_3\Sic{87},
\]
\[
R=\theta_1\theta_3-\frac{\theta_2^2}{4}.
\]
Then $\Lambda$ the discriminant of $\vartheta+2\lambda R$ in respect to $\theta_1,\theta_2,\theta_3$
\[
=\left|\begin{array}{ccc}
a&b&c+\lambda\\[4pt]
b&c-\frac12\lambda&d\\[4pt]
c+\lambda&d&e
\end{array}\right|,
\]
and I may remark that the relations between the several transformees of the invariantive plexuses formed by the minor determinant systems of $\Lambda$ (in this, and in general for the case of an evenly-even index) may be found by treating $\vartheta+2\lambda R$ as a quadratic function of the variables (in this case $\theta_1,\theta_2,\theta_3$) and applying the rule given by me in the \emph{Philosophical Magazine} in my paper ``On the relation between the Minor Determinants of linearly-equivalent Quadratic Forms.''\footnote{Moreover, upon the supposition made in the text, the particular and absolute functions $\vartheta$ and $\omega$ may be treated in all respects as if they were functions characterizing quadratic loci, and any singularity in their relation will correspond to and denote a singularity in the given function $\phi$ to which $\vartheta$ refers. Thus, for instance, if $\phi$ be a function of $x,y$ of the eighth degree, $\vartheta$ and $\omega$ will be quadratic functions of five letters each. Quadratic loci have no other singularity of relation than what corresponds to different species of contact. The number of contacts between loci, characterized by 5 letters, is 24 (see my paper\textsuperscript{\ddag} in the \emph{Philosophical Magazine}, ``On the contacts of lines and surfaces of the second order''). Consequently this mode of representing $\vartheta$ and $\omega$ will give rise to the discovery and specification of 24 different kinds of singularity in $\phi$, and the analytical characteristics of each of them. But there of course may, and in fact will, exist other singularities in $\phi$ besides those which have their correspondencies in the relations of these quadratic concomitants.} This second method, however, is not immediately applicable to the case of indices oddly even, that is of the form $4n+2$, to which the first method applies, equally as to the case $4n$; for if we make $2n+1=p$ and $q=2$, $\omega$ being of an odd degree, has no quadratic invariant; it has however a quadratic covariant, which will be of the second degree in respect to $\theta_1,\theta_2\ldots\theta_{p+1}$ as well as in respect to $\xi,\eta$; and if we call this $R$ and take the discriminant of $\vartheta+\lambda R$ in respect to the variables $\theta_1,\theta_2\ldots\theta_{p+1}$, we shall obtain, as I am indebted to a remark of my valued friend M. Hermite for bringing under my notice, a very beautiful and interesting function of $\lambda$, of which all the coefficients will be contravariants of $\phi$. Thus, let
\[
\phi=ax^6+6bx^5y+15cx^4y^2+20dx^3y^3+15ex^2y^4+6fxy^5+gy^6,
\]
\NFolio{S}{297}make
\[
x^3=\theta_1,
\quad 3x^2y=\theta_2,
\quad 3xy^2=\theta_3,
\quad y^3=\theta_4,
\]
so that
\[
\begin{aligned}
\vartheta={}&a\theta_1^2+2b\theta_1\theta_2+c\theta_2^2+2c\theta_1\theta_3+2d\theta_2\theta_3+2d\theta_1\theta_4+g\theta_4^2\\
&+2f\theta_3\theta_4+e\theta_3^2+2e\theta_4\theta_2,
\end{aligned}
\]
\[
\omega=(x\xi+y\eta)^3=\theta_1\xi^3+\theta_2\xi^2\eta+\theta_3\xi\eta^2+\theta_4\eta^3,
\]
\[
R=\left|\begin{array}{cc}
3\theta_1\xi+\theta_2\eta&\theta_2\xi+\theta_3\eta\\
\theta_2\xi+\theta_3\eta&\theta_3\xi+3\theta_4\eta
\end{array}\right|,
\]
\[
-R=\xi^2\theta_2^2+\eta^2\theta_3^2+\xi\eta\theta_2\theta_3-9\xi\eta\theta_1\theta_4-3\xi^2\theta_1\theta_3-3\eta^2\theta_2\theta_4.
\]
Consequently the discriminant in respect to $\theta_1,\theta_2,\theta_3,\theta_4$ of $\vartheta-2\lambda R$ becomes
\[
\left|\begin{array}{cccc}
a&b&c-3\lambda\xi^2&d-9\lambda\xi\eta\\
b&c+2\lambda\xi^2&d+\lambda\xi\eta&e-3\lambda\eta^2\\
c-3\lambda\xi^2&d+\lambda\xi\eta&e+2\lambda\eta^2&f\\
d-9\lambda\xi\eta&e-3\lambda\eta^2&f&g
\end{array}\right|.
\]
If this determinant be expanded as a function of $\lambda$, all the coefficients of the various powers of $\lambda$ will be contravariants to the given function $\phi$. The term involving $\lambda^4$ is zero. Let $\xi$ become $-y$ and $\eta$ become $x$, then the remaining terms (abstraction made of the powers of $\lambda$) become covariants of $\phi$. The first term (the coefficient of $\lambda^3$) becomes $\phi$ itself; the last term is the catalecticant, and thus we see, in general, that for functions of $x$ and $y$ of an oddly-even degree, a whole series of covariants may be interpolated between the function and its catalecticant, the dimensions in respect of the coefficients of $\phi$ in arriving at each step increasing by 1 unit and the degree in respect of the variables diminishing by 2 units. This is consequently a much simpler and more available scale than one with which I have been long previously acquainted, and which applies alike to functions of any even degree.

Thus, let $\phi(x,y)$ be of $2k$ dimensions; form all the even emanants of $\phi$, which will be all of the form
\[
\left(\xi\frac{d}{dx}+\eta\frac{d}{dy}\right)^{2\iota}\phi,
\]
and take their respective catalecticants in respect to $\xi$ and $\eta$. We shall in this way obtain a regular scale of covariants interpolated between the Hessian of $\phi$ (corresponding to $\iota=1$) and the catalecticant of $\phi$ (corresponding to $\iota=k$). If $\phi$ be of the degree $2k+1$, we shall have an analogous scale interpolated between the Hessian of $\phi$ and its canonizant; the latter term denoting the function which is the product of the $k+1$ linear functions of $x$ and $y$, the sum of whose $(2k+1)$th powers is identically equal to $\phi$\footnote{See Note (2) in Appendix.}.

By means of the Theory of the Plexus we may obtain various representations
\NFolio{S}{298}of the same invariant; thus, for example, if we take $F$ a function of $x,y$ of the fifth degree and form its Hessian $H$, that is
\[
\left|\begin{array}{cc}
\dfrac{d^2F}{dx^2}&\dfrac{d^2F}{dxdy}\\[9pt]
\dfrac{d^2F}{dydx}&\dfrac{d^2F}{dy^2}
\end{array}\right|,
\]
this will be a function of the sixth degree in $x,y$, and of the two orders in the coefficients. If we combine the two plexuses
\[
\frac{dF}{dx},\ \frac{dF}{dy};
\qquad
\frac{d^2H}{dx^2},\ \frac{d^2H}{dxdy},\ \frac{d^2H}{dy^2},
\]
we shall have five equations between which $x^4,x^3y,x^2y^2,xy^3,y^4$ may be eliminated dialytically; the resultant will be of the $2+3\cdot2$, that is the eighth order in the coefficients, and of the form $\Box F-I_4^2$, where $\Box F$ and $I_4$ are respectively the determinant and quintic invariant of $F$\Sic{88}, each affected with a proper numerical multiplier (the ``$B-A^2$'' of my supplemental essay on canonical forms) which, as Mr Cayley has remarked, may also be represented by the resultant of $P$; $\frac{dQ}{dx}$; $\frac{dQ}{dy}$ where $P$ and $Q$ are respectively the quadratic and cubic invariants in respect to $\xi$ and $\eta$ of
\[
\left(\xi\frac{d}{dx}+\eta\frac{d}{dy}\right)^4F.
\]

It will be well at this point to recapitulate in brief a method of elimination applicable to certain systems of functions published by me many years since in the \emph{Philosophical Magazine}, and to compare this method with that afforded by the theory of the plexus for finding an invariant for each of the very same systems, possessing all the external characters, formed in a precisely similar manner to, and not impossibly identical \emph{with}, the resultant of every such system. I shall devote my first moments of leisure to the ascertainment of this last most important point, as to the identity or otherwise of the plexus-invariant with the resultant. Take the case of three functions of $x,y,z$ (say $\phi,\psi,\omega$) each of the same degree $n$; to fix the ideas, suppose $n=3$: there are two purely algebraical processes (modifications of the same method and leading to identical results) by which the resultant of $\phi,\psi,\omega$ may be found. I shall call these processes the first and second respectively.

First process: Write
\[
\phi=x^2P+yQ+zR,
\qquad
\psi=x^2P'+yQ'+zR',
\qquad
\omega=x^2P''+yQ''+zR'',
\]
decompositions which may be effected in an infinite variety of manners, so that $P,Q,R$ shall be integer functions of $x,y,z$; take the linear resultant of $\phi,\psi,\omega$, in respect to $x^2,y,z$, which call $H_{2,1,1}$; this will evidently be
\NFolio{S}{299}of $9-4$, that is, of 5 dimensions. Form analogously the functions $H_{1,2,1},H_{1,1,2}; H_{2,1,1},H_{1,2,1},H_{1,1,2}$ constitute an auxiliary system of functions which vanish when $\phi,\psi,\omega$ vanish together; combine this auxiliary system with the augmentative system
\[
\begin{array}{cccccc}
x^2\phi,&y^2\phi,&z^2\phi,&xy\phi,&yz\phi,&zx\phi,\\
x^2\omega,&y^2\omega,&z^2\omega,&xy\omega,&yz\omega,&zx\omega,\\
x^2\psi,&y^2\psi,&z^2\psi,&xy\psi,&yz\psi,&zx\psi.
\end{array}
\]
We shall thus have in all $3+3\times6$, that is, 21 functions into which the 21 terms $x^5,x^4y,x^4z$, \&c. enter linearly: the linear resultant of these 21 functions is the resultant of $\phi,\psi,\omega$, clear of all extraneousness.

Second process: Write
\[
\phi=x^3P+yQ+zR,
\qquad
\psi=x^3P'+yQ'+zR',
\qquad
\omega=x^3P''+yQ''+zR'',
\]
and, as before, take the linear resultant $H_{3,1,1}$, which will however be of $9-5$, that is, of only 4 dimensions.

Again, take
\[
\phi=x^2L+y^2M+zN,
\qquad
\psi=x^2L'+y^2M'+zN',
\qquad
\omega=x^2L''+y^2M''+zN'',
\]
and form the determinant $H_{2,2,1}$; we shall thus have the auxiliary system
\[
H_{3,1,1},\quad H_{1,3,1},\quad H_{1,1,3},\quad H_{2,2,1},\quad H_{2,1,2},\quad H_{1,2,2}.
\]

Let this be combined with the augmentative system
\[
x\omega,\quad y\omega,\quad z\omega;\quad x\phi,\quad y\phi,\quad z\phi;\quad x\psi,\quad y\psi,\quad z\psi.
\]
Between these $6+9$, that is, 15 functions, the 15 terms $x^4,x^3y,x^3z$, \&c. may be linearly eliminated, and the resultant thus obtained will be precisely the same as that got by the preceding process.

Here we have 6 auxiliaries and 6 augmentatives\Sic{89}; the auxiliaries are of three dimensions in respect to the coefficients of $\phi,\psi,\omega$; the augmentatives of one dimension only; in the former process there were 3 auxiliaries and 18 augmentatives, $6\times3+9=27=3\times3+18$.

Now let this method be compared with the following:

First process: Take the 18 augmentatives $x^2\phi,x^2\omega,x^2\psi$, \&c. as in the first process of the algebraical method above explained; but in place of the 3 auxiliaries therein given, take another system of 9 as follows:
\NFolio{S}{300}Write the determinant
\[
\left|\begin{array}{ccc}
\dfrac{d\phi}{dx}&\dfrac{d\phi}{dy}&\dfrac{d\phi}{dz}\\[9pt]
\dfrac{d\psi}{dx}&\dfrac{d\psi}{dy}&\dfrac{d\psi}{dz}\\[9pt]
\dfrac{d\omega}{dx}&\dfrac{d\omega}{dy}&\dfrac{d\omega}{dz}
\end{array}\right|=R;
\]
\[
\frac{dR}{dx},\quad \frac{dR}{dy},\quad \frac{dR}{dz}
\]
form a concomitantive plexus; the 18 augmentatives form another; the linear resultant of these two plexuses will be an invariant of $\phi,\psi,\omega$, and of precisely the same dimensions as the resultant last found; if they are not identical it will be indeed a matter of exceeding wonder, and even more interesting than if they should be proved so to be.

Second process: Combine the augmentative plexus
\[
x\omega,\quad y\omega,\quad z\omega;\quad x\phi,\quad y\phi,\quad z\phi;\quad x\psi,\quad y\psi,\quad z\psi,
\]
with the differential plexus
\[
\frac{d^2R}{dx^2},\quad \frac{d^2R}{dxdy},\quad \frac{d^2R}{dy^2},\quad
\frac{d^2R}{dydz},\quad \frac{d^2R}{dz^2},\quad \frac{d^2R}{dzdx},
\]
we thus obtain a linear resultant in a manner precisely similar to that afforded by the second process of our algebraical method.

In general, if $\phi,\psi,\omega$ be of the degrees $n,n,n$, as there are two algebraical varieties of the linear method for finding the resultant, so are there two varieties of the concomitantive method for finding the resembling invariant. In both methods the augmentatives are identical; the only difference being in the auxiliary system.

In the first process the augmentative system will be got by operating upon each of the functions $\phi,\psi,\omega$, with the multipliers $x^{n-1},y^{n-1},z^{n-1}$, and the other homogeneous products of $x,y,z$; the auxiliary system by operating upon $R$ with the symbolical multipliers
\[
\left(\frac{d}{dx}\right)^{n-2},\quad
\left(\frac{d}{dy}\right)^{n-2},\quad
\left(\frac{d}{dz}\right)^{n-2},
\]
and the other homogeneous products of $\frac{d}{dx},\frac{d}{dy},\frac{d}{dz}$ of the degree $n-2$.

In the second process the augmentative system is formed by the aid of the multipliers $x^{n-2},y^{n-2},z^{n-2}$, \&c., and the auxiliary system by aid of
\[
\left(\frac{d}{dx}\right)^{n-1},\quad
\left(\frac{d}{dy}\right)^{n-1},\quad
\left(\frac{d}{dz}\right)^{n-1},\quad \&c.
\]

For the particular case of $n=2$ the first process of the concomitantive method is merely an application under its most symmetrical form of the first
\NFolio{S}{301}process of the general algebraical method. The second process of the concomitantive method for this same case (at least when $\phi,\psi,\omega$ are the partial differential coefficients of the same function of the third degree) has been shown by Dr Hesse to give the resultant, so that for this case, at all events, we know that each concomitantive auxiliary must be a linear function of the augmentatives and the algebraical auxiliaries.

Again, if we go to the system where $\phi,\psi,\omega$ are of the respective degrees $n,n,n+1$. In the algebraical method (for applying which there are no longer two, but one only process), the augmentative system is obtained by multiplying $\phi$ by the homogeneous products of $x^{n-1},x^{n-1}y,x^{n-1}z$\Sic{90}, \&c., $\psi$ by the like products, and $\omega$ by the homogeneous products $x^{n-2},x^{n-2}y$, \&c. The auxiliary system is made up of functions of the general form
\[
H_{p,q,r}\quad\text{where}\quad p+q+r=n+2,
\]
$H_{p,q,r}$ being the determinant obtained by writing
\[
\phi=Lx^p+My^q+Nz^r,
\qquad
\psi=L'x^p+M'y^q+N'z^r,
\qquad
\omega=L''x^p+M''y^q+N''z^r.
\]

And in like manner for the case of $\phi,\psi,\omega$, being of the respective degrees $n,n,n-1$, the augmentative system is obtained by affecting $\phi,\psi$ each with multipliers $x^{n-2},x^{n-2}y$, \&c., and $\omega$ with the multipliers $x^{n-1},x^{n-1}y$, \&c.

The number of functions (for either case) in the augmentative and auxiliary plexuses thus obtained will be found to be exactly equal to the number of terms in each such function, as shown by me in the paper alluded to. Let this be compared with the transcendental method (I use this word at this point in preference to concomitantive, because in fact the algebraical and differential auxiliary systems are both alike concomitantive plexuses to $\phi$). For the case of $n,n,n+1$, the Jacobian determinant $R$ of $\phi,\psi,\omega$ will be of the degree $3n-2$, and the system
\[
\left(\frac{d}{dx}\right)^{n-1}R,
\quad
\left(\frac{d}{dx}\right)^{n-2}\left(\frac{d}{dy}\right)R,
\quad \&c.
\]
combined with the augmentative systems
\[
\begin{array}{ccc}
x^{n-2}\omega,&x^{n-3}y\omega,&\&c.\\
x^{n-1}\phi,&x^{n-2}y\phi,&\&c.\\
x^{n-1}\psi,&x^{n-2}y\psi,&\&c.
\end{array}
\]
will give an invariant resembling (at least in generation and form) if not identical with the resultant of $\phi,\psi,\omega$. For the case of $\phi,\psi,\omega$ being of the degrees $n,n,n-1$, the Jacobian $R$ is of the degree $3n-4$ and
\[
\left(\frac{d}{dx}\right)^{n-2}R,
\quad
\left(\frac{d}{dx}\right)^{n-3}\frac{d}{dy}R,
\quad \&c.
\]
\NFolio{S}{302}is the system which, combined with the augmentative systems
\[
\begin{array}{ccc}
x^{n-2}\phi,&x^{n-3}y\phi,&\&c.\\
x^{n-2}\psi,&x^{n-3}y\psi,&\&c.\\
x^{n-1}\omega,&x^{n-2}y\omega,&\&c.
\end{array}
\]
will produce the resembling invariant.

Finally, for the last and more special case which the algebraical method applies to, namely of $\phi,\psi,\omega,\theta$, four quadratic functions of $x,y,z,t$, there can be here little doubt (upon the first impression) that in place of the algebraically obtained plexus
\[
H_{2,1,1,1},\quad H_{1,2,1,1},\quad H_{1,1,2,1},\quad H_{1,1,1,2},
\]
may be substituted the differential plexus
\[
\frac{dR}{dx},\quad \frac{dR}{dy},\quad \frac{dR}{dz},\quad \frac{dR}{dt},
\]
which, combined with the augmentatives
\[
x\phi,x\psi,x\omega,x\theta;
\quad y\phi,y\psi,y\omega,y\theta;
\quad z\phi,z\psi,z\omega,z\theta;
\quad t\phi,t\psi,t\omega,t\theta,
\]
will render possible the dialytic elimination of the 20 homogeneous products
\[
x^3,\quad x^2y,\quad x^2z,\quad x^2t,\quad xyz,\quad y^3,\quad \&c.\ \&c.\footnotemark
\]
\footnotetext{Subsequent reflection induces me to reject as very improbable the (at first view likely) conjecture of the identity of the resultant with the invariant which simulates its form, except in the proved cases of three quadratic functions and the strongly resembling case of four quadratic functions last adverted to in the text above. Did this identity obtain, analogy would indicate that the catalecticant of the Hessian of two homogeneous functions of the same degree in $x$, should be identical\Sic{91} with their resultant, which is easily demonstrated to be false, except when the functions are of the third degree.}

Upon precisely the same principles may be verified instantaneously the method given by Hesse (without demonstration) for finding the polar reciprocal of lines of the third and fourth orders, at least to the extent of seeing that the functions obtained by his methods are contravariants (of the right degree and order) of the function from which they are derived. The polar reciprocal to a \emph{surface} of the third degree may be obtained in the same manner.

Let $\phi(x,y,z,t)$ be the characteristic of such a surface. If we form a differential plexus of the first emanant of $\phi$ taken together with the concomitant $w=x\xi+y\eta+z\zeta+t\theta$, by operating with
\[
\frac{d}{dx},\quad\frac{d}{dy},\quad\frac{d}{dz},\quad\frac{d}{dt}
\]
upon
\[
\left(\xi'\frac{d}{dx}+\eta'\frac{d}{dy}+\zeta'\frac{d}{dz}+\theta'\frac{d}{dt}\right)(\phi+\lambda w),
\]
and combining this plexus with $x\xi'+y\eta'+z\zeta'+t\theta'$, the resultant taken in respect to $\xi',\eta',\zeta',\theta'$ (say $R$) will (according to the law of synthesis) be a
\NFolio{S}{303}contravariant to the system $\phi+\lambda w$ and $w$, and therefore to $\phi$, because $w$ is itself a concomitant to $\phi$. $R$ is of the third degree in $x,y,z,t$, as also in the coefficients of $\phi$. If we form a differential plexus of $R+\mu w$ analogous to that formed above with $\phi+\lambda w$, and combine these two plexuses with the augmentative system $xw,yw,zw,tw$, there will be $4+4+4$, that is, 12 functions containing the 12 terms $x^2,y^2,z^2,t^2,xy,xz,xt,yz,yt,zt,\lambda,\mu$, and the dialytic resultant, which will be found to be a contravariant of the twelfth degree in $\xi,\eta,\zeta,\theta$, and of the twelfth order in respect of the coefficients of $\phi$, will be (there can be little doubt) the polar reciprocal to the characteristic $\phi$.

A few remarks upon the analytical character of a polar reciprocal may be not out of place here. If $\phi$ be any homogeneous function of the degree $m$ of any number $(n)$ of variables $(x,y\ldots z)$, the object of the theory of polar reciprocals is to discover what is the relation between $\xi,\eta\ldots\zeta$ expressed in the simplest terms such that, when this equation is satisfied, $\xi x+\eta y+\cdots+\zeta z=0$ will be tangential to $\phi=0$. In order for this to take effect it is necessary that when any one of the variables $z$ is expressed in terms of the others $\ldots y,x$, and this value established in $\phi$, the discriminant of $\phi$, so transformed, should be zero. Consequently the characteristic of the polar reciprocal to $\phi$ is that rational integral function which is common to all the discriminants obtained by expressing $\phi$ (by aid of the equation $\xi x+\eta y+\cdots+\zeta z$\Sic{92}) as a function of any $(n-1)$ of the variables. Let $I_x$ be any invariant whatever of the order $r$ of $\phi_x$ (meaning by this last symbol what $\phi$ becomes when $x$ is eliminated), and $I_y\ldots I_z$ the corresponding invariants when $y\ldots z$ respectively are eliminated; $I_x$ will evidently be of the form $\frac{E_x}{(\xi)^{mr}}$, the numerator being an integer of $r$ dimensions in the coefficients of $\phi$ and of $mr$ dimensions in respect of $\xi,\eta\ldots\zeta$; and by the fundamental definition of invariants it may easily be shown that
\[
I_x:I_y:\cdots:I_z::\frac1{\xi^{\frac{mr}{n-1}}}:\frac1{\eta^{\frac{mr}{n-1}}}:\cdots:\frac1{\zeta^{\frac{mr}{n-1}}}\footnotemark,
\]
and therefore
\[
\frac{E_x}{\xi^p}=\frac{E_y}{\eta^p}=\cdots=\frac{E_z}{\zeta^p},
\qquad
\text{where }p=\frac{m(n-2)r}{n-1}.
\]
\footnotetext{We see indirectly from this, that for a function of $(n-1)$, say $\gamma$, variables of the degree $m$, an invariant of the order $r$ must be subject to the condition that $\frac{mr}{\gamma}=\text{an integer}$. This is easily shown upon independent grounds; when $\gamma=2$, $\frac{mr}{\gamma}$ must be not merely an integer but an \emph{even integer}, and doubtless some analogous law applies to the general case.}

Consequently all these quotients must be essentially integer, and any one of them will be of the order $r$ in respect of the coefficients of $\phi$ and of the
\NFolio{S}{304}degree $\frac{mr}{n-1}$ in respect of $\xi,\eta\ldots\zeta$. Consequently the polar characteristic of $\phi$, which is the common factor of the \emph{discriminants} of $I_x,I_y\ldots I_z$ (for which species of invariant $r$ evidently is equal to $(n-1)(m-1)^{n-2}$, the function being in fact the discriminant of a function of the $m$th degree of $(n-1)$ variables), will be of the order $(n-1)(m-1)^{n-2}$ in respect of the coefficients of $\phi$ and of the degree $m(m-1)^{n-2}$ in respect of the contragredients $\xi,\eta\ldots\zeta$.

As to what relates to the reciprocity which exists between $\phi$ and its polar reciprocal $\psi$, this is included in a much higher theory of elimination, one proposition of which may be enunciated somewhat to the effect following, namely that if $\phi$ be a homogeneous function of $x,y\ldots z$, and $\omega$ of $x,y\ldots z,u,v\ldots w$, and if, by aid of the equations
\[
\phi=0,
\qquad
\frac{d\phi}{dx}+\lambda\frac{d\omega}{dx}=0,
\qquad
\frac{d\phi}{dy}+\lambda\frac{d\omega}{dy}=0,
\qquad \cdots,
\qquad
\frac{d\phi}{dz}+\lambda\frac{d\omega}{dz}=0,
\]
$x,y\ldots z$ be eliminated and the resultant be called $\psi$, then the effect of performing a similar operation upon $\psi,\omega$, with respect to $u,v\ldots w$, as that just above indicated for the system $\phi,\omega$, with respect to $x,y\ldots z$, will be to give a resultant, one factor of which will be the primitive function $\phi$ over again. There is some reason for supposing that polar reciprocals, which are scarcely ever (if ever, except indeed for quadratic functions) the simplest contravariants to a given function, may be expressed algebraically by means of the simpler contravariants, in the same way as discriminants admit (in many, if not in all cases, with the same exception as above) of being represented as algebraical functions of invariants of a lower order or simpler form.

I close this section with the remark that every complete and unambiguous system of functions of the constants in a given form or set of forms \emph{characteristic}\footnote{I repeat here that a function or system of functions which severally equated to zero express unequivocally and completely the existence of any position or negation, is termed the characteristic of such position or negation. Thus for example the resultant of a group of equations is the characteristic of the possibility of their coexistence. The discriminant of a function of two variables is the characteristic of its possession of two equal factors; the catalecticant is the characteristic of its decomposability into the sum of a defined number of powers of linear functions of the variables, \&c.} of any singularity absolute or relative in such form or forms must
\NFolio{S}{305}constitute an invariantive plexus or set of invariantive plexuses. The system unambiguously characteristic of a singularity of an order $n$ will (except when $n=1$) almost universally consist of far more than $n$ functions, subject of course to the existence of syzygetic\footnote{Rational integer functions which admit of being multiplied severally by other rational integer functions such that the sum of the products is identically zero, are said to be ``syzygetically related.''} relations between any $(n+1)$ of such functions. The existence of multiple roots of a function of two variables is a specific, but by no means a peculiar case of singularity, and requires, for its complete and systematic elucidation, to be treated in connexion with the general theory of the subject.

\Cen{{\scshape Section III.} \emph{On Commutants.}}

The simplest species of commutant is the well-known common determinant.

If we combine each of the $n$ letters $a,b\ldots l$ with each of the other $n$, $\alpha,\beta\ldots\lambda$, we obtain $n^2$ combinations which may be used to denote the terms of a determinant of $n$ lines and columns, as thus:
\[
\begin{array}{cccc}
a\alpha,&a\beta&\cdots&a\lambda,\\
b\alpha,&b\beta&\cdots&b\lambda,\\
\cdots&\cdots&&\cdots\\
l\alpha,&l\beta&\cdots&l\lambda.
\end{array}
\]
It must be well understood that the single letters of either set are mere umbr\ae, or shadows of quantities, and only acquire a real signification when one letter of one set is combined with one of the other set. Instead of the inconvenient form above written, we may denote the determinant more simply by the matrix
\[
\begin{array}{cccc}a,&b,&c&\cdots l,\\ \alpha,&\beta,&\gamma&\cdots\lambda;\end{array}
\]
and to find the expanded value of such a matrix the rule is evidently to take one of the lines in all its $1,2,3\ldots n$ different forms\Sic{93}, arising from the permutations of the letters (or umbr\ae) which it contains; and then form the product of the $n$ quantities formed by the combination of the respective pairs of letters in the same vertical column, affecting such product with the sign of $+$ or $-$ according to the rule, that all products corresponding to arrangements of the terms subject to the permutation derivable from one another by an even number of interchanges are of the same, and by an odd number of interchanges of a contrary sign. If both lines are permuted and a similar rule applied, with the additional circumstance that the sign of the products
\NFolio{S}{306}is made to depend on the product of the algebraical signs due to the respective arrangements in the two lines of umbr\ae, it is evident that the result will be the same as when only one line is put into motion, save and except that a numerical factor $1\cdot2\cdot3\cdots n$ will affect each term. If the two sets of umbr\ae\ $a,b,c\ldots l;\ \alpha,\beta,\gamma\ldots\lambda$ be taken identical, and if it be convened that the order of the combination of any two letters shall not affect the value of the quantity thereby denoted,
\[
\begin{array}{cccc}
a,&b,&c&\cdots l\\
a,&b,&c&\cdots l
\end{array}
\]
will denote a symmetrical determinant.

If instead of two lines of umbr\ae, three or more be taken, the same principle of solution will continue to be applicable. Thus, if there be a matrix of any even number $r$ of lines each of $n$ umbr\ae,
\[
\begin{array}{cccc}
a_1,&b_1&\cdots&l_1,\\
a_2,&b_2&\cdots&l_2,\\
\cdots&\cdots&&\cdots\\
a_r,&b_r&\cdots&l_r,
\end{array}
\]
the first may be supposed to remain stationary, and the remaining $(r-1)$ lines each be taken in $1,2\ldots n$ different orders; every order in each line will be accompanied by its appropriate sign $+$ or $-$; and each different grouping in each line will give rise to a particular grouping of the letters read off in columns. The value of the commutant expressed by the above matrix will therefore consist of the sum of $(1\cdot2\cdots n)^{r-1}$ terms, each term being the product of $n$ quantities respectively symbolized by a group of $r$ letters and affected with the sign $+$ or $-$ according as the number of negative signs in the total of the arrangements of the lines (from the columnar reading off of which each such term is derived) is even or odd.

For example, the value of
\[
\begin{array}{cc}
a,&b,\\
c,&d,\\
e,&f,\\
g,&h,
\end{array}
\]
will be found by taking the $(1\cdot2)^3$ arrangements, as below,
\[
\begin{array}{cccccccc}
a,b,&a,b,&a,b,&a,b,&a,b,&a,b,&a,b,&a,b,\\
c,d,&d,c,&c,d,&d,c,&c,d,&d,c,&c,d,&d,c,\\
e,f,&e,f,&f,e,&f,e,&e,f,&e,f,&f,e,&f,e,\\
g,h,&g,h,&g,h,&g,h,&h,g,&h,g,&h,g,&h,g.
\end{array}
\]
The signs of $c,d$; $e,f$; $g,h$ being supposed $+$, those of $d,c$; $f,e$ and $h,g$ will be each $-$. Consequently the sum of the terms will be expressed by
\[
\begin{aligned}
&aceg\times bdfh-adeg\times bcfh-acfg\times bdeh+adfg\times bceh\\
&\quad -aceh\times bdfg+adeh\times bcfg+acfh\times bdeg-adfh\times bceg.
\end{aligned}
\]

\NFolio{S}{307}Commutants thus formed may be termed total commutants, because the entire of each line is made to pass through all its possible forms of arrangement. In total commutants it is necessary that the number of lines $r$ be even; for if taken odd, on making all the $r$ lines to change, instead of obtaining $1\cdot2\cdots n$ lines, the result obtained when all but one are made to change, it will be found that the latter will be repeated $\frac12(1\cdot2\cdots n)$ times with the sign $+$, and $\frac12(1\cdot2\cdots n)$ times with the sign $-$, so that the algebraical sum of the terms will be zero. Moreover the commutants of the species above described, besides being total, are simple, inasmuch as all the umbræ to be termed consist of single letters.

My first proposition in the application of the theory of commutants to that of forms is as follows:

Let $\phi$ be a function homogeneous and linear in respect to an even number $r$ of any systems whatever of variables, as
\[
x_1,\ y_1\ldots t_1;\qquad x_2,\ y_2\ldots t_2;\qquad x_r,\ y_r\ldots t_r.
\]

Form the commutant
\[
\begin{array}{ccc}
\dfrac{d}{dx_1},&\dfrac{d}{dy_1},&\cdots\dfrac{d}{dt_1},\\[0.7em]
\dfrac{d}{dx_2},&\dfrac{d}{dy_2},&\cdots\dfrac{d}{dt_2},\\[9pt]
\cdots&\cdots&\cdots\\[9pt]
\dfrac{d}{dx_r},&\dfrac{d}{dy_r},&\cdots\dfrac{d}{dt_r}.
\end{array}
\]
Let the general term of this commutant, expanded, be called
\[
F_{\theta_1}\times F_{\theta_2}\times\cdots\times F_{\theta_r},
\]
then is
\[
\Sigma F_{\theta_1}\!\cdot\!\phi\times F_{\theta_2}\!\cdot\!\phi\times\cdots\times F_{\theta_r}\!\cdot\!\phi
\]
a covariant or invariant, as the case may be, of $\phi$.

Be it observed that the march of the substitution for the different sets of variables in the above proposition is supposed to be perfectly independent. All the systems but one may undergo linear transformation, or they may all undergo distinct and disconnected transformations at the same time, and the proposition still continue applicable. It will however evidently be no less applicable should the march of substitution for any of the systems become cogredient or contragredient to that of any other systems.

If we suppose $\phi$ to be a function of an even degree $r$ of a single system of $n$ variables $x,y\ldots t$, so that the $r$ systems $x_1,y_1,\&c., x_2,y_2,\&c.\ldots x_r,y_r,\&c.$ become identical, we can at once infer from the above scheme the existence and mode of forming an invariant to $\phi$ of the order $n$. This last appears
\NFolio{S}{308}for the case $n=2$, and ought, for all other values of $n$, to have been known\footnote{That this was not known explicitly to and should have escaped the penetration of the sagacious author of the theory, and those who had studied his papers, must be attributed to the imperfection of the notation heretofore employed for denoting the coefficients of a homogeneous polynomial function. The umbral method of denoting such a function $\phi$ of the degree $r$ under the form of $(ax+by+\cdots+cz)^r$, which is equivalent to, but a more compendious and independent mode of mentally conceiving and handling the representation
\[
\left(x\frac{d}{dx}+y\frac{d}{dy}+\cdots+z\frac{d}{dz}\right)\phi\Sic{94},
\]
exhibits the true internal constitution of such functions, and necessarily leads to the discovery of their essential properties and attributes.} to the author of the immortal discovery of invariants, termed by him hyperdeterminants, in the sense which, according to the nomenclature here adopted, would be conveyed by the term hyperdiscriminants.

Before proceeding to discuss the theory of compound total commutants, or enlarging upon that of partial commutants, I shall make an interesting application of the preceding general proposition to the discovery of Aronhold's $S$ and $T$, the two invariants respectively of the fourth and sixth orders appertaining to a homogeneous cubic function (say $F$) of three variables $x,y,z$. These may be termed respectively $H_4$ and $H_6$. As to $H_6$ a theoretically possible but eminently prolix and ungraceful method immediately presents itself, namely to take $F^2=G$, and after forming the commutant with six lines,
\[
\begin{array}{ccc}
\dfrac{d}{dx},&\dfrac{d}{dy},&\dfrac{d}{dz},\\[9pt]
\dfrac{d}{dx},&\dfrac{d}{dy},&\dfrac{d}{dz},\\[9pt]
\dfrac{d}{dx},&\dfrac{d}{dy},&\dfrac{d}{dz},\\[9pt]
\dfrac{d}{dx},&\dfrac{d}{dy},&\dfrac{d}{dz},\\[9pt]
\dfrac{d}{dx},&\dfrac{d}{dy},&\dfrac{d}{dz},\\[9pt]
\dfrac{d}{dx},&\dfrac{d}{dy},&\dfrac{d}{dz},
\end{array}
\]
to operate with the $6^5$ ternary products of which this is made up upon $G$: the result being an invariant of $G$, will be so to $F$, and being of the third degree in respect to the coefficients of $G$, will be of the sixth in respect to those of $F$. It will evidently therefore be $H_6$, or at least a numerical multiple of $H_6$, the form of which, inasmuch as the only other invariant is $H_4$, we know in form to be unique. But the general theorem affords another and probably the
\NFolio{S}{309}most practically compendious\footnote{Having since this was printed been favoured with a view of some of the proof-sheets of Mr Salmon's most valuable Second Part of his \emph{System of Analytical Geometry} (about to appear, and which is calculated, in my opinion, to awaken a higher idea of and excite a new taste for geometrical researches in this country), I find that I am mistaken in this point; the less symmetrical method operated with by Mr Salmon being decidedly the shortest for practically obtaining $S$ and $T$ in the general case. Symmetry, like the grace of an eastern robe, has not unfrequently to be purchased at the expense of some sacrifice of freedom and rapidity of action.} solution as regards $H_6$, of which the question admits.

Let $G$\footnote{$G$ is the mixed concomitant to the given cubic function, which is halfway (so to speak) between it and its polar reciprocal. In fact, when the operation is repeated upon $G$, which was executed upon the given function to obtain $G$ (that is, when we \emph{border} the Hessian of $G$ in respect to $x,y,z$, vertically and horizontally with the column and line $\xi,\eta,\zeta$) the determinant thereby represented becomes the polar reciprocal to the given function.} represent the mixed concomitant to $F$ formed by the bordered determinant
\[
\left|\begin{array}{cccc}
\dfrac{d^2F}{dx^2}&\dfrac{d^2F}{dx\,dy}&\dfrac{d^2F}{dx\,dz}&\xi\\[0.6em]
\dfrac{d^2F}{dy\,dx}&\dfrac{d^2F}{dy^2}&\dfrac{d^2F}{dy\,dz}&\eta\\[0.6em]
\dfrac{d^2F}{dz\,dx}&\dfrac{d^2F}{dz\,dy}&\dfrac{d^2F}{dz^2}&\zeta\\[0.6em]
\xi&\eta&\zeta&0
\end{array}\right|.
\]
$G$ is a function of the second order as to $x,y,z$, and of the like order in respect to $\xi,\eta,\zeta$, which two systems will be respectively cogredient and contragredient in respect to the $x,y,z$ system in $F$. In other words, which is all we need to look to, $G$ is a concomitant of $F$, and so also will be
\[
G+\lambda(x\xi+y\eta+z\zeta)^2,
\]
which may be termed $H$. Form now the commutant
\[
\begin{array}{ccc}
\dfrac{d}{dx},&\dfrac{d}{dy},&\dfrac{d}{dz},\\[0.6em]
\dfrac{d}{dx},&\dfrac{d}{dy},&\dfrac{d}{dz},\\[0.6em]
\dfrac{d}{d\xi},&\dfrac{d}{d\eta},&\dfrac{d}{d\zeta},\\[0.6em]
\dfrac{d}{d\xi},&\dfrac{d}{d\eta},&\dfrac{d}{d\zeta},
\end{array}
\]
this being applied to $H$ will give an invariant (the fact that the march of the substitutions for the systems $x,y,z;\xi,\eta,\zeta$ is contrary, being completely immaterial to the applicability of the general theorem above given);
\NFolio{S}{310}the commutant so formed will be a cubic function of $\lambda$, in which the coefficient of $\lambda^8$\Sic{95} is a numerical quantity, that of $\lambda^2$ is zero, that of $\lambda$ is $H_4$ and the constant term is $H_6$.

Thus for example let $F=x^3+y^3+z^3+6mxyz$, then
\[
G=\left|\begin{array}{cccc}
x&mz&my&\xi\\
mz&y&mx&\eta\\
my&mx&z&\zeta\\
\xi&\eta&\zeta&0
\end{array}\right|
\]
and therefore
\[
H=\Sigma\{(\lambda-m^2)x^2\xi^2+(\lambda+m^2)2yz\eta\zeta
+yz\xi^2-2mx^2\eta\zeta\},
\]
the $\Sigma$ implying the sum of similar terms with reference to the interchanges between $x,\xi;\ y,\eta;\ z,\zeta$.

In developing the commutant above, the first line may be kept in a fixed position; for the sake of brevity, $(x),(y),(z);(\xi),(\eta),(\zeta)$ may be written in the place of
\[
\frac{d}{dx},\quad\frac{d}{dy},\quad\frac{d}{dz};\qquad
\frac{d}{d\xi},\quad\frac{d}{d\eta},\quad\frac{d}{d\zeta},
\]
and it will readily be seen that the only effective arrangements will be as underwritten:
\[
\begin{array}{cccccc}
(x)(y)(z)&(x)(y)(z)&(x)(y)(z)&&&\\
(x)(y)(z)&(x)(y)(z)&(x)(y)(z)&&&\\
(\xi)(\eta)(\zeta)&(\eta)(\zeta)(\xi)&(\zeta)(\xi)(\eta)&&&\\
(\xi)(\eta)(\zeta)&(\zeta)(\xi)(\eta)&(\eta)(\zeta)(\xi)&&&\\[0.35em]
(x)(y)(z)&(x)(y)(z)&(x)(y)(z)&(x)(y)(z)&(x)(y)(z)&(x)(y)(z)\\
(x)(z)(y)&(x)(z)(y)&(\zeta)(\eta)(\xi)\Sic{96}&(z)(y)(x)&(y)(x)(z)&(y)(x)(z)\\
(\xi)(\eta)(\zeta)&(\xi)(\zeta)(\eta)&(\xi)(\eta)(\zeta)&(\zeta)(\eta)(\xi)&(\xi)(\eta)(\zeta)&(\eta)(\xi)(\zeta)\\
(\xi)(\zeta)(\eta)&(\xi)(\eta)(\zeta)&(\zeta)(\eta)(\xi)&(\xi)(\eta)(\zeta)&(\eta)(\xi)(\zeta)&(\xi)(\eta)(\zeta)\\[0.35em]
(x)(y)(z)&(x)(y)(z)&(x)(y)(z)&(x)(y)(z)&(x)(y)(z)&(x)(y)(z)\\
(x)(z)(y)&(x)(z)(y)&(z)(x)(y)\Sic{97}&(z)(y)(x)&(y)(x)(z)&(y)(x)(z)\\
(\eta)(\zeta)(\xi)&(\zeta)(\eta)(\xi)&(\xi)(\zeta)(\eta)&(\zeta)(\xi)(\eta)&(\eta)(\zeta)(\xi)&(\xi)(\zeta)(\eta)\\
(\zeta)(\eta)(\xi)&(\eta)(\zeta)(\xi)&(\zeta)(\xi)(\eta)&(\xi)(\zeta)(\eta)&(\xi)(\zeta)(\eta)&(\eta)(\zeta)(\xi)\\[0.35em]
(x)(y)(z)&(x)(y)(z)&(x)(y)(z)&(x)(y)(z)&(x)(y)(z)&(x)(y)(z)\\
(y)(z)(x)&(z)(x)(y)&(y)(z)(x)&(y)(z)(x)&(z)(x)(y)&(z)(x)(y)\\
(\zeta)(\xi)(\eta)&(\eta)(\zeta)(\xi)&(\xi)(\eta)(\zeta)&(\eta)(\zeta)(\xi)&(\xi)(\eta)(\zeta)&(\zeta)(\xi)(\eta)\\
(\xi)(\zeta)(\eta)&(\eta)(\zeta)(\xi)&(\eta)(\zeta)(\xi)\Sic{98}&(\xi)(\eta)(\zeta)&(\zeta)(\xi)(\eta)&(\xi)(\eta)(\zeta)
\end{array}
\]
\NFolio{S}{311}The signs of the four lines in each of these arrangements are two alike, and two contrary to the signs of the correspondent lines in the first arrangement; hence the effective sign is the same for all, and the result, after rejecting from each term the common factor $-16$, is seen, from inspection, to be
\[
4(\lambda-m^2)^3-8m^3+6(\lambda-m^2)(\lambda+m^2)^2-12m(\lambda+m^2)
+2(\lambda+m^2)^3+1,
\]
which is equal to
\[
12\lambda^3+0\cdot\lambda^2-12(m-m^4)\lambda+1-20m^3-8m^6;
\]
here the coefficients $m-m^4$ and $1-20m^3-8m^6$ are the two invariants (Aronhold's $S$ and $T$) for the canonical form operated upon; and it will be observed that
\[
(1-20m^3-8m^6)^2+64(m-m^4)^3=(1+8m^3)^3,
\]
which is easily proved to be the discriminant of
\[
x^3+y^3+z^3+6mxyz.
\]

It may however be observed, that this is not the discriminant of the function in $\lambda$ just found, as reasons of analogy\footnote{The biquadratic function of $x,y$ having only one parameter, and therefore two invariants, its theory possesses striking analogies to the theory of the cubic function of three letters. The function in $\lambda$ which gives these invariants for the first-named function, according to the method given in the first section, has the same discriminant as the function itself.} might have suggested it probably would be: in order that this might be the case, the coefficient of $\lambda^3$ should be 4 instead of 12, and of $\lambda$, $m-m^4$ instead of $m^4-m$. There is ground for supposing that another function of $\lambda$ may be found by a different method, in which this relation will take effect.

The theorem above given for simple total commutants admits of an interesting application to the general case of a function $F$ of the $n$th degree, in respect to each of two independent systems of two variables $x,y;\xi,\eta$. Let $F$ be symbolically represented by $(ax+by)^n(\alpha\xi+\beta\eta)^n$, so that $a^n\alpha^n$ represents the coefficient of $x^n\xi^n$, $na^{n-1}b\alpha^n$\Sic{99} of $x^{n-1}y\xi^2$, \&c. \&c.; then the commutant
\[
\begin{array}{ccr}
a,&b,&(1)\\
a,&b,&(2)\\
\cdots&\cdots&\\
a,&b,&(n)\\
\alpha,&\beta,&(1)\\
\alpha,&\beta,&(2)\\
\cdots&\cdots&\\
\alpha,&\beta,&(n)
\end{array}
\]
will represent a quadratic invariant of $F$, which will contain $(n+1)^2$ coefficients. By expanding this commutant we obtain a general expression for the invariant under a very interesting form.

\NFolio{S}{312}I now proceed to give the general theorem for compound total commutants as applicable to the discovery of invariants.

Let there be a function of $m$ disconnected classes of systems of variables; let the systems in the same class be supposed all distinct but cogredient with one another. The function is supposed to be linear in respect to each system in each class, and the number of systems is the same for all the classes, and the number of variables the same in each system. This function may then be represented symbolically under the form
\[
\begin{aligned}
&({}^{1}a_1\cdot{}^{1}x_1+{}^{1}b_1\cdot{}^{1}y_1+\cdots+{}^{1}l_1\cdot{}^{1}t_1)
({}^{1}a_2\cdot{}^{1}x_2+{}^{1}b_2\cdot{}^{1}y_2+\cdots+{}^{1}l_2\cdot{}^{1}t_2)\\
&\quad\cdots({}^{1}a_n\cdot{}^{1}x_n+{}^{1}b_n\cdot{}^{1}y_n+\ldots{}^{1}l_n\cdot{}^{1}t_n)\\
&\times({}^{2}a_1\cdot{}^{2}x_1+{}^{2}b_1\cdot{}^{2}y_1+\cdots+{}^{2}l_1\cdot{}^{2}t_1)
({}^{2}a_2\cdot{}^{2}x_2+{}^{2}b_2\cdot{}^{2}y_2+\cdots+{}^{2}l_2\cdot{}^{2}t_2)\\
&\quad\cdots({}^{2}a_n\cdot{}^{2}x_n+{}^{2}b_n\cdot{}^{2}y_n+\ldots{}^{2}l_n\cdot{}^{2}t_n)\\
&\times\&c.\\
&\times({}^{p}a_1\cdot{}^{p}x_1+{}^{p}b_1\cdot{}^{p}y_1+\cdots+{}^{p}l_1\cdot{}^{p}t_1)
({}^{p}a_2\cdot{}^{p}x_2+{}^{p}b_2\cdot{}^{p}y_2+\cdots+{}^{p}l_2\cdot{}^{p}t_2)\\
&\quad\cdots({}^{p}a_n\cdot{}^{p}x_n+{}^{p}b_n\cdot{}^{p}y_n+\ldots{}^{p}l_n\cdot{}^{p}t_n).
\end{aligned}
\]

In this expression the $x,y\ldots t$'s are all real, but the $a,b\ldots l$'s all umbral; in fact, ${}^{f}a_g,{}^{f}b_g$, \&c. may be understood to denote
\[
\frac{d}{d\,{}^{f}x_g},\qquad \frac{d}{d\,{}^{f}y_g},\quad \&c.
\]

The $n$ systems of variables in each of the sets above written are supposed to be cogredient \emph{inter se}.

Take the symbolical product of the first set, first making \emph{for the moment}
\[
{}^{1}x_1={}^{1}x_2=\cdots{}^{1}x_n=x,\quad \&c.\ \&c.,\qquad
{}^{1}t_1={}^{1}t_2=\cdots{}^{1}t_n=t;
\]
and let the coefficients of the several terms
\[
x^n,\quad x^{n-1}y\ldots \&c.,
\]
be called
\[
{}^{1}A_1,\quad {}^{1}A_2\ldots{}^{1}A_\mu,
\]
where $\mu$ is the number of terms contained in a homogeneous function of the $n$th degree of the $m$ variables $x,y\ldots t$. In like manner proceed with each of the lines, and then write down the commutant
\[
\begin{array}{cccc}
{}^{1}A_1,&{}^{1}A_2,&\cdots&{}^{1}A_\mu,\\
{}^{2}A_1,&{}^{2}A_2,&\cdots&{}^{2}A_\mu,\\
\cdots&\cdots&&\cdots\\
{}^{p}A_1,&{}^{p}A_2,&\cdots&{}^{p}A_\mu.
\end{array}
\]
This commutant is an invariant of $F$: it will of course be remembered that, unless $p$ is even, the commutant vanishes.

\NFolio{S}{313}Thus, for example, take two sets of two systems of two variables: in all four systems,
\[
x,y;\quad \xi,\eta:\quad p,q;\quad \phi,\psi,
\]
each couple of systems on either side of the colon (:) being cogredient \emph{inter se}: and let $F$ be symbolically represented by
\[
(ax+by)(\alpha\xi+\beta\eta)(lp+mq)(\lambda\phi+\mu\psi);
\]
then the invariant given by the theorem will be the commutant
\[
\begin{array}{ccc}
a\alpha;&a\beta+\alpha b;&b\beta,\\
l\lambda;&l\mu+\lambda m;&m\mu.
\end{array}
\]
The six positions of this are as below written (the first three being positive and the second three negative)
\[
\begin{array}{ccc}
a\alpha;\ a\beta+\alpha b;\ b\beta,&
a\alpha;\ a\beta+\alpha b;\ b\beta,&
a\alpha;\ a\beta+\alpha b;\ b\beta,\\
l\lambda;\ l\mu+\lambda m;\ m\mu,&
l\mu+\lambda m;\ m\mu;\ l\lambda,&
m\mu;\ l\lambda;\ l\mu+\lambda m,\\[0.4em]
a\alpha;\ a\beta+\alpha b;\ b\beta,&
a\alpha;\ a\beta+\alpha b;\ b\beta,&
a\alpha;\ a\beta+\alpha b;\ b\beta,\\
l\mu+\lambda m;\ l\lambda;\ m\mu,&
l\lambda;\ m\mu;\ l\mu+\lambda m,&
m\mu;\ l\mu+\lambda m;\ l\lambda.
\end{array}
\]
If we write $F$ under its explicit form,
\[
\begin{aligned}
&Ax\xi p\phi+Bx\xi p\psi+Cx\xi q\phi+Dx\xi q\psi\\
&+A'x\eta p\phi+B'x\eta p\psi+C'x\eta q\phi+D'x\eta q\psi\\
&+A''y\xi p\phi+B''y\xi p\psi+C''y\xi q\phi+D''y\xi q\psi\\
&+A'''y\eta p\phi+B'''y\eta p\psi+C'''y\eta q\phi+D'''y\eta q\psi,
\end{aligned}
\]
we have identically the relations following,
\[
\begin{array}{llll}
a\alpha l\lambda=A,&a\alpha l\mu=B,&a\alpha m\lambda=C,&a\alpha m\mu=D,\\
a\beta l\lambda=A',&a\beta l\mu=B',&a\beta m\lambda=C',&a\beta m\mu=D',\\
b\alpha l\lambda=A'',&b\alpha l\mu=B'',&b\alpha m\lambda=C'',&b\alpha m\mu=D'',\\
b\beta l\lambda=A''',&b\beta l\mu=B''',&b\beta m\lambda=C''',&b\beta m\mu=D''',
\end{array}
\]
and the commutant expanded becomes
\[
\begin{aligned}
&A(B'+C''+C'+B'')D'''+(B+C)(D'+D'')A'''\\
&\quad+D(A'+A'')(B'''+C''')-(B+C)(A'+A'')D'''\\
&\quad-A(D'+D'')(B'''+C''')-D(B'+C''+C'+B'')A'''.
\end{aligned}
\]

In the foregoing the $x$'s in the several lines were \emph{for the moment} taken identical, in order the more easily to explain the law of formation of the
\NFolio{S}{314}quantities $A$. But suppose that they become actually identical for the same line. $F$ then becomes a function of the $n$th degree in respect to each of $p$ systems of variables, and may be represented symbolically under the form
\[
({}^{1}a\,{}^{1}x+{}^{1}b\,{}^{1}y+\cdots+{}^{1}l\,{}^{1}t)^n
\times({}^{2}a\,{}^{2}x+{}^{2}b\,{}^{2}y+\cdots+{}^{2}l\,{}^{2}t)^n
\cdots\times({}^{p}a\,{}^{p}x+{}^{p}b\,{}^{p}y+\cdots+{}^{p}l\,{}^{p}t)^n.
\]

We may still further limit the generality of the theorem by supposing
\[
{}^{1}x={}^{2}x=\cdots{}^{p}x=x,\qquad
{}^{1}y={}^{2}y=\cdots{}^{p}y=y,\qquad
\cdots,\qquad
{}^{1}t={}^{2}t=\cdots{}^{p}t=t;
\]
$F$ then becomes
\[
(ax+by+\cdots+lt)^{np}.
\]
Accordingly, as many different factors as can be found contained an even number of times in the exponent of the function, so many invariants can be formed immediately from a function of any number of variables $m$ by the method of total commutation.

If one of these factors be called $n$, the commutant corresponding thereto will be of the order
\[
\frac{(n+1)(n+2)\cdots(n+m-1)}{1\cdot2\cdots(m-1)}
\]
in respect to the coefficients. Thus take $m=2$, so that
\[
F=(ax+by)^{np}.
\]

The general form of such a commutant will be found by taking $A_1,A_2\ldots A_{n+1}$ the coefficients of the several combinations of $x,y$ in $(ax+by)^n$, from which the numerical coefficients $n,\frac12n(n-1)$, \&c. may be rejected, as only introducing a numerical factor into the result; the commutant will therefore be expressed by means of the form
\[
\begin{array}{rcl}
a^n;&a^{n-1}b;\ a^{n-2}b^2\ldots;&b^n,\qquad (1)\\
a^n;&a^{n-1}b;\ a^{n-2}b^2\ldots;&b^n,\qquad (2)\\
\multicolumn{3}{c}{\cdots\cdots\cdots\cdots\cdots}\\
a^n;&a^{n-1}b;\ a^{n-2}b^2\ldots;&b^n.\qquad (p)
\end{array}
\]

If $p=2$, the compound commutant
\[
\begin{array}{cccc}
a^n;&a^{n-1}b;&\cdots;&b^n,\\
a^n;&a^{n-1}b;&\cdots;&b^n,
\end{array}
\]
\NFolio{S}{315}will easily be seen to be only another form for the catalecticant of $(ax+by)^{2n}$. Thus, let $n=2$,
\[
(ax+by)^4=Ax^4+4Bx^3y+6Cx^2y^2+4Dxy^3+Ey^4;
\]
so that
\[
a^4=A,\qquad a^3b=B,\qquad a^2b^2=C,\qquad ab^3=D,\qquad b^4=E.
\]

The commutant (which is of the form of the matrix to an ordinary determinant, with the exception that the umbræ enter compoundly instead of simply into the several terms separated by the marks of punctuation), will be
\[
\begin{array}{ccc}
a^2;&ab;&b^2,\\
a^2;&ab;&b^2:
\end{array}
\]
this, written in the six forms
\[
\begin{array}{ccc}
\left.\begin{array}{ccc}a^2;&ab;&b^2\\a^2;&ab;&b^2\end{array}\right\}&
\left.\begin{array}{ccc}a^2;&ab;&b^2\\a^2;&b^2;&ab\end{array}\right\}&
\left.\begin{array}{ccc}a^2;&ab;&b^2\\ab;&a^2;&b^2\end{array}\right\}\\[1.0em]
\left.\begin{array}{ccc}a^2;&ab;&b^2\\b^2;&ab;&a^2\end{array}\right\}&
\left.\begin{array}{ccc}a^2;&ab;&b^2\\ab;&b^2;&a^2\end{array}\right\}&
\left.\begin{array}{ccc}a^2;&ab;&b^2\\b^2;&a^2;&ab\end{array}\right\}
\end{array}
\]
gives the expression
\[
a^4\times a^2b^2\times b^4-a^4\times(ab^3)^2-b^4\times(a^3b)^2-(a^2b^2)^3
+2a^3b\times ab^3\times a^2b^2;
\]
that is
\[
ACE-AD^2-EB^2-C^3+2BCD.
\]

One important observation may here be made of a fact which otherwise might easily escape attention, which is, that commutants, where the same terms simple or compound are found in all or several of the lines, in general give rise to products, some of them equal and with the same sign, and others equal but with the \emph{contrary} sign.

This last phenomenon does not manifest itself in commutants appertaining to functions of two variables of the two particular and different species which first and most naturally present themselves, namely where there are only two lines or only two columns\footnote{These commutants give respectively the quadrinvariant and the catalecticant, the former of which alone was formerly recognised by Mr Cayley as a commutant.}---I believe that it displays itself in every other case of commutantives to functions of two variables. Thus it is that algebraical expressions derived from given functions disguise their symmetry; to make which come to light it becomes necessary to add terms of contrary sign to such expressions. As an example, the reader is invited to develope the cubic invariant of a function of $x$ and $y$, symbolically expressed by $(ax+by)^8$, where
\[
a^8=A,\qquad a^7b=B\ldots ab^7=H,\qquad b^8=I,
\]
\NFolio{S}{316}by means of the commutant
\[
\begin{array}{ccc}
a^2,&ab,&b^2,\\
a^2,&ab,&b^2,\\
a^2,&ab,&b^2,\\
a^2,&ab,&b^2.\footnotemark
\end{array}
\]
\footnotetext{ The number of terms resulting from the independent permutation of each of the 3 linear lines is $6^3$, that is 216; but the actual result is (using small letters instead of large) $P-Q$, where
\[
\begin{aligned}
P&=aei+3ag^2+12beh+3c^2i+24cf^2+24d^2g+15e^3,\\
Q&=4afh+4bid+8bgf+22ceg+8chd+36def,
\end{aligned}
\]
so that the effective number of permutations is only 164. The difference between this and 216 divided by 216 may be termed the Index of Demolition, which we see in this case is $\frac{52}{216}$ or $\frac{13}{54}$; that is, somewhat less than $\frac14$. For the cubic invariant of the function of the fourth degree this index is zero, all the permutations being effective. If we take the cubic invariant of the function $ax^{12}+12bx^{11}y+66cx^{10}y^2+\&c.+my^{12}$ under the form $P-Q$, we shall find
\[
\begin{aligned}
P&=6ahl+10ajj+6bfm+54bhk+54cfl+155cii+10ddm+430dgj\\
&\quad+155eek+520ehh+520ffl+280ggg,\\
Q&=agm+15aik+30bgl+50bij+15cem+4cgk+150chj+30del+210dfk\\
&\quad+250dhi+230efj+555egl+660fgh.
\end{aligned}
\]
The number of terms in $P$ and $Q$ is of course the same, and will be found to be 2200 for each; so that out of the $6^5$, that is 7776 permutations of the 5 lower rows, only 4400 are effective, and the index of demolition becomes $\frac{3300}{7776}$\Sic{100}, that is $\frac{275}{648}$, or rather greater than $\frac{5}{12}$. The Index of Demolition thus goes on constantly increasing as the degree of the function rises; probably (?) it converges either towards $\frac12$ or else towards unity. In arranging the terms it will be found most convenient to adopt, as I have done above, the dictionary method of sequence. The computations are greatly facilitated by the circumstance of the effect of any arrangement of each of the 5 lower lines not being altered when these \emph{lines} are permuted with one another; this gives rise to the subdivision of the 7776 permutations into groups as follows: 6 of 120 identical terms, 60 of 60, 36 of 20, 60 of 30, 24 of 20, 30 of 10, 30 of 5, and 6 of 1. So that the total number of permutational arrangements to be constructed is only 252. Other methods of abridging the labour will readily suggest themselves to the practical computer. The total number of the \emph{groups} of terms is of course always known \emph{à priori}, and, for instance, in the case before us, must be equal to the number of ways in which $\frac12(12\times3)$, that is the number 18, can be divided into 3 parts, none of which is to exceed the number 12, that is 25; for the cubic invariant of the function of the eighth degree of two variables it is the number of ways in which 12 can be divided into 3 parts, of which none shall exceed 8, and so forth, zeros being always understood to be admissible; and of course in general for an invariant of the order $r$ to a function of the degree $n$ of $i$ variables, the number of distinct terms is in general the number of ways in which $\frac{nr}{i}$ can be divided into $r$ parts, of which none shall exceed $n$, subject however always to the possibility in particular cases of a diminution in consequence of some of the groups assuming zero for their coefficient.}

Suppose $F$ to be the general even-degreed function of two variables of the degree $2np$.

Let
\[
H=\left(\xi\frac{d}{dy}-\eta\frac{d}{dx}\right)^{np}F+\lambda(x\xi+y\eta)^{np},
\]
and express $H$ umbrally under the form
\[
(ax+by)^{np}(\alpha\xi+\beta\eta)^{np}.
\]
\NFolio{S}{317}The commutant
\[
\begin{array}{ccccr}
a^n,&a^{n-1}b&\cdots&b^n,&(1)\\
a^n,&a^{n-1}b&\cdots&b^n,&(2)\\
\multicolumn{4}{c}{\cdots\cdots\cdots\cdots}&\\
a^n,&a^{n-1}b&\cdots&b^n,&(p)\\
\alpha^n,&\alpha^{n-1}\beta&\cdots&\beta^n,&(1)\\
\alpha^n,&\alpha^{n-1}\beta&\cdots&\beta^n,&(2)\\
\multicolumn{4}{c}{\cdots\cdots\cdots\cdots}&\\
\alpha^n,&\alpha^{n-1}\beta&\cdots&\beta^n,&(p)
\end{array}
\]
will be a function of $\lambda$, and all the several coefficients will be invariants of $F$\footnote{By substituting the symbols $\frac{d}{dx},\frac{d}{dy}$, \&c. in place of the \emph{umbræ} $a,b$, \&c., the theorem is easily stated for covariants generally. But in applying the commutantive method to obtain covariants, or rather in the statement of the results flowing from each application, it is never necessary to go beyond the case of invariants, because the commutantive covariants of any given homogeneous function are always identical with commutantive invariants of emanants of the same function.}.

When $p=1$ we obtain the $\Lambda$ given in the preceding section, and originally published by me in the \emph{Philosophical Magazine} for the month of November, 1851. The $\Lambda$ obtained on this supposition has for its coefficients a series of independent invariants, commencing with the catalecticant and closing with the quadratic invariant. When $p$ has any other value, we observe a similar series commencing with a commutantive invariant of a lower order than the catalecticant, but always closing with the quadratic invariant. Thus, for example, when $2np=8$, we may obtain by the preceding theorem three different quadratic functions; one giving the invariants of the orders 5, 4, 3, 2, the second those of the orders 3, 2, the third the invariant of the order 2.

In this case the invariants of the same order given by the different $\Lambda$'s are the same to numerical factors \emph{près}. Whether this is always necessarily the case is a point reserved for further examination.

The commutants applied in the preceding theorems have been called by me total commutants, because the total of each line of umbræ is permuted in every possible manner. If the lines be divided into segments, and the permutation be local for each segment instead of extending itself over the whole line, we then arrive at the notion of partial commutants, to which I have also (in concert with Mr Cayley) given the distinctive name of Intermutants. In order to find the invariants of functions of odd degrees, the theory of total commutants requires the process of commutation to be applied, not immediately to the coefficients of the proposed function, but to some derived concomitant form. I became early sensible of this imperfection, and stated to the friend above named, to whom I had previously
\NFolio{S}{318}imparted my general method of total commutation, my conviction of the existence of a qualified or restricted method of permutation, whereby the invariants of the cubic function, for instance, of two and of three letters would admit, without the aid of a derived form, of being represented. Many months ago, when I was engaged in this important research, and had made some considerable steps towards the representation of the invariant, that is, the discriminant of the cubic function of $x$ and $y$, under the form of a single permutant, I was surprised by a note from the friend above alluded to, announcing that he had succeeded in fixing the form of the permutant of which I was at that moment in search. It is with no intention of complaining of this interference on the part of one to whose example and conversation I feel so deeply indebted, (and the undisputed author of the theory of Invariants,) that I may be permitted to say that, independent of the intervention of this communication, I must inevitably have succeeded in shaping my method so as to furnish the form in question; and that with greater certainty, after my theory of commutants had furnished me with the precedent of permutable forms giving rise to terms identical in value but affected with contrary signs. As I have understood that Mr Cayley is likely to develop this part of the subject in the present number of the \emph{Journal}, it will be the less necessary for me to enter at any length into the theory of partial commutants on the present occasion.

The method of partial commutation is a simple but most important corollary from that of total commutation hereinbefore explained. To fix the ideas, conceive a class of $p$ cogredient systems, and that there are $qr$ such classes perfectly independent. Proceed to divide these $qr$ classes in any manner whatever into $r$ sets, each containing $q$ classes; and form the symbol of the total commutant corresponding to each such set. Now let these commutants be placed side by side against one another, and transpose the terms in each compound line thus formed once for all, but in any arbitrary manner. Then permute in every possible way all those symbols in each line, \emph{inter se}, which belong to the same class, and operate with the symbols thus produced by reading off the vertical columns and attending to the rule of the $+$ and $-$ signs, as in the case of a total commutant; the result will be a commutant of the form operated upon. For instance, let $p=1,\ q=3,\ r=2$, and let the number of variables in each system be 2. Form the commutant operators
\[
\begin{array}{cc|cc}
\dfrac{d}{dx},&\dfrac{d}{dy},&\dfrac{d}{d\xi},&\dfrac{d}{d\eta},\\[0.6em]
\dfrac{d}{dp},&\dfrac{d}{dt},&\dfrac{d}{d\phi},&\dfrac{d}{d\theta},\\[0.6em]
\dfrac{d}{dr},&\dfrac{d}{ds},&\dfrac{d}{d\rho},&\dfrac{d}{d\sigma}.
\end{array}
\]
\NFolio{S}{319}Interchange \emph{in any manner} but \emph{once for all} the symbols in each line, as thus:
\[
\begin{array}{cccc}
\dfrac{d}{dx},&\dfrac{d}{dy},&\dfrac{d}{d\xi},&\dfrac{d}{d\eta},\\[0.6em]
\dfrac{d}{d\phi},&\dfrac{d}{dp},&\dfrac{d}{dt},&\dfrac{d}{d\theta},\\[0.6em]
\dfrac{d}{ds},&\dfrac{d}{d\rho},&\dfrac{d}{dr},&\dfrac{d}{d\sigma}.
\end{array}
\]
Now permute, \emph{inter se}, the variables of each system, as
\[
\frac{d}{dx},\frac{d}{dy};\qquad \frac{d}{dp},\frac{d}{dt},\quad \&c.;
\]
the total number of the operative forms resulting will be $(1\cdot2)^6$, and the sum of the $(1\cdot2)^6$ quantities, half positive and half negative, formed after the type of
\[
\Sigma\left\{
\frac{d}{dx}\frac{d}{d\phi}\frac{d}{ds}U\times
\frac{d}{dy}\frac{d}{dp}\frac{d}{d\rho}U
\times
\frac{d}{d\xi}\frac{d}{d\theta}\frac{d}{dr}U\times
\frac{d}{d\eta}\frac{d}{dt}\frac{d}{d\sigma}U
\right\},
\]
$U$ being supposed to be a function homogeneous in
\[
x,y;\quad \xi,\eta;\quad p,t;\quad \phi,\theta;\quad r,s;\quad \rho,\sigma,
\]
will be a covariant of $U$.

The proof of the truth of this proposition is contained in what is shown in the Notes of the Appendix for total commutants, it being only necessary to make the systems which are independent vary consecutively, and then apply the inference to the supposition of their varying simultaneously.

It may be extended to the more general supposition of classes of an unequal number of cogredient systems of unequal numbers of variables in each, the only condition apparently required being that the number of distinct terms shall be the same in each line of the final commutantive operator. The important remark to be made is, that in applying this theorem there is nothing to prevent any of the systems being made \emph{identical}; or, in other words, a given function of one system of variables may be regarded as a function of as many different, although coincident, sets as we may choose to suppose. Thus, suppose
\[
U=Ax^2+2Bxy+Cy^2,
\]
we may take the partial commutant formed of the two total commutant operators
\[
\begin{array}{cc}
\dfrac{d}{dx},&\dfrac{d}{dy},\\[0.6em]
\dfrac{d}{dx},&\dfrac{d}{dy},
\end{array}
\]
\NFolio{S}{320}combined with itself. If we write them in the same order,
\[
\begin{array}{cccc}
\dfrac{\dot d}{dx},&\dfrac{\dot d}{dy},&\dfrac{\acute d}{dx},&\dfrac{\acute d}{dy},\\[0.6em]
\dfrac{\dot d}{dx},&\dfrac{\dot d}{dy},&\dfrac{\acute d}{dx},&\dfrac{\acute d}{dy},
\end{array}
\]
(where I use the dots and dashes to distinguish those in the same line which are considered as belonging to the same class, and therefore as permutable, \emph{inter se}), we shall evidently obtain $4\{AC-B^2\}^2$; if we commence with a permutation, so as to have the form of operation
\[
\begin{array}{cccc}
\dfrac{\dot d}{dx},&\dfrac{\dot d}{dy},&\dfrac{\acute d}{dx},&\dfrac{\acute d}{dy},\\[0.6em]
\dfrac{\dot d}{dx},&\dfrac{\acute d}{dy},&\dfrac{\acute d}{dx},&\dfrac{\dot d}{dy},
\end{array}
\]
it will be found that we obtain $2\{AC-B^2\}^2$.

Again, suppose that we have
\[
U=Ax^3+3Bx^2y+3Cxy^2+Dy^3.
\]

If we write
\[
\begin{array}{cccc}
\dfrac{\dot d}{dx},&\dfrac{\dot d}{dy},&\dfrac{\acute d}{dx},&\dfrac{\acute d}{dy},\\[0.6em]
\dfrac{\dot d}{dx},&\dfrac{\dot d}{dy},&\dfrac{\acute d}{dx},&\dfrac{\acute d}{dy},\\[0.6em]
\dfrac{\dot d}{dx},&\dfrac{\dot d}{dy},&\dfrac{\acute d}{dx},&\dfrac{\acute d}{dy},
\end{array}
\]
the value of the commutant would come out zero; but if we make a permutation, and write
\[
\begin{array}{cccc}
\dfrac{\dot d}{dx},&\dfrac{\dot d}{dy},&\dfrac{\acute d}{dx},&\dfrac{\acute d}{dy},\\[0.6em]
\dfrac{\dot d}{dx},&\dfrac{\dot d}{dy},&\dfrac{\acute d}{dx},&\dfrac{\acute d}{dy},\\[0.6em]
\dfrac{\dot d}{dx},&\dfrac{\acute d}{dy},&\dfrac{\acute d}{dx},&\dfrac{\dot d}{dy},
\end{array}
\]
the operation indicated by the above performed upon $U$, will give a multiple of the discriminant of $U$.

\NFolio{S}{321}In like manner we may represent Aronhold's Sextic Invariant of the form $(x,y,z)^3$ by means of the partial commutant
\[
\begin{array}{cccccc}
\dfrac{\dot d}{dx},&\dfrac{\dot d}{dy},&\dfrac{\dot d}{dz},&
\dfrac{\acute d}{dx},&\dfrac{\acute d}{dy},&\dfrac{\acute d}{dz},\\[0.7em]
\dfrac{\acute d}{dx},&\dfrac{\dot d}{dy},&\dfrac{\dot d}{dz},&
\dfrac{\dot d}{dx},&\dfrac{\acute d}{dy},&\dfrac{\acute d}{dz},\\[0.7em]
\dfrac{\acute d}{dx},&\dfrac{\acute d}{dy},&\dfrac{\dot d}{dz},&
\dfrac{\dot d}{dx},&\dfrac{\dot d}{dy},&\dfrac{\acute d}{dz}.
\end{array}
\]

If we make
\[
V=\left(\xi'\frac{d}{d\xi}+\eta'\frac{d}{d\eta}+\zeta'\frac{d}{d\zeta}\right)
\left(\xi\frac{d}{dx}+\eta\frac{d}{dy}+\zeta\frac{d}{dz}\right)^2(x,y,z)^3,
\]
and use $H$ to signify the determinant
\[
\left|\begin{array}{ccc}
x&y&z\\
\xi&\eta&\zeta\\
\xi'&\eta'&\zeta'
\end{array}\right|,
\]
which is evidently an universal triple covariant, and make
\[
W=V+\lambda H,
\]
and apply to $W$ the partial commutantive symbol
\[
\begin{array}{cccccc}
\dfrac{\dot d}{dx},&\dfrac{\dot d}{dy},&\dfrac{\dot d}{dz},&
\dfrac{\acute d}{dx},&\dfrac{\acute d}{dy},&\dfrac{\acute d}{dz},\\[0.7em]
\dfrac{\acute d}{d\xi},&\dfrac{\dot d}{d\eta},&\dfrac{\dot d}{d\zeta},&
\dfrac{\dot d}{d\xi},&\dfrac{\acute d}{d\eta},&\dfrac{\acute d}{d\zeta},\\[0.7em]
\dfrac{\acute d}{d\xi'},&\dfrac{\acute d}{d\eta'},&\dfrac{\dot d}{d\zeta'},&
\dfrac{\dot d}{d\xi'},&\dfrac{\dot d}{d\eta'},&\dfrac{\acute d}{d\zeta'},
\end{array}
\]
we shall obtain a function of $\lambda$ of which all the odd powers and the second power will disappear\Sic{101}, and such that the coefficients of $\lambda^2$ and the constant term will be Aronhold's $S$ and $T$, and the discriminant of the entire function in respect to $\lambda^2$ (if not for the distribution assigned to the dots and dashes in the foregoing, at least for some other distribution) may not improbably be the discriminant of the given function $(x,y,z)^3$.

\Cen{\NFolio{S}{322}{\scshape Notes in Appendix.}}

(1) More generally, in as many ways as the number $n$ can be divided into parts, in so many ways can a given function of one set of variables be as it were \emph{unravelled} so as to furnish concomitant forms.

For instance, the form $ax^3+3bx^2y+3cxy^2+dy^3$ has for a concomitant
\[
aux+buy+bvx+cvy+cwx+dwy,
\]
where $u,v,w$ are cogredient with $x^2,2xy,y^2$; and also
\[
auu'x+buu'y+buv'x+bvu'x+cvv'x+cvu'y+cuv'y+dvv'y,
\]
where $u,v;\ u',v'$ are cogredient with each other and with $x$ and $y$; and the proposition in the text may be best derived from this more general theorem by dividing the index into equal parts, forming as many systems as there are such parts, and then identifying the systems so formed.

(2) The following additional example will illustrate the power of this method.

Let $\phi=(x,y,z)^4$ be the general function of the fourth degree. Form by \emph{unravelment} the concomitant form $(u,v,w,p,q,r)^2$ (say $P$) where $u,v,w,p,q,r$ are cogredient with $x^2,y^2,z^2,2zy,2xz,2yx$.

Again, the universal concomitant $(x\xi+y\eta+z\zeta)^2$ will have for its concomitant
\[
u\xi^2+v\eta^2+w\zeta^2+p\eta\zeta+q\zeta\xi+r\xi\eta,
\]
where $\xi,\eta,\zeta$ are contragredient to $x,y,z$. Now take the reciprocal polar of this last form with respect to $\xi,\eta,\zeta$; that is,
\[
\Sigma\left(vw-\frac14p^2\right)x_1^2
+2\Sigma\left(\frac14qr-\frac12pu\right)y_1z_1,\qquad \text{(say }G\text{),}
\]
where $x_1,y_1,z_1$, being contragredient to $\xi,\eta,\zeta$, will be cogredient with $x,y,z$. $P+\lambda G$ is a quadratic function of the six variables $u,v,w,p,q,r$, and its discriminant will give a function of $\lambda$ of the sixth degree, all of whose even coefficients will be covariants of $\phi$. If we replace $x_1,y_1,z_1$ by $x,y,z$, these even coefficients will be respectively (understanding that \emph{order} refers to the dimensions \emph{quoad} the coefficients of $\phi$ and \emph{degree} to the dimensions \emph{quoad} $x,y,z$) as follows:
\NFolio{S}{323}\[
\begin{array}{ccc}
\text{Of order }6&\text{degree}&0,\\
\text{'' }5&\text{''}&2,\\
\text{'' }4&\text{''}&4,\\
\text{'' }3&\text{''}&6,\\
\text{'' }2&\text{''}&8,\\
\text{'' }1&\text{''}&10,\\
\text{'' }0&\text{''}&12.
\end{array}
\]
The two last coefficients must evidently be identically zero. It is \emph{possible} that some of the others may be so too: as regards the one of the third order and sixth degree, this is of the same form as, and may be identical with, the Hessian of $\phi$; as regards the one of the fourth order and fourth degree, this may be $\phi$ itself multiplied by the cubic invariant (which the theory of Section III. proves to exist) of $\phi$. But the covariants of the fifth order and second degree, and of the second order and eighth degree, if they are not identically zero, and if the latter is not $\phi^2$ (which a trial or two of some very simple cases will easily establish one way or the other) are probably irreducible forms. The existence of a correlated conic section to a curve of the fourth order, if established, would be particularly interesting, and its geometrical meaning would well deserve being elicited.

(3) If any form $(f)$ of the degree $n$ be written symbolically,
\[
(a_1x_1+a_2x_2+\cdots+a_\iota x_\iota)^n,
\]
where $x_1,x_2\ldots x_\iota$ are real but $a_1,a_2\ldots a_\iota$ umbral, and if $I_r$ be any invariant of the order $r$ in respect of the real coefficients of $(f)$, it is easily seen by reason of $I_r$ remaining unaltered when $x_1,x_2\ldots x_\iota$ become respectively $f_1x_1,f_2x_2\ldots f_\iota x_\iota$, provided that $f_1,f_2\ldots f_\iota=1$\Sic{102}, that each term in $I_r$ expressed by means of the umbræ, must contain an equal number of times $a_1,a_2\ldots a_\iota$, so that each such term will contain $\frac{nr}{\iota}$ of each of them, of course differently subdivided and grouped; hence we have the universal condition that $\frac{nr}{\iota}$ must be an integer; but this is less stringent than the actual condition, which is that $\frac{nr}{\iota}$ must be an integer of a certain form; for instance, as before observed, when $\iota=2$, $\frac{nr}{\iota}$ must be an \emph{even} integer.

(4) To prove the theorem given in the text for total simple commutants it is only necessary to bear in mind that whenever two columns in any total commutant become identical, the commutant vanishes. To fix the ideas, take the commutant formed of lines similar to $\frac{d}{dx},\frac{d}{dy},\frac{d}{dz}$, written
\NFolio{S}{324}under one another; let there be $r$ such lines, the total number of terms will be $(1\cdot2\cdot3)^r$: the $1\cdot2\cdot3$ positions of the line written above will correspond to $(1\cdot2\cdot3)^{r-1}$ several groupings of the remaining lines. Now when $x,y,z$ undergo a unimodular linear substitution, $\frac{d}{dx},\frac{d}{dy},\frac{d}{dz}$ will undergo a related substitution not coincident with that of $x,y,z$, but still unimodular; let $x,y,z$ change, all the other systems remaining fixed, and suppose
\[
\frac{d}{dx},\quad\frac{d}{dy},\quad\frac{d}{dz}
\]
to become respectively
\[
f\frac{d}{dx}+g\frac{d}{dy}+h\frac{d}{dz},\qquad
f'\frac{d}{dx}+g'\frac{d}{dy}+h'\frac{d}{dz},\qquad
f''\frac{d}{dx}+g''\frac{d}{dy}+h''\frac{d}{dz},
\]
then each of the $(1\cdot2\cdot3)^{r-1}$ groups of the terms arising from the permutation of $\frac{d}{dx},\frac{d}{dy},\frac{d}{dz}$ will subdivide into 27 groups, of which we may reject those in which any of the terms $\left(\frac{d}{dx},\frac{d}{dy},\frac{d}{dz}\right)$ occurs twice or three times; accordingly there will be left only the six effective orders of permutations,
\[
\left(f\frac{d}{dx},\ g'\frac{d}{dy},\ h''\frac{d}{dz}\right);\qquad
\left(f\frac{d}{dx},\ h'\frac{d}{dz},\ g''\frac{d}{dy}\right);\quad \&c.
\]
consequently each of the $(1\cdot2\cdot3)^{r-1}$ groups gives rise to 6 times 6 products whose sum will be
\[
\left|\begin{array}{ccc}
f''&g''&h''\\
f'&g'&h'\\
f&g&h
\end{array}\right|
\times \text{ the sum of the 6 products corresponding}
\]
to the permutations of $\frac{d}{dx},\frac{d}{dy},\frac{d}{dz}$; and therefore, the transformations being unimodular, the sum of the products corresponding to the entire $(1\cdot2\cdot3)^r$ permutations remains constant when $x,y,z$ change. In like manner, all the systems may change one after the other, and consequently all of them at the same time without affecting the value of the commutant: and in like manner for the general case. \textsc{q.e.d.}

(5) The truth of the proposition relative to compound commutants and the mode of the demonstration will be apparent from the subjoined example.

Let the function be supposed to be
\[
(ax+by)(a'x'+b'y')(\alpha\xi+\beta\eta)(\alpha'\xi'+\beta'\eta'),
\]
\NFolio{S}{325}where $x,y;\ x',y'$ are cogredient and $\xi,\eta;\ \xi',\eta'$ cogredient; the $a,b,\alpha,\beta$, \&c. are of course mere umbræ. Now take the compound commutant
\[
\begin{array}{ccc}
aa',&ab'+a'b,&bb',\\
\alpha\alpha',&\alpha\beta'+\alpha'\beta,&\beta\beta'.
\end{array}
\]
Let $x,y;\ x',y'$ undergo a linear substitution, and, accordingly,
\[
\begin{array}{rcl}
\text{let }a&\text{ become }&fa+gb,\\
a'&\text{ '' }&fa'+gb',\\
b&\text{ '' }&ha+kb,\\
b'&\text{ '' }&ha'+kb',
\end{array}
\]
$f,g,h,k$ being of course actual and not umbral; then the above commutant will be easily seen to decompose into 6 others, which will be equal to the original commutant multiplied by the determinant
\[
\left|\begin{array}{ccc}
f^2&2fg&g^2\\
fh&fk+gh&gk\\
h^2&2hk&k^2
\end{array}\right|,
\]
which is equal to $(fk-gh)^3$, that is $=1$.

And so in general, which shows, as in the preceding note, that all the classes of cogredient systems may be transformed successively one after the other, and therefore simultaneously, without altering the value of the commutant.

(6) In the last May Number of the \emph{Journal}, Mr Boole, to whose modest labours the subject is perhaps at least as much indebted as to any one other writer, has given a theorem\footnote{Mr Boole applied his theorem to obtain the cubic invariant of $(x,y)^4$, say $\phi(x,y)$, by operating upon its Hessian with $\phi\left(\frac{d}{dy},-\frac{d}{dx}\right)$. More generally, when $\phi(x,y)=(x,y)^{2n}$, the catalecticant of the antepenultimate emanant of $\phi$ is also of the degree $2n$; and this, when operated upon by $\phi\left(\frac{d}{dy},-\frac{d}{dx}\right)$, will give an invariant of the order $n+1$, which is probably identical with the catalecticant of $\phi$ itself. There exists a most interesting transformation of the catalecticant of any emanant of a function of any degree in $x,y$, whether even or odd, under the form of a determinant some of the lines of which contain combinations only of $x$ and $y$, without any of the coefficients, and all the rest the coefficients only of the given function without $x$ or $y$. The Hessian being the catalecticant of the second emanant is of course included within this statement.}, (14) p.~94, the excellent idea contained in which there is no difficulty in shaping so as to render it generalizable by aid of the theory of contravariants. It may be regarded in some sort a pendant or reciprocal to the Eisenstein-Hermite theorem, presented by me under a wider aspect in the First Section of this paper.

\NFolio{S}{326}Let $\phi(x,y\ldots z)$ have any contravariant $\theta(x,y\ldots z)$; then will
\[
\phi\left(\frac{d}{dx},\frac{d}{dy}\ldots\frac{d}{dz}\right)\cdot\theta(x,y\ldots z)
\]
be a contravariant of $\phi$. For orthogonal transformations the terms contravariant and covariant coincide, and the theorem for this case appears to have been known to Mr Boole, see (15), same page. More generally, if $\psi$ and $\theta$ be any two concomitants of $\phi$, the algebraical product $\psi\theta$ will also be a concomitant of $\phi$, provided that the systems of variables in $\psi$ and $\theta$ have all distinct names, or that those which bear the same names are cogredient with one another. If this proviso does not hold good, the product in question will evidently be no longer a concomitant of $\phi$. Let however $\Psi$ denote what $\psi$ becomes, and $\vartheta$ what $\theta$ becomes, when in place of the variables $x,y\ldots z$ of every two contragredient synonymous systems in $\psi$ and $\theta$ we write
\[
\frac{d}{dx},\frac{d}{dy}\ldots\frac{d}{dz},
\]
then will $\vartheta\psi$ and $\Psi\theta$ be each of them concomitants of $\phi$, the synonymous systems becoming cogredient with $\psi$ in the one case and with $\theta$ in the other.

(7) There is one principle of \emph{paramount} importance which has not been touched upon in the preceding pages, which I am very far from supposing to exhaust the fundamental conceptions of the subject, (indeed, not to name other points of enquiry, I have reason to suppose that the idea of contragredience itself admits of indefinite extension through the medium of the reciprocal properties of commutants; the particular kind of contragredience hereinbefore considered having reference to the reciprocal properties of ordinary determinants only).

The principle now in question consists in introducing the idea of \emph{continuous} or \emph{infinitesimal} variation into the theory. To fix the ideas, suppose $C$ to be a function of the coefficients of $\phi(x,y,z)$, such that it remains unaltered when $x,y,z$ become respectively $fx,gy,hz$, provided that $fgh=1$. Next, suppose that $C$ does not alter when $x$ becomes $x+ey+\epsilon z$, when $e$ and $\epsilon$ are indefinitely small: it is easily and obviously demonstrable that if this be true for $e$ and $\epsilon$ indefinitely small, it must be true for \emph{all} values of $e$ and $\epsilon$. Again, suppose that $C$ alters neither when $x$ receives such an infinitesimal increment, $y$ and $z$ remaining constant, nor when $y$ nor $z$ separately receive corresponding increments, $z,x$ and $x,y$ in the respective cases remaining constant; it then follows from what has been stated above that this remains true for finite increments to $x$ or $y$ or $z$ separately; and hence it may easily be shown that $C$ will remain constant for any \emph{concurrent} linear transformations of $x,y,z$, when the modulus is unity. This all-important principle enables us at once to fix the form of the symmetrical functions of the roots of $\phi\left(\frac{x}{y},1\right)$ which represent invariants of $\phi(x,y)$ when the coefficient of the
\NFolio{S}{327}highest power of $x$ is made unity. It also \emph{instantaneously} gives the necessary and \emph{sufficient} conditions to which an invariant of any given order of any homogeneous function whatever is subject, and thereby reduces the problem of discovering invariants to a definite form. But as these conditions coincide with those which have been stated to me as derived from other considerations by the gentleman whose labours in this department are \emph{concomitant} with my own, I feel myself bound to abstain from pressing my conclusions until he has given his results to the press.

(8) By aid of the general principle enunciated in Note (6) above, we can easily obtain Aronhold's $S$ and $T$. Let $U$ be the given cubic function of $x,y,z$, and let $G(x,y,z;\xi,\eta,\zeta)$ be the polar reciprocal in respect to $\xi,\eta,\zeta$ of
\[
\left(\xi\frac{d}{dx}+\eta\frac{d}{dy}+\zeta\frac{d}{dz}\right)^2U,
\]
then $G(\xi,\eta,\zeta;\ x,y,z)$ as well as the former $G$ will be a concomitant to $U$, but the homonymous systems of variables in the two $G$'s will be contragredient; and, accordingly,
\[
G\left(\frac{d}{dx},\frac{d}{dy},\frac{d}{dz};\frac{d}{d\xi},\frac{d}{d\eta},\frac{d}{d\zeta}\right)\cdot
G(\xi,\eta,\zeta;\ x,y,z)
\]
will be a concomitant to $U$; this concomitant is readily seen to be an invariant of the fourth order; that is, Aronhold's $S$. Again, from $S$, by means of the Eisenstein-Hermite theorem, we may derive a form $K(x,y,z)$ of the third degree in $x,y,z$, and whose coefficients will be of three dimensions; and, accordingly, if the Hessian of $U$ be called $H(U)$,
\[
K\left(\frac{d}{dx},\frac{d}{dy},\frac{d}{dz}\right)\cdot H(U)
\]
will be a Sextic Invariant of $U$, that is, Aronhold's $T$.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{43}{1852}{On the Principles of the Calculus of Forms}
\PaperTitle{On the Principles of the Calculus of Forms}\SourceLine{Cambridge and Dublin Mathematical Journal, VII. (1852), pp.~179--217}

\Sub{Part I. \quad Section IV. \quad {\normalfont\itshape Reciprocity, also Properties and Analogies of certain Invariants, \&c.}}

\NFolio{S}{328}It will hereafter be found extremely convenient to represent all systems of variables cogredient with the original system in the primitive form by letters of the Roman, and all contragredient systems by letters of the Greek alphabet; the rules for concomitance may then be applied without paying any regard to the distinction between the direction of the march of the substitutions, the variables at the close of each operation as it were telling their own tale in respect of being cogredients or contragredients. This distinction has not (as it should have) been uniformly observed in the preceding sections; as, for instance, in the notation for emanants which have been derived by the application of the symbol
\[
\left(\xi\frac{d}{dx}+\eta\frac{d}{dy}+\&c.\right)^2,
\]
instead of the more appropriate one
\[
\left(x'\frac{d}{dx}+y'\frac{d}{dy}+\&c.\right)^2.
\]

The observations in this section will refer exclusively to points of doctrine which have been started in the preceding sections in such order as they more readily happen to present themselves. And, first, as to some important applications of the reciprocity method referred to in Notes (6) and (8) of the Appendix.

The practical application of this method will be found greatly facilitated by the rule that $x,y,z$, \&c. may always in any combination of concomitants be replaced respectively by
\[
\frac{d}{d\xi},\quad \frac{d}{d\eta},\quad \frac{d}{d\zeta},\quad \&c.,
\]
and \emph{vice versâ}. I shall apply this prolific principle of reciprocity to elucidate some of the properties and relations of Aronhold's $S$ and $T$, and certain other kindred forms. This $S$ and $T$ are the quartinvariant and sextinvariant respectively of a cubic of three variables. I give the names of $s$ and $t$ to the quadrinvariant and cubinvariant of the quartic function of two variables. Furthermore, whoever will consider attentively the remarks made in Section II. of the foregoing relative to reciprocal polars, will apprehend without any difficulty that to every invariant of a function of any degree of any number of variables will
\NFolio{S}{329}correspond a contravariant of a function of the same degree of variables one more in number, and that between such invariants, whatever relations exist expressed independently of all other quantities, precisely the same relations must exist between the corresponding contravariants. Thus, then, to $s$ and $t$ the two invariants of $(x,y)^4$ will correspond two contravariants $\sigma$ and $\tau$ of $(x,y,z)^4$, and to $S$ and $T$ the two invariants of $(x,y,z)^3$ will correspond $\Sigma$ and $\vartheta$ two contravariants of $(x,y,z,t)^3$. Calling $r$ the resultant of $(x,y)^4$, $R$ the resultant of $(x,y,z)^3$, $\rho$ the polar reciprocal, or, more briefly, the reciprocant of $(x,y,z)^4$, and $(R)$ the reciprocant of $(x,y,z,t)^3$, we have the following equations (presuming that all the quantities are previously affected with the proper numerical multipliers), namely
\[
r=s^3+t^2,\qquad \rho=\sigma^3+\tau^2,
\]
\[
R=S^3+T^2,\qquad (R)=\Sigma^3+\vartheta^2.
\]
I propose in this First Annotation to point out the remarkable analogies which exist between the modes of generating the four pairs of quantities $s,t$, \&c., the functions severally corresponding to which I shall call $u,\omega,U,\Omega$. The Hessian corresponding to any of these functions will be denoted by an $H$ prefixed, and when we have to consider, not the pure Hessian, but the matrix formed from it by adding a vertical and horizontal border of variables, the same in number but contragredient to the variable of the function (as, for instance, the Hessian of $u$ bordered with $\xi,\eta$ horizontally and vertically, or of $U$ with $\xi,\eta,\zeta$), then I shall denote the result by the ruled symbol $\overline H$, and if there be occasion to add two borders, as $\xi,\eta,\zeta;\xi',\eta',\zeta'$, both repeated in the horizontal and vertical directions, the result will be typified by the doubly ruled $\overline{\overline H}$.

Now, in the first place, as observed by me in Note (8) of the Appendix in the last number; if we call the coefficients of $U$ (10 in number) $a,b,c,d$, \&c., we have
\[
S=\overline H\!\left\{
\frac{d}{d\xi},\frac{d}{d\eta},\frac{d}{d\zeta};
\frac{d}{dx},\frac{d}{dy},\frac{d}{dz}\right\}
\overline H\{x,y,z;\xi,\eta,\zeta\},
\]
also
\[
T=\frac{dS}{da}\frac{d^3H}{dx^3}
+\frac{dS}{db}\frac{d^3H}{d^2x\,dy}\Sic{103}
+\frac{dS}{dc}\frac{d^3H}{d^2x\,dz}+\&c.
\]
I will now add the further important relation
\[
S^2=\frac{dT}{da}\frac{d^3H}{dx^3}
+\frac{dT}{db}\frac{d^3H}{d^2x\,dy}
+\frac{dT}{dc}\frac{d^3H}{d^2x\,dz}+\&c.\footnote{It will be found hereafter convenient to designate contravariants formed in this manner from invariants as \emph{Evects} of such invariants or contravariants, and according to the number of times that such process of derivation is applied, 1st, 2nd, 3rd, \&c. evects. Such evects form a peculiar class, and when considered generally, without reference to the base to which they refer, they may be termed evectants. Evectants will be again distinguishable according as their base is an invariant simply or a contravariant. Perhaps the terms pure and affected evectants may serve to mark this distinction.},
\]
\NFolio{S}{330}so that it will be observed if all the derivatives of $S$ are zero, $T$ is zero, and \emph{vice versâ}.

Precisely in the same way, using $h$ and $\overline h$ to denote respectively the Hessian of $u$ and the same bordered with $\xi,\eta$, we have
\[
s=\overline h\!\left(\frac{d}{d\xi},\frac{d}{d\eta};
\frac{d}{dx},\frac{d}{dy}\right)\overline h(x,y;\xi,\eta),
\]
\[
t=\frac{ds}{da}\frac{d^4h}{dx^4}
+\frac{ds}{db}\frac{d^4h}{dx^3dy}
+\frac{ds}{dc}\frac{d^4h}{dx^2dy^2}+\&c.
\]
\[
s^2=\frac{dt}{da}\frac{d^4h}{dx^4}
+\frac{dt}{db}\frac{d^4h}{dx^3dy}
+\frac{dt}{dc}\frac{d^4h}{dx^2dy^2}+\&c.
\]
Again, taking $(\overline{\overline H})$ the second bordered Hessian of $\Omega$; that is, $\Omega$ bordered as well horizontally as vertically with the double lines and columns $\xi,\eta,\zeta,\theta;\xi',\eta',\zeta',\theta'$,
\[
\begin{aligned}
\Sigma&=(\overline{\overline H})\!\left(
\frac{d}{d\xi},\frac{d}{d\eta},\frac{d}{d\zeta},\frac{d}{d\theta};
\frac{d}{dx},\frac{d}{dy},\frac{d}{dz},\frac{d}{dt};
\xi',\eta',\zeta',\theta'\right)\\
&\qquad{}\times
(\overline{\overline H})(x,y,z,t;\xi,\eta,\zeta,\theta;\xi',\eta',\zeta',\theta'),
\end{aligned}
\]
\[
\vartheta=\frac{d\Sigma}{da}\frac{d^3\overline H}{dx^3}
+\frac{d\Sigma}{db}\frac{d^3\overline H}{dx^2dy}
+\frac{d\Sigma}{dc}\frac{d^3\overline H}{dx^2dz}
+\frac{d\Sigma}{dd}\frac{d^3\overline H}{dx^2dt}+\&c.,
\]
\[
\Sigma^2=\frac{d\vartheta}{da}\frac{d^3\overline H}{dx^3}
+\frac{d\vartheta}{db}\frac{d^3\overline H}{dx^2dy}+\&c.
\]
In like manner again
\[
\begin{aligned}
\sigma&=(\overline{\overline h})\!\left\{
\frac{d}{d\xi},\frac{d}{d\eta},\frac{d}{d\zeta};
\frac{d}{dx},\frac{d}{dy},\frac{d}{dz};
\xi',\eta',\zeta'\right\}\\
&\qquad{}\times
\overline{\overline h}\{x,y,z;\xi,\eta,\zeta;\xi',\eta',\zeta'\},
\end{aligned}
\]
\[
\tau=\frac{d\sigma}{da}\frac{d^4(\overline h)}{dx^4}+\&c.,
\qquad
\sigma^2=\frac{d\tau}{da}\frac{d^4\overline h}{dx^4}+\&c.,
\]
$\sigma$ and $\tau$ are the same quantities as are calculated by Mr Salmon, in his inestimable work \emph{On Higher Plane Curves}, but are there expressed under the names of $S$ and $T$, with the sole difference that in place of $x,y,z$, used by Mr Salmon, the contragredient variables $\xi',\eta',\zeta'$ are used in the expressions above. Mr Salmon has also pointed out to me that $\sigma$ may be obtained by operating with
\[
\left(\xi^4\frac{d}{da}+\xi^3\eta\frac{d}{db}
+\xi^3\zeta\frac{d}{dc}+\&c.\right)
\]
directly upon $I$ a cubic invariant of the function $u$, or $(x,y,z)^4$. This $I$ is no other than the simple commutant obtained by operating upon $u$ with the commutantive symbol formed by taking four times over the line
\[
\frac{d}{dx},\quad \frac{d}{dy},\quad \frac{d}{dz},
\]
agreeable to the remark made in the third section that
\NFolio{S}{331}every function of an even degree of $n$ variables possesses an invariant of the $n$th order in extension of Mr Cayley's observation that every such function of two variables possesses a quadrinvariant, that is an invariant of the second order.

I need hardly remark that $\sigma$ is of 2 dimensions in the coefficients and of 4 in the contragredient variables, $\tau$\Sic{104} of 3 in the coefficients and of 5 in the contragredients, $\Sigma$ of 4 in the constants and 4 in the contragredients, $\vartheta$ of 6 in the constants and 6 in the contragredients, or that the single-bordered Hessians of $u$ and $U$ and the double-bordered Hessians of $\omega$ and $\Omega$ are each of them quadratic in respect of the $x$ \&c. as well as of the $\xi$ \&c. systems.

If the right numerical factors be attributed to $S,T$, Aronhold has shown that
\[
H\{H(U)\}+T\cdot H(U)+S^2U=0,
\]
and in my paper in the last May Number, I gave the equation
\[
h\{h(u)\}+s\cdot h(u)+tu=0.
\]
I think it highly probable that it will be found that the analogous equations obtain, namely
\[
\overline H\{\overline H(\Omega)\}
+\vartheta\cdot\overline H(\Omega)+\Sigma^2\Omega=0,
\]
\[
\overline h\{\overline h(\omega)\}+\sigma\cdot\overline h(\omega)+\tau\omega=0.
\]
These remarkable equations, if verified (of which I can scarcely doubt), will be most powerful aids to the dissection of the forms $\omega,\Omega$, and thereby to the detection of the fundamental properties of curves of the fourth and surfaces of the third degree, of which at present so little is known. It will have been observed that in the preceding developments the contravariants of $\omega$ and $\Omega$ were derived in precisely the same way from $\omega$ and $\Omega$ as the corresponding invariants of $u$ and $U$ from $u$ and $U$, with the sole difference that the Hessian used in the two latter cases is replaced by a single-bordered Hessian in the two former cases, and a single-bordered Hessian in the two latter by a double-bordered Hessian in the two former. The analogies are not even yet stated exhaustively; for it will be remembered (as shown in the third section), that $T$ and $S$ can be derived directly and concurrently by means of operating with the commutantive symbol
\[
\left.
\begin{matrix}
\dfrac{d}{dx},&\dfrac{d}{dy},&\dfrac{d}{dz}\\[9pt]
\dfrac{d}{dx},&\dfrac{d}{dy},&\dfrac{d}{dz}\\[9pt]
\dfrac{d}{d\xi},&\dfrac{d}{d\eta},&\dfrac{d}{d\zeta}\\[9pt]
\dfrac{d}{d\xi},&\dfrac{d}{d\eta},&\dfrac{d}{d\zeta}
\end{matrix}
\right\}
\quad\text{upon }\overline H(U)+\lambda(x\xi+y\eta+z\zeta)^2,
\]
\NFolio{S}{332}which gives a result of the form $m(\lambda^3+S\lambda+T)$, $m$ being a number; and I conjecture that if
\[
\begin{matrix}
\dfrac{d}{dx},&\dfrac{d}{dy},&\dfrac{d}{dz},&\dfrac{d}{dt},\\[9pt]
\dfrac{d}{dx},&\dfrac{d}{dy},&\dfrac{d}{dz},&\dfrac{d}{dt},\\[9pt]
\dfrac{d}{d\xi},&\dfrac{d}{d\eta},&\dfrac{d}{d\zeta},&\dfrac{d}{d\theta},\\[9pt]
\dfrac{d}{d\xi},&\dfrac{d}{d\eta},&\dfrac{d}{d\zeta},&\dfrac{d}{d\theta},
\end{matrix}
\]
be made to operate upon
\[
\overline{\overline H}\Omega+\lambda(x\xi+y\eta+z\zeta+t\theta)^2,
\]
and the result be put under the form
\[
m(\lambda^4+A\lambda^3+B\lambda^2+C\lambda+D),
\]
that $A$ will be zero, $B$ and $C$ will be respectively $\Sigma$ and $\vartheta$, and perhaps $D$ (a contravariant, if it effectively exist, of 8 dimensions in the coefficients of $\Omega$, and of a like number in the contragredients $\xi',\eta',\zeta',\theta'$), also zero. But of the evanescence of $D$ I do not speak with any degree of assurance.

Mr Salmon has made an excellent observation to the effect that if we call $(\sigma)$ what $\sigma$ becomes when $\xi',\eta',\zeta'$ are replaced by
\[
\frac{d}{dx},\quad \frac{d}{dy},\quad \frac{d}{dz},
\]
$(\sigma)h(\omega)$ will represent a covariant to $\omega$ of $3+2$, that is, 5 dimensions in the coefficients, and of $6-4$, that is, of 2 dimensions in $x,y,z$, $h(\omega)$ being of 3 and 6 dimensions in these respectively, and $\sigma$ of 2 and 4 dimensions respectively in the same. Now these resulting dimensions 5 and 2 precisely agree with the form especially noticed by me in Note (2) of the Appendix, where it was derived as one of a group by the method of unravelment. There can be little doubt that these two conics each of them indissolubly connected with every curve of the fourth degree are identical. The form $(\sigma)h(\omega)$ enables us to prove readily (thanks to Mr Salmon's calculation of $\sigma$, given in his \emph{Higher Plane Curves}, under the name of $S$) that this is a \emph{bonâ fide} existent conic.

For if we take a particular case of $\omega$, say
\[
\omega=a_1x^4+b_2y^4+c_3z^4+6dy^2z^2,
\]
we find
\[
h(\omega)=
\left|\begin{array}{ccc}
a_1x^2&0&0\\
0&b_2y^2+dz^2&dyz\\
0&dyz&c_3z^2+dy^2
\end{array}\right|
\]
\[
=a_1(b_2c_3+d^2)x^2y^2z^2+a_1b_2dx^2y^4+a_1c_3dx^2z^4,
\]
\NFolio{S}{333}and $\sigma$ becomes
\[
a_1d\eta'^2\zeta'^2,
\]
and consequently $(\sigma)$ is
\[
a_1d\left(\frac{d}{dy}\right)^2\left(\frac{d}{dz}\right)^2,
\]
and therefore
\[
(\sigma)h(\omega)=4a_1^2d(b_2c_3+d^2)x^2,
\]
the conic here reducing to a pair of coincident straight lines. This example demonstrates that the conic is in general actually existent.

As I have said so much upon $S$ and $T$ it may not be irrelevant to state in this place how I obtained the conditions for $U$, the characteristic of the curve of the third degree becoming the characteristic of a conic and a straight line, that is breaking up into a linear and a quadratic factor, which Mr Salmon has inserted in the notes to his work above referred to. When $U$ is of this form it may obviously by linear transformations be expressed by $ax^3+6dxyz$, but when starting with the general form,
\[
a_1x^3+b_2y^3+c_3z^3+\&c.+6Dxyz,
\]
we form two contravariants from $S$ and $T$, to wit
\[
\left(\xi^3\frac{d}{da_1}+\eta^3\frac{d}{db_2}
+\zeta^3\frac{d}{dc_3}+\&c.+\xi\eta\zeta\frac{d}{dD}\right)S,\quad\text{say }S',
\]
\[
\left(\xi^3\frac{d}{da_1}+\eta^3\frac{d}{db_2}
+\zeta^3\frac{d}{dc_3}+\&c.+\xi\eta\zeta\frac{d}{dD}\right)T,\quad\text{say }T',
\]
and then make $a_1=a$, $D=d$, and all the other coefficients zero, it will easily be seen on examining the forms of $S$ and $T$, given by Mr Salmon, that $(S)$ and $(T)$ (the evectants of $S$ and $T$) become respectively
\[
4d^3\xi\eta\zeta,\qquad 31d^5\xi\eta\zeta;
\]
we have therefore $(T)+\lambda(S)=0$: and $(T)$ and $(S)$, although contravariantive to their primitive $U$, are covariantive with one another, so that $(T)+\lambda(S)=0$ is a persistent relation unaffected by linear transformations; it follows therefore that when $U$ is of, or reducible to, the form supposed,
\[
\frac{dS}{da_1}:\frac{dS}{db_2}:\frac{dS}{dc_3}:\&c.:\frac{dS}{dD}
=
\frac{dT}{da_1}:\frac{dT}{db_2}:\frac{dT}{dc_3}:\&c.:\frac{dT}{dD},
\]
which is the criterion given in the note referred to.\footnote{Mr Salmon has remarked that the two evectants $(S)$ and $(T)$ intersect in the nine cuspidal points of the polar reciprocal to the curve.}

I am also able to obtain these equations more directly by another method founded upon a New View of the Theory of Elimination, an account of which,
\NFolio{S}{334}however, I must reserve for another occasion, but which, I may mention, serves to fix not merely the conditions, as in the ordinary restricted theory, that a given set of equations may be simultaneously satisfiable by some one system of values of the variables, but the \emph{conditions} that such set of equations may be simultaneously satisfiable by any given number of distinct systems of variables.

Mr Salmon has remarked to me to the effect that if in $\tau$ we write
\[
\frac{d}{dx},\quad \frac{d}{dy},\quad \frac{d}{dz},
\]
in place of the contragredients, and call $\tau$ so altered $(\tau)$, then $(\tau)h(\omega)$ will be an invariant of 6 dimensions in the coefficients of $\omega$. This sextinvariant I have little doubt is identical with that obtained by operating upon $\omega$ with the commutantive symbol
\[
\left.
\begin{matrix}
\left(\dfrac{d}{dx}\right)^2,&\dfrac{d}{dx}\dfrac{d}{dy},&
\left(\dfrac{d}{dy}\right)^2,&\dfrac{d}{dy}\dfrac{d}{dz},&
\left(\dfrac{d}{dz}\right)^2,&\dfrac{d}{dz}\dfrac{d}{dx}\\[9pt]
\left(\dfrac{d}{dx}\right)^2,&\dfrac{d}{dx}\dfrac{d}{dy},&
\left(\dfrac{d}{dy}\right)^2,&\dfrac{d}{dy}\dfrac{d}{dz},&
\left(\dfrac{d}{dz}\right)^2,&\dfrac{d}{dz}\dfrac{d}{dx}
\end{matrix}
\right\}.
\]
This, like every other commutant of 2 lines only, is of course capable of being expressed under the form of an ordinary determinant, and the remark is not without interest, as showing how the proposition known with respect to quadratic functions of any number of variables, namely of every such having an invariantive determinant, lends itself to the general case of functions of any even degree of any number of variables which also have always an invariantive determinant attached to them, of which the terms are simple coefficients of such functions. The only peculiarity (if it be one) of quadratic functions in this respect being that they have each but one invariant of such form and no other. In the case before us, if we write
\[
\begin{aligned}
\omega={}&a_1x^4+b_2y^4+c_3z^4+4a_2x^3y+4a_3x^3z+4b_1y^3x+4b_3y^3z\\
&+4c_1z^3x+4c_2z^3y+6dy^2z^2+6ez^2x^2+6fx^2y^2\\
&+12lx^2yz+12mxy^2z+12nxyz^2,
\end{aligned}
\]
the sextinvariant in question becomes representable under the form of the determinant
\[
\left|\begin{array}{cccccc}
a_1&a_2&f&l&e&a_3\\
a_2&f&b_1&m&n&l\\
f&b_1&b_2&b_3&d&m\\
l&m&b_3&d&c_2&n\\
e&n&d&c_2&c_3&c_1\\
a_3&l&m&n&c_1&e
\end{array}\right|.\footnote{This determinant is identical with the determinant formed by taking the second differential coefficients of the function and arranging in the usual manner the coefficients of the several powers and combinations of powers of the variables treated as if they were independent quantities.}
\]
\NFolio{S}{335}Before quitting the subject of $S$ and $T$ the two invariants of the cubic function of 3 variables, or, as it may be termed, of the cubic curve, it may not be amiss to give the complete table which I have formed corresponding to all the singular cases which can befall such curve, which will be seen below to be eight in number; it is of the highest importance to push forward the advanced posts of geometry, and for this purpose to obtain the same kind of absolute power and authority over, and clear and absolute knowledge of, the properties and affections of cubic forms as have been already attained for forms of the second degree.

Let
\[
U=ax^3+4bx^2y+4cx^2z\Sic{105}+\&c.
\]

(1) When $U$ has one double point
\[
S^3+T^2=0.
\]

(2) When $U$ has two double points, that is becomes a conic and right line
\[
\frac{dS}{da}\frac{dT}{db}-\frac{dS}{db}\frac{dT}{da}=0,\quad \&c.\ \&c.
\]

(3) When $U$ has a cusp
\[
S=0,\qquad T=0.
\]

(4) When $U$ has two coincident double points, that is, is a conic and a tangent line thereto, which comprises the two preceding cases in one,
\[
\frac{dT}{da}=0,\qquad \frac{dT}{db}=0,\quad \&c.
\]
and also \emph{therefore}
\[
S=0.
\]

(5) When $U$ becomes three right lines forming a triangle
\[
\frac{d^2S}{da\,db}\frac{d^2T}{dc\,de}
-\frac{d^2T}{da\,db}\frac{d^2S}{dc\,de}=0,\quad \&c.
\]
where $a,b,c,e$ each represent any of the coefficients arbitrarily chosen, whether distinct or identical.

Another, and lower in degree system of equations, may be substituted for the above, obtained by affirming the equality of the ratios between the coefficients of $U$ and the corresponding coefficients of its Hessian.

(6) When $U$ represents a pencil of three rays meeting in a point
\[
\frac{dS}{da}=0,\qquad \frac{dS}{db}=0,\quad \&c.
\]
and also \emph{therefore}
\[
T=0.
\]
Also in place of this system may be substituted the system obtained by taking all the coefficients of the Hessian zero.

\NFolio{S}{336}(7) When $U$ becomes a line, and two other coincident lines,
\[
\frac{dS}{da}=0,\qquad \frac{dS}{db}=0,\quad \&c.
\]
and also
\[
\frac{d^2T}{da^2}=0,\qquad \frac{d^2T}{da\,db}=0,\quad \&c.
\]
I have not ascertained whether this second system necessarily implies the first; I rather think that it does not. In the preceding case also it would be interesting to show the direct algebraical connexion between the system formed by the coefficients of the Hessian and the system consisting of the first derivatives of $S$.

(8) When $U$ becomes a perfect cube representing three coincident right lines
\[
\frac{d^2S}{da^2}=0,\qquad \frac{d^2S}{da\,db}=0,\quad \&c.
\]
and
\[
\frac{d^2T}{da^2}=0,\qquad \frac{d^2T}{da\,db}=0,\quad \&c.
\]
The first of these systems of equations necessarily implies the equations
\[
\frac{dT}{da}=0,\quad \frac{dT}{db}=0,\quad \&c.,
\]
as is obvious from the equation
\[
T=\frac{dS}{da}\frac{d^3H}{dx^3}
+\frac{dS}{db}\frac{d^3H}{dx^2dy}+\&c.
\]
but not necessarily the second and lower system
\[
\frac{d^2T}{da^2}=0,\quad \&c.
\]
above written.

So if we take
\[
u=ax^4+4bx^3y+6cx^2y^2+4dxy^3+ey^4
\]
when 2 roots are equal
\[
s^3+t^2=0,
\]
when 2 pairs of roots are equal
\[
\frac{ds}{da}\frac{dt}{db}-\frac{ds}{db}\frac{dt}{da}=0,\quad \&c.,
\]
when 3 roots are equal
\[
s=0,\qquad t=0,
\]
and when all 4 roots are equal
\[
\frac{dt}{da}=0,\qquad \frac{dt}{db}=0,\quad \&c.
\]
Before closing this Section I may make a remark, in reference to the sextic invariant of $\omega$, which admits of being extended to all commutants formed by operating upon the function with a commutantive symbol obtained by writing over one another lines consisting of powers of
\[
\frac{d}{dx},\quad \frac{d}{dy},\quad \&c.
\]
and
\NFolio{S}{337}their combinations (to which, in the Third Section, I gave the name of \emph{compound} commutants, a qualification which, for reasons that will hereafter be adduced, I think it advisable to withdraw). The remark I have to make is this, namely that the invariant obtained by operating upon $\omega$ with
\[
\left.
\begin{matrix}
\left(\dfrac{d}{dx}\right)^2,&\dfrac{d}{dx}\dfrac{d}{dy},&
\left(\dfrac{d}{dy}\right)^2,&\dfrac{d}{dy}\dfrac{d}{dz},&
\left(\dfrac{d}{dz}\right)^2,&\dfrac{d}{dz}\dfrac{d}{dx}\\[9pt]
\left(\dfrac{d}{dx}\right)^2,&\dfrac{d}{dx}\dfrac{d}{dy},&
\left(\dfrac{d}{dy}\right)^2,&\dfrac{d}{dy}\dfrac{d}{dz},&
\left(\dfrac{d}{dz}\right)^2,&\dfrac{d}{dz}\dfrac{d}{dx}
\end{matrix}
\right\},
\]
is precisely the same as may be obtained by operating with
\[
\left.
\begin{matrix}
\dfrac{d}{du},&\dfrac{d}{dv},&\dfrac{d}{dw},&
\dfrac{d}{dp},&\dfrac{d}{dq},&\dfrac{d}{dr}\\[9pt]
\dfrac{d}{du},&\dfrac{d}{dv},&\dfrac{d}{dw},&
\dfrac{d}{dp},&\dfrac{d}{dq},&\dfrac{d}{dr}
\end{matrix}
\right\}
\]
upon the concomitant quadratic function to $\omega$ obtained by the method of unravelment, as in Note (2) of the Appendix; and so, in general, every commutant obtained by operating upon a function of any number of variables of the degree $2mp$ with a symbol consisting of $2p$ lines in which the $m$th powers of $\frac{d}{dx},\frac{d}{dy}$, \&c. and their $m$th combinations occur, will be identical with the commutant obtained by operating with a symbol also of $2p$ lines, in which only the simple powers occur of $\frac{d}{du},\frac{d}{dv}$, \&c. (where $u,v$, \&c. are cogredient with $x^p,x^{p-1}y$, \&c.), upon a function of $u,v$, \&c., formed by the method of unravelment from the given function.

Finally, before quitting the subject of reciprocity, I may state, it follows from the general statement made at the commencement of this Section, that inasmuch as
\[
(x\xi+y\eta+z\zeta+\&c.)^2
\]
is a universal concomitant form, so also must
\[
\left(\frac{d}{d\xi}\frac{d}{dx}+\frac{d}{d\eta}\frac{d}{dy}
+\frac{d}{d\zeta}\frac{d}{dz}+\&c.\right)^2
\]
be a universal concomitant symbol of operation; accordingly it is certain that any concomitant in which $x,y,z$, \&c., $\xi,\eta,\zeta$, \&c. enter, operated upon with this symbol, will remain a concomitant: in several cases which I have examined, the effect of this operation will be to produce an evanescent form, but I see no ground for supposing that this is other than an accidental, or at all events for supposing that it is a necessary and universal consequence of the operation. It may also be observed that in the case of as many cogredient sets of variables as variables in each set, as for instance 3 sets
\NFolio{S}{338}of 3 variables each, the determinant which may be formed by arranging them in regular order, as
\[
\left|\begin{array}{ccc}
x&y&z\\
x'&y'&z'\\
x''&y''&z''
\end{array}\right|,
\]
is evidently a universal concomitant, and moreover an equivocal concomitant, possessing the property of remaining a concomitant when the variables are respectively but simultaneously exchanged for their contragredients $\xi,\eta,\zeta;\xi',\eta',\zeta';\xi'',\eta'',\zeta''$; which shows also that in place of the variables may be written the differential operators
\[
\frac{d}{dx},\frac{d}{dy},\frac{d}{dz};
\quad
\frac{d}{dx'},\frac{d}{dy'},\frac{d}{dz'};
\quad
\frac{d}{dx''},\frac{d}{dy''},\frac{d}{dz''}:
\]
a remark which leads us to see the exact place in the general theory occupied by Mr Cayley's method of generating covariants given in the concluding paragraph of the First Section. I may likewise add, that inasmuch as $(x'\xi+y'\eta+z'\zeta+\&c.)^2$ is a universal concomitant,
\[
\left(x'\frac{d}{dx}+y'\frac{d}{dy}+\&c.\right)^r
\]
will be so too, by virtue of the general law of interchange, which conducts immediately to the theory of emanation, showing that this last symbol, operating upon any function, furnishes covariants thereunto for any integer value of $z$\Sic{106}.

One additional interesting remark presents itself to be made concerning $U$, the cubic function of $x,y,z$, which is, that calling as before $T$ its sextic invariant, and $a,3b,3c,d$, \&c. the coefficients, the formula
\[
\left(\xi^3\frac{d}{da}+\xi^2\eta\frac{d}{db}
+\xi^2\zeta\frac{d}{dc}+\xi\eta\zeta\frac{d}{dd}
+\&c.\right)^2T
\]
will give the polar reciprocal, or, as it has been agreed to term it, the reciprocant of $U$. I believe the remark of the probability of this being the case originated with myself, but Mr Cayley first verified it by actual calculation, using for that purpose the value of $T$, given by Mr Salmon in his work \emph{On the Higher Plane Curves}, already frequently alluded to, which is an indispensable manual equally for the objects of the higher special geometry as for the new or universal algebra, being in fact a common ground where the two sciences meet and render mutual aid.

Mr Salmon also observed, that the first evect of $T$, namely
\[
\left(\xi^3\frac{d}{da}+\xi^2\eta\frac{d}{db}+\&c.\right)T,
\]
\NFolio{S}{339}was identical in form with what may be termed the first devect of the polar reciprocal, that is, the result of operating upon the polar reciprocal with what $U$ becomes when
\[
\frac{d}{d\xi},\quad \frac{d}{d\eta},\quad \frac{d}{d\zeta},
\]
are substituted in the stead of $x,y,z$. And inasmuch as, by Euler's law,
\[
\left\{a\left(\frac{d}{d\xi}\right)^3
+3b\left(\frac{d}{d\xi}\right)^2\frac{d}{d\eta}
+\&c.\right\}
\times
\left\{\xi^2\frac{d}{da}+\xi^2\eta\frac{d}{db}+\&c.\right\}\Sic{107}T
\]
\[
=6\left\{a\frac{d}{da}+b\frac{d}{db}+\&c.\right\}T=36T,
\]
it follows that $T$ is the second \emph{devect} of the polar reciprocal, or at least identical with it in point of form. But, since the preceding matter was printed, I have discovered in the course of a most instructive and suggestive correspondence with Mr Salmon, the principle upon which these and similar identifications depend, thereby dispensing with the necessity for the excessively tedious labour of verification which, even in the simple example before us, would be found to extend over several pages of work.

The theory in which this principle is involved will be given, along with other very important matter, in the next number of the \emph{Journal}.

\Sub{{\normalfont\itshape Supplementary Observations on the Method of Reciprocity.}}

It has been observed, that $\xi,\eta$, \&c. may always be inserted in place of
\[
\frac{d}{dx},\quad \frac{d}{dy},\quad \&c.,
\]
and \emph{vice versâ}, in a concomitant form, without destroying its concomitance. Accordingly, instead of the evector symbol
\[
\xi^3\frac{d}{da}+\xi^2\eta\frac{d}{db}+\&c.,
\]
we may employ
\[
\left(\frac{d}{dx}\right)^3\frac{d}{da}
+\left(\frac{d}{dx}\right)^2\frac{d}{dy}\frac{d}{db}+\&c.;
\]
and operating with this upon any concomitant, the result will be a concomitant. Hence we see, for example, that if we take the concomitant $SH$ formed by the product of the invariant $S$ and the covariant $H$;
\[
\left\{\left(\frac{d}{dx}\right)^3\frac{d}{da}
+\left(\frac{d}{dx}\right)^2\frac{d}{dy}\frac{d}{db}+\&c.\right\}SH
\]
will be a covariant; in fact this will be found to be $T$, the difference between this and the expression before given for $T$, namely
\[
\left(\frac{d}{dx}\right)^3H\frac{dS}{da}
+\left(\frac{d}{dx}\right)^2\frac{d}{dy}H\frac{dS}{db}+\&c.,
\]
being
\[
S\times\left\{\frac{d}{da}\left(\frac{d}{dx}\right)^3H
+\frac{d}{db}\left(\frac{d}{dx}\right)^2\frac{d}{dy}H+\&c.\right\},
\]
\NFolio{S}{340}which is zero, there being no invariant to $(x,y,z)^3$ of the 3rd degree in $a,b,c$, \&c., as the factor multiplied by $S$ would be were it not evanescent. The same observation may be extended to analogous equations given previously.

I have chiefly, however, made the above observation with a view to making more clear the enunciation of the theorem which I am now about to state, the most important perhaps in its application of any yet brought to light on the subject, but the consequences of which, as I have but quite recently discovered it, must be reserved for a future number of the \emph{Journal}.

Let any function of any number of variables be supposed to have for its coefficients the letters $a,b$, \&c. affected with the ordinary binomial or multinomial coefficients; and let another function be taken identical with the former in all respects, except in the circumstance that all their numerical multipliers are suppressed. Let this function or form be termed the respondent to the primitive: furthermore, by the inverse of any form understand what that form becomes when, in place of $x,y,z$, \&c., $\xi,\eta,\zeta$, \&c.,
\[
\frac{d}{dx},\quad \frac{d}{dy},\quad \frac{d}{dz},\quad \&c.,
\qquad
\frac{d}{d\xi},\quad \frac{d}{d\eta},\quad \frac{d}{d\zeta},\quad \&c.,
\]
are respectively substituted (and so for all the systems of the variables), and likewise at the same time similar substitutions are made of
\[
\frac{d}{da},\quad \frac{d}{db},\quad \frac{d}{dc},\quad \&c.,
\]
in place of $a,b,c$, \&c.; then we have this grand and simple law---\emph{The inverse of any concomitant to a respondent is a concomitant to its primitive}. When the inverse of any concomitant to the respondent is made to operate upon the same concomitant of the primitive, it will be found that the result is a power of the universal concomitant. If the concomitant to the respondent be an invariant thereof, the rule indicates that on merely replacing in the respondent $a,b,c$, \&c. by $\frac{d}{da},\frac{d}{db},\frac{d}{dc}$, \&c., the result operating on any invariant or other concomitant of the primitive, leaves it still an invariant or other concomitant. For instance, if we take the function
\[
ax^5+5bx^4y+10cx^3y^2+10dx^2y^3+5exy^4+fy^5,
\]
which has three invariants $L,M,N$, of the degrees 4, 8, 12, respectively: and if we call $\lambda,\mu,\nu$ what $L,M,N$ become when, in place of $a,b,c,d,e,f$ respectively, we write
\[
\frac{d}{da},\quad \frac15\frac{d}{db},\quad
\frac1{10}\frac{d}{dc},\quad \frac1{10}\frac{d}{dd},\quad
\frac15\frac{d}{de},\quad \frac{d}{df},
\]
we shall find that
\[
\lambda M=L,\qquad \mu N=L,
\]
and
\[
\lambda N=\text{a linear function of }M\text{ and }L^2.
\]

\NFolio{S}{341}Again, if in the case of any function of $x,y,z$, \&c., we take, instead of any other concomitant to the respondent, the respondent itself, its inverse gives the symbol of operation
\[
\left(\frac{d}{da}\right)\left(\frac{d}{dx}\right)^3
+\frac{d}{db}\left(\frac{d}{dx}\right)^2\left(\frac{d}{dy}\right)+\&c.,
\]
just previously treated of. If again, in the case of a function of $x,y$, say
\[
ax^n+nbx^{n-1}y+\cdots+nb'xy^{n-1}+a'y^n,
\]
we take the inverse of the polar reciprocal of the respondent, we get the operator
\[
\frac{d}{da}\left(\frac{d}{d\eta}\right)^n
-\frac{d}{db}\left(\frac{d}{d\eta}\right)^{n-1}\frac{d}{d\xi}
+\&c.;
\]
and replacing $\frac{d}{d\eta},\frac{d}{d\xi}$ by $y,x$, we find that
\[
y^n\frac{d}{da}-y^{n-1}x\frac{d}{db}+\&c.,
\]
operating on any concomitant, leaves it still a concomitant, which is M. Eisenstein's theorem before adverted to, only generalized by the introduction of any concomitant in lieu of the discriminant.

This extraordinary theorem of respondence will be found on reflection to favour the notion of treating the coefficients of a general function as themselves a system of variables, in a manner contragredient to the terms to which they are affixed.

Finally, there is yet another mode of applying the principle of reciprocity, which must be carefully distinguished from any previously stated in these pages.

I have said that in place of the quantitative symbols of one alphabet, as $x,y,z$, \&c., we may always substitute the operation symbols $\frac{d}{d\xi},\frac{d}{d\eta},\frac{d}{d\zeta}$, \&c. of the opposite alphabet. But now I say, in place of the quantitative symbols $x,y,z$, \&c. occurring in the concomitant to any form $f$, may be substituted the quantities (observe, no longer operative symbols but quantities)
\[
\frac{dF}{d\xi},\quad \frac{dF}{d\eta},\quad \frac{dF}{d\zeta},\quad \&c.,
\]
$F$ being itself any concomitant to $f$. Thus, for instance, taking $F$ identical with $f$, we see that
\[
f\left(\frac{df}{d\xi},\frac{df}{d\eta},\frac{df}{d\zeta},\&c.\right)
\]
is concomitant to $f$: or again, if $f$ be a function of $x,y$ only, say $f(x,y)$, taking $F$ the polar reciprocal of $f$, that is $f(-\eta,\xi)$, we see that
\[
f\left(-\frac{df}{dy},\frac{df}{dx}\right)
\]
will be a
\NFolio{S}{342}concomitant to $f$: this concomitant, by the way it may be observed, will always contain $f$ as a factor, because when $f=0$, $x\frac{df}{dx}+y\frac{df}{dy}=0$. Possibly it may be true that, when $f$ is a function of any number of variables $x,y,z$, \&c., and $F(\xi,\eta,\zeta,\&c.)$ its polar reciprocal,
\[
f\left(\frac{dF(x,y,z,\&c.)}{dx},\frac{dF(x,y,z,\&c.)}{dy},\&c.\right),
\]
which is a concomitant to $f$, contains $f$ as a factor; but I have not had time to see how this is. It is rather singular that Mr Cayley and Professor Borchardt of Berlin have both independently made to me the observation that, when $f(x,y)$ is taken a cubic function of $x$ and $y$,
\[
f\left(\frac{df}{dy},\frac{-df}{dx}\right)
\]
is equal to the product of $f$ by the first evectant of the discriminant of $f$. The general consideration of the consequences of this new and important application of the idea of reciprocity must be reserved for a future section.

\Sub{Section V. \quad {\normalfont\itshape Applications and Extension of the Theory of the Plexus.}}

If
\[
\phi=ax^4+4bx^3y+6cx^2y^2+4dxy^3+ey^4,
\]
we can obtain, by operating catalectically with $x',y'$ upon
\[
\left(x'\frac{d}{dx}+y'\frac{d}{dy}\right)^2\phi,\qquad
\left(x'\frac{d}{dx}+y'\frac{d}{dy}\right)^4\phi,
\]
the two concomitants
\[
\left|\begin{array}{cc}
ax^2+2bxy+cy^2&bx^2+2cxy+dy^2\\
bx^2+2cxy+dy^2&cx^2+2dxy+ey^2
\end{array}\right|,
\tag{1}
\]
\[
\left|\begin{array}{ccc}
a&b&c\\
b&c&d\\
c&d&e
\end{array}\right|,
\tag{2}
\]
the one in fact being the Hessian, the other the catalecticant of $\phi$ itself. Again, if
\[
\phi=ax^5+5bx^4y+10cx^3y^2+\cdots+fy^5,
\]
by operating catalectically with $x',y'$ upon the second and fourth emanants, as in the last case, we obtain the two covariants
\[
\left|\begin{array}{cc}
ax^3+3bx^2y+3cxy^2+dy^3&bx^3+3cx^2y+3dxy^2+ey^3\\
bx^3+3cx^2y+3dxy^2+ey^3&cx^3+3dx^2y+3exy^2+fy^3
\end{array}\right|,
\tag{1}
\]
\NFolio{S}{343}
\[
\left|\begin{array}{ccc}
ax+by&bx+cy&cx+dy\\
bx+cy&cx+dy&dx+ey\\
cx+dy&dx+ey&ex+fy
\end{array}\right|,
\tag{2}
\]
which are in fact the Hessian and canonizant respectively of $\phi$. So in general, for a function of $x,y$ of the degree $2\iota$ or $2\iota+1$, we can obtain $\iota$ covariantive forms, the first being the Hessian, and the last the catalecticant on the first supposition and the canonizant on the second: calling the index of the function for either case $n$, the forms appearing in this scale will be of the degree $(r+1)$ in the constants, and of the degree $(r+1)(n-2r)$ in $x$ and $y$.

It has previously been intimated that all these determinants admit of a remarkable transformation.

This transformation may be expressed more elegantly by dealing not directly with the covariant forms as above given, but with their polar reciprocants obtained immediately by writing $\xi$ for $-y$ and $\eta$ for $x$.

(1) Suppose
\[
\phi=ax^3+2bx^2y+3cxy^2+dy^3\Sic{108};
\]
\[
\left|\begin{array}{ccc}
a&2b&c\\
b&2c&d\\
\xi^2&2\xi\eta&\eta^2
\end{array}\right|
\]
will be found to be the reciprocant of its Hessian.

(2) Let
\[
\phi=ax^4+4bx^3y+\cdots+ey^4;
\]
the reciprocant of its Hessian will be found to be
\[
\left|\begin{array}{cccc}
a&3b&3c&d\\
b&3c&3d&e\\
\xi^2&2\xi\eta&\eta^2&\\
&\xi^2&2\xi\eta&\eta^2
\end{array}\right|.
\]

(3) Let
\[
\phi=ax^5+5bx^4y+\cdots+fy^5;
\]
the reciprocant of its Hessian will be
\[
\left|\begin{array}{ccccc}
a&4b&6c&4d&e\\
b&4c&6d&4e&f\\
\xi^2&2\xi\eta&\eta^2&&\\
&\xi^2&2\xi\eta&\eta^2&\\
&&\xi^2&2\xi\eta&\eta^2
\end{array}\right|;
\]
\NFolio{S}{344}and the reciprocant of its canonizant is
\[
\left|\begin{array}{cccc}
a&3b&3c&d\\
b&3c&3d&e\\
c&3d&3e&f\\
\xi^3&3\xi^2\eta&3\xi\eta^2&\eta^3
\end{array}\right|.
\]
The numerical coefficients in this and in the first case are inserted for the sake of uniformity, but it will of course be readily observed that when there is but one line of $\xi$ and $\eta$, that the numerical coefficients being the same for each column may be rejected without affecting the form of the result.

So again, if
\[
\phi=ax^6+6bx^5y+\cdots+gy^6,
\]
the reciprocant of the Hessian is
\[
\left|\begin{array}{cccccc}
a&5b&10c&10d&5e&f\\
b&5c&10d&10e&5f&g\\
\xi^2&2\xi\eta&\eta^2&&&\\
&\xi^2&2\xi\eta&\eta^2&&\\
&&\xi^2&2\xi\eta&\eta^2&\\
&&&\xi^2&2\xi\eta&\eta^2
\end{array}\right|,
\]
and the reciprocant of the second form in the scale, which comes between the Hessian and the catalecticant, is
\[
\left|\begin{array}{ccccc}
a&b&c&d&e\\
b&c&d&e&f\\
c&d&e&f&g\\
\xi^3&\xi^2\eta&\xi\eta^2&\eta^3&\\
&\xi^3&\xi^2\eta&\xi\eta^2&\eta^3
\end{array}\right|;
\]
and so in general. The rule of formation is sufficiently plain not to need formulating in general terms. It is easy to see that all these forms are concomitants to the function from which they are formed; for example, take
\[
\phi=ax^6+6bx^5y+\cdots+gy^6;
\]
then
\[
\left(\frac{d}{dx}\right)^2\phi,\qquad
\frac{d}{dx}\frac{d}{dy}\phi,\qquad
\left(\frac{d}{dy}\right)^2\phi
\]
form a plexus.
\NFolio{S}{345}So likewise if we take $\psi=(x\xi+y\eta)^4$,
\[
\frac{d\psi}{d\xi},\qquad \frac{d\psi}{d\eta}
\]
form a plexus. But $\psi$ and $\phi$ are concomitantive, $\psi$ being a universal concomitant. Hence we may combine together these two plexuses, that is
\[
\left.
\begin{array}{rrrrr}
ax^4+4bx^3y+6cx^2y^2+4dxy^3+ey^4\\
bx^4+4cx^3y+6dx^2y^2+4exy^3+fy^4\\
cx^4+4dx^3y+6ex^2y^2+4fxy^3+gy^4
\end{array}
\right\},
\]
\[
\left.
\begin{array}{rrrrr}
\xi^3x^4+3\xi^2\eta x^3y+3\xi\eta^2x^2y^2+\eta^3xy^3\\
\xi^3x^3y+3\xi^2\eta x^2y^2+3\xi\eta^2xy^3+\eta^3y^4
\end{array}
\right\},
\]
and, by the principle of the plexus, $x^4,x^3y,x^2y^2,xy^3,y^4$ may be eliminated dialytically, and the resultant will be the determinant last given, which is therefore a contravariant to $\phi$.

The manner in which I was led to notice this singular transformation is somewhat remarkable.

In the supplemental part of my essay \emph{On Canonical Forms}, my method of solution of the problem of throwing the quintic function of two variables under the form $u^5+v^5+w^5$, led me to see that $u,v,w$ are the three factors of
\[
\left|\begin{array}{ccc}
ax+by&bx+cy&cx+dy\\
bx+cy&cx+dy&dx+ey\\
cx+dy&dx+ey&ex+fy
\end{array}\right|;
\]
the more simple mode of the solution of the same problem, given by me in the \emph{Philosophical Magazine} for the month of November last, led to
\[
\left|\begin{array}{cccc}
a&b&c&d\\
b&c&d&e\\
c&d&e&f\\
y^3&-xy^2&x^2y&-x^3
\end{array}\right|,
\]
as the product of the same three factors; whence the identity of the two forms becomes manifest. In the paper last named I gave two proofs, one my own, the other Mr Cayley's, of a like kind of identity for the canonizant of any odd-degreed function of $x,y$ in general. The proof of the identity of the corresponding forms in the much more general proposition above indicated must be reserved until more pressing and important matters are disposed of. In the footnote referred to I ought to have added, in order to make the sense more clear, that the degree of the catalecticant there referred to in respect of the coefficients would be $n$.

\NFolio{S}{346}I regret to think that there are many other typographical errors in the earlier sections; the most unfortunate of these is in the note at page [316], in the values of $P$ and $Q$ belonging to the cubic commutant dodecadic function of $x$ and $y$, the corrected values of which will be given in my next communication. I ought also to observe, in correction of the remark made in the footnote to page [302], that it follows as a consequence of a recent paper by Dr Hesse in \emph{Crelle's Journal}, that the method given by me in the text applied (according to what I have there termed the 1st process for obtaining an invariant resembling the resultant) to a system of three cubic equations (in which application only the 1st powers of $\frac{d}{dx},\frac{d}{dy},\frac{d}{dz}$ enter) produces for that case also, as well as for the cases specified in the note, not a counterfeit resemblance of, but the actual resultant itself.

Returning to the theory of the plexus of which I am about to enunciate a most important extension, I beg to refer my readers to the last paragraph, p.~[291], in the last number of the \emph{Journal}, where I have shown how to form, under certain conditions, a determinant by combining together various concomitants and eliminating dialytically one set of the variables, which determinant will be concomitantive to the concomitants out of which it is formed, and of course also therefore to their common original.

Now the extension of this theorem, to which I wish to call attention, is this, that not only such determinant as a whole is a concomitant to such original, but every minor system of determinants that can be formed out of it will form a concomitantive plexus complete within itself to the same original. But, much more generally, it should be observed that there is no occasion to begin with a square determinant; it is sufficient to have a rectangular array of terms formed by taking the several terms of one plexus or of several plexuses combined, provided that they are of the same degree in respect to the variables (or to the selected system of variables, if there be several systems), and forming out of such rectangular array any minor system of determinants at will. Every such system will be a concomitantive plexus. The simple illustrations which follow will make my meaning clear.

Suppose
\[
\phi=ax^6+6bx^5y+15cx^4y^2+21dx^3y^3\Sic{109}+15ex^2y^4+6fxy^5+gy^6.
\]
I have previously remarked, in the foregoing sections, that $a,b,c,d,e,f,g$, the coefficients form an invariantive plexus to $\phi$; so also we know that the catalecticant
\[
\left|\begin{array}{cccc}
a&b&c&d\\
b&c&d&e\\
c&d&e&f\\
d&e&f&g
\end{array}\right|
\]
\NFolio{S}{347}is an invariant to $\phi$. But we are now able to couple together these facts and see the law which is contained between them; for if we take
\[
\left(\frac{d}{dx}\right)^\iota\phi,\quad
\left(\frac{d}{dx}\right)^{\iota-1}\frac{d}{dy}\phi\ldots
\left(\frac{d}{dy}\right)^\iota\phi,
\]
$\iota$ being any number, as for instance, if we take $\iota=3$, we shall have as a plexus
\[
\begin{array}{l}
ax^3+3bx^2y+3cxy^2+dy^3,\\
bx^3+3cx^2y+3dxy^2+ey^3,\\
cx^3+3dx^2y+3exy^2+fy^3,\\
dx^3+3ex^2y+3fxy^2+gy^3;
\end{array}
\]
accordingly not only is the determinant
\[
\left|\begin{array}{cccc}
a&b&c&d\\
b&c&d&e\\
c&d&e&f\\
d&e&f&g
\end{array}\right|
\]
an invariant, but also the system obtained by striking out any one line and one column, being what I term the first minors, will be an invariantive plexus, so too will the system of second minors
\[
ac-b^2,\quad bd-c^2,\quad ce-d^2,\quad
ad-bc,\quad ae-bd,\quad be-cd,\quad \&c.
\]
form an invariantive plexus, as well as the last minors, that is, the simple terms $a,b,c,d,e,f,g$. Again, we might have taken the plexus
\[
\left(\frac{d}{dx}\right)^2\phi,\quad
\frac{d}{dx}\frac{d}{dy}\phi,\quad
\left(\frac{d}{dy}\right)^2\phi,
\]
which would give the array
\[
\begin{array}{ccccc}
a,&b,&c,&d,&e\\
b,&c,&d,&e,&f\\
c,&d,&e,&f,&g;
\end{array}
\]
but the minor systems of determinants herein comprised will be found to be identical with those last considered, with the exception that the highest system, containing a single determinant only, will now be wanting. So in general it will easily be seen that a similar method in general, when $\phi$ is of $2\iota$ dimensions, will lead to $\iota+1$ invariantive plexuses comprising the given coefficients grouped together at one extremity of the scale, and the catalecticant alone at the other; and if $\phi$ is of $2\iota+1$ dimensions, there will still be $\iota+1$ such plexuses, commencing with the coefficients as one group and ending with a system of combinations of the $(\iota+1)$th degree in regard to the coefficients, which system accordingly takes the place of the catalecticant of the former case, which for this case is non-existent.

\NFolio{S}{348}As a profitable example of the application of this law of synthesis, in its present extended form, let it be required to determine the conditions that a function of $x,y$ of the fifth degree may have three equal roots. In general, let
\[
\phi=ax^5+5bx^4y+10cx^3y^2+10dx^2y^3+5exy^4+fy^5,
\]
then $\phi$ has a quadratic and cubic covariant of which I have written at large in my supplemental essay above referred to, being in fact the $s$ and $t$ (that is the quadrinvariant and cubinvariant) in respect to $x',y'$ ($x,y$ being treated as constants) of
\[
\left(x'\frac{d}{dx}+y'\frac{d}{dy}\right)^4\phi.
\]
Let these covariants respectively be called
\[
Ax^2+2Bxy+Cy^2=u,
\qquad
\alpha x^3+3\beta x^2y+3\gamma xy^2+\delta y^3=v;
\]
then
\[
\left.\begin{matrix} Ax+By\\ Bx+Cy\end{matrix}\right\}
\]
forms a plexus, and
\[
\left.\begin{matrix}
\alpha x^2+2\beta xy+\gamma y^2\\
\beta x^2+2\gamma xy+\delta y^2
\end{matrix}\right\}
\]
will form another.

Now when $a=0,b=0,c=0$, $\phi$ will have three equal roots, and
\[
\left(x'\frac{d}{dx}+y'\frac{d}{dy}\right)^4\phi
\]
becomes
\[
6dy.\,x'^2y'^2+4(dx+ey)x'y'^3+(ex+fy)y'^4,
\]
of which the quadrinvariant in respect to $x',y'$ is easily seen to be $d^2y^2$ and the cubinvariant $d^3y^3$. Accordingly the grouping
\[
\begin{array}{cc}
A&B\\ B&C
\end{array}
\quad\hbox{becomes}\quad
\left.\begin{array}{cc}0&0\\0&d^2\end{array}\right\},
\]
and the grouping
\[
\begin{array}{ccc}
\alpha&\beta&\gamma\\
\beta&\gamma&\delta
\end{array}
\quad\hbox{becomes}\quad
\left.\begin{array}{ccc}0&0&0\\0&0&d^3\end{array}\right\}.
\]
Accordingly, we see that the determinant
\[
\left|\begin{array}{cc}A&B\\B&C\end{array}\right|
\]
and all the first minors of
\[
\left|\begin{array}{ccc}\alpha&\beta&\gamma\\ \beta&\gamma&\delta\end{array}\right|,
\]
that is $\alpha\gamma-\beta^2$, $\beta\delta-\gamma^2$, $\alpha\delta-\beta\gamma$, become zero; but the former single quantity
\[
\left|\begin{array}{cc}A&B\\B&C\end{array}\right|
\]
being an invariant, and this last system being an invariantive plexus, all the quantities so affirmed to be zero will remain zero, notwithstanding any linear transformations to which $\phi$ may be subjected; thus then we obtain an immediate proof of the theorem that
\NFolio{S}{349}when a function of $x$ and $y$ of the fifth degree contains three equal roots the determinant of its quadratic covariant, which in fact is its sole quartinvariant, and the first minors of its cubinvariant will be all separately zero. This theorem may be made still more stringent; for by combining
\[
Ax^2+2Bxy+Cy^2,
\]
\[
\alpha x^2+2\beta xy+\gamma y^2,
\]
\[
\beta x^2+2\gamma xy+\delta y^2,
\]
it becomes manifest that in the case supposed all the first minor determinants of
\[
\left|\begin{array}{ccc}
A&B&C\\
\alpha&\beta&\gamma\\
\beta&\gamma&\delta
\end{array}\right|
\]
will be zero, showing in addition to the theorem last enunciated that also
\[
A:B:C::\alpha:\beta:\gamma::\beta:\gamma:\delta.
\]

It is curious and instructive to remark that this last set of equations, stringent as \emph{they appear}, and far more than enough to express a duplex condition, are not sufficient to imply unequivocally the existence of three equal roots, unless we have also $AC-B^2=0$; for suppose $\phi$ to take the form $ax^5+fy^5$ ($b,c,d,e$ all vanishing); then it will easily be seen that
\[
\alpha=0,\qquad \beta=0,
\qquad \gamma=0,
\qquad \delta=0,
\]
\[
A=0,
\qquad B=af,
\qquad C=0.\footnote{If we take $L,M,N$ a system of fundamental invariants to $\phi$, of which all the other invariants of $\phi$ are rational integer functions, then $L=\left|\begin{array}{cc}A&B\\B&C\end{array}\right|$ and the simplest forms for $M$ and $N$ are
\[
M=\left|\begin{array}{ccc}A&B&C\\ \alpha&\beta&\gamma\\ \beta&\gamma&\delta\end{array}\right|
\quad\hbox{and}\quad
N=\left|\begin{array}{cccc}
\alpha&2\beta&\gamma&\\
&\alpha&2\beta&\gamma\\
\beta&2\gamma&\delta&\\
&\beta&2\gamma&\delta
\end{array}\right|,
\]
where $L$ and $N$ are the discriminants of the quadratic and cubic covariants of $\phi$ respectively, and a linear function of $M,L^2$ is the discriminant of $\phi$ itself ($L,M,N$ being of 4, 8, and 12 dimensions respectively in the coefficients of $\phi$).\par For many purposes of the calculus of forms it is desirable to have the command of cases for which any two out of these three invariants may be made to vanish without the third vanishing; and it will be found that when $\phi$ is of the form $y^2(cx^3+fy^3)$, $L=0$, $M=0$; when $\phi$ is of the form $y(bx^4+fy^4)$, $N=0$, $L=0$; and when $\phi$ is of the form $ax^5+ey^5$, $M=0$, $N=0$; and of course when $\phi$ is of the form $y^3(dx^2+fy^2)$, $L=0$, $M=0$, $N=0$; it being obviously true in general, as remarked by Mr Cayley, that when not less than half the roots of a function of two variables are equal, all its invariants must vanish together.}
\]
\NFolio{S}{350}Consequently we shall still have all the first minors of
\[
\left|\begin{array}{ccc}
A&B&C\\
\alpha&\beta&\gamma\\
\beta&\gamma&\delta
\end{array}\right|
\]
zero, although there is not even so much as a pair of equal roots in $\phi$; $AC-B^2$ however, it will be observed, is not zero in this supposition.

The theory of Hessians, simple or bordered, may be regarded as one among the infinite diversity of applications of the principle of the plexus. Let $U,V,W$, \&c. be any number of concomitants having the common system of variables $x,y\ldots z$. Let $\chi$ represent
\[
x'\frac{d}{dx}+y'\frac{d}{dy}+\cdots+z'\frac{d}{dz},
\]
and take
\[
\chi^2U+\lambda\chi V+\&c.+\mu\chi W=S;
\]
then
\[
\frac{dS}{dx'},\quad \frac{dS}{dy'}\ldots \frac{dS}{dz'}
\]
forms a plexus; and this, combined with $\chi V$, \&c. $\ldots \chi W$, enables us to eliminate dialytically $x',y',z',\lambda\ldots\mu$. The result is a Hessian of $U$, bordered with
\[
\frac{dV}{dx},\quad \frac{dV}{dy}\ldots \frac{dV}{dz}
\]
horizontally and vertically, and also with
\[
\frac{dW}{dx},\quad \frac{dW}{dy}\ldots \frac{dW}{dz},
\]
\&c.\quad\&c.\quad similarly dispersed; which Hessian, so bordered, is thus seen to be a concomitant to $U,V\ldots W$. The Hessian, as ordinarily bordered with $\xi,\eta\ldots\zeta$, is derived by taking for $V$ the universal concomitant
\[
x\xi+y\eta+\cdots+z\zeta,
\]
and for $W$ (if there be a double border)
\[
x\xi'+y\eta'+\cdots+z\zeta',
\]
and so forth.

If $V$ be taken identical with $U$, the resulting form, consisting of $U$ bordered with $\frac{dU}{dx},\frac{dU}{dy}\ldots\frac{dU}{dz}$, has been shown in my paper ``On certain general Properties of Homogeneous Functions,'' in this \emph{Journal}, to be equal to the product of the simple Hessian of $U$ and of $U$ itself multiplied by a
\NFolio{S}{351}numerical factor. The theory of the bordered Hessian may be profitably extended by taking
\[
S=\chi^{2r}U+\lambda\chi^rV+\cdots+\mu\chi^rW,
\]
and combining with $\chi^rV\ldots\chi^rW$ the plexus obtained by operating upon $S$ with the $r$th powers and products of
\[
\frac{d}{dx},\quad \frac{d}{dy}\ldots \frac{d}{dz}\Sic{110},
\]
and eliminating dialytically the $r$th powers and products of $x',y'\ldots z'$. Thus if
\[
U=ax^4+4bx^3y+6cx^2y^2+4dxy^3+ey^4
\quad\hbox{and}\quad
V=(x\xi+y\eta)^2,
\]
we obtain, by taking $S=\chi^4U+\lambda\chi^2V$, and proceeding as indicated in the preceding,
\[
\left|\begin{array}{cccc}
a&b&c&\xi^2\\
b&c&d&\xi\eta\\
c&d&e&\eta^2\\
\xi^2&\xi\eta&\eta^2&
\end{array}\right|
\]
as a concomitant to $U$. So again, if
\[
U=ax^5+5bx^4y+\cdots+fy^5,
\]
we find
\[
\left|\begin{array}{cccc}
ax+by&bx+cy&cx+dy&\xi^2\\
bx+cy&cx+dy&dx+ey&\xi\eta\\
cx+dy&dx+ey&ex+fy&\eta^2\\
\xi^2&\xi\eta&\eta^2&
\end{array}\right|
\]
a concomitant to $U$.

These extensions of the ordinary theory of Hessians will be found to be of considerable practical importance in the treatment of forms, for which reason they are here introduced.

\Sub{Section VI.\quad {\normalfont\itshape On the Partial Differential Equations to Concomitants,\\ Orthogonal and Plagiogonal Invariants, \&c.}}

In the 7th note of the Appendix to the three preceding sections I alluded to the partial differential equations by which every invariant may be defined.

This method may also be extended to concomitants generally. M. Aronhold, as I collect from private information, was the first to think of the application of this method to the subject; but it was Mr Cayley who communicated to me the equations which define the invariants of functions of
\NFolio{S}{352}two variables.\footnote{It is extremely desirable to know whether M. Aronhold's equations are the same in form as those here subjoined. It is difficult to imagine what else they can be in substance. Should these pages meet the eye of that distinguished mathematician he will confer a great obligation on the author and be rendering a service to the theory by communicating with him on the subject: and I take this opportunity of adding that I shall feel grateful for the communication of any ideas or suggestions relating to this new Calculus from any quarter and in any of the ordinary mediums of language---French, Italian, Latin or German, provided that it be in the Latin character.} The method by which I obtain these equations and prove their sufficiency is my own, but I believe has been adopted by Mr Cayley in a memoir about to appear in \emph{Crelle's Journal}. I have also recently been informed of a paper about to appear in \emph{Liouville's Journal} from the pen of M. Eisenstein, where it appears the same idea and mode of treatment have been made use of. Mr Cayley's communication to me was made in the early part of December last, and my method (the result of a remark made long before) of obtaining these and the more general equations, and of demonstrating their sufficiency, imparted a few weeks subsequently---I believe between January and February of the present year.

The method which I employ, in fact, springs from the very conception of what an invariant means, and does but throw this conception into a concise analytical form.

Suppose, to fix the ideas,
\[
\phi=ax^n+nbx^{n-1}y+\frac12n(n-1)cx^{n-2}y^2+\cdots+ly^n,
\]
and let $I(a,b,c\ldots l)$ be any invariant to $\phi$.

Now suppose $x$ to become $x+ey$, but $y$ to remain unchanged; the modulus of the transformation,
\[
\left|\begin{array}{cc}1&e\\0&1\end{array}\right|,
\]
being unity, $I$ cannot alter in consequence of this substitution; but the effect of this substitution is to convert $\phi$ into the form
\[
\alpha x^n+n\beta x^{n-1}y+\frac12n(n-1)\gamma x^{n-2}y^2+\cdots+\lambda y^n,
\]
where
\[
\alpha=a,
\qquad \beta=b+ae,
\qquad \gamma=c+2be+ae^2,
\qquad \&c.\ \&c.
\]
\[
\lambda=l+\cdots+nbe^{n-1}+ae^n.
\]
Consequently, if we make
\[
\Delta b=ae,
\qquad \Delta c=2be+ae^2,
\qquad \&c.\ \&c.,
\]
we have by Taylor's theorem, observing that $\Delta a=0$,
\[
\begin{aligned}
\Delta I&=\left(\Delta b\frac{d}{db}+\Delta c\frac{d}{dc}+\&c.\right)I
+\frac1{1\cdot2}\left(\Delta b\frac{d}{db}+\Delta c\frac{d}{dc}+\&c.\right)^2I\\
&\quad+\frac1{1\cdot2\cdot3}\left(\Delta b\frac{d}{db}+\&c.\right)^3I+\&c.=0;
\end{aligned}
\]
\NFolio{S}{353}and this being true for all the values of $e$, every separate coefficient of $e$ in $\Delta I$ must be zero: hence we obtain $n$ different equations by equating to zero the coefficients of $e,e^2\ldots e^n$ respectively. The first of these equations will be
\[
\left(a\frac{d}{db}+2b\frac{d}{dc}+3c\frac{d}{dd}+\&c.\right)\phi=0\Sic{111},
\]
and it is obvious that this will imply all the rest; for, when $e$ is taken indefinitely small, $I(a,b,c\ldots)$ does not alter (when this equation is satisfied) by changing $a,b,c\ldots$ into $a',b',c'\ldots$; consequently $I(a',b',c',\&c.)$ will not alter, when in place of $a',b',c'$ we write $a'',b'',c'',\&c.$, obtained from $a',b',c',\&c.$, by the same law as $a',b',c',\&c.$, from $a,b,c,\&c.$

Thus we may go on giving an indefinite number of increments, $ey$ to $x$, without changing the value of $I$. Consequently, if the equation above written be satisfied, \emph{à priori} all the rest must be so too. But there is not any difficulty in showing the same thing by a direct method.\footnote{The method above given has the advantage however of being immediately applicable to every species of concomitant, and we learn from it that concomitance, whether absolute or conditional, is sufficiently determined when affirmed to exist for \emph{infinitesimal} variations; it cannot exist for infinitesimal variations without, by \emph{necessary implication}, existing for finite variations also; a most important consideration this in conducing to a true idea of the nature of invariance and the other kinds of concomitance, and in cutting off all superfluous matter from the statement of the conditions by which they are defined.}

For we have
\[
\left(a\frac{d}{db}+2b\frac{d}{dc}+3c\frac{d}{dd}+\&c.\right)I=0,
\]
an identical equation. Hence
\[
\left(a\frac{d}{db}+2b\frac{d}{dc}+3c\frac{d}{dd}+\&c.\right)
\left\{\left(a\frac{d}{db}+2b\frac{d}{dc}+3c\frac{d}{dd}+\&c.\right)I\right\}=0;
\]
hence
\[
\begin{aligned}
&\left\{\left(a\frac{d}{db}+2b\frac{d}{dc}+3c\frac{d}{dd}+\&c.\right)
\left(a\frac{d}{db}+2b\frac{d}{dc}+3c\frac{d}{dd}+\&c.\right)\right\}I\\
&\quad+\left\{a\frac{d}{db}+2b\frac{d}{dc}+3c\frac{d}{dd}+\&c.\right\}^2I=0,
\end{aligned}
\]
that is
\[
\left\{2\left(a\frac{d}{dc}+3b\frac{d}{dd}+6c\frac{d}{de}+\&c.\right)
+\left(a\frac{d}{db}+2b\frac{d}{dc}+3c\frac{d}{dd}+\&c.\right)^2\right\}I=0;
\]
repeating the application of the symbolic operator
\[
\left(a\frac{d}{db}+2b\frac{d}{dc}+\&c.\right),
\]
\NFolio{S}{354}we obtain
\[
\left.
\begin{aligned}
&1\cdot2\cdot3\left\{a\frac{d}{dd}+4b\frac{d}{de}+10c\frac{d}{df}+\&c.\right\}\\
&\quad+1\cdot2\left\{a\frac{d}{db}+2b\frac{d}{dc}+\&c.\right\}
\left\{a\frac{d}{dc}+3b\frac{d}{dd}+\&c.\right\}\\
&\quad+\left(a\frac{d}{db}+2b\frac{d}{dc}+3c\frac{d}{dd}+\&c.\right)^3
\end{aligned}
\right\}I=0,
\]
and so on; the numerical multipliers of the terms of the several series within the parentheses forming the regular succession of figurate numbers
\[
\begin{array}{cccc}1,&2,&3,&\&c.\\ 1,&3,&6,&\&c.\\ 1,&4,&10,&\&c.
\end{array}
\]

It is easy to see that these equations correspond to the results of making the coefficients of the successive powers of $e$ equal to zero.

I may remark, that the first instance as far as I know on record of this, (as some may regard it rather bold) but in point of fact perfectly safe and legitimate method of differentiating conjointly operator and operand, occurs in a paper by myself in this \emph{Journal}, Feb. 1851, ``On certain General Properties of Homogeneous Functions''; where I have applied it in operating with
\[
\left\{(x_1-a_1e)\frac{d}{da_1}+(x_2-a_2e)\frac{d}{da_2}+\&c.\right\}
\]
upon
\[
\left\{(x_1-a_1e)\frac{d}{da_1}+(x_2-a_2e)\frac{d}{da_2}+\&c.\right\}^r\omega,
\]
which, as I have there noticed, gives the result
\[
\left\{(x_1-a_1e)\frac{d}{da_1}+\&c.\right\}^{r+1}\omega
-r e\left\{(x_1-a_1e)\frac{d}{da_1}+\&c.\right\}^r\omega.
\]

The equation
\[
\left(a\frac{d}{db}+2b\frac{d}{dc}+\&c.\right)I=0
\]
is evidently not enough to define $I$ as an invariant; it merely serves to show that $I$ does not alter when in place of $x$ we write $x+ey$, but this is true for any function of the differences of the roots of the form multiplied by a suitable power of $a$, namely that power which is just sufficient to cause the product to become integer. But if we now, for convenience, write
\[
\phi=ax^n+nbx^{n-1}y+\frac12n(n-1)cx^{n-2}y^2+\cdots
+\frac12n(n-1)c'x^2y^{n-2}+nb'xy^{n-1}+a'y^n,
\]
\NFolio{S}{355}and form the similar equation from the other side, namely
\[
\left(a'\frac{d}{db'}+2b'\frac{d}{dc'}+3c'\frac{d}{dd'}+\&c.\right)I=0,
\]
these two equations together will suffice to define any invariant, as I shall proceed to show---these are the two equations alluded to brought under my notice by Mr Cayley. If they coexist, it follows from the method by which I have deduced them that $x$ may be changed into $x+ey$, or $y$ into $y+fx$, without $I$ being altered, $e$ and $f$ having any values whatever: and it is obvious that these substitutions may be performed, not merely alternatively but successively, because the equations between the coefficients are identical equations, and depend only on the form of $I$.

Let now $x$ become $x+ey$, and then $y$ become $y+fx$; the result of these substitutions is to convert
\[
x\quad\hbox{into}\quad x+efx+ey,
\]
and
\[
y\quad\hbox{into}\quad fx+y.
\]

Finally, let $x$ become $x+gy$; then $x$ is converted into $(1+ef)(x+gy)+ey$, and $y$ into $y+f(x+gy)$, that is
\[
x\hbox{ becomes }(1+ef)x+(eg+efg)y\Sic{112},
\]
and
\[
y\hbox{ becomes }fx+(1+fg)y.
\]
The modulus of substitution it is evident, \emph{à priori}, always remains unity, and nothing would be gained by pushing the substitutions any further, as it is clear that we may satisfy the equations
\[
1+ef=p,
\qquad e+g+efg=q,
\qquad f=p',
\qquad 1+fg=q',
\]
for all values of $p,q,p',q'$, which satisfy the equation
\[
pq'-p'q=1,
\]
and for none other except such values; hence $I$ remains unaltered for any unit-modular linear transformation of $x,y$, and is therefore an invariant by definition.

If $\phi$ be taken a function of three variables, $x,y,z$, and be thrown under the form
\[
az^n+(a_1x+b_1y)z^{n-1}+(a_2x^2+2b_2xy+c_2y^2)z^{n-2}+\&c.,
\]
and $I$ be any invariant of $\phi$, by supposing $x$ to become $x+ey$, and giving $b_1,b_2,c_2,\&c.$, the corresponding variations, and taking $e$ indefinitely small, we obtain
\[
\left\{a_1\frac{d}{db_1}+\left(a_2\frac{d}{db_2}+2b_2\frac{d}{dc_2}\right)
+\left(a_3\frac{d}{db_3}+2b_3\frac{d}{dc_3}+3c_3\frac{d}{dd_3}\right)+\&c.\right\}I=0,
\]
\[
\left\{b_1\frac{d}{da_1}+\left(c_2\frac{d}{db_2}+2b_2\frac{d}{da_2}\right)+\&c.\ \&c.\right\}I=0:
\]
\NFolio{S}{356}and in like manner, by arranging $\phi$ according to the powers of $y$ and of $x$, we obtain two other pairs of equations: it is clear, however, that three equations (it would seem any three out of the six) would suffice and imply the other three. The method of demonstration will be the same as in the instance of two variables: First, it can be shown by the method of successive accretions, that $I$ remaining invariable when $x$ receives an indefinitely small increment $\epsilon y$, or $y$ an indefinitely small increment $\epsilon z$, or $z$ an indefinitely small increment $\epsilon x$, it will also remain invariable when these increments are taken of any finite magnitude. Secondly, by eight successive transformations, admissible by virtue of the preceding conclusion, $x,y,z$ may be changed into any linear functions of $x,y,z$, consistent with the modulus of transformation being unity. And in general for a function of $m$ variables, $m$ partial differential equations similarly constructed (but not however arbitrarily selected) will be necessary and sufficient to determine any invariant: and it is clear that all the general properties of invariants must be contained in and be capable of being educed out of such equations.

The same method enables us also to establish the partial differential equations for any covariant, or indeed any concomitant whatever.

Thus let
\[
\phi=ax^n+nbx^{n-1}y+\frac12n(n-1)cx^{n-2}y^2+\cdots+nb'xy^{n-1}+a'y^n=0,
\]
and let $K(a,b,c,\&c.;x,y,x',y',\&c.;\xi,\eta,\&c.)$ represent any concomitant, $x,y;x',y'$ being cogredient, and $\xi,\eta$, \&c. contragredient systems; when $x,y$ become $x+ey,y$, any such system $x',y'$ becomes $x'+ey',y'$; and any such system as $\xi,\eta$ becomes $\xi,\eta-e\xi$; and taking $e$ indefinitely small, the second coefficients $a,b,c,\&c.$ become $a,b+ae,c+2be,\&c.$ as before; hence the equation to the concomitant becomes
\[
\left\{a\frac{d}{db}+2b\frac{d}{dc}+\cdots-y\frac{d}{dx}-y'\frac{d}{dx'}+\cdots
+\xi\frac{d}{d\eta}-\&c.\right\}\Sic{113}=0\footnote{For we have
\[
K(a,b+ae,c+2be,\&c.;x,y,\&c.;\xi,\eta,\&c.)
=K(a,b,c,\&c.;x,x+ey,\&c.;\xi,\eta-e\xi,\&c.;\&c.).\Sic{114}
\]};
\]
and in like manner, by changing $y$ into $y+ex$, results the corresponding equation
\[
\left\{a'\frac{d}{db'}+2b'\frac{d}{dc'}+\cdots-x\frac{d}{dy}-x'\frac{d}{dy'}+\cdots
+\eta\frac{d}{d\xi}-\&c.\right\}K=0.
\]
These two equations define in a perfectly general manner every concomitant (with any given number of cogredient and contragredient systems) to the form $\phi$; and the due number of pairs of similarly constituted equations will serve to define the concomitant to a function of any given number of variables.\footnote{\emph{Vide} Note (10).}

\NFolio{S}{357}In like manner we may proceed to form the equations corresponding to what may be termed \emph{conditional} concomitants, whether \emph{orthogonal} or \emph{plagiogonal}. The concomitants previously considered may be termed absolute, the linear transformations admissible being independent of any but the one general relation, imposed merely for the purpose of convenience, namely of their modulus being made unity. An orthogonal concomitant is a form which remains invariable, not for arbitrary unit-modular, but for orthogonal transformation, that is for linear substitutions of $x,y\ldots z$, which leave unchanged $x^2+y^2+\cdots+z^2$: in like manner, a plagiogonal concomitant may be defined of a form which remains invariable for all linear substitutions of $x,y\ldots z$, which leave unaltered any given quadratic function of $x,y\ldots z$. Thus, let it be required to express the condition of $Q(a,b,c\ldots x,y;\xi,\eta)$, being an orthogonal concomitant to the form
\[
ax^n+nbx^{n-1}y+\cdots+nb'xy^{n-1}+a'y^n.
\]
Let $x$ become $x+ey$, $e$ being indefinitely small, then $y$ must become $y-ex$, and the variations of $a,b\ldots b',a'$ will be the sum of the variations produced by taking separately $x+ey$ for $x$ and $y-ex$ for $y$. Hence the one sole condition for $Q$ being of the required form becomes
\[
\left\{
\left(a\frac{d}{db}+2b\frac{d}{dc}+\cdots-y\frac{d}{dx}+\xi\frac{d}{d\eta}\right)
-
\left(a'\frac{d}{db'}+2b'\frac{d}{dc'}+\cdots-x\frac{d}{dy}+\eta\frac{d}{d\xi}\right)
\right\}Q=0,
\]
or, as it may be written, $\theta Q-\omega Q=0$, where $\theta Q=0$, $\omega Q=0$ are the two equations expressing the conditions of $Q$, being an unconditional or absolute concomitant; and so in general if $\phi$ be a function of $m$ variables, we may obtain $\frac12m(m-1)$ equations of the form $L-M=0$ for the concomitant, of which however $(m-1)$ only will be independent.

Supposing, again, the substitutions to which $x,y$ are subject to be conditioned by $lx^2+2mxy+ny^2$ remaining unalterable, or which is a more convenient and only in appearance less general supposition by $x^2+2mxy+y^2$ remaining unalterable, the general type of an infinitesimal system of substitutions will be rendered by supposing $x,y$ to become $(1+me)x+ey$, $-ex+(1-me)y$, respectively, for then $x^2+2mxy+y^2$ becomes
\[
(1-m^2e^2)x^2+\{2m+(2m-2m^2)e^2\}xy\Sic{115}+(1-m^2e^2)y^2,
\]
which differs from $x^2+2mxy+y^2$ only by quantities of the second order of smallness which may be neglected, and $\xi$\Sic{116} and $\eta$ will therefore become $(1-me)\xi-e\eta$, $-ex+(1+me)y$, respectively: then, as to the coefficients of $\phi$, in addition to the variations which they undergo when $m$ is zero, there will be the variations consequent upon $x$ assuming the increment $mex$, and $y$
\NFolio{S}{358}the increment $-mey$: but by making $x$ become $x+mex$, $a,b,c,\&c.,b',a'$ assume respectively the variations
\[
n\cdot mea,
\quad (n-1)meb,
\quad \cdots
\quad meb',
\quad 0,
\]
respectively; and by making $y$ become $y-mey$, the corresponding variations become
\[
0,
\quad -meb,
\quad \cdots
\quad -(n-1)meb',
\quad -n\cdot mea',
\]
respectively. Hence the equation becomes
\[
\theta Q-\omega Q+m(\lambda Q-\mu Q)=0,
\]
where $\theta$ and $\omega$ have the same signification as before, and where $\lambda$ denotes
\[
na\frac{d}{da}+(n-1)b\frac{d}{db}+\cdots+b'\frac{d}{db'}+x\frac{d}{dx}-\xi\frac{d}{d\xi},
\]
and $\mu$ denotes
\[
b\frac{d}{db}+2c\frac{d}{dc}+\cdots+na'\frac{d}{da'}-y\frac{d}{dy}+\eta\frac{d}{d\eta}.
\]
If there be several systems of $x,y$ or of $\xi,\eta$, or of both, the only difference in the equation of condition will consist in putting
\[
\Sigma\left(y\frac{d}{dx}\right),\quad
\Sigma\left(x\frac{d}{dy}\right),\quad
\Sigma\left(x\frac{d}{dx}\right),\quad
\Sigma\left(y\frac{d}{dy}\right),
\]
\[
\Sigma\left(\eta\frac{d}{d\xi}\right),\quad
\Sigma\left(\xi\frac{d}{d\eta}\right),\quad
\Sigma\left(\xi\frac{d}{d\xi}\right),\quad
\Sigma\left(\eta\frac{d}{d\eta}\right),
\]
instead of the single quantities included within the sign of definite summation.

Fearing to encroach too much on the limited space of the \emph{Journal}, I must conclude for the present with showing how to integrate the general equation to the orthogonal invariant of $\phi$, the general function of $x,y$.

Beginning with $\phi=ax^2+2bxy+cy^2$, the equation becomes
\[
\left\{-2b\frac{d}{da}+(a-c)\frac{d}{db}+2b\frac{d}{dc}+y\frac{d}{dx}-x\frac{d}{dy}\right\}Q=0.
\]
Write now
\[
\begin{aligned}
da&=-2b\,d\theta,&\qquad dx&=y\,d\theta,\\
db&=(a-c)d\theta,& dy&=-x\,d\theta,\\
dc&=+2b\,d\theta;
\end{aligned}
\]
we have then
\[
\lambda da+\mu db+\nu dc=d\theta\{\mu a+2(\nu-\lambda)b-\mu c\}.
\]
Let
\[
\mu=\kappa\lambda,
\qquad 2(\nu-\lambda)=\kappa\mu,
\qquad -\mu=\kappa\nu;
\]
then
\[
d\log(\lambda a+\mu b+\nu c)=\kappa d\theta;
\]
or
\[
\lambda a+\mu b+\nu c=be^{\kappa\theta}.
\]
\NFolio{S}{359}To find $\kappa$ we have the determinant
\[
\left|\begin{array}{ccc}
\kappa&-1&0\\
2&\kappa&-2\\
0&1&\kappa
\end{array}\right|=0,
\]
that is,
\[
\kappa^3+4\kappa=0,
\]
and calling the three roots of this equation $\kappa_1,\kappa_2,\kappa_3$, we have
\[
\kappa_1=0,
\qquad \kappa_2=2\iota,
\qquad \kappa_3=-2\iota;
\]
accordingly we may put
\[
\kappa=0,
\qquad \lambda=1,
\qquad \mu=0,
\qquad \nu=1,
\]
or
\[
\kappa=2\iota,
\qquad \lambda=1,
\qquad \mu=2\iota,
\qquad \nu=-1,
\]
or
\[
\kappa=-2\iota,
\qquad \lambda=1,
\qquad \mu=-2\iota,
\qquad \nu=-1.
\]
Again,
\[
pdx+qdy=(py-qx)d\theta;
\]
and putting $-q=ep$, $p=eq$, so that $px+qy=Ee^{e\theta}$,
\[
e^2=-1,
\qquad e_1=\iota,
\qquad e_2=-\iota;
\]
and we may put
\[
e=\iota,
\qquad p=1,
\qquad q=-\iota,
\]
or
\[
e=-\iota,
\qquad p=1,
\qquad q=+\iota.
\]
Consequently the complete integral of the given partial differential equation is found by writing
\[
\begin{array}{rlrl}
a+c&=l,& x-\iota y&=Ee^{\iota\theta},\\
a+2\iota b-c&=l'e^{2\iota\theta},& x+\iota y&=E'e^{-\iota\theta},\\
a-2\iota b-c&=l''e^{-2\iota\theta}.&
\end{array}
\]
By means of these five equations, after eliminating $\theta$, we may obtain four independent equations between $a,b,c;x,y$. Suppose
\[
Q_1=0,
\qquad Q_2=0,
\qquad Q_3=0,
\qquad Q_4=0;
\]
then $Q=F(Q_1,Q_2,Q_3,Q_4)$ is the complete integral required.

Pursuing precisely the same method for the general case, it will be found that, calling the degree of the given function $n$ when $n$ is even, the equation in $\kappa$ to be solved will be
\[
\kappa(\kappa^2+4)(\kappa^2+9)\cdots(\kappa^2+n^2)=0\Sic{117};
\]
and when $n$ is odd (say $2m+1$), the equation in $\kappa$ to solve will be
\[
(\kappa+1)(\kappa^2+9)\cdots(\kappa^2+n^2)=0\Sic{118};
\]
\NFolio{S}{360}and performing the necessary reductions, and calling the roots of the equation, arranged in order of magnitude, $\kappa_1\iota,\kappa_2\iota\ldots\kappa_n\iota$, respectively, it will be found that the equations containing the integral become
\[
\left.
\begin{array}{rl}
L_1&=l_1e^{\kappa_1\iota\theta}\\
L_2&=l_2e^{\kappa_2\iota\theta}\\
L_3&=l_3e^{\kappa_3\iota\theta}\\
\cdots&\cdots\\
L_{n+1}&=l_{n+1}e^{\kappa_{n+1}\iota\theta}
\end{array}
\right\}
\qquad
\left.\begin{array}{rl}
x-\iota y&=Ee^{\iota\theta}\\
x+\iota y&=E'e^{-\iota\theta}
\end{array}\right\},
\]
where $l_1,l_2\ldots l_{n+1};E,E'$ are arbitrary constants, and where $L_1,L_2\ldots L_{n+1}$ are the values assumed by the 1st, 2nd $\ldots$ $(n+1)$th coefficients of the given function $\phi$, or
\[
ax^n+nbx^{n-1}y+\cdots+nb'xy^{n-1}+a'y^n,
\]
when it is transformed by writing $x+\iota y$ in place of $x$, and $y+\iota x$ in place of $y$. $\iota$ is of course employed in the foregoing according to the usual notation to represent $\sqrt{(-1)}$. The same method applies to the general theory of plagiogonal concomitants, where the linear substitutions are supposed such as to leave $lx^2+2mxy+ny^2$ unaltered in form, and the equations in $\theta$ which contain the integral present themselves under a similar aspect. But a more full discussion of these interesting integrals must be reserved until the ensuing number of the \emph{Journal}.

\Sub{Notes in Appendix.}

(9) The scale of covariants to a function of $(x,y)$ obtained by the method of unravelment, may be otherwise deduced in a form more closely analogous to that of the corresponding theorems for the corresponding invariantive scale, by a method which has the advantage of exhibiting the scale equally well for the case of functions of the degree $4\iota+2$ or $4\iota+4$, the only difference being that in the latter case the coefficients of the odd powers of $\lambda$ will be found all to vanish, so that the degrees of the covariants will rise by steps of 4 instead of by steps of 2, just conversely to what happens in the invariantive scale; whereas in the invariantive scale alluded to the forms containing odd powers of $\lambda$ vanish when the degree of the function is of the form $4\iota+2$, but do not vanish when it is of the form $4\iota$. This method in the form here subjoined is a slight modification of one suggested to me by my friend Mr Cayley.

Let $F$ be the given function of $x,y$ of the degree $2n$; take the systems $x',y';x_1,y_1$ cogredient with one another and with $x,y$. Then form the concomitant
\[
K=\left(x'\frac{d}{dx}+y'\frac{d}{dy}\right)^nF+
\lambda(x'y-y'x)^{n-1}(x'y_1-y'x_1)(xy_1-yx_1).
\]
\NFolio{S}{361}Then (by what may be termed the Divellent method, which has been previously applied by me in the \emph{Philosophical Magazine} for Nov. 1851) calling $\theta_0,\theta_1,\theta_2\ldots\theta_n$, the coefficients of
\[
x'^n,
\quad x'^{n-1},\quad y',
\quad \ldots
\quad y'^n\Sic{119}
\quad\hbox{in }K,
\]
we shall have
\[
\begin{aligned}
\theta_0&=A_0x^n+B_0x^{n-1}y+\cdots+L_0y^n,\\
\theta_1&=A_1x^n+B_1x^{n-1}y+\cdots+L_1y^n,\\
&\cdots\\
\theta_n&=A_nx^n+B_nx^{n-1}y+\cdots+L_ny^n,
\end{aligned}
\]
the coefficients being functions of the coefficients of $f$ and of quadratic combinations of $x_1,y_1$, affected with the multiplier $\lambda$; and the determinant
\[
\left|\begin{array}{cccc}
A_0&B_0&\cdots&L_0\\
A_1&B_1&\cdots&L_1\\
\cdots&\cdots&&\cdots\\
A_n&B_n&\cdots&L_n
\end{array}\right|
\]
will give a function of $\lambda$ in which the coefficients of the several powers of $\lambda$ will be all zero or covariants of $F$.

The actual form of this determinant is not here given for want of space and time, but will be exhibited hereafter. Precisely an analogous method applies to obtain the scale to $(x,y,z)$ given in Note (2). Calling $F=(x,y,z)^4$, let the systems $x',y',z';x_1,y_1,z_1$, be taken cogredient with one another and with $x,y,z$. Then, using $R$ to express the determinant
\[
\left|\begin{array}{ccc}
x'&y'&z'\\
x&y&z\\
x_1&y_1&z_1
\end{array}\right|,
\]
and making
\[
K=\left(x'\frac{d}{dx}+y'\frac{d}{dy}+z'\frac{d}{dz}\right)^2F+\lambda R,
\]
and proceeding as above by the divellent method, we obtain the scale required.

(10) It is obvious that these defining equations ought to give the means of discovering and verifying all the properties of concomitants; but it is very difficult to see how in the present state of analysis many of the general theorems that have been stated, readily admit of being deduced from them.

The comparatively simple but eminently important theory of the evector symbol does however admit of a very pretty verification by aid of these equations. Thus, suppose $\theta$ any concomitant; suppose a contravariant to a function $F$ of $x,y$, say
\[
ax^n+nbx^{n-1}y+\cdots+nb'xy^{n-1}+a'y^n.
\]
\NFolio{S}{362}Then $\theta$ must satisfy the two equations
\[
\left(L+\xi\frac{d}{d\eta}\right)\theta=0,
\qquad
\left(L'+\eta\frac{d}{d\xi}\right)\theta=0,
\]
where
\[
L=a\frac{d}{db}+2b\frac{d}{dc}+\cdots+nb'\frac{d}{da'},
\]
\[
L'=a'\frac{d}{db'}+2b'\frac{d}{dc'}+\cdots+nb\frac{d}{da}.
\]
Now let $\phi=\chi(\theta)$ where
\[
\chi=\xi^n\frac{d}{da}+\xi^{n-1}\eta\frac{d}{db}+\xi^{n-2}\eta^2\frac{d}{dc}+\cdots+\eta^n\frac{d}{da'};
\]
then
\[
\begin{aligned}
L(\chi\theta)&=\chi(L\theta)-(\chi L)\theta\\
&=\chi(L\theta)-\left(\xi^n\frac{d}{db}+2\xi^{n-1}\eta\frac{d}{dc}+\cdots+n\xi\eta^{n-1}\frac{d}{da'}\right)\theta,
\end{aligned}
\]
\[
\begin{aligned}
\xi\frac{d}{d\eta}(\chi\theta)&=\chi\left(\xi\frac{d}{d\eta}\theta\right)+\left(\xi\frac{d}{d\eta}\chi\right)\theta\\
&=\chi\left(\xi\frac{d}{d\eta}\theta\right)+
\left(\xi^n\frac{d}{db}+2\xi^{n-1}\eta\frac{d}{dc}+\cdots+n\xi\eta^{n-1}\frac{d}{da'}\right)\theta.
\end{aligned}
\]
Hence
\[
\left(L+\xi\frac{d}{d\eta}\right)\chi(\theta)=
\chi\left\{\left(L+\xi\frac{d}{d\eta}\right)\theta\right\}=\chi(0)=0.
\]
Similarly
\[
\left(L'+\eta\frac{d}{d\xi}\right)\chi(\theta)=0.
\]
Hence if $\theta$ is an integral of the two conditioning equations, so also is $\chi(\theta)$. In like manner, if $\theta$ be a covariant or any other kind of concomitant of $F$, it may be proved that its evectant $\chi(\theta)$ is the same.

(11) Very much akin with the supposed equations is the following most remarkable equation, which can be proved to exist. Let $\phi$ be a function of $x$ and $y$ of the 5th degree. Let $P$ and $Q$ be the quadratic and cubic covariants of $\phi$. $P$ is of two dimensions in the coefficients and also in the variables, and $Q$ of three dimensions in both; they are in fact the $s$ and $t$ (in respect to $x'$ and $y'$) of
\[
\left(x'\frac{d}{dx}+y'\frac{d}{dy}\right)^4\phi.
\]
Then, giving $P$ and $Q$ proper numerical factors, it will be found that
\[
H_2\phi+PH\phi+Q\phi=0.
\]
I believe that a similar equation connects any function of $x$ and $y$ above the 3rd degree with its first and second Hessians. The proof will be given in a subsequent Section, where also I shall give a complete proof, which occurred to me immediately after sending the preceding note to the press, of the complete Theory of the Respondent by means of the general equations of concomitance.

\NFolio{S}{363}P.S. Since the preceding was in type, I have ascertained the existence and sufficiency of a general method for forming the polar reciprocal and probably also the discriminant to functions of any degree of three variables by an explicit process of permutation and differentiation. In particular I am enabled to give the actual rule for constructing the polar reciprocal and the discriminant curves of the 4th and 5th degrees. So far as regards the polar reciprocal of curves of the 4th degree M. Hesse has already given a method of obtaining it, but mine is entirely unlike to this, and rests upon certain extremely simple and universal principles of the calculus of forms. The only thing necessary to be done in order to carry on the process to curves of the 6th or higher degrees, is to ascertain the relation of the discriminants of functions of two variables of those respective degrees to such of the fundamental invariants as are of an inferior order to the discriminant.

The theory applies equally well to surfaces and to functions of any number of variables, and may, I believe, without any serious difficulty be extended so as to reduce to an explicit process the general problem of effecting the elimination between functions of any degree and of any number of variables. The method above adverted to will appear in a subsequent Section.

\Cen{\emph{}}

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{44}{1852}{On a New Property of the Equation which Serves to Determine the Secular Inequalities of the Planets}
\PaperTitle{On a New Property of the Equation which Serves to Determine the Secular Inequalities of the Planets}\SourceLine{Nouvelles Annales de Mathématiques, XI. (1852), pp.~438--440}

\Cen{[Extract.]}

\NFolio{S}{364}6. \emph{Let the square symmetric determinant be}
\[
\left|\begin{array}{cccc}
a_{1,1}&a_{1,2}&\cdots&a_{1,n}\\
a_{2,1}&a_{2,2}&\cdots&a_{2,n}\\
\cdots&\cdots&&\cdots\\
a_{n,1}&a_{n,2}&\cdots&a_{n,n}
\end{array}\right|,
\tag{M}
\]
\emph{in which, by definition, we have}
\[
a_{l,c}=a_{c,l}.
\]

\emph{Raising the determinant to the power $p$, we obtain the determinant}
\[
\left|\begin{array}{cccc}
A_{1,1}&A_{1,2}&\cdots&A_{1,n}\\
A_{2,1}&A_{2,2}&\cdots&A_{2,n}\\
\cdots&\cdots&&\cdots\\
A_{n,1}&A_{n,2}&\cdots&A_{n,n}
\end{array}\right|;
\tag{N}
\]
\emph{and this determinant is also symmetric with respect to the diagonal} $A_{1,1},A_{2,2}\ldots A_{n,n}$.

\emph{Subtracting from each term of the symmetric diagonal of} (M) \emph{the same quantity $\lambda$, we obtain the determinant}
\[
\left|\begin{array}{cccc}
a_{1,1}-\lambda&a_{1,2}&\cdots&a_{1,n}\\
a_{2,1}&a_{2,2}-\lambda&\cdots&a_{2,n}\\
\cdots&\cdots&&\cdots\\
a_{n,1}&a_{n,2}&\cdots&a_{n,n}-\lambda
\end{array}\right|.
\tag{P}
\]

\NFolio{S}{365}\emph{Expanding this determinant and arranging it with respect to $\lambda$, we obtain an expression which, when equated to zero, gives the equation}
\[
\lambda^n-f\lambda^{n-1}+g\lambda^{n-2}+\cdots(-1)^nt=0,
\tag{1}
\]
\emph{an equation which has $n$ real roots} (\emph{see} vol.~\textsc{x}. p.~259).

\emph{Subtracting from each term of the symmetric diagonal of the determinant} (N) \emph{the quantity $\mu$, and proceeding as above, we arrive at the equation}
\[
\mu^n-F\mu^{n-1}+G\mu^{n-2}+\cdots(-1)^nT=0,
\tag{2}
\]
\emph{an equation which also has $n$ real roots. The roots of this equation are the roots of the equation} (1), \emph{each raised to the power $p$}.

\emph{Proof.} Let
\[
\rho_1,
\quad \rho_2,
\quad \rho_3\ldots\rho_p,
\]
denote the $p$ roots of the equation $\rho^p-1=0$. Write the determinant
\[
\left|\begin{array}{cccc}
a_{1,1}-\rho_q\lambda&a_{1,2}&\cdots&a_{1,n}\\
a_{2,1}&a_{2,2}-\rho_q\lambda&\cdots&a_{2,n}\\
\cdots&\cdots&&\cdots\\
a_{n,1}&\cdots&a_{n,n}-\rho_q\lambda
\end{array}\right|,
\]
and let $q$ successively equal all the numbers in the sequence $1,2,3\cdots p$; we shall have $p$ determinants. The product of all these determinants evidently remains the same in whatever order the determinants are taken; and, by the known properties of the roots of unity, all terms in $\rho$ which are not raised to a power $p$ will disappear. Since $\lambda$ always accompanies $\rho$, only powers $\lambda^p$ remain, and the product determinant will be
\[
\left|\begin{array}{cccc}
A_{1,1}-\lambda^p&A_{1,2}&A_{1,3}&\cdots A_{1,n}\\
A_{2,1}&\cdots&A_{2,2}-\lambda^p&\cdots A_{2,n}\\
\cdots&\cdots&&\cdots\\
A_{n,1}&A_{n,2}&\cdots&A_{n,n}-\lambda^p
\end{array}\right|\Sic{120};
\tag{Q}
\]
where, leaving $\lambda$ out of account, we have the determinant (N). Thus
\[
\mu=\lambda^p.
\]
\Signed{Q. E. D.}

7. \emph{Application.}
\[
n=2,
\quad\hbox{and}\quad p=2;
\]
determinant
\[
\left|\begin{array}{cc}a&b\\ b&c\end{array}\right|,
\tag{M}
\]
raising this determinant to the square, we have
\[
\left|\begin{array}{cc}
a^2+b^2&ab+bc\\
ab+bc&b^2+c^2
\end{array}\right|;
\tag{N}
\]

\NFolio{S}{366}determinant
\[
\left|\begin{array}{cc}
a-\lambda&b\\ b&c-\lambda
\end{array}\right|,
\tag{P}
\]
\[
\lambda^2-(a+c)\lambda+ac-b^2=0;
\tag{1}
\]
determinant
\[
\left|\begin{array}{cc}
a^2+b^2-\mu&ab+bc\\
ab+bc&b^2+c^2-\mu
\end{array}\right|,
\]
\[
\mu^2-(a^2+c^2+2b^2)\mu+(ac-b^2)^2=0,
\quad\hbox{where}\quad \mu=\lambda^2.
\tag{2}
\]
Let us put
\[
n=2,
\quad p=3,
\]
(M) does not change, and we have
\[
\left|\begin{array}{cc}
a^3+2ab^2+b^2c&a^2b+abc+b^3+bc^2\\
a^2b+abc+b^3+b^2c&ab^2+2b^2c+c^3
\end{array}\right|\Sic{121};
\tag{N}
\]
the determinant (P) and the equation (1) remain the same; but the equation (2) becomes
\[
\mu^2-(a^3+c^3+3ab^2+3cb^2)\mu+(ac-b^2)^3=0,
\]
where
\[
\mu=\lambda^3,
\]
for, $\lambda_1$ and $\lambda_2$ being the two roots of the equation (1), we have
\[
\lambda_1^3+\lambda_2^3=a^3+c^3+3ab^2+3cb^2,
\qquad
\lambda_1^3\lambda_2^3=(ac-b^2)^3.
\]

8. M. Sylvester observes that his theorem is a particular case of a more general theorem, proved by M. Borchardt for arbitrary determinants, which becomes the theorem proved above when the determinant is symmetric (\emph{Journal de Mathématiques}, vol.~\textsc{xii}. p.~63, 1847).

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{45}{1852}{On a Remarkable Theorem in the Theory of Equal Roots and Multiple Points}
\PaperTitle{\NFolio{S}{367}On a Remarkable Theorem in the Theory of Equal Roots and Multiple Points}\SourceLine{Philosophical Magazine, III. (1852), pp.~375--378}

In order that the theorem which I propose to state may be the more easily understood, and with the least ambiguity expressed, I shall commence with the case of a homogeneous function of two variables only, $x$ and $y$.

Let
\[
\phi=ax^n+nbx^{n-1}y+\frac12n(n-1)cx^{n-2}y^2+\cdots+nb'xy^{n-1}+a'y^n,
\]
and let the result of operating with the symbol
\[
x^n\frac{d}{da}+x^{n-1}y\frac{d}{db}+\cdots+y^{n-1}x\frac{d}{db'}+y^n\frac{d}{da'},
\]
on any function of $a,b,c\ldots b',a'$ be called the Evectant of such function, and the result of repeating this process $r$ times the $r$th Evectant.

Understand by the multiplicity of the equation the number of equalities between the roots that exist; so that a pair of equal roots will signify a multiplicity 1, two pairs of equal roots, or three equal roots a multiplicity 2; a pair of equal roots and a set of three equal roots, a multiplicity $1+2$ or 3, and so on. Now suppose the total multiplicity of $\phi$ to be $m$: the first part of the proposition consists in the assertion that the 1st, 2nd, 3rd $\ldots(m-1)$th Evectants of the discriminant of $\phi$, that is of the result of eliminating $x$ and $y$ between
\[
\frac{d\phi}{dx},\quad \frac{d\phi}{dy}
\]
(as well as the discriminant itself), will all vanish in whatever way the multiplicity is distributed; the second part of the proposition about to be stated requires that the mode should be taken into account of the manner in which the multiplicity $(m)$ is made up. Suppose, then, that there are $r$ groups of roots, for one of which the
\NFolio{S}{368}multiplicity is $m_1$, for the second $m_2$, \&c., and for the $r$th $m_r$, so that $m_1+m_2+\cdots+m_r=m$. Then, I say, that the $m$th evectant of the determinant of $\phi$ is of the form
\[
(a_1x+b_1y)^{m_1n}(a_2x+b_2y)^{m_2n}\cdots(a_rx+b_ry)^{m_rn},
\]
where $a_1:b_1,a_2:b_2\ldots a_r:b_r$ are the ratios of $x:y$ corresponding to the several sets of equal roots.

This latter part of the theorem for the case of $m=1$ was discovered inductively by Mr Cayley, by considering the cases when $\phi$ is a cubic, or a biquadratic function. I extended the theory to functions of any number of variables, and supplied a demonstration, that is for the case of one pair of equal roots. Mr Salmon showed that my demonstration could be applied to the case of two pairs of equal roots, or two double points, \&c., and very nearly at the same time I made the like extension to the case of three equal roots, cusps, \&c., and almost immediately after I obtained a demonstration for the theorem in its most general form. This demonstration reposes upon a very refined principle, which I had previously discovered but have not yet published, in the Theory of Elimination.

I have here anticipated a little in speaking of the theorem as applicable to curves and other loci.

Suppose $\phi(x,y,z)=0$ to be the equation to a curve expressed homogeneously.

Let
\[
\begin{aligned}
\phi(x,y,z)={}&ax^n+(na'x^{n-1}y+nb'x^{n-1}z)\\
&+\frac12n(n-1)a''x^{n-2}y^2+n(n-1)b''x^{n-2}yz\\
&+\frac12n(n-1)c''x^{n-2}z^2,\\
&+\&c.\quad \&c.,
\end{aligned}
\]
and understand by the evectant of any quantity the result of operating upon it with the symbol
\[
x^n\frac{d}{da}+x^{n-1}y\frac{d}{da'}+x^{n-1}z\frac{d}{db'}+x^{n-2}y^2\frac{d}{da''}+\&c.
\]

Suppose, now, the curve to have double points, the $(r-1)$th evectant (and of course all the inferior evectants) of the discriminant of $\phi$ (meaning thereby the result of eliminating $x,y,z$ between $\frac{d\phi}{dx},\frac{d\phi}{dy},\frac{d\phi}{dz}$) will all vanish, and the $r$th evectant will be of the form
\[
(a_1x+b_1y+c_1z)^n\times(a_2x+b_2y+c_2z)^n\cdots\times(a_rx+b_ry+c_rz)^n,
\]
where $a_1:b_1:c_1,a_2:b_2:c_2\ldots a_r:b_r:c_r$ are the ratios of the coordinates at the respective double points. If there be cusps the multiplicity of each
\NFolio{S}{369}such will be 2; and calling the total multiplicity $m$, to every cusp will correspond a factor of the $2n$th power in the $m$th evectant; and so on in general for various degrees of multiplicity at the singular points respectively. The like theorem extends to conical and other singular points of surfaces; so that there exists a method, when a locus is given having any degree of multiplicity, of at once detecting the amount and distribution of this multiplicity, and the positions of the one or more singular points. In conclusion I may state, that precisely analogous results (\emph{mutatis mutandis}) obtain, when, in place of a single function having multiplicity, we take the more general supposition of any number of homogeneous functions being subject to the condition of pluri-simultaneity, that is being capable of being made to vanish by each of several different systems of values for the ratios between the variables. Multiplicity in a single function is, in fact, nothing more nor less than pluri-simultaneity existing between the functions derived from it by differentiating with respect to each of the given variables successively. But as I purpose to give these theorems and their demonstration, which I have already imparted to my mathematical correspondents, in a paper destined for reading before the Royal Society, I need not further enlarge upon them on the present occasion.

P.S. In the above statement I have spoken only of cusps of curves which are the precise and unambiguous analogues of three coincident points in point-systems, in order to avoid the necessity of entering into any disquisition as to the species of singularity in curves or other loci corresponding to higher degrees of multiplicity in point-systems, a subject which has not hitherto been completely made out. I may here also add a remark, which gives a still higher interest to the theory, which is (to confine ourselves, for the sake of brevity, to functions of two variables), that if any root of $x:y$, say $a:b$, occur $1+\mu$ times, the total multiplicity of the equation being supposed $m$, and its degree $n$, then taking $\iota$ any integer number not exceeding $\mu$, the $(m+\iota)$th evectant of the discriminant will contain the factor $(ax+by)^{(\mu-\iota)n}$. So that, for instance, if there be but a single group of equal roots, and they be $1+\mu$ in number, every evectant up to the $(\mu-1)$th inclusive will vanish, and from the $\mu$th to the $(2\mu-\iota)$th will contain a power of $(ax+by)^n$.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{46}{1852}{Observations on a New Theory of Multiplicity}
\PaperTitle{\NFolio{S}{370}Observations on a New Theory of Multiplicity}\SourceLine{Philosophical Magazine, III. (1852), pp.~460--467}

In the Postscript to my paper in the last number of the \emph{Magazine}, I mis-stated, or to speak more correctly, I understated the law of Evection applicable to functions having any given amount of distributive multiplicity. The law may be stated more perfectly, and at the same time more concisely, as follows. Every point represented by the coordinates $\alpha_1,\beta_1\ldots\gamma_1$, for which the multiplicity is $m_1$, will give rise in \emph{every evectant}\footnote{Frequent use being made in what follows of the word Evectant, I repeat that the evectant of any expression connected with the coefficients of a given function (supposed to be expressed in the more usual manner with letters for the coefficients affected with the proper binomial or polynomial numerical multipliers) means the result of operating upon such expressions with a symbol formed from the given function by suppressing all the binomial or polynomial numerical parts of the coefficients to be suppressed, and writing in place of the literal parts of the coefficients $a,b,c$, \&c. the symbols of differentiation $\frac{d}{da},\frac{d}{db},\frac{d}{dc}$, \&c.; in all that follows it is the successive evectants of the discriminant alone which come under consideration. I need hardly repeat, that the discriminant of a function is the result of the process of elimination (clear from extraneous factors) performed between the partial differential quotients of the function in respect to the several variables which it contains, or to speak more accurately, is the characteristic of their coevanescibility.} of the discriminant of the function to a factor $(\alpha_1x+\beta_1y+\cdots+\gamma_1z)^{m_1n}$, $n$ being supposed to be the degree of the function. Hence if there be $r$ such points, for which the several multiplicities are $m_1,m_2\ldots m_r$, every evectant must contain $(m_1+m_2+\cdots+m_r)n$ linear factors; and as the $\iota$th evectant is of the degree $\iota n$, it follows that all the evectants below the $(m_1+m_2+\cdots+m_r)$th evectant must vanish completely, and this Evectant itself be contained as a factor in all above it\footnote{The constitution of the quotients obtained by dividing all the other evectants of the discriminant by the first non-evanescent one, presents many remarkable features which remain yet to be fully studied out, and promise a wide extension of the existing theory.}. When a function of only two variables is in question, there is no difficulty in understanding what property of the function it is which is indicated by the allegation of the existence of multiplicities $m_1,m_2\ldots m_r$;
\NFolio{S}{371}as already remarked, this simply means that there are $r$ distinct groups of equal roots, such groups containing $1+m_1,1+m_2\ldots1+m_r$ roots respectively. So for curves and higher loci, the total distributive multiplicity is the sum of the multiplicities at the several multiple points. But the true theory of the higher degrees of multiplicity separately considered at any point remains yet to be elaborated, and will be found to involve the consideration of the theory of elimination from a point of view under which it has never hitherto been contemplated.

Confining our attention for the present to curves, we have a clear notion of the multiplicity 1: this is what exists at an ordinary double point. As well known, its analytical character may be expressed by saying that the function of $x,y,z$, which characterizes the curve, is capable, when proper linear transformations are made, of being expanded under the form of a series descending according to the powers of $z$, such that the constant coefficient of the highest power of $z$, and the linear function of $x,y$, which is the coefficient of the next descending power of $z$, may both disappear. Again, when the multiplicity is 2, the third coefficient, which is a quadratic function of $x$ and $y$, will become a perfect square. This is the case of a cusp, which, as I have said, is the precise analogue to that of three equal roots for a function of two variables. Before proceeding to consider what it is which constitutes a multiplicity 3 for a curve, it will be well to pause for a moment to fix the geometrical characters of the ordinary double point and the cusp.

If we agree to understand by a first polar to a curve the curve of one degree lower which passes through all the points in which the curve is met by tangents drawn from an arbitrary point taken anywhere in its own plane, we readily perceive that at an ordinary double point all the infinite number of first polars which can be drawn to the curve will intersect one another at the double point. Again, at a cusp all these polars will not only all intersect, they will moreover all touch one another at the cusp. Now we may proceed to inquire as to the meaning of a multiplicity of the third degree, which, strange to say, I believe has never yet been distinctly assigned by geometricians.

This is not the case of a so-called triple point, that is a point where three branches of the curve intersect. Supposing $x=0$, $y=0$, to represent such a point, the characteristic of the curve must be reducible to the form
\[
(gx^3+hx^2y+kxy^2+ly^3)z^{n-3}+\&c.,
\]
which, as is well known, involves the existence of four conditions. This, however, would not in itself be at all conclusive against the multiplicity at a triple point being only of the third degree; for it can readily be shown that there may exist singular points of any degree of \emph{singularity} (as measured by the number of conditions necessary to be satisfied in order that such
\NFolio{S}{372}singularity may come into existence), but for which the multiplicity may be as low as we please; as, for instance, if at a double point (which is not a cusp) there be a point of inflexion on one branch or on both, or a point of undulation, or any other singularity whatever, still provided there be no cusps, the multiplicity will stick at the first degree and never exceed it; for only the discriminant itself will vanish on these suppositions, but no evectant of the discriminant. The reason, on the contrary, why a so-called triple point must be said to have a multiplicity of the degree 4, and not merely of the degree 3, springs from the fact that the 1st, 2nd and 3rd evectants of the discriminant all vanish at such a point.

It is clear, then, that there ought to exist a species of multiplicity for which the 1st and 2nd evectants vanish, but not the 3rd. In fact, as at a double point the first polars all merely intersect, but at a cusp have all a contact with one another of the first degree, so we ought to expect that there should exist a species of multiple point such that all the first polars should have with each other a contact of the second degree (or if we like so to say, the same curvature) at that point. When the curve has a triple point, all its first polars will have that point upon them as a double point; and it is not at the first glance, easy \emph{à priori} to say what is the nature of the contact between two curves which intersect at a point which is a double point to each of them: we know upon settled analytical principles, that when one curve having a double point is crossed there by another curve not having a double point, that the two must be said to have with one another, a contact of the 1st degree; and we now learn from our theory of evection, that if each have a double point at the meeting-point, the degree of the contact must from principles of analogy be considered to be of the 3rd degree.\footnote{This may easily be verified by direct analytical means; as also the more general proposition, that two curves meeting at a point where there are $m$ branches of the one and $n$ branches of the other, must be considered to have $mn$ coincident points in common, that is, if we like so to express it, to have a contact of the degree $mn-1$.} Now, then, we come to the question of deciding definitely what is a multiple point for which the degree of multiplicity is 3. It is, adopting either test, whether of first polar contact or of evection, a cusp situated or having its \emph{nidus}, so to say, at a point of inflexion. In other words, $x=0$, $y=0$ will be a point whose multiplicity is intermediate between that of the cusp and that of a so-called triple point, when the characteristic of the curve admits of being written under the form
\[
z^{n-2}x^2+z^{n-3}(gx^3+hx^2y+ixy^2)+z^{n-4}\ \&c.;
\]
or in other words, when over and above the vanishing of the constant and linear coefficients, and the quadratic coefficient being a perfect square, as in the case of an ordinary cusp, this square has a factor in common with the next (the cubic) coefficient; or again, in other words, a curve has a point
\NFolio{S}{373}for which the multiplicity is 3 when its characteristic function admits of being expanded according to the powers of one of the variables, in such a manner that the first coefficient and the second (the linear) coefficient vanish, and that the discriminant of the third and the resultant of the third and fourth are both at the same time zero. This being the case, it may be shown that the first polars will all have with each other a contact of the second degree; and moreover, that all the evectants of the discriminant will have as a common factor a linear function of the variables, raised to a power whose index is three times that of the characteristic function. As, then, there is but one kind of ordinary double point, and but one kind of point with multiplicity 2, so there is one, and only one, kind of point with a multiplicity 3. A cusp is a peculiar double point; a flex-cusp (as for the moment I call the point last above discussed) is a peculiar cusp. This law of unambiguity, however, appears to stop at the third degree. A so-called triple point (which ought in fact to be called a \emph{quintuple} point) is a point for which the multiplicity, as shown above, is of the fourth degree; but it is not the only point of that degree of multiplicity. Without assuming to have exhausted every possible supposition upon which such a degree of multiplicity may be brought into existence, it will be sufficient to take as an example a curve whose characteristic is capable of assuming the form
\[
z^{n-2}x^2+z^{n-3}(gx^3+hx^2y)+z^{n-4}(kx^4+lx^3y+mx^2y^2+nxy^3)+z^{n-5}\ \&c.
\]

It may readily be demonstrated that the first polars of this curve have all with one another at the point $x,y$ a contact of a degree exceeding the 2nd, that is of at least the 3rd degree (and, I believe, in general not higher). Now the point $x,y$ is evidently not a triple-branched point, but a cusp with three additional degrees of singularity; so that we have evidence of the existence of a point whose degree of singularity is 5, and whose multiplicity is at least 4, but which is in no sense a modified triple point. It is probably true (but to demonstrate this requires a further advance to be made than has yet been realized in the theory of the constitution of discriminants) that a cusp may be so modified by the \emph{nidus} at which it is posited, as, without ever passing into a triple point, to be capable of furnishing any amount of multiplicity whatever, curiously in this contrasting with an ordinary double point, no amount whatever of extraordinary singularity imparted to which, or so to speak, to its \emph{nidus}, can ever heighten its multiplicity so as to make it surpass the first degree without first converting it into a cusp. I may illustrate the nature of a flex-cusp by what happens to a curve of the third degree. When it breaks up into a conic and a right line, there are two ordinary double points; for the existence of these double points, as for the existence of a cusp, two conditions are required. When, however, the right line and conic touch one another (a \emph{casus omissus} this in the works of the special geometers), the characters of the cusp and the point of inflexion are combined at the point
\NFolio{S}{374}of contact; the multiplicity is of the third degree, and the singularity also of a degree not exceeding this; three conditions only being necessary to be satisfied in order that a given cubic may degenerate into such a form; and it will be found that the discriminant and the first and second evectants thereof vanish for this case, and that the third evectant of the discriminant will be a perfect 9th power; whereas in order that the cubic may have a so-called triple point, that is may degenerate into a trident of diverging rays, four conditions must be satisfied, and it will be found that when this is the case, the first, second, and third evectants of the discriminant will all vanish, and the fourth will be a perfect 12th power of a linear function of the variables. I may mention, by the way, at this place, that the law of a discriminant and the successive evectants up to the $m$th inclusive, all vanishing, may be expressed otherwise (not in \emph{identical}, but in \emph{equivalent} or \emph{equipollent} terms), by saying that the discriminant and all its derivatives of a degree not exceeding the $m$th will all vanish---understanding by a derivative of the discriminant any function obtained from the discriminant by differentiating it any specified number of times with respect to the constants of the function to which it belongs, the same constants being repeated or not indifferently.\footnote{Or, to speak more simply, the discriminant and its successive \emph{differentials} up to the $m$th exclusive must all vanish simultaneously.} And very surprising it must be allowed to be, stated as a bare analytical fact, that $(m+1)$ conditions imposed upon the coefficients of a function of any number of variables and of any degree should suffice to make the inordinately greater number of functions which swarm among the derivatives of the $m$th and inferior degrees of the discriminant each and all simultaneously vanish.

Without pushing these observations too far for the patience of the general reader, it may be remarked by way of setting foot with our new theory upon the almost unvisited region of the singularities of surfaces, that by the light of analogy we may proceed with a safe and firm step as far as multiplicity of the third degree inclusive.

The function characteristic of the surface being supposed to be expressed in terms of the four variables $x,y,z,t$, and expanded according to descending powers of $t$, then when $x,y,z$ is an ordinary double point of the first degree of multiplicity, the constant and the linear coefficient disappear; when the point has a multiplicity 2, the discriminant of the quadratic coefficient will be zero, that is this coefficient will be expressible by means of due linear transformations under the form of $x^2+y^2$; and when the multiplicity is to be of the degree 3, the cubic coefficient will, at the same time that the quadratic coefficient is put under the form $x^2+y^2$, itself (for the same system of $x$ and $y$) assume the form of a cubic function of $x,y,z$, in which the highest power of $z$, that is $z^3$, will not appear; or in other words (restoring to $x,y,z$ their
\NFolio{S}{375}generality), not only will the first derivatives of the quadratic function be nullifiable simultaneously with each other, but likewise at the same time with the cubic function itself. These three cases will be for surfaces, the analogues so far, but only so far as regards the degree of the multiplicity, to the double point, cusp, and flex-cusp of curves.\footnote{At an ordinary conical point of a surface for which the multiplicity is 1, every section of the surface is a curve with a double point. When the multiplicity is 2, the cone of contact becomes a pair of planes, through the intersection of which any other plane that can be drawn cuts the surface in a section having an ordinary cusp of multiplicity 2, but which themselves cut the surface in sections, having so-called triple points, so that for these two principal sections (which is rather surprising) the multiplicity suddenly jumps up from 2 to 4. All other things remaining unaltered when the multiplicity of the conical point is 3, the cusp belonging to any section of the surface drawn through any intersection of the two tangent planes passes from an ordinary cusp to a flex-cusp.} The analogue to the so-called triple point of the curves will be a point whose degree of singularity, depending upon the vanishing of the six constants in the third coefficient (which is a quadratic function of $x,y,z$) at the same time as the three constants in the linear factor, would seem to be but 6 more than for a double point, that is in all $1+6$ or 7, but whose multiplicity, as inferred from the nature of the contact of its first polars, which will be of the 7th order, would appear to be 8 (a seeming incongruity which I am not at present in a condition to explain);\footnote{So, too, at a so-called quadruple point in a curve, the degree of the contact of the 1st polars is 8, and therefore the multiplicity of the curve at such point is 9; but the number of constants which vanish for this case (namely all those of the cubic coefficient in $x,y$) over and above what vanish for the case of a so-called triple point is only 4, which is a unit less than the difference between the measures of the multiplicities at the respective points; and this difference continues to increase as we pass on to so-called quintuple and higher multiple points in the curves.} so that there will apparently be 4 steps of multiplicity to interpolate between this case and the case analogous (\emph{sub modo}) to the flex-cusp, last considered. Whether these intervening degrees correspond to singularities of an unambiguous kind, no one is at present in a condition to offer an opinion. I will conclude with a remark, the result of my experience in this kind of inquiry as far as I have yet gone in it, namely that it would be most erroneous to regard it as a branch of isolated and merely curious or fantastic speculation. Every singularity in a locus corresponds to the imposition of certain conditions upon the form of its characteristic; by aid of the theory of evection we are able to connect the existence of these conditions with certain consequences happening to the form of the discriminant, and thereby it becomes possible, upon known principles of analysis, to infer particulars relating to the constitution of the discriminant itself in its absolutely general form, very much upon the same principle as when the values of a function for particular values of its variable or variables are known, the general form of the function thereby itself, to some corresponding extent, becomes known. Thus, for instance, I have by the theory of evection in its most simple application, been led to a representation of the discriminant
\NFolio{S}{376}of a function of two variables under a form very different and very much more complete and fecund in consequences than has ever been supposed, or than I had myself previously imagined, to be possible.

According to the opinion expressed by an analyst of the French school, of pre-eminent force and sagacity, it is through this theory of multiplicity, here for the first time indicated, that we may hope to be able to bridge over for the purposes of the highest transcendental analysis, the immense chasm which at present separates our knowledge of the intimate constitution of functions of two from that of three, or any greater number of variables.

It is, as I take pleasure in repeating, to a hint from Mr Cayley,\footnote{Mr Cayley's theorem stood thus:---If
\[
ax^n+nbx^{n-1}y+\cdots+nb'xy^{n-1}+a'y^n
\]
have two equal roots, and $\varpi$ be its discriminant, then will
\[
\left\{y^n\frac{d}{da}-y^{n-1}x\frac{d}{db}\ \&c.\pm x^n\frac{d}{da'}\right\}\varpi
\]
be a perfect $n$th power. It will easily be seen that this theorem is convertible into a theorem of evection by interchanging in the result $x$ and $y$ with $y$ and $-x$.} who habitually discourses pearls and rubies, that I am indebted for the precious and pregnant observation on the form assumed by the first discriminantal evectant of a binary function with a pair of equal roots, out of which, combined with some antecedent reflections of my own, this new theory of multiplicity has taken its rise. The idea of the process of evection, and the discovery of its fundamental property of generating what, in my calculus of forms (\emph{Cambridge and Dublin Mathematical Journal}), I have called \emph{contravariants}, is due to my friend M. Hermite. The polar reciprocals of curves and other loci are contravariants and, as I have recently succeeded in showing, for curves at least, evectants, but of course not discriminantal evectants; and I am already able to give the actual explicit rule for the formation of the polar reciprocal of curves as high as the 5th degree, which with a little labour and consideration can be carried on to the 6th, and in fact to curves of any degree $n$ when once we are acquainted with any mode of determining all such independent invariants of a function of two variables as are of dimensions not exceeding $2(n-1)$ in respect of the coefficients.

By the special geometers (by whom I mean those who, unvisited by a higher inspiration, continue to regard and to cultivate geometry as the science of mere sensible space) this problem has only been accomplished, and that but recently, for curves whose degrees do not exceed the 4th. Mr Salmon has made the happy and brilliant (and by the calculus of forms instantaneously demonstrable) discovery, communicated to me in the course of a most instructive and suggestive correspondence, that \emph{a certain readily ascertainable}
\NFolio{S}{377}\emph{evectant of every discriminant of any function whatever is an exact power of its polar reciprocal}.\footnote{Namely, for a function of degree $n$, and variability (that is, having a number of variables) $p$, the $(n-1)^{p-1}$th evect of the discriminant is the $(n-1)$th power of the polar reciprocal.}

I believe that it may be shown, that, with the sole exception of odd-degreed functions of two variables, the \emph{polar reciprocal itself} (as distinguished from a power thereof) of every function is an evectant, not (of course) of the discriminant, but of some determinable inferior invariant.

P.S. The terms pluri-simultaneous and pluri-simultaneity, used or suggested by me in my last paper in the \emph{Magazine}, may be advantageously replaced by the more euphonious and regularly formed words consimultaneous, consimultaneity. Multiplicity and all its attributes and consequences are included as particular cases in the general conception and theory of consimultaneity, that is of consimultaneous equations, or, which is the same thing, of consimulevanescent functions.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{47}{1852}{A Demonstration of the Theorem that Every Homogeneous Quadratic Polynomial is Reducible by Real Orthogonal Substitutions to the Form of a Sum of Positive and Negative Squares}
\PaperTitle{\NFolio{S}{378}A Demonstration of the Theorem that Every Homogeneous Quadratic Polynomial is Reducible by Real Orthogonal Substitutions to the Form of a Sum of Positive and Negative Squares}\SourceLine{Philosophical Magazine, IV. (1852), pp.~138--142}

It is well known that the reduction of any quadratic polynomial
\[
(1,1)x^2+2(1,2)xy+(2,2)y^2+\cdots+(n,n)t^2
\]
to the form $a_1\zeta^2+a_2\eta^2+\cdots+a_n\theta^2$, where $\zeta,\eta\ldots\theta$ are linear functions of $x,y\ldots t$, such that $x^2+y^2+\cdots+t^2$ remains identical with $\zeta^2+\eta^2+\cdots+\theta^2$ (which identity is the characteristic test of orthogonal transformation), depends upon the solution of the equation
\[
\left|\begin{array}{cccc}
(1,1)+\lambda&(1,2)&\cdots&(1,n)\\
(2,1)&(2,2)+\lambda&\cdots&(2,n)\\
\cdots&\cdots&\cdots&\cdots\\
(n,1)&(n,2)&\cdots&(n,n)+\lambda
\end{array}\right|=0.
\]
The roots of this equation give $a_1,a_2\ldots a_n$; and if they are real, it is easily shown that the connexions between $x,y\ldots t;\ \zeta,\eta\ldots\theta$, are also real. M. Cauchy has somewhere given a proof of the theorem\footnote{Jacobi and M. Borchardt have also given demonstrations; that of the latter consists in showing that Sturm's functions for ascertaining the total number of real roots expressed by my formulæ (many years ago given in this \emph{Magazine}) are all, in the case of $f(\lambda)$, representable as the sums of squares, and are therefore essentially positive.}, that the roots of $\lambda$ in the above equation must necessarily always be real; but the annexed demonstration is, I believe, new; and being very simple, and reposing upon a theorem of interest in itself, and capable no doubt of many other applications, will, I think, be interesting to the mathematical readers of this \emph{Magazine}.

\NFolio{S}{379}Let
\[
f(\lambda)=
\left|\begin{array}{cccc}
(1,1)+\lambda&(1,2)&\cdots&(1,n)\\
(2,1)&(2,2)+\lambda&\cdots&(2,n)\\
(3,1)&(3,2)&(3,3)+\lambda\cdots&(3,n)\\
\cdots&\cdots&\cdots&\cdots\\
(n,1)&(n,2)&\cdots&(n,n)+\lambda
\end{array}\right|,
\]
it is easily proved that $f(\lambda)\times f(-\lambda)$
\[
=
\left|\begin{array}{cccc}
[1,1]-\lambda^2&[1,2]&\cdots&[1,n]\\
{}[2,1]&[2,2]-\lambda^2&\cdots&[2,n]\\
\cdots&\cdots&\cdots&\cdots\\
{}[n,1]&[n,2]&\cdots&[n,n]-\lambda^2
\end{array}\right|,
\]
where
\[
[\iota,\epsilon]=(\iota,1)\times(1,\epsilon)+(\iota,2)\times(2,\epsilon)+\cdots+(\iota,n)\times(n,\epsilon).
\]

If, now, for all values of $r$ and $s$, $(r,s)=(s,r)$, that is, if $f(0)$ becomes the complete determinant to a symmetrical matrix, then every term $[r,s]$ in the derived matrix becomes a sum of squares, and is essentially positive, and $(-1)^n f(\lambda)\times f(-\lambda)$ assumes the form
\[
(\lambda^2)^n-F(\lambda^2)^{n-1}+G(\lambda^2)^{n-2}+\cdots\pm L,
\]
where $F,G,\ldots L$ will evidently be all positive; for it may be shown that $F$ will be the sum of the squares of the separate terms, that is, of the last minor determinants of the given matrix, $G$ the sum of the squares of the last but one minors, and so on, $L$ being the square of the complete determinant. For instance, if
\[
f(\lambda)=
\left|\begin{array}{ccc}
a+\lambda&\gamma&\beta\\
\gamma&b+\lambda&\alpha\\
\beta&\alpha&c+\lambda
\end{array}\right|
\]
\[
-f(\lambda)\times f(-\lambda)=\lambda^6-F\lambda^4+G\lambda^2-H,
\]
where
\[
\begin{aligned}
F&=a^2+b^2+c^2+2\alpha^2+2\beta^2+2\gamma^2,\\
G&=(ab-\gamma^2)^2+(bc-\alpha^2)^2+(ac-\beta^2)^2\\
&\quad +2(a\alpha-\beta\gamma)^2+2(b\beta-\gamma\alpha)^2+2(c\gamma-\alpha\beta)^2,\\
H&=\left|\begin{array}{ccc}
a&\gamma&\beta\\
\gamma&b&\alpha\\
\beta&\alpha&c
\end{array}\right|^2.
\end{aligned}
\]
Hence it follows immediately that $f(\lambda)=0$ cannot have imaginary roots; for, if possible, let $\lambda=p+q\sqrt{(-1)}$, and write
\[
a+p=a',\qquad b+p=b',\qquad c+p=c',\qquad \lambda+p=\lambda',
\]
\NFolio{S}{380}$f(\lambda)$ becomes
\[
\left|\begin{array}{ccc}
a'+\lambda'&\gamma&\beta\\
\gamma&b'+\lambda'&\alpha\\
\beta&\alpha&c'+\lambda'
\end{array}\right|,
\]
or say $\phi(\lambda')$, and the equation $\phi(\lambda')\times\phi(-\lambda')=0$ will be of the form
\[
\lambda'^6-F'\lambda'^4+G'\lambda'^2-H'=0,
\]
where $F',G',H'$ are all essentially positive. Hence, by Descartes' rule, no value of $\lambda'^2$ can be negative, that is, $(\lambda-p)^2$ cannot be of the form $-q^2$; that is to say, it is impossible for any of the roots of $f(\lambda)=0$ to be imaginary, or, as was to be demonstrated, all the roots are real.

I may take this occasion to remark, that by whatever linear substitutions, orthogonal or otherwise, a given polynomial be reduced to the form $\Sigma A_1\zeta^2$, the number of positive and negative coefficients is invariable: this is easily proved. If now we proceed to reduce the form (expressed under the umbral notation) $(a_1x_1+a_2x_2+\cdots+a_nx_n)^2$ to the form
\[
A_1\zeta_1^2+A_2\zeta_2^2+\cdots+A_{n-1}\zeta_{n-1}^2+A_n\zeta_n^2,
\]
by first driving out the mixed terms in which $x_1$ enters, then those in which $x_2$ enters, and so forth until eventually only $x_n$ of the original variables is left, it may readily be shown that
\[
A_1=\binom{a_1}{a_1},\quad
A_2=\binom{a_1a_2}{a_1a_2}\div\binom{a_1}{a_1},\quad
A_3=\binom{a_1a_2a_3}{a_1a_2a_3}\div\binom{a_1a_2}{a_1a_2},\quad\ldots
\]
\[
\ldots\quad
A_n=\binom{a_1a_2\ldots a_n}{a_1a_2\ldots a_n}\div
\binom{a_1a_2\ldots a_{n-1}}{a_1a_2\ldots a_{n-1}}.
\]
It follows, therefore, that in whatever order we arrange the umbræ $a_1a_2\ldots a_n$, the number of variations and of continuations of sign in the series
\[
1,\quad \binom{a_1}{a_1},\quad
\binom{a_1a_2}{a_1a_2}\ldots
\binom{a_1a_2\ldots a_n}{a_1a_2\ldots a_n},
\]
will be invariable, and in fact will be the same as the number of positive and negative roots in the generating function in $\lambda$ above treated of, that is, since all the roots are real, will be the same as the number of variations and continuations in the series formed by the coefficients of the several powers of $\lambda$, that is
\[
1,\quad \Sigma\binom{a_1}{a_1},\quad
\Sigma\binom{a_1a_2}{a_1a_2}\ldots
\binom{a_1a_2\ldots a_n}{a_1a_2\ldots a_n}.
\]

The first part of this theorem admits of an easy direct demonstration; for by my theory of compound determinants, given in this \emph{Magazine}, we know that
\[
\begin{matrix}\left.\overline{a_1a_2\ldots a_{r-1}a_r}\right|&\left.\overline{a_1a_2\ldots a_{r-1}a_{r+1}}\right|\\ a_1a_2\ldots a_{r-1}a_r&a_1a_2\ldots a_{r-1}a_{r+1}\end{matrix}
=
\binom{a_1a_2\ldots a_{r-1}}{a_1a_2\ldots a_{r-1}}
\times
\binom{a_1a_2\ldots a_{r-1}a_ra_{r+1}}{a_1a_2\ldots a_{r-1}a_ra_{r+1}}.
\]
\NFolio{S}{381}The first member of this equation is equivalent to
\[
\binom{a_1a_2\ldots a_{r-1}a_r}{a_1a_2\ldots a_{r-1}a_r}
\times
\binom{a_1a_2\ldots a_{r-1}a_{r+1}}{a_1a_2\ldots a_{r-1}a_{r+1}}
-
\binom{a_1a_2\ldots a_{r-1}a_r}{a_1a_2\ldots a_{r-1}a_{r+1}}^2.
\]
Hence it follows, that if the two factors on the right-hand side of the equation have the same sign,
\[
\binom{a_1a_2\ldots a_{r-1}a_r}{a_1a_2\ldots a_{r-1}a_r}
\quad\hbox{and}\quad
\binom{a_1a_2\ldots a_{r-1}a_{r+1}}{a_1a_2\ldots a_{r-1}a_{r+1}}
\]
have also the same sign \emph{inter se}, and consequently the two triads
\[
\left[\begin{array}{c}a_1a_2\ldots a_{r-1}\\ a_1a_2\ldots a_{r-1}\end{array}\right],\quad
\left[\begin{array}{c}a_1a_2\ldots a_{r-1}a_r\\ a_1a_2\ldots a_{r-1}a_r\end{array}\right],\quad
\left[\begin{array}{c}a_1a_2\ldots a_{r-1}a_ra_{r+1}\\ a_1a_2\ldots a_{r-1}a_ra_{r+1}\end{array}\right],
\]
and
\[
\left[\begin{array}{c}a_1a_2\ldots a_{r-1}\\ a_1a_2\ldots a_{r-1}\end{array}\right],\quad
\left[\begin{array}{c}a_1a_2\ldots a_{r-1}a_{r+1}\\ a_1a_2\ldots a_{r-1}a_{r+1}\end{array}\right],\quad
\left[\begin{array}{c}a_1a_2\ldots a_{r-1}a_{r+1}a_r\\ a_1a_2\ldots a_{r-1}a_{r+1}a_r\end{array}\right],
\]
will in all cases present the same number of changes and continuations, which proves that the contiguous umbræ, $a_r,a_{r+1}$, may be interchanged without affecting the number of variations and continuations in the entire series; but, as is well known, any one order of elements is always convertible into any other order by means of successive interchanges of contiguous elements, which demonstrates that, in whatever order the elements $a_1,a_2\ldots a_n$ be arranged, the number of continuations and variations in
\[
1,\quad \binom{a_1}{a_1},\quad
\binom{a_1a_2}{a_1a_2}\ldots
\binom{a_1a_2\ldots a_n}{a_1a_2\ldots a_n},
\]
is invariable. But that the same thing is true (as we know it to be), for the relation between any one of these unsymmetrical series and the symmetrical series (resulting from the method of orthogonal transformation)
\[
1,\quad \Sigma\binom{a_1}{a_1},\quad
\Sigma\binom{a_1a_2}{a_1a_2},\quad\ldots\quad
\binom{a_1a_2\ldots a_n}{a_1a_2\ldots a_n},
\]
is by no means so easily demonstrable in the general case by a direct method, and the attention of algebraists is invited to supply such direct method of demonstration. My knowledge of the fact of this equivalence is, as I have stated, deduced from that remarkable but simple law to which I have adverted, which affirms the invariability of the number of the positive and negative signs between all linearly equivalent functions of the form $\Sigma\pm c_r x^r$ (subject, of course, to the condition that the equivalence is expressible by means of equations into which only real quantities enter); a law to which my view of the physical meaning of quantity of matter inclines me, upon the ground of analogy, to give the name of the Law of Inertia for Quadratic Forms, as expressing the fact of the existence of an invariable number inseparably attached to such forms.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{48}{1852}{On Staudt’s Theorems concerning the Contents of Polygons and Polyhedrons, with a Note on a New and Resembling Class of Theorems}
\PaperTitle{\NFolio{S}{382}On Staudt's Theorems concerning the Contents of Polygons and Polyhedrons, with a Note on a New and Resembling Class of Theorems}\SourceLine{Philosophical Magazine, IV. (1852), pp.~335--345}

The beautiful and important geometrical theorems of Staudt are, I believe, little, if at all, known to English mathematicians. They originally appeared in \emph{Crelle's Journal} for the year 1843, and have been recently reproduced in M. Terquem's \emph{Nouvelles Annales} for the August Number of the present year.

These theorems may be summed up, in a word, as intended to show the possibility and method of expressing the product of any two polygons or any two polyhedrons as entire functions of the squares of the distances of the angular points of the two figures from one another. The well-known expression for the square of the area of a triangle in terms of the sides (in which, when expanded, only even powers of the lengths of the sides appear), is but a particular case of Staudt's theorem for polygons, for it may be considered as the case of two equal and similar triangles whose angular points coincide. So in like manner, as observed by Staudt, a similar expression in terms of its sides may be found for the square of a pyramid. This expression had, however, been previously given (although, by a strangle negligence\Sic{122}, not named for what it was) by Mr Cayley in the \emph{Cambridge Mathematical Journal} for the year 1841,\footnote{Query, Is not this expression for the volume of a pyramid in terms of its sides to be found in some previous writer? It can hardly have escaped inquiry.} in his paper on the relations between the mutual distances to one another of four points in a plane and five points in space; the singularly ingenious (and as singularly undisclosed) principle of that paper consisting in obtaining an expression for the volume of a pyramid in terms of its sides, and equating this, or rather its square, to zero as the conditions of the four angular points lying in the same plane.

\NFolio{S}{383}The analogous condition for five points in space is virtually deduced by going out into rational space of four dimensions, and equating to zero the expression obtained for the volume of a plupyramid; meaning thereby the figure which stands in the same relation to space of four as a pyramid to space of three dimensions. Mr Cayley's method, if it had been pursued a step further, would have led him to a complete anticipation of the principal part of Staudt's discovery. The method here given is not substantially different from Mr Cayley's, but is made to rest upon a more general principle of transformation than that which he has employed. As to Staudt's own method, it is as clumsy and circuitous as his results are simple and beautiful. Geometry, trigonometry and statics, are laid under contribution to demonstrate relations which will be seen to flow as immediate and obvious consequences from the most elementary principles in the algorithm of determinants. Perhaps, however, M. Staudt's method is as good as could be found in the absence of the application of the method of determinants, the powers of which, even so recently as ten years ago, were not so well understood or so freely applied as at the present day.

The following new but simple theorem, of which I shall have occasion to make use, will be found to be a very useful addition to the ordinary method for the multiplication of determinants. ``If the determinants represented by two square matrices are to be multiplied together, \emph{any number of columns may be cut off} from the one matrix, and a corresponding number of columns from the other. Each of the lines in either one of the matrices so reduced in width as aforesaid being then multiplied by each line of the other, and the results of the multiplication arranged as a square matrix and bordered with the two respective sets of columns cut off arranged symmetrically (the one set parallel to the new columns, the other set parallel to the new lines), the complete determinant represented by the new matrix so bordered (abstraction made of the algebraical sign) will be the product of the two original determinants.''

Thus
\[
\binom{ab}{cd}\times\binom{\alpha\beta}{\gamma\delta}
\]
may be put under any one of the three following forms:---
\[
\left|\begin{array}{cc}
a\alpha+b\beta&a\gamma+b\delta\\
c\alpha+d\beta&c\gamma+d\delta
\end{array}\right|,
\]
or
\[
\left|\begin{array}{ccc}
a\alpha&a\gamma&b\\
c\alpha&c\gamma&d\\
\beta&\delta&0
\end{array}\right|
\quad\hbox{or}\quad
\left|\begin{array}{cccc}
2&2&a&b\\
2&2&c&d\\
\alpha&\beta&0&0\\
\gamma&\delta&0&0
\end{array}\right|.\footnote{Any quantities might be substituted instead of 2 in the places occupied by the figure in the above determinant, as such terms do not influence the result; this figure is probably, however, the proper quantity arising from the application of the rule, because (as all who have calculated with determinants are aware) the value of the determinant represented by a matrix of \emph{no places} is not zero but unity.}
\]

\NFolio{S}{384}And in general for two matrices of $n^2$ terms each, this rule of multiplication will give $(n+1)$ distinct forms representing their products.

Thus, as a further example,
\[
\left|\begin{array}{ccc}
a&b&c\\
a'&b'&c'\\
a''&b''&c''
\end{array}\right|
\times
\left|\begin{array}{ccc}
\alpha&\beta&\gamma\\
\alpha'&\beta'&\gamma'\\
\alpha''&\beta''&\gamma''
\end{array}\right|,
\]
besides the first and last forms, will be representable by the two intermediate forms
\[
-\left|\begin{array}{cccc}
a\alpha+b\beta&a\alpha'+b\beta'&a\alpha''+b\beta''&c\\
a'\alpha+b'\beta&a'\alpha'+b'\beta'&a'\alpha''+b'\beta''&c'\\
a''\alpha+b''\beta&a''\alpha'+b''\beta'&a''\alpha''+b''\beta''&c''\\
\gamma&\gamma'&\gamma''&0
\end{array}\right|
\]
and
\[
+\left|\begin{array}{ccccc}
a\alpha&a\alpha'&a\alpha''&b&c\\
a'\alpha&a'\alpha'&a'\alpha''&b'&c'\\
a''\alpha&a''\alpha'&a''\alpha''&b''&c''\\
\beta&\beta'&\beta''&0&0\\
\gamma&\gamma'&\gamma''&0&0
\end{array}\right|.
\]

To arrive, for instance, at the latter of these two forms, we have only to write the two given matrices under the respective forms
\[
\left|\begin{array}{ccccc}
a&b&c&0&0\\
a'&b'&c'&0&0\\
a''&b''&c''&0&0\\
0&0&0&1&0\\
0&0&0&0&1
\end{array}\right|,
\quad
\left|\begin{array}{ccccc}
\alpha&0&0&\beta&\gamma\\
\alpha'&0&0&\beta'&\gamma'\\
\alpha''&0&0&\beta''&\gamma''\\
0&1&0&0&0\\
0&0&1&0&0
\end{array}\right|
\]
and then apply the ordinary rule of multiplication. So, again, to arrive at the first of the above written two forms, we must write the two given matrices under the respective forms
\[
\left|\begin{array}{cccc}
a&b&c&0\\
a'&b'&c'&0\\
a''&b''&c''&0\\
0&0&0&1
\end{array}\right|
\quad\hbox{and}\quad
-\left|\begin{array}{cccc}
\alpha&\beta&0&\gamma\\
\alpha'&\beta'&0&\gamma'\\
\alpha''&\beta''&0&\gamma''\\
0&0&1&0
\end{array}\right|
\]
and proceed as before.

This rule is interesting as exhibiting, as above shown, a complete scale whereby we may descend from the ordinary mode of representing the product of two determinants to the form, also known, where the two original determinants
\NFolio{S}{385}are made to occupy opposite quadrants of a square whose places in one of the remaining quadrants are left vacant, and shows us that under one aspect at least this latter form may be regarded as a matrix \emph{bordered} by the two given matrices.

A second but obvious theorem requiring preliminary notice is the following, namely that the value of the determinant to the matrix
\[
\begin{array}{ccccc}
a_{1,1}&a_{1,2}&\ldots&a_{1,n}&1\\
a_{2,1}&a_{2,2}&\ldots&a_{2,n}&1\\
\cdots&\cdots&&\cdots&\cdots\\
a_{n,1}&a_{n,2}&\ldots&a_{n,n}&1\\
1&1&\ldots&1&0
\end{array}
\]
is the same as the value of the determinant to the matrix
\[
\begin{array}{ccccc}
A_{1,1}&A_{1,2}&\ldots&A_{1,n}&1\\
A_{2,1}&A_{2,2}&\ldots&A_{2,n}&1\\
\cdots&\cdots&&\cdots&\cdots\\
A_{n,1}&A_{n,2}&\ldots&A_{n,n}&1\\
1&1&\ldots&1&0
\end{array}
\]
where in general
\[
A_{r,s}=a_{r,s}+h_r+k_s,
\]
$h_1,h_2\ldots h_n$ and $k_1,k_2\ldots k_n$ being any two perfectly arbitrary series of quantities. This simple transformation is of course derived by adding to the respective columns in the first matrix the last column (consisting of units) multiplied respectively by $h_1,h_2\ldots h_n,0$; and to the respective lines, the last line (consisting of units) multiplied respectively by $k_1,k_2\ldots k_n,0$.

Suppose, now, that we have two tetrahedrons whose volumes are represented respectively by one-sixth of the respective determinants
\[
\left|
\begin{array}{cccc}
x_1&y_1&z_1&1\\
x_2&y_2&z_2&1\\
x_3&y_3&z_3&1\\
x_4&y_4&z_4&1
\end{array}\right|,
\quad
\left|\begin{array}{cccc}
\xi_1&\eta_1&\zeta_1&1\\
\xi_2&\eta_2&\zeta_2&1\\
\xi_3&\eta_3&\zeta_3&1\\
\xi_4&\eta_4&\zeta_4&1
\end{array}\right|,
\]
$x_r,y_r,z_r$ representing the orthogonal coordinates of the point $r$ in one tetrahedron, and $\xi_r,\eta_r,\zeta_r$ the same for the point $r$ in the other.

By the first theorem their product may be represented (striking off the last column only from each matrix) by the matrix
\[
\left|\begin{array}{ccccc}
\Sigma x_1\xi_1&\Sigma x_1\xi_2&\Sigma x_1\xi_3&\Sigma x_1\xi_4&1\\
\Sigma x_2\xi_1&\Sigma x_2\xi_2&\Sigma x_2\xi_3&\Sigma x_2\xi_4&1\\
\Sigma x_3\xi_1&\Sigma x_3\xi_2&\Sigma x_3\xi_3&\Sigma x_3\xi_4&1\\
\Sigma x_4\xi_1&\Sigma x_4\xi_2&\Sigma x_4\xi_3&\Sigma x_4\xi_4&1\\
1&1&1&1&0
\end{array}\right|,
\]
\NFolio{S}{386}where, in general, any such term as $\Sigma x_r\xi_s$ represents
\[
x_r\xi_s+y_r\eta_s+z_r\zeta_s.
\]

Again, by virtue of the second theorem, adding
\[
-\frac12\Sigma x_1^2,\quad -\frac12\Sigma x_2^2,\quad
-\frac12\Sigma x_3^2,\quad -\frac12\Sigma x_4^2
\]
to the respective lines, and
\[
-\frac12\Sigma \xi_1^2,\quad -\frac12\Sigma \xi_2^2,\quad
-\frac12\Sigma \xi_3^2,\quad -\frac12\Sigma \xi_4^2
\]
to the respective columns, the above matrix becomes (after a change of signs not affecting the result) the $-\frac18$th of
\[
\left|\begin{array}{ccccc}
\Sigma(x_1-\xi_1)^2&\Sigma(x_1-\xi_2)^2&\Sigma(x_1-\xi_3)^2&\Sigma(x_1-\xi_4)^2&1\\
\Sigma(x_2-\xi_1)^2&\Sigma(x_2-\xi_2)^2&\Sigma(x_2-\xi_3)^2&\Sigma(x_2-\xi_4)^2&1\\
\Sigma(x_3-\xi_1)^2&\Sigma(x_3-\xi_2)^2&\Sigma(x_3-\xi_3)^2&\Sigma(x_3-\xi_4)^2&1\\
\Sigma(x_4-\xi_1)^2&\Sigma(x_4-\xi_2)^2&\Sigma(x_4-\xi_3)^2&\Sigma(x_4-\xi_4)^2&1\\
1&1&1&1&0
\end{array}\right|,
\]
or calling the angular points of the one tetrahedron $a,b,c,d$, and of the other $p,q,r,s$, $8\times36$, that is 288 times, their product is representable by $-1\times$ the determinant
\[
\left|\begin{array}{ccccc}
(ap)^2&(aq)^2&(ar)^2&(as)^2&1\\
(bp)^2&(bq)^2&(br)^2&(bs)^2&1\\
(cp)^2&(cq)^2&(cr)^2&(cs)^2&1\\
(dp)^2&(dq)^2&(dr)^2&(ds)^2&1\\
1&1&1&1&0
\end{array}\right|,
\]
and of course if $p,q,r,s$ coincide respectively with $a,b,c,d$, 576 times the square of the tetrahedron $abcd$ will be represented under Mr Cayley's form,
\[
\left|\begin{array}{ccccc}
0&(ab)^2&(ac)^2&(ad)^2&1\\
(ba)^2&0&(bc)^2&(bd)^2&1\\
(ca)^2&(cb)^2&0&(cd)^2&1\\
(da)^2&(db)^2&(dc)^2&0&1\\
1&1&1&1&0
\end{array}\right|,\footnote{The corresponding quantity to the above determinant for the case of the triangle (hereafter given) is identical with the Norm to the sum of the sides. I have succeeded in finding the Factor (of ten dimensions in respect of the edges), which, multiplied by the above Determinant itself, expresses the Norm to the sum of the Faces, that is, the superficial area of the Tetrahedron.}
\]
four out of the sixteen distances vanishing, and the remaining twelve reducing to six pairs of equal distances. The demonstration of Staudt's
\NFolio{S}{387}theorem for triangles is obtained in precisely the same way by throwing the product of the two determinants
\[
\left|
\begin{array}{ccc}
x_1&y_1&1\\
x_2&y_2&1\\
x_3&y_3&1
\end{array}\right|
\quad\hbox{and}\quad
\left|\begin{array}{ccc}
\xi_1&\eta_1&1\\
\xi_2&\eta_2&1\\
\xi_3&\eta_3&1
\end{array}\right|
\]
under the form of $-\frac14$th of
\[
\left|\begin{array}{cccc}
\Sigma(x_1-\xi_1)^2&\Sigma(x_1-\xi_2)^2&\Sigma(x_1-\xi_3)^2&1\\
\Sigma(x_2-\xi_1)^2&\Sigma(x_2-\xi_2)^2&\Sigma(x_2-\xi_3)^2&1\\
\Sigma(x_3-\xi_1)^2&\Sigma(x_3-\xi_2)^2&\Sigma(x_3-\xi_3)^2&1\\
1&1&1&0
\end{array}\right|.
\]

When the two triangles coincide, calling their angular points $a,b,c$ the above written determinant becomes
\[
\left|\begin{array}{cccc}
0&(ab)^2&(ac)^2&1\\
(ba)^2&0&(bc)^2&1\\
(ca)^2&(cb)^2&0&1\\
1&1&1&
\end{array}\right|,
\]
or
\[
(ab)^4+(ac)^4+(bc)^4-2(ab)^2\cdot(ac)^2-2(ab)^2\cdot(bc)^2-2(ac)^2\cdot(bc)^2,
\]
the negative of which is the well-known form expressing the square of four times the area of the triangle $abc$.

There is another and more general theorem of Staudt for two triangles not in the same plane, which may be obtained with equal facility. In fact, if we start from the determinant
\[
\left|\begin{array}{cccc}
(a\alpha)^2&(a\beta)^2&(a\gamma)^2&1\\
(b\alpha)^2&(b\beta)^2&(b\gamma)^2&1\\
(c\alpha)^2&(c\beta)^2&(c\gamma)^2&1\\
1&1&1&
\end{array}\right|,
\]
and add to each column respectively the last column multiplied by $e\xi_1^2,e\xi_2^2,e\xi_3^2$ respectively, we arrive at the form
\[
\left|\begin{array}{cccc}
(a\alpha)^2+e\xi_1^2&(a\beta)^2+e\xi_2^2&(a\gamma)^2+e\xi_3^2&1\\
(b\alpha)^2+e\xi_1^2&(b\beta)^2+e\xi_2^2&(b\gamma)^2+e\xi_3^2&1\\
(c\alpha)^2+e\xi_1^2&(c\beta)^2+e\xi_2^2&(c\gamma)^2+e\xi_3^2&1\\
1&1&1&
\end{array}\right|,
\]
and considering $\xi_1,\eta_1;\ \xi_2,\eta_2;\ \xi_3,\eta_3$ as the coordinates of $\alpha,\beta,\gamma$, the
\NFolio{S}{388}projections upon the plane of $abc$ of a triangle $ABC$, whose plane intersects the former plane in the axis of $y$, and makes with that plane an angle whose tangent is $e$, it is easily seen that this determinant is term for term identical with the determinant
\[
\left|\begin{array}{cccc}
(aA)^2&(aB)^2&(aC)^2&1\\
(bA)^2&(bB)^2&(bC)^2&1\\
(cA)^2&(cB)^2&(cC)^2&1\\
1&1&1&0
\end{array}\right|,
\]
which therefore expresses $-16$ times the product of the triangles $abc$ and $\alpha\beta\gamma$, that is $abc\times ABC\times$ cosine of the angle between the two. A similar method, if we ascend from sensible to rational geometry, may be given for expressing in terms of the distances the product of \emph{any} two pyramids (in a hyperspace) by the cosine of the angle included between the two infinite spaces\footnote{In rational or universal geometry, that which is commonly termed infinite space (as if it were something absolute and unique, and to which, by the conditions of our being, the representative power of the understanding is limited), is regarded as a single homaloid related to a plane, precisely in the same way as a plane is to a right line. Universal geometry brings home to the mind with an irresistible force of conviction the truth of the Kantian doctrine of locality.} in which they respectively lie. To pass from the cases which have been considered of two triangles to two polygons, or of two tetrahedrons to two polyhedrons, generally presents no difficulty; and for Professor Staudt's method of doing so, which is simple and ingenious, and does not admit of material improvement, the reader is referred to the memoir in Crelle's \emph{Journal} or Terquem's \emph{Annales} already adverted to. It is, however, to be remarked (and this does not appear to be sufficiently noticed in the memoirs referred to), that whilst the expression for the product of any two polygons in terms of the distances given by Staudt's theorem is unique, that for the product of two polyhedrons given by the same is not so, but will admit of as many varieties of representation as there are units in the product of the numbers respectively expressing the number of ways in which each polygonal face of each polyhedron admits of being mapped out into triangles. I cannot help conjecturing (and it is to be wished that Professor Staudt or some other geometrician would consider this point) that in every case there exists, linearly derivable from Staudt's optional formulæ (but not coincident with any one of them), some unique and best, because most symmetrical, formula for expressing the product of two polyhedrons in terms of the distances of the angular points of the one from those of the other. In conclusion I may observe, that there is a theorem for distances measured on a given straight line, which, although not mentioned by Staudt, belongs to precisely the same class as his theorems for areas in a plane and volumes in space; namely a theorem which expresses twice the rectangle of any two such distances under the form of an aggregate of four squares, two taken positively and two
\NFolio{S}{389}negatively; that is to say, if $A,B,C,D$ be any four points on a right line
\[
2AB\times CD=AD^2+BC^2-AC^2-BD^2.
\]
I know not whether this theorem be new, but it is one which evidently must be of considerable utility to the practical geometer.

\Sub{{\normalfont\itshape Note on the above.}}

The fundamental theorem in determinants, published by me in the \emph{Philosophical Magazine} in the course of last year, leads immediately to a class of theorems strongly resembling, and doubtless intimately connected with, those of Staudt.

Thus for triangles we have by this fundamental theorem
\[
\begin{aligned}
\left|\begin{array}{ccc}x_1&x_2&x_3\\ y_1&y_2&y_3\\1&1&1\end{array}\right|
\times
\left|\begin{array}{ccc}\xi_1&\xi_2&\xi_3\\ \eta_1&\eta_2&\eta_3\\1&1&1\end{array}\right|
&=
\left|\begin{array}{ccc}x_1&\xi_1&\xi_2\\ y_1&\eta_1&\eta_2\\1&1&1\end{array}\right|
\times
\left|\begin{array}{ccc}\xi_3&x_2&x_3\\ \eta_3&y_2&y_3\\1&1&1\end{array}\right|\\
&\quad+
\left|\begin{array}{ccc}x_1&\xi_2&\xi_3\\ y_1&\eta_2&\eta_3\\1&1&1\end{array}\right|
\times
\left|\begin{array}{ccc}\xi_1&x_2&x_3\\ \eta_1&y_2&y_3\\1&1&1\end{array}\right|\\
&\quad+
\left|\begin{array}{ccc}x_1&\xi_3&\xi_1\\ y_1&\eta_3&\eta_1\\1&1&1\end{array}\right|
\times
\left|\begin{array}{ccc}\xi_2&x_2&x_3\\ \eta_2&y_2&y_3\\1&1&1\end{array}\right|
\end{aligned}
\]
and consequently, if $ABC,DEF$ be any two triangles,
\[
ABC\times DEF=ADE\times FBC+AEF\times DBC+AFD\times BCE.
\]

This may be considered a theorem relating to two ternary systems of points in a plane. The analogous and similarly obtainable theorem for two binary systems of points in the same right line is
\[
AB\times CD=AC\times DB-AD\times CB.
\]
As in applying this last theorem to obtain correct numerical results we must give the same algebraical sign to any two lengths denoted by the two \emph{arrangements} $XY,ZT$, according as the direction from $X$ to $Y$ is the same as that from $Z$ to $T$, or contrary to it, so in the theorem for the products of triangles, the areas denoted by any two ternary arrangements $XYZ,TUV$ must be taken with the like or the contrary sign, according as the direction of the rotation $XYZ$ is consentient with or contrary to that of $TUV$; so that three of the six possible arrangements of $XYZ$ may be used indifferently for one another, but the other three would imply a change of sign. If we
\NFolio{S}{390}analyse what we mean by fixing the direction of the rotation of $XYZ$, and reduce this form of speech to its simplest terms, we easily see that it amounts to ascertaining on which side of $B,C$ lies, that is whether to its right or left, to a spectator stationed at $A$ on a given side of the plane $ABC$.

Let us now pass to the corresponding theorems for two tetrahedrons put respectively under the forms
\[
\left|\begin{array}{cccc}
x_1&x_2&x_3&x_4\\
y_1&y_2&y_3&y_4\\
z_1&z_2&z_3&z_4\\
1&1&1&1
\end{array}\right|,
\quad
\left|\begin{array}{cccc}
\xi_1&\xi_2&\xi_3&\xi_4\\
\eta_1&\eta_2&\eta_3&\eta_4\\
\zeta_1&\zeta_2&\zeta_3&\zeta_4\\
1&1&1&1
\end{array}\right|.
\]

We may represent this product in either of two ways by the application of our fundamental theorem, namely as
\[
\left|\begin{array}{cccc}
x_1&\xi_1&\xi_2&\xi_3\\
y_1&\eta_1&\eta_2&\eta_3\\
z_1&\zeta_1&\zeta_2&\zeta_3\\
1&1&1&1
\end{array}\right|
\times
\left|\begin{array}{cccc}
\xi_4&x_2&x_3&x_4\\
\eta_4&y_2&y_3&y_4\\
\zeta_4&z_2&z_3&z_4\\
1&1&1&1
\end{array}\right|
+\&c.
\]
or as
\[
\left|\begin{array}{cccc}
x_1&x_2&\xi_1&\xi_2\\
y_1&y_2&\eta_1&\eta_2\\
z_1&z_2&\zeta_1&\zeta_2\\
1&1&1&1
\end{array}\right|
\times
\left|\begin{array}{cccc}
\xi_3&\xi_4&x_3&x_4\\
\eta_3&\eta_4&y_3&y_4\\
\zeta_3&\zeta_4&z_3&z_4\\
1&1&1&1
\end{array}\right|
+\&c.
\]
there being four products to be added together in the first expression and six in the latter; and the rule, if we wish that all the products may be additive, being that on removing the sign of multiplication the determinant to the square matrix formed by the Greek letters \emph{in situ} shall always preserve the same sign. Hence we derive two geometrical formulæ concerning the products of polyhedrons, namely
\[
\begin{aligned}
(1)\quad ABCD\times EFGH&=ABCE\times FGHD-ABCF\times GHED\\
&\quad+ABCG\times HEFD-ABCH\times FGED.\\
(2)\quad ABCD\times EFGH&=ABEF\times GHCD+ABGH\times EFCD\\
&\quad+ABEG\times HFCD+ABHF\times EGCD\\
&\quad+ABEH\times FGCD+ABFG\times EHCD.
\end{aligned}
\]

These formulæ give rise to an exceedingly interesting observation. In order that they shall be numerically true, we must have a rule for fixing the sign to be given to the solid content represented by any reading off of the four points of a tetrahedron, that is we must have a rule for determining
\NFolio{S}{391}the sign of solid contents of figures situated anywhere in space analogous to that which, as applied to linear distances reckoned on a given right line, is the true foundation of the language of trigonometry, and the condition precedent for the possibility of any system of analytical geometry such as exists, and which, not altogether without surprise, I have observed in the pages of this \emph{Magazine} one of the learned contributors has thought it necessary to vindicate the propriety of importing into his theory of quaternions.

Various rules may be given for fixing the sign of a tetrahedron denoted by a given order of four letters. One is the following: the content of $ABCD$ is to be taken positive or negative, according as to a spectator at $A$ the rotation of $BCD$ is positive or negative. Another, again, is to consider $AB$ and $CD$ as representing, say two electrical currents, and to suppose a spectator so placed that the current $AB$ shall pass through the longitudinal axis of his body from the head towards the feet, and looking towards the other current $CD$; the sign of the solid content of the tetrahedron (and, indeed, also the effect, in a general sense, of the action of the two currents upon one another) will depend upon the circumstance of this latter current appearing to flow from the right to the left, or contrariwise in respect of the spectator. Last and simplest mode of all, the sign of the solid content of $ABCD$ will depend upon the \emph{nature} (in respect to its being a right-handed or left-handed-screw) of any regular screw-line (whether the common helix or one in which the increase or decrease of the inclination is always in the same direction) terminating at $B$ and $C$, and so taken that $BA$ shall be the direction of the tangent produced at $B$, and $CD$ the direction of the tangent produced at $C$. Inasmuch as of the twenty-four permutations of a quaternary arrangement a defined twelve have one sign, and the other twelve the contrary sign, these various definitions of the direction, or, as it may be termed, polarity, of a tetrahedron corresponding to a given reading, whether as taken each in itself or compared one with another, give rise to, or rather imply a considerable number of interesting theorems included in our intuitions of space, and probably belonging to the, in my belief, inexhaustible class of primary and indemonstrable truths of the understanding.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{49}{1852}{On a Simple Geometrical Problem illustrating a Conjectured Principle in the Theory of Geometrical Method}
\PaperTitle{\NFolio{S}{392}On a Simple Geometrical Problem illustrating a Conjectured Principle in the Theory of Geometrical Method}\SourceLine{Philosophical Magazine, IV. (1852), pp.~366--369}

The following theorem deserves attention as illustrating a principle of geometrical method which will be presently adverted to. It is curious, also, from the fact of its solution being by no means so obvious and self-evident as one would expect from the extreme simplicity of its enunciation. It appeared, and for the first time, it is believed, at the University of Cambridge about a twelvemonth back, where it excited considerable attention among some of the mathematicians of the place. The proposition, as originally presented, was merely to prove that if $ABC$ be a triangle, and if $AD$ and $BE$ drawn bisecting the angles at $A$ and $B$ and meeting the opposite sides in $D$ and $E$ be equal, then the triangle must be isosceles. It is particularly

\FigLine{\Fig{392}{}}

\noindent 
noticeable that all the geometrical demonstrations yet given of this theorem are indirect. Thus the first and simplest (communicated to me by a promising young geometrician, Mr B. L. Smith of Jesus College, Cambridge), was the following:---Assume one of the angles at $DAB$ to be greater than the corresponding angle $EBA$; it can easily be shown that, upon this supposition, $D$ will be higher up from $AB$ than $E$; so that if $DF$ and $EG$ be drawn parallel to $AB$, $DF$ will be above $EG$; it is then easily shown that $DF=AF$, $EG=BG$, and consequently $DF$ and $AF$ are each respectively less than $EG$
\NFolio{S}{393}and $BG$; and also $DFA$, which is the supplement of twice $DAB$, will be less than $EGB$, which is the supplement of twice $FBA$\Sic{123}; from which it is readily inferred, by an easy corollary to a proposition of Euclid, that $DA$ will be less than $FB$, whereas it should be equal to it; so that neither of the half angles at the base can be greater than the other, and the triangle is proved to be isosceles. Another and independent demonstration by the writer of this article is less simple, but has the advantage of lending itself at once to a considerable generalization of the theorem as proposed. Assuming, as above, that $DAB$ is greater than $EBA$, it is easily seen that $DE$ produced will cut $BA$ at $K$ on the side of it: also if $AD$ and $BE$ intersect in $H$, it is readily demonstrable, by a suitably constructed apparatus of similar triangles, that
\[
AH:BH::CE:CD.
\]

But as $HBA$ is less than $HAB$, $AH$ is less than $BH$, and therefore $CE$ is less than $CD$, and therefore $CED$ is greater than $CDE$; that is to say, $CAB$ less $K$ is greater than $CBA$ plus $K$, and therefore $DAB$ less $K$ is greater than $EBA$, that is $ADE$ is greater than $ABE$, and therefore the perpendicular from $A$ upon $DE$ is greater than that from $E$ on $AB$, which is easily proved to be absurd. Hence, as before, the triangle is proved to be isosceles. This proof, it is obvious, remains good for \emph{all cases} in which $EB$ and $DA$, drawn on either side of the base, divide the angles at the base proportionally, provided that these lines remain equal, and make positive or negative angles with the base not \emph{less} than one-half of the respective corresponding angles which the sides of the triangle are supposed to make with it. The analytical solution of the question, as might be expected, extends the result still further. To obtain this, let
\[
BAC=n\cdot BAD,\qquad ABC=n\cdot ABE,
\]
$n$ for the present being any numerical quantity, positive or negative; calling $BAC=2n\alpha,\ ABC=2n\beta$, we readily obtain, by comparison of the equal dividing lines with the base of the triangle,
\[
\frac{\sin(2n\alpha+2\beta)}{\sin 2n\alpha}
=
\frac{\sin(2n\beta+2\alpha)}{\sin 2n\beta},
\]
or
\[
\frac{\sin(2n\alpha+2\beta)}{\sin(2n\beta+2\alpha)}
=
\frac{\sin2n\alpha}{\sin2n\beta};
\]
and by an obvious reduction,
\[
\frac{\tan(n-1)(\alpha-\beta)}{\tan n(\alpha-\beta)}
=
\frac{\tan(n+1)(\alpha+\beta)}{\tan n(\alpha+\beta)}.
\]
When this equation is put under an integer form, it is of course satisfied by making $\alpha=\beta$; on any other supposition than $\alpha=\beta$ it evidently cannot be satisfied by admissible values of the angles for any value of $n$ between
\NFolio{S}{394}$+1$ and $+\infty$; for on that supposition, since $(\alpha-\beta)$ and $(\alpha+\beta)$ are each less than $\frac{180}{2n}$, the first side of the equation will be necessarily a proper fraction and positive; but the second side, either a positive improper fraction if $(n+1)(\alpha+\beta)$ be less, and a negative proper or a negative improper fraction if $(n+1)(\alpha+\beta)$ be greater than a right angle.

If $n$ be negative, let it equal $-\nu$, then
\[
\frac{\tan(\nu+1)(\alpha-\beta)}{\tan\nu(\alpha-\beta)}
=
\frac{\tan(\nu-1)(\alpha+\beta)}{\tan\nu(\alpha+\beta)};
\]
and for the same reason as before, if $\nu$ lies between $\infty$ and $1$, this equation cannot be satisfied. Hence the theorem is proved to be true for all values of $n$, except between $+1$ and $-1$. For these values it ceases to be true; in fact, for such values for any given values of $(\alpha-\beta)$ there will be always, as it may be easily proved, one or more values of $(\alpha+\beta)$; thus if $n=\frac12$, the equation becomes
\[
\frac{\tan 3\left(\frac{\alpha+\beta}{2}\right)}{\tan\frac{\alpha+\beta}{2}}=-1;
\]
and if $n=-\frac12$,
\[
\frac{\tan 3\left(\frac{\alpha-\beta}{2}\right)}{\tan\frac{\alpha-\beta}{2}}=-1,
\]
showing that $\alpha+\beta=90$ and $\alpha-\beta=\pm90$ in these respective cases will afford a solution over and above the solution $\alpha=\beta$, which is easily verified geometrically.\footnote{In the first of these cases, if the base of the triangle is supposed given, the locus of the vertex is a right line and a circle; in the second case, a right line and an equilateral hyperbola.} It would be an interesting inquiry (for those who have leisure for such investigations) to determine for any given value of $n$ between $+1$ and $-1$ the superior and inferior limits to the number of admissible values of $\alpha+\beta$ corresponding to any given value of $\alpha-\beta$.\footnote{When $\pm n$ lies between $\frac1{2\iota-1}$ and $\frac1{2\iota+1}$ ($\iota$ being any positive integer), it is easily seen that the superior limit must be at least as great as $\iota$.}

My reader will now be prepared to see why it is that all the geometrical demonstrations given of this theorem, even in the simplest case of all, namely when $n=2$, are indirect, I believe I may venture to say \emph{necessarily} indirect. It is because the truth of the theorem depends on the necessary non-existence of real roots (between prescribed limits) of the analytical equation expressing the conditions of the question; and I believe that it may be safely taken as an axiom in geometrical method, that whenever this is the case no other
\NFolio{S}{395}form of proof than that of the \emph{reductio ad absurdum} is possible in the nature of things. If this principle is erroneous, it must admit of an easy refutation in particular instances.

As an example, I throw out (not a challenge, but) an invitation to discover a direct proof, if such exist, of the following geometrical theorem, as simple a one as it is perhaps possible to imagine:---``To prove that if from the middle of a circular arc two chords be drawn, and the remoter segments of these chords cut off by the line joining the end of the arc be equal, the nearer segments will also be equal.'' The analytical proof depends upon the fact of the equation $x^2+ax=b^2$ (where $a$ is the given length of each segment, and $b$ the length of the chord of half the given arc) having only one admissible root; and if the principle assumed or presumed to be true be valid, no other form of pure geometrical demonstration than the \emph{reductio ad absurdum} should be applicable in this case. For the converse case, where the nearer segments are given equal, the reducing equation is $a(a+x)=b^2$, indicating nothing to the contrary of the possibility of there being a direct solution, which accordingly is easily shown to exist. The indirect form of demonstration, it may be mentioned, is sometimes liable to be introduced in a manner to escape notice. As, for instance, if it should be taken for granted in the course of an argument, that one triangle upon the same base and the same side of it as another triangle, and having the same vertical angle, must have its vertex lying on the same arc; this would seem to be \emph{immediately} true by virtue of the well-known theorem, that angles in the same circular segment are equal, but in reality can only be \emph{inferred} from it indirectly by showing the impossibility of its lying outside or inside the arc in question. To go one step further, I believe it to be the case, that granted to be true all those fundamental propositions in geometry which are presupposed in the principles upon which the language of analytical geometry is constructed, then that the \emph{reductio ad absurdum} not only is of necessity to be employed, but moreover in propositions of an affirmative character never need be employed, except when as above explained the analytical demonstration is founded on the impossibility or inadmissibility of certain roots due to the degree of the equation implied in the conditions of the question. If this surmise turn out to be correct, we are furnished with \emph{a universal criterion for determining when the use of the indirect method of geometrical proof should be considered valid and admissible and when not}.\footnote{If report may be believed, intellects capable of extending the bounds of the planetary system and lighting up new regions of the universe with the torch of analysis, have been baffled by the difficulties of the elementary problem stated at the outset of this paper, in consequence, it is to be presumed, of seeking a form of geometrical demonstration of which the question from its nature does not admit. If this be so, no better evidence could be desired to evince the importance of such a criterion as that suggested in the text.}

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{50}{1853}{On the Expressions for the Quotients which Appear in the Application of Sturm’s Method to the Discovery of the Real Roots of an Equation}
\PaperTitle{\NFolio{S}{396}On the Expressions for the Quotients which Appear in the Application of Sturm's Method to the Discovery of the Real Roots of an Equation}\SourceLine{Hull British Association Report (1853), Part II., pp.~1--3}

Many years ago I published expressions for the residues which appear in the application of the process of common measure to $fx$ and $f'x$, and which constitute Sturm's auxiliary functions. These expressions are complete functions of the factors of $fx$ and of differences of the roots of $fx$, and are therefore in effect functions of the factors exclusively, since the difference between any two roots may be expressed as the difference between two corresponding factors. Having found that in the practical applications of Sturm's theorem the quotients may be employed with advantage to replace the use of the residues, I have been led to consider their constitution; and having succeeded in expressing these quotients (which are of course linear functions of $x$) under a similar form to that of the residues, that is, as complete functions of the factors and differences of the roots of $fx$, I have pleasure in submitting the result to the notice of the Mathematical Section of the British Association.

Let $h_1,h_2,h_3\ldots h_n$ be the $n$ roots of $fx$.

Let $\zeta(a,b,c\ldots l)$ in general denote the squared product of the differences of $a,b,c\ldots l$.

Let $Z_i$ denote in general $\Sigma\zeta(h_{\theta_1}h_{\theta_2}\ldots h_{\theta_i})$, where $\theta_1,\theta_2\ldots\theta_i$ indicate any combination of $i$ out of the $n$ quantities $a,b,c,\ldots l$, with the convention that $Z_0=1,\ Z_1=n$; and let $(i)$ denote $\frac12\{1+(-1)^i\}$, being zero when $i$ is odd, and unity when $i$ is even; then I find that the $i$th quotient $Q_i$ may be written under the form
\[
Q_i={}_iP_1^2(x-h_1)+{}_iP_2^2(x-h_2)+\cdots+{}_iP_n^2(x-h_n),
\]
where in general
\[
\begin{aligned}
{}_iP_e&=
\frac{Z_{i-1}}{Z_i}\,
\frac{Z^2_{i-3}}{Z^2_{i-2}}\,
\frac{Z^2_{i-5}}{Z^2_{i-4}}\cdots
\frac{Z^2_{(i)}}{Z^2_{(i)+1}}\\
&\quad{}\times
\Sigma\{\zeta(h_{\theta_1}h_{\theta_2}\ldots h_{\theta_{i-1}})\times
(h_e-h_{\theta_1})(h_e-h_{\theta_2})\ldots(h_e-h_{\theta_{i-1}})\}.
\end{aligned}
\]

\NFolio{S}{397}If we suppose $\frac{f'x}{fx}$, by means of the common measure process, to be expanded under the form of an improper continued fraction, the successive quotients will be the values of $Q_1,Q_2\ldots Q_n$ above found, that is
\[
\frac{f'x}{fx}=\cfrac{1}{Q_1-\cfrac{1}{Q_2-\cfrac{1}{Q_3-\cdots\cfrac{1}{Q_n}}}};
\]
the successive convergents of this fraction will be
\[
\frac1{Q_1},\quad
\frac{Q_2}{Q_1Q_2-1},\quad
\frac{Q_2Q_3-1}{Q_1Q_2Q_3-Q_1-Q_3},\quad\ldots,\quad
\frac{f'x}{fx}.
\]

The numerators and denominators of these convergents will consequently also be functions of the factors exclusively. They are the quantities the sum of the products of which multiplied respectively by $fx$ and $f'x$ produce (to constant factors \emph{près}) the residues. The denominators are expressible very simply in terms of the factors and the differences of the roots; and their values under such forms were published by me about the same time as the values of the residues in the \emph{Philosophical Magazine}; the expression for the numerators is much more complicated, but is given in my paper, ``The Syzygetic Relations,'' \&c., in the \emph{Philosophical Transactions}.

By comparing the expression for any quotient with the expressions for the two residues from which it may be derived, we obtain the following remarkable identity: $Z_{i-1}\times Z_i$, that is
\[
\Sigma\zeta(h_1h_2\ldots h_{i-1})\times
\Sigma\zeta(h_1h_2\ldots h_i)
={}_iP_1^2+{}_iP_2^2+{}_iP_3^2+\cdots+{}_iP_n^2.
\]
When the roots are all real, we have thus the product of one sum of squares by the product of another sum of squares (the number in each sum depending upon the arbitrary quantity $i$), brought under the form of a sum of a constant number $n$ of squares, which in itself is an interesting theorem.

The expression above given for $Q_i$ leads to a remarkable relation between the quotients and convergents to $\frac{f'x}{fx}$.

Let it be supposed, as before, that
\[
\frac{f'x}{fx}
=\cfrac{1}{Q_1x-\cfrac{1}{Q_2x-\cfrac{1}{Q_3x-\cdots\cfrac{1}{Q_nx}}}},
\]
and let the successive convergents to this continued fraction be
\[
\frac{N_1(x)}{D_1(x)},\quad
\frac{N_2(x)}{D_2(x)},\quad
\frac{N_3(x)}{D_3(x)},\quad\ldots\quad
\frac{N_n(x)}{D_n(x)},
\]
where the numerators and denominators are not supposed to undergo any reductions, but are retained in their crude forms as deduced from the law
\[
N_i=Q_iN_{i-1}-N_{i-2},\qquad
D_i=Q_iD_{i-1}-D_{i-2}.
\]

\NFolio{S}{398}$N_1(x)$ being 1, and $D_1(x)$ being $Q_1(x)$; then it may be deduced from the published results above adverted to that
\[
D_i(x)=
\frac{Z^2_{i-1}Z^2_{i-3}\cdots Z^2_{(i)}}{Z_i^2Z^2_{i-2}\cdots Z^2_{(i)+1}}
\{\zeta(h_{\theta_1}h_{\theta_2}\ldots h_{\theta_i})(x-h_{\theta_1})(x-h_{\theta_2})\ldots(x-h_{\theta_i})\}.
\]

Hence
\[
\begin{aligned}
&\Sigma\{\zeta(h_{\theta_1}h_{\theta_2}\ldots h_{\theta_{i-1}})
\times(h_e-h_{\theta_1})(h_e-h_{\theta_2})\ldots(h_e-h_{\theta_{i-1}})\}\\
&\qquad =
\frac{Z^2_{i-1}Z^2_{i-3}\cdots Z^2_{(i-1)+1}}{Z^2_{i-2}Z^2_{i-4}\cdots Z^2_{(i-1)}}
D_{i-1}(h_e);
\end{aligned}
\]
and we have therefore
\[
{}_iP_e=
\frac{Z^3_{i-1}}{Z_i}\,
\frac{Z^4_{i-3}}{Z^4_{i-4}}\,
\frac{Z^4_{i-5}}{Z^4_{i-6}}\cdots
\frac{Z^4_{(i)}}{Z^4_{(i)+1}}
D_{i-1}(h_e),
\]
and consequently
\[
Q_i=
\frac{Z^6_{i-1}}{Z_i^2}\,
\frac{Z^8_{i-3}}{Z^8_{i-4}}\cdots
\frac{Z^8_{(i)}}{Z^8_{(i)+1}}
\Sigma\{(D_{i-1}(h_e))^2(x-h_e)\},
\]
which is the general equation connecting the form of each quotient with that of the denominator to the immediately preceding unreduced convergent in the expansion of $\frac{f'x}{fx}$ under the form of an improper continued fraction.

If instead of the denominator of the unreduced convergents, the denominators of the convergents reduced to their simplest forms be employed, the powers of $Z$ in the constant factor will undergo a diminution. The essential part of this theorem admits of being stated in general terms as follows:---

``If the quotient of an algebraical function of $x$ by its first differential coefficient be expressed under the form of a continued fraction whose successive partial quotients are linear functions of $x$, any one of these quotients may be found (to a constant factor \emph{près}) by taking the sum of the products formed by multiplying each factor $(x-h)$ of the given function by the square of what the denominator of the immediately antecedent convergent fraction becomes after substituting in it for $x$ the root corresponding to such factor.''

P.S. Since the above was read before the British Association, the theory has been extended by the author to comprise the general case of the expansion of any two algebraical functions under the form of a continued fraction, and has been incorporated into the paper in the \emph{Philosophical Transactions} above referred to.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{51}{1853}{On a Theorem concerning the Combination of Determinants}
\PaperTitle{\NFolio{S}{399}On a Theorem concerning the Combination of Determinants}\SourceLine{Cambridge and Dublin Mathematical Journal, VIII. (1853), pp.~60--62}

Let ${}^1A$ represent the line of terms ${}^1a_1,{}^1a_2,\ldots{}^1a_m$,
\[
{}^1B\quad\hbox{''}\quad\hbox{''}\quad\hbox{''}\quad{}^1b_1,{}^1b_2,\ldots{}^1b_m.
\]

Let ${}^1A\times{}^1B$ represent $\Sigma({}^1a_r\times{}^1b_r)$, where of course there are $m$ terms within the symbol of summation.

Again, let ${}^2A$ represent the line ${}^2a_1,{}^2a_2,\ldots{}^2a_m$,
\[
{}^2B\quad\hbox{''}\quad\hbox{''}\quad{}^2b_1,{}^2b_2,\ldots{}^2b_m,
\]
and let
\[
\left|
\begin{array}{c}{}^1A\\{}^2A\end{array}\right|
\times
\left|\begin{array}{c}{}^1B\\{}^2B\end{array}\right|
\quad\hbox{represent}\quad
\Sigma
\left|
\begin{array}{cc}
{}^1a_r&{}^1a_s\\
{}^2a_r&{}^2a_s
\end{array}\right|
\times
\left|
\begin{array}{cc}
{}^1b_r&{}^1b_s\\
{}^2b_r&{}^2b_s
\end{array}\right|,
\]
\[
\left|
\begin{array}{cc}
{}^1a_r&{}^1a_s\\
{}^2a_r&{}^2a_s
\end{array}\right|
\quad\hbox{denoting the determinant}\quad
({}^1a_r\cdot{}^2a_s-{}^1a_s\cdot{}^2a_r),
\]
\[
\left|
\begin{array}{cc}
{}^1b_r&{}^1b_s\\
{}^2b_r&{}^2b_s
\end{array}\right|
\quad\hbox{''}\quad\hbox{''}\quad\hbox{''}\quad
({}^1b_r\cdot{}^2b_s-{}^1b_s\cdot{}^2b_r),
\]
there being of course $\frac12m(m-1)$ terms comprised within the sign of summation; and so, in general, let
\[
\left|
\begin{array}{c}
{}^1A\\{}^2A\\{}^3A\\ \vdots\\{}^nA
\end{array}\right|
\times
\left|
\begin{array}{c}
{}^1B\\{}^2B\\{}^3B\\ \vdots\\{}^nB
\end{array}\right|,
\quad n\hbox{ being less than }m,
\]
\NFolio{S}{400}(and where in general ${}^rA$ denotes ${}^ra_1,{}^ra_2,\ldots{}^ra_m$ and ${}^rB$ denotes ${}^rb_1,{}^rb_2,\ldots{}^rb_m$) represent
\[
\Sigma
\left|\begin{array}{cccc}
{}^1a_{h_1}&{}^1a_{h_2}&\cdots&{}^1a_{h_n}\\
{}^2a_{h_1}&{}^2a_{h_2}&\cdots&{}^2a_{h_n}\\
\cdots&\cdots&&\cdots\\
{}^na_{h_1}&{}^na_{h_2}&\cdots&{}^na_{h_n}
\end{array}\right|
\times
\left|\begin{array}{cccc}
{}^1b_{h_1}&{}^1b_{h_2}&\cdots&{}^1b_{h_n}\\
{}^2b_{h_1}&{}^2b_{h_2}&\cdots&{}^2b_{h_n}\\
\cdots&\cdots&&\cdots\\
{}^nb_{h_1}&{}^nb_{h_2}&\cdots&{}^nb_{h_n}
\end{array}\right|.
\]
Now let $r$ be any integer less than $m$, and let
\[
\mu=\frac{m(m-1)\ldots(m-r+1)}{1\cdot2\cdots r},
\]
and, supposing $\theta_1,\theta_2,\ldots\theta_r$ to be $r$ numbers of the set $1,2,\ldots m$, let $G_1,G_2,\ldots G_\mu$ denote the $\mu$ rectangular matrices of the forms
\[
\left|\begin{array}{c}
{}^{\theta_1}A\\
{}^{\theta_2}A\\
\cdots\\
{}^{\theta_r}A
\end{array}\right|
\quad\hbox{respectively,}
\]
and let $H_1,H_2,\ldots H_\mu$ denote the $\mu$ rectangular matrices of the forms
\[
\left|\begin{array}{c}
{}^{\theta_1}B\\
{}^{\theta_2}B\\
\cdots\\
{}^{\theta_r}B
\end{array}\right|
\quad\hbox{respectively.}
\]
Now form the determinant
\[
\left|\begin{array}{cccc}
G_1\times H_1&G_1\times H_2&\cdots&G_1\times H_\mu\\
G_2\times H_1&G_2\times H_2&\cdots&G_2\times H_\mu\\
\cdots&\cdots&&\cdots\\
G_\mu\times H_1&G_\mu\times H_2&\cdots&G_\mu\times H_\mu
\end{array}\right|,
\]
then, if we give $r$ the successive values $1,2,3\ldots m$ (in which last case the determinant in question reduces to a single term), the values of the determinant above written will be severally in the proportions of
\[
K,\ K^m,\ K^{\frac12m(m-1)},\ldots K^m,\ K;
\]
that is to say, the logarithms of these several determinants will be as the coefficients of the binomial expansion $(1+x)^m$.

When we make $r=m$, and equate the determinant corresponding to this value of $r$ with that formed by making $r=1$, the theorem becomes identical with a theorem previously given by M. Cauchy, for the Product of Rectangular Matrices.

\NFolio{S}{401}It would be tedious to set forth the demonstration of the general theorem in detail. Suffice it here to say that it is a direct corollary from the formula marked (4) in my paper in the \emph{Philosophical Magazine} for April 1851, entitled ``On the Relations between the Minor Determinants of Linearly Equivalent Quadratic Functions,'' when that formula is particularized by making
\[
\left\{\begin{array}{cccc}
a_{m+1}&a_{m+2}&\ldots&a_{m+n}\\
b_{m+1}&b_{m+2}&\ldots&b_{m+n}
\end{array}\right\}
\]
represent a determinant all whose terms are zeros except those which lie in one of the diagonals, these latter being all units, which comes, in fact, to defining that
\[
\left|\begin{array}{c}a_{m+e}\\ b_{m+e}\end{array}\right|=1,\quad\hbox{and}\quad
\left|\begin{array}{c}a_{m+e}\\ b_{m+e}\end{array}\right|\Sic{124}=0.
\]

The important theorem here referred to is made almost unintelligible by an unfortunate misprint of ${}^{q}\theta_m,{}^{1}\theta_m,{}^{2}\theta_m,{}^{\mu}\theta_m$, in place of ${}^{q}\theta_r,{}^{1}\theta_r,{}^{2}\theta_r,{}^{\mu}\theta_r$. I may here take notice of another and still more inexplicable blunder in the same paper, formula (3), in the latter part of the equation belonging to which
\[
\left\{\begin{array}{cccccccc}
a_{\theta_1}&a_{\theta_2}&\ldots&a_{\theta_m}&a_{\theta_{m+1}}&a_{\theta_{m+2}}&\ldots&a_{\theta_{m+s}}\\
a_{\phi_1}&a_{\phi_2}&\ldots&a_{\phi_m}&a_{\phi_{m+1}}&a_{\phi_{m+2}}&\ldots&a_{\phi_{m+s}}
\end{array}\right\}
\]
is written in lieu of
\[
\left\{\begin{array}{cccccccccc}
a_1&a_2&\ldots&a_m&a_{\theta_{m+1}}&a_{\theta_{m+2}}&\ldots&a_{\theta_{m+s}}&a_{n+1}&a_{n+2}\ldots a_{n+m}\\
a_1&a_2&\ldots&a_m&a_{\phi_{m+1}}&a_{\phi_{m+2}}&\ldots&a_{\phi_{m+s}}&a_{n+1}&a_{n+2}\ldots a_{n+m}
\end{array}\right\}.
\]

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{52}{1853}{Note on the Calculus of Forms}
\PaperTitle{Note on the Calculus of Forms}\SourceLine{Cambridge and Dublin Mathematical Journal, VIII. (1853), pp.~62--64}

\Cen{}

\NFolio{S}{402}Accidental causes have prevented me from composing the additional sections on the Calculus of Forms, which I had destined for the present Number of this \emph{Journal}. In the meanwhile the subject has not remained stationary. Among the principal recent advances may be mentioned the following.

1. The discovery of Combinants; that is to say, of concomitants to systems of functions remaining invariable, not only when combinations of the variables are substituted for the variables, but also when combinations of the functions are substituted for the functions; and as a remarkable first-fruit of this new theory of double invariability, the representation of the Resultant of any three quadratic functions under the form of the square of a certain combinantive sextic invariant added to another combinant which is itself a biquadratic function of 10 cubic invariants. When the three quadratic functions are derived from the same cubic function, this expression merges in M. Aronhold's for the discriminant of the cubic. The theory of combinants naturally leads to the theory of invariability for non-linear substitutions, and I have already made a successful advance in this new direction.

2. The unexpected and surprising discovery of a quadratic covariant to any homogeneous function in $x,y$ of the $n$th degree, containing $(n-1)$ variables cogredient with
\[
x^{n-2},\quad x^{n-3}y\ldots y^{n-2}
\]
and possessing the property of indicating \emph{the number of real and imaginary roots} in the given function. This covariant, on substituting for the $(n-1)$ variables the combinations of the powers of $x,y$ with which they are cogredient, becomes the Hessian of the given function\footnote{This covariant furnishes, if we please, functions symmetrical in respect to the two ends of an equation for determining the number of its real and imaginary roots. The ordinary Sturmian functions, it is well known, have not this symmetry. As another example of the successful application of the new methods to subjects which have been long before the mathematical world and supposed to be exhausted, I may notice that I obtain without an effort, by their aid, a much more simple, practical, and complete solution of the question of the simultaneous transformation of two quadratic functions, or the orthogonal transformation of one such function, than any previously given, even by the great masters Cauchy and Jacobi, who have treated this question.}.

\NFolio{S}{403}3. The demonstration due to M. Hermite of a law of reciprocity connecting the degree or degrees of any function or system of functions with the order or orders of the invariants belonging to the system. The theorem itself was first propounded by me about a twelvemonth back, and communicated to Messrs Cayley, Polignac, and Hermite, as serving to connect together certain phenomena which had presented themselves to me in the theory: unfortunately it appeared to contradict another law too hastily assumed by myself and others as probably true, and I consequently laid aside the consideration of this great law of reciprocality. To M. Hermite, therefore, belongs the honour of reviving and establishing,---to myself whatever lower degree of credit may attach to suggesting and originating,---this theorem of numerical reciprocity, destined probably to become the corner-stone of the first part of our new calculus; that part, I mean, which relates to the generation and affinities of forms\footnote{This theorem of numerical reciprocity promises to play as great a part in the Theory of Forms as Legendre's celebrated theorem of reciprocity in that of Numbers. Another demonstration of it, which leaves nothing to be desired for beauty and simplicity, has been since discovered by Mr Cayley, which ultimately rests upon that simple law (essentially although not on the face of it a law of reciprocity) given by Euler, which affirms that the number of modes in which a number admits of being partitioned is the same whether the condition imposed upon the mode of partitionment be that no part shall exceed a given number, or that the number of parts constituting any one partition shall not exceed the same number.}.

4. I may notice that the Calculus of Forms may now with correctness be termed the Calculus of Invariants, by virtue of the important observation that every concomitant of a given form or system of forms may be regarded as an invariant of the given system and of an absolute form or system of absolute forms combined with the given form or system. As regards that particular branch of the theory of invariants which relates to resultants, or, in other words, to the doctrine of elimination, I may here state the theorem alluded to in a preceding Number of the \emph{Journal}, to wit that if $R$ be the resultant of a system of $n$ homogeneous functions of $n$ variables, written out in their complete and most general form (so that by definition $R=0$ is the condition that the equations got by making the $n$ given functions zero, shall be simultaneously satisfiable by one system of ratios), then the condition that these equations may be satisfied by $\iota$ distinct systems of ratios between the $n$ variables is $\delta^\iota R=0$, the variation $\delta$ being taken in respect to every constant entering into each of the $n$ equations.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{53}{1853}{On the Relation between the Volume of a Tetrahedron and the Product of the Sixteen Algebraical Values of its Superficies}
\PaperTitle{\NFolio{S}{404}On the Relation between the Volume of a Tetrahedron and the Product of the {\normalfont\itshape Sixteen} Algebraical Values of its Superficies}\SourceLine{Cambridge and Dublin Mathematical Journal, VIII. (1853), pp.~171--178}

The area of a triangle is related (as is well known) in a very simple manner to the eight algebraical values of its perimeter: If we call the values of the squared sides of the triangle $a,b,c$, there will be nothing to distinguish the algebraical affections of sign of the simple lengths so as to entitle one to a preference over the other. The area of the triangle can only vanish by reason of the three vertices coming into a straight line; hence, according to the general doctrine of characteristics, we must have the Norm of $\sqrt a+\sqrt b+\sqrt c$, containing as a factor some root or power of the expressions for the area of the triangle. The Norm in question being representable as $-N^2$ where $N$ is the Norm of $a^{\frac12}\pm b^{\frac12}\pm c^{\frac12}$, which is of four dimensions in the elements $a,b,c$, and undecomposable into rational factors, we infer that to a numerical factor \emph{près} the square of the area must be identical with the Norm $N$, and thus, by a logical \emph{coup-de-main}, completely supersede all occasion for the ordinary geometrical demonstration given of this proposition, which in its turn, with certain superadded definitions, would admit of being adopted as the basis of an absolutely pure system of Analytical Trigonometry that should borrow nothing from the methods and results of sensuous or practical geometry. But into this speculation it is not my present purpose to enter: what I propose to do is to extend a similar mode of reasoning to space of three dimensions, and to point out a general theorem in determinants which is involved as a consequence in the generalization of the result of the inquiry when pushed forward into the regions of what may be termed Absolute or Universal Rational Space.

Let $F,G,H,K$ be the four squared areas of the faces of a tetrahedron, and $V$ the volume; then, since $V$ only becomes zero in the case of the four vertices coming into the same plane, which is characterised by the equation
\[
\sqrt F+\sqrt G+\sqrt H+\sqrt K=0
\]
\NFolio{S}{405}subsisting, we infer that $N$ the Norm of
\[
\sqrt F\pm\sqrt G\pm\sqrt H\pm\sqrt K
\]
must contain a power of $V$ as a rational factor. $V^2$ is rational and of three dimensions in the squared edges; the Norm above spoken of is of eight dimensions in the same. Consequently there is a rational factor, say $Q$, remaining, which is of five dimensions in the squared edges, and this factor I now proceed to determine, the other factor $V^2$ being, as is well known, a numerical product of the determinant
\[
\left|\begin{array}{ccccc}
0&ab^2&ac^2&ad^2&1\\
ba^2&0&bc^2&bd^2&1\\
ca^2&cb^2&0&cd^2&1\\
da^2&db^2&dc^2&0&1\\
1&1&1&1&0
\end{array}\right|
\]
$a,b,c,d$ being the four angular points of the tetrahedron. See \emph{London and Edinburgh Philosophical Magazine}, 1852.

The quantity $Q$ possesses an interest of a geometrical character; for if we call the radii of the eight spheres which can be inscribed in a tetrahedron $r_1,r_2,r_3,r_4,r_5,r_6,r_7,r_8$, we evidently have $r_1r_2r_3r_4r_5r_6r_7r_8\times N=(3V)^8$. Hence $(R)$, the product of the eight radii in question,
\[
=\frac{3^8V^8}{N}=\frac{3^8V^6}{Q}.
\]

Consequently $Q$ is the quantity which characterises the fact of one or more of \emph{the radii of the inscribed spheres becoming infinite}. For the triangle there exists no corresponding property; this we know \emph{à priori}, and can explain also analytically from the fact that if we call $P$ the product of the radii of the four inscribable circles, $v$ the Norm of the perimeter, and $A$ the area, we have
\[
Pv=2^4A^4,
\]
and
\[
v=\frac{2^4A^4}{P}=A^2,
\]
which contains no denominator capable of becoming zero, so that as long as the sides remain finite the curvature of the inscribed circles is incapable of vanishing.

To determine $N$ as a function of the edges, and then to discover by actual division the value of $\frac{N}{V^2}$, would be the direct but an excessively tedious and almost impracticably difficult process. I have ever felt a preference for the \emph{à priori} method of discovering forms whose properties are known, and never yet have met with an instance where analysis has denied to gentle
\NFolio{S}{406}solicitation conclusions which she would be loth to grant to the application of force. The case before us offers no exception to the truth of this remark. $Q$ is a function of five dimensions in terms of the squared edges: let us begin by finding the value of that part of $Q$ in which at most a certain set of four of these edges make their appearance, and to find which consequently the other two edges may be supposed zero without affecting the result. We may make two distinct hypotheses concerning these two edges; we may suppose that they are opposite, that is non-intersecting edges, or that they are contiguous, that is intersecting edges.

To meet the first hypothesis suppose $ab=0,\ cd=0$.

For convenience sake, use $F,G,H,K$ to denote 16 times the square of each area, instead of the simple square of the areas. Call
\[
16(abc)^2=K,\quad 16(abd)^2=H,\quad 16(acd)^2=G,\quad 16(bcd)^2=F.
\]
Then
\[
\begin{aligned}
-K&=(ab)^4+(ac)^4+(bc)^4-2(ab)^2(ac)^2-2(ab)^2(bc)^2-2(ac)^2(bc)^2\\
&=ac^4+bc^4-2(ac)^2(bc)^2.
\end{aligned}
\]
Similarly,
\[
-H=ad^4+bd^4-2(ad)^2(bd)^2,
\]
\[
-G=ca^4+da^4-2ca^2da^2,
\]
\[
-F=cb^4+db^4-2cb^2db^2.
\]
Hence one value of $\sqrt F+\sqrt G+\sqrt H+\sqrt K$ will be
\[
\sqrt{(-1)}\{(ac^2-bc^2)+(bd^2-ad^2)+(da^2-ac^2)+(bc^2-bd^2)\}=0.
\]
Hence, on this first supposition, the Norm vanishes. But $V^2$ does not vanish when $ab=0,\ cd=0$, for it becomes, \emph{saving} a numerical factor,
\[
\left|\begin{array}{ccccc}
0&0&ac^2&ad^2&1\\
0&0&bc^2&bd^2&1\\
ca^2&cb^2&0&0&1\\
da^2&db^2&0&0&1\\
1&1&1&1&
\end{array}\right|,
\]
that is
\[
\begin{aligned}
&(ac^2\cdot bd^2-ad^2\cdot bc^2)(cb^2+ad^2-ca^2-bd^2)\\
&\quad +(bc^2-ac^2)(ca^2\cdot db^2-cb^2\cdot da^2)\\
&\quad +(ad^2-bd^2)(ca^2\cdot db^2-cb^2\cdot da^2)\\
&=2(ac^2\cdot bd^2-ad^2\cdot bc^2)(ad^2+bc^2-ac^2-bd^2);
\end{aligned}
\]
and consequently, since $N$ vanishes but $V^2$ does not vanish, $Q$ vanishes, showing that there is no term in $Q$ but what contains one at least of any
\NFolio{S}{407}two opposite edges as a factor; or, in other words, there is no term in $Q$ of which the product of the square of the product of all three sides of some one or other of the four faces does not form a constituent part.

Next, let us suppose $ab=0,\ ac=0$, then
\[
K^2=16abc^2\Sic{125}=-bc^4,
\]
\[
H^2=16abd^2=-(ad^2-bd^2)^2,
\]
\[
G^2=16acd^2=-(ad^2-cd^2)^2,
\]
\[
F^2=16bcd^2=-bc^4-bd^4-cd^4+2bc^2\cdot bd^2+2bc^2\cdot cd^2+2bd^2\cdot cd^2.
\]
Four of the factors of $N$ will be therefore
\[
\{\iota(bc^2+cd^2-bd^2)\pm F\},\quad \{\iota(bc^2-cd^2+bd^2)\pm F\},
\]
$\iota$ denoting $\sqrt{(-1)}$, and the product of these four factors will be
\[
\{(bc^2+cd^2-bd^2)^2+F^2\}\times\{(bc^2-cd^2+bd^2)^2+F^2\},
\]
which is equal to
\[
16bc^4\cdot bd^2\cdot cd^2;
\]
and similarly, the remaining part of the Norm will be
\[
\{(2ad^2-bd^2-cd^2+bc^2)^2+F^2\}\times\{(2ad^2-bd^2-cd^2-bc^2)^2+F^2\},
\]
that is
\[
\{4ad^4-4ad^2(bd^2+cd^2+bc^2)+4bc^2\cdot bd^2+4bd^2\cdot cd^2+4cd^2\cdot bc^2\}
\]
\[
\times\{4ad^4-4ad^2(bd^2+cd^2-bc^2)+4bd^2\cdot cd^2\}.
\]

Again, since $ac^2=0$\Sic{126} and $bc^2=0$, $V^2$ becomes
\[
\left|\begin{array}{ccccc}
0&0&0&ad^2&1\\
0&0&bc^2&bd^2&1\\
0&cb^2&0&cd^2&1\\
da^2&db^2&dc^2&0&1\\
1&1&1&1&0
\end{array}\right|,
\]
which is evidently equal to
\[
2bc^2
\left|\begin{array}{cccc}
0&0&ad^2&1\\
0&cb^2&cd^2&1\\
da^2&db^2&0&1\\
1&1&1&
\end{array}\right|
-bc^4
\left|\begin{array}{ccc}
0&ad^2&1\\
da^2&0&1\\
1&0&
\end{array}\right|,
\]
\[
=2bc^2\{2bc^2ad^2+ad^4-ad^2bd^2-cd^2ad^2+bd^2cd^2\}-2bc^4ad^2
\]
\[
=2bc^2\{ad^4-ad^2(bd^2+cd^2-bc^2)+bd^2\cdot cd^2\}.
\]
\NFolio{S}{408}Hence, paying no attention to any mere numerical factor, we have found that when $ac=0$ and $bc=0$, $Q$ or $\frac{N}{V^2}$ becomes
\[
bc^2\cdot bd^2\cdot cd^2\{ad^4-ad^2(bd^2+cd^2+bc^2)+bc^2\cdot bd^2+bd^2\cdot cd^2+cd^2\cdot bc^2\}.
\]
Hence, with the exception of the terms in which five out of the six edges enter, the complete value of $Q$ will be
\[
\Sigma(bc^2\cdot bd^2\cdot cd^2)\{ad^4-ad^2(bd^2+cd^2+bc^2)+bc^2\cdot bd^2+bd^2\cdot cd^2+cd^2\cdot bc^2\},
\]
or more fully expressed, and still abstracting from terms containing five edges,
\[
\begin{aligned}
&=\Sigma bc^2\cdot bd^2\cdot cd^2\{(ab^4+ac^4+ad^4)\\
&\quad -(ab^2+ac^2+bc^2)\Sic{127}(bd^2+bc^2+cd^2)
+bc^2\cdot bd^2+bd^2\cdot cd^2+cd^2\cdot bc^2\}.
\end{aligned}
\]

It remains only to determine the value of the numerical coefficient affecting each of the six terms of the form
\[
ab^2\cdot ac^2\cdot ad^2\cdot bc^2\cdot bd^2.
\]
To find this, let
\[
ab^2=ac^2=ad^2=bc^2=bd^2=cd^2=1;
\]
then evidently, since all the squared areas are equal, several of the factors of $N$ will become zero, but $V^2$ evidently does not become zero for a regular tetrahedron; hence $Q$ becomes zero: and if we call the numerical factor sought for $\lambda$, we must have (observing that the $\Sigma$ includes four parts corresponding to each of the four faces)
\[
4\{3-9+3\}+6\lambda=0,
\]
therefore
\[
-12+6\lambda=0,\quad \hbox{or }\lambda=2.
\]
Hence the complete value of $Q$ is
\[
\begin{aligned}
&\Sigma ab^2\cdot bc^2\cdot ca^2\{(da^4+db^4+dc^4)\\
&\quad -(da^2+db^2+dc^2)(ab^2+bc^2+ca^2)
+ab^2\cdot bc^2+bc^2\cdot ca^2+ca^2\cdot ab^2\}\\
&\quad +2\Sigma(ab^2\cdot bc^2\cdot cd^2\cdot da^2\cdot ac^2);
\end{aligned}
\]
or, which is the same quantity somewhat differently and more simply arranged,
\[
\begin{aligned}
Q&=\Sigma(ab^2\cdot bc^2\cdot ca^2)\{(da^4+db^4+dc^4+da^2\cdot db^2+db^2\cdot dc^2+dc^2\cdot da^2)\\
&\quad +(ab^2\cdot bc^2+bc^2\cdot ca^2+ca^2\cdot ab^2)
-(da^2+db^2+dc^2)(ab^2+bc^2+ca^2)\},
\end{aligned}
\]
and this quantity equated to zero expresses the conditions of a radius of an
\NFolio{S}{409}inscribed sphere becoming infinite. The direct method would have involved, as the first step, the formation of the Norm of a numerator consisting of
\[
\sqrt F\pm\sqrt G\pm\sqrt H\pm\sqrt K,
\]
the value of which is
\[
\Sigma F^4-4\Sigma F^3G+6\Sigma F^2G^2+4\Sigma F^2GH-40FGHK,
\]
and contains $4+6+12$, that is 22 positive terms, and 12, that is 13 negative terms\Sic{128}, together 35 terms, each of which might be an aggregate of $6^4$ or 1296 quantities, and thus involve in all the consideration of 45360 separate parts, for each of the quantities $F,G,H,K$ being a quadratic function of three of the squared edges, will contain six terms. It is not uninteresting to notice that in addition to the case already mentioned of two opposite edges being each zero, as $ab=0,\ cd=0$, $Q$ will also vanish for the case of $ab=cd$, $bc=ad$; that is for the case of two intersecting edges being each equal in length to the edges respectively opposite to them. This is evident from the fact that on the hypothesis supposed the face $acb=acd$ and the face $bdc=bda$; hence $N=0$, and therefore, $V$ not vanishing, $\frac{N}{V^2}$, that is $Q$, will vanish.

We may moreover remark that since $ab=0$ and $cd=0$ does not make $V$ vanish, the perpendicular distance of $ab$ from $cd$, which, multiplied by $ab\times cd$, gives six times the volumes, must on this supposition become infinite. When three edges lying in the same plane all vanish simultaneously, $Q$ vanishes, since one edge at least in every face of the pyramid vanishes, and $V$ also vanishes, as is evident from the expression for $V^2$, when $ab=0,\ ac=0,\ bc=0$, becoming a multiple of
\[
\left|\begin{array}{ccccc}
0&0&0&ad^2&1\\
0&0&0&bd^2&1\\
0&0&0&cd^2&1\\
ad^2&bd^2&cd^2&0&0\\
1&1&1&0&0
\end{array}\right|,
\]
which is evidently zero.

It appeared to me not unlikely, from the situation and look of $Q$ (the characteristic of one of the inscribed spheres becoming infinite), that it might admit of being represented as a determinant, but I have not succeeded in throwing it under that form. I have a strong suspicion that if we take $Q'$ a function corresponding to a tetrahedron $a'b'c'd'$, in the same way as $Q$ corresponds to $abcd$, $QQ'$, and not improbably $\sqrt{(QQ')}$, will be found to be
\NFolio{S}{410}(as we know from Staudt's Theorem of $\sqrt{(V^2\cdot V'^2)}$) a rational integral function of the squares of the distances of the points $a,b,c,d$ from the points $a',b',c',d'$.

That $N$ should divide out by $V^2$ is in itself an analytical theorem relating to 6 arbitrary quantities $ab^2,ac^2,ad^2,bc^2,bd^2,cd^2$, which evidently admits of extension to any triangular number 10, 15, \&c. of arbitrary quantities. Thus we may affirm, \emph{à priori}, that the norm of
\[
\sqrt L\pm\sqrt M\pm\sqrt N\pm\sqrt P\pm\sqrt Q,
\]
where (for the sake of symmetry, retaining double letters, as $AB,AC$, \&c., to denote \emph{simple} quantities)
\[
Q=
\left|\begin{array}{ccccc}
0&AB&AC&AD&1\\
AB&0&BC&BD&1\\
AC&BC&0&CD&1\\
AD&BD&CD&0&1\\
1&1&1&1&0
\end{array}\right|,
\quad
P=
\left|\begin{array}{ccccc}
0&AB&AC&AE&1\\
AB&0&BC&BE&1\\
AC&BC&0&CE&1\\
AE&BE&CE&0&1\\
1&1&1&1&0
\end{array}\right|,
\]
\[
N=\&c.,\quad M=\&c.,\quad L=\&c.,
\]
will contain as a factor the determinant
\[
\left|\begin{array}{cccccc}
0&AB&AC&AD&AE&1\\
AB&0&BC&BD&BE&1\\
AC&BC&0&CD&CE&1\\
AD&BD&CD&0&DE&1\\
AE&BE&CE&DE&0&1\\
1&1&1&1&1&0
\end{array}\right|,
\]
and a similar theorem may evidently be extended to the case of any $\frac{n(n+1)}2$ arbitrary quantities whatever.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{54}{1853}{On the Calculus of Forms, otherwise the Theory of Invariants}
\PaperTitle{On the Calculus of Forms, otherwise the Theory of Invariants}\SourceLine{Cambridge and Dublin Mathematical Journal, VIII. (1853), pp.~256--269}

\Cen{{\itshape}\par
{\scshape Section VII.}\quad {\itshape On Combinants.}}

\NFolio{S}{411}Reasons of convenience have induced me to depart from the plan to which I originally intended to adhere in the development of this theory, and I shall hereafter, from time to time, continue to add sections on such parts of the subject as may chance to be most present to my mind or most urgent upon my attention, without waiting for the exact place which they ought to occupy in a more formal treatise, and without having regard to the separation of the subject into the two several divisions stated at the outset of the first section. The present section will be devoted to a brief and partial exposition of the theory of Combinants,\footnote{Discovered by the Author of this paper in the winter of 1852.} with a view to the application of this theory to the solution of the problem of throwing the resultant of three general homogeneous quadratic functions under its most simple form, being analogous to that given by Aronhold in the particular case where the three functions are derived from the same cubic, and becoming identical therewith when the coefficients are accommodated to this particular supposition.\footnote{A similar method will subsequently be applied to the representation of the resultant of two cubic equations as a function of Combinants bearing relations to the quadratic and cubic invariants of a quartic function of $x$ and $y$, precisely analogous to those which the Combinants that enter into the solution above alluded to bear to the Aronholdian invariants of a cubic function.} I shall confine myself for the present to combinants relating to systems of functions, all of the same degree.

If $\phi_1,\phi_2,\ldots\phi_r$, be homogeneous functions of any number of variables, any invariant or other concomitant of the system which remains unchanged, not only for linear substitutions impressed upon the variables contained within the functions, but also for linear combinations impressed upon the functions themselves, is what I term a Combinant. A Combinant is thus an invariant or other concomitant of a system in its corporate capacity (quâ \emph{system}), being in fact
\NFolio{S}{412}common to the whole family of forms designated by
\[
\lambda_1\phi_1+\lambda_2\phi_2+\cdots+\lambda_r\phi_r,
\]
where $\lambda_1,\lambda_2,\ldots\lambda_r$, are arbitrary constants. If the coefficients of $\phi_1,\phi_2,\ldots\phi_r$, be supposed to be written out in $r$ lines (the coefficients of corresponding terms occupying the same place in each line), so as to form a rectangular matrix, any combinantive invariant will be a function of the determinants corresponding to the several squares of $r^2$ terms each that can be formed out of such matrix, or, as they may be termed, the \emph{full} determinants belonging to such rectangular matrix. If we call any such combinant $K$, then, over and above the ordinary partial differential equations which belong to it in its character of an invariant, it will be necessary and sufficient, in order to establish its combinantive character, that $K$ shall be subject to satisfy $(r-1)$ pairs of equations of the form
\[
\left(a'\frac{d}{da}+b'\frac{d}{db}+c'\frac{d}{dc}\cdots\right)K=0,
\]
\[
\left(a\frac{d}{da'}+b\frac{d}{db'}+c\frac{d}{dc'}\cdots\right)K=0,
\]
where $a,b,c\ldots;\ a',b',c'\ldots$, are respectively lines in the matrix above referred to.

So any combinantive concomitant will be a function of the full determinants of the matrix formed by the coefficients of the given system of forms and of the variables, and will be subject to satisfy the additional differential equations just above written.

It will readily be understood furthermore, that an invariant or other concomitant may be combinantive in respect to a certain number of forms of a system, and not in respect of other forms therein; or more generally, may be combinantive in respect of each, separately considered, of a series of groups into which a given system may be considered to be subdivided, without being so in respect of the several groups taken collectively.

In the fourth section of my memoir on a ``Theory of the Conjugate Properties of two rational integral Algebraical Functions,'' recently presented to the Royal Society of London, the case actually arises of an invariant of a system of three functions, which is combinantive in respect only to two of them.

For greater simplicity, let the attention for the present be kept fixed upon combinants which are such in respect of a single group of functions, all of the same degree in the variables. (It will of course have been perceived that when the system is made up of several groups, there would be nothing gained by limiting the groups to be all of the same degree \emph{inter se}; it is sufficient that all of the same group be of the same degree \emph{per se}.)

\NFolio{S}{413}All such combinants will admit of an obvious and immediate classification. Let us suppose that a combinant is proposed which is in its lowest terms, that is to say, incapable of being expressed as a rational integral algebraical function of combinants of an inferior order. Such a combinant may, notwithstanding this, admit of being decomposed into non-combinantive invariants of inferior dimensions to its own, and in such event will be termed a \emph{complex} combinant; or it may be indecomposable after this method, in which event it will be termed a \emph{simple} combinant. It will presently be shown, that the resultant of a system of three quadratic functions is made up of a complex combinant of twelve dimensions, and of the square of a simple combinant of six dimensions, expressible as a biquadratic function of ten non-combinantive invariants, each of three dimensions in the coefficients. There is an obvious mode of generating complex combinants; according to which they admit of being viewed as invariants of invariants. Supposing $\phi_1,\phi_2,\ldots\phi_r$, to be the functions of the given system, $\lambda_1\phi_1+\lambda_2\phi_2+\cdots+\lambda_r\phi_r$ may conveniently be termed the conjunctive of the system: if now one or more invariants or other concomitants be taken of this conjunctive, there results a derivative function or system of functions of the quantities $\lambda_1,\lambda_2,\ldots\lambda_r$, in which every term affecting any power or combination of powers of the $\lambda$ series is necessarily an invariant or concomitant of the given system. If now an invariant or other concomitant be taken of the new system in respect to $\lambda_1,\lambda_2,\ldots\lambda_r$, (the original variables (supposing them to enter) being treated as constants), this secondarily derived invariant will be itself an Invariant, or at all events a Concomitant in respect of the original system, and being unaffected by linear substitutions impressed upon the $\lambda$ system, is by definition a combinant of such system. A similar method will obviously apply if the original system be made up of various groups; each group will give rise to a conjunctive, and one or more concomitants being taken of this system of conjunctives and treated as in the case first supposed, (the only difference being, that there will on the present supposition be several \emph{unrelated} systems instead of a single system of new variables, that is, several $\lambda$ systems instead of one only) the result, when all the $\lambda$ systems have been \emph{invariantized out} (that is, made to disappear by any process for forming invariants), will be a combinant in respect to each of the groups, severally considered, of the given system of functions.

Here let it be permitted to me to make a momentary digression, in order to be enabled to avoid for the future the inconvenience of using the phrase ``invariant or other concomitant,'' and so to be enabled at one and the same time to simplify the language and to give a more complete unity to the matter of the theory, by showing how every concomitant may in fact be viewed as a simple invariant, so that the calculus of forms may hereafter admit of being cited, as I propose to cite it, under the name of the Theory of Invariants.

\NFolio{S}{414}Thus, to begin with the case of \emph{simple} contragredience and cogredience, if $\xi,\eta,\zeta\ldots$ are contragredient to $x,y,z\ldots$, any form containing $\xi,\eta,\zeta\ldots$, which is concomitantive to a given form or system of forms $S$, which contains $x,y,z\ldots$, may be regarded as concomitantive to the system $S'$, made up of $S$ and the superadded \emph{absolute} form $\xi x+\eta y+\zeta z+\cdots$, say $\vartheta$; where $\xi,\eta,\zeta\ldots$ are treated no longer as variables, but as \emph{constants}. In like manner every system of variables contragredient to $x,y,z\ldots$, or to any other system of variables in $S$, will give rise to a superadded form analogous to $\vartheta$, the totality of which may be termed $S_1$; and thus the various systems $\xi,\eta,\zeta\ldots$ will no longer exist as variables in the derived form, but purely as constants. Again, if $S$ contain any system of variables $\phi,\psi,\vartheta$, \&c., contragredient to $x,y,z$, \&c., the system of variables $u,v,w$, \&c., cogredient with $x,y,z$, \&c., may be considered as constants belonging to the superadded form $\phi u+\psi v+\vartheta w\cdots$; but if $S$ do not contain any system contragredient to $x,y,z$, \&c., then $u,v,w$, \&c. may be treated as constants belonging to the superadded system of forms $xv-yu,\ yw-zv,\ zu-xw$, \&c.; and so in general any concomitant containing any sets of variables in simple relation, whether of cogredience or contragredience, with any of the sets in the given system $S$, may in all cases be treated as an \emph{invariant} of the system $S'$, made up of $S$ and a certain superadded system $S_1$, all the forms contained in which are absolute, by which I mean, that they contain no literal coefficient. The same conclusion may be extended to the case of concomitants containing sets of variables in \emph{compound} relation with the sets in the given system of forms $S$. Thus, suppose $u_1,u_2,\ldots u_n$, to be in compound relation of cogredience with
\[
x^{n-1},\quad x^{n-2}y,\quad x^{n-3}y^2,\ldots\quad y^{n-1};
\]
$u_1,u_2,\ldots u_n$, may be regarded as constants belonging to the superadded form
\[
u_1y^{n-1}-(n-1)u_2y^{n-2}x+\frac12(n-1)(n-2)u_3y^{n-3}x^2\mp\cdots\pm u_nx^{n-1},
\]
say $\Omega$. And thus universally we are enabled to affirm, that a concomitant of whatever nature to a given system of forms, may be reduced to the form of an invariant of a system made up of the given system and a certain other superadded system of absolute forms: without, therefore, abandoning the use of the terms concomitant, cogredience, contragredience, \&c., which for many purposes are highly convenient and save much circumlocution, we may regard every concomitant as a disguised invariant, and under the name of the Theory of Invariants comprise the totality of the theory of Concomitance. I have already had occasion to make use of the superadded form $\Omega$ in discussing the theory of the Bezoutiant (a quadratic form concomitant to two functions of the same degree in $x,y$, which plays a most important part in the theory of the relations of their real roots), in the memoir for the Royal Society previously adverted to.

I now return to the question of applying the theory of combinants to the decomposition of the resultant of three general quadratic functions of
\NFolio{S}{415}$x,y,z$. It will of course be apparent that every resultant of any system of $n$ functions of the same degree of a single set of $n$ variables is a combinantive invariant of the system. This is an immediate and simple corollary to the theorem given by me in this \emph{Journal}, in May, 1851. Accordingly, in proceeding to analyse the composition of the resultant of three quadratic functions, I may, besides impressing linear combinations upon the variables, impress linear combinations upon the functions themselves, in any way most conducive to simplicity and facility of expression and calculation; and whatever relations shall be proved to exist between the resultant and other combinants for such specific representation, must be universal, and hold good for the functions in their most general form.

(1) The system, by means of linear substitutions impressed upon the variables which enter into the functions, may be made to assume the form
\[
x^2+y^2+z^2,
\]
\[
ax^2+by^2+cz^2,
\]
\[
lx^2+my^2+nz^2+2pyz+2qzx+2rxy.
\]

(2) By means of linear combinations of the functions themselves the system may evidently be made to take the form
\[
(c-a)x^2+(c-b)y^2,
\]
\[
(a-b)y^2+(a-c)z^2,
\]
\[
ky^2+2pyz+2qzx+2rxy;
\]
and finally, by taking suitable multipliers of $x,y,z$ in lieu of $x,y,z$, it may be made to become
\[
\rho(x^2-y^2),
\]
\[
\sigma(y^2-z^2),
\]
\[
y^2+2fyz+2gzx+2hxy.
\]

We have thus reduced the number of constants in the system from eighteen to five; and as it will readily be seen that in any combinant of the system in its reduced form $\rho$ and $\sigma$ can only enter as factors of the simple quantity, $(\rho\sigma)^i$, for all purposes of comparison of the combinants of the system of like dimensions with one another, $\rho$ and $\sigma$ might admit of being treated as being each unity, and accordingly, practically speaking, we have only to deal with three in place of eighteen constants, a marvellous simplification, and which makes it obvious, \emph{à priori}, or at least affords a presumption almost amounting to and capable of being reduced to certainty, that the number of fundamental combinants of the system, of which all the rest must be explicit rational functions, will be exactly four in number; which, for the canonical form hereinbefore written, on making $\rho$ and $\sigma$ each unity, will correspond to
\[
1,\quad f^2+g^2+h^2,\quad f^2g^2+g^2h^2+h^2f^2,\quad fgh,
\]
\NFolio{S}{416}and will be of the 3rd, 6th, 12th, and 9th degrees respectively. The reason why the squares of $f,g,h$, instead of the simple terms $f,g,h$, appear in the 2nd and 3rd of these forms is, because, on changing $x$ into $-x$, $y$ into $-y$, or $z$ into $-z$, two of the quantities $f,g,h$ will change their sign, but the forms representing the invariants of even degrees ought to remain absolutely unaltered for such transformations. I shall in the course of the present section set forth the methods for obtaining these four combinants, which, although of the regularly ascending dimensions 3, 6, 9, 12, belong obviously to two different groups, the one of three dimensions forming a class in itself, and the natural order of the three others being that denoted by the sequence 6, 12, and 9, and not that which would be denoted by the sequence 6, 9, 12, the combinant of the ninth degree being properly to be regarded as in some sort an accidentally rational square root of a combinant of 18 dimensions.

Let now
\[
\rho(x^2-y^2)=U,\qquad
\sigma(y^2-z^2)=W,\qquad
y^2+2fyz+2gzx+2hxy=V.
\]

The resultant will be found by making
\[
x=\pm y,\qquad z=\pm y,
\]
when
\[

\]

Hence the resultant $R$
\[
\begin{aligned}
&=\rho^4\sigma^4(1+2f+2g+2h)(1-2f-2g+2h)(1+2f-2g-2h)(1-2f+2g-2h)\\
&=(\rho\sigma)^4\{(1+2h)^2-4(f+g)^2\}\{(1-2h)^2-4(f-g)^2\}\\
&=(\rho\sigma)^4\{(1+4h^2-4f^2-4g^2)^2-(4h-8fg)^2\}\\
&=(\rho\sigma)^4[1-8(f^2+g^2+h^2)+16\{(f^4+g^4+h^4)-2(g^2h^2+h^2f^2+f^2g^2)\}+64fgh].
\end{aligned}
\]

Let now
\[
K=\lambda U+\mu V+\nu W,
\]
$K$ being what I term a linear conjunctive of $U,V,W$. The invariant of $K$, in respect to $x,y,z$, will be the determinant
\[
\left|\begin{array}{ccc}
\rho\lambda&h\mu&g\mu\\
h\mu&\mu-\rho\lambda+\sigma\nu&f\mu\\
g\mu&f\mu&-\sigma\nu
\end{array}\right|,
\]
\NFolio{S}{417}that is
\[
=(2fgh-g^2)\mu^3+\sigma(h^2-g^2)\mu^2\nu-\rho(f^2-g^2)\mu^2\lambda-\rho\sigma\mu\lambda\nu+\rho^2\sigma\lambda^2\nu-\rho\sigma^2\lambda\nu^2;
\]
or, multiplying by 6, we may write
\[
I_{x,y,z}K=6d\lambda\mu\nu+3b_3\mu^2\nu+3b_1\mu^2\lambda+3a_3\lambda^2\nu+3c_1\lambda\nu^2+b_2\mu^3,
\]
where
\[
\begin{array}{rclcrcl}
d&=&-\rho\sigma,&&b_2&=&12fgh-6g^2,\\
b_1&=&-2\rho(f^2-g^2),&&b_3&=&2\sigma(h^2-g^2),\\
a_3&=&\rho^2\sigma,&&c_1&=&-2\rho\sigma^2,
\end{array}
\]
the notation being accommodated to that employed by Mr Salmon in \emph{The Higher Plane Curves}, $\lambda,\mu,\nu$ in $IK$ being correspondent to $x,y,z$ in Mr Salmon's form. If now we employ Mr Salmon's expression for the $S$ (the biquadratic Aronholdian of $IK$), observing that
\[
a_2=0,\qquad c_2=0,\qquad a_1=0,\qquad c_3=0,
\]
we have the complex combinant
\[
S_{\lambda,\mu,\nu}I_{x,y,z}K=d^4-2d^2(b_1c_1+a_3b_3)+da_3b_2c_1-a_3c_1b_1b_3+b_1^2c_1^2+a_3^2b_3^2
\]
\[
=\rho^4\sigma^4
\left(
\begin{array}{l}
1-8(f^2+h^2-2g^2)+4(12fgh-6g^2)\\
-16(f^2-g^2)(h^2-g^2)+16(f^2-g^2)^2+(h^2-g^2)^2
\end{array}\right)\Sic{129}
\]
\[
=\rho^4\sigma^4\{1-8(f^2+g^2+h^2)+16(f^4+g^4+h^4-h^2g^2-g^2f^2-f^2h^2)+48fgh\}.
\]

Hence, calling the resultant $R$, we have
\[
\begin{aligned}
-3R+4S_{\lambda,\mu,\nu}I_{x,y,z}K
&=1-8(f^2+g^2+h^2)+16(f^4+g^4+h^4)\\
&\quad+32(f^2g^2+g^2h^2+h^2f^2)\\
&=\{1-4(f^2+g^2+h^2)\}^2=P^2.
\end{aligned}
\]

Let $\Omega$ be taken the polar reciprocal to the conjunctive
\[
-\lambda U+\mu V+\nu W;
\]
and for greater simplicity, as we know, \emph{à priori}, from the fundamental definition of a combinant, which (save as to a factor) must remain unaltered by any linear modification impressed upon the functions to which it appertains, that $\rho$ and $\sigma$ can enter factorially only in any combinant, let $\rho$ and $\sigma$ be each taken equal to unity in performing the intermediary operations.

Then
\[
\Omega=
\left|
\begin{array}{cccc}
-\lambda&h\mu&g\mu&\xi\\
h\mu&\lambda+\mu+\nu&f\mu&\eta\\
g\mu&f\mu&-\nu&\zeta\\
\xi&\eta&\zeta&0
\end{array}\right|
\]
\[
=\left\{
\begin{array}{l}
\xi^2(\nu^2+\nu\mu+\nu\lambda+f^2\mu^2)\\
+\eta^2(-\lambda\nu+g^2\mu^2)\\
+\zeta^2(\lambda^2+\lambda\mu+\lambda\nu+h^2\mu^2)\\
-2\eta\zeta(f\lambda\mu+hg\mu^2)\\
+2\zeta\xi\{g(\mu\lambda+\mu\nu)+(g-fh)\mu^2\}\\
-2\xi\eta(h\mu\nu+fg\mu^2)
\end{array}
\right\}.
\]

\NFolio{S}{418}Upon $\Omega$, which is a quadratic function in respect of each of the two unrelated systems $\xi,\eta,\zeta;\lambda,\mu,\nu$, and also in respect of the coefficients in $(U,V,W)$, we may operate with the commutantive symbol
\[
\left.
\begin{array}{ccc}
\dfrac{d}{d\xi}&\dfrac{d}{d\eta}&\dfrac{d}{d\zeta}\\[9pt]
\dfrac{d}{d\xi}&\dfrac{d}{d\eta}&\dfrac{d}{d\zeta}\\[9pt]
\dfrac{d}{d\lambda}&\dfrac{d}{d\mu}&\dfrac{d}{d\nu}\\[9pt]
\dfrac{d}{d\lambda}&\dfrac{d}{d\mu}&\dfrac{d}{d\nu}
\end{array}
\right\},
\]
which, for facility of reference, I shall term $8E$.

Considering the first line as stationary, we shall obtain, for the value of $8E(\Omega)$, 216 commutantives, which may be expressed under the following forms:
\[
\left|
\begin{array}{ccc}
\dfrac{d}{d\xi}&\dfrac{d}{d\eta}&\dfrac{d}{d\zeta}\\[9pt]
\dfrac{d}{d\xi}&\dfrac{d}{d\eta}&\dfrac{d}{d\zeta}\\[9pt]
\bigl[\dfrac{d^2}{d\lambda^2}&\dfrac{d^2}{d\mu^2}&\dfrac{d^2}{d\nu^2}\bigr]
\end{array}
\right|,
\]
\[
-
\left|
\begin{array}{ccc}
\dfrac{d}{d\xi}&\dfrac{d}{d\eta}&\dfrac{d}{d\zeta}\\[9pt]
\dfrac{d}{d\xi}&\dfrac{d}{d\eta}&\dfrac{d}{d\zeta}\\[9pt]
\bigl[\dfrac{d^2}{d\lambda^2}&\dfrac{d}{d\mu}\dfrac{d}{d\nu}&\dfrac{d}{d\mu}\dfrac{d}{d\nu}\bigr]
\end{array}
\right|,
\]
\[
-
\left|
\begin{array}{ccc}
\dfrac{d}{d\xi}&\dfrac{d}{d\eta}&\dfrac{d}{d\zeta}\\[9pt]
\dfrac{d}{d\xi}&\dfrac{d}{d\eta}&\dfrac{d}{d\zeta}\\[9pt]
\bigl[\dfrac{d}{d\lambda}\dfrac{d}{d\nu}&\dfrac{d^2}{d\mu^2}&\dfrac{d}{d\lambda}\dfrac{d}{d\nu}\bigr]
\end{array}
\right|,
\]
\[
-
\left|
\begin{array}{ccc}
\dfrac{d}{d\xi}&\dfrac{d}{d\eta}&\dfrac{d}{d\zeta}\\[9pt]
\dfrac{d}{d\xi}&\dfrac{d}{d\eta}&\dfrac{d}{d\zeta}\\[9pt]
\bigl[\dfrac{d}{d\lambda}\dfrac{d}{d\mu}&\dfrac{d}{d\lambda}\dfrac{d}{d\mu}&\dfrac{d^2}{d\nu^2}\bigr]
\end{array}
\right|,
\]
\NFolio{S}{419}
\[
2\left|
\begin{array}{ccc}
\dfrac{d}{d\xi}&\dfrac{d}{d\eta}&\dfrac{d}{d\zeta}\\[9pt]
\dfrac{d}{d\xi}&\dfrac{d}{d\eta}&\dfrac{d}{d\zeta}\\[9pt]
\bigl[\dfrac{d}{d\lambda}\dfrac{d}{d\mu}&\dfrac{d}{d\mu}\dfrac{d}{d\nu}&\dfrac{d}{d\nu}\dfrac{d}{d\lambda}\bigr]
\end{array}
\right|.
\]
In this expression the first lines may be considered stationary, the second lines are subject to the usual process of commutation, which makes three of the six permutations positive and three negative; and the third or bracketed lines are subject to the simple process which makes all the permutations of the same sign. In the three middle groups two of the terms in the final line are always identical; it will therefore be more convenient to introduce the multiplier 2, and then to consider each such line to represent the three distinct permutations, taken singly.

Let now
\[
\begin{array}{rcl}
\frac18\left\{\dfrac{d^2}{d\xi^2},\dfrac{d^2}{d\eta^2},\dfrac{d^2}{d\zeta^2}\right\}\Omega&=&(\Omega),\\[0.6em]
\frac18\left\{\dfrac{d^2}{d\xi^2},\dfrac{d}{d\eta}\dfrac{d}{d\zeta},\dfrac{d}{d\eta}\dfrac{d}{d\zeta}\right\}\Omega&=&(\Omega)',\\[0.6em]
\frac18\left\{\dfrac{d}{d\xi}\dfrac{d}{d\zeta},\dfrac{d^2}{d\eta^2},\dfrac{d}{d\xi}\dfrac{d}{d\zeta}\right\}\Omega&=&(\Omega)'',\\[0.6em]
\frac18\left\{\dfrac{d}{d\eta}\dfrac{d}{d\xi},\dfrac{d}{d\eta}\dfrac{d}{d\xi},\dfrac{d^2}{d\zeta^2}\right\}\Omega&=&(\Omega)''',\\[0.6em]
\left\{\dfrac{d}{d\xi}\dfrac{d}{d\eta},\dfrac{d}{d\eta}\dfrac{d}{d\zeta},\dfrac{d}{d\zeta}\dfrac{d}{d\xi}\right\}\Omega&=&(\Omega)_1.
\end{array}
\]
And let
\[
\begin{array}{rcl}
\bigl[\dfrac{d^2}{d\lambda^2},\dfrac{d^2}{d\mu^2},\dfrac{d^2}{d\nu^2}\bigr]&=&L,\\[0.6em]
\bigl[\dfrac{d^2}{d\lambda^2},\dfrac{d}{d\mu}\dfrac{d}{d\nu},\dfrac{d}{d\mu}\dfrac{d}{d\nu}\bigr]&=&L',\\[0.6em]
\bigl[\dfrac{d}{d\lambda}\dfrac{d}{d\nu},\dfrac{d^2}{d\mu^2},\dfrac{d}{d\lambda}\dfrac{d}{d\nu}\bigr]&=&L'',\\[0.6em]
\bigl[\dfrac{d}{d\lambda}\dfrac{d}{d\mu},\dfrac{d}{d\lambda}\dfrac{d}{d\mu},\dfrac{d^2}{d\nu^2}\bigr]&=&L''',\\[0.6em]
\bigl[\dfrac{d}{d\lambda}\dfrac{d}{d\mu},\dfrac{d}{d\mu}\dfrac{d}{d\nu},\dfrac{d}{d\nu}\dfrac{d}{d\lambda}\bigr]&=&L_1.
\end{array}
\]
Then, attending to the convention just previously explained, we shall have
\[
E(\Omega)=(L-2L'-2L''-2L'''+2L_1)\times\{(\Omega)-2(\Omega)'-2(\Omega)''-2(\Omega)'''+2(\Omega)_1\},
\]
\NFolio{S}{420}a symbolical product, any term in which such as $L'\Omega''$ will mean
\[
\left\{
\begin{array}{c}
\bigl[\dfrac{d^2}{d\lambda^2},\dfrac{d}{d\mu}\dfrac{d}{d\nu},\dfrac{d}{d\mu}\dfrac{d}{d\nu}\bigr]\\[0.8em]
\dfrac{d}{d\xi}\dfrac{d}{d\zeta},\dfrac{d^2}{d\eta^2},\dfrac{d}{d\xi}\dfrac{d}{d\zeta}
\end{array}
\right\}\frac18\Omega,
\]
and a similar interpretation must be extended to each of the 25 partial products; we have then
\[
\begin{gathered}
L(\Omega)=8g^2,\quad -2L'(\Omega)=0,\quad -2L'''(\Omega)=0,\\
-2L''(\Omega)=-4g^2,\quad 2L_1(\Omega)=-2,\\
-2L(\Omega)'=0,\quad -2L(\Omega)'''=0,\\
4L'(\Omega)'=0,\quad 4L''(\Omega)'''=0,\\
4L''(\Omega)'=0,\quad 4L'''(\Omega)'''=0,\\
4L'''(\Omega)'=8f^2,\quad 4L'(\Omega)'''=8h^2,\\
-2L(\Omega)''=0,\quad 4L'(\Omega)''=0,\quad 4L''(\Omega)''=0,\quad 4L'''(\Omega)''=0,\\
-4L_1(\Omega)'=0,\quad -4L_1(\Omega)'''=0,\\
-4L_1(\Omega)''=4g^2;
\end{gathered}
\]
and, finally, the five terms comprised in
\[
2L(\Omega)_1,\ldots,\quad 4L_1(\Omega)_1,
\]
each $=0$. All the above equations can be easily verified by direct inspection, it being observed that $8(\Omega)$ represents
\[
\nu^2+\lambda\nu+\mu\nu+f^2\mu^2,\quad
-\lambda\nu+g^2\mu^2,\quad
\lambda^2+\lambda\mu+\lambda\nu+h^2\mu^2,
\]
that $8(\Omega)'$ represents
\[
\nu^2+\mu\nu+\lambda\nu+f^2\mu^2,\quad
-f\lambda\mu-hg\mu^2,\quad
-f\lambda\mu-hg\mu^2,
\]
that $8(\Omega)''$ represents
\[
-\lambda\nu+g^2\mu^2,\quad
g(\mu\lambda+\mu\nu)+(g-fh)\mu^2,\quad
g(\mu\lambda+\mu\nu)+(g-fh)\mu^2,
\]
that $8(\Omega)'''$ represents
\[
\lambda^2+\mu\lambda+\nu\lambda+h^2\mu^2,\quad
-h\mu\nu-fg\mu^2,\quad
-h\mu\nu-fg\mu^2,
\]
and that $(\Omega)_1$ represents
\[
-f\lambda\mu-hg\mu^2,\quad
g(\mu\lambda+\mu\nu)+(g-fh)\mu^2,\quad
-h\mu\nu-fg\mu^2.
\]
We have thus
\[
E(\Omega)=8g^2-4g^2-2+8f^2+8h^2+4g^2
=2\{4f^2+4g^2+4h^2-1\}.
\]
Hence
\[
3R=4S_{\lambda,\mu,\nu}I_{x,y,z}K-\frac14\{E\Omega\}^2. \tag{A}
\]
\NFolio{S}{421}If we restore to $U,V,W$ their general values, and make
\[
\begin{aligned}
U&=ax^2+by^2+cz^2+2fyz+2gzx+2hxy,\\
V&=a'x^2+b'y^2+c'z^2+2f'yz+2g'zx+2h'xy,\\
W&=a''x^2+b''y^2+c''z^2+2f''yz+2g''zx+2h''xy,
\end{aligned}
\]
and construct the cubic function
\[
\begin{aligned}
\vartheta&=(ax+a'y+a''z)(bx+b'y+b''z)(cx+c'y+c''z)\\
&\quad -(ax+a'y+a''z)(fx+f'y+f''z)^2
-(bx+b'y+b''z)(gx+g'y+g''z)^2\\
&\quad -(cx+c'y+c''z)(hx+h'y+h''z)^2\\
&\quad +2(fx+f'y+f''z)(gx+g'y+g''z)(hx+h'y+h''z),
\end{aligned}
\]
that is
\[
\begin{aligned}
&\Sigma(abc-af^2-bg^2-ch^2+2fgh)x^3\\
&+\Sigma\{a'bc+ab'c+abc'-(a'f^2+2aff')-(b'g^2+2bgg')-(c'h^2+2chh')\\
&\qquad\qquad\qquad\qquad\qquad\qquad+2f'gh+2fg'h+2fgh'\}x^2y\\
&+\{a'b''c+a'bc''+a''b'c+a''bc'+ab'c''+ab''c'\\
&\qquad -2a'ff''-2af'f''-2a''ff'\\
&\qquad -2b'gg''-2bg'g''-2b''gg'\\
&\qquad -2c'hh''-2ch'h''-2c''hh'\\
&\qquad +2f''g'h+2f'g''h+2fg'h''+2f''gh'+2f''gh'\Sic{130}+2fg''h'\}xyz,
\end{aligned}
\]
$S_{\lambda,\mu,\nu}I_{x,y,z}K$ in the preceding equation becomes simply the Aronholdian $S$ to $\vartheta$, which may be calculated by Mr Salmon's formula previously quoted.

$\Omega$ may be taken equal to the determinant
\[
\left|\begin{array}{cccc}
ax+a'y+a''z&hx+h'y+h''z&gx+g'y+g''z&\xi\\
hx+h'y+h''z&bx+b'y+b''z&fx+f'y+f''z&\eta\\
gx+g'y+g''z&fx+f'y+f''z&cx+c'y+c''z&\zeta\\
\xi&\eta&\zeta&0
\end{array}\right|.
\]
And the cubic commutant of this, obtained by affecting it with the commutantive operator,
\[
\left.
\begin{array}{ccc}
\dfrac{d}{dx}&\dfrac{d}{dy}&\dfrac{d}{dz}\\[9pt]
\dfrac{d}{dx}&\dfrac{d}{dy}&\dfrac{d}{dz}\\[9pt]
\dfrac{d}{d\xi}&\dfrac{d}{d\eta}&\dfrac{d}{d\zeta}\\[9pt]
\dfrac{d}{d\xi}&\dfrac{d}{d\eta}&\dfrac{d}{d\zeta}
\end{array}
\right\}
\]
\NFolio{S}{422}will give $48E(\Omega)$ if each of the four lines of the operator undergoes permutation, or $8E(\Omega)$, if one of the four lines is kept stationary. Thus it falls within the limits of practical possibility to calculate explicity\Sic{131}, by the formula (A), the value of the resultant. I give to the $S$ of $\vartheta$ the appellation of the Hebrew letter \Hebrewletter{+s} (\emph{shin}), and to the commutant of $\Omega$ the appellation of the Hebrew letter \Hebrewletter{o.t} (\emph{teth}). These letters are chosen with design; for I shall presently show that when the three given quadratic functions are the differential derivatives of the same cubic function $\psi$, the \Hebrewletter{o.t} becomes the Aronholdian $T$ to the cubic function, or, as we may write it, $T\psi$, and the \Hebrewletter{+s} becomes the Aronholdian $S$ of the Hessian thereto, that is $SH\psi$.

Thus for the first time the true inward constitution of the resultant of three quadratics is brought to light. The methods anteriorly given by me, and the one subsequently added by M. Hesse for finding this resultant, adverted to in Section II., lead, it is true, to the construction of the form, but throw no light upon the essential mode of its composition.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{55}{1853}{Theorem on the Limits of the Real Roots of Algebraic Equations}
\PaperTitle{\NFolio{S}{423}Theorem on the Limits of the Real Roots of Algebraic Equations}\SourceLine{Nouvelles Annales de Mathématiques, XII. (1853), pp.~286--287}

Let
\[
f(x)=0
\]
be an algebraic equation of degree $n$, and suppose that, on operating upon $f(x)$ and $f'(x)$ as in M.~Sturm's theorem, we obtain the $n$ quotients
\[
a_1x+b_1,\qquad a_2x+b_2,\qquad a_3x+b_3\ldots a_nx+b_n;
\]
it need only be observed that the $n$th quotient, $a_nx+b_n$, is obtained by dividing the penultimate remainder by the last remainder.

Form the series of $2n$ quantities
\[
\frac{\pm2-b_1}{a_1},\quad
\frac{\pm2-b_2}{a_2},\quad
\frac{\pm2-b_3}{a_3}\ldots
\frac{\pm2-b_n}{a_n};
\]
there is no root of the equation
\[
f(x)=0
\]
between the greatest of these quantities and $+\infty$, nor between the least of these quantities and $-\infty$.\footnote{A proof of this theorem in \emph{generalized} form will appear shortly.}

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{56}{1853}{A New Method for Finding an Upper and a Lower Limit of the Real Roots of Any Algebraic Equation}
\PaperTitle{\NFolio{S}{424}A New Method for Finding an Upper and a Lower Limit of the Real Roots of Any Algebraic Equation}\SourceLine{Nouvelles Annales de Mathématiques, XII. (1853), pp.~329--336}

1.\quad \textsc{Lemma.} Let
\[
C_1,\ C_2,\ C_3\ldots C_{r-1},\ C_r
\]
be a sequence of positive quantities subject to the law
\[
C_1=\mu_1,\quad C_2=\mu_2+\frac1{\mu_1},\quad
C_3=\mu_3+\frac1{\mu_2}\ldots
C_i=\mu_i+\frac1{\mu_{i-1}}\ldots C_r=\mu_r,
\]
where the $\mu$'s are arbitrary positive quantities.

If, in the continued fraction
\[
\cfrac{1}{q_1+\cfrac{1}{q_2+\cfrac{1}{q_3+\cdots+\cfrac{1}{q_{r-1}+\cfrac{1}{q_r}}}}},
\]
(the quantities $q_1,q_2\ldots$ being positive or negative quantities) we have the inequalities
\[
[q_1]>C_1,\quad [q_2]>C_2,\quad [q_3]>C_3\ldots [q_{r-1}]>C_{r-1},\quad [q_r]>C_r
\]
(the brackets denote the positive square root of the square of the quantity they enclose), the denominator of the continued fraction will have the same sign as the product $q_1q_2q_3\ldots q_{r-1}q_r$.

\emph{Proof.} Put
\[
q_1=m_1,\qquad q_2+\frac1{m_1}=m_2,\qquad
\cdots\cdots\qquad
q_i+\frac1{m_{i-1}}=m_i,\qquad
\cdots\cdots\qquad
q_r+\frac1{m_{r-1}}=m_r;
\]

\NFolio{S}{425}it is easy to verify that the successive denominators of the continued fraction are
\[
m_1,\quad m_1m_2,\quad m_1m_2m_3,\ldots,\quad m_1m_2m_3\ldots m_{r-1}m_r;
\]
$m_1$ has the same sign as $q_1$:
\[
\frac1{q_1}=\frac1{m_1},\quad
\frac1{[q_1]}<\frac1{\mu_1},\quad
\frac1{m_1}<\frac1{\mu_1},\quad
[q_2]>\frac1{\mu_1},\quad [q_2]>\frac1{m_1},\quad\hbox{etc.};
\]
therefore $q_2$ has the same sign as $m_2$, and $m_1m_2$ likewise has the same sign as $q_1q_2$:
\[
m_2>\mu_2+\frac1{\mu_1},\quad m_2>\mu_2,\quad
\frac1{m_2}<\frac1{\mu_2},\quad [q_3]>\frac1{\mu_2};
\]
therefore $q_3$ has the same sign as $m_3$; thus $m_1m_2m_3$ has the same sign as $q_1q_2q_3$. Continuing in this way, we prove that $m_1m_2m_3\ldots m_{r-1}m_r$, that is, the denominator of the continued fraction, has the same sign as the product $q_1q_2q_3\ldots q_{r-1}q_r$.

2.\quad \textsc{Theorem.} \emph{If $f(x)$ is an integral algebraic function of degree $n$, and if we take arbitrarily another algebraic and integral function $\phi(x)$, of degree less than $n$, and expand the fraction $\frac{\phi(x)}{f(x)}$ as a continued fraction}
\[
\frac{\phi(x)}{f(x)}
=\cfrac{1}{X_1+\cfrac{1}{X_2+\cdots+\cfrac{1}{X_{r-1}+\cfrac{1}{X_r}}}},
\]
\emph{where $X_1,X_2\ldots X_r$ are rational functions of $x$, and if we form the equation}
\[
(\theta)\qquad
(X_1^2-C_1^2)(X_2^2-C_2^2)\cdots(X_{r-1}^2-C_{r-1}^2)(X_r^2-C_r^2)=0,
\]
\emph{the greatest real root of this equation will be greater, and the least real root of this equation will be less, than any of the real roots of the equation}
\[
f(x)=0;
\]
\emph{and if all the roots of the equation $(\theta)$ are imaginary, the equation}
\[
f(x)=0
\]
\emph{will likewise have all its roots imaginary.}

\emph{Proof.} All the quotients of the continued fraction after the first, namely $X_2,X_3\ldots X_r$, are \emph{in general} linear functions of $x$; and $X_1$ will also be linear if $\phi(x)$ is of degree $n-1$. Special cases do not alter the course of the proof; it must, however, be observed that when $f(x)$ and $\phi(x)$ have common roots, the last quotient will have the form $\frac{[\chi]}{0}$, where $[\chi]$ is the penultimate term, and then in equation $(\theta)$ we write simply $X_r^2$ in place of $X_r^2-C_r^2$.

\NFolio{S}{426}Let $L$ be the greatest root and $\Lambda$ the least root of equation $(\theta)$. Then no factor of $(\theta)$ can vanish for values of $x$ lying between $+\infty$ and $L$, or between $\Lambda$ and $-\infty$; hence we shall always have
\[
[X_1]>C_1,\qquad [X_2]>C_2,\qquad \cdots\cdots\qquad [X_{r-1}]>C_{r-1},\qquad [X_r]>C_r.
\]
Now $f(x)$ is evidently equal to the denominator of the continued fraction multiplied by a constant factor. Hence, by the lemma, the denominator of the continued fraction has the same sign as the product $X_1X_2X_3\ldots X_{r-1}X_r$ for values of $x$ lying between $+\infty$ and $L$, or between $\Lambda$ and $-\infty$. But in these intervals the general function $X_i$, not lying between $+C_i$ and $-C_i$, cannot vanish and consequently cannot change sign. The denominator of the continued fraction therefore retains the same sign for every value of $x$ in these intervals, and so does $f(x)$; thus $L$ is an upper limit and $\Lambda$ a lower limit of the roots of the equation
\[
f(x)=0.
\]

The number of real roots of equation $(\theta)$ is evidently even, zero included. In the latter case, that is, when $(\theta)$ has no real root, $f(x)$ will therefore not change sign for values of $x$ lying between $+\infty$ and $-\infty$; in other words, all the roots of $f(x)=0$ are imaginary. The theorem is thus completely proved.

3.\quad If $\phi(x)$ is of degree $n-1$, the continued fraction contains \emph{in general} (except in cases where some of the coefficients vanish), as stated above, $n$ linear quotients of the form
\[
a_1x-b_1,\qquad a_2x-b_2\ldots a_{n-1}x-b_{n-1},\qquad a_nx-b_n;
\]
hence, by the theorem, the greatest and the least of the $2n$ quantities
\[
\frac{b_1\pm C_1}{a_1},\quad
\frac{b_2\pm C_2}{a_2}\ldots
\frac{b_{n-1}\pm C_{n-1}}{a_{n-1}},\quad
\frac{b_n\pm C_n}{a_n},
\]
are respectively an upper and a lower limit of the roots of the equation
\[
f(x)=0.
\]

If we take $(r=n)$
\[
\mu_1=\mu_2=\cdots=\mu_{n-1}=1,\qquad \mu_n=2,
\]
we obtain the theorem stated.

\NFolio{S}{427}4.\quad Even when the quotients $X_1,X_2$, etc., are not linear, only equations of the first degree will ever have to be solved. Indeed, let the $2r$ equations, of arbitrary degree, be
\[
X_1-C_1=0,\quad X_2-C_2=0\ldots X_r-C_r=0,
\]
\[
X_1+C_1=0,\quad X_2+C_2=0\ldots X_r+C_r=0.
\]
It is enough to find a quantity $l$ greater than the roots of these equations and a quantity $\lambda$ less than those same roots; $l$ and $\lambda$ will be limits for the equation
\[
f(x)=0.
\]
If, therefore, one of these equations is of degree $p>1$, the above process is applied to that equation, choosing a function $\phi(x)$ of degree $p-1$; proceeding thus, by a kind of trituration, we shall arrive at having to deal only with equations of the first degree.

5.\quad We have
\[
C_i=\mu_i+\frac1{\mu_{i-1}};
\]
the smaller the value of $\mu_i$, the better the chance of narrowing the limits in the two fractions $\frac{b_i\pm C_i}{a_i}$; on the other hand, there will be a corresponding disadvantage in the following two fractions $\frac{b_{i+1}\pm C_{i+1}}{a_{i+1}}$, since $C_{i+1}=\mu_{i+1}+\frac1{\mu_i}$: the more $\mu_i$ decreases, the more $C_{i+1}$ increases. This disadvantage does not occur for the last fraction; we may therefore take $\mu_n=0$ and $C_n=\frac1{\mu_{n-1}}$.

6.\quad It should be observed that all the preceding reasoning remains valid on reversing the sequence of the $\mu$'s and writing it thus:
\[
\frac1{\mu_{r-1}},\qquad \frac1{\mu_{r-2}}+\mu_{r-1},\quad \ldots\quad \frac1{\mu_2}+\mu_1.
\]

7.\quad There is scope for interesting research into the form to be given to $\phi(x)$ and the values to be given to the quantities $\mu$ in order to obtain the narrowest limits; and I believe I have succeeded in proving that the most advantageous form is $f'(x)$, precisely the form adopted by M.~Sturm.

8.\quad In reducing $\frac{\phi(x)}{f(x)}$ to a continued fraction, we have considered only binomial quotients; but the divisions may be carried further to obtain quantities of the form
\[
ax+b+\frac{c}{x}+\frac{d}{x^2}+\cdots+\frac{l}{x^r};
\]

\NFolio{S}{428}the corresponding remainder will be of the form
\[
a'x^{r+1}+b'x^r+c'x^{r-1}+\cdots+\frac{l}{x^r}.
\]
Proceeding thus, the number of terms in each remainder will diminish, as in the ordinary process; the last remainder will have the form $Cx^\mu$, where $\mu$ is a positive or negative integer, and the last quotient the form $Px^p+Qx^{p-1}$, where $p$ is a positive or negative integer. Calling the quotients so obtained $q_1,q_2\ldots q_r$, we readily see that we shall have
\[
f(x)=Mx^{\pm i}D,
\]
where $M$ is a constant, $i$ a positive or negative integer whose value depends on the manner in which the successive divisions have been performed, and $D$ is the denominator of the continued fraction
\[
\cfrac{1}{q_1+\cfrac{1}{q_2+\cfrac{1}{q_3+\cdots+\cfrac{1}{q_{r-1}+\cfrac{1}{q_r}}}}}.
\]
Therefore, if we write, as above,
\[
X=(q_1^2-C_1^2)(q_2^2-C_2^2)\cdots(q_r^2-C_r^2)=0,
\]
and call $L$ and $\Lambda$ the extreme roots of this equation, then, if zero is not included between $+\infty$ and $L$, nor between $\Lambda$ and $-\infty$, the proof given above remains valid in the general case. Even when zero is included between these limits, $L$ and $\Lambda$ nevertheless remain limits for the roots, apart from the zero root.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{57}{1853}{On a Theory of the Syzygetic Relations of Two Rational Integral Functions, comprising an Application to the Theory of Sturm’s Functions, and that of the Greatest Algebraical Common Measure}
\PaperTitle{On a Theory of the Syzygetic\footnotemark{} Relations of Two Rational Integral Functions, comprising an Application to the Theory of Sturm's Functions, and that of the Greatest Algebraical Common Measure}\SourceLine{Philosophical Transactions of the Royal Society of London, CXLIII. (1853), Part III., pp.~407--548}

\footnotetext{\emph{Conjugate} would imply something very different from \emph{Syzygetic}, namely, a theory of the Invariantive properties of a system of two algebraical functions.}

\Cen{\NFolio{S}{429}\scshape Introduction.}

\begin{quote}
``How charming is divine philosophy!\\
Not harsh and crabbed as dull fools suppose,\\
But musical as is Apollo's lute,\\
And a perpetual feast of nectar'd sweets,\\
Where no crude surfeit reigns!''---\textsc{Comus.}
\end{quote}

In the first section of the ensuing memoir, which is divided into five sections, I consider the nature and properties of the residues which result from the ordinary process of successive division (such as is employed for the purpose of finding the greatest common measure) applied to $f(x)$ and $\phi(x)$, two perfectly independent rational integral functions of $x$. Every such residue, as will be evident from considering the mode in which it arises, is a syzygetic function of the two given functions; that is to say, each of the given functions being multiplied by an appropriate other function of a given degree in $x$, the sum of the two products will express a corresponding residue. These multipliers, in fact, are the numerators and denominators to the successive convergents to $\frac{\phi x}{fx}$ expressed under the form of a continued fraction. If now we proceed \emph{à priori} by means of the given conditions as to
\NFolio{S}{430}the degree in $x$ of the multipliers and of any residue, to determine such residue, we find, as shown in Art.~2, that there are as many homogeneous equations to be solved as there are constants to be determined; accordingly, with the exception of one arbitrary factor which enters into the solution, the problem is definite; and if it be further agreed that the quantities entering into the solution shall be of the lowest possible dimensions in respect of the coefficients of $f$ and $\phi$, and also of the lowest numerical denomination, then the problem (save as to the algebraical sign of \emph{plus} or \emph{minus}) becomes absolutely determinate, and we can assign the numbers of the dimensions for the respective residues and syzygetic multipliers. The residues given by the method of successive division are easily seen not to be of these lowest dimensions; accordingly there must enter into each of them a certain unnecessary factor, which, however, as it cannot be properly called irrelevant, I distinguish by the name of the Allotrious Factor. The successive residues, when divested of these allotrious factors, I term the Simplified Residues, and in Arts.~3 and 4 I express the allotrious factor of each residue in terms of the leading coefficients of the preceding simplified residues of $f$ and $\phi$. In Art.~5 I proceed to determine by a direct method these simplified residues in terms of the coefficients of $f$ and $\phi$. Beginning with the case where $f$ and $\phi$ are of the same dimensions $(m)$ in $x$, I observe that we may deduce, from $f$ and $\phi$, $m$ linearly independent functions of $x$ each of the degree $(m-1)$ in $x$, all of them syzygetic functions of $f$ and $\phi$ (vanishing when these two simultaneously vanish), and with coefficients which are made up of terms, each of which is the product of one coefficient of $f$ and one coefficient of $\phi$. These, in fact, are the very same $m$ functions as are employed in the method which goes by the name of Bezout's abridged method to obtain the resultant to (that is, the result of the elimination of $x$ performed upon) $f$ and $\phi$. As these derived functions are of frequent occurrence, I find it necessary to give them a name, and I term them the $m$ Bezoutics or Bezoutian Primaries; from these $m$ primaries $m$ Bezoutian secondaries may be deduced by eliminating linearly between them in the order in which they are generated,---first, the highest power of $x$ between two, then the two highest powers of $x$ between three, and finally, all the powers of $x$ between them all: along with the system thus formed it is necessary to include the first Bezoutian primary, and to consider it accordingly as being also the first Bezoutian secondary; the last Bezoutian secondary is a constant identical with the Resultant of $f$ and $\phi$. When the $m$ times $m$ coefficients of the Bezoutian primaries are conceived as separated from the powers of $x$ and arranged in a square, I term such square the Bezoutic square. This square, as shown in Art.~7, is symmetrical about one of its diagonals, and corresponds therefore (as every symmetrical matrix must do) to a homogeneous quadratic function of $m$ variables of which it expresses the determinant. This quadratic function,
\NFolio{S}{431}which plays a great part in the last section and in the theory of real roots, I term the Bezoutiant; it may be regarded as a species of generating function. Returning to the Bezoutic system, I prove that the Bezoutian secondaries are identical in form with the successive simplified residues. In Art.~6 I extend these results to the case of $f$ and $\phi$ being of different dimensions in $x$. In Art.~7 I give a mechanical rule for the construction of the Bezoutic square. In Art.~8 I show how the theory of $f(x)$ and $\phi(x)$, where the latter is of an inferior degree to $f$, may be brought under the operation of the rule applicable to two functions of the same degree at the expense of the introduction of a known and very simple factor, which in fact will be a constant power of the leading coefficient in $f(x)$. In Art.~9 I give another method of obtaining directly the simplified residues in all cases. In Art.~10 I present the process of successive division under its most general aspect. In Arts.~11 and 12 I demonstrate the identity of the \emph{algebraical sign} of the Bezoutian secondaries with that of the simplified residues, generated by a process corresponding to the development of $\frac{\phi x}{fx}$ under the form of an \emph{improper} continued fraction (where the negative sign takes the place of the positive sign which connects the several terms of an ordinary continued fraction). As the simplified residue is obtained by driving out an allotrious factor, the signs of the former will of course be governed by the signs accorded by previous convention to the latter; the convention made is, that the allotrious factors shall be taken with a sign which renders them always \emph{essentially positive} when the coefficients of the given functions are real. I close the section with remarking the relation of the syzygetic factors and the residues to the convergents of the continued fraction which expresses $\frac{\phi x}{fx}$, and of the continued fraction which is formed by reversing the order of the quotients in the first named fraction.

In the second section I proceed to express the residues and syzygetic multipliers in terms of the roots and factors of the given functions; the method becoming as it may be said \emph{endoscopic} instead of being \emph{exoscopic},\footnote{These words admit of an extensive and important application in analysis. Thus the methods for resolving an equation (or to speak more accurately, for making one equation depend upon another of a simpler form) furnished by Tschirnhausen and Mr Jerrard (although not so presented by the latter) are essentially exoscopic; on the other hand, the methods of Lagrange and Abel for effecting similar objects are endoscopic. So again, the memoir of Jacobi, ``De Eliminatione,'' hereinafter referred to, takes the exoscopic, and the valuable ``Nota ad Eliminationem pertinens'' of Professor Richelot in \emph{Crelle's Journal}, the endoscopic view of the subject. In the present memoir (in which the two trains of thought arising out of these distinct views are brought into mutual relation) the subject is treated (chiefly but not exclusively) under its endoscopic aspect in the second, third and fourth sections, and exoscopically in the first and last sections.} as in the first section. I begin in Arts.~14 and 15 with obtaining in this
\NFolio{S}{432}way, under the form of a sum or double sum of terms involving factors and roots of $f$ and $\phi$, and certain arbitrary functions of the roots in each term, a general representative, or to speak more precisely, a group of general representatives for a conjunctive of any given degree in $x$ to $f$ and $\phi$, that is, a rational integral function of $x$, which is the sum of the products of $f$ and $\phi$ multiplied respectively by rational integral functions of $x$, so as to vanish of necessity when $f$ and $\phi$ simultaneously vanish. This variety of representatives refers not merely to the appearance of arbitrary functions, but to an essential and precedent difference of representation quite irrespective of such arbitrariness.

In Arts.~16, 17, 18, 19, 20, 21, I show how the arbitrary form of function entering into the several terms of any one (at pleasure) of the formulæ that represent a conjunctive of any given degree may be assigned, so as to make such conjunctive identical in form with a simplified residue of the same degree. The form of arbitrary function so assigned, it may be noticed, is a fractional function of the roots, so that the expression becomes a sum or double sum of fractions. I first prove in Arts.~16, 17 that such sum is essentially integral, and I determine the \emph{weight} of its leading coefficient in respect of the roots of $f$ and $\phi$ (this weight being measured by the number of roots of $f$ and $\phi$ conjointly, which appear in any term of such coefficient). Now in the succeeding articles I revert to the Bezoutic system of the first section, and beginning with the supposition of $m$ and $n$ being equal, I demonstrate that the most general form of a conjunctive of any degree in $x$ will be a linear function of the Bezoutics, from which it is easy to deduce that the simplified residues of any given degree in $x$ are the conjunctives whose weight in respect of the roots is a \emph{minimum}; so that all conjunctives having that weight must be identical (to a numerical factor \emph{près}), and any integral form of less weight apparently representing a conjunctive must be nugatory, every term vanishing identically. These results are then extended to the case of two functions of unlike degrees. The conclusion is, that the weight of the forms assumed in Arts.~16 and 17 being equal to the minimum weight, they must (unless they were to vanish, which is easily disproved) represent the simplified residues, or which is the same thing, the Bezoutian secondaries.

We thus obtain for each simplified residue a number of essentially distinct forms of representation, but all of which must be identical to a numerical factor \emph{près}, a result which leads to remarkable algebraical theorems.

The number of these different formulæ depends upon the degree of the residue; there being only one for the last or constant residue, two for the last but one, three for the last but two, and so on. The formulæ continue to have a meaning when their degree in $x$ exceeds that of $f$ or $\phi$; but then, as although always representing conjunctives, they no longer represent
\NFolio{S}{433}residues, this identity no longer continues to subsist. In Arts.~22, 23, 24, 25, I enter into some developments connected with the general formulæ in question; these, it may be observed, are all expressed by means of fractions containing in the numerator and denominator products of differences; the differences in the numerator products being taken between groups of roots of $f$ and groups of roots of $\phi$; and in the denominator between roots of $f$ \emph{inter se} and roots of $\phi$ \emph{inter se}. A great enlargement is thus opened out to the ordinary theory of partial fractions.

In Art.~26 I find the numerical ratios between the different formulæ which represent (to a numerical factor \emph{près}) the same simplified residue, and in Arts.~27 and 28 I determine the relations of algebraical sign of these formulæ to the simplified residues or Bezoutian secondaries. In Art.~29 I determine the syzygetic multipliers corresponding to any given residue in terms of the factors and roots of the given functions; but the expressions for these, which are closely analogous to those for the residues, cease to be polymorphic. They are obtained separately from the syzygetic equation, and it is worthy of notice, that to obtain the one we use the first of the polymorphic expressions for the residue, and to obtain the other the opposite extremity of the polymorphic scale. In the subsequent articles of this section, by aid of certain general properties of continued fractions, I establish a theorem of reciprocity between the series of residues and either series of syzygetic multipliers.

Section III. is devoted to a determination of the values of the preceding formulæ for the residues and multipliers in the case applicable to M.~Sturm's theorem, where $\phi x$ becomes the differential derivative of $fx$. It becomes of importance to express the formulæ for this case in terms of their roots and factors of $fx$ alone, without the use of the roots and factors of $f'x$, which will of course be functions of the former.

By selecting a proper form out of the polymorphic scale, the fractional terms of the series for each residue in this case become separately integral, and we obtain my well-known formulæ for the simplified residues (Sturm's reduced auxiliary functions) in terms of the factors and the squared differences of partial groups of roots. This is shown in Art.~35. In Art.~36 the multiplier of $f'x$ in the syzygetic equation is expressed by formulæ of equal simplicity, and in a certain sense complementary to the former. This method, however, does not apply to obtaining expressions for the multiplier of $fx$ in the same equation in terms of the roots and factors of $fx$; for the separate fractions whose sum represents any one of these factors, it will be found, do not admit of being expressed as integral functions of the roots and factors. To obviate this difficulty I look to the syzygetic equation itself, which contains five quantities, namely, the given function, its first differential derivative, the residue of a given degree, and the two multipliers, all of
\NFolio{S}{434}which, except the multiplier of $fx$, are known, or have been previously determined as rational integral functions of the roots and factors of $fx$. I use this equation itself for determining the fifth quantity, the multiplier in question. To perform the general operations by a direct method required for this would be impossible; the difficulty is got over by finding, by means of the syzygetic equation, the particular form that the result must assume when certain relations of equality spring up between the roots of $fx$; and then, by aid of these particular determinations, the general form is demonstratively inferred.

This investigation extends over Arts.~38, 39, 40, 41, 42, 43. It turns out that the expressions for the multipliers of $fx$ are of much greater complexity than for the multipliers of $f'x$ or for the residues. Any such multiplier consists of a sum of parts, each of which, as in the case of the residues and the factors of $f'x$, is affected with a factor consisting of the squared differences of a group of roots; but the other factor, instead of being simply (as for the residues and factors before mentioned) a product of certain factors of $fx$, consists of the sum of a series of products of sums of powers by products of combinations of factors of $fx$, each of which series is affected with the curious anomaly of its last term becoming augmented in a certain numerical ratio beyond what it should be in order to be conformable to the regular flow of the preceding terms in the series.\footnote{The syzygetic multipliers are identical with the numerators and denominators (expressed in their simplest form) of the successive convergents to the continued fraction which expresses $\frac{f'x}{fx}$.}

The fourth section opens with the establishment of two propositions concerning quadratic functions which are made use of in the sequel. Art.~44 contains the proof of a law which, although of extreme simplicity, I do not remember to have seen, and with which I have not found that analysts are familiar: I mean the law of the constancy of signs (as regards the number of positive and negative signs) in any sum of positive and negative squares into which a given quadratic function admits of being transformed by substituting for the variables linear functions of the variables with real coefficients. This constant \emph{number} of positive signs which attaches to a quadratic function under all its transformations, which is a transcendental function of the coefficients invariable for \emph{real} substitutions, may be termed conveniently its \emph{inertia}, until a better word be found. This inertia it is shown in Art.~45, by aid of a theorem identical with one formerly given by M.~Cauchy, is measured by the number of combinations of sign in the series of determinants of which the first is the complete determinant of the function, the second, the determinant when one variable is made zero, the next, the determinant when another variable as well as the first is made zero, and so on, until all the variables are exhausted, and the determinant
\NFolio{S}{435}becomes positive unity. In Art.~46 I give some curious and interesting expressions for the residues and syzygetic multipliers, under the form of determinants, communicated to me by M.~Hermite; and in Art.~47 I show how, by the aid of the generating function which M.~Hermite employs, and of the law of inertia stated at the opening of the section, an \emph{instantaneous} demonstration may be given of the applicability of my formulæ for M.~Sturm's functions for discovering the number of real roots of $fx$, without any reference to the rule of common measure; and moreover, that these formulæ may be indefinitely varied, and give the generating function, out of which they may be evolved, in its most general form. Had the law of inertia been familiar to mathematicians, this constructive and instantaneous method of finding formulæ for determining the number of real roots within prescribed limits would, in all probability, have been discovered long ago, as an obvious consequence of such law. I then proceed in Arts.~48 and 49, to inquire as to the nature of the indications afforded by the successive simplified residues to two general functions $f$ and $\phi$; and I find that the succession of signs of these residues serves to determine the number of roots of $f$ or $\phi$ comprised between given limits, after all pairs of roots of either function contained within the given limits and not separated by roots of the other function have been removed, and the operation, if necessary, repeated \emph{toties quoties} until no two roots of either function are left unseparated by roots of the other; or in other words, until every root finally retained in one function is followed by a root of the other, or else by one of the assigned limits. The system of roots comprised between given limits thus reduced I call the effective scale of intercalations; such a scale may begin with a root of the numerator or of the denominator of $\frac{\phi x}{fx}$; and upon this and the relative magnitudes of the greatest root of $\phi x$ and $fx$ it will depend whether in the series of residues (among which $fx$ and $\phi x$ are for this purpose to be counted) changes will be lost or gained as $x$ passes from positive infinity to negative infinity. In Art.~50 I observe that the theory of real roots of a single function given by M.~Sturm's theorem is a corollary to this theory of the intercalations of real roots of two functions, depending upon the well-known law, that odd groups of the limiting function $f'x$ lie between every two consecutive real roots of $fx$. In Art.~51 I verify the law of reciprocity, already stated to exist between the residues of $fx$ and $\phi x$, by an \emph{à posteriori} method founded on the theory of intercalations. In Arts.~52, 53, 54, I obtain a remarkable rule, founded upon the process of common measure, for finding a superior and inferior limit in an infinite variety of ways to the roots of any given function. This method stands in a singular relation of contrast to those previously known. All previous methods (including those derived through Newton's Rule) proceed upon the idea of treating the function whose roots are to be limited as made up of the \emph{sum} of parts, each of which
\NFolio{S}{436}retains a constant sign for all values of the variable external to the quantities which are to be shown to limit the roots. My method, on the other hand, proceeds upon the idea of treating the function as the product of \emph{factors} retaining a constant sign for such values of the variable. In Art.~55, the concluding article of the fourth section, I point out a conceivable mode in which the theory of intercalations may be extended to systems of three or more functions.

In Section V. Arts.~56, 57, I show how the \emph{total} number of effective intercalations between the roots of two functions of the same degree is given by the \emph{inertia} of that quadratic form which we agreed to term the Bezoutiant to $f$ and $\phi$; and in the following article (58) the result is extended to embrace the case contemplated in M.~Sturm's theorem; that is to say, I show, that on replacing the function of $x$ by a homogeneous function of $x$ and $y$, the Bezoutiant to the two functions, which are respectively the differential derivatives of $f$ with respect to $x$ and with respect to $y$, will serve to determine by its form or \emph{inertia} the total number of \emph{real} roots and of \emph{equal} roots in $f(x)$. The subject is pursued in the following Arts.~59, 60. The concluding portion of this section is devoted to a consideration of the properties of the Bezoutiant under a purely morphological point of view; for this purpose $f$ and $\phi$ are treated as homogeneous functions of two variables $x,y$, instead of being regarded as functions of $x$ alone. In Arts.~61, 62, 63, it is proved that the Bezoutiant is an invariantive function of the functions from which it is derived; and in Art.~64 the important remark is added, that it is an invariant of that particular class to which I have given the name of Combinants, which have the property of remaining unaltered, not only for linear transformations of the variables, but also for linear combinations of the functions containing the variables, possessing thus a character of double invariability. In Arts.~65, 66, I consider the relation of the Bezoutiant to the differential determinant, so called by Jacobi, but which for greater brevity I call the Jacobian. On proper substitutions being made in the Bezoutiant for the $m$ variables which it contains ($m$ being the degree in $x,y$ of $f$ and $\phi$), the Bezoutiant becomes identical with the Jacobian to $f$ and $\phi$; but as it is afterwards shown, this is not a property peculiar to the Bezoutiant; in fact there exists a whole family of quadratic forms of $m$ variables, lineo-linear (like the Bezoutiant) in respect of the coefficients in $f$ and $\phi$, all of which enjoy the same property. The number of individuals of such family must evidently be infinite, because any linear combination of any two of them must possess a similar property; I have discovered, however, that the number of independent forms of this kind is limited, being equal to the number of odd integers not greater than the degree of the two functions $f$ and $\phi$. In Arts.~67 and 68, I give the means of constructing the scale of forms, which I term the constituent or fundamental
\NFolio{S}{437}scale, of which all others of the kind are merely numerico-linear combinations. This scale does not directly include the Bezoutiant within it, and it becomes an object of interest to determine the numbers which connect the Bezoutiant with the fundamental forms; this calculation I have carried on (in Arts.~69, 70, 71) from $m=1$ to $m=6$ inclusive, and added an easy method of continuing indefinitely. In this method the numbers in the linear equation corresponding to any value of $m$ are determined successively, and each made subject to a verification before the next is determined, there being always pairs of equations which ought to bring out the same result for each coefficient.

In the next and concluding Art.~72, I remark upon the different directions in which a generalization may be sought of the subject-matter of the ideas involved in M.~Sturm's theorem, and of which the most promising is, in my opinion, that which leads through the theory of intercalations. Some of the theorems given by me in this paper have been enunciated by me many years ago, but the demonstrations have not been published, nor have they ever before been put together and embodied in that compact and organic order in which they are arranged in this memoir,---the fruit of much thought and patient toil, which I have now the honour of presenting to the Royal Society.

P.S. In a supplemental part to the third section I have given expressions in terms of the roots of $\phi x$ and $fx$ for the \emph{quotients} which arise in developing $\frac{\phi x}{fx}$ under the form of a continued fraction, and some remarkable properties concerning these \emph{quotients}. In a supplemental part to the fourth section I have given an extended theory of my new method of finding limits to the real roots of any algebraical equation. This method, so extended, possesses a marked feature of distinction from all preceding methods used for the same purpose, inasmuch as it admits in every case of the limits being brought up into actual coincidence with the extreme roots, whereas in other methods a wide and arbitrary interval is in general necessarily left between the roots and the limits.

\Cen{\NFolio{S}{438}\scshape Section I.}

\Cen{\emph{On the complete and simplified residues generated in the process of developing under the form of a continued fraction, an ordinary rational algebraical fraction.}}

Art.~1.\quad Let $P$ and $Q$ be two rational integral functions of $x$, and suppose that the process of continued successive division leads to the equations
\[
\left.
\begin{aligned}
P-M_0Q+R_1&=0\\
Q-M_1R_1+R_2&=0\\
R_1-M_2R_2+R_3&=0\\
&\cdots\cdots\cdots\\
&\cdots\cdots\cdots
\end{aligned}
\right\},
\tag{1}
\]
so that
\[
\frac{Q}{P}=\cfrac{1}{M_0-\cfrac{1}{M_1-\cfrac{1}{M_2-\&c.}}}
\tag{2}
\]
which is what I propose to call an improper continued fraction, differing from a proper only in the circumstance of the successive terms being connected by negative instead of positive signs.

$M_0,M_1,M_2$, \&c., $R_1,R_2,R_3$, \&c. are, of course, functions of $x$: the latter we may agree to call the 1st, 2nd, 3rd, \&c. residues (in order to avoid the use of the longer term ``residues with the signs changed''); and by way of distinction from what they become when certain factors are rejected, we may call $R_1,R_2,R_3$, \&c. the complete residues. Each such complete residue will in general be of the form $\frac{N_\iota\rho_\iota}{D_\iota}$, $N_\iota$ and $D_\iota$ being integral functions of the coefficients only of $P$ and $Q$, but $\rho_\iota$ an integral function of these coefficients, and of $x$; $\rho_\iota$ may then be termed the $\iota$th simplified residue, and $\frac{N_\iota}{D_\iota}$ the $\iota$th \emph{allotrious} factor. Suppose $P$ to be of $m$ and $Q$ of $n$ dimensions in $x$, and $m-n=e$, the process of continued division may be so conducted, that all the residues may contain only integer powers of $x$; and we may upon this supposition make $M_0$ of $e$ dimensions, and $M_1,M_2,M_3$, \&c. each of one dimension only in $x$; so that $R_1,R_2,R_3,\ldots$ will be respectively of $(n-1)$, $(n-2)$, $(n-3)$, \&c. dimensions in $x$.

\NFolio{S}{439}$P$ and $Q$ are supposed to be perfectly unrelated, and each the most general function that can be formed of the same degree. From (1) we obtain
\[
\left.
\begin{aligned}
R_1&=M_0Q-P\\
R_2&=M_1R_1-Q\\
&=(M_0M_1-1)Q-M_1P\\
R_3&=(M_0M_1M_2+M_0+M_2)Q-(M_1M_2-1)P\\
\&c.&=\&c.
\end{aligned}
\right\}\Sic{133},
\tag{3}
\]
and in general we shall have
\[
R_\iota=Q_\iota Q+P_\iota P,
\tag{4}
\]
where it is evident that $Q_\iota$ will be of $e+(\iota-1)$, and $P_\iota$ of $(\iota-1)$ dimensions in $x$.

Art.~2.\quad Hence it follows that the ratios $P_\iota:Q_\iota:R_\iota$ may be ascertained by the direct application of the method of indeterminate coefficients, for $Q_\iota$ will contain $e+\iota$, and $P_\iota$ will contain $\iota$ disposable constants, making $e+2\iota$ disposable constants in all. Again, $Q_\iota Q$ and $P_\iota P$ will each rise to the degree $n+e+\iota-1$ in $x$; but their sum $R_\iota$ is to be only of $n-\iota$ dimensions in $x$. Hence we have to make $(n+e+\iota-1)-(n-\iota)$, that is $e+2\iota-1$ quantities (which are linear in respect to the given coefficients in $P$ and $Q$, as well as in respect to the new disposable constants in $P_\iota$ and $Q_\iota$) all vanish, that is to say, there will be $e+2\iota-1$ linear homogeneous equations to be satisfied by means of $e+2\iota$ disposable quantities; the ratios of these latter are, therefore, \emph{determinate}, so that we may write
\[
\left.
\begin{aligned}
P_\iota&=\lambda_\iota(P_\iota)\\
Q_\iota&=\lambda_\iota(Q_\iota)\\
R_\iota&=\lambda_\iota(R_\iota)
\end{aligned}
\right\};
\tag{5}
\]
and when $(P_\iota),(Q_\iota),(R_\iota)$ are taken prime to one another, it is obvious that $(R_\iota)$ will be in all of $e+2\iota$ dimensions in the given coefficients, that is of $\iota$ in respect of the coefficients of $P$, and of $e+\iota$ in respect of those of $Q$; $\lambda_\iota$ will correspond to what I have previously called the allotrious factor; being in fact foreign to the value of $R_\iota$ as determined by means of the equation (4), and arising only from the particular method employed to obtain it through the medium of the system (1): it becomes a matter of some interest and importance to determine the values of this allotrious factor for different values of $\iota$.\footnote{These are identical with what I termed quotients of succession in the \emph{London and Edinburgh Philosophical Magazine} (December, 1839); but by an easily explicable error of inadvertence, the quantities $Q_1,Q_2$, \&c. therein set out are not as they are therein stated to be, the quotients of succession or allotrious factors themselves, but the ratios of each such to the one preceding, if in the series; so that---
\[
Q_1\hbox{ is }\lambda_1,\qquad
Q_2\hbox{ is }\frac{\lambda_2}{\lambda_1},\qquad
Q_3\hbox{ is }\frac{\lambda_3}{\lambda_2},\qquad \&c.\ldots.
\]

This error is corrected by my distinguished friend M.~Sturm (\emph{Liouville's Journal}, t.~\textsc{viii}. 1842, Sur un théorème d'Algèbre de M.~Sylvester), who appears, however, to have overlooked that I was obviously well acquainted with the existence and nature of these factors, and their essential character, of being perfect squares in the case contemplated in his memoir and my own. MM.~Borchardt, Terquem, and other writers, in quoting my formulæ for M.~Sturm's auxiliary functions, have thus been led into the error of alluding to them as completed by M.~Sturm.}

\NFolio{S}{440}Art.~3.\quad This may be done by the following method, which is extremely simple, and would admit of a considerable extension in its applications, were it not beside my immediate purpose to digress from the objects set out in the title to the memoir, by entering upon an investigation of the special or singular cases which may arise in the process of forming the continued fraction, when one or more of the leading coefficients in any of the residues vanish; such an inquiry would require a more general character to be imparted to the values of the quotients and residues than I shall for my present purposes care to suppose.

Let us begin with supposing $e=1$, and write
\[
\left.
\begin{aligned}
f&=ax^n+bx^{n-1}+cx^{n-2}+\&c.\\
\phi&=\alpha x^{n-1}+\beta x^{n-2}+\gamma x^{n-3}+\&c.
\end{aligned}
\right\}.
\tag{6}
\]

Let $\psi$ be the first residue of $\frac{f}{\phi}$, and $\omega$ of $\frac{\phi}{\psi}$, and therefore of $\frac{\phi}{\alpha^2\psi}$, so that $\omega$ is the second residue of $\frac{f}{\phi}$.

Let $\omega=\lambda(\omega)$, $\omega$ being entirely integer, and $\lambda$ a function of the coefficients in $f$ and $\phi$. If we make $\lambda=\frac{N}{D}$, $N$ and $D$ being integer functions, $D$ will evidently be $L^2$, where $L$ denotes the first coefficient in the simplified residue $\alpha^2\psi$, and is evidently of two dimensions in $\alpha,\beta$, \&c., and of one in $a,b$, \&c.; $D\omega$ is therefore of $2\times2+1$, that is five dimensions in $\alpha,\beta$, \&c., and of two dimensions in $a,b$, \&c.; but $\omega$ (by virtue of what has been observed of the equations in system (5)) is of three dimensions in $\alpha,\beta$, \&c., and of two in $a,b$, \&c. Hence $N$ is of two dimensions in $\alpha,\beta$, \&c., and of none in $a,b$, \&c. This enables us at once to perceive that $N=\alpha^2$.
\[
\left.
\begin{aligned}
&\hbox{For }\psi\hbox{ is of the form }f-(px+q)\phi,\\
&\hbox{and }\omega\hbox{ is of the form }\phi-(p'x+q')\psi
\end{aligned}
\right\};
\tag{7}
\]
\NFolio{S}{441}but $N=0$ makes $\omega$ vanish, and therefore, upon this supposition, $f$ and $\phi$ would appear to have a common algebraical factor $\psi$, that is to say, $N$ vanishing would appear to imply that the resultant of $f$ and $\phi$ must vanish, so that $N$ would appear to be contained as a factor in this general resultant, which latter is, however, clearly indecomposable into factors---a seeming paradox---the solution of which must be sought for in the fact, that the equation $N=0$ is \emph{incompatible} with the existence of the usual equations (7) connecting $f,\phi,\psi$ and $\omega$: but this failure of the existence of the equations (7) (bearing in mind that $N$ has been shown to be a function only of the set of coefficients $\alpha,\beta,\&c.$), can only happen by reason of $\alpha$ vanishing whenever $N$ vanishes; $\alpha$ must therefore be a root of $N$, or which is the same thing, $N$ a power of $\alpha$ and hence $N=\alpha^2$.

The same result may be obtained \emph{à posteriori} by actually performing the successive divisions; if the coefficients of any dividend be $a,b,c,d,\&c.$, and of the divisor $\alpha,\beta,\gamma,\delta,\&c.$, the first remainder, forming the second divisor, will be easily seen to have for its coefficients---
\[
\frac1{\alpha^2}
\sdet{a&b&c\\0&\alpha&\beta\\ \alpha&\beta&\gamma},
\quad
\frac1{\alpha^2}
\sdet{a&b&d\\0&\alpha&\beta\\ \alpha&\beta&\delta}\Sic{134},
\quad
\frac1{\alpha^2}
\sdet{a&b&e\\0&\alpha&\beta\\ \alpha&\beta&\epsilon}
\quad\&c.
\]

Hence the coefficients in the next remainder (making
$\sdet{a&b&c\\0&\alpha&\beta\\ \alpha&\beta&\gamma}=m$)
will be each of the form of the compound determinant,---
\[
\frac1{m^2}
\left|\begin{array}{ccc}
\alpha&\beta&\gamma\\[0.3em]
0&
\sdet{a&b&c\\0&\alpha&\beta\\ \alpha&\beta&\gamma}&
\sdet{a&b&d\\0&\alpha&\gamma\\ \alpha&\beta&\delta}\\[1.1em]
\sdet{a&b&c\\0&\alpha&\beta\\ \alpha&\beta&\gamma}&
\sdet{a&b&d\\0&\alpha&\gamma\\ \alpha&\beta&\delta}&
\sdet{a&b&e\\0&\alpha&\delta\\ \alpha&\beta&\epsilon}
\end{array}\right|.
\]

The compound determinant above written will be the first coefficient in the remainder under consideration; the subsequent coefficients will be represented by writing $f,\phi;\ g,\gamma,\&c.$, respectively in lieu of $e,\epsilon$. Omitting the common multiplier $\frac1{m^2}$, the determinant above written is equal to
\NFolio{S}{442}\[
\begin{aligned}
&\alpha\left\{
\sdet{a&b&c\\0&\alpha&\beta\\ \alpha&\beta&\gamma}\times
\sdet{a&b&e\\0&\alpha&\delta\\ \alpha&\beta&\epsilon}
-
\sdet{a&b&d\\0&\alpha&\gamma\\ \alpha&\beta&\delta}\times
\sdet{a&b&d\\0&\alpha&\gamma\\ \alpha&\beta&\delta}
\right\}\\
&\quad+
\sdet{a&b&c\\0&\alpha&\beta\\ \alpha&\beta&\gamma}\times
\left\{
\beta\sdet{a&b&d\\0&\alpha&\gamma\\ \alpha&\beta&\delta}
-\gamma\sdet{a&b&c\\0&\alpha&\beta\\ \alpha&\beta&\gamma}
\right\}.
\end{aligned}
\]
The last written pair of terms are together equal to
\[
\sdet{a&b&c\\0&\alpha&\beta\\ \alpha&\beta&\gamma}
\times\{-d\beta\alpha^2+c\gamma\alpha^2+a\alpha(\beta\delta-\gamma^2)\},
\]
which is of the form $\alpha^2A-a^2\beta^2(\beta\delta-\gamma^2)\alpha$; and the sum of the first written pair is of the form $\alpha^2B+(a\beta^2\,a\beta\delta-a\gamma\beta\,a\gamma\beta)\alpha$. Hence the entire determinant is of the form $\alpha^2(A+B)$, showing that $\alpha^2$ will enter as a factor into this and every subsequent coefficient in the second remainder, as previously demonstrated above.

It may, moreover, be noticed, that this remainder, when $\alpha^2$ has been expelled, will for general values of the coefficients be numerically as well as literally in its lowest terms, as evinced by the fact that there exist terms (for example $\alpha a^2\gamma\epsilon$) having $\pm1$ for their numerical part. The same explicit method might be applied to show, that if the first divisor were $e$ degrees instead of being only one degree in $x$ lower than the first dividend, $\alpha^{e+1}$ would be contained in every term of the second residue: the difficulty, however, of the proof by this method augments with the value of $e$; but the same result springs as an immediate consequence from the method first given, which remains good \emph{mutatis mutandis} for the general case, as may easily be verified by the reader. Applying now this result to the functions $P$ and $Q$, supposed to be of the respective degrees $n$ and $n-e$ in $x$, and calling the coefficients of the leading terms in the successive simplified residues $\alpha_1,\alpha_2,\alpha_3,\&c.$, and denoting by $\alpha$ the leading coefficient in $Q$, and as before denoting the successive allotrious factors by $\lambda_1,\lambda_2,\&c.$, it will readily be seen that
\[
\lambda_1=\frac1{\alpha^{e+1}},\quad
\lambda_2\lambda_1=\frac1{\alpha_1^2},\quad
\lambda_3\lambda_2=\frac1{\alpha_2^2},\quad
\lambda_4\lambda_3=\frac1{\alpha_3^2},\quad\&c.,
\]
that is
\[
\lambda_1=\frac1{\alpha^{e+1}},\qquad
\lambda_2=\frac{\alpha^{e+1}}{\alpha_1^2},\qquad
\lambda_3=\frac{\alpha_1^2}{\alpha^{e+1}\alpha_2^2},\qquad
\lambda_4=\frac{\alpha^{e+1}\alpha_2^2}{\alpha_1^2\alpha_3^2},
\]
and in general
\[
\left.
\begin{aligned}
\lambda_{2m+1}&=\frac1{\alpha^{e+1}}\,
\frac{\alpha_1^2\alpha_3^2\cdots\alpha_{2m-1}^2}{\alpha_2^2\alpha_4^2\cdots\alpha_{2m}^2}\\
\lambda_{2m}&=\alpha^{e+1}\,
\frac{1\cdot\alpha_2^2\alpha_4^2\cdots\alpha_{2m-2}^2}{\alpha_1^2\alpha_3^2\alpha_5^2\cdots\alpha_{2m-1}^2}
\end{aligned}
\right\}.
\tag{8}
\]

\NFolio{S}{443}Art.~4.\quad Strictly speaking, we have not yet fully demonstrated that the complete allotrious factors are represented by the values above given for $\lambda$, but only that these latter are contained as factors in the allotrious factors; we must further prove that there exist no other such factors. This may be shown as follows: it is obvious from the nature of the process that the complete residues will always remain of one dimension in respect of the given coefficients, that is, first of one dimension in the set $a,b,c,\&c.$, and of zero dimensions in $\alpha,\beta,\gamma,\&c.$; then conversely, of one dimension in $\alpha,\beta,\gamma,\&c.$, and of zero dimensions in $a,b,c,\&c.$, and so on, the residues being evidently required to conform in their dimensions to those of the first dividend and the first divisor alternately. These coefficients then are always of unit dimensions in respect to the given coefficients; whereas it has been shown (Art. 2) that the simplified residues in respect to these coefficients are successively of the dimensions $2+e,\ 4+e,\ 6+e,\&c.$

Let the complete residue corresponding to $\lambda_{2m}$ be $M\lambda_{2m}\alpha_{2m}$, that is
\[
M\,\frac{\alpha^{e+1}}{\alpha_1^2}\frac{\alpha_2^2}{\alpha_3^2}\frac{\alpha_4^2}{\alpha_5^2}\cdots
\frac{\alpha_{2m-2}^2}{\alpha_{2m-1}^2}\alpha_{2m},
\]
or say $ML$; in passing from $\alpha_{2q}$ to $\alpha_{2q+1}$ the dimensions rise 2 units for all values of $q$ except zero, and when $q=0$ the dimensions increase \emph{per saltum} from 1 to $2+e$; hence the total dimensions of $L$ in the joint coefficients will be
\[
\{(e+1)-2(e+2)\}-4(m-1)+4m+e=1,
\]
and therefore $M$ is of zero dimensions, and $\lambda_{2m}$ is the complete allotrious factor. In like manner if the complete residue corresponding to $\lambda_{2m+1}$ be $M\lambda_{2m+1}\alpha_{2m+1}$, that is
\[
M\,\frac1{\alpha^{e+1}}\frac{\alpha_1^2}{\alpha_2^2}\frac{\alpha_3^2}{\alpha_4^2}\cdots
\frac{\alpha_{2m-1}^2}{\alpha_{2m}^2}\alpha_{2m+1},
\]
or say $ML$, the dimensions of $L$ will be
\[
-(e+1)-4m+\{e+2(2m+1)\},\quad\hbox{that is, }1,
\]
and hence, as in the preceding case, $M$ is of zero dimensions, and $\lambda_{2m+1}$ is the complete allotrious factor.

Art.~5.\quad I proceed to show how the simplified residues may be most conveniently obtained by a direct process, identical with that which comes into operation in applying to the two given functions of $x$ the method familiarly known under the name of Bezout's abridged method of elimination. Let us call the two given functions $U$ and $V$, and commence with the case where $U$ and $V$ are of equal dimensions $(n)$ in $x$. The simplified $\iota$th residue will then be a function of $n-\iota$ dimensions in $x$, and of $\iota$ dimensions in respect of each given set of coefficients, and may be taken equal to $V_\iota U+U_\iota V$, where $V_\iota$ and $U_\iota$ are each of $(\iota-1)$ dimensions in $x$.

\NFolio{S}{444}Let
\[
U=a_0x^n+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_n,
\]
\[
V=b_0x^n+b_1x^{n-1}+b_2x^{n-2}+\cdots+b_n;
\]
we may write in general, $m$ being taken any positive integer not exceeding $n$,
\[
\begin{aligned}
U&=(a_0x^m+a_1x^{m-1}+\cdots+a_m)x^{n-m}
 +(a_{m+1}x^{n-m-1}+a_{m+2}x^{n-m-2}+\cdots+a_n),\\
V&=(b_0x^m+b_1x^{m-1}+\cdots+b_m)x^{n-m}
 +(b_{m+1}x^{n-m-1}+b_{m+2}x^{n-m-2}+\cdots+b_n).
\end{aligned}
\]
Hence
\[
\begin{aligned}
&(b_0x^m+b_1x^{m-1}+\cdots+b_m)U
 -(a_0x^m+a_1x^{m-1}+\cdots+a_m)V\\
&\qquad = {}_mK_1x^{n-1}+{}_mK_2x^{n-2}+{}_mK_3x^{n-3}+\cdots+{}_mK_n,
\end{aligned}
\tag{9}
\]
where if we use $(r,s)$ to denote $a_rb_s-a_sb_r$ for all values of $r$ and $s$, we have
\[
{}_mK_1=(0,m+1),\quad
{}_mK_2=(0,m+2)+(1,m+1),
\]
\[
{}_mK_3=(0,m+3)+(1,m+2)+(2,m+1),
\]
and in general ${}_mK_i=\Sigma(r,s)$, the values of $r$ and $s$ admissible within the sign of summation being subject to the two conditions, one the equality $r+s=m+i$, the other the inequality \emph{$r$ less than $i$}. By giving to $m$ all the different values from 0 to $m-1$ in succession, and calling
\[
b_0x^m+b_1x^{m-1}+\cdots+b_m,\qquad
a_0x^m+a_1x^{m-1}+\cdots+a_m
\]
respectively $Q_m$ and $P_m$, we have
\[
\left.
\begin{aligned}
Q_0U-P_0V&=K_1x^{n-1}+K_2x^{n-2}+\cdots+K_n\\
Q_1U-P_1V&={}_1K_1x^{n-1}+{}_1K_2x^{n-2}+\cdots+{}_1K_n\\
Q_2U-P_2V&={}_2K_1x^{n-1}+{}_2K_2x^{n-2}+\cdots+{}_2K_n\\
&\cdots\cdots\cdots\cdots\\
Q_{n-1}U-P_{n-1}V&={}_{n-1}K_1x^{n-1}+{}_{n-1}K_2x^{n-2}+\cdots+{}_{n-1}K_n
\end{aligned}
\right\}.
\tag{10}
\]
The right-hand members of these $n$ equations I shall henceforth term the Bezoutians to $U$ and $V$.

The determinant formed by arranging in a square the $n$ sets of coefficients of the $n$ Bezoutians, and which I shall term the Bezoutian matrix, gives, as is well known, the Resultant (meaning thereby the Result in its simplest form of eliminating the variables out) of $U$ and $V$.

Eliminating dialytically, first $x^{n-1}$ between the first and second, then $x^{n-1}$ and $x^{n-2}$ between the first, second and third, and so on, and finally, all the powers of $x$ between the first, second, third, \ldots $n$th of these Bezoutians, and repeating the first of them, we obtain a derived set of $n$ equations, the right-hand members of which I shall term the secondary Bezoutians to $U$ and $V$, this secondary system of equations being
\NFolio{S}{445}\[
\left.
\begin{aligned}
&Q_0U-P_0V=K_1x^{n-1}+K_2x^{n-2}+K_3x^{n-3}+\cdots+K_n\\
&({}_1K_1Q_0-K_1Q_1)U-({}_1K_1P_0-K_1P_1)V=L_1x^{n-2}+L_2x^{n-3}+\cdots+L_{n-1}\\
&\{({}_1K_1{}_2K_2-{}_2K_1{}_1K_2)Q_0+({}_2K_1K_2-K_1{}_2K_2)Q_1+(K_1{}_1K_2-{}_1K_1{}_1K_2)Q_2\}U\\
&-\{({}_1K_1{}_2K_2-{}_2K_1{}_1K_2)P_0+({}_2K_1K_2-K_1{}_2K_2)P_1+(K_1{}_1K_2-{}_1K_1{}_1K_2)P_2\}V\\
&=M_1x^{n-3}+M_2x^{n-4}+\cdots+M_{n-2}\\
&\&c.=\&c.
\end{aligned}
\right\}
\tag{11}\Sic{135}
\]
And we can now already without difficulty establish the important proposition, that the successive simplified residues to $\frac{U}{V}$, expanded under the form of an improper continued fraction, abstracting from the algebraical sign (the correctness of which also will be established subsequently), will be represented by the $n$ successive \emph{Secondary Bezoutians} to the system $U,V$.

For if we write the system of equations (11) under the general form
\[
\vartheta_\iota U-H_\iota V=A_\iota x^{n-\iota}+B_\iota x^{n-\iota-1}+\&c.,
\]
the degree of $\vartheta_\iota$ and $H_\iota$ in $x$ will be that of $Q_{\iota-1}$ and $P_{\iota-1}$, that is $\iota-1$; and the dimensions of $A_\iota,B_\iota,\&c.$, in respect of each set of coefficients is evidently $\iota$; consequently, by virtue of Art. 2, $A_\iota x^{n-1}+B_\iota x^{n-2}+\&c.$\Sic{136}, which is the $\iota$th Bezoutian, will (saving at least a numerical factor of a magnitude and algebraical sign to be determined, but which, when proper conventions are made, will be subsequently proved to be $+1$) represent the $\iota$th simplified residue to $\frac{U}{V}$,\footnote{$V$ is supposed to be taken as the first divisor, and the term residue is used, as hitherto in this paper, throughout in the sense appertaining to the expansion conducted, so as to lead to an \emph{improper} continued fraction, in that sense, in fact, in which it would, more strictly speaking, be entitled to the appellation of \emph{excess} rather than that of \emph{residue}.} as was to be shown.

Art.~6.\quad More generally, suppose $U$ and $V$ to be respectively of $n+e$ and $n$ dimensions in $x$.

Let
\[
U=a_0x^{n+e}+a_1x^{n+e-1}+a_2x^{n+e-2}+\&c.
\qquad
V=b_0x^n+b_1x^{n-1}+\&c.
\]
Making
\[
\begin{aligned}
U&=(a_0x^{e+m}+a_1x^{e+m-1}+\&c.+a_{e+m})x^{n-m}\\
&\quad +(a_{e+m+1}x^{n-m-1}+\&c.+a_{n+e}),\\
V&=(b_0x^m+b_1x^{m-1}+\cdots+b_m)x^{n-m}
 +(b_{m+1}x^{n-m-1}+\&c.+b_n),
\end{aligned}
\]
we obtain the equation
\[
Q_mU-P_{e+m}V={}_mK_1x^{n+e-1}+{}_mK_2x^{n+e-2}+\&c.+{}_mK_{n+e},
\tag{12}
\]
\NFolio{S}{446}where
\[
Q_m=(b_0x^m+\cdots+b_m),\qquad
P_{e+m}=(a_0x^{e+m}+\cdots+a_{e+m});
\]
\[
\begin{aligned}
{}_mK_1&=a_0b_{m+1};\\
{}_mK_2&=a_0b_{m+2}+a_1b_{m+1};\quad \cdots\\
{}_mK_e&=a_0b_{m+e}+a_1b_{m+e-1}+\&c.+a_eb_m;\\
{}_mK_{e+1}&=a_0b_{m+e+1}+\&c.+a_{e+1}b_m-a_{e+m+1}b_0;\quad \&c.=\&c.
\end{aligned}
\]
By giving to $m$ every integer value from 0 to $(n-1)$ inclusive, we thus obtain $n$ equations of the form of (12), each of the degree $n+e-1$ in $x$, and of one dimension in regard to each set of coefficients.

In addition to these equations we have the $e$ equations of the form
\[
x^\mu V=b_0x^{n+\mu}+b_1x^{n+\mu-1}+\&c.+b_nx^\mu,
\tag{13}
\]
in which $\mu$ may be made to assume every value from 0 to $(e-1)$ inclusive, and the right-hand side of the equation for all such values of $\mu$ will remain of a degree in $x$ not exceeding $n+e-1$, the degree of the equations of the system above described. There will thus be $e$ equations in which only the $(b)$ set of coefficients appear, and $n$ equations containing in every term one coefficient out of each of the two sets.

The total number of equations is of course $n+e$. Between the $e$ equations of the second system (13) and the $r$ occurring first in order of the first system (12), we may eliminate dialytically the $e+r-1$ highest powers of $x$, and there will thus arise an equation of the form
\[
\theta_{r-1}U-\omega_{e+r-1}V
=Lx^{n-r}+L'x^{n-r-1}+\&c.+(L),
\tag{14}
\]
where $\theta_{r-1}$ and $\omega_{e+r-1}$ are respectively of the degrees $r-1$ and $e+r-1$ in $x$, and $L,L'\ldots(L)$ are of $r$ dimensions in the $(a)$ set, and of $(e+r)$ dimensions in the $(b)$ set of coefficients, and consequently $Lx^{n-1}+L'x^{n-r-1}+\cdots+(L)$\Sic{137} must satisfy the conditions necessary and sufficient to prove its being (to a numerical factor \emph{près}) a simplified residue to $(U,V)$.

Thus suppose
\[
U=a_0x^4+a_1x^3+a_2x^2+a_3x+a_4,\qquad
V=b_0x^2+b_1x+b_2.
\]
Then, corresponding to the system of which equation (13) is the type, we have
\[
V=b_0x^2+b_1x+b_2,\qquad
xV=b_0x^3+b_1x^2+b_2x.
\]
Again, to form the system of which equation (12) is the type, we write
\[
\begin{aligned}
b_0U-(a_0x^2+a_1x+a_2)V
&=b_0(a_3x+a_4)-(a_0x^2+a_1x+a_2)(b_1x+b_2)\\
&=-a_0b_1x^3-(a_0b_2+a_1b_1)x^2\\
&\quad +(b_0a_3-a_1b_2-a_2b_1)x+(b_0a_4-a_2b_2),\\
(b_0x+b_1)U-(a_0x^3+a_1x^2+a_2x+a_3)V
&=(b_0x+b_1)a_4-(a_0x^3+a_1x^2+a_2x+a_3)b_2\\
&=-a_0b_2x^3-a_1b_2x^2\\
&\quad +(b_0a_4-a_2b_2)x+(b_1a_4-b_2a_3).
\end{aligned}
\]
\NFolio{S}{447}Combining the two equations of the first system with the first of the second system, we obtain the first simplified residue $Lx+L'$, where
\[
-L=
\left|
\begin{array}{ccc}
0&b_0&b_1\\
b_0&b_1&b_2\\
a_0b_1&a_0b_2+a_1b_1&a_1b_2+a_2b_1-b_0a_3
\end{array}\right|
\]
and
\[
L'=
\left|\begin{array}{ccc}
0&b_0&b_2\\
b_0&b_1&0\\
a_0b_1&a_0b_2+a_1b_1&a_2b_2-b_0a_4
\end{array}\right|.
\]
By again combining the two equations of the first system with both of the second system, we have the determinant
\[
R=\left|\begin{array}{cccc}
0&b_0&b_1&b_2\\
b_0&b_1&b_2&0\\
a_0b_1&a_0b_2+a_1b_1&a_1b_2+a_2b_1-b_1a_3&a_2b_2-b_0a_4\\
a_0b_2&a_1b_2&a_2b_2-b_0a_4&a_0b_2-a_4b_1
\end{array}\right|\Sic{138}\Sic{139}
\]
which is the last simplified residue, or in other terms, the resultant to the system $U,V$.

Art.~7.\quad It is most important to observe that the Bezoutian matrix to two functions of the same degree $(n)$ is a symmetrical matrix, the terms similarly disposed in respect to one of the diagonals being equal.

Thus retaining the notation of Art. 5, so that
\[
\begin{array}{lll}
(0,1)=a\beta-b\alpha, &(1,2)=b\gamma-c\beta, &(2,3)=c\delta-d\gamma,\\
(0,2)=a\gamma-c\alpha, &(1,3)=b\delta-d\beta, &\&c.\\
(0,3)=a\delta-d\alpha, &\&c.&\\
\&c.&&
\end{array}
\]
when $n=1$ the Bezoutian matrix consists of a single term $(0,1)$; when $n=2$, it becomes
\[
%
\right)\Sic{140}&(3,5)\\
(0,5)&(1,5)&(2,5)&(3,5)&(4,5),
\end{array}
\]
and so forth. Every such square it is apparent may be conceived as a sort of sloped pyramid, formed by the successive superposition of square layers, which layers possess not merely a simple symmetry about a diagonal (such as is proper to a \emph{multiplication} table), but the higher symmetry (such as exists in an \emph{addition} table), evinced in all the terms in any line of terms parallel to the diagonal transverse to the axis of symmetry being alike.\footnote{A square arrangement having this kind of symmetry, namely, such as obtains in the so-called Pythagorean addition table as distinguished from that which obtains in the multiplication table, may be universally called Persymmetric.} Thus for $n=5$, the three layers or stages in question will be seen to be, the first---
\[
\begin{array}{ccccc}
(0,1)&(0,2)&(0,3)&(0,4)&(0,5)\\
(0,2)&(0,3)&(0,4)&(0,5)&(1,5)\\
(0,3)&(0,4)&(0,5)&(1,5)&(2,5)\\
(0,4)&(0,5)&(1,5)&(2,5)&(3,5)\\
(0,5)&(1,5)&(2,5)&(3,5)&(4,5);
\end{array}
\]
\NFolio{S}{449}the second---
\[
\begin{array}{ccc}
(1,2)&(1,3)&(1,4)\\
(1,3)&(1,4)&(2,4)\\
(1,4)&(2,4)&(3,4);
\end{array}
\]
and the third---
\[
(2,3).
\]
In general, when $n$ is odd, say $2p+1$, the pyramid will end with a single term $(p,(p+1))$, and when even, as $2p$, with a square of four terms,
\[
((p-2),(p-1)),\quad ((p-2),p)
\]
\[
((p-2),p),\quad ((p-1),p).
\]
Each stage may be considered as consisting of three parts, a diagonal set of equal terms transverse to the axis of symmetry, and two triangular wings, one to the left, and the other to the right of this diagonal; the terms in each such diagonal for the respective stages will be
\[
(0,n),\quad (1,n-1),\quad (2,(n-2))\ldots(p,(p+1)),
\]
$p$ being $\frac{n}{2}-1$ when $n$ is even, and $\frac{n-1}{2}$ when $n$ is odd.

If we change the order of the coefficients in each of the two given functions, it will be seen that the only effect will be to make the left and right triangular wings to change places, the diagonals in each stage remaining unaltered. The mode of forming these triangles is an operation of the most simple and mechanical nature, too obvious to need to be further insisted on here.

Art.~8.\quad When we are dealing with two functions of unequal degrees, $n$ and $n+e$, we can still form a square matrix with the coefficients of the two systems of $e$ and $n$ equations respectively, but this will no longer be symmetrical about a diagonal; it is obvious, however, that if we treat the function of the lower degree, as if it were of the same degree as the other function, which we may do by filling up the vacant places with terms affected with zero coefficients, the symmetry will be recovered; and it is somewhat important (as will appear hereafter) to compare the values of the Bezoutian secondaries as obtained, first in their simplest form by treating each of the two functions as complete in itself, and secondly, as they come out, when that of the functions which is of the lower degree is looked upon as a defective form of a function of the same degree as the other. A single example will suffice to make the nature of the relation between the two sets of results apparent.

Take
\[
fx=ax^4+bx^3+cx^2+dx+e,
\qquad
\phi x=0x^4+0x^3+\gamma x^2+\delta x+\epsilon.
\]

\NFolio{S}{450}The general method of Art. 7 then gives for the Bezoutian matrix
\[
\begin{array}{cccc}
0&a\gamma&a\delta&a\epsilon\\
a\gamma&\left(\begin{array}{c}a\delta\\+\\b\gamma\end{array}\right)&
\left(\begin{array}{c}a\epsilon\\+\\b\delta\end{array}\right)&b\epsilon\\
a\delta&\left(\begin{array}{c}a\epsilon\\+\\b\delta\end{array}\right)&
\left(\begin{array}{c}b\epsilon\\+\\c\delta-d\gamma\end{array}\right)&c\epsilon-e\gamma\\
a\epsilon&b\epsilon&c\epsilon-e\gamma&d\epsilon-e\delta.
\end{array}
\]
\par We shall not affect the value either of the complete determinant, or of any of the minor determinants appertaining to the above matrix, by subtracting the first line of terms, each increased in the ratio of $b:a$, from the second line of terms respectively; the matrix so modified becomes
\[
\begin{array}{cccc}
0&a\gamma&a\delta&a\epsilon\\
a\gamma&a\delta&a\epsilon&0\\
a\delta&a\epsilon+b\delta&\left(\begin{array}{c}b\epsilon\\+\\c\delta-d\gamma\end{array}\right)&c\epsilon-e\gamma\\
a\epsilon&b\epsilon&c\epsilon-e\gamma&d\epsilon-e\delta.
\end{array}
\]
\par Again, adopting the method of Art. 6, we should obtain the matrix
\[
\begin{array}{cccc}
0&\gamma&\delta&\epsilon\\
\gamma&\delta&\epsilon&0\\
\delta&a\epsilon-b\delta\Sic{141}&\left(\begin{array}{c}b\epsilon\\+\\c\delta-d\gamma\end{array}\right)&c\epsilon-e\gamma\\
a\epsilon&b\epsilon&c\epsilon-e\gamma&d\epsilon-e\delta.
\end{array}
\]
\par Hence it is apparent that the secondary Bezoutians obtained by the symmetrizing method will differ from those obtained by the unsymmetrical method by a constant factor $a^2$; and so in general it may readily be shown that the secondary Bezoutians, by the use of the symmetrizing method, will each become affected with a constant irrelevant factor $a^\omega$, where $\omega$ is the difference of the degrees of the two functions, and $a$ the leading coefficient of the higher one of the two. When $a$ is taken unity, the Bezoutian secondaries, as obtained by either method, will of course be identical.

Art.~9.\quad There is another method\footnote{Originally given by myself in the \emph{London and Edinburgh Philosophical Magazine}, as long ago as 1839 or 1840; and some years subsequently in unconsciousness of that fact, reproduced by my friend Mr Cayley, to whom the method is sometimes erroneously ascribed, and who arrived at the same equations by an entirely different circle of reasoning.} of obtaining the simplified residues to any two functions $U$ and $V$ of the degrees $n$ and $n+e$ respectively, which,
\NFolio{S}{451}although less elegant, ought not to be passed over in silence. This method consists in forming the identical equations (of which for greater brevity the right-hand members are suppressed)
\[
\begin{array}{rl}
V&=\&c.\\
xV&=\&c.\\
\vdots&\\
x^{e-1}V&=\&c.\\
U&=\&c.\\
x^eV&=\&c.\\
xU&=\&c.\\
x^{e+1}V&=\&c.\\
x^2U&=\&c.\\
x^{e+2}V&=\&c.\\
\&c.&=\&c.\\
x^{n-1}U&=\&c.\\
x^{e+n-1}V&=\&c.
\end{array}
\]

If we equate the right-hand members of $(e+2\iota)$ of the above equations to zero, and then eliminate dialytically the several powers of $x$ from $x^{n+e+\iota-1}$ to $x^{n-\iota+1}$ (both inclusive), the result of this process will evidently be of $(e+\iota)$ dimensions in respect of the coefficients in $V$, of $\iota$ dimensions in respect of the coefficients in $U$ and of the degree $x^{n-\iota}$ in $x$; it will also be of the form
\[
(A+Bx+\cdots+Lx^{e-1}\Sic{142})U+(F+Gx+\cdots+Qx^{e+\iota-1})V,
\]
and by virtue of Art. 2, must consequently be the $\iota$th simplified residue to the system $U,V$.

Art.~10.\quad The most general view of the subject of expansion by the method of continued division, consists in treating the process as having reference solely to the two systems of coefficients in $U$ and $V$, which themselves are to be regarded in the light of generating functions. To carry out this conception, we ought to write
\[
U=a_0+a_1y+a_2y^2+a_3y^3+\&c.\ ad\ inf.
\]
\[
V=b_0+b_1y+b_2y^2+b_3y^3+\&c.\ ad\ inf.,
\]
and might then suppose the process of successive division applied to $U$ and $V$, so as to obtain the successive equations
\[
\begin{aligned}
U-M_1V+R_1&=0,\\
V-M_2R_1+R_2&=0,\\
R_1-M_3R_2+R_3&=0,\\
&\&c.\quad\&c.,
\end{aligned}
\]
\NFolio{S}{452}$M_1,M_2,M_3,\&c.$ being each severally of any degree whatever in $y$, and in general the degree of $y$ in $M_\iota$ being any given arbitrary function $\phi(\iota)$ of $\iota$. The values of the coefficients of the residues $R_1,R_2,R_3\ldots$, or of these forms simplified by the rejection of detachable factors, become then the distinct object of the inquiry, and will, of course, depend only upon the coefficients in $U$ and $V$ and the nature of the arbitrary continuous or discontinuous function $\phi(\iota)$, which regulates the number of \emph{steps} through which each successive process of division is to be pursued. Following out this idea in a particular case, if we again reduce our two initial functions to the forms previously employed, and write
\[
U=a_0x^n+a_1x^{n-1}+\&c.
\qquad
V=b_0x^n+b_1x^{n-1}+\&c.;
\]
and if, instead of making, according to the more usual course of proceeding, the divisions proceed first through one step and ever after through two steps at a time, which is tantamount to making $\phi1=1$, $\phi(1+\omega)=2$, we push each division through one step only at a time, and no more (so that in fact $\phi(\iota)$ is always 1), we shall have
\[
\begin{aligned}
U-m_1V+R_1&=0,\\
V-m_2xR_1+R_2&=0,\\
R_1-m_3R_2+R_3&=0,\\
R_2-m_4xR_3+R_4&=0,\\
&\&c.\quad\&c.,
\end{aligned}
\]
$m_1,m_2,m_3,\&c.$ being functions of the coefficients only of $U$ and $V$; and it is not without interest to observe (which is capable of an easy demonstration) that the simplified residues contained in $R_1,R_2,\&c.$, found according to this mode of development, will be the successive dialytic resultants obtained by eliminating the $(\iota-1)$th highest powers of $x$ between the $\iota$ first of the system of annexed equations (supposed to be expressed in terms of $x$)
\[
\begin{array}{rcl}
U&=&0,\\
V&=&0,\\
xU&=&0,\\
xV&=&0,\\
x^2U&=&0,\\
x^2V&=&0,\\
\&c.&=&\&c.\\
x^{n-1}U&=&0,\\
x^{n-1}V&=&0.
\end{array}
\]
\NFolio{S}{453}If we combine together $2i+1$ of the above equations, the highest power of $x$ entering on the left-hand side will be $x^{n+i}$, and we shall be able to eliminate $2i$ of these factors, leaving $x^{n-i}$ the highest power remaining uneliminated. If we take $2i$, that is $i$ pairs of the equations, the highest power of $x$ appearing in any of them will be $x^{n+i-1}$, and we shall be able to eliminate between them so as still to leave $x^{n+i-1-(2i-1)}$, that is $x^{n-i}$ as before, the highest power of $x$ remaining uneliminated; and it will be readily seen that such of the simplified residues corresponding to this mode of development as occupy the odd places in the series of such residues, will be identical with the successive simplified residues resulting from the ordinary mode of developing $\frac{U}{V}$ under the form of a continued fraction.

Art.~11.\quad It has been shown that the simplified residues of $fx$ and $\phi x$ resulting from the process of continued division are identical in point of form with the secondary Bezoutians of these functions, but it remains to assign the numerical relations between any such residue and the corresponding secondary.

To determine this numerical relation, it will of course be sufficient to compare the magnitude of the coefficient of any one power of $x$ in the one, with that of the same power in the other; and for this purpose I shall make choice of the leading coefficients in each. In what follows, and throughout this paper, it will always be understood that in calculating the determinant corresponding to any square the product of the terms situated in the diagonal descending from left to right will always be taken with the positive sign, which convention will serve to determine the sign of all the other products entering into such determinant. Now adopting the umbral notation for determinants,\footnote{See \emph{London and Edinburgh Philosophical Magazine}, April 1851.} we have, by virtue of a much more general theorem for compound determinants, the following identical equation:---
\[
\binom{a_1a_2a_3\ldots a_{m-1}}{\alpha_1\alpha_2\alpha_3\ldots\alpha_{m-1}}
\times
\binom{a_1a_2a_3\ldots a_{m+1}}{\alpha_1\alpha_2\alpha_3\ldots\alpha_{m+1}}
\]
\[
=
\binom{a_1a_2a_3\ldots a_{m-1}a_m}{\alpha_1\alpha_2\alpha_3\ldots\alpha_{m-1}\alpha_m}
\times
\binom{a_1a_2\ldots a_{m-1}a_{m+1}}{\alpha_1\alpha_2\ldots\alpha_{m-1}\alpha_{m+1}}
-
\binom{a_1a_2a_3\ldots a_{m-1}a_m}{\alpha_1\alpha_2\alpha_3\ldots\alpha_{m-1}\alpha_{m+1}}
\times
\binom{a_1a_2\ldots a_{m-1}a_{m+1}}{\alpha_1\alpha_2\ldots\alpha_{m-1}\alpha_m},
\]
and consequently
\[
\binom{a_1a_2a_3\ldots a_{m-1}}{\alpha_1\alpha_2\alpha_3\ldots\alpha_{m-1}}
\times
\binom{a_1a_2a_3\ldots a_{m-1}a_ma_{m+1}}{\alpha_1\alpha_2\alpha_3\ldots\alpha_{m-1}a_ma_{m+1}}
\]
\[
=
\binom{a_1a_2a_3\ldots a_{m-1}a_m}{\alpha_1\alpha_2\alpha_3\ldots\alpha_{m-1}a_m}
\times
\binom{a_1a_2\ldots a_{m-1}a_{m+1}}{\alpha_1\alpha_2\ldots\alpha_{m-1}a_{m+1}}
-
\binom{a_1a_2\ldots a_{m-1}a_m}{\alpha_1\alpha_2\ldots\alpha_{m-1}a_{m+1}}^2,
\]
\NFolio{S}{454}and consequently when
\[
\binom{a_1a_2\ldots a_{m-1}a_m}{\alpha_1\alpha_2\ldots\alpha_{m-1}a_{m+1}}=0,
\]
\[
\binom{a_1a_2\ldots a_{m-1}}{\alpha_1\alpha_2\ldots\alpha_{m-1}}
\quad\hbox{and}\quad
\binom{a_1a_2\ldots a_{m-1}a_ma_{m+1}}{\alpha_1\alpha_2\ldots\alpha_{m-1}a_ma_{m+1}}
\]
will have different algebraical signs, it being of course understood that all the quantities entering into the determinants thus \emph{umbrally} represented above are supposed to be real quantities. This theorem, translated into the ordinary language of determinants, may be stated as follows:---Begin with any square of terms whether symmetrical or otherwise, say of $r$ lines and $r$ columns: let this square be bordered laterally and longitudinally by the same number $r$ of new quantities symmetrically disposed in respect to one of the diagonals, the term common to the superadded line and column being filled up with any quantity whatever; we thus obtain a square of $(r+1)$ lines and columns; let this be again bordered laterally and longitudinally by $(r+1)$ quantities symmetrically disposed above the same diagonal as that last selected, the place in which this new line and column meet being also filled up with any arbitrary quantity; and proceeding in this manner, let the determinants corresponding to the square matrices thus formed be called $D_r,D_{r+1},D_{r+2}\ldots$: this series of quantities will possess the property, that no term in it can vanish without the terms on either side of that so vanishing having contrary signs. Thus if we begin with a square consisting of one single term, we may suppose that by accretions formed after the above rule it has been developed into the square (M) below written, and which of course may be indefinitely extended:---
\[
\begin{array}{ccccc}
a&l&m&p&s\\
l&b&n&q&t\\
m&n&c&r&u\\
p&q&r&d&v\\
s&t&u&v&e.
\end{array}
\tag{M}
\]
Here $D_0,D_1,D_2,D_3,D_4,D_5$ will represent the progression
\[
1,\quad a,\quad
\left|\begin{array}{cc}a&l\\ l&b\end{array}\right|,\quad
\left|\begin{array}{ccc}a&l&m\\ l&b&n\\ m&n&c\end{array}\right|,\quad
\left|\begin{array}{cccc}a&l&m&p\\ l&b&n&q\\ m&n&c&r\\ p&q&r&d\end{array}\right|,\quad
\left|\begin{array}{ccccc}a&l&m&p&s\\ l&b&n&q&t\\ m&n&c&r&u\\ p&q&r&d&v\\ s&t&u&v&e\end{array}\right|;
\tag{$\Pi$}
\]
\NFolio{S}{455}so if we use the matrix
\[
\begin{array}{ccccc}
a&l&m&p&s\\
l'&b&n&q&t\\
m&n&c&r&u\\
p&q&r&d&v\\
s&t&u&v&e
\end{array}
\]
the determinants $D_1,D_2,D_3,D_4$, representing
\[
a,\quad
\left|\begin{array}{cc}a&l\\ l'&b\end{array}\right|,\quad
\left|\begin{array}{ccc}a&l&m\\ l'&b&n\\ m&n&c\end{array}\right|,\quad
\left|\begin{array}{cccc}a&l&m&p\\ l'&b&n&q\\ m&n&c&r\\ p&q&r&d\end{array}\right|,
\]
will possess the property in question; the line and column $l,b;\ l',b$ not being identical, the first determinant $D_0$ representing unity must not be included in the progression.

We shall have occasion to use this theorem as applicable to the case of a matrix symmetrical throughout, and we may term the progression ($\Pi$), above written, a progression of the successive principal determinants about the axis of symmetry of the square matrix (M), and so in general. Now it is obvious that the leading coefficients of the successive Bezoutian secondaries are the successive principal determinants about the axis of symmetry of the Bezoutian squares; they will therefore have the property which has been demonstrated of such progressions; to wit, if the first of them vanishes, the second will have a sign contrary to that of $+1$; if the second vanishes, the third will have a sign contrary to that of the first, and so on.

Art.~12.\quad Now let $fx$ and $\phi x$ be any two algebraical functions of $x$ with the leading coefficients in each, for greater simplicity, supposed positive: and in the course of developing $\frac{\phi x}{fx}$ under the form of an improper continued fraction by the common process of successive division, let any two consecutive residues (the word residue being used in the same conventional sense as employed throughout) be
\[
Ax^\iota+Bx^{\iota-1}+Cx^{\iota-2}+\&c.
\]
\[
B'x^{\iota-1}+C'x^{\iota-2}+D'x^{\iota-3}+\&c.
\]
The residue next following, obtained by actually performing the division and duly changing the sign of the remainder, will be
\[
\left\{\left(\frac{AD'}{B'}-C\right)-\left(\frac{AC'}{B'}-B\right)\frac{C'}{B'}\right\}x^{\iota-2}+\&c.,
\]
\NFolio{S}{456}which is of the form
\[
\frac1{B'^2}\{B'M-AC'^2\}x^{\iota-2}+\&c.
\]
Thus the leading coefficients in the complete unreduced residues will be
\[
A,\quad B',\quad \frac1{B'^2}\{B'M-AC'^2\},
\]
and when reduced by the expulsion of the allotrious factor will become
\[
A,\quad B',\quad B'M-AC'^2,
\]
and consequently, when $B'$ the leading coefficient of one of the simplified residues vanishes, the leading coefficients of the residues immediately preceding and following that one will have contrary signs.

First, let $fx$ and $\phi x$ be of the same degree. As regards the numerical ratio of each Bezoutian secondary to the corresponding simplified residue, it has been already observed that there are always unit coefficients in the latter of these, and the same is obviously true of the former; hence if we call the progression of the leading coefficients of the simplified residues
\[
R_1,\ R_2,\ R_3,\ R_4,\ \&c.,
\]
and that of the leading coefficients of the Bezoutian secondaries
\[
B_1,\ B_2,\ B_3,\ B_4,\ \&c.,
\]
we have
\[
B_1=\pm R_1,\qquad B_2=\pm R_2,\qquad B_3=\pm R_3,\qquad B_4=\pm R_4,\quad\&c.
\]

It may be proved by actual trial that $B_1=R_1$ and $B_2=R_2$. Moreover, since the signs are invariable, and do not depend upon the values of the coefficients, we may suppose $B_2=0$ (which may always be satisfied by real values of the quantities of which $B_2$ is a function); we shall also, therefore, have $R_2=0$, and consequently $B_3$ has the opposite sign to that of $B_1$, and $R_3$ the opposite sign to that of $R_1$, which is equal to $B_1$: hence when $B_2=0$, $B_3$ and $R_3$ are equal, and consequently are always equal; in like manner we can prove that $R_4$ and $B_4$ have the same sign when $R_3$ and $B_3$ vanish, and consequently are always equal, and so on \emph{ad libitum}, which proves that the series $B_1,B_2,\ldots B_n$ is identical with the series $R_1,R_2,\ldots R_n$, and consequently that the Bezoutian secondaries are identical in form, magnitude and algebraical sign with the simplified residues.

Secondly, when $fx$ and $\phi x$ are not of the same degree, it has been shown that the secondaries formed from the non-symmetrical matrix corresponding to this case will be the same as those formed from the \emph{symmetrical} matrix corresponding to $fx$ and $\Phi x$ (where $\Phi x$ is $\phi x$ treated by aid of evanescent terms as of the same degree as $fx$), with the exception merely of a constant multiplier (a power of the leading coefficient of $fx$) being introduced into each secondary. By aid of this observation, the proposition
\NFolio{S}{457}established for the case of two functions of the same degree may be readily seen to be capable of being extended, from the case of $f$ and $\phi$ being of equal dimensions in $x$, to the general case of their dimensions being any whatever.

Art.~13.\quad Before closing this section, it may be well to call attention to the nature of the relation which connects the successive residues of $fx$ and $\phi x$ with these functions themselves, and with the improper continued fractional form into which $\frac{\phi x}{fx}$ is supposed to be developed in the process of obtaining these residues.

If $\phi x$ be of $n$ degrees, and $fx$ of $n+e$ degrees in $x$, we shall have
\[
\frac{\phi x}{fx}
=
\cfrac{1}{Q_1-\cfrac{1}{q_2-\cfrac{1}{q_3-\cdots\cfrac{1}{q_n}}}},
\]
where $Q_1$ may be supposed to be a function of $x$ of the degree $e$, and $q_2,q_3,\ldots q_n$, are all linear functions of $x$; the total number of the quotients $Q_1,q_2,\ldots q_n$ being of course $n$ when the process of continued division is supposed to be carried out until the last residue is zero. Upon this supposition the last but one residue is a constant, the preceding one a function of $x$ of the first degree, the one preceding that a function of $x$ of the second degree, and so on.

Let us call the residue of the degree $\iota$ in $x$, $\vartheta_\iota$; it will readily be seen that the successive complete residues arranged in an ascending order will be
\[
\vartheta_0,\quad
\vartheta_0q_n,\quad
\vartheta_0(q_{n-1}q_n-1),\quad
\vartheta_0(q_{n-2}q_{n-1}q_n-q_{n-2}-q_n),\quad\&c.,
\]
being in the ratios
\[
1,\quad q_n,\quad q_{n-1}-\frac1{q_n},\quad
q_{n-2}-\frac1{\,q_{n-1}-\frac1{q_n}\,},\quad\&c.
\]
Again, we shall have in general
\[
\Lambda_\iota f-L_\iota\phi=\vartheta_\iota,
\tag{15}
\]
$\Lambda_\iota$ being an integral function of $x$ of the degree $n-\iota-1$, and $L_\iota$ an integral function of $x$ of the degree $(n+e)-\iota-1$; and it is easy to see that the successive convergents to the continued fraction
\[
\cfrac{1}{Q_1-\cfrac{1}{q_2-\cfrac{1}{q_3-\&c.}}}
\]
have their respective numerators and denominators identical with those of the fractions
\[
\frac{\Lambda_{n-1}}{L_{n-1}},\quad
\frac{\Lambda_{n-2}}{L_{n-2}},\quad
\frac{\Lambda_{n-3}}{L_{n-3}},\quad\&c.
\]

\NFolio{S}{458}Adopting the language which I have frequently employed elsewhere, I call $\Syz_\iota$ a syzygetic function, or more briefly a conjunctive of $f$ and $\phi$, and $\Lambda_\iota$ and $L_\iota$ may be termed the syzygetic factors to $\Syz_\iota$ so considered. If we divide each term of the equation (15) by the allotrious factor $(M)$, we have
\[
\frac{\Lambda_\iota}{M}f-\frac{L_\iota}{M}\phi=R_\iota,
\]
where $R_\iota$ is the $\iota$th simplified residue to $(f,\phi)$; and if we call $\frac{\Lambda_\iota}{M}=\tau_\iota$, and $\frac{L_\iota}{M}=t_\iota$, so as to obtain the equation
\[
\tau_\iota f-t_\iota\phi=R_\iota,\tag{16}
\]
we see that $\frac{\tau_\iota}{t_\iota}$, the fraction formed by the component factors to any simplified residue of $(f,\phi)$, will be identical in value (although no longer in its separate terms) with one of the corresponding convergents to $\frac{\phi}{f}$, exhibited under the form of an improper continued fraction. I shall in the next section show how, not only the successive simplified residues, but also the component syzygetic factors of each of them, and consequently the successive convergents, may be expressed in terms of the roots of the two given functions.

Since the preceding section was composed the valuable memoir of the lamented Jacobi, entitled ``De Eliminatione Variabilis è duabus Equationibus Algebraicis,'' \emph{Crelle}, Vol.~\textsc{xvi}., has fallen under my notice. That memoir is restricted to the consideration of two equations of the same degree, and the principal results in this section as regards the Bezoutic square and the allotrious factors applicable to that case will be found contained therein. The mode of treatment however is sufficiently dissimilar to justify this section being preserved unaltered under its original form.

\Cen{{\scshape Section II.}\par\smallskip
{\itshape On the general solution in terms of the roots, of any two given algebraical functions of $x$, of the syzygetic equation, which connects them with a third function, whose degree in $x$ is given, but whose form is to be determined.}}

Art.~14.\quad Let $f$ and $\phi$ be two given functions in $x$ of the degrees $m$ and $n$ respectively in $x$, and for the sake of greater simplicity let the coefficients of the highest power of $x$ in $f$ and $\phi$ be each taken unity, and let it be proposed to solve the syzygetic equation
\[
\tau_\iota f-t_\iota\phi+\Syz_\iota=0,\tag{17}
\]
\NFolio{S}{459}where $\Syz_\iota$ is given only in the number of its dimensions in $x$, which I suppose to be $\iota$; but the forms of $\tau_\iota,t_\iota,\Syz_\iota$ are all to be determined in terms of $h_1,h_2\ldots h_m$ the roots of $f$ and $\eta_1,\eta_2\ldots\eta_n$ the roots of $\phi$.

I shall begin with finding $\Syz_\iota$; and before giving a more general representation of $\Syz_\iota$, I propose now to demonstrate that we may make
\[
\Syz_\iota=\Sigma\{P_{q_1,q_2\ldots q_\iota}\times(x-h_{q_1})(x-h_{q_2})\ldots(x-h_{q_\iota})\},\tag{18}
\]
where $P_{q_1,q_2\ldots q_\iota}$ is used to denote
\[
\left\{\begin{array}{c}
(h_{q_{\iota+1}}-\eta_1)(h_{q_{\iota+1}}-\eta_2)\ldots(h_{q_{\iota+1}}-\eta_n)\\
\times(h_{q_{\iota+2}}-\eta_1)(h_{q_{\iota+2}}-\eta_2)\ldots(h_{q_{\iota+2}}-\eta_n)\\
\times(h_{q_{\iota+3}}-\eta_1)(h_{q_{\iota+3}}-\eta_2)\ldots(h_{q_{\iota+3}}-\eta_n)\\
\cdots\cdots\cdots\cdots\\
\times(h_{q_m}-\eta_1)(h_{q_m}-\eta_2)\ldots(h_{q_m}-\eta_n)
\end{array}\right\}R(h_{q_1},h_{q_2}\ldots h_{q_\iota}),
\]
$R(h_{q_1},h_{q_2}\ldots h_{q_\iota})$ denoting any rational symmetrical function whatever of the quantities preceded by the symbol $R$, and $q_1,q_2\ldots q_\iota,q_{\iota+1}\ldots q_m$ being any permutation of the $m$ indices $1,2\ldots m$.

Suppose $f=0$ and $\phi=0$, then $x$ is equal to one of the series of roots
\[
h_1,h_2\ldots h_m,
\]
and also to one of the series of roots
\[
\eta_1,\eta_2\ldots\eta_n.
\]

Suppose then that
\[
x=h_\alpha=\eta_\omega,
\]
and consider any term of $\Syz_\iota$.

If in any such term $\alpha$ is found in the series $q_1,q_2\ldots q_\iota$, then
\[
(x-h_{q_1})(x-h_{q_2})\ldots(x-h_{q_\iota})=0.
\]
But if not, then $x$ must be found in the complementary series
\[
h_{q_{\iota+1}},h_{q_{\iota+2}}\ldots h_{q_m},
\]
and consequently $P_{q_1,q_2\ldots q_\iota}$ will contain a factor $h_\alpha-\eta_\omega$ and $P_{q_1,q_2\ldots q_\iota}=0$; in every case therefore
\[
P_{q_1,q_2\ldots q_\iota}\times(x-h_{q_1})(x-h_{q_2})\ldots(x-h_{q_\iota})=0.
\]
Therefore $\Syz_\iota$ as expressed in equation (18) is a syzygetic function of $f$ and $\phi$; and we have found a function of the $\iota$th degree in $x$, and of course expressible by calculating the symmetric functions as a function only of $x$ and of the coefficients of $f$ and $\phi$, which will satisfy the equation
\[
\tau_\iota f-t_\iota\phi+\Syz_\iota=0.
\]
\NFolio{S}{460}It will be remembered that by virtue of Art.~2 we know \emph{à priori} that all the values of $\Syz_\iota$ satisfying this equation are identical, save as to an allotrious factor, which is a function only of the coefficients in $f$ and $\phi$.

It is clear that we may interchange the $h$ and $\eta$, $m$ and $n$, and thus another representation of a value of $\Syz_\iota$ satisfying the equation (17) will be
\[
\Syz_\iota=\Sigma R(\eta_{q_1},\eta_{q_2}\ldots\eta_{q_\iota})\times
\left\{\begin{array}{c}
(\eta_{q_{\iota+1}}-h_1)(\eta_{q_{\iota+1}}-h_2)\ldots(\eta_{q_{\iota+1}}-h_m)\\
(\eta_{q_{\iota+2}}-h_1)(\eta_{q_{\iota+2}}-h_2)\ldots(\eta_{q_{\iota+2}}-h_m)\\
(\eta_{q_{\iota+3}}-h_1)(\eta_{q_{\iota+3}}-h_2)\ldots(\eta_{q_{\iota+3}}-h_m)\\
\cdots\cdots\cdots\cdots\\
(\eta_{q_n}-h_1)(\eta_{q_n}-h_2)\ldots(\eta_{q_n}-h_m)
\end{array}\right\}
(x-\eta_{q_1})(x-\eta_{q_2})\ldots(x-\eta_{q_\iota}).
\]

Art.~15.\quad If we employ in general the condensed notation
\[
\left[\begin{array}{l}l,m,n\ldots p\\ \lambda,\mu,\ldots\nu\end{array}\right],
\]
to denote the product of the differences resulting from the subtraction of each of the quantities $\lambda,\mu\ldots\nu$ in the lower line from all of those in the upper line $l,m,n\ldots p$, the two values above given for $\Syz_\iota$ may be written under the respective forms
\[
\Sigma R(h_{q_1},h_{q_2}\ldots h_{q_\iota})\cdot
\sbrk{h_{q_{\iota+1}},h_{q_{\iota+2}}\ldots h_{q_m}}{\eta_1,\eta_2\ldots\eta_n}
(x-h_{q_1})(x-h_{q_2})\ldots(x-h_{q_\iota}),
\]
and
\[
\Sigma R(\eta_{\xi_1},\eta_{\xi_2}\ldots\eta_{\xi_\iota})\cdot
\sbrk{\eta_{\xi_{\iota+1}},\eta_{\xi_{\iota+2}}\ldots\eta_{\xi_n}}{h_1,h_2\ldots h_m}
(x-\eta_{\xi_1})(x-\eta_{\xi_2})\ldots(x-\eta_{\xi_\iota}),
\]
in each of which equations disjunctively and in some order of relation each with each
\[
q_1,q_2,q_3\ldots q_m=1,2,3\ldots m,
\]
and
\[
\xi_1,\xi_2,\xi_3\ldots\xi_n=1,2,3\ldots n.
\]
These two forms are only the two extremities of a scale of forms all equally well adapted to express $\Syz_\iota$; for let $v$ and $\nu$ be any two integers so taken as to satisfy the equation
\[
v+\nu=\iota,
\]
and let $R(\overline{\cdots};\overline{\cdots})$, where the dots denote any quantities whatever, be used to denote a rational function which remains unaltered in value when any two of the quantities under either of the two bars are mutually interchanged, then we may write
\[
\Syz_\iota=\Sigma\left\{
\begin{array}{c}
R(\overline{h_{q_1},h_{q_2}\ldots h_{q_v}};\overline{\eta_{\xi_1},\eta_{\xi_2}\ldots\eta_{\xi_{\nu}}})\times
\sbrk{h_{q_{v+1}},h_{q_{v+2}}\ldots h_{q_m}}{\eta_{\xi_{\nu+1}},\eta_{\xi_{\nu+2}}\ldots\eta_{\xi_n}}\\[0.4em]
\times(x-h_{q_1})(x-h_{q_2})\ldots(x-h_{q_v})
\times(x-\eta_{\xi_1})(x-\eta_{\xi_2})\ldots(x-\eta_{\xi_{\nu}})
\end{array}\right\}.\tag{19}
\]
\NFolio{S}{461}For if, as above, we suppose $x=h_\alpha=\eta_\omega$, any term of $\Syz_\iota$ in which $q_1,q_2\ldots q_v$ comprise among them $\alpha$, or in which $\xi_1,\xi_2\ldots\xi_{\nu}$ comprise among them $\omega$, will vanish by virtue of the factors
\[
(x-h_{q_1})(x-h_{q_2})\ldots(x-h_{q_v})\times
(x-\eta_{\xi_1})(x-\eta_{\xi_2})\ldots(x-\eta_{\xi_{\nu}});
\]
but if neither $\alpha$ nor $\omega$ is so comprised, then $\alpha$ must be one of the terms in the complementary series $q_{v+1},q_{v+2},\ldots q_m$, and $\omega$ one of the terms in the complementary series $\xi_{\nu+1},\xi_{\nu+2}\ldots\xi_n$, and therefore one of the quantities $h_{q_{v+1}},h_{q_{v+2}}\ldots h_{q_m}$ will equal one of the quantities $\eta_{\xi_{\nu+1}},\eta_{\xi_{\nu+2}}\ldots\eta_{\xi_n}$, and consequently the term of $\Syz_\iota$ in question will vanish by virtue of the factor
\[
\sbrk{h_{q_{v+1}},h_{q_{v+2}}\ldots h_{q_m}}{\eta_{\xi_{\nu+1}},\eta_{\xi_{\nu+2}}\ldots\eta_{\xi_n}}
\]
vanishing. In either case therefore every term included within the sign of summation vanishes when $x=h_\alpha=\eta_\omega$, that is, whenever $fx=0$ and $\phi x=0$. Hence $\Syz_\iota$, as given by equation (19), will satisfy the syzygetic equation $\tau_\iota f-t_\iota\phi+\Syz_\iota=0$ for all values of $v$ and $\nu$ which make $v+\nu=\iota$, and for all symmetrical forms of the function denoted by the symbol $R(\overline{\cdots};\overline{\cdots})$.

Art.~16.\quad I shall now proceed to show how to assign the arbitrary function whose form is denoted by this symbol in such a manner as to make $\Syz_\iota$ become identical with a simplified residue to $f$ and $\phi$. To this end I take for $R(h_{q_1},h_{q_2}\ldots h_{q_v};\eta_{\xi_1},\eta_{\xi_2}\ldots\eta_{\xi_{\nu}})$ the value
\[
R=\frac{
\sbrk{h_{q_1},h_{q_2}\ldots h_{q_v}}{\eta_{\xi_1},\eta_{\xi_2}\ldots\eta_{\xi_{\nu}}}
}{
\sbrk{h_{q_1},h_{q_2}\ldots h_{q_v}}{h_{q_{v+1}},h_{q_{v+2}}\ldots h_{q_m}}\times
\sbrk{\eta_{\xi_1},\eta_{\xi_2}\ldots\eta_{\xi_{\nu}}}{\eta_{\xi_{\nu+1}},\eta_{\xi_{\nu+2}}\ldots\eta_{\xi_n}}
};\tag{20}
\]
we shall then have
\[
\begin{aligned}
\Syz_\iota=\Sigma&\frac{
\sbrk{h_{q_1},h_{q_2}\ldots h_{q_v}}{\eta_{\xi_1},\eta_{\xi_2}\ldots\eta_{\xi_{\nu}}}\times
\sbrk{h_{q_{v+1}}h_{q_{v+2}}\ldots h_{q_m}}{\eta_{\xi_{\nu+1}}\eta_{\xi_{\nu+2}}\ldots\eta_{\xi_n}}
}{
\sbrk{h_{q_1},h_{q_2}\ldots h_{q_v}}{h_{q_{v+1}},h_{q_{v+2}}\ldots h_{q_m}}\times
\sbrk{\eta_{\xi_1},\eta_{\xi_2}\ldots\eta_{\xi_{\nu}}}{\eta_{\xi_{\nu+1}},\eta_{\xi_{\nu+2}}\ldots\eta_{\xi_n}}
}\,\\[-0.1em]
&\times\{(x-h_{q_1})(x-h_{q_2})\ldots(x-h_{q_v})\}\{(x-\eta_{\xi_1})(x-\eta_{\xi_2})\ldots(x-\eta_{\xi_{\nu}})\}.
\end{aligned}\tag{21}
\]
I shall first show this sum of fractions is in substance an integral function of the quantities $h_1,h_2\ldots h_m;\ \eta_1,\eta_2\ldots\eta_n$. For greater conciseness write in general $x-h=E$, $x-\eta=H$; we have then, since
\[
h-\eta=H-E,
\qquad h_{q_r}-h_{q_s}=E_{q_s}-E_{q_r},
\qquad \eta_{\xi_r}-\eta_{\xi_s}=H_{\xi_s}-H_{\xi_r},
\]
\[
\Syz_\iota=\Sigma\frac{
\sbrk{H_{\xi_1},H_{\xi_2}\ldots H_{\xi_{\nu}}}{E_{q_1},E_{q_2}\ldots E_{q_v}}\times
\sbrk{H_{\xi_{\nu+1}},H_{\xi_{\nu+2}}\ldots H_{\xi_n}}{E_{q_{v+1}},E_{q_{v+2}}\ldots E_{q_m}}
}{
\sbrk{E_{q_{v+1}},E_{q_{v+2}}\ldots E_{q_m}}{E_{q_1},E_{q_2}\ldots E_{q_v}}\times
\sbrk{H_{\xi_{\nu+1}},H_{\xi_{\nu+2}}\ldots H_{\xi_n}}{H_{\xi_1},H_{\xi_2}\ldots H_{\xi_{\nu}}}
}
\cdot E_{q_1}\ldots E_{q_v}H_{\xi_1}\ldots H_{\xi_{\nu}}.\tag{22}
\]
\NFolio{S}{462}On reducing the fractions contained within the sign of summation to a common denominator, $\Syz_\iota$ will take the form $\frac{N}{D\cdot\Delta}$, where $D$ will be the product of the $\frac12m(m-1)$ differences of $E_1,E_2\ldots E_m$ subtracted each from each, and $\Delta$ the corresponding product of the differences \emph{inter se} of $H_1,H_2\ldots H_n$. Hence, unless the sum in question is an integral function of the $E$'s and $H$'s it will become infinite when any two of the $E$ series, or any two of the $H$ series of quantities are made equal. Suppose now $E_1=E_2$; the terms in (22) which contain $E_1-E_2$ in the denominator will evidently group themselves into pairs of the respective forms,
\[
\frac{(E_1E_{q_3}\ldots E_{q_v})\times(H_{\xi_1}H_{\xi_2}\ldots H_{\xi_{\nu}})\times
\sbrk{E_1,E_{q_3}\ldots E_{q_v}}{H_{\xi_1},H_{\xi_2}\ldots H_{\xi_{\nu}}}\times
\sbrk{E_2,E_{q_{v+2}}\ldots E_{q_m}}{H_{\xi_{\nu+1}},H_{\xi_{\nu+2}}\ldots H_{\xi_n}}}{
\sbrk{E_1,E_{q_3}\ldots E_{q_v}}{E_2,E_{q_{v+1}}\ldots E_{q_m}}\times
\sbrk{H_{\xi_1},H_{\xi_2}\ldots H_{\xi_{\nu}}}{H_{\xi_{\nu+1}},H_{\xi_{\nu+2}}\ldots H_{\xi_n}}}\Sic{143},
\]
and
\[
\frac{(E_2E_{q_3}\ldots E_{q_v})\times(H_{\xi_1}H_{\xi_2}\ldots H_{\xi_{\nu}})\times
\sbrk{E_2,E_{q_3}\ldots E_{q_v}}{H_{\xi_1},H_{\xi_2}\ldots H_{\xi_{\nu}}}\times
\sbrk{E_1,E_{q_{v+1}}\ldots E_{q_m}}{H_{\xi_{\nu+1}},H_{\xi_{\nu+2}}\ldots H_{\xi_n}}}{
\sbrk{E_2,E_{q_3}\ldots E_{q_v}}{E_1,E_{q_{v+1}}\ldots E_{q_m}}\times
\sbrk{H_{\xi_1},H_{\xi_2}\ldots H_{\xi_{\nu}}}{H_{\xi_{\nu+1}},H_{\xi_{\nu+2}}\ldots H_{\xi_n}}};
\]
the sum of this pair of terms will be of the form
\[
\begin{gathered}
\frac{P}{Q}\left\{
\frac{E_1}{E_1-E_2}
\frac{\sbrk{E_1}{H_{\xi_1},H_{\xi_2}\ldots H_{\xi_{\nu}}}\times
\sbrk{E_2}{H_{\xi_{\nu+1}},H_{\xi_{\nu+2}}\ldots H_{\xi_n}}}{
\sbrk{E_1}{E_{q_{v+1}},E_{q_{v+2}}\ldots E_{q_m}}}\right\}\\[6pt]
+\frac{P}{Q}\left\{
\frac{E_2}{E_2-E_1}
\frac{\sbrk{E_2}{H_{\xi_1},H_{\xi_2}\ldots H_{\xi_{\nu}}}\times
\sbrk{E_1}{H_{\xi_{\nu+1}},H_{\xi_{\nu+2}}\ldots H_{\xi_n}}}{
\sbrk{E_2}{E_{q_{v+1}},E_{q_{v+2}}\ldots E_{q_m}}}
\right\},
\end{gathered}
\]
where $Q$, it may be observed, does not contain $H_1-H_2$, so that $\frac{P}{Q}$ remains finite when $H_1=H_2$.

The above pair of terms together make up a sum of the form
\[
\frac{P}{Q}\frac{1}{E_1-E_2}\frac{\phi(E_1,E_2)\psi E_2-\phi(E_2,E_1)\psi E_1}{\psi E_1\times\psi E_2},
\]
which, as the numerator of the third factor vanishes when $E_1=E_2$, remains finite on that supposition. Hence the whole sum of terms in (22) which is
\NFolio{S}{463}made up of such pairs of terms, and of other terms in which $E_1-E_2$ does not enter, remains finite when $E_1-E_2=0$, and therefore generally when $D=0$, and similarly when $H_1-H_2=0$, and therefore also when $\Delta=0$; hence the expression for $\Syz_\iota$ in (22) is an integral function of the $E$ and $H$ series of quantities, as was to be proved.

Art.~17.\quad Let us now proceed to determine the dimensions of the coefficient of $x^\iota$, the highest power of $x$ in this value of $\Syz_\iota$, when supposed to be expressed under the form of an integral function (as it has been proved to be capable of being expressed) of $h_1,h_2\ldots h_m;\ \eta_1,\eta_2\ldots\eta_n;\ x$.

This coefficient is the sum of fractions the numerators of each of which consist of two factors, which are respectively of $v\times \nu$ and of $(m-v)\times(n-\nu)$ dimensions in respect of the two sets of roots taken conjointly, and the denominators of two factors respectively of $v(m-v)$ and $\nu(n-\nu)$ dimensions in respect of the same.

Consequently, the exponent of the total dimensions of the coefficient in question
\[
\begin{aligned}
&=v\nu+(m-v)(n-\nu)-v(m-v)-\nu(n-\nu)\\
&=(m-v-\nu)\times(n-v-\nu)\\
&=(m-\iota)(n-\iota),
\end{aligned}
\]
and thus is seen to depend only on the degree $\iota$ in $x$ of $\Syz_\iota$, and not upon the mode of partitioning $\iota$ into two parts $v$ and $\nu$, for the purpose of representing $\Syz_\iota$, by means of formula (19).

Art.~18.\quad I shall now demonstrate that every form in this scale (to a numerical factor \emph{près}) is identical with a simplified residue to $f,\phi$, of the same degree $\iota$ in $x$. Any such simplified residue is, like $\Syz_\iota$, a syzygetic function, or to use a briefer form of speech a conjunctive of $f,\phi$; and if we agree to understand by the ``weight'' of any function of the coefficients of $f$ and $\phi$ its joint dimensions in respect of the roots of $f$ and $\phi$ combined, I shall prove,---first, that any simplified residue of $f$ and $\phi$ of a given degree in $x$ is that conjunctive, whose weight in respect of the roots of $f$ and $\phi$ is less than the weight of any other such conjunctive; and second, that $\Syz_\iota$, as determined above (in equation 22), is of the same weight as the simplified residue, and can therefore only differ from it by some numerical factor. For the purpose of comparison of weights, it will of course be sufficient to confine our attention to the coefficients of the highest power in $x$ (or any other, the same for each) of the forms whose weights are to be compared.

Suppose $f$ to be of $m$ dimensions, and $\phi$ to be of $n$ dimensions in $x$; and let $m=n+e$.

\NFolio{S}{464}Suppose
\[
\begin{gathered}
\Lambda f+L\phi=Ax^\iota+Bx^{\iota-1}+\cdots+K,\tag{23}\\
\Lambda=\lambda_0x^q+\lambda_1x^{q-1}+\cdots+\lambda_q,\\
L=l_0x^{q+e}+l_1x^{q+e-1}+\cdots+l_{q+e},
\end{gathered}
\]
the number of homogeneous equations to be satisfied by the $q+1$ quantities $\lambda_0,\lambda_1\ldots\lambda_q$, and the $q+e+1$ quantities $l_0,l_1\ldots l_{q+e}$ will be $m+q-\iota$, and therefore $q+1$ and $q+e+1$ taken together must be not less than $m+q-\iota+1$, that is $2q+e+2$ must be not less than $q+m-\iota+1$, that is $q$ not less than $m-\iota-e-1$; and if this inequality be satisfied $2q+e+2-(q+m-\iota+1)+1$, that is $q+\iota+e-m+2$ will be the number of arbitrary constants entering into the solution of equation (23).

If $q$ be greater than $(n-1)$, let $q=(n-1)+t$; and let
\[
(\Lambda)=\lambda_0x^{n-1}+\lambda_1x^{n-2}+\cdots+\lambda_{n-1},
\]
\[
(L)=l_0x^{n+e-1}+l_1x^{n+e-2}+\cdots+l_{e+n-1};
\]
and let $(\Lambda),(L)$ be so taken as to satisfy the equation
\[
(\Lambda)f+(L)\phi=Ax^\iota+Bx^{\iota-1}+\cdots+K;
\]
and make
\[
\Xi=(\Lambda)+(f+gx+\cdots+hx^{t-1})\phi,
\]
\[
X=(L)-(f+gx+\cdots+hx^{t-1})f,
\]
$f,g\ldots h$ being arbitrary constants; then
\[
\Xi f+X\phi=(\Lambda)f+(L)\phi=Ax^\iota+Bx^{\iota-1}+\cdots+K.
\]

Now the total number of arbitrary constants in the system $(\Lambda)$ and $(L)$ will be $n-1+\iota+e-m+2$, that is $\iota+1$; hence the total number of arbitrary constants in $\Xi$ and $X$ will be $\iota+1+t$, that is $q-n+\iota+2$, which is equal to $q+\iota+e-m+2$, the number of arbitrary constants in the most general values of $\Lambda$ and $L$. Hence $\{\Lambda=\Xi,L=X\}$ is the general solution of the equation $\Lambda f+L\phi=Ax^\iota+Bx^{\iota-1}+\cdots+K$; and consequently the most general form of $Ax^\iota+Bx^{\iota-1}+\cdots+K$, which is evidently independent of the $(t)$ arbitrary quantities $f,g\ldots h$, will contain the same number of arbitrary constants as enter into the system $(\Lambda)$ and $(L)$, that is $\iota+1$.

Art.~19.\quad Let us now begin with the case of greater simplicity when $m=n$, that is $e=0$; and let us revert to the system of equations marked (10) in Section I., in which $U$ and $V$ are to be replaced by $f$ and $\phi$.

First, let $\iota=n-1$, then $\iota+1$, the number of arbitrary quantities in the conjunctive, is $n$.

From the system of equations (10) we have, for all values of $\rho_1,\rho_2,\rho_3\ldots\rho_n$,
\[
\begin{aligned}
(\rho_1Q_0+\rho_2Q_1+\cdots+\rho_nQ_{n-1})f
&-(\rho_1P_0+\rho_2P_1+\cdots+\rho_nP_{n-1})\phi\\
&=(\rho_1K_1+\rho_2{}_1K_1+\cdots+\rho_n{}_{n-1}K_1)x^{n-1}+\&c.,
\end{aligned}
\]
\NFolio{S}{465}and consequently the most \emph{general} value of $\Syz_{n-1}$ in the equation
\[
\tau_{n-1}f-t_{n-1}\phi+\Syz_{n-1}=0,
\]
where
\[
\Syz_{n-1}=Ax^{n-1}+Bx^{n-2}+\cdots+L,
\]
will be obtained by making
\[
\tau_{n-1}=\rho_1Q_0+\rho_2Q_1+\cdots+\rho_nQ_{n-1},
\]
\[
t_{n-1}=-\rho_1P_0-\rho_2P_1\ldots-\rho_nP_{n-1},
\]
which solution contains $n$, that is the proper number of arbitrary constants.

Again, if $\iota=n-2$, $\iota+1=n-1$, which will therefore be the number of arbitrary constants in the most general value of $\Syz_{n-2}$ in the equation
\[
\tau_{n-2}f-t_{n-2}\phi+\Syz_{n-2}=0.
\]

This most general value of $\Syz_{n-2}$ is therefore found by making
\[
\tau_{n-2}=\rho'_1Q_0+\rho'_2Q_1+\cdots+\rho'_nQ_{n-1},\Sic{144}
\]
\[
t_{n-1}=-\rho'_1P_0-\rho'_2P_1\ldots-\rho'_nP_{n-1},
\]
where $\rho'_1,\rho'_2\ldots\rho'_n$ are no longer entirely independent, but subject to the equation
\[
\rho'_1K_1+\rho'_2{}_1K_1+\cdots+\rho'_n{}_{n-1}K_1=0,
\]
so as to leave $(n-1)$ constants arbitrary.

We thus obtain
\[
\Syz_{n-2}=(\rho'_1K_2+\rho'_2{}_1K_2+\cdots+\rho'_n{}_{n-1}K_2)x^{n-2}+\&c.
\]
In like manner, and for the same reasons, the most general values of $\Syz_{n-3}$ in the equation
\[
\tau_{n-3}f-t_{n-3}\phi+\Syz_{n-3}=0,
\]
will be found by making
\[
\tau_{n-3}=\rho''_1Q_0+\rho''_2Q_1+\cdots+\rho''_nQ_{n-1},
\]
\[
t_{n-3}=-\rho''_1P_0-\rho''_2P_1\ldots-\rho''_nP_{n-1},
\]
where $\rho''_1,\rho''_2\ldots\rho''_n$ are subject to satisfying the two equations
\[
\begin{aligned}
\rho''_1K_1+\rho''_2{}_1K_1+\cdots+\rho''_n{}_{n-1}K_1&=0,\\
\rho''_1K_2+\rho''_2{}_1K_2+\cdots+\rho''_n{}_{n-1}K_2&=0,
\end{aligned}
\]
so as to leave $(n-2)$ constants arbitrary; and we thus obtain
\[
\Syz_{n-3}=(\rho''_1K_3+\rho''_2{}_1K_3+\cdots+\rho''_n{}_{n-1}K_3)x^{n-3}+\&c.,
\]
and so on, the number of independent arbitrary constants in $\Syz$ decreasing (as it ought) each time by one unit as the degree of $\Syz$ descends, until finally, if $\tau_0f-t_0\phi+\Syz_0=0$, $\Syz_0$ being a constant, the general value for $\Syz_0$ is found by making
\[
\tau_0=(\rho_1)Q_0+(\rho_2)Q_1+\cdots+(\rho_n)Q_{n-1},
\]
\[
t_0=-(\rho_1)P_0-(\rho_2)P_1-\cdots-(\rho_n)P_{n-1},
\]
\NFolio{S}{466}where $(\rho_1),(\rho_2)\ldots(\rho_n)$ are subject to satisfy the $(n-1)$ equations
\[
\begin{gathered}
(\rho_1)K_1+\&c.=0,\\
(\rho_1)K_2+\&c.=0,\\
\cdots\cdots\cdots\cdots\\
(\rho_1)K_{n-1}+\&c.=0,
\end{gathered}
\]
which gives
\[
\Syz_0=K_n(\rho)_1\Sic{145}+{}_1K_n(\rho)_2+\cdots+{}_{n-1}K_n(\rho)_n.
\]

Now evidently the lowest weight in respect to the roots of $U$ and $V$ that can be given to $(\rho_1K_1+\rho_2{}_1K_1+\cdots+\rho_n{}_{n-1}K_1)x^{n-1}+\&c.$, when the multipliers $\rho_1,\rho_2\ldots\rho_n$ are absolutely independent, is found by taking
\[
\rho_1=1,
\qquad
\rho_2=0,
\qquad
\rho_3=0\ldots\rho_n=0,
\]
which makes the weight of the leading coefficient in $\Syz_{n-1}$, the same as that of $K_1$, that is 1.

Again, when one equation,
\[
\rho'_1K_1+\rho'_2{}_1K_1+\cdots+\rho'_n{}_{n-1}K_1=0,
\]
exists between the $(\rho)$'s, the lowest weight will be found by making
\[
\rho'_1={}_1K_1,
\qquad
\rho'_2=-K_1,
\qquad
\rho'_3=0,
\qquad
\rho'_4=0\ldots\rho'_n=0,
\]
which makes the weight of the leading coefficient in $\Syz_{n-2}$ depend on
\[
{}_1K_1K_2-K_1{}_1K_2,
\]
which is of the weight $1+3$, that is 4, in respect of the roots of $f$ and $\phi$.

Similarly, $\Syz_{n-3}$ will have its lowest weight when its leading coefficient is the determinant
\[
\left|
\begin{array}{ccc}
K_1&K_2&K_3\\
{}_1K_1&{}_1K_2&{}_1K_3\\
{}_2K_1&{}_2K_2&{}_2K_3
\end{array}
\right|,
\]
the weight of which is $1+3+5=9$; and finally, the lowest weighted value of $\Syz_0$ is the determinant represented by the complete Bezoutian square; the weight in general of $\Syz_{n-i}$ being $1+3+\cdots+(2i-1)$, that is $i^2$, or which is the same thing otherwise expressed, the weight of the leading coefficient of the lowest-weighted conjunctive of $f$ and $\phi$ of the degree $\iota$ in $x$ is $(n-\iota)(m-\iota)$\footnote{$n$ and $m$ are supposed equal and $\iota=n-i$.}. It will of course have been seen in the foregoing demonstration, that the weight of ${}_rK_s$ [which means $\Sigma(a_rb_s-a_sb_r)$, $a_r,a_s$ being the coefficients of $x^{n-r},x^{n-s}$ in $f$, and $b_r,b_s$ of the same in $\phi$] has been correctly taken to be $r+s$ in respect of the roots of $f$ and $\phi$ conjoined.

\NFolio{S}{467}Art.~20.\quad If now we proceed in like manner with the general case of $m=n+e$, it may be shown, in precisely the same way as in the preceding article, that the most general value of any conjunctive of $f$ and $\phi$ will be a linear function of $e$ functions,
\[
\begin{array}{ccccc}
x^n+a_1x^{n-1}+a_2x^{n-2}+\cdots+a_n,\\
x^{n+1}+a_1x^n+a_2x^{n-1}+\cdots+a_nx,\\
x^{n+2}+a_1x^{n+1}+a_2x^n+\cdots+a_nx^2,\\
\cdots\cdots\cdots\cdots\cdots\\
x^{m-1}+a_1x^{m-2}+\&c.\quad+\ a_nx^{e-1},
\end{array}
\]
and of the $n$ functions,
\[
\begin{array}{ccccc}
K_1x^{n-1}+&K_2x^{n-2}+&\cdots+&K_n,\\
{}_1K_1x^{n-1}+&{}_1K_2x^{n-2}+&\cdots+&{}_1K_n,\\
\&c.&&\&c.&&\\
{}_{n-1}K_1x^{n-1}+&{}_{n-1}K_2x^{n-2}+&\cdots+&{}_{n-1}K_n,
\end{array}
\]
and that consequently, if the degree of such conjunctive in $x$ be $(n-i)$, it will be of the lowest weight when it is a linear function of the entire $e$ upper set of functions, and $i$ of the lower set; and consequently, the coefficient of the highest power of $x$ in such conjunctive will be the determinant
\[
\left|
\begin{array}{cccccc}
K_1&K_2&K_3&\cdots&K_i&\cdots K_{i+e}\\
{}_1K_1&{}_1K_2&{}_1K_3&\cdots&{}_1K_i&\cdots {}_1K_{i+e}\\
{}_2K_1&{}_2K_2&{}_2K_3&\cdots&{}_2K_i&\cdots {}_2K_{i+e}\\
\cdots&\cdots&\cdots&&\cdots&\cdots\\
{}_{i-1}K_1&{}_{i-1}K_2&{}_{i-1}K_3&\cdots&{}_{i-1}K_i&\cdots {}_{i-1}K_{i+e}\\
1&a_1&a_2&\cdots a_{i-1}&a_i&\cdots a_{i+e-1}\\
&1&a_1&\cdots a_{i-1}&a_i&\cdots a_{i+e-2}\\
&&1&\cdots a_{i-2}&a_i&\cdots a_{i+e-3}\\
\cdots&\cdots&\cdots&&\cdots&\cdots\\
&&&&1&\cdots a_i
\end{array}
\right|,
\]
the weight of which is evidently that of
\[
K_1\times{}_1K_2\times{}_2K_3\ldots\times{}_{i-1}K_i\times(a_i)^e,
\]
that is
\[
1+3+5+\cdots+(2i-1)+ei,
\]
that is $i^2+ei$, or $i(e+i)$, which is $(n-\iota)(m-\iota)$ if $\iota=n-i$.

\NFolio{S}{468}Hence the weight of the leading coefficient in the lowest-weighted conjunctive of $f$ and $\phi$ of the degree $\iota$ in $x$ is $(m-\iota)(n-\iota)$, $m$ being the degree of $f$ and $n$ of $\phi$.

From this we infer that any conjunctive of $f$ and $\phi$ of the degree $\iota$, of which the leading coefficient is of the weight $(m-\iota)(n-\iota)$, all the coefficients being of course understood to be integral functions of the roots of $f$ and $\phi$, must, to a numerical factor \emph{près}, be equivalent to any other of the same weight; and furthermore, any supposed function of $x$ of the $\iota$th degree which possesses the property characteristic of a conjunctive of vanishing when $f$ and $\phi$ vanish simultaneously, but of which the weight of the leading coefficient would be \emph{less} than $(m-\iota)(n-\iota)$, must be a mere nugatory form and have all its terms \emph{identically zero}\footnote{And more generally it admits of being demonstrated by precisely the same course of reasoning, that the number of arbitrary parameters in a conjunctive of the degree $\iota$, and of the weight $(m-\iota)(n-\iota)+\epsilon$ in the roots, cannot (abstraction being supposed to be made of an arbitrary numerical multiplier) exceed the number $\epsilon$.}.

Art.~21.\quad We have previously shown, Art.~16, that $\Syz$, as defined by equation (21), is an integral function of the roots $f$ and $\phi$\Sic{146}, and vanishes when $f$ and $\phi$ vanish. Moreover, its weight in the roots has been proved to be $(m-\iota)(n-\iota)$, and consequently, if by way of distinguishing the several forms of $\Syz_\iota$ we name that one where $\iota$ in the equation above cited is supposed to be divided into two parts, $v$ and $\nu$, $\Syz_{v,\nu}$, we have for all values of $v$ and $\nu$, such that $v+\nu$ is not greater than $n$, $\Syz_{v,\nu}$ to a constant numerical factor \emph{près} identical with the $(v+\nu)$th simplified residue to $(f,\phi)$, so that the form of $\Syz_{v,\nu}$ depends only upon the value of $v+\nu$.

Art.~22.\quad It must be well borne in mind that this permanency of the value of $\Syz_{v,\iota-v}$ for different values of $v$ has only been established for the case where $\iota$ can be the degree of a residue to $f$ and $\phi$, that is to say, when $\iota$ is less than the lesser of the two indices $m$ and $n$. When $\iota$ does not satisfy this condition of inequality, the theorem ceases to be true. It is clear that when $m=n$ and $v+\nu=m=n$, $\Syz_{v,\nu}$, which always remains a conjunctive of $f$ and $\phi$, can only be a numerical linear function of $f$ and $\phi$; and I have ascertained when $m=n$ on giving to $v$ and $\nu$ the respective values successively $(0,n),(1,n-1),(2,(n-2))\ldots(n,0)$ that
\[
\Syz_{0,n}=f;
\qquad
\Syz_{1,n-1}=(n-1)f+\phi;
\qquad
\Syz_{2,n-2}=\frac{(n-1)(n-2)}{1\cdot2}f+(n-1)\phi;\ldots
\]
\[
\Syz_{n-1,1}=f+(n-1)\phi;
\qquad
\Syz_{n,0}=\phi.
\]
Thus, by way of a simple example, let
\[
f=x^2+ax+b=(x-h_1)(x-h_2),
\]
\[
\phi=x^2+\alpha x+\beta=(x-k_1)(x-k_2),
\]
\NFolio{S}{469}
\[
\Syz_{0,2}=(x-h_1)(x-h_2)
\left\{\frac{\sbrk{h_1h_2}{\cdots}\times\sbrk{\cdots}{k_1k_2}}
{\sbrk{h_1h_2}{\cdots}\times\sbrk{\cdots}{k_1k_2}}\right\}=(x-h_1)(x-h_2)=f,
\]
\[
\begin{aligned}
\Syz_{1,1}&=\Sigma(x-h_1)(x-k_1)
\frac{\sbrk{h_1}{k_1}\times\sbrk{h_2}{k_2}}{\sbrk{h_1}{h_2}\times\sbrk{k_1}{k_2}}\\
&=\Sigma\frac{x-h_1}{h_1-h_2}\Sigma\frac{x-k_1}{k_1-k_2}\{(h_1-k_1)(h_2-k_2)\},
\end{aligned}
\]
that is
\[
\begin{aligned}
&=\Sigma\frac{x-h_1}{h_1-h_2}\left\{\frac1{k_1-k_2}\left(\begin{array}{r}(x-k_1)(h_1-k_1)(h_2-k_2)\\
-(x-k_2)(h_1-k_2)(h_2-k_1)\end{array}\right)\right\}\\
&=\Sigma\frac{x-h_1}{h_1-h_2}\{(h_1-h_2)x+[(k_1+k_2)h_2-(h_1h_2+k_1k_2)]\}\\
&=(x-h_1)x+(x-h_2)x-(k_1+k_2)x+(h_1h_2+k_1k_2)\\
&=\bigl\{x^2-(h_1+h_2)x+h_1h_2\bigr\}+\bigl\{x^2-(k_1+k_2)x+k_1k_2\bigr\}\\
&=(x^2+ax+b)+(x^2+\alpha x+\beta)\\
&=f+\phi;
\end{aligned}
\]
so we find also $\Syz_{2,0}=\phi$.

Art.~23.\quad The expression $\Syz_{v,\nu}$, which is universally a conjunctive of $f$ and $\phi$, continues algebraically interpretable so long as $v+\nu$ has any value intermediate between 0 and $m+n$; when $v+\nu=0$ we must of course have $v=0$ and $\nu=0$, and $\Syz_{0,0}$ becomes the resultant of $f$ and $\phi$; when $v+\nu=m+n$ we must also have the unique solution $v=m$ and $\nu=n$, and $\Syz_{m,n}$ becomes necessarily $f\times\phi$, which we thus see stands in a sort of antithetical relation to the resultant of $f$ and $\phi$, say $(f,\phi)$. Nor is it without interest to remark that $f\times\phi=0$ implies that a factor of $f$ or else of $\phi$ is zero; and $(f,\phi)=0$ implies that if a factor of the one of the functions is zero, so also is a factor of the other, that is that a factor of each or of neither is zero. As $\iota$ increases from 0 to $n$ or decreases from $m+n$ to $m-1$, the number of solutions of the equation $v+\nu=\iota$ in the one case, and the number of admissible solutions of the equation $v+\nu=\iota$ in the other case, which is subject to the condition that $\nu$ must not exceed $n$, continues to increase by a unit at each step; there being thus $n+1$ different forms $\Syz_{v,\nu}$ when $v+\nu=n$, and the same number when $v+\nu=m-1$. For all values of $\iota$ intermediate between $n$ and $(m-1)$ (both taken exclusively) it is very remarkable that $\Syz_{v,\nu}$ will vanish, as I proceed to demonstrate.

\NFolio{S}{470}Art.~24.\quad The weight of the coefficient of the highest power of $\Syz_{v,\nu}$ ($v+\nu$ being equal to $\iota$) is $(m-\iota)(n-\iota)$, and consequently, when $\iota$ is greater than $n$, and less than $m$, $\Syz_{v,\nu}$ would contain fractional functions of the roots of $f$ and $\phi$, if there were in it a power $x^\iota$, but $\Syz_{v,\nu}$ has been proved to be always an integer function of the roots. Hence the coefficient of $x^\iota$ will be zero, and so more generally the first power of $x$ in $\Syz_{v,\nu}$, of which the coefficient is not zero, will be $x^{\iota-\omega}$, subject to the condition (since evidently the weight of the several coefficients goes on increasing by units as the degree of the terms in $x$ decreases by the same) that $\omega$ be not less than $(m-\iota)(\iota-n)$; let then $\omega=(m-\iota)(\iota-n)$, $\Syz_{v,\nu}$ becomes of the form $Ax^{\iota-\omega}+Bx^{\iota-\omega-1}+\&c.$, where $A$ is of zero dimensions; but this is impossible if $\iota-\omega<n$, for then $Ax^{\iota-\omega}+\&c.$ is a conjunctive of weight lower than the lowest-weighted simplified residue of the degree $\iota-\omega$. Hence $\omega$ is not greater than $\iota-n$, that is $(m-\iota)(\iota-n)$ is not greater than $\iota-n$, that is $m-\iota$ cannot be greater than 1, that is $\iota$ when intermediate between $m$ and $n$ cannot be less than $m-1$, otherwise $\Syz_{v,\nu}$ will vanish identically. Moreover, when $\iota=m-1$, $\omega=\iota-n$, and $\iota-\omega=n$, and accordingly $\Syz_{v,m-1-v}$ is not merely, as we might know, \emph{à priori} an algebraical, but more simply a numerical multiple of $\phi$ for all values of $v$. The same is of course true also, $m$ being greater than $n$, for every form $\Syz_{v,n-v}$, since this is always a conjunctive of $f$ and $\phi$, of which the former is of a degree higher than the $\Syz$ in question, so that the multiplier of $f$ in this conjunctive must be zero\footnote{It thus appears that if the indices $m$ and $n$ do not differ by at least 3 units, $\Syz$ will have an actual quantitative existence for all values of $\iota$ between 0 and $m+n$; or in other words, the failure in the quantitative existence of the forms $\Syz_\iota$ only begins to show itself when this difference is 3; thus if $m=n+3$, $\Syz_n$ exists, and $\Syz_{n+2}$ exists, but $\Syz_{n+1}=0$.}.

Art.~25.\quad To enter into a further or more detailed examination of the values assumed by $\Syz_{v,\nu}$ for the most general values of $m,n,\iota$, would be to transcend the limits I have proposed to myself in drawing up the present memoir. What we have established is, that to every form of $\Syz_{v,\iota-v}$ appertaining to a value of $\iota$ between 0 and $n$, there is a sort of conjugate form for which $\iota$ lies between $m+n$ and $m$; that for $\iota=m-1$ or $\iota=n$, $\Syz_{v,\iota-v}$ becomes a numerical multiplier of $\phi$; and that when $\iota$ lies in the intermediate region between $n$ and $m-1$, $\Syz_{v,\iota-v}$ vanishes for all values of $v$. I pause only for a moment to put together for the purpose of comparison the forms corresponding to $\iota$ and to $m+n-\iota$. By Art.~16, making $\iota=v+\nu$,
\[
\begin{aligned}
\Syz_\iota={}&\Sigma(x-h_{q_1})(x-h_{q_2})\ldots(x-h_{q_v})\times
(x-\eta_{\xi_1})(x-\eta_{\xi_2})\ldots(x-\eta_{\xi_{\nu}})\\[-0.2em]
&\quad{}\times
\frac{\sbrk{h_{q_1},h_{q_2}\ldots h_{q_v}}{\eta_{\xi_1},\eta_{\xi_2}\ldots\eta_{\xi_{\nu}}}\times
\sbrk{h_{q_{v+1}},h_{q_{v+2}}\ldots h_{q_m}}{\eta_{\xi_{\nu+1}},\eta_{\xi_{\nu+2}}\ldots\eta_{\xi_n}}}{
\sbrk{h_{q_1},h_{q_2}\ldots h_{q_v}}{h_{q_{v+1}},h_{q_{v+2}}\ldots h_{q_m}}\times
\sbrk{\eta_{\xi_1},\eta_{\xi_2}\ldots\eta_{\xi_{\nu}}}{\eta_{\xi_{\nu+1}},\eta_{\xi_{\nu+2}}\ldots\eta_{\xi_n}}}.
\end{aligned}
\]
\NFolio{S}{471}The conjugate form for which $\iota'=m+n-\iota$ and $m-v,n-\nu,v\nu$ take the places of $v,\nu$ and $(m-v)(n-\nu)$, will be got by taking
\[
\begin{aligned}
\Syz_{\iota'}={}&\Sigma(x-h_{q_{v+1}})(x-h_{q_{v+2}})\ldots(x-h_{q_m})\times
(x-\eta_{\xi_{\nu+1}})(x-\eta_{\xi_{\nu+2}})\ldots(x-\eta_{\xi_n})\\[-0.2em]
&\quad{}\times
\frac{\sbrk{h_{q_1},h_{q_2}\ldots h_{q_v}}{\eta_{\xi_1},\eta_{\xi_2}\ldots\eta_{\xi_{\nu}}}\times
\sbrk{h_{q_{v+1}},h_{q_{v+2}}\ldots h_{q_m}}{\eta_{\xi_{\nu+1}},\eta_{\xi_{\nu+2}}\ldots\eta_{\xi_n}}}{
\sbrk{h_{q_1},h_{q_2}\ldots h_{q_v}}{h_{q_{v+1}},h_{q_{v+2}}\ldots h_{q_m}}\times
\sbrk{\eta_{\xi_1},\eta_{\xi_2}\ldots\eta_{\xi_{\nu}}}{\eta_{\xi_{\nu+1}},\eta_{\xi_{\nu+2}}\ldots\eta_{\xi_n}}},
\end{aligned}
\]
which it will be perceived are identical, term for term, in the fractional constant factor, and differ only in the linear functions of $x$, which in $\Syz_\iota$ and in $\Syz_{\iota'}$ are complementary to one another. Our proper business is only with those forms for which $\iota<n$.

Art.~26.\quad It will presently be seen to be necessary to ascertain the numerical relations between $\Syz_{0,\iota}$ and $\Syz_{\iota,0}$ when $\iota<n$, and this naturally brings under our notice the inquiry into the numerical relations which exist between the entire series of forms $\Syz_{v,\iota-v}$ for a given value of $\iota$, corresponding to all values of $v$ between 0 and $\iota$ inclusive.

In order to avoid a somewhat oppressive complication of symbols, I shall take a particular numerical example, that is $m=7$, $n=6$, $\iota=4$, and compare the values of $\Syz_{0,4}$; $\Syz_{1,3}$; $\Syz_{2,2}$; $\Syz_{3,1}$; $\Syz_{4,0}$, all of which we know to be identical [to a numerical factor \emph{près}] with one another and with the second simplified residue to $f$ and $\phi$, that being of the fourth degree in $x$; our object in the subjoined investigation is to determine the numerical ratios of these several forms of $\Syz$ to one another.

First, let $v=0,\nu=4$. The leading coefficient $\Syz_{0,4}$ is
\[
\Sigma\frac{\sbrk{\eta_5\eta_6}{h_1h_2h_3h_4h_5h_6h_7}}{\sbrk{\eta_5\eta_6}{\eta_1\eta_2\eta_3\eta_4}},
\]
which we know \emph{à priori} (it should be observed) to be essentially an \emph{integral} function of the $h$ and the $\eta$ system. In this, the term containing $\eta_6^3$ will be evidently
\[
\Sigma\frac{\sbrk{\eta_5}{h_1h_2h_3h_4h_5h_6h_7}}{\sbrk{\eta_5}{\eta_1\eta_2\eta_3\eta_4}},\tag{A}
\]
the $\eta$ system to which the latter summation relates being now reduced to consist of $\eta_1,\eta_2,\eta_3,\eta_4,\eta_5$. In this expression, again, the coefficient of $\eta_5^3$ is evidently 1. Hence, therefore, the leading coefficient in $\Syz_{0,4}$ contains the term $\eta_5^3\eta_6^3$.

\NFolio{S}{472}Secondly, let $v=1,\nu=3$. The leading coefficient in $\Syz_{1,3}$ becomes
\[
\Sigma\frac{
\sbrk{\eta_1\eta_2\eta_3}{h_1}\times\sbrk{\eta_4\eta_5\eta_6}{h_2h_3h_4h_5h_6h_7}
}{
\sbrk{h_2h_3h_4h_5h_6h_7}{h_1}\times\sbrk{\eta_4\eta_5\eta_6}{\eta_1\eta_2\eta_3}
}.
\]
In this, the factor affecting $\eta_6^3$ will be
\[
\Sigma\frac{
\sbrk{\eta_1\eta_2\eta_3}{h_1}\times\sbrk{\eta_4\eta_5}{h_2h_3h_4h_5h_6h_7}
}{
\sbrk{h_2h_3h_4h_5h_6h_7}{h_1}\times\sbrk{\eta_4\eta_5}{\eta_1\eta_2\eta_3}
},
\]
$\eta_6$ being now understood to be eliminated out of the $\eta$ system included within the above summation. Again, in this latter sum the factor affecting $\eta_5^3$ will be
\[
\Sigma\frac{
\sbrk{\eta_1\eta_2\eta_3}{h_1}\times\sbrk{\eta_4}{h_2h_3h_4h_5h_6h_7}
}{
\sbrk{h_2h_3h_4h_5h_6h_7}{h_1}\times\sbrk{\eta_4}{\eta_1\eta_2\eta_3}
},\tag{B}
\]
$\eta_5$ and $\eta_6$ being now both eliminated out of the $\eta$ system. This last sum can of course only represent a numerical quantity.

So in like manner, again, if $v=2,\nu=2$, the coefficient of $\eta_6^3\eta_5^3$ in $\Syz_{2,2}$ will be similarly reducible to the form
\[
\Sigma\frac{
\sbrk{\eta_1\eta_2}{h_1h_2}\times\sbrk{\eta_3\eta_4}{h_3h_4h_5h_6h_7}
}{
\sbrk{h_3h_4h_5h_6h_7}{h_1h_2}\times\sbrk{\eta_3\eta_4}{h_1h_2}
}\Sic{147}.\tag{C}
\]
So, again, when $v=3,\nu=1$, the coefficient of $\eta_6^3\eta_5^3$ in $\Syz_{3,1}$ will be
\[
\Sigma\frac{
\sbrk{\eta_1}{h_1h_2h_3}\times\sbrk{\eta_2\eta_3\eta_4}{h_4h_5h_6h_7}
}{
\sbrk{h_4h_5h_6h_7}{h_1h_2h_3}\times\sbrk{\eta_2\eta_3\eta_4}{\eta_1}
};\tag{D}
\]
and finally, the coefficient of $\eta_6^3\eta_5^3$ in $\Syz_{0,4}$\Sic{148} will be
\[
\Sigma\frac{
\sbrk{\eta_1\eta_2\eta_3\eta_4}{h_5h_6h_7}
}{
\sbrk{h_5h_6h_7}{h_1h_2h_3h_4}
},\tag{E}
\]
out of all which sums it is to be remembered that $\eta_5$ and $\eta_6$ are supposed excluded from appearing. All these several coefficients being numbers in disguise, we may determine them by giving any values at pleasure to the terms in the $h$ and $\eta$ system.

\NFolio{S}{473}Let now $\eta_1=h_1$, $\eta_2=h_2$, $\eta_3=h_3$, $\eta_4=h_4$, then in (B) it will readily be seen that all the terms included within the sign of summation vanish identically, except the following, namely,---
\[
\begin{array}{c}
\displaystyle
\frac{\sbrk{\eta_1\eta_2\eta_3}{h_4}\times\sbrk{\eta_4}{h_1h_2h_3h_5h_6h_7}}{\sbrk{h_1h_2h_3h_5h_6h_7}{h_4}\times\sbrk{\eta_4}{\eta_1\eta_2\eta_3}},\\[1.1em]
\displaystyle
\frac{\sbrk{\eta_1\eta_2\eta_4}{h_3}\times\sbrk{\eta_3}{h_1h_2h_4h_5h_6h_7}}{\sbrk{h_1h_2h_4h_5h_6h_7}{h_3}\times\sbrk{\eta_3}{\eta_1\eta_2\eta_4}},\\[1.1em]
\displaystyle
\frac{\sbrk{\eta_1\eta_3\eta_4}{h_2}\times\sbrk{\eta_2}{h_1h_3h_4h_5h_6h_7}}{\sbrk{h_1h_3h_4h_5h_6h_7}{h_2}\times\sbrk{\eta_2}{\eta_1\eta_3\eta_4}},\\[1.1em]
\displaystyle
\frac{\sbrk{\eta_2\eta_3\eta_4}{h_1}\times\sbrk{\eta_1}{h_2h_3h_4h_5h_6h_7}}{\sbrk{h_2h_3h_4h_5h_6h_7}{h_1}\times\sbrk{\eta_1}{\eta_2\eta_3\eta_4}}.
\end{array}
\]
In each of these expressions the first factor of the numerator is identical in value (by reason of the equations $h_1=\eta_1,h_2=\eta_2,h_3=\eta_3,h_4=\eta_4$) with $(-)^3\times$ the second factor of the denominator, and the second factor of the numerator with $(-)^6\times$ the first factor of the denominator; hence the coefficient of $\eta_5^3\eta_6^3$ in $\Syz_{1,3}$ is $-4$.

In like manner the only effective terms of $\Syz_{2,2}$ will be
\[
\begin{array}{ccc}
\displaystyle \frac{\sbrk{\eta_1\eta_2}{h_3h_4}\times\sbrk{\eta_3\eta_4}{h_1h_2h_5h_6h_7}}{\sbrk{h_1h_2h_5h_6h_7}{h_3h_4}\times\sbrk{\eta_3\eta_4}{\eta_1\eta_2}},
&
\displaystyle \frac{\sbrk{\eta_3\eta_4}{h_1h_2}\times\sbrk{\eta_1\eta_2}{h_3h_4h_5h_6h_7}}{\sbrk{h_3h_4h_5h_6h_7}{h_1h_2}\times\sbrk{\eta_1\eta_2}{\eta_3\eta_4}},\\[1.2em]
\displaystyle \frac{\sbrk{\eta_1\eta_3}{h_2h_4}\times\sbrk{\eta_2\eta_4}{h_1h_3h_5h_6h_7}}{\sbrk{h_1h_3h_5h_6h_7}{h_2h_4}\times\sbrk{\eta_2\eta_4}{\eta_1\eta_3}},
&
\displaystyle \frac{\sbrk{\eta_2\eta_4}{h_1h_3}\times\sbrk{\eta_1\eta_3}{h_2h_4h_5h_6h_7}}{\sbrk{h_2h_4h_5h_6h_7}{h_1h_3}\times\sbrk{\eta_1\eta_3}{\eta_2\eta_4}},\\[1.2em]
\displaystyle \frac{\sbrk{\eta_1\eta_4}{h_2h_3}\times\sbrk{\eta_2\eta_3}{h_1h_4h_5h_6h_7}}{\sbrk{h_1h_4h_5h_6h_7}{h_2h_3}\times\sbrk{\eta_1\eta_4}{\eta_2\eta_3}}\Sic{149},
&
\displaystyle \frac{\sbrk{\eta_2\eta_3}{h_1h_4}\times\sbrk{\eta_1\eta_4}{h_2h_3h_5h_6h_7}}{\sbrk{h_2h_4h_5h_6h_7}{h_1h_3}\times\sbrk{\eta_2\eta_3}{\eta_1\eta_4}}\Sic{150}.
\end{array}
\]
Any other term will necessarily contain in the numerator a factor, whose symbolical representation will contain one of the quantities $\eta_1,\eta_2,\eta_3,\eta_4$, in the upper line, and one of the quantities $h_1,h_2,h_3,h_4$, having the same subscript
\NFolio{S}{474}index, in the lower line, and which will therefore vanish; the number of effective terms being evidently the number of ways in which four things can be combined 2 and 2 together, and the value of each term is evidently $(-)^{2\,2}(-1)^{2\,5}1$, so that the entire value of the coefficient of $\eta_5^3\eta_6^3$ in $\Syz_{2,2}$ is $+6$.

Precisely in the same manner, we shall find that the leading coefficient in $\Syz_{3,1}$ will contain the term $-4\eta_5^3\eta_6^3$, the $(-1)$ resulting from the operation $(-1)^{1\,3}(-)^{3\,4}$, and in $\Syz_{4,0}$ the term $+\eta_5^3\eta_6^3$, the $+1$ resulting from the operation $(-1)^{4\,3}$. Hence it appears that $\Syz_{0,4};\ \Syz_{1,3};\ \Syz_{2,2};\ \Syz_{3,1};\ \Syz_{4,0}$ are to one another in the ratios of $1;-4;6;-4;1$; and so in general for any values of $m,n,\iota$ ($\iota$ being less than $m$ and less than $n$) it will be found that
\[
\Syz_{0,\iota},\quad \Syz_{1,\iota-1},\quad \Syz_{2,\iota-2}\ldots\Syz_{\iota,0}
\]
will be in the ratios of the numbers
\[
1;\quad (-1)^{m-1}\iota;\quad
(-1)^{2(m-2)}\iota\,\frac{\iota-1}{2};\quad
(-1)^{3(m-3)}\iota\,\frac{\iota-1}{2}\,\frac{\iota-2}{3},\quad\ldots;\quad
(-1)^{\iota(m-\iota)}.
\]

Art.~27.\quad The method employed in the preceding investigation will enable us to affix the proper sign and numerical factor to $\Syz_{0,\iota}$ or $\Syz_{\iota,0}$, or in general to $\Syz_{v,\iota-v}$, in order that it may represent the Bezoutian secondary of the degree $\iota$ in $x$. This latter has been already identified with the simplified residue obtained by expanding $\frac{\phi x}{fx}$ under the form of an improper continued fraction. For this purpose, it will be sufficient to compare a single term of any such $\Syz$ with the corresponding one in the Symmorphic Bezoutian secondary. Let us first suppose that $m=n$, $f$ and $\phi$ being of the same degree. A glance at the form of the Bezoutian square will show that if we form the Bezoutian secondary of the degree $(n-i)$ in $x$, the coefficient of its leading term will contain the term $(-)^{(i-1)\frac{i}{2}}(0,i)^i$; $(0,i)$ as usual denoting the product of the coefficient of $x^n$ in $f$ by the coefficient of $x^{n-i}$ in $\phi$, less the product of the coefficient of $x^n$ in $\phi$ by that of $x^{n-i}$ in $f$; and as we suppose the first coefficients in $f$ and $\phi$ to be each 1, if we term the other coefficients last spoken of $a_i$ and $\alpha_i$ respectively, this said coefficient of the leading term of the $i$th Bezoutian secondary will contain the term $(-)^{(i-1)\frac{i}{2}}(\alpha_i-a_i)^i$, and consequently $(-1)^{(i-1)\frac{i}{2}}\alpha_i^i$ and $(-)^{i\frac{i+1}{2}}a_i^i$.

Now by the like reasoning to that employed in the preceding article, the coefficient of the leading term in $\Syz_{m-i,0}$, that is
\[
\Sigma(x-h_{q_{i+1}})(x-h_{q_{i+2}})\ldots(x-h_{q_m})
\frac{\sbrk{h_{q_1},h_{q_2}\ldots h_{q_i}}{\eta_1,\eta_2\ldots\eta_m}}{\sbrk{h_{q_1},h_{q_2}\ldots h_{q_i}}{h_{q_{i+1}},h_{q_{i+2}}\ldots h_{q_m}}},
\]
\NFolio{S}{475}will contain the quantity $\Sigma(h_1h_2h_3\ldots h_i)^i$, and therefore will contain a term $\{\Sigma(h_1h_2h_3\ldots h_i)\}^i$, that is $(-)^{ii}a_i^i$, which is equal to $(-)^ia_i^i$, since $(i-1)i$ is always even. Hence
\[
\Syz_{m-i,0}=(-)^{i\frac{i-1}{2}}\times\hbox{the corresponding Bezoutian secondary.}
\]
Art.~28.\quad The above applies to the case where we have supposed $m=n$. 
When this equality does not exist we may proceed as follows. Prefix to $\phi x$, the first coefficient of which is still supposed to be 1, a term $\epsilon x^m$, where $\epsilon$ is positive and indefinitely small, and let $\phi x$ so augmented be called $\Phi(x)$. Then if $\eta_1,\eta_2\ldots\eta_n$ are the roots of $\phi x$, $\eta_1,\eta_2\ldots\eta_n$, together with the $(m-n)$ values of $\left(\frac1\epsilon\right)^{\frac1{m-n}}$, will be the roots of $\Phi(x)$.

But it has already been proved that when (as here supposed) the first coefficient of $fx$ is 1, the Bezoutian secondaries to $f$ and $\phi$ will be identical with those to $f$ and $\Phi$ respectively; at least it has been proved that these latter, when $\epsilon=0$, but the form of $\Phi$ is preserved, become identical with the former, and consequently the same is true when $\epsilon$ is taken indefinitely small. Now if we call the $(m-n)$ roots of $\Phi$ which do not belong to $\phi$, $\eta_{n+1},\eta_{n+2}\ldots\eta_m$, and make
\[
\Psi_{m-i,0}=\Sigma(x-h_{q_{i+1}})(x-h_{q_{i+2}})\ldots(x-h_{q_m})
\frac{\sbrk{h_{q_1},h_{q_2}\ldots h_{q_i}}{\eta_1,\eta_2\ldots\eta_m}}{\sbrk{h_{q_1},h_{q_2}\ldots h_{q_i}}{h_{q_{i+1}},h_{q_{i+2}}\ldots h_{q_m}}}\Sic{151},
\]
we have
\[
\Psi_{m-i,0}=\Sigma P(h_{q_1},h_{q_2}\ldots h_{q_i})
\sbrk{h_{q_1},h_{q_2}\ldots h_{q_i}}{\eta_{n+1},\eta_{n+2}\ldots\eta_m},
\]
where
\[
P(h_{q_1},h_{q_2}\ldots h_{q_i})=(x-h_{q_{i+1}})(x-h_{q_{i+2}})\ldots(x-h_{q_m})
\frac{\sbrk{h_{q_1},h_{q_2}\ldots h_{q_i}}{\eta_1,\eta_2\ldots\eta_m}}{\sbrk{h_{q_1},h_{q_2}\ldots h_{q_i}}{h_{q_{i+1}},h_{q_{i+2}}\ldots h_{q_m}}}.
\]
But since $\eta_{n+1},\eta_{n+2}\ldots\eta_m$ are infinite in value,
\[
\sbrk{h_{q_1},h_{q_2}\ldots h_{q_i}}{\eta_{n+1},\eta_{n+2}\ldots\eta_m}
=\{(-\eta_{n+1})(-\eta_{n+2})\ldots(-\eta_m)\}^i\left(\frac1\epsilon\right)^i.
\]
Hence
\[
\Psi_{m-i,0}=\left(\frac1\epsilon\right)^i\Sigma P(h_{q_1},h_{q_2}\ldots h_{q_i})
=\left(\frac1\epsilon\right)^i\Syz_{m-i,0},
\]
and
\[
\Syz_{m-i,0}=\epsilon^i\Psi_{m-i,0}.
\]
But by what has been shown antecedently, taking account of the fact of the
\NFolio{S}{476}leading coefficient of $\Phi$ being $\epsilon$ in place of 1, which introduces the factor $\epsilon^i$, we have
\[
\epsilon^i\Psi_{m-i,0}=(-)^{(i-1)\frac{i}{2}}B'_i,
\]
where $B'_i$ is the Bezoutian secondary of the $(m-i-1)$th degree in $x$ to $f$ and $\phi$; but $B'_i$ has been proved $=B_i$, the Bezoutian secondary of the same degree to $f$ and $\phi$; hence
\[
\Syz_{m-i,0}=(-)^{i\frac{i-1}{2}}B_i.
\]

Art.~29.\quad If now we return to the syzygetic equation,
\[
\tau f-t\phi+\Syz=0,
\]
$\Syz$ may be treated as known, having in fact been completely determined as a function of the roots, as well in its most general form, as also so as to represent the simplified residues to $f$ and $\phi$ in the preceding articles; it remains to determine the values of $\tau$ and $t$ as functions of the roots corresponding to any allowable form of $\Syz$, but I shall confine the investigation to the case where $\Syz$ is the lowest-weighted conjunctive or, which is the same thing, a simplified residue to $f$ and $\phi$ of any given degree in $x$; each value of $\frac{\tau}{t}$ will then represent one of the convergents to $\frac{\phi}{f}$ when expanded under the form of a continued fraction. If $\Syz$ be of the $\iota$th degree in $x$, $\tau$ is of the degree $(n-\iota-1)$ and $t$ of the degree $(m-\iota-1)$. This being supposed, and calling $n-\iota-1=\nu$, $m-\iota-1=\mu$, I say that $t$ will be represented by $G$ and $\tau$ by $\Gamma$, where
\[
G=(-)^\iota\Sigma(x-h_{q_1})(x-h_{q_2})\cdots(x-h_{q_\mu})
\frac{\sbrk{h_{q_1},h_{q_2}\ldots h_{q_\mu}}{\eta_1,\eta_2\ldots\eta_n}}
{\sbrk{h_{q_1},h_{q_2}\ldots h_{q_\mu}}{h_{q_{\mu+1}},h_{q_{\mu+2}}\ldots h_{q_m}}},
\]
and $\tau$ is an analogous form $\Gamma$; $h_1,h_2\ldots h_m$, as heretofore, being the roots of $f$, and $\eta_1,\eta_2\ldots\eta_n$ of $\phi$. To fix the ideas and make the demonstration more immediately seizable, give $m$ and $n$ specific values; thus let $m=5,n=4,\iota=2$, so that $\mu=5-2-1=2$. Put $\Syz$ under the form $\Syz_{\iota,0}$, so that $\Syz$ in the case before us
\[
=\Sigma(x-h_{q_1})(x-h_{q_2})
\frac{\sbrk{h_{q_3}h_{q_4}h_{q_5}}{\eta_1\eta_2\eta_3\eta_4}}
{\sbrk{h_{q_3}h_{q_4}h_{q_5}}{h_{q_1}h_{q_2}}}.
\]
Now make $x=h_1$, then $f=0$, and $\Syz$ becomes
\[
\Sigma(h_1-h_{q_1})(h_1-h_{q_2})
\frac{\sbrk{h_{q_3}h_{q_4}h_{q_5}}{\eta_1\eta_2\eta_3\eta_4}}
{\sbrk{h_{q_3}h_{q_4}h_{q_5}}{h_{q_1}h_{q_2}}},
\]
\NFolio{S}{477}that is
\[
\Sigma
\frac{\sbrk{h_1}{h_4h_5}\sbrk{h_1h_2h_3}{\eta_1\eta_2\eta_3\eta_4}}
{\sbrk{h_1h_2h_3}{h_4h_5}},
\]
$h_1$ being kept constant in the above sum, but $h_2,h_3,h_4,h_5$ being partitionable in all the six possible ways into two groups, as into $h_4,h_5;h_2,h_3$ in the term above expressed. This sum is evidently identical with
\[
\Sigma\frac{\sbrk{h_1h_2h_3}{\eta_1\eta_2\eta_3\eta_4}}{\sbrk{h_2h_3}{h_4h_5}},
\quad\hbox{that is}\quad
\sbrk{h_1}{\eta_1\eta_2\eta_3\eta_4}\times
\Sigma\frac{\sbrk{h_2h_3}{\eta_1\eta_2\eta_3\eta_4}}{\sbrk{h_2h_3}{h_4h_5}}.
\]
Again, $\phi$ becomes
\[
\sbrk{h_1}{\eta_1\eta_2\eta_3\eta_4}.
\]
Hence $t=\frac{\Syz}{\phi}$ becomes
\[
\Sigma\frac{\sbrk{h_2h_3}{\eta_1\eta_2\eta_3\eta_4}}{\sbrk{h_2h_3}{h_4h_5}}.
\]
But, when $x=h_1$, $\frac{G}{(-)^\iota}$ becomes
\[
\sbrk{h_1}{h_2h_3}
\frac{\sbrk{h_2h_3}{\eta_1\eta_2\eta_3\eta_4}}{\sbrk{h_2h_3}{h_1h_4h_5}},
\]
that is
\[
=\frac{\sbrk{h_1}{h_2h_3}}{\sbrk{h_2h_3}{h_1}}\,
\frac{\sbrk{h_2h_3}{\eta_1\eta_2\eta_3\eta_4}}{\sbrk{h_2h_3}{h_4h_5}},
\]
\[
=(-1)^\iota t.
\]
Thus when $x=h_1$, $t=G$. In like manner, when $x=h_2$, or $h_3$, or $h_4$, or $h_5$, $t$ always $=G$; but $t$ and $G$ are both functions of $x$ of the same, namely of only two, dimensions in $x$. Hence $t$ is identical with $G$. So in general it may be proved, that whenever $x=h_1$\Sic{152} or $h_2$ or $h_3\ldots$ or $h_n$, $t$ and $G$, which are each of only $(m-1-\iota)$ dimensions in $x$, are equal. Hence universally $t=G$, as was to be shown. To find $\tau$ we must avail ourselves of the symmorphic, or as we may better say (it being at the opposite extremity of the scale of forms), the antimorphic, value of $\Syz$ represented by $\Syz_{0,\iota}$, taking care to preserve $\Syz$ strictly identical under both forms of representation, in point of sign as well as quantity. That is to say, we must make
\NFolio{S}{478}\[
\begin{aligned}
\Syz_{0,\iota}&=(-)^{\iota(m-\iota)}\Sigma(x-\eta_{q_1})(x-\eta_{q_2})\cdots(x-\eta_{q_\iota})
\frac{\sbrk{h_1,h_2\ldots h_m}{\eta_{q_{\iota+1}},\eta_{q_{\iota+2}}\ldots h_{q_n}}}
{\sbrk{\eta_{q_{\iota+1}},\eta_{q_{\iota+2}}\ldots\eta_{q_n}}{\eta_{q_1},\eta_{q_2}\ldots\eta_{q_\iota}}}\Sic{153}\\
&=(-)^\omega\Sigma(x-\eta_{q_1})(x-\eta_{q_2})\cdots(x-\eta_{q_\iota})
\frac{\sbrk{\eta_{q_{\iota+1}},\eta_{q_{\iota+2}}\ldots\eta_{q_n}}{h_1,h_2\ldots h_m}}
{\sbrk{\eta_{q_{\iota+1}},\eta_{q_{\iota+2}}\ldots\eta_{q_n}}{\eta_{q_1},\eta_{q_2}\ldots\eta_{q_\iota}}},
\end{aligned}
\]
where
\[
\omega=\iota(m-\iota)+m(n-\iota),
\]
so that
\[
(-)^\omega=(-)^{m\iota-\iota+mn-m\iota}=(-)^{mn-\iota};
\]
and consequently the same reasoning as was applied to $t$ to prove $t=G$, will serve to show that $-\tau=\Gamma$, where
\[
\Gamma=(-)^{mn}\Sigma(x-\eta_{\xi_1})(x-\eta_{\xi_2})\cdots(x-\eta_{\xi_\nu})
\frac{\sbrk{\eta_{\xi_1},\eta_{\xi_2}\ldots\eta_{\xi_\nu}}{h_1,h_2\ldots h_m}}
{\sbrk{\eta_{\xi_1},\eta_{\xi_2}\ldots\eta_{\xi_\nu}}{\eta_{\xi_{\nu+1}},\eta_{\xi_{\nu+2}}\ldots\eta_{\xi_n}}},
\]
or
\[
\tau=(-)^\omega\Sigma(x-\eta_{\xi_1})(x-\eta_{\xi_2})\cdots(x-\eta_{\xi_\nu})
\frac{\sbrk{h_1,h_2\ldots h_m}{\eta_{\xi_1},\eta_{\xi_2}\ldots\eta_{\xi_\nu}}}
{\sbrk{\eta_{\xi_1},\eta_{\xi_2}\ldots\eta_{\xi_\nu}}{\eta_{\xi_{\nu+1}},\eta_{\xi_{\nu+2}}\ldots\eta_{\xi_n}}},
\]
where
\[
\omega=mn-1-m\nu=mn-1-m(n-\iota-1)=m\iota+m-1.
\]

Art.~30.\quad I have not succeeded in throwing $t$ and $\tau$ under any other than the single forms for each above given, and it is remarkable that whilst apparently $t$ and $\tau$ admit only of this single representation, $\Syz$ admits of the variety of forms included under the general symbol $\Syz_{v,\iota-v}$ for a given value of $\iota$; and it ought to be remarked that these forms, although the most perfectly symmetrical and exactly balanced representations, and for that reason possibly the most commodious for the ascertainment of the allotrious factor belonging to them respectively, by no means exhaust the almost infinite variety of modes by which the simplified residues, that is, the hekistobarytic, or if we like so to call them, the prime conjunctives, admit of being represented as functions of the roots of the given functions; for if in Art.~16, instead of writing
\[
R=\frac{\sbrk{h_{q_1},h_{q_2}\ldots h_{q_v}}{\eta_{\xi_1},\eta_{\xi_2}\ldots\eta_{\xi_{\nu}}}}
{\sbrk{h_{q_1},h_{q_2}\ldots h_{q_v}}{h_{q_{v+1}},h_{q_{v+2}}\ldots h_{q_m}}\times
\sbrk{\eta_{\xi_1},\eta_{\xi_2}\ldots\eta_{\xi_{\nu}}}{\eta_{\xi_{\nu+1}},\eta_{\xi_{\nu+2}}\ldots\eta_{\xi_n}}},
\]
\NFolio{S}{479}we had made
\[
R=\frac{P(h_{q_1},h_{q_2}\ldots h_{q_v};\eta_{\xi_1},\eta_{\xi_2}\ldots\eta_{\xi_{\nu}})}
{\sbrk{h_{q_1},h_{q_2}\ldots h_{q_v}}{h_{q_{v+1}},h_{q_{v+2}}\ldots h_{q_m}}\times
\sbrk{\eta_{\xi_1},\eta_{\xi_2}\ldots\eta_{\xi_{\nu}}}{\eta_{\xi_{\nu+1}},\eta_{\xi_{\nu+2}}\ldots\eta_{\xi_m}}}\Sic{154},
\]
where $P$ represents any function symmetrical in respect of $h_{q_1},h_{q_2}\ldots h_{q_v}$, and also in respect of $\eta_{\xi_1},\eta_{\xi_2}\ldots\eta_{\xi_{\nu}}$, (the interchanges, that is to say, between one $h$ and another $h$, or between one $\eta$ and another $\eta$, leaving $P$ unaltered), it might be shown that the value of $\Syz_{v,\nu}$ resulting from the introduction of this more general value of $R$ would (as for the particular value assumed) always be expressible as an integral function of the roots; and consequently, if $P$ be taken of the same dimensions in the roots as the numerator of $R$ previously assumed, that is $v\nu$, $\Syz_{v,\nu}$ would continue to be (unless indeed it vanish) identical (to some numerical factor \emph{près}) with the corresponding simplified residue. If, on the other hand, $P$ be taken of less than $v\nu$ dimensions in $h$ and $\eta$, we know \emph{à priori} that $\Syz_{v,\nu}$ must vanish, as otherwise we should have a conjunctive of a weight less than the minimum weight. When $P$ is of the proper \emph{amount} of weight $v\nu$, it is I think probable that another condition as to the \emph{distribution} of the weight will be found to be necessary in order that $\Syz_{v,\nu}$ may not vanish, namely, that the highest power of any single $h$ in $P$ shall not exceed $v$, nor the highest power of any single $\eta$ exceed $\nu$. But as I have not had leisure to enter upon the inquiry, the verification or disproval of this supposed law, and more generally the evolution of the allotrious numerical factor introduced into $\Syz_{v,\nu}$ by assigning any particular form to $P$ satisfying the necessary conditions of amount and distribution of weight, must be reserved, amongst other points connected with the theory of the remarkable forms (19) Art.~15, as a subject for future investigation.

Art.~31.\quad A property of continued fractions, which, if known, I have not met with in any treatise on the subject (but which has been already cursorily alluded to in these pages), gives rise to a remarkable property of reciprocity connecting $\tau$ and $t$ severally with $\Syz$ in the syzygetic equation $\tau f-t\phi+\Syz=0$.

Let the successive convergents to the ordinary continued fraction
\[
\cfrac1{q_1+\cfrac1{q_2+\cfrac1{q_3+\cdots\cfrac1{q_{i-1}+\cfrac1{q_i}}}}}
\]
be called
\[
\frac{l_1}{m_1},\quad \frac{l_2}{m_2}\ldots\frac{l_{i-1}}{m_{i-1}},\quad\frac{l_i}{m_i},
\]
respectively; it is well known that
\[
m_{i-1}l_i-m_il_{i-1}=(-)^{i-1}1;
\]
\NFolio{S}{480}but I believe that it has not been observed that this is only the extreme case of a much more general equation, namely
\[
m_{i-\rho}l_i-m_il_{i-\rho}=(-)^{i-\rho}\mu_{\rho-1}\footnotemark,
\]\footnotetext{See \emph{London and Edinburgh Philosophical Magazine}, ``On a Fundamental Theorem in the Theory of Continued Fractions,'' Vol.~\textsc{vi}., October, 1853.}%
where $\mu_1,\mu_2\ldots\mu_i$ denote respectively the denominators to the convergents to the continued fractions formed with the quotients taken in a reverse order, that is, the continued fraction
\[
\cfrac1{q_i+\cfrac1{q_{i-1}+\cfrac1{q_{i-2}+\cdots+\cfrac1{q_2+\cfrac1{q_1}}}}}.
\]
This is easily proved when $\rho=1$; $\mu_0$ is of course (as usual) to be considered 1. So more simply for the improper continued fraction,
\[
\frac{l_i}{m_i}=\cfrac1{q_1-\cfrac1{q_2-\cdots\cfrac1{q_{i-1}-\cfrac1{q_i}}}},
\]
of which the convergents are supposed to be
\[
\frac{l_1}{m_1},\quad\frac{l_2}{m_2}\ldots\frac{l_{i-1}}{m_{i-1}},\quad\frac{l_i}{m_i},
\]
and the reverse fraction
\[
\cfrac1{q_i-\cfrac1{q_{i-1}\cdots\cfrac1{q_2-\cfrac1{q_1}}}},
\]
of which the convergents are supposed to be
\[
\frac{\lambda_1}{\mu_1},\quad\frac{\lambda_2}{\mu_2}\ldots\frac{\lambda_i}{\mu_i},
\]
we have the more simple equation
\[
l_im_{i-\rho}-l_{i-\rho}m_i+\mu_{\rho-1}=0.
\]
And it is well known, or at all events easily demonstrable, that
\[
\frac{l_{i-1}}{l_i}=\cfrac1{q_i-\cfrac1{q_{i-1}-\cfrac1{q_{i-2}\cdots\cfrac1{q_2}}}},
\qquad
\frac{m_{i-1}}{m_i}=\cfrac1{q_i-\cfrac1{q_{i-1}-\cfrac1{q_{i-2}\cdots\cfrac1{q_2-\cfrac1{q_1}}}}}.
\]

Art.~32.\quad If now we use subscript indices to denote the degree in $x$ of the quantities to which they are affixed, we have the general syzygetic equation
\[
K\tau_{n-\iota-1}f_m-Kt_{m-\iota-1}\phi_n+K\Syz_\iota=0,
\]
where $K$, a constant (which I have given the means of determining in the first section), being rightly assumed, $K\tau_{n-\iota-1},Kt_{m-\iota-1}$ become the numerator and denominator respectively of one of the convergents to $\frac{\phi}{f}$, expressed as
\NFolio{S}{481}an improper continued fraction, and $K\Syz_\iota$ becomes the denominator to one of the convergents to $\frac{t_{m-1}}{f}$, or, which is the same thing, to $\frac{\tau_{n-1}}{\phi}$.\footnote{Since $\iota$ is always supposed less than $n$ ($n$ being the degree of the lower degreed of the two functions $f$ and $\phi$), the fact of the last quotient to $\frac{t_{m-1}}{f}$ being wanting to $\frac{\tau_{n-1}}{\phi}$ will not affect the accuracy of the statement in the text above, since this latter will contain as many quotients as can in any case be required for expressing $\Syz_\iota$.} Conversely, it is obvious that if we adopt as our primitive functions $cf_m$ and $t_{m-1}$, $c$ being the value of $K$ when $\iota=0$, we shall obtain as the general form of our syzygetic equation, bearing in mind that $(m-1)$ now replaces $n$,
\[
cK'\tau_{n-\iota-1}f_m-K'\Syz_{m-\iota-1}t_{m-1}+K't_\iota=0;
\]
and similarly, if we adopt as our primitive functions $\tau_{n-1}$ and $c\phi_n$, we obtain for our general syzygetic equation, observing that $(n-1)$ now replaces $m$,
\[
K'\Syz_{n-\iota-1}\tau_{n-1}-cK't_{m-\iota-1}\phi_n+K'\tau_\iota=0;
\]
so that (making abstraction of the constant factors and looking merely to the forms of the several functions which enter into the equations) we see that on the first hypothesis, namely of $t_{m-1}$ being substituted for $\phi_n$, the conjunctives of each degree in $x$ change places with the second conjunctive factors, that is the original multipliers of $\phi$ of the same degree in $x$, and \emph{vice versâ}; and in the second hypothesis, where $\tau_{n-1}$ takes the place of $f_m$, the conjunctives of each degree in $x$ change places with the first conjunctive factors, that is the original multipliers of $f$ of the same degree in $x$, and \emph{vice versâ}; $t_{m-1}$ and $\tau_{n-1}$ being respectively multipliers of $\phi$ and $f$, such that the difference of the respective products is independent of $x$. These results ought to be capable of being verified by aid of our general formulæ for $t,\tau,\Syz$, and as this verification will serve to exhibit in a clearer light the nature of the reciprocity between the conjunctives and the conjunctive factors, it may be not uninteresting to set it out.

Art.~33.\quad As usual, let $h_1,h_2\ldots h_m$ be the roots of $fx$, and $\eta_1,\eta_2\ldots\eta_n$ the roots of $\phi x$; the last conjunctive factor to $\phi$, which is of the degree $(m-1)$ in $x$, will be represented, neglecting powers of $(-)$, by $t_{m-1}$, where
\[
t_{m-1}=\Sigma(x-h_{q_1})(x-h_{q_2})\cdots(x-h_{q_{m-1}})
\frac{\sbrk{h_{q_1},h_{q_2}\ldots h_{q_{m-1}}}{\eta_1,\eta_2\ldots\eta_n}}
{\sbrk{h_{q_m}}{h_{q_1},h_{q_2}\ldots h_{q_{m-1}}}}.
\]

If now we for greater simplicity make $t_{m-1}=t(x)$, and call the roots of $t$, $\eta'_1,\eta'_2\ldots\eta'_{m-1}$, any such quantity as
\[
\begin{aligned}
\sbrk{h_{q_m}}{\eta'_1,\eta'_2\ldots\eta'_{m-1}}
&=t(h_{q_m})\\
&=(h_{q_m}-h_{q_1})(h_{q_m}-h_{q_2})\cdots(h_{q_m}-h_{q_{m-1}})\\[-0.2em]
&\quad\times
\frac{\phi(h_{q_1})\phi(h_{q_2})\cdots\phi(h_{q_{m-1}})}{(h_{q_m}-h_{q_1})(h_{q_m}-h_{q_2})\cdots(h_{q_m}-h_{q_{m-1}})}
\end{aligned}
\]
\[
=\phi(h_{q_1})\phi(h_{q_2})\cdots\phi(h_{q_{m-1}})
=R\frac1{\phi(h_{q_m})},
\]
\NFolio{S}{482}$R$ denoting a constant independent of the root $h_{q_m}$ selected, in fact the resultant of the two functions $fx$ and $\phi x$, that is to say,
\[
\phi(h_1)\phi(h_2)\phi(h_3)\cdots\phi(h_m).
\]

But by our general formulæ the simplified residue to $fx$ and $t(x)$ of the $\iota$th degree in $x$ will be represented by
\[
\Syz'_{\iota,0}=\Sigma(x-h_{q_1})(x-h_{q_2})\cdots(x-h_{q_\iota})
\left\{\frac{\sbrk{h_{q_{\iota+1}},h_{q_{\iota+2}}\ldots h_{q_m}}{\eta'_1,\eta'_2\ldots\eta'_{m-1}}}
{\sbrk{h_{q_1},h_{q_2}\ldots h_{q_\iota}}{h_{q_{\iota+1}},h_{q_{\iota+2}}\ldots h_{q_m}}}\right\};
\]
therefore
\[
\Syz'_{\iota,0}=\Sigma(x-h_{q_1})(x-h_{q_2})\cdots(x-h_{q_\iota})\times
\left\{R^{m-\iota}\frac{\phi(h_{q_{\iota+1}})^{-1}\phi(h_{q_{\iota+2}})^{-1}\cdots\phi(h_{q_m})^{-1}}
{\sbrk{h_{q_1},h_{q_2}\ldots h_{q_\iota}}{h_{q_{\iota+1}},h_{q_{\iota+2}}\ldots h_{q_m}}}\right\}
\]
\[
=R^{m-\iota-1}\Sigma(x-h_{q_1})(x-h_{q_2})\cdots(x-h_{q_\iota})
\frac{\phi(h_{q_1})\phi(h_{q_2})\cdots\phi(h_{q_\iota})}
{\sbrk{h_{q_1},h_{q_2}\ldots h_{q_\iota}}{h_{q_{\iota+1}},h_{q_{\iota+2}}\ldots h_{q_m}}},
\]
or
\[
\Syz'_\iota=R^{m-\iota-1}t_\iota,
\]
the relation which was to be obtained. So conversely, in precisely the same manner, calling $t'_\iota$ the conjunctive factor of the degree $\iota$ in $x$ to $t(x)$ in the syzygetic equation which connects $fx$ and $t(x)$ with a corresponding simplified residue, we have
\[
t'_\iota=\Sigma(x-h_{q_1})(x-h_{q_2})\cdots(x-h_{q_\iota})
\frac{\sbrk{h_{q_1},h_{q_2}\ldots h_{q_\iota}}{\eta'_1,\eta'_2\ldots\eta'_{m-1}}}
{\sbrk{h_{q_1},h_{q_2}\ldots h_{q_\iota}}{h_{q_{\iota+1}},h_{q_{\iota+2}}\ldots h_{q_m}}}
\]
\[
=R^{\iota-1}\Sigma(x-h_{q_1})(x-h_{q_2})\cdots(x-h_{q_\iota})
\frac{\phi(h_{q_{\iota+1}})\phi(h_{q_{\iota+2}})\cdots\phi(h_{q_m})}
{\sbrk{h_{q_1},h_{q_2}\ldots h_{q_\iota}}{h_{q_{\iota+1}},h_{q_{\iota+2}}\ldots h_{q_m}}}
=R^{\iota-1}\Syz_\iota,
\]
the conjugate equation to the one previously obtained\footnote{M. Hermite, by a peculiar method, first discovered one of these two conjugate relations of reciprocity, applicable to the case of Sturm's theorem, where $\phi x=f'x$, and I am indebted to him for bringing the subject under my notice.}.

And evidently the same reasoning serves to establish the reciprocity, or rather reciprocal convertibility, between the $\Syz$ series and the $\tau$ series, when in lieu of the original primitives $fx$ and $\phi x$ we take as our primitives $\tau(x)$ and $\phi x$, $\tau(x)$ being the function which satisfies the equation
\[
\tau(x)fx-t(x)\phi x+\Syz=0.
\]

\NFolio{S}{483}Art.~34.\quad It may be remarked that if $n=m-1$, the last syzygetic equation being thus $t_{m-1}\phi_{m-1}-\tau_{m-2}f_m-\Syz_0=0$\Sic{155}, when $t_{m-1}$ and $f_m$ are taken as the primitives, the corresponding equation will be of the form
\[
t'_{m-1}t_{m-1}-\tau'_{m-2}f_m+\Syz'_0=0;
\]
these two equations must therefore be identical, and consequently $t'_{m-1}=\phi_{m-1}$ (to a numerical factor \emph{près}), so that $t_{m-1}$ and $\phi_{m-1}$ are reciprocal forms; this is also obvious from the consideration that $t'_{m-1}$ must, by the general law of reciprocity (established above), be a residue to $(f_m,\phi_{m-1})$, which the latter function itself may be considered to be. Or the same thing is obvious directly, by writing
\[
t_{m-1}=t(x)=\Sigma(x-h_{q_1})(x-h_{q_2})\ldots(x-h_{q_{m-1}})
\frac{\phi(h_{q_1})\phi(h_{q_2})\ldots\phi(h_{q_{m-1}})}
{(h_{q_m}-h_{q_1})(h_{q_m}-h_{q_2})\ldots(h_{q_m}-h_{q_{m-1}})},
\]
and then making
\[
\begin{aligned}
t'_{m-1}&=\Sigma(x-h_{q_1})(x-h_{q_2})\ldots(x-h_{q_{m-1}})
\frac{t(h_{q_1})t(h_{q_2})\ldots t(h_{q_{m-1}})}
{(h_{q_m}-h_{q_1})(h_{q_m}-h_{q_2})\ldots(h_{q_m}-h_{q_{m-1}})}\\
&=R^{m-1}\Sigma(x-h_{q_1})(x-h_{q_2})\ldots(x-h_{q_{m-1}})
\frac{\phi(h_{q_1})^{-1}\ldots\phi(h_{q_{m-1}})^{-1}}
{(h_{q_m}-h_{q_1})\ldots(h_{q_m}-h_{q_{m-1}})}\\
&=R^{m-2}\Sigma(x-h_{q_1})\ldots(x-h_{q_{m-1}})
\frac{\phi(h_{q_m})}{(h_{q_m}-h_{q_1})\ldots(h_{q_m}-h_{q_{m-1}})},
\end{aligned}
\]
or finally,
\[
t'_{m-1}=R^{m-2}\phi,
\]
as was to be shown.

\Cen{{\scshape Section III.}\par\smallskip
{\itshape On the application of the Theorems in the preceding Section to the expression in terms of the roots of any primitive function of Sturm's auxiliary functions, and the other functions which connect these with the primitive function and its first differential derivative.}}

Art.~35.\quad The formulæ in the preceding Section had reference to the case of two absolutely independent functions and their respective systems of roots: when the functions become so related that the roots of the one system become explicitly or implicitly functions of the roots of the other system, the formulæ will become expressible in terms of these latter alone, and in some cases the terms (of which the sum is always essentially integral) will become separately and individually representable under an integral form. Such, as I shall proceed to show, is the case for two functions, of which one
\NFolio{S}{484}is the differential derivative of the other. When $f$ and $\phi$ are thus related, so that $\phi=\frac{df}{dx}$, calling as before $h_1,h_2\ldots h_m$ the roots of $f$, and $\eta_1,\eta_2\ldots\eta_{m-1}$ the roots of $\phi$, we shall have in general
\[
\sbrk{h_{q_{i+1}}}{\eta_1,\eta_2\ldots\eta_{m-1}}=(h_{q_{i+1}}-\eta_1)(h_{q_{i+1}}-\eta_2)\cdots(h_{q_{i+1}}-\eta_{m-1})
\]
\[
=f'h_{q_{i+1}}=\sbrk{h_{q_{i+1}}}{h_{q_1},h_{q_2}\ldots h_{q_i},h_{q_{i+2}}\ldots h_{q_m}}
=\sbrk{h_{q_{i+1}}}{h_{q_1},h_{q_2}\ldots h_{q_i}}\times
\sbrk{h_{q_{i+1}}}{h_{q_{i+2}},h_{q_{i+3}}\ldots h_{q_m}}.
\]
Consequently
\[
\begin{aligned}
\sbrk{h_{q_{i+1}},h_{q_{i+2}}\ldots h_{q_m}}{\eta_1,\eta_2\ldots\eta_{m-1}}
&=\sbrk{h_{q_{i+1}}}{\eta_1,\eta_2\ldots\eta_{m-1}}\times
\sbrk{h_{q_{i+2}}}{\eta_1,\eta_2\ldots\eta_{m-1}}\times\cdots\\
&\quad\times\sbrk{h_{q_m}}{\eta_1,\eta_2\ldots\eta_{m-1}}\\
&=\sbrk{h_{q_{i+1}}}{h_{q_1},h_{q_2}\ldots h_{q_i}}\times
\sbrk{h_{q_{i+1}}}{h_{q_{i+2}},h_{q_{i+3}}\ldots h_{q_{m-1}}}\Sic{156}\\
&\quad\times\sbrk{h_{q_{i+2}}}{h_{q_1},h_{q_2}\ldots h_{q_i}}\times
\sbrk{h_{q_{i+2}}}{h_{q_{i+1}},h_{q_{i+3}}\ldots h_{q_{m-1}}}\\
&\quad\times\cdots\times
\sbrk{h_{q_m}}{h_{q_1},h_{q_2}\ldots h_{q_i}}\times
\sbrk{h_{q_m}}{h_{q_{i+1}},h_{q_{i+2}}\ldots h_{q_{m-1}}}.
\end{aligned}
\]
Hence
\[
\begin{aligned}
\frac{\sbrk{h_{q_{i+1}},h_{q_{i+2}}\ldots h_{q_m}}{\eta_1,\eta_2\ldots\eta_{m-1}}}
{\sbrk{h_{q_{i+1}},h_{q_{i+2}}\ldots h_{q_m}}{h_{q_1},h_{q_2}\ldots h_{q_i}}}
&=\sbrk{h_{q_{i+1}}}{h_{q_{i+2}},h_{q_{i+3}}\ldots h_{q_m}}\\
&\qquad\times\sbrk{h_{q_{i+2}}}{h_{q_{i+1}},h_{q_{i+3}}\ldots h_{q_m}}\times\cdots\times
\sbrk{h_{q_m}}{h_{q_{i+1}},h_{q_{i+2}}\ldots h_{q_{m-1}}}\\
&=(-)^{\frac12(m-i)(m-i-1)}\zeta(h_{q_{i+1}},h_{q_{i+2}}\ldots h_{q_m}),
\end{aligned}
\]
the $\zeta$ denoting the operation of taking the product of the squares of the differences of the quantities which this symbol governs. Hence the Bezoutian secondary to $f$ and $f'$ of the $(m-i-1)$th degree in $x$, namely
\[
(-)^{i\frac{i-1}{2}}\Sigma(x-h_{q_{i+1}})(x-h_{q_{i+2}})\cdots(x-h_{q_m})
\frac{\sbrk{h_{q_1},h_{q_2}\ldots h_{q_i}}{\eta_1,\eta_2\ldots\eta_{m-1}}}
{\sbrk{h_{q_1},h_{q_2}\ldots h_{q_i}}{h_{q_{i+1}},h_{q_{i+2}}\ldots h_{q_m}}},
\]
becomes
\[
\begin{aligned}
&(-)^{i(i-1)}\Sigma\zeta(h_{q_1},h_{q_2}\ldots h_{q_i})
(x-h_{q_{i+1}})(x-h_{q_{i+2}})\cdots(x-h_{q_m})\\
&\qquad=\Sigma\zeta(h_{q_1},h_{q_2}\ldots h_{q_i})
(x-h_{q_{i+1}})(x-h_{q_{i+2}})\cdots(x-h_{q_m}),
\end{aligned}
\]
\NFolio{S}{485}since $(-)^{i(i-1)}=1$; this gives the well-known formulæ (enunciated by me in the \emph{London and Edinburgh Philosophical Magazine} for 1839) for expressing M. Sturm's auxiliary functions in terms of the roots of the primitive, and which I therein stated were immediately deducible from the general formulæ (also enunciated in the same paper) applicable to any two functions. These more general formulæ appear to have completely escaped the notice of M. Sturm and others, who have used the special formulæ applicable to the case of one function becoming the first differential derivative of the other.

Art.~36.\quad In precisely the same manner, if we form as usual the ordinary syzygetic equation
\[
tf'x-\tau fx+\Syz=0,
\]
we may find the different values of $t$ given by the complementary formulæ; and using $t_i$ to denote the multiplier of the degree $i$ in $x$, that is appertaining to the \emph{residue} of the degree $(m-i-1)$ in $x$, we have
\[
\begin{aligned}
t_i&=\Sigma
\frac{\sbrk{h_{q_1},h_{q_2}\ldots h_{q_i}}{\eta_1,\eta_2\ldots\eta_{m-1}}}
{\sbrk{h_{q_1},h_{q_2}\ldots h_{q_i}}{h_{q_{i+1}},h_{q_{i+2}}\ldots h_{q_m}}}
(x-h_{q_1})(x-h_{q_2})\cdots(x-h_{q_i})\\
&=\Sigma\zeta(h_{q_1},h_{q_2}\ldots h_{q_i})(x-h_{q_1})(x-h_{q_2})\cdots(x-h_{q_i}).
\end{aligned}
\]

Art.~37.\quad Thus, if we make $i=m-1$,
\[
f_1'x=t_{m-1}=\Sigma\zeta(h_{q_1},h_{q_2}\ldots h_{q_{m-1}})(x-h_{q_1})(x-h_{q_2})\cdots(x-h_{q_{m-1}}).
\]

It is evident from the form of $f_1'x$ that it possesses relative to $fx$, the same property as $f'x$, I mean the property that when $x$ is indefinitely near to a real root of $fx$, and is passing from the inferior to the superior side of such root, $\frac{f_1'x}{fx}$\Sic{157} like $\frac{f'x}{fx}$ will pass from being negative to being positive, or in other words, $f'_1x$ and $f'x$ have always the same sign in the immediate vicinity to a real root of $fx$. Hence it follows that $f'_1x$ might be used instead of $f'x$, to produce, by the Sturmian process of common measure, a series of auxiliary functions, which with $fx$ and $f'_1x$ would form a rhizoristic series, that is a series for determining (as in the manner of M. Sturm's ordinary auxiliaries) the number of real roots of $fx$ comprised within given limits. The rhizoristic series generated by this process will, it is easily seen, be (to a constant factor \emph{près}) the denominators (reckoning $+1$ as the denominator in the zero place) of the successive convergents to $\frac{f'x}{fx}$ thrown under the form
\NFolio{S}{486}of a continued fraction
\[
\cfrac1{q_1-\cfrac1{q_2-\cdots\cfrac1{q_{n-1}-\cfrac1{q_n}}}};
\]
M. Sturm's own rhizoristic series, on the contrary, will be (to a constant factor \emph{près}) the denominators of the convergents to the inverse fraction $\frac{f_1'x}{fx}$, which will be of the form
\[
K\left(\cfrac1{q_n-\cfrac1{q_{n-1}-\cdots\cfrac1{q_2-\cfrac1{q_1}}}}\right);
\]
accordingly these two rhizoristic series will be equivalent as regards the number of changes and of combinations of sign (afforded by each) corresponding to any given value of $x$, of which of course the $q$'s are linear functions. This result agrees with what has been demonstrated by me by a more general method (in the \emph{London and Edinburgh Philosophical Magazine}, June and July 1853), where it has been proved, by means of a very simple theorem of determinants, that the two series
\[
\cfrac1{q_1},\quad \cfrac1{q_1-\cfrac1{q_2}},\quad
\cfrac1{q_1-\cfrac1{q_2-\cfrac1{q_3}}},\quad\ldots\quad
\cfrac1{q_1-\cfrac1{q_2-\cfrac1{q_3-\cdots\cfrac1{q_n}}}},
\]
and
\[
\cfrac1{q_n},\quad \cfrac1{q_n-\cfrac1{q_{n-1}}},\quad
\cfrac1{q_n-\cfrac1{q_{n-1}-\cfrac1{q_{n-2}}}},\quad\ldots\quad
\cfrac1{q_n-\cfrac1{q_{n-1}-\cfrac1{q_{n-2}-\cdots\cfrac1{q_1}}}},
\]
always contain (for real values of $q_1,q_2,q_3\ldots q_n$) the same number of positive and negative signs.

Art.~38.\quad Having now determined the general values of $\Syz$ and $t$ in the equation $tf'x-\tau fx+\Syz=0$ as explicit integral functions of the roots of $fx$, the more difficult task remains to assign to $\tau$ its value similarly expressed. This cannot readily be effected by means of substitutions in the general formulæ, the method we adopted for finding $t$ and $\Syz$; but all the other quantities except $\tau$ in the syzygetic equation being integral functions of the roots, it is evident that $\tau$ also must be an integral function of the same, and to obtain it we may use the expression
\[
\tau=\frac{tf'x+\Syz}{fx}.
\]

To obtain the general form of $\tau$ by direct calculation from this formula would however be found to be impracticable; the mode I adopt therefore to discover the general expression for $\tau$ corresponding to different values of $\Syz$, is to ascertain its value on the hypothesis of particular relations existing between the roots of $fx$, and then from the particular values of $\tau$ thus obtained to infer demonstratively its general form, as will be seen below. The demonstration of $\tau$ is unavoidably somewhat long, $\tau$ being in fact represented by a double sum of partial symmetrical functions.

Using the subscript indices of each function as the syzygetic equation to denote its degree in $x$, we have in general
\[
t_{m-i-1}f'x-\tau_{m-i-2}fx+\Syz_i=0,
\]
\NFolio{S}{487}where if we make
\[
h_1-x=k_1,\quad h_2-x=k_2\ldots h_m-x=k_m,
\]
so that
\[
h_i-h_\omega=k_i-k_\omega,
\]
and therefore
\[
\zeta(h_{\theta_1},h_{\theta_2}\ldots h_{\theta_\rho})=
\zeta(k_{\theta_1},k_{\theta_2}\ldots k_{\theta_\rho}),
\]
we have in effect found
\[
\Syz_i=\Sigma k_{q_1}k_{q_2}\cdots k_{q_i}\zeta(k_{q_{i+1}},k_{q_{i+2}}\ldots k_{q_m})
\]
and
\[
t_{m-i-1}=\pm\Sigma k_{q_1}k_{q_2}\cdots k_{q_{m-i-1}}\zeta(k_{q_1},k_{q_2}\ldots k_{q_{m-i-1}});
\]
we have also $f'(x)=(-)^{m-1}\Sigma k_{q_1}k_{q_2}\cdots k_{q_{m-1}}$.

Let us commence with the case where $i=0$; we have then
\[
\Syz_0=\zeta(k_1,k_2\ldots k_m),
\]
\[
t_{m-1}=\Sigma k_{q_1}k_{q_2}\cdots k_{q_{m-1}}\zeta(k_{q_1},k_{q_2}\ldots k_{q_{m-1}});
\]
we have thus
\[
(-)^m\tau_{m-2}k_1k_2\cdots k_m=
\zeta(k_1,k_2\ldots k_m)-
\Sigma k_{q_1}k_{q_2}\cdots k_{q_{m-1}}\times
\Sigma k_{q_1}k_{q_2}\cdots k_{q_{m-1}}\zeta(k_{q_1},k_{q_2}\ldots k_{q_{m-1}}).
\]
It may easily be verified that the negative sign interposed between the two parts of the right-hand member of the equation has been correctly taken, for
\[
\zeta(k_1,k_2\ldots k_m)\hbox{ contains a term }k_1^{2(m-1)}k_2^{2(m-2)}\cdots k_{m-2}^4k_{m-1}^2,
\]
\[
\Sigma k_{q_1}k_{q_2}\cdots k_{q_{m-1}}\hbox{ contains a term }k_1k_2\cdots k_{m-2}k_{m-1},
\]
and
\[
\Sigma k_{q_1}k_{q_2}\cdots k_{q_{m-1}}\zeta(k_{q_1},k_{q_2}\ldots k_{q_{m-1}})
\]
contains a term $k_1^{2m-3}k_2^{2m-5}\cdots k_{m-2}^3k_{m-1}^1$, and thus the term $k_1^{2(m-1)}k_2^{2(m-2)}\cdots k_{m-2}^4k_{m-1}^2$, which does not contain $k_1k_2\cdots k_m$, will (as it ought to do) disappear from the right-hand side of the equation.

Now suppose
\[
k_1=k_2,
\]
then
\[
\zeta(k_1,k_2\ldots k_m)=0,
\]
and also
\[
\zeta(k_{q_1},k_{q_2}\ldots k_{q_{m-1}})=0,
\]
except when one or the other of the two disjunctive equations
\[
q_1,q_2,q_3\ldots q_{m-1}=1,3,4\ldots m,
\]
\[
q_1,q_2,q_3\ldots q_{m-1}=2,3,4\ldots m,
\]
is satisfied (by a disjunctive equation, meaning an equation which affirms the equality of one set of quantities with another set the same in number, each with each, but in some unassigned order).

\NFolio{S}{488}Hence
\[
\Sigma k_{q_1}k_{q_2}\cdots k_{q_{m-1}}\zeta(k_{q_1},k_{q_2}\ldots k_{q_{m-1}})
=2k_1k_3\cdots k_m\zeta(k_1,k_3\ldots k_m).
\]
Hence when $k_1=k_2$, $(-)^m\tau_{m-2}$ becomes
\[
\frac{2}{k_1}\Sigma k_{q_1}k_{q_2}\cdots k_{q_{m-1}}\zeta(k_1,k_3\ldots k_m),
\]
that is
\[
2\zeta(k_1,k_3\ldots k_m)\{k_1\Sigma k_{r_3}k_{r_4}\cdots k_{r_{m-1}}+2k_3k_4\cdots k_m\},
\]
the $\Sigma$ referring to $r_3,r_4\ldots r_m$ supposed to be disjunctively equal to $3,4\ldots m$.

Now $\tau_{m-2}$ is of $(m-2)$ dimensions in $x$, and whenever more than one equality exists between the $k$'s, $\Syz_0$ and $t_{m-1}$ both vanish (in fact every term in each vanishes separately), and therefore $\tau_{m-2}$, which
\[
=\frac{\Syz_0+t_{m-1}f'x}{k_1k_2\cdots k_m},
\]
will vanish.

 Hence $(-)^m\tau_{m-2}$ must be always of the form
\[
\Sigma\zeta(h_{q_1},h_{q_2}\ldots h_{q_{m-1}})\times
\Psi(k_{q_1},k_{q_2}\ldots k_{q_{m-1}},k_{q_m}),
\]
$\Psi$ denoting some integral function of $(m-2)$ dimensions in respect of the system of quantities $k_{q_1},k_{q_2}\ldots k_{q_m}$. The result above obtained enables us to assign the value of
\[
\Psi(k_1,k_3\ldots k_m,k_2),
\]
when $k_1=k_2$, namely
\[
k_1\Sigma(k_{r_3},k_{r_4}\ldots k_{r_{m-1}})+2k_3k_4\cdots k_m.
\]
Now for a moment suppose, selecting $(m-1)$ terms $k_1,k_3,k_4\ldots k_m$ out of the $m$ terms of the $k$ series, that
\[
\Omega(k_1,k_3,k_4\ldots k_m,k_2)=k_2^{m-2}-k_2^{m-3}S_1(k_1,k_3\ldots k_m)+k_2^{m-4}S_2(k_1,k_3\ldots k_m)
\]
\[
\pm\cdots\mp k_2S_{m-3}(k_1,k_3\ldots k_m)\pm2S_{m-2}(k_1,k_3\ldots k_m),
\]
where $S_1$ means that the quantities which it governs are to be simply added together, $S_2$ denotes that their binary, $S_3$ that their ternary, and in general $S_r$ that their $r$-ary products are to be added together.

When $k_1=k_2$, $\Omega$ becomes
\[
k_1^{m-2}-k_1^{m-3}\{k_1+S_1(k_3,k_4\ldots k_m)\}+k_1^{m-4}\{k_1S_1(k_3,k_4\ldots k_m)+S_2(k_3,k_4\ldots k_m)\}
\]
\[
-k_1^{m-5}\{k_1S_2(k_3,k_4\ldots k_m)+S_3(k_3,k_4\ldots k_m)\}\pm\cdots
\]
\[
\pm k_1\{k_1S_{m-4}(k_3,k_4\ldots k_m)+S_{m-3}(k_3,k_4\ldots k_m)\}
\pm2S_{m-2}(k_3,k_4\ldots k_m),
\]
which evidently equals
\[
\pm\{2S_{m-2}(k_3,k_4\ldots k_m)+k_1S_{m-3}(k_3,k_4\ldots k_m)\},
\]
that is
\[
\pm\{k_1\Sigma(k_{r_3},k_{r_4}\ldots k_{r_{m-1}})+2k_3k_4\cdots k_m\}.
\]
\NFolio{S}{489}Hence when $k_1=k_2$, $\Psi=\Omega$, and
\[
(-)^m\tau_{m-2}=\Sigma\zeta(h_{q_1},h_{q_2}\ldots h_{q_{m-1}})\times
\Omega(k_{q_1},k_{q_2}\ldots k_{q_{m-1}},k_{q_m});
\]
and so in like manner, when $k_1$ is equal to any one of the $(m-1)$ quantities $k_2,k_3\ldots k_m$, the form of $\tau_{m-2}$ above written will have been correctly assumed. But $\tau_{m-2}$ may be treated as a function of $(m-2)$ dimensions in $k_1$, and consequently any form of $(m-2)$ dimensions in $k_1$, which fits it for $(m-1)$ different values of $k_1$, must be its general form, and accordingly we have universally,
\[
\begin{aligned}
(-)^m\tau_{m-2}&=\Sigma\zeta(h_{q_1},h_{q_2}\ldots h_{q_{m-1}})\\[-0.2em]
&\quad\times\{(x-h_{q_m})^{m-2}-(x-h_{q_m})^{m-3}S_1(x-h_{q_1},x-h_{q_2}\ldots x-h_{q_{m-1}})\\
&\quad +(x-h_{q_m})^{m-4}S_2(x-h_{q_1},x-h_{q_2}\ldots x-h_{q_{m-1}})\pm\&c.\\
&\quad \mp(x-h_{q_m})S_{m-3}(x-h_{q_1},x-h_{q_2}\ldots x-h_{q_{m-1}})\\
&\quad \pm2S_{m-2}(x-h_{q_1},x-h_{q_2}\ldots x-h_{q_{m-1}})\}.
\end{aligned}
\]

Art.~39.\quad With a view to better paving our way to the general form of $\tau$ for all values of $i$, let us pass over the case of $i=1$ and go at once to the equation
\[
t_{m-3}f'x-\tau_{m-4}fx+\Syz_2=0;
\]
and to better fix our ideas let $m=7$, so that the equation becomes
\[
t_4f'x-\tau_3fx+\Syz_2=0;
\]
we have then, preserving the same relation as before, that is, using $h$ to denote any root of $fx$, and $k$ to denote $h-x$, the equation
\[
\begin{aligned}
\pm k_1k_2k_3k_4k_5k_6k_7\tau_3
={}&\Sigma k_{q_1}k_{q_2}\zeta(k_{q_3}k_{q_4}k_{q_5}k_{q_6}k_{q_7})\\
&-\Sigma k_{q_1}k_{q_2}k_{q_3}k_{q_4}k_{q_5}k_{q_6}\times
\Sigma\{k_{q_1}k_{q_2}k_{q_3}k_{q_4}\zeta(k_{q_1}k_{q_2}k_{q_3}k_{q_4})\};
\end{aligned}
\]
now $\tau_3$ will vanish whenever more than three relations of equality exist between the $k$'s, for then each term in \emph{both} of the two sums in the right-hand member of the equation above written will separately vanish; and of course three relations of equality between the same are sufficient to make all the terms in the first of these sums vanish. This relationship between the different $k$'s corresponding to a multiplicity 3 may arise in different ways; the multiplicity 3 may be divided into 3 units corresponding to 3 pairs of equal roots, or into 2 and 1 corresponding one set of 3 equal roots\Sic{158}, and a second set of 2 equal roots, or may be taken \emph{en bloc}, which corresponds to the case of one set of 4 equal roots. I shall make the first of these suppositions, which will sufficiently well answer our purpose in the case before us.

Thus I shall suppose
\[
k_1=k_4,\qquad k_2=k_5,\qquad k_3=k_6,
\]
then, as above remarked,
\[
\zeta(k_{q_3}k_{q_4}k_{q_5}k_{q_6}k_{q_7})=0
\]
\NFolio{S}{490}for all values of $q_3,q_4,q_5,q_6,q_7$, and therefore
\[
\Sigma k_{q_1}k_{q_2}\zeta(k_{q_3}k_{q_4}k_{q_5}k_{q_6}k_{q_7})=0;
\]
also $\Sigma k_{q_1}k_{q_2}k_{q_3}k_{q_4}k_{q_5}k_{q_6}$ becomes
\[
k_1k_2k_3\{k_1k_2k_3+2k_7(k_1k_2+k_1k_3+k_2k_3)\},
\]
and $\zeta(k_{q_1}k_{q_2}k_{q_3}k_{q_4})$ vanishes, except for the cases where $q_1,q_2,q_3,q_4$ represent respectively, $q_1$ the index 1 or 4, $q_2$ the index 2 or 5, $q_3$ the index 3 or 6, and $q_4$ the index 7.

Hence
\[
\Sigma k_{q_1}k_{q_2}k_{q_3}k_{q_4}\zeta(k_{q_1}k_{q_2}k_{q_3}k_{q_4})
=2^3k_1k_2k_3k_7\zeta(k_1k_2k_3k_7),
\]
and consequently $\tau_3$ becomes
\[
\pm8\zeta(k_1k_2k_3k_7)\times
\{k_1k_2k_3+2k_7(k_1k_2+k_1k_3+k_2k_3)\}.
\]
Hence we are able to predict that the general expression for our $\tau$ in the case before us will be
\[
\begin{aligned}
\tau_3&=\mp\Sigma\zeta(k_{q_1}k_{q_2}k_{q_3}k_{q_7})\\
&\quad\times\{(k_{q_4}^3+k_{q_5}^3+k_{q_6}^3)
-(k_{q_4}^2+k_{q_5}^2+k_{q_6}^2)(k_{q_1}+k_{q_2}+k_{q_3}+k_{q_7})\\
&\qquad +(k_{q_4}+k_{q_5}+k_{q_6})(k_{q_1}k_{q_2}+k_{q_1}k_{q_3}+k_{q_1}k_{q_7}+k_{q_2}k_{q_3}+k_{q_2}k_{q_7}+k_{q_3}k_{q_7})\\
&\qquad -4(k_{q_1}k_{q_2}k_{q_3}+k_{q_1}k_{q_2}k_{q_7}+k_{q_1}k_{q_3}k_{q_7}+k_{q_2}k_{q_3}k_{q_7})\}.
\end{aligned}
\]

For in the first place, the fact that the $\tau$ vanishes when more than three relations of equality exist between the $k$'s, proves that we may assume $\tau_3$ of the form
\[
\Sigma\zeta(k_{q_1}k_{q_2}k_{q_3}k_{q_7})\times
\phi\{k_{q_1}k_{q_2}k_{q_3}k_{q_7};\ k_{q_4}k_{q_5}k_{q_6}\},
\]
the semicolon (;) separating the $k$'s into two groups, in respect of each of which severally $\phi$ is a symmetrical form. But if in the expression last above written for $\tau_3$ we make
\[
k_1=k_4,\quad k_2=k_5,\quad k_3=k_6,
\]
it becomes
\[
\mp8\zeta(k_1k_2k_3k_7)\times\{(k_1^3+k_2^3+k_3^3)-(k_1^2+k_2^2+k_3^2)(k_1+k_2+k_3+k_7)
\]
\[
+(k_1+k_2+k_3)(k_1k_2+k_1k_3+k_2k_3+k_1k_7+k_2k_7+k_3k_7)-4(k_1k_2k_3+k_1k_2k_7+k_1k_3k_7+k_2k_3k_7)\}.
\]

Now in general if
\[
\sigma_r=a_1^r+a_2^r+a_3^r+\cdots+a_t^r,
\]
and
\[
S_r=\Sigma(a_1a_2a_3\ldots a_r),
\]
then
\[
\sigma_r-\sigma_{r-1}S_1+\sigma_{r-2}S_2\pm\cdots\pm rS_r=0.
\]

Consequently the sum of the terms constituting the second factor in the above expression
\[
=(3-4)k_1k_2k_3+(2-4)k_7(k_1k_2+k_1k_3+k_2k_3).
\]
\NFolio{S}{491}Hence the above expression becomes
\[
\pm8\zeta(k_1k_2k_3k_7)\{k_1k_2k_3+2(k_1k_2+k_1k_3+k_2k_3)k_7\}.
\]

Thus, then, whenever $k_1,k_2,k_3$ are respectively equal to any three of the quantities $k_4,k_5,k_6,k_7$, which may take place in twenty-four different ways (twenty-four being the number of permutations of four things), our $\tau_3$ will have been correctly assumed; but $\zeta(k_{q_1}k_{q_2}k_{q_3}k_{q_7})$ being replaceable by $\zeta(h_{q_1}h_{q_2}h_{q_3}h_{q_7})$, the $\tau_3$ may be treated as a cubic function in $k_1,k_2,k_3$, and arranged according to the powers of $k_1,k_2,k_3$ will contain only twenty terms; hence, since the assumed form is verified for more than twenty, that is, for twenty-four values of $h_1,h_2,h_3$, it follows that the assumed form is universally identical with the form of $\tau$, which was to be determined.

Art.~40.\quad Now, again, in order to facilitate the conception of the general proof, let us suppose $fx$ to be of only five dimensions in $x$, $i$ still remaining 3: it will no longer be possible when we suppose a multiplicity three to prevail among the roots, to conceive this multiplicity to be distributed into three parts, for that would require the existence of three pairs of roots, there being only five. But we may, if we please, make $h_1=h_2=h_3$, and $h_4=h_5$, or else $h_1=h_2=h_3=h_4$, or in any other mode conceive the multiplicity to be divided into two parts, 2 and 1 respectively, or to be taken collectively \emph{en bloc}. As a mode of proceeding the more remote from that last employed, I shall choose the latter supposition. Then we obtain ($\tau$ now becoming $\tau_{5-2-2}$, that is $\tau_1$)
\[
k_1k_2k_3k_4k_5\tau_1=\pm\Sigma k_{q_1}k_{q_2}k_{q_3}k_{q_4}\times
\Sigma k_{q_1}k_{q_2}\zeta(k_{q_1}k_{q_2}),
\]
and $\zeta(k_{q_1}k_{q_2})$ will vanish, except in the case where $q_1$ represents the indices 1 or 2 or 3 or 4, and $q_2$ the index 5; also
\[
\Sigma k_{q_1}k_{q_2}k_{q_3}k_{q_4}=k_{q_1}^4+4k_1^3k_5\Sic{159}.
\]
Hence our equation becomes
\[
k_1^4k_5\tau=\pm(k_1^4+4k_1^3k_5)4k_1k_5\zeta(k_1k_5),
\]
and $\tau$ becomes
\[
-4\zeta(k_1k_5)(k_1+4k_5).
\]
If, now, we assume for the general value of $\tau$ in the case before us
\[
\tau=\Sigma\zeta(k_{q_1}k_{q_5})\{(k_{q_2}+k_{q_3}+k_{q_4})-4(k_{q_1}+k_{q_5})\},
\]
when $k_1=k_2=k_3=k_4$, $\tau$ becomes
\[
\pm4\zeta(k_1k_5)\{3k_1-(4k_1+k_5)\},
\]
that is
\[
\pm4\zeta(k_1k_5)(k_1+4k_5).
\]
Hence then for the two systems of values of $h_1,h_2,h_3$, namely
\[
\left.\begin{array}{c}
h_1=h_4\\ h_2=h_4\\ h_3=h_4\end{array}\right\}\quad\hbox{or}\quad\left\{\begin{array}{l}h_1=h_5\\
h_2=h_5\\
h_3=h_5,
\end{array}\right.
\]
\NFolio{S}{492}the form of $\tau$ will have been correctly assumed. But since the derived form is a linear function of $h_1,h_2,h_3$, this is not enough to identify the assumed with the general form, since for such verification four systems of values must be taken, four being the number of terms in a function of three variables of the first degree. If, however, we had adopted a separation of the multiplicity three into two parts, and had started with supposing $k_1=k_2=k_3$, $k_4=k_5$, we should have found that $\tau$ would have become
\[
=6\zeta(k_1,k_5)(2k_1+3k_5).
\]
Moreover, when these equalities subsist,
\[
k_1k_2k_3k_4+k_1k_2k_3k_5+k_1k_2k_4k_5+k_1k_3k_4k_5+k_2k_3k_4k_5
\]
becomes $2k_1^3k_5+3k_1^2k_5^2$, and the common factor $k_1^2k_4$ disappears in the course of the operations for finding $\tau$, and eventually we have to show (in order to support the universality of the previously assumed form for $\tau$) that
\[
k_{q_2}+k_{q_3}+k_{q_4}-4(k_{q_1}+k_{q_5})
\]
becomes $-2k_{q_4}-3k_5$ when
\[
k_{q_2}=k_{q_3}=k_{q_1}=k_1,
\quad\hbox{and}\quad
k_{q_4}=k_{q_5}=k_5,
\]
which is evidently true. Hence then $\tau$ will have been correctly assumed for the following cases,
\[
k_1=k_2=k_5=k_3
\qquad
k_1=k_2=k_5=k_4;
\]
and also for the cases
\[
\left.\begin{array}{l}
k_1=k_2=k_3\hbox{ and }k_5=k_4\cr
k_1=k_5=k_3\hbox{ and }k_2=k_4\cr
k_2=k_5=k_3\hbox{ and }k_1=k_4
\end{array}\right\}
\]
\[
\left.\begin{array}{l}
k_1=k_2=k_4\hbox{ and }k_5=k_3\cr
k_1=k_5=k_4\hbox{ and }k_2=k_3\cr
k_2=k_5=k_4\hbox{ and }k_1=k_3
\end{array}\right\},
\]
that is, for eight cases in all, whereas four only would have sufficed. Hence, \emph{ex abundantiâ demonstrationis}, the form assumed for $\tau_1$ is in the case before us the general form.

Art.~41.\quad We may now easily write down the general form which $\tau$ assumes for all values of $i$ and prove its correctness. If the roots be
\[
h_1,h_2,h_3\ldots h_m,
\]
and
\[
t_{m-i-1}f'x-\tau_{m-i-2}fx+\Syz_i=0,
\]
\NFolio{S}{493}we shall have
\[
\begin{aligned}
\pm\tau_{m-i-2}&=\Sigma\{\zeta(h_{q_1}h_{q_2}h_{q_3}\ldots h_{q_{m-i-1}})\times
[\sigma_{m-i-2}-\sigma_{m-i-3}S_1+\sigma_{m-i-4}S_2\mp\&c.\\
&\quad+(-)^{m-i-3}\sigma_1S_{m-i-3}+(-)^{m-i-2}(\sigma_0+1)S_{m-i-2}]\},
\end{aligned}
\]
where $\sigma_r$ denotes in general the sum of the $r$th \emph{powers} of the $(i+1)$ quantities
\[
(x-h_{q_{m-i}}),(x-h_{q_{m-i+1}}),\ldots(x-h_{q_m}),
\]
and $S_r$ denotes in general the sum of the \emph{products} of the \emph{complementary} $(m-i-1)$ quantities
\[
(x-h_{q_1}),(x-h_{q_2})\ldots(x-h_{q_{m-i-1}})
\]
combined $r$ and $r$ together. It will of course also be understood that $\sigma_0=i+1$, so that $\sigma_0+1=i+2$.

Art.~42.\quad To prove the correctness of this general determination of the form of $\tau_{m-i-2}$, let us suppose in general that $i+1$ relations of equality spring up between the $m$ quantities $k_1,k_2\ldots k_m$; we shall then easily obtain ($N$ representing a certain numerical multiplier)
\[
\pm Q=N\zeta(k_1,k_2\ldots k_{m-i-1})
\frac{\Sigma k_{q_1}k_{q_2}\ldots k_{q_{m-1}}}
{k_1^{\mu_1-1}k_2^{\mu_2-1}\cdots k_{m-i-1}^{\mu_{m-i-1}}}\Sic{160},
\]
$k_1,k_2\ldots k_{m-i-1}$ being what the $k$ system becomes when repetitions are excluded, and being respectively supposed to occur $\mu_1,\mu_2\ldots\mu_{m-i-1}$ times respectively, so that
\[
\mu_1+\mu_2+\cdots+\mu_{m-i-1}=m;
\]
the fractional part of the right-hand member of the equation immediately above written will be readily seen to be equivalent to
\[
\Sigma\mu_{\theta_{m-i-1}}k_{\theta_1}k_{\theta_2}\cdots k_{\theta_{m-i-2}}.
\]
To establish the correctness of the assumed form, we must be able, as in the particular cases previously selected, to prove two things; the one, and the more difficult thing to be proved is, that when the series of distinct quantities $k_1,k_2,k_3\ldots k_m$ become converted into $\mu_1$ groups of $k_1$; $\mu_2$ groups of $k_2$, $\ldots\mu_{m-i-1}$ groups of $k_{m-i-1}$, then that
\[
\Sigma\mu_{\theta_1}k_{\theta_2}k_{\theta_3}k_{\theta_4}\cdots k_{\theta_{m-i-1}},
\]
or in other terms
\[
\Sigma\pm k_{\theta_1}k_{\theta_2}k_{\theta_3}\cdots k_{\theta_{m-i-1}}
\sum_{m-i-1}^{1}(\mu_\theta),
\]
becomes identical with
\[
\sigma_{m-i-2}-\sigma_{m-i-3}S_1\pm\&c.+(-1)^{m-i-2}(\sigma_0+1)S_{m-i-2}.
\]
The other step to be made, and with which I shall commence, consists in showing that the number of terms in the expression last above written, considered as a function of $(m-i-2)$th degree of $(i+1)$ variables, is never greater than the entire number of ways in which $(i+1)$ quantities out of $m$ quantities may be equated to the remaining $(m-i-1)$ quantities, namely each of the first set respectively to all the same, or all different, or some the
\NFolio{S}{494}same and some different; in short, in any manner each of the $i+1$ quantities with some one or another (without restriction against repetitions) of the $m-i-1$ remaining quantities. This latter number being in fact the number of ways in which $(m-i-1)$ quantities may be combined $(i+1)$ together with repetitions admissible, by a well-known arithmetical theorem, is $(m-i-1)^{i+1}$, and the first number is
\[
\frac{(i+1)(i+2)\cdots(m-2)}{1\cdot2\cdots(m-i-2)},
\]
which is always less than the other. It remains then only to prove the remaining step of the demonstration.\footnote{If this first step of the demonstration appear unsatisfactory or subject to doubt, it may be dispensed with, and the result obtained in the succeeding article (the demonstration of which is wholly unexceptionable) being assumed, it may be proved that the formula there obtained on a particular hypothesis must be universally true, in precisely the same way and by aid of the same Lemma in and by aid of which the formula obtained in the Supplement to this section for the simplified quotients to $\frac{f'x}{fx}$ upon a like particular hypothesis is shown to be of universal application, that is, by showing that otherwise a function of $2i-1$ variables would contain a function of $2i$ variables as a factor.}

Art.~43.\quad To fix the ideas let $m=10$, $i=5$, and consider the expression
\[
\begin{aligned}
&(k_5^3+k_6^3+k_7^3+k_8^3+k_9^3+k_{10}^3)
-(k_5^2+k_6^2+k_7^2+k_8^2+k_9^2+k_{10}^2)(k_1+k_2+k_3+k_4)\\
&\quad +(k_5+k_6+k_7+k_8+k_9+k_{10})(k_1k_2+k_1k_3+k_1k_4+k_2k_3+k_2k_4+k_3k_4)\\
&\quad -7(k_1k_2k_3+k_1k_2k_4+k_1k_3k_4+k_2k_3k_4).
\end{aligned}
\]
Now suppose the six quantities $k_5,k_6,k_7,k_8,k_9,k_{10}$ to become respectively equal each to some one or another of the four quantities $k_1,k_2,k_3,k_4$, as for instance, I shall suppose
\[
k_5=k_6=k_7=k_1\qquad k_8=k_9=k_2\qquad k_{10}=k_3.
\]
Then
\[
\mu_1=4,\quad \mu_2=3,\quad \mu_3=2,\quad \mu_4=1,
\]
and the formula of Art. 41 becomes
\[
\begin{aligned}
&(3k_1^3+2k_2^3+k_3^3)
-(3k_1^2+2k_2^2+k_3^2)(k_1+k_2+k_3+k_4)\\
&\quad +(3k_1+2k_2+k_3)(k_1k_2+k_1k_3+k_1k_4+k_2k_3+k_2k_4+k_3k_4)\\
&\quad -7(k_1k_2k_3+k_1k_2k_4+k_1k_3k_4+k_2k_3k_4)\\
&=3[\{k_1^3-k_1^2(k_2+k_3+k_4)+k_1\}+k_1\{(k_2k_3+k_2k_4+k_3k_4)+k_4(k_2+k_3+k_4)\}]\Sic{161}\\
&\quad +2\{k_2^3-k_2^2(k_1+k_3+k_4)+k_2\}
+k_2\{(k_1k_3+k_1k_4+k_3k_4)+(k_2k_1+k_3)+k_4\}\\
&\quad +\{k_3^3-k_3^2(k_1+k_2+k_4)+k_3\}
+k_3\{(k_1k_2+k_1k_4+k_2k_4)+k_3(k_1+k_2+k_4)\}\\
&\quad -(k_2k_3k_4+k_1k_3k_4+k_1k_2k_4+k_1k_2k_3)\\
&=-k_1k_2k_3-2k_1k_2k_4-3k_1k_3k_4-4k_2k_3k_4\\
&=-k_1k_2k_3k_4\left\{\frac{\mu_1}{k_1}+\frac{\mu_2}{k_2}+\frac{\mu_3}{k_3}+\frac{\mu_4}{k_4}\right\}.
\end{aligned}
\]

\NFolio{S}{495}In the above investigation the quantities which with their repetitions make up the $k$'s system, are $k_4,k_1,k_2,k_3$, \emph{appearing} respectively $1,2,3,4$ times, that is to say \emph{repeated} $0,1,2,3$ times; 7 is one more than the sum of the repetitions $0+1+2+3$, and the numbers $1,2,3,4$ arise from subtracting from 7 the sums $1+2+3;\ 0+2+3;\ 0+1+3;\ 0+1+2$; respectively, so that the remainders $1,2,3,4$ denote respectively one more than the number of \emph{repetitions} of $k_4,k_1,k_2,k_3$, that is, are the number of \emph{appearances} of $k_4,k_1,k_2,k_3$; and thus with a slight degree of attention to the preceding process the reader may easily satisfy himself that the preceding demonstration (although not so expressed) is in essence universal, and the form of $\tau$ as an explicit function of $x$ and of the roots of $fx$ is thus completely established for all values of $m$ and of $i$.

\Cen{{\itshape Supplement to} {\scshape Section III.}\par\smallskip
\emph{On the Quotients resulting from the process of continuous division ordinarily applied to two Algebraical Functions in order to determine their greatest Common Measure.}}

\Art{a}{}\footnote{The articles in this and subsequent sections to which Latin, Greek and Hebrew letters are prefixed, although in strict connexion with the context, are supplementary in the sense of having been supplied since the date when the paper was presented for reading to the Royal Society. All the articles marked with numbers (from 1 to 72), and the Introduction, appeared in the memoir as originally presented to the Society, June 16, 1853.} We have now succeeded in exhibiting the forms of the numerators and denominators of $\frac{f'x}{fx}$ developed into a continued fraction in terms of the differences of the roots and factors of $fx$. It remains to exhibit the quotients themselves of this continued fraction under a similar form.

\textsc{Lemma.} \emph{An equation being supposed of an arbitrary degree $n$, there exists no function of $n$ and of less than $2i$ of the coefficients}\footnote{In the proposition thus enunciated the coefficient of the highest power of $x$ is supposed to be a numerical quantity.}\emph{, which vanishes for all values of $n$ whenever the $n$ roots reduce in any manner to $i$ distinct groups of equal roots; or in other words, any function of $n$ and the first $2i-1$ coefficients of an equation of the $n$th degree, which vanishes for all values of $n$ in every case where the roots retain only $i$ distinct names, must be identically zero.}

To render the statement of the proof more simple, let $i$ be taken equal to 3. And let the roots be supposed to reduce to $p$ roots $a$, $q$ roots $b$, and
\NFolio{S}{496}$r$ roots $c$. And let $s_r$ in general denote the sum of the $r$th powers of the roots. Then we have evidently
\[
\begin{array}{rcl}
p+q+r&=&s_0,\\
pa+qb+rc&=&s_1,\\
pa^2+qb^2+rc^2&=&s_2,\\
pa^3+qb^3+rc^3&=&s_3,\\
pa^4+qb^4+rc^4&=&s_4,\\
\multicolumn{3}{c}{\&c.\ \&c.,\ ad\ infinitum.}
\end{array}
\]
Eliminating $p,q,r$ between the first, second, third and fourth equations, we obtain
\[
\left|\begin{array}{cccc}
1&1&1&s_0\\
a&b&c&s_1\\
a^2&b^2&c^2&s_2\\
a^3&b^3&c^3&s_3
\end{array}\right|=0.
\]
In like manner eliminating $ap,bq,cr$ between the second, third, fourth and fifth equations, we have
\[
\left|\begin{array}{cccc}
1&1&1&s_1\\
a&b&c&s_2\\
a^2&b^2&c^2&s_3\\
a^3&b^3&c^3&s_4
\end{array}\right|=0;
\]
and so in general we have for all values of $e$,
\[
\left|\begin{array}{cccc}
1&1&1&s_e\\
a&b&c&s_{e+1}\\
a^2&b^2&c^2&s_{e+2}\\
a^3&b^3&c^3&s_{e+3}
\end{array}\right|=0;
\]
whence it may immediately be deduced, that, upon the given supposition of there being only three groups of distinct roots, we must have the following infinite system of coexisting equations satisfied, namely,
\[
\begin{array}{rcll}
s_0t+s_1u+s_2v+s_3w&=&0&\hbox{ say }L_0=0,\\
s_1t+s_2u+s_3v+s_4w&=&0&\hbox{ '' }L_1=0,\\
s_2t+s_3u+s_4v+s_5w&=&0&\hbox{ '' }L_2=0,\\
s_3t+s_4u+s_5v+s_6w&=&0&\hbox{ '' }L_3=0,\\
s_4t+s_5u+s_6v+s_7w&=&0&\hbox{ '' }L_4=0,\\
\multicolumn{4}{c}{\&c.\quad\&c.\quad\&c.\qquad\&c.;}
\end{array}
\]
\NFolio{S}{497}and conversely, when this infinite system of equations is satisfied the roots must reduce themselves to three groups of equal roots.

Let now $\phi$ be any function of $s_0,s_1,s_2\ldots$ which vanishes when this is the case. Then $\phi$ must necessarily contain as a factor some derivee of the infinite system of equations above written, that is, some function of $s_0,s_1,s_2\ldots$ which vanishes when these equations are satisfied, that is, some conjunctive of the quantities $L_0,L_1,L_2,L_3\ldots$; but it is obviously impossible in any such conjunctive to exclude $s_6$ from appearing, unless by introducing some other $s$ with an index higher than 6, and consequently $\phi$ cannot be merely a function of $s_0,s_1,s_2,s_3,s_4,s_5$, nor consequently of $n$ and the first five coefficients; or if such, it is identically zero. And so in general any function of $n$ and only $2i-1$ of the coefficients which vanishes when the roots reduce to $i$ groups of equal roots, must be identically zero; as was to be proved.

\Art{b}{}It ought to be observed that the preceding reasoning depends essentially upon the circumstance of $n$ being left arbitrary. If $n$ were given the proposition would no longer be true. In fact, on that supposition, the $n$ roots reducing to $i$ distinct roots would imply the existence of $n-i$ conditions between the $n$ roots; and consequently $n-i$ independent equations would subsist between the $n$ coefficients, and functions could be formed of $i$ only of the coefficients, which would satisfy the prescribed condition of vanishing when the roots resolved themselves into $i$ groups of distinct identities.

\Art{c}{}Let $D_{r_1,r_2\ldots r_i}$ be used in general to denote the determinant
\[
\left|\begin{array}{cccc}
s_{r_1}&s_{r_1+1}&s_{r_1+2}&\cdots s_{r_1+i-1}\\
s_{r_2}&s_{r_2+1}&s_{r_2+2}&\cdots s_{r_2+i-1}\\
\cdots&\cdots&\cdots&\cdots\\
s_{r_i}&s_{r_i+1}&s_{r_i+2}&\cdots s_{r_i+i-1}
\end{array}\right|;
\]
then the simplified $i$th Sturmian residue $R_i$ may be expressed under the form
\[
D_{1,2,3\ldots i}\,x^{n-i-1}
-D_{2,3\ldots i+1}\,x^{n-i-2}
+D_{3,4\ldots i+2}\,x^{n-i-3}\cdots
\pm D_{n-i,n-i-1\ldots n},
\]
which is easily identifiable with the known expression for such residue.

Now obviously the necessary and sufficient condition in order that the $n$ roots may consist of only repetitions of $i$ distinct roots is, that $R_i$ shall be identically zero, that is to say, we must have
\[
D_{1,2\ldots i}=0,\qquad D_{2,3\ldots i+1}=0\ldots D_{n-i,n-i-1\ldots n}=0.
\]
But the reasoning of the preceding article shows that although these equations are necessary and sufficient, they are but a selected system of equations of an infinite number of similar equations which subsist,\footnote{But \emph{quære} whether any other \emph{sufficient} system can be found of equations so few in number as this system.} and that, in fact,
\NFolio{S}{498}whatever be the value of $n$, we may take $r_1,r_2\ldots r_i$ perfectly arbitrary and as great as we please, and the equation
\[
D_{r_1,r_2\ldots r_i}=0
\]
must exist by virtue of the existence of the $n-i$ equations last above written.

\Art{d}{}I now return to the question of expressing the successive quotients of $\frac{f'x}{fx}$ as functions of the differences of the roots and factors; that they must be capable of being so expressed is an obvious consequence of the fact that the numerators and denominators of the convergents have been put under that form, since, if
\[
\frac{N_{i-2}}{D_{i-2}},\qquad
\frac{N_{i-1}}{D_{i-1}},\qquad
\frac{N_i}{D_i},
\]
are any three consecutive convergents of the continued fraction
\[
\cfrac{1}{Q_1-\cfrac{1}{Q_2-\cdots\cfrac1{Q_i}}},
\]
we must have
\[
D_{i-2}N_i-N_{i-2}D_i=Q_i.
\]
It would not, however, be easy to perform the multiplications indicated in the above equation, so as to obtain $Q_i$ under its reduced form as a linear function of $x$. I proceed therefore to find $Q_i$ constructively in the following manner.

Let $R_{i-2},R_{i-1},R_i$ be three consecutive residues, $f'x$ counting as the residue in the zero place, then $Q_i=\frac{R_{i-2}-R_i}{R_{i-1}}$, and is of the form $\frac{p}{q}x+\frac{p'}{q'}$.

Now in general if we denote the $n$ roots of $fx$, where the coefficient of $x^n$ is supposed unity, by $h_1,h_2\ldots h_n$, and if we use $Z_i$ to denote $\Sigma\zeta(h_{\theta_1},h_{\theta_2}\ldots h_{\theta_i})$\footnote{$\zeta$ it will be remembered is the symbol of the operation of taking the product of the squares of the differences of the quantities which it governs.}, with the convention that $Z_1=n$, $Z_0=1$, we have, employing $(i)$ to denote $\frac12\{(-1)^i+1\}$,
\[
\begin{aligned}
R_i&=\frac{Z^2_{i-1}Z^2_{i-3}\cdots Z^2_{(i)}}{Z_i^2Z^2_{i-2}\cdots Z^2_{(i)+1}}
\Sigma\{\zeta(h_{\theta_1},h_{\theta_2}\ldots h_{\theta_{i+1}})
(x-h_{\theta_{i+2}})(x-h_{\theta_{i+3}})\ldots(x-h_{\theta_n})\},\\
R_{i-1}&=\frac{Z^2_{i-2}Z^2_{i-4}\cdots Z^2_{(i)+1}}{Z^2_{i-1}Z^2_{i-3}\cdots Z^2_{(i)}}
\Sigma\{\zeta(h_{\theta_1},h_{\theta_2}\ldots h_{\theta_i})
(x-h_{\theta_{i+1}})(x-h_{\theta_{i+2}})\ldots(x-h_{\theta_n})\},\\
R_{i-2}&=\frac{Z^2_{i-3}Z^2_{i-5}\cdots Z^2_{(i)}}{Z^2_{i-2}Z^2_{i-4}\cdots Z^2_{(i)+1}}
\Sigma\{\zeta(h_{\theta_1},h_{\theta_2}\ldots h_{\theta_{i-1}})
(x-h_{\theta_i})(x-h_{\theta_{i+1}})\ldots(x-h_{\theta_n})\}.
\end{aligned}
\]

\NFolio{S}{499}The part of $R_{i-1}$ within the sign of summation is
\[
Z_i x^{n-i}-\Sigma(h_{\theta_{i+1}}+h_{\theta_{i+2}}+\cdots+h_{\theta_n})
\zeta(h_{\theta_1},h_{\theta_2}\ldots h_{\theta_i})x^{n-i-1}+\&c.,
\]
say
\[
Z_i x^{n-i}-Z'_i x^{n-i-1}+\&c.,
\]
and the part of $R_{i-2}$ within the sign of summation is
\[
Z_{i-1}x^{n-i+1}-Z'_{i-1}x^{n-i}+\&c.,
\]
and
\[
Z_i^2\frac{Z_{i-1}x^{n-i+1}-Z'_{i-1}x^{n-i}}
{Z_i x^{n-i}-Z'_i x^{n-i-1}}
=Z_{i-1}Z_i x+(Z_{i-1}Z'_i-Z_iZ'_{i-1})+\hbox{an algebraic fraction}.
\]
Hence
\[
\begin{aligned}
Q_i&=\frac{1}{Z_i^2}\,
\frac{Z^2_{i-3}Z^2_{i-5}\cdots Z^2_{(i)}}{Z^2_{i-2}Z^2_{i-4}\cdots Z^2_{(i)+1}}
\left\{
\frac{Z^2_{i-2}Z^2_{i-4}\cdots Z^2_{(i)+1}}
{Z^2_{i-1}Z^2_{i-3}\cdots Z^2_{(i)}}
\right\}^{-1}\\
&\quad{}\times\{Z_{i-1}Z_i x+(Z_{i-1}Z'_i-Z_iZ'_{i-1})\}\\
&=\frac{Z^2_{i-1}}{Z_i^2}\,
\frac{Z^4_{i-3}Z^4_{i-5}\cdots Z^4_{(i)}}{Z^4_{i-2}Z^4_{i-4}\cdots Z^4_{(i)+1}}\,T_i,
\end{aligned}
\]
$T_i$ denoting
\[
Z_{i-1}Z_i x+(Z_{i-1}Z'_i-Z_iZ'_{i-1}).
\]

\Art{e}{}If the process of obtaining the successive quotients and residues be considered, it will easily be seen that each step in the process imports two new coefficients into the quotients, the first quotient containing no literal quotient in the part multiplying $x$\Sic{162} and containing the first literal coefficient in the other part, the second quotient containing two literal coefficients in the one part and three in the other, and in general the $i$th quotient containing $2i-2$ of the letters in the one part and $2i-1$ of them in the other. Hence $T_i$ being made equal to $L_i x+M_i$, $L_i$ contains $2i-2$ and $M_i$ contains $2i-1$ of the literal coefficients of $fx$.

Moreover, we have $Z_i$\Sic{163} of the form
\[
T_i^2\frac{P_{i-2}-mP_i}{P_{i-1}},
\]
where
\[
P_{i-1}=\Sigma\zeta(h_{\theta_1},h_{\theta_2}\ldots h_{\theta_i})\eta_{\theta_{i+1}}\eta_{\theta_{i+2}}\ldots\eta_{\theta_n},
\]
\[
P_{i-2}=\Sigma\zeta(h_{\theta_1},h_{\theta_2}\ldots h_{\theta_{i-1}})
\eta_{\theta_i}\eta_{\theta_{i+1}}\ldots\eta_{\theta_n},
\]
and $P_i$, which is the $i$th simplified residue, vanishes when the $n$ roots in any manner become reduced to only $i$ distinct groups.

I proceed to show that if we make
\[
A_ix+B_i=U_i=A^2_{i,1}(x-h_1)+A^2_{i,2}(x-h_2)+\cdots+A^2_{i,n}(x-h_n),
\]
where in general
\[
A_{i,e}\hbox{ represents }
\Sigma\zeta(h_{\theta_1},h_{\theta_2}\ldots h_{\theta_{i-1}})
(h_e-h_{\theta_1})(h_e-h_{\theta_2})\ldots(h_e-h_{\theta_{i-1}}),
\]
then will
\[
T_i=U_i.
\]

\NFolio{S}{500}It will be observed that $A_{i,e}$ is identical with what the simplified denominator of the $(i-1)$th convergent becomes when we write $h_e$ in place of $x$, and consequently, when arranged according to the powers of $h_e$, will be of the form
\[
c_1h_e^{i-1}+c_2h_e^{i-2}+\cdots+c_i,
\]
where $c_1,c_2\ldots c_i$ are functions of the coefficients, but containing no more of them than enter into $Q_{i-1}$, that is, containing only $2i-2$ of them.

Now $A_i$ is made up of terms, each consisting of some binary product of
\[
c_1,c_2\ldots c_i,
\]
combined with some term of the series
\[
\Sigma h^{2i-2},\quad \Sigma h^{2i-3}\ldots \Sigma h^0;
\]
and any one of this latter set of terms expressed as a function of the coefficients of $fx$ contains at most $2i-2$ of them.

Hence only $2i-2$ of the coefficients enter into $A_i$, and in like manner only $2i-1$ of them into $B_i$.

The number of letters, therefore, in $A_i$ and in $B_i$ is the same as in $L_i$ and in $M_i$, namely $2i-2$ and $2i-1$ respectively.

Now let the roots consist of only $i$ distinct groups of equal roots, so that
\[
T_i\hbox{ becomes }=Z_i^2\frac{P_{i-2}}{P_{i-1}}.
\]
I shall show that in whatever way the equal roots are supposed to be grouped upon this supposition, there will result the equation
\[
T_i=U_i,
\]
where
\[
T_i=\{\Sigma\zeta(\eta_{\theta_1},\eta_{\theta_2}\ldots\eta_{\theta_i})\}^2
\frac{P_{i-2}}{P_{i-1}},
\]
\[
P_{i-2}=\Sigma\{\eta_{\theta_i}\eta_{\theta_{i+1}}\ldots\eta_{\theta_n}
\zeta(\eta_{\theta_1},\eta_{\theta_2}\ldots\eta_{\theta_{i-1}})\},
\]
\[
P_{i-1}=\Sigma\{\eta_{\theta_{i+1}}\eta_{\theta_{i+2}}\ldots\eta_{\theta_n}
\zeta(\eta_{\theta_1},\eta_{\theta_2}\ldots\eta_{\theta_i})\},
\]
and
\[
H_i\Sic{164}=A_1^2\eta_1+A_2^2\eta_2+\cdots+A_n^2\eta_n,
\]
$A_e$ meaning
\[
\Sigma\{(\eta_e-\eta_{\theta_1})(\eta_e-\eta_{\theta_2})\ldots(\eta_e-\eta_{\theta_{i-1}})
\zeta(\eta_{\theta_1},\eta_{\theta_2}\ldots\eta_{\theta_{i-1}})\},
\]
and $\eta_\omega$ meaning $x-h_\omega$.

Let the $n$ factors be constituted of $m_1$ factors $\eta_1$, $m_2$ factors $\eta_2\ldots m_i$ factors $\eta_i$. Then
\[
Z_i=\mu\zeta(\eta_1,\eta_2\ldots\eta_i),
\]
 where
\[
\mu=m_1m_2\cdots m_i,
\]
\[
P_{i-1}=\mu\zeta(\eta_1,\eta_2\ldots\eta_i)\eta_1^{m_1-1}\eta_2^{m_2-1}\ldots\eta_i^{m_i-1},
\]
\NFolio{S}{501}and
\[
\begin{aligned}
P_{i-2}&=\mu_1\zeta(\eta_2,\eta_3\ldots\eta_i)\eta_1^{m_1}\eta_2^{m_2-1}\ldots\eta_i^{m_i-1}\\
&\quad+\mu_2\zeta(\eta_1,\eta_3\ldots\eta_i)\eta_1^{m_1-1}\eta_2^{m_2}\ldots\eta_i^{m_i-1}\\
&\quad+\&c.\ \&c.\\
&\quad+\mu_i\zeta(\eta_1,\eta_2\ldots\eta_{i-1})\eta_1^{m_1-1}\eta_2^{m_2-1}\ldots\eta_i^{m_i},
\end{aligned}
\]
where
\[
\mu_1=\frac{\mu}{m_1},\qquad
\mu_2=\frac{\mu}{m_2}\ldots\mu_i=\frac{\mu}{m_i}.
\]
Hence
\[
T_i=\mu^2\zeta(\eta_1,\eta_2\ldots\eta_i)
\left\{
\frac{\eta_1\zeta(\eta_2,\eta_3\ldots\eta_i)}{m_1}
+\frac{\eta_2\zeta(\eta_1,\eta_3\ldots\eta_i)}{m_2}
+\cdots+
\frac{\eta_i\zeta(\eta_1,\eta_2\ldots\eta_{i-1})}{m_i}
\right\}.
\]
Again, in $U_i$ the term containing $\eta_1$ will be
\[
m_1\eta_1\{\Sigma(\eta_1-\eta_2)(\eta_1-\eta_3)\ldots(\eta_1-\eta_i)
\zeta(\eta_2,\eta_3\ldots\eta_i)\}^2
\]
\[
=m_1\eta_1\times(m_2m_3\ldots m_i)^2
\times(\eta_1-\eta_2)^2(\eta_1-\eta_3)^2\ldots(\eta_1-\eta_i)^2
\{\zeta(\eta_2,\eta_3\ldots\eta_i)\}^2
\]
\[
=\frac{\mu^2}{m_1}\eta_1\times\zeta(\eta_1,\eta_2\ldots\eta_i)\zeta(\eta_2,\eta_3\ldots\eta_i).
\]
Hence
\[
U_i=\mu^2\zeta(\eta_1,\eta_2\ldots\eta_i)
\left\{\frac{\eta_1\zeta(\eta_2\eta_3\ldots\eta_i)}{m_1}
+\frac{\eta_2\zeta(\eta_1\eta_3\ldots\eta_i)}{m_2}
+\&c.\right\}=T_i.
\]
Hence, therefore, $U_i-T_i$ vanishes whenever the roots of $fx$ contain only $i$ distinct groups of equal roots, and it has been shown that $U_i$ and $T_i$ each contain only $2i-1$ of the coefficients of $fx$, so that $U_i-T_i$ is a function only of $n$ and these $2i-1$ letters, and consequently, by virtue of the Lemma in Art. (a), $U_i-T_i$ is universally zero, that is, $U_i$ is identical with $T_i$, as was to be proved. In the same manner, as observed in a preceding note, the expression given in the antecedent articles for the numerator of the\Sic{165} $i$th convergents, having been verified for the case of the roots consisting of only $i$ distinct groups, could have been at once inferred to be generally true by aid of the Lemma above quoted.

\Art{f}{}Since the coefficient of $x$ in $T_i$ is $Z_{i-1}\times Z_i$, we deduce the unexpected relation
\[
\Sigma\zeta(h_1,h_2\ldots h_{i-1})\times
\Sigma\zeta(h_1,h_2\ldots h_i)=P_1^2+P_2^2+\cdots+P_n^2,
\]
where
\[
P_e=\Sigma\{(h_e-h_{\theta_1})(h_e-h_{\theta_2})\ldots(h_e-h_{\theta_{i-1}})
\zeta(h_{\theta_1},h_{\theta_2}\ldots h_{\theta_{i-1}})\}.
\]
So that every simplified Sturmian quotient to $\frac{f'x}{fx}$, when the $n$ roots of $fx$ are real, will be the sum of $n$ squares. But the equation is otherwise remarkable, in exhibiting the product of the sum of
\[
\frac{n(n-1)\ldots(n-i+2)}{1\cdot2\cdots(i-1)}
\]
squares by another sum of
\[
\frac{n(n-1)\ldots(n-i+1)}{1\cdot2\cdots i}
\]
squares under the form of the sum of $n$ squares.

\NFolio{S}{502}If we denote the $i$th simplified denominator to the Sturmian convergents to $\frac{f'x}{fx}$ by $D_i x$, and if we call the $i$th simplified quotient $X_i x$, we have
\[
X_i x=\sum_{n}^{1}(D_{i-1}h_e)^2(x-h_e).
\]
If we construct the numerators and denominators of the convergents to
\[
\cfrac{1}{Q_1-\cfrac1{Q_2-\cfrac1{Q_3\cdots\cfrac1{Q_i}}}},
\]
according to the general rule for continued fractions, as functions of $Q_1,Q_2,Q_3$, \&c., so that calling the denominators $\Delta_1,\Delta_2,\Delta_3\ldots\Delta_i$,
\[
\Delta_1=Q\Sic{166},\qquad \Delta_2=Q_1Q_2-1\ldots \Delta_i=Q_i\Delta_{i-1}-\Delta_{i-2},
\]
we have
\[
\Delta_{i-1}x=
\frac{Z^2_{i-2}Z^2_{i-4}\cdots Z^2_{(i-1)}}{Z^2_{i-1}Z^2_{i-3}\cdots Z^2_{(i)}}D_{i-1}x,
\]
$\Delta_{i-1}x$ being in fact the multiplier of $f'x$ in the equation which connects $fx$ and $f'x$ with the $(i-1)$th \emph{complete} residue, and consequently, retaining $Q(x)$ to designate the complete $i$th quotient, we have
\[
\begin{aligned}
Q_i(x)&=\frac{Z^2_{i-1}}{Z_i^2}
\frac{Z^4_{i-3}Z^4_{i-5}\cdots Z^4_{(i)}}{Z^4_{i-2}Z^4_{i-4}\cdots Z^4_{(i)+1}}
\Sigma\{D_{i-1}h_e\}^2(x-h_e)\\
&=\frac{Z^6_{i-1}}{Z_i^2}
\frac{Z^8_{i-3}Z^8_{i-5}\cdots Z^8_{(i)}}{Z^8_{i-2}Z^8_{i-4}\cdots Z^8_{(i)+1}}
\Sigma\{\Delta_{i-1}h_e\}^2(x-h_e),
\end{aligned}
\]
which equation gives the connexion between the form of any quotient and that of the immediately preceding convergent denominator of the continued fraction which expresses $\frac{f'x}{fx}$.

\Art{g}{}I have found that the coefficients of the $n$ factors of $fx$ in the expression above given for the quotients possess the property that the sum of their square roots taken with the proper signs is zero for each quotient except the first (the coefficients for the first being all units), that is $D_i h_1+D_i h_2+\ldots D_i h_n=0$ for all values of $i$ except $i=1$. Moreover I find that the determinant formed by the $n$ sets of the $n$ coefficients of the factors of $fx$ in the complete set of $n$ quotients is identically zero, that is, the determinant represented by the square matrix
\[
\left|\begin{array}{ccccc}
1&1&1&&1\\
(D_1h_1)^2&(D_1h_2)^2&(D_1h_3)^2&\cdots&(D_1h_n)^2\\
(D_2h_1)^2&(D_2h_2)^2&(D_2h_3)^2&\cdots&(D_2h_n)^2\\
\multicolumn{5}{c}{\dotfill}\\
\multicolumn{5}{c}{\dotfill}\\
(D_{n-1}h_1)^2&(D_{n-1}h_2)^2&(D_{n-1}h_3)^2&\cdots&(D_{n-1}h_n)^2
\end{array}\right|=0.
\]

\Art{h}{\NFolio{S}{503}}It should be observed that $U_i$ is the form of the simplified quotients for all the quotients except the $n$th (that is, the last), for which the simplified form is not $U_n$, but $U_n\div\zeta(h_1,h_2\ldots h_n)$, which arises from the circumstance of the last divisor, which is the final Sturmian residue, not containing $x$; it being evidently the case that the division of a rational function of $x$ by another one degree lower, introduces into the integral part of the quotient the square of the leading coefficient of the divisor, \emph{subject to the exception} that when the divisor is of the degree zero, the simple power enters in lieu of the square. The general formula gives for the reduced $n$th quotient the expression
\[
\Sigma\{(h_1-h_2),(h_1-h_3)\ldots(h_1-h_n)\zeta(h_2,h_3\ldots h_n)\}^2(x-h_1),
\]
which equals
\[
\zeta(h_1,h_2\ldots h_n)\Sigma\zeta(h_2,h_3\ldots h_n)(x-h_1).
\]
Rejecting the first factor, we have
\[
\Sigma\zeta(h_2,h_3\ldots h_n)(x-h_1),
\]
which is equal to the penultimate residue, which residue is (as it evidently ought to be) identical with the simplified last quotient.

\Art{i}{}We have thus succeeded in giving a perfect representation of $\frac{f'x}{fx}$, that is, of
\[
\frac1{x-h_1}+\frac1{x-h_2}+\cdots+\frac1{x-h_n},
\]
under the form of a continued fraction of the form
\[
\cfrac1{m_1(x-e_1)-\cfrac1{m_2(x-e_2)-\cdots\cdots\cfrac1{m_n(x-e_n)}}},
\]
where $m_1,m_2\ldots m_n;\ e_1,e_2\ldots e_n$ are all determinate and known functions of $h_1,h_2\ldots h_n$.

We may by means of this identity, differentiating any number of times with respect to $x$ both sides of the equation, obtain analogous expressions for the series
\[
\frac1{(x-h_1)^t}+\frac1{(x-h_2)^t}+\cdots+\frac1{(x-h_n)^t}.
\]
But to do this we must be in possession of a rule for the differentiation of continued fractions whose quotients are linear functions of the variable. I subjoin here the first step only toward such investigation.

Let the denominator of
\[
\cfrac1{q_1-\cfrac1{q_2-\cdots\cdots\cfrac1{q_n}}},
\]
\NFolio{S}{504}where $q_1,q_2\ldots q_n$ are any $n$ arbitrary quantities, be denoted by $[q_1,q_2,q_3\ldots q_n]$, so that the entire fraction will be equal to
\[
\frac{[q_2,q_3\ldots q_n]}{[q_1,q_2,q_3\ldots q_n]}.
\]
Any such quantity as $[q_i,q_{i+1}\ldots q_n]$ may be termed a Cumulant, of which $q_i,q_{i+1}\ldots q_n$ may be severally termed the elements or Components, and the complete arrangement of the elements may be termed the Type. The cumulant corresponding to any type remains unaffected by the order of the elements in the type being reversed, as is evident from any cumulant being in fact representable under the form of a symmetrical determinant, thus, for example, the cumulant $[q_1,q_2,q_3,q_4]$ may be represented by the determinant
\[
\left|\begin{array}{cccc}
q_1&1&0&0\\
1&q_2&1&0\\
0&1&q_3&1\\
0&0&1&q_4
\end{array}\right|,
\]
and $[q_4,q_3,q_2,q_1]$ will in like manner be represented by the determinant
\[
\left|\begin{array}{cccc}
q_4&1&0&0\\
1&q_3&1&0\\
0&1&q_2&1\\
0&0&1&q_1
\end{array}\right|,
\]
which is equal to the former.

\Art{j}{}Let it be proposed in general to find the first differential coefficient in respect to $x$ of the fraction
\[
\frac{[q_i,q_{i+1}\ldots q_n]}{[q_1,q_2,q_3\ldots q_n]}=F_i,
\]
where each $q$ is a function of one or more variables.

I find that the variation of $F_i$ may be expressed as follows:
\[
\begin{aligned}
-\delta F_i&=\{\delta[q_1,q_2\ldots q_{i-2},q_n]
+\delta[q_1,q_2\ldots q_{i-2},q_{n-1}]q_n^2\\
&\quad+\delta[q_1,q_2,q_3\ldots q_{i-2},q_{n-2}][q_n,q_{n-1}]^2+\cdots\\
&\quad+\delta[q_1,q_2,q_3\ldots q_{i-2},q_{i-1}]
[q_n,q_{n-1},q_{n-2}\ldots q_i]^2\}\\
&\quad\div [q_1,q_2,q_3\ldots q_n]^2.
\end{aligned}
\]

\Art{k}{\NFolio{S}{505}}Suppose $i=2$, and $q_1=a_1x+b_1,\ q_2=a_2x+b_2\ldots q_n=a_nx+b_n$, we shall have by virtue of the above equation,
\[
\frac{d}{dx}F_2,\quad\hbox{that is }\quad
\frac{d}{dx}\left\{\cfrac1{q_1-\cfrac1{q_2-\cfrac1{q_3\cdots\cfrac1{q_n}}}}\right\}
\]
\[
=-\frac1{[q_1,q_2\ldots q_n]^2}
\{a_n1^2+a_{n-1}q_n^2+a_{n-2}[q_n,q_{n-1}]^2+\&c.
+a_1[q_n,q_{n-1},q_{n-2}\ldots q_2]^2\}.
\]
If we call $F_2=\frac{\phi x}{fx}$ every such quantity as $[q_n,q_{n-1}\ldots q_i]$ represents to a constant factor \emph{près} the $(i-1)$th simplified residue ($\phi x$ counting as the first of them) to $\frac{\phi x}{fx}$, and making certain obvious but somewhat tedious reductions, and rejecting the common factor $-\frac1{(fx)^2}$, we obtain the expression
\[
\frac{C_0R_1^2}{C_1}+\frac{R_2^2}{C_1C_2}+\frac{R_3^2}{C_2C_3}
+\cdots+\frac{R_n^2}{C_{n-1}C_n}
=\phi x f'x-\phi' x fx,
\]
where $R_1,R_2\ldots R_n$ represent $\phi x$ and the successive simplified residues to $fx,\phi x$, while $C_i$ means the coefficient of the highest power of $x$ in $R_i$, and $C_0$ the first coefficient in $fx$.\footnote{This result may be obtained directly as follows:---\par Let $fx,\phi x$ and the $(m-1)$ complete Sturmian residues be called $\rho_0,\rho_1,\rho_2\ldots\rho_n$; let the $n$ complete quotients be called $q_1,q_2\ldots q_n$, and let the allotrious factors to the residues $\rho_2,\rho_3\ldots\rho_n$ be called $\mu_2,\mu_3\ldots\mu_n$; then
\[
\rho_0=q_1\rho_1-\rho_2,\quad \rho_1=q_2\rho_2-\rho_3,\quad
\rho_2=q_3\rho_3-\rho_4,\quad\&c.;
\]
hence
\[
\begin{aligned}
\rho_1\delta\rho_0-\rho_0\delta\rho_1
&=\rho_1^2\delta q_1+(\rho_2\delta\rho_1-\rho_0\delta\rho_2)\\
&=\rho_1^2\delta q_1+\rho_2^2\delta q_2+(\rho_3\delta\rho_2-\rho_2\delta\rho_3)\\
&=\&c.\\
&=\rho_1^2\delta q_1+\rho_2^2\delta q_2+\rho_3^2\delta q_3+\cdots+\rho_n^2\delta q_n;
\end{aligned}
\]
but we have in general $\rho_i=\mu_iR_i$, hence
\[
\delta q_i=\frac{C_{i-1}}{C_i}\frac{\mu_{i-1}}{\mu_i}\delta x,
\]
and
\[
\rho_i^2\delta q_i=\frac{C_{i-1}}{C_i}\mu_{i-1}\mu_i R_i^2\delta x;
\]
but it may be easily seen that
\[
\mu_{i-1}\mu_i=\frac1{C_{i-1}^2},
\]
except when $i=1$, for which case $\mu_{i-1}\mu_i=1$, hence
\[
\rho_i^2\delta q_i=\frac1{C_{i-1}C_i}R_i^2\delta x,\quad\hbox{when }i>1,
\quad\hbox{and }=\frac{C_0}{C_1}R_1^2\delta x\quad\hbox{when }i=1,
\]
which proves the theorem in the text.}

\Art{l}{}If we take $gx$ of the same degree as $fx$, and for greater simplicity make the first coefficients in $fx$ and $gx$, each of them unity,
\NFolio{S}{506}the successive simplified residues to $\frac{gx}{fx}$ will be identical with the simplified residues to
\[
\frac{-fx+gx}{gx}
\]
(including amongst them the quantity $gx-fx$ itself), and, since
\[
\{fx-gx\}g'x-\{fx-gx\}'gx=g'xfx-f'xgx,
\]
the right-hand side of the equation above written, when the residues, instead of referring to $f$ and $\phi$, are made to refer to $f$ and $g$, taken of the same degree in $x$, becomes equal to $f'xgx-fxg'x$; and if we now agree to consider $f$ and $g$ as homogeneous functions each of the $n$th degree in $x$ and $1$, the equation becomes
\[
\begin{aligned}
\frac{R_1^2}{C_1}+\frac{R_2^2}{C_1C_2}+\frac{R_3^2}{C_2C_3}
+\cdots+\frac{R_n^2}{C_{n-1}C_n}
&=g(x,1)\frac{d}{dx}f(x,1)-f(x,1)\frac{d}{dx}g(x,1)\\
&=\frac1n\left(x\frac{d}{dx}g+\frac{d}{d1}g\right)
\left(\frac{d}{dx}f\right)
-\frac1n\left(x\frac{d}{dx}f+\frac{d}{d1}f\right)
\left(\frac{d}{dx}g\right)\\
&=\frac1n\left\{\frac{df}{dx}\frac{dg}{d1}-\frac{df}{d1}\frac{dg}{dx}\right\}
=\frac1n J(f,g),
\end{aligned}
\]
where $J$ indicates the Jacobian of the given functions $f$ and $g$ in respect to the variables $x$ and 1, meaning thereby the so-called \emph{Functional Determinant} of Jacobi to $f$ and $g$ in respect of $x$ and 1, which equation also obviously must continue to hold good when we restore to the coefficients of $x^n$ in $f$ and $g$ their general values.

It may happen that for particular relations between the coefficients of $f$ and $g$ certain of the residues may be wanting, which will be the case when any of the secondary Bezoutics have their first or successive terms affected with the coefficient zero; the equation connecting the residues with the Jacobian will then change its form (as some of the quantities $C_1,C_2\ldots C_n$ will become zero); but I do not propose to enter for the present into the theory of these failing, or as they may more properly be termed, Singular cases in the theory of elimination.

\Art{m}{}The series last obtained for $J(f,g)$ leads to a result of much interest in the theory, and of which great use is made in the concluding section of this memoir, namely the identification of the Jacobian (abstraction made of the numerical factor $n$) with what the Bezoutiant becomes when in place of the $n$ variables in it, $u_1,u_2\ldots u_n$, we write $x^{n-1},x^{n-2}\ldots x,1$. Thus suppose $f$ and $g$ to be each of the third degree, and let
\[
Ax^2+Hx+G,\qquad
Hx^2+Bx+F,\qquad
Gx^2+Fx+C,
\]
\NFolio{S}{507}be the three primary Bezoutics; if we make
\[
x^2=u,\qquad x=v,\qquad 1=w,
\]
these may be written under the form
\[
Au+Hv+Gw=L,\qquad Hu+Bv+Fw=M,\qquad Gu+Fv+Cw=N,
\]
and if the Bezoutiant be called $\Bezoutiant{}$, we have
\[
L=\frac{d\Bezoutiant{}}{du},\qquad
M=\frac{d\Bezoutiant{}}{dv},\qquad
N=\frac{d\Bezoutiant{}}{dw}.
\]

The simplified residues to $f$ and $g$ are $L,(L,M),(L,M,N)$, where $(L,M)$ means the result of eliminating $u$ between $L$ and $M$, and $(L,M,N)$ the result of eliminating $u$ and $v$ between $L,M,N$; and by a theorem (virtually implied in the direct method\footnote{Namely, that of M. Cauchy, adverted to in Section IV. Arts. 44--45.} of reducing a quadratic function to the form of a sum of squares), if we call the leading coefficients of these quantities $C_1,C_2,C_3$, we have
\[
\frac{L^2}{C_1}+\frac{(L,M)^2}{C_1C_2}+\frac{(L,M,N)^2}{C_2C_3}
=\Bezoutiant{}.
\]

Hence, when $n=3$, $\frac13J(f,g)=\Bezoutiant{}$ when in $\Bezoutiant{}$, $u,v,w$ are turned into $x^2,x,1$; and so in general for any values of $n$, the Bezoutiant correspondingly modified, becomes $\frac1nJ(f,g)$, as was to be shown.\footnote{Compare Jacobi, \emph{De Eliminatione}, § 2. The general expression for the allotrious factor, I may here incidentally mention, is given under the head Theorem\Sic{167} $a$, § 16, which comes quite at the end of the same paper.}

\Art{n}{}The expressions obtained for the quotients to $\frac{f'x}{fx}$ may be generalized and extended to the quotients to $\frac{\phi x}{fx}$, where $\phi x$ and $fx$ are two functions of $x$ of any degrees $m$ and $n$, whose roots are respectively, $k_1,k_2\ldots k_m$, and $h_1,h_2\ldots h_n$. If we suppose
\[
\frac{\phi x}{fx}=
\cfrac1{Q(x)-\cfrac1{q_2(x)-\cfrac1{q_3(x)-\cdots\cfrac1{q_{m+1}(x)}}}},
\]
where $Q(x)$ is of $n-m$ dimensions, and $q_2(x),q_3(x)\ldots q_{m+1}(x)$ each of one dimension in $x$, it may be proved that on writing
\[
\cfrac1{Q(x)-\cfrac1{q_2(x)-\cdots\cfrac1{q_i(x)}}}
=
\frac{N_i(x)}{D_i(x)},
\]
\NFolio{S}{508}we shall have
\[
\sum_{\theta=1}^{m}\left\{(N_i k_\theta)^2\frac{f k_\theta}{\phi' k_\theta}(x-k_\theta)\right\}
=Cq_{i+1}(x), \tag{A}
\]
\[
\sum_{\theta=1}^{n}\left\{(D_i h_\theta)^2\frac{\phi h_\theta}{f' h_\theta}(x-h_\theta)\right\}
=C'q_{i+1}(x), \tag{B}
\]
where
\[
C\pm C'=0, \tag{E}
\]
$Cq_{i+1}(x)$ being the $(i+1)$th simplified quotient. When $Q(x)$ is a linear function of $x$, in finding $q_1x$ from the formula (B), we must take $D_0x=1$. The proof of this theorem being generally true, may easily be shown to depend upon its being true in the special case,\footnote{By virtue of the Lemma, that when $\phi x$ and $fx$ are two algebraical functions, no function of the coefficients vanishing identically when $i$ roots of $fx$ coincide with $i$ roots of $\phi x$ respectively can be formed, in which there are fewer of the coefficients of $f$ and $\phi$ respectively than appear in the leading coefficient of the $(n-i+1)$th residue of $\frac{\phi}{f}$.} when $m=\mu+i$, and $n=\mu+i'$ ($m$ being supposed less than $n$), and $h_1,h_2\ldots h_n$ become $l_1,l_2\ldots l_\mu,h_1,h_2\ldots h_{i'}$, while $k_1,k_2\ldots k_m$ become $l_1,l_2\ldots l_\mu,k_1,k_2\ldots k_i$; and the truth of the theorem for this special case (if for instance we wish to prove the formula (B)) depends upon the expression
\[
\begin{aligned}
&\left(\begin{array}{l}h_1,\ h_2\ldots h_{i'-1}\\k_1,\ k_2\ldots k_m\end{array}\right)\div
\left(\begin{array}{l}h_1,\ h_2\ldots h_{i'-1}\\h_{i'},\ h_{i'+1}\ldots h_n\end{array}\right)\\
\times&\left(\begin{array}{l}h_1,\ h_2\ldots h_{i'}\\k_1,\ k_2\ldots k_m\end{array}\right)\div
\left(\begin{array}{l}h_1,\ h_2\ldots h_{i'}\\h_{i'+1},\ h_{i'+2}\ldots h_n\end{array}\right)
\end{aligned}
\]
being identical with the expression
\[
\begin{aligned}
&\left\{\left(\begin{array}{l}h_1,\ h_2\ldots h_{i'-1}\\k_1,\ k_2\ldots k_m\end{array}\right)\div
\left(\begin{array}{l}h_1,\ h_2\ldots h_{i'-1}\\h_{i'},\ h_{i'+1}\ldots h_n\end{array}\right)
\times(h_{i'}-h_1)(h_{i'}-h_2)\ldots(h_{i'}-h_{i'-1})\right\}\\
&\quad\times\frac{\left(\begin{array}{l}h_{i'}\\k_1,\ k_2\ldots k_m\end{array}\right)}
{\left(\begin{array}{l}h_{i'}\\h_1,\ h_2\ldots h_{i'-1}h_{i'+1}\ldots h_n\end{array}\right)},
\end{aligned}
\]
as it may readily be shown to be. And the formula (A) may be verified in precisely the same manner. There is no difficulty in finding the values of $C$ and $C'$, which are products of powers, some positive and some negative, of the leading coefficients in the simplified residues, and recognising that they satisfy the equation (E); when $\phi x$ is of one degree below $fx$ this equation is of the form $C+C'=0$.

\Art{o}{}When $\phi x=f'x$, this expression for the $(i+1)$th simplified quotient becomes $\Sigma(D_i h)^2(x-h)$, as previously found; the correlative expression will be
\[
-\Sigma(N_i k)^2\frac{fk}{f''k}(x-k),
\]
\NFolio{S}{509}$k$ being any root of $f'x=0$, which is equal to the former expression. The general expressions above given for the simplified quantities are of course integral functions of $h$ and $k$, although given under the form of the sums of fractions, by virtue of the well-known theorem that $\Sigma\frac{\vartheta h}{f'h}$, where $\vartheta$ is an integral function of $h$, and the summation comprises all the roots $(h)$ of $fh=0$, is always integral.

\Art{p}{}It will be found that for all values of $i$ greater than unity
\[
\sum_{\theta=1}^{m}(N_i k_\theta)\frac{f k_\theta}{\phi' k_\theta}=0,
\]
and that
\[
\sum_{\theta=1}^{n}(D_i h_\theta)\frac{\phi h_\theta}{f'h_\theta}=0.
\]
The theorem of Art. (n) is in effect a theorem of cumulants of the form
\[
[Q_1(x),q_2(x)\ldots q_i(x)\ldots q_n(x)],
\]
where the elements are all independent of one another, and
\[
fx=[Q_1(x),q_2(x),q_3(x)\ldots q_n(x)],
\qquad
\phi x=[q_2(x),q_3(x)\ldots q_n(x)],
\]
$n$ being any \emph{number whatever greater} than $i$; this makes the theorem still more remarkable. The urgency of the press precludes my investigating for the present the more general theorem which must be presumed to exist, whereby $q_{i+1}$ can be connected with $[q_1,q_2,q_3\ldots q_i]$, or $[q_2,q_3\ldots q_i]$, and with $[q_1,q_2,q_3\ldots q_{i+e}]$ and $[q_2,q_3\ldots q_{i+e}]$, when each $q$ represents a function of an \emph{arbitrary} degree in $x$. The theorem so generalized would comprehend the complete theory of the quotients arising from the process of continued division, without exclusion of the singular cases (at present supposed to be excluded) where one or several consecutive principal coefficients in one or more of the residues, vanish.

\Art{q}{}The complete statement of two twin theorems suggested by and intimately connected with the biform representation of the quotients $\frac{\phi x}{fx}$, given in the preceding article, is too remarkable to be omitted.

Suppose $\phi x=f'x$, and let the successive convergents to $\frac{f'x}{fx}$ be called
\[
\frac1{T_1x},\quad \frac{t_1x}{T_2x}\ldots
\frac{t_{n-2}x}{T_{n-1}x},\quad \frac{t_{n-1}x}{T_nx},
\]
where the subscript index to $t$ or $T$ indicates the degree in $x$. Then if we call the roots of $fx$, $h_1,h_2\ldots h_n$, the theorem already cited in a preceding
\NFolio{S}{510}article, concerning the denominators of the convergents, may be expressed as follows:---
\[
\left|\begin{array}{cccc}
\left(\frac{f'h_1}{\phi h_1}\right)^2&
\left(\frac{f'h_2}{\phi h_2}\right)^2&\cdots&
\left(\frac{f'h_n}{\phi h_n}\right)^2\\[4pt]
(T_1h_1)^2&(T_1h_2)^2&\cdots&(T_1h_n)^2\\[4pt]
(T_2h_1)^2&(T_2h_2)^2&\cdots&(T_2h_n)^2\\
\multicolumn{4}{c}{\dotfill}\\[4pt]
(T_{n-1}h_1)^2&(T_{n-1}h_2)^2&\cdots&(T_{n-1}h_n)^2
\end{array}\right|=0,
\]
where it will be observed that the first line of terms consists exclusively of units, since $f'x=\phi x$ by hypothesis.

Correlatively I have ascertained that preserving the same assumption that $\phi x=f'x$, so that consequently $\frac{\phi'k}{fk}$ means $\frac{f''k}{fk}$, the following theorem obtains, namely that if $k_1,k_2\ldots k_{n-1}$ are the $(n-1)$ roots of $\phi x$,
\[
\left|\begin{array}{cccc}
\left(\frac{\phi'k_1}{fk_1}\right)^2&
\left(\frac{\phi'k_2}{fk_2}\right)^2&\cdots&
\left(\frac{\phi'k_{n-1}}{fk_{n-1}}\right)^2\\[4pt]
\{t_1(k_1)\}^2&\{t_1(k_2)\}^2&\cdots&\{t_1(k_{n-1})\}^2\\[4pt]
\{t_2(k_1)\}^2&\{t_2(k_2)\}^2&\cdots&\{t_2(k_{n-1})\}^2\\
\multicolumn{4}{c}{\dotfill}\\[4pt]
\{t_{n-2}(k_1)\}^2&\{t_{n-2}(k_2)\}^2&\cdots&\{t_{n-2}(k_{n-1})\}^2
\end{array}\right|=0.
\]
It may consequently be conjectured, when $\phi$ and $f$ are independent functions of $x$ and respectively of the degree $n-1$ and $n$, and $\frac{\phi x}{fx}$ is expanded under the form of a continued fraction, of which, as before,
\[
\frac1{T_1},\quad\frac{t_1}{T_2}\ldots \frac{t_{n-1}}{T_n}
\]
are the successive convergents, that we shall have analogous determinants to the twin forms above given, each separately vanishing, these more general determinants differing only from their model forms in respect of the uppermost line of terms in the one of them, being each multiplied by certain functions of $h_1,h_2\ldots h_n$ respectively (all of which become units when $\phi x=f'x$), and in the other of them by certain functions of $k_1,k_2\ldots k_n$.

The exact form, however, of such functions, and even the possibility of such form being found capable of making the determinants vanish, remains open for further inquiry.

\Cen{\NFolio{S}{511}{\scshape Section IV.}\par\smallskip
\emph{On some further Formulæ connected with M. Sturm's theorem, and on the Theory of Intercalations, whereof that theorem may be treated as a corollary.}}

Art.~44.\quad As preparatory to some remarks about to be made on the formulæ connected with M. Sturm's theorem, it is necessary to premise two theorems of great importance concerning quadratic functions, one of which, notwithstanding its extreme simplicity, is as far as I know very little (if at all) known, and the other was given in part many years ago by M. Cauchy, but is also not generally known. The former of these two theorems is as follows. If a quadratic homogeneous function of any number of variables be (as it may be in an infinite variety of ways) transformed into a function of a new set of variables, linearly connected by real coefficients with the original set, in such a way that only positive and negative squares of the new variables appear in the transformed expression, the number of such positive and negative squares respectively will be constant for a given function whatever be the linear transformations employed. This evidently amounts to the proposition, that if we have $2n$ positive and negative squares of homogeneous real linear functions of $n$ variables identically equal to zero, the number of positive squares and of negative squares must be equal to one another, so that for example we cannot have
\[
u_1^2+u_2^2+\cdots+u_n^2+u_{n+1}^2-u_{n+2}^2-u_{n+3}^2-\cdots-u_{2n}^2
\]
identically zero when $n$ of the variables are linear functions of the remaining $n$; and this is obviously the case, for if the equation could be identically satisfied we might make
\[
u_{n+2}=u_1,\qquad u_{n+3}=u_2\ldots u_{2n}=u_{n-1},
\]
and we should then be able to find $u_{n+1}$ as a real numerical multiple of $u_n$, and consequently should have the equation $u_n^2\{1+k^2\}=0$, which is obviously impossible; \emph{à fortiori} we may prove that in the identical equation existing between the sum of an even number of positive and of negative squares of real linear functions of half the number of independent variables, there cannot be \emph{more} than a difference of two (as we have proved that there cannot be that difference) between the number of positive and negative squares. Hence there must be as many of one as of the other; and as a consequence, the number of positive squares or of negative squares in the transform of a given quadratic function of any number of variables effected by any set of real linear substitutions is constant, being in fact some unknown transcendental function of the coefficients of the given function. I quote this law (which I have enunciated before, but of which I for the first time publish the proof) under the name of the law of inertia for quadratic forms.

\NFolio{S}{512}Art.~45.\quad The other theorem is the following. If any quadratic function be represented in the umbral notation\footnote{For an explanation of the umbral notation, see \emph{London and Edinburgh Philosophical Magazine}, April 1851, or thereabouts.} under the form of
\[
(a_1x_1+a_2x_2+\cdots+a_nx_n)^2,
\]
where $a_1,a_2\ldots a_n$ are the umbræ of the coefficients, and $x_1,x_2\ldots x_n$ the variables, then by writing
\[
\begin{aligned}
&\vdet{a_1}{a_1}x_1+
\vdet{a_1}{a_2}x_2+
\vdet{a_1}{a_3}x_3+
\vdet{a_1}{a_4}x_4+\cdots+
\vdet{a_1}{a_n}x_n=y_1,\\
&\vvdet{a_1}{a_2}{a_1}{a_2}x_2+
\vvdet{a_1}{a_2}{a_1}{a_3}x_3+
\vvdet{a_1}{a_2}{a_1}{a_4}x_4+\cdots+
\vvdet{a_1}{a_2}{a_1}{a_n}x_n=y_2,\\
&\left|
\begin{array}{ccc}a_1&a_2&a_3\\a_1&a_2&a_3\end{array}\right|x_3+
\left|\begin{array}{ccc}a_1&a_2&a_3\\a_1&a_2&a_4\end{array}\right|x_4+\cdots+
\left|\begin{array}{ccc}a_1&a_2&a_3\\a_1&a_2&a_n\end{array}\right|x_n=y_3,\\
&\hspace{7em}\&c.\quad \&c.\quad \&c.,\\
&\left|\begin{array}{cccc}a_1&a_2&\cdots&a_n\\a_1&a_2&\cdots&a_n\end{array}\right|x_n=y_n,
\end{aligned}
\]
$(a_1x_1+a_2x_2+\cdots+a_nx_n)^2$ will assume the form
\[
\vdet{a_1}{a_1}y_1^2+
\frac{\vvdet{a_1}{a_2}{a_1}{a_2}}{\vdet{a_1}{a_1}}y_2^2+
\frac{\left|\begin{array}{ccc}a_1&a_2&a_3\\a_1&a_2&a_3\end{array}\right|}{\vvdet{a_1}{a_2}{a_1}{a_2}}y_3^2
+\cdots+
\frac{\left|\begin{array}{cccc}a_1&a_2&\cdots&a_{n-1},a_n\\a_1&a_2&\cdots&a_{n-1},a_n\end{array}\right|}{\left|\begin{array}{cccc}a_1&a_2&\cdots&a_{n-1}\\a_1&a_2&\cdots&a_{n-1}\end{array}\right|}y_n^2,
\]
and consequently the number of positive squares in the reduced form of the given function will always be the number of continuations or permanencies of sign of the series
\[
1;
\quad \vdet{a_1}{a_1};
\quad \vvdet{a_1}{a_2}{a_1}{a_2};
\quad \left|\begin{array}{ccc}a_1&a_2&a_3\\a_1&a_2&a_3\end{array}\right|\cdots
\left|\begin{array}{cccc}a_1&a_2&\cdots&a_n\\a_1&a_2&\cdots&a_n\end{array}\right|,
\]
the several terms of this progression being in fact the determinants of what the given function becomes when we obliterate successively all the variables but one, then all but that and another, then all but these two and a third, until finally, the last term is the determinant of the given function with all the variables retained. This comes to saying that if we call the function (suppose of four variables) $f$, and write down the matrix
\[
\begin{array}{cccc}
\dfrac{d^2f}{dx_1^2},&\dfrac{d^2f}{dx_1dx_2},&\dfrac{d^2f}{dx_1dx_3},&\dfrac{d^2f}{dx_1dx_4},\\[9pt]
\dfrac{d^2f}{dx_2dx_1},&\dfrac{d^2f}{dx_2^2},&\dfrac{d^2f}{dx_2dx_3},&\dfrac{d^2f}{dx_2dx_4},\\[9pt]
\dfrac{d^2f}{dx_3dx_1},&\dfrac{d^2f}{dx_3dx_2},&\dfrac{d^2f}{dx_3^2},&\dfrac{d^2f}{dx_3dx_4},\\[9pt]
\dfrac{d^2f}{dx_4dx_1},&\dfrac{d^2f}{dx_4dx_2},&\dfrac{d^2f}{dx_4dx_3},&\dfrac{d^2f}{dx_4^2},
\end{array}
\]
\NFolio{S}{513}(where all the terms are of course coefficients of the given function expressed as above for greater symmetry of notation), the inertia of $f$ will be measured by the number of continuations of sign in the series formed of the \emph{successive principal minor coaxal determinants} (in writing which I shall use in general $(r,s)$ to denote $\frac{d^2f}{dx_rdx_s}$),
\[
1,\qquad (1,1),\qquad
\left|\begin{array}{cc}(1,1)&(1,2)\\(2,1)&(2,2)\end{array}\right|,\qquad
\left|\begin{array}{ccc}(1,1)&(1,2)&(1,3)\\(2,1)&(2,2)&(2,3)\\(3,1)&(3,2)&(3,3)\end{array}\right|,
\]
\[
\left|\begin{array}{cccc}
(1,1)&(1,2)&(1,3)&(1,4)\\
(2,1)&(2,2)&(2,3)&(2,4)\\
(3,1)&(3,2)&(3,3)&(3,4)\\
(4,1)&(4,2)&(4,3)&(4,4)
\end{array}\right|,
\]
and in like manner in general.\footnote{I have given a direct \emph{à posteriori} demonstration in the \emph{London and Edinburgh Philosophical Magazine}, that the number of continuations of sign in any series formed like the above from a symmetrical matrix, is unaffected by any permutations of the lines and columns thereof, which leaves the symmetry subsisting, that is to say (using the umbral notation), if $\theta_1,\theta_2,\theta_3\ldots\theta_i$ are disjunctively equal, each to each, in any arbitrary order to $1,2,3\ldots i$, the number of continuations of sign in the series
\[
1,\quad \vdet{a_{\theta_1}}{a_{\theta_1}},\quad
\left|\begin{array}{cc}a_{\theta_1}&a_{\theta_2}\\a_{\theta_1}&a_{\theta_2}\end{array}\right|,
\quad
\left|\begin{array}{ccc}a_{\theta_1}&a_{\theta_2}&a_{\theta_3}\\a_{\theta_1}&a_{\theta_2}&a_{\theta_3}\end{array}\right|\ldots,
\quad
\left|\begin{array}{ccccc}a_{\theta_1}&a_{\theta_2}&a_{\theta_3}&\cdots&a_{\theta_i}\\a_{\theta_1}&a_{\theta_2}&a_{\theta_3}&\cdots&a_{\theta_i}\end{array}\right|,
\]
is irrespective of the order of the natural numbers $1,2,3\ldots i$ in the arrangement $\theta_1,\theta_2,\theta_3\ldots\theta_i$.}

Art.~46.\quad Reverting now to the simplified Sturmian residues, since by the theory set out in the first Section these differ from the unsimplified complete residues required by the Sturmian method only in the circumstance of their being divested of factors which are necessarily perfect squares and therefore essentially positive, these simplified Sturmians may of course be substituted for the complete Sturmians for the purposes of M. Sturm's theorem. The leading coefficients in these simplified Sturmians, reckoning $f'(x)$ as one of them, will be
\[
m\Sigma\zeta(h_1,h_2),\qquad \Sigma\zeta(h_1,h_2,h_3)\ldots \zeta(h_1,h_2\ldots h_m),
\]
which it is easily seen, as remarked long ago by Mr Cayley, are the successive principal minor coaxal determinants of the matrix
\[
\begin{array}{ccccc}
\sigma_0&\sigma_1&\sigma_2&\sigma_3&\cdots\sigma_{m-1}\\
\sigma_1&\sigma_2&\sigma_3&&\cdots\sigma_m\\
\sigma_2&\sigma_3&&&\cdots\sigma_{m+1}\\
\cdots&\cdots&&&\cdots\\
\sigma_{m-1}&\sigma_m&&&\cdots\sigma_{2m-2},
\end{array}
\]
\NFolio{S}{514}where in general $\sigma_r=h_1^r+h_2^r+\cdots+h_m^r$, and of course $\sigma_0=m$. M. Hermite has improved upon this remark by observing, what is immediately obvious, that if we use $\sigma_r$ to denote, not the quantity above written, but
\[
\frac{h_1^r}{x-h_1}+\frac{h_2^r}{x-h_2}+\cdots+\frac{h_m^r}{x-h_m},
\]
the successive coaxal determinants of the above matrix will become respectively
\[
\Sigma\frac1{x-h_1},\qquad
\Sigma\left\{\frac{\zeta(h_1,h_2)}{(x-h_1)(x-h_2)}\right\},
\]
\[
\Sigma\frac{\zeta(h_1,h_2,h_3)}{(x-h_1)(x-h_2)(x-h_3)},\ldots
\frac{\zeta(h_1,h_2\ldots h_m)}{(x-h_1)(x-h_2)\cdots(x-h_m)};
\]
that is to say, these successive coaxal determinants, when multiplied up by $fx$, will become respectively
\[
\Sigma(x-h_2)(x-h_3)\cdots(x-h_m),\qquad
\Sigma\zeta(h_1,h_2)\{(x-h_3)(x-h_4)\cdots(x-h_m)\},\ldots
\]
\[
\Sigma\zeta(h_1,h_2\ldots h_m),
\]
that is to say, will represent the simplified Sturmian series given by my general formulæ. M. Hermite further remarks, that the matrix formed after this rule will evidently be that which represents the determinant of the quadratic function (which may be treated as a generating function)
\[
\Sigma\frac1{x-h_1}\{u_1+h_1u_2+h_1^2u_3+\cdots+h_1^{m-1}u_m\}^2,
\]
in which, since only the squared differences of the terms in the $(h)$ series finally remain in the successive coaxal determinants, we may write $(x-h_1),(x-h_2)\ldots(x-h_m)$ simultaneously in place of $h_1,h_2\ldots h_m$ without affecting the result; consequently the generating function above may be replaced by the generating function
\[
\Sigma\frac1{x-h_1}\{u_1+(x-h_1)u_2+(x-h_1)^2u_3+\cdots+(x-h_1)^{m-1}u_m\}^2,
\]
the corresponding matrix to which becomes
\[
\begin{array}{ccccc}
\Sigma\dfrac1{x-h_1}&\theta_0&\theta_1&\cdots&\theta_{m-2}\\[9pt]
\theta_0&\theta_1&\theta_2&\cdots&\theta_{m-1}\\[9pt]
\theta_1&\theta_2&&\cdots&\theta_m\\
\multicolumn{5}{c}{\dotfill}\\
\multicolumn{5}{c}{\dotfill}\\[9pt]
\theta_{m-2}&\theta_{m-1}&&\cdots&\theta_{2m-3},
\end{array}
\]
\NFolio{S}{515}where $\theta_i$ denotes $\Sigma(x-h)^i$, and $\Sigma\frac1{x-h_1}=\frac{f'x}{fx}$. Hence every simplified residue is of the form
\[
f'x\times\left|\begin{array}{cccc}
\theta_1&\theta_2&\cdots&\theta_r\\
\theta_2&\theta_3&\cdots&\theta_{r+1}\\
\cdots&\cdots&&\cdots\\
\theta_r&\theta_{r+1}&\cdots&\theta_{2r-1}
\end{array}\right|
+fx\times\left|\begin{array}{ccccc}
0&\theta_0&\theta_1&\cdots&\theta_r\\
\theta_0&\theta_1&&\cdots&\theta_{r+1}\\
\cdots&\cdots&&&\cdots\\
\theta_r&\theta_{r+1}&\cdots&\cdots&\theta_{2r+1}
\end{array}\right|.
\]
The residue in question will be of the degree $m-r-2$ in $x$, and consequently we have, according to the notation antecedently used for the syzygetic equations
\[
t_{r+1}=\left|\begin{array}{cccc}
\theta_1&\theta_2&\cdots&\theta_r\\
\theta_2&\theta_3&\cdots&\theta_{r+1}\\
\cdots&\cdots&&\cdots\\
\theta_r&\theta_{r+1}&\cdots&\theta_{2r-1}
\end{array}\right|
\]
\[
-\tau_r=\left|\begin{array}{ccccc}
0&\theta_0&\theta_1&\cdots&\theta_r\\
\theta_0&\theta_1&&\cdots&\theta_{r+1}\\
\theta_1&&&\cdots&\theta_{r+2}\\
\cdots&\cdots&&&\cdots\\
\theta_r&\theta_{r+1}&\cdots&\cdots&\theta_{2r+1}
\end{array}\right|\Sic{168}.
\]

Elegant and valuable for certain purposes as are these formulæ for $t_{r+1}$ and $\tau_r$, they are affected with the disadvantage of being expressed by means of formulæ of a much higher degree in the variable $x$ than really appertains to them, the paradox (if it may be termed such) being explained by the circumstance of the coefficients of all the powers of $x$ above the right degree being made up of terms which mutually destroy one another; upon the face of the formulæ, $t_{r+1}$ and $\tau_r$ which are in fact only of the degrees $r+1$ and $r$ respectively in $x$ would appear to be of the degree
\[
1+3+5+\cdots+(2r-1),
\]
that is of the degree $r^2$.

Art.~47.\quad I may add the important remark, which does not appear to have occurred immediately to my friend M. Hermite when he communicated to me the above most interesting results, that in fact, by virtue of the law of inertia for quadratic forms, we may dispense with any identification of the successive coaxal determinants of the matrix to the generating function
\[
\Sigma\frac1{\rho-h_1}\{u_1+h_1u_2+h_1^2u_3+\cdots+h_1^{m-1}u_m\}^2
\]
with my formulæ for the Sturmian functions, and prove \emph{ab initio} in the most simple manner, that the successive ascending coaxal determinants
\NFolio{S}{516}(always of course supposed to be taken about the axis of symmetry) of the matrix to the form above written, or to the more general form (which I shall quote as (G), namely)
\[
\Sigma(\rho-h_1)^q\{\phi_1(h_1)u_1+\phi_2(h_1)u_2+\cdots+\phi_m(h_1)u_m\}^2,\tag{G}
\]
(where $\phi_1,\phi_2\ldots\phi_m$ are absolutely arbitrary integral forms of function with real coefficients), will form a rhizoristic series in regard to $fx$ (that is a series, the difference between the number of the continuations of sign between the successive terms of which corresponding to two different values of $\rho$ will determine the number of real roots of $x$ lying between such two assumed values), provided only that $q$ be an odd positive or negative integer. Nothing can be easier than the demonstration, for whenever $\rho$ is greater than any one of the real roots as\Sic{169} $h_1$:---

Firstly, any pair of imaginary roots will give rise to two terms of the form
\[
(l+m\sqrt{-1})^q(v+w\sqrt{-1})^2\quad\hbox{and}\quad
(l-m\sqrt{-1})^q(v-w\sqrt{-1})^2,
\]
or more simply
\[
(L+M\sqrt{-1})(v^2-w^2+2vw\sqrt{-1})
\quad\hbox{and}\quad
(L-M\sqrt{-1})(v^2-w^2-2vw\sqrt{-1}),
\]
where $v$ and $w$ are real linear functions of $u_1,u_2\ldots u_m$. The sum of which couple will be
\[
2\{L(v^2-w^2)-2Mwv\}=\frac2L\{(Lv-Mw)^2-(L^2+M^2)w^2\}=p^2-q^2;
\]
so that each such couple combined will for every value of $x$ give rise to one positive and one negative square.

Secondly, any real root of the series $h_1,h_2\ldots h_m$, when $\rho$ is taken greater than such root, will give rise to a positive square of a real linear function of $u_1,u_2\ldots u_m$.

Thirdly, any real root of the same series, when $\rho$ is beneath it in value ($q$ being odd), will give rise to the negative of the square of a real linear function of the same. Hence the number of real roots between $\rho$ taken equal to one value $(a)$, and $\rho$ taken equal to any other value $(b)$, will be denoted by the loss of an equal number of positive squares in the reduced form of the expression (G) when $\rho$ is taken $a$ and when $\rho$ is taken $b$; that is by virtue of Art. 45 will be denoted by the difference of the number of permanencies of sign in the successive minor determinants of the matrix corresponding to the quadratic form (G)\footnote{The \emph{inertia} of the quadratic form (G) is the measure of the number of real roots of $fx$ comprised between $\infty$ and $\rho$, and may be estimated in any manner that may be found most convenient. If $\rho$ be made infinity, and $\phi_ih$ be taken equal to $h^{i-1}$, and the inertia of the corresponding value of (G) be estimated by means of the formulæ in ordinary use by geometers for determining the nature of a surface of the second degree, the criteria of the number of real roots in $fx$ will be, or may be made to be, symmetrical in respect to the two ends of the expression $fx$. This system of criteria, however, is not so good as that given by the Bezoutiant to the two differential coefficients of $f(x,1)$ taken with regard to $x$ and $1$ respectively, which will also possess the like character of symmetrical indifference, and be one less in number than the former.} (which we have taken as our
\NFolio{S}{517}generating function) resulting from the substitution respectively of $a$ and $b$ in place of $\rho$, which gives a theorem equivalent to that of M. Sturm, transformed by my formulæ, when we choose to adopt the particular suppositions
\[
q=-1,\qquad \phi_1h=1,
\qquad \phi_2h=h,
\qquad \phi_3h=h^2,\ldots\ \phi_mh=h^{m-1}.
\]

This method of \emph{constructing} a rhizoristic series to $fx$ by a direct process is deserving of particular attention, because it does not involve the use of the notion of continuous variation, upon which all preceding proofs of Sturm's theorem proceed. It completes the cycle of the Sturmian ideas. Happily this cycle was commenced from the other end, for it would have been difficult to have suspected that the root-expressions for the terms in the rhizoristic series could be identified with the residues, had the former been the first to be discovered, and much of the theory of algebraical common measure laid open by means of this identification would probably have remained unknown.

Art.~48.\quad I proceed now to consider a theorem concerning the relative positions of the real roots of two independent algebraical functions as indicated by the succession of signs presented by their Bezoutian secondaries; this more general theory of intercalations or relative interpositions will be seen to include within it as a corollary the justly celebrated theorem of M. Sturm.

Let the real roots of $fx$ taken in descending order of magnitude be $h_1,h_2\ldots h_p$, and the real roots of $\phi x$ taken in the like order $\eta_1,\eta_2\ldots\eta_q$, so that
\[
fx=(x-h_1)(x-h_2)\cdots(x-h_p)H,
\]
\[
\phi x=(x-\eta_1)(x-\eta_2)\cdots(x-\eta_q)K,
\]
$H$ and $K$ being functions of $x$ incapable of changing their signs. Now, as in M. Sturm's method, let us inquire what takes place in respect to the sign of $\frac{\phi(x)}{f(x)}$, which I shall call the Indicatrix, as $x$ descends the scale of real magnitude from $+\infty$ to $-\infty$. If between $+\infty$ and $h_1$, $i$ real roots of $\phi x$ are contained, it is obvious that as $x$ travels from $+\infty$ to the superior brink of $h_1$, the Indicatrix will change its sign from $+$ to $-$ and from $-$ to $+$ altogether $i$ times, so that at the moment when $x$ is about to pass through $h_1$, it
\NFolio{S}{518}will be positive if $i$ is zero or even, and negative if $i$ is odd; but the moment after $x$ has passed through the value $h_1$, the indicatrix will be negative on the first supposition, and positive on the other supposition. Hence immediately after the passage of $x$ through $h_1$ the indicatrix will have been once oftener negative than positive on the one supposition, and as often negative as positive on the other. Again, in like manner as $x$ traverses the interval between $h_1$ and the inferior brink of $h_2$, if no $\eta$ or an even number of $\eta$'s occupy this interval, the sign which the indicatrix had at the beginning of this interval will have been reversed once oftener than restored; but if there be an odd number of $\eta$'s so interposed, the number of reversals and restorations will have been identical; and so for each successive interval, reckoned from a value for $x$ immediately subsequent to one real root of $fx$, down to a value immediately subsequent to the next less real root of the same; and it is evident that the effect upon the sign of the indicatrix at the end of every such interval depends, not upon the number of $\eta$'s grouped together in such interval, but upon the form of the group as regards its being made up of an odd or even number of terms, the first interval being of course understood to extend from $+\infty$ to a value immediately inferior to $h_1$, and the last from a value immediately inferior to $h_p$ to $-\infty$. Hence as regards the relation of the sign of the indicatrix at the beginning to the sign at the end of every such interval, nothing will be altered by taking away any even number of $\eta$'s that may be found therein. If we suppose this to be done, we shall then have in some of the intervals one $\eta$ occurring and in the other intervals no $\eta$; that is to say, some of the $h$'s will be separated by single $\eta$'s, but other $h$'s will come together. Again, by removing any even number of $h$'s not separated by $\eta$'s (and thus removing an even number of intervals), it is clear that as many changes of sign of the indicatrix will have been done away with from $+$ to $-$ as from $-$ to $+$, and no effect upon the excess of the one kind of changes of sign over the other kind of changes of sign will have been produced. By removing pairs of $h$'s in this manner, it may happen that $\eta$'s will again be brought together, any even number of which, not separated by $h$'s, may again be removed and then pairs of $h$'s not separated by $\eta$'s in their turn, and so continually \emph{toties quoties} until at length we must arrive at a reduced system of $h$'s and $\eta$'s, where no two $h$'s and no two $\eta$'s come together, or else all the $h$'s and all the $\eta$'s will have disappeared. Let the scale of $h$'s and $\eta$'s thus simplified and reduced be called the effective scale of intercalations. The number of $h$'s and the number of $\eta$'s in any such scale will be equal, or will at most differ from one another by a unit, since at each part of the scale, except at the end, every $h$ is followed by an $\eta$ and every $\eta$ by an $h$. If the scale begins and ends with an $h$, there will of course be one more $h$ than $\eta$; if it begin and end with an $\eta$, there will be one more $\eta$ than $h$; if it begin with an $h$ or an $\eta$ and end with an $\eta$ or $h$, there will be as many of the one as of the other.

\NFolio{S}{519}Firstly, suppose the effective intercalation scale to commence with an $h$; then in passing from $+\infty$ to just beyond the first $h$ the sign of the indicatrix $\frac{\phi x}{fx}$ changes from $+$ to $-$; it changes again from $-$ to $+$ as it passes the first $\eta$, then again from $+$ to $-$ as it passes the second $h$, and so on; that is to say, there will be a change always in the same direction from $+$ to $-$ as $x$ passes from being just greater than to being just less than any $h$ appearing in the effective scale. Secondly, if the effective scale begin with $\eta$, the indicatrix will conversely be negative after passing the first and every subsequent $\eta$, and change from $-$ to $+$ in the act of passing through the first and every subsequent $h$. So that on either supposition the changes of sign for the effective scale always take place in the same direction, and the number of $h$'s in the effective scale will be measured by the number of such changes, and consequently will be measured by the difference between the number of times that the indicatrix $\frac{\phi x}{fx}$ changes its sign from $+$ to $-$ as $x$ passes through each in turn of the real roots of $fx$, and the number of times that in passing through any such root it changes its sign from $-$ to $+$; if the former number be greater than the latter, the effective scale of interpositions will begin with a root of $fx$; if it be less, the scale will begin with a root of $\phi x$. If instead of beginning with $+\infty$ and ending with $-\infty$ we begin and end with any two limits, $a$ and $b$ respectively (making abstraction of all roots of $fx$ or of $\phi x$ lying outside these limits, and forming the effective intercalation scale with the roots comprised within these limits exclusively), we shall obviously obtain a similar result, but with the condition that the changes from $+$ to $-$ will be \emph{in excess} if an even number of $h$'s and $\eta$'s combined be cut off by the superior limit, and the effective scale begin with an $h$, or if an odd number of $h$'s and $\eta$'s combined be so cut off and the scale begin with an $\eta$; and \emph{in defect} if an odd number of $h$'s and $\eta$'s combined be so cut off and the scale begin with an $h$, or an even number be so cut off and the scale begin with an $\eta$. If, now, supposing $fx$ to be of $n$, and $\phi x$ of not more than $n$, say $m$ dimensions, we form the \emph{signaletic} series $fx,\phi x,B_1,B_2\ldots B_m$ (where the $B_1,B_2\ldots B_m$ are the Bezoutian secondaries or simplified successive residues corresponding to $\frac{\phi x}{fx}$ expanded under the form of an improper continued fraction), it may be shown, in the same way as for Sturm's theorem, that whenever $\frac{\phi x}{fx}$ changes from $+$ to $-$ a change of sign will be gained in the series, and when from $-$ to $+$ a change will be lost; and that no change can be gained or lost except as $x$ passes through the successive real roots of $fx$. Hence the difference between the number of changes of sign in the above signaletic series when $x$ is taken $a$, and the number of the same when $x$ is taken $b$, will indicate the number of roots
\NFolio{S}{520}of $fx$ remaining in the effective scale of interpositions formed between such of the roots of $fx$ and of $\phi x$ as lie between $a$ and $b$; calling the one number $I(a)$ and the other $I(b)$, the sign of $I(b)-I(a)$ depends not on the relative magnitudes of $a$ and $b$, but upon the manner in which the effective scale commences; if $I(a)-I(b)$ is positive, the effective scale formed between the $a$ and $b$ will commence with a root of $fx$; if negative, it will commence with a root of $\phi x$.

Art.~49.\quad In forming the scale of effective interpositions, it is evidently not necessary to go on reducing the $h$ series and the $\eta$ series separately and alternately; the same result will be effected more expeditiously by eliding simultaneously any even number of $h$'s that come together without being separated by an $\eta$, and any even number of $\eta$'s that come together without being separated by an $h$, and, repeating this process of simultaneous elision, as often as may be required, until no two $h$'s or $\eta$'s come together. Thus, for instance, denoting the magnitudes of the series of real roots of $f$ and of $\phi$ by the distances of $h$ and $\eta$ points taken along a right line from a fixed point therein, and supposing such series of roots between the limits $a$ and $b$ to be
\[
hhh\eta\eta\eta h\eta\eta h\eta\eta\eta hh\eta h\eta hhhhh\eta\eta h,
\]
our first reduction brings this scale to the form
\[
h\eta hh\eta\eta h\eta hh;
\]
the next reduction brings it to the form
\[
h\eta\eta\eta h\eta;
\]
and a third and final reduction brings it to the form
\[
h\eta h\eta;
\]
and accordingly we shall find for such an arrangement of the $h$ and $\eta$ system
\[
I(b)-I(a)=\pm2.
\]

Art.~50.\quad If we suppose $\phi x=\frac{dfx}{dx}$, by a well-known theorem of algebra, any two consecutive roots of $fx$ will contain between them an odd number of roots of $\phi x$, and the number of real roots of $f'x$ greater than the greatest root of $fx$, and the number of real roots of $f'x$ less than the least root of $fx$ will each be even. Hence the effective intercalation scale between any two limits $a$ and $b$ will be formed by merely reducing the $\eta$ groups to single units, and the number of $h$'s in the scale so formed will be the total number of $h$'s between the limits $a$ and $b$. Moreover, since such scale commences always with a root of $fx$, or with an even number of roots of $f'x$ followed by
\NFolio{S}{521}a root of $fx$, if the number of $h$'s and $\eta$'s cut off be even, and with a root of $f'x$ or an even number of roots of $fx$ followed by a root of $fx$\Sic{170}, if the number so cut off be odd, it follows that for this case $I(a)-I(b)$, $a$ being the superior limit, will be always positive, and will measure the total number of real roots of $fx$ lying between $a$ and $b$; this, then, is Sturm's theorem, treated as a corollary to the Theory of Intercalations.

Art.~51.\quad If we write down the last syzygetic equation between $fx$ of $m$ and $\phi x$ of $n$ dimensions, namely
\[
\tau_{n-1}(x)fx-t_{m-1}(x)\phi x+\Syz_0=0,
\]
it has been shown that the succession of signs in the series formed with $fx,\phi x$ and their successive Bezoutian secondaries will contain the same number of continuations and variations as the series formed with $fx,t_{m-1}(x)$, and their successive Bezoutian secondaries. This indicates that the effective scale of interpositions for $fx$ and $\phi x$ will contain an equal number of roots of $fx$ with the effective scale for $fx$ and $t_{m-1}(x)$; the two scales however will not necessarily be identical, because the roots of $\phi x$ will not necessarily be in the same order relative to the $h$'s in the one scale as those of $t_{m-1}(x)$ relative to the $h$'s in the other scale. This equality is perfectly well explained \emph{à posteriori} by the form of $t_{m-1}(x)$, which by the formula in Section II. will be represented by
\[
\Sigma(x-h_{q_1})(x-h_{q_2})\ldots(x-h_{q_{m-1}})\frac{\phi h_{q_1}\phi h_{q_2}\ldots\phi h_{q_{m-1}}}{(h_{q_m}-h_{q_1})(h_{q_m}-h_{q_2})\ldots(h_{q_m}-h_{q_{m-1}})}.
\]
Now, whenever $x$ is indefinitely near to any one of the roots of $fx$, as $h_{q_m}$, this sum reduces to the simple expression
\[
\phi h_{q_1}\phi h_{q_2}\cdots\phi h_{q_{m-1}}
=\{\phi h_1\phi h_2\cdots\phi h_m\}\frac1{\phi h_{q_m}},
\]
and consequently in the immediate neighbourhood of every real root of $fx$, $\phi x$ and $t_{m-1}(x)$ will have always the same or always a contrary sign, according as $\phi h_{q_1}\phi h_{q_2}\cdots\phi h_{q_m}$ is positive or negative, which will depend upon the relative disposition of the real roots in $f$ and $\phi$; in either case the effective scale of interpositions for $fx$ with $\phi x$ and for $fx$ with $t_{m-1}x$ must contain the same number of $h$'s; but the difference will be, that if $\phi h_1\phi h_2\cdots\phi h_m$ is positive an $h$ will occupy the first place in each scale, or the second place in each scale; but if negative, then in one scale an $h$ will occupy the first place, and in the other scale the second place.

Art.~52.\quad The same process of common measure or residues which serves to furnish a rhizoristic series for $fx$ or a syrrhizoristic series for $fx$ and $\phi x$, will serve also to furnish superior and inferior limits to the real roots of any proposed equation. Thus suppose $fx$ to be any rational integral function of
\NFolio{S}{522}$x$ of the degree $n$ and $\phi x$ any other function of $x$, which I shall begin with supposing to be of the degree $(n-1)$, and let the successive quotients resulting from the process of finding the greatest common measure of $fx$, $\phi x$ continued until the last remainder is not a constant but zero, be supposed to be (as they may generally be taken, but subject to cases of exception, which will hereafter be alluded to) $n$ linear functions $q_1,q_2\ldots q_n$; then we shall have
\[
\frac{\phi x}{fx}=\cfrac1{q_1+\cfrac1{q_2+\cdots\cfrac1{q_{n-1}+\cfrac1{q_n}}}},
\]
and therefore
\[
\phi x=KN,
\qquad
fx=KD,
\]
where $N$ is the numerator and $D$ the denominator of the continued fraction and $K$ is a constant; the value of this constant is immaterial but is in fact
\[
\pm\frac{L_0}{L_1^2}\frac{L_2^2}{L_3^2}\frac{L_4^2}{L_5^2}\&c.,
\]
$L_0,L_1,L_2,L_3$, \&c. being the leading coefficients of the last, the last but one, the last but two, \&c. of the Bezoutian secondaries to $fx$ and $\phi x$. Accordingly,
\[
\begin{array}{ll}
\hbox{if }n=1,&\hbox{let }D=q_1=\mu_1;\\[9pt]
\hbox{if }n=2,&\hbox{let }D=q_2q_1+1=\mu_1\left\{q_2+\dfrac1{\mu_1}\right\}=\mu_1\mu_2;\\[9pt]
\hbox{if }n=3,&\hbox{let }D=q_3\{q_2q_1+1\}+q_1=\mu_1\mu_2\left\{q_3+\dfrac1{\mu_2}\right\}=\mu_1\mu_2\mu_3;
\end{array}
\]
\[
\cdots\cdots\cdots\cdots\cdots\cdots\cdots
\]
and in general let
\[
D=\mu_1\mu_2\mu_3\cdots\mu_n,
\]
where
\[
\mu_1=q_1,
\qquad
\mu_2=q_2+\frac1{\mu_1},
\qquad
\mu_3=q_3+\frac1{\mu_2},\ldots
\qquad
\mu_n=q_n+\frac1{\mu_{n-1}}.
\]
Now suppose $x$ to be so taken that
\[
\left.\begin{array}{rcl}
q_1&\hbox{does not lie between}&+1\hbox{ and }-1\\
q_2&\hbox{''}&+2\hbox{ and }-2\\
q_3&\hbox{''}&+2\hbox{ and }-2\\
q_4&\hbox{''}&+2\hbox{ and }-2\\
\cdots&\cdots&\cdots\\
q_{n-1}&\hbox{''}&2\hbox{ and }-2\\
q_n&\hbox{''}&1\hbox{ and }-1
\end{array}\right\}\Sic{171},\qquad(\omega)
\]
where it will be observed that the excluded region lies between $+2$ and $-2$ for all the intermediate quotients, but between only $+1$ and $-1$ for the first
\NFolio{S}{523}and last quotients. Then $\mu_1$ is positively or negatively greater than $1$, therefore $\frac1{\mu_1}$ is a positive or negative fraction; but $q_2$ is positively or negatively greater than $2$; therefore $\mu_2$ will be of the same sign as $q_2$, and also $\mu_2$ will be positively or negatively greater than $1$; therefore $\frac1{\mu_2}$ will be a positive or negative fraction; but $q_3$ is positively or negatively greater than $2$; therefore $\mu_3$ will be of the same sign as $q_3$, and also $\mu_3$ will be positively or negatively greater than $1$; and proceeding in this way, we find that all values of $\mu_i$, from $i=1$ to $i=n-1$, will be of the same sign as $q_i$, and positively or negatively greater than $1$. Finally, $\frac1{\mu_{n-1}}$ will be a fraction, and therefore, since $q_n$ is positively or negatively greater than $1$, $\mu_n=q_n+\frac1{\mu_{n-1}}$ will have the same sign as $q_n$ (but of course is not necessarily greater than 1, nor would that condition serve any purpose were it satisfied). We infer consequently, that when the conditions $(\omega)$ are satisfied, $\mu_1,\mu_2,\mu_3\ldots\mu_n$ will respectively have the same signs as $q_1,q_2\ldots q_n$; and therefore $D=\mu_1\mu_2\mu_3\cdots\mu_n$ has the same sign as $q_1q_2q_3\cdots q_n$. Now suppose
\[
q_1=a_1x+b_1,
\qquad
q_2=a_2x+b_2\ldots
 q_n=a_nx+b_n,
\]
and solve the $2n$ equations
\[
\begin{array}{lllll}
 a_1x+b_1=+c_1,&a_2x+b_2=+c_2&\ldots&a_{n-1}x+b_{n-1}=\phantom{-}c_{n-1},&a_nx+b_n=\phantom{-}c_n,\\
 a_1x+b_1=-c_1,&a_2x+b_2=-c_2&\ldots&a_{n-1}x+b_{n-1}=-c_{n-1},&a_nx+b_n=-c_n,
\end{array}
\]
where
\[
c_1=1,\qquad c_2=2,
\qquad c_3=2\ldots c_{n-1}=2,
\qquad c_n=1.
\]
Whenever in any one of the $n$ pairs of equations above written the coefficient of $x$ is positive, the upper equation of the pair will bring out the greater value of $x$; but when the coefficient is negative the lower equation will give the greater value. Take the pair
\[
a_ix+b_i=c_i,
\qquad
a_ix+b_i=-c_i.
\]
If $a_i$ is positive $a_ix+b_i$ will always be positive, and greater than $c_i$, between $x=\infty$ and $x=$ the greater of the two values of $x$; if $a_i$ is negative $a_ix+b_i$ will always be negative, and less (that is nearer to $-\infty$) than $-c_i$, for all values of $x$ between the same limits as before. So again it will be seen in like manner, that whether $a_i$ be positive or negative, between $x=-\infty$ and $x=$ the lesser of the two values of $x$ corresponding to the above pair of equations, $a_ix+b_i$ will always retain the same sign, and will be greater than $+c_i$, or less than $-c_i$, according as $a_i$ is negative or positive. If, then, we
\NFolio{S}{524}take the greatest of the \emph{greaters} of the $n$ pairs of values of $x$, that is the absolute greatest of the $2n$ values, and the least of the \emph{lessers}, that is the absolute least of the same, say $L$ and $\Lambda$, then between $L$ and $\Lambda$, $q_1,q_2\ldots q_n$ will each always retain an invariable sign, and will then fall without the limits $\pm c_1,\pm c_2,\ldots\pm c_{n-1},\pm c_n$, so that between $+\infty$ and $L$ and between $\Lambda$ and $-\infty$, $\mu_1\mu_2\ldots\mu_n$, that is a constant multiple of $f(x)$, will retain the same sign as $q_1q_2\cdots q_n$, that is will never change its sign from the beginning to the end of one interval, nor from the beginning to the end of the other; and consequently $L$ and $\Lambda$ will be a superior and inferior limit respectively to the real roots of $fx$. It will of course be observed that it is indifferent for the purposes of the foregoing theorem, whether $\frac{\phi x}{fx}$ be expanded under the form of a proper or an improper fraction, that is whether we employ the ordinary or the Sturmian process of successive division; for changing the signs of the residues will only have the effect of changing $q_i$ into $(\pm)q_i$, and the pair of equations $(\pm)q_i=\pm c_i$ remains the same whether the $+$ or the $-$ sign be prefixed to $q_i$. The result is, that if we form the $2n$ quantities
\[
\frac{\pm1-b_1}{a_1},\quad
\frac{\pm2-b_2}{a_2},\quad
\frac{\pm2-b_3}{a_3}\ldots
\frac{\pm2-b_{n-1}}{a_{n-1}},\quad
\frac{\pm1-b_n}{a_n},
\]
the greatest of them will be a superior, and the least of them an inferior limit to the roots of $fx$.\footnote{For a generalization and improved form of statement of this theorem see Supplement to the present Section.}

It may be remarked that if the successive dividends in the course of the process be multiplied respectively by $k_1,k_2\ldots k_n$, $\frac{\phi x}{fx}$ will take the form
\[
\frac{k_1}{q_1+}\frac{k_2}{q_2+}\frac{k_3}{q_3+}\cdots\frac{k_n}{q_n};
\]
and if we write
\[
a_1x+b_1=\pm c_1,
\qquad
a_2x+b_2=\pm c_2\ldots a_nx+b_n=\pm c_n
\]
and make
\[
c_1=1,
\qquad c_2=1+k_2,
\qquad c_3=1+k_3\ldots c_n=1+k_n,
\]
the same reasoning as above will show that the greatest and least of the $2n$ quantities
\[
\frac{\pm1-b_1}{a_1},\quad
\frac{\pm(1+k_2)-b_2}{a_2}\ldots
\frac{\pm(1+k_n)-b_{n-1}}{a_{n-1}}\Sic{172},\quad
\frac{\pm1-b_n}{a_n},
\]
will be a superior and inferior limit to the roots of $fx$.

For greater simplicity, again, consider $k_1,k_2\ldots k_n$ to be all equal to unity; we may make this addition to the theorem as above stated, namely calling
\NFolio{S}{525}$L_1,\Lambda_1;\ L_2,\Lambda_2\ldots L_n,\Lambda_n$ the greatest and least values of the terms contained respectively in the series marked below $1,2,3\ldots n$, namely---
\[
\begin{array}{cccccc}
\dfrac{\pm1-b_1}{a_1},&\dfrac{\pm2-b_2}{a_2},&\dfrac{\pm2-b_3}{a_3}&\cdots&\dfrac{\pm2-b_{n-1}}{a_{n-1}},&\dfrac{\pm1-b_n}{a_n},\quad(1)\\[0.8em]
&\dfrac{\pm1-b_2}{a_2},&\dfrac{\pm2-b_3}{a_3}&\cdots&\dfrac{\pm2-b_{n-1}}{a_{n-1}},&\dfrac{\pm1-b_n}{a_n},\quad(2)\\[0.8em]
&&\dfrac{\pm1-b_3}{a_3}&\cdots&\dfrac{\pm2-b_{n-1}}{a_{n-1}},&\dfrac{\pm1-b_n}{a_n},\quad(3)\\
\multicolumn{6}{c}{\dotfill}\\
\multicolumn{6}{c}{\dotfill}\\[9pt]
&&&&\dfrac{\pm1-b_{n-1}}{a_{n-1}},&\dfrac{\pm1-b_n}{a_n},\quad(n-1)\\[0.8em]
&&&&&\dfrac{\pm1-b_n}{a_n},\quad(n)
\end{array}
\]
$L_1,\Lambda_1;\ L_2,\Lambda_2\ldots L_n,\Lambda_n$ will be respectively superior and inferior limits to $fx$, $\phi x$ and their successive residues. As a corollary, we see, of course, that $L$ and $\Lambda$, the superior and inferior limits to the roots of the given function $fx$, must always lie between $+\infty$ and the greatest root, and between $-\infty$ and the least root, of the arbitrarily assumed function $\phi x$.

Art.~53.\quad Let us now assume somewhat more generally that $\phi x$ is any number of degrees $\theta_1$ in $x$ lower than $fx$, which will cause the first quotient $q_{\theta_1}$ to be of the degree $\theta_1$ in $x$; and let us further suppose that $\phi x$ stands in such a relation to $fx$ that the following quotients, $q_{\theta_2},q_{\theta_3}\ldots q_{\theta_\rho}$, are of the degrees $\theta_2,\theta_3\ldots\theta_\rho$ in $x$ ($\theta_2,\theta_3\ldots\theta_\rho$ being supposed not necessarily units, as they would generally be, but any positive integers whatever, as may happen in consequence of one or more of the leading coefficients in any residue vanishing); then
\[
\frac{\phi x}{fx}=\frac1{q_{\theta_1}+}\frac1{q_{\theta_2}+}\frac1{q_{\theta_3}+}\cdots+\frac1{q_{\theta_\rho}},
\]
where $\theta_1+\theta_2+\theta_3+\cdots+\theta_\rho=n$; and consequently $fx$ will be equal to the denominator of the last convergent above written, multiplied by a constant, so that we have now $cfx=m_1m_2\ldots m_\rho$, where
\[
m_1=q_{\theta_1},
\qquad
m_2=q_{\theta_2}+\frac1{m_1}\ldots
\ 
 m_\rho=q_{\theta_{\rho-1}}+\frac1{m_{\rho-1}}\Sic{173}.
\]
And as in the case previously considered, so long as
\[
q_{\theta_1}\left(\begin{array}{c}>1\\ \hbox{or}\\<-1\end{array}\right),\quad
q_{\theta_2}\left(\begin{array}{c}>2\\ \hbox{or}\\<-2\end{array}\right),\quad
q_{\theta_3}\left(\begin{array}{c}>2\\ \hbox{or}\\<-2\end{array}\right),\ldots
q_{\theta_\rho}\left(\begin{array}{c}>1\\ \hbox{or}\\<-1\end{array}\right),
\]
$fx$ will have the same sign as $q_{\theta_1}q_{\theta_2}\cdots q_{\theta_\rho}$.

\NFolio{S}{526}Let now
\[
q_{\theta_1}=\pm c_1,
\qquad
q_{\theta_2}=\pm c_2\ldots q_{\theta_\rho}=\pm c_\rho,
\]
where
\[
c_1=1,
\qquad c_2=2\ldots c_{\rho-1}=2,
\qquad c_\rho=1.
\]
Consider any pair of the above equations as $q_{\theta_i}^2-c_i^2=0$.

Firstly, suppose all the roots of this equation are impossible; $q_{\theta_i}^2-c_i^2$ must be positive for all values of $x$, and $q_{\theta_i}$ can never lie between $+c_i$ and $-c_i$; moreover, since upon the hypothesis made, $q_{\theta_i}+c_i$ and $q_{\theta_i}-c_i$ always retain the same sign, namely, that of the coefficient of the highest power of $q_{\theta_i}$, it follows that $q_{\theta_i}$ must also always retain the same sign; for if we construct the two curves $y=q_{\theta_i}+c_i$ and $y=q_{\theta_i}-c_i$, these will both lie on the same side of the axis of $x$, and never cut the axis, consequently the curve $y=q_{\theta_i}$, which lies between them, must also lie on the same side as either of them, and never cut the axis.

Hence, then, if the roots of the equation are all impossible, $q_{\theta_i}$ will always retain the same sign, and will never fall within the region bounded on two sides by $+c_i$ and $-c_i$.

Secondly, suppose the equation to have one or more possible roots, and $l_i$ to be the greatest, and $\lambda_i$ the least (which of course, if there is but one possible root, will be identical). If the leading coefficient of $q_{\theta_i}$ is positive, the greatest root $(l)$ of the equation $q_{\theta_i}-c_i=0$ will exceed the greatest root $(l')$ of the equation $q_{\theta_i}+c_i=0$; for between $x=\infty$ and $x=l'$, $q_{\theta_i}$ must go through all values intermediate between $\infty$ and $-c_i$; hence there must be a quality $l$ intermediate\Sic{174} between $l'$ and $+\infty$, which will make $q_{\theta_i}=c_i$. In like manner, if the leading coefficient of $q_{\theta_i}$ is negative, it will be seen that the greatest root of $q_{\theta_i}+c_i=0$ will exceed that of $q_{\theta_i}-c_i=0$. Moreover, in the one case $q_{\theta_i}$ will be always positive and greater than $c_i$, and in the other always negative and less than $c_i$\Sic{175}. In every case, therefore, between $+\infty$ and $l_i$, $q_{\theta_i}$ retains the same sign, and does not fall within the region bounded by $+c_i$ and $-c_i$; the same thing may be shown to be true for all values of $x$ between $-\infty$ and $\lambda_i$. Hence, then, by the same reasoning as that employed in the preceding article, we are enabled to affirm, that if we form the equation
\[
(q_{\theta_1}^2-1)(q_{\theta_2}^2-4)(q_{\theta_3}^2-4)\cdots(q_{\theta_{\rho-1}}^2-4)(q_{\theta_\rho}^2-1)=0,\qquad(\psi)
\]
its greatest root will be a superior limit, and its least root an inferior limit to the roots of the equation $fx=0$, whatever be the value of the assumed function $\phi x$; and if the above equation $(\psi)$ has no real root, all the roots of $fx$ will be imaginary.

Art.~54.\quad In the preceding two articles it has been supposed that all the quotients are taken integral functions of $x$; but the process of successive division may be so conducted as to give rise to quotients of the form
\[
ax^i+bx^{i-1}+\cdots+c+\frac{d}{x}+\cdots+\frac{l}{x^{i'}}.
\]
\NFolio{S}{527}Suppose then that we have in general
\[
\frac{\phi x}{fx}=\frac1{q_1+}\frac1{q_2+}\cdots+\frac1{q_\omega},
\]
where $q_1,q_2\ldots q_\omega$ are each of the general form above written (but of course $i$ and $i'$ being not necessarily the same for any two of the quotients), and suppose that the sum of the degrees in $x$ of $q_1,q_2\ldots q_\omega$ is $n+t$, where $t$ is essentially (as it must be) positive. Then we shall find, as in the last article, that $L$ and $\Lambda$ being called the greatest and least roots of
\[
(q_1^2-1)(q_2^2-4)\cdots(q_{\omega-1}^2-4)(q_\omega^2-1),
\]
$D$, the denominator of the last convergent to the continued fraction above written, will never change its sign between $+\infty$ and $L$, nor between $\Lambda$ and $-\infty$; but here we shall have
\[
fx=Kx^t\times D.
\]
Hence $x^tD$ will be invariable in sign within each of these two intervals.

Firstly, let $t$ be even; then $fx$ will be invariable in sign, whatever $L$ and $\Lambda$ may be for each such interval.

Secondly, let $t$ be odd; then if $L$ is $>0$ and $\Lambda<0$, $fx$ cannot change its sign in either interval; but if $L$ is $<0$ or $\Lambda>0$, $fx$ will change its sign as $x$ passes through zero, but will be invariable for each of the three regions contained between $+\infty$ and $L$, $L$ and $0$, or $0$ and $\Lambda$ (as the case may be), and $\Lambda$ and $-\infty$; so that universally $L$ and $\Lambda$ will be a superior and inferior limit to the roots of $fx$, making abstraction of the roots (if any such there be in $fx$) whose value is zero.

Art.~55.\quad I shall close this section with offering (for what it is worth) a bare suggestion as to the mode in which the theory of Intercalations may hereafter be found to admit of being extended from a system of two general functions of $x$, to a system of three general functions of $x,y$, four general functions of $x,y,z$, and in general to a system of $\epsilon$ general functions of $\epsilon-1$ variables, or which is the same thing, of $\epsilon$ homogeneous functions of $\epsilon$ variables. In the case of two functions of $x$, $fx$ and $\phi x$, $fx=0$ and $\phi x=0$ may be considered to represent two systems of points in a right line; and the theory relates in this case to the relative positions of these two ``Kenothemes'' or point systems; and of course using $x$ and $y$ to denote the distances of any point in a line from two fixed points therein respectively, instead of $fx$ and $\phi x$, we may employ two homogeneous functions of $x$ and $y$, as $f(x,y)$ and $\phi(x,y)$, to denote these two systems of points. So, similarly, if we have three functions of two variables, $f(x,y),g(x,y),h(x,y)$, which I shall suppose to be of the same degree, we may consider the mutual relations of the Monothemes, that is to say, the three plane curves, denoted
\NFolio{S}{528}by the equations $f(x,y)=0$, $g(x,y)=0$, $h(x,y)=0$. Now every two of these will intersect one another in a system of points, which we may call $(f,g)$ for the intersections of $f$ and $g$, $(g,h)$ for those of $g$ and $h$, and $(h,f)$ for those of $h$ and $f$. If we take any two of these systems of intersections, as $(f,g)$ and $(g,h)$, they will both lie upon one of the given curves $(g)$. And by reading off the two systems of points $(f,g)$ and $(g,h)$, arranged according to the order upon which they are disposed upon the curve $g$, we may, by following the course of such curve, form a scale of effective intercalations for these two systems, and in like manner for the two systems $(g,h)$ and $(h,f)$; $(h,f)$ and $(f,g)$. Now I believe that it will be found that when $f,g,h$ represent any algebraical curves consisting of a single continuous line, either extending to infinity in both directions, or returning to itself (and I have fully satisfied myself of the truth of this for the case of ellipses), each effective scale of intercalation will contain the same number of pairs of points; if, however, the curves consist of more than one branch, as if hyperbolae be considered, such is no longer necessarily the case; from these facts, conjoined with the light thrown upon the subject by its relation to the theory of combinants explained in the succeeding section, I am induced to infer the probability of the truth of the following law (which, for avoidance of further uncertainty, I confine to the case of functions of the same degree), namely, that if $f,g,h$ be three homogeneous functions of $x,y$, and $z$ of the same degree, and if $U,V,W$ be any three linear functions of $f,g,h$, and if $U=0,V=0,W=0$ be treated as the equations to three cones, and if we form an effective scale of the intercalations of the lines of intersection of $U$ and $W$, and $V$ and $W$, according to the order in which they are disposed upon $W$ (which seems to require that the lines shall be continuous, in order to admit of a fixed order of reading off the intersections of any two of them upon the third); then, whatever value may have been given to the coefficients in the linear functions, the number of elements remaining in any such scale will (as I conjecture) be constant, and some theory (to be discovered) for three functions, analogous to that of Bezoutian residues for two functions, will serve to determine the number of the elements so remaining. And so, in like manner, but with a difficulty increasing at each step (as at the next step we should have to pass into \emph{quasi-space} of four dimensions), a theory of intercalations may be conjectured to exist for any $n$ general functions of any $(n-1)$ variables.

\Cen{\itshape Development of the method of assigning a superior and inferior limit to the roots of any algebraical equation.}

\Art{$\alpha$}{}Since the articles in the preceding part of this section on the method of discovering limits to the roots of an algebraical equation were written, the method of which the germ is therein contained has presented
\NFolio{S}{529}itself in a much more fully developed form, which I proceed to exhibit: for greater simplicity I shall suppose $\phi x$ to be of $n-1$, and $fx$ to be of $n$ dimensions in $x$, and that by means of the ordinary process for common measure (except that as in Sturm's theorem the signs of all the remainders are changed) $\frac{\phi x}{fx}$ has been thrown under the form of the improper continued fraction
\[
\frac1{q_1-}\frac1{q_2-}\frac1{q_3-}\cdots\frac1{q_n},
\]
where $q_1,q_2\ldots q_n$ are all restricted to signify simple linear functions of $x$.

Suppose the series $q_1,q_2,q_3\ldots q_n$ to be resolved into the distinct sequences
\[
q_1q_2\cdots q_i,
\quad q_{i+1}q_{i+2}\cdots q_{i'},
\quad q_{i'+1}\cdots q_{i''},\ldots,
\quad q_{(i)+1}\cdots q_n,
\]
in such a manner that in each sequence, as $q_{i+1},q_{i+2}\ldots q_{i'}$, the coefficients of $x$ have all the same sign, but that in any two adjoining sequences the coefficients of $x$ have opposite signs, so that for instance in $q_i$ and $q_{i+1}$ the coefficients of $x$ are unlike, as also in $q_{i'}$ and $q_{i'+1}$; there will of course be nothing to preclude any of these sequences becoming reduced to a single term.

The first theorem is, that the greatest and least roots of the product of the cumulants
\[
[q_1q_2\cdots q_i]\times[q_{i+1}q_{i+2}\cdots q_{i'}]\cdots\times[q_{(i)+1}q_{(i)+2}\cdots q_n]
\]
are superior and inferior limits to the roots of $fx$. To prove this theorem I begin with premising the two following lemmas, one virtually and the other expressly contained in the \emph{Philosophical Magazine} for the months of September and October of the present year\footnote{Each of these two lemmata flows readily from the faculty previously adverted to engaged by every cumulant\Sic{176} of being representable under the form of a determinant. As to the second lemma, it becomes apparent immediately when the cumulant is so represented, by separating the matrix into two rectangles and expressing the entire determinant according to a well-known rule for the decomposition of determinants as a function of the determinants belonging to these two rectangles taken separately. As to the first lemma, by reason of the cumulant $[\omega_1\omega_2\ldots\omega_{i-1}\omega_i\omega_{i+1}]$ being so representable, we know that when $[\omega_1\omega_2\ldots\omega_{i-1}\omega_i]=0$, $[\omega_1\omega_2\ldots\omega_{i-1}]$ and $[\omega_1\omega_2\ldots\omega_{i+1}]$ must have opposite signs. Suppose, now, that the theorem is true when the number of elements in the type does not exceed $i$; then the roots of $[\omega_1\omega_2\ldots\omega_{i-1}]$, say of $\psi_{i-1}$, being called $h_1,h_2\ldots h_{i-1}$, and of $[\omega_1\omega_2\ldots\omega_{i-1}\omega_i]$, say of $\psi_i$, being called $k_1,k_2\ldots k_i$, these may be arranged in the following order of magnitude $k_1,h_1,k_2,h_2,k_3\ldots k_{i-1},h_{i-1},k_i$; and if the roots of $[\omega_1\omega_2\ldots\omega_{i-1}\omega_i\omega_{i+1}]$, say of $\psi_{i+1}$, be called $l_1,l_2\ldots l_{i+1}$, from the fact of the leading coefficients in $\psi_{i-1}$ and $\psi_{i+1}$ expanded according to the powers of $x$ having the same sign, it follows that when $x=\infty$, $\psi_{i-1}$ and $\psi_{i+1}$ have the same sign, but they have contrary signs when $x=k_1$; but $\psi_{i-1}$ does not change its sign between $x=\infty$ and $x=k_1$, hence $\psi_{i+1}$ does change its sign between $x=\infty$ and $x=k_1$, and therefore a root of $\psi_{i+1}$ lies between $\infty$ and $k_1$; in like manner precisely it may be shown that a root of $\psi_{i+1}$ lies between $-\infty$ and $k_i$; and since $\psi_{i-1}$ changes its sign between $k_1$ and $k_2$, between $k_2$ and $k_3\ldots$ and between $k_{i-1}$ and $k_i$, $\psi_{i+1}$ must likewise change its sign between one and the other extremity of each of these intervals, and hence the roots $l_1,l_2\ldots l_{i+1}$ are intercalated between $\infty,k_1,k_2\ldots k_i,-\infty$, or which is the same thing, $k_1,k_2\ldots k_i$ are respectively intercalated between $l_1,l_2\ldots l_{i+1}$; consequently, if the theorem is true up to $i$, it is true for $i+1$, and therefore true universally; but is manifestly true when $i=2$, for then $x=\pm\infty$ makes $[\omega_1\omega_2]$, that is, $\omega_1\omega_2-1$ positive; but $\omega_1=0$ makes it negative, which proves the theorem contained in Lemma A.}.

\NFolio{S}{530}\textsc{Lemma A.} The roots of the cumulant $[q_1q_2\cdots q_i]$, in which each element is a linear function of $x$, and wherein the coefficient of $x$ for each element has the like sign, are all real, and between every two of such roots is contained a root of the cumulant $[q_1q_2\cdots q_{i-1}]$, and \emph{ex converso} a root of the cumulant $[q_2q_3\cdots q_i]$; and (as an evident corollary) for all values of $\rho$ and $\rho'$ intermediate between $1$ and $i$ the greatest root of $[q_1q_2\cdots q_{i-1}q_i]$ will be greater, and the least root of the same will be less, than the greatest and least roots respectively of $[q_\rho q_{\rho+1}\cdots q_{\rho'-1}q_{\rho'}]$.

\textsc{Lemma B.} For all values of the elements $q_1q_2\cdots q_n$, the cumulant
\[
\begin{aligned}
&[q_1q_2\cdots q_{\omega-1}q_\omega q_{\omega+1}q_{\omega+2}\cdots q_n] \\
&\qquad = [q_1q_2\cdots q_{\omega-1}q_\omega]\times[q_{\omega+1}q_{\omega+2}\cdots q_n]
      -[q_1q_2\cdots q_{\omega-1}]\times[q_{\omega+2}\cdots q_n].
\end{aligned}
\]

Thus for example the cumulant $[abcd]$, that is
\[
abcd-ab-cd-ad+1=[ab]\times[cd]-[a]\times[d]=(ab-1)(cd-1)-ad,
\]
and $[abcde]$, that is
\[
abcde-abc-abe-ade-cde+a+c+e=[abc][de]-[ab][e],
\]
that is
\[
=(abc-a-c)(de-1)-(ab-1)e.
\]

\Art{$\beta$}{}Also suppose that $q_1q_2\cdots q_\omega q_{\omega+1}\cdots q_n$ are all linear functions of $x$, and that the coefficients of $x$ have all one (say the positive) sign in $q_1,q_2\cdots q_\omega$, and all the contrary signs in $q_{\omega+1}\cdots q_n$, and let $L$ be not less than the greatest root of $[q_1q_2\cdots q_\omega]$ or of $[q_{\omega+1}\cdots q_n]$, and also let $\Lambda$ be not greater that the least root\Sic{177} of each of these same two cumulants; then by Lemma A, $L$ and $\Lambda$ will also be respectively greater than the greatest, and less than the least roots of $[q_1q_2\cdots q_{\omega-1}]$ and of $[q_{\omega+2}\cdots q_n]$. Now the coefficient of the highest power of $x$ in both $[q_1q_2\cdots q_\omega]$ and in $[q_1q_2\cdots q_{\omega-1}]$ is positive, but as to $[q_{\omega+1}\cdots q_n]$ and $[q_{\omega+2}\cdots q_n]$ is of contrary signs in the two, namely, negative in that one of those cumulants which contains an odd, and positive in that one of the two which contains an even number of elements. Hence by virtue of Lemma B, $L$ and any quantity greater than $L$ substituted for $x$ will make $[q_1q_2\cdots q_n]$ to have always the same sign, and in like manner it may be shown that $\Lambda$ and any quantity less than $\Lambda$ substituted for $x$ will also cause $[q_1q_2\cdots q_n]$ to retain always the same sign. Hence $L$ and $\Lambda$ are superior and inferior limits to $[q_1q_2\cdots q_n]$; and the same reasoning would evidently apply if we had supposed the signs of the coefficients of $x$ in the first partial series of elements to have been negative, and in the other series of elements to have been positive.

The greatest and least roots of
\[
[q_1q_2\cdots q_\omega]\times[q_{\omega+1}\cdots q_n]
\]
evidently satisfy the condition to which $L$ and $\Lambda$ are subject, and may be taken in place of $L$ and $\Lambda$ respectively. They will accordingly be superior and inferior limits to the cumulant
\[
[q_1q_2\cdots q_\omega q_{\omega+1}\cdots q_n].
\]
\NFolio{S}{531}Again, by virtue of Lemma B it may readily be shown that
\[
\begin{aligned}
&[q_1q_2\cdots q_{\omega_1},\ q_{\omega_1+1}q_{\omega_2+2}\Sic{178}\cdots q_{\omega_2},\ q_{\omega_2+1}\cdots q_n] \\
&\quad= [q_1q_2\cdots q_{\omega_1}]\times[q_{\omega_1+1}q_{\omega_1+2}\cdots q_{\omega_2}]\times[q_{\omega_2+1}\cdots q_n]\\
&\qquad -[q_1q_2\cdots q_{\omega_1-1}]\times[q_{\omega_1+2}\cdots q_{\omega_2}]\times[q_{\omega_2+1}\cdots q_n]\\
&\qquad -[q_1q_2\cdots q_{\omega_1}]\times[q_{\omega_1+1}\cdots q_{\omega_2-1}]\times[q_{\omega_2+2}\cdots q_n]\\
&\qquad +[q_1q_2\cdots q_{\omega_1-1}]\times[q_{\omega_1+2}\cdots q_{\omega_2-1}]\times[q_{\omega_2+2}\cdots q_n];
\end{aligned}
\]
and hence if $q_1,q_2\cdots q_n$ are all linear functions of $x$ in which the coefficients of $x$ have all the same algebraical sign in any one (taken \emph{per se}) of the three series
\[
q_1q_2\cdots q_{\omega_1},\quad q_{\omega_1+1}\cdots q_{\omega_2},\quad q_{\omega_2+1}\cdots q_n,
\]
but so that this sign changes in passing from one series to another, it is easily seen, by the same reasoning as in the preceding case, that the two positive and two negative products on the right-hand side of the equation all give the same sign to the coefficient of the highest power of $x$, and consequently that if $L$ and $\Lambda$ be superior and inferior limits to
\[
[q_1\cdots q_{\omega_1}],\quad [q_{\omega_1+1}\cdots q_{\omega_2}],\quad [q_{\omega_2+1}\cdots q_n],
\]
and consequently by Lemma A, to
\[
[q_1q_2\cdots q_{\omega_1-1}],\quad [q_{\omega_1+2}\cdots q_{\omega_2}],\quad [q_{\omega_1+1}\cdots q_{\omega_2-1}],\quad [q_{\omega_1+2}\cdots q_{\omega_2-1}],
\]
 and to $[q_{\omega_2+2}\cdots q_n]$, $L$ or $\Lambda$ substituted for $x$ will cause $[q_1q_2\cdots q_n]$ to retain always the same sign, and will consequently be superior and inferior limits thereto; and so in general; whence it follows, returning to the theorem to be demonstrated, that the greatest and least roots of
\[
[q_1q_2\cdots q_i]\times[q_{i+1}q_{i+2}\cdots q_{i'}]\times\cdots\times[q_{(i)+1}\cdots q_n],
\]
will be superior and inferior limits to the cumulant $[q_1q_2\cdots q_n]$, that is to $Cfx$\footnote{If $\frac{\phi x}{fx}$ expanded as a continued fraction by means of the common measure process gives rise to the quotients $q_1,q_2\ldots q_n$, and if $L_1,L_2\ldots L_{n-1},L_n$ be the leading coefficients of the successive simplified residues, ($L_n$ being, in fact, the final simplified residue, that is, the resultant to $\phi x,fx$), we must have $\phi x=C[q_2,q_3\ldots q_n]$, $fx=C[q_1,q_2\ldots q_n]$, where (supposing $\phi x$ to be of $n-1$, and $fx$ of $n$ dimensions in $x$),
\[
 C=\frac1{L_n}\left\{\frac{L_n^2L_{n-2}^2L_{n-4}^2\,\&c.}{L_{n-1}^2L_{n-3}^2L_{n-5}^2\,\&c.}\right\}.
\]}, and therefore to $fx$, as was to be proved.

\Art{$\gamma$}{}The second theorem is the following: if $q_1,q_2\cdots q_n$ be linear functions of $x$, say $a_1x+b_1,a_2x+b_2\cdots a_nx+b_n$, in which the coefficients of $x$
\NFolio{S}{532}have all the same sign, and if we take the quantities $\mu_1,\mu_2\cdots\mu_{n-1}$, all having the same sign as $a_1,a_2\cdots a_n$, but otherwise arbitrary, and make
\[
k_1=\mu_1,\quad
k_2=\mu_2+\frac1{\mu_1},\quad
k_3=\mu_3+\frac1{\mu_2}\cdots
k_{n-1}=\mu_{n-1}+\frac1{\mu_{n-2}},\quad
k_n=\frac1{\mu_{n-1}},
\]
then the greatest of the quantities
\[
\frac{k_1-b_1}{a_1},\quad \frac{k_2-b_2}{a_2}\cdots \frac{k_n-b_n}{a_n},
\]
say $L$, is a superior limit, and the least of the quantities
\[
\frac{-k_1-b_1}{a_1},\quad \frac{-k_2-b_2}{a_2}\cdots \frac{-k_n-b_n}{a_n},
\]
say $\Lambda$, is an inferior limit to the roots of $fx$.

$L$ and any value greater than $L$ substituted for $x$ will evidently make
\[
q_1-k_1,\quad q_2-k_2\cdots q_n-k_n,
\]
all of them positive.

 Hence, when $x=$ or $>L$, $q_1$ is positive and $>\mu_1$, and
\[
q_2-\frac1{q_1}>k_2-\frac1{\mu_1}>\mu_2+\frac1{\mu_1}-\frac1{\mu_1},
\]
that is, is positive, and $>\mu_2$,
\[
q_3-\frac1{q_2-\frac1{q_1}}>k_3-\frac1{\mu_2}>\mu_3+\frac1{\mu_2}-\frac1{\mu_2},
\]
that is, is positive, and $>\mu_3$,
\[
\begin{array}{c}\makebox[20em]{\dotfill}\\\makebox[20em]{\dotfill}\end{array}
\]
and
\[
q_n-\cfrac1{q_{n-1}-\cfrac1{q_{n-2}\cdots\cfrac1{q_1}}}
>\frac1{\mu_{n-1}}-\frac1{\mu_{n-1}},
\]
that is, is positive, and consequently the cumulant $[q_1q_2q_3\cdots q_n]$, which
\[
= q_1\times\left(q_2-\frac1{q_1}\right)\times\left(q_3-\frac1{q_2-\frac1{q_1}}\right)\times \&c.,
\]
remains of a constant sign when $L$ and any quantity greater than $L$ is substituted for $x$. Hence $L$ is a superior limit. In like manner $\Lambda$ and any quantity less than $\Lambda$ will evidently make $q_1+k_1,q_2+k_2\cdots q_n+k_n$ all of them negative, so that, when $x=$ or $<\Lambda$, $q_1$ is negative, and $<-\mu_1$,
\[
q_2-\frac1{q_1}<k_2-\frac1{\mu_1}\Sic{179}\quad\hbox{is negative, and }< -\mu_2,
\]
\[
q_3-\frac1{q_2}<k_3-\frac1{\mu_2}\quad\hbox{is negative, and }< -\mu_3,
\]
\[
\begin{array}{c}\makebox[20em]{\dotfill}\\\makebox[20em]{\dotfill}\end{array}
\]
and
\[
q_n-\cfrac1{q_{n-1}-\cfrac1{q_{n-2}\cdots\cfrac1{q_1}}}<\frac1{\mu_{n-1}}-\frac1{\mu_{n-1}}
\]
is negative.
\NFolio{S}{533}So that $[q_1,q_2\cdots q_n]$ for all values of $x$ less than $\Lambda$ will preserve an invariable sign, and consequently $\Lambda$ is an inferior limit to $fx$.

\Art{$\delta$}{}It may be remarked that the quantities
\[
\mu_1,
\quad \mu_2+\frac1{\mu_1},
\quad \mu_3+\frac1{\mu_2},
\quad\cdots
\quad \mu_{n-2}+\frac1{\mu_{n-3}},
\quad \mu_{n-1}+\frac1{\mu_{n-2}},
\quad \frac1{\mu_{n-1}}
\]
may be derived successively from one another, according to the same law, from whichever end of the series we begin.

If we take any two consecutive terms as
\[
\mu_i+\frac1{\mu_{i-1}},\quad \mu_{i+1}+\frac1{\mu_i},
\]
the effect of diminishing $\mu_i$ is to decrease the first of these two terms, and \emph{pro tanto}, to tend to reduce the limit; but on the other hand, $\frac1{\mu_i}$ being increased, there is brought into play an opposite tendency, which operates \emph{pro tanto} to increase the value of the limit.

\Art{$\epsilon$}{}It is of importance to remark, that by a right selection of the system of quantities $\mu_1,\mu_2\cdots\mu_{n-1}$, which enter into the composition of $k_1,k_2\cdots k_n$, $L$ may be made to coincide with the greatest root of $[q_1,q_2\cdots q_n]$; and so in like manner by a right selection of another system of these quantities, whereby to form $k_1,k_2\cdots k_n$, $\Lambda$ may be made to coincide with the least root of the same. Thus let $\mu_1,\mu_2\cdots\mu_{n-1}$ be so chosen, that
\[
q_1-k_1=0,
\quad q_2-k_2=0\cdots q_n-k_n=0,
\]
are all satisfied by the same value of $x$.

 Then
\[
q_1=\mu_1,
\quad q_2=\mu_2+\frac1{\mu_1},
\quad q_3=\mu_3+\frac1{\mu_2}\cdots q_n=\frac1{\mu_{n-1}},
\]
exist simultaneously.

 Hence
\[
\mu_2=q_2-\frac1{q_1},
\quad
\mu_3=q_3-\frac1{\mu_2}=q_3-\frac1{q_2-\frac1{q_1}},
\]
\[
\mu_{n-1}=q_{n-1}-\cfrac1{q_{n-2}-\cfrac1{q_{n-3}-\cdots\cfrac1{q_1}}},
\]
\[
\mu_n=\cfrac1{q_{n-1}-\cfrac1{q_{n-2}-\cdots\cfrac1{q_1}}},
\]
which is satisfied by making
\[
[q_n,q_{n-1},q_{n-2}\cdots q_1]=0.
\]

It remains then only to show that the greatest root of $x$ in this equation substituted for $x$ in $q_1,q_2\cdots q_n$ will make $\mu_1,\mu_2\cdots\mu_{n-1}$ all of one sign, and that the least root of $x$ similarly substituted, will also make them all of one, but a contrary sign, which may be proved as follows.

\NFolio{S}{534}We have
\[
\begin{gathered}
\mu_1=q_1,
\quad \mu_2=[q_1,q_2]\div q_1,
\quad \mu_3=[q_1q_2q_3]\div[q_1,q_2]\ \&c.\\
\mu_{n-1}=[q_1q_2\cdots q_{n-1}]\div [q_1q_2\cdots q_{n-2}];
\end{gathered}
\]
and by Lemma B the superior limit to $[q_1q_2\cdots q_n]$ will be a superior limit also to $[q_1q_2\cdots q_{n-2}]$, and to
\[
[q_1q_2],\quad [q_1q_2q_3]\ldots,
\quad [q_1q_2\cdots q_{n-1}].
\]
Consequently this superior limit will make $\mu_1,\mu_2\cdots\mu_{n-1}$ have all the same sign as that of the coefficients of $x$ in $q_1,q_2\cdots q_n$. And in like manner, the inferior limit to $[q_1q_2\cdots q_n]$ will cause $\mu_1,\mu_2\cdots\mu_{n-1}$ to have all the contrary sign to that of these coefficients.

Thus then we see that when the coefficients of $x$ in the partial quotients to $\frac{\phi x}{fx}$ expressed as an improper continued fraction form a single series of continuations of signs, by a right choice of the arbitrary constants $\mu_1,\mu_2\cdots\mu_{n-1}$ the superior or inferior limit given by this new method may severally and separately be made to coincide with the greatest and least real root, or each in turn with the sole real root of $fx$, if there be but one.

\Art{$\zeta$}{}The general method of enclosing the roots of $fx$ within limits is founded upon the combination of the two theorems above demonstrated. An arbitrary function $\phi x$, one degree in $x$ below $fx$, being assumed, and by aid of the auxiliary function $\phi x$, $fx$ being thrown under the form
\[
C[q_1q_2\cdots q_i,
q'_1q'_2\cdots q'_{i'},
q''_1\cdots(q)_1(q)_2\cdots,(q)_{(i)}],
\]
 in which the coefficient of $x$ is supposed to change sign in the passage from $q_i$ to $q'_1$, from $q'_{i'}$, to $q''_1$, \&c., a superior limit is found to each of the cumulants
\[
[q_1q_2\cdots q_i],
\quad [q'_1q'_2\cdots q'_{i'}]\cdots[(q)_1(q)_2\cdots(q)_{(i)}],
\]
taken separately, by means of the second theorem, and then by virtue of the first theorem the greatest of these superior limits is a superior limit to the cumulant
\[
[q_1q_2\cdots q_i\cdots(q)_1\cdots(q)_{(i)}],
\]
and consequently to $fx$, and so \emph{mutatis mutandis} the least of the inferior limits of the same partial cumulants is an inferior limit to the total cumulant
\[
[q_1q_2\cdots q_i\cdots(q)_1(q)_2\cdots(q)_{(i)}].
\]

\Art{$\eta$}{}When all the roots of $fx$ are real, if $\phi x$ be so assumed that all its roots are intercalated between those of $fx$, the partial quotients to $\frac{\phi x}{fx}$ will form but one single series. In order that $\phi x$ may fulfil this condition, it is necessary that the coefficients of $\phi x$ shall be subject to certain conditions
\NFolio{S}{535}of inequality, not necessary to be investigated here; but no conditions of equality, that is, no equations between the coefficients of $\phi x$, are introduced by this condition; or in other words, the coefficients\footnote{It need scarcely be stated that $f'x$ is the simplest form of $\phi x$, which satisfies the condition in question.} of $\phi x$, the auxiliary function, are independent and arbitrary within limits; and we have shown that in this case the auxiliary constants $\mu_1,\mu_2\cdots\mu_{n-1}$ may be so determined that the limits may be made to come separately and respectively into contact with the two extreme roots. When all the roots of $fx$ are not real, the quotients (however $\phi x$ is chosen) can no longer be made to form a single series. It still however remains true, that, by a due choice of the auxiliary function followed by a due choice of the auxiliary constants, this coincidence may be brought about, so long as there is a single real root in $fx$.

It is rather important to demonstrate this universal possibility of effecting a coincidence of the limits to the roots with the extreme roots themselves, because it is the most striking feature which distinguishes the method of limitation here developed from all others previously brought to light.

\Art{$\theta$}{}Before entering upon this demonstration I may make the passing remark, that every method of root-limitation is implicitly a method of root-approximation.

For instance, let $e$ be any given quantity between which and $+\infty$ it is known that a root of $fx$ lies. Then if we write $x=e+\frac1y$, and form the equation $y^n f(e+\frac1y)=0$, and find $L$ a superior limit to $y$, it is clear that $e+\frac1L$ will lie between $e$ and the root of $fx$ say $E$, next superior to $e$. Again, making $x=e+\frac1L+\frac1{y'}$, and finding a superior limit $L'$ to $y'$, we shall have $e+\frac1L+\frac1{L'}$ still nearer to $E$ than $e+\frac1L$ was; and so we may proceed advancing nearer and nearer, and always from the same side towards $E$ at each step, and finally obtain $E$ under the form
\[
e+\frac1L+\frac1{L'}+\frac1{L''}+\&c.
\]
And in like manner calling $E_{\prime}$ the root next below $e$, we may find
\[
E_{\prime}=e-\frac1{\Lambda}-\frac1{\Lambda'}-\frac1{\Lambda''},\ \&c.
\]

\Art{$\iota$}{}In establishing the theorem of coincidence above adverted to, the following notation will be found very advantageous. Let $\Omega$ denote a Type of any number of Elements, as $q_1,q_2\cdots q_{i-1},q_i$, and let $\Omega'$ denote this
\NFolio{S}{536}same type when the last element, and ${}'\Omega$ the same type when the first element is cut off, and ${}'\Omega'$ the same type when both extremes are cut off, so that the apocopated type $\Omega'$ will mean $q_1,q_2\cdots q_{i-1}$; the apocopated type ${}'\Omega$ will mean $q_2q_3\cdots q_i$, and the doubly apocopated type ${}'\Omega'$ will mean $q_2,q_3\cdots q_{i-1}$.

If now a type $\Omega$ be made up of the types $\Omega_1,\Omega_2\cdots\Omega_i$ put in apposition, and if we use in general $[\Omega]$ to denote the cumulant corresponding to the type $\Omega$, there will be a very simple law\footnote{The cumulant corresponding to any portion or fragment of a type may be said to be a partial cumulant to the entire type, and a type whose elements are constituted out of the elements of two or more types placed in juxtaposition may be said to be the aggregate of these types; the law given in the text above may then be said to have for its object the expansion of the complete cumulant to any type in terms of complete and partial cumulants to the types of which the given type is the aggregate.} connecting $[\Omega]$ with
\[
\begin{gathered}
\relax[\Omega_1],[\Omega_2],[\Omega_3]\cdots[\Omega_{i-2}],[\Omega_{i-1}],[\Omega_i],\\
{}[\Omega'_1],[\Omega'_2],[\Omega'_3]\cdots[\Omega'_{i-2}],[\Omega'_{i-1}],\\
{}[{}'\Omega_2],[{}'\Omega_3]\cdots[{}'\Omega_{i-2}],[{}'\Omega_{i-1}],[{}'\Omega_i],\\
{}[{}'\Omega'_2],[{}'\Omega'_3]\cdots[{}'\Omega'_{i-2}],[{}'\Omega'_{i-1}].
\end{gathered}
\]

This law will be seen to be obviously deducible by successive steps of expansion from the fundamental theorem given in Lemma B, Art.~($\alpha$), for the case of $\Omega=\Omega_1\Omega_2$, and will be best understood by showing its operation in a few simple cases.

Thus let $\Omega=\Omega_1\Omega_2$.\footnote{The sign of equality is employed here to denote the relation between a concrete whole and the aggregate of its parts.} Then
\[
\relax[\Omega]=[\Omega_1]\times[\Omega_2]-[\Omega'_1]\times[{}'\Omega_2].
\]

Let $\Omega=\Omega_1\Omega_2\Omega_3$. Then
\[
\begin{aligned}
\relax[\Omega]&=[\Omega_1]\times[\Omega_2]\times[\Omega_3]-[\Omega'_1]\times[{}'\Omega_2]\times[\Omega_3]
-[\Omega_1]\times[\Omega'_2]\times[{}'\Omega_3]\\
&\quad +[\Omega'_1]\times[{}'\Omega'_2]\times[{}'\Omega_3].
\end{aligned}
\]

Let $\Omega=\Omega_1\Omega_2\Omega_3\Omega_4$. Then
\[
\begin{aligned}
\relax[\Omega]&=[\Omega_1]\times[\Omega_2]\times[\Omega_3]\times[\Omega_4]\\
&\quad -[\Omega'_1]\times[{}'\Omega_2]\times[\Omega_3]\times[\Omega_4]
-[\Omega_1]\times[\Omega'_2]\times[{}'\Omega_3]\times[\Omega_4]\\
&\quad -[\Omega_1]\times[\Omega_2]\times[\Omega'_3]\times[{}'\Omega_4]\footnotemark
+[\Omega'_1]\times[{}'\Omega'_2]\times[{}'\Omega_3]\times[\Omega_4]\\
&\quad +[\Omega'_1]\times[{}'\Omega_2]\times[\Omega'_3]\times[{}'\Omega_4]
+[\Omega_1]\times[\Omega'_2]\times[{}'\Omega'_3]\times[{}'\Omega_4]\\
&\quad -[\Omega'_1]\times[{}'\Omega'_2]\times[{}'\Omega'_3]\times[{}'\Omega_4],
\end{aligned}
\]\footnotetext{The number of distinct factors entering into these products, taken collectively, is evidently $i+2(i-1)+(i-2)$, that is $4(i-1)$.}%
\NFolio{S}{537}and so in general if $\Omega=\Omega_1\Omega_2\cdots\Omega_i$, $[\Omega]$ may be expanded under the form of the sum of $2^{i-1}$ products separable into $i$ alternately positive and negative groups containing respectively
\[
1,\quad (i-1),\quad \frac12(i-1)(i-2),\quad\ldots\quad(i-1),\quad 1
\]
products.

\Art{$\kappa$}{}In every one of the above groups forming a product the accents enter in pairs and between contiguous factors, it being a condition that if any $\Omega$ have an accent on the right the next $\Omega$ must have one on the left, and if it have one on the left the preceding $\Omega$ must have an accent on the right, and the number of pairs of accents goes on increasing in each group from 0 to $i-1$. This rule serves completely to define the development in question.\footnote{When each partial type $\Omega$ consists of a single element, every doubly accented $\Omega$ will vanish, and every singly accented $\Omega$ will become unity; hence we may derive the rule for the expansion of the cumulant $[a_1a_2a_3\cdots a_i]$ in terms of $a_1,a_2\ldots a_i$, which will accordingly consist of
\[
a_1a_2a_3\cdots a_i-\Sigma\frac1{a_ea_{e+1}}(a_1a_2\cdots a_i)
+\Sigma\frac1{a_ea_{e+1}\times a_fa_{f+1}}(a_1a_2\cdots a_i)\mp\&c.,
\]
the indices $e$ and $f,e+1$ and $f$, \&c. being understood to be all distinct integers (which agrees with the known rule for the expression of the denominator of a continued fraction in terms of the quotients). The number of terms in this expansion, in consequence of the vanishing of the quantities affected with a double accent, reduces from $2^{i-1}$ down to the $i$th term in the series commencing with $1,2,3$, \&c. defined by the equation $u_{i+1}=u_i+u_{i-1}$, that is
\[
\frac1{\sqrt5}\left(\frac{1+\sqrt5}{2}\right)^{i+1}
-\frac1{\sqrt5}\left(\frac{1-\sqrt5}{2}\right)^{i+1};
\]
the number, therefore, of products in which double accents occur in the general expansion of $[\omega_1\omega_2\cdots\omega_i]$ is
\[
2^{i-1}-\frac1{\sqrt5}\left(\frac{1+\sqrt5}{2}\right)^{i+1}
+\frac1{\sqrt5}\left(\frac{1-\sqrt5}{2}\right)^{i+1}.
\]}

For greater brevity let $[\Omega_e]$, $[\Omega'_e]$, $[{}'\Omega_e]$, $[{}'\Omega'_e]$ be denoted respectively by $\omega_e,\omega'_e,{}'\omega_e,{}'\omega'_e$, then when the type $\Omega_e$ consists of a single element,
\[
\omega'_e=1,
\qquad {}'\omega_e=1,
\qquad {}'\omega'_e=0.
\]
It should be observed that the two equations $\omega_e=0$, $\omega'_e=0$ cannot exist simultaneously, for if $\Omega_e$ represent $q_1,q_2\cdots q_i$,
\[
\omega_e=q_i\omega'_e-\omega''_e,
\qquad
\omega'_e=q_{i-1}\omega''_e-\omega'''_e,
\quad \&c.,
\]
so that if $\omega_e=0$ and $\omega'_e=0$, we have $\omega''_e=0,\omega'''_e=0$, \&c., and thus, finally, $-1=0$, which is absurd.

Now, if we suppose $\Omega_1,\Omega_2\cdots\Omega_e$ to be types every element in each of which is a linear function of $x$, the coefficients of $x$ in these elements being positive in $\Omega_1$, negative in $\Omega_2$, and so on alternately, and $\Omega$ is the aggregate of $\Omega_1,\Omega_2\cdots\Omega_e$, it may easily be made out that each term in the development of $\omega$ in terms of $\omega_1,\omega'_1,{}'\omega_1,{}'\omega'_1;\ \omega_2,\omega'_2,{}'\omega_2,{}'\omega'_2$, \&c. will have the same sign when we give to $x$ a value which is a superior limit, or an inferior limit to
\NFolio{S}{538}the roots of each of the cumulants $\omega_1,\omega_2\cdots\omega_e$, and consequently to those of the cumulants $\omega'_1,\omega'_2\cdots\omega'_e;\ {}'\omega_1,{}'\omega_2\cdots{}'\omega_e;\ {}'\omega'_1,{}'\omega'_2\cdots{}'\omega'_e$; the products affected with positive signs being all positive or negative in themselves, and those affected with negative signs being reversely all negative, or all positive.

Thus, for example, if
\[
\Omega=\Omega_1\Omega_2,
\qquad
\omega=\omega_1\omega_2-\omega'_1{}'\omega_2,
\]
and the sign of the leading coefficient in ${}'\omega_2$ will be the contrary of that in $\omega_2$, but $\omega_1$ and $\omega'_1$ have both the same positive sign; so again if $\Omega=\Omega_1\Omega_2\Omega_3$,
\[
\omega=\omega_1\omega_2\omega_3-
\omega'_1{}'\omega_2\omega_3-
\omega_1\omega'_2{}'\omega_3+
\omega'_1{}'\omega_2{}'\omega_3\Sic{180},
\]
 where the leading coefficients in $\omega_2$ and ${}'\omega_2$ have contrary signs, as have also those in $\omega_2$ and $\omega'_2$ while $\omega_2$ and ${}'\omega'_2$ have the same sign; and of course the leading coefficients in $\omega_1,\omega_3,\omega'_1,{}'\omega_3$ have all the same sign, they being all positive, and so in general. But the superior limit to the roots of any integral algebraical function of $x$ substituted in place of $x$ causes the signs of the resulting values of the functions to coincide with the signs of the leading coefficients, so that in the example last above given, $L$ a superior limit to all the factors in the several products in the equation substituted for $x$ will make $\omega_1\omega_2\omega_3$, $-\omega'_1{}'\omega_2\omega_3$, $-\omega_1\omega'_2{}'\omega_3$, $\omega_1{}'\omega'_2{}'\omega_3$\Sic{181} to have all the same sign. The like will be true of $\Lambda$ the inferior limit; for if $\Omega_1,\Omega_2,\Omega_3$ contain respectively $n_1,n_2,n_3$ elements, the values of the four products last above written, when $x=-\infty$, will be to the values of the same when $x=+\infty$ in the respective ratios of
\[
(-)^{m_1+m_2+m_3}:1,
\quad (-)^{m_1+m_2+m_3-2}:1,
\quad (-)^{m_1+m_2+m_3-2}:1,
\quad (-)^{m_1+m_2+m_3-4}:1,
\]
and so in general. Hence we deduce the theorem, that if the total type $\Omega$ represent the aggregate in apposition of the partial orders $\Omega_1,\Omega_2\cdots\Omega_e$ (the elements being understood to be linear functions of $x$, which are subject to the law of alternation in the signs of the coefficients of $x$ in passing from one partial type to another), no superior limit to $\omega_1,\omega_2\cdots\omega_e$ can make $\omega$ vanish unless each separate product in the expansion of $\omega$ in terms of $\omega_1,\omega_2\cdots\omega_e$ and the appurtenant apocopated cumulants vanish separately.

\Art{$\lambda$}{}From the above theorem we may deduce the following law, namely, that if the roots of $\omega_1,\omega_2\cdots\omega_e$ be supposed to be arranged in order of magnitude, and $\lambda$ to be that one of them which is nearest to $+\infty$ or to $-\infty$, then if $e$ is even it is impossible for $\lambda$ to be a root of $\omega$. Thus suppose $e=2$, and consequently $\omega=\omega_1\omega_2-\omega'_1{}'\omega_2$; if $\lambda$ be a root of $\omega_1$ and one of the two extremes of the roots of $\omega_1,\omega_2$ put in order of magnitude, $\lambda$ cannot be a root of ${}'\omega_2$, for the roots of ${}'\omega_2$ are confined between the roots of $\omega_2$; but
\NFolio{S}{539}if $\lambda$ make $\omega$ and $\omega_1$ each vanish, we must have $\omega'_1{}'\omega_2=0$, hence $\omega'_1=0$ as well as $\omega_1=0$, which is impossible. In like manner if a root of $\omega_2$ were the extreme root, the same impossibility could be in like manner established.

Again, suppose $e=4$, so that
\[
\begin{aligned}
\omega&=\omega_1\omega_2\omega_3\omega_4\Bigg\{1-
\frac{\omega'_1{}'\omega_2}{\omega_1\omega_2}
-\frac{\omega'_2{}'\omega_3}{\omega_2\omega_3}
-\frac{\omega'_3{}'\omega_4}{\omega_3\omega_4}
+\frac{\omega'_1{}'\omega'_2{}'\omega_3}{\omega_1\omega_2\omega_3}
+\frac{\omega'_1{}'\omega_2\omega'_3{}'\omega_4}{\omega_1\omega_2\omega_3\omega_4}\\
&\qquad +\frac{\omega'_2{}'\omega'_3{}'\omega_4}{\omega_2\omega_3\omega_4}
-\frac{\omega'_1{}'\omega'_2{}'\omega'_3{}'\omega_4}{\omega_1\omega_2\omega_3\omega_4}\Bigg\}.
\end{aligned}
\]

Let $\lambda$ continue to denote one or the other extreme of the roots of $\omega_1\omega_2\omega_3\omega_4$. If $\lambda$ makes $\omega=0$ we have
\[
\begin{aligned}
\omega_1\omega_2\omega_3\omega_4&=0,&
\omega'_1{}'\omega_2\omega_3\omega_4&=0,&
\omega_1\omega'_2{}'\omega_3\omega_4&=0,&
\omega_1\omega_2\omega'_3{}'\omega_4&=0,\\
\omega'_1{}'\omega'_2{}'\omega_3\omega_4&=0,&
\omega'_1{}'\omega_2\omega'_3{}'\omega_4&=0,&
\omega_1\omega'_2{}'\omega'_3{}'\omega_4&=0,&
\omega'_1{}'\omega'_2{}'\omega'_3{}'\omega_4&=0.
\end{aligned}
\]

Now suppose that $\lambda$ is a root of $\omega_1$, then the equations remaining to be satisfied are
\[
\omega'_1{}'\omega_2\omega_3\omega_4=0,
\quad \omega'_1{}'\omega'_2{}'\omega_3\omega_4=0,
\quad \omega'_1{}'\omega_2\omega'_3{}'\omega_4=0,
\quad \omega'_1{}'\omega'_2{}'\omega'_3{}'\omega_4=0.
\]

Since $\omega_1$ and $\omega'_1$ cannot both be zero together, $\lambda$ cannot make $\omega'_1$ or ${}'\omega_1$ zero; and because $\lambda$ is an extreme to the roots of $\omega_2,\omega_3,\omega_4$, $\lambda$ cannot make $\omega'_2$ or ${}'\omega_2$ or $\omega_3$ or ${}'\omega_3$ or $\omega'_4$ or ${}'\omega_4$ zero, so that in fact when $x=\lambda$ none of the singly accented quantities $\omega$ can be zero. As regards the doubly accented quantities $\omega$, the same thing cannot be affirmed, because if any $\Omega$ contains only one element the corresponding value of $\omega$ with a double accent vanishes spontaneously. Again, any of the unaccented quantities $\omega$ may vanish, because we may suppose any of these to have an extreme root $\lambda$. Consequently the first, second and fourth of the equations remaining to be satisfied, might be satisfied on making the necessary suppositions as to the form of the quantities $\omega$ and the values of the extreme roots; but the third remaining equation $\omega'_1{}'\omega_2\omega'_3{}'\omega_4=0$, in which only singly accented quantities $\omega$ occur, remains incapable of being satisfied on any supposition whatever. And the same thing would be true if we suppose $\lambda$ to be a root of any other $\omega$ instead of $\omega_1$. Hence $\lambda$ cannot make $\omega=0$ when $e=4$.

In like manner, if $e$ be any even number $2\epsilon$, there will be an equation
\[
\omega'_1{}'\omega_2\omega'_3{}'\omega_4\omega'_5{}'\omega_6\cdots\omega'_{2\epsilon-1}{}'\omega_{2\epsilon}=0,
\]
to be satisfied by that value (if it exist) of $x$ which, besides being an extreme (on either side) of the roots of $\omega_1,\omega_2\ldots\omega_{2\epsilon}$ arranged in order of magnitude, also makes $\omega=0$. But as such equation cannot be satisfied, neither extreme root of the roots of $\omega_1,\omega_2\ldots\omega_{2\epsilon}$ can be a root of $\omega$, as was to be proved. Consequently, unless $\phi x$ is so assumed that the number of changes of sign in the coefficients of $x$ in the quotients resulting from $\frac{\phi x}{fx}$ expanded as an
\NFolio{S}{540}improper continued fraction is even (for if the \emph{changes} from sequence to sequence are odd the number of \emph{sequences} themselves is even), the method of limitation in the text cannot give the means of drawing either limit indefinitely near to one or the other extreme roots of $fx$.

Art. $(\mu)$. It now remains to prove the converse, and to show, first, that when the number of changes is even, that is, the number of sequences odd, this coincidence can always be effected; and secondly, that it is always possible when $fx$ has one or more real roots, so to assume $\phi x$ that the number of sequences shall be odd.

The first part of the proposition is easily proved. Thus suppose $e=3$, so that
\[
\omega=\omega_1\omega_2\omega_3-\omega'_1{}'\omega_2\omega_3-
\omega_1\omega'_2{}'\omega_3+\omega'_1{}'\omega'_2{}'\omega_3.
\]

If we suppose $\lambda$, either extreme of the scale formed by writing in order of magnitude the roots of $\omega_1,\omega_2,\omega_3$, to be a root common to $\omega_1$ and to $\omega_3$, and if ${}'\omega'_2=0$, which last equation may be satisfied by supposing the type $\Omega_2$ to consist of a single element, the separate equations
\[
\omega_1\omega_2\omega_3=0,
\quad \omega'_1{}'\omega_2\omega_3=0,
\quad \omega_1\omega'_2{}'\omega_3=0,
\quad \omega'_1{}'\omega'_2{}'\omega_3=0
\]
will all be satisfied; and so in general it may be shown without difficulty that if $e=2\epsilon+1$, and if $\lambda$ be a root common to
\[
\omega_1=0,
\quad \omega_3=0,
\quad \omega_5=0\ldots\omega_{2\epsilon+1}=0,
\]
and if $\omega_2,\omega_4\ldots\omega_{2\epsilon}$ be all \emph{simple linear functions} of $x$, so that consequently ${}'\omega'_2=0,\ {}'\omega'_4=0\ldots{}'\omega'_{2\epsilon}=0$, each separate term in the development of $\omega$ will vanish singly and separately, and consequently $\lambda$ will be a root of $\omega$: for since $\lambda$ makes $\omega_1=0,\ \omega_3=0\ldots\omega_{2\epsilon+1}=0$, every product in the developed form $\omega$, in which $\omega_1,\omega_3\ldots\omega_{2\epsilon+1}$ do not each bear at least one accent, will vanish; and if we consider any product in which $\omega_1,\omega_3\ldots\omega_{2\epsilon+1}$ are all accented, if in any two of these immediately following one after the other as $\omega_{2k-1},\omega_{2k+1}$, an accent falls to the right of the first, and to the left of the second, the intervening term $\omega_{2k}$ will bear a double accent, and will therefore vanish, since $\omega_{2k}$ is supposed to be a linear function of $x$; but it is impossible when every $\omega$ is accented to prevent two accents of contiguous odd terms in any such product, from falling to the right of the left, and to the left of the right, term of the two, since the contrary would imply that all the accents would fall to the right, or all to the left, which, as above remarked, is impossible, on account of the two extreme terms being only simply accentable, that is, $\omega_1$ only to the right, and $\omega_{2\epsilon+1}$ only to the left. Hence, when $x$ substituted for\Sic{182} $\lambda$ makes $\omega_1,\omega_3\ldots\omega_{2\epsilon+1}$ all vanish, and when $\omega_2,\omega_4\ldots\omega_{2k}$ are all linear functions\Sic{183} of $x$, $x=\lambda$ will be a root of $\omega$.

\NFolio{S}{541}Art. $(\nu)$. I believe that the remaining part of the proposition may be rigorously demonstrated, namely that when any of the roots of $fx$ are real, and the number of odd integers not exceeding the index of the degree of $fx$ is $m$, and the number of imaginary pairs of roots in $fx$ is $\mu$, $\phi x$ may be so assumed that the quotients to $\frac{\phi x}{fx}$ expanded under the form of an improper continued fraction, may be made to take the form $\Omega_1,\Omega_2,\Omega_3,\Omega_4\ldots\Omega_{2i+1}$, where $\Omega_2,\Omega_4\ldots\Omega_{2i}$ are linear functions of $x$, and $i$ is any number assumed at will, not less than $\mu$, and of course not greater than $m$; and where $\omega_1,\omega_3\ldots\omega_{2i+1}$ will have in common a root $\lambda$, which may be made at will the greatest or the least root of $\omega_1\omega_2\omega_3\ldots\omega_{2i+1}$; the investigation, however, according to the present light which I possess on the subject, appears complicated and tedious, and therefore, in order that the press, which is waiting for the completion of these supplemental articles, may not be kept standing, must be adjourned to some future occasion. For the present I content myself with showing the truth of the law for the simple case where $fx$ is a cubic function of $x$.

Firstly. If $\frac{\phi x}{fx}$ gives rise to a single sequence of quotients $\Omega$, we know, from the theory of intercalations, that it is necessary that all the roots of $fx$ shall be real, and in order that when this is the case the quotients may form a single sequence $\Omega$, it is only necessary so to assume $\phi x$, that its roots may be intermediate between those of $fx$.

Secondly. If the roots of $fx$ are not all real, or if they are all real, but do not comprise the roots of $\phi x$ intercalated between them, and if for greater brevity of ratiocination we stipulate that $\phi x$ shall have its leading coefficients of the same sign as that of the leading coefficient of $fx$, the leading coefficients of the three quotients will either bear the respective signs $++-$, or the respective signs $+-+$, or the respective signs $+--$; in the first and last of these cases there would be two sequences, and therefore, by what has been shown above, the method of limitation of the text could not give a limit coincident with a root. Let us then look to the remaining case, and inquire whether, and how, $\phi x$ may be assumed so that $fx$ shall become representable to a constant factor \emph{près} by the cumulant $[p(x-a),-q(x-\beta),r(x-a)]$, where $p,q,r$ are all positive, and $a$ is a root of $fx$.

Let this cumulant be called $hfx$.

Nothing in point of generality will be lost if we suppose the leading coefficient of $hfx$ to be $-1$. We then have
\[
hfx=[p(x-a),-q(x-\beta),r(x-a)]
=-pqr(x-a)^2(x-b)\Sic{184}-(p+r)(x-a)
\]
\NFolio{S}{542}and writing
\[
-\frac{hfx}{x-a}=x^2+Bx+C
\]
and making $x=a$, we find from the above identity that
\[
p+r=a^2+Ba+C,\quad\hbox{that is,}\quad p=a^2+Ba+C-r,
\]
and
\[
pqr(x-\beta)=x+a+B,
\]
hence
\[
\beta+a+B=0,\quad\hbox{that is,}\quad \beta=-B-a,
\]
and
\[
pqr=1,\quad\hbox{and therefore}\quad qr=\frac1p=\frac1{a^2+Ba+C-r}.
\]
Hence if $\phi x$ be so assumed that the quotients to $\frac{\phi x}{fx}$ are $p(x-a),-q(x-\beta),r(x-a)$, we have
\[
\begin{aligned}
h\phi x&=[-q(x-\beta),r(x-a)]
=-qr(x+B+a)(x-a)-1\\
&=-qr(x^2+Bx-a^2-aB)-1
=-\frac1p\{x^2+Bx-a^2-aB+p\}.
\end{aligned}
\]
Hence $\phi(x)$ is of the form
\[
m\{x^2+Bx-a^2-aB+(a^2+aB+C-r)\}=m(x^2+Bx+C-r).
\]
If we call the three roots of $fx$, $a,b,c$ respectively, we have
\[
q=\frac1{r(a^2+Ba+C-r)}=\frac1{r\{(a-b)(a-c)-r\}};
\]
and since $q$ and $r$ are both to be positive, we see that $a$ must be taken the greatest or least of the three roots if they are all real, so that $a^2+Ba+C$ may be positive, which it will of course necessarily be if $b$ and $c$ are imaginary; we must also have $a^2+Ba+C-r$ positive, so that the form of $\phi x$ is $m\{(x^2-a^2)+B(x-a)-t\}$, $t$ being necessarily positive, but otherwise arbitrary, a form containing two arbitrary constants, one of which is subject to satisfy a certain condition of inequality; whereas when $fx$ is of such a form as to \emph{admit}, and $\phi x$ is supposed to be so assumed as to \emph{cause it to come to pass} that the quotients to $\frac{\phi x}{fx}$ form a single sequence, then the three coefficients in $\phi x$ remain exempt from all conditions of equality but are subject to two conditions of inequality. And so in general when the degree of $fx$ is $x$\Sic{185} and the number of sequences $2i+1$, it is to be inferred that the $n$ coefficients of $\phi x$ will be subject to satisfy $n-i-1$ conditions of inequality and $i$ conditions of equality.

Art. $(\xi)$. The theory of the determination of the minimum interval between either limit determinable by this method and the nearest root, or between the two limits so determinable when $\phi x$ is so assumed that $\frac{\phi x}{fx}$ gives rise to a defined even number of sequences (which will include the
\NFolio{S}{543}theory of the case where all the roots of $fx$ are imaginary), must be deferred to an opportunity more favourable for leisurely contemplation. As regards the application of the theory to the very interesting case of all the roots being imaginary, the principal point remaining to be cleared up is the determination of the least value that can be assigned to the greatest, and the greatest value that can be assigned to the least root of the algebraical product $X_1X_2X_3\ldots X_{2n}$, where $X_1,X_2\ldots X_{2n}$ are all of them real linear functions of $x$, subject to the condition that the cumulant $[X_1,X_2,X_3\ldots X_{2n}]$ shall (to a numerical factor \emph{près}) be equal to a given function of the degree $2n$ in $x$ incapable of changing its sign, which condition implies, as a necessary consequence, that the coefficients of $x$ in each of the terms $X_1,X_2\ldots X_{2n}$ must be affected with the same algebraical sign.

Art. $(o)$. It should be observed that in the application of the above method, the division of the series of quotients into distinct sequences governed by the signs of the coefficients of $x$ is introduced for the purpose of drawing the limits closer to the roots, but is not necessary for the mere object of assigning limits.

Thus, for instance, if there be two sequences so that
\[
[q_1q_2\ldots q_i,\quad q_{i+1}q_{i+2}\ldots q_{i+i'}\Sic{186}],
\]
\[
q_1^2=\mu_1^2,
\quad q_2^2=\left(\mu_2+\frac1{\mu_1}\right)^2,
\quad q_3^2=\left(\mu_3+\frac1{\mu_2}\right)^2\ldots
q_i^2=\left(\frac1{\mu_{i-1}}\right)^2,
\]
and
\[
q_{i+1}^2=\nu_1^2,
\quad q_{i+2}^2=\left(\nu_2+\frac1{\nu_1}\right)^2\ldots
q_{i+i'}=\left(\frac1{\nu_{i'-1}}\right)^2,
\]
the greatest and least roots of $x$ deduced from these equations will be superior and inferior limits respectively to the roots of $fx$; from which it is clear that if leaving all the other equations unaltered, except those which contain respectively $q_i^2$ and $q_{i+1}^2$, we write in place of these
\[
q_i^2=\left(\rho+\frac1{\mu_{i-1}}\right)^2,
\qquad
q_{i+1}^2=\left(\frac1\rho+\nu_1\right)^2
\]
the roots of the system of $i+i'$ equations thus modified will \emph{à fortiori} be limits to the roots of $fx$, but then the quantities
\[
\mu_1,\ \mu_2+\frac1{\mu_1}\ldots\mu_{i-1}+\frac1{\mu_{i-2}},\ \rho+\frac1{\mu_{i-1}},\ \nu_1+\frac1\rho,\ \nu_2+\frac1{\nu_1}\ldots\frac1{\nu_{i'-1}},
\]
form the same single series as would correspond to the two sequences
\[
q_1q_2\ldots q_i q_{i+1}\ldots q_{i+i'},
\]
\NFolio{S}{544}treated as a single sequence, and the same is obviously the case for any number of sequences.\footnote{It follows from this, that if $q_1,q_2\ldots q_n$ be all linear functions of $x$, and if
\[
Q=(q_1^2-\mu_1^2)\{q_2^2-(\mu_2+\tfrac1{\mu_1})^2\}
\{q_3^2-(\mu_3+\tfrac1{\mu_2})^2\}\cdots(q_n^2-\tfrac1{\mu_{n-1}^2}),
\]
no root of $Q$ can lie between the extreme roots of the function $K$, used to denote the cumulant
\[
[\sqrt{q_1^2},-\sqrt{q_2^2},\sqrt{q_3^2},\ldots,\pm\sqrt{q_n^2}],
\]
the square roots being understood to be taken so as to make the sign of the coefficients of $x$ all of them positive; and from a preceding article we know that either extreme root of $Q$ can be made to coincide with a corresponding extreme root of $K$. Hence we have an \emph{à priori} solution of the following question, namely, ``To determine the $(n-1)$ positive quantities $\mu_1,\mu_2\ldots\mu_{n-1}$, so as to make the greatest root of $Q$ a minimum and its least root a maximum;'' for the greatest root of $K$ will be the minimum greatest root of $Q$, and the least root of $K$ the maximum least root of $Q$. Calling these respectively $l$ and $\lambda$, the two systems of values of $\mu_1,\mu_2\ldots\mu_{n-1}$ required will be obtained by substituting respectively $l$ and $\lambda$ for $x$ in the equations
\[
\mu_1=\sqrt{q_1^2},\quad
\mu_2=-\sqrt{q_2^2}-\frac1{\mu_1},\quad
\mu_3=+\sqrt{q_3^2}-\frac1{\mu_2}\ldots
\mu_{n-1}=\pm\sqrt{q_{n-1}^2}-\frac1{\mu_{n-2}}.
\]}

Art. $(\pi)$. If we consider a single sequence as $q_1,q_2\ldots q_n$, and write
\[
q_1=a_1(x-c_1),\quad q_2=a_2(x-c_2)\ldots q_n=a_n(x-c_n),
\]
where $a_1,a_2\ldots a_n$ are supposed to have all the same sign, and write
\[
a_1^2(x-c_1)^2=\mu_1^2,
\quad a_2^2(x-c_2)^2=\left(\mu_2+\frac1{\mu_1}\right)^2\ldots
 a_n^2(x-c_n)^2=\left(\frac1{\mu_{n-1}}\right)^2,
\]
it seems not unlikely that the interval between the greatest and least of the roots of the above equations will be a minimum when the interval between any pair is the same for each pair, that is, when
\[
\frac{\mu_1}{a_1}=\frac{\mu_2+\frac1{\mu_1}}{a_2}
=\frac{\mu_3+\frac1{\mu_2}}{a_3}=\cdots=\frac{\frac1{\mu_{n-1}}}{a_n}.
\]
If we assume these equations, and write $\mu_1=a_1\xi$, the equation for determining $\xi$ will be
\[
[a_1\xi,\ a_2\xi,\ a_3\xi\ldots a_n\xi]=0.
\]
If $n=2$ this equation becomes $a_1a_2\xi^2-1=0$.

If $n=3$, rejecting the factor $\xi$, it becomes
\[
a_1a_2a_3\xi^2-(a_1+a_3)=0.
\]
If $n=4$ it becomes
\[
a_1a_2a_3a_4\xi^4-(a_1a_2+a_3a_4+a_1a_4)\xi^2+1=0.
\]
If $n=5$, rejecting the factor $\xi$, it becomes
\[
a_1a_2a_3a_4a_5\xi^4-(a_1a_2a_3+a_1a_2a_5+a_1a_4a_5+a_3a_4a_5)\xi^2+(a_1+a_3+a_5)=0,
\]
\NFolio{S}{545}and so in general, the equation in $\xi^2$ being always of a degree measured by the integer nearest to and not exceeding $\frac n2$; and it is easy to be seen that for all values of $n$, the second coefficient divided by the first will be an inferior limit to $\xi^2$ (of course actually coinciding with it for the cases of $n=2$ and $n=3$). Hence we have the following valuable practical rule for finding a superior and inferior limit to the cumulant
\[
[a_1(x-c_1),\ a_2(x-c_2)\ldots a_n(x-c_n)],
\]
where $a_1,a_2\ldots a_n$ have the same sign, namely if $C$ be the greatest, and $K$ be the least of the quantities $c_1,c_2\ldots c_n$, $C+\Delta$ will be a superior, and $K-\Delta$ an inferior limit, $\Delta$ being taken equal to the positive value of
\[
\sqrt{\left(\frac1{a_1a_2}+\frac1{a_2a_3}+\frac1{a_3a_4}+\cdots+\frac1{a_{n-1}a_n}\right)};
\]
and it may be noticed that $C$ and $K$ are the quantities which would themselves be the superior and inferior limits to the given cumulant if the series of terms $a_1,a_2\ldots a_n$, instead of presenting only a sequence of continuations or permanencies, presented only a sequence of changes or variations of sign.

\Cen{{\scshape Section V.}\par\smallskip
\emph{On the Theory of Intercalations as applicable to two functions of the same degree, and on the formal properties of the Bezoutiant with reference to the method of Invariants.}}

Art.~56. If $fx$ and $\phi x$ be any two given functions of $x$ of the same degree $m$, we may form a system of $m$ Bezoutics to $f$ and $\phi$ (as shown in the first section), the coefficients of the powers of $x^{m-1},x^{m-2}\ldots x^1,x^0$ in which will compose a square matrix of $m$ lines of $m$ terms each, which will be symmetrical in respect to the diagonal which passes through the first coefficient of the first Bezoutic and the last coefficient of the last Bezoutic; and we may construct a quadratic homogeneous function of $m$ new variables, such that its determinantive matrix shall coincide with the Bezoutic square so formed. This quadratic form may be considered in the light of a generating function. All its coefficients will be formed of quantities obtained by taking any two coefficients in one of the given functions, and two corresponding coefficients in the other given function, multiplying them in cross order, and taking the difference: each coefficient of the generating function in question will consist of one or more such differences, and will thus be of two dimensions altogether, being linear in respect to the coefficients of $f$, and also linear in respect to the coefficients of $\phi$. This generating function I term the
\NFolio{S}{546}\emph{Bezoutiant}, and it may be denoted by the symbol $B(f,\phi)$: the determinant of $B$ is of course the resultant to $f,\phi$, and the matrix to $B$ is the Bezoutic square to $f,\phi$. Now we have seen that the decrease in the number of continuations of sign in the series $1,B_1(x),B_2(x)\ldots B_m(x)$ (where $B_1(x),B_2(x)\ldots B_m(x)$ are the $m$ Bezoutics to $f,\phi$), as $x$ changes from $a$ to $b$, measures the number of roots of $fx$ retained in the effective scale of intercalations taken between the limits $a$ and $b$. If we take the entire scale between $+\infty$ and $-\infty$ the total number of effective intercalations will be the same, whether reckoned by the number of roots of $f$ or of $\phi$ remaining; for these two numbers can never differ except by a unit, since no two of either can ever come together; but the number of each remaining in the effective scale will be $m-2i$ and $m-2i'$ respectively, $i$ being the number of pairs of imaginary roots and pairs of unseparated real roots of $f$, and $i'$ being the similar number for $\phi$; so that we must have $i=i'$.

Now obviously this number becomes measured by the number of continuations of sign in the \emph{signaletic} series $1,(B_1),(B_2)\ldots(B_m)$, where in general $(B_i)$ denotes the principal coefficient in $B_i(x)$.

But $(B_1),(B_2)\ldots(B_m)$ are the successive ascending coaxal minor determinants about the axis of symmetry to the Bezoutic square; and accordingly the number of continuations just spoken of, measures the number of positive terms in the Bezoutiant when linearly transformed, so as to contain only positive and negative squares, or in other words, measures the \emph{inertia} of the Bezoutiant, the constant integer which adheres to it under all its real linear transformations.

Art.~57. This inertia is the same number as, in the case of a homogeneous quadratic function of three variables used to express a conic referred to trilinear coordinates, serves to determine whether such conic belongs to the impossible class or to the possible class of conics, being 3 or 0 in the former case, and 1 or 2 in the latter; or as in the case of a homogeneous quadratic function of four variables used to denote a surface referred to quadriplanar or tetrahedral coordinates, serves to determine whether such surface belongs to the impossible class or to the class consisting of the ellipsoid and the hyperboloid of two sheets (which are \emph{descriptively} indistinguishable), or to the hyperboloid of one sheet, being 0 or 4 in the first case, 1 or 3 in the second, and 2 in the third. The most \emph{symmetrical} (but least expeditious) method of finding the \emph{inertia} of any quadratic form is that which corresponds to the method of orthogonal transformations, and is, in fact, the usual method employed in geometrical treatises on lines and surfaces of the second degree. If we apply this method to the Bezoutiant $B$ considered as a homogeneous quadratic function of the $m$ arbitrarily named variables $u_1,u_2,u_3\ldots u_m$ in order to measure its inertia, that is to say, the number of effective
\NFolio{S}{547}interpositions between the two systems of roots, we must construct the determinant
\[
D(\lambda)=
\left|\begin{array}{ccccc}
\dfrac{d^2B}{du_1^2}+\lambda&\dfrac{d^2B}{du_1du_2}&\dfrac{d^2B}{du_1du_3}&\cdots&\dfrac{d^2B}{du_1du_m}\\[9pt]
\dfrac{d^2B}{du_2du_1}&\dfrac{d^2B}{du_2^2}+\lambda&\dfrac{d^2B}{du_2du_3}&\cdots&\dfrac{d^2B}{du_2du_m}\\
\multicolumn{5}{c}{\dotfill}\\
\multicolumn{5}{c}{\dotfill}\\
\multicolumn{5}{c}{\dotfill}\\[9pt]
\dfrac{d^2B}{du_mdu_1}&\dfrac{d^2B}{du_mdu_2}&\dfrac{d^2B}{du_mdu_3}&\cdots&\dfrac{d^2B}{du_m^2}+\lambda
\end{array}\right|.
\]
All the roots of $D(\lambda)=0$, as is well known, are real; the inertia of $B$, being measured by the number of positive roots of $D(-\lambda)$, will be equal to the number of continuations of sign in $D(\lambda)$ expressed as a function of $\lambda$ of the $m$th degree.

If in $fx$ and $\phi x$ we reverse the order of the coefficients, and $fx$ and $\phi x$ so transformed become $f_1x$ and $\phi_1x$, it is obvious that the roots of $f_1$ and $\phi_1$ being the reciprocals of the roots of $f$ and $\phi$ respectively, the number of effective intercalations to $f_1$ and $\phi_1$ must be the same as for $f$ and $\phi$. Accordingly we find that the form of the Bezoutiant to $f$ and $\phi$ is the same as that of the Bezoutiant of $f_1$ and $\phi_1$, the sole difference (one only of \emph{names}) being that $B(u_1,u_2\ldots u_{m-1},u_m)$ for the one becomes $B(u_m,u_{m-1}\ldots u_2,u_1)$ for the other. The equation $D(\lambda)$, which determines the \emph{inertia} of $B$, remains precisely the same, as it ought to do, for either of the two systems $f$ and $\phi$ or $f_1$ and $\phi_1$.

Art.~58. The theory in the preceding articles of this section may be made to embrace the case involved in Sturm's theorem; for if
\[
fx=a_0x^m+a_1x^{m-1}+\cdots+a_{m-1}x^{m-1}+a_mx^m\Sic{187},
\]
\[
f'x=ma_0x^{m-1}+(m-1)a_1x^{m-2}+\cdots+a_{m-1},
\]
and
\[
f_1x=mfx-f'x=a_1x^{m-1}+2a_2x^{m-2}+\cdots+ma_m,
\]
the Bezoutian secondaries, or which is the same thing, the simplified Sturmian residues to $fx$ and $f'x$, will evidently be the same as those to $f_1x$ and $f'x$. Accordingly, if we form the signaletic series
\[
f_1x,
\quad f'x,
\quad B_1,
\quad B_2\ldots B_{m-1},
\]
where $B_1,B_2\ldots B_{m-1}$ are the Bezoutian secondaries to $f_1x$ and $f'x$, the number of \emph{variations} of sign between consecutive terms in this series, when
\NFolio{S}{548}$x$ is made $+\infty$, will measure the number of pairs of imaginary roots in $fx$; and $fx$ and $f'x$ forming always a continuation, and the highest coefficient of $f'x$ being supposed positive, we see that the terms of the rhizoristic series will be $1,(B_1),(B_2)\ldots(B_{m-1})$, consisting of positive unity and the successive ascending coaxal determinants of the Bezoutian matrix to $f'x$ and $f_1x$. Hence then the form of the Bezoutiant to $f'x$ and $f_1x$ will serve to determine the number of pairs of imaginary, and consequently also the number of real roots to $fx$. It should be remarked that the form of the Bezoutiant to $f'x$ and $f_1x$, considered as a quadratic function of $u_1,u_2\ldots u_{m-1}$ and of the coefficients in $fx$, will remain unaltered when for $fx$ we write $f_1x$, for this will change the signs throughout of $fx$ and $f_1x$\Sic{188}; and consequently the coefficients in the Bezoutiant, which contains in every term one coefficient from $f'x$, and one from $f_1x$, will remain unaltered in sign.

Art.~59. It appears then from the preceding article, that for every function of $x$ of the degree $m$, there exists a homogeneous quadratic function of $(m-1)$ variables, the \emph{inertia} of which augmented by unity will represent the number of real roots in the given function. Now this \emph{inertia} itself may be measured by the number of positive roots of a certain equation in $\lambda$ formed from the quadratic function (in fact the well-known equation for the secular inequalities of the planets), all whose roots will be real. Hence then we are led to the following remarkable statement. ``\emph{An algebraical equation of any degree being given, an equation whose degree is one unit lower may be formed, all the roots of which shall be real, and of which the number of positive roots shall be one less than the total number of real roots of the given equation.}''

Let us suppose $fx$ written in its most general form, the first and last as well as all the intermediate coefficients being anything whatever: by reversing the order of the coefficients $f'x$ will become $f_1x$ and $f_1x$ will become $f'x$; the Bezoutiant to $f_1x$ and $f'x$ (which we may term the Bezoutoid to $fx$) will remain unaltered except in sign, and the equation of the $(m-1)$th degree in $\lambda$ formed from the Bezoutoid remain unchanged; consequently the equation in $\lambda$ enables us to substitute, for the purpose of calculating the total number of real roots in $fx$, in lieu of Sturm's auxiliary functions to $fx$, another set of functions which remain unaltered when the order of the coefficients is completely reversed, that is in effect, when we consider the number of real roots of $f\left(\frac1x\right)$ in lieu of those of $f(x)$. And of course more generally the equation of the $m$th degree in $\lambda$ formed from the Bezoutiant to any two functions $fx$ and $\phi x$ of the $m$th degree each in $x$, supplies a set of functions for determining the total number of effective intercalations between the roots of $fx$ and $\phi x$, which do not alter when we consider in lieu of these the
\NFolio{S}{549}roots of $f\left(\frac1x\right)$ and $\phi\left(\frac1x\right)$. This substitution of functions symmetrically formed in respect to the two ends of an equation for the purpose of assigning the total number of real roots in lieu of the unsymmetrical ones furnished by the ordinary method of M. Sturm, had been long felt by me to be a desideratum, and as an object the accomplishment of which was indispensable to the ulterior development of the theory, and it is certain that I did not in anticipation exaggerate the importance of the result to be attained.

Art.~60. It may happen that the Bezoutiant to $f$ and $\phi$ (each of the $m$th degree) may become a quadratic function of less than $m$ independent variables, or the Bezoutoid to $f$ (a function in $x$ of the $m$th degree) of less than $(m-1)$ independent variables. This will take place whenever $f$ and $\phi$ have roots in common, or whenever $f$ has equal roots. The number of independent relations of equality between the roots of $f$ and $\phi$, and the amount of multiplicity, however distributed, among the roots of $f$, will be indicated by the number of \emph{orders} thus disappearing out of the general form of the Bezoutiant and Bezoutoid in the respective cases.\footnote{I have elsewhere defined how this word order, as here employed, is to be understood. If $F$, a homogeneous function of $x_1,x_2\ldots x_n$, can be expressed as a function of $u_1,u_2\ldots u_{n-i}$ (all linear functions of $x_1,x_2\ldots x_n$), $F$ is said to be a function of $n-i$ orders, or to have lost $i$ of the orders belonging to the complete form.} In what particular mode the form of each would be affected according to the manner of the distribution of the equalities and the multiplicity requires a specific discussion, which I must reserve for some future occasion.

Art.~61. I shall devote the remainder of this memoir to a consideration of the properties and affinities of Bezoutiants or Bezoutoids, regarded from the point of view of the Calculus of Invariants. For this purpose it will be more convenient hereafter to convert all the functions which we are concerned with into homogeneous forms, and I shall accordingly for the future use $f$ and $\phi$ to denote functions each of $x$ and $y$, which I shall write under the form
\[
f=a_0x^m+ma_1x^{m-1}y+\frac12m(m-1)a_2x^{m-2}y^2+\cdots+a_my^m,
\]
\[
\phi=b_0x^m+mb_1x^{m-1}y+\frac12m(m-1)b_2x^{m-2}y^2+\cdots+b_my^m.
\]
In what follows a knowledge of the general principles of the Method of Invariants is presupposed, but a perusal of my two papers on the Calculus of Forms in the \emph{Cambridge and Dublin Mathematical Journal}, February and May, 1852, will furnish nearly all the information that is strictly necessary for the present purpose. The first point to be established is, that $B$, the
\NFolio{S}{550}Bezoutiant of $fx$ and $\phi x$, is a Covariant to the system $f,\phi$; the variables in $B$ being in compound relation of cogredience with the combinations of powers of $x$ and $y$,
\[
x^{m-1},\quad x^{m-2}y,\quad x^{m-3}y^2\ldots y^{m-1}.
\]
That is to say, I propose to show that if $f,g,h,k$ be any four quantities, taken for greater simplicity subject to the relation $fk-gh=1$, and if on substituting $fx+gy$ for $x$ and $hx+ky$ for $y$, $f(x,y)$ becomes
\[
A_0x^m+mA_1x^{m-1}y+\frac12m(m-1)A_2x^{m-2}y^2+A_my^m,
\quad\hbox{say }G(x,y),
\]
and $\phi(x,y)$ becomes
\[
B_0x^m+mB_1x^{m-1}y+\frac12m(m-1)B_2x^{m-2}y^2+B_my^m,
\quad\hbox{say }T(x,y),
\]
and if $B'(u'_1,u'_2\ldots u'_m)$ be the Bezoutiant to $G$ and $T$, $B(u_1,u_2\ldots u_m)$ being that to $f$ and $\phi$, then, on making $u_1,u_2\ldots u_m$, the same \emph{linear} functions of $u'_1,u'_2\ldots u'_m$ as
\[
(fx+gy)^{m-1},\quad (fx+gy)^{m-2}(hx+ky)\ldots(fx+gy)(hx+ky)^{m-2},\quad (hx+ky)^{m-1},
\]
are respectively of
\[
x^{m-1},\quad x^{m-2}y\ldots xy^{m-2},\quad y^{m-1},
\]
$B$ will become identical with $B'$. I was led to suspect the high probability of the truth of this proposition concerning the invariance of the Bezoutiant from the following considerations: Firstly, that for the particular case where $f$ and $\phi$ are the differential derivatives in respect to $x$ and $y$ respectively of the same function $F(x,y)$, the Bezoutiant of $f$ and $\phi$, which then becomes the Bezoutoid of $F$, determines the number of real factors in $F$, which obviously remains the same for all linear transformations of $F$. Secondly, that taking $f$ and $\phi$ in their most general form, the invariant to their Bezoutiant, that is the determinant of their Bezoutiant, is an invariant of $f$ and $\phi$, being in fact the resultant of these two functions; now as every concomitant (an invariantive form of the most general kind) to a concomitant is itself a concomitant to the primitive, so it appeared to me, and is I believe true (although awaiting strict proof), that any form satisfying certain necessary and tolerably obvious conditions of homogeneity and isobarism, a concomitant to which is also a concomitant to a given form, will be itself a concomitant to such form; this principle, if admitted, would be of course at once conclusive as to the Bezoutiant being an invariantive concomitant to the functions from which it is derived.

Art.~61*. Since the publication of the two papers above referred to on the Calculus of Forms, I have made the important observation that every species of concomitant, however complex, to a given system of functions, may be treated as a simple invariant of a system including the given system
\NFolio{S}{551}together with an appropriate superadded system of absolute functions; thus an ordinary covariant involving only one system of variables, as $u,v,w\ldots$ cogredient with $x,y,z\ldots$ the variables of a system $S$, is in fact an invariant of the system $S$ combined with the system $uy-vx,vz-wy,wx-uz$, \&c., $u,v,w\ldots$ being treated as constants; so again a simple contravariant of $S$ is an invariant of $S$ combined with the form $ux+vy+wz+\&c.$; so again, to meet the case before us, a covariant to the binary system $f$ and $\phi$ expressed as a function of $u_1,u_2\ldots u_m$, where $u_1,u_2\ldots u_m$ are cogredient with $x^{m-1},x^{m-2}y\ldots y^{m-1}$, may be regarded as an invariant of the ternary system $f,\phi,\Omega$, where
\[
\Omega=u_1y^{m-1}-mu_2y^{m-2}x+\frac12m(m-1)u_3y^{m-3}x^2\ldots\Sic{189}+(-)^{m-1}u_mx^{m-1},
\]
$(u_1,u_2\ldots u_m$ being here to be treated as constants); and accordingly the differential equations which serve to define in the most general and absolute manner such covariant of $f,\phi$, or invariant to $f,\phi,\Omega$, say $I$, will take the form
\[
\left\{\begin{aligned}
&\left(a_0\frac{d}{da_1}+b_0\frac{d}{db_1}\right)
+2\left(a_1\frac{d}{da_2}+b_1\frac{d}{db_2}\right)
+3\left(a_2\frac{d}{da_3}+b_2\frac{d}{db_3}\right)+\cdots\\
&\quad +m\left(a_{m-1}\frac{d}{da_m}+b_{m-1}\frac{d}{db_m}\right)\\
&\quad -\left(u_1\frac{d}{du_2}+2u_2\frac{d}{du_3}+3u_3\frac{d}{du_4}+\cdots+(m-1)u_{m-1}\frac{d}{du_m}\right)
\end{aligned}\right\}I=0,
\]
\[
\left\{\begin{aligned}
&\left(a_m\frac{d}{da_{m-1}}+b_m\frac{d}{db_{m-1}}\right)
+2\left(a_{m-1}\frac{d}{da_{m-2}}+b_{m-1}\frac{d}{db_{m-2}}\right)\\
&\quad +3\left(a_{m-2}\frac{d}{da_{m-3}}+b_{m-2}\frac{d}{db_{m-3}}\right)+\cdots
+m\left(a_1\frac{d}{da_0}+b_1\frac{d}{db_0}\right)\\
&\quad -\left(u_m\frac{d}{du_{m-1}}+2u_{m-1}\frac{d}{du_{m-2}}+3u_{m-2}\frac{d}{du_{m-3}}+\cdots+(m-1)u_2\frac{d}{du_1}\right)
\end{aligned}\right\}I=0.
\]
These equations may be proved to be satisfied when $I$ is taken $=B$, the Bezoutiant to $f,\phi$, and thus $B$ may be proved to be a covariant to $f,\phi$, but the demonstration is long and tedious. An admirable suggestion, well worthy of its keen-witted author, for which I am indebted to Mr Cayley, will enable us to prove the invariantive character of $B$ by a much more expeditious method.

Art.~62. For greater simplicity begin with considering functions of a single variable $x$; and in order to fix the ideas, suppose $m$ to be taken 5, and write
\[
fx=ax^5+bx^4+cx^3+dx^2+ex+l,
\]
\[
\phi x=\alpha x^5+\beta x^4+\gamma x^3+\delta x^2+\epsilon x+\lambda,
\]
and let
\[
\vartheta=\frac{fx\,\phi x'-fx'\,\phi x}{x-x'};
\]
this is of course an integral function of $x$ and $x'$,
\NFolio{S}{552}since the numerator vanishes when $x=x'$; and we have by performing the actual operations,
\[
\begin{aligned}
\vartheta={}&(a\beta-b\alpha)x^4x'^4+(a\gamma+c\alpha)x^3x'^3(x+x')\Sic{190}
+(a\delta-d\alpha)x^2x'^2(x^2+xx'+x'^2)\\
&+(a\epsilon-e\alpha)xx'(x^3+x^2x'+xx'^2+x'^3)
+(a\lambda-l\alpha)(x^4+x^3x'+x^2x'^2+xx'^3+x'^4)\\
&+(b\gamma-c\beta)x^3x'^3+(b\delta-d\beta)x^2x'^2(x+x')+(b\epsilon-e\beta)xx'(x^2+xx'+x'^2)\\
&+(b\lambda-l\beta)(x^3+x^2x'+xx'^2+x'^3)
+(c\delta-d\gamma)x^2x'^2+(c\epsilon-e\gamma)xx'(x+x')\\
&+(c\lambda-l\gamma)(x^2+xx'+x'^2)+(d\epsilon-e\delta)xx'
+(d\lambda-l\delta)(x+x')+(e\lambda-l\epsilon);
\end{aligned}
\]
and if we arrange $\vartheta$ under the form
\[
\begin{aligned}
&A_{4,4}x^4x'^4+A_{4,3}x^4x'^3+A_{4,2}x^4x'^2+A_{4,1}x^4x'+A_{4,0}x^4\\
&+A_{3,4}x^3x'^4+A_{3,3}x^3x'^3+A_{3,2}x^3x'^2+A_{3,1}x^3x'+A_{3,0}x^3\\
&+A_{2,4}x^2x'^4+A_{2,3}x^2x'^3+A_{2,2}x^2x'^2+A_{2,1}x^2x'+A_{2,0}x^2\\
&+A_{1,4}xx'^4+A_{1,3}xx'^3+A_{1,2}xx'^2+A_{1,1}xx'+A_{1,0}x\\
&+A_{0,4}x'^4+A_{0,3}x'^3+A_{0,2}x'^2+A_{0,1}x'+A_{0,0}
\end{aligned}
\]
it will readily be perceived that the matrix formed by the twenty-five coefficients, namely
\[
\begin{array}{ccccc}
A_{4,4}&A_{4,3}&A_{4,2}&A_{4,1}&A_{4,0}\\
A_{3,4}&A_{3,3}&A_{3,2}&A_{3,1}&A_{3,0}\\
A_{2,4}&A_{2,3}&A_{2,2}&A_{2,1}&A_{2,0}\\
A_{1,4}&A_{1,3}&A_{1,2}&A_{1,1}&A_{1,0}\\
A_{0,4}&A_{0,3}&A_{0,2}&A_{0,1}&A_{0,0}
\end{array}
\]
will be symmetrical about its dexter diagonal (that one, namely, which passes through $A_{4,4}$ and $A_{0,0}$), and will be identical with the Bezoutian square corresponding to the system $f,\phi$; in fact, using the notation previously employed in the first section, it becomes
\[
\begin{array}{ccccc}
(0,1)&(0,2)&(0,3)&(0,4)&(0,5)\\
(0,2)&\left\{\begin{matrix}(0,3)\\+\\(1,2)\end{matrix}\right\}&\left\{\begin{matrix}(0,4)\\+\\(1,3)\end{matrix}\right\}&\left\{\begin{matrix}(0,5)\\+\\(1,4)\end{matrix}\right\}&(1,5)\\
(0,3)&\left\{\begin{matrix}(0,4)\\+\\(1,3)\end{matrix}\right\}&\left\{\begin{matrix}(0,5)\\+\\(1,4)\\+\\(2,3)\end{matrix}\right\}&\left\{\begin{matrix}(1,5)\\+\\(2,3)\end{matrix}\right\}&(2,5)\\
(0,4)&\left\{\begin{matrix}(0,5)\\+\\(1,4)\end{matrix}\right\}&\left\{\begin{matrix}(1,5)\\+\\(2,3)\end{matrix}\right\}&\left\{\begin{matrix}(2,5)\\+\\(3,4)\end{matrix}\right\}&(3,5)\\
(0,5)&(1,5)&(2,5)&(3,5)&(4,5),
\end{array}
\qquad (\alpha)\Sic{191}
\]
\NFolio{S}{553}$(r,s)$ being used in general to denote the difference between the cross products of the coefficients of $x^{5-r}$ and $x^{5-s}$ in $f$ and $\phi$. Restoring now to $m$ its general value, and taking $f$ and $\phi$ homogeneous functions of $x$ and $y$, and making
\[
\vartheta=\frac{f(x,y)\phi(x',y')-f(x',y')\phi(x,y)}{xy'-x'y},
\]
we see without difficulty that
\[
\vartheta=\Sigma A_{r,s}\{x^ry^{m-1-r}x'^sy'^{m-1-s}\},
\]
where $A_{r,s}$ is the term in the $r$th line and $s$th column of the Bezoutiant matrix to $f$ and $\phi$. This is the identification, the idea of which, as before observed, is due to Mr Cayley.

Art.~63. If, now, we consider the system of functions
\[
f(x,y)=a_0x^m+ma_1x^{m-1}y+\cdots+a_my^m,
\]
\[
\phi(x,y)=b_0x^m+mb_1x^{m-1}y+\cdots+b_my^m,
\]
\[
\Omega(x,y)=u_my^{m-1}-(m-1)u_{m-1}y^{m-2}x\pm\cdots+(-)^{m-1}u_1x^{m-1},
\]
evidently $f(x,y)\phi(x',y')-f(x',y')\phi(x,y)$ is a covariant with $f$ and $\phi$, and therefore (which is a mere truism) with the entire system $f,\phi,\Omega$. So also is $xy'-x'y$, and therefore $\vartheta$, the quotient of these two, is a covariant to the system. Hence, therefore, by virtue of a general theorem given in my Calculus of Forms,
\[
\Omega\left(\frac{d}{dy},-\frac{d}{dx}\right)\vartheta
\]
is a covariant to the system; and, again, therefore,
\[
\Omega\left(\frac{d}{dy'},-\frac{d}{dx'}\right)
\Omega\left(\frac{d}{dy},-\frac{d}{dx}\right)\vartheta
\]
is a covariant thereto. Now $\vartheta$ is of $(m-1)$ dimensions in $x,y$ and also of the same in $x',y'$. Consequently this latter form will contain only the quantities $u_1,u_2\ldots u_{m-1}$, and the coefficients of $f$ and $\phi$, so that the powers of $x,y;x',y'$ will not appear in it.

Now
\[
\vartheta=\sum_{m-1}^{0}\sum_{m-1}^{0} A_{r,s}\{x^ry^{m-1-r}x'^sy'^{m-1-s}\},
\]
\[
(-)^{m-1}\Omega\left(\frac{d}{dy},-\frac{d}{dx}\right)
=u_m\left(\frac{d}{dx}\right)^{m-1}+(m-1)u_{m-1}\left(\frac{d}{dx}\right)^{m-2}\frac{d}{dy}+\cdots+u_1\left(\frac{d}{dy}\right)^{m-1},
\]
\[
(-)^{m-1}\Omega\left(\frac{d}{dy'},-\frac{d}{dx'}\right)
=u_m\left(\frac{d}{dx'}\right)^{m-1}+(m-1)u_{m-1}\left(\frac{d}{dx'}\right)^{m-2}\frac{d}{dy'}+\cdots+u_1\left(\frac{d}{dy'}\right)^{m-1},
\]
\NFolio{S}{554}therefore
\[
\begin{aligned}
&\frac{1}{\{1\cdot2\cdot3\cdots(m-1)\}^2}
\Omega\left(\frac{d}{dy'},-\frac{d}{dx'}\right)
\Omega\left(\frac{d}{dy},-\frac{d}{dx}\right)\vartheta\\
&\qquad =\sum_{m-1}^{0}(A_{r,r}u_{r+1}^2)+2\sum_{m-1}^{0}\sum_{m-1}^{0}(A_{rs}u_{r+1}u_{s+1}),
\end{aligned}
\]
$r$ and $s$ being excluded in the latter sum from being made equal; but this latter expression is the Bezoutiant to $f,\phi$. Hence the Bezoutiant of $f,\phi$ is an invariant to $f,\phi,\Omega$, that is a covariant to the system $f,\phi$, as was to be proved. The mode of obtaining the covariant $\vartheta$, used in this and the preceding article, is very remarkable. I believe that the true \emph{suggestive} view of the process for finding it, is to consider
\[
f(x,y)\phi(x',y')-f(x',y')\phi(x,y)
\]
as a concomitant capable of being expressed under the form of a function of $\vartheta$ and $\omega$, $\omega$ standing for the universal covariant $xy'-x'y$; $\vartheta$ is then to be considered, not properly as a quotient, but rather as an invariant of the form $\vartheta\omega$, a function of $\omega$ of the first degree, where $\vartheta$ is treated as constant.

Art.~64. $B$ is not an ordinary covariant of $f$ and $\phi$, it belongs to that special and most important family of invariants to a system to which I have given the name of Combinants,\footnote{For some remarks on the Classification of Combinants, see \emph{Cambridge and Dublin Mathematical Journal}, November, 1853.} namely Invariants, which, besides the ordinary character of invariance when linear substitutions are impressed upon the variables, possess the same character of invariance when linear substitutions are impressed upon the functions themselves containing the variables; combinants being, as it were, invariants to a system of functions in their corporate combined capacity \emph{quâ} system. That the Bezoutiant possesses this property is evident; for if instead of $f$ and $\phi$ we write $kf+i\phi$ and $k'f+i'\phi$, any such quantity as $a_rb_s-a_sb_r$ ($a_r,b_r$ being coefficients in $f$, and $a_s,b_s$ the corresponding ones in $\phi$) becomes
\[
(ka_r+ib_r)(k'a_s+i'b_s)-(ka_s+i b_s)(k'a_r+i'b_r),
\]
that is
\[
(ki'-k'i)(a_rb_s-a_sb_r),
\]
so that $B$, the Bezoutiant, becomes increased in the ratio of $(ki'-k'i)^m$, that is remains always unaltered in point of form and absolutely immutable, provided that $ki'-k'i$ be taken, as we may always suppose to be the case, equal to 1.

We derive immediately from this observation, the somewhat remarkable geometrical proposition, that the intersections with the axis of $x$ made by any two curves of the family of curves $u=\lambda f(x)+\mu\phi(x)$, ($f$ and $\phi$ being functions of $x$ of the same degree) give rise to a constant number of effective intercalations, whatever values be given to $\lambda$ or $\mu$ for the two curves so selected.

\NFolio{S}{555}Art.~65. $B(u_1,u_2\ldots u_m)$ being a covariant of the system $f$ and $\phi$, and $u_1,u_2\ldots u_m$ cogredient with $x^{m-1},x^{m-2}y\ldots y^{m-1}$, it follows from a general principle in the theory of invariants, that on making $u_1,u_2\ldots u_m$ respectively equal to the quantities with which they are cogredient, $B$ will become an ordinary covariant to $f$ and $\phi$. By this transformation $B$ becomes a function of $x$ and $y$ of the degree $2(m-1)$ in $x$ and $y$ conjointly, and linear in respect to the coefficients of $f$, and also in respect to those of $\phi$. The only covariant capable of answering this description is what I am in the habit of calling the Jacobian (after the name of the late but ever-illustrious Jacobi), a term capable of application to any number of homogeneous functions of as many variables. In the case before us, where we have two functions of two variables, the Jacobian
\[
J(f,\phi)=
\left|\begin{array}{cc}
\dfrac{df}{dx}&\dfrac{d\phi}{dx}\\[9pt]
\dfrac{df}{dy}&\dfrac{d\phi}{dy}
\end{array}\right|
=\frac{df}{dx}\frac{d\phi}{dy}-\frac{df}{dy}\frac{d\phi}{dx}.
\]
We have then the interesting proposition,\footnote{I have subsequently found that this proposition is contained under another mode of statement, at the end of Section 2 of the memoir of Jacobi, ``De Eliminatione,'' above referred to.} that the Bezoutiant to two functions, when the variables in the former are replaced by the combinations of the variables in the latter, with which they are cogredient, becomes the Jacobian.\footnote{For a strict proof of this proposition see Supplement to Third Section of this memoir.} So in the case of a single function $F$ of the degree $m$, the Bezoutoid, that is the Bezoutiant to $\frac{dF}{dx},\frac{dF}{dy}$, on making the $(m-1)$ variables which it contains identical with $x^{m-2},x^{m-3}y\ldots y^{m-2}$ respectively, becomes identical with the Jacobian to $\frac{dF}{dx},\frac{dF}{dy}$, that is the Hessian of $F$, namely
\[
\left|\begin{array}{cc}
\dfrac{d^2F}{dx^2}&\dfrac{d^2F}{dxdy}\\[9pt]
\dfrac{d^2F}{dxdy}&\dfrac{d^2F}{dy^2}
\end{array}\right|.
\]
As an example of this property of the Bezoutiant, suppose
\[
f=ax^3+bx^2y+cxy^2+dy^3,
\qquad
\phi=\alpha x^3+\beta x^2y+\gamma xy^2+\delta y^3.
\]
The Bezoutiant matrix becomes
\[
\begin{array}{ccc}
a\beta-b\alpha& a\gamma-c\alpha& a\delta-d\alpha\\
a\gamma-c\alpha&\left(\begin{matrix}a\delta-d\alpha\\+\\b\gamma-c\beta\end{matrix}\right)&b\gamma-c\beta\\
a\delta-d\alpha&b\gamma-c\beta&c\delta-d\gamma.
\end{array}
\]
\NFolio{S}{556}The Bezoutiant accordingly will be the quadratic function
\[
(a\beta-b\alpha)u_1^2+\{(a\delta-d\alpha)+(b\gamma-c\beta)\}u_2^2+(c\delta-d\gamma)u_3^2
+2(a\gamma-c\alpha)u_1u_2+2(a\delta-d\alpha)u_3u_1+2(b\gamma-c\beta)u_2u_3,
\]
which on making
\[
u_1=x^2,
\qquad u_2=xy,
\qquad u_3=y^2,
\]
becomes
\[
Lx^4+Mx^3y+Nx^2y^2+Pxy^3+Qy^4,\qquad(\beta)
\]
where $L,M,N,P,Q$ respectively will be the sum of the terms lying in the successive bands drawn parallel to the sinister diagonal of the Bezoutiant matrix, that is
\[
L=a\beta-b\alpha,
\]
\[
M=2(a\gamma-c\alpha),
\]
\[
N=3(a\delta-d\alpha)+(b\gamma-c\beta),
\]
\[
P=2(b\gamma-c\beta),
\]
\[
Q=c\delta-d\gamma.
\]
The biquadratic function in $x$ and $y$, $(\beta)$, above written, will be found on computation to be identical in point of form with the Jacobian to $f,\phi$, namely
\[
(3ax^2+2bxy+cy^2)(\beta x^2+2\gamma xy+3\delta y^2)
-(3\alpha x^2+2\beta xy+\gamma y^2)(bx^2+2cxy+dy^2),
\]
this latter being in fact
\[
3Lx^4+3Mx^3y+3Nx^2y^2+3Pxy^3+3Qy^4.
\]
The remark is not without some interest, that in fact the Bezoutiant, which is capable (as has been shown already) of being mechanically constructed, gives the best and readiest means of calculating the Jacobian; for in summing the sinister bands transverse to the axis of symmetry the only numerical operation to be performed is that of addition of positive integers, whereas the direct method involves the necessity of numerical subtractions as well as additions, inasmuch as the same terms will be repeated with different signs. Thus if
\[
f=ax^5+bx^4y+cx^3y^2+dx^2y^3+exy^4+ly^5,
\]
\[
\phi=\alpha x^5+\beta x^4y+\gamma x^3y^2+\delta x^2y^3+\epsilon xy^4+\lambda y^5,
\]
using $(r,s)$ in the ordinary sense that has been considered throughout, we obtain by taking the sum of the sinister bands in $(\alpha)$\footnote{\emph{Vide} Art.~62.} for the value of $B$ when we write $x^4,x^3y,x^2y^2,xy^3,y^4$ in place of $u_1,u_2,u_3,u_4,u_5$,
\[
\begin{aligned}
&(0,1)x^8+2(0,2)x^7y+\{3(0,3)+(1,2)\}x^6y^2+
\{4(0,4)+2(1,3)\}x^5y^3\\
&\quad+\{5(0,5)+3(1,4)+(2,3)\}x^4y^4+
\{4(1,5)+2(2,4)\}x^3y^5\\
&\quad+\{3(2,5)+(3,4)\}x^2y^6+2(3,5)xy^7+(4,5)y^8.
\end{aligned}
\]

\NFolio{S}{557}The direct process requires the calculation of
\[
\begin{aligned}
&(5ax^4+4bx^3y+3cx^2y^2+2dxy^3+ey^4)(\beta x^4+2\gamma x^3y+3\delta x^2y^2+4\epsilon xy^3+5\lambda y^4)\\
&\quad-(5\alpha x^4+4\beta x^3y+3\gamma x^2y^2+2\delta xy^3+\epsilon y^4)(bx^4+2cx^3y+3dx^2y^2+4exy^3+5ly^4),
\end{aligned}
\]
each coefficient of which will contain the numerical factor 5; so that to reduce the Jacobian to its simplest form each coefficient will necessitate the employment of additions, subtractions, and a division, instead of additions merely, as when the Bezoutic square is employed. For instance, to find the coefficient of $x^4y$ from the above expression\Sic{192} $(\alpha)$ we have to calculate
\[
\frac15\{25(0,5)+16(1,4)+9(2,3)+4(3,2)+(4,1)\},
\]
that is
\[
\frac15\{25(0,5)+(16-1)(1,4)+(9-4)(2,3)\},
\]
which is $5(0,5)+3(1,4)+(2,3)$, agreeing with what has been found above for the value of such coefficient, by a simple process of counting. The same remark will, of course, also apply to the computation of the Hessian of $F$ by means of its Bezoutoid.

Art.~66. This relation between the Bezoutiant and the Jacobian led me to inquire whether, as would at first sight appear probable, the Bezoutiant were the only lineo-linear quadratic function of $m$ variables covariantive to $f$ and $\phi$ (the word lineo-linear being used to denote the form of coefficients, such as those in the Bezoutiant, linear in respect of the coefficients in $f$ and the coefficients of $\phi$). If so, then there would have existed a method of performing the inverse process of recovering the Bezoutiant from the Jacobian, almost as simple as that of deriving the Jacobian from the Bezoutiant. On investigating the matter, however, I found that such is by no means the case,\footnote{This might have been concluded immediately from the following observation. Let $J$, the Jacobian of $f$ and $\phi$, be expressed under the form
\[
A_0x^{2m-2}+(2m-2)A_1x^{2m-1}y\Sic{193}+\frac12(2m-2)(2m-3)A_2x^{2m-2}y^2+\cdots+A_{2m-2}y^{2m-2},
\]
then we know from the Calculus of Forms, that, $D$ being taken to represent the persymmetrical Determinant
\[
\left|\begin{array}{ccccc}
A_0&A_1&A_2&\ldots&A_{m-1}\\
A_1&A_2&A_3&\ldots&A_m\\
A_2&A_3&A_4&\ldots&A_{m+1}\\
\multicolumn{5}{c}{\dotfill}\\
\multicolumn{5}{c}{\dotfill}\\
A_{m-1}&A_m&A_{m+1}&\ldots&A_{2m-2}
\end{array}\right|,
\]
$D=0$ is the condition to be satisfied in order that $J$ may be representable under the form of the sum of powers of $(m-1)$ linear functions of $x$ and $y$, and $D$ itself is an invariant to $J$, and consequently an invariant and (as is obvious from its form) a combinantive invariant to $f$ and $\phi$. Moreover, which is more immediately to the point, we know that the quadratic form $Q$
\[
A_0u_1^2+2A_1\{u_1(m-1)u_2\}+A_2\left\{\{(m-1)u_2\}^2+2u_1\left(\frac{(m-1)(m-2)}2\right)u_3\right\}+\&c.+A_{2m-2}u_m^2,
\]
will be an invariant to $f,\phi$ and $\Omega$ (this last quantity $\Omega$ being defined as in p.~[551]), and a combinantive covariant to $f$ and $\phi$ in the same sense precisely as the Bezoutiant is a covariant to the same, and like the Bezoutiant is lineo-linear in respect of the coefficients of $f$ and $\phi$. If we operate with the symbol $E$, where $E$ represents
\[
v_1^2\frac{d}{dA_0}+2v_1v_2\frac{d}{dA_1}+(v_2^2+2v_1v_3)\frac{d}{dA_2}+\&c.+v_m^2\frac{d}{dA_{2m-2}},
\]
upon $K$ any invariant of $f$ and $\phi$, we shall obtain $EK$, a quadratic function of $v_1,v_2\ldots v_m$, which by the rules of the Calculus of Forms we know will be a contravariant to $f$ and $\phi$, and the matrix corresponding to which must evidently be persymmetrical. It is an interesting subject of inquiry, which I reserve for some future occasion, to determine the Co-bezoutiant, the Discriminant of which must be employed for $K$, so that when this discriminant is operated upon by $E$, the matrix corresponding to $EK$ may become identical (term for term) with the matrix which is the inverse to the Bezoutiant matrix, which inverse, as Jacobi has so simply and beautifully demonstrated, possesses this persymmetrical character. \emph{Vide} the ``De Eliminatione,'' Section 5. The investigation of the arithmetical connexion between the $Q$ of this note and the fundamental Co-bezoutiants must be also similarly reserved. I believe it to be generally true, and have verified the fact for the case of two cubic functions, that $EQ$ gives a quadratic form such that the corresponding matrix is the inverse to the matrix of $Q$. The calculations necessary for extending the verification of this remarkable proposition for functions of $x,y$ exceeding the third degree (notwithstanding that they are much abbreviated by the application of the rules of the calculus) still remain excessively laborious. The abbreviation alluded to consists in confining the verification in question to the comparison of either one of the two unreiterated terms at opposite corners of the matrix to $EQ$ with the corresponding term in the inverse matrix of $Q$; if these coincide, it is easy to prove that every other pair of corresponding terms in the two matrices must also coincide respectively with one another.}
but that there exists a whole family of independent
\NFolio{S}{558}lineo-linear quadratic covariants of $m$ variables to every two homogeneous functions of $x$ and $y$ of the $m$th degree. I have, moreover, I believe, succeeded in determining the number of such lineo-linear quadratic forms for any value of $m$, of which all the rest, in whatever manner obtained, may be expressed as linear functions, the coefficients of the linear relations moreover being abstract numbers; in other words, I have succeeded in forming the fundamental or constituent scale of lineo-linear quadratic forms of $m$ variables covariantive to $f$ and $\phi$; a result of too great interest, as exhibiting the affinities of the Bezoutiant to its cognate forms, to be altogether passed over in silence. Supposing the number of linearly independent forms of the kind to be $\nu$, then speaking \emph{à priori} any of the forms taken at random might seem to be equally eligible to form one of the $\nu$ included in the fundamental scale, combined with any $(\nu-1)$ others independent \emph{inter se}, and of which the selected one is also independent. In fact, however, this is not so; for it will always be more satisfactory to contemplate the fundamental scale of forms as generated successively or simultaneously by a uniform process; and in the case before us, the process which I have hit upon, and which I believe is the simplest that can be employed for generating the fundamental scale, will be found not to include directly the Bezoutiant among the number. There will thus arise two subjects of inquiry; firstly, the mode of forming the fundamental scale, and proving its fundamental character; secondly, determining the numerical relations
\NFolio{S}{559}which connect that very important form, perhaps of all its kind the most important, with the forms comprised in the fundamental or constituent scale. These questions I propose to consider more fully at a future period. For the present I shall content myself with giving a method of forming the constituent scale (without, however, seeking the proof of all the forms \emph{extra} to such assumed scale being linear functions of those comprised within it), and with determining the numerical relations between the forms in this scale and the Bezoutiant for a limited number of values of $m$. All the forms which we are seeking, besides being lineo-linear quadratics, must also be combinantive invariants to $f$ and $\phi$, remaining (as forms) unaltered for any linear substitutions impressed either upon the variables or upon the functions containing the variables.

Art.~67. I must here premise that if there be any two forms of the same degree (and that degree odd) in $x$ and $y$, a combinant may be formed from them, which will be linear in respect to each set of coefficients\footnote{I may add here incidentally (although not wanted for our present purposes) that as a combinant in which each set of coefficients enters linearly can always be formed to a system of functions two in number of as many variables and of any odd degree, so reciprocally can a combinant in which each set of coefficients enters linearly be always formed to a system of functions each of the degree 2, of which and of the variables contained in them, the number is any odd integer.}. Thus calling the two functions
\[
\begin{aligned}
&a_0x^{2n+1}+(2n+1)a_1x^{2n}y+\frac12(2n+1)2n\,a_2x^{2n-1}y^2+\cdots+a_{2n+1}y^{2n+1}\\
&\alpha_0x^{2n+1}+(2n+1)\alpha_1x^{2n}y+\frac12(2n+1)2n\,\alpha_2x^{2n-1}y^2+\cdots+\alpha_{2n+1}y^{2n+1},
\end{aligned}
\]
the lineo-linear combinant in question will be
\[
T=a_0\alpha_{2n+1}-(2n+1)a_1\alpha_{2n}+\frac12(2n+1)2n\,a_2\alpha_{2n-1}
+\frac{(2n+1)(2n)(2n-1)}{1\cdot2\cdot3}a_3\alpha_{2n-2}\ \&c. -\ \&c.,
\]
which, using our customary notation, will be of the form
\[
(0,2n+1)-(2n+1)(1,2n)+\frac{(2n+1)2n}{1\cdot2}(2,2n-1)\pm \&c.
+(-)^n\frac{(2n+1)(2n)(2n-1)\cdots(n+2)}{1\cdot2\cdot3\cdots n}(n,n+1).
\]
As a corollary to this proposition (which, as well as the proposition itself, will be needed for the purposes of the ensuing determination), taking any function of an even degree in $x,y$, $F(x,y)$, there will exist a combinant to $\frac{dF}{dx}$ and $\frac{dF}{dy}$, by virtue of what has been stated above, which will be
\NFolio{S}{560}Mr Cayley's well-known quadrinvariant to $F$; namely, if
\[
F=a_0x^{2n}+2na_1x^{2n-1}y+\cdots+a_{2n}y^{2n},
\]
this will be
\[
a_0a_{2n}-2na_1a_{2n-1}+\frac{2n(2n-1)}2a_2a_{2n-2}+\cdots
+\frac12(-)^n\frac{2n(2n-1)\cdots(n+1)}{1\cdot2\cdots n}a_n^2.
\]

The proposition itself is easily proved; first, the expression $T$ being expressed entirely in terms of quantities of the form $(r,s)$ remains unaltered for linear substitutions impressed upon the forms $f$ and $\phi$; it remains then only to show that $T$ satisfies the differential equations to $T$ treated as a mere invariant, namely
\[
\left\{
\begin{array}{l}
\displaystyle a_0\dfrac{d}{da_1}+2a_1\dfrac{d}{da_2}+3a_2\dfrac{d}{da_3}+\cdots+(2n+1)a_{2n}\dfrac{d}{da_{2n+1}}\\[0.6em]
\displaystyle {}+\alpha_0\dfrac{d}{d\alpha_1}+2\alpha_1\dfrac{d}{d\alpha_2}+3\alpha_2\dfrac{d}{d\alpha_3}+\cdots+(2n+1)\alpha_{2n}\dfrac{d}{d\alpha_{2n+1}}
\end{array}
\right\}T=0,
\]
and
\[
\left\{
\begin{array}{l}
\displaystyle a_{2n+1}\dfrac{d}{da_{2n}}+2a_{2n}\dfrac{d}{da_{2n-1}}+\cdots+(2n+1)a_1\dfrac{d}{da_0}\\[0.6em]
\displaystyle {}+\alpha_{2n+1}\dfrac{d}{d\alpha_{2n}}+2\alpha_{2n}\dfrac{d}{d\alpha_{2n-1}}+\cdots+(2n+1)\alpha_1\dfrac{d}{d\alpha_0}
\end{array}
\right\}T=0.
\]
From the hemihedral symmetry of $T$, which only changes its sign when the order of the coefficients in $f$ and $\phi$ is simultaneously reversed, it is obvious that one of these equations cannot be satisfied without the other being so too. Looking then exclusively at the first of them, we see that this is satisfied by virtue of the equations
\[
\left\{a_0\frac{d}{da_1}+(2n+1)\alpha_{2n}\frac{d}{d\alpha_{2n+1}}\right\}T=0,
\]
\[
\left\{2a_1\frac{d}{da_2}+2n\alpha_{2n-1}\frac{d}{d\alpha_{2n}}\right\}T=0,
\]
\[
\begin{array}{c}\makebox[20em]{\dotfill}\\\makebox[20em]{\dotfill}\end{array}
\]
\[
\left\{(2n+1)a_{2n}\frac{d}{da_{2n+1}}+\alpha_0\frac{d}{d\alpha_1}\right\}T=0.
\]
Hence then the differential equations to $T$ being satisfied proves that it is an invariant, and, as above observed, its form shows upon its face that it is a combinant.

Precisely in the same way it may be demonstrated, that to two functions each of the same even degree $2m$ as
\[
a_0x^{2m}+2ma_1x^{2m-1}y+\frac{2m(2m-1)}2a_2x^{2m-2}y^2+\cdots+a_{2m}y^{2m},
\]
\NFolio{S}{561}and
\[
\alpha_0x^{2m}+2m\alpha_1x^{2m-1}y+\frac{2m(2m-1)}2\alpha_2x^{2m-2}y^2+\cdots+\alpha_{2m}y^{2m},
\]
there will be a quantity
\[
G=a_0\alpha_{2m}-2ma_1\alpha_{2m-1}+\frac{2m(2m-1)}2a_2\alpha_{2m-2}\pm \&c.-2m\alpha_1a_{2m-1}+\alpha_0a_{2m},
\]
which, although not a combinant, will satisfy the differential equations necessary to prove it to be an ordinary invariant to the two given functions.

Art.~68. Now let us consider the three forms, $f,\phi$ and the subsidiary form $\Omega$, where
\[
f=a_0x^m+ma_1x^{m-1}y+\cdots+a_my^m,
\]
\[
\phi=b_0x^m+mb_1x^{m-1}y+\cdots+b_my^m,
\]
\[
\Omega=u_1y^{m-1}-(m-1)u_2y^{m-2}x\pm\&c.+(-)^{m-1}u_mx^{m-1},
\]
where $u_1,u_2\ldots u_m$ are to be treated as constants.

 Make
\[
E_{2i+1}f=\frac{1}{m(m-1)\ldots(m-2i)}\left(\xi\frac{d}{dx}+\eta\frac{d}{dy}\right)^{2i+1}f,
\]
\[
E_{2i+1}\phi=\frac{1}{m(m-1)\ldots(m-2i)}\left(\xi\frac{d}{dx}+\eta\frac{d}{dy}\right)^{2i+1}\phi,
\]
$i$ being any integer such that $2i+1$ does not exceed $m$, and now consider $E_{2i+1}f,E_{2i+1}\phi$ as two functions of the degree $2i+1$ in $\xi,\eta$ ($x$ and $y$ being regarded as constants); and by virtue of the formula in the last article, form $T_i$, the lineo-linear combinant of $E_{2i+1}f$ and $E_{2i+1}\phi$; $T_i$ will then be lineo-linear in respect to the coefficients in $f$ and $\phi$, and of the degree $2\{m-(2i+1)\}$ in respect to $x$ and $y$. Again, let
\[
E_{2i}\Omega=\frac{1}{m(m-1)\ldots(m-2i+1)}\left(\xi\frac{d}{dx}+\eta\frac{d}{dy}\right)^{2i}\Omega.
\]
$E_{2i}\Omega$ treated as a function of $\xi$ and $\eta$ of the degree $2i$ will furnish a quadrinvariant $Q_i$ of the degree $2(m-1-2i)$ in respect of $x$ and $y$, and quadratic in respect of the system $u_1,u_2\ldots u_m$. We have thus two forms, $T_i$ and $Q_i$, each of the same even degree $2\{m-(2i+1)\}$ in respect of $x,y$. Forming between these the lineo-linear invariant $G_i$, $G_i$ will be a function lineo-linear in respect of the coefficients of $f$ and $\phi$, and quadratic in respect of the system $u_1,u_2\ldots u_m$. Moreover, $G_i$ will (by the general principle of successive concomitance) be an invariant in respect to the system $f,\phi,\Omega$, and combinantive in respect to $f$ and $\phi$. Thus then $G_i$ for all admissible values of $i$ will belong to the family of forms to which the Bezoutiant is to be referred.

It requires to be noticed, that when $i$ is taken zero, so that $T_i$ and $G_i$ are of the degree $2(m-1)$, $E_{2i}$ for this case must be taken equal to $\Omega^2$, which
\NFolio{S}{562}evidently fulfils the required conditions of being of the degree $2(m-1)$ in $(x,y)$, and quadratic in respect of the coefficients of $\Omega$. If, now, $m$ be even, we may take for $2i+1$ successively all the odd numbers from 1 to $(m-1)$ inclusively, and there will be $\frac12m$ forms $G_i$; when $m$ is odd we may take for $2i+1$ successively all the odd numbers from 1 to $m$, and the number of forms of $G_i$ will be $\frac12(m+1)$. It should be observed, that when $m$ is odd and $2i+1=m$, $T_i$ will become identical with the lineo-linear combinant to $f$ and $\phi$, and $Q_i$ with the quadrinvariant to $\Omega$; and no power of $x$ or $y$ will enter into either, so that $G_m$ will become simply $T_m\times Q_m$. I am now able to enunciate the proposition, that $G_0,G_1\ldots G_{\frac{m}{2}-1}$, when $m$ is even, and $G_0,G_1\ldots G_{\frac{m-1}{2}}$, when $m$ is odd, form the constituent scale of forms, of which the Bezoutiant and all other lineo-linear quadratic functions of $m$ variables, which are combinants of the system $f,\phi$, will be numerically-linear functions. I propose to term the members of this scale Co-bezoutiants.

As regards the present memoir, I shall content myself with exhibiting a partial verification of this law as regards the connection of the Bezoutiant with the $G$ scale of Co-bezoutiants, and a complete determination of the numerical multipliers which express this connection for the cases comprised between $m=2$ and $m=6$ taken inclusively. It is impossible to predict for what ulterior purposes in the development of the Calculus of Invariants these numbers may or may not be required, and it seems to me desirable that a commencement of a table containing them should be made and placed on record. The remaining pages of this memoir will accordingly be devoted to the ascertainment of them.

The theory of the Bezoutoid being included within that of the Bezoutiant, need not hereafter call for any special attention; I may merely notice that the Bezoutoid to a function of the degree $m$ will be a numerico-linear function of $\frac12(m-3)$ of the $G$'s if $m$ be odd, and $\frac12(m-4)$ of the $G$'s if $m$ be even.

It will be more convenient hereafter to denote the $G$'s as $G_1,G_3,G_5$ respectively, in lieu of $G_0,G_1,G_2,\&c.$, and to continue at the same time to give to the $T$'s and $Q$'s the same subscripts as the corresponding $G$'s.

Art.~69. Firstly. Suppose $m=2$,
\[
f=ax^2+2bxy+cy^2,
\qquad
\phi=\alpha x^2+2\beta xy+\gamma y^2,
\qquad
\Omega=u_1y-u_2x.
\]
\NFolio{S}{563}Then
\[
E_1f=(ax+by)\xi+(bx+cy)\eta,
\]
\[
E_1\phi=(\alpha x+\beta y)\xi+(\beta x+\gamma y)\eta,
\]
\[
\begin{aligned}
T_1&=(ax+by)(\beta x+\gamma y)-(bx+cy)(\alpha x+\beta y)\\
&=(a\beta-b\alpha)x^2+(a\gamma-c\alpha)xy+(b\gamma-c\beta)y^2,
\end{aligned}
\]
\[
Q_1=\Omega^2=u_1^2y^2-2u_1u_2xy+u_2^2x^2,
\]
and therefore
\[
G_1=(a\beta-b\alpha)u_1^2+(a\gamma-c\alpha)u_1u_2+(b\gamma-c\beta)u_2^2.
\]

Let us now form in the usual manner the Bezoutiant to $f,\phi$; this is the quadratic function which corresponds to the matrix
\[
\left.\begin{array}{cc}
(2a\beta-2b\alpha),&(a\gamma-c\alpha)\\
(a\gamma-c\alpha),&(2b\gamma-2c\beta)
\end{array}\right\},
\]
that is
\[
\frac12B=(a\beta-b\alpha)u_1^2+(a\gamma-c\alpha)u_1u_2+(b\gamma-c\beta)u_2^2=G_1\quad\hbox{or}\quad B=2G_1.
\]

Secondly. Suppose $m=3$.
\[
f=ax^3+3bx^2y+3cxy^2+dy^3,
\]
\[
\phi=\alpha x^3+3\beta x^2y+3\gamma xy^2+\delta y^3,
\]
\[
\Omega=u_1y^2-2u_2yx+u_3x^2.
\]
We have then
\[
E_1f=(ax^2+2bxy+cy^2)\xi+(bx^2+2cxy+dy^2)\eta,
\]
\[
E_1\phi=(\alpha x^2+2\beta xy+\gamma y^2)\xi+(\beta x^2+2\gamma xy+\delta y^2)\eta,
\]
\[
\begin{aligned}
T_1&=(ax^2+2bxy+cy^2)(\beta x^2+2\gamma xy+\delta y^2)\\
&\quad-(bx^2+2cxy+dy^2)(\alpha x^2+2\beta xy+\gamma y^2)\\
&=(a\beta-b\alpha)x^4+2(a\gamma-c\alpha)x^3y+
\{3(b\gamma-c\beta)+(a\delta-d\alpha)\}x^2y^2\\
&\quad+2(b\delta-d\beta)xy^3+(c\delta-d\gamma)y^4,
\end{aligned}
\]
\[
Q_1=\Omega^2=u_1^2y^4-4u_1u_2y^3x+(4u_2^2+2u_1u_3)y^2x^2-4u_2u_3yx^3+u_3^2x^4.
\]
Supplying for facility of computation the reciprocals of the binomial coefficients to the index 4, namely
\[
1,\quad -\frac14,\quad \frac16,\quad -\frac14,\quad 1,
\]
we obtain
\[
\begin{aligned}
G_1&=(a\beta-b\alpha)u_1^2+2(a\gamma-c\alpha)u_1u_2
+\left\{2(b\gamma-c\beta)+\frac23(a\delta-d\alpha)\right\}u_2^2\\
&\quad+\{(b\gamma-c\beta)+\frac13(a\delta-d\alpha)\}u_1u_3+2(b\delta-d\beta)u_2u_3+(c\delta-d\gamma)u_3^2.
\end{aligned}
\]

It will here and henceforth be more useful to employ $[r,s]$ to denote, not the difference of the cross products of the $(r+1)$th and $(s+1)$th \emph{entire} coefficients in $f$ and $\phi$, but the difference of the cross products of these
\NFolio{S}{564}coefficients divided each by its appropriate binomial coefficient. We may then write
\[
\begin{aligned}
G_1&=[0,1]u_1^2+2[0,2]u_1u_2+([1,2]+\tfrac13[0,3])u_1u_3
+(2[1,2]+\tfrac23[0,3])u_2^2\\
&\quad+2[1,3]u_2u_3+[2,3]u_3^2.
\end{aligned}
\]

Again,
\[
G_3=\{(a\delta-d\alpha)-3(b\gamma-c\beta)\}(u_1u_3-u_2^2)
=([0,3]-3[1,2])u_1u_3-([0,3]-3[1,2])u_2^2.
\]

Hence
\[
G_1-\frac13G_3=[0,1]u_1^2+2[0,2]u_1u_2+2[1,2]u_1u_3+([0,3]+[1,2])u_2^2+2[1,3]u_2u_3+[2,3]u_2^2\Sic{194}.
\]
But, again, the Bezoutiant of $f,\phi$ corresponds to the matrix
\[
\begin{array}{ccc}
3[0,1],&3[0,2],&[0,3],\\
3[0,2],&[0,3]+9[1,2],&3[1,3],\\
{}[0,3],&3[1,3],&[3,4]\Sic{195}.
\end{array}
\]
Hence summing the sinister bands to form the coefficients, we have
\[
B=3[0,1]u_1^2+6[0,2]u_1^2u_2\Sic{196}+(3[0,3]+9[1,2])u_2^2+6[1,3]u_2u_3+[2,3]u_3^2=3G_1-G_3.
\]

Thirdly. Suppose $m=4$,
\[
f=ax^4+4bx^3y+6cx^2y^2+4dxy^3+ey^4,
\]
\[
\phi=\alpha x^4+4\beta x^3y+6\gamma x^2y^2+4\delta xy^3+\epsilon y^4,
\]
\[
\Omega=u_1y^3-3u_2y^2x+3u_3yx^2-u_4x^3.
\]
Then
\[
E_3f=(ax+by)\xi^3+3(bx+cy)\xi^2\eta+3(cx+dy)\xi\eta^2+(dx+ey)\eta^3,
\]
therefore
\[
\begin{aligned}
T_3&=\{(ax+by)(\delta x+\epsilon y)-(\alpha x+\beta y)(dx+ey)\}\\
&\quad-3\{(bx+cy)(\gamma x+\delta y)-(\beta x+\gamma y)(cx+dy)\}\\
&=([0,3]-3[1,2])x^2+([0,4]-2[1,3])xy+([1,4]-3[2,3])y^2
\end{aligned}
\]
and
\[
\begin{aligned}
Q_3&=(u_1y-u_2x)(u_3y-u_4x)-(u_2y-u_3x)^2\\
&=(u_1u_3-u_2^2)y^2-(u_1u_4-u_2u_3)xy+(u_2u_4-u_3^2)x^2.
\end{aligned}
\]
Hence supplying the binomial reciprocals
\[
1,\quad -\frac12,\quad 1,
\]
we have
\[
G_3=([0,3]-3[1,2])(u_1u_3-u_2^2)+\frac12([0,4]-2[1,3])(u_1u_4-u_2u_3)
+([1,4]-3[2,3])(u_2u_4-u_3^2).
\]
\NFolio{S}{565}Again,
\[
\begin{aligned}
T_1&=(ax^3+3bx^2y+3cxy^2+dy^3)(\beta x^3+3\gamma x^2y+3\delta xy^2+\epsilon y^3)\\
&\quad-(\alpha x^3+3\beta x^2y+3\gamma xy^2+\delta y^3)(bx^3+3cx^2y+3dxy^2+ey^3)\\
&=[0,1]x^6+3[0,2]x^5y+(3[0,3]+6[1,2])x^4y^2+([0,4]+8[1,3])x^3y^3\\
&\quad+(3[1,4]+6[2,3])x^2y^4+3[2,4]xy^5+[3,4]y^6,
\end{aligned}
\]
and
\[
\begin{aligned}
Q_1=\Omega^2&=u_1^2y^6-6u_1u_2y^5x+(9u_2^2+6u_1u_3)y^4x^2-(2u_1u_4+18u_2u_3)x^3y^3\\
&\quad+(9u_3^2+6u_2u_4)y^2x^4-6u_3u_4yx^5+u_4^2x^6.
\end{aligned}
\]
Hence, supplying the reciprocal binomial coefficients,
\[
1,\quad -\frac16,\quad +\frac1{15},\quad -\frac1{20},\quad \frac1{15},\quad -\frac16,\quad 1,
\]
we find
\[
\begin{aligned}
G_1&=[0,1]u_1^2+3[0,2]u_1u_2+\left(\frac15[0,3]+\frac25[1,2]\right)(9u_2^2+6u_1u_3)\\
&\quad+\left(\frac1{10}[0,4]+\frac8{10}[1,3]\right)(u_1u_4+9u_2u_3)\\
&\quad+\left(\frac15[1,4]+\frac25[2,3]\right)(9u_3^2+6u_2u_4)+3[2,4]u_3u_4+[3,4]u_4^2.
\end{aligned}
\]
Now the Bezoutic square, taking account of the binomial factors in $f$ and $\phi$, may be written under the form
\[
\begin{array}{cccc}
4[0,1],&6[0,2],&4[0,3],&[0,4],\\
6[0,2],&\left[\begin{matrix}4[0,3]\\+24[1,2]
\end{matrix}\right],&\left[\begin{matrix}[0,4]\\+16[1,3]
\end{matrix}\right],&4[1,4],\\
4[0,3],&\left[\begin{matrix}[0,4]\\+16[1,3]
\end{matrix}\right],&\left[\begin{matrix}[1,4]\\+24[2,3]
\end{matrix}\right],&6[2,4],\\
{}[0,4],&4[1,4],&6[2,4],&[3,4].
\end{array}
\]
Hence the Bezoutiant $B$ becomes
\[
\begin{aligned}
&4[0,1]u_1^2+12[0,2]u_1u_2+(4[0,3]+24[1,2])u_2^2+2[0,4]u_1u_4\\
&\quad+(2[0,4]+32[1,3])u_2u_3+8[1,4]u_2u_4+([1,4]+24[2,3]\Sic{197})u_3^2\\
&\quad+12[2,4]u_3u_4+[3,4]u_4^2.
\end{aligned}
\]
And we ought to have $B=cG_1+eG_3$, to satisfy which equation we must manifestly have $c=4$; to find $e$, compare the coefficients of $u_2^2$, this gives
\[
4[0,3]+24[1,2]=\frac{36}{5}[0,3]+\frac{72}{5}[1,2]+e(3[1,2]-[0,3]);
\]
accordingly we ought to be able to satisfy the two equations
\[
\frac{36}{5}-e=4,
\qquad
\frac{72}{5}+3e=24,
\]
each of which accordingly we find is satisfied by the equality $e=\frac{16}{5}$.

 Substituting in the equation for $B$ above written, we thus obtain
\[
B=4G_1+\frac{16}{5}G_3,
\]
which will be found to be identically true.

\NFolio{S}{566}Art.~70. We may now see our way to a more concise mode of obtaining the numerical coefficients, by which they may in fact be computed and verified with comparatively little labour, connecting the Bezoutiant with the Co-bezoutiant forms of the constituent scale. It will not fail to have been remarked, that throughout the preceding determinations I have presumed the truth of the formula, which admits of an immediate verification, that for all values of $m$ and $\omega$ we have the identical equation
\[
\left(\xi\frac{d}{dx}+\eta\frac{d}{dy}\right)^\omega
\left\{c_0x^m+mc_1x^{m-1}y+\frac12m(m-1)c_2x^{m-2}y^2+\cdots+mc_{m-1}xy^{m-1}+c_my^m\right\}
\]
\[
=m(m-1)\cdots(m-\omega+1)\left\{L_0\xi^\omega+\omega L_1\xi^{\omega-1}\eta+\frac12\omega(\omega-1)L_2\xi^{\omega-2}\eta^2+\cdots+L_\omega\eta^\omega\right\},
\]
where
\[
\left.\begin{aligned}
 L_0&=c_0x^{m-\omega}+(m-\omega)c_1x^{m-\omega-1}y+(m-\omega)\frac{m-\omega-1}{2}c_2x^{m-\omega-2}y^2+\cdots+c_{m-\omega}y^m\\
L_1&=c_1x^{m-\omega}+(m-\omega)c_2x^{m-\omega-1}y+(m-\omega)\frac{m-\omega-1}{2}c_2x^{m-\omega-2}y^2+\cdots+c_{m-\omega+1}y^m\\
&\makebox[25em]{\dotfill}\\
&\makebox[25em]{\dotfill}\\
L_\omega&=c_\omega x^{m-\omega}+(m-\omega)c_{\omega+1}x^{m-\omega-1}y+(m-\omega)\frac{m-\omega-1}{2}c_2x^{m-\omega-2}y^2+\cdots+c_my^m.
\end{aligned}\right\}\Sic{198}
\]
Let us now proceed to determine by an abridged method the linear relations corresponding to the cases of $m=5,m=6$, and first for $m=5$.

Let
\[
f=ax^5+5bx^4y+10cx^3y^2+10dx^2y^3+5exy^4+hy^5,
\]
\[
\phi=\alpha x^5+5\beta x^4y+10\gamma x^3y^2+10\delta x^2y^3+5\epsilon xy^4+\eta y^5,
\]
\[
\Omega=u_1y^4-4u_2y^3x+6u_3y^2x^2-4u_4yx^3+u_5x^4.
\]
In forming $G_5,G_3,G_1$, let us confine our attention to the terms $u_1^2,u_1u_3,u_1u_4$.

 A comparison of the coefficients of these with those in the Bezoutiant $(B)$ will be sufficient for assigning the three numerical quantities which connect $B$ with $G_1,G_3,G_5$. I omit $u_1u_2$, because $G_1$ is the only one of the $G$'s for any value of $m$ which contains $u_1^2$ or $u_1u_2$, and in $G_1$ the terms containing $u_1^2$ and $u_1u_2$ are
\[
[0,1]u_1^2+(m-1)[0,2]u_1u_2,
\]
and the corresponding part of the Bezoutiant is
\[
m[0,1]u_1^2+m(m-1)[0,2]u_1u_2;
\]
so that if we write
\[
B=c_1G_1+c_3G_3+c_5G_5+\&c.,
\]
the two terms $u_1^2$ and $u_1u_2$ will only enable us to form one equation with the $c$'s, namely, $c_1=m$. Again, instead of considering the entire coefficients
\NFolio{S}{567}of $u_1u_3$ and $u_1u_4$, it will be sufficient to take a single argument of either of these coefficients (in the forms to be compared), as for instance $[0,3]$ and $[1,3]$. Then $c_1$ being known, $c_3,c_5$ will be determined; but for the purposes of verification I shall furthermore compute the whole of the coefficient of $u_1u_5$.

Accordingly, calculating the $G$ system in reverse order, we have
\[
\begin{aligned}
G_5&=\{[0,5]-5[1,4]+10[2,3]\}\{u_1u_5-4u_2u_4+3u_3^2\}\\
&=\{[0,5]-5[1,4]+10[2,3]\}u_1u_5+\cdots,
\end{aligned}
\]
\[
E_3f=(ax^2+2bxy+cy^2)\xi^3+3(bx^2+2cxy+dy^2)\xi^2\eta
+3(cx^2+2dxy+ey^2)\xi\eta^2+(dx^2+2exy+fy^2)\eta^3\Sic{199}
\]
\[
E_3\phi=\&c.\ \&c.;
\]
therefore
\[
\begin{aligned}
T_3&=\{(ax^2+2bxy+cy^2)(\delta x^2+2\epsilon xy+\eta y^2)-(\alpha x^2+2\beta xy+\gamma y^2)(dx^2+2exy+hy^2)\}\\
&\quad-3\{(bx^2+2cxy+dy^2)(\gamma x^2+2\delta xy+\epsilon y^2)-(\beta x^2+2\gamma xy+\delta y^2)(cx^2+2dxy+ey^2)\}\\
&=([0,3]-3[1,2])x^4+(2[0,4]+\cdots)x^3y+\{[0,5]+[1,4]-8[2,3]\}x^2y^2+\&c.
\end{aligned}
\]
The number $-8$ results from the calculation $1-3(4-1)=-8$.

 Again,
\[
E_2\Omega=(u_1y^2-2u_2yx+u_3x^2)\xi^2-2(u_2y^2-2u_3yx+u_4x^2)\xi\eta+(u_3y^2-2u_4yx+u_5x^2)\eta^2,
\]
therefore
\[
\begin{aligned}
Q_3&=(u_1y^2-2u_2yx+u_3x^2)(u_3y^2-2u_4yx+u_5x^2)\\
&\quad-(u_2y^2-2u_3yx+u_4x^2)^2\\
&=u_1u_3y^4-2u_1u_4y^3x+u_1u_5y^2x^2+\&c.,
\end{aligned}
\]
all the terms and parts of terms unexpressed being free of $u_1$, and therefore not necessary for our purpose. Hence supplying the reciprocal factors
\[
1,\quad -\frac14,\quad \frac16,\quad\cdots,
\]
we have
\[
G_3=[0,3]u_1u_3+([0,4]+)u_1u_4+\frac16\{[0,5]+[1,4]+[2,3]\}\Sic{200}u_1u_5+\&c.
\]
Again, expressing $E_1f$ and $E_1\phi$ in the usual way, we obtain
\[
\begin{aligned}
T_1&=(ax^4+4bx^3y+6cx^2y^2+4dxy^3+ey^4)(\beta x^4+4\gamma x^3y+6\delta x^2y^2+4\epsilon xy^3+\eta y^4)\\
&\quad-(\alpha x^4+4\beta x^3y+6\gamma x^2y^2+4\delta xy^3+\epsilon y^4)(bx^4+4cx^3y+6dx^2y^2+4exy^3+hy^4)\\
&=[0,1]x^8+4[0,2]x^7y+(6[0,3]+)x^6y^2+(4[0,4]+)x^5y^3\\
&\quad+([0,5]+15[1,4]+20[2,3])x^4y^4+\&c.
\end{aligned}
\]
(where it may be observed that the numbers 15 and 20 in the coefficient of $x^4y^4$ arise from the quantities $4^2-1,6^2-4^2$).

\NFolio{S}{568}Again,
\[
Q_1=\Omega^2=u_1^2x^8\Sic{201}+8u_1u_2x^7y+12u_1u_3x^6y^2-8u_1u_4x^5y^3+2u_1u_5x^4y^4+\&c.
\]
Hence supplying the multipliers
\[
1,\quad -\frac18,\quad \frac1{28},\quad -\frac1{56},\quad +\frac1{70},\quad \&c.
\]
we have
\[
G_1=[0,1]u_1^2+4[0,2]u_1u_2+\frac{18}{7}[0,3]u_1u_3+\frac{4}{7}[0,4]u_1u_4
+\frac1{35}([0,5]+15[1,4]+20[2,3])u_1u_5.
\]

Again, the Bezoutiant
\[
B=5[0,1]u_1^2+2\cdot10[0,2]u_1u_2+2\cdot10[0,3]u_1u_3+2\cdot5[0,4]u_1u_4+2[0,5]u_1u_5+\&c.
\]
Accordingly, if we write $B=c_1G_1+c_3G_3+c_5G_5$, we have, as above remarked, $c_1=5$; and to determine $c_3,c_5$, we have, by comparing the coefficients of $u_1u_3,u_1u_4$ in $B,G_1,G_3,G_5$,
\[
20=\frac{90}{7}+c_3
\qquad
10=\frac{20}{7}+c_3.
\]
These two equations, then, as it turns out, are not independent, but are satisfied simultaneously by
\[
c_3=\frac{50}{7}.
\]
Finally, equating the coefficients of the several arguments in $u_1u_5$, we have
\[
0=5\times\frac1{35}+\frac{50}{7}\times\frac16+c_5\Sic{202}\quad\hbox{from the argument }[0,5],
\]
\[
0=5\times\frac{15}{35}+\frac{50}{7}\times\frac16+5c_5\Sic{203}\quad\hbox{from the argument }[1,4],
\]
\[
0=5\times\frac{20}{35}+\frac{50}{7}\times\frac86\Sic{204}+10c_5\quad\hbox{from the argument }[2,3].
\]
The first of which equations gives
\[
c_5=2-\frac17-\frac{25}{21}=\frac{14}{21}=\frac23;
\]
the second gives
\[
c_5=\frac37+\frac5{21}=\frac23,
\]
and the third gives
\[
c_5=\frac{20}{21}+\frac27=\frac23\Sic{205}.
\]
We have thus abundantly verified the accuracy of the calculation, and there results the relation
\[
B=5G_1+\frac{50}{7}G_3+\frac23G_5.
\]
Lastly, let $m=6$,
\[
f=ax^6+6bx^5y+15cx^4y^2+20dx^3y^3+15ex^2y^4+6hxy^5+ly^6,
\]
\[
\phi=\alpha x^6+6\beta x^5y+15\gamma x^4y^2+20\delta x^3y^3+15\epsilon x^2y^4+6\eta xy^5+\lambda y^6,
\]
\[
\Omega=u_1y^5-5u_2y^4x+10u_3y^3x^2-10u_4y^2x^3+5u_5yx^4-u_6x^5.
\]

\NFolio{S}{569}I shall here confine myself to the determination of a single argument in each of the terms $u_1^2,u_1u_2,u_1u_3,u_1u_4,u_1u_5,u_1u_6$; this will be ample for the purpose of verification, as the equation to be assigned is of the form
\[
B=c_1G_1+c_3G_3+c_5G_5.
\]
The arguments which I select as the most simple, will be those expressed by the symbols $(0,1),(0,2),(0,3),(0,4),(0,5),(0,6)$ respectively; then we have
\[
T_5=(ax+by)(\eta x+\lambda y)\mp \&c.-(hx+ly)(\alpha x+\beta y)
=([0,5]+\cdots)x^2+([0,6]+\cdots)xy+(\cdots)y^2,
\]
\[
Q_5=(u_1y-u_2x)(u_5y-u_6x)\mp \&c.=(u_1u_5+\cdots)y^2-(u_1u_6+\cdots)yx+(\cdots)x^2.
\]

Hence supplying the binomial reciprocals
\[
1,\quad -\frac12,\quad 1,
\]
\[
G_5=([0,5]+\cdots)u_1u_5+\frac12([0,6]+\cdots)u_1u_6+\&c.
\]

Again,
\[
T_3=(ax^3+\cdots)(\delta x^3+3\epsilon x^2y+3\eta xy^2+\lambda y^3)\mp \&c.
-(dx^3+3ex^2y+3hxy^2+ly^3)(\alpha x^3+\cdots)
\]
\[
=([0,3]+\cdots)x^6+(3[0,4]+\cdots)x^5y+(3[0,5]+\cdots)x^4y^2+([0,6]+\cdots)x^3y^3+\&c.
\]
\[
\begin{aligned}
Q_3&=(u_1y^3\mp\&c.)(u_3y^3\mp3u_4y^2+3u_57x^2-u_6x^3)\Sic{206}-\&c.\\
&=(u_1u_3+\cdots)y^6-(3u_1u_4+\cdots)y^5x+(3u_1u_5+\cdots)y^4x^2-(u_1u_6+\cdots)y^3x^3+\&c.,
\end{aligned}
\]
and the reciprocal binomial multipliers will be
\[
1,\quad -\frac16,\quad +\frac1{15},\quad -\frac1{20},\quad \&c.
\]
Hence
\[
G_3=[0,3]u_1u_3+\frac32[0,4]u_1u_4+\frac35[0,5]u_1u_5+\frac1{20}[0,6]u_1u_6\ \&c.\ \&c.
\]
Finally,
\[
T_1=(ax^5+\&c.)(\beta x^5+5\gamma x^4y+10\delta x^3y^2+10\epsilon x^2y^3+5\eta xy^4+\lambda y^5)-\&c.
\]
\[
\begin{aligned}
&=([0,1]+\cdots)x^{10}+5([0,2]+\cdots)x^9y+(10[0,3]+\cdots)x^8y^2\\
&\quad+(10[0,4]+\cdots)x^7y^3+(5[0,5]+\cdots)x^6y^4+([0,6]+\cdots)x^5y^5+\&c.
\end{aligned}
\]
\[
\begin{aligned}
Q_1=\Omega^2={}&u_1^2y^{10}+(10u_1u_2+\cdots)y^9x+(20u_1u_3+\cdots)y^8x^2\\
&+(20u_1u_4+\cdots)y^7x^3+(10u_1u_5+\cdots)y^6x^4
+(2u_1u_6+\cdots)y^5x^5+\&c.;
\end{aligned}
\]
\NFolio{S}{570}and supplying the numerical series
\[
1,\quad -\frac1{10},\quad \frac1{45},\quad -\frac1{120},\quad \frac1{210},\quad -\frac1{252},\quad \&c.,
\]
we have
\[
G_1=[0,1]u_1^2+5[0,2]u_1u_2+\frac{40}{9}[0,3]u_1u_3+\frac53[0,4]u_1u_4
+\frac5{21}[0,5]u_1u_5+\frac1{126}[0,6]u_1u_6+\&c.
\]
Again, the Bezoutiant
\[
=6[0,1]u_1^2+30[0,2]u_1u_2+40[0,3]u_1u_3+30[0,4]u_1u_4+12[0,5]u_1u_5+2[0,6]u_1u_6+\&c.\ \&c.=B.
\]
Hence making
\[
B=c_1G_1+c_3G_3+c_5G_5,
\]
from $u_1^2$ and $u_1u_2$ we obtain respectively
\[
c_1=6,
\]
\[
5c_1=30;
\]
hence from $u_1u_3$ and $u_1u_4$ we obtain respectively
\[
\left.\begin{aligned}
\tfrac{240}{9}+c_3&=40\\
\tfrac{30}{3}+\tfrac32c_3&=30
\end{aligned}\right\}
\quad\hbox{or}\quad c_3=\frac{40}{3};
\]
hence from $u_1u_5$ and $u_1u_6$ we obtain respectively
\[
6\times\frac5{21}+\frac{40}{3}\,\frac35+c_5=12,\quad\hbox{that is}\quad c_5=12-8-\frac{10}{7}=\frac{18}{7},
\]
\[
6\times\frac1{126}+\frac{40}{3}\,\frac1{20}+\frac12c_5=2,\quad\hbox{that is}\quad \frac12c_5=2-\frac23-\frac1{21}=\frac97;
\]
hence
\[
c_5=\frac{18}{7},
\]
and the equation sought for is
\[
B=6G_1+\frac{40}{3}G_3+\frac{18}{7}G_5.
\]

Art.~71. The following table exhibits the relations between the Bezoutiant and the correspondent system of Co-bezoutiants for all values of $m$ between 1 and 6 under a synoptical form.
\[
\begin{array}{ll}
m=1,& B=G_1,\\[0.25em]
m=2,& B=2G_1,\\[0.25em]
m=3,& B=3G_1-G_3,\\[0.25em]
m=4,& B=4G_1+\frac{16}{5}G_3,\\[0.25em]
m=5,& B=5G_1+\frac{50}{7}G_3+\frac23G_5,\\[0.25em]
m=6,& B=6G_1+\frac{40}{3}G_2+\frac{18}{7}G_5\Sic{207}.
\end{array}
\]
\NFolio{S}{571}These series could if wanted be easily extended, and the calculation of the coefficients reduced to a mere mechanical procedure.

If we suppose $m$ to be $2i$ or $2i-1$, we have the equation
\[
B=c_1G_1+c_3G_3+\cdots+c_{2i-1}G_{2i-1},
\]
and it appears from the foregoing instances that the comparison of the coefficients, either of $u_1^2$, or of $u_1u_2$ on the two sides of the equation, will serve to give $c_1$ ($m$ being known), $c_3$ may be found by a comparison of the coefficients either of $u_1u_3$, or of $u_1u_4$, and so on for $c_5\ldots c_{2i-1}$; all the coefficients in the equation for $B$ above given, thus admitting of being found separately and successively and in two modes, so that there is a check at each step upon the correctness of the computations: the only exception to this last remark is (when $m$ is odd) for the last coefficient of which the above condensed method affords only a single determination. I need hardly add the remark, that in substituting $x^{m-1},x^{m-2}y,\ldots xy^{m-2},y^{m-1}$ in place of $u_1,u_2\ldots u_{m-1},u_m$ respectively, all the $G$'s become (to a numerical factor \emph{près}) identical with one another and with the Jacobian to the system $(f,\phi)$.

Art.~72. The foregoing theory took its origin (as will have been readily imagined) in meditations growing out of the celebrated theorem of M. Sturm. There appear to be several directions in which a development or extension of the subject matter of that theorem may be sought for. Thus a theory may be constructed relative to a single function of one or more variables, viewed in all cases as representing a geometrical locus. In the limiting case, when this locus becomes a system of points in a right line, we have the theorem of Sturm; generally the theory will be that of contours. Or, again, a theory may be formed in which the number of functions is always kept equal to that of the variables. We have then a theory of discrete points corresponding to roots, the number of real ones of which comprised within given limits it is the object of such theory to determine. M. Hermite, in a memoir recently presented to the French Institute, appears to have made a valuable addition to the Sturmian theory extended in this direction, to which the beautiful researches of M. Cauchy and the joint labours of MM. Liouville and Sturm, with reference to the disposition of the imaginary roots of equations appear to have led the way. Finally, the number of variables may be supposed to be arbitrarily increased, but made always inferior by a unit to the number of the functions in which they are contained, or which comes to the same thing, we may construct the theory of a system of homogeneous functions equal in number to the variables in them, which in its simplest case becomes the theory of Intercalations which has been here partially considered, and which (as has been shown) embraces (not as a particular case, but as an implied consequence and easily extricated result) the theorem of M. Sturm.

\Cen{\NFolio{S}{572}\emph{General and Concluding Supplement.}}

\Art{\Hebrewletter{'}}{}The expressions given in Art. $(n)$ for the partial quotients of the continued fraction represented by $\frac{\phi x}{fx}$, are restricted to the supposition of all these partial quotients (except the first) being linear in $x$; when the first partial quotient is linear the formula (B) of that article continues applicable on replacing $(D_i h_\theta)$ by 1. I was forcibly struck by the peculiarity of these formulæ not ceasing to be true in consequence of the first partial quotient being supposed non-linear; and reflecting upon this, I was soon led to perceive that all the partial quotients might be supposed to be arbitrary integral functions of $x$, and the formulæ would still continue to apply to any such of them as might happen to be linear, although, as it were, imbedded among a group of other non-linear partial quotients. From this it was but an easy step to perceive that the formulæ (A) and (B) must admit of extension to the representation of partial quotients of any form, and that the dimorphism of the representation of the linear partial quotients could only be a consequence of the equation in integers $u+\nu=1$ having two solutions $u=0,\nu=1$ and $u=1,\nu=0$. I now proceed to enunciate the very remarkable general theorem (or as it may perhaps not inappropriately be termed Algebraical Porism), by virtue of which any partial quotient of a given degree in $x$ belonging to an infinite continued fraction, all of whose partial quotients are algebraical functions of $x$, may be expressed to a constant factor \emph{près}, by means of the numerator and denominator (or if we please either one of these) of the convergent \emph{immediately} antecedent to and of the numerator and denominator of \emph{any} convergent \emph{not} antecedent to the partial quotient which is to be determined.

\Art{\Hebrewletter{b}}{}\emph{Theorem.} Let $Q_1,Q_2\ldots Q_i,Q_{i+1}\ldots Q_n,\&c.$ each of an arbitrary degree in $x$, be the $n$ first partial quotients of an algebraical continued fraction; let $Q_{i+1}$ be the partial quotient to be determined and of the given degree $\omega_{i+1}$; let
\[
\cfrac{1}{Q_1-\cfrac{1}{Q_2-\cfrac{1}{Q_3-\cdots\cfrac1{Q_i}}}}=\frac{\phi_i(x)}{f_i(x)},
\]
and
\[
\cfrac{1}{Q_1-\cfrac{1}{Q_2-\cfrac{1}{Q_3-\cfrac1{Q_i-\cfrac1{Q_{i+1}\cdots\cfrac1{Q_n}}}}}}\Sic{208}=\frac{\Phi(x)}{F(x)};
\]
let $u$ and $\nu$ be any couple of integers of the $\omega_{i+1}+1$ couples which satisfy the equation $\nu+u=\omega_{i+1}$; then, as usual, denoting the product of the differences of each of one set of terms from each of another set, by writing the former under the latter, and calling $\eta_1,\eta_2\ldots\eta_\mu$ the $\mu$ roots of $\Phi(x)$, and $h_1,h_2\ldots h_m$
\NFolio{S}{573}the $m$ roots of $F(x)$, ($\Phi$ and $F$ being supposed respectively of $\mu$ and $m$ dimensions in $x$), and forming the disjunctive equations
\[
\theta_1,\theta_2,\theta_3\ldots\theta_\mu=1,2,3\ldots\mu,
\]
\[
t_1,t_2,t_3\ldots t_m=1,2,3\ldots m,
\]
we have the following equation, wherein $\phi$ and $f$ are written for $\phi_i$ and $f_i$,
\[
\begin{aligned}
Q_{i+1}=K_{u,\nu}\times\Sigma\Biggl\{&(\phi\eta_{\theta_1}\phi\eta_{\theta_2}\ldots\phi\eta_{\theta_\nu})^2
\times(fh_{t_1}fh_{t_2}\ldots fh_{t_u})^2\\
&\times
\frac{\left[\begin{array}{cccc}
\eta_{\theta_1}&\eta_{\theta_2}&\ldots&\eta_{\theta_\nu}\\
h_{t_{u+1}}&h_{t_{u+2}}&\ldots&h_{t_m}
\end{array}\right]
\times
\left[\begin{array}{cccc}
h_{t_1}&h_{t_2}&\ldots&h_{t_u}\\
\eta_{\theta_{\nu+1}}&\eta_{\theta_{\nu+2}}&\ldots&\eta_{\theta_\mu}
\end{array}\right]}
{\left[\begin{array}{cccc}
\eta_{\theta_1}&\eta_{\theta_2}&\ldots&\eta_{\theta_\nu}\\
\eta_{\theta_{\nu+1}}&\eta_{\theta_{\nu+2}}&\ldots&\eta_{\theta_\mu}
\end{array}\right]
\times
\left[\begin{array}{cccc}
h_{t_1}&h_{t_2}&\ldots&h_{t_u}\\
h_{t_{u+1}}&h_{t_{u+2}}&\ldots&h_{t_m}
\end{array}\right]}\\
&\times\{(x-\eta_{\theta_1})(x-\eta_{\theta_2})\ldots(x-\eta_{\theta_\nu})\}
\{(x-h_{t_1})(x-h_{t_2})\ldots(x-h_{t_u})\}\Biggr\},
\end{aligned}
\]
and moreover the different values of $K_{u,\nu}$ depending upon the different modes of breaking up $\omega_{i+1}$ into two parts $u$ and $\nu$ are all (to a numerical factor \emph{près}) equal to one another. Thus then the theorem pointed at in Art. $(p)$ is discovered, and the way laid open (by an unexpected channel) for a complete discussion of the theory of the singular cases which may occur in the expansion of any rational algebraical fraction under the form of a continued fraction.

\Art{\Hebrewletter{g}}{}In the above expression, if we suppose $\omega_{i+1}=1$, we have $u=1$ and $\nu=0$, or $u=0$ and $\nu=1$, and remembering that
\[
\left[\begin{array}{cccc}h\\ \eta_1,&\eta_2&\ldots&\eta_\mu\end{array}\right]=\Phi h
\quad\hbox{and}\quad
\left[\begin{array}{cccc}\eta\\h_1,&h_2&\ldots&h_m\end{array}\right]=F\eta,
\]
\[
\left[\begin{array}{cccc}h_{t_1}\\h_{t_2},&h_{t_3}&\ldots&h_{t_m}\end{array}\right]=F'h_{t_1}
\quad\hbox{and}\quad
\left[\begin{array}{cccc}\eta_{\theta_1}\\\eta_{\theta_2},&\eta_{\theta_3}&\ldots&\eta_{\theta_\mu}\end{array}\right]=\Phi'\eta_{\theta_1},
\]
$Q_{i+1}$ becomes by virtue of the general formula representable under either of the equivalent forms
\[
K_{0,1}\Sigma\theta\left\{(\phi\eta_\theta)^2\frac{F\eta_\theta}{\Phi'\eta_\theta}(x-\eta_\theta)\right\}
\quad\hbox{and}\quad
K_{1,0}\Sigma t\left\{(fh_t)^2\frac{\Phi h_t}{F'h_t}(x-h_t)\right\},
\]
$K_{0,1}$ and $K_{1,0}$ being either equal, or differing only in the sign, agreeably to the formulæ (A) and (B).

\Art{\Hebrewletter{d}}{}It may be worth while to notice, that, although (of course) these formulæ and the general formulæ of Art. (\Hebrewletter{b}), when supposed converted into functions of $x$ and of the coefficients of $F$ and of $\Phi$ by the reduction, integration and summation of the symmetrical functions of the roots which enter into them remain universally valid, and subject to no cases of exception,
\NFolio{S}{574}yet antecedently to these processes being performed the formulæ as they stand may become illusory when any relations of equality exist between the roots of $\Phi$ \emph{inter se}, or between the roots of $F$ \emph{inter se}. Thus in the case before us, if $\Phi$ have equal roots the formula commencing with $K_{0,1}$ is illusory, and if $F$ have equal roots the other of the two formulæ becomes illusory.

Let us take the second of these and suppose that $F(x)$ has $k_1$ roots $c_1$, $k_2$ roots $c_2\ldots k_p$ roots $c_p$, we may pass to the actual case from any case where the roots are infinitesimally near to the actual roots of $F(x)$, and all infinitesimally different from one another. Moreover the choice of the infinitesimal variations being arbitrary, let the $k_1$ roots $c_1$ be replaced by a group of roots
\[
c_1+\delta,\quad c_1+\delta\rho_1,\quad c_1+\delta\rho_1^2\ldots c_1+\delta\rho_1^{k_1-1},
\]
where $\rho_1$ is a prime root of the equation $\rho_1^{k_1}=0$\Sic{209}, and $\delta$ is an infinitesimal quantity, and suppose each of the other groups to be varied in an analogous manner. Then it may easily be shown from this that the second of the formulæ in question will become
\[
K_{10}\sum_{t=1}^{p}k_t\frac{\left(\frac{d}{dc}\right)^{k-1}\{(f c_t)^2(\Phi c_t)(x-c_t)\}}
{\left(\frac{d}{dc_t}\right)^kFc_t},
\]
and similarly, the twin formula becomes
\[
K_{01}\sum_{\theta=1}^{\pi}\kappa_\theta
\frac{\left(\frac{d}{d\gamma}\right)^{\kappa-1}\{(\phi\gamma_\theta)^2(F\gamma_\theta)(x-\gamma_\theta)\}}
{\left(\frac{d}{d\gamma_\theta}\right)^\kappa\Phi\gamma_\theta}\Sic{210}.\footnotemark
\]
\footnotetext{For in general if $\rho$ is a prime root of the equation $\rho^\omega=1$, and if $fx$ have $\omega$ roots all equal to $c$ and $\psi x$ is any other function of $x$ and if $\delta$ is an infinitesimal quantity, then rejecting all powers of $\delta$ higher than the $(\omega-1)$th degree,
\[
\frac{\psi(c+\delta)}{f'(c+\delta)}+\frac{\psi(c+\rho\delta)}{f'(c+\rho\delta)}+\frac{\psi(c+\rho^2\delta)}{f'(c+\rho^2\delta)}+\cdots+\frac{\psi(c+\rho^{\omega-1}\delta)}{f'(c+\rho^{\omega-1}\delta)}
\]
\[
=\frac{1}{\left(\frac{d}{dc}\right)^\omega fc\,\delta^{\omega-1}}\{\psi(c+\delta)+\rho\psi(c+\rho\delta)+\rho^2\psi(c+\rho^2\delta)+\cdots+\rho^{\omega-1}\psi(c+\rho^{\omega-1}\delta)\}
\]
\[
=\frac{\left(\frac{d}{dc}\right)^{\omega-1}\psi c\,\omega\delta^{\omega-1}}
{\left(\frac{d}{dc}\right)^\omega fc\,\delta^{\omega-1}}
=\omega\frac{\left(\frac{d}{dc}\right)^{\omega-1}\psi c}{\left(\frac{d}{dc}\right)^\omega fc}.
\]}
Corresponding modifications will admit of being made by aid of a like method in the general formulæ of Art. (\Hebrewletter{b}) upon a similar supposition as to equalities springing up between the roots of $fx$ \emph{per se} and of $\phi(x)$ \emph{per se}, or between the roots of $fx$ and $\phi x$ \emph{inter se}.

\Art{\Hebrewletter{h}}{\NFolio{S}{575}}If in Art. (\Hebrewletter{b}) we take $i=0$, the formula for $Q_{i+1}$ will become
\[
Q_1=K_{u,\nu}
\frac{
\left[\begin{array}{cccc}\eta_{\theta_1}&\eta_{\theta_2}&\ldots&\eta_{\theta_\nu}\\h_{t_{u+1}}&h_{t_{u+2}}&\ldots&h_{t_m}\end{array}\right]
\times
\left[\begin{array}{cccc}h_{t_1}&h_{t_2}&\ldots&h_{t_u}\\\eta_{\theta_{\nu+1}}&\eta_{\theta_{\nu+2}}&\ldots&\eta_{\theta_\mu}\end{array}\right]}
{
\left[\begin{array}{cccc}\eta_{\theta_1}&\eta_{\theta_2}&\ldots&\eta_{\theta_\nu}\\\eta_{\theta_{\nu+1}}&\eta_{\theta_{\nu+2}}&\ldots&\eta_{\theta_\mu}\end{array}\right]
\times
\left[\begin{array}{cccc}h_{t_1}&h_{t_2}&\ldots&h_{t_u}\\h_{t_{u+1}}&h_{t_{u+2}}&\ldots&h_{t_m}\end{array}\right]}
\]
\[
\times\{(x-\eta_{\theta_1})\cdots(x-\eta_{\theta_\nu})\}\{(x-h_{t_1})\cdots(x-h_{t_u})\},
\]
$u$ and $\nu$ being any two integers whose sum is $\omega_1$, which is identical (as it ought to be) with the expression virtually contained in the formulæ of Section II. for the syzygetic multiplier of $\Phi(x)$ in the syzygetic equation connecting $Fx$ and $\Phi x$ with their first residue when $\Phi x$ is supposed to be $\omega_1$ dimensions in $x$ lower than $Fx$ identical, \emph{videlicet}, in other words, with the integer part of the algebraical fraction
\[
\frac{F(x)}{\Phi(x)}.
\]

\Art{\Hebrewletter{w}}{}When $\Phi(x)=F'(x)$,
\[
\frac{\Phi(h_1),\Phi(h_2)\ldots\Phi(h_{\omega_{i+1}})}{\begin{bmatrix}h_1&h_2&\ldots&h_{\omega_{i+1}}\\h_{1+\omega_{i+1}}&h_{2+\omega_{i+1}}&\ldots&h_m\end{bmatrix}}
\]
becomes identical with
\[
(-)^{\frac12(\omega_{i+1}-1)\omega_{i+1}}\zeta(h_1,h_2\ldots h_{\omega_{i+1}}),
\]
and we may consequently (using an extreme term in the forms in the polymorphic scale of forms representing $Q_{i+1}$), write
\[
\begin{aligned}
Q_{i+1}=(-)^{\frac12(\omega_{i+1}-1)\omega_{i+1}}K_{0,\omega_{i+1}}
\Sigma&\zeta(h_1,h_2\ldots h_{\omega_{i+1}})(f_i h_1)^2(f_i h_2)^2\ldots\\
&(f_i h_{\omega_{i+1}})^2(x-h_1)(x-h_2)\ldots(x-h_{\omega_{i+1}}).
\end{aligned}
\]

\Art{\Hebrewletter{z}}{}The following observations will serve to complete the theory of the singular cases in the expansion of an algebraical continued fraction.

Preserving the notation of Art. (\Hebrewletter{b}), let
\[
\sigma_i=m-(\omega_1+\omega_2+\cdots+\omega_{i-1}+1).
\]
Then (calling the roots of $Fx$, $h_1,h_2\ldots h_m$) the $(i)$th simplified residue to $\frac{\Phi x}{Fx}$, in accordance with the general formulæ for the residues in the second section (for greater simplicity selecting an extreme term of the polymorphic scale), will be represented by
\[
\Sigma\frac{\Phi h_1,\Phi h_2,\Phi h_3\ldots\Phi h_{\sigma_i}}
{\left[\begin{array}{cccc}h_1&h_2&h_3&\ldots h_{\sigma_i}\\h_{1+\sigma_i}&h_{2+\sigma_i}&h_{3+\sigma_i}&\ldots h_m\end{array}\right]}
(x-h_1)(x-h_2)(x-h_3)\ldots(x-h_{\sigma_i}),
\]
which will be of the form $L_ix^{\sigma_i-\omega_i+1}+\&c.$, all the terms containing higher powers of $x$ vanishing by the coefficients becoming zero. If in the above expression we should use $\sigma'_i$ in lieu of $\sigma_i$, where $\sigma'_i$ is $\sigma_i$ diminished by any integer inferior to $\omega_i$, we should get other forms of the same residue, but
\NFolio{S}{576}these will all be of higher dimensions in the roots or coefficients than the one just given, and in fact the forms thus obtained corresponding to the values $\sigma_i,\sigma_i-1,\sigma_i-2\ldots\sigma_i-\omega_i+1$ substituted for $\sigma_i$ in succession, would, by aid of the relations of condition between the coefficients of $\Phi x$ and $Fx$ implied in the value of $\omega_i$, admit of being exhibited as a scale in which each form would be an exact algebraical product of the form which precedes it, multiplied by a function of the coefficients, and did space permit thereof it would be perfectly easy to give the forms of these multiplicators. But I pass on to the representation of what is more material, namely, the form of the complete residue in the case supposed, merely observing (as an \emph{obiter dictum}) that the existence of each singular partial quotient (meaning thereby a quotient non-linear in $x$) only affects the form of the single simplified residue in immediate connexion with itself, and not at all the form of the other residues antecedent or subsequent to that one.

\Art{\Hebrewletter{.h}}{}Let the $i$th simplified residue be called $R_i$ and the corresponding complete residue $[R_i]$, then applying a method similar to the method given in Section I., we shall find that
\[
(-)^{?}[R_i]=\frac{L_{i-2}^{\omega_{i-1}+1}L_{i-4}^{\omega_{i-4}+1}\ \&c.}
{L_{i-1}^{\omega_{i-1}+1}L_{i-3}^{\omega_{i-3}+1}\ \&c.}\Sic{211}R_i,
\]
$L_i$ representing the leading coefficient in the $i$th simplified residue, and the sign of interrogation $(?)$ denoting some function of $\omega_1,\omega_2\ldots\omega_i$ (possibly a constant) remaining to be determined. And reverting to Art. (\Hebrewletter{b}), the quantity that would be called $K_{0,\omega_i}$ according to the notation employed in the formulæ expressing $Q_{i+1}$ in that article, will (abstraction being made of the algebraical sign and using for greater brevity $(\iota),(\iota-1),\&c.$ to express $1+\omega_i,1+\omega_{i-1},\&c.$) come to be represented by
\[
\frac{L_{i-1}^{(\iota-1)}}{L_i^{(\iota)}}\,
\frac{L_{i-3}^{4(\iota-3)}L_{i-5}^{4(\iota-5)}\ \&c.}
{L_{i-2}^{4(\iota-2)}L_{i-4}^{4(\iota-4)}\ \&c.},
\]
a similar convention being supposed to be made respecting the numerator and denominator of each convergent as was made respecting them in the particular case treated of in Art. $(f)$, page [502].

\Art{\Hebrewletter{.t}}{}I will merely add a very few words in generalization of the method of limiting the roots of $fx$ given in the Supplement to the fourth Section. As an inferior limit to $fx$ is identical with a superior limit to $f(-x)$, we may confine our attention to superior limits alone. Suppose then that
\[
\frac{\phi x}{fx}=\cfrac1{Q_1-\cfrac1{Q_2-\cdots\cfrac1{Q_i-\cfrac1{Q'_1-\cfrac1{Q'_2-\cdots\cfrac1{Q'_{i'}\cdots\cfrac1{(Q)_1-\cfrac1{(Q)_2-\cdots\cfrac1{(Q)_{(i)}}}}}}}}}},
\]
\NFolio{S}{577}where the partial quotients $Q$ are each of any arbitrary degree in $x$, and have all one algebraical sign in the coefficients of the highest powers of $x$ from $Q_1$ to $Q_i$, and all the same sign (contrary to the former), in the coefficients of the highest powers of $x$ from $Q'_i$\Sic{212} to $Q'_{i'}$, and so on alternately, then firstly a superior limit to the superior limits of the cumulants $[Q_1,Q_2\ldots Q_i]$, $[Q'_1,Q'_2\ldots Q'_{i'}],\ldots [(Q)_1,(Q)_2\ldots (Q)_{(i)}]$ will be a superior limit to $fx$, so that it remains only to give a rule for finding a superior limit to a cumulant $[Q_1,Q_2,Q_3\ldots Q_i]$, which, secondly, is to be found by making
\[
Q_1-M_1=0,\quad Q_2-M_2=0,\quad Q_3-M_3=0\ldots Q_i-M_i=0,
\]
where
\[
M_1=\mu_1,\quad M_2=\mu_2+\frac1{\mu_1},\quad M_3=\mu_3+\frac1{\mu_2}\ldots M_i=\frac1{\mu_{i-1}},
\]
$\mu_1,\mu_2\ldots\mu_{i-1}$ being any quantities entirely independent and arbitrary except in regard to their being all of the same sign as the leading coefficients in the elements $Q_1,Q_2\ldots Q_i$.

We may then find $L_1,L_2\ldots L_i$ any superior limits to the roots of $x$ in these $i$ equations respectively; $L$, the greatest of these, will be a superior limit to the proposed cumulant $[Q_1,Q_2\ldots Q_i]$; and it may be observed that $M_1,M_2\ldots M_i$ are the general values which satisfy the equation
\[
M_1-\cfrac1{M_2-\cfrac1{M_3-\cdots\cfrac1{M_i}}}=0,
\]
subject to the condition that for all values of $e$
\[
\cfrac1{M_e-\cfrac1{M_{e-1}-\cfrac1{M_{e-2}-\cdots\cfrac1{M_1}}}}
\]
shall have a given invariable sign. The first part of the process, as just shown, consists in separating the type of the total cumulant which represents $fx$ into partial types, the point for each fracture of the total type being marked by a change of sign in the elements of the type for the value $x=+\infty$; it is easily seen therefore from this, that if $\frac{\Phi x}{Fx}$ is the generatrix of the cumulant in question, the number of such fractures (that is, the number one less than the number of partial cumulants) will be the number of changes of algebraical sign in the signaletic series, consisting of the leading coefficients in $Fx$ and in each of the odd-placed complete residues respectively, together with the number of changes of sign in the signaletic series, consisting of the leading coefficients in $\Phi x$ and in each of the even-placed complete residues respectively.

The syzygetic theory of two algebraical functions, and the allied theory of algebraical continued fractions with their principal applications, may, I think, now be said to be completely made out, as well for the singular cases as for the general hypothesis.

\Art{\Hebrewletter{y}}{\NFolio{S}{578}}I will conclude with observing that the theory within developed gives the means of transforming (explicitly and without the aid of symmetrical functions) into an algebraical continued fraction, any given sum of algebraical fractions of the form
\[
\frac{c_1}{x-h_1}+\frac{c_2}{x-h_2}+\frac{c_3}{x-h_3}+\cdots+\frac{c_n}{x-h_n},
\]
where each $c$ and $h$ is supposed known. For let the above sum be called $\frac{\Phi x}{Fx}$, then if $h_\theta,c_\theta$ be used to denote any pair of corresponding terms of the $h$ series and the $c$ series, we have
\[
\frac{\Phi h_\theta}{F'h_\theta}=c_\theta,
\]
as is well known and easily proved. Again, if $D_i x$ represent the simplified denominator of the $i$th convergent to the continued fraction equal to $\frac{\Phi x}{Fx}$ which is to be found, say
\[
\cfrac1{(A_1x+B_1)-\cfrac1{(A_2x+B_2)-\cdots\cfrac1{(A_nx+B_n)}}},
\]
we have
\[
\begin{aligned}
D_i x&=\Sigma\frac{\Phi h_1,\Phi h_2\ldots\Phi h_i}{\left|\begin{array}{cccc}h_1,&h_2&\ldots&h_i\\ h_{i+1},&h_{i+2}&\ldots&h_n\end{array}\right|}(x-h_1)(x-h_2)\ldots(x-h_i)\\
&=\Sigma(-)^{i\frac{(i-1)}{2}}\frac{\zeta(h_1,h_2\ldots h_i)\Phi h_1,\Phi h_2\ldots\Phi h_i}{F'h_1F'h_2\ldots F'h_i}(x-h_1)(x-h_2)\ldots(x-h_i)\\
&=(-)^{i\frac{i-1}{2}}\Sigma\{c_1c_2\ldots c_i\zeta(h_1,h_2\ldots h_i)(x-h_1)(x-h_2)\ldots(x-h_i)\}.
\end{aligned}
\]

Therefore
\[
\begin{aligned}
(D_i h_1)^2&=\{\Sigma(c_2c_3\ldots c_{i+1})\zeta(h_2,h_3\ldots h_{i+1})(h_1-h_2)(h_1-h_3)\ldots(h_1-h_{i+1})\}^2\\
&=\{\Sigma(c_2c_3\ldots c_{i+1})\zeta^{\frac12}(h_1,h_2\ldots h_{i+1})\zeta^{\frac12}(h_2,h_3\ldots h_{i+1})\}^2;
\end{aligned}
\]
and the simplified $(i+1)$th quotient, that is, the value of $A_{i+1}x+B_{i+1}$, when divested of the allotrious factor, has been proved to be equal to
\[
\Sigma(D_i h_1)^2\frac{\Phi h_1}{F'h_1}(x-h_1);
\]
it is therefore now known as a rational and \emph{integral} function of $x;h_1,h_2\ldots h_n;c_1,c_2\ldots c_n$. The allotrious factor itself is made up of the product of squares of quantities all of the same form as the leading coefficient in $D_i x$, which, from what has been shown above, is seen to be equal to
\[
(-)^{\frac{i-1}{2}}\Sic{213}\Sigma\{(c_1c_2\ldots c_i)\zeta(h_1,h_2\ldots h_i)\}.
\]
Hence each term in the continued fraction
\[
\cfrac1{(A_1x+B_1)-\cfrac1{(A_2x+B_2)-\cdots\cfrac1{(A_nx+B_n)}}},
\]
\NFolio{S}{579}which is to be made equal to
\[
\frac{c_1}{x-h_1}+\frac{c_2}{x-h_2}+\cdots+\frac{c_n}{x-h_n},
\]
is completely assigned in terms of $x$ and the given quantities $c$ and $h$.

\Art{\Hebrewletter{k}}{}The number of effective intercalations between the roots of $\Phi x,Fx$ is easily seen to be equal to the excess of the number of positive real numerators over the number of negative real numerators in the partial fractions of which $\frac{\Phi x}{Fx}$ is the sum, and hence we see \emph{à priori}, as an obvious consequence of a simple extension of the reasoning in Art.~47, that the inertia of the quadratic function
\[
\Sigma\left\{c_\theta\left(u_1+h_\theta u_2+h_\theta^2u_3+\cdots+h_\theta^{n-1}u_n\right)^2\frac1{x-h_\theta}\right\},
\]
where $c_\theta=\frac{\Phi h_\theta}{F'h_\theta}$, will represent the value of the index in question. So too we may see that the formulæ given for the residues to $fx,f'x$ in Art.~46 continue to apply to the residues $Fx,\Phi x$. That is to say, these residues when divided out by $Fx$ will be respectively represented by the successive principal coaxal determinants to the matrix
\[
\begin{matrix}
S_0,&S_1,&S_2&\ldots&S_{m-1},\\
S_1,&S_2,&S_3&\ldots&S_m,\\
S_2,&S_3,&S_4&\ldots&S_{m+1},\\
\multicolumn{5}{c}{\dotfill}\\
\multicolumn{5}{c}{\dotfill}\\
S_{m-1},&S_m,&S_{m+1}&\ldots&S_{2m-2},
\end{matrix}
\]
where in general
\[
S_r=\frac{c_1}{x-h_1}h_1^r+\frac{c_2}{x-h_2}h_2^r+\cdots+\frac{c_n}{x-h_n}h_n^r,
\]
and using the same matrix as above written with $S'$ substituted for $S$, where in general
\[
S'_r=c_1(x-h_1)h_1^r+c_2(x-h_2)h_2^r+\cdots+c_n(x-h_n)h_n^r,
\]
the successive principal coaxal determinants of the new matrix represent the successive denominators to the convergents of the continued fraction which expresses $\frac{\Phi x}{Fx}$.

The expression for the numerators to the convergents may also, there is no doubt, be obtained by some simple modification (dependent on introducing the quantities $c_1,c_2\ldots c_n$) of the formula in Art.~41, p.~[492].

I annex, more with the hope of suggesting than (in all instances) of conveying a full conception of the force of the definitions, a Glossary, or rather a Repertory of the principal terms of art employed in the preceding pages, which might otherwise be apt to occasion some difficulty to persons unfamiliar with the subject.

\Cen{\NFolio{S}{580}\scshape Glossary of new or unusual Terms, or of Terms used in a new or unusual sense, in the preceding Memoir.}

\emph{Allotrious.}---The allotrious factor to a residue or quotient in the process of common measure applied to two algebraical functions is the constant factor of which such residue or quotient must be divested in order to become an integral and irreducible function.

\emph{Apocopated.}---Applied to a type in the Theory of Cumulants, denotes a type the final or initial element of which has been taken away. If both are taken away, the type is said to be doubly apocopated.

\emph{Bezoutic.}---For definition of Primary and Secondary Bezoutics see first Section. \emph{Bezoutiant} to two functions, each of degree $n$, is a homogeneous quadratic invariantive function of $n$ variables, the form of which serves to assign the index of the scale of the effective intercalations of the real roots of the two given functions.

\emph{Bezoutoid.}---The Bezoutiant to two homogeneous functions obtained by differentiation from one homogeneous function of two variables. The Bezoutoid to a given function of $m$ dimensions in the variables is accordingly a quadratic function of $(m-1)$ variables, the form of which is sufficient for determining the number of real roots in the given function.

\emph{Characteristic.}---The employment of this word has been avoided in the preceding memoir; but as it contains an idea of capital importance in analysis, and especially in all inquiries of the kind here treated of, I subjoin the definition of its meaning. The characteristic of a simple condition of any kind is the rational integral function (in its lowest terms) whose evanescence necessarily and universally implies and is implied by the satisfaction of such condition. A simple condition has always a single characteristic, abstraction being made of the algebraical sign, which remains indeterminate. In like manner, a multiple condition, or a system of conditions, will have for its characteristic a plexus of rational integral functions, whose evanescence necessarily and universally implies and is implied by the satisfaction of such multiple condition or system of conditions. The number of functions in the characteristic plexus will however in general greatly exceed the index of the multiplicity of the conditions, and need not always be a unique system. There are however exceptions to this: thus the duplex condition, that a biquadratic function of $x$ shall contain a cubic factor, or that a curve of the third degree shall have a cusp, will each be definitely characterized by a plexus of two functions, and no more.

The spirit of the higher analysis resides, and is to be sought for, in the \emph{logic} of characteristics.

\emph{Co-bezoutiant.}---Any homogeneous quadratic function similar in form and in its property of invariance to the Bezoutiant.

\NFolio{S}{581}\emph{Cogredient and Contragredient.}---A system of variables is cogredient to another system when it is subject to undergo simultaneously therewith linear substitutions of a like kind, and contragredient when it is subject to undergo linear substitutions simultaneously therewith but of a contrary kind.

\emph{Combinant.}---A function of the quantities appearing in a given set of functions which remains unaltered as well for linear substitutions impressed upon the variables as for linear combinations of the functions themselves.

\emph{Concomitant.}---\emph{Nomen generalissimum} for a form invariantively connected with a given form or system of forms.

\emph{Conjunctive.}---A syzygetic function of a given set of functions. Any function which universally, and \emph{subject to no cases of exception}, vanishes when a certain number of other functions all vanish together must be a conjunctive (that is a syzygetic function), or a root of a conjunctive of such functions. But if its vanishing is subject to cases of exception, then all that can be predicated of it is that it is \emph{syzygetically related} to such functions, but it may, and usually does happen, that it will be syzygetically related to them in more than one way.

\emph{Contravariant.}---A function which stands in the same relation to the primitive function from which it is derived as any of its linear transforms to an inversely derived transform of its primitive.

\emph{Covariant.}---A function which stands in the same relation to the primitive function from which it is derived as any of its linear transforms to a similarly derived transform of its primitive.

\emph{Cumulant.}---The denominator of the simple algebraical fraction which expresses the value of an improper continued fraction. See \emph{Type}, infra.

\emph{Determinant.}---This word is used throughout in the single sense, after which it denotes the alternate or hemihedral function the vanishing of which is the condition of the possibility of the coexistence of a system of a certain number of homogeneous linear equations of as many variables.

\emph{Dialytic.}---If there be a system of functions containing in each term different combinations of the powers of the variables in number equal to the number of the functions, a resultant may be formed from these functions by, as it were, \emph{dissolving} the relations which connect together the different combinations of the powers of the variables, and treating them as simple independent quantities linearly involved in the functions. The resultant so formed is called the Dialytic Resultant of the functions supposed; and any method by which the elimination between two or more equations can be made to depend on the formation of such a resultant is called a dialytic method of elimination. In such method accordingly the process of elimination between equations of a higher degree than the first is always reduced to a question of elimination between equations which are of the first degree only.

\emph{Discriminant.}---The resultant of the $n$ differential coefficients of a homogeneous function of $n$ variables. See \emph{Resultant}, infra.

\NFolio{S}{582}\emph{Disjunctive.}---A disjunctive equation is a relation between two sets of quantities such that each one of either set is equal according to some unspecified order of connexion with some one of the other set.

\emph{Effective} scale of intercalations is the series of the real roots of two functions of $x$ written in order of magnitude after repeated processes of removing pairs of roots belonging to either the same function (when not separated by roots of the other function): the roots of the two functions follow each other alternately.

\emph{Effluent.}---From every homogeneous function of any number $i$ of variables of the degree $mm'$, where $m,m'$ are any two integers, may be formed (as shown in the Calculus of Forms, Section II.) a covariantive function of the degree $m$ and of $\mu$ variables, where $\mu$ is the number of permutations that can be obtained by dividing $m'$ into $i$ parts (zeros admissible), in which all the coefficients are numerical multiples of the given coefficients; covariants so formed may be termed effluents of their primitive. An example of this occurs in the footnote to Section V., where the quantity there called $Q$ is a quadratic effluent of the Jacobian.

\emph{Element.}---A simple component of the type to a cumulant. See \emph{Cumulant}, supra.

\emph{Emanant.}---The result of operating any number of times (suppose $i$ times) upon a given homogeneous function of any number of variables $x,y,z\ldots t$ with the operative symbol
\[
\left(x'\frac{d}{dx}+y'\frac{d}{dy}+z'\frac{d}{dz}+\cdots+t'\frac{d}{dt}\right),
\]
is called the $i$th emanant of the function operated upon. Every emanant is a covariant to its primitive, the new variables $x',y',z'\ldots t'$ being cogredient with the variables $x,y,z\ldots t$ with which they are respectively associated. $E_{2i+i}f,E_{2i+i}\phi$\Sic{214}, page [561], are emanants of $f$ and $\phi$. The process of emanation is one of incessant occurrence in the theory of invariants. When the order of the emanant is the same as the degree of the function (supposed to be rational and integral) from which the emanant proceeds, the form of the original function is reproduced in the final emanant, the names only of the variables being changed.

\emph{Endoscopic, Exoscopic.}---When the coefficients of the functions concerned in any investigation are regarded as integral indecomposable monads, the method is called exoscopic, and endoscopic when the coefficients are treated with reference to their internal constitution as composed of roots or other elements.

In addition to the examples in the footnote to Section I., these words have a marked and most important application in the theory of Invariants, especially of two variables.

\emph{Form.}---Any function may be regarded as an \emph{opus operatum}; the matter operated upon being the variables, and the substance of the operations being the form, which resides in the function as the soul in the body. A form is always common to an infinity of functions, but for greater brevity may be and frequently is called by the name of some specified function in which it is contained.

\NFolio{S}{583}\emph{Fundamental.}---The fundamental scale of a system of Invariants or Concomitants is a set of the same, whereof every other is a Rational Integral Function.

\emph{Hessian} or \emph{Hessean}, named after Dr Otto Hesse, of Königsberg (the worthy pupil of his illustrious master, Jacobi, but who, to the scandal of the mathematical world, remains still without a Chair in the University which he adorns with his presence and his name), is the Jacobian to the differential coefficients of a homogeneous function of any number of variables. It is to a Jacobian what a Bezoutoid is to a Bezoutiant, or a Discriminant to a Resultant.

\emph{Hyperdeterminants.}---See Memoir of Mr Cayley, \emph{Cambridge and Dublin Mathematical Journal}, May 1845, and \emph{Crelle's Journal} of about the same date.

\emph{Improper} continued fraction is a continued fraction differing only from an ordinary one in the circumstance of negative signs being substituted for positive signs to connect the terms.

\emph{Inertia.}---The unchangeable number of integers in the excess of positive over negative signs which adheres to a quadratic form expressed as the sum of positive and negative squares, notwithstanding any real linear transformations impressed upon such form.

\emph{Intercalations.}---The theory of intercalations is the theory of the relative distribution of the real roots, or point-roots, of two or more equations, but in this theory the number of roots mutually interposed is to be taken only with reference to the number 2 as a modulus.

\emph{Invariance.}---The property (under prescribed or implied conditions) of remaining invariable.

\emph{Invariant.}---A function of the coefficients of one or more forms which remains unaltered when these undergo suitable linear transformations.

\emph{Inverse.}---The inverse to a given square matrix is formed by selecting in its turn each component of the given matrix, substituting unity in its place, making all the other components in the same line and column therewith zero, and finally writing the value of the determinant corresponding to the matrix thus modified in lieu of the selected component. If the determinant to the matrix be equal to unity, its second inverse, that is the inverse to its inverse, will be identical, term for term, with the original matrix.

\emph{Jacobian.}---The Jacobian to $n$ homogeneous functions of $n$ variables is the determinant represented by the symmetrical collocation in a square of the $n$ differential coefficients of each of the $n$ functions.

\emph{Kenotheme.}---A finite system of discrete points defined by one or more homogeneous equations in number one less than the number of variables contained therein.

\emph{Limiting Series.}---One set of quantities whose extreme values are exterior to the extreme values of a second set is set to limit the latter.

\emph{Matrix.}---A square or rectangular arrangement of terms in lines and columns.

\NFolio{S}{584}\emph{Minor Determinant.}---Any determinant retained represented by\Sic{215} a square group of terms arbitrarily chosen out of a matrix is a minor determinant thereto. The simple terms of the matrix are the last minors, and of course if the matrix is a square, it will itself in its totality represent a single complete determinant.

\emph{Monotheme.}---A line, or finite system of lines, defined by one or more homogeneous equations two less in number than the number of the variables contained therein.

\emph{Order.}---The orders of a homogeneous function are the linear functions of the variables the least in number by aid of which the function admits of being expressed.

\emph{Persymmetrical.}---A symmetrical matrix, in which all the terms in the diagonal bands transverse to the axis of symmetry are identical, is said to be persymmetrical. \emph{Example.} An addition table.

\emph{Quadrinvariant.}---An invariant of which the terms are quadratic functions of the coefficients of the primitive.

\emph{Relation} (simple and compound). Vide \emph{Substitution}, infra.

\emph{Resultant.}---The resultant of $n$ homogeneous general functions of $n$ variables is that function of their coefficients which, equated to zero, expresses in the simplest terms the condition of the possibility of their coexistence.

\emph{Rhizoristic.}---A rhizoristic series is a series of disconnected functions which serve to fix the number of real roots of a given function lying between any assigned limits.

\emph{Signaletic.}---A signaletic or \emph{Semaphoretic} series is a sequence of disjunctive terms, considered solely with reference to the algebraical signs of \emph{plus} and \emph{minus} which they respectively carry.

\emph{Singular.}---A proper algebraical function of a given degree, $n$, in one variable in its most general form, will, in respect to that variable, be of the $n$th degree in the denominator and the $(n-1)$th degree in the numerator, and will admit of being represented by a continued algebraical fraction of $n$ terms, all of them linear.

But for particular values of, or relations among, the coefficients entering into the given fraction this mode of representation fails, and the continued fraction, instead of consisting of linear terms $n$ in number, will consist of terms, some of them at least, non-linear, and fewer than $n$ in number. These then are the \emph{singular} cases (or cases of singularity) in the theory of the development of an algebraical fraction under the continued fraction form; and it will be seen that according to this definition the case of the development of any proper algebraical fraction in which the degree of the numerator is more than one unit below that of the denominator, belongs (strictly speaking) to the class of singular cases; and this view of the case supposed is perfectly correct and conformable to the analogies of the subject.

\NFolio{S}{585}\emph{Substitution} (linear, \emph{similar} or \emph{contrary}).---A linear substitution is said to be impressed upon a system of variables when each variable is replaced by a linear conjunctive of all the variables. The matrix formed by the coefficients of substitution arranged in regular order is called the Matrix of Substitution, and is of course a square. When two substitutions (impressed on two systems of variables) have the same matrix, they are said to be \emph{similar}, and \emph{contrary} when their matrices are contrary, that is mutually inverse to each other. When two systems of variables are supposed to be subject to the condition that their substitutions are always similar or always contrary, they are said to be related or in simple relation, the relation being of cogredience in the one case and of contragredience in the other.

When a linear substitution is impressed upon a system of independent variables, a corresponding linear substitution is necessarily impressed at the same time upon every complete system of homogeneous combinations (that is, products and powers and products of powers) of these variables, the matrix to which latter substitution will consist of terms which will be functions (depending upon the degree of the homogeneous combinations) of the terms of the matrix to the primitive substitution. This matrix may be termed a compound matrix, having the primitive matrix for its base.

If, now, two systems of independent variables are subject to be synchronously impressed with substitutions, the matrices to which (not being both of them simple matrices) have for their bases matrices which are either similar or contrary, these two systems will be said to be in \emph{compound relation} of cogredience in the one case, and of contragredience in the other.

\emph{Syrrhizoristic.}---A syrrhizoristic series is a series of disconnected functions which serve to determine the effective intercalations of the real roots of two functions lying between any assigned limits.

\emph{Syzygetic.}---A syzygetic function or conjunctive of a number of given rational integral functions is the sum of these affected respectively with arbitrary functional multipliers, which are termed the syzygetic multipliers. When a syzygetic function of a given set of functions can be made to vanish, they are said to be syzygetically related.

\emph{Transform.}---Equivalent to the French noun substantive ``\emph{transformée}.''

\emph{Type.}---The type of a cumulant is the series of the simple elements (or quotients), arranged in a fixed order, of which the cumulant is composed.

\emph{Umbral.}---The umbral notation is a notation according to which simple quantities are denoted by syllables, instead of by single letters (the composition of these syllables being governed by the mode in which the quantities which they express are obtained); and the single letters of such syllables are termed umbral quantities or \emph{umbræ}.

\emph{Weight.}---In this memoir (throughout the earlier sections) the weight of any quantity composed of the product of the coefficients of any given function or
\NFolio{S}{586}functions of $x$ is used to denote the number of roots of $x$ appertaining to the given function or functions which must be employed to express such quantity. More generally, when dealing with a system of homogeneous functions, the \emph{weight} of a quantity may be defined with respect to \emph{any selected variable} therein as the sum of the weights in respect to such variable of the several coefficients of which the quantity is composed (the weight of each several coefficient meaning the index of the power of the selected variable in that term of the given function or functions which is affected with such coefficient). These two definitions of \emph{weight} may be perfectly well reconciled with each other by understanding the weight of a quantity formed from the coefficients of a function or system of functions of $x$ to mean the weight, in respect \emph{to unity}, of such quantity when the given functions are treated as homogeneous functions of $x$ and 1.

\emph{Zeta.}---The symbol $\zeta$ (preceding a row of bracketed terms) is used to denote the product of the squared differences of the terms which it affects.

[\qquad]. A bracket of this form, when enclosing a superior and an inferior row of terms $m$ and $n$ in number respectively, indicates the $mn$ products of the differences obtained by subtracting each term in the second row from each term in the first row; when enclosing an arrangement of terms in a single line, it is used to denote the cumulant of which such an arrangement is the type.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{58}{1853}{On the Conditions Necessary and Sufficient to be Satisfied in order that a Function of any Number of Variables may be Linearly Equivalent to a Function of any Less Number of Variables}
\PaperTitle{\NFolio{S}{587}On the Conditions Necessary and Sufficient to be Satisfied in order that a Function of any Number of Variables may be Linearly Equivalent to a Function of any Less Number of Variables}\SourceLine{Philosophical Magazine, V. (1853), pp.~119--126}

In the \emph{Cambridge and Dublin Mathematical Journal} for November 1850, I defined an order as signifying any linear function of a given set of variables, and spoke of a general function of $n$ variables as losing $r$ orders when the relation between its coefficients is such that it is capable of being expressed as a function of $(n-r)$ orders only. It will be highly convenient to preserve the same nomenclature for the purposes of the present investigation.

Dr Otto Hesse, in a long memoir in \emph{Crelle's Journal}, the contents of which have been described to me\footnote{A distinguished mathematical friend in Paris communicated to me with great admiration Professor Hesse's result overnight. I ventured to affirm that, to one conversant with the calculus of forms, the problem could offer no manner of difficulty. An hour's quiet reflection in bed the following morning, or morning after, sufficed to disclose to me the true principle of the solution.}, but which I have not yet been able to procure, has given a rule for determining the analytical conditions for the loss of one order. I propose to give a more simple and comprehensive scheme of conditions than Professor Hesse appears to have discovered, applicable not to this case only, but to that of the loss of any number whatever of orders, and shall moreover show in what relation the substituted orders stand to the given variables.

Dr Hesse's rule had been previously stated by me in the 4th section of my Calculus of Forms (\emph{Cambridge and Dublin Mathematical Journal}, May 1852\footnote{\emph{Vide} Vol. \textsc{vii}. p.~187. ``When $U$ represents a pencil of three rays meeting in a point, $\frac{dS}{da}=0$, $\frac{dS}{db}=0$, \&c., and also therefore $T=0$'' ($S$ and $T$ being the two Aronholdian invariants of $U$, and $a,b,c$, \&c. the coefficients of $U$); ``also in place of this system may be substituted the system obtained \emph{by taking all the coefficients of the Hessian zero.}''}) as applicable to the case of a general function of the 3rd degree
\NFolio{S}{588}of three variables becoming the representative of three right lines diverging from the same point, which is the case of a cubic function of three variables becoming a function of two linear functions of these variables, that is to say, losing one order: this, perhaps, might have been noticed in the Professor's memoir. I gave also another rule for the same case; but the true fundamental scheme of conditions about to be set forth will be seen to embrace as mere corollaries all such and such-like rules, which in fact supply more or less arbitrary combinations of the conditions, rather than the naked conditions themselves in their simple form and absolute totality.

I shall call the function to be dealt with $U$, and shall consider $U$ to be a \emph{homogeneous}\footnote{It is a common error to regard homogeneity of expression as merely a means for satisfying the desire for symmetry; the ground of its application and utility in analysis lies, in fact, much deeper; it is essentially a \emph{method} and a \emph{power}.} rational function of $m$ dimensions in respect of $x_1,x_2\ldots x_n$, and shall inquire what are the conditions which must obtain when $U$ is capable of being expressed as a function of only $(n-r)$ orders, say $l_1,l_2\ldots l_{n-r}$, each of which is of course a homogeneous linear function of the given $n$ variables.

Let the term derivative of $U$ be understood to mean any result obtained by differentiating $U$ any number of times with respect to one or more of the variables $x_1,x_2\ldots x_n$. The first derivatives will be of $(m-1)$ dimensions, the second derivatives of $(m-2)$ dimensions, and so on; and finally, the $(m-1)$th derivatives will be homogeneous linear functions of $x_1,x_2\ldots x_n$. Suppose $U$ to be expressible as a function of $l_1,l_2\ldots l_{n-r}$. It is immediately obvious that the derivatives from the 1st to the $(m-1)$th inclusive will be all expressible as homogeneous functions of $l_1,l_2\ldots l_{n-r}$, and vanish when these vanish. But this statement is in substance pleonastic; for by means of Euler's well-known law, any derivative of $U$, say $K$, may be expressed (to a numerical factor \emph{près}) under the form of
\[
x_1\frac{dK}{dx_1}+x_2\frac{dK}{dx_2}+\cdots+x_n\frac{dK}{dx_n},
\]
and consequently, whenever the linear derivatives of $U$ vanish, all the upper derivatives of $U$, including $U$ itself, must vanish at the same time. The number of these linear derivatives, say $\nu$, will be the number of terms in a homogeneous function of $n$ variables of $(m-1)$ dimensions, that is to say,
\[
\frac{n(n-1)\ldots(n-m+2)}{1\cdot2\ldots(m-1)}\Sic{216}.
\]
Again, if all the $\nu$ linear derivatives vanish when the $(n-r)$ equations $l_1=0,l_2=0\ldots l_{n-r}=0$ are satisfied, $r$ being greater than zero, this can only happen by virtue of these $\nu$ derivatives being linear functions of $(n-r)$
\NFolio{S}{589}of them. Now, conversely, I shall prove, that if it be true that all the linear derivatives of $U$ are linear functions $(n-r)$ of them\Sic{217}, then $U$ may be expressed as a function of these $(n-r)$; and this rule, as will be immediately made apparent, will give the necessary and sufficient conditions for the loss of $r$ orders in the most simple and complete form by which they admit of being expressed. For the proof of the rule, only one additional remark has to be made in addition to that already made, of the vanishing of the linear derivatives necessarily implying the simultaneous evanescence of all the other derivatives; this additional remark being, that if the derivatives of any class, linear or otherwise, \emph{quâ} one set of variables, become all zero, the derivatives of the same class, \emph{quâ} any other set of variables linear functions of the first set and the same in number, will also become zero, for they are evidently expressible as linear functions of the first set.

Now let $d_1,d_2\ldots d_{n-r}$ be any $(n-r)$ linear derivatives of $U$, of which all the other of the $\nu$ derivatives of this class are linear functions, so that they vanish when these $(n-r)$ vanish, and let $U$ be expressed as a function of $(d_1,d_2\ldots d_{n-r}; x_1,x_2\ldots x_r)$. Then we may write
\[
U=\phi_{m,0}+\phi_{m-1,1}+\phi_{m-2,2}+\cdots+\phi_{1,m-1}+\phi_{0,m},
\]
where in general $\phi_{m-\epsilon,\epsilon}$ denotes a function homogeneous and of $m-\epsilon$ dimensions in respect to $d_1,d_2\ldots d_{n-r}$, and homogeneous and of $\epsilon$ dimensions in respect to $x_1,x_2\ldots x_r$. Now the linear derivatives of $U$ all vanish when $d_1=0,d_2=0\ldots d_{n-r}=0$ for all values of $x_1,x_2\ldots x_r$. Hence $U=0$ on the same supposition, and hence $\phi_{0,m}$ is similarly zero. Also the first derivatives of $U$, \emph{quâ} $d_1,d_2\ldots d_{n-r}$, must vanish on the same supposition. Hence $\phi_{1,m-1}$ is identically zero; and so by taking the 2nd, 3rd $\ldots$ up to the $(m-1)$th or linear derivatives of $U$ in respect to $d_1,d_2\ldots d_{n-r}$, we find successively $\phi_{2,m-2},\phi_{3,m-3}\ldots\phi_{m-1,1}$ each identically zero, and consequently
\[
U=\phi_{m,0}=\phi(d_1,d_2\ldots d_{n-r}),
\]
as was to be proved. To express the fact of the $\nu$ derivatives being linear functions of $(n-r)$ of them, form a rectangular matrix with the coefficients of the $\nu$ linear derivatives. This matrix will be $n$ terms in breadth and $\nu$ terms in depth. Let $r=1$: it is a direct consequence of the rule which has been established, that every full determinant consisting of a square $n$ terms by $n$ terms that can be formed out of this rectangular matrix must be zero: again, let $r=2$; all the first minors, that is to say, all the determinants composed of squares $(n-1)$ terms by $(n-1)$ terms, must be zero, and so in general a loss of $r$ orders will require that the $(r-1)$th minors shall all vanish; if $r=n$, the $(n-1)$th minors, that is the simple terms of the matrix which are all coefficients of $U$, must vanish, or in other words, when the function is of zero order all the coefficients vanish (an obvious truism).
\NFolio{S}{590}Thus, then, we see that the true rule for the loss of one order in a polynomial of any degree is precisely the same as the well-known rule for the loss of one order in a quadratic function; the speciality in the latter case consisting merely in the fact that $\nu$ being equal to $n$, the rectangular matrix becomes a square, and there is only one full determinant. Moreover, for any other value of $r$ the above rule coincides with that given by me some time back in the \emph{Philosophical Magazine} for the case of quadratic functions.

Professor Hesse's rule for finding conditions applicable to the loss of one order is, as I have already stated, a consequence of the more simple scheme of conditions above given. It consists in forming the determinant
\[
\left|\begin{array}{cccc}
\dfrac{d^2U}{dx_1^2}&\dfrac{d^2U}{dx_1dx_2}&\cdots&\dfrac{d^2U}{dx_1dx_n}\\[9pt]
\dfrac{d^2U}{dx_2dx_1}&\dfrac{d^2U}{dx_2dx_2}&\cdots&\dfrac{d^2U}{dx_2dx_n}\\[9pt]
\cdots&\cdots&\cdots&\cdots\\[9pt]
\dfrac{d^2U}{dx_ndx_1}&\dfrac{d^2U}{dx_ndx_2}&\cdots&\dfrac{d^2U}{dx_ndx_n}
\end{array}\right|,
\]
and equating the coefficients of this determinant fully developed separately to zero\footnote{A form capable of being so derived I have elsewhere termed (in compliment to M. Hesse) the Hessian of the function to which it appertains. This is the trivial name which is much needed on account of the frequent occurrence of the form, and has been adopted by Mr Salmon in his admirable treatise on the higher plane curves. In systematic nomenclature it would be termed the discriminant of the quadratic emanant, or more briefly, the quadremanative discriminant. I have discovered quite recently that the long sought for symmetrical, and by far the most easy practical process for discovering the number of the real roots of an equation, is contained in, and may be deduced immediately from, a certain transformation of its Hessian!}. The attachment of the Professor to this particular form of covariant (I use the language of the calculus of forms) is readily intelligible, seeing the admirable application which he has made of it to the canonization of the cubic function of three variables, but it is really foreign to the nature of the present question; the coefficients of this covariant may easily be shown to be merely the full determinants of the $n\times\nu$ rectangular matrix above described, or linear functions of these said determinants with numerical coefficients. Hence the ground of its applicability.

Returning to the rule of the matrix, if we suppose the number of variables to be two, and call the coefficients of $U$
\[
a_0,\quad na_1,\quad \frac12n(n-1)a_2\ldots a_n,
\]
our rectangle becomes
\[
\left|\begin{array}{cc}
a_0,&a_1\\
a_1,&a_2\\
a_2,&a_3\\
\cdots&\cdots\\
\cdots&\cdots\\
a_{n-1},&a_n
\end{array}\right|
\]
\NFolio{S}{591}and the conditions become
\[
\begin{gathered}
a_0a_2-a_1^2=0,\qquad a_0a_3-a_1a_2=0,\\
a_1a_3-a_2^2=0,\qquad\cdots\cdots\cdots\cdots\\
\cdots\cdots\cdots\cdots\qquad\cdots\cdots\cdots\cdots\\
a_{n-2}a_n-a_{n-1}^2=0,\qquad a_{n-3}a_n-a_{n-2}a_{n-1}=0,\quad \&c.,
\end{gathered}
\]
all of which equations are obviously true (when the function loses an order, that is to say, becomes a perfect power) and are satisfied (special cases excepted) when any $(n-1)$ independent equations out of the entire number obtain; so that the number of conditions implied in the property to be represented is in exact conformity with the number of independent equations derived from the matrix, that is equations which, when satisfied, will in general cause all the rest to be satisfied. This conformity manifests itself also in the case of a quadratic function of $n$ variables. But except in these two limiting (and, in an occult sense, reciprocal\footnote{There are frequent cases occurring in the calculus of forms of interchange between the degree of a function and the number of variables which it contains. Thus, to select a striking example (although one where the interchange is not exact), the theory of the real and imaginary roots or factors of a homogeneous function of two variables and of the $n$th degree may be shown to be immediately dependent upon the determination of the specific nature of a concomitant homogeneous function of the 2nd degree and of $(n-1)$ variables. For instance, if any ordinary algebraical equation of the 5th degree be given, a homogeneous quadratic function of four variables may be constructed, representing, consequently, a surface of the 2nd degree [the coefficients of which (as indeed is true whatever be the degree of the equation) will be quadratic functions of the coefficients of the given equation]; and such that, according as the surface so represented belongs to the class of (1), impossible surfaces; (2), the ellipsoid or hyperboloid of two sheets; (3), the hyperboloid of one sheet; the given equation will have 5, 3, or only 1 real root! Moreover, an equality between two of the roots of the equation will be denoted by the loss of one order in the associated quadratic function; and so many orders altogether will be lost as there are independent equalities existing between the roots. An entirely new light is thus thrown on M. Sturm's theorem; and the number of real and imaginary roots in an equation is for the first time made to depend upon the signs of functions symmetrically constructed in respect to the two ends of the equation, which has long been felt as a desideratum.}) cases of a function of two variables of the $n$th degree, or of the degree 2 and $n$ variables, this conformity in measure as the degree or number of variables rises, although it must substantially continue to exist, becomes, and in an accelerated degree, less and less apparent.

Thus, take the simple case of a cubic function of three variables, and let us confine ourselves to the consideration of the conditions which must be satisfied when it loses a single order. Let $U$ be written out at length,
\[
ax^3+by^3+cz^3+3hyz^2+3izx^2+3jxy^2+3h'y^2z+3i'z^2x+3j'x^2y+6mxyz.
\]
\NFolio{S}{592}The matrix formed out of the coefficients of the linear derivatives becomes
\[
\left|\begin{array}{ccc}
a,&j',&i\\
j,&b,&h'\\
i',&h,&c\\
m,&h',&h\\
i,&m,&i'\\
j',&j,&m
\end{array}\right|.
\]
Now by the homaloidal law, if the terms in this rectangle were all unlike, the number of full determinants (3 terms by 3 terms) whose evanescence (except for special values) determines the evanescence of all the rest, should be $(6-3+1)(3-3+1)$, that is 4; but in the actual case, since the evanescence of all the full determinants is a necessary consequence of the function becoming a cubic function of two orders (that is, breaking up into the product of three linear functions of $x,y,z$), and as this decomposability, as is well known, implies only the existence of three affirmative conditions, the four full determinants
\[
\left|\begin{array}{ccc}a&j'&i\\ j&b&h'\\ i'&h&c\end{array}\right|\quad
\left|\begin{array}{ccc}a&j'&i\\ j&b&h'\\ m&h'&h\end{array}\right|\quad
\left|\begin{array}{ccc}a&j'&i\\ j&b&h'\\ i&m&i'\end{array}\right|\quad
\left|\begin{array}{ccc}a&j'&i\\ j&b&h'\\ j'&j&m\end{array}\right|\footnotemark
\]
\footnotetext{That is to say, a syzygetic relation must connect these four determinants. I may as well here repeat, that when the vanishing of a set of $i$ rational integral functions necessarily, and without cases of exception, implies the vanishing of another rational integral function, then this function is termed a syzygetic function of the others; and some power of it must be expressible under the form of a sum of $i$ binary products of rational integral functions, one factor of each of which products must be one of the $i$ given functions. When the vanishing of all but one of a set of functions in general necessarily implies the vanishing of that one, but subject to cases of exception for specific values of the variables, then it can only be affirmed that the functions of the set are in syzygy; that is to say, that the sum of the products of each of them respectively by some rational integral function will be zero: the equation expressing this relation is termed a syzygetic equation.

Thus, if we take the three full determinants that can be formed out of the matrix
\[
\begin{matrix}
 a,&\alpha,\\ b,&\beta,\\ c,&\gamma,
\end{matrix}
\]
that is
\[
a\beta-b\alpha,
\qquad b\gamma-c\beta,
\qquad c\alpha-a\gamma,
\]
these are in syzygy, for we can form the equation
\[
c(a\beta-b\alpha)+a(b\gamma-c\beta)+b(c\alpha-a\gamma)=0.
\]
This, however, is not the only equation of the kind that can be formed, for
\[
\gamma(a\beta-b\alpha)+\alpha(b\gamma-c\beta)+\beta(c\alpha-a\gamma)=0
\]
is also identically true. We see in this case that the evanescence of any two of the three functions $a\beta-b\alpha$; $b\gamma-c\beta$; $c\alpha-a\gamma$ will in general imply the third, subject, however, to special cases of exception. Thus, if the 1st and 2nd vanish, the 3rd must vanish unless $b$ and $\beta$ \emph{both} vanish; if the 2nd and 3rd vanish, the 1st must vanish unless $c$ and $\gamma$ both vanish; if the 3rd and 1st vanish, the second will vanish unless $a$ and $\alpha$ both vanish. It will thus be seen that a peculiar species of \emph{astricted} syzygy obtains between the three proposed functions, which enables us to affirm that \emph{in general}, and except under \emph{extra special} conditions, all three must vanish simultaneously. If two out of the three vanish, and the 3rd does not vanish, it is not merely (as might at the first blush of the theory of syzygy be conjectured) because some one other function vanishes in its place, but necessarily because a \emph{plurality} of entirely independent functions (two simple letters as it happens here) each separately vanish. Thus we see how all but one of a set of functions $\chi_1,\chi_2\ldots \chi_n$ may \emph{in general}, and yet \emph{not universally}, necessarily vanish when all the rest vanish: to say that \emph{one} syzygetic equation such as
\[
\chi_1\chi'_1+\chi_2\chi'_2+\cdots+\chi_n\chi'_n=0
\]
obtains, is not enough to explain the circumstances of the case; the fact is, that several distinct systems of values of $\chi'_1,\chi'_2\ldots \chi'_n$ will be found capable of satisfying the equation, so that each of the functions $\chi_1,\chi_2\ldots \chi_n$ will have a \emph{system} of syzygetic factors attached to it, and these unrelated, in the wide sense that, if we take $\chi'_n,\chi''_n$, any two of the syzygetic factors attached to $\chi_n$, they will \emph{not be in syzygy} with $\chi_1,\chi_2\ldots \chi_{n-1}$; so that when these $(n-1)$ functions vanish, the vanishing of $\chi'_n$ and $\chi''_n$ represents two distinct and completely independent conditions. Thus, in fine, the mutual implication of functions will in general denote the possibility of forming a \emph{series} of syzygetic equations between them,---a remark, this, of no minor importance.}
\NFolio{S}{593}which in the general case would be entirely independent, in this case cease to be so; and the vanishing of three of them must draw along with it by necessary implication (except for special values) the evanescence of the 4th, for thus only can the necessary conformity between the number of affirmative conditions and the number of unimplicated equations come to take effect. The clear and direct putting in evidence of this peculiar species of implication demands and deserves to be minutely considered; and as it must in part borrow its explanation from the very little yet known of syzygetic relations, so it must also throw new light on that great and important, but as yet unformed and scarcely more than nascent theory.

In conclusion, it is apparent from the demonstration above given, that when $U$, a function of $n$ variables, becomes expressible as a function of $(n-r)$ orders, these orders may be taken respectively any independent\Sic{218} linear functions of the linear derivatives of $U$, which remark completes the theory of functions subject to the loss of one or more orders. It is obvious (and I am indebted to my esteemed friend Mr Cayley for the remark), that the conditions furnished as above by the $(m-1)$th, that is linear derivatives, are identical with and may be more elegantly replaced by those involved in the assertion of the existence of linear relations between the 1st or $(m-1)$th degreed derivatives, and we have then this very simple rule; \emph{if $\phi$, a function of $x_1,x_2\ldots x_n$, is expressible as a function of $n-r$ linear functions of $x_1,x_2\ldots x_n$, it is necessary and sufficient that $r$ independent linear relations shall exist between}
\[
\frac{d\phi}{dx_1},\quad \frac{d\phi}{dx_2}\ldots\frac{d\phi}{dx_n}.
\]

\NFolio{S}{594}This rule itself also, it is evident, is capable of an independent and immediate demonstration by means of integrating the partial differential equation or equations by which it admits of being expressed. The above theory may readily be extended to functions of several systems of variables. Thus, for instance, the determinant
\[
\left|\begin{array}{ccc}
a,&b,&c\\
a',&b',&c'\\
a'',&b'',&c''
\end{array}\right|
\]
vanishing will be indicative of the function
\[
\left\{\begin{array}{l}
a\,xu+b\,xv+c\,xw\\
{}+a'yu+b'yv+c'yw\\
{}+a''zu+b''zv+c''zw
\end{array}\right\},
\]
being linearly equivalent to a function of the form
\[
\left\{\begin{array}{l}
Ax'u'+Bx'v'\\
{}+Cy'u'+Dy'v'
\end{array}\right\},
\]
that is losing an order in respect of each of the two systems $x,y,z;\ u,v,w$; and so in general.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{59}{1853}{On Mr Cayley’s Impromptu Demonstration of the Rule for Determining at Sight the Degree of any Symmetrical Function of the Roots of an Equation Expressed in Terms of the Coefficients}
\PaperTitle{\NFolio{S}{595}On Mr Cayley's Impromptu Demonstration of the Rule for Determining at Sight the Degree of any Symmetrical Function of the Roots of an Equation Expressed in Terms of the Coefficients}\SourceLine{Philosophical Magazine, V. (1853), pp.~199--202}

For a considerable time past, among the few cultivators of the higher algebra, a proposition relative to the theory of the symmetrical functions of the roots of an equation has been in private circulation, which, to say nothing of the important applications of which it has been found susceptible to the calculus of forms, merits (by reason of its extreme simplicity), although, strange to say, it has, I believe, not yet obtained, a place in elementary treatises on algebra. The proposition alluded to I have reason to think first came to be observed in connexion with my well-known formulæ for Sturm's auxiliary functions in terms of the roots given in this \emph{Magazine}. The theorem is briefly as follows. If $a,b,c$, \&c. be the roots of an equation
\[
x^n+p_1x^{n-1}+p_2x^{n-2}+\&c.=0,
\]
any symmetric function such as $\Sigma a^\alpha b^\beta c^\gamma\ldots$, where $\alpha,\beta,\gamma\ldots$ are positive integers arranged according to the order of their magnitudes in a descending (or, to speak more strictly, non-ascending) order, when expressed as a function of the coefficients, will be made up of terms of the form $p_1^{\theta_1}p_2^{\theta_2}p_3^{\theta_3}\ldots p_k^{\theta_k}$, such that $\theta_1+\theta_2+\theta_3+\ldots+\theta_k$ will be equal to $\alpha$ for some terms, but will for no term exceed $\alpha$; $\alpha$ being, as above described, that one of the indices $\alpha,\beta,\gamma\ldots$ which is not less than any of the others.

I had prepared, and indeed despatched, a somewhat elaborate proof of this theorem for the \emph{Cambridge and Dublin Mathematical Journal}; but on proceeding to explain my method to Mr Cayley, elicited from that sagacious analyst the following excellent impromptu, which I think too valuable to be lost; and as it is now a twelvemonth or two since our conversation on the subject took place, and the author has not cared to put it on record, I feel
\NFolio{S}{596}myself under an obligation so to do, the more so as it entirely supersedes the comparatively inelegant demonstration of my own which I had previously intended to publish.

The method rests essentially on the following well-known theorem given by Euler relative to the partition of numbers; to wit, that the number of ways of breaking up a number $n$ into parts is the same, whether we impose the condition that the number of parts in any partitionment shall not exceed $m$, or that the magnitude of any one of the parts shall not exceed $m$. Of this rule more hereafter---for the present to its application to the matter in hand.

Since $a,b,c\ldots$ are the roots of $x^n+p_1x^{n-1}+\ldots$, we have
\[
\begin{aligned}
p_1&=a+b+c+\ldots\\
 p_2&=ab+ac+bc+\ldots\\
 p_3&=abc+abd+acd+\ldots\\
&\cdots\cdots\cdots\cdots\\
&\cdots\cdots\cdots\cdots
\end{aligned}
\]

Let $\alpha+\beta+\gamma+\ldots=n$, none of the quantities $\alpha,\beta,\gamma\ldots$ being greater than $m$, but $\alpha,\beta,\gamma\ldots$ being otherwise arbitrary and capable of becoming equal to any extent \emph{inter se}. Also let $\lambda+\mu+\nu+\ldots=n$, the number of quantities $\lambda,\mu,\nu$, \&c. being never greater than $m$, but the quantities themselves being otherwise arbitrary, and being capable of becoming equal to any extent \emph{inter se}. By Euler's rule the number of systems $\alpha,\beta,\gamma\ldots$ is the same as of the systems $\lambda,\mu,\nu\ldots$, say $P$ for each. For any system $\lambda,\mu,\nu\ldots$, we shall have $p_\lambda p_\mu p_\nu\ldots$, by virtue of the equations above written, expressible as the sum of terms of the form $\Sigma a^\alpha b^\beta c^\gamma\ldots$; it may easily be made ostensible, that \emph{all} the combinations of $\alpha,\beta,\gamma\ldots$ subject to the above prescribed conditions must come into evidence by giving $\lambda,\mu,\nu\ldots$ all the variations of which they admit; but this is also immediately obvious indirectly from the consideration, that were it otherwise, linear relations would subsist between the different values of $p_\lambda p_\mu p_\nu\ldots$, which is obviously absurd. Hence, then, we shall be able to express the $P$ quantities of the form $p_\lambda p_\mu\ldots$ by means of linear functions of the $P$ quantities $\Sigma a^\alpha b^\beta c^\gamma\ldots$; and conversely, by solving the linear equations thus arising, the $P$ quantities $\Sigma a^\alpha b^\beta c^\gamma\ldots$ may be expressed in terms of the quantities $p_\lambda p_\mu\ldots$; consequently $\Sigma a^m b^\beta c^\gamma\ldots$, where $m$ is greater or not less than any of the quantities $\beta,\gamma\ldots$, will be expressible by means of combinations $p_\lambda p_\mu\ldots$, where the number of coefficients $p_\lambda p_\mu\ldots$ (any number of which may become identical) is for some of the combinations as great as, but for none of the combinations greater than $m$, as was to be proved. It will of course be seen that, for the purposes of the demonstration above given, it would have been sufficient
\NFolio{S}{597}to have been able to assume that the number of partitions, when the greatest part is not allowed to exceed $m$, is not \emph{greater} than the number of partitions when the number of parts in any one partitionment does not exceed $m$. The equality of these two numbers would then evince itself in the course of the demonstration as a consequence of this assumption.

A word now as to Euler's beautiful law upon which the above demonstration is based.

A corollary from it, obtained by subtracting the equation which it gives when the limiting number is taken $(m-1)$ from the equation which it gives when the limiting number is $m$, will be the following proposition. The number of modes of partitioning $n$ into $m$ parts is equal to the number of modes of partitioning $n$ into parts, one of which is always $m$, and the others $m$ or less than $m$. This proposition was mentioned to me by Mr N. M. Ferrers\footnote{I learn from Mr Ferrers that this theorem was brought under his cognizance through a Cambridge examination paper set by Mr Adams of Neptune notability.}, whose demonstration of it (probably not different from that of Euler's for the other proposition, of which it may be viewed as a corollary) is so simple and instructive, that I am sure every logician will be delighted to meet with it here or elsewhere. It affords a most admirable example of that rather uncommon kind of reasoning whereby two abstract integers are proved to be equal indirectly, by showing that neither can be greater than the other.

If there be a group of $A$'s and a group of $B$'s, and every $A$ can be shown to produce a $B$, and every $B$ can be shown to produce an $A$, no matter whether the $A$ producing a $B$ is the same as, or different from, the $A$ produced by that $B$, it is obvious that the number of $A$'s cannot exceed that of the $B$'s, nor of the $B$'s that of the $A$'s, and the two numbers will \emph{therefore} be equal.

Take any such grouping as $3,3,2,1$, say $A$. This may be written as
\[
\begin{array}{ccc}
1,&1,&1\\
1,&1,&1\\
1,&1,&\\
1,&&
\end{array}
\]
and by reading off the columns as lines, may be transformed into the group
\[
\begin{array}{cccc}
1,&1,&1,&1\\
1,&1,&1&\\
1,&1&&
\end{array}
\]
that is $4,3,2$, say $B$.

\NFolio{S}{598}In $A$ the number of parts is 4. In $B$ the greatest part is 4; the others might be (although they happen not in this particular instance to be) 4, but cannot be greater than 4. And so every $A$ in which the number of parts is 4 will give rise to a $B$ in which 4 is one of the parts, and every other part is 4 or less, and evidently (although, as above remarked, this is immaterial to the demonstration) every such $B$ gives reciprocally the same $A$ from which it is itself derived; hence the number of $A$'s and $B$'s is equal. This is the theorem which, for the sake of distinction, I have called the Corollary to Euler's. Euler's own is proved by the same diagram; for if we define $A$ as a grouping where the number of parts \emph{does not exceed} 4, we get a definition of $B$ as a grouping where the greatest part does not exceed 4, and so in general. We see that this theorem may be varied also by affirming that the number of ways in which $n$ may be broken up, so that there shall never be less than $m$ parts, is the same as the number of ways in which it may be broken up into parts, the greatest of which in any one way is not less than $m$. So, again, a similar diagram makes it apparent, that if we break up each of $i$ numbers into parts so that the sum of the greatest parts shall not exceed (or be less than) $m$, the number of ways in which this can be done will be the same as the number of ways in which these $i$ numbers can be simultaneously partitioned so that the total number of parts in any simultaneous partitionment shall never exceed (or never be less than) $m$; and doubtless an extensive range of analogous general theorems relative to the partitioning of numbers may be struck out by aid of the same diagram, by no means easily demonstrable unless this simple mode of conversion happen to be thought of, but in that event becoming intuitively apparent. This mode of conversion is precisely that (only applied to a more general state of things) whereby, in elementary arithmetic, it is established that $m$ times $n$ is the same as $n$ times $m$. A consideration of the process by which the mind satisfies itself of the universality of this law, has been always sufficient to convince me of the absurdity of ascribing to an inductive process the capacity of the human mind for forming general ideas concerning necessary relations.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{60}{1853}{A Proof that all the Invariants to a Cubic Ternary Form are Rational Functions of Aronhold’s Invariants and of a Cognate Theorem for Biquadratic Binary Forms}
\PaperTitle{A Proof that all the Invariants\footnotemark{} to a Cubic Ternary Form are Rational Functions of Aronhold's Invariants and of a Cognate Theorem for Biquadratic Binary Forms}\SourceLine{Philosophical Magazine, V. (1853), pp.~299--303, 367--372}

\footnotetext{A \emph{Constant} in analysis is any quantity which in its own nature, or by the explicit conditions to which it is subjected, is incapable of change. An \emph{Invariant} is an expression apparently liable to change, but which, owing to certain compensations in the modifying tendencies impressed upon it, remains as a whole unaltered. The former may be compared to a fixed point or system in mechanics; the latter to a point or system free to move, but kept at rest under the combined operation of contending forces.}

\NFolio{S}{599}Although contrary to the order of exposition indicated in the title to this paper, I shall, as the simpler case, begin with establishing the theorem for a biquadratic form, say $F$ in $x,y$. Let
\[
\begin{aligned}
F&=ax^4+4bx^3y+6cx^2y^2+4dxy^3+ey^4,\\
s&=ae-4bd+3c^2,\\
t&=ace-ad^2-c^3-b^2e+2bcd,
\end{aligned}
\]
$s$ and $t$ are the two well-known invariants of $F$. I propose to prove that there can exist no other invariants to $F$ except such as are explicit rational functions of $s$ and $t$.

Let $F$, by means of the substitution of $fx+gy$ for $x$, and $f'x+g'y$ for $y$, be made to take the form $f_1=x^4+y^4+6mx^2y^2$. Then by the characteristic property of invariants, if $I(a,b,c,d,e)$ be any invariant to $F$ of the degree $q$, we must have
\[
I(1,0,m,0,1)=(fg'-f'g)^{2q}I(a,b,c,d,e);
\]
and it will be sufficient to prove that $I(1,0,m,0,1)$, or say more simply $I(m)$, can only have the two radically distinct forms corresponding to $s$ and $t$, that is
\[
(s)=1-3m^2\Sic{219}\quad\hbox{and}\quad (t)=m-m^3,
\]
any other admissible form of $I$ being a rational explicit function of these two.

\NFolio{S}{600}It may be shown\footnote{See Addendum.} that the parameter $m$ in $f_1$ will have six different values and no more. In the first place, if we write $\iota x$ for $x$ in $f_1$ ($\iota$ meaning $\sqrt{-1}$), it is obvious that $m$ becomes $-m$. Again, let $x+\iota y$ and $x-\iota y$ be substituted in place of $x$ and $y$ respectively; then calling $(f)$ the value assumed by $f_1$, when this substitution is made,
\[
\begin{aligned}
(f)&=(x+\iota y)^4+(x-\iota y)^4+6m(x^2+y^2)^2\\
&=(2+6m)(x^4+y^4)+(-12+12m)x^2y^2\\
&=(2+6m)\left\{x^4+y^4+6\frac{-1+m}{1+3m}x^2y^2\right\}.
\end{aligned}
\]
Hence if we write
\[
\frac{1}{(2+6m)^{1/4}}x+\frac{\iota}{(2+6m)^{1/4}}y\quad\hbox{for }x,
\]
and
\[
\frac{1}{(2+6m)^{1/4}}x-\frac{\iota}{(2+6m)^{1/4}}y\quad\hbox{for }y,
\]
and call what $f_1$ becomes after these substitutions $f_2$,
\[
f_2=x^4+y^4+6\gamma(m)x^2y^2,
\]
$\gamma(m)$ denoting $\dfrac{-1+m}{1+3m}$.

In like manner, by writing in $f_2$
\[
\frac{1}{\{2+6\gamma(m)\}^{1/4}}x+\frac{\iota}{\{2+6\gamma(m)\}^{1/4}}y\quad\hbox{for }x,
\]
and
\[
\frac{1}{\{2+6\gamma(m)\}^{1/4}}x-\frac{\iota}{\{2+6\gamma(m)\}^{1/4}}y\quad\hbox{for }y,
\]
we obtain
\[
f_3=x^4+y^4+6\gamma^2(m)x^2y^2,
\]
where
\[
\gamma^2(m)=\frac{-1+\dfrac{-1+m}{1+3m}}{1+3\dfrac{-1+m}{1+3m}}
=\frac{-2-2m}{-2+6m}=\frac{-1-m}{-1+3m};
\]
$\gamma(m)$ is a periodic function of $m$ of the third order, for we find
\[
\gamma^3(m)=\gamma^2\{\gamma(m)\}
=\frac{-(1+3m)-(-1+m)}{-(1+3m)+3(-1+m)}=m.
\]
It will of course be observed, also, that
\[
\gamma^2(m)=-\gamma(-m)\quad\hbox{and}\quad \gamma(m)=-\gamma^2(-m).
\]

\NFolio{S}{601}Hence
\[
(-\gamma)(-\gamma)(m)=-\gamma^3(-m)=m,
\qquad
(-\gamma^2)(-\gamma^2)(m)=-\gamma^3(-m)=m.
\]
So that, in fact, the six values of the parameter are
\[
\begin{array}{ccc}
m,&\gamma(m),&\gamma^2(m),\\
-m,&-\gamma(m),&-\gamma^2(m),
\end{array}
\]
forming two cycles, having the remarkable property that the terms in the same cycle are periodic functions of the third order of one another, and each term in one cycle is a periodic function of the second order of every term in the other cycle.

The modulus of substitution for passing from $f_1$ to $f_2$, that is the square of the determinant
\[
\left[\begin{array}{cc}
\dfrac{1}{(2+6m)^{1/4}}&\dfrac{\iota}{(2+6m)^{1/4}}\\[0.7em]
\dfrac{1}{(2+6m)^{1/4}}&\dfrac{-\iota}{(2+6m)^{1/4}}
\end{array}\right],
\]
is
\[
\frac{(-2\iota)^2}{2+6m},\quad\hbox{or}\quad \frac{-2}{1+3m}.
\]
So that if $I(m)$ be the value of any invariant of the degree $q$, corresponding to the form $f_1$, and consequently $I\left(\dfrac{m-1}{1+3m}\right)$ the same for $f_2$, we must have
\[
I(m)=\left(\frac{1+3m}{-2}\right)^q I\left(\frac{m-1}{1+3m}\right).
\]
In like manner, by means of $f_3$ it may be shown that we must have the further equation
\[
I(m)=\left(\frac{1-3m}{-2}\right)^q I\left(\frac{m+1}{1-3m}\right).
\]
These equations are easily verified for the values of $(s)$ and $(t)$.

Thus
\[
\begin{aligned}
(s)&=1+3m^2=\frac{(1+3m)^2}{4}\left\{1+3\left(\frac{m-1}{3m+1}\right)^2\right\}\\
&=\frac{(1-3m)^2}{4}\left\{1+3\left(\frac{m+1}{1-3m}\right)^2\right\},\\[0.5em]
(t)&=m-m^3=-\frac{(1+3m)^3}{8}\left\{\frac{m-1}{3m+1}-\left(\frac{m-1}{3m+1}\right)^3\right\}\\
&=-\frac{(1-3m)^3}{8}\left\{\frac{m+1}{1-3m}-\left(\frac{m+1}{1-3m}\right)^3\right\};
\end{aligned}
\]
\NFolio{S}{602}and it is moreover obvious, that the values of $(s)$ and $(t)$ might have been found \emph{à priori} by means of these functional equations.

The essential point of inference for my present purpose from the equations above, which are of the form
\[
I(m)=H\times I\left(\frac{m-1}{3m+1}\right)=K\times I\left(\frac{m+1}{1-3m}\right),
\]
is this, that if $I(m)$ contain any power of $m$, say $m^\iota$, it must also contain $(m-1)^\iota$ and $(m+1)^\iota$; in a word, $(m^3-m)^\iota$, which, by the way, it may be noticed, is $(t)^\iota$. Now, if possible, let there be any invariant $I_q(m)$ of the $q$th degree in $m$ which is not a rational function of $(s)$ and $(t)$. If we make
\[
2x+3y=q,
\]
as many integer solutions as exist of this equation (in which zero values of $x$ and $y$ are admissible), so many functions of the form $(s)^x(t)^y$ may be formed of the degree $q$ in $m$, and all of them of course invariantive functions.

As regards the general nature of any invariantive function in $m$, since the change of $x$ into $-x$ in $x^4+y^4+6mx^2y^2$ introduces no change into the invariant if $q$ be even, but changes the sign if $q$ be odd, it follows that $I_q(m)$ is of the form $\phi(m^2)$ when $q$ is even, and of the form $m\phi(m^2)$ when $q$ is odd.

Let $\mu$ be the number of solutions of the equation in integers above written. Then, by linearly combining all the different values of $(s)^x(t)^y$ with $I_q(m)$, it is obvious that we may form a new invariant, say $I'_q$, in which the $\mu$ first occurring powers of $m$ will be wanting, that is in which the indices $0,2,4\ldots(2\mu-2)$ will be wanting when $q$ is even, and $1,3,5\ldots(2\mu-1)$ when $q$ is odd. Hence in the former case the new invariant will contain $m^{2\mu}$, and in the latter case $m^{2\mu+1}$; and therefore, by virtue of what has been shown already, $I'_q$ will contain $(m^3-m)^{2\mu}$ in the one case and $(m^3-m)^{2\mu+1}$ in the other.

Firstly, let $q=6i$, or $6i+2$, or $6i+4$; then $\mu=i+1$; and therefore $(m^3-m)^{2i+2}$, which is of the degree $6i+6$ in $m$, is contained as a factor in $I$ which is of the degree $q$ only, a quantity less than $6i+6$, which is absurd.

Again, secondly, let $q=6i+1$, then $\mu=i$; and $(m^3-m)^{2\mu+1}$ is of the degree $6i+3$ in $m$, and is contained as a factor in $I$, which is of the degree $6i+1$, which is again absurd.

Finally, if $q=6i+1$, or $6i+3$\Sic{220}, $\mu=i+1$; and the factor $(m^3-m)^{2\mu+1}$ is of the degree $6i+9$, that is, in each case, greater than $q$, which is absurd, and thus the theorem is completely demonstrated.

It may for a moment be objected, that we have been dealing only with a particular form $x^4+6mx^2y^2+y^4$, instead of the general form
\[
ax^4+4bx^3y+6cx^2y^2+4dxy^3+ey^4;
\]
\NFolio{S}{603}but the latter is always reducible to the former by means of a definite linear substitution; and if we call the modulus of the substitution, that is the square of the determinant formed by the coefficients of substitution, $M$, to every general invariant $I_q$ of the $q$th degree, to the latter corresponds a partial form $(I_q)$ of invariant to the former, such that
\[
I_q=\frac{1}{M^q}(I_q);
\]
and consequently, since every $(I)$ is a rational function of $(s)$ and $(t)$, so must every $I$ be the same of $s$ and $t$; unless, indeed, it were possible to have
\[
I_{q'}=\frac{1}{M^{q'}}(I_q)\Sic{221},
\]
$q'$ being different from and greater than $q$: but if this were the case, since $I_q=\dfrac{1}{M^q}(I_q)$, a power of $M$ the modulus would necessarily be an invariant; but in passing from $x^4+y^4+6mx^2y^2$ to $x^4+y^4+6\gamma(m)x^2y^2$, $1+3m$ becomes the modulus, which we know is not an invariant. Hence the proposition is completely established for the case of the biquadratic function $(x,y)^4$\footnote{I have made a tacit assumption throughout the foregoing demonstration (which is, however, capable of an easy proof), namely that if any fractional function of the coefficients of any form be invariantive, the numerator and denominator must be separately invariants.}.

Now let us proceed to Aronhold's famous $S$ and $T$, the invariants to the general cubic function $(x,y,z)^3$, forms equally dear to the analyst and geometer. (\emph{Vide} Mr Salmon's \emph{Higher Plane Curves} passim.)

The method will be precisely the same as that applied to $s$ and $t$\footnote{The $s$ is Mr Cayley's property, the $t$ belongs to Professor Boole, having been by him imparted, in the infancy of the theory, to Mr Cayley, by whom it was first given to the world, at least in its character as an Invariant.}.

We commence with the canonical form
\[
x^3+y^3+z^3+6mxyz.
\]
On substituting $x+y+z$, $x+\rho y+\rho^2z$, $x+\rho^2y+\rho z$ for $x,y,z$, where $\rho$ is the cube root of unity, the above quantity takes the form
\[
(3+6m)\{x^3+y^3+z^3+6\beta(m)xyz\},
\]
where
\[
\beta(m)=\frac{18-18m}{6(3+6m)}=\frac{1-m}{1+2m},
\]
a periodic function in $m$ of the second order only, for
\[
\beta^2(m)=\frac{1+2m-1+m}{1+2m+2-2m}=m.
\]

\NFolio{S}{604}But if we write for $x$ in the original form $\rho x$, it becomes
\[
x^3+y^3+z^3+6\rho mxyz;
\]
and if for $x$ we write $\rho^2x$, it becomes
\[
x^3+y^3+z^3+6\rho^2mxyz.
\]
Hence we can by linear substitutions obtain from $x^3+y^3+z^3+6mxyz$ the three additional forms
\[
\begin{aligned}
x^3+y^3+z^3+6\beta(m)xyz,\\
x^3+y^3+z^3+6\gamma(m)xyz,\\
x^3+y^3+z^3+6\delta(m)xyz,
\end{aligned}
\]
where
\[
\beta(m)=\frac{1-m}{1+2m},\quad
\gamma(m)=\rho^2\frac{1-\rho m}{1+2\rho m}=\frac{\rho^2-m}{1+2\rho m},
\]
\[
\delta(m)=\rho\frac{1-\rho^2m}{1+2\rho^2m}=\frac{\rho-m}{1+2\rho^2m}.
\]
In all, there will be twelve values of $m$ forming three remarkable compound cycles,
\[
\begin{array}{cccc}
m,&\beta(m),&\gamma(m),&\delta(m),\\
\rho m,&\rho\beta(m),&\rho\gamma(m),&\rho\delta(m),\\
\rho^2m,&\rho^2\beta(m),&\rho^2\gamma(m),&\rho^2\delta(m).
\end{array}
\]

It would be beside my present object to seek to develope fully the functional relations in which the several terms of these cycles stand to one another: the interesting relations
\[
\begin{gathered}
\beta^2(m)=\gamma^2(m)=\delta^2(m)=m,\\
\beta\gamma(m)=\gamma\beta(m)=\delta(m),\\
\gamma\delta(m)=\delta\gamma(m)=\beta(m),\\
\delta\beta(m)=\beta\delta(m)=\gamma(m),
\end{gathered}
\]
have been already stated by me in another place (\emph{Cambridge and Dublin Mathematical Journal}, March 1851\footnote{\emph{Vide} Addendum.}).

The $(S)$ of the canonical form corresponding to the $S$ of the general form is $m-m^4$; and the $(T)$ corresponding to the $T$ of the general form is $1-20m^3-8m^6$. (See my Calculus of Forms, \emph{Cambridge and Dublin Mathematical Journal}, February 1852.) It is my object to show that any other invariant $(I)$ to the canonical form must be a rational function of $S$ and $T$.

In the first place, I observe that every invariant to any function of an odd degree $i$ of any odd number $\rho$ of variables must be of even dimensions; for if the degree of the dimensions be $q$, and $D$ the determinant of the
\NFolio{S}{605}coefficients of substitution, the invariant to the transform becomes the original invariant affected with a factor $D^{\frac{iq}{\rho}}$, where $\dfrac{iq}{\rho}$ must be an even integer, since otherwise the sign of this multiplier would be equivocal and indeterminable; hence when $i$ and $\rho$ are both odd, $q$ must be even. Thus, then, $I(m)$ in the case before us must be an even-degreed function of $m$. Moreover, since the change of $x$ into $\rho x$ converts $m$ into $\rho m$, and $I_q(m)$ into $\rho^q I_q(m)$, for $D$ becomes $\rho$ when $x,y,z$ become $\rho x,y,z$, $I_q(m)$ must be of the form $\phi(m^3),\ m^2\phi(m^3),\ m\phi(m^3)$, according as the index $q$ is of the form $6i,6i+2,6i+4$.

By precisely the same reasoning as was applied to the preceding case of $(s)$ and $(t)$, we see that any invariant of $m$ which contains $m^c$ must also contain $(1-m)^c,(1-\rho m)^c,(1-\rho^2m)^c$, that is must contain $(m-m^4)^c$, which in fact is $(S)^c$. If, now, we consider any invariant of the $q$th degree in $m$, $I(m)$, and suppose it to be other than a rational function of $(S)$ and $(T)$, and if we take $\mu$ to denote the number of the solutions of
\[
4x+6y=q,
\]
it will follow that we may form an invariant $I'(m)$, which, when $q$ is of the form $12i$ or $12i+6$, will contain $m$, and consequently $(m-m^4)^{3\mu+2}$\Sic{222} as a factor; and in like manner when $q$ is of the form $12i+2$ or $12i+8$, will contain $(m-m^4)^{3\mu+2}$ as a factor; and when $q$ is of the form $12i+4$ or $12i+10$ will contain $(m-m^4)^{3\mu+1}$ as a factor. Now when
\[
\begin{array}{rcl}
q=12i,&&\mu=i+1,\\
q=12i+6,&&\mu=i+1;
\end{array}
\]
when
\[
\begin{array}{rcl}
q=12i+2,&&\mu=i,\\
q=12i+8\Sic{223},&&\mu=i+1;
\end{array}
\]
when
\[
\begin{array}{rcl}
q=12i+10,&&\mu=i+1,\\
q=12i+4,&&\mu=i+1.
\end{array}
\]
Hence the factors dividing $I_q$ in these several cases will be of the respective degrees
\[
12i+12,\;12i+12;\qquad 12i+8,\;12i+12;\qquad 12i+16,\;12i+16;
\]
corresponding to $q$, being of the several values
\[
12i,\;12i+6;\qquad 12i+2,\;12i+8;\qquad 12i+10,\;12i+4;
\]
which is clearly impossible. This proves the theorem in question (the passage being made from the canonical to the general form, as in the former part of this investigation), to wit, that $S$ and $T$ form what I have elsewhere termed a fundamental scale of invariants to the cubic ternary form, entering as the exclusive ingredients into every other invariant that can be derived from such form.

\NFolio{S}{606}A word of warning is necessary before I lay down my pen: that there can be only two algebraically \emph{independent} invariants to $(x,y)^4$ or $(x,y,z)^3$, is an immediate consequence of the canonical form of each having but one parameter; so in general there can be at most but $(n-2)$ absolutely independent invariants of $(x,y)^n$; but the point established in the preceding investigation goes to show that there can exist no other invariants than such as are \emph{rational} functions of $s$ and $t$ in the one case, and $S$ and $T$ in the other. I shall take some other occasion to establish a similar conclusion for the forms $(x,y)^5$ and $(x,y)^6$.

I have shown that there exist three invariants to the one of the degrees 4, 8, 12, and four to the other of the degrees 2, 4, 6, 10; and I shall demonstrate that any other invariant to either form must be a rational function of those above stated. For the cubic form $(x,y)^3$ we know that there is but one invariant, namely its discriminant. Thus, then, for $n=3,n=4,n=5,n=6$ the number of absolutely independent invariants is $n-2$, and the number of linearly independent invariants is no greater. But this result is by no means generally true. It may be proved by means of a great law of reciprocity\footnote{The theorem of reciprocity alluded to in the text is the following:---If to any function $(x,y)^n$ there exists an invariant of the order $m$ in the coefficients, then to $(x,y)^m$ there exists an invariant of the order $n$ in the coefficients; or more generally, which is M. Hermite's addition, if to any system of functions $(x,y)^{n_1},(x,y)^{n_2}\ldots(x,y)^{n_\iota}$ there exists an invariant of the several dimensions $m_1,m_2\ldots m_\iota$ in the respective sets of coefficients, then conversely to a system $(x,y)^{m_1},(x,y)^{m_2}\ldots(x,y)^{m_\iota}$ there exists an invariant of the dimensions $n_1,n_2\ldots n_\iota$ in the respective sets of coefficients.

I had previously shown in this \emph{Magazine}, that Mr Cayley's formulæ for finding the number of biquadratic invariants to any function $(x,y)^n$, given in that remarkable paper of his on linear transformations, where first dawned upon the world the clear and full-formed idea of invariants (the most original and important infused into analysis since the discovery of fluxions), could be expressed by means of the number of solutions of the equation in integers $2x+3y=n$, the square of the quadratic invariant (which only exists for even values of $n$) counting for one in the fundamental biquadratic scale; this is of course a direct consequence, through the law of reciprocity, of the fundamental scale to $(x,y)^4$ consisting of a quadratic and a cubic invariant. My discovery of the fundamental scale of invariants to $(x,y)^5$ and $(x,y)^6$ now enables us, through the same law of reciprocity, to express the number of distinct Quintic and Sextic invariants to $(x,y)^n$, namely as being the number of integer solutions of $x+2y+3z=\frac{n}{4}$ in the one case, and of $x+2y+3z+5t=\frac{n}{2}$ in the other.} which I myself originated, but unfortunately threw aside, and which M. Hermite has since demonstrated, that there are more than five linearly independent invariants to $(x,y)^7$, and more than ten, in fact twelve at least, to $(x,y)^{12}$; that is to say, it is impossible in the latter case to find ten of which all the rest shall be rational functions, although an algebraical equation connects any 11. So, again, if we take a \emph{system} of two cubic equations, there are only five absolutely independent invariants; but there are not less than seven linearly independent fundamental invariants,
\NFolio{S}{607}of which any other invariant must be a rational function. In fact, if we take for our two cubics
\[
U=ax^3+3bx^2y+3cxy^2+dy^3,
\]
\[
V=\alpha x^3+3\beta x^2y+3\gamma xy^2+\delta y^3,
\]
the five coefficients of the powers of $\lambda$ in the discriminant of $U+\lambda V$, each of which is of four dimensions in the two sets of coefficients combined, are all invariants of the system; but there will be besides two more, one of which is a Combinant of six dimensions, being the resultant of $U$ and $V$; the other is a Combinant of two dimensions only, namely $a\delta-3b\gamma+3c\beta-d\alpha$. These seven together form the fundamental constituent scale.

The two last-mentioned may be expressed algebraically (by the introduction of square roots) as functions of the other five, but of course not as rational functions of the same. My attention was more particularly called to the search of a proof of the completeness of the Aronholdian system of invariants, by an inquiry as to the possibility of rigidly demonstrating that there could exist no others not made up of these, addressed to me in the spring of last year by one of the most gifted geometers of this or any other country. A morning or two after the inquiry reached me, in a walk before breakfast by the side of the ornamental water in St James's Park (a time and place by no means, according to my experience, unfavourable to the inspirations of the analytic muse), I had the satisfaction of falling upon the rather \emph{piquant} demonstration above given, which essentially rests upon a principle, requiring no harder exercise of faith than the concession of the impossibility of a greater being contained in or proceeding out of a less.

\Sub{Addendum.}

\Cen{\emph{On the nature of the three Cycles of four terms each which contain the twelve values of the parameter to the canonical form of a cubic function of three variables.}}

The equations given in the text show that each term in any one cycle is a periodic function of the \emph{second} order of each other term in the same cycle. Moreover, it may be shown that each term in any one cycle is a periodic function of the \emph{third} order of every term in either of the other two cycles; a sort of relation between the cycles taken \emph{per se}, and with one another, precisely the inverse of what obtains (as already shown) for the two cycles of three terms containing the six values of the parameter to the biquadratic function of two variables. For as regards that case, it was shown
\NFolio{S}{608}in the first part of this paper that the terms in the same cycle are periodic functions of the third order of one another, and of the second order of each of those not in the same cycle with themselves.

If we make
\[
m=A,
\qquad \frac{1-m}{1+2m}=B,
\qquad \frac{\rho^2-m}{1+2\rho m}=C,
\qquad \frac{\rho-m}{1+2\rho^2m}=D,
\]
\[
\rho A=A',\qquad \rho B=B',\qquad \rho C=C',\qquad \rho D=D',
\]
\[
\rho^2A=A'',\qquad \rho^2B=B'',\qquad \rho^2C=C'',\qquad \rho^2D=D''.
\]

The following table will exhibit all the ternary periods that can be formed between the terms of the several cycles:---
\[
\begin{array}{llll}
(1)\quad AB'D'',&(4)\quad BA'C'',&(7)\quad CA'D'',&(10)\quad DA'B'',\\[0.35em]
(2)\quad AC'B'',&(5)\quad BC'D'',&(8)\quad CB'A'',&(11)\quad DB'C'',\\[0.35em]
(3)\quad AD'C'',&(6)\quad BD'A'',&(9)\quad CD'B'',&(12)\quad DC'A''.
\end{array}
\]

For instance, as an example of the meaning of the table, take line (8), namely $CB'A''$. This indicates that $A''$ is formed from $B'$ and $C$ from $A''$ in the same way as $B'$ from $C$, and of course $A''$ from $C$ in the same way as $C$ from $B'$ and $B'$ from $A''$, \&c. By means of this table it will easily be seen that a term in each of two cycles being given, the term in the third which forms with the given two a ternary period may immediately be assigned.

The remarks which I have to add on the nature of the equations for finding the parameter $m$, as well for $(x,y)^4$ as for $(x,y,z)^3$, will be given hereafter.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{61}{1853}{On a remarkable Modification of Sturm’s Theorem}
\PaperTitle{\NFolio{S}{609}On a remarkable Modification of Sturm's Theorem}\SourceLine{Philosophical Magazine, V. (1853), pp.~446--456}

Let me be allowed to use the term \emph{improper} continued fraction to
denote a fraction differing from an ordinary continued fraction, in the sole
circumstance of the numerators being all negative units instead of positive
units, as thus:
\[
\cfrac{1}{q_1-\cfrac{1}{q_2-\cfrac{1}{q_3-\&c.}}}
\]

The successive convergents of such a fraction as that written above will be
\[
\frac{1}{q_1},\qquad
\frac{q_2}{q_2q_1-1},\qquad
\frac{q_3q_2-1}{q_3q_2q_1-q_3-q_1},\quad \&c.
\]
If we call these respectively
\[
\frac{N_1}{D_1},\qquad \frac{N_2}{D_2},\qquad
\frac{N_3}{D_3},\quad \&c.
\]
we have the general scale of formation
\[
\begin{aligned}
N_\iota&=q_\iota N_{\iota-1}-N_{\iota-2},\\
 D_\iota&=q_\iota D_{\iota-1}-D_{\iota-2}.
\end{aligned}
\]

Moreover, we shall have universally
\[
N_\iota D_{\iota-1}-N_{\iota-1}D_\iota\text{ equal to }+1,
\]
instead of alternating between $+1$ and $-1$, as is the case in continued
fractions of the ordinary kind.

Again, let me be allowed to use the term \emph{signaletic} series to denote a
series of disconnected terms, designed to exhibit a certain succession of
algebraical signs $+$ and $-$, and to speak of two series being
\emph{signaletically} equivalent when the \emph{number} of continuations of
signs and of variations of
\NFolio{S}{610}signs between the several terms and those that are immediately contiguous to
them is the same for the two series; a condition which evidently may be
satisfied without the \emph{order} of such changes and continuations being
identical. I am now able to enunciate the following remarkable \emph{theorem
of signaletic equivalence} between two distinct series of terms, each
generated from the same improper continued fraction. But first I must beg to
introduce yet another new term in addition to those already employed, namely
\emph{reverse convergents}, to denote the convergents generated from a given
continued fraction by reading the quotients in a reverse order, or if we like
so to say, the convergents corresponding to the given continued fraction
reversed.

The two forms
\[
\cfrac{1}{q_1-\cfrac{1}{q_2-\cfrac{1}{q_3-\ddots-\cfrac{1}{q_n}}}}
\qquad\text{and}\qquad
\cfrac{1}{q_n-\cfrac{1}{q_{n-1}-\cfrac{1}{q_{n-2}-\ddots-\cfrac{1}{q_1}}}},
\]
are obviously reciprocal; and if the two last convergents of either one of
them be respectively
\[
\frac{N_{n-1}}{D_{n-1}},\qquad \frac{N_n}{D_n},
\]
$\dfrac{D_{n-1}}{D_n}$ will serve to generate the other. For the clearer and
more simple enunciation of the theorem about to be given, it will be better
to take as our first convergent $\dfrac{0}{1}$, so that 1 will be treated as
the denominator of the first convergent in every case; and calling $D_0$ such
denominator, we shall always understand that $D_0=1$. Let now
$D_0,D_1,D_2\ldots D_n$ be the $(n+1)$ denominators of any improper
continued fraction of $n$ quotients, and
$\Dreversed_0,\Dreversed_1,\Dreversed_2\ldots\Dreversed_n$ the
corresponding denominator series for the same fraction reversed; then, I say,
that these \emph{two series} are \emph{signaletically equivalent}.

I do not here propose to demonstrate this proposition, to which I was led
unconsciously by researches connected with the theory of elimination, which
afford a complete and general but somewhat indirect and circuitous proof.
Doubtless some simple and direct proof cannot fail ere long to be
discovered\footnote{See Postscript.}. For the present I shall content myself with showing \emph{à
posteriori} the truth of the theorem for a particular case. Let $n=3$. The two
series which are to be proved to be signaletically equivalent may be written
\[
\begin{array}{ccccc}
1,&A,&BA-1,&CBA-C-A,\\
1,&C,&BC-1,&ABC-A-C.
\end{array}
\]

\NFolio{S}{611}Call these respectively $S$ and $(S)$. In $S$ we may substitute in the third
term, in place of $BA-1$, $CA$ without affecting the signaletic value of the
series; for if the second and fourth terms have different signs, the third
term may be taken anything whatever, since the sequence of the second, third,
and fourth terms will give one continuation and one change, whatever the
middle one may be. Suppose, then, that the second and fourth terms have the
same sign, and let
\[
\begin{aligned}
CBA-C-A&=m^2A,\\
\text{therefore}\qquad C(BA-1)&=(m^2+1)A,\\
\text{therefore}\qquad (BA-1)AC&=(m^2+1)A^2.
\end{aligned}
\]
Hence $BA-1$ and $AC$ will have the same sign; hence $S$ is signaletically
equivalent to $S'$, where $S'$ denotes the series
\[
1,\qquad A,\qquad CA,\qquad CBA-C-A.
\]

 Now, again, if $CA$ is negative, we may put instead of $A$ anything whatever,
and therefore, if we please, $C$, without affecting signaletically the value
of $S'$. But if $CA$ is positive, $A$ and $C$ will have the same sign, and
therefore on this supposition also $C$ may be substituted for $A$. Hence
always $S'$ is signaletically equivalent to $S''$, where $S''$ denotes
\[
1,\qquad C,\qquad CA,\qquad CBA-C-A.
\]

Again, if $C$ and $CBA-C-A$ have different signs, the value of the
intermediate term is immaterial; but if $C$ and $CBA-C-A$ have the same sign,
let
\[
\begin{aligned}
CBA-C-A&=m^2C;\\
\text{then}\qquad A(CB-1)&=(1+m^2)C,\\
\text{and}\qquad A^2(CB-1)&=(1+m^2)AC;
\end{aligned}
\]
and consequently $CB-1$ and $AC$ have the same sign. In every case,
therefore, $S''$ is signaletically equivalent to
\[
1,\qquad C,\qquad CB-1,\qquad ACB-A-C;
\]
that is $S$ is signaletically equivalent to $S'$, and therefore to $S''$, and
therefore to $(S)$, as was to be proved.

The application of the foregoing theory to Sturm's process for finding the
number of real roots of an equation is apparent; for a very little
consideration will serve to show, that if we expand $\dfrac{f'x}{fx}$, $fx$
being of the $n$th degree in $x$, algebraically under the form of a continued
fraction
\[
\cfrac{1}{Q_1-\cfrac{1}{Q_2-\cfrac{1}{Q_3-\ddots-\cfrac{1}{Q_n}}}},
\]
\NFolio{S}{612}where $Q_1,Q_2,Q_3\ldots Q_n$ may be supposed linear functions of $x$
(although, in fact, this restriction, as will be hereafter noticed, is
unnecessary), the denominators of the reverse convergents
\[
\frac{0}{1},\quad \frac{1}{Q_n},\quad
\frac{Q_{n-1}}{Q_nQ_{n-1}-1}\ldots
\frac{Q_{n-1}Q_{n-2}\ldots Q_1-\&c.}
     {Q_nQ_{n-1}\ldots Q_1-\&c.},
\]
will be signaletically equivalent with the Sturmian series of functions for
determining the number of real roots of $fx$ within given limits; in fact,
\[
1,\quad Q_n,\quad Q_nQ_{n-1}-1,\ldots,
Q_nQ_{n-1}\ldots Q_1-\&c.
\]
will be the Sturmian functions themselves, divided out by the negative of the
last or constant residue which arises in the application of the process of
continued division, according to Sturm's rule; and as we have shown that the
series of the denominators to the convergents of any continued fraction, and
the series of the denominators to the convergents of the same fraction
reversed, are signaletically equivalent, we have this surprisingly new,
interesting, and suggestive mode of stating Sturm's theorem, namely, the
denominators to the convergents of the continued fraction which represents
$\dfrac{f'x}{fx}$ constitute a Rhizoristic series for $fx$, that is a
signaletic series which serves to determine the number of roots of $fx$
comprised within any prescribed limits. Moreover, in applying this theorem it
is by no means necessary that, in the continued fraction which represents
$\dfrac{f'x}{fx}$, all or any of the quotients should be taken linear
functions of $x$. A very little consideration of the principles upon which
the demonstration of Sturm's theorem is founded will serve to show that the
convergent denominators to any continued fraction whatever which represents
$\dfrac{f'x}{fx}$, whether the quotients be linear or non-linear, integral or
fractional, or mixed functions of $x$, and whatever the number of quotients,
which, it may be observed, cannot be less than, but may be made to any extent
greater than the exponent of the degree of $fx$, will equally well furnish a
Rhizoristic series for fixing the position of the roots, provided only that
the last \emph{divisor} in the process of expanding $\dfrac{f'x}{fx}$ under
the form of an improper continued fraction be a constant quantity or any
function of $x$ incapable of changing its sign.

Let us, however, for the present confine our attention to the ordinary
Sturmian form, where all the quotients are linear functions of $x$. Let these
quotients be respectively
\[
a_1x+b_1,\qquad a_2x+b_2,\qquad a_3x+b_3\ldots a_nx+b_n.
\]

In order to determine the total number of real and imaginary roots of $fx$,
we must count the loss of continuations of sign in the Rhizoristic
\NFolio{S}{613}series in passing from $x=+\infty$ to $x=-\infty$. When $x$ is infinitely
great, it is clear that, whether positive or negative, the parts
$b_1,b_2\ldots b_n$ may be neglected, and only the highest powers of $x$ need
be attended to in writing down the signaletic series corresponding to these
two values of $x$. Accordingly for $x=\pm\infty$ the signaletic series
becomes
\[
1,\qquad a_1x,\qquad a_1a_2x^2,\ldots,
a_1a_2\ldots a_nx^n,
\]
and consequently the number of pairs of imaginary roots of $fx$ is the number
of changes of sign in the series
\[
1,\qquad a_1,\qquad a_1a_2,\ldots,\qquad a_1a_2\ldots a_n,
\]
that is, is the number of negative quantities in the series
\[
a_1,\qquad a_2,\qquad a_3,\ldots,\qquad a_n.
\]
Hence we have the curious and hitherto strangely overlooked theorem, that in
applying Sturm's process of successive division to $fx$ and $f'x$, the number
of negative coefficients of $x$ in the successive quotients gives the number
of pairs of imaginary roots of $fx$; as a corollary, we learn the somewhat
curious fact that never more than half of these coefficients can be negative;
and in general it would appear that the better practical method of applying
Sturm's theorem would be not to deal with the Residues, which have hitherto
been the sole things considered, but rather with the linear quotients which
have been treated as merely incidental to the formation of the Residues.

To find the value of the Rhizoristic series corresponding to a given value of
$x$, the better method would accordingly seem to be to commence with finding
the arithmetical values of the $n$ quotients
\[
a_1x+b_1,\qquad a_2x+b_2\ldots a_nx+b_n.
\]
We thus obtain $n$ numbers $\mu_1,\mu_2\ldots\mu_n$, and have only to form a
progression according to the well-known law
\[
1,\qquad N_1,\qquad N_2\ldots N_n,
\]
where $N_1=\mu$\Sic{224}, and in general $N_\iota=\mu_\iota N_{\iota-1}-N_{\iota-2}$.

The number of arithmetical operations required by this method (after the
division part of the process which is common to the two methods has been
performed) will be $2n$ multiplications and $2n$ additions or subtractions;
whereas if we deal with the residues directly, the number of multiplications
will be
\[
n+(n-1)+\ldots+1,
\]
that is
\[
\frac{n(n+1)}{2},
\]
(besides having to raise $x$ to the $n$th power), and the same number of
additions. The practical advantage, however, of this method over the old
\NFolio{S}{614}method is not quite so great as it may at first sight appear, in consequence
of the quantities operated with on applying it being larger numbers than
those which have to be used in the old method.

If we were to employ, instead of the direct series,
\[
1,\qquad N_1,\qquad N_2N_1-1,\quad \&c.,
\]
the signaletically equivalent reverse series
\[
1,\qquad N_n,\qquad N_{n-1}N_n-1,\quad \&c.,
\]
the arithmetical difficulty would be much increased in consequence of the
quotients becoming rapidly more complex as the division proceeds. It were
much to be desired that some person practically conversant with the
application of Sturm's method, such as that excellent and experienced
mathematician, my esteemed friend Professor J. R. Young, would perpend and
give his opinion upon the relative practical advantages of the two methods of
substitution; the one that where the residues are employed, the other that
where the quotients.

I am bound to state, that but for a valuable hint furnished to me by my
friend, that most profound mathematician, M. Hermite, who discovered a
theorem virtually involving the transformation of Sturm's theorem here
presented, but founded upon entirely different and less general
considerations, and in the origin of which hint, as arising out of my own
previous speculations upon which I was in correspondence with M. Hermite, I
may perhaps myself claim a share, this theory would probably not have come to
light. It is of course not confined to Sturm's theorem, which deals only with
the special case of two functions, whereof one is the first derivative of the
other.

There is a larger theory, to which M. Sturm's is a corollary, which
contemplates the relations of the roots of any two functions whatever. This
is what I term the \emph{theory of interpositions}, upon which I do not
propose here to enter, but which will be fully developed in a memoir nearly
completed, and which I shortly propose to present to the Royal Society,
wherein will be found combined and flowing into one current various streams
of thought bearing upon this subject which had previously existed disunited,
and appearing to follow each a separate course.

\Cen{\emph{Remark.}}

I am not aware that anyone has observed what the effect would be of omitting
to change the signs of the successive residues in the application of Sturm's
method, that is, of employing a proper in lieu of an improper continued
fraction to express $\dfrac{f'x}{fx}$.

\NFolio{S}{615}Although easily made out, it is well worthy of being remarked. Suppose
\[
\frac{\phi}{f}
=\cfrac{1}{Q_1-\cfrac{1}{Q_2-\cfrac{1}{Q_3-\ddots-\cfrac{1}{Q_n}}}},
\]
and in general ($P$ being any letter) use $\overline P$ to denote $-P$. Now
we may write
\[
\begin{aligned}
f&=Q_1\phi-\rho_1,\\
\phi&=Q_2\rho_1-\rho_2,\\
\rho_1&=Q_3\rho_2-\rho_3,\\
\rho_2&=Q_4\rho_3-\rho_4,\\
\rho_3&=Q_5\rho_4-\rho_5,\\
\rho_4&=Q_6\rho_5-\rho_6,\\
\&c.&=\&c.
\end{aligned}
\]
This gives
\[
\begin{aligned}
f&=Q_1\phi+\overline{\rho}_1,\\
\phi&=\overline{Q}_2\overline{\rho}_1+\overline{\rho}_2,\\
\overline{\rho}_1&=Q_3\overline{\rho}_2+\rho_3,\\
\overline{\rho}_2&=\overline{Q}_4\rho_3+\rho_4,\\
\rho_3&=Q_5\rho_4+\overline{\rho}_5,\\
\&c.&=\&c.
\end{aligned}
\]
The law evidently being that the quotients change their sign alternately,
that is in the 2nd, 4th, 6th, \&c. places, and remain unaltered in the 1st,
3rd, 5th, \&c. places; whereas the residues or excesses change their signs in
the 1st and 2nd, 5th and 6th, 9th and 10th, \&c., and remain unaltered in the
3rd and 4th, 7th and 8th, 11th and 12th, \&c. places. The effect is, that if,
in applying Sturm's method, we omit to change the signs of the remainders,
and take as our signaletic series
\[
fx,\quad f'x,\quad R_1,\quad R_2,\quad R_3\ldots R_{n-1},
\]
$R_1,R_2,R_3$, \&c. being the successive unaltered residues, the signaletic
index corresponding to any value of $x$ instead of being the number of
continuations in the above series, will become the number of continuations in
going from a term in an odd place to a term in an even place \emph{plus} the
number of variations in going from a term in an odd place to a term in an
even place.

If we adopt the quotient method, the rule will be simply to change the sign
of the alternate quotients (beginning with the second) in forming the
signaletic series.

\NFolio{S}{616}As an artist delights in recalling the particular time and atmospheric
effects under which he has composed a favourite sketch, so I hope to be
excused putting upon record that it was in listening to one of the magnificent
choruses in the `Israel in Egypt' that, unsought and unsolicited, like a ray
of light, silently stole into my mind the idea (simple, but previously
unperceived) of the equivalence of the Sturmian residues to the denominator
series formed by the reverse convergents. The idea was just what was
wanting,---the key-note to the due and perfect evolution of the theory.

\Cen{{\large\emph{Postscript.}}}

Immediately after leaving the foregoing matter in the hands of the printer,
a most simple and complete proof has occurred to me of the theorem left
undemonstrated in the text.

Suppose that we have any series of terms $u_1,u_2,u_3\ldots u_n$, where
\[
u_1=A_1,\qquad u_2=A_1A_2-1,\qquad
u_3=A_1A_2A_3-A_1-A_3,\quad \&c.
\]
and in general
\[
u_\iota=A_\iota u_{\iota-1}-u_{\iota-2},
\]
then $u_1,u_2,u_3\ldots u_n$ will be the successive principal coaxal
determinants of a symmetrical matrix. Thus suppose $n=5$; if we write down
the matrix
\[
\begin{matrix}
A_1,&1,&0,&0,&0,\\
1,&A_2,&1,&0,&0,\\
0,&1,&A_3,&1,&0,\\
0,&0,&1,&A_4,&1,\\
0,&0,&0,&1,&A_5,
\end{matrix}
\]
(the mode of formation of which is self-apparent), these successive coaxal
determinants will be
\[
\begin{aligned}
1\quad&\matdet{A_1}\quad
\matdet{A_1,&1\\1,&A_2}\quad
\matdet{A_1,&1,&0\\1,&A_2,&1\\0,&1,&A_3}\\[-1pt]
&\matdet{A_1,&1,&0,&0\\1,&A_2,&1,&0\\0,&1,&A_3,&1\\0,&0,&1,&A_4}\quad
\matdet{A_1,&1,&0,&0,&0\\1,&A_2,&1,&0,&0\\0,&1,&A_3,&1,&0\\
0,&0,&1,&A_4,&1\\0,&0,&0,&1,&A_5}
\end{aligned}
\]
that is
\[
\begin{gathered}
1,\ A_1,\ A_1A_2-1,\ A_1A_2A_3-A_1-A_3,\\
A_1A_2A_3A_4-A_1A_2-A_1A_4-A_3A_4+1,\\
A_1A_2A_3A_4A_5-A_1A_2A_5-A_1A_4A_5-A_3A_4A_5-A_1A_2A_3
+A_5+A_3+A_1.
\end{gathered}
\]
It is proper to introduce the \emph{unit} because it is, in fact, the value of
a determinant of zero places, as I have observed elsewhere. Now I have
 demonstrated\NFolio{S}{617}directly in this very \emph{Magazine} (August
1852), under cover of the \emph{umbral} notation, that the \emph{signaletic}
value of a regularly ascending series of principal coaxal determinants formed
from any symmetrical matrix is unaffected by any such transposition whatever
of the lines and columns of the matrix as does not destroy the symmetry about
the principal axis. Hence, then, beginning from the lower extremity of the
axis $A_5$, and reading off the ascending series of coaxal minors from that
point, we obtain the reverse series,
\[
\begin{gathered}
1,\ A_5,\ A_5A_4-1,\ A_5A_4A_3-A_5-A_3,\\
A_5A_4A_3A_2-A_5A_4-A_5A_2-A_3A_2+1,\\
A_5A_4A_3A_2A_1-A_5A_4A_1-A_5A_2A_3-A_3A_2A_1-A_5A_4A_3
+A_1+A_3+A_5.
\end{gathered}
\]

Hence we see that the denominators to the convergents of
\[
\cfrac{1}{A_1-\cfrac{1}{A_2-\cfrac{1}{A_3-\cfrac{1}{A_4-\cfrac{1}{A_5}}}}},
\]
beginning with 1, form a series signaletically equivalent to that similarly
formed from the fraction
\[
\cfrac{1}{A_5-\cfrac{1}{A_4-\cfrac{1}{A_3-\cfrac{1}{A_2-\cfrac{1}{A_1}}}}};
\]
and the reasoning is of course general, and establishes the theorem in
question.

It seems only proper and natural that I should not leave unstated here the
signaletic properties of the series of \emph{numerators} to the convergents
to $\dfrac{f'x}{fx}$ expanded under the form of a continued fraction.

Let the number of changes of sign in the denominator series for any given
value $a$ of $x$ be called $D(a)$, and for the numerator series $N(a)$. Then
$N(a)-N(b)$ may be equal to, or at most can only differ by a positive or
negative unit from $D(a)-D(b)$. The relation between these differences
depends on the nature of the interval between the greater of the two limits
$a$ and $b$, and the root of $f(x)$ next less than that limit, and of the
interval between the less of the two limits $a$ and $b$, and the root of $fx$
next greater than such limit. If a root of $f'x$ is contained in each such
interval,
\[
N(a)-N(b)=D(a)-D(b)+1;
\]
if a root of $f'x$ is contained within one interval, but no root within the
other,
\[
N(a)-N(b)=D(a)-D(b);
\]
if no root of $f'x$ is contained within either interval,
\[
N(a)-N(b)=D(a)-D(b)-1.
\]

\NFolio{S}{618}I may conclude with noticing that the determinantive form of exhibiting the
successive convergents to an improper continued fraction affords an
instantaneous demonstration of the equation which connects any two
consecutive such convergents as
\[
\frac{N_{\iota-1}}{D_{\iota-1}}\qquad\text{and}\qquad\frac{N_\iota}{D_\iota},
\]
namely
\[
N_\iota D_{\iota-1}-N_{\iota-1}D_\iota=1.
\]
For if we construct the matrix, which for greater simplicity I limit to five
lines and columns,
\[
\matdet{
A,&1,&0,&0,&0\\
1,&B,&1,&0,&0\\
0,&1,&C,&1,&0\\
0,&0,&1,&D,&1\\
0,&0,&0,&1,&E},
\tag{M}
\]
and represent umbrally as
\[
\tworow{a_1,\ a_2,\ a_3,\ a_4,\ a_5}
       {b_1,\ b_2,\ b_3,\ b_4,\ b_5},
\]
and if, by way of example, we take the fourth and fifth convergents, these
will be in the umbral notation represented by
\[
\frac{\tworow{a_2,\ a_3,\ a_4}{b_2,\ b_3,\ b_4}}
     {\tworow{a_1,\ a_2,\ a_3,\ a_4}{b_1,\ b_2,\ b_3,\ b_4}}
\qquad\text{and}\qquad
\frac{\tworow{a_2,\ a_3,\ a_4,\ a_5}{b_2,\ b_3,\ b_4,\ b_5}}
     {\tworow{a_1,\ a_2,\ a_3,\ a_4,\ a_5}
             {b_1,\ b_2,\ b_3,\ b_4,\ b_5}},
\]
respectively. Hence
\[
\begin{aligned}
N_5D_4-N_4D_5={}&
\tworow{a_2,\ a_3,\ a_4,\ a_5}{b_2,\ b_3,\ b_4,\ b_5}
\times
\tworow{a_2,\ a_3,\ a_4,\ a_1}{b_2,\ b_3,\ b_4,\ b_1}\\
&-
\tworow{a_2,\ a_3,\ a_4}{b_2,\ b_3,\ b_4}
\times
\tworow{a_2,\ a_3,\ a_4,\ a_5,\ a_1}
       {b_2,\ b_3,\ b_4,\ b_5,\ b_1},
\end{aligned}
\]
which
\[
\begin{aligned}
={}&
\tworow{a_2,\ a_3,\ a_4,\ a_5}{b_2,\ b_3,\ b_4,\ b_5}
\times
\tworow{a_2,\ a_3,\ a_4,\ a_1}{b_2,\ b_3,\ b_4,\ b_1}\\
&-
\tworow{a_2,\ a_3,\ a_4,\ a_5}{b_2,\ b_3,\ b_4,\ b_5}
\tworow{a_2,\ a_3,\ a_4,\ a_1}{b_2,\ b_3,\ b_4,\ b_1}\\
&+
\tworow{a_2,\ a_3,\ a_4,\ a_5}{b_2,\ b_3,\ b_4,\ b_1}
\times
\tworow{a_2,\ a_3,\ a_4,\ a_1}{b_2,\ b_3,\ b_4,\ b_5}\\
={}&
\tworow{a_2,\ a_3,\ a_4,\ a_5}{b_1,\ b_2,\ b_3,\ b_4}
\times
\tworow{a_1,\ a_2,\ a_3,\ a_4}{b_2,\ b_3,\ b_4,\ b_5},
\end{aligned}
\]
that is
\[
\matdet{1,&B,&1,&0\\0,&1,&C,&1\\0,&0,&1,&D\\0,&0,&0,&1}
\times
\matdet{1,&0,&0,&0\\B,&1,&0,&0\\1,&C,&1,&0\\0,&1,&D,&1}
=1\times1=1,
\]
\NFolio{S}{619}as was to be proved. And the demonstration is evidently general in its
nature. We may treat a proper continued fraction in precisely the same
manner, substituting throughout $\sqrt{(-1)}$ in place of 1 in the generating
matrix, and we shall thus, by the same process as has been applied to improper
continued fractions, obtain
\[
N_{\iota+1}D_\iota-N_\iota D_{\iota+1}
=\{\sqrt{(-1)}\}^{\iota}\times\{\sqrt{(-1)}\}^{\iota}
=(-1)^\iota.
\]

I believe that the introduction of the method of determinants into the
algorithm of continued fractions cannot fail to have an important bearing
upon the future treatment and development of the theory of Numbers\footnote{If in the above matrix (M) we write throughout $\sqrt{(-1)}$ in
place of 1, we have a representation of the numerators and denominators of the
convergents to a proper continued fraction, and such representation gives an
immediate and visible proof of the simple and elegant rule (not stated in the
ordinary treatises on the subject, nor so well known as it deserves to be)
for forming any such numerators or denominators by means of the principal
terms in each; the rule, I mean, according to which the $\iota$th denominator may
be formed from $q_1q_2q_3q_4\ldots q_\iota$ ($q_1,q_2\ldots q_\iota$ being the
successive quotients), and the $\iota$th numerator from $q_2q_3\ldots q_\iota$, by
leaving out from the above products respectively any pair or any number of
pairs of consecutive quotients as $q_\rho q_{\rho+1}$. For instance, from
$q_1q_2q_3q_4q_5$, by leaving out $q_1q_2$, $q_2q_3$, $q_3q_4$ and $q_4q_5$,
we obtain
\[
q_3q_4q_5+q_1q_4q_5+q_1q_2q_5+q_1q_2q_3;
\]
and by leaving out $q_1q_2\times q_3q_4$, $q_1q_2\times q_4q_5$,
$q_2q_3\times q_4q_5$, we obtain $q_5+q_3+q_1$; so that the total denominator
becomes
\[
q_1q_2q_3q_4q_5+q_3q_4q_5+q_1q_4q_5+q_1q_2q_5+q_1q_2q_3+q_1+q_3+q_5;
\]
and in like manner the numerator of the same convergent is
\[
q_2q_3q_4q_5
\left\{1+\frac{1}{q_2q_3}+\frac{1}{q_3q_4}+\frac{1}{q_4q_5}
+\frac{1}{q_2q_3q_4q_5}\right\},
\]
that is
\[
q_2q_3q_4q_5+q_4q_5+q_2q_5+q_2q_3+1.
\]

The most cursory inspection of the form of the generating matrix will show at
once the reason of this rule. It may furthermore be observed, that every
progression of terms constructed in conformity with the equation
\[
u_n=a_nu_{n-1}-b_nu_{n-2}+c_nu_{n-3}\pm\&c.,
\]
may be represented as an ascending series of principal coaxal determinants
to a common matrix. Thus if each term in such progression is to be made a
linear function of the three preceding terms, it will be representable by
means of the matrix
\[
\begin{matrix}
A,&B,&C'',&0,&0\\
1,&A',&B'',&C''',&0\\
0,&1,&A'',&B''',&C''''\\
0,&0,&1,&A''',&B''''\\
0,&0,&0,&1,&A''''
\end{matrix}
\]
indefinitely continued, which gives the terms
\[
1,\quad A,\quad AA'-B,\quad AA'A''-BA''-AB''+C'',\quad \&c.
\]}.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{62}{1853}{Note on a Remarkable Modification of Sturm’s Theorem, and on a New Rule for Finding Superior and Inferior Limits to the Roots of an Equation}
\PaperTitle{\NFolio{S}{620}Note on a Remarkable Modification of Sturm's Theorem, and on a New Rule for Finding Superior and Inferior Limits to the Roots of an Equation}\SourceLine{Philosophical Magazine, VI. (1853), pp.~14--20}

In my paper on this subject in the preceding Number of the
\emph{Magazine}, I showed how by means of the quotients
$a_1x+b_1,\ a_2x+b_2\ldots a_nx+b_n$, obtained by throwing
$\dfrac{f'x}{fx}$ under the form of a continued fraction, the process for
finding the signaletic index for any given value of $x$ in the series for
determining the number of real roots of $fx$ within given limits was reduced
to performing two sets of $n$ multiplications and as many additions or
subtractions. But by means of a very simple observation, I can now show that
the second and more laborious set of multiplications may be dispensed with
and replaced by the simple operation of finding reciprocals, which can be
done by mere inspection by means of Barlow's or similar tables, which are
familiar to all computers. If we call the quotients
\[
a_1x+b_1,\quad a_2x+b_2\ldots a_nx+b_n,
\]
we must, as explained in the preceding article, find the $n$ numerical values
$\mu_1,\mu_2\ldots\mu_n$ which these quotients assume for any assigned value
of $x$. This being done, the signaletic index corresponding to such value of
$x$, that is the number of continuations of sign in the signaletic series
\[
1,\quad \mu_1,\quad \mu_1\mu_2-1,\quad
\mu_3\mu_2\mu_1-\mu_3-\mu_1,\quad \&c.,
\]
is evidently the number of positive terms in the series
\[
\frac{1}{\mu_1},\quad
\cfrac{1}{\mu_2-\cfrac{1}{\mu_1}},\quad
\cfrac{1}{\mu_3-\cfrac{1}{\mu_2-\cfrac{1}{\mu_1}}},\quad
\ldots\quad
\cfrac{1}{\mu_n-\cfrac{1}{\mu_{n-1}-\ddots-\cfrac{1}{\mu_1}}}.
\]

\NFolio{S}{621}These terms may be found with the utmost facility in succession from one
another; for if $M_\iota$ be one of them, the next will be
$(\mu_{\iota+1}-M_\iota)^{-1}$. Thus, then, the necessity for the more operose set of
multiplications is done away with, and the actual labour of computation
reduced much more than 50 per cent. below that required by the method
indicated in the preceding article on the subject. I need hardly add, that the
old method of Sturm would admit of a similar abbreviation; but in using it we
should be subjected to the great practical disadvantage of having to begin
with the more heavy and complicated quotients $\mu_n,\mu_{n-1}$, \&c.
instead of $\mu_1,\mu_2$, \&c., which would very greatly enhance the labour
of computation. I will conclude by a remark of some interest under an
algebraical point of view.

It has been stated that the denominators of the successive convergents to
\[
\cfrac{1}{q_n-\cfrac{1}{q_{n-1}-\cfrac{1}{q_{n-2}-\ddots-\cfrac{1}{q_1}}}}
\quad \&c.
\]
are equivalent (to a constant factor \emph{près}) with the Sturmian functions,
and the reader may be curious to know something of the nature of the
signaletically equivalent series formed by the denominators of the
convergents to the direct fraction
\[
\cfrac{1}{q_1-\cfrac{1}{q_2-\cfrac{1}{q_3-\ddots-\cfrac{1}{q_n}}}}
\quad \&c.
\]

These denominators are (abstracting from a constant factor not affecting the
signs) the Sturmian residues resulting from performing the process of common
measure between $f'x$ and $f_1x$; $f_1x$ being related in a remarkable manner
in point of form to $f'x$. Call the roots of $fx$ $a_1,a_2\ldots a_n$; we know
that $f'x$ is
\[
\sum\{(x-a_2)(x-a_3)\ldots(x-a_n)\},
\]
and I am able to state that $f_1x$ is (to a constant factor \emph{près}) equal
to
\[
\sum\bigl[\zeta(a_2,a_3\ldots a_n)
\{(x-a_2)(x-a_3)\ldots(x-a_n)\}\bigr],
\]
$\zeta(a_2,a_3\ldots a_n)$ denoting the product of the squares of the
differences between the $(n-1)$ quantities $a_2,a_3\ldots a_n$. Accordingly it
will be seen that whenever $x$ is indefinitely near, whether on the side of
excess or defect, to a real root of $fx$, $f'x$ and $f_1x$ will have the same
sign; which serves to show, upon an independent and specific algebraical
ground, why the two series of residues corresponding to $\dfrac{f'x}{fx}$ and
$\dfrac{f_1x}{fx}$ are (as by a deduction from a general principle they have
been previously shown to be) \emph{rhizoristically} equivalent.

\Cen{\NFolio{S}{622}\emph{Observation.}}

In comparing the relative merits of the old and new methods of substitution
for the purposes of Sturm's theorem, the effect of the introduction of
positive multipliers into the dividends in order to keep all the numerical
quantities integral ought not to be disregarded. If we call the quotients
corresponding to this modification of the dividends $Q_1,Q_2,Q_3,Q_4$, \&c.,
and the factors thus introduced $m_1,m_2,m_3,m_4$, \&c., the true quotients
will be
\[
\frac{Q_1}{m_1},\quad
\frac{m_1}{m_2}Q_2,\quad
\frac{m_2}{m_1m_3}Q_3,\quad
\frac{m_1m_3}{m_2m_4}Q_4,\quad \&c.;
\]
and it will be found that we may employ as our rhizoristic index either the
number of continuations of sign in the series
\[
1,\quad Q_1,\quad Q_2Q_1-m_2,\quad
Q_3(Q_2Q_1-m_2)-m_3Q_1,\quad \&c.
\]
the law of formation of the successive terms $u_0,u_1,u_2$, \&c. being
\[
u_{\iota+1}=Q_{\iota+1}u_\iota-m_{\iota+1}u_{\iota-1},
\]
or the number of positive signs in the series
\[
Q_1,\quad Q_2-\frac{m_2}{Q_1},\quad
Q_3-\cfrac{m_3}{Q_2-\cfrac{m_2}{Q_1}},\quad \&c.
\]
the law of formation of the successive terms $v_1,v_2,v_3$, \&c. being
\[
v_\iota=Q_\iota-\frac{m_\iota}{v_{\iota-1}}.
\]
There may therefore, in fact, be in each case $(n-1)$ more multiplications
than have been taken account of in the text above.

If integer numbers be used \emph{throughout} (so that accordingly the $u$
series is that made use of), the total number of multiplications will in
general be $n+2(n-1)$\begingroup \footnote{If all
the extraneous factors are units, the number of multiplications (like that of
the additions) would be $2n-1$, and not $2n$, as inadvertently stated in the
preceding number of the \emph{Magazine}.}\endgroup{} or $3n-2$; the old
method, as previously stated, would require $\frac12n(n+1)$ multiplications;
for if we call any one of the Sturmian functions
\[
A_0x^\iota+A_1x^{\iota-1}+A_2x^{\iota-2}+\ldots+A_\iota,
\]
we shall, using the most abbreviated method of computation, have to calculate
successively
\[
xA_0+A_1,\quad x(xA_0+A_1)+A_2,\quad \&c.,
\]
\NFolio{S}{623}giving rise to $\iota$ operations (but, it must be admitted, with the practical
advantage of the use of a constant multiplier); and as $\iota$ may take all values
from $n$ to 1, the total number of such operations will be
$\frac12n(n+1)$. When $n=4$,
\[
\frac12n(n+1)=3n-2.
\]
Consequently (if it be thought necessary to adhere to integers throughout),
for values of $n$ not exceeding 4, the old method would be probably the more
expeditious.

\Sub{Addendum.}

\Cen{\emph{On a method of finding Superior and Inferior Limits to the real Roots\\
of any Algebraical Equation.}}

The theory above considered has incidentally led me to the discovery of a new
and very remarkable method for finding superior and inferior limits to the
real roots of any algebraical equation. Suppose in general that
\[
\frac{N}{D}
=\cfrac{1}{q_1+\cfrac{1}{q_2+\cfrac{1}{q_3+\ddots+\cfrac{1}{q_n}}}};
\]
then it is easily seen that
\[
D=M_1M_2M_3\ldots M_n,
\]
where
\[
M_1=q_1,\quad M_2=q_2+\frac{1}{q_1},\quad
M_3=q_3+\frac{1}{M_2}\ldots
M_n=q_n+\frac{1}{M_{n-1}}.
\]

In general let any numerical quantity within brackets be used to denote its
\emph{positive} numerical value; so that, for instance, whether $q=\pm3$,
$(q)$ will equally denote $+3$.

And now suppose that neither $q_1$ nor $q_n$, the first or last of the
quotients, lies between $+1$ and $-1$, and that no one of the intermediate
quotients $q_2,q_3\ldots q_{n-1}$ lies between $+2$ and $-2$; so that, in
other words,
\[
(q_1)>1,\quad(q_2)>2,\quad(q_3)>2\ldots(q_{n-1})>2,\quad(q_n)>1;
\]
then, I say, that $M_1,M_2,M_3\ldots M_n$ will have the same signs as
$q_1,q_2,q_3\ldots q_n$ respectively; for
\[
M_1=q_1,
\]
therefore
\[
(M_1)>1;
\]
but
\[
M_2=q_2+\frac{1}{M_1},
\]
\NFolio{S}{624}therefore
\[
(M_2)=(q_2)\pm\left(\frac{1}{M_1}\right)>2\pm1;
\]
therefore
\[
M_2\text{ has the same sign as }q_2,\quad
\text{and \emph{also} }(M_2)>1;
\]
therefore in like manner,
\[
(M_3)\text{ has the same sign as }q_3,\quad
\text{and \emph{also} }(M_3)>1;
\]
therefore in like manner,
\[
(M_4)\text{ has the same sign as }q_4,\quad
\text{and \emph{also} }(M_4)>1;
\]
and so on until we come to $M_{n-1}$, and we shall find
\[
M_{n-1}\text{ of the same sign as }q_{n-1},\quad
\text{and \emph{also} }(M_{n-1})>1.
\]
Finally,
\[
M_n=q_n\pm\frac{1}{M_{n-1}},
\]
where $(q_n)>1$ and $\left(\dfrac{1}{M_{n-1}}\right)<1$, therefore
\[
M_n\text{ has the same sign as }q_n;
\]
but we cannot say (nor is there any occasion to say) that $(M_n)>1$;
therefore
\[
D=M_1M_2M_3\ldots M_n\text{ has the same sign as }q_1q_2q_3\ldots q_n.
\]

Now let $fx$ be any given function of $x$ of the $n$th degree, and $\phi x$
any \emph{assumed} function whatever of $x$ of the $(n-1)$th degree, and let
\[
\frac{\phi x}{fx}
=\cfrac{1}{q_1+\cfrac{1}{q_2+\cfrac{1}{q_3+\ddots\cfrac{1}{q_n}}}},
\]
where $q_1,q_2,q_3\ldots q_n$ are now supposed to be linear functions of
$x$, which, except for \emph{special relations} between $f$ and $\phi$, will
always exist, and can be found by the ordinary process of successive division.

Write down the $n$ pairs of equations,
\[
\begin{aligned}
u_1&=q_1+1=0,\quad u_2=q_2+2=0,\quad u_3=q_3+2=0\ldots
u_n=q_n+1=0,\\
u'_1&=q_1-1=0,\quad u'_2=q_2-2=0,\quad u'_3=q_3-2=0\ldots
u'_n=q_n-1=0.
\end{aligned}
\]

If the greatest of the values of $x$ determined from these $2n$ equations be
called $L$, and the least of these values be called $\Lambda$, it may easily
be made out that between $+\infty$ and $L$, each of the quantities
$q_1,q_2,q_3\ldots q_n$ will remain unaltered in sign; and between $-\infty$
and $\Lambda$ also the same invariability of sign obtains; and, moreover,
between $+\infty$ and $L$, and between $\Lambda$ and $-\infty$,
$(q_1),(q_2)\ldots(q_{n-1}),(q_n)$ will be respectively greater than
$1,2\ldots2,1$. Consequently, by virtue of the preceding theorem, between
$+\infty$ and $L$, and between $\Lambda$ and $-\infty$, $D$ will always
retain the same sign as $q_1q_2q_3\ldots q_n$,
\NFolio{S}{625}and therefore no root of $fx$ will be contained within either such interval.
And hence $fx$, which is manifestly identical with $D$ (the denominator of
the continued fraction last above written), affected with a certain constant
factor, will retain an invariable sign within each such interval respectively.
Hence, then, the following rule.

Calling $q_1,q_2,q_3\ldots q_n$ respectively
\[
a_1x-b_1,\quad a_2x-b_2,\quad a_3x-b_3\ldots a_nx-b_n,
\]
if we form the $2n$ quantities
\[
\frac{b_1\pm1}{a_1},\quad
\frac{b_2\pm2}{a_2},\quad
\frac{b_3\pm2}{a_3}\ldots
\frac{b_{n-1}\pm2}{a_{n-1}},\quad
\frac{b_n\pm1}{a_n},
\]
the greatest of these will be a superior limit, and the least of them an
inferior limit to the roots of $fx$.

The values of these fractions will depend upon the form of the assumed
subsidiary function $\phi$. Hence, then, arises a most curious question for
future discussion---\emph{to wit}, to discover whether in any case the
subsidiary function can be so assumed as that the superior limit can be
brought to coincide with the greatest, or the inferior limit with the least
real root, supposing that there are any real roots. I believe that it will be
found that this is always impossible to be done. Then, again, if all the roots
are imaginary, can \emph{inconsistent limits} (evincing this imaginariness) be
obtained by giving different forms to the subsidiary function, which would be
the case if we could find that the superior limit brought out by one form were
less than the inferior limit brought out by another, or the inferior limit
brought out by one form greater than the superior brought out by another?
If, as I suspect, this also can never be done, then the general question
remains to determine for all cases the form to be given to the subsidiary
function, which will make the interval between either limit and its nearest
root, or between the two limits themselves, a minimum. Thus, it appears to
me, a fine field of research is thrown open to those who are interested in
the theory of maxima minimorum, and minima maximorum, and one likely to lead
to unexpected and important discoveries [cf. p.~533 above, and the Author's
footnote, p.~495].

It may be asked how is the above rule to be applied if any of the leading
coefficients in $\phi x$, or of the successive residues of $fx$ and $\phi x$
vanish; in which case, instead of the coefficients being linear, some of them
will be, as in fact all might be, polynomial functions of $x$. The rule, it
may be proved, will still subsist.

Equating the first and last quotients each of them to $+1$ and to $-1$, and
the intermediate ones to $+2$ and to $-2$, the greatest root of all the
equations so formed continues to be a superior, and the least root an inferior
\NFolio{S}{626}limit to the roots of $fx$. Nor is it ever necessary, even in these special
cases, actually to \emph{solve} any of these equations; for evidently it will
be sufficient to find a superior limit and an inferior limit to each of them,
and adopt the greatest of the superior and the least of the inferior limits as
the superior and inferior limits to the roots of the given equation. Thus,
then, we should have to repeat upon the quotients increased and diminished by
1 or 2 (as the case may be), the same process as is supposed to be originally
applied to $fx$, and thus by a continued process of \emph{trituration} (since
every new function so to be operated upon is of a lower degree than the
original function) we must finally descend to linear equations exclusively.

It is interesting thus to see that there are no failing cases in the
application of the rule, and that a solution of equations of a higher degree
than the first is never necessary. But as a matter of fact, the chances are
infinitely improbable (if $\phi x$ is chosen at random), of any of the
quotients after the first ceasing to be linear; and the first is of course
linear, provided that the degree of $\phi x$ is taken only one unit below that
of $fx$.

In working with Sturm's theorem, a system of quotients is supplied ready to
hand; and these quotients, by virtue of the rule given above, may be used to
assign a superior and inferior limit in the first instance, before setting
about to determine the distribution of the roots between these limits by aid
either of these same quotients or of the residues. For the change of sign of
the residues required by the Sturmian process will only affect the signs, and
not the forms of the quotients; but in the application of the above rule for
finding the limits, the sign of any quotient is evidently immaterial.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{63}{1853}{On the New Rule for Finding Superior and Inferior Limits to the Real Roots of any Algebraical Equation}
\PaperTitle{\NFolio{S}{627}On the New Rule for Finding Superior and Inferior Limits to the Real Roots of any Algebraical Equation}\SourceLine{Philosophical Magazine, VI. (1853), pp.~138--140}

\textsc{The} lemma accessory to the demonstration of the rule for finding
limits to the roots of an equation, given in the addendum to
my paper in the \emph{Magazine} for this month, admits of two successive and
large steps of generalization, in which the scope of the principal theorem
will participate in an equal degree.

\medskip
\noindent 1.\quad Whatever the signs may be of $q_1,q_2,q_3\ldots q_r$, the
denominator of the continued fraction
\[
\cfrac{1}{q_1+\cfrac{1}{q_2+\cfrac{1}{q_3\cdots\cfrac{1}{q_r}}}}\Sic{225}
\]
will have the same sign as $q_1q_2q_3\ldots q_r$, provided that
\[
\begin{gathered}
{[q_1]}>\mu_1,\quad
[q_2]>\mu_2+\frac{1}{\mu_1},\quad
[q_3]>\mu_3+\frac{1}{\mu_2}\ldots\\
\ldots [q_{r-1}]>\mu_{r-1}+\frac{1}{\mu_{r-2}},\quad
[q_r]>\frac{1}{\mu_{r-1}},
\end{gathered}
\]
where $\mu_1,\mu_2\ldots\mu_{r-1}$ signify any \emph{positive} quantities
whatsoever; in the particular case where
$\mu_1=\mu_2=\mu_3=\ldots=\mu_{r-1}=1$, we fall back upon the lemma as
originally stated.

\medskip
\noindent 2.\quad But the lemma admits of another modification, which will in
general impose far less stringent limits upon the arithmetical values of the
series of $q$'s.

Let all the possible sequences of $q$'s be taken which present only
variations of sign; for example if the entire series be $q_1,q_2,q_3,q_4$,
and the corresponding algebraical signs are $+--+$, we shall have the two
sequences $q_1,q_2; q_3,q_4$.
 If the entire series be $q_1,q_2,q_3\ldots q_{15}$, and the signs be
\[
-\; -\; -\; +\; -\; +\; +\; +\; +\; -\; +\; +\; +\; +\; -,
\]
\NFolio{S}{628}then the sequences to be taken will be
\[
q_3,q_4,q_5,q_6;\qquad q_9,q_{10},q_{11};\qquad q_{14},q_{15},
\]
and so in general.

Suppose, now, that $q_{\rho+1},q_{\rho+2}\ldots q_{\rho+i}$ are the terms of any one
such sequence. Then, provided that
\[
[q_{\rho+1}]>\mu_1,\quad
[q_{\rho+2}]>\mu_2+\frac{1}{\mu_1}\ldots
q_{\rho+i-1}\Sic{226}>\mu_{i-1}+\frac{1}{\mu_{i-2}},
\]
and
\[
q_{\rho+i}>\frac{1}{\mu_{i-1}},
\]
(it being understood that the values of $\mu_1,\mu_2\ldots\mu_{i-1}$ are
perfectly arbitrary, except being subject to the condition of being all
positive, and that there are as many distinct and independent systems of
such values as there are sequences of variations of sign), it will continue
to be true (and capable of being demonstrated to be so by precisely the same
reasoning as was applied to the demonstration of the lemma in its original
form) that the denominator of
\[
\cfrac{1}{q_1+\cfrac{1}{q_2+\cdots\cfrac{1}{q_r}}}
\]
will have the same sign as the product $q_1q_2q_3\ldots q_r$. It will be
observed that, as regards the \emph{residual} quotients not comprised in any
sequence, their values are absolutely unaffected by any condition whatever.
As a direct consequence from this lemma, we derive the following greatly
improved \emph{Theorem} for the discovery of the limits.

Let, as before, $fx=0$ be any given algebraical equation; $\phi x$ any
assumed arbitrary function of $x$ of an inferior degree to that of $fx$; and
let
\[
\frac{\phi x}{fx}
=\cfrac{1}{X_1+\cfrac{1}{X_2+\cfrac{1}{X_3+\cdots\cfrac{1}{X_r}}}};
\]
let the leading coefficients of $X_1,X_2,X_3\ldots X_r$ be
$q_1,q_2,q_3\ldots q_r$, and let this latter series be divided into sequences
of variations and residual terms not comprised in any such sequence, as
explained above. Let the $X$'s corresponding to the residual terms be called
\[
P_1,P_2\ldots P_\omega,
\]
and let the successive sets of $X$'s corresponding to the sequences be
called respectively
\[
\begin{gathered}
V_1,V_2\ldots V_\rho,\\
V'_1,V'_2\ldots V'_{\rho'},\\
V''_1,V''_2\ldots V''_{\rho''},\\
\dotfill\\[-0.5ex]
(V_1),(V_2)\ldots(V_{(\rho)}).
\end{gathered}
\]

\NFolio{S}{629}And let
\[
\begin{aligned}
X={}&P_1P_2\ldots P_\omega\\
&\times(V_1^2-c_1^2)(V_2^2-c_2^2)\ldots(V_\rho^2-c_\rho^2)\\
&\times(V_1^{\prime 2}-c_1^{\prime 2})(V_2^{\prime 2}-c_2^{\prime 2})
       \ldots(V_{\rho'}^{\prime 2}-c_{\rho'}^{\prime 2})\\
&\hspace{5em}\&c.\hspace{7em}\&c.\\
&\times\{(V_1)^2-(c_1)^2\}\{(V_2)^2-(c_2)^2\}\ldots
       \{(V_{(\rho)})^2-(c_{(\rho)})^2\},
\end{aligned}
\]
where, in general, any system of values
\[
c_1,c_2,c_3\ldots c_{\rho-1},c_\rho,
\]
represents
\[
\mu_1,\quad \mu_2+\frac{1}{\mu_1}\ldots
\mu_{\rho-1}+\frac{1}{\mu_{\rho-2}},\quad
\frac{1}{\mu_{\rho-1}}.
\]
Then the largest root of $X=0$ is a superior limit, and the smallest root of
$X=0$ is an inferior limit to the real roots of $fx=0$; and if $X=0$ has no
real roots, neither will $fx=0$ have any. For the complete demonstration and
some further developments of this theorem see the forthcoming number of
Terquem's \emph{Nouvelles Annales} for the present month\begingroup \endgroup{}.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{64}{1853}{Note on the New Rule of Limits}
\PaperTitle{\NFolio{S}{630}Note on the New Rule of Limits}\SourceLine{Philosophical Magazine, VI. (1853), pp.~210--213}

\textsc{It} may appear like harping too long on the same string to add any
further remarks on the rule relating to so simple and elementary a matter as
that of assigning limits to the roots of a given algebraical equation; but it
will be remembered that some of the greatest masters of analysis, including
the honoured names of Newton and Cauchy, have not disdained to treat, and to
give to the world their comparatively imperfect results on this very subject.
I hope, therefore, to stand excused of any undue egotism in adding some
observations which may tend to present, under a clearer aspect and more
finished form, the new and beautifully flexible rule laid before the readers
of this \emph{Magazine} in the two preceding Numbers.

Firstly, I observe that any succession of signs may be considered as made up
of, and decomposable into, sequences of changes exclusively, if we agree to
consider, where necessary, a single isolated sign $+$ or $-$ as a sequence of
zero changes. Thus, for instance,
\[
+\; -\; -\; +\; +\; +\; +\; -\; +\; +\; +\; -\; +\; -\; -
\]
may be treated as made up of the variation sequences
\begingroup \[
+-,\quad -+,\quad +,\quad +,\quad +-+,\quad +,\quad +-+-,\quad
-\mbox{\footnotemark}.
\]
\footnotetext{The rule is, that the given series of signs is to be separated
into distinct sequences of variations, so that the final term of one sequence
and the initial term of the next shall form a continuation, that is we must
have variation sequences connected together by continuations at their
joinings.}
\endgroup

Secondly, I observe that if $X_1,X_2\ldots X_i$ be all linear functions of
$x$, and the signs of the coefficients of $x$ in these functions constitute
a single unbroken series of variations, the denominator of the continued
fraction
\[
\cfrac{1}{X_1+\cfrac{1}{X_2+\cfrac{1}{X_3+\cdots\cfrac{1}{X_i}}}}
\]
(reduced to the form of an ordinary algebraical fraction) will have all its
roots real.

\NFolio{S}{631}Thirdly, suppose, for greater simplicity, that $\phi x$ is of one degree in
$x$ lower than $fx$, and that by the ordinary process of common measure we
obtain
\[
\frac{\phi x}{fx}
=\cfrac{1}{X_1+\cfrac{1}{X_2+\cfrac{1}{X_3+\cdots\cfrac{1}{X_n}}}},
\]
where $X_1,X_2,X_3\ldots X_n$ are all of them linear functions of $x$.

Let $X_1,X_2\ldots X_n$ be divided into distinct and unblending sequences,
\[
X_1X_2\ldots X_i,\quad
X_{i+1}X_{i+2}\ldots X_{i'},\quad
X_{i'+1}\ldots X_{i''},\quad\ldots,\quad
X_{(i)+1}X_{(i)+2}\ldots X_n;
\]
so that in each sequence the signs of the coefficients of $x$ present a
single unbroken series of variations, which by virtue of observation (1), may
be considered to be always capable of being done, and let
\[
\begin{aligned}
\frac{\phi_1x}{f_1x}
 &=\cfrac{1}{X_1+\cfrac{1}{X_2+\cfrac{1}{X_3+\cdots\cfrac{1}{X_i}}}},\\
\frac{\phi_2x}{f_2x}
 &=\cfrac{1}{X_{i+1}+\cfrac{1}{X_{i+2}\cdots\cdots\cfrac{1}{X_{i'}}}},\\
&\makebox[16em]{\dotfill}\\
&\makebox[16em]{\dotfill}\\
\frac{(\phi)x}{(f)x}
 &=\cfrac{1}{X_{(i)+1}+\cdots\cdots\cdots\cfrac{1}{X_n}};
\end{aligned}
\]
then, according to observation (2), the equations
\[
f_1x=0,\quad f_2x=0\ldots(f)x=0,
\]
have each of them all their roots real; and the observation now to be made is,
that the highest of the highest roots and the lowest of the lowest roots of
these equations furnish respectively a superior and inferior limit to the
roots of $fx=0$\begingroup \footnote{This
theorem may be more concisely stated as follows:---``If $U$ with any
subscript be understood to mean a linear function of $x$ in which the sign of
the coefficient of $x$ is constant, then the finite roots of the equation
\[
\cfrac{1}{U_1-\cfrac{1}{U_2-\cfrac{1}{U_3-\cdots
\cfrac{1}{U_i+\cfrac{1}{U_{i+1}-\cfrac{1}{U_{i+2}-\cdots
\cfrac{1}{U_{i'}+\cdots\cfrac{1}{U_{(i)+1}-\cfrac{1}{U_{(i)+2}-
\cdots\cfrac{1}{U_n}}% U_n
}% U_(i)+2
}% U_(i)+1
}% U_i'
}% U_i+2
}% U_i+1
}% U_i
}% U_3
}% U_2
=\infty
\]
lie between the greatest and least finite roots of the equations
\[
\begin{gathered}
\cfrac{1}{U_1-\cfrac{1}{U_2-\cdots\cfrac{1}{U_i}}}=\infty,\\
\cfrac{1}{U_{i+1}-\cfrac{1}{U_{i+2}-\cdots\cfrac{1}{U_{i'}}}}=\infty,\\
\makebox[12em]{\dotfill}\\
\makebox[12em]{\dotfill}\\
\cfrac{1}{U_{(i)}-\cfrac{1}{U_{(i)+1}-\cdots\cfrac{1}{U_n}}}=\infty.
\end{gathered}
\]''

 The theorem under this form suggests a much more general one relating to
para-symmetrical determinants, that is determinants partly normal and partly
\emph{gauche}, which will be given hereafter; one example among the many
confirming the importance of the view first stated in this \emph{Magazine} by
the author of this paper, whereby continued fractions are incorporated with
 the doctrine of determinants.}\endgroup{}.

\NFolio{S}{632}N.B. The single root of any one or more of these which may be of the first
degree in $x$ is to be treated, in applying the preceding observation, as
being at the same time the highest and the lowest root of such equation or
equations.

Fourthly and lastly, the problem of assigning limits to the roots of $fx=0$
reduces itself to that of finding limits to
\[
f_1x=0,\quad f_2x=0\ldots(f)x=0;
\]
for the greatest and least of these collectively will evidently, \emph{à
fortiori}, by virtue of the preceding observation, be limits to the roots of
$fx=0$. Of any such of these as are linear, the root or roots themselves may
be treated as known; leaving these out of consideration, the functional part
of any other of them, such as $f_1x$, is the denominator of a continued
fraction of the form
\[
\cfrac{1}{(a_1x+b_1)+\cfrac{1}{(a_2x+b_2)+\cfrac{1}{(a_3x+b_3)+
\cdots\cfrac{1}{(a_ix+b_i)}}}},
\]
in which $a_1,a_2,a_3\ldots a_i$ present a single sequence of variations of
sign, and the limits to the roots of $f_1x=0$ may be found as follows.

Form the two systems of equations (in which
$\mu_1,\mu_2\ldots\mu_{i-1}$ are numerical quantities having all the same
algebraical sign, but are otherwise arbitrary and independent),
\[
{\setlength{\arraycolsep}{3pt}%
\begin{array}{rcl|rcl}
a_1x+b_1&=&\mu_1
&a_1x+b_1&=&-\mu_1\\[0.4ex]
a_2x+b_2&=&-\mu_2-\dfrac{1}{\mu_1}
&a_2x+b_2&=&\mu_2+\dfrac{1}{\mu_1}\\[0.8ex]
a_3x+b_3&=&\mu_3+\dfrac{1}{\mu_2}
&a_3x+b_3&=&-\mu_3-\dfrac{1}{\mu_2}\\[0.7ex]
\multicolumn{3}{c|}{\dotfill}&\multicolumn{3}{c}{\dotfill}\\[-0.1ex]
a_{i-1}x+b_{i-1}&=&(-)^{i-2}\mu_{i-1}
 +\dfrac{(-)^{i-2}}{\mu_{i-2}}
&a_{i-1}x+b_{i-1}&=&(-)^{i-1}\mu_{i-1}
 +\dfrac{(-)^{i-1}}{\mu_{i-2}}\\[1ex]
a_ix+b_i&=&\dfrac{(-)^{i-1}}{\mu_{i-1}}
&a_ix+b_i&=&\dfrac{(-)^i}{\mu_{i-1}}
\end{array}
}
\]
 then (supposing $\mu_1$ to have the same sign as $a_1$) the highest of the
values of $x$ obtained from the first system, and the lowest of the values of
$x$ found from the second system of these equations, will be a superior and
inferior limit respectively to the roots of $f_1x=0$; and so for all the rest
of the equations
\[
f_2(x)=0,\quad f_3(x)=0\ldots(f)x=0,
\]
excluding those of the first degree.

It will be seen that the theorems contained in the observations (3) and (4)
combined (which presuppose the statements made in observations (1)
\NFolio{S}{633}and (2)), contain between them the theorem given in the last Number of the
\emph{Magazine}, but rendered in one or two particulars more
simple and precise, and, as it were, reduced to its lowest terms. In the whole
course of my experience I never remember a theory which has undergone so many
successive transformations in my mind as this very simple one, since the day
when I first unexpectedly discovered the germ of it in results obtained for
quite a different purpose. In fact, it never entered into my thoughts that in
so beaten a track, and in so hackneyed a subject as that of finding numerical
limits to the roots of an equation, there was left anything to be discovered;
and my sole merit, if any, in bringing the new rule to light, consists in
having been able to detect the presence and appreciate the value of a truth
which fortune or providence had put into my hands.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{65}{1853}{The Algebraical Theory of the Secular-Inequality Determinantive Equation Generalized}
\PaperTitle{\NFolio{S}{634}The Algebraical Theory of the Secular-Inequality Determinantive Equation Generalized}\SourceLine{Philosophical Magazine, VI. (1853), pp.~214--216}

\noindent\textsc{Art. 1.}\quad Let
\[
\begin{aligned}
X_1={}&ax+\alpha,\\
X_2={}&\left[
\begin{matrix}
ax+\alpha,&bx+\beta\\
bx+\beta,&cx+\gamma
\end{matrix}
\right],\\
X_3={}&\left[
\begin{matrix}
ax+\alpha,&bx+\beta,&dx+\delta\\
bx+\beta,&cx+\gamma,&ex+\epsilon\\
dx+\delta,&ex+\epsilon,&fx+\phi
\end{matrix}
\right]\quad \&c.,
\end{aligned}
\]
and let the first coefficients of $X_1,X_2,X_3$, \&c. have all the same sign;
then I say that the roots of any such function as $X_i$ will be all real, and
will lie respectively in the intervals comprised between $+\infty$, the
successive descending roots of $X_{i-1}$ and $-\infty$. When $a=1,c=1,f=1$,
\&c., and $b=0,d=0,e=0$, \&c., $X_i=0$ becomes the well-known
secular-inequality equation.

\emph{Demonstration.} For greater simplicity, let all the first coefficients
be taken positive, and suppose the theorem proved up to $i$, it will be true
for $i+1$. For by a well-known property of symmetrical determinants, when
$X_i=0$, $X_{i-1}$ and $X_{i+1}$ will have contrary signs. Let the roots of
$X_{i-1}$ be
\[
h_1,h_2\ldots h_{i-1},
\]
and the roots of $X_i$,
\[
k_1,k_2\ldots k_{i-1},k_i.
\]
When $x=k_1$, which is greater than $h_1$, the greatest root of $X_{i-1}$
will be positive; when $x=k_2$, which lies between the first and second roots
of $X_{i-1}$, $X_{i-1}$ will be negative; and so on, $X_{i-1}$ alternately
becoming positive and negative as we pass from root to root of $X_i$.

Hence $X_{i+1}$, which is positive when $x=\infty$, becomes negative when
$x=k_1$, positive again when $x=k_2$, and so alternately; being finally, when
$x=k_i$, positive or negative, and when $x=-\infty$, negative or positive,
according as $i$ is even or odd. Hence $X_{i+1}$, which changes sign $i+1$
times between $+\infty$ and $-\infty$, must have all its roots real, and lying
severally in the intervals included between $+\infty$, the successive roots
of $X_i$ and $-\infty$. Hence if the theorem be true for $i-1$ and $i$, it is
true for all numbers above $i$; but if we take
\[
ax+\alpha\quad\hbox{and}\quad
\left[
\begin{matrix}
ax+\alpha,&bx+\beta\\
bx+\beta,&cx+\gamma
\end{matrix}
\right]
\]
\NFolio{S}{635}the latter is $(ax+\alpha)(cx+\gamma)-(bx+\beta)^2$, which is positive for
$x=\infty$, negative for $ax+\alpha=0$, and positive for $x=-\infty$. Hence
the theorem is true for $X_1$ and $X_2$, and therefore universally.

In the above demonstration it was supposed that the leading coefficients are
all positive; but the demonstration will be precisely the same, \emph{mutatis
mutandis}, if they are all negative.

\medskip
\noindent Art. 2.\quad And \emph{much more generally} it may be shown, in like
manner, that if the successions of signs, in the series consisting of the sign
$+$ followed by the signs of the principal coefficients in
$X_1,X_2\ldots X_{m+n}$, consist of $m$ variations and $n$ continuations, the
number of real roots of the equation $X_{m+n}=0$ will be \emph{at least} as
great as the positive value of the difference between $m$ and $n$. This
theorem, moreover, remains true if $X_1,X_2,X_3$, \&c. be formed from a
symmetrical matrix, in which the terms, instead of being linear functions of
$x$, are any odd-degreed rational integral functions of $x$, or fractional
functions of which the numerators (when rendered prime to their denominators)
are odd-degreed functions of $x$. My friend M. Borchardt, who has so
beautifully effected the decomposition of my formulæ for the Sturmian
criteria of reality into the sums of squares for the secular-inequality form
of the equation, may now, if he pleases, tax his ingenuity to effect a similar
decomposition for the general case supposed in Art.~1\begingroup \footnote{So, too, my own more simple method
for proving the omni-reality of the roots of the secular-inequality equation,
August 1852, ought to be capable of being extended to the
general form in Art.~1, that is we ought to be able to prove that the equation
whose roots are the squares of the roots of $X_i=0$ will have all its
coefficients alternately negative and positive. If we take for example $i=2$,
the equation to the squares of the roots becomes
\[
(ac-b^2)^2x^2-
\{(a\gamma+c\alpha-2b\beta)^2+2(b^2-ac)(\alpha\gamma-\beta^2)\}x
+(\alpha\gamma-\beta^2)^2=0;
\]
and we have to prove that the coefficient of $-x$ in this equation is
essentially positive when $ac-b^2$ is positive: this may be shown by various
modes of decomposition; amongst others, by writing the coefficient in
question under the form
\[
\frac{1}{c^2}\{(c^2\alpha+\gamma b^2-2bc\beta)^2
+\gamma^2(ac-b^2)^2+2(b\gamma-c\beta)^2(ac-b^2)\}.
\]
In general, if $L$ is essentially positive when $L_1,L_2\ldots L_i$ are
positive, then, discarding all artifices of calculation, this must be capable
of being proved by virtue of an identity of the form
\[
L=\Sigma m^2+\Sigma m_1^2L_1+\Sigma m_2^2L_2+\ldots+\Sigma m_i^2L_i.
\]}
\endgroup{}.

\medskip
\noindent Art. 3.\quad It is obvious that, in applying the theorem contained
in Arts.~1 and 2, it is indifferent whether we look to the signs of the
successive determinants
\[
a;\quad
\left|\begin{matrix}a,&b\\b,&c\end{matrix}\right|;\quad \&c.,
\]
or to those of
\[
\alpha;\quad
\left|\begin{matrix}\alpha,&\beta\\\beta,&\gamma\end{matrix}\right|;
\quad \&c.;
\]
or, more generally, to those of
\[
a+\alpha\theta;\quad
\left|\begin{matrix}
a+\alpha\theta,&b+\beta\theta\\
b+\beta\theta,&c+\gamma\theta
\end{matrix}\right|;\quad \&c.,
\]
$\theta$ being any arbitrary but real quantity. Conversely we obtain the
remarkable theorem, that \emph{when any homogeneous quadratic function, whose
 coefficients are linear functions of $\theta$,}
\NFolio{S}{636}\emph{is linearly converted by real substitutions into a sum of positive and
negative squares, the greatest difference for any value of $\theta$ between
the number of positive and the number of negative squares has for its limit
the number of real roots of $\theta$ in the Discriminant (otherwise called
the Determinant) of the given function.} The theorem actually demonstrated
above teaches only this much, namely that the maximum difference in number
between the two species of squares (which depends only on the value given to
$\theta$) cannot exceed the number of real roots in the discriminant; it
admits, however, of an easy proof that this maximum difference is equal to
the number of real roots, so that the one number is, in the strict sense of
the word, an \emph{exact} limit to the other.

\medskip
\noindent Art. 4.\quad I was led to the theorem, as given in Art.~1, by having
to consider the following curious and important question.

\begingroup\itshape
``Given $i$ linear functions of $x$, say $X_1,X_2\ldots X_i$, to find the
$i-1$ positive quantities, say $\mu_1,\mu_2\ldots\mu_{i-1}$, which shall give
the least value to the greatest root, or the greatest value to the least root,
of the equation
\[
(X_1^2-\mu_1^2)\!
\left\{X_2^2-\left(\mu_2+\frac{1}{\mu_1}\right)^2\right\}\!
\left\{X_3^2-\left(\mu_3+\frac{1}{\mu_2}\right)^2\right\}\!\ldots
\left\{X_i^2-\left(\frac{1}{\mu_{i-1}}\right)^2\right\}=0.''
\]
\endgroup

The theorem in Art.~1 enables me easily to demonstrate, that if we take
$X'_1,X'_2,X'_3\ldots X'_i$ identical with
\[
\sqrt{1}\mathbin{\cdot}X_1,\quad
\sqrt{1}\mathbin{\cdot}X_2\ldots
\sqrt{1}\mathbin{\cdot}X_i,
\]
the sign of the square root being selected in each case so that the
coefficients of $x$ in $X'_1,X'_2\ldots X'_i$ shall have all the same sign,
then the least value of the greatest root, and the greatest value of the least
root, of the given equation will be respectively the greatest and least
finite roots of the equation
\[
X'_1-\cfrac{1}{X'_2-\cfrac{1}{X'_3\cdots\cfrac{1}{X'_i}}}\Sic{227}=0
\mbox{\footnotemark};
\]
\begingroup \footnotetext{The finite roots of this are the same as those of
\[
X'_i-\cfrac{1}{X'_{i-1}-\cfrac{1}{X'_{i-2}-\cdots\cfrac{1}{X'_1}}}=0.
\]}
\endgroup
the two systems of values of $\mu_1,\mu_2\ldots\mu_{i-1}$ required being the
two systems of values of
\[
X'_1,\quad
X'_2-\frac{1}{X'_1},\quad
X'_3-\cfrac{1}{X'_2-\cfrac{1}{X'_1}}\ldots
X'_{i-1}-\cfrac{1}{X'_{i-2}-\cfrac{1}{X'_{i-3}\cdots\cfrac{1}{X'_1}}},
\]
corresponding respectively to these two values of $x$.

And it is by means of this solution that the statement of the rule for
finding the superior and inferior limits to the real roots of an algebraical
equation made in the last August Number of the \emph{Magazine}, is capable of
being converted into the statement contained in the third observation on the
same rule in the present Number.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{66}{1853}{On the Explicit Values of Sturm’s Quotients}
\PaperTitle{\NFolio{S}{637}On the Explicit Values of Sturm's Quotients}\SourceLine{Philosophical Magazine, VI. (1853), pp.~293--296}

\textsc{By} Sturm's quotients is of course meant to be understood the quotients
which result from applying the process for the discovery of the greatest
common measure between $fx$ (an algebraical function of the $n$th degree in
$x$, and whose first coefficient is unity) and $f'x$ its first derivative, as
in Sturm's theorem; or which is the same thing in effect, supposing
$\dfrac{f'x}{fx}$ to be represented by
\[
 \cfrac{1}{Q_1-\cfrac{1}{Q_2-\cfrac{1}{Q_3-\ddots\cfrac{1}{Q_n}}}},
\]
(where $Q_1,Q_2\ldots Q_n$ are all linear functions of $x$), the quotients in
question are $Q_1,Q_2\ldots Q_n$. Before proceeding to discuss these
quotients, it will be well to state the form under which the other quantities
which appear in the course of the application of the Sturmian process admit
of being represented. First, then, it will be remembered that the residues
with the signs changed are all of the form
\[
 R_i=M_i\sum\{\zeta(h_1,h_2\ldots h_i)(x-h_{i+1})(x-h_{i+2})
       \ldots(x-h_n)\},
\]
where $\zeta(h_1,h_2\ldots h_i)$ indicates the squared differences between
every two of the quantities $h_1,h_2\ldots h_i$, and $h_1,h_2\ldots h_n$ are
supposed to be the $n$ roots of $fx$; and where, using $\zeta_i$ to denote
$\sum\zeta(h_1,h_2\ldots h_i)$, with the convention that $\zeta_0=1$,
$\zeta_1=n$, and understanding by $(i)$, $\frac12\{1+(-)^i\}$,
\[
 M_i=\frac{\zeta_{i-2}^{2}\zeta_{i-4}^{2}\ldots
              \zeta_{(i)+1}^{2}}
             {\zeta_{i-1}^{2}\zeta_{i-3}^{2}\ldots
              \zeta_{(i)}^{2}}.
\]

Here it will be observed that the only quantities appearing are the factors
and the differences of the roots of $fx$; and since these latter are the same
as the differences between the corresponding factors, for
\[
 (x-h)-(x-h')=h'-h,
\]
\NFolio{S}{638}the entire quantity which expresses any residue $R_i$ may be considered as
a function \emph{of the factors of $fx$ exclusively}.

Again, if we solve the syzygetic equation
\[
 N_i fx+D_i f'x=R_i,
\]
I have published many years ago in this \emph{Magazine} the value of $D_i$,
and subsequently in a paper read before the Royal Society on the 16th of June
last the value of $N_i$, both which values are also functions
of the factors of $fx$ exclusively. $\dfrac{N_i}{D_i}$, it is easily seen,
represents the successive convergents to the continued fraction by which
$\dfrac{f'x}{fx}$ is supposed to be expressed, and $R_i$ (to a constant factor
\emph{pr\`es}) is the denominator of the reverse convergents of the same
continued fraction. To the completion of this part of the theory it evidently
therefore becomes necessary to express the quotients $Q_1,Q_2,Q_3\ldots
Q_{n-1},Q_n$ (of which the first $(n-1)$ are those which appear in Sturm's
process, and the last is simply the penultimate Sturmian residue divided by
the ultimate residue) under a similar form, that is as functions exclusively
of the factors of $fx$, or, which comes to the same thing, of the factors and
the differences of the roots. Guided by an instinctive sense of the beautiful
and fitting, in a happy moment I have succeeded in grasping this much wished
for representation, with which I propose now and for ever to take my farewell
of this long and deeply excogitated theorem.

If we write
\[
 R_{i-1}=M_{i-1}\{A_{i-1}x^{n-i+1}-B_{i-1}x^{n-i}+\&c.\},
\]
 and
\[
 R_i=M_i\{A_ix^{n-i}-B_ix^{n-i-1}+\&c.\},
\]
we have
\[
 \begin{aligned}
 A_{i-1}&=\sum\zeta(h_1,h_2\ldots h_{i-1}),&
 B_{i-1}&=\sum(h_i+h_{i+1}+\ldots+h_n)\zeta(h_1,h_2\ldots h_{i-1}),\\
 A_i&=\sum\zeta(h_1,h_2\ldots h_i),&
 B_i&=\sum(h_{i+1}+h_{i+2}+\ldots+h_n)\zeta(h_1,h_2\ldots h_i),
 \end{aligned}
\]
and the $i$th quotient is evidently
\[
 \frac{M_{i-1}}{M_i}\,
 \frac{A_{i-1}A_ix+(A_{i-1}B_i-A_iB_{i-1})}{A_i^2};
\]
and this is the quantity (unpromising enough in aspect) to be transformed in
the manner prescribed.

$M_{i-1}$, $M_i$, and $A_i$ are already given under that form, and I find
that, putting
\[
 T_i=A_{i-1}A_ix+(A_{i-1}B_i-A_iB_{i-1}),
\]
$T_i$ may be represented by the double sum
\[
 \sum\!\left\{
  \left[\sum\!\left\{\zeta(h_{\theta_1},h_{\theta_2}\ldots
  h_{\theta_{i-1}})(h_1-h_{\theta_1})(h_1-h_{\theta_2})\ldots
  (h_1-h_{\theta_{i-1}})\right\}\right]^2(x-h_1)\right\}.
\]

\NFolio{S}{639}This of course implies the truth of the identity
\[
 \sum\!\left\{
  \sum\zeta(h_{\theta_1},h_{\theta_2}\ldots
  h_{\theta_{i-1}})(h_1-h_{\theta_1})(h_1-h_{\theta_2})\ldots
  (h_1-h_{\theta_{i-1}})\right\}^2
   =A_{i-1}A_i=\zeta_{i-1}\zeta_i,
\]
in itself a truly remarkable equation, which it will be seen is of
$2(i-1)^2$ dimensions in respect of the roots\begingroup \footnote{Thus if $n=4$ and $i=2$
\[
 \zeta_{i-1}=4,\qquad \zeta_2=\sum(h_1-h_2)^2,
\]
and we have
\[
\begin{aligned}
4\{&(h_1-h_2)^2+(h_1-h_3)^2+(h_1-h_4)^2+(h_2-h_3)^2
 +(h_2-h_4)^2+(h_3-h_4)^2\}\\
={}&(3h_1-h_2-h_3-h_4)^2+(3h_2-h_1-h_3-h_4)^2\\
 &+(3h_3-h_1-h_2-h_4)^2+(3h_4-h_1-h_2-h_3)^2,
\end{aligned}
\]
and so in general $\zeta_{i-1}\zeta_i$, which is the product of two sums of
variable numbers of squares, is expressible rationally as the sum of a
constant number $(n)$ of squares for all values of $i$.}\endgroup{}.

When $i=1$,
\[
 T_1=\sum(x-h_1);
\]
and when $i=2$,
\[
 T_2=\sum\{[\sum(h_1-h_\theta)]^2(x-h_1)\},
\]
that is
\[
 =\sum\{[(n-1)h_1-(h_2+h_3+\ldots+h_n)]^2(x-h_1)\}.
\]
When $i=n$, $T_n$ becomes
\[
 \sum\{\zeta(h_1,h_2\ldots h_n)\times\zeta(h_2,h_3\ldots h_n)(x-h_1)\}
 =\zeta_n+\sum\{\zeta(h_2,h_3\ldots h_n)(x-h_1)\}\Sic{228},
\]
as it evidently ought to do. Substituting for\Sic{229} $T_{i-1}$, $T_i$ and $A_i$,
their values, we have as the complete general expression of the $i$th
Sturmian quotient the following expression, in which, agreeable to a notation
which I have previously used and explained,
\[
 \left[\begin{array}{c}
 h_1\\[-2pt] h_{\theta_1},h_{\theta_2}\ldots h_{\theta_{i-1}}
 \end{array}\right]
 \quad\hbox{means}\quad
 (h_1-h_{\theta_1})(h_1-h_{\theta_2})\ldots(h_1-h_{\theta_{i-1}}),
\]
namely
\[
\begin{aligned}
Q_i={}&
 \frac{\zeta_{i-1}^{2}\zeta_{i-3}^{4}\zeta_{i-5}^{4}\ldots
       \zeta_{(i)}^{4}{}^{\dagger}}
      {\zeta_i^{2}\zeta_{i-2}^{4}\zeta_{i-4}^{4}\ldots
       \zeta_{(i)+1}^{4}}\\[-2pt]
&\times\sum\!\left(
 \left\{\sum\!\left(\zeta(h_{\theta_1},h_{\theta_2}\ldots
 h_{\theta_{i-1}})
 \left[\begin{array}{c}h_1\\[-2pt]
 h_{\theta_1},h_{\theta_2}\ldots h_{\theta_{i-1}}
 \end{array}\right]\right)\right\}^{\!2}(x-h_1)\right).
\end{aligned}
\]
\begingroup \footnotetext{$(i)$ denotes $\frac12\{(-1)^i+1\}$.}\endgroup

It ought not to be passed over in silence, that if we write
\[
 \cfrac{1}{Q_1-\cfrac{1}{Q_2-\cfrac{1}{Q_3-\ddots\cfrac{1}{Q_i}}}}
  =\frac{N_i(x)}{D_i(x)};
\]
and if we suppose $N_i(x)$ and $D_i(x)$ to be expressed integrally, and to
be algebraically prime to one another, then
\[
 D_{i-1}(x)=\sum\!\left\{\zeta(h_{\theta_1},h_{\theta_2}\ldots
 h_{\theta_{i-1}})
 \left[\begin{array}{c}x\\[-2pt]
 h_{\theta_1},h_{\theta_2}\ldots h_{\theta_{i-1}}
 \end{array}\right]\right\}.
\]

\NFolio{S}{640}Hence $Q_i$ is contained as a factor in
\[
 (D_{i-1}h_1)^2(x-h_1)+(D_{i-1}h_2)^2(x-h_2)\ldots
 +(D_{i-1}h_n)^2(x-h_n).
\]

It may be observed also, that for all values of $i$ between 1 and $n$
inclusively,
\[
 D_ih_1+D_ih_2+D_ih_3+\ldots+D_ih_n=0,
\]
and also that the determinant
\[
\begin{vmatrix}
1&1&1&\cdots&1\\
(D_1h_1)^2&(D_1h_2)^2&(D_1h_3)^2&\cdots&(D_1h_n)^2\\
(D_2h_1)^2&(D_2h_2)^2&(D_2h_3)^2&\cdots&(D_2h_n)^2\\
\cdots&\cdots&\cdots&\cdots&\cdots\\
\cdots&\cdots&\cdots&\cdots&\cdots\\
(D_{n-1}h_1)^2&(D_{n-1}h_2)^2&(D_{n-1}h_3)^2&\cdots&(D_{n-1}h_n)^2
\end{vmatrix}
\]
is always zero. To complete the theory, I subjoin the
value of $N_i$, the simplified numerator of the $i$th convergent to
$\dfrac{f'x}{fx}$, expressed as an improper continued fraction.

Let the sum of the products of $x-h$, $x-k\ldots x-l$ combined $i$ and $i$
together be denoted by $S_i(h,k\ldots l)$, and the sum of the $i$th powers of
the same by $\sigma_i(h,k\ldots l)$, then $N_i$ is equal to
\[
\begin{aligned}
\sum\zeta(h_{\theta_1},h_{\theta_2}\ldots h_{\theta_i})\times
\{&\sigma_{i-1}(h_{\theta_1},h_{\theta_2}\ldots h_{\theta_i})
-\sigma_{i-2}(h_{\theta_1},h_{\theta_2}\ldots h_{\theta_i})
 S_1(h_{\theta_{i+1}}\ldots h_{\theta_n})\\
&+\sigma_{i-3}(h_{\theta_1},h_{\theta_2}\ldots h_{\theta_i})
 S_2(h_{\theta_{i+1}}\ldots h_{\theta_n})\mp\&c.\\
&\ldots\pm(i+1)S_{i-1}(h_{\theta_{i+1}}\ldots h_{\theta_n})\}.
\end{aligned}
\]
The anomaly of the last term being of the form $(1+\sigma_0)S_{i-1}$ (for of
course $\sigma_0=i$), instead of being $\sigma_0S_{i-1}$, is not a little
remarkable.

Of the four sets of Sturmian quantities, namely the residues, the quotients,
and the denominators and numerators of the convergents to $\dfrac{f'x}{fx}$,
it will have been seen that the first and third are expressible in terms of
the roots and factors by single summations of equal simplicity, the second
and fourth by double summations, whereof that which corresponds to the
numerators is much the more complicated of the two.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{67}{1853}{On a Fundamental Rule in the Algorithm of Continued Fractions}
\PaperTitle{\NFolio{S}{641}On a Fundamental Rule in the Algorithm of Continued Fractions}\SourceLine{Philosophical Magazine, VI. (1853), pp.~297--299}

\textsc{Let}
\[
 \cfrac{1}{a_1+\cfrac{1}{a_2+\cfrac{1}{a_3+\&c.}}}
\]
be any continued fraction, and let the successive convergents
\[
 \frac1{a_1},\quad \cfrac{1}{a_1+\cfrac1{a_2}},\quad\&c.
\]
be called $\dfrac{N_1}{D_1}$, $\dfrac{N_2}{D_2}$, \&c., and let $D_i$ be
denoted by $(a_1,a_2\ldots a_i)$\begingroup \footnote{It is essential to notice that
$(a_1,a_2\ldots a_i)=(a_i,a_{i-1}\ldots a_1)$.}\endgroup{}, then the following
identity obtains which I regard as the fundamental theorem in the theory of
continued fractions, but which I have never seen stated in any work where
this subject is treated.

\emph{Theorem.}
\[
\begin{aligned}
&(a_1\ldots a_m)\times(a_{m+1}\ldots a_{m+n})
 +(a_1\ldots a_{m-1})\times(a_{m+2}\ldots a_{m+n})\\
&\hspace{8em}=(a_1\ldots a_m,a_{m+1}\ldots a_{m+n}).
\end{aligned}
\]

\emph{Corollary 1.}
\[
 (a_1,a_2\ldots a_m)\times(a_2,a_3\ldots a_{m+1})
 -(a_2,a_3\ldots a_m)\times(a_1,a_2\ldots a_{m+1})=(-)^m1.
\]

This is the well-known theorem
\[
 D_iN_{i+1}-D_{i+1}N_i=\pm1,
\]
which, however, is only a case of a much more general theorem easily deduced
from the fundamental theorem given above. In fact, we may derive immediately
from the latter, the equation
\[
\begin{aligned}
&(a_1,a_2\ldots a_m)\times(a_2,a_3\ldots a_{m+i})
 -(a_2,a_3\ldots a_m)\times(a_1,a_2\ldots a_{m+i})\\
&\hspace{8em}=(-)^m(a_{m+i},a_{m+i-1}\ldots\hbox{ to }i-1\hbox{ terms}).
\end{aligned}
\]

\NFolio{S}{642}Hence
\[
\begin{aligned}
D_{m-1}N_m-D_mN_{m-1}&=(-)^m1,\\
D_{m-2}N_m-D_mN_{m-2}&=(-)^ma_m,\\
D_{m-3}N_m-D_mN_{m-3}&=(-)^m(a_ma_{m-1}+1),\\
D_{m-4}N_m-D_mN_{m-4}&=(-)^m(a_ma_{m-1}a_{m-2}+a_m+a_{m-2}),\\
\&c.\hspace{8em}&\&c.
\end{aligned}
\]

\emph{Corollary 2.}
\[
\begin{aligned}
&(a_1\ldots a_\rho,a_{\rho+1}\ldots a_{\rho+f})
 (a_1\ldots a_\rho,a_{\rho+1}\ldots a_{\rho+k})\\
&\quad-(a_1\ldots a_\rho,a_{\rho+1}\ldots a_{\rho+g})
 (a_1\ldots a_\rho,a_{\rho+1}\ldots a_{\rho+h})\\
&=(-)^\rho\{(a_{\rho+1}\ldots a_{\rho+f})(a_{\rho+1}\ldots a_{\rho+k})
 -(a_{\rho+1}\ldots a_{\rho+g})(a_{\rho+1}\ldots a_{\rho+h})\}.
\end{aligned}
\]

\emph{Sub-corollary.} If all the several quantities $a_1,a_2,a_3\ldots$ are
equal to one another, the quantity $D_fD_k-D_gD_h$ is \emph{constant} in
magnitude, but alternating in sign, so long as the differences of the indices
$f,g,h,k$ are constant; and as an easy deduction from this sub-corollary, if
\[
 T_{n+1}=aT_n-bT_{n-1}
\]
be the characteristic equation of a recurrent series, and if $f+k=g+h$,
\[
 \frac{T_fT_k-T_gT_h}{b^{\frac{g+h}{2}}}
\]
will be constant; and as a particular case of this deduction from the
sub-corollary to the second corollary of the fundamental theorem, we have
\[
 \frac{T_n^2-T_{n-1}T_{n+1}}{b^n}=\hbox{a constant},
\]
that is
\[
 \frac{T_{n+1}^2-aT_nT_{n+1}+bT_n^2}{b^n}=\hbox{a constant},
\]
which is Euler's theorem. See Terquem's \emph{Nouvelles Annales}, Vol.~\textsc{x}.
p.~357, and November 1852.

I was led up to a knowledge of the fundamental theorem (be it new or old) by
some recent researches connected with my new Rule of Limits, considered with
reference to the conditions which must be satisfied when one of the limits
found by the rule comes into actual \emph{contact} with a root; a contact
which I can demonstrate is \emph{always} possible, as well for the superior
as for the inferior limits, and with so much the fewer equations (as
distinguished from inequations) of condition between the coefficients of the
assumed auxiliary function which the application of the rule of limits
requires, as there are fewer pairs of imaginary roots in the function whose
roots are to be limited.

\NFolio{S}{643}I may add that the fundamental theorem is an immediate result of the
representation of the terms of the convergents to a continued fraction under
the form of determinants. Thus, for example, the determinant
\[

\]
is obviously decomposable into
\[
%
\]
that is
\[
\begin{aligned}
(abcdef)&=(abc)(def)+(ab)(ef)\\
        &=(ab)(cdef)+a(def)\\
        &=a(bcdef)+(cdef).
\end{aligned}
\]

Thus the whole of the properties of continued fractions are deduced without
algebraical calculation from a theorem which itself springs immediately by
inspection from the well-known simple rule for the decomposition of
determinants.

If instead of a simple set a triple set of quantities be taken, as
\[
\left\{\begin{array}{c}
l_1,\quad l_2\ldots l_{i-1}\\
m_1,\quad m_2\ldots m_i\\
n_1,\quad n_2\ldots n_{i-1}
\end{array}\right\},
\]
\NFolio{S}{644}which, when $i=1$, $i=2$, $i=3$, $i=4$, \&c. is to be interpreted to mean
\[
\begin{gathered}
m_1;\qquad
%
,
\end{gathered}
\]
\&c. respectively, the value of the determinant represented by any such set
being called $T_i$, we have in general
\[
 T_i=m_iT_{i-1}+l_in_iT_{i-2}\Sic{230},
\]
which, when $m_i$ and $l_in_i$ are constant, becomes the characteristic
equation to an ordinary recurring series. The theorem corresponding to the
fundamental theorem for such triple sets will be
\[
\begin{aligned}
&\left\{\begin{array}{c}
l_1,l_2\ldots l_{i+i'}\\
m_1,m_2\ldots m_{i+i'+1}\\
n_1,n_2\ldots n_{i+i'}
\end{array}\right\}\\
&=\left\{\begin{array}{c}
l_1,l_2\ldots l_{i-1}\\
m_1,m_2\ldots m_i\\
n_1,n_2\ldots n_{i-1}
\end{array}\right\}
\times
\left\{\begin{array}{c}
l_{i+1},l_{i+2}\ldots l_{i+i'}\\
m_{i+1},m_{i+2}\ldots m_{i+i'+1}\\
n_{i+1},n_{i+2}\ldots n_{i+i'}
\end{array}\right\}\\
&\quad+l_in_i
\left\{\begin{array}{c}
l_1,l_2\ldots l_{i-2}\\
m_1,m_2\ldots m_{i-1}\\
n_1,n_2\ldots n_{i-2}
\end{array}\right\}
\times
\left\{\begin{array}{c}
l_{i+2}\ldots l_{i+i'}\\
m_{i+2}\ldots m_{i+i'+1}\\
n_{i+2}\ldots n_{i+i'}
\end{array}\right\}.
\end{aligned}
\]

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{68}{1853}{On a Generalization of the Lagrangian Theorem of Interpolation}
\PaperTitle{\NFolio{S}{645}On a Generalization of the Lagrangian Theorem of Interpolation}\SourceLine{Philosophical Magazine, VI. (1853), pp.~374--376}

\textsc{There} is a well-known theorem of Lagrange for determining the form
of a rational integral function of one variable of the degree $m$, when its
values corresponding to $m+1$ values of the variable are assigned. M. Cauchy,
in his \emph{Cours d'Analyse de l'\'Ecole Polytechnique}, has extended this
theorem to the case of a rational fraction, of which values corresponding to
a sufficient number of values of the variable are given; but the solution of
the question there given, although of course correct, is unsatisfactory, as
it presents the numerator and denominator under forms not strictly
analogous.

The theorem of Lagrange, in respect of its subject matter, may be best
generalized as follows.

Suppose any number of rational integral functions of $x$ of the several
degrees $m_1-1,m_2-1\ldots m_i-1$, say $U_1,U_2\ldots U_i$, and that the
equation
\[
 l_1U_1+l_2U_2+\ldots+l_iU_i=0
\]
is known to be satisfied for $m_1+m_2+\ldots+m_i-1$ (say) $\mu-1$ assigned
values of the system of quantities $l_1,l_2\ldots l_i,x$; there will then be
$\mu-1$ linear equations connecting the $\mu$ coefficients comprised in
$U_1,U_2\ldots U_i$, and therefore the ratios of these coefficients, and
consequently of the functions to one another, may be determined. There is no
difficulty in representing, by aid of the method of determinants, the result
of solving these equations whatever be the number of functions; but for the
sake of greater simplicity, I shall suppose three only of the several
degrees, $e-1,i-1,\omega-1$ in $x$, which I shall call $U,V,W$. Now suppose
that $lU+mV+nW=0$ is known to be satisfied for $l=l_t$, $m=m_t$, $n=n_t$,
$x=x_t$, $t$ taking all possible values from 1 to $e+i+\omega-1$, say
$\tau-1$; let the indices $1,2,3\ldots\tau-1$ be partitioned in every possible
way into three groups, containing [when it is the function $U$ which is to be
determined] respectively $e-1$, $i$ and $\omega$ indices, as
\[
 \theta_1,\theta_2\ldots\theta_{e-1};\qquad
 \theta_e,\theta_{e+1}\ldots\theta_{e+i-1};\qquad
 \theta_{e+i}\ldots\theta_{\tau-1}
\]
\NFolio{S}{646}(the terms in any group may be arranged indifferently in any order, but are
not to be permuted). Let $\zeta^{\frac12}(p,q,r\ldots s)$ denote in general
\[
\begin{aligned}
&(p-q)\times(p-r)\ldots\times(p-s)\\
&\qquad\times(q-r)\ldots\times(q-s)\\
&\hspace{8em}\cdots\cdots\cdots\cdots\\[-4pt]
&\hspace{12em}\times(r-s),
\end{aligned}
\]
and write
\[
K_1=\sum(?)\Sic{231}\left\{
\begin{array}{l}l_{\theta_1}\ldots l_{\theta_{e-1}};\;
      m_{\theta_e}\ldots m_{\theta_{e+i-1}};\;
      n_{\theta_{e+i}}\ldots n_{\theta_{\tau-1}}\\[4pt]
\zeta^{\frac12}(x,x_{\theta_1}\ldots x_{\theta_{e-1}})
 \zeta^{\frac12}(x_{\theta_e},x_{\theta_{e+1}}\ldots x_{\theta_{e+i-1}})
 \zeta^{\frac12}(x_{\theta_{e+i}}\ldots x_{\theta_{\tau-1}})\end{array}\right\}.
\]
The mark $(?)$ is used to denote $(-)$ raised to a power whose index is the
number of exchanges of place whereby the arrangement $1,2\ldots(\tau-1)$ can
be shifted into the arrangement $\theta_1,\theta_2\ldots\theta_{\tau-1}$.

In like manner, let
\[
K_2=\sum(?)\left\{
\begin{array}{l}l_{\theta_1}\ldots l_{\theta_e};\;
      m_{\theta_{e+1}}\ldots m_{\theta_{e+i-1}};\;
      n_{\theta_{e+i}}\ldots n_{\theta_{\tau-1}}\\[4pt]
\zeta^{\frac12}(x_{\theta_1},x_{\theta_2}\ldots x_{\theta_e})
 \zeta^{\frac12}(x,x_{\theta_{e+1}}\ldots x_{\theta_{e+i-1}})
 \zeta^{\frac12}(x_{\theta_{e+i}}\ldots x_{\theta_{\tau-1}})\end{array}\right\},
\]
and
\[
K_3=\sum(?)\left\{
\begin{array}{l}l_{\theta_1}\ldots l_{\theta_e};\;
      m_{\theta_{e+1}}\ldots m_{\theta_{e+i}};\;
      n_{\theta_{e+i+1}}\ldots n_{\theta_{\tau-1}}\\[4pt]
\zeta^{\frac12}(x_{\theta_1},x_{\theta_2}\ldots x_{\theta_e})
 \zeta^{\frac12}(x_{\theta_{e+1}},x_{\theta_{e+2}}\ldots x_{\theta_{e+i}})
 \zeta^{\frac12}(x,x_{\theta_{e+i+1}}\ldots x_{\theta_{\tau-1}})\end{array}\right\}.
\]
Then, using $c$ to denote any arbitrary constant, we shall have
\[
 U=cK_1,\qquad V=(-)^ecK_2,\qquad W=(-)^{e+i}cK_3;
\]
and so, in general, the ratios to one another of any number of functions of
one variable, of which the linear conjunctives for a sufficient number of
given values of the variable and of the coefficients of conjunction are
known to vanish, may be expressed in terms of those values.

\clearpage\endgroup
\begingroup\renewcommand{\Here}{fr}\renewcommand{\Other}{en}\renewcommand{\HereName}{French original}\renewcommand{\OtherName}{English}
\BookmarkAt{fr-44}{0}{The three French papers in the original}
\begin{hyphenrules}{french}\frenchspacing
\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{44}{1852}{Sur une propriété nouvelle de l’équation qui sert à déterminer les inégalités séculaires des planètes}
\PaperTitle{Sur une propriété nouvelle de l'équation qui sert à déterminer les inégalités séculaires des planètes}\SourceLine{Nouvelles Annales de Mathématiques, XI. (1852), pp.~438--440}

\Cen{[Extract.]}

\NFolio{S}{364}6. \emph{Soit le déterminant carré symétrique}
\[
\left|\begin{array}{cccc}
a_{1,1}&a_{1,2}&\cdots&a_{1,n}\\
a_{2,1}&a_{2,2}&\cdots&a_{2,n}\\
\cdots&\cdots&&\cdots\\
a_{n,1}&a_{n,2}&\cdots&a_{n,n}
\end{array}\right|,
\tag{M}
\]
\emph{dans lequel on a, d'après la définition,}
\[
a_{l,c}=a_{c,l}.
\]

\emph{Élevant le déterminant à la puissance $p$, on obtient le déterminant}
\[
\left|\begin{array}{cccc}
A_{1,1}&A_{1,2}&\cdots&A_{1,n}\\
A_{2,1}&A_{2,2}&\cdots&A_{2,n}\\
\cdots&\cdots&&\cdots\\
A_{n,1}&A_{n,2}&\cdots&A_{n,n}
\end{array}\right|;
\tag{N}
\]
\emph{et ce déterminant est symétrique aussi par rapport à la diagonale} $A_{1,1},A_{2,2}\ldots A_{n,n}$.

\emph{Retranchant de chaque terme de la diagonale symétrique de} (M) \emph{la même quantité $\lambda$, on obtient le déterminant}
\[
\left|\begin{array}{cccc}
a_{1,1}-\lambda&a_{1,2}&\cdots&a_{1,n}\\
a_{2,1}&a_{2,2}-\lambda&\cdots&a_{2,n}\\
\cdots&\cdots&&\cdots\\
a_{n,1}&a_{n,2}&\cdots&a_{n,n}-\lambda
\end{array}\right|.
\tag{P}
\]

\NFolio{S}{365}\emph{Développant ce déterminant et ordonnant par rapport à $\lambda$, on obtient une expression qui, étant égalée à zéro, donne l'équation}
\[
\lambda^n-f\lambda^{n-1}+g\lambda^{n-2}+\cdots(-1)^nt=0,
\tag{1}
\]
\emph{équation qui a $n$ racines réelles} (\emph{voir} t.~\textsc{x}. p.~259).

\emph{Retranchant de chaque terme de la diagonale symétrique du déterminant} (N) \emph{la quantité $\mu$, et opérant comme ci-dessus, on parvient à l'équation}
\[
\mu^n-F\mu^{n-1}+G\mu^{n-2}+\cdots(-1)^nT=0,
\tag{2}
\]
\emph{équation qui a aussi $n$ racines réelles. Les racines de cette équation sont les racines de l'équation} (1), \emph{élevées chacune à la puissance $p$}.

\emph{Démonstration.} Représentons par
\[
\rho_1,
\quad \rho_2,
\quad \rho_3\ldots\rho_p,
\]
les $p$ racines de l'équation $\rho^p-1=0$. Écrivons le déterminant
\[
\left|\begin{array}{cccc}
a_{1,1}-\rho_q\lambda&a_{1,2}&\cdots&a_{1,n}\\
a_{2,1}&a_{2,2}-\rho_q\lambda&\cdots&a_{2,n}\\
\cdots&\cdots&&\cdots\\
a_{n,1}&\cdots&a_{n,n}-\rho_q\lambda
\end{array}\right|,
\]
et faisons $q$ égal successivement à tous les nombres de la suite $1,2,3\cdots p$, on aura $p$ déterminants; le produit de tous ces déterminants reste évidemment le même dans quelque ordre qu'on prenne ces déterminants, et, d'après les propriétés connues des racines de l'unité, tous les termes en $\rho$ qui ne seront pas élevés à une puissance $p$ disparaîtront, et $\lambda$ accompagnant toujours $\rho$, il ne reste donc que des $\lambda^p$, et le déterminant-produit sera
\[
\left|\begin{array}{cccc}
A_{1,1}-\lambda^p&A_{1,2}&A_{1,3}&\cdots A_{1,n}\\
A_{2,1}&\cdots&A_{2,2}-\lambda^p&\cdots A_{2,n}\\
\cdots&\cdots&&\cdots\\
A_{n,1}&A_{n,2}&\cdots&A_{n,n}-\lambda^p
\end{array}\right|;
\tag{Q}
\]
où, faisant abstraction de $\lambda$, on a le déterminant (N). Ainsi
\[
\mu=\lambda^p.
\]
\Signed{C. Q. F. D.}

7. \emph{Application.}
\[
n=2,
\quad\hbox{et}\quad p=2;
\]
déterminant
\[
\left|\begin{array}{cc}a&b\\ b&c\end{array}\right|,
\tag{M}
\]
élevant ce déterminant au carré, on a
\[
\left|\begin{array}{cc}
a^2+b^2&ab+bc\\
ab+bc&b^2+c^2
\end{array}\right|;
\tag{N}
\]
\NFolio{S}{366}déterminant
\[
\left|\begin{array}{cc}
a-\lambda&b\\ b&c-\lambda
\end{array}\right|,
\tag{P}
\]
\[
\lambda^2-(a+c)\lambda+ac-b^2=0;
\tag{1}
\]
déterminant
\[
\left|\begin{array}{cc}
a^2+b^2-\mu&ab+bc\\
ab+bc&b^2+c^2-\mu
\end{array}\right|,
\]
\[
\mu^2-(a^2+c^2+2b^2)\mu+(ac-b^2)^2=0,
\quad\hbox{où}\quad \mu=\lambda^2.
\tag{2}
\]
Faisons
\[
n=2,
\quad p=3,
\]
(M) ne change pas, et l'on a
\[
\left|\begin{array}{cc}
a^3+2ab^2+b^2c&a^2b+abc+b^3+bc^2\\
a^2b+abc+b^3+b^2c&ab^2+2b^2c+c^3
\end{array}\right|;
\tag{N}
\]
le déterminant (P) et l'équation (1) restent les mêmes; mais l'équation (2) devient
\[
\mu^2-(a^3+c^3+3ab^2+3cb^2)\mu+(ac-b^2)^3=0,
\]
où
\[
\mu=\lambda^3,
\]
car, $\lambda_1$ et $\lambda_2$ étant les deux racines de l'équation (1), on a
\[
\lambda_1^3+\lambda_2^3=a^3+c^3+3ab^2+3cb^2,
\qquad
\lambda_1^3\lambda_2^3=(ac-b^2)^3.
\]

8. M. Sylvester fait observer que son théorème est un cas particulier d'un théorème plus général, démontré par M. Borchardt, pour des déterminants quelconques, et qui devient le théorème démontré ci-dessus, lorsque le déterminant est symétrique (\emph{Journal de Mathématiques}, t.~\textsc{xii}. p.~63, 1847).

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{55}{1853}{Théorème sur les limites des racines reelles des équations algébriques}
\PaperTitle{\NFolio{S}{423}Théorème sur les limites des racines reelles\Sic{132} des équations algébriques}\SourceLine{Nouvelles Annales de Mathématiques, XII. (1853), pp.~286--287}

Soit
\[
f(x)=0
\]
une équation algébrique de degré $n$, et supposons qu'en opérant sur $f(x)$ et $f'(x)$ comme dans le théorème de M.~Sturm, on obtienne les $n$ quotients
\[
a_1x+b_1,\qquad a_2x+b_2,\qquad a_3x+b_3\ldots a_nx+b_n;
\]
il faut remarquer seulement qu'on obtient le $n^{\mathrm{i\grave eme}}$ quotient, $a_nx+b_n$, en divisant l'avant-dernier résidu par le dernier résidu.

Formons la série de $2n$ quantités
\[
\frac{\pm2-b_1}{a_1},\quad
\frac{\pm2-b_2}{a_2},\quad
\frac{\pm2-b_3}{a_3}\ldots
\frac{\pm2-b_n}{a_n};
\]
il n'y a aucune racine de l'équation
\[
f(x)=0
\]
entre la plus grande de ces quantités et $+\infty$, ni entre la plus petite de ces quantités et $-\infty$.\footnote{Prochainement, une démonstration de ce théorème \emph{généralisé}.}

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{56}{1853}{Nouvelle méthode pour trouver une limite supérieure et une limite inférieure des racines réelles d’une équation algébrique quelconque}
\PaperTitle{\NFolio{S}{424}Nouvelle méthode pour trouver une limite supérieure et une limite inférieure des racines réelles d'une équation algébrique quelconque}\SourceLine{Nouvelles Annales de Mathématiques, XII. (1853), pp.~329--336}

1.\quad \textsc{Lemme.} Soient
\[
C_1,\ C_2,\ C_3\ldots C_{r-1},\ C_r
\]
une suite de quantités positives, assujetties à cette loi
\[
C_1=\mu_1,\quad C_2=\mu_2+\frac1{\mu_1},\quad
C_3=\mu_3+\frac1{\mu_2}\ldots
C_i=\mu_i+\frac1{\mu_{i-1}}\ldots C_r=\mu_r,
\]
où les $\mu$ sont des quantités positives quelconques.

Si, dans la fraction continue
\[
\cfrac{1}{q_1+\cfrac{1}{q_2+\cfrac{1}{q_3+\cdots+\cfrac{1}{q_{r-1}+\cfrac{1}{q_r}}}}},
\]
(les quantités $q_1,q_2\ldots$ étant des quantités positives ou négatives), on a les inégalités
\[
[q_1]>C_1,\quad [q_2]>C_2,\quad [q_3]>C_3\ldots [q_{r-1}]>C_{r-1},\quad [q_r]>C_r
\]
(les crochets indiquent la racine carrée positive du carré de la quantité que ces crochets renferment), le dénominateur de la fraction continue aura même signe que le produit $q_1q_2q_3\ldots q_{r-1}q_r$.

\emph{Démonstration.} Posons
\[
q_1=m_1,\qquad q_2+\frac1{m_1}=m_2,\qquad
\cdots\cdots\qquad
q_i+\frac1{m_{i-1}}=m_i,\qquad
\cdots\cdots\qquad
q_r+\frac1{m_{r-1}}=m_r;
\]
\NFolio{S}{425}il est aisé de vérifier que les dénominateurs successifs de la fraction continue sont
\[
m_1,\quad m_1m_2,\quad m_1m_2m_3,\ldots,\quad m_1m_2m_3\ldots m_{r-1}m_r;
\]
$m_1$ a même signe que $q_1$:
\[
\frac1{q_1}=\frac1{m_1},\quad
\frac1{[q_1]}<\frac1{\mu_1},\quad
\frac1{m_1}<\frac1{\mu_1},\quad
[q_2]>\frac1{\mu_1},\quad [q_2]>\frac1{m_1},\quad\hbox{etc.};
\]
donc $q_2$ a même signe que $m_2$, et aussi $m_1m_2$ est de même signe que $q_1q_2$:
\[
m_2>\mu_2+\frac1{\mu_1},\quad m_2>\mu_2,\quad
\frac1{m_2}<\frac1{\mu_2},\quad [q_3]>\frac1{\mu_2};
\]
donc $q_3$ a même signe que $m_3$; ainsi $m_1m_2m_3$ est de même signe que $q_1q_2q_3$, et, en continuant, on parvient à démontrer que $m_1m_2m_3\ldots m_{r-1}m_r$, c'est-à-dire le dénominateur de la fraction continue, est de même signe que le produit $q_1q_2q_3\ldots q_{r-1}q_r$.

2.\quad \textsc{Théorème.} \emph{Si $f(x)$ est une fonction algébrique entière de degré $n$, et si l'on prend arbitrairement une autre $\phi(x)$ algébrique et entière, et d'un degré moindre que $n$, et qu'on développe la fraction $\frac{\phi(x)}{f(x)}$ en fraction continue}
\[
\frac{\phi(x)}{f(x)}
=\cfrac{1}{X_1+\cfrac{1}{X_2+\cdots+\cfrac{1}{X_{r-1}+\cfrac{1}{X_r}}}},
\]
\emph{où $X_1,X_2\ldots X_r$ sont des fonctions rationnelles de $x$, et si l'on forme l'équation}
\[
(\theta)\qquad
(X_1^2-C_1^2)(X_2^2-C_2^2)\cdots(X_{r-1}^2-C_{r-1}^2)(X_r^2-C_r^2)=0,
\]
\emph{la racine réelle supérieure de cette équation sera plus grande, et la racine réelle inférieure de cette équation sera moindre qu'aucune des racines réelles de l'équation}
\[
f(x)=0;
\]
\emph{et si toutes les racines de l'équation $(\theta)$ sont imaginaires, l'équation}
\[
f(x)=0,
\]
\emph{aura aussi toutes ses racines imaginaires.}

\emph{Démonstration.} Tous les quotients de la fraction continue qui suivent le premier quotient, savoir: $X_2,X_3\ldots X_r$, sont \emph{en général} des fonctions linéaires de $x$, et $X_1$ sera aussi linéaire, si $\phi(x)$ est de degré $n-1$; les cas particuliers ne changent pas la marche de la démonstration; mais il faut remarquer que lorsque $f(x)$ et $\phi(x)$ ont des racines communes, le dernier quotient aura la forme $\frac{[\chi]}{0}$, $[\chi]$ étant l'avant-dernier terme, et alors, dans l'équation $(\theta)$, au lieu de $X_r^2-C_r^2$, on écrit simplement $X_r^2$.

\NFolio{S}{426}Soient $L$ la plus grande racine et $\Lambda$ la plus petite racine de l'équation $(\theta)$; alors aucun facteur de $(\theta)$ ne peut devenir nul pour des valeurs de $x$ comprises entre $+\infty$ et $L$, et entre $\Lambda$ et $-\infty$; donc on aura toujours
\[
[X_1]>C_1,\qquad [X_2]>C_2,\qquad \cdots\cdots\qquad [X_{r-1}]>C_{r-1},\qquad [X_r]>C_r.
\]
Or $f(x)$ est évidemment égal au dénominateur de la fraction continue multiplié par un facteur constant. Donc, en vertu du lemme, le dénominateur de la fraction continue est de même signe que le produit $X_1X_2X_3\ldots X_{r-1}X_r$ pour les valeurs de $x$ comprises entre $+\infty$ et $L$, et entre $\Lambda$ et $-\infty$; mais dans ces intervalles la fonction générale $X_i$ n'étant pas comprise entre $+C_i$ et $-C_i$ ne peut devenir nulle, et, par conséquent, ne peut changer de signe; donc le dénominateur de la fraction continue conserve le même signe pour toute valeur de $x$ renfermée entre ces intervalles, et de même $f(x)$; $L$ est donc une limite supérieure et $\Lambda$ une limite inférieure des racines de l'équation
\[
f(x)=0.
\]

 Le nombre des racines réelles de l'équation $(\theta)$ est évidemment pair, zéro compris; dans ce dernier cas, c'est-à-dire $(\theta)$ n'ayant aucune racine réelle, $f(x)$ ne changera donc pas de signe pour des valeurs de $x$ comprises entre $+\infty$ et $-\infty$; autrement toutes les racines de $f(x)=0$ sont imaginaires. Le théorème est donc complétement démontré.

3.\quad Si $\phi(x)$ est de degré $n-1$, la fraction continue renferme \emph{en général} (sauf les cas où quelques-uns des coefficients deviennent nuls), comme il a été dit plus haut, $n$ quotients linéaires de la forme
\[
a_1x-b_1,\qquad a_2x-b_2\ldots a_{n-1}x-b_{n-1},\qquad a_nx-b_n;
\]
donc, d'après le théorème, la plus grande et la plus petite des $2n$ quantités
\[
\frac{b_1\pm C_1}{a_1},\quad
\frac{b_2\pm C_2}{a_2}\ldots
\frac{b_{n-1}\pm C_{n-1}}{a_{n-1}},\quad
\frac{b_n\pm C_n}{a_n},
\]
sont respectivement une limite supérieure et une limite inférieure des racines de l'équation
\[
f(x)=0.
\]

 Si l'on prend $(r=n)$
\[
\mu_1=\mu_2=\cdots=\mu_{n-1}=1,\qquad \mu_n=2,
\]
on vient au théorème énoncé.

\NFolio{S}{427}4.\quad Lors même que les quotients $X_1,X_2$, etc., ne sont pas linéaires, on n'aura pourtant jamais à résoudre que des équations du premier degré. En effet, soient les $2r$ équations de degré quelconque
\[
X_1-C_1=0,\quad X_2-C_2=0\ldots X_r-C_r=0,
\]
\[
X_1+C_1=0,\quad X_2+C_2=0\ldots X_r+C_r=0.
\]
Il suffit de trouver une quantité $l$ supérieure aux racines de ces équations, et une quantité $\lambda$ inférieure à ces mêmes racines, $l$ et $\lambda$ seront des limites pour l'équation
\[
f(x)=0.
\]
Si donc une de ces équations est de degré $p>1$, on applique à cette équation le procédé ci-dessus, en choisissant une fonction $\phi(x)$ de degré $p-1$, et, en agissant ainsi, on arrivera par une sorte de trituration à n'avoir à traiter que des équations du premier degré.

5.\quad On a
\[
C_i=\mu_i+\frac1{\mu_{i-1}};
\]
plus la valeur de $\mu_i$ est petite, et plus on aura de chances à resserrer les limites dans les deux fractions $\frac{b_i\pm C_i}{a_i}$; par contre, on aura un désavantage sous ce rapport dans les deux fractions suivantes $\frac{b_{i+1}\pm C_{i+1}}{a_{i+1}}$; car $C_{i+1}=\mu_{i+1}+\frac1{\mu_i}$; plus $\mu_i$ diminue, et plus $C_{i+1}$ augmente. Cet inconvénient n'a pas lieu pour la dernière fraction; on peut donc prendre $\mu_n=0$ et $C_n=\frac1{\mu_{n-1}}$.

6.\quad Il est à remarquer que tous les raisonnements précédents subsistent en renversant la suite des $\mu$ et l'écrivant ainsi:
\[
\frac1{\mu_{r-1}},\qquad \frac1{\mu_{r-2}}+\mu_{r-1},\quad \ldots\quad \frac1{\mu_2}+\mu_1.
\]

7.\quad Il y a lieu à des recherches intéressantes sur la forme à donner à $\phi(x)$, et sur les valeurs à donner aux quantités $\mu$ pour obtenir les limites les plus resserrées, et je crois être parvenu à démontrer que la forme la plus avantageuse est $f'(x)$, précisément la forme que M.~Sturm a adoptée.

8.\quad Dans la réduction en fraction continue de $\frac{\phi(x)}{f(x)}$, nous n'avons considéré que des quotients binômes; mais on peut pousser les divisions plus loin et obtenir des quantités de la forme
\[
ax+b+\frac{c}{x}+\frac{d}{x^2}+\cdots+\frac{l}{x^r};
\]
\NFolio{S}{428}le reste correspondant sera de la forme
\[
a'x^{r+1}+b'x^r+c'x^{r-1}+\cdots+\frac{l}{x^r}.
\]
En opérant ainsi, le nombre de termes dans chaque reste ira en diminuant, comme dans le procédé ordinaire, et le dernier reste sera de la forme $Cx^\mu$, $\mu$ étant un entier positif ou négatif, et le dernier quotient de la forme $Px^p+Qx^{p-1}$, $p$ étant un entier positif ou négatif; nommant les quotients ainsi obtenus $q_1,q_2\ldots q_r$, on voit aisément qu'on aura
\[
f(x)=Mx^{\pm i}D,
\]
où $M$ est une constante, $i$ un nombre entier positif ou négatif dont la valeur dépend de la manière dont on a opéré dans les divisions successives, et $D$ est le dénominateur de la fraction continue
\[
\cfrac{1}{q_1+\cfrac{1}{q_2+\cfrac{1}{q_3+\cdots+\cfrac{1}{q_{r-1}+\cfrac{1}{q_r}}}}}.
\]
Donc, si l'on écrit, comme ci-dessus,
\[
X=(q_1^2-C_1^2)(q_2^2-C_2^2)\cdots(q_r^2-C_r^2)=0,
\]
nommant $L$ et $\Lambda$ les racines extrêmes de cette équation, si zéro n'est pas compris entre $+\infty$ et $L$, ni entre $\Lambda$ et $-\infty$, la démonstration donnée ci-dessus subsiste encore pour le cas général. Et lors même que zéro est compris entre ces limites, $L$ et $\Lambda$ restent tout de même les limites pour les racines, abstraction faite de la racine zéro.

\end{hyphenrules}

\clearpage\endgroup
\pagestyle{guide}
\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{Notation}
\noindent Each paper keeps its own notation. The entries explain signs that Sylvester introduces or that are now written in another way. The page number on the right opens the place where the sign first appears. His own explanations of his terms are in the \Go{en-f-S-580}{glossary on pp.~580--586}.\par
\Subhead{Conventions of this edition}
\noindent Spelling, punctuation and notation are those of the print. A point between numbers or letters is a sign of multiplication, so that $1.2.3\ldots n$ is $n!$; $\&c.$ stands where one now writes dots. $fx$ and $\phi x$ are $f(x)$ and $\phi(x)$, and $(-)^\iota$ is $(-1)^\iota$. Derivatives are written with $d$, also where partial derivatives are meant.\par
\Subhead{Products of differences}
\KSym{41}{$\rowpair{h_1,h_2\ldots h_m}{-k_1,-k_2\ldots -k_n}$}{The product of all the sums of a quantity of the upper line and a quantity of the lower line, here $\prod(h_i-k_j)$. Round brackets have the same meaning in this paper.}
\KSym{45}{$\SPD(a,b,c)$, from \Go{en-f-S-53}{p.~53} on $\QDP(a,b,c)$}{The squared product of the differences, $(a-b)^2(a-c)^2(b-c)^2$.}
\KSym{47}{$\PD(a,b,c)$, $\PD(0,a,b,c)$}{The product of the differences, each quantity being subtracted from every one that follows: $(b-a)(c-a)(c-b)$ and $abc(b-a)(c-a)(c-b)$.}
\KSym{47}{$\zeta$ before a product}{The \emph{zeta-ic} product. The lower indices are treated as exponents while the factors are multiplied out, and are lowered again afterwards.}
\KSym{69}{$\pgram{a,b,c}$}{The parallelogram: the product of the squared differences of the letters in it, $(a-b)^2(a-c)^2(b-c)^2$. The print sets the letters in round brackets with a line above and a line below.}
\KSym{460}{$\sbrk{l,m,n\ldots p}{\lambda,\mu\ldots\nu}$}{The product of all the differences that arise when each quantity of the lower line is subtracted from each quantity of the upper line.}
\KSym{484}{$\zeta(h_1,h_2\ldots h_n)$, $\zeta^{\frac12}(h_1,h_2\ldots h_n)$}{In the papers of 1853: the product of the squares of the differences of the quantities named. With the exponent $\frac12$ it is the product of the differences themselves (\Go{en-f-S-578}{p.~578}).}
\Subhead{Determinants and forms}
\KSym{120}{$\Box_{\xi\eta\zeta}(\lambda U+\mu V)$}{The determinant of the function in respect to the letters written below the square. From \Go{en-f-S-280}{p.~280} on Sylvester calls the function obtained in this way the \emph{discriminant}.}
\KSym{242}{$\bd{a_1,a_2\ldots a_n}{\alpha_1,\alpha_2\ldots\alpha_n}$}{The \emph{umbral} or biliteral notation. The letters are shadows of quantities: $a_r\alpha_s$ as a whole denotes one quantity, the element in the $r$th line and the $s$th column. The symbol is the determinant of these elements. Two vertical lines or round brackets are used in the same way.}
\KSym{422}{\Hebrewletter{+s}, \Hebrewletter{o.t}}{The Hebrew letters \emph{shin} and \emph{teth} name two functions of the coefficients of three quadratic functions. From \Go{en-f-S-572}{p.~572} on Hebrew letters number the articles of a supplement.}
\Subhead{Common measure, continued fractions, roots}
\KSym{458}{$\tau_\iota f-t_\iota\phi+\Syz_\iota=0$}{A \emph{syzygetic} equation: $\Syz_\iota$, a function of the degree $\iota$ in $x$, is a \emph{conjunctive} of $f$ and $\phi$, and $\tau_\iota$, $t_\iota$ are its multipliers.}
\KSym{504}{$[q_1,q_2\ldots q_n]$}{A \emph{cumulant}: the denominator of the continued fraction $\frac{1}{q_1-{}}\,\frac{1}{q_2-{}}\cdots\frac{1}{q_n}$. The numerator is $[q_2,q_3\ldots q_n]$.}
\KSym{507}{$\Bezoutiant$}{A reversed $B$: the \emph{Bezoutiant}, a quadratic form whose coefficients are formed from those of the two given functions.}
\KSym{610}{$\Dreversed_0,\Dreversed_1\ldots\Dreversed_n$}{A reversed $D$: the denominators of the convergents when the order of the quotients of the continued fraction is reversed.}
\Subhead{Arrangements}
\KSym{93}{$\dotter a.b.c.d.\dotter e$}{A \emph{cyclotheme}: the letters stand in a circle, which is opened between the two letters with a dot.}
\clearpage
\Drop{misprints}{0}{Misprints of the print}\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Misprints of the print}
\noindent The text follows the print of 1904, misprints included. The list gives the page of the print, its reading, the reading that is meant and, where it helps, the reason. A small circle in the text marks a misprint and leads here. The list has 231 entries. Slips of the first printings that Sylvester or H. F. Baker already point out stand in the text and its notes.\par\medskip
\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.075\linewidth][l]{Page}\makebox[.31\linewidth][l]{Print}\makebox[.31\linewidth][l]{Read}\hfill\makebox[.28\linewidth][l]{Note}}\par\smallskip\Rule
\Mis{1}{2}{$v^2-b^2=(a^2-c^2)\cos\varepsilon_1\cos\varepsilon_2$}{$b^2-v^2=(a^2-c^2)\cos\varepsilon_1\cos\varepsilon_2$}{the sign; Prop.~11 proves $b^2-v^2$}
\Mis{2}{6}{$a^4(c^2-b^2)+b^4(a^2-c^2)+c^4(a^2-b^2)$}{$a^4(c^2-b^2)+b^4(a^2-c^2)+c^4(b^2-a^2)$}{the sign of the last term of the denominator; the next line follows only from $b^2-a^2$}
\Mis{3}{10}{To determine the portion of a line of vibration}{To determine the position of a line of vibration}{}
\Mis{4}{10}{the coefficient of $v^4\cdot v^2$}{the coefficient of $v_1^4\cdot v_2^2$}{the indices are not printed}
\Mis{5}{11}{$\cos\varepsilon_1=\cos\alpha\cdot\cos\phi_1+\cos\gamma\cdot\cos\psi_1$, and wherever $\phi_1$ stands in Props.~11 and 12}{$\cos\omega_1$ for $\cos\phi_1$}{by Prop.~7 $\cos\phi_1=0$, and $\omega_1$ belongs to the axis of $\alpha$}
\Mis{6}{14}{the equation to the extremity, printed without $=0$}{$\ldots=0$}{the sum of the three fractions is to be put equal to $0$}
\Mis{7}{14}{the radius vector $v$}{the radius vector $r$}{}
\Mis{8}{15}{Let $OP=v$}{Let $OP=r$}{}
\Mis{9}{16}{$=d\iota_2\{\ldots\}$}{$=\frac{d}{d\iota_2}\{\ldots\allowbreak \}$}{the sign of differentiation}
\Mis{10}{17}{$\cot O'N=\frac12r^2\left(\frac1{a^2}-\frac1{c^2}\right)\sin\frac\mu2\sin(\iota_1+\iota_2)$}{$\left(\frac1{c^2}-\frac1{a^2}\right)$}{the sign, from the value of $\cot O'Q'$ on p.~16}
\Mis{11}{24}{Let $a$ be the inclination between the line of vibration and the line of force}{Let $\omega$ be the inclination}{the formula that follows is for $\cos\omega$}
\Mis{12}{45}{$\Sigma S_1(h_2,\allowbreak h_3\ldots\allowbreak  h_{n-1})\,\SPD(h_1,\allowbreak h_2\ldots\allowbreak  h_{n-1})$}{$\Sigma S_1(h_1,\allowbreak h_2\ldots\allowbreak  h_{n-1})\,\SPD(h_1,\allowbreak h_2\ldots\allowbreak  h_{n-1})$}{the sum $S_1$ must run over the same $n-1$ roots, as in the next line}
\Mis{13}{52}{$+\zeta\PD(c,\allowbreak f,\allowbreak g\ldots\allowbreak  k)\times\zeta\PD(b,\allowbreak c\ldots\allowbreak  l)$}{$+\zeta\PD(c,\allowbreak f,\allowbreak g\ldots\allowbreak  k)\times\zeta\PD(a,\allowbreak b\ldots\allowbreak  l)$}{the base $c$ already stands in the first factor; the pattern of the other lines asks for $a,b$}
\Mis{14}{52}{Dévéloppement}{Développement}{}
\Mis{15}{62}{$-A(M+p)xz$ in (4)}{$-A(l+R)xz$}{the value of $A\gamma xz$ with $\gamma=-(l+R)$}
\Mis{16}{62}{$l(A+y)$ in (5)}{$l(A+q)$}{symmetry with (4) and (6)}
\Mis{17}{62}{$-A(A+q)xy$ in (5)}{$-M(A+q)xy$}{symmetry with (4) and (6); the term comes from equation (2)}
\Mis{18}{67}{$h_2+2h_3+\ldots+rh_{r-1}$, $h_3+2h_4+\ldots+rh_{r-2}$}{$h_2+2h_3+\ldots+(r-1)h_r$, $h_3+2h_4+\ldots+(r-2)h_r$}{$k_2=h_2+2h_3+\ldots$; the coefficient and the index of the last term have changed places}
\Mis{19}{70}{$\Sigma(e_2,\allowbreak e_1\ldots\allowbreak  e_n)=0$}{$\Sigma(e_2,\allowbreak e_3\ldots\allowbreak  e_n)=0$}{}
\Mis{20}{73}{$(e_{2r+1}+e_n)$ in the parallelogram}{$(e_{2r+1}\ldots e_n)$}{a plus sign for the dots; compare the formula before}
\Mis{21}{74}{$n(n-1)-3r(n-1)$ dimensions}{$n(n-1)-3r(r-1)$}{the value of $(n-r)(n-r-1)+2r(n-2r+1)$}
\Mis{22}{77}{or of $x^\beta$}{or of $y^\beta$}{}
\Mis{23}{78}{$\frac{1}{x^\beta}$, $\frac{1}{x^\gamma}$}{$\frac{1}{y^\beta}$, $\frac{1}{z^\gamma}$}{}
\Mis{24}{78}{$\lambda^{?}U+\mu^{?}V+\nu^{?}W$}{perhaps $\lambda U+\mu V+\nu W$}{the raised question marks are not explained}
\Mis{25}{82}{the denominators $x^\beta$, $x^\gamma$ in (2)}{$y^\beta$, $z^\gamma$}{}
\Mis{26}{83}{the denominator $x^\beta$ in the note}{$y^\beta$}{}
\Mis{27}{85}{$\frac{4n^2-4n+2}{2}$}{$\frac{4n^2-6n+2}{2}$}{the value of the sum and of $(2n-2)(2n-1)$}
\Mis{28}{89}{the flat for $n=2$: $\begin{smallmatrix}2,3&2,4\\2,4&3,4\end{smallmatrix}$}{$\begin{smallmatrix}1,2&1,3\\1,3&2,3\end{smallmatrix}$}{for $n=2$ there are three coefficients only; the square printed is the upper flat for $n=4$}
\Mis{29}{97}{where $\mu$ is any number, odd or even}{where $r$ (or $s$) is any number, odd or even}{no $\mu$ stands in the formula $A_rB_s=A_{r+2}B_{s+2}$}
\Mis{30}{99}{$\frac{2m.2m}{\frac{m}{2}}=4m$}{$\frac{2m.2m}{m}=4m$}{the line before has $\frac{6.6}{3}$ for $m=3$}
\Mis{31}{101}{since $+i$ is}{since $\pm i$ is}{the lower stroke of the sign is not printed}
\Mis{32}{103}{$p^2q^2-4q^3-18pqr-4p^3r-27r^2$}{$p^2q^2-4q^3+18pqr-4p^3r-27r^2$}{the sign of $18pqr$ in the discriminant}
\Mis{33}{104}{$y^3-Qx-R=0$}{$y^3-Qy-R=0$}{the equation is in $y$}
\Mis{34}{105}{$\left\{\frac{g}{3}+f\sqrt{\left(-\frac1{27}\right)}\right\}$}{$\left\{\frac{g}{3}\pm f\sqrt{\left(-\frac1{27}\right)}\right\}$}{the sign, from the line before with $D=2f$}
\Mis{35}{118}{$ae^2-(c^2+3a^2)e+9a^2-3ac^2-2c^3$}{$ae^2-(c^2+3a^2)e+9a^3-3ac^2-2c^3$}{all terms are of the third degree}
\Mis{36}{120}{$AB-C^2:C'A'-B'B$}{$AB-C'^2:C'A'-B'B$}{the accent is missing}
\Mis{37}{123}{$\frac{d}{d\xi}\cdot\frac{d}{d\eta}=\frac1V\cdots\allowbreak $}{$\frac{d}{d\xi}\cdot\frac{d}{d\eta}\,\mu=\frac1V\cdots\allowbreak $}{$\mu$ is missing on the left}
\Mis{38}{125}{intermediate between $\frac{c}{e}$ and $\frac{\gamma}{\epsilon}$}{intermediate between $\frac{c}{\gamma}$ and $\frac{e}{\epsilon}$}{the roots are named on p.~124}
\Mis{39}{126}{$al^2+bm^2+cn^2-2a'mn-2b'ln-2c'lm$}{$al^2+bm^2+cn^2+2a'mn+2b'ln+2c'lm$}{the signs; the page itself says that this is $\phi(l,m,n)$}
\Mis{40}{131}{shall have all its roots real}{shall have all its roots equal}{contact in three consecutive points, p.~128}
\Mis{41}{132}{the numerators $(c-a)(c-b)(c-d)(c-e)(c-f)$ and $(d-a)(d-b)(d-c)(d-e)(d-f)$ of $M$}{without $(c-d)$ and $(d-c)$}{$L$ and $N$ have no such factor}
\Mis{42}{137}{in the note, $\left|\begin{smallmatrix}l&m\\l'&m'\end{smallmatrix}\right|$}{$\left|\begin{smallmatrix}l&m\\l'&m'\end{smallmatrix}\right|^2$}{the exponent $2$ stands with the first determinant only}
\Mis{43}{140}{$-\{(cn^2+bm^2+al^2-\ldots\allowbreak -nl(c+a)\}^2$}{$-\{cn^2+bm^2+al^2-\ldots\allowbreak -nl(c+a)\}^2$}{a round bracket opened and not closed}
\Mis{44}{141}{substituting these values of $x,y,z$ in the fourth}{in the third}{the system has three equations}
\Mis{45}{143}{$q^4\beta^2(cp^3+dn^2)^2$}{$q^4\beta^2(cp^2+dn^2)^2$}{$p$ is squared like $n$ and as in the other factors}
\Mis{46}{154}{second and third rows: $-\frac1B,\ 0,\ \frac1C$; $-\frac1C,\ \frac1B,\ 0$}{$-\frac1A,\ 0,\ \frac1C$; $-\frac1A,\ \frac1B,\ 0$}{the condition $Af+Bg+Ch=0$ of p.~152}
\Mis{47}{162}{the other two values with each make them}{the other two values will each make them}{}
\Mis{48}{168}{$\left(u_1\frac{d}{da_1}+\cdots\right)^r$}{$\left(u_1\frac{d}{da_1}+\cdots\right)^r\omega$}{the left side is $UU_r\omega$}
\Mis{49}{168}{$\left\{u_1\frac{d}{da_1}+\cdots\right\}^{r-1}\omega$}{$\left\{u_1\frac{d}{da_1}+\cdots\right\}^{r}\omega$}{the next equation has $U_r\omega$}
\Mis{50}{169}{$\theta\lambda^m+\chi\theta\lambda^{m-1}+\&c.$}{$\theta\lambda^n+\chi\theta\lambda^{n-1}+\&c.$}{$\theta$ is of the degree $n$}
\Mis{51}{170}{$(n-2)(n-1)n\eps^3$}{$(n-2)(n-1)n\theta\eps^3$}{$\theta$ is missing}
\Mis{52}{172}{$+\frac{d}{dx}(\ldots\allowbreak )\omega=0$}{$+\lambda\frac{d}{dx}(\ldots\allowbreak )\omega=0$}{the function is $\chi^2\omega+\chi\omega\lambda$}
\Mis{53}{174}{$\frac{\iota-1}{\iota}\omega\times$}{$-\frac{\iota}{\iota-1}\omega\times$}{from the determinant of p.~173}
\Mis{54}{182}{$2lp\frac{d}{dh}+2mn\frac{d}{d\eta}$}{$2mn\frac{d}{dh}+2lp\frac{d}{d\eta}$}{$h$ belongs to $yz$ and $\eta$ to $xt$; the same in the second operator, with the letters marked}
\Mis{55}{186}{$\left(\xi'\frac{d}{dx'}+\cdots\right)\phi$}{$\left(\xi'\frac{d}{dx'}+\cdots\right)^r\phi$}{the exponent $r$ is missing}
\Mis{56}{197}{$\&c.\ldots+ly^{12}$}{$\&c.\ldots+my^{12}$}{$m$ is the thirteenth coefficient}
\Mis{57}{197}{$50dfe+10d^2k$}{$50dfk+10d^2m$}{every term must have the weight $18$; $20cgi$ and $20ch^2$ have the weight $16$ also; p.~202 speaks of a numerical error}
\Mis{58}{201}{$\frac{d}{dd}\ \&c.$}{$\frac{d}{dd}+\&c.$}{the sign is missing}
\Mis{59}{204}{$l^5$, $m^5$, $n^5$}{$k^5$, $l^5$, $m^5$}{$u=k(x+fy)$, $v=l(x+gy)$, $w=m(x+hy)$}
\Mis{60}{211}{being incapable of being exhibited as the sum of three cubes}{as the sum of three fifth powers}{a function of the fifth degree}
\Mis{61}{212}{$\left|a_3,a_4\ldots a_n\,\&c.\right.^{\frac12n(n-1)}K$}{$\left|a_3,a_4\ldots a_n\,\&c.\right|^{\frac12n(n-1)}K$}{the right bar of the determinant is missing}
\Mis{62}{244}{$\theta_1,\allowbreak \theta_2\ldots\allowbreak \theta_r$ taken out of the series $1,2,3\ldots r$}{$1,2,3\ldots n$}{$r$ distinct numbers out of $n$}
\Mis{63}{244}{$\Sigma\left\{\bd{a_{\theta_1}\ldots a_{\theta_r}}{b_{\phi_1}\ldots b_{\phi_r}}\times Q\right\}$}{$\bd{a_{\theta_1}\ldots a_{\theta_r}}{a_{\phi_1}\ldots a_{\phi_r}}$}{so in the next equation}
\Mis{64}{245}{$\bd{a_{k_1}\ldots a_{k_r}}{a_{\theta_1}\ldots a_{\theta_r}}$}{$\bd{a_{k_1}\ldots a_{k_r}}{b_{\theta_1}\ldots b_{\theta_r}}$}{the square of the form before it}
\Mis{65}{248}{$\bd{\alpha_{p_{r+1}}\ldots\alpha_{p_n}}{\beta_{p_{r+1}}\ldots\beta_{p_n}}$}{$\bd{a_{p_{r+1}}\ldots a_{p_n}}{b_{\omega_{r+1}}\ldots b_{\omega_n}}$}{the $\alpha$'s and $\beta$'s have been replaced; compare the first factor}
\Mis{66}{249}{the case already given in theorem (2)}{in theorem (1)}{the theorem is called a generalization of theorem (1)}
\Mis{67}{257}{$\frac{m(m+1)\cdots(m+p-1)}{1\cdot2\cdots p}$}{$\frac{(m+1)(m+2)\cdots(m+p-1)}{1\cdot2\cdots(p-1)}$}{the number of terms of a homogeneous function of $p$ letters of the $m$th degree}
\Mis{68}{258}{$\frac{(n+1)(n+2)\cdots(n+p-1)}{1\cdot2\cdots p}$}{$\frac{(n+1)(n+2)\cdots(n+p-1)}{1\cdot2\cdots(p-1)}$}{the number of terms of the $n$th degree in $p$ letters}
\Mis{69}{259}{contain $x^\theta$ or $y^\alpha$}{contain $x^\theta$ or $y^\omega$}{$\omega$ is the exponent introduced for $y$}
\Mis{70}{260}{by eliminating $x^\omega$, $y^\theta$}{by eliminating $x^\theta$, $y^\omega$}{the equations of p.~259 have $x^\theta$ and $y^\omega$}
\Mis{71}{267}{$10fy^5$}{$fy^5$}{the last term of the binary quintic with binomial coefficients}
\Mis{72}{272}{$(a_4-\nu)s_4+a_5s_3-a_6s_2-a_7s_1+a_8=0$}{$(a_4-\nu)s_4-a_5s_3+a_6s_2-a_7s_1+a_8=0$}{the signs of the fifth equation of p.~271}
\Mis{73}{274}{$\frac{d}{d\eta'}P+\&c.$}{$\frac{d}{d\eta'}P'+\&c.$}{last equation of the system, second term}
\Mis{74}{274}{$(x')^{\iota-2}y'^\iota$}{$(x')^{\iota-2}y'^2$}{the third term of the series}
\Mis{75}{275}{$\frac12\iota(\iota-1)n^\iota l^{\iota-2}$}{$\frac12\iota(\iota-1)n^2l^{\iota-2}$}{the third term of $(l+n)^\iota$}
\Mis{76}{275}{$\frac12\iota(\iota-1)m^\iota p^{\iota-2}$}{$\frac12\iota(\iota-1)m^{\iota-2}p^2$}{the third term of $(m+p)^\iota$}
\Mis{77}{275}{$(l^{\iota-1}n+(\iota-1)l^{\iota-2}mn)x^{\iota-1}y$}{$(l^{\iota-1}p+(\iota-1)l^{\iota-2}mn)x^{\iota-1}y$}{the expansion of $(lx+my)^{\iota-1}(nx+py)$}
\Mis{78}{276}{is an invariant $f(x,y)$}{is an invariant of $f(x,y)$}{}
\Mis{79}{282}{in the case of the first degree}{in the case of the sixth degree}{the paragraph is about the function of the sixth degree}
\Mis{80}{285}{with some the variables in each other class}{with some of the variables in each other class}{}
\Mis{81}{286}{$(6ac^2-3cb^2-3cba)xy^2$}{$(6ac^2-3cb^2-3abd)xy^2$}{the cubic concomitant of $ax^3+3bx^2y+3cxy^2+dy^3$; the term must be of weight $4$ and symmetrical to $3acd$}
\Mis{82}{289}{$\frac12m(m-1)\allowbreak (c+\lambda\xi^{m-2}\eta^2)+\&c.$}{$\frac12m(m-1)\allowbreak (c+\lambda\xi^{m-2}\eta^2)x^{m-2}y^2+\&c.$}{a factor is missing in the third term}
\Mis{83}{290}{$\lambda=\frac{\phi(x,y)\times\phi(\xi,\eta)}{(x\xi-y\eta)^m}$}{$\frac{\phi(x,y)\times\phi(\xi,\eta)}{(x\eta-y\xi)^m}$}{the universal covariant is $x\eta-y\xi$, as in the same paragraph}
\Mis{84}{290}{$f(x,\allowbreak y,\allowbreak \xi,\allowbreak \eta)-\lambda(x\xi-y\eta)^m$}{$f(x,\allowbreak y,\allowbreak \xi,\allowbreak \eta)-\lambda(x\eta-y\xi)^m$}{as before}
\Mis{85}{295}{$\frac16(p+1)(p+2)(p+3)$, twice}{$\frac12(p+1)(p+2)$}{the number of ways of dividing $p$ into three parts, zeros admitted}
\Mis{86}{295}{$\{\theta^{m_1}\theta^{m_2}\ldots\allowbreak \theta^{m_r}\}$}{$\{\theta_{\mu_1}^{m_1}\theta_{\mu_2}^{m_2}\ldots\allowbreak \theta_{\mu_r}^{m_r}\}$}{the indices of the preceding formula are missing}
\Mis{87}{296}{$\omega=(x\xi+y\eta)^2=x^2\theta_1+xy\theta_2+y^2\theta_3$}{$\xi^2\theta_1+\xi\eta\theta_2+\eta^2\theta_3$}{$\theta_1,\allowbreak \theta_2,\allowbreak \theta_3$ stand for $x^2,2xy,y^2$}
\Mis{88}{298}{the determinant and quintic invariant of $F$}{the determinant and quartic invariant of $F$}{$I_4$ is of the fourth order in the coefficients}
\Mis{89}{299}{6 auxiliaries and 6 augmentatives}{6 auxiliaries and 9 augmentatives}{$6+9=15$ functions, and $6\times3+9=27$ in the same paragraph}
\Mis{90}{301}{products of $x^{n-1},x^{n-1}y,x^{n-1}z$}{$x^{n-1},x^{n-2}y,x^{n-2}z$}{homogeneous products of degree $n-1$; the same slip with $x^{n-2},x^{n-2}y$ (twice) and $x^{n-1},x^{n-1}y$ on this page}
\Mis{91}{302}{in the note: of the same degree in $x$, should be identical}{in $x,y$ should be identical}{the letter $y$ is missing at the end of the line}
\Mis{92}{303}{by aid of the equation $\xi x+\eta y+\cdots\allowbreak +\zeta z$}{$\xi x+\eta y+\cdots\allowbreak +\zeta z=0$}{compare the lines before}
\Mis{93}{305}{in all its $1,2,3\ldots n$ different forms}{in all its $1.2.3\ldots n$ different forms}{the number of permutations of $n$ letters; the same on p.~306, $1,2\ldots n$ different orders}
\Mis{94}{308}{in the note: $\left(x\frac{d}{dx}+y\frac{d}{dy}+\cdots+z\frac{d}{dz}\right)\phi$}{$\left(x\frac{d}{dx}+y\frac{d}{dy}+\cdots+z\frac{d}{dz}\right)^r\phi$}{the exponent is missing}
\Mis{95}{310}{the coefficient of $\lambda^8$}{the coefficient of $\lambda^3$}{the commutant is a cubic function of $\lambda$}
\Mis{96}{310}{$(\zeta)(\eta)(\xi)$ in the second line of the third scheme of the second row}{$(z)(y)(x)$}{the second line holds $x,y,z$}
\Mis{97}{310}{$(z)(x)(y)$ in the second line of the third scheme of the third row}{$(z)(y)(x)$}{the arrangement printed gives a term that is not effective}
\Mis{98}{310}{$(\xi)(\zeta)(\eta)$ in the fourth line of the first scheme of the fourth row}{$(\zeta)(\xi)(\eta)$}{the arrangement printed gives a term that is not effective}
\Mis{99}{311}{$na^{n-1}b\alpha^n$ of $x^{n-1}y\xi^2$}{of $x^{n-1}y\xi^n$}{$F$ is of the degree $n$ in $\xi,\eta$}
\Mis{100}{316}{$\frac{3300}{7776}$, that is $\frac{275}{648}$}{$\frac{3376}{7776}$, that is $\frac{211}{486}$}{$7776-4400=3376$}
\Mis{101}{321}{all the odd powers and the second power will disappear}{all the odd powers and the fourth power will disappear}{the coefficient of $\lambda^2$ is $S$ in the same sentence}
\Mis{102}{323}{provided that $f_1,f_2\ldots f_\iota=1$}{provided that $f_1f_2\ldots f_\iota=1$}{a product of the multipliers}
\Mis{103}{329}{$\frac{d^3H}{d^2x\,dy}$, $\frac{d^3H}{d^2x\,dz}$, in $T$ and in $S^2$}{$\frac{d^3H}{dx^2\,dy}$, $\frac{d^3H}{dx^2\,dz}$}{the index $2$ stands on $d$ instead of $x$; pp.~330 and 336 have it right}
\Mis{104}{331}{$\tau$ of 3 in the coefficients and of 5 in the contragredients}{of 6 in the contragredients}{$\rho=\sigma^3+\tau^2$ with $\sigma$ of 4 dimensions}
\Mis{105}{335}{$U=ax^3+4bx^2y+4cx^2z$}{$U=ax^3+3bx^2y+3cx^2z$}{the multinomial coefficients of the cubic, as on p.~338}
\Mis{106}{338}{for any integer value of $z$}{for any integer value of $r$}{$r$ is the exponent of the emanation symbol}
\Mis{107}{339}{$\left\{\xi^2\frac{d}{da}+\xi^2\eta\frac{d}{db}+\&c.\right\}$}{$\xi^3\frac{d}{da}$}{the evector on p.~338 has $\xi^3$}
\Mis{108}{343}{$\phi=ax^3+2bx^2y+3cxy^2+dy^3$}{$3bx^2y$}{the binomial coefficient}
\Mis{109}{346}{$21dx^3y^3$}{$20dx^3y^3$}{the binomial coefficient}
\Mis{110}{351}{powers and products of $\frac{d}{dx},\allowbreak \frac{d}{dy}\ldots\allowbreak \frac{d}{dz}$}{$\frac{d}{dx'},\allowbreak \frac{d}{dy'}\ldots\allowbreak \frac{d}{dz'}$}{$S$ is to be differentiated in $x',y'\ldots z'$, as on p.~350}
\Mis{111}{353}{$\left(a\frac{d}{db}+2b\frac{d}{dc}+3c\frac{d}{dd}+\&c.\right)\phi=0$}{$\left(\ldots\right)I=0$}{the equation is that of the invariant $I$, repeated below with $I$}
\Mis{112}{355}{$x$ becomes $(1+ef)x+(eg+efg)y$}{$(1+ef)x+(e+g+efg)y$}{$(1+ef)(x+gy)+ey$ gives $e+g+efg$, as in the equation for $q$ below}
\Mis{113}{356}{$\left\{a\frac{d}{db}+2b\frac{d}{dc}+\ldots-\&c.\right\}=0$}{$\left\{\ldots\right\}K=0$}{the operand $K$ is missing; the companion equation has it}
\Mis{114}{356}{in the note: $K(a,\allowbreak b,\allowbreak c,\allowbreak \&c.;\allowbreak x,\allowbreak x+ey,\allowbreak \&c.;\allowbreak \ldots\allowbreak )$}{$K(a,\allowbreak b,\allowbreak c,\allowbreak \&c.;\allowbreak x+ey,\allowbreak y,\allowbreak \&c.;\allowbreak \ldots\allowbreak )$}{$x,y$ become $x+ey,y$}
\Mis{115}{357}{$\{2m+(2m-2m^2)e^2\}xy$}{$\{2m+(2m-2m^3)e^2\}xy$}{the substitution gives $2m-2m^3$}
\Mis{116}{357}{$\xi$ and $\eta$ will therefore become $(1-me)\xi-e\eta$, $-ex+(1+me)y$}{$-e\xi+(1+me)\eta$}{$x$ and $y$ are printed for $\xi$ and $\eta$}
\Mis{117}{359}{$\kappa(\kappa^2+4)\allowbreak (\kappa^2+9)\ldots\allowbreak (\kappa^2+n^2)=0$}{$\kappa(\kappa^2+4)\allowbreak (\kappa^2+16)\ldots\allowbreak (\kappa^2+n^2)=0$}{$n$ is even: only even numbers are squared}
\Mis{118}{359}{$(\kappa+1)\allowbreak (\kappa^2+9)\ldots\allowbreak (\kappa^2+n^2)=0$}{$(\kappa^2+1)\allowbreak (\kappa^2+9)\ldots\allowbreak (\kappa^2+n^2)=0$}{the exponent is missing}
\Mis{119}{361}{$x'^n,\allowbreak \ x'^{n-1},\allowbreak \ y',\allowbreak \ldots\allowbreak  y'^n$ in $K$}{$x'^n,\allowbreak \ x'^{n-1}y',\allowbreak \ldots\allowbreak  y'^n$ in $K$}{a comma between the two factors}
\Mis{120}{365}{second row of the determinant $(Q)$: $A_{2,1},\allowbreak \ldots\allowbreak ,\allowbreak A_{2,2}-\lambda^p\ldots\allowbreak  A_{2,n}$}{$A_{2,1},\allowbreak \ A_{2,2}-\lambda^p,\allowbreak \ldots\allowbreak  A_{2,n}$}{dots stand in the place of the second column}
\Mis{121}{366}{$a^2b+abc+b^3+b^2c$, second row of $(N)$}{$a^2b+abc+b^3+bc^2$}{the determinant is symmetrical}
\Mis{122}{382}{by a strangle negligence}{by a strange negligence}{}
\Mis{123}{393}{$EGB$, which is the supplement of twice $FBA$; $DA$ will be less than $FB$}{twice $EBA$; less than $EB$}{the bisector from $B$ is $BE$, p.~392}
\Mis{124}{401}{$\bd{a_{m+e}}{b_{m+e}}=0$}{$\bd{a_{m+e}}{b_{m+f}}=0$, $f$ different from $e$}{the two determinants are printed alike, one $=1$ and one $=0$}
\Mis{125}{407}{$K^2=16abc^2$, $H^2=16abd^2$, $G^2=16acd^2$, $F^2=16bcd^2$}{$K$, $H$, $G$, $F$ without the exponent}{p.~406 has $16(abc)^2=K$ and so on}
\Mis{126}{407}{Again, since $ac^2=0$ and $bc^2=0$; and on p.~408, when $ac=0$ and $bc=0$}{$ab^2=0$ and $ac^2=0$}{the supposition made above is $ab=0$, $ac=0$}
\Mis{127}{408}{$(ab^4+ac^4+ad^4)-(ab^2+ac^2+bc^2)\allowbreak (bd^2+bc^2+cd^2)$}{$(ab^2+ac^2+ad^2)$}{the sum is taken over the three edges that meet in $a$}
\Mis{128}{409}{and 12, that is 13 negative terms}{and $12+1$, that is 13 negative terms}{12 terms $F^3G$ and the term $FGHK$}
\Mis{129}{417}{$+16(f^2-g^2)^2+(h^2-g^2)^2$}{$+16\{(f^2-g^2)^2+(h^2-g^2)^2\}$}{the next line has $16h^4$}
\Mis{130}{421}{$+2f''gh'+2f''gh'$ in the coefficient of $xyz$}{$+2f''gh'+2f'gh''$}{one of the six terms stands twice, and $f'gh''$ is missing}
\Mis{131}{422}{calculate explicity}{calculate explicitly}{}
\Mis{132}{423}{RACINES REELLES, in the title}{RACINES RÉELLES}{}
\Mis{133}{439}{$R_3=(M_0M_1M_2+M_0+M_2)Q-(M_1M_2-1)P$}{$(M_0M_1M_2-M_0-M_2)Q$}{follows from $R_3=M_2R_2-R_1$}
\Mis{134}{441}{the second and the third determinant, second row $0,\alpha,\beta$}{$0,\alpha,\gamma$ and $0,\alpha,\delta$}{compare the compound determinant on the same page}
\Mis{135}{445}{$(K_1\,{}_1K_2-{}_1K_1\,{}_1K_2)$, twice in (11)}{$(K_1\,{}_1K_2-{}_1K_1K_2)$}{the coefficient of $Q_2$ and of $P_2$}
\Mis{136}{445}{$A_\iota x^{n-1}+B_\iota x^{n-2}+\&c.$}{$A_\iota x^{n-\iota}+B_\iota x^{n-\iota-1}+\&c.$}{as in the general form above it}
\Mis{137}{446}{consequently $Lx^{n-1}+L'x^{n-r-1}$}{$Lx^{n-r}$}{as in (14)}
\Mis{138}{447}{$R$, third row: $a_1b_2+a_2b_1-b_1a_3$}{$-b_0a_3$}{as in $-L$}
\Mis{139}{447}{$R$, last place of the fourth row: $a_0b_2-a_4b_1$}{$a_3b_2-a_4b_1$}{from the equation on p.~446}
\Mis{140}{448}{$n=5$, fourth row: $(2,5)+(3,5)$}{$(2,5)+(3,4)$}{the sum of the indices is $7$}
\Mis{141}{450}{third matrix, third row: $\delta,\allowbreak \ a\epsilon-b\delta$}{$a\delta,\allowbreak \ a\epsilon+b\delta$}{as in the matrix before}
\Mis{142}{451}{$Lx^{e-1}$}{$Lx^{\iota-1}$}{the multiplier of $U$ is of the degree $\iota-1$}
\Mis{143}{462}{$E_{q_{v+1}}\ldots E_{q_m}$ in both denominators and in the second numerator}{$E_{q_{v+2}}\ldots E_{q_m}$}{$E_2$ (or $E_1$) stands for the root with the index $v+1$, as in the first numerator}
\Mis{144}{465}{$t_{n-1}=-\rho'_1P_0-\ldots\allowbreak $ in the second system}{$t_{n-2}$}{the equation is for $\theta_{n-2}$}
\Mis{145}{466}{$\theta_0=K_n(\rho)_1+{}_1K_n(\rho)_2+\ldots\allowbreak $}{$K_n(\rho_1)+{}_1K_n(\rho_2)+\ldots\allowbreak $}{the constants are called $(\rho_1),(\rho_2)$ above}
\Mis{146}{468}{function of the roots $f$ and $\phi$}{of the roots of $f$ and $\phi$}{}
\Mis{147}{472}{$(C)$, second factor of the denominator: $\sbrkt{\eta_3\eta_4}{h_1h_2}$}{$\sbrkt{\eta_3\eta_4}{\eta_1\eta_2}$}{compare $(B)$ and $(D)$}
\Mis{148}{472}{the coefficient of $\eta_6^3\eta_5^3$ in $\theta_{0,4}$ will be $(E)$}{in $\theta_{4,0}$}{$\theta_{0,4}$ is the case $(A)$}
\Mis{149}{473}{fifth fraction, denominator $\sbrkt{\eta_1\eta_4}{\eta_2\eta_3}$}{$\sbrkt{\eta_2\eta_3}{\eta_1\eta_4}$}{compare the other fractions}
\Mis{150}{473}{sixth fraction, denominator $\sbrkt{h_2h_4h_5h_6h_7}{h_1h_3}\times\sbrkt{\eta_2\eta_3}{\eta_1\eta_4}$}{$\sbrkt{h_2h_3h_5h_6h_7}{h_1h_4}\times\sbrkt{\eta_1\eta_4}{\eta_2\eta_3}$}{compare its numerator}
\Mis{151}{475}{$P(\ldots)$, numerator $\sbrkt{h_{q_1}\ldots h_{q_\iota}}{\eta_1,\eta_2\ldots\eta_m}$}{$\eta_n$}{the factors with $\eta_{n+1}\ldots\eta_m$ stand apart}
\Mis{152}{477}{$x=h_1$ or $h_2$ or $h_3\ldots$ or $h_n$}{$h_m$}{the roots of $f$ are $h_1\ldots h_m$}
\Mis{153}{478}{first numerator: $\eta_{q_{\iota+1}},\allowbreak \eta_{q_{\iota+2}}\ldots\allowbreak  h_{q_n}$}{$\eta_{q_n}$}{$h$ for $\eta$}
\Mis{154}{479}{$\eta_{\xi_{\nu+1}},\allowbreak \eta_{\xi_{\nu+2}}\ldots\allowbreak \eta_{\xi_m}$}{$\eta_{\xi_n}$}{as on p.~478}
\Mis{155}{483}{$t_{m-1}\phi_{m-1}-\tau_{m-2}f_m-\theta_0=0$}{$+\theta_0$}{the equation is $\tau f-t\phi+\theta=0$, and the next one has $+\theta'_0$}
\Mis{156}{484}{$\sbrkt{h_{q_{\iota+1}}}{h_{q_{\iota+2}},h_{q_{\iota+3}}\ldots h_{q_{m-1}}}$, and the same with $h_{q_{\iota+2}}$ above}{$\ldots h_{q_m}$}{compare the first formula and the quotient below}
\Mis{157}{485}{successive convergents to $\frac{f'x}{fx}$; and on p.~486 the inverse fraction $\frac{f_1'x}{fx}$}{$\frac{f_1'x}{fx}$ on p.~485 and $\frac{f'x}{fx}$ on p.~486}{the two series have changed places}
\Mis{158}{489}{corresponding one set of 3 equal roots}{corresponding to one set}{}
\Mis{159}{491}{$\Sigma k_{q_1}k_{q_2}k_{q_3}k_{q_4}=k_{q_1}^4+4k_1^3k_5$}{$k_1^4$}{$k_1=k_2=k_3=k_4$}
\Mis{160}{493}{denominator $k_1^{\mu_1-1}k_2^{\mu_2-1}\ldots\allowbreak  k_{m-\iota-1}^{\mu_{m-\iota-1}}$}{$k_{m-\iota-1}^{\mu_{m-\iota-1}-1}$}{the $-1$ of the last exponent is missing}
\Mis{161}{494}{$3[\{k_1^3-k_1^2(k_2+k_3+k_4)+k_1\}+k_1\{(k_2k_3+\ldots\allowbreak )+k_4(k_2+k_3+k_4)\}]$}{$3[k_1^3-k_1^2\{(k_2+k_3+k_4)+k_1\}+k_1\{(k_2k_3+\ldots\allowbreak )+k_1(k_2+k_3+k_4)\}]$}{the braces are misplaced, and $k_4$ stands for $k_1$; the next two lines have the same braces, and the first of them $(k_2k_1+k_3)+k_4$ for $k_2(k_1+k_3+k_4)$}
\Mis{162}{499}{the first quotient containing no literal quotient in the part multiplying $x$}{no literal coefficient}{compare the words that follow}
\Mis{163}{499}{we have $Z_\iota$ of the form $\frac{T_\iota^2(P_{\iota-2}-mP_\iota)}{P_{\iota-1}}$}{$T_\iota$ of the form $\frac{Z_\iota^2(\ldots)}{P_{\iota-1}}$}{compare p.~500}
\Mis{164}{500}{$H_\iota=A_1^2\eta_1+A_2^2\eta_2+\ldots\allowbreak $}{$U_\iota$}{}
\Mis{165}{501}{for the numerator of the $\iota$th convergents}{convergent}{}
\Mis{166}{502}{$\Delta_1=Q$}{$\Delta_1=Q_1$}{the index is missing}
\Mis{167}{507}{under the head Theorem \emph{a}, \S~16}{perhaps Theorem $\alpha$}{}
\Mis{168}{515}{second determinant of the first display, without the row $\theta_1\ldots\allowbreak \theta_{r+2}$}{with the row, as in $-\tau_r$ below}{}
\Mis{169}{516}{when $\rho$ is greater than any one of the real roots as $h_1$:--- Firstly}{}{the sentence is not finished}
\Mis{170}{521}{with a root of $f'x$ or an even number of roots of $fx$ followed by a root of $fx$}{followed by a root of $f'x$}{compare the clause before}
\Mis{171}{522}{$q_{n-1}$ \ldots\ $2$ and $-2$; $q_n$ \ldots\ $1$ and $-1$}{$+2$ and $-2$; $+1$ and $-1$}{compare the lines above}
\Mis{172}{524}{$\frac{\pm(1+k_n)-b_{n-1}}{a_{n-1}}$}{$\frac{\pm(1+k_{n-1})-b_{n-1}}{a_{n-1}}$}{}
\Mis{173}{525}{$m_\rho=q_{\theta_{\rho-1}}+\frac{1}{m_{\rho-1}}$}{$q_{\theta_\rho}$}{compare $m_2$}
\Mis{174}{526}{there must be a quality $l$ intermediate}{a quantity $l$}{}
\Mis{175}{526}{in the other always negative and less than $c_i$}{less than $-c_i$}{compare p.~523}
\Mis{176}{529}{the faculty previously adverted to engaged by every cumulant}{enjoyed}{}
\Mis{177}{530}{also let $\Lambda$ be not greater that the least root}{than}{}
\Mis{178}{531}{$[q_1q_2\ldots\allowbreak  q_{\omega_1},\allowbreak \ q_{\omega_1+1}q_{\omega_2+2}\ldots\allowbreak  q_{\omega_2},\allowbreak \ldots\allowbreak ]$}{$q_{\omega_1+2}$}{compare the next line}
\Mis{179}{532}{$q_2-\frac{1}{q_1}<k_2-\frac{1}{\mu_1}$ is negative, and the two lines below}{$-k_2+\frac{1}{\mu_1}$, and so on}{$q_i+k_i$ is negative; the signs}
\Mis{180}{538}{$\omega=\ldots\allowbreak +\omega'_1\,'\omega_2\,'\omega_3$}{$\omega'_1\,'\omega'_2\,'\omega_3$}{compare pp.~536 and 540}
\Mis{181}{538}{the last of the four products: $\omega_1\,'\omega'_2\,'\omega_3$}{$\omega'_1\,'\omega'_2\,'\omega_3$}{an accent is missing}
\Mis{182}{540}{when $x$ substituted for $\lambda$ makes $\omega_1,\omega_3\ldots$ vanish}{$\lambda$ substituted for $x$}{}
\Mis{183}{540}{when $\omega_2,\allowbreak \omega_4\ldots\allowbreak \omega_{2k}$ are all linear functions}{$\omega_{2\epsilon}$}{compare the lines above}
\Mis{184}{541}{$hfx=-pqr(x-a)^2(x-b)-(p+r)\allowbreak (x-a)$}{$(x-\beta)$}{compare the cumulant}
\Mis{185}{542}{when the degree of $fx$ is $x$}{is $n$}{}
\Mis{186}{543}{$\ldots\allowbreak  q_{\iota+\iota'}=\left(\frac{1}{\nu_{\iota'-1}}\right)^2$}{$q^2_{\iota+\iota'}$}{compare the other equations}
\Mis{187}{547}{$fx=a_0x^m+a_1x^{m-1}+\ldots\allowbreak +a_{m-1}x^{m-1}+a_mx^m$}{$\ldots+a_{m-1}x+a_m$}{}
\Mis{188}{548}{this will change the signs throughout of $fx$ and $f_1x$}{perhaps of $f'x$ and $f_1x$}{compare the words that follow}
\Mis{189}{551}{$\Omega=u_1y^{m-1}-mu_2y^{m-2}x+\frac12m(m-1)u_3y^{m-3}x^2\ldots\allowbreak $}{$-(m-1)u_2\ldots\allowbreak +\frac12(m-1)\allowbreak (m-2)u_3\ldots\allowbreak $}{compare pp.~553 and 561}
\Mis{190}{552}{$(a\gamma+c\alpha)x^3x'^3(x+x')$}{$(a\gamma-c\alpha)$}{}
\Mis{191}{552}{matrix $(\alpha)$, the fourth place of the third line and the third place of the fourth line: $(1,5)+(2,3)$}{$(1,5)+(2,4)$}{compare the result on p.~556}
\Mis{192}{557}{the coefficient of $x^4y$ from the above expression}{$x^4y^4$}{compare p.~556}
\Mis{193}{557}{in the note: $A_1x^{2m-1}y,\allowbreak \ A_2x^{2m-2}y^2$}{$A_1x^{2m-3}y,\allowbreak \ A_2x^{2m-4}y^2$}{the degree is $2m-2$}
\Mis{194}{564}{$G_1-\frac{G_3}{3}=\ldots\allowbreak +[2,\allowbreak 3]u_2^2$}{$[2,3]u_3^2$}{compare $G_1$}
\Mis{195}{564}{the last place of the matrix: $[3,4]$}{$3[2,3]$}{compare $G_1$; and so $B=\ldots+3[2,3]u_3^2$ for $+[2,3]u_3^2$}
\Mis{196}{564}{$B=3[0,\allowbreak 1]u_1^2+6[0,\allowbreak 2]u_1^2u_2$}{$6[0,2]u_1u_2$}{the degree}
\Mis{197}{565}{matrix, the third place of the third line: $[1,4]+24[2,3]$}{$4[1,4]+24[2,3]$, the same in $B$; and $4[3,4]$ for $[3,4]$}{symmetry with $4[0,3]+24[1,2]$ and $4[0,1]$}
\Mis{198}{566}{$L_1$ and $L_\omega$: $\frac{(m-\omega)(m-\omega-1)}{2}c_2x^{m-\omega-2}y^2$}{$c_3$ and $c_{\omega+2}$; the last powers $y^{m-\omega}$ for $y^m$}{compare $L_0$}
\Mis{199}{567}{$E_3f$: $(dx^2+2exy+fy^2)\eta^3$}{$hy^2$}{the last coefficient is $h$; compare $T_3$}
\Mis{200}{567}{$G_3$: $\frac16\{[0,\allowbreak 5]+[1,\allowbreak 4]+[2,\allowbreak 3]\}$}{$[0,5]+[1,4]-8[2,3]$}{compare $T_3$ and the factor $\frac86$ on p.~568}
\Mis{201}{568}{$Q_1=u_1^2x^8+8u_1u_2x^7y+12u_1u_3x^6y^2-8u_1u_4x^5y^3+\ldots\allowbreak $}{$u_1^2y^8-8u_1u_2y^7x+12u_1u_3y^6x^2-8u_1u_4y^5x^3+\ldots\allowbreak $}{$\Omega=u_1y^4-4u_2y^3x+\ldots\allowbreak $}
\Mis{202}{568}{$0=\frac{5\times1}{35}+\ldots\allowbreak +c_5$, argument $[0,5]$}{$2=\ldots$}{$B$ has $2[0,5]$}
\Mis{203}{568}{$0=\frac{5\times15}{35}+\ldots\allowbreak +5c_5$, argument $[1,4]$}{$-5c_5$}{$G_5$ has $-5[1,4]$}
\Mis{204}{568}{$0=\frac{5\times20}{35}+\frac{50}{7}\times\frac86+10c_5$, argument $[2,3]$}{$-\frac{50}{7}\times\frac86$}{$T_3$ has $-8[2,3]$}
\Mis{205}{568}{$c_5=\frac{20}{21}+\frac27=\frac23$}{$\frac{20}{21}-\frac27$}{}
\Mis{206}{569}{$Q_3=(u_1y^3\mp\&c.)\allowbreak (u_3y^3\mp3u_4y^2+3u_57x^2-u_6x^3)$}{$3u_4y^2x+3u_5yx^2$}{$x$ is left out, and $7$ stands for $y$}
\Mis{207}{570}{$m=6$: $B=6G_1+\frac{40}{3}G_2+\frac{18}{7}G_5$}{$\frac{40}{3}G_3$}{compare the equation above}
\Mis{208}{572}{second continued fraction: no dots between $\frac{1}{Q_3}$ and $\frac{1}{Q_\iota}$}{dots}{compare the first}
\Mis{209}{574}{$\rho_1^{k_1}=0$}{$\rho_1^{k_1}=1$}{a prime root; compare the note}
\Mis{210}{574}{$\left(\frac{d}{dc}\right)^{k-1}$, $\left(\frac{d}{d\gamma}\right)^{\kappa-1}$ in the numerators}{$\left(\frac{d}{dc_t}\right)^{k_t-1}$, $\left(\frac{d}{d\gamma_\theta}\right)^{\kappa_\theta-1}$}{compare the denominators}
\Mis{211}{576}{numerator $L_{\iota-2}^{\omega_{\iota-1}+1}$}{perhaps $\omega_{\iota-2}+1$}{compare the other exponents}
\Mis{212}{577}{from $Q_\iota'$ to $Q'_{\iota'}$}{from $Q_1'$ to $Q'_{\iota'}$}{compare $Q_1$ to $Q_\iota$}
\Mis{213}{578}{$(-)^{\frac{\iota-1}{2}}$ in the leading coefficient of $D_\iota x$}{$(-)^{\frac{\iota(\iota-1)}{2}}$}{compare $D_\iota x$ above}
\Mis{214}{582}{$E_{2\iota+\iota}f$, $E_{2\iota+\iota}\phi$}{$E_{2\iota+1}f$, $E_{2\iota+1}\phi$}{compare p.~561}
\Mis{215}{584}{Any determinant retained represented by}{perhaps: Any determinant represented by}{}
\Mis{216}{588}{$\frac{n(n-1)\ldots(n-m+2)}{1.2\ldots(m-1)}$}{$\frac{n(n+1)\ldots(n+m-2)}{1.2\ldots(m-1)}$}{the number of terms of a homogeneous function of degree $m-1$}
\Mis{217}{589}{are linear functions $(n-r)$ of them}{linear functions of $(n-r)$ of them}{}
\Mis{218}{593}{these orders may be taken respectively any independent}{perhaps: taken respectively as any independent}{}
\Mis{219}{599}{$(s)=1-3m^2$}{$(s)=1+3m^2$}{$s=ae-4bd+3c^2$ with $a=e=1$, $c=m$; so on p.~601}
\Mis{220}{602}{Finally, if $q=6i+1$, or $6i+3$}{$6i+3$, or $6i+5$}{the case $6i+1$ is treated before}
\Mis{221}{603}{$I_{q'}=\frac{1}{M^{q'}}(I_q)$}{perhaps $I_q=\frac{1}{M^{q'}}(I_q)$}{compare the sentence that follows}
\Mis{222}{605}{for $q$ of the form $12i$ or $12i+6$: $(m-m^4)^{3\mu+2}$ as a factor}{$(m-m^4)^{3\mu}$}{compare the degree $12i+12$ below}
\Mis{223}{605}{the degree of the factor for $q=12i+8$: $12i+12$}{$12i+20$}{$(m-m^4)^{3\mu+2}$ with $\mu=i+1$}
\Mis{224}{613}{where $N_1=\mu$,}{$N_1=\mu_1$}{}
\Mis{225}{627}{$\frac{1}{q_1+{}}\,\frac{1}{q_2+{}}\,\frac{1}{q_3}\ldots\allowbreak \frac{1}{q_r}$}{$\frac{1}{q_3+{}}$}{the sign after $q_3$ is left out; also $\frac{1}{X_{\iota+2}}$ on p.~631}
\Mis{226}{628}{$q_{\rho+i-1}>\ldots$, $q_{\rho+i}>\ldots$}{$[q_{\rho+i-1}]>\ldots$, $[q_{\rho+i}]>\ldots$}{the brackets mark the numerical value; compare p.~627}
\Mis{227}{636}{the continued fractions $\frac{1}{X_2'-{}}\,\frac{1}{X_3'}\ldots\allowbreak \frac{1}{X_\iota'}$ and $\frac{1}{X'_{\iota-2}-{}}\,\frac{1}{X'_{\iota-3}}\ldots\allowbreak \frac{1}{X_1'}$}{$\frac{1}{X_3'-{}}$ and $\frac{1}{X'_{\iota-3}-{}}$}{the sign before the dots is left out; compare the note}
\Mis{228}{639}{$=\zeta_n+\Sigma\{\zeta(h_2,\allowbreak h_3\ldots\allowbreak  h_n)\allowbreak (x-h_1)\}$}{$=\zeta_n\times\Sigma\{\ldots\allowbreak \}$}{$\zeta(h_1\ldots h_n)$ is common to all the terms}
\Mis{229}{639}{Substituting for $T_{\iota-1}$, $T_\iota$ and $A_\iota$}{perhaps for $M_{\iota-1}$, $M_\iota$, $T_\iota$ and $A_\iota$}{compare the quotient on p.~638}
\Mis{230}{644}{$T_\iota=m_\iota T_{\iota-1}+l_\iota n_\iota T_{\iota-2}$}{$T_\iota=m_\iota T_{\iota-1}+l_{\iota-1}n_{\iota-1}T_{\iota-2}$}{compare the determinants above, where the last row brings in $l_{\iota-1}$ and $n_{\iota-1}$}
\Mis{231}{646}{$K_1$, $K_2$, $K_3$: two lines in braces without a line between them}{a fraction: the products of the $l$, $m$, $n$ over the products of $\zeta^{\frac12}$}{compare the text that follows}
\clearpage\Drop{edition}{0}{Text, sources and credits}\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Text, sources and credits}
\noindent This edition contains the first volume of \emph{The Collected Mathematical Papers of James Joseph Sylvester}, published by the Cambridge University Press in 1904. H.~F. Baker edited it. The volume holds sixty-eight papers of the years 1837 to 1853. Papers 44, 55 and 56 were published in French. They stand in English at their place in the volume, and the French originals follow after the last paper.

\Subhead{Reading the text}
\noindent The \Go{list-1}{contents} in front give the page of each paper. The numbers in the outer margin are the page numbers of the volume of 1904.  In Papers 44, 55 and 56 the margin numbers open the same page in the other language.\par\smallskip
\noindent The references, notes, sources and texts that H.~F. Baker added in 1904 are left out in this version, except the sources under the titles of the papers.\par

\Subhead{The printed text}
\noindent The spelling, the punctuation and the notation are those of the print, \Go{misprints}{misprints} included. Only the commas between the entries of determinants are left out in many places. The numbers of the formulas stand on the right; in the print they often stand on the left. The footnotes are counted through each paper; the print marks them with signs that begin anew on every page. Wide formulas are broken into lines, not made smaller. The eleven drawings are redrawn from the print and were laid over it for comparison. The publisher's device on the title page is left out.\par\smallskip
\noindent The whole text was read against the scan, page by page, and corrected in 2,822 places. Then the formulas were compared by program with a second machine reading of the scan, and the doubtful places were looked up; no wrong formula was found in this way. In a last test thirty-two errors were planted on sixteen pages drawn by lot. Two readers that did not know the places compared these pages with the scan. They found all thirty-two, and apart from them only commas in formulas, which are corrected. The readings were done by AI, and errors may remain. Consult the print where exact wording or notation matters.\par

\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent OpenAI GPT-5.6 Sol, working in Codex at reasoning effort ultra, transcribed the volume and translated the three French papers by August 2026. On 22~December 2026 Claude Opus 5.6 at effort extra high read the text against the scan and compiled the list of misprints. Claude Opus 5.6 at effort max compared the three translations with the French, drew the figures, compiled the notation guide and set the reader. On 28~December 2026 it compared the formulas, and Claude Opus 5.6 at effort high read the pages of the last test.\par\smallskip
\noindent The scan is that of the \href{https://archive.org/details/collectedmathem01sylvrich}{Internet Archive}. Editable sources are in the \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/editions/sylvester}{repository of the edition}. J.~J. Sylvester died in 1897. His papers are in the public domain in the European Union and in the United States. H.~F. Baker died in 1956. His additions, published in 1904, are in the public domain in the United States; in the European Union they are protected until the end of 2026. The editable source can be set without them. The project dedicates its rights in the transcription, translation, editing and typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The Hebrew letters come from the font Libertinus Serif; the file \texttt{hebrew.tex}, which holds their outlines, stays under the SIL Open Font License and is not covered by this dedication. This edition is published for educational, non-profit purposes. If you hold rights in this work and object to its publication here, please open an issue in the repository and we will take it down.\par\endgroup

\clearpage\endgroup
% ---- Volume II
\begingroup
% Volume II
\renewcommand{\Vol}{2}\renewcommand{\VolName}{II}
\renewcommand{\ContentsFoot}{\vskip 12pt\par\noindent{\sffamily\small\Go{cover}{Title}\hfill \Go{list-1}{1--14}\quad\Go{list-2}{15--28}\quad\Go{list-3}{29--41}\quad\Go{list-4}{42--53}\quad\Go{list-5}{54--65}\quad\Go{list-6}{66--75}\quad\Go{list-7}{76--86}\quad\Go{list-8}{87--98}\quad\Go{list-9}{99--110}\hfill\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}\hfill\thepage}\par}
% short names of the papers, for the header
\UnitName{en}{1}{1. On the Double Square Representation of Prime and Composite…}
\UnitName{en}{2}{2. A Probationary Lecture on Geometry, Delivered Before…}
\UnitName{en}{3}{3. Note on Sir John Wilson's Theorem}
\UnitName{en}{4}{4. On the Calculus of Forms, Otherwise the Theory of Invariants}
\UnitName{en}{5}{5. A Theorem on Determinants}
\UnitName{en}{6}{6. Note on a Point of Notation}
\UnitName{en}{7}{7. Note on the “Enumeration of the Contacts of Lines and Surfaces…}
\UnitName{en}{8}{8. Note on a Formula by Aid of which and of a Table of Single…}
\UnitName{en}{9}{9. On Some New Theorems in Arithmetic}
\UnitName{en}{10}{10. Note on Burman's Law for the Inversion of the Independent…}
\UnitName{en}{11}{11. On Differential Transformation and the Reversion of Serieses}
\UnitName{en}{12}{12. A Trifle on Projectiles}
\UnitName{en}{13}{13. Note on an Intuitive Proof of the Existence of Twenty-Seven…}
\UnitName{en}{14}{14. Letter on Professor Galbraith's Construction for the Range…}
\UnitName{en}{15}{15. Research on the Solutions in Positive or…}
\UnitName{en}{16}{16. On the Change of Systems of Independent Variables}
\UnitName{en}{17}{17. On a Discovery in the Partition of Numbers}
\UnitName{en}{18}{18. On the Partition of Numbers}
\UnitName{en}{19}{19. Note on a Formal Property of a Latent Integer}
\UnitName{en}{20}{20. Note on a Principle in the Theory of Numbers…}
\UnitName{en}{21}{21. Development of an Idea of Eisenstein}
\UnitName{en}{22}{22. Note on the Algebraical Theory of Derivative Points of Curves…}
\UnitName{en}{23}{23. Note on the Equation in Numbers of the First Degree between any…}
\UnitName{en}{24}{24. On the Problem of the Virgins, and the General Theory…}
\UnitName{en}{25}{25. On a Generalization of Poncelet's Theorems for the Linear…}
\UnitName{en}{26}{26. Outlines of Seven Lectures on the Partitions of Numbers}
\UnitName{en}{27}{27. Theory of Numbers}
\UnitName{en}{28}{28. Theory of Numbers}
\UnitName{en}{29}{29. Note on Certain Series That Occur…}
\UnitName{en}{30}{30. On the Function E(x)}
\UnitName{en}{31}{31. On Poncelet's Approximate Linear Valuation of Surd Forms}
\UnitName{en}{32}{32. Meditation on the Idea of Poncelet's Theorem}
\UnitName{en}{33}{33. Notes to the Meditation on Poncelet's Theorem, Including…}
\UnitName{en}{34}{34. On the Pressure of Earth on Revetment Walls}
\UnitName{en}{35}{35. On the Equation…}
\UnitName{en}{36}{36. On a Property of Prime Numbers Connected…}
\UnitName{en}{37}{37. Addition to the Note Published…}
\UnitName{en}{38}{38. Note on the Communications Made at…}
\UnitName{en}{39}{39. On the Involution of Straight Lines in Space…}
\UnitName{en}{40}{40. Note on the Involution of Six Lines in Space}
\UnitName{en}{41}{41. Note on the 27 Straight Lines of a Surface…}
\UnitName{en}{42}{42. Generalization of a Theorem of M. Cauchy's}
\UnitName{en}{43}{43. Addition to the Note Entitled “Generalization…}
\UnitName{en}{44}{44. Direct Proof of Lagrange's Theorem…}
\UnitName{en}{45}{45. Note on the Numbers of Bernoulli and Euler, and a New Theorem…}
\UnitName{en}{46}{46. Note on the Historical Origin of the Unsymmetrical Six-Valued…}
\UnitName{en}{47}{47. On a Problem in Tactic which Serves to Disclose the Existence…}
\UnitName{en}{48}{48. Concluding Paper on Tactic}
\UnitName{en}{49}{49. Remark on the Tactic of Nine Elements}
\UnitName{en}{50}{50. On a Generalization of a Theorem of Cauchy on Arrangements}
\UnitName{en}{51}{51. Note on a Direct Method of Obtaining the Expansion of the Sine…}
\UnitName{en}{52}{52. Note on Certain Definite Integrals}
\UnitName{en}{53}{53. On the Involution of Axes of Rotation}
\UnitName{en}{54}{54. Addition to the Proof of Lagrange's Theorem…}
\UnitName{en}{55}{55. On the Solution of the Linear Equation of Finite Differences…}
\UnitName{en}{56}{56. On a New Class of Differential Equations…}
\UnitName{en}{57}{57. Differential Equations. Addition to a Note…}
\UnitName{en}{58}{58. On the Integral of the General Equation in Differences}
\UnitName{en}{59}{59. On the Quantity and Centre of Gravity of Figures Given…}
\UnitName{en}{60}{60. On a Question of Compound Arrangement}
\UnitName{en}{61}{61. On a Theorem Relating to Polar Umbræ}
\UnitName{en}{62}{62. On the Degree and Weight of the Resultant of a Multipartite…}
\UnitName{en}{63}{63. Sequel to the Theorems Relating to “Canonic Roots” Given…}
\UnitName{en}{64}{64. Observations on the Method for Finding the Centre of Gravity…}
\UnitName{en}{65}{65. On the Centre of Gravity of a Truncated Triangular Pyramid…}
\UnitName{en}{66}{66. Note on a Theorem of the Integral Calculus}
\UnitName{en}{67}{67. Theorem on the Limit to the Number of Real…}
\UnitName{en}{68}{68. On an Extension of the Theory of Algebraic…}
\UnitName{en}{69}{69. On an Extension of the Theory of Algebraic…}
\UnitName{en}{70}{70. Addition to a Note in the Compte Rendu…}
\UnitName{en}{71}{71. Addition to the Note on an Extension…}
\UnitName{en}{72}{72. On the Theory of the Real and Imaginary Roots…}
\UnitName{en}{73}{73. Correction to the Note in the Comptes Rendus…}
\UnitName{en}{74}{74. Algebraical Researches, Containing a Disquisition on Newton's…}
\UnitName{en}{75}{75. On a Special Class of Questions on the Theory of Probabilities}
\UnitName{en}{76}{76. Note on the Necessary and Sufficient…}
\UnitName{en}{77}{77. Theorem of Arithmetic}
\UnitName{en}{78}{78. Correction and Proof of a Theorem…}
\UnitName{en}{79}{79. On Limits to the Number of Real Roots…}
\UnitName{en}{80}{80. Theorem of Elementary Algebra}
\UnitName{en}{81}{81. On Newton's Rule for the Discovery of Imaginary Roots…}
\UnitName{en}{82}{82. On a Theorem Concerning Discriminants}
\UnitName{en}{83}{83. On Lambert's Theorem for Elliptic Motion}
\UnitName{en}{84}{84. On an Elementary Proof and Generalization of Sir Isaac Newton's…}
\UnitName{en}{85}{85. Observations on an Article by M. Poulain}
\UnitName{en}{86}{86. On an Addition to Poinsot's Ellipsoidal Mode of Representing…}
\UnitName{en}{87}{87. Astronomical Prolusions: Commencing with an Instantaneous Proof…}
\UnitName{en}{88}{88. On an Improved Form of Statement of the New Rule…}
\UnitName{en}{89}{89. Note on the Periodical Changes of Orbit, under Certain…}
\UnitName{en}{90}{90. Supplemental Note on the Analogues in Space to the Cartesian…}
\UnitName{en}{91}{91. Note on a Memoria Technica for Delambre's, Commonly Called…}
\UnitName{en}{92}{92. Note on the Properties of the Test Operators which Occur…}
\UnitName{en}{93}{93. On the Motion of a Rigid Body Acted on by No External Forces}
\UnitName{en}{94}{94. On the Motion of a Rigid Body Moving Freely About a Fixed Point}
\UnitName{en}{95}{95. On the Multiplication of Partial Differential Operators}
\UnitName{en}{96}{96. Thoughts on Inverse Orthogonal Matrices, Simultaneous…}
\UnitName{en}{97}{97. On the Successive Involutes to a Circle}
\UnitName{en}{98}{98. Note on Successive Involutes to a Circle}
\UnitName{en}{99}{99. On Successive Involutes to Circles.—Second Note}
\UnitName{en}{100}{100. Presidential Address to Section ‘A’ of the British Association}
\UnitName{en}{101}{101. On Professor Christian Wiener's Stereoscopic Representation…}
\UnitName{en}{102}{102. On the Successive Involutes to a Circle}
\UnitName{en}{103}{103. Outline Trace of the Theory of Reducible Cyclodes, that is…}
\UnitName{en}{104}{104. The Story of an Equation in Differences of the Second Order}
\UnitName{en}{105}{105. Note on a New Continued Fraction Applicable to the Quadrature…}
\UnitName{en}{106}{106. On Two Remarkable Resultants Arising Out of the Theory…}
\UnitName{en}{107}{107. Note on the Theory of a Point in Partitions}
\UnitName{en}{108}{108. On an Elementary Proof of Sir Isaac Newton's Hitherto…}
\UnitName{en}{109}{109. On the Partition of an Even Number into Two Primes}
\UnitName{en}{110}{110. On the Theorem that an Arithmetical Progression which Contains…}
\UnitName{en}{A1}{Appendix: Notes to the Exeter Address}
\UnitName{en}{A2}{Appendix: On Kant's Doctrine of Space and Time}
\UnitName{fr}{5}{5. Théorème sur les déterminants}
\UnitName{fr}{15}{15. Recherches sur les solutions en nombres entiers…}
\UnitName{fr}{27}{27. Théorie des Nombres}
\UnitName{fr}{28}{28. Théorie des Nombres}
\UnitName{fr}{29}{29. Note sur certaines séries qui se présentent dans…}
\UnitName{fr}{30}{30. Sur la Fonction E(x)}
\UnitName{fr}{36}{36. Sur une propriété des Nombres Premiers qui se…}
\UnitName{fr}{37}{37. Addition à la Note insérée dans le précédent Compte…}
\UnitName{fr}{38}{38. Note relative aux Communications faites dans…}
\UnitName{fr}{39}{39. Sur l'involution des lignes droites dans l'Espace…}
\UnitName{fr}{40}{40. Note sur l'involution de six lignes dans l'Espace}
\UnitName{fr}{41}{41. Note sur les 27 droites d'une surface du 3e degré}
\UnitName{fr}{42}{42. Généralisation d'un Théorème de M. Cauchy}
\UnitName{fr}{43}{43. Addition à la Note intitulée: “Généralisation d'…}
\UnitName{fr}{44}{44. Démonstration directe du Théorème de Lagrange…}
\UnitName{fr}{54}{54. Addition à la démonstration du Théorème de Lagrange…}
\UnitName{fr}{56}{56. Sur une classe nouvelle d'équations différentielles…}
\UnitName{fr}{57}{57. Équations différentielles. Addition à une Note…}
\UnitName{fr}{67}{67. Théorème sur la limite du nombre des racines…}
\UnitName{fr}{68}{68. Sur une extension de la Théorie des équations…}
\UnitName{fr}{69}{69. Sur une extension de la Théorie des Résultants…}
\UnitName{fr}{70}{70. Addition à une Note insérée dans le Compte Rendu…}
\UnitName{fr}{71}{71. Addition à la Note sur une extension de la Théorie…}
\UnitName{fr}{72}{72. Sur la Théorie des racines réelles et imaginaires…}
\UnitName{fr}{73}{73. Correction de la Note insérée dans les Comptes…}
\UnitName{fr}{76}{76. Note sur les conditions nécessaires et suffisantes…}
\UnitName{fr}{77}{77. Théorème d'Arithmétique}
\UnitName{fr}{78}{78. Rectification et démonstration d'un Théorème…}
\UnitName{fr}{79}{79. Sur les limites du Nombre des racines réelles…}
\UnitName{fr}{80}{80. Théorème d'Algèbre élémentaire}
\UnitName{fr}{85}{85. Observations sur un Article de M. Poulain}
\UnitName{en}{PL}{Plates I and II}
\UnitName{fr}{Q}{French passages in the English papers}

\input{v2-figures}
\pagestyle{empty}\setcounter{footnote}{0}\setcounter{equation}{0}

\AtKey{cover}\BookmarkAt{cover}{-1}{Volume II, 1854--1873}
\noindent\Series{READING EDITION}\hfill{\sffamily\small\color{Sea}1854--1873}\par
\vspace*{13mm}
\noindent{\LARGE\color{Ink}James Joseph Sylvester}\par
\vskip 6mm
\noindent{\fontsize{29}{35}\selectfont\color{Ink}\raggedright Collected Mathematical Papers\par}
\vskip 5mm
\noindent{\Large\color{Ink}Volume II, 1854--1873}\par
\vskip 7mm\Rule\vskip 6mm
\noindent{\large One hundred and ten papers, among them the lectures on the partition of numbers, the proof of Newton's rule for imaginary roots, the calculus of forms, the involution of six lines in space, tactic, the motion of a rigid body, the successive involutes of the circle and the address at Exeter.\par}
\vskip 11mm
\begingroup
\newcommand{\ReadingChoice}[3]{\par\vskip 11pt\noindent
 \Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{21}{25}\selectfont #2}\kern 5pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 11pt\Rule}
\noindent\Series{READ THE TEXTS}\par\vskip 7pt\Rule
\ReadingChoice{en-1}{The papers in English}{AI-transcribed; thirty-one of them translated from the French by AI}
\ReadingChoice{fr-5}{The thirty-one French papers}{AI-transcribed original texts}
\endgroup
\vskip 10mm
\noindent\begin{minipage}[t]{.49\linewidth}
\Series{CONTENTS}\par\vskip 7pt
\large\raggedright
\Go{list-1}{Papers 1--14}\par\smallskip
\Go{list-2}{Papers 15--28}\par\smallskip
\Go{list-3}{Papers 29--41}\par\smallskip
\Go{list-4}{Papers 42--53}\par\smallskip
\Go{list-5}{Papers 54--65}\par\smallskip
\Go{list-6}{Papers 66--75}\par\smallskip
\Go{list-7}{Papers 76--86}\par\smallskip
\Go{list-8}{Papers 87--98}\par\smallskip
\Go{list-9}{Papers 99--110}\par\smallskip
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}
\Series{EDITORIAL APPENDIX}\par\vskip 7pt
\large\raggedright
\Go{glossary}{Glossary for the French papers}\par\smallskip
\Go{symbols}{Notation}\par\smallskip
\Go{misprints}{Misprints of the print}\par\smallskip
\Go{notes}{Notes}\par\smallskip
\Go{edition}{Text, sources and credits}\par
\end{minipage}\par
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small The numbers of the papers are those of the volume edited by H.~F. Baker in 1908. Select a title or a page number in the contents to open the paper.\par
\end{minipage}
\vskip 6mm\Rule\vskip 4mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\hfill{\sffamily\small\ToFront}\par
\clearpage

\Drop{list-1}{0}{Contents: 1--14}
\Banner{CONTENTS\quad / \quad 1}{Papers 1--14}
\THead

\URow{1}{1}{On the Double Square Representation of Prime and Composite Numbers}{\emph{York British Association Report}, (1844), Part \textsc{ii}. p. 2.}{1}{}
\URow{2}{2}{A Probationary Lecture on Geometry, Delivered Before the Gresham Committee and the Members of the Common Council of the City of London, 4 December, 1854}{}{2--9}{}
\URow{3}{3}{Note on Sir John Wilson's Theorem}{\emph{Cambridge and Dublin Mathematical Journal}, \textsc{ix}. (1854), pp. 84, 85.}{10}{}
\URow{4}{4}{On the Calculus of Forms, Otherwise the Theory of Invariants}{\emph{Cambridge and Dublin Mathematical Journal}, \textsc{ix}. (1854), pp. 85--103.}{11--27}{}
\URow{5}{5}{A Theorem on Determinants}{\emph{Nouvelles Annales de Mathématiques}, \textsc{xiii}. (1854), p. 305.}{28}{Théorème sur les déterminants}
\URow{6}{6}{Note on a Point of Notation}{\emph{Philosophical Magazine}, \textsc{vii}. (1854), pp. 50--51.}{29}{}
\URow{7}{7}{Note on the “Enumeration of the Contacts of Lines and Surfaces of the Second Order.”}{\emph{Philosophical Magazine}, \textsc{vii}. (1854), pp. 331--334.}{30--33}{}
\URow{8}{8}{Note on a Formula by Aid of which and of a Table of Single Entry the Continued Product of any Set of Numbers (or at Least a Given Constant Multiple Thereof) May be Effected by Additions and Subtractions Only Without the Use of Logarithms}{\emph{Philosophical Magazine}, \textsc{vii}. (1854), pp. 430--436.}{34--39}{}
\URow{9}{9}{On Some New Theorems in Arithmetic}{\emph{Philosophical Magazine}, \textsc{viii}. (1854), pp. 187--190.}{40--43}{}
\URow{10}{10}{Note on Burman's Law for the Inversion of the Independent Variable}{\emph{Philosophical Magazine}, \textsc{viii}. (1854), pp. 535--540.}{44--49}{}
\URow{11}{11}{On Differential Transformation and the Reversion of Serieses}{\emph{Proceedings of the Royal Society of London}, \textsc{vii}. (1856), pp. 219--223. Also \emph{Philosophical Magazine}, \textsc{ix}. (1855), pp. 391--394.}{50--54}{}
\URow{12}{12}{A Trifle on Projectiles}{\emph{Philosophical Magazine}, \textsc{xi}. (1856), pp. 450--453.}{55--58}{}
\URow{13}{13}{Note on an Intuitive Proof of the Existence of Twenty-Seven Conics of Closest Contact with a Curve of the Third Degree}{\emph{Philosophical Magazine}, \textsc{xi}. (1856), pp. 463, 464.}{59, 60}{}
\URow{14}{14}{Letter on Professor Galbraith's Construction for the Range of Projectiles}{\emph{Philosophical Magazine}, \textsc{xii}. (1856), pp. 112--114.}{61, 62}{}
\ContentsFoot\clearpage
\Drop{list-2}{0}{Contents: 15--28}
\Banner{CONTENTS\quad / \quad 2}{Papers 15--28}
\THead
\URow{15}{15}{Research on the Solutions in Positive or Negative Integers of the Homogeneous Cubic Equation in Three Variables}{\emph{Annali di Scienze Matematiche e Fisiche} (Tortolini), \textsc{vii}. (1856), pp. 398--400.}{63, 64}{Recherches sur les solutions en nombres entiers positifs ou négatifs de l'équation cubique homogène à trois variables}
\URow{16}{16}{On the Change of Systems of Independent Variables}{\emph{Quarterly Journal of Mathematics}, \textsc{i}. (1857), pp. 42--56, 126--134.}{65--85}{}
\URow{17}{17}{On a Discovery in the Partition of Numbers}{\emph{Quarterly Journal of Mathematics}, \textsc{i}. (1857), pp. 81--84.}{86--89}{}
\URow{18}{18}{On the Partition of Numbers}{\emph{Quarterly Journal of Mathematics}, \textsc{i}. (1857), pp. 141--152. \emph{Also printed, Tortolini's Annali di Matematiche}, \textsc{viii}. (1857), pp. 12--21.}{90--99}{}
\URow{19}{19}{Note on a Formal Property of a Latent Integer}{\emph{Quarterly Journal of Mathematics}, \textsc{i}. (1857), p. 185.}{100}{}
\URow{20}{20}{Note on a Principle in the Theory of Numbers and the Resolubility of any Number into the Sum of Four Squares}{\emph{Quarterly Journal of Mathematics}, \textsc{i}. (1857), pp. 196, 197.}{101, 102}{}
\URow{21}{21}{Development of an Idea of Eisenstein}{\emph{Quarterly Journal of Mathematics}, \textsc{i}. (1857), pp. 199--203.}{103--106}{}
\URow{22}{22}{Note on the Algebraical Theory of Derivative Points of Curves of the Third Degree}{\emph{Philosophical Magazine}, \textsc{xvi}. (1858), pp. 116--119.}{107--109}{}
\URow{23}{23}{Note on the Equation in Numbers of the First Degree between any Number of Variables with Positive Coefficients}{\emph{Philosophical Magazine}, \textsc{xvi}. (1858), 369--371.}{110--112}{}
\URow{24}{24}{On the Problem of the Virgins, and the General Theory of Compound Partition}{\emph{Philosophical Magazine}, \textsc{xvi}. (1858), pp. 371--376.}{113--117}{}
\URow{25}{25}{On a Generalization of Poncelet's Theorems for the Linear Representation of Quadratic Radicals}{\emph{Oxford British Association Report}, Pt. \textsc{ii}. (1860), p. 7.}{118}{}
\URow{26}{26}{Outlines of Seven Lectures on the Partitions of Numbers}{\emph{Proceedings of the London Mathematical Society}, \textsc{xxviii}. (1897), pp. 33--96.}{119--175}{}
\URow{27}{27}{Theory of Numbers}{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{l}. (1860), p. 367.}{176}{Théorie des Nombres}
\URow{28}{28}{Theory of Numbers}{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{l}. (1860), p. 489.}{177}{Théorie des Nombres}
\ContentsFoot\clearpage
\Drop{list-3}{0}{Contents: 29--41}
\Banner{CONTENTS\quad / \quad 3}{Papers 29--41}
\THead
\URow{29}{29}{Note on Certain Series That Occur in the Theory of Numbers}{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{l}. (1860), p. 650.}{178}{Note sur certaines séries qui se présentent dans la Théorie des Nombres}
\URow{30}{30}{On the Function \(E(x)\)}{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{l}. (1860), pp. 732--734.}{179, 180}{Sur la Fonction \(E(x)\)}
\URow{31}{31}{On Poncelet's Approximate Linear Valuation of Surd Forms}{\emph{Philosophical Magazine}, \textsc{xx}. (1860), pp. 203--222.}{181--199}{}
\URow{32}{32}{Meditation on the Idea of Poncelet's Theorem}{\emph{Philosophical Magazine}, \textsc{xx}. (1860), pp. 307--316.}{200--207}{}
\URow{33}{33}{Notes to the Meditation on Poncelet's Theorem, Including a Valuation of the Two New Definite Integrals \(\int_0^{\frac{\pi}{2}} \frac{\log \cos \phi \, d\phi}{\surd\{1 - b^2(\cos \phi)^2\}}\), \(\int_0^{\frac{\pi}{2}} \frac{\log[1 + \surd\{1 - b^2(\cos \phi)^2\}] d\phi}{\surd\{1 - b^2(\cos \phi)^2\}}\)}{\emph{Philosophical Magazine}, \textsc{xx}. (1860), pp. 525--533.}{208--214}{}
\URow{34}{34}{On the Pressure of Earth on Revetment Walls}{\emph{Philosophical Magazine}, \textsc{xx}. (1860), pp. 489--499.}{215--224}{}
\URow{35}{35}{On the Equation \(P(m)+E\left(\frac{m}{m-1}\right)P(m-1)+E\left(\frac{m}{m-2}\right)P(m-2)+\ldots+E(m)=m\frac{m+1}{2}.\)}{\emph{Quarterly Journal of Mathematics}, \textsc{iii}. (1860), pp. 186--190.}{225--228}{}
\URow{36}{36}{On a Property of Prime Numbers Connected with Fermat's Theorem}{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lii}. (1861), pp. 161--163.}{229--231}{Sur une propriété des Nombres Premiers qui se rattache au Théorème de Fermat}
\URow{37}{37}{Addition to the Note Published in the Previous Compte Rendu}{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lii}. (1861), pp. 212--214.}{232, 233}{Addition à la Note insérée dans le précédent Compte Rendu}
\URow{38}{38}{Note on the Communications Made at the Meetings of January 28 and February 4, 1861}{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lii}. (1861), pp. 307, 308.}{234, 235}{Note relative aux Communications faites dans les Séances des 28 Janvier et 4 Février 1861}
\URow{39}{39}{On the Involution of Straight Lines in Space Considered as Axes of Rotation}{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lii}. (1861), pp. 741--745.}{236--239}{Sur l'involution des lignes droites dans l'Espace considérées comme des Axes de Rotation}
\URow{40}{40}{Note on the Involution of Six Lines in Space}{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lii}. (1861), pp. 815--817.}{240, 241}{Note sur l'involution de six lignes dans l'Espace}
\URow{41}{41}{Note on the 27 Straight Lines of a Surface of the 3rd Degree}{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lii}. (1861), pp. 977--980.}{242--244}{Note sur les 27 droites d'une surface du \(3^{\text{e}}\) degré}
\ContentsFoot\clearpage
\Drop{list-4}{0}{Contents: 42--53}
\Banner{CONTENTS\quad / \quad 4}{Papers 42--53}
\THead
\URow{42}{42}{Generalization of a Theorem of M. Cauchy's}{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{liii}. (1861), pp. 644, 645.}{245, 246}{Généralisation d'un Théorème de M. Cauchy}
\URow{43}{43}{Addition to the Note Entitled “Generalization of a Theorem of M. Cauchy's,” and Published in the “Compte Rendu” for the Meeting of October 7 Last}{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{liii}. (1861), pp. 722--725.}{247--249}{Addition à la Note intitulée: “Généralisation d'un Théorème de M. Cauchy,” et insérée dans le “Compte Rendu” de la séance du 7 octobre dernier}
\URow{44}{44}{Direct Proof of Lagrange's Theorem on the Minimum Numerical Values of a Linear Function, with Integer Coefficients, of an Irrational Quantity}{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{liii}. (1861), pp. 1267--1272.}{250--253}{Démonstration directe du Théorème de Lagrange, sur les valeurs numériques minima d'une fonction linéaire à coefficients entiers d'une quantité irrationnelle}
\URow{45}{45}{Note on the Numbers of Bernoulli and Euler, and a New Theorem Concerning Prime Numbers}{\emph{Philosophical Magazine}, \textsc{xxi}. (1861), pp. 127--136.}{254--263}{}
\URow{46}{46}{Note on the Historical Origin of the Unsymmetrical Six-Valued Function of Six Letters}{\emph{Philosophical Magazine}, \textsc{xxi}. (1861), pp. 369--377.}{264--271}{}
\URow{47}{47}{On a Problem in Tactic which Serves to Disclose the Existence of a Four-Valued Function of Three Sets of Three Letters Each}{\emph{Philosophical Magazine}, \textsc{xxi}. (1861), pp. 515--520.}{272--276}{}
\URow{48}{48}{Concluding Paper on Tactic}{\emph{Philosophical Magazine}, \textsc{xxii}. (1861), pp. 45--54.}{277--285}{}
\URow{49}{49}{Remark on the Tactic of Nine Elements}{\emph{Philosophical Magazine}, \textsc{xxii}. (1861), pp. 144--147.}{286--289}{}
\URow{50}{50}{On a Generalization of a Theorem of Cauchy on Arrangements}{\emph{Philosophical Magazine}, \textsc{xxii}. (1861), pp. 378--382.}{290--293}{}
\URow{51}{51}{Note on a Direct Method of Obtaining the Expansion of the Sine or Cosine of Multiple Arcs in Terms of Powers of the Sines or Cosines of the Simple Arc by Means of De Moivre's Theorem}{\emph{Quarterly Journal of Mathematics}, \textsc{iv}. (1861), pp. 159--163.}{294--297}{}
\URow{52}{52}{Note on Certain Definite Integrals}{\emph{Quarterly Journal of Mathematics}, \textsc{iv}. (1861), pp. 319--324.}{298--303}{}
\URow{53}{53}{On the Involution of Axes of Rotation}{\emph{Manchester British Association Report} (1861), p. 12.}{304}{}
\ContentsFoot\clearpage
\Drop{list-5}{0}{Contents: 54--65}
\Banner{CONTENTS\quad / \quad 5}{Papers 54--65}
\THead
\URow{54}{54}{Addition to the Proof of Lagrange's Theorem on the Minima of a Linear Function, with Integer Coefficients, of an Irrational Quantity, Given at the Previous Meeting}{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{liv}. (1862), pp. 53--55.}{305, 306}{Addition à la démonstration du Théorème de Lagrange sur les minima d'une fonction linéaire à coefficients entiers d'une quantité irrationnelle, donnée dans la séance précédente}
\URow{55}{55}{On the Solution of the Linear Equation of Finite Differences in its Most General Form}{\emph{Cambridge British Association Report} (1862), p. 188.}{307}{}
\URow{56}{56}{On a New Class of Differential Equations and Equations in Finite Differences of an Integrable Form}{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{liv}. (1862), pp. 129--132.}{308--312}{Sur une classe nouvelle d'équations différentielles et d'équations aux différences finies d'une forme intégrable}
\URow{57}{57}{Differential Equations. Addition to a Note on a New Form of Integrable Differential Equations Published in the Compte Rendu of the Previous Meeting}{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{liv}. (1862), pp. 170--174.}{313--317}{Équations différentielles. Addition à une Note insérée dans le Compte Rendu de la séance précédente sur une forme nouvelle d'équations différentielles et intégrables}
\URow{58}{58}{On the Integral of the General Equation in Differences}{\emph{Philosophical Magazine}, \textsc{xxiv}. (1862), pp. 436--441.}{318--322}{}
\URow{59}{59}{On the Quantity and Centre of Gravity of Figures Given in Perspective, or Homography}{\emph{Newcastle-on-Tyne British Association Report} (1863), p. 2.}{323, 324}{}
\URow{60}{60}{On a Question of Compound Arrangement}{\emph{Proceedings of the Royal Society of London}, \textsc{xii}. (1862-3), pp. 561--563.}{325, 326}{}
\URow{61}{61}{On a Theorem Relating to Polar Umbræ}{\emph{Proceedings of the Royal Society of London}, \textsc{xii}. (1862-3), pp. 563--565.}{327, 328}{}
\URow{62}{62}{On the Degree and Weight of the Resultant of a Multipartite System of Equations}{\emph{Proceedings of the Royal Society of London}, \textsc{xii}. (1862-3), pp. 674--676.}{329, 330}{}
\URow{63}{63}{Sequel to the Theorems Relating to “Canonic Roots” Given in the March Number of This Magazine}{\emph{Philosophical Magazine}, \textsc{xxv}. (1863), pp. 453--460.}{331--337}{}
\URow{64}{64}{Observations on the Method for Finding the Centre of Gravity of a Quadrilateral Given in the Present Number of the Journal}{\emph{Quarterly Journal of Mathematics}, \textsc{vi}. (1863), pp. 130--133.}{338--341}{}
\URow{65}{65}{On the Centre of Gravity of a Truncated Triangular Pyramid, and on the Principles of Barycentric Perspective}{\emph{Philosophical Magazine}, \textsc{xxvi}. (1863), pp. 167--183.}{342--357}{}
\ContentsFoot\clearpage
\Drop{list-6}{0}{Contents: 66--75}
\Banner{CONTENTS\quad / \quad 6}{Papers 66--75}
\THead
\URow{66}{66}{Note on a Theorem of the Integral Calculus}{\emph{Philosophical Magazine}, \textsc{xxvi}. (1863), pp. 293, 294.}{358, 359}{}
\URow{67}{67}{Theorem on the Limit to the Number of Real Roots of a Class of Algebraic Equations}{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lviii}. (1864), pp. 494, 495.}{360}{Théorème sur la limite du nombre des racines réelles d'une classe d'équations algébriques}
\URow{68}{68}{On an Extension of the Theory of Algebraic Equations}{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lviii}. (1864), pp. 689--691.}{361, 362}{Sur une extension de la Théorie des équations algébriques}
\URow{69}{69}{On an Extension of the Theory of Algebraic Resultants}{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lviii}. (1864), pp. 1074--1079.}{363--367}{Sur une extension de la Théorie des Résultants algébriques}
\URow{70}{70}{Addition to a Note in the \emph{Compte Rendu} of the Previous Meeting}{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lviii}. (1864), p. 1130.}{368}{Addition à une Note insérée dans le Compte Rendu de la Séance précédente}
\URow{71}{71}{Addition to the Note on an Extension of the Theory of Algebraic Resultants}{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lviii}. (1864), pp. 1178--1180.}{369, 370}{Addition à la Note sur une extension de la Théorie des Résultants algébriques}
\URow{72}{72}{On the Theory of the Real and Imaginary Roots of Equations of the Fifth Degree}{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lix}. (1864), pp. 749--753.}{371--374}{Sur la Théorie des racines réelles et imaginaires des équations du cinquième degré}
\URow{73}{73}{Correction to the Note in the \emph{Comptes Rendus} for the Meeting of November 7}{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lix}. (1864), pp. 944, 945.}{375}{Correction de la Note insérée dans les Comptes Rendus pour la séance du 7 Novembre}
\URow{74}{74}{Algebraical Researches, Containing a Disquisition on Newton's Rule for the Discovery of Imaginary Roots, and an Allied Rule Applicable to a Particular Class of Equations, Together with a Complete Invariantive Determination of the Character of the Roots of the General Equation of the Fifth Degree, \&c.}{\emph{Philosophical Transactions of the Royal Society of London}, \textsc{cliv}. (1864), pp. 579--666.}{376--479}{}
\URow{75}{75}{On a Special Class of Questions on the Theory of Probabilities}{\emph{Birmingham British Association Report} (1865), p. 8.}{480, 481}{}
\ContentsFoot\clearpage
\Drop{list-7}{0}{Contents: 76--86}
\Banner{CONTENTS\quad / \quad 7}{Papers 76--86}
\THead
\URow{76}{76}{Note on the Necessary and Sufficient Conditions for Distinguishing the Case in Which All the Roots of an Equation of the Fifth Degree Are Real}{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lx}. (1865), pp. 759--761.}{482, 483}{Note sur les conditions nécessaires et suffisantes pour distinguer le cas quand toutes les racines d'une équation du cinquième degré sont réelles}
\URow{77}{77}{Theorem of Arithmetic}{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lx}. (1865), pp. 1011--1012.}{484}{Théorème d'Arithmétique}
\URow{78}{78}{Correction and Proof of a Theorem of Arithmetic Given in the Compte Rendu of May 15}{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lx}. (1865), pp. 1121--1125.}{485--488}{Rectification et démonstration d'un Théorème d'Arithmétique donné dans le Compte Rendu du 15 mai}
\URow{79}{79}{On Limits to the Number of Real Roots of Algebraic Equations}{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lx}. (1865), pp. 1261--1263.}{489, 490}{Sur les limites du Nombre des racines réelles des équations algébriques}
\URow{80}{80}{Theorem of Elementary Algebra}{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lxi}. (1865), pp. 282--283.}{491, 492}{Théorème d'Algèbre élémentaire}
\URow{81}{81}{On Newton's Rule for the Discovery of Imaginary Roots of Equations}{\emph{Proceedings of the Royal Society of London}, \textsc{xiv}. (1865), pp. 268--270.}{493, 494}{}
\URow{82}{82}{On a Theorem Concerning Discriminants}{\emph{Proceedings of the Royal Society of London}, \textsc{xiv}. (1865), pp. 336--337.}{495}{}
\URow{83}{83}{On Lambert's Theorem for Elliptic Motion}{\emph{Monthly Notices of the Royal Astronomical Society}, \textsc{xxvi}. (1865), pp. 27--29.}{496, 497}{}
\URow{84}{84}{On an Elementary Proof and Generalization of Sir Isaac Newton's Hitherto Undemonstrated Rule for the Discovery of Imaginary Roots}{Syllabus of Lecture delivered at King's College, London, June 28, 1865. \emph{Proceedings of the London Mathematical Society}, \textsc{i}. (1865--1866), pp. 1--16.}{498--513}{}
\URow{85}{85}{Observations on an Article by M. Poulain}{\emph{Les Mondes}, \textsc{xi}. (1866), pp. 435--437.}{514--516}{Observations sur un Article de M. Poulain}
\URow{86}{86}{On an Addition to Poinsot's Ellipsoidal Mode of Representing the Motion of a Rigid Body Turning Freely Round a Fixed Point, Whereby the Time May be Made to Register Itself Mechanically}{\emph{Proceedings of the London Mathematical Society}, \textsc{i}. (1866), No. \textsc{vi}.}{517, 518}{}
\ContentsFoot\clearpage
\Drop{list-8}{0}{Contents: 87--98}
\Banner{CONTENTS\quad / \quad 8}{Papers 87--98}
\THead
\URow{87}{87}{Astronomical Prolusions: Commencing with an Instantaneous Proof of Lambert's and Euler's Theorems, and Modulating Through a Construction of the Orbit of a Heavenly Body from Two Heliocentric Distances, the Subtended Chord, and the Periodic Time, and the Focal Theory of Cartesian Ovals, into a Discussion of Motion in a Circle and its Relation to Planetary Motion}{\emph{Philosophical Magazine}, \textsc{xxxi}. (1866), pp. 52--76.}{519--541}{}
\URow{88}{88}{On an Improved Form of Statement of the New Rule for the Separation of the Roots of an Algebraical Equation, with a Postscript Containing a New Theorem}{\emph{Philosophical Magazine}, \textsc{xxxi}. (1866), pp. 214--218.}{542--546}{}
\URow{89}{89}{Note on the Periodical Changes of Orbit, under Certain Circumstances, of a Particle Acted on by a Central Force, and on Vectorial Coordinates, etc., Together with a New Theory of the Analogues to the Cartesian Ovals in Space, Being a Sequel to “Astronomical Prolusions.”}{\emph{Philosophical Magazine}, \textsc{xxxi}. (1866), pp. 287--300.}{547--558}{}
\URow{90}{90}{Supplemental Note on the Analogues in Space to the Cartesian Ovals in Plano}{\emph{Philosophical Magazine}, \textsc{xxxi}. (1866), pp. 380--385.}{559--563}{}
\URow{91}{91}{Note on a Memoria Technica for Delambre's, Commonly Called Gauss's, Theorems}{\emph{Philosophical Magazine}, \textsc{xxxii}. (1866), pp. 436--438.}{564--566}{}
\URow{92}{92}{Note on the Properties of the Test Operators which Occur in the Calculus of Invariants, Their Derivatives, Analogues, and Laws of Combination; with an Incidental Application to the Development in a Maclaurinian Series of any Power of the Logarithm of an Augmented Variable}{\emph{Philosophical Magazine}, \textsc{xxxii}. (1866), pp. 461--472.}{567--576}{}
\URow{93}{93}{On the Motion of a Rigid Body Acted on by No External Forces}{\emph{Philosophical Transactions of the Royal Society of London}, \textsc{clvi}. (1866), pp. 757--780. Cf. p. 602.}{577--601}{}
\URow{94}{94}{On the Motion of a Rigid Body Moving Freely About a Fixed Point}{\emph{Philosophical Proceedings of the Royal Society of London}, \textsc{xv}. (1866--1867), pp. 139--144. Cf. p. 577.}{602--607}{}
\URow{95}{95}{On the Multiplication of Partial Differential Operators}{\emph{Philosophical Magazine}, \textsc{xxxiii}. (1867), pp. 48--55.}{608--614}{}
\URow{96}{96}{Thoughts on Inverse Orthogonal Matrices, Simultaneous Sign-Successions, and Tessellated Pavements in Two or More Colours, with Applications to Newton's Rule, Ornamental Tile-Work, and the Theory of Numbers}{\emph{Philosophical Magazine}, \textsc{xxxiv}. (1867), pp. 461--475.}{615--628}{}
\URow{97}{97}{On the Successive Involutes to a Circle}{\emph{Norwich British Association Report} (1868), pp. 10, 11.}{629}{}
\URow{98}{98}{Note on Successive Involutes to a Circle}{\emph{Philosophical Magazine}, \textsc{xxxvi}. (1868), pp. 295--306.}{630--640}{}
\ContentsFoot\clearpage
\Drop{list-9}{0}{Contents: 99--110}
\Banner{CONTENTS\quad / \quad 9}{Papers 99--110}
\THead
\URow{99}{99}{On Successive Involutes to Circles.---Second Note}{\emph{Philosophical Magazine}, \textsc{xxxvi}. (1868), pp. 459--466.}{641--649}{}
\URow{100}{100}{Presidential Address to Section ‘A’ of the British Association}{\emph{Exeter British Association Report} (1869), pp. 1--9.}{650--661}{}
\URow{101}{101}{On Professor Christian Wiener's Stereoscopic Representation of the Cubic Eikosi-Heptagram}{\emph{Exeter British Association Report} (1869), p. 15.}{662}{}
\URow{102}{102}{On the Successive Involutes to a Circle}{\emph{Exeter British Association Report} (1869), p. 15.}{662}{}
\URow{103}{103}{Outline Trace of the Theory of Reducible Cyclodes, that is a Particular Family of Successive Involutes to a Circle whose Determination Depends on the Solution of an Algebraico-Diophantine Equation, and of the Number and Classification of the Forms of Such Family for any Given Order of Succession}{\emph{Proceedings of the London Mathematical Society}, \textsc{ii}. (1869), pp. 137--160.}{663--688}{}
\URow{104}{104}{The Story of an Equation in Differences of the Second Order}{\emph{Philosophical Magazine}, \textsc{xxxvii}. (1869), pp. 225--227.}{689, 690}{}
\URow{105}{105}{Note on a New Continued Fraction Applicable to the Quadrature of the Circle}{\emph{Philosophical Magazine}, \textsc{xxxvii}. (1869), pp. 373--375.}{691--693}{}
\URow{106}{106}{On Two Remarkable Resultants Arising Out of the Theory of Rectifiable Compound Logarithmic Waves}{\emph{Philosophical Magazine}, \textsc{xxxvii}. (1869), pp. 375--382.}{694--700}{}
\URow{107}{107}{Note on the Theory of a Point in Partitions}{\emph{Edinburgh British Association Report} (1871), pp. 23--25.}{701--703}{}
\URow{108}{108}{On an Elementary Proof of Sir Isaac Newton's Hitherto Undemonstrated Rule, Given in the Arithmetica Universalis, for the Discovery of Imaginary Roots in Algebraical Equations}{\emph{Transactions of the Royal Irish Academy}, \textsc{xxiv}. (1871), pp. 247--252.}{704--708}{}
\URow{109}{109}{On the Partition of an Even Number into Two Primes}{\emph{Proceedings of the London Mathematical Society}, \textsc{iv}. (1871--73), pp. 4--6.}{709--711}{}
\URow{110}{110}{On the Theorem that an Arithmetical Progression which Contains More than One, Contains an Infinite Number of Prime Numbers}{\emph{Proceedings of the London Mathematical Society}, \textsc{iv}. (1871--73), pp. 7, 8.}{712, 713}{}
\URow{A1}{}{Appendix. Additional Notes to Professor Sylvester's Exeter British Association Address}{}{714--719}{}
\URow{A2}{}{On the Incorrect Description of Kant's Doctrine of Space and Time Common in English Writers}{}{719--731}{}
\URow{PL}{}{Plates I and II}{}{}{}
\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\EnterLanguage{en}{fr}{English}{French original}
\BookmarkAt{en-1}{0}{The papers in English}
% The Collected Mathematical Papers of James Joseph Sylvester, Volume II (Cambridge, 1908). The papers in English; those that he wrote in French stand here in an AI translation.
% AI transcription from the page photographs: read by Claude Opus 5.6 at effort low and, independently, by Claude Sonnet 5.6 at effort low; every difference decided on
% the photographs; the misprints checked by Claude Opus 5.6 at effort high; assembled and checked by Claude Opus 5.6 at effort max, 28 December 2026. CC0 1.0.
% The French papers: AI translation by OpenAI GPT-6.2 Sol at reasoning effort max, 28 December 2026, read beside the original by Claude Opus 5.6 at effort medium.
% The formulas are carried over from the original by program.
\selectlanguage{english}\frenchspacing

\UnitStart{1}{PAPER 1}{1. On the Double Square Representation of Prime and Composite Numbers}
\NFolio{S2}{1}\PaperTitle{On the Double Square Representation of Prime and Composite Numbers}
\SourceLine{\emph{York British Association Report}, (1844), Part \textsc{ii}. p. 2.}
“\textsc{The} author first alluded to what had been done by the French mathematicians; and then pointed out the manner in which he thought numbers might be conceived to be composed of squares; and concluded by mentioning some of the advantages which might be expected from this mode of considering them.”

\UnitStart{2}{PAPER 2}{2. A Probationary Lecture on Geometry, Delivered Before the Gresham Committee and the Members of the Common Council of the City of London, 4 December, 1854}
\NFolio{S2}{2}\PaperTitle{A Probationary Lecture on Geometry, Delivered Before the Gresham Committee and the Members of the Common Council of the City of London, 4 December, 1854}
\vskip4pt\nobreak
\Center{\textsc{}}
\Head{PREFACE.}
To account for the manifold short-comings of the annexed Lecture, it may be excusable and is indeed needful to state the circumstances under which it was written and delivered.

The Author having declared himself a Candidate for the vacant Professorship of Geometry in Gresham College, received a notice of little more than eight and forty hours, that he would be required to deliver a Probationary Lecture on Monday the 4th inst., before the Trustees on the City side of the Gresham Trust.

Matters of pressing importance happening at that moment to absorb his whole attention, he addressed a letter to the Secretary of the Trust, containing an urgent request that he might have the delay of a week for preparation; but his application having been sent too late in the day to obtain a reply, the Author deemed it his duty (not knowing how far his absence might derange the intended proceedings, of the precise nature of which he was unaware) to arm himself with a lecture of some kind, and for better or for worse, to appear to his summons at the appointed place and time. Accordingly, under the necessity of the case, the following pages were commenced and finished at a single sitting of a few hours' duration; the Author being so pressed for time that he had not even enough of it at his disposal to write out a fair copy of the manuscript.

The Lecture, with unimportant exceptions, such as the insertion of the closing paragraph (which was felt but not spoken), the occasional retrenchment of an exuberant expression, or the toning down of an over-florid passage, is printed as it was composed and delivered.

It must not be regarded as a criterion of what the Author could produce, with sufficient leisure, and the usual aids to reflection and research at his command, and still less as a specimen of the kind of lecture which he would consider adapted to a professorial course; but as the hasty outpouring of some of the thoughts lying at the threshold of the subject, and happening at the moment of composition to be most present to his mind. However, with all its imperfections on its head, the Author has deemed that he would be wanting in \NFolio{S2}{3}proper deference to his judges, especially to such of them as were unable to attend in their places on the day of probation, were he to fail to afford them an opportunity of considering it in print. The views put forth and the opinions expressed are, at all events, the result of the Author's own reflections and of the questioning of his own mind, and not of a foray upon the works of the standard writers on the subject.

If his example in printing his Lecture should be followed by any of the numerous body of gentlemen who lectured after him, he will have much gratification in feeling that he has been instrumental in causing the public to participate in the pleasure which he derived from the many excellent discourses which were pronounced on the occasion referred to, and which he hopes to experience again, in listening to the corps of gentlemen from the country, who remain to bring up the reserve of the little army of probationers, on the field day appointed for the 11th instant. He can say unaffectedly and knows that this opinion was shared by many of his fellow-listeners, that the marked variety in the views and manner of treatment adopted by the several lecturers following one another in rapid succession on the same subject, rendered the \emph{concours}, held under the auspices of the Committee and in the presence of the Common Council of the City of London, on the 4th instant, in Gresham Hall, one of the most interesting exhibitions of character and mental differences at which he had ever the good fortune to be present; one, he believes, of most uncommon occurrence, if not altogether unprecedented and unique in this country.

The free and obviously improvised review of his opinions, to which each lecturer was subjected in turn at the hands of those who came after him, threw additional life and spirit into the scene. With scarcely an exception, these light arrows of criticism were untipped with venom and passed sportively to their destination, striking without wounding, or glanced harmlessly off from the impervious shield of good humour interposed to receive them. The usual right of reply under attack must, it is presumed, in this instance be reserved until a fresh vacancy occurs and the same parties re-assemble in the college\Fn{The Author will only so far forestall the arrival of the period (\emph{quod longum absit!}) above alluded to, by protesting against the abuse of the word “practical” as employed by an ingenious lecturer who succeeded him at the desk. \NPar To discourse fluently on things of practice is no sufficient evidence in itself of the possession of a practical mind. The first rule of practice is to do all things at the right time and in their proper places, to proportion the means to the ends and the ends to the means, above all to know what is possible, and to confine one's endeavours within the limits of the feasible. \NPar The Author allows and has habitually acted on the principle that for the purpose of \emph{illustrating} lectures on geometry or any other abstract science, the lecturer should lay his hands on the plough, the loom, the forge, the workshop, the mine, the sea, the stars, all things on earth or under heaven, which may help to arouse the attention or interest the imagination of his auditors. But to profess to make the mere applications of a science such as geometry, the staple of the matter to be taught within the walls of the college by the Gresham Lecturer, to undertake to comprise within a course of geometrical lectures systematic \emph{instruction} in mechanics, astronomy and navigation, descriptive geometry, engineering and drawing, the method of interpolation, the theory of toothed wheels, the two kinds of perspective, machinery, mapping, the art of ship-building, rules for cutting the best form of screws, and for enabling the citizens of London to qualify themselves for being their own land-surveyors, is a suggestion which, with all due deference to its propounder, the author regards as one of the wildest and most visionary which ever entered into the mind or issued from the lips of a practical man. \NPar A long life would not suffice to exhaust the circle of the applications of geometry. Sir Thomas Gresham, a true philosopher and man of practical wisdom, ordained that courses of lectures should be delivered on his Foundation, not upon the applications of the sciences but upon the sciences themselves; well knowing that he who has mastered the principles of a science will be capable of making for himself, whenever required, those specific applications of them, which the peculiar circumstances of his calling or his opportunities in life may render advisable, and that he who has surprised the citadel will have no difficulty in carrying the outworks. \NPar In writing with reluctance and under a sense of duty, the above remarks, the author begs most distinctly to disclaim the intention of leading it to be inferred that he considers the statement of opposite views as constituting the slightest ground of disqualification in the candidate who gave expression to them. He cannot but surmise that they were hazarded under the exigency of the occasion and in the absence of sufficient time for mature reflection. It has appeared to him however to be not the less necessary on that account, seeing that they were put forth with considerable plausibility, and chime in with some confused notions of what is really useful and practical, which are too prevalent at the present day, and would if carried out be fatal to the cause of sound education, to express his own dissent from them, and to meet them with an immediate refutation. He would be doing pain to his feelings were he not to add that he entertains a high respect for the abilities of the gentleman whose opinions he has felt himself under the necessity of controverting, and that he considers him to occupy a place amongst the foremost rank of those whose election by the Committee would be received with satisfaction by the Public.}.

\NFolio{S2}{4}The Author fully agrees with the sentiment expressed by one of the candidates, and emphatically assented to by several members of the Committee, a sentiment which he confidently anticipates will be found to actuate the whole honourable body of the electors, in the decision about to be pronounced by them, in the double and each so sacred character, of Trustees and Judges, which is, that without regard to any other claim than that of capacity and desert, the worthiest candidate may be the one preferred. With his whole heart he is ready to exclaim,

\Center{\textsc{Detur Digniori.}}
\Head{LECTURE.}
\textsc{Mr Chairman and Gentlemen of the Gresham Committee}\Fn{In the place of the Lord Mayor, who was unavoidably absent, Mr Deputy Holt presided.},

In compliance with your requisition, although upon a very brief and unexpected notice, I have felt it my duty not to shrink from appearing before you this day to deliver a lecture upon the science, of which the chair now stands vacant in Gresham College. A consciousness of want of sufficient opportunity for preparation on my part, and a consideration of the wearisome and laborious duty which you, Gentlemen, have undertaken to perform in listening to a succession of lecturers on the same subject, conspire to impress upon me the importance of condensation and brevity.

I do not propose to tax your patience by entering upon any elaborate discussion of the principles of geometry, its history, its methods, or its applications.

It would be a vain endeavour to seek to convey within the limits of a single lecture any adequate notion of the scope of a science which has engaged the attention and grown up amidst the accumulated labours and meditations of the greatest minds and most profound thinkers of ancient and modern times, which, for the last two or three thousand years, has pursued an almost unbroken course of development and progression, and, still flourishing in all the vigour and freshness of early youth, bids fair to furnish occupation to the reasoning and inventive faculties of mankind for ages yet to come.

I conceive that the purpose for which I have been summoned before you will be best attained and our time most profitably employed, if I confine myself to the suggestion of a \NFolio{S2}{5}few general ideas, which will admit of being rendered easily intelligible to any sensible man who, without having made geometry his special study, may be disposed to form some conception of the nature of its subject-matter and the relation which it bears to the other mathematical sciences.

There are three ruling ideas, three so to say, spheres of thought, which pervade the whole body of mathematical science, to some one or other of which, or to two or all of them combined, every mathematical truth admits of being referred; these are the three cardinal notions, of Number, Space and Order\Fn{The subject-matter of the notion of abstract order or arrangement is undoubtedly time; thus number, space and time may be said to be the three mathematical categories giving birth to three pure mathematical theories, viz.: arithmetic, the most abstract of all, next tactic or the doctrine of aggregation, and finally geometry, or topic. Each of these again has a double aspect and admits of being pursued in a descriptive and in a quantitative direction.}.

Arithmetic has for its object the properties of number in the abstract. In algebra, viewed as a science of operations, order is the predominating idea. The business of geometry is with the evolution of the properties and relations of Space, or of bodies viewed as existing in space; it is true that the ideas of quantity and order enter largely into the developments of the science, but its proper purpose and foundation, that which confers upon it its distinctive name and character, is the contemplation of the properties of space or of the relations of the parts of space to one another, and only through this, or the equivalent notion of infinite extension, can any approach be made to a just appreciation of its objects.

It is the province of the metaphysician to inquire into the nature of space as it exists in itself, or with relation to the human mind. The less aspiring but more satisfactory business of the geometer is to deal with space as an objective reality, and to view it in its relation to matter, and as the substratum or the condition necessary to the existence of our conception of form.

The first property which strikes the mind in dwelling upon the idea of space is its infinitude, its capacity of boundless extension. If we stretch our thoughts to the very verge of the universe we are still unable to conceive space as come to an end and are constrained to admit the existence of further space beyond.

We may next contemplate space with reference to its modes of extension. We frequently hear of space having three dimensions; that there exist subordinate forms of space in which one or more of these dimensions are wanting; we are all familiar with such forms of speech, with the ideas attaching to the terms solidity, surface, linear magnitude or direction; let us inquire how the notions which they convey may be conceived to arise.

If we imagine a solid figure indefinitely expanded and extended in all directions, we fall back upon the idea of infinite space. If this space be conceived to be subjected to an ideal separation into two parts, distinct but contiguous, the boundary of each such part will give rise to the notion of a superficies, which may be conceived as co-extensive with the space from which it is derived, and like it, infinite in extent. A continuation of this process, that is to say, the dichotomy of superficies in its turn into distinct contiguous parts, gives birth to the notion of an infinite line; a surface limits space, a line limits a surface, and is thus a limitation upon a limitation; now again, conceive a line to separate into two parts and we arrive at the notion of a point, the lowest term in the scale of geometrical being; for here our analysis comes to an end; we have arrived at a limitation of the third order and can go no further; the point admits of no division. Thus it is we become able to attach a distinct meaning to the well known axiom or definition of the old geometers, \NFolio{S2}{6}that “a point is that which hath no parts.” Three several times, as we have seen, the process of division, of dual separation may be applied; but we come at last to that which has no parts, and which consequently, or rather by the very force of the term, is insusceptible of further division.

To say that every solid has length, breadth and depth, and therefore that space has three dimensions, is to convey a very inadequate explanation of the fact to be accounted for; for if we consider a spherical or any other body bounded by a continuous surface without angles or edges, we see nothing to indicate the existence in it of three or any other specific number of directions of measurement; it is true that through the idea of quantity, we may compare any solid whatever with a cube of equal magnitude, which of course will possess three definite directions or dimensions of linear admeasurement; but this is at best a very indirect and imperfect mode of arriving at the notion of the property in question, the property of three-foldness, inherent as a quality in the conception of space under the most general and absolute point of view.

Having thus acquired a notion of surfaces and lines in general, it becomes important to limit our attention in the first instance to the study of the simplest forms of each, and here our intuitions evolved by the latent force of early and unremitting observation, experience and induction, present our minds with the plane and sphere, as the elementary forms of surface, and the right line and circle as the corresponding simplest forms of lines.

A plane surface should be always conceived for the purposes of the geometer as extending out indefinitely in all directions; it consists of parts capable of exact superposition each over every other, so that if two portions of a plane be supposed to be brought together they cannot contain a closed hollow between them. A plane may be folded down over itself, and if two planes coincide in three points, they must coincide throughout their whole infinite extent.

Different as a sphere and a plane surface may at first sight appear to be, they possess many properties in common; the most striking difference between them, but which turns out to be comparatively unimportant under a mathematical point of view, consists in the circumstance of the plane being free and unlimited in extent, whereas a sphere is a closed and bounded surface; but in the property of the parts of either being similar \emph{inter se}, and capable of superposition upon one another, there is a perfect resemblance between the sphere and the plane. Nor is it at all necessary to consider the sphere as a result of the idea of the circle, or to define it as Euclid does, as produced by the revolution of a circle about its diameter; we may even form a complete notion of a sphere by regarding it as a simple whole without any express reference to a centre or radii, as a surface containing a solid figure and capable of moving in its own place, without encroaching upon the neighbouring parts of space exterior to itself.

As the plane and sphere are the simplest of all surfaces, so the right line and circle are the simplest of all lines. The right line and circle, like the plane and sphere, are each moveable in their own place, that is, they admit of their parts being shifted upon one another without any absolute change of place in the entire line. There is only one other line in nature, namely the screw line (well known as the helix or Archimedes' screw), which possesses this property of self-similarity, which is the final reason why all the simple mechanical powers exhibit only three sorts of motion, namely, rectilinear, circular, and helical; thus in the lever and toothed wheels circular motion is exemplified; in the pulley and inclined plane, rectilinear motion; and finally helical motion in the screw, such as is used in an ordinary press. I need hardly add that it is the screw of Archimedes which has lent a new power to steam navigation, and which imparts to the rifled barrel its sure and deadly aim.

\NFolio{S2}{7}The foundation of the ancient (indeed it may be said of all) geometry is laid in the contemplation of the properties of figures, capable of being drawn upon a plane, and especially of the simplest of these, namely, the right line and circle.

From the time of Thales, who flourished about 600 years before the birth of Christ, and is reputed to have been the first to bring geometry from the land of the Pharaohs to find a more genial home in Greece, down to the time of Plato, two centuries later, the attention of geometers appears to have been almost exclusively confined to the study of the properties of these simple species of form, and as derived from them, of the sphere and solid figures bounded by plane faces.

The discovery of the conic sections, attributed to Plato, first threw open the higher species of form to the contemplation of geometers\Fn{Here the Lecturer with the aid of a model showed how the different species of plane conics may be obtained from the dissection of a solid cone.}. But for this discovery, which was probably regarded in Plato's time and long after him, as the unprofitable amusement of a speculative brain, the whole course of practical philosophy at the present day, of the science of astronomy, of the theory of projectiles, of the art of navigation, might have run in a different channel; and the greatest discovery that has ever been made in the history of the world, the law of universal gravitation, with its innumerable direct and indirect consequences and applications to every department of human research and industry, might never to this hour have been elicited.

This law, as you are aware, is deduced from the motions of the heavenly bodies in their orbits; no correct system of physical astronomy, no knowledge of the forces binding together the distant parts of the universe was possible, until the form of their orbits had been correctly ascertained by observation.

It is to Kepler, Newton's precursor, that we are indebted for this important information. He it was who discovered that the motion of a planet is not circular nor derived from any combination of circular movements, as was previously supposed to be the case, from a perfection idly supposed to be inherent in that figure, which rendered it alone worthy to image the movements of the heavenly bodies. Kepler discovered that the true form of a planet's orbit is that of an oval perspective projection of a circle, familiar to the geometricians of the Platonic school under the name of an elliptic section of the cone; such also is the general form of the orbits of the moon, of the satellites to the other planets, and in a word of all the bodies in nature revolving about centres of force, subject only to deviations of more or less consequence, arising from disturbing forces for which geometry is perfectly able to account. Thus (as I have said) it was, that the way was laid open to the discovery of this great secret of nature. Little could Plato himself have imagined, when, indulging his instinctive love of the true and beautiful for their own sakes, he entered upon these refined speculations and revelled in a world of his own creation, that he was writing the grammar of the language in which it would be demonstrated in after ages that the pages of the universe are written.

As Plato and Pythagoras before him, the two greatest philosophers of ancient times, have stamped their names upon, and indissolubly associated their memories with the history of the geometry of their period, so the new geometry which has arisen in later days, and achieved still higher triumphs than its elder-born sister, may be said to have taken its origin in the methods invented by Descartes and Pascal, the great philosophical luminaries of modern times. It may be doubted whether Newton could have ever risen to the heights which he attained had not Descartes lived and written before him, and it may be difficult to pronounce the existence of which of the two, Kepler or Descartes, ought to be considered as the more essential link in the order of events prepared by \NFolio{S2}{8}providence, to furnish the materials to be elaborated by the genius of Newton and to fit it for its lofty appointed work.

But I must not allow myself to be tempted into the facile and seductive path of historical investigation or comparison, which would carry me far beyond the limits which I prescribed to myself at the outset of this discourse, or than I can hope to carry your indulgent attention along with me. For obvious reasons also I think it would be inexpedient to attempt in this place a description of the difference between the spirit and methods of the ancient and those of the modern schools of geometry. I shall prefer to occupy the short remaining period of the lecture with inviting your attention to a distinction which lies deeper in the subject-matter of the science itself, being drawn from its relation to the two leading attributes of space, namely, magnitude and direction. I allude to a distinction, which or the like to which, runs through every branch of mathematical speculation, and has its analogue even in the study of the natural sciences, such as chemistry, botany and anatomy.

When we have attained a certain elevation in our view of the subject, and can look down upon the territory which we have traversed to arrive there, we begin to perceive that geometry resolves itself naturally into two great divisions, geometry of position and geometry of measurement, geometry descriptive\Fn{The word “descriptive” is here employed \emph{out} of its technical sense.} or morphological and geometry quantitative or metrical. The ancients chiefly concerned themselves with the metrical properties of space; the more subtle and essential spirit of the science, however, probably resides in the purely descriptive part. A single proposition selected from each may serve to place the distinction between these two provinces of inquiry in a clearer light.

If we draw any two triangles upon the same base, say for instance along this floor where the wall meets it, terminating respectively in two points, (so chosen that their line of junction shall be parallel to the base line) as for instance to two points in the line running along the cornice of the room, it is easily proved that the two triangles so formed, will be of equal superficial magnitude; this would be true although the apex of one of them were taken anywhere along the actual line of the ceiling, but the other in a prolongation of the cornice stretching out a hundred miles away. Both triangles so obtained would contain the same number of square inches or square feet, although the measure of one round its periphery might be a thousand times greater than that of the other. This is an example of a metrical or quantitative proposition. Again, if we take a triangle and bisect each side and join each bisecting point with the opposite angle, it is a known property of the triangle that these three lines must meet one another, not as three lines taken at hazard would do, cutting out another triangle between them, but in one and the same point. This proposition is partly metrical and partly descriptive; it is descriptive so far as regards the property of the bisecting lines passing through the same point; quantitative in so far as the idea of a line being bisected implies a notion of the relative magnitudes of the equal parts.

Propositions however exist which are purely descriptive; as for instance, the celebrated theorem of Pascal known under the name of the Mystic Hexagram, which is, that if you take two straight lines in a plane, and draw at random other straight lines traversing in a zigzag fashion between them, from \(A\) in the first to \(B\) in the second, from \(B\) in the second to \(C\) in the first, from \(C\) in the first to \(D\) in the second, from \(D\) in the second to \(E\) in the first, from \(E\) in the first to \(F\) in the second and finally from \(F\) in the second back again to \(A\) the starting point in the first, so as to obtain \(ABCDEF\) a twisted hexagon, or sort of cat's-cradle figure and if you arrange the six lines so drawn symmetrically in three couples: viz. the 1st and 4th in one couple, the 2nd and 5th in a second couple, the 3rd \NFolio{S2}{9}and 6th in a third couple; then (no matter how the points \(ACE\) have been selected upon one of the given lines, and \(BDF\) upon the other) the three points through which these three couples of lines respectively pass, or to which they converge (as the case may be) will lie all in one and the same straight line.

This is a purely descriptive proposition, it refers solely to position, and neither invokes nor involves the idea of magnitude. The existence, I will not say of a class, but of a whole world of truths of this kind, truths undeniably geometrical in their nature, serves to show how imperfect is the definition once generally accepted of geometry (however conformable to the etymology of the word and the early history of the subject), which described it as the science of the measurement of magnitude, in a word as a science of mensuration, which is in fact only one and that a subordinate division of the science. Sciences, true sciences, spring from celestial seeds sown in a mortal soil, they outgrow the restrictions which human shortsightedness seeks to impose upon them, and spread themselves outwards and upwards to the heavens from whence they derive their birth. We may write learnedly upon the history of geometry, upon its origin, growth, and apparent tendencies; but there is that within it which baffles our predictions and sets at nought our calculations as to the uses to which it may hereafter be turned and the form which it may be finally destined to assume; that which, analogous to the vital principle in an organized being, resists the circumscription of language and defies mere verbal definition.

It has been said that to appreciate what virtue and morals mean, men must live virtuous and moral lives. It is equally true, that a knowledge of the objects of science is not to be attained by any scheme of definitions however carefully contrived. He who would know what geometry is, must venture boldly into its depths and learn to think and feel as a geometer. I believe that it is impossible to do this, to study geometry as it admits of being studied and am conscious it can be taught, without finding the reasoning invigorated, the invention quickened, the sentiment of the orderly and beautiful awakened and enhanced, and reverence for truth, the foundation of all integrity of character, converted into a fixed principle of the mental and moral constitution, according to the old and expressive adage “\emph{abeunt studia in mores.}”

I have now only to thank you, Mr Chairman and Gentlemen, for the patient attention which you have accorded to me, and to assure you with perfect sincerity, that if I should have the honour of being selected by you for the permanent occupation of the chair which I this day fill upon trial, I shall not treat the appointment as a sinecure, nor content myself with discharging the mere duties of routine. Far otherwise! if accredited by you to teach publicly a science, the object of my passionate fondness and earliest predilection, to propagate a taste for which would be to me, not merely a labour of duty but of love, I should strive, both in and out of the lecture room, to respond to the intentions of your enlightened and munificent Founder, by imparting freely to all who might approach me for the purpose, advice, encouragement, and sympathy, in their pursuit of mathematical truth, and I should labour with unceasing diligence to evince myself a worthy successor of the many eminent men, who have previously occupied here the chair which it is my ambition to obtain.

As one who has given pledges to the world of an earnest devotion to science, who lays claim to the possession of faculties which would find or create here a fitting theatre for their development, I appeal to your public spirit. I seek, Gentlemen, at your hands to be placed in a position which shall entitle me to take a part in bringing this noble Institution into connection with the great movement of national education now in progress throughout the land, and as a professor in this place, to be permitted to dedicate the past and future labours of my life to the promotion of the general good. The privilege to be useful is the crown of honour which I covet, and which it is in your power to bestow.

\UnitStart{3}{PAPER 3}{3. Note on Sir John Wilson's Theorem}
\NFolio{S2}{10}\PaperTitle{Note on Sir John Wilson's Theorem}
\SourceLine{\emph{Cambridge and Dublin Mathematical Journal}, \textsc{ix}. (1854), pp. 84, 85.}
\textsc{The} following is probably the best and the briefest mode of deducing Sir John Wilson's Theorem and its cognate Theorems from Fermat's. I can say nothing as to its originality.

\(p\) being any prime number, let
\[(x-1)(x-2)(x-3) \ldots \{x-(p-1)\} = x^{p-1} + A_1x^{p-2} + A_2x^{p-3} + \text{\&c.} + A_{p-1}.\]

Let \(x\) successively take the values \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots (p-1)\); then to modulus \(p\), by Fermat's Theorem, we have
\[x^{p-1} + A_{p-1} \equiv 1 + A_{p-1}, \text{ say } A_0,\]
and we derive the \((p-1)\) congruences to modulus \(p\):
\[\begin{matrix} A_0 + A_1 + A_2 + A_3 \ldots + A_{p-2} \equiv 0, \\ A_0 + 2^{p-2}A_1 + 2^{p-3}A_2 + 2^{p-4}A_3 \ldots + 2A_{p-2} \equiv 0, \\ A_0 + 3^{p-2}A_1 + 3^{p-3}A_2 + 3^{p-4}A_3 \ldots + 3A_{p-2} \equiv 0, \\ \hdotsfor{1} \\ \hdotsfor{1} \\ A_0 + (p-1)^{p-2}A_1 + (p-1)^{p-3}A_2 + (p-1)^{p-4}A_3 \ldots + (p-1)A_{p-2} \equiv 0. \end{matrix}\]
Now the determinant formed by the coefficients of
\[A_0, A_1, A_2, \ldots A_{p-2}\]
is \(1.2.3 \ldots (p-1)\) multiplied into the product of the differences of \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots (p-1)\), and is therefore incongruent to zero for the modulus \(p\). Hence, there being \((p-1)\) \emph{independent} homogeneous congruences between \((p-1)\) quantities, each of these quantities must be congruent to zero, that is
\[A_0 \equiv 0, \quad A_1 \equiv 0, \ldots A_{p-2} \equiv 0 \text{ [mod. } p].\]
The congruence \(A_0 \equiv 0\), that is \(1 + 1.2.3 \ldots (p-1) \equiv 0\) [mod. \(p\)], is evidently Sir John Wilson's Theorem. We see also (by virtue of the remaining equations) at the same time, that the sums of the binary, ternary, \&c., up to the \((p-2)^{\text{ary}}\) combinations of the numbers \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots (p-1)\), are all severally congruent to zero to the modulus \(p\); that is, are all divisible by that number.

\UnitStart{4}{PAPER 4}{4. On the Calculus of Forms, Otherwise the Theory of Invariants}
\NFolio{S2}{11}\PaperTitle{On the Calculus of Forms, Otherwise the Theory of Invariants}
\SourceLine{\emph{Cambridge and Dublin Mathematical Journal}, \textsc{ix}. (1854), pp. 85--103.}
\Head{\textsc{Section VII.} \emph{(Continued.)}}
\textsc{Before} proceeding further I must guard against a misconception as to my meaning to which the modification of the title of this memoir might give birth; it is not to be understood that I regard the Theory of Invariants as coextensive with the Calculus of Forms, but only with a certain portion of that Calculus which is here exclusively treated of; the Calculus of Forms itself has for its subject-matter the whole theory of the Composition, Decomposition, and Comparison of Forms. In the theory of invariants the composition of single forms with sets of linear forms is alone considered, and the idea of invariance must be regarded as a transient idea arising out of an artificial mode of viewing the effects of composition, so as to ignore the presence in the result of factors which depend on the resultants of the linear forms employed, which resultants, although in this portion of the subject treated as mere moduli and as such generally supposed to be reduced to unity, yet in regard to the general theory are as important as the factors which are retained as the sole objects of contemplation; so that in fact the idea of invariance is but a special and it may be said accidental notion which merges in the more general notion of permanency of character in the resultant of forms compounded in a given manner out of given forms. Again, as to combinants, the idea contained in this word may, by a change in the mode of statement of the definition, be extended to functions of unlike degrees. A combinant of \(U\), \(V\), \(W, \ldots\), all functions of the same system or systems of variables, is in fact only another name for invariants of the function \(\lambda U + \mu V + \nu W + \text{\&c.}\), where, over and above the sets of variables contained in \(U\), \(V\), \(W, \ldots\) there is a new correlated set of variables \(\lambda\), \(\mu\), \(\nu\), \&c. So now, more generally, if \(U\), \(V\), \(W, \ldots\) are of \(p\), \(q\), \(r, \ldots\) dimensions in one set of variables, of which the highest number is \(I\), if \(\lambda\) is taken of \(I-p\), \(\mu\) of \(I-q\), \(\nu\) of \(I-r\), \&c. dimensions in the same, the functions \(\lambda\), \(\mu\), \(\nu\), \&c. being each the most general of their kind, any \NFolio{S2}{12}invariant of \(\lambda U + \mu V + \nu W + \ldots\) which is such as well in respect to the coefficients in \(\lambda\), \(\mu\), \(\nu, \ldots\) which must be considered as forming a set among themselves, as also in respect to the set of variables in \(U\), \(V\), \(W, \ldots\) will be a combinant to the system \(U\), \(V\), \(W, \ldots\); and so, more generally, if \(U\), \(V\), \(W, \ldots\) contain several (say \(i\)) unrelated sets or systems of sets of variables, we must form in an analogous manner
\[\lambda_1\lambda_2 \ldots \lambda_iU + \mu_1\mu_2 \ldots \mu_iV + \nu_1\nu_2 \ldots \nu_iW + \text{\&c.},\]
and then an invariant in respect to the \(i\) given sets in \(U\), \(V\), \(W, \ldots\) and the \(i\) new sets contained in \((\lambda_1,\penalty300  \mu_1,\penalty300  \nu_1,\penalty300  \ldots)\), \((\lambda_2, \mu_2, \ldots \nu_2\Sic{1})\), \&c. \((\lambda_i,\penalty300  \mu_i,\penalty300  \nu_i,\penalty300  \ldots)\) will be a combinant to the system \(U\), \(V\), \(W, \ldots\). Perhaps, however, a more immediate extension of the idea of combinants to the case supposed of \(i\) unrelated sets or systems of sets would be to take, instead of \(\lambda_1\lambda_2 \ldots \lambda_i\), \(\mu_1\mu_2 \ldots \mu_i\), \&c., the perfectly general forms of the same degrees in each set of the variables as these quantities are respectively of the same; to use these general forms, the coefficients of which will constitute not \(i\) new sets but a single new set of variables, as the syzygetic multipliers to \(U\), \(V\), \(W, \ldots\), and then the invariant of the corresponding conjunctive in respect to the \(i\) original sets or systems of sets, and the one new set of variables thus obtained will be a combinant to the given system of functions\Fn{I propose to append at the end of the next or some subsequent Section what ought to have been given in this or previous place, viz. the general differential equations for any concomitant to any congeries of forms, comprising amongst them any number of various distinct (that is unrelated) classes of systems of sets of variables, the relations between the sets belonging to any one system being supposed to be either simple or compound, and after the manner of either cogredience or contragredience; in fact, to do this only requires a slight extension of the formulæ given by me with that object in the fifth section of my paper in the \emph{Philosophical Transactions} for the year 1853, Part \textsc{iii}., which see.}. As a matter of punctilio I may here take the opportunity of observing that the process for obtaining the relation between \(\Heb{shin}\), \(\Heb{teth}\) (inadvertently written \(\dot{\Heb{teth}}\)), and \(R\), would have been more perfectly symmetrical to the eye had the equation for \(W\) been written \(\tau(z^2-y^2) = W\) in lieu of \(\sigma(y^2-z^2) = W\). I now return to take up the subject from the point where it was brought to a close in the last number of the \emph{Journal.}

Let us consider what the equation (A)\Fn{\emph{Vide} last number of this \emph{Journal}, near the end of Author's paper therein.} becomes when \(U\), \(V\), \(W\) become the first partial derivatives (quâ \(x\), \(y\), \(z\)) of a single homogeneous cubic function \(\psi\), so that
\[U = \frac{d\psi}{dx}, \quad V = \frac{d\psi}{dy}, \quad W = \frac{d\psi}{dz};\]
\(\vartheta\) then becomes the Hessian of \(\psi\), and the \(S\) of this (like every other invariant of \(\psi\))\Fn{I have given a perfectly rigid demonstration in the \emph{Philosophical Magazine}, in the early part of 1853, that every invariant to a cubic function of three variables is a rational integral function of the two Aronholdian invariants \(S\) and \(T\).} may be expressed, as is well known, as a rational integral function of \NFolio{S2}{13}the \(S\) and \(T\) of \(\psi\). The relation between the \(S\) of the \(H\) and the \(S\) and \(T\) may readily be obtained from the canonical form
\[(\psi) = x^3 + y^3 + z^3 + 6mxyz.\]

The Hessian of this is
\[(1 + 2m^3)xyz - m^2(x^3 + y^3 + z^3),\]
and making \(-\frac{1+2m^3}{6m^2} = \mu\), the \(S\) of this Hessian will be
\[6^4.m^8 \times (\mu - \mu^4),\]
which is
\[(1 + 2m^3)\{(1 + 2m^3)^3 + 216m^6\}.\]
That is
\[\begin{aligned} & 1 + 8m^3 + 240m^6 + 464m^9 + 16m^{12}, \\ & = (1 - 20m^3 - 8m^6)^2 + 48(m - m^4)^3, \\ & = (S)^3 + 48(T)^3\Sic{2}, \end{aligned}\]
where \((S)\) and \((T)\) are respectively the \(S\) and \(T\) of \((\psi)\). Hence we have in general
\[S.H.\psi = (S\psi)^3 + 48(T\psi)^3\Sic{3}.\]
So that \(\Heb{shin}\) becomes \(T^2 + 48S^3\), and \(\Heb{teth}\) evidently from Calculus of Forms becomes
\[\frac{16}{8}(1 - 20m^3 - 8m^6),\]
that is \(2T\), so that
\[4\Heb{shin} - \frac{1}{4}\Heb{teth}^2 = 3T^2 + 192S^3;\]
so that equation (A) becomes
\[R = T^2 + 64S^3,\]
the Aronholdian representation of the Discriminant of \(\psi\).

We see from this numerical calculation that it is not \(\Sigma\Omega\) but \(\frac{1}{2}\Sigma\Omega\), which ought to receive the appellation of \(\Heb{teth}\), making which modification the general equation, written (A), becomes
\[\frac{1}{3}R\Sic{4} = 4\Heb{shin} - \Heb{teth}^2.\]
The \(\Heb{shin}\) it will be observed is a compound combinant, being a biquadratic function of quantities all of which are invariants of the system \(U\), \(V\), \(W\); the \(\Heb{teth}\) on the other hand is a simple combinant of the sixth degree.

The general dodecadic combinant \(\Heb{shin}\) may also in another manner be exhibited as a biquadratic function of cubic functions of the coefficients of the three given quadratics; but these cubic functions will no longer be invariants of the given quadratics. Thus, form the Jacobian of \(U\), \(V\), \(W\), that is, the determinant
\[\begin{vmatrix} \frac{dU}{dx}, & \frac{dU}{dy}, & \frac{dU}{dz} \\ \frac{dV}{dx}, & \frac{dV}{dy}, & \frac{dV}{dz} \\ \frac{dW}{dx}, & \frac{dW}{dy}, & \frac{dW}{dz} \end{vmatrix},\] \NFolio{S2}{14}which will be a cubic covariant to the system. The \(S\) of this will be another form of \(\Heb{shin}\). So too, again, if we border the matrix to the Jacobian determinant above written vertically and horizontally with \(\xi\), \(\eta\), \(\zeta\), and call the determinant of the matrix thus formed \(I'\), \(I'\) will be quadratic in the system \(x\), \(y\), \(z\), in the system \(\xi\), \(\eta\), \(\zeta\), and in the system formed by the coefficients of \(U\), \(V\), \(W\), and the result of affecting this with the operator \(\Sigma\) will be the same as the result of the operation upon \(\Omega\) with the same symbol; that is to say, \(\frac{1}{24}E\Sic{5}.I'\) will be equal to \(\Heb{teth}\), this latter symbol being so taken (as last explained) in such a way that \(3R\) shall equal \(4\Heb{shin} - \Heb{teth}^2\), and each of the four lines in the operator \(\Sigma\) being supposed to go through their complete number (6) of permutations.

The terms sextic and dodecadic combinants will not be sufficient \emph{per se} to characterize \(\Heb{shin}\) or \(\Heb{teth}\) (to a numerical factor \emph{près}), supposing that there exist combinants of the 3rd and 9th degrees respectively in the coefficients, in which case the general sextic would contain two and the general dodecadic five arbitrary numerical parameters.

This makes so much the more remarkable and satisfactory the method above developed for finding \(\Heb{shin}\) and \(\Heb{teth}\) as undecompounded forms; the general dodecadic combinant at all events being rendered indeterminate by virtue of the existence of a sextic combinant above demonstrated.

It is interesting to evince the identity of the \(S\) of the Jacobian with that of the discriminant to the conjunctive of \(U\), \(V\), \(W\), which latter has been called \(\Heb{shin}\).

Starting with the canonical forms of the system \(U\), \(V\), \(W\), and neglecting the \(\rho\) and \(\sigma\), which cannot influence the result of the intended comparison, we have
\[\begin{aligned} J(U, V, W) &= \begin{vmatrix} x, & -y, & 0 \\ 0, & -y, & z \\ gz+hy, & hx+y+fz, & gz+hy\Sic{6} \end{vmatrix} \\ &= fx(y^2+z^2) + gy(x^2+z^2) + hz(x^2+y^2) + xyz. \end{aligned}\]
And multiplying by 6 and adopting the same notation as before (from the \emph{Higher Plane Curves}, p. 182), we have
\[\begin{gathered} \begin{matrix} b_1 = 2f, & b_2 = 0, & b_3 = 2h, \\ a_1 = 0, & a_2 = 2g, & a_3 = 2h, \\ c_1 = 2f, & c_2 = 2y\Sic{7}, & c_3 = 0, \end{matrix} \\ d = 1. \end{gathered}\]
And the expression for \(S\) in \emph{Higher Plane Curves}, p. 184, becomes, omitting every term containing \(a_1\), \(b_2\), or \(c_3\),
\[\begin{aligned} & d^4 - 2d^2(b_1c_1 + c_2a_2 + a_3b_3) + 3d(a_2b_3c_1 + a_3b_1c_2) \\ & \quad - (b_3c_2a_2a_3 + a_3c_1b_1b_3 + a_2b_1c_1c_2) + (b_1^2c_1^2 + c_2^2a_2^2 + a_3^2b_3^2), \end{aligned}\] \NFolio{S2}{15}that is
\[1 - 8(f^2+g^2+h^2) + 48fgh - 16(h^2g^2+g^2f^2+f^2h^2) + 16(f^4+g^4+h^4),\]
so that
\[\underset{x, y, z}{S} J(U, V, W) = \Heb{shin} = \underset{\lambda, \mu, \nu}{S} \; \underset{x, y, z}{\square} (\lambda U + \mu V + \nu W),\]
as was to be shown. As observed above, the form first found has the advantage over the one just obtained in disclosing the elements (cubic invariants to \(U\), \(V\), \(W\)) of which the \(\Heb{shin}\) is a biquadratic function. So, analogously, the resultant of two quadratic functions (\(P\), \(Q\)) of \(x\) and \(y\) may be exhibited either under the form of the discriminant in respect to the coefficients of conjunction of the discriminant in respect to the original variables of the conjunctive of \(P\), \(Q\), or under the form of the discriminant of the Jacobian of \(P\), \(Q\). The former discloses the invariantive composition of the resultant which remains latent in the latter. As regards the \(\Heb{teth}\), the proof of its being capable of the second mode of generation above indicated must, on account of the tediousness of the calculation, be for the present reserved; nor can I assert the fact with entire confidence until I have made a more complete investigation into the combinants of the system \(U\), \(V\), \(W\), the remarks concerning which, in p., I wish to be considered as provisionally withdrawn.

The analogy between the invariants of a cubic form of three variables and a biquadratic of two has been frequently insisted upon in the foregoing pages; but we shall now see that this analogy has its foundation in the deeper-seated analogy which connects a ternary system of quadratics of three variables with a binary system of cubics of two variables.

We may suppose the two given functions so combined that the linear conjunctive \(lP + mQ\) shall contain two equal roots, and so take the form \(x^2y\); this may then be combined with either of the given functions so as to give a conjunctive of the form
\[ax^3 + 3xy^2 + dy^3,\]
and writing for \(x\) and \(y\), \(\frac{x}{\sqrt[3]{a}}\), \(\frac{y}{\sqrt[3]{d}}\), respectively, and multiplying \(lP + mQ\) by \(\sqrt[3]{a^2d}\), we obtain for our standard form
\[\begin{aligned} P &= 3x^2y, \\ Q &= x^3 + 3exy^2 + y^3. \end{aligned}\]

The resultant of this system rejecting an universally-irrelevant numerical factor is 1.

Again, write
\[\lambda P + \mu Q = 3\lambda x^2y + \mu x^3 + 3\mu exy^2 + \mu y^3,\] \NFolio{S2}{16}and operate upon this with the commutator (say \(\omega\)),
\[\begin{vmatrix} \frac{d}{d\lambda}, & \frac{d}{d\mu} \\ \frac{d}{dx}, & \frac{d}{dy} \\ \frac{d}{dx}, & \frac{d}{dy} \\ \frac{d}{dx}, & \frac{d}{dy} \end{vmatrix}.\]

Keeping one of the lines (for example, the first) stationary, and, for greater brevity, writing \(\delta_\lambda\), \(\delta_\mu\), \(\delta_x\), \(\delta_y\) in place of \(\frac{d}{d\lambda}\), \(\frac{d}{d\mu}\), \(\frac{d}{dx}\), \(\frac{d}{dy}\), we obtain 8 positions, which, remembering that the order \emph{in} the lines of these positions (and not the order \emph{of} the lines) is the only thing to be attended to, are equivalent to
\[\begin{vmatrix} \delta_\lambda, & \delta_\mu \\ \delta_x, & \delta_y \\ \delta_x, & \delta_y \\ \delta_x, & \delta_y \end{vmatrix} - 3 \times \begin{vmatrix} \delta_\lambda, & \delta_\mu \\ \delta_x, & \delta_y \\ \delta_x, & \delta_y \\ \delta_y, & \delta_x \end{vmatrix} + 3 \times \begin{vmatrix} \delta_\lambda, & \delta_\mu \\ \delta_x, & \delta_y \\ \delta_y, & \delta_x \\ \delta_y, & \delta_x \end{vmatrix} - \begin{vmatrix} \delta_\lambda, & \delta_\mu \\ \delta_y, & \delta_x \\ \delta_y, & \delta_x \\ \delta_y, & \delta_x \end{vmatrix}.\]
Hence we have \(\frac{1}{36}\omega(\lambda P + \mu Q) = -e\).

I need hardly observe, that in general for any two odd-degreed functions of the same degree in \(x\), \(y\), as
\[\begin{gathered} a_0x^m + ma_1x^{m-1}y + \frac{1}{2}m(m-1)a_2x^{m-2}y^2 + \ldots + m(a_1)xy^{m-1} + (a_0)y^m, \\ b_0x^m + mb_1x^{m-1}y + \frac{1}{2}m(m-1)b_2x^{m-2}y^2 + \ldots + m(b_1)xy^{m-1} + (b_0)y^m, \end{gathered}\]
we may obtain, in an analogous manner, the combinant
\[a_0(b_0) - ma_1(b_1) + \frac{1}{2}m(m-1)a_2(b_2) + \text{\&c.}\]
Moreover it is easily shown that when \(m\) is an even integer the above expression will remain invariant, although of course it is no longer a combinant.

Again, the Hessian to \(\lambda P + \mu Q\) will be
\[\begin{vmatrix} \mu x + \lambda y, & \lambda x + \mu ey \\ \lambda x + \mu ey, & \mu ex + \mu y \end{vmatrix},\]
which is equal to
\[e\mu^2x^2 + \mu^2xy - e^2\mu^2y^2 + \lambda\mu y^2 - e\lambda\mu xy - \lambda^2x^2,\]
which call \(H.C\) (\(C\) meaning the conjunctive of \(P\), \(Q\)). Let this be operated upon with the commutator
\[\begin{matrix} \delta_x^2, & \delta_x\delta_y, & \delta_y^2, \\ \delta_\lambda^2, & \delta_\lambda\delta_\mu, & \delta_\mu^2, \end{matrix}\]
which call \(\Omega\).

\NFolio{S2}{17}Since neither \(y^2\lambda^2\) nor \(xy\lambda^2\) enters in \(H.C\), we have only to consider out of the full number 6 of positions the two effective positions
\[\begin{vmatrix} \delta_x^2, & \delta_x\delta_y, & \delta_y^2 \\ \delta_\lambda^2, & \delta_\lambda\delta_\mu, & \delta_\mu^2 \end{vmatrix} - \begin{vmatrix} \delta_x^2, & \delta_x\delta_y, & \delta_y^2 \\ \delta_\lambda^2, & \delta_\mu^2, & \delta_\lambda\delta_\mu \end{vmatrix}.\]
Hence
\[\frac{1}{16}E\Sic{8}HC(P, Q) = 1 - e^3.\]
So that
\[\{-\frac{1}{36}\omega C(P, Q)\}^3 + \{\frac{1}{16}EHC(P, Q)\} = R(P, Q).\]
Thus \(R\) is expressed in terms of the cube of a simple quadratic combinant and a sextic compound combinant, which is made up of quadratic invariants. When \(P\) and \(Q\) become of the form \(\frac{d\psi}{dx}\), \(\frac{d\psi}{dy}\), respectively (\(\psi\) being a quartic in \(x\) and \(y\)), these become respectively (to numerical factors \emph{près}) the quadrinvariant of the given function and the cube invariant\Sic{9} of its Hessian, which latter is a linear function of the cube of the quadrinvariant and the square of the cubinvariant of the given function, as we know \emph{à priori} from the fact of the fundamental scale of the quartic consisting of the quadrinvariant and cubinvariant (for a rigid demonstration of which fact see the \emph{Philosophical Magazine} in the early part of 1853), and the expression for the resultant thus resolves itself into the known composite form of the sum of a square and cube.

The simple sextic combinant represented by \(E.H.C(P, Q)\) may also, analogous to what has been observed concerning the \(\Heb{teth}\), be expressed as a commutant (in fact the cubinvariant) of the Jacobian to \(P\) and \(Q\), but then the form will no longer disclose its invariantive sub-composition. So too, if it were thought worth while to push the analogies to an extreme, the quadricombinant to \(P\), \(Q\) might have been found, first by bordering the Hessian to the conjunctive to \(P\), \(Q\) with \(\xi\), \(\eta\) horizontally and vertically, and operating upon the result with the commutator
\[\begin{vmatrix} \frac{d}{dx}, & \frac{d}{dy} \\ \frac{d}{d\lambda}, & \frac{d}{d\mu} \\ \frac{d}{d\xi}, & \frac{d}{d\eta} \\ \frac{d}{d\xi}, & \frac{d}{d\eta} \end{vmatrix},\]
or by bordering the Jacobian to \(P\), \(Q\) with \(\xi\), \(\eta\), as before, and then operating upon the result with the commutator
\NFolio{S2}{18}\[\begin{vmatrix} \frac{d}{dx}, & \frac{d}{dy} \\ \frac{d}{dx}, & \frac{d}{dy} \\ \frac{d}{d\xi}, & \frac{d}{d\eta} \\ \frac{d}{d\xi}, & \frac{d}{d\eta} \end{vmatrix}.\]

I propose hereafter to return to the consideration of the fundamental scale of combinants to the two systems, namely of three quadratics in \(x\), \(y\), \(z\), and of two cubics in \(x\), \(y\), which have been treated of in this section.

\Head{\textsc{Section VIII.}}
\Head{\emph{On the Reduction of a Sextic Function of Two Variables to its Canonical Form.}}
In the \emph{London and Edinburgh Philosophical Magazine} for Nov. 1851, after giving a simple method for representing any function of two variables of an odd degree \((x, y)^{2m+1}\) under the form of
\[u_1^{2m+1} + u_2^{2m+1} + \ldots + u_{m+1}^{2m+1},\]
where \(u_1\), \(u_2 \ldots u_{m+1}\) are linear functions of \(x\), \(y\) (which form, as appears from the method of obtaining it, is unique), I proceeded to show how by a certain method therein explained the biquadratic and octavic functions of \(x\), \(y\), \((x, y)^4\), \((x, y)^8\) could be thrown under the respective forms
\[\begin{gathered} u_1^4 + u_2^4 + mu_1^2u_2^2, \\ u_1^8 + u_2^8 + u_3^8 + u_4^8 + mu_1^2u_2^2u_3^2u_4^2, \end{gathered}\]
the number of values of \(m\) in the first form being three and in the second form five, the quantity \(m\) in the one case depending on the solution of the equation
\[\begin{vmatrix} a_0, & a_1, & a_2+\lambda \\ a_1, & a_2-\frac{1}{2}\lambda, & a_3 \\ a_2+\lambda, & a_3, & a_4 \end{vmatrix} = 0,\]
where \(a_0\), \(a_1\), \(a_2\), \(a_3\), \(a_4\) are the coefficients of \((x, y)^4\) multiplied respectively by \(1\), \(\frac{1}{4}\), \(\frac{1}{6}\), \(\frac{1}{4}\), \(1\); and in the other case, on the solution of the equation
\[\begin{vmatrix} a_0, & a_1, & a_2, & a_3, & a_4+\lambda \\ a_1, & a_2, & a_3, & a_4-\frac{1}{4}\lambda, & a_5 \\ a_2, & a_3, & a_4+\frac{1}{6}\lambda, & a_5, & a_6 \\ a_3, & a_4-\frac{1}{4}\lambda, & a_5, & a_6, & a_7 \\ a_4+\lambda, & a_5, & a_6, & a_7, & a_8 \end{vmatrix} = 0,\]
\[a_0, a_1, a_2, a_3, a_4, a_5, a_6, a_7, a_8,\] \NFolio{S2}{19}being the coefficients of \((x, y)^8\) multiplied respectively by
\[1, \frac{1}{8}, \frac{1}{28}, \frac{1}{56}, \frac{1}{70}, \frac{1}{56}, \frac{1}{28}, \frac{1}{8}, 1.\]
Before proceeding to investigate the theory of these methods of reduction under any more general point of view, it will be convenient to seek to obtain the representation of \((x, y)^6\) under some analogous form.

It might at first be supposed that the corresponding form should be
\[u_1^6 + u_2^6 + u_3^6 + mu_1^2u_2^2u_3^2;\]
if, however, the method which succeeds for the quartic and octavic functions be attempted to be applied to this it will be found entirely to fail. Here, however, considerations of a purely morphological character step in to our aid and immediately lead to the true canonical representation of the sextic function. Algebraically speaking, the only connexion between two identical forms \(F\) and \(F\) is through the equation \(F = \psi^{-1}\psi F\); but, morphologically considered, a \emph{form} \(F\) may admit of being derived by a series of entirely heterogeneous operations from \emph{itself.} In general, supposing
\[F(x, y) = ax^n + nbx^{n-1}y + \text{\&c.} \ldots + n(b)xy^{n-1} + (a)y^n,\]
the form
\[\xi^n\frac{d}{da} + \xi^{n-1}\eta\frac{d}{db} + \ldots + \xi\eta^{n-1}\frac{d}{d(b)} + \eta^n\frac{d}{d(a)},\]
operating upon any concomitant to \(F\) will, we know (from the law of reciprocity in Section \textsc{iv}.), produce another concomitant. The operative form above written is termed the evector, and the result of operating therewith upon a concomitant is termed the evectant of the latter, which is said, when so operated upon, to be evected\Fn{These terms “evector, evectant, contravectant, to evect and contravect,” will of course admit of an immediate extension to functions of any number of variables. Evection gives rise to contravariants, contravection to covariants; but on this account to interchange the meanings respectively attached to the terms evector and contravector, and their respective allied terms, would be a simplification too dearly purchased at the expense of contravening the principle that the \emph{word for the base should be the base for the word.}}. The polar reciprocal of the evector may be termed the contravector, and for two variables is of course of the form
\[y^n\frac{d}{da} - y^{n-1}x\frac{d}{db} \pm \text{\&c.}\]

If we suppose \(n\) to be even, \(F(x, y)\) will have the well-known quadrinvariant
\[a(a) - nb(b) + \frac{1}{2}n(n-1)c(c) \mp \text{\&c.},\]
and if this be operated upon with the contravector, or if we like so to say, be contravected, we recover the original function \(F\), so that any function of two variables of an even degree is the contravect of its quadrinvariant.

\NFolio{S2}{20}If now we return to the representation of \((x, y)^4\) under the form
\[u_1^4 + u_2^4 + m(u_1u_2)^2,\]
and make
\[u_1u_2 = F_2(x, y);\]
or to that of \((x, y)^8\) under the form
\[u_1^4 + u_2^4 + u_3^4 + u_4^4\Sic{10} + m(u_1u_2u_3u_4)^2,\]
and make
\[u_1u_2u_3u_4 = F_4(x, y),\]
the outstanding terms multiplied by the parameter \(m\) may be regarded in each of these two cases as the squared contravects of the quadrinvariants\Sic{11} \(F_2\) and \(F_4\) respectively. Under this point of view we at once see a ground for the proved fact of \((x, y)^6\) not being capable of being thrown under the form
\[u_1^6 + u_2^6 + u_3^6 + m\{F_3(x, y)\}^2,\]
where
\[u_1u_2u_3 = F_3(x, y),\]
because there exists no quadrinvariant to \(F_3(x, y)\), the only invariant which it possesses being the discriminant which is of the fourth degree; if however instead of \(m\{F_3(x, y)\}^2\) we write \(mF_3(x, y)G_3(x, y)\), where \(G_3(x, y)\) is the contravect of the discriminant of \(F_3\), we shall find that the method applied to the reduction of \((x, y)^4\) and to \((x, y)^8\) will perfectly well succeed for \((x, y)^6\), as I proceed to demonstrate.

Let this function be written under the form
\[a_0x^6 + 6a_1x^5y + 15a_2x^4y^2 + 20a_3x^3y^3 + 15a_4x^2y^4 + 6a_5xy^5 + a_6y^6,\]
which suppose made equal to
\[\begin{aligned} & (p_1x+q_1y)^6 + (p_2x+q_2y)^6 + (p_3x+q_3y)^6 \\ & \quad + (A\Sic{12}x^3 + 3Bx^2y + 3Cxy^2 + Dy^3)(Lx^3 + Mx^2y + Nxy^2 + Py^3); \end{aligned}\]
where
\[(p_1x+q_1y)(p_2x+q_2y)(p_3x+q_3y) = Ax^3 + 3Bx^2y + 3Cxy^2 + Dy^3;\]
the discriminant of this will be, as is well known,
\[A^2D^2 + 4AC^3 + 4DB^3 - 3B^2C^2 - 6ABCD,\]
and contravecting this with the operator
\[-y^3\frac{d}{dA} + y^2x\frac{d}{dB} - yx^2\frac{d}{dC} + x^3\frac{d}{dD},\]
and identifying the result with \(Lx^3 + Mx^2y + Nxy^2 + Py^3\), we have
\[\begin{aligned} L &= -6ABC + 2A^2D + 4B^3, \\ M &= 6ABD - 12AC^2 + 6B^2C, \\ N &= -6ACD + 12DB^2 - 6BC^2, \\ P &= 6BCD - 2AD^2 - 4C^3. \end{aligned}\] \NFolio{S2}{21}\(A\), \(B\), \(C\), \(D\) are known functions of \(p_1\), \(p_2\), \(p_3\); \(q_1\), \(q_2\), \(q_3\), and we shall have seven equations for determining these six unknown quantities and the unknown parameter \(m\).

Let
\[\begin{gathered} q_1 = p_1\lambda_1, \quad q_2 = p_2\lambda_2^4\Sic{13}, \quad q_3 = p_3\lambda_3, \\ \lambda_1 + \lambda_2 + \lambda_3 = 3s_1, \quad \lambda_2\lambda_3 + \lambda_3\lambda_1 + \lambda_1\lambda_2 = 3s_2, \quad \lambda_1\lambda_2\lambda_3 = s_3, \\ p_1p_2p_3 = m. \end{gathered}\]
Then
\[\begin{gathered} A = m, \quad 3B = 3ms_1, \quad 3C = 3ms_2, \quad D = s_3\Sic{14}. \\ \begin{aligned} L &= m^3(4s_1^3 - 6s_1s_2 + 2s_3), \\ M &= m^3(6s_1^2s_2 + 6s_1s_3 - 12s_2^2), \\ N &= m^3(12s_1^2s_3 - 6s_1^2s_2\Sic{15} - 6s_2s_3), \\ P &= m^3(+6s_1s_2s_3 - 4s_2^3 - 2s_3^2). \end{aligned} \end{gathered}\]
Let
\[\begin{aligned} & (Ax^3 + 3Bx^2y + 3Cxy^2 + Dy^3)(Lx^3 + Mx^2y + Nxy^2 + Py^3) \\ & \quad = K_0x^6 + K_1x^5y + K_2x^4y^2 + K_3x^3y^3 + K_4x^2y^4 + K_5xy^5 + K_6y^6 = T. \end{aligned}\]
Then, equating this term for term with
\[\lambda_1^6(x + p_1y)^6 + \lambda_2^6(x + p_2y)^6 + \lambda_3^6(x + p_3y)^6\Sic{16} + \mu T,\]
we obtain the seven equations following:
\[p_1^6 + p_2^6 + p_3^6 + \mu K_0 = a_0, \tag{1}\]
\[p_1^6\lambda_1 + p_2^6\lambda_2 + p_3^6\lambda_3 + \frac{\mu}{6}K_1 = a_1, \tag{2}\]
\[p_1^6\lambda_1^2 + p_2^6\lambda_2^2 + p_3^6\lambda_3^2 + \frac{\mu}{15}K_2 = a_2, \tag{3}\]
\[p_1^6\lambda_1^3 + p_2^6\lambda_2^3 + p_3^6\lambda_3^3 + \frac{\mu}{20}K_3 = a_3, \tag{4}\]
\[p_1^6\lambda_1^4 + p_2^6\lambda_2^4 + p_3^6\lambda_3^4 + \frac{\mu}{15}K_4 = a_4, \tag{5}\]
\[p_1^6\lambda_1^5 + p_2^6\lambda_2^5 + p_3^6\lambda_3^5 + \frac{\mu}{6}K_5 = a_5, \tag{6}\]
\[p_1^6\lambda_1^6 + p_2^6\lambda_2^6 + p_3^6\lambda_3^6 + \mu K_6 = a_6. \tag{7}\]
Eliminating linearly
\[\begin{matrix} p_1^6, & p_2^6, & p_3^6 & \text{between} & \text{equations} & 1, 2, 3, 4, \\ \lambda_1p_1^6, & \lambda_2p_2^6, & \lambda_3p_3^6 & \text{,,} & \text{,,} & 2, 3, 4, 5, \\ \lambda_1^2p_1^6, & \lambda_2^2p_2^6, & \lambda_3^2p_3^6 & \text{,,} & \text{,,} & 3, 4, 5, 6, \\ \lambda_1^3p_1^6, & \lambda_2^3p_2^6, & \lambda_3^3p_3^6 & \text{,,} & \text{,,} & 4, 5, 6, 7, \end{matrix}\] \NFolio{S2}{22}we obtain the four equations following, namely,
\[\begin{gathered} a_0s_3 - 3a_1s_2 + 3a_2s_1 - a_3 = \mu\vartheta_0, \\ a_1s_3 - 3a_2s_2 + 3a_3s_1 - a_4 = \mu\vartheta_1, \\ a_2s_3 - 3a_3s_2 + 3a_4s_1 - a_5 = \mu\vartheta_2, \\ a_3s_3 - 3a_4s_2 + 3a_5s_1 - a_6 = \mu\vartheta_3, \end{gathered}\]
where
\[\begin{aligned} \vartheta_0 &= K_0s_3 - \frac{3}{6}K_1s_2 + \frac{3}{15}K_2s_1 - \frac{1}{20}K_3 \\ &= \frac{1}{60}(60K_0s_3 - 30K_1s_2 + 12K_2s_1 - 3K_3), \\ \vartheta_1 &= \frac{1}{6}K_1s_3 - \frac{3}{15}K_2s_2 + \frac{3}{20}K_3s_1 - \frac{1}{15}K_4 \\ &= \frac{1}{60}(10K_1s_3 - 12K_2s_2 + 9K_3s_1 - 4K_4), \\ \vartheta_2 &= \frac{1}{15}K_2s_3 - \frac{3}{20}K_3s_2 + \frac{3}{15}K_4s_1 - \frac{1}{6}K_5 \\ &= \frac{1}{60}(4K_2s_3 - 9K_3s_2 + 12K_4s_1 - 10K_5), \\ \vartheta_3 &= \frac{1}{20}K_3s_3 - \frac{3}{15}K_4s_2 + \frac{3}{6}K_5s_1 - K_6 \\ &= \frac{1}{60}(3K_3s_3 - 12K_4s_2 + 30K_5s_1 - 60K_6), \end{aligned}\]
and
\[\begin{aligned} \frac{1}{m^4}K_0 = \frac{A}{m}.\frac{L}{m^3} &= 4s_1^3 - 6s_1s_2 + 2s_3, \\ \frac{1}{m^4}K_1 = \frac{AM + 3BL}{m^4} &= (6s_1^2s_2 + 6s_1s_3 - 12s_2^2) + 3s_1(4s_1^3 - 6s_1s_2 + 2s_3) \\ &= 12s_1^4 - 12s_1^2s_2 + 12s_1s_3 - 12s_2^2, \\ \frac{1}{m^4}K_2 = \frac{AN + 3BM + 3CL}{m^4} &= (12s_1^2s_3 - 6s_1s_2^2 - 6s_2s_3) \\ & \quad + (18s_1^3s_2 + 18s_1^2s_3 - 36s_1s_2^2) \\ & \quad + (12s_1^3s_2 - 18s_1s_2^2 + 6s_2s_3) \\ &= 30s_1^3s_2 + 30s_1^2s_3 - 60s_1s_2^2, \\ \frac{1}{m^4}K_3 = \frac{AP + 3BN + 3CM + DL}{m^4} &= (6s_1s_2s_3 - 4s_2^3 - 2s_3^2) \\ & \quad + (36s_1^3s_3 - 18s_1^2s_2^2 - 18s_1s_2s_3) \\ & \quad + (18s_1^2s_2^2 + 18s_1s_2s_3 - 36s_2^3) \\ & \quad + (4s_1^3s_3 - 6s_1s_2s_3 + 2s_3^2) \\ &= 40s_1^3s_3 - 40s_2^3, \\ \frac{1}{m^4}K_4 = \frac{3BP + 3CN + DM}{m^4} &= 18s_1^2s_2s_3 - 12s_1s_2^3 - 6s_1s_3^2 \\ & \quad + 36s_1^2s_2s_3 - 18s_1s_2^3 - 18s_2^2s_3 \\ & \quad + 6s_1^2s_2s_3 + 6s_1s_3^2 - 12s_2^2s_3 \\ &= 60s_1^2s_2s_3 - 30s_1s_2^3 - 30s_2^2s_3, \end{aligned}\]
\NFolio{S2}{23}\[\begin{aligned} \frac{1}{m^4}K_5 = \frac{3CP + DN}{m^4} &= 18s_1s_2^2s_3^2\Sic{17} - 12s_2^4 - 6s_2s_3^2 \\ & \quad + 12s_1^2s_3^2 - 6s_1s_2^2s_3 - 6s_2s_3^2 \\ &= 12s_1^2s_3^2 + 12s_1s_2^2s_3 - 12s_2^4 - 12s_2s_3^2, \\ \frac{1}{m^4}K_6 = \frac{DP}{m^4} &= 6s_1s_2s_3^2 - 4s_2^3s_3 - 2s_3^3; \end{aligned}\]
therefore
\[\begin{aligned} \frac{60\vartheta_0}{\mu m^4} &= 240s_1^3s_3 - 360s_1s_2s_3 + 120s_3^2 \\ & \quad - 360s_1^4s_2 + 360s_1^2s_2^2 - 360s_1s_2s_3 + 360s_2^3 \\ & \quad + 360s_1^4s_2 + 360s_1^3s_3 - 720s_1^2s_2^2 \\ & \quad - 120s_1^3s_3 + 120s_2^3 \\ &= 120(s_3^2 + 4s_2^3 + 4s_1^3s_3 - 3s_1^2s_2^2 - 6s_1s_2s_3), \end{aligned}\]
that is
\[\vartheta_0 = 2\mu(A^2D^2 + 4AC^3 + 4DB^3 - 3B^2C^2 - 6ABCD).\]

Again,
\[\begin{aligned} \frac{\vartheta_1}{\mu m^4}\Sic{18} &= 120s_1^4s_3 - 120s_1^2s_2s_3 + 120s_1s_3^2 - 120s_2^2s_3 \\ & \quad - 360s_1^3s_2^2 - 360s_1^2s_2s_3 + 720s_1s_2^3 \\ & \quad + 360s_1^4s_3 - 360s_1s_2^3 \\ & \quad - 240s_1^2s_2s_3 + 120s_1s_2^3 + 120s_1s_2^2s_3\Sic{19} \\ &= 120(s_1s_3^2 + 4s_1s_2^3 + 4s_1^4s_3 - 3s_1^3s_2^2 - 6s_1^2s_2s_3); \end{aligned}\]
therefore
\[\vartheta_1 = 2\mu(A^2D^2 + 4AC^3 + 4DB^3 - 3B^2C^2 - 6ABCD)s_1.\]

Again,
\[\begin{aligned} \frac{60\vartheta_2}{\mu m^4} &= 120s_1^3s_2s_3 + 120s_1^2s_3^2 - 240s_1s_2^2s_3 \\ & \quad - 360s_1^3s_2s_3 + 360s_2^4 \\ & \quad + 720s_1^3s_2s_3 - 360s_1^2s_2^3 - 360s_1s_2^2s_3 \\ & \quad - 120s_1^2s_3^2 - 120s_1s_2^2s_3 + 120s_2^4 + 120s_2s_3^2 \\ &= 120(s_2s_3^2 + 4s_2^4 + 4s_1^3s_2s_3 - 3s_1^2s_2^3 - 6s_1s_2^2s_3), \end{aligned}\]
therefore
\[\vartheta_2 = 2\mu(A^2D^2 + 4AC^3 + 4DB^3 - 3B^2C^2 - 6ABCD)s_2.\]

Finally,
\[\begin{aligned} \frac{60\vartheta_3}{\mu m^4} &= 120s_1^3s_3^2 - 120s_2^3s_3 \\ & \quad - 720s_1^2s_2^2s_3 + 360s_1s_2^4 + 360s_2^3s_3 \\ & \quad + 360s_1^3s_3^2 + 360s_1^2s_2^2s_3 - 360s_1s_2^4 - 360s_1s_2s_3^2 \\ & \quad - 360s_1^2s_2s_3^2\Sic{20} + 240s_2^3s_3 + 120s_3^3 \\ &= 120(s_3^3 + 4s_2^3s_3 + 4s_1^3s_3^2 - 3s_1^2s_2^2s_3 - 6s_1s_2s_3^2), \end{aligned}\] \NFolio{S2}{24}therefore
\[\vartheta_3 = 2\mu(A^2D^2 + 4AC^3 + 4DB^3 - 3B^2C^2 - 6ABCD)s_3.\]
Hence, writing
\[2\mu(A^2D^2 + 4AC^3 + 4DB^3 - 3B^2C^2 - 6ABCD) = \rho,\]
the four equations connecting \(a_0\), \(a_1\), \(a_2\), \(a_3\) with \(\vartheta_0\), \(\vartheta_1\), \(\vartheta_2\), \(\vartheta_3\), take the form
\[\begin{aligned} a_0s_3 - 3a_1s_2 + 3a_2s_1 - (a_3 + \rho) &= 0, \\ a_1s_3 - 3a_2s_2 + 3(a_3 - \frac{1}{3}\rho)s_1 - a_4 &= 0, \\ a_2s_3 - 3(a_3 + \frac{1}{3}\rho)s_2 + 3a_4s_1 - a_5 &= 0, \\ (a_3 - \rho)\Sic{21} - 3a_4s_2 + 3a_5s_1 - a_6 &= 0. \end{aligned}\]
Hence we derive the equation involving only the known coefficients of the given function for finding \(\rho\), namely, the determinant
\[\begin{vmatrix} a_0, & a_1, & a_2, & a_3 + \rho \\ a_1, & a_2, & a_3 - \frac{1}{3}\rho, & a_4 \\ a_2, & a_3 + \frac{1}{3}\rho, & a_4, & a_5 \\ a_3 - \rho, & a_4, & a_5, & a_6 \end{vmatrix} = 0. \tag{R}\]

If in this matrix \(\rho\) be changed into \(-\rho\), the determinant evidently remains unaltered in value; hence the odd powers of \(\rho\) disappear from the equation, and \(\rho\) may be found by the solution of a double quadratic only. In fact the above equation for finding \(\rho\), expanded out, becomes
\[\begin{gathered} \frac{\rho^4}{9} + \left(\frac{2}{3}\begin{vmatrix} a_2, & a_3 \\ a_3, & a_4 \end{vmatrix} - \frac{2}{3}\begin{vmatrix} a_1, & a_3 \\ a_3, & a_5 \end{vmatrix} + \begin{vmatrix} a_2, & a_3 \\ a_3, & a_4 \end{vmatrix} + \frac{1}{9}\begin{vmatrix} a_0, & a_3 \\ a_3, & a_6 \end{vmatrix}\right)\rho^2, \\ -\Sic{22} \begin{vmatrix} a_0, & a_1, & a_2, & a_3 \\ a_1, & a_2, & a_3, & a_4 \\ a_2, & a_3, & a_4, & a_5 \\ a_3, & a_4, & a_5, & a_6 \end{vmatrix} = 0; \end{gathered}\]
that is
\[\begin{gathered} \rho^4 + (15a_2a_4 - 6a_1a_5 - 10a_3^2 + a_0a_6)\rho^2 \\ +\Sic{23} \begin{vmatrix} a_3, & a_2, & a_1, & a_0 \\ a_4, & a_3, & a_2, & a_1 \\ a_5, & a_4, & a_3, & a_2 \\ a_6, & a_5, & a_4, & a_3 \end{vmatrix} = 0; \end{gathered}\]
the coefficient of \(\rho^2\) being the well-known quadrinvariant, and the final term the meiocatalecticizant of the given function. There will consequently be four different values of \(\rho\) and four different systems of values of \(s_1\), \(s_2\), \(s_3\), expressible for each system respectively in terms of \(\rho\) by means of any three out of the four equations (R), and consequently there will be four systems of \NFolio{S2}{25}values of \(\lambda_1\), \(\lambda_2\), \(\lambda_3\), each of which may be found separately by solving the cubic equation
\[\lambda^3 - 3s_1\lambda^2 + 3s_2\lambda - s_3 = 0;\]
also \(K_0\), \(K_1\), \(K_2\), \(K_3\), \(K_4\), \(K_5\), \(K_6\) become known multiples of \(m^4\), and finally, the values of any \(\lambda\) and \(K\) system being thus determined, we may then, by means of the identity
\[\begin{gathered} p_1^6(x + \lambda_1y)^6 + p_2^6(x + \lambda_2y)^6 + p_3^6(x + \lambda_3y)^6 \\ + \mu m^4\left(\frac{K_0}{m^4}x^6 + \frac{K_1}{m^4}x^5y + \text{\&c.} + \frac{K_6}{m^4}y^6\right) = a_0x^6 + 6a_1x^5y + \text{\&c.} + a_6y^6, \end{gathered}\]
write down at will any four equations out of the seven equations therefrom resulting, and these will serve to determine linearly the values of \(p_1^6\), \(p_2^6\), \(p_3^6\), \(\mu m^4\); and consequently, by means of the equations
\[q_1 = p_1\rho_1, \quad q_2 = p_2\rho_2, \quad q_3 = p_3\rho_3\Sic{24},\]
\(q_1\), \(q_2\), \(q_3\) are known, and consequently every coefficient in
\[(p_1x + q_1y)^6 + (p_2x + q_2y)^6 + (p_3x + q_3y)^6 + \mu M\Sic{25}\]
is completely determined. But we shall hereafter return to this theory, and seek for a direct method of finding the four values of the functions
\[(p_1x + q_1y), \quad (p_2x + q_2y), \quad (p_3x + q_3y).\]

It appears from the above investigation that there are four modes of throwing \((x, y)^6\) under the assumed form which possess the remarkable property of separating into two pairs of modes, as is obvious from the fact of the resolving equation in \(\rho\) having two pairs of roots, those of the same pair being equal but of contrary signs. As this form will be of extreme value in studying the invariants of \((x, y)^6\), it may be well to consider the simplest shape to which it admits of being reduced.

We may suppose \((p_1x + q_1y)(p_2x + q_2y)(p_3x + q_3y)\) thrown under the form of \(u^3 + v^3\), the contravectant of the discriminant to which in respect to \(u\) and \(v\) is \(v^3 - u^3\), so that we may use for the canonical form the expression
\[a(u + v)^6 + b(u + \rho v)^6 + c(u + \rho^2v)^6 + \mu(u^6 - v^6),\]
where \(\rho^3 = 1\); or if we please, more simply
\[a(u + v)^6 + b(u + \rho v)^6 + c(u + \rho^2v)^6 + u^6 - v^6.\]

I may take this occasion to observe that there are generally two modes of a distinct kind for obtaining any simple concomitant; the difference (a most important practical one) consisting in the circumstance that in the one mode there are differentiations to be performed in respect to the coefficients, the consequence of which is that the whole of the operations must be gone through for obtaining the concomitant with the primitive in its \NFolio{S2}{26}most general form, and no advantage can be taken in the course of these operations of the simplification resulting from the absence of any terms in the primitive or of any other speciality therein; whereas in the other mode of derivation, where all the differentiations have to be performed quâ the variables only, the partial form may be operated with throughout. Thus, for instance, to find the contravectant to the discriminant of a cubic function the general form of the cubic must be employed, and then the special values of the coefficient\Sic{26} corresponding to a specific form of the cubic substituted at the close of the operations; but this same concomitant may also be obtained by taking the resultant of the first emanant of the given cubic and of the first emanant of its Hessian in respect to the variables of emanation, and consequently the specific form may, after this mode, be retained from the first. Thus, if we start with \(u^3 + v^3\), the Hessian is \(uv\), and the two emanants in question will be \(u^2u' + v^2v'\) and \(vu' + uv'\), the resultant of which in respect to \(u'\) and \(v'\) is \(u^3 - v^3\); or, again, if we commence with \(uvw\) subject to the relation that \(u + v + w = 0\), the Hessian will be
\[\begin{vmatrix} 0, & w, & v, & 1 \\ w, & 0, & u, & 1 \\ v, & u, & 0, & 1 \\ 1, & 1, & 1, & 0 \end{vmatrix},\]
that is to say,
\[u^2 + v^2 + w^2 - 2uv - 2uw - 2vw.\]
The two emanants will then be
\[\begin{gathered} vwu' + wuv' + uvw' \\ (u - v - w)u' + (v - w - u)v' + (w - u - v)w', \end{gathered}\]
subject to the relation
\[u' + v' + w' = 0;\]
and taking the resultant of these three equations, or, which is the same thing, of
\[\begin{gathered} vwu' + wuv' + uvw', \\ uu' + vv' + ww', \\ u' + v' + w', \end{gathered}\]
we obtain the determinant
\[\begin{vmatrix} vw, & wu, & uv \\ u, & v, & w \\ 1, & 1, & 1 \end{vmatrix},\]
which is equal to
\[vw(v - w) + wu(w - u) + uv(u - v),\]
that is to say
\[(u - v)(v - w)(w - u)\Sic{27}.\] \NFolio{S2}{27}Hence another variety of the external shape to which the canonical form for the sextic function of \(x\), \(y\) may be reduced will be
\[au^6 + bv^6 + cw^6 + \mu uvw(u - v)(v - w)(w - u).\]

I shall presently revert to the theory of the corresponding mode of reducing to their canonical forms the biquadratic and octavic functions of \(x\), \(y\), the number of solutions for which will be respectively three and five, and the discovery of which, as shown by me in the Number of the \emph{Philosophical Magazine} before adverted to, depends upon the solution of equations of the third and fifth degrees in \(\rho\) expressed by means of determinants of the third and fifth orders formed in precise correspondence with that of the fourth order, upon which, as we have found above, the reduction of the sextic function to its canonical form depends.

\UnitStart{5}{PAPER 5}{5. A Theorem on Determinants}
\NFolio{S2}{28}\PaperTitle{A Theorem on Determinants}
\SourceLine{\emph{Nouvelles Annales de Mathématiques}, \textsc{xiii}. (1854), p. 305.}
Consider the determinants
\[\begin{vmatrix} \lambda \end{vmatrix}, \quad \begin{vmatrix} \lambda, & 1 \\ 1, & \lambda \end{vmatrix}, \quad \begin{vmatrix} \lambda, & 1, & 0 \\ 2, & \lambda, & 2 \\ 0, & 1, & \lambda \end{vmatrix}, \quad \begin{vmatrix} \lambda, & 1, & 0, & 0 \\ 3, & \lambda, & 2, & 0 \\ 0, & 2, & \lambda, & 3 \\ 0, & 0, & 1, & \lambda \end{vmatrix}, \quad \begin{vmatrix} \lambda, & 1, & 0, & 0, & 0 \\ 4, & \lambda, & 2, & 0, & 0 \\ 0, & 3, & \lambda, & 3, & 0 \\ 0, & 0, & 2, & \lambda, & 4 \\ 0, & 0, & 0, & 1, & \lambda \end{vmatrix}, \quad \begin{vmatrix} \lambda, & 1, & 0, & 0, & 0, & 0 \\ 5, & \lambda, & 2, & 0, & 0, & 0 \\ 0, & 4, & \lambda, & 3, & 0, & 0 \\ 0, & 0, & 3, & \lambda, & 4, & 0 \\ 0, & 0, & 0, & 2, & \lambda, & 5 \\ 0, & 0, & 0, & 0, & 1, & \lambda \end{vmatrix};\]
the rule for forming them is obvious; working them out, we find
\[\begin{gathered} \lambda, \quad \lambda^2 - 1^2, \quad \lambda(\lambda^2 - 2^2), \quad (\lambda^2 - 1^2)(\lambda^2 - 3^2), \quad \lambda(\lambda^2 - 2^2)(\lambda^2 - 4^2), \\ (\lambda^2 - 1^2)(\lambda^2 - 3^2)(\lambda^2 - 5^2), \quad \lambda(\lambda^2 - 2^2)(\lambda^2 - 4^2)(\lambda^2 - 6^2), \end{gathered}\]
and so on.

\UnitStart{6}{PAPER 6}{6. Note on a Point of Notation}
\NFolio{S2}{29}\PaperTitle{Note on a Point of Notation}
\SourceLine{\emph{Philosophical Magazine}, \textsc{vii}. (1854), pp. 50--51.}
\textsc{It} frequently becomes important in algebraical investigations, and in the representation of results, to have a means of expressing that the sign \(+\) or \(-\) is to be affixed to an algebraical expression, according as certain indices \(\theta_1\), \(\theta_2\), \(\theta_3 \ldots \theta_n\) which occur therein, and which represent the natural numbers from 1 to \(n\) in some regular or irregular order, can be derived from the fundamental arrangement \(1, 2, 3 \ldots n\) by an even or by an odd number of interchanges. An example of this occurred in my short paper in the last Number of the \emph{Philosophical Magazine}, on the extension of Lagrange's Rule of Interpolation, where I used to denote that such a choice of signs was to be made, the awkward and unsuggestive symbol “?” There exists, however, a very simple algebraical mode of denoting the presence of the factor \(+1\) or \(-1\), according to the order of the natural numbers in the scale \(\theta_1\), \(\theta_2\), \(\theta_3 \ldots \theta_n\).

\(\zeta\) has been always consecrated by me to the purpose of signifying that the product of the squared differences is to be taken of the elements with which it is in regimen; and in the paper adverted to I introduced the highly convenient new symbol \(\zeta^{\frac{1}{2}}\) to denote that the product is to be taken of the simple differences obtained by subtracting from each element in regimen therewith every subsequent element in the arrangement of the elements as set down. By aid of this new symbol \(\zeta^{\frac{1}{2}}\), the positive or negative character of any permutation, as \(\theta_1\), \(\theta_2 \ldots \theta_n\), can be completely expressed; for
\[\zeta^{\frac{1}{2}}(\theta_1, \theta_2, \theta_3 \ldots \theta_n) \div \zeta^{\frac{1}{2}}(1, 2, 3 \ldots n)\]
will be \(+1\) or \(-1\) according as \(1, 2, 3 \ldots n\) and \(\theta_1\), \(\theta_2\), \(\theta_3 \ldots \theta_n\) belong to the same group, or to opposite groups in the natural dichotomous separation of the permutations of the \(n\) symbols in question, and thereby the desired object of giving a functional representation of the ambiguous sign is perfectly attained.

\UnitStart{7}{PAPER 7}{7. Note on the “Enumeration of the Contacts of Lines and Surfaces of the Second Order.”}
\NFolio{S2}{30}\PaperTitle{Note on the “Enumeration of the Contacts of Lines and Surfaces of the Second Order.”}
\SourceLine{\emph{Philosophical Magazine}, \textsc{vii}. (1854), pp. 331--334.}
\textsc{In} the month of February, 1851, I gave in this \emph{Magazine} an \emph{à priori} and exhaustive process, founded upon the method of determinants, for determining every different kind of simple or collective contact capable of happening between lines and surfaces, and in general between all loci (whether intraspatial or extraspatial) of the second order. The question was shown to resolve itself into that of determining the number of singular relations capable of existing between two quadratic homogeneous functions of any given degree. My object in the paper referred to was actually to calculate the geometrical and analytical characters of these contents\Sic{29} and singularities for intraspatial loci, that is loci representable by homogeneous quadratics of two, three, and four variables; but I incidentally appended a statement of the number of such for loci of five, six, seven, and eight variables, without, however, dwelling upon the means of representing the general law. This statement is, however, affected with certain inaccuracies of computation which will be presently pointed out.

It will be at once apparent, from an inspection of the principle of my method, that it remains equally applicable (\emph{mutatis mutandis}) to the more general question of determining the relative singularities (in character and amount) of two functions, each linear in respect of two systems of variables \(x_1\), \(x_2 \ldots x_n\); \(x_1'\), \(x_2' \ldots x_n'\); which species of functions degenerate into quadratic forms, when the two systems of variables become identical so as to coalesce into a single system. Some researches of Mr Cayley into the autometamorphic substitutions of quadratic forms (meaning thereby the linear substitutions which leave the form unaltered) required him to consider the nature of the singular relations capable of existing between two linear substitutions, which is precisely the question, differently stated, of the singular relations \NFolio{S2}{31}connecting two lineo-linear functions above adverted to; accordingly, I am indebted to Mr Cayley for making an observation on the effect of my rule for finding such singularities, which leads to a most elegant formulization of the number of singularities in question, and which I proceed to introduce to the notice of my readers.

If \(U\) and \(V\) be two quadratic functions, each of \(n\) variables, and if we call \(D\) the discriminant of \(U + \lambda V = D(\lambda)\), \(D(\lambda)\) will be a function of \(\lambda\) of the \(n\)th degree. Now, first, I have observed that if any of these \(n\) roots be repeated any number of times, there will be a corresponding degree of singularity about one of the points of intersection of the loci represented by \(U = 0\), \(V = 0\); so that if the \(n\) roots of \(D(\lambda)\) be made up of \(r_1\) roots \(a_1\), \(r_2\) roots \(a_2\), \(r_3\) roots \(a_3\), \&c., there will be an \emph{inclusive singularity} \(r_1\) at one point, \(r_2\) at another, \(r_3\) at a third, and so on---by \emph{inclusive singularity} meaning a number one unit greater than the index of singularity properly so termed; the inclusive-singularity at an \emph{ordinary} intersection being called 1, at a point of simple singularity 2, of double singularity 3, and in general at a point of the \((r-1)\)th degree of singularity \(r\).

Hence the total-inclusive singularity (which is an unit greater than the total-singularity, properly so called) may be broken up into as many partial heaps of inclusive-singularity as there are modes of decomposing \(n\) into integers. We may now confine our attention exclusively to the different modes in which a given amount of inclusive-singularity at a single point admits of subdivision into distinct species of singularity, for which I have given in my paper referred to the following rule: The minor systems of determinants corresponding to the matrix of \(U + \lambda V\) are to be considered in succession; and if \(a\) be any root of the complete determinant of the matrix occurring \(r\) times, every hypothesis is to be exhausted as regards the number of times in which \((\lambda - a)\) may be conceived to enter as a factor into each of the system of 1st minors, into each minor of the system of 2nd minors, into each minor of the system of 3rd minors, and so on; the number of such hypotheses being limited by the condition that, if \emph{quoad} the root \(a\), \((\lambda - a)^{k_1}\), \((\lambda - a)^{k_2}\), \((\lambda - a)^{k_3}\) be the greatest common factors respectively to three consecutive systems of minor determinants, \(k_1\) must be not less than \(2k_2 - k_3\). Here steps in the beautiful observation of Mr Cayley, that the question of assigning the different species of singularities respondent to the factor \(a\) supposed to occur \(r\) times, is, by virtue of the above condition, tantamount precisely to that of assigning the total number of decreasing\Fn{Such a series must, from its very nature, be \emph{always} decreasing or increasing in the same direction.} series of positive integers, commencing with a given number \(r\), subject to the condition that the second differences shall be all positive; which (he adds), calling the successive second differences \(\delta\), \(\delta'\), \(\delta''\), \&c., is tantamount to finding \NFolio{S2}{32}the number of ways that the equation \(r = \delta + 2\delta' + 3\delta'' + \text{\&c.}\), admits of being solved by positive integers, which is obviously the same as the number of modes in which \(r\) admits of being decomposed into positive integer parts. Thus the idea of partition, which arises naturally in the first part of the process (that, namely, of the decomposition of the collective inclusive-singularity in every possible way into modes of distributive inclusive-singularity), reappears quite unexpectedly (it may almost be said miraculously), and as the result of an analytical transformation in the second part of the same.

It should be observed that the case of complete coincidence between \(U\) and \(V\), which, supposing them to be functions of \(n\) variables, corresponds to the supposition of the same factor occurring respectively \(n\) times, \((n-1)\) times, \((n-2)\) times, \&c., 2 times and 1 time in the complete determinant, the 1st minor system, the 2nd minor system, \&c., the \((n-2)\)th minor system and the \((n-1)\)th minor system respectively, is here taken as the highest case of singularity; this and the case of non-singularity, which also adds a unit to the index of singularity, properly so called, will together make a difference of two units in the numbers given by me in the paper referred to, which numbers will accordingly be 3, 6, 14, \&c., in lieu of 1, 2\Sic{30}, 12\Fn{These numbers refer to quadratic homogeneous functions, containing respectively 2, 3, 4, \&c. variables. For the case of functions containing but one variable there is no distinction between coincidence and unrelatedness, and the number of modes of relation is a single unit.}, \&c. We are now enabled to give the following simple statement of the law for determining the total number of singularities which can exist between two quadratic forms of \(n\) variables (or if we like so to say, more generally between two linear substitution-systems of the \(n\)th order), namely the number of the singularities (including absolute unrelatedness and entire coincidence within the purview of the term) is the index of double decomposition into parts of the number \(n\). To raise up in the mind a clear conception of the idea of double decomposition, we may proceed as follows: First. Suppose a state of things in which a body is supposed to be determined completely, provided that the number of molecules which it contains, and the different number of atoms in each molecule are given, the index of simple decomposition, that is of ordinary partitionment of the number of\Sic{31} \(n\), will be the number of different bodies which are capable of being formed out of \(n\) atoms. Now imagine that, for the complete determination of a body, another step in the hierarchy of aggregation is to be taken into account, and that we must know for this purpose not only the number of molecules in the body and the number of atoms in each molecule, but also the number of monads in each atom; the number of bodies (differing by definition) capable of being formed out of \(n\) monads will then represent what I mean by the index of double decomposition of (or if we like so to say), to the modulus, \(n\). And it is obvious that this idea admits of indefinite extension, and that we may speak of the index of decomposition of any order of multiplicity (single, double, treble, \&c.) of, or to the modulus, \(n\).

\NFolio{S2}{33}For single decomposition it is well known and immediately obvious, that the indices to the successive moduli given by the rational numbers in regular progression will be the coefficients of \(x\), \(x^2\), \(x^3\), \&c. in the continued product
\[(1-x)^{-1}(1-x^2)^{-1}(1-x^3)^{-1} \text{ \&c. \emph{ad inf.}};\]
calling these \(n_1\), \(n_2\), \(n_3\), \&c., it is of course obvious, as Mr Cayley has observed, that the indices of double decomposition to the same successive moduli will be the coefficients of the same arguments \(x\), \(x^2\), \(x^3\), \&c., in the continued product
\[(1-x)^{-n_1}(1-x^2)^{-n_2}(1-x^3)^{-n_3} \text{ \&c. \emph{ad inf.}};\]
and by aid of this formula he has calculated (with extreme facility) the indices in question up to the modulus 11, and found that they form the series 1, 3, 6, 14, 27, 58, 111, 223, 424, 817, 1527, which accordingly is the series representing the number of singularities capable of existing between quadratic loci commencing with 1 and ending with 11 variables.

The values of \(n_1\), \(n_2\), \(n_3, \ldots n_{11}\), \&c. themselves are given in Euler's introduction, and are respectively
\[1, 2, 3, 5, 7, 11, 15, 22, 30, 42, 56, \text{\&c.},\]
which numbers will accordingly represent to their respectively corresponding moduli the number of \emph{classes} of singularity, whether these classes be defined with reference to the different modes of distribution of the total collective singularity about different points, or with reference to the degree of the lowest system of minor determinants of the matrix to the determinant to \(U + \lambda V\) having one or more factors in common, which latter is the mode of forming the classes adopted by me in the “Enumeration.”

Let me be permitted to express the satisfaction which I have felt in finding this theory, which appeared to be doomed to hopeless oblivion, thus unexpectedly, after three years of interment, coming back to life, and at once filling a desired place in analytical researches pursued with apparently a totally different aim.

\UnitStart{8}{PAPER 8}{8. Note on a Formula by Aid of which and of a Table of Single Entry the Continued Product of any Set of Numbers (or at Least a Given Constant Multiple Thereof) May be Effected by Additions and Subtractions Only Without the Use of Logarithms}
\NFolio{S2}{34}\PaperTitle{Note on a Formula by Aid of which and of a Table of Single Entry the Continued Product of any Set of Numbers (or at Least a Given Constant Multiple Thereof) May be Effected by Additions and Subtractions Only Without the Use of Logarithms}
\SourceLine{\emph{Philosophical Magazine}, \textsc{vii}. (1854), pp. 430--436.}
\Head{\textsc{Introduction.}}
\textsc{The} remark to which this note refers is not new; it has been well observed somewhere in Gergonne's \emph{Annales} (Mr Cayley being my informant), that by aid of the formula \(4ab = (a+b)^2 - (a-b)^2\) the question of finding the product of two numbers is virtually reduced to a process of addition and subtraction, and of finding the values of two squares out of a table of squares. If the two factors \(a\) and \(b\) are both even or both odd, the formula ought to be changed into
\[ab = \left(\frac{a+b}{2}\right)^2 - \left(\frac{a-b}{2}\right)^2;\]
if one of them is odd and the other even, we may employ the formula
\[ab = \left(\frac{a+b-1}{2}\right)^2 - \left(\frac{a-b+1}{2}\right)^2 + a.\]

So, again, for the product of three numbers, there exists the analogous formula
\[24abc = (a+b+c)^3 - (a+b-c)^3 - (b+c-a)^3 - (c+a-b)^3.\]

\Head{\textsc{Object of the Paper.}}
The object of this brief note is to exhibit and demonstrate the generalization of the above formulæ, that is, to express the product of any \(n\) quantities \(a_1\), \(a_2\), \(a_3, \ldots a_n\) under the form of the sum of powers of simple linear functions of \(a_1\), \(a_2, \ldots a_n\). This may be done as follows:

\NFolio{S2}{35}\Head{\textsc{General Formula.}}
Let
\[\theta_1, \theta_2, \theta_3, \ldots \theta_n\]
be disjunctively equal to
\[1, 2, 3, \ldots n,\]
then
\[\begin{aligned} & 2.4.6 \ldots (2n)a_1a_2 \ldots a_n \\ & = (a_{\theta_1} + a_{\theta_2} + a_{\theta_3} + \ldots + a_{\theta_n})^n - \Sigma(-a_{\theta_1} + a_{\theta_2} + \ldots + a_{\theta_n})^n \\ & + \Sigma(-a_{\theta_1} - a_{\theta_2} + a_{\theta_3} + \ldots + a_{\theta_n})^n + \text{\&c.} \\ & + (-)^n(-a_{\theta_1} - a_{\theta_2} - \ldots - a_{\theta_n})^n, \end{aligned}\]
which I call the principal equation.

\Head{\textsc{Demonstration of the Principal Equation.}}
Let
\[\phi_1, \phi_2, \phi_3, \ldots \phi_{n-1}\]
be disjunctively equal to
\[1, 2, 3, \ldots (n-1),\]
then it is easily seen that
\[\begin{aligned} (a_{\theta_1} + a_{\theta_2} + \ldots + a_{\theta_n})^n &= (a_{\phi_1} + a_{\phi_2} + \ldots + a_{\phi_{n-1}} + a_n)^n \\ \Sigma(-a_{\theta_1} + a_{\theta_2} + \ldots + a_{\theta_n})^n &= (a_{\phi_1} + a_{\phi_2} + \ldots + a_{\phi_{n-1}} - a_n)^n \\ & + \Sigma(-a_{\phi_1} + a_{\phi_2} + \ldots + a_{\phi_{n-1}} + a_n)^n \\ \Sigma(-a_{\theta_1} - a_{\theta_2} + \ldots + a_{\theta_n})^n &= \Sigma(-a_{\phi_1} + a_{\phi_2} + \ldots + a_{\phi_{n-1}} - a_n)^n \\ & + \Sigma(-a_{\phi_1} - a_{\phi_2} + \ldots + a_{\phi_{n-1}} + a_n)^n \\ \text{\&c.} \quad &= \quad \text{\&c.} \\ \Sigma(-a_{\theta_1} - a_{\theta_2} \ldots - a_{\theta_{n-1}} + a_{\theta_n})^n &= \Sigma(-a_{\phi_1} - a_{\phi_2} \ldots - a_{\phi_{n-2}} + a_{\phi_{n-1}} - a_n)^n \\ & + (-a_{\phi_1} - a_{\phi_2} \ldots - a_{\phi_{n-1}} + a_n)^n \\ (-a_{\theta_1} - a_{\theta_2} \ldots - a_{\theta_{n-1}} - a_{\theta_n})^n &= (-a_{\phi_1} - a_{\phi_2} \ldots - a_{\phi_{n-1}} - a_n)^n. \end{aligned}\]
Hence it is apparent that when \(a_n = 0\), the right-hand side of the so-called principal equation spontaneously vanishes; it will therefore always contain \(a_n\) as a factor, and by parity of reasoning it will contain every one of the quantities \(a_1\), \(a_2, \ldots a_n\) as a factor, and will consequently be equal to the product \(a_1a_2 \ldots a_n\) multiplied by a numerical factor, which, by making \(a_1\), \(a_2, \ldots a_n\) each equal to unity, is readily seen to be
\[2^n \times (1.2.3 \ldots n),\]
or if we please so to say, \(2.4.6 \ldots (2n)\). \textsc{q. e. d.}

\NFolio{S2}{36}\Head{\textsc{Conclusion.}}
If \(n\) is odd and be called \(2m+1\), we have
\[\begin{aligned} & 4.6.8 \ldots (2n)a_1a_2 \ldots a_n \\ & = (a_{\theta_1} + a_{\theta_2} + \ldots + a_{\theta_n})^n - \Sigma(-a_{\theta_1} + a_{\theta_2} + \ldots + a_{\theta_n})^n \\ & + \Sigma(-a_{\theta_1} - a_{\theta_2} + a_{\theta_3} + \ldots + a_{\theta_n})^n \mp \text{\&c.} \\ & + (-)^m\Sic{32}(-a_{\theta_1} - a_{\theta_2} \ldots - a_{\theta_m} + a_{\theta_{m+1}} + a_{\theta_{m+2}} + \ldots + a_{\theta_n})^n; \end{aligned}\]
and if \(n\) be even and be called \(2m\), we have
\[\begin{aligned} & 4.6.8 \ldots (2n)a_1a_2 \ldots a_n \\ & = (a_{\theta_1} + a_{\theta_2} + \ldots + a_{\theta_n})^n - \Sigma(-a_{\theta_1} + a_{\theta_2} + \ldots + a_{\theta_n})^n \\ & + \Sigma(-a_{\theta_1} - a_{\theta_2} + a_{\theta_3} + \ldots + a_{\theta_n})^n \mp \text{\&c.} \\ & + \frac{1}{2}(-)^m\Sigma(-a_{\theta_1} - a_{\theta_2} \ldots - a_{\theta_m} + a_{\theta_{m+1}} + a_{\theta_{m+2}} + \ldots + a_{\theta_n})^n; \end{aligned}\]
where, it should be observed, that the last term is made up of integer parts, notwithstanding the presence of the factor \(\frac{1}{2}\), which factor may be construed as only serving to denote that, of any pair of complementary linear functions of those which enter into this term, such as
\[-a_{q_1} - a_{q_2} \ldots - a_{q_m} + a_{q_{m+1}} + a_{q_{m+2}} + \ldots + a_{q_n}\]
and
\[-a_{q_{m+1}} - a_{q_{m+2}} \ldots - a_{q_n} + a_{q_1} + a_{q_2} + \ldots + a_{q_m},\]
one only is to be retained. The entire term is of course made up exclusively of such pairs.

\Head{\textsc{Corollary.}}
If \(R(a_1, a_2, \ldots a_n)\) denote any symmetrical algebraic function whatever of \(a_1\), \(a_2, \ldots a_n\),
\[\SumS{0}{i}{n}\SumS{0}{\theta}{\nu_i}(-)^iR(-a_{\theta_1}, -a_{\theta_2}, \ldots -a_{\theta_i}, a_{\theta_{i+1}}, a_{\theta_{i+2}}, \ldots a_{\theta_n})\]
will contain \(a_1a_2a_3 \ldots a_n\) as a factor. In this formula \(\nu_i\) denotes the number of combinations of \(n\) things taken \(i\) together.

\Head{\textsc{Postscript.}}
In constructing a table of single entry for applying the formula
\[4ab = (a+b)^2 - (a-b)^2,\]
that is,
\[ab = \frac{1}{4}(a+b)^2 - \frac{1}{4}(a-b)^2,\]
it is only necessary to retain the integer part of the quarters of the squares of all the numbers from 2 to the sum of the highest of the values of \(a\) and \(b\) to which the application of the table is proposed to be restricted, because the \NFolio{S2}{37}fractional parts of \(\left(\frac{a+b}{2}\right)^2\) and \(\left(\frac{a-b}{2}\right)^2\) will always destroy one another. A table for the multiplication of a ternary set of factors by means of the formula
\[abc = \frac{1}{24}(a+b+c)^3 - \frac{1}{24}(a+b-c)^3 - \frac{1}{24}(a-b+c)^3 - \frac{1}{24}(-a+b+c)^3\]
will imply the registration of the values of the 24th parts of\Sic{33} all numbers up to the highest value of \((a+b+c)\), and it becomes a question of some practical interest to determine in what way the fractional remainders of these 24th parts are to be dealt with.

The formula last written may give rise to either of the two subjoined cases, according as the numbers \(a\), \(b\), \(c\) correspond or not to the lengths of a possible triangle, namely:
\[abc = \frac{1}{24}N_1^3 - \frac{1}{24}N_2^3 - \frac{1}{24}N_3^3 - \frac{1}{24}N_4^3, \tag{1}\]
or
\[abc = \frac{1}{24}N_1^3 + \frac{1}{24}N_2^3 - \frac{1}{24}N_3^3 - \frac{1}{24}N_4^3, \tag{2}\]
the quantities \(N_1\), \(N_2\), \(N_3\), \(N_4\) being all supposed to represent positive integers.

A very little consideration will show, that if we neglect fractions in the table there may be entailed an error of 2, 1, 0, or \(-1\). Whether the error is, on the one hand, an error of an even order (namely, 0 or 2), or, on the other hand, of an odd order (namely, 1 or \(-1\)), would be at once obvious by looking to see whether the formula, after neglecting the fractions, gave an odd result when the result ought to be odd, and an even result when the result ought to be even, or \emph{vice versâ.} And the nature of the result as to whether it \emph{ought} to be odd or even could be immediately inferred from observing whether \(a\), \(b\), \(c\) were or were not all of them odd numbers. But there would still remain an ambiguity in the correction to be applied in either case, arising from the doubt whether it should be zero or 2 in the one case, or whether it should be \(+1\) or \(-1\) in the other case.

This ambiguity might of course be removed by inserting in the table employed the first decimal place of \(\frac{N^3}{24}\), and increasing the decimal part in the final result to unity, or lowering it to zero, according as its value might be greater or less than \(\frac{1}{2}\); and it would be easy to ascertain the limits within which the decimal digit in the result must lie, and the range of values (of which 5 is one) from which it is excluded. The same end may, however, be gained much more elegantly and expeditiously, and by a method more closely analogous to that employed for the evolution of binary products, by the intervention of a very simple expedient.

\NFolio{S2}{38}The cubic residues in respect to the modulus 24 are easily verified to be as follows: 0, 1, 3, 5, 7, 8, 9, 11, 13, 15, 16, 17, 19, 21, 23. Let the tabular value of \(\frac{N^3}{24}\) be made \(\left[\frac{N^3}{24}\right] + K_N\), where \(\left[\frac{N^3}{24}\right]\) means the integer part of the quantity within the brackets, and \(K_N\) may have any one of the three values \(0\), \(\frac{1}{2}\), \(1\), namely:

\(K_N = 0\) when the remainder of \(N^3\) to the divisor 24 is 0, 1, 3 or 5;

\(K_N = \frac{1}{2}\) when the said remainder is 7, 8, 9, 11, 13, 15, 16 or 17; and

\(K_N = 1\) when the remainder is 19, 21 or 23; and let \(\left[\frac{N^3}{24}\right] + K_N\) be called the cubic respondent to \(N\), and be denoted by \(R(N)\); and let the exact value of \(\frac{N^3}{24}\) be called \(R'(N)\).

Let
\[\begin{aligned} & R'(a+b+c) - R'(a+b-c) - R'(a-b+c) - R'(-a+b+c) \\ & = R(a+b+c) - R(a+b-c) - R(a-b+c) - R(-a+b+c) + \Delta. \end{aligned}\]

If in general we write \(R'(n) - R(n) = E(n)\), \(\Delta\) must be of one or the other of the two forms
\[E(n_1) - E(n_2) - E(n_3) - E(n_4),\]
or
\[E(n_1) + E(n_2) - E(n_3) - E(n_4),\]
where \(n_1\), \(n_2\), \(n_3\), \(n_4\) are supposed to be all positive integers. Now it is easily seen that \(E(n)\) always lies within the limits \(\pm\frac{5}{24}\); that is to say, it may reach up to \(\frac{5}{24}\) or down to \(-\frac{5}{24}\), but can never transgress these values in either direction. Hence it is obvious that \(\Delta\), which is made up of four terms, each of the form \(E(n)\), can never be so great as \(+1\) or so small as \(-1\), and consequently \(\Delta\) can only have one of the three values \(+\frac{1}{2}\), \(0\), \(-\frac{1}{2}\).

Hence, then, we may work with the tabular cubic respondents in lieu of the exact cubic respondents; if the result is an integer, it is good without any correction; if it is a fraction, \(\frac{1}{2}\) must be added to, or taken away from it. And to ascertain which of these processes is to be applied, it is only necessary to consider whether the three factors to be multiplied are or are not all of them odd.

In practically constructing a table of cubic respondents, it would not be necessary actually to insert the fraction \(\frac{1}{2}\) in any case; a dot over, or a stroke through the last integer, would serve to denote that this fraction was to be understood.

\NFolio{S2}{39}A table of quadratic respondents (that is, of the integer parts of the fourths of the square numbers) up to the base 20,000, has been actually constructed and published by a M. Antoine Voisin, under the title “Tables des Multiplications ou Logarithmes de Nombres entiers depuis 1 jusqu'à 20,000, au moyen desquelles on peut multiplier tous les nombres qui n'excèdent pas 20,000 par 20,000,” \&c. 12mo. à Paris, Firmin Didot, 1817. A copy of this is in Mr J. T. Graves's valuable mathematical library at Cheltenham.

By logarithms the author intends the same quantities as I term respondents, certainly a less objectionable and safer term to employ. There appears to be an error in the title in affirming that any two numbers, not separately exceeding 20,000, may be multiplied by aid of these tables, as the sum of the two factors ought not to exceed 20,000. Mr Peter Gray, so favourably known to an important section of the public as the author of many useful tables, has informed me that Major Shortredd, now in India, has computed a table of quadratic respondents extending to the argument 200,000, which he is taking measures to have published. Such tables would be very useful to computers, as they would serve for the multiplication of any two numbers whatever not containing more than five figures each. I should like to see a table of cubic respondents up to 30,000 appended to this work\Fn{The best practical mode of using and arranging such a table I find, after much thought and consideration, would be as follows. It is easy to add two quantities and subtract their sum from a third by a single operation. If, then, \(a\), \(b\), \(c\) are the three numbers whose product it is required to find, they should be written under one another; and against (\(a\)) should be set the value of \(a-b-c\); against (\(b\)), that of \(b-a-c\); and against (\(c\)), that of \(c-a-b\); under these three last results should be written the value of \(a+b+c\); of the three former, two at least must be, all \emph{may} be negative; their values arithmetically expressed will be of the form \(K(10,000)+N\), where \(K\) is 0, 1 or 2. In order that the final process of combining the 4 cubes may be made purely additive, the tables should show the values of \((10,000)^3\) less the respondent to \(K(10,000)+N\), when \(K\) is 1 or 2 for all values of \(N\) from 1 to 9999. These complements to the respondents of the simple or augmented complements of \(N\) may be termed respectively the simply and doubly affected respondents of \(N\), but in using the tables no distinction need be drawn between the respondents and the affected respondents. The arrangement of the tables will be as follows. In each page there will be a column for the arguments, which will extend from 1 to 9999, and five other columns containing respondents and bearing respectively for their headings the numbers \(\bar{2}\), \(\bar{1}\), 0, 1, 2. The four quantities formed by addition, or by addition and subtraction, from \(a\), \(b\), \(c\), will all be of the form \(K\nu_1\nu_2\nu_3\nu_4\) (\(\nu_1\), \(\nu_2\), \(\nu_3\), \(\nu_4\) denoting respectively some one or other of the digits from 0 to 9), and \(K\) being one of the five symbols \(\bar{2}\), \(\bar{1}\), 0, 1, 2; the value corresponding to \(\nu_1\nu_2\nu_3\nu_4\) will then be sought for in its proper column (according to the value of the guiding figure \(K\)), and the sum of the four values so found will be taken (the last figure to the left, which will be 2 or 3, being rejected). This result, affected, if necessary, with the proper correction of \(\pm\frac{1}{2}\), will express the value of \(abc\).}.

\UnitStart{9}{PAPER 9}{9. On Some New Theorems in Arithmetic}
\NFolio{S2}{40}\PaperTitle{On Some New Theorems in Arithmetic}
\SourceLine{\emph{Philosophical Magazine}, \textsc{viii}. (1854), pp. 187--190.}
\textsc{Let} \(S_i(a,\penalty300  b,\penalty300  c,\penalty300  \ldots k,\penalty300  l)\) denote, as is not unusual, the complete sum of the products of the elements (\(n\) in number) \(a\), \(b\), \(c, \ldots k\), \(l\), combined in every possible way \(i\) together. Let \(\ddot{S}_i(a,\penalty300  b,\penalty300  c,\penalty300  \ldots k,\penalty300  l)\) denote the sum of the products of the same elements combined \(i\) together, but so that all combinations are excluded in which any two consecutive elements as \(a\) and \(b\), or \(b\) and \(c, \ldots\) or \(k\) and \(l\), appear simultaneously. \(S_i\) may be termed a complete sum of \(i\)th products, and \(\ddot{S}_i\) a sum of products of \emph{anakolouthic} elements, or briefly an anakolouthic sum of \(i\)th products. If we expand the continued fraction
\[\frac{1}{\rho+}\,\frac{a}{\rho+}\,\frac{b}{\rho+}\,\ldots\,\frac{k}{\rho+}\,\frac{l}{\rho},\]
it will be easily found to take the form
\[\frac{\rho^{n-1} + \ddot{S}_1'\rho^{n-3} + \ddot{S}_2'\rho^{n-5} + \text{\&c.}}{\rho^n + \ddot{S}_1\rho^{n-2} + \ddot{S}_2\rho^{n-4} + \text{\&c.}};\]
where \(\ddot{S}_i'\) is intended to denote the anakolouthic sum of the \(i\)th products of \(b\), \(c, \ldots l\), and \(\ddot{S}_i\) the anakolouthic sum of the \(i\)th products of \(a\), \(b\), \(c, \ldots l\).

It is this fact, and the close relation of reciprocity in which the generating continued fraction for anakolouthic sums stands to ordinary continued fractions (a reciprocity which becomes more apparent when \(\rho\) is made unity), which gives a peculiar importance to the theory of anakolouthic sums of the kind denoted by \(\ddot{S}\); otherwise we might be tempted to embark upon a premature generalization, extending the force of the term anakolouthic so as to denote by \(\dddot{S}\) a sum of products in which no \emph{three} consecutive elements came together, \(\ddddot{S}\) a sum of products in which no four consecutive elements came together, and so on; these more general forms of anakolouthic sums may hereafter merit and reward attention, but my present business will be exclusively with a statement of some remarkable properties which have accidentally fallen under my observation, of anakolouthic sums of the kind first mentioned, and referring to elements formed in a manner presently to be \NFolio{S2}{41}explained, from the natural progression of numbers. In order to familiarize the reader with the construction of anakolouthic series, I subjoin the following examples:
\[\begin{aligned} \ddot{S}_1(abcde) &= a + b + c + d + e, \\ \ddot{S}_2(abcde) &= ac + ad + ae + bd + be + ce, \\ \ddot{S}_3(abcde) &= ace, \\ \ddot{S}_4(abcde) &= 0, \\ \ddot{S}_4(abcdef) &= 0, \\ \ddot{S}_4(abcdefg) &= aceg, \\ \ddot{S}_4(abcdefgh) &= aceg + aceh + b\Sic{34}dfh. \end{aligned}\]

\emph{First Theorem.} Let \(n\) be any odd number; form the \(\frac{1}{2}(n-1)\) elements
\[n, \quad 2(n-1), \quad 3(n-2) \ldots \frac{n-1}{2}.\frac{n+3}{2};\]
the anakolouthic sum of the \(i\)th products of these elements is equal to the \(i\)th power of negative unity into the complete sum of the \(2i\)th products of the elements \(n\), \(-(n-2)\), \((n-4), \ldots \pm 1\). Thus suppose \(n = 7\), the elements for the anakolouthic sums will be
\[7, 12, 15;\]
and for the complete sums,
\[7, -5, 3, -1;\]
and we find
\[\begin{gathered} \ddot{S}_1(7, 12, 15) = 7 + 12 + 15 = 34, \quad S_2(7, -5, 3, -1) = -7.3 - 5.2 - 3 = -34, \\ \ddot{S}_2(7, 12, 15) = 7.15 = 105, \quad S_4(7, -5, 3, -1) = 1.3.5.7 = 105. \end{gathered}\]

Or, again, if \(n = 9\), the one set of elements will be
\[9, 16, 21, 24,\]
and the other set
\[9, -7, 5, -3, 1;\]
and we have
\[\begin{aligned} & \quad -(9 + 16 + 21 + 24) = -70 = 9 \times (-4) + 7(-3) + 5(-2) + 3(-1), \\ & 9.21 + 9.24 + 16.24 \\ & \quad = 789 = 9.7.5.3 + 9.7.3.1 - 9.7.5.1 - 9.5.3.1 + 7.5.3.1. \end{aligned}\]

\emph{Second Theorem.} Take away the last element belonging to the anakolouthic group above written, so as to reduce the elements to the following sequence:
\[n, \quad 2(n-1), \quad 3(n-2) \ldots \frac{n-3}{2}.\frac{n+5}{2};\]
\(\frac{1}{2}(n+1)\) times the anakolouthic sum of \(i\)th products of this sequence will be equal to \((-1)^i\) multiplied by the complete sum of the \((2i+1)\)th products \NFolio{S2}{42}of the series \(n\), \(-(n-2)\), \((n-4), \ldots \pm 1\). Thus if \(n = 9\), the two series of elements are respectively
\[9, 16, 21; \quad 9, -7, 5, -3, 1;\]
and we find
\[\begin{aligned} & 5.1 = 9 - 7 + 5 - 3 + 1, \\ & 5.(9 + 16 + 21) = 230 = 9.7.5 - 9.7.3 + 9.7.1 + 9.5.3 - 9.5.1 \\ & \quad + 9.3.1 - 7.5.3 + 7.5.1 - 7.3.1 + 5.3.1, \\ & 5.(9.21) = 9.7.5.3.1. \end{aligned}\]

I now pass on to the cases where \(n\) is an even number.

\emph{Third Theorem.} Let \(n\) be of the form \(4m + k\), where \(k\) is zero or 2; construct the sequence
\[1.n, \quad 2(n-1), \quad 3(n-2) \ldots \left(\frac{n}{2} - 1\right)\left(\frac{n}{2} + 2\right);\]
the \(i\)th anakolouthic series of products formed out of these elements is equal to the \(i\)th complete series of products formed out of the elements \((n-2)^2\), \((n-6)^2, \ldots (k+2)^2\).

\emph{Ex.} Let \(n = 10\), the two sequences will be
\[\begin{aligned} & 10, 18, 24, 28, \\ & 64, 16, \end{aligned}\]
and we have
\[\begin{gathered} 10 + 18 + 24 + 28 = 80 = 64 + 16, \\ 10.24 + 10.28 + 18.28 = 1024 = 64.16. \end{gathered}\]

So, if \(n = 12\), the two sequences will be
\[\begin{aligned} & 12, 22, 30, 36, 40, \\ & 100, 36, 4; \end{aligned}\]
and we have
\[\begin{aligned} & 12 + 22 + 30 + 36 + 40 = 140 = 100 + 36 + 4, \\ & 12.(30 + 36 + 40) + 22.(36 + 40) + 30.40 = 4144 \\ & \quad = 100.36 + 100.4 + 36.4, \\ & 12.30.40 = 4.36.100. \end{aligned}\]

\emph{Fourth Theorem.} If \(n\) be any even number, and we form the three sequences
\[\begin{aligned} & 1.n, \quad 2(n-1), \quad 3(n-2) \ldots \frac{n}{2}\left(\frac{n}{2} + 1\right), \\ & 1.(n+2), \quad 2(n+1), \quad 3(n) \ldots \frac{n}{2}\left(\frac{n}{2} + 3\right), \\ & 1.n, \quad 2(n-1), \quad 3(n-2) \ldots \left(\frac{n}{2} - 2\right)\left(\frac{n}{2} + 3\right), \end{aligned}\] \NFolio{S2}{43}the \(i\)th anakolouthic sum in respect to the second sequence less the \(i\)th anakolouthic sum in respect to the first sequence is equal to \(\frac{n}{2}\left(\frac{n}{2} + 1\right)\) into the \((i-1)\)th anakolouthic sum in respect to the third sequence.

\emph{Ex.} Take the three sequences
\[\begin{matrix} 1.10, & 2.9, & 3.8, & 4.7, & 5.6, \\ 1.12, & 2.11, & 3.10, & 4.9, & 5.8, \\ 1.10, & 2.9, & 3.8. & & \end{matrix}\]
These, written out with simple elements, are as follows:
\[\begin{matrix} 10 & 18 & 24 & 28 & 30, \\ 12 & 22 & 30 & 36 & 40, \\ 10 & 18 & 24; & & \end{matrix}\]
and we have
\[\begin{aligned} & (12 + 22 + 30 + 36 + 40) - (10 + 18 + 24 + 28 + 30) = 30.1, \\ & \{12.(30 + 36 + 40) + 22.(36 + 40) + 30.40\} \\ & - \{10.(24 + 28 + 30) + 18.(28 + 30) + 24.30\} \\ & \quad = 4144 - 2584 = 1560 = 30.(10 + 18 + 24), \\ & 12.30.40 - 10.24.30 = 14400 - 7200 = 7200 = 30.(10.24). \end{aligned}\]

These four theorems are only particular cases of one much more general relating to a determinant, to which I was led by my method of integrating the system of two partial differential equations to the general invariant of a function or system of functions of two variables. In like manner the integration of the system of \(t\) partial differential equations to the general invariant of a function or system of functions of \(t\) variables conducts to a determinant\Fn{The integration of this system of equations always depends essentially upon the integration of one homogeneous equation which is doubly linear, that is of the first degree in the variables, and also of the first degree in respect to the order of the differentiations; such an equation can always be integrated, and the integral will depend upon the solution of an algebraical equation expressed by equating a certain determinant to zero.}, of which \emph{à priori} we know the constitution, and which will (save as to the periodic occurrence of a single factor \(\lambda\)) resolve itself into factors of the form \(\lambda^t \pm m^t\), \(m\) being an integer; and thus promises to lay open a road to the discovery of a new genus of theorems relating to the powers of the natural progression of integer numbers, destined apparently to occupy a sort of neutral ground between the formal and quantitative arithmetics.

\UnitStart{10}{PAPER 10}{10. Note on Burman's Law for the Inversion of the Independent Variable}
\NFolio{S2}{44}\PaperTitle{Note on Burman's Law for the Inversion of the Independent Variable}
\SourceLine{\emph{Philosophical Magazine}, \textsc{viii}. (1854), pp. 535--540.}
\textsc{This} Note refers to the development of the \(n\)th differential coefficient of \(u\) in respect to \(x\) in terms of the \(n\)th and lower differential coefficients of \(x\) in respect to \(u\).

The late Mr Gregory, in his very valuable book of examples on the Calculus, in alluding to this development, speaks of it as “extremely complicated, and involving so much preliminary matter for its demonstration,” that he contents himself “with referring to a memoir by Mr Murphy on the subject in the \emph{Philosophical Transactions}, 1837, p. 210.” The development there given is of course essentially no other than that included in Burman's general formula. I recently have had occasion (as a preliminary step to the investigation of the laws of inverse transformation between two systems of \(t\) variables each, instead of between two single variables only, an investigation in which I have already made such progress that I expect shortly to be in possession of the general formula for the purpose) to reconsider what I shall term Burman's law, and have been somewhat surprised to find that, so far from affording a complicated expression, it does, when properly stated, give rise to an expression of the very simplest form that could be conceived or desired, and one that admits of an easy and elementary proof.

To fix the ideas, let us take the case of \(\frac{d^7u}{dx^7}\), where \(x = \phi u\). For greater brevity write \(\frac{d^rx}{du^r}\) as \(x_r\). The most cursory consideration will suffice to show, irrespective of all calculation, that we should have the following form of expansion, namely,
\NFolio{S2}{45}\[\begin{aligned} \frac{d^7u}{dx^7} = & - x_7 \div x_1^8 \\ & + \{(2, 6) x_2x_6 + (3, 5) x_3x_5 + (4, 4) x_4x_4\} \div x_1^9 \\ & - \{(2, 2, 5) x_2x_2x_5 + (2, 3, 4) x_2x_3x_4 + (3, 3, 3) x_3x_3x_3\} \div x_1^{10} \\ & + \{(2, 2, 2, 4) x_2x_2x_2x_4 + (2, 2, 3, 3) x_2x_2x_3x_3\} \div x_1^{11} \\ & - \{(2, 2, 2, 2, 3) x_2x_2x_2x_2x_3\} \div x_1^{12} \\ & + (2, 2, 2, 2, 2, 2)\Sic{35} \div x_1^{13}. \end{aligned}\]

In the first group of a single term, 7 is taken in one part, in the second group of 3 terms, 8 is taken in every possible way of partition in two parts, in the third group of 3 terms, 9 is taken in every possible way of partition in three parts, and so on, until finally 12, that is, the double of the number next inferior to the given index 7, is taken in the sole possible way in which it can be taken of six parts; I ought to add, that in the groups of indices, \emph{unity} is always understood to be inadmissible.

The groups of indices in the parentheses indicate numerical coefficients to be determined, and the whole and sole real difficulty (if any) of the question consists in determining the value of these numerical symbols. Now the law which furnishes these values would be seen on the most perfunctory examination to be the very simplest law that could possibly be stated, namely, any such symbol as \((r,\penalty300  s,\penalty300  t,\penalty300  \ldots)\) is to be understood to denote the number of distinct ways in which a number of things equal to the sum of the indices \(r\), \(s\), \(t\), \&c. admit of being thrown into combination groups of \(r\), \(s\), \(t\), \&c.!

Thus, for example,
\[\begin{gathered} (2, 6) = \frac{8!}{2!6!} = 28, \quad (3, 5) = \frac{8!}{3!5!} = 56, \quad (4, 4) = \frac{1}{2} \frac{8!}{(4!)^2} = 35, \\ (2, 2, 5) = \frac{1}{2} \frac{9!}{(2!)^2 5!}, \quad (2, 3, 4) = \frac{9!}{2!3!4!}, \quad (3, 3, 3) = \frac{1}{6} \frac{9!}{(3!)^3}, \\ (2, 2, 2, 4) = \frac{1}{3!} \frac{10!}{(2!)^3 4!}, \quad (2, 2, 3, 3) = \frac{1}{(2!)^2} \frac{10!}{(2!)^2 (3!)^2}, \end{gathered}\]
and so on. The general law is obvious; and to prove its applicability in general, we have only to show that if it be true for the case of \(\frac{d^ru}{dx^r}\), it is true for \(\frac{d^{r+1}u}{dx^{r+1}}\). The proof is as follows. Let in general \([l,\penalty300  m,\penalty300  n,\penalty300  \text{\&c.}]\) indicate the value of
\[\frac{1.2.3 \ldots (l + m + n + \text{\&c.})}{1.2 \ldots l \times 1.2 \ldots m \times 1.2 \ldots n \times \text{\&c.}},\]
without reference to \(l\), \(m\), \(n\), \&c. being equal or unequal \emph{inter se}.

\NFolio{S2}{46}\emph{Lemma} 1. It is very easily seen that
\[[l, m, n, \text{\&c.}] = [l - 1, m, n, \text{\&c.}] + [l, m - 1, n, \text{\&c.}] + [l, m, n - 1, \text{\&c.}] + \text{\&c.}\]
If now we use the notation \([\rho^r,\penalty300  \sigma^s,\penalty300  \tau^t,\penalty300  \ldots]\) as an abbreviated form of the notation [\(\rho\), \(\rho\), \(\rho \ldots\) to \(r\) terms, \(\sigma\), \(\sigma\), \(\sigma \ldots\) to \(s\) terms, \(\tau\), \(\tau \ldots\) to \(t\) terms, \&c.], it is obvious that the equation last written becomes
\[\begin{aligned}{} [\rho^r, \sigma^s, \tau^t, \ldots] = r [\rho - 1, \rho^{r-1}, \sigma^s, \tau^t, \ldots] & + s [\rho^r, \sigma - 1, \sigma^{s-1}, \tau^t, \ldots] \\ & + t [\rho^r, \sigma^s, \tau - 1, \tau^{t-1}, \ldots] + \ldots. \end{aligned}\]

\emph{Lemma} 2. Let \(C(\rho^r,\penalty300  \sigma^s,\penalty300  \tau^t,\penalty300  \ldots)\) denote the number of ways in which \(r\rho + s\sigma + t\tau + \ldots\) can be taken in combinations of \(\rho\), \(\rho \ldots\) to \(r\) places, \(\sigma\), \(\sigma \ldots\) to \(s\) places, \&c., then upon the supposition that \(\rho\), \(\sigma\), \(\tau\), \&c., which are to be understood as arranged in an ascending order of magnitude, are all unequal, we shall have
\[C(\rho^r, \sigma^s, \tau^t, \ldots) = [\rho^r, \sigma^s, \tau^t, \ldots]/r!s!t! \ldots,\]
which by Lemma 1
\[\begin{aligned} & = \frac{[\rho - 1, \rho^{r-1}, \sigma^s, \tau^t, \ldots]}{(r - 1)!s!t! \ldots} + \frac{[\rho^r, \sigma - 1, \sigma^{s-1}, \tau^t, \ldots]}{r!(s - 1)!t! \ldots} + \frac{[\rho^r, \sigma^s, \tau - 1, \tau^{t-1}, \ldots]}{r!s!(t - 1)! \ldots} + \ldots \\ & = C(\rho - 1, \rho^{r-1}, \sigma^s, \tau^t, \ldots) + \{1 + rF(\sigma - \rho)\} C(\rho^r, \sigma - 1, \sigma^{s-1}, \tau^t, \ldots) \\ & \quad + \{1 + sF(\tau - \sigma)\} C(\rho^r, \sigma^s, \tau - 1, \tau^{t-1}, \ldots) + \ldots. \end{aligned}\]
\(F(\sigma - \rho)\), \(F(\tau - \sigma)\), \&c. meaning quantities which are respectively zero when \(\sigma - 1 > \rho\), \(\tau - 1 > \sigma\), \&c., and respectively units when \((\sigma - 1) = \rho\), \(\tau - 1 = \sigma\), \&c.; for it will be obvious that if \(\sigma - 1 = \rho\), the quantity
\[[\rho^r, \sigma - 1, \sigma^{s-1}, \tau^t, \ldots]\]
becomes
\[[\rho^{r+1}, \sigma^{s-1}, \tau^t, \ldots],\]
and consequently when divided by \(r!(s - 1)!t! \ldots\) does not give
\[C(\rho^{r+1}, \sigma^{s-1}, \tau^t, \ldots),\]
but
\[(r + 1) C(\rho^{r+1}, \sigma^{s-1}, \tau^t, \ldots),\]
and so similarly for the cases of \(\tau - 1 = \sigma\), \&c.

Now let us suppose that we are considering any group (\(\rho\), \(\rho \ldots\) to \(r\) places, \(\sigma\), \(\sigma \ldots\) to \(s\) places, \&c.), or more briefly \((\rho^r,\penalty300  \sigma^s,\penalty300  \tau^t,\penalty300  \ldots)\), the numerical coefficient of the term \(x_\rho^r x_\sigma^s x_\tau^t \ldots\) in the inverse development of \(\frac{d^\mu x}{du^\mu}\).

And first, suppose that \(\rho\) is not 2.

The coefficient in question will evidently be made up exclusively of the following parts, each, however, affected with the factor \((-)^{N-1}\), derived from \NFolio{S2}{47}the expansion of \(\frac{d^{\mu-1}x}{du^{\mu-1}}\), for which the law to be established is supposed to hold, namely,
\[\left.\begin{aligned} & C(\rho - 1, \rho^{r-1}, \sigma^s, \tau^t, \ldots) \\ + \{1 + rF(\sigma - \rho)\} & C(\rho^r, \sigma - 1, \sigma^{s-1}, \tau^t, \ldots) \\ + \{1 + sF(\tau - \sigma)\} & C(\rho^r, \sigma^s, \tau - 1, \tau^{t-1}, \ldots) \\ + \text{\&c.} & \end{aligned}\right\} \tag{\(\vartheta\)},\]
each part being affected with the factor \((-1)^{N-1}\), derived from the differentiations performed upon
\[\begin{aligned} & x_{\rho-1} x_\rho^{r-1} x_\sigma^s x_\tau^t \ldots \div x_1^N, \\ & x_\rho^r x_{\sigma-1} x_\sigma^{s-1} x_\tau^t \ldots \div x_1^N, \\ & x_\rho^r x_\sigma^s x_{\tau-1} x_\tau^{t-1} \ldots \div x_1^N, \\ & \text{\&c.} \end{aligned}\]

Secondly, suppose \(\rho\), the lowest index, is 2, then the term
\[x_{\rho-1} x_\rho^r x_\sigma^s x_\tau^t \ldots\]
must be rejected, because \(x_{\rho-1}\) becomes \(x_1\), which is excluded from appearing in any numerator. But then, \emph{per contra}, in this case there will be a portion of the coefficient derivable from the differentiation of the denominator of the term
\[(-)^{N-2} . \frac{(2^{r-1}, \sigma^s, \tau^t \ldots) x_2^{r-1} x_\sigma^s x_\tau^t \ldots}{x_1^{N-1}},\]
where
\[(N - 1) = 1 + (r - 1) 2 + s\sigma + t\tau + \text{\&c.}\]
This portion will be
\[(-)^{N-1} (N - 1) C(2^{r-1}, \sigma^s, \tau^t, \ldots),\]
or, which is the same thing,
\[C(1, 2^{r-1}, \sigma^s, \tau^t, \ldots),\]
and therefore the portion of the coefficient corresponding to \(x_{\rho-1} x_\rho^r x_\sigma^s x_\tau^t \ldots\), \&c. is supplied from another source, and the expression (\(\vartheta\)) remains good for \emph{all} values of \(\rho\), \(\sigma\), \(\tau\), \&c., and consequently, by virtue of the second lemma, is equal to \(C(\rho^r,\penalty300  \sigma^s,\penalty300  \tau^t,\penalty300  \ldots)\); and thus we see that if the law assumed is true for \(\frac{d^ru}{dx^r}\) it remains true for \(\frac{d^{r+1}u}{dx^{r+1}}\), as was to be shown. And as it is evidently true for \(r = 1\), it is true generally.

\NFolio{S2}{48}\Head{\textsc{Postscript.}}
The formula expressing Burman's law may be exhibited as follows: \(x_r\) will still be understood to denote \(\frac{d^rx}{du^r}\), and \(C\{p, q, \ldots m\}\) will, as before, denote the number of distinct modes of combining \(p + q + \ldots + m\) things in sets of \(p\), \(q\), \(\ldots m\) at a time; so that, for example, \(C\{2,\penalty300  2,\penalty300  4,\penalty300  4,\penalty300  4\}\) will denote
\[\frac{1 \times 2 \times 3 \ldots \times 16}{(1.2)^2.(1.2.3.4)^3} \cdot \frac{1}{1.2} \cdot \frac{1}{1.2.3}.\]

Let now \(n - 1\) be broken up \emph{without restriction in every possible way} into parts, and let \(r\), \(s\), \(t \ldots l\) denote one such system of parts so that
\[r + s + t + \ldots + l = n - 1,\]
\(r\), \(s\), \&c. being all \emph{actual} positive integers. Then is \(\frac{d^nu}{dx^n}\) equal to
\[\Sigma C \{(1 + r), (1 + s), (1 + t) \ldots (1 + l)\} . \frac{1}{x_1^n} . \left\{\frac{- x_{1+r}}{x_1} . \frac{- x_{1+s}}{x_1} . \frac{- x_{1+t}}{x_1} \ldots \frac{- x_{1+l}}{x_1}\right\},\]
than which nothing more clear and simple can be desired or imagined. And so more generally, if we make, as before, \(r + s + t + \ldots + l = n - g\), and give \(g\) in succession every different value from 1 to \(n\), we shall have \(\frac{d^n\vartheta}{dx^n}\) equal to
\[\Sigma\Sigma \left[[\{(1 + r), (1 + s), \ldots (1 + l)\}, (g - 1)] \frac{d^g\vartheta}{du^g} . \frac{1}{x_1^n} \left(\frac{- x_{1+r}}{x_1} . \frac{- x_{1+s}}{x_1} \ldots \frac{- x_{1+l}}{x_1}\right)\right],\]
where \([\{(1 + r),\penalty300  (1 + s),\penalty300  \ldots (1 + l)\},\penalty300  (g - 1)]\) means the number of ways in which \((1 + r) + (1 + s) + \ldots + (1 + l) + (g - 1)\) elements can be partitioned off into groups of one kind containing respectively \((1 + r)\), \((1 + s)\), \(\ldots (1 + l)\) of the elements, and into a group of another kind containing the remainder \((g - 1)\) of the elements. This distinction of the groups into two kinds has no effect upon the result except when \(g - 1\) is equal to any of the numbers \((1 + r)\), \((1 + s)\), \(\ldots (1 + l)\). If we write, according to the notation above employed, \((1 + r)\), \((1 + s)\), \(\ldots (1 + l)\) under the form \((\alpha^a, \beta^b, \ldots \gamma^c)\), then
\[[\{(1 + r), (1 + s), \ldots (1 + l), (g - 1)\}]\Sic{36}\]
will represent
\[\frac{(a\alpha + b\beta + \ldots + c\gamma + g - 1)!}{a!(\alpha!)^a b!(\beta!)^b \ldots c!(\gamma!)^c (g - 1)!}.\]

\NFolio{S2}{49}This more general theorem may of course be demonstrated by a similar method to that employed in the text for the case of \(\vartheta = u\), for which all the terms in the expansion vanish except those in which \(g = 1\).

I have, since this paper was sent to the press, obtained a new solution of the far more difficult and interesting question of the change from one \emph{system} of independent variables to another system. I say a new solution, because one has already been \emph{virtually} effected, but under a form leaving much to be desired, by the great Jacobi in his Memoir \emph{De Resolutione Æquationum per series infinitas}, Crelle, Vol. \textsc{vi}. 1830. In my solution, a remarkable species of quantities, to which I give the name of Arborescent Functions, make their appearance in analysis for the first time.

\UnitStart{11}{PAPER 11}{11. On Differential Transformation and the Reversion of Serieses}
\NFolio{S2}{50}\PaperTitle{On Differential Transformation and the Reversion of Serieses}
\SourceLine{\emph{Proceedings of the Royal Society of London}, \textsc{vii}. (1856), pp. 219--223. Also \emph{Philosophical Magazine}, \textsc{ix}. (1855), pp. 391--394.}
\textsc{With} a view to its publication in the \emph{Proceedings} of the Society, I take occasion to communicate the result of my investigations, as far as they have yet extended, into the general theory of differential transformations, containing a complete and general solution of the important problem of expanding a given partial differential coefficient of a function in respect of one system of independent variables in terms of the partial differential coefficients thereof, in respect to a second system of independent variables, each respectively given as explicit functions of the first set.

This question may be shown to be exactly coincident with that of the reversion of simultaneous serieses proposed by Jacobi, which may be thus stated: given \((n + 1)\) quantities, each expressed by rational infinite serieses as functions of \(n\) others; required to express any one of the first set in a rational infinite series in terms of the other \(n\) of the same set. This question has only been resolved by Jacobi for a particular case; the result hereunder given for the transformation of differential coefficients contains the solution of the general question. My method of investigation is entirely different from that adopted by the great Jacobi, and I hope in a short time to be able to lay it in a complete form before the Society, and probably to add a solution of the still more general question comprising the reversion of serieses as a particular case, namely, the question of expressing any one of \(n\) quantities connected by \(m\) equations in terms of any \((n - m)\) others of the same.

Let there be any number of variables, say \(u\), \(v\), \(w\), of which \(x\), \(y\), \(z\), \(\vartheta\) are given functions, it is required to expand
\[\left(\frac{d}{dx}\right)^f \left(\frac{d}{dy}\right)^g \left(\frac{d}{dz}\right)^h \vartheta\]
in terms of the partial differential coefficients of \(\vartheta\), \(x\), \(y\), \(z\) in respect of \(u\), \(v\), \(w\).

\NFolio{S2}{51}Form the determinant
\[\begin{vmatrix} \frac{dx}{du}, & \frac{dx}{dv}, & \frac{dx}{dw} \\ \frac{dy}{du}, & \frac{dy}{dv}, & \frac{dy}{dw} \\ \frac{dz}{du}, & \frac{dz}{dv}, & \frac{dz}{dw} \end{vmatrix},\]
which call \(J\).

The required expansion will contain in each term an integer numerical coefficient, a power of \(\frac{1}{J}\), one factor of the form
\[\left(\frac{d}{du}\right)^p \left(\frac{d}{dv}\right)^q \left(\frac{d}{dw}\right)^r \vartheta,\]
and other factors of the form
\[\begin{gathered} \left(\frac{d}{du}\right)^l \left(\frac{d}{dv}\right)^m \left(\frac{d}{dw}\right)^n x, \\ \left(\frac{d}{du}\right)^{l'} \left(\frac{d}{dv}\right)^{m'} \left(\frac{d}{dw}\right)^{n'} y, \\ \left(\frac{d}{du}\right)^{l''} \left(\frac{d}{dv}\right)^{m''} \left(\frac{d}{dw}\right)^{n''} z. \end{gathered}\]
Let the latter class of factors be distinguished into two sets, those where \(l + m + n = 1\),
\[\begin{pmatrix} & l = 1 & m = 0 & n = 0 \\ \text{or} & l = 0 & m = 1 & n = 0 \\ \text{or} & l = 0 & m = 0 & n = 1 \end{pmatrix},\]
which I shall call uni-differential factors, and those in which \(l + m + n > 1\), which I shall call pluri-differential factors.

First, then, as to the form of the general term abstracting from the numerical coefficient and the uni-differential factors (except of course so far as they enter into \(J\)). This will be as follows:
\[\begin{aligned} & \left(\frac{d}{du}\right)^{{}^1l_1} \left(\frac{d}{dv}\right)^{{}^1m_1} \left(\frac{d}{dw}\right)^{{}^1n_1} x \times \left(\frac{d}{du}\right)^{{}^2l_1} \left(\frac{d}{dv}\right)^{{}^2m_1} \left(\frac{d}{dw}\right)^{{}^2n_1} x \times \ldots \left(\frac{d}{du}\right)^{{}^{e_1}l_1} \left(\frac{d}{dv}\right)^{{}^{e_1}m_1} \left(\frac{d}{dw}\right)^{{}^{e_1}n_1} x \\ & \quad \times \left(\frac{d}{du}\right)^{{}^1l_2} \left(\frac{d}{dv}\right)^{{}^1m_2} \left(\frac{d}{dw}\right)^{{}^1n_2} y \times \ldots \times \left(\frac{d}{du}\right)^{{}^{e_2}l_2} \left(\frac{d}{dv}\right)^{{}^{e_2}m_2} \left(\frac{d}{dw}\right)^{{}^{e_2}n_2} y \\ & \quad \times \left(\frac{d}{du}\right)^{{}^1l_3} \left(\frac{d}{dv}\right)^{{}^1m_3} \left(\frac{d}{dw}\right)^{{}^1n_3} z \times \ldots \times \left(\frac{d}{du}\right)^{{}^{e_3}l_3} \left(\frac{d}{dv}\right)^{{}^{e_3}m_3} \left(\frac{d}{dw}\right)^{{}^{e_3}n_3} z \\ & \quad \times \left(\frac{d}{du}\right)^p \left(\frac{d}{dv}\right)^q \left(\frac{d}{dw}\right)^r \vartheta \times \frac{1}{J^\omega}, \end{aligned}\]
subject to the limitations about to be expressed.

\NFolio{S2}{52}Call
\[\begin{gathered} {}^1l_1 + {}^2l_1 + \ldots + {}^{e_1}l_1 = L_1, \\ {}^1l_2 + {}^2l_2 + \ldots + {}^{e_2}l_2 = L_2, \\ {}^1l_3 + {}^2l_3 + \ldots + {}^{e_3}l_3 = L_3, \end{gathered}\]
and form the analogous quantities \(M_1\), \(M_2\), \(M_3\); \(N_1\), \(N_2\), \(N_3\). Then we must have
\[L_1 + L_2 + L_3 + M_1 + M_2 + M_3 + N_1 + N_2 + N_3 + p + q + r = f + g + h + e_1 + e_2 + e_3;\]
and as the sum of any group of indices \(l\), \(m\), \(n\) must not be less than 2, we have
\[f + g + h + e_1 + e_2 + e_3 + p + q + r, \text{ not less than } 2e_1 + 2e_2 + 2e_3,\]
so that \(e_1 + e_2 + e_3\) must not exceed \(f + g + h + p + q + r\); furthermore, \(p + q + r\) must not exceed \(f + g + h\); and finally,
\[\omega = f + g + h + e_1 + e_2 + e_3.\]

1. We may first take \(e_1 + e_2 + e_3 = E\), giving to \(E\) in succession all integer values from \(f + g + h\) to \(2f + 2g + 2h\), and find all possible solutions of this equation with permutations between the values of \(e_1\), \(e_2\), \(e_3\).

2. We may then take \(p + q + r = s\), giving \(s\) in succession all integer values from 1 to \(f + g + h\), and find all possible solutions of this equation with permutations between \(f\), \(g\), \(h\)\Sic{37}.

3. We may then take \(L + M + N = f + g + h + E - s\), and find all the values of \(L\), \(M\), \(N\), with permutations allowable between the values of \(L\), \(M\), \(N\).

4. We may then take
\[\begin{gathered} L_1 + L_2 + L_3 = L, \\ M_1 + M_2 + M_3 = M, \\ N_1 + N_2 + N_3 = N, \end{gathered}\]
and solve these several equations in every way possible, with permutations as before.

5. We must take
\[\begin{aligned} & {}^1l_1 + {}^2l_1 + \ldots + {}^{e_1}l_1 = L_1, \quad {}^1m_1 + {}^2m_1 + \ldots + {}^{e_1}m_1 = M_1, \quad {}^1n_1 + {}^2n_1 + \ldots + {}^{e_1}n_1 = N_1, \\ & {}^1l_2 + {}^2l_2 \ldots {}^{e_2}l_2 = L_2, \quad {}^1m_2 + {}^2m_2 \ldots {}^{e_2}m_2 = M_2, \quad {}^1n_2 + {}^2n_2 \ldots {}^{e_2}n_2 = N_2, \\ & {}^1l_3 + {}^2l_3 \ldots {}^{e_3}l_3 = L_3, \quad {}^1m_3 + {}^2m_3 \ldots {}^{e_3}m_3 = M_3, \quad {}^1n_3 + {}^2n_3 \ldots {}^{e_3}n_3 = N_3, \end{aligned}\]
and solve in every possible manner these equations, but without admitting permutations between the values of \({}^1l_1\), \({}^2l_1 \ldots {}^{e_1}l_1\), or between the values of the members of the other of the third sets\Sic{38} taken each \emph{per se}, and subject to the \NFolio{S2}{53}condition that every such sum as \({}^rl_i + {}^rm_i + {}^rn_i\) must be greater than unity. Every possible system of values of these nine sets will furnish a corresponding pluri-differential part to the general term.

Next, as to the uni-differential part, we may form the quantity
\[\begin{gathered} \left(\frac{dy}{dv} \frac{dz}{dw} - \frac{dy}{dw} \frac{dz}{dv}\right)^{\lambda_1} \left(\frac{dy}{dw} \frac{dz}{du} - \frac{dy}{du} \frac{dz}{dw}\right)^{\mu_1} \left(\frac{dy}{du} \frac{dz}{dv} - \frac{dy}{dv} \frac{dz}{du}\right)^{\nu_1}, \\ \left(\frac{dz}{dv} \frac{dx}{dw} - \frac{dz}{dw} \frac{dx}{dv}\right)^{\lambda_2} \left(\frac{dz}{dw} \frac{dx}{du} - \frac{dz}{du} \frac{dx}{dw}\right)^{\mu_2} \left(\frac{dz}{du} \frac{dx}{dv} - \frac{dz}{dv} \frac{dx}{du}\right)^{\nu_2}, \\ \left(\frac{dx}{dv} \frac{dy}{dw} - \frac{dx}{dw} \frac{dy}{dv}\right)^{\lambda_3} \left(\frac{dx}{dw} \frac{dy}{du} - \frac{dx}{du} \frac{dy}{dw}\right)^{\mu_3} \left(\frac{dx}{du} \frac{dy}{dv} - \frac{dx}{dv} \frac{dy}{du}\right)^{\nu_3}, \end{gathered}\]
where
\[\begin{gathered} \lambda_1 + \lambda_2 + \lambda_3 = L + p, \\ \mu_1 + \mu_2 + \mu_3 = M + q, \\ \nu_1 + \nu_2 + \nu_3 = N + r. \end{gathered}\]
These equations are to be solved in every possible manner with permutations between the members of the \(\lambda\) set, the \(\mu\) set, and the \(\nu\) set. Finally, we have to consider the numerical coefficient. To give a perfect representation of this, we must ascertain what identities exist in the factors of the pluri-differential part. Let us suppose that one set of operators upon \(x\) is repeated \(\theta_1\) times, another \(\theta_2\) times, and so on, giving rise to the powers \(\theta_1\), \(\theta_2\), \(\ldots \theta_\alpha\) in the \(x\) line. Similarly, form \(\phi_1\), \(\phi_2\), \(\ldots \phi_\beta\) from the \(y\) line, and \(\psi_1\), \(\psi_2\), \(\ldots \psi_\gamma\) from the \(z\) line. Then the numerical part of the general term will be
\[\begin{gathered} \frac{\Pi (\lambda_1 + \mu_1 + \nu_1) \Pi (\lambda_2 + \mu_2 + \nu_2) \Pi (\lambda_3 + \mu_3 + \nu_3)}{\Pi\lambda_1 \Pi\mu_1 \Pi\nu_1 \Pi\lambda_2 \Pi\mu_2 \Pi\nu_2 \Pi\lambda_3 \Pi\mu_3 \Pi\nu_3} \\ \times \frac{\Pi (L + p) \Pi (M + q) \Pi (N + r)}{\left\{\begin{aligned} & \Pi {}^1l_1 \Pi {}^1m_1 \Pi {}^1n_1 \Pi {}^2l_1 \Pi {}^2m_1 \Pi {}^2n_1 \ldots \\ & \Pi {}^1l_2 \Pi {}^1m_2 \Pi {}^1n_2 \Pi {}^2l_2 \Pi {}^2m_2 \Pi {}^2n_2 \ldots \\ & \Pi {}^1l_3 \Pi {}^1m_3 \Pi {}^1n_3 \Pi {}^2l_3 \Pi {}^2m_3 \Pi {}^2n_3 \ldots \end{aligned}\right\}} \\ \times \frac{D}{\Pi\theta_1 \Pi\theta_2 \ldots \Pi\theta_\alpha \Pi\phi_1 \Pi\phi_2 \ldots \Pi\phi_\beta \Pi\psi_1 \Pi\psi_2 \ldots \Pi\psi_\gamma}, \end{gathered}\]
where in general \(\Pi m\) means \(1.2.3 \ldots m\): as regards \(D\), it is the following determinant, namely,
\Wide{\normalsize}{2.4pt}{\[\begin{vmatrix} \lambda_1 + \mu_1 + \nu_1 & \nu & \nu\Sic{39} & L_3 & M_3 & N_3\Sic{40} \\ \nu & \lambda_2 + \mu_2 + \nu_2 & \nu & L_2 & M_2 & N_2 \\ \nu & \nu & \lambda_3 + \mu_3 + \nu_3 & L_1 & M_1 & N_1\Sic{41} \\ \lambda_1 & \lambda_2 & \lambda_3 & L_1 + L_2 + L_3 + p & \nu & \nu \\ \mu_1 & \mu_2 & \mu_3 & \nu & M_1 + M_2 + M_3 + q & \nu \\ \nu_1 & \nu_2 & \nu_3 & \nu & \nu & N_1 + N_2 + N_3 + r \end{vmatrix}.\]}

\NFolio{S2}{54}The result, for greater brevity, has been set out in the above pages for the case of \(\vartheta\), a function of three variables, but the reader can have no difficulty in extending the statement to any number. In the case of a single variable, the formula can easily be identified with that given by Burman's law. It is noticeable that the determinant written is of the form
\[Apqr + Bpq + Cqr + Drp + Ep + Fq + Gr,\]
the part independent of \(p\), \(q\), \(r\) being easily seen to vanish. Moreover, the coefficients \(A\), \(B\), \(C\), \(\ldots\) are all essentially positive, so that the determinant can only vanish (except for \(p = 0\), \(r = 0\), \(q = 0\)) by virtue of one condition at least more than the number of the variables.

\UnitStart{12}{PAPER 12}{12. A Trifle on Projectiles}
\NFolio{S2}{55}\PaperTitle{A Trifle on Projectiles}
\SourceLine{\emph{Philosophical Magazine}, \textsc{xi}. (1856), pp. 450--453.}
\textsc{In} teaching the subject of projectiles \emph{in vacuo}, the following solution has presented itself to me of a question not wholly without practical interest, namely, of determining the angle of projection to give the best range in the most general case, namely, when a gun is fired upon a slope at a given vertical height above the slope. The solution is not wholly either without theoretical interest in point of method, as leading to a result of some little complexity in maxima and minima by very simple calculations, and without the aid of the differential calculus. Therefore I venture to submit it to the readers of the \emph{Philosophical Magazine}. In the next number of the Magazine I hope to have leisure to lay before them a subject of much greater interest, also belonging to the theory of projectiles, showing how, by the oblique action of gravity combined with the earth's rotation, a pendulum suitably adjusted may be caused to advance in a westerly direction, and so the earth be made the means of impelling a light carriage without any visible motive force, or any influence of magnetism.

To this pendulum I give, for reasons which will be apparent when the matter is more clearly set forth, and in contradistinction to the ordinary fixed or circular pendulum on the one hand, and to Foucault's free or spherical pendulum on the other, the name of the \emph{Cylindrical} or \emph{Travelling} Pendulum. But to resume the business of this present communication: let us begin with determining the angle of projection to give the maximum range when a gun is fired from a point \emph{in} a plane sloping at an angle \(i\) from the horizon.

This question is most simply solved (the result itself is of course familiar to all who will read this paper) by resolving the velocity \(V\), supposed to make an angle \(\theta\) with the horizon, as also \(g\), the accelerating force of gravity, each into two parts, \(V\) into \(V \cos (\theta + i)\) and \(V \sin (\theta + i)\), and \(g\) into \(g \sin i\) and \(g \cos i\), respectively parallel and perpendicular to the plane of the slope.

\NFolio{S2}{56}The time of flight is of course found by looking to the perpendicular part of the velocity and of gravity alone, and is evidently \(2 \frac{V \sin (\theta + i)}{g \cos i}\), which call \(\tau\); the range will evidently be
\[\frac{V \cos \theta . \tau}{\cos i}, \text{ that is, } \frac{V^2}{g \cos i} \{\sin (2\theta + i) + \sin i\}.\]
Hence the best angle of range for this case is found by making \(2\theta + i = 90^\circ\), \(\theta = \frac{1}{2} (90^\circ - i)\).

Now let us proceed to apply this result to the general case, as in the figure below, where \(BC\) is the slope upon which the range is to be measured, \(A\) the point of projection, \(AD\) the direction which gives the maximum range upon the slope, and \(BC\) the actual extent of this range; then I say \(AD\) is the direction which would give also the best range upon the slope \(AC\). Since if, with the given velocity of projection, any other direction than \(AD\) would give a better range upon \(AC\), the path corresponding to such direction must evidently cut \(BC\) at a point beyond \(C\) in that line in order to strike a point beyond \(C\) in the line \(AC\).

\FigLine{\Fig{S2_056}{}}
Hence if we draw the horizontal line \(AE\), we know by the preceding case that the angle \(DAE = \frac{1}{2} CAB\)\Fn{This equation, and the isoscelism of the principal triangle of the figure to which it leads, would not readily present themselves to notice in the direct method of seeking the maximum range. It is for the sake of this pleasing geometrical relation, not unmixed perhaps with a desire of exhibiting the simple yet delicate turn of reasoning, the agreeable little point of method (a fly embalmed in amber) contained in the immediately preceding paragraph, that I have thought this trifle worth preserving in the pages of the Magazine.}.

Let \(CAB = \phi\), which is to be found; also let \(AB = h\), and the inclination of \(BC\) to \(AE = i\), \(h\) and \(i\) being given; and let \(t =\) time of flight, then
\[\begin{aligned} CAD & = (90^\circ - \phi) + \frac{\phi}{2} \\ & = 90^\circ - \frac{\phi}{2}. \end{aligned}\]
Hence also
\[ADC = 180^\circ - \phi - \left(90^\circ - \frac{\phi}{2}\right) = 90^\circ - \frac{\phi}{2}.\]
Hence
\[\begin{aligned} \frac{1}{2} gt^2 = CD = AC & = h \frac{\sin ABC}{\sin ACB} \\ & = \frac{h \cos i}{\cos (i + \phi)}; \end{aligned}\] \NFolio{S2}{57}and
\[v \cos \frac{\phi}{2} t = AE = \frac{h \sin \phi \cos i}{\cos (i + \phi)}.\]
Hence eliminating \(t\), we have
\[\frac{v^2}{gh \cos i} = \frac{(\sin \phi)^2}{1 + \cos \phi} \cdot \frac{1}{\cos (i + \phi)} = \frac{1 - \cos \phi}{\cos (i + \phi)}.\]

If \(i = 0\), that is, if the gun is fired from the top of a battery commanding a level plain, we have simply
\[\sec \phi = 1 + \frac{v^2}{gh},\]
which gives \(\phi\) the double of the angle of elevation.

In other cases we may make \(\phi + i = \psi\), we have then
\[\frac{1 - \cos (\psi - i)}{\cos \psi} = \frac{1}{\cos \psi} - \frac{\sin \psi}{\cos \psi} \sin i - \cos i = \frac{v^2}{gh} \sec i.\]
Let
\[\left(1 + \frac{v^2}{gh} \sec^2 i\right) \cot i = \cot \epsilon;\]
then
\[\begin{aligned} \frac{\sin i}{\sin \epsilon} \cos (\psi - \epsilon) & = 1, \\ \cos (\psi - \epsilon) & = \frac{\sin \epsilon}{\sin i}, \end{aligned}\]
or
\[\cos (\phi + i - \epsilon) = \frac{\sin \epsilon}{\sin i},\]
from which \(\phi\), the double of the angle of elevation, may be determined.

Calling \(\frac{\sin \epsilon}{\sin i} = \cos \mu\), and taking \(\phi_1\), \(\phi_2\) as the two values of \(\phi\), we have
\[\begin{aligned} & \phi_1 + i - \epsilon = \mu, \\ & \phi_2 + i - \epsilon = 360^\circ - \mu. \end{aligned}\]
\(\phi_1\), \(\phi_2\) correspond to the angles of projection \emph{down and up} the slope respectively, the one affording what in an \emph{algebraical} sense is a maximum, and the other a minimum, but of course, \emph{arithmetically} speaking, both giving maximum values of the range.

Thus when \(h = 0\), so that \(\sin \epsilon = 0\), \(\mu = 90^\circ\), and \(\frac{1}{2} (\phi_2 - \phi_1)\) is a right angle, as may easily be verified.

It may be worth while to exhibit the geometrical construction for the case of firing from a gun in position commanding a \emph{horizontal plane}.

\NFolio{S2}{58}Let \(A\) be the position of the gun, \(LN\) a portion of a circle of radius \(AL\) which represents the height of the gun above the plain, \(LM\) twice the height due to the velocity of projection, \(ANM\) a semicircle on \(AM\), \(P\) the point in it bisecting the arc \(MN\), then (abstraction made of the resistance of the air) \(AP\) is the elevation at which the gun must be pointed to give the greatest range on the plain below, for \(\sec 2PAM\) obviously \(= 1 + \frac{(\text{velocity of ball})^2}{g . AL}\).

\FigLine{\Fig{S2_058}{}}
Suppose a sea battery as much as 300 feet above the water, and a cannon-ball projected at the low rate of 1200 feet per second (which is less than that of a common musket-ball), we should have twice the height due to the velocity of projection equal to 44720, and therefore
\[\begin{aligned} \sec 2\alpha & = \frac{44720}{1200} + 1 \\ & = 38{,}2666, \end{aligned}\]
and consequently
\[2\alpha = 88^\circ 30' 9''\]
or
\[\alpha = 44^\circ 15' 5'',\]
differing very little from \(45^\circ\); showing that certainly in a non-resisting medium, and in all probability in air, the height of the point of fire above the plane which it commands will very little indeed influence, under any conceivable circumstances of practice, the angle of elevation which gives the best range.

\UnitStart{13}{PAPER 13}{13. Note on an Intuitive Proof of the Existence of Twenty-Seven Conics of Closest Contact with a Curve of the Third Degree}
\NFolio{S2}{59}\PaperTitle{Note on an Intuitive Proof of the Existence of Twenty-Seven Conics of Closest Contact with a Curve of the Third Degree}
\SourceLine{\emph{Philosophical Magazine}, \textsc{xi}. (1856), pp. 463, 464.}
\textsc{In} general a conic can only be made to have five coincident points with a curve, and if the curve be of the third degree, the conic will of course cut it in a remaining sixth point; but at certain points of the cubic all these six points may come together. How many of these are there, and where are they? This question, which originated with Steiner, who stated the number, and was subsequently treated by Plücker, who assigned the position of the points, may be resolved by very simple considerations and without calculation. For if we can succeed in putting the characteristic of the curve (I mean what is commonly, but not altogether commodiously, called “the-left-hand-side-of-the-equation-to-the-curve-when-the-right-hand-side-of-it-is-made-equal-to-zero”) under the form \(u^3 + v (uw + \omega^2)\), it is obvious that the conic \(uw + \omega^2\) will intersect the cubic curve in the six coincident points \(u^3 = 0\), \(\omega^2 = 0\).

If now we take for our cubic the reduced form \(x^3 + y^3 + z^3 - 6mxyz\), and make \(x + y + 2mz = p\), \(\rho x + \rho^2 y + 2mz = q\), \(\rho^2 x + \rho y + 2mz = r\) [where \(\rho\) is an imaginary cube root of unity], it may be written under the form
\[(1 - 8m^3) z^3 + pqr, \text{ say } - \mu z^3 + pqr;\]
or, if we please, under the form
\[- \mu (z + kp)^3 + p (qr + \mu k^3p^2 + 3\mu k^2pz + 3\mu kz^2).\]
And if we assume \(k\) properly, \(z + kp\) may be made to touch the multiplier of \(p\), that is, the cubic may be made to take the form
\[- \mu (z + kp)^3 + p \{(z + kp) v + \omega^2\}.\]
From the symmetry which reigns between \(x\) and \(y\), it is obvious \emph{à priori} that any value of \(k\) which is rightly assumed for the object in view will make \NFolio{S2}{60}\(\omega\) (when \(z\) is eliminated from it by means of the equation \(z + kp = 0\)) a multiple either of \(x - y\) or \(x + y\); the latter obviously cannot be true, since such values would make the given cubic a function of \(x + y\) and \(z\); the proper values of \(k\) will therefore make \(x - y = 0\), from which, combined with the equation \(2x^3 + z^3 + 6\Sic{42}mx^2z = 0\), the values of \(x : y : z\) may be determined. These will be three in number; and as we may write, instead of \(x\) and \(y\), \(\rho x\), \(\rho^2 y\), or \(\rho y\), \(\rho^2 x\), we obtain three sets of three points, corresponding to \(p\) being taken \(x + y + 2mz\); and consequently, by interchanging \(z\) with \(x\) and with \(y\) successively, we obtain altogether three systems of three sets of three points each; any such factor as \(x + y + 2mz\) is a tangent to a point of inflexion, and it is clear \emph{à priori} that if the cubic is put under the form \(u^3 + v (uw + \omega^2)\), since \(v = 0\) makes \(u^3 = 0\), \emph{\(v\) can only be} a tangent at an inflexion. Hence the nine sets of three points just assigned are \emph{all} that can be found enjoying the property in question, and it is readily seen that \(x - y\) is the straight line containing the three points of intersection in which the second emanant,
\[\left(x' \frac{d}{dx} + y' \frac{d}{dy} + z' \frac{d}{dz}\right)^2 (x^3 + y^3 + z^3 - 6mxyz),\]
at the point of inflexion (\(x + y = 0\), \(z = 0\)) cuts the given cubic over and above the three coincident points \(x + y = 0\), \(z = 0\). In other words, each ternary group of the twenty-seven points in question consists of the three points in which the curve is met by the tangents drawn from a point of inflexion, which agrees with the geometrical construction given by Plücker in \emph{Crelle's Journal}.

\UnitStart{14}{PAPER 14}{14. Letter on Professor Galbraith's Construction for the Range of Projectiles}
\NFolio{S2}{61}\PaperTitle{Letter on Professor Galbraith's Construction for the Range of Projectiles}
\SourceLine{\emph{Philosophical Magazine}, \textsc{xii}. (1856), pp. 112--114.}
\Center{\emph{To the Editors of the Philosophical Magazine and Journal.}}
\textsc{Gentlemen},

Professor Galbraith's geometrical construction for finding the elevations of a projectile corresponding to any given velocity and given range in a plane, horizontal or sloping, is truly elegant, and, if new, constitutes a real acquisition to the subject. It might be worth while for its accomplished author to see if some analogous construction can be found extending to the more general case where the field is a portion of a circle. I need hardly add that the \emph{isoscelism} referred to is, except for some extreme suppositions (impossible to occur in practice), absolutely independent of the form of the field.

As well-constructed names are, in fact, condensed lessons, lending an aid to the memory and imagination, of which modern mathematicians are only beginning to appreciate the importance, I suggest the following designations.

The point of \emph{projection} and point of \emph{impact} speak for themselves; the point vertically over the point of impact in the direction of projection may be called the point of \emph{aim}. The line joining the point of aim and the point of impact is the \emph{drop} or \emph{fall}; the line joining the point of projection and the point of impact may be called the \emph{excursion}; and that joining the point of projection and the point of aim, the \emph{length of aim}.

A vertical section of the ground (plane or curved) through the axis of the gun may be called the \emph{field}. We may then say, that, for the maximum range, the fall is always equal to the excursion, whatever the form of the field; and that in general the locus of the point of aim, for a rectilinear field, when the point of the projection and the velocity are given, is a circle to which, in the \NFolio{S2}{62}case of the angle of best elevation, the line of fall is of course a tangent. It would not be surprising if a good deal of elegant geometry (like ivy twining round an old wall) should hereafter associate itself with Mr Galbraith's “circle of aim”: \emph{à propos} of projectiles, it is not unworthy of observation, that the velocities at any two points \(P\) and \(Q\) of the parabolic path are as the lines \(PT\), \(QT\) which the tangents at \(P\) and \(Q\) mutually cut off from one another, a remark which of course is easily seen to extend itself to the case of an elliptic orbit with the force in the centre.

\Center{Ever, Gentlemen,}
\Right{Your faithful friend and reader,}
\Right{J. J. \textsc{Sylvester.}}
\textsc{Woolwich Common,}

\emph{July} 3, 1856.

P.S. The value of Mr Galbraith's method consists simply in the \emph{act of conception} of the locus of the point of aim; it was scarcely worth while (at this time of day) to append a synthetical proof of so simple a proposition, which may be got at immediately by calling the length of aim \(\rho\), its inclination to the vertical, \(\theta\), and that of the field to the vertical, \(i\); when by similar triangles (if \(H\) denote the quantity \(\frac{2v^2}{g}\), and \(\eta\) the vertical distance of the point of projection from the field) we obtain the equation
\[\frac{\frac{\rho^2}{H} - \eta}{\rho} = \frac{\sin (i - \theta)}{\sin i},\]
or
\[\rho^2 - H \frac{\sin (i - \theta)}{\sin i} \rho - H\eta = 0;\]
which obviously corresponds to the circle of Professor Galbraith. I imagine this circle has been long known for the case of the point of projection being in the field, but it may have escaped notice for the more general case. The equality between the \emph{fall} and the \emph{excursion} for the angle of maximum range subsists, not merely for a rectilinear or curved section, but for the ground itself (whatever its form of surface) when the gun is supposed to admit of being laid to any angle, as well as at any elevation.

\UnitStart{15}{PAPER 15}{15. Research on the Solutions in Positive or Negative Integers of the Homogeneous Cubic Equation in Three Variables}
\NFolio{S2}{63}\PaperTitle{Research on the Solutions in Positive or Negative Integers of the Homogeneous Cubic Equation in Three Variables}
\SourceLine{\emph{Annali di Scienze Matematiche e Fisiche} (Tortolini), \textsc{vii}. (1856), pp. 398--400.}
I have the honor of sending you, for publication in your esteemed journal if you think them worthy, the statements of a few theorems I have found in my research on the solutions in positive or negative integers of the homogeneous cubic equation in three variables.

We know from \emph{Fermat} that the equation
\[x^3 + y^3 + z^3 = 0\]
cannot be solved in integers.

The same may be said of the equations
\[\begin{aligned} & x^3 + y^3 + 2z^3 = 0, \\ & x^3 + y^3 + 3z^3 = 0. \end{aligned}\]
I add that the equation
\[x^3 + y^3 + z^3 + 6xyz = 0\]
has no solution; so too the equation
\[2 (x^3 + y^3 + z^3 + 6xyz) = 27nxyz\]
has no solution when
\[27n^2 - 18n + 4\]
is a prime number; likewise the equation
\[4 (x^3 + y^3 + z^3 + 6xyz) = 27vxyz\]
has no solution when
\[27v^2 - 36v + 16\]
is a prime number.

Further, the equation
\[x^3 + y^3 + Az^3 = Mxyz\]
has no solution under the following circumstances.

\NFolio{S2}{64}Let
\[M^3 - 27A = \Delta^3\Delta',\]
where \(\Delta'\) has no cube factor. Then if \(\Delta'\) is even and has no factor of the form
\[f^2 + 3g^2,\]
and if \(A\) is a prime number, the equation has no solution except when \(\surd \frac{- M}{A}\) is an integer, in which case the general solution of the equation can be given.

The same holds when, with \(\Delta'\) still subject to the same conditions, \(A\) is a prime power of the form \(p^{3\omega \pm 1}\).

The same also holds without \(\Delta'\) being even, provided it has no factor \(f^2 + 3g^2\) and
\[A = 2^{3\omega \pm 1}.\]
It holds again provided that \(\Delta'\) has no factor of the form \(f^2 + 3g^2\), under the following conditions:
\[\left\{\begin{aligned} & \frac{A}{2} = \text{a prime number of the form } 9i \pm 4, \\ & \frac{M}{9} = \text{an integer}, \end{aligned}\right.\]
or
\[\left\{\begin{aligned} & \frac{A}{4} = \text{a prime number of the form } 9i \pm 2, \\ & \frac{M}{18} = \text{an integer}, \end{aligned}\right.\]
or if \(A\) is a prime number and \(A\), \(M\) are respectively of the form
\[9n + 2, \quad 9n + 6,\]
or of the form
\[9n - 2, \quad 9n - 6,\]
or of the form
\[9n + 4, \quad 9n + 3,\]
or of the form
\[9n - 4, \quad 9n - 3,\]
or of the form
\[9n \pm 3, \quad 9n.\]

\UnitStart{16}{PAPER 16}{16. On the Change of Systems of Independent Variables}
\NFolio{S2}{65}\PaperTitle{On the Change of Systems of Independent Variables}
\SourceLine{\emph{Quarterly Journal of Mathematics}, \textsc{i}. (1857), pp. 42--56, 126--134.}
(1) \textsc{The} theorem contained in the subjoined pages having been printed\Fn{Want of leisure prevented me then, and still prevents me, from producing the proof of the theorem, or the investigation by which I arrived at it. It must, however, be understood, that the theorem was not obtained tentatively, but that the proof of it is in my possession.}, with many typographical and other errors, in the \emph{Proceedings of the Royal Society}, Vol. \textsc{vii}. No. 8, I think, on account of its importance to the direct march of the differential calculus, of which, as an instrument of expansion, it may be said to complete the processes, that the reissue of it in a more correct form may be acceptable and useful to the readers of this journal.

The purpose of the theorem is to effect for any number of variables the same end which has been accomplished by Burmann and others for a single variable; that is to say, \(\vartheta\) being supposed to be a function of the variables, \(x\), \(y\), \(\ldots z\), each of which is a given function of \(u\), \(v\), \(\ldots w\), and \(\alpha\), \(\beta\), \(\ldots \gamma\), being any positive integers, the theorem gives the complete development of \(\left(\frac{d}{dx}\right)^\alpha \left(\frac{d}{dy}\right)^\beta \ldots \left(\frac{d}{dz}\right)^\gamma \vartheta\) in terms of \(\frac{d}{du}\), \(\frac{d}{dv}\), \(\ldots \frac{d}{dw}\), \(x\), \(y\), \(\ldots z\), \(\vartheta\). Such, I say, is the primary form of the theorem; but it enables us, as will hereafter be shown in this paper, in fact, and as a consequence, to do much more than this, namely, to solve the question of differential transformation, under its most general aspect. The question so proposed may be stated as follows:

Given \(\phi_1 = 0\), \(\phi_2 = 0\), \(\ldots \phi_n = 0\), where each \(\phi\) is a function of \(x_1\), \(x_2\), \(\ldots x_{n+i}\), it is required to pass from an expression in which the differentiations have respect to \(x_1\), \(x_2\), \(\ldots x_i\) to an equivalent expression, in each of the terms of which the differentiations have respect to \(x_{\theta_1}\), \(x_{\theta_2}\), \(\ldots x_{\theta_i}\), these last-written quantities being any \(i\) arbitrarily chosen terms out of the given set of \(n + i\) variables, \(x_1\), \(x_2\), \(\ldots x_{n+i}\). Through the medium of the reversion of series, the solution of this problem for the case contemplated in the theorem about to be enunciated (where \(x_1\), \(x_2\), \(\ldots x_i\) are given \emph{explicitly} in terms of \NFolio{S2}{66}\(u_1\), \(u_2\), \(\ldots u_i\)), enables us to write down the solution for the case where these two systems of variables are connected by equations in the more general manner just above supposed. It may then be asked whether it is meant to affirm that Burmann's law for passing from one independent variable \(x\) to another \(y\), of which the first is a known function, conducts immediately to the law for effecting such change, when \(x\) and \(y\) are connected through the intervention of one equation between \(x\) and \(y\), or several equations between \(x\), \(y\), and other connecting variables. The answer to this question is in the negative; for even if we take the simpler case where \(x\) and \(y\) are connected by a single equation, it will be found that to solve the problem for this case in the manner indicated, we shall need to know the solution of the problem, how to pass to \emph{two} variables, \(u\), \(v\), from two others, \(x\), \(y\), given explicitly as functions of the former two; and so in general it is the fact, that the theorem applicable to the case of implicit connections between any number of variables, is always a corollary to the theorem applicable to the case of explicit connection between a \emph{greater} number of variables. Thus it comes to pass, that Burmann's law for one variable explicitly connected with another, does not contain within itself the law for one variable implicitly connected with another; but the general law which I have discovered for a system of \emph{any number} of variables explicitly connected with another such system, does contain within itself the general law for systems implicitly so connected\Fn{Any linear function of infinity is still infinity, and all infinity is one, but not so of a finite integer; thus it is that the particular does not carry with it the particular, although the general does the general.}.

As the theorem is one of considerable complexity, it will be rendered most easily intelligible by taking separately and successively the cases of two and of three variables; the reader will then not experience any difficulty in seeing how it is to be extended to any greater number.

\Head{\textsc{Problem for Two Variables.}}
(2) Let \(x\), \(y\) be given functions of \(u\), \(v\), it is required to express \(\left(\frac{d}{dx}\right)^f \left(\frac{d}{dy}\right)^g \vartheta\) in terms of the partial differential coefficients of \(x\), \(y\), \(\vartheta\) in respect of \(u\) and \(v\).

\Head{\textsc{Solution.}}
Form the Jacobian determinant
\[\begin{vmatrix} \frac{dx}{du}, & \frac{dx}{dv} \\ \frac{dy}{du}, & \frac{dy}{dv} \end{vmatrix},\] \NFolio{S2}{67}which call \(J\); the required expression will be made up of terms, each of which will have for its components; \(1^{\text{o}}\), a power of \((-)\); \(2^{\text{o}}\), a positive integer numerical multiplier; \(3^{\text{o}}\), a negative power of \(J\); \(4^{\text{o}}\) and \(5^{\text{o}}\) (subject to a subsequent distinction into two sets), factors of the form
\[\left(\frac{d}{du}\right)^p \left(\frac{d}{dv}\right)^q x, \quad \left(\frac{d}{du}\right)^{p'} \left(\frac{d}{dv}\right)^{q'} y;\]
and \(6^{\text{o}}\), a factor of the form
\[\left(\frac{d}{du}\right)^A \left(\frac{d}{dv}\right)^B \vartheta.\]

The distinction of the factors under the combined headings 4 and 5 into two sets, referring to these headings separately taken, is dependent upon the values of \(p\), \(q\); \(p'\), \(q'\). The 4th heading is intended to comprise the factors, for which \(p = 1\) and \(q = 0\) or \(p = 0\), \(q = 1\), and similarly for \(p'\) and \(q'\), that is, factors for which \(p + q\) or \(p' + q'\) is unity. The 5th heading comprises those factors in which \(p + q\) or \(p' + q'\) (as the case may be), exceeds unity. These two sets require to be carefully distinguished and considered apart: those values of \(p\), \(q\); \(p'\), \(q'\) belonging to the second set will be distinguished by the letters \(a\), \(b\); \(a'\), \(b'\), so that it is to be understood that \(a + b > 1\), \(a' + b' > 1\).

The general term may thus be put under the form
\[\begin{aligned} (-)^i N \frac{1}{J^\omega} \left(\frac{dy}{dv}\right)^\alpha & \times \left(- \frac{dy}{du}\right)^\beta \times \left(- \frac{dx}{dv}\right)^{\alpha'} \times \left(\frac{dx}{du}\right)^{\beta'} \\ & \times \left\{\left(\frac{d}{du}\right)^a \left(\frac{d}{dv}\right)^b x\right\}^l \times \text{\&c.} \\ & \times \left\{\left(\frac{d}{du}\right)^{a'} \left(\frac{d}{dv}\right)^{b'} y\right\}^{l'} \times \text{\&c.} \\ & \times \left(\frac{d}{du}\right)^A \left(\frac{d}{dv}\right)^B \vartheta. \end{aligned}\]

The negative signs are employed with \(\frac{dy}{du}\), \(\frac{dx}{dv}\) in the first line of factors, because, as will be seen when we pass to the case of more than two variables, it is the first minors of \(J\) which give rise to these factors, and these first minors are respectively
\[\frac{dy}{dv}; \quad - \frac{dy}{du}; \quad - \frac{dx}{dv}; \quad \frac{dx}{du}.\]

The \&c. in the second line of factors refers to \(a\), \(b\), \(l\) becoming changed into \(a_1\), \(b_1\), \(l_1\); \(a_2\), \(b_2\), \(l_2\) \&c.; and indicates that the product is to be taken of all the factors thus formed upon the type of
\[\left\{\left(\frac{d}{du}\right)^a \left(\frac{d}{dv}\right)^b x\right\}^l.\]

\NFolio{S2}{68}Similarly, the \&c. in the third line of factors refers to \(a'\), \(b'\), \(l'\) becoming changed into \(a_1'\), \(b_1'\), \(l_1'\) \&c.; and the product taken of all such factors so formed upon the type of
\[\left\{\left(\frac{d}{du}\right)^{a'} \left(\frac{d}{dv}\right)^{b'} y\right\}^{l'}.\]

[We may of course, if we please, write the first line under the form
\[(-)^{i'} \frac{N}{J^\omega} \left(\frac{dy}{dv}\right)^\alpha \left(\frac{dy}{du}\right)^\beta \left(\frac{dx}{dv}\right)^{\alpha'} \left(\frac{dx}{du}\right)^{\beta'}\]
by making \(i' = i + \beta + \alpha'\).]

In the first place,
\[i = l + \text{\&c.} + l' + \text{\&c.}\]

In the second place,
\[\omega = \alpha + \beta + \alpha' + \beta'.\]

In the third place,
\[\alpha + \alpha' = la + \text{\&c.} + l'a' + \text{\&c.} + A, \tag{1}\]
\[\beta + \beta' = lb + \text{\&c.} + l'b' + \text{\&c.} + B, \tag{2}\]
and
\[\alpha + \beta = f + \Sigma l, \tag{3}\]
\[\alpha' + \beta' = g + \Sigma l', \tag{4}\]
which two systems of equations of course imply the existence of the equation
\[\Sigma l (a + b - 1) + \Sigma l' (a' + b' - 1) = (f + g) - (A + B). \tag{5}\]

And finally:
\[\begin{aligned} N = D & \times \frac{\Pi (\alpha + \beta - 1) \Pi (\alpha' + \beta' - 1)}{\Pi \alpha \Pi \beta \Pi \alpha' \Pi \beta'} \\ & \times \frac{\Pi (\alpha + \alpha' - 1) \Pi (\beta + \beta' - 1)}{\{\Pi l (\Pi a \Pi b)^l\} \times \text{\&c.} \times \{\Pi l' (\Pi a' \Pi b')^{l'}\} \times \text{\&c.} \times \Pi A \Pi B}, \end{aligned}\]
\(\Pi n\) for any value of the integer \(n\) indicating the factorial \(1.2.3 \ldots n\), and \(D\) denoting the determinant hereunder written, namely:
\[\begin{vmatrix} \alpha + \beta, & 0, & la + \text{\&c.}, & lb + \text{\&c.} \\ 0, & \alpha' + \beta', & l'a' + \text{\&c.}, & l'b' + \text{\&c.} \\ \alpha, & \alpha', & \alpha + \alpha', & 0 \\ \beta, & \beta', & 0, & \beta + \beta' \end{vmatrix},\] \NFolio{S2}{69}which writing \(la + \text{\&c.} = \Sigma la\), \(l'a' + \text{\&c.} = \Sigma l'a'\), and substituting for \(\alpha + \alpha'\), \(\Sigma la + \Sigma l'a' + A\), and for \(\beta + \beta'\), \(\Sigma lb + \Sigma l'b' + B\), becomes when developed
\[\begin{aligned} & (\alpha + \beta) (\alpha' + \beta') AB \\ & + \{\beta (\alpha' + \beta') \Sigma la + \beta' (\alpha + \beta) \Sigma l'a'\} B \\ & + \{\alpha (\alpha' + \beta') \Sigma lb + \alpha' (\alpha + \beta) \Sigma l'b'\} A. \end{aligned}\]
\(D\) being essentially positive, \(N\) can only vanish when the following equations (or the analogues to them obtained by the interchange of \(a\), \(\alpha\), \(A\) with \(b\), \(\beta\), \(B\)) are fulfilled, namely:
\[A = 0, \quad B = 0,\]
or
\[A = 0, \quad \beta = 0, \quad \beta' = 0,\]
or
\[A = 0, \quad \beta = 0, \quad \alpha = 0,\]
or
\[A = 0, \quad \alpha' = 0, \quad \beta' = 0,\]
or
\[A = 0, \quad \beta = 0, \quad \Sigma l'a' = 0,\]
or
\[A = 0, \quad \beta' = 0, \quad \Sigma la = 0,\]
or
\[A = 0, \quad \Sigma la = 0, \quad \Sigma l'a' = 0.\]

(3) By way of illustration, let us suppose \(f = 2\), \(g = 0\), so that the expression to be developed is \(\frac{d^2\vartheta}{dx^2}\), which is to be expressed in terms of \(\frac{d}{du}\), \(\frac{d}{dv}\), \(x\), \(y\), \(\vartheta\). It will be the simpler mode of proceeding to find this development by actual expansion, and compare the result with that given by the theorem in the text.

We shall find without difficulty by the ordinary process
\[\begin{aligned} \frac{d^2\vartheta}{dx^2} = {} & \frac{1}{J^2} \left(\frac{dy}{dv}\right)^2 \frac{d^2\vartheta}{du^2} - \frac{2}{J^2} \frac{dy}{du} \frac{dy}{dv} \frac{d^2\vartheta}{du dv} + \frac{1}{J^2} \left(\frac{dy}{du}\right)^2 \frac{d^2\vartheta}{dv^2} \\ & + \frac{1}{J^3} \frac{dx}{dv} \left(\frac{dy}{dv}\right)^2 \frac{d^2y}{du^2} \frac{d\vartheta}{du} - \frac{2}{J^3} \frac{dx}{dv} \frac{dy}{du} \frac{dy}{dv} \frac{d^2y}{du dv} \frac{d\vartheta}{du} \\ & + \frac{1}{J^3} \frac{dx}{dv} \left(\frac{dy}{du}\right)^2 \frac{d^2y}{dv^2} \frac{d\vartheta}{du} \\ & - \frac{1}{J^3} \frac{dy}{du} \left(\frac{dy}{dv}\right)^2 \frac{d^2y}{du^2}\Sic{55} \frac{d\vartheta}{du} + \frac{2}{J^3} \left(\frac{dy}{dv}\right)^2 \frac{dy}{du} \frac{d^2x}{du dv} \frac{d\vartheta}{du} \\ & - \frac{1}{J^3} \frac{dy}{dv} \left(\frac{dy}{du}\right)^2 \frac{d^2x}{dv^2} \frac{d\vartheta}{du} \\ & - \frac{1}{J^3} \frac{dx}{dv}\Sic{56} \left(\frac{dy}{dv}\right)^2 \frac{d^2y}{du^2} \frac{d\vartheta}{dv} + \frac{2}{J^3} \frac{dx}{du} \frac{dy}{du} \frac{dy}{dv} \frac{d^2y}{du dv} \frac{d\vartheta}{dv} \\ & - \frac{1}{J^3} \frac{dx}{dv}\Sic{57} \left(\frac{dy}{du}\right)^2 \frac{d^2y}{dv^2} \frac{d\vartheta}{dv} \\ & + \frac{1}{J^3} \frac{dy}{du} \left(\frac{dy}{dv}\right)^2 \frac{d^2x}{du^2} \frac{d\vartheta}{dv} - \frac{2}{J^3} \frac{dy}{du} \frac{dy}{du} \frac{dy}{dv} \frac{d^2x}{du dv} \frac{d\vartheta}{dv} \\ & + \frac{1}{J^3} \frac{dx}{du} \left(\frac{dy}{du}\right)^2 \frac{d^2y}{dv^2}\Sic{58} \frac{d\vartheta}{dv}. \end{aligned}\]

\NFolio{S2}{70}(4) In the first term
\[\begin{aligned} & \alpha = 2, \quad \beta = 0, \quad \alpha' = 0, \quad \beta' = 0, \\ & a = 0, \quad b = 0, \quad \text{\&c.} = 0, \quad \Sigma l = 0, \\ & a' = 0, \quad b' = 0, \quad \text{\&c.} = 0, \quad \Sigma l' = 0, \\ & A = 2, \quad B = 0, \end{aligned}\]
and we have, as indicated by the theorem,
\[\begin{aligned} i & = \Sigma l + \Sigma l' = 0, \quad \omega = \alpha + \beta + \alpha' + \beta' = 2, \\ \alpha + \alpha' & = \Sigma la + \Sigma l'a' + A = 2, \\ \beta + \beta' & = \Sigma lb + \Sigma l'b' + B = 0, \\ \alpha + \beta & = f = 2, \\ \alpha' + \beta' & = g = 0. \end{aligned}\]
\(N\) becomes
\[\begin{aligned} & \frac{\Pi (\alpha + \beta - 1) \Pi (\alpha' + \beta' - 1)}{\Pi\alpha \Pi\beta \Pi\alpha' \Pi\beta'} \\ & \times \frac{\Pi (\alpha + \alpha' - 1) \Pi (\beta + \beta' - 1)}{\Pi A} \\ & \times (\alpha + \beta) (\alpha' + \beta') AB; \end{aligned}\]
it is easily seen that
\[\begin{gathered} \begin{aligned} & \Pi (\beta + \beta' - 1) \times B \\ & = \Pi (\beta + \beta' - 1) \times (\beta + \beta') \\ & = \Pi 0 = 1, \end{aligned} \\ (\alpha' + \beta') \Pi (\alpha' + \beta' - 1) = \Pi (\alpha' + \beta') = \Pi 0 = 1, \end{gathered}\]
so that the value of the fraction above written is in fact
\[\frac{\Pi (\alpha + \beta) A}{\Pi\alpha \Pi A} = \frac{(\Pi 2)^2}{(\Pi 2)^2} = 1.\]

In the second term,
\[\alpha = 1, \quad \beta = 1, \quad \alpha' = 0, \quad \beta' = 0;\]
everything else remains as before, except that the numerical factor is \((-)^\beta N\), that is, \(- N\), where \(N = 2\).

(5) If we take the eighth term (the second one of the fourth line) we have
\[\begin{aligned} & \alpha = 2, \quad \beta = 1, \quad \alpha' = 0, \quad \beta' = 0, \\ & a = 1, \quad b = 1, \quad a' = 0, \quad b' = 0, \quad \Sigma l = l = 1, \\ & A = 1, \quad B = 0, \end{aligned}\]
and we have
\[\begin{aligned} i & = l + \beta + \alpha' = \Sigma l + \beta + \alpha' = 2, \\ \omega & = \alpha + \beta + \alpha' + \beta' = 3, \\ \alpha + \alpha' & = la + A = 2, \\ \beta + \beta' & = lb + B = 1, \\ \alpha + \beta & = f + l = 3, \\ \alpha' + \beta' & = g = 0, \end{aligned}\] \NFolio{S2}{71}and \(N\) becomes
\[\begin{gathered} \frac{\Pi (\alpha + \beta - 1) \Pi (\alpha' + \beta' - 1)}{\Pi\alpha \Pi\beta \Pi\alpha' \Pi\beta'} \\ \times \frac{\Pi (\alpha + \alpha' - 1) \Pi (\beta + \beta' - 1)}{\Pi a \Pi b \Pi A \Pi B} \times \{\alpha (\alpha' + \beta')\} bA, \end{gathered}\]
which, since
\[\Pi (\alpha' + \beta' - 1) \times (\alpha' + \beta') = \Pi 0 = 1,\]
\[= \frac{\Pi (\alpha + \beta - 1) A}{\Pi A} = \frac{\Pi 2 . 2}{\Pi 2}\Sic{59} = 2.\]

(6) The above examples, although taken from the simplest terms, are in a certain sense exceptional cases, inasmuch as \(N\) for these cases involves one or more fractions of the form \(\frac{0}{0}\); but this is a mere accident, resulting from the peculiar form of representation which I choose to employ, as being in general the most convenient to operate with.

If we take the fifth term (that is, the second term of the second line), this exception does not apply. We have for this term
\[\begin{aligned} & \alpha = 1, \quad \beta = 1, \quad \alpha' = 1, \quad \beta' = 0, \\ & a = 0, \quad b = 0, \quad a' = 1, \quad b' = 1, \quad \Sigma l' = l' = 1, \\ & \quad A = 1, \quad B = 0, \end{aligned}\]
and we find
\[\begin{aligned} N & = \frac{\Pi 1 \times \Pi 0}{\Pi 1 \times \Pi 1} \times \frac{\Pi 1 \Pi 0}{\Pi 1 \times \Pi 1 \times \Pi 1} \times D = D \\ & = \left\{\begin{aligned} & 2 \times 0\Sic{60} \times 1 \times 0 \\ & + (1 \times 1 + 0 + 0 \times 1 \times 1)\Sic{61} 0 \\ & + 1 \times 1 \times 0 + 1 \times 2 \times 1 \end{aligned}\right\} = 2. \end{aligned}\]

(7) In general, to form all the terms in \(\left(\frac{d}{dx}\right)^f \left(\frac{d}{dy}\right)^g \vartheta\), that is, to find all the systems of indices, we may begin by taking \(A + B = \mu\), and giving to \(\mu\) in succession, every value from 1 to \(f + g\), and calling \(f + g = n\), and writing
\[\begin{gathered} \Sigma l (a + b - 1) = L, \\ \Sigma l' (a' + b' - 1) = L', \end{gathered}\]
we have to combine each solution of the equation \(A + B = \mu\) with each of the equation \(L + L' = n - \mu\), that is, we may assume for \(A\) in succession each value from 1 to \(\mu\), and for \(L\), from 1 to \(n - \mu\).

It will be convenient to denote in general an integer which may be anything from 1 to \(p\) by \([p]\). We have then
\[\begin{aligned} & \mu = [n], \\ & A = \left[[n]\right], \quad B = [n] - \left[n - [n]\right]\Sic{62}, \\ & L = \left[n - [n]\right], \quad L' = n - [n] - \left[n - [n]\right]. \end{aligned}\]

\NFolio{S2}{72}We have then to break up \(L\) in every possible way into parts which will give by combining equal parts into groups all the values of \(l\), \((a + b - 1)\). In like manner, the partitionment of \(L'\) will give all the values of \(l'\), \((a' + b' - 1)\).

Any of the values of \(a + b - 1\) and of \(a' + b' - 1\) respectively being called \(c\) and \(c'\), we have
\[a = [c + 1], \quad b = c + 1 - [c + 1], \quad a' = [c' + 1], \quad b' = c' + 1 - [c' + 1].\]
Hence every system of
\[l_1, a_1, b_1; \quad l_2, a_2, b_2; \ldots\]
and of
\[l_1', a_1', b_1'; \quad l_2', a_2', b_2'; \ldots\]
satisfying the equations of condition may be found. To find the corresponding values of \(\alpha\), \(\beta\); \(\alpha'\), \(\beta'\) we must observe that one combination of the equations (1), (2), (3), (4), having been employed to obtain the quantities already found, only three of these equations are independent; we shall accordingly have
\[\begin{gathered} \alpha = [f + \Sigma l], \quad \beta = f + \Sigma l - [f + \Sigma l], \\ \alpha' = \Sigma la + \Sigma l'a' + A - \alpha, \\ \beta' = \Sigma lb + \Sigma l'b' + B - \beta, \end{gathered}\]
and the problem is completely resolved.

(8) If now we pass to the case of three variables \(x\), \(x'\), \(x''\), given explicitly as functions of \(u\), \(u'\), \(u''\), we must take
\[J = \begin{vmatrix} \frac{dx}{du}, & \frac{dx}{du'}, & \frac{dx}{du''} \\ \frac{dx'}{du}, & \frac{dx'}{du'}, & \frac{dx'}{du''} \\ \frac{dx''}{du}, & \frac{dx''}{du'}, & \frac{dx''}{du''} \end{vmatrix},\]
which, for greater brevity, using \(\bar{u}\), \(\bar{u}'\), \(\bar{u}''\), to denote \(\frac{d}{du}\), \(\frac{d}{du'}\), \(\frac{d}{du''}\), may be written
\[\begin{vmatrix} \bar{u}x, & \bar{u}'x, & \bar{u}''x \\ \bar{u}x', & \bar{u}'x', & \bar{u}''x' \\ \bar{u}x'', & \bar{u}'x'', & \bar{u}''x'' \end{vmatrix}.\]
The nine first minor determinants may then be expressed under the respective forms
\[\begin{gathered} \frac{dJ}{d\bar{u}x}, \quad \frac{dJ}{d\bar{u}'x}, \quad \frac{dJ}{d\bar{u}''x}, \\ \frac{dJ}{d\bar{u}x'}, \quad \frac{dJ}{d\bar{u}'x'}, \quad \frac{dJ}{d\bar{u}''x'}, \\ \frac{dJ}{d\bar{u}x''}, \quad \frac{dJ}{d\bar{u}'x''}, \quad \frac{dJ}{d\bar{u}''x''}. \end{gathered}\] \NFolio{S2}{73}The general term in \(\left(\frac{d}{dx}\right)^f \left(\frac{d}{dx'}\right)^{f'} \left(\frac{d}{dx''}\right)^{f''} \vartheta\) will then be
\[\begin{aligned} & (-)^i \frac{N}{J^\omega} \left(\frac{dJ}{d\bar{u}x}\right)^\alpha \left(\frac{dJ}{d\bar{u}'x}\right)^\beta \left(\frac{dJ}{d\bar{u}''x}\right)^\gamma \\ & \times \left(\frac{dJ}{d\bar{u}x'}\right)^{\alpha'} \left(\frac{dJ}{d\bar{u}'x'}\right)^{\beta'} \left(\frac{dJ}{d\bar{u}''x'}\right)^{\gamma'} \\ & \times \left(\frac{dJ}{d\bar{u}x''}\right)^{\alpha''} \left(\frac{dJ}{d\bar{u}'x''}\right)^{\beta''} \left(\frac{dJ}{d\bar{u}''x''}\right)^{\gamma''} \\ & \times \left\{\left(\frac{d}{du}\right)^a \left(\frac{d}{du'}\right)^b \left(\frac{d}{du''}\right)^c x\right\}^l \times \text{\&c.} \\ & \times \left\{\left(\frac{d}{du}\right)^{a'} \left(\frac{d}{du'}\right)^{b'} \left(\frac{d}{du''}\right)^{c'} x'\right\}^{l'} \times \text{\&c.} \\ & \times \left\{\left(\frac{d}{du}\right)^{a''} \left(\frac{d}{du'}\right)^{b''} \left(\frac{d}{du''}\right)^{c''} x''\right\}^{l''} \times \text{\&c.} \\ & \times \left(\frac{d}{du}\right)^A \left(\frac{d}{du'}\right)^B \left(\frac{d}{du''}\right)^C \vartheta; \end{aligned}\]
and similarly to the last case
\[\begin{aligned} i & = \Sigma l + \Sigma l' + \Sigma l'', \\ \omega & = \alpha + \beta + \gamma \\ & + \alpha' + \beta' + \gamma' \\ & + \alpha'' + \beta'' + \gamma'', \\ \alpha + \alpha' + \alpha'' & = \Sigma la + \Sigma l'a' + \Sigma l''a'' + A \\ \beta + \beta' + \beta'' & = \Sigma lb + \Sigma l'b' + \Sigma l''b'' + B \\ \gamma + \gamma' + \gamma'' & = \Sigma lc + \Sigma l'c' + \Sigma l''c'' + C, \\ \alpha + \beta + \gamma & = f + \Sigma l \\ \alpha' + \beta' + \gamma' & = f' + \Sigma l' \\ \alpha'' + \beta'' + \gamma'' & = f'' + \Sigma l'', \end{aligned}\]
from which six equations we may deduce
\[\begin{aligned} \Sigma l (a + b + c - 1) + \Sigma l' (a' + b' + c' - 1) & + \Sigma l'' (a'' + b'' + c'' - 1) \\ & = f + g + h\Sic{63} - (A + B + C). \end{aligned}\]

(9) And the six equations first written may be solved in a manner analogous to the four equations in the preceding case.

We have finally
\[\begin{aligned} N = {} & \frac{\Pi (\alpha + \beta + \gamma - 1) \Pi (\alpha' + \beta' + \gamma' - 1) \Pi (\alpha'' + \beta'' + \gamma'' - 1)}{\Pi\alpha \Pi\beta \Pi\gamma \Pi\alpha' \Pi\beta' \Pi\gamma' \Pi\alpha'' \Pi\beta'' \Pi\gamma''} \\ & \times \frac{\Pi (\alpha + \alpha' + \alpha'' - 1) \Pi (\beta + \beta' + \beta'' - 1) \Pi (\gamma + \gamma' + \gamma'' - 1)}{\Pi l (\Pi a \Pi b \Pi c)^l \times \text{\&c.} \times \Pi l' (\Pi a' \Pi b' \Pi c')^{l'} \times \text{\&c.} \times \Pi l'' (\Pi a'' \Pi b'' \Pi c'')^{l''} \times \text{\&c.}} \\ & \times D \div (\Pi A \Pi B \Pi C), \end{aligned}\] \NFolio{S2}{74}where \(D =\) the determinant following, namely,
\[\begin{vmatrix} \alpha + \beta + \gamma, & 0, & 0, & \Sigma la, & \Sigma lb, & \Sigma lc \\ 0, & \alpha' + \beta' + \gamma', & 0, & \Sigma l'a', & \Sigma l'b', & \Sigma l'c' \\ 0, & 0, & \alpha'' + \beta'' + \gamma'', & \Sigma l''a'', & \Sigma l''b'', & \Sigma l''c'' \\ \alpha, & \alpha', & \alpha'', & \alpha + \alpha' + \alpha'', & 0, & 0 \\ \beta, & \beta', & \beta'', & 0, & \beta + \beta' + \beta'', & 0 \\ \gamma, & \gamma', & \gamma'', & 0, & 0, & \gamma + \gamma' + \gamma'' \end{vmatrix},\]
which, employing the equations
\[\begin{aligned} \alpha + \alpha' + \alpha'' & = \Sigma la + \Sigma l'a' + \Sigma l''a'' + A \\ \beta + \beta' + \beta'' & = \Sigma lb + \Sigma l'b' + \Sigma l''b'' + B \\ \gamma + \gamma' + \gamma'' & = \Sigma lc + \Sigma l'c' + \Sigma l''c'' + C, \end{aligned}\]
may be expressed under the forms
\[\lambda ABC + \mu BC + \mu' CA + \mu'' AB + \nu A + \nu' B + \nu'' C,\]
where all the coefficients \(\lambda\), \(\mu\), \(\nu\), are essentially positive functions of \(\alpha\), \(\beta\), \(\gamma\), \&c., \(\Sigma la\), \(\Sigma lb\), \(\Sigma lc\), \&c.

The general form of \(D\) is apparent, as is also the reason why there is no term in which one of the indices, \(A\), \(B\), \(C \ldots\) does not appear, namely, that the sum of the lines in the lower half of the square, minus the sum of the lines in its upper half, gives rise to the line of terms following, which may be substituted in place of any one of the existing lines
\[0, 0, 0 \ldots A, B, C \ldots\]
so that one of the letters \(A\), \(B\), \(C \ldots\) must appear in every actual term of the development.

(10) Let us return for a moment to show what the theorem becomes for the case of a single variable \(x\), from which the transition is to be made to \(u\).

For this case
\[J = \frac{dx}{du},\]
and the 1st minor which is a determinant of zero places, as is well known to those conversant with determinants, must be taken \(+ 1\). The formula then becomes
\[(-)^i (1)^\alpha \frac{N}{J^\omega} \left\{\left(\frac{d}{du}\right)^{a_1} x\right\}^{l_1} \left\{\left(\frac{d}{du}\right)^{a_2} x\right\}^{l_2} \ldots \left\{\left(\frac{d}{du}\right)^{a_e} x\right\}^{l_e} . \left(\frac{d}{du}\right)^A \vartheta,\]
where
\[i = l_1 + l_2 + \ldots + l_e, \quad \omega = \alpha = l_1a_1 + l_2a_2 + \ldots + l_ea_e + A,\]
and
\[N = \frac{\Pi (\alpha - 1)}{\Pi\alpha} \frac{\Pi (\alpha - 1)}{\Pi l_1 (\Pi a_1)^{l_1} \Pi l_2 (\Pi a_2)^{l_2} \ldots \Pi l_e (\Pi a_e)^{l_e} \Pi A} . D,\] \NFolio{S2}{75}where
\[D = \begin{vmatrix} \alpha, & \alpha - A \\ \alpha, & \alpha \end{vmatrix} = \alpha A.\]
Hence
\[N = \frac{\Pi (\alpha - 1)}{\Pi l_1 (\Pi a_1)^{l_1} \times \text{\&c.} \times \Pi l_e (\Pi a_e)^{l_e} \times \Pi (A - 1)},\]
agreeing, as it ought, with Burmann's Law.

(11) For particular classes of terms \(N\) admits of a reduction to a simpler form.

Thus, in the case of three variables, suppose that the matrix
\[\begin{matrix} \alpha, & \beta, & \gamma & \text{ assumes the form } & \alpha, & 0, & 0, \\ \alpha', & \beta', & \gamma' & & 0, & \beta', & 0, \\ \alpha'', & \beta'', & \gamma'' & & 0, & 0, & \gamma'', \end{matrix}\]
by which I mean that
\[\begin{gathered} \beta = 0, \quad \gamma = 0, \\ \alpha' = 0, \quad \gamma' = 0, \\ \alpha'' = 0, \quad \beta'' = 0. \end{gathered}\]
Then by substituting for the 4th, 5th, and 6th lines in \(D\) the differences between the 4th and 1st, the 5th and 2nd, the 6th and 3rd, respectively, \(D\) assumes the form
\[\begin{vmatrix} \alpha, & 0, & 0, & \Sigma la, & \Sigma lb, & \Sigma lc \\ 0, & \beta', & 0, & \Sigma l'a', & \Sigma l'b', & \Sigma l'c' \\ 0, & 0, & \gamma'', & \Sigma l''a'', & \Sigma l''b'', & \Sigma l''c'' \\ 0, & 0, & 0, & \begin{aligned} & \Sigma l'a' \\ & + \Sigma l''a'', \\ & + A \end{aligned} & - \Sigma lb, & - \Sigma lc \\ 0, & 0, & 0, & - \Sigma l'a', & \begin{aligned} & \Sigma lb \\ & + \Sigma l''b'', \\ & + B, \end{aligned} & - \Sigma l'c' \\ 0, & 0, & 0, & - \Sigma l''a'', & - \Sigma l''b'', & \begin{aligned} & \Sigma lc \\ & + \Sigma l'c' \\ & + C \end{aligned} \end{vmatrix},\]
which
\[= \alpha\beta'\gamma'' \times \begin{vmatrix} \Sigma l'a' + \Sigma l''a'' + A, & - \Sigma l'a', & - \Sigma l''a'' \\ - \Sigma lb, & \Sigma lb + \Sigma l''b'' + B, & - \Sigma l''b'' \\ - \Sigma lc, & - \Sigma l'c', & \Sigma lc + \Sigma l'c' + C \end{vmatrix},\]
which we may call \(\alpha\beta'\gamma''D'\).

\NFolio{S2}{76}The entire value of \(N\) is consequently
\[\begin{aligned} & \alpha\beta'\gamma'' \frac{\Pi (\alpha - 1) \Pi (\beta' - 1) \Pi (\gamma'' - 1)}{\Pi\alpha \Pi\beta' \Pi\gamma''} \\ & \times \frac{\Pi (\alpha - 1) \Pi (\beta' - 1) \Pi (\gamma'' - 1)}{\Pi l (\Pi a \Pi b \Pi c)^l \times \text{\&c.} \times \Pi l' (\Pi a' \Pi b' \Pi c')^{l'} \times \text{\&c.} \times \Pi l'' (\Pi a'' \Pi b'' \Pi c'')^{l''} \times \text{\&c.}} \\ & \times \frac{D}{\Pi A \Pi B \Pi C} \\ = {} & \frac{\Pi\alpha \Pi\beta' \Pi\gamma''}{\Pi l (\Pi a \Pi b \Pi c)^l \times \text{\&c.} \times \Pi l' (\Pi a' \Pi b' \Pi c')^{l'} \times \text{\&c.} \times \Pi l'' (\Pi a'' \Pi b'' \Pi c'')^{l''} \times \text{\&c.}} \\ & \times \frac{D'}{\Pi A \Pi B \Pi C}. \end{aligned}\]

(12) The form of \(D'\) is deserving of consideration on its own account. Call
\[\begin{aligned} & \Sigma l'a' = A_b, \quad \Sigma l''a'' = A_c, \\ & \Sigma lb = B_a, \quad \Sigma l''b'' = B_c, \\ & \Sigma lc = C_a, \quad \Sigma l'c' = C_b. \end{aligned}\]
Then
\[\begin{aligned} D' = {} & ABC + (A_b + A_c) BC + (B_c + B_a) CA + (C_a + C_b) AB \\ & + (B_cC_a + B_aC_b + B_aC_a) A + (C_aA_b + C_bA_c + C_bA_b) B \\ & + (A_bB_c + A_cB_a + A_cB_c) C. \end{aligned}\]

The entire number of terms is 16. In general, for \(m\) variables the corresponding number will be \((m + 1)^{m-1}\), as may easily be shown\Fn{The number of terms in \(D'\), since each of them has positive unity for its numerical coefficient, is evidently the value of a determinant, which, for three variables, is \[\begin{vmatrix} 3, & - 1, & - 1 \\ - 1, & 3, & - 1 \\ - 1, & - 1, & 3 \end{vmatrix}.\] \NPar To find in general the value of such a determinant in its more general form \[\begin{vmatrix} a, & - 1, & - 1 \\ - 1, & a, & - 1 \\ - 1, & - 1, & a \end{vmatrix},\] which is the discriminant of \(a (x^2 + y^2 + z^2) - 2yz - 2zx - 2xy\), we may observe that this latter formula becomes a perfect square, that is, loses two orders when \(a = - 1\). Hence \((a + 1)^2\) is a factor of the determinant. Again, when \(a = 2\) the sum of all the terms in each column is zero. Hence \((a - 2)\) is also contained in it as a factor; the complete value of the determinant is therefore \((a - 2) (a + 1)^2\), that is, \(4^2\), when \(a = 3\); and so for a determinant of the \(m\)th order we obtain \(\{a - (m - 1)\} (a + 1)^{m-1}\), which becomes \((m + 1)^{m-1}\) when \(a = m\). \NPar The same result may also be obtained directly by the integration of a linear equation of differences of the second order of the form given in the example at the foot of page 14, in Mr Cohen's paper in this \emph{Journal}. \NPar If we take \(D\), which also, like \(D'\), consists exclusively of positive terms, only with unit coefficients, the number of these terms for the case of 1, 2, 3 variables I find to be 1, 12, 432; and for the general case of \(m\) variables I presume that the law is \(m^m (m + 1)^{m-1}\).}.

\NFolio{S2}{77}The terms themselves may be found without calculation by means of a simple rule.

Suppose that there are four variables, we may then find \(D'\) for the case corresponding to the one just treated of for three variables by taking the product of
\[\begin{gathered} A_b + A_c + A_d + A, \\ B_a + B_c + B_d + B, \\ C_a + C_b + C_d + C, \\ D_a + D_b + D_c + D, \end{gathered}\]
and \emph{rejecting} every term in such product in which any group of the letters forms a cycle.

Thus, for example, every term in which \(A_b \times B_a\) enters must be rejected, because \(AB\), \(BA\) is a cycle.

So, again, every term in which \(A_b \times B_c \times C_a\) enters must be rejected, because \(AB\), \(BC\), \(CA\) forms a cycle.

We might take the product of \(A_a + A_b + A_c + A_d + A\), and the quantities similarly formed, and proceed as above; for since \(AA\) is a cycle, as is also \(BB\), \(CC\), \(DD\), therefore \(A_aB_bC_cD_d\) will not appear in the final result.

Applying the method of rejection, we find without difficulty \(D'\), which represents the determinant
\[\begin{aligned} & \begin{vmatrix} A + A_b + A_c + A_d, & - A_b, & - A_c, & - A_d \\ - B_a, & B + B_a + B_c + B_d, & - B_c, & - B_d \\ - C_a, & - C_b, & C + C_a + C_b + C_d, & - C_d \\ - D_a, & - D_b, & - D_c, & D + D_a + D_b + D_c \end{vmatrix}, \\ & = ABCD + \Sigma (A_b + A_c + A_d) BCD + \Sigma (A_bB_c + A_bB_d + A_cB_a \\ & \quad + A_cB_c + A_cB_d + A_dB_a + A_dB_c + A_dB_d) CD \\ & + \Sigma \left(\begin{gathered} A_dB_dC_d + (A_b + A_c) B_dC_d + (B_c + B_a) C_dA_d + (C_a + C_b) A_dB_d \\ \Sic{64}\{B_a (C_a + C_b) + B_cC_a\} C_d\Sic{65} + \{C_b (A_b + A_c) + C_aA_b\} A_d\Sic{66} \\ + \{A_c (B_c + B_a) + A_bB_c\} B_d\Sic{67} \end{gathered}\right) D. \end{aligned}\]
The total number of terms being
\[1 + 4 \times 3 + 8 \times 6 + 4 \times 16 = 125 = 5^3,\]
as it ought to be.

Other cases of simplification will readily suggest themselves; and, of course, when \(\gamma = 0\), \(\gamma' = 0\), \(\gamma'' = 0\), which equations imply also \(\Sigma lc = 0\), \(\Sigma l'c' = 0\), \(\Sigma l''c'' = 0\), and \(C = 0\), the value of \(N\) will reduce as it ought to the form corresponding to the case of only two variables, and so in general (the value of the coefficient of any term in the development of the transformed \NFolio{S2}{78}value of any differential coefficient of a function of several variables depending only upon such of them as appear in the term itself, and in no way upon the other variables not so appearing).

(13) To indicate the method of passing from the theory of transformation of systems explicitly to that of systems of variables implicitly connected, let us suppose \(\phi (x, y) = 0\) and that \(\frac{d^f\vartheta}{dx^f}\) is to be expressed in terms of \(\frac{d}{dy}\), \(\phi\), \(\vartheta\).

We may make this transformation depend upon our being able to solve the following question in the reversion of series, namely:

Given
\[\begin{aligned} & \xi = a\rho + b\sigma + \frac{1}{1.2} (c\rho^2 + 2d\rho\sigma + e\sigma^2) + \text{\&c.}, \\ & \eta = a'\rho + b'\sigma + \frac{1}{1.2} (c'\rho^2 + 2d'\rho\sigma + e'\sigma^2) + \text{\&c.}, \end{aligned}\]
\emph{to express \(\rho^h\sigma^k\) in terms of \(\xi\), \(\eta\)}. The solution of this question, when \(b = 0\), \(a' = 0\), has been given by Jacobi, \emph{Crelle}, t. \textsc{vi}. 1830; and as is obvious and pointed out by Jacobi, the general case, by either of two methods, namely, combination of the equations or linear transformations effected in the variables \(\rho\), \(\sigma\) contained in them, may be made to depend on the particular case for which \(b = 0\), \(a' = 0\); but Jacobi has not followed out the effects of these processes, and apparently was not aware of the results being (as we may now see is the case) capable of an explicit representation, which mode of representation is essential for the purpose we have in view.

Let \(x\), \(y\) be functions of \(u\), \(v\); and suppose \(x\), \(y\), \(\vartheta\) to become \(x + \xi\), \(y + \eta\), \(\vartheta + \tau\), when \(u\) and \(v\) become \(u + h\) and \(v + k\) respectively; then we shall have
\[\begin{aligned} & \xi = \frac{dx}{du} h + \frac{dx}{dv} k + \text{\&c.} + \left\{\text{\&c.} + \frac{1}{\Pi A \Pi B} \frac{d^{A+B}x}{du^A dv^B} h^Ak^B + \text{\&c.}\right\} + \text{\&c.}, \\ & \eta = \frac{dy}{du} h + \frac{dy}{dv} k + \text{\&c.} + \left\{\text{\&c.} + \frac{1}{\Pi A \Pi B} \frac{d^{A+B}y}{du^A dv^B} h^Ak^B + \text{\&c.}\right\} + \text{\&c.}, \\ & \tau = \frac{d\vartheta}{du} h + \frac{d\vartheta}{dv} k + \text{\&c.} + \left\{\text{\&c.} + \frac{1}{\Pi A \Pi B} \frac{d^{A+B}\vartheta}{du^A dv^B} h^Ak^B + \text{\&c.}\right\} + \text{\&c.}; \end{aligned}\]
but treating \(\tau\) as a function of \(\xi\), \(\eta\), we have also
\[\tau = \text{\&c.} + \left\{\text{\&c.} + \frac{1}{\Pi f \Pi g} \cdot \frac{d^{f+g}\vartheta}{dx^f dy^g} \xi^f\eta^g + \text{\&c.}\right\} + \text{\&c.}\]

Hence \(\frac{1}{\Pi f \Pi g} \cdot \frac{d^{f+g}\vartheta}{dx^f dy^g}\) being expanded by means of our theorem in terms of \(\frac{d}{du}\), \(\frac{d}{dv}\), \(x\), \(y\), \(\vartheta\), the coefficient in such expansion of \(\frac{d^{A+B}\vartheta}{du^A dv^B}\) will exhibit the value of the coefficient of \(\xi^f\eta^g\) in the expansion of \(\frac{1}{\Pi A \Pi B} h^Ak^B\) in terms of \(\xi\) and \(\eta\).

\NFolio{S2}{79}(14) As there are no quantitative relations between the coefficients in the equations above written which express \(\xi\) and \(\eta\), we are therefore now able to express the value of \(h^Ak^B\) in terms of \(\xi\) and \(\eta\) when \(\xi\) and \(\eta\) are respectively expressed as rational integral functions of (and vanishing with) \(h\) and \(k\). Thus, let us write in general
\[\begin{aligned} & \xi = \Sigma p_{r,s} h^rk^s, \\ & \eta = \Sigma q_{r,s} h^rk^s, \end{aligned}\]
where \(p_{0,0}\) and \(q_{0,0}\) are each zero, but all the other values of \(p\) and \(q\) absolutely arbitrary. We have now \(p_{r,s}\), \(q_{r,s}\) respectively replacing
\[\frac{1}{\Pi r \Pi s} \frac{d^{r+s}x}{du^r dv^s}, \quad \frac{1}{\Pi r \Pi s} \frac{d^{r+s}y}{du^r dv^s}\]
and consequently the general term in the expansion of \(h^Ak^B\) as a function of \(\xi\) and \(\eta\) will be \(I_{f,g} \xi^f\eta^g\), where
\[\begin{aligned} I_{f,g} = {} & \frac{\Pi A \Pi B}{\Pi f \Pi g} \Sigma (-)^{i+\beta+\alpha'} \frac{N}{J^{\alpha+\beta+\alpha'+\beta'}} q^\alpha_{0,1} p^{\alpha'}_{0,1} q^\beta_{1,0} p^{\beta'}_{1,0} \\ & \times (\Pi a \Pi b p_{a,b})^l \times \text{\&c.} \times (\Pi a' \Pi b' q_{a',b'})^{l'} \times \text{\&c.}, \end{aligned}\]
where
\[\begin{aligned} N = {} & \frac{\Pi (\alpha + \beta - 1) \Pi (\alpha' + \beta' - 1)}{\Pi\alpha \Pi\beta \Pi\alpha' \Pi\beta'} \\ & \times \frac{\Pi (\alpha + \alpha' - 1) \Pi (\beta + \beta' - 1)}{\Pi l (\Pi a \Pi b)^l \times \text{\&c.} \times \Pi l' (\Pi a' \Pi b')^{l'} \times \text{\&c.}} \times \frac{D}{\Pi A \Pi B}, \end{aligned}\]
and
\[J = \begin{vmatrix} p_{1,0}, & p_{0,1} \\ q_{1,0}, & q_{0,1} \end{vmatrix}.\]
Hence
\[\begin{aligned} I_{f,g} = {} & \Sigma \left\{(-)^{\Sigma l+\Sigma l'+\beta+\alpha'} \frac{\Pi (\alpha + \beta - 1) \Pi (\alpha' + \beta' - 1)}{\Pi\alpha \Pi\beta \Pi\alpha' \Pi\beta'}\right. \\ & \times \frac{\Pi (\alpha + \alpha' - 1) \Pi (\beta + \beta' - 1)}{\Pi f \Pi g} \times \frac{q^\alpha_{0,1} q^\beta_{1,0} p^{\alpha'}_{0,1} p^{\beta'}_{1,0}}{(p_{1,0} q_{0,1} - p_{0,1} q_{1,0})^{\alpha+\beta+\alpha'+\beta'}} \\ & \times \begin{vmatrix} \alpha + \beta, & & \Sigma la, & \Sigma lb \\ & \alpha' + \beta', & \Sigma l'a', & \Sigma l'b' \\ \alpha, & \alpha', & \alpha + \alpha', & \\ \beta, & \beta', & & \beta + \beta' \end{vmatrix} \\ & \left.\times \left(\frac{p^l_{a,b}}{\Pi l} \times \text{\&c.} \times \frac{q^{l'}_{a',b'}}{\Pi l'} \times \text{\&c.}\right)\right\}, \end{aligned}\] \NFolio{S2}{80}\(\alpha\), \(\beta\); \(\alpha'\), \(\beta'\); \(l\), \(l'\), \&c., being any system of positive integers which are capable of satisfying the equations
\[\begin{aligned} \alpha + \beta & = \Sigma l + f, \\ \alpha' + \beta' & = \Sigma l' + f'\Sic{68}, \\ \alpha + \alpha' & = \Sigma la + \Sigma l'a' + A, \\ \beta + \beta' & = \Sigma lb + \Sigma l'b' + B. \end{aligned}\]

Hence the value of \(h^Ak^B\), which \(= \Sigma I_{f,g} \xi^f\eta^g\), is completely determined as an explicit function of \(\xi\), \(\eta\), and the coefficients \(p\), \(q\), of the equations by which \(\xi\), \(\eta\), are given in terms of \(h\) and \(k\).

(15) So for three variables, supposing
\[\begin{aligned} & \xi = \Sigma m_{r,s,t} h^rk^sl^t, \\ & \eta = \Sigma n_{r,s,t} h^rk^sl^t, \\ & \zeta = \Sigma p_{r,s,t} h^rk^sl^t, \end{aligned}\]
where \(m_{0,0,0}\), \(n_{0,0,0}\) and \(p_{0,0,0}\), are each zero, but all other values of \(m\), \(n\), \(p\) absolutely arbitrary, making
\[\begin{vmatrix} m_{1,0,0}, & m_{0,1,0}, & m_{0,0,1} \\ n_{1,0,0}, & n_{0,1,0}, & n_{0,0,1} \\ p_{1,0,0}, & p_{0,1,0}, & p_{0,0,1} \end{vmatrix} = J,\]
and writing in general
\[\begin{gathered} \frac{d \log J}{dm_{i,i',i''}} = \mu_{i,i',i''}, \\ \frac{d \log J}{dn_{i,i',i''}} = \nu_{i,i',i''}, \\ \frac{d \log J}{dp_{i,i',i''}} = \phi_{i,i',i''}, \end{gathered}\]
we shall find
\[h^Ak^Bl^C = \Sigma I_{f,g,h} \xi^f\eta^g\zeta^h,\]
where
\[\begin{aligned} I_{f,g,h} = {} & \Sigma \left\{\left((-)^{\Sigma l+\Sigma l'+\Sigma l''} \frac{\Pi (\alpha + \beta + \gamma - 1) \Pi (\alpha' + \beta' + \gamma' - 1) \Pi (\alpha'' + \beta'' + \gamma'' - 1)}{\Pi\alpha \Pi\beta \Pi\gamma \Pi\alpha' \Pi\beta' \Pi\gamma' \Pi\alpha'' \Pi\beta'' \Pi\gamma''}\right.\right. \\ & \left.\frac{\Pi (\alpha + \alpha' + \alpha'' - 1) \Pi (\beta + \beta' + \beta'' - 1) \Pi (\gamma + \gamma' + \gamma'' - 1)}{\Pi f \Pi g \Pi h}\right) \\ & \times D \times \mu^\alpha_{1,0,0} \mu^\beta_{0,1,0} \mu^\gamma_{0,0,1} \nu^{\alpha'}_{1,0,0} \nu^{\beta'}_{0,1,0} \nu^{\gamma'}_{0,0,1} \phi^{\alpha''}_{1,0,0} \phi^{\beta''}_{0,1,0} \phi^{\gamma''}_{0,0,1} \\ & \left.\times \frac{m^l_{a,b,c}}{\Pi l} \times \text{\&c.} \times \frac{n^{l'}_{a',b',c'}}{\Pi l'} \times \text{\&c.} \times \frac{p^{l''}_{a'',b'',c''}}{\Pi l''} \times \text{\&c.}\right\}, \end{aligned}\]
where \(D\) is a known determinant of the sixth order expressible in terms of \NFolio{S2}{81}\(\alpha\), \(\beta\), \(\gamma\); \(\alpha'\), \(\beta'\), \(\gamma'\); \(\alpha''\), \(\beta''\), \(\gamma''\); \(\Sigma la\), \(\Sigma lb\), \(\Sigma lc\); \(\Sigma l'a'\), \(\Sigma l'b'\), \(\Sigma l'c'\); \(\Sigma l''a''\), \(\Sigma l''b''\), \(\Sigma l''c''\), and where
\[\begin{aligned} \alpha + \beta + \gamma & = \Sigma l + f, \\ \alpha' + \beta' + \gamma' & = \Sigma l' + g, \\ \alpha'' + \beta'' + \gamma'' & = \Sigma l'' + h, \\ \alpha + \alpha' + \alpha'' & = \Sigma la + \Sigma l'a' + \Sigma l''a'' + A, \\ \beta + \beta' + \beta'' & = \Sigma lb + \Sigma l'b' + \Sigma l''b'' + B, \\ \gamma + \gamma' + \gamma'' & = \Sigma lc + \Sigma l'c' + \Sigma l''c'' + C. \end{aligned}\]

(16) Suppose now that we wish from the equation \(0 = \Sigma p_{r,s}h^rk^s\) to deduce the value of \(k^\beta\Sic{69}\) in terms of \(h\).

We may put
\[\begin{aligned} & \xi = \Sigma p_{r,s}h^rk^s, \\ & \eta = h, \end{aligned}\]
and then apply the formula of reversion for finding \(k^\beta\Sic{70}\) in terms of \(\xi\) and \(\eta\); but since \(\xi = 0\), we may reject all the terms out of \(\Sigma I_{f,g} \xi^f\eta^g\), except those in which \(f = 0\); moreover, in adapting the formula applicable to this case, we must put \(q_{r,s} = 0\) for all values of the system \(r\), \(s\), except 1, 0, and for that system \(q_{1,0} = 1\); we have, therefore, to retain such terms only in \(I_{0,g}\) for which \(\alpha = 0\), \(\Sigma l'a' = 0\), \(\Sigma l'b' = 0\); \(D\) consequently becomes
\[\begin{aligned} & \begin{vmatrix} \beta, & 0, & \Sigma la, & \Sigma lb \\ 0, & \alpha' + \beta', & 0, & 0 \\ 0, & \alpha', & \alpha', & 0 \\ \beta, & \beta', & 0, & \beta + \beta' \end{vmatrix} \\ & = \alpha' (\alpha' + \beta') \begin{vmatrix} \beta, & \Sigma lb \\ \beta, & \beta + \beta' \end{vmatrix} = \alpha' (\alpha' + \beta') \beta \begin{vmatrix} 1, & \beta + \beta' - B \\ 1, & \beta + \beta' \end{vmatrix} \\ & = \alpha' (\alpha' + \beta') \beta B; \end{aligned}\]
hence
\[\begin{aligned} I_{0,g} = {} & \Sigma \left\{(-)^{\Sigma l+\beta+\alpha'} \frac{\Pi\beta \Pi (\alpha' + \beta')}{\Pi\beta \Pi\alpha' \Pi\beta'} \times \frac{\Pi\alpha' \Pi (\beta + \beta' - 1) B}{\Pi g}\right. \\ & \left.\times \frac{p^{\alpha'}_{0,1} p^{\beta'}_{1,0}}{p_{0,1}^{\beta+\alpha'+\beta'}} \times \frac{p^l_{a,b}}{\Pi l} \times \text{\&c.}\right\}, \end{aligned}\]
with the conditions
\[\left.\begin{aligned} \alpha' & = \Sigma la, & \beta & = \Sigma l \\ \beta + \beta' & = \Sigma lb + B, & \alpha' + \beta' & = g \end{aligned}\right\}; \tag{\(\omega\)}\] \NFolio{S2}{82}we have, therefore, finally
\[k^B = B\Sigma \left(\left\{\Sigma (-)^{\Sigma la} \frac{\Pi \{\Sigma (lb) + B - 1\}}{\Pi \Sigma \{l (b - 1) + B\}}\Sic{71} \cdot \frac{p_{1,0}^{\Sigma (l(b-1))+B}}{p_{0,1}^{\Sigma (lb)+B}} \cdot \frac{(p^l_{a_1b_1})}{\Pi l} \ldots \frac{(p^{l_e}_{a_e,b_e})}{\Pi l_e}\right\} h\Sic{72}\right)\]
with the sole condition deduced from the system (\(\omega\)),
\[l_1 (a_1 + b_1 - 1) + l_2 (a_2 + b_2 - 1) + \ldots + l_e (a_e + b_e - 1) = g - B.\]

Suppose, now, that \(\phi (x, y) = 0\), and that we wish to express \(\frac{d^g\vartheta}{dx^g}\) (where, for greater simplicity, I consider \(\vartheta\) a function only of \(y\)) in terms of \(x\), \(y\), without solving the equation \(\phi = 0\); we know that if we write
\[\frac{d\phi}{dx} h + \frac{d\phi}{dy} k + \text{\&c.} + \left\{\text{\&c.} + \frac{\left(\frac{d}{dx}\right)^\epsilon \left(\frac{d}{dy}\right)^\omega}{\Pi\epsilon \Pi\omega}\Sic{73} h^\epsilon k^\omega + \text{\&c.}\right\} + \text{\&c.},\]
then \(\frac{1}{\Pi g} \frac{d^g\vartheta}{dx^g}\) will be the coefficient of \(h^g\) in the expansion of
\[\frac{d\vartheta}{dy} k + \frac{d^2\vartheta}{dy^2} \frac{k^2}{1.2} + \frac{d^3\vartheta}{dy^3} \frac{k^3}{1.2.3} \text{ \&c. in terms of } h.\]
Consequently, if we make
\[\begin{gathered} \frac{d^g\vartheta}{dx^g} = \Sigma E_B \frac{d^B\vartheta}{dy^B}, \\ E_B = \frac{\Pi g}{\Pi (B - 1)} \Sigma (-)^{\Sigma la} \frac{\Pi \{\Sigma (lb) + B - 1\}}{\{\Pi\Sigma (lb) + B - \Sigma l\}}\Sic{74} \\ \times \frac{\left(\frac{d\phi}{dx}\right)^{\Sigma lb+B-\Sigma l}}{\left(\frac{d\phi}{dy}\right)^{\Sigma lb+B}} \frac{\left\{\left(\frac{d}{dx}\right)^a \left(\frac{d}{dy}\right)^b \phi\right\}^l}{\Pi l (\Pi a \Pi b)^l} \ldots \frac{\left\{\left(\frac{d}{dx}\right)^{a_e} \left(\frac{d}{dy}\right)^{b_e} \phi\right\}^{l_e}}{\Pi l_e (\Pi a_e \Pi b_e)^{l_e}}, \end{gathered}\]
where, as before, writing in general \(a_k + b_k - 1 = c_k\),
\[l_1c_1 + l_2c_2 + \ldots + l_ec_e = g - B,\]
\(g\) being now given, and \(B\) variable and subject to assume in succession every value from 1 up to \(B\Sic{75}\).

(17) By way of verifying the above formula, and as a protection against accidental errors of calculation, suppose \(\phi = - x + \psi (y)\), so that
\[\frac{d\phi}{dx} = - 1, \quad \frac{d\phi}{dy} = \frac{d\psi}{dy};\]
the only terms to be retained are those in which no (\(a\)) index appears.

\NFolio{S2}{83}We have, therefore, for this case \(\Sigma l (b - 1) = g - B\), that is,
\[\Sigma lb + B - \Sigma l = g,\]
and
\[E_B = \frac{\Pi \{\Sigma (lb) + B - 1\}}{\Pi l (\Pi b_1)^l \ldots \Pi l_e (\Pi b_e)^{l_e}}\Sic{76}\Sic{77} \frac{(-)^g}{\left(\frac{d\psi}{dy}\right)^{g+\Sigma l}} \left\{\left(\frac{d}{dy}\right)^b \psi\right\}^l \ldots \left\{\left(\frac{d}{dy}\right)^{b_e} \psi\right\}^{l_e}\]
agreeing, as required, with Burmann's law.

(18) As another example, in illustration of the fact that our general theorem embraces the whole theory of reversion, suppose we have the equation \(\Sigma m_{r,s,t}q^rk^sl^t = 0\), and that it is required from this equation to deduce \(l^C\) as a function of \(h\Sic{78}\) and \(k\).

We may write
\[\begin{aligned} & \xi = \Sigma m_{r,s,t}q^rk^sl^t, \\ & \eta = q, \\ & \zeta = k. \end{aligned}\]

We have then
\[l^C = \Sigma I_{0,g,h}q^gk^h,\]
and in assigning the value of \(I_{0,g,h}\), we need, moreover, to retain in \(I_{0,g,h}\) only those terms in which the \(a'\), \(b'\), \(c'\) and \(a''\), \(b''\), \(c''\) systems of indices are wanting; for
\[\begin{gathered} \Sigma l'a' = 0, \quad \Sigma l'b' = 0, \quad \Sigma l'c' = 0, \\ \Sigma l''a'' = 0, \quad \Sigma l''b'' = 0, \quad \Sigma l''c'' = 0. \end{gathered}\]
Moreover \(\alpha\), \(\beta\), \(\gamma\); \(\alpha'\), \(\beta'\), \(\gamma'\); \(\alpha''\), \(\beta''\), \(\gamma''\); being the indices respectively of the minor determinants of the matrix
\[\begin{matrix} m_{1,0,0}; & m_{0,1,0}; & m_{0,0,1}; \\ 1; & 0; & 0; \\ 0; & 1; & 0; \end{matrix}\]
we may consider \(\alpha = 0\), \(\beta = 0\), \(\beta' = 0\), \(\alpha'' = 0\), since the minor determinants which have these indices are all zero.

Hence, for the actual terms in \(I_{0,g,h}\), \(D\) becomes
\[\begin{vmatrix} \gamma, & \ldots, & \ldots, & \Sigma la, & \Sigma lb, & \Sigma lc \\ \ldots, & \alpha' + \gamma', & \ldots, & \ldots, & \ldots, & \ldots \\ \ldots, & \ldots, & \beta'' + \gamma'', & \ldots, & \ldots, & \ldots \\ \ldots, & \alpha', & \ldots, & \alpha', & \ldots, & \ldots \\ \ldots, & \ldots, & \beta'', & \ldots, & \beta'', & \ldots \\ \gamma, & \gamma', & \gamma'', & \ldots, & \ldots, & \gamma + \gamma' + \gamma'' \end{vmatrix}\] \NFolio{S2}{84}which obviously reduces to the form
\[\begin{aligned} & \alpha'\beta'' (\alpha' + \gamma') (\beta'' + \gamma'') \begin{vmatrix} \gamma, & \Sigma lc \\ \gamma, & \Sigma lc + C \end{vmatrix} \\ & = \alpha'\beta'' (\alpha' + \gamma') (\beta'' + \gamma'') \gamma C; \end{aligned}\]
also the equations of condition between the indices become
\[\begin{aligned} \gamma & = \Sigma l, & \alpha' & = \Sigma la, \\ \alpha' + \gamma' & = g, & \beta'' & = \Sigma lb, \\ \beta'' + \gamma'' & = h, & \gamma + \gamma' + \gamma'' & = \Sigma lc + C, \end{aligned}\]
in addition to the special equations
\[\alpha = 0, \quad \beta = 0, \quad \alpha'' = 0, \quad \beta' = 0.\]
Hence \(l^C = \Sigma I_{g,h}q^gk^h\), where \(I_{g,h}\) represents
\[\begin{aligned} & (-)^{\Sigma l} \frac{\Pi g \Pi h}{\Pi\gamma \Pi\alpha' \Pi\gamma' \Pi\beta'' \Pi\gamma''} . \frac{\Pi\alpha' \Pi\beta'' \Pi (\gamma + \gamma' + \gamma'' - 1) C}{\Pi g \Pi h} . \text{\&c.} \\ & = (-)^{\Sigma l} C \frac{\Pi (\gamma + \gamma' + \gamma'' - 1)}{\Pi\gamma \Pi\gamma' \Pi\gamma''} . \frac{m_{0,0,1}^{\alpha'+\beta''} (- m_{0,1,0})^{\gamma''} (- m_{1,0,0})^{\gamma'}}{m_{0,0,1}^{\gamma+\gamma'+\gamma''+\alpha'+\beta''}} \times \text{\&c.} \\ & = \Sigma (-)^{\gamma+\gamma'+\gamma''} C \frac{\Pi (\gamma + \gamma' + \gamma'' - 1)}{\Pi\gamma \Pi\gamma' \Pi\gamma''} \frac{m^{\gamma''}_{0,1,0} m^{\gamma'}_{1,0,0}}{m_{0,0,1}^{\gamma+\gamma'+\gamma''}} \\ & \quad \times \frac{m^l_{abc}}{\Pi l} \times \frac{m^{l_2}_{a_2b_2c_2}}{\Pi l_2} \ldots \times \frac{m^{l_e}_{a_eb_ec_e}}{\Pi l_e}, \end{aligned}\]
where \(l_1 (a_1 + b_1 + c_1 - 1) + \ldots + l_e (a_e + b_e + c_e - 1) = g + h - C\), \(g\) and \(h\) being assumed of any values respectively, such that their sum is not less than \(C\): the partitionment of \(g + h - C\), gives every possible system
\[l_1 \ldots l_e; \quad (a + b + c - 1) \ldots (a_e + b_e + c_e - 1);\]
and to every such system correspond known systems of values of \(a\), \(b\), \(c\); \(\ldots\); \(a_e\), \(b_e\), \(c_e\). We have then \(\gamma = \Sigma l\), \(\gamma' + \gamma'' = \Sigma l (c - 1) + C\), which latter equation, for each value of \(c\), gives \(\Sigma l (c - 1) + C + 1\) systems of values of \(\gamma'\) and \(\gamma''\). Thus we have the complete solution of the equation \(\Sigma m_{r,s,t}q^rk^sl^t = 0\).

In like manner, if we suppose \(i\) variables \(q_1\), \(q_2\), \(\ldots q_i\), and for greater simplicity, in addition to the condition always supposed of the constant term being zero, likewise conceive that the coefficient shall be unity in each linear term of the equation
\[\Sigma m_{r_1r_2 \ldots r_i}q_1^{r_1}q_2^{r_2} \ldots q_i^{r_i} = 0,\]
we shall find
\[\begin{aligned} q_i^{A_i} = {} & \Sigma (-)^{\gamma_1+\gamma_2+\ldots+\gamma_i} A_i \frac{\Pi (\gamma_1 + \gamma_2 + \ldots + \gamma_i - 1)}{\Pi\gamma_1 \Pi\gamma_2 \ldots \Pi\gamma_i} \\ & \times \frac{(m^l_{1_a2_a \ldots i_a})^l}{\Pi l}\Sic{79} \times \text{\&c.} \times \frac{(m_{1_{a_e}2_{a_e} \ldots i_{a_e}})^{l_e}}{\Pi l_e} q_1^{f_1}q_2^{f_2} \ldots q_{i-1}^{f_{i-1}}, \end{aligned}\] \NFolio{S2}{85}with the conditions following for finding the (\(\gamma\)) and \({}^1a\), \({}^2a \ldots {}^ia \ldots {}^1a_e\), \({}^2a_e \ldots {}^ia_e\) systems, namely,
\[\begin{gathered} \Sigma l ({}^1a + {}^2a + \ldots + {}^ia - 1) = f_1 + f_2 + \ldots + f_{i-1} - A_i, \\ \gamma_1 = \Sigma l, \quad \gamma_2 + \gamma_3 + \ldots + \gamma_i = \Sigma l_i (a_i - 1) + A_i + 1\Sic{80}. \end{gathered}\]

(19) In like manner we may without difficulty assign the general law for solving with like generality any number of simultaneous equations between any greater number of variables, the functions equivalent to zero being all supposed to be without a constant term, and to be expressed as rational integral functions of the variables; and we can consequently pass from one system of independent variables to any new system in whatever way, whether explicitly or implicitly, through any number of equations and any number of connecting variables, the two systems may be supposed to be related.

\UnitStart{17}{PAPER 17}{17. On a Discovery in the Partition of Numbers}
\NFolio{S2}{86}\PaperTitle{On a Discovery in the Partition of Numbers\Fn{From the last foot-note at p. 87, it follows that the non-periodical part of the analytical expression for the number of ways in which \(n\) can be composed of the \(r\) elements \(a\), \(b\), \(c \ldots l\), is the coefficient of \(\frac{1}{t}\) in the expansion, in a series of ascending powers of \(t\), of the fraction \(\frac{e^{nt}}{(1 - e^{-at}) (1 - e^{-bt}) \ldots (1 - e^{-lt})}\). Moreover, if we suppose \(\frac{1}{(1 - x^a) (1 - x^b) \ldots (1 - x^l)} = \frac{P}{(1 - x)^r} +\) fractions not containing \((1 - x)\) in the denominator, it further follows that, for values of \(n\) not less than \(r\), the coefficient of \(x^n\) in \(P\) will be the coefficient of \(\frac{1}{t}\) in the expression \par\vskip4pt{\fontsize{12}{16}\selectfont\(\displaystyle \frac{e^{(n-r)t} . (e^t - 1)^r}{(1 - e^{-at}) (1 - e^{-bt}) \ldots (1 - e^{-lt})},\)} which is evidently zero, as it ought to be.}}
\SourceLine{\emph{Quarterly Journal of Mathematics}, \textsc{i}. (1857), pp. 81--84.}
\textsc{Let} \(a_1\), \(a_2\), \(\ldots a_r\) be any given system of integer elements; I call the number of ways of composing the number \(n\) with these elements the \emph{quotity}\Fn{Thus the quotity of \(n\) in respect to \(a\) and 1 is the integer next greater than \(\frac{n}{a}\); the complete expression for this quantity, it may be mentioned, is \[\frac{1}{a} (n + \frac{1}{2}\Sic{81}) - \frac{1}{a^2} \Sigma \{(a - 1) + (a - 2) \rho + \ldots + \rho^{a-2}\} \rho^{n+1},\] where \(\rho\) is a prime root of \(\frac{\rho^a - 1}{\rho - 1} = 0\). \NPar The quotity of \(n\) in respect to the consecutive elements 1, 2, 3 \(\ldots r\) is equal to the number of ways of partitioning \(n + r\) into \(r\) parts.} of \(n\) in respect to the given elements. Let the least common multiple of \(a_1\), \(a_2\), \(a_3\), \(\ldots a_r\) be called \(p\) and let the roots of \(\frac{x^p - 1}{x - 1} = 0\) be called \(\rho\), then we may express the quotity in question under the form
\[A + U,\] \NFolio{S2}{87}where \(A\) is an algebraical function of \(n\) and the elements, which is clear of all exponential expressions, and \(U\) is of the form
\[\Sigma (A_0 + A_1\rho + A_2\rho^2 + \text{\&c.} + A_{p-1}\rho^{p-1}) \rho^n\FnM{en21}.\]\FnT{en21}{The coefficients \(A_0\), \(A_1\), \&c., are, in general, algebraical functions of \(n\) and of the elements whose degree in \(n\) is one unit inferior to the greatest number of the elements having the same common measure.}
I call \(U\) the quot-undulant\Fn{The quot-undulant, although for present purposes presented as a single whole, is in fact a collective quantity made up, and most simply and naturally expressed by means of the sum of a series of analogous periodic or periodico-progressive functions, whose number is the same as that of the distinct elements, and whose periods are respectively measured by the number of units in each such element; it may be compared with a great wave, composed of a number of wavelets, whose lengths are either the same as or submultiples of its own. This is the view first taken by Mr Cayley, who, in his researches, has followed in the footsteps of Euler, but to which, also, I have been independently and unavoidably conducted by the method of investigation peculiar to myself. Sir John Herschel and Mr Kirkman have not taken this view, and accordingly there is an unnecessary complexity in their statements of results.}; \(A\) the quot-additant\Fn{If we suppose the fraction \(\frac{1}{(1 - x^{a_1}) (1 - x^{a_2}) \ldots (1 - x^{a_r})}\) thrown under the form \[\frac{P}{(1 - x)^r} + \frac{Q}{(1 - x^{a_1}) (1 - x^{a_2}) \ldots (1 - x^{a_r}) \div (1 - x)^r},\] the quot-additant of \(n\) is the coefficient of \(x^n\) in \(\frac{P}{(1 - x)^r}\) which gives the means of expressing \(P\), and consequently also \(Q\). Compare Note iv. in M. Serret's excellent \emph{Cours d'Algèbre supérieure}, 2nd edition.}. I shall say nothing at present about the former, although I can express its value completely for any system of elements which are prime each to each, or of which the relations of identity existing between the prime factors are given: my theorem, for present purposes, is confined to the quot-additant, which may be written under the form following, namely,
\[\begin{aligned} \frac{1}{a_1a_2 \ldots a_r} & \left\{B_1 + B_2n + B_3 \frac{n^2}{1.2} + \text{\&c.} \ldots + B_{r-1} \frac{n^{r-2}}{1.2 \ldots (r - 2)}\right. \\ & \left.+ B_r \frac{n^{r-1}}{1.2 \ldots (r - 1)}\right\}, \end{aligned}\]
where
\[B_\omega = \Sigma C_{\omega_{\theta_1}} C_{\omega_{\theta_2}} \ldots C_{\omega_{\theta_r}} S (a_1^{\omega_{\theta_1}} a_2^{\omega_{\theta_2}} \ldots a_r^{\omega_{\theta_r}}),\]
\(S\) denoting as usual that a symmetrical function is to be formed, of which the quantity which follows it is the type of the general term, and the symbol \(\Sigma\) referring to a summation to be effected in respect to all the distinct systems of integer values (zeros included in the number) of \(\omega_{\theta_1}\), \(\omega_{\theta_2}\), \(\ldots \omega_{\theta_r}\), whose sum is \(r - \omega\), and where, in general, \(C_m\) denotes the coefficient of \(t^m\) in
\[\frac{te^t}{e^t - 1}\FnM{en22}.\]\FnT{en22}{The theorem may also be stated as follows. Let \(A_0\), \(A_1\), \(A_2\), \&c., denote the successive coefficients in the expansion in a series of ascending powers of \(x\) of the reciprocal of the product of \(1 - e^{-ax}\), \(1 - e^{-bx}\), \(\ldots 1 - e^{-lx}\), then will the quot-additant of \(n\) in respect of the \(r\) elements \(a\), \(b\), \(c \ldots l\), be expressed by \(A_{r-1} + A_{r-2}.n + A_{r-3} . \frac{n^2}{1.2} + \ldots + A_0 . \frac{n^{r-1}}{1.2.3 \ldots (r - 1)}\).}

\NFolio{S2}{88}\emph{Examples.} The quot-additants of \(n\), in respect to the systems \(a\); \(a\), \(b\); \(a\), \(b\), \(c\); \(a\), \(b\), \(c\), \(d\), \&c., respectively, are as follows:
\[\begin{gathered} \frac{1}{a}, \quad \frac{1}{ab} \left(\frac{a + b}{2} + n\right), \\ \frac{1}{abc} \left(\frac{a^2 + b^2 + c^2 + 3ab + 3ac + 3bc}{12} + \frac{a + b + c}{2} n + \frac{n^2}{1.2}\right), \\ \frac{1}{abcd} \left(\frac{\Sigma a^2b + 3\Sigma abc}{24} + \frac{(\Sigma a)^2 + 3\Sigma ab}{12}\Sic{82} n + \frac{\Sigma a}{4} n^2 + \frac{n^3}{1.2.3}\right)\FnM{en23}. \end{gathered}\]\FnT{en23}{When the elements \(a\), \(b\), \(c \ldots l\) are prime each to each, the quot-undulant will not contain \(n\), that is, will be strictly periodic. For this case, therefore, the difference between the quot-additant of \(n\) and that of \(n - (a.b.c \ldots l)\) will represent the difference between the entire quotity of \(n\) and that of \(n - (a.b.c \ldots l)\) in respect to the system supposed. We have consequently an easy method of verifying, by actual decompositions of numbers, the general expression for the additant part without knowing the value of the undulant part in the complete expression for the quotity. For the case in question the quot-additant may also be defined and calculated as the algebraical expression whose mean value is the same as the mean value of the quotity when the partible number passes through a period of \(a.b.c \ldots l\) consecutive integer values.}

So, again, the constant term in the quot-additant to the system of elements \(a\), \(b\), \(c\), \(d\), \(e\) will be
\[\frac{1}{abcde} \Sigma \left\{- \frac{a^4}{720} + \frac{a^2b^2}{144} + \frac{a^2bc}{48} + \frac{abcd}{16}\right\},\]
and to the system of six elements it will be
\[\frac{1}{abcdef} \Sigma \left\{- \frac{a^4b}{1440} + \frac{a^2b^2c}{288} + \frac{a^2bcd}{96} + \frac{abcde}{32}\right\};\]
it will be seen that the latter quantity under the sign of summation is obtained term for term from the one above by introducing a new element with the index unity in the numerator and doubling each denominator; this law is general, and is an immediate consequence of the fact that for a coefficient of \(i\) dimensions in the elements the only partitionments of \(i\) which appear in the groups of indices are those which are made up of the elements 1, 2, 4, 6, \&c., all the odd elements except 1 from the nature of Bernouilli's numbers giving rise to the coefficient zero, so that, consequently, the partitionments of \(2\iota + 1\) which enter into the expression in question, are all derived from those of \(2\iota\) by the addition of a single distinct unit.

The series of fractions \(\frac{1}{2}\), \(\frac{1}{12}\), 0, \(\Sic{83}\frac{1}{120}\), 0, \&c., arise in my method as the results of substituting \(\frac{1}{\omega + 1}\) in place of \(\frac{\delta^\omega\phi}{\phi}\) in the expansion of the successive variations of \(\log \phi\).

Thus,
\[\begin{gathered} \delta \log \phi = \frac{\phi'}{\phi} = \frac{1}{2}, \quad \delta^2 \log \phi = \frac{\phi''}{\phi} - \left(\frac{\phi'}{\phi}\right)^2 = \frac{1}{3} - \frac{1}{4} = \frac{1}{12}, \\ \delta^3 \log \phi = \frac{\phi'''}{\phi} - 3 \frac{\phi''\phi'}{\phi^2} + 2 \frac{\phi'^3}{\phi^3} = \frac{1}{4} - \frac{3}{6} + \frac{2}{8} = 0, \text{ \&c. \&c.} \end{gathered}\] \NFolio{S2}{89}Hence it may easily be collected, that if we write
\[\frac{te^t}{e^t-1}=1+K_1t-2K_2t^2+3K_3t^3\mp\text{\&c.},\]
we ought to have
\[K_i=\frac{1}{i}E_0-\frac{1}{i-1}E_1+\frac{1}{i-2}E_2\text{ \&c. }\pm E_{i-1},\]
where \(E_\omega\) denotes, in general, the coefficient of \(h^\omega\) in
\[\left(\frac{1}{2}+\frac{h}{2.3}+\frac{h^2}{2.3.4}+\text{\&c.}\right)^{i-\omega},\]
or, which is the same thing, \(K_i\) ought to be equal to the coefficient of \(t^i\) in \(\log\frac{e^t-1}{t}\) as is easily demonstrable to be the case by Maclaurin's Theorem.

In general, if the quot-additant of \(n\), in respect to the roots of
\[x^r+p_1x^{r-1}+p_2x^{r-2}+\text{\&c.}+p_r,\]
be expressed as a function of \(p_1\), \(p_2\), \(\ldots\) \(p_r\) and \(n\), and be called \(\frac{1}{p_r}Q_r\), we have the following equations existing, namely,
\[Q_r=\int dn\,Q_{r-1}\text{ and }\left(\frac{d}{dp_1}+p_1\frac{d}{dp_2}+\ldots+p_{r-1}\frac{d}{dp_r}\right)Q_r=-\frac{1}{2}Q_{r-1}.\]

\emph{Observation.} My method which has led me to the preceding theorem reposes upon the axiom, which I believe is quite new, that the mean value of the \(a.b.c\ldots l\) sums of homogeneous powers and products (all affected with the coefficient unity) of \(n\) dimensions in \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\), \(\lambda\), where \(\alpha^a=1\), \(\beta^b=1\), \(\ldots\) \(\lambda^l=1\), is equal to the quotity of \(n\) in respect to \(a\), \(b\), \(c\), \(\ldots\) \(l\).

\UnitStart{18}{PAPER 18}{18. On the Partition of Numbers}
\NFolio{S2}{90}\PaperTitle{On the Partition of Numbers}
\SourceLine{\emph{Quarterly Journal of Mathematics}, \textsc{i}. (1857), pp. 141--152. \emph{Also printed, Tortolini's Annali di Matematiche}, \textsc{viii}. (1857), pp. 12--21.}
\textsc{I must} reluctantly content myself for the present (unexpected events, which have robbed me of the leisure and calm of mind necessary for composition, and the due evolution and embodiment of ideas on any extensive scale, forbid me to do more) with a brief statement of the general solution of this important question, which (as known to my thrice-distinguished friend, Mr Cayley) I succeeded in completing almost immediately after the appearance of the last number of the Journal.

It must be clearly understood that the methods of Euler, De Morgan, Herschel, Kirkman, and Cayley (the last a great advance upon all that went before) have only afforded the means (with more or less generality) of determining the \emph{quotity} of a number in respect of given elements in any particular case; the existence of a universal algebraical representation of this quotity seems not even to have been suspected. Moreover, it will be found that the general formula, which I am about to give, possesses an immense practical advantage in point of facility of computation over the methods previously employed. Thus, for example, I have been able to compute by it, in a moderate space of time, the number of ways of partitioning \(n\) into nine parts; the enormous complexity of the calculations required by the methods of Herschel and Cayley had induced those distinguished authors to rest satisfied with stopping short at the formula for only five parts.

My result has been erected upon a completely independent basis, and deduced by an equally original method, namely, the axiom contained in the observation at the end of my former paper combined with a simple theorem for expressing, by means of partial fractions, the sum of the homogeneous \NFolio{S2}{91}powers and products of any number of quantities, not merely for the \emph{special} case of these quantities being all unlike, but for the \emph{general} case of their being made up of any sets of equals. MM. Cayley and Terquem have both suggested, what is no doubt true, the possibility of obtaining my result otherwise, and perhaps a little more simply, by aid of M. Cauchy's Theory of Residues.

I now proceed to enunciate the theorem.

\(a_1\), \(a_2\), \(\ldots\) \(a_r\) (all positive integers) are supposed to be the elements, \(n\) the partible number, and the object in view is the expression of the quotity of \(n\) quâ the elements \(a_1\), \(a_2\), \(\ldots\) \(a_r\), that is, of the number of solutions of the equation in integers \(a_1x_1+a_2x_2+\text{\&c.}+a_rx_r=n\), in which equation it may be observed no further condition is imposed upon the coefficients \(a_1\), \(a_2\), \(\ldots\) \(a_r\) than that of their being positive integers. There is no restriction upon their being equal in any manner \emph{inter se.} Call \(Q\) the quotity in question: then we may consider \(Q\) as made up of an infinite number of waves, of which, however (as it will immediately be seen), only a finite number have an \emph{actual} existence, the rest will be \emph{abortive.}

Let \(\frac{p}{q}\) be any rational numerical fraction whatever, not exceeding unity, in its lowest terms, and use \(w_{\frac{p}{q}}\) to denote the coefficient of \(\frac{1}{t}\) in the development of the expression
\[e^{nw}(1-e^{a_1u})^{-1}(1-e^{a_2u})^{-1}\ldots(1-e^{a_ru})^{-1},\]
where
\[w=\frac{2\pi ip}{q}+t,\quad u=\frac{2\pi ip}{q}-t,\quad i=(-1)^{\frac{1}{2}};\]
then
\[Q=\Sigma w_{\frac{p_i}{q}}.\]

If \(p_1\), \(p_2\), \(\ldots\) \(p_i\) be all the numbers (unity included) less than \(q\), and prime to it, and if we write
\[w_{\frac{p_1}{q}}+w_{\frac{p_2}{q}}+\ldots+w_{\frac{p_i}{q}}=W_q,\]
we shall have more simply
\[Q=\Sigma W_q.\]
\(W_q\) again may be expressed under a more easily intelligible form as the coefficient of \(\frac{1}{t}\) in the development in ascending powers of \(t\) of
\[\Sigma\frac{\rho^ne^{nt}}{(1-\rho^{a_1}e^{-a_1t})(1-\rho^{a_2}e^{-a_2t})\ldots(1-\rho^{a_r}e^{-a_rt})},\]
where \(\rho\) is in succession each of the roots of the \emph{prime factor} of \(\rho^q-1\); and \NFolio{S2}{92}consequently since this development will contain no term where \(\frac{1}{t}\) enters, unless some one at least of the quantities \(\rho^{a_1}\), \(\rho^{a_2}\), \(\ldots\) \(\rho^{a_r}\) is unity, it follows that \(W_q=0\), except for those values of \(q\) which are contained in some one or more of the elements \(a_1\), \(a_2\), \(\ldots\) \(a_r\). The number of \emph{actual} waves expressing a given quotity is consequently the number of distinct integers, unity included, which enter into the composition of the elements to which the quotity has reference.

It will readily be seen that on making \(q=1\) we shall obtain the expression for the so-called quot-additant (a name only adopted for provisional purposes, and which I now discard) given in the preceding number of the Journal. The generating function for this part of the quotity becomes, from the general formula,
\[\frac{e^{nt}}{(1-e^{-a_1t})(1-e^{-a_2t})\ldots(1-e^{-a_rt})}.\]

The coefficient of \(\frac{1}{t}\) in this expression will give the formulæ contained in the body of the paper referred to; but far more expeditious formulæ of computation may be substituted in lieu of these. For we may write
\[W_1=\text{coefficient of }\frac{1}{t}\text{ in}\]
\[e^{nt-\{\log(1-e^{-a_1t})+\log(1-e^{-a_2t})+\ldots+\log(1-e^{-a_rt})\}}.\]
But in general
\[\begin{aligned}\log(1-e^{-t})&=\log t-\frac{t}{2}+\frac{t^2}{24}+\text{\&c.}\\&=\log t-\frac{t}{2}+\frac{B_1}{1.2^2}t^2-\frac{B_2}{1.2.3.4^2}t^4+\text{\&c.},\end{aligned}\]
\(B_1\), \(B_2\), \&c., denoting Bernouilli's numbers, namely,
\[\frac{1}{6},\quad\frac{1}{30},\quad\frac{1}{42},\quad\frac{1}{30},\quad\text{\&c.}\]
Hence
\[W_1=\frac{1}{a_1a_2\ldots a_r}\times\text{coefficient of }t^{r-1}\text{ in }e^{(n+\frac{1}{2}s_1)t-\frac{B_1s_2}{1.2^2}t^2+\frac{B_2s_4}{1.2.3.4^2}t^4\text{ \&c.}},\]
where \(s_\omega\) in general denotes the sum of the \(\omega\)th powers of the elements \(a_1\), \(a_2\), \(\ldots\) \(a_r\).

Hence, writing \(n+\frac{1}{2}s_1=\nu\), we have
\[W_1=\text{coefficient of }t^{r-1}\text{ in}\]
\NFolio{S2}{93}\[\begin{aligned}(a_1a_2\ldots a_r)^{-1}&\left(1+\nu t+\nu^2\frac{t^2}{1.2}+\nu^3\frac{t^3}{1.2.3}+\text{\&c.}\right)\\\times&\left(1-\frac{1}{24}s_2t^2+\frac{1}{1152}s_2^{\,2}t^4+\text{\&c.}\right)\\\times&\left(1+\frac{1}{2880}s_4t^4+\frac{1}{165888}\Sic{84}s_4^{\,2}t^8+\text{\&c.}\right)\\\times&\left(1-\frac{1}{181440}s_6t^6+\text{\&c.}\right)\\\times&\text{ \&c.}\FnM{en24}\end{aligned}\]\FnT{en24}{To save circumlocution, I have not expressed in the text the general value of the coefficient of \(t_i\Sic{85}\), but of course there is not the slightest difficulty in so doing; let \(i\) be thrown in every possible way under the form \(K_1+2K_2+4K_4+6K_6+\text{\&c.}\) (that is to say, all the partitions of \(i\) quâ the elements 1, 2, 4, 6, \&c., are to be written down), then the coefficient in question is \[\Sigma\phi(K_1, K_2, K_4, \text{\&c.})\nu^{K_1}.s_2^{K_2}.s_4^{K_4}.s_6^{K_6}\text{ \&c.},\] where \[\phi(K_1, K_2, K_4, \text{\&c.})=\frac{\pm1}{\Pi K_1\Pi K_2\Pi K_4\text{ \&c.}}\left(\frac{B_1}{1.2^2}\right)^{K_2}\left(\frac{B_2}{1.2.3.4^2}\right)^{K_4}\left(\frac{B_3}{1.2.3.4.5.6^2}\right)^{K_6}\text{\&c.}\] \NPar It is deeply interesting to observe how, in the very formula for expressing partitions, a class of partitions reappears,---in fact, partitions constitute the sphere in which analysis lives, moves, and has its being; and no power of language can exaggerate or paint too forcibly the importance of this till recently almost neglected, but vast, subtle, and universally permeating element of algebraical thought and expression. \NPar Happy ought I to feel in the reflection of having been the appointed instrument to make so great an advance in a doctrine which contains a large part of the future of pure analysis, and to have impressed upon it a form which must inevitably give rise to an illimitable host of the most important applications and consequences.}

The wave \(W_2\) is also deserving of particular notice, on account of it also being free from the sign of summation, and involving only the Bernouillian numbers. To find this wave we have to take \(\rho\), the root of the prime factor of \(\rho^2-1\), that is, we have simply \(\rho=-1\).

And if we distinguish the elements \(a_1\), \(a_2\) \(\ldots\) \(a_r\) into two groups, say \(\alpha_1\), \(\alpha_2\) \(\ldots\) \(\alpha_l\), all even, and \(\beta_1\), \(\beta_2\) \(\ldots\) \(\beta_m\) all odd, we have
\[W_2=\text{coefficient of }\frac{1}{t}\text{ in the generator}\]
\[e^{nt}(-)^n\frac{1}{(1-e^{-\alpha_1t})(1-e^{-\alpha_2t})\ldots(1-e^{-\alpha_lt})}\frac{1}{(1+e^{-\beta_1t})(1+e^{-\beta_2t})\ldots(1+e^{-\beta_mt})},\]
which
\[=(-)^ne^{nt-R},\]
where
\[R=\Sigma\log(1-e^{-\alpha_1t})+\Sigma\log(1+e^{-\beta_1t}).\]
But \(\log(1-e^{-t})\) has been already expressed, and
\[\begin{aligned}\log(1+e^{-t})&=\log2-\frac{t}{2}+\frac{1}{8}t^2+\text{\&c.}\\&=\log2-\frac{t}{2}+\frac{3}{4}B_1t^2-\frac{15}{16}\frac{B_2}{1.2.3}t^4+\text{\&c.}\end{aligned}\]

\NFolio{S2}{94}Hence, using \(s_1\), \(s_2\) \(\ldots\) to denote the sums of the 1st, 2nd \(\ldots\) powers of \(\alpha_1\), \(\alpha_2\) \(\ldots\) and \(\sigma_1\), \(\sigma_2\) \(\ldots\) to denote the sums of the 1st, 2nd \(\ldots\) powers of \(\beta_1\), \(\beta_2\) \(\ldots\) and writing \(n+\frac{1}{2}(s_1+\sigma_1)=\nu\), we have
\[\begin{aligned}nt-R=-\log(2^m\alpha_1\alpha_2\ldots\alpha_l)+l\Sic{86}\log t+\nu t&-\frac{B_1}{1.2^2}(s_2+3\sigma_2)t^2\\&+\frac{B_2}{1.2.3.4^2}(s_4+15\sigma_4)t^4+\text{\&c.}\end{aligned}\]
and consequently, \(W_2=\frac{1}{2^r\left(\frac{\alpha_1}{2}.\frac{\alpha_2}{2}\ldots\frac{\alpha_l}{2}\right)}\Sic{87}\times\) coefficient of \(t^{l-1}\) in
\[\begin{aligned}&\left(1+\nu t+\nu^2\frac{t^2}{1.2}+\nu^3\frac{t^3}{1.2.3}+\text{\&c.}\right)\\\times&\left(1-\frac{1}{24}(s_2+3\sigma_2)t^2+\frac{1}{1152}(s_2+3\sigma_2)^2t^4+\text{\&c.}\right)\\\times&\left(1+\frac{1}{2880}s_4\Sic{88}t^4+\text{\&c.}\right)\\\times&\text{ \&c.}\end{aligned}\]

So in general if we wish to find the wave \(W_q\), we must distinguish the elements into two groups,
\[\alpha_1, \alpha_2\ldots\alpha_l,\text{ all exactly divisible by }q,\]
\[\text{and }\beta_1, \beta_2\ldots\beta_m\text{ not so divisible};\]
\(W_q\) will then be the coefficient of \(\frac{1}{t}\) in
\[\Sigma\frac{\rho^ne^{nt}}{(1-\rho^{\alpha_1}e^{-\alpha_1t})(1-\rho^{\alpha_2}e^{-\alpha_2t})\ldots(1-\rho^{\alpha_l}e^{-\alpha_lt})\times(1-\rho^{\beta_1}e^{-\beta_1t})(1-\rho^{\beta_2}e^{-\beta_2t})\ldots(1-\rho^{\beta_m}e^{-\beta_mt})}\]
where the sign of summation indicates that all the values are to be taken in succession of the prime roots of \(\rho^q-1=0\); this, again, may be expressed as the coefficient of \(t^{l-1}\) in a quantity of the form \(\rho^{nt-R}\Sic{89}\) where \(R\) may be expressed by means of the prime \(q\)th roots of unity and the known numerical coefficients which enter into the expansion in ascending powers of \(t\) of the quantity \(\frac{1}{1-c\rho^{-t}}\Sic{90}\); but I do not propose here to enter into the details of the method. It will be enough for present purposes to illustrate it by an example. Suppose, then, that we take the elements 1, 2, 3, 4, 5, 6; in other words, that we propose to express algebraically the number of ways in which \(n\) can be divided into six or a smaller number of parts.

The expression will here consist of six parts, which I shall reckon in inverse order, beginning with \(W_6\).

\NFolio{S2}{95}\(W_6\) will be the coefficient of \(\frac{1}{t}\) in
\[\Sigma\frac{e^{nt}\rho^n}{(1-e^{-6t})\times(1-\rho e^{-t})(1-\rho^2e^{-2t})(1-\rho^3e^{-3t})(1-\rho^4e^{-4t})(1-\rho^5e^{-5t})},\]
where \(\rho\) is either root of
\[\rho^2-\rho+1=0;\]
this is evidently equal to
\[\begin{aligned}\frac{1}{6}\times\Sigma\rho^n&\frac{1}{(1-\rho)(1-\rho^2)(1-\rho^3)(1-\rho^4)(1-\rho^5)}\\&=\Sigma\frac{1}{6}\rho^n\frac{1}{(1-\rho)(1-\rho^2)2(1+\rho)(1+\rho^2)}\\&=\Sigma\frac{\rho^n}{12}\frac{1}{(1-\rho^2)(1-\rho^4)}\\&=\Sigma\frac{\rho^n}{12}\frac{1}{(2-\rho)(1+\rho)}=\Sigma\frac{\rho^n}{36}.\end{aligned}\]

In like manner,
\[W_5=\frac{1}{5}.\Sigma\frac{\rho^n}{(1-\rho)(1-\rho^2)(1-\rho^3)(1-\rho^4)(1-\rho)},\]
where \(\rho\) is any root of
\[\rho^4+\rho^3+\rho^2+\rho+1=0.\]

Hence
\[\begin{aligned}W_5&=\frac{1}{25}\Sigma\frac{\rho^n}{1-\rho}\\&=\frac{1}{125}\Sigma\rho^n(4+3\rho+2\rho^2+\rho^3)\\&=\frac{1}{125}\Sigma\rho^n(2+\rho-\rho^3-2\rho^4).\end{aligned}\]

Again,
\[W_4=\frac{1}{4}\Sigma\frac{\rho^n}{(1-\rho)(1-\rho^2)(1-\rho^3)(1-\rho)(1-\rho^2)},\]
where \(\rho\) is either root of \(\rho^2+1=0\).

Hence
\[\begin{aligned}W_4&=\frac{1}{16}\Sigma\frac{\rho^n}{(1-\rho)^2(1+\rho)}\\&=\frac{1}{64}\Sigma\frac{\rho^n(1-\rho)}{-\rho}\\&=\frac{1}{64}\Sigma(\rho^n-\rho^{n-1}).\end{aligned}\]

Again, \(W_3=\) coefficient of \(\frac{1}{t}\) in
\[\Sigma\frac{\rho^ne^{nt}}{(1-e^{-3t})(1-e^{-6t})\times\text{\&c.}},\] \NFolio{S2}{96}where
\[\rho^2+\rho+1=0,\]
\[\begin{aligned}=\frac{1}{18}\Sigma\frac{\rho^n\nu}{(1-\rho)(1-\rho^2)(1-\rho^4)(1-\rho^5)}&=\frac{1}{18}\frac{\Sigma\rho^n\nu}{\{(1-\rho)(1-\rho^2)\}^2}\\&=\frac{\Sigma\rho^n\nu}{162},\end{aligned}\]
where
\[\begin{aligned}\nu&=n+\frac{3}{2}+\frac{6}{2}+\frac{\rho}{\rho-1}+\frac{2\rho^2}{\rho^2-1}+\frac{4\rho^4}{\rho^4-1}+\frac{5\rho^5}{\rho^5-1}\\&=n+\frac{9}{2}+\frac{\rho}{\rho-1}+\frac{2\rho^2}{\rho^2-1}+\frac{4\rho}{\rho-1}+\frac{5\rho^2}{\rho^2-1}\\&=n+\frac{9}{2}-\frac{1}{3}\{5(2+\rho)+7(2+\rho^2)\}\\&=n+\frac{9}{2}-\frac{1}{3}(24+5\rho+7\rho^2)\\&=n-\frac{1}{6}(21+5\rho+7\rho^2)=n-\frac{1}{3}(7-\rho).\end{aligned}\]
\[W_2=\frac{(-)^n}{2^6(1.2.3)}\times\text{coefficient of }t^2\text{ in }\left(1+\nu t+\frac{\nu^2t^2}{2}\right)\left(1-\frac{1}{24}(s_2+3\sigma_2)t^2\right),\]
where
\[\begin{aligned}\nu&=n+\frac{1}{2}(1+2+3+4+5+6)\\&=n+\frac{21}{2},\end{aligned}\]
\[s_2=2^2+4^2+6^2=56;\quad\sigma_2=1^2+3^2+5^2=35;\quad3\sigma_2=105.\]

Hence
\[\begin{aligned}W_2&=(-)^n\frac{1}{384}\times\left(\frac{\nu^2}{2}-\frac{161}{24}\right)\\&=(-)^n\left(\frac{\nu^2}{768}-\frac{161}{9216}\right).\end{aligned}\]

Finally \(W_1=\frac{1}{1.2.3.4.5.6}\times\) coefficient of \(t^5\) in
\[\begin{aligned}&\left(1+\nu t+\nu^2\frac{t^2}{2}+\nu^3\frac{t^3}{6}+\nu^4\frac{t^4}{24}+\nu^5\frac{t^5}{120}\right)\\\times&\left(1-\frac{1}{24}s_2t^2+\frac{1}{1152}s_2^{\,2}t^4\right)\\\times&\left(1+\frac{1}{2880}s_4t^4\right)\\=&\frac{1}{720}\left\{\frac{\nu^5}{120}-\frac{\nu^3}{144}s_2+\nu\left(\frac{s_2^{\,2}}{1152}+\frac{s_4}{2880}\right)\right\},\end{aligned}\] \NFolio{S2}{97}where
\[\begin{aligned}\nu&=n+\frac{21}{2}\\s_2&=1^2+2^2+3^2+4^2+5^2+6^2=91\\s_4&=1+2^4+3^4+4^4+5^4+6^4=2275\\s_2^{\,2}&=8281.\end{aligned}\]

Hence
\[\begin{aligned}\frac{s_2^{\,2}}{1152}+\frac{s_4}{2880}&=\frac{1}{1152}(8281+910)\\&=\frac{1}{1152}(9191),\end{aligned}\]
and
\[W_1=\frac{\nu}{720}\left(\frac{\nu^4}{120}-\frac{91\nu^2}{144}+\frac{9191}{1152}\right).\]

As no useful object would be attained by substituting for \(\nu\) its value \(n+\frac{21}{2}\), I leave the expressions for \(W_1\), \(W_2\) in their present form as explicit functions of \(\nu\).

It is well worthy of observation that the exponent of the generating function of \(W_1\), namely, \(nt-R\), when the elements are taken the consecutive numbers 1, 2, 3 \(\ldots\) \(r\), consists exclusively of Bernouillian numbers and sums of powers of 1, 2, 3 \(\ldots\) \(r\); but as these latter are themselves expressible by Euler's theorem, in terms of powers of \(r\) and the Bernouillians, \(R\) is for this case a quadratic function of the numbers of Bernouilli.

If we express the quantities of the form \(\Sigma\rho^w\), which occur in the different modes in terms of Herschel's circulating functions, then our expression assumes the very same form in which Mr Cayley had observed it was the most advantageous to express the quotity, and to which he has given the name of “prime radical circulators\Fn{Thus what with Mr Cayley was an invention, with me becomes a theorem. Mr Cayley was led to the use of prime circulators from a perception of their affording the best analytical means of giving determinateness to the representation of the results; in my method they offer themselves spontaneously, and cannot be rejected. \NPar Supposing that Mr Cayley could claim a right to the exclusive use of these forms, we should have an instructive instance of one of the mischiefs ascribed to the general system of patent law, namely, of blocking up the necessary march of invention. For the benefit of foreign readers of the \emph{Journal}, I should add that \(r_n\) is used by Herschel to denote a quantity which is unity when \(n\) contains \(r\) as a factor, and is otherwise zero; and that any function of \(r_n\), \(r_{n-1}\), \(r_{n-2}\ldots r_{n-r+1}\) is called a circulating function, and may, of course, be expressed as a linear function of the above quantities. \NPar Suppose \(\rho\) to be any factor whatever of \(r\), \(i\) to be less than \(\rho\), and \(r=\rho\sigma\). Then if for all admissible values of \(\rho\) and \(i\) \[A_{n-i}+A_{n-i-\rho}+A_{n-i-2\rho}+\text{\&c.}+A_{n-i-(\sigma-1)\rho}=0,\] \(A_n.r_n+A_{n-1}.r_{n-1}+\text{\&c.}+A_{n-r+1}\Sic{91}\) (where \(A_n\), \(A_{n-1}\) \(\ldots\) are ordinary constants) is, according to Cayley, a prime radical circulator (prime circulator would be quite as specific and more convenient).}.”

\NFolio{S2}{98}I shall conclude this very brief notice of my theory by converting the \(W\) waves in the example above treated into the form of these prime circulators.

For \(W_6\)
\[\rho\text{ is any root of }\rho^2-\rho+1=0.\]

Hence
\[\Sigma\rho^0=2;\quad\Sigma\rho=1;\quad\Sigma\rho^2=-1;\quad\Sigma\rho^3=-2;\quad\Sigma\rho^4=-1;\quad\Sigma\rho^5=1.\]

Hence in the notation of Herschel
\[W_6=\frac{6_n}{18}+\frac{6_{n-1}}{36}-\frac{6_{n-2}}{36}-\frac{6_{n-3}}{18}-\frac{6_{n-4}}{36}+\frac{6_{n-5}}{36}.\]

For \(W_5\)
\[\rho\text{ is any root of }\rho^4+\rho^3+\rho^2+\rho+1=0.\]

Hence
\[\Sigma\rho^0=4;\quad\Sigma\rho=-1;\quad\Sigma\rho^2=-1;\quad\Sigma\rho^3=-1;\quad\Sigma\rho^4=-1.\]

Hence
\[\begin{aligned}W_5=\frac{1}{125}\{(8-1+1+2)5_n&+(-2-1+1-8)5_{n-1}\\&+(-2-1-4+2)5_{n-2}+(-2-1+1+2)5_{n-3}\\&+(-2+4+1+2)5_{n-4}\}\\&=\frac{2}{25}5_n-\frac{2}{25}5_{n-1}-\frac{1}{25}5_{n-2}+\frac{1}{25}5_{n-3}\Sic{92}.\end{aligned}\]

In \(W_4\)
\[\rho\text{ is either root of }\rho^2+1=0.\]

Hence
\[\Sigma\rho^0=2;\quad\Sigma\rho=0;\quad\Sigma\rho^2=-2;\quad\Sigma\rho^3=0,\]
and hence
\[\begin{aligned}W_4&=\frac{1}{16}(2.4_n+2.4_{n-1}-2.4_{n-2}-2.4_{n-3})\\&=\frac{4_n}{8}+\frac{4_{n-1}}{8}-\frac{4_{n-2}}{8}-\frac{4_{n-3}}{8}.\end{aligned}\]

In \(W_3\)
\[\rho^2+\rho+1=0.\]

Hence
\[\Sigma\rho^0=2;\quad\Sigma\rho=-1;\quad\Sigma\rho^2=-1.\]

Hence
\[\begin{aligned}W_3&=\left(\frac{1}{81}3_n-\frac{1}{162}3_{n-1}-\frac{1}{162}3_{n-2}\right)\left(n-\frac{7}{3}\right)\\&\quad-\frac{1}{486}3_n-\frac{1}{486}3_{n-1}+\frac{1}{243}3_{n-2}\\&=\left(\frac{1}{81}3_n-\frac{1}{162}3_{n-1}-\frac{1}{162}3_{n-2}\right)n\\&\quad-\left(\frac{5}{162}3_n-\frac{1}{81}3_{n-1}-\frac{3}{162}3_{n-2}\right).\end{aligned}\]

Finally
\[W_2=\left(\frac{\nu^2}{768}-\frac{161}{9216}\right)(2_n-2_{n-1}).\] \NFolio{S2}{99}\(W_1\) has already been expressed in its simplest terms; and the solution of the question of the partition of \(n\) into six parts is now complete.

The same causes which have interposed to prevent my setting forth at length the method above sketched out, have also interposed to preclude me from extending the exposition which I had intended of the application of the principles contained in my paper on Differential Transformations to the general question of the solution of equations, or systems of equations, containing any number of variables, thereby entirely superseding the necessity of all special considerations whatever in obtaining Lagrange's and Laplace's Theorems, either in their developed or ordinary form; and theorems to many degrees of infinity more general than these; for their method being, by the aid of this most desiderated discovery, now capable of being substituted for artifice, which, in general, may be said to stand in the same relation to method as what instinct is to reason, or the craft of the savage to the wisdom of the civilised man.

\UnitStart{19}{PAPER 19}{19. Note on a Formal Property of a Latent Integer}
\NFolio{S2}{100}\PaperTitle{Note on a Formal Property of a Latent Integer}
\SourceLine{\emph{Quarterly Journal of Mathematics}, \textsc{i}. (1857), p. 185.}
\textsc{The} following was proposed some years ago by an author, whose name I do not recollect, among the mathematical questions in the \emph{Educational Times}\Fn{Questions of a similar nature, I am informed by Mr Ferrers, appeared in the Cambridge Senate House problems for the years 1847 and 1848.}.

“Required to prove that the integer part of \((1+\surd3)^{2m+1}\) contains \(2^{m+1}\) as a factor.”

The proof probably ran, or at all events might have run, as follows:

\((1-\surd3)^{2m+1}\) being a negative fraction less than unity, the integer part of \((1+\surd3)^{2m+1}\) is evidently
\[(1+\surd3)^{2m+1}+(1-\surd3)^{2m+1},\]
or is the sum of the \((2m+1)\)th powers of the roots of the equation
\[x^2-2x-2=0,\]
from which the truth of the proposition is manifest.

We may add the remark that it may easily be shown in like manner that the integer next \emph{above} the fraction \((1+\surd3)^{2m}\), will also contain \(2^{m+1}\) as a factor; and more generally, if we suppose that \(a\) is that integer congruent \emph{quâ} the modulus 2 with \(n\), which is next above or next below \(\surd n\), then in the former case the two integers next above \((\surd n+a)^{2m+1}\) and \((\surd n+a)^{2m}\) respectively, and in the latter case the two integers next below the first and next above the second respectively, will each of them contain the factor \(2^{m+1}\).

The student is invited to ascertain whether any analogous theorem exists for latent integers expressed by means of higher surd forms.

\UnitStart{20}{PAPER 20}{20. Note on a Principle in the Theory of Numbers and the Resolubility of any Number into the Sum of Four Squares}
\NFolio{S2}{101}\PaperTitle{Note on a Principle in the Theory of Numbers and the Resolubility of any Number into the Sum of Four Squares}
\SourceLine{\emph{Quarterly Journal of Mathematics}, \textsc{i}. (1857), pp. 196, 197.}
\textsc{Probably} no one who has had any experience in the properties of numbers, could be found seriously doubting the truth of the proposition that any function of a variable integer, not algebraically decomposable into factors, must, among the infinite number of positive integers which it represents, be capable of affording prime as well as composite numbers, except in the case of its being of such a form as to admit of a constant divisor for all values of the variable. To prove this generally is probably a task reserved for remote generations, and for a more advanced development of the cerebral organization, but it is to my mind and conviction, and probably to that of most others, no less certain than the equally undemonstrable theorem which lies at the basis of the ordinary empirical geometry, that two parallels to the same line cannot be drawn through the same point. It would certainly be interesting to be able to deduce a connected body of doctrine as consequences flowing from the assumption of this principle, nor could the rigour of mathematical demonstration be in any degree prejudiced by its use, provided that every such consequence were stated only as a contingent truth, until either the principle itself had been as far as necessary apodictically established, or some other mode of demonstration substituted in its place. If this plan were followed out, it is not unlikely that the path would ultimately be discovered leading back to the demonstration of the fundamental principle, and, in the meanwhile, the \emph{à priori} probability of its truth (if supposed to be inferior to moral certainty) would be confirmed by each additional experience of the correctness of the results to which it might be found to conduct.

Under this point of view it may not be uninteresting to show how the principle in question affords an almost instantaneous demonstration of the celebrated theorem of the resolubility of every integer into the sum of four squares.

\NFolio{S2}{102}\emph{Lemma.} If \(M\) be any integer, and \(3M=p^2+q^2+r^2+s^2\), \(M\) may be expressed under the form \(p'^2+q'^2+r'^2+s'^2\).

For it may be observed, that of the four quantities \(p\), \(q\), \(r\), \(s\), either all are divisible by 3, or else one will be so divisible, and each of the others not; in either case, let \(p\) be divisible by 3, and give to the absolute values of \(\surd q^2\), \(\surd r^2\), \(\surd s^2\) respectively such signs (if they do not all contain 3) as will make them congruent to one another \emph{quâ} the modulus 3, then
\[M=\frac{p^2+q^2+r^2+s^2}{3}=p'^2+q'^2+r'^2+s'^2,\]
where
\[\begin{aligned}p'&=\frac{\surd q^2+\surd r^2+\surd s^2}{3},\\q'&=\frac{\surd r^2-\surd s^2+p}{3},\\r'&=\frac{\surd s^2-\surd q^2+p}{3},\\s'&=\frac{\surd q^2-\surd r^2+p}{3};\end{aligned}\]
consequently \(p'\), \(q'\), \(r'\), \(s'\) in either case, are all of them integers.

Suppose \(N\) to be odd, and of the form \(4\mu+1\); take the expression \(3^{2x+1}N-2\), and let \(T\) be one of the primes which, by virtue of our \emph{principle} (since obviously in this case there is no constant factor), we assume it must contain. Then \(T\) is a prime number of the form \(4\mu+1\), that is, the sum of two squares, and consequently \(T+2\), that is, \(3^{2x+1}N\) is the sum of four squares, whence, by the Lemma, it follows that \(N\) is the same.

In like manner if \(N\) is of the form \(4\mu+3\), we take \(T\), one of the primes contained in the form \(3^{2x}N-2\), and as before \(T+2\), that is, \(3^{2x}N\), and consequently \(N\) will be the sum of four squares.

If \(N\) be even, we may obviously consider it to be of the form \(4\mu+2\) (since the theorem, if true for \(N\), will be so for \(4N\)), and then if \(T\) be a prime contained in the form \(3^xN-1\), \(T+1\) will be the sum of three squares, or which is the same thing of four squares, of which zero is one, and the reasoning is the same as before. Hence, in all cases, \(N\) is the sum of four squares; and the same result might be obtained with equal or greater facility by the application of the \emph{principle} to various other forms.

\UnitStart{21}{PAPER 21}{21. Development of an Idea of Eisenstein}
\NFolio{S2}{103}\PaperTitle{Development of an Idea of Eisenstein}
\SourceLine{\emph{Quarterly Journal of Mathematics}, \textsc{i}. (1857), pp. 199--203.}
\textsc{Eisenstein} has remarked, in a note among his collected works, that the expansion of any negative power of a series of ascending powers of \(x\) may be made to depend upon the expansions of the positive powers of the same series. The following method which reposes upon the most elementary principles of algebra serves to establish this practically important proposition.

Let
\[u=1+A_1x+A_2x^2+\text{\&c.}\]
Then
\[\begin{aligned}\frac{1}{u^i}=\frac{1}{\{1-(1-u)\}^i}=1+i(1-u)&+\frac{i(i+1)}{2}(1-u)^2\\&+\frac{i(i+1)(i+2)}{2.3}(1-u)^3+\text{\&c.}\end{aligned}\]
If now we wish to express the \(n\)th power of \(x\) or, in fact, any power of \(x\) lower than the \(n\)th by means of this series, it is obvious that we may stop at the term containing the \(n\)th power of \(1-u\). In general, then, denoting by \(C_{i,\nu}\) the coefficient of \(x^\nu\) in \(u^i\), provided \(\nu\) is greater than unity and not greater than \(n\), we have
\[\begin{aligned}C_{-i,\nu}&=-i\left(1+(i+1)+\frac{(i+1)(i+2)}{2}+\text{\&c.}\right.\\&\quad\left.+\frac{(i+1)(i+2)\ldots(i+n-1)}{1.2\ldots(n-1)}\right)C_{1,\nu}\\&+i.\frac{i+1}{2}\left(1+(i+2)+\text{\&c.}+\frac{(i+2)(i+3)\ldots(i+n-1)}{1.2\ldots(n-2)}\right)C_{2,\nu}\\&\quad\text{\&c., \&c., \&c.}\\&\pm\frac{i(i+1)\ldots(i+n-1)}{1.2\ldots n}C_{n,\nu}\\&=-i.\frac{(i+2)(i+3)\ldots(i+n)}{1.2\ldots(n-1)}C_{1,\nu}+i\frac{i+1}{2}.\frac{(i+3)\ldots(i+n)}{1.2\ldots(n-2)}C_{2,\nu}\\&\mp\text{\&c.}\pm\frac{i(i+1)\ldots(i+n-1)}{1.2\ldots n}C_{n,\nu}.\end{aligned}\] \NFolio{S2}{104}In practice it will, of course, be always most expedient (on the score of brevity of expression) to assume \(n=\nu\).

If
\[u=1+A_\omega x^\omega+A_{\omega+1}x^{\omega+1}+\text{\&c.}\]
the condition for the truth of the above equation will be that \(\nu\) shall not exceed \(\omega n\); and then in practice it will be expedient to take \(n\) equal to \(\frac{\nu}{\omega}\), if that be an integer, or, if not, to take \(n\), the integer next above \(\frac{\nu}{\omega}\).

We may with propriety denote by \(C_{0,n}\) the coefficient of \(x^n\) in \(\log u\)\Fn{The rule for any power, positive or negative, of \(\log u\) deserves investigation; the case of \(C_{0,n}\) (using that symbol in a more extended sense than in the text above) containing, as it were, a microcosmical reiteration of the whole theory under discussion.}; and since
\[\log u=-\{(1-u)+\frac{1}{2}(1-u)^2+\frac{1}{3}(1-u)^3+\text{\&c.}\}\]
we shall have, subject to the same conditions as before,
\[\begin{aligned}C_{0,\nu}&=(1+1+\text{\&c. to }n\text{ terms})C_{1,\nu}\\&\quad-\frac{1}{2}(1+2+\text{\&c.}+(n-1))C_{2,\nu}\\&\quad+\frac{1}{3}\left(1+3+6+\text{\&c.}+\frac{(n-2)(n-1)}{2}\right)C_{3,\nu}\\&\quad\text{\&c., \&c.}\\&=nC_{1,\nu}-\frac{(n-1)n}{2^2}C_{2,\nu}+\frac{(n-2)(n-1)n}{2.3^2}C_{3,\nu}\text{ \&c. }+(-)^{n-1}\frac{C_{n,\nu}}{n}.\end{aligned}\]

In the general theorem suppose \(i=1\), \(\nu=n\). Then
\[C_{-1,n}=-\frac{(n+1)n}{1.2}C_{1,n}+\frac{(n+1)n(n-1)}{1.2.3}C_{2,n}\text{ \&c. }\pm C_{n,n}.\]
Thus, to take the example alluded to by Eisenstein, suppose
\[u=\frac{x}{1-e^{-x}}=1+\frac{1}{2}x+B_1\frac{x^2}{2!}-B_2\frac{x^4}{4!}+B_3\frac{x^6}{6!}\text{ \&c., \&c.},\]
so that by the formula
\[\frac{(-)^{n+1}B_n}{(2n)!}=-\frac{(2n+1)2n}{1.2}C_{1,2n}+\frac{(2n+1)(2n)(2n-1)}{1.2.3}C_{2,2n}\text{ \&c. }+C_{2n,2n}.\]
Here
\[\begin{aligned}C_{u,2n}&=\text{coefficient of }x^{2n}\text{ in }\left(\frac{1-e^{-x}}{x}\right)^u\\&=\text{coefficient of }x^{2n+u}\text{ in }1-ue^{-x}+u\frac{u-1}{2}e^{-2x}\text{ \&c. }+(-)^ue^{-ux}\\&=\frac{(-)^u}{(2n+u)!}\left\{-u+u\frac{u-1}{2}2^{2n+u}\mp\text{\&c.}+(-)^uu^{2n+u}\right\}\\&=\frac{\Delta^u0^{2n+u}}{(2n+u)!}.\end{aligned}\] \NFolio{S2}{105}Hence
\[\begin{aligned}(-)^{n+1}B_n&=(2n!)\left\{-\frac{(2n+1)2n}{2!}\frac{\Delta0^{2n+1}}{(2n+1)!}\right.\\&\quad\left.+\frac{(2n+1)(2n)(2n-1)}{3!}\frac{\Delta^20^{2n+2}}{(2n+2)!}+\text{\&c.}\right\}\\&=2n\left\{\frac{-\Delta0^{2n+1}}{2!}+\frac{2n-1}{2n+2}\frac{\Delta^20^{2n+2}}{3!}-\frac{(2n-1)(2n-2)}{(2n+2)(2n+3)}\frac{\Delta^30^{2n+3}}{4!}+\text{\&c.}\right.\\&\quad\left.+\frac{(2n-1)(2n-2)\ldots1}{(2n+2)(2n+3)\ldots4n}\frac{\Delta^{2n}0^{4n}}{(2n+1)!}\right\}.\end{aligned}\]

Thus, if \(n=1\),
\[\begin{aligned}B_1&=2\left\{-\frac{\Delta0^3}{2}+\frac{1}{4}\frac{\Delta^20^4}{6}\right\}\\&=2\left\{-\frac{1}{2}+\frac{1}{24}(2^4-2.1^4)\right\}\\&=2\left\{-\frac{1}{2}+\frac{14}{24}\right\}=\frac{1}{6}.\end{aligned}\]
If \(n=2\),
\[\begin{aligned}-B_2&=4\left\{\frac{-\Delta0^5}{2}+\frac{1}{2}\frac{\Delta^20^6}{6}-\frac{1}{7}\frac{\Delta^30^7}{24}+\frac{1}{56}\frac{\Delta^40}{120}\Sic{93}\right\}\\&=4\left\{-\frac{1}{2}+\frac{1}{12}(2^6-2)-\frac{1}{168}(3^7-3.2^7+3)\right.\\&\quad\left.+\frac{1}{6720}(4^8-4.3^8+6.2^8-4)\right\}\\&=4\left\{-\frac{1}{2}+\frac{31}{6}-\frac{43}{4}+\frac{243}{40}\right\}\\&=4\left\{-\frac{1}{2}+\frac{1}{6}+\frac{1}{4}+\frac{3}{40}\right\}\\&=\frac{1}{30}\{-60+20+30+9\}\\&=-\frac{1}{30},\text{ or }B_2=\frac{1}{30},\text{ and so on.}\end{aligned}\]

The annexed independent demonstration of the formula for \(\frac{1}{fu}\) appertains to Mr Cayley.

Write
\[x=u+hfx,\]
then, by Lagrange's theorem,
\[Fx=Fu+\frac{h}{1}F'ufu+\frac{h^2}{1.2}\frac{d}{du}F'u(fu)^2+\frac{h^3}{1.2.3}\left(\frac{d}{du}\right)^2F'u(fu)^3+\ldots,\] \NFolio{S2}{106}or, differentiating with respect to \(u\),
\[\frac{F'x}{1-hf'x}=F'u+\frac{h}{1}\frac{d}{du}F'ufu+\frac{h^2}{1.2}\left(\frac{d}{du}\right)^2F'u(fu)^2+\ldots;\]
whence, putting \(h=\frac{x-u}{fx}\),
\[\frac{F'x}{1-(x-u)\frac{f'x}{fx}}=F'u+\frac{x-u}{fx}\frac{d}{du}F'ufu+\frac{1}{1.2}\left(\frac{x-u}{fx}\right)^2\frac{d^2}{du^2}F'u(fu)^2+\ldots,\]
which is true identically.

Suppose now \(F'u=\frac{u}{fu}\), we have
\[\frac{x}{fx-(x-u)f'x}=\frac{u}{fu}+\frac{x-u}{fx}\frac{d}{du}u+\frac{1}{1.2}\left(\frac{x-u}{fx}\right)^2\frac{d^2}{du^2}ufu+\text{\&c.},\]
or, if
\[fu=1+bu+cu^2+du^3+\text{\&c.},\quad fx=1+bx+cx^2+\text{\&c.},\]
and \(x=0\), that is, \(fx=1\), the formula becomes
\[0=\frac{u}{fu}-u+\frac{u^2}{1.2}\left(\frac{d}{du}\right)^2ufu-\frac{u^3}{1.2.3}\left(\frac{d}{du}\right)^3u(fu)^2+\ldots.\]
Whence
\[\begin{aligned}\frac{1}{fu}=1-\frac{u}{1.2}\left(\frac{d}{du}\right)^2ufu&+\frac{u^2}{1.2.3}\left(\frac{d}{du}\right)^3u(fu)^2\\&-\frac{u^3}{1.2.3.4}\left(\frac{d}{du}\right)^4u(fu)^3+\text{\&c.},\end{aligned}\]
which gives the expansion of \(\frac{1}{fu}\) when the expansions of the positive powers \((fu)^2\), \((fu)^3\), \&c. are known.

\UnitStart{22}{PAPER 22}{22. Note on the Algebraical Theory of Derivative Points of Curves of the Third Degree}
\NFolio{S2}{107}\PaperTitle{Note on the Algebraical Theory of Derivative Points of Curves of the Third Degree}
\SourceLine{\emph{Philosophical Magazine}, \textsc{xvi}. (1858), pp. 116--119.}
\textsc{Two} years and upwards have elapsed since I discovered the extraordinary theorem in the doctrine of cubic forms which I am about to state, but which has never yet been published by me, although communicated in confidence to a few friends, including Mr Cayley. It arose out of purely arithmetical speculations relating to such forms, to some of which I may make a brief allusion in the course of this note.

If we suppose the general homogeneous equation of the third degree in \(x\), \(y\), \(z\) reduced to the canonical form
\[x^3+y^3+z^3+mxyz=0,\]
any solution \(x=a\), \(y=b\), \(z=c\) of this equation is of course one of a group of six obtained by the permutations of the three letters \(a\), \(b\), \(c\), and having an obvious relation to one another through the medium of the points of inflexion. So, too, it is manifest if we take the equation to the curve in its most general form, from any given solution, a group of six, including the given one, may be formed, \emph{the characteristics} of each of which will be linear functions of one another. For the purpose of the theorem about to be enunciated, such a group of solutions will be treated as a single solution; and then we can affirm the proposition following, in which a solvent system means a system of values of the variables \(x\), \(y\), \(z\) satisfying the equation \(f(x, y, z)=0\), and free from any common factor.

\emph{Let} \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\) \emph{be any solvent system to a cubic homogeneous equation in} \(\mathrm{x}\), \(\mathrm{y}\), \(\mathrm{z}\); \emph{then from} \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\) \emph{we may derive a new solvent system}, \(\mathrm{a}'\), \(\mathrm{b}'\), \(\mathrm{c}'\), \emph{where} \(\mathrm{a}'\), \(\mathrm{b}'\), \(\mathrm{c}'\) \emph{are each of them functions of the fourth degree of} \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \emph{and another system} \(\mathrm{a}''\), \(\mathrm{b}''\), \(\mathrm{c}''\) \emph{of the ninth degree in} \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \emph{and another} \(\mathrm{a}'''\), \(\mathrm{b}'''\), \(\mathrm{c}'''\) \emph{of the sixteenth} \NFolio{S2}{108}\emph{degree, and so in general a new solvent system of the degree} \(\mathrm{n}^2\) \emph{in} \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\). \emph{One such derivative system, and only one, of the degree} \(\mathrm{n}^2\) \emph{can be formed, and none of any intermediate degree.}

Thus, for instance, the coordinates of the tangential (the name adopted from me by Mr Cayley to express the point of intersection of a tangent to a cubic curve at any point with the curve) being called \(a'\), \(b'\), \(c'\), these last letters are \emph{biquadratic} functions of \(a\), \(b\), \(c\)\Fn{This derivative solution (though not as corresponding to the \emph{tangential}) was known also to Euler for a particular case, as will be seen by reference to his \emph{Algebra.}}.

So again, as I also suggested to Mr Cayley, the point in which the conic of closest contact with a cubic curve cuts the curve will necessarily have a derivative system of coordinates of a square-numbered degree in respect of the original ones, which by actual trial Mr Cayley has found to be the 25th. Mr Salmon, I believe, has obtained in certain geometrical investigations derivatives of the 49th degree.

I am in possession of the equations by means of which the successive systems of the fourth, ninth, \&c. degrees, which I incline to call the first or primary, the second, third, \&c. derivative systems, may be formed explicitly by successive derivation from one another; so that, for instance, as soon as I am informed that the system investigated by Mr Cayley is of the twenty-fifth degree or fifth order, I can find them without any reference to the geometry of the question, the quantities belonging to the \(n\)th derivative being in fact a known algebraical function of \(n\)! I was led to the discovery of this surprising and unique law by a statement of a friend, \emph{not since verified, and which, for aught that has yet been shown, may or may not be true}, that the number 5 \emph{could be} divided into two rational cubes: assuming this to be the fact, it necessitated (by virtue of my investigations) the coincidence to a factor \emph{près} of two functions obtained by apparently independent algebraical processes, which coincidence by actual comparison of the functions I found to obtain.

With reference to the connexion of this theory of derivation with the arithmetic of equations of the third degree between three variables with integer coefficients, it is after this kind. Fermat has taught us that a certain class of such equations, viz. the equation \(x^3+y^3+z^3=0\), is absolutely insoluble in integers (abstraction made of the trivial solutions of the type \(x=0\), \(y+z=0\)). I have greatly multiplied the classes of such known insoluble equations, as may be seen by a communication from me to Tortolini's \emph{Annali} in 1856. But over and above such equations I have ascertained the existence of a large class of equations, soluble, or possibly so, it is true, but enjoying the property that all their solutions in integers, when they exist, are \emph{monobasic}; that is to say, all their solutions are known functions of one \NFolio{S2}{109}of them, which I term the \emph{base}, and which is characterized by this property---that of all the solutions possible it is the one for which the \emph{greatest} of the three variables is the \emph{smallest} number possible. If this solution be laid down as a point in the curve corresponding to the given cubic, all the other solutions possible in integers will be represented by points in this curve, which are derivatives (in the sense previously employed in this note) to the given point, having coordinates respectively of the 4th, 9th, 16th, \&c. degrees, in respect of the coordinates of the \emph{basic} point\Fn{This theorem is analogous to that relating to the integer solutions of \(x^2-Ay^2=1\), in so far as there is a \emph{basic} solution to this equation in integers of which all the other solutions are derivatives, and not more than one such derivative exists of any given degree, but with the difference that there does exist one of every degree, and not merely (as in my theorem for cubic forms) of every square degree.}.

If my memory serves me truly, I have found (as a particular case) that all cubic equations in numbers of the form
\[x^3+y^3+z^3=imxyz,\]
where \(i\) is 1 or 3 or 6 (I cannot at the moment remember which), are either \emph{insoluble} or \emph{monobasic.} The case of \(im=3\) must of course be exceptional, being satisfied by \(x+y+z=0\). This doctrine of derivation evidently conducts to a new branch of the grand doctrine of invariance. I hope to have tranquillity of mind ere long to give to the world my memoir, or a fragment of it, “On an Arithmetical Theory of Homogeneous and the Cubic Forms,” the germ of which, now, alas! many weary years ago, first dawned upon my mind on the summit of the Righi, during a vacation ramble.

\UnitStart{23}{PAPER 23}{23. Note on the Equation in Numbers of the First Degree between any Number of Variables with Positive Coefficients}
\NFolio{S2}{110}\PaperTitle{Note on the Equation in Numbers of the First Degree between any Number of Variables with Positive Coefficients}
\SourceLine{\emph{Philosophical Magazine}, \textsc{xvi}. (1858), 369--371.}
\textsc{I propose} to show that all the systems of values \((x, y, z\ldots w)\) which satisfy a given equation in integers,
\[ax+by+cz+\ldots+lw=n,\]
(\((a, b, c\ldots l)\) being all positive, and the number of systems therefore definite), may be made to depend on algebraical equations whose coefficients are known functions of \(a\), \(b\), \(c\ldots l\) and \(n\). The fact is somewhat surprising, the proof easy, being an immediate consequence of the theorem I have given in the \emph{Quarterly Journal of Mathematics}, and also in Tortolini's \emph{Annali} for January 1857, of the problem of the partition of numbers.

For my present purpose, this theorem may be with advantage presented under a somewhat modified form as follows:---Let \(\Theta(Ft)\) be used to denote the coefficient of \(\frac{1}{t}\) in the expansion of \(Ft\) in ascending powers of \(t\). Let \(N\) stand for the number of solutions of the equation
\[ax+by+cz+\ldots+lw=n;\]
let \(m\) be the least common multiple of \(a\), \(b\), \(c\), \(\ldots\) \(l\),

\(\rho\) be any \emph{primitive} root of \(\rho^m=1\), and \(\rho\Sic{94} e^{-pt}\) be called \(\Lambda p\); then
\[N=\Sigma\Theta\left\{\frac{\Lambda(-n)}{(1-\Lambda a)(1-\Lambda b)\ldots(1-\Lambda l)}\right\}.\]

If now we call \(N'\) what \(N\) becomes when, in lieu of the equation
\[ax+by+cz+\ldots+lw=n,\tag{1}\]
we write
\[ax'+ax''+by+cz+\ldots+lw=n,\tag{2}\] \NFolio{S2}{111}it is clear that
\[N'=\Sigma\Theta\left\{\frac{\Lambda(-n)}{(1-\Lambda a)^2(1-\Lambda b)\ldots(1-\Lambda l)}\right\}.\]
But it is also clear that all the solutions of equation (2) may be derived from those of equation (1), by writing for each value of \(x\)
\[x'+x''=x;\tag{3}\]
and as the number of solutions of equation (3) is evidently \(x+1\), we have \(N'=\Sigma x+N\), or
\[\Sigma x=\Sigma\Theta\left\{\frac{\Lambda a.\Lambda(-n)}{(1-\Lambda a)^2(1-\Lambda b)\ldots(1-\Lambda l)}\right\}.\]
In like manner, if we write
\[ax'+ax''+ax'''+by+cz+\ldots+lw=n,\]
the solutions of this equation spring from those of equation (1) by making \(x'+x''+x'''=x\), the number of solutions of which equality is \(\frac{1}{2}(x+1)(x+2)\): wherefore
\[\Sigma\frac{x^2+3x+2}{2}=\Sigma\Theta\left\{\frac{\Lambda(-n)}{(1-\Lambda a)^3(1-\Lambda b)\ldots(1-\Lambda l)}\right\};\]
from which we may readily deduce, by aid of what has been already shown,
\[\Sigma x^2=\Sigma\Theta\frac{(\Lambda a)(1+\Lambda a)\Lambda(-n)}{(1-\Lambda a)^3(1-\Lambda b)\ldots(1-\Delta l)}\Sic{95};\]
and so in general,
\[\Sigma x^i=\Sigma\Theta\frac{\Lambda(a)(1+\Lambda a)\ldots\{(i-1)+\Lambda a\}}{(1-\Lambda a)^{i+1}(1-\Lambda b)\ldots(1-\Lambda l)}\Sic{96}.\]

Again, if we write
\[ax+by_1+by_2+\ldots+by_\epsilon+cz+\ldots+lw=n,\tag{4}\]
we shall find by parity of reasoning (seeing that in this last equation the solutions may be derived from those of equation (1) by keeping \(x\), \(z\), \(\ldots\) \(w\) all unaltered, whilst we give to \(y_1\), \(y_2\ldots y_\epsilon\) all the values compatible with \(y_1+y_2+\ldots+y_\epsilon=y\)), the value of \(\Sigma x^i\) in equation (4) will be the same as that of
\[\Sigma x^i.\frac{(y+1)(y+2)\ldots(y+\epsilon)}{1.2\ldots\epsilon}\]
in equation (1). Wherefore we shall evidently obtain
\[\Sigma x^i.y^\epsilon=\Sigma\Theta\frac{\Lambda a(1+\Lambda a)\ldots\{(i-1)+\Lambda a\}\times\Lambda b(1+\Lambda b)\ldots\{(\epsilon-1)+\Lambda b\}}{(1-\Lambda a)^{i+1}(1-\Lambda b)^{\epsilon+1}(1-\Lambda c)\ldots(1-\Lambda l)}\Sic{97};\]
the extension of the theorem to \(\Sigma x^i.y^\epsilon.z^\omega\ldots\) is too obvious to need further allusion.

\NFolio{S2}{112}Thus, then, to find \(x_1\), \(x_2\ldots x_N\), we may begin by forming an equation of the \(N\)th degree, whose coefficients are known, because the sums of the powers of the roots are given. Supposing these roots to consist of \(N_1\) values \(x_1\), \(N_2\) values \(x_2\), \(\ldots\) \(N_\mu\) values \(x_\mu\), the solution of \(\mu\) simple equations will enable us to find the sum of the \(N_1\) values of \(y\) corresponding to \(x_1\), the sum of the \(N_2\) values of \(y\) corresponding to \(x_2\ldots\), and the sum of the \(N_\mu\) values of \(y\) corresponding to \(x_\mu\). To effect this, we have only to write down the values of \(\Sigma xy\), \(\Sigma x^2y\), \(\ldots\) \(\Sigma x^\mu y\). In like manner we may find the sum of the \(N_1\) values of \(y^2\) corresponding to \(x_1\), the \(N_2\) values of \(y^2\) corresponding to \(x_2\), \&c., and so in general for \(y^\omega\). Thus, then, we may obtain the requisite number of sets of equations for determining independently by means of equations of the degrees \(N_1\), \(N_2\), \(\ldots\) \(N_\mu\) respectively the values of \(y\) corresponding to each of the distinct values of \(x\); and in like manner for all the other variables. The principal interest of this note consists, however, in the appreciation of the fact that we can represent algebraically, as has been shown above, the value of \(\Sigma x^\alpha.y^\beta.z^\gamma\ldots\), where the sign of summation extends over all the simultaneous solutions of
\[ax+by+cz+\text{\&c.}=n.\]
This is a considerable advance upon the conception (itself before my discovery entirely unrecognized\Fn{As witness the comparatively unfructuous labours of Paoli, Herschel, Kirkman, and even of Cayley. But as honest labour is seldom entirely wasted, so in the present case it was my valued friend Mr Kirkman's Manchester memoir on partitions which first drew and fixed my attention on the subject.}) of the explicit representability of the mere number of the solving systems \(x\), \(y\), \(z\ldots\) by general algebraical formulæ. By this new theorem we pass, as it were, from the shadow to the substance.

\UnitStart{24}{PAPER 24}{24. On the Problem of the Virgins, and the General Theory of Compound Partition}
\NFolio{S2}{113}\PaperTitle{On the Problem of the Virgins, and the General Theory of Compound Partition}
\SourceLine{\emph{Philosophical Magazine}, \textsc{xvi}. (1858), pp. 371--376.}
\textsc{In} the \emph{Opera Minora} of the great Euler, in the last page of his \emph{second} memoir on the partition of numbers (Vol. \textsc{i}. p. 400), occur these words:---“Ex hoc principio definiri potest quot solutiones problemata quæ ab arithmeticis \emph{ad regulam virginum} referri solent, admittunt; hujusmodi problemata huc redeunt ut inveniri debeant numeri \(p\), \(q\), \(r\), \(s\), \&c., ita ut his duabus conditionibus satisfiat,
\[ap+bq+cr+ds+\text{\&c.}=n,\text{ et }\alpha p+\beta q+\gamma r+\delta s+\text{\&c.}=\nu;\]
et jam quæstio est quot solutiones in numeris integris positivis locum sint habituræ ubi quidem tenendum est numeros \(a\), \(b\), \(c\), \(d\ldots n\) et \(\alpha\), \(\beta\), \(\gamma\), \(\delta\ldots\nu\) esse integros”; and he then proceeds to observe that the number in question is the coefficient of \(x^my^n\) in the expansion of the expression
\[\frac{1}{(1-x^ay^\alpha)(1-x^by^\beta)(1-x^cy^\gamma)\ldots}\]
in terms of ascending positive powers of \(x\) and \(y\).

Why the solution in integers of two simultaneous equations with an indefinite number of variables should be referred to “the rule of the Virgins” I am at a loss to conjecture, unless indeed it be supposed to have some mystical reference to the alligation or coupling of the coefficients of the two equations\Fn{Professor De Morgan has kindly furnished me with the following information as to the use of this singular phrase:--- \NPar “I have seen this process cited as the rule of---Ceres, Series, Verginum, Virginum, Ceres and Virginum, Series and Virginum, Ceres and Verginum, Series and Verginum. I do not think any one of the eight is missing. I cannot find that Ceres is attended by any maidens, and I cannot guess who the ladies were. It is applied by the arithmeticians to the rule of \emph{alligation} when of an indeterminate number of solutions---just Euler's problem which you quote.” Mr De Morgan subsequently writes, “I forget whether they wrote Series or Ceries; I think the latter”; and adds a pleasant caution against indulging a passion for one of these algebraical virgins; “for that though Jupiter did once animate a statue maiden at the prayer of an enamoured sculptor, yet even Jupiter himself could not impart a body to an algebraical abstraction.”}. The problem in question may be otherwise stated as having \NFolio{S2}{114}for its object to discover the number of modes in which the couple \(m\), \(n\) may be made up of the couples \(a\), \(\alpha\); \(b\), \(\beta\); \(c\), \(\gamma\) \&c.

I need hardly remark that Euler's form of representation is no solution, but merely a transformation of the question. The problem in its most general form is to determine the number of modes in which a given set of conjoint partible numbers \(l_1\), \(l_2\), \(\ldots\) \(l_r\) can be made up simultaneously of the compound elements,
\[a_1, a_2, \ldots a_r;\quad b_1, b_2, \ldots b_r;\quad c_1, c_2, \ldots c_r;\text{ \&c.}\]

The problem of simple partition has been already completely resolved by the author of this notice; but the resolution of the problem of double, and still more of multiple decomposition in general, seemed to be fenced round with insurmountable difficulties.

Let the reader imagine then with what surprise and joyful emotion, within a few days of despatching my previous paper on Partitions to this present Number of the Magazine, following out a train of thought suggested by the simple idea in that paper contained, I found myself led, as by a higher hand, to the marvellous discovery that the problem of compound partition in its utmost generality is capable of a complete solution---in a word, that this problem may in all cases be made to depend on that of simple partition. The theorem by which this is effected has been already confided to the great mathematical genius of England, and will be shortly committed to the ‘Transactions’ of one of our learned societies; for the present I shall confine myself to a disclosure of the general character of the theorem without going into any details. Thus, then, may the theorem be stated in general terms:---

\emph{Any given system of simultaneous simple equations to be solved in positive integers being proposed, the determination of the number of solutions of which they admit may in all cases be made to depend upon the like determination for one or more systems of equations of a certain fixed standard form. When a system of} \(\mathrm{r}\) \emph{equations between} \(\mathrm{n}\) \emph{variables of the aforesaid standard form is given, the determination of the number of solutions in positive integers of which it admits may be made to depend on the like determination for}
\[\frac{\mathrm{n}(\mathrm{n}-1)\ldots(\mathrm{n}-\mathrm{r}+2)}{1.2\ldots(\mathrm{r}-1)}\]
\emph{single} independent \emph{equations derived from those of the given system by the ordinary process of elimination, with a slight modification; the final result being obtained by taking the sum of certain numerical multiples (some positive, others negative) of the numbers corresponding to those independent determinations. This process admits of being applied in a variety of modes, the resulting} \NFolio{S2}{115}\emph{sum of course remaining unaltered in value whichever mode is employed, only appearing for each such mode made up of a different set of component parts}\Fn{Since the above was in print, I have discovered a much more specific theorem, which, indeed, is to be regarded as the fundamental theorem in the doctrine of compound partition, and the basis of that given in the text. It is as follows:---\emph{If there be} \(\mathrm{r}\) \emph{simultaneous simple equations between} \(\mathrm{n}\) \emph{variables (in which the coefficients are all positive or negative integers) forming a definite system (that is, one in which no variable can become indefinitely great in the positive direction without one or more of the others becoming negative), and if the} \(\mathrm{r}\) \emph{coefficients belonging to each of the same variable are exempt from a factor common to them all, and if not more than} \(\mathrm{r}-1\) \emph{of the variables can be eliminated simultaneously between the} \(\mathrm{r}\) \emph{equations, then the determination of the number of positive integer solutions of the given system may be made to depend on like determinations for each of} \(\mathrm{n}\) \emph{derived independent systems, in each of which the number of variables and equations is one less than in the original system.} \NPar This reduction in general can be effected in a great but limited variety of modes. When only two equations, however, are concerned, the number of modes is always two, neither more nor less. So that in fact we are still navigating in the narrows, and have not fairly entered upon the wide ocean of the theory of compound partitions until we have passed the case of double partition. When the given system supposed definite is one of three equations between four variables, the number of modes of reduction is twelve or sixteen, according to that type out of two (to one or the other of which it must of necessity belong) under which the system falls. The theory of types applicable to any system of simultaneous simple equations with rational coefficients, here faintly shadowed forth, constitutes, I apprehend, a new and important branch in the theory of inequalities.}.

In the Problem of the Virgins, where but two equations are concerned, the equations are reduced to the standard form when the two coefficients of every the same variable in the two equations are prime to one another, and when no two pairs of coefficients have the same ratio; and for this problem the process is always limited to only two modes of application. The method, however, in a very important class of cases admits of being applied in \emph{one}, and only \emph{one} mode when these conditions are not strictly fulfilled.

Thus the virgins who appeared to Euler, but with their forms muffled and their faces veiled, have not disdained to reveal themselves to me under their natural aspect. Wonderful indeed has been the history of this theory of partitions. Notwithstanding that the immortal Euler had written two elaborate memoirs on the subject, that Paoli, and I believe other Italian mathematicians, had taken it up from another but less advantageous point of view, so completely had it fallen into oblivion, as far as the mathematicians of this country are concerned, that Sir John Herschel has written a memoir upon it, inserted in the \emph{Philosophical Transactions}, without any reference to, and evidently in complete unconsciousness of, the labours of his predecessors, and subsequently Professor De Morgan, so justly celebrated for his mathematical erudition, in a paper in the \emph{Cambridge and Dublin Mathematical Journal}, refers to the doctrine of partitions as being of quite recent creation. The importance of the subject in these later times has been vastly augmented by the magnificent applications which our great mathematical luminary has made of it to the doctrine of invariants.

\NFolio{S2}{116}\emph{Postscript.} In the first instance I discovered the theorem above given by a method of induction, aided by an effort of imagination, and confirmed by numerous trials; but I have since obtained a very simple, although somewhat subtle general proof of it. Mr Cayley on his part, and independently, has also laid the foundation of a most ingenious and instructive method of demonstration entirely distinct from my own. I reason upon the equations, Mr Cayley upon the Eulerian generating function; but it was by operations performed upon this function that I was myself originally led to a perception of the transcendental analogies out of which I was enabled to evolve the law.

The very interesting case of the composition of a proposed integer out of elements given both in number and species, to which Euler has called particular attention, falls without preparation under the standard form; for this question is in fact merely that of determining the number of solutions of the binary system of equations,
\[\begin{aligned}ax+by+cz+\ldots+lw&=m,\\x+y+z+\ldots+w&=\mu,\end{aligned}\]
\(a\), \(b\), \(c\), \(\ldots\) \(l\) being supposed to be all different.

Thus, by way of very simple illustration, suppose it required to find in how many ways the number \(m\) can be made up of \(\mu\) elements, limited to consist of the numbers 1, 2, 3. My method gives me at once the following solution. Call \(\nu\) the number required. Then \(m\) must be not less than \(\mu\), and not greater than \(3\mu\), or there will be no solutions. For all values of \(m\) between \(\mu\) and \(2\mu\), both inclusive,
\[\nu=\frac{m-\mu}{2}+\frac{3}{4}+(-1)^{\frac{m-\mu}{2}}\Sic{98};\]
for all values of \(m\) between \(2\mu\) and \(3\mu\), \emph{still both inclusive},
\[\nu=\frac{3\mu-m}{2}+\frac{3}{4}+(-1)^{\frac{m-\mu}{2}}\Sic{99}.\]
It will be observed that when \(m=2\mu\), the two formulæ give the same value, so that either may be employed. Again, suppose we wish to express the number of modes of composition of \(m\) with the four elements 1, 2, 3, 4, the number of parts being \(\mu\), \(\frac{m}{\mu}\) must be not less than 1 nor greater than 4, or there will be no solutions possible.

For all values of \(m\) from \(\mu\) to \(2\mu\) inclusive,
\[\nu=\frac{1}{12}\{(m-\mu+3)^2-\frac{7}{6}\}+\frac{1}{8}(-1)^{m-\mu}+\frac{1}{9}(\rho^{m-\mu}+\rho'^{m-\mu}),\]
\(\rho\), \(\rho'\) being the prime cube roots of unity.

\NFolio{S2}{117}For all values of \(m\) from \(2\mu\) to \(3\mu\) inclusive,
\[\begin{aligned}\nu=\frac{(m-\mu+3)^2}{12}&-\frac{(m-2\mu+3)^2}{4}+\frac{73}{36}\\&+\frac{1}{8}\{(-1)^{m-\mu}+(-1)^m\}\\&+\frac{1}{9}\{\rho^{m-\mu}+\rho'^{m-\mu}\}.\end{aligned}\]
Finally, for all values of \(m\) from \(3\mu\) to \(4\mu\) inclusive,
\[\nu=\frac{1}{12}\{(4\mu-m-3\Sic{100})^2-\frac{7}{6}\}+\frac{1}{8}(-1)^m+\frac{1}{9}(\rho^{m-\mu}+\rho'^{m-\mu}).\]

At the joining points (so to say) between the successive cases, viz. where \(m=2\mu\) or \(m=3\mu\), the contiguous formulæ give like results whichever of them is applied, so that the discontinuity in the form of the solution resembles that arising from the juxtaposition of different curves\Fn{The connexion between the contiguous formulæ is always closer than what is symbolized by the phrase used above. The curves must be regarded as not merely placed end to end, but to be, as it were, knit or spliced together through a certain finite portion of the extent of each of them. Thus the first and second formulæ in the text coincide in value, not merely for \(m=2\mu\), but also for \(m=2\mu-1\) and \(m=2\mu-2\); and the second and third formulæ coincide, not merely for \(m=3\mu\), but also for \(m=3\mu+1\) and \(m=3\mu+2\). The adjacent curves have, so to say, in the instance above, the same tangents and circles of curvature at the points of union, so that we may be said to \emph{modulate} from one formula into another. The \emph{raison raisonnée} of this fact is easily explicable on \emph{à priori} analytical principles.}. This discontinuity (in itself a remarkable phænomenon to be brought to light), far from being a reproach to the method employed, is to be regarded as a quality inherent in the subject matter under representation, and inexpugnable, as such, in the very nature of things.

\UnitStart{25}{PAPER 25}{25. On a Generalization of Poncelet's Theorems for the Linear Representation of Quadratic Radicals}
\NFolio{S2}{118}\PaperTitle{On a Generalization of Poncelet's Theorems for the Linear Representation of Quadratic Radicals}
\SourceLine{\emph{Oxford British Association Report}, Pt. \textsc{ii}. (1860), p. 7.}
\textsc{The} author explained the application of Poncelet's theorems to practical questions of mechanics in the case of forces acting in a single plane as in the theory of bridges.

He next referred to the mode of extension of this theorem, suggested by Poncelet, applicable to the case of forces in space, and pointed out its insufficiency, and, in a certain sense, its incorrectness.

The essential preliminary question to be resolved in the first instance (after which the matter became one of easy calculation), was shown to be that of cutting off by a plane the smallest possible segment of a sphere that should contain the whole of a given set of points lying on the sphere's surface. Some years ago Prof. Sylvester had proposed in the \emph{Quarterly Mathematical Journal}, without any suspicion of its having any practical applications, the following question:---“Given a set of points in a plane, to draw the smallest possible circle that should contain them all.” By a singular coincidence, Professor Peirce, of Cambridge University, U.S., had studied this question and obtained a complete solution of it, which he had communicated to the author during the present meeting of the British Association. A slight consideration served to show that precisely the same solution as Professor Peirce had found for the problem of points in a plane was applicable with a merely nominal change to the sphere also; and thus the solution of a question set almost in sport was found to supply an essential link for the complete development of a method of considerable importance in practical mechanics. The author stated that it would be easy to draw up tables of the values of the constants appearing in the linear function, representing the resultant of three forces at right angles to one another, for the principal cases likely to occur in practice, the values of these constants depending solely upon the condition of relative magnitude to which the component forces are supposed to be subjected.

\UnitStart{26}{PAPER 26}{26. Outlines of Seven Lectures on the Partitions of Numbers}
\NFolio{S2}{119}\PaperTitle{Outlines of Seven Lectures on the Partitions of Numbers}
\SourceLine{\emph{Proceedings of the London Mathematical Society}, \textsc{xxviii}. (1897), pp. 33--96.}
\Head{PREFACE.}
\textsc{These} outlines appertain to lectures delivered by Prof. Sylvester at King's College, London, during the year 1859. The outline of each lecture was printed shortly before its delivery and handed to those in attendance, and a few copies also were privately circulated. They are now published for the first time. The Professor's attention was called away shortly afterwards to another department of mathematics, with the result that his researches on compound partitions were never published. As the lectures constitute the only serious attempt that has ever been made to deal with the subject, and as copies of the outlines are very scarce, Prof. Sylvester has yielded to the suggestion made to him in regard thereto by the Council of the London Mathematical Society, so far as to assent to their publication in the \emph{Proceedings}, with all their imperfections on their heads. The present state of his health and the long lapse of time combine to render any revision upon the part of the Professor impossible. He desires it to be known that he cannot vouch for the correctness of all that appears in the notes, and that they were prepared in a hand-to-mouth manner during the process of investigation between the lectures, and that it is only on the opinion of the Council urgently expressed to him that the work should not entirely perish that he has consented at this late hour to the publication.

The Council desires to acknowledge the assistance it has derived from Prof. H. W. Lloyd Tanner, of University College, Cardiff, who kindly placed his annotated copy of the outlines at its disposal, and also to Mr R. F. Scott, of St John's College, Cambridge, who presented a copy to the Society.

\NFolio{S2}{120}\Head{FIRST LECTURE\Fn{Delivered at King's College, London, on the 6th June, 1859.}.}
\Head{\textsc{Introductory Remarks.}}
Resolution of an integer into parts.

Resolution of an integer into parts limited in number.

Resolution of a number into parts limited in magnitude.

Euler's law of reciprocity, viz.,

As many ways as an integer \(n\) can be resolved into parts not exceeding \(m\) in number, so many ways can it be resolved into parts not exceeding \(m\) in amount.

\emph{Ferrers' Proof. Example.} \(n=5\), \(m=3\),
\[\left.\begin{array}{llll}111&11&11&1\\11&11&1&1\\&1&1&1\\&&1&1\\&&&1\end{array}\right\}\begin{array}{rrrrr}&&\text{may be read as}&&\\&3, 2;&2, 2, 1;&2, 1, 1, 1;&1, 1, 1, 1, 1;\\\text{or}&2, 2, 1;&3, 2;&4, 1;&5.\end{array}\]

Cayley's application of this law to the calculation of groups of symmetric functions.

\emph{Example.} To find \(\Sigma x^5\), \(\Sigma x^4y\), \(\Sigma x^3y^2\), \(\Sigma x^2y^2z\), where \(x\), \(y\), \(z\) are roots of
\[x^3-p_1x^2+p_2x-p_3=0,\quad p_1.p_1.p_1.p_1.p_1,\quad p_2.p_1.p_1.p_1,\quad p_2.p_2.p_1,\quad p_3.p_2\]
will be linear functions of the quantities to be found.

Euler, Waring, Paoli, De Morgan, Warburton, Herschel, Kirkman, Ferrers, Cayley, in connexion with question of resolution.

The resolution of a number into parts is the problem of ascertaining the different modes of composing \(n\) with the elements
\[1, 2, 3, \ldots\text{ up to }n.\]

General problem of \emph{simple} partition is to find in how many ways a given number \(n\) can be composed of given elements \(a\), \(b\), \(c\), \(\ldots\) \(k\).

General problem of \emph{binary} partition is to find in how many ways the couple \(m\), \(m'\) can be composed of the couples \(a\), \(a'\), \(b\), \(b'\), \(c\), \(c'\), \(k\), \(k'\).

Statement of problem under form of equations.

Denumeration and denumerant defined.

Denumerant of \(U=0\) same as that of \(kU=0\).

Denumerant of \(U=0\), \(V=0\) same as that of
\[kU+lV=0,\quad k'U+l'V=0.\]

\NFolio{S2}{121}Coefficient groups and constant group defined.

How the resolution of an equation or system of equations with any \emph{real} coefficients may be made to depend on the inverse problem of the centre of gravity of a system of points.

\emph{Example.} A system of two equations.

Origin, coefficient points, primary defined.

Total of coefficient points is called a cluster.

Coefficient points may be denoted by the variables to which they belong.

Weighted cluster.

Weight of primary assumed to be positive unity.

If primary and cluster balance about the origin, the weights at the several points of cluster will satisfy the given system of equations.

Linear cluster; plane cluster; solid cluster.

The cluster origin and primary may be considered apart from the axes used in the construction.

Ray cluster; axis of cluster defined.

Derivative of an equation-system. An equation-system really consists of the universe of its derivatives.

How this universe is contained in the geometrical representation of the system.

A principal derivative of a binary system is the equation resulting from the elimination of any \emph{one} of its variables.

A principal derivative of a ternary system is the equation resulting from the elimination of any \emph{two} of its variables.

\Head{\emph{Universe or Plexus of Principal Derivatives.}}
How to construct geometrically the principal derivatives by aid of the cluster, primary, and origin.

(1) For binary system.

(2) For ternary system.

We can thus perform the process of elimination geometrically.

If more than the regular number of variables can be eliminated simultaneously out of the system, this will be evidenced in the plane cluster by three or more points lying in a line, and in the solid cluster by four or more points lying in a plane\Fn{The general polyhedron \emph{in solido} analogous to the polygon \emph{in plano} is a polyhedron with triangular faces exclusively.}.

\NFolio{S2}{122}An equation is said to be homonymous when the coefficients of the variables are all positive or all negative.

It may be congruous or incongruous.

\emph{Example.}
\[\begin{aligned}2x+3y+4z&=10\text{ congruous},\\2x+3y+4z&=-10\text{ incongruous}.\end{aligned}\]

An \emph{omni-positive} solution of an equation or system means a solution in which the variables are all positive.

An \emph{omni-negative} solution is one in which the variables are all negative.

A \emph{homonymous} solution is one which is either omni-positive or omni-negative.

An equation or equation-system may be \emph{definite} or \emph{indefinite.}

Indefinite when homonymous solutions can be found wherein the variables may be made indefinitely great.

Definite when the variables cannot be made indefinitely great in any homonymous solution.

The equations \(ax-by=m\) and \(ax+by-cz=m\), where \(a\), \(b\), \(c\), \(\ldots\) \(m\) are any real positive quantities whatever, are indefinite.

The character as to definite or indefinite depends only on the coefficients, and not on the constant term.

A single equation to be definite must be homonymous.

A system of equations to be definite must admit of a homonymous derivative.

If it admit of one, it must admit of an infinite number of such.

Definiteness and indefiniteness of systems depend only on the relative values of coefficients, and not on the constant terms.

Hence, the relative position of origin and cluster must suffice geometrically to determine this character.

Definition of boundary of a plane or solid cluster of points.

\emph{Lemma.} The centre of gravity of any weighted cluster is contained inside the boundary, and may be made to lie at any point within it by a due adjustment of the relative magnitudes of the weights at the several points.

\emph{Theorem.} If the origin lies within the cluster, the system is indefinite; if outside, definite.

In Fig. 1 the centre of gravity of the cluster may be brought to the position \(g\) or \(g'\) as near as we please to \(O\) on either side of it in a line with \(PO\), and, the sum of the weights
\[x+y+z+t+u+v+w+\omega\] \NFolio{S2}{123}being \(\frac{PO}{gO}\) or \(-\frac{PO}{g'O}\), may be made indefinitely great either on the positive or negative side of zero.

\FigLine{\Fig{S2_123a}{Fig. 1.}}
In Fig. 2, if origin is at \(O\), \(\Sigma x\) will lie between \(\frac{PO}{gO}\) and \(\frac{PO}{g'O}\); if origin is at \(O'\), \(\Sigma x\) will lie between \(-\frac{PO'}{gO'}\) and \(\Sic{101}\frac{PO'}{g'O'}\)\Fn{Hence it may easily be shown that the greatest and least values of \(\Sigma x\) in any definite system of equations \[\begin{aligned}a_1x_1+a_2x_2+a_3x_3+\ldots&=m,\\a_1'x_1+a_2'x_2+a_3'x_3+\ldots&=m',\\a_1''x_1+a_2''x_2+a_3''x_3+\ldots&=m'',\end{aligned}\] will be the greatest and least values of \(\rho\) deduced successively from all the equations that can be formed after the type of the following:--- \[\begin{vmatrix}a_1,&a_2,&a_3,&1\\a_1',&a_2',&a_3',&1\\a_1'',&a_2'',&a_3'',&1\\m,&m',&m'',&\rho\Sic{102}\end{vmatrix}=0,\] and in like manner we may derive from the geometrical method a simple rule for determining algebraically the maxima and minima values of each separate variable.}; if at \(O''\), the system cannot by any system of weights, all positive or all negative, be made to balance the weight at \(P\) about the origin.

\FigLine{\Fig{S2_123b}{Fig. 2.}}
The same method is applicable to points \emph{in solido.}

Indefinite systems in general admit of homonymous solutions of both kinds.

The only case of exception is when the origin is in the contour of cluster.

Definite systems admit only of solutions of one kind.

\NFolio{S2}{124}\Head{\emph{Three Species of Definite Systems.}}
The system is \emph{positive} or \emph{negative} when the axis cuts the cluster according as primary or cluster lie on opposite or same side of origin.

It is \emph{neuter} when the axis does not cut the cluster. (For example, origin \(O''\).)

An analytical determination of the genus and species of a system may be deduced from the preceding construction.

\Head{\emph{Binary System.}}
In the indefinite case, if we draw lines from origin to every point in cluster, each such ray divides the cluster into two parts.

In the definite case there are two extreme rays leaving all the points in the cluster on the same side.

Hence, if a system is indefinite, the universe or plexus of principal derivatives will contain no homonymous equations.

If it be definite, it will contain two homonymous equations.

Again, as regards species---

If the system is positive definite, the two homonymous derivatives will be both congruous. If the system is negative, they will be both incongruous.

If the system be neuter, the homonymous will be one congruous, the other incongruous.

\Head{\emph{Ternary System.}}
If the system is indefinite, all the planes through the origin and any two points of the cluster divide the cluster into two parts.

If it be definite, the bounding planes of the pyramid formed by joining the origin with each point of the cluster will leave the other points of cluster all on one side.

Hence, when the system is indefinite, the plexus of principal derivatives will contain no homonymous equations; when it is definite, there will be some homonymous derivatives, and the number cannot be less than three or greater than the number of variables. For, if we project the cluster from the origin on a plane cutting the rays all on the same side of origin, the number of sides in contour of this projection will be the number of planes in \NFolio{S2}{125}the pyramid, and \(n\) points in a plane cannot form a figure bounded by less than three nor more than \(n\) sides\Fn{Thus we see in like manner that the number of homonymous principal derivatives to a definite quaternary system of \(n\) variables is some number intermediate to 4 and \(q\) (where \(q\) is the number of faces in a triangular polyhedron with \(n\) summits), that is, \(2n-4\). \NPar This would be difficult to prove by a direct analytical process. \NPar N.B. In any neuter binary system of which \(O\) is origin, \(P\) the primary and \(ABCDE\) the \FigLine{\Fig{S2_125a}{}}\noindent  cluster, all the triangles \(OPA\), \(OPB\), \&c., following the same order of rotation will represent determinants of the same sign. \NPar This cannot be the case for definite positive or negative, or for indefinite systems. \NPar Hence the neuter case may be recognised by the determinants, obtained by conjugating \emph{in situ} each coefficient group in succession with the constant group, never changing sign.}.

The different species of definite will be distinguishable by the homonymous principal derivatives being all congruous, all incongruous, or partly congruous, partly incongruous.

\emph{Examples} of \emph{indefinite} two-equation systems:

Let the cluster of coefficient points be at the four angles of a parallelogram \(x\), \(y\), \(z\), \(t\), the origin \(O\) being at the distance of one unit from \(yz\), \(yx\), \(zt\), and two units from \(xt\).

\FigLine{\Fig{S2_125b}{}}
The system of equations will be
\[\begin{aligned}2x-y-z+2t&=n,\\x+y-z-t&=m.\end{aligned}\]

The universe of principal derivatives will be
\[\begin{aligned}3y-z-4t&=2m-n,\\3x-2z+t&=m+n,\\-x+2y-3t&=m-n,\\4x+y-3z&=n+2m,\end{aligned}\]
all of which are heteronymous or indefinite, showing that the system is indefinite.

\NFolio{S2}{126}If \(y\), \(z\), \(x\), \(t\) were a square, \(y\), \(t\) as well as \(x\), \(z\) would be brought into line with \(O\); equations would become
\[\begin{aligned}x-y-z+t&=m,\\x+y-z-t&=n,\end{aligned}\]
and, on account of these two syzygies, there would be only two principal derivatives, viz.:
\[\begin{aligned}2y-2t&=n-m,\\2x-2z&=n+m.\end{aligned}\]

\Head{\emph{Examples of Definite Systems}\Fn{In order that a system may be definite the points of the cluster, whether in line, plane, or solid, must be all \emph{in front} to an eye at the origin. In the last two cases accordingly, a line or a plane may be drawn through the origin, leaving the cluster entirely on one side. Now, as a line in a plane will cut three out of any four quadrants in the plane made by two intersecting lines, and a plane \emph{in solido} will cut seven out of any eight octants made by three intersecting planes, it follows that a binary system \emph{may} be definite when of the four possible combinations of signs affecting the terms of the several coefficient groups, that is, \(\begin{matrix}+&+&-&-\\+&-&+&-\end{matrix}\), three are found among the several groups, and so a ternary system may remain definite even when out of the 8 possible combinations of signs \[\begin{matrix}+&+&+&+\\+&+&-&-\\+&-&+&-\end{matrix}\quad\begin{matrix}-&-&-&-\\+&+&-&-\\+&-&+&-\end{matrix}\] all but one are found among the several coefficient groups. \NPar We may then safely infer that, in general, all but one of the possible combinations of sign may occur in the coefficient groups of any system without the system necessarily ceasing to be definite. But, if all possible combinations occur, the system will be necessarily indefinite.}.}
\FigLine{\Fig{S2_126}{}}
\emph{Positive Case.} Take \(x\), \(y\), \(z\), \(t\) at the angles of a square, two units each way (breadth and depth).

Let the origin \(O\) be at an equal distance from \(z\) and \(t\), and from \(x\) and \(y\) and \emph{the primary \(P\) in a line with\Sic{103} \(xt\).} The system referred to \(OP\) and \(OQ\) at right angles to \(OP\) as axes of moment gives rise to the equations
\[\begin{aligned}x-y-z+t&=0,\\(1+c)x+(1+c)y+cz+ct&=m,\end{aligned}\] \NFolio{S2}{127}\(c\) being the distance of \(O\) from \(zt\), and \(m\) its distance from \(P\). The extreme rays being \(Oz\) and \(Ot\), the two homonymous principal derivatives will be the two resultants in respect to \(z\) and \(t\), that is,
\[\begin{aligned}(1+2c)x+y+2ct&=m,\\x+(1+2c)y+2cz&=m,\end{aligned}\]
both of which are congruous.

\emph{Negative Case.} Figure the same as the preceding, but \emph{position of \(P\) reversed} (that is, \emph{passed through origin to an equal distance from it on the other side}). The equations will be as above, with the exception of \(m\) becoming negative, so that the two homonyms will be incongruous.

\emph{Neuter Case.} Same figure as above, but \emph{the primary \(P\) moved horizontally through \(d\) to \(P'\) lying to the right of \(zO\) produced.} This condition implies that \(\frac{m}{d}<c\) or \(m<cd\).

The two equations now become
\[\begin{aligned}x-y-z+t&=d,\\(1+c)x+(1+c)y+cz+ct&=m,\end{aligned}\]
and the two homonyms are
\[\begin{aligned}(1+2c)x+y+2ct&=m+cd,\\x+(1+2c)y+2cz&=-(cd-m),\end{aligned}\]
of which the first is congruous, the second incongruous, thereby indicating that the system is neuter.

The determinants
\[\begin{vmatrix}1&d\\1+c&m\end{vmatrix}\quad\begin{vmatrix}-1&d\\1+c&m\end{vmatrix}\quad\begin{vmatrix}-1&d\\c&m\end{vmatrix}\quad\begin{vmatrix}1&d\\c&m\end{vmatrix}\]
that is
\[m-cd-d,\quad-m-d-cd,\quad-m-cd,\quad m-cd,\]
being all negative, would also have served to prove the system to be neuter.

\emph{Scholium.} If our equation or equation-system be now supposed to be integer equations, we see that the denumerant will be in all cases zero, if the system be negative or neuter. If it be indefinite, the denumerant in general will be infinite (according to the known theory of numbers), but it may be zero, namely, in the case where the coefficients of any equation or derived equation of the given system have a common factor which is not a factor of the constant term.

The plexus of principal derivatives affords an absolute criterion for determining whether the denumerant of a given indefinite system of equations is infinite or zero.

\NFolio{S2}{128}\Head{SECOND LECTURE\Fn{Delivered at King's College, London, on the 9th June, 1859.}.}
Definition of denumerant recalled,
\[\Dnm U,\quad\Dnm(U, V),\quad\Dnm(U, V, W),\]
used as implicit symbols of denumeration.
\[\begin{array}{cccl}\Dnm U&\text{in its}&\text{explicit form}&\frac{n;}{a, b, c, \ldots l;}\\\Dnm(U, V)&\text{,,}&\text{,,}&\frac{n, n';}{a, a'; b, b'; c, c'; \ldots; l, l';}\\&&\text{\&c.}&\text{\&c.}\end{array}\]

Numeratives and denominatives defined.

Herschel's symbol \(r_n\) explained.

Its value as a linear function of \(n\)th powers of the \(r\)th roots of unity.

\Center{\(r_n\) in the new theory will be replaced by \(\frac{n;}{r;}\)}
\noindent \emph{Observation.}
\[\frac{n;}{r;}+\frac{n-1;}{r;}+\ldots\frac{n-(r-1);}{r;}=1.\]
More generally,
\[\frac{n;}{r'r;}+\frac{n-r;}{r'r;}+\frac{n-2r;}{r'r;}+\ldots\frac{n-(r'-1)r;}{r'r;}=\frac{n;}{r;}\]
for, if \(\frac{n}{r}\) is fractional, so is \(\frac{n}{r}-1\), \(\frac{n}{r}-2\), \(\ldots\), and \emph{a fortiori},
\[\frac{1}{r'}.\frac{n}{r},\quad\frac{1}{r'}\left(\frac{n}{r}-1\right),\quad\frac{1}{r'}\left(\frac{n}{r}-2\right),\ldots\frac{1}{r'}\left(\frac{n}{r}-r'-1\Sic{104}\right),\]
and, if \(\frac{n}{r}\) is integer, one and only one of the above quantities will be an integer.

What \(E\left(\frac{n}{r}\right)\) is commonly used to denote; Herschel's notation \(\DFrac{n}{r}\).
\[E\left(\frac{n}{r}\right)=\frac{(n-r);}{1, r;}\]

\emph{Examples.}
\[\begin{aligned}x+2y&=7,\quad&E\left(\frac{7}{2}\right)&=3,\\x+3y&=8,\quad&E\left(\frac{8}{3}\right)&=2,\\x+5y&=15,\quad&E\left(\frac{15}{5}\right)&=3.\end{aligned}\]

\NFolio{S2}{129}N.B. In the partition theory, zero always counts as a \emph{positive} integer\Fn{Consequently, the equation \(ax+by+cz\ldots=0\) has the denumerant \emph{unity}, and is not neuter; there being in fact no neuter cases for \emph{simple} partition.}.

Of course the residue of \(n\) to modulus \(r\) is
\[n-r\times\frac{(n-r);}{1, r;};\]
but it may also be expressed as a binary denumerant.

Simplest class of indeterminate equations
\[x_1+x_2+\ldots+x_r-n=0,\]
\[\frac{n}{1}=1,\quad\frac{n}{1, 1}=n+1,\quad\frac{n}{1, 1, 1}\Sic{105}=\frac{(n+1)(n+2)}{2},\text{ \&c.}\]

Generally \(\Dnm U\) in above equation is coefficient of \(t^n\) in \(\frac{1}{(1-t)^r}\).

The denumerant of the equation
\[ax_1+ax_2+\ldots+ax_r-n=0,\]
\[\frac{n;}{a;}\times\left\{\frac{n+a}{a}.\frac{n+2a}{2a}\ldots\frac{n+(r-1)a}{(r-1)a}\right\}.\]

\Head{\emph{Provisional Method of Simple Denumeration.}}
Any simple denumerant may be expressed in terms of denumerants of the class last treated of.

\emph{Example} 1.
\[x+2y=n;\]
\(x\) must be of the form \(2\xi\) or \(2\xi+1\), two suppositions mutually exclusive.

Hence the denumerant of the given equation is the sum of those of the two equations,
\[2\xi+2y=n\text{ and }2\xi+2y=n-1.\]

Hence
\[\begin{aligned}\frac{n;}{1, 2;}&=\frac{n;}{2, 2;}+\frac{n-1;}{2, 2;}\\&=\frac{n;}{2;}\times\frac{n+2}{2}+\frac{n-1;}{2;}\times\frac{n+1}{2}.\end{aligned}\]

But
\[\frac{n;}{2;}+\frac{n-1;}{2;}=1.\]

Hence
\[\frac{n;}{1, 2;}=\frac{2n+3}{4}+\left\{\frac{n;}{2;}-\frac{(n-1);}{2;}\right\}\frac{1}{4}.\]

Observe that
\[\left\{\frac{n;}{2;}-\frac{(n-1);}{2;}\right\}\frac{1}{4}=(-)^n\frac{1}{4}.\]

\NFolio{S2}{130}\emph{Example} 2.
\[x+3y=n;\]
\(x\) must be of the form \(3\xi\), or \(3\xi+1\), or \(3\xi+2\).

Hence
\[\begin{aligned}\frac{n;}{1, 3;}&=\frac{n;}{3, 3;}+\frac{(n-1);}{3, 3;}+\frac{(n-2);}{3, 3;}\\&=\frac{n;}{3;}.\frac{n+3}{3}+\frac{(n-1);}{3;}.\frac{n+2}{3}+\frac{(n-2);}{3;}.\frac{n+1}{3}\\&=\frac{1}{3}\left[(n+2)+\left\{\frac{n;}{3;}-\frac{(n-2);}{3;}\right\}\right].\end{aligned}\]

\emph{Example} 3. To find the denumerant of
\[x+2y+4z=n.\]
\[\begin{array}{rl}4&\text{is the least common multiple of }1, 2, 4.\\x&\text{is either }4\xi, 4\xi+1, 4\xi+2,\text{ or }4\xi+3,\\2y&\text{is either }4\eta,\text{ or }4\eta+2,\\4z&\text{is }4z.\end{array}\]

Thus there are eight cases, each giving rise to an equation of the form
\[4\xi+4\eta+4z+c=n.\]

I combine together those in which the constant on the left side is either the same, or leaves the same residue when divided by 4.

Thus, we obtain
\[\begin{aligned}\frac{n;}{1, 2, 4;}=\frac{n;}{4, 4, 4;}&+\frac{n-4;}{4, 4, 4;}\\&+\frac{n-1;}{4, 4, 4;}+\frac{n-5;}{4, 4, 4;}\\&+2\frac{n-2;}{4, 4, 4;}+2\frac{n-3;}{4, 4, 4;}\end{aligned}\]
and observing that
\[\frac{n-4;}{4;}=\frac{n;}{4;},\quad\frac{n-5;}{4;}=\frac{n-1;}{4;}\]
we obtain
\[\begin{aligned}\frac{n;}{1, 2, 4;}&=\frac{n;}{4;}\left\{\frac{(n+4)(n+8)}{4.8}+\frac{n(n+4)}{4.8}\right\}\\&+\frac{n-1;}{4;}.\left\{\frac{(n+3)(n+7)}{4.8}+\frac{(n-1)(n+3)}{4.8}\right\}\\&+\frac{n-2;}{4;}.\frac{(n+2)(n+6)}{4.4}\\&+\frac{n-3;}{4;}.\frac{(n+1)(n+5)}{4.4}\\&=\frac{1}{16}\left\{\frac{n;}{4;}(n^2+8n+16)+\frac{n-1;}{4;}(n^2+6n+9)+\frac{n-2;}{4;}(n^2+8n+12)\right.\\&\quad\left.+\frac{n-3;}{4;}(n^2+6n+5)\right\}.\end{aligned}\]

\NFolio{S2}{131}By aid of the identities,
\[\frac{n;}{4;}+\frac{n-1;}{4;}+\frac{n-2;}{4;}+\frac{n-3;}{4;}=1,\]
\[\frac{n;}{4;}+\frac{n-2;}{4;}=\frac{n;}{2;},\quad\frac{n-1;}{4;}+\frac{n-3;}{4;}=\frac{n-1;}{2;}\]
the above equation becomes
\[\frac{n;}{1, 2, 4;}=F+\left(\frac{n;}{2;}-\frac{n-1;}{2;}\right)G+\left(\frac{n;}{4;}+\frac{n-1;}{4;}-\frac{n-2;}{4;}-\frac{n-3;}{4;}\right)H,\]
where
\[F=\frac{1}{16}\left(n^2+7n+\frac{21}{2}\right);\quad G=\frac{2n+7}{32},\quad H=\frac{1}{8}.\]
\(F\) will be the mean value of the transcendental function \(\frac{n;}{1, 2, 4;}\).

The mean value of any simple denumerant, by virtue of the theorem discovered by the lecturer, is always expressible directly as an algebraical function of \(n\), and of the quantities \(a_1\), \(a_2\), \(\ldots\) \(a_r\) left perfectly indefinite.

Observe that in the multipliers of \(G\) and \(H\) the sums of the coefficients are all zero.

General direct method of expressing every simple denumerant under a simple form is furnished by theorem above referred to.

The method above given substantially consists in making the denumeration of \(a_1x_1+a_2x_2\ldots+a_rx_r=n\) depend on finding all the solutions of the congruence
\[a_1u_1+a_2u_2+a_3u_3\ldots+a_ru_r-u_{r+1}=0\text{ to modulus }K,\]
\(K\) being the least common multiple of \(a_1\), \(a_2\), \(\ldots\) \(a_r\), and \(u_1\), \(u_2\), \(\ldots\) \(u_r\) being all limited to be positive integers less than \(K\), but \(u_{r+1}\) being left indefinite.

Thus the numbering of the solutions in positive integers of an equation can be brought to depend upon finding the solutions themselves of a congruence in positive integers.

\Head{\emph{Euler's Method of Generating Fractions.}}
The denumerant of
\[ax+by+cz+\ldots+lt=n\]
is the coefficient of \(t^n\) in the expansion of
\[\frac{1}{(1-t^a)(1-t^b)\ldots(1-t^l)}\]
expanded in ascending powers of \(t\).

\NFolio{S2}{132}Proof that the product of the series generated by \(\frac{1}{1-t^a}.\frac{1}{1-t^b}\), \&c., gives \(\frac{n;}{a, b, c, \ldots l;}\) as the coefficient of \(t^n\).

Note that when \(n=0\) the coefficient of \(t^n\) is 1.

Thus we see that the denumerant of \(x_1+x_2+\ldots+x_r=n\) is the coefficient of \(t^n\) in \(\frac{1}{(1-t)^r}\) as already found.

Necessity of attending to the \emph{order} of terms in the denominators of generating fractions; \(\frac{1}{p-q}\) and \(\frac{1}{-q+p}\) distinguished; \(\frac{1}{p\sim q}\) may be used to signify one or the other of the two previous forms, the choice being left subject to ulterior determination.

Euler's generating fraction continues to hold good even when any of the coefficients become negative, the expansion becoming \emph{indefinite.}

\emph{Example.} The denumerant of \(x-y=n\) is generated by the product of \(\frac{1}{1-t}\) by that of \(\frac{1}{1-t^{-1}}\), that is to say, of the series
\[1+t+t^2+t^3+\ldots\text{ \emph{ad inf.}},\]
by the series
\[1+t^{-1}+t^{-2}+t^{-3}+\ldots\text{ \emph{ad inf.}}\]

This product will consist of an ascending and descending branch, and the coefficients of every term in each branch will be infinite, showing that the denumerant of \(x-y=n\) is infinite for all integer values of \(n\) whether positive or negative.

The cognate forms to a generating fraction defined.

Their number, if there are \(r\) factors in the denominator, is \(2^r\).

In above example \(\frac{1}{(1-t)(1-t^{-1})}\) generates a double indefinite development, but the cognate form \(\frac{1}{(1-t)(-t^{-1}+1)}\) will generate a series in which the indices of \(t\) ascend from 1 to \(\infty\), and the coefficients for any finite value of an index remain finite.

So in general for \(\frac{1}{(1-t^a)(1-t^{-b})}\); the coefficient of \(t^n\) in a cognate form to this is the coefficient of \(t^{n-b}\) in \(\frac{1}{(1-t^a)(1-t^b)}\) with the sign changed. So again the coefficient of \(t^n\) in a cognate form to
\[\frac{1}{(1-x^a)\ldots(1-x^b)(1-x^{-c})(1-x^{-d})}\] \NFolio{S2}{133}will be the coefficient of \(t^{n-c-d}\) in
\[\frac{1}{(1-x^a)\ldots(1-x^b)(1-x^c)(1-x^d)}\Sic{106},\]
and so on.

Every generating fraction to a single equation contains two cognate forms (of which itself may be one), which admit of development in series with \emph{finite} coefficients. One of these will be purely an ascending, the other purely a descending, series.

The coefficient of \(t^n\) in the ascending development I call the connumerant of the equation.

The connumerant is always finite; it may be positive or negative; when the coefficients are all positive the connumerant and denumerant are identical.

The meaning of the symbol \(\frac{n;}{a_1, a_2, \ldots a_r;}\) extended and modified.

Rule for transforming a connumerant with some or all of its denominatives negative into one with all its denominatives positive.

Why connumerants are necessary.

When the numerative is a negative quantity the connumerant by virtue of the definition is always zero.

The denumerant of a binary system of equations
\[\begin{aligned} ax + by + cz + \ldots &= m, \\ a'x + b'y + c'z + \ldots &= m', \end{aligned}\]
is the coefficient of \(t^m t^{m'}\Sic{107}\) in
\[\frac{1}{(1-t^a.t'^{a'})(1-t^b.t'^{b'})(1-t^c.t'^{c'})\ldots}.\]

Unnecessariness of the limitation imposed by Euler upon the signs of the coefficients.

How to exhibit geometrically, the limiting ratios to the values of the indices of \(t\) and \(t'\) which can appear in the development of the Eulerian fraction containing \(t\) and \(t'\).

Hence we see that the series generated by such an Eulerian may consist of a single branch, or of two branches, or of three branches.

So the Eulerian of a definite ternary system developed may have any number of branches from one to seven inclusive.

\emph{Definition.} A determinate series is one in which none of the coefficients of terms at a finite distance from the origin become infinite in value. A determinate generating function is one which generates a determinate series.

\NFolio{S2}{134}Then \(\frac{1}{(1-t)^2}\) is determinate, but \(\frac{1}{(1-t)(t-1)}\) indeterminate.

So, again, \(\frac{1}{(1-t)(u-1)(ut-1)}\) is determinate, but
\[\frac{1}{(1-t)(u-1)(t-u)}\text{ indeterminate.}\]

Denumerative function distinguished from denumerant.

Reversal of a point in a cluster defined.

If we change any factor of an Eulerian of the second order
\[\frac{1}{1-t^a.t'^{a'}}\text{ into }\frac{1}{-t^a.t'^{a'}+1},\]
the equation-system by the denumeration of which the coefficient of \(t^m t'^{m'}\) may be calculated undergoes a change in its constant terms as well as in its coefficients; but it is only the change in the latter which can influence the character of the system as to being definite or indefinite, and consequently the character of the coefficients of the developed Eulerian as to being finite or infinite.

Hence, it is easy to show geometrically that \(2r\) out of the \(2^r\) cognate forms to an Eulerian fraction of the 2nd order will give rise to series with finite coefficients.

For if there be \(r\) variables the total number of cognate forms will correspond to the \(2^r\) clusters consisting of \(A_1\) or \(a_1\) (its reverse), combined with \(A_2\) or \(a_2\) its reverse, with \(A_3\) or \(a_3\) its reverse, and so on.

\FigLine{\Fig{S2_134}{}}
Now of all these clusters the only ones which do not enclose the origin are the pairs
\[\begin{gathered} \left.\begin{aligned} &A_1A_2A_3\ldots A_r \\ &a_1A_r\ldots A_3A_2 \end{aligned}\right\}, \\ \left.\begin{aligned} &A_2A_3\ldots A_ra_1 \\ &a_2a_1A_r\ldots A_3 \end{aligned}\right\}, \end{gathered}\] \NFolio{S2}{135}and so on, there being as many pairs of clusters outside the origin as there are points \(A_1\), \(A_2\), \(\ldots\) \(A_r\).

In like manner an Eulerian fraction of the 3rd order and with \(r\) factors in its denominator will admit of as many cognate pairs of forms generating series with finite coefficients as there are combinations of \(r\) elements, 2 and 2 together, that is, \(\frac{r.r-1}{2}\) pairs, and so on, for any order whatever.

Hence it would not be possible without further specification to extend the definition of connumerants (if it were wished to do so) from simple equations to equation-systems.

Happily the necessity for the consideration of such does not arise, as it will be shown that denumerants of all orders may be expressed in terms of \emph{simple} connumerants.

By the connumerant to
\[-ax-by-cz+dt+eu+\text{\&c.}=K,\]
I shall understand the expression
\[\frac{K;}{-a, -b, -c, d, e, \ldots;}.\]

This connumerant will be the same save as to sign (which is or is not to be changed, according as the number of negative coefficients \(-a\), \(-b\), \(-c\) is odd or even) as the denumerant of
\[a(x+1)+b(y+1)+c(z+1)+dt+eu+\text{\&c.}=K.\]

\Head{THIRD LECTURE\Fn{Delivered at King's College, London, on June 16th, 1859.}.}
\Head{\textsc{Reduction.}}
Reduction explained.

Reduction in partitions analogous to elimination in equations.

A prime group defined. Examples.

Syzygy of variables; predicable also (elliptically) of groups.

In a plane cluster, syzygy is evinced by two or more points being in a line with the origin.

In a solid cluster, by three or more points being in the same plane with the origin.

\NFolio{S2}{136}Analytical condition of two groups in a binary system being in syzygy is that the determinant formed by their coefficients vanishes.

Analytical condition of three variables in a ternary system being in syzygy is same as above; and so in general.

If \(ab'-a'b=0\),
\[\frac{a}{b}=\frac{a'}{b'};\]
and, if \(a\), \(b\) is a prime group, and also \(a'\), \(b'\), either
\[\begin{aligned} a&=a' \\ b&=b' \end{aligned}\text{ or }\begin{aligned} a&=-a' \\ b&=-b'. \end{aligned}\]

On the latter supposition, the system would be indefinite (for the origin would either lie \emph{on} the contour of the cluster or \emph{within} it).

Hence two non-identical prime groups cannot be in syzygy.

The same will be true of three non-identical prime groups in a ternary system.

If, in a definite binary system, each of a certain set of groups is a prime group, and no two of the groups the same, the system will be asyzygetic so far as this set of groups or their variables is concerned.

Importance of the case of equal, that is, identical, coefficients or coefficient groups.

The symmetric functions of the roots of indeterminate equations may be expressed as denumerants to equations or equation-systems with equal coefficients or coefficient groups.

Scheme: its definition as collective name for cluster and primary.

Scheme: linear, plane, or solid.

\FigLine{\Fig{S2_136a}{Fig. 1.}}
\FigLine{\Fig{S2_136b}{Fig. 2.}}
\NFolio{S2}{137}Centre: Axis: Balancing plane of scheme: denumerant of a linear scheme in respect to a given centre; of a plane scheme in respect to a given centre or axis; of a solid scheme in respect to a centre, axis, or plane.

Connumerant of a linear scheme in respect to a given centre; of a plane scheme in respect to a given axis\Fn{If the motion of \(P\) should carry it to \(P'\) on the opposite side of the axis, the transformed centre and primary will be brought to lie on one side of the axis, and consequently the cluster must have contrary signs to the primary, in order to balance about the axis; and, as there will thus be no omni-positive solution, the connumerant in that case will become zero. If \(P\) is sufficiently remote, this cannot take place.}; of a solid scheme in respect to a given plane.

Notice the algebraical sign of the \emph{connumerant}, which is positive or negative, according as an even number (including \emph{zero} as one) or an odd number of transpositions of cluster-points is \emph{transposed.}

Definitions of rays and planes of cluster recalled and applied to schemes.

The term beam substituted for ray of the primary.

The theory of the reduction of binary systems of equations may be geometrically stated.

Network. In line, plane, or solid.

Nodes and nodal lines.

Prime \emph{point} or prime \emph{ray} in network corresponds to prime groups of coefficients.

Prime \emph{couples} or prime \emph{planes} in network correspond to prime double-groups of coefficients, meaning a pair of groups whose minor determinants form a prime group.

Anticipatory statement, namely---

\emph{The denumerant of a plane scheme in respect to a given centre is the sum of its connumerants with respect to each in succession of the rays which lie on either side (chosen at will) of the beam, provided that all the rays on the side so chosen are prime rays, and the points to which they are drawn are no two of them coincident. If these conditions are satisfied on both sides of the beam, each of the segments of the ray-cluster into which it is divided by the beam will give a distinct solution, and the two sums of connumerants appertaining respectively to the rays in either cluster will be equal to one another.}

Observe that, if the system be neuter, all the rays will be on one side of the beam, and there will be but one solution.

The denumerant of a solid scheme in respect to a given centre (corresponding to a ternary system of equations), which satisfies analogous conditions to the preceding, will be shown later on in the course to be expressible in very similar terms (cluster-planes being substituted for cluster-rays), with this remarkable difference, however, that, in lieu of a single dichotomous \NFolio{S2}{138}division of the planes, there will be a considerable number of such, each of which will or may furnish a distinct pair of solutions.

The formation of these dichotomies involves the consideration of the doctrine of \emph{normal orders}, or orders of \emph{perspective sequence}---a branch of the doctrine of free geometry to which allusion was made in the opening address.

The problem of partitions stated as a problem in plane or solid network.

A system of equations in \(x\), \(y\), \(z\), \(\ldots\) \(u\) may be denoted by \(S(x,\penalty300  y,\penalty300  z,\penalty300  \ldots u)\), or, when more convenient, by \(S\) alone, with implied reference to \(x\), \(y\), \(z\), \(\ldots\) \(u\).

Resultants of systems. \(R_xS\), where \(S\) is binary, defined. \(R_{x,y}S\), where \(S\) is ternary, defined.

\(R_xS\) is the equation which expresses that the coefficient cluster and primary of \(S\) balance about the axis \(Ox\). This will remain good for a ternary system, so that \(R_xS\) will then denote a specific binary system, that which corresponds to \emph{projection} of cluster and primary on a plane through the origin perpendicular to \(O_x\Sic{108}\). \(R_{x,y}S\) will denote that the centre of gravity of the cluster and primary of \(S\) is in the plane \(xy\).

Interpretation of \(\Dnm R_xS\) when \(S\) is binary. Interpretation of the same when \(S\) is ternary.

\(\Dnm R_xS\) in the latter case is perfectly definite just as much as in the former, although the modes of expressing \(R_xS\) are infinitely varied.

If \(S'\) is what \(S\) becomes when we write in \(S\), \(fx+g\), or more generally \(\phi x\), in place of \(x\) we may denote \(S'\) symbolically by \(\DFrac{\phi x}{x}S\).

Note that
\[\begin{gathered} R_xS=R_x\left(\DFrac{\phi x}{x}S\right) \\ \left(\DFrac{\phi x}{x}.\DFrac{\phi y}{y}.\DFrac{\phi z}{z}\ldots S\right)\text{ explained.} \end{gathered}\]

Order of operative symbols \(\DFrac{\phi x}{x}\), \(\DFrac{\phi y}{y}\), \&c. is indifferent. The denumerant of any principal derivative \(R_xS\), if homogeneous\Sic{109}, will furnish a superior limit to the denumerant of \(S\); for all the solutions of \(F\Sic{110}\) must be solutions of \(R_xS\).

Hence, to the denumerant of a definite binary system we can always, by \emph{simple} denumeration, obtain two superior limits; to the denumerant of a ternary system, some number of superior limits, between 3 and \(n\) inclusive, such number depending upon the morphological character of the system (as will hereafter be explained).

Examples of superior limits to binary denumerants.

Examples of superior limits to ternary denumerants:---

1. By means of principal \emph{simple} derivatives.

2. By means of principal derivative \emph{binary systems.}

\NFolio{S2}{139}Hereafter we shall find that when the coefficient groups are all prime groups, and none of them alike, these two limits are the respective first terms of two distinct finite series of connumerants, each of which expresses the value of the denumerant of the given binary systems.

\emph{Lemma.} If the \(x\) group in any system is a prime group, any omni-positive integer solution of \(R_xS\) is in general an omni-positive integer solution either of \(S\) or of \(\DFrac{-x}{x}S\).

Proof in case of binary system.

Proof in case of ternary or ultra-ternary system.

How an exception arises when the solution of \(R_xS\), substituted in \(S\), makes \(x=0\).

Were it not for this exception, the equation following would always subsist for any variable \(x\) corresponding to a prime group, namely,
\[\Dnm S+\Dnm\left(\frac{-x}{x}\Sic{111}.S\right)=\Dnm R\Sic{112}S.\]

The number of omni-positive solutions of system \(S(x,\penalty300  y,\penalty300  z,\penalty300  \ldots v)\), subject to the condition \(x>k\), is the denumerant of
\[S\{(x+k)\Sic{113}, y, z, \ldots v\}.\]

Thus, if \(x>0\), for \(x\) we must substitute \(1+x\). Hence the true equation which connects the denumerants referred to \emph{without} exception is
\[\Dnm S+\Dnm\DFrac{-1-x}{x}(S)=\Dnm R_xS;\]
or, if we please,
\[=\Dnm R_x\DFrac{-1-x}{x}S.\]

In future I shall denote
\[\begin{gathered} -x-1\text{ by }\bar{x}, \\ -y-1\text{ by }\bar{y}, \end{gathered}\]
and so on.

We may therefore write
\[\Dnm S=\Dnm R_x\DFrac{\bar{x}}{x}S-\Dnm\left(\DFrac{\bar{x}}{x}.S\right).\]

Now let the \(y\) group be also a prime group; we shall have
\[D\Sic{114}\DFrac{\bar{x}}{x}S=S\Sic{115}\Dnm R_y\left(\DFrac{\bar{x}}{x}\DFrac{\bar{y}}{y}S\right)-\Dnm\left(\DFrac{\bar{x}}{x}\DFrac{\bar{y}}{y}S\right);\]
therefore
\[\Dnm S=\Dnm R_x\DFrac{\bar{x}}{x}S-\Dnm R_y\left(\DFrac{\bar{x}}{x}\DFrac{\bar{y}}{y}S\right)+\Dnm\left(\DFrac{\bar{x}}{x}\DFrac{\bar{y}}{y}S\right);\] \NFolio{S2}{140}and so, if the \(z\) group be a prime group,
\[\Dnm S=\Dnm R_x\DFrac{\bar{x}}{x}S-\Dnm R_y\left(\DFrac{\bar{x}}{x}\DFrac{\bar{y}}{y}S\right)+\Dnm\left(R_z\frac{\bar{x}}{x}\frac{\bar{y}}{y}\frac{\bar{z}}{z}\Sic{116}S\right)-\Dnm\left(\frac{\bar{x}}{x}\frac{\bar{y}}{y}\frac{\bar{z}}{z}\Sic{117}S\right),\]
and so on to any extent.

\Head{\emph{Extensions of this Equation to Systems of Equations of a Higher Order than the first indicated.}}
This I call the process of eduction. The question\Sic{118} above indicated is always \emph{true}, amounting in fact to the assertion of identity as regards the \emph{solutions} themselves (not merely their number) of the systems on one side of the equation and those on the other. But, although true, it will be \emph{nugatory} if any of the systems become indefinite, for then in general their denumerants will be infinite in magnitude.

The above equation applies to systems of any order. Its application will be first studied in respect to binary systems.

By continuing the process of eduction through a sufficient number of steps, we shall find that the equation \(R_t\left(\DFrac{\bar{x}}{x}\DFrac{\bar{y}}{y}\ldots\DFrac{\bar{z}}{z}\DFrac{\bar{t}}{t}\right)S\) will become at length \emph{incongruous.} Its denumerant will then vanish.

When this is the case, \emph{a fortiori}, the denumerant of the system \(\DFrac{\bar{x}}{x}\DFrac{\bar{y}}{y}\ldots\DFrac{\bar{z}}{z}\Sic{119}\) will vanish. And thus the series is brought to a close, and the denumerant of \(S\) expressed entirely in terms of \emph{simple} denumerants.

\Head{FOURTH LECTURE\Fn{Delivered at King's College, London, on June 20th, 1859.}.}
\Head{\textsc{Theory of Eduction} (\emph{continued}).}
Process of eduction exemplified. Suppose the system \(S(x,\penalty300  y,\penalty300  z,\penalty300  t)\); then
\[\Dnm S=\Dnm R_xS-\Dnm\DFrac{\bar{x}}{x}R_yS+\Dnm\DFrac{\bar{y}}{y}.\DFrac{\bar{x}}{x}R_zS-\Dnm\DFrac{\bar{z}}{z}.\DFrac{\bar{y}}{y}.\DFrac{\bar{x}}{x}R_tS+\Dnm\left(\DFrac{\bar{t}}{t}.\DFrac{\bar{z}}{z}.\DFrac{\bar{y}}{y}.\DFrac{\bar{x}}{x}\right)S;\]
but, if \(S\) is definite positive, \(\DFrac{\bar{t}}{t}.\DFrac{\bar{z}}{z}.\DFrac{\bar{y}}{y}.\DFrac{\bar{x}}{x}S\) is definite negative. Hence its denumerant is zero, and
\[\Dnm S=\Dnm R_xS-\Dnm\DFrac{\bar{x}}{x}R_yS+\Dnm\DFrac{\bar{y}}{y}\DFrac{\bar{x}}{x}R_zS-\Dnm\DFrac{\bar{z}}{z}\DFrac{\bar{y}}{y}\DFrac{\bar{x}}{x}R_tS.\]

The same equation will subsist if \(S\) be definite neuter, but not if \(S\) be definite negative or indefinite.

\NFolio{S2}{141}It is not necessary in general that \emph{all} the coefficient groups should be prime groups, or \emph{all} of them distinct from one another. Great importance of this observation.

Depression of order of denumerants by one degree.

Depression by several degrees:---(1) By successive eductions. (2) By one compound eduction.

Observe that successive eduction can only finally conduct to equations which are simple resultants of the original system, being resultants of its resultants.

Allusion to fundamental theorem for depression by two degrees, namely---
\[\Dnm R_{x.y}.S=\Dnm S+\Dnm.\DFrac{\bar{x}}{x}S+\Dnm.\DFrac{\bar{y}}{y}S+\Dnm.\DFrac{\bar{x}}{x}.\DFrac{\bar{y}}{y}S.\]

This equation is subject to the condition that the minor determinants of the matrix formed by the \(x\) and \(y\) coefficient groups conjoined shall form a prime group.

Observe the singular symbolical equations---
\[R_x=-\DFrac{1}{x},\quad R_{x,y}=R_x.R_y=\DFrac{1}{x}\times\DFrac{1}{y}.\]

Notice that the lemma at p. \EdPage{\Pp{S2-139}{139}} is true for systems of any order.

Problem of normal sequences stated. Its geometrical solution by means of the perspective to the cluster, (if a plane cluster) upon a line, (if a solid cluster) upon a plane, or (if a hypersolid cluster) upon a space.

\Head{\emph{Binary Systems.}}
Geometrical representation of the successive systems
\[S.\Sic{120}\DFrac{\bar{x}}{x}S,\quad \DFrac{\bar{y}}{y}\DFrac{\bar{x}}{x}S, \text{ \&c.}\]
in which \(S\) is supposed to be definite and positive. (See figure.)

\FigLine{\Fig{S2_141a}{}\hfil\hfil\Fig{S2_141b}{}}
\emph{Reversal} of successive points in cluster, accompanied with parallel motion of primary.

\NFolio{S2}{142}The systems \(\frac{\bar{x}}{x}.S\), \(\frac{\bar{y}}{y}\frac{\bar{x}}{x}.S\), \&c. may be regarded as successive deformations of \(S\), and then we may say the system, as it undergoes deformation, tends more and more to lose its positive character, until at length it becomes \emph{neutral}, and immediately after changes into and continues \emph{negative.}

The deformation may be commenced from either side. There are thus two courses of deformation.

If the primary were stationary, the deformed system in either course would become neuter after as many deformations as there are rays in \(S\) outside the beam, on that side of it from which the deformation proceeds.

The effect of the motion of the primary is to \emph{accelerate} the tendency of the deformed system to become neuter.

If the primary be moved along the beam to a sufficient distance from the origin, the effect of such tendency will become at length insensible for such and for all greater distances.

The number of deformations in either course which may take place before the primary ray becomes denuded gives the number of terms in the development (by the eduction process) corresponding to that course.

When the primary is sufficiently remote, the sum of these numbers corresponding to the two courses of deformation will be the number of rays, that is, the number of variables in the system.

On account of the motion of the primary, the united sum may be \emph{less} than this number; it cannot be greater.

\emph{Corollary.} If all the groups are prime groups, the denumerant of a binary system may be expressed by a number of simple denumerants, \emph{not greater} than half the number of variables in the system.

The question of partitions, given in number and species, is expressed by a binary system satisfying these conditions.

\emph{Example.} To find the number of ways in which \(n\) can be made up of \(r\) values each limited to be either 1, 2, 3, or 4. This requires the denumeration of the system
\[\begin{aligned} x+2y+3z+4t&=n, \\ x+y+z+t&=r. \end{aligned}\]

The \emph{skew-matrix} of elimination becomes
\[\begin{array}{cccc|c} x & y & z & t & \\ \hline 0 & 1 & 2 & 3 & n-r \\ -1 & 0 & 1 & 2 & n-2r \\ -2 & -1 & 0 & 1 & n-3r \\ -3 & -2 & -1 & 0 & n-4r. \end{array}\]

\NFolio{S2}{143}If \(n<r\), the system is neuter, and the number required is 0.

If \(n>r\) but \(<2r\), the number required is the connumerant \(\frac{n-r;}{1, 2, 3;}\) which is the same in value as the sum of the three complementary connumerants.

If \(n>2r<3r\), the number required is the sum of the connumerants
\[\frac{n-r;}{1, 2, 3;}+\frac{n-2r;}{-1, 1, 2;},\text{ or, if we please, }\frac{4r-n;}{1, 2, 3;}+\frac{3r-n;}{-1, 1, 2;}.\]

If \(n>3r\) but \(<4r\), the number required is \(\frac{4r-n;}{1, 2, 3;}\), which is the same in value as the sum of the three complementary denumerants.

If \(n>4r\), the system is again neuter, and its denumerant is zero.

By aid of the above expressions we may give the general analytical representation of the number of partitions of the kind proposed.

These expressions, it will be observed, are discontinuous, the particular one to be employed depending on the comparative values of \(n\) and \(r\). It may be shown, however, that they, as it were, melt or modulate into one another, so\Sic{121} not only at the mere limiting values of \(n\), which separate the several formulæ, but also for a short distance beyond these limits, either of the conterminous expressions may be used indifferently.

The proof of this depends upon the proposition that the coefficient of \(t^n\) in the \emph{ascending} expansion of
\[\frac{1}{(1-t^a)(1-t^b)(1-t^c)\ldots(1-t^k)}\]
treated \emph{as a function of \(n\)} remains fixed at zero, when \(n\) is made to become any negative number whose absolute value is inferior to
\[a+b+c+\ldots+k.\]

The truth of this proposition follows immediately from a theorem of Mr Cayley relating to the development of any rational fraction \(\frac{1}{\phi t}\) in its two forms. If \(\theta(n)\) is the fractional value of the coefficient of \(t^n\) in the positive, and \(\pi(n)\) the fractional value of the coefficient of \(t^n\) in the negative, expansion of \(\frac{1}{\phi t}\), \(\theta(n)\pm\pi(n)=0\), the sign \(+\) or \(-\) being employed according as the degree of the rational function \(\pi\Sic{122} t\) is an odd or an even number.

If the coefficient groups be arranged in natural order, the transformed systems will throughout remain definite.

The natural order for binary systems is indicated by the order in either direction in which the rays of the cluster succeed each other.

If the coefficients are all positive, this order will correspond with the order in which the variables must succeed each other, so that the ratios in \NFolio{S2}{144}each group of the coefficient out of one given equation with the corresponding coefficient out of the other may continually increase or decrease.

But, if the coefficients are positive and negative intermingled, the rule is that the determinants formed by the combination of any group with each in succession of those which follow must all bear the same sign; or, as we may express it, the algebraical sign arising from the contact of the groups, with due regard to antecedence, must be always the same.

If the system were indefinite, such a uniformity of signs could not be established by any arrangement of the groups whatever.

\emph{Example} (1):---
\[\left.\begin{aligned} x+y+z&=50 \\ x+2y+3z&=120 \end{aligned}\right\}.\text{ In this system all the groups are prime groups.}\]

\emph{First solution.}
\[\begin{array}{ccc|c} x & y & z & \\ \hline 0 & 1 & 2 & 70 \\ -1 & 0 & 1 & 20 \\ -2 & -1 & 0 & 30\Sic{123}. \end{array}\]

Observe that the coefficients form a skew-matrix.
\[\begin{aligned} &R_x.\frac{\bar{x}}{x}.S\text{ is }y+2z=70. \\ &R_y.\frac{\bar{y}}{y}.\frac{\bar{x}}{x}.S\text{ is }(x+1)+z=20,\text{ or }x+z=19. \\ &R_z.\frac{\bar{z}}{z}.\frac{\bar{y}}{y}.\frac{\bar{x}}{x}.S\text{ is }2(x+1)+(y+1)=-30,\text{ or }2x+y=-33. \end{aligned}\]

The desired denumerant will be \(\frac{70;}{1, 2;}-\frac{19;}{1, 1;}\) which is
\[36-20=16.\]

\emph{Second solution.}
\[\begin{array}{ccc|c} z & y & x & \\ \hline 0 & 1 & 2 & 30 \\ -1 & 0 & 1 & -20 \\ -2 & -1 & 0 & -70. \end{array}\]
\[\begin{aligned} &R_z.\frac{\bar{z}}{z}.S\text{ is }y+2x=30. \\ &R_y.\frac{\bar{y}}{y}.\frac{\bar{z}}{z}.S\text{ is }z+x=-21. \\ &R_x.\frac{\bar{x}}{x}.\frac{\bar{y}}{y}.\frac{\bar{z}}{z}.S\text{ is }2z+y=-73. \end{aligned}\]

\NFolio{S2}{145}The desired denumerant will therefore be \(\frac{30;}{1, 2;}=16\), as before.

Observe, that \(\Dnm S\) is the \emph{sum} of the connumerants of \(R_xS\), \(R_yS\), \(R_zS\), when these equations are written in the form in which they appear when the process of successive elimination is conducted by a uniform course of operations. This may be done in two ways, so as to give rise to two sets of equations differing from each other only in the signs. Observe, that the connumerant\Sic{124} \(L=\pm c\) is not the same as of \(-L=\mp c\); of that one of these equations, in which the constant term is negative, the connumerant being zero, but of the other the connumerant being generally different from zero.

\emph{Corollary.} The coefficient of \(t^m\tau^\mu\) in
\[\frac{1}{(1-t^a\tau^\alpha)(1-t^b\tau^\beta)(1-t^c\tau^\gamma)}\]
is the sum of the coefficients of
\[\rho^{a\mu-\alpha m}\text{ in }\frac{1}{(1\sim\rho^{a\beta-b\alpha})(1\sim\rho^{a\gamma-c\alpha})},\]
of
\[\rho^{b\mu-\beta m}\text{ in }\frac{1}{(1\sim\rho^{b\alpha-a\beta})(1\sim\rho^{b\gamma-c\beta})},\]
and of
\[\rho^{c\mu-\gamma m}\text{ in }\frac{1}{(1\sim\rho^{c\alpha-a\gamma})(1\sim\rho^{c\beta-b\gamma})},\]
subject to the interpretation that the preceding fractions are to be expanded all in terms of ascending, or all in terms of descending, powers of \(\rho\), \emph{provided} that the system
\[\left.\begin{aligned} ax+by+cz+dt\Sic{125}&=m \\ \alpha x+\beta y+\gamma z+\delta t\Sic{126}&=\mu \end{aligned}\right\}\]
\emph{is a definite non-negative system.}

Allusion to Mr Cayley's proof of the proposition in this form. The proposition is, of course, general, that the denumerant of a definite binary system with \(r\) variables, in which the groups are all prime groups, admits of a double mode of representation as the sum of the connumerants of its principal derivatives. In the one mode of representation, only a certain number, at \emph{utmost}, of these connumerants, say \(p\), can differ from zero; in the other mode, only a certain number, at utmost, say \(q\), can differ from zero; and, as we shall have \(p+q=r\), these two modes of representation may be termed complementary to each other.

The denumerant of the system
\[\left.\begin{aligned} ax+by+cz+\ldots+dt&=m \\ x+y+z+\ldots+t&=\mu \end{aligned}\right\}\]
may therefore be represented in two modes as the sum of simple denumerants.

This is the system the denumeration of which constitutes the problem of the resolution of integers into parts given in number and species. See Euler's \emph{Second Memoir on Partitions.}

\NFolio{S2}{146}The theorem of eduction may be put under the following form:---
\[\Dnm S=\Dnm R_x\frac{\bar{x}}{x}S-\Dnm R_y\frac{\bar{y}}{y}\frac{\bar{x}}{x}S+\Dnm R_z\frac{\bar{z}}{z}\frac{\bar{y}}{y}\frac{\bar{x}}{x}S\mp\text{\&c.},\]
provided that \(S\) is a definite system in which the groups of coefficients appertaining to the several variables, or at least to so many of them as are included between \(x\) and the last of them which appears as a suffix in a non-zero term of the above expression, are all distinct prime groups.

\emph{2nd Example}:---
\[\left.\begin{aligned} x+y+z&=10 \\ x+2y+3z&=40 \end{aligned}\right\}.\]
\[\begin{array}{ccc|c} x & y & z & \\ \hline 0 & 1 & 2 & 30 \\ -1 & 0 & 1 & 20 \\ -2 & -1 & 0 & 10 \end{array}\quad\begin{array}{c|ccc} & x & y & z \\ \hline -10 & 2 & 1 & 0 \\ -20 & 1 & 0 & -1 \\ -30 & 0 & -1 & -2. \end{array}\]

The solution corresponding to the right-hand matrix is evidently 0, the system in fact being neuter. The left-hand matrix gives the solution---
\[\begin{aligned} &\frac{30;}{1, 2;}+\frac{20;}{-1, 1;}+\frac{10;}{-2, -1;} \\ &=\frac{30;}{1, 2;}-\frac{19;}{1, 1;}+\frac{7;}{2, 1;} \\ &=16-20+4=0,\text{ as before.} \end{aligned}\]

Illustrate effect of taking the variables in abnormal order.

\emph{3rd Example}:---
\[\begin{aligned} 2x+5y+2z-t&=m, \\ x+y-2z-2t&=m, \end{aligned}\]
the system will also be neuter, and we shall have
\[\frac{m;}{6, 9, 3;}+\frac{2m;}{-3, 6, 3;}+\frac{4m;}{-9, -12, 3;}+\frac{m;}{-3, -6, -3;}=0,\]
or
\[\frac{m;}{3, 6, 9;}-\frac{2m-3;}{3, 3, 6;}+\frac{4m-21}{3, 9, 12;}\Sic{127}-\frac{m-12}{3, 3, 6;}\Sic{128}=0.\]

Allusion to importance and fertility of theory of neuter systems.

Example of a denumeration of a binary system containing unprime groups:---
\[\begin{aligned} x+y+4z+3t&=m, \\ 3x+2y+6z+3t&=n, \end{aligned}\]
\(\frac{m}{n}\) being supposed to be intermediate between \(\frac{1}{2}\) and \(\frac{2}{3}\). The denumerant will be
\[\frac{3m-n;}{1, 6, 6;}-\frac{2m-n;}{-1; 2; 3;}\Sic{129}\Sic{130}.\]

Cæsura (definition of, and how determined), accidental and universal, distinguished.

\NFolio{S2}{147}\Head{FIFTH LECTURE\Fn{Delivered at King's College, London, June, 1859.}.}
\Head{\textsc{Eduction and Reduction.}}
The cæsura for equation-systems generally falls after that coefficient group subsequent to the introduction of which, in the eduction process, the depressed systems whose denumerants are to be taken \emph{must} cease to be positive, so that they may be neglected. It is determined for binary systems by the relation of the ratios of the terms in the coefficient groups to that of the terms in the constant group; the determinant formed by the apposition of the constant group with any group on one side of the cæsura being positive, on the other side negative.

The point after which the terms in an eduction process can be neglected \emph{may} (if the constant terms are sufficiently small) be attained before the cæsura is reached. Such a point may be termed a turning-point, or pause. There may thus (in the case of binary systems) be two turning-points or pauses on each side of the cæsura corresponding to the two courses of eduction, but either or both of them may, and in general will, coincide with the cæsura.

For greater simplicity, we may suppose the constant terms given in ratio only, and not in magnitude, so as to obviate the necessity of paying any attention to the accidental pauses as distinguishable from the cæsura. The cases where they are so distinguishable are always exceedingly limited in number. Their existence arises solely from the fact of the introduction of \(-x-1\), \(-y-1\), \&c., and not \(-x\), \(-y\), \&c., in lieu of \(x\), \(y\), in applying the method of eduction.

A \emph{per-reducible} binary system is one in which \emph{all} the coefficient groups are \emph{prime} groups \emph{distinct} from each other.

Being prime and distinct, none of them can be in syzygy. Such a system admits of a double process of eduction, giving rise in general to two distinct forms of solution. But it may happen, in some very special cases, that these two solutions are identical in form as well as in value.

\emph{Example.} The system
\[\left.\begin{aligned} x+3y+7z+9t&=5i \\ x+2y+4z+5t&=3i \end{aligned}\right\}\]
gives rise to the bordered matrix
\[\begin{array}{cccc|c} 0 & 1 & 3 & 4 & 2i \\ -1 & 0 & 2 & 3 & i \\ -3 & -2 & 0 & 1 & -i \\ -4 & -3 & -1 & 0 & -2i \\ \hline -2i & -i & i & 2i. & \end{array}\]

\NFolio{S2}{148}Here each solution is the same, namely, \(\frac{2i;}{1, 3, 4;}+\frac{i;}{-1, 2, 3;}\), meaning
\[\frac{2i;}{1, 3, 4;}-\frac{i-1;}{1, 2, 3}\Sic{131}.\]

But, if the constant terms in the above system were \(11i\) and \(7i\) respectively, the bordered matrix would be
\[\begin{array}{|cccc|c} \hline 0 & 1 & 3 & 4 & 4i \\ -1 & 0 & 2 & 3 & i \\ -3 & -2 & 0 & 1 & -5i \\ -4 & -3 & -1 & 0 & -8i \\ \hline -4i & -i & 5i & 8i & \end{array}\]
giving rise to the two equal sums of connumerants,
\[\frac{4i;}{1, 3, 4;}+\frac{i;}{-1, 2, 3;}\text{ and }\frac{8i;}{1, 3, 4;}+\frac{5i;}{-1, 2, 3;}.\]

In this example the matrix happens to be \emph{persymmetrical}, which is the reason of the denumeratives\Sic{132} being the same in each solution.

This is avoided in the example below of the system
\[\left.\begin{aligned} x+2y+z+t&=7i \\ x+3y+2z+4t&=12i \end{aligned}\right\},\]
for which the bordered matrix is
\[\begin{array}{cccc|c} 0 & 1 & 1 & 3 & 5i \\ -1 & 0 & 1 & 5 & 3i \\ -1 & -1 & 0 & 2 & -2i \\ -3 & -5 & -2 & 0 & -16i \\ \hline -5i & -3i & 2i & 16i & \end{array}\]
giving rise to the two equivalent solutions
\[\frac{5i;}{1, 1, 3;}+\frac{3i;}{-1, 1, 5;}\text{ and }\frac{16i;}{2, 5, 3;}+\frac{2i;}{-2, 1, 1;},\]
meaning
\[\frac{5i;}{1, 1, 3;}-\frac{3i-1;}{1, 1, 5;}\text{ and }\frac{16i;}{2, 3, 5;}-\frac{2i-2;}{1, 1, 2;}.\]

A \emph{simply-reducible} system is one for which the coefficient groups are prime and distinct on \emph{one} side of the cæsura only.

\emph{Example}:---
\[\left.\begin{aligned} x+2y&=4m \\ x+4y&=5m \end{aligned}\right\}.\]

The eduction from the \(x\) side gives rise to the equation of \(2y=m\), of which the denumerant is \(\frac{m;}{2;}\). This is the true solution, whereas the eduction \NFolio{S2}{149}from the \(y\) side gives rise to the denumerant of \(2x=6m\), that is, 1, which is a false solution, owing to the group (2, 4) being a non-prime group.

If in a binary system the groups, which are either non-prime or repeated, or non-prime and repeated, represent ratios (between quantities given in algebraical sign) which are all less or all greater than the corresponding ratio of the constant terms, the system is still depressible by eduction commenced from that side of the system on which the groups of the kind mentioned do not fall.

\emph{Corollary.} A single non-prime group, or a single sequence of any number of identical groups, can in no case hinder a binary system from being soluble by eduction.

The above remark is true also \emph{à fortiori} for ultra-binary systems.

It should be noticed that \(\left.\begin{aligned} &a \\ &0 \end{aligned}\right\}\) is a non-prime group unless \(a=\pm 1\). (For non-prime we may in future use the term composite.)

\emph{Example}:---
\[\left.\begin{aligned} 3x+2y+z+t&=i \\ 2z+3t&=i \end{aligned}\right\}.\]

Here the coefficient groups of \(x\) and \(y\) are both of them composite; but, the cæsura falling between \(y\) and \(z\), the denumerant required will be the sum of the connumerants of the two resultants in respect to \(t\) and \(z\), that is,
\[\frac{2i;}{1, 6, 9;}+\frac{i;}{-1, 4, 6;},\]
meaning
\[\frac{2i;}{1, 6, 9;}-\frac{i-1;}{1, 4, 6;}.\]

If a system is affected with composite or repeated groups on \emph{each} side of the cæsura, its denumeration may be made to depend on systems where such groups exist on only one side of their respective cæsuras\Fn{In certain special cases the composite groups may be reduced in number by substituting a connective of the equations in lieu of one of them, as in the example \[\left.\begin{aligned} 10t-7z-8y&=5i \\ 9z+2y&=7i \end{aligned}\right\},\] which is apparently irreducible, but which, put under the equivalent form \[\left.\begin{aligned} 10t-7z-8y&=5i \\ 15t-6z-11y&=11i \end{aligned}\right\},\] becomes simply-reducible.}.

\emph{Example}:---
\[\left.\begin{aligned} 10x+2y+3z&=5i \\ 15x+4y+9z&=11i \end{aligned}\right\},\text{ which call }S.\]

If we form a ternary system as follows:---
\[\left.\begin{aligned} 10x+2y+3z&=5i \\ 15x+4y+9z&=11i \\ px+qy+rz-t&=-m \end{aligned}\right\},\text{ which call }S',\] \NFolio{S2}{150}where \(p\), \(q\), \(r\), \(m\) are any positive integers whatever, it is apparent that the omni-positive solutions of \(S'\) may be found from the omni-positive solutions of \(S\), and to each of the latter will correspond one, and only one, of the former. Hence the denumerant of \(S\) is the same as the denumerant of \(S'\), and, if \(p\), \(q\), \(r\) are so chosen that 10, 15, \(p\); 2, 4, \(q\); 3, 9, \(r\) are all prime groups, \(\Dnm S'\), and therefore \(\Dnm S\), may be made to depend on the denumerants of a certain set of new binary systems obtained by the eduction of \(S'\). Thus let \(p=1\), \(q=1\), \(r=1\), \(m=0\), so that the auxiliary equation becomes
\[x+y+z-t=0.\]

\(R_xS'\) may be represented by
\[\left.\begin{aligned} 10t-8y-7z&=5i \\ 15t-11y-6z&=11i \end{aligned}\right\},\]

\(R_yS'\) by
\[\left.\begin{aligned} 2t+8x+z&=5i \\ 4t+11x+5z&=11i \end{aligned}\right\},\]

\(R_zS'\) by
\[\left.\begin{aligned} 3t+7x-y&=5i \\ 9t+6x-5y&=11i \end{aligned}\right\},\]

\(R_tS'\) by
\[\left.\begin{aligned} 10x+2y+3z&=5i \\ 15x+4y+9z&=11i \end{aligned}\right\},\text{ being the original system }S.\]

It will be seen therefore that
\[R_xS';\quad \DFrac{\bar{x}}{x}R_yS';\quad \DFrac{\bar{y}}{y}.\DFrac{\bar{x}}{x}R_zS';\text{ and }\DFrac{\bar{z}}{z}.\DFrac{\bar{y}}{y}.\DFrac{\bar{x}}{x}R_tS'\]
respectively represent the systems following:---
\[\left.\begin{aligned} 10t-8y-7z&=5i \\ 15t-11y-6z&=11i \end{aligned}\right\},\tag{1}\]
\[\left.\begin{aligned} 2t+z-8x&=5i+8 \\ 4t+5z-11x&=11i+11 \end{aligned}\right\},\tag{2}\]
\[\left.\begin{aligned} 3t+y-7x&=5i+6 \\ 9t+5y-6x&=11i+1 \end{aligned}\right\},\tag{3}\]
\[\left.\begin{aligned} -10x-2y-3z&=5i+15 \\ -15x-4y-9z&=11i+28 \end{aligned}\right\}.\tag{4}\]

All these four systems are definite: in the first of them the natural order of the groups is
\[\begin{pmatrix} 10 & -7 & -8 \\ 15 & -6 & -11 \end{pmatrix};\]
in the others the natural order is that in which they are written. The first two only will be definite-positive, the last will be definite-negative, and the \NFolio{S2}{151}last but one neuter if \(i>0\), negative if \(i=0\), and the denumerant required will be the difference between the denumerants of the two systems
\[\left.\begin{aligned} 10p-7q-8r&=5i \\ 15p-6q-11r&=11i \end{aligned}\right\},\]
\[\left.\begin{aligned} 2p+q-8r&=5i+8 \\ 4p+5q-11r&=11i+11 \end{aligned}\right\}.\]

In each of these systems there is one, but only one, of the original non-prime groups, and no new ones have been introduced.

Consequently they admit of being depressed, and the final result will be an aggregate of simple denumerants.

If we had applied to \(S'\) a different course of eduction as follows:---
\[R_zS',\quad \DFrac{\bar{z}}{z}R_yS',\quad \DFrac{\bar{z}}{z}\DFrac{\bar{y}}{y}R_xS',\quad \DFrac{\bar{z}}{z}\DFrac{\bar{y}}{y}\DFrac{\bar{x}}{x}R_tS',\]
it may easily be seen that all these systems likewise would be definite, and only the first of them definite-positive. Hence a second solution of the question will be \(\Dnm R_zS'\), that is,
\[\frac{5i, 11i;}{3, 9; 7, 6; -1, -5;},\]
which is of a depressible form, there being only one \emph{affected} group (3, 9), and may be educed into a linear function of simple denumerants.

\emph{Dispersion} process defined.

Cases which resist its application.

\emph{Theorem.} The denumeration of any equation-system whatever may be made to depend upon the denumeration of systems that shall contain no composite groups, and at most only one set of repeated groups, and which will consequently be depressible.

Proof of this theorem in case of binary systems.

Definition of meaning of \(kG\), and of \(kG\pm lG'\), where \(G\), \(G'\) represent any two coefficient groups of a system, and \(k\), \(l\) are any two integers\Fn{In a definite ternary system, where all the coefficient groups are prime groups, it may be shown that the only possible cases of syzygy are where \(F=G\) or \(F+G=H\) (\(F\), \(G\), \(H\) denoting coefficient groups of the system).}.

\emph{Lemma} 1. A system \(S\), containing the coefficient group \(G\), may be made to depend for its denumeration upon systems in each of which the coefficient groups are the same as in \(S\), except that \(kG\) takes the place of \(G\).

\emph{Lemma} 2. A system \(S\), containing the groups \(G\) and \(G'\), may be made to depend upon two systems, in one of which the coefficient groups are the same as in \(G\Sic{133}\), with the exception that \(H\) replaces \(G\), and in the other the \NFolio{S2}{152}same as in \(G\Sic{134}\), with the exception that \(H\) replaces \(G'\), where \(H\) is \(G-G'\) or \(G'-G\).

Note that, if, instead of the coefficient group \(G\) in any definite system, first any other group \(H\) and then \(-H\) be substituted, one \emph{at least} of these substitutions must leave the deformed system definite.

\emph{Lemma} 3 (\emph{Corollary to Lemma} 1). Any equation-system may be made to depend for its denumeration on equation-systems in each of which one of the equations has all its coefficients positive units.

It follows from this lemma that, if a binary equation-system is free from syzygy (that is, from equalities of ratios between the coefficients of different variables), its denumeration may be made to depend upon that of systems which [their coefficient groups being all different and of the form \((a, 1)\)] are per-reducible. But, if there be \(e\) sets of syzygies in the given system, there will be \(e\) sets of repetitions in the groups \((a, 1)\) in each of the deduced systems.

\emph{Lemma} 4. In the case immediately above supposed, the \(e\) sets of syzygetic groups in the deduced systems may be replaced by \(e\) other syzygetic sets of groups of which all but one are of the form \((a, 1)\), \((a, 1)\), \(\ldots\); \((b, 1)\), \((b, 1)\), \((b, 1)\), \(\ldots\), \&c., and that one of the form \((\sigma, 0)\); \((\sigma, 0)\); \((\sigma, 0)\), \(\ldots\).

\emph{Lemma} 5. Any system of the form last supposed may (by virtue of Lemma 2) be replaced by two, in one of which \(\pm(a-k\sigma, 1)\) takes the place of \((a, 1)\), and in the other \(\pm(a-k\sigma, 1)\) takes the place of \((\sigma, 0)\), \(k\) being so chosen that \((a-k\sigma, 1)\) is distinct from every other coefficient group associated with it in the same system.

\emph{Lemma} 6. Hence, by \emph{repeated} application of this last process of replacement, the number of syzygetic groups in the deduced systems may be continually reduced until we arrive at systems in one class of which all the groups \((\sigma, 0)\) have disappeared, and in the other class of which all the syzygetic groups except those of the form \((\sigma, 0)\) have disappeared.

\emph{Lemma} 7. Hence, so long as \(e\) is greater than 1, the deduced systems will eventually none of them contain more than \((e-1)\) sets of groups in syzygy, and thus we must eventually arrive at systems in none of which will be found more than a single set of groups in syzygy, which may be taken indifferently of the form \((a, 1)\) or \((a, 0)\).

Consequently the denumeration of every binary system, if free of syzygies, may be made to depend on the denumeration of per-reducible systems; and, if not free of syzygies, on the denumeration of simply reducible systems.

A similar demonstration may be extended to systems of a higher order than the second. Consequently every denumerant of an order higher than the first may be made to depend on denumerants of a lower order, and eventually upon simple denumerants.

\NFolio{S2}{153}\Head{\emph{Examples of Reduction of Persyzygetic Systems.}}
Let the given system \(S\) be
\[\left.\begin{aligned} x+y&=m \\ z+t&=n \end{aligned}\right\},\]
and suppose \(m\) not less than \(n\). Making
\[x+z-u=0,\]
we obtain the systems
\[\left.\begin{aligned} u+y-z&=m \\ z+t&=n \end{aligned}\right\},\]
which is \(R_xS'\), say \(T\); and
\[\left.\begin{aligned} u+t+x&=(n-1) \\ x+y&=m \end{aligned}\right\},\]
which is \(\DFrac{\bar{x}}{x}R_zS'\), say \(U\).

Since \(\DFrac{\bar{x}}{x}\DFrac{\bar{z}}{z}S'\) contains the equation
\[-x-z-n\Sic{135}=2,\]
the eduction is complete, and the required denumerant \(=\Dnm T-\Dnm U\).

\(T\) arranged in natural order becomes
\[\begin{aligned} z+t&=n, \\ -z+u+y&=m, \end{aligned}\]
the cæsura falling between \(t\) and \(u\). Accordingly we obtain
\[\begin{aligned} \Dnm T&=\frac{n+m;}{1, 1, 1;}+\frac{m;}{-1, 1, 1;}=\frac{n+m;}{1, 1, 1;}-\frac{m-1;}{1, 1, 1;} \\ &=\frac{(n+m+1)(n+m+2)}{2}-\frac{m(m+1)}{2}. \end{aligned}\]

In like manner
\[\Dnm U=\frac{n-1;}{1, 1, 1;}-\frac{n-1-m;}{-1, 1, 1;}\Sic{136}=\frac{n-1;}{1, 1, 1;}=\frac{n(n+1)}{2},\]
for \(n-1-m\) is negative. And we have
\[\begin{aligned} \Dnm S&=\frac{(n+m+1)(n+m+2)}{2}-\frac{m(m+1)}{2}-\frac{n(n+1)}{2} \\ &=\frac{2nm+2m+2n+2}{2}=(m+1)(n+1), \end{aligned}\]
which is evidently the correct answer, being the product of the denumerants of the two given equations taken independently.

\NFolio{S2}{154}\emph{Second Example}:---
\[\left.\begin{aligned} x+y+\theta&=m \\ \theta+z+t&=n \end{aligned}\right\}.\]

By the same method as above, we obtain
\[\Dnm S=\Dnm T-\Dnm U,\]
where \(T\) is
\[\left.\begin{aligned} z+t+\theta&=n \\ -z+\theta+u+y&=m \end{aligned}\right\},\]
and \(U\) is
\[\left.\begin{aligned} u+t+\theta+x&=n-1 \\ \theta+x+y&=m \end{aligned}\right\},\]
the cæsura in \(T\) falling between \(\theta\) and \(u\), and in \(U\) between \(x\) and \(y\). Hence
\[\Dnm T=\frac{m+n;}{1, 1, 1, 1;}\Sic{137}-\frac{m-1;}{1, 1, 1, 1;}+\frac{m-n-3;}{2, 1, 1, 1;},\]
and
\[\Dnm U=\frac{n-1;}{1, 1, 1, 1;}.\]
Thus
\[\Dnm S=\frac{m+n;}{1, 1, 1, 1;}\Sic{138}+\frac{m-n-3;}{1, 1, 1, 1;}\Sic{139}-\frac{m-1;}{1, 1, 1, 1;}-\frac{n-1;}{1, 1, 1, 1;}\FnM{en25}.\]\FnT{en25}{The value of this expression will evidently be the sum \[(m+1)(n+1)+mn+(m-1)(n-1)+\text{\&c.}+(m-n+1),\] which is \[\left(m+1-\frac{n}{3}\right)\frac{(n+1)(n+2)}{2}.\]}

Example of a composite group and a syzygy falling on opposite sides of the cæsura. \emph{Problem}:---To express the residue of \(q\) in respect to \(p\) as a linear function of simple denumerants.

If we call \(x\) the required residue, we have
\[x+py=q,\quad x<p,\]
or
\[\begin{aligned} x+py&=q, \\ x+z&=p-1. \end{aligned}\]
Hence the required residue is the denumerant of the system
\[\begin{aligned} py+t+u&=q-1, \\ t+u+z&=p-2, \end{aligned}\]
in which the coefficient groups are in natural sequence.

In its present form the system is irreducible, because the cæsura falls between \(y\) and \(t\) (observe that \(p\), 0 is a non-prime group); but, by the method above given, the denumerant of this system, by virtue of the subsidiary equation
\[y+t=v,\]
becomes the difference between the denumerants of
\[\left.\begin{aligned} (1-p)t+u+pv&=q-1 \\ t+z+u&=p-2 \end{aligned}\right\}\] \NFolio{S2}{155}and of
\[\left.\begin{aligned} (1-p)y+v+u+t\Sic{140}&=(q-1)+(p-1)=q+p-2 \\ y+z+u+t\Sic{141}&=(p-2)-1=p-3 \end{aligned}\right\}.\]

The second system is neuter, for all the coefficient groups put in apposition with the constant group give determinants with negative values.

Hence the required expression is simply the denumerant of the first system, in which the cæsura falls between \(u\) and \(v\). \((p, 0)\) being a composite group, the eduction must be commenced from the \(t\) side, and accordingly we obtain the series
\[\begin{aligned} &\frac{(q-1)+(p-1)(p-2);}{(p-1), p, p;}+\frac{(q-1);}{-(p-1), 1, p;}+\frac{q-p+1;}{-p, -1, p;} \\ &=\frac{p^2-3p+q+1;}{p-1, p, p;}-\frac{q-p;}{1, p-1, p;}+\frac{q-2p;}{1, p, p;} \end{aligned}\]
as the expression required for the residue of \(q\) in respect to \(p\).

\Head{SIXTH LECTURE\Fn{Delivered at King's College, London, July 4th, 1859.}.}
\Head{\textsc{Simple Partition.}}
\emph{Resolution} of an integer into a defined number of parts.

With or without repetition. \(\frac{n-r;}{1, 2, 3, \ldots r;}\) expresses the \(r\)-ary partibility of \(n\) when repetitions are allowed; \(\frac{n-r\frac{r+1}{2};}{1, 2, 3, \ldots r;}\) the same when repetitions are excluded.

\emph{Example}: \(n=7\), \(r=3\).

Proof of the above formulæ by Ferrers' method.

When \(n\) is great compared with \(r\), these two functions approach to a ratio of equality.

The generating function for partitions without repetition.

\emph{Indefinite} resolution of numbers with and without repetition.

Generating functions for both these kinds of indefinite resolutions.

Euler's \emph{Series Mirabilis}, and its application.

Remark on indefinite \emph{partition} with the elements 1, 2, 4, 8, \&c.

Partition or composition. Partible number. Elements.

\NFolio{S2}{156}Construction of equation-system whose denumerant is the number of compositions of \(n\) with unrepeated elements.

The negation of the \emph{possibility} (for integers) of the equation \(x^i+y^i=z^i\) capable of being transformed into the affirmation of an analytical \emph{identity} by the method of partitions.

Resolution of integers into a given number of parts, how treated by Sir John Herschel and others.

Formula of reduction \(\frac{n;}{1, 2, \ldots k;}=\frac{n-k;}{1, 2, \ldots k;}+\frac{n-k;}{1, 2, \ldots (k-1);}\).

\emph{Objections to this method}:---(1) As inductive instead of direct (besides being limited to a mere special case of partition). (2) As excessively prolix and unmanageable. (3) As leading to an amorphous result.

Mr Cayley's improved method. The true form of representation.

The lecturer's discovery of the general analytical solution.

The provisional method superseded.

\Head{\emph{Fundamental Theorem in Simple Partition.}}
\emph{Axiom}:---
\[\frac{n;}{a, b, c\ldots l;}=\frac{1}{abc\ldots l}\Sigma H_n(\alpha, \beta, \gamma, \ldots \lambda),\]
where \(H_n(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \ldots \lambda)\) indicates the sum of the homogeneous powers and products of \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) \(\lambda\) of the \(n\)th degree, and \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) \(\lambda\) are respectively roots of
\[x^a=1, y^b=1, z^c=1, \ldots u^l=1.\]

\emph{Example}:---
\[\frac{7;}{2, 3;}=\frac{1}{6}\Sigma(\rho^7+\rho^6\sigma+\ldots+\sigma^7),\]
where \(\Sigma\) includes six sums corresponding to the following six systems of values \(\rho\), \(\sigma\); namely,
\[1, 1;\quad -1, 1;\quad 1, \rho;\quad -1, \rho;\quad 1, \rho^2;\quad -1, \rho^2,\]
\(\rho\) meaning a root of
\[\rho^2+\rho+1=0.\]

In general,
\[\begin{aligned} H_n(p, q)&=\frac{p^{n+1}}{p-q}+\frac{q^{n+1}}{q-p}, \\ H_n(p, q, r)&=\frac{p^{n+2}}{(p-q)(p-r)}+\frac{q^{n+2}}{(q-p)(q-r)}+\frac{r^{n+2}}{(r-p)(r-q)}, \\ H_n(p, q, r, s)&=\frac{p^{n+3}}{(p-q)(p-r)(p-s)}+\text{\&c.}+\text{\&c.}+\text{\&c.} \end{aligned}\]

\NFolio{S2}{157}In applying this formula to the preceding axiom, several or all of the quantities \(p\), \(q\), \(r\), \&c., will become equal \emph{inter se}, because the equations \(a^\alpha=1\), \(b^\beta=1\), \(c^\gamma=1\), \(\ldots\) have the root unity in common, and will have other roots in common unless \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) are all prime to each other.

The value of
\[\Sigma\frac{\phi p_1}{(p_1-p_2)(p_1-p_3)\ldots(p_1-p_{e+1})},\]
when
\[p_1=p_2=\ldots p_{e+1},\]
is
\[\frac{1}{1.2.3\ldots e}\left(\frac{d}{dp}\right)^e\phi p.\]

Every distinct root of \(x^m=1\), where \(m\) is the least common multiple of \(a\), \(b\), \(c\), \(\ldots\) \(l\), furnishes a distinct expression to the sum and gives rise to a separate term, in the complete analytical expression for \(\frac{n;}{a, b, c, \ldots l;}\). Such a term is called a wave. Reason for this name.

There are as many waves as distinct factors in \(a\), \(b\), \(c\), \(\ldots\) \(l\); every such factor as \(q\) giving rise to a term \(W_q\).

If \(a\), \(b\), \(c\), \(\ldots\) \(l\) become the series of natural numbers 1, 2, 3, \(\ldots\) \(r\), the number of waves is \(r\).

The value of \(W_q\) for \(\frac{n;}{a, b, c, \ldots l;}\) is the coefficient of \(\frac{1}{t}\) in
\[\frac{1}{abc\ldots l}\Sic{142}\Sigma\frac{(\rho e^t)^n}{[1-(\rho e^t)^{-a}][1-(\rho e^t)^{-b}]\ldots[1-(\rho e^t)^{-l}]},\]
where \(\rho\) is a \emph{primitive} root of \(\rho^q=1\), that is, a root not belonging to \(\rho^{q/i}=1\).

The only cases where the quantity under the sign of summation reduces to a single term is when \(q=1\), for which case \(\rho=1\), and when \(q=2\), for which case \(\rho=-1\).

\(W_1\) considered. It is non-periodic. It is the coefficient of \(t^n\) in the development of \(\frac{\phi(t)}{(1-t)^?}\Sic{143}\), when the Eulerian function
\[\frac{1}{(1-t^a)(1-t^b)\ldots(1-t^l)}\]
is supposed capable of being represented under the form
\[\frac{\phi t}{(1-t)^?}\Sic{144}+\frac{\psi t}{\frac{1-t^a}{1-t}\frac{1-t^b}{1-t}\ldots\frac{1-t^l}{1-t}}.\]
It is also the \emph{mean} of the \(m\) algebraical forms, \(m\) being the least common \NFolio{S2}{158}multiple of \(a\), \(b\), \(c\), \(\ldots\) \(l\), which represent \(\frac{n;}{a, b, c, \ldots l;}\) when \(n\) is made to go through the \(m\) forms
\[\frac{km;}{a, b, c, \ldots l;},\quad \frac{km+1;}{a, b, c, \ldots l;}, \ldots \frac{km+(m-1);}{a, b, c, \ldots l;}.\]
It is therefore the mean value of \(\frac{n;}{a, b, c, \ldots l;}\).

\(W_2\) is \((-)^nB\), where \(B\) is the coefficient of \(\frac{1}{t}\) in
\[\frac{1}{abc\ldots kl}\Sic{145}\frac{1}{(1-e^{-at})(1-e^{-bt})\ldots(1+e^{-kt})(1+e^{-lt})}\Sic{146},\]
\(a\), \(b\), \(\ldots\) being the odd, and \(\ldots\) \(k\), \(l\) the even\Sic{147}, integers among \(a\), \(b\), \(c\), \(\ldots\) \(k\), \(l\).

If the first wave is \(A\), \(A+B\) will be the mean of \(\frac{n;}{a, b, c, \ldots l;}\) for even values of \(n\), and \(A-B\) the mean of the same for odd values of \(n\).

Observe that the degree in \(n\) of \(W_1\) is one unit less than the number of the elements \(a\), \(b\), \(c\), \(\ldots\) \(l\); in the algebraical part of \(W_2\) is one unit less than the number of even elements among \(a\), \(b\), \(c\), \(\ldots\) \(l\), and in general \(W_q\) is one unit less than the number of elements which contain \(q\) as a factor.

Provisional notation \(co_{-1}\), \(co_r\) explained.

The equations
\[co_l\phi(t)=co_{l+\omega}[t^\omega\phi(t)],\quad co_{2t}\phi(t^2)=co_t\Sic{148}\phi(T)\]
identically true.

Mode of developing
\[\frac{(\rho e^t)^n}{[1-(\rho e^t)^{-a}][1-(\rho e^t)^{-b}]\ldots\text{ to }i\text{ terms}},\]
under the form \(\rho^n.e^{nt-R}\); where
\[R=\Sigma\log[1-(\rho e^t)^{-a}].\]
This\Sic{149} an essential part of the theorem.

The expression for \(\frac{1}{1-ke^u}\) in terms of \(u\) being known, \(\log(1-ke^u)\) is known by integration from the identity
\[\frac{d}{du}\log(1-ke^u)=\frac{-ke^u}{1-ke^u}=1-\frac{1}{1-ke^u},\]
so that in the first and second waves the only numerical constants to be determined are the numbers of Bernouilli.

\NFolio{S2}{159}Thus when \(\rho=1\), corresponding to \(W_1\), \(R\) becomes
\[\begin{aligned} &\Sigma\left\{\log(at)-\frac{at}{2}+\frac{B_1}{2^2}a^2t^2-\frac{B_2}{2.3.4^2}a^4t^4+\frac{B_3}{2.3.4.5.6^2}a^6t^6-\text{\&c.}\right\} \\ &=\log(a_1a_2\ldots a_i)+i\log t-\frac{1}{2}\Sigma a.t+\frac{B_1}{2^2}(\Sigma a^2)t^2-\frac{B_2}{2.3.4^2}(\Sigma a^4)t^4\pm\text{\&c.}, \end{aligned}\]
so that \(nt-R\) becomes
\[-\log(a_1a_2\ldots a_i)-i\log t+\left\{\left(n+\frac{1}{2}\Sigma a\right)t-\frac{B_1}{2^2}(\Sigma a^2)t^2\pm\text{\&c.}\right\},\]
and
\[e^{nt-R}=\frac{t^{-i}}{a_1a_2\ldots a_i}e^{\nu t-(B_1/2^2)s_2t^2+\text{\&c.}};\]
and, finally,
\[W_1=\frac{1}{a_1a_2\ldots a_i}co_{i-1}\left\{e^{\nu t-\frac{1}{24}s_2t^2+\frac{1}{2880}s_4t^4-\frac{1}{181440}s_6t^6\pm\text{\&c.}}\right\};\]
where
\[\nu=n+\frac{1}{2}\Sigma a.\]

In like manner, when \(\rho=-1\), corresponding to \(W_2\), if \(a_1\), \(a_2\), \(\ldots\) \(a_e\) are the even, and \(b_1\), \(b_2\), \(\ldots\) \(b_\omega\) the odd, elements,
\[R=\Sigma\log(1-e^{-at})+\Sigma\log(1+e^{-bt}),\]
and we shall obtain
\[W_2=\frac{(-)^n}{2^\omega a_1a_2\ldots a_e}co_{e-1}\left\{e^{\nu t-\frac{1}{24}(s_2+3\sigma_2)+\frac{1}{2880}(s_4+15\sigma_4)\pm\text{\&c.}}\Sic{150}\right\},\]
where
\[\begin{gathered} \nu=n+\frac{1}{2}(a_1+a_2+\ldots+a_e+b_1+b_2+\ldots+b_\omega), \\ s_l=\Sigma a^l,\quad \sigma_l=\Sigma b^l. \end{gathered}\]

\Head{\emph{Calculation of Mean Values for any given Number of Elements.}}
\emph{Example} 1. To find the mean value of \(\frac{n;}{a, b, c, d;}\). This will be the coefficient of \(t^3\) in
\[\begin{aligned} &\frac{1}{abcd}\left\{e^{\nu t}\times e^{-\frac{1}{24}s_2t^2}\right\} \\ &=\frac{1}{abcd}co_{+3}\left\{\begin{aligned} &1+\nu t+\frac{\nu^2t^2}{1.2}+\frac{\nu^3t^3}{1.2.3}+\ldots \\ &\times \\ &1-\frac{1}{24}s_2t^2 \end{aligned}\right\} \\ &=\frac{\nu}{abcd}co_{+1}\left\{\left(1+\frac{\nu^2t}{1.2.3}\right)\left(1-\frac{1}{24}s_2t_2\Sic{151}\right)\right\} \\ &=\frac{\nu}{abcd}\left\{\frac{\nu^2}{6}-\frac{s_2}{24}\right\}. \end{aligned}\]

\NFolio{S2}{160}\emph{Example} 2. To find the mean value of \(\frac{n;}{a, b, c, d, e;}\).

This will be the coefficient of \(t^4\) in
\[\begin{aligned} &\frac{1}{abcde}\left\{e^{\nu t}\times e^{\frac{1}{24}s_2t^2}\Sic{152}\times e^{\frac{1}{2880}s_4t^4}\right\} \\ &=\frac{1}{abcde}co_{+2}\left\{\begin{aligned} &1+\frac{\nu^2}{1.2}t+\frac{\nu^4}{1.2.3.4}t^2 \\ &\times \\ &1-\frac{1}{24}s_2t+\frac{1}{1152}s_2^2t^2 \\ &\times \\ &1+\frac{1}{2880}s_4t^2 \end{aligned}\right\} \\ &=\frac{1}{abcde}\left\{\frac{\nu^4}{24}-\frac{s_2}{24}\Sic{153}\nu^2+\left(\frac{s_2^2}{1152}+\frac{s_4}{2880}\right)\right\}. \end{aligned}\]

\Head{\emph{Examples of Arithmetical Calculation of Simple Denumerants.}}
\emph{Example} 1. To find the complete expression for \(\frac{n;}{1, 2, 3;}\).
\[\begin{aligned} W_1&=\frac{1}{1.2.3}co_2\left\{e^{(n+3)t}\times e^{-\frac{14}{24}t^2}\right\} \\ &=\frac{1}{1.2.3}co_1\left\{1+\frac{(n+3)^2}{2}t\right\}\left\{1-\frac{14}{24}t\right\}\text{ (since }1+4+9=14) \\ &=\frac{1}{12}\left\{(n+3)^2-\frac{7}{12}\right\}; \end{aligned}\]
\[\begin{aligned} W_2&=co_{-1}\frac{(-)^ne^{nt}}{(1+e^{-t})(1+e^{-3t})(1-e^{-2t})} \\ &=\frac{(-)^n1}{8}+\frac{1}{8}\Sic{154}\left\{\frac{n;}{2;}-\frac{n-1;}{2;}\right\}, \end{aligned}\]
\[\begin{aligned} W_3&=co_{-1}\Sigma\frac{\rho^n.e^{nt}}{(1-\rho^{-1}e^{-t})(1-\rho^{-2}e^{-2t})(1-e^{-3t})}\text{ (where }\rho^2+\rho+1=0) \\ &=\frac{1}{3}\left\{\frac{\rho^n}{(1-\rho)(1-\rho^2)}+\frac{\rho'^n}{(1-\rho')(1-\rho'^2)}\right\} \\ &=\frac{1}{9}(\rho^n+\rho'^n) \\ &=\frac{1}{9}\left\{2\frac{n;}{3;}-\frac{n-1;}{3;}-\frac{n+1;}{3;}\right\}. \end{aligned}\]

\NFolio{S2}{161}Thus the complete analytical value of \(\frac{n;}{1, 2, 3;}\) is
\[\frac{(n+3)^2}{12}-\frac{7}{144}+\frac{1}{8}\left\{\frac{n;}{2;}-\frac{n-1;}{2;}\right\}+\frac{1}{9}\left\{2\frac{n;}{3;}-\frac{n-1;}{3;}-\frac{n+1;}{3;}\right\}.\]

Since
\[\frac{7}{144}+\frac{1}{8}+\frac{2}{9}=\frac{57}{144}<\frac{1}{2},\]
the arithmetical value of \(\frac{n;}{1, 2, 3;}\) is the nearest integer to \(\frac{(n+3)^2}{12}\), as had been early observed under a different form of statement by Mr De Morgan.

\emph{Example} 2. The same process applied to \(\frac{n;}{1, 4, 7;}\) will give
\[\begin{aligned} W_1&=\frac{1}{2\times 4\times 7}\left\{\left(n+\frac{1+4+7}{2}\right)^2-\frac{1+16+49}{24}\right\} \\ &=\frac{1}{56}\left\{(n+6)^2-\frac{11}{4}\right\}, \end{aligned}\]
\[W_2=\frac{(-)^n}{2^2.4}=\frac{1}{16}\left\{\frac{n;}{2;}-\frac{n-1;}{2;}\right\},\]
\[\begin{aligned} W_4&=co_{-1}\Sigma\frac{i^ne^{nt}}{(1-i^{-1}e^{-t})(1-i^{-7}e^{-7t})(1-e^{-4t})}\text{ (where }i^2+1=0) \\ &=\frac{1}{4}\left\{\frac{i^n}{(1-i^3)(1-i)}+\frac{i'^n}{(1-i'^3)(1-i')}\right\} \\ &=\frac{1}{8}\{i^n+i'^n\} \\ &=\frac{1}{8}\left\{2\frac{n;}{4;}-2\frac{n-2;}{4;}\right\} \\ &=\frac{1}{4}\left\{\frac{n;}{4;}-\frac{n-2;}{4;}\right\}. \end{aligned}\]
\[\begin{aligned} W_7&=co_{-1}\Sigma\frac{\theta^ne^{nt}}{(1-\theta^6e^{-t})(1-\theta^3e^{-nt})(1-e^{-7t})}\Sic{155} \\ &\quad\text{(where }\theta^6+\theta^5+\theta^4+\theta^3+\theta^2+\theta+1=0) \\ &=\frac{1}{7}\Sigma\frac{\theta^n}{(1-\theta^3)(1-\theta^6)} \\ &=\frac{1}{49}\Sigma\theta^n(1-\theta)(1-\theta^2)(1-\theta^4)(1-\theta^5) \\ &=\frac{1}{49}\{\theta^n+\theta^{n+5}-2\theta^{n+1}-2\theta^{n+6}\}\Sic{156} \\ &=\frac{1}{7}\left\{\frac{n;}{7;}-2\frac{n+1;}{7;}-2\frac{n+4;}{7;}+\frac{n+5;}{7;}+2\frac{n+6;}{7;}\right\}. \end{aligned}\]

\NFolio{S2}{162}Thus the complete value of \(\frac{n;}{1, 4, 7;}\), expressed in terms exclusively of
\[\nu=n+6,\]
is the following:---
\[\begin{aligned} &\frac{1}{56}\left\{\nu^2-\frac{11}{4}\right\}+\frac{1}{16}\left\{\frac{\nu;}{2;}-\frac{\nu-1;}{2;}\right\}+\frac{1}{4}\left\{\frac{\nu-2;}{4;}-\frac{\nu;}{4;}\right\} \\ &+\frac{1}{7}\left\{2\frac{\nu;}{7;}+\left(\frac{\nu+1;}{7;}+\frac{\nu-1;}{7;}\right)-\left(2\frac{\nu+2;}{7;}+2\frac{\nu-2;}{7;}\right)\right\}. \end{aligned}\]

The limiting values of the sum of the second, third, and fourth waves for any value of \(n\) will be
\[\frac{1}{16}+\frac{1}{4}+\frac{2}{7}=\frac{67}{112}\]
on the positive side, and
\[+\frac{1}{16}-\frac{1}{4}-\frac{2}{7}=\frac{-53}{112}\]
on the negative side.

Hence the difference between the exact value and \(\frac{\nu^2}{56}\) must lie between \(\frac{123}{224}\) and \(\frac{-117}{224}\).

So that in the greatest number of cases the \emph{nearest} integer to \(\frac{(n+6)^2}{56}\) gives the value of \(\frac{n;}{1, 4, 7;}\); and the result can never be in error by more than a single unit.

An analogous approximate form of representation can be made for the number of modes of composing an integer with any number of elements mutually prime to each other.

Observe in the foregoing expression that the form \(\frac{\nu+i;}{q;}\) is always paired with \(\frac{\nu-i;}{q;}\): and \(\frac{\nu;}{q;}\) \(\Big(\)which in the actual case under consideration is \(\frac{\nu;}{7;}\Big)\) affords no exception, for this may be expressed as
\[\frac{1}{2}\left\{\frac{\nu+0;}{q;}+\frac{\nu-0;}{q;}\right\}.\]

Neither does \(\frac{\nu-r;}{2r;}\) \(\Big(\)in the actual case \(\frac{\nu-1;}{2;}\Big)\), for this may be expressed as
\[\frac{1}{2}\left\{\frac{\nu-r;}{2r;}+\frac{\nu+r;}{2r;}\right\}.\]

The sign of the pairing may be positive or negative according to a rule which the exhibition of the result worked out in the following examples will render clear.

\NFolio{S2}{163}\emph{Example} 3. The denumerant \(\frac{n;}{1, 3, 5;}\), expanded in a similar manner, gives rise to the following expression:---
\[\begin{aligned} &\frac{1}{30}\left\{(\nu)^2-\frac{35}{24}\right\}+\frac{2}{9}\Sic{157}\left\{\frac{\nu+\frac{3}{2};}{3;}+\frac{\nu-\frac{3}{2};}{3;}-\frac{\nu+\frac{1}{2};}{3;}-\frac{\nu-\frac{1}{2};}{3;}\right\} \\ &+\frac{1}{5}\left\{\frac{\nu+\frac{1}{2};}{5;}+\frac{\nu-\frac{1}{2};}{5;}-\frac{\nu+\frac{3}{2};}{5;}-\frac{\nu-\frac{3}{2};}{5;}\right\}. \end{aligned}\]
And, since
\[\frac{2}{9}+\frac{1}{5}+\frac{7}{144}=\frac{330}{720}\Sic{158}<\frac{1}{2},\]
the arithmetical value of \(\frac{n;}{1, 3, 5;}\) is always the \emph{nearest integer} to \(\frac{(2n+9)^2}{120}\).

This arithmetical mode of statement, how capable of extension to any set of elements following the natural order of the prime numbers, and to other cases.

\emph{Example} 4. The denumerant \(\frac{n;}{1, 2, 3, 4, 5, 6, 7;}\) in its expanded form is expressed by the following function of \(\nu\), which here represents \(n+14\), namely,
\[\begin{aligned} &\frac{1}{725760}\left\{\frac{\nu^6}{5}-35\nu^4+\frac{13419}{10}\nu^2-\frac{190325}{126}\Sic{159}\right\} \\ &+\frac{1}{768}\left\{\frac{\nu^2}{2}-\frac{77}{6}\right\}\left(\frac{\nu;}{2;}-\frac{\nu-1;}{2;}\right) \\ &+\frac{1}{162}\left\{\frac{\nu+1;}{3;}-\frac{\nu-1;}{3;}\right\}\nu-\frac{5}{972}\left\{\left(\frac{\nu;}{3;}+\frac{\nu;}{3;}\right)-\left(\frac{\nu-1;}{3;}+\frac{\nu+1;}{3;}\right)\right\} \\ &+\frac{1}{64}\left\{\left(\frac{\nu+2;}{4;}+\frac{\nu-2;}{4;}\right)-\left(\frac{\nu;}{4;}+\frac{\nu;}{4;}\right)\right\} \\ &+\frac{1}{25}\left\{\left(\frac{\nu+1;}{5;}+\frac{\nu-1;}{5;}\right)-\left(\frac{\nu+2;}{5;}+\frac{\nu-2;}{5;}\right)\right\} \\ &+\frac{1}{36}\left\{\left(\frac{\nu+3;}{6;}+\frac{\nu-3;}{6;}\right)-\left(\frac{\nu;}{6;}+\frac{\nu;}{6;}\right)+\left(\frac{\nu-2;}{6;}+\frac{\nu+2;}{6;}\right)-\left(\frac{\nu-1;}{6;}+\frac{\nu+1;}{6;}\right)\right\} \\ &+\frac{1}{49}\left\{3\left(\frac{\nu;}{7;}+\frac{\nu;}{7;}\right)-\left(\frac{\nu+1;}{7;}+\frac{\nu-1;}{7;}\right)-\left(\frac{\nu+2;}{7;}+\frac{\nu-2;}{7;}\right)-\left(\frac{\nu+3;}{7;}+\frac{\nu-3;}{7;}\right)\right\}\FnM{en26}. \end{aligned}\]\FnT{en26}{The arithmetical value of \(\frac{\nu-14;}{1, 2, 3, 4, 5, 6, 7;}\) is obviously the nearest integer to \[\frac{1}{5760}\Sic{160}\left\{\frac{\nu^6}{5}-35\nu^4+\frac{13419}{10}\nu^2\right\}+\frac{1}{1536}\left(\frac{\nu;}{2;}-\frac{\nu-1;}{2;}\right)\nu^2+\frac{1}{162}\left\{\frac{\nu+1;}{3;}-\frac{\nu-1;}{3;}\right\}\nu.\]}

\emph{Observation.} Provided that \(\frac{-p;}{i;}\) shall be understood to signify the same thing as \(\frac{p;}{i;}\), every wave in the above expansion remains entirely unaltered when \(\nu\) becomes \(-\nu\).

\NFolio{S2}{164}\emph{A priori} view of the form of such expansions of \(\frac{n;}{a, b, c, \ldots l;}\).

First, the algebraical part is, as it ought to be, a \emph{homogeneous} function of \(n\); \(a\), \(b\), \(c\), \(\ldots\) \(l\).

Secondly, the change of \(\nu\) into \(-\nu\) either leaves the expansion absolutely unaltered, or unaltered save as to algebraical sign.

This depends on the theory of the \emph{denumerantive functions} as distinguishable from denumerants. The latter discontinuous quantities, the former continuous.

Binary denumerants have in general several functions attached to them, namely, one less than the number of their denominatives\Fn{This is when the form zero is not counted as a function. Zero occurs as a form once only in simple, but twice over in binary denumerants.}.

All generated forms have arithmetical and functional values.

\emph{Example.} The form \(u_n\) generated by
\[\frac{1}{(1-x)^2}=u_0+u_1x+\ldots u_nx^n+\text{\&c.}\]

Property of the denumerantive function \(\phi(n,\penalty300  a,\penalty300  b,\penalty300  c,\penalty300  \ldots l)\) to \(\frac{n;}{a, b, c, \ldots l;}\); namely, that
\[\phi(n, a, b, c, \ldots l)=\pm\phi(n', a, b, c, \ldots l),\]
if
\[n+n'=-a-b-c\ldots-l,\]
the \(+\) sign being used when the number of elements is odd, and the negative sign when it is even.

This explains the pairing of the terms observed in \(\frac{n;}{1, 2, 3, \ldots 7;}\). Great importance of this fact of pairing.

The number of modes of dividing \(n\) into seven parts is represented by the above formula, namely, with repetitions and zero values of parts allowed by making
\[\nu=n+14,\]
with repetitions and zero values disallowed by making
\[\nu=n-14,\]
with repetitions allowed, but zero values disallowed, by making
\[\nu=n+7.\]
And so in general with the values \(n+\frac{(r-1)r}{4}\Sic{161}\); \(n-\frac{(r-1)r}{4}\Sic{162}\); \(n-r\Sic{163}\) respectively substituted for \(\nu\).

Mr Kirkman's representation of partitions to the modulus 7.

\NFolio{S2}{165}\emph{Example} 5. Expansion of \(\frac{n:}{1, 2, 3, 4, 5, 6:}\) as a function of \(n\).
\[\begin{aligned} &\frac{1}{17280}\left\{\frac{\nu^5}{5}-\frac{91}{6}\nu^3+\frac{9191}{48}\Sic{164}\right\}+\frac{1}{768}\left\{\frac{\nu+\frac{1}{2}:}{2:}-\frac{\nu-\frac{1}{2}:}{2:}\Sic{165}\right\}\left(\nu^2-\frac{161}{12}\right) \\ &+\frac{1}{162}\left\{\left[\left(\frac{\nu+\frac{3}{2}:}{3:}+\frac{\nu-\frac{3}{2}:}{3:}\right)-\left(\frac{\nu+\frac{1}{2}:}{3:}+\frac{\nu-\frac{1}{2}:}{3:}\right)\right]\nu+\left(\frac{\nu+\frac{1}{2}:}{3:}-\frac{\nu-\frac{1}{2}:}{3:}\right)\right\} \\ &+\frac{1}{32}\left\{\left(\frac{\nu+\frac{3}{2}:}{4:}-\frac{\nu-\frac{3}{2}:}{4:}\right)+\left(\frac{\nu+\frac{1}{2}:}{4:}-\frac{\nu-\frac{1}{2}:}{4:}\right)\right\} \\ &+\frac{1}{25}\left\{\left(\frac{\nu-\frac{1}{2}:}{4:}\Sic{166}-\frac{\nu+\frac{1}{2}:}{4:}\right)+\left(\frac{\nu-\frac{3}{2}:}{4:}-\frac{\nu+\frac{3}{2}:}{4:}\right)\Sic{167}\right\} \\ &+\frac{1}{18}\left\{\left(\frac{\nu+\frac{3}{2}:}{6:}-\frac{\nu-\frac{3}{2}:}{6:}\right)+\frac{1}{36}\left(\frac{\nu+\frac{5}{2}:}{6:}-\frac{\nu-\frac{5}{2}:}{6:}\right)+\left(\frac{\nu+\frac{1}{2}:}{6:}-\frac{\nu-\frac{1}{2}:}{6:}\right)\right\}\Sic{168}, \end{aligned}\]
where
\[\nu=n+\frac{21}{2}.\]

Observe the substitution of the colon for the semicolon above and below the line in the fraction-form to distinguish a denumerantive function from a denumerantive\Sic{169} proper. The arithmetical value of the foregoing is the nearest integer to the sum of its first, second, and third waves; and in the two latter it is only necessary to retain those terms which contain \(\nu^2\) and \(\nu\) respectively.

On the expression for the number of waves when the denominatives of a denumerant or the elements of a partition are given.

On the blending of waves, and its advantages in some cases, as when the elements are all prime to each other without all being absolute primes.

Easy mode of deducing the fundamental theorem, by the application of a formula in the calculus of residues to the Eulerian. Its capital importance in the theory of partitions.

Close of the analytical portion of the course.

\Head{SEVENTH LECTURE\Fn{Delivered at King's College, London, July 11th, 1859.}.}
The representation of systems of linear equations by clusters of points recalled.

A single equation by a cluster of points in a line, of two simultaneous equations by a cluster of points in a plane, three simultaneous equations by a cluster of points in space---geometrical criterion between definite and indefinite systems.

The linear cluster which corresponds to a single equation is unique in form, not so the plane cluster which corresponds to two, or the solid cluster \NFolio{S2}{166}which corresponds to three equations. One arbitrary parameter enters into the former, three into the latter.

All such clusters balance about their respective origins with the same weights at corresponding points.

Clusters so related might be termed homobaric.

Mechanical representation of the property of homobarism by a series of jointed parallelograms having two axes in common (see Fig. \emph{A}).

Criterion between definite and indefinite systems recalled.

“To determine the chance that three points thrown anywhere within a parallelogram may contain the centre.”

Solution of this problem by theory of definite and indefinite binary equation-systems with three variables alluded to.

The chance is \(\frac{5}{32}\)ths against the points including the centre, whatever the form or dimensions of the parallelogram.

Hence the chance is \(\frac{5}{32}\)ths against three points capable of being taken anywhere in an indefinite plane including a \emph{given} fourth point in the same plane.

But it would be incorrect to infer from this that the chance of some three out of four points (capable of being taken anywhere in an indefinite plane), including the fourth, is \(\frac{5}{8}\); it will be much less than this.

Explanation of this seeming paradox. Geometrical and analytical modes of treating this second question alluded to.

Experimental method of verification. New game of odd and even.

The natural order of the variables in a single homonymous equation recalled.

Unless definite there is no natural order.

The importance of obtaining such natural orders to the theory of compound partition, namely, in applying the process of eduction. Example of natural and disturbed order.

General \emph{analytical} condition of normal sequence.

Difficulty of seeing any natural order among the rays of a solid cluster; it will presently appear that such orders do exist, but that instead of one natural order there are several; the number depending (1) upon the number of points in the cluster, (2) upon the mode in which the rays are grouped, subject to the observation that the distinct modes of grouping in the view of this theory are always limited in number, and determinable \emph{a priori.}

Passage by perspective from the grouping of rays in a plane to the grouping of points in a line; from the grouping of rays \emph{in solido} to the grouping of points in a plane; and from the grouping of rays in plu-space to the grouping of points \emph{in solido.}

\NFolio{S2}{167}Observe that in studying the character of an equation-system no attention need in the first instance be paid to the primary, because the process of eduction concerns the variables only, and not the constant terms in the system; by the act of taking the perspective, the origin no longer appears---thus, nothing is left but a perspective cluster or group of points, as many in number as the variables of the system.

\emph{Theorem.} The number of classes of definite binary systems of linear equations for any given number of variables is \emph{one}, because there is but one species of arrangement of a given number of points in a line. The number of classes of definite ternary systems of equations with \(r\) variables is the number of distinct modes of grouping together \(r\) points in a plane; the number of classes of definite quaternary systems of equations with \(r\) variables is the number of distinct modes of grouping together \(r\) points in space.

Observe the fact of space being made subservient through the method of perspective to systems of linear equations greater in number than the so-called dimensions of space.

In determining the natural order in a binary system, the perspective group may be substituted for the cluster, provided the line of projection cuts all the rays on the same side of the origin, so that a line through the origin parallel to the line of projection falls \emph{outside} the cluster; but, if this condition is not observed, the order will be disturbed. (See Fig. \emph{B.})

In like manner, for a ternary system, the plane of projection must be supposed to be drawn parallel to a plane through the origin external to the solid cluster.

\emph{Observation on Plane and Solid Groups, considered as representing definite Ternary and Quaternary Equation-systems respectively.} If we suppose a ternary system of which one of the equations is of the form
\[x+y+z+\ldots+u-1=0,\]
the others being
\[\begin{aligned} ax+by+cz+\ldots+lu-m&=0, \\ \alpha x+\beta y+\gamma z+\ldots+\lambda u-\mu&=0, \end{aligned}\]
such a system may evidently be represented by a group of points in a plane whose coordinates are
\[(a, \alpha)(b, \beta)(c, \gamma)\ldots(l, \lambda); (m, \mu),\]
and
\[x, y, z, \ldots u; -1,\]
will be the weights to be placed at these points respectively in order to \emph{balance} each other.

\NFolio{S2}{168}Moreover, if we start with any \emph{definite} ternary system, we may substitute for one of the equations in it a homonymous equation reducible to the form of
\[x'+y'+z'+\ldots+u'-1=0,\]
on taking
\[x', y', z', \ldots u',\]
all homonymous multiples of
\[x, y, z, \ldots u.\]

Consequently, the \emph{form} of the plexus of principal derivatives which depends essentially only on the relations of algebraical signs in the coefficients of these derivatives will be the same whether the system be considered as involving explicitly \(x\), \(y\), \(z\), \(\ldots\) \(u\), or \(x'\), \(y'\), \(z'\), \(\ldots\) \(u'\), and, consequently, every definite ternary system of equations whatever may be represented in its essential properties of form by a plane group of points, in lieu of a solid cluster of rays. And in like manner, without going from hypersolidity to the solid, we see that any definite quaternary system may be represented by a group of points \emph{in solido.}

The property indicated of the self-balancing group \emph{in plano} being substitutable for the solid cluster with its centre of gravity at the origin may be deduced easily from this more general theorem, that if two groups of weighted points are in perspective about a given point \(G\), and the weights at the corresponding points in the two groups are in the inverse ratios of their distances from \(G\), if one of them has its centre of gravity at \(G\), the other also will have its centre of gravity there. Hence, if one of these groups be considered as a derivative from the first, and all the points of the derivative group be brought to lie within the same plane, it must become self-balancing, since otherwise a plane group of statical points would have its centre of gravity outside the plane.

Notice that the geometrical construction for determining whether a system of equations is definite or indefinite would fail for a quaternary system, but the analytical method operative through the principal plexus continues to hold good.

\Head{\emph{Ternary Systems, and Plane Groups.}}
Imagine a sphere to be drawn with the origin of a solid cluster as its centre; the general arrangement of the points on the sphere will correspond to the arrangement of the points on the perspective plane, and, when convenient to do so, the one may be substituted for the other.

Illustration by examples with four and five points.

Recall eduction and the condition of its giving rise to definite systems, namely, that the systems deduced by the successive deformations of the given system shall remain definite, that is, external to the centre. If a group of \NFolio{S2}{169}points on a sphere be contained within the boundary of a hemisphere, the centre will be external to such group; but, if the bounding contour of the group formed by arcs of great circles cover more than half the sphere, the centre will be contained within the group. The effect upon the spherical perspective of a cluster representing a ternary system of equations due to the change of a variable \(x\) into \(-x\) is to make the point corresponding to the coefficients of \(x\) pass to the opposite end of the diameter passing through it; such a change may be termed a \emph{reversal} of the point, and the point so obtained the opposite of the original point. The problem of normal orders for ternary systems may therefore be stated geometrically as follows:---

A given number of points being contained within a hemisphere, to discover what orders of sequence of these points will possess this property that on the first, second, third, \&c., to the last of them, one after the other undergoing \emph{reversal}, the transformed group shall never occupy more than half the surface of the sphere.

From this it follows that, if
\[xyz\ldots tuv\]
be a normal sequence,
\[vut\ldots xyz\Sic{170}\]
will be so likewise, for, if we denote the opposite points to
\[xyz\ldots uv\text{ by }x'y'z'\ldots u'v',\]
respectively, it is clear that, if the groups
\[\left.\begin{aligned} &x'yz\ldots uv \\ &x'y'z\ldots uv \\ &x'y'z'\ldots uv \\ &\ldots \\ &\ldots \\ &x'y'z'\ldots u'v \end{aligned}\right\}\]
are respectively contained, each within their own hemispheres, the groups
\[\left.\begin{aligned} &v'u\ldots zyx \\ &\ldots \\ &\ldots \\ &v'u'\ldots zyx \\ &v'u'\ldots z'yx \\ &v'u'\ldots z'y'x \end{aligned}\right\}\]
will each also be contained in hemispheres opposite to the former, taken in reverse order.

The \emph{contour} of a spherical group defined.

What is meant by a peripheral and what by an internal point to a group on a sphere.

\NFolio{S2}{170}Again, to obtain the law of normal sequences, we have the following propositions:---

(1) Any sequence \(x\), \(y\), \(z\), \(t\), \(\ldots\) \(u\), \(v\), \(w\) of points in a sphere will be a normal order of sequence, provided the following condition is satisfied, namely, that, on joining those points with each other in the order of their succession by arcs of great circles, the broken line or spherical zigzag so formed shall be capable at every one of its angular points of being divided into two parts by a great circle which does not cut the line at any other point; for evidently in such case, if we draw a great circle through a point \(u\), which does not cut any of the sides, or any other angle except \(u\), the points \(x\), \(y\), \(z\), \(t\) being all reversed, will lie together with \(v\), \(w\) in a hemisphere bounded by the great circle so drawn.

(2) A normal sequence of points in a group cannot be bounded at either extremity by an interior point of the group. For, on joining the opposite of such exterior\Sic{171} point with the closed figure surrounding that point, we evidently obtain a figure clasping the hemisphere bounded by the great circle perpendicular to the diameter through these points, and stretching into the hemisphere beyond. On the other hand, a normal order may always be commenced from any peripheral point in the group at pleasure, for, if \(u\), \(v\), \(y\), \(z\), \(x\), \(t\) be any group contained within a hemisphere \(H\), and \(u'\) a point in the contour, it is apparent that \(u\), \(v\), \(y\), \(z\), \(x\), \(t\), \(u'\) will also be contained within the same hemisphere \(H\), so that, in fact, one way of characterizing a normal sequence would be as a sequence in which each point in turn becomes a peripheral point, alike when all the points preceding as when all the points following it are \emph{reversed.}

(3) No arc joining \(y\), \(z\), two consecutive points in a normal sequence \(x\), \(y\), \(z\), \(t\), \(u\), \(v\), \(w\), \(\omega\), can cut \(uv\) any other such arc, for it is clear that, if \(yz\) crosses \(uv\), \(x\Sic{172}\) will be contained within the triangle \(y'uv\) (\(y'\) meaning the opposite point to \(y\)), and, consequently, \(z\) will not be external to \(tuvw\omega x'y'\), as it must be if the given order is normal.

(4) It follows also, as an immediate corollary from 2, that no point \(t\) can be contained within the contour of \(xyz\) or within that of \(uvw\omega\).

Hence (5) it follows from (3) and (4) that the two spherical areas bounded respectively by the contours of \(xyz\), \(uvw\omega\) have no part whatever in common, and, consequently, may be separated by a great circle drawn through \(t\).

Hence, combining the conclusions of (1) and (5), we arrive at the theorem that the sole necessary and sufficient condition for determining \(x\), \(y\), \(z\), \(t\), \(u\), \(v\), \(w\), \(\omega\) to be in normal sequence upon a sphere is that through any point as \(t\) a great circle can be drawn upon the sphere not cutting this line in any other point; and, consequently, the sole necessary and sufficient condition \NFolio{S2}{171}for a number of points in a plane group being in normal sequence is that the zigzag formed by drawing straight lines from any one point to the next in the sequence shall be capable of being cut in twain at any of its angles by a right line.

General definition of a diatomic line continuous or discontinuous in a \emph{plane} or in \emph{space} (see plate).

The condition of normal sequence may be extended from plane to solid groups, that is, from ternary to quaternary equation-systems, the sole necessary and sufficient condition for determining a normal order of points, as well \emph{in solido} as \emph{in plano}, being that the zigzag following the succession of the points in the order shall be a \emph{diatomic} line.

In order to depress a ternary system so as to make its denumerant depend upon binary denumerants, we must be able to form orders of normal sequence among its variables.

Every such order will or may furnish two distinct forms of solution, provided the requisite conditions of relative primeness and asyzygeticism are satisfied.

The easiest way of determining such normal orders is by means of diatomic lines drawn from point to point of the representative plane group.

Every ternary system may be identified by means of its principal plexus, as will presently be shown with some specific form of group, corresponding in number to the number of the variables in the system. It becomes necessary, therefore, to facilitate the solution of the problem of denumeration of ternary systems, to classify and register the distinct forms of arrangement of plane groups (and in like manner, in order to make denumerants of the fourth order depend upon those of the third, we must begin with classifying and registering the various dispositions of which a given number of points is susceptible in space).

\Head{\emph{Plane Groups.}}
For three points only one species of arrangement is possible, and all the orders are normal orders.

For four points two distinct arrangements only are possible, namely, of four points external to one another, or three points with a fourth point in the interior.

Morph defined---its geometrical and analytical meaning.

Exclusion of syzygetic cases.

The morph corresponding to the one case (see plate) will be the following:---
\[\begin{gathered} xy:\quad yz:\quad zt:\quad tx: \\ x:z\quad y:t. \end{gathered}\]

\NFolio{S2}{172}The morph corresponding to the other case (see plate) will be
\[\begin{matrix} zt: & xt: & yt: \\ y:z & z:x & x:y. \end{matrix}\]

Accordingly, the plexus of principal derivatives to every definite ternary system with four variables, omitting the constant terms, will be of one or the other of the two following forms:---
\[\left.\begin{matrix} ax+by=? & lx-mz=? \\ cy+dz=? & ny-pt=? \\ ez+ft=? & \\ gx+ht=? & \end{matrix}\right\}\text{ 1st form,}\]
\[\left.\begin{matrix} az+bt=? & \alpha y-\beta z=? \\ cx+dt=? & \gamma z-\delta x=? \\ ey+ft=? & \epsilon x-\phi y=? \end{matrix}\right\}\text{ 2nd form.}\]

The constants are of course not independent of each other, nor are the \emph{signs} of the quantities left unexpressed, but symbolized by ?, independent. How to assign the laws of the dependence is not material to our immediate object.

By means of these two forms, we can by examination of the plexus of principal derivatives to a ternary system of linear equations with four variables, ascertain whether it corresponds to the form of group in Figs. 2, 3, or to that in Fig. 4.

The normal orders belonging to these groups respectively are shown in the plate.

If we proceed now to the groupings of five points, we shall find that the only essentially distinct arrangements are the following:---

Five points all external to each other.

Four points with one inside.

Three points with two inside.

No differences of any other kind than those above denoted will give rise to any difference in the character of the morph resulting. The three morphs corresponding to these three arrangements are the following:---
\[\left.\begin{matrix} ztu: & tux: & uxy: & xyz: & yzt: \\ zt:x & tu:y & ux:z & xy:t & yz:u \end{matrix}\right\}\text{ 1st form,}\]
\[\left.\begin{matrix} ztu: & xtu: & xyu: & yzu: \\ & zu:x & tu:y & \\ yz:t & xt:z & xy:t & xy:z \end{matrix}\right\}\text{ 2nd form,}\]
\[\left.\begin{matrix} ztu: & xtu: & ytu: \\ uz:y & uz:x & yu:x \\ yt:z & xt:z & xt:y \\ & xz:y & \end{matrix}\right\}\text{ 3rd form.}\]

\NFolio{S2}{173}And by simply observing whether the principal plexus has three, four, or five homonymous derivatives, the perspective representation of any definite ternary system of linear equations with five variables can be identified with one or the other of the Figures 5--7, 8--11, or 12--15. The diatomic zigzags expressing the normal orders to these figures are given in the plate.

So far we have found that the number of morphs has followed the progression 1; 2; 3; arising from the fact that there are no essential differences of position of a point or a couple of points within a triangle or of one point within a quadrilateral. Very different is the case for a figure of six points, corresponding to a definite ternary system, with six variables. The following cases arise:---

(1) The six points may be at the angles of a hexagon.

(2) Five of the six points may be at the angles of a pentagon, and the interior point may occupy any one of three essentially distinct regions, each such position giving rise to a distinct species of morph confined to the inner.

These three distinct kinds of position defined.

(3) Four of the points may be external, and the pair of points within occupy six distinct kinds of position.

These six different relative positions described.

Finally, three of the six points may be external, so that the figure may be viewed as a triangle within a triangle, and there will be six distinct relative positions of triangles so related.

These six different relative positions described.

There are thus in all sixteen different classes of arrangement of six points in a plane, and therefore sixteen different classes of ternary systems with six variables.

The normal orders for each of these sixteen cases have been completely worked out by Captain Noble, R.A., and the numbers for each figure attached to them in the plate (16--31).

On the arrangement of plane groups in natural families.

Classes belong to the same natural family which are capable of appearing simultaneously in the same course of the same process of eduction.

Any two classes of systems belong to the same family which may be obtained from one or other by altering the signs concurrently of one or more of such of the coefficient groups as may be so altered without the system ceasing to be definite. If in the morph of any class we make any letter pass from right to left of the colon, and \emph{vice versa} throughout, and after such change the morph still contains characters of the form \(xyz \ldots u:\) corresponding to homonymous principal derivatives, the morph so obtained will belong \NFolio{S2}{174}to the same family with that from which it is derived. Thus from one morph all others of the same family may be derived by simple inspection and transposition.

Conversion defined.

Scales of derivation in general are divaricative, but for principal family are lineal.

Example four-, five-, and six-point systems.

How to determine \emph{a priori} what letters in a given morph are convertible.

Examples in six-point systems.

The number of families for six-point arrangements is four.

The two classes of four-point systems, and the three classes of five-point systems, belong respectively to a single family. Proof.

Numerical and natural modes of classifying groups contrasted.

The principal class and principal family of any \(r\)-point group defined.

The tactical rule which serves to define any normal order in the principal class. Example in five-point system. Example in six-point system.

In four- and five-point systems all the classes belong to the principal family, there being no other.

The numerical system of arrangement in families gives rise to a new question in the partition of numbers.

Thus a seven-point system, and an eight-point system arranged after the numerical system, consist respectively of families which may be typified as follows:---
\[\begin{gathered} 7 \quad 6, 1 \quad 5, 2 \quad 4, 3 \quad 3, 4 \quad 3, 3, 1 \\ 8 \quad 6, 2 \quad 5, 3 \quad 4, 4 \quad 4, 3, 1 \quad 3, 5 \quad 3, 4, 1 \quad 3, 3, 2 \end{gathered}\]

\emph{Theorem.} All classes of the same family may be derived from one another by perspective projection.

Conversion balls and their use.

\emph{Theorem.} Normal orders are orders of perspective sequence (see plate).

Application of perspective regions to finding normal orders by exhaustive method.

The position of the eye must be external to the group.

The entire plane outside the group may be divided into as many distinct perspective regions as there are normal orders (see plate).

A ship tacking along a diatomic zigzag is continually making angular way in reference to a point taken anywhere in some determinate region.

\NFolio{S2}{175}Normal orders of points in space are also orders of double perspective sequence, a line of view and planes of light being substituted for the point of view and rays of light.

Four-, five-, and six-point systems in space, like three-, four-, and five-point systems in planes, are reducible respectively to one, two, and three classes.

The classes of quaternary point-systems like those of ternary, and by the same method, may be arranged in natural families.

Reasons for believing a higher or more complex colligation of classes possible for quaternary systems.

Although the geometry of dispositions does not explicitly recognise distinctions grounded on magnitude, still the relations which it contemplates must admit of quantitative discrimination.

The \emph{cæsura} in the \emph{eduction} process following any normal order of the variables; how determined geometrically for ternary or quaternary systems by the principle of \emph{denudation}; conformity of this with the rule for binary systems.

How the neutral region in a normal order which does not exist for binary arises for ternary and higher systems (see plate).

\emph{Example.} The distances from each other of four points in a plane being given (six quantities connected by one equation) it must be possible to form one or more rational functions of these quantities of which the values as positive or negative must serve to discriminate between the two kinds of disposition in which four points may be grouped.

General character of the new geometry of disposition.

“It is the theory of permutation of space.”---\emph{Cayley.}

\UnitStart{27}{PAPER 27}{27. Theory of Numbers}
\NFolio{S2}{176}\PaperTitle{Theory of Numbers}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{l}. (1860), p. 367.}
\Center{(\emph{Extract from a letter addressed to} M. \textsc{Hermite} \emph{by} Mr. \textsc{Sylvester}.)}
\ldots Calling \((n; a, b)\) the number of positive integral solutions of the equation
\[ax + by = r\]
over the series of values \(r = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots,\penalty300  n\), I have found these two theorems:

\(1^{\text{o}}\). Let \(n + 1 = kab + n'\); then
\[(n; a, b) = k \frac{kab + a + b + 2n' - 1}{2} + (n' - 1; a, b).\]
This relation already lets us replace \(n\) in \((n; a, b)\) by its least residue modulo \(ab\).

\(2^{\text{o}}\). Let \(\nu\) be an integer less than \(ab\); we can find positive integers \(a'\) and \(b'\) such that
\[ab' - ba' = 1,\]
with \(a'\) less than \(a\) and \(b'\) less than \(b\). Now if \(E(x)\) denotes the integer contained in any quantity \(x\), and we put
\[E\left(\frac{b'\nu}{b}\right) = \nu',\]
we shall have
\[(\nu; a, b) = (\nu'; a', b') - \mathfrak{N},\]
where
\[\mathfrak{N} = \left[\nu' - E\left(\frac{a'\nu}{a}\right)\right] E\left(\frac{a\nu' - \nu a'}{a'}\right).\]
This second theorem lets us reduce both coefficients \(a\) and \(b\) by replacing them with \(a'\) and \(b'\); so by combining it with the first and applying the two propositions in succession, we see that we can express \((n; a, b)\) by a series containing at most as many terms as there are convergents to \(\frac{a}{b}\).

\UnitStart{28}{PAPER 28}{28. Theory of Numbers}
\NFolio{S2}{177}\PaperTitle{Theory of Numbers}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{l}. (1860), p. 489.}
\Center{(\emph{Extract from a letter addressed to} M. \textsc{Hermite} \emph{by} Mr. \textsc{Sylvester}.)}
The sum \(\sum_{i=1}^{i=\frac{q-1}{2}} E\left(i\frac{p}{q}\right)\), where \(E(x)\) denotes, as usual, the integer contained in the quantity \(x\), and which plays so great a part in the theory of quadratic residues, can be calculated in full by the following method, simpler and easier than Eisenstein's for determining only whether the sum is even or odd. I expand \(\frac{p}{q}\) as a continued fraction on the conditions that the number of quotients be odd and that every quotient in an odd position after the first be even; this can be done by making the first quotient congruent to \(p\) modulo 2. Let the expansion then be
\[\frac{p}{q} = a_0 + \cfrac{\epsilon_1}{a_1 + \cfrac{\epsilon_2}{a_2 + \genfrac{}{}{0pt}{}{}{\vdots \genfrac{}{}{0pt}{}{}{+ \cfrac{\epsilon_{2\omega}}{a_{2\omega}}.}}}}.\]
The quotients \(a_2\), \(a_4\), \(\ldots\), \(a_{2\omega}\) being even, \(a_1\), \(a_3\), etc., arbitrary, and \(\epsilon_1\), \(\epsilon_2\), etc., equal to \(\pm 1\), we shall have, on setting \(\lambda_i = \epsilon_1 \epsilon_2 \ldots \epsilon_i\),
\[\sum_{i=1}^{i=\frac{q-1}{2}} E\left(i\frac{p}{q}\right) = \frac{1}{8}[(p - 2)q - \Sigma\{2\lambda_{2i-1} + (a_{2i} - 2)\lambda_{2i}\}].\]
To this proposition I will add the following, which generalizes it.

Let \(k\) be any divisor of \(q - 1\); and suppose that in the continued fraction expansion
\[\frac{p}{q} = a_0 + \cfrac{\epsilon_1}{a_1 + \cfrac{\epsilon_2}{a_2 + \genfrac{}{}{0pt}{}{}{\vdots \genfrac{}{}{0pt}{}{}{+ \cfrac{\epsilon_{2\omega}}{a_{2\omega}},}}}}\]
all the quotients from \(a_1\) on are multiples of \(k\), with the first, \(a_0\), congruent to \(p\) modulo \(k\); then
\[\begin{aligned} & E\left(\frac{p}{q}\right) + E\left(2\frac{p}{q}\right) + \ldots + E\left(\frac{q - 1}{k}.\frac{p}{q}\right) \\ & = \frac{(q - 2)p + k(p - q) - \Sigma[k\lambda_{2i-1} + \{(k - 1)a_{2i} - k\}\lambda_{2i}]}{2k^2}. \end{aligned}\]
Moreover, the stated conditions can always be met if \(k < 5\).

\UnitStart{29}{PAPER 29}{29. Note on Certain Series That Occur in the Theory of Numbers}
\NFolio{S2}{178}\PaperTitle{Note on Certain Series That Occur in the Theory of Numbers}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{l}. (1860), p. 650.}
Let \(E\left(\frac{p}{q}\right)\) be the greatest integer contained in the fraction \(\frac{p}{q}\), and put
\[F(p, q, k, l) = E\left(\frac{p}{q}\right) + E\left(2\frac{p}{q}\right) + \ldots + E\left(l\frac{q - 1}{k}\frac{p}{q}\right),\]
assuming that \(q - 1\) is divisible by \(k\). Any three functions \(F\) with the same values of \(p\), \(q\), \(k\), but with varying values of \(l\) less than \(k\), are connected by the following algebraic equation:
\[\begin{aligned} & \frac{k - l' - l''}{(l - l')(l - l'')} F(p, q, k, l) + \frac{k - l'' - l}{(l' - l'')(l' - l)} F(p, q, k, l') \\ & \quad + \frac{k - l - l'}{(l'' - l)(l'' - l')} F(p, q, k, l'') = \frac{(p - 1)(q - 1)}{2k}. \end{aligned}\]
When \(l' + l'' = k\), this relation becomes
\[F(p, q, k, l) - F(p, q, k, k - l) = (2l - k)\frac{(p - 1)(q - 1)}{2k},\]
which can be checked by an entirely elementary method. There is also an equation connecting the functions \(F\) in which \(k\) and \(l\) stay the same and \(p\) and \(q\) are interchanged:
\[F(p, q, k, l) + F(q, p, k, l) = \frac{l^2(p - 1)(q - 1)}{k^2}.\]

For \(l = 1\), Eisenstein had already given this theorem and had expressed the function \(F\) by a finite trigonometric series. But whatever \(l\) may be, I have managed to express this function in a similar way; and along the same lines it was also by a trigonometric series that I was led to represent the values of \(p'\) and \(q'\), less than \(p\) and \(q\), that satisfy the equation
\[p'q - q'p = 1,\]
values ordinarily found by the method of the greatest common divisor.

\UnitStart{30}{PAPER 30}{30. On the Function E(x)}
\NFolio{S2}{179}\PaperTitle{On the Function \(E(x)\)}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{l}. (1860), pp. 732--734.}
Let \(p\) and \(q\) be any two positive quantities, and let \(\lambda\) be less than the least value \(a\) that makes \(ap\) and \(aq\) integers at the same time, so that if \(p\) and \(q\) are incommensurable, \(\lambda\) is arbitrary; but if we suppose that these quantities have a greatest common divisor \(k\), then
\[\lambda < \frac{1}{k}.\]
This being so, I say that we shall have the following equality:
\[\sum_{\omega=0}^{\omega=E(\lambda q)} E\left(\omega\frac{p}{q}\right) + \sum_{\omega=0}^{\omega=E(\lambda p)} E\left(\omega\frac{q}{p}\right) = E(\lambda p) E(\lambda q).\]

Indeed, suppose it holds for all values of \(\lambda\) below a certain limit, and let \(\lambda\) increase by imperceptible steps from that limit. Neither side of the equation will change in value unless \(\lambda p\) or \(\lambda q\) becomes an integer, which by hypothesis will never happen to both at once. Suppose that \(\lambda p\) is the first to become an integer: at that moment the second sum on the left increases by \(E\left(\lambda p.\frac{q}{p}\right)\), that is, by \(E(\lambda q)\), while the first does not change. As for the right-hand side, it is obvious that \(E(\lambda q)\) does not change, but \(E(\lambda p)\) increases by one, so the right-hand side, like the left, increases by \(E(\lambda q)\). Thus the theorem still holds at the first value of \(\lambda\) that changes the two sides of the equation, hence at the second, the third, etc., and finally at every value below the least quantity that makes \(\lambda p\) and \(\lambda q\) integers at the same time. Thus, since the theorem is true for \(\lambda = 0\), it also holds for all values of \(\lambda\) less than the assumed limit.

If we drop the restriction on \(\lambda\), I observe that every time, as this quantity increases continuously, \(\lambda p\) and \(\lambda q\) become integers at the same time, the expression
\[\sum_{\omega=0}^{\omega=E(\lambda q)} E\left(\omega\frac{p}{q}\right) + \sum_{\omega=0}^{\omega=E(\lambda p)} E\left(\omega\frac{q}{p}\right)\]
\NFolio{S2}{180}will increase by
\[E(\lambda p) + E(\lambda q) = \lambda p + \lambda q,\]
while \(E(\lambda p) E(\lambda q)\) will increase only by
\[\lambda p \lambda q - (\lambda p - 1)(\lambda q - 1) = \lambda p + \lambda q - 1.\]
Consequently, for all values of \(\lambda\) we shall have the following equality:
\[\sum_{\omega=0}^{\omega=E(\lambda q)} E\left(\omega\frac{p}{q}\right) + \sum_{\omega=0}^{\omega=E(\lambda p)} E\left(\omega\frac{q}{p}\right) = E(\lambda p) E(\lambda q) + L,\]
where \(L\) is the number of times \(px\) and \(qx\) become integers as \(x\) increases from zero to \(\lambda\), or, if you like, the number of positive solutions less than \(\lambda\) of the equation
\[(p + q)x = E(px) + E(qx).\]

Now suppose that \(p\) and \(q\) are integers and that \(\lambda = \frac{k'}{k}\), with \(k\) and \(k'\) also integers and with the condition \(k' < k\). Denote the least positive residues of \(p\) and \(q\) modulo \(k\) by \(e\) and \(f\), and suppose that the quantities \(k'e\) and \(k'f\) are both less than \(k\). The theorem then takes the following form:
\[\sum_{\omega=0}^{\omega=\frac{k'(q-f)}{k}} E\left(\omega\frac{p}{q}\right) + \sum_{\omega=0}^{\omega=\frac{k'(p-e)}{k}} E\left(\omega\frac{q}{p}\right) = \left(\frac{k'}{k}\right)^2 (p - e)(q - f).\]
When \(e = 1\), \(f = 1\), the inequalities \(k'e < k\), \(k'f < k\) each hold, and we get the equation
\[\sum_{\omega=0}^{\omega=\frac{k'(q-1)}{k}} E\left(\omega\frac{p}{q}\right) + \sum_{\omega=0}^{\omega=\frac{k'(p-1)}{k}} E\left(\omega\frac{q}{p}\right) = \frac{k'^2(p - 1)(q - 1)}{k^2},\]
which gives Eisenstein's theorem on putting \(k' = 1\). We also see that if \(e\) and \(f\) are the least residues of \(p\) and \(q\) modulo \(k\), we shall always have
\[\sum_{\omega=0}^{\omega=\frac{q-f}{k}} E\left(\omega\frac{p}{q}\right) + \sum_{\omega=0}^{\omega=\frac{p-e}{k}} E\left(\omega\frac{q}{p}\right) = \frac{(p - e)(q - f)}{k^2}.\]
It seemed to me that so simple a proof of the fundamental proposition of the theory of quadratic residues, by the use of a continuous variable---one might almost call the proof intuitive---might be of some interest to geometers.

\UnitStart{31}{PAPER 31}{31. On Poncelet's Approximate Linear Valuation of Surd Forms}
\NFolio{S2}{181}\PaperTitle{On Poncelet's Approximate Linear Valuation of Surd Forms}
\SourceLine{\emph{Philosophical Magazine}, \textsc{xx}. (1860), pp. 203--222.}
M. \textsc{Poncelet's} method of approximately representing surd forms, and more particularly the square roots of homogeneous quadratic functions, by linear functions of the variables, is given in \emph{Crelle's Journal}, Vol. \textsc{xiii}. 1834, pp. 277--291, under the title “Sur la Valeur approchée des radicaux.” By this method, as applied to two variables, the resultant of two forces in a plane may be approximately expressed as a linear function of its two components, a case fully considered by M. Poncelet; and tables have been worked out applicable to this case, which appear to have been found of great utility in some important problems of mechanical and practical engineering. But the illustrious author of this beautiful method has left his theory imperfect in respect of its application to three variables.

To supply this slight but not unimportant omission, and to indicate how this more general case admits of being treated, more especially with reference to the approximate representation of the resultant of three forces in space as a linear function of its three components, is the object of this communication. At the close of the memoir referred to, M. Poncelet uses these words:---“Il serait inutile de pousser plus loin cet examen (referring to a discussion of the form \(\surd(a^2 - b^2)\)), attendu que dans les applications de la mécanique aux machines les radicaux de la forme \(\surd(a^2 - b^2)\) sont rarement à considérer. Nous en dirons autant de ceux de la forme \(\surd(a^2 + b^2 + c^2)\), qui représentent la résultante de trois forces rectangulaires entre elles et situées dans l'espace. D'ailleurs, si l'on connait les limites entre lesquelles demeurent compris les rapports des composantes \(a\), \(b\), \(c\), ou de leurs résultantes partielles \(\surd(a^2 + b^2)\), \&c., on pourra toujours ramener ce cas au premier de ceux que nous avons examinés,” meaning to the case of \(\surd(a^2 + b^2)\). Now, in the first place, it is not clear how this reduction can be effected in general, or indeed in the vast majority of cases that might be proposed. For instance, if we have given \NFolio{S2}{182}\(a < \surd(b^2 + c^2)\), \(a > b\), \(a > c\), I do not see how after, according to M. Poncelet's process, \(\surd(a^2 + b^2 + c^2)\) is put under the form \(\alpha a + \beta\surd(b^2 + c^2)\) by aid of the limit \(a < \surd(b^2 + c^2)\), any use can be made of the other limits \(a > b\), \(a > c\) in further reducing this to the ultimate form \(\alpha a + \alpha'\beta b + \beta'\beta c\). Or if we take the still simpler case, where \(a\), \(b\), \(c\) are left unlimited, in whatever way we attempt to proceed we shall obtain different approximations, according to the order in which we effect the successive reductions.

Furthermore, in those few exceptional cases where the process indicated by M. Poncelet leads to the use of all the limits given, the form arrived at is not and never can be the true \emph{best} form, defined as such, according to M. Poncelet's own principles, as that which within the given limits has its \emph{maximum} proportional error the least possible. Thus M. Poncelet indicates as the linear form for \(\surd(a^2 + b^2 + c^2)\), when the given limits are \(a^2 > b^2 + c^2\), \(b^2 > c^2\), \(\cdot 96046a + \cdot 38201b + \cdot 15827c\), with a maximum error textually quoted from his memoir, \(\cdot 0507\). It will be seen hereafter that the true best linear form gives a maximum error about one-tenth less than this. But it would be quite easy to give examples in which the maximum error by Poncelet's process should exceed in an indefinite proportion the necessary maximum error. This, for instance, would be the case if we imposed the limitations
\[x^2 + y^2 > \lambda z^2, \quad y^2 + z^2 > \lambda x^2, \quad z^2 + x^2 > \lambda y^2,\]
on taking \(\lambda\) inferior but indefinitely near to 2.

The geometrical method of demonstration given by M. Poncelet for the case of two variables, labours under the inconvenience of \emph{beginning} with a figure of three dimensions, and consequently does not admit of being carried beyond that case, although the results for three variables geometrically stated, when the conditions of the question are set under an appropriate form, are precisely analogous to that obtained by M. Poncelet for two variables; for whilst his construction is begun in space, his result subsides to a representation \emph{in plano}. But between these two cases there is a very marked distinction; which is, that whilst for a surd radical with two variables every change in the limits proposed gives rise to a change in the corresponding linear form, such is never the case with a surd form with three or more variables, unless the limits be expressed by a \emph{single linear} inequality between the variables which enter into the surd form, and the surd form itself. Thus, for instance, if \(\surd(x^2 + y^2 + z^2)\) is to be represented linearly within the limits \(z > x\), \(z > y\) (for greater conciseness I throughout suppose the variables to be positive), the linear representation will be precisely the same as for the single limit \(z > \surd(x^2 + y^2)\), or, which is the same thing, \(z - \surd\frac{1}{2} \surd(x^2 + y^2 + z^2) > 0\); and accordingly for the problem with three variables there is usually a preliminary question to be solved, namely, to find the single inequality of the \NFolio{S2}{183}kind proposed which involves the satisfaction of the given limits, and is capable of being substituted for them without increasing the maximum proportional error. This preliminary question may be reduced, as will be seen, to an elementary geometrical form, and is strictly tantamount to the problem following:---Imagine a pincushion with a number of pins stuck into it, to find the least ring which can be made to take them all in,---a problem proposed by myself some four or five years ago with reference to points in a plane, in the \emph{Quarterly Mathematical Journal}, and of which Professor Peirce of Cambridge University, U.S., has favoured me with a complete solution, which is equally applicable to the sphere, the case with which we shall be principally concerned in what follows.

I shall begin, then, with supposing \(R\) to be an integer homogeneous quadratic function of \(x\), \(y\), \(z\), where \(x\), \(y\), \(z\), \(R\) are subject to the linear inequality \(Ax + By + Cz - \surd R > 0\). The geometrical solution, as such, will be seen to be equally applicable to the case of two, and the analytical representation to which it leads to any number of variables.

The problem to be solved is to find a linear form \(Lx + My + Nz\) such that the greatest value of \(\frac{Lx + My + Nz}{\surd R} - 1\) shall have the least possible arithmetical magnitude, without regard to \emph{sign} as positive or negative, for all values of \(x\), \(y\), \(z\) satisfying the proposed inequality.

It is clear that, as the entire question is one of ratios, we may subject \(x\), \(y\), \(z\) to the condition expressed by \(R = 1\) without affecting the result; in other words, we may consider \(x\), \(y\), \(z\) as the coordinates of a point limited to lie on the segment of the surface \(R = 1\) cut off by the plane \(Ax + By + Cz = 1\). Suppose, then, that \(Lx + My + Nz\) is the linear form sought. The proportional error is \(Lx + My + Nz - 1\); so that if we draw the plane
\[Lx + My + Nz - 1 = 0,\]
the error is expressible geometrically (paying no attention to sign) as the quotient of the perpendicular upon this plane from any point \(x\), \(y\), \(z\) in the segment, namely, \(\frac{Lx + My + Nz - 1}{\surd(L^2 + M^2 + N^2)}\), divided by the perpendicular from the origin to the same plane, namely, \(\frac{1}{\surd(L^2 + M^2 + N^2)}\). Hence, then, the geometrical question to be resolved is simply to draw a plane for which the greatest value of this quotient, restricted to points within the segment, shall be the least possible. From this it is immediately seen to follow, that the portion of the surface cut off by the plane \(Lx + My + Nz - 1 = 0\) must be a portion of the segment cut off by the given plane \(Ax + By + Cz - 1 = 0\). And its actual position may be determined by means of a principle generally known, but which, as it will occupy but a few words, it may be well to deduce from first principles.

\NFolio{S2}{184}Suppose there are \((r + 1)\) quantities, each containing the same system of \(r\) parameters; for greater brevity, say three quantities, \(p\), \(q\), \(r\), each functions of the same two parameters \(\lambda\), \(\mu\): let us call the greatest of the quantities \(p\), \(q\), \(r\), corresponding to assigned values of \(\lambda\), \(\mu\), the \emph{dominant}; so that, according as we change \(\lambda\), \(\mu\), the name of the dominant is liable to change; and that we wish to find \(M\) the minimum value of the dominant upon the supposition that the variations of \(p\), \(q\), \(r\) in respect to \(\lambda\) or \(\mu\) are never simultaneously zero, and may be made positive or negative at will; then \(M\) will be found from the equations \(M = p = q = r\). For if we had \(M = p\) and \(p > q\), \(p > r\), by varying at will \(\lambda\) or \(\mu\) we could make \(\delta p\) negative; and consequently since by hypothesis \(p\) differs sensibly from \(q\) and \(r\), the dominant of \(p + \delta p\), \(q + \delta q\), \(r + \delta r\) would necessarily be less than that of \(p\), \(q\), \(r\), and thus \(M\) would not be the minimum dominant.

In like manner, if \(M = p = q\), \(p > r\), we could by means of the equations
\[\begin{gathered} \frac{dp}{d\lambda} \delta\lambda + \frac{dp}{d\mu} \delta\mu = - \epsilon, \\ \frac{dq}{d\lambda} \delta\lambda + \frac{dq}{d\mu} \delta\mu = - \eta, \end{gathered}\]
so determine \(\delta\lambda\), \(\delta\mu\) as to diminish simultaneously \(p\) and \(q\); and thus the dominant of \(p - \epsilon\), \(q - \eta\), \(r + \delta r\) would, as before, be less than that of \(p\), \(q\), \(r\). The same reasoning applies to any number \((r + 1)\) functions of \(r\) variables. And if the number of functions should exceed \(r + 1\), it would still serve to show that when the dominant is a minimum, \((r + 1)\) out of the whole number of the functions must all alike represent that dominant. Thus leaving for a moment in our original problem the case of three variables, and going down to that of only two variables, in which case we have to deal with a curve of the second order in lieu of a surface, and are to suppose that a segment of such curve is cut off by a right line \(A\), and are required to draw another right line \(B\) such that the maximum square of the quotient of a perpendicular upon \(B\) from any point in the segment by the perpendicular from the centre upon \(B\) is to be a minimum, we evidently have to solve the same problem as if we had to find the least value of the dominant of three quantities involving two parameters, two being the number of constants required to fix the line \(B\); those three quantities being the squares of the fractions whose numerators are the three perpendiculars from the extremities of \(A\), and from the vertex of the arc cut off by \(B\) upon \(B\), and their denominators the perpendicular upon \(B\) from the origin; accordingly the line \(B\) must be so chosen as to make the three perpendiculars in the numerators, without reference to sign, all equal, so that \(B\) is parallel to \(A\), and bisects the sagitta of the segment cut off by \(A\), that is, the longest perpendicular from any point in the segment upon \(A\).

\NFolio{S2}{185}In the case of \(R\) being, as originally supposed, a function of \(x\), \(y\), \(z\), we may take an indefinite number of points in the section of the surface \(R = 1\) made by the plane \(Ax + By + Cz - 1 = 0\), and the summit of the segment made by the plane to be determined \(Lx + My + Nz = 1\), and may show by the same reasoning as above (there being now three parameters) that four of these perpendiculars must be equal \emph{inter se}, which proves, to begin with, that at all events the two planes must be parallel; and then the reasoning applied to two functions of one parameter will further show that this plane must bisect the sagitta of the segment cut off by the \emph{given plane} \(Ax + By + Cz - 1 = 0\)\Fn{The absolute liberty of the plane sought for (\(Lx + My + Nz = 1\)) to take up all positions in space, and the absence of singular points in the segment cut off by the plane \(Ax + By + Cz = 1\), suffice to show that the conditions of variation necessary for the legitimate application of the theorem employed above are satisfied. If the minimum dominant is not at one of the \emph{points of equality} given by the theorem, it must lie either at some minimum, or at all events at some singular point of one of the functions of the system to which the dominant belongs, or else at some point corresponding to the contour, so to say, if there be one, of the space within which the parameters are contained. In the case before us, the parameters, however chosen, to fix the position of the plane are perfectly independent, so that there is no limiting contour; and it is obvious that the functions representing the distances concerned from this variable plane have no maxima or minima values. I do not (nor ought I to) pretend to have presented the theoretical principles involved in the limitation of the general \emph{law of equality} with all the logical rigour and precision of which the subject might admit, as this would be beside my present object, which is not to call in question the grounds of admitted truth applicable to the question in hand, but to advance it one step further in the direction of practical application.}. And we have now a geometrical solution of the question, which it is important to observe is in general, but, as will be presently seen, not universally applicable to the case when the limiting relations of \(x\), \(y\), \(z\) are defined by means of the position of a variable point limited to lie within a triangular area upon the surface \(R = 1\), whose sides are determined by the traces upon that surface of three planes drawn through the origin; the plane drawn through the angular points of this triangle will then take the place of the plane \(Ax + By + Cz - 1 = 0\) in the preceding investigation.

The next thing to be done is to obtain the quantities \(L\), \(M\), \(N\) in terms of \(A\), \(B\), \(C\), and the coefficients of \(R\), which is an easy matter to accomplish. Let
\[R = ax^2 + by^2 + cz^2 + 2fyz + 2gzx + 2hxy = \phi(x, y, z),\]
and call \(\xi\), \(\eta\), \(\zeta\) the coordinates at the summit of the segment; the equation to the tangent plane at that point, which is of the form \(Ax + By + Cz = 0\Sic{185}\), will be identical with
\[(a\xi + h\eta + g\zeta)X + (h\xi + b\eta + f\zeta)Y + (g\xi + f\eta + c\zeta)Z = 1.\]
Hence
\[\begin{gathered} a\xi + h\eta + g\zeta = \frac{A}{\sigma}, \\ h\xi + b\eta + f\zeta = \frac{B}{\sigma}, \\ g\xi + f\eta + c\zeta = \frac{C}{\sigma}, \end{gathered}\]
and
\[\frac{A}{\sigma}\xi + \frac{B}{\sigma}\eta + \frac{C}{\sigma}\zeta = 1;\] \NFolio{S2}{186}and therefore
\[\frac{1}{\sigma^2}\frac{P\phi(A, B, C)}{\Delta\phi(A, B, C)} = 1,\]
where \(\Delta\phi\) is the \emph{discriminant}, and \(P\phi\) the \emph{polar reciprocal} of \(\phi(A, B, C)\). Hence
\[\sigma = \surd\frac{P}{\Delta}\FnM{en27},\]\FnT{en27}{We see from the above, that if \(Ax + By = 1\), or \(Ax + By + Cz = 1\) be the equation to the chordal line or plane of a segment of a line or surface of the second degree, the ratio of the perpendiculars to such line or plane from the centre of the line or surface and the vertex of the segment respectively, or, which is the same thing, of a ray to any point in the segment to the portion of this ray produced, intercepted between the line or surface and the tangent at the vertex, is expressed by \(\surd\Delta : \surd P\). It may at first sight appear strange that \(P\) should be of the \emph{form} of a \emph{contravariant} (in lieu of a covariant); but it must be remembered that the axes to which the line or surface and its chord are referred are supposed to be orthogonal, and for orthogonal substitutions, contravariants and covariants are indistinguishable.}
and the perpendicular upon the tangent plane is
\[\frac{1}{\surd(A^2 + B^2 + C^2)} \surd\frac{P}{\Delta}.\]
Consequently the mean between this and the perpendicular upon the given plane is
\[\frac{1}{\surd(A^2 + B^2 + C^2)} \frac{\surd P + \surd\Delta}{2\surd\Delta};\]
and therefore the equation to the plane required is
\[Ax + By + Cz = \frac{\surd P + \surd\Delta}{2\surd\Delta},\]
so that
\[L = \frac{2\surd\Delta}{\surd P + \surd\Delta} A, \quad M = \frac{2\surd\Delta}{\surd P + \surd\Delta} B, \quad N = \frac{2\surd\Delta}{\surd P + \surd\Delta} C,\]
\(Lx + My + Nz\) being the approximate representation of \(\surd\{\phi(x, y, z)\}\), and the maximum error being evidently
\[\frac{\surd P - \surd\Delta}{\surd P + \surd\Delta}.\]

These results are perfectly general, and apply to a quadratic radical of an integer homogeneous quadratic function of any number of variables; thus for \(\surd\{\phi(x,\penalty300  y,\penalty300  z,\penalty300  t)\}\) the linear representative form is
\[\frac{2\surd\Delta.A}{\surd P + \surd\Delta} x + \frac{2\surd\Delta.B}{\surd P + \surd\Delta} y + \frac{2\surd\Delta.C}{\surd P + \surd\Delta} z + \frac{2\surd\Delta.D}{\surd P + \surd\Delta} t,\] \NFolio{S2}{187}and the greatest proportional error is still
\[\frac{\surd P - \surd\Delta}{\surd P + \surd\Delta};\]
\(D\Sic{186}\) signifying the discriminant, and \(P\) the polar reciprocal of \(\phi(A,\penalty300  B,\penalty300  C,\penalty300  D)\).

For the sphere, the perpendicular upon any tangent plane being 1, the linear form ought to be that obtained from the equation \(Ax + By + Cz = K\), where
\[\frac{K}{\surd(A^2 + B^2 + C^2)} = \frac{1}{2}\left(1 + \frac{1}{\surd(A^2 + B^2 + C^2)}\right),\]
or
\[K = \frac{1}{2}\{\surd(A^2 + B^2 + C^2) + 1\},\]
that is to say, the approximation is
\[\frac{2A}{1 + \surd(A^2 + B^2 + C^2)} x + \text{\&c.},\]
the maximum error being
\[\frac{\surd(A^2 + B^2 + C^2) - 1}{\surd(A^2 + B^2 + C^2) + 1},\]
which is easily seen to agree with the general formulæ above given.

When, as is usually the case in applying these results, the plane \(Ax + By + Cz - 1 = 0\) is not directly given, but is to be found as the plane passing through three given points whose coordinates are \(a\), \(b\), \(c\); \(a'\), \(b'\), \(c'\); \(a''\), \(b''\), \(c''\) respectively, we may use the equations
\[A = \frac{F}{Q}, \quad B = \frac{G}{Q}, \quad C = \frac{H}{Q},\]
where
\[\begin{aligned} F & = (b'c'' - b''c') + (b''c - bc'') + (bc' - b'c), \\ G & = (c'a'' - c''a') + (c''a - ca'') + (ca' - c'a), \\ H & = (a'b'' - a''b') + (a''b - ab'') + (ab' - a'b), \end{aligned}\]
\[Q = \begin{vmatrix} a, & b, & c \\ a', & b', & c' \\ a'', & b'', & c'' \end{vmatrix}.\]

But it may also sometimes be needful in practice, as will presently appear, to determine the plane with immediate reference to only two points upon the surface.

\NFolio{S2}{188}\Head{\emph{Application to the surd form which represents the resultant of three forces at right angles to each other.}}
Here \(R = \surd(x^2 + y^2 + z^2)\), and \(R = 1\) represents a sphere. Two cases will be shown to arise. The first, the more frequent one, is that already alluded to, where a limiting plane has to be drawn through three given points. For this case, using \(F\), \(G\), \(H\) in the sense in which they have immediately above been employed, the linear representation of \(\surd(x^2 + y^2 + z^2)\) becomes
\[\frac{2F}{Q + N} x + \frac{2G}{Q + N} y + \frac{2H}{Q + N} z,\]
with a maximum proportional error
\[\frac{N - Q}{N + Q},\]
\(N\) representing
\[\surd(F^2 + G^2 + H^2).\]
The second case is where the limiting plane has to be drawn through two points upon the sphere so as to cut it in a circle, of which the line joining the two points is a diameter.

In this case, calling the coordinates of the two points respectively \(\alpha\), \(\beta\), \(\gamma\); \(\alpha'\), \(\beta'\), \(\gamma'\), and writing \(\alpha\alpha' + \beta\beta' + \gamma\gamma' = m\), it is easily seen that the perpendicular upon the limiting plane is \(\surd\frac{1 + m}{2}\), and consequently the perpendicular upon the plane
\[Lx + My + Nz = 1 \text{ is } \frac{1}{2}\left\{1 + \frac{\surd(1 + m)}{2}\Sic{187}\right\}.\]
Also this plane being parallel to the limiting plane, is perpendicular to the line joining the origin to the point
\[x : y : z :: \frac{\alpha + \alpha'}{2} : \frac{\beta + \beta'}{2} : \frac{\gamma + \gamma'}{2},\]
and therefore
\[L = \frac{\alpha + \alpha'}{\rho}, \quad M = \frac{\beta + \beta'}{\rho}, \quad N = \frac{\gamma + \gamma'}{\rho},\]
and
\[\frac{\rho}{\surd\{(\alpha + \alpha')^2 + (\beta + \beta')^2 + (\gamma + \gamma')^2\}} = \frac{1}{2}\left\{1 + \surd\frac{1 + m}{2}\right\};\]
that is to say,
\[\begin{aligned} \rho & = \surd\{2(1 + m)\}.\frac{1}{2}\left(1 + \surd\frac{1 + m}{2}\right) \\ & = \frac{1}{2}[\surd\{2(1 + m)\} + (1 + m)]; \end{aligned}\] \NFolio{S2}{189}so that the linear form required is
\[[\surd\{2(1 + m)\} + 1 + m]\Sic{188}\left\{\frac{\alpha + \alpha'}{2} x + \frac{\beta + \beta'}{2} y + \frac{\gamma + \gamma'}{2} z\right\},\]
with a maximum proportional error
\[\frac{\surd 2 - \surd(1 + m)}{\surd 2 + \surd(1 + m)}.\]
(\(m\) is of course identical with the cosine of the angle between the radii joining the two given points.)

\FigLine{\Fig{S2_189}{}}
The conditions of inequality which obtain between \(x\), \(y\), \(z\) may be, and usually will be, such as correspond to the limitation of the point \((x, y, z)\) to an area contained within a triangle or polygon upon the surface of the sphere. Thus take \(X\), \(Y\), \(Z\) each a quadrant apart from the other, the points where the surface of the sphere \(x^2 + y^2 + z^2 = 1\) is pierced by the axes. If no limitation is placed upon the values of \(x\), \(y\), \(z\) further than the one throughout supposed of their remaining always positive, the limiting area will be \(XYZ\). If we suppose
\[z > k\surd(x^2 + y^2),\]
we may take \(\tan XK = k\), and drawing the small circle \(KK'\), \(ZKK'\) will be the limiting area; if, again, \(z < k\surd(x^2 + y^2)\), \(KK'YX\) will be the limiting area; if, again, \(z < k\surd(x^2 + y^2)\), \(z > lx\), \(z > my\) be the limiting conditions, taking \(\tan LX = l\), \(\tan MY = m\), and drawing \(LY\), \(XM\) to intersect in \(O\), \(KK'MOL\) will be the corresponding area, and so in general. Even so simple a set of conditions as \(z > x\), \(z > y\) it is seen will give rise to a quadrilateral area, limited in the figure by \(ZLOM\), when \(ZL = ZM = 45^{\circ}\). Thus, then, we approach the preliminary question to which allusion has been already made, which is to determine the \emph{least circle} that will cut off from a given sphere a segment containing a given system of points lying upon it. The solution is precisely the same, substituting arcs of great circles for right lines, as the problem of drawing upon a plane the least circle containing a set of points given in the plane.

We may, in the first place, obviously reject all those points that are contained within the contour formed by arcs joining the remaining points, so that the case of points lying at the angles of a convex polygon alone remains to be studied. Now if we confine our attention even to the simplest case of a system of three points, we shall see at once that two cases arise. If a circle be drawn through them, and these three points do not lie in the same semicircle, no smaller circle than this can be drawn to contain the \NFolio{S2}{190}three; but if they do lie in the same semicircle, it is obvious that a circle described upon the line joining the outer two as a diameter will be smaller than the circle passing through all three, and will contain them all. It was this simple but striking fact in the geometry of situation which led me to propose the question for any number of points in the \emph{Quarterly Mathematical Journal}; and as Prof. Peirce's exhaustive method of solution has not appeared in print, I may take this occasion of presenting it.

\FigLine{\Fig{S2_190}{}}
Let \(A\), \(Z\), \(B\), \(C\), \(D\), \(E\) be the given points. Let \(AZB\) be a circle whose centre is\Sic{189} drawn through \(A\), \(Z\), \(B\), chosen so as to include all the others; then if \(A\), \(Z\), \(B\) are not contained in the same semicircle, \(AZB\) is the circle required. But if \(AZB\) be less than a semicircle, as in the figure, we may first reject the consideration of all the points contained between the arc \(AB\) and its chord. We must then find \(O'\), \(O''\), \&c., the centres of the circles passing through \(A\), \(B\), \(C\); \(A\), \(B\), \(D\), \&c.: these will all lie in the same straight line \(O'O''O\). Selecting the one nearest to \(O\), say \(O''\), we describe the corresponding circle, in which \(AC\) will now take the place of \(AB\) in the former circle. If the points \(A\), \(B\), \(C\) are not contained in less than a semicircle, that is, if \(ABC\) is an acute-angled or right-angled triangle, \(ABC\) is the circle required; but if they do lie within the same semicircle so that \(ABC\) forms an obtuse angle, \(B\) will now have to be rejected, and we must find a new centre as before, and so on continually. By this process we must inevitably at last exhaust all the given points; and the final circle so obtained will be the circle sought, unless the three points through which it has been drawn are distributed over the same semicircle, in which case the circle required is that described upon the chord joining the two extreme points as its diameter. The solution will evidently be \emph{unique}, and (as already hinted at) merely require the construction upon the sphere either of a circle passing through a certain set of three out of all the given points, or else passing through only two of them, so as to be perpendicular to the radius bisecting their joining line.

If we imagine an india-rubber band (similar, we may suppose, in form to a “parlour quoit” but more elastic) having the faculty of maintaining its figure always circular, or which is more simple in the case before us, capable of maintaining itself in the same plane, and imagine this sufficiently stretched over the surface of the sphere to contain all the given points (represented by very minute pins' heads given upon it), this band will by its contraction upon the surface of the sphere, however originally placed, imitate the steps of Prof. Peirce's method of solution; and after (it may be) passing through and quitting successive sets of three points, come to a position of \emph{geometrical equilibrium}, either when its circumference contains a triad of the \NFolio{S2}{191}given points lying at the angles of an acute-angled triangle, or a duad at the extremities of one of its diameters\Fn{The annexed is a more complete and, I think, a correct account of what would happen to the band under the supposed conditions. It will begin to move parallel to its own plane, and continue so to do until it comes in contact with one of the physical points (call it \(A\)) upon the surface of the sphere. Supposing that the position of equilibrium is not then attained by the band passing at the same moment through \emph{one} other point at the opposite extremity of a diameter to \(A\), or through \emph{two} other of the given points forming a non-obtuse-angled triangle with \(A\), it will begin to revolve (always contracting the while) about a tangent at \(A\) to its intersection with the sphere as an axis, until it meets a second of the given points, say \(B\). If the line \(AB\) is a diameter of the band, \emph{cadit quæstio}, the problem is solved. If not, the band will go on further contracting, revolving meanwhile round \(AB\) as an axis until either \(AB\) \emph{becomes} a diameter in virtue of the contraction of the band's dimensions (and so the problem is solved), or else before this can take place the band is arrested at a third point \(C\), either forming a non-obtuse-angled triangle with \(AB\) and so solving the problem, or else an obtuse-angled triangle with \(AB\) and lying exterior to the arc \(AB\) on one side of it or the other; on the latter supposition the line joining \(C\) with the extremity of \(AB\) nearest to it, will (it appears to me) form a new axis of rotation for the band, which will quit the further extremity of the old axis, and thus the motion will continue with an intermitting change of axes, until at last the band either finds out for itself an axis which in the course of the contraction becomes a diameter, or else brings the band into contact with a third point forming a non-obtuse-angled triangle with such axis, in either of which cases the minimum periphery is attained, the contraction comes to an end, and the problem is solved.}.

The following observation, which constitutes a veritable theorem, and is presupposed in Prof. Peirce's solution, is very important:---“Any circle being found which, either passing through three of the given points such that no two of their joining lines form an obtuse angle, or which described upon the line joining two of the given points as a diameter, includes all the rest, is the minimum circle which contains all the points of the given cluster; so that one, and only one, circle exists satisfying the above \emph{alternative} condition.”

It may be instructive to proceed to the application of the method now fully explained to some of the more salient cases of inequality, it being understood that these cases are given to afford some general notion of the precision of the method, and by no means as specimens of such as it would be applied to in practice, for which the limits I shall suppose would be far too wide to furnish any useful result.

\emph{Example} 1. \(x\), \(y\), \(z\) unlimited. Here the values of \(F\), \(G\), \(H\), \(Q\) are the minor determinants of the matrix,
\[\begin{vmatrix} 1, & 0, & 0, & \bar{1} \\ 0, & 1, & 0, & \bar{1} \\ 0, & 0, & 1, & \bar{1} \end{vmatrix}\]
\(F = G = H = 1\), \(Q = 1\), and the linear approximation to \(\surd(x^2 + y^2 + z^2)\) becomes \(\frac{2}{\surd 3 + 1} x + \text{\&c.}\), or \((\surd 3 - 1)x + (\surd 3 - 1)y + (\surd 3 - 1)z\), or say
\[\cdot 73025x + \cdot 73025y + \cdot 73025z\Sic{190},\] \NFolio{S2}{192}with a maximum proportional error
\[\frac{\surd 3 - 1}{\surd 3 + 1}, \text{ or } 2 - \surd 3 = \cdot 26895\Sic{191}.\]
The corresponding error for \(\surd(x^2 + y^2)\) under the form \(\cdot 8284x + \cdot 8284y\) is \(\cdot 17160\), or about two-thirds of the one in question\Fn{It would have been more exact to have treated this as a case of a circle to be drawn through four points, namely, \(Z\) the middle points of \(ZX\), \(ZY\) and the middle or lowest point (in reference to \(Z\)) of the small circle drawn through these two, and having \(Z\) for its pole. But it is easily seen that the small circle drawn through the three former will contain the one last named, for the tangent of its circular radius will be \(\surd 2 \times \tan \frac{45^{\circ}}{2}\), and consequently its summit will be further from \(Z\) than from the point in question. A similar remark applies to the subsequent and some other examples.}.

\emph{Example} 2. \(z > \surd(y^2 + x^2)\). Here the determining matrix is
\[\begin{vmatrix} 0, & 0, & 1, & \bar{1} \\ 0, & \surd\frac{1}{2}, & \surd\frac{1}{2}, & \bar{1} \\ \surd\frac{1}{2}, & 0, & \surd\frac{1}{2}, & \bar{1} \end{vmatrix}\]
\[\begin{gathered} F = G = \surd\frac{1}{2} - \frac{1}{2} = \cdot 207107 \\ H = \frac{1}{2} \\ Q = \frac{1}{2} \\ N^2 = F^2 + G^2 + H^2 = 1 - \surd\frac{1}{2} = \cdot 292893 \\ N = \cdot 541196 \\ N + Q = 1\cdot 041196 \quad N - Q = \cdot 041196. \end{gathered}\]
Thus the linear approximation becomes
\[\cdot 397825x + \cdot 397825y + \cdot 960430z,\]
with a maximum error \(\cdot 039493\).

\emph{Example} 3. \(z > \surd(y^2 + x^2)\), \(y > x\). This is M. Poncelet's example (\emph{Crelle}, Vol. \textsc{xiii}. p. 291). His \(a\), \(b\), \(c\) correspond respectively with my \(z\), \(y\), \(x\); there are some misprints in line 6 of this page (in M. Poncelet's Memoir) which may perplex the reader; it is intended to stand thus:
\[\delta\surd(a^2 + b^2 + c^2) + \beta\delta'\surd(b^2 + c^2) = \surd(a^2 + b^2 + c^2).\left(\delta + \beta\delta'\surd\frac{b^2 + c^2}{a^2 + b^2 + c^2}\right).\]
Here the determining matrix corresponds to the area \(ZKN\) (the coordinates of \(N\) being found from the equations \(z^2 = x^2 + y^2\), \(y = x\), \(z^2 + x^2 + y^2 = 1\)), and the matrix will be as subjoined.
\NFolio{S2}{193}\[\begin{vmatrix} 0, & 0, & 1, & \bar{1} \\ 0, & \surd\frac{1}{2}, & \surd\frac{1}{2}, & \bar{1} \\ \frac{1}{2}, & \frac{1}{2}, & \surd\frac{1}{2}, & \bar{1} \end{vmatrix}.\]
\[\begin{aligned} F & = \surd\frac{1}{2} + \frac{1}{2}\surd\frac{1}{2} - \frac{1}{2} - \frac{1}{2} = 3\surd\frac{1}{8} - 1 = \cdot 060660 \\ G & = \frac{1}{2} - \frac{1}{2}\surd\frac{1}{2} = \frac{1}{2} - \surd\frac{1}{8} = \cdot 146447 \\ H & = \frac{1}{2}\surd\frac{1}{2} = \cdot 353553 \\ Q & = \frac{1}{2}\surd\frac{1}{2} = \cdot 353553 \\ N^2 & = F^2 + G^2 + H^2 = \frac{17}{8} + \frac{3}{8} + \frac{1}{8} - 7\surd\frac{1}{8} \\ & = \frac{21}{8} - \frac{1}{2}\surd 24\cdot 5 \\ & = 2\cdot 625 - 2\cdot 474874 \\ & = \cdot 150126 \end{aligned}\]
\[N = \cdot 387461, \quad N + Q = \cdot 741014, \quad N - Q = \cdot 033908.\]

The maximum error therefore is \(\frac{33908}{741014} = \cdot 0457\), or about one-tenth less than that given by M. Poncelet's form.
\[\begin{aligned} \frac{2F}{N + Q} & = \frac{6066}{37051} = \cdot 1637, \\ \frac{2G}{N + Q} & = \frac{14645}{37051} = \cdot 3953, \\ \frac{2H}{N + Q} & = \frac{35355}{37051} = \cdot 9542. \end{aligned}\]

The last of these quantities is less, the first two greater, than the corresponding coefficients in M. Poncelet's form.

\emph{Examples} 4 \emph{and} 5. The inequality system, \(\surd(x^2 + y^2) > z > y > x\), is represented by the triangle \(KNQ\Sic{192}\), and the corresponding determining matrix will be
\[\begin{vmatrix} 0, & \surd\frac{1}{2}, & \surd\frac{1}{2}, & \bar{1} \\ \frac{1}{2}, & \frac{1}{2}, & \surd\frac{1}{2}, & \bar{1} \\ \surd\frac{1}{3}, & \surd\frac{1}{3}, & \surd\frac{1}{3}, & \bar{1} \end{vmatrix}.\]

So, too, the inequality system, \(\surd(x^2 + y^2) < z < y\Sic{193} > x\), has for its locus the triangle \(ZKN\), its determining matrix
\[\begin{vmatrix} 0, & \surd\frac{1}{2}, & \surd\frac{1}{2}, & \bar{1} \\ \frac{1}{2}, & \frac{1}{2}, & \surd\frac{1}{2}, & \bar{1} \\ 0, & 0, & 1, & \bar{1} \end{vmatrix}.\]

It would be superfluous to go on multiplying numerical examples, that may be left to those who feel the want of the Tables which this method affords. If the limiting conditions were supposed to be \(z > y\), \(z > x\), this \NFolio{S2}{194}would correspond to the quadrilateral \(ZK'OK\) in the last figure: it may easily be ascertained that a circle passing through \(K'ZK\) would contain \(O\), and would have its centre between \(N\) and \(Z\). Hence by the application of Peirce's law, we know that the minimum circle in this case is that which can be drawn through \(K'ZK\), and consequently the linear form and maximum error will be precisely the same as for the simpler case already considered, \(z > \surd(x^2 + y^2)\). On the other hand, if the conditions imposed were simply \(z < x\), \(z < y\) (conditions, be it remembered, far wider than ever would be admitted in practice), the limiting figure becomes \(XOY\); and since \(MO < MX\) or \(MY\), the centre of the circle through \(XOY\) would fall under \(XY\), so that the limiting circle in this case would be that having \(M\) for its pole; the linear substitutive form would not contain \(z\), but would be the same as if \(z\) did not appear, namely \(\cdot 96046x + \cdot 960467y\), with \(\cdot 03954\) as the maximum proportional error. The same remark would apply to the system of conditions \(z < \lambda x\), \(z < \lambda y\) for any value of \(\lambda\) not inferior to \(\surd\frac{1}{2}\).

The conditions \(z > x\), \(z > y\), \(z < \surd(x^2 + y^2)\) would correspond to the limiting area \(KK'O\), which would give rise to the determining matrix,
\[\begin{vmatrix} 0, & \surd\frac{1}{2}, & \surd\frac{1}{2}, & \bar{1} \\ \surd\frac{1}{2}, & 0, & \surd\frac{1}{2}, & \bar{1} \\ \surd\frac{1}{3}, & \surd\frac{1}{3}, & \surd\frac{1}{3}, & \bar{1} \end{vmatrix}.\]
The condition \(z < \surd(x^2 + y^2)\) would correspond to a limiting area, \(KK'XY\). If \(KY\) be bisected in \(G\), and \(K'X\) in \(G'\), and \(G'Y\Sic{194}GX\) intersect in \(H\), it is obvious that a small circle may be described with \(H\) as its pole passing through all four points \(X\), \(Y\), \(K\), \(K'\), which will be the minimum circle of limitation. To assign the determining matrix, we may take any three of these four points, as, for example, \(Y\), \(X\), \(K\), which will give
\[\begin{vmatrix} 0, & 1, & 0, & \bar{1} \\ 1, & 0, & 0, & \bar{1} \\ \surd\frac{1}{2}, & 0, & \surd\frac{1}{2}, & \bar{1} \end{vmatrix}.\]
This gives
\[\begin{aligned} Q & = \surd\frac{1}{2} = \cdot 70711, \\ F & = \surd\frac{1}{2}, \quad G = \surd\frac{1}{2}, \quad H = 1 - \surd\frac{1}{2} = \cdot 29289, \\ N^2 & = \frac{5}{2} - \surd 2 = 1\cdot 085786, \\ N & = 1\cdot 04200, \\ N + Q & = 1\cdot 74911, \quad N - Q = \cdot 33489. \end{aligned}\]
The linear approximation is accordingly
\[\cdot 8090x + \cdot 8090y + \cdot 3351z\Sic{195},\]
with a maximum proportional error \(\cdot 1914\).

\NFolio{S2}{195}Finally, for \(z > y\), \(y > x\) the limiting triangle will be \(ZKO\), the determining matrix
\[\begin{vmatrix} 0, & 0, & 1, & \bar{1} \\ 0, & \surd\frac{1}{2}, & \surd\frac{1}{2}, & \bar{1} \\ \surd\frac{1}{3}, & \surd\frac{1}{3}, & \surd\frac{1}{3}, & \bar{1} \end{vmatrix}.\]
\[\begin{aligned} F & = \surd\frac{1}{2} - \surd\frac{1}{3} = \cdot 1297, \quad G = \surd\frac{1}{3}\{1 - \surd\frac{1}{2}\} = \cdot 1692, \\ H & = \surd\frac{1}{6} = \cdot 4082, \\ N^2 & = \frac{3}{2} - \surd\frac{2}{3} - \surd\frac{2}{9} = \cdot 21207, \\ N & = \cdot 4605, \quad N + Q = \cdot 8687, \\ Q & = \surd\frac{1}{6} = \cdot 4082, \quad N - Q = \cdot 0523. \end{aligned}\]

The linear approximation is \(\cdot 2986x + \cdot 3895y + \cdot 9397z\), with a maximum error \(\cdot 06\) (more precisely \(\cdot 0602\)). This is a trifle beyond half as much again as the maximum error of the best linear approximation to \(\surd(x^2 + y^2)\), subject to the limitation \(x > y\), which (see Poncelet's Memoir, p. 280) is a little under \(\cdot 04\).

Poncelet has shown that for \(\surd(x^2 + y^2)\), when \(x\), \(y\) are the coordinates of a point limited within a sector whose bounding radii make angles \(\phi\) and \(\psi\) with the axis of \(X\), the approximate linear form is
\[\frac{\cos \frac{1}{2}(\phi + \psi)}{\cos^2 \frac{\phi - \psi}{4}} x + \frac{\sin \frac{1}{2}(\phi + \psi)}{\cos^2 \frac{\phi - \psi}{4}} y,\]
with a maximum error \(\tan^2 \frac{\phi - \psi}{4}\).

In like manner it follows immediately from the method given in the text, that if the summit of the limiting segment make angles \(\lambda\), \(\mu\), \(\nu\) with the axes of \(X\), \(Y\), \(Z\), and its spherical radius be \(\rho\), the approximate expression for \(\surd(x^2 + y^2 + z^2)\) is
\[\frac{\cos \lambda}{\cos^2 \frac{\rho}{2}} x + \frac{\cos \mu}{\cos^2 \frac{\rho}{2}} y + \frac{\cos \nu}{\cos^2 \frac{\rho}{2}} z,\]
with a maximum error \(\tan^2 \frac{\rho}{2}\), which expressions are the precise analogues of the former, as will immediately appear from the consideration that the summit of the spherical segment corresponds with the centre of the circular arc.

As an example of the use of these formulæ, suppose the given limits to be
\[x < \surd(y^2 + z^2), \quad y < \surd(z^2 + x^2), \quad z < \surd(x^2 + y^2).\]

\NFolio{S2}{196}\FigLine{\Fig{S2_196a}{}}
If we bisect the quadrants \(XY\), \(YZ\), \(ZX\) in \(L\), \(N\), \(M\) respectively, the variable point will be limited to lie in \(LMN\), and the base of the corresponding segment will be the circle passing through \(LMN\) whose summit will be at \(E\), the point where the perpendicular to \(XY\) at \(L\) and the arc bisecting the angle \(X\) meet.

Here then we have
\[\begin{gathered} \rho = LE, \quad \lambda = \mu = \nu = XE, \\ \tan \rho = \cos 45^{\circ} = \surd\frac{1}{2}, \quad \cot \lambda = \surd\frac{1}{2}, \\ \cos \rho = \surd\frac{2}{3}, \quad \cos^2 \frac{\rho}{2} = \frac{1}{2}\{1 + \surd\frac{2}{3}\}, \quad \cos \lambda = \surd\frac{1}{3}, \\ \tan^2 \frac{\rho}{2} = \frac{\surd 3 - \surd 2}{\surd 3 + \surd 2}. \end{gathered}\]

Hence the linear approximation is
\[\begin{aligned} \frac{2}{\surd 3 + \surd 2}(x + y + z) & = 2(\surd 3 - \surd 2)\{x + y + z\} \\ & = \cdot 6356744(x + y + z), \end{aligned}\]
with a maximum proportional error \(5 - \surd 24 = \cdot 10102\).

More generally, if we assume the system of conditions
\[\surd(x^2 + y^2) > cz, \quad \surd(y^2 + z^2) > cx, \quad \surd(z^2 + x^2) > cy,\]
\(c\) being any number intermediate between 1 and \(\surd 2\), if in the figure annexed, we take \(\tan ZK = \tan ZK' = c\), and join \(KK'\) by a small circle intersecting \(YM\), which bisects \(ZX\), in \(R\), \(O\) remaining still the summit of \(XZY\), it is easy to perceive that the limiting area will be included within the triangular space cut out between \(KK'\) and the two other analogous small circles; \(\lambda\), \(\mu\), \(\nu\) will remain the same as before, and \(OR\) will represent \(\rho\). Accordingly we have from the quadrantal triangle \(ZYR\),
\[\cos ZR = \sin RY \cos RYZ,\]
that is
\[\sin RY = \surd\frac{2}{c^2 + 1};\]
therefore
\[RY = \tan^{-1} \surd\frac{2}{c^2 - 1},\]
\[\begin{aligned} \tan \rho = \tan RO = \tan(RY - OY) & = \frac{\surd\left(\frac{2}{c^2 - 1}\right) - \surd 2}{1 - \frac{2}{\surd(c^2 - 1)}} \\ & = \surd 2 \left\{\frac{1 - \surd(c^2 - 1)}{\surd(c^2 - 1) - 2}\right\}. \end{aligned}\] \NFolio{S2}{197}When \(c = \surd 2\), this vanishes; and when \(c > \surd 2\), the conditions become incompatible.

\FigLine{\Fig{S2_196b}{}}
The equations \(\tan \phi = \surd\frac{2}{c^2 - 1}\), or \(\cos 2\phi = \frac{c^2 - 3}{c^2 + 1}\), and
\[\rho = \phi - \tan^{-1} \surd 2 = \phi - 54^{\circ} 44',\]
are well adapted for logarithmic computation. Suppose
\[\begin{gathered} c = \frac{4}{5}\Sic{196}, \quad \cos 2\phi = - \frac{11}{25} = - 44\Sic{197}, \quad 2\phi = 180^{\circ} - 63^{\circ} 54' = 116^{\circ} 6', \\ \phi = 58^{\circ} 3', \quad \rho = 3^{\circ} 19', \end{gathered}\]
giving a maximum error \(\tan(1^{\circ} 39' 30'')^2 = \cdot 0008375\). The linear form corresponding to this is
\[\frac{2\surd\frac{1}{3}}{1 + \cos \rho}\{x + y + z\} = \cdot 5778x + \cdot 5778y + \cdot 5778z.\]

If \(c < 1\), the formula changes; the limiting area, from a triangle, becoming a hexagon through all the angles of which a circle will admit of being drawn, which circle will give the limiting segment. \(\rho\) becomes the third side of a spherical triangle of which the other two sides are \(\tan^{-1} \surd 2\) and \(\tan^{-1} c\) respectively, and the included angle \(45^{\circ}\); so that
\[\cos \rho = \surd\frac{1}{3(1 + c^2)} + \surd\frac{c}{3(1 + c^2)} = (1 + \surd c)\surd\frac{1}{3(1 + c^2)},\]
and the maximum error, that is \(\tan^2 \frac{\rho}{2}\), becomes
\[\frac{\surd\{3(1 + c^2)\} - 1 - \surd c}{\surd\{3(1 + c^2)\} + 1 + \surd c}.\]

The only real difficulty in extending M. Poncelet's method in the manner pursued in the above unpretending study, consisted in forming a clear preconception of the mode in which any given system of limits require for the purpose in view to be regarded, namely, as enveloped, so to say, in a single condition (no wider than absolutely necessary) expressed by a linear equation between the given surd function and the variables which enter into it.

I may in conclusion just observe that if the relative values of the variables be limited, not by a system of conditions giving rise to a polygonal area of limitation, but by a condition expressed by the positivity of a single homogeneous function of the variables of any degree, the variable point will then be limited by the intersection of the sphere with a cone, and we should have to solve a preliminary geometrical problem of circumscribing a spherical curve by the least possible circle,---a question which I have neither leisure nor inclination to discuss, but to which I believe Mr Cayley has paid some attention.

\NFolio{S2}{198}Before taking final leave of my readers and the subject, I devote a word to the \emph{inverse case} of \emph{Three Rectangular Forces.} This is the case where the resultant and two of the rectangular components are given, and it is the third component which is to be expressed linearly in terms of them. In this case an approximate expression is to be found for \(\surd(z^2 - y^2 - x^2)\), and the geometrical locus which replaces the sphere becomes an equilateral hyperboloid of revolution of two sheets.

If the variable point be supposed to be limited to a segment of one sheet of the hyperboloid cut off by the plane \(Ax + By + Cz = 1\), the discriminant of \(z^2 - y^2 - x^2\) being 1, and its polar reciprocal of the same form as itself, the approximate linear form of the surd becomes
\[\frac{2Cz}{\surd(C^2 - B^2 - A^2) + 1} + \frac{2By}{\surd(C^2 - B^2 - A^2) + 1} + \frac{2Ax}{\surd(C^2 - B^2 - A^2) + 1},\]
with a maximum proportional error
\[\frac{1 - \surd(C^2 - B^2 - A^2)}{1 + \surd(C^2 - B^2 - A^2)}.\]

To \emph{envelope}, however, any given arbitrary system of inequalities between the coordinates \(x\), \(y\), \(z\) on the hyperboloid within a single condition,
\[Ax + By + Cz - 1 > 0,\]
becomes a geometrical problem of somewhat greater difficulty than the corresponding one for the sphere, and I do not propose to enter upon the discussion of it here.

I shall content myself, as M. Poncelet has done in the corresponding case \emph{in plano}, with exhibiting a single numerical application of the method.

Suppose the given limits to be defined by the equations
\[z^2 > \frac{3}{2}(y^2 + x^2), \quad y > x.\]
Here it is obvious that the \emph{enveloping condition} will be expressible by means of the equation to a plane drawn through three points on the hyperboloid, the coordinates of one of which are found by writing
\[y = 0, \quad x = 0;\]
of a second by writing
\[z^2 - \frac{3}{2}y\Sic{198} = 0, \quad x = 0;\]
and of the third by writing
\[z^2 - \frac{3}{2}(y^2 + x^2) = 0, \quad y - x = 0;\]
and for all three
\[z^2 - y^2 - x^2 = 1.\]
Hence we obtain the matrix
\[\begin{vmatrix} 1, & 0, & 0, & \bar{1} \\ \surd 3, & \surd 2, & 0, & \bar{1} \\ \surd 3, & 1, & 1, & \bar{1} \end{vmatrix}.\] \NFolio{S2}{199}And if we call the minors obtained by leaving out the first, second, third, fourth columns respectively \(H\), \(G\), \(F\), \(Q\), the linear form becomes
\[\frac{2Hz}{\surd(H^2 - G^2 - F^2) + Q} + \frac{2Gy}{\surd(H^2 - G^2 - F^2) + Q} + \frac{2Fx}{\surd(H^2 - G^2 - F^2) + Q},\]
with a maximum error
\[\frac{Q - \surd(H^2 - G^2 - F^2)}{Q + \surd(H^2 - G^2 - F^2)}.\]
And since
\[Q = \surd 2, \quad H = \surd 2, \quad - G = \surd 3 - 1, \quad - F = (\surd 2 - 1)(\surd 3 - 1),\]
we have
\[\surd(H^2 - G^2 - F^2) = 1\cdot 1714 \text{ and } Q = 1\cdot 4142,\]
so that the representative form becomes \(1\cdot 093z - \cdot 566y - \cdot 089x\), with a maximum relative error of about \(\cdot 094\).

\UnitStart{32}{PAPER 32}{32. Meditation on the Idea of Poncelet's Theorem}
\NFolio{S2}{200}\PaperTitle{Meditation on the Idea of Poncelet's Theorem}
\SourceLine{\emph{Philosophical Magazine}, \textsc{xx}. (1860), pp. 307--316.}
\textsc{Hitherto} Poncelet's theorem has been regarded as a method \emph{sui generis} and complete in itself; but in truth it is but the first germ or rudiment of a vast and prolific algebraical theory; and not only so, but the principle which it contains admits of applications of the utmost value in various dynamical and analytical questions, which it is surprising should have been allowed to lay so long dormant. For the present, however, I mean to confine myself to a very brief indication of one direction in which the theorem admits of being generalized. And first I will make a remark upon so simple a matter as the extraction of the square root, which seems to have escaped observation, and at all events is so far from being generally known, that two of the highest authorities for mathematical erudition in this country whom I have consulted on the subject provisionally accept it as new.

Let \(r\) be an approximate value of \(\surd N\); then by that mode of application of Newton's method of approximation to the equation \(x^2 = N\) which is equivalent to the use of continued fractions, we may easily establish the following theorem, namely, that
\[\frac{r^2 + N}{2r}, \quad \frac{r^3 + 3rN}{3r^2 + N}, \quad \frac{r^4 + 6r^2N + N^2}{4r^3 + 4rN}, \quad \frac{r^5 + 10r^3N + 5rN^2}{5r^4 + 10r^2N + N^2}, \quad \ldots\FnM{en28}\]\FnT{en28}{In other words, if \(r\) be the first approximation to \(\surd N\), the \(i\)th approximation will be \[\frac{(r + \surd N)^i + (r - \surd N)^i}{(r + \surd N)^i - (r - \surd N)^i} \surd N,\] so that the relative error becomes \[\frac{2(r - \surd N)^i}{(r + \surd N)^i - (r - \surd N)^i},\] in which form the theorem is self-subsistent, and needs no proof. But the fact remains interesting, that the application of Newton's method of approximation to the equation \(x^2 = N\) will be found to lead to the form above written at the \(i\)th step of the process conducted after the continued-fraction fashion.}
will be successive approximations to \(\surd N\), whose limits of error can be \NFolio{S2}{201}assigned when a limit to the error of the first approximation \(r\) is given. The coefficients of the \(q\)th approximation, it will be observed, are for the numerator the alternate binomial coefficients
\[1, \quad q\frac{q - 1}{2}, \quad q\frac{q - 1}{2}\frac{q - 2}{3}\frac{q - 3}{4}, \quad \text{\&c.};\]
and for the denominator the intermediate ones,
\[q, \quad q\frac{q - 1}{2}\frac{q - 2}{3}, \quad \text{\&c.}\]
Mr Cayley has reminded me that the third approximation, \(\frac{r^3 + 3rN}{3r^2 + N}\), is a special case of a formula for \emph{any} root of \(N\) given in the books; and to Mr De Morgan I am indebted for a hint which has led me to notice that all these forms may be deduced from the Newtonian method of approximation\Fn{The expansion (after Newton) of \(\surd N\) introduces the binomial coefficients---a curious fact! What are the analogous integers which the continued-fraction process applied to \(\sqrt[3]{N}\) will produce?}.

If we call the \(i\)th approximation \(\phi(i, r)\), we shall find that the functional equation \(\phi\{j,\penalty300  \phi(i,\penalty300  r)\} = \phi(ij,\penalty300  r)\) will be satisfied; which is not so mere a truism as might at first sight be supposed, as any one may satisfy himself by studying the analogous theory for cubic or higher roots, a part of the subject to which I may hereafter return.

Now as to the limits of accuracy afforded by the successive approximations. Let \(e\) be a known limit to the relative error of the first approximation \(r\), by which I mean that \(\left(\frac{\surd N - r}{\surd N}\right)^2 < e^2\). For greater simplicity, I take separately the cases where \(r\) is too great and \(r\) is too small.

1. Let \(\surd N < r < (1 + \epsilon)\surd N\); then the errors will be throughout in excess; and we may assign as a limit of error to the \(i\)th approximation a quantity, say \(\epsilon_i\), which is a known function of \(\epsilon\), namely, \(\frac{2}{(2\epsilon^{-1} + 1)^i - 1}\), which it may be noticed is less than \(\frac{\epsilon^i}{2^{i-1}}\).

2. Let \(\surd N > r > (1 - \eta)\surd N\); then the errors will be alternately in defect and excess, and to the \(i\)th approximation we may assign a limit of error \(\eta_i\), where \(\eta_i = \frac{2}{(2\eta^{-1} - 1)^i - (-1)^i}\)\Fn{If we write \[\epsilon_i = \theta(\epsilon, i) \text{ and } \eta_i = \vartheta(\eta, i),\] then if \(i\) be any \emph{odd} number, \[\begin{gathered} \theta\{\theta(\epsilon, i), j\} = \theta(\epsilon, ij), \\ \vartheta\{\vartheta(\eta, i), j\} = \vartheta(\eta, ij); \end{gathered}\] and if \(i\) be any \emph{even} number, \[\begin{gathered} \vartheta\{\theta(\epsilon, i), j\} = \theta(\epsilon, ij), \\ \theta\{\vartheta(\eta, i), j\} = \vartheta(\eta, ij). \end{gathered}\] Or more simply, if the error in excess be treated as positive, and in defect as negative, and \(\delta\) be the first and \(\delta_i\) the \(i\)th limit of error, we shall have \[\delta_i = \frac{2\delta^i}{(2 + \delta)^i - \delta^i};\] and calling \(\delta_i = \theta(i, \delta)\), \[\theta\{j, \theta(i, \delta)\} = \theta(ij, \delta).\] \NPar Thus, then, if we call \(\frac{N + x^2}{2x} = \psi x\), \(\psi^q x\) will correspond to the \((2^q)\)th order of approximation, and the absolute value of the error will be less than \[\frac{2\delta^{2^q}}{(2 + \delta)^{2^q} - \delta^{2^q}}.\] By way of example, suppose we take 6 as our first approximation to \(\surd 31\), then \[\delta < \frac{\frac{1}{2}}{5\frac{1}{2}} < \frac{1}{11}\Sic{199};\] and if we make \(\psi x = \frac{31 + x^2}{2x}\), we shall have \[\psi^4 6 : \surd 31 :: 1 + \omega : 1,\] where \[\omega < \frac{2}{23^{16} - 1},\] which serves to exemplify the prodigious rapidity of the approximation in this method of extracting the square roots of numbers.}.

\NFolio{S2}{202}We may now apply these results to Poncelet's linear approximate representation of \(\surd(a + bx + cx^2)\). Suppose \(f + gx\) is the first approximation, as found by Poncelet's method, with a maximum relative error \(e\), then
\[\frac{(f + gx)^2 + (a + bx + cx^2)}{2(f + gx)}\]
will be a much closer approximation, with a relative error never exceeding \(\frac{e^2}{2 + e}\Sic{200}\) in excess, nor \(\frac{e^2}{2 - e}\Sic{201}\) in defect. So a still nearer approximation will be \(\frac{(f + gx)^3 + 3(f + gx)(a + bx + cx^2)}{3(f + gx)^2 + a + bx + cx^2}\), with a relative error never exceeding \(\frac{e^3}{4 + 6e + 3e^2}\) in excess, nor \(\frac{e^3}{4 - 6e + 3e^2}\) in defect, and so on. The marvellous facility which these formulæ afford for the calculation of elliptic and ultra-elliptic functions, and not merely for their computation as by a method of quadratures, but (which is of far greater importance) their quasi-representation under circular and logarithmic forms, with assignable limits of proportional error, will be illustrated in a future communication. As regards the idea of substituting rational for irrational functions, I have only to-day learned from Mr Cayley that I am anticipated in this by Mr Merrifield\Fn{I quite concur with Mr Merrifield, and in fact before being made acquainted with the existence of his paper, had emitted the same opinion (among others to Dr Borchardt of Berlin), that the substitutive method, consisting in the employment of rational functions in place of the radical, affords by far the most expeditious means for the calculation of elliptic functions of all orders, especially the third, and supersedes the necessity for the construction of special auxiliary tables. I believe, however, that my substitutions, founded on Poncelet's views, are in general the best that can be employed for the purpose. In addition to other advantages they possess this, which deserves notice---that as we know \emph{à priori} a superior limit to the proportional error, the arithmetical values of the integrals to which they are applied may be brought out correct to any required place of decimals, without its being necessary to calculate and compare a superior and inferior limit to the integral, either one of these being sufficient in my method to indicate its own reliable degree of precision.}, \NFolio{S2}{203}in a paper very recently read before the Royal Society, but not yet printed in the \emph{Transactions}\Fn{In general it is obvious, if \(\phi x\) between the limits \(a\) and \(b\) retain always the same sign, and \(\psi x\) within these limits be sometimes greater and sometimes less than \(\phi x\), but the difference between them be always less than \(\epsilon\phi x\), then \(\int_b^a dx \psi x\) will differ from \(\int_b^a dx \phi x\) by \emph{considerably} less than \(\epsilon\int_b^a dx \phi x\). Paradoxical, however, as it may at first sight appear, there are extreme cases where this difference tends to a ratio of equality with \(\epsilon\int_b^a dx \phi x\). The complete elliptic function of the first order may be made to furnish an example of this. Let \[\phi x = \frac{1}{\surd\{(1 - x^2)(1 - c^2x^2)\}} = \frac{\surd\{(1 - x^2) + b^2x^2\}}{(1 - c^2x^2)\surd(1 - x^2)}\] (so that \(b^2 = 1 - c^2\)), and let \[\psi x = \frac{f\surd(1 - x^2) + gbx}{(1 - c^2x^2)\surd(1 - x^2)};\] if we make \[f = \frac{2}{1 + \surd 2}, \quad g = \frac{2}{1 + \surd 2}, \quad \epsilon = \frac{\surd 2 - 1}{\surd 2 + 1},\] it follows from Poncelet's theorem, that for all values of \(x\) intermediate between 0 and 1, \(\psi x\) will differ from \(\phi x\) by less than \(\epsilon\phi x\). \NPar Now it will easily be found by ordinary integration that \[\int_0^1 dx \psi x = \frac{f}{2c} \log \frac{1 + c}{1 - c} + \frac{g}{c} \tan^{-1} \frac{b}{c}\Sic{202}.\] Hence \(\int_0^1 dx \phi x\) must be always less than \[\frac{f}{2(1 - \epsilon)c} \log \frac{1 + c}{1 - c} + \frac{g}{(1 - \epsilon)c} \tan^{-1} \frac{b}{c}\Sic{203},\] that is, \[< \frac{1}{2c} \log \frac{1 + c}{1 - c} + \frac{1}{c} \tan^{-1} \frac{b}{c}\Sic{204},\] when \(c\) becomes indefinitely near to unity; that is, when \(b\) becomes indefinitely small, this approaches indefinitely near to \(\log \frac{2}{b} + \frac{\pi}{2}\). But we know, by a theorem of Legendre, that the approximate value for the integral in such case is \(\log \frac{4}{b}\); so that the superior limiting value of \(\int_0^1 dx \phi x\), found by the application of Poncelet's method, approaches in this instance indefinitely near to the value itself. The explanation of this is easy. As \(c\) approximates to unity, the only important values of \(x\) in the integral \[\int_0^1 \frac{dx}{\surd\{(1 - x^2)(1 - c^2x^2)\}},\] are those which lie in the \emph{immediate} vicinity of 1; and for all such values the relative error is at a \emph{negative maximum.} \NPar It is not a little remarkable that so rude an application of Poncelet's method should serve to indicate almost with the force of rigorous demonstration the approximate formula \[F(c) = \log \frac{1}{b} + \text{constant},\] when \(c\) approaches indefinitely near to unity, the constant left undetermined being known to be less than \(\log 2 + \frac{\pi}{2}\). \NPar Nay, the demonstration may be made absolutely rigid if we set about to find an inferior limit. To this end make \[\psi x = \frac{1}{\{f\surd(1 - x^2) + gbx\}\surd(1 - x^2)},\] we shall find without difficulty \[\int_0^1 \psi dx = \frac{1}{f\gamma} \log \frac{1 + \gamma - b}{\gamma - 1 + b}\frac{\gamma + b}{\gamma - b}, \text{ where } \gamma = \surd(1 + b^2),\] and consequently we shall obtain as an \emph{inferior} limit to \(F(c)\) the expression \[\frac{1}{\gamma} \log \frac{1 + \gamma - b}{\gamma - 1 + b}\frac{\gamma + b}{\gamma - b},\] which approaches indefinitely near to \(\log \frac{2}{b}\) as \(c\) approaches indefinitely near to unity. It is thus seen that Legendre's \(F(c)\), when \(c\) is indefinitely near to 1, lies between \(\log \frac{2}{b}\) and \(\log \frac{2}{b} + \frac{\pi}{2}\); the arithmetical mean between these limits is \(\log \frac{2}{b} + \frac{\pi}{4}\), that is, \(\log \frac{1}{b} + 1\cdot 4785\), differing by only \(\cdot 0923\) from the true value \(\log \frac{1}{b} + \log 4\). Of course, when the form of \(F(c)\) in the case supposed is known, namely, \(\log \frac{1}{b} + C\), there is no difficulty in determining \(C\) (as may be seen in Verhulst's \emph{Traité des Fonctions Elliptiques}); but the process above given of throwing the general value of \(F(c)\) between limits, is, I believe, by far the easiest and most natural method of obtaining this form. The limits themselves, it should be noticed, have virtually been found by the method, simple to \emph{naïveté}, of writing \(\surd(1 - c^2x^2) = \surd(p^2 + q^2)\), where \(p = \surd(1 - x^2)\) and \(q = bx\), and then substituting for \(\frac{1}{\surd(p^2 + q^2)}\), \(\frac{1}{p + q}\) as an inferior, and \(\frac{p + q}{p^2 + q^2}\) as a superior limit in the quantity to be integrated. \emph{Closer} and \emph{calculable} limits \emph{ad libitum} to the integral may be arrived at by substituting for \(\frac{1}{\surd(p^2 + q^2)}\) one or the other of the two following rational functions of \(p\), \(q\), according as we wish to obtain an inferior or superior limit to the integral, namely, \[\frac{\{p + q + \surd(p^2 + q^2)\}^i - \{p + q - \surd(p^2 + q^2)\}^i}{\{p + q + \surd(p^2 + q^2)\}^i + \{p + q - \surd(p^2 + q^2)\}^i}\frac{1}{\surd(p^2 + q^2)},\] or \[\frac{\{p + q + \surd(p^2 + q^2)\}^i + \{p + q - \surd(p^2 + q^2)\}^i}{\{p + q + \surd(p^2 + q^2)\}^i - \{p + q - \surd(p^2 + q^2)\}^i}\frac{1}{\surd(p^2 + q^2)},\] in which formulæ the greater \(i\) is taken the closer will be the approximation. I am not aware that any of these limits to \(F(c)\) (even the simplest of which, namely, those given above, may have some value for computational purposes, and have fallen thus very incidentally in my way) have ever before been noticed. \NPar It is not unworthy of notice that the second superior limit to \(\frac{1}{\surd(p^2 + q^2)}\), namely, \(\frac{p^2 + pq + q^2}{(p + q)(p^2 + q^2)}\), is an arithmetic mean between the first superior and first inferior limits, and consequently our second superior limit to the integral when \(b\) is indefinitely small becomes \(\log \frac{2}{b} + \frac{\pi}{4}\), which brings the constant much nearer to its true value than did the use of the first limit; and as this approximation will evidently not stop at the second step of the process, we may safely infer that the integral derived from either formula when \(i = \infty\) (for all values of \(b\), whether finite or indefinitely small), not merely bears to \(F(c)\) a ratio differing infinitely little from that of equality, but is absolutely equal to, and may for all analytical purposes be employed to represent \(F(c)\). \NPar I have been at the trouble of calculating the inferior limit afforded by the second approximation, and find that for \(b\) indefinitely small it is \(\log \frac{2}{b} + \frac{\pi}{3\surd 3}\), that is, \(\log \frac{1}{b} + 1\cdot 2977\); the superior limit has been shown to be \(\log \frac{1}{b} + 1\cdot 4785\), the mean is therefore \(\log \frac{1}{b} + 1\cdot 3881\), differing by only \(\cdot 0018\) from the true value! As the constant continues for all values of \(i\) to be a multiple of \(\pi\), the \(i\)th approximations \emph{à suprà} and \emph{ab infrà}, which are always effectible, will give (on making \(i = \infty\)) two new expansions for \(\pi\), one infinitesimally in excess, the other infinitesimally in defect of its true value expressed as a multiple of \(\log 2\), which it might well repay the trouble of some young analyst to develope.}.

\NFolio{S2}{204}The method, however, of Mr Merrifield in working out this conception is, I believe, entirely different from that here indicated: how the many mathematicians of a practical stamp, English and foreign, who have worked with \NFolio{S2}{205}Poncelet's method during the last quarter of a century, should have managed to overlook so obvious and important an extension of the principle and its applications, I find hard to realize; and my wonder is even greater that I should not have been anticipated twenty years ago, than that I should have been anticipated so recently. But the algebraical theory to which this extension points the way is replete with interest of a far higher order than its applications to practice; for plainly the derived approximate fractions, however sufficient for the purposes of computation, are not, nor ever can be the best and closest of their respective kinds\Fn{That the fractional forms derived from the linear substitutive form are not the best of their respective kinds, appears immediately, so far as the derivatives of the odd order (subsequent to the first) are concerned, from the consideration that the limits of error in excess and in defect will be actually attained for values of \(x\) lying within the prescribed limits; but these errors, \(\epsilon_i\) and \(\eta_i\) (when \(\epsilon = \eta\), which is true by hypothesis), are never equal, the former\Sic{205} (the extreme error in defect) being always the greater of the two; but if any such derivative were the best of its kind, the absolute values of the extreme errors of excess and defect ought to be \emph{equal} to each other. But more generally, if possible, let the \(i\)th derivative to \(L(x)\) (where \(L(x)\) represents the radical linear approximant \(fx + b\Sic{206}\) to \(\surd(a + bx + cx^2)\), say \(Q(x)\)), namely, \[\frac{(Lx + Qx)^i + (Lx - Qx)^i}{(Lx + Qx)^i - (Lx - Qx)^i} Q(x),\] be supposed the best of its kind: then the relative error is \(\frac{2(Lx - Qx)^i}{(Lx + Qx)^i - (Lx - Qx)^i}\), and the maximum value of this must be equal (to the sign \emph{près}) to the value which it has when we give to \(x\) either of its extreme connecting values. Now obviously the above is a maximum only when \(\frac{Lx + Qx}{Lx - Qx}\) is a minimum, and therefore when \(\frac{Lx}{Qx}\) is a maximum; but by hypothesis, the value of \(x\), say \(m\), which makes this a maximum, gives to \(\frac{Lx}{Qx} - 1\) the same value with the opposite sign to that which it would have in writing for \(x\) either of its limiting values, say \(k\) or \(k'\). \NPar Thus we have two equations for determining \(\frac{Lk}{Qk}\), \(\frac{Lm}{Qm}\), namely, \[\frac{Lm}{Qm} - 1 = 1 - \frac{Lk}{Qk},\] and \[\left(\frac{Lm}{Qm} + 1\right)^i - \left(\frac{Lm}{Qm} - 1\right)^i = (-)^{i-1}\left\{\left(\frac{Lk}{Qk} + 1\right)^i - \left(\frac{Lk}{Qk} - 1\right)^i\right\}.\] \NPar Thus, suppose \(i = 2\), we should obtain from the second equation \(\frac{Lm}{Qm} = - \frac{Lk}{Qk}\), which is inconsistent with the first; so if \(i = 3\), we should obtain \(\left(\frac{Lm}{Qm}\right)^2 = \left(\frac{Lk}{Qk}\right)^2\), and therefore, on account of the first equation, \(\frac{L(m)}{Q(m)} = 1\); and so in like manner for any value of \(i\), we should derive one or more \emph{numerical} values for \(\frac{Lm}{Qm}\), which is absurd, since this quantity is a function of \(k\), \(k'\), the two connecting values of \(x\).}. To fix the ideas, let us \NFolio{S2}{206}confine ourselves to the \emph{second} Ponceletic approximation to \(\surd(a + bx + cx^2)\), namely, that which has the form \(\frac{\lambda + \mu x + \nu x^2}{1 + qx}\), where \(\lambda\), \(\mu\), \(\nu\) are to be determined. The problem to be solved is the following.

Let
\[\begin{gathered} \lambda + \mu x + \nu x^2 = V, \\ (1 + qx)\surd(a + bx + cx^2) = U; \end{gathered}\]
it is required to assign the four constants \(\lambda\), \(\mu\), \(\nu\), \(q\), so that the maximum value of \(\left(\frac{V}{U} - 1\right)^2\) for values of \(x\) intermediate between \(a\) and \(b\) shall be the least possible. Some little way, but only a little way, into the solution of this problem we can look in advance. In the first place, if we seek for the maximum values of \(\left(\frac{V}{U} - 1\right)^2\), we obtain the rational equation
\[\surd(a + bx + cx^2)\left(U\frac{dV}{dx} - V\frac{dU}{dx}\right) = 0,\]
which will easily be seen to be a \emph{cubic} (not a \emph{biquadratic}) equation in \(x\). Call \(\left(\frac{V}{U} - 1\right) = \phi(x)\); then the three roots of this equation being named \(x_1\), \(x_2\), \(x_3\), the law of equality explained in my preceding paper would seem to show\Fn{Is it not, however, somewhat uncertain whether the equalities \[(\phi x_1)^2 = (\phi x_2)^2 = (\phi x_3)^2\] must all, in all cases (that is to say, for all given values of the limits) subsist? since the law of equality will not apply to such values of \(x\) as lie without the prescribed limits, and \emph{non constat à priori} that the roots of the cubic do all lie within these limits. The subject at the very threshold is beset with doubts and difficulties of a peculiar kind, which we can hardly hope to overcome without calling in geometrical imagination to our aid.} that we must be able to satisfy the following equations,
\[(\phi x_1)^2 = (\phi x_2)^2 = (\phi x_3)^2 = (\phi a)^2 = (\phi b)^2,\]
which amount to four independent equations, the precise number of constants \(\lambda\), \(\mu\), \(\nu\), \(q\) to be determined. So in like manner the \(i\)th rational \emph{approximant} will contain \(2i\) disposable constants; the differentiation of the quantity analogous to \(\frac{V}{U}\) will give rise to an equation of the \((2i - 1)\)th degree; and \NFolio{S2}{207}there will be \(2i - 1 + 2\), that is, \(2i + 1\) functions of these \(2i\) quantities to be equated, which furnish precisely the required number of equations to make the problem definite. It is, however, apparent that in solving these equations we shall find a \emph{multiplicity} of systems, by which I mean a \emph{definite} number of systems of values of the disposable constants which will equally well satisfy the equations. For instance, in the theory of the second approximation, the equalities
\[(\phi x_1)^2 = (\phi x_2)^2 = (\phi x_3)^2\]
will be satisfied by supposing \(x_1 = x_2 = x_3\)\Fn{If this is so, we shall have for determining the four constants the following equations: \[x_1 = x_2 = x_3, \quad \phi a = \phi b = - \phi x_1.\] But more probable than this seems the conjecture, that, supposing \(x_1\), \(x_2\), \(x_3\) to be arranged in the order of their relative magnitudes, the determining equations might be \[x_1 = x_3, \quad \phi a = \phi b = \phi x_2 = - \phi x_1.\] Or is it possible that the \emph{character} of the solution may be discontinuous, and may depend upon the magnitudes, relative or absolute, of the given limits \(a\) and \(b\)? Probably Dr Tchebitcheff would be able better than any other living analyst to answer these queries. But what an endless vista of future research does the prosecution of the Ponceletic method open out to us!}. But it is by no means evident \emph{à priori} that this system of equalities will correspond to the absolute minimum of which we are in quest: nay, though even we had \(\phi x_1 = \phi x_2 = \phi x_3\), those equations do not necessarily imply \(x_1 = x_2 = x_3\). Of the multiplicity of solutions referred to, one only gives the true minimum; but to assign \emph{à priori} the distinguishing marks of this truest and best, \emph{hic labor, hoc opus est.} It will be delightful to find, if it turn out to be true, that for the best form, \(\frac{P}{Q}\) representing \(\surd X\) (\(P\) being a rational function of the \(i\)th degree, and \(Q\) of the \((i - 1)\)th in \(x\)), the rational quantity
\[XQ\frac{dP}{dx} - \surd X P\frac{d}{dx}(Q\surd X)\]
must be a perfect \((2i - 1)\)th power of a linear function of \(x\); but in the present state of my ignorance I dare not do more than affirm that there is a bare probability in favour of this being true: whoever shall first succeed in discovering the true form of the expression will have established a remarkable theorem. Here for the moment I break off, contented with having pointed to a theory as yet, if the expression may be allowed, sleeping in its cradle, but destined, I am persuaded, at no distant day to set in motion as large a mass of algebraical thought as has been set in motion by the never-to-be-forgotten Hessian discussion of the flexures of the cubic curve,---the turning-point between the old algebra and the new.

Henceforward Poncelet's theorem figures no longer as a detached method, a mere stroke of art in aid of the computer, but becomes integrally attached to the grand and progressive body of doctrine of the modern algebra.

\UnitStart{33}{PAPER 33}{33. Notes to the Meditation on Poncelet's Theorem, Including a Valuation of the Two New Definite Integrals ∫₀π/2 log cos φ dφ/√1 - b²(cos φ)², ∫₀π/2 log[1 + √1 - b²(cos φ)²] dφ/√1 - b²(cos φ)²}
\NFolio{S2}{208}\PaperTitle{Notes to the Meditation on Poncelet's Theorem, Including a Valuation of the Two New Definite Integrals \(\int_0^{\frac{\pi}{2}} \frac{\log \cos \phi \, d\phi}{\surd\{1 - b^2(\cos \phi)^2\}}\), \(\int_0^{\frac{\pi}{2}} \frac{\log[1 + \surd\{1 - b^2(\cos \phi)^2\}] d\phi}{\surd\{1 - b^2(\cos \phi)^2\}}\)}
\SourceLine{\emph{Philosophical Magazine}, \textsc{xx}. (1860), pp. 525--533.}
\Head{\textsc{Note A.}}
\textsc{The} method given in the October Number of the \emph{Magazine} for approximately representing a quadratic surd by a rational fraction is equally applicable to a surd of any degree. To fix the ideas, suppose we wish to approximate in this manner to \(\sqrt[3]{R}\).

If we assume \(P\) as the first approximation, and make
\[L = P + \sqrt[3]{R}, \quad M = P + \rho\sqrt[3]{R}, \quad N = P + \rho^2\sqrt[3]{R},\]
where \(\rho^3 = 1\), and write
\[\begin{aligned} F_1 & = L^i + M^i + N^i, \\ F_2 & = L^i + \rho^2 M^i + \rho N^i, \\ F_3 & = L^i + \rho M^i + \rho^2 N^i, \\ U_1 & = \frac{F_1}{F_2} R^{\frac{1}{3}}, \quad U_2 = \frac{F_2}{F_3} R^{\frac{1}{3}}, \quad U_3 = \frac{F_3}{F_1} R^{\frac{1}{3}}, \\ V_1 & = \frac{F_2}{F_1} R^{\frac{2}{3}}, \quad V_2 = \frac{F_3}{F_2} R^{\frac{2}{3}}, \quad V_3 = \frac{F_1}{F_3} R^{\frac{2}{3}}, \end{aligned}\]
we may easily establish the following propositions, which indeed are almost self-evident:---

(1) Each \(U\) and \(V\) is a rational fraction.

(2) When \(i = \infty\), each \(U = R^{\frac{1}{3}}\), each \(V = R^{\frac{2}{3}}\).

(3) For all finite values of \(i\), \(R^{\frac{1}{3}}\) is intermediate between the least and greatest \(U\), and \(R^{\frac{2}{3}}\) between the least and greatest \(V\).

\NFolio{S2}{209}So in general if \(k\) is any prime number, we may form \((k - 1)\) cycles, each cycle containing \(k\) fractions possessing precisely analogous properties as regards representing approximately and limiting the successive powers of \(R^{\frac{1}{k}}\). By means of these formulæ [the theory of which might be extended to algebraic quantities of every order (in Abel's sense of the word)], we obtain a complete command over the integration of surd quantities in general as they may appear in any physical problem, being thereby enabled to represent the integrals, not merely arithmetically, but analytically (which is of much higher importance) by logarithmic and circular functions to any degree of accuracy that may be required, and with known assignable numerical limits of error.

\Head{\textsc{Note B.}}
This note relates to the concluding paragraph of the long note at page 313 in the October Number of the \emph{Magazine}. I find that the \(i\)th inferior limit to \(F(c) - \log \frac{2}{b}\Sic{207}\), when \(c\) differs indefinitely little from unity given by the method therein explained, is
\[\log \frac{2}{b} + \frac{2}{i} \sum_{k=E\frac{i}{2}}^{k=1} \frac{\cos \frac{2k - 1}{2k}\pi}{\surd\left\{1 + \left(\sin \frac{2k - 1}{2i}\pi\right)^2\right\}}\Sic{208} \cos^{-1} \left(\sin \frac{2k - 1}{2i}\pi\right)^2,\]
and that the superior limit is
\[\log \frac{2}{b} + \frac{\pi}{2i} + \frac{2}{i} \sum_{k=E\frac{i}{2}}^{k=1} \frac{\cos \frac{k\pi}{i}}{\surd\left\{1 + \left(\sin \frac{k\pi}{i}\right)^2\right\}} \cos^{-1} \left(\sin \frac{k\pi}{i}\right)^2.\]
When \(i = \infty\) these limits of course come together, and the finite sums resolve themselves into the definite integral
\[\frac{2}{\pi} \int_0^{\frac{\pi}{2}} d\tau \frac{\cos \tau}{\surd\{1 + (\sin \tau)^2\}} \cos^{-1} (\sin \tau)^2,\]
of which, therefore, the value must be \(\log 2\). Hence, writing \((\sin \tau)^2 = \cos 2\theta\), we obtain
\[\int_0^{\frac{\pi}{4}} dt\Sic{209} \frac{\theta \sin \theta}{\surd(\cos 2\theta)} = \frac{\log 2}{\surd 2}\frac{\pi}{4}.\]

\Head{\textsc{Note C.}}
It may be shown that any of the expressions for \(N^{\frac{1}{k}}\) derived from making \(i = \infty\) in the general formulæ given in Note A, are in fact tantamount to its representation as a definite integral of a very simple kind. I shall not go into \NFolio{S2}{210}the proof of this here; it may be sufficient to indicate that it depends upon the fact that the equation of infinite degree \((\phi x)^i + (\psi x)^i + (\vartheta x)^i + \text{\&c.}\), may be resolved into sets of factors of a known form. In the question before us, the function to be so resolved is the denominator of any one of the quantities analogous to \(U\) or \(V\) in Note A; and \(\phi x\), \(\psi x\), \(\vartheta x \ldots\) become linear functions of \(x\) with imaginary coefficients. Its resolution into factors is rendered possible by the circumstance that only two of the quantities \(\phi\), \(\psi\), \(\vartheta \ldots\) can bear a finite ratio to each other for any given value of \(x\), and consequently all the roots of the equation
\[(\phi x)^i + (\psi x)^i + (\vartheta x)^i \ldots = 0\FnM{en29}\]\FnT{en29}{My friend, M. Jordan, of the École des Mines (author of a remarkable thesis on \emph{groups}), has developed some interesting geometrical consequences arising out of the study of this equation, which I hope he may be induced to publish.}
are contained \emph{among} the roots of several binary equations
\[(\phi x)^i = (\psi x)^i, \quad (\phi x)^i = (\vartheta x)^i, \text{ \&c.}:\]
which are the roots of any one of these equations (as for example of the first) that belong to the \emph{given} equation will be determined by the condition that they must make the norms of all the other functions (for example of \(\vartheta x\)) indefinitely small as compared with the norms of those two which appear in it (for example \(\phi x\), \(\psi x\)). In this manner, if the total number of the functions is \(k\), supposing \(\phi\), \(\psi\), \(\vartheta \ldots\) to be all linear functions of \(x\), each binomial equation out of its entire stock of \(i\) roots will contribute \(\frac{i}{k\frac{k - 1}{2}}\) roots available towards the solution of the given equation. Mr Cayley has remarked to me the analogy between this determination and Newton's method of finding the form of the several parabolic equations \(y = cx^{\lambda}\) which represent the branches of a given algebraical curve at its origin. In the equation to the given curve \(cx^{\lambda}\) is to be substituted for \(y\); the terms will then all become powers of \(x\) (an infinitesimal) whose indices will be linear functions of \(\lambda\); every pair of them in turn is equated to zero, and of all the values of \(\lambda\) thus obtained only those will be preserved which cause the two equated linear functions of \(\lambda\) belonging to any given pair of terms to be less than all the others, and consequently the terms themselves (whose indices the linear functions are) infinitely greater than all the other terms.

Linear functions of a variable figure in both investigations, namely, in Newton's as indices of the same infinitesimal quantity, in mine as quantities whose infinite index is the same\Fn{In a word, Newton's equation is an exponential one made up of nothings, mine an algebraical one made up of infinities.}; but the logic and mode of procedure (utterly unlike as are the questions in their origin and subject matter) is the same in either case.

\NFolio{S2}{211}\Head{\textsc{Note D.}}
The remark contained in the preceding note, as to the effect of representing \(N^{\frac{1}{k}}\) by an infinite rational fraction being identical with that of expressing it as a definite integral, combined with a consideration of the cause of the success of the particular method referred to in Note B, has led me to the investigation following, of the value of the complete elliptic function of the first species. As usual denoting it by \(F(c)\), we have
\[\begin{aligned} F(c) & = \int_0^{\frac{\pi}{2}} d\theta \frac{1}{\surd\{1 - c^2(\sin \theta)^2\}} \\ & = \frac{2}{\pi} \int_0^{\frac{\pi}{2}} d\theta \int_0^{\infty} dx \frac{\cos \theta}{1 - c^2(\sin \theta)^2 + (\cos \theta)^2x^2} \\ & = \frac{2}{\pi} \int_0^{\infty} dx I, \end{aligned}\]
where
\[\begin{aligned} I & = \int_0^{\frac{\pi}{2}} d\theta \frac{\cos \theta}{(1 + x^2) - (c^2 + x^2)(\sin \theta)^2} \\ & = \frac{1}{\surd\{(1 + x^2)(c^2 + x^2)\}}[\log\{\surd(1 + x^2) + \surd(c^2 + x^2)\} - \log \surd(1 - c^2)]. \end{aligned}\]

Let \(x = \tan \phi\), \(b = \surd(1 - c^2)\); then
\[\begin{aligned} F(c) & = \frac{2}{\pi} \int_0^{\frac{\pi}{2}} \frac{d\phi}{\surd\{1 - b^2(\cos \phi)^2\}}\{\log[\sec \phi + \surd\{(\sec \phi)^2 - b^2\}] - \log b\} \\ & = \frac{2}{\pi} \log \frac{1}{b} F(b) + \frac{2}{\pi} R, \end{aligned}\]
where
\[\begin{aligned} R & = \int_0^{\frac{\pi}{2}} \frac{d\phi}{\surd\{1 - b^2(\cos \phi)^2\}} \log[\sec \phi + \surd\{(\sec \phi)^2 - b^2\}] \\ & = \int_{\frac{\pi}{2}}^0 d\phi \left\{\frac{\log(\cos \phi)}{\surd\{1 - b^2(\cos \phi)^2\}}\right\} + \int_0^{\frac{\pi}{2}} d\phi \frac{\log[1 + \surd\{1 - b^2(\cos \phi)^2\}]}{\surd\{1 - b^2(\cos \phi)^2\}}. \end{aligned}\]

It will presently appear that these two definite integrals are equal to one another!

Let
\[V_{2r} = \int_{\frac{\pi}{2}}^0 (\cos \phi)^{2r} \log(\cos \phi) d\phi.\]
Then we may easily establish the formula of reduction,
\[V_{2r} = \frac{2r - 1}{2r} V_{2r-2} - \frac{1.3.5 \ldots (2r - 3)}{2.4.6 \ldots (2r - 2) 2r}\Sic{210}\frac{\pi}{2};\] \NFolio{S2}{212}and since (as is well known) \(V_0 = \frac{\pi}{2} \log 2\), we have
\[\begin{aligned} V_2 & = \frac{1}{2}\frac{\pi}{2}\left(\log 2 - \frac{1}{1.2}\right), \\ V_4 & = \frac{1.3}{2.4}\frac{\pi}{2}\left(\log 2 - \frac{1}{1.2} - \frac{1}{3.4}\right), \\ V_6 & = \frac{1.3.5}{2.4.6}\frac{\pi}{2}\left(\log 2 - \frac{1}{1.2} - \frac{1}{3.4} - \frac{1}{5.6}\right), \\ & \text{\&c.} = \text{\&c.} \end{aligned}\]
Hence, by expanding the denominator in a series proceeding according to powers of \((\cos \phi)^2\), it is readily seen that the first integral becomes
\[\frac{\pi}{2}\left\{\log 2 + \left(\frac{1}{2}\right)^2\left(\log 2 - \frac{1}{1.2}\right)b^2 + \left(\frac{1.3}{2.4}\right)^2\left(\log 2 - \frac{1}{1.2} - \frac{1}{3.4}\right)b^4 + \text{\&c.}\right\}.\]

To find the second integral, we must obtain the general term in the expansion in a series of powers of \(t\) of
\[\frac{\log\{1 + \surd(1 - t^2)\}}{\surd(1 - t^2)}\]
(where \(t\) stands for \(b \cos \phi\)), that is, of
\[\frac{1}{\surd(1 - t^2)} \int dt \left(\frac{1}{t} - \frac{1}{t\surd(1 - t^2)}\right),\]
say of \(\phi t = \frac{1}{\surd(1 - t^2)} \psi t\). Now
\[\begin{aligned} & \left(\frac{d}{dt}\right)^2\{(1 - t^2)\phi t + \int dt(t\phi t)\} = \left(\frac{d}{dt}\right)^2\left(\surd(1 - t^2)\psi t + \int dt \frac{t\psi t}{\surd(1 - t^2)}\right) \\ & = \psi t\left\{\left(\frac{d}{dt}\right)^2\surd(1 - t^2) + \frac{d}{dt}\frac{t}{\surd(1 - t^2)}\right\} + \psi't\left(\frac{-2t}{\surd(1 - t^2)} + \frac{t}{\surd(1 - t^2)}\right) + \surd(1 - t^2)\psi''t \\ & = - \frac{t}{\surd(1 - t^2)}\psi't + \surd(1 - t^2)\psi''t \\ & = - \frac{t}{\surd(1 - t^2)}\left\{\frac{1}{t} - \frac{1}{t\surd(1 - t^2)}\right\} - \surd(1 - t^2)\left\{\frac{1}{t^2} + \frac{2t^2 - 1}{t^2(1 - t^2)^{\frac{3}{2}}}\right\} \\ & = - \frac{1}{\surd(1 - t^2)} - \frac{\surd(1 - t^2)}{t^2} + \frac{1}{1 - t^2} - \frac{2t^2 - 1}{t^2(1 - t^2)} \\ & = \frac{-1}{t^2\surd(1 - t^2)} + \frac{2}{t^2} \\ & = \frac{1}{t^2} - \frac{1}{2} - \frac{1.3}{2.4}t^2 - \frac{1.3.5}{2.4.6}t^4, \text{ \&c.} \end{aligned}\]
Hence, writing
\[\frac{\log\{1 + \surd(1 - t^2)\}}{\surd(1 - t^2)} = \log 2 + K_2t^2 + \ldots + K_{2i-2}t^{2i-2} + K_{2i}t^{2i} + \text{\&c.},\] \NFolio{S2}{213}and equating the coefficients of \(t^{2i}\), we obtain
\[2i(2i-1)(K_{2i}-K_{2i-2})+(2i-1)K_{2i-2}=-\frac{1.3.5\ldots(2i-1)}{2.4.6\ldots 2i},\]
that is,
\[K_{2i}=\frac{2i-1}{2i}K_{2i-2}-\frac{1.3.5\ldots 2i-3}{2.4.6\ldots(2i-2)(2i)^2}.\]
Thus
\[\begin{gathered}K_0=\log 2,\quad K_2=\frac{1}{2}\left(\log 2-\frac{1}{1.2}\right),\quad K_4=\frac{1.3}{2.4}\left(\log 2-\frac{1}{1.2}-\frac{1}{3.4}\right),\\ \text{\&c.}=\text{\&c.},\end{gathered}\]
and consequently
\[\begin{aligned}&\int_0^{\frac{\pi}{2}}d\phi\frac{\log[1+\surd\{1-b^2(\cos\phi)^2\}]}{\surd\{1-b^2(\cos\phi)^2\}}\\ &=\frac{\pi}{2}\left\{\log 2+\left(\frac{1}{2}\right)^2\left(\log 2-\frac{1}{1.2}\right)b^2+\left(\frac{1.3}{2.4}\right)^2\left(\log 2-\frac{1}{1.2}-\frac{1}{3.4}\right)b^4+\text{\&c.}\right\}.\end{aligned}\]

Thus, then, we obtain the following remarkable equalities:
\[\begin{aligned}\frac{\pi}{2}F(c)&=\log\frac{1}{b}F(b)+2\int_{\frac{\pi}{2}}^0d\phi\frac{\log(\cos\phi)}{\surd\{1-b^2(\cos\phi)^2\}}\\ &=\log\frac{1}{b}F(b)+2\int_0^{\frac{\pi}{2}}d\phi\frac{\log[1+\surd\{1-b^2(\cos\phi)^2\}]}{\surd\{1-b^2(\cos\phi)^2\}},\end{aligned}\]
or
\[\begin{gathered}\int_0^{\frac{\pi}{2}}d\phi\frac{\log[1+\surd\{1-b^2(\cos\phi)^2\}]}{\surd\{1-b^2(\cos\phi)^2\}}=\int_{\frac{\pi}{2}}^0d\phi\frac{\log(\cos\phi)}{\surd\{1-b^2(\cos\phi)^2\}}\\ \left[=\int_0^{\frac{\pi}{2}}d\phi F(b,\phi)\cot\phi\right]=\frac{\pi}{4}F(c)+\frac{1}{2}\log bF(b).\end{gathered}\]

When \(b\) is indefinitely small, it is obvious from either of these equations that
\[F(c)=-\frac{2}{\pi}\log b\frac{\pi}{2}+2\log 2=\log\frac{4}{b},\]
Legendre's well-known formula previously referred to.

The equality of the first two definite integrals in the \emph{sorites} above given, is, as we have seen, a consequence of the equality
\[\begin{aligned}\frac{\log\{1+\surd(1-t^2)\}}{\surd(1-t^2)}=\frac{2}{\pi}\int_{\frac{\pi}{2}}^0d\theta\{\log\cos\theta&+\log\cos\theta(\cos\theta)^2t^2\\ &+\log\cos\theta(\cos\theta)^4t^4+\text{\&c.}\}.\end{aligned}\] \NFolio{S2}{214}Hence we have
\[\int_{\frac{\pi}{2}}^0\frac{\log\cos\theta}{1-b^2(\cos\theta)^2}d\theta=\frac{\pi}{2}\frac{\log\{1+\surd(1-b^2)\}}{\surd(1-b^2)}\FnM{en210}.\]\FnT{en210}{From this it will readily be seen that when \(n\) is any integer we may obtain \[\int_0^{\frac{\pi}{2}}\frac{\log\cos\theta}{\{1-b^2(\cos\theta)^2\}^n}\Sic{211}\] by processes of differentiation in a form involving only algebraical and logarithmic quantities, and so, from what precedes, when \(n\) is any half-integer, in terms of such quantities and of complete elliptic functions.}

The extreme facility and brevity with which the method in the text gives the value of \(F(c)\) for \(b\) indefinitely small is worthy of notice, as in the usual text-books it is obtained by a very indirect and circuitous process. We may obtain in like manner the value of
\[\int_0^{\frac{\pi}{2}}d\theta\frac{1}{(1-e\sin\theta)}\cdot\frac{1}{\surd\{1-c^2(\sin\theta)^2\}}\]
on the same supposition as to \(c\), whether \(1-e\) vanishes with \(1-c\) or remains finite when \(c=1\). On the latter supposition, the definite integral in question has for its value
\[\frac{1}{1-e}\log\frac{2}{b}+\frac{1}{1-e^2}\log\frac{2}{(1+e)^e}\Sic{212}.\]
When \(e=1\), this becomes infinite; when \(e=-1\), the second term becomes \(\frac{1}{4}+\frac{1}{2}\log 2\), and the entire integral is \(\frac{1}{2}\log\frac{4}{b}+\frac{1}{4}\); when \(e=0\), it is \(\log\frac{4}{b}\). Subtracting the half of the latter integral from the former, we shall obtain
\[\int_0^{\frac{\pi}{2}}d\theta\frac{(1-\sin\theta)^2}{(\cos\theta)^3}=\frac{1}{2},\]
which is easily verified.

By taking successively \(e=\surd(-n)\), \(e=-\surd(-n)\), and adding together the halves of the two integrals corresponding to these suppositions, we obtain the \emph{ultimate} value of the complete elliptic integral of the third kind, namely,
\[\int_0^{\frac{\pi}{2}}\frac{d\theta}{1+n(\sin\theta)^2}\cdot\frac{1}{\surd\{1-c^2(\sin\theta)^2\}},\]
from the general formula above given, always of course subject to the condition that \(c\) is supposed indefinitely near to 1\Fn{It seems to be expected of every pilgrim up the slopes of the mathematical Parnassus, that he will at some point or other of his journey sit down and invent a definite integral or two towards the increase of the common stock. The author of these notes has been somewhat late in acquitting himself of this debt of honour, but ventures to hope that the principal results contained in the text above may be thought not unworthy of a place in some future edition of that noble and sumptuous monument of Dutch learning, industry, and fine taste, the invaluable collection of definite integrals by M. Bierens de Haan.}.

\UnitStart{34}{PAPER 34}{34. On the Pressure of Earth on Revetment Walls}
\NFolio{S2}{215}\PaperTitle{On the Pressure of Earth on Revetment Walls}
\SourceLine{\emph{Philosophical Magazine}, \textsc{xx}. (1860), pp. 489--499.}
\Head{\textsc{Part I.}}
\Head{\emph{Critique of the Hypothesis of Parallel “Planes of Rupture.”}}
\textsc{The} ensuing investigation deals with the pressure of \emph{Mathematical} earth. By mathematical earth, I mean earth treated according to the idea of Coulomb, namely, as a \emph{continuous}\Fn{The only \emph{essential} quality of our mathematical earth which differentiates it from actual vulgar earth is this of \emph{continuity}.} mass separable by planes in all directions, but whose separating surfaces exert upon one another forces consisting of two parts, one of the nature of ordinary friction, the other of so-called cohesion. Of the latter, for greater simplicity, I shall commence with taking no account, so that the matter with which we have to deal becomes, so to say, “a frictional fluid.” If we isolate in idea any element of this fluid---suppose, to fix the ideas, a molecule bounded by plane faces, this molecule will be kept at rest by its own weight, the pressures on the several faces, and the forces of friction acting along these faces: these last-named forces are limited not to exceed the product of the corresponding pressures by a certain coefficient, termed the coefficient of friction.

In order to render the inquiry before us quite definite, let us begin with supposing two vertical side walls and a back of solid immoveable masonry, between which the earth is piled up in a determinate form, fronted by a pier of given specific gravity, whose \emph{minimum} thickness is to be determined by the condition that it may just suffice to prevent the pier from being either forced forward or turned round over its further edge. The earth is thus of course supposed to have only one free face, being entirely supported at the sides and the back by the masonry just spoken of. The problem then that we have to solve is evidently the following:---“Of all the possible states of equilibrium of the earth consistent with the assigned conditions, to determine that one which shall make the greater of two quantities to be \NFolio{S2}{216}named the least possible,”---one of these quantities being the thickness of the wall determined by the condition that its friction with the ground shall be just equal to the sum of the horizontal pressures on the wall, the other by the condition that its moment about the edge most remote from the earth shall be just equal to the sum of the moments of the entire thrust upon the wall at each several element thereof in respect to the same edge.

Whenever Coulomb's method leads to a right solution of the problem of revetments, the thrusts on the several elements of the wall will be all parallel; and it may easily be seen that, in solving the problem for this case, we are solving the problem of making the statical sum of the thrusts a minimum; and the result will be the same, whether the pier can only be pushed bodily on its base, or can only turn over an edge, or can do both one and the other. But it must obviously be erroneous to assume as a universal principle, that in the state bordering upon motion, or what is going still further, in a state antecedent to this, the statical sum of the pressures will be a minimum; and if Mr Moseley's “principle of least resistance,” quoted by Professor Rankine, means this, I have no scruple in proclaiming my entire dissent from such an assumption. I do not here enter at all into the question of determining pressure, except in the state of equilibrium bordering upon motion; and in that state common sense points out that it is not the pressure or sum of pressures, but the effect of such pressure or pressures in inducing motion in a certain possible manner, or in any one out of a choice of possible manners, that governs the determination of the minimum. This principle of least resistance is one of the shoals upon which Mr Rankine's investigation appears to me to have split.

Be it observed that the only physical assumption which I propose is this, that if \emph{equilibrium can be preserved consistently with the imposed conditions, equilibrium will be preserved.} Without such a supposition the question would be incapable of treatment without further laws regulating the interior forces than we suppose given. The legitimacy of such an assumption cannot, I think, be seriously called into question, and once made, the problem of determining the wall's thickness becomes a purely mathematical question; one undoubtedly of great difficulty, but perfectly determinate, and falling under the dominion of the Calculus of Variations, as will easily be recognized from the circumstance that the integration of the general equations of equilibrium, if it could be performed, would necessarily contain arbitrary functions, whose form would have to be assigned so as to make a certain quantity or the greatest of a set of quantities a minimum; but the peculiar manner in which the internal forces are defined as subject to satisfy not an equation or system of equations, but a law of inequality, must render it a task exceeding the present powers, at all events, of the writer of this paper, to arrive at a result by the direct application of the Calculus referred to. In order to pave the \NFolio{S2}{217}way to the discussion of the more general inquiry, I shall commence with examining whether under any and what circumstances the forced solution of Coulomb and his followers, founded upon the notion of what have been (it seems to me incautiously) termed planes of fracture or rupture (but which really mean no more than planes for which friction at each point thereof is acting with its utmost energy, that is, if we please so to say, planes of greatest frictional energy\Fn{It is obvious that the notion of the planes in question being the planes in which the earth would begin with crumbling, if the equilibrium were disturbed by the wall giving way (for such is the idea intended to be conveyed by their being called planes of rupture), is quite irrelevant to the determination of their position, and to the solution of the question of the thrust in the wall. But such a notion in itself is objectionable, as assuming a physical fact for which there is no just ground. The idea, or rather I may say the metaphysical process, which unconsciously has swayed Coulomb and his followers to give them this name, appears to me to be the following. “Since it is only along these planes that friction is acting at its full energy, and since, when motion ensues, friction must be acting at its full energy, therefore a change must have taken place in the friction of any other plane before motion can take place along it, which change does not take place along the planes in question. Now every change must operate in time, therefore the motion must have begun along the planes of greatest friction before it can have taken place along any other.” But it is a most dangerous proceeding, and fraught with errors familiar to mathematicians, to attempt to reason from the conditions of equilibrium to those of incipient motion; and that dynamical considerations, and not statical, must decide the incipient directions of the motion in the case before us, will be obvious when we reflect that the friction might be supposed to become \emph{nil}, and then we should be treating of a perfect fluid, in which case the planes of rupture disappear, but none the less would motion take place in determinate directions on any wall of the reservoir containing the fluid giving way. A notable example of the important distinction between rest and equilibrium is afforded by the question (which, I am informed, originated in Caius College, Cambridge) of finding the tension of a rope by which a bucket full of water, with a cork tied to its bottom, is fastened to a fixed point, at the moment when the fastening is cut or gives way. At that moment the vertical pressure in the bottom of the bucket, supposing the specific gravity of the cork to be one-fourth that of water, if it could be estimated on statical principles, that is with reference to the elevation of the surface of the fluid [and some non-mathematical physicists might easily suppose it could be so estimated, since motion has not \emph{yet taken place}, but is only \emph{imminent}], would be the weight of the bucket together with that of the water, together with four times that of the cork, and so it would appear as if the tension would be increased by the cutting of the string, whereas, in fact, precisely the contrary effect will take place; for since downward momentum must result from the impending motion of the cork upwards and the water downwards, part of the weight of the water and cork is spent as downward moving force, and consequently only a portion remains to act as vertical pressure upon the bucket, just as an air-cushion will press with less force than its weight on the seat which bears it, when, in consequence of the air being let out, part of the weight is being expended in lowering the top of the cushion.}), is the true solution; that is to say, I shall investigate under what conditions the surfaces of “rupture” or “of greatest energy of friction” are or can be planes; and I shall easily be able to ascertain these conditions, and to prove that when they are satisfied (but not otherwise) the results of the received theory are exact.

Professor Rankine, in the light in which he appears in a paper published in the \emph{Transactions} of the Royal Society, is not to be ranked among those whom I have called the followers of Coulomb. He is entitled to the merit of \NFolio{S2}{218}having perceived that the received hypothesis rested on no solid foundation, and of having been the first (publicly at least) to assert that the equations of internal equilibrium must be resorted to for the satisfactory discussion of the question; but, notwithstanding the sincere esteem in which I hold the great abilities of this gentleman, I have been compelled to come to the conclusion, and trust to be able to satisfy himself, that the use he has made of these equations is illusory, and that his results bear upon their very face a demonstrable character of error.

\ShortRule
Under the supposed \emph{data}, it is, if not obvious, at all events assumed by all writers on the subject, that the equilibrium of every vertical section of the earth, parallel to the side walls, may be determined \emph{per se}, and that we may treat the question as one regarding space of only two dimensions. I shall therefore, with a view to clearness, treat of the equilibrium of any one such section; the molecules, whose equilibrium is to be considered, will be spoken of as bounded by lines instead of planes, and so we shall speak of lines instead of planes of “rupture,” and we may thus conform our language to the relations of the figure actually represented upon the paper.

For the benefit of those to whom the conditions of molecular equilibrium are new, it may be well to indicate briefly how they may be obtained, still keeping within our prescribed framework of two-dimensioned space (although the reader will not experience the slightest difficulty in extending them to space of three dimensions)\Fn{I have purposely begun with the beginning, because I wish to give perfect precision to the terms Thrust, Pressure, and Stress, as I shall use them. Some recent authors on mechanics have wished to distinguish force measured statically from force measured by acceleration, by giving to the former the name of pressure. But surely unnecessary confusion is introduced into mechanical language when we are thereby reduced to speak of the pressure of friction, and ought to enunciate the cardinal law of friction by stating that the \emph{pressure of friction} bears to the \emph{pressure of pressure} a certain limiting relation. I acknowledge an objection scarcely less valid (except that it has antiquity to plead in excuse) to the use of the term accelerating force; as we may be thereby reduced to speak of the accelerating force of a retarding influence, as friction, or of an influence which does not necessarily either accelerate or retard, as in the case of a centripetal pull upon a body moving uniformly in a circle. I think this difficulty in language may be met to some extent by giving to force, usually called accelerative, the designation of alternative, and to force measured by weight or momentum that of quantitative force. There is no magic in names, however well selected, but there may be a great deal of mischief arising out of a confused and uncertain nomenclature.}. Through any point in the interior of the plane-mass at rest, imagine a small rectilinear element to be drawn. The entire molecular force exerted on this actual element might be termed the thrust; but by the thrust I shall understand \emph{the unit of thrust}, corresponding to the well-known conception of \emph{unit of pressure} for the particular case of a fluid mass. This thrust (or unit of thrust) may be imagined separated into two parts, one perpendicular to the element, which may be \NFolio{S2}{219}termed the \emph{pressure}, the other parallel to it, which may be termed \emph{face-force} [for the case we shall have more especially to consider, the face-force receives the name of \emph{friction}, and is limited to be less than the \emph{pressure} multiplied by the so-called coefficient of friction]. As the element acted upon turns round, the thrust changes in magnitude and direction, and to the totality of the thrusts going forth in all directions from a given point we may give the name of \emph{stress}\Fn{Thus, stress stands in somewhat the same relation to its component thrusts, as a radiant point to the luminous rays which it emits.}. We shall now be able to obtain two sorts of conditions---one giving the necessary law connecting the various \emph{thrusts} of the same \emph{stress}, the other expressing the law of the variation of the pressure and facial force (together constituting the thrust) upon an element given in direction in passing from one stress to another; we may call these respectively the equations of distribution and the equations of variation.

Let \(PQRS\) be any infinitely small molecule bounded by lines at right angles to one another. Since this is kept at rest by its own weight, by the lines of pressures perpendicular to \(QR\) and \(PS\), and the other pair perpendicular to \(PQ\) and \(RS\), and by the facial forces acting along \(PQ\), \(QR\), \(RS\), \(SP\) respectively, if we call \(f\) the face-force [that is, the unit of face-force] on \(PS\), it is obvious that the corresponding quantity for \(QR\) will differ from it by an infinitely small quantity; in like manner \(f'\) may be taken as the face-force on \(QR\), \(PS\Sic{213}\) respectively. Hence the couples whose moments \((f.QR)\times QP\) and \((f'.PQ)\times QR\) respectively must be equal and opposite, or in other words, \(f\) being understood to act to or from \(Q\), according as \(f'\) acts to or from \(Q\), we must have \(f=f'\). To fix the ideas, conceive the face-forces to tend towards \(Q\). Let us now consider the equilibrium of the triangular molecule \(PQR\). Call the pressure on \(PQ\) \((R)\), the pressure on \(RQ\) \((P)\), the face-force on \(PQ\) or \(QR\) \((Q)\). In comparison with the thrusts on the faces of our triangular molecule, gravity or other impressed forces may be neglected as giving rise to quantities of an inferior order of smallness.

\FigLine{\Fig{S2_219}{}}
Let \(QP\), \(QR\) be regarded as two fixed rectangular axes, and let \(QPR=\theta\). Let the pressure and face-force on \(PR\) (always understanding thereby the units of such forces) be called \(N\) and \(F\) respectively (\(F\), to fix the ideas, being taken to act from \(P\) to \(R\)). Then resolving the forces perpendicular to \(PR\), we obtain
\[\begin{aligned}N.PR=R.PQ.\cos QPR&+P.QR\cos QRP\\ &+Q.PQ\sin QPR+Q.QR\sin QRP,\end{aligned}\]
or
\[N=R(\cos\theta)^2+2Q\cos\theta\sin\theta+P(\sin\theta)^2;\] \NFolio{S2}{220}and resolving parallel to \(PR\), we have
\[\begin{aligned}F\times PR=R.PQ\sin QPR&-P.QR\sin QRP\\ &+Q.PQ\cos QPR-Q.QR\cos QRP,\end{aligned}\]
or
\[F=(R-P)\sin\theta\cos\theta.\]

Imagine now \(QPR\) to be represented by a single point \(O\). \(R\), \(P\) are respectively the pressures, and \(N\Sic{214}\) the face-force (“units of pressures and of face-force”) on elements drawn in the orthogonal directions \(OX\), \(OY\); \(N\) the pressure, and \(F\) the face-force on an element drawn in the direction \(OP\), making an angle \(\theta\) with \(OX\). Obviously, therefore, if we draw in all directions from \(O\) lines whose lengths are as the inverse square roots of the pressure-part of the thrust acting on those lines, calling the length of line corresponding to \(\theta\), \(r\), we have
\[\frac{1}{r^2}=R(\cos\theta)^2+2Q\sin\theta\cos\theta+P(\sin\theta)^2,\]
\(R\), \(Q\), \(P\) being constant quantities.

Consequently the locus of the extremities of these lines is a conic; and taking new axes of coordinates in the directions of the principal axes of this conic, and understanding by \(R\) and \(P\) the pressures perpendicular to those axes respectively, the equations obtained assume the form
\[N=R(\cos\theta)^2+P(\sin\theta)^2,\tag{1}\]
\[F=(R-P)\sin\theta.\cos\theta;\tag{2}\]
showing that in elements in the directions of the principal axes the face-forces vanish, and the thrusts become purely pressures, that is, forces perpendicular to the surfaces upon which they act. \(R\) and \(P\) are of course essentially positive, as otherwise the molecules would be subject to a force of separation instead of compression, and consequently the conic in question is an ellipse. The total value of the thrust \(=\surd(N^2+F^2)\)
\[=\surd\{R^2(\cos\theta)^2+P^2(\sin\theta)^2\}.\tag{\(\alpha\)}\]

\(R\) and \(P\) will evidently be in the directions in which, for a given point, the entire thrust, as well as the pressure-part of it, is the least and greatest. These directions may be said to be those of “principal thrust.” If we start from any point and proceed from that point always in the direction of a line of principal thrust so as to form a continuous curve, two such curves cutting each other at right angles will intersect every point of the mass at rest, of which, in the case of mathematical earth, I may state, by way of anticipation, that only one can cut the free surface when that surface is supposed to form part of a horizontal plane.

These lines may also be termed the principal lines of pressure, or simply the lines of pressure; and this name may be considered indifferently to have \NFolio{S2}{221}reference either to the fact that the thrust \emph{in the direction of the tangent} at any point in any such curve is the thrust acting upon the normal, or to the fact that the thrust \emph{upon the tangent} at any point is in the direction of the normal; as either one of such conditions implies the other.

The cosine of the angle between the pressure and the thrust will be
\[\frac{R(\cos\theta)^2+P(\sin\theta)^2}{\surd\{R^2(\cos\theta)^2+P^2(\sin\theta)^2\}};\]
which, calling the principal semiaxes of the ellipse referred to \(a\) and \(b\) respectively, and the rectangular coordinates of any point therein \(x\) and \(y\), becomes
\[\frac{\frac{x^2}{a^2}+\frac{y^2}{b^2}}{\surd\left(\frac{x^2}{a^4}+\frac{y^2}{b^4}\right)}=\frac{1}{\surd\left(\frac{x^2}{a^4}+\frac{y^2}{b^4}\right)}\]
which is equal to the perpendicular from the centre on the tangent divided by the radius vector, showing that the direction of the thrust on any radius of the ellipse in question is in the direction of the conjugate diameter, whereby it is seen that the line of thrust, and the line thrust upon, stand in a reciprocal relation to each other.

I may add the cursory remark as regards the value of the total thrusts in the case more immediately before us, that [as is apparent from the equation (\(\alpha\))] they will be represented in relative magnitude by the radius vector drawn in the direction of the line thrust upon, to meet, not the ellipse of pressures just described, but another ellipse whose major and minor axes are to one another in the duplicate ratio of the other two.

If we wish, however, to present the above results in a form more immediately translateable into the actual case of nature, I mean that of space with three dimensions, it becomes expedient to use a different ellipse, or rather the same ellipse in another position, to represent the stress at any point.

In the equations above found, connecting \(N\) and \(F\) with \(P\), \(Q\), \(R\), \(\theta\) is the angle made with a fixed axis, not by the line of pressure \(R\), but by the element on which this pressure is exerted. Let \(\phi\) be the angle made by the pressure itself, so that \(\phi=\theta+\frac{\pi}{2}\), then we have
\[\begin{aligned}N&=P(\cos\phi)^2-2Q\sin\phi\cos\phi+R(\sin\phi)^2\\ F&=(P-R)\sin\phi\cos\phi.\end{aligned}\]
And the same process as has been already employed will serve to show that we may construct an ellipse such that the inverse square of the radius vector in every direction may represent the magnitude of the \emph{pressure} in that \NFolio{S2}{222}direction (that is the magnitude of the normal part of the thrust upon the element perpendicular to that direction), and in this ellipse the radius vector and perpendicular to the tangent at each point will represent the corresponding directions of pressure and thrust, which obviously will coincide for the directions of greatest and least pressure.

If, now, we go out into space of three dimensions, it will readily be anticipated, and may easily be proved, that an ellipsoid whose radii vectores represent the relative magnitudes of the inverse square roots of the pressures takes the place of the ellipse, the thrusts and pressures correspond respectively (in direction) to the normal and radius vector at each point, and in three directions, at right angles to each other, these latter come together.

It is desirable that the reader should bear in mind that the ellipse of which I have spoken is in fact only a principal section of this ellipsoid. The assumption which (following in the track of my predecessors) I shall make, that the greatest energy of friction exerted at any point will be exerted in some direction in a vertical plane parallel\Sic{215} to the revetment wall, will be seen from what follows a little further on, to imply that every such plane contains the radius vector which makes the greatest angle with the normal, and consequently the section of the ellipsoid of stress with which we are dealing will be the plane of greatest and least thrust, or greatest and least pressure. By way of aid to the imagination in seizing this subtle conception of stress (a real conquest in physical ideology due to the last quarter of the present century, although its first germ may be recognized in the much earlier molecular view of the circumambient pressures round about each internal point of a perfect fluid), I have gone thus briefly into the generation of the ellipse and ellipsoid above described; but I shall have very little occasion, except for occasional facility of reference, to have resort to them, as the equations (1) and (2) will suffice for my purpose in the present inquiry.

These are the equations which govern the distribution of stress; and it may be convenient to confer upon the ellipse whose radii vectores are in length inversely as the square roots of the pressures acting upon them, the name of the ellipse of \emph{pressures}, in order to obviate any possibility of the position of this ellipse being confounded with that of the one which would, I believe, more ordinarily go by the name of the ellipse of \emph{stress}. Every point in the mass is the centre of such an ellipse; and those ellipses, if properly drawn, will represent completely, and on the same scale, the magnitude and distribution of the pressures round about any point. It is almost needless to add that for a perfect fluid these ellipses would become circles.

Let us now proceed to establish the law of the variation of the stresses, or, to speak more accurately, of the thrusts acting on planes drawn in \NFolio{S2}{223}any given directions, on passing from one point of the mass to another. Returning to our little rectangular element \(PQRS\), and considering the lines \(PQ\), \(PS\) to be given in direction, so that we may consider \(PQ=dx\) and \(PS=dy\), and calling the units of pressure on \(PQ\) and \(RQ\) \(L\) and \(N\), the unit of face-force \(M\), the impressed forces of acceleration \(X\) in the direction of \(x\), and \(Y\) in the direction of \(y\), and the unit of mass \(\rho\), by simple estimation of the forces in the directions of \(x\) and \(y\) respectively we obviously obtain, due attention being paid to the mode of fixing the positive directions of \(X\) and \(Y\),
\[\begin{aligned}\frac{dL}{dy}+\frac{dM}{dx}&=\rho Y,\\ \frac{dN}{dx}+\frac{dM}{dy}&=\rho X.\end{aligned}\]

If, as in the case with which we shall have to deal, the sole impressed force is that of gravity, and if we treat the weight of a unit of the mass as unity, and make the axis of \(x\) horizontal and that of \(y\) vertical, the equations become
\[\begin{aligned}\frac{dL}{dy}+\frac{dM}{dx}&=1,\\ \frac{dN}{dx}+\frac{dM}{dy}&=0.\end{aligned}\]
These, being the equations which control the law of the variation of the thrusts estimated in given directions in passing from one stress to another, I call the equations of variation of stress.

I now proceed to the application of the principles above set forth to the treatment of the particular question in hand.

Let \(\mu\) be the coefficient of friction of the earth upon itself, and \(\mu=\tan\lambda\), so that \(\lambda\) is the angle of repose; by this is to be understood that the thrust on any element can never make, with the perpendicular to that element, an angle greater than \(\lambda\). Now the general law of the distribution of stress proves that the actual angle between the perpendicular to the element and its thrust will in two directions be zero. Hence at any given point it will pass through all gradations, from zero up to a certain limit. Here presents itself the question, Is that limit \(\lambda\), or can it be \(\lambda\) for every point in the mass? As we have no right to assume \emph{à priori} that this limiting angle in that state of equilibrium which we wish to determine must be equal to \(\lambda\) throughout the mass, and obviously it will not be so for actual cases of equilibrium which arise, we want a name to distinguish the maximum ratio which friction bears to pressure in any specified stress from the absolute maximum which this ratio is capable of attaining. We may name the former the coefficient of frictional energy; and for every point where this is equal to the absolute coefficient of friction, we may say the friction of the stress is at its maximum \NFolio{S2}{224}energy. Let \((\mu)\) be the coefficient of frictional energy for any given stress, and \((\lambda)=\tan^{-1}(\mu)\) the corresponding angle of repose. [We may also, if we please, term \((\mu)\) and \((\lambda)\) the relative coefficient and relative angle of repose respectively, that is, relative to any assigned stress.] Let the ratio between the maximum and minimum thrust of any stress be called \(\gamma^2\): a simple relation connects \(\gamma\) and \((\lambda)\)\Fn{This relation and its importance are well known to Professor Rankine.}.

For calling, as before, \(L\) the pressure, and \(M\) the face-force (now the friction), we have by equation (1),
\[\begin{aligned}L&=P(\cos\theta)^2+R(\sin\theta)^2,\\ M&=(P-R)\sin\theta\cos\theta,\\ R&=P\gamma^2,\\ \tan(\lambda)&=(\mu)=\text{maximum value of }\frac{M}{L}.\end{aligned}\]
To find this maximum, we have
\[\delta\{\cot\theta+\gamma^2\tan\theta\}=0.\]
Hence
\[\gamma\tan\theta=1,\]
and therefore
\[\cot(\lambda)=\frac{2\gamma}{1-\gamma^2},\]
therefore
\[(1-\gamma^2)-2\gamma\tan\lambda\Sic{216}=0,\]
or
\[\gamma=\sec(\lambda)-\tan(\lambda)=\frac{1-\sin(\lambda)}{\cos(\lambda)}=\tan\left(45^\circ-\frac{(\lambda)}{2}\right).\]

This equation expresses the universal relation between the form of the ellipse of pressures for any stress and the relative angle of repose for such stress.

The problem we have just solved may be presented advantageously, in order to make the impression of it more vivid (as it is of cardinal importance), under a geometrical point of view. Taking any radius vector of the ellipse of pressures, the angle between it and its conjugate radius is \(90^\circ\) at any vertex; at some point therefore it will be at a minimum, and this minimum will be the complement of the relative angle of repose.

From the preceding investigation, it will easily be seen that, to find the ray-directions which give this minimum, we have only to construct a rectangle circumscribing the ellipse, and either of its two diagonals will be in the direction required, and the angle between either such ray and the principal axes \emph{plus} or \emph{minus} half the angle between it and the normal (which angle is the relative angle of repose) will be half a right angle\Fn{In fact the diameters which coincide with the directions of these diagonals are conjugate diameters, equally inclined to the principal axes; and these, as I suppose must be well known, are the conjugate diameters whose inclination to each other is a minimum.}.

\UnitStart{35}{PAPER 35}{35. On the Equation P(m)+E(m/m-1)P(m-1)+E(m/m-2)P(m-2)+…+E(m)=mm+1/2}
\NFolio{S2}{225}\PaperTitle{On the Equation \par\vskip4pt{\fontsize{12}{16}\selectfont\(\displaystyle P(m)+E\left(\frac{m}{m-1}\right)P(m-1)+E\left(\frac{m}{m-2}\right)P(m-2)+\ldots+E(m)=m\frac{m+1}{2}.\)}}
\SourceLine{\emph{Quarterly Journal of Mathematics}, \textsc{iii}. (1860), pp. 186--190.}
\(P(m)\) I use to denote the number of integers less than \(m\) and prime to it except when \(m=1\), in which case \(P(m)=1\). \(E\left(\frac{m}{r}\right)\) I use to denote the integer part of \(\frac{m}{r}\), or the whole of \(\frac{m}{r}\) if \(\frac{m}{r}\) is an integer.

Then evidently if we use \(\frac{m}{r;}\) to denote \emph{unity} when \(m\) contains \(r\) and \emph{zero} in all other cases
\[E\left(\frac{m}{r}\right)-E\left(\frac{m-1}{r}\right)=\frac{m}{r;}.\]

Again, it is well known that the factors of any binomial function, as for instance \(x^{12}-1\), are made up of the prime factors of all the binomial factors of \(x^{12}-1\) as \(x^2-1\), \(x^3-1\), \(x^4-1\), \(x^6-1\), \(x^{12}-1\), and consequently that
\[m=\frac{m}{1;}P(1)+\frac{m}{2;}P(2)+\frac{m}{3;}P(3)+\ldots+\frac{m}{m;}P(m),\]
which equation may also be easily proved independently (\emph{vide} note at end).

Let now
\[\begin{aligned}E\left(\frac{m}{m}\right)P(m)+E\left(\frac{m}{m-1}\right)P(m-1)&+E\left(\frac{m}{m-2}\right)P(m-2)\\ &+\ldots+E\left(\frac{m}{1}\right)P(1)=u_m.\end{aligned}\]

Then
\[\begin{aligned}E\left(\frac{m-1}{m-1}\right)P(m-1)&+E\left(\frac{m-1}{m-2}\right)P(m-2)\\ &+\ldots+E\left(\frac{m-1}{1}\right)P(1)=u_{m-1}.\end{aligned}\]

\NFolio{S2}{226}Hence
\[u_m-u_{m-1}=\frac{m}{m;}P(m)+\frac{m}{m-1;}P(m-1)+\ldots+\frac{m}{1;}P(1)=m.\]

Hence
\[u_m=m\frac{m+1}{2}+C,\]
and since \(u_1=1\) we must make \(C=0\), and
\[u_m=m\frac{m+1}{2},\]
as was to be shown.

\textsc{Note}.---Proof of the equation
\[P(m)+\frac{m}{(m-1);}P(m-1)+\frac{m}{(m-2);}P(m-2)+\ldots+1=m.\]

Let \(a\), \(b\), \(c\ldots\) be the prime factors of \(m\), so that
\[m=a^\alpha.b^\beta.c^\gamma\ldots,\]
and, for example, suppose
\[m=a^\alpha.b^\beta.c^\gamma.\]
Then the numbers contained in \(m\) may be divided into groups as follows: one group in which \(a\), \(b\), \(c\) all appear, another in which only two of the letters \(a\), \(b\), \(c\) appear, a third in which only one of them appears, and finally \emph{unity} in which none of them appears.

The sum of the numbers of integers prime to \(m\) and less than it for the factors in the first group
\[\begin{aligned}&=(a^{\alpha-1}+a^{\alpha-2}+\ldots+1)(b^{\beta-1}+b^{\beta-2}+\ldots+1)(c^{\gamma-1}+c^{\gamma-2}+\ldots+1)\\ &\quad\times(a-1)(b-1)(c-1)\\ &=(a^\alpha-1)(b^\beta-1)(c^\gamma-1).\end{aligned}\]
In like manner the sum of the numbers of such integers for the factors in the second group
\[=(a^\alpha-1)(b^\beta-1)+(a^\alpha-1)(c^\gamma-1)+(b^\beta-1)(c^\gamma-1),\]
for the third group
\[=(a^\alpha-1)+(b^\beta-1)+(c^\gamma-1),\]
and for \emph{unity}
\[=1.\]

Hence the total sum of such factors
\[\begin{aligned}&=a^\alpha.b^\beta.c^\gamma\\ &=m,\end{aligned}\]
as was to be shown, and so in the like manner whatever may be the number of prime constituents \(a\), \(b\), \(c\ldots\) in \(m\).

\Right{\textsc{q. e. d.}}
\NFolio{S2}{227}P.S. 1. By successive integration the theorem first established may be generalized, and preserving the same notations as before, it emerges into the following proposition:
\[\begin{gathered}\SumS{0}{i}{\infty}P(i^r)\times\left[\frac{\left(E\frac{m}{i}\right)\left(E\frac{m}{i}+1\right)\ldots\left\{E\frac{m}{i}+(r-1)\right\}}{1.2\ldots r}\right]\\ =\SumS{1}{m}{m}(m^r).\end{gathered}\]
Thus let
\[r=2.\]
Then
\[\begin{gathered}\SumS{0}{i}{\infty}P(i^2)\left\{\frac{\left(E\frac{m}{i}\right)\left(E\frac{m}{i}+1\right)}{2}\right\}\\ =\Sigma m^2=\frac{m(m+1)(2m+1)}{2.3},\end{gathered}\]
or observing that
\[P(i^q)=i^{q-1}.P(i),\]
\[\begin{gathered}\SumS{0}{i}{\infty}iP(i)\left\{E\left(\frac{m}{i}\right)E\left(\frac{m}{i}+1\right)\right\}\\ =\frac{m(m+1)(2m+1)}{3}.\end{gathered}\]

\emph{Example}, let
\[m=5,\]
\[\begin{aligned}5P(5)&=20,&&\\ 4P(4)&=8,&E\left(\frac{5}{4}\right)&=1,\\ 3P(3)&=6,&E\left(\frac{5}{3}\right)&=1,\\ 2P(2)&=2,&E\left(\frac{5}{2}\right)&=2,\\ &&E\left(\frac{5}{1}\right)&=5,\end{aligned}\]
\[\begin{aligned}&20\times 2+8\times 2+6\times 2+2\times 6+5\times 6\\ &=110,\end{aligned}\]
\[\frac{5\times 6\times 11}{3}=110.\]
Or we may use the theorem under the form following:
\[\SumS{1}{i}{n}\left[P(i^r)\times S\left\{E\left(\frac{n}{i}\right)\right\}^{r-1}\right]=S(n^r),\]
where it is to be observed that
\[Sq^r\text{ means }1^r+2^r+\ldots+q^r.\]

\NFolio{S2}{228}\emph{Example}, let
\[r=3,\]
then
\[\begin{gathered}S\left(E\frac{n}{i}\right)^2=\frac{\left(E\frac{n}{i}\right)\left(E\frac{n}{i}+1\right)\left(2E\frac{n}{i}+1\right)}{2.3},\\ Sn^3=\left\{n\left(\frac{n+1}{2}\right)\right\}^2,\end{gathered}\]
accordingly
\[\begin{gathered}\SumS{1}{i}{n}\left\{P(i^3)\times\frac{\left(E\frac{n}{i}\right)\left(E\frac{n}{i}+1\right)\left(2E\frac{n}{i}+1\right)}{6}\right\}\\ =\left(n\frac{n+1}{2}\right)^2.\end{gathered}\]

Thus let
\[n=4,\]
then
\[\begin{gathered}\begin{aligned}E\left(\frac{4}{4}\right)&=1,&\frac{1.2.3}{2.3}&=1,&P(4^3)&=16\times 2=32,\\ E\left(\frac{4}{3}\right)&=1,&\frac{1.2.3}{2.3}&=1,&P(3^3)&=9\times 2=18,\\ E\left(\frac{4}{2}\right)&=2,&\frac{2.3.5}{2.3}&=5,&P(2^3)&=4\times 1=4,\\ E\left(\frac{4}{1}\right)&=4,&\frac{4.5.9}{2.3}&=30,&P(1^3)&=1,\end{aligned}\\ 32+18+20+30=100,\\ \left(\frac{4.5}{2}\right)^2=100.\end{gathered}\]

P.S. 2. The fundamental theorem in its simplest terms is as follows:

If \(i_1\), \(i_2\ldots i_r\) be any arbitrary positive integers
\[n^r=(\Sigma)^r\left[P\{(i_1)^{r-1}\}P\{(i_2)^{r-2}\}\ldots P(i_{r-1})\Sic{217}\times\frac{n}{i_1i_2\ldots i_r}\Sic{218}\right];\]
the \((\Sigma)^r\) meaning merely the sign of summation \(r\) times repeated.

\emph{Example}, let
\[r=2,\quad n=4,\]
4 is divisible by
\[\begin{aligned}&1\times 1,\quad 2\times 1,\quad 4\times 1,\\ &1\times 2,\quad 2\times 2,\\ &1\times 4,\end{aligned}\]
\[P(1)=1,\quad P(2)=1,\quad P(4)=2,\]
\[\begin{aligned}&1\times 1\times 1+1\times 1\times 1+1\times 1\times 2\\ &+2\times 1\times 1+2\times 1\times 1\\ &+4\times 2\times 1\\ &=4+4+8=16=4^2.\end{aligned}\]

It is obvious that this theorem must be capable of being reduced to an algebraical identity by writing \(n=a^\alpha.b^\beta.c^\gamma\ldots\) as I have shown in the \emph{note} above for the case \(r=1\).

The proof is left to the ingenuity of the reader.

\UnitStart{36}{PAPER 36}{36. On a Property of Prime Numbers Connected with Fermat's Theorem}
\NFolio{S2}{229}\PaperTitle{On a Property of Prime Numbers Connected with Fermat's Theorem}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lii}. (1861), pp. 161--163.}
While studying the arithmetical properties of the Bernoulli numbers and other numbers analogous to them, I came quite recently upon a representation of the residue modulo \(p^2\) of the same exponential function \(r^{p-1}\) whose residue modulo \(p\) is unity, as Fermat's theorem tells us. Let us call the integer \(\frac{r^{p-1}-1}{p}\) the Fermat quotient, of which \(p\) will be called the modulus and \(r\) the base. Assuming the base to be a prime number, I find that the residue of the quotient modulo its modulus can be expressed by a series of fractions whose denominators are all the numbers less than the modulus \(p\), and whose numerators are periodic numbers depending only on the base \(r\).

Indeed, if the modulus is an odd prime number, the fractions expressing this residue will have as successive denominators \(p-1\), \(p-2\), \(p-3\), \(\ldots\), 2, 1, and as numerators the endlessly repeated cycle 1, 2, 3, \(\ldots\), \(r-1\), \(r\), with the understanding that the cycle of numerators starts with the term congruent to \(\frac{1}{p}\) modulo \(r\). For example, let \(r=5\). By this rule we shall have
\[\frac{5^{p-1}-1}{p}\equiv\frac{1}{p-1}+\frac{2}{p-2}+\frac{3}{p-3}+\frac{4}{p-4}+\frac{5}{p-5}+\frac{1}{p-6}+\frac{2}{p-7}+\ldots\]
when \(p\) is of the form \(10k+1\), but [since \(2\times 3\equiv 1\) (mod 5)]
\[\equiv\frac{3}{p-1}+\frac{4}{p-2}+\frac{5}{p-3}+\frac{1}{p-4}+\frac{2}{p-5}+\ldots\]
when \(p\) is of the form \(10k+2\). It is well to note that since the sum of the reciprocals of the denominators is congruent to zero modulo \(p\), we can increase or decrease all the terms \NFolio{S2}{230}of the cycle at once by any one number we please, and can consequently replace the cycle 1, 2, 3, \(\ldots\), \(r\) with a more symmetrical cycle whose middle term is zero. Thus, taking \(r=3\), we find (modulo \(p\))
\[\frac{3^{p-1}-1}{p}\equiv-\frac{1}{p-1}+\frac{1}{p-3}-\frac{1}{p-4}+\frac{1}{p-6}-\frac{1}{p-7}\ldots,\]
or
\[\equiv-\frac{1}{p-2}+\frac{1}{p-3}-\frac{1}{p-5}+\frac{1}{p-6}\ldots,\]
according as \(p\) is of the form \(6n+1\) or \(6n-1\), respectively.

For example, let \(p=7\); then
\[\begin{gathered}-\frac{1}{6}+\frac{1}{4}-\frac{1}{3}+\frac{1}{1}\equiv-6+2-5+1\equiv 6\equiv\frac{3^6-1}{7}\\ \text{that is }\equiv 104\text{ (mod 7)}.\end{gathered}\]
Now take \(p=11\); then
\[\begin{gathered}\frac{1}{9}-\frac{1}{8}+\frac{1}{6}-\frac{1}{5}+\frac{1}{3}-\frac{1}{2}\equiv 5-7+2-9+4-6\equiv 0\equiv\frac{3^{10}-1}{11}\\ \text{that is }\equiv 22\times(3^5+1)\text{ (mod 11)}.\end{gathered}\]

It remains to give the series for the case in which the base of the Fermat quotient is the number 2. In this case we find
\[\frac{2^{p-1}-1}{p}\equiv\frac{2}{p-3}+\frac{2}{p-4}+\frac{2}{p-7}+\frac{2}{p-8}+\frac{2}{p-11}+\ldots,\]
or
\[\equiv\frac{2}{p-2}+\frac{2}{p-3}+\frac{2}{p-6}+\frac{2}{p-7}+\frac{2}{p-10}+\ldots,\]
according as \(p\) is of the form \(4k+1\) or \(4k-1\), respectively. More general theorems can be stated by substituting an arbitrary number for \(p\) and a maximum indicator for \(p-1\). For the moment I will confine myself to a remark on the arithmetical constitution of the Bernoulli numbers and the analogous numbers that occur in the expansion of the secant, whose study led me to the law given above. As for the Bernoulli numbers, it is already known from the theorem published almost simultaneously by Messrs. Clausen and Staudt that the denominator of \(B_n\) is a product of prime numbers to the first power, made up of all the prime numbers that, when diminished by unity, are divisors of \(2n\). But the important point seems to have gone unnoticed that the numerator of \(B_n\) will contain all the factors of \(n\) that are not powers of factors of the denominator, so that if \(n\) contains \NFolio{S2}{231}\(p^i\), but does not contain \(p-1\), the numerator of \(B_n\) will contain \(p^i\); as a corollary, we may note that, for any prime number \(p\), the numerator of \(B_p\) will always contain \(p\). As for the numbers in the secant series, which we may call the Euler numbers after Euler, who first calculated them, and which are all, as we know, positive integers, and which I propose to denote by the symbol \(E\), here is a property they enjoy.

Let \(p\) be a prime number such that \(p-1\), or more generally \((p-1)p^i\), is a factor of \(2n\). Then if \(p\) is of the form \(4h+1\), \(p^{i+1}\) will be a factor of \(E_n\); but if \(p\) is of the form \(4h-1\), \(p^{i+1}\) will be a factor of \(2(-1)^{n-1}+E_n\). It is understood that \(E_n\) denotes the coefficient of \(\frac{x^{2n}}{1.2\ldots 2n}\) in the expansion of the secant of \(x\). I may note in passing that if we combine the two rules for \(B_n\) and \(E_n\), we see that the denominator of their product cannot have any prime numbers of the form \(4k+1\) as factors.

Euler calculated the \(E\) up to \(E_9\), but gave an incorrect value for the last, which Mr. Rothe corrected in the \emph{Journal de Crelle}, in a paper communicated by Mr. Ohm. By my rule, \(E_9+2\) must contain the three factors 3, 7, 19, which agrees with the value given by Rothe, but not with Euler's. It was in connection with my new theory of partitions of numbers that I became particularly interested in the Bernoulli and Euler numbers, both of which enter into the expansions that the theory requires. Indeed, this theory needs every kind of number whose generating function is \(\Sigma\frac{\rho^g}{e^t-\rho}\) (\(g\) being any given integer, and \(\rho\) a root of unity of any degree). According to the degree of the equation of which \(\rho\) is a primitive root, we may call them Bernoulli numbers (or sub-Bernoulli numbers, if you like) of such and such an order. So far, it seems that only the Bernoulli numbers of the first and second orders (which are connected by the familiar exponential factor) and those of the fourth order, to which the so-called Euler numbers do in fact belong, have been taken into account. But in every order these numbers have arithmetical properties well worth studying; I hope to return to them and have the honor of making them the subject of another communication to the Academy.

\UnitStart{37}{PAPER 37}{37. Addition to the Note Published in the Previous Compte Rendu}
\NFolio{S2}{232}\PaperTitle{Addition to the Note Published in the Previous Compte Rendu}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lii}. (1861), pp. 212--214.}
In the note I had the honor of presenting to the Academy last Monday, which was published in the \emph{Compte rendu}, I gave the residue of the number \(E_n\) modulo \(p^{i+1}\) for the case in which \(n\) contains the factor \((p-1)p^i\), with \(p\) an odd prime number. It remained to express the same residue in the case of \(p=2\), that is, when \(n\) contains the factor \(2^i\). I then find that \(E_n\) is congruent to 1 modulo \(2^{i+1}\).

But at the same time I found another theorem, very general and very useful in calculations of this kind; here is what it says. If \(n\) and \(n'\) are nonzero integers, and \(2n\) and \(2n'\) are congruent modulo \((p-1)p^i\), we shall have

\(1^\circ\)
\[(-)^nE_n\equiv(-)^{n'}E_{n'}\text{ (mod }p^{i+1})\]
when \(p\) is an odd prime number,

\(2^\circ\)
\[E_n\equiv E_{n'}\text{ (mod }2^i)\]
when \(p=2\), that is, when \(n\) and \(n'\) are congruent modulo \(2^{i-1}\)\Fn{An entirely analogous theorem should hold for the Bernoulli numbers of the 2nd order, that is, for the numbers multiplying \(\frac{x^{2n-1}}{1.2\ldots 2n}\) in the series expansion of \(\frac{1}{e^x+1}\).}.

If we recall that \(E_1=1\) and combine the last part of this theorem with the one stated above, we arrive at once at this remarkable consequence: Every Euler number is of the form \(4k+1\). This simple law seems to have escaped the illustrious inventor of these numbers, since the value he gave for \(E_9\) is of the form \(4k-1\). By referring to the theorems I have found, we can hardly make \NFolio{S2}{233}mistakes in calculating the numbers \(E\) without detecting them. For example, starting from the four values
\[E_1=1,\quad E_2=5,\quad E_3=61,\quad E_4=1385,\]
we can say a priori that \(E_9\) is of all the linear forms
\[5k+1,\quad 11k+1,\quad 13k+9,\quad 16k+1,\quad 17k+1;\]
moreover, from the form of 18, the double of the index 9, which contains the factors 6, \(2\times 3\), 18, we know that \(E_9\) is also of the linear forms
\[7k-2,\quad 9k-2,\quad 19k-2.\]

The value 24048 79661 671 found by Euler satisfies none of these eight conditions; all eight, on the other hand, are satisfied by the value 24048 79675 441 given by Mr. Rothe. Thus we can not only say that the first value is wrong, but also have every reason to believe the second is correct, although Mr. Rothe did not substantiate it by giving the details of his calculations.

I will note in closing that the theorem stated above offers a way to tell whether a given prime number \(p\) can occur as a factor in any term of the indefinite sequence \(E\), or in any term of the sequence \(E\pm\alpha\), formed from the first by increasing or decreasing its terms by the same given number \(\alpha\). For if this happens in one of these sequences, \(p\) must be a factor of at least one of the first \(\frac{p-1}{2}\) terms of that sequence, and even of one of the first \(\frac{p-3}{2}\) terms when \(\alpha=0\). We see that this last point is correct by recalling that, since all prime numbers \(4k+1\) are factors of Euler numbers, we need consider only divisors \(4k-1\); now according to the theorem of the preceding note, \(E_{\frac{p-1}{2}}\) cannot be divisible by \(p\) when the latter is of the form \(4k-1\). For example, a look at the first four Euler numbers 1, 5, 61, \(5\times 277\) is enough to prove that none of the numbers in the indefinite sequence \(E\) is divisible by 3, 7, or 11.

Similar considerations apply without difficulty to divisors \(p^i\).

\UnitStart{38}{PAPER 38}{38. Note on the Communications Made at the Meetings of January 28 and February 4, 1861}
\NFolio{S2}{234}\PaperTitle{Note on the Communications Made at the Meetings of January 28 and February 4, 1861}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lii}. (1861), pp. 307, 308.}
\Center{(\emph{Extract from a letter addressed to} M. \textsc{Serret} \emph{by} Mr. \textsc{Sylvester}.)}
In the note I had the honor of presenting to the Academy recently, which was published in the \emph{Compte rendu} for the meeting of February 4 last, I gave a theorem connecting two congruences, one concerning the \emph{indices} of the Euler numbers and the other the numbers themselves; and at the same time I stated\Fn{See page \EdPage{\Pp{S2-232}{232}} of this volume.} that an analogous theorem should hold for the Bernoulli numbers. Here is what the theorem says:

Let \(p\) be a prime number and \(n\) and \(n'\) two integers whose doubles \(2n\), \(2n'\) contain neither of the factors \(p\), \(p-1\), and are congruent modulo \((p-1)p^i\) (where \(i\) is any positive integer or zero); the Bernoulli numbers \(B_n\) and \(B_{n'}\) will be connected by the congruence
\[(-)^n\frac{B_n}{n}\equiv(-)^{n'}\frac{B_{n'}}{n'}\quad\text{(mod }p^{i+1}).\]
Note that, under the stated conditions, \(p\) cannot be 2 or 3.

To give an example of this theorem, let us take \(n=7\), \(n'=17\); the numbers \(2n\) and \(2n'\) will be congruent modulo \(11-1\) and also modulo \((5-1)5\); moreover,
\[\frac{B_7}{7}=\frac{1}{6},\quad\frac{B_{17}}{17}=\frac{2\ 577\ 687\ 858\ 367}{17\times 6}.\]
Consequently, we shall have
\[\frac{B_7}{7}-\frac{B_{17}}{17}=-\frac{2\ 577\ 687\ 858\ 350}{102}\equiv 0\quad\text{(mod }11\times 25),\]
which can be checked at once.

\NFolio{S2}{235}I take this opportunity to make an important remark about the formula by which I expressed the residue of \(\frac{r^{p-1}-1}{p}\) modulo \(p\) in the case \(r=2\). This formula can advantageously be replaced by the following:
\[\frac{2^{p-1}-1}{p}\equiv-\frac{\frac{1}{2}}{p-1}+\frac{\frac{1}{2}}{p-2}-\frac{\frac{1}{2}}{p-3}+\ldots\quad\text{(mod }p),\]
which is quite like the formulas for the case in which \(r\) is an odd prime number and, unlike the one I first found, does not require us to distinguish the forms \(4k+1\) and \(4k-1\) of the prime modulus \(p\).

As for the case in which the base \(r\) of the Fermat quotient \(\frac{r^{p-1}-1}{p}\) is composite, there is no difficulty in expressing the residue of the quotient modulo \(p\) by sequences of fractions whose denominators are the numbers less than \(p\) and whose numerators form cycles just as they do when \(r\) is a prime number. Indeed, to get the sequences I have just spoken of, we need only use the obvious congruence
\[\frac{(abc\ldots k)^{p-1}-1}{p}\equiv\frac{(a^{p-1}-1)+(b^{p-1}-1)+(c^{p-1}-1)+\ldots+(k^{p-1}-1)}{p}\text{ (mod }p),\]
in which \(a\), \(b\), \(c\), \(\ldots\), \(k\), denote arbitrary integers, equal or unequal. By means of this congruence, simple additions immediately reduce the case of a composite base \(r\) to that of a prime base.

\UnitStart{39}{PAPER 39}{39. On the Involution of Straight Lines in Space Considered as Axes of Rotation}
\NFolio{S2}{236}\PaperTitle{On the Involution of Straight Lines in Space Considered as Axes of Rotation}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lii}. (1861), pp. 741--745.}
\Center{Note presented by M. \textsc{Chasles}.}
As we know, any infinitesimal displacement of a rigid body can be represented by rotations of the body about six axes. Indeed, the usual way of representing this displacement by three rotations and three translations is a special case of the method I am speaking of, if we take three of the six axes at an infinite distance from the body. Yet the arrangement of the six axes is not arbitrary in an absolute sense. For if the six axes are chosen so that forces acting along them on a rigid body can be found that balance one another, rotations about these axes are no longer independent; that is, a rotation about one of these axes can be resolved into rotations about the others, and so the six axes will really be equivalent to at most five. In this case we may say that the six axes form a system in \emph{involution}; and the object of this note is to specify the geometrical characters by which such an involution can be recognized, and further, to give a way to construct such a system and, given five of the axes, to find the most general locus of the sixth.

The author first takes up the cases in which there are fewer than five given straight lines, and in which one more is to be found that will form with the given lines a system of straight lines capable of representing the directions of a system of forces (or of rotations, which comes to the same thing) in equilibrium. He has occasion to cite Mr. Möbius's Statics (\emph{Lehrbuch der Statik}; Leipzig, 1837), and in particular a paper in which that learned geometer dealt with these same questions (\emph{Ueber die Zusammensetzung unendlich kleiner Drehungen}; see \emph{Journal de Crelle}, vol. xviii, pp. 189--212).

\NFolio{S2}{237}He continues as follows:

I come to the question (the principal object of this note) of involution for the maximum of six lines. I suppose these lines given, with the exception of one, whose geometrical locus is to be found. I combine the five given lines four at a time; and, where it can be done, I draw two transversals meeting the four straight lines in each combination. In general we shall thus have five pairs of transversals.

Under these circumstances I can state the following remarkable geometrical proposition: if we choose an arbitrary point in space and draw through it a transversal to each of the pairs of transversals just mentioned, all the transversals so drawn (five in number, in general) will lie in the same plane; and correlatively, if we cut the pairs of transversals by any plane, the straight lines (generally five in number) joining the two points of intersection for each pair will all cross at the same point. I call a point and a plane that determine each other in this way \emph{pole} and \emph{polar plane}.

I take any straight line that cuts any one pair of transversals, choose at will two points \(O\) and \(O'\) on this line, and find the respective polar planes of \(O\) and \(O'\) (which can always be done, since there are at least two pairs of transversals besides the pair cut by the line \(OO'\)), say \(P\) and \(P'\). In the plane \(P\) I take any two points \(E\) and \(F\), and through \(E\) and \(F\) I draw two lines, each of which cuts both lines of any one of the pairs of transversals I have spoken of, and which meet the plane \(P'\) at \(E'\) and \(F'\); I construct two \emph{homographic pencils} in \(P\) and \(P'\) in which the rays \(OO'\), \(OE\), \(OF\) correspond to \(O'O\), \(O'E'\), \(O'F'\) in that order, and I say that every straight line that meets any two corresponding rays of these two pencils will be in involution with the five given lines, and \emph{conversely}, every line in involution with the five given lines will meet two corresponding rays of these two pencils.

So far I have supposed that the line common to the two pencils was chosen in a direction that crosses the two straight lines of one of the known pairs of transversals. This restriction can now be dropped, for we can choose as the line of centres of the pencils any straight line that meets two corresponding rays; that is, any sixth straight line in involution with the five given lines may serve as a ray common to two homographic plane pencils arranged so that every line meeting two corresponding rays in the two pencils will itself be in involution with the five given lines.

I add, as virtually contained in what precedes, that the locus of all the lines that are in involution with the given lines and \NFolio{S2}{238}pass through a given point is the polar plane of that point (in accordance with the definition of pole and polar plane explained above). Mr. Möbius had already proved that this locus must be a plane, but had omitted to give a way to construct it.

We may also note that each of the five given lines meets two corresponding rays in every pair of pencils constructed by the method given above; the same will hold for every straight line lying on the hyperboloid of which any three of the given lines are generators; and I add that any six lines, each of which meets two corresponding rays in a pair of pencils, will be in involution with one another.

We may give the name \emph{conjugate axes} to each pair of lines all of whose transversals are in involution with a given system of five straight lines. These systems of axes have remarkable properties in relation to one another, of which for the moment I will point out only the following: \emph{A hyperboloid can always be drawn through any two pairs of conjugate axes.}

Here are the most striking metric properties of the pairs of homographic pencils in question. The two straight lines perpendicular to the line of centres in the two planes of the homography will be corresponding rays; accordingly, if we rotate one of the pencils about the line of centres until it lies in the same plane as the other pencil, corresponding rays will meet along a straight line perpendicular to the line of centres, and I find that the point where this perpendicular cuts the line of centres will be the \emph{pole} of the plane that passes through this line and bisects the dihedral angle formed by the two homographic planes. Let us call this point the \emph{pivot} of the line of centres: I shall have occasion to return to it in a moment.

Consider the set of all the conjugate axes, that is, all the pairs of corresponding rays in all the pairs of pencils belonging to a given system of five lines. I say that along these two axes we can apply two forces whose magnitudes will be in an absolutely constant ratio for the given system, in such a way that they will be statically equivalent to two forces of suitably chosen magnitudes along any two other conjugate axes. Taking any line that cuts these two axes as the line of centres of a homographic pair containing these two axes as corresponding rays, the two forces that must act along them to balance the two fixed forces will have equal \emph{moments} about the \emph{pivot} of this line. Consequently, if we know the pivot of just one line of centres that meets two fixed conjugate axes carrying the lines in involution with a system of five given lines, we can construct all the pairs of \NFolio{S2}{239}homographic pencils whose lines of centres meet these same axes. For not only will the planes of the homography be known for each pair, but so will the anharmonic ratio of its two pencils, because the positions of the pivots will be determined. We may add that, since the perpendicular distances of all the pivots belonging to the same conjugate axes from those two axes must be in a constant ratio, the geometrical locus containing them all will be a surface of the second degree, and obviously a hyperboloid.

Since all the conjugate axes belonging to a system of five given straight lines can be considered as directions of two forces statically equivalent to two forces given in magnitude and position, we see from what was said above that the infinite set of all pairs of forces equivalent to one another has this remarkable property, already given by Mr. Möbius (\emph{Journal de Crelle}, vol. x. p. 317): the transversals drawn from the same arbitrary point in space to meet the directions of the forces in each pair all lie in the same plane, which may be called the polar plane of the given point. This is a reciprocal polarity quite as clearly defined as the more ordinary polarity associated with a given surface of the second degree. We see that the polarity in question here can be considered as associated with two pairs of straight lines that are generators of the same hyperboloid.

In a later communication I will briefly add the algebraic characters of all the cases of involution, and I will give a determinant (made up of determinants formed by combining the coefficients of the equations of six or fewer straight lines, written in their most general forms) by which we can tell whether or not these straight lines are in involution, and can also distinguish the different kinds of involution, and even recognize other singular arrangements of these lines that constitute a kind of imperfect involution. As I treat it, this whole theory follows from the most elementary notions of the statics of rigid bodies.

\UnitStart{40}{PAPER 40}{40. Note on the Involution of Six Lines in Space}
\NFolio{S2}{240}\PaperTitle{Note on the Involution of Six Lines in Space}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lii}. (1861), pp. 815--817.}
Let us denote six straight lines by the numbers 1, 2, 3, 4, 5, 6. Let us take the equations of each of these lines in their most general form (using tetrahedral coordinates). Thus let line \(i\) be defined by the equations
\[a_ix+b_iy+c_iz+d_iu=0,\quad\alpha_ix+\beta_iy+\gamma_iz+\delta_iu=0;\]
similarly let line \(j\) be defined by the equations
\[a_jx+b_jy+c_jz+d_ju=0,\quad\alpha_jx+\beta_jy+\gamma_jz+\delta_ju=0,\]
and let \(i,j\) stand for the determinant
\[\begin{vmatrix}a_i,&b_i,&c_i,&d_i\\ \alpha_i,&\beta_i,&\gamma_i,&\delta_i\\ a_j,&b_j,&c_j,&d_j\\ \alpha_j,&\beta_j,&\gamma_j,&\delta_j\end{vmatrix}.\]
This being done, let us form the determinant (which I will call \(\Delta_6\)):
\[\begin{vmatrix}&1,2&1,3&1,4&1,5&1,6\\ 2,1&&2,3&2,4&2,5&2,6\\ 3,1&3,2&&3,4&3,5&3,6\\ 4,1&4,2&4,3&&4,5&4,6\\ 5,1&5,2&5,3&5,4&&5,6\\ 6,1&6,2&6,3&6,4&6,5&\end{vmatrix}.\]
If the six straight lines 1, 2, 3, 4, 5, 6 are in involution, we shall have
\[\Delta_6=0;\]
conversely, if \(\Delta_6=0\), the six lines will be in involution.

Restricting ourselves to the five numbers 1, 2, 3, 4, 5, we can form a determinant analogous to \(\Delta_6\) (say \(\Delta_5\)) containing only five rows and five columns, which will be a minor determinant of the first order of the large determinant \(\Delta_6\). Likewise for \(\Delta_4\), etc.

\NFolio{S2}{241}If \(\Delta_6=0\) and \(\Delta_5=0\) (without \emph{all} the minor determinants of the first order of \(\Delta_6\) being zero), the five lines 1, 2, 3, 4, 5 will form a system in involution among themselves. If all the minor determinants of the first order are zero (which requires only one more condition, that is, three conditions in all), the six lines from 1 to 6 will all be met by the same straight line.

If \(\Delta_6=0\), \(\Delta_5=0\), \(\Delta_4=0\), then in general the four lines from 1 to 4 will be in involution among themselves; I will not dwell here on the possible exceptions. I will add only that if \(\Delta_5=0\) with no further condition, the five lines from 1 to 5 will all be met by the same straight line. If \(\Delta_4=0\), with no further condition, the four lines from 1 to 4 will admit \emph{only one transversal} meeting all four, instead of the two that ordinarily exist for four straight lines in space. Mr. Cayley was the first to make this last observation. Further, he independently found a determinant equal to the square root of \(\Delta_6\), which consequently serves just as well as \(\Delta_6\) to define the involution.

I have no room to give this other determinant here, but I must add that it is of great use in the analytical study of the theory of involution.

Please allow me to take this opportunity to correct an error that slipped into the statement of a theorem given in the \emph{Comptes rendus} (January 28, 1861). In the second paragraph of the note, in place of “as numerators the endlessly repeated cycle\ldots modulo \(r\),” read “as numerators the endlessly repeated cycle of integers congruent to \(\frac{1}{p}\), \(\frac{2}{p}\), \(\frac{3}{p}\), \(\ldots\), \(\frac{r}{p}\) and lying among the numbers 1, 2, 3, \(\ldots\), \(r\).” And further down, in place of “but since\ldots{} \(10k+2\)” read: “but, since \(7\times 3\equiv 1\) (mod 5),
\[\equiv\frac{3}{p-1}+\frac{1}{p-2}+\frac{4}{p-3}+\frac{2}{p-4}+\frac{5}{p-5}+\ldots\]
when \(p\) is of the form \(10k+7\).”

\UnitStart{41}{PAPER 41}{41. Note on the 27 Straight Lines of a Surface of the 3rd Degree}
\NFolio{S2}{242}\PaperTitle{Note on the 27 Straight Lines of a Surface of the 3rd Degree}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lii}. (1861), pp. 977--980.}
My research on the involution of axes of rotation necessarily led me to study the geometrical properties of the 27 straight lines that lie on every general surface of the 3rd degree, and I found a theorem for representing these lines in a way that removes all difficulty in investigating their mutual relations. Using this theorem, which I communicated to him, Mr. Cayley managed before I did to give a geometrical construction of these 27 lines; but his construction requires us to know 8 given straight lines, that is, one straight line taken as the base, cut by 3 pairs of intersecting straight lines (whose traces on the base form a system of 6 points in \emph{involution}), and also cut by a 7th straight line. It follows from the known theory of these 27 lines (as my distinguished friend has shown very well) that a surface of the 3rd degree can be constructed that will contain these 8 straight lines (the base and the 7 other lines that cut it).

By making use of my theorem in a different way, I have managed to give a construction of a similar kind, but more symmetrical and simpler than Mr. Cayley's, at least in the data it requires, which in my case are a straight line cut by 5 other straight lines with no further condition.

This is the system of straight lines that comes up quite naturally in the theory of mechanics I was working on, and that I decided at the outset to use to solve the problem, at the very time I received from Mr. Cayley the solution with the new system of data I spoke of above. Here is a first observation that will be useful later. If we take 5 completely arbitrary straight lines, say \(a\), \(b\), \(c\), \(d\), \(e\), and group them four at a time, we can construct 5 systems of pairs of transversals; but if the 5 given lines meet the same straight line, say \(x\), it is obvious that these 5 pairs will reduce to this straight line and 5 other transversals. Now it is easy to prove that these last 5 will all in turn be met by another straight line, say \(\xi\); we may conveniently name them \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\epsilon\), where \(\alpha\) is the second transversal to \(b\), \(c\), \(d\), \(e\); \(\beta\) to \(a\), \(c\), \(d\), \(e\), etc.

\NFolio{S2}{243}My second observation is a very important one: 6 straight lines, 5 of which are cut by the 6th, lie on the same surface of the 3rd degree, and conversely any system of 5 straight lines on a surface of the 3rd degree that do not cut one another are cut by the same straight line. I must add that if 5 straight lines are all cut by the same 2 straight lines, infinitely many surfaces of the 3rd degree can be passed through these 7 lines, including 2 ruled surfaces, and the converse theorem will hold too.

Let us write the 12 lines
\[\begin{matrix}&&x&&\\ a,&b,&c,&d,&e\\ \alpha,&\beta,&\gamma,&\delta,&\epsilon\\ &&\xi&&\end{matrix},\]
where we suppose that \(a\), \(b\), \(c\), \(d\), \(e\) are all met by \(x\), but by no other straight line, and that \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\epsilon\) are the 5 transversals to \(a\), \(b\), \(c\), \(d\), \(e\) taken four at a time, and \(\xi\) the common transversal to \(\alpha\beta\gamma\delta\epsilon\).

Let us also form the system \(ABCDE\), where \(A\) is the transversal to \(xa\alpha\xi\), \(B\) to \(xb\beta\xi\), \(C\) to \(xc\gamma\xi\), \(D\) to \(xd\delta\xi\), and \(E\) to \(xe\epsilon\xi\); that is, \(A\) is the intersection of the plane through \(xa\) and the plane through \(\xi\alpha\), and similarly for \(B\), \(C\), \(D\), \(E\).

Finally let us draw the 10 transversals designated by combining the symbols of the 4 lines that each meets, that is, \(a\alpha b\beta\), \(a\alpha c\gamma\), \(a\alpha d\delta\), \(a\alpha e\epsilon\), \(b\beta c\gamma\), \(b\beta d\delta\), \(b\beta e\epsilon\), \(c\gamma d\delta\), \(c\gamma e\epsilon\), \(d\delta e\epsilon\). It is well to note that the two straight lines \(a\), \(\beta\) intersect, as do \(b\), \(\alpha\), and that \(a\alpha b\beta\) means the intersection of the two planes of \(a\beta\), \(b\alpha\). A similar remark applies to the other straight lines in this series of 10. We see that we have found
\[1+5+5+1+5+10=27\text{ straight lines}.\]
It is easy to prove geometrically that all these straight lines lie on the same surface of the 3rd degree, and that this surface will contain no other straight line. I must add, to make the picture of this system of 27 straight lines more complete, that the last 10 will each cut 6 others besides the 4 given by the four-letter notation itself; that is, \(a\alpha b\beta\) will meet not only \(a\), \(\alpha\), \(b\), \(\beta\), but also \(C\), \(D\), \(E\) and \(c\gamma d\delta\), \(c\gamma e\epsilon\), \(d\delta e\epsilon\), and so on for the others. Thus it is easy to see that each of the 27 straight lines will be met by 10 others, each combination of 3 that do not meet one another by 3 others that do not meet one another, each combination of 4 that do not meet one another by 2 others on the surface, etc., in accordance with the beautiful results Messrs. Salmon and Cayley gave long ago in the \emph{Cambridge and Dublin Mathematical Journal}.

We can sum up the preceding construction in a few words.

\NFolio{S2}{244}Given 5 straight lines met by a 6th, we construct 5 more met by a new 6th, so that each straight line in either group of 5 meets 4 in the other. The 12 straight lines thus linked intersect (by construction) at \(2\times 5+5\times 4\), that is, at 30 points, and consequently lie two by two in 30 planes, each of which stands in a reciprocal relation to one of the others. The intersections of these pairs of reciprocal planes give rise to 15 new straight lines, which, combined with the 12 already named, form a system (the most general that can exist) of 27 \emph{real} straight lines belonging to a surface of the 3rd degree. It goes without saying that there are surfaces of this degree for which the 27 straight lines are not all \emph{real}.

I intend to have a system of 27 straight lines made in iron or brass wire by the method given above, and to have stereographic copies made, so that we may have the unexpected pleasure of seeing with the eyes of the body all the straight lines (the skeleton, so to speak) of a surface of the 3rd degree, with their 135 points of intersection, the 45 triangles, the hexagons lying on one and the same hyperboloid and others not so situated, and the other marvels of this involution, so complicated and yet so symmetrical.

Please allow me to take this opportunity to correct an error in my communication given in the \emph{Comptes rendus} (April 15, 1861): In the 4th paragraph the words “the two straight lines perpendicular \ldots corresponding rays; accordingly” should be struck out. Further down in the same paragraph the words “perpendicular to the line of centres” should be struck out, and in the next line for “perpendicular” read “straight line.”

M. Chasles's fine observation in the same issue of the \emph{Comptes rendus}, on a way to find a system of 6 straight lines in involution by means of the perpendiculars to the trajectories of 6 points in the infinitesimal displacement of a rigid body, is borne out by a fairly simple application of the method of virtual velocities.

For if we give a rigid body acted on by 6 forces along given straight lines 6 arbitrary displacements, we shall get 6 independent homogeneous equations that the magnitudes of the 6 forces must satisfy if the forces are to balance one another. In general this will not be possible; but suppose that one of the displacements can be made in such a way that all the virtual velocities of the 6 points of application are zero. One of the six equations will disappear, that is, will become an identity, and the system of five remaining linear equations will admit a solution.

\UnitStart{42}{PAPER 42}{42. Generalization of a Theorem of M. Cauchy's}
\NFolio{S2}{245}\PaperTitle{Generalization of a Theorem of M. Cauchy's}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{liii}. (1861), pp. 644, 645.}
In his 1844 paper on \emph{arrangements}, M. Cauchy established the following theorem:

Let \(n\) be a given integer,
\[\alpha a+\beta b+\gamma c+\ldots+\lambda l=n;\]
suppose that \(a\), \(b\), \(c\), \(\ldots\), \(l\) are distinct integers and that \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\), \(\lambda\) are integers. Then, letting the values of the system \(a\), \(b\), \(c\), \(\ldots\), \(l\) vary in all possible ways, we shall have
\[\Sigma\frac{1}{\pi\alpha.\pi\beta\ldots\pi\lambda a^\alpha b^\beta\ldots l^\lambda}=1,\]
where \(\pi x\) denotes the product \(1.2.3\ldots x\).

I will prove that the general value of \(\Sigma\frac{\omega^{\alpha+\beta+\ldots+\lambda}}{\pi\alpha.\pi\beta\ldots\pi\lambda a^\alpha b^\beta\ldots l^\lambda}\) can be expressed very simply for any value of a constant \(\omega\).

Indeed, it is very easy to see that if we set up the equation in positive integers
\[x_1+x_2+x_3+\ldots+x_r=n\]
and assign to \(x_1\), \(x_2\), \(\ldots\), \(x_r\) all possible values that satisfy this equation (counting as distinct solutions that differ in the values of \(x\), even though they contain the same set of values), we can represent the series (called a function of \(n\) and \(\omega\)) in the form
\[\sum_{r=\infty}^{r=1}\Sigma\frac{1}{x_1x_2\ldots x_r}\frac{\omega^r}{\pi(r)},\]
that is,
\[\sum_{r=\infty}^{r=1}F(r,n)\frac{\omega^r}{\pi(r)}.\]
\NFolio{S2}{246}Now we see at once that \(F(r,n)\) is nothing but the coefficient of \(t^n\) in the expansion of the generating function \(\left(t+\frac{t^2}{2}+\frac{t^3}{3}+\ldots\right)^r\), that is, in the expansion of \([\log(1-t)^{-1}]^r\). So obviously the whole series will be the coefficient of \(t^n\) in the expansion of \(e^{\omega\log[(1-t)^{-1}]}\), that is, of \(t^n\) in \(\left(\frac{1}{1-t}\right)^\omega\).

Taking \(\omega=1\), we see that the value is always unity for every value of \(n\), which is Cauchy's theorem. If we take \(\omega=-i\), with \(i\) any integer less than \(n\), we find the value zero. In the case \(\omega=-1\), Mr. Cayley had already made this remark in the \emph{Philosophical Magazine} (March 1861). If we take \(\omega=\frac{1}{2}\), we find \(\frac{1.3.5\ldots 2n-1}{2.4.6\ldots 2n}\) as the value of the series. This can also be deduced by the method of arrangements, using the theorem that the number of \emph{substitutions} of \(2n\) letters that can be represented by cycles of even order only is \([1.3.5\ldots(2n-1)]^2\), a theorem that I believe to be new, but that is closely connected with Mr. Cayley's celebrated theorem on the value of the determinants called \emph{skew}.

Here is one last observation on the general theorem. Note that the exponent of \(\omega^{\alpha+\beta+\ldots+\lambda}\) is the number of parts in the partition of \(n\) represented by \(\alpha\) repetitions of \(a\), \(\beta\) of \(b\), \(\ldots\), \(\lambda\) of \(l\): I will therefore call \(\alpha+\beta+\gamma+\ldots+\lambda\) the \emph{index} of this partition, and I say that, given the \emph{number} of these indices, say \(\mu\) (a number we can find for any value of \(n\) by Euler's well-known theorem on unrestricted partitions), we can make the values of these \(\mu\) indices depend on the solution of a system of \(2\mu\) algebraic equations in \(2\mu\) unknowns. For whatever the value of \(\omega\), we shall know from the theorem in the text the value of \(\frac{\omega^{i_1}}{q_1}+\frac{\omega^{i_2}}{q_2}+\ldots+\frac{\omega^{i_\mu}}{q_\mu}\), where \(i_1\), \(i_2\), \(\ldots\), \(i_\mu\) will be the indices sought, and \(q_1\), \(q_2\), \(\ldots\), \(q_\mu\) will be unknown quantities, but independent of \(\omega\). Substituting in turn \(\omega\), \(\omega^2\), \(\omega^3\), \(\ldots\), \(\omega^{2\mu}\) for \(\omega\) and writing \(\omega^{i_r}=I_r\), we shall have \(2\mu\) equations of the form
\[\frac{I_1^k}{q_1}+\frac{I_2^k}{q_2}+\ldots+\frac{I_\mu^k}{q_\mu}=C,\]
with \(k\) taking all values from 1 through \(2\mu\). We can therefore form an equation on which the value of each of the quantities \(I_1\), \(I_2\), \(\ldots\), \(I_\mu\) will depend, and consequently that of their logarithms \(i_1\), \(i_2\), \(\ldots\), \(i_\mu\), the \(\mu\) indices of the unrestricted partition of \(n\).

\UnitStart{43}{PAPER 43}{43. Addition to the Note Entitled “Generalization of a Theorem of M. Cauchy's,” and Published in the “Compte Rendu” for the Meeting of October 7 Last}
\NFolio{S2}{247}\PaperTitle{Addition to the Note Entitled “Generalization of a Theorem of M. Cauchy's,” and Published in the “Compte Rendu” for the Meeting of October 7 Last}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{liii}. (1861), pp. 722--725.}
By proceeding as in the note in question, we can very easily solve a slightly more complicated problem in the theory of \emph{arrangements}, namely: \emph{To find the number of substitutions of \(n\) letters that can be represented by a given number \(r\) of cyclic substitutions of odd orders.}

For this number not to be zero, \(n-r\) must be an even number \(2i\); the number sought will then be the following sum,
\[\Sigma[(\nu_1^2+\nu_1)(\nu_2^2+\nu_2)\ldots(\nu_e^2+\nu_e)\ldots(\nu_i^2+\nu_i)],\]
where the sign \(\Sigma\) ranges over all possible systems of integers \(\nu_1\), \(\nu_2\), \(\ldots\), \(\nu_e\), \(\ldots\), \(\nu_i\) satisfying the inequalities
\[\nu_e>\nu_{e-1}+1,\quad\nu_e<n-1.\]

Let \([n,r]\) denote the number of substitutions expressed by the preceding sum, and \((n,r)\) the corresponding number for the case in which each of the \(r\) cyclic substitutions may be of even or odd order indifferently. It has already been found that \((n,r)\) is the sum of the products of any \(n-r\) of the numbers 1, 2, 3, \(\ldots\), \((n-1)\), and we now see that \([n,r]\) is nothing but the sum of the products of \(\frac{n-r}{2}\) factors, each of which is the product of a term of the same sequence of numbers by the next term. And just as \((n,r)\) satisfies the functional equation
\[\frac{(n+1,r+1)-(n,r)}{n}=(n-1,r),\]
\NFolio{S2}{248}the function \([n,r]\) satisfies the analogous equation
\[\frac{[n+2,r+2]-[n,r]}{n}=(n+1)[n-2,r]+(n-1)[n-3,r-1],\]
as is easy to check.

We may add that \((n,r)\) (when \(n-r\) is positive) and \([n,r]\) (when \(\frac{n-r}{2}\) is positive) are both divisible by \(n\) when \(n\) is a prime number. This theorem is well known for \((n,r)\), but seems to me new for \([n,r]\). In any event, we can use the same proof in both cases, based on the fact that the number of products of cycles corresponding to each partition of \(n\) is obviously a multiple of \(n\).

Here is an example of the theorem stated at the beginning of this note: The number of substitutions of 6 letters that can be represented by the product of two cycles of odd orders will be, by our general formula,
\[2\times 12+2\times 20+6\times 20=184,\]
which can be checked very easily by observing that this number must be
\[6\times 24+10\times 4=184.\]

It is also very easy to prove that the total number of substitutions of \(n\) letters represented by a product of cyclic substitutions of odd orders is
\[[1.3.5\ldots(n-1)]^2\]
when \(n\) is even (this is the same number we already found for cyclic substitutions of even order), and
\[n[1.3.5\ldots(n-2)]^2\]
when \(n\) is odd.

We may give a very considerable extension to the theorems just stated by considering the number of substitutions of \(n\) letters formed as products of \(r\) cyclic substitutions in which the order of each cycle is congruent to a number \(\rho\) modulo a given modulus \(\mu\).

The solution always depends on combinations of the numbers in the series 1, 2, 3, \(\ldots\), \((n-1)\). I will confine myself here to the case \(\rho=1\), which is the simplest, apart from \(\rho=0\), whose solution is obvious. In the case \(\rho=1\), the number sought is expressed by the sum
\[\Sigma\frac{\Pi(\nu_1+\mu-1)\Pi(\nu_2+\mu-1)\ldots\Pi(\nu_i+\mu-1)}{\Pi(\nu_1-1)\Pi(\nu_2-1)\ldots\Pi(\nu_i-1)},\]
\NFolio{S2}{249}where we put \(i=\frac{n-r}{\mu}\) and the numbers \(\nu\) are subject to the conditions
\[\nu_e>\nu_{e-1}+\mu-1,\quad\nu_e<n-\mu+1.\]
Consequently we can state the following theorem:

If \(n\) is a prime number and \(r\) and \(\mu\) are any two given numbers, the sum of the products of \(r\) groups of \(\mu\) consecutive terms of the series \(1.2.3\ldots(n-1)\) (assuming that each group contains numbers distinct from those in every other group) will be divisible by \(n\), provided that \(\mu r\) is less than \(n-1\).

In the case \(\mu=1\), we are back at the familiar theorem associated with Wilson's theorem.

As an example of the new theorem, let \(n=11\), \(\mu=3\), \(r=3\). We should find, and we do in fact find, that the sum
\[\begin{aligned}&1.2.3.4.5.6.7.8.9\\ +&1.2.3.4.5.6.8.9.10\\ +&1.2.3.5.6.7.8.9.10\\ +&2.3.4.5.6.7.8.9.10\end{aligned}\]
is divisible by 11. Indeed, this sum is the number of substitutions of 11 letters formed as products of two cyclic substitutions restricted to 1, 4, 7, or 10 letters. The four products that occur in this sum are among the fifty-five products we would have to take in the corresponding case of the ordinary theorem associated with Wilson's.

\UnitStart{44}{PAPER 44}{44. Direct Proof of Lagrange's Theorem on the Minimum Numerical Values of a Linear Function, with Integer Coefficients, of an Irrational Quantity}
\NFolio{S2}{250}\PaperTitle{Direct Proof of Lagrange's Theorem on the Minimum Numerical Values of a Linear Function, with Integer Coefficients, of an Irrational Quantity}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{liii}. (1861), pp. 1267--1272.}
Following Euler, I will use the symbol \((a,\penalty300 b,\penalty300 c,\penalty300 \ldots,\penalty300 l)\) to represent the denominator of the convergent with partial quotients \(a\), \(b\), \(c\), \(\ldots\), \(l\), so that \((b,\penalty300 c,\penalty300 \ldots,\penalty300 l)\) will represent the numerator of the same fraction. Let \(\nu\) be any quantity incommensurable with unity, and let
\[\frac{(b,\ldots,h,k)}{(a,b,\ldots,h,k)},\quad\frac{(b,\ldots,h,k,l)}{(a,b,\ldots,h,k,l)}\]
be two successive convergents of \(\nu\). As usual, I will call these convergents \(\frac{p}{q}\), \(\frac{p'}{q'}\); we shall have
\[\nu=\frac{[b,\ldots,h,(k+\theta)]}{[a,b,\ldots,h,(k+\theta)]}=\frac{N}{D},\text{ where }\theta<\frac{1}{l}.\]
From this we conclude
\[\begin{aligned}p-\nu q&=\frac{(b,\ldots,h,k)(a,b,\ldots,h,k+\theta)-(a,b,\ldots,h,k)(b,\ldots,h,k+\theta)}{D}\\ &=\theta\frac{(b,\ldots,h,k)(a,b,\ldots,h)-(a,b,\ldots,h,k)(b,\ldots,h)}{D}\\ &=(-1)^i\frac{\theta}{D},\end{aligned}\]
with \(i\) denoting the number of quantities \(a\), \(b\), \(\ldots\), \(h\).

Put
\[p-\nu q=\Delta;\]
we shall have
\[D\Delta=(-1)^i\theta.\tag{1}\]

\NFolio{S2}{251}Take
\[(p-\lambda)-\nu(q-\mu)=\Delta',\]
with \(\lambda\) and \(\mu\) any integers such that \(\Delta'^2<\Delta^2\), excluding the case where \(p-\lambda=0\), \(q-\mu=0\); then
\[\Delta'=\Delta+\frac{\mu(b,\ldots,h,k+\theta)-\lambda(a,b,\ldots,h,k+\theta)}{D}=[(-1)^i\theta+A\theta+B]\div D,\]
where
\[\left.\begin{aligned}A&=(b,\ldots,h)\mu-(a,b,\ldots,h)\lambda,\\ B&=(b,\ldots,h,k)\mu-(a,b,\ldots,h,k)\lambda.\end{aligned}\right\}\tag{2}\]

Thus, for \(\Delta'^2\) to be less than \(\Delta^2\), \(A\) and \(B\) must have opposite signs, unless \(A\) or \(B\) is zero.

If \(A=0\),
\[\begin{gathered}\lambda=r(b,\ldots,h),\quad\mu=r(a,b,\ldots,h),\\ B=r[(a,b,\ldots,h)(b,\ldots,h,k)-(b,\ldots,h)(a,b,\ldots,h,k)]=(-1)^ir,\end{gathered}\]
and
\[D\Delta'=(-)^i(\theta+r),\]
which would be contrary to the hypothesis.

Similarly, if \(B=0\),
\[\lambda=r(b,\ldots,h,k),\quad\mu=r(a,b,\ldots,h,k),\]
and \(D\Delta'\) becomes
\[(-)^i\theta(1-r),\]
so \(\Delta'^2\) cannot be less than \(\Delta^2\) unless \(r=1\), which would give
\[p-\lambda=0,\quad q-\mu=0,\]
the case we have excluded.

Thus, since \(A\) and \(B\) must have opposite signs, \(\frac{\lambda}{\mu}\) will lie between \(\frac{(b,\ldots,h,k)}{(a,b,\ldots,h,k)}\) and \(\frac{(b,\ldots,h)}{(a,b,\ldots,h)}\), that is, \(\frac{(b,\ldots,h,\infty)}{(a,b,\ldots,h,\infty)}\), and consequently, as is very easy to see, \(\frac{\lambda}{\mu}\) will be of the form
\[\frac{\left(b,\ldots,h,\frac{\rho}{\sigma}\right)}{\left(a,b,\ldots,h,\frac{\rho}{\sigma}\right)}.\]
Now we may suppose that \(\frac{\rho}{\sigma}\) is either an integer or an irreducible fraction greater than \(k\); moreover, as it is easy to prove that \(\sigma.\left(b,\penalty300 \ldots,\penalty300 h,\penalty300 \frac{\rho}{\sigma}\right)\), \(\sigma.\left(a,\penalty300 b,\penalty300 \ldots,\penalty300 h,\penalty300 \frac{\rho}{\sigma}\right)\) are prime to one another, we must have
\[\lambda=r(b,\ldots,g,h)+s(b,\ldots,g),\quad\mu=r(a,b,\ldots,g,h)+s(a,b,\ldots,g),\]
with the condition \(r>ks\).

\NFolio{S2}{252}Thus, on substituting these values in (2), \(D\Delta'\) becomes
\[\begin{gathered}(-)^i\theta+rP+sQ,\\ \begin{aligned}P&=(b,\ldots,h,k)(a,b,\ldots,h)-(a,b,\ldots,h,k)(b,\ldots,h)=(-1)^i,\\ Q&=\theta[(b,\ldots,g,h)(a,b,\ldots,g)-(a,b,\ldots,h)(b,\ldots,g)]\\ &\quad+(b,\ldots,g,h,k)(a,b,\ldots,g)-(a,b,\ldots,g,h,k)(b,\ldots,g)\\ &=-\theta(-1)^i+(-)^\omega k,\end{aligned}\end{gathered},\]
where \(\omega\) is the number of letters \((a,\penalty300 b,\penalty300 \ldots,\penalty300 h,\penalty300 k)\), that is, \(i+1\).

Therefore
\[D\Delta'=(-1)^i(\theta-s\theta+r-sk).\tag{3}\]

Now let us impose whichever limit we please, \(\lambda<p+p'\) on \(\lambda\) or \(\mu<q+q'\) on \(\mu\); to fix our ideas, say \(\lambda<p+p'\):
\[\begin{aligned}p'&=(b,\ldots,h,k,l)=(kl+1)(b,\ldots,g,h)+l(b,\ldots,g),\\ p&=(b,\ldots,h,k)=k(b,\ldots,g,h)+(b,\ldots,g),\end{aligned}\]
so
\[p'+p=(kl+k+1)(b,\ldots,g,h)+(l+1)(b,\ldots,g).\]
But
\[\lambda=r(b,\ldots,g,h)+s(b,\ldots,g).\]
I say, therefore, that \(s\) cannot exceed \(l\).

For if
\[s\geqslant l+1,\]
\(r\), which is at least \(ks+1\), will be \(\geqslant kl+k+1\), and \(\lambda\) will not be less than \(p'+p\), contrary to the hypothesis. Therefore
\[s\theta\leqslant l\theta<1;\]
but
\[r-sk\geqslant1,\]
so
\[(-)^iD\Delta'>\theta,\]
that is,
\[>(-)^iD\Delta,\]
and we can prove in the same way that if \(\mu<q+q'\),
\[(-)^iD\Delta'>(-)^iD\Delta.\]
It is obvious, then, that \((p-q\nu)^2\) will be less than \((x-y\nu)^2\) if \(x<p'\) or if \(y<q'\), still excluding the case in which we have at the same time
\[x=0,\quad y=0.\]
I call this result \emph{conclusion \(A\)}.

I add an important \emph{observation} that follows directly from the form of equation (2): \((D\Delta')^2\) will be greater than \((D\Delta)^2\) if \(\lambda=0\) for every value of \(\mu>0\), and likewise if \(\mu=0\) for every value of \(\lambda>0\). I call this observation \emph{conclusion \(B\)}.

\NFolio{S2}{253}From these two conclusions it is very easy to prove what Lagrange's theorem, given in the Additions to Euler's Algèbre, sets out to show, that is, that the \emph{necessary} and \emph{sufficient} condition for \(\frac{p}{q}\) to be a convergent of \(\nu\) is that the value \((p-q\nu)\) always increase when we decrease either \(p\) or \(q\), or both.

The necessity of this condition follows at once, and with room to spare, from conclusion \(A\), which says that any change to \(p\) that does not make it equal to \(p'\), or to \(q\) that does not make it equal to \(q'\), will have the effect of increasing \(p-q\nu\).

To prove that the condition is sufficient, we must show that if \(a\) and \(b\) are not simultaneously of the form \(p\), \(q\), then \(a-b\nu\) can be decreased by decreasing either \(a\) or \(b\), or both.

If
\[\begin{aligned} &\frac{p_e}{q_e}\text{ is a convergent of }\nu\text{ of rank }e,\\ &\frac{p_i}{q_i}\text{ another convergent of }\nu\text{ of rank }i, \end{aligned}\]

\(1^{\circ}\). If \(a=p_e\), \(b=q_i\), and \(i>e\), it follows from conclusion \(B\) that \((p_e-q_e\nu)^2\) will be less than \((p_e-q_i\nu)^2\); and likewise, if \(e>i\), \((p_i-q_i\nu)^2\) will be less than \((p_e-q_i\nu)^2\), and consequently \(p_e-q_i\nu\) decreases when we decrease either \(p_e\) or \(q_i\).

\(2^{\circ}\). If at least one of the assumptions made in \(1^{\circ}\) does not hold, for example if \(a\) falls between \(p_e\) and \(p_{e+1}\), by conclusion \(A\), \((p_e-b\nu)\) will be less than \(a-b\nu\), and similarly if \(b\) falls between \(q_i\) and \(q_{i+1}\), \((a-q_i\nu)\) will be less than \(a-b\nu\).

Therefore, unless \(a=p_e\), \(b=q_e\), \((a-b\nu)\) will not be a minimum.

Conclusion \(A\), although not formally stated by M. Hermite, was implicitly contained, as I am bound to say, in a fine proof of Lagrange's theorem based on other principles, which M. Hermite was kind enough to communicate to me a year or two ago.

\UnitStart{45}{PAPER 45}{45. Note on the Numbers of Bernoulli and Euler, and a New Theorem Concerning Prime Numbers}
\NFolio{S2}{254}\PaperTitle{Note on the Numbers of Bernoulli and Euler, and a New Theorem Concerning Prime Numbers}
\SourceLine{\emph{Philosophical Magazine}, \textsc{xxi}. (1861), pp. 127--136.}
\textsc{Following} the accepted \emph{Continental} notation, I denote by \(B_n\)\Fn{Were it not for the general usage being as stated in the text, I certainly think it would be far more convenient to use a notation agreeing with the Continental method as to sign, and nearly, but not quite, with Mr De Morgan's as to quantity, namely, to understand by \(B_n\) the coefficient of \(t^n\) in \(\frac{1}{2}t\frac{e^t+1}{e^t-1}\) taken positively, so that \(B_n\) should be equal to zero for all the odd values of \(n\), not excepting \(n=1\).} the positive value of the coefficient of \(t^{2n}\) in \(\frac{t}{1-e^t}\) multiplied by the continual product \(1.2.3\ldots 2n\).

The law which governs the fractional part of \(B_n\) was first given in Schumacher's \emph{Nachrichten}, by Thomas Clausen in 1840; and almost immediately afterwards a demonstration was furnished by Professor Staudt in \emph{Crelle's Journal}, with a reclamation of priority, supported by a statement of his having many years previously communicated the theorem to Gauss.

The law is this, that the positive or negative fractional residue of \(B_n\) (according as \(n\) is odd or even) is made up of the simple sum of the reciprocals of all the prime numbers which, respectively diminished by unity, are contained in \(2n\). The proof, which is of an inductive kind, is virtually as follows: Suppose the law holds good up to \((n-1)\) inclusive; if we expand \(\Sigma x^{2n}\) under the form \(\frac{1}{e^{\frac{d}{dx}}-1}x^{2n}\), we shall evidently obtain \(\frac{\Sigma x^{2n}}{x}\pm B_n\) under the form of a finite series, of which the terms are numerical multiples of the products of powers of \(x\) by the Bernoullian numbers of an order inferior to the \(n\)th. If, now, we make \(x\) equal to the product of all the primes which, diminished by unity, are contained in \(2n\), it will at once be \NFolio{S2}{255}seen (on inspection of the series) that all its terms become integer numbers, and consequently \(\frac{\Sigma x^{2n}}{x}\pm B_n\) becomes an integer; and therefore the law will hold good up to \(n\), since it may easily be shown, by an application of Fermat's theorem and elementary arithmetical considerations, that if \(N\) be the product of any prime numbers whatever, and if \(p\) is the general name of such of them as diminished by unity are factors of \(\mu\), then \(\frac{\Sigma N^{\mu}}{N}+\Sigma\frac{1}{p}\) is an integer.

Hence, since the law holds good for \(n=1\), it is universally true. This theorem, then, of Staudt and Clausen, \emph{inter alia}, gives a rule for determining what primes alone enter into the denominators of the Bernoullian numbers when expressed as fractions in their lowest terms; it enables us to affirm that only simple powers of primes enter into those denominators, and to know \emph{à priori} what those prime factors are. This note is intended to supply a law concerning the \emph{numerators} of the Bernoullian numbers, which I have not seen stated anywhere, and which admits of an instantaneous demonstration, \emph{to wit}, that the whole of \(n\) will appear in the numerator of \(B_n\), save and except such primes, or the powers of such primes, as we know by the Staudt-Clausen law must appear in the denominator.

I am inclined to believe that this law of mine was not known, at all events, in 1840, from the circumstance that in Rothe's Table, published by Ohm in \emph{Crelle's Journal} in that year, which gives the values of \(B_n\) up to \(n=31\), the numerators are, with one exception (about to be named), all exhibited in such a form as to show such low factors as readily offer themselves, but for \(B_{23}\) the fact of the divisibility of the numerator by 23 is not indicated. This numerator is \(596451111593912163277961\), which in fact \(=23\times 25932657025822267968607\). It is obvious, indeed, under my law, that whenever \(p\) is a prime number other than 2 and 3, the numerator of \(B_p\) must contain \(p\), because in such case \(p-1\) cannot be a factor of \(2p\). When \(p=3\) or \(p=2\), \(2p\) always contains \((p-1)\), so that 2 and 3 are necessarily constant factors of the Bernoullian denominators, and can therefore never appear in the numerators. In Schumacher the law of the denominator is given as “a passing” (or \emph{chance}?) “specimen” of a promised memoir by Clausen on the Bernoullian numbers, as to which I shall feel obliged if any of the readers of this \emph{Magazine} will inform me whether it has appeared anywhere, and if so, where. Now for my demonstration of the law of the numerators.

By definition, \(B_n=\Pi(2n)\times\) coefficient of \(t^{2n-1}\) in \(\frac{1}{e^t-1}\). Let \(\mu\) be any integer number; then \(\pm(\mu^{2n}-1)B_n=\Pi(2n)\times\) coefficient of \(t^{2n-1}\) in
\[\frac{\mu}{e^{\mu t}-1}-\frac{1}{e^t-1},\] \NFolio{S2}{256}or in
\[\frac{(\mu-1)-(e^{(\mu-1)t}+e^{(\mu-2)t}+\ldots+e^t)}{e^{\mu t}-1},\]
or in
\[-\frac{e^{(\mu-2)t}+2e^{(\mu-3)t}+\ldots+(\mu-2)e^t+(\mu-1)}{e^{(\mu-1)t}+e^{(\mu-2)t}+\ldots+e^t+1}.\]
But obviously, by Maclaurin's theorem, the coefficient of \(t^{2n-1}\) in the expansion of this last generating function will be of the form \(\pm\frac{1}{\Pi(2n-1)}\cdot\frac{I}{\mu^{2n-1}}\), where \(I\) is an integer, and therefore \(B_n\) will be of the form \(\frac{2nI}{\mu^{2n-1}(\mu^{2n}-1)}\).

Suppose now, when \(\frac{2nI}{\mu^{2n-1}(\mu^{2n}-1)}\) is reduced to its lowest terms, that \(p\) (a prime contained in \(2n\)) does not appear in the numerator, this can only happen by virtue of \(p\) being contained in \(\mu^{2n-1}(\mu^{2n}-1)\); let now \(\mu\) be taken successively \(2\), \(3\), \(4\), \(\ldots(p-1)\), then \(\mu^{2n}-1\) in all these cases is divisible by \(p\); and therefore, by an obvious inverse of Fermat's theorem, \((p-1)\) must be contained in \(2n\), that is, \(p\) must be a factor of the denominator of \(B_n\) under the Staudt-Clausen law, which proves my theorem.

As a corollary to the foregoing, using Herschel's transformation, we see that if \(\mu\) be taken any integer whatever,
\[\begin{aligned} \pm B_n&=\frac{2n}{\mu^{2n}-1}\cdot\frac{(1+\Delta)^{\mu-2}+2(1+\Delta)^{\mu-3}+\ldots+(\mu-1)}{\Delta^{\mu-1}+\mu\Delta^{\mu-2}+\mu\frac{\mu-1}{2}\Delta^{\mu-3}+\ldots+\mu}0^{2n}\\ &=\frac{2n}{\mu^{2n}-1}\frac{\Delta^{\mu-2}+\mu\Delta^{\mu-3}+\mu\frac{\mu-1}{2}\Delta^{\mu-4}+\ldots+\mu\frac{\mu-1}{2}}{\Delta^{\mu-1}+\mu\Delta^{\mu-2}+\mu\frac{\mu-1}{2}\Delta^{\mu-3}+\ldots+\mu\frac{\mu-1}{2}\Delta+\mu}0^{2n}; \end{aligned}\]
and if we write \(0^{2n+1}\) instead of \(0^{2n}\), the result vanishes. For the case of \(\mu=2\), this theorem accords with one well known. As this subject is so intimately related to that of the Herschelian differences of zero, I may take this occasion of stating a proposition concerning the latter, which (simple as it is) appears to have escaped observation, namely, that \(\frac{\Delta^r0^{n+r}}{\Pi(r)}\) is in fact the expression for the sum of the homogeneous products of the natural numbers from \(1\) to \(r\), taken \(n\) together. For
\[\begin{aligned} &\frac{1}{(x-r)(x-r+1)\ldots(x-1)x}\\ &\quad=\frac{1}{\Pi(r)}\left\{\frac{1}{x-r}-\frac{r}{x-r+1}+\frac{r.\frac{r-1}{2}}{x-r+2}\ldots\pm\frac{1}{x}\right\}. \end{aligned}\] \NFolio{S2}{257}Hence obviously
\[\frac{1}{\Pi(r)}\left\{r^n-r(r-1)^n+r.\frac{r-1}{2}(r-2)^n\mp\text{\&c.}\right\},\]
that is
\[\begin{aligned} \frac{\Delta^r0^n}{\Pi(r)}&=\text{coefficient of }\frac{1}{x^n}\text{ in }\frac{1}{(x-r)(x-r+1)\ldots(x-1)}\\ &=\text{the sum of the }(n-r)\text{ary homogeneous products of }1, 2, 3, \ldots r. \end{aligned}\]
Thus, then, we are able to affirm, from what is known concerning \(\frac{\Delta^r0^{r+n}}{\Pi r}\) (see Prof. De Morgan's \emph{Calculus}), that the \(r\)-ary homogeneous product-sum of \(1\), \(2\), \(3\), \(\ldots n\) (which is of the degree \(2r\) in \(n\)) always contains the algebraic factor \(n(n+1)\ldots(n+r)\).

\emph{Addendum.}---Since sending the above to press, I have given some further and successful thought to the Staudt-Clausen theorem. Staudt's demonstration labours under the twofold defect of indirectness and of presupposing a knowledge of the law to be established. In it the Bernoullian numbers are not made the subject of a direct contemplation, but are regarded through the medium of an alien function, one out of an infinite number, in which they are as it were latently embodied; and the proof, like all other inductive ones, whilst it convinces the judgment, leaves the philosophic faculty unsatisfied, inasmuch as it fails to disclose the reason (the title, so to say, to existence) of the truth which it establishes. I present below an immediate and a direct proof of this beautiful and important proposition, founded upon the same principle as gives the law of the necessary factor in the numerators (namely, the arbitrary decomposition of the generating function of Bernoulli's numbers into partial fractions), and resting upon a simple but important conception, that of \emph{relative} as distinguished from absolute integers.

I generalize this notion, and define a quantity to be an integer relative to \(r\) (or, for brevity's sake, to be an \(r\)th integer) when it may be represented by a fraction of which the denominator does not contain \(r\).

The lemma\Fn{This lemma is the converse of a self-evident fact, and it virtually embodies a principle respecting an arithmetical fraction strikingly analogous to a familiar one respecting an algebraical one; namely, in the same way as a rational algebraical function of \(x\) can be expressed \emph{in one, and only one, way} as an integral function augmented by a sum of negative powers of linear functions of \(x\), so a rational arithmetical quantity can be expressed in one, and only one, way as an integer augmented by the sum of negative powers of simple prime numbers multiplied respectively by numbers less than such primes. In drawing this parallel, the arithmetical quantity \(\frac{c}{p^i}\), where \(c<p\), is regarded as the analogue of the algebraical one \(\frac{1}{(ax+b)^i}\), as is quite proper, for both of them are fractions in their simplest forms, which would not be the case for the former were \(c\) equal to or greater than \(p\), since in such case \(\frac{c}{p^i}\) could be more simply expressed under the form \(\frac{\gamma}{p^{i-1}}+\frac{\gamma'}{p^i}\). \NPar This principle amounts to an affirmation that the equation in positive integers, \[(b\ldots kl)x+(ab\ldots l)y+\ldots+(ab\ldots k)t-(ab\ldots kl)u=N,\] where \(a\), \(b\), \(\ldots k\), \(l\) are relative primes, and \(N<(ab\ldots kl)\), always admits of a solution, which may be termed the primitive one, and which will be unique, that namely in which \(x\), \(y\), \(\ldots z\), \(t\) are respectively less than \(a\), \(b\), \(\ldots k\), \(l\).} upon which my demonstration rests is the following, which \NFolio{S2}{258}is itself an immediate corollary from the arithmetical theorem that if \(a\), \(b\), \(c\), \(\ldots l\), with or without repetitions, are the distinct prime factors of the denominator of a fraction, the fraction itself may be resolved into the sum of simple fractions,
\[\frac{A}{a^{\alpha}}+\frac{B}{b^{\beta}}+\frac{C}{c^{\gamma}}+\text{\&c.}+\frac{L}{l^{\lambda}}\]
(itself a direct inference from the familiar theorem that if \(p\), \(q\) be any two relative primes, the equation \(px-qy=c\) is soluble in integers for all values of \(c\)). The lemma in question is as follows: If the quantity above described is representable under the several forms,
\[\frac{a'}{a^f}+\text{an }(a\text{th})\text{ integer},\quad\frac{b'}{b^g}+\text{a }(b\text{th})\text{ integer},\quad\ldots\frac{l'}{l^k}+\text{a }(k\Sic{246}\text{th})\text{ integer},\]
then it is equal to
\[\frac{a'}{a^f}+\frac{b'}{b^g}+\ldots+\frac{l'}{l^k}+\text{an \emph{absolute} integer.}\]

From what has been already shown, it is obvious that \(\mu\) being any prime number, the highest power of \(\mu\) which \emph{can} enter into the denominator of \((\mu^{2n}-1)B_n\) is \(\mu^{2n}\), and consequently \(\mu^{2n}B_n\) is an integer relative to \(\mu\). Also it is clear that only those values of \(\mu\) can appear in the denominator of \(B_n\) which, diminished by unity, are factors of \(2n\). We have, moreover,
\[(-)^{n-1}(\mu^{2n}-1)B_n=\Pi(2n)\times\text{coefficient of }t^{2n-1}\text{ in }\frac{\mu}{e^{\mu t}-1}-\frac{1}{e^t-1},\]
that is, coefficient of \(t^{2n-1}\) in \(\frac{-N}{e^{\mu t}-1}\), where
\[\begin{aligned} N&=\Pi(2n)\{e^{(\mu-1)t}+e^{(\mu-2)t}+\ldots+e^t-(\mu-1)\}\\ &=\nu_1t+\nu_2t^2+\ldots+\nu_{2n}t^{2n}+\text{\&c.}, \end{aligned}\]
where obviously \(\nu_1\), \(\nu_2\), \(\ldots\nu_{2n}\) are all integers, and the last of them
\[=(\mu-1)^{2n}+(\mu-2)^{2n}+\ldots+2^{2n}+1^{2n}.\] \NFolio{S2}{259}Suppose now that \(2n\) contains \((\mu-1)\), then by Fermat's theorem
\[\nu_{2n}\equiv(\mu-1)\quad[\text{mod }\mu].\]
Again, a very slight consideration\Fn{For \(\mu\) being a prime number greater than 2, if we put \(\frac{\mu^r}{\Pi(r)}\) (the coefficient of \(t^r\) in \(e^{\mu t}-1\)) under the form of (an integer \emph{quâ} \(\mu\)) \(\times\mu^i\), we have \[\begin{aligned} i&=r-E\left(\frac{r}{\mu}\right)-E\left(\frac{r}{\mu^2}\right)-E\left(\frac{r}{\mu^3}\right)-\text{\&c.}\\ &=\text{ or }>r-\frac{r}{\mu-1}=\text{ or }>\frac{r}{2}>1\text{ when }r>2;\text{ also when }r=2, i=2-E\left(\frac{2}{\mu}\right)=2. \end{aligned}\] When \(\mu=2\), this would be no longer true; and in fact it is easily seen that in this case, whenever \(r\) is a power of 2, \(i\) will be only equal to 1. \NPar For the benefit of my younger readers, I may notice that the \emph{direct} proof of the theorem that the product of any \(r\) consecutive numbers must contain the product of the natural numbers up to \(r\), or, in other words, that the trinomial\Sic{247} coefficient \(\frac{\Pi n}{\Pi\nu\Pi\nu'}\), where \(\nu+\nu'=n\), is an integer, is drawn from the fact that this fraction may be represented as an integer \emph{quâ} \(\mu\) (any prime) multiplied by \(\mu^i\), where \[i=\left[E\left(\frac{n}{\mu}\right)-E\left(\frac{\nu}{\mu}\right)-E\left(\frac{\nu'}{\mu}\right)\right]+\left[E\left(\frac{n}{\mu^2}\right)-E\left(\frac{\nu}{\mu^2}\right)-E\left(\frac{\nu'}{\mu^2}\right)\right]+\text{\&c.}\] (\(E(x)\) meaning the integer part of \(x\)), so that \(i\) is necessarily either zero or positive, because the value of each triad of terms within the same parenthesis is essentially zero or positive. This is the natural and only direct procedure for establishing the proposition in question.} will serve to show that when \(\mu\) is any prime other than 2, \(e^{\mu t}-1\) is of the form
\[\mu(t+\mu\delta_1t^2+\mu\delta_2t^3+\ldots+\mu\delta_{2n-1}t^{2n}+\text{\&c.}),\]
where \(\delta_1\), \(\delta_2\), \(\ldots\delta_{2n-1}\ldots\) are all integers \emph{relative} to \(\mu\). Now suppose
\[\frac{\mu N}{e^{\mu t}-1}=q_0+q_1t+q_2t^2+\ldots+q_{2n-1}t^{2n-1}+\text{\&c.};\]
then by multiplication and comparison of coefficients we obtain the identities following:
\[\begin{gathered} q_0=\nu_1,\quad q_1+\mu q_0\delta_1=\nu_2,\quad q_2+\mu q_1\delta_1+\mu q_0\delta_2=\nu_3, \ldots\\ q_{2n-1}+\mu q_{2n-1}\Sic{248}\delta_1+\ldots+\mu q_0\delta_{2n-1}=\nu_{2n}; \end{gathered}\]
obviously therefore \(q_{2n-1}=\mu\times\) (an integer relative to \(\mu\)) \(+\nu_{2n}\). Hence
\[\begin{aligned} (-1)^nB_n&=(\text{an integer relative to }\mu)-\frac{\nu_{2n}}{\mu}\\ &=(\text{an integer relative to }\mu)+\frac{1}{\mu}. \end{aligned}\]
And this relation obtains for any value of \(\mu\) other than 2, which (or a power of which) \emph{could} be contained in \(2n\). When \(\mu=2\), the \(\delta\) series will \emph{not} all of them be the doubles of relative integers to 2; but the \(\nu\) series, on account of the factor \(\Pi(2n)\), will obviously, up to \(\nu_{2n-1}\) inclusive, all contain 2 and \(\nu_{2n}=1\); consequently \(q_{2n}\Sic{249}\) will be twice (an integer \emph{quâ} 2) \(+1\), and \(B_n\) will \NFolio{S2}{260}still be (an integer relative to \(\mu\)) \(+\frac{1}{\mu}\) as before. Hence it follows from the lemma that \((-1)^nB_n=\) an absolute integer \(+\Sigma\frac{1}{\mu}\), or
\[B_n=\text{an integer}+(-)^n\Sigma\frac{1}{\mu},\]
which is the equation expressed by the Staudt-Clausen theorem\Fn{I ought to observe that in all that has preceded I have used the word \emph{integer} in the sense of positive or negative integer, and the demonstration I have given holds good without assuming \(B_n\) to be positive. That this is the case, or, in other words, that the signs of the successive powers in \(\frac{e^t-1}{e^t+1}\) are alternately positive and negative, may be seen at a glance by putting \(t=2\surd(-1)\theta\), and remembering that all the coefficients in the series for \(\tan\theta\) in terms of \(\theta\) are necessarily positive, because \(\left(\frac{d}{d\theta}\right)^i\tan\theta\) obviously only involves positive multiples of powers of \(\tan\theta\) and \(\sec\theta\).}.

My researches in the theory of partitions have naturally invested with a new and special interest (at least for myself) everything relating to the Bernoullian numbers. I am not aware whether the following expression for a Bernoullian of any order as a quadratic function of those of an inferior order happens to have been noticed or not. It may be obtained by a simple process of multiplication, and gives a means (not very expeditious, it is true) for calculating these numbers from one another without having recourse to the calculus of differences or Maclaurin's theorem, namely
\[\begin{aligned} -\frac{B_n}{\Pi(2n)}&=(2^2-1)\frac{B_1}{\Pi(2)}\cdot\frac{B_{n-1}}{\Pi(2n-2)}+(2^4-1)\frac{B_2}{\Pi(4)}\cdot\frac{B_{n-2}}{\Pi(2n-4)}\\ &\quad+\text{\&c.}\ldots+(2^{2n-4}-1)\frac{B_{n-2}}{\Pi(2n-4)}\cdot\frac{B_2}{\Pi(4)}\\ &\quad+(2^{2n-2}-1)\frac{B_{n-1}}{\Pi(2n-2)}\cdot\frac{B_1}{\Pi(2)}, \end{aligned}\]
in which formula the terms admit of being coupled together from end to end, excepting (when \(n\) is even) one term in the middle.

To illustrate my law respecting the numerators of the numbers of Bernoulli, and its connexion with the known law for the denominators, suppose twice the index of any one of these numbers to contain the factor \((p-1)p^i\), where \(p\) is any prime; then this number will contain the first power of \(p\) in its denominator; but if the factor \(p^i\) is contained in double the index in question, but \((p-1)\) \emph{not}, then \(p^i\) will appear bodily as a factor of the numerator.

\NFolio{S2}{261}It has occurred to me that it might be desirable to adhere to the common definition of “\emph{Bernoulli's numbers},” but at the same time to use the term Bernoulli's \emph{coefficients} to denote the actual coefficients in \(\frac{e^t+1}{2(e^t-1)}\); so that if the former be denoted in general by \(B_n\) and the latter by \(\beta_n\), we shall have
\[\begin{aligned} \beta_{2n}&=(-)^{n-1}B_n,\\ \beta_{2n+1}&=0. \end{aligned}\]
In the absence of some such term as I propose, many theorems which are really single when affirmed of the \emph{coefficients}, become duplex or even multifarious when we are restrained to the use of the \emph{numbers} only.

\emph{Postscript.}---The results obtained concerning Bernoulli's numbers in what precedes, admit of being deduced still more succinctly; and this simplification is by no means of small importance, as it leads the way to the discovery of analogous and unsuspected properties of Euler's numbers (namely the coefficients of \(\frac{\theta^{2n}}{\Pi(2n)}\) in the expansion of \(\sec\theta\)), and to some very remarkable theorems concerning prime numbers in general.

In fact, to obtain the laws which govern the denominators and numerators of Bernoulli's numbers, we need only to use the following principles:---(1) That \(\mu\) being a prime, \(\Sigma\mu^n\equiv 0\), or \(\equiv -1\) to the modulus \(\mu\), according as \(\mu-1\) is not, or is, a factor of \(n\),---the second part of this statement being a direct consequence of Fermat's theorem, the first part a simple inference from its inverse. (2) That \(e^{\mu t}-1\) is of the form \(\mu t+\mu^2t^2T\), where \(T\) is a series of powers of \(t\), all of whose coefficients are integers relative to \(\mu\), except for the case of \(\mu=2\), when \(e^{\mu t}-1\) is of the form \(2t+2t^2T\). We have then \((\mu^{2n}-1)(-1)^nB_n=\Pi(2n)\). coefficient of \(t^{2n-1}\) in \(\frac{e^{(\mu-1)t}+e^{(\mu-2)t}+\ldots+e^t-(\mu-1)}{e^{\mu t}-1}\); this by actual division (in virtue of principle (2)) \(=I+\frac{R}{\mu}\), where \(I\) is an integer relative to \(\mu\), containing \(n\), and \(R=1^{2n}+2^{2n}+\ldots+(\mu-1)^{2n}\). Hence \((-)^nB_n=\) an integer relative to \(\mu\), or to such integer \(+\frac{1}{\mu}\), according as \(2n\) does not or does contain \((\mu-1)\), which proves the law for the numerators\Sic{250}; and so if \(\mu^i\) is a factor of \(n\), but \((\mu-1)\) not a factor of \(2n\), \(\frac{R}{\mu}\) will vanish, and \(\mu^{2n}-1\) will not contain \(\mu\); hence \((\mu^{2n}-1)B_n\), and consequently \(B_n\) will be the product of \(\mu^i\) by an integer relative to \(\mu\), which proves my numerator law.

\NFolio{S2}{262}So by extending the same method to the generating function \(\frac{1}{e^t+\surd(-1)}\), it may very easily be proved that if we write
\[\sec\theta=E_0+E_1\frac{\theta^2}{1.2}+E_2\frac{\theta^4}{1.2.3.4}+\ldots+E_n\frac{\theta^{2n}}{1.2.3\ldots 2n}+\text{\&c.},\]
every prime number \(\mu\) of the form \(4n+1\), such that \((\mu-1)\) is a factor of \(2n\), will be contained in \(E_n\); and every such prime, when of the form \(4n-1\), will be contained in \(E_n+2(-)^{n-1}\).

I call the numbers \(E_1\), \(E_2\), \(\ldots E_n\) Euler's 1st, 2nd, \(\ldots n\)th numbers, as Euler was apparently the first to bring them into notice. In the \emph{Institutiones Calculi Diff.} he has calculated their values up to \(E_9\) inclusive: in this last there is an error, which is specified by Rothe in Ohm's paper above referred to; had Euler been possessed of my law this mistake could not have occurred, as we know that \(E_9+2\) ought to contain the factors 19 and 7, neither of which will be found to be such factors if we adopt Euler's value of \(E_9\), but both will be such if we accept Rothe's corrected value. But in still following out the same method, I have been led, through the study of Bernoulli's and the allied numbers, and with the express aid of the former, to a perfectly general theorem concerning prime numbers, in which Bernoulli's numbers no longer take any part. Fermat's theorem teaches us the residue of \(r^{\mu-1}\) in respect to \(\mu\), namely, that it is unity; but I am not aware of any theorem being in existence which teaches anything concerning the relation of \(\frac{r^{\mu-1}-1}{\mu}\) to \(\mu\) (or, which is the same thing, of the relation of \(r^{\mu-1}\) to the modulus \(\mu^2\)). I have obtained remarkable results relative to the above quotient, which I will state for the simplest case only, namely, that where \(r\) as well as \(\mu\) is a prime number. I find that when \(r\) is any odd prime,
\[\frac{r^{\mu-1}-1}{\mu}\equiv\frac{c_1}{\mu-1}+\frac{c_2}{\mu-2}+\frac{c_3}{\mu-3}+\ldots+\frac{c_{\mu-1}}{1},\quad(\text{to mod. }\mu),\]
where \(c_1\), \(c_2\), \(c_3\), \(\ldots c_{\mu-1}\) are continually recurring cycles of the numbers \(1\), \(2\), \(3\), \(\ldots r\), the cycle beginning with that number \(r'\) which satisfies the congruence \(\mu r'\equiv 1\) (mod. \(r\)). Since we know that
\[\frac{1}{\mu-1}+\frac{1}{\mu-2}+\frac{1}{\mu-3}+\ldots+\frac{1}{1}\equiv 0\quad(\text{to mod. }\mu)\]
in place of the cycle \(1\), \(2\), \(3\), \(\ldots r\), we may obviously substitute the reduced cycle
\[-\frac{r-1}{2},\quad-\frac{r-3}{2}, \ldots -1, 0, 1, \ldots\frac{r-3}{2},\quad\frac{r-1}{2}.\] \NFolio{S2}{263}Thus, for example, \(\frac{3^{\mu-1}-1}{\mu}\), when \(\mu\) is of the form \(6n+1\),
\[\equiv\frac{1}{\mu-1}-\frac{1}{\mu-3}+\frac{1}{\mu-5}-\frac{1}{\mu-7}\ldots+1,\quad(\text{to mod. }\mu),\]
and when \(\mu\) is of the form \(6n-1\),
\[\equiv\frac{-1}{\mu-2}+\frac{1}{\mu-3}-\frac{1}{\mu-4}+\frac{1}{\mu-5}\ldots-1,\quad(\text{to mod. }\mu).\]
When \(r\) is 2, the theorem which replaces the preceding is as follows:
\[\frac{2^{\mu-1}-1}{\mu},\]
when \(\mu\) is of the form \(4n+1\),
\[\begin{aligned} &\equiv\frac{1}{\mu-1}+\frac{1}{\mu-2}-\frac{1}{\mu-3}-\frac{1}{\mu-4}+\frac{1}{\mu-5}+\frac{1}{\mu-6}\\ &-\frac{1}{\mu-7}-\frac{1}{\mu-8}+\frac{1}{\mu-9}\pm\text{\&c.},\quad(\text{to mod. }\mu), \end{aligned}\]
and when \(\mu\) is of the form \(4n-1\),
\[\begin{aligned} &\equiv-\frac{1}{\mu-1}+\frac{1}{\mu-2}+\frac{1}{\mu-3}-\frac{1}{\mu-4}-\frac{1}{\mu-5}\\ &+\frac{1}{\mu-6}+\frac{1}{\mu-7}\mp\text{\&c.},\quad(\text{to mod. }\mu). \end{aligned}\]
When \(r\) is not a prime, a similar theorem may be obtained by the very same method, but its expression will be less simple. The above theorems would, I think, be very noticeable were it only for the circumstance of their involving (as a condition) the primeness as well of the base as of the augmented index of the familiar Fermatian expression \(r^{\mu-1}\),---a condition which here makes its appearance in the theory of numbers (as I believe) for the first time.

\UnitStart{46}{PAPER 46}{46. Note on the Historical Origin of the Unsymmetrical Six-Valued Function of Six Letters}
\NFolio{S2}{264}\PaperTitle{Note on the Historical Origin of the Unsymmetrical Six-Valued Function of Six Letters}
\SourceLine{\emph{Philosophical Magazine}, \textsc{xxi}. (1861), pp. 369--377.}
\textsc{The} discovery and first announcement of the existence of the celebrated function of six letters having six values, and not symmetrical in respect to all the letters, is usually assigned to my illustrious friend M. Hermite, to whom M. Cauchy expressly ascribes it in a memoir inserted in the \emph{Comptes Rendus} of the Institut for December 8, 1845, p. 1247, and again, January 5, 1846, p. 30.

M. Cauchy adds that the conversation he held with M. Hermite on this subject excited in himself a lively desire to sound to its depths the question of permutations, and to develope the consequences to be deduced from the application of the principles relative thereto, which he had himself long previously laid down.

I was not at that date in the habit of consulting the \emph{Comptes Rendus}, or I should at once have made the reclamation of priority which I now do, not from any unworthy motive of self-love in so small a matter, but out of regard to historic truth. It is a year or two since I first learnt that the origin of this function was usually referred to M. Cauchy or M. Hermite; but although aware that its existence was known to myself long previous to the dates quoted, I did not recollect that I had ever communicated it to the world through the medium of the press, and I therefore kept silence on the subject.

Turning over, a few days ago, for another purpose, the pages of a back volume of this \emph{Magazine}, my eye chanced to alight on a footnote to a paper of my own inserted therein, under date of April 1844, “On the Principles of Combinatorial Aggregation,” which I will take the liberty of quoting at length, as it proves incontestably the priority which I lay claim to.

\NFolio{S2}{265}“When the modulus is four, there is only one synthematic arrangement possible, and there is no indeterminateness of any kind; from this we can infer, \emph{à priori}, the reductibility of a biquadratic equation; for using \(\phi\), \(f\), \(F\) to denote rational symmetrical forms of function, it follows that
\[F\left\{\begin{aligned} &f\{\phi(a, b), \phi(c, d)\}\\ &f\{\phi(a, c), \phi(b, d)\}\\ &f\{\phi(a, d), \phi(b, c)\} \end{aligned}\right\}\text{ is itself a rational symmetric function of }a, b, c, d.\]
Whence it follows that if \(a\), \(b\), \(c\), \(d\) be the roots of a biquadratic equation, \(f\{\phi(a,\penalty300  b),\penalty300  \phi(c,\penalty300  d)\}\) can be found by the solution of a cubic: for instance, \((a+b)\times(c+d)\) can be thus determined, whence immediately the sum of any two of the roots comes out from a quadratic equation.

“To the modulus 6 there are fifteen different synthemes capable of being constructed. At first sight it might be supposed that these could be classed in natural families of three or of five each, on which supposition the equation of the sixth degree could be depressed; but on inquiry this hope will prove to be futile, not but what natural affinities do exist between the totals; but in order to separate them into families, each will have to be taken twice over; or in other words, the fifteen synthemes to modulus 6 being reduplicated, subdivide into six natural families of five each.”

The six families above referred to (in which it is to be understood that \(p.q\) and \(q.p\) are identical in effect) are the following:---
\[\begin{array}{ccccccccc} a.b & c.d & e.f & a.c & d.e & f.b & a.d & e.f & b.c\\ a.c & b.e & d.f & a.d & c.f & e.b & a.e & d.b & f.c\\ a.d & b.f & c.e & a.e & c.b & d.f & a.f & d.c & e.b\\ a.e & b.d & c.f & a.f & c.e & d.b & a.b & d.f & e.c\\ a.f & b.c & d.e & a.b & c.d & e.f & a.c & d.e & f.b\\ & & & & & & & &\\ a.e & f.b & c.d & a.f & b.c & d.e & a.b & c.d & e.f\\ a.f & e.c & b.d & a.b & f.d & c.e & a.c & b.e & d.f\\ a.b & e.d & f.c & a.c & f.e & b.d & a.d & b.f & c.e\\ a.c & e.b & f.d & a.d & f.c & b.e & a.e & b.d & c.f\\ a.d & e.f & b.c & a.e & f.b & c.d & a.f & b.c & d.e \end{array}\]
And it will be observed that every two families have one, and only one, syntheme in common between them; and precisely in the same way as in the note above quoted it is especially shown that the one single natural family
\[\begin{vmatrix} a.b & c.d\\ a.c & b.d\\ a.d & b.c \end{vmatrix}\]
gives rise to a function of four letters with only one value, so the six functions analogously formed with these six families obviously give rise to six functions, \NFolio{S2}{266}which change into one another when any interchange is effected between the letters which enter into them; so that any one of these is a function of six letters having only six values. I conceive that, after this reference, no writer on the subject wishing to specify the function in question would hesitate to call it after my name.

I may also take occasion to observe that, in connexion with my researches in combinatorial aggregation, long before the publication of my unfinished paper in the \emph{Magazine}, I had fallen upon the question of forming a heptatic aggregate of triadic synthemes comprising all the duads to the base 15, which has since become so well known, and fluttered so many a gentle bosom, under the title of the fifteen school-girls' problem; and it is not improbable that the question, under its existing form, may have originated through channels which can no longer be traced in the oral communications made by myself to my fellow-undergraduates at the University of Cambridge long years before its first appearance, which I believe was in the \emph{Ladies' Diary} for some year which my memory is unable to furnish.

In order to relieve this notice from the mere personal character which it may thus far appear to bear, I will state another question concerning the combinatorial aggregation of fifteen things which may serve as a pendant to the famous school-girl problem.

The number of triads to the base 15 is \(\frac{15\times 14\times 13}{3.2.1}=5\times 91\). Let it be required to arrange these into 91 synthemes, in other words, to set out the walks of 15 girls for 91 days (say a quarter of the year) in such a manner that the same three shall never \emph{all} come together more than once in the quarter. Of the various ways in which it is probable this problem may be solved, the following deserves notice. Let 15 letters be arbitrarily divided into 5 sets, namely,
\[a_1b_1c_1;\quad a_2b_2c_2;\quad a_3b_3c_3;\quad a_4b_4c_4;\quad a_5b_5c_5.\]
The sets as they stand will represent one of the 91 arrangements sought for, which I call the basic syntheme. The remaining 90 may be obtained as follows in 10 batches of 9 each. Write down the 10 index distributions following:---
\[\begin{array}{cccccccccc} 1 & 2 & 3; & 4 & 5 & 1 & 4 & 5; & 2 & 3\\ 1 & 2 & 4; & 3 & 5 & 2 & 3 & 4; & 1 & 5\\ 1 & 2 & 5; & 3 & 4 & 2 & 3 & 5; & 1 & 4\\ 1 & 3 & 4; & 2 & 5 & 2 & 4 & 5; & 1 & 3\\ 1 & 3 & 5; & 2 & 4 & 3 & 4 & 5; & 1 & 2. \end{array}\]
Take any one of these distributions, as for instance \(2\ 3\ 5;\ 1\ 4\), and proceed \NFolio{S2}{267}as follows:---In respect of \(2\), \(3\), \(5\), conjugate the three sets \(\begin{matrix} a_2 & b_2 & c_2\\ a_3 & b_3 & c_3\\ a_5 & b_5 & c_5 \end{matrix}\); and in respect of \(1\), \(4\), conjugate the two remaining sets \(\begin{matrix} a_1 & b_1 & c_1\\ a_4 & b_4 & c_4 \end{matrix}\).

From the ternary conjugation form the nine arrangements,
\[\begin{array}{ccccccccc} a_2 & a_3 & a_5 & b_2 & b_3 & b_5 & c_2 & c_3 & c_5\\ \hline a_2 & a_3 & b_5 & b_2 & b_3 & c_5 & c_2 & c_3 & a_5\\ \hline a_2 & a_3 & c_5 & b_2 & b_3 & a_5 & c_2 & c_3 & b_5\\ \hline a_2 & b_3 & a_5 & b_2 & c_3 & b_5 & c_2 & a_3 & c_5\\ \hline a_2 & b_3 & b_5 & b_2 & c_3 & c_5 & c_2 & a_3 & a_5\\ \hline a_2 & b_3 & c_5 & b_2 & c_3 & a_5 & c_2 & a_3 & b_5\\ \hline a_2 & c_3 & a_5 & b_2 & a_3 & b_5 & c_2 & b_3 & c_5\\ \hline a_2 & c_3 & b_5 & b_2 & a_3 & c_5 & c_2 & b_3 & a_5\\ \hline a_2 & c_3 & c_5 & b_2 & a_3 & a_5 & c_2 & b_3 & b_5,\\ \hline \end{array}\]
which call
\[L_1\ L_2\ L_3\quad L_4\ L_5\ L_6\quad L_7\ L_8\ L_9.\]

Again, from the binary conjugation, form the nine arrangements,
\[\begin{array}{cccccc} a_1 & b_1 & c_4 & a_4 & b_4 & c_1\\ \hline a_1 & b_1 & b_4 & a_4 & c_1 & c_4\\ \hline a_1 & b_1 & a_4 & c_1 & b_4 & c_4\\ \hline a_1 & c_1 & c_4 & a_4 & b_4 & b_1\\ \hline a_1 & c_1 & b_4 & a_4 & b_1 & c_4\\ \hline a_1 & c_1 & a_4 & b_1 & b_4 & c_4\\ \hline b_1 & c_1 & c_4 & a_4 & b_4 & a_1\\ \hline b_1 & c_1 & b_4 & a_4 & a_1 & c_4\\ \hline b_1 & c_1 & a_4 & a_1 & b_4 & c_4,\\ \hline \end{array}\]
which call
\[M_1\ M_2\ M_3\quad M_4\ M_5\ M_6\quad M_7\ M_8\ M_9.\]

Now combine the \(L\) with the \(M\) system, each \(L\) with some \(M\) in any order whatever; the 9 combinations or appositions thus obtained will give a batch of 9 synthemes; and proceeding in like manner with each of the 10 distributions of the indices \(1\), \(2\), \(3\), \(4\), \(5\), we shall obtain 90 synthemes, which together with the basic syntheme complete the system required. The \(M\) system corresponding to any distribution of the indices is the system which contains the synthematic arrangement of the bipartite\Fn{See note at end of paper.} triads which can be constituted out of six things, separated in two sets or parts, and is unique. The \(L\) system is \emph{one} of those which represents the synthematic arrangement \NFolio{S2}{268}of the tripartite\FnAgain{} triads of nine things separated into three sets or parts. I have set out above one in particular of these for the sake of greater clearness; but any other system having the same property will serve the same purpose, and a careful study will serve to show that the total number of \(L\)'s corresponding to a given distribution of indices will be \((\quad)\)\Fn{Some day or another a new combinatorial calculus must come into being to furnish general solutions to the infinite variety of questions of \emph{multifariousness} to which the theory of combinatorial aggregation, \emph{alias} compound permutations, gives rise.}. Consequently the total number of \(LM\)'s that we can form for a given distribution will be \((\quad)\times 1.2.3.4.5.6.7.8.9\); and the number of \emph{distinct} synthematic arrangements satisfying the given conditions corresponding to any assumed basic syntheme will be this number raised to the tenth power; and as this vastly exceeds the total number of permutations of fifteen things, we see, without even taking into consideration the diversity that may be produced by a change of the base, that this method must give rise to many distinct types of solution (arrangements being defined to belong to the same or different types, according as they admit or not of being deduced from each other by a permutation effected among their monadic elements). The common character of all these allotypical aggregations, and which serves to constitute them into a natural order or family, consists in their being derived from a base formed out of five sets, such that the monopartite triads corresponding to the base form one syntheme, and the other 90 synthemes each contain a conjugation of the tripartite triads belonging to three out of the five sets of the base with the bipartite triads belonging to the other two sets thereof. There is, moreover, no reason to suppose, or at all events no safe ground for affirming, that this family exhausts the whole possible number of types to which the arrangements satisfying the proposed condition admit of being reduced. A further question which I have somewhere raised, and which brings the two problems of the school-girls into \emph{rapport}, is the following:---“To divide the system of 91 synthemes satisfying the conditions above stated into thirteen minor systems, each of which satisfies the conditions of the old problem, that is, of containing all the duads that can be made out of the fifteen elements once and once only”; or to put the question in a more exact form, to exhibit thirteen systems, each satisfying this last condition, which shall together include between them all the triads that can be made out of the fifteen elements.

The reader would have reason to be dissatisfied with the author's reticence, were he to leave altogether unmentioned the synthematic aggregation of the \emph{binomial} triads appertaining to the same three triliteral sets or \emph{nomes}; but space forbids my doing more at present than giving one of these aggregates, and indicating the number and mode of generation of all from this one. It will readily be seen that any such aggregate will be made up of two sub-aggregates, which I shall call A and B respectively, of which one bears \NFolio{S2}{269}the same relation to the disposition of the nomes in the order 123 456 789, as the other to their disposition in the order 123 789 456. Thus we may take for our A and B the following, which will each contain 9 synthemes, the total number of synthemes in the two together being 18\Fn{Thus, since there is evidently one mononomial syntheme, the total number of synthemes of all three kinds will be \(1+18+9=28=\frac{8\times 7}{2}\), as it should be, the total number of triads being \(\frac{9.8.7}{3.2}\), and \(\frac{9}{3}\) of them going to a syntheme.}:---
\[\begin{array}{ccc|ccc} & \text{(A)} & & & \text{(B)} & \\ 124 & 567 & 893 & 127 & 894 & 763\Sic{251}\\ \hline 125 & 468 & 739 & 128 & 795 & 436\\ \hline 126 & 459 & 783 & 129 & 786 & 453\\ \hline 134 & 568 & 279 & 137 & 895 & 246\\ \hline 135 & 469 & 278 & 138 & 796 & 245\\ \hline 136 & 457 & 289 & 139 & 784 & 256\\ \hline 234 & 569 & 187 & 237 & 896 & 154\\ \hline 235 & 467 & 189 & 238 & 794 & 156\\ \hline 236 & 458 & 179 & 239 & 785 & 146\\ \hline \end{array}\]

The system of triads contained in A may be arranged in twelve different aggregates similar to the one given, and the same will be true for the triads in the B; so that the total number of the combined systems will be 144. All the permutations which leave A or B (separately considered) unaltered will form a natural group,---the theory of groups in this, as in every other case, standing in the closest relation to the doctrine of combinatorial aggregation, or what for shortness may be termed syntax. I have elsewhere given the general name of Tactic to the third pure mathematical science, of which order is the proper sphere, as is number and space of the other two. Syntax and Groups are each of them only special branches of Tactic. I shall on another occasion give reasons to show that the doctrine of groups may be treated as the arithmetic of ordinal numbers. With respect to the twelve varieties of the A or B aggregates, they may be obtained from the one given by combining the substitutions corresponding to the six permutations of the three constituents of one nome, as 7, 8, 9, with the permutation of any two constituents of another, as 5, 6. But I have said enough for my present purpose, which is to point out the boundless untrodden regions of thought in the sphere of order, and especially in the department of \emph{syntax}, which remain to be expressed, mapped out, and brought under cultivation. The difficulty indeed is not to find material, of which there is a superabundance, but to discover the proper and principal centres of speculation that may serve to reduce the theory into a manageable compass.

\NFolio{S2}{270}I put on record (as a Christmas offering on the altar of science) for the benefit of those studying the theory of groups, or compound permutations (to which the prize shortly to be adjudicated by the Institute of France for the most important addition to the subject may tend to give a new impulse), and with an eye to the geometrical and algebraical verities with which, as a constant of reason, we may confidently anticipate it is pregnant, an exhaustive table of the monosynthematic aggregates of the trinomial triads that are contained in a system of three triliteral nomes. Let these latter be called respectively 123; 456; 789; then we have the annexed:---

\Center{Table of Synthemes of Trinomial Triads to base \(3.3\).}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{|ccc|ccc|ccc|ccc|} \hline & (1) & & & (2) & & & (3) & & & (4) & \\ \hline 147 & 258 & 369 & 147 & 258 & 369 & 147 & 258 & 369 & 147 & 258 & 369\\ 148 & 259 & 367 & 148 & 259 & 367 & 148 & 259 & 367 & 148 & 259 & 367\\ 149 & 257 & 368 & 149 & 257 & 368 & 149 & 257 & 368 & 149 & 267 & 358\\ 157 & 268 & 349 & 157 & 268 & 349 & 157 & 269 & 348 & 157 & 268 & 349\\ 158 & 269 & 347 & 158 & 269 & 347 & 158 & 267 & 349 & 158 & 269 & 347\\ 159 & 267 & 348 & 159 & 267 & 348 & 159 & 268 & 347 & 159 & 247 & 368\\ 167 & 248 & 359 & 167 & 249 & 358 & 167 & 248 & 359 & 167 & 248 & 359\\ 168 & 249 & 357 & 168 & 247 & 359 & 168 & 249 & 357 & 168 & 249 & 357\\ 169 & 247 & 358 & 169 & 248 & 357 & 169 & 247 & 358 & 169 & 257 & 348\\ \hline \hline & (5) & & & (6) & & & (7) & & & (8) & \\ \hline 147 & 258 & 369 & 147 & 258 & 369 & 147 & 258 & 369 & 147 & 258 & 369\\ 148 & 267 & 359 & 148 & 267 & 359 & 148 & 269 & 357 & 148 & 269 & 357\\ 149 & 268 & 357 & 149 & 257 & 368 & 149 & 257 & 368 & 149 & 267 & 358\\ 157 & 249 & 368 & 157 & 268 & 349 & 157 & 268 & 349 & 157 & 268 & 349\\ 158 & 269 & 347 & 158 & 269 & 347 & 158 & 249 & 367 & 158 & 249 & 367\\ 159 & 248 & 367 & 159 & 248 & 367 & 159 & 267 & 348 & 159 & 247 & 368\\ 167 & 259 & 348 & 167 & 259 & 348 & 167 & 248 & 359 & 167 & 248 & 359\\ 168 & 257 & 349 & 168 & 249 & 357 & 168 & 259 & 347 & 168 & 259 & 347\\ 169 & 247 & 358 & 169 & 247 & 358 & 169 & 247 & 358 & 169 & 257 & 348\\ \hline \end{array}\]\par\endgroup

The discussion of the properties of this Table, and the classification of the eight aggregates into natural families, must be reserved for a future occasion.

\emph{Note.}---A triad is called tripartite if its three elements are culled out of three different parts or sets between which the total number of elements is supposed to be divided; bipartite if the elements are taken out of two distinct sets; unipartite if they all lie in the same set. The more ordinary method for the reduction of synthematic arrangements from a given base to a linear one which I employ, consists in the separate synthematization \emph{inter se} of all the combinations of the \emph{same} kind as regards the number of parts \NFolio{S2}{271}from which they are respectively drawn. Thus, for example, if the distribution of the \(\frac{30\times 29\times 28}{6}\) triads to the base 30 into \(\frac{29\times 28}{2}\) synthemes be required, this may be effected by dividing the 30 elements in an arbitrary manner into 15 parts, each part containing 2 elements. These 15 parts being now themselves treated as elements, are first to be conjugated as in the old 15-school-girl problem, and each of these 7 conjugations can be made to furnish 6 synthemes containing exclusively bipartite triads. The same 15 parts are then to be conjugated as in the new school-girl problem, and the 91 conjugations thus obtained will each furnish 4 synthemes, containing exclusively the tripartite triads. These bipartite and tripartite synthemes will exhaust the entire number of triads of both kinds, and accordingly we shall find
\[\begin{aligned} 7\times 6+91\times 4&=406\\ &=\frac{29\times 28}{2}. \end{aligned}\]
A syntheme, I need scarcely add, is an aggregate of combinations containing between them all the monadic elements of a given system, each appearing once only. In the more general theory of aggregation, such an aggregate would be distinguished by the name of a monosyntheme. A disyntheme would then signify an aggregate of combinations containing between them the duadic elements, each appearing once only, and so forth. Thus the old 15-school-girl question in my nomenclature would be enunciated under the form of a problem “to construct a triadic disyntheme, separable into monosynthemes to the base 15”; the new school question, as a problem “to divide the whole of the triads to base 15 into monosynthemes”; the question which connects the two, as a problem “to exhibit the whole of the triads to base 15 under the form of 13 disynthemes, each separated into 7 monosynthemes.”

A question of a more general kind, and embracing this last, would be the problem of dividing the whole of the same system of triads into 13 disynthemes, without annexing the further condition of monosynthematic divisibility. So there is the simpler question of constructing a single disyntheme to the base 15 without any condition annexed as to its decomposability into 7 synthemes.

\UnitStart{47}{PAPER 47}{47. On a Problem in Tactic which Serves to Disclose the Existence of a Four-Valued Function of Three Sets of Three Letters Each}
\NFolio{S2}{272}\PaperTitle{On a Problem in Tactic which Serves to Disclose the Existence of a Four-Valued Function of Three Sets of Three Letters Each}
\SourceLine{\emph{Philosophical Magazine}, \textsc{xxi}. (1861), pp. 515--520.}
\textsc{At} page 375 of the May Number of this \emph{Magazine} (in that paragraph commencing at the middle of the page) I gave a Table of Synthemes, correct as far as it went, but left in a very imperfect state. It was intended to be supplemented with a material addition which escaped my recollection when, after a long delay, the proofs of the paper passed through my hands. The question to which this Table refers is the following:---

Three \emph{nomes}, each containing three elements, are given; the number of \emph{trinomial} triads (that is, ternary combinations, composed by taking one element out of each nome) will be 27, and these 27 may be \emph{grouped} together into 9 synthemes (each syntheme consisting of 3 of the triads in question, which together include between them all the 9 elements). It is desirable to know:---1st. How many distinct \emph{groupings} of this kind can be formed. 2nd. Whether there is more than one, and, if so, how many distinct types of groupings. The criterion of one grouping being cotypal or allotypal to another is its capability or incapability of being transformed into that other by means of an interchange of elements. Be it once for all stated that the question in hand is throughout one of combinations, and not of permutations; the order of the elements in a triad, of a triad in a syntheme, of a syntheme in a grouping is treated as immaterial. As we are only concerned with the elements as distributed into \emph{nomes}, the number of interchanges of elements with which we are concerned is \(6\times 6^3\) or \(1296\); the factor \(6^3\) arises from the permutability of the elements of each nome \emph{inter se}, the remaining factor \(6\) from the permutability of any nome with any other. I find, by a method which carries its own demonstration with it on its face, that the number of distinct \emph{groupings} is 40, of which 4 belong to one \emph{type} or \emph{family}, and 36 to a second type or family.

\begingroup\predisplaypenalty=10000 \NFolio{S2}{273}Let the nomes be \(1.2.3\), \(4.5.6\), \(7.8.9\), and let
\[
\begin{array}{cccccc} c_1 & \text{denote} & 1.4, 2.5, 3.6 & \dot{c}_1 & \text{denote} & 1.4, 2.6, 3.5\\ c_2 & \text{„} & 1.5, 2.6, 3.4 & \dot{c}_2 & \text{„} & 1.5, 2.4, 3.6\\ c_3 & \text{„} & 1.6, 2.4, 3.5 & \dot{c}_3 & \text{„} & 1.6, 2.5, 3.4\\ & & 7, 8, 9 & & & 7, 9, 8\\ \gamma & \text{denote} & 8, 9, 7 & \gamma' & \text{denote} & 9, 8, 7\\ & & 9, 7, 8 & & & 8, 7, 9\\ b_1 & \text{denote} & 1.7, 2.8, 3.9 & \dot{b}_1 & \text{denote} & 1.7, 2.9, 3.8\\ b_2 & \text{„} & 1.8, 2.9, 3.7 & \dot{b}_2 & \text{„} & 1.8, 2.7, 3.9\\ b_3 & \text{„} & 1.9, 2.7, 3.8 & \dot{b}_3 & \text{„} & 1.9, 2.8, 3.7\\ & & 4, 5, 6 & & & 4, 6, 5\\ \beta & \text{denote} & 5, 6, 4 & \beta' & \text{denote} & 6, 5, 4\\ & & 6, 4, 5 & & & 5, 4, 6\\ a_1 & \text{denote} & 4.7, 5.8, 6.9 & \dot{a}_1 & \text{denote} & 4.7, 5.9, 6.8\\ a_2 & \text{„} & 4.8, 5.9, 6.7 & \dot{a}_2 & \text{„} & 4.8, 5.7, 6.9\\ a_3 & \text{„} & 4.9, 5.7, 6.8 & \dot{a}_3 & \text{„} & 4.9, 5.8, 6.7\\ & & 1, 2, 3 & & & 1, 3, 2\\ \alpha & \text{denote} & 2, 3, 1 & \alpha' & \text{denote} & 2, 3, 1\Sic{252}\\ & & 3, 1, 2 & & & 3, 1, 2\Sic{253}. \end{array}\]\par\endgroup

I take first the larger family of 36 groupings; these may be represented as follows:---
\[\begin{array}{|c|c|c|c|c|c||c|c|c|c|c|c|} a_1\alpha & a_1\alpha & a_1\alpha' & a_1\alpha & a_1\alpha' & a_1\alpha' & \dot{a}_1\alpha & \dot{a}_1\alpha & \dot{a}_1\alpha' & \dot{a}_1\alpha & \dot{a}_1\alpha' & \dot{a}_1\alpha'\\ a_2\alpha & a_2\alpha' & a_2\alpha & a_2\alpha' & a_2\alpha & a_2\alpha' & \dot{a}_2\alpha & \dot{a}_2\alpha' & \dot{a}_2\alpha & \dot{a}_2\alpha' & \dot{a}_2\alpha & \dot{a}_2\alpha'\\ a_3\alpha' & a_3\alpha & a_3\alpha & a_3\alpha' & a_3\alpha' & a_3\alpha & \dot{a}_3\alpha' & \dot{a}_3\alpha & \dot{a}_3\alpha & \dot{a}_3\alpha' & \dot{a}_3\alpha' & \dot{a}_3\alpha\\ & & & & & & & & & & &\\ b_1\beta & b_1\beta & b_1\beta' & b_1\beta & b_1\beta' & b_1\beta' & \dot{b}_1\beta & \dot{b}_1\beta & \dot{b}_1\beta' & \dot{b}_1\beta & \dot{b}_1\beta' & \dot{b}_1\beta'\\ b_2\beta & b_2\beta' & b_2\beta & b_2\beta' & b_2\beta & b_2\beta' & \dot{b}_2\beta & \dot{b}_2\beta' & \dot{b}_2\beta & \dot{b}_2\beta' & \dot{b}_2\beta & \dot{b}_2\beta'\\ b_3\beta' & b_3\beta & b_3\beta & b_3\beta' & b_3\beta' & b_3\beta & \dot{b}_3\beta' & \dot{b}_3\beta & \dot{b}_3\beta & \dot{b}_3\beta' & \dot{b}_3\beta' & \dot{b}_3\beta\\ & & & & & & & & & & &\\ c_1\gamma & c_1\gamma & c_1\gamma' & c_1\gamma & c_1\gamma' & c_1\gamma' & \dot{c}_1\gamma & \dot{c}_1\gamma & \dot{c}_1\gamma' & \dot{c}_1\gamma & \dot{c}_1\gamma' & \dot{c}_1\gamma'\\ c_2\gamma & c_2\gamma' & c_2\gamma & c_2\gamma' & c_2\gamma & c_2\gamma' & \dot{c}_2\gamma & \dot{c}_2\gamma' & \dot{c}_2\gamma & \dot{c}_2\gamma' & \dot{c}_2\gamma & \dot{c}_2\gamma'\\ c_3\gamma' & c_3\gamma & c_3\gamma & c_3\gamma' & c_3\gamma' & c_3\gamma & \dot{c}_3\gamma' & \dot{c}_3\gamma & \dot{c}_3\gamma & \dot{c}_3\gamma' & \dot{c}_3\gamma' & \dot{c}_3\gamma \end{array}.\]

An example of the development of any one of the above symbolisms into its correspondent grouping will serve to render perfectly intelligible the whole Table.

Let it be required to develope
\[\]

\NFolio{S2}{274}Since
\[\begin{array}{ccccc} \dot{b}_1=1.7 & 2.9 & 3.8 & 4, 5, 6 & 4, 6, 5\\ \dot{b}_2=1.8 & 2.7 & 3.9 & \beta=5, 6, 4 & \beta'=6, 5, 4\\ \dot{b}_3=1.9 & 2.8 & 3.7 & 6, 4, 5 & 5, 4, 6, \end{array}\]
the development required is the following:---
\[%
.\]

The whole of this family of 36 may be represented under the following condensed form, according to the notation usual in the theory of substitutions.
\[\left(%
\right).\]

It remains to describe the principal and most symmetrical family. This contains only 4 groupings, and may be represented indifferently under any of the three following forms:---
\[\begin{array}{cccccccccccccc} a_1\alpha & a_1\alpha' & \dot{a}_1\alpha & \dot{a}_1\alpha' & & b_1\beta & b_1\beta' & \dot{b}_1\beta & \dot{b}_1\beta' & & c_1\gamma & c_1\gamma' & \dot{c}_1\gamma & \dot{c}_1\gamma'\\ a_2\alpha & a_2\alpha' & \dot{a}_2\alpha & \dot{a}_2\alpha' & \text{ or } & b_2\beta & b_2\beta' & \dot{b}_2\beta & \dot{b}_2\beta' & \text{ or } & c_2\gamma & c_2\gamma' & \dot{c}_2\gamma & \dot{c}_2\gamma'\\ a_3\alpha & a_3\alpha' & \dot{a}_3\alpha & \dot{a}_3\alpha' & & b_3\beta & b_3\beta' & \dot{b}_3\beta & \dot{b}_3\beta' & & c_3\gamma & c_3\gamma' & \dot{c}_3\gamma & \dot{c}_3\gamma'. \end{array}\]
In developing, it will be found that each of these three representations gives rise to the \emph{same} family of groupings, which from its importance it is proper to set out in full as follows:---
\[\begin{array}{ccc|ccc|ccc|ccc} 1.4.7 & 2.5.8 & 3.6.9 & 1.4.7 & 2.5.9 & 3.6.8 & 1.4.7 & 2.6.8 & 3.5.9 & 1.4.7 & 2.6.9 & 3.5.8\\ 1.4.8 & 2.5.9 & 3.6.7 & 1.4.9 & 2.5.8 & 3.6.7 & 1.4.8 & 2.6.9 & 3.5.7 & 1.4.9 & 2.6.8 & 3.5.7\\ 1.4.9 & 2.5.7 & 3.6.8 & 1.4.8 & 2.5.7 & 3.6.9 & 1.4.9 & 2.6.7 & 3.5.8 & 1.4.8 & 2.6.7 & 3.5.9\\ 1.5.7 & 2.6.8 & 3.4.9 & 1.5.7 & 2.6.9 & 3.4.8 & 1.5.7 & 2.4.8 & 3.6.9 & 1.5.7 & 2.4.9 & 3.6.8\\ 1.5.8 & 2.6.9 & 3.4.7 & 1.5.9 & 2.6.8 & 3.4.7 & 1.5.8 & 2.4.9 & 3.6.7 & 1.5.9 & 2.4.8 & 3.6.7\\ 1.5.9 & 2.6.7 & 3.4.8 & 1.5.8 & 2.6.7 & 3.4.9 & 1.5.9 & 2.4.7 & 3.6.8 & 1.5.8 & 2.4.7 & 3.6.9\\ 1.6.7 & 2.4.8 & 3.5.9 & 1.6.7 & 2.4.9 & 3.5.8 & 1.6.7 & 2.5.8 & 3.4.9 & 1.6.7 & 2.5.9 & 3.4.8\\ 1.6.8 & 2.4.9 & 3.5.7 & 1.6.9 & 2.4.8 & 3.5.7 & 1.6.8 & 2.5.9 & 3.4.7 & 1.6.9 & 2.5.8 & 3.4.7\\ 1.6.9 & 2.4.7 & 3.5.8 & 1.6.8 & 2.4.7 & 3.5.9 & 1.6.9 & 2.5.7 & 3.4.8 & 1.6.8 & 2.5.7 & 3.4.9 \end{array}\]

It follows at once from the above Table, that if 3 cubic equations be given, we may form a function of the 9 roots, which, when any of the roots of any of the equations are interchanged \emph{inter se}, or all the roots of one with all those of any other, will receive only \emph{four distinct values.}

\NFolio{S2}{275}It also follows that we may form with 9 letters an intransitive group (of Cauchy) containing \(\frac{216}{4}\), that is, 54, or a transitive group containing \(\frac{1296}{4}\), or 324 substitutions. So the family of 36 groupings lead to the formation of an intransitive substitution group of \(\frac{216}{12}\), that is, 18, and of a transitive group of \(\frac{1296}{36}\), or 36 substitutions.

Since 9 letters may be thrown, in \(\frac{8.7}{2}\times\frac{5.4}{2}\), that is, 280 different ways, into nomes of 3 letters each, it further follows that by repeating each of the above two families 280 times we shall obtain new families remaining unaltered by any substitution of any of the nine elements \emph{inter se}, and consequently indicating the existence of substitution-groups containing
\[\frac{1.2.3.4.5.6.7.8.9}{280\times 36}\text{ and }\frac{1.2.3.4.5.6.7.8.9}{280\times 4},\]
that is, 36 and 324 substitutions respectively.

In the above solution a little consideration will show that the method is essentially based on the solution of a \emph{previous} question, namely, of grouping together the synthemes of \emph{binomial duads} of \emph{two} nomes of three letters each, which can be done in two distinct modes, which (if, for example, we take \(1.2.3\), \(4.5.6\) as the two nomes in question) are represented in the notation used above by \(\begin{matrix} c_1\\ c_2\\ c_3 \end{matrix}\) and \(\begin{matrix} \dot{c}_1\\ \dot{c}_2\\ \dot{c}_3 \end{matrix}\) respectively. So, more generally, the groupings of the \(q\)-nomial \(q\)-ads of \(r\) nomes of \(s\) elements may be made to depend on the groupings of the \((q-1)\)-nomial \((q-1)\)-ads of \((r-1)\) nomes of \(s\) elements each. The more general question is to discover the groupings and their families of the synthemes composed of \(p\)-nomial \(q\)-ads of \(r\) nomes of \(s\) elements, of which the simplest example next that which has been considered and solved is to discover the groupings of the synthemes composed of 54 \emph{binomial} triads of 3 nomes of 3 elements each\Fn{I have ascertained, by a direct analytical method, since the above was written, that the number of different groupings of the synthemes composed of these binomial triads is 144. The number of distinct types or families is \emph{three}, one containing 12, another 24, and the third 108 groupings.}.

The chief difficulty of calculating \emph{à priori} the number of such groupings is of a similar nature to that which lies at the bottom of the ordinary theory of the partition of numbers, namely, the liability of the same groupings to make their appearance under distinct symbolical representations. Of this we have seen an example in the threefold representation of the principal family \NFolio{S2}{276}of 4 groupings just treated of. But for the existence of this multiform representation of the same grouping we could have affirmed \emph{à priori} the number of groupings to be \(2\times 3\times 2^3\) or 48, whereas the true number is only 40. I believe that the above is the first instance of the doctrine of types making its appearance explicitly, and illustrated by example in the theory of tactic. It were much to be desired that some one would endeavour to collect and collate the various solutions that have been given of the noted 15-school-girl problem by Messrs Kirkman (in the \emph{Ladies' Diary}), Moses Ansted (in the \emph{Cambridge and Dublin Mathematical Journal}), by Messrs Cayley and Spottiswoode (in the \emph{Philosophical Magazine} and elsewhere), and Professor Pierce, the latest and probably the best (in the \emph{American Astronomical Journal}), besides various others originating and still floating about in the fashionable world (one, if not two, of which I remember having been communicated to me many years ago by Mr Archibald Smith, F.R.S.), with a view to ascertaining whether they belong to the same or to distinct types of aggregation.

\UnitStart{48}{PAPER 48}{48. Concluding Paper on Tactic}
\NFolio{S2}{277}\PaperTitle{Concluding Paper on Tactic}
\SourceLine{\emph{Philosophical Magazine}, \textsc{xxii}. (1861), pp. 45--54.}
\textsc{In} my tactical paper in the May Number of this \emph{Magazine}, I considered the number of groupings and of types of groupings of \emph{synthemes} formed out of triads of three \emph{nomes} of three elements each. The first example of considering the \emph{ensemble} of the groupings of a defined species of synthemes (each of such groupings being subjected to satisfy a certain exhaustive condition) was, as already stated, furnished by me in this \emph{Magazine}, April, 1844. In that case the synthemes consisted of duads belonging to a single nome of 6 elements, and the total number of the groupings was observed to be 6, all contained in one type or family. The total number of synthemes in that instance being 15, and there being 6 groupings of 5 synthemes each, it followed that in the whole family every syntheme is met with twice over; once in one grouping, and once in another. In the case treated of in my last communication to this \emph{Magazine}, the total number of the synthemes of the kind under consideration is 36 (for it may easily be shown that the number of synthemes of \(n\)-nomial \(n\)-ads of \(n\) nomes of \(q\) elements each is \((1.2.3\ldots q)^{n-1}\)); and as each grouping contains 9 synthemes, these 36 are distributed \emph{without repetition} between the 4 groupings of the smaller of the two natural species,---a phenomenon of a kind here met with for the first time in the study of \emph{syntax}. If now we go on (as a natural and irrepressible curiosity urges) to ascertain the groupings of the synthemes of \emph{binomial} triads of the same 3 nomes of three elements each, we advance just one step further in the direction of type-complexity; that is to say, we meet with the existence of 3, and not more than 3, types or species in which all such groupings are comprised. The investigation by which this is made out appears to me well worthy to be given to the world, as affording an example of a new and beautiful kind of analysis proper to the study of \emph{tactic}, and thus lighting the way to the further opening up of this fundamental doctrine of mathematic, the science of necessary relations, of which, combined with logic (if indeed the two be not identical), tactic appears to me to constitute the main stem from which all others, including even arithmetic itself, are derived and secondary branches. The key to success in dealing with the problems of \NFolio{S2}{278}this incipient science (as I suppose of most others) must be sought for in the construction of an apt and expressive notation, and in the discovery of language by force of which the mind may be enabled to lay hold of complex operations and mould them into simple and easily transmissible forms of thought. I must then entreat the indulgence of the reader if, in this early grappling with the difficulties of a new language and a new notation, I may occasionally appear wanting in absolute clearness and fulness of expression.

Let us, as before, represent the nine elements by the numbers from 1 to 9, and suppose the \emph{nomes} to be \(1,\penalty300  2,\penalty300  3:4,\penalty300  5,\penalty300  6:7,\penalty300  8,\penalty300  9\).

If we take any syntheme formed out of the \emph{binomial} triads belonging to the above nomes, and if out of such syntheme we omit the elements 1, 2, 3 (belonging to the 1st nome) wherever they occur, the slightest consideration will serve to show that the synthemes thus denuded will assume the \emph{form} \(l.m.r\), \(p.q\), \(n\), where \(l\), \(m\), \(r\) may be regarded as belonging to one of the remaining nomes, and \(p\), \(q\), \(n\) to the other. The total number of synthemes in a grouping which contains all the binomial triads is 18, because the total number of these triads is 54; and consequently it will be seen that every grouping will in fact consist of the same \emph{framework}, so to say, of combinations of elements belonging to the second and third nomes variously compounded with the elements of the first nome.

This framework may be advantageously divided into two parts, each containing nine terms, and which I shall call respectively \(U\) and \(\dot{U}\). Thus by \(U\) I shall understand the nine arrangements following:---
\[\begin{array}{ccc} 4.5.7, 8.9, 6; & 4.5.8, 7.9, 6; & 4.5.9, 7.8, 6\\ 5.6.7, 8.9, 4; & 5.6.8, 7.9, 4; & 5.6.9, 7.8, 4\\ 6.4.7, 8.9, 5; & 6.4.8, 7.9, 5; & 6.4.9, 7.8, 5 \end{array}\]
each \emph{imperfect} or defective syntheme being separated from the next by a semicolon, or else by a change of line. So by \(\dot{U}\) I shall understand the \emph{complementary} part of the framework, namely:---
\[\begin{array}{ccc} 8.9.6, 4.5, 7; & 7.9.6, 4.5, 8; & 7.8.6, 4.5, 9\\ 8.9.4, 5.6, 7; & 7.9.4, 5.6, 8; & 7.8.4, 5.6, 9\\ 8.9.5, 6.4, 7; & 7.9.5, 6.4, 8; & 7.8.5, 6.4, 9. \end{array}\]

It is of cardinal importance to notice that the order in which the \emph{imperfect synthemes} are arranged in \(U\) and \(\dot{U}\) is one of absolute reciprocity. It is in this reciprocity, and in the fact of \(U\) or \(\dot{U}\) being each in \emph{strict regimen} (so to say) with the other, that the cause of the success of the method about to be applied essentially resides.

The slightest reflection will serve to show that every \emph{complete} syntheme of the kind required will be of the form
\[\begin{vmatrix} U\times P\\ \dot{U}\times\dot{P} \end{vmatrix},\] \NFolio{S2}{279}where the symbolical multipliers \(P\) and \(\dot{P}\) are each of them some one of the forms (by no means necessarily the \emph{same}) represented generally by the framework of defective synthemes hereunder written (defective in the sense that all the elements of the second and third nomes are supposed to be omitted),
\[\begin{array}{ccc} , a, bc; & , b, ca; & , c, ab\\ , b, ca; & , c, ab; & , a, bc\\ , c, ab; & , a, bc; & , b, ca, \end{array}\]
or else by the cognate framework
\[\begin{array}{ccc} , a, bc; & , c, ab; & , b, ca\\ , b, ca; & , a, bc; & , c, ab\\ , c, ab; & , b, ca; & , a, bc, \end{array}\]
where \(a\), \(b\), \(c\) are identical in some order or another with the elements of the first nome, namely, 1, 2, 3; so that there are six different systems of \(a\), \(b\), \(c\) in each of these two frameworks.

No other combination of the elements in \(U\) or \(\dot{U}\) (all of which belong to the second and third nomes) with the elements in the first nome is possible; for any such combination would involve the fact of a \emph{repetition} of the same \emph{triad} or triads in the same grouping, contrary to the nature of a grouping. Hence, then, the number of forms of \(P\) and of \(\dot{P}\) being twice six, or 12, we at once perceive that the total number of groupings is \(12\times 12\), or 144.

But now comes the more difficult question of ascertaining between how many distinct species or types these groupings are distributed. If we study the form of \(P\) or \(\dot{P}\), it is obvious that it will be completely and distinctively \emph{denoted in brief} by the twelve forms arising from the development of
\[
;\text{ videlicet}\]
\[\begin{array}{cccccccccccccccccc} & (1) & & & (2) & & & (3) & & & (4) & & & (5) & & & (6) & \\ 1 & 2 & 3 & 2 & 3 & 1 & 3 & 1 & 2 & 2 & 1 & 3 & 1 & 3 & 2 & 3 & 2 & 1\\ 2 & 3 & 1 & 3 & 1 & 2 & 1 & 2 & 3 & 1 & 3 & 2 & 3 & 2 & 1 & 2 & 1 & 3\\ 3 & 1 & 2 & 1 & 2 & 3 & 2 & 3 & 1 & 3 & 2 & 1 & 2 & 1 & 3 & 1 & 3 & 2\\ & (7) & & & (8) & & & (9) & & & (10) & & & (11) & & & (12) & \\ 1 & 3 & 2 & 2 & 1 & 3 & 3 & 2 & 1 & 2 & 3 & 1 & 1 & 2 & 3 & 3 & 1 & 2\\ 2 & 1 & 3 & 3 & 2 & 1 & 1 & 3 & 2 & 1 & 2 & 3 & 3 & 1 & 2 & 2 & 3 & 1\\ 3 & 2 & 1 & 1 & 3 & 2 & 2 & 1 & 3 & 3 & 1 & 2 & 2 & 3 & 1 & 1 & 2 & 3 \end{array}\]
which we may for facility of future reference denote by
\[\pi_1, \pi_2, \pi_3, \pi_4, \pi_5\ldots\pi_{12}.\]

Now as regards the types: since the order of the elements in one nome is entirely independent of the order of the elements in any other, it is obvious that it is not the particular form of \(P\) or of \(\dot{P}\) which can have any influence \NFolio{S2}{280}on the form of the type, but solely the relation of \(P\) and \(\dot{P}\) to one another. In order then to fix the ideas, I shall for the moment consider \(P\) equal to
\[%
\]
This at once enables us to fix a \emph{limit} to the number of distinct types. In the first place, the essentially distinct \textsc{forms} of the first column in \(\dot{P}\), with respect to that of \(P\), may be sufficiently represented by taking the two columns identical, or differing by a single interchange, or else having no two elements in the same place. Hence \(\dot{P}\), so far as the ascertainment of types is concerned, may be limited to the six forms following:---
\[\begin{array}{ccccccccc} & (\alpha) & & & (\gamma) & & & (\epsilon) & \\ 1 & 2 & 3 & 2 & 1 & 3 & 2 & 3 & 1\\ 2 & 3 & 1 & 1 & 3 & 2 & 3 & 1 & 2\\ 3 & 1 & 2 & 3 & 2 & 1 & 1 & 2 & 3\\ & (\beta) & & & (\delta) & & & (\eta) & \\ 1 & 3 & 2 & 2 & 3 & 1 & 2 & 1 & 3\\ 2 & 1 & 3 & 1 & 2 & 3 & 3 & 2 & 1\\ 3 & 2 & 1 & 3 & 1 & 2 & 1 & 3 & 2. \end{array}\]

But again, since \((\beta)\) and \((\eta)\) are each derivable from \((\alpha)\) (the assumed form of \(P\)) by an interchange of two columns \emph{inter se}, it is clear that, as regards distinction of type, \(\eta=\beta\), and consequently there are only \emph{at utmost} five types remaining, which may be respectively described by the symbols
\[%
.\]
It must be noticed that \(\alpha\) comprehends or typifies the squares numbered 1; \(\beta\) those numbered 7, 8, 9; \(\gamma\) those numbered 4, 5, 6; \(\delta\) those numbered 10, 11, 12; \(\epsilon\) those numbered 2, 3.

I say designedly that the number of types is \emph{at utmost} limited to these five. But it by no means follows that the number is so great as five; for it will not fail to be borne in mind that these differences have reference to the peculiar mode in which we have chosen to decompose in idea each syntheme, by viewing it as a symbolical product of an arrangement containing only the elements of the second and third nomes by an arrangement containing only those of the first nome. But the nomes are interchangeable, and therefore it may very well be the case that two types which appear to be distinct are in reality identical, their elements in the groupings appertaining to such types having absolutely analogous relations to different orderings of the \NFolio{S2}{281}nomes, so that the groupings will be convertible into each other by permutations among the given elements. We must therefore ascertain how the above types, or any specific forms of them, come to be represented when we interchange the first nome with either of the other two, or, to fix the ideas, let us say with the second.

To effect this, let \(U\alpha\), \(\dot{U}\alpha\), \(\dot{U}\beta\), \(\dot{U}\gamma\), \(\dot{U}\delta\), \(\dot{U}\epsilon\) be actually expanded; by the performance of the symbolical multiplications we obtain---
\[\begin{aligned} U\alpha&=
\begin{array}{|ccccccccc|} 4.5.7 & 8.9.1 & 6.2.3; & 4.5.8 & 7.9.2 & 6.1.3; & 4.5.9 & 7.8.3 & 6.2.1\\ 5.6.7 & 8.9.2 & 4.1.3; & 5.6.8 & 7.9.3 & 4.1.2; & 5.6.9 & 7.8.1 & 4.2.3\\ 6.4.7 & 8.9.3 & 5.1.2; & 6.4.8 & 7.9.1 & 5.2.3; & 6.4.9 & 7.8.2 & 5.1.3 \end{array}\\ \dot{U}\alpha&=\begin{array}{|ccc|ccc|ccc|} 8.9.6 & 4.5.1 & 7.2.3 & 7.9.6 & 4.5.2 & 8.1.3 & 7.8.6 & 4.5.3 & 9.2.1\\ 8.9.4 & 5.6.2 & 7.1.3 & 7.9.4 & 5.6.3 & 8.1.2 & 7.8.4 & 5.6.1 & 9.2.3\\ 8.9.5 & 6.4.3 & 7.2.1 & 7.9.5 & 6.4.1 & 8.2.3 & 7.8.5 & 6.4.2 & 9.1.3 \end{array}\\ \dot{U}\beta&=\begin{array}{|ccc|ccc|ccc|} 8.9.6 & 4.5.1 & 7.2.3 & 7.9.6 & 4.5.3 & 8.1.2 & 7.8.6 & 4.5.2 & 9.1.3\\ 8.9.4 & 5.6.2 & 7.1.3 & 7.9.4 & 5.6.1 & 8.2.3 & 7.8.4 & 5.6.3 & 9.2.1\\ 8.9.5 & 6.4.3 & 7.2.1 & 7.9.5 & 6.4.2 & 8.1.3 & 7.8.5 & 6.4.1 & 9.2.3 \end{array}\\ \dot{U}\gamma&=\begin{array}{|ccc|ccc|ccc|} 8.9.6 & 4.5.2 & 7.1.3 & 7.9.6 & 4.5.1 & 8.2.3 & 7.8.6 & 4.5.3 & 9.1.2\\ 8.9.4 & 5.6.1 & 7.2.3 & 7.9.4 & 5.6.3 & 8.1.2 & 7.8.4 & 5.6.2 & 9.1.3\\ 8.9.5 & 6.4.3 & 7.1.2 & 7.9.5 & 6.4.2 & 8.1.3 & 7.8.5 & 6.4.1 & 9.2.3 \end{array}\\ \dot{U}\delta&=\begin{array}{|ccc|ccc|ccc|} 8.9.6 & 4.5.2 & 7.1.3 & 7.9.6 & 4.5.3 & 8.1.2 & 7.8.6 & 4.5.1 & 9.2.3\\ 8.9.4 & 5.6.1 & 7.2.3 & 7.9.4 & 5.6.2 & 8.1.3 & 7.8.4 & 5.6.3 & 9.1.2\\ 8.9.5 & 6.4.3 & 7.1.2 & 7.9.5 & 6.4.1 & 8.2.3 & 7.8.5 & 6.4.2 & 9.1.3 \end{array}\\ \dot{U}\epsilon&=\begin{array}{|ccc|ccc|ccc|} 8.9.6 & 4.5.2 & 7.1.3 & 7.9.6 & 4.5.3 & 8.1.2 & 7.8.6 & 4.5.1 & 9.2.3\\ 8.9.4 & 5.6.3 & 7.1.2 & 7.9.4 & 5.6.1 & 8.2.3 & 7.8.4 & 5.6.2 & 9.1.3\\ 8.9.5 & 6.4.1 & 7.2.3 & 7.9.5 & 6.4.2 & 8.1.3 & 7.8.5 & 6.4.3 & 9.1.2 \end{array} \end{aligned}\]

Let us form a \emph{framework} with the nomes \(1.2.3\), \(7.8.9\) exactly similar to that which we formed before with \(4.5.6\), \(7.8.9\), and let \(V\), \(\dot{V}\) be its two parts respectively analogous to \(U\), \(\dot{U}\), we thus obtain for \(\dot{V}\),
\[\begin{array}{ccc} 1.2.7, 8.9, 3; & 1.2.8, 7.9, 3; & 1.2.9, 7.8, 3\\ 2.3.7, 8.9, 1; & 2.3.8, 7.9, 1; & 2.3.9, 7.8, 1\\ 3.1.7, 8.9, 2; & 3.1.8, 7.9, 2; & 3.1.9, 7.8, 2, \end{array}\]
and for \(V\),
\[\begin{array}{ccc} 8.9.3, 1.2, 7; & 7.9.3, 1.2, 8; & 7.8.3, 1.2, 9\\ 8.9.1, 2.3, 7; & 7.9.1, 2.3, 8; & 7.8.1, 2.3, 9\\ 8.9.2, 3.1, 7; & 7.9.2, 3.1, 8; & 7.8.2, 3.1, 9. \end{array}\]

We must now perform the unwonted process of symbolical division, and obtain the quotients of \(U\alpha\) by \(V\), and of \(\dot{U}\alpha\), \(\dot{U}\beta\), \(\dot{U}\gamma\), \(\dot{U}\delta\), \(\dot{U}\epsilon\) by \(\dot{V}\) (it will of course be perceived that it is known \emph{à priori} that the dividend forms of arrangement are actual multipliers of the divisors \(V\) and \(\dot{V}\)). In writing down the results of these divisions, which will consist exclusively of elements belonging to the nome \(4.5.6\), and of which each term will be of the form \(d\), \(e.f\), we may, analogously to what we have done before for greater brevity, write down only the single element \((d)\), and omit the residue \((ef)\), which is \NFolio{S2}{282}determined when \((d)\) is determined. We shall thus obtain the quotients following:---
\[\begin{aligned} &\frac{U\alpha}{V}=\begin{matrix} 5 & 4 & 6\\ 6 & 5 & 4\\ 4 & 6 & 5 \end{matrix}\\ &\frac{\dot{U}\alpha}{\dot{V}}=\begin{matrix} 5 & 4 & 6\\ 6 & 5 & 4\\ 4 & 6 & 5 \end{matrix}\quad\frac{\dot{U}\beta}{\dot{V}}=\begin{matrix} 5 & 6 & 4\\ 6 & 4 & 5\\ 4 & 5 & 6 \end{matrix}\quad\frac{\dot{U}\gamma}{\dot{V}}=\begin{matrix} 5 & 4 & 6\\ 4 & 6 & 5\\ 6 & 5 & 4 \end{matrix}\\ &\frac{\dot{U}\delta}{\dot{V}}=\begin{matrix} 5 & 6 & 4\\ 4 & 5 & 6\\ 6 & 4 & 5 \end{matrix}\quad\frac{\dot{U}\epsilon}{\dot{V}}=\begin{matrix} 4 & 6 & 5\\ 5 & 4 & 6\\ 6 & 5 & 4. \end{matrix} \end{aligned}\]

It may be observed that these divisions may be effected with great rapidity; because when three out of the nine figures (in any quotient) not in the same line or column are known, all the rest are known. Thus, for example, to find \(\frac{\dot{U}\epsilon}{\dot{V}}\) it is only necessary to seek in \(\dot{U}\epsilon\) the syntheme which contains \(1.2.7\), and then to take out the figure in that syntheme associated with \(8.9\) in that line, namely, 4; then again to seek the syntheme which contains \(1.2.8\), and to take out the figure in that syntheme associated with \(7.9\), which is 6; and finally to seek the syntheme which contains \(2.3.7\), and then to take out the figure associated with \(8.9\), namely 5; we thus obtain the three corner figures of the square which represents \(\frac{\dot{U}\epsilon}{\dot{V}}\) as thus:
\[
\]
of which the six remaining figures are given by the condition that in no line and in no column must the same two figures be found. In order to compare these quotients, or rather the relations of the first of them to the remaining five with those of \(\alpha\) to \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\epsilon\), it will be convenient to subtract the constant number 3 from each figure, and to transpose the first and second columns; we thus obtain
\[\begin{aligned} &\frac{U\alpha}{V}\equiv%
\equiv\pi_3\equiv\epsilon. \end{aligned}\]

\NFolio{S2}{283}Thus, for greater brevity, considering the five types to be represented by
\[%
\]
or still more briefly by
\[%
\]
and calling the nomes \(N_1\), \(N_2\), \(N_3\), we find that the effect of interchanging \(N_1\) and \(N_2\) with each other is to change
\[%
\]

In like manner it may be ascertained (and the student is advised to satisfy himself by actual trial of the fact) that the effect of interchanging \(N_1\) and \(N_3\) with each other is to convert
\[%
\]

From these two calculations it follows that the effect of any permutation between \(N_1\), \(N_2\), \(N_3\) is to produce a permutation in \(\beta\), \(\gamma\), \(\delta\) \emph{inter se}, but will leave \(\alpha\) and \(\epsilon\) unaltered\Fn{This result, by the aid of a fine observation, may be more rapidly established \emph{uno ictu} (I mean by \emph{one} calculation instead of two) as follows. Let \(N_1N_2N_3\) be made to undergo a \emph{cyclical} interchange, then it will be found that \(\beta\), \(\gamma\), \(\delta\) also undergo a cyclical interchange, whilst \(\alpha\) and \(\epsilon\) remain unchanged. This proves that \(\beta\), \(\gamma\), \(\delta\) are only different phases of the same type, which is \emph{sufficient}; for as regards \(\alpha\) and \(\epsilon\), the fact of the number of individuals which they represent being unequal \emph{inter se}, and also unequal to the number contained in \(\beta\), \(\gamma\), \(\delta\), renders it \emph{à priori} impossible to allow that they can either pass into each other or into the forms \(\beta\), \(\gamma\), \(\delta\), by virtue of any interchange among the elements.}. Hence then we have arrived at the goal of our inquiry, having demonstrated that
\[\begin{vmatrix} V\alpha\\ \dot{V}\alpha \end{vmatrix}\]
indicates one type,
\[\begin{vmatrix} V\alpha\\ \dot{V}\beta \end{vmatrix},\quad\begin{vmatrix} V\alpha\\ \dot{V}\gamma \end{vmatrix},\quad\begin{vmatrix} V\alpha\\ \dot{V}\delta \end{vmatrix}\]
each of them another \emph{the same} type, and
\[\begin{vmatrix} V\alpha\\ \dot{V}\epsilon \end{vmatrix}\]
a third type,---and bearing in mind that
\[\begin{array}{cccc} (\alpha) & \text{belongs to} & \pi_1 & \text{exclusively},\\ (\epsilon) & \text{„} & \pi_2, \pi_3 & \text{„}\\ (\beta) & \text{„} & \pi_7, \pi_8, \pi_9 & \text{„}\\ (\gamma) & \text{„} & \pi_4, \pi_5, \pi_6 & \text{„}\\ (\delta) & \text{„} & \pi_{10}, \pi_{11}, \pi_{12} & \text{„} \end{array}\] \NFolio{S2}{284}and that each form of \(\pi\) comprehends 12 groupings due to the 12 forms of \(V\alpha\), we are enabled to affirm that the total number of groupings of the binomial triads of 3 nomes of 3 elements each is 144, and that the number of types or species between which these 144 are distributed is 3, comprising 12, 24, and 108 respectively,---a conclusion which it would almost have exceeded the practical limits of human labour and perspicuity to have established by the direct comparison of the 144 groupings of 18 synthemes each with each other, with a view to ascertain which admit of being permutable into each other, and which not.

The largest species of 108 groupings, it may be observed, is subdivisible into 3 \emph{varieties}, not really allotypical, of 36 each,---the characteristic of those groupings which belong to the same variety being that they permute \emph{exclusively} into each other when the permutations of the elements are confined to perturbations of the order of the elements in the same nome or nomes, and the different nomes are subject to no interchange of elements between themselves.

Just so the species of 36 groupings of trinomial triads, treated of in my preceding paper, subdivides into 3 varieties of sub-families characterized by a similar property.

The total number of modes of subdivision of 9 elements between 3 nomes being 280, it follows, from considerations of the same kind as stated in the May Number of this \emph{Magazine}, that there exist transitive substitution-groups belonging to 9 elements of
\[\frac{\pi(9)}{280\times 12},\quad\frac{\pi(9)}{280\times 24},\quad\frac{\pi(9)}{280\times 108},\]
that is, 108, 24\Sic{255} and 12 substitutions respectively.

Again, let us consider the question of forming the synthemes of the triads of a \emph{single nome} of 9 elements into groupings where \emph{every} triad shall be found without repetition. We may obtain such groupings by choosing arbitrarily any one of the 280 sets of 3 nomes into which the 9 elements may be segregated\Fn{280 is also evidently the number of synthemes of triads belonging to one nome of 9 elements. In general the number of \(r\)-ads\Sic{256} belonging to one nome of \(mn\) elements is \[\frac{\pi(mn-1)\pi\{(m-1)n-1\}\pi\{(m-2)n-1\}\ldots\pi(n-1)}{\{\pi(n-1)\}^m\pi\{(m-1)n\}\pi\{(m-2)n\}\ldots\pi(n)}.\]}, and then forming one syntheme with the three monomial triads (corresponding to such set so chosen), 18 synthemes (in any one of the 144 possible ways) of exclusively binomial triads, and 9 synthemes (in any one of the 40 possible ways) of exclusively trinomial triads; we shall thus obtain in all \(280\times 144\times 40\), or \(1,612,800\) solutions of the question proposed; I mean \NFolio{S2}{285}\(1,612,800\) groupings, all satisfying the imposed condition, and reducible to 6 \emph{genera}\Fn{The above \emph{genera} must not be confounded with types or species. (In my preceding communications I may inadvertently have used the word \emph{family} as coincident with type: \emph{species} is the proper term.) The type of a total grouping in the problem referred to in the text will depend not only on the particular combination of the types of the binomial and trinomial partial groupings which give rise to these 6 (\(=2\times 3\)) genera, but also on the relative \emph{phases} of the types so combined. The number of groupings in one type or species is always a submultiple of the number of permutations of the elements; whereas it will be seen that the number of groupings in one of the above genera greatly exceeds that number, which in the present case is only \[1.2.3.4.5.6.7.8.9,\text{ or }362,880.\] Whatever may be the case in natural history, the nature of a type or species, as distinguished from a genus, family, or any other higher kind of aggregation of individuals, in \emph{pure syntax} is perfectly clear and unambiguous; those groupings form a species which are commutable into one another by an interchange of elements: thus the different \emph{phases} of the same type or species are in analogy with the different values of the same function arising out of a change in a constant parameter. If it should turn out that the above sixteen hundred thousand and odd groupings are not the sole solutions of which the question admits, then it will follow that even in this early instance we shall have an example not only of species and genera, but of distinct families of genera, for it is certain that the above six genera constitute within themselves a complete natural family. It will form an interesting subject of inquiry to ascertain how many types are included within each of the six genera belonging to this family; and be it never forgotten that to each species corresponds, and from it is, so to say, capable of being extracted or sublimated, a Cauchian substitution-group.}, comprising respectively
\[\begin{gathered} 4\times 12\times 280,\quad 4\times 24\times 280,\quad 4\times 108\times 280,\quad 36\times 12\times 280,\\ 36\times 24\times 280,\quad 36\times 108\times 280, \end{gathered}\]
that is, \(13,440\), \(26,880\), \(120,960\), \(120,960\), \(241,920\), \(1,088,640\) individual groupings. I conclude with putting a grand question, more easy to propose than to answer, namely, are these one million six hundred thousand (and upwards) groupings (classifiable under six distinct genera) all the possible modes and types of grouping which will satisfy the conditions of the question? and if not, what other mode or type of grouping can be found? Were I compelled to give an answer to this question, I would say that the balance of my mind leans to the opinion that the six types in question are the sole possible types of solution; but I do not pretend to rest this judgment upon any solid grounds of demonstration, nor to entertain it with any strong degree of assurance. It is a question which the effort to resolve cannot but react powerfully on our knowledge of the principles of tactic in general, and of the theory of substitution-groups in particular; and as such I submit it to the consideration of the rising chivalry of analysis, seeking myself meanwhile fresh fields and pastures new of meditation.

\UnitStart{49}{PAPER 49}{49. Remark on the Tactic of Nine Elements}
\NFolio{S2}{286}\PaperTitle{Remark on the Tactic of Nine Elements}
\SourceLine{\emph{Philosophical Magazine}, \textsc{xxii}. (1861), pp. 144--147.}
\textsc{At} the end of my preceding paper in this \emph{Magazine} for July, I hazarded an opinion that any grouping of 28 synthemes comprising the 84 triads belonging to a system of 9 elements, might be regarded as made up of 1 syntheme of monomial triads, 18 synthemes of binomial triads, and 9 of trinomial triads, the denominations (monomial, binomial, and trinomial) having reference to a duly chosen distribution of the 9 elements into 3 nomes of 3 elements each. This conjecture is capable of being brought to a very significant, although not decisive test, by examining a peculiar and important distribution of the 28 synthemes into 7 sets of 4 synthemes each, the property of each set being that its 12 triads contain amongst them all the 36 \emph{duads} appertaining to the 9 elements. I discovered this mode of distribution very many years ago; but it was first published independently by a mathematician whose name I forget, either in the \emph{Philosophical Magazine} or in the \emph{Cambridge and Dublin Mathematical Journal}, I think at some time between the years 1847--53. A similar mode of distribution exists for any system of elements of which the number is a power of 3. Without pausing to give the law of formation, I shall simply observe that for 9 elements we may take as a basic arrangement the square
\[\begin{matrix} 1 & 2 & 3\\ 4 & 5 & 6\\ 7 & 8 & 9 \end{matrix}\]
and form from this, by a symmetrical method, the annexed six derived arrangements:---
\[\begin{array}{ccccccccc} 7 & 1 & 2 & 7 & 2 & 3 & 9 & 2 & 3\\ 3 & 5 & 6 & 1 & 4 & 5 & 1 & 5 & 6\\ 4 & 8 & 9 & 6 & 8 & 9 & 4 & 7 & 8\\ & & & & & & & &\\ 4 & 3 & 1 & 5 & 2 & 3 & 4 & 2 & 3\\ 7 & 5 & 6 & 7 & 6 & 4 & 8 & 5 & 6\\ 2 & 8 & 9 & 1 & 8 & 9 & 1 & 9 & 7 \end{array}\] \NFolio{S2}{287}and reading off each of these squares in lines, in columns, and in right and left diagonal fashion, we obtain the 7 sets of 4 synthemes each referred to, namely
\[\begin{array}{ccc} 123 & 456 & 789\\ \hline 147 & 258 & 369\\ \hline 159 & 267 & 348\\ \hline 168 & 249 & 357\\ \hline \end{array}\]
\[\begin{array}{|ccc|ccc|ccc|} 712 & 356 & 489 & 723 & 145 & 689 & 923 & 156 & 478\\ \hline 734 & 158 & 269 & 716 & 248 & 359 & 914 & 257 & 368\\ \hline 759 & 164 & 238 & 749 & 256 & 318 & 958 & 264 & 317\\ \hline 768 & 139 & 254 & 758 & 219 & 346 & 967 & 218 & 354\\ \hline \end{array}\]
\[\begin{array}{|ccc|ccc|ccc|} 431 & 756 & 289 & 523 & 764 & 189 & 423 & 856 & 197\\ \hline 472 & 358 & 169 & 571 & 268 & 349 & 481 & 259 & 367\\ \hline 459 & 362 & 178 & 569 & 241 & 378 & 457 & 261 & 389\\ \hline 468 & 379 & 152 & 548 & 279 & 361 & 469 & 287 & 351\\ \hline \end{array}\]

If, now, we take any distribution of the 9 elements into nomes other than 123, 456, 789, we shall find that some of the synthemes will contain trinomials, some binomials only, but others (in number either 9 or 18, according to the distribution chosen) will contain binomials and trinomials mixed; but if we adopt 123, 456, 789 as the nomes, then it will be found that the remaining 27 synthemes (after excluding the monomial syntheme 123, 456, 789) will consist of 18 purely binomial triads, and 9 purely trinomial triads. The former will consist of the first, second\Sic{257}, and fourth synthemes of the 6 derived groups: the latter of the second, third and fourth of the basic group, and of the second synthemes of each of the 6 derived groups.

It may be remembered that there are two types or species of groupings of trinomial triad synthemes appertaining to 3 nomes of 3 elements; one of these species contains 4, the other 36 individual groupings. It may easily be ascertained that the grouping above indicated belongs to the first (the less numerous) of these species. Again, there are 3 types or species of groupings of binomial triad synthemes appertaining to the same system of nomes; one containing 12, one 24, and the third 108 groupings. The grouping with which we are here concerned will be found to belong to the \emph{second} of these species,---that denoted by the symbols \(\begin{vmatrix} \alpha\\ \epsilon \end{vmatrix}\) in my paper of last month. Hence, then, we derive a very considerable presumption in favour of the opinion which I advanced at the close of my preceding paper on Tactic, and derived, too, from a case apparently unfavourable to the verisimilitude of the conjecture; for a natural subdivision of 28 things into 7 sets of 4 each seems \NFolio{S2}{288}at first sight hardly compatible with another natural division into 3 sets of 1, 18, and 9 respectively. Notwithstanding this seeming incompatibility, we have found that the two methods of decomposition do coexist, owing essentially to the fact that the 7 sets (of 4 synthemes each) stand not in a relation of indifference set to set, but are to be considered as composed of a base and 6 derivatives indifferently related to the base and to each other. The theory of these 7 sets is extremely curious, and well worthy of being fully investigated by the student of tactic, but cannot be gone into within the limits suitable to the pages of a philosophical miscellany.

Before taking final leave of the subject (at all events for the present, and in the pages of this \emph{Magazine}), as I have been questioned as to the meaning of the important word “syntheme,” derived from συν θημα, I repeat that a “syntheme” is the general name for any consociation of the single or combined elements of a given system of elements in which each element is once and once only contained. A \emph{nome}, from νεμω (\emph{to divide}), means a consociation of a certain number out of a given system of elements; and a binomial, trinomial, or \(r\)-nomial combination of any specified sort, means a combination whose elements are dispersed between 2, 3, or \(r\) of the nomes between which the entire system of elements is supposed to have been divided.

P.S. I have found the date and place of the resolution into 7 sets referred to in the text; it is given in a paper by Mr Kirkman, Vol. \textsc{v}. p. 261 of the \emph{Cambridge and Dublin Mathematical Journal} for 1850. His 7 squares, whose horizontal, vertical, and two diagonal readings (like mine) constitute the 7 sets in question, are substantially as follows:---
\[\begin{array}{ccccccccc} & & & 1 & 2 & 3 & & &\\ & & & 4 & 5 & 6 & & &\\ & & & 7 & 8 & 9 & & &\\ & & & & & & & &\\ 1 & 2 & 4 & 4 & 5 & 7 & 7 & 8 & 1\\ 5 & 6 & 7 & 8 & 9 & 1 & 2 & 3 & 4\\ 8 & 9 & 3 & 2 & 3 & 6 & 5 & 6 & 9\\ & & & & & & & &\\ 7 & 1 & 2 & 1 & 4 & 5 & 4 & 7 & 8\\ 3 & 4 & 5 & 6 & 7 & 8 & 9 & 1 & 2\\ 6 & 8 & 9 & 9 & 2 & 3 & 3 & 5 & 6\FnM{en211}. \end{array}\]\FnT{en211}{By changing the positions of the lines and columns of the six derivative squares, which may be done without affecting the value of their \emph{readings}, they may be represented under the form following, which will be seen to render much clearer their relation to the primitive square:--- \[\begin{array}{ccc|ccc} 412 & 623 & 423 & 239 & 129 & 127\\ 756 & 745 & 956 & 451 & 563 & 453\\ 389 & 189 & 178 & 786 & 784 & 896. \end{array}\]} \NFolio{S2}{289}On assuming 123, 456, 789 as the three nomes, the 28 synthemes contained in the sets will be found to consist of purely monomial, binomial, and trinomial synthemes.

Thus there would be an additional presumption in favour of the supposed law of \emph{homonomial resolubility}, provided that Mr Kirkman's solution were essentially distinct in type from my own; his binomial and trinomial systems, taken separately, coincide in type with those afforded by my solution, notwithstanding which it would not be lawful to assume (indeed I had at first some reasons for doubting) the identity of type of the total groupings of which these systems form part; all we could have positively inferred from that fact would have been, that these two groupings both belong to the same class or genus containing \(26,880\) individuals, the second of the six referred to at the close of my last paper; a comparison of the two solutions has, however, satisfied me that they are absolutely identical in form.

\UnitStart{50}{PAPER 50}{50. On a Generalization of a Theorem of Cauchy on Arrangements}
\NFolio{S2}{290}\PaperTitle{On a Generalization of a Theorem of Cauchy on Arrangements}
\SourceLine{\emph{Philosophical Magazine}, \textsc{xxii}. (1861), pp. 378--382.}
\textsc{In} a paper “On the Theory of Determinants” in the \emph{Philosophical Magazine} for March in this year, Mr Cayley has referred and added to a theorem of Cauchy deduced from the latter's method of \emph{arrangements}, namely, that if we resolve an integer \(n\) in every possible way into parts, to wit \(\alpha\) parts of \(a\), \(\beta\) parts of \(b\), \(\ldots\lambda\) of \(l\), (\(a\), \(b\), \(c\ldots l\) being all distinct integers), then
\[\Sigma\frac{1}{\Pi\alpha.a^{\alpha}\Pi\beta.b^{\beta}\ldots\Pi\lambda.l^{\lambda}}=1.\]

Now both Cauchy's theorem and Mr Cayley's addition to it (which essentially consists in the observation, that if before the numerator 1 in the above quantity under the sign of summation we write \((-)^{\alpha+\beta+\ldots+\lambda}\), the sum becomes zero) are no more than particular cases of the following theorem: namely, that if instead of 1 we write \(\rho^{\alpha+\beta+\ldots+\lambda}\) in the numerator of the quantity under the sign of summation (\(\rho\) being any quantity whatever), the sum becomes expressible as a known function of \(\rho\). Nothing can be easier than the proof.

Let the \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\lambda\) in the preceding statement be supposed subject to the further condition that their sum is \(r\); then for any assigned value of \(r\) (a positive integer) it is easy to see that the sum of the terms within the sign of summation in Cauchy's theorem is
\[S\left(\frac{1}{x_1x_2\ldots x_r}\cdot\frac{\rho^r}{\Pi(r)}\right),\]
where \(x_1\), \(x_2\), \(\ldots x_r\) mean \emph{every} system of values of \(x_1\), \(x_2\), \(\ldots x_r\) (permutations \emph{admitted}) which satisfy the equation
\[x_1+x_2+\ldots+x_r=n.\]
(It should here be observed that \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\lambda\); \(a\), \(b\), \(c\), \(\ldots l\) are the systems \NFolio{S2}{291}which satisfy \(\alpha a+\beta b+\gamma c+\ldots+\lambda l=n\), permutations being \emph{excluded}; that is to say, if, for example, \(\alpha\), \(\beta\), \(\gamma\) should happen to be equal for any partition of \(n\), the values \(\alpha\), \(a\); \(\alpha\), \(b\); \(\alpha\), \(c\) would figure only \emph{once}, and not \emph{six} times, among the systems included under the sign of \(\Sigma\).) Hence then we see that
\[\Sigma\frac{\rho^{\alpha+\beta+\gamma+\ldots+\lambda}}{\Pi\alpha.a^{\alpha}\Pi\beta.b^{\beta}\ldots\Pi\lambda.l^{\lambda}}=\sum_{r=\infty}^{r=1}S_r\frac{\rho^r}{\Pi(r)}\FnM{en212},\]\FnT{en212}{For if we take a system of values satisfying the above equation, consisting of \(\alpha\) equal values \(a\), \(\beta\) equal values \(b\), \(\ldots\lambda\) equal values \(l\), such a system will give rise in \(\Sigma\frac{1}{x_1x_2\ldots x_r}\) to \(\frac{\pi(r)}{(\pi\alpha)(\pi\beta)\ldots(\pi\lambda)}\) repetitions of the term \(\frac{1}{a^{\alpha}.b^{\beta}\ldots l^{\lambda}}\), and consequently in \(\Sigma\frac{1}{x_1x_2\ldots x_r}\cdot\frac{1}{\pi r}\) to a total value \(\frac{1}{(\pi\alpha)a^{\alpha}(\pi\beta)b^{\beta}\ldots(\pi\lambda)l^{\lambda}}\), condensed into a single term in Cauchy's theorem.}
where \(S_r\) is the coefficient of \(t^n\) in \(\left(\frac{t}{1}+\frac{t^2}{2}+\frac{t^3}{3}+\text{\&c. \emph{ad infin.}}\right)^r\), that is, in \(\left\{\log\left(\frac{1}{1-t}\right)\right\}^r\); and the total sum designated by \(\Sigma\) will be consequently the coefficient of \(t^n\) in
\[\log\left(\frac{1}{1-t}\right)\rho+\left(\log\frac{1}{1-t}\right)^2\frac{\rho^2}{1.2}+\text{\&c.},\]
that is, in \(e^{\rho\log\left(\frac{1}{1-t}\right)}\), that is, in \(\left(\frac{1}{1-t}\right)^{\rho}\).

Thus if \(\rho=1\), we have Cauchy's theorem, namely \(\Sigma=1\);

Thus if \(\rho=-1\), we have Cayley's theorem, namely \(\Sigma=0\)\Fn{Provided, however, that \(n\) exceeds 1, a limitation accidentally omitted in Mr Cayley's paper; and so in general \[\Sigma\frac{(-\rho)^{\alpha+\beta+\ldots+\lambda}}{\Pi\alpha.a^{\alpha}\ldots\Pi\lambda.l^{\lambda}}=0,\] \(\rho\) being \emph{any} positive integer provided \(n\) is greater than \(\rho\).}; and in general for any value of \(\rho\),
\[\Sigma=\frac{\rho(\rho+1)\ldots(\rho+n-1)}{1.2\ldots n}\FnM{en213}.\]\FnT{en213}{If \(\rho=\frac{1}{2}\), we obtain \[\Sigma=\frac{1.3.5\ldots(2n-1)}{2.4.6\ldots 2n};\] from which it is easy to infer that the number of substitutions of \(2n\) things representable by the product of cyclical substitutions, all of an even order, is \(\{1.3.5\ldots(2n-1)\}^2\). If \(\rho=-\frac{1}{2}\), we obtain \[\Sigma=\frac{1.1.3\ldots(2n-1)}{2.4.6\ldots(2n)}\Sic{258},\] combining which with the preceding result, it is easy to infer that the number of substitutions of \(2n\) things representable by the product of an odd number of cyclical substitutions, all of an even order, is to the number of such representable by the product of an even number of cyclical substitutions, all of an even order, in the ratio of \(n\) to \((n-1)\). The former of these two theorems is intimately allied with Mr Cayley's celebrated theorem on “skew,” or what, for good reasons hereafter to be alleged, I should prefer to call \emph{polar} determinants, namely, that every such of the \(2n\)th order is the square of a \emph{Pfaffian}. A Pfaffian is in fact a sum of quantities typifiable completely, both as to sign and magnitude, by a duadic \emph{syntheme} of \(2n\) elements, the number of which is readily seen to be \(1.3.5\ldots(2n-1)\). I believe I shall soon be in a condition to announce a remarkable extension of this theory to embrace the case of Polar \emph{Commutants} and \emph{Hyperpfaffians}.} \NFolio{S2}{292}In this theorem is in fact included another, namely, that if
\[\alpha a+\beta b+\ldots+\lambda l=n\text{ and }\alpha+\beta+\ldots+\lambda=r\]
(permutations \emph{not} admissible), then
\[\Sigma\frac{\Pi n}{\Pi\alpha.a^{\alpha}.\Pi\beta.b^{\beta}\ldots\Pi\lambda.l^{\lambda}}\]
is equal to the coefficient of \(\rho^{r-1}\) in
\[(\rho+1)(\rho+2)\ldots(\rho+n-1).\]
This coefficient is accordingly (to return to Cauchy's theory of arrangements) the number of substitutions of \(n\) elements capable of being expressed by the product of \(r\) cyclical substitutions. As, for instance, the number of substitutions of four elements \(a\), \(b\), \(c\), \(d\) capable of expression by the product of two cyclical substitutions ought to be the coefficient of \(\lambda\) in \((\lambda+1)(\lambda+2)(\lambda+3)\), that is, 11, which is right; for the number of substitutions of the form \((a, b)(c, d)\) will be 3, and of the form \((a, b, c)(d)\) will be 8. In conclusion, I may notice that by an obvious deduction from this last theorem, we are led to the well-known one in the theory of numbers, that every coefficient in the development of
\[\Sigma\Sic{259}(\rho+1)(\rho+2)\ldots(\rho+n-1),\]
except the first and last, and the sum of these two, is divisible by \(n\) when \(n\) is a prime number; and indeed we can actually express by aid of it the quotient of every intermediate coefficient divided by \(n\) as the sum of separate integer terms free from the sign of addition.

\emph{Postscript.} By an extension of the method of generating functions contained in the text above, it may easily be seen that the number\Fn{For this number, divided by \(\Pi(n)\), is the coefficient of \(x^n\) in \[\frac{1}{\Pi r}\left(\int_0^x\frac{dxx^{e-1}}{1-x}\Sic{260}\right)^r,\text{ say }\frac{1}{\Pi r}(\phi x)^r,\] and therefore of \(x^n\rho^r\) in \(e^{\rho\phi x}\), say \(\psi(x, \rho)\), and therefore \(\left(\text{since }\frac{d\psi}{dx}\Sic{261}=\frac{x^{e-1}}{1-x^m}\text{ and }\psi\text{ may be put under the form }\Sigma\frac{u_n}{n}x^n\right)\) of \(\rho^r\) in \(\frac{u_n}{n}\), where \(u_n\) is defined as in the text.} of substitutions of \(n\) letters represented by the products of \(r\) cyclical substitutions, where the number of letters of each cycle leaves a given residue \(e\) in respect \NFolio{S2}{293}to a given \emph{modulus} \(\mu\), may be made to depend on the solution of the equation in differences
\[u_n - u_{n+\mu}\Sic{262} = \frac{\rho}{n-e} u_{n-e}.\]
The case where \(e = 1\) is deserving of particular notice.

It may be shown by means of the above equation in differences, that the number of substitutions of \(n\) letters formed by \(r\) cycles each of the form \(\mu K + 1\) (\(\mu\) being constant), say \(\phi(n,\penalty300  r,\penalty300  \mu,\penalty300  1)\), where \(\frac{n-r}{\mu}\) is necessarily an integer, may be found by taking in every possible way \(\frac{n-r}{\mu}\) \emph{distinct} groups of \(\mu\) consecutive terms of the series \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots (n-1)\); the sum of the products of every such combination of groups is the value required. For example, if
\[n = 8, \quad r = 3, \quad \mu = 2\Sic{263},\]
\[\begin{aligned} \phi(8, 3, 2, 1\Sic{264}) &= 1.2.3.4.5.6 + 1.2.3.5.6.7 + 1.2.3.5.6.8\Sic{265} \\ &+ 1.2.3.6.7.8 + 2.3.4.5.6.7 + 2.3.4.6.7.8 \\ &+ 3.4.5.6.7.8. \end{aligned}\]
And as a corollary, since it may easily be seen that \(\phi(n,\penalty300  r,\penalty300  \mu,\penalty300  e)\) is always divisible by \(n\) when \(n\) is a prime and \(\mu r + e < n\), it follows that the sum of all the possible products of (any given number) \(i\) distinct groups of a given number \(r\) of consecutive terms of the series \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots (n-1)\) will be divisible by \(n\) when \(n\) is a prime and \(ir < n - 1\)\Fn{For instance, making \(n = 7\), \(r = 2\), \(i = 2\), \[1.2.3.4 + 1.2.4.5 + 1.2.5.6 + 2.3.4.5 + 2.3.5.6 + 3.4.5.6 = 784\] and is \emph{divisible by} 7.}. When \(r = 1\), this theorem becomes identical with Wilson's, already referred to.

Finally, it may be noticed that the number of substitutions of \(n\) letters formed by \emph{any} number of cycles, all of an \emph{odd} order, will be the coefficient of \(x^n\) in \(\left(\frac{1+x}{1-x}\right)^{\frac{1}{2}}\), that is, \(\{1.3.5 \ldots (n-1)\}^2\) (the same as the number that can be formed with cycles all of an \emph{even} order) when \(n\) is even, and
\[\{1.3.5 \ldots (n-2)\}^2 n\]
when \(n\) is odd\Fn{By taking \(\mu = 2\) in the general theorem, it is an easy inference that if we write \[(\tan^{-1} x)^r = x^r - \frac{A_2 x^{r+2}}{(r+1)(r+2)} + \frac{A_4 x^{r+4}}{(r+1)(r+2)(r+3)(r+4)} \mp \text{\&c.},\] \(A_{2i}\) will be the sum of all the products of \(2i\) integers comprised between 1 and \(r + 2i - 1\) that can be formed with combinations of \(i\) distinct pairs of consecutive integers; thus, for example, the coefficient of \(x^{2m}\) in \((\tan^{-1} x)^2\) ought to be \[\frac{1}{m}\left(1 + \frac{1}{3} + \frac{1}{5} + \ldots + \frac{1}{2m-1}\right),\] which may be easily verified.}.

\UnitStart{51}{PAPER 51}{51. Note on a Direct Method of Obtaining the Expansion of the Sine or Cosine of Multiple Arcs in Terms of Powers of the Sines or Cosines of the Simple Arc by Means of De Moivre's Theorem}
\NFolio{S2}{294}\PaperTitle{Note on a Direct Method of Obtaining the Expansion of the Sine or Cosine of Multiple Arcs in Terms of Powers of the Sines or Cosines of the Simple Arc by Means of De Moivre's Theorem}
\SourceLine{\emph{Quarterly Journal of Mathematics}, \textsc{iv}. (1861), pp. 159--163.}
\textsc{The} annexed appears to be the most direct and natural method for obtaining the known formulæ for the expansion of the sines and cosines of multiple arcs.

We know by De Moivre's theorem, that
\[\cos 2nx = (\cos x)^{2n} - 2n . \frac{2n-1}{2} (\sin x)^2 (\cos x)^{2n-2} + \text{\&c.}\]

Let \((\sin x)^2 = \gamma\), then
\[\begin{aligned} \cos 2nx &= (1-\gamma)^n - 2n \frac{2n-1}{2} \gamma (1-\gamma)^{n-1} \\ &+ 2n \frac{2n-1}{2} . \frac{2n-2}{3} . \frac{2n-3}{4} \gamma^2 (1-\gamma)^{n-2}, \text{ \&c.} \\ &= A_0 - A_1 \gamma + A_2 \gamma^2 - A_3 \gamma^3, \text{ \&c.} \end{aligned}\]

I use \(\omega_r \phi x\) to indicate the coefficient of \(x^r\) in \(\phi x\) expanded in a series of powers of \(x\). We have then
\[A_r = P_0 Q_0 + P_1 Q_1 + P_2 Q_2 + \text{\&c.},\]
where
\[\begin{aligned} P_0 &= \omega_r (1+t)^n = \omega_r (1-t)^{-(n-r+1)} = \omega_{2r} (1-t^2)^{-(n-r+1)}, \\ P_1 &= \omega_{r-1} (1+t)^{n-1} = \omega_{r-1} (1-t)^{-(n-r+1)} = \omega_{2r-2} (1-t^2)^{-(n-r+1)}, \\ P_2 &= \omega_{r-2} (1+t)^{n-2} = \omega_{r-2} (1-t)^{-(n-r+1)} = \omega_{2r-4} (1-t^2)^{-(n-r+1)}, \\ &\text{\&c.} \quad \text{\&c.} \end{aligned}\]
\[\begin{aligned} Q_0 &= 1 = \omega_0 (1+t)^{2n}, \\ Q_1 &= 2n \frac{2n-1}{2} = \omega_2 (1+t)^{2n}, \\ Q_2 &= 2n \frac{2n-1}{2} . \frac{2n-2}{3} . \frac{2n-3}{4} = \omega_4 (1+t)^{2n}, \\ &\text{\&c.} \quad \text{\&c.} \end{aligned}\]

\NFolio{S2}{295}Hence evidently,
\[A_r = \omega_{2r} \{(1-t^2)^{-(n-r+1)} \times (1+t)^{2n}\} = \omega_{2r} \{(1-t)^{-(n-r+1)} \times (1+t)^{n+r-1}\}\FnM{en214}.\]\FnT{en214}{Note well this simple change in the form of the generating function; in it the point and pith of the method resides.}

To fix the ideas, suppose \(r = 2\), then
\[\begin{aligned} A_2 &= \omega_4 \left\{\begin{aligned} &\left\{1 + (n-1)t + \frac{(n-1)n}{2} t^2\right. \\ &\left. + \frac{(n-1)n(n+1)}{2.3} t^3 + \frac{(n-1)n(n+1)(n+2)}{2.3.4} t^4\right\} \\ &\times \left\{1 + (n+1)t + \frac{(n+1)n}{2} t^2\right. \\ &\left. + \frac{(n+1)n(n-1)}{2.3} t^3 + \frac{(n+1)n(n-1)(n-2)}{2.3.4} t^4\right\} \end{aligned}\right\} \\ &= \frac{(n+1)n(n-1)(n-2) + (n+2)(n+1)n(n-1)}{1.2.3.4} \\ &+ \frac{(n+1)n(n-1)(n-1) + (n+1)(n+1)n(n-1)}{1.2.3 \times 1} \\ &+ \frac{n(n-1)n(n+1)}{1.2 \times 1.2} \\ &= \frac{2n(n-1)n(n+1)}{1.2.3.4} + \frac{2n(n-1)n(n+1)}{1.2.3 \times 1} + \frac{n(n-1)n(n+1)}{1.2 \times 1.2} \\ &= \omega_4 \left(1 + t + \frac{t^2}{1.2} + \frac{t^3}{1.2.3} + \frac{t^4}{1.2.3.4}\right)^2 (n^2-1) n^2; \end{aligned}\]
and so in general, we shall have
\[\begin{aligned} A_r &= n(n-r+1)(n-r+2) \ldots (n+r-1) \\ &\times \omega_{2r} \left(1 + t + \frac{t^2}{1.2} + \ldots + \frac{t^{2r}}{1.2 \ldots 2r}\right)^2 \\ &= \omega_{2r} e^{2t} \times n\{(n-r+1) \ldots (n+r-1)\} \\ &= \frac{2^{2r}}{1.2.3.4 \ldots 2r} n^2 (n^2-1)(n^2-4) \ldots \{n^2 - (r-1)^2\}, \end{aligned}\]
and thus
\[\cos 2nx = 1 - \frac{n^2}{1.2} (2 \sin x)^2 + \frac{n^2(n^2-1)}{1.2.3.4} (2 \sin x)^4 \mp \text{\&c.}\]

In like manner we have
\[\begin{aligned} \cos (2n+1)x &= \cos x \{(1-\gamma)^n - \frac{1}{2}(2n+1) 2n\gamma (1-\gamma)^{n-1} + \text{\&c.}\} \\ &= \cos x \{B_0 - B_1 \gamma + B_2 \gamma^2 + \text{etc.}\}, \end{aligned}\]
where
\[\begin{aligned} B_r &= \omega_{2r} \{(1-t^2)^{-(n-r+1)} (1+t)^{2n+1}\} \\ &= \omega_{2r} \{(1-t)^{-(n-r+1)} \times (1+t)^{n+r}\}; \end{aligned}\] \NFolio{S2}{296}and making, as before, \(r = 2\), we see that
\[\begin{aligned} B_2 &= \omega_4 \left\{\begin{aligned} &\left\{1 + (n-1)t + \frac{(n-1)n}{2} t^2\right. \\ &\left. + \frac{(n-1)n(n+1)}{1.2.3} t^3 + \frac{(n-1)n(n+1)(n+2)}{1.2.3.4} t^4\right\} \\ &\times \left\{1 + (n+2)t + \frac{(n+2)(n+1)}{2} t^2\right. \\ &\left. + \frac{(n+2)(n+1)n}{1.2.3} t^3 + \frac{(n+2)(n+1)n(n-1)}{1.2.3.4} t^4\right\} \end{aligned}\right\} \\ &= \omega_4 (e^{2t}) \times (n-1)n(n+1)(n+2), \end{aligned}\]
and so in general,
\[\begin{aligned} B_r &= \omega_{2r} e^{2t} \{(n-r+1)(n-r+2) \ldots n \ldots (n+r-1)(n+r)\} \\ &= \frac{(n-r+1)(n-r+2) \ldots (n+r)}{1.2.3 \ldots 2r} 2^{2r}, \end{aligned}\]
and thus
\[\begin{aligned} \cos (2n+1)x &= \cos x \left\{1 - \frac{n(n+1)}{2} (2 \sin x)^2\right. \\ &\left. + \frac{(n-1)n(n+1)(n+2)}{1.2.3.4} (2 \sin x)^4 \ldots \text{ \&c.}\right\}. \end{aligned}\]

We might in like manner, and by precisely the same process, obtain the expressions for \(\cos 2mx\), \(\cos (2m+1)x\) in terms of \(\cos x\), and of \(\sin 2mx\), \(\sin (2m+1)x\) in terms of \(\sin x\) or of \(\cos x\), but these results may, of course, be most readily found by means of obvious processes of differentiation in respect to the arc and by substitution of the complement for the arc itself in the results already obtained.

It may be worth while to show here how the same elementary theorem as we have employed above, furnishes, \emph{uno ictu}, another important formula connected with multiple arcs:
\[\left(\frac{d}{dx}\right)^{n-1} (1-x^2)^{\frac{2n-1}{2}} = \left(\frac{d}{dx}\right)^{n-1} \left\{(1+x)^{\frac{2n-1}{2}} (1-x)^{\frac{2n-1}{2}}\right\},\]
by Leibnitz's Theorem,
\[\begin{aligned} &= \frac{2n-1}{2} . \frac{2n-3}{2} \ldots \frac{3}{2} \surd(1-x^2) (1-x)^{n-1} \\ &- (n-1) \times \frac{2n-1}{2} . \frac{2n-3}{2} \ldots \frac{5}{2} \times \frac{2n-1}{2} \surd(1-x^2) (1-x)^{n-2} (1+x) \\ &+ (n-1) \frac{n-2}{2} \times \frac{2n-1}{2} . \frac{2n-3}{2} \ldots \frac{7}{2} \\ &\times \frac{2n-1}{2} . \frac{2n-3}{2} \surd(1-x^2) (1-x)^{n-3} (1+x)^2 \mp \text{\&c.} \end{aligned}\]
\NFolio{S2}{297}\[\begin{aligned} &= \frac{1.3.5 \ldots (2n-1)}{2^{n-1}} \surd(1-x^2) \\ &\times \{(1-x)^{n-1} - A_1 (1-x)^{n-2} (1+x) + A_2 (1-x)^{n-3} (1+x)^2 \mp \text{\&c.}\}, \end{aligned}\]
where
\[\begin{aligned} A_r &= \frac{2n-1}{2} . \frac{2n-3}{2} \ldots \frac{2n-(2r-1)}{2} \\ &\times \frac{(n-1)(n-2) \ldots (n-r)}{1.2 \ldots r} \\ &\times \frac{2}{3} . \frac{2}{5} \ldots \frac{2}{2r+1} \\ &= \frac{(2n-1)(2n-2)(2n-3)(2n-4) \ldots \{2n-(2r-1)\}}{2.3.4.5 \ldots (2r+1)}\Sic{266} \\ &= \frac{1}{2n} \left[\frac{2n(2n-1) \ldots (2n-2r)}{1.2 \ldots (2r+1)}\right]. \end{aligned}\]

Hence, making \(x = \cos 2\phi\),
\[\begin{aligned} \left(\frac{d}{dx}\right)^{n-1} (1-x^2)^{\frac{2n-1}{2}} &= \frac{1.3.5 \ldots (2n-1)}{n} \\ &\times \left\{2n (\sin \phi)^{2n-1} \cos \phi - \frac{2n(2n-1)(2n-2)}{1.2.3} (\sin \phi)^{2n-3} (\cos \phi)^3 \pm \text{\&c.}\right\} \\ &= \frac{1.3.5 \ldots (2n-1)}{n} . \frac{\{\sin \phi + \surd(-1) \cos \phi\}^{2n} - \{\sin \phi - \surd(-1) \cos \phi\}^{2n}}{2 \surd(-1)} \\ &= (-)^{n-1} \frac{1.3.5 \ldots (2n-1)}{n} \sin 2n\phi \\ &= (-)^{n-1} \frac{1.3.5 \ldots (2n-1)}{n} \sin \{n \sin^{-1} \surd(1-x^2)\}, \end{aligned}\]
or if we please to pass to the more general form by a linear transformation,
\[\begin{aligned} &\left(\frac{d}{dx}\right)^{n-1} (A + 2Bx - Cx^2)^{\frac{2n-1}{2}} \\ &= (-)^{n-1} \frac{1.3.5 \ldots (2n-1)}{n} C^{\frac{2n-3}{2}} \surd(AC + B^2) \sin n \sin^{-1} \surd\left(\frac{A + 2Bx - Cx^2}{A + \frac{B^2}{C}}\right). \end{aligned}\]

\UnitStart{52}{PAPER 52}{52. Note on Certain Definite Integrals}
\NFolio{S2}{298}\PaperTitle{Note on Certain Definite Integrals}
\SourceLine{\emph{Quarterly Journal of Mathematics}, \textsc{iv}. (1861), pp. 319--324.}
\textsc{In} the \emph{Institutiones Calculi Integralis}, Euler has investigated the value of the definite integral \(\int_1^0 \frac{\log x dx}{\surd(1-x^2)}\), and his mode of statement seems to imply that the result, as well as the demonstration, was his own. How this may be, in fact, I do not pretend to know: in the \emph{Philosophical Magazine} of December, 1860, I have (under another notation) investigated the values of
\[\int_1^0 \frac{\log x dx}{\surd(1-x^2)(1-c^2x^2)} \text{ and } \int_1^0 \frac{\log \{1 + \surd(1-c^2x^2)\}}{\surd\{(1-x^2)(1-c^2x^2)\}} dx,\]
and shown them to be equal, but of course with contrary signs, and the former to be expressed by \(\frac{1}{2} \log c F(c) + \frac{1}{4} \pi F(b)\). The relation of which (in regard to the form of the functions of which it is composed) to the integral of its differential without \(\log x\) in the numerator is so strikingly analogous to the relation of Euler's more simple integral (namely, \(\frac{1}{2} \pi \log 2\)) to \(\int_1^0 dx \frac{1}{\surd(1-x^2)}\) as to suggest the existence of some general theorem in which both these results are comprised.

In proving the equality of the two definite integrals in question, a third integral of different form from either came to light. In fact, it is shown in the paper referred to, that
\[\begin{aligned} &\frac{\log \{1 + \surd(1-t)\}}{\surd(1-t)} \\ &= \frac{2}{\pi} \int_{\frac{1}{2}\pi}^0 d\phi \{\log (\cos \phi) + (\cos \phi)^2 \log (\cos \phi) t + (\cos \phi)^4 \log (\cos \phi) t^2 + \text{etc.}\}, \end{aligned}\]
with a tacit supposition that \(t\) is contained within the limits (both \emph{inclusive}) \(+1\) and \(-1\), within which limits the series which expresses \(\frac{\log \{1 + \surd(1-t)\}}{\surd(1-t)}\) in powers of \(t\) remains convergent.

\NFolio{S2}{299}If now we make \(1 - t = c^2\), and write \(\theta\) in place of \(\phi\), we have
\[\int_{\frac{1}{2}\pi}^0 \frac{\log \cos \theta d\theta}{1 - t (\cos \theta)^2} = \int_{\frac{1}{2}\pi}^0 \frac{\log \cos \theta d\theta}{(\sin \theta)^2 + c^2 (\cos \theta)^2} = \frac{\pi}{2} \frac{\log (1+c)}{c},\]
with the restriction that \(c\) must be positive.

The limits of convergency imply furthermore (as far as the demonstration given is concerned) that \(c^2\) should not be greater than 2, but since neither side of the equation passes through \emph{a critical} phase in any sense (that is, as regards either themselves or their successive differentials) for this, or indeed for any positive value of \(c\), it seems to follow that the equation must continue good from \(c = 0\) to \(c = \infty\), and that the limitation which the cessation of the convergency of the intermediary series might have required to be placed upon the subsistence of the equation may in effect be disregarded. Perhaps also it would be desirable to inquire whether the equality may not continue to subsist for imaginary values of \(c\) with a positive real part.

Knowing the value of \(\frac{2}{\pi} \int_{\frac{1}{2}\pi}^0 \frac{d\theta \log \cos \theta}{\{(\sin \theta)^2 + c^2 (\cos \theta)^2\}^i}\), namely, \(\frac{\log (1+c)}{c}\) when \(i = 1\), we may obviously obtain an expression involving only logarithms and algebraical quantities for all integer values of \(i\); indeed, calling the above integral \(u_i\), we easily obtain the formula of reduction,
\[u_{i+1} - u_i = -\frac{1-c^2}{2ic} \frac{d}{dc} u_i,\]
from which it may readily be shown that \(u_i\) will be of the form
\[\left(\frac{A_1}{c} + \frac{A_2}{c^3} + \ldots + \frac{A_i}{c^{2i-1}}\right) \log (1+c) + \frac{B_1}{c} + \frac{B_2}{c^2} + \frac{B_3}{c^3} + \ldots + \frac{B_{2i-2}}{c^{2i-2}},\]
where the two sets of numerators are \emph{constant}, the law of which it may be desirable at some future time to investigate. It should be noticed that although \((1+c)\) appears in the denominator of \(\frac{du_i}{dc}\), it does not make its appearance in \(u_i\) by reason of the numerator \(1 - c^2\) in the expression for \(\Delta u_i\).

The series expressing \(\frac{\log \{1 + \surd(1-t)\}}{\surd(1-t)}\) from which the value of \(u_1\) has been derived, is the following:
\[\begin{aligned} \frac{\log \{1 + \surd(1-t)\}}{\surd(1-t)} &= \log 2 \left(1 + \frac{1}{2} t + \frac{1.3}{2.4} t^2 + \frac{1.3.5}{2.4.6} t^3 + \text{\&c.}\right) \\ &- \left\{\frac{1}{1.2} \frac{1}{2} t + \left(\frac{1}{1.2} + \frac{1}{3.4}\right) \frac{1.3}{2.4} t^2\right. \\ &\left. + \left(\frac{1}{1.2} + \frac{1}{3.4} + \frac{1}{5.6}\right) \frac{1.3.5}{2.4.6} t^3 + \text{\&c.}\right\}, \end{aligned}\] \NFolio{S2}{300}(see \emph{Philosophical Magazine}, December, 1860, p. 530, where \(t^2\) is used in place of \(t\)) but since
\[\frac{d}{dt} \log \{1 + \surd(1-t)\} = -\frac{1}{2 \surd(1-t)} \frac{1 - \surd(1-t)}{t} = \frac{1}{2t} - \frac{1}{2t \surd(1-t)},\]
and consequently
\[\log \{1 + \surd(1-t)\} = \log 2 - \frac{1}{2^2} t - \frac{1.3}{2.4^2} t^2 - \frac{1.3.5}{2.4.6^2} t^3 - \text{\&c.},\]
the more natural (as the more obvious) mode of deducing the coefficients of the powers of \(t\) in the expansion of \(\frac{\log \{1 + \surd(1-t)\}}{\surd(1-t)}\), would \emph{seem} to be to multiply the series written above by the series
\[1 + \frac{1}{2} t + \frac{1.3}{2.4} t^2 + \frac{1.3.5}{2.4.6} t^3 + \text{\&c.}\]

This method of proceeding would however in fact have left obscure the true nature of those coefficients. Let us perform the multiplication indicated; we shall then obtain, by comparison with the expansion already obtained, the following very far from obvious, indeed very unlikely to be suspected identity, which it is desirable to put on record: namely,
\[\begin{aligned} &\frac{1}{2} . \frac{1}{2} \frac{1.3.5 \ldots (2i-3)}{2.4.6 \ldots (2i-2)} + \frac{1}{4} . \frac{1.3}{2.4} \frac{1.3.5 \ldots (2i-5)}{2.4.6 \ldots (2i-4)} + \ldots \\ &+ \frac{1}{2i-2}\Sic{267} \frac{1.3.5 \ldots (2i-3)}{2.4.6 \ldots (2i-2)} + \frac{1}{2i} \frac{1.3.5 \ldots (2i-1)}{2.4.6 \ldots 2i} \\ &= \frac{1.3.5 \ldots (2i-1)}{2.4.6 \ldots 2i} \left\{\frac{1}{1.2} + \frac{1}{3.4} + \ldots + \frac{1}{(2i-1) 2i}\right\}. \end{aligned}\]

Thus, for example, if \(i = 4\),
\[\begin{aligned} &\frac{1}{2^2} \frac{1.3.5}{2.4.6} + \frac{1.3}{2.4^2} \frac{1.3}{2.4} + \frac{1.3.5}{2.4.6^2} \frac{1}{2} + \frac{1.3.5.7}{2.4.6.8^2} \\ &= \frac{1.3.5.7}{2.4.6.8} \left(\frac{1}{1.2} + \frac{1}{3.4} + \frac{1}{5.6} + \frac{1}{7.8}\right). \end{aligned}\]
The expansion above referred to leads to the value of \(u_1\) through the intervention of the equality
\[\frac{2}{\pi} \int_{\frac{1}{2}\pi}^0 \log (\cos \theta) (\cos \theta)^{2n} d\theta = \frac{1.3.5 \ldots (2n-1)}{2.4.6 \ldots 2n} \sum_{k=\infty}^{k=1} \frac{1}{(2n+2k-1)(2n+2k)},\]
established in the paper referred to: and it is not uninteresting to notice that the above equality enables us to determine the value of the integral on the left-hand side of the equation in a series of descending powers of \(n\), from \NFolio{S2}{301}which doubtless many new conclusions may be deduced. The first term in this descending series being \(\frac{1}{4n}\), we are enabled to fix the degree of the integral, when \(n\) becomes infinite, for in that case
\[\frac{1.3.5 \ldots (2n-1)}{2.4.6 \ldots 2n} = \surd\left(\frac{2}{\pi} . \frac{1}{2n}\right) = \frac{1}{\surd(\pi n)},\]
so that for \(n = \infty\),
\[\int_{\frac{1}{2}\pi}^0 (\cos \theta)^{2n} \log \cos \theta d\theta = \frac{\pi}{2} \frac{1}{\surd(\pi n)} . \frac{1}{4n} = \frac{\surd(\pi)}{(2n^{\frac{1}{2}})^3}.\]

The consideration of the expansion above referred to, namely, of
\[\frac{1}{m+1} - \frac{1}{m+2} + \frac{1}{m+3} + \text{\&c.}\]
in a series of descending powers of \(\frac{1}{m}\Sic{268}\), or which is the same thing, of
\[\frac{\mu}{\mu+1} - \frac{\mu}{2\mu+1} + \frac{\mu}{3\mu+1},\]
in a series of ascending powers of \(\mu\), suggests an observation which may appear to amount to a mere futile distinction, but which, closely examined, will be found to have a real signification and importance.

The above series being obtained by means of the equivalence \(\Sigma = e^{\frac{d}{dx}} - 1\Sic{269}\) will readily be seen to import Bernoulli's numbers in such a manner into the development that the latter would commonly be said (like all the series of the same class) to be absolutely divergent, incapable, that is to say, of constituting an arithmetical equivalent to its generatrix for any value whatever of the variable \(\mu\). The distinction I would draw would be to say not that the circle of convergence of \(\mu\) ceases to exist, but that it becomes indefinitely small, or which is the same thing, the \emph{corona} of convergence for the series treated as a function of \(m\), has its inner radius indefinitely large: so that for \(\mu = 0\) or \(m = \infty\), we may reason, and reason with perfect safety, upon the equality between the generating function and the series as subsisting in an arithmetical sense as regards not only \(\mu\) or \(m\), but all successive powers of the same. [I mean that supposing
\[\phi\mu = a_0 + a_1 \mu + a_2 \mu^2 + \ldots,\]
we may affirm not only the equality
\[\phi\mu - a_0 = 0,\]
but also
\[\phi\mu - a_0 = 0, \quad (\phi\mu - a_0) \div \mu = a_1, \quad (\phi\mu - a_0 - a_1 \mu) \div \mu^2 = a_2,\]
and so on when \(\mu = 0\).]

\NFolio{S2}{302}This fact of the character of arithmetical equivalence within certain limits not absolutely departing even in the case of series considered irreclaimably divergent, may, I think, serve to account, \emph{à priori}, for the phenomenon of many conclusions being capable of being truthfully drawn from reasonings upon them in which they are treated as though they were in an ordinary sense convergent, because, in fact, part of the attributes of ordinary convergency (all such indeed as are not nullified by the radius of convergency becoming infinitely small) must continue to adhere to such series.

The expansion for
\[\frac{1}{2n+1} - \frac{1}{2n+2} + \frac{1}{2n+3} \text{ \&c.},\]
which occurs in the expression for \(\int_{\frac{1}{2}\pi}^0 \log \cos \theta (\cos \theta)^{2n} d\theta\) in a series proceeding according to powers of \(\frac{1}{n}\), may be most readily obtained by means of the differences of zero, as follows: calling \(2n = x\), we have
\[\begin{aligned} &\frac{1}{x+1} - \frac{1}{x+2} + \frac{1}{x+3} - \frac{1}{x+4} + \text{\&c.} \\ &= \{(1+\Delta) - (1+\Delta)^2 + (1+\Delta)^3 \ldots\} \frac{1}{x+0} \\ &= \frac{1+\Delta}{2+\Delta} \left(\frac{1}{x} - \frac{1}{x^2} 0 + \frac{1}{x^3} 0^2 \pm \text{\&c.}\right) \\ &= \frac{1}{x} - \frac{1}{2+\Delta} \left(\frac{1}{x} - \frac{1}{x^2} 0 + \frac{1}{x^3} 0^2 \pm \text{\&c.}\right), \end{aligned}\]
so that the first term will be \(\frac{1}{2x}\) or \(\frac{1}{4n}\). This might also be shown in a strictly arithmetical method as follows: let
\[s = \frac{1}{(x+1)(x+2)} + \frac{1}{(x+3)(x+4)} + \ldots \text{ \emph{ad inf.} } = s_1 + s_2 + s_3 + \ldots,\]
where
\[\begin{aligned} s_1 &= \frac{1}{(x+1)(x+2)} + \frac{1}{(x+3)(x+4)} + \ldots + \frac{1}{(\epsilon x - 1) \epsilon x}, \\ s_2 &= \frac{1}{(\epsilon x + 1)(\epsilon x + 2)} + \frac{1}{(\epsilon x + 3)(\epsilon x + 4)} + \ldots + \frac{1}{(\epsilon^2 x - 1) \epsilon^2 x}, \\ s_3 &= \frac{1}{(\epsilon^2 x + 1)(\epsilon^2 x + 2)} + \frac{1}{(\epsilon^2 x + 3)(\epsilon^2 x + 4)} + \ldots + \frac{1}{(\epsilon^3 x - 1) \epsilon^3 x}, \\ \text{\&c.} &= \text{\&c.}, \end{aligned}\] \NFolio{S2}{303}\(\epsilon\) being any real positive value superior to unity, and \(x\) being infinite. Then, observing that each partial series is a mean between the products of the number of terms in it, by the first and last respectively, we have obviously \(s\) always intermediate to
\[\frac{\epsilon-1}{2x} + \frac{(\epsilon-1)}{2\epsilon x} + \frac{(\epsilon-1)}{2\epsilon^2 x} + \text{\&c.},\]
and
\[\frac{(\epsilon-1)}{2\epsilon x} + \frac{(\epsilon-1)}{2\epsilon^2 x} + \frac{(\epsilon-1)}{2\epsilon^3 x} + \text{\&c.};\]
that is, between \(\frac{\epsilon}{2x}\) and \(\frac{1}{2x}\), and consequently, is equal to \(\frac{1}{2x}\), as before.

\UnitStart{53}{PAPER 53}{53. On the Involution of Axes of Rotation}
\NFolio{S2}{304}\PaperTitle{On the Involution of Axes of Rotation}
\SourceLine{\emph{Manchester British Association Report} (1861), p. 12.}
\textsc{After} a brief statement as to the most general mode of representing the displacement of a rigid body in space by means of angular rotations about six distinct axes fixed in position, it was shown that under peculiar conditions the six axes would become insufficient, being, in fact, equivalent to a smaller number, in which case they would be said to form a system in involution. Various constructions for representing such and similar systems were stated, and the remarkable conclusion presented, that the necessary and sufficient condition for three, four, five, or six lines being thus mutually, as it were, implicated and involved, consists in their lying in ruled surfaces of the first, second, third, and fourth orders respectively. The theory of involution originated with Prof. Möbius, by whom, however, it had been left in an imperfect condition. The author referred for further information on the subject to some recent notes by himself in the \emph{Comptes Rendus} of the Academy of Sciences of Paris, and to certain masterly geometrical investigations of M. Chasles and Mr Cayley, to which these had given rise.

\UnitStart{54}{PAPER 54}{54. Addition to the Proof of Lagrange's Theorem on the Minima of a Linear Function, with Integer Coefficients, of an Irrational Quantity, Given at the Previous Meeting}
\NFolio{S2}{305}\PaperTitle{Addition to the Proof of Lagrange's Theorem on the Minima of a Linear Function, with Integer Coefficients, of an Irrational Quantity, Given at the Previous Meeting}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{liv}. (1862), pp. 53--55.}
One may fairly object to the form I gave the theorem just cited, in that I took as the \emph{criterion} for the convergents \(\frac{p}{q}\) of the irrational quantity \(\nu\) the condition that the value of \(p - q\nu\) remain smaller than any value obtained by decreasing either \(p\), or \(q\), or \(p\) and \(q\) at the same time in this function, whereas Lagrange's \emph{criterion} considers only the effect of simultaneously substituting numbers less than \(p\) and \(q\). We can remedy this drawback and at the same time simplify the proof of the theorem in question by extending a little further the conclusion called A in the previous note.

In equation (3), that is,
\[D\Delta' = (-1)^i (\theta - s\theta + r - ks),\]
if we put
\[s = l + 1, \quad r = ks + 1 = kl + k + 1\]
(so that \(p - \lambda\), \(q - \mu\) become \(-p'\), \(-q'\) at the same time), we shall have
\[s\theta = (1 + l) \theta \begin{aligned} &> 1 \\ &< 1 + \theta \end{aligned} \text{ and } \theta - s\theta + (r - ks) \begin{aligned} &< \theta \\ &> 0 \end{aligned};\]
thus \(\Delta'^2 < \Delta^2\), that is, the minima \(p - q\nu\), \(p' - q'\nu\), etc., keep decreasing; but if, with \(s\) still equal to \(l + 1\), \(r\) is not taken equal to \(ks + 1\), both \(\lambda\) and \(\mu\) will exceed \(p + p'\), \(q + q'\), respectively. Such, then, is the effect of the conditions that characterize the system \(p\), \(q\): if it is to be possible for \(\Delta'^2\) to be less than \(\Delta^2\), \((p - \lambda)^2\) cannot become \(p'^2\) without \((q - \mu)^2\) becoming \(q'^2\) at the same time, and conversely.

\NFolio{S2}{306}Consequently we can replace that conclusion A with the following statement, that is, \(\frac{p}{q}\) \emph{being any convergent of \(\nu\), \(p - q\nu\) will increase if we substitute for \(p\) any number less than \(p'\) or for \(q\) any number less than \(q'\), provided we do not substitute \(p'\) for \(p\) and \(q'\) for \(q\) at the same time.}

With this statement, we can dispense altogether with conclusion B. The proof that Lagrange's condition is necessary follows from it, and with room to spare: it leaps to the eye. As for sufficiency, or the \emph{criterion}, we need only note that if \(\frac{a}{b}\) is not a convergent of \(\nu\), we can take
\[a > p_e, \quad a \Elt p_{e+1}; \quad b > q_i, \quad b \Elt q_{i+1},\]
and then
\[p_e - q_e \nu \text{ and } p_i - q_i \nu\]
will both be \(< a - b\nu\). Moreover, we shall have
\[p_e < a \text{ and } q_e < b,\]
or
\[p_i < a \text{ and } q_i < b\FnM{en215}\]\FnT{en215}{It hardly needs saying that there is nothing to prevent \(e\) from being equal to \(i\); but in that case, since we cannot have \(a = p_{e+1}\), \(b = q_{e+1}\) at the same time, the conclusion of the text still holds.}; thus in every case \(a - b\nu\) will decrease when we decrease \(a\) and \(b\) simultaneously in a suitable way, which establishes the point of difference in the \emph{criterion} we have been discussing.

\UnitStart{55}{PAPER 55}{55. On the Solution of the Linear Equation of Finite Differences in its Most General Form}
\NFolio{S2}{307}\PaperTitle{On the Solution of the Linear Equation of Finite Differences in its Most General Form}
\SourceLine{\emph{Cambridge British Association Report} (1862), p. 188.}
\textsc{The} author exhibited (and illustrated with examples) a simple and readily applied method of obtaining the general term of, and consequently the complete, solution of an equation of finite differences with any number of independent variables, a question which, although touched upon by Libri and laboriously investigated by Binet, had hitherto, to the best of his knowledge, remained unsolved even in the case of an equation with but one independent variable with non-constant coefficients; when the coefficients are supposed constant, the well-known solution flows as an immediate corollary from the author's general form. Essentially the method depends upon the adoption of a natural principle of notation for the given coefficients, according to which each coefficient is to be denoted by a \emph{twofold} group of indices, the number of the double indices in a group being equal to the number of independent variables in the given equation. Thus, supposing \(u_{m, n, p} \ldots\) to be expressible, by means of the given general equation, as a sum of \(u\)'s with inferior indices, the coefficient of \(u_{\mu, \nu, \pi} \ldots\) in that sum must be denoted by the double index group
\[\begin{bmatrix} m, & n, & p & \ldots \\ \mu, & \nu, & \pi & \ldots \end{bmatrix}.\]
The process for obtaining the general term in \(u_{x, y, z} \ldots\) is then shown to be reducible virtually to the problem of effecting the simultaneous \emph{decomposition} of the integer variables \(x\), \(y\), \(z \ldots\) into \emph{parts} in every possible manner and order of relative arrangement, the magnitudes of such parts being limited by the degree or degrees of the given equation in respect of these variables. The collective value of the terms thus obtained constituting the complete solution may be termed, in the author's nomenclature, a hyper-cumulant, whose properties and their applications remain to be studied, as those of the elementary kinds of common cumulants have been, to a considerable extent, in the ordinary theory of continued fractions. The first stage in the process of constructing the terms of a general cumulant or general hyper-cumulant is almost identical with that of finding the coefficients in the expansion of a power of a polynomial function of one or several variables, differing from it indeed only in the circumstance that permutations which lead to repetitions in the latter case, represent distinct values in the former.

\UnitStart{56}{PAPER 56}{56. On a New Class of Differential Equations and Equations in Finite Differences of an Integrable Form}
\NFolio{S2}{308}\PaperTitle{On a New Class of Differential Equations and Equations in Finite Differences of an Integrable Form}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{liv}. (1862), pp. 129--132.}
Let us begin with the case of finite differences. Let \(\Delta_x\) denote the determinant
\[\begin{vmatrix} u_x, & u_{x+1}, & u_{x+2} & \ldots & u_{x+i-1} \\ u_{x+1}, & u_{x+2}, & u_{x+3} & \ldots & u_{x+i} \\ u_{x+2}, & u_{x+3}, & u_{x+4} & \ldots & u_{x+i+1} \\ \hdotsfor{5} \\ \hdotsfor{5} \\ u_{x+i-1}, & u_{x+i}, & u_{x+i+1} & \ldots & u_{x+2i-2} \end{vmatrix},\]
and consider the equation
\[\Delta_x = C, \ldots; \tag{1}\]
this is, in fact, just as general as if we wrote \(\Delta_x = C\gamma^x\).

I say that equation (1) can be satisfied by the same integral that satisfies the equation
\[u_x - p_1 u_{x+1} + p_2 u_{x+2} \ldots (-1)^{i-1} p_{i-1} u_{x+i-1} + (-1)^i u_{x+i} = 0, \tag{2}\]
where \(p_1\), \(p_2\), \(\ldots\), \(p_{i-1}\) are constants. For if the latter equation holds, we can replace
\[u_x, u_{x+1} \ldots u_{x+i-1}\]
in the first row of the determinant by the quantities
\[(-1)^{i-1} u_{x+i}, (-1)^{i-1} u_{x+i+1} \ldots (-1)^{i-1} u_{x+2i-1},\]
without changing the \emph{value} of the determinant.

So we see at once that \(\Delta_x\) becomes equal to \(\Delta_{x+1}\), that is, \(\Delta_x\) will be constant; hence the integral of \(\Delta_x = C\) will be
\[u_x = a_1 \alpha_1^x + a_2 \alpha_2^x + \ldots + a_i \alpha_i^x, \tag{3}\]
\NFolio{S2}{309}with the condition \(\alpha_1 \alpha_2 \ldots \alpha_i = 1\). This condition follows from the form of the last coefficient, \((-1)^i\), in equation (2); there is also another condition, because of the particular value that must be assigned to the constant \(C\) in the given equation.

To find this last condition, we may take the \(a\)'s and the \(\alpha\)'s as given and \(C\) as a function of these quantities. Now if any one of the \(a\)'s is set to zero, the degree of equation (2) drops by one, that is, the \(i\) functions \(u_x\), \(u_{x+1}\), \(\ldots\), \(u_{x+i-1}\) will be connected by a linear equation, and consequently the determinant \(\Delta_x\) will vanish. Thus \(C\) contains the product \(a_1 a_2 \ldots a_i\) as a factor. But by taking \(x = 0\) we also find that \(C\) is equal to the determinant with \(i\) rows
\[\begin{vmatrix} \Sigma a, & \Sigma a\alpha & \ldots & \Sigma a\alpha^{i-1} \\ \Sigma a\alpha, & \Sigma a\alpha^2 & \ldots & \Sigma a\alpha^i \\ \hdotsfor{4} \\ \hdotsfor{4} \\ \Sigma a\alpha^{i-1}, & \Sigma a\alpha^i & \ldots & \Sigma a\alpha^{2i-2} \end{vmatrix},\]
which is of degree \(i\) in the quantities \(a\).

Thus
\[C = a_1 a_2 \ldots a_i F(\alpha_1, \alpha_2 \ldots \alpha_i).\]

To find \(F\), we need only suppose that
\[a_1 = a_2 = \ldots = a_i = 1,\]
and a well-known theorem gives at once
\[F = (\alpha_1 - \alpha_2)^2 (\alpha_1 - \alpha_3)^2 (\alpha_2 - \alpha_3)^2 \ldots (\alpha_{i-1} - \alpha_i)^2.\]

Finally, then, for the complete integral of equation (1), which is of order \((2i-2)\), we will have the system of equations
\[\left.\begin{aligned} &u_x = a_1 \alpha_1^x + a_2 \alpha_2^x + \ldots + a_i \alpha_i^x, \\ \text{with the conditions } &\alpha_1 \alpha_2 \ldots \alpha_i = 1, \\ &a_1 a_2 \ldots a_i [(\alpha_1 - \alpha_2)^2 \ldots (\alpha_{i-1} - \alpha_i)^2] = C, \end{aligned}\right\} \tag{4}\]
a system that contains \((2i-2)\) constants, just the number we should have.

The same method can be applied to a much more general system of equations. For if we denote by \(P_1\), \(P_2\), \(\ldots\), \(P_{i-1}\) the algebraic functions of \(u_x\), \(u_{x+1}\), \(\ldots\), \(u_{x+2i-2}\) that satisfy the system of \((i-1)\) simultaneous equations
\[\begin{array}{llllll} u_x & - P_1 u_{x+1} & + P_2 u_{x+2} \ldots & - (-1)^i P_{i-1} u_{x+i-1} & + (-1)^i u_{x+i} & = 0, \\ u_{x+1} & - P_1 u_{x+2} & + P_2 u_{x+3} \ldots & - (-1)^i P_{i-1} u_{x+i} & + (-1)^i u_{x+i+1} & = 0, \\ \hdotsfor{6} \\ \hdotsfor{6} \\ u_{x+i-2} & - P_1 u_{x+i-1} & + P_2 u_{x+i} \ldots & - (-1)^i P_{i-1} u_{x+2i-3} & + (-1)^i u_{x+2i-2} & = 0, \end{array}\]
\NFolio{S2}{310}and if, retaining the same value for \(\Delta_x\) as in equation (1), we write
\[\Delta_x + \phi(P_1, P_2, \ldots, P_{i-1}) = 0, \tag{5}\]
it is obvious that if we set
\[u_x - p_1 u_{x+1} + p_2 u_{x+2} \ldots - (-1)^i p_{i-1} u_{x+i-1} + (-1)^i u_{x+i} = 0,\]
then \(\Delta_x\) will be equal to \(\Delta_{x+1}\) and \(\phi\) will always be constant, for we will have
\[P_1 = p_1, P_2 = p_2, \ldots, P_{i-1} = p_{i-1}.\]

Thus equation (5) will be satisfied by the integral
\[\left.\begin{aligned} &u_x = a_1 \alpha_1^x + a_2 \alpha_2^x + \ldots + a_i \alpha_i^x, \\ \text{with the conditions } &\alpha_1 \alpha_2 \ldots \alpha_i = 1, \\ &(a_1 a_2 \ldots a_i) \{(\alpha_1 - \alpha_2)^2 (\alpha_1 - \alpha_3)^2 (\alpha_2 - \alpha_3)^2 \ldots (\alpha_{i-1} - \alpha_i)^2\} \\ &+ \phi(\Sigma \alpha_1, \Sigma \alpha_1 \alpha_2, \ldots, \Sigma \alpha_1 \ldots \alpha_{i-1}) = 0. \end{aligned}\right\} \tag{6}\]

Let us pass to the analogous form of differential equations. Taking \(y\) to be a function of \(x\), I will write \(\frac{d^i y}{dx^i} = y_i\), and will denote by \(D_x^i y\) the determinant
\[\begin{vmatrix} y, & y_1, & y_2 & \ldots & y_{i-1} \\ y_1, & y_2, & y_3 & \ldots & y_i \\ \hdotsfor{5} \\ \hdotsfor{5} \\ y_{i-1}, & y_i, & y_{i+1} & \ldots & y_{2i-2} \end{vmatrix}.\]

Let us first consider the equation
\[D_x^i y = C. \tag{7}\]
Without going to the trouble of passing by the usual methods from finite differences to infinitesimal differences, we need only compare the value of \(\frac{u_{x+1}}{u_x}\) when \(u_x = \alpha^x\) with that of \(\frac{d_x y}{y}\) when \(y = e^{\alpha x}\) to infer at once, from the form of the integral of (1), that of equation (7), which will obviously be
\[\left.\begin{aligned} &y = a_1 e^{\alpha_1 x} + a_2 e^{\alpha_2 x} + \ldots + a_i e^{\alpha_i x} \\ \text{with the conditions } &\alpha_1 + \alpha_2 + \ldots + \alpha_i = 0, \\ &a_1 a_2 \ldots a_i (\alpha_1 - \alpha_2)^2 (\alpha_1 - \alpha_3)^2 (\alpha_2 - \alpha_3)^2 \ldots (\alpha_{i-1} - \alpha_i)^2 = C. \end{aligned}\right\} \tag{8}\]

Before considering some very interesting modifications of this equation, it will be useful to establish an elementary theorem on how the successive forms \(D_x^i y\) are related to one another.

\NFolio{S2}{311}To fix our ideas, let us for the moment confine ourselves to the determinant
\[\begin{vmatrix} y, & y_1, & y_2, & y_3 \\ y_1, & y_2, & y_3, & y_4 \\ y_2, & y_3, & y_4, & y_5 \\ y_3, & y_4, & y_5, & y_6 \end{vmatrix},\]
that is, \(D_x^4 y\), and the \emph{minor} determinants it contains.

Let
\[D_x^3 y = \begin{vmatrix} y, & y_1, & y_2 \\ y_1, & y_2, & y_3 \\ y_2, & y_3, & y_4 \end{vmatrix}.\]

Differentiating the quantities in this determinant \emph{row} by \emph{row}, we will form three new determinants, each of which will vanish identically because two rows become equal (term by term), except for the last, which will be
\[\begin{vmatrix} y, & y_1, & y_2 \\ y_1, & y_2, & y_3 \\ y_3, & y_4, & y_5 \end{vmatrix}\]
and will therefore give the value of \(\frac{d}{dx}(D_x^3 y)\).

Similarly, by differentiating this last determinant (\emph{column by column}), we find
\[\begin{vmatrix} y, & y_1, & y_3 \\ y_1, & y_2, & y_4 \\ y_3, & y_4, & y_6 \end{vmatrix}\]
as the value of \(\frac{d^2}{dx^2}(D_x^3 y)\).

Notice that all the entries in the new determinant
\[\begin{vmatrix} D_x^3 y, & \frac{d}{dx}(D_x^3 y) \\ \frac{d}{dx}(D_x^3 y), & \frac{d^2}{dx^2}(D_x^3 y) \end{vmatrix}\]
are minor determinants of \(D_x^4 y\), and by a very well-known theorem we conclude that this compound determinant is equal to the product \(D_x^2 y \times D_x^4 y\), that is,
\[D_x^2 y \times D_x^4 y = D_x^2 (D_x^3 y).\]
\NFolio{S2}{312}In the same way we can establish the general equation relating any three consecutive terms of the series
\[D^1, D^2, D^3, D^4, D^5 \ldots,\]
that is,
\[D_x^{i-1} y \times D_x^{i+1} y = D_x^2 (D_x^i y). \tag{9}\]
With the help of this equation it is easy to integrate a very interesting class of differential equations of the fourth order, among which we may single out the equations
\[D_x^3 y = Cy^3, \quad (D_x^3 y)^2 = C(D_x^2 y)^3,\]
which are only two particular cases of equations that can be integrated by means of inverse elliptic functions.

\UnitStart{57}{PAPER 57}{57. Differential Equations. Addition to a Note on a New Form of Integrable Differential Equations Published in the Compte Rendu of the Previous Meeting}
\NFolio{S2}{313}\PaperTitle{Differential Equations. Addition to a Note on a New Form of Integrable Differential Equations Published in the Compte Rendu of the Previous Meeting}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{liv}. (1862), pp. 170--174.}
If we recall the form of the differential coefficient of \(D_x^i y\) with respect to \(x\) that I gave in the Note mentioned above, it is easy to see that we can arrive by a direct method at the solution of the equation
\[D_x^i y = Le^{\lambda x}, \tag{1}\]
using the auxiliary equation
\[y_i - \lambda y_{i-1} + \mu y_{i-2} + \nu y_{i-3} \ldots + \omega y = 0, \tag{2}\]
where \(\mu\), \(\nu\), \(\ldots\), \(\omega\) are arbitrary constants.

Taking, for example, \(i = 3\), we see that if the equation \(y_3 - \lambda y_2 + \mu y_1 + \nu y = 0\) is satisfied, the determinant
\[\begin{vmatrix} y, & y_1, & y_2 \\ y_1, & y_2, & y_3 \\ y_2, & y_3, & y_4 \end{vmatrix} \text{ will become equal to } \frac{1}{\lambda} \begin{vmatrix} y, & y_1, & y_2 \\ y_1, & y_2, & y_3 \\ y_3, & y_4, & y_5 \end{vmatrix};\]
for in the last row of the first of these determinants we can simply replace \(y_2\), \(y_3\), \(y_4\) by \(\frac{1}{\lambda} y_3\), \(\frac{1}{\lambda} y_4\), \(\frac{1}{\lambda} y_5\), in that order.

Thus \(\frac{d}{dx}(D_x^3 y)\) becomes equal to \(\lambda D_x^3 y\), and the equation \(D_x^3 y = Le^{\lambda x}\) can be satisfied by the integral of equation (2) by suitably determining \NFolio{S2}{314}the relations between the arbitrary constants that occur in it. Similarly, we see that in general the integral of \(D_x^i y = Le^{\lambda x}\) will be
\[y = a_1 e^{\alpha_1 x} + a_2 e^{\alpha_2 x} + \ldots + a_i e^{\alpha_i x}, \tag{3}\]
with the conditions
\[\alpha_1 + \alpha_2 + \ldots + \alpha_i = \lambda \tag{4}\]
and
\[a_1 a_2 \ldots a_i (\alpha_1 - \alpha_2)^2 (\alpha_1 - \alpha_3)^2 \ldots (\alpha_{i-1} - \alpha_i)^2 = L. \tag{5}\]

There is nothing to prevent us from taking any number of the \(\alpha\)'s and making their values differ infinitesimally from one another; we can also, in general, form several distinct groups of this kind. In this way, by an analysis that is easy to reconstruct and with the help of a lemma I will give in a moment, we arrive at special (not to say singular) forms of equation (3), of which the most general type is
\[y = Xe^{\alpha x} + X_1 e^{\alpha_1 x} + \ldots, \tag{6}\]
where
\[\begin{aligned} X &= ax^{n-1} + bx^{n-2} \ldots + l, \\ X_1 &= a_1 x^{n_1-1} + b_1 x^{n_1-2} \ldots + l_1, \\ \hdotsfor{2} \end{aligned},\]
with the following conditions:
\[\Sigma n = i, \tag{7}\]
\[\Sigma \alpha n = \lambda, \tag{8}\]
\[\Gamma n . a^n . \Gamma n_1 . a_1^{n_1} . \Gamma n_2 . a_2^{n_2} \ldots (\alpha - \alpha_1)^{2nn_1} (\alpha - \alpha_2)^{2nn_2} (\alpha_1 - \alpha_2)^{2n_1 n_2} \ldots = L. \tag{9}\]

The total number of these forms (including the general integral) will be the number of unrestricted partitions of the number \(i\); the number of these forms that are to contain just a given number \(2i - 2 - \omega\) of arbitrary constants will be the number of partitions of \(i\) into \(i - \omega\) parts, which, when \(\omega\) does not exceed \(\frac{i}{2}\), is the same as the number of unrestricted partitions of \(\omega\).

The lemma I mentioned, which is used to derive equation (9), is as follows:

If we have a system of \(n\) equations of the form
\[\lambda_1^\omega x_1 + \lambda_2^\omega x_2 + \ldots + \lambda_n^\omega x_n = p_\omega \text{ where } \omega = 0, 1, 2, \ldots, n-1, \tag{10}\]
then, when the \(\lambda\)'s all become infinitesimal, the function
\[(\lambda_1 - \lambda_2)^2 (\lambda_1 - \lambda_3)^2 \ldots (\lambda_{n-1} - \lambda_n)^2 x_1 x_2 \ldots x_n\]
remains finite and will have a limiting value independent of \(p_0\), \(p_1\), \(\ldots\), \(p_{n-2}\), namely
\[(-)^{n \frac{n-1}{2}} p^n{}_{n-1}.\]
\NFolio{S2}{315}I add that the same method is also sufficient to find both the general integral and the special integrals of an equation of a more general form, namely the equation
\[D_x^i y = \phi(P_1, P_2, \ldots, P_{i-1}) e^{\lambda x},\]
where \(\phi\) denotes any given form of function and the \(P\)'s are the algebraic functions of \(y\), \(y_1\), \(y_2\), \(\ldots\), \(y_{2i-2}\) that identically satisfy the \((i-1)\) equations
\[y_{i+\omega-2} P_1 + y_{i+\omega-3} P_2 + \ldots + y_\omega P_{i-1} = \lambda y_{i+\omega-1} - y_{i+\omega}, \tag{11}\]
where
\[\omega = 0, 1, 2, \ldots, i-2.\]

Without dwelling on that, I pass to the more interesting consideration of certain differential equations that can be reduced at once to an integrable form by means of the formula established at the end of the previous Note, that is,
\[D_x^{i-1} y . D_x^{i+1} y = D_x^i y . \left(\frac{d}{dx}\right)^2 D_x^i y - \left(\frac{d}{dx} D_x^i y\right)^2. \tag{12}\]

For brevity, I will use the symbol \(\lambda\) to denote \(\left(\frac{d}{dx}\right)^2 \log\), so that the law by which \(\lambda\) operates on products will be the same as that for log, that is, we will have
\[\lambda(uvw \ldots) = \lambda u + \lambda v + \lambda w + \ldots..\]

I will also use the symbol \(D_i\) for what I previously denoted by \(D_x^i y\); thus, by formula (12), we will have
\[yD_3 = (D_2)^2 \lambda D_2, \quad D_2 = y^2 \lambda y,\]
and hence
\[D_3 = y^3 (\lambda y)^2 \lambda (y^2 \lambda y) = y^3 (\lambda y)^2 (2\lambda y + \lambda^2 y).\]

Thus we see that the solution of the equation \(D_3 = y^3 \phi\left(\frac{D_2}{y^2}\right)\) will depend on that of the equation
\[(\lambda y)^2 (\lambda^2 y + 2\lambda y) = \phi(\lambda y); \tag{13}\]
or again (putting \(\lambda y = u\), which gives \(y = e^{\int\int u dx^2}\)), it can be reduced to the solution of the equation
\[u^2 \left[\frac{d}{dx}\left(\frac{u'}{u}\right) + 2u\right] = \phi u. \tag{14}\]
We see at once that this last equation will have for its integral
\[x = \int \frac{du}{\surd\left\{2u^2 \int du \left(\frac{\phi u}{u^3}\right) - 4u^3\right\}}. \tag{15}\]
\NFolio{S2}{316}Thus we see that if
\[\phi u = A + Bu + Du^3 + Eu^4, \tag{16}\]
\(x\) will become an elliptic function of \(u\), and likewise that if
\[\phi u = \alpha u + \beta u^{\frac{3}{2}} + \delta u^{\frac{5}{2}} + \epsilon u^3, \tag{17}\]
\(x\) will become an elliptic function of \(u^{\frac{1}{2}}\).

Thus the equation
\[D_3 = y^3 \phi\left(\frac{D_2}{y^2}\right) \tag{18}\]
can be integrated by means of elliptic functions whenever either of the assumptions (16), (17) holds. Taking in turn \(\phi u = A\), \(\phi u = A^{\frac{1}{2}} u^{\frac{3}{2}}\), we find two equations that I will single out (although they are only particular cases) for their great simplicity; they are
\[D_3 = Ay^3 \tag{19}\]
and
\[D_3^2 = AD_2^3, \tag{20}\]
where
\[D_2 = yy'' - y'^2 \text{ and } D_3 = yy''y^{\textsc{iv}} - yy'''^2 - y'^2 y^{\textsc{iv}} - y''^3 + 2y'y''y'''.\]
Let us consider equation (19) first; on putting \(\xi = A^{\frac{1}{6}} x\), it takes the form
\[{}'D_3 = y^3 \tag{21}\]
(\({}'D_3\) differs from \(D_3\) only in that \(\xi\) replaces \(x\)). Then by formula (15) we will have \(y = e^{\int\int u dx^2}\);
\[\begin{aligned} \xi + \gamma &= \int \frac{du}{\surd(-1 + \lambda_1 u^2 - 4u^3)} = -\frac{1}{2^{\frac{2}{3}}} \int \frac{dv}{\surd(-1 + \lambda v^2 + v^3)} \\ &= -\frac{1}{2^{\frac{2}{3}}} \int \frac{dv}{\surd\left\{(2c + 4c^2 v + v^2)\left(-\frac{1}{2c} + v\right)\right\}}, \end{aligned}\]
where \(c\) and \(\gamma\) are arbitrary constants. Writing
\[w = 2c^2 + v = 2c^2 - 2^{\frac{2}{3}} u, \quad C = -\surd(4c^4 - 2c), \quad C_1 = 2c^2 + \frac{1}{2c},\]
we find at once (using the substitution \(w = C \cos 2\theta\))
\[\frac{C - 2c^2 + 2^{\frac{2}{3}} u}{2C} = \sin^2 \text{am} \left(2^{-\frac{1}{3}} \surd(C + C_1)(\xi + \gamma), \quad \surd\frac{2C}{C + C_1}\right), \tag{22}\]
which gives
\[\begin{aligned} \log y &= 2^{\frac{1}{3}} C \int\int dx^2 \left[\sin^2 \text{am} \left\{2^{-\frac{1}{3}} \surd\left(\frac{C + C_1}{A^{\frac{1}{3}}}\right)(x + \gamma'), \quad \surd\frac{2C}{C + C_1}\right\}\right] \\ &+ (2c^2 - C) \frac{x^2}{2^{\frac{5}{3}}}. \end{aligned}\]
This equation is the complete integral of the given equation \(D_3 = Ay^3\).

\NFolio{S2}{317}Now let us consider equation (20), that is, \(D_3^2 = AD_2^3\). Formula (15) gives
\[y = e^{\int\int dx^2 u}; \quad x + \gamma = \int \frac{du}{\surd(-4A^{\frac{1}{2}} u^{\frac{3}{2}} + \lambda_1 u^2 - 4u^3)},\]
which, on putting \(u = \frac{1}{v^2}\), becomes
\[x + \gamma = \int \frac{-dv}{\surd(-A^{\frac{1}{2}} v^3 + \lambda v^2 - 1)}. \tag{23}\]
If we take \(A = 1\), the integral in (23) becomes identical with the one found above in determining the value of \(\xi + \gamma\), from which it will be easy to infer the value of \(\log y\), which will contain the reciprocal of a double integral of the square of a linear function of the \(\sin^2 \text{am}\) of a linear function of \(x\); as for the general case in which \(A\) has any value, it reduces to the preceding case on writing \(\xi = A^{\frac{1}{6}} x\).

There are infinitely many other equations of a symmetrical form analogous to that of equations (19) and (20) to which a similar method can be applied, not, it is true, to integrate them completely in general, but at least to lower their degree by 4. It is again the fundamental equation (12) that brings about this reduction.

\UnitStart{58}{PAPER 58}{58. On the Integral of the General Equation in Differences}
\NFolio{S2}{318}\PaperTitle{On the Integral of the General Equation in Differences}
\SourceLine{\emph{Philosophical Magazine}, \textsc{xxiv}. (1862), pp. 436--441.}
\textsc{The} most general form which can be given to a linear equation in differences may easily be seen to be reducible to the following,
\[a_x u_x + b_x u_{x-1} + c_x u_{x-2} + \text{\&c. \emph{ad lib.} } = 0,\]
with the initial conditions
\[u_0 = 1, \quad u_{-e} = 0.\]
Consequently to find \(u_n\), or let us rather say to find
\[(-)^n a_1 a_2 \ldots a_n u_n,\]
is really the problem of finding the value of a determinant belonging to a matrix of \(n^2\) terms, whereof all the places below the diagonal line, with the exception of those in the oblique line immediately under the diagonal, are occupied by zeros, but of which all the other places are or may be occupied by finite quantities. For instance, supposing \(n\) to be 4, such a determinant would be
\[\begin{vmatrix} b_4, & c_4, & d_4, & e_4 \\ a_3, & b_3, & c_3, & d_3 \\ 0, & a_2, & b_2, & c_2 \\ 0, & 0, & a_1, & b_1 \end{vmatrix}\]

Let us for a moment consider more particularly this determinant. If, using double indices to denote each coefficient, we were to write the above according to the usual method of notation as below,
\[\begin{vmatrix} 4.4, & 4.3, & 4.2, & 4.1 \\ 3.4, & 3.3, & 3.2, & 3.1 \\ 0, & 2.3, & 2.2, & 2.1 \\ 0, & 0, & 1.2, & 1.1 \end{vmatrix}\]
the law of formation of the general term would be very far from becoming evident on a cursory inspection; but a slight change, suggested by the very \NFolio{S2}{319}system of equations in which the determinant originates, makes the law at once obvious. Nothing is more natural than that we should use \(r.s\) or \(s.r\), where \(r > s\), to denote the coefficient of \(u_s\) in the equation of which \(r\) is the highest subindex of \(u\); with this modification, the above determinant changes into the following:---
\[\begin{vmatrix} 4.3, & 4.2, & 4.1, & 4.0 \\ 3.3, & 3.2, & 3.1, & 3.0 \\ . & 2.2, & 2.1, & 2.0 \\ . & . & 1.1, & 1.0 \end{vmatrix}\]
(the terms with equal indices appearing not now in the diagonal, but in the oblique line below it). With this notation it becomes apparent (and the \emph{reason} of the rule may be deduced by the most simple reasoning from following the course of the successive substitutions in the system of equations giving rise to the determinant) that to find the general term we must write all the descending series of integers which can be formed, beginning with 4 and ending with zero, namely,
\[\begin{aligned} &43210 \\ &4310 \\ &4210 \\ &4320 \\ &430 \\ &420 \\ &410 \\ &40 \end{aligned}\]
and read them off respectively into products as below:---
\[\begin{aligned} &4.3 \times 3.2 \times 2.1 \times 1.0 \\ &(4.3 \times 3.1 \times 1.0) \times (-2.2) \\ &(4.2 \times 2.1 \times 1.0) \times (-3.3) \\ &(4.3 \times 3.2 \times 2.0) \times (-1.1) \\ &(4.3 \times 3.0) \times (2.2 \times 1.1) \\ &(4.2 \times 2.0) \times (3.3 \times 1.1) \\ &(4.1 \times 1.0) \times (2.2 \times 3.3) \\ &(4.0) \times (1.1\Sic{280} \times 2.2 \times 3.3). \end{aligned}\]

The sum of the above terms is the value of the determinant in question. And so in general, if we define \(u_n\) by means of the equation
\[(n.n) u_n + (n.n-1) u_{n-1} + (n.n-2) u_{n-2} + \ldots = 0;\]
with the initial conditions as above stated, the value of \(u_n\) to a factor \emph{près} will be represented by
\[\Sigma(n, n_1, n_2, \ldots n_\omega, 0),\] \NFolio{S2}{320}where \(n > n_1 > n_2 \ldots > n_\omega\) [\(\omega = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots (n-1)\)] and \((n,\penalty300  n_1,\penalty300  n_2,\penalty300  \ldots n_\omega,\penalty300  0)\) is to be interpreted as meaning
\[M \times n.n_1 \times n_1.n_2 \times \ldots \times n_\omega.0,\]
where to find \(M\) we write the complementary integers
\[m_1, m_2, m_3, \ldots m_{n-\omega+1},\]
which together with \(n_1\), \(n_2\), \(\ldots\) \(n_\omega\) make up the complete tally of all the integers from 1 to \((n-1)\), and then write
\[M = (-)^{n-\omega+1} (m_1.m_1).(m_2.m_2) \ldots (m_{n-\omega+1}.m_{n-\omega+1}).\]

In order to form by an exhaustive process all the descending series above described, we may if we please consider the differences of the terms of any such series, and write
\[\delta = n - n_1, \quad \delta_1 = n_1 - n_2 \ldots \delta_\omega = n_\omega,\]
we have then
\[\delta + \delta_1 + \delta_2 + \ldots + \delta_\omega = n.\]
So that the question is reducible to that of finding all the partitions of \(n\), and of permuting in every possible manner the terms in each such system of partitions; for it is obvious that in general the value of \((n,\penalty300  n_1,\penalty300  n_2,\penalty300  \ldots n_\omega,\penalty300  0)\) depends not only on the magnitudes, but on the order of sequence of \(\delta\), \(\delta_1\), \(\delta_2\), \(\ldots\) \(\delta_\omega\).

If we suppose that the order of the differences is limited, as, for example, that the equation is of the \(i\)th order, then any such coefficient as \(r.s\) is to be considered as zero when \(r \sim s > i\), and consequently the partitions of \(n\) are to be limited to parts none greater than \(i\). Moreover, if in such case the coefficients become constant, so that \(r.s = \phi(r-s)\), it is apparent that the order of the arrangement of \(\delta_1\), \(\delta_2\), \(\ldots\) \(\delta_\omega\) becomes indifferent, and consequently the value of \(u_n\), defined by the equation
\[u_n = (1) u_{n-1} + (2) u_{n-2} + \ldots + (i) u_{n-i},\]
becomes the coefficient of \(t^n\) in \(\frac{1}{1 - (1)t - (2)t^2 \ldots - (i)t^i}\), as is well known.

The above rule may easily be extended to a linear equation in differences with any number of variables. Thus suppose, for greater simplicity, that we write
\[u_{x, y} = \Sigma \begin{pmatrix} x, & x' \\ y, & y' \end{pmatrix} u_{x', y'} \quad \begin{bmatrix} x' = x-1, x-2, \ldots 0 \\ y' = y-1, y-2, \ldots 0 \end{bmatrix},\]
with the initial conditions \(u_{0, 0} = 1\), \(u_{e, f} = 0\) wherever one or both of \(e\), \(f\) are negative units; then to find the value of \(u_{m, n}\) we must form all the possible descending series \(\begin{bmatrix} m,\penalty300  & m_1,\penalty300  & m_2,\penalty300  & \ldots & m_\omega,\penalty300  & 0 \\ n,\penalty300  & n_1,\penalty300  & n_2,\penalty300  & \ldots & n_\omega,\penalty300  & 0 \end{bmatrix}\), subject only to the law that there \NFolio{S2}{321}is a descent either from \(m_i\) to \(m_{i+1}\), or from \(n_i\) to \(n_{i+1}\), or at one and the same time from \(m_i\) to \(m_{i+1}\) and from \(n_i\) to \(n_{i+1}\). The value of \(u_{m, n}\) then becomes
\[\Sigma \begin{pmatrix} m, & m_1, & m_2, & \ldots & m_\omega, & 0 \\ n, & n_1, & n_2, & \ldots & n_\omega, & 0 \end{pmatrix},\]
with the understanding that the term within the parenthesis is to be read as meaning
\[\begin{pmatrix} m, & m_1 \\ n, & n_1 \end{pmatrix} \times \begin{pmatrix} m_1, & m_2 \\ n_1, & n_2 \end{pmatrix} \times \begin{pmatrix} m_2, & m_3 \\ n_2, & n_3 \end{pmatrix} \ldots \times \begin{pmatrix} m_\omega, & 0 \\ n_\omega, & 0 \end{pmatrix}.\]
And in like manner and under a similar form we obtain the value of \(u_{n_1, n_2 \ldots n_\epsilon}\) defined by the general equation
\[u_{n_1, n_2, \ldots n_\epsilon} = \Sigma \begin{pmatrix} n_1, & \nu_1 \\ n_2, & \nu_2 \\ \vdots & \vdots \\ n_\epsilon, & \nu_\epsilon \end{pmatrix} u_{\nu_1, \nu_2, \ldots \nu_\epsilon}.\]

In defining the relations which connect one \(u\) with another, we may suppose that \((r, s)\) means the coefficient of \(u_s\) in the equation
\[u_r = \Sigma(r, s) u_s \quad [r > s, u_0 = 1, u_{-e} = 0];\]
but we may also suppose that \((r, s)\) means the coefficient of \(v_r\) in the equation
\[v_s = \Sigma(r, s) v_r \quad [r > s, v_n = 1, v_{n+\epsilon}\Sic{281} = 0];\]
the value of \(u_0\Sic{282}\), on the latter supposition, it is obvious, becomes equal to that of \(u_n\) on the former---a fact that is well known, and deducible from the circumstance that \(u_n\) and \(v_0\) will be represented by the same determinant turned round into a new position. But by means of our general representation for the case of any number \(\epsilon\) of variables, we see that there is an analogous theorem which connects together \(2^\epsilon\) different results, and which is not so immediate a consequence of the theory of determinants.

To make my meaning more clear, if we suppose the four following systems of equations, in each of which \(m > \mu\), \(n > \nu\),
\[\begin{aligned} u_{m, n} &= \Sigma \begin{pmatrix} m, & \mu \\ n, & \nu \end{pmatrix} u_{\mu, \nu} [u_{0, 0} = 1, u_{-e, f} = 0, u_{e, -f} = 0, u_{-e, -f} = 0]\FnM{en216}, \\ v_{\mu, n} &= \Sigma \begin{pmatrix} m, & \mu \\ n, & \nu \end{pmatrix} v_{m, \nu} [v_{m, 0} = 1, v_{m+e, 0} = 0, v_{m-e, -f} = 0, v_{m+e, -f} = 0], \\ w_{m, \nu} &= \Sigma \begin{pmatrix} m, & \mu \\ n, & \nu \end{pmatrix} w_{\mu, n} [w_{0, n} = 1, w_{0, n+f} = 0, w_{-e, n-f} = 0, w_{-e, n+f} = 0], \\ \omega_{\mu, \nu} &= \Sigma \begin{pmatrix} m, & \mu \\ n, & \nu \end{pmatrix} \omega_{m, n} [\omega_{m, n} = 1, \omega_{m+e, n-f} = 0, \omega_{m-e, n+f} = 0, \omega_{m+e, n+f} = 0], \end{aligned}\]\FnT{en216}{Or, more simply and rather more accurately, in place of the three equations within the bracket it is better to write \(u_{p, q} = 0\) when \(p\) or \(q\) or each of them is negative, and so analogously for the cases following:--- \[\begin{aligned} &v_{p, q} = 0 \text{ when } m - p \text{ or } q \text{ or each of them is negative,} \\ &w_{p, q} = 0 \text{ when } m\Sic{283} \text{ or } n - q \text{ or each of them is negative,} \\ &\omega_{p, q} = 0 \text{ when } m - p \text{ or } n - q \text{ or each of them is negative.} \end{aligned}\]}
we shall have \(u_{m, n} = v_{0, n} = w_{m, 0} = \omega_{0, 0}\).

\NFolio{S2}{322}The theorem \(u_n = v_0\) above given, when the equation of differences is of the second order, expresses the well-known theorem that the cumulant \([a,\penalty300  b,\penalty300  c,\penalty300  \ldots h,\penalty300  k,\penalty300  l]\)
\[\left(\text{the denominator of the continued fraction } \frac{1}{a+}, \frac{1}{b+}, \frac{1}{c+}, \ldots \frac{1}{k+}, \frac{1}{l}\right)\]
is the same as the cumulant \([l,\penalty300  k,\penalty300  h,\penalty300  \ldots c,\penalty300  b,\penalty300  a]\).

There is no known property either of cumulants of this kind or those of the higher orders, nor can there be any found, but what does and must flow as an immediate consequence from the representation of the linear-difference integral above given. For instance, the law of formation of the above cumulant by rejecting consecutive pairs of terms becomes intuitive; for to meet this case we must write descending series of integers \(n\), \(n_1\), \(n_2\), \(\ldots\) \(n_\omega\), 0, such that each difference between consecutive terms \(n_i\), \(n_{i+1}\) is always 1 or 2, and when the latter, \((n_i, n_{i+1}) = 1\).

So more generally if we write \(u_n = a_n u_{n-1} + u_{n-r}\), we obtain an analogous law for throwing out in every possible way groups of \(r\) consecutive terms in order to express \(u_n\) in terms of \(a_n\), \(a_{n-1}\), \(a_{n-2}\), \(\ldots\) \(a_0\). So, too, if we write \(u_n = u_{n-1} + b_n u_{n-\mu}\), we obtain Binet's law of “\emph{discontiguous}” products given in his long memoir on the subject published in the \emph{Mémoires} of the Institute,---the law of descent upon this supposition being that the difference between \(n_i\) and \(n_{i+1}\) is 1 or \(r\Sic{284}\); and if the former, \((n_i, n_{i+1}) = 1\).

We have seen above the convenience of shifting the system of subindices so as, for instance, to be able to treat the question of finding \(u_0\) when we suppose \(u_n = 1\) and \(u_{n+e} = 0\), as well as that of finding \(u_n\) when we suppose \(u_0 = 1\), \(u_{-e} = 0\). More generally there is an advantage in writing \(u_m = 1\) and \(u_{m-e} = 0\) when it is a question of expressing \(u_n\), which may then be conveniently denoted indifferently by \(m:n\) or \(n:m\),---the law being that regularly descending or ascending series are to be formed beginning with \(n\) and ending with \(m\) in every possible manner, each of which expresses a known product consisting of two parts---one made up of factors denoted by the conjunction of the consecutive terms in every such series, the other by the duplication of the integers between \(n\) and \(m\) not appearing in the series.

It is, moreover, convenient in some cases to express the limit which the descents are not to exceed (corresponding to the order of the equation). Thus \(\underset{i}{\underline{\underline{n:m}}}\) may be used to denote the limitation of the differences in \(n:m\) not to exceed \(i\). The well-known theorem in continued fractions ordinarily denoted by the equation \(pq' - p'q = \pm 1\) may then be expressed in a somewhat more general form in the manner following.

\Center{(\emph{To be continued.})}

\UnitStart{59}{PAPER 59}{59. On the Quantity and Centre of Gravity of Figures Given in Perspective, or Homography}
\NFolio{S2}{323}\PaperTitle{On the Quantity and Centre of Gravity of Figures Given in Perspective, or Homography}
\SourceLine{\emph{Newcastle-on-Tyne British Association Report} (1863), p. 2.}
\textsc{In} the first instance, the author showed how to find the point in the perspective representation of a plane figure into which the centre of gravity of such figure is projected. For this purpose it is only necessary to be furnished with the direction of the vanishing-line corresponding to the plane of the object put into perspective. The rule for finding the point in question is the following: every element of the picture is to be charged with a density equal to the inverse fourth power of its distance from the vanishing-line; the centre of gravity of the figure so charged will be the point required, and may of course be found by the rules of the integral calculus.

Next, as to the area of the unknown object. To determine this another datum (but only one other) is required besides the direction of the vanishing-line, which may be termed the constant of perspective, being determined when the position of the eye and that of the object-plane in reference to the picture are given. This constant is the product of the eye's distance from the vanishing-line into the square of the distance of the intersections of the object- and picture-planes from the same line. If now every element of the picture be charged with a density equal to the constant of perspective divided by the \emph{cube} of the element's distance from the vanishing-line, the mass of the figure so charged will be the area of the unknown object-figure.

The author then proceeded to show how the area and the perspective centre, by aid of the preceding principles, admit of being reduced to depend on one single integral, closely analogous to the \emph{potential} used in the theory of attractions to which he gives the name of \emph{polar potential}. The polar potential of a plane figure in respect to a given line is defined to be the sum \NFolio{S2}{324}of the quotients of the elements by their respective distances from the line, and consequently the polar potential of the picture in respect to a vanishing-line in its plane becomes a function of the two parameters by which its position may be determined. The parameters which the author finds most convenient to employ are the distance of the vanishing-line from an arbitrary fixed point in the picture and the angle which it makes with a fixed line therein.

The author then supplied the formulæ (which are of a very simple character) for calculating the area of the object and the coordinates of its perspective centre of gravity, by means of differentiation processes performed upon the polar potential of the picture treated as a function of these parameters. He afterwards proceeded to extend the same method to figures, plane or solid, connected by the more general relation known under the name of homography, of which the relation between figures generated through the medium of perspective is only a particular kind. In the case of a solid figure, its polar potential in respect to a variable plane becomes a function of three parameters; and by means of differentiations performed upon it in respect to these parameters, the content and the coordinates of the point corresponding homographically to the centre of gravity of a solid figure may be expressed when its homograph and the position of a plane corresponding to the points at infinity in the otherwise unknown figure are given in addition (as regards the content) to a certain constant termed the homographic determinant.

Professor Rankine threw out a suggestion as to the possibility of a practical application of the preceding theory to the stability of structures standing to each other in a certain simple relation of homography.

\UnitStart{60}{PAPER 60}{60. On a Question of Compound Arrangement}
\NFolio{S2}{325}\PaperTitle{On a Question of Compound Arrangement}
\SourceLine{\emph{Proceedings of the Royal Society of London}, \textsc{xii}. (1862-3), pp. 561--563.}
\textsc{My} successful but as yet unpublished researches into the Theory of Double Determinants have involved the consideration of the following curious case of arrangements.

There are given \(m + n - 1\) counters of \(n\) distinct \emph{colours} just capable of being packed into \(m\) \emph{urns}. The question refers to the distribution of the counters among the urns, subject to the condition that it shall \emph{not} be possible to form a closed circuit of double colours between any number of the urns chosen arbitrarily; for example, we must allow no distribution of counters in which one urn contains blue and yellow, a second yellow and red, a third red and green, and a fourth green and blue, because here \emph{blue}, \emph{yellow}, \emph{red}, and \emph{green} would form a closed circuit. This condition, it is evident, excludes the same combination of colours from existing in any two of the urns, and also the repetition of any one colour in the same urn. Any distribution of counters obeying this condition may be called an excyclic distribution.

I annex two propositions, one qualitative, the other quantitative, referring to such distributions.

\Head{\emph{Qualitative Theorem.}}
\emph{In any excyclic distribution between \(m\) urns of \(m + n - 1\) counters of \(n\) different colours, any set of counters selected at will must be fewer in number than the number of distinct colours which they contain added to the number of urns from which they are drawn.}

Before going on to enunciate the second proposition I must premise one or two simple definitions.

The \emph{capacity} of an urn means the number of counters it will contain, the \emph{frequency} of a colour the number of counters of that colour, so that the sum of all the capacities and the sum of all the frequencies must be each equal to the number of the counters.

\NFolio{S2}{326}Again, by the \emph{diminished} capacity of any urn or \emph{diminished} frequency of any colour, I mean such capacity or frequency respectively diminished by \emph{unity}.

Finally, by the \emph{polynomial function} of any set of numbers \(a\), \(b\), \(\ldots\) \(l\), I mean the coefficient of \(x^a.y^b \ldots z^l\) in the expansion of
\[(x + y + \ldots + z)^{a+b+\ldots+l}.\]

I can now enunciate the following

\Head{\emph{Quantitative Theorem.}}
\emph{The number of modes of excyclic distribution between \(m\) urns of \(m + n - 1\) counters of \(n\) different colours is equal to the product of the polynomial function of the} diminished frequencies \emph{of all the several colours multiplied by the polynomial function of the} diminished capacities \emph{of all the several urns.}

\Head{\emph{Observation.}}
A double determinant means the resultant of a system of \((m+n-1)\) homogeneous equations, each containing \(mn\) terms and linear in respect to each of two systems of \(m\) and \(n\) variables taken separately, but of the second order in respect to the variables of these two systems taken collectively. Any such resultant is of the degree \(\frac{(m+n-1)!}{(m-1)!(n-1)!}\) in respect of the given coefficients, and may be represented by an ordinary determinant of the \((m+n-1)\)th order, every one of whose terms corresponds to a particular system of capacities of the \(m\) urns and of repetitions of the \(n\) colours in the question above treated.

The total number of such systems or terms will be
\[\left\{\frac{(m+n-2)!}{(m-1)!(n-1)!}\right\}^2.\]
Every term in this determinant will itself be a sum of simple determinants of the \((m+n-1)\)th order, corresponding (each to each) with the totality of the excyclic distributions of \((m+n-1)\) counters in respect of the particular systems of \(m\) capacities and \(n\) frequencies appertaining to that term; so that the number of simple determinants whose sum constitutes a term in the grand total determinant is always the product of two polynomial coefficients. In the particular case, where one of the systems contains only \emph{two} variables, one of these polynomial coefficients becomes unity, and the other sinks down to a binomial coefficient. The only instance of a double determinant which is believed to have been considered up to the present moment is that given by Mr Cayley in the \emph{Cambridge and Dublin Mathematical Journal}, vol. \textsc{ix}. 1854, for the case of \(m = 2\), \(n = 2\).

\UnitStart{61}{PAPER 61}{61. On a Theorem Relating to Polar Umbræ}
\NFolio{S2}{327}\PaperTitle{On a Theorem Relating to Polar Umbræ}
\SourceLine{\emph{Proceedings of the Royal Society of London}, \textsc{xii}. (1862-3), pp. 563--565.}
\textsc{By} polar umbræ I mean such as obey in the strictest manner the polar law of sign, so that not only any two appositions or products of such umbræ derivable from one another by an interchange of two of their elements are to be considered each as the negative of the other, but also any such apposition or product becomes zero if the same element is found in it more than once.

Thus Sir W. Hamilton's \(i\), \(j\), \(k\) are not polar umbræ, because although \(ijk = -jik = kij\), \&c., \(ii\), \(jj\), \(kk\), instead of being \emph{nulls}, are in the Calculus of Quaternions taken as \emph{unities}\Fn{If we use Vandermonde's condensed notation for a determinant \(\begin{bmatrix} 1,\penalty300  & 2,\penalty300  & \ldots & n \\ 1,\penalty300  & 2,\penalty300  & \ldots & n \end{bmatrix}\) to represent a “déterminant gauche,” then, since on this supposition \(rs = -sr\) and \(rr = 0\), the elements \(1\), \(2\), \(3\), \(\ldots\) \(n\) will be polar umbræ by definition.}.

Let us now define any set arranged either in line or column of such \emph{umbral} quantities to be multiplied by a corresponding set of \emph{actual} quantities when each term of the one set is multiplied by the corresponding one of the other, and the sum taken of the products so obtained as in the ordinary case of the multiplication of the lines or columns of two determinants \emph{inter se}. Thus, for example, \((a,\penalty300  b,\penalty300  c \Qbr x,\penalty300  y,\penalty300  z)\), as also \(\left(\begin{matrix} a \\ b \\ c \end{matrix} \Qbr\begin{matrix} x \\ y \\ z \end{matrix}\right)\) is to mean the same product, namely,
\[ax + by + cz.\]
Again, imagine a rectangular (square or oblong) matrix of polar umbræ, and that each line thereof is multiplied by the same line of \emph{actual} quantities, the product of the products so obtained I call a Factorial of the Matrix. I also call the product similarly obtained when the columns of the matrix are substituted for the lines, a Factorial of the same, but distinguish between the two by giving to one the name of a Transverse, the second of a Longitudinal Factorial of the matrix. We are now in a position to enunciate the following remarkable theorem:---

\NFolio{S2}{328}\emph{The product of any longitudinal by any transverse factorial of the same polar umbral matrix is identically zero.}

For example, let \(\begin{vmatrix} a,\penalty300  & b,\penalty300  & c \\ d,\penalty300  & e,\penalty300  & f \end{vmatrix}\) be a matrix of polar umbræ, but \(x\), \(y\), \(z\) and also \(\xi\), \(\eta\) actual quantities. Then
\[(ax + by + cz)(dx + ey + fz)\]
is a transverse factorial,
\[(a\xi + d\eta)(b\xi + e\eta)(c\xi + f\eta)\]
a longitudinal factorial of the above matrix, and by the theorem their product should be zero. This is easily verified.

The two \emph{factorials} expanded are respectively
\[\begin{aligned} &adx^2 + bey^2 + cfz^2 + (ae + bd) xy + (bf + ce) yz + (af + cd) zx, \\ &abc\xi^3 + (abf + aec + dbc) \xi^2\eta + (dec + dbf + aef) \xi\eta^2 + def\eta^3; \end{aligned}\]
in their product the coefficient of
\[\begin{aligned} x^2\xi^3 &= abcad = 0, \\ xy\xi^3 &= abcae + abcbd = 0, \\ x^2\xi^2\eta &= abfad + aecad + dbcad = 0, \\ xy\xi^2\eta &= abfae + abfbd + aecae + aecbd + dbcae + dbcdb\Sic{285} \\ &= aecbd + dbcae = aecbd - aecbd = 0, \end{aligned}\]
and so for all the other terms.

This is the fundamental theorem by aid of which I obtain the resultant of a lineo-linear system of equations in its most perfect form. It is easy to obtain two different solutions, each of them unsymmetrical in respect of the data of the question; the conversion and fusion of each of these into one and the same determinant, symmetrical in all its relations to the data, is effected instantaneously by a process derived from the above theorem. In that particular application of it, the umbræ involved each represent columns of actual quantities in number equal to the number of places in the width and length of the umbral matrix to which they belong, so that each coefficient in the product of a lateral by a longitudinal factorial represents an ordinary determinant made up of these columns, from which it is evident that the polar law of sign and nullity necessary for the truth of the theorem is satisfied in the case supposed.

\UnitStart{62}{PAPER 62}{62. On the Degree and Weight of the Resultant of a Multipartite System of Equations}
\NFolio{S2}{329}\PaperTitle{On the Degree and Weight of the Resultant of a Multipartite System of Equations}
\SourceLine{\emph{Proceedings of the Royal Society of London}, \textsc{xii}. (1862-3), pp. 674--676.}
\textsc{Let} there be \((1+n)\) equations each homogeneous in any number of sets of variables, and suppose that the degrees of the several equations in respect to these sets are respectively
\[\begin{matrix} a, & b, & c, & \ldots, & l, \\ a_1, & b_1, & c_1, & \ldots, & l_1, \\ a_2, & b_2, & c_2, & \ldots, & l_2, \\ \hdotsfor{5} \\ \hdotsfor{5} \\ a_n, & b_n, & c_n, & \ldots, & l_n, \end{matrix}\]
where the \(a\), \(b\), \(c\), \&c. are any positive integers, zero not excluded.

Let the number of variables in the several sets be respectively \(1+\alpha\), \(1+\beta\), \(1+\gamma\), \(\ldots\) \(1+\lambda\), then in order that the system may have a resultant, since the number of ratios to be eliminated is \(\alpha + \beta + \gamma + \ldots + \lambda\), this sum must be equal to \(n\).

Let
\[a_i \rho + b_i \sigma + c_i \tau + \ldots + l_i \omega = L_i,\]
and let
\[LL_1 L_2 \ldots L_n = P,\]
then 1st, the degree of the resultant in question in regard to the coefficients of the \(r\)th equation will be the coefficient of \(\rho^\alpha.\sigma^\beta.\tau^\gamma \ldots \omega^\lambda\) in \(\frac{P}{L_r}\).

2nd. As regards weight. By the weight of any letter in respect to any given variable is to be understood the exponent of that variable in the term affected with the coefficient; and by the weight of any term of the resultant in respect to such variable, the sum of the weights of its several simple factors; \NFolio{S2}{330}each term in the resultant in respect to any given variable has the same weight; and this weight may also be proved to be alike for each variable in the same set, and may be taken as the weight of the resultant in respect to such set. This being premised, we have the following theorem:---

The value of the weight of the resultant in respect to any particular set of the variables, for example, the \((1+\alpha)\) set, will be the coefficient of
\[\rho^{1+\alpha}.\sigma^\beta.\tau^\gamma \ldots \omega^\lambda \text{ in } P.\]

In the particular case where \(\alpha = \beta = \gamma \ldots = \lambda\Sic{286}\), the above expressions for the degree and weight evidently become polynomial coefficients. Thus, for example, if we suppose each equation \emph{linear} in respect to the variables of each set, the degree of the resultant in respect to the coefficients of any equation will be
\[\frac{(\alpha + \beta + \gamma + \ldots + \lambda)!}{\alpha! \beta! \gamma! \ldots \lambda!},\]
and its weight in respect to the \((1+\alpha)\) set will be
\[\frac{(1 + \alpha + \beta + \ldots + \lambda)!}{(1+\alpha)! \beta! \gamma! \ldots \lambda!}.\]
In particular if each set is binary, so that \(\alpha = \beta = \gamma \ldots = \lambda = 1\), the degree becomes \(n!\), and the weight \(\frac{1}{2}(n+1)!\).

The above theorems are, I believe, altogether new.

It may just be noticed (as a passing remark) that the total degree in the general case is the coefficient of
\[\rho^\alpha.\sigma^\beta.\tau^\gamma \ldots \omega^\lambda \text{ in } P\left\{\frac{1}{L} + \frac{1}{L_1} + \ldots + \frac{1}{L_n}\right\},\]
and the \emph{total} weight the coefficient of the same argument in
\[P\left\{\frac{1}{\rho} + \frac{1}{\sigma} + \ldots + \frac{1}{\omega}\right\}.\]

\UnitStart{63}{PAPER 63}{63. Sequel to the Theorems Relating to “Canonic Roots” Given in the March Number of This Magazine}
\NFolio{S2}{331}\PaperTitle{Sequel to the Theorems Relating to “Canonic Roots” Given in the March Number of This Magazine}
\SourceLine{\emph{Philosophical Magazine}, \textsc{xxv}. (1863), pp. 453--460.}
\textsc{The} theorems kindly communicated from me by Mr Cayley in the March Number of this \emph{Magazine} were originally designed to appear as a note or \emph{excursus} to a memoir in preparation on the extension of Gauss's method of approximation from single to multiple integrals by a method which invariably leads to the construction of a \emph{canonizant} whose roots are all real. To establish this reality, recourse may advantageously be had to a theorem of Jacobi, given at the end of his well known memoir “De Eliminatione Variabilis e duabus æquationibus,” \emph{Crelle}, vol. \textsc{xv}. p. 101, a very slight inspection of which at once leads to the further and interesting inference that the resultant of the canonizant of an odd-degreed function of \(x\) and \emph{unity}, and of the canonizant of the second differential coefficient of that function in respect to \(x\), is an exact power of the \emph{catalecticant} of the first differential coefficient of \(x\) in respect to the same\Sic{287}. This is the essence of the matter communicated by Mr Cayley; but subsequent successive generalizations of the theorem have led me on, step by step, to the discovery of a vast general theory of double determinants, that is, resultants of bipartite lineo-linear equations, constituting, I venture to predict, the dawn of a new epoch in the history of modern algebra and the science of pure tactic.

I will begin this note upon a note, by reproducing in brief the first of my two demonstrations of the simple theorem in question\Fn{The second has been communicated by Mr Cayley in the March number of this \emph{Magazine}.}. Let us write
\[X_0 = 1, \quad X_1 = \begin{vmatrix} 1, & x \\ a, & b \end{vmatrix}, \quad X_2 = \begin{vmatrix} 1, & x, & x^2 \\ a, & b, & c \\ b, & c, & d \end{vmatrix}, \quad X_3 = \begin{vmatrix} 1, & x, & x^2, & x^3 \\ a, & b, & c, & d \\ b, & c, & d, & e \\ c, & d, & e, & f \end{vmatrix},\]
and so on. And again, let
\[\lambda_1 = a, \quad \lambda_2 = \begin{vmatrix} a, & b \\ b, & c \end{vmatrix}, \quad \lambda_3 = \begin{vmatrix} a, & b, & c \\ b, & c, & d \\ c, & d, & e \end{vmatrix},\] \NFolio{S2}{332}and so on. The theorem in effect to be proved is simply this, that the resultant of \(X_i\) and \(X_{i-1}\) is an exact power of \(\lambda_i\), which (as will at once be seen) is the coefficient of \(x^i\) in \(X_i\). In what follows, I shall use \(R(P, Q)\) or \(R(Q, P)\) to denote indifferently the positive or negative resultant of any two functions \(P\) and \(Q\), ignoring for greater simplicity all considerations as to the proper algebraical sign to be affixed to a resultant of two functions taken in assigned order.

Jacobi's theorem above referred to, stated so far as necessary for the purpose in hand, is as follows:
\[X_n = (Ax + B) X_{n-1} - \frac{\lambda_n^2}{\lambda^2{}_{n-1}} X_{n-2}.\]
Hence, by virtue of a general theorem of elimination\Fn{This theorem is best seen by dealing in the first instance with \(U\), \(V\), any two homogeneous functions of \(x\), \(y\) of degrees \(n\), \(n-1\) respectively satisfying the identity \(U = (Ax + By) V + y^2 W\); we have then \[R(U, V) = R(V, y^2 W) = R(V, W) \times \{R(V, y)\}^2,\] where evidently \(R(V, y)\) is the coefficient of \(x^{n-1}\) in \(V\); let \(y\) become unity, then on calling \(U\), \(V\), \(R(V, y)\) respectively \(X_n\), \(X_{n-1}\), \(\lambda_{n-1}\), and giving to \(W\) its corresponding value, we have the theorem as it is used in the text.},
\[R(X_n, X_{n-1}) = \lambda^2{}_{n-1} R\left(-\frac{\lambda_n^2}{\lambda^2{}_{n-1}} X_{n-2}, X_{n-1}\right);\]
or, neglecting as premised all considerations of algebraical sign,
\[= (\lambda_{n-1})^2 \left(\frac{\lambda_n}{\lambda_{n-1}}\right)^{2(n-1)} . R(X_{n-1}, X_{n-2}),\]
that is
\[\begin{aligned} \frac{R(X_n, X_{n-1})}{\lambda_n^{2(n-1)}} &= \frac{R(X_{n-1}, X_{n-2})}{\lambda_{n-1}^{2(n-2)}} = \frac{R(X_{n-2}, X_{n-3})}{\lambda_{n-2}^{2(n-3)}} \\ &= \text{\&c.} = \frac{R(X_1, X_0)}{\lambda_1} = 1; \end{aligned}\]
or if any one of my readers finds a difficulty in admitting that \(R(ax - b, 1) = a\), he can stop short at \(\frac{R(X_2, X_1)}{\lambda_2^2}\), which may easily be verified to be equal to unity. Hence
\[R(X_n, X_{n-1}) = \lambda_n^{2n-2}. \quad \text{\textsc{q.e.d.}}\]
Thus we see that if \(X_n\), \(X_{n-1}\) have one root in common, \(\lambda_n\) must vanish; but then, by the cited theorem of Jacobi, it follows that \(X_n\) completely contains \(X_{n-1}\); from this it was easy to infer the necessity of the function\Fn{For in general if \(X_n\) be the canonizant to \(F\), \(X_{n-1}\) will be the canonizant to \(\frac{d^2F}{dx^2}\).} of which \(X_n\) is the canonizant, having infinity for one of its “canonic roots”---or, in other words, of its being reducible to the form
\[k_1 (x + h_1)^{2n-1} + k_2 (x + h_2)^{2n-1} + \ldots + k_{n-1} (x + h_{n-1})^{2n-1} + k_n.\] \NFolio{S2}{333}And so it became natural to establish \emph{à priori} the existence of this condition, and thus to obtain the proof virtually reproduced by Mr Cayley in the article referred to.

\ShortRule
In what precedes, \(X_{n-1}\) was \emph{a first principal minor} of \(X_n\); and it occurred to me to institute an inquiry into the form of the resultant of two functions related to each other as \(X_{n-1}\) is to \(X_n\), with the sole but important difference that the constants in \(X_n\) are not to be contained in a concatenated order from one line to another, but to be taken perfectly independent as in the example
\[X_3=\begin{vmatrix} 1, & x, & x^2, & x^3 \\ a, & b, & c, & d \\ a', & b', & c', & d' \\ a'', & b'', & c'', & d'' \end{vmatrix}\]
and
\[X_4=\begin{vmatrix} 1, & x, & x^2, & x^3, & x^4 \\ a, & b, & c, & d, & e \\ a', & b', & c', & d', & e' \\ a'', & b'', & c'', & d'', & e'' \\ a''', & b''', & c''', & d''', & e''' \end{vmatrix}\]
Or, according to a suggestion of Mr Cayley, putting the question into a more general and simple form, we may inquire into the resultant of any two complete determinants, functions of \(x\) of the \((n-1)\)th degree, which belong to the rectangular matrix
\[\begin{matrix} 1, & x, & x^2 & \ldots & x^{n-1}, \\ a_{1,1}, & a_{1,2}, & a_{1,3} & \ldots & a_{1,n}, \\ a_{2,1}, & a_{2,2}, & a_{2,3} & \ldots & a_{2,n}, \\ \hdotsfor{5} \\ \hdotsfor{5} \\ a_{n-1,1}, & a_{n-1,2}, & a_{n-1,3} & \ldots & a_{n-1,n}, \\ a_{n,1}, & a_{n,2}, & a_{n,3} & \ldots & a_{n,n}; \end{matrix}\]
as, for instance, the resultant of the two determinants which may be obtained by suppressing successively the last and last but one line in the matrix above written: and by aid of the most elementary principles of the calculus of determinants the instructed reader will find no difficulty in proving that this resultant will resolve itself into two distinct parts---one a power of the determinant obtained by suppressing the uppermost (or \(x\)) line in the above matrix, the other the Resultant of the matrix obtained by suppressing \NFolio{S2}{334}simultaneously the two lowermost lines\Fn{For, on making the last-named determinant referred to in the text zero, it may easily be shown, by aid of a familiar theorem in compound determinants, that the two determinants whose resultant is under investigation have all the coefficients of the one in the same ratio to each other as the corresponding coefficients of the other.}. This last suppression leaves a rectangular matrix which, written in a homogeneous form, becomes
\[\begin{matrix} y^{n-1}, & y^{n-2}x, & y^{n-3}x^2 & \ldots & x^{n-1}, \\ a_{1,1}, & a_{1,2}, & a_{1,3} & \ldots & a_{1,n}, \\ a_{2,1}, & a_{2,2}, & a_{2,3} & \ldots & a_{2,n}, \\ \hdotsfor{5} \\ \hdotsfor{5} \\ a_{n-2,1}, & a_{n-2,2}, & a_{n-2,3} & \ldots & a_{n-2,n}, \end{matrix}\]
consisting of \(n\) columns and \((n-1)\) lines\Fn{The reader may notice that the real interest of the subject under consideration commences with the independent inquiry into the form of the Resultant of the above matrix---the original question, as to the quasi-canonizant, being important only as leading up to the appearance of this Resultant.}.

The Resultant of this matrix means the quantity \(R\) which, equated to zero, will indicate the possibility of the simultaneous nullity of \emph{all} its first minors, so that \(R\) will be the factor common to the resultants of every couple of these minors. If we name the columns of the matrix taken in any arbitrary order \(C_1\), \(C_2 \ldots C_n\), and call \(R'\) the resultant of
\[C_1C_3 \ldots C_{n-1}C_n, C_2C_3 \ldots C_{n-1}C_n,\]
it may readily be made out that \(\frac{R'}{R}\) is equal to a power of the determinant obtained by suppressing the uppermost (or \(x\)) line of the rectangular matrix \(C_3 \ldots C_{n-1}C_n\).

To find \(R\), we may proceed in the general case in the manner indicated in the example following, where \(n-1\) is made 4. Taking the two extreme first minors and dividing them respectively by \(y\) and \(x\), we have two equations of the following form for determining \(R\), namely,
\[\begin{vmatrix} y^3, & y^2x, & yx^2, & x^3 \\ a, & b, & c, & d \\ a', & b', & c', & d' \\ a'', & b'', & c'', & d'' \end{vmatrix}=0,\quad \begin{vmatrix} y^3, & y^2x, & yx^2, & x^3 \\ b, & c, & d, & e \\ b', & c', & d', & e' \\ b'', & c'', & d'', & e'' \end{vmatrix}=0.\]
By rejecting, as we have done, the factors \(x\) and \(y\) from the above equations, certain factors, it is true, are lost to their resultant \((R')\); but it will easily be seen that these factors are each of them powers of one and the same determinant, namely, the determinant
\[\begin{vmatrix} b, & c, & d \\ b', & c', & d' \\ b'', & c'', & d'' \end{vmatrix}\] \NFolio{S2}{335}and that their product is contained in the irrelevant factor \(\frac{R'}{R}\), itself a power of that determinant, as above explained. To find \(R\), we may write down the oblong matrix
\[\begin{matrix} y^2, & yx, & x^2, \\ b, & c, & d, \\ b', & c', & d', \\ b'', & c'', & d'', \end{matrix}\]
and make its three first minors respectively equal to \(u\), \(v\), \(w\), that is,
\[\begin{vmatrix} y^2, & yx, & x^2 \\ b', & c', & d' \\ b'', & c'', & d'' \end{vmatrix}=u,\quad \begin{vmatrix} y^2, & yx, & x^2 \\ b'', & c'', & d'' \\ b, & c, & d \end{vmatrix}=v,\quad \begin{vmatrix} y^2, & yx, & x^2 \\ b, & c, & d \\ b', & c', & d' \end{vmatrix}=w;\]
then we shall obtain the equations following, of which the intermediate ones result solely from the equations last assumed, but the first and last from those combined with the original two given ones, namely,
\[\begin{aligned} (bu+b'v+b''w)y-(au+a'v+a''w)x&=0, \\ (cu+c'v+c''w)y-(bu+b'v+b''w)x&=0, \\ (du+d'v+d''w)y-(cu+c'v+c''w)x&=0, \\ (eu+e'v+e''w)y-(du+d'v+d''w)x&=0. \end{aligned}\]
These equations may be satisfied by making simultaneously
\[u=0,\quad v=0,\quad w=0,\]
all of which (since \(u\), \(v\), \(w\) are minors of the same rectangular matrix) may exist simultaneously, provided
\[\begin{vmatrix} b, & c, & d \\ b', & c', & d' \\ b'', & c'', & d'' \end{vmatrix}=0.\]
Rejecting (as before) this irrelevant factor, it remains to find the resultant of the system of equations in \(x\), \(y\); \(u\), \(v\), \(w\), above written, defined as the characteristic of the possibility of their coexistence for some particular system of values of \(x\), \(y\); \(u\), \(v\), \(w\), but with joint and \emph{several exclusion} of the system \(x=0\), \(y=0\), and of the system \(u=0\), \(v=0\), \(w=0\).

So, in like manner, in the general case we shall obtain a similar system of \((m+1)\) homogeneous equations linear in \(x\), \(y\), and also in \(u_1\), \(u_2\), \(\ldots u_m\); and \(R\) will be the resultant of this system, subject to the same condition as to the exclusion of zero systems of \(x\), \(y\), and \(u_1\), \(u_2\), \(\ldots u_m\) as in the particular instance above treated. Such a resultant, as hinted at the outset, is entitled to the name of a double determinant. In general a double determinant will refer to two systems of variables, one \(p\), the other \(q\) in number, and to \((p+q-1)\) equations between them.

\NFolio{S2}{336}In the particular instance before us, one of these quantities, say \(q\), is the number 2. There is, moreover, a further particularity (but which as it happens does not at all influence the form of the solution), consisting in the fact that the equations are of the \emph{recurring} form
\[
\]
where \(L_0\), \(L_1\), \(\ldots L_{p+1}\) are each of them linear homogeneous functions of \(u_1\), \(u_2\), \(\ldots u_p\). This gives rise to an identification of the resultants of two matrices of very different appearance---one matrix, for example, being
\[%
\]
and the other being
\[%
\]

I have ascertained, and hope shortly to publish, the method of obtaining the explicit value of double determinants in the most general case and under their most symmetrical form: for the particular case before our eyes, this resultant will be as follows:---
\[%
\]
And it may be noticed that if we return to the original question, in which the coefficients are no longer independent, but where the column \(a'b'c'd'e'\) is \NFolio{S2}{337}identical, term for term, with \(bcdef\), and \(a''b''c''d''e''\) with \(cdefg\), the above determinant becomes
\[%
\]
that is to say, it becomes a power of the determinant
\[%
\]
as we know \emph{à priori} it ought to do, by virtue of the theorem originating out of Jacobi's theorem stated at the beginning of this paper: in fact the two factors of the resultant of \(X_3\), \(X_4\) each of them becomes equal to \(\lambda_4^3\); and so in general we shall find, if we use \(n\) instead of 4, each factor of the corresponding resultant becomes \(\lambda_n^{n-1}\), giving \(\lambda_n^{2n-2}\) as the complete resultant for that singular case, as previously determined.

The author is conscious that some apology may appear due for the cursory mode of elucidation pursued in the preceding extended note, and for the absence as regards certain points of the appropriate proofs; but to have gone into all the details of demonstration would have swollen the paper to a length out of proportion to its importance. Let him be permitted also in all humility to add (as can be vouched by more than one contributor to this \emph{Magazine}), that in consequence of the large arrears of algebraical and arithmetical speculations waiting in his mind their turn to be called into outward existence, he is driven to the alternative of leaving the fruits of his meditations to perish (as has been the fate of too many foregone theories, the still-born progeny of his brain, now for ever resolved back again into the primordial matter of thought), or venturing to produce from time to time such imperfect sketches as the present, calculated to evoke the mental cooperation of his readers, in whom the algebraical instinct has been to some extent developed, rather than to satisfy the strict demands of rigorously systematic exposition.

\UnitStart{64}{PAPER 64}{64. Observations on the Method for Finding the Centre of Gravity of a Quadrilateral Given in the Present Number of the Journal}
\NFolio{S2}{338}\PaperTitle{Observations on the Method for Finding the Centre of Gravity of a Quadrilateral Given in the Present Number of the Journal}
\SourceLine{\emph{Quarterly Journal of Mathematics}, \textsc{vi}. (1863), pp. 130--133.}
\textsc{The} method given in \emph{Mechanical Solutions of Geometrical Problems}, p. 127, for finding the centre of gravity of a quadrilateral, leaves nothing to be wished for in point of elegance and conciseness; it is new\Fn{I should say new in \emph{form}; in substance it is identical with that given, Vol. \textsc{ii}., p. 292, of the \emph{Mathematician}.} to the Editors and stands in advantageous contrast with all other methods of effecting the same end. It involves only four lines of construction and two bisections; in some elementary works on Mechanics, in use at our Universities, a method is given involving no less than 9 or 11 auxiliary lines. It must henceforth take rank as the best method of effecting the end in view; the second best is that which has been treated analytically, by Mr Stephen Fenwick, of the Royal Military Academy, in the \emph{Mathematician}, 1847, Vol. \textsc{ii}., p. 292, but admits of a simple and pleasing geometrical proof.

Let us call the intersection of the two diagonals the \emph{cross-centre}, and the intersection of the two bisectors of opposite pairs of sides the \emph{mid-centre} of a quadrilateral.

If we take the centres of gravity of the four triangles into which a given quadrilateral is divided by its two diagonals, it is clear that the cross-centre of the new quadrilateral, of which these four points are the summits, will be the centre of gravity of the original quadrilateral. But it may easily be seen that this new quadrilateral is only a miniature image of the original one, and that each of the two quadrilaterals has the same mid-centre; in a word, the new quadrilateral may be obtained by reducing the linear dimensions of the original one in the ratio of 1 to 3, and then swinging it through half a revolution round the mid-centre. Hence the new cross-centre will be in opposition with the original one, in respect to the mid-centre, and at a distance from it equal to one-third of the distance of the former one from the same.

\NFolio{S2}{339}This method involves only four auxiliary lines, but requires four bisections and one trisection, instead of merely two bisections, according to the method of the text above.

The substitution of heavy points for areas or volumes admits of an extension which the author of this note believes to be new, and which occurred to him incidentally in treating of the extension of Gauss' method of approximation from simple to multiple quadratures.

It will be convenient to call the sum of the masses of any system of bodies into the \(n\)th powers of their distances from a fixed plane their \(n\)th \emph{moments} in respect to the plane. (Thus the second moments will mean the sum of the masses into their squared distances.) It may then be affirmed as a universal proposition that such \(n\)th moments of a line, triangle, and tetrahedron (and so on for the higher dimensions of space) may always be replaced by suitable weights at fixed points symmetrically situated about the centre of gravity of such figures. For example, the \emph{second} moments of lines, triangles, and tetrahedra (say each of mass unity) in respect to any plane may be replaced by masses of \(\frac{1}{6}\) at the two angular points for the line, of \(\frac{1}{12}\) at the three angular points for the triangle, and of \(\frac{1}{20}\) at the four angular points for the tetrahedron, the balance \(\frac{2}{3}\), \(\frac{3}{4}\), \(\frac{4}{5}\) being of course placed at the centre of gravity in these cases respectively. Hence it follows obviously that the same law will be true for the \emph{moments of inertia} of a line, triangle, or tetrahedron about any \emph{axis}, and consequently the centres and times of oscillation of these figures about any axis will be the same as for equal weights placed at the angles and weights respectively 4, 9, and 16 times as great placed at their centres of gravity. The ingenious author of the matter which has called forth these observations may probably be able to draw interesting inferences from this equivalence, and also from combining his own unrivalled method for finding the centre of gravity of a quadrilateral with the miniature-image method hereinbefore explained.

One word more before I conclude; the rule given in the text may be expressed in general terms by aid of a simple verbal definition. Let two points situated in a limited line be said to be \emph{opposite} when their respective distances from opposite ends of the line are equal.

The centre of gravity of a quadrilateral may then be stated to be identical with the centre of gravity of a triangle whose apices are the point of intersection of the two diagonals and the opposite points thereto on these two diagonals\Fn{It is difficult to resist the impression that some similar construction must apply to the determination of the centre of gravity of the frustum of a pyramid. Two points in a line with the centre of gravity of a triangle and at equal distances on opposite sides may be defined as opposite points in respect to the triangle. As a mere conjecture to be subjected to ulterior verification I suggest the possibility of the following construction being applicable; if not true it may at least serve to set the mind athinking in the right direction for the discovery of the truth. \NPar Let \(Aa\), \(Bb\), \(Cc\) be the edges of the frustum. \NPar Let the three diagonal triangles \(Abc\), \(Bca\), \(Cab\) intersect in the point \(P\) and let the opposites to \(P\) in these three triangles be respectively \(P'\), \(P''\), \(P'''\). Similarly, by means of the other system of diagonal planes \(aBC\), \(bCA\), \(cAB\), let a second system of four points \(p\), \(p'\), \(p''\), \(p'''\) be obtained. I conjecture that the centre of gravity of equal weights at these eight points, or, which is the same thing, the centre of gravity of the pyramid, whose apices bisect respectively the lines \(Pp\), \(P'p'\), \(P''p''\), \(P'''p'''\), \emph{may be} the centre of gravity of the frustum. This intermediate pyramid appears to be the natural measure of the distortion of the frustum from the prismatic form, as the triangle formed by the cross-centre and its two opposites is that of the distortion of the quadrilateral, which may be regarded as the frustum of a triangle. \NPar I have verified the conjectural construction for the case where the frustum becomes a prism and also for the case where it becomes a tetrahedron by the vanishing of one of its triangular faces. \NPar \emph{À propos} of the relation between the trapezium and the pyramidal frustum, I am not aware whether it has been observed that as a trapezium may be divided in two ways into a pair of triangles, so may the frustum of a pyramid be divided in six ways into a triplet of tetrahedrons. Using the same letters as before, one such division will be represented by the table following: \[\begin{array}{cccc} a & b & c & A \\ \hline b & c & A & B \\ \hline c & A & B & C \end{array}\] and permuting simultaneously and conformably the two systems of letters \(a\), \(b\), \(c\); \(A\), \(B\), \(C\), we obtain all the six systems in question. This stereotomic division leads to a direct and almost instantaneous geometrical proof of the known expression \[\delta=\frac{h}{4}\frac{a^2+2ab+3b^2}{a^2+ab+b^2},\] for finding the position, of the centre of gravity of a frustum bounded by parallel faces, in the line joining the centres of the parallel faces. \NPar Obviously for space of any number of dimensions, say \(n\), an analogous dissection may be effected in \(n!\) different ways; the scheme above given serving fully to disclose the tactical law of the symbols. \NPar For example, for space of four dimensions one such dissection out of the twenty-four will be denoted by the scheme \[\begin{array}{ccccc} a & b & c & d & A \\ \hline b & c & d & A & B \\ \hline c & d & A & B & C \\ \hline d & A & B & C & D \end{array}\] This brings to mind an analogous generalization long ago made known by the writer of this note, namely, that as a quadratic surface is cut by any tangent plane in two straight lines, so is a cubic hyper-surface by a tangent hyper-plane in six, a quartic transhyper-surface by a tangent transhyper-plane in twenty-four right lines, and so on indefinitely. Passing by an abrupt flight from a transcendental analogy to what many may regard as a mere platitude, let me notice that it is not a truism but a proposition and no insignificant one to affirm that a convex figure of five [plane] faces capable of being formed by joining conformably the angles of one triangle with those of another can only be the \emph{frustum of a pyramid;} it is in fact equivalent to the assertion that three right lines of which every two intersect must either lie in one plane or pass through one point. \NPar I ought not to conclude without alluding to a second conjectural method for finding the centre of gravity of such frustum which will in all probability stand or fall with that already given, bearing to it the same relation as the second best bears to the best determination of the analogous problem for the quadrilateral. Taking as \(Q\) (the \emph{cross-centre}) the point mid-way between \(P\), \(p\) the respective intersections of the two systems of diagonal planes, and as \(O\) (the \emph{mid-centre}) the point where the axis joining the centres of gravity of the two triangular faces meets the plane containing the centres of gravity of the three quadrilateral faces, \(QO\) being joined and produced through \(O\) to \(G\), so that \(GO=\frac{QO}{4}\), \(G\) will be the conjectural position of the centre of gravity of the frustum. This is easily verified for the case where the frustum becomes an entire pyramid. \NPar P.S.---Since the above was in press I have ascertained that each of the above two conjectural methods is erroneous. Apparently the \emph{euristic} problem to be solved is to discover in the pyramidal frustum, the analogue to the cross-centre in the quadrilateral; this, there is every reason to believe, is closely connected with the points \(P\) and \(p\) above described; it is, however, certainly not the point mid-way between them.}.

\NFolio{S2}{340}The Barycentric principle employed in the text leads me to make an observation which will be found somewhat prolific in consequences and may be made instrumental (as I have satisfied myself by actual trial) in the edification of a complete theory of the parabola by processes greatly exceeding in simplicity those depending on Cartesian coordinates.

The secret of the utility of the Barycentric principle consists essentially in the plasticity of the axes to which the moments may be referred. Equally advantageous will be found the introduction of the laws of motion into the theory of the parabola, aided by the \emph{plastic} condition that the motion of a projectile acted on by a constant force, \emph{reckoned in any direction}, depends only on the actual velocity and force respectively estimated in such direction. \NFolio{S2}{341}By aid of this principle I have reconstructed all the essential properties of the curve in respect to its directrix, focus, and tangents, and obtained, as it were instantaneously, various theorems, some of which, if not new, could only be obtained by long processes through the ordinary methods, whether of Geometry or of Cartesian coordinates.

\ShortRule
Since penning the above observations, the author has found without difficulty the two geometrical constructions for the centre of gravity of a pyramidal frustum, precisely analogous to those alluded to for the centre of gravity of a quadrilateral: which will probably appear in the August Number (or, if not, in the September Number) of the \emph{Philosophical Magazine}. The true \emph{mid-centre} is the centre of gravity of six equal weights placed at the six angles of the frustum; the true \emph{cross-centre} is the point of intersection of either of two ternary systems of planes, which have the property of intersecting in the same point; one of these planes, for example, will be the plane passing through the middle point of \(ab\), the middle point of \(aC\), and the middle point of \(BC\).

\UnitStart{65}{PAPER 65}{65. On the Centre of Gravity of a Truncated Triangular Pyramid, and on the Principles of Barycentric Perspective}
\NFolio{S2}{342}\PaperTitle{On the Centre of Gravity of a Truncated Triangular Pyramid, and on the Principles of Barycentric Perspective}
\SourceLine{\emph{Philosophical Magazine}, \textsc{xxvi}. (1863), pp. 167--183.}
\textsc{There} is a well-known geometrical construction for finding the centre of gravity of a plane quadrilateral, which may be described as follows.

Let the intersection of the two diagonals (say \(Q\)) be called the \emph{cross-centre}; the intersection of the lines bisecting the middle points of pairs of opposite sides (say \(O\)) the \emph{mid-centre} (which, it may be observed, is the centre of gravity of the four angles viewed as equal weights); then the centre of gravity is in the line joining these two centres produced past the latter (the mid-centre), and at a distance from it equal to one-third of the distance between the two centres; in a word, if \(G\) be the centre of gravity of the quadrilateral, \(QOG\) will be in a right line, and \(OG=\frac{1}{3}QO\).

The frustum of a pyramid is the nearest analogue in space to a quadrilateral \emph{in plano}, since the latter may be regarded as the frustum of a triangle. The analogy, however, is not perfect, inasmuch as a quadrilateral may be regarded as a frustum of either of two triangles, but the pyramid to which a given frustum belongs is determinate. Hence \emph{à priori} reasonable doubts might have been entertained as to the possibility of extending to the pyramidal frustum the geometrical method of centering the plane quadrilateral. The investigation subjoined dispels this doubt, and will be found to lead to the perfect satisfaction, under a somewhat unexpected form, of the hoped-for analogy.

Let \(abc\), \(\alpha\beta\gamma\) be the two triangular faces, \(a\alpha\), \(b\beta\), \(c\gamma\) the edges of the quadrilateral faces of a pyramidal frustum. Then this frustum may be \NFolio{S2}{343}resolved in six different ways into the sum total of three pyramids, as shown in the annexed double triad of schemes,
\[\begin{matrix} a, b, c, \alpha, & b, c, a, \beta, & c, a, b, \gamma, \\ b, c, \alpha, \beta, & c, a, \beta, \gamma, & a, b, \gamma, \alpha, \\ c, \alpha, \beta, \gamma, & a, \beta, \gamma, \alpha, & b, \gamma, \alpha, \beta, \\ b, a, c, \beta, & a, c, b, \alpha, & c, b, a, \gamma, \\ a, c, \beta, \alpha, & c, b, \alpha, \gamma, & b, a, \gamma, \beta, \\ c, \beta, \alpha, \gamma, & b, \alpha, \gamma, \beta, & a, \gamma, \beta, \alpha. \end{matrix}\]
If, then, taking any one of the above schemes we draw a plane through the centres\Fn{I shall throughout in future for greater brevity hold myself at liberty to use the word \emph{centre} to mean \emph{centre of gravity}.} of the three pyramids of which it is composed, the six planes thus drawn will meet in a point, which will be the centre of the frustum\Fn{I shall hereafter show that these six planes all touch the same cone, of which, as also of its polar reciprocal, I have succeeded in obtaining the equations.}.

Let the point in which \(\alpha a\), \(\beta b\), \(\gamma c\) meet when produced be the origin of coordinates, and \(bc\beta\gamma\), \(ca\gamma\alpha\), \(ab\alpha\beta\) be taken as the planes of \(x\), \(y\), \(z\); and let \(4a\), 0, 0; 0, \(4b\), 0; 0, 0, \(4c\) be the coordinates of \(a\), \(b\), \(c\), and \(4\alpha\), 0, 0; 0, \(4\beta\), 0; 0, 0, \(4\gamma\) those of \(\alpha\), \(\beta\), \(\gamma\). Consider the first of the schemes above written.
\[\begin{array}{llllllll} a+\alpha, & b, & c & \text{will be} & \text{the coordinates} & \text{of the} & \text{centre of} & abc\alpha, \\ \alpha, & b+\beta, & c & \text{„} & \text{„} & \text{„} & & bc\alpha\beta, \\ \alpha, & \beta, & c+\gamma & \text{„} & \text{„} & \text{„} & & c\alpha\beta\gamma; \end{array}\]
because, as everyone knows, the centre of a pyramid is the same as that of its angles regarded as of equal weight. But again, if we define as the mid-centre the centre of the six angles of the frustum regarded as of equal weight, its coordinates will be
\[\frac{2a+2\alpha}{3},\quad \frac{2b+2\beta}{3},\quad \frac{2c+2\gamma}{3};\]
and if we substitute for each of the three centres last named points lying respectively in a right line with them and the mid-centre on the opposite side of the mid-centre and at distances from it double those of these centres themselves, these quasi-images of the centres in question will have for their coordinates
\[\begin{matrix} 0, & 2\beta, & 2\gamma, \\ 2a, & 0, & 2\gamma, \\ 2a, & 2b, & 0. \end{matrix}\]
These points are accordingly the centres of the lines \(\beta\gamma\), \(\gamma a\), \(ab\) respectively.

And a similar conclusion will apply to each of the six schemes. Hence using in general \((p, q)\) to mean the middle of the line \(p\), \(q\), and by the \NFolio{S2}{344}collocation of the symbols for three points understanding the plane passing through them, it is clear

1. That the six planes,
\[\begin{matrix} (\beta, \gamma); (\gamma, a); (a, b); & (\gamma, \alpha); (\alpha, b); (b, c); & (\alpha, \beta); (\beta, c); (c, a); \\ (\gamma, \beta); (\beta, a); (a, c); & (\alpha, \gamma); (\gamma, b); (b, a); & (\beta, \alpha); (\alpha, c); (c, b), \end{matrix}\]
will meet \emph{in a single point} which may be called the \emph{cross-centre}, being the true analogue of the intersection of the two diagonals of a quadrilateral figure in the plane.

2. That if we join this cross-centre (say \(Q\)) with \(O\) the mid-centre, and produce \(QO\) to \(G\) making \(OG=\frac{1}{2}QO\), \(G\) will be the centre of the frustum \(abc\alpha\beta\gamma\).

It may be satisfactory to some of my readers to have a direct verification of the above.

Let, then,
\[A=\frac{a^2bc-\alpha^2\beta\gamma}{abc-\alpha\beta\gamma},\quad B=\frac{ab^2c-\alpha\beta^2\gamma}{abc-\alpha\beta\gamma},\quad C=\frac{abc^2-\alpha\beta\gamma^2}{abc-\alpha\beta\gamma}.\]
A moment's reflection will serve to show that \(A\), \(B\), \(C\) are the coordinates of the centre of the frustum.

Again, the first three of the six planes last referred to will be found to have for their equations respectively,
\[\begin{aligned} \beta\gamma x+\gamma ay+abz&=2a\gamma(b+\beta), \\ bcx+\gamma\alpha y+\alpha bz&=2b\alpha(c+\gamma), \\ \beta cx+cay+\alpha\beta z&=2c\beta(a+\alpha). \end{aligned}\]
The determinant
\[\begin{vmatrix} \beta\gamma, & \gamma a, & ab \\ bc, & \gamma\alpha, & \alpha b \\ \beta c, & ca, & \alpha\beta \end{vmatrix}=(abc-\alpha\beta\gamma)^2.\]
The determinant
\[\begin{aligned} &\begin{vmatrix} \gamma a, & ab, & 2a\gamma(b+\beta) \\ \gamma\alpha, & \alpha b, & 2b\alpha(c+\gamma) \\ ca, & \alpha\beta, & 2c\beta(a+\alpha) \end{vmatrix} \\ &=2\alpha a(bc-\beta\gamma)(abc-\alpha\beta\gamma), \\ &=2\{(\alpha^2\beta\gamma-a^2bc)(abc-\alpha\beta\gamma)+(a+\alpha)(abc-\alpha\beta\gamma)^2\}. \end{aligned}\]
Hence if \(x\), \(y\), \(z\) be the coordinates of the intersection of the above-mentioned three planes,
\[\begin{aligned} x&=-2A+2(a+\alpha), \\ y&=-2B+2(b+\beta), \\ z&=-2C+2(c+\gamma); \end{aligned}\] \NFolio{S2}{345}and the same will evidently be true of the other ternary system of planes; so that all six planes intersect in a single point \(Q\), of which \(x\), \(y\), \(z\) above written are the coordinates. And the coordinates of \(O\) being
\[\frac{2a+2\alpha}{3},\quad \frac{2b+2\beta}{3},\quad \frac{2c+2\gamma}{3},\]
and those of \(G\) being
\[A,\quad B,\quad C,\]
it is obvious \(QOG\) is a right line, and \(OG=\frac{1}{2}QO\), as was to be shown.

The analogy with the quadrilateral does not end here. There is a construction\Fn{This is the mode of statement (except that the important notion of opposite points was not explicitly contained in it) which, accidentally meeting my eye in a proof sheet of some Geometrical Notes (by an anonymous author) intended for insertion in the forthcoming (if not forthcome) Number of the \emph{Quarterly Journal of Mathematics}, led to the long train of reflections embodied in this paper, which but for that casual glance would never have seen the light. The same construction, under another and somewhat less eligible form, is given in the \emph{Mathematician} (a periodical now extinct, edited by Dr Rutherford and Mr Fenwick, both of the Royal Military Academy), 1847, Vol. \textsc{ii}. p. 292, and is therein stated by the latter gentleman to have, “as he believes, first appeared in the \emph{Mechanics' Magazine}, and subsequently in the \emph{Lady's Diary} for 1830.”} for the centre of a quadrilateral still easier than that above cited, which may be expressed in general terms by aid of a simple definition. Agree to understand by the \emph{opposite} to a point \(L\) on \emph{a limited line} \(AB\) a point \(M\), such that \(L\) and \(M\) are at equal distances from the \emph{centre} of \(AB\) but on opposite sides of it; then we may affirm that the centre of a quadrilateral is the centre of the triangle whose apices are the intersection of its two diagonals (that is, the cross-centre), and the \emph{opposites} of that intersection on those two diagonals respectively. So now if we agree to understand by opposite points on a limited triangle two points in a line with the centre of the triangle and at equal distances from it on opposite sides, and bear in mind that the cross-centre of a pyramidal frustum is the intersection of \emph{either} of two distinct ternary systems of triangles which may be called the two systems of cross-triangles\Fn{From the description given previously, it will be seen that \emph{a cross-triangle} of the frustum is one which has its apices at the centres of either diagonal of any quadrilateral face and of the two edges coterminous but not in the same face with that diagonal.}, we may affirm that the centre of a pyramidal frustum is the centre of a pyramid whose apices are its cross-centre, and the opposites of that centre on the three components of either of its systems of cross-planes. This is easily seen; for if we take the first of the two systems, their respective centres will evidently be
\[\begin{matrix} \frac{4a}{3}, & \frac{2b+2\beta}{3}, & \frac{4\gamma}{3}, \\ \frac{4\alpha}{3}, & \frac{4b}{3}, & \frac{2c+2\gamma}{3}, \\ \frac{2a+2\alpha}{3}, & \frac{4\beta}{3}, & \frac{4c}{3}. \end{matrix}\] \NFolio{S2}{346}Thus the three opposites to the cross-centre whose coordinates are
\[-2A+2(a+\alpha),\quad -2B+2(b+\beta),\quad -2C+2(c+\gamma),\]
will have for their \(x\) coordinates
\[\begin{aligned} &\frac{2a}{3}-2\alpha+2A, \\ &-2a+\frac{2\alpha}{3}+2A, \\ &-\frac{2a}{3}-\frac{2\alpha}{3}+2A; \end{aligned}\]
for their \(y\) coordinates
\[\begin{aligned} &\frac{2b}{3}-2\beta+2B, \\ &-2b+\frac{2\beta}{3}+2B, \\ &-\frac{2b}{3}-\frac{2\beta}{3}+2B; \end{aligned}\]
and for their \(z\) coordinates
\[\begin{aligned} &\frac{2c}{3}-2\gamma+2C, \\ &-2c+\frac{2\gamma}{3}+2C, \\ &-\frac{2c}{3}-\frac{2\gamma}{3}+2C; \end{aligned}\]
and consequently the centre of the pyramid whose apices are the cross-centre and its three opposites will be \(A\), \(B\), \(C\), that is, will be the centre of gravity of the frustum, as was to be shown\Fn{I at one time supposed that \(a\), \(b\), \(c\); \(\alpha\), \(\beta\), \(\gamma\) formed two systems of \emph{diagonal} planes, and that there were thus two cross-centres; and dreamed a dream of the construction for the centre of gravity of the pyramidal frustum based upon this analogy, inserted (it is true as a conjecture only) in the \emph{Quarterly Journal of Mathematics}; but the nature of things is ever more wonderful than the imagination of men's minds, and her secrets may be won, but cannot be snatched from her. Who could have imagined \emph{à priori} that for the purposes of this theory a diagonal of a quadrilateral was to be viewed as a line drawn through two opposite angles of the figure regarded, not as themselves, but as their \emph{own centres of gravity}! Some of my readers may remember a signal case of a similar autometamorphism which occurred to myself in an algebraical inquiry, in which I was enabled to construct the canonical form of a six-degreed binary quantic from an analogy based on the same for a four-degreed one, by considering the \emph{square} of a certain function which occurs in the known form as consisting of two factors, one the function itself, the other a function morphologically derived from, but happening for that particular case to coincide with the function. This parallelism is rendered more striking from the fact of 4 and 6 being the \emph{numbers} concerned in each system of analogies, those numbers referring to degrees in the one theory and to angular points in the other. It is far from improbable that they have their origin in some common principle, and that so in like manner the parallelism will be found to extend in general to any quantic of the degree \(2n\), and the corresponding barycentric theory of the figure with \(2n\) apices (\(n\) of them in one hyperplane and \(n\) in another), which is the problem of a hyperpyramid in space of \(n\) dimensions. The probability of this being so is heightened by the fact of the barycentric theory admitting, as is hereafter shown, of a \emph{descriptive} generalization, descriptive properties being (as is well known) in the closest connexion with the theory of invariants. Much remains to be done in fixing the canonic forms of the higher even-degreed quantics; and this part of their theory may hereafter be found to draw important suggestions from the hyper-geometry above referred to, if the supposed alliance have a foundation in fact.}.

\NFolio{S2}{347}It is clear that these results may be extended to space of higher dimensions. Thus in the corresponding figure in space of four dimensions bounded by the hyperplanar quadrilaterals \(abcd\), \(\alpha\beta\gamma\delta\), which will admit of being divided into four hyperpyramids in twenty-four different ways, all corresponding to the type
\[\begin{matrix} a, & b, & c, & d, & \alpha, \\ b, & c, & d, & \alpha, & \beta, \\ c, & d, & \alpha, & \beta, & \gamma, \\ d, & \alpha, & \beta, & \gamma, & \delta, \end{matrix}\]
there will be a cross-centre given by the intersection of any four out of twenty-four hyperplanes resoluble into six sets of four each,---one such set of four being given in the scheme subjoined, where in general \(pqr\) means the point which is the centre of \((p, q, r)\) and the collocation of four points means the hyperplane passing through them, namely,
\[\begin{matrix} \beta\gamma\delta, & \gamma\delta a, & \delta ab, & abc, \\ \gamma\delta\alpha, & \delta\alpha b, & \alpha bc, & bca\Sic{288}, \\ \delta\alpha\beta, & \alpha\beta c, & \beta cd, & cdb\Sic{289}, \\ \alpha\beta\gamma, & \beta\gamma d, & \gamma da, & dac\Sic{290}. \end{matrix}\]
The mid-centre will mean the centre of the eight angles \(a\), \(b\), \(c\), \(d\), \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), regarded as of equal weight; and to find the centre of the hyperpyramidal frustum, we may either produce the line joining the cross-centre with the mid-centre through the latter and measure off three-fifths of the distance of the joining line on the part produced (as in the preceding cases we measured off two-fourths and one-third of the analogous distance), or we may take the four opposites of the cross-centre on the four components of any one of the six systems of hyperplanar tetrahedrons of which it is the intersection, and find the centre of the hyperpyramid so formed. The point determined by either construction will be the centre of gravity of the hyperpyramidal frustum in question. And so on for space of any number of dimensions. It will of course be seen that a general theorem of determinants\Fn{We learn indirectly from this how to represent under the form of determinants of the \(i\)th order, and that in a certain number of different ways, the general expressions \[(l_1l_2 \ldots l_i-\lambda_1\lambda_2 \ldots \lambda_i)^{i-1}\] and \[l_1\lambda_1(l_2l_3 \ldots l_i-\lambda_2\lambda_3 \ldots \lambda_i)(l_1l_2 \ldots l_i-\lambda_1\lambda_2 \ldots \lambda_i)^{i-2},\] a strange conclusion to be able to draw incidentally from a hyper-theory of centre of gravity! Thus, for example, on taking \(i=4\), we shall find \[\begin{vmatrix} bcd, & cd\alpha, & d\alpha\beta, & \alpha\beta\gamma \\ \beta\gamma\delta, & cda, & da\beta, & a\beta\gamma \\ b\gamma\delta, & \gamma\delta\alpha, & dab, & ab\gamma \\ bc\delta, & c\delta\alpha, & \delta\alpha\beta, & abc \end{vmatrix}=(abcd-\alpha\beta\gamma\delta)^3.\] And again, \[\begin{vmatrix} \alpha d(bc+c\beta+\beta\gamma), & cd\alpha, & d\alpha\beta, & \alpha\beta\gamma \\ \beta a(cd+d\gamma+\gamma\delta), & cda, & da\beta, & a\beta\gamma \\ \gamma b(da+a\delta+\delta\alpha), & \gamma\delta\alpha, & dab, & ab\gamma \\ \delta c(ab+b\alpha+\alpha\beta), & c\delta\alpha, & \delta\alpha\beta, & abc \end{vmatrix}=a\alpha(bcd-\beta\gamma\delta)(abcd-\alpha\beta\gamma\delta)^2.\] \NPar The number of these representations will not be twenty-four, that is, \(4!\), but only twelve, the half of that number, because it will easily be seen that the cycles \(abcd\), \(\alpha\beta\gamma\delta\) will lead to the same determinants, only differently arranged, as the cycles \(bcda\), \(\beta\gamma\delta\alpha\). I believe the law is, that the number of varieties of such representations is \((i)!\), or \(\frac{1}{2}(i)!\), according as \(i\) is odd or even. The expression \(ab-\alpha\beta\) at once conjures up the idea of a determinant. We now see that there is an equally natural determinantive representation, or system of representations, of \((abc-\alpha\beta\gamma)^2\), \((abcd-\alpha\beta\gamma\delta)^3\), \&c.} is contained \NFolio{S2}{348}in the assertion that for space of \(n\) dimensions there will be \(n!\) quasi-planes all intersecting in the same point, as also in the general relation connecting this point (the cross-centre) with the mid-centre and centre of gravity, of each of which it is easy to assign the value of the coordinates in the general case.

But returning to the case of the ordinary pyramidal frustum, the preceding results lead at once to an easy geometrical proof of the well-known analytical formula for finding the centre of gravity of a pyramidal frustum in the case where the base and its opposite plane are parallel.

As we know that the centre of gravity in this case is in the line joining the centres of the opposite faces, what is wanted here is merely the proportion of the segments into which this joining line is divided at the centre in question, or, in other words, the ratio to each other of the distances of the centre from the parallel faces.

Let
\[ab:\alpha\beta=bc:\beta\gamma=ca:\gamma\alpha=l:\lambda.\]
Then obviously
\[\begin{aligned} \text{vol. }abc\alpha:\text{vol. }bc\alpha\beta&=ab\alpha:b\alpha\beta=l:\lambda, \\ \text{vol. }bc\alpha\beta:\text{vol. }c\alpha\beta\gamma&=bc\alpha:c\alpha\gamma=l:\lambda: \end{aligned}\]
hence
\[abc\alpha:bc\alpha\beta:c\alpha\beta\gamma=l^2:l\lambda:\lambda^2;\]
also if \(h\) be the distance between \(abc\), \(\alpha\beta\gamma\), the distances of the centres of \(abc\alpha\), \(bc\alpha\beta\), \(c\alpha\beta\gamma\) respectively from \(abc\) will be \(\frac{h}{4}\), \(\frac{h}{2}\), \(\frac{3h}{4}\).

\NFolio{S2}{349}Hence the distance of the centre of the frustum from \(abc\) will be \(\frac{h}{4}\left(\frac{l^2+2l\lambda+3\lambda^2}{l^2+l\lambda+\lambda^2}\right)\), and so from \(\alpha\beta\gamma\) it will be \(\frac{h}{4}\left(\frac{\lambda^2+2l\lambda+3l^2}{l^2+l\lambda+\lambda^2}\right)\), agreeing with the well-known formula applicable to this case\Fn{If we agree to denote by \(a\), \(b\), \(c\); \(\alpha\), \(\beta\), \(\gamma\), the planes \(a\beta\gamma\), \(b\gamma\alpha\), \(c\alpha\beta\); \(\alpha bc\), \(\beta ca\), \(\gamma ab\) respectively, it may easily be shown that each quaternary system of planes \(a\), \(b\), \(\alpha\), \(\beta\); \(b\), \(c\), \(\beta\), \(\gamma\); \(c\), \(a\), \(\gamma\), \(\alpha\) passes through a single point; we have thus given three points which determine a plane; the intersection of this plane with the line \(a\), \(b\), \(c\); \(\alpha\), \(\beta\), \(\gamma\) is a sort of centre to the frustum, and must possess properties deserving closer investigation.}.

But I pass on to a subject of much deeper interest.

The geometrical constructions included in the preceding inquiry (such for instance as depend on the properties of \emph{centres} and \emph{opposites}), like those which occur in the more ordinary theory of the triangle and pyramid, at once suggest the existence of descriptive propositions in which harmonic centres and harmonic opposites, and in general harmonic multiplications and divisions, take the place of the corresponding arithmetical operations.

To make my meaning perfectly clear, let us conceive a fixed plane; and by a harmonic succession of points \(A\), \(B\), \(C\), \(D \ldots\) in a line meeting the fixed plane\Fn{It will of course be understood that in dealing with figures lying in the same plane, a line of relation (namely, the intersection of the plane of relation with the plane of the figures) may be substituted instead of the former plane, since the distances from the one and the other are in an invariable ratio; and so for different segments in a right line, we may substitute a point of relation on the line itself instead of the plane. I deal with a plane of relation as comprising implicitly all the subordinate cases; were it required to go out into space of four or a higher number of dimensions, it would of course become necessary to deal with hyper-planes of relation.} (which we may term the plane of relation) in \(O\), let us understand that \(ABCO\), \(BCDO\), \&c. form so many harmonic systems of points; \(B\) may be then called a harmonic centre of \(AC\), \(A\) and \(C\) opposites to \(B\); also we may call \(AB\), \(BC\) harmonic steps of the succession, so that by multiplying a line \(AB\) \(n\) times, or making \(AX\) equal to \(n\) times \(AB\), we are constructing the point \(X\) to which \(A\) will be transferred by \(n\) harmonic steps, of which \(AB\) is the first; and by \(n\)-secting a line \(AX\), we mean finding a point \(B\) in it such that a succession of \(n\) harmonic steps, commencing with \(AB\), will carry \(A\) to \(X\).

In all this there is of course nothing new: these principles are familiar to all geometers, and have received their fullest development at the hands of Professor Cayley. We know \emph{à priori} that the descriptive properties included in the preceding (or similar) constructions, such, for example, as that the six cross-triangles of a frustum all meet in a point, will remain true when, adopting a fixed plane of relation, we substitute harmonic centres in respect to that plane in lieu of arithmetical centres\Fn{Geometers have long been familiar with the idea of the \emph{pole} or \emph{harmonic centre} of a triangle in respect to a line in its plane; the principles now about to be developed will enable us to attach a precise signification to the \emph{pole} or \emph{harmonic centre} of every geometrical figure of any form whatever.}. Or, again, we may affirm that \NFolio{S2}{350}the lines joining the harmonic centres of the opposite edges of a tetrahedron will all \emph{intersect} and \emph{harmonically} bisect each other, and so on. But what is further wanted, and what I will proceed to supply, is a firm quantitative basis to this enlarged theory, so formed as that we shall be able in the general case to follow step by step the reasoning used in the common theory where the plane of relation goes off to infinity, and to assign to every point determined in the general constructions as distinctive a character as it possesses in the special ones. This may be done by the aid of very elementary considerations, which I proceed to unfold, and which will be seen at once to bring the general or perspective theory under the dominion of the so-called integral calculus or calculus of continuity.

The arithmetical centre of two \emph{points} \(A\), \(B\) is the centre of gravity of two equal atoms at \(A\) and \(B\); let us then so assign the weights of the atoms \(A\), \(B\) in the general case as to make their centre of gravity fall on the harmonic centre: this may evidently be done by considering their weights as proportional to their inverse distances from the plane of relation, and accordingly we shall understand by the weight of an atom at any point a quantity proportional to its inverse distance from the plane of relation. But, moreover, the centre of gravity of the homogeneous line \(AB\) ought to fall at this same point, which we may if we please consider as an inference at the limit from the same thing being true for equal atoms at distances dividing the line into any even number of equal parts. Hence in the general analogical theory we must take the infinitesimal intervals of our atoms at points in \emph{harmonic} succession.

Let \(P\), \(Q\), \(R\) be any three such points, and let \(x\), \(x+dx\), \(x+2dx+d^2x\) be their respective distances from the plane of relation; and let \(q\) be the \emph{frequency} at \(P\), that is a quantity proportional to the number of atoms which occur in a given infinitesimal space about \(P\); then evidently \(qdx\) is constant, and \(qd^2x+dxdq=0\); but by virtue of the harmonic relation between \(P\), \(Q\), \(R\), we have
\[(x+2dx+d^2x)(dx)=x(dx+d^2x),\]
or
\[xd^2x=2(dx)^2,\text{ or }-\frac{dq}{q}=2\frac{dx}{x},\]
that is \(q\) varies as
\[\frac{1}{x^2}.\]
Moreover the weight of each atom varies as \(\frac{1}{x}\), hence the \emph{density} of any element in a line must be taken to vary as the inverse cube of its distance from the plane of relation.

Let us now endeavour to obtain the law of density for any element of a \emph{plane}. Let \(O\), \(O'\) be any two points in the line in which the plane in \NFolio{S2}{351}question meets the plane of relation, and let the plane be divided into infinitesimal elements similar to \(PQSR\) in the figure by pencils whose rays are in harmonic succession proceeding from \(O\) and \(O'\); then one atom belongs to every such element, which will be the analogue of a rectangular element in the common theory; but the area of this element, as compared with any similar element, say \(P'Q'S'R'\) in the infinite sector \(QOS\), varies as
\[OP.RS+OR.PQ,\]
where \(PQ\), \(RS\), by what has been last shown, vary as the square of the distance of the element from the plane of relation, and \(OP\), \(OR\) vary directly as the distance; hence the \emph{frequency} of the atoms at any element in \emph{either sector} will vary as the inverse cube of its distance from the plane of relation, and hence this will be the law of frequency for elements all over the plane, and is irrespective of the particular positions of \(O\), \(O'\); and consequently, the density being proportional to the product of the frequency of the atoms by their atomic weights, the law of density is that it varies about any point as the inverse \emph{fourth} power of its distance from the plane of relation. In like manner, by taking three points \(O\), \(O'\), \(O''\) in the plane of relation and dividing space into solid elements by plane bundles passing through \(OO'\), \(OO''\), \(O'O''\) respectively, it may be proved that the law of density for a solid figure will be that it varies as the inverse \emph{fifth} power of the distance from the plane of relation\Fn{The law of density for a solid is the inverse fifth power, for an area the inverse fourth power, and for a line the inverse third power. Here we must stop, for a \emph{point} is that which has no parts: we can speak of the law of atomic \emph{weights} at a point, but not of density, for the latter implies the existence of \emph{elements} which are wanting to the point. In a hyper-ontological sense there would be no objection to saying that for an element of a point the law of density in this theory is as the inverse square, always remembering that no such element exists.}.

\FigLine{\Fig{S2_351}{}}
Atoms whose weights vary inversely as their distances from the plane of relation may be termed \emph{like} atoms; lines, areas, and solids whose elements vary in \emph{density} inversely as the cubes, fourth powers and fifth powers respectively, may be termed \emph{qualiform} figures, or figures of \emph{qualiform} density, the terms \emph{like} and \emph{qualiform} being adopted as the closest analogues to \emph{equal} and \emph{uniform}. It now becomes true, and may easily be verified, that \NFolio{S2}{352}the centres of gravity of a \emph{qualiform} finite line, triangle, and tetrahedron are respectively identical with the centres of gravity of \emph{like} atoms placed at their apices\Fn{As regards the finite line, these results may be very easily verified by the integral calculus. For the triangle, it may be made to depend on the preceding case by drawing from the point where the direction of any side intersects the plane of relation, rays dividing the triangle into infinitesimal portions; the centre of gravity of every one such portion will easily be seen to be in the right line joining the harmonic centre of the intersecting side with the opposite angle; and an analogous method applies to the tetrahedron. \NPar The same results may also be obtained analytically. Thus, for example, for a qualiform triangle whose apices are distant \(h\), \(k\), \(l\) from the opposite sides, and \(\frac{1}{\alpha}\), \(\frac{1}{\beta}\), \(\frac{1}{\gamma}\) from the plane of relation, the distances of the centre of gravity from the respective sides will be \[\frac{h\alpha}{\alpha+\beta+\gamma},\quad \frac{k\beta}{\alpha+\beta+\gamma},\quad \frac{l\gamma}{\alpha+\beta+\gamma}.\] The masses, say \(M\), of a qualiform line, triangle, or tetrahedron, using \(\alpha\), \(\beta\); \(\alpha\), \(\beta\), \(\gamma\); \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) for the inverse distances of the apices from the plane of relation, and \(V\) for the length, area, or volume, in the three cases respectively become expressible under the very noticeable forms \[\frac{\alpha+\beta}{2}\alpha\beta V,\quad \frac{\alpha+\beta+\gamma}{3}\alpha\beta\gamma V,\quad \frac{\alpha+\beta+\gamma+\delta}{4}\alpha\beta\gamma\delta V,\] their moments in respect to the plane of relation being respectively \[\alpha\beta V,\quad \alpha\beta\gamma V,\quad \alpha\beta\gamma\delta V;\] so that the \emph{mean} density \(\frac{M}{V}\) is in each case a simple symmetric function of the atomic weights of the apices (it being of course understood that the \emph{absolute} atomic weight and frequency are each taken as unity). As the same figure may be variously partitioned, and the sum of the component areas and of their moments is unaffected by the mode of partition, the preceding formulæ obviously give rise to, or imply the existence of, a class of purely geometrical theorems relating to systems of points. It may be here observed that the moment of a qualiform figure in respect to its plane of relation represents the size, so to say, of (that is, the number of atoms contained in) the single molecule which, placed at the centre of gravity, will be the statical equivalent of such figure; for if \(n\) be this number, and \(d\) the distance of the centre from the plane of relation, and \(w\) the weight of the figure, since the atomic weight is \(\frac{1}{d}\), we must have \(\frac{n}{d}=w\), or \[n=dw=\text{moment of }w\text{ in respect to the plane of relation.}\] So in like manner, wherever the plane of relation is situated, two molecules \(A\) and \(B\), placed at two \emph{points}, will be equivalent to the molecule \(A+B\) placed at their centre of gravity.}; and so every known or discoverable theorem whatever relating to the centre of gravity of uniform figures bounded by right lines or planes becomes immediately transferable to that of \emph{qualiform} figures of the same kind. Thus, to take a most simple example, since the centre of gravity of a parallelogram is at the intersection of its diagonals, it must be and is true that the centre of gravity of a quadrilateral whose density at any point varies as the inverse fourth power at\Sic{291} that point from the line joining the intersections of its two pairs of opposite sides, will also be at the intersection of the diagonals of that figure. I am informed by Professor Cayley that a somewhat analogous consideration of altered density has been employed by our eminent friend Professor William Thomson in his theory of images, in reference to the distribution of electricity, given in \emph{Liouville's Journal}.

\NFolio{S2}{353}It is an easy inference\Fn{It may here also incidentally be noticed that the area of the primitive of any perspective projection of a figure in a given plane is proportional to the \emph{attraction} exercised upon it by the object plane indefinitely extended, the force of attraction between any two elements being supposed to vary inversely as the fifth power of the distance.} from what has been established concerning the law of \emph{frequency}, that if in the perspective of any plane figure, by tinting or relief, we express the degree of crowding of any element, and proportion the tint or elevation to the inverse \emph{cube} of its distance from the vanishing line, then any portion of the picture will accurately represent (and indeed if we use relief, the \emph{volume} or weight of such portion will be strictly proportional to) the area (or its weight) of the corresponding part in the object plane. Supposing different object planes to be represented in perspective on the same picture plane, with liberty for the position of the eye to vary, it may be shown without difficulty\Fn{For if we take \(T\) the trace of an object line, \(V\) its vanishing point, and through \(O\) (the eye) draw \(OPp\) meeting \(TV\) in \(P\) and the object line in \(p\), \(Tp\) the quantity of \(TP=\frac{\mu TP}{TV.PV}\), so that \(\mu=TV\frac{Tp}{TP}PV=TV.OV\); and again, if \(tTt'\) be the trace of an object plane, \(V\) the foot of the perpendicular from \(O\) on the vanishing line \(VT\) perpendicular to \(tTt'\), \(P\) a point in \(VT\), and \(p\) the point where \(OP\) meets the object plane, we have \(tpt'\) (the quantity of \(tPt'\))\(=\mu\frac{tPt'}{TV.TV.PV}\), or \[\mu=TV^2.\frac{tpt'}{tPt'}.PV=TV^2.\frac{Tp}{TP}.PV=TV^2.OV.\] The preceding calculations assume the expressions \(\mu\alpha\beta\), \(\mu\alpha\beta\gamma\) applicable to a linear and triangular space, given in a preceding footnote.} that if the \emph{absolute} intensity of tint or relief for any object plane varies as the square of the distance of its trace upon the picture plane from its vanishing line, and as the first power of the distance of the eye from the same line, the ratio between corresponding portions of object and picture will be alike for every plane.

In the corresponding problem for right lines, the relief or tint of any element in the perspective of a given right line must vary as the inverse square of the distance from the vanishing point, and the absolute intensity for different lines must vary as the product of the distance between the trace and the vanishing point into the distance of the eye from that point. In \emph{barycentric} perspective we have seen the further consideration of atomic weight enters, so that the density follows the law of the inverse fourth and third powers for planes and lines respectively, instead of third and second powers as in geometrical perspective; in fact in the geometrical theory the quantities visibly represented correspond to the \emph{moments}\Fn{And consequently if, in the pictorial representation of any plane surface, there is taken a triangular patch of given area, the quantity in the object corresponding thereto will vary inversely as the product of the distances of the three angles of the patch from the vanishing line,---a proposition in perspective which I imagine to be new, and at all events is certainly little known. This may be applied to determine instantaneously the area of an ellipse of which the perspective projection is a circle of radius \(r\), and whose centre is at the distance \(h\) from the vanishing line. Writing \(\mu\) equal to the distance of the vanishing line from the eye, multiplied by the square of its distance from the trace of the ellipse upon the plane of the circle, the area of the ellipse (regarded as made up of infinitesimal sectors with the centre of the projection for their common vertex) becomes \[\int_0^{2\pi}d\theta\frac{\frac{1}{2}\mu r^2}{h(h-r\sin\theta)^2}=\frac{\mu\pi r^2}{h^3\left[1-\left(\frac{r}{h}\right)^2\right]^{\frac{3}{2}}}=\frac{\mu\pi r^2}{(h^2-r^2)^{\frac{3}{2}}};\] so that the area of any ellipse in a \emph{given} plane, the perspective representation of which ellipse is a circle, will vary directly as the area of the circle, and inversely as the cube of the tangent drawn to meet it from the orthogonal projection of its centre on the vanishing line. More generally, if the figure in the plane of projection be an ellipse with semiaxes \(a\), \(b\), eccentricity \(e\), inclination of minor axis to vanishing line \(\alpha\), and distance of one of its foci from that line \(h\), then calling \(V\) the area of the primitive and \(\mu\) the absolute ratio between a primitive element and its projection, we shall have \[V=\frac{\mu}{2h}\int_0^{2\pi}d\theta\frac{r^2}{(h-r\sin\theta)^2},\text{ where }r=\frac{a(1-e^2)}{1+e\sin\theta}.\] This integration may be performed with extreme facility, and gives \[V=\mu\pi ab[h^2+2hea\cos\alpha-a^2(1-e^2)]^{-\frac{3}{2}},\] say \[\frac{\mu}{D^3}\pi ab,\] where to find \(D\) we may use the following construction:---\emph{Draw a circle in the plane of, and concentric with, the projection, and such that a common tangent to the two shall be parallel to the vanishing line, and from the foot of the perpendicular upon that line from the centre draw a tangent to the circle, the length of the tangent so drawn will be \(D\)}; so that the area of any ellipse will be to the area of its perspective projection as the product of the square of the distance of the trace into that of the eye from the vanishing line is to the cube of the tangent just described,---a very remarkable proposition in perspective, if new. By varying the origin of our polar coordinates, as by taking it, for instance, at the centre of the projection or any other point, we may obtain a new class of definite integrals of known values, and which it might be exceedingly difficult to determine by any direct method. It may be added that all ellipses in the same plane will bear a constant ratio to their projections if these latter have a common tangent parallel to the vanishing line, and their centres be in another line also parallel to the same.} in respect to \NFolio{S2}{354}the vanishing line of the quantities visibly represented in the barycentric theory\Fn{The above statements, combined with the varying law of \emph{frequency}, amount to the following propositions in perspective:--- \NPar 1. If \(O\) be a \emph{linear} element, \(P\) its perspective representation, \(H\), \(h\) the distances of the eye and \(P\) from the line of \(O\), and \(d\) of the eye from the line of \(P\), then \[O:P::dH:(H-h)^2.\] \NPar 2. If \(O\) be a \emph{plane} element, \(P\) its perspective, \(H\), \(h\) the distances of the eye and \(P\) from the plane of \(O\), and \(d\) the distance of the eye from the plane of \(P\), then \[O:P::dH^2:(H-h)^3.\] \NPar These formulæ would become necessary in applying (as might be done perhaps advantageously) in some cases the integral calculus to the quantification of curved lines and surfaces by a perspective method more general than the one in ordinary use, which is essentially a method of orthogonal projection.}.

I have termed this a theory of barycentric perspective, because it includes a method whereby the centre of gravity of a plane figure is retained in perspective with the centre of gravity of its projection; by what has preceded, \NFolio{S2}{355}it appears that this may be effected by regarding its projection, not as of uniform density, but of a density following the law of the inverse cube of the distance. From this it follows that the distance of the perspective position in the picture of the centre of gravity of the primitive from the vanishing line becomes immediately known by a process of differentiation when the area of the primitive is expressed as a function of the distance of any arbitrarily fixed point in the plane of projection from the vanishing line. For if this area, which is the moment of the qualiform projection in respect to the vanishing line, be called \(M\), and the mass of the same be termed \(Q\), and if \(h\), \(d\) be the distances of the origin and of the centre of gravity from the vanishing line, we have \(d=\frac{M}{Q}\), where
\[\begin{aligned} M&=\mu\int_0^{2\pi}\frac{r^2d\theta}{(h-r\sin\theta)^2h}, \\ Q&=\frac{1}{3}\mu\int_0^{2\pi}\frac{r^2d\theta}{(h-r\sin\theta)^2h}\left(\frac{1}{h-r\sin\theta}+\frac{1}{h-r\sin\theta}+\frac{1}{h}\right); \end{aligned}\]
hence
\[Q=-\frac{1}{3}\frac{dM}{dh},\]
and
\[d=\frac{\frac{1}{3}M}{\frac{dM}{dh}}\Sic{292}.\]

Thus, for example, if we wish to find the perspective position of the centre of gravity of the primitive of a given elliptic projection, we have found in a preceding footnote,
\[M=\mu(h^2+2hae\cos\alpha+a^2e^2-a^2)^{-\frac{3}{2}};\]
hence
\[d=\frac{h^2+2hae\cos\theta+a^2e^2-a^2}{h+ae\cos\alpha}\Sic{293};\]
or, calling \(R\) the radius of the circle concentric with the given projection, and having with it a common tangent parallel to the vanishing line, and \(H\) the distance of the centre of this circle from that line, \(d=\frac{H^2-R^2}{H}\), an equation the geometrical interpretation whereof is readily obtained.

More generally, if we take \(x\cos\alpha+y\sin\alpha-h=0\) as the equation to the vanishing line, using, as before, \(M\) to denote the moment of the qualiform projection in respect to that line (well worthy in this theory of being termed the principal moment), or, which is the same thing, the area of the primitive, and take \(M_x\) for the moment of the same in respect to the axis of \(y\), we shall have
\[\begin{aligned} M&=\iint\frac{dxdy}{(x\cos\alpha+y\sin\alpha-h)^3}, \\ M_x&=\iint\frac{dxdyx}{(x\cos\alpha+y\sin\alpha-h)^4}, \end{aligned}\] \NFolio{S2}{356}from which it is easy to deduce
\[M_x=\cos\alpha\left(M+\frac{1}{3}h\frac{d}{dh}M\right)+\frac{1}{3}\sin\alpha\frac{d}{d\alpha}M;\]
and consequently \(\frac{M_x}{Q}-h\cos\alpha\), which is the distance of the perspective of the centre of gravity of the primitive in the direction of \(x\) from the foot of the perpendicular from the assumed origin upon the vanishing line, will be
\[\frac{3\cos\alpha.M+\sin\alpha\frac{dM}{d\alpha}}{\frac{dM}{dh}}.\]
And thus we are led to the remarkable proposition, that when we know the area of the primitive in terms of the parameters of its vanishing line, we can completely determine the perspective position of its centre of gravity by means of processes of differentiation only; so that a method closely akin to (if not identical with) that of potentials in the theory of attraction has a necessary place also in the theory of perspective.

If, as is most convenient, we fix the perspective of the centre of gravity of the object figure by its distance from the vanishing line and its distance from the line through the origin perpendicular to the vanishing line, we see, by making \(\alpha\) successively zero and \(\frac{1}{2}\pi\) in the above formula, that these distances are \(\frac{3M}{\frac{d}{dh}M}\) and \(\frac{\frac{d}{d\alpha}M}{\frac{d}{dh}M}\) respectively\Fn{In the case of the ellipse, we have found in a preceding footnote, \[M=\mu(h^2+2aeh\cos\alpha+a^2e^2-a^2)^{\frac{3}{2}}\Sic{294},\] so that \[\begin{aligned} \frac{3M}{\frac{d}{dh}M}&=\frac{h^2+2eah\cos\alpha+a^2e^2-a^2}{h+ea\cos\alpha}=y, \\ \frac{\frac{dM}{d\alpha}}{\frac{dM}{dh}}&=\frac{ea\sin ah}{h+ea\cos\alpha}\Sic{295}=x, \end{aligned}\] where \(y\) and \(x\) are the coordinates of the point referred to in the text, if we take the vanishing line and a line perpendicular thereto from the focus for the axes of \(x\) and \(y\). Consequently, if we remove the origin of coordinates to the centre of the ellipse, preserving the directions of the axes, and call \(x'\), \(y'\) the new coordinates, we shall have \[\begin{aligned} x'&=ae\sin\alpha-x=\frac{a^2e^2\sin\alpha\cos\alpha}{h+ae\cos\alpha}, \\ y'&=h+ae\cos\alpha-y=\frac{a^2[1-e^2(\sin\alpha)^2]}{h+ae\cos\alpha}, \\ \frac{y'}{x'}&=\frac{1-e^2(\sin\alpha)^2}{e^2\sin\alpha\cos\alpha}, \end{aligned}\] which may easily be shown to be the equation to the diameter drawn to the point of the ellipse where the tangent is parallel to the vanishing line; and consequently the perspective of the centre of gravity of the original lies in this diameter, as evidently it ought to do, since every infinitesimal slice of the \emph{qualiform} area contained between parallels to the vanishing line is of uniform density throughout, and is bisected by the diameter conjugate to the direction of that line.}. Analogous results may be obtained for \NFolio{S2}{357}solid figures, substituting the more general notion of homography for that of perspective, as will more fully appear in the sequel.

Remembering that \(M\) is the area of the primitive plane object, it seems to result as an indirect inference from the preceding theory, that whenever we can determine the area of an oval section (whether the bounding curve be the whole or a part of the curve of section) of an algebraical cone, then we can determine the position of the centre of gravity of that oval in its own plane by processes of differentiation only; and, \emph{mutatis mutandis}, the same conclusion will admit of extension to solids bounded by algebraical surfaces; so that \(\iint dxdy\) or \(\iiint dxdydz\) being given, subject to certain conditions of limit, \(\iint(ax+by)dxdy\), \(\iiint(ax+by+cz)dxdydz\), subject to the same conditions, become known by algebraical and differentiation processes only, and so obviously for any number of variables\Fn{The inference made hesitatingly in the text, upon further reflection appears to me perfectly clear, and will become so, I think, to the reader with the aid of a few words of explanation. \NPar Let \(Q\) be a closed curve of the kind supposed lying in a plane which will be treated as a constant plane of projection; and for greater simplicity, and in order to steady the ideas, imagine that the vanishing plane (meaning thereby the plane passing through the eye and the vanishing line), and the plane of the object to be put in perspective, are retained at a constant distance from each other and always perpendicular to the picture plane, and also that the height of the eye above the vanishing line is invariable. Take any fixed line and point in the picture \(Q\), and determine the equation to the curve boundary of its primitive \(O\) corresponding to a given distance \(h\) between the fixed point and the variable vanishing line and to a given angle of inclination \(\alpha\) between the fixed line and this variable line. Then by hypothesis the area of \(O\), say \(M\), is known in terms of its coefficients, which will be known functions of \(\alpha\) and \(h\); hence \(\frac{dM}{d\alpha}\) and \(\frac{dM}{dh}\) are known, and consequently the position of the perspective of the centre of gravity of \(O\) on the picture is known; and from this the position of that centre in its own plane can be constructed, and therefore will have been found by aid of algebraical and differentiation processes only, as was to be shown. \NPar The above explanation may be made still more distinct if we suppose that we \emph{begin} with an object \(\Omega\) (the curve for which is expressed by an equation in its most general form), wherein we have, say, \(\alpha=0\) and \(h=1\); that from this we deduce the equation of \(P\Sic{296}\) in the preceding investigation, and from \(P\Sic{297}\) pass to \(O\) as before; then, having found the coordinates of the perspective of the centre of gravity of \(O\) as functions of \(h\) and \(\alpha\), make \(\alpha=0\), \(h=1\), and pass back to the coordinates of the centre of gravity in \(\Omega\), of which the centre of gravity last named then becomes the perspective.}.

\UnitStart{66}{PAPER 66}{66. Note on a Theorem of the Integral Calculus}
\NFolio{S2}{358}\PaperTitle{Note on a Theorem of the Integral Calculus}
\SourceLine{\emph{Philosophical Magazine}, \textsc{xxvi}. (1863), pp. 293, 294.}
I \textsc{propose} briefly to lay before the mathematical readers of the Magazine a wide generalization, and at the same time a more precise statement, of the theorem contained at the close of my paper in the last Number. The theorem, as therein enunciated, was drawn from geometrical considerations, it having first manifested itself dimly to the author by a sort of indirect reflection from a metrical theory of perspective. I have since obtained a very easy proof of it in its extended form, which in spirit amounts to a free algebraical paraphrase of the method indicated in the final footnote of the paper in question. The ultimate form of the perfected theorem is particularly interesting from its simplicity of application, and from its connexion with the grand and growing theory of invariants. The proof of it will appear in its proper place in the continuation of the paper in which, in its incipient state, it first came to light\Fn{Strange cradle this for the inception of a quasi-invariantive theory of integration, “A geometrical construction of the centre of gravity of a truncated pyramid”! Où la vérité va-t-elle se nicher?}.

\emph{Theorem.}---Let a figure, whether plane, solid, or hyperspatial, be supposed to be limited by a locus or loci defined by one or more algebraical equations, not necessarily the most general of their respective degrees, but each at least the most general of its degree and kind\Fn{By \emph{kind} I mean descriptive character, that is such character as is not affected by perspective or homographical deformation. Thus, for example, the case of a cone may be treated apart from the more general case of a surface of the second degree. So, again, a curve of the third degree with a multiple point, or having one or both of its fundamental invariants zero, may be treated apart from the case of a general cubic curve.}, and let the density at any point of the figure be any \emph{homogeneous} function of the coordinates, and let the mass of such figure be supposed to be known in terms of the constants which enter into the defining equations; next let the density at each point of the mass be multiplied by a new factor, which may be any rational integral homogeneous function of the coordinates. Then the theorem affirms that the expression \NFolio{S2}{359}for the new mass may be obtained by operating upon the expression for the original one with differential operators precisely identical with combinations of certain of those which serve to define an invariant of the given system of equations, and which will be found set forth in my paper “On the Calculus of Forms,” in the \emph{Cambridge and Dublin Mathematical Journal}\Fn{The partial differential equations for invariants, covariants, and contravariants will be found therein stated with absolute generality for any number of functions and any number of variables. Dr Aronhold, in the last Number of \emph{Crelle's Journal}, states erroneously that these equations were given by me for binary functions only, and subsequently generalized by Cayley and Clebsch.}. Thus, for example, by means of the known expressions for the area or content of a triangle, ellipse, pyramid, ellipsoid, or cone, this theorem enables us by differentiation and algebraical processes alone to obtain the parameters which define the centres of gravity, moments of inertia, principal axes, \&c., of such figures.

I must add an important observation, namely, that the theorem remains true when one of the defining equations (supposing there to be more than one), instead of being the most general of a certain degree and kind, is affected with arbitrary numerical coefficients (zeros or others), provided only that it be \emph{homogeneous} in the variables. Again, the theorem continues to hold when the original density, instead of being a homogeneous function of the variables, is such function multiplied by any Covariant of the defining equations taken separately or in groups---using the word covariant in its most extended sense, so as to comprehend fractional and irrational as well as integral forms,---the only effect of the introduction of such new factor into the density being to modify the form of the differential operators. There are certain very special cases, to which it is not necessary to allude here in detail, in which the theorem becomes illusory: such will be the case, for example, for a plane area when the given density is a homogeneous function in the variables of the negative degree 3, and for a solid content when that density is of the negative degree 4\Fn{A similar method applied to \emph{extents} (as curves, surfaces, \&c.) gives rise to curious theorems. Thus I find that the mass of a plane curve affected with a density varying at each point as the square of the cosine of the inclination of the curve to a fixed line, is a differential derivative of the length of the curve. So, again, the moment of inertia of a curve in respect to any axis perpendicular to its plane, is a differential derivative of its moment in respect to an arbitrary line in its plane.}.

\UnitStart{67}{PAPER 67}{67. Theorem on the Limit to the Number of Real Roots of a Class of Algebraic Equations}
\NFolio{S2}{360}\PaperTitle{Theorem on the Limit to the Number of Real Roots of a Class of Algebraic Equations}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lviii}. (1864), pp. 494, 495.}
Let \(u_1\), \(u_2\), \(\ldots\), \(u_n\) be linear functions of a single variable with real coefficients, and suppose we have the equation
\[\lambda_1u_1^{2i}+\lambda_2u_2^{2i}+\ldots+\lambda_nu_n^{2i}=0;\]
it is obvious that if the coefficients \(\lambda_1\), \(\lambda_2\), \(\ldots\), \(\lambda_n\) all have the same sign, the number of real roots is zero.

In general, suppose that there are \(r\) signs of one kind and \(s\) of the opposite kind. If \(r\) is no greater than \(s\), we may speak of \(r\) as the smaller number of like signs in the sequence \(\lambda_1\), \(\lambda_2\), \(\ldots\), \(\lambda_n\); we can then assert that the number of real roots in the given equation can never exceed twice the smaller number of like signs among its coefficients \(\lambda\).

I believe this proposition is new, but it is only a very special consequence of the more specific theorem that follows:

Let \(c_1\), \(c_2\), \(\ldots\), \(c_n\) be an increasing or decreasing sequence of real quantities, and let the equation
\[\lambda_1(x+c_1)^m+\lambda_2(x+c_2)^m+\ldots+\lambda_n(x+c_n)^m=0.\]
be given. Form the sequence \(\lambda_1\), \(\lambda_2\), \(\ldots\), \(\lambda_{n-1}\), \(\lambda_n\), \((-1)^m\lambda_1\): I say that the number of real roots in the given equation cannot exceed \emph{the number of variations of sign} in this sequence, and as a corollary we easily infer that this number can in no case exceed twice the smaller number of like signs when \(m\) is even, or twice that number plus one when \(m\) is odd.

It is good to notice that the specific maximum number of real roots given by the \emph{particular} sequence \(\lambda_1\), \(\lambda_2\), \(\ldots\), \(\lambda_n\), \((-1)^m\lambda_1\) \emph{does not change} when we transform the given equation by applying any real homographic substitution to the variable \(x\), so that we may say that each \emph{specific maximum} is a number that plays the part of an \emph{invariant}. This is not so when we use the ordinary method of limiting the number of real roots of \(fx=0\) by considering the number of imaginary roots of \(f'x=0\).

\UnitStart{68}{PAPER 68}{68. On an Extension of the Theory of Algebraic Equations}
\NFolio{S2}{361}\PaperTitle{On an Extension of the Theory of Algebraic Equations}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lviii}. (1864), pp. 689--691.}
Some inquiries I have made quite recently into the rule Newton gave without proof in the \emph{Arithmetica universalis} (see the chapter \emph{De resolutione æquationum}) for finding an inferior limit to the number of imaginary roots of an equation have compelled me to recognize the existence of a new and very interesting kind of algebraic equation, exactly as general as ordinary equations and enjoying properties altogether analogous to theirs.

These are equations in which, working inward from the two ends of the function set equal to zero, the coefficients pair off as conjugate quantities of the forms
\[\lambda+i\mu,\quad \lambda-i\mu,\]
except (in equations of even degree) for the middle coefficient, which stands alone and is necessarily real.

Such an equation can be put in the form
\[U+iV=0,\]
and, supposing that every algebraic factor common to \(U\) and \(V\) has first been removed, it can be called a conjugate equation. Conjugate equations so defined can have neither real roots nor pairs of imaginary roots of the form
\[\rho e^{i\theta},\quad \rho e^{-i\theta};\]
nevertheless, their roots, like those of ordinary equations, fall into two classes, namely solitary roots and associated roots. These two classes are each of the same order of generality. The solitary roots will be complex quantities with unity \NFolio{S2}{362}as their modulus, that is, of the form \(e^{i\theta}\); the associated roots will be complex quantities whose ratio is real and whose moduli are reciprocals, that is, of the form
\[\rho e^{i\theta},\quad \frac{1}{\rho}e^{i\theta}.\]

It goes without saying that the solitary roots are the analogues of the real roots, and that the associated roots are the analogues of the imaginary roots of ordinary equations. In a conjugate form of degree \(n\), as in an ordinary form of the same degree, the number of parameters is obviously \(n+1\). All their invariants (apart from the factor \(i\) in some of them) will be real, and all their forms, invariants of derivatives, covariants, contravariants, etc., will themselves be conjugate forms.

The fundamental theorems and properties of ordinary equations recur (without exception) in suitably modified form in the theory of conjugate equations; I cite as examples the rule for telling whether the number of real roots between two real quantities is even or odd, the relation between the positions of the real roots of equations and those of their differential derivatives, the theorems for finding the number or a limit to the number of real roots, and in particular Sturm's rule and Newton's wonderful and as yet unproved rule. I must add, as an aid to this kind of inquiry, a theorem giving a law of inertia for quadratic forms (in any number of variables) subject to substitutions that may be called conjugate rather than real.

It is not without interest to notice that just as the roots of ordinary equations can be represented geometrically by solitary points on a straight line and by points associated in pairs at equal distances on opposite sides of that line, so that the latter points are, so to speak, optical images of one another with respect to the line, so the roots of conjugate equations, represented geometrically, fall into single points on the circumference of a circle of unit radius and points that lie in pairs on the same rays at reciprocal distances from the center, and that are thus, to use Mr. William Thomson's language, electrical images of one another. These principles will shortly be developed in a supplement to the Memoir on Newton's theorem that I have already cited and that I recently read before the Royal Society of London.

\UnitStart{69}{PAPER 69}{69. On an Extension of the Theory of Algebraic Resultants}
\NFolio{S2}{363}\PaperTitle{On an Extension of the Theory of Algebraic Resultants}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lviii}. (1864), pp. 1074--1079.}
I propose to say a few words about a new, very well-defined class of invariants belonging to the order of combinants and having important applications to geometry. To fix our ideas, let us imagine a system of surfaces, each of any degree. Let us begin with the case of four surfaces. In general, they will not meet: for them to do so, a condition must be satisfied by the coefficients, or, if you prefer, a certain function of the coefficients of the equations representing the surfaces must vanish.

Let us pass to the case of three surfaces: these surfaces will intersect in a system of points that will in general all be distinct. But two of these points may coincide, that is, the three surfaces will meet at two consecutive points, or, if you prefer, all three will be touched by the same straight line; for this to happen a certain function of the coefficients must vanish, and for the moment that function has no name. Let us go on and remove one more surface. The two surfaces that remain will intersect in a curve that in general has no singularity. But the curve may have a double point, in which case the two surfaces will be touched by the same plane. For this to happen a certain function of the coefficients must vanish, and since it expresses the condition for tangency, our great geometer Mr. Cayley has proposed to name it the \emph{tact-invariant}.

We can express in a general form the nature of the analytic conditions that must be satisfied in all these cases, and in the most general case, where there are \(i\) functions \(U_1\), \(U_2\), \(\ldots\), \(U_i\) of \(n\) variables \(x_1\), \(x_2\), \(\ldots\), \(x_n\). Let us write
\[\begin{gathered} U_1=0,\quad U_2=0,\quad \ldots,\quad U_i=0, \\ \lambda_1\delta U_1+\lambda_2\delta U_2+\ldots+\lambda_i\delta U_i=0, \end{gathered}\]
\NFolio{S2}{364}where \(\lambda_1\), \(\lambda_2\), \(\ldots\), \(\lambda_i\) are indeterminate quantities. Since
\[\delta U=\frac{dU}{dx_1}\delta x_1+\frac{dU}{dx_2}\delta x_2+\ldots+\frac{dU}{dx_n}\delta x_n,\]
this last equation gives rise to \((n-i+1)\) independent equations: the total number of homogeneous equations to be satisfied in the \(n\) variables will therefore be
\[(n-i+1)+i=n+1.\]
For this to be possible in the general case of such a number of equations in such a number of variables, two conditions on the coefficients would have to be satisfied; but in the present case one is enough, because there will always be a syzygetic relation between the equations. When there is only one function \(U\), the equation \(U=0\) becomes quite superfluous, and when \(i=n\), the equation \(\Sigma\lambda\delta U=0\), which says that the Jacobian of the \(n\) functions is zero, also becomes superfluous. But in every other case, although by virtue of the identity
\[U=\Sigma\left(x_1\frac{dU}{dx_1}\right)\]
there is a syzygetic relation between the equations, we cannot dispense with any one of them without introducing extraneous factors into the final expression. I hope I will not incur too much indignation from my much-honored colleague M. Poncelet by giving a specific name to the function whose vanishing expresses the necessary and sufficient condition for this system of equations to be satisfied simultaneously, and I propose to give it the name, not altogether foreign to geometry, of \emph{osculant}. Thus we can start from the osculant of a system of any \(i\) homogeneous functions of \(n\) variables, and we see that discriminants, Mr. Cayley's \emph{tact-invariants}, and resultants are only particular kinds of osculant: for discriminants \(i=1\), for \emph{tact-invariants} \(i=2\), for resultants \(i=n\).

For the development of this theory it matters a great deal to fix precisely the degree of the osculants in each set of coefficients in the functions to which they belong.

At the two ends of the scale of osculants, that is, for discriminants and resultants, the expressions for this degree are very simple and well known. For \emph{tact-invariants} the degree has been found (by Mr. Cayley, I believe) only for the case \(n=3\), that is, for contacts of curves. The following theorem gives the absolutely general expression for osculants of every order \(n\) and every class \(i\).

Let \(m_1\), \(m_2\), \(\ldots\), \(m_i\) be the degrees in the variables of the \(i\) functions, and for simplicity let us write
\[m_1=1+\mu_1,\quad m_2=1+\mu_2,\quad \ldots,\quad m_i=1+\mu_i.\]

\NFolio{S2}{365}In general, let \(H_{\omega}(\mu_2,\penalty300  \mu_3,\penalty300  \ldots,\penalty300  \mu_i)\) be the sum of the homogeneous powers and products of \(\mu_2\), \(\mu_3\), \(\ldots\), \(\mu_i\), and let \(G_k\) be the degree of the osculant of the system in the coefficients of the function \(U_k\). Then I say that
\[\begin{aligned} \frac{1}{m_2m_3 \ldots m_i}G_1&=H_{n-i}(\mu_2, \mu_3, \ldots, \mu_i)+2H_{n-i-1}(\mu_2, \mu_3, \ldots, \mu_i)\mu_1 \\ &+3H_{n-i-2}(\mu_2, \mu_3, \ldots, \mu_i)\mu_1^2+\ldots \\ &+(n-i)H_1(\mu_2, \mu_3, \ldots, \mu_i)\mu_1^{n-i-1}+(n-i+1)\mu_1^{n-i}, \end{aligned}\]
and the values of \(G_2\), \(G_3\), \(\ldots\), \(G_i\) are found in the same way.

For \emph{tact-invariants} \(i=2\), and the theorem becomes
\[\begin{aligned} G_1&=m_2[\mu_2^{n-2}+2\mu_2^{n-3}\mu_1+3\mu_2^{n-4}\mu_1^2+\ldots+(n-1)\mu_1^{n-2}], \\ G_2&=m_1[\mu_1^{n-2}+2\mu_1^{n-3}\mu_2+3\mu_1^{n-4}\mu_2^2+\ldots+(n-1)\mu_2^{n-2}], \end{aligned}\]
or, if you prefer,
\[\begin{aligned} G_1&=m_2\frac{\mu_2^n-n\mu_2\mu_1^{n-1}+(n-1)\mu_1^n}{(\mu_1-\mu_2)^2}, \\ G_2&=m_1\frac{\mu_1^n-n\mu_1\mu_2^{n-1}+(n-1)\mu_2^n}{(\mu_1-\mu_2)^2}. \end{aligned}\]

If \(n=3\),
\[G_1=m_2[(m_2-1)+2(m_1-1)]=m_2(m_2+2m_1-3),\quad G_2=m_1(m_1+2m_2-3):\]
this is the case of contact between two curves. When \(n=4\), that is, when we want to find the degree of the condition for contact between two surfaces, we find
\[G_1=m_2(m_2^2+2m_1m_2+3m_1^2-4m_2-8m_1+4).\]
To find the degrees of the condition for three surfaces to meet in two consecutive points, we must take \(i=3\), \(n=4\); we then find
\[G_1=m_2m_3(m_2+m_3+2m_1-4).\]
For the case of reciprocal polars we have
\[i=2,\quad m_1=m,\quad m_2=1,\]
and we recover the results already known for that case. If in the general case we suppose that \(m_1=m_2=\ldots=m_i\), we find that the degree of the osculant in any one set of coefficients is
\[\frac{n(n-1) \ldots (n-i+1)}{1.2 \ldots i}m^{i-1}(m-1)^{n-i}.\]

To bring out fully that the members of this comprehensive class of osculants are all of the same nature, I will extend to a class of these functions a theorem well known for the discriminant of two functions.

\NFolio{S2}{366}It is well known that the discriminant of the product of two homogeneous functions in \(x\) and \(y\) is equal to the product of their discriminants multiplied by the square of their resultant. Thus, using \(\Omega\) as the universal symbol for osculation and taking \(F\) and \(F'\) as the two functions, we can write
\[\Omega(FF')=\Omega F\times\Omega F'\times[\Omega(F, F')]^2.\]
Notice that this theorem cannot be extended in its present form to functions of more than two variables, for when \(F\), \(F'\) are functions of 3 or more variables, we have identically
\[\Omega(FF')=0.\]
Now consider \(F_1\), \(F_2\), \(\ldots\), \(F_i\), \(F_i'\), \((i+1)\) functions of \((i+1)\) variables; I state the following theorem:
\[\begin{aligned} &\Omega(F_1, F_2, \ldots, F_{i-1}, F_iF_i') \\ &=\Omega(F_1, F_2, \ldots, F_{i-1}, F_i)\times\Omega(F_1, F_2, \ldots, F_{i-1}, F_i') \\ &\times[\Omega(F_1, F_2, \ldots, F_i, F_i')]^2, \end{aligned}\]
where we may notice that the last of the three factors is the square of a resultant. Furthermore, I assert that if the \(F\)'s become functions of more than \((i+1)\) variables, the quantity
\[\Omega(F_1, F_2, \ldots, F_{i-1}, F_iF_i')\]
vanishes identically. But I pass on to another theorem on the discriminants of a function viewed as a \emph{quantic} of quantics, which I have had occasion to use in some recent research on Newton's theorem for finding imaginary roots.

Let \(F\) be a rational, homogeneous, and integral function of degree \(m\) in \(\phi\) and \(\psi\), where \(\phi\) and \(\psi\) are themselves rational, homogeneous, and integral functions of degree \(\mu\) in \(x\) and \(y\). Let us use the symbol \(D\) to denote \emph{discrimination} with respect to \(x\), \(y\), and \(D'\) to denote the same thing with respect to \(\phi\), \(\psi\); \(R\) will be the symbol for the resultant with respect to \(x\), \(y\), and \(J\) will stand for the \emph{Jacobian} function
\[\frac{d\phi}{dx}\frac{d\psi}{dy}-\frac{d\phi}{dy}\frac{d\psi}{dx}.\]
I then find that
\[D(F)=[R(\phi, \psi)]^{m^2-2m}[D'(F)]^{\mu}R(F, J).\]
When \(\phi\), \(\psi\) are linear functions of \(x\), \(y\), \(R(F, J)\) becomes equal to \([R(\phi, \psi)]^m\), and we recover the known formula for linear transformations
\[D_{x,y}F=[R(\phi, \psi)]^{m^2-m}D_{\phi,\psi}F.\]
\NFolio{S2}{367}When \(F\) is a symmetrical function of \(x\), \(y\), it will be a homogeneous and integral function of \((x^2+y^2)\) and \(xy\), whose Jacobian has as roots \(\frac{x}{y}=\pm 1\), and consequently we see that its discriminant takes the form
\[I^2F(1, 1).F(1, -1).\]

Now, to generalize the theorem, let \(F_1\), \(F_2\), \(\ldots\), \(F_{i-1}\) be homogeneous and integral functions of degrees \(m_1\), \(m_2\), \(\ldots\), \(m_{i-1}\) in the \(i\) quantities \(\phi_1\), \(\phi_2\), \(\ldots\), \(\phi_i\), each of which is a homogeneous and integral function of degree \(\mu\) in \(x_1\), \(x_2\), \(\ldots\), \(x_i\). Let us use \(\Omega\) for osculation with respect to \(x_1\), \(x_2\), \(\ldots\), \(x_i\), \(\Omega'\) for the same thing with respect to \(\phi_1\), \(\phi_2\), \(\ldots\), \(\phi_i\), and \(J\) for the Jacobian of \(\phi_1\), \(\phi_2\), \(\ldots\), \(\phi_i\) with respect to \(x_1\), \(x_2\), \(\ldots\), \(x_i\); and let
\[M=(m_1+m_2+\ldots+m_{i-1}-i)(m_1m_2 \ldots m_{i-1}).\]
Then we will have the following identity:
\[\begin{aligned} &\Omega(F_1, F_2, \ldots, F_{i-1}) \\ &=[\Omega(\phi_1, \phi_2, \ldots, \phi_i)]^M.[\Omega'(F_1, F_2, \ldots, F_{i-1})]^{\mu^{i-1}}.\Omega(F_1, F_2, \ldots, F_{i-1}, J). \end{aligned}\]

It seems to me that we can recognize here the approach of the true dawn of this science of forms, of which we see only a limited and passing phase in the theory of linear transformations. The mutual actions of forms on one another, constituting a kind of algebraic chemistry, seem to me to be the true aim of this nascent science.

\emph{P.S.} It is not useless to notice that we can give a definition of osculants that shows at once their identity with discriminants. Let \(U_1\), \(U_2\), \(\ldots\), \(U_i\) be \(i\) homogeneous, rational, and integral functions in \(n\) variables, and let \(R\) be the result of eliminating any \((i-1)\) of the variables from the equations
\[U_1=0,\quad U_2=0,\quad \ldots,\quad U_i=0.\]
The osculant of the given system of functions \(U\) will then be a factor of the discriminant of \(R\). Similarly, it can be proved that if we combine \(i-k\) of the equations \(U=0\) and take \((k+1)\) such combinations, and if we form a resultant for each combination by eliminating the same \(i-k-1\) variables, the osculant of the given system will be a factor of the osculant of these \((k+1)\) resultants.

\UnitStart{70}{PAPER 70}{70. Addition to a Note in the Compte Rendu of the Previous Meeting}
\NFolio{S2}{368}\PaperTitle{Addition to a Note in the \emph{Compte Rendu} of the Previous Meeting}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lviii}. (1864), p. 1130.}
In the Note I had the honor of submitting to the Academy on an extension of the theory of algebraic resultants, the general formula is given for the degree of the \emph{osculant} of a system of any number \(i\) of functions in any number \(n\) of variables, and I cited as already known the degree for the case \(n=3\), \(i=2\), which corresponds to the condition for contact between two curves.

I must also cite as already known the degrees of the osculant for the cases \(n=4\), \(i=2\), and \(n=4\), \(i=3\), that is, the cases of two surfaces touching and three surfaces meeting at two consecutive points.

The degrees of the conditions for these cases were given in an excellent article by M. Th. Moutard in the \emph{Nouvelles Annales de Mathématiques}, vol. xix, a fact I was unaware of when I wrote the Note in question.

\UnitStart{71}{PAPER 71}{71. Addition to the Note on an Extension of the Theory of Algebraic Resultants}
\NFolio{S2}{369}\PaperTitle{Addition to the Note on an Extension of the Theory of Algebraic Resultants}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lviii}. (1864), pp. 1178--1180.}
The formula for the degree of an osculant of \(i\) homogeneous functions in \(n\) variables can be put in a very simple form that it is important to point out.

If we continue to understand by \(H_k(a,\penalty300  b,\penalty300  c,\penalty300  \ldots,\penalty300  l)\) the sum of the homogeneous powers and products of degree \(k\) in \(a\), \(b\), \(c\), \(\ldots\), \(l\), that is, the coefficient of \(\tau^k\) in the series expansion of
\[\frac{1}{(1-a\tau)(1-b\tau) \ldots (1-l\tau)},\]
we will see without any difficulty that the series given in the \emph{Comptes Rendus} of June 13 for \(\frac{1}{m_2m_3 \ldots m_i}G_1\) is nothing other than the quantity
\[H_{n-i}(\mu_1, \mu_1, \mu_2, \ldots, \mu_i),\]
so that in general we will have
\[m_{\omega}G_{\omega}=\Pi(m).H_{n-i}[(m_1-1), (m_2-1), \ldots, (m_i-1), (m_{\omega}-1)],\]
where \(m_{\omega}-1\) occurs twice in the series written in brackets.

\NFolio{S2}{370}For resultants, since \((n-i)\) is zero, we find
\[m_{\omega}G_{\omega}=\Pi(m).\]
For discriminants, \(n-i=n-1\) and \(G\) becomes equal to
\[H_{n-1}[(m-1), (m-1)]=n(m-1)^{n-1}.\]

I learn from Mr. Salmon that he found the degree of the osculants for the case of two curves a great many years ago; so it appears that I was mistaken in attributing this determination (which, moreover, presents no difficulty) to Mr. Cayley.

\UnitStart{72}{PAPER 72}{72. On the Theory of the Real and Imaginary Roots of Equations of the Fifth Degree}
\NFolio{S2}{371}\PaperTitle{On the Theory of the Real and Imaginary Roots of Equations of the Fifth Degree}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lix}. (1864), pp. 749--753.}
M. Hermite's discovery, published in vol. ix of the \emph{Cambridge and Dublin Mathematical Journal}, is well known. It is there that M. Hermite made the fine observation that for the conditions given by Sturm's theorem we can substitute functions of the invariants of a binary form of any odd degree to determine the number of its real and imaginary roots. Moreover, by a procedure entirely his own, M. Hermite gave the actual \emph{criteria} that serve, more or less, to distinguish the three cases that arise for forms of the fifth degree, that is, the case in which all the roots are real, the one in which only three are real, and the one in which only one is real. Yet this great work had left something to be desired; for to accomplish this he had been led to use five invariants, one of degree 4, one (the discriminant) of degree 8, and three each of degree 12, whereas Sturm's method requires only four \emph{criteria}. Moreover, the system of conditions given by M. Hermite is not quite complete, but leaves a gap to be filled: I mean that for certain combinations of his \emph{criteria} it remains uncertain whether the form has five real roots or only one; M. Hermite was aware of this omission and would no doubt have found a way to remedy it. By getting to the heart of M. Hermite's method, but setting about applying it in quite another way, I have arrived at the most general solution of this important problem, in a form whose simplicity leaves nothing to be desired and from which no case escapes. In this solution, instead of exceeding the number of \emph{criteria} given by Sturm's general method, we use one fewer; in fact, besides the discriminant, we need only one invariant (the only one there is) of the fourth order and one of the twelfth order. Let us call \(D\) the discriminant of the form \NFolio{S2}{372}in question, \(J\) the discriminant of its simplest quadratic covariant multiplied by \(-4\), \(L\) the discriminant of its simplest cubic covariant multiplied by \(-27\), and let us also write
\[\Lambda=J^3-2^{11}L.\]
\(J\), \(D\), \(\Lambda\) suffice to determine the character of the roots by the following rule:

\emph{When \(D\) is negative, three roots are real and two imaginary.}

\emph{When \(D\) is positive, if \(J\) and \(\Lambda+\mu JD\) are both negative, all the roots will be real; otherwise, only one will be real.}

\(\mu\) is a numerical parameter that can be varied at will between certain limits I have found, but which I do not venture to give, since I do not have the calculations before me. I believe, however, that I can say with complete confidence that these limits are either 1, \(-2\), or else \(-1\), 2. With these same \emph{criteria} we can also determine the character of the roots when \(D\) becomes zero, but I will not go into that here.

The value \(\mu=-\frac{4}{5}\) lies within the permitted limits, and we will find that \(\Lambda-\frac{4}{5}JD\) is easily expressed in terms of the roots. Naming them \(a\), \(b\), \(c\), \(d\), \(e\) and denoting by \(K\) a certain positive numerical coefficient, we will have
\[\begin{aligned} &\frac{4}{5}JD-\Lambda \\ &=K\Sigma[(a-b)^2(a-c)^2(b-c)^2(a-d)^4(a-e)^4(b-d)^4(b-e)^4(c-d)^4(c-e)^4]. \end{aligned}\]
Moreover, calling \(q\) another positive numerical multiplier, we will have
\[-J=q\Sigma[(a-b)^2(a-c)^2(b-c)^2(d-e)^4].\]
Let
\[Q(d, e)=(a-b)^2(a-c)^2(b-c)^2(d-e)^4.\]
Then, to distinguish between the case in which there are no imaginary roots and the case in which there are four (the only cases that arise when \(D\) is positive), the rule given above leads to the observation that if the roots are not all real and \(D\) is positive, \(\Sigma Q(d, e)\) and \(\Sigma\frac{1}{Q(d, e)}\) cannot both remain positive. In the opposite case it is obvious that \(\Sigma Q\) and \(\Sigma\frac{1}{Q}\) are both positive. I will add a few words on the procedure I followed to reach these results. I prove that in general the form \((x, y)^5\) can be reduced by real linear substitutions to the expression \(au^5+bv^5+cw^5\), where \(w\) is a real linear function of \(x\), \(y\); \(u\), \(v\) are linear functions, but not necessarily real, and moreover \(u+v+w=0\). The exceptional case is when the cubic covariant of the third order in the coefficients (called the \emph{canonizant}) \NFolio{S2}{373}has equal roots or vanishes. In this case, except when three roots are equal and hence all the invariants vanish, the proposed form reduces by linear substitutions to Jerrard's form \(ax^5 + exy^4 + fy^5\). It follows easily that, given \(J\), \(D\), \(L\) (provided we do not have \(J = 0\), \(D = 0\), \(L = 0\) all at once), the character of the roots, so far as the distinction between real and imaginary goes, is completely determined. It follows further that \(J\), \(D\), \(L\) must not only be real but also (as my predecessor M. Hermite was the first to notice) satisfy a certain inequality, that is, a certain function (let us call it \(G\)) of \(J\), \(D\), \(L\) must always remain positive. I take \(J\), \(D\), \(L\) as the coordinates of a point in space. The surface \(G = 0\) will then divide space into two portions. In one (which we may call \emph{the facultative portion}), all points will correspond to families of equations with real coefficients, and in the other (which we may call \emph{the non-facultative portion}), all points will correspond to families of equations with conjugate coefficients. These two portions of space are exactly equal and opposite, being arranged symmetrically about the axis of \(D\). That being so, I find that the first (for the moment leaving aside the plane of \(D\)) falls into three regions. The whole facultative portion below the plane of \(D\) forms a single region, whereas the facultative portion above this plane falls into two regions that meet along the line where the surface \(G\) touches the plane of \(D\), that is, the parabolic line
\[\Lambda = 0, \quad D = 0.\]

What fixes the boundaries of these three regions, or, if you prefer, of these three adjoining districts, is the requirement that it must be possible to go from one point to another in a given region without crossing or touching the plane of \(D\). This being so, it is easy to prove that in each region the families of forms represented by a point lying in it belong to the same category as to the number of their real and imaginary roots, and we can assign to each region its own root character without any difficulty. By expressing in the language of analysis the conditions for telling which region corresponds to a given set of values of \(J\), \(D\), \(L\), we establish the rule given above for fixing the character of the roots of the form to which these three invariants belong. It is easy to guess how the parameter \(\mu\) comes into these conditions: in fact,
\[\Lambda + \mu JD = 0\]
represents a surface that passes through the common boundary line of the two upper regions and through no facultative point above the plane of \(D\), that is, it nowhere meets the surface \(G = 0\) above that plane.

\NFolio{S2}{374}The improvement I have thus had the good fortune to add to my colleague's discovery presented itself to me as a consequence (in the subjective order of ideas) of the theorem I have already had the honor of publishing in this year's \emph{Comptes Rendus}, which concerns the limit to the number of real roots of the equation
\[\lambda_1 (x + c_1)^m + \lambda_2 (x + c_2)^m + \ldots + \lambda_i (x + c_i)^m = 0.\]

In this equation, if \(c_1\), \(c_2\), \(\ldots\), \(c_i\) are arranged in order of magnitude and we write the sequence \(\lambda_1\), \(\lambda_2\), \(\ldots\), \(\lambda_i\), \((-1)^m \lambda_1\), the theorem says that the number of real roots cannot exceed the number of changes of sign in the sequence. But I had imposed the condition that \(m\) must be a positive integer; this last restriction, at least, is superfluous. The theorem remains true when \(m\) is negative, just as when it is positive. This extension follows at once from an algebraic theorem that can be proved without any difficulty, but that I do not remember ever having come across.

Let \(f(x, y)\), \(\phi(x, y)\) be any two homogeneous functions in \(x\), \(y\); let \(J\) be the Jacobian of \(f\), \(\phi\), that is, \(\frac{df}{dx}\frac{d\phi}{dy} - \frac{df}{dy}\frac{d\phi}{dx}\). Then I say that an odd number of roots of \(J\) will lie between every pair of consecutive real roots of \(f\), and obviously also between every pair of consecutive real roots of \(\phi\), so that the number of real roots of neither \(f\) nor \(\phi\) can exceed the number of real roots of \(J\) by more than one. If we take \(\phi(x, y) = y\), we recover the theorem of elementary algebra that gives the positions of the real roots of \(f'x\) relative to the real roots of \(fx\).

\UnitStart{73}{PAPER 73}{73. Correction to the Note in the Comptes Rendus for the Meeting of November 7}
\NFolio{S2}{375}\PaperTitle{Correction to the Note in the \emph{Comptes Rendus} for the Meeting of November 7}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lix}. (1864), pp. 944, 945.}
A rather serious error, which has nothing, however, to do with the main subject of the communication mentioned above, slipped into the theorem given toward its end. Supposing that \(\phi\) and \(\psi\) are two homogeneous and integral functions in \(x\), \(y\), and \(J\) their Jacobian, I asserted that between any two consecutive roots of \(\phi\) (or of \(\psi\)) there would be one root or an odd number of roots of \(J\). I should have said that between two such roots of \(\psi\) there will be one root or an odd number of roots of \(\phi J\), and similarly for \(\phi\), \(\psi J\). Consequently, the extension that I imagined I had made of the theorem for equations of the form \(\Sigma\lambda_i (x + c_i)^m\) to the case of negative \(m\) will not hold.

\UnitStart{74}{PAPER 74}{74. Algebraical Researches, Containing a Disquisition on Newton's Rule for the Discovery of Imaginary Roots, and an Allied Rule Applicable to a Particular Class of Equations, Together with a Complete Invariantive Determination of the Character of the Roots of the General Equation of the Fifth Degree, \&c}
\NFolio{S2}{376}\PaperTitle{Algebraical Researches, Containing a Disquisition on Newton's Rule for the Discovery of Imaginary Roots, and an Allied Rule Applicable to a Particular Class of Equations, Together with a Complete Invariantive Determination of the Character of the Roots of the General Equation of the Fifth Degree, \&c.}
\SourceLine{\emph{Philosophical Transactions of the Royal Society of London}, \textsc{cliv}. (1864), pp. 579--666.}
\InnerTitle{AN INQUIRY INTO NEWTON'S RULE FOR THE DISCOVERY OF IMAGINARY ROOTS.}
\SourceLine{\emph{Proceedings of the Royal Society of London}, \textsc{xiii}. (1863-4), pp. 179--183.}
\Center{(\emph{Abstract.})}
\textsc{In} the \emph{Arithmetica Universalis}, in the chapter \emph{De Resolutione Equationum}, Newton has laid down a rule, admirable for its simplicity and generality, for the discovery of imaginary roots in algebraical equations, and for assigning an inferior limit to their number. He has given no clue towards the ascertainment of the grounds upon which this rule is based, and has stated it in such terms as to leave it quite an open question whether or not he had obtained a demonstration of it. Maclaurin, Campbell, and others have made attempts at supplying a demonstration, but their efforts, so far as regards the more important part of the rule, that namely by which the limit to the number of imaginary roots is fixed, have completely failed in their object. Thus hitherto any opinion as to the truth of the rule rests on the purely empirical ground of its being found to lead to correct results in particular arithmetical instances. Persuaded of the insufficiency of such a mode of verification, the author has applied himself to obtaining a rigorous demonstration of the rule for equations of specified degrees. For the second degree no demonstration is necessary. or\Sic{304} cubic equations a proof is found without difficulty. For biquadratic \NFolio{S2}{377}equations the author proceeds as follows. He supposes the equation to be expressed homogeneously in \(x\), \(y\), and then, instituting a series of infinitesimal linear transformations obtained by writing \(x + hy\) for \(x\), or \(y + hx\) for \(y\), where \(h\) is an infinitesimal quantity, shows that the truth of Newton's rule for this case depends on its being capable of being shown that the discriminant of the function \((1,\penalty300  \pm e,\penalty300  e^2,\penalty300  \pm e,\penalty300  1\Qbr x,\penalty300  y)^4\) is necessarily positive for all values of \(e\) greater than unity, which is easily proved. He then proceeds to consider the case of equations of the 5th degree, and, following a similar process, arrives at the conclusion that the truth of the rule depends on its being capable of being shown that the discriminant, say \(D\), of the function \((1,\penalty300  \epsilon,\penalty300  \epsilon^2,\penalty300  \eta^2,\penalty300  \eta,\penalty300  1\Qbr x,\penalty300  y)^5\), which for facility of reference may be termed “the \((\epsilon, \eta)\) function,” is necessarily positive when \(\epsilon^4 - \epsilon\eta^2\) and \(\eta^4 - \eta\epsilon^2\) are both positive. This discriminant is of the 12th degree in \(\epsilon\), \(\eta\). But on writing \(x = \epsilon\eta\), \(y = \epsilon^5 + \eta^5\), it becomes a rational integral function of the 6th degree in \(x\), and of the second degree in \(y\), and such that, on making \(D = 0\), the equation represents a sextic curve, of which \(x\), \(y\) are the abscissa and ordinate, which will consist of a single close. It is then easily demonstrated that all values of \(\epsilon\), \(\eta\) which cause the variable point \(x\), \(y\) to lie inside this curve, will cause \(D\) to be negative (in which case the function \(\epsilon\), \(\eta\) has only two imaginary factors), and that such values as cause the variable point to lie outside the curve, will make \(D\) positive, in which case the \(\epsilon\), \(\eta\) function has four imaginary factors. When the conditions concerning \(\epsilon\), \(\eta\) above stated are verified, it is proved that the variable point must be exterior to the curve, and thus the theorem is demonstrated for equations of the 5th degree.

The question here naturally arises as to the significance of the sign of \(D\) when such a position is assigned to the variable point as gives rise to \emph{imaginary} values of \(\epsilon\), \(\eta\), which in such case will be conjugate quantities of the form \(\lambda + i\mu\), \(\lambda - i\mu\) respectively.

The curve \(D\) will be divided by another sextic curve into two portions, for one of which the couple \(\epsilon\), \(\eta\) corresponding to any point in its interior is \emph{real,} and for the other \emph{conjugate.} This brings to view the necessity of there being in general a theory for equations with conjugate coefficients, which for greater brevity may be termed conjugate equations, analogous to that for real equations in respect of the distinction between real and imaginary roots in the latter. A conjugate equation is one in which the coefficients, reckoning from the two ends of the equation, go in pairs of the form \(p \pm iq\), with the obvious condition that when there is a middle coefficient this must be real. Such an equation may be supposed to be so prepared that, when thrown into the form \(P + iQ\), \(P\) and \(Q\) shall have no common algebraical factor; and when this is effected, it may easily be shown that the conjugate equation can neither have real roots nor roots paired together of the form \(\lambda + i\mu\), \(\lambda - i\mu\) respectively. How, then, it may be asked, is the \NFolio{S2}{378}analogy previously referred to possible? On investigation it will be found that the roots divide themselves into two categories, each of exactly the same order of generality,---namely \emph{solitary} roots of the form \(\epsilon^{i\theta}\), and \emph{associated} roots which go in pairs, the two roots of each pair being of the form \(\rho\epsilon^{i\theta}\), \(\frac{1}{\rho}\epsilon^{i\theta}\) respectively; so that, following the ordinary mode of geometrical representation of imaginary quantities, the roots of a conjugate equation may be denoted by points lying on the circumference of a circle of radius unity (corresponding to solitary roots), and points (corresponding to the associated roots) lying in couples on different radii of the circle at reciprocal distances from the centre, each couple in fact constituting, according to Prof. W. Thomson's definition, electrical images of each other in respect to the circle. If the circle be taken with radius infinity instead of unity (so as to become a straight line), then we have the geometrical \emph{eidolon} of the roots of an ordinary equation, the solitary roots lying on a straight line, and the associated or paired (imaginary) roots on each side of, and at equal distances from, the line.

In the inquiry before us, whether the variable point belong to the real or conjugate part of the plane of the \(D\) curve, it is shown to remain true that the number of \emph{associated} roots will be two, if it lie inside the curve, and four if it lie outside. The author then suggests a probable extension of Newton's rule to conjugate equations of any degree. In conclusion, he deals with a question in close connexion with, and arising out of the investigation of this rule, relating to equations of the form \(\Sigma \pm (ax + b)^m = 0\), to which, for convenience, he gives the provisional name of “superlinear equations” (denoting the function equated to zero as a superlinear form), and establishes a rule for limiting the number of real roots which they can contain, which is, that if such equation be thrown under the form
\[\lambda_1 (x + c_1)^m + \lambda_2 (x + c_2)^m + \ldots + \lambda_n (x + c_n)^m = 0,\]
and \(c_1\), \(c_2\), \(\ldots\) \(c_n\) be an\Sic{305} ascending or descending order of magnitudes, the equation cannot have more real roots than there were variations of sign in the sequence \(\lambda_1\), \(\lambda_2\), \(\ldots\), \(\lambda_n\), \((-)^m\lambda_1\).

This theorem was published by the author, but without proof, in the \emph{Comptes Rendus} for the month of March in this year.

But the method of demonstration now supplied is deserving of particular attention in itself; for it brings to light a new order of purely tactical considerations, and establishes a previously unsuspected kind of, so to say, algebraical polarity. The proof essentially depends upon the character of every superlinear form being associated with, and capable of definition by means of a pencil of rays, which may be called the type pencil, subject to \NFolio{S2}{379}a species of circulation of a different nature according as the degree of the form is even or odd, which he describes by the terms “per-rotatory” in the one case, and “trans-rotatory” in the other; so that the types themselves may be conveniently distinguished by the names “per-rotatory” and “trans-rotatory.” By per-rotatory circulation is to be understood that species in which, commencing with any element of the type, passage is made from it to the next, from that to the one following, from the last but one to the last, from the last to the first, and so on, until the final passage is to the element commenced with, from the one immediately preceding. By trans-rotatory circulation, on the other hand, is understood that species in which, commencing with any element and proceeding in the same manner as before to the end element, passage is made from that, not to the first element itself, but to its polar opposite, from that to the polar opposite of the next, and so on, until the final passage is made to the polar opposite of the element commenced with, from the polar opposite of its immediate antecedent. The number of changes of sign in effecting such passages, whether in a per-rotatory or a trans-rotatory type, is independent of the place of the element with which the circulation is made to commence, and may be termed the variation-index of the type, which is always an even number for per-rotatory, and an odd number for trans-rotatory types. A theorem is given whereby a relation is established between the variation-index of a per-rotatory or trans-rotatory and that of a certain trans-rotatory or per-rotatory type capable of being derived from them respectively; and this purely tactical theorem, combined with the algebraical one, that the form \(f(x, y)\) cannot have fewer imaginary factors than any linear combination of \(\frac{df}{dx}\), \(\frac{df}{dy}\), leads by successive steps of induction to the theorem in question, but under a more general form, which serves to show intuitively that the limit to the number of real roots of a superlinear equation which the theorem furnishes must be independent of any homographic transformation operated upon the form. The author believes that, whilst it is highly desirable that a simple and general method should be discovered for the proof of Newton's rule as applicable to equations of any degree, and that the strenuous efforts of the cultivators of the New Algebra should be directed to the attainment of this object, his labours in establishing a proof applicable as far as equations of the 5th degree inclusive will not have been unproductive of good, as well on account of the confirmation they afford of the truth of the rule, towards the establishment of which on scientific grounds they constitute the first serious step yet made, as also, and still more, by reason of the accessions to the existing field of algebraical speculation to which they have incidentally led.

\ShortRule
\NFolio{S2}{380}\Center{“Turns them to shapes and gives to airy nothing}
\Center{A local habitation and a name.”}
(1) \textsc{This} memoir in its present form is of the nature of a trilogy; it is divided into three parts, of which each has its action complete within itself, but the same general cycle of ideas pervades all three, and weaves them into a sort of complex unity. In the first is established the validity of Newton's rule for finding an inferior limit to the number of imaginary roots of algebraical equations as far as the fifth degree inclusive. In the second is obtained a rule for assigning a like limit applicable to equations of the form \(\Sigma(ax + b)^m = 0\), \(m\) being any positive integer, and the coefficients \(a\), \(b\) real. In the third are determined the absolute invariantive criteria for fixing unequivocally the character of the roots of an equation of the fifth degree, that is to say, for ascertaining the exact number of real and imaginary roots which it contains. This last part has been added since the original paper was presented to the Society. It has grown out of a foot-note appended to the second, itself an independent offshoot from the first part, but may be studied in a great measure independently of what precedes, and constitutes, in the author's opinion, by far the most valuable portion of the memoir, containing as it does a complete solution of one of the most interesting and fruitful algebraical questions which has ever yet engaged the attention of mathematicians\Fn{I owe my thanks to my eminent friend Professor De Morgan for bringing under my notice, in a marked manner, the original question from which all the rest has proceeded. As all roads are said to lead to Rome, so I find, in my own case at least, that all algebraical inquiries sooner or later end at that Capitol of Modern Algebra over whose shining portal is inscribed “Theory of Invariants.”}. I propose in a subsequent addition to the memoir to resume and extend some of the investigations which incidentally arise in this part. The foot-notes are numbered and lettered for facility of reference, and will be found in many instances of equal value with the matter in the text, to which they serve as a kind of free running accompaniment and commentary.

\Head{\textsc{Part I.---On Newton's Rule for the Discovery of Imaginary Roots.}}
(2) In the \emph{Arithmetica Universalis}, in the first chapter on equations, Newton has given a rule for discovering an inferior limit to the number of imaginary roots in an equation of any degree, without proof or indication of the method by which he arrived at it, or the evidence upon which it rests\Fn{It appears to be the prevalent belief among mathematicians who have considered the question, that Newton was not in possession of other than empirical evidence in support of his rule.}. Maclaurin, in vol. \textsc{xxxiv}., p. 104, and vol. \textsc{xxxvi}. p. 59 of the \NFolio{S2}{381}\emph{Philosophical Transactions}, Campbell\Fn{Campbell's memoir is rather on an analogous rule to Newton's than on the rule itself, to which he refers only by way of comparison with his own. In it the same singular error of reasoning is committed as in the notes of the French edition of the \emph{Arithmetica}, namely, of assuming, without a shadow of proof, that if each of a set of criteria indicates the existence of some imaginary roots, a succession of sets of such criteria must indicate the existence of at least as many distinct imaginary pairs of roots as there are such sets (see paragraph at foot of p. 528, \emph{Phil. Trans.}, vol. \textsc{xxxv}.)---much as if, supposing a number of dogs to be making a point in the same field, the existence could be assumed of as many birds as pointers.} in vol. \textsc{xxxv}. p. 515 of the same, and other authors of reputation have sought in vain for a demonstration of this marvellous and mysterious rule\Fn{Mr Archibald Smith has obligingly called my attention to Waring's treatment of the question of Newton's rule in the \emph{Meditationes Analyticæ.} On superficial examination the reader might be induced to suppose that in part 9, p. 68, ed. 1782, Waring had deduced a proof of the rule from the preceding propositions; but on looking into the case will find that there is not the slightest vestige of proof, the rule being stated, but without any demonstration whatever being either adduced or alleged. In fact, on turning to the preface of this (the last) edition of the \emph{Meditationes}, the reader will find at p. 11 an explicit avowal of the demonstration being wanting. After referring in order to Campbell's, Maclaurin's, and Newton's rules, as well as his own, for discovering the existence of impossible roots, he adds these words: \NPar “At omnes hæ regulæ prædictæ perraro invenerunt verum numerum impossibilium radicum in æquationibus multarum dimensionum \emph{et adhuc demonstratione egent}; vulgares enim demonstrationes solummodo probant impossibiles radices in data æquatione contineri, non vero quod \emph{saltem tot sunt quot invenit regula.}” \NPar “Vera resolutio problematis est perdifficilis et valde laboriosa; cognitum est radices ex possibilitate per æqualitatem transire ad impossibilitatem; ergo in generali resolutione hujusce problematis necesse est invenire casum in quo radices datæ æquationis evadunt æquales; resolutio autem hujus casus valde laboriosa est; et consequenter resolutio generalis prædicti problematis magis \emph{erit} laboriosa.” \NPar Written in Latin, and when the proper language of algebra was yet unformed, it is frequently a work of much labour to follow Waring's demonstrations and deductions, and to distinguish his assertions from his proofs. I find he agrees with the opinion expressed by myself, that Newton's rule will \emph{not} “pene,” as stated by Newton, but only “perraro,” give the true number of imaginary roots. Like myself, too, in the body of the memoir Waring has given theorems of probability in connexion with rules of this kind, but without any clue to his method of arriving at them. Their correctness may legitimately be doubted. \NPar}. Unwilling to rest my belief in it on mere empirical evidence, I have investigated and obtained a demonstration of its truth as far as the fifth degree inclusive, which, although presenting only a small instalment of the desired result, I am induced to offer for insertion in the \emph{Transactions} in the hope of exciting renewed attention \NFolio{S2}{382}to a subject so intimately bound up with the fundamental principles of algebra.

Before commencing the inquiry I ought to state that, in addition to the rule for detecting the existence of a certain number of imaginary roots, Newton has given a remarkable subsidiary method for dividing this number into two parts, representing respectively how many of the positive and how many of the negative roots indicated by Descartes's rule are, so to say, absorbed, and thereby obtains two distinct limits to the number of positive and the number of negative roots separately: of the grounds of this method, as far as I am aware, no one has even attempted an explanation, nor do I propose here to enter upon it; the rule, as I treat it, may be stated, not in Newton's own words, but most simply as follows:---

\emph{If the literal parts of the coefficients of an equation affected with the usual binomial coefficients be \(a\), \(b\), \(c\), \(d\), \(e \ldots h\), \(k\), \(l\), and if we form the successive criteria \(b^2 - ac\); \(c^2 - bd\); \(d^2 - ce\); \(\ldots\); \(k^2 - hl\), or, which is the same thing differently expressed, if we write down the determinants\Fn{To avoid the possibility of misapprehension, I state here once for all, that in the \emph{discriminant} of a form of any degree I suppose the sign to be so taken as to render \emph{positive} the term which is a power of the product of the first and last coefficients; and it may be well to remember that with this definition the number of real roots in any equation \(\equiv 0\) or \(1\) to modulus \(4\) when the discriminant is positive, and \(\equiv 2\) or \(3\) when the discriminant is negative; whereas the Determinant of a Quadratic form is to be taken in the same sense as that in which it is used by Gauss, and is the same for such form as the Discriminant with the sign changed.} of all the successive quadratic derivatives of the given equation, then as many sequences as there are of negative signs in the arithmetical values of these criteria, so many pairs of imaginary roots at least there will be in the given equation.} If we choose to consider \(a^2\) and \(l^2\) also as criteria, appearing at the beginning and end of the series, then we may vary the expression of the rule by saying that there will be at least as many imaginary roots as there are variations of sign in the complete series so formed.

It will, however, be found more convenient for our present purpose to confine the designation of criteria to the determinants above alluded to.

(3) I shall deal with the homogeneous equation \(f(x, y) = 0\) so that the question of the reality of the roots is that of the reality of the ratios \(\frac{x}{y}\) or \(\frac{y}{x}\). It is obvious, from known principles, that \(f\) cannot have fewer imaginary roots than exist in \(\frac{df}{dx}\) or \(\frac{df}{dy}\)\Fn{This rule I find merges in the following more general and symmetrical one. Let \(f\), \(\phi\) be any two quantics in \(x\), \(y\); call \(J\) the Jacobian of \(f\), \(\phi\); then the difference between the number of real roots in \(f\) and the like number in \(\phi\), taken positively and augmented by unity, cannot exceed the number of real roots in \(J\). When \(\phi\) is made equal to \(y\), this theorem recurs to the familiar one alluded to in the text.}, or, more generally, than in \NFolio{S2}{383}\(\left(\frac{d}{dx} + \lambda\frac{d}{dy}\right)f\); from which it immediately follows\Fn{By operating upon \(f\) successively with \emph{any} \((n - 2)\) distinct factors each of the form \[\left(\frac{d}{dx} + \lambda_i\frac{d}{dy}\right).\]} that if \(f\) have all its roots real, and the quadratic derivatives of \(f\) be called \(Q_1\), \(Q_2\), \(\ldots\) \(Q_{n-1}\), and the coefficients of any function \(F\) of two degrees lower than \(f\), whose roots are also \emph{all} real, be \(p_1\), \(p_2\), \(\ldots\) \(p_{n-1}\), the quadratic function
\[p_1Q_1 + p_2Q_2 + \ldots + p_{n-1}Q_{n-1}\]
must have its roots real, that is its discriminant must be positive: a particular consequence of this is, that by causing \(F\) to consist successively of the single terms \(x^{n-2}\), \(x^{n-3}y\), \(\ldots\) \(xy^{n-3}\), \(y^{n-2}\), we see that the determinants of \(Q_1\), \(Q_2\), \(\ldots\) \(Q_{n-1}\) must each of them be positive; or, in other words, if any of the Newtonian criteria of an equation are negative, it must have \emph{some} imaginary roots, which is all that Maclaurin, Campbell, and others have succeeded in proving.

(4) The labour of proof of the cases hereinafter considered will be much lightened by the following rule of induction, namely, granting Newton's rule to be true for the degree \(n - 1\), it must be true for all those cases appertaining to the degree \(n\) in which the series of the signs of the criteria does not commence with \(- +\) and end with \(+ -\): to prove this, we have only to remember that \(f\) must have at least as many imaginary roots as \(\frac{df}{dx}\) or \(\frac{df}{dy}\), and that the criterion-series corresponding to \(\frac{df}{dx}\) and to \(\frac{df}{dy}\) will be found by cutting off from the series of \(f\) one term to the right and left respectively\Fn{For \[\frac{d}{dx}(a, b, \ldots k, l\Qbr x, y)^n = n(a, b, \ldots k \quad \Qbr x, y)^{n-1},\] and \[\frac{d}{dy}(a, b, \ldots k, l\Qbr x, y)^n = n( \quad b, \ldots k, l\Qbr x, y)^{n-1}.\]}. If, now, the series for \(f\) begins with \(+ +\) or \(- -\) or \(+ -\), the number of negative \emph{sequences} is the same as when the left-hand sign is removed; so that it is only necessary to prove that the number of imaginary roots in \(f\) is not less than the number of negative sequences in \(\frac{df}{dx}\); but this, by hypothesis, is not greater than the number of pairs of imaginary roots in \(\frac{df}{dx}\), and, \emph{à fortiori}, not greater than the number of such in \(f\). In like manner, if the two \emph{last} criteria of \(f\) are not \(+ -\), it may be shown that the truth of the rule for such form of \(f\) is implied in what is supposed to be known to be true for \(\frac{df}{dy}\).

\NFolio{S2}{384}We may therefore limit our attention, as we ascend in the scale of proof, to those forms of \(f\) in which the criterion-series begins with \(- +\) and ends with \(+ -\). Accordingly, since the rule is a truism for \(n = 2\), it is at once proved, by virtue of the above considerations, for \(n = 3\)\Fn{The theorem for the case of cubic equations may be also proved directly as follows: \NPar Writing the equation \(ax^3 + 3bx^2y + 3cxy^2 + dy^3 = 0\), the two criteria are \(L = b^2 - ac\), \(M = c^2 - bd\); and the discriminant is \(a^2d^2 + 4ac^3 + 4db^3 - 3b^2c^2 - 6abcd = \Delta\). \NPar 1. Let \(L\) and \(M\) be of opposite signs, so that one and only one of them is negative. Then \[\Delta = (ad - bc)^2 - 4(b^2 - ac)(c^2 - bd) = (ad - bc)^2 - 4LM,\] and is therefore positive. \NPar 2. Let \(L\) and \(M\) be both negative. The equation may evidently, by writing \(x\) and \(y\) for \(a^{\frac{1}{3}}x\), \(d^{\frac{1}{3}}y\), be brought under the form \[x^3 + 3\epsilon x^2y + 3\eta xy^2 + y^3 = 0,\] with the conditions \(\epsilon^2 < \eta\), \(\eta^2 < \epsilon\); from which we may deduce that \(\epsilon\) and \(\eta\) are both positive, and \(\epsilon\eta < 1\) and \(> 0\). \NPar Also we have \[\begin{aligned} \Delta &= 1 + 4(\epsilon^3 + \eta^3) - 6\epsilon\eta - 3\epsilon^2\eta^2 \\ &> 1 + 4(\epsilon + \eta)\epsilon\eta - 6\epsilon\eta - 3\epsilon^2\eta^2 \\ &> 1 - 6\epsilon\eta + 8(\epsilon\eta)^{\frac{3}{2}} - 3\epsilon^2\eta^2; \end{aligned}\] or, writing \(\epsilon\eta = q^2\), \[\begin{aligned} \Delta &> 1 - 6q^2 + 8q^3 - 3q^4, \\ &> (1 - q)^3(1 + 3q); \end{aligned}\] but \(1 > q > 0\). Hence \(\Delta\) is positive. \NPar Hence in either case two of the roots of the cubic are impossible. Or the same thing may be shown more immediately from the identities \[\begin{aligned} a^2\Delta &= (a^2d + 2b^3 - 3abc)^2 + 4(ac - b^2)^3, \\ d^2\Delta &= (ad^2 + 2c^3 - 3bcd)^2 + 4(bd - c^2)^3, \end{aligned}\] so that \(\Delta\) must be positive, and therefore two roots imaginary, if either \(bd > c^2\) or \(ca > b^2\). It may be noticed that the square and cube in these identities are semi-invariants, being in the first of them unaffected by the change of \(x\) into \(x + hy\), and in the second by the change of \(y\) into \(y + hx\).}.

If all the criteria are zero, it is evident that, whatever \(n\) may be, all the roots are real. In every other case we shall find that \emph{zero} may be made positive or negative at will. Thus in the case before us, if the two criteria are \(0 +\) or \(0 -\), there will be a pair of imaginary roots, as the first may be read as \(- +\) and the second as \(+ -\).

To prove this, we have only to observe that in either case \(\frac{df}{dx}\) will have two equal roots; so that \(f\) will be of the form \((ax + by)^3 + cy^3\), which obviously, for any real values of \(a\), \(b\), \(c\), has only one real root.

(5) We may now pass to the case of \(n = 4\), and excluding for the moment the consideration of \emph{zeros}, limit our attention to the criterion-series \(- + -\).

Let \(ax^4 + 4bx^3y + 6cx^2y^2 + 4dxy^3 + ey^4 = 0\) be the equation for which the signs of the criteria \(b^2 - ac\), \(c^2 - bd\), \(d^2 - ce\) are \(- + -\). Call these criteria \NFolio{S2}{385}\(L\), \(M\), \(N\) respectively. It has to be proved that all four roots are imaginary, since there are two distinct negative sequences, each sequence consisting of a single \(-\). Let \(x\) become \(x + \epsilon y\)\Fn{This method of infinitesimal substitution is that which I applied in my memoir “On the Theory of Forms,” in the \emph{Cambridge and Dublin Mathematical Journal}, to obtain the partial differential equations to every possible species of invariants (including covariants and contravariants) of forms, or systems of forms, with a single set or various sets of variables, proceeding upon the pregnant principle that every finite linear substitution may be regarded as the result of an indefinite number of \emph{simple} and \emph{separate} infinitesimal variations impressed upon the variables. M. Aronhold has erroneously ascribed to others the priority of the publication of these equations.}, where \(\epsilon\) is an infinitesimal quantity, and the equation transformed into one between \(x\) and \(y\); then we have obviously,
\[\begin{gathered} \delta a = 0, \quad \delta b = a\epsilon, \quad \delta c = 2b\epsilon, \quad \delta d = 3c\epsilon, \quad \delta e = 4d\epsilon, \\ \delta L = 2b\delta b - a\delta c = 0, \quad \delta M = 2c\delta c - b\delta d - d\delta b = (bc - ad)\epsilon, \\ \delta^2 M = (b\delta c + c\delta b - a\delta d)\epsilon = 2(b^2 - ac)\epsilon^2 = 2L\epsilon^2; \end{gathered}\]
so that \(\delta^2 M\) is essentially negative, since \(L\) is so.

Hence, by continually augmenting \(x\) by an infinitesimal variation, we may, leaving \(L\) unaltered, so choose the sign of \(\epsilon\) as to decrease \(M\): nor can this process stop when \(bc - ad\) becomes zero, by reason that \(\delta^2 M\) is \emph{negative.} Hence we may reduce \(M\) to zero. Now, in the course of this reduction, either \(N\) retains its sign or changes it; and if the latter is the case, \(N\) must have passed through zero. If when \(M\) becomes zero \(N\) is still negative, the criteria of the linearly transformed equation become \(- 0 -\); and it may be noticed that its first, middle, and last coefficients must have the same sign, by virtue of the negativity of the two last criteria, and the second and fourth the same signs, by virtue of the zero middle criterion; consequently the equation will take the form
\[(\lambda^2 + e^4)x^4 \pm 4e^3\epsilon x^3y + 6e^2\epsilon^2x^2y^2 \pm 4e\epsilon^3xy^3 + (\mu^2 + \epsilon^4)y^4 = 0,\]
or
\[\lambda^2x^4 + \mu^2y^4 + (ex \pm \epsilon y)^4 = 0,\]
which obviously has all its roots impossible. This being true of the transformed equation, will also, on the suppositions made, be equally so of the original equation.

Let us next suppose that \(N\) changes its sign either at the instant when, or before \(M\) becomes zero. If \(M\) and \(N\) both become zero together, so that the criteria of the transformed equation bear the signs \(- 0\ 0\), calling the transformed equation \(F = 0\), \(\frac{dF}{dy}\) will have all its roots equal, and \(F\) will therefore be of the form \((ax + by)^4 + kx^4\), with the condition
\[(a^3b)^2 - (a^4 + k)(a^2b^2) < 0.\]

Hence \(k\) is positive, and consequently \(F = 0\) has all its roots imaginary; and the same, as before, must hold good of the original equation \(f = 0\).

\NFolio{S2}{386}It remains then only to consider the case when \(N\) becomes zero before \(M\) vanishes. When this is the case, as soon as \(N\) is reduced to zero, in lieu of the substitution of \(x + \epsilon y\) for \(x\), we must leave \(x\) unaltered, and continue substituting \(y + \epsilon x\) for \(y\). We thus start from the sequence \(- + 0\); \(N\) will then always remain zero, and we must either come to the series \(- 0\ 0\), which we know, from what has been shown above, corresponds to four imaginary roots, or to the sequence \(0 + 0\), which I shall proceed to consider.

Since the first and last coefficients must have the same sign, we may, by giving either variable a proper multiple\Fn{(\emph{a}) The form \((1,\penalty300  e,\penalty300  e^2,\penalty300  e,\penalty300  1\Qbr x,\penalty300  y)^4\) may be regarded as a new and, for many purposes, useful canonical form of a binary quartic. It may be made to comprise within its sphere of representation all forms corresponding to two or four imaginary factors, but excludes the case of four real factors. The ordinary canonical form \((1,\penalty300  0,\penalty300  6m\Sic{306},\penalty300  0,\penalty300  1\Qbr x,\penalty300  y)^4\) comprises within its spheres of representation those forms for which the factors are all real or all imaginary, but, so far as real transformations are concerned, excludes the case of two real and two imaginary factors [that case is met by the form \((1,\penalty300  0,\penalty300  6m\Sic{307},\penalty300  0,\penalty300  -1\Qbr x,\penalty300  y)^4\)], as may easily be established either by decomposing the form first named into its factors, or by the consideration that its discriminant \(\Delta\) is \((1 - 9m^2)^2\), and is therefore always positive; whereas if a form which it is used to represent have two real and two unreal factors, its discriminant is negative. If now the determinant of transformation be \(D\), and the discriminant corresponding thereto be called \(\Delta'\), we have \(\Delta' = D^6\Delta\), showing that \(D^2\) is negative, and the transformation therefore unreal. \NPar (\emph{b}) The \emph{reality} of \(m\) for each of these cases (usually assumed without proof) may be demonstrated as follows: Calling the cubic invariant and the discriminant of any quartic form \(T\), \(D\), we shall have, using the \emph{ordinary} canonical form, \(\frac{(m - m^3)^2}{(1 - 9m^2)^2} = \frac{T^2}{D}\), showing that when \(D\) is positive, which is the case of four real or unreal factors, there will be one real value of \(m\), and when \(D\) is negative, a real value of \(im\). The former case possesses over the latter a striking distinction, which is that \emph{all} the roots of \(m\) will be real; for, as I have shown elsewhere, if \(m\) is one root the complete system of roots will be \(\pm m\), \(\pm\frac{1 - m}{1 + 3m}\), \(\pm\frac{1 + m}{1 - 3m}\): in the latter case the reality of the two values \(\pm im\) does not seem necessarily to imply the reality of the other four values of the system. \NPar (\emph{c}) Analogy suggests the establishment of an analogous canonical form or forms for ternary cubics, of which, as is well known and is even dimly foreshadowed in Newton's Enumeration of Lines of the Third Order, the theory runs closely parallel to that of binary quartics. This will be effected by assuming the form \[F(x, y, z) = \Sigma x^3 + 3e\Sigma x^2y + 6gxyz,\] and assuming \(g\) so as to make the discriminants of \[\frac{dF}{dx}, \quad \frac{dF}{dy}, \quad \frac{dF}{dz}\] all zero. This gives rise to a quadratic equation in \(g\), of which the roots are \(g = e\), \(g = 2e^2 - e\). When \(g = e\), I find \[S = e(1 - e)^3, \quad T = (1 - e)^4(1 + 4e - 8e^2), \quad \Delta = T^2 + 64S^3 = (1 + 8e)(1 - e)^8.\] When \(g = 2e^2 - e\), I find \(\Delta = (1 - e)^i(1 - 4e)^j(1 + 2e)^k\), where \(i\), \(j\), \(k\) are integers to be determined. These forms will, I think, be found important in the future perspective discussion of curves of the third degree. Whilst I yield to no one in admiration of the surpassing genius with which Newton has handled these curves, I cannot withhold the expression of my opinion that every theory of forms in which invariants are ignored must labour under an inherent imperfection, and that Newton, from want of acquaintance with the indelible characters which their invariants stamp upon curves, has in the parallel which he has drawn between the generation by shadows of all conics from a common type, and of all cubic curves from a limited number of forms, either himself fallen into error of conception, or at least used language which could scarcely fail to lead others into such error. For no species whatever of cubic curve can be formed for which an infinite number of individuals cannot be found which defy linear or perspective transformation into each other; whereas all conics proper may be propagated as shadows from a single individual. It should be noticed in connexion with this subject, that the \emph{indelible} characters of quartic binary, and cubic ternary forms are two in number, namely, the value of \(\frac{s^3}{t^2}\) (where \(s\), \(t\) are the two fundamental invariants in either case) and the \emph{sign} of \(t\). The indelibility of the sign of \(s\) being implied in the invariability of the value of \(\frac{s^3}{t^2}\), does not constitute a distinct character. Of course all symmetrical invariants have an invariable sign; but this is not the case with skew invariants, as for example, M. Hermite's octodecimal invariant of a binary quintic, which will change its sign with that of the determinant of transformation. \NPar (\emph{d}) Whilst upon this subject of invariants, I may allow myself to make a remark, bearing upon what will be noticed further on in the text, about a case of equality between roots not necessarily being a mark of transition from real to imaginary roots. If \(a\), \(b\), \(c\), \(d\) being the roots of a binary quartic we form a secondary cubic, of which the roots are \((a - b)(c - d)\), \((a - c)(d - b)\), \((a - d)(b - c)\), it may be easily shown that two of these quantities become equal, or, in other words, the roots of the original equation mark out a harmonic group of points, when \(t\) (the cubinvariant) is zero. Notwithstanding which a change of sign in \(t\) will not command a change of character in the above three roots of the secondary (nor consequently of the original equation), because it is not an odd but an even power of \(t\), namely, \(t^2\), which enters into the discriminant of the secondary.}, make these two coefficients alike, \NFolio{S2}{387}and with the first, second, and third, as well as the third, fourth, and fifth coefficients form geometrical series; hence it is obvious that the transformed equation may be reduced to one or the other of the two following forms, namely
\[x^4 + 4ex^3y + 6e^2x^2y^2 - 4exy^3 + y^4 = 0, \tag{\(a\)}\]
or
\[x^4 + 4ex^3y + 6e^2x^2y^2 + 4exy^3 + y^4 = 0, \tag{\(b\)}\]
with the condition in the latter case that \(e^4 - e^2\) is positive, that is \(e^2 > 1\).

It must be remembered that we know, from the form of the criteria-series to the derivatives in respect to either \(x\) or \(y\) (indifferently), that the equation must have \emph{some} imaginary roots; and the question therefore lies between its having two or four. If the discriminant is negative, the former will be the case, if positive, the latter. I shall show that in each equation the discriminant is positive.

Let \(s\), \(t\) represent in general the quartic invariants, then we have to show that \(s^3 - 27t^2\) is positive.

In case (\emph{a}),
\[\begin{aligned} s &= 1 + 4e^2 + 3e^4 \\ &= (1 + e^2)(1 + 3e^2), \end{aligned} \quad t = \begin{vmatrix} 1 & e & e^2 \\ e & e^2 & -e \\ e^2 & -e & 1 \end{vmatrix} \begin{aligned} &= e^2 - e^4 - e^4 - e^2 - e^6 - e^2 \\ &= -e^2 - 2e^4 - e^6 \\ &= -e^2(1 + e^2)^2, \end{aligned}\] \NFolio{S2}{388}so that
\[s^3 - 27t^2 = (1 + e^2)^3\{(1 + 3e^2)^3 - 27e^4(1 + e^2)\} = (1 + e^2)^3(1 + 9e^2),\]
and is positive.

In case (\emph{b}),
\[\begin{gathered} s = (1 - 4e^2 + 3e^4) = (1 - e^2)(1 - 3e^2), \\ t = \begin{vmatrix} 1 & e & e^2 \\ e & e^2 & e \\ e^2 & e & 1 \end{vmatrix} \begin{aligned} &= e^2 + e^4 + e^4 - e^2 - e^6 - e^2 \\ &= -e^2 + 2e^4 - e^6 = -e^2(1 - e^2)^2, \end{aligned} \end{gathered}\]
and
\[\begin{aligned} s^3 - 27t^2 &= (1 - e^2)^3\{(1 - 3e^2)^3 - 27e^4(1 - e^2)\} \\ &= (1 - e^2)^3(1 - 9e^2). \end{aligned}\]
The above can only be negative when \(e^2\) lies between \(1\) and \(\frac{1}{9}\); but in the case supposed \(e > 1\). Hence the discriminant is positive, and the roots are all imaginary\Fn{The reader conversant only with ordinary algebra may easily verify this result. For writing \(\frac{x}{y} + \frac{y}{x} = z\), the equation becomes \(z^2 + 4ez + 6e^2 - 2 = 0\), and this will have its roots impossible unless \(4e^2 > 6e^2 - 2\), or \(2e^2 - 2\) negative, which it cannot be, since \(e^2 > 1\), and consequently \(x : y\) has all its roots impossible. Moreover the same conclusion would (as before shown) hold good unless \(e^2\) lay between \(1\) and \(\frac{1}{9}\); for on making \(z = 2\), the function above written in \(z\) becomes \(2 + 8e + 6e^2\), or \(2(1 + e)(1 + 3e)\); and making \(z = -2\), it becomes \(2 - 8e + 6e^2\), or \(2(1 - e)(1 - 3e)\), which two quantities evidently have both positive signs unless \(e\) lies between \(1\) and \(\frac{1}{3}\), or between \(-1\) and \(-\frac{1}{3}\); so that the first and third Sturmian functions are (except on that supposition) respectively positive and negative for \(z = 2\), and also for \(z = -2\), showing that no root of \(z\) can lie between \(2\) and \(-2\), and consequently that all the roots of \(x : y\) remain impossible.}. Thus, then, the theorem is established for \(n = 4\), as well as for the cases where the criteria are zero (as will have been observed in the course of the demonstration), as for those where they are \emph{plus} or \emph{minus}; and it should be observed that the demonstration proceeds upon our being able to show that the quartic, in the case where it resists reduction to the case of the cubic, namely where the criteria are negative at the two extremes and positive in the middle, may by real linear transformations be changed into a form where either the middle criterion is zero and the two extremes negative, or the two extremes zero, and the middle one positive.

\emph{Observation.}---To make the foregoing demonstration quite exact, it should be noticed that when the criteria \(L\), \(M\), \(N\) have been brought to the form \(- + 0\), and the series of substitutions of \(y + \epsilon x\) for \(y\) has set in, we have
\[N = 0, \quad \delta N = 0, \quad \delta M = (cd - be)\epsilon, \quad \delta^2 M = N\epsilon\Sic{308} = 0, \quad \delta^3 M = 0.\]
Consequently if \(cd - be\) should become \emph{zero}, we can no longer go on decreasing \(M\). But as soon as \(cd - be = 0\), since we have also \(d^2 = ce\), \(b\), \(c\), \(d\), \(e\) come to be in geometrical progression, and the transformed equation takes the form
\[ax^4 + 4\omega x^3y + 6\omega^2x^2y^2 + 4\omega^3xy^3 + \omega^4x^4\Sic{309} = 0,\] \NFolio{S2}{389}with the condition \(\omega^2 - a\omega^2\) negative, or \(a > 1\). Hence we have
\[q^2x^4 + (x + \omega y)^4 = 0,\]
which obviously has all its roots impossible\Fn{From the first and third criteria it follows that in the form \((a,\penalty300  b,\penalty300  c,\penalty300  d,\penalty300  e\Qbr x,\penalty300  y)^4\), \(a\), \(c\), \(e\) have the same sign and may be regarded as all positive; so that writing \(a - \frac{b^2}{c} = h^2\), \(e - \frac{d^2}{c} = k^2\), the form becomes \(h^2x^2 + F + k^2y^2\Sic{310}\), where \[F = \frac{b^2}{c}x^4 + 4bx^3y + 6cx^2y^2 + 4dxy^3 + \frac{d^2}{c}y^4,\] and consequently the given form will have all its roots imaginary when this is true for \(F\), so that we might have proceeded at once to deal with the forms marked (\emph{a}), (\emph{b}) at p. \EdPage{\Pp{S2-387}{387}}; but as the method of homographic transformation by infinitesimal substitutions appears to be necessary in passing to the corresponding forms in the case of the fifth degree, and as in treating that case reference is made to what appears above, I have thought that no object would be gained by altering the text.}.

(6) We may now pass on to equations of the fifth degree, in which the case resisting reduction will be that where the criterion-series bears the signs
\[- + + -.\]

Let the criteria be called \(L\), \(M\), \(N\), \(P\), so that writing the equation
\[\begin{gathered} ax^5 + 5bx^4y + 10cx^3y^2 + 10dx^2y^3 + 5exy^4 + fy^5 = 0, \\ L = b^2 - ac, \quad M = c^2 - bd, \quad N = d^2 - ce, \quad P = e^2 - df, \end{gathered}\]
and writing for \(x\), \(x + \epsilon y\), we have, as before,
\[\delta L = 0, \quad \delta M = (bc - ad)\epsilon, \quad \delta^2 M = L\Sic{311}\epsilon^2,\]
so that \(M\) may be continually diminished.

If \(M\) becomes zero before either \(N\) or \(P\) changes its sign, the criterion-series for the transformed equation becomes \(- 0 + -\), and for its derivative in respect to \(x\Sic{312}\), the series is \(0 + -\), which proves the existence of four imaginary roots in the transformed, and consequently also in the given equation. In like manner, if \(N\) becomes zero before \(M\) or \(P\) have changed their signs, the criterion-series becomes \(- + 0 -\), which obviously leads to the same result. So likewise the same inference may be drawn if \(L\) and \(M\), or \(M\) and \(N\), or \(L\), \(M\), \(N\) become zeros all at the same time, and we have only to consider the case when, \(L\) and \(M\) retaining their signs, \(N\)\Sic{313} becomes zero. At this moment the order of the substitutions must be reversed, and for \(y\) must be written \(y + \epsilon x\); we shall then have
\[P = 0, \quad \delta P = 0, \quad \delta N = (de - cf)\epsilon \ldots;\]
and reasoning as in the preceding case for \(n = 4\) (with the sole difference, that if \(\delta N\) vanishes by virtue of \(de - cf\) vanishing, we should have \(P = 0\), \NFolio{S2}{390}\(N = 0\), and the criterion-series \(- + 0\ 0\), which at once indicates the existence of four imaginary roots), we see that there remains only to consider the case where the criterion-series takes the form \(0 + + 0\). It is scarcely necessary to observe that all the criteria can never vanish simultaneously; for that would indicate the equality of all the roots in the transformed, and therefore in the given equation, whose own criteria, contrary to hypothesis, would also be all zero. The zero values of the two extreme criteria indicate that the three first and the three last literal parts of the coefficients are in geometrical progression, from which it will immediately be seen that the equation to be considered may be thrown (by substituting in lieu of \(x\) and \(y\) suitable multiples of \(x\) and \(y\), which will not affect the characters of the criteria) into the convenient form
\[x^5 + 5\epsilon x^4y + 10\epsilon^2x^3y^2 + 10\eta^2x^2y^3 + 5\eta xy^4 + y^5 = 0,\]
with the two conditions \(\epsilon^4 - \epsilon\eta^2\) \emph{positive}, \(\eta^4 - \eta\epsilon^2\) \emph{positive.}

The form of the criterion-series, apocopated from either end, shows that two of the roots must be imaginary; and consequently, in order to establish the existence of two imaginary pairs of roots, it is only necessary to show that the discriminant of the above equation, subject to the above conditions, must remain always positive. That discriminant I proceed to determine; but as a guide to the form under which it is to be expressed, the following observation is important. Let us take the more general form
\[ax^5 + bx^4y + cx^3y^2 + dx^2y^3 + exy^4 + fy^5 = 0,\]
where
\[a = 1, \quad b = \lambda\epsilon, \quad c = \mu\epsilon^2, \quad d = \mu\eta^2, \quad e = \lambda\eta, \quad f = 1,\]
\(\lambda\), \(\mu\) being any numerical quantities.

The discriminant will evidently be a symmetrical function of \(\epsilon\) and \(\eta\).

Let \(a^pb^qc^rd^se^t\) be the literal part of a term in the discriminant. By the \emph{law of weight} we must have
\[q + 2r + 3s + 4t = 5 \times 4 = 20.\]
But in the equation before us, \(a^pb^qc^rd^se^t\) (to a numerical factor \emph{près}) is \(\epsilon^{q+2r}\eta^{2s+t}\), and
\[\begin{aligned} (q + 2r) - (2s + t) &= (q + 2r + 3s + 4t) - 5(s + t) \\ &= 5(4 - s - t). \end{aligned}\]

Hence the difference between the indices of \(\epsilon\) and \(\eta\) in each term is a multiple of 5, and consequently, since the discriminant is a symmetrical function in \(\epsilon\) and \(\eta\), it will be a rational integral function of \(\epsilon^5 + \eta^5\) and \(\epsilon\eta\). Moreover, as no such term as \(c^4d^4\) can figure in the discriminant, which, as we know, must in all cases contain one or the other of the two final and of the two initial coefficients, we see that no term can be of higher than the \NFolio{S2}{391}14th degree in \(\epsilon\), \(\eta\), nor yet so high, for the only terms that could be of that degree would be \(bc^3d^3e\); but making \(a\) and \(f\) each zero in the original form, it becomes obvious that all the terms free from \(a\) and \(f\) contain \(b^2e^2\) as a factor\Fn{For the discriminant of \(xy\phi(x, y) =\) the discriminant of \(\phi(x, y)\) multiplied by the square of the product of the resultant of \((x, \phi)\) and of \((y, \phi)\).}. Hence, in fact, the discriminant will be only of the twelfth degree in \(\epsilon\), \(\eta\), and being therefore of only the second degree in \(\epsilon^5 + \eta^5\), will admit of comparatively easy treatment.

(7) Before proceeding to the calculation of this discriminant, it will be useful to investigate, as a Lemma ancillary to the subsequent discussion, under what conditions four of the roots of the supposed equation will become imaginary when \(\epsilon = \eta\).

In this case writing \(\frac{x}{y} + \frac{y}{x} = z\), the equation
\[\frac{1}{x + y}(1, \epsilon, \epsilon^2, \epsilon^2, \epsilon, 1\Qbr x, y)^5 = 0\]
becomes
\[z^2 - 2 - z + 1 + 5\epsilon(z - 1) + 10\epsilon^2 = z^2 + (5\epsilon - 1)z + 10\epsilon^2 - 5\epsilon - 1 = 0,\]
or say \(f(z) = 0\).

The determinant of \(f(z)\) is thus
\[(5\epsilon - 1)^2 - 40\epsilon^2 + 20\epsilon + 4,\]
that is \(5(1 - \epsilon)(1 + 3\epsilon)\); and all the roots of \(z\), and consequently of \((x, y)\), will be impossible, unless \(z\Sic{314}\) lies between \(1\) and \(-\frac{1}{3}\).

Now
\[\begin{aligned} f(2) &= 1 + 5\epsilon + 10\epsilon^2, \\ f'(2) &= 3 + 5\epsilon; \end{aligned}\]
so that when \(z\) has any real roots, that is when \(\epsilon\) lies between \(1\) and \(-\frac{1}{3}\), \(f(2)\), \(f'(2)\) are both positive, and the Sturmian functions are of the signs \(+ + +\).

Again,
\[\begin{aligned} f(-2) &= 5 - 15\epsilon + 10\epsilon^2 = 5(1 - \epsilon)(1 - 2\epsilon), \\ f'(-2) &= -5 + 5\epsilon; \end{aligned}\]
so that, on the same supposition as before, the Sturmian functions are \(\pm - +\), namely
\[\begin{aligned} + - + &\text{ when } \frac{1}{2} > \epsilon > -\frac{1}{3}, \\ - - + &\text{ when } 1 > \epsilon > \frac{1}{2}. \end{aligned}\]
In the former case two real roots, in the latter one real root of \(z\) lies between \(2\), \(-2\). Hence in the former case no real roots of \(z\) lie between the limits \(\infty\), \(2\), and the limits \(-2\), \(-\infty\), and in the latter case one real root lies between those limits. Hence \(x\), \(y\) will have four imaginary roots, unless \(\epsilon\) lies between \(1\) and \(\frac{1}{2}\), and two such roots in every other\Sic{315} case.

\NFolio{S2}{392}Thus the discriminant of \((1,\penalty300  \epsilon,\penalty300  \epsilon^2,\penalty300  \eta^2,\penalty300  \eta,\penalty300  1\Qbr x,\penalty300  y)^5\), when \(\epsilon = \eta\), is negative when \(\epsilon\) lies between \(1\) and \(\frac{1}{2}\), but for every other value of \(\epsilon\) is positive, save that it vanishes when
\[\epsilon = 1, \text{ or } \epsilon = \frac{1}{2}\FnM{en219}, \text{ or } \epsilon = -\frac{1}{3}.\]\FnT{en219}{When \(\epsilon = \frac{1}{2}\) the discriminant of \(f(z)\) does not vanish, but \(z = -2\) satisfies the equation in \(z\), and consequently \(\frac{x}{y}\) has two equal roots \(-1\), so that the discriminant of the original equation vanishes.}

(8) I now proceed to calculate the discriminant of the form
\[x^5 + 5\epsilon x^4y + 10\epsilon^2x^3y^2 + 10\eta^2x^2y^3 + 5\eta xy^4 + y^5\]
for general values of \(\epsilon\), \(\eta\). This will be accomplished most expeditiously by taking the resultant of the two derivatives of the above form, say \(U\) and \(V\), where
\[\begin{aligned} U &= x^4 + 4\epsilon x^3y + 6\epsilon^2x^2y^2 + 4\eta^2xy^3 + \eta y^4, \\ V &= \epsilon x^4 + 4\epsilon^2x^3y + 6\eta^2x^2y^2 + 4\eta xy^3 + y^4; \end{aligned}\]
so that
\[\begin{aligned} \epsilon U - V &= 6(\epsilon^3 - \eta^2)x^2y^2 + 4(\epsilon\eta^2 - \eta)xy^3 + (\epsilon\eta - 1)y^4 = y^2P, \\ -U + \eta V &= (\epsilon\eta - 1)x^4 + 4(\eta\epsilon^2 - \epsilon)x^3y + 6(\eta^3 - \epsilon^2)x^2y^2 = x^2Q. \end{aligned}\]
Hence
\[\text{\emph{Resultant} of }(U, V) = \frac{1}{(\epsilon\eta - 1)^4} \times \text{\emph{Resultant} of }(y^2P, x^2Q) = \text{\emph{Resultant} of }(P, Q);\]
where
\[\begin{aligned} P &= 6(\epsilon^3 - \eta^2)x^2 + 4(\epsilon\eta^2 - \eta)xy + (\epsilon\eta - 1)y^2, \\ Q &= (\epsilon\eta - 1)x^2 + 4(\eta\epsilon^2 - \epsilon)xy + 6(\eta^3 - \epsilon^2)y^2. \end{aligned}\]
Hence, calling \(\Delta\) the discriminant of the original form, we obtain by the well-known formula for the resultant of two binary quadratics, writing for the moment
\[\begin{gathered} P = (B, 2\eta A, A\Qbr x, y)^2, \quad Q = (A, 2\epsilon A, B'\Qbr x, y)^2, \\ \begin{aligned} \Delta &= -(4\epsilon A^2 - 4\eta AB')(4\eta A^2 - 4\epsilon AB) + (A^2 - BB')^2 \\ &= (1 - 16\epsilon\eta)A^4 + 16(\epsilon^2B + \eta^2B')A^3 - 16\epsilon\eta BB'A^2 - 2BB'A^2 + B^2B'^2. \end{aligned} \end{gathered}\]
Hence, writing \(\epsilon\eta = q\), \(\epsilon^5 + \eta^5 = S\),
\[\begin{aligned} \Delta &= (1 - 16q)(q - 1)^4 + 96(S - 2q^2)(q - 1)^3 - 72(8q + 1)(q^3 + q^2 - S)(q - 1)^2 \\ &\quad + 36^2(q^3 + q^2 - S)^2. \end{aligned}\]

Let \(S - q^2 - q^3 = \sigma\), \(q - 1 = p\), so that
\[S - 2q^2 = \sigma - q^2 + q^3 = \sigma + (p + 1)^2p.\]
Then
\[\begin{aligned} \Delta &= 36^2\sigma^2 + 72(8p + 9)p^2\sigma + 96p^3\sigma + 96(p + 1)^2p^4 - (16p + 15)p\Sic{316} \\ &= 1296\sigma^2 + (648p^2 + 672p^3)\sigma + 96p^6 + 176p^5 + 81p^4 \\ &= \frac{1}{9}\{(108\sigma + 27p^2 + 28p^3)^2 + 729p^4 + 1584p^5 + 864p^6 - (27p^2 + 28p^3)^2\}, \end{aligned}\]
or
\[9\Delta = (108\sigma + 27p^2 + 28p^3)^2 + 72p^5 + 80p^6.\]

\NFolio{S2}{393}(9) Hence we see at once that \(\Delta\) can be negative only when \(p\) lies between \(0\) and \(-\frac{9}{10}\), that is when \(\epsilon\eta\) (which is \(p + 1\)) lies between \(1\) and \(\frac{1}{10}\). Accordingly when \(\Delta\) is negative, \(\epsilon\) and \(\eta\) must be both positive or both negative. The latter supposition may easily be disproved as follows: treating the equation \(\Delta = 0\) as a quadratic equation in \(\sigma\), in order that \(\Delta\) may be capable of becoming negative, its discriminant in respect to \(\sigma\) must be negative, and its value when \(\sigma = -\infty\) is positive. Now
\[S = \epsilon^5 + \eta^5, \quad p + 1 = \epsilon\eta, \quad \sigma = S - (p + 1)^2 - (p + 1)^3;\]
so that when \(\epsilon\) and \(\eta\) are real we have
\[S > 2(p + 1)^{\frac{5}{2}}\FnM{en220}, \text{ that is } \sigma > -(p + 1)^2 + 2(p + 1)^{\frac{5}{2}} - (p + 1)^3\]\FnT{en220}{It is of course understood that \((p + 1)^{\frac{5}{2}}\) is to be taken \emph{positive.}}
when \(\epsilon\), \(\eta\) are both positive, and
\[S < -2(p + 1)^{\frac{5}{2}}{}^{(16\text{ bis})}, \text{ that is } \sigma < (p + 1)^2 + (p + 1)^3\Sic{317} - 2(p + 1)^{\frac{5}{2}}\]
when \(\epsilon\), \(\eta\) are both negative.

If now we substitute \((p + 1)^2 + (p + 1)^3\Sic{318} - 2(p + 1)^{\frac{5}{2}}\) for \(\sigma\) in \(\Delta\), I say that the resulting value will be positive whatever positive value be given to \((p + 1)\); in fact, if we write \(p = \nu^2 - 1\), and make \(\sigma = -\nu^4 + 2\nu^5 - \nu^6\), so that \(\Delta\) becomes a function of the twelfth degree in \(\nu\), this function is what the discriminant of the equation in \(x\), \(y\) becomes when we have \(\epsilon = \eta = \nu\); but in the antecedent Lemma it has been shown that this discriminant is only negative when the two equal quantities \(\epsilon\) or \(\eta\), or, which is the same thing, when \(\nu\) lies between \(1\) and \(\frac{1}{2}\); hence \(\Delta\) is positive when \(\nu\) is negative, and consequently when
\[\sigma = (p + 1)^2 + (p + 1)^3\Sic{319} - 2(p + 1)^{\frac{5}{2}}.\]
Thus \(\Delta\), a quadratic function in \(\sigma\), and its discriminant are respectively \(+\) and \(-\) for this value of \(\sigma\), as well as for \(\sigma = -\infty\). Hence no real root of \(\sigma\) lies between such value of \(\sigma\) and \(-\infty\), and consequently \(\Delta\) must be always positive when \(\epsilon\) and \(\eta\) are both negative. Hence, if \(\Delta\) is negative, we must have \(1 > \epsilon\eta > \frac{1}{10}\); \(\epsilon > 0\); \(\eta > 0\). But our \emph{criteria} give \(\epsilon^4 - \epsilon\eta^2 > 0\), \(\eta^4 - \eta\epsilon^2 > 0\), which, when \(\epsilon > 0\), \(\eta > 0\), imply \(\epsilon^3 > \eta^2\), \(\eta^3 > \epsilon^2\), and consequently \(\epsilon\eta > 1\), which is in contradiction to the inequality \(1 > \epsilon\eta\). Hence when these criteria are satisfied the determinant is necessarily \emph{positive}, and all the roots are imaginary, which completes the proof of Newton's rule for equations of the fifth degree.

(10) It follows as a corollary to the Lemma employed in the preceding investigation, that if in \(\Delta\) we write \(\sigma = -(\nu^2 - \nu^3)^2\) and \(p = \nu^2 - 1\), and distinguish this particular value by the symbol \((\Delta)\), then \((\Delta)\) ought to break up into the product of odd powers of \(\nu - 1\), \(\nu - \frac{1}{2}\), of some even power of \((\nu + \frac{1}{3})\), and of a factor incapable of changing its sign, and remaining always positive. This may be easily verified; for dividing \((\Delta)\) by \((\nu - 1)^4\), we obtain
\[\begin{aligned} &1296\nu^8[648\Sic{320}(\nu + 1)^2 + 24(\nu^2 - 1)(\nu + 1)^2]\nu^4 + 96(\nu^2 - 1)^2(\nu + 1)^4 \\ &\quad + 176(\nu^2 - 1)(\nu + 1)^4 + 81(\nu + 1)^4; \end{aligned}\] \NFolio{S2}{394}and collecting the terms \(1296\nu^8 - 648\nu^6(\nu + 1)^2 + 81(\nu + 1)^4\) whose sum contains the factor \((\nu - 1)\), we have
\[\begin{aligned} \frac{(\Delta)}{(\nu - 1)^5} = &\begin{array}{rrrrrrrrr} 648( & \nu^7 & + \nu^6 & + \nu^5 & + \nu^4 & + \nu^3 & + \nu^2 & + \nu & + 1) \\ - 1296( & & \nu^6 & + \nu^5 & + \nu^4 & + \nu^3 & + \nu^2 & + \nu & + 1) \\ - 648( & & & \nu^5 & + \nu^4 & + \nu^3 & + \nu^2 & + \nu & + 1) \\ + 81( & & & & & \nu^3 & + 5\nu^2 & + 11\nu & + 15) \\ - 24( & \nu^7 & + 3\nu^6 & + 3\nu^5 & + \nu^4) & & & & \\ + 96( & \nu^7 & + 5\nu^6 & + 9\nu^5 & + 5\nu^4 & - 5\nu^3 & - 9\nu^2 & - 5\nu & - 1) \\ + 176( & & & \nu^5 & + 5\nu^4 & + 10\nu^3 & + 10\nu^2 & + 5\nu & + 1) \end{array} \\ = &720\nu^7 - 240\nu^6 - 328\nu^5 + 40\nu^4 + 65\nu^3 + 5\nu^2 - 5\nu - 1. \end{aligned}\]
Hence
\[\begin{aligned} (\Delta) &= (\nu - 1)^5(2\nu - 1)^3\{90\nu^4 + 105\nu^3 + 49\nu^2 + 11\nu + 1\} \\ &= (\nu - 1)^5(2\nu - 1)^3(3\nu + 1)^2\{10\nu^2 + 5\nu + 1\}; \end{aligned}\]
showing, agreeably with what was seen in the Lemma, that the discriminant of
\[(1, \epsilon, \epsilon^2, \epsilon^2, \epsilon, 1\Qbr x, y)^5\]
vanishes then, and then only, when
\[\epsilon = 1, \text{ or } \epsilon = \frac{1}{2}, \text{ or } \epsilon = -\frac{1}{3},\]
but does not \emph{change its sign}, except as \(\epsilon\) passes through the limits \(1\) and \(\frac{1}{2}\), and only within those limits can become negative\Fn{In \emph{general} the case of equal roots of an equation is the state of transition of two real roots into imaginary, or \emph{vice versâ.} But we see by the above instance that this is not necessarily the case \emph{always}, for \(\Delta\) vanishes on making \(\epsilon = -\frac{1}{3}\), and two roots become equal without any change in the nature of the roots when \(\epsilon\) passes from being greater to being less than \(-\frac{1}{3}\). In such case, however, there is a sort of unstable equilibrium in the form of the equation, by which I mean that the effect of any general infinitesimal change performed upon the coefficients of the equation would be either to cause the real roots in the neighbourhood of \(\epsilon = -\frac{1}{3}\) to disappear by the factor \((\epsilon + \frac{1}{3})^2\) becoming superseded by a quadratic function of \(\epsilon\) with impossible roots, or else a region in the neighbourhood of \(\epsilon = -\frac{1}{3}\) would reappear, for which the equation would acquire two real roots, owing to \((\epsilon + \frac{1}{3})^2\) becoming superseded by a quadratic function of \(\epsilon\) with real roots, in which case there would be two values in the neighbourhood of \(\epsilon = -\frac{1}{3}\), for \emph{each} of which there would be a pair of equal roots in the equation. The above is probably the first instance distinctly noticed of this singular obliteration of the usual effect upon real and imaginary roots of a passage through equality, owing to the appearance of a square factor in the discriminant.}.

(11) Although the theory of the possibility of the roots of
\[(1, \epsilon, \epsilon^2, \eta^2, \eta, 1\Qbr x, y)^5 = 0\]
has now been completely investigated, so far as is necessary for the proof of Newton's theorem applied to equations of the fifth degree, it will be found that the labour will not be ill spent of considering more closely the real \NFolio{S2}{395}nature of the criteria which separate the case of one pair from that of two pairs of impossible roots in the above equation. Newton's \emph{criteria} being constructed so as to cover every possible case for equations of every degree, will always be found to fit loosely, so to speak, upon each case treated \emph{per se}; so that more precise conditions can be assigned in each particular case than those which are furnished by his rule. So, for example, it may be remembered that in the equation \((1,\penalty300  e,\penalty300  e^2,\penalty300  e,\penalty300  1\Qbr x,\penalty300  y)^4 = 0\), Newton's rule implies only that when \(e > 1\), the roots are all impossible; but we have found further that unless \(1 > e > \frac{1}{3}\) (a much closer condition), the same thing takes place.

It is obvious from what has been demonstrated above, that if we treat \(p\) and \(\sigma\), which are respectively \(\epsilon\eta - 1\) and \(\epsilon^5 + \eta^5 - \epsilon^2\eta^2 - \epsilon^3\eta^3\), as the abscissa and ordinate of a variable point in a plane, the curve \(\Delta = 0\), that is \((108\sigma + 27p^2 + 28p^3)^2 + 72p^5 + 80p^6 = 0\) will be the line of demarcation between those values of \(\epsilon\), \(\eta\) which correspond to one pair, and those which correspond to two pairs of imaginary roots.

For all values of \(\epsilon\), \(\eta\) corresponding to internal points of the curve \(\Delta\) there will be two imaginary and three distinct real roots; for all such as correspond to external points there will be four imaginary roots, and for points \emph{on} the curve two imaginary and two equal roots.

The curve \(\Delta\) is a curve of the 6th degree whose form will presently be discussed. But there is an important remark to be made in the first instance. Not all the points within the curve \(\Delta\) will correspond to \emph{real} values of \(\epsilon\), \(\eta\). In order that these quantities may be real, we must have
\[\epsilon^5 + \eta^5 > 2(\epsilon\eta)^{\frac{5}{2}},\]
that is
\[\sigma + q^2 + q^3 > 2q^{\frac{5}{2}}, \text{ where } q = p + 1,\]
or
\[\sigma^2 + 2(q^2 + q^3)\sigma + q^4 - 4\Sic{321}q^5 + q^6 > 0.\]
Writing this inequality under the form \(R > 0\), we see that the curve \(R = 0\) will represent a second sextic curve intersecting the former. \(\Delta\) may be called the curve of the discriminant or \emph{discriminatrix}, and will be a closed curve, and \(R\) the curve of equal parameters or \emph{equatrix}, and will consist of a single infinite branch. All points on the latter correspond to equal values of \(\epsilon\), \(\eta\), those on one side of it to real values of \(\epsilon\), \(\eta\), and those on the other side of it to conjugate values of the form \(\lambda + i\mu\), \(\lambda - i\mu\) respectively. Thus the area confined within the curve \(\Delta\) will be divided into two portions by the equatrix, and it is impossible to shut one's eyes to the inquiry as to the meaning of the variable point lying in that portion which gives conjugate values to \(\epsilon\), \(\eta\). It becomes clear by analogy that some kind of distinction must be capable of being drawn between the nature of the roots of the equation \((1,\penalty300  \epsilon,\penalty300  \epsilon^2,\penalty300  \eta^2,\penalty300  \eta,\penalty300  1\Qbr x,\penalty300  y)^5 = 0\) when \(\epsilon\), \(\eta\) are conjugate, in some sense similar or parallel to that which we know to exist between them when \(\epsilon\), \(\eta\) are real; and obviously this inference \NFolio{S2}{396}cannot be confined to equations of the particular form and degree of that above written; in a word, equations whose coefficients are not real but conjugate, must have roots of two kinds, one analogous to the real, the other to the imaginary roots of equations with real coefficients. This inference will be justified in the sequel; but in the meanwhile it will be desirable to complete the investigation of the special equation under consideration, by a discussion of the forms and relations of the two curves \(\Delta\) and \(R\). These curves we know \emph{à priori}, from what has been already demonstrated, can only meet in the three points corresponding to
\[\epsilon = \eta = 1, \quad \epsilon = \eta = \frac{1}{2}, \quad \epsilon = \eta = -\frac{1}{3};\]
and since \(p = \epsilon\eta - 1\), the abscissæ of these three points will be \(0\), \(-\frac{1}{4}\), \(-\frac{8}{9}\).

Moreover the 3rd point will be distinguished from the other two by the circumstance that \(\Delta\) does not change its sign as \(p\) passes through the value \(-\frac{8}{9}\). Consequently the two curves must touch each other at this point.

Since when \(\Delta = 0\) \(p\) lies between \(0\) and \(-\frac{9}{10}\), the curve \(\Delta\) is confined to the negative side of the axis of \(\sigma\). It is also confined to the negative side of the axis of \(p\).

For between the limits \(p = 0\), \(p = -\frac{9}{10}\),
\[648p^2 + 672p^3, \text{ that is } 24(27p^2 + 28p^3) \text{ is obviously positive,}\]
and
\[96p^6 + 176p^5 + 81p^4 = \frac{p^4}{6}\{(24p + 22)^2 + 2\} \text{ is always positive.}\]
Hence the two values of \(\sigma\) are both negative throughout the extent of the curve \(\Delta\).

Thus \(\epsilon^5 + \eta^5 - \epsilon^2\eta^2 - \epsilon^3\eta^3\) being negative, \(\epsilon^3 - \eta^2\) and \(\eta^3 - \epsilon^2\) have the same signs when \(\epsilon\), \(\eta\) are \emph{real}, as should be the case; for in order that \(\Delta\) may be capable of vanishing, \(\epsilon(\epsilon^3 - \eta^2)\) and \(\eta(\eta^3 - \epsilon^2)\) must, by Newton's rule, be \emph{both} negative, which could not be the case if either \(\epsilon\) or \(\eta\) were negative; so that \(\epsilon^3 - \eta^2\) and \(\eta^3 - \epsilon^2\) must have the same signs, in fact each must be negative.

The curve \(\Delta\) under consideration has a multiple point of the 4th order of multiplicity at the origin, where it is touched by the axis of \(p\). Its distance from the axis for the extreme value of \(p\), namely \(p = -\frac{9}{10}\), is \(\frac{27}{2000}\).

It has three real maxima and minima, two belonging to its upper portion and one to the lower portion at the points, for which \(p\) has the \emph{approximate} values \(-\frac{9}{16}\), \(-\frac{15}{22}\), and \(-\frac{7}{8}\)\Fn{The large numbers which enter into \(\Delta\) may be usefully reduced, and the equation \(\Delta = 0\) made more manageable, by aid of the simple substitutions \(\sigma = -\frac{27v}{64}\), \(p = -\frac{9u}{4}\). The equation \(\Delta = 0\) then becomes \[(v - 3u^2 + 7u^3)^2 = 2u^5 - 5u^6,\] whose maxima and minima will be given by the equation \[(v - 3u^2 + 7u^3)(-6u + 21u^2) = 5u^4 - 15u^5;\] which, making \(1 - 3u = \omega\), becomes \[270\omega^3 - 46\omega^2 - 9\omega + 1 = 0,\] whose roots are all real, and are one just a little greater than \(-\frac{1}{6}\), another a little less than \(\frac{1}{4}\), and the third a very little less than \(\frac{1}{11}\) respectively; whence \(p = \frac{3}{4}(\omega - 1)\) will have the approximate values given in the text.}.

\NFolio{S2}{397}The curve \(R\), that is \(\sigma = ((p\Sic{322} + 1) \pm (p + 1)^{\frac{3}{2}})^2\), has the values \(0\) and \(-4\) at the origin, a cusp at its extremity corresponding to \(p = -1\), where both of its branches meet and touch the axis of \(p\), and a negative maximum in its upper branch at the point where \(p = -\frac{5}{9}\).

At all points within the curve \(R\), \(\epsilon\) and \(\eta\) are conjugate, and for the points outside real. Its lower branch will meet and touch the lower portion of \(\Delta\) at the point where \(p = -\frac{8}{9}\), and its upper branch will intersect and pass out of the upper branch of \(\Delta\) at the point where \(p = -\frac{3}{4}\). The only part of the area \(\Delta\) therefore which corresponds to real values of \(\epsilon\), \(\eta\), is that which is included between the upper segment of \(\Delta\) and the upper branch of \(R\), and extends only from \(p = 0\) to \(p = -\frac{3}{4}\), that is from \(\epsilon\eta = 1\) to \(\epsilon\eta = \frac{3}{4}\Sic{323}\). Hence we may easily find an inferior limit to the values of \(\epsilon\) and \(\eta\) when the equation \((\epsilon, \eta) = 0\) has two real roots; for we have in that case \(\epsilon\), \(\eta\), \(\eta^2 - \epsilon^3\), \(\epsilon^2 - \eta^3\) all positive. Hence
\[\eta^5 > \epsilon^3\eta^3 > q^3\Sic{324}, \quad \eta^5 < \epsilon^2\eta^2 < q^2\Sic{325}.\]
Consequently \(\epsilon\), \(\eta\) must each of them always lie between \(q^{\frac{2}{5}}\), \(q^{\frac{3}{5}}\); and since the least value of \(q\) is \(\frac{1}{4}\), \(\epsilon\), \(\eta\) must each be always greater than \((\frac{1}{4})^{\frac{3}{5}}\), that is than \(\cdot 33499\)\Fn{\(\epsilon : \eta\) will have a maximum value, which can be found by writing \(\delta\epsilon : \delta\eta :: \epsilon : \eta\); and consequently, remembering that \(q = p + 1\), \(S = \epsilon^5 + \eta^5\), \(\sigma = S - q^2 - q^3\), \[\delta S : \delta q :: 5S : 2q,\] and therefore \[\delta\sigma : \delta p :: 5\sigma + q^2 - q^3 : 2q :: 5\sigma + p\Sic{326}(p + 1)^2 : 2(p + 1).\] Substituting the values of \(\delta\sigma : \delta p\) in \(\delta\Delta = 0\), and combining the result with the equation \(\Delta = 0\), \(p\) and \(\sigma\) may be found by the solution of a numerical equation of the 5th degree, and then \(\epsilon\) and \(\eta\) may be found by the solution of a quadratic and the extraction of 5th roots. To find the maxima and minima values of \(\epsilon\) and \(\eta\) themselves exactly would lead to the solution of an equation of a degree quite unmanageable. \NPar But we may first find the greatest maximum and least minimum values of \(S\), that is, \(\epsilon^5 + \eta^5\), by making \(\delta\sigma = (2\Sic{327}q + 3q^2)\delta q\) in \(\delta\Delta = 0\), which leads to an equation (I forget whether) of the 3rd or 5th degree (it is one of the two): calling this maximum and minimum \(m\), \(\mu\) respectively, and naming \(\rho\) (which of course must exceed unity) the greatest quotient of \(\frac{\epsilon}{\eta}\) or \(\frac{\eta}{\epsilon}\), we shall have \[{}^{5}\surd\left(\frac{\rho^5}{1 + \rho^5}\right)m > \epsilon; \quad \eta > {}^{5}\surd\left(\frac{1}{1 + \rho^5}\right)\mu.\] These limits will be tolerably near to the absolute maximum and minimum values of \(\epsilon\) or \(\eta\). It may be noticed that we know, from what has gone before, that \(\rho\) can never exceed \(\left(\frac{1}{q}\right)^{\frac{1}{5}}\); and consequently \(\rho^5\) cannot exceed \(4\), since \(q\) is always \(> \frac{1}{4}\).}.

\NFolio{S2}{398}There is a third curve not undeserving of notice, of only the 3rd degree, which embodies the joint effect of the two middle criteria (the two extremes being supposed to be each zero) in the two cases where Newton's rule will prove all the roots of the equation under consideration to be impossible. These criteria are \(c_1 = \epsilon^4 - \epsilon\eta^3\Sic{328}\), \(c_2 = \eta^4 - \eta\epsilon^3\Sic{329}\). But
\[c_1\eta^4 + c_2\epsilon^4 = q(2q^3 - S) = q(2q^3 - q^3 - q^2 - \sigma) = q(q^3 - q^2 - \sigma),\]
which for all values of \(q\) on the positive side of the line \(p = -1\) (that is \(q = 0\)) will have the same sign as \(q^3 - q^2 - \sigma\), which we may call \(K\)\Fn{I call \(K\) the Indicatrix, as exhibiting the joint effect of the \emph{indicia} or criteria of the Rule.}; and \(K\) positive will evidently imply that \(c_1\), \(c_2\) are one or both of them positive. The whole plane will be divided by the curve \(K\) into an \emph{upper} region (commencing at \(\sigma = \infty\)), for which \(K\) is negative, and a lower region, in which \(K\) is positive. For any point of the curve \(K\), \(\sigma = q^3 - q^2\), which within the limits of \(q\) with which we are concerned, namely those within which \(\Delta\) lies, is negative; for any point of the curve \(R\), the smaller absolute value of \(\sigma\) is
\[-q^3 - q^2 + 2q^{\frac{5}{2}} = q^3 - q^2 + 2(q^{\frac{5}{2}} - q^3),\]
which \(< q^3 - q^2\) within the limits in question. So that, remembering that each of these values of \(\sigma\) is negative, we see that the portion of the area \(\Delta\) corresponding to real values of \(\epsilon\), \(\eta\) will be completely above the curve \(K\), that is in the negative region of \(K\), and that accordingly \(\Delta\) for \emph{real values} of \(\epsilon\), \(\eta\) can never vanish when \(K\) is positive, as should be the case. This remark does not, however, apply to the conjugate region of \(\Delta\); for the curve \(K\) will \emph{pass through}\Fn{This may easily be verified; for at the point \(p = -\frac{3}{4}\) it will be found that the ordinate in \(K\) and the lower ordinate in \(\Delta\) are equal, and at the point \(p = -\frac{9}{10}\) the lower ordinate in \(\Delta\) is \(-\frac{27}{2000}\), and in \(K\) is \(-\frac{18}{2000}\); which shows that the curve \(K\) entering the area \(\Delta\) when at the lower half of the curve, at a point where \(p = -\frac{3}{4}\), must pass through its upper contour in order to cut the line \(p = -\frac{9}{10}\) as it does above the point where \(\Delta\) is touched by that line. \NPar The curve \(K\) has its negative maximum at the point \(q = \frac{2}{3}\), that is, \(p = -\frac{1}{3}\). It passes through the origin, and begins with sweeping under the curve \(\Delta\), which it enters exactly under the point where \(R\) quits \(\Delta\), and passes through \(\Delta\) at a point very close indeed to the horizontal extremity of \(\Delta\). It may be noticed that when \(p = -\frac{3}{4}\), the smaller ordinates of \(R\) and \(\Delta\) are each \(-\frac{1}{64}\), the ordinate of \(K\) and the larger ordinate of \(\Delta\) being each \(-\frac{3}{64}\). \NPar I have found the points of contact of \(K\) with \(\Delta\) by actually substituting \(q^3 - q^2\), that is, \(p(p + 1)^2\) for \(\sigma\) in \(\Delta = 0\). This gives the equation \[2064p^4 + 7352p^3 + 9823\Sic{330}p^2 + 5832p + 1296 = 0,\] one factor of which is \(4p + 3\), dividing out which we have \[516p^3 + 1451p^2 + 1368p + 432 = 0.\] The Newtonian criterion applied to the three first coefficients of the above gives \(-1362\frac{5}{9}\), showing that two of the roots are impossible; the remaining real root I find to be \(\Sic{331}\cdot 8946\), \&c. It does not appear to be a rational number.} the lower or conjugate portion of the area \(\Delta\).

(12) I may now say a few words on the signification of that portion of \(\Delta\) in which \(\epsilon\) and \(\eta\) are conjugate imaginary quantities.

\NFolio{S2}{399}In general, let
\[(a + i\alpha, b + i\beta, c + i\gamma, \ldots, c - i\gamma, b - i\beta, a - i\alpha\Qbr x, y)^n = 0\]
be an equation in which all the coefficients, reckoning simultaneously from the two ends, are conjugate to one another, and the central coefficient, if there is one, which can only be when \(n\) is even, \emph{real.}

Let \(\frac{x}{y} = p + iq\) satisfy this equation. Then evidently \(\frac{y}{x} = p - iq\) will also satisfy it; or, which is the same thing, \(\frac{x}{y} = \frac{p + iq}{p^2 + q^2}\) will satisfy it.

Now either this root will be identical with the former one, or a distinct root; in the former case we must have \(p^2 + q^2 = 1\), and the root will be of the form \(\cos \alpha + i \sin \alpha\); in the second case \(p^2 + q^2\) will differ from unity, and there will be a pair of imaginary roots of the form \(\rho(\cos \alpha + i \sin \alpha)\), \(\frac{1}{\rho}(\cos \alpha + i \sin \alpha)\), in which the real parts \(\rho\), \(\frac{1}{\rho}\) are reciprocal to one another, and the directive parts \(e^{i\alpha}\) identical. Moreover, if we write the given equation under the form \(U + iV = 0\), and suppose, as can always be done, that \(U\) and \(V\) have been divested of any algebraical common factor, it may easily be shown that the equation so prepared, and which may be called a Conjugate Equation \emph{proper}, can have no real roots and no \emph{pairs of imaginary roots} in the sense in which that term is employed in the theory of equations with real coefficients; but the distinction between \emph{simple} or solitary and \emph{twin} or associated roots reappears in the theory of conjugate equations, under a different form. It will of course be understood that the class of simple roots for which the modulus is unity is quite as general as that of twin roots, for each of which the modulus may be anything different from unity, just as in the ordinary theory the case of real is quite as general as that of imaginary roots, although the former may be represented by points on a fixed straight line, whilst the points representing the latter may be anywhere in the plane, this liberty of displacement being balanced, so to say, by the constraint of coupling. The general geometrical representation of the roots of a real equation is a system of points in a line, and a system of pairs of points at equal distances on opposite sides of the line. So the general geometrical representation of the roots of a conjugate equation will be a system of points in the circumference of a circle of radius unity, and of points situated in pairs in the same radii at reciprocal distances from the centre. In a word, in each case we may say that the roots can be geometrically represented by points on a circle, and pairs of points electrical images of each other in respect to the circle, but the radius of the circle in the one case will be infinity, in the other unity. Conjugate like real equations will have all their invariants of an even degree real, and those of an odd degree will be pure imaginaries, or real quantities affected with the multiplier \(i\). \NFolio{S2}{400}Their morphological derivatives (covariants, contravariants, \&c.) will be also conjugate forms. The whole doctrine of equations, as regards the separation of real from imaginary roots, and the determination of the limits within which the former lie, will reproduce itself with suitable modifications in the theory of conjugate equations, in which simple, on the one hand, and coupled or twin roots, on the other, will correspond respectively as analogues to the real and imaginary roots of the ordinary theory. Thus the following theorem may be demonstrated without difficulty, namely, in any conjugate equation the number of coupled roots is congruent to \(0\) in respect to the modulus \(4\) when the discriminant is positive, and to \(2\) in respect to the same modulus when the discriminant is negative\Fn{(\emph{a}) A very simple linear transformation shows the immediate connexion between the solitary and associated roots of conjugate with the real and paired imaginary roots of ordinary equations. For if \(f(x, y) = 0\) be a conjugate equation, writing \[y = v + iu, \quad x = v - iu,\] \(f(x, y)\) becomes \(F(u, v)\), a real form in \(u\), \(v\). \NPar When \(u\), \(v\) are real, we have \[\frac{y}{x} = \frac{v + iu}{v - iu} = \cos\left(2\tan^{-1}\frac{u}{v}\right) + i\sin\left(2\tan^{-1}\frac{u}{v}\right);\] when \(\frac{v}{u} = c \pm i\gamma\), the two values correspond to \[\frac{y}{x} = \frac{c + i\gamma + i}{c + i\gamma - i}, \quad \left(\frac{y}{x}\right)' = \frac{c - i\gamma + i}{c - i\gamma - i}.\] Thus \[\frac{y}{x} : \left(\frac{y}{x}\right)' :: c^2 + (\gamma + 1)^2 : c^2 + (\gamma - 1)^2;\] also \[\frac{y}{x} \times \left(\frac{y}{x}\right)' = \frac{c^2 - 1 + \gamma^2 + 2ci}{c^2 - 1 + \gamma^2 - 2ci},\] of which the modulus is obviously unity. \NPar (\emph{b}) Now it is known that if \(t\) be the number of real, and \(\tau\) of imaginary roots in the real form, \((u, v)^n\), its discriminant, bears the sign \((-)^{\frac{t(t-1)}{2}}\). Hence the sign of the discriminant of the conjugate form \((x, y)^n\) (since the determinant of \(v + iu\), \(v - iu\) is \(2i\)) will be \((-)^q\), where \[q = \frac{n(n - 1)}{2} + \frac{t(t - 1)}{2} = \frac{(t + \tau)(t - 1 + \tau) + t(t - 1)}{2} = t(t - 1) + t\tau + \frac{\tau(\tau - 1)}{2}.\] \NPar Hence since \(\tau\) and \(t(t - 1)\) are both even, \((-)^q = (-)^{\frac{\tau(\tau-1)}{2}}\), and the sign of the discriminant of a conjugate form is \(+\) or \(-\) according as the number of imaginary roots does or does not contain \(4\) as a factor. \NPar It must be remembered that the sign of the discriminant is not in general the same as that of the \emph{zeta} or squared product of differences of the roots. The sign of the \emph{zeta} for real equations follows precisely the same law as the sign of the \emph{discriminant} for conjugate ones.}. We see now how to interpret the effect of the variable point whose coordinates are \(\epsilon^5 + \eta^5\) and \(\epsilon\eta\) lying within the area \(\Delta\), in that portion of it for which \(\epsilon\), \(\eta\) become imaginary; namely it is that in such case the equation \((\epsilon, \eta) = 0\), which then becomes of a conjugate form, will have three simple and two twin roots; and thus the unity of the interpretation is restored if we choose, as we very well may, to extend the use of these terms to the real roots and the paired imaginary roots of ordinary \NFolio{S2}{401}equations. We may neglect the curve of reality \(R\) altogether, and affirm that all over the area \(\Delta\), \(\epsilon\), \(\eta\) will have such values as will give rise to three simple and two coupled roots.

(13) That part of the theorem of Newton which had received a demonstration from Maclaurin and Campbell in the generalized form in which I have enunciated it in this paper, may be easily extended to the case of conjugate equations. It will, as applied to them, read thus: If the \((n - 1)\) quadratic derivatives of a conjugate form of the \(n\)th degree, all whose roots are simple, be multiplied respectively by the coefficients of any other conjugate form, all whose roots are also \emph{simple}, of the degree \((n - 2)\), and the sum of these products be taken as a new quadratic form, the discriminant of this latter must be positive, or, which is the same thing, its determinant must be negative.

(14) So much for the case of \(n = 5\). If we were to proceed to the consideration of equations of the 6th degree, \emph{two} cases of resistance would present themselves in the demonstration of Newton's rule, namely one in which the signs of the criteria are \(- + + + -\), the other \(- + - + -\). In the latter it would only be necessary to show that the discriminant is necessarily negative\Sic{332}, since we know from the derivatives that the equation must have four imaginary roots, and the choice would lie between the alternatives of there being four or six. In the former case the derivatives only indicate the necessary existence of two real\Sic{333} roots, and it would become requisite to prove that there must be four or six---an alternative which depends not on the sign of one function of the coefficients, but on the nature of the signs of two such functions given by Sturm's or any equivalent theorem. It would thus become requisite to prove that two functions of the coefficients, say \(L\), \(M\), could not \emph{both} be negative; and this might be shown by demonstrating the existence of two quantities, \(L'\), \(M'\), other functions of the coefficients incapable of assuming any but the positive sign such that \(L'L + M'M\) would be necessarily positive.

\Head{\textsc{Part II.---On the limit to the number of real roots in equations of the form} \(\Sigma(ax + b)^n\).}
(15) I shall now proceed to the consideration of a theorem relating to a particular class of ordinary equations, which occurred to me in the course of and in connexion with the preceding investigations. The theorem itself, but unaccompanied by proof, has appeared in the \emph{Comptes Rendus} of the Academy for the month of March 1864.

Both as regards its nature and the processes involved in the proof, it stands in close relation to Newton's rule, my study of which in fact led me to its discovery. It will therefore take its place most appropriately in this paper.

\NFolio{S2}{402}Certain preliminary properties of circulation introducing some new notions of polarity must be first established, by way of Lemmas to the proof in question.

By a \emph{type} let us understand a succession of symbols of any subject matter whatever susceptible of receiving the signs \(+ -\), or any suchlike indications of opposite polarity.

Let \(a\), \(b\), \(c\), \(\ldots\) \(i\), \(k\), \(l\) be any such type, where the \emph{elements} \(a\), \(b\), \(c\), \(\ldots\) may be regarded either as points in a line or rays in a pencil affected respectively with the signs of \(+\) and \(-\).

Then by a \emph{per-rotatory} circulation of such type, I mean the act of passing from the first element to the second, from the second to the third, \&c., from the last but one to the last, and from the last to the first.

By a \emph{trans-rotatory} circulation of the same, I mean the act of passing from the first to the second, the second to the third, \&c., from the last but one to the last, and from the last to the first, \emph{with its sign reversed.}

A type considered subject to per-rotatory circulation may be termed a Per-rotatory Type; one subject to the other sort of circulation, a Trans-rotatory Type.

If \(a\), \(b\), \(c\), \(d\), \(e\) be a per-rotatory type, its direct \emph{phases} are
\[\begin{matrix} a, & b, & c, & d, & e, \\ b, & c, & d, & e, & a, \\ c, & d, & e, & a, & b, \\ d, & e, & a, & b, & c, \\ e, & a, & b, & c, & d, \end{matrix}\]
and its retrograde phases
\[\begin{matrix} a, & e, & d, & c, & b, \\ e, & d, & c, & b, & a, \\ d, & c, & b, & a, & e, \\ c, & b, & a, & e, & d, \\ b, & a, & e, & d, & c. \end{matrix}\]

If, on the other hand, \(a\), \(b\), \(c\), \(d\), \(e\) be a trans-rotatory type, its direct \emph{phases} will be
\[\begin{matrix} a, & b, & c, & d, & \bar{e}, \\ b, & c, & d, & \bar{e}, & \bar{a}, \\ c, & d, & \bar{e}, & \bar{a}, & \bar{b}, \\ d, & \bar{e}, & \bar{a}, & \bar{b}, & \bar{c}, \\ \bar{e}, & \bar{a}\Sic{334}, & \bar{b}, & \bar{c}, & \bar{d}, \end{matrix}\] \NFolio{S2}{403}and its retrograde phases
\[\begin{matrix} a, & \bar{e}, & \bar{d}, & \bar{c}, & \bar{b}, \\ \bar{e}, & \bar{d}, & \bar{c}, & \bar{b}, & \bar{a}, \\ \bar{d}, & \bar{c}, & \bar{b}, & \bar{a}, & e, \\ \bar{c}, & \bar{b}, & \bar{a}, & e, & d, \\ \bar{b}, & \bar{a}, & e, & d, & c, \end{matrix}\]
where the sign \((-)\) is, for greater convenience of writing, placed over instead of before the elements which it affects; and so on in general a type of \(n\) elements, whether per-rotatory or trans-rotatory, will admit of \(n\) direct and \(n\) retrograde phases.

If we count the number of variations of sign in the circulations of any phase of a per-rotatory type, this number will be the same for all the phases, and will be an even number; this even number may be termed the variation-index of the type.

So, again if, whatever be the original signs of the element\Sic{335} in a trans-rotatory type, we count the number of variations in the circulation of any of its phases, this number also will be constant and will be odd, and this odd number may then be termed the variation-index of the type.

(16) Let any phase be taken of a per-rotatory type, and out of such phase let any element be \emph{suppressed}; then we obtain a type one degree lower in the elements, which, if we please, we may consider as a trans-rotatory type, and such trans-rotatory type may be termed a derivative of the original per-rotatory one.

In like manner any phase being taken of a trans-rotatory type, one element may be suppressed, and the reduced type treated as a per-rotatory one, and termed a derivative of the original trans-rotatory one.

We may now enunciate the following important general proposition, namely:

Any trans-rotatory type or any per-rotatory type whose variation-index is different from zero being given, a per-rotatory derivative of the one and a trans-rotatory derivative of the other may be found such that the variation-index of the derived types in either case shall be less by a unit than the variation-index of the types from which they are derived.

Case (1). Let the given type be per-rotatory. Then by hypothesis, since it has some variations, we may find a phase of it beginning with \(+\) and ending with \(-\), by which I mean beginning with an element that is positive and ending with one that is negative. This gives rise to two sub-cases.
\[\begin{aligned} &T, \text{ the phase in question, will be } + \ldots + - \\ &\Theta, \text{ the phase in question, will be } + \ldots - -. \end{aligned}\] \NFolio{S2}{404}In either sub-case let the last sign be suppressed, and the result treated as a trans-rotatory type; then \(T\), \(\Theta\) become respectively \(T'\), \(\Theta'\), where
\[T' \text{ is } + \ldots +\]
and
\[\Theta' \text{ is } + \ldots -\]
and evidently the variation-index of \(T -\) variation-index of \(T' =\) number of changes of sign in \(+ - +\) less changes of sign in \(+ - = 2 - 1 = 1\); and again variation-index of \(\Theta -\) variation-index of \(\Theta' =\) number of changes of sign in \(- - +\) less changes of sign in \(- - = 1 - 0 = 1\). Hence the theorem is proved for the case where the given type is per-rotatory.

Case (2). Let the given type be \emph{trans-rotatory.}

Then, again, there must either be a phase of the form \(P\), or one of the form \(\Phi\), where \(P\) represents a \emph{continual succession} of signs of the same name as \(+ + \ldots +\) or \(- - \ldots -\), and \(\Phi\) represents a succession beginning with one sign as \(+\) and ending with one or more signs \(-\), or else beginning with \(-\) and ending with a succession of signs \(+\). Essentially, then, as a change of signs throughout a whole succession does not affect the variation-index, we may suppose
\[\begin{aligned} P &= + \ldots + +, \\ \Phi &= - \ldots - + \ldots +, \end{aligned}\]
the signs intervening between the two expressed signs \(-\) in \(\Phi\) being filled up in any manner whatever, and those between the two signs \(+\) with signs exclusively \(+\).

Let now that phase of \(\Phi\) be taken which commences with the first sign of the final succession of \(+\). Then \(\Phi\) becomes
\[(\Phi) = + \ldots + + \ldots +,\]
which is of the form
\[+ \ldots + +,\]
so that \(P\) is only a particular case of \((\Phi)\). If the last sign in \((\Phi)\) be suppressed and the result treated as a per-rotatory type be called \((\Phi)'\), so that \((\Phi)' = + \ldots +\), we have variation-index in \((\Phi) -\) variation-index in \((\Phi)' =\) changes of sign in \(- +\) less changes of sign in \(+ + = 1 - 0 = 1\).

Hence the proposition is established for both cases.

(17) The theorem to which this Lemma-proposition is to be applied concerns equations of the form
\[\epsilon_1u_1^m + \epsilon_2u_2^m + \ldots + \epsilon_nu_n^m = 0,\]
where \(u_1\), \(u_2\), \(\ldots\), \(u_n\) are any linear functions of \(x\), \(y\); \(m\) is any positive integer, and \(\epsilon_1\), \(\epsilon_2\), \(\ldots\) \(\epsilon_n\) are each respectively and separately, either \emph{plus unity} or \emph{minus unity.}

\NFolio{S2}{405}Such an equation for convenience of reference may be termed a superlinear equation, and the function equated to zero a superlinear function.

Every superlinear function may be conceived as having attached to it a pencil of rays constructed in a manner about to be explained.

We may conceive the function to be prepared in such a manner, that, supposing \(ax + by\) to be any one of the \(n\) linear elements \(u\), every \(b\) shall be positive. If \(m\) is even, this can be effected by writing when required for \(ax + by\), \(-ax - by\) without further change. If \(m\) is odd, we may write when required \(-ax - by\) in place of \(ax + by\), changing at the same time the factor \(\epsilon\), which appertains to \((ax + by)^m\) from \(+1\) to \(-1\), or, \emph{vice versâ}, from \(-1\) to \(+1\).

Now take in a plane any two axes of coordinates \(O\xi\), \(O\eta\), and consider \(a\), \(b\) as the \(\xi\) and \(\eta\) coordinates of a point. All the \(n\) points thus obtained, on account of every \(b\) being positive, will lie on the same side of the axis \(O\xi\), and thus the entire \(n\) linear functions will be represented by a pencil of \(n\) rays, the two extreme rays of which make an angle less than two right angles with each other; but each term of the superlinear function contains, besides \((ax + by)^n\Sic{336}\), a definite multiple \(+1\), or \(-1\), and we must accordingly, to completely express such term, conceive every ray affected with a distinct sign \(+\) or \(-\). A pencil thus drawn with its rays so polarized will give a complete representation of any given superlinear function, and may be called its type-pencil\Fn{Let a circle be imagined pierced by a pencil containing any number of rays protracted in both directions, say in the opposite points \(a\), \(\alpha\); \(b\), \(\beta\); \(c\), \(\gamma\); \(d\), \(\delta\); and let these points, taken in order of natural succession from left to right, or right to left, be \(a\), \(b\), \(c\), \(d\), \(\alpha\), \(\beta\), \(\gamma\), \(\delta\). Then, commencing with any point \(c\), a \emph{complete} circulation will be represented by the succession of transits \[c \text{ to } d, \quad d \text{ to } \alpha, \quad \alpha \text{ to } \beta, \quad \beta \text{ to } \gamma, \quad \gamma \text{ to } \delta, \quad \delta \text{ to } a, \quad a \text{ to } b, \quad b \text{ to } c.\] But whether \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) bear respectively the same signs or signs contrary to those of \(a\), \(b\), \(c\), \(d\), the transit between any two points \(\beta\) to \(\gamma\) will be of the same nature, as regards continuance or change of sign, as the transit from \(b\) to \(c\), and thus we see that the complete cycle or total revolution above indicated is only a reduplication of, and may be fully designated by the hemicyclic succession \(c\) to \(d\), \(d\) to \(\alpha\), \(\alpha\) to \(\beta\), \(\beta\) to \(\gamma\), for which the number of variations therefore will be the same as for any similar succession obtained by commencing with any other element in the original system of points instead of \(c\). If the opposite points bear like signs, the above succession of transits may be indicated by the order \(c\), \(d\), \(a\), \(b\), \(c\); if they bear contrary signs by the order \(c\), \(d\), \(\bar{a}\), \(\bar{b}\), \(\bar{c}\), and thus it is that the idea arises of the two kinds of so-called circulation, but which are in fact only more or less disguised species of semicirculation.}.

I am now able to state the following proposition:

(18) \emph{The number of real roots in a superlinear equation cannot exceed the variation-index of its type-pencil, regarded as a per-rotatory type, if the degree of the equation be even, and as a trans-rotatory type if the degree of the equation be odd.} I prove this inductively as follows.

\NFolio{S2}{406}Suppose the theorem to be true when the variation-index of the type-pencil is not greater than the even number \(\nu\), and consider an equation of the odd degree \((2i + 1)\), for which the type-pencil viewed as trans-rotatory has the variation-index \(\nu + 1\).

Let a \emph{phase} of this type be taken, say corresponding to the rays \(\rho_n\), \(\rho_{n-1} \ldots \rho_2\), \(\rho_1\), such that the per-rotatory type obtained by striking out the term \(\rho_1\) has the variation-index \(\nu\) (as we know may be done by virtue of the Lemma).

Take for new axes \(O\xi'\), \(O\eta'\), when\Sic{337} \(O\xi'\) coincides with \(\rho_1\); then it is clear that the pencil \(\rho_n\), \(\rho_{n-1} \ldots \rho_2\), \(\rho_1\) will still serve as a type-pencil to the given function, the only change being that some of the rays, namely those that did lie on one side of \(\rho_1\), have been inverted in direction and changed in sign (corresponding to a change in the coefficients \(a\), \(b\), accompanied with a change in the sign of the corresponding \(\epsilon\)), whilst the rays on the other side of \(\rho_1\) have been left unaltered.

The points \((a_1, b_1)\), \((a_2, b_2) \ldots (a_n, b_n)\) corresponding to the rays \(\rho_1\), \(\rho_2\), \(\ldots \rho_n\) will, with respect to the new axes, change their values, becoming converted into \((\alpha_1, 0)\), \((\alpha_2, \beta_2)\), \((\alpha_3, \beta_3)\), \(\ldots (\alpha_n, \beta_n)\), where \(\beta_2\), \(\beta_3\), \(\ldots \beta_n\) will still all be positive, the angle between \(\rho_1\) and \(\rho_n\) being the same as between the two extreme rays in the original figure of the type-pencil, and the superlinear equation may now be written in the form
\[F(u, v) = \epsilon_1(\alpha_1u)^{2i+1} + \epsilon_2(\alpha_2u + \beta_2v)^{2i+1} + \epsilon_3(\alpha_3u + \beta_3v)^{2i+1} \ldots + \epsilon_n(\alpha_nu + \beta_nv)^{2i+1} = 0,\]
where \(u\), \(v\) are real linear functions of \(x\), \(y\).

Let the derivative of this function be taken in regard to \(v\), and we have
\[\frac{1}{2i + 1}F'(u, v) = \beta_2\epsilon_2(\alpha_2u + \beta_2v)^{2i} + \beta_3\epsilon_3(\alpha_3u + \beta_3v)^{2i} \ldots + \beta_n\epsilon_n(\alpha_nu + \beta_nv)^{2i},\]
where \(\beta_2\epsilon_2\), \(\beta_3\epsilon_3 \ldots \beta_n\epsilon_n\) have the same signs as \(\epsilon_2\), \(\epsilon_3\), \(\ldots \epsilon_n\) respectively.

Now the pencil-type of \(F'(u, v)\) will be the per-rotatory type \(\rho_n\), \(\rho_{n-1}\), \(\ldots \rho_2\), of which by construction the variation-index is \(\nu\). Hence by hypothesis \(F'(u, v)\) has not more than \(\nu\) real roots, that is, at least \(2i - \nu\) imaginary roots. Hence \(F(u, v)\) has at least that number of imaginary roots, that is, at most \((2i + 1) - (2i - \nu)\), that is, \(\nu + 1\) real roots. Hence if the theorem is true for \(\nu\) an even number, it is true for \(\nu + 1\).

In like manner let us proceed to show that when it is true for \(\nu\) an odd number, it would remain true for \(\nu + 1\).

The reasoning will be precisely similar to that followed in the antecedent case. We must find a phase of the \emph{per-rotatory} type \(\rho_n\), \(\rho_{n-1}\), \(\ldots \rho_2\), \(\rho_1\) having the variation-index \(\nu + 1\) such that the trans-rotatory reduced type \(\rho_n\), \(\rho_{n-1}\), \(\ldots \rho_2\) shall have the variation-index \(\nu\); the new pencil will still continue to be a type-pencil of the given superlinear function, the change of direction in the \NFolio{S2}{407}bunch of rays on one side of \(\rho_1\) being now unaccompanied with change of sign, such change corresponding to \(\epsilon(ax + by)^{2i}\) becoming changed into \(\epsilon(-ax - by)^{2i}\) without \(\epsilon\) undergoing a change of sign.

As before, the axes of coordinates are transformed from \(\xi\), \(\eta\) into \(\xi'\), \(\eta'\), and we obtain
\[\begin{aligned} F(u, v) &= \epsilon_1(\alpha_1u)^{2i} + \epsilon_2(\alpha_2u + \beta_2v)^{2i} + \ldots + \epsilon_n(\alpha_nu + \beta_nv)^{2i}, \\ \frac{1}{2i}F'(u, v) &= \beta_2\epsilon_2(\alpha_2u + \beta_2v)^{2i-1} + \ldots + \beta_n\epsilon_n(\alpha_nu + \beta_nv)^{2i-1}, \end{aligned}\]
for which the type-pencil is the trans-rotatory type \(\rho_n\), \(\rho_{n-1}\), \(\ldots \rho_2\), of which by construction the variation-index is \(\nu\), so that its number of imaginary roots is \(2i - 1 - \nu\), and consequently the number of real roots of \(F(u, v)\) will be \(\nu + 1\).

Thus, then, if the theorem be true for \(\nu\), whether \(\nu\) be even or odd, it will be true for \(\nu + 1\).

But when \(\nu = 0\), the superlinear function becomes a sum of even powers of linear functions of \(x\), \(y\), all taken with the same sign, of which the number of roots is evidently \(0\). Hence, being true for this case, the proposition is true universally.

It will be noticed that the algebraical part (as distinguished from the purely polartactic part of the above demonstration) depends on the principle of which such abundant use has been made in the former part of this dissertation, namely that the number of imaginary roots in any ordinary algebraical equation in \(x\) cannot be increased when we operate any homographic substitution upon \(x\), and take the derivative of the equation thus transformed in lieu of the original\Fn{For greater clearness I present in an inverted order of arrangement a summary of the foregoing argument. \NPar By an \(i\)th derivative of \(f(x, y)\) is meant any derived form \[\left(\lambda_1\frac{d}{dx} + \mu_1\frac{d}{dy}\right)\left(\lambda_2\frac{d}{dx} + \mu_2\frac{d}{dy}\right) \ldots \left(\lambda_i\frac{d}{dx} + \mu_i\frac{d}{dy}\right)f(x, y),\] the \(\lambda\), \(\mu\) quantities being any real quantities whatever. Then I say--- \NPar 1. If \(T\) is the type-pencil (per-rotatory or trans-rotatory) of any superlinear form \(F\), every derivative of \(T\) of the contrary name is the type-pencil of some first derivative of \(F\), as shown in art. (18). \NPar 2. A derivative of \(T\) of contrary name may be found such that its variation-index shall be less by a unit than that of \(T\) itself, as shown in art. (16). \NPar 3. Hence if \(i\) is the variation-index of the type-pencil of \(F\), an \(i\)th derivative of \(F\) may be found such that its variation-index shall be zero, and consequently having no real roots. \NPar Hence, finally, since the number of real roots of any rational integral homogeneous function in \(x\), \(y\) cannot exceed by more than \(i\) the number of the real roots in any of its \(i\)th derivatives, \(F\) cannot have more real roots than there are units in the variation-index of its type-pencil. \NPar The subtle point of the argument, it will be noticed, lies in forming the conception of the variation-index to a trans-rotatory pencil, in which the singular phenomenon occurs of a reversal of \emph{relative polarity} in passing from the last ray to the first, whereas in a per-rotatory pencil any ray indifferently may be regarded as the initial ray, no such reversal in that case taking place.}.

\NFolio{S2}{408}(19) The proposition above established leads immediately to the theorem and corollary following, namely:

\textsc{Theorem.} If \(c_1\), \(c_2\), \(\ldots c_n\) be a series of ascending or descending magnitudes, and \(m\) any positive integer, the equation
\[\lambda_1(x + c_1)^m + \lambda_2(x + c_2)^m + \ldots + \lambda_n(x + c_n)^m = 0\]
cannot have more real roots than there are changes of sign in the sequence \(\lambda_1\), \(\lambda_2\), \(\ldots \lambda_n\), \((-)^m\lambda_1\).

For obviously \((1, c_1)\), \((1, c_2)\), \(\ldots (1, c_n)\) will be points corresponding to rays within a semirevolution, and therefore forming a type-pencil.

\emph{Corollary.} If the above equation be transformed by any real homographic substitution into the form
\[\mu_1(y + \gamma_1)^m + \mu_2(y + \gamma_2)^m + \ldots + \mu_n(y + \gamma_n)^m = 0,\]
where \(\gamma_1\), \(\gamma_2\), \(\ldots \gamma_n\) are taken in ascending or descending order, the number of changes of sign in the series \(\mu_1\), \(\mu_2\), \(\ldots \mu_n\), \((-)^m\mu_1\) is \emph{invariable}\Fn{It may be noticed that, contrariwise, the limit to the number of real roots given by Newton's criteria is \emph{not} an invariant; it fluctuates with the homographic transformations operated upon the equation; and a question suggests itself as to the maximum value the number of imaginaries indicated by the rule can attain. I presume this maximum is not in all cases necessarily the actual number of the imaginary roots possessed by the equation.}; for the effect of any such formation\Sic{338} will be to leave the type-pencil unaltered except in its \emph{phase.}

(20) If we look to the undeveloped form of the superlinear function
\[S = \epsilon_1u_1^m + \epsilon_2u_2^m + \ldots + \epsilon_nu_n^m,\]
and are supposed to possess no knowledge of the coefficients which enter into the linear elements \(u\), we may still draw some general inferences as to the limit of the number of real roots in \(S = 0\). Thus if the number of positive units \(\epsilon\) is \(j\), and of the negative units \(k\), and \(j\) is not greater than \(k\), it is obvious that, whatever may be the form of the type-pencil to \(S\), its variation-index cannot be more than \(2j\) when \(m\) is even, nor more than \(2j + 1\) when \(m\) is odd; for the arrangement the most favourable to the largeness of the number of the real roots is that where every two rays with the signs belonging to the \(j\) group of \(\epsilon\) are separated by one or more of the rays with a contrary sign to themselves. Thus it appears that when only the units \(\epsilon_1\), \(\epsilon_2\), \(\ldots \epsilon_n\) are given, we may impose a maximum upon the number of real roots in the superlinear equation; this limit may be called the \emph{absolute maximum}, being the double of the inferior number of like signs in the series \(\epsilon_1\), \(\epsilon_2\), \(\ldots \epsilon_n\) when the degree is even, and one more than such double when the degree is odd\Fn{(\emph{a}) If a superlinear form of an odd degree contains an odd number of terms, say \(2k + 1\), the greatest value of the \emph{inferior} number of like signs is \(k\), and the extreme limit to the number of real roots will be \(2k + 1\). \NPar If it contain an even number of terms, say \(2k\), the greatest value of the inferior index is \(k\); but for this particular case it will readily be seen that a limit may be assigned to the variation-index closer than that given by the rule in the text; in fact the variation-index cannot in that case exceed \(2k - 1\), which will therefore be the extreme limit to the number of real roots. Now suppose the canonizant of an odd-degreed function of \(x\), \(y\) to have all its roots real, then it may be expressed by a superlinear form of which the number of terms will be \(2i + 1\) or \(2i\), according as the degree is \(4i + 1\) or \(4i - 1\). In the one case the number of real roots cannot exceed \(2i + 1\), in the other \(2i - 1\). Hence the following somewhat curious theorem: \NPar (\emph{b}) \emph{If the canonizant of an odd-degreed quantic in \(x\), \(y\), of the degree \(4i \pm 1\), has} no \emph{imaginary roots, the quantic itself must have at least \(i\) pairs of imaginary roots.} From the fact that when the roots of the canonizant of a quintic are all real there must be one pair at least of imaginary roots, we can infer that when the discriminant of a quintic is positive and that of its canonizant is negative, the equation has one real and four imaginary roots. This observation has led to a long train of reflections, which will be found embodied in the 3rd part of the memoir.}.

\NFolio{S2}{409}The \emph{specific maximum}, on the other hand, will depend on the form of the type-pencil, and cannot be ascertained until the coefficients of the linear elements are given. It can never exceed, but may be less than the absolute maximum. It may, indeed, be easily proved that \emph{in general} the specific maximum will be less than the absolute maximum. Thus, by way of example, suppose the degree to be even, and the inferior number of like signs to be \(2\); the absolute maximum number of real roots will be four, but the specific maximum will more generally be only two. For let the number of linear terms in the superlinear function be \(2 + n\), \(n\) being \(2\) or any greater number; and first, to fix the ideas, suppose \(n = 2\). The type-pencil, which is to be read per-rotatorily, consists of four rays, say \(a\), \(b\), \(c\), \(d\), following each other in uninterrupted circular order, of which two are to bear positive and two negative signs. If the two negative signs fall on \(a\), \(c\) or on \(b\), \(d\), the variation-index will be \(4\), but in the other four cases of incidence such index will be only \(2\). Consequently the chance is \(2\) to \(1\)\Fn{This, in fact, is identical in substance with the noted problem of determining the chance that two straight lines drawn on a black board will cross. Mr Cayley, of whom it may be so truly said, whether the matter he takes in hand be great or small, “nihil tetigit quod non ornavit,” suggests the following independent proof of this. Taking unity as the length of the contour, fixing the extremity of one of the lines, and calling \(s\) the distance of its other end from it measured on the contour, the chance of the second line crossing this is easily seen to be \(2s(1 - s)\), which, integrated between \(s = 0\), \(s = 1\), gives \(\frac{1}{3}\), as before obtained.} that the specific maximum, which may be \(4\), is not greater than \(2\); and consequently the chance that there will be four real roots in the equation will be only a chance (too difficult to be calculated, but which is a function of the degree of the equation) \emph{of} the chance \(\frac{1}{3}\) that there will be as many as four real roots in the equation \(u_1^m + u_2^m - u_3^m - u_4^m = 0\), where \(u_1\), \(u_2\), \(u_3\), \(u_4\) are unknown linear functions of \(x\): thus we are entitled to say that \emph{in general} the number of real roots in such an equation is \emph{not} the maximum four, but a less number. This remark is of importance, as showing that on this subject it is possible to speak with scientific \NFolio{S2}{410}certainty, and on other than empirical grounds, of what may \emph{in general} be expected to take place. Thus we find Newton declaring twice over in the chapter quoted, that \emph{in general} his rule will give not merely the maximum\Sic{339}, but the actual number of the imaginary roots in an equation. I am strongly inclined to doubt the truth of this assertion; but it is important to be satisfied by analogy that such an assertion may rest on a scientific and demonstrative basis, and not on the utterly fallacious foundation of arithmetical empiricism\Fn{A few additional words on this question of probability may not be unacceptable. In order to meet the case of the degree of the superlinear form or equation being odd as well as even, let it be supposed known under the form \[\sum_{i=1}^{n} \lambda_i(x + c_i)^m,\] the value of the quantities \(c\) being supposed to be left wholly indeterminate, and only the signs of the quantities \(\lambda\) to be given. Let \(\omega\) be the inferior number of like signs in the \(\lambda\) series, meaning thereby that the number of signs of one sort is \(\omega\), and of the other sort \(\omega\), or more than \(\omega\). \NPar Let the probability of the specific maximum of real roots being \(2k\) when \(m\) is even, be represented by \(p_{2k}\), and of its being \(2k + 1\) when \(m\) is odd by \(\pi_{2k+1}\); also let \(s_{2k}\), \(\sigma_{2k+1}\) represent the number of cases when \(\omega\) and \(n\) are given which correspond to the specific maximum being \(2k\), \(2k + 1\) respectively. Suppose \(\omega = 1\), then obviously, when \(m\) is even, we have \(s_2 = n\), \(p_2 = 1\). But when \(n\Sic{340}\) is odd \(\sigma_1 = 2\) (for when either extreme element alone is negative the trans-rotatory cycle has the variation-index unity), and \(\sigma_3 = n - 2\), so that \[\pi_1 = \frac{2}{n}, \quad \pi_3 = \frac{n - 2}{n}.\] \NPar Again, suppose \(\omega = 2\), \(m\) being even; then obviously \(s_2\) is the number of contiguous duads in a cycle of \(n\) elements, and \(s_4\) is the remaining number of duads; hence \[s_2 = n, \quad s_4 = n\frac{n - 1}{2} - n = n\frac{n - 3}{2};\] so that \[p_2 = \frac{2}{n - 1}, \quad p_4 = \frac{n - 3}{n - 1}.\] \NPar 2nd. Suppose \(\omega = 2\), \(m\) being odd, so that \(\sigma_1\), \(\sigma_3\), \(\sigma_5\) will have to be separately estimated. To fix the ideas, let the \(\lambda\) series be termed \(a\), \(b\), \(c\), \(d\), \(e\), \(f\), \(g\), in which two of the elements are supposed of one sign, say negative, and the rest of the opposite sign, say positive; then the only dispositions of sign which correspond to the specific maximum being \(1\) are those in which \(a\), \(b\) or else \(f\), \(g\) are both negative. Hence \(\sigma_1 = 2\). Again, the dispositions of sign which make the specific maximum equal to \(3\) are those in which \(a\), \(g\) are both negative, those in which \(a\) and \(c\), \(d\), \(e\), or \(f\) are negative, those in which \(g\) and \(e\), \(d\), \(c\), or \(b\) are negative, and, finally, those in which any two contiguous elements except the \(a\) and \(g\) are negative. Hence \(\sigma_3 = 1 + 2(n - 3) + (n - 3) = 3n - 8\); and it should be observed that this result cannot be prejudiced in its generality by the supposition of any of the components of \(\sigma_3\) becoming negative, since \(\omega = 2\) implies that \(n\) is at least \(4\). Hence, finally, \[\sigma_5 = \frac{n^2 - n}{2} - (3n - 8) - 2 = \frac{n^2 - 7n + 12}{2} = \frac{(n - 3)(n - 4)}{2};\] so that \[\pi_1 = \frac{4}{n^2 - n}, \quad \pi_3 = \frac{6n - 20}{n^2 - n}\Sic{341}, \quad \pi_5 = \frac{n^2 - 7n + 16}{n^2 - n}\Sic{342}.\] This example serves to show how much more difficult is the computation of the respective probabilities when \(m\) is odd than when \(m\) is even, owing to the break of continuity in the cycle of readings on passing from the last to the first term. \NPar It seems hardly worth while to pursue this subject in greater detail. I will only notice that when \(m\) is even the chance of the specific maximum attaining the absolute maximum, that is, becoming \(2\omega\), will depend on the proportion of the ways in which in a cycle of \(n\) elements \(\omega\) of them may be marked with a distinctive sign in such a way that no two of such signs shall come together. Accordingly I find by a computation of no great difficulty, \[s_{2\omega} = \frac{n(n - \omega - 1)!}{\omega!(n - 2\omega)!},\] and hence, since the total number of combinations of \(n\) elements \(\omega\) and \(\omega\) together is \(\frac{n!}{\omega!(n - \omega)!}\), I deduce \[p_{2\omega} = \frac{(n - \omega)!(n - \omega - 1)!}{(n - 1)!(n - 2\omega)!}.\] Thus when \(n\) has its minimum value, namely, \(2\omega\), \(p_{2\omega} = \frac{\omega!(\omega - 1)!}{(2\omega - 1)!}\), and becomes very small as \(\omega\) increases. When again \(n\) increases towards infinity \(p_{2\omega}\) approaches indefinitely near to unity, and the chance approaches near to certainty of the specific not becoming less than the absolute maximum of real roots.}.

\NFolio{S2}{411}\Head{\textsc{Notes to Part II.}}
\Head{\emph{On the probability of the specific superior limit to the number of real roots in a superlinear equation equalling any assigned integer.}}
(21) The question comes to that of determining the probability of a per-rotatory or trans-rotatory pencil with a definite number of rays of each kind possessing a given variation-index.

Since the footnote below was written, a method has occurred to me of obtaining the probability in question in general terms, as follows.

For a \emph{per-rotatory} pencil of \(\mu\) positive and \(\nu\) negative rays. Let \([\mu, \nu, g]\) be the probability of the rays being so disposed as to give rise to \(2g\) variations of sign in making a complete revolution. Then there will be \(g\) distinct groups of positive, and \(g\) of negative rays. The number of partitions with permutations of the parcels \emph{inter se} of \(\mu\) elements in \(g\) parcels is
\[\frac{(\mu - 1)(\mu - 2)\ldots(\mu - g + 1)}{1.2\ldots(g - 1)},\]
and of \(\nu\) elements into \(g\) parcels is
\[\frac{(\nu - 1)(\nu - 2)\ldots(\nu - g + 1)}{1.2\ldots(g - 1)}.\]

If we combine each parcel with each in every possible way, and then imagine the combined parcels let into a circle containing \(m + n\Sic{343}\) places and shifted round in the circle through a complete revolution, we shall obtain
\[(\mu + \nu).\frac{(\mu - 1)(\mu - 2)\ldots(\mu - g + 1)}{1.2\ldots(g - 1)}.\frac{(\nu - 1)(\nu - 2)\ldots(\nu - g + 1)}{1.2\ldots(g - 1)}\] \NFolio{S2}{412}arrangements; but on examination it will be found that every arrangement so produced will be repeated \(g\) times; moreover it is obvious that no other arrangement giving rise to \(g\) groups of each sort can be found. Hence the true number of distinct groupings of the sort in question is
\[\frac{(\mu + \nu)}{g}.\frac{(\mu - 1)(\mu - 2)\ldots(\mu - g + 1)}{1.2\ldots(g - 1)}.\frac{(\nu - 1)(\nu - 2)\ldots(\nu - g + 1)}{1.2\ldots(g - 1)}.\]
And the total number of arrangements, which is the number of ways in which \(\mu\) things can be distributed over \((\mu + \nu)\) places, is \(\frac{(\mu + \nu)!}{\mu!\nu!}\). Hence we obtain
\[\begin{aligned}{} [\mu, \nu, g] &= \frac{\mu!\nu!}{(\mu + \nu - 1)!}\left\{\frac{(\mu - 1)(\mu - 2)\ldots(\mu - g + 1) \times (\nu - 1)(\nu - 2)\ldots(\nu - g + 1)}{1.2.(g - 1)(1.2\ldots g)}\Sic{344}\right\} \\ &= \frac{\mu!(\mu - 1)!\nu!(\nu - 1)!}{g!(g - 1)!(\mu - g)!(\nu - g)!(\mu + \nu - 1)!}. \end{aligned}\]

If there should appear any obscurity in the statement of the method by which has been obtained the number of distinct distributions of the \(\mu\), \(\nu\) elements into \(g\) groups of each, the reader is referred to the equation in differences obtained further on in this Note, by which all doubt of the correctness of the result will be removed.

(22) For a \emph{trans-rotatory} pencil of rays, to ascertain the probability of the variation-index being \(2g + 1\).

Imagine a circular arrangement of \(\mu\) positive elements and \(\nu\) negative elements containing \(2\gamma\) variations.

Let this circle be supposed opened out at any point and the variations of the open pencil so formed to be reckoned according to the trans-rotatory law, which is that in passing from one extremity to the other a change is to be seen as a variation, and a variation as a change\Sic{345}. If the break is made between two negative or between two positive elements, the number of variations obviously becomes \emph{increased} by one unit; but if between a positive and a negative element, that number becomes decreased by one unit. The number of these latter intervals is \(2\gamma\), and of the former \(\mu + \nu - 2\gamma\).

Hence the probability of the index becoming \(2\gamma + 1\) is \(\frac{\mu + \nu - 2\gamma}{\mu + \nu}\), and of its becoming \(2\gamma - 1\) is \(\frac{2\gamma}{\mu + \nu}\).

\NFolio{S2}{413}If, then, we denote the probability to be calculated by \([\mu, \nu, g+\frac{1}{2}]\), it is obvious that we shall have
\[[\mu, \nu, g+\frac{1}{2}]=\frac{\mu+\nu-2g}{\mu+\nu}[\mu, \nu, g]+\frac{2(g+1)}{\mu+\nu}[\mu, \nu, g+1].\]
But by the formula previously obtained it will easily be seen that
\[[\mu, \nu, g+1]=\frac{(\mu-g)(\nu-g)}{g(g+1)}[\mu, \nu, g].\]
Hence
\[\begin{aligned}{} [\mu, \nu, g+\frac{1}{2}]&=\frac{[\mu, \nu, g]}{\mu+\nu}\left\{(\mu+\nu-2g)+\frac{2(\mu-g)(\nu-g)}{g}\right\}\\ &=\left(\frac{2\mu\nu}{g(\mu+\nu)}-1\right)[\mu, \nu, g]\quad\text{(*)}\\ &=\frac{2(\mu!)^2(\nu!)^2}{(g-1)!(g+1)!(\mu+\nu)!(\mu-g)!(\nu-g)!}\Sic{346}\\ &\quad-\frac{\mu!(\mu-1)!\nu!(\nu-1)!}{(g-1)!g!(\mu+\nu-1)!(\mu-g)!(\nu-g)!}. \end{aligned}\]

When \(g=0\) the above expression fails; but reverting to the equation from which it is derived, we obtain
\[(\mu, \nu, \frac{1}{2})\Sic{347}=\frac{2}{\mu+\nu}[\mu, \nu, 1]=\frac{2.\mu!\nu!}{(\mu+\nu)!}.\]

(23) These combined results admit of an easy corroboration, for
\[\Sigma_\infty^0[\mu, \nu, g+\frac{1}{2}]=1,\text{ and }\Sigma_\infty^0[\mu, \nu, g]=1.\]
Hence the equation marked * gives
\[1=[\mu, \nu, \frac{1}{2}]+\frac{2\mu\nu}{\mu+\nu}\Sigma\frac{[\mu, \nu, g]}{g}-1.\]
Hence we ought to have
\[\frac{\mu!\nu!}{(\mu+\nu)!}+\frac{\mu\nu}{\mu+\nu}\Sigma\frac{[\mu, \nu, g]}{g}=1,\]
that is
\[1+\Sigma\frac{\mu!\nu!}{(\mu-g)!g!(\nu-g)!g!}=\frac{(\mu+\nu)!}{\mu!\nu!};\]
which is true, since the left-hand side of the equation is
\[1+\mu\nu+\mu\frac{\mu-1}{2}.\nu\frac{\nu-1}{2}+\ldots,\]
which is obviously the coefficient of \(x^\nu\) in \((1+x)^\mu(x+1)^\nu\), that is, in \((1+x)^{\mu+\nu}\).

(24) If we wish to find the chance of the specific superior limit becoming equal to the absolute superior limit, we must write \(g\) in the above formulæ \NFolio{S2}{414}equal to \(\nu\), that one of the two quantities \(\mu\), \(\nu\) which is not greater than the other, and we shall obtain
\[\begin{aligned}{} [\mu, \nu, \nu]&=\frac{\mu!(\mu-1)!}{(\mu+\nu-1)!(\mu-\nu)!},\\{} [\mu, \nu, \nu+\frac{1}{2}]&=\frac{\mu!(\mu-1)!}{(\mu+\nu)!(\mu-\nu-1)!}; \end{aligned}\]
so that, in fact, \([\mu,\penalty300  \nu,\penalty300  \nu+\frac{1}{2}]=[\mu,\penalty300  \nu+1,\penalty300  \nu+1]\), which relation may also be obtained by \emph{à priori} considerations.

(25) With reference to the remark made concerning the mode of obtaining the value of \([\mu, \nu, g]\), I proceed to show how it may be obtained directly by the integration of an equation in differences, and by a method analogous in idea to that by which \([\mu, \nu, g+\frac{1}{2}]\) was made to depend on \([\mu, \nu, g]\). For as in that case we conceived an open pencil to be closed and then reopened, so we may imagine one of the rays to be withdrawn and then reinserted. In this way, observing that the effect of introducing a negative sign into a circle of \(\mu\) positive and \(n\) negative signs consisting of \(\nu\) distinct groups of each is to produce no change in the number of the groups if inserted between two negative signs, but to increase that number by unity if inserted between two positive signs, we may infer that the probability of \(\nu\) becoming \(\nu+1\), in consequence of such insertion, is \(\frac{\mu-\nu}{\mu+\nu}\Sic{348}\), and of \(\nu\) remaining unaltered, is \(\frac{n+\nu}{\mu+n}\).

Hence we obtain the equation in differences,
\[[\mu, \nu, g]=\frac{\nu-1+g}{\mu+\nu-1}[\mu, \nu-1, g]+\frac{\mu-g+1}{\mu+\nu-1}[\mu, \nu-1, g-1],\]
in which \(\mu\) may be considered constant, and \(\nu\) and \(g\) to vary.

The integral must satisfy the further condition that \([\mu, 1, g]\) shall be unity when \(g\) is 1, and zero for all values of \(g\) greater than 1.

Assume the value of \([\mu, 1\Sic{349}, g]\) obtained by the method given in art. (21). This obviously satisfies the initial conditions corresponding to \(g\Sic{350}=1\). Moreover we may easily deduce from it the equalities
\[[\mu, \nu-1, g-1]=\frac{(g-1)g}{(\mu-g+1)(\nu-g)}[\mu, \nu-1, g],\]
and
\[[\mu, \nu, g]=\frac{(\nu-1)\nu}{(\mu+\nu-1)(\nu-g)}[\mu, \nu-1, g].\]

Hence the equation in differences will be satisfied if it be true that
\[\frac{(\nu-1)\nu}{\nu-g}=(\nu-1+g)+\frac{(g-1)g}{\nu-g},\]
which is obviously the case, since \(\nu^2-\nu-g^2+g=(\nu-g)(\nu+g-1)\).

\NFolio{S2}{415}Since, then, the assumed value of \([\mu, \nu, g]\) is correctly determined when \(\nu=1\), it is obvious, from the form of the equation, that it holds good for all other values of \(\nu\), as was to be shown.

(26) From the equation
\[\frac{[\mu, \nu, g+1]}{[\mu, \nu, g]}=\frac{(\mu-g)(\nu-g)}{g(g+1)}\]
making \((\mu-g)(\nu-g)=g(g+1)\) or \(g=\frac{\mu\nu}{\mu+\nu+1}\), we may readily infer that the value of \(g\) for which the probability \([\mu, \nu, g]\) is greatest is the integer part of \(\frac{\mu\nu}{\mu+\nu+1}\), if that quantity is non-integer, or the quantity itself and the number next below it (indifferently) if it is an integer.

(27) If we apply a similar method to \([\mu, \nu, g+\frac{1}{2}]\), we obtain by aid of the formula above given,
\[\frac{[\mu, \nu, g+\frac{1}{2}]}{[\mu, \nu, g-\frac{1}{2}]}=\frac{2\mu\nu-(\mu+\nu)\gamma}{2\mu\nu+\mu+\nu-(\mu+\nu)\gamma}.\frac{(\mu+1)-\nu(\nu+1-\gamma)}{\gamma^2}\Sic{351};\]
and equating this ratio to unity, we obtain
\[\frac{2\mu\nu-(\mu+\nu)\gamma}{2\mu\nu+\mu+\nu-(\mu+\nu)\gamma}=\frac{\gamma^2}{(\mu+1)(\nu+1)-(\mu+\nu+2)\gamma}\Sic{352};\]
or writing \(\mu+\nu=p\), \(\mu\nu=q\),
\[(p^2+p)\gamma^2-(3pq+4q+p^2+p)\gamma+2q(q+p+1)=0.\]

The roots of this equation will be both of them real, for its \emph{determinant} is
\[p^2q^2+16pq^2+16q^2+(p^2+p^3)(\mu^2+\nu^2),\]
which is necessarily positive. Hence it follows that there are two positive roots of the equation. Whether there will exist values of \(g\) which give actual maxima or minima values, or one and the other to \([\mu, \nu, g+\frac{1}{2}]\), depends on the further condition being satisfied that the values of \(g\) in the above equation shall come out, one or both of them, not greater than either of the two numbers \(\mu\), \(\nu\). The inquiry connected with the satisfaction of this condition may be conducted by means of repeated applications of the processes of Sturm's theorem; but I shall not enter upon it, as it appears to lead to calculations of complexity disproportionate to the interest of the result.

(28) It may be noticed that the \emph{average} value of \([\mu, \nu, g]\) can be calculated without any difficulty. This will be \(\Sigma(g[\mu, \nu, g])\), or
\[\begin{aligned} &\frac{\mu!\nu!}{(\mu+\nu-1)!}\left[1+\frac{(\mu-1)(\nu-1)}{1}+\frac{(\mu-1)(\mu-2)(\nu-1)(\nu-2)}{1.2^2}+\ldots\right]\\ &=\frac{\mu!\nu!}{(\mu+\nu-1)!}.\frac{(\mu+\nu-2)!}{(\mu-1)!(\nu-1)!}=\frac{\mu\nu}{(\mu+\nu-1)}; \end{aligned}\] \NFolio{S2}{416}so that the average number of variations of sign in a per-rotatory pencil with \(\mu\) positive and \(\nu\) negative signs is \(\frac{2\mu\nu}{\mu+\nu-1}\), or a little more than the harmonic mean between \(\mu\), \(\nu\).

In like manner, for a trans-rotatory pencil this number will be
\[\Sigma(2g+1)[\mu, \nu, g+\frac{1}{2}]=[\mu, \nu, \frac{1}{2}]+\Sigma\left\{(2g+1)\left(\frac{2\mu\nu}{g(\mu+\nu)}-1\right)[\mu, \nu, g]\right\},\]
which, observing that \(\Sigma[\mu, \nu, g]=1\), and \([\mu,\penalty300  \nu,\penalty300  \frac{1}{2}]+\frac{2\mu\nu}{\mu+\nu}\Sigma\frac{[\mu, \nu, g]}{g}=2\), gives as the average number of variations of sign \(\frac{4\mu\nu}{\mu+\nu}-\frac{2\mu\nu}{\mu+\nu-1}+1\).

(29) The simplest mode of calculating the value of \([\mu, \nu, g]\) is the following:

Let \([\mu, \nu, g)\), \([\mu, \nu, g-\frac{1}{2})\) denote the probabilities that an arrangement in open line (in which, as is the case in applying Des Cartes's rule of signs, no account is taken of the relation of the extreme signs to each other) shall contain respectively \(2g\) and \(2g-1\) variations. Conceive a circular arrangement of \(\gamma\) groups of positive and \(\gamma\) groups of negative signs. If this circle be opened out into a line at an interval between a positive and a negative sign (of which there are \(2\gamma\)), one variation will be lost; but if at any of the remaining \(\mu+\nu-\gamma\Sic{353}\) intervals, the number of variations remains unaltered. Hence we derive immediately
\[[\mu, \nu, g)=\frac{\mu+\nu-2g}{\mu+\nu}[\mu, \nu, g]\text{ and }[\mu, \nu, g-\frac{1}{2})=\frac{2g}{\mu+\nu}[\mu, \nu, g].\]
But we may find \([\mu, \nu, g-\frac{1}{2})\) by counting the arrangements which give \(\mu\), \(\nu\), \(2g-1\) variations of sign. These may be all obtained, and without repetition, by intercalating every distribution of \(\mu\) into \(g\) groups with every distribution of \(\nu\) into the same; and the intercalation may be performed in \emph{two} ways, according as the parcels of the \(\mu\) signs, or those of the \(\nu\) signs, are taken first in order. Hence we have
\[\begin{aligned}{} [\mu, \nu, g-\frac{1}{2})&=\frac{2(\mu-1)(\mu-2)\ldots(\mu-g+1)}{1.2\ldots(g-1)}\\ &\quad.\frac{(\nu-1)(\nu-2)\ldots(\nu-g+1)}{1.2\ldots(g-1)}.\frac{\mu!\nu!}{(\mu+\nu)!}\\ &=\frac{2(\mu-1)!\mu!(\nu-1)!\nu!}{(\mu+\nu)!(g-1)!(g-1)!(\mu-g)!(\nu-g)!}; \end{aligned}\]
and thus
\[[\mu, \nu, g]=\frac{\mu+\nu}{2g}[\mu, \nu, g-\frac{1}{2}]\Sic{354}=\frac{\mu!(\mu-1)!\nu!(\nu-1)!}{(\mu+\nu-1)!g!(g-1)!(\mu-g)!(\nu-g)!}\] \NFolio{S2}{417}as previously found; also
\[[\mu, \nu, g)=\frac{(\mu+\nu-2g)[\mu!(\mu-1)!\nu!(\nu-1)!]}{(\mu+\nu)!g!(g-1)!(\mu-g)!(\nu-g)!}.\]

(30) Moreover, we thus see that the average number of variations in an open line with \(\mu\) positive and \(\nu\) negative signs, which is
\[\Sigma(2g-1)[\mu, \nu, g-\frac{1}{2})+\Sigma 2g[\mu, \nu, g),\]
or
\[\Sigma 2g\{[\mu, \nu, g-\frac{1}{2})+[\mu, \nu, g)\}-\Sigma[\mu, \nu, g-\frac{1}{2})\]
will be equal to
\[\begin{aligned} \Sigma 2g[\mu, \nu, g]-\Sigma\frac{2g}{\mu+\nu}[\mu, \nu, g]&=\frac{\mu+\nu-1}{\mu+\nu}\Sigma 2g[\mu, \nu, g]\\ &=\frac{\mu+\nu-1}{\mu+\nu}.\frac{2\mu\nu}{\mu+\nu-1}=\frac{2\mu\nu}{\mu+\nu}. \end{aligned}\]
The total number of variations and continuations together is \(\mu+\nu-1\). Hence the difference between the two is
\[\frac{4\mu\nu}{\mu+\nu}-(\mu+\nu-1),\]
or
\[\frac{(\mu+\nu)-(\mu-\nu)^2}{\mu+\nu};\]
so that the average number of variations is greater than, equal to, or less than that of the continuations, according as the difference between the numbers of the two sets is less than, equal to, or greater than the square root of the entire number of signs. Obviously the average should be the same for the variations as for the continuations if the number of signs, say \(n+1\), is given, and each is supposed equally likely to be positive or negative. This is easily verified; for multiplying the probable value of each distribution of signs by the probable value of the number of variations corresponding thereto, we obtain the series
\[\begin{aligned} &\frac{1}{(n+1)2^n}\left\{1.n.(n+1)+2(n-1)(n+1)\frac{n}{2}+3(n-2)\frac{(n+1)n.(n-1)}{1.2.3}+\ldots\right\}\\ &\quad=\frac{n(n+1)2^{n-1}}{(n+1)2^n}=\frac{n}{2}. \end{aligned}\]
This is the final average of the number of variations of sign, and will be equal to that of the continuations, since the entire number of the two together is \(n\).

\NFolio{S2}{418}\Head{\textsc{Part III.---On the Nature of the Roots of the General Equation of the Fifth Degree.}}
(31) In a footnote, Part II. of this memoir, I have shown that when the discriminant of the canonizant (constituting an invariant of the twelfth order) of an equation of the fifth degree bears a particular sign, the character of the roots becomes completely determined by the sign of the discriminant of that equation.

This has naturally led me to investigate \emph{de novo} the whole question of the character of the roots of an equation of that degree; and I have succeeded in obtaining under a form of striking and unexpected simplicity the invariantive criteria which serve to ascertain in all cases the nature of the equation as regards the number of real and imaginary roots which it contains; then passing to the expression for these criteria in terms of the roots themselves, I obtain expressions which exhibit the intimate connexion between this subject and a former theory of my own relative to the construction of the conditions for the existence of a given number and grouping of equal roots, which can hardly fail to lead eventually to the extension of the results herein obtained to equations of any odd degree whatever. It is the more needful that these results in a question of so high moment to the advancement of algebraical science should be made public, inasmuch as they do not seem to accord with those obtained by my eminent friend M. Hermite, who has preceded me in this inquiry in a classic memoir, published in the year 1854 in the ninth volume of the \emph{Cambridge and Dublin Mathematical Journal}, since which time I am not aware that the subject has been resumed by any other writer. The discrepancy between our conclusions may be only apparent; but there can be no doubt of the superiority of the form in which they are herein presented, inasmuch as only three functions of the coefficients are required by my method, and five by M. Hermite's. The solution offered by M. Hermite is confessedly incomplete, but to this great analyst none the less will always belong the honour, not only of having initiated the inquiry, but of having emitted the fundamental conceptions through which it would seem best to admit of successful treatment. The arrow from my hand may have been the first to hit the mark, but it was his hand which had previously shaped, bent, and strung the bow.

Our methods of procedure, however, are widely dissimilar, and by employing my well-known canonical form for odd-degreed binary quantics, long since given to the world, I have succeeded in evading all necessity for the colossal labours of computation required in M. Hermite's method, and am able to impart to my conclusions the clearness and certainty of any \NFolio{S2}{419}elementary proposition in geometry, not scrupling to avail myself for such purpose of that copious and inexhaustible well-spring of notions of continuity which is contained in our conception of space, and which renders it so valuable an auxiliary to Mathematic, whose sole proper business seems to me to be the development of the three germinal ideas---of which continuity is one and order and number the other two\Fn{Herein I think one clearly discerns the internal grounds of the coincidence or parallelism, which observation has long made familiar, between the mathematical and musical ἔθος. May not Music be described as the Mathematic of sense, Mathematic as Music of the reason? the soul of each the same! Thus the musician \emph{feels} Mathematic, the mathematician \emph{thinks} Music,---Music the dream, Mathematic the working life---each to receive its consummation from the other when the human intelligence, elevated to its perfect type, shall shine forth glorified in some future Mozart-Dirichlet or Beethoven-Gauss---a union already not indistinctly foreshadowed in the genius and labours of a Helmholtz!}.

\Head{\textsc{Section I.}---\emph{Preparation of the General Binary Quantic of the Fifth Degree.}}
(32) Let
\[(a, b, c, d, e, i\Qbr x, y)^5=F(x, y);\]
a cubic covariant of \(F\) is the canonizant \(C\), where \(C\) represents the determinant
\[C=\begin{vmatrix} a & b & c & d\\ b & c & d & e\\ c & d & e & i\\ y^3 & -y^2x & yx^2 & -x^3 \end{vmatrix}.\]

Let us first suppose that this form does not vanish identically, and has at least two distinct factors \(\xi\), \(\eta\), linear functions of \(x\), \(y\), where of course \(\xi\), \(\eta\) are each of them determinate to a constant factor \emph{près}; giving any value to the constant factor for either of them, we may write \(F(x,\penalty300  y)=\Phi(\xi,\penalty300  \eta)=(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \delta,\penalty300  \epsilon,\penalty300  \iota\Qbr\xi,\penalty300  \eta)^5\), and the canonizant of \(\Phi\) with respect to \(\xi\), \(\eta\) becomes the determinant \(T\), where \(T\) represents
\[T=\begin{vmatrix} \alpha & \beta & \gamma & \delta\\ \beta & \gamma & \delta & \epsilon\\ \gamma & \delta & \epsilon & \iota\\ \eta^3 & -\eta^2\xi & \eta\xi^2 & -\xi^3 \end{vmatrix}.\]
Hence since \(T\) to a constant factor \emph{près} is identical with \(C\), the coefficients of \(\eta^3\) and \(\xi^3\) in the above determinant must vanish in order that \(\xi\eta\) may be contained in \(T\).

Hence the two determinants
\[\begin{vmatrix} \alpha & \beta & \gamma\\ \beta & \gamma & \delta\\ \gamma & \delta & \epsilon \end{vmatrix}\text{ and }\begin{vmatrix} \beta & \gamma & \delta\\ \gamma & \delta & \epsilon\\ \delta & \epsilon & \iota \end{vmatrix}\]
both vanish.

\NFolio{S2}{420}Hence either \(\beta\), \(\gamma\), \(\delta\), or otherwise \(\gamma\), \(\delta\), \(\epsilon\), or else the first minors of
\[\begin{vmatrix} \beta & \gamma\\ \gamma & \delta\\ \delta & \epsilon \end{vmatrix}\]
are each zero.

The first two suppositions must be excluded, since either of them would lead to the conclusion of \(T\), and therefore \(C\), being a perfect cube, contrary to hypothesis. The last supposition implies either that \(\beta\), \(\gamma\), \(\delta\), or otherwise that \(\gamma\), \(\delta\), \(\epsilon\), or else that \(\beta\delta-\gamma^2\) and \(\gamma\epsilon-\delta^2\) are each zero.

If \(\beta\), \(\gamma\), \(\delta\) are each zero, \(T\) becomes a multiple of \(\eta^2\xi\); if \(\gamma\), \(\delta\), \(\epsilon\) are each zero, \(T\) becomes a multiple of \(\eta\xi^2\); that is to say, \(T\), and consequently \(C\), contains a square factor; and obviously the converse is true, so that when \(C\) contains a square factor \(F\) is reducible to the form \(au^5+5euv^4+fv^5\). When this is not the case \(\delta=\frac{\gamma^2}{\beta}\), \(\epsilon=\frac{\delta^2}{\gamma}=\frac{\gamma^3}{\beta^2}\). Hence
\[F=\left(\alpha-\frac{\beta^2}{\gamma}\right)\xi^5+\frac{\beta^2}{\gamma}\left(\xi+\frac{\gamma}{\beta}\eta\right)^5+\left(\iota-\frac{\epsilon^2}{\delta}\right)\eta^5,\]
which is of the form \(\omega^5+\phi^5+\psi^5\), \(\omega\), \(\phi\), \(\psi\) being linear functions of \(x\), \(y\).

(33) We have supposed \(C\) not to be a perfect cube. When it is a perfect cube, say \(\xi^3\), we may assume \(\eta\) any second linear function of \(x\), \(y\); and expressing \(F\) in the same manner as before in terms of \(\xi\), \(\eta\), it is clear that all the first minors of
\[\begin{vmatrix} \alpha, & \beta, & \gamma, & \delta\\ \beta, & \gamma, & \delta, & \epsilon\\ \gamma, & \delta, & \epsilon, & \iota \end{vmatrix},\]
except the one obtained by cancelling the last column in the above matrix, must vanish; consequently \(\delta\), \(\epsilon\), \(\iota\) must all vanish, so that \(\Phi\), and consequently \(F\), must contain a cube factor identical with the canonizant itself.

Lastly, if the canonizant vanish entirely, every first minor in the above matrix, when we write again \(a\), \(b\), \(c\), \(d\), \(e\), \(i\) in lieu of \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\epsilon\), \(\iota\), will be zero. Hence either \(a\), \(b\), \(c\), \(d\), or \(b\), \(c\), \(d\), \(e\), or \(c\), \(d\), \(e\), \(i\) must each vanish or else that must be the case with the first minors of
\[\begin{vmatrix} a, & b, & c, & d\\ b, & c, & d, & e \end{vmatrix},\]
or of
\[\begin{vmatrix} b, & c, & d, & e\\ c, & d, & e, & i \end{vmatrix},\]
or of
\[\begin{vmatrix} a, & b, & c, & d\\ c, & d, & e, & i \end{vmatrix}.\]

\NFolio{S2}{421}Under the first or third supposition \(F\) must contain four equal factors; under the second \(\Phi\) becomes \(a\xi^5+i\eta^5\); under the fourth or fifth it is readily seen that the form becomes
\[a\left(\xi+\frac{b}{a}\eta\right)^5+\left(i-\frac{e^2}{d}\right)\eta^5,\text{ or }\left(a-\frac{b^2}{c}\right)\xi^5+i\left(\eta+\frac{e}{i}\xi\right)^5\]
respectively, so that the second, fourth, and fifth suppositions conduct alike to the form \(\omega^5+\phi^5\), a particular case of the preceding one.

It remains only to consider the sixth supposition, namely that the first minors of
\[\begin{vmatrix} a, & b, & c, & d\\ c, & d, & e, & i \end{vmatrix}\]
are all zero.

In this case if we write
\[\begin{gathered} \surd(a)x+\surd(c)y=u,\\ \surd(a)x-\surd(c)y=v,\\ A+B=\frac{1}{a^{\frac{3}{2}}},\\ A-B=\frac{b}{a^2c^{\frac{1}{2}}}, \end{gathered}\]
and if neither \(a\) nor \(c\) is zero, it will readily be seen that \(F(x, y)\) becomes \(Au^5+Bv^5\) by virtue of the relations
\[d=\frac{c}{a}b,\quad e=\left(\frac{c}{a}\right)^2a,\quad i=\left(\frac{c}{a}\right)^2b\FnM{en221}.\]\FnT{en221}{Thus we see that the equation \(ax^5+5bx^4+10acx^3+10bcx^2+5ac^2x+bc^2=0\) belongs to the class of soluble forms.}
If \(a=0\) or \(c=0\), the preceding transformation fails.

But unless also \(i=0\) or \(e\Sic{355}=0\) at the same time as \(a=0\) or \(c=0\), a legitimate transformation similar to the above may be performed by interchanging \(a\), \(c\), \(x\), \(y\) with \(i\), \(a\Sic{356}\), \(y\), \(x\).

If now
\[a=0,\text{ it will easily be seen that }a, b, c, d\text{ or else }a, c, e\text{ are each zero.}\]
Similarly, if
\[i=0,\text{ it will easily be seen that }i, e, d, c\text{ or else }i, d, b\text{ are each zero.}\]
Again, if
\[c=0,\text{ it will easily be seen that }a, b, c, d\text{ or else }c, e\text{ are each zero;}\]
and if
\[d=0,\text{ it will easily be seen that }c, d, e, i\text{ or else }d, b\text{ are each zero.}\] \NFolio{S2}{422}Thus, then, if \(a=0\) and \(i=0\), all the coefficients, or else all except one, namely \(b\) or \(e\), are zero; if \(a=0\) and \(d=0\), all the coefficients, or else only not \(e\) and \(i\) or only not \(b\) or only not \(i\) are zero; so if \(i=0\) and \(c=0\), all must be zero except \(b\) and \(a\) or \(e\) or \(a\); if \(c=0\) and \(d=0\), only \(e\) and \(i\) or else \(a\) and \(b\) or else \(a\) and \(i\) will differ from zero. Hence, then, in any case there will be at least four equal roots, or else \(F\) is of the form \(ax^5+iy^5\).

Thus, then, for the first time has been here rigorously demonstrated, free from all doubt and subject to no exceptions, the following important proposition:

Every binary quintic function \emph{not containing three or more equal roots} is reducible to one or the other of the two following forms,
\[u^5+v^5+w^5,\text{ or }au^5+5euv^4+fv^5.\]
The former is the case when the discriminant of the canonizant is different from zero, the latter when it is equal to zero; for it will be observed that, whether the canonizant has equal roots or totally disappears, its discriminant in both cases alike is zero.

(34) It has been seen that when the quintic has three equal roots the canonizant becomes a perfect cube; and it may not be out of place here to point out what the conditions (necessary and sufficient) are to ensure the quintic having four equal roots. These are all comprised in that of the quadratic covariant vanishing. To prove this, let \(\eta\) be a factor of \(F(x, y)\), so that
\[F(x, y)=\Phi(x, \eta)=(\alpha, \beta, \gamma, \delta, \epsilon, 0\Qbr x, \eta)^5.\]
Then, since the similar covariant \emph{quoad} \(x\), \(y\) must also vanish, we have
\[\alpha\epsilon-4\beta\delta+\gamma^2\Sic{357}=0,\quad -3\beta\epsilon+2\gamma\delta=0,\quad -4\gamma\epsilon+3\delta^2=0.\]
If \(\epsilon=0\), then \(\delta=0\), \(\gamma=0\) by virtue of the two extreme equations, and \(\Phi\), and therefore \(F\), contains four equal factors. If \(\epsilon\) is not zero,
\[\gamma=\frac{3\delta^2}{4\epsilon},\quad \beta=\frac{\delta^3}{2\epsilon^2},\quad \alpha=\frac{5\delta^4}{16\epsilon^3},\text{ and }\Phi\text{ becomes }\frac{5\epsilon}{16}x\left(\frac{\delta}{\epsilon}x+2\eta\right)^4;\]
so that, as before, there are four equal factors. Conversely, it is obvious that if there are four equal factors \(u\), so that \(\Phi=au^5+5bu^4v\), the quadratic covariant of \(\Phi\) disappears.

(35) The quadratic covariant also it was which led me to perceive the transformation applied in the antecedent article. For when the first minors of
\[\begin{vmatrix} a, & b, & c, & d\\ c, & d, & e, & f \end{vmatrix}\] \NFolio{S2}{423}are all zeros, the quadratic covariant becomes
\[4(c^2-bd)x^2+4(d^2-ce)y^2.\]
Supposing neither of those coefficients to vanish, and calling its two factors \(u\) and \(v\), and making
\[F(x, y)=\Phi(u, v)=(\alpha, \beta, \gamma, \delta, \epsilon, \iota\Qbr u, v)^5,\]
it is clear that the minors of
\[\begin{vmatrix} \alpha, & \beta, & \gamma, & \delta\\ \gamma, & \delta, & \epsilon, & \iota \end{vmatrix}\]
can no longer all be zero, since in that case we should have
\[4(\gamma^2-\beta\delta)u^2+4(\delta^2-\gamma\epsilon)v^2\]
containing \(u\), \(v\) as factors. Consequently the canonizant of \(\Phi\) must vanish under one or the other of those remaining suppositions which had been previously shown to conduct to the form \(au^5+bv^5\), or else to the case of three or more equal roots. When the quadratic covariant vanishes, we know that there must be four equal roots; and when it becomes a perfect square but does not vanish, it will be found on examination that the equation has three equal roots.

(36) Returning to the general case, where \(\Phi=u^5+v^5+w^5\), and making \(\frac{u}{r^{\frac{1}{5}}}+\frac{v}{s^{\frac{1}{5}}}+\frac{w}{t^{\frac{1}{5}}}\) identically zero, and writing \(u'\), \(v'\), \(w'\) for \(\frac{u}{r^{\frac{1}{5}}}\), \(\frac{v}{s^{\frac{1}{5}}}\), \(\frac{w}{t^{\frac{1}{5}}}\) respectively, \(\Phi\) becomes \(ru'^5+sv'^5+tw'^5\), or, if we please, \(ru^5+sv^5+tw^5\), with the condition \(u+v+w=0\).

Moreover \(u\), \(v\), \(w\) will all three be factors of the canonizant of \(F\). For taking the canonizant of \(F\) with respect to \(u\), \(v\), it becomes
\[\begin{vmatrix} r-t, & -t, & -t, & -t\\ -t, & -t, & -t, & -t\\ -t, & -t, & -t, & s-t\\ v^3, & -v^2u, & vu^2, & -u^3 \end{vmatrix},\text{ or }rt\begin{vmatrix} 1, & 0, & 0, & 0\\ -1, & -1, & -1, & -1\\ 0, & 0, & 0, & s\\ v^3, & -v^2u, & vu^2, & -u^3 \end{vmatrix}\]
or \(rst(uv^2+vu^2)\), that is, \(-rstuvw\).

Hence if \(x+ey\), \(x+fy\), \(x+gy\) are three distinct factors of the canonizant of \(F\) with respect to \(x\), \(y\), if we choose the ratios \(\lambda:\mu:\nu\) so that \(\lambda+\mu+\nu=0\), \(e\lambda+f\mu+g\nu=0\), we may make \(u=\lambda(x+ey)\), \(v=\mu(x+fy)\), \(w=\nu(x+gy)\), and shall then have \(F(x, y)=ru^5+sv^5+tw^5\), with the condition \(u+v+w=0\), where \(r\), \(s\), \(t\) may be found from three equations obtained by identifying any three of the six terms in \(F\) with the corresponding terms \(ru^5+sv^5+tw^5\) expressed as a function of \(x\), \(y\). These equations being linear, it follows that \(ru^5\), \(sv^5\), \(tw^5\) form a \emph{single and unique} system of functions of \(x\), \(y\).

\NFolio{S2}{424}So when the canonizant has two equal roots and is of the form
\[C(x+py)(x+qy)^2,\]
in which case the reduced form is \(au^5+5euv^4+fv^5\), the canonizant in respect to \(u\), \(v\) becomes
\[\begin{vmatrix} a, & 0, & 0, & 0\\ 0, & 0, & 0, & e\\ 0, & 0, & e, & f\\ v^3, & -v^2u, & vu^2, & -u^3 \end{vmatrix},\]
that is, \(ae^2uv^2\). Hence, writing
\[u=x+py,\quad v=x+qy,\quad F=au^5+5euv^4+fv^5,\]
\(a\), \(e\), \(f\) may be obtained, as before, by means of three linear equations, and the terms \(au^5\), \(5euv^4\), \(fv^5\) form a single and unique system.

Finally, when the canonizant vanishes entirely, so that the form becomes \(au^5+fv^5\), the quadratic covariant will take the form \(C(x+ey)(x+fy)\Sic{358}\); and making \(u=x+py\), \(v=x+qy\), \(a\), \(f\) become determined by means of two linear equations, so that \(au^5\), \(fv^5\) form a single and unique system, as in the preceding cases.

(37) When the canonizant has three distinct roots, they may be all real, or one real and the other two imaginary. In the former case, in the expression \(ru^5+sv^5+tw^5\), \(u\), \(v\), \(w\) may be considered as all real functions of \(x\), \(y\), and \(r\), \(s\), \(t\) will then also all of them be real. In the latter case \(w\) may be taken as a real function of \(x\), \(y\) and \(u\), \(v\) as conjugate imaginary functions; and consequently it is easy to see that, except when \(r\), \(s\) are equal to each other, they will constitute a pair of conjugate imaginary quantities: in this case we may take for our canonizant\Sic{359} form
\[r\left(\frac{-u+iv}{2}\right)^5+s\left(\frac{-u-iv}{2}\right)^5+tu^5,\]
or, if we please,
\[ru_{,}^5+sv_{,}^5+tu^5,\]
understanding by \(u_{,}\), \(v_{,}\) respectively \(\frac{-u+iv}{2}\) and \(\frac{-u-iv}{2}\). And it should be noticed that the determinant of \(u_{,}\), \(v_{,}\) in respect to \(u\), \(v\) will be
\[\begin{vmatrix} -\frac{1}{2} & \frac{i}{2}\\ -\frac{1}{2} & \frac{-i}{2} \end{vmatrix}\]
which is \(i\).

(38) Let us proceed briefly to express the invariants of \(ru^5+sv^5+tw^5\), which call \(\Phi\), with respect to \(u\), \(v\); the corresponding ones of \(ru_{,}^5+sv_{,}^5+tw^5\), \NFolio{S2}{425}which call \(\Phi_{,}\), in respect to the same variables \(u\), \(v\), will be found by attaching to these suitable powers of \(i\).
\[\Phi=(r-t,\quad -t,\quad -t,\quad -t,\quad -t,\quad s-t\Qbr u, v)^5.\]
Hence its quadratic covariant is the quadratic invariant of
\[((r-t)u-tv,\quad -tu-tv,\quad -tu-tv,\quad -tu-tv,\quad -tu+(s-t)v\Qbr u', v')^4,\]
which is obviously
\[-rtu^2-stv^2+(rs-rt-st)uv.\]
Of this the quadratic invariant is
\[rt.st-\frac{1}{4}(rs-rt-st)^2;\]
or writing \(\rho=st\), \(\sigma=tr\), \(\tau=rs\), and calling this invariant \(-\frac{1}{4}(J)\),
\[(J)=\rho^2+\sigma^2+\tau^2-2\rho\sigma-2\sigma\tau-2\tau\rho.\]

Again, the cubic covariant or canonizant has been already shown to be \(rst(u^2v+uv^2)\). Calling the discriminant of this \(-\frac{1}{27}(L)\), we have
\[(L)=r^4s^4t^4\FnM{en222}=\rho^2\sigma^2\tau^2.\]\FnT{en222}{For this is \(\left(0,\penalty300  \frac{rst}{3},\penalty300  \frac{rst}{3},\penalty300  0\Qbr u,\penalty300  v\right)^3\), and the discriminant of \((a,\penalty300  b,\penalty300  c,\penalty300  d\Qbr u,\penalty300  v)^3\) is \[a^2d^2+4ac^3+4db^3-3b^2c^2-6abcd.\]}

Again, to find the discriminant \((D)\) in respect to \(u\), \(v\).

When \(ru^5+sv^5+tw^5=0\) has two equal roots, and \(u+v+w=0\), it is easy to see that we have \(ru^4+\lambda=0\), \(sv^4+\lambda=0\), \(tw^4+\lambda=0\).

Hence to a constant factor \emph{près} \((D)\) will be the \emph{Norm} of
\[(st)^{\frac{1}{4}}+(tr)^{\frac{1}{4}}+(rs)^{\frac{1}{4}},\text{ that is of }\rho^{\frac{1}{4}}+\sigma^{\frac{1}{4}}+\tau^{\frac{1}{4}}\FnM{en223}.\]\FnT{en223}{It is worthy of observation that \((J)\) is also a Norm, namely, of \(\rho^{\frac{1}{2}}+\sigma^{\frac{1}{2}}+\tau^{\frac{1}{2}}\), so that \((J)\) is the discriminant of \(ru^3+sv^3+tw^3\). I have not been able to perceive the morphological significancy of this relation.}

To find the value of this norm, suppose \(\rho^{\frac{1}{4}}+\sigma^{\frac{1}{4}}+\tau^{\frac{1}{4}}=0\), then
\[\rho+\sigma+\tau=2(\rho^{\frac{1}{2}}\sigma^{\frac{1}{2}}+\sigma^{\frac{1}{2}}\tau^{\frac{1}{2}}+\tau^{\frac{1}{2}}\rho^{\frac{1}{2}}),\]
and
\[\rho^2+\sigma^2+\tau^2-2\rho\sigma-2\rho\tau-2\sigma\tau=8\rho^{\frac{1}{2}}\sigma^{\frac{1}{2}}\tau^{\frac{1}{2}}(\rho^{\frac{1}{2}}+\sigma^{\frac{1}{2}}+\tau^{\frac{1}{2}}).\]
Hence
\[\begin{aligned} (\rho^2+\sigma^2+\tau^2-2\rho\sigma-2\rho\tau-2\sigma\tau)^2&=64\rho\sigma\tau\{(\rho+\sigma+\tau)+2(\rho^{\frac{1}{2}}\sigma^{\frac{1}{2}}+\sigma^{\frac{1}{2}}\tau^{\frac{1}{2}}+\tau^{\frac{1}{2}}\rho^{\frac{1}{2}})\}\\ &=128\rho\sigma\tau(\rho+\sigma+\tau). \end{aligned}\]
Hence \((D)\) must contain \((J)^2-128\rho\sigma\tau(\rho+\sigma+\tau)\) as a factor; and since when \(t=0\), \(\rho=0\), \(\sigma=0\), and \((D)=\tau^4=(J)^2\), it is clear that \((D)=(J)^2-128(K)\), where \((K)=\rho\sigma\tau(\rho+\sigma+\tau)\).

\NFolio{S2}{426}(39) Although in the investigation in view \((K)\) will only figure as an abbreviation of \(\frac{(J)^2-(D)}{128}\), it may not be amiss to indicate a direct process for finding it. Let us for this purpose act upon the Hessian of \(\Phi\), treated as a function of \(u\), \(v\), twice with the canonizant of \(\Phi\) converted into an operator by substituting \(\frac{d}{dv}\), \(-\frac{d}{du}\) in place of \(u\) and \(v\).

The Hessian of \(\Phi\) may be obtained without difficulty under the form
\[rsu^3v^3+stv^3w^3+trw^3u^3\text{ or }\tau u^3v^3+\rho v^3w^3+\sigma w^3u^3\FnM{en224}.\]\FnT{en224}{It will be the quadratic invariant of \(ru^3\xi^2+sv^3\eta^2+tw^3\zeta^2\) with respect to \(\xi\), \(\eta\), \(\xi+\eta+\zeta\) being zero; just as the quadratic covariant of \(\Phi\) is the quadratic invariant of \(ru\xi^4+sv\eta^4+tw\zeta^4\) with regard to the same variables. This latter is in fact \(rsuv+stvw+trwu\).}
Operating upon this with
\[r^2s^2t^2\left(\frac{d}{dv}.\frac{d}{du}\left(\frac{d}{du}-\frac{d}{dv}\right)\right)^2,\]
we obtain \(\rho\sigma\tau(A\tau+B\rho+C\sigma)\), where
\[A=-2\left(\frac{d}{du}\right)^3\left(\frac{d}{dv}\right)^3u^3v^3=-72;\]
and as we know that this quantity must be of the form \(\lambda(K)+\mu(J)^2\), we have \(\mu=0\), \(\lambda=-72\); so that, denoting the \emph{operator} corresponding to the canonizant by \(T\), and the Hessian by \(H\), we have \((K)=-\frac{1}{72}T^2H\Phi\)\Fn{The intervening covariantic form of degree 3 in the variables and 5 in the coefficients, namely, \(TH\Phi\), will easily be seen to be \[rst^2(u^2v-uv^2)+str^2(v^2w-vw^2)+trs^2(w^2u-wu^2).\]}. This gives a ready practical method for finding the discriminant of a general quintic \(F\) by means of the identity \(D=J^2+\frac{16}{9}T^2H\), where \(D\) is the discriminant, \(H\) the Hessian, \(T\) the canonizantive operator, and \(J\) the quadratic invariant of \(F\) in respect to its own variables.

(40) If now we suppose the determinant of \(u\), \(v\) in respect to \(x\), \(y\) to be \(\mu\), where \(\mu\) is by hypothesis a real quantity, and if we call the
\[\begin{array}{lcr} \text{Quadratic invariant in respect to }x, y & \ldots & -\frac{1}{4}J,\\ \text{Discriminant of primitive „ „} & \ldots & D,\\ \text{Discriminant of the canonizant „} & \ldots & -\frac{1}{27}L, \end{array}\]
we have obviously
\[\left.\begin{aligned} J&=\mu^{10}(\rho^2+\sigma^2+\tau^2-2\rho\sigma-2\rho\tau-2\sigma\tau),\\ K&=\mu^{20}\rho\sigma\tau(\rho+\sigma+\tau),\quad D=J^2-128K,\\ L&=\mu^{30}\rho^2\sigma^2\tau^2, \end{aligned}\right\}\text{ invariants of }\Phi.\]
This applies to the case where the reduced form is \(\Phi\), that is, where the roots of the canonizant are all real, and consequently where \(-L\) is negative, that is, \(L\) positive.

\NFolio{S2}{427}When \(L\) is negative and the reduced form is \(\Phi_{,}\), then, since the determinant of \(u_{,}\), \(v_{,}\), in respect to \(u\), \(v\), is \(i\), we have
\[\left.\begin{aligned} J&=-\mu^{10}(\rho^2+\sigma^2+\tau^2-2\rho\sigma-2\rho\tau-2\sigma\tau),\\ K&=\mu^{20}\rho\sigma\tau(\rho+\sigma+\tau),\quad D=J^2-128K,\\ L&=-\mu^{30}\rho^2\sigma^2\tau^2, \end{aligned}\right\}\text{ invariants of }\Phi_{,}.\]

By means of the ratios \(\frac{L}{J^3}\), \(\frac{K}{J^2}\), it is obvious that in either case alike the ratios of \(\rho\), \(\sigma\), \(\tau\) become determinable by means of the same cubic equation, namely
\[\theta^3-K\theta^2+\frac{K^2-JL}{4}\theta-L^2=0;\]
\(\rho\), \(\sigma\), \(\tau\) will be to each other as the roots of this equation\Fn{For since the absolute values of \(\rho\), \(\sigma\), \(\tau\) are not in question, we may consider \(\rho\), \(\sigma\), \(\tau\) as the roots of \(\theta^3-K\theta^2+q\theta-r\), so that \(\rho+\sigma+\tau=K\). We have then \[\frac{\rho^4\sigma^4\tau^4}{(\rho\sigma\tau)^3(\rho+\sigma+\tau)^3}=\frac{L^2}{K^3},\text{ or }\frac{r}{K^3}=\frac{L^2}{K^3},\] which gives \(r=L^2\). Again, \[\frac{\rho\sigma\tau K^2}{(K^2-4q)^2}=\frac{K^2}{J^2},\text{ or }\frac{(K^2-4q)^2}{r}=J^2,\text{ or }(K^2-4q)^2=L^2J^2,\text{ or }q=\frac{K^2\mp JL}{4}.\] As regards the sign to be given to \(JL\) in \(q\), since \[\frac{J^3}{L}=\frac{(K^2-4q)^3}{r^2}=\frac{(K^2-4q)^3}{L^4},\] we have \((K^2-4q)^3=J^3L^3\). Hence \[q=\frac{K^2-1^{\frac{1}{3}}JL}{4}.\] Consequently \[q=\frac{K^2-JL}{4},\text{ and \emph{not} }\frac{K^2+JL}{4}.\]}.

(41) Since \(ru^5+sv^5+tw^5\) represents a function in \(x\), \(y\) with real coefficients, it follows that when \(L\) is positive, \(u\), \(v\) as well as \(w\) being real, \(\alpha:\beta:\gamma\Sic{360}\) are ratios of real quantities, and the roots of the preceding cubic will be real; when \(L\) is negative, \(u\), \(v\) becoming conjugate imaginary functions of \(x\), \(y\), whilst \(w\) remains real, \(r\), \(s\), unless they are equal, must become conjugate imaginary constants. When \(r\), \(s\), \(t\) are all real, \(\rho\), \(\sigma\), \(\tau\) will be so too; and when \(r\), \(s\) are imaginary and \(t\) real, \(\rho\), \(\sigma\) will be imaginary and \(\tau\) real. Thus according as \(L\) is positive or negative the roots of \(\theta\) are or are not all real. Hence understanding by \(\Delta\) the discriminant of the preceding equation with respect to \(\theta\) and 1, \(\Delta/L\) must be always either zero or negative. We see \emph{à priori} that \(\Delta/L\) must be integer, because when \(L=0\) the cubic has two equal roots, \(\frac{1}{2}K\). To compute its value more conveniently, write \(K=6k\), \(J=12j\). Then the equation becomes
\[(1,\quad 2k,\quad 3k^2-jL,\quad L^2\Qbr\theta,\quad -1)^3,\] \NFolio{S2}{428}of which the discriminant is
\[L^4+4(3k^2-jL)^3+32k^3L^2-12k^2(3k^2-jL)^2-12kL^2(3k^2-jL).\]
Hence
\[\begin{aligned} \frac{\Delta}{L}&=L^3-108k^4j+36k^2j^2L-4j^3L^2+32k^3L\\ &\quad+72k^4j-12k^2j^2L-36k^3L+12jkL^2\\ &=L^3-36k^4j+24k^2j^2L-4j^3L^2-4k^3L+12jkL^2. \end{aligned}\]
Accordingly, multiplying the above equation by \(-3\times 12^2\) in order to avoid fractions, replacing \(k\), \(j\) by their values in terms of \(K\), \(J\), and naming \(G\) the quantity \(-432\Delta/L\), positive, or to speak more strictly non-negative, we have
\[G=JK^4+8LK^3-2J^2LK^2-72JL^2K-432L^3+J^3L^2\FnM{en225}.\]\FnT{en225}{It will be observed that when \(J=0\) and \(L=0\), \(G\) vanishes. This is easily verifiable \emph{à priori}; for when \(J=0\) and \(L=0\), the reduced form has been seen to be \(ax^5+5exy^4\), of which the canonizant is \[\begin{vmatrix} a, & 0, & 0, & 0\\ 0, & 0, & 0, & e\\ 0, & 0, & e, & 0\\ y^3, & -y^2x, & yx^2, & -x^3 \end{vmatrix}\] which equals \(aexy^2\Sic{361}\).\NPar Hence the form and its canonizant have a common factor \(x\), and consequently their resultant vanishes; hence \(I=0\) and \(G=I^2=0\). \(G\) also vanishes when \(K=0\) and \(L=0\), which is also easily verifiable; for then the reduced form becomes \(u^5+v^5\), of which the canonizant vanishes, and consequently the resultant of the form and its canonizant becomes intensely zero; which accounts for the high power of \(K\) in \((JK^4)\), the sole term of \(G\) in which \(L\) does not appear.}
It is evident that \(G\) must be identical to a positive numerical factor \emph{près} with the function which M. Hermite denotes by \(I^2\)\Fn{(\emph{a}) Compare expression for \(16I^2\), \emph{Cambridge and Dublin Journal}, p. 203. This will be found to contain nine terms, and to rise as high as the fifth power in \(\Delta\) (which to a constant factor \emph{près} is identical with my \(J\)); whereas in \(-\Delta/L\) there are only six terms, and no power of \(J\) beyond the third. This seems to indicate that the \(K\) and \(L\) are more fortunately chosen than M. Hermite's \(J_2\), \(J_3\), which are invariants of the like degrees 8 and 12. It is of course evident that the following relations exist between M. Hermite's \(\Delta\), \(J_2\), \(J_3\) and the \(J\), \(K\), \(L\) of this paper, \[\begin{aligned} \Delta&=lJ,\\ J_2&=mJ^2+nK,\\ J_3&=pJ^3+qJK+rL, \end{aligned}\] where \(l\), \(m\), \(n\), \(p\), \(q\), \(r\) are certain numerical quantities. Until these are ascertained, it is impossible to confront M. Hermite's results with my own, to ascertain whether or not they are identical in substance, and, if not, wherein the difference consists. I therefore subjoin the necessary calculations for effecting this important object.\NPar Let us first take the form \(x^5+5exy^4+y^5\). The quadratic covariant of this is \(x(ex+y)\).\NPar Accordingly, to obtain M. Hermite's \(A\), \(B\), \(C\), \(C'\), \(B'\), \(A'\) (\emph{Cambridge and Dublin Journal}, vol. \textsc{ix}. p. 179), we must make \[x=X;\quad ex+y=Y,\] which gives (vide \emph{Cambridge and Dublin Journal}, p. 180) \[\begin{aligned} F&=X^5+5eX(Y-eX)^4+(Y-eX)^5\\ &=(A, B, C, C', B', A'\Qbr X, Y)^5, \end{aligned}\] where \[A=1+4e^5,\quad B=-3e^4,\quad C=2e^3,\quad C'=-e^2,\quad B'=0,\quad A'=1.\] Accordingly (vide \emph{Cambridge and Dublin Journal}, p. 184), \[\begin{aligned} AA'-3BB'+2CC'&=1+4e^5-4e^5=1=\surd\Delta,\\ AA'+BB'-2CC'&=1+4e^5+4e^5=1+8e^5=\frac{I_1}{2\surd\Delta^3},\\ AA'+5BB'+10CC'&=1+4e^5-20e^5=1-16e^5=\frac{I_2}{2\surd\Delta^5}. \end{aligned}\] Hence \[\Delta=1,\quad I_1=2+16e^5,\quad I_2=2-32e^5.\] Again (vide \emph{Cambridge and Dublin Journal}, p. 186, § vii.), \[8J_1=I_1-\Delta^2=1+16e^5,\quad 24J_2=I_2-2I_1\Delta+\Delta^3=-1-64e^5;\] but \(J_1\), \(J_2\) are subsequently \emph{without warning} (compare expressions for \(AA'\), \(BB'\), \(CC'\), pp. 186, 192) renamed \(J_2\), \(J_3\); so that \[8J_2=1+16e^5,\quad 24J_3=-1-64e^5.\]\NPar The corresponding values of \(J\), \(K\), \(L\) have been already calculated, and we have found \[J=1,\quad K=-2e^5,\quad L=0.\] Hence \[A=1,\quad \frac{1}{8}+2e^5=B-2Ce^5,\quad \frac{-1}{24}-\frac{64}{24}e^5=D-2Ee^5.\] Thus \[A=1,\quad B=\frac{1}{8},\quad C=-1,\quad D=-\frac{1}{24},\quad E=\frac{4}{3}.\] To find \(F\), take another form convenient for the purpose, as \(x^5+10dx^2y^3+y^5\).\NPar Taking the emanant of this \((x,\penalty300  0,\penalty300  dy,\penalty300  dx,\penalty300  y\Qbr x',\penalty300  y')^4\), the quadratic covariant is obviously \(xy+3d^2y^2\), so that \(J=1\).\NPar Also its discriminant\Sic{362} is \[\begin{vmatrix} 1, & 0, & 0, & d\\ 0, & 0, & d, & 0\\ 0, & d, & 0, & 1\\ y^3, & -y^2x, & yx^2, & -x^3 \end{vmatrix}\] namely, \[d^3y^3-d(-dx^3+y^2x)=d^3y^3-dy^2x+d^2x^3,\] of which the discriminant is \[d^{10}+4d^2\left(\frac{-d}{3}\right)^3=d^{10}-\frac{4}{27}d^5.\] Hence by definition \[L=e\Sic{363}-\frac{27}{4}d^{10}+d^5.\] Again, to find \(A\), \(B\), \(C\), \(C'\), \(B'\), \(A'\), we must write \[\begin{aligned} x+3d^2y&=X,\\ y&=Y, \end{aligned}\] and we have then \[(X-3d^2Y)^5+10d(X-3d^2Y)^2Y^3+Y^5=(A, B, C, C', B', A'\Qbr X, Y)_5\Sic{364}.\] Since \(J=1\) and \(K\) is of the eighth order only in the coefficients, it is obvious that neither \(J^3\) nor \(JK\) can contain a term involving \(d^{10}\). In order therefore to find \(F\), it will be sufficient to compare the coefficient of \(d^{10}\) in \(J_3\) and in \(L\).\NPar Now \(A=1\), \(B=-3d^2\), \(C=9d^4\), \(C'=27d^5+d\), \(B'=81d^8-12d^3\), \(A'=243d^{10}+90d^5+1\). Also \(\Delta=J=1\). Hence neglecting all but the terms which bring in \(d^{10}\), \(24J_3\) (p. 186, Memoir) is tantamount to \(I_2\), and \(I_2\) (p. 186) is tantamount to \[2(243d^{10}-5.3.81d^{10}+10.9.27d^{10}),\] which is \[12\times 243d^{10}.\] Hence in \(J_3\) the term containing \(d^{10}\) is \(\frac{243}{2}\).\NPar Hence \[-\frac{27}{4}F=\frac{243}{2},\text{ or }F=-18.\] Hence we have, finally, \[\begin{aligned} \Delta&=J,\\ J_2&=-K+\frac{1}{8}J^2,\\ J_3&=-18L+\frac{4}{3}JK-\frac{1}{24}J^3; \end{aligned}\] and conversely, \[\begin{aligned} J&=\Delta,\\ K&=-\frac{J}{2}\Sic{365}+\frac{1}{8}\Delta^2,\\ L&=-\frac{J_3}{18}-\frac{2}{27}\Delta J_2+\frac{1}{8}\Sic{366}\Delta^3. \end{aligned}\]\NPar Unhappily a further step is wanting to bring M. Hermite's results to the final test of comparison; for the value of \(AA'\) (p. 192) does not agree with that given for \(AA'\) (p. 186) by simply changing \(J_1\), \(J_2\) into \(J_2\), \(J_3\) respectively; a further change of \(\Delta\) into \(2\Delta\) becomes necessary to make the ratios of \(AA'\), \(BB'\), \(CC'\) (p. 192) accord with the ratios of the same quantities at p. 186. Finally, even after making this change the expression for \(16I^2\) (p. 203) does not accord (even to a constant coefficient \emph{près}) with that with which it is meant to be identical, namely, \(16I_3^2\) (p. 187); so that after great labour I am still baffled in my attempt to ascertain the agreement or discrepancy of my conclusions with those of my precursor in the inquiry. As will appear hereafter, the two sets of conclusions are undoubtedly discrepant in form; but whether they are so in substance or not, or rather whether they are not in contradiction to each other, requires a close examination to discover, the more especially because, as will hereafter be shown, there is a certain necessary element of indeterminateness in the scheme of invariantive conditions which serve to fix the character of the roots. It is greatly to be lamented that so valuable a paper as M. Hermite's should be to some extent marred, in respect of the important end it would serve as a term of comparison, by the existence of these numerical and notational inaccuracies. I have spent hours upon hours in endeavouring to reconcile these several texts of the same memoir, and, after all my labour, the work is left unperformed without which the truth as between the two methods cannot be elicited. I feel, however, as confident of the correctness of my own conclusions as of the truth of any proposition in Euclid.\NPar (\emph{b}) It is worthy of notice that there is a failing case in M. Hermite's process for finding \(I^2\) in terms of \(\Delta\), \(J_2\), \(J_3\), just as there is one in mine for finding \(G\) in terms of \(J\), \(K\), \(L\),---the failure of the process, however, in neither case entailing any corresponding defect in the results obtained. The process employed in this memoir fails when \(L=0\): for then the general form \(ru^5+sv^5+tw^5\) is superseded by the supplementary one, \(au^5+5euv^4+fv^5\). M. Hermite's fails when \(J\) (the \(J\) of \emph{this} memoir)\(=0\); for then the quadratic invariant\Sic{367} becomes a perfect square, and the substitution of its factors in place of the original variables becomes inadmissible, since the two former coincide.\NPar (\emph{c}) It may be as well here to notice the form which M. Hermite's two linear covariants assume when referred to the canonical form above written. The quadratic covariant being \(rsuv+stvw+trwu\), if we operate with the correlative of this, obtained by writing in it \[\frac{d}{dv},\quad -\frac{d}{du},\quad \frac{d}{du}-\frac{d}{dv}\] in lieu of \(u\), \(v\), \(w\), namely with \[-rs\frac{d}{du}\frac{d}{dv}-st\frac{d}{du}\left(\frac{d}{du}-\frac{d}{dv}\right)+tr\frac{d}{dv}\left(\frac{d}{du}-\frac{d}{dv}\right),\] upon the primitive, we obtain to a factor \emph{près} the canonizant \(rstuvw\), which has been already obtained; repeating the process, it is easy to see that the first linear covariant of the fifth degree in the coefficient assumes the simple form \(rst(stu+trv+rsw)\), or \(rst(\rho u+\sigma v+\tau w)\). Taking again the correlative of this, namely, \[rst\left\{\rho\frac{d}{dv}-\sigma\frac{d}{du}+\tau\left(\frac{d}{du}-\frac{d}{dv}\right)\right\},\] and operating with it upon \(rsuv+stvw+trwu\), it will be found without difficulty that the second linear covariant of the seventh degree in the coefficients becomes \[rst\{(\sigma-\tau)(\sigma+\tau-\rho)u+(\tau-\rho)(\tau+\rho-\sigma)v+(\rho-\sigma)(\rho+\sigma-\tau)w\},\] which is distinguishable in species from the former one by its symmetry being only of the hemihedral kind.\NPar (\emph{d}) It may not be out of place to notice here that the Hessian of the canonical form will be found to be \[\rho v^3w^3+\sigma w^3u^3+\tau u^3v^3.\]\NPar (\emph{e}) Again, if we write \[\begin{gathered} rst(\rho u+\sigma v+\tau w)=\xi,\\ rst\{(\sigma-\tau)(\sigma+\tau-\rho)u+(\tau-\rho)(\tau+\rho-\sigma)v+(\rho-\sigma)(\rho+\sigma-\tau)w\}=\eta,\\ u+v+w=0, \end{gathered}\] and from these equations deduce the values of \(u\), \(v\), \(w\), and substitute them in \(ru^5+sv^5+tw^5\), we shall obtain M. Hermite's “forme-type” expressed in terms of the parameters of the reduced form, and every coefficient therein will be invariantive.\NPar The resultant of the equations above written (on making \(\xi=0\), \(\zeta\Sic{368}=0\)) will appear in the denominator of each such coefficient. Hence it appears, from M. Hermite's expressions (\emph{Cambridge and Dublin Mathematical Journal}, vol. \textsc{ix}. p. 193), where \(J_3\) will be seen to enter into the denominator of \(A\), \(B\), \(C\), \(C'\), \(B'\), \(A'\), that this resultant to a factor \emph{près} is his \(J_3\). Its value may easily be calculated, and will be found to be \[\rho\sigma\tau[(\rho+\sigma+\tau)^3-4(\rho+\sigma+\tau)(\rho\sigma+\rho\tau+\sigma\tau)+9\rho\sigma\tau]=JK+9L.\] Accordingly as \(L\) (to use Dr Salmon's convenient elliptical expression) is the condition of the failure of my \emph{general} reduced form, so is \(9L+JK\) the condition of the failure of M. Hermite's “forme-type.” As particular cases of this last failure, we may suppose \(J=0\), \(L=0\), or \(K=0\), \(L=0\). In the former case the reduced form is \(ax^5+5ex^4y\Sic{369}\), of which the simplest quadratic and cubic covariants are respectively \(aex^2\); \(ae^2y^2x\). Thus to find \(L\Sic{370}\), the first linear covariant, we have to operate upon \(ae^2y^2x\) with \(ae\left(\frac{d}{dy}\right)^2\), which gives \(a^2e^3x\); and to find \(L_2\), we have to operate on \((aex^2)^2\) with \(ae^2\left(\frac{d}{dx}\right)^2\frac{d}{dy}\), or, if we please (according to M. Hermite's method), with \(\left(a^2e^3\frac{d}{dy}\right)\), on \(aex^2\), showing that \(L_2\) vanishes, but \(L_1\) continues to subsist. When, secondly, \(K=0\), \(L=0\), the reduced form is \(ax^5+ey^5\), and the canonizant disappears entirely, so that the first, and consequently also the second, linear covariants, each of them becomes a \emph{null}.}.

\NFolio{S2}{429}(42) In fact M. Hermite's octodecimal invariant is most simply obtained as the resultant of the primitive quintic and its canonizant. Using the \NFolio{S2}{430}reduced forms for these two functions,
\[ru^5+sv^5-t(u+v)^5,\quad rstuv(u+v),\] \NFolio{S2}{431}their resultant in respect to \(u\), \(v\) is obviously
\[(rst)^5(r-s)(s-t)(t-r)\FnM{en227},\]\FnT{en227}{By aid of the reduced forms of the invariants \(J\), \(K\), \(L\), \(I\) given in the text, it is easy to prove that every other invariant, say \(\Omega\) of a quintic, is a rational integral function of these four. In what follows, let a parenthesis enclosing the symbol of any invariant signify its value when any two of the quantities \(u\), \(v\), \(w\) in the reduced form \(ru^5+sv^5+tw^5\), where \(u+v+w=0\), are taken as the independent variables. We have then \[(J)=\rho^2+\sigma^2+\tau^2-2\rho\sigma-2\rho\tau-2\sigma\tau,\quad (K)=\rho\sigma\tau(\rho+\sigma+\tau),\quad (L)=\rho^2\sigma^2\tau^2,\quad (I)=\rho^2\sigma^2\tau^2(\rho-\sigma)(\sigma-\tau)(\tau-\rho),\] \(\rho\), \(\sigma\), \(\tau\) meaning \(st\), \(tr\), \(rs\).\NPar The degree of \(\Omega\) must be of the form \(4m\) or \(4m+2\). (1) Let it be of the form \(4m\). Then, since the interchange of any two of the variables, \(u\), \(v\), \(w\) must leave \((\Omega)\) unaltered, \((\Omega)\) will be unaltered by the interchange of any two of the letters \(r\), \(s\), \(t\), and is consequently a symmetric function of \(\rho\), \(\sigma\), \(\tau\), the roots of the equation \[\theta^3-\frac{(K)}{(L)^{\frac{1}{2}}}\theta^2+\frac{(K)^2-(J)(L)}{(L)}\Sic{371}-(L^{\frac{1}{2}})=0.\] Hence \[(\Omega)=\frac{F\{(J), (K), (L)\}}{(L)^{2m}},\] \(F\) denoting a rational integral function-form of the quantities it affects. Consequently \[\Omega=\frac{F(J, K, L)}{L^{2m}}.\] Hence since \(\Omega\) cannot become infinite when \(L=0\), which merely implies that the general form reduces to \[(a, 0, 0, 0, e, i\Qbr x, y)^5,\] \(\Omega=\Phi(J, K, L)\), a rational integral function of \(J\), \(K\), \(L\).\NPar (2) If the degree of \(\Omega\) is of the form \(4m+2\), \((\Omega)\) will be a function of \(r\), \(s\), \(t\), which changes its sign when \(u\) and \(v\) or any two of the quantities \(u\), \(v\), \(w\), are interchanged, such interchange having the effect of introducing as a multiplier the \(5(2m+1)\)th power of the determinant of substitution \((-1)\). Hence \((\Omega)\) is of the form \[(\rho-\sigma)(\sigma-\tau)(\tau-\rho)F(\rho, \sigma, \tau),\text{ that is }\frac{(I).F(\rho, \sigma, \tau)}{(L)^{\frac{5}{2}}},\] which again is of the form \[\frac{(I).F\{(J), (K), (L)\}}{(L)^{2m-8}},\] so that \(\Omega\) is of the form \[\frac{I.F(J, K, L)}{L^{2m-8}}.\] Hence since, as before, \(\Omega\) cannot become infinite when \(L=0\), and since, furthermore, \(I\) does not vanish (for if so then \(G\), which is \(I^2\), would vanish) when \(L=0\), \(\Omega\) must be of the form \[I\Phi(J, K, L).\quad \text{\textsc{q. e. d.}}\]} \NFolio{S2}{432}and consequently, if we call \(I\) the resultant in respect to \(x\), \(y\), we have
\[\pm I=\mu^{45}\rho^2\sigma^2\tau^2(\sigma-\rho)(\tau-\sigma)(\rho-\tau),\]
and
\[\begin{aligned} I^2&=\mu^{90}\rho^4\sigma^4\tau^4(\sigma-\rho)^2(\tau-\sigma)^2(\rho-\tau)^2\\ &=\mu^{30}(\sigma-\rho)^2(\tau-\sigma)^2(\rho-\tau)^2L^2. \end{aligned}\]

(43) Thus we see that the two quantities \(G\), \(I^2\), which are both rational integral functions of the degree 36 in the coefficients of \(F(x, y)\), cannot one vanish without the other, at all events when \(L\) is not equal to zero. This is sufficient to show that they are identical to a numerical factor \emph{près}, whatever \(L\) may be, zero or not zero\Fn{For if \(Q^2=KI^2\) for an indefinite number of systems of values of \(a\), \(b\), \(c\), \(d\), \(e\), \(f\), of which \(Q\), \(I\) are rational integral functions, \(Q^2\) and \(KI^2\) must be \emph{absolutely} identical; this of course is the case when \(Q^2\) and \(KI^2\), as proved in the text, are known to be identical for all values of \(a\), \(b\), \(c\), \(d\), \(e\), \(f\) which do not make \(L\) zero.}, and consequently that the quantity called \(G\), proved to be positive upon the supposition of \(L\) not being zero, must also remain positive when \(L\) is zero, because it is in fact the square of a rational function of the coefficients. But we may also prove this independently by virtue of the supplementary reduced form \(au^5+5euv^4+fv^5\) applicable to the case of \(L\) zero.

\NFolio{S2}{433}For when \(L=0\), \(G\) becomes \(JK^4\); so that the condition “\(G\) not negative” implies simply that \(J\) is positive unless \(K\) vanishes.

Now the canonizant, when it does not vanish, that is when \(e\) is not zero, contains \(v^2u\) as a factor, and, its coefficients being real, \(u\), \(v\) are both of them necessarily real functions of \(x\), \(y\). Consequently \(J\), which by definition is \(-4\times\) discriminant of quadratic covariant, becomes \(-4\mu^{10}\times\) discriminant of \(au(eu+fv)\) in respect to \(u\), \(v\), which \(=\mu^{10}a^2f^2\), \(\mu\) being real. Consequently \(J\) is positive, since the reality of \(u\), \(v\) implies that of \(a\), \(e\), \(f\), when \(e\) is not zero. When \(e\) \emph{is} zero \(u\), \(v\) may be either real or imaginary; for \(u^5+v^5\) may be real whether \(u\), \(v\) be real or conjugate imaginary functions of \(x\), \(y\); but in that case \(K\), which is found by operating twice upon the Hessian with a canonizant turned into an operator, vanishes, since then all the coefficients of the canonizant vanish\Fn{(\emph{a}) In the more general form \(au^5+5euv^4+fv^5\), taking \(\mu=1\), the canonizant is \(ae^2uv^2\); this squared and turned into an operator becomes \(a^2e^4\left(\frac{d}{dv}\right)^2\left(\frac{d}{du}\right)^4\), which, applied to the Hessian, namely \(3aeu^4v^2+afu^3v^3-e^2v^6\), after multiplying by \(-\frac{1}{72}\), gives \(K=-2a^3e^5\), so that \(D=J^2-128K=a^4f^4+256a^3e^5\), which is capable of easy verification. In fact \(D\) becomes the resultant of \(au^4+ev^4\) and \(v^3(4eu+fv)\); \(v^3\) introduces the factor \(a^3\) into \(D\); and further, making \(u:v::-f:4e\) and substituting in \(au^4+ev^4\), we obtain the other factor \(af^4+256e^5\).\NPar If we adopt \(u^5+5euv^4+v^5\) as the reduced form for the failing case (a form analogous to the well-known one, \(u^4+6cu^2v^2+v^4\), for the general quartic), to find \(e\) we have \(J=\mu^{10}\), \(K=-2\mu^{20}e^5\). Hence \(e^5=-\frac{K}{2J^2}\); thus when \(K=0\), \(e=0\).\NPar (\emph{b}) By a linear transformation we may always take away any two (except the two first or last) coefficients of a given quintic, but the vanishing of more than two coefficients always corresponds to some invariantive condition. Thus, for example, in the form \[\begin{array}{llll} ax^5+5exy^4+fy^5 & L=0 & & \\ ax^5+fy^5 & L=0 & K=0 & \\ ax^5+5exy^4 & L=0 & J=0 & \\ ax^5+10dx^2y^3 & J=0 & K=0 & \\ ax^5+5bx^4y+10cx^3y^2 & L=0 & J=0 & K=0. \end{array}\]\NPar (\emph{c}) The condition for the existence of four equal roots in a quintic is the vanishing of the quadratic covariant; that is to say, we must have \[ae-4bd+3c^2=0,\quad af-3be+2cd=0,\quad bf-4ce+3d^2=0.\] The three quantities equated to zero are not separately invariants, but constitute in their \emph{ensemble} an invariantive plexus.\NPar (\emph{d}) [It may here be noticed incidentally that the conditions for equal roots in the biquadratic form are as follows. For two equal roots, of course, the discriminant is zero, for three equal roots the two lowest invariants are each zero, and for two pairs of equal roots the Hessian \((A,\penalty300  B,\penalty300  C,\penalty300  D,\penalty300  E\Qbr x,\penalty300  y)^4\) becomes to a factor \emph{près} identical with the primitive \((a,\penalty300  b,\penalty300  c,\penalty300  d,\penalty300  e\Qbr x,\penalty300  y)^4\), so that all the first minors of the matrix \[\begin{vmatrix} a, & b, & c, & d, & e, & f\\ A, & B, & C, & D, & E, & F\Sic{372} \end{vmatrix}\] vanish. \emph{Quære}, whether the character of the five-rayed pencil (centre at origin), in which \(a\), \(A\); \(b\), \(B\); \(c\), \(C\); \(d\), \(D\); \(e\), \(E\) mark points, may not serve to distinguish between the case of four real and four imaginary roots.] \NPar (\emph{e}) When \(J=0\) and \(K=0\), but \emph{not} \(L=0\), it is obvious that \(\rho:\sigma:\tau::1:\iota:\iota^2\), \(\iota\) being any imaginary cube root of unity, and the reduced form is \(u^5+\iota v^5+\iota^2w^5\), with the relation \(u+v+w=0\).\NPar \(J\) and \(K\) being zero, \(D\) will be so too, and accordingly the equation \(u^5+\iota v^5+\iota^2w^5=0\) will have two equal roots. It will easily be found that these equal roots correspond to the system of ratios \(u=1\), \(v=\iota^2\), \(w=\iota\). In fact, if we write \(u=1+\rho\), \(v=\iota^2+\iota\rho\), \(w=\iota+\iota^2\rho\), the equation becomes \(u^5+\iota v^5+\iota^2w^5=\rho^2(30\rho\Sic{373}+3\rho^3)=0\).\NPar Hence, understanding by \(\epsilon\) either of the two prime sixth roots of unity, the complete system of ratios of \(u\), \(v\), \(w\) may be expressed as follows:--- \[\begin{array}{lll} u=1 & v=\iota^2 & w=\iota\\ u=1 & v=\iota^2 & w=\iota\\ u=1-{}^3\surd(10) & v=\iota^2-{}^3\Sic{374}\surd(10) & w=\iota-\iota^2\,{}^3\surd(10)\\ u=1+{}^3\surd(10)\epsilon & v=\epsilon^4-{}^3\surd(10) & w=\epsilon^2+{}^3\surd(10)\epsilon^5\\ u=1+{}^3\surd(10)\epsilon^5 & v=\epsilon^4+{}^3\surd(10)\epsilon & w=\epsilon^2-{}^3\surd(10). \end{array}\] Thus, when \(J=0\) and \(K=0\), \(u\), \(v\), \(w\) (with the relation \(u+v+w=0\)) may first be found, in terms of \(x\), \(y\), by solving the cubic equation, obtained by equating to zero the canonizant of \((a,\penalty300  b,\penalty300  c,\penalty300  d,\penalty300  e,\penalty300  f\Qbr x,\penalty300  y)\Sic{375}\), and then \(x\), \(y\) will be known from the above system of values for any two of the quantities \(u\), \(v\), \(w\).\NPar (\emph{f}) It is obvious that the form \(ax^5+10dx^2y^3\) gives \(J=0\) and \(K=0\); but it seems desirable to prove the converse, namely that when \(J=0\) and \(K=0\), but not \(L=0\), the form is always reducible to \(au^5+10\delta u^2v^3\); which may be done as follows. Since \(J=0\) and \(K=0\) the discriminant is zero, and we may assume \[F=ax^5+5bx^4y+10cx^3y^2+10dx^2y^3,\] and we have \(J=\) discriminant of \[(-4bd+3c^2)\xi^2+2cd\xi\eta+3d^2\eta^2.\] Hence \[3d^2(3c^2-4bd)-c^2d^2=0;\] \(d\) cannot be zero, for then we should have \(J=0\), \(K=0\), \(L=0\), contrary to hypothesis. Hence \(8c^2-12bd=0\).\NPar If \(b=0\) and \(c=0\), \(F\) is already reduced to the desired form; but if not, \(d=\frac{2c^2}{3b}\), and \(F\) becomes \[ax^5+\frac{5b}{6}x^2\left(6x^2y+\frac{12c}{b}xy^2+\frac{8c^2}{b^2}y^3\right);\] or, making \[a-\frac{5b^2}{6c}=\alpha,\quad \frac{b^2}{6c}=2\delta,\quad x+\frac{2cy}{b}=v,\] \(F=\alpha x^5+10\delta x^2v^3\), as was to be shown.\NPar The corresponding converses for the case of \(J=0\), \(L=0\), and of \(K=0\), \(L=0\) have been already established.\NPar (\emph{g}) It will be observed that under a certain point of view \(L\) for binary quintics is the analogue of \(\Delta\) the \emph{discriminant} for binary quartics, the condition of failure in the \emph{general} reduced form in the two cases being \(L=0\) and \(\Delta=0\) respectively. The mere vanishing of the discriminant in the case of the quintic function, unattended by any other condition, does not affect the nature of the reduced form.\NPar (\emph{h}) It has been shown previously in the text that when \(L=0\) the primitive is reducible to the form \[(a, 0, 0, 0, e, f\Qbr x, y)^5.\] Hence if \(I_{12}\) is any duodecimal invariant which vanishes when \(b=0\), \(c=0\), \(d=0\), \(I_{12}\) must vanish whenever \(L\) vanishes, and consequently, since \(L\) is of as high a degree as \(I_{12}\), \(I_{12}\) must be a numerical multiple of \(L\). In Mr Cayley's Third Memoir on Quintics\Sic{376}, “No. 29” represents a duodecimal invariant calculated by M. Faà de Bruno, and characterized morphologically by Mr Cayley as being that duodecimal invariant in which “the leading coefficient \(a\) does not rise above the fourth degree.” On examining No. 29 it will be found to contain no term in which \(b\), \(c\), \(d\) are all simultaneously absent. Hence it is, by virtue of the above observation, a multiple of my \(L\): to determine the numerical factor, let all the coefficients in the primitive except \(a\), \(d\) be supposed zero; then the canonizant becomes \[\begin{vmatrix} a & 0 & 0 & d\\ 0 & 0 & d & 0\\ 0 & d & 0 & 0\\ y^3 & -y^2x & yx^2 & -x^3 \end{vmatrix}=d^3y^3+ad^2x^3.\] Hence \(L\) becomes \(-27a^2d^{10}\), but “No. 29” becomes \(27a^2d^{10}\). Hence we have the important relation “No. 29” \(=-L\), so that No. 29 is a discriminant, an \emph{intrinsic} property of the calculated invariant, which, I believe, was not suspected.\NPar (\emph{i}) It will at once be recognized that “No. 19” given in Mr Cayley's Second Memoir upon Quantics is identical with the \(J\) of this memoir, whence it follows from Mr Cayley's equation (No. 26)\(=\)(No. 19)\({}^2-1152\) (No. 25), that \(K=9\) (No. 25). Thus abstraction made of a mere numerical factor, Mr Cayley and myself agree upon perfectly distinct grounds in recognizing \(K\) and \(L\) as the true simplest invariants of their respective degrees, an accordance as satisfactory as it was unexpected, and which must be considered as setting at rest the question of what should be deemed the, so to say, \emph{staple} invariants of the Binary Quintic.}. Hence the rule that \(G\) cannot be negative is seen to be true, whatever \(L\) may be.

\NFolio{S2}{434}It may be said that the case of three or more equal roots existing in \(F(x, y)\) has been lost sight of; but we know, and it is capable of immediate verification by taking as the reduced form \(au^5+5bu^4v+10cu^3v^2\), that on such \NFolio{S2}{435}hypothesis all the invariants \(J\), \(K\), \(L\) must vanish, so that \(JK^4\) is still non-negative\Fn{When the form is \(au^5+5euv^4+fv^5\) so that \(L=0\), the canonizant, as has been seen before, is \(ae^2v^2u\); the resultant of these two is \(a^5e^{10}a^2f=a^7e^{10}f\). Again, \(J=a^2f^2\), \(K=-2a^3e^5\); thus the square of the resultant \(=\frac{1}{16}JK^4\); so that if we call this resultant, which we may take as the definition of the Octodecimal Invariant \(I\), we have \(G=16I^2\).}.

(44) It is most important to notice that \(G\) can only become zero by virtue of two of the quantities \(\rho\), \(\sigma\), \(\tau\), and therefore of \(r\), \(s\), \(t\) becoming equal. When \(u\), \(v\) are imaginary, it is the coefficients \(r\), \(s\) which must become equal, as otherwise the reduced form would not be a real function of \(x\), \(y\). By equating \(r\) to \(s\), and using as an auxiliary variable the ratio \(\frac{r}{t}\) or \(\frac{s}{t}\), we shall be able to study the composition and inward nature of \(G\) with the utmost clearness and facility.

\Head{\textsc{Section II.}---\emph{On the Criteria which decide the Number of Real and Imaginary Roots.}}
(45) Since in the preceding section we have supposed that \(u\), \(v\) are always real linear functions of \(x\), \(y\), it is obvious that the character of the roots of the given quintic in \(x\), \(y\) is completely identical with that of the roots in the reduced form, and it has been shown that only one reduced form corresponds to a given system of values of \(J\), \(D\), \(L\)\Fn{It should be well noticed that the mere ratios \(\frac{D}{J^2}\), \(\frac{L}{J^3}\) do not suffice to determine the character of the roots. When these ratios are given, it is true that the ratios \(r\), \(s\), \(t\) in the reduced form are given, but according as \(L\) is positive or negative, the arguments \(u\), \(v\) in \(ru^5+sv^5+tw^5\) (supposing \(w\) to be the real linear function of \(x\), \(y\)) will be real or imaginary. When \(J\), \(L\), \(D\) are all given \emph{absolutely}, then the character of the roots is completely determined. The \emph{indelible} marks of a quintic function are three in number, namely the ratios \(\frac{K}{J^2}\), \(\frac{L}{J^3}\), and the sign of \(L\) or \(J\), as for a quartic function they are two in number, namely \(\frac{s^3}{t^2}\) and the sign of \(s\).}.

\NFolio{S2}{436}Let us suppose \(J\), \(D\), \(L\) to be taken as coordinates of a point in space; when \(J\), \(D\), \(L\) are so related that the condition \(G\) non-negative is satisfied, the point will correspond to an equation with real coefficients, and may be termed a \emph{facultative} point. But when \(G\) is negative it will correspond to an equation of the kind alluded to in the recent section of this paper, and there called conjugate: such a point may be termed non-facultative. Thus the whole of space will be divided into two parts, separated by the surface \(G=0\), which may be termed respectively facultative and non-facultative (as being made up of facultative or non-facultative points\Fn{It will also be convenient to call the coordinates \(J\), \(D\), \(L\) corresponding to any facultative point a facultative system of invariants, and \(\frac{D}{J^2}\), \(\frac{L}{J^3}\) corresponding to the same (for a \emph{given sign} of \(J\)) a facultative system of invariantive ratios.}). It is clear that these two portions will be exactly equal, similar, and symmetrical with regard to the axis of \(D\); by which I mean that, if two points be taken in any line perpendicular to the axis of \(D\) at equal distances from that axis, one will be facultative and the other non-facultative, as is evident from the fact that when \(J\), \(L\) become \(-J\), \(-L\) (\(K\), and therefore \(D\) or \(J^2-128K\), remaining unaltered), \(G\) is converted into \(-G\). Thus by a semirevolution round the axis of \(D\) the facultative and non-facultative portions may be made to exchange places.

(46) The axis of \(D\) itself lies on the surface of \(G\), and like every other portion of this surface is facultative, for there is no reason for disallowing \(G\) to become zero. Conversely, if instead of a real equation, we take one of the conjugate class (described in the second section), the whole of the facultative portion of space (except the separating surface \(G\)) becomes non-facultative, and the non-facultative part becomes facultative, but \(G\) itself remains facultative. When the invariants, or any of them, become imaginary, we are put out of space altogether, and the system can belong neither to a real nor to a conjugate family, but to one with coefficients at the same time imaginary and non-conjugate. \(G=0\)\Fn{I shall hereafter allude to the surface denoted by \(G=0\) under the name of the Amphigenous Surface, as being the locus of the points which give birth to real and conjugate forms indifferently.}, it may be remarked, will in all cases be the condition of an equation capable of linear transformation into one of recurrent\Fn{The roots of recurring equations, geometrically represented, in general go in quadruplets, \(A\), \(A'\); \(B\), \(B'\), where \(A\) and \(B\), as also \(A'\), \(B'\), are mutual optical images of each other in respect to a fixed line, and \(A\), \(A'\), as also \(B\), \(B'\), are electrical images of each other in respect to a circle of which the fixed line is a diameter---with liberty, of course, for the images taken in either mode of combination to coalesce so as to reduce the quadruplet to a simple pair.} form; for the reduced form then in general becomes
\[ru^5+rv^5-t(u+v)^5.\] \NFolio{S2}{437}The case when \(G\) becomes zero by virtue of \(J=0\) and \(L=0\), that is to say when the function is reducible by real or imaginary linear substitutions (see footnote \({}^{(39)}\) (\emph{f})) to the form \(u(u^4\pm v^4)\), is the one which might for a moment be supposed to offer an exception to the rule; but the exception is only apparent, since \(u(u^4-v^4)\), on writing \(u=p+q\), \(v=p-q\), becomes
\[8(p+q)pq(p^2+q^2).\]

(47) To every point in space, it has been remarked, will correspond one particular family of equations all of the same character as regards the number they contain of real or imaginary roots, because capable of being derived from one another by real linear substitutions, such family consisting of an infinite number of ordinary or conjugate equations according as the point is facultative or non-facultative; but it may be well to notice that, conversely, every point does not correspond to a distinct family. In fact the equations \(D=pJ^2\), \(L=qJ^3\) (\(p\), \(q\) being constants) will denote a curve divided into two branches by the origin of coordinates, one of which will be facultative and the other non-facultative; but in each separate branch every point will represent the same family. Any such separate branch may be termed an isomorphic line; and we see that the whole of space may be conceived as permeated by and made up of such lines radiating out from the origin in all directions.

(48) The origin at which \(J=0\), \(D=0\), \(L=0\), as already noticed, corresponds to the case of three equal roots. The theorem that, when more than half as many roots are equal to each other as there are units in the degree of any binary form, all the invariants vanish, was remarked by myself originally in the very infancy of the subject, before Mr Cayley's paper, alluded to by M. Hermite, appeared in Crelle. The method of proof which then occurred to me is the simplest that can be given. For instance, in the case before us, if the quintic have three equal roots, we may reduce it to the form
\[ax^5+5bx^4y+10cx^3y^2.\]
Suppose now, if possible, an invariant of the degree \(m\); the \emph{weight} of each term therein, say \(a^rb^sc^t\), in respect to \(x\) or \(y\) would be the same (namely \(5m/2\)), so that we should have
\[5r+4s+3t=\frac{5m}{2}=s+2t,\text{ or }5r+3s+t=0,\]
and therefore \(r=0\), \(s=0\), \(t=0\), \(m=0\). So for a sextic with four equal \NFolio{S2}{438}roots reduced to the form \((a,\penalty300  b,\penalty300  c,\penalty300  0,\penalty300  0,\penalty300  0,\penalty300  0\Qbr x,\penalty300  y)^6\). Supposing any term in one of its invariants to be \(a^rb^sc^t\), we should have
\[6r+5s+4t=\frac{6m}{2}=s+2t,\text{ or }6r+4s+2t=0,\]
which is absurd, unless \(r=0\), \(s=0\), \(t=0\), \(m=0\), and so in general for a binary form of any degree. If in the above example for the degree \(m\) only three roots were equal \emph{inter se}, the form assumed being \((a,\penalty300  b,\penalty300  c,\penalty300  d,\penalty300  0,\penalty300  0,\penalty300  0\Qbr x,\penalty300  y)^6\), any term in a supposed invariant being \(a^rb^sc^td^u\), where \(r+s+t+u=m\), we should have
\[6r+5s+4t+3u=3m=s+2t+3u,\]
and, as before,
\[6r+4s+2t=0,\quad r=0,\quad s=0,\quad t=0;\]
no longer, however, \(m=0\), but \(m=u\), which is left undetermined.

(49) Before proceeding further it will be proper to consider under what circumstances a variation (in the coefficients of any equation) arbitrary, except that the coefficients are to remain real, can affect the character of the roots.

Let \(F(x)=0\) be any algebraical equation with real coefficients, and let \(\delta F(x)\) be the variation of \(F\) due to the variation of the coefficients, \(dF(x)\) the variation due to the change of \(x\) into \(x+dx\). If, now, \(r\) be a root of \(F(x)=0\), and \(r+dr\) the corresponding root of \(F(x)+\delta F(x)=0\), we have
\[F(r)=0,\quad F(r+dr)+\delta F(r)=0,\]
or
\[\delta F(r)+\frac{d}{dr}F(r)dr+\frac{1}{1.2}\left(\frac{d}{dr}\right)^2F(r)dr^2+\text{\&c.}=0.\]
Hence, unless \(\frac{\delta F}{dr}\Sic{377}=0\), that is, unless there are two equal roots \(r\), we shall have \(dr=-\frac{\delta F(r)}{\frac{d}{dr}F(r)}=\) a real quantity; so that the character of the root \(r+dr\) will be the same as that of \(r\).

But if
\[\frac{dF}{dr}=0,\quad \frac{d^2F}{dr^2}=0,\ldots\left(\frac{d}{dr}\right)^{i-1}F=0,\]
so that there are \(i\) roots \(r\), \(i\) being any integer greater than zero, then to find \(dr\) we have the equation
\[(dr)^i+\frac{\Pi(i)\delta Fr}{\left(\frac{d}{dr}\right)^iF(r)}=0.\]

Thus \(dr\) will have \(i\) distinct values; of these, if \(i\) is odd, all but one will be imaginary, but if \(i\) is even they will be all imaginary, or only all but two \NFolio{S2}{439}imaginary and the remaining two real, according as the sign of \(\delta F(r)\) is the same as or the contrary to that of \(\left(\frac{d}{dr}\right)^iF(r)\). Accordingly, if \(r\) is real\Fn{\(r\), although supposed to be one of a group of equal roots, is not \emph{necessarily} real, for it may belong to a factor \((x^2+2xe\cos\theta+e^2)^2\).} and \(i\) even, the nature of the \emph{ensemble} of the \(i\) roots \(r+dr\) will not be the same when \(\delta F(r)\) is positive as when \(\delta F(r)\) is negative.

(50) So, further, if \(F(x)=0\) have \(2m\) equal roots \(r\), \(2n\) equal roots \(s\), and so on, the deduced corresponding groups of roots in \(F(x)+\delta F(x)=0\) will, or may at least each of them, undergo a change of character to the extent of one pair of the \(r\) group changing their nature with the sign of \(\delta F(r)\), one pair of the \(s\) group changing their nature with the sign of \(\delta F(s)\), and so on; but in no case, except \(F(x)\) possess some equal roots (that is unless its discriminant be zero), can an infinitesimal variation in the constants affect the character of the roots\Fn{Compare this statement with the corresponding one given by M. Hermite, \emph{Camb. and Dub. Journal}, vol. \textsc{ix}. p. 204, where only one parameter is supposed to undergo a change. I think that greater breadth and at the same time greater precision and clearness are gained by the mode of exposition employed in the text above. It will be observed that for a change of character to be possible when the function passes through a phase of equal roots, it is not enough that there shall exist a group of equal roots \(r\), but there must be an even number of such roots in the group, and, furthermore, the equal roots must be \emph{real}; when this last supposition is not satisfied, no change in the character of \(dr\) will affect the character of \(r+dr\): an instructive exemplification of this remark will occur in the sequel.}.

(51) To every facultative point corresponds a certain set of values of \(J\), \(D\), \(L\); and when these are given, it has been shown that the equation \((a,\penalty300  b,\penalty300  c,\penalty300  d,\penalty300  e,\penalty300  f\Qbr x,\penalty300  y)^5\) is reducible to the form \(ru^5+sv^5+tw^5\), where
\[u+v+w=0,\]
or to the form \(ru_1^5+sv_1^5+tw^5\), where
\[u_1+v_1+w=0,\text{ and }u_1=\frac{-w+iv}{2},\quad v_1=\frac{-w-iv}{2},\]
or to the form \(au^5+5euv^4+fv^5\), \(u\), \(v\), \(w\) being always real linear functions of \(x\), \(y\), with the sole exception that when \(J=0\), \(K=0\), \(L=0\), the reduced form is
\[au^5+5bu^4v+10cu^3v^2.\]

When these three invariants are not all zero, the coefficients in the reduced form \(r\), \(s\), \(t\) or \(a\), \(e\), \(f\) are known functions of \(J\), \(D\), \(L\), and the character of the roots is perfectly determinate; so that to every facultative point corresponds an infinite family of equations with real linear\Sic{378} coefficients all deducible from each other by real linear substitutions. Thus then, with the sole exception of the origin, every facultative point corresponds to a determinate character of equation, namely to an equation with four, or two, or no imaginary roots; so that by a bold figure of speech we may be permitted to speak of \NFolio{S2}{440}every point but one in facultative space having a determinate quality, as masculine, feminine, or neuter. The origin alone is exempt from this law, and may be considered to be of epicene gender, since the factor
\[au^2+5buv+10\Sic{379}v^2\]
may have its roots real or imaginary. As we travel continuously from point to point in the facultative portion of space we pass from family to family, or, if we please, from an individual of one family to an individual of another family, differing from the former individual by an infinitesimal variation of the constants.

(52) If, then, we insulate any portion of facultative space, and in the block so insulated it is possible to pass from one point to any other---that is to say, if we can draw a \emph{continuous} curve of any sort from one point to another without passing out of the block, and without cutting or touching the plane \(D=0\), then by virtue of the principle just laid down, we see that all the points in such block have the same character, and the nature of the roots will be the same in the infinite number of families, each containing an infinite number of individuals which the points in that block severally represent. Now imagine a block taken so extensive as to admit of no further augmentation, except accompanied with a violation of the condition of the capability of free communication between point and point without cutting or touching the surface \(D\); such a block may be termed a \emph{region}, and the whole of facultative space will be capable of subdivision into a certain number of these regions. This being supposed effected, the character of each region will be known when we know the character of a single point in it; that is to say, every region will have a determinate character of positive, negative, or neuter. It will presently be shown that the number of such regions is only three\Fn{It is clear from the definition, that a \emph{region} can only be bounded by \(G\) the amphigenous surface, and \(D\) the plane of the discriminant: and granted (as will be shown hereafter) that \(G\) and \(D\) \emph{touch} each other in only one continuous line, it becomes obvious \emph{à priori} that there can be but two regions on one side of \(D\) and a single region on the other.} (the least number it could be to meet the three cases of four, two, or no imaginary roots), one masculine, one feminine, one neuter; and consequently there will be but three cases to consider when the invariantive coordinates \(J\), \(D\), \(L\) are given; according as \(J\), \(D\), \(L\) belong to one or the other of these three regions, the equation to which they belong will have all its roots real, or only one real, or three real and two imaginary. The origin, it need hardly be added, constitutes a region \emph{per se}, in which, so to say, the characters of masculine and feminine are blended.

(53) Let it be observed that we can see \emph{à priori} that, were it not for the distinction between facultative and non-facultative portions of space, it would be impossible for each point corresponding to a given system of invariants to possess an unequivocal character; for in such case there would necessarily \NFolio{S2}{441}be free continuous communication possible between all the points on each side of \(D\) \emph{inter se}, and consequently we should be landed in the absurdity of conceiving the general equation of the fifth degree not to admit of division into cases of four, two, or no imaginary roots; \(D\) being negative, we know, would imply two roots, and not more than two, being imaginary; and accordingly \(D\) positive would imply either that four roots are imaginary or none---not sometimes one and sometimes the other, but in all cases alike four imaginary, to the exclusion of the supposition of the roots being all real---or else that all the roots are real and never four imaginary. Thus we see that the mere fact of a given system of invariants communicating a definite character to the roots, implies the necessity of the invariants exercising a restraining action over each other's limits, and that where this restraint does not exist it is impossible that the character of the roots can be determined by the values of the invariants.

(54) This is precisely what happens in biquadratic equations. In such we know the fundamental invariants \(t\), \(s\), or, if we please,
\[t,\quad \Delta\text{ (where }\Delta=s^3+27\Sic{380}t^2),\]
are perfectly independent and subject to no equation of condition; so that if we consider \(t\), \(\Delta\) as the coordinates of points in a plane, the whole of the plane will be made up of facultative points. When \(\Delta\) is negative, that is for representative points lying on one side of the line \(\Delta\), it is true we know that there is just one pair of imaginary roots constituting what may be termed the neuter case; but when the representative points lie on the other side of this plane\Sic{381}, they cannot be said to be either masculine or feminine, but will every one of them possess that epicene character which is peculiar to the origin alone in the case of quintic forms. A single example will make this clear.

Take the two reduced forms
\[\begin{gathered} u^4+6(1+\epsilon)u^2v^2+v^4,\\ \omega^4+6(1-\epsilon)\omega^2\theta^2+\theta^4, \end{gathered}\]
where \(u\), \(v\) are real linear functions of \(x\), \(y\), and \(\omega\), \(\theta\) conjugate imaginary ones of the same; and suppose \(s\), the quadrinvariant in respect to \(x\), \(y\), to be the same for both forms. For greater convenience of computation consider \(\epsilon\) to be infinitesimal.

Then in the one case the \(t\) is of the same sign as
\[(1+\epsilon)(1-(1+\epsilon)^2),\text{ that is, }-2\epsilon,\]
and in the other the \(t\) is of the contrary sign to
\[(1-\epsilon)(1-(1-\epsilon)^2),\text{ that is, }2\epsilon,\]
so that \(t\) is of the same \emph{sign} (namely negative) in each case.

\NFolio{S2}{442}Again, in the two cases respectively
\[\frac{t^2}{s^3}=\frac{4\epsilon^2}{1+3(1\pm\epsilon)^2}=4\epsilon^2.\]
Hence \(t\) as well as \(s\), and consequently \(t\) and \(\Delta\) are alike for both forms.

But in the one first written the roots are of the same nature as those of \(u^4+6u^2v^2+v^4\), that is, are all impossible, and in the other of the same nature as in
\[\left(\frac{u+iv}{2}\right)^4+6\left(\frac{u+iv}{2}\right)^2\left(\frac{u-iv}{2}\right)^2+\left(\frac{u-iv}{2}\right)^4=0,\]
where \(u\), \(v\) are real linear functions of \(x\), \(y\) and \(i=\surd-1\), in which case the roots are all possible. Thus we see that the very same values of \(t\), \(\Delta\) may correspond either to the case of four real or four imaginary roots, showing that the point \(t\), \(\Delta\) is what we have termed \emph{epicene}. If we choose to take \(s\), \(t\) as the coordinates, the same remarks would apply, except that \(\Delta\) instead of a straight line would become a semicubical parabola. All the points on one side of this curve would have a definite neuter character, but those on the opposite side would be neither masculine nor feminine, but epicene.

(55) With a view to its subsequent distribution into regions, I now proceed to ascertain the form of that moiety of space which I have termed facultative.

Let \(J^2=qK\), \(J^3=\nu L\). Then
\[\frac{G}{J^9}=\frac{1}{q^4}+\frac{8}{\nu q^3}-\frac{2}{\nu q^2}-\frac{72}{\nu^2q}-\frac{432}{\nu^3}+\frac{1}{\nu^2},\text{ and }\frac{D}{J^2}=1-\frac{128}{q}.\]
We may for the moment make abstraction of the section of \(G\) made by the plane of \(L\); that being done, and \(J\), \(K\), \(L\) being referred to the form
\[ru^5+sv^5+tw^5\text{ or }ru_1^5+sv_1^5+tw^5,\]
calling \(\mu^{10}\), \(M\), and, as before, using \(\rho\), \(\sigma\), \(\tau\) to denote \(st\), \(tr\), \(rs\), we have
\[\begin{aligned} \pm J&=M(\rho^2+\sigma^2+\tau^2-2\rho\sigma-2\rho\tau-2\sigma\tau),\\ K&=M^2\rho\sigma\tau(\rho+\sigma+\tau),\\ \pm L&=M^3\rho^2\sigma^2\tau^2. \end{aligned}\]
Now when \(G=0\), we may suppose \(\rho=\sigma\), \(\frac{\tau}{\rho}=\frac{\tau}{\sigma}=\theta+4\), \(\theta\) being a new auxiliary variable [real. Cf. § 44]. We have then
\[\begin{aligned} \pm J&=M(\tau^2-4\rho\tau)=M\rho\tau\theta,\\ K&=M^2\rho^2\tau(2\rho+\tau)=M^2\rho^2\tau^2\left(1+\frac{2}{\theta+4}\right),\\ \pm L&=M^3\rho^4\tau^2=M^3\rho^3\tau^3\frac{1}{\theta+4}, \end{aligned}\]
and consequently
\[\begin{aligned} \nu&=\frac{J^3}{L}=\theta^4+4\theta^3,\\ q&=\frac{J^2}{K}=\frac{\theta^2(\theta+4)}{\theta+6}. \end{aligned}\]

\NFolio{S2}{443}(56) In general we have \(\theta^4+4\theta^3-\nu=0\).

By a well-known corollary to Descartes' rule this equation can never have more than two real roots; when \(\nu\) is positive there will always be two real roots of opposite signs; but when \(\nu\) is negative and inferior to a certain negative limit, \emph{all the roots become imaginary}. When \(\nu\) lies between zero and that limit, two roots of \(\theta\) will be real and both negative. To find that limit we may make \(4\theta^3+12\theta^2=0\), or \(\theta=-3\), which gives \(\nu=81-108=-27\).

(57) When
\[D=0,\quad q=\frac{J^2}{K}=128,\]
that is,
\[\theta^3+4\theta^2-128\theta-768=0,\text{ or }(\theta+8)^2(\theta-12)=0;\]
thus the roots of \(\theta\), when \(D=0\), are \(-8\), \(-8\), \(+12\), and the corresponding values of \(\nu\) are \(2^{11}\), \(2^{11}\), \(27\cdot 2^{10}\).

If now we make \(\theta^4+4\theta^3=2^{11}\), one of the real values of \(\theta\) we know is \(-8\), and the other will be the real root of the cubic equation
\[\theta^3-4\theta^2+32\theta-256=0.\]
When \(\theta=5\), the left-hand side of the equation
\[=125+160-100-256=-71.\]
When \(\theta=6\), the left-hand side of the equation
\[=216+192-144-256=8.\]
Hence the real root lies between 5 and 6, and \(q\) lies between \(\frac{225}{11}\) and \(\frac{360}{12}\). Thus \(q<30\) and \(\frac{D}{J^2}=1-\frac{128}{q}\) is \emph{negative}.

Again, if we take \(\theta^4+4\theta^3=27\cdot 2^{10}\), and take out the root \(\theta=12\), the resulting cubic becomes
\[\theta^3+16\theta^2+192\theta+2304=0,\]
where it will easily be seen the real root lies between \(-12\) and \(-16\).

When \(\theta=-12\),
\[q=\theta^2\frac{\theta+4}{\theta+6}=144\times\frac{8}{6}=192;\]
and when \(\theta=-16\),
\[q=256\times\frac{12}{10}=307\frac{1}{5}.\]
Moreover, when \(q\) is a maximum or minimum, it will readily be found that \(\theta^3\Sic{382}+11\theta+24=0\); so that \(\theta=-3\), or \(\theta=-8\). Hence for the value of \(\theta\) found from the above cubic \(q<192\Sic{383}\) and \(\frac{D}{J^2}=1-\frac{128}{q}\) is \emph{positive}.

\NFolio{S2}{444}(58) When \(J=0\), \(\nu=0\); and when \(L=0\), \(\nu=\infty\).

For these two cases it will be more simple to dispense with the auxiliary variable \(\theta\), and to revert to the original equation between \(J\), \(K\), \(L\).

Accordingly, when \(J=0\), we find \(8LK^3-432L^3=0\). Hence
\[J=0,\text{ or }K^3=54L^2,\text{ that is }\left(\frac{-D}{128}\right)^3=54L^2;\]
thus the complete section of \(G\) made by the coordinate plane \(J\) becomes a straight line, namely the axis of \(D\), and a semicubical parabola whose axis is the negative part of \(D\).

When \(J\) is very nearly zero, \(\nu\) becomes a positive or negative infinitesimal in the equation \(\theta^4+4\theta^3=\nu\).

One real root of this equation is \(\theta=\left(\frac{\nu}{4}\right)^{\frac{1}{3}}\).

The other is \(-4+\delta\), where \([4(-4)^3+12(-4)^2]\delta=\nu\), or
\[\delta=-\frac{\nu}{64}.\]
Now
\[\frac{K^3}{L^2}=\left(\frac{\theta+6}{\theta+4}\right)^3(\theta+4)^2=\frac{(\theta+6)^3}{(\theta+4)}.\]

The first value of \(\theta\) gives \(K^3=54L^2\) to an infinitesimal \emph{près}; the other value gives
\[K^3=-\frac{512}{\nu}L^2,\]
or, to an infinitesimal \emph{près},
\[\left(\frac{D}{128}\right)^3=\frac{512}{\nu}L^2;\]
so that \(D\) passes from \(+\infty\) to \(-\infty\), that is, \(\frac{J^3}{L}\) passes through zero.

\FigLine{\Fig{S2_444}{}}
(59) In the annexed figure\Fn{I shall refer, when I have occasion to do so, to this figure, which contains a synopsis of the whole theory, under the name of the Dial figure.}, the plane of the paper represents the plane of \(D\), that is, the plane for which \(D=0\); \(JO\bar{J}\) is the axis of \(J\), \(OJ\) being the positive and \(O\bar{J}\) the negative direction; \(LO\bar{L}\) is the axis of \(L\), \(OL\) being the positive and \(O\bar{L}\) the negative direction. In order to avoid any appearance of an attempt at a practicably impossible accuracy of drawing, I use straight lines to denote cubical parabolas, and pay no attention whatever to relative magnitudes, but only to the order or progression of magnitudes, using the lines which are drawn in the figure \NFolio{S2}{445}not as \emph{copies} but as \emph{symbols} of the actual curves which are to be mentally imagined.

Thus the line \(JO\bar{J}\) is used to represent the straight line \(L=0\); \(\Lambda'O'\Sic{384}\underline{\Lambda}'\) the cubical parabola \(J^3=27\cdot 2^{10}L\); \(\Lambda O\underline{\Lambda}\) the cubical parabola \(J^3=2^{11}L\); \(\Pi O\underline{\Pi}\) the cubical parabola \(J^3=-27L\)\Fn{It has been shown in the preceding articles that corresponding to the line \(\bar{J}OJ\) and to the line \(\Pi O\underline{\Pi}\), the vertical ordinate \(D\) of the amphigenous surface (\(G=0\)) has only one value, positive for the former, negative for the latter; along the line \(\Lambda'O\underline{\Lambda}'\) two values, one positive the other zero; for the space between \(\Lambda O\underline{\Lambda}\), \(\bar{L}OL\) indefinitely near to the latter two values, one positively infinite, the other negative; and for the space indefinitely near to the same on the opposite of it, two values, one negatively infinite, the other negative. These results are collected and represented symbolically in the Table annexed. \[\begin{array}{ccccc} \bar{J} & \Lambda' & \Lambda & \bar{L} & \Pi\\ & + & 0 & \overbrace{(+\infty)\quad -} & \\ + & & & & -\\ & 0 & - & -\quad (-\infty) & \end{array}\] Thus, corresponding to the upper sheet of \(G\), we have the succession \[\begin{array}{cccccc} + & + & 0 & (+\infty) & - & - \end{array}\] and to the lower sheet \[\begin{array}{cccccc} + & 0 & - & - & (-\infty) & - \end{array}\] the two sheets coming together at a cuspidal edge above \(\bar{J}OJ\) and below \(\Pi O\underline{\Pi}\).\NPar Moreover these are the only positions of the line revolving in the plane of \(D\) corresponding to which a change in the nature of \(D\) can take place, and thus we can without further examination fill up the Table, giving the nature of \(D\) for the intervening spaces, and may thus obtain the Table embodied in the \emph{dial-figure} above, that is, \[\begin{array}{ccccccccc} \bar{J} & & \Lambda' & & \Lambda & & \bar{L} & & \Pi\\ & + & + & + & 0 & + & \overbrace{(+\infty)\quad -} & - & \\ + & & & & & & & & -\\ & + & 0 & - & - & - & -\quad (-\infty) & - & \end{array}\]}.

It will be observed that certain combinations of \emph{plus}, \emph{zero}, \emph{minus}, positive and negative \emph{infinity} are placed along the lines and inside the sectorial spaces. The meaning of these will be sufficiently obvious from what has preceded. They refer to the signs of the two values of \(D\) in the surface \(G\) for each point in the line or sector along or within which they are placed. At every point along the line \(O\bar{J}\), \(\frac{D}{J^2}\) has only one value, and that positive; along \(\Lambda'O\underline{\Lambda}'\), \(\frac{D}{J^2}\) has two values, one positive and the other zero. Along \(\Lambda O\underline{\Lambda}\), \(\frac{D}{J^2}\) has two values, one zero, the other negative. Immediately below \(\bar{L}OL\) two values, one \(+\infty\), the other finite and negative. Immediately above \(\bar{L}OL\) two values, one \(-\infty\), the other finite and negative. Along \(\Pi O\underline{\Pi}\) one value, finite and negative.

Moreover \(D\) has been shown to be never zero, except along \(\Lambda'O\underline{\Lambda}'\), \(\Lambda O\underline{\Lambda}\). Hence it is obvious that \emph{inside} \(\Lambda'O\bar{J}\) and the opposite sector \(D\) has two values, both \emph{plus}; inside the next pair of opposite sectors two values, one \emph{plus}, the \NFolio{S2}{446}other \emph{minus}; inside the next pair of sectors also two values, one \emph{plus}, the other \emph{minus}; inside the next pair of sectors two values both \emph{minus}, and in the pair of sectors left vacant, for which \(\nu<-27\), it has been shown that \(D\) becomes impossible.

(60) Thus it will be seen that the surface \(G\) consists of two opposite portions precisely similar and symmetrical in respect to the axis of \(D\).

\FigLine{\Fig{S2_446}{}}
Let us trace that one of these whose ground-plan is comprised within the sector \(\Pi O\bar{J}\). It will consist of two sheets coming to a cuspidal edge (a common parabola) in the superior part of the plane of \(L\). The upper sheet will touch the plane of \(D\) in \(O\Lambda\)\Fn{For the value of \(D\) for this sheet is zero all along \(O\Lambda\), and positive on either side of it.}, and, remaining above the plane of \(D\), approach continually to the plane of \(J\) as an asymptotic plane. The lower sheet will cut the plane of \(D\) in \(O\Lambda'\), pass under the plane of \(D\), cut the plane of \(J\), progress to a maximum distance from it, and then approach indefinitely to \(J\) as its asymptotic plane. This will become apparent by taking a vertical section of this portion, cutting the lines \(O\bar{L}\), \(O\bar{J}\); for the nature of the flow of the two branches of the section will evidently be as figured here, where \(j\), \(\lambda\), \(\lambda'\), \(l\), \(\pi\) represent the points in which the lines \(O\bar{J}\), \(O\Lambda'\), \(O\Lambda\), \(O\bar{L}\), \(O\Pi\) are cut by the secant plane. [It should be particularly noticed that this figure is only intended to exhibit, under its most general aspect, the nature of the flow of the two branches of the curve; it is drawn in other respects almost at random, and makes no pretension whatever to giving a representation of the actual form of the curve.]

No part of the surface \(G\) lies under or above the sector \(\Pi OJ\), except the axis of \(D\). The cusp \(C\), where the two branches meet, is the intersection of the cutting plane with the parabola \(J=D^2\Sic{385}\) lying in the plane of \(L\), and there will be another cusp at \(t\), the point of maximum recession from the plane of \(J\).

(61) I now proceed to discriminate, by aid of this surface, the facultative from the non-facultative portion of space.

If in the expression for \(G\) as a function of \(J\), \(K\), \(L\) we substitute for \(K\) its value \(-\frac{D}{128}+\frac{J^2}{128}\), we obtain \(G=\frac{J}{(128)^4}D^4+\) terms involving only lower powers \NFolio{S2}{447}of \(D\); so that, calling \(D_1\), \(D_2\) the two real values of \(D\) in the upper and lower sheets of \(G\) respectively corresponding to any point \(J\), \(L\),
\[G=J(D-D_1)(D-D_2)Q,\]
\(Q\) being a quantity essentially positive.

Hence when \(J\) is negative the \emph{facultative} points in any line parallel to \(D\) will be those for which \(D\) lies between \(D_1\), \(D_2\), but when \(J\) is positive, the facultative points must be exterior to the segment \(D_1D_2\); I denote this difference in the figure by placing a colon between the signs in each sector for which \(J\) is positive, indicating thereby that the facultative points lie between \(+\infty\) and \(D_1\), and between \(D_2\) and \(-\infty\); but where no colon is interposed, then it is to be understood that the facultative points lie between \(D_1\) and \(D_2\). Thus, if we turn back for a moment to the section of \(G\) last drawn, the whole of the space included between the two branches and the asymptote is facultative, because up to the asymptote \(J\) is negative, and beyond the asymptote the whole of the space not included between the asymptote and the lower branch is facultative, because beyond the asymptote \(J\) becomes positive. Thus, then, we see that the whole of that portion of the plane which lies on the left-hand side of the entire curve is facultative, and the portion on the right-hand side of the same non-facultative; the curve separating facultative from non-facultative space as a coast-line, indefinitely extended, separates land from water; so that there is, as of course we might have anticipated, no break of continuity in passing through the plane \(J\).

If we take a corresponding section of the opposite portion of space corresponding to the ground-plan \(JL\underline{\Pi}\), it is obvious that precisely the contrary takes place, because the sign of \(J\) is opposite in the opposite sectors; so that what was facultative becomes non-facultative, and \emph{vice versâ}.

(62) It is now clear that the whole of the facultative part of space is divided into three, and only three of the \emph{regions} previously defined. One region will consist of that portion of it which is entirely under the plane of \(D\): the second region will be so much of the upper portion as stands upon the acute sector \(\bar{J}O\Lambda\); and the third of so much of the remainder of this portion as stands on the sector \(\Lambda OJJO\underline{\Pi}\)\Fn{It will be borne in mind that the whole of the infinite prism, both above and below, standing on \(\Pi OJ\) belongs to \emph{facultative} space: the prism standing on the opposite sector \(\bar{J}O\bar{\Pi}\Sic{386}\), or, to speak more strictly, on the \emph{inside} of this last-named sector, is wholly unfacultative. The facultative line \(D\) which passes through \(O\) is completely isolated from the facultative portion which stands over \(\Lambda O\bar{J}\), except at the point \(O\) (which we are forbidden to pass through if we would remain in the same region), and is of course a rectilinear edge to the facultative prism above referred to.}. Again, as regards the second region, the line \(O\Lambda'\) is quite inoperative against its unity, because we have vertical ordinates above \(O\Lambda'\) through which free communication can take place between the blocks over \(J\Sic{387}O\Lambda'\) and \(\Lambda'O\Lambda\); but when we come \NFolio{S2}{448}to \(O\Lambda\), where \(G\) touches the plane of \(D\), there we have an effective line of demarcation between the adjoining blocks \emph{above} the plane of \(D\); for it is impossible to pass from one into the other without going under \(D\) and coming up again through that plane, or else descending to the line \(O\Lambda\) and so meeting the plane of \(D\)\Fn{Two superior regions we know \emph{à priori} must exist to correspond respectively to the two cases of five and of one real root. Moreover we know \emph{à priori} that two regions can only meet on the plane of \(D\), and an inspection of the \emph{dial-figure} shows that only \(O\Lambda\) can be such line. Thus without completely making out the geometry of the question as regards the remarkable line (\(J=0\), \(L=0\)) (the axis of \(D\)) which lies on the surface \(G\), we may feel assured that the upper part of this line (which is easily found to belong to the 1-real-root region) cannot have any point except the origin in common with the 5-real-roots region, since otherwise these two regions would communicate along this line and merge into one. When it is considered that \(G\) is a surface of the ninth order in \(J\), \(D\), \(L\), it will not appear surprising that some difficulty arises in forming a mental conception of certain of its local properties; on the contrary, the subject of wonder rather is that enough can be ascertained about it in a very brief compass to shed all the needful light upon the analytical problem which it illustrates.}.

(63) It remains only to fix the characters of the several regions; but this requires no calculation to effect, for we know that when \(D\) is negative there is one and only one pair of imaginary roots. This disposes of the first of the regions above enumerated. Again, we know that when \(L\) is positive so that the reduced form is the superlinear equation \(ru^5+sv^5+tw^5=0\), \(u\), \(v\), \(w\) being \emph{real} functions, \(D\) being also positive, there must be four imaginary roots, as follows from the theory of the second section. Hence the third region has for its character two pairs of imaginary roots; and consequently the only remaining region, the second described, must correspond to the case of no imaginary roots, since otherwise we should be absurdly assuming the impossibility in any case of a quintic equation having all its roots real.

(64) It may, however, be an additional satisfaction to see how the change of character comes to pass at the critical line \(O\Lambda\) from one to five real roots.

Along the line \(O\Lambda\) [with \(G=0\)] we have found that, calling the reduced form
\[\begin{gathered} ru_1^5+sv_1^5+tw^5,\\ r=s,\quad \frac{\tau}{\rho}=\frac{rs}{st}=\frac{r}{t}=\theta+4=-4. \end{gathered}\]
Hence the equation becomes
\[4u_1^5+4v_1^5+(u_1+v_1)^5=0,\]
\(u_1\), \(v_1\) being of the form \(\frac{-u+iv}{2}\), \(\frac{-u-iv}{2}\), because \(L\) is negative.

Hence, beside \(u_1+v_1=0\),
\[4(u_1^4-u_1^3v_1+u_1^2v_1^2-u_1v_1^3+v_1^4)+(u_1+v_1)^4=0,\]
that is
\[5u_1^4+10u_1^2v_1^2+5v_1^4=0,\]
that is
\[(u_1^2+v_1^2)^2=0;\] \NFolio{S2}{449}so that there are two pairs of equal roots of \(\frac{u_1}{v_1}\), namely \(\pm i\); to these values of \(\frac{u_1}{v_1}\) correspond
\[\frac{u-iv}{u+iv}=i,\quad \frac{u-iv}{u+iv}=-i.\]

Hence
\[(1-i)u=(i-1)v,\text{ or }(1+i)u=(i+1)v;\]
so that the two pairs of equal roots of \(u/v\) are \(\pm 1\), the outstanding root corresponding to \(u_1+v_1=0\) being \(u/v=0\).

Now, \emph{still keeping upon the surface \(G\)}, which we know is facultative, let \(\theta\) become \(-8+4\epsilon\), where \(\epsilon\) is an infinitesimal, then
\[\delta\left(\frac{J^3}{L}\right)=\delta\nu=(4\theta^3+12\theta^2)\delta\theta=-5120\epsilon;\]
also the supposed equation becomes
\[(4-4\epsilon)(u_1^5+v_1^5)+(u_1+v_1)^5=0,\]
or
\[(iv-u)^5-(iv+u)^5-8(1+\epsilon)u^5=0;\]
or, calling \(v/u=\rho\),
\[(i\rho-1)^5-(i\rho+1)^5-8(1+\epsilon)=0.\]
Let \(\rho=\pm 1+\sigma\), where \(\sigma\) is an infinitesimal. Hence
\[[-10(\pm i-1)^3+10(\pm i+1)^3]\sigma^2-8\epsilon=0,\]
or
\[20(-3+1)\sigma^2-8\epsilon=0,\]
or
\[\sigma^2=\frac{-\epsilon}{5}=+\frac{1}{25600}\delta\left(\frac{J^3}{L}\right).\]
Hence calling \(\sigma_1\), \(\sigma_2\) the two values of \(\sigma\), the four roots that at \(O\Lambda\) were \(1\), \(1\), \(-1\), \(-1\) become \(1+\sigma_1\), \(1+\sigma_2\), \(-1+\sigma_1\), \(-1+\sigma_2\), when \(J^3/L\) becomes varied by \(\delta(J^3/L)\), and consequently become all real if \(J^3/L\) is increased, and all imaginary if \(J^3/L\) is decreased, that is, become real or imaginary according as the line \(O\Lambda\) sways towards or away from \(O\bar{J}\), conformably with what has been shown on other grounds.

It will be noticed that in the line \(O\Lambda\) produced in the opposite direction, that is, along the line \(O\underline{\Lambda}\), \(L\) being positive, the reduced form is
\[4(u^5+v^5)+(u+v)^5=0,\]
and the roots of \(\frac{u}{v}\) become \(\frac{u}{v}=-1\), \(\frac{u}{v}=\pm i\), \(\frac{u}{v}=\pm i\); so that, according to the canon laid down at the commencement of this discussion (see foot-note \({}^{(46)}\)), no change in the character of the roots can possibly take place along \(O\Lambda\Sic{388}\), and accordingly we have seen that this curved line does not correspond to any demarcation of regions.

(65) It is easy to express the conditions to be satisfied by the coordinates \NFolio{S2}{450}of a point according as it lies in one or another of the three regions which have now been mapped out, and it is clear that we have the following rule:

When \(D\) is negative the equation has two imaginary roots.

When \(D\) is positive the equation has \emph{no} imaginary roots, provided the two criteria \(J\) and \(2^{11}L-J^3\) are both negative\Fn{Observe that this implies \(L\) also being negative; so that \(2^{11}-\frac{J^3}{L}\) is positive and \(\frac{J^3}{L}<2^{11}\).}; but if either of these is zero or positive, there are two pairs of imaginary roots\Fn{(\emph{a}) Observe that in general when \(2^{11}L-J^3\) is zero there are no facultative points above the plane of \(D\), but when \(J\) and \(2^{11}L-J^3\), and consequently \(L\) and \(J\) are both simultaneously zero, a facultative right line springs into existence, namely, the axis of \(D\) extending both above and below the plane of \(D\). The reduced form of equation (as previously demonstrated) corresponding to this singular line is \(u^5\pm uv^4=0\).\NPar (\emph{b}) It may further be noticed that on each side of the line \(O\underline{\Lambda}\) the limits of \(D\) are between positive infinity and a positive quantity, and between negative infinity and a negative quantity; so that as we pass from \(O\underline{\Lambda}\) to either side of it no facultative point can be found lying in the plane of \(D\), showing that we cannot pass by a real infinitesimal variation of coefficients from an equation with two pairs of equal imaginary roots to an equation with a single pair of equal roots, as is apparent also on purely analytical grounds.}.

The duodecimal criterion-invariant, \(2^{11}L-J^3\), and the invariants of the like order, \(27\cdot 2^{10}L-J^3\), \(-27L-J^3\), I shall henceforth call \(\Lambda\), \(\Lambda'\), \(\Pi\) respectively. It has been shown just above that the three invariants \(J\), \(D\), \(\Lambda\) of the 4th, 8th, and 12th orders respectively are sufficient for ascertaining the character of the roots of the quintic to which they appertain.

(66) The assertion that the \emph{whole} of facultative space is divisible into three regions, in strictness requires a slight modification. It is obvious that the plane of \(D\) itself cannot be said to belong to any of the regions; and in order to make our theory quite complete, so as to furnish criteria applicable to equations having equal roots, and to enable us to distinguish between the case of the unequal roots being all three real, or two imaginary and one real, we must examine what takes place in this plane, and under what circumstances a passage from one point of it to another will or may be accompanied with a change of character in the roots.

If the roots of \(f(x)=0\) are supposed to be \(a\), \(a\), \(c\), \(d\), \(e\), where \(c\), \(d\), \(e\) are unequal, on varying the constants of \(f(x)\) in such a manner that the variation of the discriminant \(D\) is zero, the two equal roots \(a\), \(a\) will remain equal. Now \emph{in general} we have \(\delta f(a)+\frac{1}{2}f''(a)da^2=0\); if this, under the particular supposition made, continued to obtain, \(da\) would have two distinct values, and the two equal roots would cease to continue to be equal, contrary to hypothesis. Hence we see that \(D=0\), \(\delta D=0\) necessarily implies \(\delta f(a)=0\)\Fn{(\emph{a}) This is a somewhat curious theorem (whether new or otherwise I know not) thus incidentally established in the text, namely, that if \(D(f)\) represent the discriminant of \(f\), and if \(D(f)=0\) and \(\delta D(f)=0\), then when \(f=0\) we must have \(\delta(f)=0\). The very simplest example that can be chosen will serve to illustrate this proposition. Let \[f=ax^2+2bxy+cy^2.\] Suppose \[D(f)=ac-b^2=0,\] and also \[\delta D(f)=a\delta c+c\delta a-2b\delta b=0,\] we have \[\delta(f)=x^2\delta a+2xy\delta b+y^2\delta c.\]\NPar Now if \(f=0\) we may write \(x=b\), \(y=-a\), and \(\delta f\) becomes \[\begin{aligned} &b^2\delta a-2ab\delta b+a^2\delta c\\ &=b^2\delta a-2ab\delta b+2ab\delta b-ac\delta a\\ &=(b^2-ac)\delta a=0, \end{aligned}\] according to the theorem.\NPar If we make \(f=(x, 1)^n\), \(D\) we know becomes a syzygetic function of \(f\) and \(f'\) or \(df/dx\).\NPar Hence since \(\delta D\) vanishes when \(f(x)=0\), \(D=0\), and \(\delta f(x)=0\), we learn that \(\delta(D)\) is a syzygetic function of \((f, f', \delta f)\).\NPar The theorem thus stated easily admits of extension to the higher variations of \(D\), and so extended takes, I believe, the following form: \[\delta^i(D)=\text{a syzygetic function of }(f, f', f'', \ldots f^i, \delta f).\]\NPar (\emph{b}) Professor Cayley has since informed me that the theorem in \(({}^{55})\) (\emph{a}), about whose originality I was in doubt, will be found in Schläfli's \emph{De Eliminatione}. This is not the first unconscious plagiarism I have been guilty of towards this eminent man, whose friendship I am proud to claim. A much more glaring case occurs in a note by me in the \emph{Comptes Rendus}, on the twenty-seven straight lines of cubic surfaces, where I believe I have followed (like one walking in his sleep), down to the very nomenclature and notation, the substance of a portion of a paper inserted by Schläfli in the \emph{Mathematical Journal}, which bears my name as one of the editors upon its face!}, \NFolio{S2}{451}and consequently \(\delta f(a+da)\) is no longer \(\delta f(a)\), but \(\delta f'(a)da\); so that we obtain \(da=0\), or \(da=-\frac{2\delta f'(a)}{f''(a)}\), and no change of character in the five roots results. If, however, the original roots are \(a\), \(a\), \(c\), \(c\), \(e\), then, as shown in the general case, \(\delta c\) will have two distinct values, which will be both real or both imaginary. Accordingly we see that in the plane of \(D\) no change can possibly take place except in crossing the line which corresponds to a family of \emph{two pairs} of equal roots.

(67) It has already been pointed out, in a foot-note, that we cannot pass facultatively from \(O\Lambda\Sic{389}\) to either side of this curve line. Hence the separation of the plane of \(D\) into subregions can only take place along the line \(O\Lambda\), and it remains but to ascertain the character of the points on either side of this line, which we know, therefore, \emph{à priori}, must possess opposite characters, since otherwise we should be admitting the absurd proposition of its being impossible to construct an equation of the fifth degree having two equal roots without the remaining three being always of \emph{one character}, either all real or all not real. Let us, then, ascertain the character of the points in \(OJ\) for which \(D=0\), \(L=0\), and \(J\) is positive\Fn{We could not take \(J\) negative, for the facultative points of \(D\) in \(\bar{J}\) are two positive quantities. See dial figure.}.

\NFolio{S2}{452}Since \(L=0\), the reduced form is \(u^5+5euv^4+v^5\).

This equation, by Descartes's rule, must contain imaginary roots. Hence in the sector \(\Lambda O\bar{J}\) the roots are all real, and in the remainder of the facultative portion of the plane (from which it may be noticed the sector \(\underline{\Lambda}O\bar{J}\) is excluded) two of the roots are imaginary.

Along \(O\Lambda\) itself there are, as already observed, two pairs of real equal roots, and along \(O\underline{\Lambda}\) two pairs of imaginary equal roots. Thus, finally, we have the \emph{complete rule}.
\[\begin{array}{lll} \text{If }D\text{ is negative,} & \text{2 roots imaginary.} & \\ \text{If }D\text{ is positive.} & & \\ \quad\text{When }J, \Lambda\text{ are both negative,} & \text{0 roots imaginary.} & \\ \quad\text{„ }J, \Lambda\text{ are \emph{not} both negative,} & \text{4 roots imaginary.} & \\ \text{If }D\text{ is zero.} & & \\ \quad\begin{array}{l} \text{When }J, \Lambda\text{ are both negative,}\\ \text{„ }J, \Lambda\text{ are \emph{not} both negative,} \end{array} & \left.\begin{array}{l} \text{0 roots imaginary}\\ \text{2 roots imaginary} \end{array}\right\} & \text{1 pair of equal roots.}\\ \quad\begin{array}{l} \text{„ }J\text{ is negative, }\Lambda\text{ zero,}\\ \text{„ }J\text{ is positive, }\Lambda\text{ zero,} \end{array} & \left.\begin{array}{l} \text{0 roots imaginary}\\ \text{4 roots imaginary} \end{array}\right\} & \text{2 pairs of equal roots.}\\ \quad\text{„ }J\text{ is zero, }\Lambda\text{ zero,} & & \text{3 equal roots}\FnM{en232}. \end{array}\]\FnT{en232}{When \(D=0\), \(\Lambda=0\), there are two pairs of equal roots. If \(J\) is negative these pairs are both real. If \(J\) is positive they are both imaginary. When \(J\) is zero there are no longer two pairs, but a single triad of equal roots. This perfectly explains what at first sight has the air of a paradox, namely, that the discrimination between the two kinds of double equality of an apparently equal order of generality that may subsist between the roots of an equation, depends on the fulfilment or failure of an algebraical equality. The fact is, as shown above, that there are not, as commonly supposed, two, but three kinds of double equality, according as there are two pairs of real, two pairs of imaginary, or one triad of equal roots; and the last is a sort of transition case between the other two.}

Thus we see our space referred to an arbitrary origin, and with the invariants \(J\), \(D\), \(\Lambda\) for the coordinates, has been first divided into facultative and non-facultative space. The former has then been resolved prismatically into two regions above and one below the plane of \(D\). The plane of \(D\) itself, or the facultative part of it, into two planar regions on opposite sides of the line \(\Lambda O\underline{\Lambda}\); and again this line into two linear regions on either side of the origin \(O\), which last corresponds to the case of three equal roots, and constitutes a region or microcosm in itself.

(68) It may as well be noticed here that the ambiguity of character in the points representing the different families of biquadratic forms when \(t\) and \(D\) are taken as the coordinates (and the same would be true if \(s\) and \(D\) were \NFolio{S2}{453}employed), which prevails when these points lie above the line \(D=0\), equally obtains along this line itself. For the reduced form, when \(D=0\), is
\[ax^4+4bx^3y+6cx^2y^2.\]
In that case, calling the determinant of transformation \(\mu\), we have
\[s=3\mu^{12}c^2, \quad D=-\mu^{24}c^3\Sic{390};\]
and thus, whatever \(s\) and \(D\Sic{391}\) may be, the character of the unequal roots is left undecided.

It may also be noticed that the blending of characters at the \emph{origin} for the quintic form is not precisely of the same nature as that for the points above the line \(D\) in the biquadratic form; for at these points it is the cases of 4 and 0 imaginaries which become undistinguishable invariantively; whereas at the origin for quintics the reduced form becomes \(ax^5+5bx^4y+10\Sic{392}x^3y^2\), and the characters left undistinguished are those of 4 and of 2 imaginary roots---unless, indeed, we consider equal real roots as belonging indifferently to the class of real and imaginary; on which supposition all the three genders (so to say), masculine, feminine and neuter, become blended together at that point. But if we consider equal real roots as exclusively of the real class, then the \emph{origin} for quartics ceases to be epicene; for when there are three equal roots all of them must be real. Thus the origin in quintics is the only epicene point, and in quartics the only non-epicene point---understanding by epicene the blending of the masculine (4 \emph{imaginary roots}) and feminine (\emph{no imaginary roots}) characters.

(69) We may draw some further important inferences from an inspection of the “dial figure,” or the section of facultative space which follows it.

Within the prism \(\bar{J}O\Lambda'\)\Fn{By which I mean within the facultative prism of which \(\bar{J}O\Lambda'\) is the section made by the plane of \(D\).} it will be observed \(D\) is always positive\Fn{The vertical section of facultative space in this supposition (see figure) is the area \(\lambda C\lambda'\), which lies wholly \emph{above} the plane of \(D\).}. Hence, when \(J\) is negative and \(\Lambda'\) is negative, all the roots \emph{must} be real, and the necessity for using the criterion \(D\) is done away with.

Again, when \(J\) and \(L\) are both negative, \(D\) is always negative, so that just two of the roots must be imaginary; and in this case also it becomes unnecessary to apply the criterion \(D\).

Again, since there is no facultative prism corresponding to \(\underline{\Pi}OJ\Sic{393}\), the combination of \(L\) and \(D\), both negative, can never occur unless \(\underline{\Pi}\) is negative.

When \(L\) is negative, but \(J\) not negative, there may be two or four imaginary roots, according to the sign of \(D\); but all the roots cannot be real.

\NFolio{S2}{454}(70) M. Hermite's rule is as follows. For remarks on the relation between his \(\Delta\), \(J_2\), \(J_3\) and the \(J\), \(K\), \(L\) of this paper, see footnote \({}^{(36)}\). \(D\) is still the discriminant.

If \(D\) is negative (of course) two roots are imaginary.

If \(D\) is positive.

When \(\Delta\) is negative, \(25\Delta^3-3.2^{10}J_3\) negative and \(J_3\) positive, no roots are imaginary.

\(\Delta\) is negative, \(25\Delta^3-3.2^{10}J_3\) positive, \(25\Delta^3-2^{11}J_3\) negative, no roots are imaginary.

\(\Delta\) is positive, \(25\Delta^3-3.2^{10}J_3\) positive, \(25\Delta^3-2^{11}J_3\) negative, four roots are imaginary.

\(\Delta\) is negative, \(25\Delta^3-3.2^{10}J_3\) positive, \(25\Delta^3-2^{11}J_3\) positive, four roots are imaginary\Fn{(\(a\)) The last four conditions ought to tally (and be in effect coextensive) with the two given by me for the case of \(D\) positive. The third of them, namely, the case of \(D\) positive \(\Delta\) positive, I have already noticed, as inferences from the dial figure; for M. Hermite's \(\Delta\), if not identical with my \(J\), is at all events a positive multiple of it. I do not see how the case of \(\Delta\) negative, \(25\Delta^3-3.2^{10}J_3\) negative with \(D\) positive, is met by this system of criteria, since \(J_3\), as well as \(\Delta\), may be negative consistently with the second condition. I have not been able to ascertain whether in the memoir such a combination is shown to be impossible. M. Hermite admits, and indeed has been always aware of, the existence of a \emph{lacuna} in the conditions above stated, which, I understand from him, it is his intention at some future time to fill up, and thus to complete his original solution. In the meanwhile he has been led to study the question from a different point of view, and has succeeded in obtaining a new set of criteria adequate to a complete solution of the question without calling in the aid of the principle of continuity. In this new system my \(\Lambda\) criterion is replaced by an invariant of the twenty-fourth degree, which is of course an objection as far as it goes, but in no wise diminishes the extraordinary interest that attaches to this altered mode of approaching the question, which bears to his original method and my own the same relation as the proof of Sturm's theorem by the law of inertia for quadratic forms bears to that given by Sturm himself. \NPar (\(b\)) It is apparent from the fact that when \(D=0\), \(G\) (M. Hermite's \(I^2\)) becomes \[(25\Delta^3-3.2^{10}J_3)(25\Delta^3-2^{11}J_3)^2\] (\emph{Camb. and Dub. Journal}, vol. \textsc{ix}. p. 206), that the factors of this product are respectively of the form \(a\Lambda'+bJD\), \(c\Lambda+eJD\), \(a\), \(b\), \(c\), \(e\) being certain numerical quantities. This gives rise to a singular reflection, \emph{to wit}, that my own criteria for the case of \(D\) positive may be varied by the addition of a term \(\lambda DJ\) to \(\Lambda\) (\(\lambda\) being a numerical coefficient), provided \(\lambda\) lies within certain limits, the form of the criteria in all other respects remaining unchanged. This proposition, fraught with the most important consequences, and not unlikely to lead to an entire revolution in the mode of attacking the general problem of criteria, I proceed to establish in the text.}.

(71) What is the effect of the condition “\(\Lambda\) \emph{positive} or \emph{negative},” as the case may be? or rather, how does this condition arise? The ground of it is simply this, that \(\Lambda=0\) represents a cylindrical surface passing through the curve \(O\Lambda\) (see dial figure), which curve is the \emph{edge} of separation between two regions of opposite characters above the plane of \(D\); the cylinder in question cuts the facultative portion of space below the plane of \(D\), but above this plane (except along the vertical line \(J=0\), \(L=0\), that is, the axis of \(D\)) \NFolio{S2}{455}it passes exclusively through non-facultative space, never again cutting or meeting the surface \(G\) (the facultative boundary). Now it is clear that any surface whatever which passes through \(O\Lambda\) and never meets the surface \(G\) above the plane \(D=0\), except along the axis of \(D\) (that is, the line \(J=0\), \(L=0\)), may be substituted for \(\Lambda\)\Fn{The surface to be employed will be \(\Lambda-\rho JD\), which call \(M\). \(\Lambda\) and \(M\) (or at least their upper portions above the plane of \(D\)) may then be regarded as the two sides of a sack, of infinite dimensions, open at the top, and seamed together at the bottom, along the curved line \(D=0\), \(\Lambda=0\), and in the vertical direction along the straight line \(J=0\), \(L=0\). The surface \(\Lambda\) serving as a screen of separation between the two upper regions, it is clear that \(M\) will serve equally well as such screen, provided no superior facultative points lie in the interior of the sack.} and will serve equally well with \(\Lambda\) to distinguish between the masculine and feminine regions of space. \(\Lambda-\rho JD\) will fulfil the condition of passing through the line \(O\Lambda\), whose equation is \(\Lambda=0\), \(D=0\), and obviously is the only invariant not exceeding the twelfth order capable of so doing; it only remains to ascertain within what limits the numerical coefficient \(\rho\) must be taken so as to fulfil the condition that the combined equations \(\Lambda-\rho JD=0\), \(G=0\) shall be incapable of being satisfied by any positive value of \(D\).

(72) Substituting for \(\Lambda\) and \(D\) their values, the equation to be combined with \(G=0\) becomes
\[J^3-2^{11}L+\rho J(J^2-128K)=0.\]

Returning to the notation of Art. (55), and dividing by \(JK\), this equation, when \(G=0\), becomes
\[q-2^{11}\frac{q}{\nu}+\rho(q-128)=0,\]
or
\[(1+\rho)q\nu-2^{11}q=128\rho\nu,\]
which, substituting for \(q\), \(\nu\) in terms of \(\theta\), gives
\[\frac{(1+\rho)\theta^5(\theta+4)^2}{\theta+6}=2^{11}\frac{\theta^3+4\theta^2}{\theta+6}-128\rho\theta^3(\theta+4),\]
or
\[(\theta+4)\theta^2(\theta+8)[(\theta^3-4\theta^2+32\theta-256)+(\theta^3-4\theta^2-96\theta)\rho]=0.\]

When \(\theta+8=0\), \(D=0\), see Art. (57); neglecting, then, this factor, the condition to be satisfied is that when from the equation
\[(\theta+4)\theta^2[(\theta^3-4\theta^2+32\theta-256)+(\theta^3-4\theta^2-96\theta)\rho]=0\]
a value of \(\theta\) has been deduced, the value of \(D\) corresponding thereto shall not be a positive finite quantity.

(73) Now
\[\frac{D}{J^2}=1-\frac{128(\theta+6)}{\theta^2(\theta+4)}=\frac{\theta^3+4\theta^2-128(\theta+6)}{\theta^2(\theta+4)}=\frac{(\theta+8)^2(\theta-12)}{\theta^2(\theta+4)}.\]

If \(\theta=0\), or \(\theta+4=0\), since \(D\) cannot be infinite, we have \(J=0\), so that \(\Lambda-\rho JD\) becomes identical with the original criterion \(\Lambda\). Hence the factor \NFolio{S2}{456}\((\theta+4)\theta^2\) in the quantity just above equated to zero may be neglected, and the condition to be fulfilled by \(\rho\) is that if \(\theta\) be any root of the equation
\[\frac{-\theta^3+4\theta^2-32\theta+256}{\theta^3-4\theta^2-96\theta}=\rho,\]
\(\theta\) shall be between \(-4\) and 12; this equation on making \(\theta=-4\phi\), so that \(1>\phi>-3\), becomes
\[-\rho=\frac{\phi^3+\phi^2+2\phi+4}{\phi^3+\phi^2-6\phi},\]
or, writing \(\sigma=\frac{-1-\rho}{4}\),
\[\sigma=\frac{2\phi+1}{\phi^3+\phi^2-6\phi}=\frac{2\phi+1}{(\phi-2)\phi(\phi+3)}.\]

(74) We wish to ascertain what values of \(\sigma\) will be incompatible with the violation of the limits just assigned to \(\phi\), and accordingly we must inquire what is the range of values assumed by \(\sigma\) when \(\phi>1\) or \(\phi<-3\); any values of \(\sigma\) \emph{not} included within this range will be admissible for the purpose in view.

When \(\phi<-3\), \(\sigma\) is always positive, and proceeds continuously from \(\infty\) to 0 as \(\phi\) passes from \(-3-\epsilon\) (\(\epsilon\) being infinitesimal) to \(-\infty\). Consequently \(\sigma\) must not be allowed to have any positive value. When \(\phi=\infty\), \(\sigma=0\), and when \(\phi=1\), \(\sigma=-\frac{3}{4}\).

Hence, if no minimum value of \(\sigma\) (that is, no maximum value of \(-\sigma\)) occurs between \(\phi=1\), \(\phi=\infty\), \(\sigma\) may have any value between 0 and \(-\frac{3}{4}\); but if such a minimum value, \(-M\), where \(M>\frac{3}{4}\), should exist, the admissible values of \(\sigma\) would become more enlarged, and might be taken between 0 and \(-M\).

Making then \(\delta\sigma=0\), we have
\[\frac{2}{2\phi+1}=\frac{3\phi^2+2\phi-6}{\phi^3+\phi^2-6\phi},\]
or
\[4\phi^3+5\phi^2+2\phi-6=0;\]
which, substituting \(1+\psi\) for \(\phi\), becomes
\[4\psi^3+17\psi^2+24\psi+5=0;\]
so that there can be no real root of the equation in \(\phi\) greater than unity.

Hence the admissible values of \(\sigma\) are defined by the inequalities
\[0>\sigma>-\frac{3}{4},\]
that is,
\[0>-\frac{1+\rho}{4}>-\frac{3}{4}, \quad \text{ or } 0>-(1+\rho)>-3, \quad \text{ or } 2>\rho>-1.\]

(75) We have thus obtained the complete solution of the problem of assigning invariantive criteria, such that their signs (positive, negative, or zero) shall serve to fix the nature of the roots. These criteria we now see are
\[J, D, \Lambda+\mu JD,\] \NFolio{S2}{457}where \(\mu\) (the negative, it must be noticed, of \(\rho\)) is any numerical quantity intermediate between 1 and \(-2\)\Fn{Strictly it has only been proved that the surface \(\Lambda+\mu JD\), which passes through the line \(\Lambda\), \(D\), contains no superior facultative points except those comprised in the line \(L=0\), \(J=0\). It is, I think, not difficult to see from this, that, if in the “\emph{sack}” formed between \(\Lambda\) and \(\Lambda+\mu JD\) any such points were contained, \(L=0\), \(J=0\), that is the axis of \(D\) would be a double or multiple line on the surface \(G\), which is easily disproved by examining the algebraical form of \(G\) in Art. 41, where \(K\) represents \(\frac{-D+J^2}{128}\); any obscurity, however, which may be supposed to cling to this view is immaterial, as a demonstration capable of being followed \emph{in plano} and leaving nothing to be desired in point of perspicuity, will be found in the Note appended to this Part.}.

(76) This important modification of the original criteria \(J\), \(D\), \(\Lambda\) I proceed to apply to the problem of obtaining the \emph{simplest} and \emph{most symmetrical} expression for the criteria in terms of the roots of the equation. Let \(a\), \(b\), \(c\), \(d\), \(e\) be the roots, and write
\[Z=\Sigma\{(a-b)^2(a-c)^2(b-c)^2(a-d)^4(a-e)^4(b-d)^4(b-e)^4(c-d)^4(c-e)^4\},\]
or say
\[Z=\Sigma\left\{\zeta(a, b, c)\left(\begin{matrix} a & & b & & c \\ & d & & e & \end{matrix}\right)\right\}\FnM{en233}.\]\FnT{en233}{Agreeable to the meaning assigned to \(\zeta\) and to a couple of rows of letters in my memoir on Syzygetic Relations in the \emph{Philosophical Transactions}.}
Then, since each letter occurs the same number of times (12) in each term, \(Z\) will be an invariant.

(77) Again, suppose any two roots to become equal, say that \(e\) becomes \(d\), then \(Z\) reduces to the single term \(\zeta(a, b, c)\left(\begin{matrix} a & & b & & c \\ & d & & d & \end{matrix}\right)\); for any such factor as \(\zeta(a, b, d)\) will be accompanied with the factor \(\left(\begin{matrix} a & & b & & d \\ & c & & d & \end{matrix}\right)\) which vanishes.

If, further, we suppose any two of the letters \(a\), \(b\), \(c\) to become equal, then \(Z\) disappears entirely, since on that supposition \(\zeta(a, b, c)\) vanishes. Hence \(Z\) is an invariant of the twelfth order, possessing the property of vanishing when the equation to which it belongs has two pairs of equal roots. Hence \(Z\) is of the form \(p\Lambda+qJD\), and it becomes of importance to ascertain the value of the ratio \(\frac{q}{p}\).

To do this let us suppose \(e=0\), \(a=-b\), \(c=-d\).

The ten terms in \(Z\) correspond to the following ten partitions:---
\[\begin{array}{cccc} (1) & (2) & (3) & (4) \\ abc & abd & acd & bcd \\ de & ce & be & ae \\ & (5) & (6) & \\ & abe & cde & \\ & cd & ab & \\ (7) & (8) & (9) & (10) \\ ace & bde & ade & bce \\ bd & ac & bc & ad \end{array}\]

\NFolio{S2}{458}(78) The corresponding values of the terms will be
\[\begin{gathered} 4a^2(a^2-c^2)^2 16a^8c^8(a^2-c^2)^4; \quad 4a^2(a^2-c^2)^2 16a^8c^8(a^2-c^2)^4; \\ 4c^2(a^2-c^2)^2 16a^8c^8(a^2-c^2)^4; \quad 4c^2(a^2-c^2)^2 16a^8c^8(a^2-c^2)^4; \\ 4a^6c^8(a^2-c^2)^8; \quad 4c^6a^8(a^2-c^2)^8; \quad (a-c)^2 256a^{10}c^{10}(a+c)^8; \quad (a-c)^2 256a^{10}c^{10}(a+c)^8; \\ (a+c)^2 256a^{10}c^{10}(a-c)^8; \quad (a+c)^2 256a^{10}c^{10}(a-c)^8. \end{gathered}\]

Collecting and simplifying these terms, and observing that
\[\begin{aligned} (a-c)^2(a+c)^8+(a+c)^2(a-c)^8&=(a^2-c^2)^2[(a+c)^6+(a-c)^6] \\ &=4\Sic{394}(a^2-c^2)^2(a^2+c^2)(a^4+14a^2c^2+c^4), \end{aligned}\]
we find
\[\begin{aligned} Z=128(a^2+c^2)a^8c^8(a^2-c^2)^6&+4(a^2+c^2)a^6c^6(a^2-c^2)^8 \\ &+1024(a^2+c^2)(a^4+14a^2c^2+c^4)(a^2-c^2)^2a^{10}c^{10}. \end{aligned}\]
Let \((a^2-c^2)^2=p\), \(a^2c^2=q\), and let \(Z_1=\frac{Z}{(a^2+c^2)q^3}\). Then
\[\begin{aligned} Z_1&=16384pq^3+1024p^2q^2+128p^3q+4p^4 \\ &=2^{14}pq^3+2^{10}p^2q^2+2^7p^3q+2^2p^4. \end{aligned}\]

(79) We must now calculate \(J\), \(D\), \(L\):
\[\begin{aligned} D&=\frac{1}{5^5}\zeta(a, -a, c, -c, 0) \\ &=\frac{1}{5^5}4a^6c^6(a^2-c^2)^4; \end{aligned}\]
or writing
\[D_1=\frac{D}{q^3},\]
\[D_1=\frac{4}{5^5}p^2.\]
Again, for \(J\). The form to which it belongs is
\[x^5-(a^2+c^2)x^3y^2+a^2c^2xy^4,\]
or
\[(1, 0, -\frac{a^2+c^2}{10}, 0, \frac{a^2c^2}{5}, 0)(x, y)^5;\]
so that the coefficients of the biquadratic Emanant are
\[x; \quad -\frac{a^2+c^2}{10}y; \quad -\frac{a^2+c^2}{10}x; \quad \frac{a^2c^2}{5}y; \quad \frac{a^2c^2}{5}x.\]
Hence the quadratic covariant becomes
\[\begin{aligned} &\frac{a^2c^2}{5}x^2+\frac{2}{25}(a^2+c^2)a^2c^2y^2+\frac{3}{100}(a^2+c^2)^2x^2 \\ &=\frac{20a^2c^2+3(a^2+c^2)^2}{100}x^2+\frac{2}{25}(a^2+c^2)(a^2c^2)y^2. \end{aligned}\] \NFolio{S2}{459}Hence, by definition, \(J\) (which \(=-4\times\) Discriminant of the Quadratic Covariant)
\[=-\frac{4}{1250}(a^2c^2)(a^2+c^2)[3(a^2-c^2)^2+32a^2c^2];\]
and making
\[J_1=\frac{J}{(a^2+c^2)q},\]
\[J_1=-\frac{6}{625}p-\frac{64}{625}q=-\frac{6}{5^4}p-\frac{2^8}{5^5}\Sic{395}q.\]

Finally, to calculate \(L\). The canonizant of the form,
\[\begin{vmatrix} 1 & 0 & A & 0 \\ 0 & A & 0 & B \\ A & 0 & B & 0 \\ y^3; & -xy^2; & x^2y; & -x^3 \end{vmatrix},\]
is
\[(A^3-AB)x^3+(B^2-A^2B)xy^2,\]
of which the discriminant is
\[-4\frac{AB^3}{27}(A^2-B)^4,\]
where
\[A=-\frac{a^2+c^2}{10}, \quad B=\frac{a^2c^2}{5}.\]
Hence, by definition,
\[L=AB^3(A^2-B)^4=-\frac{1}{125.10^9}(a^2+b^2)(a^6b^6)[(a^2-b^2)^2-16a^2b^2]\Sic{396};\]
and making
\[L_1=-\frac{L}{(a^2+c^2)q^3},\]
\[L_1=\frac{1}{125.10^9}(p-16q)^4=-\frac{1}{5^{12}.2^7}\Sic{397}(p^2\Sic{398}-16q)^4.\]

(80) Now let us write
\[\frac{1}{5^{12}}Z=\eta L+eJD\FnM{en234}+\epsilon J^3.\]\FnT{en234}{Since \(Z\) has been proved to be of the form \(p\Lambda+qJD\), we know \emph{à priori} the value of \(\frac{\epsilon}{\eta}\); but I have thought it safer to determine \(\epsilon\), \(\eta\) independently, as an additional check upon the accuracy of the computations.}
This gives
\[\frac{1}{5^{12}}Z_1=eqJ_1D_1+\epsilon(p+4q)J_1^3+\eta L\Sic{399},\]
or
\[\begin{aligned} &4p^4+128qp^3+1024q^2p^2+16384pq^3 \\ &=125(256p^2q^2+24p^3q)e+(p+4q)(6p+64q)^3\epsilon+\frac{1}{2^7}(p-16q)^4\eta, \end{aligned}\]
by means of which identity we can obtain linear equations for finding the values of \(e\), \(\epsilon\), \(\eta\).

\NFolio{S2}{460}Thus, equating the coefficients of \(p^4\), \(q^4\), \(p^3q\) respectively, we obtain
\[4=216\epsilon+\frac{1}{2^7}\eta,\]
\[4.64^3\epsilon+\frac{16^4}{2^7}\eta=0,\]
which gives
\[\eta=-2^{11}\epsilon\text{ (as it ought to do), }\]
\[\begin{aligned} 128&=(24\times 125)e+(4\times 216+108\times 64)\epsilon+64.2^{11}\Sic{400}\epsilon \\ &=3000e+8800\epsilon. \end{aligned}\]
Hence
\[200\epsilon=4, \quad \epsilon=\frac{1}{50}, \quad \eta=-\frac{2^{10}}{25},\]
\[3000\epsilon\Sic{401}=128-176=-48, \quad e=-\frac{2}{125}\text{ and }\frac{e}{\epsilon}=-\frac{4}{5}.\]

In order to verify the value of \(e\), let \(p=-4\), \(q=1\); then, assuming the correctness of the above determinations, we ought to find
\[\begin{aligned} &4^5-128.4^3+1024.16+16384\Sic{402} \\ &\quad =125(256.16-24.64).\frac{-2}{125}+\frac{1}{128}.160000.-2^{11}.\frac{1}{50}, \end{aligned}\]
or
\[2^{10}(1-8+16-64)=(-32.256+48.64)-\frac{8}{25}\times 160000,\]
or
\[2^{10}(-55)=-5120-25.2048=2^{10}(-5-50),\]
which is right.

(81) Thus
\[\begin{aligned} -Z&=\frac{5^{10}}{2}\left(2^{11}L-J^3+\frac{4}{5}JD\right) \\ &=\frac{5^{10}}{2}\left(\Lambda+\frac{4}{5}JD\right); \end{aligned}\]
and accordingly we have proved that \(-Z\) is of the form \((\Lambda+\frac{4}{5}JD)\); and consequently, since \(\frac{4}{5}\) lies within the allowed limits 1 and \(-2\), \(-Z\) may be used to replace \(\Lambda\) in the system of criteria.

(82) On examining the composition of \(Z\), it will be found to have a remarkable relation to the lower criterion \(J\).

\(J\) we know is, to a numerical factor \emph{près}, of the form
\[\Sigma\{(d-e)^4\zeta(a, b, c)\},\]
\(\zeta\) denoting, as usual, the squared product of the differences of the quantities which it affects; and \(Z\), it will readily be seen, is of the form
\[\{\zeta(a, b, c, d, e)\}^2\Sigma\frac{1}{\zeta(a, b, c)(d-e)^4};\]
and the squared factor is always positive whatever the roots may be, for \(\zeta\) is always real.

\NFolio{S2}{461}Hence the essential part of our rule thus transformed comes to this, that if
\[\Sigma\{\zeta(a, b, c)\times(d-e)^4\}\text{ and }\Sigma\{(\zeta(a, b, c))^{-1}(d-e)^{-4}\}\]
are both of them positive, then when the discriminant is positive, so that the case of two of the five quantities \(a\), \(b\), \(c\), \(d\), \(e\) being conjugate and the other three real is excluded, and the choice lies between supposing all or only one of them real, we are able to affirm that they will all be real. Nothing could be easier than to multiply tests expressed by simple symmetric functions of differences of the roots, any infringement of which would contradict the hypothesis of all the five letters denoting real quantities; the difficulty consists in discovering a system of the least number that will suffice of decisive tests, such that not only their infringement shall contradict the hypothesis of imaginary\Sic{403} roots, but whose fulfilment shall ensure the roots being all real. This is what has been proved to be effected by means of the invariants \(J\), \(D\), \(\Lambda+\frac{4}{5}JD\).

In the case before us it is clear that when the roots are all real, each of the sums above written must be positive and greater than zero. That their being both positive and greater than zero is inconsistent with four of the letters \(a\), \(b\), \(c\), \(d\), \(e\) being imaginary would probably not admit of an easy direct demonstration.

\(Z\) we have seen is only a particular value of the general invariant \(\Lambda+\mu JD\), which may be called \(M\), where \(\mu\) is an arbitrary constant limited to lie between 1 and \(-2\).

(83) It may be well to notice the effect of using \emph{as a criterion}, in conjunction with \(J\) and \(D\), the value of \(M\) corresponding to either extreme value of \(\mu\). In such case, supposing \(M\) to become zero, it might for a moment appear doubtful to which region that point representing the family of forms is to be referred. But since the doubt can only arise when \(J\) is negative and \(D\) positive, and since by hypothesis we have \(\Lambda=-\mu JD\), we see that \(\Lambda\) takes the sign of \(\mu\); and consequently the sign of \(M\), when it becomes zero, is to be understood as following the sign of \(\mu\), that is, as positive when \(\mu\) is 1 and negative when \(\mu\) is \(-2\).

(84) The method above given for ascertaining the nature of the roots of a quintic involves the use of only three criteria. It may be inquired how many would become needful in applying Sturm's method. In the case of a cubic equation only the last of the two Sturmian criteria comes into use; and it seems therefore desirable to ascertain whether all four of the Sturmian criteria applicable to that case are required, or whether a smaller number are sufficient. I speak of four criteria, inasmuch as the leading terms \(fx\) and \(f'x\) cannot be considered as such, their signs being fixed; so that we are at liberty to consider them both positive. Suppose all six Sturmian functions to be written down, including \(fx\) (a function of \(x\) of the fifth degree) and \(f'x\), \NFolio{S2}{462}and let us characterize by the index \((r, s)\) any succession of signs of the leading coefficients which contain \(r\) continuations and \(s\) variations, and which therefore will correspond to the case of \((r-s)\) roots.

\begingroup\predisplaypenalty=10000 The total number of cases to be considered are the sixteen following:
\[\begin{array}{cl} (5, 0) & \begin{matrix} + & + & + & + & + & + \end{matrix} \\ (4, 1) & \left\{\begin{matrix} + & + & + & + & + & - \\ + & + & + & + & - & - \\ + & + & + & - & - & - \\ + & + & - & - & - & - \end{matrix}\right. \\ (3, 2) & \left\{\begin{matrix} + & + & + & + & - & + \\ + & + & + & - & + & + \\ + & + & + & - & - & + \\ + & + & - & + & + & + \\ + & + & - & - & + & + \\ + & + & - & - & - & + \end{matrix}\right. \\ (2, 3) & \left\{\begin{matrix} + & + & + & - & + & - \\ + & + & - & + & + & - \\ + & + & - & + & - & - \\ + & + & - & - & + & - \end{matrix}\right. \\ (1, 4) & \begin{matrix} + & + & - & + & - & + \end{matrix} \end{array}\]
the successions corresponding to the indices \((2, 3)\), \((1, 4)\) will become impossible, as corresponding to a \emph{negative} number of real roots. An inspection of the eleven cases corresponding to the indices \((5, 0)\), \((4, 1)\), \((3, 2)\) will show that no \emph{ternary} combination of signs in the third, fourth, and sixth columns belongs to any of the three characters \((5, 0)\), \((4, 1)\), \((3, 2)\) exclusively, and consequently all four signs must be used; and therefore, if the method of Sturm is employed, four criteria are indispensable for determining effectually the character of the roots in an equation of the fifth degree\Fn{(\(a\)) For an equation of the \(n\)th degree there are \(n-1\) variable criteria, each capable of being \(+\) or \(-\), and thus giving rise to \(2^{n-1}\) conceivable diversities of combination. The actual number possible, however, is considerably less than this; and I find by an easy method that this number, when \(n\) is odd, is \(2^{n-2}+\frac{\Pi(n-1)}{2\left(\Pi\frac{n-1}{2}\right)^2}\), and when \(n\) is even, is \(2^{n-2}+\frac{\Pi(n-1)}{\Pi\frac{n}{2}\Pi\left(\frac{n}{2}-1\right)}\). \NPar (\(b\)) Not quite foreign to this subject is the inquiry as to the comparative probability of each different succession or each different family of successions possessing equivalent characters; and, as connected therewith, the comparative probability of a certain specified number of the roots of an equation of a given degree being real and the remainder imaginary. In the simplest case of a quadratic equation of which the coefficients are real but otherwise arbitrary, I find that upon the particular hypothesis of the squares of the three coefficients being limited by one and the same quantity, the probability of the roots being imaginary is \(\frac{31}{72}-\frac{\log 2}{12}\), or \(\cdot 3727932\), a little less than \(\frac{3}{8}\), this being the value of the integral \(\int_0^{\frac{1}{2}}db\int_{b^2}^1da\left(1-\frac{b^2}{a}\right)\); but we are not at liberty to infer from this the value of the probability in question when the coefficients are left absolutely unlimited. A case in point, as illustrating the effect of imposing a limit in questions of this kind, occurs in the problem (which I raised in my lectures on Partitions) of finding the probability that four points placed at hazard in a plane will form the angles of a reentrant quadrilateral, which Professor Cayley has shown is exactly \(\frac{1}{4}\) in the absence of any limit. For if \(ABCD\) be the four points, and \(ABC\) the greatest of the four triangles of which they may be regarded as the angular points, and if through \(A\), \(B\), \(C\) be drawn lines parallel to \(BC\), \(CA\), \(AB\) respectively, the triangle \(\alpha\beta\gamma\) so formed will be four times as great as \(ABC\), and the point \(D\) must be somewhere within \(\alpha\beta\gamma\), otherwise \(ABC\) would not be less\Sic{404} than each of the three other triangles \(ABD\), \(BCD\), \(CAD\); and consequently, since \(D\) must lie within \(ABC\) when the quadrilateral is reentrant, the probability in question is \(\frac{ABC}{\alpha\beta\gamma}\), or \(\frac{1}{4}\). Now it is easy to see, by using the very same construction, that if any contour whatever be imposed as a limit upon the positions of the four points, the probability referred to will exceed \(\frac{1}{4}\) by a finite quantity---a result somewhat paradoxical, since \emph{à priori} one would have supposed that the value of it for the case of \emph{no limit} would be the \emph{mean} of the values corresponding to the respective suppositions of every possible form of limit.}; whereas in the symmetrical and invariantive method which I have employed three have been seen to suffice.\par\endgroup

\NFolio{S2}{463}In an equation of the seventh degree the case of 0 or 4 will be distinguishable from that of 2 or 6 imaginary roots by the sign of the discriminant, and then again the case of 0 from that of 4, and of 2 from that of 6, by other invariantive criterion-systems. So for an equation of the ninth degree, the first separation will be that of the 0, 4, or 8 case from that of 2 or 6; then it may be conjectured the 2 case will be invariantively separated from the 6, and the 0 or 8 from that of 4, and, finally, 0 and 8 from each other---the reduction of cases apparently depending upon the relation of the index of the equation to the powers of the number 2. This much we know (from Art. 49) as matter of certainty, that no single criterion other than the discriminant can ever serve to distinguish one form of roots from another so that all other criteria must accompany each other in groups; and accordingly the scheme of criteria established in the foregoing investigation is in kind the very simplest \emph{à priori} conceivable.

\Head{\emph{Note on the arbitrary constant which appears in one of the criteria for distinguishing the case of four from that of no imaginary roots, and on the curve whose coordinates express the limiting relations of all the octodecimal invariants of a binary quintic, \&c.}}
(85) The appearance of an arbitrary constant in a criterion is a circumstance so unexampled and remarkable that I have thought it desirable to give a more complete, or at least a more palpable proof of the validity of the substitution of \(\Lambda+\mu JD\) for \(\Lambda\) than that furnished in the foregoing text, where some indistinctness arises from the difficulty of raising up in the mind a clear conception of the form of the amphigenous surface, and the two portions of space which it separates. That difficulty is entirely obviated, and \NFolio{S2}{464}the theory rendered palpable to the senses by the following investigation, where the problem is so handled as to involve the contemplation of two dimensions only of space. We have in general
\[D=J^2-128K, \quad \Lambda=2048L-J^3,\]
and at the amphigenous surface (see Art. 57)
\[\frac{K}{J^2}=\frac{\theta+6}{(\theta+4)\theta^2}, \quad \frac{L}{J^3}=\frac{1}{(\theta+4)\theta^3}.\]
Let
\[\theta=4\phi, \quad y=\frac{D}{J^2}, \quad x=\frac{\Lambda}{J^3}.\]
Then
\[\begin{aligned} y&=1-128\frac{\theta+6}{(\theta+4)\theta^2}=1-\frac{8\phi+12}{\phi^2(\phi+1)}=\frac{(\phi+2)^2(\phi-3)}{\phi^2(\phi+1)}, \\ x&=-1+\frac{2048}{(\theta+4)\theta^3}=-1+\frac{8}{\phi^4+\phi^3}=\frac{-(\phi+2)(\phi^3-\phi^2+2\phi-4)}{\phi^3(\phi+1)}; \end{aligned}\]
and consequently
\[\delta y=\frac{4(\phi+2)(4\phi+3)}{\phi^3(\phi+1)^2}\delta\phi, \quad \delta x=-\frac{8(4\phi+3)}{\phi^4(\phi+1)^2}\delta\phi, \quad \frac{\delta y}{\delta x}=-\frac{\phi^2+2\phi}{2}:\]
\(x\), \(y\) may be considered as the coordinates (inclined to each other at any angle) of a curve of the fourth order, whose form, so far as is essential to the object in view, I proceed to determine. It is obvious, furthermore, that this curve will be a section of the amphigenous surface made by the plane \(J=1\).

(86) This curve will be seen to consist of four branches, coming together in pairs or\Sic{405} two cusps, so as to form two distinct horns\Fn{(\(a\)) Since \[\phi^4+\phi^3-\frac{J^3}{256L}=0,\] we see at once, from Descartes's rule, that \(\phi\) can never have more than two real values to one of \(\frac{L}{J^3}\), or consequently of \(x\), and consequently there can only be two values of \(y\) to each of \(x\). \NPar (\(b\)) When \(J=0\), the cusp of the left-hand horn and the two points of intersection of the dexter horn with the axis of \(L\) coincide at the origin; the upper branch of the latter and the lower of the former become the lower and upper parts of the axis of \(D\), whilst the lower and upper branches of the same respectively become the left and right-hand branches of the semi-cubical parabola \(27.2^{22}L^2=-D^3\).}. For when \(\phi=\infty\), or \(\phi=-\frac{3}{4}\), \(\delta y\), \(\delta x\) will each of them be zero. Hence there is a cusp at the point where \(x=-1\), \(y=1\)\Fn{Where this branch cuts the axis of \(y\) we have \(\phi^3-\phi^2+2\phi-4=0\), of which the real root will be a trifle less than \(\frac{3}{2}\).}, and again at the point where
\[x=-1+\frac{8\times 256}{81-108}=-76\frac{23}{27}, \quad y=\frac{(\frac{5}{4})^2(-\frac{9}{4})}{(\frac{3}{4})^2\frac{1}{4}}=-25.\]

(87) When \(\phi=0\), and also when \(\phi=-1\), \(x\) and \(y\) each become infinite; when \(\phi=\pm\infty\), \(x\) and \(y\) each become unity.

\NFolio{S2}{465}As \(\phi\) passes from \(+\infty\) to 0, \(\delta y\) is always negative, and \(x\Sic{406}\) always positive; so that there will be one branch of the curve (\(CMP\) in Figure) extending from \(x=-1\) to \(x=+\infty\), for which \(y\) commences at \(y=1\), which cuts the axis of \(x\) when \(\phi=3\), that is \(x=-\frac{25}{27}\)\Fn{From this it is easily seen that, whatever may be supposed to be the inclination of the axes \(x\), \(y\), the curve in question is rectifiable by means of elliptic functions; for \(\frac{ds}{d\phi}\) will be expressible as a rational function of \(\phi\) and the square root of a quartic function of \(\phi\). The same conclusion will hold for the curve obtained by making \(J\) constant when \(J\), together with any invariant of the eighth and any of the twelfth order, are taken as the coordinates of the amphigenous surface.}, and which, for the remaining part of its course, lies completely under the axis of \(x\), becoming infinite when \(x\) becomes indefinitely great.

Again, as \(\phi\) passes from \(-\infty\) to \(-1\), \(\delta x\) remains always positive, but \(\delta y\) is negative so long as \(\phi<-2\) vanishes when \(\phi=2\Sic{407}\), and ever afterwards continues positive. Thus there is a second branch, \(COQ\), which starts from the cusp \(C\), touches the axis of \(x\) at the origin, ever afterwards remaining positive, and increasing up to positive infinity.

Since when \(\phi=\infty\), \(\frac{\delta y}{\delta x}=\infty\), the tangent at \(C\) is parallel to the axis of \(y\), and consequently the two branches which start from \(C\) lie on the same side of the tangent, so that the cusp at this point is of the second or ramphoidal kind; in Professor Cayley's nomenclature a cusp-node, and equivalent to the union of a double point and a cusp of the first kind.

There remains to account for the values of \(\phi\) in the interval between 0 and \(-1\). Throughout this interval \(y\) and \(x\) remain both of them negative, and \(\frac{\delta y}{\delta x}=-\frac{\phi(\phi+2)}{2}\)\Fn{To ascertain which range of \(\phi\) gives the superior and which the inferior outline of the sinister horn, let \(\phi=\epsilon\), an infinitesimal; then \(\phi^4+\phi^3=\epsilon^3\), and the other value of \(\phi\) is \(-1-\eta\), where \(\eta=\epsilon^3\). Hence the two values of \(y\) corresponding to \(\phi\) nearly zero and \(\phi\) nearly \(-1\) respectively will be \[y_1=-\frac{12\epsilon}{\epsilon^3}=-\frac{12}{\epsilon^2}\text{ and }y_2=\frac{-4(-1-\eta)}{\epsilon^3}=\frac{4}{\epsilon^3}.\] Thus \(y_1\) is negative for \(\epsilon\) positive or negative, but \(y_2\) is positive in the one case and negative in the other, as already seen for the dexter horn. We see also that \(y_2\) becomes indefinitely greater than \(y_1\), so that it is the value of \(\phi\) near to \(-1\) which gives the inferior branch; and consequently the superior branch of the sinister horn belongs to the range from \(-\frac{3}{4}\) to 0, and the inferior to the range from \(-\frac{3}{4}\) to \(-1\).}\Fn{It may further be noticed that each horn so called is a true horn, being destitute of any point of contrary flexure, except at infinity; for otherwise we should have \[\frac{d^2y}{dx^2}=\frac{d\phi}{dx}.\frac{d\frac{dy}{dx}}{d\phi}=-\frac{d\phi}{dx}(\phi+1)=\frac{(\phi+1)^3\phi^4}{8(4\phi+3)}=0,\] which implies \(\phi=0\) or \(\phi=-1\), for each of which values of \(\phi\), \(x\) and \(y\) become infinite. It will be seen hereafter that it is only for the value corresponding to \(\phi=0\) that there does exist at infinity a point of inflexion.} is always positive.

\NFolio{S2}{466}There will thus be two branches, in each of which \(x\) and \(y\) increase simultaneously in the negative direction, coming to a cusp necessarily of the first kind at the point \(x=-76\frac{23}{27}\), \(y=-25\), one branch corresponding to the values of \(\phi\) from \(-\frac{3}{4}\) to 0, the other to the values of \(\phi\) from \(-\frac{3}{4}\) to \(-1\), both of them lying completely under the axis of \(x\), and becoming respectively infinite at the extreme values of \(\phi\) (0 and \(-1\)).

Again,
\[\begin{aligned} 2y-x+5&=\frac{\phi+2}{\phi^4+\phi^3}\{(2\phi^3-2\phi^2+2\phi\Sic{408})+(\phi^3-\phi^2+2\phi-4)\}+5 \\ &=\frac{\phi+2}{\phi^3}(3\phi^2-6\phi-4)+5=\frac{8\phi^3-16\phi-8}{\phi^3}. \end{aligned}\]
Hence when \(\phi=-1\), for which value of \(\phi\) \(x\) and \(y\) both become infinite, \(2y-x+5=0\); hence the straight line \(2y-x+5=0\), represented by \(AN\) in the diagram, will be an asymptote to the curve\Fn{The two points where the asymptote cuts the curve will be found by writing \[\frac{\phi^3-2\phi-1}{\phi+1}=\phi^2-\phi-1=0,\] which gives \[\phi=\frac{1\pm\surd 5}{2}.\] The superior sign corresponds to a point \(x\), \(y\) in the inferior branch of the dexter horn, and the lower sign, for which \(\phi>-\frac{3}{4}\), to the superior branch of the sinister horn. It is easy to see that there can be no other asymptote; for \(x\), \(y\) only become infinite when \(\phi=-1\), or \(\phi=0\); so that if \(\lambda x+\mu y+\nu\) is an asymptote, it must contain \((\phi+1)^2\), or \(\phi^2\) as a factor. The first condition is only satisfied when \(\lambda:\mu:\nu::-1:2:5\); and the latter cannot be satisfied at all.}.

If now we draw the straight line \(2y-x=0\), represented by \(OB\) in the figure and join \(OC\), the curvilinear triangle \(OCM\) will be completely under \(OC\), and the curvilinear infinite sector \(XOP\Sic{409}\) completely under \(OB\).

(88) What we have to prove is, that so long as \(\mu\) lies between \(-2\) and 1, so long may \(\Lambda+\mu JD\) be substituted as a criterion in lieu of \(\Lambda\), it being remembered that \(\Lambda\) only plays the part of a criterion when \(D\) is positive and \(J\) is not positive. Hence, since when \(J=0\), \(\Lambda+\mu JD\) and \(\Lambda\) coincide, we have only to show that, so long as \(D\) is positive and \(J\) is negative, \(\Lambda+\mu JD\) and \(\Lambda\) will bear the same sign for all such values of \(J\), \(D\), \(L\) as constitute a facultative system, that is coordinates to a facultative point in space.

Now at any facultative point \(G\) (the function of the amphigenous surface), or say rather \(G(J, K, L)>0\), or \(\frac{1}{J^3}G\left(1, \frac{D}{J^2}, \frac{L}{J^3}\right)>0\), and consequently considering \(\frac{D}{J^2}\), \(\frac{L}{J^3}\) as the coordinates of a plane curve, the line \(G\left(1, \frac{D}{J^2}, \frac{L}{J^3}\right)=0\) (the sign of \(J\) being fixed) will separate those points for which \(J\), \(K\), \(L\) constitute a facultative system from those in which \NFolio{S2}{467}\(J\), \(K\), \(L\) constitute a non-facultative one. But the curve above traced is obviously a homographic derivative of that line
\[\left(\text{for }G\text{ is the resultant of }\frac{K}{J^2}=\frac{\theta+6}{(\theta+4)\theta^2}, \quad \frac{L}{J^3}=\frac{I}{(\theta+4)\theta^3}\Sic{410}\right).\]
Hence this latter curve will also separate systems of values of \(J\), \(D\), \(\Lambda\) corresponding to facultative from those corresponding to non-facultative points. Moreover when \(J\) is negative and \(D\) positive, it has been shown (see dial figure) that the values of \(D\) (in facultative systems) corresponding to finite values of \(J\) are \emph{limited} in magnitude; hence, upon the same suppositions, facultative systems of \(J\), \(D\), \(\Lambda\) will correspond to the interior and contour of the curve we have been considering.

(89) Accordingly, since \(D\) is supposed positive, our sole concern will be with the curvilinear triangle \(CMO\) and the infinite sector \(QOX\), and we have to show that for all points not exterior to those areas \(\Lambda\) and \(\Lambda+\mu JD\) have the same sign; that is to say, \(1+\mu\frac{JD}{\Lambda}\), or \(1+\mu\frac{y}{x}\) is \emph{positive.}

When \(y\) and \(x\) have opposite signs (as is the case in the triangle \(CMO\)), all negative values of \(\mu\), and when \(y\) and \(x\) have the same signs (as is the case in the sector \(XOQ\)), all positive values of \(\mu\) obviously make \(1+\mu\frac{y}{x}\) positive. But furthermore \(\frac{y}{x}\), which is \(-1\) for the line \(OC\), is greater than \(-1\) for all points in the triangle just named; and again, \(\frac{y}{x}\), which is \(\frac{1}{2}\) for \(OB\) (the parallel to the asymptote through \(O\)), will be less than \(\frac{1}{2}\) for all points in the sector \(QOX\). Thus, then, as regards points either in the triangle or in the sector, \(\frac{y}{x}\) is always intermediate between \(-1\) and \(\frac{1}{2}\); so that when \(\mu\) lies between 1 and \(-2\), \(1+\mu\frac{y}{x}\) will be always positive, and \(\Lambda\) and \(\Lambda+\mu JD\) will bear the same sign, so that \(\Lambda+\mu JD\) may be used to replace \(\Lambda\) as a criterion. \textsc{q.e.d.}

(90) It is apparent from the nature of the preceding demonstration that \(\Lambda\) may be replaced by an invariant containing not one merely, but an infinite number of arbitrary constants (limited), provided we are indifferent to the degree which the substitute for \(\Lambda\) may assume. To this end we have only to draw any algebraical curve \(F(x, y)=0\) passing through the origin, and with its parameter subject to such conditions of inequality as will ensure the mixtilinear triangle and sector \(COM\), \(XOQ\) lying on opposite sides of the curve. If its degree be \(n\), the number of parameters in \(F\) left arbitrary within limits will be \(\frac{n^2+3n-2}{2}\), and \(\epsilon F(\Lambda, JD)\), where \(\epsilon\) means one of the \NFolio{S2}{468}two quantities \(+1\) or \(-1\), may be used as a criterion in lieu of \(\Lambda\). For instance, a common parabola with its axis coincident with that of \(x\) and passing through \(O\) will obviously serve as a screen between these figures; its equation will be \(y^2-x=0\), and the invariant \(D^2-J\Lambda\), which is of the sixteenth degree in the coefficients, will serve together with \(J\) and \(D\) to fix the nature of the roots; so in general we may obtain invariants of any degree of the form \(4i\) from twelve upwards. Thus M. Hermite, by a method not introducing the notion of continuity, has found one of the twenty-fourth degree, which he has been so obliging as to communicate to me, namely \((D_1-5\Delta J_2)^2+(9D-25\Delta^2)J_2^2\), where \(D_1=16J_3+25\Delta J_2\); and \(D\) is his discriminant, which I cannot safely attempt to express in terms of \(x\), \(y\) for want of a certain knowledge of the arithmetical relations between his \(\Delta\), \(J_2\), \(J_3\), \(D\), and my own \(J\), \(K\), \(L\); but were this transformation effected, the curve so represented must, \emph{ex necessitate}, pass clear between the triangle and sector above referred to, or else the invariant in question could not be a criterion. I have ascertained without difficulty that it passes through the origin and represents one of the principal species of Newton's diverging parabolas.

(91) The curve which we have been discussing will, on reference to Plücker's \emph{Algebraischen Curven}, p. 193, be seen to belong to his sixteenth species of curves of the fourth order having two double points; but as in reality one of these is tantamount to the union of two, it may be considered as having three, the maximum possible number of such points, and consequently comes under the operation of Clebsch's rule, given in the last Number of Crelle's \emph{Journal}, and accordingly its coordinates have been seen to be rational functions of a single variable. The equation connecting \(x\), \(y\) may of course be obtained by means of a simple and obvious substitution operated upon the \(G\) of Art. 41, or it may be found directly by writing
\[\frac{x+1}{8}=\xi=\frac{1}{\phi^4+\phi^3}, \quad \frac{y-1}{4}=\eta=-\frac{2\phi+3}{\phi^3+\phi^2},\]
whence we obtain
\[\phi^4+\phi^3-\frac{1}{\xi}=0, \tag{1}\]
\[2\phi^2+3\phi+\frac{\eta}{\xi}=0. \tag{2}\]
Calling \(\phi_1\), \(\phi_2\) the two roots of equation (2), making
\[\left(\phi_1^4+\phi_1^3-\frac{1}{\xi}\right)\left(\phi_2^4+\phi_2^3-\frac{1}{\xi}\right)=0,\]
and substituting the values of the symmetric functions of \(\phi_1\), \(\phi_2\) found from the same equation, we obtain without difficulty
\[\eta^4-\xi\eta^3-8\xi\eta^2+36\xi^2\eta+16\xi^2-27\xi^3=0\] \NFolio{S2}{469}for the equation in question. The curve thus denoted I propose to call the Bicorn. Its figure is given below, in which \(\xi\), \(\eta\) are taken at right angles, but they may of course be supposed to be inclined at any angle whatever. If we now assume at pleasure any two new axes \(U\), \(V\) in the plane of the Bicorn, the coordinates \(u\), \(v\) will be always respectively proportional to two invariants of the twelfth order of the given quintic, whose particular forms will depend upon the positions of the two new axes so taken. If one of these axes, say that of \(u\), be made coincident with the axis of \(\xi\), \(v\) will be proportional to \(JD\), and \(u\) to some other invariant of the twelfth degree. When this is the case, then in general \(v\), as \(u\) travels from one end of infinity to the other, will sometimes have four, and sometimes two, or else sometimes two and sometimes no real values, as will be obvious by inspection of the figure. There is, however, one direction of the axis of \(v\) which will cause \(v\) in all cases to have two, and only two real values. This direction is that of the line joining the two cusps. At the node-cusp, for which \(\phi=\infty\), \(\xi=0\), \(\eta=0\); at the other cusp, for which \(\phi=-\frac{3}{4}\), \(\xi=-\frac{256}{27}\), \(\eta=-\frac{32}{3}\). Hence the equation of the joining line is \(9\xi-8\eta=0\). Now
\[\frac{K}{J^2}=-\frac{\eta}{32}, \quad \frac{L}{J^3}=\frac{\xi}{256}.\]
Hence along this line \(9L+JK=0\); and consequently, if the axis of \(v\) be taken parallel to this line and passing through the origin, whilst \(u\) is proportional to \(9L+JK\), \(v\) will be proportional to \(JD\); and thus we see that for every value of \(9L+JK\), which is Hermite's \(J_3\) (see footnote \({}^{(36)}\) (\(e\))), \(D\) at the amphigenous surface (that is when \(G=0\), and therefore when Hermite's \(I=0\)) will always have two, and only two real values. This perfectly agrees with M. Hermite's conclusion\Fn{Lemma 3, p. 202, \emph{Cambridge and Dublin Journal}, vol. \textsc{ix}.}, and in an unexpected manner confirms the correctness of the concordance established, in the footnote cited, between his \(J_3\) and my \(J\), \(K\), \(L\). Had M. Hermite employed any duodecimal invariant whatever other than \(J_3\), a mere inspection of the Bicorn shows that a similar conclusion could not have obtained.

(92) The intersections of the curve whose equation is written in the preceding article with infinity evidently lie in the lines \(\eta^3=0\), \(\eta-\xi=0\). This latter is the equation to a line parallel to the asymptote which touches the highest and lowest of the four branches of the curve, and corresponds to the value \(-1\) of \(\phi\). Thus we see that there is a point of inflexion corresponding to the point at infinity at which the second and third branches of the Bicorn may be conceived to unite. It is easy to show that the Bicorn has no double tangent; for we have seen that
\[\frac{dy}{dx}=-\frac{\phi^2+2\phi}{2},\] \NFolio{S2}{470}and consequently the values of \(\phi\) corresponding to the two supposed points of contact may be regarded as the two roots \(\phi_1\), \(\phi_2\) of the equation \(\phi^2+2\phi+2\lambda=0\), and we shall have
\[-\frac{2\phi_1+3}{\phi_1^3+\phi_1^2}+\frac{2\phi_2+3}{\phi_2^3+\phi_2^2}=\lambda\left(\frac{2}{\phi_1^4+\phi_1^3}-\frac{2}{\phi_2^4+\phi_2^3}\right),\]
that is
\[-(2\phi_1+3)(\phi_2^3+\phi_2^2)+(2\phi_2+3)(\phi_1^3+\phi_1^2)=(\phi_2^4+\phi_2^3)-(\phi_1^4+\phi_1^3),\]
or
\[4\lambda.(-2)+4\lambda+3(4-2\lambda)+6\Sic{411}\{-2(4-4\lambda)+(4-2\lambda)\}=0,\]
or
\[(-8+4-6+8-2)\lambda+12-6-8+4=0,\]
that is
\[-4\lambda+2=0, \quad \lambda=\frac{1}{2}, \quad \phi^2+2\phi+1=0,\]
and the two values of \(\phi\) coincide, contrary to hypothesis.

It is also easy to find its class; for when \(\frac{d\eta}{d\xi}\) corresponds to any point in which the curve is met by a tangent drawn from the point whose \(\xi\), \(\eta\) coordinates are \(a\), \(b\), we have
\[\left(\frac{2\phi+3}{\phi^3+\phi^2}+b\right)+\frac{d\eta}{d\xi}\left(\frac{1}{\phi^4+\phi^3}-a\right)=0;\]
but
\[\frac{d\eta}{d\xi}=2\frac{dy}{dx}=-(\phi^2+2\phi);\]
hence
\[\frac{(2\phi+3)-(\phi+2)}{\phi^3+\phi^2}+(\phi^2+2\phi)a+b=0;\]
hence
\[a\phi^4+2a\phi^3+b\phi^2+1=0;\]
and \(\phi\) having four values, four tangents (real or imaginary) can be drawn to the Bicorn from every point in its plane. It is thus of the fourth order, fourth class, possesses a common cusp and a cusp-node, no double tangent, and one point of inflexion at infinity. These results accord with those given by Plücker (\emph{Algebraischen Curven}, p. 222).

(93) The canonical form of the equation to the Bicorn is
\[(pr+q^2)^2+pq^3=0,\]
as seen in Plücker, p. 193, where \(p=0\), \(r=0\), \(q=0\) will obviously be the equations to the tangent at the node-cusp, to the tangent at the common cusp, and to the line of junction of the two cusps. This leads to a remarkable transformation of the invariant \(G\) of Art. 41. Thus we may write \(p=\xi\), \(q=\mu(9\xi-8\eta)\); and to find \(r\), we must draw the tangent to the lower cusp, for which \(\phi=-\frac{3}{4}\), which gives
\[\xi=-\frac{256}{27}, \quad \eta=-\frac{32}{3}, \quad \frac{d\eta}{d\xi}=-\frac{15}{16}\Sic{412}\FnM{en235};\]\FnT{en235}{I find, by a calculation which offers no difficulty, that the value of \(\phi\) at the point where this tangent cuts the curve will be given by the equation \[-256\phi^4-256\phi^3+288\phi^2+432\phi+135=0;\] and taking away the factor \((4\phi+3)^3\) which belongs to the cusp, there remains \(\phi=\frac{5}{4}\), which corresponds to a point in the lower branch of the superior horn.} \NFolio{S2}{471}consequently we may write \(r=\lambda(144\eta-135\xi+256)\), and then proceed to satisfy, by assigning suitable values to \(\lambda\), \(\mu\), \(\nu\), the identity
\[\begin{aligned} &\{\lambda(144\eta\xi-135\xi^2+256\xi)+\mu^2(8\eta-9\xi)^2\}^2+\mu^3\xi(8\eta-9\xi)^3 \\ &\quad =\nu(\eta^4-\eta^3\xi-8\eta^2\xi+36\eta\xi^2+16\xi^2-27\xi^3)=\nu.2^{20}G. \end{aligned}\]
On performing the necessary calculations it will be found that
\[\lambda=-\frac{1}{2^{12}}, \quad \mu=\frac{1}{2^6}, \quad \nu=\frac{1}{2^{12}}.\]
Hence we see that \(J^3G\) may be expressed under the form \((LL_1+cJ_3^2)^2+eLJ_3^3\), where \(L_1\) is a new duodecimal invariant, and \(c\), \(e\) are two known numbers; in fact
\[J^3G=\{L(18JK+135L^2-J^3L\Sic{413})+(JK+9L)^2\}^2+64\Sic{414}L(JK+9L)^3.\]

I am indebted to my friend Dr Hirst for these references to the immortal work of Plücker.

(94) The existence has been demonstrated of a linear asymptote which is a tangent at infinity to the first and fourth branch. A cubic asymptote touches the intermediate branches in the point at infinity corresponding to \(\phi=0\). For we have
\[\xi=\frac{1}{\phi^3(1+\phi)}=\frac{1}{\phi^2}\Sic{415}(1-\phi+\phi^2-\phi^3\ldots);\]
and writing \(v\) for \(-\eta\),
\[v=\frac{3+2\phi}{\phi^2(1+\phi)}=\frac{1}{\phi^2}(3-\phi+\phi^2-\phi^3\ldots),\]
\[v^{\frac{1}{2}}=\frac{3^{\frac{1}{2}}}{\phi^3}\left(\phi^2-\frac{1}{6}\phi^3+\ldots\right), \quad v^{\frac{3}{2}}=\frac{3^{\frac{1}{2}}}{\phi^3}\left(3-\frac{3}{2}\phi+\frac{13}{8}\phi^2-\frac{27}{16}\phi^3\ldots\right).\]
Hence we may determine \(A\), \(B\), \(C\), \(D\) so that
\[Av^{\frac{3}{2}}+Bv+Cv^{\frac{1}{2}}+D-\xi\text{ shall }=\lambda\omega^n+\mu\omega^x+\ldots,\]
and I find
\[A=\frac{1}{3^{\frac{1}{2}}}\Sic{416}, \quad B=-\frac{1}{6}, \quad C=\frac{7}{72}\Sic{417}, \quad D=-\frac{2}{9}.\]
Thus the cubic asymptote will have for its equation
\[\left(\xi+\frac{1}{6}v+\frac{2}{9}\right)^2=3v\left(\frac{v}{9}+\frac{7}{72}\right)^2,\]
which is a divergent cubic parabola with a conjugate point, namely the point for which
\[v=-\frac{7}{8}, \quad \xi+\frac{1}{6}v+\frac{2}{9}=0, \quad \text{ or }\eta=\frac{7}{8}, \quad \xi=-\frac{9}{128}.\]

\NFolio{S2}{472}(95) It is obvious from the preceding article, that we may expand \(\xi\) in terms of \(v\) by the descending series
\[\xi=Av^{\frac{3}{2}}+Bv+Cv^{\frac{1}{2}}+D+\frac{E}{v^{\frac{1}{2}}}+\ldots.\]
But we may also obtain an ascending series for \(\xi\) in terms of \(v\) which will exhibit the nature of the curve of\Sic{418} the cusp-node at which point \(\phi=\infty\). Let \(\phi=\frac{1}{\omega}\), then
\[\begin{aligned} \xi&=\frac{1}{\phi^3(\phi+1)}=\frac{\omega^4}{1+\omega}=\omega^4(1-\omega+\omega^2-\omega^3\ldots), \\ v&=\frac{2\phi+3}{\phi^2(\phi+1)}=\omega^2\left(\frac{2+3\omega}{1+\omega}\right)=\omega^2(2+\omega-\omega^2+\omega^3\ldots). \end{aligned}\]
Hence
\[\begin{array}{rllllll} v^2 & =\omega^4( & 4 & +4\omega & -3\omega^2 & +2\omega^3\ldots & ), \\ v^{\frac{5}{2}} & =\omega^4( & & 4\surd(2)\omega & +5\surd(2)\omega^2 & -\frac{25}{8}\surd(2)\omega^3\ldots & ), \\ v^3 & =\omega^4( & & & 8\omega^2 & +12\omega^3\ldots & ), \\ v^{\frac{7}{2}} & =\omega^4( & & & & \surd(2)\Sic{419}\omega^3\ldots & ), \\ \text{\&c.} & =\text{\&c.,} & & & & & \end{array}\]
from which we may easily deduce
\[\xi=2\left(\frac{v}{2}\right)^2-\left(\frac{v}{2}\right)^{\frac{5}{2}}+\frac{7}{4}\left(\frac{v}{2}\right)^3-\frac{109}{32}\left(\frac{v}{2}\right)^{\frac{7}{2}}, \text{ \&c.,}\]
in which it will be observed that the indices of the powers of \(v\) are precisely complementary to those in the preceding expansion, the two series of indices together comprising all multiples of \(\frac{1}{2}\) from positive to negative infinity.

(96) We now see how, supposing the curve to be given with \(\xi\) and \(\eta\) at any angle, the axes corresponding to \(\frac{K}{J^2}\), \(\frac{L}{J^3}\) may be defined: namely, the origin of coordinates will be at the cusp-node; \(\eta\), along which \(\frac{K}{J^2}\) is reckoned, will be in the direction of the tangent at that point; and \(\xi\), along which \(\frac{L}{J^3}\) is reckoned, will be the axis of that common parabola which at the same point has the closest contact with the given curve.

It seems desirable, with a view to a more complete comprehension of the form of the amphigenous surface, that is the \emph{limiting surface} of invariantive parameters, to ascertain the nature of the systems of plane sections of it, parallel to each of the three coordinate planes. The sections parallel to \(J\), which are curves of the fourth order, have been already satisfactorily elucidated. It remains to consider briefly the sections parallel to \(J\Sic{420}\) and \(D\), which will be curves of the ninth order.

\NFolio{S2}{473}(97) When \(L\) is constant, writing \(J=z\), \(D=y\), where for facility of reference we may conceive \(y\) horizontal and \(z\) vertical, and making \(L=\frac{k^3}{256}\), we have
\[\begin{gathered} z^3=k^3\phi^3(\phi+1), \quad y=z^2\frac{(\phi+2)^2(\phi-3)}{\phi^2(1+\phi)}=k^2\frac{(\phi-3)(\phi+2)^2}{(1+\phi)^{\frac{1}{3}}}, \\ \frac{\delta y}{y}=\frac{2}{3}\frac{(\phi-1)(4\phi+3)}{(\phi+2)(\phi-3)(\phi+1)}\delta\phi, \quad \frac{\delta z}{z}=\frac{1}{3}\frac{4\phi+3}{\phi(\phi+1)}\delta\phi, \\ \frac{\delta z}{\delta y}=\frac{1}{2k}\frac{(\phi+1)^{\frac{2}{3}}}{(\phi-1)(\phi+2)}\delta\phi\Sic{421}, \end{gathered}\]
\[\begin{array}{clll} \text{when } & \phi=-1, & z=0, & y=\infty, \\ \text{,,} & \phi=-\frac{3}{4}, & \delta y=0, & \delta z=0, \\ \text{,,} & \phi=0, & z=0, & y=-12k^2, \\ \text{,,} & \phi=1, & \frac{\delta y}{\delta z}=0, & \\ \text{,,} & \phi=+\infty, & z=+\infty, & y=+\infty, \\ \text{,,} & \phi=-2, & y=0, & \frac{\delta z}{\delta y}=\infty, \\ \text{,,} & \phi=-\infty, & z=+\infty, & y=+\infty. \end{array}\]

Hence it appears that the curve consists of three branches, two coming together at an ordinary cusp at the point corresponding to \(\phi=-\frac{3}{4}\), and the third completely separate. The nature of the sign of \(k\) does not affect the nature of the curve. If, for greater clearness, \(k\) be supposed positive, the first branch, having the negative part of the axis of \(y\) for its asymptote, lies entirely in the \(-y\), \(-z\) quadrant, and is always convex to the axis of \(y\); the second branch, joining the first at a cusp corresponding to \(\phi=-\frac{3}{4}\), is concave to the origin, cuts the axis of \(y\) negatively and of \(z\) positively, and goes off to infinity; the third branch, having the positive part of the axis of \(y\) for its asymptote, lies in the \(+y\), \(+z\) quadrant, is always convex to the axis of \(z\), which it touches at a point below that where it is cut by the second branch, and also goes off to infinity, lying entirely under the second branch. A straight line, according to the direction in which it is drawn, may cut the curve in one, three, or five real points.

(98) When \(D\) is constant, writing \(J=z\), \(L=x\), we have
\[z^2=D\frac{\phi^2(\phi+1)}{(\phi+2)^2(\phi-3)}, \quad x=\frac{Dz}{(\phi-3)\phi(\phi+2)^2}.\]

The form of the curve changes with the sign of \(D\). For sections parallel to and above the plane of \(D\), we may make
\[D=c^2, \quad \tau^2=\frac{\phi+1}{\phi-3}, \quad \text{ or } \quad \phi=\frac{3\tau^2+1}{\tau^2-1};\] \NFolio{S2}{474}then the complete equation-system to the curve will be
\[z=c\tau\frac{3\tau^2+1}{5\tau^2-1}, \quad x=c^3\tau\frac{(\tau^2-1)^4}{4(5\tau^2-1)^3},\]
it being unnecessary to affect \(c\) with a double sign, since \(z\) and \(x\) change their signs with that of \(\tau\).

Also
\[\begin{array}{ll} \frac{\delta x}{x}=\frac{(\tau^2+1)(15\tau^2+1)\delta\tau}{\tau(\tau^2-1)(5\tau^2-1)}, & \frac{\delta z}{z}=\frac{(\tau^2-1)(15\tau^2+1)\delta\tau}{\tau(3\tau^2+1)(5\tau^2-1)}, \\ \delta x=\frac{c^3}{4}\frac{(\tau^2+1)(15\tau^2+1)(\tau^2-1)^3}{(5\tau^2-1)^4}\delta\tau, & \delta z=c\frac{(15\tau^2+1)(\tau^2-1)}{(5\tau^2-1)^2}\delta\tau, \\ \frac{\delta x}{\delta z}=\frac{c^2}{4}\frac{(\tau^2+1)(\tau^2-1)^2}{(5\tau^2-1)^2}. & \end{array}\]
To the values of \(\tau\) included between \(+\surd(\frac{1}{5})\) and \(-\surd(\frac{1}{5})\) will correspond one branch of the curve passing through the origin, where it has a point of contrary flexure, and extending to infinity in both directions.

When \((5\tau^2-1)\) is positive \(\frac{x}{\tau}\) is always positive; and when \(\tau^2=1\),
\[\delta x=0, \quad \delta z=0, \quad \frac{\delta x}{\delta z}=0.\]

Hence there will be a cusp of the second kind when \(x=0\), \(z=\pm c\), the axis of \(z\) being a tangent to the curve at each cusp. One pair of branches has its cusp at the point \(x=0\), \(z=c\), and the values of \(x\), \(z\) increase indefinitely in the respective branches as \(\tau\) passes from 1 to \(+\infty\) and from 1 to \(\surd(\frac{1}{5})\). This pair lies in the \(+x\), \(+z\) quadrant, and there will be a precisely similar and similarly situated pair in the \(-x\), \(-z\) quadrant. Thus there will be in all one infinite \(\int\)-formed branch passing through the origin, and two detached pairs of infinite branches lying in opposite quadrants\Fn{Let \(\epsilon\) be an infinitesimal, and \(\theta^2\Sic{422}=1+\epsilon\); then \[\delta z=\frac{4}{c^2}\frac{(4+5\epsilon)^2}{(2+\epsilon)\epsilon^2}\delta x=\frac{32}{c^2}(1+2\epsilon)\frac{\delta x}{\epsilon^2}.\] Hence at either cusp the branch the further removed from the axis of \(x\) corresponds to the values of \(\theta^2\Sic{423}\) between 1 and \(\infty\), and the inferior branch to its values between 1 and \(\frac{1}{5}\); so that the order of continuity of the five branches of the curve may be read as follows:---from the infinite point in the higher branch of the upper pair to its cusp; thence to the infinite point in the connected branch, which is contiguous to the infinite point in the opposite extremity of the middle branch; thence along this branch to its contrary infinite extremity; thence to the infinite point in the upper branch of the inferior pair; along that branch to its cusp; and thence, finally, along the lower branch to infinity.}. The value \(\frac{1}{5}\) for \(\tau^2\), it will of course be seen, corresponds to \(-2\) for \(\phi\), and gives, as it ought to do, the position of the cusp.

\NFolio{S2}{475}(99) Finally, for sections parallel to the plane of the discriminant and lying below it, making \(D=-k^2\), \(t^2=\frac{1+\phi}{3-\phi}\), we obtain in like manner
\[\begin{gathered} z=kt\frac{3t^2-1}{5t^2+1}, \quad x=k^3t\frac{(t^2+1)^4}{4(5t^2+1)^3}, \quad \frac{\delta x}{x}=\frac{(t^2-1)(15t^2-1)}{t(t^2+1)(5t^2+1)}\delta t, \\ \frac{\delta z}{z}=\frac{(t^2+1)(15t^2-1)}{t(3t^2-1)(5t^2+1)}\Sic{424}, \\ \delta x=\frac{k^3}{4}\frac{(t^2-1)(15t^2-1)(t^2+1)^3}{(5t^2+1)^4}\Sic{425}, \quad \delta z=k\frac{(15t^2-1)(t^2+1)}{(5t^2+1)^2}\Sic{426}, \\ \frac{\delta x}{\delta z}=\frac{k^2}{4}\frac{(t^2-1)(t^2+1)^2}{(5t^2+1)^2}. \end{gathered}\]

When \(t^2=\frac{1}{15}\) there will be an ordinary cusp, and when \(t^2=1\), \(\frac{\delta x}{\delta z}=0\).

There will therefore be three branches,---one corresponding to the values of \(t\) between \(-\surd(\frac{1}{15})\) and \(+\surd(\frac{1}{15})\), the other two to values of \(t\) between these limits and \(-\) and \(+\) infinity respectively. The middle branch passes through the origin, where it undergoes an inflexion, and comes to a cusp at a finite distance from the origin in two opposite quadrants. The connected branch at each cusp crosses the axis of \(x\), sweeps convexly towards the axis of \(z\), arrives at a minimum distance from it, and then goes off to infinity.

The value \(\frac{1}{15}\) for \(t^2\) corresponds to \(-\frac{3}{4}\) for \(\phi\), and gives, as it ought to do, the cusp-node. In fact the values \(\phi=-\frac{3}{4}\), \(\phi=-2\) correspond respectively to a cuspidal and to a cusp-nodal line in the limiting surface whose sections we have been considering.

When the cutting plane is that of \(D\) itself, the section becomes a double cubic parabola and a single cubical parabola crossing each other at the origin.

\NFolio{S2}{476}\Head{DESCRIPTION OF THE FIGURES.}
\Head{\textsc{Figure I.}.}
The \((\epsilon, \eta)\) equation is \((1,\penalty300  \epsilon,\penalty300  \epsilon^2,\penalty300  \eta^2,\penalty300  \eta,\penalty300  1)(x,\penalty300  y)^5=0\), of which two roots are always imaginary; its extreme criteria are 0, 0; its middle criteria \(\epsilon^4-\epsilon\eta^2\), \(\eta^4-\eta\epsilon^2\),
\[p=\epsilon\eta-1, \quad \sigma=(\epsilon^3-\eta^2)(\epsilon^2-\eta^3).\]

Points \((p, \sigma)\) above the discriminatrix indicate 2 pairs of associated roots in the \((\epsilon, \eta)\) equation.

Points \((p, \sigma)\) on the discriminatrix indicate 2 equal roots in the \((\epsilon, \eta)\) equation.

Points \((p, \sigma)\) under the discriminatrix indicate 3 solitary roots in the \((\epsilon, \eta)\) equation.

Points \((p, \sigma)\) above the equatrix indicate \(\epsilon\), \(\eta\) real and unequal.

Points \((p, \sigma)\) on the equatrix indicate \(\epsilon\), \(\eta\) equal.

Points \((p, \sigma)\) under the equatrix indicate \(\epsilon\), \(\eta\) imaginary and conjugate.

Points \((p, \sigma)\) above the loop of the indicatrix indicate middle criteria not \emph{both} positive.

Points \((p, \sigma)\) on the loop of the indicatrix indicate middle criteria of opposite signs.

Points \((p, \sigma)\) under the loop of the indicatrix indicate middle criteria not \emph{both} negative.

The discriminatrix is a closed curve, the \emph{whole} of which is figured, and is shaped somewhat like a harp: it has a cusp of the fourth order at the origin.

The equatrix consists of two branches coming together at a cusp at the distance 1 from the origin; the upper branch touches the horizontal axis at the origin; the lower branch, after touching the discriminant\Sic{427} at a single point, sweeps out from and round it, cutting the vertical axis at the distance 4 below the origin. Both branches go off to infinity to the right, and lie completely under the horizontal axis. Where the lower branch touches the discriminatrix, the discriminant of the \((\epsilon, \eta)\) equation passes through zero without changing its sign.

The indicatrix consists of a single branch extending indefinitely in both directions. It passes from infinity below and to the left until, at the distance 1 from the origin, it touches the axis, which at the origin it crosses at an angle of \(45^\circ\), after which it goes off to infinity in the positive direction. Its \emph{loop} extends from \(p=0\) to \(p=-1\). The two portions of it figured join on together, coming to a maximum at a great distance below the horizontal axis. The narrow tract marked “Region of Real parameters” is that portion of the harp-shaped space for which alone, \(\epsilon\), \(\eta\) being \emph{real}, the \((\epsilon, \eta)\) equation can have more than one real root. The areas of each of the three regions into which the discriminatrix is divided by the equatrix and indicatrix may readily be expressed numerically in terms of algebraic and inverse circular functions only.

I am indebted to Gentleman Cadet S. L. Jacob, of the Royal Military Academy, for the tracing of the curves of which the Figure is a somewhat imperfect reproduction.

\Head{\textsc{Figure II.}}
Described in text, p. 465, etc.

\NFolio{S2}{477}\Head{CONTENTS.}
\noindent \begin{center}\begin{tabular}{@{}r@{\enspace}>{\raggedright}p{128mm}@{\quad}r@{}} &  & \textsc{Arts.}\\[2pt]
1. & Proof (up to fifth degree inclusive) of Newton's Rule for obtaining an inferior limit to the number of real\Sic{428} roots in an equation & 1---9\\[2pt]
2. & Theory of the equation \((1, \epsilon, \epsilon^2, \eta^2, \eta, 1)(x, y)^5\) and conjugate equations & 10---14\\[2pt]
3. & Theory of per-rotatory and trans-rotatory circulation & 15---16\\[2pt]
4. & On an inferior\Sic{429} limit to the number of real roots in superlinear equations & 17---20\\[2pt]
5. & On the probable value of the above limit & 21---30\\[2pt]
6. & On the reduction of the general equation of the fifth degree to its canonical form & 31---44\\[2pt]
7. & Geometrical representation of the mutual limitations of the basic invariants of Quintic forms, and of the cause of the absence of the same for Quartic forms & 45---54\\[2pt]
8. & On the invariantive criteria for determining the nature of the roots of such equation & 55---74\\[2pt]
9. & On an endoscopic representation of the above criteria & 75---83\\[2pt]
10. & Geometrical determination of the arbitrary constant (limited) of the third criterion by means of one of the principal sections of the limiting surface of invariants & 84---88\\[2pt]
11. & On the forms of the other principal sections of the same & 89 to end\end{tabular}\end{center}

\Head{\textsc{Supplemental References.}}
Proposed new reduced forms for binary quartics and ternary cubics (note \({}^{11}\)).

Theorem on the imaginary roots of odd-degreed equations (note \({}^{26}\)).

Concordance between Hermite's invariants and those of the memoir (note \({}^{34}\Sic{430}\)).

Identification of the latter with the corresponding numbered Tables of Professor Cayley (note \({}^{39}\) (\(h\)) (\(i\))).

Proof that every invariant of a quintic is a rational integral function of the four basic invariants (note \({}^{35}\Sic{431}\)).

Invariantive conditions for certain special forms of quintics (note \({}^{37}\Sic{432}\)).

Conditions necessary in order that an infinitesimal variation of the coefficients of an equation may be accompanied with a change of character in the roots (note \({}^{43}\Sic{433}\)).

Schläfli's theorem (proof and extension of) (note \({}^{52}\Sic{434}\)).

On a number of cases capable of arising under Sturm's theorem, and on certain questions of probability (note \({}^{61}\Sic{435}\)).

All the invariants of a binary form vanish when more than half the roots are equal to one another, art. 48.

Identification of section of limiting surface of invariants as a variety of the sixteenth species in Plücker's enumeration of quartic curves with two multiple points, art. 92\Sic{436}.

\NFolio{S2}{478}\FigLine{\Fig{S2_478}{\textsc{Figure I.}}}
\NFolio{S2}{479}\FigLine{\Fig{S2_479}{\textsc{Figure II.}}}

\UnitStart{75}{PAPER 75}{75. On a Special Class of Questions on the Theory of Probabilities}
\NFolio{S2}{480}\PaperTitle{On a Special Class of Questions on the Theory of Probabilities}
\SourceLine{\emph{Birmingham British Association Report} (1865), p. 8.}
\textsc{After} referring to the nature of geometrical or local probability in general, the author of the paper drew attention to a particular class of questions partaking of that character in which the condition whose probability is to be ascertained is one of pure form. The chance of three points within a circle or sphere being apices of an acute or obtuse-angled triangle, or of the quadrilateral formed by joining four points, taken arbitrarily within any assigned boundary, constituting a reentrant or convex quadrilateral, will serve as types of the class of questions in view. The general problem is that of determining the chance that a system of points, each with its own specific range, shall satisfy any prescribed condition of form. For instance, we may suppose two pairs of points to be limited respectively to segments of the same indefinite straight line: the chance of their anharmonic ratio being under or over any prescribed limit will belong to this category of questions, to which, provisionally, the author proposed to attach the name of form-probability. In questions of form-probability, in which all the ranges are either collinear segments or coplanar areas, or defined portions of space, rules may be given for transforming the data, so as to make the required probability depend on one or more probabilities of a simpler kind, leading to summations of an order inferior by two degrees to those required by the methods in ordinary use. Thus Mr Woolhouse's question relating to the chance of a triangle within a circle or sphere being acute can be made to depend upon an easy simple integration, the solutions heretofore given of this problem involving complicated triple integrals. It was shown, as a further illustration, that the form-probability of a group of points all ranging over the same triangle remains unaltered when the range of one of them is limited to any side of the triangle chosen at will, and, again, (for convenience of expression distinguishing the contour into a base and two sides) will be the mean of the two probabilities resulting from limiting one \NFolio{S2}{481}point to range over either side with uniform probability, and simultaneously therewith a second point of the group over the base, with a probability varying as its distance from that end of the base in which it is met by the side. An analogous rule can be given for transforming the form-probability of a group limited to any the same parallelogram. So again for a group of points ranging over a plane figure bounded by any curvilinear contour. The problem may be transformed by supposing two of the points of the group to range on the contour itself, according to a law which may be expressed by saying that the probability of their being found on any arc shall vary as the product of the segment included between the arc and its chord, multiplied by the time of describing the arc about any centre of force arbitrarily chosen within or upon the contour,---a theorem which, accepting the idea of negative probability, admits also of extension to the case of a centre of force exterior to the contour.

Among other problems which the author readily resolves by aid of his principle of transformation, may be mentioned that of determining the mean value of a triangle whose angles are taken at random anywhere within a given triangle, parallelogram, ellipse, or ellipsoid. In this description of questions a peculiar difficulty arises, from the fact that the figure which is to be integrated in order to determine the numerator of the fraction which gives its mean value must always be taken positive, whereas its algebraical expression will repeatedly change its sign, according to a more or less complicated law. This quality of the analytical exponent of the arithmetical value of the figure constitutes, in fact, a sort of polarization which has to be got rid of; and the depolarizing process is effected with great ease by virtue of the simplified form impressed upon the data by the method set forth in the paper.

The author further took occasion briefly to allude to the form in which his own problem of four and Mr Woolhouse's problem of three points were originally proposed, viz. in each case without a specified boundary, and to express his opinion that the principle which had been applied to them, and in which he had formerly acquiesced, was erroneous, as it could be made to lead to contradictory conclusions, and must be abandoned. He was strongly inclined to believe that, under their original form, these questions do not admit of a determinate solution.

\UnitStart{76}{PAPER 76}{76. Note on the Necessary and Sufficient Conditions for Distinguishing the Case in Which All the Roots of an Equation of the Fifth Degree Are Real}
\NFolio{S2}{482}\PaperTitle{Note on the Necessary and Sufficient Conditions for Distinguishing the Case in Which All the Roots of an Equation of the Fifth Degree Are Real}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lx}. (1865), pp. 759--761.}
In a communication I previously had the honor of making to the Academy, I defined three invariants of a binary form of the fifth degree, which I called \(J\), \(D\), \(L\), with \(D\) being the discriminant.

As for \(J\) and \(L\), there is another very straightforward method that suffices to define them.

If we suppose that the given function has been put in the form
\[(ax+by)^5+(cx+dy)^5+(ex+fy)^5,\]
and write
\[(ad-bc)^5=A, \quad (cf-de)^5=B, \quad (eb-fa)^5=C,\]
we will have
\[\begin{aligned} J&=A^2+B^2+C^2-2AB-2AC-2BC, \\ L&=A^2B^2C^2. \end{aligned}\]
From \(J\) and \(L\) we form a new invariant, which I have called \(\Lambda\), such that \(\Lambda=2^{11}L-J^3\).

Then, when \(D\) is positive, we know that the necessary and sufficient conditions for all the roots to be real are that \(J\) and \(\Lambda+\mu JD\) be both negative, where \(\mu\) is a numerical quantity that may be chosen at will, provided it does not fall outside the interval bounded by 1 and \(-2\).

We see, then (something unheard of in such investigations until now), that one of the three \emph{criteria} can vary between fixed limits.

But we get much too narrow an idea of the nature of this indeterminacy if we restrict ourselves to invariants (such as \(\Lambda\)) of the twelfth degree in the coefficients of the given function to serve in this way as the third criterion.

In place of \(\Lambda+\mu JD\) we may substitute any rational and integral function of \(J\), \(K\), \(L\), with \(K\) standing for the quantity \(A^2BC+AB^2C+ABC^2\). The function is to be \NFolio{S2}{483}homogeneous in \(J\), \(K^{\frac{1}{2}}\), \(L^{\frac{1}{3}}\), namely \(F(J, K, L)\), and must satisfy certain conditions that I will give. Let us write
\[J=\theta^2-4\theta, \quad K=\theta^2+2\theta, \quad L=\theta^2.\]
Then \(F\) becomes a function of \(\theta\), and the necessary and sufficient conditions for \(F\) (taken with the appropriate sign) to be a good third criterion (in place of \(\Lambda\)) are these: after discarding all the roots of \(F\) that occur an even number of times, one of the roots left is equal to \(-4\), but no other lies outside the limits 0 and 12.

Thus, for example, we can use (as a criterion) an invariant of the sixteenth degree in the coefficients that contains two variable parameters. This leads us to a very interesting question of algebra: what conditions must these two parameters satisfy for the invariant to serve as a good criterion? The problem can be solved by geometrical considerations, and I will return to it on another occasion. As an example of how to test any given criterion, I will take the function that M. Hermite found by a method of his own and was so kind as to communicate to me.

In my notation this function is
\[18L^2-JKL-K^3;\]
on making the substitutions I mentioned, this quantity becomes
\[-2\theta^3(\theta^3+2\theta^2-7\theta+4)=-2(\theta+4)(\theta-1)^2\theta^3,\]
where we see that there is a root \(-4\), and that the other roots of odd multiplicity, that is, those belonging to the factor \(\theta^3\), do not lie outside the limits 0, 12.

Similarly, we can prove more generally that
\[(2L^2-K^3)+\mu(16L^2-JKL)\]
will serve as a good criterion, provided that \(\mu>-\frac{1}{9}\).

For example, putting \(\mu=1\) brings us back to M. Hermite's criterion; putting \(\mu=0\), we find the criterion \(2L^2-K^3\); and putting \(\mu=\infty\), we find \(16L^2-JKL\), equivalent to the single factor \(16L-JK\), which in turn can be expressed in the form
\[\frac{\Lambda+JD}{128}\text{ (for }D=J^2-128K);\]
we see at once that since 1 is included, as an endpoint, between the limits 1 and \(-2\), \(\Lambda+JD\), and consequently \(16L-JK\), must serve as a good criterion.

It is easy to see that the form \((2L^2-K^3)+\mu(16L^2-JKL)\), with \(\mu>-\frac{1}{9}\), is only a particular solution of the problem of finding the most general criterion of degree 24 in the coefficients. This will contain 5 variable parameters, that is, 2 fewer than the number of compositions of the number 6 that we can make with the elements 1, 2, 3.

\UnitStart{77}{PAPER 77}{77. Theorem of Arithmetic}
\NFolio{S2}{484}\PaperTitle{Theorem of Arithmetic}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lx}. (1865), pp. 1011--1012.}
Let \(F(a,\penalty300  b,\penalty300  c,\penalty300  d)\) stand for the quantity
\[a^2d^2+4ac^3+4db^3-3b^2c^2-6abcd;\]
let \(b\), \(c\) be two \emph{positive} quantities satisfying the equation
\[F(a, b, c, d)=0.\]
Let us write the cubic equation in \(x\)
\[F(a, x, c, d)=0,\]
and let \((b, b_1)\) be the two positive roots of this equation. Similarly, let us write
\[F(a, b_1, x, d)=0,\]
and let \((c, c_1)\) be its two positive roots; likewise set
\[F(a, x, c_1, d)=0,\]
whose two positive roots are \((b_1, b_2)\), and so on. We will thus find two infinite series: \(b\), \(b_1\), \(b_2\), \(b_3\ldots\); \(c\), \(c_1\), \(c_2\ldots\).

Now I say: 1st, that if \(b\) is greater than \(b_1\), each of the two series will decrease continually, and if, on the contrary, \(b\) is less than \(b_1\), each will increase continually. Further, I say: 2nd, that in both cases the quantities \(b\) will tend to \({}^3\surd(a^2d)\) and the quantities \(c\) to \({}^3\surd(ad^2)\) as their limits. Let us write \({}^3\surd(a^2d)-b_n=\beta_n\), \({}^3\surd(ad^2)-c_n=\gamma_n\). I say: 3rd, that as \(\beta_n\) and \(\gamma_n\) become infinitesimal when \(n\) is infinite, the differences \(\beta_n-\gamma_n\), \(\beta_n-\beta_{n-1}\), \(\gamma_n-\gamma_{n-1}\) will become infinitesimal in comparison with \(\beta_n\) and \(\gamma_n\).

Notice that \(F(a,\penalty300  b,\penalty300  c,\penalty300  d)\) is a binary discriminant of the third order. There is a corresponding general theorem for the binary discriminant of any order.

\UnitStart{78}{PAPER 78}{78. Correction and Proof of a Theorem of Arithmetic Given in the Compte Rendu of May 15}
\NFolio{S2}{485}\PaperTitle{Correction and Proof of a Theorem of Arithmetic Given in the Compte Rendu of May 15}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lx}. (1865), pp. 1121--1125.}
An error slipped into the statement I recently had the honor of giving in the \emph{Comptes Rendus}; I hasten to correct it and at the same time to add the proof of the theorem to which it relates.

Consider the cubic equation
\[\phi u=au^3+3bu^2+3cu+d=0.\]
Suppose that \(a\), \(b\), \(c\), \(d\) are all positive. It is obvious that if the roots are all real and distinct, we may vary either \(b\) or \(c\) by an infinitesimal amount at will without the roots ceasing to be real. But when \(\phi\) has two equal roots \(\rho\), if we write
\[\phi u+3\delta b.u^2=0,\]
then to determine whether the roots are still all real we must consider the equation
\[\phi''\rho.\frac{(d\rho)^2}{2}+3\delta b.\rho^2=0,\]
and the roots will remain real or not according as \(-\phi''\rho\) and \(\delta b\) have the same or opposite signs. Similarly, whether the roots of the equation
\[\phi u+3\delta c.u=0\]
are real depends on whether \(-\phi''\rho\) and \(\delta c.\rho\) have the same sign or not. That is, since \(\rho\) is necessarily negative, when \(\phi u\) has two equal roots, it will always be possible to keep the three roots real by decreasing either \(b\) or \(c\) by an infinitesimal amount. If decreasing \(b\) does this, decreasing \(c\) will not, and \emph{vice versâ}; that is, if we decrease one of the quantities \(b\), \(c\), say \(b\), and increase the other, \(c\), the roots remain real; on the other hand, if we increase \(b\) and decrease \(c\), two of the roots become imaginary.

I have supposed that only two of the roots of \(\phi\) are equal; if all three are equal, things go differently, for then we will have \NFolio{S2}{486}not only \(\phi\rho=0\), \(\phi'\rho=0\), but also \(\phi''\rho=0\), and on varying \(b\) and \(c\) at the same time we find
\[\phi'''\rho.\frac{(\delta\rho)^3}{6}+3\delta b.\rho^2+3\delta c.\rho=0.\]
So if we take either \(\delta b=0\) or \(\delta c=0\), it would be impossible to prevent two of the three roots from becoming imaginary. To keep these three roots real, we must take \(\delta b.\rho+\delta c=\theta\), where \(\theta\) is either zero or an infinitesimal quantity of a certain degree \(i\) \emph{at least} relative to \(\delta b\) or \(\delta c\); the reality of these roots will then depend on whether \(2\delta b.\rho+\delta c\) has the opposite sign to \(\phi'''\rho\), that is, whether it is negative. Thus \(\delta c\), and consequently \(\delta b\), will be positive, and at the same time \(\frac{\delta b}{\delta c}\rho+1\) will be infinitesimally close to zero.

Now let us start with the equation \(\phi u=0\) having two equal roots, and suppose it is \(b\) that can be decreased without introducing imaginary roots. Let us go on decreasing \(b\) as long as we can, that is, until \(\phi u\) again has two equal roots. At that point we can no longer decrease \(b\), but we can decrease \(c\) without losing any real roots, and go on decreasing it until two of the roots become equal. Then we must start again with \(b\), and so on, taking \(c\) and \(b\) in turn. I say that if we continue these operations neither \(b\) nor \(c\) can become zero, for in that case we know that the equation in \(u\) could have only one real root. We must remember, in fact, that if \(b\) became zero, \(c\) would be positive, and \emph{vice versâ}. Moreover, since the variations of \(b\) and \(c\) are not simultaneous, it is obvious that we cannot land \emph{exactly} on the case of three equal roots. Thus, starting with \(b\) and \(c\), we arrive at a double series extending to infinity, \(bc\), \(b_1c_1\), \(b_2c_2\), \(b_3c_3,\ldots\), in which all the \(b\)'s decrease and all the \(c\)'s decrease, but neither \(b\) nor \(c\) ever passes its own fixed limit. I have supposed it was \(b\) that began to decrease; if \(b\) cannot be decreased, we will necessarily be entitled to start with \(c\), and we will find the double series
\[cb, \quad {}_1c{}_1b, \quad {}_2c{}_2b,\ldots..\]
Thus we see that we can always form two pairs of series
\[\begin{array}{ll} b, b_1, b_2, b_3, \ldots, & c, c_1, c_2, \ldots, \\ c, {}_1c, {}_2c, {}_3c, \ldots, & b, {}_1b, {}_2b, \ldots, \end{array}\]
and that the equation
\[au^3+3xu^2+3yu+d=0\]
will have two equal roots when
\[x=b_i, \quad y=c_i,\]
or when
\[x=b_{i+1}, \quad y=c_{i},\]
\NFolio{S2}{487}and also when
\[x={}_ib, \quad y={}_ic,\]
or when
\[x={}_ib, \quad y={}_{i+1}c.\]

In one of the two pairs of series the \(b\)'s and the \(c\)'s will increase without limit, as it is easy to prove; in the other pair there will be a limit for the \(b\)'s and a limit for the \(c\)'s, toward which these quantities tend continually.

The condition for \(au^3+3xu^2+3yu+d=0\) to have two equal roots will be
\[a^2d^2+4ay^3+4dx^3-3x^2y^2-6adxy=0,\]
say \(F(x, y)=0\).

Supposing this equation to be satisfied by the positive values \(x=b\), \(y=c\), we write, to find the first pair of series,
\[\begin{array}{llll} F(x, c)=0, & \text{will give } & x=b, x=b_1, & b_1\text{ being positive,} \\ F(b_1, y)=0, & \text{will give } & y=c, y=c_1, & c_1\text{ being positive,} \\ F(x, c_1)=0, & \text{will give } & x=b_1, x=b_2, & b_2\text{ being positive,} \end{array},\]
and so on. In this way we can find the series \(b\), \(b_1\), \(b_2\), \(\ldots\), \(c\), \(c_1\), \(\ldots\), and similarly the other pair.

It will also be noticed that these series are generated by solving quadratic equations, since in the cubic equations \(F(x, A)=0\), or \(F(B, y)=0\), in question, one of the roots is always known in advance.

It remains only to fix the value of the limit of each decreasing series, which is very easy. For if \(b_n\) differs infinitesimally from \(b_{n+1}\), two roots of \(F(x, c_n)\) will be infinitesimally close to one another, that is, the discriminant of \(F\) will be infinitesimally close to zero.

Now the discriminant in \(b\) of the discriminant
\[a^2d^2+4ac^3+4db^3-3b^2c^2-6abcd\]
is easily found (up to a positive numerical factor) to be equal to \((ad^2-c^3)^3\). Thus the limit of \(c_n\), as \(n\) becomes infinite, must be \({}^3\surd(ad^2)\); similarly, the limiting value of \(b_n\) will be \({}^3\surd(a^2d)\), so that, as we might have guessed \emph{à priori}, the limiting form of the function \(\phi u\) is the one in which all three roots become equal.

Thus we see that the limiting values of the \(b\)'s and the \(c\)'s are independent of the initial value of either. We also see that this theorem lets us approach the cube roots of any given number and its square continually, \emph{without trial and error} and by no other means than extracting the positive root in each of an infinite series of \emph{quadratic} equations. All we need do is start with the equation
\[\phi u=(u+\lambda)^2\left(u+\frac{D}{\lambda^2}\right),\]
\NFolio{S2}{488}where \(\lambda\) is arbitrary. This will give
\[a=1, \quad d=D, \quad 3b=2\lambda+\frac{D}{\lambda^2}, \quad 3c=\lambda^2+\frac{2D}{\lambda}.\]
Then one or the other of the two pairs of series starting from the given values of \(b\), \(c\) will necessarily have \({}^3\surd(D)\) and \({}^3\surd(D^2)\) as their respective limits.

Since \(b\) and \(c\) decrease continually to their respective limits, we see that the theorem assumes that when the equation
\[a^2d^2+4ac^3+4db^3-6abcd-3b^2c^2=0\]
is satisfied by positive values \(a\), \(b\), \(c\), \(d\), we must have
\[b>{}^3\surd(a^2d), \quad c>{}^3\surd(ad^2).\]
This is very simple to confirm. For if we treat it as an equation in \(b\), then, since a positive root exists, all the roots will be real; so the discriminant in \(b\) will be negative, that is, \((ad^2-c^3)^3\) will be negative. Consequently \(c^3>ad^2\), and we prove \(b^3>a^2d\) in the same way.

Using the principles explained above, we can prove without difficulty that if \({}^3\surd(a^2d)\) and \({}^3\surd(ad^2)\) are the limits of \(b_n\) and \(c_n\), then on writing
\[\beta_n={}^3\surd(a^2d)-b_n, \quad \gamma_n={}^3\surd(ad^2)-c_n,\]
\(\frac{\beta_{n+1}-\beta_n}{\beta_n}\) and \(\frac{\gamma_{n+1}-\gamma_n}{\gamma_n}\) will both be infinitesimal when \(n\) becomes infinite; and further, under the same assumption, \(\frac{{}^3\surd(d)\beta_n-{}^3\surd(a)\gamma_n}{\beta_n\text{ or }\gamma_n}\) will be infinitesimal.

I take the liberty of adding that the theorem given here arises quite naturally from a thorough study I have recently had occasion to make of the conditions that a variation of a rational function must satisfy if it is not to lead to a loss of real roots. M. Hermite, it seems to me, was the first to use the great principle of the variation of coefficients in studying the nature of algebraic forms. In pursuing this theory in detail, I have already succeeded, with its help, in establishing Newton's theorem for finding imaginary roots through the seventh degree inclusive, and it is very likely that before long someone (whether I or someone else) will succeed in establishing this great theorem in all its generality for equations of any degree.

\UnitStart{79}{PAPER 79}{79. On Limits to the Number of Real Roots of Algebraic Equations}
\NFolio{S2}{489}\PaperTitle{On Limits to the Number of Real Roots of Algebraic Equations}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lx}. (1865), pp. 1261--1263.}
I have the honor of submitting to the Academy a theorem I have quite recently succeeded in establishing by the simplest analysis. It will be seen to include as a particular case Newton's celebrated theorem, which its author gave without proof and which has not been proved to this day, despite the efforts of a Maclaurin, a Waring, and an Euler. Let \(fx\) be a rational and integral function of \(x\). Let \(c_0\), \(nc_1\), \(\frac{1}{2}n(n-1)c_2\), \(\ldots\), \(c_n\) be the coefficients of the successive powers of \(x\) in \(f(x+p)\). Write
\[C_0=c_0^2, \quad C_1=c_1^2-c_0c_2, \quad C_2=c_2^2-c_1c_3, \ldots, C_n=c_n^2.\]
We may then say that with each lowercase letter \(c_r\) there is associated an uppercase letter \(C_r\), and likewise, with each succession \(c_r\), \(c_{r+1}\) of lowercase letters there is associated a succession \(C_r\), \(C_{r+1}\) of uppercase letters. When these successions both form permanences, that is, when the products \(c_r.c_{r+1}\) and \(C_r.C_{r+1}\) are both positive, we may say that the compound succession \(\begin{pmatrix} c_rc_{r+1} \\ C_rC_{r+1} \end{pmatrix}\) forms a double permanence. Taking in this way all the simultaneous successions supplied by these two sequences, we will get a certain number of these permanences, which we can call the number of double permanences belonging to \(p\).

\emph{Now I say that if \(p\) is greater than \(q\), the difference between the number of double permanences belonging to \(p\) and the number of these permanences belonging to \(q\) will never be negative, and will, moreover, give a superior limit to the number of real roots between \(p\) and \(q\).}

If we take \(p\) equal to zero and \(q\) equal to \(-\infty\), it is obvious that the number of double permanences belonging to \(-\infty\) is zero, for all the simple successions in \(f(-\infty)\) are variations.

\NFolio{S2}{490}Thus, calling the coefficients of \(fx\), say \(c_0\), \(c_1\), \(c_2, \ldots\), \(c_n\), the \emph{Cartesian sequence}, and calling \(C_0\), \(C_1\), \(C_2,\ldots\), \(C_n\), formed as described above, the \emph{Newtonian sequence} belonging to \(fx\), we can affirm that a superior limit to the number of negative roots of an equation is the number of double permanences given by combining the Cartesian sequence with the Newtonian sequence. Consequently, on changing \(x\) to \(-x\), we see likewise that a superior limit to the number of positive roots of the same equation is the number of simultaneous successions consisting of a Newtonian permanence associated with a Cartesian variation. This is, in other words, Newton's complete theorem, as we can verify by consulting the \emph{Universal Arithmetic}.

It is easy to see that for the form \(f(x+p)\) the elements \(c_0\), \(c_1\), \(\ldots\), \(c_n\) from which we form \(C_0\), \(C_1\), \(\ldots\), \(C_n\) are nothing other than the quantities (taken in reverse order)
\[fp, \quad \frac{f'p}{n}, \quad \frac{f''p}{n(n-1)}, \quad \frac{f'''p}{n(n-1)(n-2)}, \ldots, \frac{f^{(n)}p}{n(n-1)\ldots 1}.\]
But we are by no means confined to this particular sequence of values for the elements. I find that as elements we can take a system of numerical multiples of \(fp\), \(f'p\), \(f''p\), \(\ldots\) involving two arbitrary parameters, one of which, however, is limited by the size of \(n\). For example, we can simply take the two series to be
\[\begin{array}{llll} fp, & f'p, \ldots, & f^{(n-1)}p, & f^{(n)}p, \\ Tp, & T_1p, \ldots, & T_{n-1}p, & T_np, \end{array}\]
where \(T_rp\) means
\[(f^{(r)}p)^2-f^{(r-1)}p.f^{(r+1)}p.\]

Then the number of double permanences in these two sequences, less the corresponding number when we write \(q\) for \(p\), will give, as before, a superior limit to the number of real roots of \(fx\) between \(p\) and \(q\). And we should notice that sometimes one method, sometimes the other, will give the better limit, except in the cases \(n=2\) and \(n=3\), where the first method is always preferable.

Thus we see that we can replace Fourier's rule with one in which the functions he uses are paired with quadratic combinations of themselves, forming two systems, one effectively fixed, the other variable. I will not go into the details of the law governing this variation, because my sole purpose in making this communication is to make known the principles on which the proof of Newton's theorem rests, a proof that has eluded geometers for nearly two centuries.

\UnitStart{80}{PAPER 80}{80. Theorem of Elementary Algebra}
\NFolio{S2}{491}\PaperTitle{Theorem of Elementary Algebra}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lxi}. (1865), pp. 282--283.}
I ask permission to add the exact statement of the general theorem alluded to (without being stated precisely) in the \emph{Comptes Rendus} for the meeting of last June 19.

Let us call any one of the four combinations of signs
\[\begin{matrix} + & + \\ + & + \end{matrix} \quad \begin{matrix} + & + \\ - & - \end{matrix} \quad \begin{matrix} - & - \\ + & + \end{matrix} \quad \begin{matrix} - & - \\ - & - \end{matrix}\]
a \emph{double permanence}, and any one of the combinations
\[\begin{matrix} + & - \\ + & + \end{matrix} \quad \begin{matrix} + & - \\ - & - \end{matrix} \quad \begin{matrix} - & + \\ + & + \end{matrix} \quad \begin{matrix} - & + \\ - & - \end{matrix}\]
a \emph{varia permanence}.

Let \(fx=0\) be an algebraic equation of degree \(n\), and let \(\nu\) be a real quantity not lying \emph{inside} the limits 0, \(-n\) (the limits themselves, of course, are not excluded). Let \(f^rx\) stand for \(\frac{d^r}{dx^r}fx\), and \(G_rx\) for the quantity
\[(f^rx)^2-\frac{\nu+r-1}{\nu+r}f^{r-1}x.f^{r+1}x.\]
Let us form the simultaneous progression
\[\left.\begin{array}{llll} fx, & f^1x, & f^2x, \ldots, & f^nx; \\ Gx, & G_1x, & G_2x, \ldots, & G_nx. \end{array}\right\} \tag{P}\]

Then I say: 1st, that as \(x\) increases from \(\lambda\) to \(\mu\), the number of double permanences in (P) cannot decrease, and the number of \emph{varia} permanences cannot increase;

2nd, that the number of real roots of \(fx\) between \(\lambda\) and \(\mu\) cannot exceed either the number of double permanences gained or the number of \emph{varia} permanences lost by (P) as \(x\) passes from \(\lambda\) to \(\mu\).

\NFolio{S2}{492}3rd, we may add that the difference between the first and the second, or between the first and the third, of these numbers will always be an \emph{even} number.

To recover Newton's theorem given in the chapter entitled \emph{De formâ æquationis} in the \emph{Universal Arithmetic}, as it applies to the limit to the number of negative roots of \(fx\), we take \(\nu=-n\), \(\lambda=-\infty\), \(\mu=0\) and count the double permanences gained. As it applies to the limit to the number of positive roots, we take \(\nu=-n\), \(\lambda=0\), \(\mu=\infty\) and count the \emph{varia} permanences lost. We thus get a rule that is indeed identical to Newton's, namely that, on writing
\[fx=ax^n+nbx^{n-1}+\frac{1}{2}n(n-1)cx^{n-2}+\ldots,\]
the simultaneous progression
\[\left.\begin{array}{llll} a, & b, & c, \ldots, & l, \\ a^2, & b^2-ac, & c^2-bd, \ldots, & l^2 \end{array}\right\} \tag{Q}\]
gives limits to the numbers of negative and positive roots of \(fx\), the former through its double permanences and the latter through its \emph{varia} permanences.

I add that if we write \(fx\) in the much more general form
\[ax^n+\frac{\nu}{i+1}bx^{n-1}+\frac{\nu(\nu+1)}{(i+1)(i+2)}cx^{n-2}+\frac{\nu(\nu+1)(\nu+2)}{(i+1)(i+2)(i+3)}dx^{n-3}+\ldots,\]
or in the form
\[ax^n-\frac{\nu}{i+1}bx^{n-1}+\frac{\nu(\nu+1)}{(i+1)(i+2)}cx^{n-2}-\frac{\nu(\nu+1)(\nu+2)}{(i+1)(i+2)(i+3)}dx^{n-3}+\ldots,\]
according as \(\nu\) is positive or negative, then, provided that \(i\) is a positive integer and \(\nu\) is any real quantity not lying \emph{inside} the limits \(i\), \(-n\), the progression (Q) still serves, as before, to limit the total numbers of negative and positive roots of \(fx\).

As a particular corollary, we infer that under the assumed conditions the hypergeometric function
\[x^n+\frac{\nu}{i+1}x^{n-1}+\frac{\nu(\nu+1)}{(i+1)(i+2)}x^{n-2}+\frac{\nu(\nu+1)(\nu+2)}{(i+1)(i+2)(i+3)}x^{n-3}+\ldots\]
(except when \(\nu\) is \(-n\) and \(i\) is 0, in which case the function becomes an exact power) can never have more than a single real root.

\UnitStart{81}{PAPER 81}{81. On Newton's Rule for the Discovery of Imaginary Roots of Equations}
\NFolio{S2}{493}\PaperTitle{On Newton's Rule for the Discovery of Imaginary Roots of Equations}
\SourceLine{\emph{Proceedings of the Royal Society of London}, \textsc{xiv}. (1865), pp. 268--270.}
\textsc{In} the first part of my “Trilogy of Algebraical Researches,” printed in the \emph{Philosophical Transactions}, will be found a proof of Newton's Rule for the discovery of imaginary roots carried as far as equations of the 5th degree inclusive. The method, however, therein employed offered no prospect of success as applied to equations of the higher degrees. I take this opportunity, therefore, of announcing that I have recently hit upon a more refined and subtle method and idea, by means of which the demonstration has been already extended to the 6th degree, and which lends itself with equal readiness to equations of all degrees. Ere long I trust to be able to lay before the Society a complete and universal proof of this rule---so long the wonder and opprobrium of algebraists. For the present I content myself with stating that the new method consists essentially, first, in the discerption of the question as applied to an equation of any specified degree into distinct cases, corresponding to the various combinations of signs that can be attached to the coefficients; secondly, in the application of the fecund principle of variation of constants, laid down in the third part of my “Trilogy,” and, in particular, of the theorem that if a rational function of a variable undergoes a continuous variation flowing in one direction through any prescribed channel, then at the moment when it is on the point of losing real roots, not only must it possess two equal roots (a fact familiar to mathematicians as the light of day), but also its second differential, and the variation, when for the variable is substituted the value of such equal roots, must assume the same algebraical sign\Fn{The above is on the supposition that there is no ternary or higher group of equal roots.}. By aid of the processes afforded by this principle, which admits of an infinite variety of modes of application, according to the form imparted to the channel of variation, and constitutes in effect for the examination of algebraical forms an instrument of analysis as powerful as the \NFolio{S2}{494}microscope for objects of natural history, or the blowpipe for those of chemical research, the problem in view is resolved with a surprising degree of simplicity; so much so that, as far as I have hitherto proceeded with the inquiry, the computations, algebraical and arithmetical, which I have had occasion to employ may be contained within the compass of a single line. The new method, moreover, enjoys the prerogative of yielding a proof of the theorem in the complete form in which it came from the hands of its author (but which has been totally lost sight of by all writers, without exception, who have subsequently handled the question), namely, in combination with, and as supplemental to, the Rule of Descartes. On my mind the internal evidence is now forcible that Newton was in possession of a proof of this theorem (a point which he has left in doubt and which has often been called into question), and that, by singular good fortune, whilst I have been enabled to unriddle the secret which has baffled the efforts of mathematicians to discover during the last two centuries, I have struck into the very path which Newton himself followed to arrive at his conclusions.

Since the above note was sent in to the Society, I have completed the demonstration for the 7th degree, and in the course of the inquiry have had occasion to consider the conditions to be satisfied in order that a rational function of \(x\), with \(r\) equal roots \(a\), may undergo no loss of real roots for any assigned variation imparted to the function: for the theory of the 7th degree the case of three equal roots has to be considered, and the conditions in question are that the variation itself may contain the equal root \(a\), and that its first differential coefficient may have the contrary sign to that of the third differential coefficient of the function which it varies when \(a\) is substituted for \(x\)---a theorem which is, of course, capable of extension to the case of an equation passing through a phase of any number of equal roots\Fn{The above is on the supposition that one of the three equal roots remains unaffected in magnitude by the variation, whilst the other two change. If all three are to change simultaneously, infinitesimals beyond the first order and with fractional indices have to be brought into consideration; in that case, on making \(x=a\), the variation need not become absolutely zero, but must contain no infinitesimal of the first order. And a further limitation becomes necessary in addition to the conditions stated in the text, in order that no loss of real roots may be incurred in consequence of the variation.}.

\UnitStart{82}{PAPER 82}{82. On a Theorem Concerning Discriminants}
\NFolio{S2}{495}\PaperTitle{On a Theorem Concerning Discriminants}
\SourceLine{\emph{Proceedings of the Royal Society of London}, \textsc{xiv}. (1865), pp. 336--337.}
\textsc{Let} \(F(a,\penalty300  b,\penalty300  c,\penalty300  d) = a^2d^2 + 4ac^3 + 4db^3 - 3b^2c^2 - 6abcd\), and let \(a\), \(b\), \(c\), \(d\) be four quantities all greater than zero, which make this function vanish.

(1) The cubic equation in \(x\), \(F(a,\penalty300  x,\penalty300  c,\penalty300  d) = 0\), will have two positive roots \((b, b_1)\); so \(F(a,\penalty300  b_1,\penalty300  x,\penalty300  d)\) will have two such roots \((c, c_1)\), \(F(a,\penalty300  x,\penalty300  c_1,\penalty300  d)\) two such \((b_1, b_2)\), \(F(a,\penalty300  b_2,\penalty300  x,\penalty300  d)\) two such \((c_1, c_2)\), and so on \emph{ad infinitum}; we may thus generate the infinite series \(b_1c_1b_2c_2\ldots\).

Similarly, beginning with the equation \(F(a,\penalty300  b,\penalty300  x,\penalty300  d)\), and proceeding as above, we shall obtain a similar series, \(c'\), \(b'\), \(c''\), \(b''\ldots\); and combining the two together, and with the initial quantities \(b\), \(c\), we obtain a series proceeding to infinity in both directions \(\ldots b''c''b'c'bcb_1c_1b_2c_2\ldots\).

(2) The four quantities
\[\frac{\delta F}{\delta a}, \quad \frac{\delta F}{\delta b}, \quad \frac{\delta F}{\delta c}, \quad \frac{\delta F}{\delta d},\]
where \(F\) represents \(F(a,\penalty300  b,\penalty300  c,\penalty300  d)\), will present one or the other of the three following successions of sign,
\[\begin{matrix} + & - & + & - \\ - & + & - & + \\ 0 & 0 & 0 & 0 \end{matrix}\]

(3) When the last is the case, that is, when the differential derivatives all vanish, the quantities \(b\), \(c\) remain stationary in the above double infinite series; in the two other cases, the \(b\) quantities and \(c\) quantities \emph{continually} increase in one direction and \emph{continually} decrease in the other, the increase taking place in that direction in which we must read the successions of sign of the derivatives of \(F\) so as to begin with passing from plus to minus.

(4) To the increase of \(b\) and \(c\) there is no limit, but to the decrease of each there is a limit, namely \(a^{\frac{2}{3}}d^{\frac{1}{3}}\) and \(a^{\frac{1}{3}}d^{\frac{2}{3}}\) are the limits towards which the \(b\) and the \(c\) terms respectively converge.

I conclude with remarking that the above theorem is only a particular illustration, and the most simple that can be given, of a very wide theory relating to discriminants of all orders which springs as an immediate consequence from the principles involved in the theory of variation of algebraical forms referred to in the note which I had recently the honour of laying before the Society.

\UnitStart{83}{PAPER 83}{83. On Lambert's Theorem for Elliptic Motion}
\NFolio{S2}{496}\PaperTitle{On Lambert's Theorem for Elliptic Motion}
\SourceLine{\emph{Monthly Notices of the Royal Astronomical Society}, \textsc{xxvi}. (1865), pp. 27--29.}
\textsc{The} original demonstration by Lambert of the celebrated theorem which bears his name was a geometrical one, see \emph{Monthly Notices}, vol. \textsc{xxii}. p. 238, where this demonstration is reproduced by Mr Cayley. Lagrange has given no less than three distinct demonstrations of the same: one a sort of verification by aid of trigonometrical formulae, another founded on a property of integrals, and a third, perhaps the most remarkable of all, derived from the general expressions for the time in an orbit described about two centres of force varying according to the law of nature by supposing one of them to be situated in the orbit itself, and to become zero. Notwithstanding this plethora of demonstration, the following direct algebraical method of proving from the ordinary formulae for the time of a planet passing from one point to another, that, when the period is given, the time is a function only of the sum of the distances of these points from the centre of force, and of their distance from one another, may be deemed not wholly undeserving of notice.

Let \(\rho\), \(\rho'\) be the distances of the two positions from the Sun, \(c\) their distance from one another, \(v\), \(v'\) the true, \(u\), \(u'\) the excentric, \(m\), \(m'\) the mean anomalies thereunto corresponding, \(e\) the excentricity,
\[\omega = m - m', \quad s = \rho + \rho', \quad \Delta = \frac{1}{2}(s^2 - c^2):\]
then
\[\begin{gathered} \rho = 1 - e\cos u, \quad \rho' = 1 - e\cos u', \quad m = u - e\sin u, \quad m' = u' - e\sin u', \\ \rho\cos v = \cos u - e, \quad \rho\sin v = \surd(1 - e^2)\sin u, \\ \rho'\cos v' = \cos u' - e, \quad \rho'\sin v' = \surd(1 - e^2)\sin u', \\ c^2 = \rho^2 + \rho'^2 - 2\rho\rho'\cos(v' - v). \end{gathered}\]

\NFolio{S2}{497}Writing for brevity \(c\), \(c'\), \(s\), \(s'\), for \(\cos u\), \(\cos u'\), \(\sin u\), \(\sin u'\), and to avoid confusion putting also for the moment \(\bar{s}\), \(\bar{c}\) in place of the original \(s\) and \(c\), we have
\[\begin{gathered} \bar{s} = 2 - ec - ec', \quad \omega = u - u' - es + es', \\ \Delta = \rho\rho' + \rho\rho'\cos(v' - v) = 1 + cc' + ss' - 2e(c + c') + e^2(1 + cc' - ss'). \end{gathered}\]

Let \(J = \frac{d(\Delta, \bar{s}, \omega)}{d(e, u, u')}\); then \(J\) is the determinant
\[\begin{vmatrix} -2(c + c') + 2e(1 + cc' - ss'); & cs' - c's + 2es - e^2(cs' + c's); & c's - cs' + 2es' - e^2(cs' + c's) \\ -c - c'; & es; & es' \\ -s + s'; & 1 - ec; & -1 + ec' \end{vmatrix}.\]

Denoting this determinant by
\[\begin{vmatrix} A, & B, & C \\ D, & E, & F \\ G, & H, & K \end{vmatrix},\]
we find
\[\begin{aligned} (A, B, C) - 2H(D, E, F) + 2E(G, H, K) &= (0, B, -B), \\ (A, B, C) - 2K(D, E, F) + 2F(G, H, K) &= (0, -C, C), \end{aligned}\]
so that
\[J = \begin{vmatrix} A, & B, & C \\ 0, & B, & -B \\ 0, & -C, & C \end{vmatrix} = 0.\]

Hence restoring \(s\), \(c\), instead of \(\bar{s}\), \(\bar{c}\), it appears that \(d\omega\) is a linear function of \(ds\) and \(d\Delta\); that is, \(\omega\) is a function of \(s\) and \(\Delta\), or what is the same thing of \(s\) and \(c\), independent of \(e\). If then, when \(e = 1\), the corresponding values of \(\rho\), \(\rho'\), \(v\), \(v'\), \(u\), \(u'\) are \(r\), \(r'\), \(\theta\), \(\theta'\), \(\phi\), \(\phi'\), we have \(\cos\theta = -1\), \(\cos\theta' = -1\), \(\sin\theta = 0\), \(\sin\theta' = 0\), \(r - r' = c\), \(r + r' = s\), whence writing
\[1 - \cos\phi = \frac{s + c}{2}, \quad 1 - \cos\phi' = \frac{s - c}{2},\]
we have finally \(\omega = \phi - \phi' - \sin\phi + \sin\phi'\) as was to be proved.

Essentially this demonstration is of the same value as the first of Lagrange's three methods of proof above referred to, but with the difference that it leads up to and accounts beforehand for the success of the transformations therein employed.

\UnitStart{84}{PAPER 84}{84. On an Elementary Proof and Generalization of Sir Isaac Newton's Hitherto Undemonstrated Rule for the Discovery of Imaginary Roots}
\NFolio{S2}{498}\PaperTitle{On an Elementary Proof and Generalization of Sir Isaac Newton's Hitherto Undemonstrated Rule for the Discovery of Imaginary Roots\Fn{In chap. 2 of part 2 of the \emph{Arithmetica Universalis}, entitled “De Formâ Æquationis.”}}
\SourceLine{Syllabus of Lecture delivered at King's College, London\Fn{The substance of this lecture was communicated to the Mathematical Society of London (Professor De Morgan in the Chair), June 19, 1865.}, June 28, 1865. \emph{Proceedings of the London Mathematical Society}, \textsc{i}. (1865--1866), pp. 1--16.}
\textsc{Let} \(fx = 0\) be an algebraical equation of degree \(n\).

Suppose
\[fx = a_0x^n + na_1x^{n-1} + \frac{1}{2}n(n - 1)a_2x^{n-2} + \ldots + na_{n-1}x + a_n;\]
\(a_0\), \(a_1\), \(a_2 \ldots a_n\) may be termed the simple elements of \(fx\).

Suppose
\[A_0 = a_0^2, \quad A_1 = a_1^2 - a_0a_2, \quad A_2 = a_2^2 - a_1a_3, \ldots A_{n-1} = a_{n-1}^2 - a_{n-2}a_n, \quad A_n = a_n^2;\]
\(A_0\), \(A_1\), \(A_2, \ldots A_n\) may be termed the quadratic elements of \(fx\). \(a_r\), \(a_{r+1}\) is a succession of simple elements, and \(A_r\), \(A_{r+1}\) of quadratic elements.
\[\left.\begin{aligned} a_r \\ A_r \end{aligned}\right\} \text{ is an \emph{associated} couple of elements;}\]
\[\left.\begin{aligned} a_r\quad a_{r+1} \\ A_rA_{r+1} \end{aligned}\right\} \text{ is an associated couple of \emph{successions}.}\]
A succession may contain a permanence or a variation of signs, and will be termed for brevity a permanence or variation, as the case may be. Each succession in an associated couple may be respectively a \emph{permanence} or a \emph{variation}. Thus an associated couple may consist of two permanences or two variations, or a superior permanence and inferior variation, or an inferior permanence and superior variation; these may be denoted respectively by the symbols \(pP\), \(vV\), \(pV\), \(vP\), and termed \emph{double} permanences, \emph{double} variations, permanence variations, variation permanences. The meaning of the simple symbols \(p\), \(v\), \(P\), \(V\) speaks for itself.

\NFolio{S2}{499}Newton's rule in its complete form may be stated as follows:---On writing the complete series of quadratic under the complete series of simple elements of \(fx\) in their natural order, the number of double permanences in the associated series, or pair of progressions so formed, is a superior limit to the number of negative roots, and the number of variation permanences in the same is a superior limit to the number of positive roots in \(fx\).
\[\left.\begin{aligned} \text{Thus the number of negative roots } &= \text{ or } < \Sigma pP \\ \text{„ „ „ „ positive roots } &= \text{ or } < \Sigma vP \end{aligned}\right\}\begin{aligned} &\text{This is the Complete Rule as} \\ &\text{given in other terms by Newton.} \end{aligned}\]

The rule for negative roots is deducible from that for positive, by changing \(x\) into \(-x\).

As a corollary, the total number of real roots \(=\) or \(< \Sigma pP + \Sigma vP\), that is, \(=\) or \(< \Sigma P\).

Hence, the number of imaginary roots
\[= \text{ or } > n - \Sigma P, \text{ that is, } = \text{ or } > \Sigma V.\]

This is Newton's incomplete rule, or \emph{first part} of complete rule, the rule as stated by every author whom the lecturer has consulted except Newton himself\Fn{In some cases this rule appears to give very little information. For example, If we take the equation \(x^3 + 3qx + r = 0\), its immediate application will only show that if all the roots are real \(q < 0\). If, however, we make \(y = x^{\lambda}\) and apply the criteria to the transformed equation in \(y\), giving \(\lambda\) successive values between 1 and \(\infty\), the rule will in fact lead (though by a difficult process) to the true discriminative criterion; this example serves to show that there is a deeper significance seated in the Newtonian criteria than does at first sight appear.}.

By a group of negative signs, or a negative group, if we understand a sequence of negative signs, with no positive sign intervening, this incomplete rule may be stated otherwise, as follows:---

The number of imaginary roots of an algebraic function cannot be less than the number of negative groups in the complete series of its quadratic elements.

Arithmetical illustrations:---

Relation of Newton's complete rule to rule of Descartes. Newton's “Imaginary positives,” “imaginary negatives” equivalent to \(\Sigma pV\), \(\Sigma vV\)\Sic{448}.

Newton's complete rule may be made to undergo its first step of generalization as follows:---

Let the two series of simple and quadratic elements of \(f(x + \lambda)\) be formed, and the double permanences due to this transformation, say \(\Sigma pP(\lambda)\), or more briefly, \(pP(\lambda)\), be called the number of double permanences \emph{proper} to \(\lambda\), and in like manner \(pP(\mu)\) the number of the same \emph{proper} to \(\mu\).

\NFolio{S2}{500}

Then we have the theorem following:---

Supposing \(\mu > \lambda\),
\[pP(\mu) = \text{ or } > pP(\lambda),\]
or more exactly,
\[pP(\mu) - pP(\lambda) = (\mu, \lambda) + 2k,\]
where \((\mu, \lambda)\) denotes the number of real roots included between \(\mu\) and \(\lambda\), and \(k\) is zero or any positive integer.

Statement of this theorem in general terms.

This is to Newton's what Fourier's is to Descartes's.

Fourier's theorem recalled; it may be stated as follows:---

Form the \emph{simple} elements appertaining to \(f(x + \lambda)\) and to \(f(x + \mu)\); then \(p(\mu) - p(\lambda) = (\mu, \lambda) + 2k\), briefly \(p(\mu) - p(\lambda) =\) or \(> (\mu, \lambda)\); as a consequence \(p(0) - p(-\infty) = p(0)\) for \(p(-\infty) = 0\); hence permanences in \(fx =\) superior limit to number of negative roots; \(p(\infty) - p(0) = v(0)\) for \(p(\infty) = n\); hence variations in \(fx =\) superior limit to number of positive roots.

So from the new theorem, briefly No. 1 Theorem (presently to be established in a more general form), namely,
\[pP(\mu) - pP(\lambda) = \text{ or } > (\mu, \lambda),\]
since
\[pP(0) - pP(-\infty) = pP(0); \text{ for } p(-\infty) = 0, \quad pP(-\infty) = 0,\]
we obtain
\[pP(0) = \text{ or } > (0, -\infty).\]

On examination it will be found that \(P(+\infty) = P(-\infty) = n\) or \((n - 2)\) according as the second quadratic element in \(P(0)\) is positive or negative\Fn{If \(fx = (a_0,\penalty300  a_1,\penalty300  a_2,\penalty300  \ldots a_n\Qbr x,\penalty300  1)^n\), and if \(B = a_1^2 - a_0a_2\), and \(h = \pm\infty\), the series of quadratic elements (when in each term only the highest power of \(h\) is retained) will be found to be \(a^2\); \(Bh^2\); \(Bh^4\); \(\ldots Bh^{2n-2}\); \(a^2h^{2n}\).}. Thus
\[pP(\infty) - pP(0) = n - pP(0) = vV(0) + vP(0) + pV(0) = \text{ or } > (\infty, 0),\]
or else
\[pP(\infty) - pP(0) = n - 2 - pP(0) = vV(0) + vP(0) + pV(0) - 2 = \text{ or } > (\infty, 0),\]
which is not what is wanted; but by changing \(x\) into \(-x\), and thereby commuting the variations and permanences of the simple elements of \(f(x)\) one \NFolio{S2}{501}into the other, the rule for the negative roots gives the rule required, namely, \(vP(0) =\) or \(> (\infty, 0)\)\Fn{So in general \(vP(\lambda) - vP(\mu) = (\mu, \lambda) + 2k'\), where \(k'\) is zero or a positive integer. We have thus a second theorem as general as the first, and the two will give different limits unless \(k = k'\), that is, unless \(P(\mu) = P(\lambda)\), for \(2(k - k') = P(\mu) - P(\lambda)\). There is nothing corresponding to this in Fourier's theorem; for the two inequalities \[p(\mu) - p(\lambda) = \text{ or } < (\mu\Sic{449}, \lambda), \quad v(\lambda) - v(\mu) = \text{ or } < (\mu\Sic{450}, \lambda)\] constitute not distinct but identical assertions.}.

No. 1 theorem may be transformed or, rather, otherwise stated as follows:---

The simple elements of \(f(x + \lambda)\) are in fact
\[\frac{f^{(n)}\lambda}{1.2\ldots n}; \quad \frac{1}{n}\frac{f^{(n-1)}\lambda}{1.2\ldots(n - 1)}; \quad \frac{1.2}{n(n - 1)}\frac{f^{(n-2)}\lambda}{1.2\ldots(n - 2)}; \ldots; \quad \frac{1}{n}\frac{f'\lambda}{1}; \quad f\lambda.\]

It will not affect the successions either in this series itself or the derived series of quadratic elements if we reject the common factor \(\frac{1}{\Pi(n)}\) from each term. It then becomes
\[f^n\lambda; \quad f^{n-1}\lambda; \quad 1.2f^{n-2}\lambda; \quad 1.2.3f^{n-3}\lambda; \quad 1.2.3.4f^{n-4}\lambda; \ldots; \quad 1.2\ldots nf\lambda; \text{ etc.} \tag{A}\]
and similarly rejecting the positive factors \(1^2\), \((1.2)^2\), \((1.2.3)^2\), etc., from the second, third, fourth derived terms respectively, the derived series may be written
\[G_n\lambda; \quad G_{n-1}\lambda; \quad G_{n-2}\lambda; \ldots; \quad G\lambda, \tag{B}\]
where in general
\[G_r\lambda = (f^r\lambda)^2 - \gamma_rf^{r-1}\lambda.f^{r+1}\lambda,\]
\(\gamma_r\) denoting the fraction \(\frac{n - r + 1}{n - r}\).

Theorem No. 2 stated. If \(\gamma_r\) in the above association of series \(\begin{Bmatrix} A \\ B \end{Bmatrix}\) be subject to satisfy the equation in differences \(2 - \gamma_r = \frac{1}{\gamma_{r+1}}\), provided \(\gamma_r\) remains always positive from \(r = n\) to \(r = 1\) inclusive\Fn{As regards the necessity of the extreme limits \(n\) and 1, observe that unless \(\gamma_n\) were made positive the product of \(\begin{bmatrix} f^{r+1}\epsilon & f^r\epsilon \\ G_{r+1}\epsilon & G_r\epsilon \end{bmatrix}\) (see C, p. 502) would not follow the sign of \(\epsilon\) for the case of \(r = n - 1\), \(G_{n-1} = 0\); and unless \(\gamma_1\) were made positive, \(f''.f\) would not be positive (see p. 504) when \(G_1 = 0\); consequently the three final associated pairs of signs as \(x\) increases might pass through the successive phases \[\begin{array}{ccc|ccc|ccc|} + & - & - & + & - & - & + & - & - \\ + & + & + & + & 0 & + & + & - & + \end{array},\] and thus a double permanence would be \emph{lost} in the ascending transit.}, and if we call the number of double permanences in \(\begin{Bmatrix} A \\ B \end{Bmatrix}\), \(pP(\lambda)\), then it is still true that
\[pP(\mu) - pP(\lambda) = (\mu, \lambda) + 2k.\]
The theorem will be subsequently simplified by integrating the above equation, and will be shown to include theorem No. 1.

\NFolio{S2}{502}A theorem No. 3 exists derived from an order of considerations into which this Lecture will not enter. It gives much greater generality to the value of \(\gamma_r\) by the introduction of a second arbitrary parameter into the criteria: see footnote *, p. 508.

I proceed to establish theorem No. 2 by a method precisely analogous to that used in establishing Fourier's simpler one.

For brevity, by \(f^r\) understand \(f^rx\); by \(f^r(\pm\epsilon)\), understand \(f^r(x \pm \epsilon)\); and so by \(G_r\), \(G_r(\pm\epsilon)\) understand \(G_rx\), \(G_r(x \pm \epsilon)\).

\(\epsilon\) will denote an infinitesimal.
\[\left.\begin{aligned} &\text{When } f^r = 0, \quad f^r\epsilon = \epsilon f^{r+1}. \\ &\text{When } f^r = 0, \quad f^{r+1} = 0 \ldots f^{r+i-1} = 0, \text{ then } f^r\epsilon = \frac{\epsilon^i}{1.2\ldots i}f^{r+i}. \end{aligned}\right\}\]

When \(G_r = 0\), \(G_r(\epsilon) = \epsilon\frac{d}{dx}G_r\).

But
\[(f^r)^2 - \gamma_r(f^{r-1})(f^{r+1}) = 0\]
and
\[\begin{aligned} \frac{d}{dx}G_r &= (2 - \gamma_r)f^rf^{r+1} - \gamma_rf^{r-1}f^{r+2} \\ &= (2 - \gamma_r)\frac{f^r}{f^{r+1}}\left\{(f^{r+1})^2 - \frac{\gamma_r}{2 - \gamma_r}.\frac{f^{r-1}.f^{r+1}}{f^r}f^{r+2}\right\} \\ &= \frac{f^r}{\gamma_{r+1}f^{r+1}}\left\{(f^{r+1})^2 - \gamma_{r+1}f^rf^{r+2}\right\}, \end{aligned}\]
or
\[G_r(\epsilon) = \frac{\epsilon}{\gamma_{r+1}}.\frac{f^r}{f^{r+1}}G_{r+1}\FnM{en236}. \tag{C}\]\FnT{en236}{Consequently if we write \(\begin{bmatrix} f^{r+1}\epsilon & f^r\epsilon \\ G_{r+1}\epsilon & G_r\epsilon \end{bmatrix}\) the product of these four quantities obeys the sign of \(\epsilon\).}
Similarly, when
\[G_r = 0, \quad G_{r+1} = 0 \ldots G_{r+i-1} = 0,\]
it may be proved that
\[G_r(\epsilon) = \frac{\epsilon^i}{\Pi(i)\gamma_{r+1}\gamma_{r+2}\ldots\gamma_{r+i}}\frac{f^r}{f^{r+i}}G_{r+i}\FnM{en237}.\]\FnT{en237}{For example, If \(G_r = 0\) and \(G_{r+1} = 0\), we have \[\begin{aligned} \frac{dG_r}{dx} = 0, \text{ and } \frac{d^2G_r}{dx^2} &= (2 - 2\gamma_r)f^rf^{r+2} + (2 - \gamma_r)(f^{r+1})^2 - \gamma_rf^{r-1}f^{r+3} \\ &= (2 - 2\gamma_r + 2\gamma_{r+1} - \gamma_r.\gamma_{r+1})f^rf^{r+2} - \gamma_rf^{r-1}.f^{r+3}. \end{aligned}\] But \[2 - 2\gamma_r + 2\gamma_{r+1} - \gamma_r.\gamma_{r+1} = 3 - 2\gamma_r = \frac{2}{\gamma_{r+1}} - 1 = \frac{1}{\gamma_{r+1}.\gamma_{r+2}}.\] Thus \[\begin{aligned} \frac{d^2G_r}{dx^2} &= \frac{1}{\gamma_{r+1}.\gamma_{r+2}}\left\{f^rf^{r+2} - \gamma_r\gamma_{r+1}\gamma_{r+2}f^{r-1}.f^{r+3}\right\} \\ &= \frac{f^r}{\gamma_{r+1}\gamma_{r+2}f^{r+2}}\left\{(f^{r+2})^2 - \gamma_{r+2}f^{r+1}.f^{r+3}\right\}, \end{aligned}\] and consequently \[G_r(\epsilon) = \frac{f^r}{\gamma_{r+1}\gamma_{r+2}f^{r+2}}.G_{r+2}\frac{\epsilon^2}{1.2}.\]}

\NFolio{S2}{503}We can now trace the law of the change in the number of double permanences in the associated pair of series,
\[\left.\begin{matrix} f^n, & f^{n-1}, & f^{n-2}, & \ldots f^1, & f, \\ G_n, & G_{n-1}, & G_{n-2}, & \ldots G_1, & G, \end{matrix}\right\}, \text{ where } G_r = (f^r)^2 - \gamma_rf^{r-1}.f^{r+1},\]
as \(x\) increases \emph{continuously}.

No change can take place except at the instant when one or more of the terms in the inferior or superior series, or in both, simultaneously become zero.

\(1^{\circ}\). Suppose a single term in the upper series as \(f^r\) to become zero.

Writing down the sequence \(f^{r+1}\), \(f^r\), \(f^{r-1}\) in conjunction with the associated terms,
\[G_{r+1}, G_r, G_{r-1},\]
\(G_{r+1}\), \(G_{r-1}\) are seen to be necessarily positive, and \(G_r\) of the contrary sign to \(f^{r+1}\), \(f^{r-1}\).

The number of cases depending on the signs of \(f^{r+1}\) and \(f^{r-1}\) are four, but reducible to two essentially distinct ones as below\Fn{For the simultaneous reversal of the signs of the upper line will not affect the reasoning.},
\[\left\{
\begin{array}{ccc|ccc} + & 0 & + & + & 0 & - \\ + & - & + & + & + & + \end{array}\right\} \tag{D}\]

For \((x - \epsilon)\) these become respectively
\[\begin{array}{ccc|ccc} + & - & + & + & - & - \\ + & - & + & + & + & + \end{array}\]

For \((x + \epsilon)\) they become
\[\begin{array}{ccc|ccc} + & + & + & + & + & - \\ + & - & + & + & + & + \end{array}\]

And there is neither gain nor loss of double permanences.

\(2^{\circ}\). Suppose a single term in the lower series to become zero. From the value of \(G_r\) in terms of \(f^{r+1}\), \(f^r\), \(f^{r-1}\), it follows that the two extremes of these three must have the same sign; and the signs of \(f^{r+1}\), \(f^r\), \(G_{r+1}\), \(G_{r-1}\) give rise to sixteen cases reducible to the four following essentially distinct ones\Fn{For neither the reversal of the signs in the upper nor in the lower line will affect the reasoning.}:---
\[%
\FnM{en238}\]\FnT{en238}{The number of occurrences of the combination \(%
\) as \(x\) ascends from \(\lambda\) to \(\mu\) will, except for special cases, be the value of \(k\), and the number of occurrences of \(%
\), in like manner, the value of \(k'\); \(k\), \(k'\) having the meanings attributed to them at footnote *, p. 501.}

\NFolio{S2}{504}Immediately \emph{after} the transit of the root, see footnote *, p. 502, these become of the form
\[%
\]

And immediately \emph{before} the transit they were of the form
\[%
\]

In the first of the four cases there is a \emph{gain} of two double permanences in ascending from \(x - \epsilon\) to \(x + \epsilon\); in the other three cases there is neither gain nor loss.

Thus for a single vanishing of an \emph{intermediate} term in the upper or lower series double permanences may be gained, as \(x\) continuously \emph{increases}, but can never be lost.

The same conclusion may be also established in a similar manner when several consecutive terms of the lower series forming a group vanish simultaneously, without the associated upper terms any of them vanishing; and also when \emph{two} or more consecutive terms in the upper series vanish, which necessitates all the associated terms in the lower series also vanishing; and the law which limits the increase may be ascertained, and such increase may be shown to be always an even number.

But these cases are singular cases, and may be met at once by the consideration (equally applicable to the proof of Fourier's simpler theorem) that if two or more functions of \(x\) depending on \(fx\) vanish simultaneously, this must be by virtue of one or more relations existing between the coefficients of \(fx\); and by giving infinitesimal variations to the coefficients, we shall leave the criteria [the two sets of terms corresponding to given limits] virtually undisturbed, and may manage that the coincidence of the transits will no longer take effect; at the same time \emph{in general} the character of the roots will remain unaltered as regards the number of real and imaginary ones; so that the singular cases come under the operation of the same law as the general case. There is, however, an apparent possible exception to this reasoning, namely, when \(fx\) possesses one or more groups of equal roots, in which case an infinitesimal variation in the coefficients \emph{may} be accompanied with a change of character in the roots, such as a passage from real equal to imaginary pairs: to meet this objection without embarrassing oneself with intricate considerations as to the signs to be given to the infinitesimal variations in order to avoid liability to such change, it is better to adopt the same kind of proof as is usual with Fourier's method, which there is no difficulty in doing by aid of the expressions given above with reference to the value of \(f^n(\epsilon)\), and consequently also of \(f^{n+1}(\epsilon)\), \(f^{n+2}(\epsilon), \ldots f^{n+i-2}(\epsilon)\), when \(f^n\), \(f^{n+1}, \ldots f^{n+i-1}\) are all zeros, from which may easily be deduced also the special \NFolio{S2}{505}expressions for \(G_n(\epsilon)\), \(G_{n+1}(\epsilon), \ldots G_{(n+i-2)}(\epsilon)\) applicable to this case; and again, as regards the case when a group of lower terms vanish without the associated upper ones so doing, by aid of the general expressions given for the \(G\) functions last above written. But time would not suffice for going into these details in a single lecture\Fn{See Appendix for summary of demonstration applicable to these hypotheses.}.

We must, lastly, consider what happens when one or more of the terms at either extremity vanish.

\(f^n\) and \(G_n\) are constants, and can never vanish, and \(G\) is a square, and essentially positive.

But suppose \(x\) to become a root of \(fx\), so that \(f = 0\), then the last pair of couples in the associated series immediately before the transit will be \(\begin{matrix} f'; & -\epsilon f' \\ f'^2; & \epsilon^2f'^2 \end{matrix}\), and immediately subsequent to the transit \(\begin{matrix} f'; & \epsilon f' \\ f'^2; & \epsilon^2f'^2 \end{matrix}\); thus there will be one double permanence \emph{gained} when a simple root is passed over.

Suppose now \(x\) to become a root of the \(i\)th order of repetition, equivalent, that is, to \(i\) roots passed over, so that \(f = 0\), \(f^1 = 0\), \(f^2 = 0, \ldots f^{i-1} = 0\), then the last \(i + 1\) superior terms of the Association become, immediately after the transit,
\[f^i; \quad \frac{\epsilon}{1}f^i; \quad \frac{\epsilon^2}{1.2}f^i; \quad \frac{\epsilon^3}{1.2.3}f^i; \ldots \frac{\epsilon^i}{1.2\ldots i}f^i,\]
tantamount to
\[1; \quad \epsilon; \quad \frac{\epsilon^2}{1.2}; \quad \frac{\epsilon^3}{1.2.3}; \ldots \frac{\epsilon^i}{1.2\ldots i};\]
and the lower terms associated therewith, rejecting the common factor \(f^i\), and certain obviously superfluous positive numerical factors besides, become
\[1; \quad \left(1 - \frac{\gamma_{i-1}}{2}\right)\epsilon^2; \quad \left(1 - \frac{2\gamma_{i-2}}{3}\right)\epsilon^4; \ldots \left(1 - \frac{(1 - i)\gamma_1}{i}\Sic{451}\right)\epsilon^{2i-2}; \quad \epsilon^{2i}.\]

By hypothesis \(2 - \gamma_{i-1} > 0\). Hence there is obviously \emph{one} double permanence, namely at the first couple of pairs above written, corresponding to a value of \(x\) immediately greater than a multiple root, whereas for a value of \(x\) immediately less than such root, there is no double permanence at all corresponding, for the upper series will consist exclusively of variations of sign when \(\epsilon\) is changed into \(-\epsilon\); as regards the other terms in the lower series, they will not necessarily be all positives, unless, \emph{in order to meet the case of} equal \emph{roots in \(fx\)}, we determine the value of \(\gamma_r\) in the equation \(2 - \gamma_r = \frac{1}{\gamma_{r+1}}\), subject to the condition that \(\gamma_r\) shall be not only positive, but also subject to the limitation \(\gamma_r < \frac{i + 1 - r}{i - r}\) for all values of \(i\) not superior to \(n\) \NFolio{S2}{506}[\(r\) of course being supposed less than \(i\)]. This latter limitation, however, will eventually be seen to be included in the former\Fn{It is shown at p. 507, that \(\gamma_r = \frac{\nu + r - 1}{\nu + r}\), \(\nu\) having any value not intermediate between \(-n\) and 0. When \(\nu\) is positive \(\gamma_r < 1 < \frac{i + 1 - r}{i - r}\). \NPar Again, when \(\nu\) is negative let \(\nu = -\nu'\), then \(\nu' =\) or \(> n =\) or \(> i\). \NPar Hence \(\gamma_r = \frac{\nu' - r + 1}{\nu' - r} =\) or \(< \frac{i + 1 - r}{i - r}\), and the required condition is still satisfied. The sole exception is when \(\nu = -n\) and \(i = n\), that is, when the original Newtonian criteria are those employed, and the equation has all its roots equal to one another, for which case see footnote \ddag, below.}. This being the case, it follows that the number of double permanences appertaining to the associated series
\[\begin{matrix} f^n, & f^{n-1}, & f^{n-2}, & \ldots f', & f \\ G_n, & G_{n-1}, & G_{n-2}, & \ldots G_1, & G \end{matrix}\]
will be increased by at least as many units as there are real roots, equal\Fn{Each root repeated \(m\) times counts as \(m\) roots.} or unequal, passed over as we ascend from \(\lambda\) to \(\mu\), and that the excess, if any, of the increase of such number over the number of real roots will be an even integer.

To determine the value of \(\gamma_r\), make \(\gamma_r = \frac{U_r}{U_{r+1}}\), then
\[2 - \frac{U_r}{U_{r+1}} = \frac{U_{r+2}}{U_{r+1}},\]
or
\[U_{r+2} - 2U_{r+1} + U_r = 0,\]
of which the general solution is \(U_r = A + B(r - 1)\); so that
\[\gamma_r = \frac{A + B(r - 1)}{A + Br}.\]

If we write \(A = n\), \(B = -1\), we obtain
\[\gamma_{n-1} = \frac{2}{1}, \quad \gamma_{n-2} = \frac{3}{2}, \ldots \gamma_2 = \frac{n - 1}{n - 2}, \quad \gamma_1 = \frac{n}{n - 1}.\]
These are the values of \(\gamma_r\) in the theorem No. 1, and they satisfy the \emph{two} conditions above stated. For (1) \(\gamma_r\) is positive, and (2)
\[\gamma_r = \frac{n - r + 1}{n - r} < \frac{i - r + 1}{i - r}\]
for all values of \(i < n\)\Fn{The degree of \(fx\) being \(n\), \(i\) is necessarily less than \(n\), unless all the roots are equal, a case which may be considered excluded, as then all the Newtonian criteria become zero.}.

Hence theorem No. 1 is contained in theorem No. 2, and Newton's theorem is contained in theorem No. 1, so that it is a corollary in the \NFolio{S2}{507}second order of derivation from our theorem No. 2. The general value of \(\gamma_r\) is \(\frac{\nu + (r - 1)}{\nu + r}\), \(\nu\) being any real quantity whatever not \emph{intermediate} between 0 and \(-n\). To obtain theorem No. 1 we must make \(\nu = -n\). In that case \(\gamma_n = \frac{1}{0}\) and accordingly when \(G_{n-1} = 0\), \(G_{n-1}(\epsilon)\) by the formula at p. 502 should vanish. It will easily be found that for this peculiar value \(G_{n-1}(x)\) becomes independent of \(x\), in fact a constant\Fn{Analogous observations apply to the other extreme or limiting case, namely, that where \(\nu\) is made equal to zero, for then \(\gamma_1 = 0\) so that \(G_1 = (f^1)^2\), and is always positive, so that when \(f^1\) becomes 0, for this particular system of \(\gamma\)'s, the three last couples in the pair of progressions before such transit may be \(\begin{matrix} + & - & + \\ + & + & + \end{matrix}\), and after transit \(\begin{matrix} + & + & + \\ + & + & + \end{matrix}\); and thus contrary to what usually happens (see p. 503), there may on the above hypothesis be an \emph{extra} gain of two double permanences and loss of two variation permanences, thus increasing the values of \(k\) and \(k'\) in footnote *, p. 501, which of course does not affect the validity of the theorem.}.

Theorem No. 2 may also be stated as follows:---

If
\[c_0 + c_1x + c_2x^2 + \ldots + c_nx^n = f(x),\]
and \(\nu\) be any real quantity not \emph{intermediate} between 0 and \(-n\), and if
\[\begin{matrix} & c_0, & \frac{c_1}{\nu}, & \frac{1.2c_2}{\nu(\nu + 1)}, & \frac{1.2.3c_3}{\nu(\nu + 1)(\nu + 2)}, & \ldots \\ \text{say,} & \alpha_0, & \alpha_1, & \alpha_2, & \alpha_3, & \ldots, \end{matrix}\]
be taken as the simple elements of \(fx\), and
\[\begin{matrix} & \alpha_0^2, & \alpha_1^2 - \alpha_0\alpha_2, & \alpha_2^2 - \alpha_1\alpha_3, & \ldots & \alpha_{n-1}^2 - \alpha_{n-2}\alpha_n, & \alpha_n^2, \\ \text{say,} & A_0, & A_1, & A_2 & \ldots & A_{n-1}, & A_n, \end{matrix}\]
as the quadratic elements of the same; and if we understand by the \((cA)\) association the paired series
\[\begin{Bmatrix} c_0 & c_1 & \ldots & c_n \\ A_0 & A_1 & \ldots & A_n \end{Bmatrix},\]
and if \(pP(\lambda)\) signifies the number of double permanences in the \((cA)\) association corresponding to \(f(x + \lambda)\), then
\[pP(\mu) - pP(\lambda) = (\mu, \lambda) + 2k\FnM{en239},\]\FnT{en239}{And of course also \(vP(\lambda) - vP(\mu) = (\mu, \lambda) + 2k'\), where \(k'\) is zero, or some positive integer.}
where \(k\) is zero or some positive integer.

When \(\nu = -n\), this theorem becomes effectively identical with theorem No. 1 in its original form.

The existence of a theorem No. 3, including No. 2, and containing two arbitrary parameters, becomes apparent from the consideration that \(fx = 0\) will have the same \emph{finite} roots as \(Fx = 0\), where
\[Fx = \epsilon x^{n+i+j} + x^ifx + \eta,\] \NFolio{S2}{508}\(\epsilon\), \(\eta\) being two infinitesimals: this brings in two parameters, which, so far as this particular method of demonstration of their existence applies, would seem to be necessarily integer, but, from the nature of the question, must obviously admit of some wider definition\Fn{If we use theorem No. 2, \(j\) may be made zero (it will be found) without any loss of generality; in fact if it be made greater than zero, the result obtained will be included in that obtained by making it equal to zero. On the other hand, if we use theorem No. 1, retaining for \(i\), \(j\) their general values, the result obtained will be the same as that which flows from the use of theorem No. 2, with \(j = 0\), except that it will be specialized by \(\nu\) being restricted to integer values only. By aid of the method above indicated, we may substitute as the values of \(\alpha_0\), \(\alpha_1\), \(\alpha_2, \ldots \alpha_n\) in p. 507, \[c_0; \quad \frac{i + 1}{\nu}c_1; \quad \frac{(i + 1)(i + 2)}{\nu(\nu + 1)}c_2; \quad \frac{(i + 1)(i + 2)(i + 3)}{\nu(\nu + 1)(\nu + 2)}c_3; \ldots\] provided \(\nu =\) or \(> i\) or \(\nu =\) or \(< -n\) and \(i =\) or \(> 0\). The particular form of demonstration indicated requires \(i\) to be integer; but this restriction I have great reason to believe, indeed have scarcely a doubt, is unnecessary and may be neglected. \[1; \quad \frac{\nu}{i + 1}; \quad \frac{\nu(\nu + 1)}{(i + 1)(i + 2)}; \ldots\] may be termed a divestible system of coefficients; such system is a generalization of the ordinary binomial system \[1; \quad n; \quad \frac{n(n - 1)}{2}; \ldots\] \NPar If we call \(\alpha\), \(\beta\), \(\gamma \ldots\) any system of the like nature, and form the equation \[\alpha x^n + \beta x^{n-1} + \gamma x^{n-2} + \ldots = 0,\] it is obvious, or at least very readily proved, that the \emph{simple} roots of this equation must all, or all but one, be imaginary. It is not unlikely that every system \(\alpha\), \(\beta\), \(\gamma \ldots\) which satisfies the above condition and one or more other general conditions, may be employed as a \emph{divestible system}. The particular system, involving two arbitrary parameters, above given will be found to satisfy the further condition that \emph{all} its Newtonian non-trivial criteria (the \(A_1\), \(A_2, \ldots A_{n-1}\) of p. 488\Sic{452}) become negative. When \(n = 2\) or \(n = 3\), the second condition implies the first; and for these cases it is easily proved that every system of quantities which satisfies the second (and therefore the first condition) forms a valid system of divestible factors. If we make \(i = 0\) and \(\nu = 1\), we learn that the equation \[1 + x + x^2 + \ldots + x^n = 0\] can never have more than one real root; if we make \(i = 0\) and \(\nu = \infty\), we learn the same of the equation \[1 + x + \frac{x^2}{1.2} + \frac{x^3}{1.2.3} + \ldots + \frac{x^n}{1.2\ldots n} = 0.\] Newton's own rule would only, in these and such like examples, reveal the existence of a single pair of imaginary roots.}.

The labours of all preceding writers on this subject have been confined exclusively to the \emph{imperfect} form of Newton's theorem; nor previously to the lecturer's communication of his Trilogy of Algebraical researches to the Royal Society of this year was anything more made out of it than to show that if \emph{any} negative terms occur in the quadratic elements, there must be \emph{some} imaginary roots\Fn{\emph{See Postscript.}}; but this becomes immediately apparent if we consider \(f\) a homogeneous function of the \(n\)th degree in \(x\) and \(y\); for then the number of imaginary roots of \(\frac{x}{y}\) or \(\frac{y}{x}\) in \(f(x, y)\) cannot be fewer than in \NFolio{S2}{509}\(\left(\frac{d}{dx}\right)^i\left(\frac{d}{dx}\Sic{453}\right)^jf(x, y)\), \(i\) and \(j\) being \emph{any} two integers: making \(i + j = n - 2\), and giving \(j\) all values from 0 to \(n - 2\) in succession, it will readily be seen that Newton's criteria are the quantities which respectively serve to determine whether the quadratic \emph{functions} obtained by these various substitutions have real or imaginary roots. If any one of them is negative, one of those derivatives has imaginary roots, and therefore the primitive function \(f(x, y)\) has at least one such pair\Fn{In like manner, if \([a,\penalty300  b,\penalty300  c,\penalty300  d]\) represent the discriminant with its sign reversed of \[(a, b, c, d\Qbr x, y)^3,\] the fact of any of the quantities \[[a, b, c, d], \quad [b, c, d, e], \quad [c, d, e, f], \text{ \&c.}\] becoming negative will imply the existence of some imaginary roots in \[(a, b, c, d, e, f \ldots\Qbr x, y)^n,\] and so in general. One would be glad to know whether by aid of a complete table of the discriminants of a function of the \(n\)th order and of its successive derivatives (respectively \(2, 3, \ldots (n - 1)\) in number), it is possible or not to ascertain the exact number of its real roots. \NPar When \(n\) is 4 the only dubious case arising under such table is that where the discriminant of the quartic itself is positive but those of its two derived cubics and three derived quadratics each negative. In such case it remains to be ascertained whether it is true or not that the roots of the quartic cannot all be imaginary, or (which is here the same thing) must all of necessity be real. \NPar It seems desirable to show \emph{à priori} that when the roots of \[fx = x^n + npx^{n-1} + \frac{1}{2}n(n - 1)qx^{n-2} + \text{ \&c.}\] are all real, the criteria \(p^2 - q\), \(q^2 - pr\), \&c. are necessarily all positive. This endoscopic method of proof I have not yet been able to complete; but I have noticed that if \(\alpha\), \(\beta\), \(\gamma\), \(\delta \ldots\) are the roots of \(fx\), and \[\frac{fx}{(x - \alpha)(x - \beta)} = x^{n-1} + \lambda x^{n-2} + \mu x^{n-3}\Sic{454} + \ldots,\] the following somewhat curious relations obtain, namely, \[p^2 - q = \Sigma[(\alpha - \beta)^2(\lambda^2 - \mu)]; \quad q^2 - pr = \Sigma[(\alpha - \beta)^2(\mu^2 - \lambda\nu)], \text{ \&c.}\]}.

Newton's assertion (if it is his own assertion), that his rule will in \emph{general} give the \emph{actual} number, and not merely a superior limit to such number of real roots, is certainly more than questionable. For if \(f'x\), \(f''x\), \(f'''x\), \(f''''x\), \(f'''''x\) have respectively not more than \(i_1\), \(i_2\), \(i_3\), \(i_4\), \(i_5\) pairs of imaginary roots, this rule \emph{cannot} reveal the existence of more than \(j\) pairs, where \(j\) is the \emph{least} number of the set of numbers \(i_1 + 1\), \(i_2 + 1\), \(i_3 + 2\), \(i_4 + 2\), \(i_5 + 3, \ldots\)

Geometrical illustration.

\Center{Ortæ à Cartesio, quam Newtonus insuper auxit,}
\Center{Doctrinae, en! demum, fons et origo patent.}
\Head{\textsc{Postscript.}}
Dr J. R. Young contests the accuracy of the assertion on p. 508, and claims to have demonstrated Newton's rule twenty years ago. Call the equation
\[(a, b, c, d, e, \ldots\Qbr x, 1)^n = 0;\]
the derived cubics are of course to a factor \emph{près} respectively
\[(a, b, c, d\Qbr x, 1)^3; \quad (b, c, d, e\Qbr x, 1)^3; \quad (c, d, e, f\Qbr x, 1)^3; \text{ \&c.}\] \NFolio{S2}{510}It is with these cubics that Dr Young, in his argument (if it may be called so) exclusively deals. Omitting merely superfluous observations his ratiocination runs as follows:---“If any of these limiting cubics indicate imaginary roots when submitted to the criteria, such indications will imply imaginary roots in the proposed equation. But several indications, apparently distinct, may offer themselves in those equations which, upon closer examination, may be found to be necessarily dependent or concurrent. Distinct imaginary pairs can of course be inferred only from independent and non-concurring conditions. We have therefore to inquire how these are to be discovered in the above series of equations. And first we may remark that since only one imaginary pair can enter into a cubic equation, it follows that whether the criterion of imaginary roots is satisfied by the three leading terms of any of the above cubics or by the three final terms, or simultaneously by both sets of three, one imaginary pair, and one only, is implied. Hence when both sets of three terms, furnished by any cubic, fulfil the proposed conditions, these conditions, though really independent, that is, not necessarily implied one in the other, nevertheless necessarily concur in indicating the same thing. Thus only a single imaginary pair can be inferred from any one of the limiting cubics, whether the criterion is satisfied for one set of three terms or for the two consecutively.
\[\ldots\]

“If the first set of three (that is, the leading terms in the first set) satisfy the criterion, we can immediately infer the existence of one imaginary pair. If the next set (the final terms of the same cubic) also satisfy it, the preceding condition merely recurs, and supplies no additional information. In this case the following set of three, the leading terms of the next cubic..., furnish the same concurring condition..., and so on, until we arrive at a set of three terms for which the condition fails, thus putting a stop to the series of concurring indications, and preparing the way for new and distinct conditions altogether unconnected with the former. As soon as the criterion again holds, the condition being thus entirely independent of, and unconnected with, the former, must imply another and distinct imaginary pair, and so on to the end of the series.” Dr Young subsequently goes on to observe that the criteria of the successive cubics (discarding repetitions) are identical with those of the original equation, which he says, “we now know to be so connected together, that if, when proceeding from one set of three terms in the equation to the three next in order, the consecutive criteria both have place, the recurrence is to be regarded merely as a second indication of the same thing---the existence of a single imaginary pair; and that as soon as the condition fails, preparation is made for a new and independent indication, and so on, until all the sets of three have been examined. Hence the indications that are really non-concurrent, and consequently the number of imaginary \NFolio{S2}{511}roots inferrible from them, may be noted” according to a rule “which is virtually the same as that of Newton.”

This is the sum and substance, in a simplified form, of Dr Young's so-called proof. “It is such stuff as dreams are made of,” and, culminating as it does in a palpable \emph{petitio principii}, does not need a detailed refutation at the hands of the author of this lecture. It is not by such vague rhetorical processes, but by quite a different kind of mental toil, that the truths of science are to be won, or a way opened to the inner recesses of the reason.

\Head{\emph{Appendix on the singular cases referred to in the text foregoing, see p.} 504.}
It may easily be shown that there are only four hypotheses admissible concerning vanishing \(f\)'s and \(G\)'s.

\(1^{\circ}\). \(f^r\) may vanish, but not the adjacent terms nor the associated term \(G_r\).

\(2^{\circ}\). \(G_r\) may vanish, but not the adjacent terms nor the associated term \(f^r\).

\(3^{\circ}\). \(G_r\), \(G_{r+1}, \ldots G_{r+i-1}\) (\(i\) being greater than unity) may vanish \emph{without any of} the associated terms vanishing.

\(4^{\circ}\). \(f^r\), \(f^{r+1}, \ldots f^{r+i-1}\) (\(i\) being greater than unity) may vanish, and \emph{consequently} also \(G_r\), \(G_{r+1}, \ldots G_{r+i-1}\) \emph{all} vanish.

Hypotheses (1) and (2), which are the only cases that can happen in general, have been discussed in the text preceding.

Now consider the 3rd hypothesis.

1st. Suppose \(i\) any even number (say 4), so that
\[G_r = 0, \quad G_{r+1} = 0, \quad G_{r+2} = 0, \quad G_{r+3} = 0,\]
then
\[f^{r-1}, f^{r+1}, f^{r+3} \text{ have the same sign \emph{inter se},}\]
and
\[f^r, f^{r+2}, f^{r+4} \text{ have the same sign \emph{inter se},}\]
and there will be four essentially distinct cases as below, representing the partial association
\[
\]
at the moment of \(x\) taking the critical value which causes the \(G\)'s to vanish, namely---
\[\begin{array}{cccccc|cccccc|cccccc|cccccc|} + & + & + & + & + & + & + & + & + & + & + & + & + & - & + & - & + & -. & + & - & + & - & + & - \\ + & 0 & 0 & 0 & 0 & + & + & 0 & 0 & 0 & 0 & - & + & 0 & 0 & 0 & 0 & +. & + & 0 & 0 & 0 & 0 & - \end{array}\] \NFolio{S2}{512}Immediately \emph{after} the passage of the critical value these signs become
\[\begin{array}{cccccc|cccccc|cccccc|cccccc|} + & + & + & + & + & + & + & + & + & + & + & + & + & - & + & - & + & - & + & - & + & - & + & - \\ + & + & + & + & + & + & + & + & + & + & + & - & + & - & + & - & + & + & + & - & + & - & + & - \end{array}\]
as appears from the expression for \(G_r(\epsilon)\) in terms of \(G_{r+i}\), \(f^r\), \(f^{r+i}\) given at p. 502; and immediately \emph{before} the passage these partial associations are of the form
\[\begin{array}{cccccc|cccccc|cccccc|cccccc|} + & + & + & + & + & + & + & + & + & + & + & + & + & - & + & - & + & - & + & - & + & - & + & - \\ + & - & + & - & + & + & + & - & + & - & + & - & + & + & + & + & + & + & + & + & + & + & + & - \end{array}\]

There will thus be a gain of 4 double permanences in passing upwards through the critical values in the two first cases, and neither gain nor loss in the two last.

2nd. If \(i\) is any odd number, say 3, there will still be 4 cases, for which respectively the signs after transit will be
\[\begin{array}{ccccc|ccccc|ccccc|ccccc} + & + & + & + & + & + & + & + & + & + & + & - & + & - & + & + & - & + & - & + \\ + & + & + & + & + & + & + & + & + & - & + & - & + & - & + & + & - & + & - & - \end{array}\]
and before transit,
\[\begin{array}{ccccc|ccccc|ccccc|ccccc} + & + & + & + & + & + & + & + & + & + & + & - & + & - & + & + & - & + & - & + \\ + & - & + & - & + & + & - & + & - & - & + & + & + & + & + & + & + & + & + & - \end{array}\]
showing a gain in the upward passage of 4, 2, 0, 0 double permanences respectively.

Lastly, let us consider the 4th hypothesis.

1st. Suppose \(i\) is any even number (say 4), and that
\[f^r = 0, \quad f^{r+1} = 0, \quad f^{r+2} = 0, \quad f^{r+3} = 0,\]
then, after the transit, the \(f\) and \(G\) associated series from \(r + 4\) to \(r - 1\) become, writing for brevity's sake \(\phi\) for \(f^{r+4}\) and \(\psi\) for \(f^{r-1}\),
\[%
\]
where \(\gamma_r\) is positive, and, as follows from what is proved in footnote *, p. 502, \(k_1\), \(k_2\), \(k_3\) also will be all positive. Thus there will be essentially only two cases, according as \(\phi\), \(\psi\) have the same or contrary signs; after transit, the association will be of the form
\[%
\]
and before transit (changing \(\epsilon\) into \((-\epsilon)\)) of the form
\[%
\]
showing a gain of 2 double permanences, or else of 4 such.

\NFolio{S2}{513}2nd. If \(i\) is any odd number, as 3, the associated series corresponding to the values of \(r\), from \(r + 3\) to \(r - 1\), using \(\phi\) to denote \(f^{r+3}\), will be
\[%
\]
and thus the signs after transit will be
\[%
\]
and before transit
\[%
\]
showing a gain of 2 double permanences on either supposition in the ascent from \(x - \epsilon\) to \(x + \epsilon\). And so in general from the 3rd and 4th (the two singular) hypotheses, whatever the value of \(i\) may be, an even number of double permanences may be gained in passing upwards through a critical value of \(x\), but none can ever be lost\Fn{The number of double permanences gained on the 3rd hypothesis will be in the 4 subcases respectively \(2i\), \(2i\), 0, 0 if \(2i\) consecutive \(G\)'s vanish, and \(2i + 2\), \(2i\), 0, 0 if \(2i + 1\) of them vanish; on the 4th hypothesis, in the 2 subcases the respective numbers gained will be \(2i - 2\), \(2i\) if \(2i\) consecutive \(f\)'s vanish, and \(2i\), \(2i\) if \(2i + 1\) of them vanish: this statement requires a slight modification for the particular form of the theorem No. 2 corresponding to \(\nu = 0\). It may be noticed that in an exhaustive study of this theorem two sorts of singularities occur separately or in combination, namely, those arising out of the form of the equation, and those imparted to the criteria by giving critical values to the limited arbitrary parameter.}: this completes the demonstration.

\Head{ERRATUM.}
Theorem 3 is stated erroneously in footnote (*), p. 508. Correctly stated it furnishes a wider generalization of Newton's own theorem than can be obtained directly from the theorem 1 or 2 of the text, but not a generalization of those theorems themselves. It should be as follows:---

If
\[fx = a_0 + \frac{\nu}{i + 1}a_1x + \frac{\nu(\nu + 1)}{(i + 1)(i + 2)}a_2x^2 + \text{ \&c.},\]
and we form the pair of progressions
\[\begin{matrix} a_0; & \nu a_1; & \nu^2a_2; & \nu^3a_3; & \ldots \\ a_0^2; & a_1^2 - a_0a_2; & a_2^2 - a_1a_3; & a_3^2 - a_2a_4; & \ldots \end{matrix}\]
where \(\nu =\) or \(> i\) or else \(=\) or \(< -n\), then if \(i\) is a positive \emph{integer} the number of double permanences is a limit to the number of the negative roots, and the number of variation permanences to that of the positive roots in \(fx\). \emph{Possibly} this theorem continues to subsist when \(i\) is \emph{any} positive quantity.

\UnitStart{85}{PAPER 85}{85. Observations on an Article by M. Poulain}
\NFolio{S2}{514}\PaperTitle{Observations on an Article by M. Poulain}
\SourceLine{\emph{Les Mondes}, \textsc{xi}. (1866), pp. 435--437.}
It was with great satisfaction that I found in \emph{les Mondes} M. Poulain's account of my work on Newton's theorem. I count myself very fortunate to have found so faithful an interpreter in this learned member of the Society of Jesus. The exposition leaves nothing to be desired in precision and clarity. Allow me to take the floor myself in your journal, to add a few new developments that will show the full extent of the theory in question.

First of all, since I do not wish to take credit for what belongs to someone else, I want to point out that the theorem I have named \emph{Newton's complete rule} was given by Newton himself. I call it that to distinguish it from the other, which by contrast I call \emph{Newton's incomplete rule}. It is this latter theorem alone that has occupied the attention of Maclaurin, Waring, Euler, and all the other authors who have tried to treat this question. This is why it has more particularly been called \emph{Newton's theorem}. Newton begins by stating the imperfect rule, which, as M. Poulain points out, is only a corollary of the first theorem. But after stating it and giving a few numerical applications, he adds the theorem in its complete form. It is very curious to notice the way this theorem seems to be connected in Newton's mind with Descartes' theorem. He seems to have had the idea that, in a certain transcendental sense, every variation of sign of the simple coefficients may be taken to indicate a positive root, and every permanence a negative root. Only he divides each of these kinds of roots into real and imaginary. The \emph{positive-imaginary} roots correspond to \emph{double variations}, and the \emph{negative-imaginary} roots to \emph{permanence-variations}.

2nd. On consulting the \emph{syllabus} cited by M. Aug. Poulain, it will be seen that I gave a rigorous proof of the 2nd theorem, not only for the case to which my able commentator confines himself, that is, the case in which \(\gamma_r\) denotes the fraction \(\frac{m - r + 1}{m - r}\), but in general for every value of \(\gamma_r\) satisfying the equation \(2 - \gamma_r = \frac{1}{\gamma_{r+1}}\), on condition, however, that \(\gamma_r\) remain \NFolio{S2}{515}positive for all values of \(r\) between 1 and \(m\), those limits excluded. That is to say, we may set \(\gamma_r = \frac{\mu - r + 1}{\mu - r}\), provided that \(\mu\) has any real value not lying between 0 and \(m\), though it may take either of these limiting values. So we see that I actually prove a third theorem, which becomes the second if we assign to \(\mu\) one of its limiting values, the value \(m\).

In the third part of a work of mine published in last year's \emph{Philosophical Transactions}, I had to deal with the invariantive characters used to distinguish exactly the three cases presented by equations of the fifth degree. Here again I came upon formulas containing a parameter that could take arbitrary values between certain limits. In the matter of \emph{criteria}, this is a phenomenon hitherto unknown in the annals of algebra.

An example of the usefulness of the third theorem will be found in the mathematical section of the \emph{Educational Times} for April of this year.

3rd. There is still an important observation to make about applying the second and third theorems: to the formula
\[pP(\mu) - pP(\lambda) = (\lambda, \mu) + 2K \tag{$\beta$}\]
we must add the equally important formula
\[vP(\lambda) - vP(\mu) = (\lambda, \mu) + 2K', \tag{$\gamma$}\]
which follows from the preceding one if we change \(x\) to \(-x\) in the given equation. These two formulas \((\beta)\) and \((\gamma)\) give limits that are entirely independent of one another, so that we can compare the theorem presented in this way to a double-barreled gun: if one barrel misfires, the other may hit the mark. It goes without saying that formula \((\gamma)\) can be proved directly without using \((\beta)\).

4th. There is a way to modify the statements of formulas \((\beta)\) and \((\gamma)\). From a theoretical point of view it seems useful to me because it lets us dispense with the awkward word \emph{variation-permanence} by replacing this mixed combination with a \emph{double variation}.

Notice that if the succession \(\begin{vmatrix} a, & b \\ A, & B \end{vmatrix}\) is a \emph{double permanence}, \(\begin{vmatrix} a, & b \\ aA, & bB \end{vmatrix}\) will be one too. But if \(\begin{vmatrix} a, & b \\ A, & B \end{vmatrix}\) is a variation-permanence, \(\begin{vmatrix} a, & b \\ aA, & bB \end{vmatrix}\) changes its character and becomes a \emph{double variation}. So if we substitute cubic elements for quadratic elements, writing
\[\psi^ry = f^ry.\phi^ry = (f^ry)^3 - \gamma_rf^{r-1}y.f^ry.f^{r+1}y,\]
\NFolio{S2}{516}and apply the symbols \(V\), \(P\) no longer to the series of the \(\phi\)'s but to that of the \(\psi\)'s, formulas \((\beta)\) and \((\gamma)\) become
\[pP(\mu) - pP(\lambda) = (\lambda, \mu) + 2K \tag{B}\]
and
\[vV(\lambda) - vV(\mu) = (\lambda, \mu) + 2K'. \tag{C}\]

5th. The series \(\psi\) gives rise to a new theorem. Notice that Budan's theorem can be expressed equally well by the formula
\[p(\mu) - p(\lambda) = (\lambda, \mu) +2A\]
or by
\[v(\lambda) - v(\mu) = (\lambda, \mu) +2A. \tag{D}\]

With the help of the series of the \(\psi\)'s we can modify these formulas. For if we apply the signs \(P\) and \(V\) to these new quantities, we can establish the formulas
\[\frac{p(\mu) + P(\mu) - p(\lambda) - P(\lambda)}{2} = (\lambda, \mu) + L\]
or
\[\frac{v(\lambda) + V(\lambda) - v(\mu) - V(\mu)}{2} = (\lambda, \mu) + L, \tag{E}\]
where \(L\) is any positive integer, even or odd.

The proof and a few simple corollaries of this proposition (E) are given in the \emph{Philosophical Magazine} for May of this year.

6th. It can be advantageous in practice to use the four formulas \((\beta)\), \((\gamma)\), (B), (C) together when working with Fourier's method for separating the roots of an equation.

P.S. I add an example of the importance of the arbitrary parameter I introduced among the \emph{criteria}.

Take the equation
\[1 + x + \frac{x^2}{1.2} + \frac{x^3}{1.2.3} + \ldots + \frac{x^n}{1.2.3\ldots n} = 0,\]
or, equivalently,
\[x^n + nx^{n-1} + n(n - 1)x^{n-2} + \ldots + 1.2.3\ldots n = 0.\]

With Newton's rule, we will find for the series of quadratic elements
\[1; \quad -1; \quad -1; \quad -1; \ldots; \quad 1,\]
and all we can infer from this series is the existence of one pair of imaginary roots. But with the help of the general theorem, we get
\[1; \quad 0; \quad 0; \ldots; \quad 0; \quad 1,\]
and this new series proves that all the roots are imaginary, with the exception of a single root when \(n\) is odd.

\UnitStart{86}{PAPER 86}{86. On an Addition to Poinsot's Ellipsoidal Mode of Representing the Motion of a Rigid Body Turning Freely Round a Fixed Point, Whereby the Time May be Made to Register Itself Mechanically}
\NFolio{S2}{517}\PaperTitle{On an Addition to Poinsot's Ellipsoidal Mode of Representing the Motion of a Rigid Body Turning Freely Round a Fixed Point, Whereby the Time May be Made to Register Itself Mechanically}
\SourceLine{\emph{Proceedings of the London Mathematical Society}, \textsc{i}. (1866), No. \textsc{vi}.}
\textsc{The} author of this communication alluded to the well-known geometrical representation invented by Poinsot for exhibiting the motion of a rigid body acted on by no forces, through the medium of an ellipsoid, whose principal moments of inertia are equal to those of the rotating body, and which is supposed to roll without swinging upon a fixed plane, its centre remaining fixed. He pointed out, as an imperfection in this mode of representation, that whilst it exhibits the geometrical path of the body, it gives no image to the mind of the time in which any portion of such path is performed; the velocity of rotation in any position, it is true, is in a manner represented proportionally by the length of the radius vector drawn from the fixed centre to the point of contact of the ellipsoid with the fixed plane; but of the time, there is no indication afforded other than what can be inferred analytically from this law of velocity by means of an integration. The author explained how this imperfection could be remedied and the time put distinctly in evidence, and conceived as registering itself on a dial plate as the ellipsoid continues to roll. For this purpose, the part of the ellipsoid remote from the fixed plane may be conceived to be pared away until its form becomes that of a portion of an ellipsoid confocal with the surface in contact with the fixed plane. This confocal part of the surface may be conceived to be brought into contact with a fixed plate parallel to the fixed plane, and capable of only one motion, namely, of revolution round an axis, which, if produced, would pass through the fixed centre, and perpendicular to the fixed plane. It was explained how the ellipsoid in the act of rolling upon the last-named plane would roll upon the plate parallel to it, and at the same time by the friction drive the plate round its axis: this angular rotation could be measured upon \NFolio{S2}{518}a fixed dial-face immediately above the plate, and the amount of it would be always \emph{precisely proportional} to the time that would be occupied by the body which the ellipsoid represents, if perfectly free, in passing from any given position to any other; that is to say, the representative ellipsoid passing from a position \(A\) to a position \(B\), and in the act of passing from \(A\) to \(B\), driving the rotating plate through the angle \(U\), \(U\) would measure the time in which the free body could pass from \(A\) to \(B\). If \(a^2\), \(b^2\), \(c^2\) be the semi-axes squared of Poinsot's ellipsoid, \(a^2 - \lambda\), \(b^2 - \lambda\), \(c^2 - \lambda\) of the confocal one above described, \(L\) the initial impulsive moment of the free body, the time between the position \(A\) and position \(B\) will be measured by \(\frac{U}{L\lambda}\); so that the initial impulse being supposed given, the relation between the time and the magnitude of the divisions in the dial-plate is invariable; and thus by supposing the fixed plane and the parallel plate to admit, by a preliminary adjustment, of being set at any required distance from one another, the same instrument would continue to measure on the same scale the time of the free body passing from any initial position whatever to any other position into which it could turn.

\UnitStart{87}{PAPER 87}{87. Astronomical Prolusions: Commencing with an Instantaneous Proof of Lambert's and Euler's Theorems, and Modulating Through a Construction of the Orbit of a Heavenly Body from Two Heliocentric Distances, the Subtended Chord, and the Periodic Time, and the Focal Theory of Cartesian Ovals, into a Discussion of Motion in a Circle and its Relation to Planetary Motion}
\NFolio{S2}{519}\PaperTitle{Astronomical Prolusions: Commencing with an Instantaneous Proof of Lambert's and Euler's Theorems, and Modulating Through a Construction of the Orbit of a Heavenly Body from Two Heliocentric Distances, the Subtended Chord, and the Periodic Time, and the Focal Theory of Cartesian Ovals, into a Discussion of Motion in a Circle and its Relation to Planetary Motion\Fn{Communicated by the author. A portion of this paper has appeared in the \emph{Monthly Notices} of the Astronomical Society of London for December last, namely, so much of it as relates to Lambert's theorem \emph{proper}. The portion concerning circular motion formed the subject of a communication to the London Mathematical Society at the meeting of December 18, 1865. The part which presented itself last to the author's mind, and is consequently the least developed, is that which relates to the determination of the forces in any orbit to any two (or more) centres of force. The general expression for such forces will be found stated further on in a footnote, where the \emph{equation of radial work} is defined and employed to obtain the solution in a form of unexpected simplicity.}}
\SourceLine{\emph{Philosophical Magazine}, \textsc{xxxi}. (1866), pp. 52--76.}
\textsc{The} original demonstration by Lambert of the celebrated theorem which bears his name was a geometrical one. See \emph{Monthly Notices} of the Astronomical Society, Vol. \textsc{xxii}. p. 238, where this demonstration is reproduced, or rather recapitulated, by Mr Cayley. See also Lambert's own \emph{Insigniores Orbitæ cometarum proprietates}, Augusta Vindelicorum (Augsburg), 1761. It occupies seven or eight pages of this celebrated tract, and, elegant as may be considered the chain of geometrical enunciations from which it is deduced, is, as a specimen of geometrical style, little worthy of the inconsiderate commendations which have been heaped upon it, containing, as it does, a hybrid mixture of algebraical, geometrical, and trigonometrical ratiocination. The late Professor MacCullagh, as I am informed by my ingenious coadjutor, Mr Crofton, one of his hearers at Trinity College, Dublin, greatly improved upon Lambert's method, and succeeded in reducing it to a purely geometrical form. Lagrange has given no less than four distinct demonstrations of the same,---one a sort of verification by aid of trigonometrical formulæ in which \NFolio{S2}{520}the eccentric anomalies are introduced; a second of a similar nature, but dealing only with the true anomalies; a third founded on a property of integrals\Fn{The property in question, discovered by Lagrange, is that the integral \[\int\frac{rdr}{\surd(L + Mr + Nr^2)}\] may be transformed into \[\int\frac{(x^2 + h)dx}{\surd(a + bx + cx^2 + dx^3 + ex^4)} - \int\frac{(y^2 + h)dy}{\surd(a + by + cy^2 + dy^3 + ey^4)};\] in applying it to Lambert's theorem \(a\), \(b\), \(c\) are made to vanish. This transformation and its consequences appear to us to deserve further study; as far as I know it has not been touched upon by the writers on elliptic functions.}; and a fourth, perhaps the most remarkable of any, derived from the general expressions for the time in an orbit described about two centres of force varying according to the law of nature, but one of them supposed to be situated in the orbit itself, and to become zero. Notwithstanding this plethora of demonstrations I venture to add a seventh, the simplest, briefest, and most natural of all, in which I employ a direct method to prove, from the ordinary formulæ for the time of a planet passing from one point to another, that, when the period is given, the time is a function only of the sum of the distances of these points from the centre of force, and of their distance from one another.

Let \(\rho\), \(\rho'\) be the distances of the two positions from the sun, \(c\) their distance from one another, \(v\), \(v'\) the true, \(u\), \(u'\) the eccentric, \(m\), \(m'\) the mean anomalies thereunto corresponding, \(e\) the eccentricity,
\[\omega = m - m', \quad s = \rho + \rho', \quad \Delta = \frac{1}{2}(s^2 - c^2);\]
then
\[\begin{gathered} \rho = 1 - e\cos u, \quad \rho' = 1 - e\cos u', \quad m = u - e\sin u, \quad m' = u' - e\sin u', \\ \rho\cos v = \cos u - e, \quad \rho\sin v = \surd(1 - e^2)\sin u, \\ \rho'\cos v' = \cos u' - e, \quad \rho'\sin v' = \surd(1 - e^2)\sin u', \\ c^2 = \rho^2 + \rho'^2 - 2\rho\rho'\cos(v' - v). \end{gathered}\]

Writing for brevity \(p\), \(p'\), \(q\), \(q'\) for \(\cos u\), \(\cos u'\), \(\sin u\), \(\sin u'\), we have
\[\begin{gathered} s = 2 - ep - ep', \quad \omega = u - u' - eq + eq', \\ \Delta = \rho\rho' + \rho\rho'\cos(v' - v) = 1 + pp' + qq' - 2e(p + p') + e^2(1 - qq' + pp'). \end{gathered}\]

Let
\[J = \frac{d(\Delta, s, \omega)}{d(e, u, u')};\]
then \(J\) is the determinant
\[\begin{vmatrix} \left\{\begin{aligned} &-2(p + p') \\ &+2e(1 + pp' - qq') \end{aligned}\right\}; & \left\{\begin{aligned} &-p'q + pq' + 2eq \\ &-e^2(pq' + p'q) \end{aligned}\right\}; & \left\{\begin{aligned} &-pq' + p'q + 2eq' \\ &-e^2(pq' + p'q) \end{aligned}\right\} \\ -p - p'; & eq; & eq' \\ -q + q'; & 1 - ep; & -1 + ep' \end{vmatrix}.\] \NFolio{S2}{521}Denoting this determinant by
\[\begin{vmatrix} A, & B, & C \\ D, & E, & F \\ G, & H, & K \end{vmatrix},\]
we find
\[\begin{aligned} (A, B, C) - 2H(D, E, F) + 2E(G, H, K) &= (0, B, -B), \\ (A, B, C) - 2K(D, E, F) + 2F(G, H, K) &= (0, -C, C), \end{aligned}\]
so that
\[J = \begin{vmatrix} A, & B, & C \\ 0, & B, & -B \\ 0, & -C, & C \end{vmatrix} = 0.\]

Hence it appears that \(d\omega\) is a linear function of \(ds\) and \(d\Delta\); that is, \(\omega\) is a function of \(s\) and \(\Delta\), or, what is the same thing, of \(s\) and \(c\), and independent of \(e\). If then, when \(e = 1\), the corresponding values of \(\rho\), \(\rho'\), \(v\), \(v'\), \(u\), \(u'\) are \(r\), \(r'\), \(\theta\), \(\theta'\), \(\phi\), \(\phi'\), we have
\[\cos\theta = -1, \quad \cos\theta' = -1, \quad \sin\theta = 0, \quad \sin\theta' = 0, \quad r - r' = c, \quad r + r' = s,\]
whence, writing
\[1 - \cos\phi = \frac{s + c}{2}, \quad 1 - \cos\phi' = \frac{s - c}{2},\]
we have finally
\[\omega = \phi - \phi' - \sin\phi + \sin\phi',\]
as was to be proved.

Essentially this demonstration is of the same nature as the first of Lagrange's four methods of proof above referred to, but with the difference that it leads up to and accounts beforehand for the success of the transformations therein employed.

Alluding to Lambert's cumbrous demonstration, Lagrange says of it, “His theorem merits the especial notice of mathematicians, both on its own account, and because it appears difficult to arrive at it by algebraical processes (\emph{calcul}); so that it may be ranked among the small number of those in which geometrical seems to have the advantage over algebraical analysis.” In the nature of things such advantage can never be otherwise than temporary. Geometry may sometimes appear to take the lead of analysis, but in fact precedes it only as a servant goes before his master to clear the path and light him on his way. The interval between the two is as wide as between empiricism and science, as between the understanding and the reason, or as between the finite and the infinite.

\NFolio{S2}{522}The result so simply obtained above is of course not restricted to the case of the ellipse, but applies to motion generally about a centre of force according to the law of nature.

Calling \(t\) the time, the syzygy shown to exist between \(\delta t\), \(\delta s\), \(\delta c\), being independent of any supposition as to the value of \(e\), or as to the reality of the functions employed, will of necessity continue to obtain where, \(e\) being greater than 1, the motion becomes hyperbolic. If \(\mu\) be the absolute force, and 1, as before, the semi-major axis, writing
\[\epsilon = \surd\frac{e - 1}{e + 1}, \quad \epsilon\tan\frac{v}{2} = x, \quad \epsilon\tan\frac{v'}{2} = x',\]
the rest of the notation being preserved, we obtain, by direct integration and substitution,
\[\begin{gathered} \frac{s}{2} = \frac{1}{1 - \epsilon^2}\left(\frac{\epsilon^2 + x^2}{1 - x^2} + \frac{\epsilon^2 + x'^2}{1 - x'^2}\right), \\ \frac{\Delta}{8} = \frac{1}{(1 - \epsilon^2)^2}\frac{(\epsilon^2 + x^2)(\epsilon^2 + x'^2)}{(1 - x^2)(1 - x'^2)}\Sic{459}, \\ t = \mu^{\frac{1}{2}}\left\{\log\frac{1 - x'}{1 + x'} - \log\frac{1 - x}{1 + x} + 2(x - x')(1 - xx')\right\}. \end{gathered}\]
And we must needs find by actual computation the Jacobian
\[\frac{d(s, \Delta, t)}{d(\epsilon, x, x')} = 0.\]

Making \(\epsilon = 0\), and giving \(x\), \(x'\) their corresponding values in terms of \(s\) and \(\Delta\), there results
\[\frac{x^2}{1 - x^2} = \frac{s + c}{2}; \quad \frac{x'^2}{1 - x'^2} = \frac{s - c}{2};\]
and accordingly
\[t = \mu^{\frac{1}{2}}\left\{\begin{aligned} &\log\{\surd(s + c + 2) - \surd(s - c\Sic{460})\} - \log\{\surd(s - c - 2\Sic{461}) - \surd(s - c)\} \\ &\quad - \surd\{(s + c + 1)^2 - 1\} \quad + \quad \surd\{(s - c + 1)^2 - 1\} \end{aligned}\right\}.\]

It is worthy of notice that the effect of making \(\epsilon = 0\) or \(e = -1\Sic{462}\) in this case, like that of making \(e = 1\) in the case of elliptic motion, is to reduce the motion to that of a body in a straight line, but with the difference that for the elliptic the reduced motion is that of a body moving between the point of instantaneous rest and the centre of force or point of infinite velocity, whereas for the hyperbola it is that of a body moving on the same side of these two points.

The theorem for the case of the parabola was given by Euler (1744), but reproduced independently by Lambert in the \emph{Insigniores Proprietates}, Sectiones 1, 2, in 1761.

\NFolio{S2}{523}I think the idea of the general theorem may not unlikely have originated in an observation of the accordance in form of the result for parabolic motion with that for motion in a straight line, an accordance easily verified to extend to motion in a circle. Such coincidence, to a mind open to the impressions of analogy, could hardly fail to suggest the necessity of the existence of a deeper-seated law, of which these extreme cases must represent the outcroppings. Euler's theorem is of course included as a particular case in Lambert's, and may be derived from it by making \(a\) infinite in the expression for \(t\) as a function of \(s\), \(c\), \(a\); but it may also be obtained independently as follows. Calling \(4m\) the latus rectum, retaining the rest of the notation, and writing \(\tan\frac{v}{2} = q\), \(\tan\frac{v'}{2} = q'\), we easily find
\[\begin{aligned} \frac{1}{2}\surd\Delta &= m(1 + qq'), \\ s &= m(2 + q^2 + q'^2), \\ \frac{t}{\surd 2} &= m^{\frac{3}{2}}\{(q - q') + \frac{1}{3}(q^3 - q'^3)\}. \end{aligned}\]
Hence the Jacobian
\[\frac{d(\frac{1}{2}\surd\Delta, s, \surd 2.t)}{d(m, q, q')}\]
becomes a multiple of the determinant
\[\begin{vmatrix} 1 + qq', & q', & q \\ 2 + q^2 + q'^2, & 2q, & 2q' \\ 3(q - q') + q^3 - q'^3, & 2 + 2q^2, & -2 - 2q^2\Sic{463} \end{vmatrix}.\]
Calling this
\[\begin{vmatrix} A, & B, & C \\ D, & E, & F \\ G, & H, & K \end{vmatrix},\]
it will be found that
\[\begin{aligned} (A, B, C) - \frac{H}{2A - F}(D, E, F) + \frac{E}{2A - F}(G, H, K) &= 0, B, -B, \\ (A, B, C) + \frac{K}{2A + E}(D, E, F) - \frac{F}{2A + E}(G, H, K) &= 0, -C, C; \end{aligned}\]
and consequently the Jacobian in question, as before, takes the form
\[\begin{vmatrix} A, & B, & C \\ 0, & B, & -B \\ 0, & -C, & C \end{vmatrix},\]
which is identically zero; so that \(t\) is a function only of \(s\), \(c\) when \(a\) is given, and one solution is left free between \(m\), \(q\), \(q'\).

\NFolio{S2}{524}Making \(q = \infty\), we have
\[\begin{gathered} m(q - q') = \surd(s - \surd\Delta) = \frac{\surd(s + c) - \surd(s - c)}{2}, \\ m(q + q') = \surd(s + \surd\Delta) = \frac{\surd(s + c) + \surd(s - c)}{2}, \\ mq = \frac{\surd(s + c)}{2}, \quad mq' = \frac{\surd(s - c)}{2}; \end{gathered}\]
and thus
\[t = \frac{1}{6}\{(s + c)^{\frac{3}{2}} - (s - c)^{\frac{3}{2}}\}.\]

There is a sort of pendant to Lambert's theorem which is worthy of notice. If we call \(\rho - \rho' = v\Sic{464}\) and \(c^2 - \sigma^2 = D\)\Sic{465}, writing
\[ae(\sin u' - \sin u) = \Omega,\]
we have also
\[\begin{gathered} (1 - e^2)a^2\{1 - \cos(u' - u)\} = D, \\ ea(\cos u - \cos u') = \sigma, \end{gathered}\]
from which we easily obtain
\[\Omega = \surd\frac{e^2c^2 - \sigma^2}{1 - e^2};\]
so that \(\Omega\) is a function only of \(c\), \(e\), \(\sigma\), as by Lambert's theorem it is a function only of \(c\), \(a\), \(s\). Moreover, since
\[\sin\left(\frac{u' - u}{2}\right) = \surd\frac{D}{2(1 - e^2)}\Sic{466},\]
it is apparent that the change in the mean anomaly is a complete function of the two variables \(\frac{\surd D}{b}\), \(\frac{c}{a}\), as by Lambert's theorem it is of the two \(\frac{\surd\Delta}{a}\), \(\frac{c}{a}\). Comparing the value of \(\Omega\) given immediately above with that which is contained in Lambert's theorem, the solution of a linear equation leads immediately, after certain simple reductions, to the equation
\[1 - e^2 = \frac{2(c^2 - \sigma^2)}{ss' + c^2 \pm \surd\{(s^2 - c^2)(s'^2 - c^2)\}},\]
where \(s' + s = 4a\). And as there is nothing to determine the signs of \(\rho\) or \(\rho'\), the above, by interchanging severally and independently \(\rho\), \(\rho'\) with \(-\rho\), \(-\rho'\), represents eight values of \(e\):---four corresponding to the change of \(\rho\) into \(-\rho\), and \(\rho'\) into \(-\rho'\), contained in the expression immediately above written, combined with the equation \(s' + s = \pm 4a\); and four in the conjugate expression
\[1 - e^2 = \frac{2(c^2 - s^2)}{\sigma\sigma' + c^2 \pm \surd\{(c^2 - \sigma^2)(c^2 - \sigma'^2)\}},\]
where \(\sigma' + \sigma = \pm 4a\).

\NFolio{S2}{525}Since we have also (calling \(i\) the angle between \(c\) and \(a\)) \(\cos i = \frac{\sigma}{ec}\) in the first case, and \(\cos i = \frac{s}{ec}\) in the second case, the problem of determining the conic, of which one focus, the major axis, and two points are given, is thus completely solved. This of course comprehends the analytical solution of the problem of determining the magnitude and position of the orbit of a planet from the periodic time, two heliocentric distances, and the included angle, of which no mention is to be found in any of the ordinary books of astronomy, or even in the \emph{Theoria Motus}, where one would naturally expect to find it.

There are thus eight values of \(e^2\), and the solution is eightfold. The sign of \(\cos i\) being left ambiguous does not raise the number to 16; for this ambiguity depends upon the fact of the direction of \(c\) being incapable of analytical representation; only one of these values of \(\cos i\) will appertain to any stated case. If \(F\) be the given focus, \(P\), \(Q\) the two given points, and \(G\) the second focus, by rotating the figure about the line \(FG\), \(P\), \(Q\) come into the positions \(P'\), \(Q'\); \(c\), \(s\), \(\sigma\) remain unaltered; but the angles between \(Q'P'\), \(FG\), and between \(QP\), \(FG\), become supplementary. If we chose to effect a direct solution of the problem of determining the orbit without the aid of the eccentric anomalies, we should have to eliminate \(\theta\), \(\theta'\) between the equations
\[\pm\rho = \frac{a(1 - e^2)}{1 - e\cos\theta}, \quad \pm\rho' = \frac{a(1 - e^2)}{1 - e\cos\theta'}, \quad c^2 = \rho^2 + \rho'^2 - 2\rho\rho'\cos(\theta - \theta').\]
This elimination will be found to lead to a quadratic equation in \(e^2\), the coefficients of \(e^6\) and \(e^8\) vanishing; and we thus obtain an eightfold solution as before, but in a more involved form. Or, again, we might write
\[\begin{gathered} \{a(1 - e^2) + ex\}^2 = \rho^2, \\ \{a(1 - e^2) + ex'\}^2 = \rho'^2, \\ xx' + yy' = c^2, \\ x^2 + y^2 = \rho^2, \quad x'^2 + y'^2 = \rho'^2, \end{gathered}\]
and between these five equations eliminate \(x\), \(x'\), \(y\), \(y'\). By the general theory of elimination, \(e^2\) should rise to the sixteenth degree in the resultant; but in fact it will rise only to the eighth. The following obvious geometrical construction will perfectly account \emph{à priori} for the existence of the excluded infinite values of \(e^2\).

Since
\[FP \pm GP = \pm 2a \text{ and } FQ \pm GQ = \pm 2a,\]
\(G\) will be any point in the intersection of either of two circles \(C_1\), \(C_2\) with either of the two \(K_1\), \(K_2\), where the squared radii of \(C_1\), \(C_2\) are \((2a + FP)^2\),\Sic{467} and of \(K_1\), \(K_2\) \((2a + FQ)^2\), \((2a - FQ)^2\) respectively. Consequently there are eight real or imaginary positions of \(G\) at a finite, and eight at an infinite distance.

\NFolio{S2}{526}It is obvious that, if we restrict the orbit to being elliptical, there can never be more than two admissible solutions; but treating the question more generally, any even number of solutions whatever may exist from 0 to 8, both inclusive. I am indebted to my able friend, Dr Hirst, for the following figure, illustrating the interesting case where all eight solutions are real and hyperbolæ.

\FigLine{\Fig{S2_526}{}}
In this figure
\[\rho(= FP) > 2a, \quad \rho'(= FQ) > 2a,\]
and likewise
\[\begin{gathered} \rho + \rho' - 4a > c, \\ 4a - \rho + \rho' < c, \\ 4a + \rho - \rho' < c. \end{gathered}\]

Supposing \(FP\), \(FQ\) to be each greater than \(2a\), there will be no difficulty in verifying the following statement.

One pair of hyperbolæ, in which \(P\), \(Q\) lie in the branch containing \(F\), will be always real; a second pair, in which they lie in the opposite branch, will be real or imaginary according as \(s\) is greater or less than \(c + 4a\), that is, according as \(2a\) is less or greater than \(\frac{s - c}{2}\). A third pair, in which the two given points are distributed between the two branches, will be real or imaginary respectively according as \(2a\) is less or greater than \(\frac{c + \sigma}{2}\); and a fourth pair, where the same distribution occurs, will be real or imaginary according as \(2a\) is greater or less\Sic{468} than \(\frac{c - \sigma}{2}\).

\NFolio{S2}{527}It is of course only with the first kind of hyperbolæ, that in which the given points lie in the branch concave to the given focus, with which the problem, regarded as an astronomical one, is concerned. But in all cases the formulæ given for the determination of \(e\) and \(i\) admit of immediate adaptation to logarithmic computation. Thus, for example, if we take the one which meets the case of distribution between the two branches of an hyperbola, namely,
\[e^2 - 1 = \frac{2(s^2 - c^2)}{(\sigma\sigma' + c^2) \pm \surd\{(c^2 - \sigma^2)(c^2 - \sigma'^2)\}},\]
writing
\[e = \sec\phi, \quad s = c\sec\lambda, \quad \sigma = c\cos\mu, \quad \sigma' = c\cos\mu',\]
we obtain
\[\begin{gathered} \tan\phi = \tan\lambda\sec\frac{\mu \pm \mu'}{2} \\ \pm\cos i = \cos\Sic{469}\lambda\cos\phi. \end{gathered}\]

Viewed as a question of analytical geometry, the investigation as to the reality of the curve would have to be treated in a more general manner; that is, without assuming, as I have done, the necessity of the inequalities \(s < \rho_1 + \rho_2\), \(\sigma\Sic{470} > \rho_1 - \rho_2\), where \(\rho_1\), \(\rho_2\) represent the two given focal distances; for it is a very important, although hitherto strangely neglected geometrical principle, that every real conic is at one and the same time an ellipse and hyperbola; namely, either an actual ellipse accompanied by an ideal hyperbola, or an actual hyperbola accompanied by an ideal ellipse. This may immediately be made manifest by considering how the ordinary rectangular-coordinate equation to a conic, with its origin transferred to a focus, is connected with the property of the conic in respect to its two foci. Calling \(\rho\), \(\rho'\) the two focal distances of any point, the equation to rectangular coordinates is obtainable by equating to zero the norm of the quantity \(2a \pm \rho \pm \rho'\), where \(\rho\) represents \(\surd(x^2 + y^2)\), and \(\rho'\) represents \(\surd\{(2ae + x)^2 + y^2\}\), which norm will only be of the \emph{second degree} in \(x\), \(y\), although a product of four factors each of the first degree in \(x\), \(y\), owing to the vanishing of the coefficients of the terms that ought to rise to the fourth degee\Sic{471} in the variables. Calling, then, this norm \(N\), we see that the quadratic equation \(N = 0\) is satisfied alike by the equations \(\rho + \rho' = 2a\) and \(\rho - \rho' = 2a\), the difference being that one of these will belong to the apex of an actual, and the other to that of an ideal triangle, according to the sign of \(e - 1\).

It may not be quite out of place here to show how immediately the knowledge of the existence of a third focus to the Cartesian ovals, that remarkable discovery of our illustrious Royal Society \emph{Laureate} of the year, flows from a similar process to the one above. For taking the norm of the expression
\[a\surd(x^2 + y^2) + \surd(b^2x^2 + b^2y^2 + 2bcx + c^2) + d^2\Sic{472},\] \NFolio{S2}{528}the equation to any such curve becomes
\[\begin{aligned} &\{(b^2 - a^2)(x^2 + y^2) + 2bcx + c^2\}^2 \\ &- 2d^2\{(b^2 + a^2)(x^2 + y^2) + 2bcx + c^2\} \\ &+ d^4 = 0, \end{aligned}\]
that is,
\[\begin{aligned} &(b^2 - a^2)^2(x^2 + y^2)^2 + 4bc(b^2 - a^2)x(x^2 + y^2) \\ &\quad + \{2(c^2 - d^2)b^2 - 2(c^2 + d^2)a^2\}(x^2 + y^2) \\ &\quad + 4b^2c^2x^2 + 4(c^2 - d^2)bcx + (c^2 - d^2)^2 = 0; \end{aligned}\]
in which equation \(a^2\), \(b^2\), \(c^2\), \(d^2\) may obviously be replaced by \(\alpha^2\), \(\beta^2\), \(\gamma^2\), \(\delta^2\), provided
\[\left.\begin{aligned} &\beta^2 - \alpha^2 &&= b^2 - a^2, \\ &\beta\gamma &&= bc, \\ &\alpha^2\delta^2 &&= a^2d^2, \\ &\gamma^2 - \delta^2 &&= c^2 - d^2 \end{aligned}\right\}.\]
Writing for \(a^2\), \(b^2\), \(c^2\), \(d^2\), \&c. \(a_1\), \(b_1\), \(c_1\), \(d_1\), and squaring the second equation, we obtain a symmetrical system of equations, namely,
\[\left.\begin{aligned} &\beta_1 - \alpha_1 = b_1 - a_1, \quad &&\gamma_1 - \delta_1 = c_1 - d_1, \\ &\beta_1\gamma_1 = b_1c_1, \quad &&\alpha_1\delta_1 = a_1d_1, \end{aligned}\right\}\]
for determining \(\alpha_1\), \(\beta_1\), \(\gamma_1\), \(\delta_1\). Throwing out the solution \(\alpha_1 = a_1\), \(\beta_1 = b_1\), \(\gamma_1 = c_1\), \(\delta_1 = d_1\), only one other solution will be found to exist, which, restoring the original variables, becomes
\[\begin{gathered} \alpha^2 = \frac{b^2 - a^2}{c^2 - d^2}d^2, \quad \beta^2 = \frac{b^2 - a^2}{c^2 - d^2}c^2, \\ \gamma^2 = \frac{d^2 - c^2}{a^2 - b^2}b^2, \quad \delta^2 = \frac{d^2 - c^2}{a^2 - b^2}a^2, \end{gathered}\]
with the condition that \(\beta\gamma = bc\).

The complete arithmetical determination of the signs to be given to the several quantities \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) requires a distinct and detailed examination, which it would be irrelevant to enter upon in this place; it is enough to see that a second focus \(G\) at the distance \(\frac{c}{b}\) from a given one \(F\) may be moved along the line \(FG\) to a new focus \(H\) at the distance \(\frac{\gamma}{\beta}\) from \(F\), the \emph{modulus} \(\frac{b}{a}\) becoming simultaneously replaced by \(\frac{\beta}{\alpha}\), and the constant \(\frac{d}{a}\) by the constant \(\frac{\delta}{\alpha}\). I am not aware that M. Chasles has ever disclosed the \emph{aperçu} which led him to this unlooked-for discovery. It is to be hoped that he will not allow future ages to labour under the same doubt as to the source from which he drew it as we must, it is to be feared, ever remain under with regard to the \NFolio{S2}{529}origin of Newton's rule, recently demonstrated, or Lambert's theorem, the motive to this paper. In this age of the world \emph{euristic} is even more important to the promotion of science, and its secrets less likely to be recovered than those of mere \emph{apodictic}.

Since a focus may be regarded as the intersection of two tangents from the circular points of infinity, we may generalize the problem of constructing the orbit by considering it as a particular case of constructing the conic which passes through two given points, touches two given straight lines, and has a principal axis of given length.

Taking the two given lines supposed to be inclined to each other at the angle \(\alpha\) as the axes of coordinates, the equation to the curve may be written under the form
\[(Ax + Cy + 1)^2 = 2B^2xy,\]
which, writing
\[x = \xi - \frac{C}{2AC - B^2}, \quad y = \eta - \frac{A}{2AC - B^2},\]
becomes
\[A^2\xi^2 + 2(AC - B^2)\xi\eta + C\Sic{473}\eta^2 = \frac{2B^2}{2AC - B^2}.\]
Adding \(\lambda(\xi^2 - 2\cos\alpha\xi\eta + \eta^2)\) to the left-hand side of the equation, the discriminant of that side so augmented becomes
\[(\sin\alpha)^2\lambda^2 + (A^2 + 2\cos\alpha AC + C^2 - 2\cos\alpha B^2)\lambda + B^2(B^2 - 2AC).\]
Hence, calling the squared reciprocal of the given principal semiaxis \(q\), and writing \(\lambda = \frac{2B^2}{2AC - B}\Sic{474}q\), we obtain
\[\begin{aligned} &4\sin\alpha^2q^2B^2 + 2(2AC - B)^2\Sic{475}(A^2 + 2\cos\alpha.AC + C^2 - 2\cos\alpha.B^2)q \\ &\quad + (B^2 - 2AC)^3 = 0; \end{aligned}\]
combining which with any of the four couples of linear equations,
\[pA \pm \surd(2pq)B + qC + 1 = 0, \quad p'A \pm \surd(2p'q')B + q'C + 1 = 0,\]
obtained by substituting for \(x\), \(y\) the coordinates of the two given points, we obtain six sets of quadruple solutions, making twenty-four \emph{finite} solutions in all. This result is in perfect accordance with that which applies to the case of the tangents meeting at the focus; for when \(\frac{1}{q}\) is the square of the principal semiaxis in which the focus lies, we have already found eight solutions; and when \(\frac{1}{q}\) refers to the other semiaxis, we have
\[\frac{8}{q} = 8a\Sic{476}(1 - e^2) = \frac{(s + s')^2(c^2 - \sigma^2)}{ss' + c^2 \pm \surd\{(s^2 - c^2)(s'^2 - c^2)\}};\]
which, considering \(c\), \(s\), \(\sigma\) given, leads to a biquadratic in \(s'\) which serves to fix the curve; and as there are four systems of values of \(s\), \(\sigma\) arising from \NFolio{S2}{530}the permutations of the signs of \(\rho\), \(\rho'\), we thus have four times four, or sixteen solutions over and above the previous eight, making twenty-four in all, as in the general case.

We might generalize the problem otherwise by supposing given, not the magnitude of a principal axis, but that of a diameter through the intersection of the two given tangents; or, again, in quite a different direction by supposing three points \(P\), \(Q\), \(R\) to be given in a \emph{Cartesian oval} defined by the equation \(k\rho - \rho' = 2a\), \(\rho\) referring to a given focus \(F\), and \(\rho'\) to a second focus \(G\) to be determined, \(a\) also being given, but \(k\) being to be determined. It is easy to see that in this case also the position of \(G\) may be obtained by the intersections of circles; for the ratios \(PG : QG : RG\) will be known; there will thus be eight pairs of solutions arising from the permutations of the signs of \(\rho_1\), \(\rho_2\), \(\rho_3\) which measure \(FP\), \(FQ\), \(FR\); and calling \(\frac{FG}{2a}e\), it would be an interesting analytical question to express the eight systems of \(k\) and \(e\) in terms of \(\rho_1\), \(\rho_2\), \(\rho_3\), and \(c_1\), \(c_2\), \(c_3\) the three chords joining \(P\), \(Q\), \(R\),---these six quantities, of course, being not independent but connected by the well-known equation between the mutual squared distances of any four points from one another on a plane.

Touching the Cartesian ovals, Mr Crofton has well remarked that a circle may be regarded as one of a very peculiar kind. For if we take any two points electrical images of one another, inverses, in Dr Hirst's language, or, as I prefer to call them, reciprocals or \emph{harmonics} in respect to a given circle, the distances \(\rho\), \(\rho'\) of any point in the circle from them will be connected by the equation \(-k\rho + \rho' = 0\); so that any pair of harmonics whatever of a circle may be regarded as foci of such curves. The third focus correlated to each pair will evidently be the centre; for, calling its distance from any point in the circle \(\rho''\), we have \(0.\rho + \rho'' = c\); in the first equation the modulus \(k\) is finite and the constant zero; in the second the modulus is zero and the constant finite. Consequently a circle is a Cartesian oval, not only as a particular case of a conic, but \emph{proprio Marte} and porismatically in quite another sort of way\Fn{Thus it will be seen that, besides its derivation through the ellipse, the circle descends by a short cut immediately from the Cartesian oval; recalling to mind the singular condition of consanguinity of the ill-fated descendants of Laius, at once children and grand-children to their mother, sons and brothers to their father. Viewed as sprung from the ellipse, there should be but two coincident Cartesian foci to the circle; it is the fraternal aspect of the relationship which brings into view the existence of an infinite number of such foci in the circle; every point in fact being a focus. This is explained by considering the circle so descended, not (like a conic) as a Cartesian oval with a branch at an infinite distance, but without such branch, and as doubled upon itself; thus the circular points at infinity become each double points, and, as well remarked by Mr Cayley, every line through either such double point is analytically a tangent to the curve, and thus every point in the plane of the circle, being the intersection of two such tangents, ought to be, as it is, a \emph{focus}.}. Now it is well known that a conic may be described \NFolio{S2}{531}by two forces (varying as the inverse square of the distance, and tending to its two foci). This led me to inquire whether some analogous theorem did not hold of a circle in respect to any of its pairs of foci, that is of harmonics; and I find such is the case, as the annexed simple investigation will make manifest.

Call the radius of the circle \emph{unity}; \(c\), \(\frac{1}{c}\) the distances of two harmonics from its centre; \(\frac{\mu}{\rho^n}\), \(\frac{\mu'}{\rho'^n}\) two forces tending to these points respectively; then by duly assigning the initial velocity, we are at liberty to suppose the constant zero in the equation for \emph{vis viva}, so as to be able to write
\[v^2 = \frac{2\mu}{(n - 1)\rho^{n-1}} + \frac{2\mu'}{(n - 1)\rho'^{n-1}};\]
we have also
\[\frac{\rho'}{\rho} = \frac{\frac{1}{c} - 1}{1 - c} = \frac{1}{c}.\]

In order that the circle may be described under the circumstances above supposed, it is necessary and sufficient that
\[v^2 = \frac{\mu}{\rho^n}\cos i + \frac{\mu'}{\rho'^n}\cos i',\]
\(i\), \(i'\) being the angles which \(\rho\), \(\rho'\) respectively make with the normal; that is
\[\begin{aligned} v^2 &= \frac{\mu}{\rho^n}\left(\frac{1 - c^2 + \rho^2}{2\rho}\right) + \frac{\mu'}{\rho'^n}\left(\frac{1 - \left(\frac{1}{c}\right)^2 + \rho'^2}{2\rho'}\right) \\ &= \frac{1}{2}\left(\frac{\mu(1 - c^2)}{\rho^{n+1}} + \frac{\mu'\left(1 - \frac{1}{c^2}\right)}{\rho'^{n+1}}\right) + \frac{1}{2}\left(\frac{\mu}{\rho^{n-1}} + \frac{\mu'}{\rho'^{n-1}}\right). \end{aligned}\]

Hence, in order to satisfy this identity, we must have
\[\mu\frac{1 - c^2}{\rho^{n+1}} + \mu'\frac{1 - \frac{1}{c^2}}{\rho'^{n+1}} = 0,\]
or
\[\mu = \frac{1}{c^2}\left(\frac{\rho}{\rho'}\right)^{n+1}\mu' = c^{n-1}.\mu';\]
so that
\[\frac{\mu'}{\rho'^{n-1}} = \frac{\mu}{\rho^{n-1}}.\]
And accordingly the required identity will be completely satisfied if we further make
\[\frac{\mu}{2} = \frac{2\mu}{n - 1}, \text{ or } n = 5,\] \NFolio{S2}{532}which implies
\[\mu = c^4\mu', \text{ or } \frac{\mu}{c^2} = \frac{\mu'}{\gamma^2},\]
\(c\), \(\gamma\) being the distances of the respective centres of force from the centre of the orbit.

The \emph{vis viva} consists of two equal parts, \(\frac{\mu}{2\rho^4}\), \(\frac{\mu'}{2\rho'^4}\), each centre contributing, as it were, equally to its production. To find the time, calling \(u\) the angle which the orbit swept out subtends at the centre, we have
\[\left(\frac{du}{dt}\right)^2 = \frac{\mu}{\rho^4},\]
or
\[t = \int\frac{du\rho^2}{\mu^{\frac{1}{2}}} = \frac{1}{\mu}\Sic{477}\int du(1 + c^2 - 2c\cos u);\]
and \(P\), the periodic time, will be \(\frac{2F}{\mu^{\frac{1}{2}}}\Sic{478}(1 + c^2)\), or, restoring the value of \(a\) to the radius, the period becomes \(\frac{2\pi}{\mu^{\frac{1}{2}}}a(a^2 + c^2)\), which of course is the same as
\[\frac{2\mu}{\mu'^{\frac{1}{2}}}\Sic{479}a(a^2 + \gamma^2).\]

If we now suppose the two absolute forces \(\mu\), \(\mu'\), and \(\delta\) the distance between them, to be given, the problem of determining the magnitude and position of the orbit and the periodic time may be easily effected; for we have only to find \(c\), \(\gamma\) and \(a\) from the equations
\[\begin{gathered} c\gamma = a^2, \\ \frac{c^2}{\gamma^2} = \frac{\mu}{\mu'}, \\ \gamma - c = \delta, \end{gathered}\]
from which results
\[\begin{gathered} a = \frac{(\mu\mu')^{\frac{1}{4}}}{\mu'^{\frac{1}{2}} - \mu^{\frac{1}{2}}}\delta, \\ c = \frac{\mu}{\mu'^{\frac{1}{2}} - \mu^{\frac{1}{2}}}\Sic{480}, \quad \gamma = \frac{\mu'^{\frac{1}{2}}}{\mu'^{\frac{1}{2}} - \mu^{\frac{1}{2}}}\Sic{481}, \\ P = 2\pi\frac{\mu^{\frac{1}{4}}.\mu'^{\frac{3}{4}} + \mu^{\frac{3}{4}}.\mu'^{\frac{1}{4}}}{(\mu'^{\frac{1}{2}} - \mu^{\frac{1}{2}})^3}\delta^3. \end{gathered}\]
Also the velocity at either apse is given by the formula \(v = \frac{\mu}{(a \mp c)^2}\Sic{482}\), which gives \(\frac{(\mu'^{\frac{1}{4}} \pm \mu^{\frac{1}{4}})^2}{\delta}\Sic{483}\) for the two limiting velocities.

\NFolio{S2}{533}Again, the general expression for the time is
\[t = \frac{(a^2 + c^2)}{\mu^{\frac{1}{2}}}\Sic{484} \left\{u - \frac{2ac}{a^2 + c^2} \sin u\right\}.\]

Suppose, then, a planet to be describing an ellipse under the attraction of the sun, and a fictitious body moving in a circle described about its axis major to leave an apse simultaneously with the planet, and that its velocity parallel to the axis major always remains equal to that of the planet in the same direction. Then the arc swept out by such body subtends at the centre the angle which measures the eccentric anomaly of the planet, and may be termed its eccentric follower. The motion of this eccentric follower may be physically produced by supposing it to be attracted to two centres of force of proper absolute magnitudes and duly placed in the major axis, attracting according to the inverse fifth power of the distance; this is an immediate consequence from the preceding expression for \(t\).

If we call \(M\) the absolute force of the sun, it will readily be seen that we must have
\[\begin{gathered} \mu = \frac{(a^2 + c^2)^2}{a} M, \\ \mu' = \frac{(a^2 + \gamma^2)}{a}\Sic{485} M; \end{gathered}\]
where \(c\), \(\gamma\) are the distances of the two new centres of force from the centre of the planetary orbit, and satisfy the equation
\[\frac{2ac}{a^2 + c^2} = e,\]
or
\[c^2 - \frac{2a}{e} c + a^2 = 0,\]
which gives
\[c = \frac{a - b}{e}, \quad \gamma = \frac{a + b}{e};\]
\(b\) representing the semi-minor axis. \(c\) being equal to
\[\frac{a \{1 - \surd(1 - e^2)\}}{e}, \quad c - ae = a \frac{\surd(1 - e^2)}{e} \{\surd(1 - e^2) - 1\},\]
and is always negative, so that the interior centre of force always lies between the centre of the orbit and the sun; when \(e\) is small it lies about midway between these two points, but nearer to the latter than the former: for example, if we were to suppose \(e = \frac{3}{5}\), we should have \(ae = \frac{3a}{5}\), \(\frac{a \{1 - \surd(1 - e^2)\}}{e} = \frac{a}{3}\), which differs not very much from \(\frac{3a}{10}\).

\NFolio{S2}{534}It is perhaps remarkable---at all events I am not aware whether any one has remarked, that the motion of the \emph{eccentric follower} of a planet may also be brought about by a single force placed at the sun itself, attracting according to the law which is consistent with the body describing a circle. This is immediately apparent; for if we call \(S\) the position of the centre of force, \(C\) the centre of the circle, \(c\) the distance of \(S\) from \(C\), \(a\) the radius of the circle, \(P\) any point in it, calling \(i\) the angle \(SPC\), \(u\) the angle \(PCS\), we have
\[v = \frac{h}{p} = \frac{h}{\rho \cos i} = \frac{h}{a - c \cos u};\]
so that \(\frac{dt}{du} = \frac{a^2}{h} \left\{1 - \frac{c}{a} \cos u\right\}\), which proves the point in question\Fn{Hence follows the \emph{statical} proposition that the force which tending to any centre retains a point in a circular orbit may be resolved into two forces tending to two fixed centres, each varying as the inverse fifth power of the distance: this proposition will be generalized subsequently in the text.}.

The force \(f\) for this case has been given by Newton in the third section of the \emph{Principia}; it can be obtained instantaneously from the equation
\[v^2 = af \cos i = - \frac{a}{2} \frac{dv^2}{d\rho} . \frac{\rho^2 + a^2 - c^2}{2\rho}\Sic{486};\]
so that
\[\frac{dv^2}{d\rho . v^2} = \frac{- 4a\rho}{\rho^2 + a^2 - c^2}\Sic{487},\]
or
\[v^2 = \frac{C}{(\rho^2 + a^2 - c^2)^2}; \quad f = - \frac{C\rho}{(\rho^2 + a^2 - c^2)^3}.\]

Calling \(\rho'\) the remainder of the chord \(R\) of which \(\rho\) is a part,
\[\rho^2 + (a^2 - c^2) = \rho^2 + \rho\rho' = \rho R;\]
so that \(f\) varies as
\[\frac{1}{\rho^2 R^3},\]
as given in the \emph{Principia}, and of course, if the force-centre is at the extremity of a diameter, \(f\) varies as \(\frac{1}{\rho^5}\), which is the case in which our two reciprocal foci come together. When one of them is at the centre, the other goes off to infinity, and the actual amount of force exerted by it, \(\frac{\mu'}{r'^5}\), or \(\frac{\mu}{r^4} . \frac{r'^4}{r'^5}\), becomes zero when \(\frac{\mu}{r^5}\) is finite; so that this case returns to that of a single force at the centre of the circle. If we wished to find the general law of the respective forces \(f\), \(f'\) at the two reciprocal foci suitable to produce motion in the circle we might proceed as follows:---Calling \(i\), \(i'\) the angles \NFolio{S2}{535}between the radii vectores drawn to these points from any point in the circle and the radius at that point, and writing
\[V = 2 \int dr . f, \quad V' = 2 \int dr' . f',\]
we have to satisfy the equation
\[\frac{1}{2}\Sic{488} \frac{dV}{dr} \cos i + \frac{1}{2}\Sic{489} \frac{dV'}{dr'} \cos i' + V + V' = 0.\]

Writing \(z = \frac{r}{\surd(c)} = \frac{r'}{\surd(r)}\Sic{490}\), and taking \(\psi(z)\), any arbitrary function of \(z\), we may write
\[\frac{dV}{dr} + \frac{4r}{a^2 - c^2 + r^2} V = \frac{4r}{a^2 - c^2 + r^2} \psi(z),\]
or
\[\frac{dV}{dz} + \frac{4cz}{a^2 - c^2 + cz^2} V = \frac{4cz}{a^2 - c^2 + cz^2} \psi(z);\]
and then
\[\frac{dV'}{dz} + \frac{4\gamma z}{a^2 - \gamma^2 + \gamma z^2} V' = \frac{- 4\gamma z}{a^2 - \gamma^2 + \gamma z^2} \psi(z).\]
Integrating these equations, we find
\[\begin{gathered} V = \frac{4c}{(a^2 - c^2 + cz^2)^2} \int dz\,[z(a^2 - c^2 + cz^2)] \psi z, \\ V' = \frac{- 4\gamma}{(a^2 - \gamma^2 + \gamma z^2)^2} \int dz\,[z(a^2 - \gamma^2 + \gamma z^2)] \psi z; \end{gathered}\]
also
\[f = \frac{\surd(c) z}{a^2 - c^2 + cz^2}\Sic{491} (\psi z - V).\]
Hence, making
\[\psi z = \frac{c^{\frac{3}{2}} \phi' z}{2z(a^2 - c^2 + cz^2)},\]
we have
\[\begin{gathered} f = \frac{\phi'(z)}{(\gamma - c + z^2)^2} - \frac{4z\phi z}{(\gamma - c + z^2)^3}, \\ f' = - \frac{\phi' z}{(c - \gamma + z^2)^2} + \frac{4z\phi z}{(c - \gamma + z^2)^3}, \end{gathered}\]
\(\phi\) being any arbitrary function, and \(z\) representing \(\frac{r}{\surd(c)}\) or \(\frac{r'}{\surd(r)}\Sic{492}\). A similar method will apply to the determination of the forces at the foci whereby any conic may be described\Fn{Employing the equation \[V + V' + \frac{1}{2} \left(\frac{dV}{dr} + \frac{dV'}{dr'}\right) \rho \cos i = 0,\] replacing \(\rho \cos i\) by its equivalent \(\frac{rr'}{a}\), writing \(r - a = a - r' = z\), and decomposing the equation above written into \[V + \frac{1}{2}\Sic{493} \frac{dV}{dz} (a^2 - z^2) = \phi z; \quad V' + \frac{1}{2} \frac{dV'}{dz} (a^2 - z^2) = \phi z,\] integrating the two equations, and making suitable substitutions, thence results \[\left.\begin{aligned} f &= \frac{r'}{r} \psi'(r - a) - 2\mu a \frac{\psi(r - a)}{r^2} \\ f' &= \frac{r}{r'} \psi'(a - r') - 2\mu' a \frac{\psi(a - r')}{r'^2} \end{aligned}\right\}.\]}.

\NFolio{S2}{536}It may be worth while pointing out a somewhat singular consequence of the laws that have been above established for the motion of a body in a circle about two reciprocal points as centres of force. It is an immediate and now well known, although for a time singularly overlooked, consequence\Fn{See an article by M. Ossian Bonnet among the valuable notes of M. Bertrand's edition of the \emph{Mécanique Analytique}. The principle referred to must be taken with \emph{analytical} latitude, or the range of its application will be unduly restricted. For instance, it is well known and easily demonstrable that a body starting from rest in a position where it is equally drawn by two forces converging to centres attracting according to the law of nature, will oscillate in the arc of an hyperbola. Here the principle seems inapplicable; for the hyperbola will be concave to one focus of attraction and convex to the other, but a curve actually described about either focus would be concave towards it. But in fact the principle does apply; for, analytically speaking, \emph{any conic whatever} may be described about an attractive centre of force varying as the inverse square; only if it be convex to the centre of attraction, its \emph{vis viva} will be a negative quantity, and the motion imaginary. In the case above supposed, the \emph{vis viva} due to each centre of force acting singly will be equal, but with contrary signs, so that the body in such position must be supposed to be at rest; then, by virtue of the principle enunciated, it will for ever continue to move in the hyperbola, in which it would move \emph{really} under the influence of one centre, \emph{imaginarily} under that of the other,---the imaginary motion blended with the real continuous one changing the character of the latter into a reciprocating movement, which is in no way contradictory to M. Ossian Bonnet's theorem, which only determines the \emph{locus}, but not the \emph{direction} of the movement at any point.} of the linear form of the equation \((\Sigma f \cos i) \rho = C - 2\Sigma \int dr\,(f)\) [where \(f\) is any central force, and \(i\) the angle which it makes with \(\rho\), the radius of curvature at any point], which equation\Fn{I am informed by the highest authority, the author of Reports on Mechanics, which have become classic, that he has never seen this equation anywhere before employed. It is of course an obvious generalization of Newton's rule, connecting the velocity with that due to a single central force acting through one-fourth of the chord of curvature. As it springs from a combination of the law of \emph{vis viva} with that for centrifugal force, I propose to call it the \emph{Equation of Radial Work}. By aid of it, it is easy to establish the following theorem, giving the most general binary system of forces acting to \emph{two centres}, which will make a body describe \emph{any} given orbit. Call \(V\), \(V'\) the respective \emph{force-functions} \(\left(\text{so that } \frac{dV}{dr}, \frac{dV'}{dr'} \text{ are the two central forces}\right)\). Call \(P\), \(P'\) the squared perpendiculars on the tangent from the two centres respectively, \(\phi\) an \emph{arbitrary} function of any \emph{affection} of the position of the revolving body (for example, of the length of arc or radius of curvature at any point), then \[V = \frac{\int \phi dP}{P}, \quad V' = \frac{- \int \phi dP'}{P'},\] will be the general system in question. When the stored-up work for each point in the orbit is known, the \emph{radial equation} gives the central forces without integration. Thus, for example, if a body move in an ellipse with uniform velocity acted on by forces towards the foci, the equation in question shows that they are equal, and vary as the inverse square of the conjugate diameter.} exhibits the sole necessary and sufficient condition for any determinate orbit being described, that, if several sets \NFolio{S2}{537}of forces taken separately can make a body describe a certain path, then all the sets acting collectively will make it describe the same path, provided the \emph{vis viva} at the starting-point, on the latter supposition, is the sum of the \emph{vires vivæ} on the former one.

Suppose, now, a zone of matter bounded by two arbitrary contours \(P\), \(Q\) to lie anywhere within a circle \(C\), and another zone bounded by two contours \(P'\), \(Q'\), the geometrical inverses (or reciprocals) of \(P\), \(Q\) to lie outside the same. Then these two zones may be divided into corresponding rectangular elements by transversals drawn through the centre of the circle, points being taken all along every radius of one zone, and corresponding points along the radii of the other. If \(r\), \(r'\) be the distances of the centres of any two corresponding elements thus obtained from the centre of the circle, \(d\theta\) the angle between the two transversals which pass through both pairs of points in both figures, \(E\), \(E'\), the areas of the respective elements, will be
\[d\theta . dr . r; \quad d\theta(- dr') r', \text{ that is, } - d\theta d\left(\frac{a^2}{r}\right) \frac{a^2}{r};\]
so that
\[\frac{E}{E'} = \frac{r^4}{a^4} = \frac{r^2}{r'^2}.\]
Hence if the densities of \(E\), \(E'\) be the same, and they \emph{attract} with forces varying as the inverse fifth power of the distance, they will serve to make a body describe the circle in question, \(E\), \(E'\) taking the place of \(\mu\), \(\mu'\) and \(r\), \(r'\) of \(c\), \(\gamma\) in our previous formulæ; and as this is true of each pair of elements, it will be true of the two entire zones which they compose, the law of density being perfectly arbitrary, except that it must be the same for \emph{corresponding points} in the interior and exterior zones. The contour \(Q\) may be made to coincide with \(Q'\) at the circumference of \(C\) if we please; and then, as a particular case of the proposition above, we may suppose the united zones to consist of homogeneous matter, or, if we please, of matter whose density at any point is only a function of the angular position of the line joining the point to the centre of the circle. Thus, if we suppose a plate of matter of uniform density and of indefinite extent, and attracting according to the law of the inverse fifth power, a point anywhere placed upon it may be made to move in any desired circle under the influence of the plate's attraction, if we cut away a portion of the plate surrounding the centre of such circle, and leave a proper margin exterior to the circle---the rule being that the intrados of the figure so obtained may be of any form whatever, provided the extrados be its electrical image or inverse. The initial velocity to be communicated to the moving point will of course be determined by the form of either of these bounding curves.

It is hardly necessary to add that instead of a zone we may take a patch of matter bounded by a contour of any form within the circle \(C\), and then, \NFolio{S2}{538}finding the inverse of this contour so as to obtain a corresponding external patch, the two together, by the combined attractions of their particles according to the inverse fifth power of the distance, will serve to make a body describe the circle \(C\); and conversely, since any two circles may be made reciprocals (inverses) to each other by duly determining the centre and radius of the circle of reference, it follows that any two circles of matter attracting according to the above law, will serve to keep a body moving in a certain third circle.

By calculating the attractions of these two circular images, and replacing them by forces tending to their centres, we shall be able to transform and generalize the results previously obtained. But first it will be expedient to recall attention to the form of the single central force which serves to make a body describe a circle. We have found that such force, when the centre lies within the orbit, is of the form \(\frac{\mu\rho}{(\rho^2 + k)^3}\); and it is easy to see that when external thereto, it takes the form \(\frac{\mu\rho}{(\rho^2 - k)^3}\), in either case \(k\) being the product of the two distances of the force-centre from the extremities of the diameter drawn through it; when the force is external, this product is the square of the tangent drawn to the circle from the centre. At the points of contact the force and velocity both become infinite, and the latter changes its sign.

In a physical sense, only the concave part of the circle will be described by virtue of attraction to the centre, the revolving body going off in a straight line towards the centre when any point of contact is reached, and in like manner only the convex part by virtue of the repulsive force from the centre, the body going off in a straight line towards infinity on reaching such point; but inasmuch as in either case an infinitesimal deviation from the tangential direction will cause the remainder of the orbit to be described, we may consider, in an \emph{analytical} sense, that the revolving body under the influences of such force describes the entire orbit. We may give the name of \emph{clyclogenous\Sic{494}} force to any central force of the form \(\frac{- \mu\rho}{(\rho^2 \pm k)^3}\), and, if we care to draw the distinction, call it internally cyclogenous or endocyclogenous when the \(k\) is positive, and externally cyclogenous or exocyclogenous when \(k\) is negative. If we call the cyclogenous-force-function \(V\), so that \(\frac{dV}{d\rho}\) is the cyclogenous force itself, we have, by integration, \(V = \frac{1}{4} . \frac{\mu}{(\rho^2 \pm k)^2}\).

Let us now proceed to calculate the attraction of a circular plate (of radius \(r\)) of uniform density, whose particles attract according to the \NFolio{S2}{539}law of the inverse fifth power of the distance, upon an external particle at the distance \(\rho\) from the centre. If we call this \(g \frac{dP}{d\rho}\Sic{495}\), we have
\[P = \frac{g}{4} . \int_0^r dr\Sic{496} \int_0^{2\pi} \frac{rdr . d\theta}{(r^2 + \rho^2 - 2r\rho \cos \theta)^2}.\]

By comparison of \(\int_0^{2\pi} \frac{d\theta}{(r^2 + \rho^2 - 2r\rho \cos \theta)^2}\) with the integral which represents twice the area of an ellipse of excentricity, \(\frac{2r\rho}{r^2 + \rho^2}\), we find instantaneously
\[P = \frac{\pi g}{4} \int_0^r \frac{2(\rho^2 + r^2) rdr}{(\rho^2 - r^2)^3} = \frac{\pi}{4} \frac{gr^2}{(\rho^2 - r^2)^2}.\]

Thus \(P\) is of the form of the cyclogenous-force-function, so that the \emph{force of attraction to the centre of a circular plate attracting according to the inverse fifth power of the distance, upon an exterior point, is an external cyclogenous force.} From this we may easily draw the conclusion that any circular orbit cutting orthogonally a circular plate whose particles attract according to the inverse fifth power of the distance may be described (or, at all events, the concave part of it be described) by virtue of such force of attraction.

Let us now consider the joint effect of two such circular plates, \emph{images} of one another, lying one entirely within, the other entirely without a given circle. The centres of two such circles, it will be borne in mind, are \emph{not} images of one another. Let \(r\), \(r'\) be the radii of the two images, \(a\) of the image-making circle; call the distances of the centres of the images from that of the image-making circle \(c\), \(c'\) respectively. The points of contact of the images with a common \emph{exterior} tangent will be corresponding points, and this tangent will pass through the centre of the circle of reference; whence we easily derive \((c^2 - r^2)(c'^2 - r'^2) = a^4\), and by similar triangles
\[\frac{c}{c'} = \frac{r}{r'}.\]
Hence
\[(c^2 - r^2)^2 = \frac{c^2}{c'^2} a^4.\]
Whence, remembering that \(r\) must be less than \(c\), we have
\[c^2 - r^2 = \frac{c}{c'} a^2, \quad c^2\Sic{497} - r'^2 = \frac{c'}{c} a^2;\]
so that
\[r^2 = c^2 \left(1 - \frac{a^2}{cc'}\right); \quad r'^2 = c'^2 \left(1 - \frac{a^2}{cc'}\right)\FnM{en240}.\]\FnT{en240}{Calling \(F\), \(G\) the two centres, \(F'\), \(G'\) the images of \(F\), \(G\) respectively, \(O\) the centre of the image-making circle, it is easily seen that \(r^2 = FO . FG'\), \(r'^2 = GO . GF'\).} \NFolio{S2}{540}Consequently, calling \(1 - \frac{a^2}{cc'} = \pm q\), if \(F\), \(G\), two points in the diameter of the image circle, be distant \(c\), \(c'\) respectively from its centre, and two cyclogenous forces \(\frac{\lambda c^2 \rho}{(\rho^2 \mp qc^2)^3}\), \(\frac{\lambda c'^2 \rho'}{(\rho'^2 \mp qc^2)^3}\Sic{498}\) tend to \(F\) and \(G\), two such forces will serve to make a body describe a circle, and, as we shall see, will be statically equivalent to a single cyclogenous force tending to a fixed point, presently to be determined\Fn{The proof of this through the medium of the two circular images requires \(-q\) to be employed; but the laws of \emph{analytical} continuity allow \(q\) to be made to change its sign.}.

It follows from what has been shown of any two corresponding elements in the two figures, that the total \emph{vis viva} contributed by each at any moment of time, to the entire amount of stand-up\Sic{499} work in the revolving body is the same; consequently, confining our attention to one of the image circles, we see that \(v^2 \propto \frac{1}{(\rho^2 \pm qc^2)^2}\). Hence using \(u\) to denote, as before, the angle at the centre, we have
\[\frac{du}{dt}\Sic{500} \propto a^2 + c^2 \pm qc^2 - 2ac \cos u,\]
which is of the \emph{form} which gives the motion of a planet in eccentric anomaly; consequently, by a proper adjustment of the constants, the motion due to the cyclogenous centres \(F\), \(G\) may be made identical with the motion in a circle of radius \(a\) with centre at \(O\), about the single cyclogenous-force centre at \(S\). Call \(ae\) the distance of \(S\) from \(O\), \(M\) the absolute force at \(S\), then, comparing the \emph{vis viva} on the two suppositions at the two apsidal points, and again availing ourselves of the law of equal production of \emph{vis viva} from the two force-centres \(F\), \(G\), we obtain
\[\frac{2\lambda c^2}{[(a \mp c)^2 + qc^2]^2} = \frac{M}{[(a \mp ac)^2 + (a^2 - a^2 e^2)]^2}\Sic{501}.\]
Hence
\[\frac{(a - c)^2 + qc^2}{(a + c)^2 + qc^2} = \frac{a - ae}{a + ae}\]
or
\[(1 + q) c^2 - \frac{2a}{e} c + a^2 = 0.\]

Calling \(c\), \(c'\) the two roots of this equation, we have
\[\frac{1}{c} + \frac{1}{c'} = \frac{1}{2ae}\Sic{502};\]
or, which is the same thing, the points \(O\), \(F\), \(S\), \(G\) form a system of four points in harmonic relation.

Hence, if we take a system of points, \(F\), \(F'\), \(F'' \ldots G\), \(G'\), \(G'' \ldots\) in \emph{involution}, the double points of the system being at \(S\) and \(O\), the cyclogenous force at \(S\) \NFolio{S2}{541}will be statically equivalent to two cyclogenous forces directed to any two corresponding points \(F\), \(G\).

It is possible that this theorem may be modified so as to admit of further generalization, and be made to extend to an arbitrary system of points in involution, without regard to the condition of \(O\) being one of the double points; but I have not had time to consider this point.

In the particular case where \(F\), \(G\) become images, in respect to the circular orbit annexed to the force at \(S\), the cyclogenous centres \(F\), \(G\) become centres of attraction, following the law of the simple inverse fifth power, as already found. Since in all cases the absolute forces at \(F\), \(G\) are proportional to the squares of their distances from \(O\), if we make \(cc' = a'^2\), and draw the circle whose centre is at \(O\) and radius is \(a'\), and take two figures, images of one another in respect to this circle, by the same reasoning as applied to the case of \(a' = a\) it may be proved that, provided the densities at corresponding points of such images be the same, and the particles attract according to a certain fixed cyclogenous law, their joint action will support a body in a circular orbit whose radius is \(a\) and centre at \(O\). We might again assume two such images to be circular, calculate the law of attraction towards the centres according to the supposed law, and so return to a new system of conjugate points replacing \(F\) and \(G\); but I have not had time to ascertain whether such transformation would or would not lead to a new theorem, or merely, as is possible, to a repetition, with a new set of constants, of the one already obtained.

It is hardly necessary to point out how strongly the analogies established in the preceding investigations point to the existence of some simple dynamical theory of the Cartesian ovals under the attraction of forces directed to their foci. The investigation of such theory cannot but tend materially to the elucidation of the essential properties of these most interesting and as yet little-understood curves, the natural parents of the conic sections viewed as focal curves.

In conclusion it may be observed that, in the foregoing paper, it has been seen how a single orbital force passing through a fixed centre may be resolved into others of a more simple form. This suggests a more general subject of investigation, where the force to be so resolved, instead of passing through a fixed point, is tangential, or, better, normal to a fixed curve or surface.

Such an inquiry by no means belongs to ideal mechanics; for it would correspond to the case of the motion under the earth's attraction of a body near the earth's surface, considered as a surface of fluid equilibrium.

\UnitStart{88}{PAPER 88}{88. On an Improved Form of Statement of the New Rule for the Separation of the Roots of an Algebraical Equation, with a Postscript Containing a New Theorem}
\NFolio{S2}{542}\PaperTitle{On an Improved Form of Statement of the New Rule for the Separation of the Roots of an Algebraical Equation, with a Postscript Containing a New Theorem}
\SourceLine{\emph{Philosophical Magazine}, \textsc{xxxi}. (1866), pp. 214--218.}
\textsc{My} new rule (of which the demonstration will be found in a paper by the late lamented Mr Purkiss in the last Number of the \emph{Cambridge, Oxford, and Dublin Mathematical Messenger}) for separating the roots of an algebraical equation, I mean the rule which bears to Newton's rule generalized the same relation as Fourier's to Descartes's, is susceptible of a certain slight improvement as regards the mode of statement, which appears to me deserving of notice.

If we suppose \(fx = 0\) to be the equation in the theorem as originally stated, I have employed the double progression
\[\begin{gathered} fx, \quad f_1 x, \quad f_2 x, \ldots f_n x, \\ Gx, \quad G_1 x, \quad G_2 x, \ldots G_n x, \end{gathered}\]
where \(f_r x\) means \(\left(\frac{d}{dx}\right)^r fx\), and \(G_r x\) means \((f_r x)^2 - \gamma_r f_{r-1} x . f_{r+1} x\), \(\gamma_r\) being a known function of \(r\) involving an arbitrary parameter, confined between limits of which one is dependent on \(n\).

In applying the theorem, it becomes necessary to count the number of compound successions for which, on writing a given value \(\alpha\) for \(x\), \(f_r . f_{r+1}\) and \(G_r . G_{r+1}\) are both simultaneously positive, and also the number of the same for which \(f_r . f_{r+1}\), and \(G_r . G_{r+1}\) are simultaneously negative and positive respectively, the succession \(\begin{array}{|c|c|} \hline f_r & f_{r+1} \\ G_r & G_{r+1} \\ \hline \end{array}\) in the first case constituting what I have called a double permanence, and in the other case a variation-permanence. \NFolio{S2}{543}This latter is of course to be distinguished from a permanence-variation, which corresponds to the supposition of \(f_r\), \(f_{r+1}\) bearing like, and \(G_r\), \(G_{r+1}\) unlike signs---there being in fact four kinds of succession, namely, double permanences, variation-permanences, permanence-variations, and double variations.

If the enunciation of the theorem can be made to refer to double variations and double permanences exclusively, it is evident that something will have been gained in point of simplicity of statement\Fn{Moreover, so stated the theorem becomes more closely analogous to Fourier's. It may not be unreasonable to imagine that a third progression may remain to be invented such that the number of \emph{triple} permanences and \emph{triple} variations of sign in the three combined may afford a new superior limit, and so on \emph{ad infinitum}; but this of course is at present a matter of pure conjecture.}; and this can easily be effected in the manner following.

Let
\[H_r x = (f_r x)^3 - \gamma_r . f_{r-1} x . f_r x . f_{r+1} x,\]
so that
\[H_r x = f_r x . G_r x, \quad H_{r+1} x = f_{r+1} x . G_{r+1} x;\]
then, when \(f_r x\), \(f_{r+1} x\) have the same sign, the nature of the succession \(H_r x\), \(H_{r+1} x\) will evidently be the same as that of \(G_r x\), \(G_{r+1} x\); but when \(f_r x\), \(f_{r+1} x\) have unlike signs, the nature of the succession \(H_r x\), \(H_{r+1} x\) will be contrary to that of \(G_r x\), \(G_{r+1} x\). Accordingly when \(\begin{array}{|c|c|} \hline f_r & f_{r+1} \\ G_r & G_{r+1} \\ \hline \end{array}\) constitutes a double permanence, \(\begin{array}{|c|c|} \hline f_r & f_{r+1} \\ H_r & H_{r+1} \\ \hline \end{array}\) will also constitute a double permanence; but when \(\begin{array}{|c|c|} \hline f_r & f_{r+1} \\ G_r & G_{r+1} \\ \hline \end{array}\) constitutes a variation-permanence \(\begin{array}{|c|c|} \hline f_r & f_{r+1} \\ H_r & H_{r+1} \\ \hline \end{array}\) will constitute a variation-variation, that is, a double variation.

If, then, we take for our double progression
\[\left\{\begin{gathered} fx, \quad f_1 x, \quad f_2 x, \ldots f_n x, \\ Hx, \quad H_1 x, \quad H_2 x, \ldots H_n x, \end{gathered}\right\}\]
the rule, or rather the independent pair of rules referred to, will take the following simplified form.

Supposing \(a\), \(b\) to be any two real quantities in ascending order of magnitude, on substituting for \(x\) first \(a\) and then \(b\), in the simultaneous progressions above written, double permanences (in passing from \(a\) to \(b\)) may be gained, but cannot be lost: double variations may be lost, but cannot be gained. And the number of real roots included between \(a\) and \(b\) will either be equal \NFolio{S2}{544}or inferior to the number of double permanences so gained, and also equal or inferior to the number of double variations so lost---the difference, if there be any in either case, being some even number. The value of \(\gamma_r\) is \(\frac{\nu + r - 1}{\nu + r}\), where \(\nu\) is limited not to fall within the limits \(0\) and \(-n\). By ascertaining the gain of double permanences and the loss of double variations consequent on the replacement of \(a\) by \(b\), we are furnished with two \emph{independent} superior limits to the number of real roots included between \(a\) and \(b\).

\Head{\emph{Postscript.}}
It often happens that the pursuit of the beautiful and appropriate, or, as it may be otherwise expressed, the endeavour after the perfect, is rewarded with a new insight into the true. So it is in the present instance; for the substitution of the \(H\) for the \(G\) series, devised solely for the purpose of giving greater clearness to the enunciation of a known theorem, leads to a supplemental theorem which combines with and lends additional completeness and harmony to the original one.

At present the theory stands thus: a superior limit to the number of real roots between two limits \(a\) and \(b\) is afforded by counting, as \(x\) ascends from the one to the other, the loss of changes or gain of permanences (these two numbers are identical) in the \(f\) or Fourierian progression, and also by counting the loss of double changes, or gain of double permanences, in the \(f\) and \(H\) progressions combined: these two are distinct. We have thus the choice of three superior limits. I shall show that a fourth independent one is afforded by considering the loss of changes or gain of permanences in the single \(H\) progression, and combining it with such loss or gain in the single \(f\) progression.

We have
\[H_r x = f_r x . G_r x,\]
where
\[G_r x = (f_r x)^2 - \gamma_r (f_{r-1} x)(f_{r+1} x),\]
\(\gamma_r\) being essentially positive for all values of \(\gamma\Sic{503}\).

It has been proved (see Mr Purkiss's paper above referred to) that, when \(G_r x = 0\),
\[G_r (x + \epsilon) = \frac{\epsilon}{\gamma_{r+1}} . \frac{f_r x}{f_{r+1} x} G_{r+1} x,\]
\(\epsilon\) being an infinitesimal.

Now suppose \(H_r x = 0\). This may happen in two distinct ways, namely, either when \(G_r x = 0\), or when \(f_r x = 0\).

1. Let \(G_r x = 0\), then
\[\frac{d}{dx} H_r x = f_r x \frac{d}{dx} G_r x.\]

\NFolio{S2}{545}Hence
\[\begin{aligned} H_r (x + \epsilon) &= \frac{\epsilon}{\gamma_{r+1}} . \frac{(f_r x)^2}{f_{r+1} x} . G_{r+1} x \\ &= \frac{\epsilon}{\gamma_{r+1}} \left(\frac{f_r x}{f_{r+1} x}\right)^2 H_{r+1} x. \end{aligned}\]

2. Let \(f_r x = 0\), then
\[\frac{dH_r x}{dx} = G_r x . f_{r+1} x;\]
also
\[G_{r-1} x = (f_{r-1} x)^2; \quad G_r x = - \gamma_r . f_{r-1} x . f_{r+1} x; \quad G_{r+1} x = (f_{r+1} x)^2.\]
Thus \(H_{r-1} x\), \(H_r (x + \epsilon)\), \(H_{r+1} x\) are conformable in signs to
\[f_{r-1} x, \quad - f_{r-1} x . \epsilon, \quad f_{r+1} x \tag{$\alpha$}\]
in this case, and in the case preceding to
\[H_{r-1} x, \quad H_{r+1} x . \epsilon, \quad H_{r+1} x. \tag{$\beta$}\]

The above cases have reference to any \emph{intermediate} \(H\) becoming zero; the final \(H\) is \((fx)^3\), and the last but one is
\[(f'x)^3 - \gamma_1 (f''x . f'x . fx);\]
and accordingly when \(fx = 0\), \(H_1 x\), \(H(x + \epsilon)\) become of the same signs as
\[f'x; \quad \epsilon f'x. \tag{$\gamma$}\]

By combining the results \((\alpha)\), \((\beta)\), \((\gamma)\), and denoting by \(\nu\) the number of real roots included between \((a)\) and \((b)\), it is easy to infer the equation
\[\nu = P - 2\phi + 2\eta,\]
where \(P\) is the number of permanences gained in passing up \(x\) from \(a\) to \(b\) in the \(H\) progression, \(\phi\) is the collective number of times that any intermediate \(G\) vanishes at a moment when the preceding and subsequent \(H\)'s have like signs, and \(\eta\) is the collective number of times that any intermediate \(f\) vanishes at a moment when the two adjacent \(f\)'s have like signs. But if \(p\) is the number of permanences gained from the \(f\) (Fourier's series) by passing up \(x\) from \(a\) to \(b\), we have \(\nu = p - 2\eta\), where \(\eta\) represents the same quantity as above.

Hence
\[2\nu = P + p - 2\phi;\]
and accordingly there emerges a new superior limit to \(\nu\), namely, \(\frac{P + p}{2}\), an unlooked-for and striking conclusion.

Thus, for example, if \(p = P + 2\), \(\nu\) cannot be greater than \(P + 1\), and therefore not greater than \(P\), because it must differ from \(p\) or \(P\) (whose sum is necessarily even) by an even number\Fn{And so in general, when \(p - P\) is positive and not divisible by \(4p\Sic{504}\), the superior limit given by Fourier's theorem may be replaced by \(\frac{p + P}{2} - 1\).}. To make the preceding demonstration \NFolio{S2}{546}absolutely rigorous, it would be necessary to consider the singular cases when several consecutive terms of the \(H\) or \(G\) series vanish simultaneously, either with or without the corresponding terms of the \(f\) series vanishing too: this inquiry, which is necessarily tedious, and the result of which it is easy to anticipate, must be adjourned to a more suitable occasion.

If we call \(\Lambda\) the new superior limit, we have found
\[\Lambda - \nu = \phi,\]
where \(\phi\) is the collective number of values of \(x\) included between \(a\) and \(b\) for which any function \(G_r x\) vanishes, whilst \(H_{r-1} x\) and \(H_{r+1} x\) have like signs; but since, when \(G_r x = 0\), \(f_{r-1} x\) and \(f_{r+1} x\) must have like signs, \(\phi\) may be defined more simply as the number of values of \(x\) between the given limits for which simultaneously, and for any value of \(r\), \(G_r x\) vanishes whilst \(G_{r-1} x\) and \(G_{r+1} x\) have like signs.

This quantity \(\phi\), the difference between the limit and the number of roots limited, may be odd or even, and not necessarily the latter, as is the case in all existing theorems of a similar nature.

Since \(\Lambda = \frac{p + P}{2}\), it follows that when \(P = 0\), that is, whenever the passage from \(a\) to \(b\) leaves the number of permanences in the \(H\) series unaltered, the limit \(p\) given by Fourier's theorem may be replaced by \(\frac{p}{2}\) or \(\frac{p}{2} - 1\), according as \(p\) is or is not divisible by \(4\).

\UnitStart{89}{PAPER 89}{89. Note on the Periodical Changes of Orbit, under Certain Circumstances, of a Particle Acted on by a Central Force, and on Vectorial Coordinates, etc., Together with a New Theory of the Analogues to the Cartesian Ovals in Space, Being a Sequel to “Astronomical Prolusions.”}
\NFolio{S2}{547}\PaperTitle{Note on the Periodical Changes of Orbit, under Certain Circumstances, of a Particle Acted on by a Central Force, and on Vectorial Coordinates, etc., Together with a New Theory of the Analogues to the Cartesian Ovals in Space, Being a Sequel to “Astronomical Prolusions.”}
\SourceLine{\emph{Philosophical Magazine}, \textsc{xxxi}. (1866), pp. 287--300.}
A \textsc{very} singular and previously unnoticed species of discontinuity arises when, according to the equations of motion interpreted in the ordinary manner, a particle solicited by a continuous central force \emph{would seem} as if it ought to describe an orbit external to the force-centre. An instance of this kind, probably for the first time, presented itself in a question incidentally brought forward by myself in the paper inserted in the January number of this \emph{Magazine}, where I alluded, in passing, to the case of a body acted on by a central force capable of making it move in a circle exterior to the force-centre, and fell into the not unnatural error, which has since been pointed out to me, and which is obvious on a moment's reflection, of stating that on arriving at a point where the motion points to the force-centre, that is, at the point where the tangent to the circle passes through this centre, the particle would go off in a straight line on account of the motion and the force coinciding in direction. But it is clear that since the instantaneous area \(\frac{1}{2} \rho^2 \frac{d\theta}{dt}\) remains finite at such point, it cannot abruptly become zero; the radial velocity becoming infinite, does not entitle us to reject the transverse part which remains finite; thus the radius vector \(\rho\) will continue to revolve in the same direction as before it reached the tangential point; it will therefore swing off to another curve, so that the true orbit will possess an inflexion at that point. The new curve, it may easily be proved, will be a circle equal to the former, and related to it in the manner following: let us suppose \(O\) to be the force-centre and two tangents drawn from \(O\) to meet the original circle in \(A\) and \(B\), so that the line \(AB\) divides the circle into two unequal \NFolio{S2}{548}segments, and that the particle has been travelling, say in the upper segment, from \(A\) to \(B\); draw the angle \(BOC\) equal to the angle \(AOB\), and in it place a circle equal to the former, touching the part \(OB\), \(OC\) in \(B\) and \(C\); then the particle will describe the \emph{lower} segment of this new circle; and so in like manner, after reaching \(C\), will undergo a new inflexion at that point and pass on to a new circle touching \(OC\) and \(OD\), the latter inclined to the former at the same angle as \(OC\) to \(OB\) and \(OB\) to \(OA\). Thus, if we repeat the angular sector \(AOB\) indefinitely, and in each such sector place equal circles touching the rays of the sector, and call their upper and lower segments \(P\), \(Q\) respectively, the particle will describe the successive arcs \(P_1\), \(Q_2\), \(P_2\), \(Q_3\), \(P_3\), \(\ldots\) \emph{ad infinitum}. If the sectorial angle be an even aliquot part of \(360^\circ\), the complete orbit will be a single anautotomic broken curve returning into itself, as, for instance, if the sector be \(90^\circ\) the orbit will be \(P_1\), \(Q_2\), \(P_2\), \(Q_2\), \(P_3\), \(Q_3\), \(P_4\), \(Q_4\), \(P_1\), \(Q_2\), \(\ldots\). If the angle be an odd aliquot part of the same, the orbit will be a line returning into but crossing itself as many times as there are circles, so that in fact the whole of each circle will be described in a complete period, namely, the upper and lower segments alternately in the first half period, and the lower and upper in the second half thereof, the \emph{period} being double the time of a revolution if the latter is defined as the interval between the body leaving and returning to any the same point. Thus, for example, if the angular sector be \(72^\circ\), the orbit will be
\[P_1 Q_2 P_2 Q_3 P_3 Q_4 P_4 Q_5 P_5 Q_1 P_2 Q_2 P_3 Q_3 P_4 Q_4 P_5 Q_5 P_1 \text{ \&c.}\]

In like manner, if the angle included between the tangents be any commensurable part of \(360^\circ\), as \(\frac{m}{n} 360^\circ\), where \(m\) and \(n\) are integers prime to one another, the orbit will be a closed one containing \(mn\) alternate segments, or \(mn\) entire circles, according as \(n\) is even or odd. By taking \(n\) even and giving \(m\) any arbitrary odd value, a waving line will be produced forming an original and, I think, elegant pattern for a \emph{circular lace border}. For this purpose \(\frac{m}{n}\) should not be too small, in order that the disproportion between the alternate circular segments and the ratio of the border to the interior may not be so great as to offend the eye; and \(m\) not too great, in order that the traces of the pattern may not become too complicated.

I conjecture that [\(m = 3\); \(n = 64\)] and [\(m = 5\); \(n = 128\)], producing respectively 3 and 5 twists, and 5 or 6 and 6 or 7 flexures within a quadrant of each twist, would be eligible systems for the purpose. In general \(n\) ought to be even, and \(m\) a large moderate\Sic{505} odd integer.

If the angle between the tangents to the circle from the force-centre be not an aliquot or commensurable part of \(360^\circ\), the orbit will be a non-reentrant curve intersecting itself an infinite number of times. Similar or \NFolio{S2}{549}analogous conclusions are of course applicable to every case where the orbit, \emph{seemingly} indicated by the equations of motion, is an oval, or, more generally, any curve to which tangents admit of being drawn from the force-centre,---a self-evident (now that it is stated) but none the less a very surprising feature in the \emph{mathematical} theory of central forces. I say \emph{mathematical}; for it ought in fairness to be observed that since it is impossible to conceive a force of infinite magnitude resulting from the attraction of a finite mass, the question involves not so much a discussion of any real phenomenon, as of the principles of interpretation applicable to an extreme case, valueless as to the establishment of a distinct independent conclusion, although not without latent importance as a safeguard against errors which might flow from the adoption of an erroneous mode of interpretation\Fn{If we accept the very reasonable axiom that no law of force is admissible which would involve the consequence of a \emph{finite} mass exerting an infinite attraction at a finite distance, we can find an \emph{à priori} limit to the negative exponent of the power of the distance which can \emph{possibly} express any law of force in nature. If my memory serves me aright, a distinguished rising French analyst, in contravention of this axiom, has assumed, for the purpose of explaining certain optical phenomena, a law of force according to some very high inverse power of the distance transcending such limit. It will be seen below that the inverse fifth power is inadmissible on this ground, and is capable of leading to irreconcileable contradictions.}.

It may readily be found that the velocity at any point of the orbit must be that due to infinity (otherwise a different and much more complicated curve would result), and then with the usual notation the differential polar equation to the curve becomes
\[\left(\frac{d\theta}{dr}\right)^2 = C \frac{(r^2 - k^2)^2}{\surd\{r^4 - r^2 (r^2 - k^2)^2\}},\]
which is easily seen to be true of any arc of a circle. The phenomenon to be noticed is, that when \(\frac{d\theta}{dr} = 0\), since \(t\) is the real independent variable, \(\theta\) does not attain a maximum or minimum, for it is \(\frac{dr}{dt}\) becoming infinite, not \(\frac{d\theta}{dt}\) becoming zero, which accounts for \(\frac{d\theta}{dr}\) vanishing; accordingly \(\frac{d\theta}{dr}\) in passing through zero must be taken with a change of sign, which accounts for the discontinuity of the orbit regarded as a geometrical curve. This change of sign in the radical is very analogous to what happens when we calculate the potential of a spherical shell, and trace its value as the attracted point continuously receding from the centre passes from within to without the shell.

As connected with this subject of motion in a circle, I may mention that Mr Crofton has pointed out to me that my theorem concerning a homogeneous circular plate whose molecules attract according to the inverse fifth power of the distance, namely that its resultant attraction is capable of \NFolio{S2}{550}making a particle move in any circle cutting the plate orthogonally, admits of being established upon my own principles without calculating, as I have done, the law of the attraction (Astronomical Prolusions, \emph{Phil. Mag.} Jan. 1866, p. 73); for the whole plate may be shown to be its own inverse in respect to any such orthogonal dividing circle; that is, the two parts into which it is divided by the plate\Sic{506} will be inverses to each other in respect to the orthogonal circle, and consequently conjointly will serve to make a particle move in a segment of such circle exterior to the plate\Fn{And equally it follows that a homogeneous plate whose molecules exert a \emph{repulsive} force following the inverse fifth power of the distance, would serve to make a particle move in the \emph{interior} segment of an orthogonal circle. Quære as to how the motion must be conceived to take place when the attracted or repelled particle enters or quits the plate? To fix the ideas, suppose the plate attractive. The orbit described within the plate must touch the radius, for the force becomes infinite in the direction of the radius, and must tend towards the centre without becoming convex to it, on account of the force being attractive. I do not see how these conditions can be reconciled, except by supposing the remainder of the motion to take place along the radius itself, which involves the supposition of the transverse velocity at immergence becoming instantaneously destroyed, and the same at emergence when the force is repulsive.}.

Mr Crofton has also made a partial extension of the theorem to the case of a plate of the form of either one of a conjugate pair of Cartesian ovals, in a remarkable paper on the theory of these curves, lately read before the London Mathematical Society. In the “Prolusions” I raised the question of determining the force at a focus required to make a body move in such oval. This may easily be solved by aid of vectorial coordinates; and as it seems desirable to place on record the tangential affections of a curve expressed in terms of such coordinates, which I am not aware has hitherto been done, I subjoin the investigation for the purpose. The results will be seen to be of great use in simplifying the solution of the important problem of determining the most general motion of a body attracted to two or more fixed centres, a problem to which I purpose hereafter to return.

If \(F\), \(G\) be two foci, \(c\) their distance from one another, \(f\), \(g\) their distances from any point in a curve, \(ds\) the element of the arc at the point \((f, g)\), \(\theta\), \(\eta\) the angles which \(ds\) makes with \(f\) and \(g\), we have
\[\cos \theta = \frac{df}{ds}, \quad \cos \eta = \frac{dg}{ds}.\]
Call \(g + f = u\), \(g - f = v\), and let \(\omega\) be the angle between \(f\) and \(g\). Then
\[(\cos \theta)^2 + (\cos \eta)^2 + (\cos \omega)^2 - 2 \cos \omega . \cos \theta . \cos \eta - 1 = 0\FnM{en241}.\]\FnT{en241}{The left-hand side of this equation, calling the directions of \(f\), \(g\), \(ds\), \(A\), \(B\), \(C\), is \[\begin{vmatrix} 0, & \cos AB, & \cos AC, & 1 \\ \cos BA, & 0, & \cos BC, & 1 \\ \cos CA, & \cos CB, & 0, & 1 \\ 1, & 1 & 1, & 0 \end{vmatrix}\] and in like manner for four lines in space \(A\), \(B\), \(C\), \(D\) in spaces\Sic{507}, the determinant \[\begin{vmatrix} 0, & \cos AB, & \cos AC, & \cos AD, & 1 \\ \cos BA, & 0, & \cos BC, & \cos BD, & 1 \\ \cos CA, & \cos CB, & 0, & \cos CD, & 1 \\ \cos DA, & \cos DB, & \cos DC, & 0, & 1 \\ 1, & 1, & 1, & 1, & 1 \end{vmatrix} = 0.\] \NPar This important equation is nowhere \emph{explicitly} given in treatises on trigonometry or determinants, but is virtually included in a theorem which is to be found in Balzer, and probably elsewhere, as affirmed concerning the four sides of a wry quadrilateral; for \emph{any} four lines in space which meet in a point being given, a wry quadrilateral may be formed with sides parallel respectively to the same. The above equation enables us to express the element of a curve in space in terms of vectorial coordinates and their differentials.}
Hence
\[(ds)^2 = \frac{df^2 + dg^2 - 2 \cos \omega . df . dg}{(\sin \omega)^2}.\] \NFolio{S2}{551}And, by trigonometry,
\[1 + \cos \omega = \frac{u^2 - c^2}{2fg}; \quad 1 - \cos \omega = \frac{c^2 - v^2}{2fg}.\]
Hence
\[\begin{aligned} (ds)^2 &= \frac{(du)^2 (1 - \cos \omega) - (dv)^2 (1 + \cos \omega)}{(\sin \omega)^2} \\ &= \frac{(c^2 - v^2) du^2 + (c^2 - u^2) dv^2}{(u^2 - v^2)}; \end{aligned}\]
and again,
\[\begin{gathered} \sin \theta = \surd\left(\frac{(ds)^2 - (df)^2}{(ds)^2}\right) = \frac{df - dg . \cos \omega}{\sin \omega ds}\Sic{508} = \frac{du(1 - \cos \omega) - dv(1 + \cos \omega)}{2 \sin \omega ds}\Sic{509} \\ = \frac{(c^2 - v^2) du - (u^2 - c^2) dv}{4fg \sin \omega ds}\Sic{510} \\ = \frac{(c^2 - v^2) du + (u^2 - c^2) dv}{4fg \sin \omega ds} = \frac{(c^2 - v^2) du - (c^2 - u^2) dv}{\surd[(u^2 - v^2) \{(c^2 - v^2) du^2 + (c^2 - u^2) dv^2\}]}, \end{gathered}\]
and similarly,
\[\sin \eta = \frac{(c^2 - v^2) du + (c^2 - u^2) dv}{\surd[(u^2 - v^2) \{(c^2 - v^2) du^2 + (c^2 - u^2) dv^2\}]}.\]

It is worthy of passing observation that the above expressions lead immediately to the integral of the fundamental equation in the addition of elliptic functions; for if we call \(p\), \(q\) the two perpendiculars from the foci upon \(ds\), we have
\[\frac{(c^2 - v^2)^2 (du)^2 - (u^2 - c^2)^2 dv^2}{(c^2 - v^2) du^2 - (u^2 - c^2) dv^2} = 4fg \sin \theta . \sin \eta = 4pq.\]
Suppose now
\[4pq = c^2 - a^2.\]
Then
\[(c^2 - v^2)^2 du^2 - (u^2 - c^2)^2 dv^2 = (c^2 - a^2)(c^2 - v^2) du^2 - (c^2 - a^2)(u^2 - c^2) dv^2,\]
or
\[\frac{du^2}{(u^2 - a^2)(u^2 - c^2)} - \frac{dv^2}{(v^2 - a^2)(v^2 - c^2)} = 0.\]

\NFolio{S2}{552}The integral, therefore, of this equation must express the fact that \(u\) and \(v\) are, or may be regarded as, the sum and difference of the distances of two fixed points distant \(c\) apart from any point in a fixed straight line, the product of whose distances from those points is \(c^2 - a^2\), or also, if we please, as the sum and difference of the distances of two fixed points distant \(a\) apart from any point in a fixed straight line the product of whose distances from the points is \(a^2 - c^2\).

Thus, parting from the first construction, if we write \(y + \lambda x = L\) as the equation to the straight line, the origin being taken midway between the two points, and the axis of \(x\) coincident with the line joining them, we obtain
\[c^2 - a^2 = \frac{L^2 - \lambda^2 \frac{c^2}{4}}{1 + \lambda^2},\]
or
\[L^2 = \frac{c^2}{4} \lambda^2 + (c^2 - a^2)(1 + \lambda^2);\]
we have also
\[u^2 = y^2 + \frac{c^2}{4} - cx + x^2; \quad v^2 = y^2 + \frac{c^2}{4} + cx + x^2;\]
so that
\[x = \frac{v^2 - u^2}{2c}, \quad y^2 = u^2 - v^2 - \frac{c^2}{2} - \frac{(v^2 - u^2)^2}{2c^2},\]
and that the required integral will be
\[\begin{gathered} \surd\left((u^2 - v^2) - \frac{c^2}{2} - \frac{(v^2 - u^2)^2}{2c^2}\right) + \lambda \frac{v^2 - u^2}{2c} \\ + \surd\left(\frac{c^2}{4} \lambda^2 + (c^2 - a^2)(1 + \lambda^2)\right) = 0, \end{gathered}\]
which, completely rationalized, will lead to an equation of the eighth degree in \(u\), \(v\), and quadratic in \(\lambda^2\).

A similar rational equation in \(u\), \(v\), \(\mu^2\) can be obtained by interchanging \(a\) and \(c\) with one another, and \(\lambda\) with \(\mu\); and as each equation represents the complete integral, \(\mu^2\) will necessarily be a \emph{linear function} of \(\lambda^2\) when each is regarded as a function of \(u\), \(v\). This linear relation we can establish \emph{à priori}; for we have
\[\begin{gathered} y + \lambda x = \surd\left(\frac{c^2}{4} \lambda^2 + (c^2 - a^2)(1 + \lambda^2)\right), \\ y + \mu x = \surd\left(\frac{a^2}{4} \mu^2 + (a^2 - c^2)(1 + \mu^2)\right). \end{gathered}\]
Hence making \(x = 0\), we have
\[(5a^2 - 4c^2) \mu^2 - (5c^2 - 4a^2) \lambda^2 + 8(a^2 - c^2) = 0.\]
If we are content to leave the integral irrational in \(\lambda\) or \(\mu\) respectively, then it presents itself under the form of a biquadratic rational equation in \(u\) and \(v\). \NFolio{S2}{553}Combining the above construction of the integral with the well-known one through spherical triangles, we obtain an interesting geometrical theorem, namely, that if from a given spherical lune two arcs be cut off by an arc of constant length, their \emph{sines} may always be represented by the sum and difference of the distances of two fixed points from a variable point in a fixed straight line; and moreover there will be two systems of such line and associated points.

Besides the general integral, we have also the singular ones given by
\[u = a \text{ or } v = a, \text{ or } u = c \text{ or } v = c,\]
indicating the familiar proposition that the product of the focal distances from the tangents of an ellipse or hyperbola are constant; \(u = a\) and \(v = c\) will correspond to an ellipse and hyperbola, of which the foci in the one are the vertices of the other, and \emph{vice versâ}. If from any external point we draw a pair of tangents to either of these curves, \(\frac{du}{dv}\), that is \(\frac{df + dg}{df - dg}\), and therefore \(\frac{df}{dg}\), will have the same value at each point of contact; so that if \(\alpha\), \(\alpha'\) and \(\beta\), \(\beta'\) be the angles which the tangents respectively make with the focal distances of the points of contact, we have \(\frac{\cos \alpha}{\cos \alpha'} = \frac{\cos \beta}{\cos \beta'}\) and also \(\alpha' - \alpha\) the same in absolute magnitude as \(\beta' - \beta\), from which it is easy to infer \(\alpha = \beta\), \(\alpha' = \beta'\), showing that the tangents to an ellipse or hyperbola make equal angles with the focal distances at the points of contact, as is also known from the theory of confocal conics.

In precisely the same manner we may integrate the general equation \(F(2p, 2q) = C\), where
\[\begin{gathered} 2p = \surd\left(\frac{u + v}{u - v}\right) \frac{(c^2 - v^2) du + (c^2 - u^2) dv}{\surd\{(c^2 - v^2) du^2 + (c^2 - u^2) dv^2\}}, \\ 2q = \surd\left(\frac{u - v}{u + v}\right) \frac{(c^2 - v^2) du - (c^2 - u^2) dv}{\surd\{(c^2 - v^2) du^2 + (c^2 - u^2) dv^2\}}, \end{gathered}\]
\(F\) being any form of function whatever; the integral will always be
\[\surd\left\{(u^2 - v^2) - \frac{c^2}{2} - \left(\frac{v^2 - u^2}{2c^2}\right)^2\Sic{511}\right\} + \lambda \frac{v^2 - u^2}{2c} + L = 0,\]
where the relation between \(L\) and \(\lambda\) depends upon, and may be determined from, the nature of \(F\)\Fn{By varying the curve to which \(ds\) refers, we may obtain innumerable classes of differential equations whose integrals can be determined. Moreover, by taking \(ds\) the element of a curve in space referred to three foci, \(ds\) can be expressed by aid of the theorem given in a previous footnote as a function of the three focal distances \(f\), \(g\), \(h\) and their differentials; and consequently the lengths of the perpendiculars upon it from the three foci can be expressed in like manner, and we may thus obtain integrable forms of simultaneous \emph{binary} systems of differential equations between \(f\), \(g\), \(h\).}.

\NFolio{S2}{554}As regards the expression for \(\rho\), the radius of curvature in terms of vectorial coordinates, we may employ the well-known formula
\[\frac{1}{\rho}\Sic{512} = \frac{ds^2}{\surd\{(d^2 x)^2 + (d^2 y)^2\}},\]
where
\[\begin{gathered} x = \frac{f^2 + c^2 - g^2}{2c} = \frac{uv + c^2}{2c}, \\ y = \frac{2\surd\left(\frac{u + c}{2} . \frac{u - c}{2} . \frac{c + v}{2} . \frac{c - v}{2}\right)}{c} = \frac{\surd\{(u^2 - c^2)(c^2 - v^2)\}}{2c}; \end{gathered}\]
so that
\[\begin{aligned} 2 \frac{c}{\rho}\Sic{513} &= \frac{ds^2}{\surd[\{d^2 (uv)\}^2 - \{d^2 \surd[(c^2 - u^2)(c^2 - v^2)]\}^2]} \\ &= \frac{(c^2 - v^2) du^2 + (c^2 - u^2) dv^2}{(u^2 - v^2) \surd[\{d^2 (uv)\}^2 - \{d^2 \surd[(c^2 - u^2)(c^2 - v^2)]\}^2]}, \end{aligned}\]
which I have not thought it necessary to reduce further. As regards the original question of determining the central force towards a focus, say \(F\), proper to make a body move in a Cartesian oval, we have
\[- F = \frac{1}{2} \frac{d}{df} v^2 = 2h^2 \frac{d}{df} . \left(\frac{1}{2p}\right)^2,\]
where \(\frac{h}{2}\) is the instantaneous area, and, if the equation to the oval be \(f - kg = m\),
\[\begin{gathered} df = kdg; \quad du = (1 + k) dg; \quad dv = (1 - k)\Sic{514} dg; \quad u = \left(1 + \frac{1}{k}\right) f - \frac{m}{k}; \\ v = \left(1 - \frac{1}{k}\right) f + \frac{m}{k}; \end{gathered}\]
so that
\[\left(\frac{1}{2p}\right)^2 = \frac{(u - v) \{(1 + k)^2 (c^2 - v^2) + (1 - k)^2 (c^2 - u^2)\}}{(u + v) \{(1 + k)(c^2 - v^2) + (1 - k)(c^2 - u^2)\}^2},\]
from which \(F\) may be calculated and expressed under the form \(\frac{P}{f^2 Q}\), where \(P\) and \(Q\) are each rational integral functions of the fourth degree in \(f\).

It does not seem to me worth while to work out the actual values of \(P\), \(Q\) for the general form of the oval (in algebra, as in common life, there is wisdom in knowing where to stop); but it did appear to me desirable to ascertain the \emph{form} of the expression for the retaining force, which, it is hardly necessary to add, it would have been quite impossible to do had the ordinary system of coordinates been employed. The fact of this force being a rational function of the distance is a result not without interest; and for particular varieties of the curves belonging to the class of Cartesian ovals, it will be easy to obtain its actual value as a function of the distance.

\NFolio{S2}{555}\Head{\textsc{Postscript.}}
\Head{\emph{On the Curve in Space which is the Analogue to the Cartesian Ovals} in plano.}
By a Cartesoid we may understand a surface such that a linear relation exists between the distances of any point in it from three fixed points in a plane, and by a twisted Cartesian the intersection of two Cartesoids whose three fixed points of reference are identical. A twisted Cartesian, then, will be a curve in space whose distances from three fixed points (its foci) are connected by two linear relations: from this it is obvious that it may be conceived also as the intersection of two surfaces of revolution generated by the rotation about their lines of foci of two plane Cartesians having one focus in common, so that it will consist of a system of closed rings. If \(F\), \(G\), \(H\), \(K\) be any four points in a plane, and if the areas of the triangles \(GHK\), \(HKF\), \(KFG\), \(FGH\) be called \(F_1\), \(G_1\), \(H_1\), \(K_1\) respectively, and \(P\) be any point in space, it is easy to prove that
\[F_1 . PF^2 - G_1 . PG^2 + H_1 . PH^2 - K_1 . PK^2 = E,\]
where \(E\) is a sort of \emph{geometrical invariant} independent of the position of \(P\). Its value may be expressed by the equation
\[- 16E^2 = \begin{vmatrix} 0, & FG^2, & FH^2, & FK^2 \\ GF^2, & 0, & GH^2, & GK^2 \\ HF^2, & HG^2, & 0, & HK^2 \\ KF^2, & KG^2, & KH^2, & 0 \end{vmatrix}.\]

By making \(P\) coincide with \(F\) we find
\[\pm E = FG^2 . HKF + FH^2 . GKF - F\Sic{515}K^2 . GFH.\]
Hence, if the position of \(K\) be determined by linear coordinates, \(x\), \(y\), and of \(F\), \(G\), \(H\) by coordinates of the like kind, it is obvious that \(E\) becomes a rational quadratic function of \(x\), \(y\); \(F_1\), \(G_1\), \(H_1\) linear functions of \(x\), \(y\); and \(K_1\) independent of \(x\), \(y\).

Let \(P\) be any point in a twisted Cartesian whose foci are \(F\), \(G\), \(H\); \(\rho\), \(\sigma\), \(\tau\) the distances of \(P\) from these foci. Then we have
\[l\rho + m\sigma + n\tau + p = 0, \tag{1}\]
\[l'\rho + m'\sigma + n'\tau + p' = 0, \tag{2}\]
where \(l\), \(m\), \(n\), \(p\); \(l'\), \(m'\), \(n'\), \(p'\) are constants.

Let \(\upsilon\) be the distance of \(P\) from \(K\), then
\[F_1 \rho^2 - G_1 \sigma^2 + H_1 \tau^2 - E = - K_1 \upsilon^2, \tag{3}\] \NFolio{S2}{556}and \(\upsilon\) will be a linear function of \(\rho\), \(\sigma\), \(\tau\), provided that the values of \(\rho\), \(\sigma\) in terms of \(\tau\) determined from (1) and (2) make the left-hand side of (3) a perfect square.

The condition that this may happen is
\[\begin{vmatrix} F_1, & 0, & 0, & 0, & l, & l' \\ 0, & - G_1, & 0, & 0, & m, & m' \\ 0, & 0, & H_1, & 0, & n, & n' \\ 0, & 0, & 0, & - E, & p, & p' \\ l, & m, & n, & p, & 0, & 0 \\ l', & m', & n', & p', & 0, & 0 \end{vmatrix} = 0. \tag{4}\]

It is easy to see that the determinant above written consists exclusively of terms in which only \emph{binary} combinations of \(F_1\), \(G_1\), \(H_1\), \(E\) appear. Consequently equation (4) is an equation of the third degree in \(x\), \(y\). When this equation is satisfied, \(K\) is a focus just like \(F\), \(G\), \(H\). Hence we may conclude that any given twisted Cartesian possesses an infinite number of foci, every point that lies in a certain curve of the third degree being a focus. When three foci are given there are four disposable parameters, and no more, for determining this curve, which therefore cannot be any cubic curve, but is subject to satisfy two conditions. This cubic curve of foci for the twisted Cartesian is the analogue of the three focal points appertaining to the ordinary plane Cartesian\Fn{It is due to Mr Crofton to state that the idea which has led to the discovery of this property of the twisted Cartesian was suggested by the method employed by that excellent geometer for establishing the existence of the third focus for the plane ovals, as described by him in a remarkable paper on the theory of these curves read before the London Mathematical Society on the 19th instant. It is important to notice that, since the distances of the points in the twisted curve from any one of the original foci are linearly related to those from any other point \(L\), and also from any other point \(M\) in the focal cubic, the distances from \(L\) and \(M\) are themselves linearly related.}.

We are now in a position to obtain a much simpler mode of genesis of the twisted Cartesian. If \(F\), \(G\), \(H\) be any three points in a right line whose distances from each of a group of points in a plane more than \emph{two} in number are subject to two linear relations, it is easy to prove that these latter will lie in a Cartesian oval, of which \(F\), \(G\), \(H\) are the three foci. If then we draw any transversal in the plane of the focal cubic cutting it in three points \(F\), \(G\), \(H\), and make a plane revolve about this line, each group of points in which the twisted curve is cut by this revolving plane being subject to the same two linear conditions of distance from \(F\), \(G\), \(H\), they and therefore the entire twisted curve will lie in a surface generated by the revolution of a certain Cartesian oval about \(F\), \(G\), \(H\). By drawing \(F\), \(G\), \(H\) parallel to an asymptote\Fn{It will presently appear that there is but one real asymptote to the focal cubic.}, one of the points, say \(H\), goes off to infinity, and \(F\), \(G\) become the foci of a \NFolio{S2}{557}conic; and as we may draw any other transversal parallel to the former cutting the cubic in two other points \(F'\), \(G'\), we learn that the twisted Cartesian is always expressible as the intersection of two surfaces of revolution of the second degree whose axes are parallel, and is thus a curve of only the fourth order. It follows, moreover, that the focal cubic is the locus of the foci of a family of conics in involution whose axes are parallel.

But we may still further simplify the conception of these remarkable analogues to the ovals of Descartes. One of the system of parallels last described will be the asymptote itself meeting the cubic in only one point, so that the revolving conic becomes a parabola; and again, if we draw another transversal parallel to the asymptote and touching the cubic, the two foci come together, and the conic becomes a circle. Hence \emph{every twisted Cartesian is the intersection of a sphere and a paraboloid of revolution}\Fn{Or, as is evident from the text, the intersection of two (and therefore also of \emph{three}) right cones with parallel axes whose plane will contain the focal cubic.}.

We are now in a position to turn back upon the focal cubic itself and make it disclose its true nature; for it will be no other than one of the two curves of foci of the system of conics passing through four points which lie in a circle. The axes of such a system always retain their parallelism; and consequently there will be two separately determinable curves of foci---those, namely, which lie in one set of parallel axes, and those which lie in the other. By a general theorem of M. Chasles, the complete curve of foci is of the sixth order, and consequently each of the two in question ought to be, as we learn from the preceding theory it is, a curve of only the third degree\Fn{Every focal cubic to a given twisted Cartesian has thus its conjugate corresponding to another twisted Cartesian, which may be regarded as the conjugate of the first; and the mutual relations of such curves seem to \emph{invite} further investigation.}.

The equation of either may easily be found, and is of the form
\[x(x^2 + y^2 + A) + Bx^2 + Cxy + Dy^2 = 0,\]
to which there is only one real asymptote, namely, \(x + D = 0\). This, then, is the general equation to the focal cubic to a twisted Cartesian, and shows it to belong to the class of circular cubics.

The focal cubic is or may be determined by a circle involving three constants and four points arbitrarily chosen in the circle, which, together with the three constants for fixing the plane of the circle, give ten parameters in all.

It passes through the intersections of the three pairs of opposite sides of the quadrilateral inscribed in the circle, the centre of the circle, and the two circular points at infinity; the special relations of the three intersections to the cubic await further investigation. The twisted cubic\Sic{516} with which it is associated may be determined by means of two right cones, each involving \NFolio{S2}{558}six constants; but as the axes must be coplanar and parallel, the number of parameters is reduced from twelve to ten, thus showing that, when the focal curve is given, the associated ovals are determined (in this respect differing from the plane ovals, in which one parameter remains indeterminate when the trifocal system of points---the analogue of the focal cubic---is given). It will probably be found that when five points in the focal curve are given, thus leaving two parameters disposable, the twisted ovals drawn through any given point will cut each other orthogonally, as Mr Crofton has shown to be the case for the plane curves in his beautiful paper on the Cartesian ovals. I find that when the focal cubic is defined by means of the circle \(x^2 + y^2 - c^2 = 0\), and of its intersection with the parabola \(Ax^2 + 2ex + 2fy + g = 0\), its equation becomes \(Aex(x^2 + y^2 + c^2) + (A^2 - Ag) x^2 - (ey - fz\Sic{517})^2 = 0\).

I have already implicitly alluded in a preceding footnote, but think it well again to call express attention, to the remarkable property of the new ovals, of giving \emph{circular} perspective projections on the same plane for three different positions of the eye, the lines joining the eye with the centre of each projection being all three parallel to one another and perpendicular to the plane of the picture. This fact involves the truth of the elegant and probably well-known elementary geometrical proposition, that if the opposite sides of a quadrilateral inscribed in a circle be produced, the lines which bisect the acute angles thus formed will be perpendicular to one another, and respectively parallel to the two bisectors of the angles formed by the diagonals at their intersection. I must now leave to professed geometers (among whose glorious ranks I do not claim to be numbered) the further study of those wonderful twin beings, twisted Cartesians as I have called them, but which those who so think fit may of course designate more simply as ovals with the name of their originator prefixed. By supposing the vertices of the three containing cones to be brought indefinitely near to the plane of the picture, my ovals ought to revert to the Cartesian form.

\UnitStart{90}{PAPER 90}{90. Supplemental Note on the Analogues in Space to the Cartesian Ovals in Plano}
\NFolio{S2}{559}\PaperTitle{Supplemental Note on the Analogues in Space to the Cartesian Ovals in Plano}
\SourceLine{\emph{Philosophical Magazine}, \textsc{xxxi}. (1866), pp. 380--385.}
\textsc{To} complete the theory given in the last Number of the \emph{Magazine}, concerning the new ovals in space, I ought to notice that the focal cubic there spoken of is the circular cubic of which the four points in the circle, by means of which it is determined, are the foci. This will become evident from comparison with Dr Salmon's \emph{Higher Plane Curves}, p. 175. My focal cubic is the locus of one set of foci of a system of conics whose axes are parallel, which pass therefore through four points lying in a circle. The axis in which the foci are taken, and which is parallel to the real asymptote, in general meets the focal curve in two points. Whenever these points come together, this parallel to the asymptote becomes a tangent; and the foci do come together for the circle itself and for the three pairs of lines which can be drawn through the four points in question. Hence the focal cubic not only passes through the centre of the circle and through the intersections of the three pairs of lines just spoken of, but at each of these four points is parallel to the real asymptote, that is, to the line bisecting one of the angles in which the diagonals cross. It has also two circular points at infinity. All these conditions are fulfilled by one of Dr Salmon's pair of circular cubics, of which the four points in question are the foci. These curves are therefore identical; or, to express the same idea more fully, the \emph{two} conjugate circular cubics, of which four points in a circle are the foci, together constitute the \emph{complete} locus of the foci of the system of conics which can be drawn through those four points\Fn{Hence, as shown by Dr Salmon, the focal cubic consists of an oval and a serpentine branch. The two associated focal cubics, the same eminent author has shown, may be regarded as the locus of the intersections of similar conics having for their respective pairs of foci the two pairs of points which make up the given set of four foci; but their simpler geometrical definition, as the complete locus of the foci of the conics drawn through the four given points, appears to have escaped observation.}. It is interesting, moreover, to notice that the spherical curve \NFolio{S2}{560}which is the intersection of any two right cones with parallel axes, and which is necessarily contained also in a third right cone fulfilling the same condition, may be regarded as the \emph{inverse} of any plane section of the spindle or \emph{tore} formed by the revolution of a circle about an axis cutting it, in respect to either point of intersection of the spindle with its axis. The spherical curve in question is of course no other than the so-called pair of twisted Cartesian ovals; and its focal curve may be any of Dr Salmon's circular cubics of the first kind, that is, one whose four real foci lie in a circle. Finally, if a double-curvature (that is, twisted) Cartesian is given, we may define its focal curve very simply as \emph{one of the two circular cubics of which the points in which it is intersected by the plane passing through the axes of its containing right cones are the four real foci.} The Cartesian itself is contained in a sphere, in a paraboloid of revolution, in three right cones with parallel axes\Fn{So remarkable is this property of the three cones, that, at the risk of tedious reiteration, I think it desirable to present it under the same vivid form in which it strikes my own mind. If any two indefinite straight lines cross, they may be regarded as representing a couple of right cones generated respectively by the revolution of the lines about the two bisectors of the angle which they form. Imagine now a quadrangle inscribed in a circle; its diagonals and pairs of opposite sides produced indefinitely will represent three couples of right cones. This triad of couples may be resolved into a couple of triads, the cones of each triad having their axes parallel \emph{inter se} and perpendicular to those of the other triad; the three cones of each triad respectively will have a \emph{common} intersection, the two intersections being consociated twisted Cartesians whose focal cubics are respectively the two consociated circular cubics of which the angles of the quadrangle are the common foci. Moreover each such twisted Cartesian is a spherical curve lying in the sphere of which the circle circumscribed about the quadrangle is a great circle. The verification of these laws of intersection might be used to form the subject of a new and instructive \emph{plate} for students of ordinary \emph{descriptive geometry.}}, and also in three surfaces of revolution produced by the rotation of cardioids (with their triple foci lying respectively at the points of inflexion of the focal curve) about the stationary tangents\Fn{It is interesting to trace the change of form in the general double-curvature Cartesians in regard to the real and imaginary. For this purpose conceive a sphere penetrated by a conical bodkin of indefinite length; when the point of the bodkin just pricks the sphere externally, the curve consists of a single point; as the bodkin is pushed in, the curve becomes a single oval; when the point of the bodkin again meets the sphere internally, the curve will consist of an oval and a conjugate point; then two ovals are formed; then when the bodkin and sphere touch, of an oval and a conjugate point; then of a single oval; and after the bodkin again touches the sphere, in the other side, of a single point; and finally the curve returns wholly into the \emph{limbo} of the imaginary, whence it originally issued. There is apparently nothing analogous to this in the geometrical genesis of the plane Cartesian ovals.}.

If the two parabolas drawn through the four given points lying in a circle which serve to determine the focal curve be
\[x^2 + 2ex + 2fy = 0, \quad y^2 + 2gx + 2hy\Sic{518} = 0,\]
I find that the equation to the focal curve which is the locus of the foci lying in the \(y\) axis of the conics drawn through the four foci is
\[h(x - e)(x^2 + y^2) + (fh - ke + kx)^2 - 2(fh - ke + kx) hy - h^2 x^2 = 0.\] \NFolio{S2}{561}When \(x^2 + y^2 = 0\), this gives \((fh - ke + kx - hy)^2 = 0\), showing that \(x = 0\), \(y = 0\) is a \emph{focus}, which demonstrates the focal character of each of the four fixed points.

Departing from the theory of the quasi-Cartesian ovals, if in general we take \emph{any} four fixed points lying at the intersections of the two conics,
\[U = ax^2 + by^2 + 2hxy + 2gzx + 2fzy,\]
and
\[V = \alpha x^2 + \beta y^2 + 2\eta xy + 2\gamma zx + 2\phi zy,\]
the foci of the conic \(U + \lambda V\) will be given by the equality
\[\begin{vmatrix} a + \lambda\alpha, & h + \lambda\eta, & g + \lambda\gamma, & 1 \\ h + \lambda\eta, & b + \lambda\beta, & f + \lambda\phi, & i \\ g + \lambda\gamma, & f + \lambda\phi, & 0, & - (x + iy) \\ 1, & i, & - (x + iy), & 0 \end{vmatrix} = 0,\]
which, by equating real and imaginary parts, gives two equations between \(x\), \(y\), \(\lambda\).

By aid of these equations \(\lambda\) may be expressed as a rational integral function of \(x\), \(y\), which we know \emph{à priori} must be of the second degree only, since otherwise, on substituting for its value in either of the equations between \(x\), \(y\), \(\lambda\), we should obtain an equation above the sixth degree in \(x\), \(y\), contrary to Chasles's theorem (we shall also see that this is the case, without having recourse to this theorem, by the reasoning below).

Let \(x^2 + y^2 = 0\), then the above equality becomes
\[(f - ig + (\phi - i\gamma) \lambda)^2 = 0,\]
showing that the origin, that is, any one at will and therefore all of the four fixed points, is a focus. If \(\lambda\) were above the second degree in \(x\), \(y\), the line joining this point with either of the circular points at infinity would be \emph{always} at least a triple tangent to the focal curve; but in the case where the focal curve breaks up into two distinct subloci, we have seen that these tangents to each sublocus are simple, that is, that they are double in regard to the whole locus, wherefore \(\lambda\) must be always a quadratic function only of \(x\), \(y\). Consequently each circular point at infinity must itself be a double point upon the curve.

If now we regard the four given points as syzygetic foci of a curve (a term indispensable to give precision to the theory of foci when interpreted in the Plückerian sense), that is, if we suppose a plane curve defined by the equation
\[\lambda \surd(A) + \mu \surd(B) + \nu \surd(C) + \pi \surd(D) = 0,\]
where \(A\), \(B\), \(C\), \(D\) are the characteristics of the infinitesimal circles of which the four given points are the centres; and if in the norm of the linear function above written we make \(\lambda \pm \mu \pm \nu \pm \pi = 0\), and conjoin with this two other equations between \(\lambda\), \(\mu\), \(\nu\), \(\pi\), which will make the term \((x^2 + y^2)^3 (Lx + My)\) \NFolio{S2}{562}in the norm vanish identically, that is, the equations \(L = 0\), \(M = 0\), we shall obtain a group\Fn{No two of the group can be identical; for in such case one of the focal distances could be eliminated, and the syzygy be reducible by one term, contrary to hypothesis.} of curves of the sixth degree, each possessing precisely the same geometrical characters as have been proved to be satisfied by the curve of foci of the conics \(U + \lambda V\) drawn through the four fixed points, namely of having the circular points at infinity for double points, and being doubly touched\Fn{In general, if a curve is defined by a homogeneous linear relation between its distances from \(r\), or a non-homogeneous linear relation between its distances from \(r - 1\) points, it will easily be seen that the line joining each such point with either circular point at infinity will be a tangent \emph{touching} the curve in \(2^{r-2}\) points.} by each line joining either of them with any one of the four fixed points; and if we are at liberty to assume (which, however, requires further investigation\Fn{To the group of syzygetic curves there are only eight parameters, and these eight tangents (all double) at the four foci are common to each member of the group and to the locus of the foci of \(U + \lambda V\). To complete the proof of the supposed identity of the latter with one of the former, it is necessary to show that the \emph{number} of curves having the eight tangents in question is precisely equal to the number of systems of solutions of the equations \[\begin{gathered} l + m + n + p = 0, \\ L = 0, \quad M = 0. \end{gathered}\]}) that the curve containing the foci of \(U + \lambda V\) must be identical with one of the group, then this curve of foci will be defined by the equation
\[l \surd(A) + m \surd(B) + n \surd(C) + p \surd(D) = 0;\]
whence, calling \(a\), \(b\), \(c\), \(d\) the four fixed points, and \(F\), \(G\), \(H\) the points of intersection of the opposite sides of the quadrangle \(abcd\), the signs of the square roots below written must be capable of being so assumed that the determinant
\[\begin{vmatrix} (aF)^{\frac{1}{2}}, & (bF)^{\frac{1}{2}}, & (cF)^{\frac{1}{2}}, & (dF)^{\frac{1}{2}} \\ (aG)^{\frac{1}{2}}, & (bG)^{\frac{1}{2}}, & (cG)^{\frac{1}{2}}, & (dG)^{\frac{1}{2}} \\ (aH)^{\frac{1}{2}}, & (bH)^{\frac{1}{2}}, & (cH)^{\frac{1}{2}}, & (dH)^{\frac{1}{2}} \\ 1, & 1, & 1, & 1 \end{vmatrix}\]
shall be equal to zero, constituting a remarkable theorem concerning seven points (four quite arbitrary) in a plane. If (as seems probable) the case supposed is what actually obtains, a geometrical rule must exist for determining the proper combination of signs to be employed in the above determinant; and then \(l\), \(m\), \(n\), \(p\) will be proportional to the first minors of the three first lines of the matrix above written\Fn{Calling the determinant \(D\), the equation \(D = 0\) serves to fix the allowable combinations of the doubtful signs, just as in Cardan's rule a certain equation, which the product of the two associated cube-roots in the solution is bound to satisfy, fixes their allowable combinations of values.}.

The above theory, very hastily sketched out under the pressure of other occupations, will serve at all events to manifest in how very imperfect and inchoate a form the theory of foci at present exists, and may serve to raise \NFolio{S2}{563}the question whether there is not a family of curves distinguishable by the possession of syzygetic foci, and which may be termed syzygetic or norm curves (including as elementary members of the group conics, Cartesian ovals, circular cubics, \&c.), forming a distinct genus, and calling for a special and detailed examination of their focal properties\Fn{In an evil hour for the cause of sound nomenclature, and by an over-hasty generalization, a property of foci properly so called was substituted for their true definition as centres of linear relationship. The temptation was great, it must be allowed; for the new definition gave a means of describing each focus \emph{per se} without reference to the associated points: it calls to mind the analogous attempted definition of \emph{man} as a \emph{featherless biped}, and is open to the like kind of objections. The mischief being done, and under cover of the authority of names so great that to root it out seems now hopeless, the best remedy to apply is, as I think, that used in the text, of distinguishing the centres of linear relationship as \emph{syzygetic} foci or foci \emph{proper}. There is room for a grand chapter in the promised and anxiously-expected new edition of Dr Salmon's \emph{Higher Plane Curves}, on a systematic and exhaustive development of the laws of foci proper, and the algebraical philosophy, as it may well be termed, of true focal curves, that is, curves the distances of whose points from one or more sets of fixed points are subject to linear relations. Nothing can be more curious than the study of the way in which, starting from a given set of fixed points, other foci (as in the Cartesian ovals) are found capable of replacing one or more of the given ones, constituting the theory of substitution---and then, again, how, as in the conic sections and in circular cubics, besides this faculty of mutual substitutability of foci of the same set, one set may be entirely replaced by one or more other sets, constituting the theory of plurality or distribution. Algebra cannot but gain largely by these ideas of substitution and distribution being fully worked out. \NPar In answer to my objections to the undue extension of the term \emph{focus}, it has been urged that a focus, as originally presenting itself in the theory of conics, is susceptible of two distinct definitions---first as a member of a syzygetic group, and again as a point whose squared distance from any point in its curve is the square of a linear function of the coordinates,---that it is legitimate to generalize the conception from either of these points of view, and that the latter leads to the definition of a focus as a point whose squared distance from any point in its curve, multiplied by a quantic, gives rise to a second quantic containing a squared linear function as a factor. But I answer to this, that the generalization is carried too far and too fast, two steps in enlargement of the original condition being taken at once to arrive at it; that the first step should be to define a focus as a point such that the squared distance in question, multiplied by a quantic, viewed as a function of the coordinates, shall be a perfect square; and that when this first step is taken, the foci so obtained are foci of a peculiar kind, and probably retain their quality as \emph{foci} proper, or centres of linear relationship. At all events they possess the property of giving, by their junctions with the circular points at infinity, multiple tangents to the curve, according to the law stated in a previous footnote concerning such foci. \NPar If the word \emph{focus} is retained to signify the proper or syzygetic species, some slight modification of the word may be used to denote the genus, namely, foci which satisfy the larger definition of being points of intersection of the simple tangents to the circular points at infinity. I thought of the word \emph{focal} for the purpose; but this is objectionable, for the reason that it would probably be found advisable to retain that word to denote the class of \emph{curves} which possess foci proper. On the whole, the word \emph{subfocus} seems to me best to meet the exigency of the case, and possesses the recommendation of being capable (with dialectic variations) of passing current in each of the five accepted tongues---Latin, German, French, English, and Italian, which happily at the present day may be regarded as the common property and inheritance of mathematical Europe.}.

\UnitStart{91}{PAPER 91}{91. Note on a Memoria Technica for Delambre's, Commonly Called Gauss's, Theorems}
\NFolio{S2}{564}\PaperTitle{Note on a Memoria Technica for Delambre's, Commonly Called Gauss's, Theorems}
\SourceLine{\emph{Philosophical Magazine}, \textsc{xxxii}. (1866), pp. 436--438.}
\textsc{The} most subtle reagents employed in spherical analysis and transformation are the following four admirable formulæ, “commonly ascribed to Gauss, but in reality due to Delambre\Fn{Todhunter's \emph{Spherical Trigonometry}, p. 27. See also Davies's edition of \emph{Hutton's Course}, Vol. \textsc{ii}. p. 37.}”:---
\[\begin{aligned} \cos \frac{c}{2} \cos \frac{A + B}{2} &= \sin \frac{C}{2} \cos \frac{a + b}{2}, \\ \cos \frac{c}{2} \sin \frac{A + B}{2} &= \cos \frac{C}{2} \cos \frac{a - b}{2}, \\ \sin \frac{c}{2} \cos \frac{A - B}{2} &= \sin \frac{C}{2} \sin \frac{a + b}{2}, \\ \sin \frac{c}{2} \sin \frac{A - B}{2} &= \cos \frac{C}{2} \sin \frac{a - b}{2}. \end{aligned}\]
Four out of the six binary combinations of these four equations give by simple division Napier's \emph{Analogies}, a term which seems almost equally appropriate to designate Delambre's formulæ. It need hardly be remarked that whilst Napier's analogies may be immediately deduced from Delambre's formulæ, the converse is not true.

If we call the products on the left-hand side of the equations \(P\), \(Q\), \(R\), \(S\), and their polar reciprocals \(P'\), \(Q'\), \(R'\), \(S'\), it is worthy of notice that the formulæ become
\[P = - P', \quad Q = R', \quad R = Q', \quad S = - S'.\]

\NFolio{S2}{565}The formulæ may be expressed collectively by the easily remembered disjunctive elective equation
\[\begin{matrix} \cos \\ \sin \end{matrix} \frac{c}{2} \begin{matrix} \cos \\ \sin \end{matrix} \frac{A \pm B}{2} = \begin{matrix} \cos \\ \sin \end{matrix} \frac{C}{2} \begin{matrix} \cos \\ \sin \end{matrix} \frac{a \pm b}{2}.\]

The number of products on each side of the equation, if all the combinations of trigonometric affection and algebraical sign are exhausted, is \(2^3\) or eight. Out of each 8, 4 only are to be preserved and colligated each with each. Thus the number of systems capable of formation is
\[\left(\frac{8.7.6.5}{1.2.3.4}\right)^2 (1.2.3.4) = 24 \times 70^2 = 117600,\]
of which one only is valid. This accounts \emph{à priori} for the difficulty of recollecting these formulæ, a difficulty often complained of and still oftener felt, and which is one reason of their being comparatively little used by junior students. Two observations easily retained in the memory will serve, I think, in a great degree to remove this difficulty.

\emph{Rule} 1. On opposite sides of any one equation the trigonometric affections of the angles are contrary, and those of the sides similar.

\emph{Rule} 2. \emph{The trigonometric affection of the uniliteral factor of each product governs the algebraic sign of the biliteral factor}, in the following manner:---

Comparing products which lie on the \emph{same} side of the equations, \emph{like and unlike} affections go with like and unlike signs; comparing those which lie on \emph{opposite} sides of the equations, \emph{unlike and like} affections go with \emph{like and unlike} signs.

These two rules are not quite sufficient in themselves; for they would be satisfied not only by the four true equations, but also by the four following false ones:---
\[\begin{aligned} \cos \frac{c}{2} . \cos \frac{A - B}{2} &= \sin \frac{C}{2} . \cos \frac{a - b}{2}, \\ \cos \frac{c}{2} . \sin \frac{A - B}{2} &= \cos \frac{C}{2} . \cos \frac{a + b}{2}, \\ \sin \frac{c}{2} . \cos \frac{A + B}{2} &= \sin \frac{C}{2} . \sin \frac{a - b}{2}, \\ \sin \frac{c}{2} . \sin \frac{A + B}{2} &= \cos \frac{C}{2} . \sin \frac{a + b}{2}. \end{aligned}\]
To make the system of rules complete so as to exclude \emph{à priori} the construction of the four false deductions, it is necessary and sufficient to bear in mind \NFolio{S2}{566}that, on the left-hand side of the equation, the \emph{cosine}-affection of the uniliteral term is associated with the \emph{plus} sign in the biliteral one\Fn{Rule 2, with the addition to it, may be easily retained in the memory by aid of the scheme below written, \[\begin{array}{c|c|c|} & \text{left} & \text{right} \\ \hline \text{cos} & + & - \\ \hline \text{sin} & - & + \\ \hline \end{array}\] but, as subsequently shown in the text, the bordering of the square may be affixed at random, that is, the words \emph{left} and \emph{right} or \emph{cos} and \emph{sin} may be interchanged without leading to any error but of a kind susceptible of immediate detection and remedy.}.

But even without this check the false equations may be put to the question and made severally to disclose their character as such by applying any one of them to the limiting case of a triangle on a sphere continuing of \emph{finite radius}, but in which the angles become respectively \(180^\circ\), \(0\), \(0\), and consequently the side opposite the first equal or capable of being equal to the sum of the other two. Thus writing in the first and third of the last written formulæ \(C = 180^\circ\), \(B = 0\), \(A = 0\), we ought to be able to derive \(c = a + b\), but find instead \(a = b \pm c\) in the first, and \(a = b + c\) in the third. And similarly in the second and fourth, writing \(A = 180^\circ\), \(B = 0\), \(C = 0\), we ought to be able to derive \(a = b + c\), but find instead \(a = - b \pm c\) in the second, and \(a = - b + c\), or \(a + b + c = 360^\circ\) in the fourth. We might easily deduce other defective criteria from the reciprocal limiting case of a spherical triangle in which one side is zero and the two others each \(180^\circ\), in which case the angle opposite the first augmented by \(180^\circ\) will equal the sum of the other two. Furthermore, using accents, as before, to denote polar reciprocation, the false system takes the form
\[P - P' = 0, \quad Q + R' = 0, \quad R + Q' = 0, \quad S - S' = 0,\]
in lieu of the true form,
\[P + P' = 0, \quad Q - R' = 0, \quad R - Q' = 0, \quad S + S' = 0.\]

A direct geometrical proof of these potent formulæ appears to be a \emph{desideratum}.

\UnitStart{92}{PAPER 92}{92. Note on the Properties of the Test Operators which Occur in the Calculus of Invariants, Their Derivatives, Analogues, and Laws of Combination; with an Incidental Application to the Development in a Maclaurinian Series of any Power of the Logarithm of an Augmented Variable}
\NFolio{S2}{567}\PaperTitle{Note on the Properties of the Test Operators which Occur in the Calculus of Invariants, Their Derivatives, Analogues, and Laws of Combination; with an Incidental Application to the Development in a Maclaurinian Series of any Power of the Logarithm of an Augmented Variable}
\SourceLine{\emph{Philosophical Magazine}, \textsc{xxxii}. (1866), pp. 461--472.}
\textsc{Suppose} \(\phi_1\) denotes any algebraical function of the two sets of elements,
\[\left(a, b, c, \ldots, \frac{d}{da}, \frac{d}{db}, \frac{d}{dc}, \ldots\right).\]

Let \(\psi\ast\) in general signify the process of operating with \(\psi\) upon all that follows\Fn{The symbol of an operator consists of two parts, the \emph{corpus} or quantity, and the \emph{asterisk} or sign of operation. Thus a simple extensor operator has one of the extensors for its corpus; a compound extensor operator has any algebraical function of any number of extensors for its corpus. The operator which represents the combined effect of two or more operators following each other in any specified order may be termed their resultant; the theorems in the text amount to saying that the resultant of any number of simple or compound extensor operators is independent of the order in which its components occur, and is equivalent to some third compound extensor operator. One great problem to be solved is to determine the corpus of a resultant in terms of the corpora of its two components. This is done in the text for the simple case where each component corpus is a simple power of one of the extensors. To attain clearness of conception, the first condition is \emph{language}, the second \emph{language}, the third \emph{language}---Protean speech---the child and parent of thought.}.

Suppose \(\phi_1 \ast \phi_1 = \phi_2\), where the operating elements \(\frac{d}{da}\), \(\frac{d}{db}\), \(\ldots\) of course can only operate upon the operands \(a\), \(b\), \(c\), \(\ldots\) in the second \(\phi\). In like manner, let
\[\phi_1 \ast \phi_1 \ast \phi_1 = \phi_1 \ast \phi_2 = \phi_3,\]
and in general
\[(\phi_1 \ast)^{n-1} \phi_1 = \phi_n.\] \NFolio{S2}{568}It will follow from this that
\[\begin{gathered} \phi_1 \ast \phi_1 \ast = (\phi_1^2 + \phi_2)\ast, \\ \phi_1 \ast \phi_1 \ast \phi_1 \ast = (\phi_1^3 + 2\Sic{519}\phi_1 \phi_2 + \phi_3)\ast\FnM{en242}; \end{gathered}\]\FnT{en242}{So more generally if \(\phi\), \(\psi\) be any two functions of \(a\), \(b\), \(c\), \(\ldots\) \(\frac{d}{da}\), \(\frac{d}{db}\), \(\frac{d}{dc}\), \(\ldots\) we have \[\phi \ast \psi \ast = (\phi\psi)\ast + [\phi \ast \psi]\ast,\] and similarly \[\psi \ast \phi \ast = (\psi\phi)\ast + [\psi \ast \phi]\ast.\] Hence if two operators \(\phi\ast\), \(\psi\ast\) are commutable, so, in respect to the symbol of operation \(\ast\), are the two operants \(\phi\), \(\psi\). \NPar The force of the bracket explains itself. This wonderful symbol has the faculty of extending itself without ambiguity to every possible development, however new, of mathematical language. It is susceptible only of a metaphysical definition as signifying the exercise, with regard to its content, of that faculty of the human mind whereby a multitude is capable of being regarded as an individual, or a complex as a monad. In a word, it is the symbol of individuality and unification.}
and in the general case there will be found no great difficulty in obtaining the following theorem,
\[(\phi_1 \ast)^i = \Pi i . \text{ coefficient of } t^i \text{ in } e^T,\]
where
\[T = \phi_1 t + \phi_2 \frac{t^2}{1.2} + \phi_3 \frac{t^3}{1.2.3} + \ldots, \tag{A}\]
a relation which may be expressed by means of the identity
\[e^{t\phi_1 \ast} = (e^T)\ast\FnM{en244}, \tag{A \emph{bis}}\]\FnT{en244}{Thus, for example, let \(\phi_1\) represent \(x \frac{d}{dx}\), then \(\phi_2\), \(\phi_3\), \(\ldots\) will be all equal to \(\phi_1\); accordingly \(T = (e^t - 1) \phi_1\), and the formula in the text becomes \[e^{\left(tx \frac{d}{dx}\right) \ast} = \left(e^{(e^t - 1) x \frac{d}{dx}}\right)\ast,\] a remarkable formula of expansion.}
which important equation has been previously noticed by Professor Cayley under a somewhat less general form.

With the exception of noticing that \((\phi_1 \ast)^r\) and \((\phi_1 \ast)^s\) are commutable symbols by virtue of their definition, that is, that
\[(\phi_1 \ast)^r (\phi_1 \ast)^s = (\phi_1 \ast)^s (\phi_1 \ast)^r,\]
I am not at present aware that this theory of derivation when the form of \(\phi\) is left undetermined presents much that is remarkable. Very different, however, is the case when we proceed to give to \(\phi\) the particular form in which it enters into the calculus of invariants: a most surprising and unexpected system of relations then springs up between the various orders of operators; and a vast and inexhaustible theory opens out before us, of which I want leisure to be able to do more than briefly notice one or two salient features.

\NFolio{S2}{569}Let
\[E_1 = a \frac{d}{db} + 2b \frac{d}{dc} + 3c \frac{d}{dd} + \ldots + a' \frac{d}{db'} + 2b' \frac{d}{dc'} + \ldots + a'' \frac{d}{db''} + \ldots,\]
that is,
\[= \Sigma \left(a \frac{d}{db} + 2b \frac{d}{dc} + 3c \frac{d}{dd} \ldots\right).\]
Then if \(I\) be any function of the coefficients \(a\), \(b\), \(c\), \(\ldots\); \(a'\), \(b'\), \(c'\), \(\ldots\) in the algebraic forms \((a,\penalty300  b,\penalty300  c,\penalty300  \ldots)(x,\penalty300  1)^p\); \((a',\penalty300  b',\penalty300  c',\penalty300  \ldots)(x,\penalty300  1)^p \ldots\), and \(I_1\) be what \(I\) becomes when we substitute for \(a\), \(b\), \(c\), \(\ldots\); \(a'\), \(b'\), \(c'\), \(\ldots\), the values which these coefficients assume when \(x + h\) is written in place of \(h\Sic{520}\), it is, or ought to be, well known that
\[I_1 = I + E_1 \ast Ih + (E_1 \ast)^2 I \frac{h^2}{1.2} + (E_1 \ast)^3 I \frac{h^3}{1.2.3} + \ldots.\]

Here
\[\begin{gathered} E_1 \ast E_1 = 2\Sigma \left(a \frac{d}{dc} + 3b \frac{d}{dd} + 6c \frac{d}{de} + \ldots\right), \\ E_1 \ast E_1 \ast E_1 = 2.3\Sigma \left(a \frac{d}{dd} + 6\Sic{521}b \frac{d}{de} + \ldots\right), \\ \ldots = \ldots; \end{gathered}\]
it will therefore become convenient slightly to depart from the notation applied to the general form \(\phi\), and to write
\[\begin{aligned} & E_1 = \Sigma \left(a \frac{d}{db} + 2b \frac{d}{dc} + \ldots\right), \\ & E_2 = \Sigma \left(a \frac{d}{dc} + 3b \frac{d}{dd} + \ldots\right), \\ & \ldots \\ & E_n = \Sigma \left(a \frac{d}{da_n} + (n + 1) b \frac{d}{db_n} + \frac{1}{2} (n + 1)(n + 2) c \frac{d}{dc_n} + \ldots\right); \end{aligned}\]
where \(a_n\), \(b_n\), \(c_n\), \(\ldots\) are used to express the elements \(n\) steps more advanced than \(a\), \(b\), \(c\), \(\ldots\) respectively; we have then by the general theorem
\[e^{tE_1 \ast} = (e^T)\ast, \tag{B}\]
where \(T\) now takes the form
\[E_1 t + E_2 t^2 + E_3 t^3 + \ldots\]

I propose to give to the \(E\) series of operators the general name of Extensor Operators, or simply Extensors.

The first remarkable, I may say marvellous, property of these extensors is, that they form a sort of closed group; that is, any two algebraical functions whatever of the extensors regarded as algebraic functions of the quantities \(a\), \(b\), \(c\), \(\ldots\); \(\frac{d}{db}\), \(\frac{d}{dc}\), \(\ldots\) being used as new operators and applied in succession to the same operand, the result is the same as if \emph{some single third algebraical function} of the extensors had operated alone on this operand. The second \NFolio{S2}{570}great fact is, that the order in which the above-described operations take place is indifferent, that is, that the two operators above described are commutable; in other words, we have always
\[\left.\begin{aligned} \theta & (E_1, E_2, E_3, \ldots)\ast \psi(E_1, E_2, E_3, \ldots)\ast \\ &= \Omega(E_1, E_2, E_3, \ldots)\ast \\ &= \psi(E_1, E_2, E_3, \ldots)\ast \theta(E_1, E_2, E_3, \ldots)\ast \end{aligned}\right\}. \tag{C}\]
Thus, for example,
\[E_\mu^i \ast E_\mu^j \ast = F(E_\mu, E_{2\mu})\ast = E_\mu^j \ast E_\mu^i \ast,\]
where, writing \(m = \frac{\Pi(2\mu)}{(\Pi\mu)^2}\), \(F\) represents the \emph{quasi}-hypergeometric series,
\[\left.\begin{aligned} E_\mu^{i+j} & + i.j.mE_\mu^{i+j-2} . E_{2\mu} + \frac{i(i - 1) j(j - 1)}{1.2} m^2 E_\mu^{i+j-4} . E_{2\mu}^2 \\ & + \frac{i(i - 1)(i - 2) j(j - 1)(j - 2)}{1.2.3} m^3 . E_\mu^{i+j-6} . E_{2\mu}^3 + \ldots \end{aligned}\right\}, \tag{D}\]
and \(E_\mu^i \ast E_\nu^j \ast\) will be expressible under a form \emph{quam proximè} analogous. My immediate intention in this brief notice being merely to call attention to the surprising properties of these functions, I shall conclude with adding a slight extension of theorem (B) above given, namely,
\[e^{tE_1 \ast} = (e^T)\ast.\]
This may be regarded as a particular case of a more general theorem which I have discovered, namely,
\[E_1^j \ast e^{tE_1 \ast} = e^{tE_1 \ast} E_1^j \ast = \left\{\left(\frac{dT}{dt}\right)^j e^T\right\}\ast,\]
a theorem which, with a simple change in the coefficients of \(T\), may be extended to the still more general form \(E_\omega^j \ast e^{tE_\omega \ast}\), so as to give a simple solution of the equation
\[X\ast = (E_\omega \ast)^i E_\omega^J\Sic{522} \ast,\]
where \(X\) is a form to be determined as an algebraical function of \(E_\omega\), \(E_{2\omega}\), \(E_{3\omega}\), \&c. \(\ldots\).

The cardinal problem to be solved in the theory of extensors is the determination of \(\Omega\) in formula (C), where \(\psi\) and \(\theta\) are any given functional forms.

In the further development of this theory, it will probably be found expedient to suppose the number of the elements, \(a\), \(b\), \(c\), \(\ldots\) \(j\), \(k\), \(l\), to become finite, which will limit the number of the derived extensors, and to study the mutual reactions of the correlated series of extensors (with their derivatives), which we may characterize respectively as the \(E\) and \(H\) series, where
\[\begin{gathered} E_1 = \Sigma \left(a \frac{d}{db} + 2b \frac{d}{dc} + \ldots\right), \\ H_1 = \Sigma \left(l \frac{d}{dk} + 2k \frac{d}{dl}\Sic{523} + \ldots\right). \end{gathered}\] \NFolio{S2}{571}Either of the above two primitive forms (as it is the imperishable glory of Professor Cayley to have discovered\Fn{But this magnificent discovery, whereby the determination of the number of fundamental invariants to a binary quantic of a given degree is reduced to a problem in the partition of numbers, it is but justice to M. Hermite to state, took its rise in that great analyst's discovery of the octodecimal invariant of the binary quintic. So long as the existence of this fourth invariant to that form was unsuspected, it must have remained impossible to conjecture the sufficiency of the single partial differential equation-test.}) is sufficient in itself for testing the nature of every invariant satisfying the necessary and obvious condition of weight, and for deducing the complete form of a covariant from either of its extreme terms; which latter consideration affords, I think, a sufficient ground for the name (of some kind or another so much needed) \emph{Extensors}, which I propose to give to these too-long-suffered-to-remain anonymous test operators and their derivatives.

\Head{\emph{Postscript.}}
Since the above was sent to press it has occurred independently to Professor Cayley, to whom I had communicated a sketch of the theory, and to myself, that the general conclusions contained in the text above would remain valid for a much more general class of operants than those there defined; and there can be little or no doubt that such is the case for all operants \emph{lineo-linear} in a set of elements \(a\), \(b\), \(c\), \(\ldots\), and their præ-reciprocals \(\frac{d}{da}\), \(\frac{d}{db}\), \(\frac{d}{dc}\), \(\ldots\). Moreover a material improvement in the nomenclature has suggested itself, which I proceed to explain. It is most important in this theory to be able to distinguish between the corpus or root of an operator viewed as a function and the operator itself, and to be in possession of a single name for the former. Accordingly, in conformity with the general terminology of the new algebra, I propose to substitute the name of Protractor for Extensor to signify the \emph{operator}, so as to be able to use the word Protractant to signify the \emph{corpus}. Also I shall give the analogous names of Pertractant\Fn{Thus the “\emph{Universal Mixed Concomitant}” \(x \frac{d}{dx} + y \frac{d}{dy} + z \frac{d}{dz} + \ldots\) is of the genus Pertractant.} and Pertractor---the former to the lineo-linear function above referred to, the latter to this function \emph{energized}, that is, converted into an operator by the addition of the asterisk \(\ast\), the symbol of operative power.

We thus start with a pertractant \(P_1\) which is \emph{energized} into a pertractor, \(P_1 \ast\); with this latter we continue to operate any number of times upon the original pertractant, and obtain a succession of new derived pertractants, into which it appears at present to be convenient, for the sake of uniformity, to introduce the numerical divisors 2, 3, 4, \(\ldots\), so that we may define \(P_{n+1}\), the \(n\)th \emph{derivative} pertractant, as equal to \(\frac{(P\ast)^n P}{\Pi(n + 1)}\).

\NFolio{S2}{572}We thus obtain a series of pertractants, \(P_1\), \(P_2\), \(P_3\), \(\ldots\), which may be termed the primitive and prime derivative pertractants of the family.

Again, we may form any algebraical function of the primitive and its prime derivatives, and such function may be termed a compound derivative of the family; this in its turn, by the addition of the symbol of operative power, may be energized into a pertractive operator, which, containing only a single asterisk, is to be regarded as a simple or single derived pertractor, although its corpus is a compound derivative.

The first leading proposition of the theory is, that all operators so formed are \emph{commutable}, so that, being subject to the laws of algebraical operation, they may themselves be made the subjects of algebraical functions. The second great proposition is, that any such function of one or more pertractors is reducible to the form of a \emph{single pertractor}, that is, is an energized function of the prime pertractants \(P_1\), \(P_2\), \(P_3\), \(\ldots\).

The theorems that have been stated concerning protractants and protractors will continue to subsist for the much more general class of pertractors and pertractants. Thus, for example, theorem (D) in the text above, when we take \(\mu = 1\), becomes
\[E_1^i \ast E_1^j \ast = E_1^{i+j} + i.jE_1^{i+j-2} (2E_2) + \frac{i(i - 1) j(j - 1)}{1.2} E_1^{i+j-4} (2E_2)^2 + \ldots.\]
Mr Cayley verifies this theorem when for \(E_1\), the leading protractant, we substitute \(P_1\), a pertractant, as follows. Take only a single element \(x\) and its symbolical reciprocal \(\frac{d}{dx}\), so that \(P_1 = x \frac{d}{dx}\); then
\[P_2 = \frac{1}{2} P_1, \text{ and } P_1^i .\Sic{524} P_1^j = \left\{x^i \left(\frac{d}{dx}\right)^i\right\} \ast \left\{x^j \left(\frac{d}{dx}\right)^j\right\},\]
is easily seen to be
\[\begin{aligned} & P_1^{i+j} + \frac{i.j}{1} P_1^{i+j-1} + \frac{i(i - 1) j(j - 1)}{1.2} P_1^{i+j-2} + \ldots \\ &= P_1^{i+j} + \frac{i.j}{1} P_1^{i+j-2} (2P_2) + \frac{i(i - 1) j(j - 1)}{1.2} P_1^{i+j-4} (2P_2)^2 + \ldots, \end{aligned}\]
as before.

But I find that the theory admits of a still further and most important extension. Thus far we have been dealing with operants and operators derived from a single one of the former. But we may easily form a set of two or more, say \(k\) pertractants, that is, functions lineo-linear in \(a\), \(b\), \(c\), \(\ldots\); \(\frac{d}{da}\), \(\frac{d}{db}\), \(\frac{d}{dc}\), \(\ldots\) commutable \emph{inter se}\Fn{This imports into the subject a beautiful theory of commutable matrices. In the case of two letters we have two types of commutable pertractors, from which all the rest may be derived by the laws of pertraction stated in the text. These two fundamental systems are:--- \[x\delta_x;\quad y\delta_y.\tag{1}\] \[\begin{pmatrix} a, & b\\ c, & d \end{pmatrix}(x, y)(\delta_x, \delta_y);\quad x\delta_x+y\delta_y.\tag{2}\] \NPar In the case of three letters, the four following types of commutable systems present themselves:--- \[x\delta_x;\quad y\delta_y;\quad z\delta_z.\tag{1}\] \[\begin{pmatrix} a, & b\\ c, & d \end{pmatrix}(x, y)(\delta_x, \delta_y);\quad x\delta_x+y\delta_y;\quad z\delta_z.\tag{2}\] \[ax\delta_y+by\delta_z+cz\delta_x;\quad \frac{1}{a}y\delta_x+\frac{1}{b}z\delta_y+\frac{1}{c}x\delta_z.\tag{3}\] \[\begin{pmatrix} a, & b, & c\\ d, & e, & f\\ g, & h, & k \end{pmatrix}(x, y, z)(\delta_x, \delta_y, \delta_z);\quad x\delta_x+y\delta_y+z\delta_z.\tag{4}\] \NPar Whether the above four systems are independent, and whether they constitute an exhaustive enumeration in the case of the three letters, I have not yet had time to ascertain. \NPar The reader will please to bear in mind that any linear function of the terms in each system, or of them and their derivatives, is commutable with those terms themselves; thus, for example, the last system but one is quite as extensive as if we included in it \[\lambda ax\delta_y+\lambda by\delta_z+\lambda cz\delta_x+\frac{\mu}{a}y\delta_x+\frac{\mu}{b}z\delta_y+\frac{\mu}{c}x\delta_z+\lambda\mu x\delta_x+\lambda\mu y\delta_y+\lambda\mu z\delta_z,\] in which it will be noticed that the three last terms may be obtained (to a constant factor \emph{près}) by operating with the sum of the three first upon the sum of the three middle terms, or \emph{vice versâ.}}; these being \emph{energized} into operators \NFolio{S2}{573}which are made to act on the functions themselves, will give rise to \(\frac{1}{2}r(r+1)\) first derivatives, which, energized in their turn, will be commutable \emph{inter se} and with the original operators: the derivatives of the next order enjoying the same properties will be \(\frac{1}{6}r(r+1)(r+2)\), and so on. Thus, as before, we obtain the \emph{prime} pertractive derivants of various orders, with the difference that there are now several of such prime derivants belonging to each order. Any function of these gives rise to a compound-pertractive derivant, the number of which is of course unlimited; these may be energized into operators, subject \emph{inter se} to all the laws of algebraical operation, and any function of one or more of such compound-pertractive derivators will be equivalent to some single derivator belonging to the same family. In a word, the theory may be extended from the case of \emph{Monocephalous} to that of \emph{Polycephalous} pertractive functions and operators and their derivatives.

I will conclude for the second time with the statement of an expansion in a series which, as far as I have been able to ascertain, is new to writers on the differential calculus, to which I was led by applying to the \emph{operand} \(a^x\) the symbolical equation previously given in a footnote. The equation in question may be written as follows:
\[e^{\left(ta\frac{d}{da}\right)\ast} = \{(e^{(e^t-1)})^{a\frac{d}{da}}\}\ast;\]
from this I have been able to deduce by a mental calculation, the steps of \NFolio{S2}{574}which I am unable to recall, a development which would be exceedingly difficult to obtain from the method of Maclaurin's theorem. I find
\[\begin{aligned} \{-\log(1-x)\}^n = x^n &+ S_{n,1}\frac{x^{n+1}}{n+1} + S_{n+1,2}\frac{x^{n+2}}{(n+1)(n+2)}\\ &+ S_{n+2,3}\frac{x^{n+3}}{(n+1)(n+2)(n+3)} + \ldots, \end{aligned}\]
where in general \(S_{i,j}\) signifies the sum of the \(\frac{i(i-1)\ldots(i-j+1)}{1.2\ldots j}\) products of the combinations of the numbers 1, 2, 3, \(\ldots i\), taken \(j\) and \(j\) together. This development may be easily verified inductively by aid of the identical equation
\[\frac{d}{dx}\{\log(1-x)\}^n = -\frac{n\{\log(1-x)\}^{n-1}}{1-x},\]
combined with the relation
\[\begin{aligned} S_{n+j-1,j} &= S_{n+j-2,j} + jS_{n+j-2,j-1}\FnM{en245}\\ &= S_{n+j-2,j} + jS_{n+j-3,j-1} + j(j-1)S_{n+j-4,j-2}\\ &\quad + j(j-1)(j-2)S_{n+j-5,j-3} + \text{\&c.} \end{aligned}\]\FnT{en245}{The equation in differences \(S_{n,j}=S_{n-1,j}+jS_{n-1,j-1}\) gives an easy algorithm for calculating \(S_{n,j}\), and shows \emph{à priori} that it is divisible by \((n+1)n\ldots(n-j+1)\).}

It is obvious that the coefficients of the powers of \(x\) in the above expansion must be all of them integral functions of \(n\), and must also contain \(n\) in every term except the first; and when so expressed as integer functions of \(n\), the result obtained on the supposition of \(n\) being a positive integer will continue to subsist for all values of \(n\). From the first part of this statement, it follows that \(S_{i,j}\) may always be expressed under the form
\[\{(i+1)i(i-1)\ldots(i-j+1)\}\phi_{j-1}(i),\]
where \(\phi_{j-1}(i)\) is a quantic in \(i\) of the degree \(j-1\).

Furthermore, if we suppose
\[\phi_{j-1}(i) = \frac{\psi_{j-1}(i)}{2^{\alpha}.3^{\beta}.5^{\gamma}.7^{\delta}.11^{\epsilon}\ldots p^{\phi(p)}\ldots},\]
\(p\) being any prime number, and \(\psi\) a function of \(i\) of the degree \((j-1)\) all whose coefficients are integer, and (consistently with this being the case) as small as they can be made, there is no difficulty in obtaining the value of \(\phi(p)\) under the following form,
\[\phi(p) = \Sigma_{\mu=\infty}^{\mu=0}\,E\frac{j}{(p-1)p^{\mu}}\FnM{en246},\]\FnT{en246}{Consequently \(\phi(p)\), the exponent of \(p\), is always less than \(\frac{pj}{(p-1)^2}\), and \emph{à fortiori} than \(\frac{j}{p-2}\).} \NFolio{S2}{575}where, as usual, the symbol \(E\) signifies that \emph{only} the integer part is to be preserved of the number upon which it acts. The value of the coefficient of \(i^{j-1}\) in \(\phi_{j-1}(i)\) is easily ascertained to be \(\frac{1}{(1.2.3\ldots j)2^j}\), and consequently the coefficient of \(i^{j-1}\) in \(\psi\) is always an odd number, the number of times that 2 is contained in this denominator being
\[\Sigma_{\mu=\infty}^{\mu=0}E\frac{j}{2^{\mu}}.\]

The maximum prime in the denominator of the fraction which expresses \(\phi_{j-1}(i)\) enters always as a simple factor, because, as we know by M. Bertrand's theorem, there is always a prime number included between \(q+1\) and \(2q+2\). Consequently, supposing \(j\) to be \(2q\) or \(2q+1\), since there exists a prime number \(p\) greater than \(q+1\), and not greater than \(2q+1\), this prime number will appear in the denominator of \(S_{n,j}\) with the exponent \(E\left[\frac{2q\text{ or }2q+1}{p-1}\right]\), that is, \emph{unity.}

Conversely, if by any means not founded on the above theorem we could ascertain this fact, we should be in possession of an entirely new proof of that celebrated theorem. It is perhaps also worthy of a passing notice, that \((-)^j.\phi_{(j-1)}(j-1)\) may easily be proved to be equal to the coefficient of \(t^j\) in \(\log\log(1+t)-\log t\)\Fn{And more generally if \[S_{n+j-1,j}=\{(n+j)(n+j-1)\ldots n\}(C_jn^{j-1}+C_{j-1}n^{j-2}+\ldots+C_1),\] \[(-)^jC_{\omega}=\frac{C_1}{\Pi\omega}\Sic{525}.\text{ coefficient of }t^j\text{ in }\left(\log\frac{\{\log(1+t)\}}{t}\right)^{\omega}.\]}.

I have calculated the values of \(S_{i,1}\), \(S_{i,2}\), \(S_{i,3}\), \(S_{i,4}\), which are as follows:
\[\begin{gathered} \frac{(i+1)i}{2},\quad \frac{(i+1)i(i-1)}{2^3.3}(3i+2),\quad \frac{(i+1)i(i-1)(i-2)}{2^4.3}i(i+1),\\ \frac{(i+1)i(i-1)(i-2)(i-3)}{2^4.3^2.5}(15i^3-15i^2+10i-8)\Sic{526}\FnM{en247}. \end{gathered}\]\FnT{en247}{In his great and most useful work on the \emph{Calculus} (p. 264), Professor De Morgan has applied Arbogast's method to the expansion of \(\{\log(1+x)\}^n\), and worked out his results completely as far as the coefficients of \(x^4\) inclusive. His \(\frac{C}{n}\), \(\frac{E}{n}\), \(\frac{F}{n}\), when \(i-1\), \(i-2\), \(i-3\) are substituted in these quotients for \(n\), become identical with the \emph{non-trivial}, or so to say outstanding factors in my \(S_{i,2}\); \(S_{i,3}\); \(S_{i,4}\) respectively. \NPar I have since calculated the same factors for \(S_{i,5}\), \(S_{i,6}\) corresponding to Professor De Morgan's \(\frac{G}{n}\), \(\frac{H}{n}\), when \(n\) is replaced by \(i-4\), \(i-5\) respectively. The calculations are rather laborious, extending in the latter case to 8 places of digits; but comparatively very small numbers appear in the final expressions. For \(S_{i,5}\) I find the outstanding factor takes the exceedingly simple form \[\frac{i(i+1)(3i^2-i-6)}{2^8.3^2.5},\] and for \(S_{i,6}\) the form \[\frac{63i^5-315i^3+224i^2+140i-96}{2^{10}.3^3.5.7}\Sic{527}.\] \NPar I think there can be little doubt that the outstanding factor in \(S_{i,j}\) becomes more liable to decomposition into algebraical factors in proportion as the number \(j+1\) becomes more separable into \emph{numerical} factors, that is, in proportion as \(j+1\) contains a smaller number of \emph{distinct} prime factors. For this reason I purpose calculating \(S_{i,7}\), \(S_{i,8}\) against the appearance of the next Number of the \emph{Magazine.} The nature of the roots, as regards being real or imaginary in the equation \(S_{i,j}=0\), is also probably well deserving of study. It is worthy of notice that in each of the irreducible factors of \(S_{i,j}\) for the values of \(j\) above considered, the coefficients are composed exclusively of the prime factors which enter into \(j+1\). It is hardly necessary to observe that the quantities \(\frac{S_{n+j-1,j}}{(n+1)(n+2)\ldots(n+j)}\), when expressed in a rational integral form, are the coefficients of the powers of \(x\) in the series for \([\log(1+x)]^n\), when \(n\) is regarded no longer as a positive integer, but as an arbitrary variable.}

\NFolio{S2}{576}The following observation from Professor Cayley will be found interesting:---

“In the case of two variables, if
\[P_1 = (ax+by)\frac{d}{dx} + (cx+dy)\frac{d}{dy},\]
then in the notation of matrices,
\[\begin{aligned} P_1 &= \begin{Bmatrix} a, & b\\ c, & d \end{Bmatrix}(x, y)\left(\frac{d}{dx}, \frac{d}{dy}\right),\\ P_2 &= \frac{1}{2}\begin{Bmatrix} a, & b\\ c, & d \end{Bmatrix}^2(x, y)\left(\frac{d}{dx}, \frac{d}{dy}\right),\\ P_3 &= \frac{1}{6}\begin{Bmatrix} a, & b\\ c, & d \end{Bmatrix}^3(x, y)\left(\frac{d}{dx}, \frac{d}{dy}\right); \end{aligned}\]
whence also
\[P_1\ast P_2 = P_2\ast P_1 = \frac{1}{2}\begin{Bmatrix} a, & b\\ c, & d \end{Bmatrix}^3(x, y)\left(\frac{d}{dx}, \frac{d}{dy}\right) = 3P_3,\]
which accords with your theorem,
\[E_1\ast E_2\ast = E_2\ast E_1\ast = E_1E_2\ast + 3E_3\ast.\text{”}\]

I have taken the liberty of writing in the above \(\frac{d}{dx}\), \(\frac{d}{dy}\) for \(\delta_x\), \(\delta_y\), and \(P_1\) for \(\delta\) in the original. It will be useful to bear in mind that in any operator such as \(E_1\ast\) or \(E_2\ast\), \emph{the asterisk forms an integral part} of the symbol\Fn{The operant, sign of operation, and operand form a triad somewhat analogous to the subject, copula, and predicate of the logicians; and as in the admirable new school of philosophical grammar the copula is for certain purposes incorporated with the predicate, so \emph{ex converso} in this system the sign of operation is taken up by the operant; but, herein advantageously differing from the practice of the grammarians alluded to, the combination assumes a distinct name from its leading element and is styled an operator. \NPar I ought to mention that my information in this matter is derived from the statements which have appeared in the public prints, and not from a direct study of that wonderful manual of the quintessence of grammar so unpretendingly ushered into the world as a \emph{primer}, but which, whatever name it goes by, can hardly fail to bring about a philosophical revival of the intellect of the rising generation of Englishmen. I wait for a favourable opportunity of leisure to address the full energies of my mind to the invigorating and congenial task of mastering its subtle differentiations and profound arduous abstractions.}. Thus \(E_1\ast E_2\ast\), if we choose, may be written under the form of \(E_1\ast\) multiplied by \(E_2\ast\), that is, \((E_1\ast)\times(E_2\ast)\), where the cross is the sign of ordinary algebraical multiplication.

\UnitStart{93}{PAPER 93}{93. On the Motion of a Rigid Body Acted on by No External Forces}
\NFolio{S2}{577}\PaperTitle{On the Motion of a Rigid Body Acted on by No External Forces}
\SourceLine{\emph{Philosophical Transactions of the Royal Society of London}, \textsc{clvi}. (1866), pp. 757--780. Cf. p. 602.}
As conveying an image of the motion of a rigid body acted on by no forces, Poinsot's well-known method of representation, whether by a rolling ellipsoid or a shifting cone, labours under an obvious imperfection; the \emph{time} is not put in evidence by it. Thus when the ellipsoid, with which alone I intend here to deal, is employed, it is true that the proportional value of the velocity of rotation about the instantaneous axis is geometrically measured by the radius vector drawn from the fixed point to the invariable tangent plane, and so by a process of summation the time of passing from one position to another may be considered as inferentially determined; but there is nothing to convey to the senses, or to the mind's eye, a notion of the effect of this summation, and thus the relation of the most important element---the time---to the position of a free revolving body remains unexpressed. I shall begin with showing how by a slight addition to Poinsot's ideal kinematical apparatus this defect may be completely removed, and the time between successive positions conceived to register itself mechanically. As the property upon which this depends readily lends itself to a geometrical form of proof, I shall, in the first instance, follow that mode of investigation, as being the more germane to the matter in hand, reserving to a later point in the memoir the analytical demonstration; that is to say, assuming Poinsot's ellipsoid, and the law which connects the velocity with the position of the body, I shall show how the time may be, as it were, mechanically extracted and summed.

It will be well, then, in the first instance to recall some simple properties of confocal ellipsoids which I shall have occasion to employ. If parallel tangent planes be drawn to a system of confocal ellipsoids, it is well known (see Dr Salmon's great work on \emph{Surfaces}, Art. 202, 1st edition, or Art. 184, 2nd edition) that the points of contact lie in a plane curve, and that this \NFolio{S2}{578}curve is an equilateral hyperbola. Since a concentric sphere with an infinite radius belongs to the system of confocal ellipsoids supposed, it follows that the point of intersection of the perpendicular from the centre of the ellipsoid upon the tangent planes with the plane at infinity, is a point in this curve, or, in other words, such perpendicular is contained in the plane of the hyperbola, and is an asymptote to the latter. The above is all that is required to establish the dynamical theorems necessary for my immediate purpose.

The revolving body being assumed to have moments of inertia \(A\), \(B\), \(C\) about the principal axes, the ellipsoid
\[Ax^2+By^2+Cz^2=1,\]
rigidly connected with the body, and which may be termed its kinematical exponent, is supposed to have its centre fixed, and to turn with a purely rolling motion upon a plane in contact with it which contains the constant impulsive couple \(L\), capable at each moment of time in any position into which the body has turned, of communicating to it from rest the motion which it then actually possesses. If we suppose that the angular velocity of rotation is always equal to \(LRP\), where \(P\) is the length of the perpendicular distance of the fixed centre from the tangent plane, and \(R\) is the length of the radius vector drawn from it to the point of contact, the path and velocity of the motion of the body in rigid connexion with the ellipsoid is completely represented; this is Poinsot's theorem stated in its complete form.

To fix the ideas, let us consider the invariable plane to be horizontal; if we were to apply a second plane parallel to the former fixed one, and also touching the ellipsoid, this would in no respect affect the motion---the ellipsoid might be made to roll between the two planes instead of rolling upon the under one alone; but if we were arbitrarily to alter the form of the upper part of the surface, the motion of rolling would in general be no longer possible; the only motion that could take place would be that of swinging round the vertical axis perpendicular to the two planes. In order that the ellipsoid may be able to roll as well as to swing, a certain geometrical condition must be satisfied, namely, the plane passing through the radius vector from the centre \(O\) to \(R\), the point of contact with the given plane, and through the vertical perpendicular in question \(POp\), must contain the point of contact \(r\) of the upper surface with the upper plane; for then, and then only, the rotation about \(OR\) may be resolved into two rotations about \(Or\), \(Op\) respectively, and the ellipsoid whilst it rolls about \(OR\), will be swinging round \(Op\) [or it may obviously at the same time be rolling and swinging (the latter in unequal degrees) upon each of the parallel tangent planes]; if this condition were not fulfilled, the ellipsoid, in the act of rolling upon the lower plane according to the direction of its motion, would either quit the upper one or tend to force it upwards; but as the upper, like the lower plane \NFolio{S2}{579}is supposed to be at a fixed distance from the centre, this tendency would be resisted, and thus the supposed motion of rolling upon the lower plane without quitting the contact with the upper one could not be realized.

The condition that \(OR\), \(POp\), \(Or\) shall lie on one plane, we have seen will be fulfilled if the upper surface be a portion of an ellipsoid confocal with the lower one, and in that case the body may remain continually in contact with both planes whilst it rolls on the lower one; and we have thus a complete solution of the kinematical problem of determining what form must be given to the upper part of a body, the lower portion of whose surface is ellipsoidal, in order that it may be able to roll as well as swing between, and in contact with, two parallel fixed planes.

Call, then, the squared semi-axes of the lower surface \(a^2\), \(b^2\), \(c^2\), and those of the upper one \(a^2-\lambda\), \(b^2-\lambda\), \(c^2-\lambda\), and let us proceed to calculate the respective values of the two rotations about \(Op\), \(Or\) equivalent to the single rotation \(LPR\) about \(OR\).

In \(PO\), \(RO\) produced set off \(OP_1\), \(OR_1\) equal to \(OP\), \(OR\), and draw \(R_1r'\) parallel to \(Op\), and \(rp\) perpendicular to \(Op\), and make \(Or=r\), \(Op=p\); then by virtue of what has been remarked above, \(r\), \(R_1\) lie in a hyperbola, of which \(OpP_1\) is an asymptote, and the rotation about the instantaneous axis \(OR\) is represented by \(L.P.OR_1\), and may be resolved into \(L.P.Or'\) about \(Or'\) and \(L.P.r'R_1\) about \(Op\).

\FigLine{\Fig{S2_579}{Fig. 1.}}
But
\[\begin{aligned} L.P.Or' &= L.P.r.\frac{Or'}{Or} = L.r.P.\frac{P_1R_1}{pr}\\ &= L.r.P.\frac{Op}{OP_1} = L.r.p, \end{aligned}\]
and
\[\begin{aligned} L.P.R_1r' &= L.P(OP_1-P_1R_1\cot r'Op)\\ &= L.P\left(OP_1-P_1R_1\frac{Op}{pr}\right)\\ &= L.P\left(P-p\frac{p}{P}\right)\\ &= L(P^2-p^2) = L\lambda; \end{aligned}\]
for if \(\alpha\), \(\beta\), \(\gamma\) be the angles which \(OP\), \(Op\) make with the axes of the ellipsoid,
\[\begin{aligned} P^2 &= a^2(\cos\alpha)^2+b^2(\cos\beta)^2+c^2(\cos\gamma)^2,\\ p^2 &= (a^2-\lambda)(\cos\alpha)^2+(b^2-\lambda)(\cos\beta)^2+(c^2-\lambda)(\cos\gamma)^2,\\ P^2-p^2 &= \lambda\{(\cos\alpha)^2+(\cos\beta)^2+(\cos\gamma)^2\} = \lambda. \end{aligned}\]

Observing, then, that the motion has been resolved into a variable rotation \(Lpr\) about \(Or\), and a uniform rotation \(L\lambda\) about \(Op\), and that accordingly the motion of a free body whose moments of inertia are as \(\frac{1}{a^2}\), \(\frac{1}{b^2}\), \(\frac{1}{c^2}\) \NFolio{S2}{580}differs only by the uniform rotation \(L\lambda\) from that of another one whose moments of inertia are as \(\frac{1}{a^2-\lambda}\), \(\frac{1}{b^2-\lambda}\), \(\frac{1}{c^2-\lambda}\); we derive the following theorem:---

\emph{If the reciprocals of each of the moments of inertia of any number of rigid bodies \(B\), \(B_1\), \(B_2\), \(B_3\), \(\ldots\) differ from one another by constant quantities, say those of the second, third, fourth, \&c., from those of the first by \(\lambda_1\), \(\lambda_2\), \(\lambda_3\), \(\ldots\), and these bodies be arranged with their corresponding principal axes parallel and be set in motion by an impulsive couple \(L\) given in magnitude and direction, then, after the lapse of any interval of time \(t\), the principal axes of all the bodies will remain equally inclined to the axis of the given couple, and moreover the parallelism of the axes may be restored by turning \(B_1\), \(B_2\), \(B_3\), \(\ldots\) about the axis of the couple through angles proportional to the time, namely, \(L\lambda_1t\), \(L\lambda_2t\), \(L\lambda_3t\), \(\ldots\) respectively.}

It may be further noticed that if, at any moment of time, \(\omega\), \(\omega_1\) are the angular velocities of \(B\), \(B_1\) about their respective instantaneous axes,
\[\begin{aligned} \omega^2-\omega_1^2 &= L^2(P^2.R^2-p^2.r^2)\\ &= L^2\{P^2(R^2-P^2)-p^2(r^2-p^2)\}+L^2(P^4-p^4)\\ &= L^2\lambda(P^2+p^2), \end{aligned}\]
that is, the difference between the squared velocities of any two bodies of the set is constant throughout the motion.

The above is a theory of rigid bodies whose kinematical exponents are confocal ellipsoids, and it has been shown that the motion of the whole set of bodies thus related, both as regards position and velocity, is completely determined when we know the motion of any one of them. It will hereafter appear from the analytical treatment of the subject that an analogous theorem applies to bodies whose kinematical exponents, instead of being confocal, are what may be termed contrafocal ellipsoids; ellipsoids, that is to say, the sums instead of the differences of whose squared axes are the same in all three directions.

By turning an ellipse through \(90^{\circ}\) round its centre we obtain a contrafocal ellipse; and contrafocal ellipsoids will be those all of whose principal sections are contrafocal.

To every infinite series of confocal ellipsoids there will correspond another such series, each ellipsoid of one series being contrafocal to each of the other, and it may very easily be seen that no two ellipsoids taken respectively out of the two opposite series can be obtained from each other by a mere change of place, as is the case with contrafocal ellipses; so in the instance of binary covariants and contravariants, any such can be converted into each other by the simple interchange of \(x\), \(y\) with \(y\), \(-x\), but no such or similar commutability exists between covariants and contravariants of the ternary species. \NFolio{S2}{581}It may be here convenient to notice that the kinematical exponent (or momental ellipsoid) of a given uniform ellipsoid is not the ellipsoid itself, but the \emph{reciprocal} of the contrafocal ellipsoid whose squared semi-axes are \(\lambda-a^2\), \(\lambda-b^2\), \(\lambda-c^2\), where \(\lambda=a^2+b^2+c^2\).

It is now clear how the time of passage from one position to another is susceptible of mechanical measurement. Let the upper part of Poinsot's ellipsoid, whose semi-axes are \(a\), \(b\), \(c\), be pared away until it assumes the form of a segment of an ellipsoid whose squared semi-axes are \(a^2-\lambda\), \(b^2-\lambda\), \(c^2-\lambda\); let the lower surface be in contact with a rough plane absolutely fixed, whilst its upper surface is so with a parallel \emph{plate} not absolutely fixed, but capable of turning round an axis perpendicular to the two planes, and which if produced would pass through the centre of the ellipsoid. Then, when by the hand or any mechanical contrivance the body is made to spin like a sort of top upon the lower plane, it will also spin upon the \emph{plate} above, and at the same time by the friction drive it round the vertical axis; the angle of rotation round this axis will give the exact measure of the time which the \emph{free} body ideally associated with the ellipsoid would occupy in passing from one position to another. If this angle (which of course may be made to register itself by the motion of a hand upon a fixed dial-plate immediately over the rotating one which carries the index) be called \(\phi\), the time in question will be \(\frac{\phi}{L\lambda}\), where it is particularly deserving of notice that the denominator \(L\lambda\) is independent of the initial position of the body; hence by supposing the plane and rotating-plate to be capable by a preliminary adjustment of being shifted to any required distance from one another, the ellipsoid may be started from any position we please, and the value of the divisions of the dial-plate which register the time will remain invariable.

The greater the value of \(\lambda\) which measures the degree of divergency of the two juxtaposed surfaces, the larger will be the divisions representing a given quantity of time; and there is no impediment to \(\lambda\) receiving its maximum value, which is the square of the least semi-axis (say \(c\)). The upper confocal surface then degenerates into a curve or hoop resting upon and driving before it the rotating-plate. This gives precision to the form to be assigned to the upper surface. Again, as regards the lower surface, whose form involves two parameters, namely, the ratios of the three axes, it will hereafter appear that we may without any loss of generality reduce it to depend upon a single parameter by assuming the reciprocal of the square of one of its axes equal to the sum of the reciprocals of the squares of the remaining two.

Hence with a single series of ellipsoids every possible kind of motion of a free rigid body may be completely represented both as regards time and place. Each ellipsoid with its confocal hoop may be regarded as complete in \NFolio{S2}{582}form, the former being imagined to consist of segments capable of being separated at will, so as to expose in succession each part as it is wanted of the interior hoop; and by an apparatus mechanically executable the motion may be followed without any break throughout the whole of one or any number of periods of revolution of the instantaneous axis.

Thus, then, the time of rotation of a free body may be kinematically determined. It may also, and even more simply, be measured off by direct observation of the time which a uniform ellipsoid spinning with its centre fixed upon an indefinitely rough plane occupies in passing from one position to another. To establish this somewhat remarkable law, let us consider the general case when the moments of inertia of the rolling ellipsoid have any values \(A\), \(B\), \(C\). The resultant of the pressure and friction which coerce the ellipsoid to follow its actual path is a force always meeting the axis of instantaneous rotation, and giving rise therefore to an impressed couple whose axis is perpendicular to the former one. This being the case, and the ellipsoid subject to no other external force, its \emph{vis viva} will be constant for just the same reason as the \emph{vis viva} is so in the case of a system of particles connected in any manner, as by strings, whether elastic or inelastic, dragging each other along one or more surfaces, and acted on by no other forces except the reactions exerted by such surface or surfaces.

To render this perfectly clear, let \(v_1\), \(v_2\), \(v_3\) denote the angular velocities of the rotating body about its principal axes; \(\lambda\), \(\mu\), \(\nu\) the angles between these axes and the instantaneous axis; \(J\) the magnitude of the couple produced by a force meeting the axis of rotation; then, by Euler's equations, we have
\[\begin{aligned} A\frac{dv_1}{dt}-(B-C)v_2v_3 &= J\cos\lambda,\\ B\frac{dv_2}{dt}-(C-A)v_1v_3 &= J\cos\mu,\\ C\frac{dv_3}{dt}-(A-B)v_1v_2 &= J\cos\nu; \end{aligned}\]
also
\[v_1\cos\lambda+v_2\cos\mu+v_3\cos\nu=0.\]
Hence
\[Av_1dv_1+Bv_2dv_2+Cv_3dv_3=0,\]
and
\[Av_1^2+Bv_2^2+Cv_3^2=K,\]
a constant, as was to be proved.

In the case actually under consideration, if \(\omega_1\), \(\omega_2\), \(\omega_3\) are the angular velocities of the associated free body, and \(\tau\) the time corresponding to \(t\), so that \(dt\), \(d\tau\) are the intervals of time of the rolling and the free body undergoing the same infinitesimal angular displacement of position, we have
\[v_1=\rho\omega_1,\quad v_2=\rho\omega_2,\quad v_3=\rho\omega_3,\] \NFolio{S2}{583}and
\[dt=\frac{d\tau}{\rho}.\]
Hence
\[\rho^2=\frac{K}{A\omega_1^2+B\omega_2^2+C\omega_3^2};\]
so that using the notation in ordinary use for the motion of a free body,
\[dt=\frac{d\tau}{\rho}=\frac{\omega d\omega\surd(A\omega_1^2+B\omega_2^2+C\omega_3^2)}{\surd\{(\omega^2-e_1)(\omega^2-e_2)(\omega^2-e_3)\}},\]
and thus the time \(t\) of the rolling ellipsoid is known as an elliptic function in terms of \(\omega^2\).

Furthermore, by the well-known equations of \emph{vis viva} and conservation of areas applied to the free body whose kinematical exponent is the ellipsoid with semi-axes \(a\), \(b\), \(c\), that is, whose moments of inertia may be denoted by \(\frac{1}{a^2}\), \(\frac{1}{b^2}\), \(\frac{1}{c^2}\), we have
\[\begin{aligned} \frac{\omega_1^2}{a^2}+\frac{\omega_2^2}{b^2}+\frac{\omega_3^2}{c^2} &= M,\\ \frac{\omega_1^2}{a^4}+\frac{\omega_2^2}{b^4}+\frac{\omega_3^2}{c^4} &= L^2. \end{aligned}\]
Consequently if \(A\), \(B\), \(C\) are respectively representable by
\[\frac{\lambda}{a^4}+\frac{\mu}{a^2},\quad \frac{\lambda}{b^4}+\frac{\mu}{b^2},\quad \frac{\lambda}{c^4}+\frac{\mu}{c^2},\]
the multiplicator of \(\omega d\omega\) in the numerator of the expression above given for \(dt\), becomes a constant, namely, \(\lambda L^2+\mu M\). But this is the case when the density of the ellipsoid is uniform; for then
\[A:B:C::b^2+c^2:c^2+a^2:a^2+b^2,\]
and the determinant
\[\begin{vmatrix} \frac{1}{a^2}, & \frac{1}{b^2}, & \frac{1}{c^2}\\ \frac{1}{a^4}, & \frac{1}{b^4}, & \frac{1}{c^4}\\ b^2+c^2, & c^2+a^2, & a^2+b^2 \end{vmatrix},\text{ that is }\frac{1}{a^4b^4c^4}\Sigma(a^2-b^2)(a^2+b^2),\]
vanishes; in fact it is easily seen that
\[\begin{aligned} b^2+c^2 &= -\frac{a^2b^2c^2}{a^4}+\frac{b^2c^2+c^2a^2+a^2b^2}{a^2},\\ c^2+a^2 &= -\frac{a^2b^2c^2}{b^4}+\frac{b^2c^2+c^2a^2+a^2b^2}{b^2},\\ a^2+b^2 &= -\frac{a^2b^2c^2}{c^4}+\frac{b^2c^2+c^2a^2+a^2b^2}{c^2}. \end{aligned}\] \NFolio{S2}{584}Hence any uniform ellipsoid, with its centre fixed, compelled by friction to roll on a rough horizontal plane will move precisely like a free body with properly assigned moments of inertia acted on by no external forces, as was to be proved. We see from what has been shown above that a uniform ellipsoid whose semi-axes are \(a\), \(b\), \(c\), and which rolls on a rough horizontal plane, will keep pace with the motion of a uniform free ellipsoid, provided that the moments of inertia of the latter are in the ratios of \(\frac{1}{a^2}:\frac{1}{b^2}:\frac{1}{c^2}\), that is, provided its axes are in the proportions of
\[\surd\left(\frac{1}{b^2}+\frac{1}{c^2}-\frac{1}{a^2}\right):\surd\left(\frac{1}{c^2}+\frac{1}{a^2}-\frac{1}{b^2}\right):\surd\left(\frac{1}{a^2}+\frac{1}{b^2}-\frac{1}{c^2}\right),\]
and thus the relative rate of motion of the rolling ellipsoid will not be affected if an interior ellipsoid whose axes are in the proportions above written is entirely removed or its density altered in any ratio. The internal ellipsoid will in fact move precisely as if it were free and detached from the surrounding crust, and might be annihilated without affecting the motion of the latter, in analogy with the well-known fact that any weight at the centre of oscillation of a compound pendulum may be abstracted without affecting its motion.

The theories of the free body and of the ellipsoid constrained by pressure and friction to follow its path, and which has been proved above to keep exact pace with it, are so interwoven that it would be unsatisfactory to leave the theory of the latter incomplete in any point, and I shall therefore proceed to calculate the value of the pressure and friction corresponding to any position of the rolling body. On a sphere described about the fixed point, let \(P\) and \(I\) denote the position of the instantaneous axis of rotation, and the perpendicular to the fixed plane respectively. The pole of the friction couple will be denoted by a point \(P'\) in the plane of \(PI\) distant by a quadrant from \(P\), for its plane passes through \(P\) and through \(Q\) the pole of \(PI\), and the pole \NFolio{S2}{585}of the pressure couple will obviously lie at \(Q\) itself. Let \(X\), \(Y\), \(Z\) mark in the sphere the positions of the principal axes.

\FigLine{\Fig{S2_584}{Fig. 2.}}
Then \(XPP'\) being a quadrantal triangle,
\[\begin{aligned} \cos XP' = \sin XP\cos XPI &= \frac{1}{\sin PI}(\cos XI-\cos XP\cos PI)\\ &= \frac{1}{\sin PI}\left(\frac{\omega_1}{a^2L}-\frac{\omega_1}{\omega}\frac{M}{L\omega}\right) = \frac{\omega_1}{L\sin PI}\left(\frac{1}{a^2}-\frac{M}{\omega^2}\right), \end{aligned}\]
where
\[\omega^2=\omega_1^2+\omega_2^2+\omega_3^2.\]

Again, for greater simplicity, making \(\rho=1\), that is, considering the motions of the rolling body and the free nucleus to absolutely coincide in time, we have from the Eulerian equations,
\[\begin{aligned} J\cos\lambda &= (b^2+c^2)\frac{d\omega_1}{d\tau}+(b^2-c^2)\omega_2\omega_3\\ &= \frac{c^2-b^2}{b^2c^2}(a^2b^2+a^2c^2-b^2c^2)\omega_2\omega_3. \end{aligned}\]
Hence if \([F]\) be the couple due to \(F\) the friction force,
\[\begin{aligned} {[F]} &= \Sigma(J\cos\lambda\cos XP')\\ &= \frac{\omega_1\omega_2\omega_3}{La^2b^2c^2\sin PI\omega^2}\Sigma(c^2-b^2)(a^2b^2+a^2c^2-b^2c^2)(\omega^2-Ma^2)\\ &= \frac{2(c^2-b^2)(b^2-a^2)(a^2-c^2)\omega_1\omega_2\omega_3}{La^2b^2c^2\sin PI}\\ &= \frac{2(c^2-b^2)(b^2-a^2)(a^2-c^2)\omega_1\omega_2\omega_3\omega}{a^2b^2c^2\surd(L^2\omega^2-M^2)}. \end{aligned}\]

And as the arm at which the friction acts, that is, the distance of the fixed centre from the point of contact between the ellipsoid and the fixed plane is \(\frac{\surd M}{L}\sec PI\), that is, \(\frac{\omega}{\surd M}\), we have
\[F=2\frac{(c^2-b^2)(b^2-a^2)(a^2-c^2)\omega_1\omega_2\omega_3}{a^2b^2c^2}\surd\left(\frac{M}{L^2\omega^2-M^2}\right),\]
the mass of the ellipsoid throughout being treated as unity.

We might, in like manner, through the algorithm of spherical triangles, proceed to calculate the value of the pressure couple \([P]\) which is equal to the sum of the components \(J\cos\lambda\), \(J\cos\mu\), \(J\cos\nu\) multiplied respectively by the sines of the perpendicular arcs dropped upon \(PI\) from \(X\), \(Y\), \(Z\). But it will be obtained more expeditiously in its simplest form by first calculating \(J\) itself, the value of the entire couple, and then using the equation
\[[P]^2=J^2-[F]^2.\]

\NFolio{S2}{586}For brevity, in place of \(a^2\), \(b^2\), \(c^2\), \(\omega^2\), \(L^2\) write \(f\), \(g\), \(h\), \(\Omega\), \(\Lambda\) respectively, and let \(f+g+h=p\), \(fg+gh+hf=q\), \(fgh=r\). Then
\[\begin{gathered} \frac{\Omega_1}{f^2}+\frac{\Omega_2}{g^2}+\frac{\Omega_3}{h^2}=\Lambda,\\ \frac{\Omega_1}{f}+\frac{\Omega_2}{g}+\frac{\Omega_3}{h}=M,\\ \Omega_1+\Omega_2+\Omega_3=\Omega. \end{gathered}\]
So that if \((f-g)(g-h)(h-f)=\zeta\), and \(\kappa=\frac{fgh}{\zeta}\Sic{528}\),
\[\begin{aligned} \Omega_1 &= \kappa\frac{h-g}{h^2g^2}\{\Omega-(g+h)M+gh\Lambda\},\\ \Omega_2 &= \kappa\frac{g-f}{f^2h^2}\Sic{529}\{\Omega-(h+f)M+hf\Lambda\},\\ \Omega_3 &= \kappa\frac{h-g}{g^2f^2}\Sic{530}\{\Omega-(f+g)M+fg\Lambda\}. \end{aligned}\]
Hence
\[\begin{aligned} (\Lambda\Omega-M^2)[F]^2 = &-4\Omega^4+(8pM-4q\Lambda)\Omega^3\\ &+\{(4\Sic{531}p^2+4q)M^2-(4pq+12r)M\Lambda+4pr\Lambda^2\}\Omega^2\\ &+\{(4pq-4r)M^3-(4q^2+4pr)M^2\Lambda+8qrM\Lambda^2-4r^2\Lambda^3\}\Omega. \end{aligned}\]
Also from the Eulerian equations,
\[\begin{aligned} J^2 &= \Sigma\frac{(g-h)^2}{g^2h^2}(fg+fh-gh)^2\Omega_2\Omega_3\\ &= \frac{1}{\zeta}\Sigma\{(g-h)(fg+fh-gh)^2N_1\}, \end{aligned}\]
where
\[\begin{aligned} N_1 = \Omega^2-(2f+g+h)M\Omega+(fg+fh)\Lambda\Omega &+(f^2+fg+fh+gh)M^2\\ &-\{f^2(g+h)+2fgh\}M\Lambda+f^2gh\Lambda^2. \end{aligned}\]

But
\Wide{\small}{3pt}{\[\begin{aligned} \Sigma(g-h)(fg+fh-gh)^2 &= 4\Sigma(g^3h^2-g^2h^3)-4(fg+fh+gh)\Sigma(g^2h-h^2g)=0,\\ \Sigma(g-h)(fg+fh-gh)^2(2f+g+h) &= \Sigma(fg-fh)(fg+fh-gh)^2\\ &= 4\Sigma(fg-fh)g^2h^2=-4fgh\zeta,\\ \Sigma(g-h)(fg+fh-gh)^2(fg+fh) &= -\Sigma gh(g-h)(fg+fh-gh)^2\\ &= -(f^2g^2+f^2h^2+g^2h^2)\Sigma gh(g-h)+2fgh\Sigma gh(g^2-h^2)\\ &= \{(f^2g^2+f^2h^2+g^2h^2)-2fgh(f+g+h)\}\zeta,\\ \Sigma(g-h)(fg+fh-gh)^2(f^2+fg+fh+gh) &= \Sigma f^2(g-h)(fg+fh-gh)^2\\ &= \Sigma(fg+fh+gh)^2f^2(g-h)=-(fg+fh+gh)^2\zeta,\\ \Sigma(g-h)(fg+fh+g\Sic{532}h)^2\{f^2(g+h)+2fgh\} &= \Sigma(f^2g^2-f^2h^2)(fg+fh-gh)^2\\ &= -4(fg+fh\Sic{533})\Sigma gh(f^2g^2-f^2h^2)=-4fgh(fg+fh+gh)\zeta,\\ \Sigma(g-h)(fg+fh-gh+gh\Sic{534})^2f^2gh &= fgh\Sigma(fg-fh)(fg+fh-gh)^2=-4f^2g^2h^2\zeta. \end{aligned}\]} \NFolio{S2}{587}Hence
\[J^2=\{4rM+(q^2-4pr)\Lambda\}\Omega-(qM-2r\Lambda)^2,\]
and
\[\begin{aligned} (\Lambda\Omega-M^2)J^2 = &\{4rM\Lambda+(q^2-4pr)\Lambda^2\}\Omega^2\\ &-\{4rM^3+(2q^2-4pr)M^2\Lambda-4qrM\Lambda^2+4r^2\Lambda^3\}\Omega+M^2(qM-2r\Lambda)^2. \end{aligned}\]
Hence
\[\begin{aligned} (\Lambda\Omega-M^2)[P]^2 &= (\Lambda\Omega-M^2)J^2-(\Lambda\Omega-M^2)[F]^2\\ &= 4\Omega^4-(8pM^2\Sic{535}-4q\Lambda)\Omega^3+\{(4p^2+4q)M^2-(4pq+8r)M\Lambda+q^2\Lambda^2\}\Omega^2\\ &\quad -\{4pqM^3-(2q^2-8\Sic{536}pr)M^2\Lambda+4qrM\Lambda^2\}\Omega+M^2(qM-2r\Lambda)^2. \end{aligned}\]
Hence
\[[P]=\frac{2\Omega^2-(2pM-q\Lambda)\Omega+M(qM-2r\Lambda)}{\surd(\Lambda\Omega-M^2)};\]
and as the arm at which this couple acts is
\[\surd\left(\frac{\omega^2}{M}-\frac{M}{L^2}\right),\text{ that is }\surd\left(\frac{\Lambda\Omega-M^2}{M\Lambda}\right),\]
the pressure
\[P=\frac{2\Omega^2-(2pM-q\Lambda)\Omega+(qM^2-2rM\Lambda)}{\Lambda\Omega-M^2}\Sic{537}.\]

If we call the constant perpendicular from the centre and the radius vector to the point of contact \(h\) and \(l\) respectively, and substitute for \(\frac{\Omega}{\Lambda}\), \(\frac{M}{\Lambda}\) their respective values \(h^2l^2\), \(h^2\), we may express \(\frac{F}{P}\) as a function of \(h\), \(l\), and making this a maximum in respect to \(l\), the least sufficient value of the coefficient of friction necessary to ensure rolling may be deduced in terms of the quantities \(\frac{a}{h}\), \(\frac{b}{h}\), \(\frac{c}{h}\).

Also if \(\theta\) denote the angle between the axis of the couple \(J\) and the pole of the plane \(PI\), we have
\[(\cos\theta)^2=\frac{[P]^2}{J^2}=\frac{\{2h^4l^4-(2ph^2-q)h^2l^2+(qh^4-2rh^2)\}^2}{(h^2l^2-h^4)\{(4rh^2+q^2-4pr)h^2l^2-(qh^2-2r)^2\}},\]
or
\[\cos\theta=\frac{h\{2h^2l^4-(2ph^2-q)l^2+(qh^2-2r)\}}{\surd(l^2-h^2)\surd\{(4rh^2+q^2-4pr)h^2l^2-(qh^2-2r)^2\}}.\]

It has been already seen how, by the method of confocal ellipsoids, the number of constants entering into the question of the rotation of a rigid body about its centre of gravity has virtually been reduced by a unit; to render this important theory complete, and to give it the fullest extension of which it is capable, a corresponding dynamical theory of contrafocal ellipsoids remains to be developed, and might undoubtedly be discussed by analogous geometrical methods; but it will be found more expedient to take up the subject afresh from a purely analytical point of view, and then the theory will present itself in all its completeness under a single aspect.

\NFolio{S2}{588}Calling \(\alpha\), \(\beta\), \(\gamma\) the angles which the invariable axis makes with the principal axes of the rotating body, we have the well-known equations
\[\cos\alpha=\frac{A\omega_1}{L},\quad \cos\beta=\frac{B\omega_2}{L},\quad \cos\gamma=\frac{C\omega_3}{L},\]
(immediate deductions from the self-obvious principle of the constancy of the couple competent at any instant to communicate to the rotating body the motion it is then actually endued with, conjoined with the geometrical property of the principal axes that the moment in respect to any one of them of the momenta of the particles of the body due to rotation about either of the other two is zero).

Consequently from the principle of \emph{vis viva}, that is, from the equation
\[A\omega_1^2+B\omega_2^2+C\omega_3^2=M,\]
in addition to the equation
\[(\cos\alpha)^2+(\cos\beta)^2+(\cos\gamma)^2=1,\tag{1}\]
we have the equation
\[\frac{(\cos\alpha)^2}{A}+\frac{(\cos\beta)^2}{B}+\frac{(\cos\gamma)^2}{C}=\frac{M}{L^2},\tag{2}\]
and the Eulerian system of equations\Fn{To make this paper complete within itself so as to come within the comprehension of those who have no previous knowledge of the special problem which it treats, it seems desirable to indicate an elementary method of obtaining these ofttimes herein quoted equations. \NPar 1. Suppose no external forces in operation. Consider the effects of the three partial velocities \(\omega_1\), \(\omega_2\), \(\omega_3\) in succession as if the others were non-existent. \NPar Referring to fig. 3, \(\omega_1\) tends to produce no motion about \(OY\) or \(OZ\) in the time \(dt\), because the moments of the centrifugal forces about these axes, quantitatively represented by \(\Sigma mzx\), \(\Sigma mxy\) respectively, are each zero by virtue of the geometrical definition of the principal axes. \NPar Thus to each partial velocity in the time \(dt\) is due only a motion of rotation about its own axis. Hence if \(d\gamma\) is the variation in \(\gamma\) due to \(\omega_1\), \[d\gamma=ZZ'\cos YZI=\omega_1dt\frac{\cos\beta}{\sin\gamma},\] or \[d\cos\gamma=\omega_1\cos\beta dt.\] \NPar Similarly as regards the variation of \(\cos\gamma\) due to \(\omega_2\), \[d\cos\gamma=-\omega_2\cos\alpha dt.\] Hence the total variation \(d\cos\gamma=(\omega_1\cos\beta-\omega_2\cos\alpha)dt\), that is \[\frac{C}{L}d\omega_3=\left(\frac{B\omega_2\omega_1}{L}-\frac{A\omega_1\omega_2}{L}\right)dt,\] or \[d\omega_3=\frac{B-A}{C}\omega_2\omega_1dt,\] with analogous equations for \(d\omega_2\), \(d\omega_1\). \NPar When the impressed couples about \(OX\), \(OY\), \(OZ\) respectively are \(L\), \(M\), \(N\) the variations in the angular velocities due to them being \[\frac{Ldt}{A},\quad \frac{Mdt}{B},\quad \frac{Ndt}{C},\] these quantities must be added to the values of \(d\omega_1\), \(d\omega_2\), \(d\omega_3\) indicated above. We have thus the equations in question. \NPar It may be as well also here to indicate in the fewest words the rationale of the ellipsoidal representation of the motion. \NPar \(A\), \(B\), \(C\) being the principal moments of inertia, and \(Ax^2+By^2+Cz^2=1\) the equation to the ellipsoid, the relation \[\omega_1:\omega_2:\omega_3::A\cos\alpha:B\cos\beta:C\cos\gamma\Sic{538}\] shows that the invariable line coincides in direction with the pedal to the radius vector drawn in the direction of the instantaneous axis. \NPar 2. Consequently the length of such pedal being \[\frac{(\cos\alpha)^2}{A}+\frac{(\cos\beta)^2}{B}+\frac{(\cos\gamma)^2}{C},\] which is constant, a plane drawn at that constant length perpendicular to the invariable line touches the ellipsoid in every position into which it turns, and therefore the ellipsoid with its centre fixed rolls on such plane. This proves the identity of the two motions \emph{quâ} space. \NPar 3. The moment of inertia in respect to the instantaneous axis being represented by the inverse squared length of the radius vector of the ellipsoid in the direction of that axis, the square root of the \emph{vis viva} (a constant) is proportional to the angular velocity divided by the radius vector drawn to the point of contact, so that the former is proportional to the latter; this completes the representation by expressing through means of the ellipsoid the relation of the motion of the associated free body to time, or at all events it gives the law from which that relation may be extracted. \NPar The above contains the whole sum, pith, and substance of Poinsot's ellipsoidal mode of representation.},
\[A\frac{d\omega_1}{dt}-(B-C)\omega_2\omega_3=0,\quad B\frac{d\omega_2}{dt}-(C-A)\omega_3\omega_1=0,\quad C\frac{d\omega_3}{dt}-(A-B)\omega_1\omega_2=0,\] \NFolio{S2}{589}becomes
\[\left.\begin{aligned} \frac{d\cos\alpha}{dt}-L\left(\frac{1}{C}-\frac{1}{B}\right)\cos\beta\cos\gamma &= 0,\\ \frac{d\cos\beta}{dt}-L\left(\frac{1}{A}-\frac{1}{C}\right)\cos\gamma\cos\alpha &= 0,\\ \frac{d\cos\gamma}{dt}-L\left(\frac{1}{B}-\frac{1}{A}\right)\cos\alpha\cos\beta &= 0. \end{aligned}\right\}\tag{3}\]

The above equations suffice to express the relations of the angles which the invariable line in space makes with fixed lines in the moving body to one another and to the time: to complete the solution it will be sufficient to express in terms of the time, or of any quantity dependent on the time, the position of any of the planes drawn through a principal axis and the invariable line.

The letters \(X\), \(Y\), \(Z\), \(I\) retaining their previous signification, let \(ZZ'\) represent the infinitesimal angular displacement of \(Z\) due to the rotation \(\omega_1\) about \(X\) in the time \(dt\).

\FigLine{\Fig{S2_589}{Fig. 3.}}
\NFolio{S2}{590}Then
\[ZIZ'=ZZ'\frac{\sin IZZ'}{\sin IZ'}=ZZ'\frac{\cos NX}{\sin IZ}.\]

But
\[\frac{\cos NX}{\cos NY}=\frac{\cos IX}{\cos IY}=\frac{\cos\alpha}{\cos\beta},\]
or
\[\cos NX=\frac{\cos\alpha}{\surd\{(\cos\alpha)^2+(\cos\beta)^2\}},\]
and
\[\sin IZ=\surd\{1-(\cos\gamma)^2\}=\surd\{(\cos\alpha)^2+(\cos\beta)^2\}.\]

Hence
\[ZIZ'=L\frac{\frac{(\cos\alpha)^2}{A}dt}{(\cos\alpha)^2+(\cos\beta)^2}.\]

Similarly, if \(ZIZ_1\) be the angular displacement of the plane \(ZI\) measured in the same direction as before,
\[ZIZ_1=L\frac{\frac{(\cos\beta)^2}{B}dt}{(\cos\alpha)^2+(\cos\beta)^2},\]
and the rotation about \(Z\) causes no displacement of the plane in question. Hence if the horary angles, as they may be called, which measure the angular deviations of the planes \(XI\), \(YI\), \(ZI\) from a fixed meridian plane through \(I\) be called \(\xi\), \(\eta\), \(\zeta\), we have
\[\frac{d\xi}{dt}=L\frac{\frac{(\cos\beta)^2}{B}+\frac{(\cos\gamma)^2}{C}}{(\cos\beta)^2+(\cos\gamma)^2},\quad \frac{d\eta}{dt}=L\frac{\frac{(\cos\gamma)^2}{C}+\frac{(\cos\alpha)^2}{A}}{(\cos\gamma)^2+(\cos\alpha)^2},\quad \frac{d\zeta}{dt}=L\frac{\frac{(\cos\alpha)^2}{A}+\frac{(\cos\beta)^2}{B}}{(\cos\alpha)^2+(\cos\beta)^2}\FnM{en248}\tag*{(4).}\]\FnT{en248}{By combining this with the system of equations previously found, both \(\eta\) and \(\zeta\) may readily be obtained under the form of elliptic functions of the third kind in terms of \(\cos\gamma\), but \(\eta-\zeta\) or the angle \(I\) in the quadrantal spherical triangle \(XIY\) of fig. 3 will also be expressible as a function of \(\alpha\), \(\beta\), and therefore of \(\gamma\). The comparison of the forms of \(\eta-\zeta\) given by the two methods respectively, leads therefore to a theorem in elliptic functions; Professor Cayley has worked this out, and finds that it is the well-known theorem which expresses the dependence between two elliptic functions of the third order, the product of whose parameters is equal to the square of the modulus. I subjoin an extract from his letter, in which I have only introduced some slight changes in the lettering:--- \NPar “Writing \[\begin{gathered} Ap^2+Bq^2+Cr^2=M,\\ A^2p^2+B^2q^2+C^2r^2=L^2, \end{gathered}\] your theorem is \[\begin{aligned} \int\frac{M-Ap^2}{L^2-A^2p^2}dt-\int\frac{M-Bq^2}{L^2-B^2q^2}dt &= \cos^{-1}(\ldots)\\ &= \tan^{-1}(\ldots), \end{aligned}\] where \[dt=-\frac{Cdr}{(A-B)pq}.\] Whence expressing everything in terms of \(r\), this is \[\int\frac{F+Gr^2}{(1+nr^2)\surd(R)}dr-\int\frac{F_1+G_1r^2}{(1+n_1r^2)\surd(R)}dr=\tan^{-1}(\ldots);\] write for shortness, \[\begin{gathered} AM-L^2=a,\quad BM-L^2=b,\\ B-C=\alpha,\quad C-A=\beta,\quad A-B=\gamma. \end{gathered}\] Then we have \[B\gamma q^2=a+C\beta r^2;\quad -A\gamma p^2=b-C\alpha r^2;\] or if \(r^2=-\frac{a}{C\beta}\theta^2\), \[B\gamma q^2=a(1-\theta^2);\quad -A\gamma p^2=b\left(1+\frac{a\alpha}{b\beta}\theta^2\right);\] so that using \(\theta\) instead of \(r\), the radical is \[\surd\{(1-\theta^2)(1-\kappa^2\theta^2)\},\quad \kappa^2=-\frac{a\alpha}{b\beta},\] \[\begin{aligned} L^2-A^2p^2=L^2+\frac{A}{\gamma}(b-C\alpha r^2) &= \frac{1}{\gamma}(Ba-AC\alpha r^2)\\ &= \frac{Ba}{\gamma}\left(1+\frac{AC\alpha}{Ba}.\frac{a}{C\beta}\theta^2\right)\\ &= \frac{Ba}{\gamma}\left(1+\frac{A\alpha}{B\beta}\theta^2\right),\\ L^2-B^2q^2=L^2-\frac{B}{\gamma}(a+C\beta r^2) &= \frac{1}{\gamma}(-Ab-BC\beta r^2)\\ &= -\frac{Ab}{\gamma}\left(1-\frac{BC\beta}{Ab}.\frac{a}{C\beta}\theta^2\right)\\ &= -\frac{AB}{\gamma}\Sic{539}\left(1-\frac{Ba}{Ab}\theta^2\right). \end{aligned}\] So that the form is \[\int d\theta\frac{F+G\theta^2}{(1+n\theta^2)\surd(\Theta)}-\int d\theta\frac{F_1+G_1\theta^2}{(1+n_1\theta^2)\surd(\Theta)}=\ldots,\] where \[n=\frac{A\alpha}{B\beta},\quad n_1=-\frac{Ba}{Ab},\quad \kappa^2=-\frac{a\alpha}{b\beta},\] and thus \[nn_1=-\frac{a\alpha}{b\beta}=\kappa^2,\] so that the relation is the known one between the two forms \[\int\frac{d\theta}{(1+n\theta^2)\surd(\Theta)}\text{ and }\int\frac{d\theta}{\left(1+\frac{\kappa^2}{n}\theta^2\right)\surd(\Theta)},\] with reciprocal parameters.”}

\NFolio{S2}{591}If, now, preserving \(L\) constant we replace \(\frac{1}{A}\), \(\frac{1}{B}\), \(\frac{1}{C}\), \(M\) by
\[\frac{1}{A}-\lambda;\quad \frac{1}{B}-\lambda;\quad \frac{1}{C}-\lambda;\quad M-\lambda L^2,\]
the equations (1), (2), (3) remain unaltered, and the right-hand sides of equations (4) become each of them simply altered by the addition of the term \(-L\lambda\), which may be expressed by saying that the difference between \NFolio{S2}{592}the displacements at any moment of time of two bodies whose kinematical exponents are confocal ellipsoids, is equivalent to a displacement round the invariable line proportional to the time elapsed since the positions were coincident or parallel, as previously found by geometrical reasoning.

Again, if we replace \(\frac{1}{A}\), \(\frac{1}{B}\), \(\frac{1}{C}\), \(M\) by
\[\lambda-\frac{1}{A};\quad \lambda-\frac{1}{B};\quad \lambda-\frac{1}{C};\quad \lambda L^2-M,\]
the equations (1), (2), (3) will remain unaltered, provided we write \(180-\alpha\); \(180-\beta\); \(180-\gamma\) in place of \(\alpha\), \(\beta\), \(\gamma\), and the equations (4) will receive an augmentation of \(L\lambda\) on their right-hand sides, but remain otherwise unaltered, provided we substitute \(-\xi\), \(-\eta\), \(-\zeta\) for \(\xi\), \(\eta\), \(\zeta\). Or again, we may state the same result without substituting for the angles of inclinations their supplements, but leaving them unaltered if we change the sign of \(L\); showing that if two bodies whose kinematical exponents or momental ellipsoids are contrafocal, be set in a parallel position at rest, and are acted on by two equal and coaxial but contrary impulsive couples, their principal axes will continue throughout the motion to make equal but contrary angles with the invariable line, and will admit of being brought back to a position of parallelism by means of a rotatory displacement about the invariable line proportional to the time. Thus, leaving out of consideration this displacement, \emph{correlated} solid bodies (as those may be termed whose kinematical exponents are confocal ellipsoids) may be made to move equally and similarly, and \emph{contrarelated} ones (as we may term those whose kinematical exponents are contrafocal ellipsoids) equally and contrarily without the action of any external force. It will eventually be seen that there is a practical advantage in considering \(L\) as retaining the same sign in both cases, and throwing the contrariety of motion in the second case upon the change of the inclinations \(\alpha\), \(\beta\), \(\gamma\) into their supplements.

Thus the motion of a body is arithmetically given when that of any other of the series of those to whose kinematical exponents its own is either confocal or contrafocal has been determined.

Alike for the two cases of con- and contra-focalism it will be convenient to disregard this uniform motion of rotation, treating it in the light merely of a correction\Fn{The apparent motions of any two correlated or contrarelated bodies to two spectators standing respectively on the invariable plane of each may be made identical or similar, provided a certain uniform angular velocity be imparted to one of these planes.}, so that the motions of all the bodies contained in either one series may be considered in regard to themselves as \emph{coincident}, and as \emph{supplemental} (in a sense that explains itself) in regard to the motions of the bodies belonging to the other series. I shall now show as a corollary from the \NFolio{S2}{593}above proposition that, with the above understanding, the motion of any rigid body may (subject to an unimportant exception that will be stated in its proper place) be made identical with that of one real indefinitely flattened disk, and supplemental to that of another. The case of a disk, it will be noticed, is that in which one of the principal moments of inertia becomes equal to the sum of the other two; in general these moments of inertia must not only be positive, but each must be not greater than the sum of the other two, as is the case with the lengths of the sides of a triangle; in the extreme case, when the body is reduced to but two dimensions, the greatest becomes equal to the sum of the other two, and conversely, when this is so, the body can only be of the form of a flat disk; the above is obvious when it is remembered that the moments of inertia are the sums of the three intrinsically positive quantities \(\Sigma mx^2\), \(\Sigma my^2\), \(\Sigma mz^2\) taken two and two together. So also it is well to notice that the modular quantity \(\frac{M}{L^2}\) in equation (2) is not absolutely arbitrary, but besides being essentially positive, is conditioned to lie between the least and greatest of the quantities \(\frac{1}{A}\), \(\frac{1}{B}\), \(\frac{1}{C}\), since otherwise the quantities \((\cos\alpha)^2\), \((\cos\beta)^2\), \((\cos\gamma)^2\) in equations (1) and (2) could not all remain positive, and consequently such equations would not correspond to any real case of motion.

Let \(A\), \(B\), \(C\) be arranged in order of magnitude, and suppose
\[\frac{1}{A_1}=\frac{1}{A}-\frac{1}{\mu},\quad \frac{1}{B_1}=\frac{1}{B}-\frac{1}{\mu},\quad \frac{1}{C_1}=\frac{1}{C}-\frac{1}{\mu},\quad \frac{M_1}{L^2}=\frac{M}{L^2}-\frac{1}{\mu},\]
and let \(\mu\) be so determined as to make one of the quantities \(A_1\), \(B_1\), \(C_1\) equal to the sum of the other two. Then

(1) Any imaginary value of \(\mu\) must be neglected.

(2) Any value of \(\mu\) which makes \(A_1\), \(B_1\), \(C_1\) of different algebraical signs must be neglected.

(3) If \(\mu\), being real, makes \(A_1\), \(B_1\), \(C_1\) all positive, these quantities will correspond to the moments of a real disk whose representative ellipsoid is confocal to that of the body whose moments of inertia \(A\), \(B\), \(C\) are given.

(4) If \(\mu\), being real, makes \(A_1\), \(B_1\), \(C_1\) all negative, by taking \(-A_1\), \(-B_1\), \(-C_1\), that is, the reciprocals of \(\frac{1}{\mu}-\frac{1}{A}\), \(\frac{1}{\mu}-\frac{1}{B}\), \(\frac{1}{\mu}-\frac{1}{C}\) as the new moments of inertia, we evidently shall have obtained a reduction to a disk of the supplemental or contrafocal kind.

In case (3) \(M-\frac{L^2}{\mu}\), and in case (4) \(\frac{L^2}{\mu}-M\) is to be substituted for \(M\), so that the necessary condition of \(\frac{L^2}{M}\) being intermediate between the greatest \NFolio{S2}{594}and least of the quantities \(A\), \(B\), \(C\) will continue to be fulfilled in the disk by \(\frac{L^2}{M_1}\) remaining intermediate between the greatest and least of the quantities \(A_1\), \(B_1\), \(C_1\).

Suppose \(A_1+B_1=C_1\), then
\[\frac{A}{A-\mu}+\frac{B}{B-\mu}=\frac{C}{C-\mu},\]
or
\[(A+B-C)\mu^2+AB\Sic{540}\mu+ABC=0.\]

The determinant (that is, negative discriminant) of this equation is
\[AB(AB-CA-CB+C^2)\text{ or }AB(A-C)(B-C),\]
so that if \(C\) is the least or greatest moment of inertia, \(\mu\) will have real values, but will be unreal if \(C\) is the mean moment of inertia.

Suppose now that \(A_1+B_1=C_1\) for one value of \(\mu\), to find the values \(A'\), \(B'\), \(C'\) corresponding to the conjugate disk, we obtain from the above equation in \(\mu\), by substituting \(A_1\), \(B_1\), \(C_1\) for \(A\), \(B\), \(C\),
\[2A_1B_1\mu-A_1B_1C_1=0,\text{ or }\mu=-\frac{C_1}{2}\Sic{541},\]
and accordingly
\[\frac{1}{A'}:\frac{1}{B'}::\frac{1}{A_1}-\frac{2}{A_1+B_1}:\frac{1}{B_1}-\frac{2}{A_1+B_1}::\frac{B_1-A_1}{2A_1}:\frac{A_1-B_1}{2B_1}::\frac{1}{A_1}:-\frac{1}{B_1}.\]

Hence if \(A_1\), \(B_1\) have the same signs, \(A'\), \(B'\) have opposite signs, and \emph{vice versâ}, if \(A_1\), \(B_1\) have opposite signs \(A'\), \(B'\), and therefore \(A'\), \(B'\), \(C'\) have all the same signs for \(C'=A'+B'\).

Consequently one and one only of each of the two solutions for disks drawn perpendicular respectively to the extreme principal axes, makes the three moments of inertia all of the same sign, and consequently each such solution leads either to a direct or supplemental reduction to the disk form.

Now, suppose that \(A\), \(B\), \(C\) being all of the same signs, \(A\) has become equal to \(B+C\), so that the equation in \(\mu\) becomes
\[2B\mu^2+2\Sic{542}AB\mu+ABC=0,\]
or
\[\mu^2-A\mu+\frac{AC}{2}=0.\]

Let \(\mu_1\), \(\mu'\) be the two values of \(\mu\) from this equation, so that
\[\begin{gathered} \frac{1}{A_1}=\frac{1}{A}-\frac{1}{\mu_1},\quad \frac{1}{B_1}=\frac{1}{B}-\frac{1}{\mu_1},\quad \frac{1}{C_1}=\frac{1}{C}-\frac{1}{\mu_1},\\ \frac{1}{A'}=\frac{1}{A}-\frac{1}{\mu'},\quad \frac{1}{B'}=\frac{1}{B}-\frac{1}{\mu'},\quad \frac{1}{C'}=\frac{1}{C}-\frac{1}{\mu'}, \end{gathered}\]
and
\[A_1+B_1=C_1,\quad A'+B'=C'.\] \NFolio{S2}{595}Then
\[\begin{aligned} \frac{1}{A_1}+\frac{1}{A'} &= \frac{2}{A}-\left(\frac{1}{\mu_1}+\frac{1}{\mu'}\right)=\frac{2}{A}-\frac{2}{C}=2\left\{\frac{1}{B+C}-\frac{1}{C}\right\}=-\frac{2}{AC}\Sic{543},\\ \frac{1}{A_1}.\frac{1}{A'} &= \frac{1}{A^2}-\left(\frac{1}{\mu_1}+\frac{1}{\mu'}\right)\frac{1}{A}+\frac{1}{\mu_1\mu'}\\ &= \frac{1}{A^2}. \end{aligned}\]

Hence if \(A\), \(B\), \(C\) have the positive sign, \(A_1\) and \(A'\) are both negative, and if \(A\), \(B\), \(C\) have the negative sign, \(A_1\) and \(A'\) are both positive; consequently, on the first supposition, the signs of one of the two systems \(A_1\), \(B_1\), \(C_1\); \(A'\), \(B'\), \(C'\) will be all negative, and on the second supposition all positive. Hence one of the two reductions falls under case (3), that is, is proper or direct, and the other under case (4), and is improper or supplemental. As nothing in nature exists in vain, it will presently be seen that the choice which is always possible between these two modes of reduction leads to an important simplification of the cases which arise in the problem of rotation, and that there need never be any room for doubt as to which of the two sorts of reduction should be employed in any specified problem.

The case of exception to which allusion has been made in anticipation, arises when two of the moments of inertia are equal; for then, supposing \(A\), \(A\), \(C\) to be the original moments of inertia, the new moments of inertia will be \(A_1\), \(A_1\), \(C_1\); and since \(C_1\) cannot be zero, we can only suppose \(C_1=2A_1\); and making
\[\frac{1}{A_1}=\frac{1}{A}-\frac{1}{\mu},\quad \frac{1}{C_1}=\frac{1}{C}-\frac{1}{\mu},\]
the equation in \(\mu\) becomes
\[\frac{2A}{A-\mu}=\frac{C}{C-\mu},\]
or
\[(2A-C)\mu=AC,\quad \mu=\frac{AC}{2A-C},\]
and
\[A_1=\frac{A\mu}{\mu-A}=\frac{AC}{2(C-A)},\quad C_1=\frac{AC}{C-A};\]
so that the reduction will be proper or improper according as the unequal moment of inertia is greater or less than either of the equal ones.

A relation has been obtained geometrically in the commencement of this memoir between the squared velocities of any two dynamically equivalent bodies represented by confocal ellipsoids. To complete the theory, it is proper to find the exact nature of this relation when a given body has been reduced to a disk, whether by the direct or supplemental method.

First, in the case of direct reduction, using \(v_1\), \(v_2\), \(v_3\) for the angular velocities of the disk, and \(\omega_1\), \(\omega_2\), \(\omega_3\) for those of the associated body in \NFolio{S2}{596}corresponding positions about the principal axes, and \(v\), \(\omega\) for the total angular velocities of the disk and body respectively,
\[\begin{gathered} v_1=\frac{L}{A_1}\cos\alpha,\quad v_2=\frac{L}{B_1}\cos\beta,\quad v_3=\frac{L}{C_1}\cos\gamma,\\ \omega_1=\frac{L}{A}\cos\alpha,\quad \omega_2=\frac{L}{B}\cos\beta,\quad \omega_3=\frac{L}{C}\cos\gamma,\\ \frac{1}{A_1}=\frac{1}{A}-\lambda,\quad \frac{1}{B_1}=\frac{1}{B}-\lambda,\quad \frac{1}{C_1}=\frac{1}{C}-\lambda. \end{gathered}\]
Hence
\[\begin{aligned} \omega^2=\Sigma\omega_1^2 &= \Sigma\left(\frac{L}{A_1}+L\lambda\right)^2(\cos\alpha)^2=\Sigma v_1^2+2L^2\lambda\Sigma\frac{(\cos\alpha)^2}{A_1}+L^2\lambda^2\\ &= v^2+2L^2\lambda\frac{M}{L^2}\Sic{544}+L^2\lambda^2, \end{aligned}\]
or
\[\omega^2-v^2=\lambda L^2\left(\frac{2M}{L^2}+\lambda\right).\]
And again, in the case of supplemental reduction, using \(v_1\), \(v_2\), \(v_3\), \(v\) for the partial and total angular velocities of the disk,
\[\begin{gathered} v_1=-\frac{L}{A_1}\cos\alpha,\quad v_2=-\frac{L}{B_1}\cos\beta,\quad v_3=-\frac{L}{C_1}\cos\gamma,\\ \frac{1}{A'}=\lambda-\frac{1}{A},\quad \frac{1}{B'}=\lambda-\frac{1}{B},\quad \frac{1}{C'}\Sic{545}=\lambda-\frac{1}{C},\\ \omega^2=\Sigma\left(L\lambda-\frac{L}{A_1}\right)^2(\cos\alpha)^2=v^2-2L^2\lambda\frac{M}{L^2}+L^2\lambda^2, \end{gathered}\]
or
\[\omega^2-v^2=\lambda L^2\left(-\frac{2M}{L^2}+\lambda\right);\]
showing that in both cases alike the difference between the squared velocity of the body and that of either\Sic{546} its representative disks is constant throughout the motion, as might also have been predicted \emph{à priori} from the form of the elliptic function connecting the time with the squared velocity. In the case of disk motion there is a distinctive feature which is deserving of notice. In this case we have
\[\begin{gathered} A\omega_1^2+B\omega_2^2+(A+B)\omega_3^2=M,\\ A^2\omega_1^2+B^2\omega_2^2+(A+B)^2\omega_3^2=L^2. \end{gathered}\]
Hence
\[AB(\omega_1^2+\omega_2^2)=(A+B)^2\Sic{547}M-L^2,\]
showing that the angular velocity with which the disk turns about a line in its own plane is constant throughout the motion, whilst the velocity about the axis perpendicular to its plane is continually varying, in the first particular agreeing with, and in the second differing from what takes place for a body of three dimensions with two of its principal moments of inertia equal.

\NFolio{S2}{597}It is easy to see how in the general case every conceivable motion of a body of any form may be tabulated and reduced to a table of treble entry, and how greatly the use of such tables may be facilitated, and seemingly distinct cases reduced to identity by aid of the twofold method of reduction above explained. Let us consider the case of a body whose principal moments of inertia are \(A\), \(B\), \(C\), arranged in ascending order of magnitude.

We have seen that the quantity \(\frac{M}{L^2}\) must always be intermediate between \(\frac{1}{A}\) and \(\frac{1}{C}\).

If the direct reduction be employed instead of \(\frac{1}{A}\), \(\frac{1}{B}\), \(\frac{1}{C}\), \(\frac{M}{L^2}\), we shall have
\[\frac{1}{A}-\lambda,\quad \frac{1}{B}-\lambda,\quad \frac{1}{C}-\lambda,\quad \frac{M}{L^2}-\lambda,\text{ say }\frac{1}{A_1},\quad \frac{1}{B_1},\quad \frac{1}{C_1},\quad \frac{M_1}{L^2};\]
and if \(\frac{M}{L^2}\) is intermediate between \(\frac{1}{B}\) and \(\frac{1}{C}\), \(\frac{M_1}{L^2}\) will be intermediate between \(\frac{1}{B_1}\) and \(\frac{1}{C_1}\), where \(C_1=A_1+B_1\).

On the other hand, if the supplemental method be employed,
\[\lambda-\frac{1}{A},\quad \lambda-\frac{1}{B},\quad \lambda-\frac{1}{C},\quad \lambda-\frac{M}{L^2},\text{ say }\frac{1}{C'},\quad \frac{1}{B'},\quad \frac{1}{A'},\quad \frac{M'}{L^2},\]
where \(C'=A'+B'\) will take the place of \(\frac{1}{A}\), \(\frac{1}{B}\), \(\frac{1}{C}\); so that if \(\frac{M}{L^2}\) is intermediate between \(\frac{1}{A}\) and \(\frac{1}{B}\), \(\frac{M'}{L^2}\) will be intermediate between \(\frac{1}{B'}\) and \(\frac{1}{C'}\).

Hence by using the direct method of reduction in the case where \(\frac{L^2}{M}\) is greater than \(B\), and the supplemental method of reduction where \(\frac{L^2}{M}\) is less than \(B\), the original body can be always replaced by a disk of which \(A_1\), \(B_1\), \(A_1+B_1\) are the new principal moments of inertia, \(L\) the given initial impulsive couple, \(M\) the new \emph{vis viva}, and where the ascending order of the magnitudes is \(\frac{1}{A+B}\), \(\frac{M}{L^2}\), \(\frac{1}{B}\), \(\frac{1}{A}\), so that \(\frac{BM}{L^2}\), \(\frac{AM}{L^2}\) will be both of them less than unity. This reduction being effected when the motion of the disk is known, that of the associated body is given.

Calling the two parameters \(\frac{BM}{L^2}\), \(\frac{AM}{L^2}\), \(q_2\), \(q_1\)\Fn{Calling \(A\), \(B\), \(C\) the original moments of inertia, it is important to notice that we have seen that no real distinction of motion arises from \(\frac{M}{L^2}\) lying between \(\frac{1}{A}\) and \(\frac{1}{B}\) on the one hand, or between \(\frac{1}{B}\) and \(\frac{1}{C}\) on the other; the so-called two kinds of polhods and Legendre's primary distinction of the problem into his cases (1) and (2) turn entirely upon this difference, but the two kinds of motion are convertible into one another (save as to the correction for the uniform displacement round the invariable line) by the theory of contra-relation. The real essential distinction of cases can only arise from particular values being assumed by \(q_1\), \(q_2\). \NPar The quantities \(0\), \(q_1\), \(q_2\), \(1\), \(q_1+q_2\) are written in natural ascending order. \NPar The two \emph{singular} cases are (A) when \(q_1=q_2\), which is the case of two equal moments, (B) when \(q_2=1\), which is Legendre's \emph{Troisième Cas, Cas très-remarquable}, Arts. 26, 27, corresponding to the instantaneous axis describing the so-called “separating polhod.” \NPar Besides these properly called singular cases, there are what may be termed special cases arising from sequences of two or three terms in the above quinary scale becoming approximately equal, or \emph{subequal}, in Mr De Morgan's language, which relation may be denoted by the ordinary sign of equivalence. \NPar Thus we shall have special cases when \[q_1\equiv 0,\text{ or }q_2\equiv q_1,\text{ or }1\equiv q_2,\text{ or }q_1+q_2\equiv 1,\] and double-special cases when \[q_2\equiv q_1\equiv 0,\quad 1\equiv q_2\equiv q_1,\quad q_1+q_2\equiv 1\equiv q_2.\] \NPar The last of these is of course tantamount to \(1\equiv q_2\) with \(q_1\equiv 0\). But even this table does not exhaust all the specially notable cases; for in the first of the double-special cases which corresponds to that of a body differing little from a sphere, we may again mark off as extra-double special the case where \(\frac{q_1}{q_2}\equiv 0\), and also that where \(\frac{q_1}{q_2}\equiv 1\). \NPar It does not fall in with the plan of this paper to investigate these several cases, but they are probably all of them deserving of particular examination.} respectively, an inspection \NFolio{S2}{598}of the system of equations (1, 2, 3, 4) at pp. \EdPage{\Pp{S2-588}{588}---\Pp{S2-590}{590}} will show that the angles \(\alpha\), \(\beta\), \(\gamma\), \(\xi\), \(\eta\), \(\zeta\), \(\omega\) are known, and may be registered in a table when \(\frac{M}{L}t\), \(q_1\), \(q_2\) are given, the time \(t\) being reckoned from some determinate epoch, which must be so fixed as to be identical for the disk and the associated body\Fn{We may express the motion in terms of the parameters \(q_1\), \(q_2\) as follows, writing \(x\), \(y\), \(z\) for \(\cos\alpha\), \(\cos\beta\), \(\cos\gamma\): \[\left.\begin{aligned} x^2+y^2+z^2 &= 1,\\ \frac{x^2}{q_1}+\frac{y^2}{q_2}+\frac{z^2}{q_1+q_2} &= 1, \end{aligned}\right\}\tag{1}\] \[\frac{dz}{dt}=L\left(\frac{1}{A}-\frac{1}{B}\right)xy=\frac{M}{L}\left(\frac{1}{q_1}-\frac{1}{q_2}\right)xy,\tag{2}\] \[d\zeta=L\frac{\frac{x^2}{A}+\frac{y^2}{B}}{1-z^2}dt=\frac{M}{L}\left(\frac{1-\frac{z^2}{q_1+q_2}}{1-z^2}\right)dt.\tag{3}\] Hence \[\frac{M}{L}dt=\frac{dz}{\surd(Z_1Z_2)},\] where \[\begin{aligned} Z_1 &= \left(1-\frac{1}{q_2}\right)+z^2\left(\frac{1}{q_2}-\frac{1}{q_1+q_2}\right),\\ Z_2 &= \left(1-\frac{1}{q_1}\right)+z^2\left(\frac{1}{q_1}-\frac{1}{q_1+q_2}\right), \end{aligned}\] and \[d\zeta=\frac{1}{q_1+q_2}\frac{dz}{\surd(Z_1Z_2)}+\left(1-\frac{1}{q_1+q_2}\right)\frac{dz}{(1-z^2)\surd(Z_1Z_2)}.\] The limiting values of \(z\) correspond to \(Z_1=0\), \(Z_2=0\), or, which is the same thing, to the values of \(z\) when \(y\) and \(x\) are successively made zero in the equation (1). \NPar It may be useful to the reader to be enabled to compare the above values of \(t\) and \(\zeta\) in terms of \(z\) with the equivalent determination of Legendre, \emph{Exerc. du Cal. Intég.} tome \textsc{ii}. p. 334, namely \[\begin{gathered} idt=\frac{d\psi}{\surd\{1-c^2(\sin\psi)^2\}},\\ d\phi=\frac{2\tan\mu}{1-m\sin\beta}.\left(\frac{n+1}{2}\frac{d\psi}{\surd\{1-c^2(\sin\psi)^2\}}-\frac{d\psi}{\{1+(\tan\mu)^2(\sin\psi)^2\}\surd\{1-c^2(\sin\psi)^2\}}\right); \end{gathered}\] for this purpose it will be necessary to bear in mind that Legendre's \(A\), \(B\), \(C\) are not the moments of inertia themselves, but the elements out of whose binary combinations they are formed, and that his middle magnitude is not \(B\) but \(A\); the reader will then find it necessary to trace the values of Legendre's \(i\), \(W\), \(\epsilon\), \(\psi\), \(\theta\), \(\beta\), \(m\), \(n\), \(\mu\), \(c\) by the formulæ and definitions given at pages 334, 319, 328, 315, 321, 322, 325, 319 \emph{bis}, 333, and possibly some other which has disappeared from my notes of the Exercises, tome \textsc{ii}.}. We may assume as such epoch indifferently the moment when the axis of the disk has its maximum, or when it has its minimum inclination to the invariable line, that is, when the quantity \((\cos\gamma)^2\) in the equations
\[\left.\begin{aligned} (\cos\alpha)^2+(\cos\beta)^2+(\cos\gamma)^2 &= 1,\\ \frac{(\cos\alpha)^2}{q_1}+\frac{(\cos\beta)^2}{q_2}+\frac{(\cos\gamma)^2}{q_1+q_2} &= 1, \end{aligned}\right\}\FnAgain \]
attains its maximum or minimum value; the equations being linear between \((\cos\alpha)^2\), \((\cos\beta)^2\), \((\cos\gamma)^2\), say between \(x\), \(y\), \(z\), the extreme values of \(z\) of course correspond to the zero values of \(x\) and \(y\) respectively.

\NFolio{S2}{599}In using such tables of treble entry, we may suppose the initial angular velocities about the principal axes to be given, from which and the known moments of inertia the quantities \(L\) and \(M\) may be calculated, and then by the direct or supplemental method of reduction the value of \(\lambda\) and of the two parameters \(q_1\), \(q_2\) in the equivalent disk, each less than unity, found. 1st. If the reduction is direct---from the given inclination of the axis of the disk to the invariable line---the time \(t_0\) from the epoch can be found by inspection, and then the entries corresponding to \(t+t_0\) will give the inclinations at the end of the time \(t\) of the principal axes to the invariable line, and the position of the node defined as the intersection of the invariable plane with the plane through the invariable line and the axis of the disk (which axis coincides with a known one of the two extreme axes of the given body), and also the total angular velocity; the corresponding position of the node and value of the total angular velocity of the original body are then known by simple arithmetical computations from the theorems above given, involving \(\lambda\) only for the first, and \(\lambda\), \(L\), \(M\) for the second. 2nd. If the reduction is contrary or supplemental, we have only to substitute the supplemental angles of inclination to the invariable line in determining \(t_0\), and proceed in all other respects as before, taking the supplements of the angles given in the tables in lieu of the angles themselves. In the special case of a body with two equal moments of inertia, were not the simplicity of the motion such as to render tabulation unnecessary, a distinct set of tables of double entry would of course be employed. It is, I think, conceivable that the supposed tables of treble entry might be of some practical value in \NFolio{S2}{600}studying by arithmetical or graphical methods the geological phenomenon of evagation of the pole of the earth regarded as a body of irregular form, and in other dynamical problems of a gyroscopical character where an exact determination of the effect of a given disturbing cause might be difficult or unattainable.

The fact that there are no essential differences in the motion of a rigid body of any form and started under any initial circumstances whatever, but such as depend upon the particular values of the two positive proper fractions \(q_1\), \(q_2\), enables us at once to see what are the special cases which alone can arise, and whether or no there is any real distinction to be made between the general cases of the theory. At first sight it would seem that four essential parameters enter into the question, the ratios of the initial values of the partial velocities \(\omega_1\), \(\omega_2\), \(\omega_3\), and the ratios of the constants \(A:B:C\), the principal moments of inertia; but one parameter is saved by the substitution of an indefinitely flattened disk for a solid, and another by the introduction of an intrinsic epoch from which the time is reckoned, and thus a table of treble instead of quintuple entry is competent to represent every possible variety of conditions.

The problem that has been treated of in the foregoing pages is one (and possibly the simplest) instance of a well-defined class of dynamical questions subject to a peculiar method of treatment, which consists in the postponement of the determination of the absolute displacement of the moving system until after its displacement relative to a fixed line has been previously determined. The three problems which may be said to form a natural (not merely a historically connected) group, and which offer the most important illustrations of the class in question, are those of the rotation of a free body, of the motion of a particle attracted to two fixed centres of force, and the problem of three bodies. In the first and third of these, the invariable line is a line perpendicular to the invariable plane, determinable by composition of the momenta of the several elements of the system at any instant of time. In the second the invariable line is the line joining the fixed centres; and the distances of the moving point from the two fixed centres or the angles which they make with the line of centres may be expressed by equations complete within themselves, and into which the position of the plane containing the moveable point and the fixed line does not enter. So again in the problem of three bodies, without having recourse to the methods of deformation employed by Jacobi, and those who have followed in his track in treating the question, it is obvious, \emph{à priori}, that one integral may be gained, in the sense of one less being required, by forming a system of equations from which the position of the intersection of the plane of the three bodies with the invariable plane is excluded, equivalent in effect to the so-called “elimination of the node” on Jacobi's method; in which, however, the node so called is not \NFolio{S2}{601}to be confounded with the intersection above named, but is the mutual intersection of two ideal instantaneous orbits with each other and the invariable plane.

In every ordinary dynamical problem, by a well-known simple contrivance, the \emph{time} element may be preliminarily thrown out of the differential equations of the motion; in the class of which the three noble and celebrated questions here referred to are the conspicuous types, a certain space element is capable of being similarly left out to the end; thus the number of linear differential equations required for the determination of the remaining elements is reduced by two, and if \emph{all} the integrals of this reduced system are capable of being found, then we know, \emph{à priori}, by the theory of the last multiplier, how to reduce to quadratures the values of the two outstanding elements. The process whereby the space coordinate referring to absolute position is, so to say, avoided in this class of dynamical questions, is not, or at least need not be considered as, one of elimination properly so called; elimination is the act of extruding a variable from a system of equations in which it has appeared; the process to be applied in the case before us is one not of extrusion, but of exclusion \emph{ab initio}, or as it may be rendered in a single word, of ab-limination.

I propose at an early moment to return to a consideration of the particular method of ab-limination above indicated as applicable to the problem of three bodies, in the study of which this memoir took its rise.

\UnitStart{94}{PAPER 94}{94. On the Motion of a Rigid Body Moving Freely About a Fixed Point}
\NFolio{S2}{602}\PaperTitle{On the Motion of a Rigid Body Moving Freely About a Fixed Point}
\SourceLine{\emph{Philosophical Proceedings of the Royal Society of London}, \textsc{xv}. (1866--1867), pp. 139--144. Cf. p. 577.}
\Head{(\emph{Abstract.})}
\textsc{The} nature of the present brief memoir will be best conveyed by my giving a succinct account of the principal results which it embodies, in the order in which they occur. The direct solution, in its present form, of the important problem of the motion of a rigid body acted on by no external forces, originating in the admirable labours of Euler, has received the last degree of finish and completeness of which it is susceptible from the powerful analysis of Jacobi; in one sense, therefore, it may be said that the discussion is closed and the question at an end. Notwithstanding this, in the mode of conceiving and representing the general character of the motion, there are certain circumstances which merit attention, and which may be expressed without reference to the formulæ in which the analytical solution is contained.

Poinsot's method of representing the motion by means of his so-called “central ellipsoid” has passed into the every-day language of geometers, and may be assumed to be familiar to all. The centre of this ellipsoid is supposed to be stationary at the point round which any given solid body is turning; its form is determined when the principal moments of inertia of that body are given, and it is supposed accurately to roll without sliding on a fixed plane whose position depends on the initial circumstances of the motion. The associated free body is conceived as being carried along by the ellipsoid, so that its path in space, its continuous succession of changes of position, is thereby completely represented; but no image is thus presented to the mind of the time in which the change of position is effected. I show how this defect in the representation may be remedied, and the time, like the law of displacement, reduced to observation by a slight modification of the apparatus of the central ellipsoid or representative nucleus, as it will \NFolio{S2}{603}for the moment be more convenient to call it. To steady the ideas, imagine the fixed invariable plane of contact with the nucleus to be horizontal and situated under it; now conceive a portion of its upper surface, say the upper half, to be pared away until it assumes the form of a semi-ellipsoid confocal to the original surface, and that an indefinitely rough plate always remaining horizontal, but capable of turning in its own plane round a vertical axis, which, if produced, would pass through the centre of the ellipsoid, is placed in contact with this upper portion; as the nucleus is made to roll with the under part of its surface upon the fixed plane below, the friction between the upper surface and the plate will cause the latter to rotate round its axis, for the nucleus will not only roll upon the plate above, but at the same time have a swinging motion round the vertical, which will be communicated to the plate. I prove, by an easy application of the theory of confocal ellipsoids, that the time of the free body passing from one position to another will be in a constant ratio to this motion of rotation, which may be measured off upon an absolutely fixed dial face immediately over the rotating-plate; and furthermore I show that the relation between the angular divisions of this dial and the time depends only upon the spinning force which may be supposed to set the free body originally in motion, so that it will hold the same, at whatever distance, by a preliminary adjustment, the rotating-plate may be supposed to be set from the fixed horizontal plane.

Thus, then, we may realize a complete \emph{kinematical} image of all the circumstances of the motion of a free rotating body, and reduce to a purely mechanical measurement the determination of an element hitherto unrepresented, but in reality the most important of all, namely, the \emph{time.}

I then proceed to point out a very singular and hitherto unnoticed \emph{dynamical} relation between the free rotating body and the ellipsoidal top, as I shall now prefer to call Poinsot's central ellipsoid, because I imagine it set spinning like a top upon the invariable plane in contact with it and left to roll of its own accord, the friction between it and the plane being supposed adequate to prevent all sliding. I start with supposing that the density of the top follows any law whatever, and call its principal moments of inertia \(A\), \(B\), \(C\), its semi-axes \(a\), \(b\), \(c\), the relations between these six quantities being left arbitrary.

It is easy to establish that, if a rotating body be acted on by any forces which always meet the axis about which it is at any instant turning, the \emph{vis viva} will remain unaffected by their action; this will be the case in the present instance with the pressure and friction of the invariable plane, the only forces concerned, as we may either leave gravity out of account altogether or suppose the centre of gravity of the top to be at the centre of the ellipsoid, which will come to the same thing. By aid of this principle, conjoined with the two conditions to which the angular velocities of the \NFolio{S2}{604}associated free body are known to be subject, it is easy to infer that the velocities of this body and its representative top will, throughout the motion, remain in a constant ratio, or, if we please, equal to one another, provided that
\[A:B:C::\frac{1}{a^2}+\frac{\lambda}{a^4}:\frac{1}{b^2}+\frac{\lambda}{b^4}:\frac{1}{c^2}+\frac{\lambda}{c^4},\]
where \(\lambda\) is an arbitrary constant. If, now, we revert to the natural supposition of the top being of uniform density, it is well known that
\[A:B:C::b^2+c^2:c^2+a^2:a^2+b^2,\]
and these ratios may be identified with those above (although this would not at the first blush be supposed to be the case) by giving a suitable value to the arbitrary constant \(\lambda\).

Thus, then, Poinsot's central ellipsoid supposed of uniform density and set spinning upon a roughened invariable plane will represent the motion of a free rotating solid, not in space only but also in time; the body and the top may be conceived as continually moving round the same axis and at the same rate at each moment of time\Fn{Accordingly, if we conceive any body as lying wholly in the interior of the ellipsoidal top, which is its kinematical exponent, such body will move precisely as if it were free, and consequently its density may be uniformly increased or diminished in any ratio, or it may be entirely removed without affecting the law of the motion of the surrounding crust in relation to space or time.}.

The problem of the top is completed in the memoir by applying the general Eulerian equations to determine the friction and pressure, a process which involves some rather onerous but successfully executed algebraical calculations.

I next proceed to account analytically for the kinematical theory established at the outset of the memoir, and in doing so am necessarily led to give greater completeness to it, and at the same time an extension to the existing theory of confocal surfaces of the second order, by introducing the complementary notion of surfaces that I call contrafocal to one another: confocal ellipsoids are those the differences between the squares of whose corresponding principal axes are all three the same; contrafocal ellipsoids I define to be those the sums of the squares of whose corresponding axes are the same. Any two bodies whose central ellipsoids are either confocal or contrafocal I term related---correlated in the one case, contrarelated in the other, and I show that the kinematical construction in question is only another rendering of the first of the propositions herein subjoined concerning bodies so related.

1st. If two correlated bodies be placed with their principal axes respectively parallel and be set spinning by the same impulsive couple, they \NFolio{S2}{605}will move so that the corresponding axes of the one and the other body will continue always equally inclined to the axis of the couple, and their original parallelism at any instant may be restored by turning one of the bodies about this last-named axis through an angle proportional to the time elapsed since the commencement of the motion. Virtually, this amounts to saying that the difference between the displacements of two correlated bodies subject to the same initial impulse is equivalent to a simple uniform motion about the invariable line.

2nd. So, in like manner, if the bodies be contrarelated, the \emph{sum} of their displacements is equivalent to a simple uniform motion about such line.

3rd. In either case alike, the difference between the squared angular velocities of the related bodies is constant throughout the motion.

From these propositions it follows that for all practical intents and purposes the motion of any body is sufficiently represented by the motion of any other one correlated or contrarelated to it. To a spectator on the invariable plane the apparent motion of one rotating body may be made identical with that of any other \emph{related} one by merely making the plane on which he stands turn uniformly round a perpendicular axis. It becomes natural, then, to ascertain whether there is not always some one or more simplest form or forms which may be selected out of the whole couple of infinite series of related bodies, which may conveniently be adopted as the \emph{exemplar} or type of all the rest. Obviously, the best suited for such purpose will be a body reduced to only two dimensions, in other words an indefinitely flattened disk, provided that it be possible in all cases to find a disk correlated or contrarelated to any given solid\Fn{The peculiar feature in the absolute motion of a disk is, that whilst it is turning in its own plane with a variable velocity, the rate at which it turns about itself is constant, as will at once become evident from eliminating \(r\) between the two equations \[\begin{gathered} Ap^2+Bq^2+(A+B)r^2=M,\\ A^2p^2+B^2q^2+(A+B)^2r^2=L^2. \end{gathered}\]}.

The algebraical investigation for ascertaining the existence of such disk is the same whichever species of relation is made the subject of inquiry, and leads to the construction of three quadratic equations corresponding to the respective suppositions of the original body becoming indefinitely flattened in the direction of each of its three principal axes in turn; so that for a moment it might be supposed that the number of disks fulfilling the required condition could, according to circumstances, be zero, two, four, or six. But on closer examination, and bearing in mind that negative equally with imaginary moments of inertia are inadmissible, it turns out that there are always two such disks, and no more (except in the case of two of the moments of inertia being equal when the solution becomes unique). Of these two disks, one will be correlated and the other contrarelated to the given \NFolio{S2}{606}body, and they will be respectively perpendicular to the axes of greatest and least moments of inertia. We have thus the choice between two methods of reduction to the type form, and this choice is not a matter of unimportance (in nature nothing exists in vain); for by means thereof the motion of any given body subject to any initial conditions can be made to depend upon either at will of the two comprehensive cases (Legendre's 1st and 3rd) to which the motion of a free rotating body is usually referred, so that the distinction between these two cases (corresponding to the two species of Polhodes on either side of the “Dividing Polhode,” according to Poinsot's method of exposition) is virtually abrogated.

From the preceding theory, it follows (as also may be made to appear alike from an attentive synoptic view of the commonly received analytical formulæ as from Poinsot's theory of the associated “sliding and rolling cone”) that in the problem of the motion of a free body, of whatever form and subject to whatever initial conditions one pleases, there enter but two arbitrary parameters. Calling \(A\), \(B\), \(A+B\) the three moments of inertia of one or the other equivalent disks, \(L\) the magnitude of the impulsive couple, \(M\) the \emph{vis viva}, these two parameters (say \(p\), \(q\)) will be \(\frac{AM}{L^2}\), \(\frac{BM}{L^2}\); if to them we add a quantity \(\frac{Mt}{L}\), say \(\tau\) (where \(t\) is the time reckoned, as it may be, from an \emph{intrinsic} epoch as explained in the memoir), all other elements of the motion, as the total or partial velocities and the angles, whatever they may be, selected to determine the position of the rotating body become known functions of these three quantities, \(p\), \(q\), \(\tau\), and may be reduced to tables of triple entry, or be graphically represented by a few charts of curves; and it should be noticed that \(p\), the smaller of the two parameters \(p\), \(q\), will be always necessarily included between 0 and 1, and that the other parameter \(q\) may, by a due choice of the species of reduction adopted, be \emph{forcibly retained} within the same limits. The five quantities \(0\), \(p\), \(q\), \(1\), \(p+q\) will then form an ascending series of magnitudes subject only to the liability of the middle term \(q\) to become equal to 1 on the one hand, or to \(p\) on the other: \(q\) becoming unity corresponds to the case of the so-called “Dividing Polhode,” Legendre's 2nd case (“\emph{cas très-remarquable}”); and \(q\) becoming equal to \(p\) is of course the case of the body itself, or its “central ellipsoid,” becoming a figure of revolution, in which case the motion is practically the same as that of a uniform circular plate.

Besides these two exceptional cases, the only singular cases properly so called, the quinary scale of magnitudes just exhibited serves to indicate all the more remarkable cases (requiring or inviting particular methods of treatment) which can present themselves in the theory. These may be distinguished into special cases, which arise from any two consecutive terms \NFolio{S2}{607}becoming (to use Prof. De Morgan's expressive term) subequal, that is, differing from one another by a quantity whose square may be neglected, and double special cases, which arise when any three consecutive terms become subequal; all of which, together with peculiar subcases appertaining to the double special class, perhaps deserve more thorough examination than may have been hitherto accorded to them. I conclude the memoir with pointing out the place which this problem of Rotation appears to me to occupy in dynamical theory, as belonging to a natural and perfectly well defined group of questions, of which the motion of a body attracted to two fixed centres and the renowned problem of three bodies acted on by their mutual attractions are conspicuous instances. This group is characterised by the feature that, as regards them, equations of motion admit of being constructed, from which not only the element of time, as in ordinary mechanical problems, but also an element of absolute space is shut out; supposing the equations thus reduced by two in the number of the variables to have been integrated, Jacobi's theory of the last multiplier serves to reduce both the excluded elements to quadratures and thus to complete the solution. I notice that whilst the time may fairly be said to be eliminated, the space element may be more properly said to undergo the negative process, if it may be so called, of ab-limination; it is not introduced into and then expelled from, but prevented from ever making its appearance at all in the resolving system of differential equations. It is from the study of one of these allied but more difficult questions that the present memoir has taken its rise as a collateral inquiry and elucidatory digression.

\UnitStart{95}{PAPER 95}{95. On the Multiplication of Partial Differential Operators}
\NFolio{S2}{608}\PaperTitle{On the Multiplication of Partial Differential Operators}
\SourceLine{\emph{Philosophical Magazine}, \textsc{xxxiii}. (1867), pp. 48--55.}
\textsc{In} the last Number of the \emph{Magazine} I explained the sense in which I employ the term operator as distinguished from an operant, the distinction being somewhat analogous to the grammatical one between a verb and a noun; for as a combination of the predicate and copula gives rise to a verb which has independent laws of inflexion and regimen, so an operator is a new species of quantity which, springing from the union of an operant and the symbol of operation, becomes amenable to its own proper laws of functional action and subjection\Fn{Thus an operator forms a new \emph{part of speech} in algebra. It may be well to notice in this place, in order to prevent error arising hereafter, that the process of energization must in general be indicated, not by the mere apposition of an asterisk, but of brackets and asterisk. Thus, although \(P\) turned into an operator may be correctly designated by \(P\ast\), \(P\ast P\) similarly energized will be represented by \([P\ast P]\ast\), and not by \(P\ast P\ast\). \NPar Conversely, denergization will consist in the abstraction of an asterisk and brackets, and not of the former merely. Thus \(P\ast P\ast\) denergized is not \(P\ast P\) but \(P^2+P\ast P\), because \(P\ast P\ast\) is \([P^2+P\ast P]\ast\); whereas \(P\ast P\ast\) \emph{divided by} \(\ast\), a term employed in the sequel in a footnote, is simply \(P\ast P\), so that star division, or destellation as it may be termed, is not to be confounded with denergization.}. I found it convenient also to refer to an operator as an \emph{energized operant}\Fn{Or I might have used the word \emph{vitalized} to convey the same idea,---the operator being the operant endued with power of action, but none the less for that capable of being acted upon, calling to mind the relation between dead and living matter. So denergization might be termed \emph{amortization}, a word which exists in the language.}. At the outset of the paper a proposition was stated inadvertently, regarding any energized function of a set of variables and their corresponding elementary operators, in too general terms. Such function remaining unrestricted in regard to the principal letters \(x\), \(y\), \(z\), \(\ldots\) should have been limited to be a \emph{linear} quantic in regard to the elementary operators \(\delta_x\), \(\delta_y\), \(\delta_z\), \(\ldots\). If \(\phi\) be any such function, the proposition in question, thanks to the happy introduction of the star symbol, may without any auxiliary definition of the derivatives \(\phi_2\), \(\phi_3\), \(\ldots\) employed in the preceding paper, be stated as follows, with perfect freedom from any shade of ambiguity,
\[e^{t\phi\ast}=[e^{(e^{t\phi\ast}-1)\phi}]\ast,\] \NFolio{S2}{609}which theorem (\(t\) being an arbitrary parameter) contains the general rule for expanding \((\phi\ast)^n\) in terms of the quantities
\[[\phi\ast\phi]\ast;\quad [\phi\ast\phi\ast\phi]\ast;\quad [\phi\ast\phi\ast\phi\ast\phi]\ast,\text{ \&c.}\FnM{en249}\]\FnT{en249}{Thus, for example, when \[\phi=a\delta_b+2b\delta_c+3c\delta_d+\ldots,\] the theorem in the text easily enables us to see that \[e^{(e^{x\phi\ast}-1)\phi}\ast F(a, b, c, d, \ldots)=F(a, b+ax, c+2bx+ax^2, d+3cx+3bx^2+ax^3, \ldots),\] which, as remarked by Mr G. De Morgan and others at the Mathematical Society, may be regarded as a transformation and generalization of the fundamental law of development in Arbogast's theory, sometimes called by the name of Arbogast's first or unreduced method. The identification with the method in question merely requires the supposition that \(F(a,\penalty300  b,\penalty300  c,\penalty300  d,\penalty300  \ldots)\) should become a function exclusively of a single one of the letters within the parentheses; but of course we must write the left-hand side of the equation under the unreduced form \[e^{x\phi\ast}F(a, b, c, d\ldots).\] \NPar The proof, as noticed by my distinguished mathematical friend Mr Samuel Roberts, of the generalized theorem is virtually implied in the method by which I established long ago the partial differential equations of the invariants to any system of forms; that is, it follows from the observation that the effect upon \(F\) of altering \(x\) into \(x+\delta x\) leaving \(a\), \(b\), \(c\), \(\ldots\) unaltered is the same as the effect of leaving \(x\) unaltered and altering \(b\), \(c\), \(d\), \(\ldots\) into \[b+a\delta x,\quad c+2b\delta x,\quad d+3c\delta x,\ldots.\] Consequently \[\frac{\delta F}{\delta x}=\phi\ast F,\quad \frac{\delta^2F}{\delta x^2}=(\phi\ast)^2F,\ldots,\] and therefore, by Maclaurin's theorem, \[F(a, b+ax, c+2bx+ax^2, \ldots)=e^{x\phi\ast}F(a, b, c, \ldots).\] \NPar In memory of the author who appears to have been the first to employ the form which I have called a Protractant, it may hereafter with propriety be termed also an Arbogastiant. \NPar The equivalence of \(e^{x\phi\ast}\) with \([e^{(e^{x\phi\ast}-1)\phi}]\ast\), when \(\phi\) represents an Arbogastiant, or rather a form slightly more general, had been previously stated, but in a much less commodious manner, by Professor Cayley in a memoir contained in \emph{Crelle's Journal}, Vol. \textsc{xlvii}. p. 110. An inspection of this memoir will satisfy the reader how inarticulate was the language of algebra at the not remote epoch when Mr Cayley's paper was written, and how, for want of a distinctive abstract symbol of operativeness, she strove like one lame of speech and tongue-tied, to give intelligible expression to her ideas. \NPar With the \emph{star} sign the restraining ligament has been cut, and henceforth algebra, as far as yet developed, may revel in unbounded freedom of utterance. The rise of this star above the mathematical horizon marks one of the epochs of algebra. It is worth remarking how already it is beginning in its turn to assume the attributes of quantity (\emph{vide} the concluding footnote of this paper, where it is used as a divisor); so that apparently it is destined to run the same course as Newton's fluxional symbol, which is, and of fatal necessity must have been, superseded by the lettered symbols of Leibnitz, which have now long ago, to all intents and purposes, become converted into a new species of algebraical quantity. As soon as it becomes necessary (as will probably before long be the case) to express the specific relation of the star to something which limits and discriminates its mode of application, it must in its turn develope into a third species of symbolical quantity; and so there may be in store for the future of algebra an endless procession of more and more abstract symbols of operation, each successively developing into a more and more subtle species of quantity, suggesting the analogy of successive stages of so-called imponderability in the material world. \NPar \emph{A propos} of Arbogastiants, it is worthy of a passing notice that if \(I\) be any invariant to the form \((a,\penalty300  b,\penalty300  c,\penalty300  \ldots h,\penalty300  k)\), and we write \(A\) for the Arbogastiant \((l\delta_k+2k\delta_h+\ldots)\), then \(\frac{(A\ast)^n}{\Pi n}\) expresses the effect of the substitution \(\begin{bmatrix} b,\penalty300  & c,\penalty300  & \ldots & k,\penalty300  & l\\ a,\penalty300  & b,\penalty300  & \ldots & h,\penalty300  & k \end{bmatrix}\) performed upon \(I\). This theorem is an easy consequence of the conjunction of the three circumstances, (1) that if \(I_{x,y}\) is what \(I\) becomes when for \(a\), \(b\), \(c\), \(\ldots\) \(k\) we substitute respectively \(ax+by\), \(bx+cy\), \(\ldots\) \(kx+ly\), \(I_{x,y}\) will be a covariant to the form \((a,\penalty300  b,\penalty300  c,\penalty300  \ldots h,\penalty300  k,\penalty300  l)\), and that consequently the last coefficient in \(I_{x,y}\) will be \(\frac{(A\ast)^n}{\Pi n}I\); (2) that this coefficient must bear the same relation to \(l\), \(k\), \(\ldots\) \(c\), \(b\) as the first does to \(a\), \(b\), \(c\), \(\ldots\) \(k\); and (3) that an invariant to the form \((l,\penalty300  k,\penalty300  \ldots c,\penalty300  b)\) is identical with the same invariant to the form \((b,\penalty300  c,\penalty300  \ldots k,\penalty300  l)\). \NPar I think I have been informed that Leibnitz was the first to employ the method of the so-called separation of symbols: in his tract on the ‘Calculus of Differences,’ the poet sage of Collingwood contributed powerfully to its further development; if he should chance to cast his eyes over these pages he will, I fear, stand aghast at the Frankenstein he has thus (it may be unwittingly) played no unimportant part in bringing into existence; or, rather, I should fear, did not all the world know his perfect candour and unstinted sympathy with every form of manifestation of human intelligence.}

\NFolio{S2}{610}In like manner, the statement concerning the commutable operators \(\phi\ast\) and \(\psi\ast\), made in a footnote, should have been limited to the case where those two operants, \(\phi\), \(\psi\), are each of them linear quantics in regard to \(\delta_x\), \(\delta_y\), \(\delta_z\), \(\ldots\). The proposition advanced guardedly in the Postscript concerning any lineo-linear functions of \(x\), \(y\), \(z\), \(\ldots\) \(\delta_x\), \(\delta_y\), \(\delta_z\), \(\ldots\) (“there can be little or no doubt, \&c.”) I now also wish to be understood as affirming absolutely. I proceed to give a universal theorem for the multiplication of any number of operators, energized functions of \(x\), \(y\), \(z\), \(\ldots\); \(\delta_x\), \(\delta_y\), \(\delta_z\), \(\ldots\), freed from all restriction as to linearity of form in respect to the latter set.

The method by which I arrived at this very general theorem was in substance identical with that embodied in the demonstration spontaneously furnished me by my ever ready correspondent Professor Cayley; and as I cannot improve upon his statement, it would be a waste of time to substitute my own words for his. Accordingly, after enunciating the theorem, I shall give the proof of it in the very words of our unrivalled Cambridge Professor, from which it will be seen that in essence this theorem consists in applying the symbolical form of Taylor's theorem to the expansion which, in itself symbolical, contains the generalization of Leibnitz's theorem, thus giving rise to a \emph{symbolism of the second order}, a phenomenon which, it is believed, here for the first time makes its appearance in analysis.

Let \(\phi_1\), \(\phi_2\), \(\phi_3\), \(\ldots\) \(\phi_r\) be any functions of \(x\), \(y\), \(z\), \(\ldots\); \(\delta_x\), \(\delta_y\), \(\delta_z\ldots\), capable of being developed in a series of integer powers of the latter set of variables, where it is of course understood that
\[\delta_x=\frac{d}{dx},\quad \delta_y=\frac{d}{dy},\quad \delta_z=\frac{d}{dz},\ldots;\]
in like manner let
\[\delta'_x=\frac{d}{d\delta_x},\quad \delta'_y=\frac{d}{d\delta_y},\quad \delta'_z=\frac{d}{d\delta_z},\ldots,\] \NFolio{S2}{611}so that in fact \(\delta'_x\), \(\delta'_y\), \(\delta'_z\), \(\ldots\) are abbreviated expressions for \(\delta_{\delta_x}\), \(\delta_{\delta_y}\), \(\delta_{\delta_z}\), \(\ldots\) or, if we please so to say, for
\[\frac{d}{d\frac{d}{dx}},\quad \frac{d}{d\frac{d}{dy}},\quad \frac{d}{d\frac{d}{dz}}.\]

Let \(\delta_{x,i}\), \(\delta'_{x,i}\) signify the operants \(\delta_x\), \(\delta'_x\) \emph{restricted} to operate exclusively on \(\phi_i\); finally, let
\[\Delta_{i,j}=\delta'_{x,i}.\delta_{x,j}+\delta'_{y,i}.\delta_{y,j}+\delta'_{z,i}.\delta_{z,j}+\ldots;\]
then giving to \(i\), \(j\) all possible values subject to the inequalities \(i<j\), \(j<n+1\), the following equation is true,
\[\phi_1\ast\phi_2\ast\phi_3\ast\ldots\phi_n\ast=[e^{\Sigma\Delta_{ij}}\phi_1\phi_2\phi_3\ldots\phi_n]\ast.\]

What follows within inverted commas is from Mr Cayley's pen.

“Write
\[\begin{gathered} \xi=\delta_x,\quad \eta=\delta_y,\\ A=(x, y)^a(\xi, \eta)^{\alpha}, \end{gathered}\]
namely, \(A\), any function of degrees \(a\), \(\alpha\); and so
\[B=(x, y)^b(\xi, \eta)^{\beta},\text{ \&c.},\]
and
\[A_{12}=(x_1, y_1)^a(\xi_2, \eta_2)^{\alpha},\text{ \&c.},\]
but all suffixes are to be ultimately rejected. Then
\[\begin{aligned} B\ast A\ast &= (x_2, y_2)^b(\xi+\xi_1, \eta+\eta_1)^{\beta}(x_1, y_1)^a(\xi, \eta)^{\alpha}\ast\\ &= e^{\xi\delta_{\xi_1}+\eta\delta_{\eta_1}}(x_2, y_2)^b(\xi_1, \eta_1)^{\beta}(x_1, y_1)^a(\xi, \eta)^{\alpha}\ast\\ &= e^{\Delta_{01}}B_{21}A_{10}\ast\text{ if }\Delta_{01}=\xi\delta\xi_1+\eta\delta\eta_1\Sic{548}. \end{aligned}\]
Similarly,
\[\begin{aligned} C\ast B\ast A\ast &= (x_3, y_3)^c(\xi+\xi_1+\xi_2, \eta+\eta_1+\eta_2)^{\gamma}(x_2, y_2)^b(\xi+\xi_1, \eta+\eta_1)^{\beta}\\ &\quad (x_1, y_1)^a(\xi, \eta)^{\alpha}\ast\\ &= e^{(\xi_1+\xi)\delta_{\xi_2}+(\eta+\eta_1)\delta_{\eta_2}}(x_3, y_3)^c(\xi_2, \eta_2)^{\gamma}\ldots\\ &= e^{\Delta_{12}+\Delta_{02}}C_{32}e^{\Delta_{01}}B_{21}A_{10}\ast\\ &= e^{\Delta_{12}+\Delta_{02}+\Delta_{01}}C_{32}B_{21}A_{10}\Sic{549},\text{ and so on.} \end{aligned}\]
This seems the easiest proof of your general theorem.”

The reader of sufficient intelligence to understand the theorem itself will have no difficulty in supplying the few missing links between my statement and the above demonstration of it. I will content myself with appending a single example to illustrate its meaning and mode of application.

Let \(P\) be any \emph{lineo-linear} function of \(x\), \(y\), \(z\), \(\ldots\); \(\delta_x\), \(\delta_y\), \(\delta_z\), \(\ldots\); and in general let
\[(P\ast)^{n-1}P=P_n.\]
Let it be proposed to expand
\[P^i\ast P^j\ast.\] \NFolio{S2}{612}Here, calling
\[\begin{gathered} P^i=\phi_1,\quad P^j=\phi_2,\\ \Delta_{1,2}=\delta'_{x,1}\delta_{x,2}+\delta'_{y,1}\delta_{y,2}+\ldots, \end{gathered}\]
it is easily seen\Fn{Thus, for example, to fix the ideas, observe that \[\Sigma(\delta'_{x,1}.\delta_{x,2})(ax\delta_y+by\delta_z)(cy\delta_z+dz\delta_t)=ax.c\delta_z+by.d\delta_t=(ax\delta_y+by\delta_z)\ast(cy\delta_z+dz\delta_t).\] \NPar So again, \[\begin{aligned} (\delta'_{y,1}.\delta_{y,2})^2(x\delta_y)^i(y\delta_z)^j &= i(i-1).j(j-1).(x\delta_y)^{i-2}(y\delta_z)^{j-2}.x^2(\delta_z)^2\\ &= i(i-1).j(j-1)(x\delta_y)^{i-2}(y\delta_z)^{j-2}(x\delta_y\ast y\delta_z)^2. \end{aligned}\]} that
\[\begin{aligned} \Delta_{1,2}(\phi_1\phi_2) &= i.jP^{i-1}.P^{j-1}.P\ast P\\ &= ijP^{i+j-2}.P_2,\\ (\Delta_{1,2})^2(\phi_1\phi_2) &= i(i-1)P^{i-2}.j(j-1)P^{j-2}.P_2^2,\\ \hdotsfor{2} \end{aligned}\]
Hence
\[P^i\ast P^j\ast=P^{i+j}\ast+ijP^{i+j-2}.P_2\ast+\frac{ij(i-1)(j-1)}{1.2}P^{i+j-4}.P_2^2\ast+\text{\&c.},\]
agreeably to the theorem given for protractors, and stated subsequently to hold good for pertractors in the previous paper, \(P_2\) here denoting what was called \(2P_2\) in the passages referred to.

This theorem, it should be observed, remains true when \(P\), remaining a linear quantic in \(\delta_x\), \(\delta_y\), \(\delta_z\), \(\ldots\) is any function whatever of \(x\), \(y\), \(z\).

Let us agree to employ \((i)\), \((j)\) as \emph{umbræ}, such that \((i)^n\), \((j)^n\) shall denote the factorial \emph{quantities}
\[i(i-1)\ldots(i-n+1);\quad j(j-1)\ldots(j-n+1)\]
for all values of \(n\); then we may express the above theorem under the subjoined condensed form, which will be useful for the better understanding of the sequel,
\[P^i\ast P^j\ast=[e^{\frac{(i)(j)P\ast P}{P^2}}.P^{i+j}]\ast.\]

Suppose now that we wish to obtain the product of three factors,
\[(P\ast)^i,\quad (P\ast)^j,\quad (P\ast)^k.\]
Call \(e^{\Delta_{1,2}+\Delta_{1,3}+\Delta_{2,3}}\), for the sake of brevity, \(E\). The first term in the expansion of \(E\) is unity. The second is \(\Delta_{1,2}+\Delta_{1,3}+\Delta_{2,3}\), which, applied to \(P^i.P^j.P^k\), gives
\[\{ij+ik+jk\}P^{i+j+k-2}.(P\ast P).\]
The third term is
\[\frac{1}{2}(\Delta^2_{1,2}+\Delta^2_{1,3}+\Delta^2_{2,3}+2\Delta_{1,2}.\Delta_{1,3}+2\Delta_{1,3}.\Delta_{2,3}+2\Delta_{1,2}.\Delta_{2,3});\]
the effect of the application of the first three quantities within the above parentheses is to introduce terms whose sum is
\[\frac{1}{2}\{(i^2-i)(j^2-j)+(i^2-i)(k^2-k)+(j^2-j)(k^2-k)\}P^{i+j+k-4}(P\ast P)^2;\] \NFolio{S2}{613}the effect of the fourth and fifth quantities is to introduce terms whose sum is
\[\{(i^2 - i)jk + ij(k^2 - k)\} P^{i+j+k-4} . (P \ast P)^2;\]
and the effect of the sixth term is to introduce the terms
\[ik(j^2 - j)P^{i+j+k-4}(P\ast)^2\Sic{550} + ijk . P^{i+j+k-3} . P \ast P \ast P;\]
giving altogether for the complete sum
\[[\frac{1}{2}\{(i)(j) + (i)(k) + (j)(k)\}^2 P^{i+j+k-4} P_2^2 + ijk P^{i+j+k-3} . P_3 + \ldots]\ast.\]
And in general the effect of the term \((\Delta_{1,2} + \Delta_{2,3} + \Delta_{1,3})^r\) in the expansion of \(E\) will be to introduce terms containing all the quantities of the form
\[\frac{(P \ast P)^{\beta}}{P^{2\beta}} . \frac{(P \ast P \ast P)^{\gamma}}{P^{3\gamma}} . P^{i+j+k}\]
that can be got consistent with the satisfaction of the equation in integers \(2\beta + 3\gamma = r\). The upshot of the calculation is that
\[P^i \ast P^j \ast P^k \ast = \{e^{\Sigma \left\{\frac{(i)(j) P \ast P}{P^2} + \frac{(i)(j)(k) P \ast P \ast P}{P^3}\right\}} P^{i+j+k}\} \ast;\]
where it is of course to be understood that \((i)\), \((j)\), \((k)\) are mere \emph{umbræ}, subject to the law above stated for conversion of their powers into factorials of actual quantities.

The law for any number of factors is now obvious, and may be extended to the case where the factors are powers, not of one single operant \(P\), but of different operants \(P\), \(Q\), \(R\), \(S\), \emph{subject to the sole condition of their being linear quantics in regard of \(\delta_x\), \(\delta_y\), \(\delta_z\), \(\ldots\)}; and it will be found that\Fn{Thus, for the particular case when \(P = Q = R \ldots\), we have \[P^{i_1} \ast P^{i_2} \ast P^{i_3} \ldots P^{i_{\omega}} \ast = \{(e^{\frac{\Omega}{P\ast} P}\Sic{551}) P^{\Sigma i}\}\ast,\] where \[\Omega = \{P + (i_1) P\ast\}\{P + (i_2) P\ast\} \ldots \{P + (i_{\omega}) P\ast\} - P^{\omega} - \Sigma i P^{\omega-1} . P\ast.\] \NPar Observe that if we convene to understand by \[\frac{A\ast}{L} . \frac{B\ast}{M} \cdots \frac{C}{N} \div \ast,\] the expression \[\frac{A \ast B \ast \ldots \ast C}{LM \ldots N},\] then if we write \[\frac{(i) P\ast}{P} = p; \quad \frac{(j) Q\ast}{Q} = q; \ldots\] the above theorem takes the form \[P^i \ast Q^j \ast R^k \ast \ldots = [e^{\Sigma \frac{pq + pqr + \ldots}{\ast}} P^i . Q^j . R^k \ldots]\ast.\] \NPar Now suppose \[\begin{aligned} \phi &= P_{\alpha}^{i} . P_{\beta}^{i'} . P_{\gamma}^{i''} \ldots, \\ \psi &= Q^j . Q^{j'}\Sic{552} \ldots, \\ \vartheta &= R_{\alpha}^{k} \ldots \\ \hdotsfor{2} \\ \hdotsfor{2} \end{aligned}\] and write \[\begin{aligned} s_1 &= \frac{(i) P_{\alpha}\ast}{P_{\alpha}} + \frac{(i') P_{\beta}\ast}{P_{\beta}} + \ldots \\ s_2 &= \frac{(j) Q_{\alpha}\ast}{Q_{\alpha}} + \frac{(j') Q_{\beta}\ast}{Q_{\beta}} + \ldots \\ \hdotsfor{2} \end{aligned}\] then I think there can be little doubt, or, at all events, there is a strong presumption that the following ultra-general theorem holds good:--- \[\phi \ast \psi \ast \vartheta \ast = [e^{\Sigma \frac{s_1 s_2 + s_1 s_2 s_3 + \ldots}{\ast}} . \phi \psi \vartheta \ldots]\ast.\] \NPar If we suppose all the \(P\)'s \emph{inter se}, all the \(Q\)'s \emph{inter se}, \&c. to coincide, the above expansion is certainly true, as may be inferred from the expansion proved in the text, conjoined with the known theorem in factorials, that \(\{(i) + (j) + \ldots\}^n\) is identical with what \((i + j + \ldots)^n\) becomes when, in the development of the latter expression for any power of any element, we substitute the corresponding factorial product, that is, when in it for \(i^q\), \(j^q\), \(\ldots\) we substitute \((i)^q\), \((j)^q \ldots\). \NPar Even if on examination the above equation should turn out not to be exact, the mere statement of it will be useful in indicating the kind of expression that is applicable. According to the conservative maxim that my universally lamented friend the late Mr Buckle used to be fond of citing, in science even a wrong rule is preferable to anarchy and confusion.}
\[\begin{aligned} & P^i \ast Q^j \ast R^k \ast S^l \ast \ldots \\ & \quad = \{e^{\Sigma \left(\frac{(i) P \ast (j) Q}{PQ} + \frac{(i) P \ast (j) Q \ast (k) R}{PQR} + \frac{(i) P \ast (j) Q \ast (k) R \ast (l) S}{PQRS} \ldots\right)} . P^i Q^j R^k S^l \ldots\} \ast, \end{aligned}\] \NFolio{S2}{614}where in the summation which gives the exponent of \(e\), it is to be understood that the natural order of \(P\), \(Q\), \(R\), \(S\) in the numerators is to be maintained.

The formula from which this result has been thus simply derived is of that fundamental character which entitles it to be regarded as a master theorem, that is, rather as a method than an ordinary formula. As already observed, it essentially consists in the union of two known theorems; but these combined and, as it were, duly adjusted and focussed, constitute together an instrument of research as unlike either of its separate elements as a telescope differs in its powers and functions from the pair of lenses out of which it has been formed. And truly the formula in question has a telescopic power in the sense of bringing the remote results of calculation close up to the mental vision.

The very first application made of this instrument, directed to the algebraical firmament, has been rewarded by the discovery of the beautifully simple and general expansion given in the text above---a result in beauty and the feeling of wonder it awakens fairly to be paralleled with the spectacle which gladdened the eyes of Galileo when for the first time he pointed \emph{his} telescope to the skies.

\UnitStart{96}{PAPER 96}{96. Thoughts on Inverse Orthogonal Matrices, Simultaneous Sign-Successions, and Tessellated Pavements in Two or More Colours, with Applications to Newton's Rule, Ornamental Tile-Work, and the Theory of Numbers}
\NFolio{S2}{615}\PaperTitle{Thoughts on Inverse Orthogonal Matrices, Simultaneous Sign-Successions, and Tessellated Pavements in Two or More Colours, with Applications to Newton's Rule, Ornamental Tile-Work, and the Theory of Numbers}
\SourceLine{\emph{Philosophical Magazine}, \textsc{xxxiv}. (1867), pp. 461--475.}
\Head{\textsc{Part I.}---\emph{Matrices and Sign-successions.}}
1. A \textsc{self-reciprocal} matrix may be defined as a square array of elements of which each is proportional to its first minor. When the condition is superadded that the sum of the squares of the terms in each row or in each column, or (which comes to the same) that the complete determinant shall be equal to unity, it becomes \emph{strictly} orthogonal; but, by an allowable extension of language, any self-reciprocal matrix may be termed orthogonal when the epithet of \emph{strictness} is withdrawn. The general notion is that of homographic relation between each element and its first minor, that is, the relation \(a + bx + c\xi + dx\xi = 0\) between the corresponding terms \(x\) and \(\xi\) of the matrix and its reciprocal. When \(a = 0\) and \(d = 0\), we have the case of orthogonalism as above defined\Fn{For a matrix of the order 2 the ratio of each element to its reciprocal in an orthogonal matrix is necessarily \(\pm 1\). This is a case of exception, and may be disregarded. In all other cases the ratio can be varied \emph{ad libitum}.}. When \(b = 0\) and \(c = 0\), so that each term in either matrix is in the inverse ratio of its first minor, we fall upon what I call the case of inverse orthogonalism.

This conception will be found to present itself naturally in the course of certain investigations connected with the calculus of sign-progressions suggested by the form of Newton's rule; and that calculus in its turn leads to a theory of tessellation highly curious in itself, and fruitful of consequences to the calculus of operations and the theory of numbers, furnishing interesting food for thought, or a substitute for the want of it, alike to the analyst at his desk and the fine lady in her boudoir.

\NFolio{S2}{616}2. In a strictly orthogonal matrix the \(n^2 - 1\) equations resulting from the equal ratios above referred to, on account of the implications existing between them, really amount to no more than \(\frac{n^2 + n}{2}\) independent conditions, leaving \(\frac{n^2 - n}{2}\) of the \(n^2\) terms arbitrary. This law, which it would perhaps not be easy to obtain from a direct inspection of the equations, is an instantaneous consequence of the fact that a sum of the squares of \(n\) variables may be transformed into a sum of squares of \(n\) linear functions of the same by means of an orthogonal substitution,---and that, \emph{vice versâ}, such faculty of transformation is sufficient to establish the character of orthogonalism in the matrix of substitution employed. Consequently the number of conditions to be satisfied is the number of terms in a homogeneous quadratic function of \(n\) variables, which is \(\frac{n . (n + 1)}{2}\). In an \emph{orthogonal} matrix (not \emph{strictly} so) the number of implications is consequently \(\frac{(n + 2)(n - 1)}{2}\).

3. The problem of constructing an inverse orthogonal matrix of any order admits of a general and complete solution. It is to be understood in what follows, that the constant product of any term by its first minor is not to be zero; or, in other terms, the complete determinant of the matrix which is a sum of such products is not to vanish.

First, let us investigate the number of arbitrary elements which enter into any such matrix.

To fix the ideas, consider one of the third order, say
\[\begin{vmatrix} a, & b, & c \\ \alpha, & \beta, & \gamma \\ A, & B, & C \end{vmatrix}\]
and call the reciprocal matrix formed by its first minors
\[\begin{vmatrix} a_1, & b_1, & c_1 \\ \alpha_1, & \beta_1, & \gamma_1 \\ A_1, & B_1, & C_1 \end{vmatrix}.\]
Then
\[\begin{aligned} aa_1 &= bb_1 = cc_1 \\ = \alpha\alpha_1 &= \beta\beta_1 = \gamma\gamma_1 \\ = AA_1 &= BB_1 = CC_1. \end{aligned}\]
These 8 equations are not independent; for we have
\[\begin{aligned} aa_1 + bb_1 + cc_1 &= aa_1 + \alpha\alpha_1 + AA_1 \\ = \alpha\alpha_1 + \beta\beta_1 + \gamma\gamma_1 &= bb_1 + \beta\beta_1 + BB_1 \\ = AA_1 + BB_1 + CC_1 &= cc_1 + \gamma\gamma_1 + CC_1; \end{aligned}\] \NFolio{S2}{617}which 5 equations in their turn again are not independent, because the sum of the three groups written under one another on the left is equal to the corresponding sum on the right.

Hence we have implication upon implication, so that the number of independent equations is
\[(3^2 - 1) - (2 . 3 - 1) + 1 = (3 - 1)^2;\]
and so in general for a matrix of the order \(n\), the number of independent equations is \((n - 1)^2\), leaving \(2n - 1\) of the elements arbitrary.

4. This result is easily verified. For, reverting to the example of the third order, if any inverse orthogonal matrix of that order is multiplied, term to term, by the following one,
\[\begin{vmatrix} l\lambda, & l\mu, & l\nu \\ m\lambda, & m\mu, & m\nu \\ n\lambda, & n\mu, & n\nu \end{vmatrix},\]
the product so formed will evidently retain its character unaltered, since each of the equal products will receive a constant multiplier, \(lmn . \lambda\mu\nu\).

The number of independent quantities thus introduced is 5, namely,
\[l\lambda; \quad \frac{m}{l}, \frac{n}{l}; \quad \frac{\mu}{\lambda}, \frac{\nu}{\lambda};\]
and so in the general case we can introduce \((2n - 1)\) arbitrary elements. Thus, then, we may without any loss of generality regard only those matrices of the kind in question which are bordered horizontally and vertically by a line of positive units. From these \emph{reduced} forms it is easy to pass to the general forms by term-to-term multiplication with a matrix of the kind above denoted. The question now becomes narrowed to that of determining the number and form of the reduced inverse orthogonal matrices of any given order \(n\),---a problem (if attacked by a direct method) involving the solution of \((n - 1)^2\) equations between \((n - 1)^2\) unknown quantities.

5. (1) Let \(n\) be a prime number. Write down the line of terms
\[1, \quad a, \quad a^2, \ldots a^{n-1},\]
and make \(a\) equal in succession to each of the \((n - 1)\) roots of \(\frac{x^n - 1}{x - 1} = 0\). The matrix so formed will be a reduced inverse orthogonal matrix of the \(n\)th order.

In the case of \(n = 3\), it is easy and will be instructive to verify this statement. Calling the required matrix
\[\begin{vmatrix} 1, & 1, & 1 \\ 1, & a, & b \\ 1, & c, & d \end{vmatrix},\] \NFolio{S2}{618}we obtain the four equations
\[ad - bc = d(a - 1) = c(1 - b) = a(d - 1) = b(1 - c),\]
which are equivalent to the following,
\[ad = c = b, \quad bc = d = a.\]
Hence
\[a^2 d^2 = bc, \text{ or } a^4 = a.\]
Hence rejecting the values \(a = 0\) and \(a = 1\), either of which would cause the constant product to become zero, we have the two solutions,
\[\begin{aligned} & \text{(1)}\quad a = \rho, \quad d = \rho, \quad b = \rho^2, \quad c = \rho^2, \\ & \text{(2)}\quad a = \rho^2, \quad d = \rho^2, \quad b = \rho, \quad c = \rho. \end{aligned}\]
There is thus but \emph{one} single type of matrix of this order, namely
\[\begin{vmatrix} 1, & 1, & 1 \\ 1, & \rho, & \rho^2 \\ 1, & \rho^2, & \rho \end{vmatrix}.\]

(2) In like manner, for any prime number \(n\) there will be but a single type of matrix, the interior \emph{nucleus} of which is a square matrix of the order \((n - 1)\) made up of lines or columns of terms in which each line or column contains the \((n - 1)\) powers taken in definite order of the \((n - 1)\) prime roots of unity. That such a matrix is inversely orthogonal is not difficult of proof; but it is less easy to establish, what I have scarcely a doubt is true (but which I have not yet attempted to demonstrate), that such matrix, when its lines and columns are permuted in every possible manner, contains the complete solution of the corresponding system of \((n - 1)^2\) equations. The number of distinct systems or roots satisfying these equations will be the number of distinct forms which can be obtained by permuting the lines and columns---in a word, the number of distinct \emph{derivatives} (a word it will be found hereafter useful to employ) of any given phase of the nucleus. This number will be easily seen to be
\[(n - 1) . (n - 2)^2 . (n - 3)^2 \ldots 1^2;\]
for each derivative, when all the permutations are taken of the lines and of the columns, will appear \(n\Sic{553}\) times repeated. For instance, if \(\rho\) be a prime fifth root of unity so that
\[\begin{vmatrix} \rho, & \rho^2, & \rho^3, & \rho^4 \\ \rho^2, & \rho^4, & \rho, & \rho^3 \\ \rho^3, & \rho, & \rho^4, & \rho^2 \\ \rho^4, & \rho^3, & \rho^2, & \rho \end{vmatrix}\]
is the nucleus, if we take
\[\begin{array}{lllllll} \text{the} & \text{columns in} & \text{the order} & 1, 2, 3, 4, & \text{rows in} & \text{the order} & 1, 2, 3, 4, \\ \text{or} & \text{„} & \text{„} & 3, 1, 4, 2 & \text{„} & \text{„} & 2, 4, 1, 3, \\ \text{or} & \text{„} & \text{„} & 2, 1, 4, 3\Sic{554} & \text{„} & \text{„} & 3, 1, 4, 2, \\ \text{or} & \text{„} & \text{„} & 4, 3, 2, 1 & \text{„} & \text{„} & 4, 3, 2, 1, \end{array}\] \NFolio{S2}{619}the resulting derivative is in each case the same. Thus, then, when \(n\) is a prime number, the system of \((n - 1)^2\) equations which give the terms of the nucleus admits of \(\Pi (n - 1) . \Pi (n - 2)\) systems of roots.

It will be seen that this law does not hold when \(n\) is a composite number, the rule for which I now proceed to state.

6. (1) I observe that there \emph{will be as many distinct types of solutions as there are distinct modes of breaking up \(n\) into factors}\Fn{When \(n\) is the \(\nu\)th power of a prime, the number of decompositions becomes the number of \emph{indefinite} partitions of \(\nu\).}.

(2) Let \(n = p . q . r \ldots\) be one of the decompositions in question. Write down the disjunctive product
\[(1, a, a^2, \ldots a^{p-1} \Qbr1, b, b^2, \ldots b^{q-1} \Qbr1, c, c^2, \ldots c^{r-1} \Qbr\ldots\]
in which the terms are to follow any fixed law of succession. This will produce a line containing \(p . q . r \ldots\), that is, \(n\) terms.

Let \(a\), \(b\), \(c\), \(\ldots\) respectively represent the \(p\)th, \(q\)th, \(r\)th, \(\ldots\) roots of unity; by giving to each of these quantities successively its \(p\), \(q\), \(r\), \(\ldots\) values we shall obtain \(p . q . r \ldots\), that is, \(n\) lines, constituting a matrix of the \(n\)th order; the totality of the matrices so formed contain between them the complete solution of the \((n - 1)^2\) system of equations.

As an example let \(n = 4\).

Here there are two modes of decomposition, namely,
\[n = 4, \quad n = 2 . 2.\]

Let \(i\), \(i'\) denote the two primitive fourth roots of unity, and denote negative unity by \(\bar{1}\). The two types will be
\[
.\]

The number of distinct derivatives of the nucleus of the first of these types is \(\frac{(1 . 2 . 3)^2}{2}\), that is, 18, the divisor 2 originating in the symmetry of the square in respect to its diagonals.

The number of distinct derivatives of the second type, which contains a higher capacity of symmetry than the former (that is, a symmetry persistent under certain permutations of its constituent lines or columns), is 6.

The following Table, in which \(+\) \(-\) are substituted for \(1\), \(\bar{1}\), will make this evident.

\NFolio{S2}{620}Phases of nucleus to type \(2 . 2\):---
\[\begin{array}{|ccc|ccc|ccc|} \hline - & + & - & + & - & - & - & - & + \\ + & - & - & - & - & + & - & + & - \\ - & - & + & - & + & - & + & - & - \\ \hline + & - & - & - & + & - & - & - & + \\ - & + & - & - & - & + & + & - & - \\ - & - & + & + & - & - & - & + & - \\ \hline \end{array}\]

Phases of nucleus to type 4:---
\[\begin{array}{|ccc|ccc|ccc|} \hline i & - & i' & - & i' & i & i' & i & - \\ - & + & - & + & - & - & - & - & + \\ i' & - & i & - & i & i' & i & i' & - \\ \hline - & i & i' & i' & - & i & i & i' & - \\ + & - & - & - & + & i\Sic{555} & - & - & + \\ - & i' & i & i & - & i' & i' & i & - \\ \hline \end{array} \quad \begin{array}{|ccc|ccc|ccc|} \hline - & + & - & + & - & - & - & - & + \\ i & - & i' & - & i' & i & i' & i & - \\ i' & - & i & - & i & i' & i & i' & - \\ \hline + & - & - & - & + & i\Sic{556} & - & - & + \\ - & i & i' & i' & - & i & i & i' & - \\ - & i' & i & i & - & i' & i' & i & - \\ \hline \end{array}\]
\[\begin{array}{|ccc|ccc|ccc|} \hline i & - & i' & - & i' & i & i' & i & - \\ i' & - & i & - & i & i' & i & i' & - \\ - & + & - & + & - & - & - & - & + \\ \hline - & i & i' & i' & - & i & i & i' & - \\ - & i' & i & i & - & i' & i' & i & - \\ + & - & - & - & + & - & - & - & + \\ \hline \end{array}\]

Thus, then, the total number of distinct solutions of our \((4 - 1)^2\), that is, 9, algebraical equations applicable to this case is \(18 + 6\), or 24. The formula \(\Pi (n - 1) . \Pi (n - 2)\) would give only 12. How it should happen that the order of the system of equations for different values of \(n\) is not an algebraical, but a transcendental function of \(n\) depending on the factors of which \(n\) is made up, will become less surprising when it is considered that the quantities equated to zero in any such system, although algebraical in themselves, are not analytical but \emph{tactical} functions of \(n\) their degree.

7. It remains to assign the value of the constant product in the reduced form of matrix of the order \(n\), or, which comes to the same thing, the value of the complete determinant of such matrix, which is obviously \(n\) times the former quantity.

\NFolio{S2}{621}(1) When \(n\) is undecomposed, the value of this determinant, by virtue of a well-known theorem given years ago by Professor Cayley, for expressing the discriminant of an algebraical function as a determinant composed of powers of its roots, is easily recognized to be \(i^{(n-1)(n-2)} n^{\frac{n}{2}}\), which we may call \(\Delta_n\).

(2) When \(n\) is decomposed under the form \(pqr \ldots\), the corresponding determinant may easily be proved equal to
\[\Delta_p^{qr \ldots} . \Delta_q^{pr \ldots} . \Delta_r^{pq \ldots} \ldots.\]
Hence the determinant in the general case is
\[(-)^{\phi} p^{\frac{pqr \ldots}{2}} . q^{\frac{qpr \ldots}{2}} . r^{\frac{rpq \ldots}{2}} \ldots = (-)^{\phi} n^{\frac{n}{2}},\]
where
\[\phi = n\Sigma \frac{(p - 1)(p - 2)}{p}.\]

Thus, if each term in any reduced inverse orthogonal matrix of the order \(n\) be divided by the square root of \(n\), the fourth power of the resulting determinant is unity for all the types without distinction. If \(n\) is decomposed into \(\mu\) equal factors \(p\), \(\phi = \mu(p - 1)(p - 2)p^{\mu-1}\); so that when \(\mu > 1\), the determinant is \(\pm i\) if \(\mu \equiv 1\) [mod 2], and \(p \equiv -1\) [mod 4], and is \(\pm 1\) in all other cases. When \(\mu = 1\), its value is \((\pm i)\) if \(p \equiv -1\) or \(0\) [mod 4], and \(\pm 1\) in the other two cases. When \(n\) is undecomposed, the value of the constant product, which is \(\frac{1}{n}\) of the determinant, takes the simple form \((i^{n-1} n)^{\frac{n-2}{2}}\).

8. When \(n\) is a power of 2, the type corresponding to its decomposition into the equal factors 2 deserves especial consideration. In this type the only roots of unity which appear are \(1\) and \(\bar{1}\); and as each of those numbers is its own arithmetical inverse, the matrix may be said with equal propriety to be inversely orthogonal or directly orthogonal, that is, orthogonal in the sense conveyed in Art. 1. Moreover, on dividing each term by \(\surd n\), it becomes strictly orthogonal, since the sum of the squares of the terms in each row or column then becomes unity.

A very little reflection will make it clear, \emph{à priori}, that using simply \(+\) and \(-\) in place of \(+1\) and \(-1\), the known theorems relating to the form of the products of two sums of 2, or of 4, or of 8 squares must exhibit instances of orthogonal matrices of this nature. Thus, to begin with the case of the equation
\[(\alpha^2 + \beta^2)(a^2 + b^2) = A^2 + B^2,\]
we may represent the values of \(A\) and \(B\) by writing the three matrices
\[
;\] \NFolio{S2}{622}on multiplying these three together, term by term, we obtain
\[%
,\]
where
\[\begin{aligned} + \alpha a + \beta b &= A, \\ + \alpha b - \beta a &= B. \end{aligned}\]

Moreover the term-to-term product of the second and third matrices, namely, \(%
\), is an orthogonal matrix.

So again in the equation
\[(\alpha^2 + \beta^2 + \gamma^2 + \delta^2)(a^2 + b^2 + c^2 + d^2) = A^2 + B^2 + C^2 + D^2\]
the three matrices become
\[%
.\]
The resulting product,
\[\begin{aligned} & \alpha a + \beta b + \gamma c + \delta d \\ & \alpha b - \beta a + \gamma d - \delta c \\ & \alpha c - \beta d - \gamma a + \delta b \\ & \alpha d + \beta c - \gamma b - \delta a, \end{aligned}\]
represents in its four lines the respective values of \(A\), \(B\), \(C\), \(D\). Moreover the matrix produced by the product of the second and third, that is,
\[%
,\]
is an orthogonal matrix. The same remarks apply to the representation of the product of two sums of eight squares under the form of a sum of eight. Omitting the first matrix, consisting of repetitions of one given set of eight letters, \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\lambda\), \(\mu\), \(\nu\), \(\pi\), the remaining two matrices may be written as below:
\[%
.\] \NFolio{S2}{623}The lettered matrix forms (as in the preceding cases) a “\emph{conjugate} system [in Cauchy's sense] of regular substitutions.” The right-hand matrix, interpreting \(+\) and \(-\) to mean plus and minus units, is a direct and inverse orthogonal matrix corresponding to 8 represented as \(2 . 2 . 2\); the lines produced by the term-to-term multiplication of the three matrices give the quantities \(A\), \(B\), \(C\), \(D\), \(L\), \(M\), \(N\), \(P\), which satisfy the equation
\[\Sigma A^2 = (\Sigma \alpha^2) \Sigma (a^2),\]
and the term-to-term product of the two matrices actually above written is an orthogonal matrix of the 8th order.

9. I now pass to another and more important illustration of such matrices, which presents itself in the application of Newton's rule (or my extension of it) for finding a superior limit to the number of real roots in an algebraical equation. That rule deals with permanences and variations of sign in two series of quantities. It will be more simple to consider the two simultaneous successions of signs obtained by multiplying together the signs of the consecutive terms in the series
\[\begin{aligned} & f, \quad f_1, \quad f_2, \ldots f_n, \\ & G, \quad G_1, \quad G_2, \ldots G_n. \end{aligned}\]
We obtain in this way two series of \(n\) signs each, written respectively over one another; and the quantities with which the theory is concerned are the numbers, say \(\pi\) and \(\phi\), of compound signs \(\begin{matrix} + \\ + \end{matrix}\) and \(\begin{matrix} - \\ + \end{matrix}\) which occur in these simultaneous progressions: the \(f\) series and \(G\) series both consist of functions of \(x\); the increase of \(\pi\) and the decrease of \(\phi\), when \(x\) ascends from one given value \(a\) to another \(b\), each of them gives a superior limit to the number of real roots in \(fx\) contained between \(a\) and \(b\).

It is of course obvious that \(\pi\) corresponds to the number of double permanences, and \(\phi\) to that of variation permanences in the original series of \(f\)'s and \(G\)'s. Now it appeared to me desirable, in the same way as double and higher orders of denumerants have been shown in my lectures on Partitions of Numbers to be expressible as linear functions of simple denumerants, so in like manner to get rid of compound variations and permanences, and to express them, or at least their number, by means of simple variations or permanences. This comes to the same thing as finding a means of making the enumeration of the four species of compound signs \(\begin{array}{c|c|c|c|} + & - & + & - \\ + & + & - & - \end{array}\), in two simultaneous series of signs, depend on the enumeration of the simple signs \(+\) or \(-\) in those series themselves, or in series derived from them, or in the two sorts combined.

\NFolio{S2}{624}10. As a first step in the generalization of this question, let us suppose \(i\) series of simultaneous progressions of \(+\) and \(-\) signs, giving rise to \(2^i\) varieties of vertical combinations of sign. Now let the \(i\) given series be combined, \(r\) and \(r\) together, in every possible manner, where \(r\) takes all values from 0 to \(i\), both inclusive.

When \(r = 1\), it is of course understood that the so-called combinations are the original \(i\) series themselves.

When \(r = 0\), it is to be understood that a series exclusively of the signs \(+\) is intended.

When \(r\) is not 0, nor 1, let the \(r\) series corresponding to any \(r\)-ary combination be multiplied term-to-term together.

When \(r = 0\), the \(+\) succession, and when \(r = 1\) the given \(n\Sic{558}\) series are to be reckoned as the corresponding products. The number of series of signs so obtained will of course be
\[1 + i + \frac{i(i - 1)}{2} + \ldots = 2^i.\]
By the sum of any series let us understand the number of signs \(+\), less the number of signs \(-\). When the \(i\) given series are written over one another, each of the \(2^i\) varieties of columns that can be formed of the signs \(+\) and \(-\) will occur a certain number of times. I shall show that these \(2^i\) numbers are linear functions of the \(2^i\) sums last mentioned. Of this theorem, on account of its importance, I shall give a rigorous proof.

As a matter of typographical convenience, I write the columnar combinations of sign in horizontal in lieu of their proper vertical order, as, for example, \(+ + -\) in lieu of \(\begin{matrix} + \\ + \\ - \end{matrix}\), and, moreover, use such horizontal line enclosed within brackets to signify the number of the recurrences of the corresponding combination; thus \((+ - - +)\) means the number of times the combination \(\begin{pmatrix} + \\ - \\ - \\ + \end{pmatrix}\) occurs in four given simultaneous progressions. Again, as regards the sums, \(s\) will denote the sum of the line of \emph{plus} signs, which is of course the same as the number of terms in each progression, \(i\) the number of columns, and \(s_{p,q,r} \ldots\) will denote the sum of the line formed by the multiplication together of the \(p\)th, \(q\)th, \(r\)th, \(\ldots\) lines of the given \(i\) set of lines. This being premised, and using each of the symbols \(\lambda_1\), \(\lambda_2\), \(\lambda_3\), \(\ldots\) to denote \(+\) or \(-\), as the case may be, the number of recurrences of each species of combination in terms of the \emph{sums} is expressed by the following formula,
\[[\lambda_1, \lambda_2, \ldots \lambda_i] = \frac{1}{2^i}(s + \Sigma\lambda_p s_p + \Sigma\lambda_p\lambda_q s_{p,q} + \Sigma\lambda_p\lambda_q\lambda_r s_{p,q,r} + \text{\&c.}),\] \NFolio{S2}{625}as I shall proceed to prove. But first, to make the meaning of this formula more clear, let us suppose \(i = 2\), the formula then gives the following equations:---
\[\begin{array}{llllll} (+ +), & \text{that is} & \text{the number} & \text{of} & \text{combinations} & \begin{bmatrix} + \\ + \end{bmatrix}, = \frac{1}{4}\{s + s_1 + s_2 + s_{1,2}\}, \\ (+ -), & \text{„} & \text{„} & \text{„} & \text{„} & \begin{bmatrix} + \\ - \end{bmatrix}, = \frac{1}{4}\{s + s_1 - s_2 - s_{1,2}\}, \\ (- +), & \text{„} & \text{„} & \text{„} & \text{„} & \begin{bmatrix} - \\ + \end{bmatrix}, = \frac{1}{4}\{s - s_1 + s_2 - s_{1,2}\}, \\ (- -), & \text{„} & \text{„} & \text{„} & \text{„} & \begin{bmatrix} - \\ - \end{bmatrix}, = \frac{1}{4}\{s - s_1 - s_2 + s_{1,2}\}. \end{array}\]

11. Now for the proof of the general formula.

For shortness call the quantity \(s + \Sigma\lambda_p s_p + \Sigma\lambda_p\lambda_q s_{p,q} \ldots\) (where the signs \(\lambda_1\), \(\lambda_2\), \(\ldots\) \(\lambda_i\) are all supposed to be given) \(E\).

Let us consider the effect of the existence of any single column of signs \(\mu_1\), \(\mu_2\), \(\ldots\) \(\mu_i\) in the given \(i\) progressions upon the value of \(E\); besides contributing the signs \(\mu_1\), \(\mu_2\), \(\ldots\) \(\mu_i\) respectively to the series \(s_1\), \(s_2\), \(\ldots\) \(s_i\) this column will contribute to the series
\[s_{\theta_1, \theta_2, \ldots \theta_j} \text{ the sign } \mu_{\theta_1}\mu_{\theta_2} \ldots \mu_{\theta_j}.\]

Hence altogether it will contribute to \(E\)
\[(1 + \lambda_1\mu_1)(1 + \lambda_2\mu_2) \ldots (1 + \lambda_i\mu_i) \text{ units};\]
and thus the total value of \(E\), depending on the entire number of columns of all kinds, will be
\[\Sigma [\{(1 + \lambda_1\mu_1)(1 + \lambda_2\mu_2) \ldots (1 + \lambda_i\mu_i)\} . (\mu_1\mu_2 \ldots \mu_i)],\]
where the \(\lambda\) system is given, but the \(\mu\) system is variable.

But any factor \((1 + \lambda_q\mu_q)\) is zero unless \(\lambda_q = \mu_q\). Hence for any system of values of \(\mu\) not coincident with the \(\lambda\) system the corresponding multiplier of \((\mu_1\mu_2 \ldots \mu_i)\) vanishes, and for that system it becomes \(2^i\). Hence
\[E = 2^i(\lambda_1, \lambda_2, \ldots \lambda_i),\]
as was to be proved.

12. These formulæ admit of a useful application to Newton's rule.

The two superior limits to the number of roots included between \((a)\) and \((b)\) which it (or my extension of it) furnished are \(\Delta (+ +)\) and \(-\Delta (+ -)\Sic{559}\), where \(\Delta\) refers to the ascent from \(a\) to \(b\), and the series are those mentioned in Art. 9. Hence, calling the two limits \(\lambda\), \(\lambda'\), remembering that \(s\) is constant,
\[\begin{aligned} \lambda &= \frac{\Delta s_1 + \Delta s_2 + \Delta s_{1,2}}{4}, \\ \lambda' &= \frac{\Delta s_1 - \Delta s_2 + \Delta s_{1,2}}{4}; \end{aligned}\] \NFolio{S2}{626}so that the limits are
\[\frac{1}{4}\{\Delta s_1 + \Delta s_{1,2}\} \pm \frac{\Delta s_2}{4}.\]

The mean of these is \(\frac{1}{4}(\Delta s_1 + \Delta s_{1,2})\), which \emph{à fortiori} is also a superior limit. Here \(s_1\) refers to the series
\[f, f_1, f_2, \ldots f_n,\]
and \(s_{1,2}\) refers to the series
\[fG, f_1 G_1, f_2 G_2, \ldots f_n G_n,\]
which I have called, in an article in this \emph{Magazine}, the \(H\) series. If \(p\) is the number of permanences in the \(f\), and \(\phi\) in the \(H\) series, it is readily seen that
\[\frac{\Delta s_1 + \Delta s_{1,2}}{4} = \frac{\Delta p + \Delta\phi}{2}.\]

Hence, since \(\lambda\) and \(\lambda'\) are each of them superior limits, it follows as an immediate consequence that \(\frac{\Delta p + \Delta\phi}{2}\) is so likewise; but this assertion conveys no new information, and ought not to be treated as a new theorem, as I inadvertently stated it to be; the fact, however, of its being implied in what was previously known is so far from being immediately evident, that M. Angelo Genocchi has followed me in regarding the theorem as an independent one, and devoted an article to the demonstration of it as such in the \emph{Nouvelles Annales} for January of this year\Fn{If we call \(\nu\) the number of real roots in \(f\) comprised between \(a\) and \(b\), we know from Fourier's theorem that \(\nu = \Delta p - 2\theta\), where \(\theta\) is the number of times that an \emph{even} change occurs in the value of \(p\) as we pass from \(a\) to \(b\), this change being always in the positive direction. And, again, as I have shown in the article in the \emph{Philosophical Magazine} above referred to, \[\nu = \frac{\Delta p + \Delta\phi}{2} - \vartheta,\] where \(\vartheta\) is the total number of \emph{times} that \(\phi\) undergoes a change within the same interval,---such change being always even, on account of the two terminals of the \(G\) series being both positive---the one extremity being a positive constant, and the other the square of \(f\). This change, however, is sometimes additive and sometimes ablative, \(\phi\) not necessarily \emph{increasing} always (as \(p\) does) on ascending from \(a\) to \(b\): thus the two unknown transcendants \(\theta\) and \(\vartheta\) are connected by the simple relation \[2\theta - \vartheta = \frac{\Delta p - \Delta\phi}{2}.\] \NPar Of course each evanescence of a term in the \(f\) or \(G\) series between two terms of like sign is to be reckoned as a distinct \emph{time} of change. I also make abstraction of the singular cases where several consecutive terms vanish together in either series.}.

13. The complete system of relations between the two sets of \(2^i\) quantities given by the theorem in Art. 10 may it is evident be expressed by means of the inverse orthogonal matrix (also orthogonal) whose type corresponds to \(2 . 2 . 2 \ldots\) (\(i\) terms). Thus, for example, for the case of \(i = 3\), we may write---
\NFolio{S2}{627}\[\begin{array}{r|c|c|c|c|c|c|c|c|} & s & s_1 & s_2 & s_3 & s_{1,2} & s_{1,3} & s_{2,3} & s_{1,2,3} \\ \hline 2^3 . (+ + +) & + & + & + & + & + & + & + & + \\ \hline 2^3 . (+ + -) & + & + & + & - & + & - & - & - \\ \hline 2^3 . (+ - +) & + & + & - & + & - & + & - & - \\ \hline 2^3 . (+ - -) & + & + & - & - & - & - & + & + \\ \hline 2^3 . (- + +) & + & - & + & + & - & - & + & - \\ \hline 2^3 . (- + -) & + & - & + & - & - & + & - & + \\ \hline 2^3 . (- - +) & + & - & - & + & + & - & - & + \\ \hline 2^3 . (- - -) & + & - & - & - & + & + & + & - \\ \hline \end{array}\]
The meaning of this Table is self-apparent. Thus, for example, if we wish to find the value of \((- + +)\), that is, the number of recurrences of \(\begin{vmatrix} \mp\Sic{560} \\ + \\ + \end{vmatrix}\) in the three given series, we read it off from the 5th line above and find it equal to
\[\frac{s - s_1 + s_2 + s_3 - s_{1,2} - s_{1,3} + s_{2,3} - s_{1,2,3}}{8}.\]
The Table of signs itself is obviously the matrix corresponding to the product \(2 . 2 . 2\).

From the fact of this Table being orthogonal, we infer that the two sets of quantities are (to a numerical multiplier \emph{près}) the same linear functions, the first set of the second, and the second of the first.

14. The theorem of Art. 10 may be extended to simultaneous progressions of signs denoting any root of \(+\), as for example, \(+ \rho\Sic{561}\), \(\rho^2\), where \(\rho\) is a cube root of \(+\) instead of \(+\) and \(-\). Let each series be supposed to consist of \(q\)th roots of \(+\), and let \((\lambda_1, \lambda_2, \ldots \lambda_i)\) denote the number of recurrences of the column \(\begin{vmatrix} \lambda_1 \\ \lambda_2 \\ \vdots \\ \lambda_i \end{vmatrix}\) in which each \(\lambda\) is some \(q\)th root of \(+\); then there will be \(q^i\) quantities of the form \((\lambda_1, \lambda_2, \ldots \lambda_i)\). Again, we may form series by combining together not merely the given \(i\) series themselves, but their squares, cubes, \&c. up to the \((q - 1)\)th powers, and form the term-to-term products of all the series entering into any such combination; in this way, including \(s\) (the series constituted exclusively of \(+\) signs), we shall obtain \(q^i\) series, the \NFolio{S2}{628}general symbol for the sum of the terms in any one of which, when we substitute the roots of 1 for the corresponding roots of \(+\), may be written \([s_1^{q_1},\penalty300  s_2^{q_2},\penalty300  s_3^{q_3},\penalty300  \ldots s_i^{q_i}]\), where each \(s\) is a \(q\)th root of \(+\), and each \(q\) with a subscript is some one of the numbers in the series 0, 1, 2, \(\ldots\) \((q - 1)\). If now we understand by the above bracket, when \(q_1\), \(q_2\), \(\ldots\) \(q_i\) are all zero, the value corresponding to \(s\) in the particular case previously considered, that is, the number of terms in each series, the relation between the two sets of \(q^i\) numbers is given by the equation
\[(\lambda_1, \lambda_2, \ldots \lambda_i) = \frac{1}{q^i} \Sigma \frac{[s_1^{q_1}, s_2^{q_2}, s_3^{q_3}, \ldots s_i^{q_i}]}{(\lambda_1^{q_1}, \lambda_2^{q_2}, \lambda_3^{q_3}, \ldots \lambda_i^{q_i})}\FnM{en250}.\]\FnT{en250}{The reader will please to observe that the terms included under the sign of summation are in general not real but complex numbers formed with the \(q\)th roots of unity. Their \emph{sum}, however, is necessarily a real number, being the number of recurrences of the column of signs \(\lambda_1\), \(\lambda_2\), \(\ldots\) \(\lambda_i\) in the given system of sign-progressions. The proof of the theorem is precisely the same as for the case previously considered, where \(q = 2\); namely, it may be shown that the sum above denoted by \(\Sigma\) is equal to \[\Sigma \left[ \frac{\left\{1 - \left(\frac{\lambda_1}{\mu_1}\right)^q\right\} \left\{1 - \left(\frac{\lambda_2}{\mu_2}\right)^q\right\} \ldots \left\{1 - \left(\frac{\lambda_i}{\mu_i}\right)^q\right\}}{\left(1 - \frac{\lambda_1}{\mu_1}\right) \left(1 - \frac{\lambda_2}{\mu_2}\right) \ldots \left(1 - \frac{\lambda_i}{\mu_i}\right)} \right] [\mu_1 \mu_2 \ldots \mu_i],\] each of the \(q^i\) terms of which new sum vanishes except that one in which the variable \(\mu\) system is identical with the given \(\lambda\) system of the \(q\)th roots of unity, for which term the fraction becomes equal to \(q^i\).}
If we write out a Table expressing these relations in a manner similar to that employed for the particular case of \(q = 2\) in a preceding article, we shall obtain a square array of signs (\(q^i\) to a side) which will form an inverse orthogonal matrix corresponding to the type \(q . q . q \ldots\) (to \(i\) terms).

\UnitStart{97}{PAPER 97}{97. On the Successive Involutes to a Circle}
\NFolio{S2}{629}\PaperTitle{On the Successive Involutes to a Circle}
\SourceLine{\emph{Norwich British Association Report} (1868), pp. 10, 11.}
\textsc{From} the first involute of a circle we may derive a family of parallel curves forming the second involutes of the circle; from each of these again families, the totality of which will form the third involutes, and so on continually.

The author had been led by circumstances to study the arco-radial or semi-intrinsic equation of these curves, and had arrived at certain conclusions concerning its form which subsequent investigations have verified: it turns out that the general equation between the arc \(s\) and radius vector \(r\) of the general involute of the \(n\)th degree will be found by taking \(F\), any rational integer function of \(x\) of the \(n\)th degree, and eliminating \(x\) between the equations
\[r^2 = F^2 + \left(\frac{dF}{dx}\right)^2, \quad s = \int dx F + \frac{dF}{dx}.\]

It follows, as the author had surmised, that the general arco-radial equation for the involute of the \(n\)th order when \(n\) exceeds unity, is of the degree \((n + 1)\) in \(r^2\) and \(2n\) in \(s\). Of course, in the case of \(n\) equal to unity, the degrees sink to 1 in \(r^2\) and 1 in \(s\). The second involute formed by unwrapping from the cusp of the first may be termed the natural second involute, but is not the most simple of the family; this, which is at the normal distance of half the radius externally from the one last named, is of the third degree in \(r\) and the second in \(s\). It may be derived from the curve which a fixed point in a wall at half the length of the radius of a wheel from the ground marks in the wheel as it rolls along the face of the wall by doubling the vectorial angles and taking the squares of the radii vectores. From the arco-radial it is easy to pass to the general polar equation to the \(n\)-ary involute; the equation between \(p\), the perpendicular from the centre and \(q\) the polar subtangent, is also very easily obtained, being, in fact, no other than the result of eliminating between \(Fx = p\), \(F'x = q\), \(Fx\) being any quantic in \(x\) of the \(n\)th degree, so that this equation will be of the \((n - 1)\)th order in \(q\), and the \(n\)th order in \(p\)\Sic{562}.

In the \emph{Philosophical Magazine} for October and December, and in the \emph{Proceedings of the Mathematical Society of London}, will be found further developments of the theory of these circular involutes, which it is proposed to term Cyclodes.

\UnitStart{98}{PAPER 98}{98. Note on Successive Involutes to a Circle}
\NFolio{S2}{630}\PaperTitle{Note on Successive Involutes to a Circle\Fn{The germ of this Note was communicated to the Mathematical Section of the British Association at the Norwich Meeting.}}
\SourceLine{\emph{Philosophical Magazine}, \textsc{xxxvi}. (1868), pp. 295--306.}
\textsc{It} is surprising that the families and groups of families of forms capable of being educed by successive involution from a circle should not have attracted the attention of geometers. I find, if any, not more than a passing allusion to their existence in Dr Salmon's \emph{Higher Plane Curves}, in the \emph{Integral Calculus} of Mr Todhunter, or in the memoirs of the late Dr Whewell in the \emph{Cambridge Philosophical Transactions} (vols. \textsc{viii}. and \textsc{ix}.), although these latter are exclusively devoted to the study of various curves of mechanical and kinematical origin by aid of the so-called intrinsic equation, which is in fact the natural expression of, and key to, the properties of such like curves. And yet this form of equation almost instantaneously furnishes the general polar equation to the entire system of circular involutes, and exhibits at once their leading properties\Fn{Professor Rankine and Mr Merrifield have made a useful application of the \emph{second} involute of the circle to the calculation of the stability of the finite rotation of vessels. In the Turkey carpet under my eyes whilst this is being written, I perceive graceful and complicated figures of winding and intersecting scrolls and convolutions, which render it, I think, not at all improbable that the successive involutes of the circle would furnish or suggest many patterns available for decorative purposes: the enormous variety of each kind of involute, which of course increases with the order of derivation, adds to the probability of this conjecture.}.

Foremost amongst these stands the algebraical form of equation (and that a quantic), which connects not only the arc, but also the squared radius vector with the angle of contingence, and consequently the two former with one another. In a marvellous and, so to say, transcendental fashion, these curves participate in the nature of algebraical curves---their apses, cusps, and points of retrocession being counted by the order of the involution, and becoming imaginary in pairs.

I need hardly say that by a second involute I mean an involute of the first, by a third an involute of a second, and so on in continual progression. To any given curve all its first involutes form a system of parallel curves, so \NFolio{S2}{631}that in general the number of \emph{form}-parameters to a curve will be augmented by \(i\) when we pass to its general involute of the \(i\)th order. In the case of the circle, however, owing to its homogeneity, the first involute, like the curve itself, contains only one \emph{form}-parameter (it being, in other words, a property of the first involute, that when rotated round a certain point, the curves so generated continue always parallel to each other); and so the number of \emph{form}-parameters in the general \(i\)th involute will contain \(i\), and not \(i + 1\) parameters, as the general formula would require.

I shall use \(\phi\), \(s\), \(r\), \(\theta\) to denote the angle of contingence, arc, radius vector, and vectorial angle of the curves under consideration.

Starting from the circle \(s = a\phi\), a set of corresponding successive involutes will, as is well known, be represented by
\[s_1 = \frac{a\phi^2}{2} + b\phi; \quad s_2 = \frac{a\phi^3}{6} + \frac{b\phi^2}{2} + c\phi,\]
and so on, according to the obvious law
\[s_i = \int d\phi . s_{i-1}.\]

Now in general for any \emph{curve} whatever, if we call \(p\) the perpendicular on the tangent from an arbitrary pole, \(q\) the projection of the radius on the tangent, we have
\[q = - \frac{dp}{d\phi}; \tag{1}\]
also
\[p + \frac{d^2p}{d\phi^2} = \frac{ds}{d\phi}, \tag{2}\]
\[p^2 + \left(\frac{dp}{d\phi}\right)^2 = r^2. \tag{3}\]

These equations are of course not new\Fn{We have only to take \(P\), \(P'\), two consecutive points, and on \(PP'\), \(P'T\), the tangents at \(P\), \(P'\), draw perpendiculars from an arbitrary point \(O\), and we obtain at once, by inspection, \[\delta p = - q\delta\phi, \quad \delta q + \delta s = p\delta\phi,\] whence \[q = - \frac{dp}{d\phi}, \quad p + \frac{d^2p}{d\phi^2} = \frac{ds}{d\phi}.\] Or, again, proceeding analytically, we have \[x - A = \int ds \cos\phi, \quad y - B = \int ds \sin\phi;\] whence, integrating by parts, \[\begin{aligned} x - A &= G \cos\phi - G' \sin\phi, \\ y - B &= G \sin\phi + G\Sic{563} \cos\phi. \end{aligned}\] where \[G = s - s'' + \ldots; \quad G' = s' - s''' + \ldots;\] whence \[r\Sic{564} = G^2 + G'^2 \text{ and } G + G'' = \frac{ds}{d\phi}.\] From which also we may deduce \[q = r\frac{dr}{ds} = G', \quad p^2 = r^2 - q^2 = G^2.\] This last demonstration would at first sight seem to be only valid for the case of the \(G\) series coming to an end, that is, of \(\frac{ds}{d\phi}\) being a rational integral function in \(\phi\); but it would be quite legitimate to infer at once from it the \emph{universality} of the equations above written connecting \(r^2\) with \(s\) and \(\phi\); for we may write down the general differential equation of the second order \[d \cos^{-1} \frac{dr}{ds} - d\theta = d\phi,\] that is, \[\frac{d . \frac{dr}{ds}}{\surd\{(ds)^2 - (dr)^2\}} - \frac{\surd(ds^2 - dr^2)}{r} = d\phi,\] in which \(\frac{ds}{d\phi}\) may be considered as given, and \(r\) or \(r^2\) to be determined. The equations in question, having been shown to be true for a form \(\frac{ds}{d\phi}\) containing an indefinite number of arbitrary constants, evidently can only amount to a transformation of, and may be used in supersession of the equation last written. It may be worth while to set out this latter under a more familiar form of notation. If, then, we use \(y\) for \(r\) and \(x\) for \(\phi\), and call \(\frac{ds}{d\phi} = X\) (any function of \(x\)), it becomes \[\frac{- Xy'' + X'y'}{X\surd(X^2 - y'^2)} + \frac{\surd(X^2 - y'^2)}{y} = 1,\] an apparently very complicated form of equation, but admitting of the simple solution \(y^2 = u^2 + u'^2\), where \(u\) satisfies the linear differential equation \(u + u'' = X\).}; they are given by Mr Todhunter \NFolio{S2}{632}in the later editions of his \emph{Integral Calculus}, accompanied with a reference to another English treatise, from which he has taken them; but in themselves easily as they can be obtained, they contain the whole theory of the remarkable curves to which this note refers. In the case before\Sic{565}, \(\frac{ds}{d\phi} = F\phi\), where \(F\) is (a quantic in, that is) a rational integral function of \(\phi\). Hence we have for the solution of (1), (2),
\[\begin{aligned} p &= F - F'' + F'''' + \ldots + A \cos\phi + B \sin\phi, \\ -q &= F' - F''' + \ldots - A \sin\phi + B \cos\phi; \end{aligned}\]
wherefore \(r^2\) is known in terms of \(F\) and the arbitrary constants \(A\) and \(B\), whose values depend on the position of the origin from which \(r\) is reckoned, by a due choice of which they may be made to vanish. One will readily suppose that this eligible position of the pole must be the centre of the generating circle; and the proof is as follows:

If \(r_1\), \(r_2\), \(\ldots\) \(r_i\) be any radii vectores corresponding to \(s_1\), \(s_2\), \(\ldots\) \(s_i\), it is well known, and follows from the definition of the involute, that
\[r^2_{i+1} = r_i^2 - 2r_i s_i \frac{dr_i}{ds_i} + s_i^2. \tag{4}\]

\NFolio{S2}{633}Now, suppose that for any number \(i\) the origin has been so chosen that
\[r_i^2 = (s_{i-1} - s_{i-3} + \ldots)^2 + (s_{i-2} - s_{i-4} + \ldots)^2,\]
then
\[\begin{aligned} r_i \frac{dr_i}{ds_i} &= \frac{1}{s_{i-1}} \left\{\begin{aligned} & (s_{i-1} - s_{i-3} \ldots)(s_{i-2} - s_{i-4} \ldots) \\ & + (s_{i-2} - s_{i-4} \ldots)(s_{i-3} - s_{i-5} \ldots) \end{aligned}\right\} \\ &= s_{i-2} - s_{i-4} + \ldots. \end{aligned}\]
Hence
\[r^2_{i+1} = (s_i - s_{i-2} + s_{i-4} \ldots)^2 + (s_{i-1} - s_{i-3} + \ldots)^2;\]
and the supposed relation, if true for any value \(i\), is true for all superior values; but when the origin is at the centre, \(s_1 = a\phi\), \(r_1^2 = a^2\); and consequently the equation (4)\Sic{566} is true universally\Fn{The above result might have been deduced more directly from the equation \(\frac{dp_i}{d\phi} = p_{i-1}\), which is true for any curve and its evolute. In fact this paper need never have been written (for all that it contains is a straightforward inference from four equations which may be found scattered up and down in elementary treatises), had it been the custom to regard those equations as forming collectively a connected apparatus. I mean the four following, where the unaccented and accented \(s\) and \(p\) refer to any curve and its evolute respectively, \(\phi\) being the angle of contingence common in magnitude to the two: \[\begin{aligned} & \text{(1)}\quad \frac{ds}{d\phi} = p + \frac{d^2p}{d\phi^2}, & & \text{(2)}\quad r^2 = p^2 + \left(\frac{dp}{d\phi}\right)^2, \\ & \text{(3)}\quad s' = \frac{ds}{d\phi}, & & \text{(4)}\quad p' = \frac{dp}{d\phi}, \end{aligned}\] the last of them more familiarly known under the form \[p'^2 = r^2 - p^2.\] The third and fourth equations show respectively that \(s\) and \(p\) are each quantics in \(\phi\); the first gives the connexion between the constants which enter into these quantics, and the second, combined with the first, the relation between \(s\) and \(r\) (in other words, the rectification of the curve), that between \(r\) and \(\theta\) (where \(\theta\) is the vectorial angle) being contained in a fifth equation, \[\theta = \phi + \sin^{-1} \frac{p}{r}.\]}.

Thus, then, when the origin is at the centre, whilst for the \(i\)th involute to a circle the arc is any quantic \(\int d\phi F\) of degree \((i + 1)\) in \(\phi\), \(r^2\) is a quantic in \(\phi\) of degree \(2i\) of the particular form \((G\phi)^2 + (G'\phi)^2\), where \(G\phi\) may be supposed, if we please, to be any quantic of the order \(i\) in \(\phi\)\Fn{Accordingly we see that the spiral of Archimedes, as is well known, is the locus of the feet of the perpendiculars upon the tangents to the first involute from the centre of the circle; and, much more generally, if we substitute for each radius vector in this spiral any given quantic thereof, we obtain the corresponding first pedal to an involute whose order of derivation is the degree of the quantic. For example, by squaring or cubing the radius vector of the spiral of Archimedes (of course leaving the vectorial angle unchanged), we may form the pedal to particular species of the second and third involutes respectively.}; and then \(\frac{ds}{d\phi}\) the radius of curvature at \(s\), \(\phi\), is expressed by \(G\phi + G'\phi\Sic{567}\)\Fn{Since the radius of curvature, radius vector, and perpendicular on the tangent arc\Sic{568} are all known rational integral functions of the same quantity, it becomes a simple problem of elimination to determine the central force competent to make a body describe an involute of any order to a circle. Thus it will be found that the half-pitch second involute may be described under the action of a central force varying as the inverse cube of the shortest distance from the generating circle. So, again, the first involute may be described under the action of a central force, the component of which in the direction of the tangent to the generating circle (or say the centrifugal force) varies as the inverse cube of this tangent, the centre of force in each case being of course situated at the centre of the circle.}.

\NFolio{S2}{634}It may be here noticed that substituting for \(\phi\), \(\phi + \lambda\), where \(\lambda\) is arbitrary, amounts only to a rotation of the curve through the angle \(\lambda\), so that, as regards the intrinsic form of the curve, no generality is sacrificed by imposing one condition upon the coefficients in \(G\phi\), or, if we please, in making any of the coefficients in it except the first to vanish.

From what precedes, and from the general theory of elimination, it follows that in general the relation between \(i^2\Sic{569}\) and \(s\) is expressed by a rational integral equation of the degree \((i + 1)\) in the former and \(2i\) in the latter. But this is subject to an obvious exception in the case of \(i = 1\); for then, calling \(G\phi = a\phi\), we have
\[\frac{ds}{d\phi} = a\phi, \quad s = \frac{a\phi^2}{2} + b, \text{ and } r^2 = a^2\phi^2 + a^2 = 2as + (a^2 - 2ab);\]
so that the degrees in \(r^2\) and \(s\) are here 1 and 1 in lieu of 2 and 2, as given by the general rule.

As regards the polar equation to the general involute,
\[r^2 = (G\phi)^2 + (G'\phi)^2,\]
it is obvious that, agreeably to the well-known case for the first involute,
\[\theta = \sin^{-1} \frac{dr}{ds} + \phi = \sin^{-1} \frac{G'}{r} + \phi\FnM{en251},\]\FnT{en251}{\(\phi\) and \(G'\) will form \(2i\) systems of values. Will they be all applicable to the true involute, and how about the sign to be given to \(r\)? It must, I think, be a matter of some delicacy and difficulty to answer these questions. For take even the first involute, where \[\theta = \sin^{-1} \frac{a}{r} + \surd\left(\frac{r^2 - a^2}{a^2}\right),\] we know, as a matter of fact, that if the first term is made to decrease as \(r\) increases, the positive sign of the square roots only must be employed, and of course the negative sign if the first term increases with \(r\). Were we to reverse this rule, instead of the involute we should obtain what may be termed the counter-involute; that is, a figure formed by points, each the \emph{opposite} of every point in the involute in respect to its centre of curvature. Or, again, if a pair of parallel rulers were made always to touch a circle at opposite points, and the under parallel to \emph{roll} round the circle, whilst each point in this line describes an involute, each point in the one above would describe a counter-involute. Or, again, if a string, by aid of a pin, were unwrapped \emph{back} upon itself from a circle, the extremity would describe the extraneous curve. From this last observation it would seem as if the forced intrusion of a foreign curve into the polar equation of the involute resulted from the impossibility of affixing an absolute sign to the length of an arc---the condition of drawing a tangent always equal in length to the varying arc of a curve admitting of satisfaction without breach of continuity in two distinct modes.}
where \(G'\) and \(\phi\) are given by the solution of an algebraical equation of the \(2i\)th degree, and which will therefore \emph{usually} be incapable of expression in \NFolio{S2}{635}finite terms beyond the second involute. In the case of this involute the reducing equation is not a general biquadratic, but a form involving only square and no cube roots---being in fact reducible to a quadratic in \(\phi^2\), as will at once be seen from the fact that we may write
\[(\alpha\phi^2 + \gamma)^2 + 4\alpha^2\phi^2 = r^2.\]

Since \(\frac{ds}{d\phi}\), that is \(G + G''\), is a quantic of the degree \(i\) or\Sic{570} \(\phi\), we learn that there may be \(i\) cusps to the \(i\)th involute, or any less number differing from \(i\) by an even integer. Also, since \(\frac{dr^2}{ds} = G'\Sic{571}\), the number of apses (in regard to the centre) may be any number inferior to and differing from \(i\) by an odd integer\Fn{Thus we see that the apsidal distances from the centre are the arithmetical magnitudes of the roots of the equation formed by equating to zero the \emph{discriminant} of \(G + r = 0\), which is of course of the degree \((i - 1)\) in \(r\). \NPar If we consider the apses and cusps of any involute to form a combined group, an odd number of the points of this group will always be included between any two intersections of the curve with a circle concentric with the parent circle; for the limiting equation to \(G^2 + G'^2 - r^2 = 0\) is \(G'(G + G'') = 0\). Every point in this combined group is a point of maximum or minimum elongation from the centre.}. Also, since \(G\) represents the perpendicular on the tangent, the number of points where the tangent passes through the centre will follow the same law (although, of course, the two numbers need not be equal) as the number of the cusps. The cusps, of course, can only exist at points where the involute meets the parent curve.

Between any two cusps of an involute evidently must be comprised an odd number of the cusps of its parent curve; but, of course, not \emph{vice versâ}; thus, for example, in the second involute, if there are no cusps, it will easily be seen that the curve possesses a simple loop enclosing the cusp of the first involute (its evolute), and consequently cutting the two branches of the latter, and so in general the disappearance of consecutive cusps in any involute will give rise to loops enclosing those cusps of the parent curve on the branches adjoining to which (on each side), cusps of the derived curve are wanting; (by a branch, I mean, of course, the portion of curve included between any two cusps, or between either of the two terminal cusps and infinity;) whether the absence of cusps of the involute on \(2i\) consecutive branches of the parent curve implies the necessary existence of \(i\) distinct loops, one round every alternate one of the \(2i - 1\) cusps in which those branches meet, requires further consideration. It is clear that in an analytical sense the length of the arc of the parent curve included between any two cusps of the second curve must be taken as zero; the correct view (at least, for the purposes of this theory) being that the angle of convergence\Sic{572} \emph{continually} increases or decreases up to positive or negative infinity as we \NFolio{S2}{636}pass in one direction from point to point in a curve. Accordingly we ought not to say, as is usually done, that at a cusp the tangent is suddenly reversed in direction, but, rather, that the increment of the arc on passing through a cusp changes sign, as it ought to do according to first principles; for the \emph{flow} of the incremental arc, from being concurrent with, becomes opposite to that of the rotating tangent line which carries it, or \emph{vice versâ}. Thus in the common cycloid (a curve of infinite length to the eye and with an infinite number of cusps) we have \(s = c \cos\phi\), which, subject to this interpretation, is perfectly true and self-consistent for the whole extent of the curve from infinity to infinity. In that case we have a visible representation of \emph{quantity} undergoing an infinite number of periodic changes, although the \emph{subject matter} of the quantity is continually changing and never recurs. In the case of the involutes of the circle, the number of those periodic changes is of course finite and equal to the number of the cusps. If \(A\), \(B\), \(C\), \(D\), \(\ldots\) \(L\) be the cusps in natural order on the curve whose involute is to be found, and if we call \(x\) the radius of curvature of the point of the involute corresponding to \(A\) (\(x\) being taken positive when this radius is in the position into which it would be brought by unwinding a string from the infinite branch adjacent to \(A\)), and if we form the series \(x - AB + BC - CD \ldots \pm KL\), where \(AB\), \(BC\), \(\ldots\) are the arithmetical lengths of the branches, it is clear that at each term of this series in which a change of sign in the sum takes place the involute will have a cusp; if the number of branches is odd and \(x\) is negative, the sum may remain negative at whatever term we stop, and then there will be no cusp in the involute so engendered; but when the number of points \(A\), \(B\), \(C\), \(\ldots\) \(L\) is even, then it is easy to see that one of the infinite branches must contain a cusp of the involute and the other be vacant. The second involute, whether cusped or not, manifestly consists of two parts symmetrically arranged about its apse. If we form a third involute by unwinding from this apse as origin, the figures so formed will again be symmetrical, and the cusps will lie at the vertices of an isosceles triangle; and now \emph{every} involute of this symmetrical third involute will again be symmetrical, and so on continually, the number of conditions imposed on the parameters in order to ensure symmetry in the involute of the \(i\)th order being thus the integer part of \(\frac{i - 1}{2}\). When this symmetry obtains, the algebraical equation requisite for determining the polar equation depends on the solution of an equation of only the \(i\)th instead of the \(2i\)th degree; for it is clear that in this case the functions \(G^2\) and \(G'^2\) may be made to contain only powers of \(\phi^2\). Thus we may very easily write down the general polar equation to the absolutely general second involute, and might, if it were worth while, do as much for the symmetrical class of third and fourth involutes, of which the former will contain two and the latter three arbitrary parameters, by solving a cubic and biquadratic equation in these two cases respectively.

\NFolio{S2}{637}It is easy to see also that the \emph{arco-radial} equation to the symmetrical involute of an odd order is of only half the degrees in \(s\) and \(r^2\) that it is of in the general case, and for the symmetrical involute of an even order, although of the same degrees in \(r^2\) and \(s\) as in the general case, involves only the even powers of \(s\).

A few words upon the second involute, and I have done; for it is difficult to deal with theory in any detail so as to be intelligible, or even safe, without the suggestive and regulative aid of drawn figures, which I have not yet been able to obtain in a form fit for use.

The two principal classes to distinguish in the second involute are the cusped and uncusped species. The cusped second involute winds round the parent curve upon which the extremities of its finite branch rest. The uncusped species crosses itself, and intersects each branch of the first involute of which it encloses the cusp, its node being on one side of it and its apse on the other. The transition case is when the unwinding begins from the cusp of the first involute; the second involute so obtained has a very singular point at that cusp, which may be regarded as a coincident pair of cusps\Fn{Mr Crofton has noticed, in an ingenious paper published in the \emph{Mathematical Messenger}, that this involute is the locus of the centres of all the circles cutting orthogonally the originating circle and the parent first involute. This is seen very easily as follows: \[\begin{aligned} & p = a\left(\frac{\phi^2}{2} - 1\right), \quad s' = p + p'' = a\frac{\phi^2}{2}, \\ & r^2 = p^2 + p'^2 = a^2 \frac{\phi^2}{4} + a\Sic{573}, \text{ or } r^2 - a^2 = s'^2, \end{aligned}\] showing that the tangents to the circle and first involute from any point in the second are equal to one another.}.

The general connecting equations for this involute may be put under the form
\[\begin{aligned} r^2 &= \left(\frac{a}{2}\phi^2 + b\right)^2 + a^2\phi^2, \\ \frac{ds}{d\phi} &= \frac{a}{2}\phi^2 + (a + b), \\ \theta &= \sin^{-1} \frac{a\phi}{r} + \phi, \end{aligned}\]
where \(a\) is the radius of the circle; and there will be a loop or cusps according as \(a + b\) is positive or negative; when \(b = - a\), we have the transition case, for which
\[r^2 = \frac{a^2}{4}\phi^4 + a^2, \quad s = \frac{a}{6}\phi^3,\]
and the arco-radial equation becomes
\[(r^2 - a^2)^3 = \frac{81}{4} a^2 s^4.\]

\NFolio{S2}{638}Another and more remarkable case occurs when \(G^2 + G'^2\) becomes a perfect square, for then the degrees in \(s\) and \(r\) will sink to half their usual values: this occurs when \(b = - \frac{a}{2}\), which is the case of a looped curve bisecting at its apse the radius drawn from the centre of the circle to the generating first involute.

We have in that case
\[\begin{aligned} G &= \frac{a}{2}(\phi^2 - 1), \\ r &= \frac{a}{2}(\phi^2 + 1) \text{ or } \phi = \surd\left(\frac{2r - a}{a}\right), \\ s &= \frac{a}{2}\left(\frac{\phi^3 + 3\phi}{3}\right), \end{aligned}\]
whence
\[9as^2 = (2r - a)(r + a)^2,\]
and
\[\theta = \sin^{-1} \surd\left(\frac{2ar - a^2}{r^2}\right) + \surd\left(\frac{2r - a}{a}\right) = \text{vers}^{-1} \frac{a}{r} + \surd\left(\frac{2r - a}{a}\right),\]
a form even simpler than that of the first involute.

We may write this equation under the form
\[\theta = - 2 \cos^{-1} \surd\left(\frac{\frac{1}{2}a}{r}\right) + \surd\left(\frac{r - \frac{1}{2}a}{\frac{1}{2}a}\right);\]
or, turning round the line from which \(\theta\) is reckoned through a quarter of a revolution,
\[\theta = 2 \sin^{-1} \surd\left(\frac{\frac{1}{2}a}{r}\right) + \surd\left(\frac{r - \frac{1}{2}a}{\frac{1}{2}a}\right).\]
Let now
\[\theta = 2\vartheta, \quad \frac{a}{2} . r = \rho^2\]
(which is the same thing as if for \(x\) and \(y\) we substituted \(x^2 - y^2\) and \(2xy\)), then
\[\vartheta = \sin^{-1} \frac{\frac{1}{2}a}{\rho} + \frac{\surd\left\{\rho^2 - \left(\frac{a}{2}\right)^2\right\}}{a}.\]

This is the polar equation to a known curve (of the kind used by Captain Moncrieff in his barbette gun-carriage). It is of the class of curves generated by a fixed point on a wheel rolling on a plane. Such a curve may be termed the \emph{convolute} of a circle of a \emph{pitch} denoted by the ratio of the distance of the fixed point \emph{below} the centre to the radius of the revolving circle; thus a convolute of zero-pitch is the spiral of Archimedes, a convolute of unit pitch the first involute to the circle: the general equation to a convolute, when the distance below the centre is \(d\) and the radius \(a\), is given by the \NFolio{S2}{639}Rev. James White in the last September Number of the \emph{Educational Times} and is easily shown to be
\[\vartheta = \sin^{-1} \frac{d}{\rho} + \frac{\surd(\rho^2 - d^2)}{a}.\]
Similarly, we may define the pitch of the second involute to be the ratio of the distance of its apse from the centre to the radius; and then we are conducted to the observation that whilst the convolute of full pitch is the first involute, the convolute of half pitch, on applying to it one of the simplest forms of M. Chasles's or Mr Roberts's method of transformation (given in Dr Salmon's \emph{Higher Plane Curves}, p. 236), namely, doubling the vectorial angle and squaring the radius vector, becomes converted into the second involute of half pitch. Since for this curve
\[r = \frac{a}{2}(\phi^2 + 1) = \frac{ds}{d\phi},\]
we see that it may be completely defined, without reference to any theory of involutes, as the curve whose radius of curvature at any point is equal to its radius vector reckoned from a given origin. It is the curve which completely satisfies the equation \(rd \cos^{-1} \frac{dr}{ds} = s\), the two arbitrary parameters which the complete integral of this equation should contain being furnished by the linear magnitude and angle of swing of the curve round the given origin\Fn{This evolute\Sic{574} possesses the property, which serves to characterize it completely, of cutting the originating \emph{circle} (its second evolute) orthogonally. For when \(r^2 = a^2\), \(G^2 = 0\), that is, the tangent to the curve passes through the centre. Moreover, since \(G = 0\) gives \(\phi = 1\), it follows that the curve cuts out of the circle an arc equal in length to the diameter. Summarizing such of its principal properties as have fallen in our way, we see that it bisects the line joining the centre of the originating circle and the cusp of the first involute; that it cuts the said circle orthogonally; that its radius of curvature is everywhere equal to its elongation from the centre; that it is a trajectory to a central force varying as the inverse cube of the shortest distance from the periphery of the originating circle; that its arco-radial equation is of only half the number of dimensions of the general involute of the same order; and that by the simplest form of quadratic transformation (namely, that which leaves unaltered the inclination of the tangent to the radius vector) it changes into the half-pitch circular convolute; not to add that its polar equation is even simpler than that of the first involute. Certainly, then, as it seems to me, it ought to take permanent rank among the spirals which have a specific name on the geometrical register; and for want of a better, with reference to the place where its properties first came into relief, it might be termed the \emph{Norwich spiral}. Where it meets the first involute we have \[\left(\frac{\phi^2 + 1}{2}\right)^2 = \frac{r^2}{a^2} = \phi^2 + 1,\] or \[(\phi^2 + 1)(\phi^2 - 3) = 0;\] so that at the real intersections the radius vector is \(2a\), and the perpendicular on the tangent, namely, \(\left(\frac{\phi^2 - 1}{a}\Sic{575} a\right)\), is \(a\), showing that the tangent and radius vector at those points are inclined to each other at an angle of \(30°\).}.

I conclude with the remark that if we regard the \(s\) and \(r^2\) of the successive involutes as \emph{rectilinear} coordinates to a variable point, the arco-radial \NFolio{S2}{640}equation will represent a peculiar class of unicursal algebraical curves. Thus the first involute will represent a pair (one for each branch of the curve) of coincident right lines, and the general second involute (taking \(r^2\) and \(s^2\) as the coordinates) a pair of coincident semicubical parabolas.

In making \(s\) vary continuously on passing a cusp, the corresponding abscissa from increasing must begin to decrease, or \emph{vice versâ}, according to the principles previously noticed.

Thinking of the recovery of the cusps and apses from the arco-radial equation, I have been led to consider a morphological property of a more general class of unicursal equations, which I think is likely to bear valuable fruit, and may possibly form the subject of another communication.

\UnitStart{99}{PAPER 99}{99. On Successive Involutes to Circles.—Second Note}
\NFolio{S2}{641}\PaperTitle{On Successive Involutes to Circles.---Second Note\Fn{The thought foreshadowed in the concluding paragraph of the former note leads to the following theorem. \NPar Let \(f\), \(\phi\), \(\psi\) be quantics in \(\alpha\), \(\beta\); \(F\) the unicursal function obtained by elimination of \(\alpha\), \(\beta\) between \par\vskip4pt{\fontsize{12}{16}\selectfont\(\displaystyle x = f, \quad y = \phi, \quad z = \psi;\)} \(\Delta_x . F\) the discriminant of \(F\) regarded as a quantic in \(x\) and 1; \(J(\phi, \psi)\) the Jacobian of \(\phi\), \(\psi\); \(R\) the result of eliminating \(\phi\), \(\psi\)\Sic{576} between \par\vskip4pt{\fontsize{12}{16}\selectfont\(\displaystyle y = \phi, \quad z = \psi, \quad J(\phi, \psi) = 0;\)} \(Q\) the product of all the homogeneous linear functions of \(y\), \(z\) which vanish at the double points of \(F\); then I say (and the proof is all but self-evident) \(\Delta_x . F = R . Q^2\).}}
\SourceLine{\emph{Philosophical Magazine}, \textsc{xxxvi}. (1868), pp. 459--466.}
\textsc{Since} the appearance of the former Note on this subject, I have enjoyed the inestimable advantage of securing the cooperation of my all-accomplished and omni-capable friend Mr Spottiswoode, to whose kindness and skill my readers are indebted for the beautiful figures given in the following pages, which I shall proceed briefly to describe, and which, as far as I can learn, offer the first examples of the actual visible representation of any derived involutes of the circle beyond those of the first order. I propose, for want of a better word, provisionally to give the name of Cyclodes (suggested by Professor Cayley) to these spirals. They may be considered a genus of a more general class of spirals which I propose to name algebraical spirals, defined by the condition that the perpendicular on the tangent from a certain fixed point (which may be termed its pole) is a rational algebraical function of the angle of contingence; so that a cyclode may be said to be an \emph{integral} algebraical spiral, that is one in which the perpendicular on the tangent becomes a rational integral function of the angle of contingence.

I find in a certain question, presently to be alluded to, the theory of the class so indisputably bound up with that of the genus, as to persuade me of the importance of the theory of the former being gone into by someone who has leisure for the investigation, and of the desirableness of an organic description being discovered or devised for the rational fractional case. The peculiar feature of the cyclode class is the absence of points of inflection, real or imaginary. The cusps of cyclodes are strictly analogous to the asymptotes in algebraical curves, like them entering and disappearing in pairs, creating \NFolio{S2}{642}partial interruptions of continuity, and thus separating the curve into distinct branches\Fn{Parallelism for cyclodes bears some analogy to projection for algebraic curves, and operates in the way of addition or diminution upon the cusps as the latter process does upon the asymptotes.}. In the same way as the order of an algebraical curve is determined by the number of its intersections with any right line, so that of any such spiral may be characterized by half the number of its intersections with \NFolio{S2}{643}any circle having its centre at the pole. When the rational fraction which expresses the value of the perpendicular is of the degree \(m\) in the numerator and \(n\) in the denominator, the order will thus become the \emph{dominant} of the two quantities \(m + n\), \(2n\).

\FigLine{\Fig{S2_642a}{Fig. 1.}}
\FigLine{\Fig{S2_642b}{Fig. 2.}}
Figs. 1, 2, 4, 5, exhibit examples of cyclodes of the first, second, and third orders, distinguished respectively, where required, by the number

\FigLine{\Fig{S2_643a}{Fig. 3.}}
1. Triple tangent.

2. Double tangent passes through Cusp.

3. Double tangents coincide. of accompanying dotted lines\Fn{In figs. 5 and 3, which refer to cyclodes of the second order exclusively, it has not been thought necessary to adjoin the dotted lines.}. Let us consider more closely those of the second order, which separate themselves into two classes, the cusped and \NFolio{S2}{644}uncusped. The cusped class are the analogues of the hyperbola, the uncusped class of the ellipse, and the very remarkable secondary cyclode whose tail (to use the late Dr Whewell's expression) is zero, and which may be termed the natural one of the order, is the analogue of the parabola. In the former Note I spoke of “points of retrocession”; instead of points of retrocession, I propose to call these “points of radiation” or “radiant-points”; the intervention of the cusps prevents the happening of the supposed “retrocession” at such points. This error illustrates the danger of, so to say, fighting in the dark, that is, reasoning from general mental impressions in the absence of all suggestive visible representation of geometrical forms\Fn{I believe I am correct in saying that in like manner a mistake made by Steiner in his description of a surface viewed only by himself “in the depths of his inner consciousness,” was first discovered by Professor Kummer after the construction of an actual model. So impossible is it to \emph{prove demonstration}, and to make oneself absolutely safe against the fallacy of ignoring entities on the one hand, or unduly assuming their existence on the other.}.

\FigLine{\Fig{S2_643b}{Fig. 4.}\hfil\hfil\Fig{S2_643c}{Fig. 5.}}
Let us compare the cusped cyclodes of the second order in figs. 2, 4, where the \emph{tail}\Fn{In general the \emph{tail} is the distance of the cusp of the first involute from the corresponding points of the involutes successively engendered therefrom.} is negative, with the \emph{natural} one in fig. 1, for which this tail is zero. It is interesting and instructive to trace the passage from the one to the other by following the fortunes of the double tangents, which in the figs. 2 and 4 will be seen to connect the sort of Moorish arch that constitutes the middle finite branch with each of the adjoining infinite branches.

How is either of such double tangents to be determined? At the two points where it meets the curve the angle of contingence is not the same, but has increased by \(180°\) in passing from the one to the other. Accordingly \(p\), the perpendicular, if represented by \(F\phi\) when the double tangent is regarded as a tangent at one point, will be represented by \(-F(\phi + \pi)\) when that line is regarded as a tangent at the other point of contact, and the equation for finding \(\phi\) becomes \(F\phi + F(\phi + \pi) = 0\). Thus we see incidentally that \(p\) must become zero, that is that a point of a radiation\Sic{577} must necessarily exist somewhere between the two points of contact. And here I may remark incidentally that this throws light on the notable equation, applicable to any curves whatever,
\[\frac{ds}{d\phi} = p + \frac{d^2p}{d\phi^2};\]
for \(\frac{d^2p}{d\phi^2}\), by virtue of the remark made in a footnote to the former paper on this subject, is the perpendicular to a tangent to the second evolute at a point corresponding to that, in the curve itself, for which \(p\) is the perpendicular to the tangent; but at corresponding points in a curve and its second evolute, the tangents, although parallel in \emph{direction}, are opposite \NFolio{S2}{645}in \emph{flow}. Hence \(p + \frac{d^2p}{d\phi^2}\) \(\left(\text{and not } p - \frac{d^2p}{d\phi^2}\right)\) is the distance between these two tangents; and it is obvious that such distance is identical with the radius of curvature corresponding to the perpendicular \(p\); so that, viewed in this light, the differential equation above written is reduced to a \emph{truism}. Returning to our cyclode of the second order, we may write its equation under the form
\[p = \frac{a}{1 . 2}(\phi^2 - \gamma),\]
where \(a\) is the radius of the base-circle, \(\phi\) is zero at the apse, that is the point which divides the curve into two equal and symmetrical branches. Hence to find the nearest double tangent\Fn{For of course we may write in general \[(\phi^2 - \gamma) + [\{\phi + (2i + 1)\pi\}^2 - \gamma] = 0,\] \(i\) being any integer, and \(\phi\) will give the direction of a double tangent.} we have
\[\phi^2 - \gamma + (\phi + \pi)^2 - \gamma = 0.\]

Putting \(\phi + \frac{\pi}{2} = \psi\), this equation becomes
\[\psi^2 = \gamma - \frac{\pi^2}{4}.\]
The \emph{tail} of the secondary cyclode (say \(\tau\)) is obviously the distance of the apse (in respect of the centre) from the node\Sic{578} of the parent first cyclode; and its length is \(\frac{a}{2}(\gamma - 2)\), the distance of the apse from the centre being \(\frac{a}{2}\gamma\). As \(\gamma\) increases\Sic{579} towards 2, \(\psi\) decreases; that is, either double tangent tends more and more towards the horizontal; the Moorish arch therefore sinks, and the adjoining haunches rise until when \(\phi = 0\), that is \(\gamma = \frac{\pi^2}{2}\), the two double tangents are in direct opposition and merge into a triple tangent touching the arch at its centre.

As \(\gamma\) continues to decrease by \(\phi\) becoming negative, the central arc sinks below the level of the adjoining branches, and the double tangents slope more and more towards its extremities, until at length they pass through the cusps; when this takes place the tangent to the second cyclode becomes perpendicular to the parent cyclode, and consequently touches the originating circle so that \(p = - a\), that is
\[\frac{a}{2}(\phi^2 - \gamma) = - a,\]
that is
\[\left(\psi - \frac{\pi}{2}\right)^2 - \psi^2 - \frac{\pi^2}{4} = - 2,\]
that is
\[\psi = \frac{2}{\pi}, \quad \gamma = \frac{\pi^2}{4} + \frac{4}{\pi^2}, \quad \tau = \frac{a}{2}\left(\frac{\pi}{2} - \frac{2}{\pi}\right)^2.\]

\NFolio{S2}{646}As \(\gamma\) goes on decreasing, the double tangents quit the Moorish arch altogether and connect the two infinite branches, which turn their protuberances towards each other more and more, until finally they touch and the double tangents coincide. This happens when \(\phi = - \frac{\pi}{2}\), that is \(\gamma = \frac{\pi^2}{4}\).

As the tail goes on still to decrease, the double tangents become imaginary, the infinite branches intersect and cut out a lune, one extremity of which, the two cusps of the cyclode under consideration, and the cusp of the parent cyclode, together form a quadrangle, which continually contracts its dimension until finally it vanishes with the tail and the central arc, and the four points merge into the remarkable \emph{round} point indicated in fig. 1, corresponding to the parabolic or transition case between the cusped and uncusped species. This paradoxical point is a mere creature of the reason, and can by no effort be made sensible to the understanding. Observe that, in this point, the curve dips its beak, so to say, into the cusp of the parent first involute, and yet touches the original circle. Professor Cayley informs me he has met with the same kind of point in an investigation into the form of the parallels to an ellipse, and proposes to call it a triangular point, as consisting of the union of a node and two cusps. At this point, in the case before us, we have
\[p = \frac{a\phi^2}{2} - a, \quad \frac{ds}{d\phi} = p + p'' = \frac{a\phi^2}{2};\]
so that, it will be observed, \(\frac{d^2s}{d\phi^2}\), as well as \(\frac{ds}{d\phi}\), vanishes when \(\phi\) is made zero.

This gives me occasion to make a remark which I do not remember having seen in the text-books, namely, that for any curve, while \emph{in general} \(\frac{ds}{d\phi} = 0\) indicates the existence of a cusp, this law is subject to the exception that if a succession of such derivatives
\[\frac{ds}{d\phi}, \quad \frac{d^2s}{d\phi^2}, \quad \frac{d^3s}{d\phi^3}, \ldots\]
all vanish simultaneously, there will not be a cusp in fact unless the last of the series is of an \emph{odd} order.

Fig. 5\Sic{580} exhibits the critical cases (1) of the double tangents in opposition, (2) on the point of quitting the central branch, (3) in coincidence. Mr Spottiswoode informs me that this figure has not been drawn with the same attention to mechanical exactitude as the other figures.

In fig. 5 are seen examples of the uncusped species. The Norwich spiral (of which a word or two more presently) belongs to this species, but is not drawn; its apse lies midway between the centre of the circle and the cusp of \NFolio{S2}{647}the first cyclode. In fig. 2 is seen an example of a symmetrical tricuspidal cyclode of the third order; in fig. 4, of a unicuspidal cyclode of the same order, where a loop replaces the missing cusps.

To return to the Norwich spiral; its radius of curvature \(\rho\) has been shown in the preceding rule\Sic{581} to be always equal to its radius vector \(r\), reckoned from the centre of the circle. Now it is easy to see that whilst \(\int d\phi \rho\) represents the arc of any curve, \(\int d\phi r\) will represent the corresponding arc of its first pedal; so that the spiral in question possesses the remarkable property (capable, one would think, of some practical kinematic application) that these two arcs always remain equal to each other. More generally, if \(p^2 + p'^2\)\Fn{It will be remembered that \(r^2 = p^2 + p'^2\). I may remark incidentally that this equation enables us to extend the well-known one, \(p^2 = r^2 - a^2\), applicable to the first cyclode: the general theorem which includes this as a particular case is obviously \[p^2 = r^2 - r'^2 + r''^2 + \ldots \pm a^2,\] \(p\) being the perpendicular on the tangent of a cyclode of any order, and \(r\), \(r'\), \(r''\), \(\ldots\) the distances of the corresponding points in the cyclode and its successive evolutes from the centre of the originating circle.}, where \(p\) is a rational integral function of \(\phi\), and \(p'\) its first derivative in respect to \(\phi\), is a perfect square, the arc of the curve and of its pedal will always remain algebraically related. Here, then, we are led to consider the possibility of satisfying this diophantine condition for cyclodes beyond the second order. At a first glance the problem might seem to be impossible. For if the condition is satisfied by \(p = F\phi\), a rational integral quantic in \(\phi\) of the order \(n\), it obviously will be satisfied also by \(F(\phi + \lambda)\), \(\lambda\) being an arbitrary constant; and consequently we have only \((n - 1)\) and not \(n\) disposable constants (or ratios) wherewith to satisfy the \(n\) conditions involved in a function of \(\phi\) of order \(2n\) being a perfect square.

This objection, however, is only apparent, and may at once be seen so to be, at all events as regards cyclodes of an even order---say, of order \(2m\). For we may suppose
\[p = F(\phi + \lambda)\{f(\phi + \lambda)\}^2\Sic{582},\]
a quantic of the order \(m\) in \((\phi + \lambda)^2\), then
\[F^2 + F'^2 = f^2 + 4(\phi + \lambda)^2 f'^2\]
is a quantic of the order \(2m\) in \((\phi + \lambda)^2\), and the \(m\) disposable constants in \(f\) are sufficient to make this a perfect square. Thus, then, the \(n\) conditions are not absolutely incompatible. Still the disproof of the incompatibility might \emph{seem} to involve the necessity of \(F\) being a function of \((\phi + \lambda)^2\), that is of the cyclode being of the symmetrical kind. Moreover, if the problem be attacked by a direct exoscopic method for cyclodes of the second, fourth, and sixth orders, it will be found that the only cyclodes which possess the required property \NFolio{S2}{648}\emph{are} of the symmetrical kind, namely, for the second order, \(p = \frac{a}{2}(\phi^2 - 1)\), for the fourth, \(p = \frac{a}{2}(\phi^2 - 4)^2\), and for the sixth,
\[p = \frac{a}{2}(\phi^2 - 9)^3\FnM{en252}, \text{ or } p = \frac{a}{2}(\phi^2 - 9)(\phi^2 - 36)^2.\]\FnT{en252}{It is very easy to see that there is always one \emph{reducible} symmetrical cyclode of the order \(2m\) defined by the equation \[p = \frac{a}{(2m)!}(\phi^2 - m^2)^m,\] corresponding to which \[r = \frac{a}{(2m)!}(\phi^2 - m^2)^{m-1}(\phi^2 + m^2).\] Thus, when \(m = 2\), \[\begin{aligned} p &= \frac{a}{24}(\phi^2 - 4)^2, \\ r &= \frac{a}{24}(\phi^4 - 16); \end{aligned}\] when \(\phi = 0\), we have \[p = \frac{2a}{3}, \quad p' = 0, \quad p'' = - \frac{2a}{3};\] whence we may derive the following construction:---Draw an \emph{uncusped} secondary cyclode with a tail equal to one-third of the radius; unwind from this a ternary cyclode beginning from the apse, which will become a cusp in the cyclode so engendered; and from this last cyclode, beginning at its cusp, again unwind a new cyclode, which will possess a \emph{triangular} point at the apse of its atavian secondary cyclode. This will be a quartic reducible cyclode, and, as regards \emph{form} (irrespective of position and magnitude), the only one that exists. By the way, it may be noticed that a system of coordinates consisting of the vectorial angle and angle of contingence furnishes what may be termed a \emph{form} equation, that is, one in which actual magnitude is ignored. Thus, for example, \(\tan\theta = k \tan\phi\) is the \emph{form} equation to a conic.}
The inference, then, might appear to be almost irresistible as to the necessity of the symmetrical form holding good. But it is \emph{not} so; \emph{it is} true that only cyclodes of \emph{even} orders are reducible, that is capable of giving \(r\) as a \emph{rational} integral function of \(\phi\); but after the sixth order, that is beginning with the eighth, non-symmetrical reducible cyclodes come into existence, and, as the order rises, become infinitely more numerous than those of the symmetrical kind.

Calling \(2m\) the order, every distinct mode of making the partitions of numbers expressed by the two simultaneous equations
\[\left\{\begin{aligned} x_1 + x_2 + \ldots + x_i &= m \\ y_1 + y_2 + \ldots + y_i &= m \end{aligned}\right\},\]
where \(i\) takes all possible values, gives rise to a system of equations yielding in general many solutions; and it is only when \(x_1 = y_1\), \(x_2 = y_2\), \(\ldots\), \(x_i = y_i\) that the solutions are of the symmetrical kind. Moreover, even in that case, in \emph{general}, and subject only to rare cases of exception, the reducing system of equations gives two distinct groups of solutions, one corresponding to \NFolio{S2}{649}symmetrical and the other to non-symmetrical cyclodes\Fn{It is to be understood that every \(x\) and \(y\) must be an \emph{actual} integer, \emph{zero} being for this purpose to be regarded, not as a number, but as a negation of number. Furthermore, if the \(x\) and \(y\) numbers are not only respectively equal each to each, but have all the same value (as for example, \emph{unity}), the corresponding system of equations become \emph{incompatible}; or, to speak more philosophically, the order of the system becomes \emph{zero}, which here \emph{per contra} ought to be regarded as a number rather than as a negation of number; for the order of the system of equations is always lowered, not only by every \(x\) becoming equal to every \(y\), but also by any number of \(x\)'s or of \(y\)'s becoming equal to each other; so that the order of the system sinking to zero, in consequence of all the \(x\)'s and all the \(y\)'s becoming equal, is only an extreme instance of this general law. If we go to the wider case of algebraical spirals, where \(p = \frac{f(\phi)}{F(\phi)}\), the difference between the degrees of \(f\) and \(F\) being still an even integer \(2m\), where \(m\) is positive or negative, and require \(p^2 + \left(\frac{dp}{d\phi}\right)^2\) to be made a perfect square, precisely the same method of solution is applicable as when \(F\) is of the degree zero. If we call the degrees of \(f\) and \(\phi\Sic{583}\) \(\kappa\) and \(k\Sic{584}\) respectively, so that \(\kappa - q = 2m\), we have to make \[\begin{aligned} x_1 + x_2 + \ldots + x_{\epsilon} - \xi_1 - \xi_2 - \ldots - \xi_{\eta} &= m, \\ y_1 + y_2 + \ldots + y_{\lambda} - \eta_1 - \eta_2 - \ldots - \eta_{\mu} &= m, \end{aligned}\] \(\epsilon + \eta = \lambda + \mu = i\), where \(i\) takes all possible values, \[\begin{aligned} x_1 + x_2 + \ldots + x_{\epsilon} + y_1 + y_2 + \ldots + y_{\lambda} &= \kappa, \\ \xi_1 + \xi_2 + \ldots + \xi_{\eta} + \eta_1 + \eta_2 + \ldots + \eta_{\mu} &= q. \end{aligned}\] Every such system of partitions gives rise to a system of equations containing solutions of the diophantine problem in question, that is, the problem of making \(r\) a rational function of \(\phi\). When the degree of \(p\) in \(\phi\), that is, \(\kappa - q\) (and consequently \(m\)) is zero, the order of all the equation-systems undergoes a marked depression.}. This wonderful theory, this outlying and unexplored region of geometry, in which the two great continents of algebra and arithmetic trend towards and come into contact at more than one point with one another, forms the subject of a communication to be brought by the author of this Note before the Mathematical Society of London, simultaneously and under the same roof with Mr Norman Lockyer's announcement to the Royal Society of his equally, but not more surprising and certain to be prolific discovery of the sun's unsuspected chromosphere, the analogue of the ocean of forms of which the isolated power-forms \([(\phi^2 - n^2)^n]\) correspond to the piled-up rose-coloured prominences.

\UnitStart{100}{PAPER 100}{100. Presidential Address to Section ‘A’ of the British Association}
\NFolio{S2}{650}\PaperTitle{Presidential Address to Section ‘A’ of the British Association}
\SourceLine{\emph{Exeter British Association Report} (1869), pp. 1--9.\Fn{The Address was also reprinted by the Author in a volume issued by Longmans, Green and Co., London, 1870, of which the earlier portion deals with the Laws of Verse. Some additional notes to the Address there given are reproduced at the end of this volume.}}
\noindent \textsc{Ladies and Gentlemen},---

A few days ago I noticed in a shop window the photograph of a Royal mother and child, which seemed to me a very beautiful group; on scanning it more closely, I discovered that the faces were ordinary, or, at all events, not much above the average, and that the charm arose entirely from the natural action and expression of the mother stooping over and kissing her child which she held in her lap; and I remarked to myself that the homeliest features would become beautiful when lit up by the rays of the soul---like the sun “gilding pale streams with heavenly alchemy.” By analogy, the thought struck me that if a man would speak naturally and as he felt on any subject of his predilection, he might hope to awaken a sympathetic interest in the minds of his hearers; and, in illustration of this, I remembered witnessing how the writer of a well-known article in the \emph{Quarterly Review} so magnetized his audience at the Royal Institution by his evident enthusiasm that, when the lecture was over and the applause had subsided, some ladies came up to me and implored me to tell them what they should do to get up the Talmud; for that was what the lecture had been about.

Now, as I believe that even Mathematics are not much more repugnant than the Talmud to the common apprehension of mankind, and I really love my subject, I shall not quite despair of rousing and retaining your attention for a short time if I proceed to read (as, for greater assurance against breaking down, I shall beg your permission to do) from the pages I hold in my hand.

It is not without a feeling of surprise and trepidation at my own temerity that I find myself in the position of one about to address this numerous and distinguished assembly. When informed that the Council of the British Association had it in contemplation to recommend me to the General Committee to fill the office of President of the Mathematical and Physical \NFolio{S2}{651}Section, the intimation was accompanied with the tranquilizing assurance that it would rest with myself to deliver or withhold an address as I might think fit, and that I should be only following in the footsteps of many of the most distinguished of my predecessors were I to resolve on the latter course.

Until the last few days I had made up my mind to avail myself of this option, by proceeding at once to the business before us without troubling you to listen to any address, swayed thereto partly by a consciousness of the very limited extent of my oratorical powers, partly by a disinclination, in the midst of various pressing private and official occupations, to undertake a kind of work new to one more used to thinking than to speaking (to making mathematics than to talking about them), and partly and more especially by a feeling of my inadequacy to satisfy the expectations that would be raised in the minds of those who had enjoyed the privilege of hearing or reading the allocution (which fills me with admiration and dismay) of my gifted predecessor, Dr Tyndall, a man in whom eloquence and philosophy seem to be inborn, whom Science and Poetry woo with an equal spell\Fn{So it is said of Jacobi, that he attracted the particular attention and friendship of Böckh, the director of the philological seminary at Berlin, by the zeal and talent he displayed for philology, and only at the end of two years' study at the University, and after a severe mental struggle, was able to make his final choice in favour of mathematics. The relation between these two sciences is not perhaps so remote as may at first sight appear, and indeed it has often struck me that metamorphosis runs like a golden thread through the most diverse branches of modern intellectual culture, and forms a natural link of connexion between subjects in their aims so unlike as Grammar, Ethnology, Rational Mythology, Chemistry, Botany, Comparative Anatomy, Physiology, Physics, Algebra, Music, all of which, under the modern point of view, may be regarded as having morphology for their common centre. Even singing, I have been told, the advanced German theorists regard as being strictly a development of recitative, and infer therefrom that no essentially new melodic themes can be invented until a social cataclysm, or the civilization of some at present barbaric races, shall have created new necessities of expression and called into activity new forms of impassioned declamation.}, and whose ideas have a faculty of arranging themselves in forms of order and beauty as spontaneously and unfailingly as those crystalline solutions from which, in a striking passage of his address, he drew so vivid and instructive an illustration.

From this lotus-eater's dream of fancied security and repose I was rudely awakened by receiving from the Editor of an old-established journal in this city a note containing a polite but peremptory request that I should, at my earliest convenience, favour him with a “copy of the address I proposed to deliver at the forthcoming Meeting.” To this invitation, my first impulse was to respond very much in the same way as did the “Needy knife-grinder” of the \emph{Antijacobin}, when summoned to recount the story of his wrongs to his republican sympathizer, “Story, God bless you, I have none to tell, Sir!” “Address, Mr Editor, I have none to deliver.”

I have found, however, that increase of appetite still grows with what it feeds on, that those who were present at the opening of the Section last year, \NFolio{S2}{652}and enjoyed my friend Dr Tyndall's melodious utterances, would consider themselves somewhat ill-treated if they were sent away quite empty on the present occasion, and that, failing an address, the Members would feel very much like the guests at a wedding-breakfast where no one was willing or able to propose the health of the bride and bridegroom.

Yielding, therefore, to these considerations and to the advice of some officially connected with the Association, to whose opinions I feel bound to defer, and unwilling also to countenance by my example the too prevailing opinion that mathematical pursuits unfit a person for the discharge of the common duties of life and cut him off from the exercise of Man's highest prerogative, “discourse of reason and faculty of speech divine,”---rather, I say, than favour the notion that we Algebraists (who regard each other as the flower and salt of the earth) are a set of mere calculating-machines endowed with organs of locomotion, or, at best, a sort of poor visionary dumb creatures only capable of communicating by signs and symbols with the outer world, I have resolved to take heart of grace and to say a few words, which I hope to render, if not interesting, at least intelligible, on a subject to which the larger part of my life has been devoted.

The President of the Association, Prof. Stokes, is so eminent alike as a mathematician and physicist, and so distinguished for accuracy and extent of erudition and research, that I felt assured I might safely assume he would, in his Address to the Association at large, take an exhaustive survey, and render a complete account of the recent progress and present condition and prospects of Mathematical and Physical Science. This consideration narrowed very much and brought almost to a point the ground available for me to occupy in this Section; and as I cannot but be aware that it is as a cultivator of pure mathematics (the subject in which my own researches have chiefly, though by no means exclusively lain\Fn{My first printed paper was on Fresnel's Optical Theory, published in the \emph{Philosophical Magazine}; my latest contribution to the \emph{Philosophical Transactions} is a memoir on the “Rotation of a Free Rigid Body.” There is an old adage, “purus mathematicus, purus asinus.” On the other hand, I once heard the great Richard Owen say, when we were opposite neighbours in Lincoln's-Inn Fields (doves nestling among hawks), that he would like to see \emph{Homo Mathematicus} constituted into a distinct subclass, thereby suggesting to my mind sensation, perception, reflection, abstraction, as the successive stages or phases of protoplasm on its way to being made perfect in Mathematicised Man. Would it sound too presumptuous to speak of perception as a quintessence of sensation, language (that is, communicable thought) of perception, mathematic of language? We should then have four terms differentiating from inorganic matter and from each other the Vegetable, Animal, Rational, and Supersensual modes of existence.}) that I have been placed in this Chair, I hope the Section will patiently bear with me in the observations I shall venture to make on the nature of that province of the human reason and its title to the esteem and veneration with which, through countless ages it has \NFolio{S2}{653}been and, so long as Man respects the intellectual part of his nature, must ever continue to be regarded\Fn{Mr Spottiswoode favoured the Section, in his opening address, with a combined history of the progress of Mathematics and Physics; Dr Tyndall's address was virtually on the limits of Physical Philosophy; the one here in print is an attempted faint adumbration of the nature of Mathematical Science in the abstract. What is wanting (like a fourth sphere resting on three others in contact) to build up the Ideal Pyramid is a discourse on the Relation of the two branches (Mathematics and Physics) to, their action and reaction upon, one another, a magnificent theme with which it is to be hoped some future President of Section A will crown the edifice and make the Tetralogy (symbolizable by \(A+A'\), \(A\), \(A'\), \(A.A'\)) complete.}.

It is said of a great party leader and orator in the House of Lords that, when lately requested to make a speech at some religious or charitable (at all events a non-political) meeting, he declined to do so on the ground that he could not speak unless he saw an adversary before him---somebody to attack or reply to. In obedience to a somewhat similar combative instinct, I set to myself the task of considering certain recent utterances of a most distinguished member of this Association, one whom I no less respect for his honesty and public spirit than I admire for his genius and eloquence\Fn{Although no great lecture-goer, I have heard three lectures in my life which have left a lasting impression as masterpieces on my memory---Clifford on Mind, Huxley on Chalk, Dumas on Faraday.}, but from whose opinions on a subject which he has not studied I feel constrained to differ. Goethe has said---

\Center{“Verständige Leute kannst du irren sehn}
\Center{In Sachen, nämlich, die sie nicht verstehn.”}
\noindent \emph{Understanding people you may see erring---in those things, to wit, which they do not understand.}

I have no doubt that had my distinguished friend, the probable President-elect of the next Meeting of the Association, applied his uncommon powers of reasoning, induction, comparison, observation, and invention to the study of mathematical science, he would have become as great a mathematician as he is now a biologist; indeed he has given public evidence of his ability to grapple with the practical side of certain mathematical questions; but he has not made a study of mathematical science as such, and the eminence of his position and the weight justly attaching to his name render it only the more imperative that any assertions proceeding from such a quarter, which may appear to me erroneous, or so expressed as to be conducive to error, should not remain unchallenged or be passed over in silence\Fn{In his \emph{éloge} of Daubenton, Cuvier remarks, “Scholars always judge works outside their own field just as ordinary people do.”\QMark{q1}}.

He says “mathematical training is almost purely deductive. The mathematician starts with a few simple propositions, the proof of which is so obvious that they are called self-evident, and the rest of his work consists of \NFolio{S2}{654}subtle deductions from them. The teaching of languages, at any rate as ordinarily practised, is of the same general nature---authority and tradition furnish the data, and the mental operations are deductive.” It would seem from the above somewhat singularly juxtaposed paragraphs that, according to Prof. Huxley, the business of the mathematical student is from a limited number of propositions (bottled up and labelled ready for future use) to deduce any required result by a process of the same general nature as a student of language employs in declining and conjugating his nouns and verbs---that to make out a mathematical proposition and to construe or parse a sentence are equivalent or identical mental operations. Such an opinion scarcely seems to need serious refutation. The passage is taken from an article in \emph{Macmillan's Magazine} for June last, entitled “Scientific Education---Notes of an After-dinner Speech,” and I cannot but think would have been couched in more guarded terms by my distinguished friend had his speech been made \emph{before} dinner instead of \emph{after.}

The notion that mathematical truth rests on the narrow basis of a limited number of elementary propositions from which all others are to be derived by a process of logical inference and verbal deduction, has been stated still more strongly and explicitly by the same eminent writer in an article of even date with the preceding in the \emph{Fortnightly Review}, where we are told that “Mathematics is that study which knows nothing of observation, nothing of experiment, nothing of induction, nothing of causation.” I think no statement could have been made more opposite to the undoubted facts of the case, that mathematical analysis is constantly invoking the aid of new principles, new ideas, and new methods, not capable of being defined by any form of words, but springing direct from the inherent powers and activity of the human mind, and from continually renewed introspection of that inner world of thought of which the phenomena are as varied and require as close attention to discern as those of the outer physical world (to which the inner one in each individual man may, I think, be conceived to stand in somewhat the same general relation of correspondence as a shadow to the object from which it is projected, or as the hollow palm of one hand to the closed fist which it grasps of the other), that it is unceasingly calling forth the faculties of observation and comparison, that one of its principal weapons is induction, that it has frequent recourse to experimental trial and verification, and that it affords a boundless scope for the exercise of the highest efforts of imagination and invention.

Lagrange, than whom no greater authority could be quoted, has expressed emphatically his belief in the importance to the mathematician of the faculty of observation; Gauss has called mathematics a science of the eye, and in conformity with this view always paid the most punctilious attention to preserve his text free from typographical errors; the ever to be lamented \NFolio{S2}{655}Riemann has written a thesis to show that the basis of our conception of space is purely empirical, and our knowledge of its laws the result of observation, that other kinds of space might be conceived to exist subject to laws different from those which govern the actual space in which we are immersed, and that there is no evidence of these laws extending to the ultimate infinitesimal elements of which space is composed. Like his master Gauss, Riemann refuses to accept Kant's doctrine of space and time being forms of intuition, and regards them as possessed of physical and objective reality. I may mention that Baron Sartorius von Waltershausen (a member of this Association) in his biography of Gauss (“Gauss zu Gedächtniss”), published shortly after his death, relates that this great man used to say that he had laid aside several questions which he had treated analytically, and hoped to apply to them geometrical methods in a future state of existence, when his conceptions of space should have become amplified and extended; for as we can conceive beings (like infinitely attenuated bookworms\Fn{I have read or been told that eye of observer has never lighted on these depredators, living or dead. Nature has gifted me with eyes of exceptional microscopic power, and I can speak with some assurance of having repeatedly seen the creature wriggling on the learned page. On approaching it with breath or finger-nail it stiffens out into the semblance of a streak of dirt, and so eludes detection.} in an infinitely thin sheet of paper) which possess only the notion of space of two dimensions, so we may imagine beings capable of realising space of four or a greater number of dimensions\Fn{It is well known to those who have gone into these views that the laws of motion accepted as a fact suffice to prove in a general way that the space we live in is a flat or level space (a “homaloid”), our existence therein being assimilable to the life of the bookworm in an \emph{unrumpled page}: but what if the page should be undergoing a process of gradual bending into a curved form? Mr W. K. Clifford has indulged in some remarkable speculations as to the possibility of our being able to infer, from certain unexplained phenomena of light and magnetism, the fact of our level space of three dimensions being in the act of undergoing in space of four dimensions (space as inconceivable to us as our space to the supposititious bookworm) a distortion analogous to the rumpling of the page to which that creature's powers of direct perception have been postulated to be limited.}. Our Cayley, the central luminary, the Darwin of the English school of mathematicians, started and elaborated at an early age, and with happy consequences, the same bold hypothesis.

Most, if not all, of the great ideas of modern mathematics have had their origin in observation. Take, for instance, the arithmetical theory of forms, of which the foundation was laid in the diophantine theorems of Fermat, left without proof by their author, which resisted all the efforts of the myriad-minded Euler to reduce to demonstration, and only yielded up their cause of being when turned over in the blowpipe flame of Gauss's transcendent genius; or the doctrine of double periodicity, which resulted from the observation by Jacobi of a purely analytical fact of transformation; or Legendre's law of reciprocity; or Sturm's theorem about the roots of equations, which, as he informed me with his own lips, stared him in the face \NFolio{S2}{656}in the midst of some mechanical investigations connected with the motion of compound pendulums; or Huyghens' method of continued fractions, characterized by Lagrange as one of the principal discoveries of “that great mathematician, and to which he appears to have been led by the construction of his Planetary Automaton”; or the New Algebra, speaking of which one of my predecessors (Mr Spottiswoode) has said, not without just reason and authority, from this Chair, “that it reaches out and indissolubly connects itself each year with fresh branches of mathematics, that the theory of equations has almost become new through it, algebraic geometry transfigured in its light, that the calculus of variations, molecular physics, and mechanics” (he might, if speaking at the present moment, go on to add the theory of elasticity and the highest developments of the integral calculus) “have all felt its influence.”

Now this gigantic outcome of modern analytical thought, itself, too, only the precursor and progenitor of a future still more heaven-reaching theory, which will comprise a complete study of the interoperation, the actions and reactions, of algebraic forms (Analytical Morphology in its absolute sense), how did this originate? In the accidental observation by Eisenstein, some score or more years ago, of a single invariant (the Quadrinvariant of a Binary Quartic) which he met with in the course of certain researches just as accidentally and unexpectedly as M. Du Chaillu might meet a Gorilla in the country of the Fantees, or any one of us in London a White Polar Bear escaped from the Zoological Gardens. Fortunately he pounced down upon his prey and preserved it for the contemplation and study of future mathematicians. It occupies only part of a page in his collected posthumous works. This single result of observation (as well entitled to be so called as the discovery of Globigerinæ in chalk or of the Confoco-ellipsoidal structure of the shells of the Foraminifera), which remained unproductive in the hands of its distinguished author, has served to set in motion a train of thought and to propagate an impulse which have led to a complete revolution in the whole aspect of modern analysis, and whose consequences will continue to be felt until Mathematics are forgotten and British Associations meet no more.

I might go on, were it necessary, piling instance upon instance to prove the paramount importance of the faculty of observation to the process of mathematical discovery\Fn{Newton's Rule was to all appearance, and according to the more received opinion, obtained inductively by its author. My own reduction of Euler's problem of the Virgins (or rather one slightly more general than this) to the form of a question (or, to speak more exactly, a set of questions) in simple partitions was, strange to say, first obtained by myself inductively, the result communicated to Prof. Cayley, and proved subsequently by each of us independently, and by perfectly distinct methods.}. Were it not unbecoming to dilate on one's personal experience, I could tell a story of almost romantic interest about my \NFolio{S2}{657}own latest researches in a field where Geometry, Algebra, and the Theory of Numbers melt in a surprising manner into one another, like sunset tints or the colours of the dying dolphin, “the last still loveliest” (a sketch of which has just appeared in the \emph{Proceedings of the London Mathematical Society}\Fn{Under the title of “Outline Trace of the Theory of Reducible Cyclodes.”}), which would very strikingly illustrate how much observation, divination, induction, experimental trial, and verification, causation, too (if that means, as I suppose it must, mounting from phenomena to their reasons or causes of being), have to do with the work of the mathematician. In the face of these facts, which every analyst in this room or out of it can vouch for out of its\Sic{585} own knowledge and personal experience, how can it be maintained, in the words of Professor Huxley, who, in this instance, is speaking of the sciences as they are in themselves and without any reference to scholastic discipline, that Mathematics “is that study which knows nothing of observation, nothing of induction, nothing of experiment, nothing of causation”?

I, of course, am not so absurd as to maintain that the habit of observation of external nature will be best or in any degree cultivated by the study of mathematics, at all events as that study is at present conducted; and no one can desire more earnestly than myself to see natural and experimental science introduced into our schools as a primary and indispensable branch of education: I think that that study and mathematical culture should go on hand in hand together, and that they would greatly influence each other for their mutual good. I should rejoice to see mathematics taught with that life and animation which the presence and example of her young and buoyant sister could not fail to impart, short roads preferred to long ones, Euclid honourably shelved or buried “deeper than did ever plummet sound” out of the schoolboy's reach, morphology introduced into the elements of Algebra---projection, correlation, and motion accepted as aids to geometry---the mind of the student quickened and elevated and his faith awakened by early initiation into the ruling ideas of polarity, continuity, infinity, and familiarization with the doctrine of the imaginary and inconceivable.

It is this living interest in the subject which is so wanting in our traditional and mediaeval modes of teaching. In France, Germany, and Italy, everywhere where I have been on the Continent, mind acts direct on mind in a manner unknown to the frozen formality of our academic institutions\Sic{586} schools of thought and centres of real intellectual cooperation exist; the relation of master and pupil is acknowledged as a spiritual and a lifelong tie, connecting successive generations of great thinkers with each other in an unbroken chain, just in the same way as we read, in the catalogue of our French Exhibition, or of the Salon at Paris, of this man or that being the pupil of one great painter or sculptor and the master of another. When followed out in this spirit, there is no study in the world which brings into \NFolio{S2}{658}more harmonious action all the faculties of the mind than the one of which I stand here as the humble representative, there is none other which prepares so many agreeable surprises for its followers, more wonderful than the changes in the transformation-scene of a pantomime, or, like this, seems to raise them, by successive steps of initiation, to higher and higher states of conscious intellectual being.

This accounts, I believe, for the extraordinary longevity of all the greatest masters of the Analytical art, the Dii Majores of the mathematical Pantheon. Leibnitz lived to the age of 70; Euler to 76; Lagrange to 77; Laplace to 78; Gauss to 78; Plato, the supposed inventor of the conic sections, who made mathematics his study and delight, who called them the handles or aids to philosophy, the medicine of the soul, and is said never to have let a day go by without inventing some new theorems, lived to 82; Newton, the crown and glory of his race, to 85; Archimedes, the nearest akin, probably, to Newton in genius, was 75, and might have lived on to be 100, for aught we can guess to the contrary, when he was slain by the impatient and ill-mannered sergeant, sent to bring him before the Roman general, in the full vigour of his faculties, and in the very act of working out a problem; Pythagoras, in whose school, I believe, the word mathematician (used, however, in a somewhat wider than its present sense) originated, the second founder of geometry, the inventor of the matchless theorem which goes by his name, the precognizer of the undoubtedly mis-called Copernican theory, the discoverer of the regular solids and the musical canon, who stands at the very apex of this pyramid of fame, (if we may credit the tradition) after spending 22 years studying in Egypt, and 12 in Babylon, opened school when 56 or 57 years old in Magna Græcia, married a young wife when past 60, and died, carrying on his work with energy unspent to the last, at the age of 99. The mathematician lives long and lives young; the wings of his soul do not early drop off, nor do its pores become clogged with the earthy particles blown from the dusty highways of vulgar life.

Some people have been found to regard all mathematics, after the 47th proposition of Euclid, as a sort of morbid secretion, to be compared only with the pearl said to be generated in the diseased oyster, or, as I have heard it described, “une excroissance maladive de l'esprit humain.” Others find its justification, its “raison d'être,” in its being either the torch-bearer leading the way, or the handmaiden holding up the train of Physical Science; and a very clever writer in a recent magazine article, expresses his doubts whether it is, in itself, a more serious pursuit, or more worthy of interesting an intellectual human being, than the study of chess problems or Chinese puzzles. What is it to us, they say, if the three angles of a triangle are equal to two right angles, or if every even number is, or may be, the sum of two primes, or if every equation of an odd degree must have a real root. \NFolio{S2}{659}How dull, stale, flat, and unprofitable are such and such like announcements! Much more interesting to read an account of a marriage in high life, or the details of an international boat-race. But this is like judging of architecture from being shown some of the brick and mortar, or even a quarried stone of a public building, or of painting from the colours mixed on the palette, or of music by listening to the thin and screechy sounds produced by a bow passed haphazard over the strings of a violin. The world of ideas which it discloses or illuminates, the contemplation of divine beauty and order which it induces, the harmonious connexion of its parts, the infinite hierarchy and absolute evidence of the truths with which it is concerned, these, and such like, are the surest grounds of the title of mathematics to human regard, and would remain unimpeached and unimpaired were the plan of the universe unrolled like a map at our feet, and the mind of man qualified to take in the whole scheme of creation at a glance.

In conformity with general usage, I have used the word mathematics in the plural; but I think it would be desirable that this form of word should be reserved for the applications of the science, and that we should use mathematic in the singular number to denote the science itself, in the same way as we speak of logic, rhetoric, or (own sister to algebra\Fn{I have elsewhere (in my ‘Trilogy’ published in the \emph{Philosophical Transactions}) referred to the close connexion between these two cultures, not merely as having Arithmetic for their common parent, but as similar in their habits and affections. I have called “Music the Algebra of sense, Algebra the Music of the reason; Music the dream, Algebra the waking life,---the soul of each the same!”}) music. Time was when all the parts of the subject were dissevered, when algebra, geometry, and arithmetic either lived apart or kept up cold relations of acquaintance confined to occasional calls upon one another; but that is now at an end; they are drawn together and are constantly becoming more and more intimately related and connected by a thousand fresh ties, and we may confidently look forward to a time when they shall form but one body with one soul. Geometry formerly was the chief borrower from arithmetic and algebra, but it has since repaid its obligations with abundant usury; and if I were asked to name, in one word, the pole-star round which the mathematical firmament revolves, the central idea which pervades as a hidden spirit the whole corpus of mathematical doctrine, I should point to Continuity as contained in our notions of space, and say, it is this, it is this! Space is the \emph{Grand Continuum} from which, as from an inexhaustible reservoir, all the fertilizing ideas of modern analysis are derived; and as Brindley, the engineer, once allowed before a parliamentary committee that, in his opinion, rivers were made to feed navigable canals, I feel almost tempted to say that one principal reason for the existence of space, or at least one principal function which it discharges, is that of feeding mathematical invention. Everybody knows what a wonderful influence geometry has exercised in the hands of \NFolio{S2}{660}Cauchy, Puiseux, Riemann, and his followers Clebsch, Gordan, and others, over the very form and presentment of the modern calculus, and how it has come to pass that the tracing of curves, which was once to be regarded as a puerile amusement, or at best useful only to the architect or decorator, is now entitled to take rank as a high philosophical exercise, inasmuch as every new curve or surface, or other circumscription of space is capable of being regarded as the embodiment of some specific organized system of continuity\Fn{M. Camille Jordan's application of Dr Salmon's Eikosi-heptagram to Abelian functions is one of the most recent instances of this reverse action of geometry on analysis. Mr Crofton's admirable apparatus of a reticulation with infinitely fine meshes rotated successively through indefinitely small angles, which he applies to obtaining whole families of definite integrals, is another equally striking example of the same phenomenon.}.

The early study of Euclid made me a hater of Geometry, which I hope may plead my excuse if I have shocked the opinions of any in this room (and I know there are some who rank Euclid as second in sacredness to the Bible alone, and as one of the advanced outposts of the British Constitution) by the tone in which I have previously alluded to it as a school-book; and yet, in spite of this repugnance, which had become a second nature in me, whenever I went far enough into any mathematical question, I found I touched, at last, a geometrical bottom: so it was, I may instance, in the purely arithmetical theory of partitions; so, again, in one of my more recent studies, the purely algebraical question of the invariantive criteria of the nature of the roots of an equation of the fifth degree: the first inquiry landed me in a new theory of polyhedra; the latter found its perfect and only possible complete solution in the construction of a surface of the ninth order and the subdivision of its infinite content into three distinct natural regions.

Having thus expressed myself at much greater length than I originally intended on the subject, which, as standing first on the muster-roll of the Association, and as having been so recently and repeatedly arraigned before the bar of public opinion, is entitled to be heard in its defence (if anywhere) in this place,---having endeavoured to show what it is not, what it is, and what it is probably destined to become, I feel that I must enough and more than enough have trespassed on your forbearance, and shall proceed with the regular business of the Meeting.

Before calling upon the authors of the papers contained in the varied bill of intellectual fare which I see before me, I hope to be pardoned if I direct attention to the importance of practising brevity and condensation in the delivery of communications to the Section, not merely as a saving of valuable time, but in order that what is said may be more easily followed and listened to with greater pleasure and advantage. I believe that immense good may be done by the oral interchange and discussion of ideas which takes place in the Sections; but for this to be possible, details and long descriptions should be reserved for printing and reading, and only the general outlines and broad \NFolio{S2}{661}statements of facts, methods, observations, or inventions brought before us here, such as can be easily followed by persons having a fair average acquaintance with the several subjects treated upon. I understand the rule to be that, with the exception of the author of any paper who may answer questions and reply at the end of the discussion, no member is to address the Section more than once on the same subject, or occupy more than a quarter of an hour in speaking.

In order to get through the business set down in each day's paper, it may sometimes be necessary for me to bring a discussion to an earlier close than might otherwise be desirable, and for that purpose to request the authors of papers, and those who speak upon them, to be brief in their addresses. I have known most able investigators at these Meetings, and especially in this Section, gradually part company with their audience, and at last become so involved in digressions as to lose entirely the thread of their discourse, and seem to forget, like men waking out of sleep, where they were or what they were talking about. In such cases I shall venture to give a gentle pull to the string of the kite before it soars right away out of sight into the region of the clouds. I now call upon Dr Magnus to read his paper and recount to the Section his wondrous story on the Emission, Absorption, and Reflection of Obscure Heat\Fn{Curiously enough, and as if symptomatic of the genial warmth of the proceedings in which seven sages from distant lands (Jacobi, Magnus, Newton, Janssen, Morren, Lyman, Neumayer) took frequent part, the opening and concluding papers (each of surpassing interest, and a letting-out of mighty waters) were on Obscure Heat, by Prof. Magnus, and on Stellar Heat, by Mr Huggins.}.

\textsc{Postscript.}---The remarks on the use of experimental methods in mathematical investigation led to Dr Jacobi, the eminent physicist of St Petersburg, who was present at the delivery of the address, favouring me with the annexed anecdote relative to his illustrious brother C. G. J. Jacobi.

\QHere{q2}
“One day I was talking with my late brother about the need to check every observation by repeated experiments, even if it confirms the hypothesis, and he told me he had once discovered a very remarkable law in the theory of numbers, which he had scarcely any doubt was general. Yet out of an excess of caution, or rather just to do what was unnecessary, he decided to substitute an actual number, any one at all, for the general terms, a number he chose at random or, perhaps, by a kind of divination, for that number did in fact make his formula fail; every other number he tried confirmed that it held generally. Later he succeeded in proving that the number he had chosen at random belonged to a class of numbers that formed the only exception to the rule.

“This curious incident has stayed in my memory, but as it happened more than thirty years ago, I no longer remember the details.

\Right{“\textsc{M. H. Jacobi.}”}
“\textsc{Exeter}, 24. \emph{Août}, 1869.”

\UnitStart{101}{PAPER 101}{101. On Professor Christian Wiener's Stereoscopic Representation of the Cubic Eikosi-Heptagram}
\NFolio{S2}{662}\PaperTitle{On Professor Christian Wiener's Stereoscopic Representation of the Cubic Eikosi-Heptagram}
\SourceLine{\emph{Exeter British Association Report} (1869), p. 15.}
\textsc{The} author produced stereographic drawings sent over to him by Professor Christian Wiener, of Karlsruhe, of the famous complex of 27 right lines lying on a cubic surface, discovered by Salmon and rediscovered by Steiner. Dr Wiener, at the request of Professor Clebsch, of Heidelberg, had actually built up a suitable cubic surface, and marked the lines in colours upon it; from this model the stereograms produced had been photographed.

\UnitStart{102}{PAPER 102}{102. On the Successive Involutes to a Circle}
\PaperTitle{On the Successive Involutes to a Circle}
\SourceLine{\emph{Exeter British Association Report} (1869), p. 15.}
\textsc{The} author referred to his communication to the Section at the Meeting held last year at Norwich “On the General Theory of the Successive Involutes to a Circle now called Cyclodes,” and went on to give an account of a particular kind of cyclode, the simplest of their respective orders, which, from the lowering of the degree which takes place in their arco-radial equation, are termed reducible cyclodes. He referred to his researches for determining their number and groupings for any order of derivation, and to a new class of theorems in the Partition of Numbers in which these researches have eventuated.

A sketch of his conclusions is contained in a Number recently published of the \emph{Proceedings of the London Mathematical Society}, copies of which were distributed among the Members of the Section present.

\UnitStart{103}{PAPER 103}{103. Outline Trace of the Theory of Reducible Cyclodes, that is a Particular Family of Successive Involutes to a Circle whose Determination Depends on the Solution of an Algebraico-Diophantine Equation, and of the Number and Classification of the Forms of Such Family for any Given Order of Succession}
\NFolio{S2}{663}\PaperTitle{Outline Trace of the Theory of Reducible Cyclodes, that is a Particular Family of Successive Involutes to a Circle whose Determination Depends on the Solution of an Algebraico-Diophantine Equation, and of the Number and Classification of the Forms of Such Family for any Given Order of Succession\Fn{See \emph{Philosophical Magazine} (October and December, 1868) for preliminary notions on involutes in general and on the successive involutes to a circle. Attached to the second of these notes is a valuable plate containing beautifully drawn specimens of cyclodes of the first three orders, executed by Mr Spottiswoode.}\Fn{It may be right to mention that the results arrived at in the denumerational portion of this paper have been obtained almost exclusively by processes of observation, comparison, experiment, and induction, satisfying the sense of the perfect and beautiful; and consequently the theory must be regarded as essentially non-mathematical, it having been authoritatively laid down by a great naturalist and eminent public instructor in the \emph{Fortnightly Review} for June 1869, that Mathematics is “that study which knows nothing of observation, nothing of experiment, nothing of induction, nothing” [does any science know much?] “of causation.” Lagrange has expressed himself pointedly (in a passage which I cannot at the moment recall) in the very opposite sense to Professor Huxley; so certainly would Fermat, Euler, Gauss, Jacobi, Abel, Cauchy, Eisenstein, Kronecker, Plücker, Riemann, and the other great masters of our art, had their opinion on the subject been appealed to. In a subjective sense this paper owes its origin to my attention having been drawn by the Rev. James White, of Trinity Church, Woolwich, to Capt. Moncrieff's self-reversing gun-carriage, the rack in which for steadying and regulating the motion is the curve which would be traced on the plane of a wheel rolling on a rail by a point fixed on above or below the rail. When the point is level with the centre of the wheel, the curve traced is Archimedes' Spiral, when level with the rail the first Involute of the circle, and when midway between the rail and the centre a \emph{Square root} (in the quaternion sense) of that Second involute to the circle whose apse is midway between the centre of the circle and the cusp of the first involute, to which second involute or cyclode I have given the name of the Norwich Spiral, to mark the fact of its birth at the Meeting of the British Association held last year in that city. The theory has since grown upwards and outwards faster than I have been able to climb after it, like the \emph{bean-stalk} of profound significance in the well-known child's story. A very elegant and simple (because philosophically conceived) solution of the problem of finding the form of the rack (which I call a \emph{Convolute} to the circle, and which the Arsenal people mistakenly but naturally enough supposed to be a Cycloidal curve) was given by Mr White in the \emph{Educational Times} (\emph{vide} Reprint for latter half of 1868). The problem was originally proposed many years ago by Mr Earnshaw, as a Senate-House problem, suggested to him by seeing a boy trundle a wheel against a brick wall in the streets of Cambridge.}}
\SourceLine{\emph{Proceedings of the London Mathematical Society}, \textsc{ii}. (1869), pp. 137--160.}
\Center{La conquête de la vérité exige le concours harmonique de toutes les facultés humaines.}
\Right{\textsc{Albert Réville.}}
(1) \textsc{A cyclode} is the continued [\(n\)th] involute of a circle. The centre of the circle is the pole of the cyclode.

(2) If \(x\), \(y\) are the \emph{inclination} and \emph{polar distance} of the tangent to a cyclode, \(y=(x, 1)^n\) is its equation, where \(n\) is the number of unwindings, or, \NFolio{S2}{664}so to say, the order of the involution. When the radius of the circle is unity and the axis of reference is the line joining the pole to the cusp of the \((n-1)\)th evolute of the cyclode (that is the first involute of the generating circle), the coefficients of \(x^n\), \(x^{n-1}\) become 1 and 0 respectively. In what follows, it is to be understood that in general this simplified form is the one referred to.

(3) If \(r\) is radius, \(\rho\) radius of curvature, \(s\) length of arc reckoned from any origin on the curve,
\[\begin{gathered} r^2=y^2+\left(\frac{dy}{dx}\right)^2, \\ s=\int \rho dx=\int ydx+\frac{dy}{dx}. \end{gathered}\]
Hence every cyclode is rectifiable, \(s\) and \(r^2\) being unicursally related.

(4) The arco-radial equation is of the form \(F(s, r^2)=0\). When \(y^2+y'^2=\square\), \(s\) and \(r\) become unicursally related, so that
\[F(s, r^2)=\Phi(s, r)\Phi(s, -r),\]
and the cyclode is said to be \emph{reducible}\Fn{\(\sigma\) (the length of the arc of the pedal in respect of the pole) is \(\int dx.r\); so that \(s\), \(\sigma\), \(x\), \(y\), \(r\) are all unicursally related in the case of \emph{reducible} cyclodes. The equation in the text, \(y^2+\left(\frac{dy}{dx}\right)^2=\) a perfect square, is the algebraico-diophantine equation referred to in the title. A more general equation, towards the solution of which I have made a few steps, is the following--- \[y^2+y'^2=\eta^2+\lambda\eta'^2;\] but I do not at present perceive its geometrical bearing.}.

(5) Order is the degree of the parabolic function \((x, 1)^n\). Class is the number of distinct factors in \((x, 1)^n\), that is the number of \emph{distinct} tangents that can be drawn to a cyclode from its pole; for in the case of such tangents \(y=0\).

(6) Reducible cyclodes form a \emph{family}: the \emph{class} and the \emph{order} of every reducible cyclode must both be \emph{even.} They are of two \emph{kinds}, symmetrical and unsymmetrical. The simplified form for the symmetrical kind is \((x^2, 1)^\nu\). \NFolio{S2}{665}A symmetrical cyclode is divided into two equal and similar parts by the line joining the pole to the cusp of its \((n-1)\)th evolute. Non-symmetrical reducible cyclodes are left- and right-handed; they appear in pairs, the equations to the two of a pair being \(y=Fx\), \(y=F(-x)\) respectively.

(7) Let \(\nu\) be divided in all possible ways (say \(\omega\) ways) into a given number \(\mu\) of parts; let the \emph{partitionments} be \(P_1\), \(P_2\), \(\ldots P_\omega\). Then \((P_1, P_2, \ldots P_\omega)^2\) developed contains terms of the form \(P_j.P_j\), and of the form \(P_jP_k\), \(P_kP_j\). Every such binary combination may be called a \emph{Diptych} of a group of reducible cyclodes of order \(2\nu\) and class \(2\mu\); and the total of such groups will be the total of reducible cyclodes of order \(2\nu\) and class \(2\mu\). The sum of these totals for all classes from 2 to \(2\nu\) will be the \emph{ensemble} of reducible cyclodes of order \(2\nu\).

(8) The \emph{alæ} of a diptych are the two sets of terms which form its two sides. These \emph{alæ} will sometimes be represented as folded together, and sometimes expanded, as convenience may dictate. Under these \emph{alæ} each diptych, as will be seen, shelters a group or brood of cyclodes. The relation between the \emph{alæ} and the parabolic functions \((x, 1)^n\) of the reducible cyclodes proper to the \emph{diptych} is as follows. Suppose that
\[i, j, k, \ldots | i_1, j_1, k_1, \ldots\]
is the diptych. Then by hypothesis
\[i+j+k\ldots=i_1+j_1+k_1\ldots=\nu,\]
the semi-order.

\(i\), \(j\), \(k\ldots\) are the same in number (that number being \(\mu\) the semi-class) as \(i_1\), \(j_1\), \(k_1\), \(\ldots\)

\(y=UU_1\)\Fn{The \(U\) and \(U_1\) may be called the two alar constituents, or more simply the segments of the parabolic function appertaining to any reducible cyclode; and we see that the radial tangents (or tangent radii from the centre) of every such cyclode constitute two distinct groups corresponding to these segments.} is the equation to every cyclode proper to the given diptych, where
\[\begin{aligned} U&=(x+a)^i(x+b)^j(x+c)^k\ldots \\ U_1&=(x+a_1)^{i_1}(x+b_1)^{j_1}(x+c_1)^{k_1}\ldots \end{aligned}\]

To find \(a\), \(b\), \(c\), \(\ldots\); \(a_1\), \(b_1\), \(c_1\), \(\ldots\) write
\[\begin{gathered} V=(\lambda+a)(\lambda+b)(\lambda+c)\ldots, \quad V_1=(\lambda+a_1)(\lambda+b_1)(\lambda+c_1)\ldots, \\ E=\left(2i\frac{d}{da}+2j\frac{d}{db}+2k\frac{d}{dc}\ldots\right), \quad E_1=\left(2i_1\frac{d}{da_1}+2j_1\frac{d}{db_1}+2k_1\frac{d}{dc_1}\ldots\right), \end{gathered}\]
and let \(EV=E_1V_1=V-V_1\) for all values of \(\lambda\). This implies
\[\begin{array}{c} 2\Sigma i=2\Sigma i_1=\Sigma a-\Sigma a_1, \\ \Sigma 2i(b+c\ldots)=\Sigma 2i_1(b_1+c_1+\ldots)=\Sigma ab-\Sigma a_1b_1, \\ \Sigma 2i(bc\ldots)=\Sigma 2i_1(b_1c_1\ldots)=\Sigma abc-\Sigma a_1b_1c_1, \\ \hdotsfor{1} \\ \hdotsfor{1} \end{array}\]

\NFolio{S2}{666}The equality \(\Sigma i=\Sigma i_1\) has been presupposed between the elements of the diptych. Remain \(2\mu-1\) equations between the \(2\mu\) quantities \(a\), \(b\), \(c\), \(\ldots\) \(a_1\), \(b_1\), \(c_1\), \(\ldots\).

Hence the quantities themselves are, as they should be, indeterminate; but their differences will be determinate (as is easily proved)\Fn{The property of \emph{reducibility} is of course unaffected by the rotation of a cyclode round the pole; hence, not the roots of the parabolic function, but their differences ought to determine the existence of this property.}. If we employ the simplified form, then in addition to the \(2\mu-1\) equations above given, there will be the equation
\[\Sigma a+\Sigma a_1=0,\]
which will make the system perfectly determinate.

(9) If \(i\), \(j\), \(k\), \(\ldots\) \(i_1\), \(j_1\), \(k_1\) are all unequal, the number of solutions will be
\[1\times 1.2\times 2.3\ldots\times(\mu-1).\mu,\]
that is \(\Pi(\mu-1)\Pi(\mu)\).

(10) The effect of interchanging the \emph{alæ} of the diptych (when unsymmetrical) is to convert every \(a\) into \(-a\), and every \(a_1\) into \(-a_1\); but when the \emph{alæ are alike} this change leaves the solutions unaltered. The solutions proper to a conformable diptych (that is one in which the \emph{alæ} agree term for term) resolve themselves into two groups:---one group in which
\[a=-a_1, \quad b=-b_1, \quad c=-c_1, \ldots,\]
which is the group of symmetrical reducible cyclodes; and a second group, in which the solutions appear in \emph{pairs} of the form
\[\begin{array}{rrrcrrrl} a, & b, & c, & \ldots & a_1, & b_1, & c_1, & \ldots \\ -a_1, & -b_1, & -c_1, & \ldots & -a, & -b, & -c, & \ldots \end{array}\]

Thus non-symmetrical reducible cyclodes are of two sorts:---congeminate, where the left- and right-handed curves belong to the same system of equations; and contrageminate, where the left- and right-handed curves belong to opposite systems. The former are associated with the symmetrical species, inasmuch as they belong to diptychs which engender along with them the symmetrical species; the latter belong to unconformable diptychs, that is with dissimilar \emph{alæ}\Fn{The equation-system belonging to a conformable diptych may be resolved into two distinct systems containing respectively the symmetrical and the non-symmetrical solutions.}. We now see more clearly the exactitude of the representation before stated of the diptychs of a given class by \((P_1, P_2, \ldots P_\omega)^2\), and the meaning of the coefficient 2 which affects the product \(P_j.P_k\).

(11) The equation-system for unsymmetrical reducible cyclodes may be \NFolio{S2}{667}said to be \emph{dualistic.} For symmetrical cyclodes it is \emph{monistic}\Fn{The \emph{dualistic} system for a conformable diptych resolves itself into the \emph{monistic} system above given, which contains the symmetrical solutions, and another system (with which I do not think it desirable to encumber this sketch, but) which I have easily succeeded in isolating, and which contains the congeminate solutions. The congeminate denumerants do not, however, appear to lend themselves to a distinct law of summation apart from the general mass as the symmetrical ones do.}, and takes the form
\[\begin{array}{ll} \nu & =\Sigma a, \\ \Sigma i(b+c+d\ldots) & =0, \\ \Sigma i(bc+bd+cd\ldots) & =\Sigma abc, \\ \Sigma i(bcd\ldots) & =0, \\ \Sigma i(bcde\ldots) & =\Sigma abcde, \\ \hdotsfor{2} \\ \hdotsfor{2} \end{array}\]
Hence if \(i\), \(j\), \(k\), \(\ldots\) are all unlike, the number of solutions for a monistic system belonging to a diptych of the \(\mu\)th class\Fn{It will be convenient to refer to the diptych of a cyclode of the order \(2\nu\) and class \(2\mu\) as being itself of the order \(\nu\) and class \(\mu\).} is the product of \(\mu\) terms of the fluctuating progression
\[1.1.3.3.5\ldots\]

(12) The number of solutions of a determinate algebraic system of equations may be called its denumerant. The denumerant may be algebraical or arithmetical.

In estimating the former, all solutions count, whether or not deducible from one another by interchange between the unknowns.

In estimating the latter, solutions which become identical by permuting the unknowns are regarded as one and the same solution. Thus, for example, the algebraical denumerant of \([x^2+y^2=c, x^4+y^4=e]\) is 8, its arithmetical denumerant is 4.

In the theory under consideration, it is always the arithmetical\Fn{It is a singular and advantageous fact, quite contrary to what might have been expected from analogy, that it is these denumerants (corresponding to the actual number of distinct geometrical forms) and not the algebraical denumerants (the ordinary measures of the so-called orders of the various systems of equations) which lend themselves to summation. In the common theory of partitions \emph{per contra}, if we wish to express their number algebraically, we must reckon permuted as distinct arrangements; this is as if we should substitute algebraical for arithmetical denumeration in the theory under consideration. This fact is partly to be accounted for by considering that the diophantine equation to be solved, namely, \(f^2+f'^2=\phi^2\), may be attacked \emph{exoscopically}, the coefficients in \(f\) and \(\phi\) being posited as the unknowns, in which scheme of procedure permutations of equal factors in \(f\) would not present themselves at all: my original tentative efforts were made in this the seemingly most natural direction to follow; but how futile it would have been to have persevered in this course, and how all but impossible to disentangle, by aid of it, the classes and genera and diptychical groups, is apparent from the very nature of the results here brought to light. Of all the analytical questions left unsolved by my predecessors or contemporaries which I have yet grappled with (and they are neither few nor facile), this presents beyond all comparison the hardest knot I have ever succeeded in untying. But what will not yield to patient contemplation! Nature, though coy, is kind, and does not predetermine to mock the pursuit of her worshippers.} denumerant which is intended, unless the contrary is expressed. Thus we see \NFolio{S2}{668}that one cause of the \emph{Reduction} of the denumerant of a diptychical system of equations is the \emph{consolidation} of several solutions into a single one. A second cause of reduction, arising from roots passing off to infinity, may be termed \emph{evaporation.} For example, in the equation-system \([x-ky=c, x^3-y^3=e]\) the denumerant is 3; but when \(k=1\), one root passes off to infinity and the denumerant becomes 2.

Consolidation and evaporation may go on simultaneously: thus, for example, in the system \([x+ky=c, x^3+y^3=e]\), when \(k=1\), the denumerant is reduced first by evaporation to 2, and then by consolidation to 1.

(13) The problem of which I shall indicate a complete method of solution is that of obtaining the denumerant to any given diptych whatever.

The original problem proposed for solution was to find the \emph{total} number of reducible cyclodes of any given order; not only this, but the number of the same of any given \emph{class}, as well as \emph{order}, admits of easy \emph{statement.}

If \(D(n, m)\) be used to denote the total number of reducible cyclodes of the order \(2n\) and class \(2m\) (obtainable from a given circle), then
\[D(r+s, r)=D(r+s, s)=\frac{\Pi(r+s-1)\Pi(r+s-2)}{\Pi r\Pi(r-1)\Pi s\Pi(s-1)}.\]

Calling \(D(r+s, r)=Q_{r,s}\), the annexed Table exhibits the values of \(Q_{r,s}=Q_{s,r}\)\Fn{That \(Q_{r,s}=Q_{s,r}\) implies \(D(n, r)=D(n, n-r)\),---a truly remarkable theorem, which exists also when \(\Delta\) replaces \(D\).} for different values of \(r\) and \(s\).
\[
\begin{array}{|c|c|rrrrrr|} \hline & s & & & & & & \\ \hline r & Q & 1 & 2 & 3 & 4 & 5 & 6 \\ \hline & 1 & 1 & 1 & 1 & 1 & 1 & 1 \\ & 2 & 1 & 3 & 6 & 10 & 15 & 21 \\ & 3 & 1 & 6 & 20 & 50 & 105 & 196 \\ & 4 & 1 & 10 & 50 & 175 & 498\Sic{589} & 1176 \\ & 5 & 1 & 15 & 105 & 496\Sic{590} & 1764 & 5292 \\ & 6 & 1 & 21 & 196 & 1176 & 5292 & 19404 \\ \hline \end{array}\]

\NFolio{S2}{669}\(D(m, n)\) will consist of a certain number of symmetrical cyclodes, say \(\Delta_{m,n}\), and \(\frac{D(m, n)-\Delta(m, n)}{2}\) pairs of unsymmetrical cyclodes, giving a total of \(\frac{D(m, n)+\Delta(m, n)}{2}\) absolutely distinct forms when left- and right-handed similar curves are treated as identical.

(14) Let
\[\Delta(r+s, r)=q_{r,s},\]
then \(q_{r,s}(=q_{s,r})\) is the quantity in the \(r\)th line and \(s\)th column of the Table B subjoined, deduced by zigzag multiplication from the adjacent Table A\Fn{Calling \[\left.\begin{array}{rrrrrl} 1, & 1, & 1, & 1, & 1, & \ldots=L \\ 1, & 2, & 3, & 4, & 5, & \ldots=L_1 \\ 1, & 3, & 6, & 10, & 15, & \ldots=L_2 \\ 1, & 4, & 10, & 20, & 35, & \ldots=L_3 \\ \hdotsfor{6} \end{array}\right\},\] the Table A itself is the product of zigzag multiplication of \[.\]}.

\Center{\textsc{Table A.}}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{|rrrrrr|} \hline 1 & 1 & 1 & 1 & 1 & 1 \\ 1 & 2 & 3 & 4 & 5 & 6 \\ 1 & 2 & 3 & 4 & 5 & 6 \\ 1 & 3 & 6 & 10 & 15 & 21 \\ 1 & 3 & 6 & 10 & 15 & 21 \\ 1 & 4 & 10 & 20 & 35 & 56 \\ \hline \end{array}\]\par\endgroup

\Center{\textsc{Table B.}}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{|c|c|rrrrrr|} \hline & s & & & & & & \\ \hline r & q\FnM{en253} & 1 & 2 & 3 & 4 & 5 & 6 \\ \hline & 1 & 1 & 1 & 1 & 1 & 1 & 1 \\ & 2 & 1 & 1 & 2 & 2 & 3 & 3 \\ & 3 & 1 & 2 & 4 & 6 & 9 & 12 \\ & 4 & 1 & 2 & 6 & 9 & 18 & 24 \\ & 5 & 1 & 3 & 9 & 18 & 36 & 60 \\ & 6 & 1 & 3 & 12 & 24 & 60 & 100 \\ \hline \end{array}\]\FnT{en253}{It is easily seen that when \[\begin{array}{lll} r=2h+1, & s=2k+1; & q_{r,s}=\left(\frac{\Pi(h+k)}{\Pi h\Pi k}\right)^2, \\ r=2h, & s=2k+1; & q_{r,s}=\frac{\Pi(h+k)\Pi(h+k-1)}{\Pi h\Pi(h-1)(\Pi k)^2}, \\ r=2h, & s=2k; & q_{r,s}=\frac{\{\Pi(h+k-1)\}^2}{\Pi(h-1)\Pi h\Pi(k-1)\Pi(k)}. \end{array}\]}\par\endgroup

(15) \(D(n)\), \(\Delta(n)\) being used to denote the absolute number of reducible cyclodes and the number of symmetrical reducible cyclodes, respectively, of the order \(2n\) of all classes, we have
\[\begin{gathered} D(n)=\frac{\Pi(2n-2)}{\Pi n.\Pi(n-1)}, \\ \Delta(2k+1)=\frac{\Pi(2k)}{(\Pi k)^2}, \quad \Delta(2k)=\frac{1}{2}\Delta(2k+1). \end{gathered}\]

\NFolio{S2}{670}The total number of reducible cyclodes and of reducible symmetrical cyclodes for all orders from 2 to 20 inclusive is exhibited in the Table below, where \(n\) is the semi-order.
\[\begin{array}{|r|r|r|} \hline n & \Delta & D \\ \hline 1 & 1 & 1 \\ 2 & 1 & 1 \\ 3 & 2 & 2 \\ 4 & 3 & 5 \\ 5 & 6 & 14 \\ 6 & 10 & 42 \\ 7 & 20 & 132 \\ 8 & 35 & 429 \\ 9 & 70 & 1430 \\ 10 & 125\Sic{591} & 5236\Sic{592} \\ \hline \end{array}\]

The ratio of the successive values of \(\Delta\) alternates between 2 and a variable quantity which converges ascendingly towards 2; that of the successive values of \(D\) converges (also ascendingly) towards 4. It will be observed that \(D\) and \(\Delta\) agree, until \(2n=8\), showing that the non-symmetrical reducible cyclodes only begin to make their appearance with the eighth order of involution, that is after the generating tight string has been unwound 8 times in succession.

(16) The \emph{number of distinct species of diptychs of any given} class \emph{is limited}, being independent of the order; \emph{and every diptych of such species will have the same denumerant.} The doctrine of \emph{genus and species} is founded on the notion of \emph{parallel equalities}\Fn{The foundation of the \emph{conception} of the doctrine of parallel equalities lies in the easily demonstrable fact that the leading coefficient in the final resolving equation of the \emph{monistic} system of equations proper to any conformable diptych \((a, b, c\ldots l)^2\) is made up exclusively of powers of linear factors of the form \(a-b\), \(a+b-c-d\), \(a+b+c-d-e-f\), \&c., and that the same for the \emph{dualistic} system proper to a general diptych \([a,\penalty300  b,\penalty300  c\ldots l|\alpha,\penalty300  \beta,\penalty300  \gamma\ldots\lambda]\) is made up exclusively of powers of linear factors of the form \(a-\alpha\), \(a+b-\alpha-\beta\), \(a+b+c-\alpha-\beta-\gamma\), \&c.: this fact is sufficient for proving that evaporation can only commence to take place by virtue of the existence of one or more parallel equalities, but is not sufficient to demonstrate the truth of the grand law that not only the \emph{existence}, but the \emph{amount} of evaporation is governed solely and exclusively by the nature of the parallel equality or system of parallel equalities (when several coexist either separately or mutually superimposed) in any given diptych. For a proof of what is stated in this note in respect of the leading coefficient of the monistic system, see \emph{Phil. Mag.} for May 1869; I am also in possession of the corresponding proof and theory for the dualistic system.}.

A parallel equality is one existing between the sum of any number of elements in one \emph{ala} of a diptych, and the sum of a like number of elements in \NFolio{S2}{671}the opposite \emph{ala}; that is, it is an inter-alar equinomial relation of equality to which it will sometimes be convenient to refer to as a \emph{parallelism.} Two antagonistic parties of creditors to a bankrupt's estate, equal in number and claiming for equal amounts, gives an image of the parallelism in question. By the definition of a diptych there is necessarily one such parallel equality, namely between all the elements in one \emph{ala} and all in the other\Fn{Consequently any partial inter-alar parallel equality implies a second complementary one; in other words, all the parallel equalities, excepting the implied total one, are conjugate and make their appearance in pairs.}.

Any two diptychs in which the entire system of parallel equations is the same for each are said to belong to the same \emph{genus}, and their \emph{algebraical} denumerants will be the same. When in two diptychs belonging to the same genus all the equalities between the elements of each \emph{ala} taken alone in the one are matched by like equalities between the analogous elements of the corresponding \emph{ala} in the other, they are said to belong to the same \emph{species}, and their \emph{arithmetical} denumerants will be identical\Fn{Thus we see that the elements of the diptych being all increased or diminished by the same quantity, or, more generally, being replaced respectively by the same linear function of each of them, will not affect the genus or species, as such substitution will leave the identities and parallel equalities unaltered; so that we may say that the species of a Reducible Cyclode is, as it were, a semi-invariant of the indices of the factors of its parabolic function.}.

(17) Now let it be proposed to determine the denumerants, for greater simplicity, say the total denumerants (including non-symmetrical as well as symmetrical cyclodes), of the several species belonging to any given class. There are as many unknowns, say, \(d_1\), \(d_2\), \(\ldots d_s\), as there are species (\(s\)) included in such class: the total number of diptychs of that class belonging to any given order increases with the order, being represented by \((P_1, P_2, \ldots P_\omega)^2\), where \(P_1\), \(P_2\), \(\ldots P_\omega\) denote the partitionments of the number \(n\) into \(m\) parts. For every assumed value of \(n\) we shall be able to obtain the value of \(D(P_1, P_2, \ldots P_\omega)^2\) as a known linear function of \(d_1\), \(d_2\), \(\ldots d_s\); but \(D(P_1, P_2, \ldots P_\omega)^2\) is a known function of \(n\) and \(m\)\Fn{See Art. 13, where \(r=m\), \(s=n-m\), and \(D(r+s, r)\) means the same as \(D(P_1, P_2, \ldots P_\omega)^2\) in the text above.}; hence we may obtain the values of a sufficient number of linear functions of \(d_1\), \(d_2\), \(\ldots d_s\) to obtain each of them separately; and we know \emph{à priori} that each is integer and positive.

Thus, regarding the denumerants as gas in relation to the equation-systems viewed as the gross matter from which this gas is extracted (a simile suggested by Mr Clifford), we witness in this theory the interesting phenomenon of this gas becoming again condensed, as it were (like solidified carbonic acid gas), into a sort of crystallized matter finer than that from \NFolio{S2}{672}which it was originally generated, the denumerants of the original equation-system becoming the unknowns of a new (linear) equation-system.

[Chasles's theory (with Zeuthen's, Cayley's, and Salmon's extensions) of conics which satisfy given conditions, the new theory of geometric Unicursal or successive Quadric Transformation, and this theory of Cyclodes, all belong to a peculiar branch of algebra to which might be given the name of pneumatic analysis; and they have many features in common.]

In the same way it may obviously be shown that the denumerants of the \emph{symmetrical} cyclodes proper to the distinct species of conformable diptychs of any given class may be deduced from the solution of a system of linear equations as many in number as such species. In fact, however, only as many linear functions (in either case) need to be formed as there are distinct \emph{genera}; for the denumerants (arithmetical) of the several \emph{species} of the same genus are known, \emph{à priori}, in terms of each other, since their algebraical denumerants are identical.

(18) A most important and wonderful relation exists between \(D(r+s, r)\) or \(\Delta(r+s, r)\) and the corresponding denumerants of the conformable diptych \([a^r, b^s]^2\), where \(a^r\) means \(a\), \(r\) times repeated, and \(b^s\) means \(b\), \(s\) times repeated. [Observe that any such diptych whose class \(r+s\) is given belongs to a single genus; for we cannot have
\[\rho a+\sigma b=\rho'a+\sigma'b\text{ and }\rho+\sigma=\rho'+\sigma',\]
unless \(a=b\), which is of course excluded.] Namely \emph{the total denumerant of this diptych is equal to \(D(r+s, r)\), and its special denumerant is equal to \(\Delta(r+s, r)\).}

(19) A very good example of \emph{evaporation} is afforded by the diptych \([a^r]^2\); for the algebraical denumerant without evaporation would be \(\Pi r.\Pi(r-1)\); but the actual algebraical denumerant must contain \((\Pi r)^2\). Hence the evaporation is \emph{total}, that is there is no reducible cyclode of any order or class whose parabolic function is made up of distinct factors raised all to the same power (and, as a particular case, made up exclusively of distinct simple factors), except when the cyclode is of the second degree, for \(\Pi r.\Pi(r-1)\) contains \((\Pi r)^2\) when \(r=1\); and in fact the equation of the Norwich spiral, which gave birth to this theory, is in its simplified form \(y=(x+1)(x-1)\). This is analogous to the multiplicity (in Hirst's and Cremona's theory) of the \emph{principal points} of any nucleus (as such system is termed by Professor Cayley) when, and not before, the degree of the transformation transcends the second. In the present theory we see that, except for the Norwich spiral, in all reducible cyclodes a certain number of the points, the tangents to which pass through the pole, must be cusps of a more or less elevated order.

\NFolio{S2}{673}(20) As an example of the method of classification, grounded on parallel equalities, I subjoin the complete system of genera and species of diptychs of the third (corresponding to cyclodes of the 6th) class, with their corresponding denumerants\Fn{The \emph{algebraical} denumerant, it will be noticed, is the same for all the species of the same genus. Thus, for example, in genus (1) for the first species this is 12, for the second \(\Pi 2.6\), for the third \(\Pi 3.2\), for the fourth \(\Pi 2.\Pi 2.3\), and for the last \(\Pi 2.\Pi 3.1\). The first genus, it will be seen, contains four\Sic{593}, the second and fifth two, the third, fourth, sixth, and seventh one \emph{species} respectively.}.
\[\begin{array}{|c|c|c|c|c|c|} \hline \text{Genus (1)} & \text{Denumerant} & \text{Genus (2)} & \text{Denumerant} & \text{Genus (5)} & \text{Denumerant} \\ \hline a\ b\ c & 12 & a\ b\ c & 10 & a\ b\ c & 4 \\ \alpha\ \beta\ \gamma & & a\ \beta\ \gamma & & a\ a\ \gamma & \\ a\ b\ c & 6 & a\ b\ c & 5 & a\ b\ b & 2 \\ \alpha\ \beta\ \beta & & a\ \beta\ \beta & & a\ a\ \gamma & \\ a\ b\ c & 2 & \text{Genus (3)}\FnM{en254} & & \text{Genus (6)} & \\ \alpha\ \alpha\ \alpha & & a\ b\ c & 7 & a\ b\ c & \Sic{595}\\ a\ b\ b & 3 & a\ b\ c & & a\ a\ a & \\ \alpha\ \alpha\ \beta & & \text{Genus (4)} & & \text{Genus (7)} & \\ a\ b\ b & 1 & a\ b\ b & 1 & a\ a\ a & 0 \\ \alpha\ \alpha\ \alpha & & a\ b\ b & & a\ a\ a & \\ \hline \end{array}\]\FnT{en254}{The \emph{special} denumerant means the number of \emph{symmetrical} cyclodes contained by a diptych. The diptych \((a, b, c)^2\) having the special denumerant 3 and the total denumerant 7, we see that the number of congeminate pairs is \(\frac{7-3}{2}\), that is, 2. So the number of congeminate \emph{pairs} to \((a,\penalty300  b,\penalty300  c,\penalty300  d)^2\) is 36; and I have almost conclusive grounds for believing that in general the value of \(D-\Delta\) for \((a_1, a_2, \ldots a_i)^2\) is \((i-2)\{\Pi(i-1)\}\Sic{594}\); so that the number of right- and left-handed (congeminate) pairs contained in such diptych is \[\frac{(i-2)\{\Pi(i-1)\}^2}{2}.\]}

Of the above 7 genera, the 3rd and 4th alone give rise to symmetrical cyclodes, the \(\Delta\) (that is the symmetrical) denumerant for the 3rd being 3 and the 4th 1.

(21) All species of conformable diptychs necessarily belong to distinct genera; that is the genera of conformable diptychs each contain only a single species. The conformable species of the fourth\Fn{There are upwards of 40 distinct \emph{genera} of the 4th class when unconformable diptychs are taken into account. It is a problem of great interest to determine the number of genera and species contained in any given class.} class are as follows: [the numbers under \(\Delta\) signify the number of \emph{symmetrical} cyclodes proper to each genus, and under \(E\) the amount of evaporation].
\NFolio{S2}{674}\[\begin{array}{|l|c|c|} \hline \text{Species} & \Delta & E\FnM{en255} \\ \hline (a\ b\ c\ d)^2 & 9 & 0 \\ (a\ b\ b\ d)^2 & 4 & 1 \\ (a\ a\ c\ c)^2 & 1 & 5 \\ (a\ b\ b\ b)^2 & 1 & 3 \\ (a\ a\ a\ a)^2 & 0 & 9 \\ (a\ b\ c\ b+c-a)^2 & 7 & 2 \\ (a\ b\ b\ 2b-a)^2 & 3 & 3 \\ \hline \end{array}\]\FnT{en255}{It should be stated that the \(E\) column is deduced from the \(\Delta\) column, and not \emph{vice versâ.} It might have been imagined, \emph{à priori}, that the amount of evaporation could be determined independently, in the first instance, and the reduction of the denumerants inferred therefrom; but it appears as a datum of experience that the formulæ of denumeration are always simpler than those of evaporation, although, of course, theoretically speaking, the evaporating solutions ought to be obtainable by calculating the solutions for which the new homogenizing variable takes the value zero, or, which means the same thing, for which \(1=0\). In a word, although in the order of nature the evaporation is the cause of the reduction, in the order of our knowledge the reduced denumerant, coming first, plays the part of a subtractor, and the evaporation that of a remainder.}

(22) The conformable species of the fifth class will be most easily represented concretely by means of actual numbers, so as to avoid the necessity of employing equations to denote the parallel equalities\Fn{Since the above was sent to press, I have hit upon a very simple expedient for representing the parallels of any form of diptych by means of marks of connotation. This method is used in the sequel; but I have not thought it worth while to disturb the text in this place otherwise than by introducing marks of connotation to distinguish the terms of the parallel equalities. It ought to be noticed that when any element of a parallel equality occurs more than once, the mark of connotation is to be placed indifferently over any (but only one) of the group of quantities thus repeated. \NPar I may take advantage of this opportunity to refer, although a little out of order, to Mr Clifford's extremely ingenious idea of making the proof of the existence of a root to an algebraical function \(fx\) of degree \(n\) depend on the same for the degree \(\frac{n(n-1)}{2}\), and consequently in the last resort on the same for a function of an odd degree, for which case it flows direct from the principle of continuity. Equating to zero each coefficient in the linear remainder of \(fx\) divided by \(x^2+px+q\), we obtain two simultaneous equations of known degrees (dependent on the value of \(n\)) in \(p\) and \(q\). Now the pinch of the required proof consists in our being able to show that the \(p\), \(q\) system satisfying these equations has exactly \(\frac{n(n-1)}{2}\) values, neither more nor less; so that it is requisite to establish, \emph{à priori}, a certain definite amount of evaporation, which I believe no one has yet quite succeeded in doing. This example affords an instructive corroboration of the remark in the last preceding foot-note, concerning evaporation coming second in the order of our knowledge, although first in the order of nature. The arrangement of the diptychical denumerants for a given order and class in the text which follows is columnar. The more natural arrangement (and one so likely to be fruitful in consequences, that I much regret not thinking of it in time) is obviously that of a square, of which each side will contain as many places as there are partitionments corresponding to the order and class. In that diagonal which separates the square into two symmetrical sets of figures (and nowhere else) there will be double entries, corresponding to the \(D\) and \(\Delta\) denumerants respectively of the conformable diptychs.}.
\[
\begin{array}{|c|r|r|} \hline \text{Types of species} & \Delta & E \\ \hline (1\ 2\ 3\ 5\ 8)^2 & 45 & 0 \\ (1\ 2\ 3\ 5\ 5)^2 & 21 & 3 \\ (1\ 2\ 3\ 3\ 3)^2 & 6 & 9 \\ (\dot{1}\ \dot{2}\ \dot{2}\ 2\ \dot{3})^2 & 5 & 15 \\ (1\ 2\ 2\ 5\ 5)^2 & 9 & 9 \\ (1\ 1\ 2\ 2\ 2)^2 & 2 & 21 \\ (1\ 1\ 1\ 1\ 2)^2 & 1 & 21 \\ (1\ 1\ 1\ 1\ 1)^2 & 0 & 45 \\ (\dot{1}\ \dot{2}\ \dot{3}\ \dot{4}\ 8)^2 & 43 & 2 \\ (\dot{1}\ \Mk{./}{2}\ \Mk{./}{4}\ \Mk{./}{5}\ \Mk{/}{7})^2 & 41 & 4 \\ (\Mk{.*}{1}\ \Mk{./*}{2}\ \Mk{./}{3}\ \Mk{./*}{4}\ \Mk{*/}{5})^2 & 39 & 6 \\ (1\ \dot{3}\ \dot{4}\ \dot{4}\ \dot{5})^2 & 20 & 5 \\ (\dot{1}\ \dot{2}\ \dot{3}\ \dot{4}\ 4)^2 & 19 & 7 \\ (\Mk{./}{1}\ \dot{2}\ \Mk{./}{2}\ \Mk{./}{3}\ \Mk{/}{4})^2 & 18 & 9 \\ (\dot{1}\ \dot{2}\ \dot{2}\ \dot{3}\ 3)^2 & 8 & 13 \\ \hline \end{array}\]

\NFolio{S2}{675}(23) Call the cyclodic order \(2\Omega\), and the class \(2\chi\).

Then for \(\Omega=1\), 2, 3, 4, 5, 6, 7 the diptychs grouped in classes, omitting the \emph{vacuous} ones [that is those for which the evaporation is \emph{total}], will be as follows:---
\[\begin{array}{lll} \Omega=1 & \chi=1 & (1)^2 \\ \Omega=2 & \chi=1 & (2)^2 \\ \Omega=3 & \chi=1 & (3)^2 \\ & \chi=2 & (1\ 2)^2 \\ \Omega=4 & \chi=1 & (4)^2 \\ & \chi=2 & (1\ 3, 2\ 2)^2 \\ & \chi=3 & (1\ 1\ 2)^2 \\ \Omega=5 & \chi=1 & (5)^2 \\ & \chi=2 & (1\ 4, 2\ 3)^2 \\ & \chi=3 & (1\ 1\ 3, 1\ 2\ 2)^2 \\ & \chi=4 & (1\ 1\ 1\ 2)^2 \\ \Omega=6 & \chi=1 & (6)^2 \\ & \chi=2 & (1\ 5, 2\ 4, 3\ 3)^2 \\ & \chi=3 & (1\ 1\ 4, 1\ 2\ 3, 2\ 2\ 2)^2 \\ & \chi=4 & (1\ 1\ 1\ 3, 1\ 1\ 2\ 2)^2 \\ & \chi=5 & (1\ 1\ 1\ 1\ 2)^2 \\ \Omega=7 & \chi=1 & (7)^2 \\ & \chi=2 & (1\ 6, 2\ 5, 3\ 4)^2 \\ & \chi=3 & (1\ 1\ 5, 1\ 2\ 4, 1\ 3\ 3, 2\ 2\ 3)^2 \\ & \chi=4 & (1\ 1\ 1\ 4, 1\ 1\ 2\ 3, 1\ 2\ 2\ 2)^2 \\ & \chi=5 & (1\ 1\ 1\ 1\ 3, 1\ 1\ 1\ 2\ 2)^2 \\ & \chi=6 & (1\ 1\ 1\ 1\ 1\ 2)^2. \end{array}\]

\NFolio{S2}{676}Expanding we obtain the following set of diptychs, the numbers opposite to which are their symmetrical and total denumerants respectively. The Table extends from \(\Omega=1\) to \(\Omega=7\) inclusive.
\[\begin{array}{|c|c|c|} \hline \text{Diptych} & \Delta & D \\ \hline\hline (1)^2 & 1 & 1 \\ \hline\hline (2)^2 & 1 & 1 \\ \hline\hline (3)^2 & 1 & 1 \\ \hline (1\ 2)^2 & 1 & 1 \\ \hline\hline (4)^2 & 1 & 1 \\ \hline (1\ 3)^2 & 1 & 1 \\ 1\ 3.2\ 2 & 0 & 1 \\ (2\ 2)^2 & 0 & 0 \\ \hline (1\ 1\ 2)^2 & 1 & 1 \\ \hline\hline (5)^2 & 1 & 1 \\ \hline (1\ 4)^2 & 1 & 1 \\ (1\ 4.2\ 3) & 0 & 2 \\ (2\ 3)^2 & 1 & 1 \\ \hline (1\ 1\ 3)^2 & 1 & 1 \\ (1\ 1\ 3.1\ 2\ 2) & 0 & 2 \\ (1\ 2\ 2)^2 & 1 & 1 \\ \hline (1\ 1\ 1\ 2)^2 & 1 & 1 \\ \hline \end{array}\]
\[\begin{array}{|c|c|c|} \hline \text{Diptych} & \Delta & D \\ \hline\hline (6)^2 & 1 & 1 \\ \hline (1\ 5)^2 & 1 & 1 \\ (1\ 5.2\ 4) & 0 & 2 \\ (2\ 4)^2 & 1 & 1 \\ (1\ 5.3\ 3) & 0 & 1 \\ (2\ 4.3\ 3) & 0 & 1 \\ (3\ 3)^2 & 0 & 0 \\ \hline (1\ 1\ 4)^2 & 1 & 1 \\ (1\ 1\ 4.1\ 2\ 3) & 0 & 4 \\ (1\ 2\ 3)^2 & 3 & 7 \\ 1\ 1\ 4.2\ 2\ 2 & 0 & 1 \\ 1\ 2\ 3.2\ 2\ 2 & 0 & 1 \\ (2\ 2\ 2)^2 & 0 & 0 \\ \hline (1\ 1\ 1\ 3)^2 & 1 & 1 \\ (1\ 1\ 1\ 3.1\ 1\ 2\ 2) & 0 & 4 \\ (1\ 1\ 2\ 2)^2 & 1 & 1 \\ \hline (1\ 1\ 1\ 1\ 2)^2 & 1 & 1\FnM{en256} \\ \hline\hline (7)^2 & 1 & 1 \\ \hline (1\ 6)^2 & 1 & 1 \\ (1\ 6.2\ 5) & 0 & 2 \\ (2\ 5)^2 & 1 & 1 \\ (1\ 6)(3\ 4) & 0 & 2 \\ (2\ 5.3\ 4) & 0 & 2 \\ (3\ 4)^2 & 1 & 1 \\ \hline \end{array}\]\FnT{en256}{Thus for the 12th order and 4th class the number of symmetrical reducible cyclodes is \(1+1\), that is, 2, and the total number is \(1+2.2+1+2.1+2.1+0=10\); so for the 12th order and 8th class these numbers are \(1+1\) and \(1+2.4+1\), that is, 2 and 10 as before, as should be the case according to article (13). The equations to be resolved are of the degree \(D\) for unconformable, and of the degrees \(\Delta\) and \(\frac{D-\Delta}{2}\) for conformable diptychs; hence up to the 12th order of reducible cyclodes, inclusive, we have not to deal with equations of a higher degree than the 4th, and consequently all the reducible cyclodes of order inferior to 14 admit of explicit algebraical representation.}
\NFolio{S2}{677}\[\begin{array}{|c|c|c|} \hline \text{Diptych} & \Delta & D \\ \hline (1\ 1\ 5)^2 & 1 & 1 \\ (1\ 1\ 5.1\ 2\ 4) & 0 & 4 \\ (1\ 2\ 4)^2 & 3 & 7 \\ (1\ 1\ 5.1\ 3\ 3) & 0 & 2 \\ (1\ 2\ 4.1\ 3\ 3) & 0 & 5 \\ (1\ 3\ 3)^2 & 1 & 1 \\ (1\ 1\ 5.2\ 2\ 3) & 0 & 3 \\ (1\ 2\ 4.2\ 2\ 3) & 0 & 4 \\ (1\ 3\ 3.2\ 2\ 3) & 0 & 2 \\ (2\ 2\ 3)^2 & 1 & 1 \\ \hline (1\ 1\ 1\ 4)^2 & 1 & 1 \\ (1\ 1\ 1\ 4.1\ 1\ 2\ 3) & 0 & 6 \\ (1\ 1\ 2\ 3)^2 & 4 & 16 \\ (1\ 1\ 1\ 4.1\ 2\ 2\ 2) & 0 & 3 \\ (1\ 1\ 2\ 3.1\ 2\ 2\ 2) & 0 & 7 \\ (1\ 2\ 2\ 2)^2 & 1 & 1 \\ \hline (1\ 1\ 1\ 1\ 3)^2 & 1 & 1 \\ (1\ 1\ 1\ 1\ 3.1\ 1\ 1\ 2\ 2) & 0 & 4 \\ (1\ 1\ 1\ 2\ 2)^2 & 2 & 6 \\ \hline (1\ 1\ 1\ 1\ 1\ 2)^2 & 1 & 1\FnM{en257} \\ \hline \end{array}\]\FnT{en257}{Looking at the 3rd and 4th classes, the sums of the numbers in the \(D\) column will be found to be 30 and 34 respectively; but on doubling the numbers printed opposite to the unconformable diptychs (which represent not single but paired cyclodes), the number is the same (as it ought to be) for each class, namely, 50, that being the number in the 3rd column and 4th line (or \emph{vice versâ}) of the \(Q\) Table, Art. 13. Similarly the corresponding number for the 2nd and 5th classes, doubling as before, becomes 15 instead of 9 for the one, and 11 for the other. It is a noticeable fact that the number of pairs is not the same in two conjugate classes.}

The above Table gives a complete conspectus of the groups of reducible cyclodes of all the even (the only admissible) orders up to the 14th inclusive.

(24) The diophantine equation \(y^2+y'^2=\square\) may be transformed into
\[1+\left(\frac{y'}{y}\right)^2=\square.\]

\NFolio{S2}{678}In this equation we may suppose
\[y=(x+a)^\alpha(x+b)^\beta(x+c)^\gamma\ldots,\]
\(\alpha\), \(\beta\), \(\gamma\ldots\) being now \emph{general} quantities and no longer necessarily integers.

If
\[\eta=\log y=\Sigma\alpha\log(x+a),\]
\(x\), \(\eta\) are the coordinates of a compound logarithmic wave.

If the number of terms in \(\Sigma\) is even, and the quantities \(a\), \(b\), \(c\ldots\) be divided arbitrarily into two sets containing a like number of terms, as, say, \(a\), \(b\), \(c\ldots\), \(a'\), \(b'\), \(c'\ldots\), \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\), \(\alpha'\), \(\beta'\), \(\gamma'\) being corresponding values of the coefficients,
\[1+\left(\frac{d\eta}{dx}\right)^2=\square,\]
provided that
\[2\alpha=\frac{(a-a')(a-b')(a-c')\ldots}{(a-b)(a-c)\ldots}, \quad -2\alpha'=\frac{(a'-a)(a'-b)(a'-c)\ldots}{(a'-b')(a'-c')\ldots}\FnM{en258},\]\FnT{en258}{Thus by substitution and multiplication we obtain the important equality \[\frac{\zeta(abc\ldots)}{\zeta(a'b'c'\ldots)}=\pm\surd\left(\frac{\alpha'\beta'\gamma'\ldots}{\alpha\beta\gamma\ldots}\right),\] from which it follows that, although the \emph{maximum denumerant} of a diptych of the class \(\mu\) is \(\Pi(\mu-1)\Pi(\mu)\) (see Art. 9), the degree of the resolving equation need never exceed \(\frac{\Pi(\mu-1)\Pi(\mu)}{2}\). [\(\zeta\) I use here, as of old elsewhere, to denote the product of the differences of the quantities which it precedes taken in some certain prescribed order of succession.]}
and similarly for \(\beta\), \(\gamma\ldots\); \(\beta'\), \(\gamma'\ldots\).

From these equations it follows that \(\Sigma\alpha=\Sigma\alpha'\) as before.

(25) Conversely, provided
\[\alpha+\beta+\gamma\ldots=\alpha'+\beta'+\gamma'\ldots,\]
\(\alpha\), \(\beta\), \(\gamma\ldots\), \(\alpha'\), \(\beta'\), \(\gamma'\ldots\) may be treated as a diptych, and \(a\), \(b\), \(c\ldots\), \(a'\), \(b'\), \(c'\ldots\) be deduced by equations of the same form as before\Fn{I mean that the equation-system above written may be \emph{transformed} into the equation-system of article (8).}: this explains a seeming paradox, that when \(y=x^n+cx^{n-2}+\ldots\), so that it contains only \((n-1)\) disposable constants, we can satisfy the equation
\[y^2+y'^2=(x^n+hx^{n-1}+kx^{n-2}+\ldots)^2,\]
which involves the satisfaction of \(2n\) equations by \((2n-1)\) unknowns.

(26) It is well worthy of notice that if \(s\) is the length of the arc of the compound logarithmic wave
\[\eta=\Sigma\alpha\log(x+a)+\Sigma\alpha'\log(x+a'),\] \NFolio{S2}{679}where the \(\alpha\) and \(\alpha'\) quantities form a diptych, if \(s\) be the length of the arc reckoned from a certain point in the curve
\[s-x=\Sigma\alpha\log(x+a)-\Sigma\alpha'\log(x+a').\]
Such a curve is called a rectifiable compound logarithmic wave; and if the \(a\) and \(a'\) series and the \(\alpha\), \(-\alpha'\)\Sic{596} series agree term for term, it is said to be symmetrical.

(27) From what has been stated in article (18), it follows that the total number of reducible cyclodes of the order \(2n\) is the same as the total number of rectifiable compound logarithmic waves that can be formed with \(2n\) non-coincident wavelets of any two given species; and this remarkable equality also subsists when only the symmetrical cyclodes and the symmetrical waves form the subject of comparison. If the class \(2m\) be given as well as the order \(2n\) of the cyclodes, both the above equalities continue to apply when \(2m\) of the wavelets are limited to be of one, and \(2n-2m\) of the other species.

(28) The diptychical equations may be applied to the solution of the diophantine equation \(y^2+y'^2=\square\) when \(y\) is any rational function of \(x\) of which the numerator and denominator are each of a given order.

The distinction of class, genus, and species will be still applicable as before, but there will be a fall in the number of solutions when the degree of \(y\) in \(x\) is zero, that is when the given orders of numerator and denominator are the same, so that the rational fraction of the degree\Sic{597} is zero: apart from this cause of difference, the number of solutions corresponding to any given diptych will be governed in all cases solely by the principle of parallel equalities.

(29) It is obvious that the theorems giving the value of the \(D\) and \(\Delta\)\Fn{I shall henceforth call \(D\) the total and \(\Delta\) the special denumerant, the \emph{total} referring to solutions of either kind indifferently, the \emph{special} to symmetrical solutions exclusively.} denumerants for any given class, combined with the theorems giving their sum for any given class and order, amount to independent theorems in the theory of partitions; and as regards the \(\Delta\) denumerants these theorems belong to the subject of partitions of a comparatively simple character. For instance, the table of \(\Delta\) for the fourth class enables us to affirm that understanding \(x\), \(y\), \(z\), \(t\) to be all distinct quantities, and meaning by \(\delta_1\), \(\delta_2\), \(\delta_3\), \(\delta_4\), \(\delta_5\), \(\delta_6\) the denumerants (that is the number of positive-integer solutions, \emph{zeros} excluded) of the indeterminate equations or equation pairs below written
\[\begin{gathered} x+y+z+t=n; \quad x+y+2z=n; \quad x+y=\frac{n}{2}; \quad x+3y=n; \\ \left[\begin{aligned} & x+y+z+t=n \\ & x+y=z+t \end{aligned}\right]; \quad \left[\begin{aligned} & x+y+2z=n \\ & x+y=2z \end{aligned}\right]; \end{gathered}\] \NFolio{S2}{680}we have
\[\begin{aligned} 9(\delta_1-\delta_5)+4(\delta_2-\delta_6)+\delta_3+\delta_4+7\delta_5+3\delta_6 & =\frac{(k+1)^2k}{2}\text{ when }n=2k, \\ \text{or } & =\frac{(k+1)k^2}{2}\text{ when }n=2k-1\FnM{en259}. \end{aligned}\]\FnT{en259}{The left-hand side of this equation, that is, \(9\delta_1+4\delta_2+\delta_3+\delta_4-2\delta_5-\delta_6\) it will easily be seen may be expressed in terms of \(\frac{n-4}{1:1:1:1:}\), \(\frac{n-4}{1:1:2:}\), \(\frac{n-4}{2:2:}\), \(\frac{n-4}{1:3:}\), \(\frac{n-4}{4:}\), where \(\frac{n}{p:q:r:\text{\&c.}}\) means the number of ways of making up the number \(n\) with \(p\), \(q\), \(r\), \&c.; but the expression will not be a linear function of these quantities, inasmuch as \(\delta_5\), \(\delta_6\) introduce combinations of the second order. The term \((-4)\) in the symbolical numerators arises from the fact of zero values of \(x\), \(y\), \(z\), \(t\) being inadmissible.}

Moreover, throughout the whole theory, as, for example, in certain marvellous formulæ of reduction which I have obtained concerning the maximum \(\Delta\) denumerants, say of the diptych \([a^r.b^s.c^t\ldots]^2\), problems of partition of numbers occur and recur again and again, some of a known, others of a totally new kind. In this particular we see another point of resemblance between the theory of reducible cyclodes and that of geometric transformations.

(30) Annexed is a Table of the genera of diptychs\Fn{If we choose to regard the union of two molecules (alæ), each of like weight (amount) and containing a like number of atoms (elements), as a chemical duad, we see that it is possible for such a duad to be resolved in one or more, and sometimes in a great variety of ways, into two or more subordinate duads, satisfying the same law of number and weight; and it is really quite within the bounds of possibility that in establishing and determining diptychical genera and species, we are at the same time solving a problem of the Chemistry of the Future. The combination of two similar (“conformable”) molecules (alæ) into a duad (diptych) conveys a sort of image of Brodie's idea of the combination of a substance such as oxygen with itself; and in fact the whole theory of diptychical partition and combination forcibly reminds one of that writer's profound morphological views of the nature of chemical being, action, and passion.} (the vacuous one not excepted) of the fourth class. I give it \emph{subject to correction.} The calculations require great care to exclude repetitions or incompatible equalities and to guard against omissions.

It will be recollected that the sum of the terms is always the same for each \emph{ala}; so that if the \emph{alæ} agree in three places they must agree also in the fourth. When there exist binomial parallelisms, one only of the conjugates is exhibited in the Table, and in all cases only such (and in their simplest form) as are sufficient to define the genus. The mononomial parallel equalities are of course represented by the use of the same letter for the equal terms. The binomial parallelisms are indicated by affixing the same mark to all the terms which enter into each side of the equation constituting the expression of such parallelism.

The lines of division in the Table are introduced to give greater facility for exhaustive verification; the artificial groups of genera thus formed are \NFolio{S2}{681}those in which respectively four, two, one, or no element contained (singly or repeatedly) in one \emph{ala} are or is contained also in the other \emph{ala.}

\Center{\textsc{Diptychs.}}
\begingroup\predisplaypenalty=10000\noindent \[
\begin{array}{|cccc|cccc|} \hline a & b & c & d & a & b & c & d \\ a & b & c & c & a & b & c & c \\ a & a & c & c & a & a & c & c \\ a & a & a & d & a & a & a & d \\ a & a & a & a & a & a & a & a \\ \dot{a} & \dot{b} & c & d & a & b & \dot{c} & \dot{d} \\ \dot{a} & \dot{b} & c & c & a & b & \dot{c} & \dot{c} \\ \hline a & b & c & d & \alpha & \beta & c & d \\ a & b & c & c & \alpha & \beta & c & c \\ \dot{a} & \dot{b} & c & d & \dot{\alpha} & \dot{\beta} & c & d \\ \dot{a} & b & c & \dot{d} & \alpha & \dot{\beta} & \dot{c} & d \\ a & b & c & d & \alpha & c & c & d \\ a & b & c & d & c & c & c & d \\ a & b & c & d & c & d & c & d \\ \hline \end{array}\]\par\endgroup

\Center{\textsc{Diptychs.}}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{|cccc|cccc|} \hline a & b & c & d & \alpha & \beta & \gamma & d \\ a & b & c & d & \alpha & \beta & d & d \\ a & b & c & d & d & d & d & d \\ a & \dot{b} & \dot{c} & d & \dot{\alpha} & \beta & \gamma & \dot{d} \\ \dot{a} & a & \dot{c} & d & \dot{\alpha} & \beta & \gamma & \dot{d} \\ \dot{a} & \dot{a} & a & d & \dot{\alpha} & \beta & \gamma & \dot{d} \\ \dot{a} & a & c & \dot{d} & \dot{\alpha} & \alpha & \dot{\gamma} & d \\ \hline a & b & c & d & \alpha & \beta & \gamma & \delta \\ \dot{a} & \dot{b} & c & d & \dot{\alpha} & \dot{\beta} & \gamma & \delta \\ \dot{a} & \dot{b} & c & d & \dot{\alpha} & \dot{\beta} & \alpha & \delta \\ \dot{a} & \dot{b} & c & d & \dot{\alpha} & \dot{\beta} & \alpha & \beta \\ \dot{a} & \dot{b} & c & d & \dot{\alpha} & \dot{\alpha} & \alpha & \delta \\ \dot{a} & \dot{b} & c & d & \dot{\alpha} & \dot{\alpha} & \alpha & \alpha \\ \dot{a} & \dot{b} & c & c & \dot{\alpha} & \dot{\beta} & \alpha & \delta \\ \hline \end{array}\]
\[\begin{array}{|cccc|cccc|} \hline \dot{a} & \dot{b} & c & c & \dot{\alpha} & \dot{\beta} & \alpha & \beta \\ \dot{a} & \dot{b} & c & c & \dot{\alpha} & \dot{\alpha} & \alpha & \delta \\ \dot{a} & \dot{b} & a & d & \dot{\alpha} & \dot{\beta} & \alpha & \delta \\ \dot{a} & \dot{b} & a & d & \dot{\alpha} & \dot{\beta} & \gamma & \beta \\ \dot{a} & \dot{b} & a & d & \dot{\alpha} & \dot{\beta} & \alpha & \beta \\ \dot{a} & \dot{b} & a & d & \dot{\alpha} & \dot{\alpha} & \alpha & \delta \\ \dot{a} & \dot{b} & a & b & \dot{\alpha} & \dot{\beta} & \alpha & \beta \\ \dot{a} & \dot{b} & a & b & \dot{\alpha} & \dot{\alpha} & \alpha & \alpha \\ \hline \end{array}\]
\[\begin{array}{|cccc|cccc|} \hline \dot{a} & \dot{a} & a & d & \dot{\alpha} & \dot{\delta} & \delta & \delta \\ \Mk{./}{a} & \dot{b} & \Mk{/}{c} & d & \Mk{./}{\alpha} & \dot{\beta} & \Mk{/}{\gamma} & \delta \\ \Mk{./}{a} & \dot{b} & \Mk{/}{c} & d & \Mk{./}{\alpha} & \dot{\beta} & \Mk{/}{\alpha} & \delta \\ \Mk{./}{a} & \dot{b} & \Mk{/}{c} & d & \Mk{./}{\alpha} & \dot{\beta} & \Mk{/}{\alpha} & \delta\Sic{598} \\ \Mk{./}{a} & \dot{b} & \Mk{/}{c} & c & \Mk{./}{\alpha} & \dot{\beta} & \Mk{/}{\alpha} & \delta \\ \Mk{./}{a} & \dot{b} & \Mk{/}{c} & c & \Mk{./}{\alpha} & \dot{\beta} & \Mk{/}{\alpha} & \beta \\ \Mk{./}{a} & \dot{b} & \Mk{/}{a} & d & \dot{\alpha} & \Mk{./}{\beta} & \Mk{/}{\alpha} & \delta\Sic{599} \\ \Mk{./}{a} & \dot{b} & \Mk{/}{a} & d & \Mk{./}{\alpha} & \dot{\beta} & \Mk{/}{\gamma} & \beta \\ \hline \end{array}\]\par\endgroup

In the last seven diptychs it will be observed double binomial parallelisms occur; thus, for example, in the last of all \(a+b=\alpha+\beta\), \(a+a=\alpha+\gamma\).

The total number above enumerated is 44, but not improbably one or more (most likely an odd number) have been overlooked. The first group \NFolio{S2}{682}contains only one species to each genus; not so for the other groups. Thus, for example, \(a\ b\ c\ d|\alpha\ \beta\ c\ d\) represents the two species,
\[\begin{array}{cccc|cccc} a & b & c & d & \alpha & \beta & c & d \\ a & b & c & d & \alpha & \alpha & c & d \end{array}\]

So, again, \(a\ b\ c\ d|a\Sic{600}\ \beta\ \gamma\ d\) represents the several species,
\[\begin{array}{cccc|cccc} a & b & c & d & \alpha & \beta & \gamma & d \\ a & b & c & d & \alpha & \beta & \beta & d \\ a & b & c & d & \alpha & \alpha & \alpha & d \\ a & a & c & d & \alpha & \beta & \beta & d \\ a & a & c & d & \alpha & \alpha & \alpha & d \end{array}\]
and \(a\ b\ c\ d|\alpha\ \beta\ \gamma\ \delta\) will represent, in like manner, the several species,
\[\begin{array}{cccc|cccc} a & b & c & d & \alpha & \beta & \gamma & \delta \\ a & b & c & d & \alpha & \beta & \gamma & \gamma \\ a & b & c & d & \alpha & \beta & \beta & \beta \\ a & b & c & d & \alpha & \alpha & \alpha & \alpha \\ a & b & c & c & \alpha & \beta & \gamma & \gamma \\ a & b & c & c & \alpha & \beta & \beta & \beta \\ a & b & c & c & \alpha & \alpha & \alpha & \alpha \\ a & b & b & b & \alpha & \beta & \beta & \beta \\ a & b & b & b & \alpha & \alpha & \alpha & \alpha \\ a & b & c & d & \alpha & \alpha & \gamma & \gamma \\ a & b & c & c & \alpha & \alpha & \gamma & \gamma \\ a & b & b & b & \alpha & \alpha & \gamma & \gamma \end{array}\]

But \(a\ a\ c\ c|\alpha\ \alpha\ \gamma\ \gamma\) would belong to a different genus; for in such diptych we should have \(2a+2c=2\alpha+2\gamma\), and consequently \(a+c=\alpha+\gamma\) a new parallel; and \emph{à fortiori} \(a\ a\ a\ a|\alpha\ \alpha\ \gamma\ \gamma\) belongs to a different genus. The algebraical denumerants will be the same for all the last-written twelve species, namely, \(\Pi 3.\Pi 4\), that is 144, the maximum value for the fourth class,---the arithmetical denumerants, on the other hand, being respectively 144, 72, 24, 6, 36, 12, 3, 4, 1, 36, 18, 6. Possibly it may turn out that the number of species may be given by as simple or a simpler function of the index of the class as or than that which expresses the number of genera. It seems very desirable to ascertain if either or both is or are amenable to algebraical or analytical quantification.

As Crystallography was born of a chance observation by Haüy of the cleavage-planes of a single fortunately fragile specimen, and the theory of Invariants owes its existence to a solitary individual accidentally encountered and put on record by Eisenstein, so out of the slender study of the Norwich Spiral has sprung the vast and interminable Calculus of Cyclodes, which strikes such far-spreading and tenacious roots into the profoundest strata of \NFolio{S2}{683}denumeration, and, by this and the multitudinous and multifarious dependent theories which cluster around it, reminds one of the Scriptural comparison of the Kingdom of Heaven “to a grain of mustard-seed which a man took and cast into his garden, and it grew and waxed a great tree, and the fowls of the air lodged in the branches of it”\Fn{The three most remarkable and almost simultaneous births of time for the current year are, I think, Janssen's and Lockyer's hydrogenous solar chromosphere, Tyndall's indefinitely attenuated cometary matter, and the still more impalpable and shadowy product of cerebration embodied in diptychs with their \emph{quasi}-chemical composition and parallels stretching between and connecting, as it were, with forces of affinity the atomic elements of the associated geminate molecules, in this sketch set forth. All three theories have originated alike in observation, followed up by processes of experiment and verification working with very different instruments, but having the same \emph{primum mobile} in the human intelligence. On second thoughts I ought to tack on to this list of memorabilia, which must for ever make 1869 stand out in the Fasti of science, Capt. Andrew Noble's mechanical invention for measuring up to the millionth part of a second the rate of motion of a shot inside a cannon, and Dr Christian Wiener's wonderful realization in stereoscopic drawings of the Salmon-Cayley 27 lines on a cubic surface on the one hand, and on the other (Hermite's pupil, pupil worthy of his master) M. Camille Jordan's surprising discovery of their application to the trisection of Abelian functions. Surely with as good reason as had Archimedes to have the cylinder, cone, and sphere engraved on his tombstone might our distinguished countrymen leave testamentary directions for the cubic eikosi-heptagram to be engraved on theirs. Spirit of the Universe! whither are we drifting, and when, where, and how is all this to end?}.

(31) The annexed computation of the denumerants of \emph{diptychs} of the 3rd class and 8th and 9th orders respectively is given in illustration of articles (20) and (13).

The triadic partitionments of 8, it will be observed, are \(1\ 1\ 6\): \(1\ 2\ 5\): \(1\ 3\ 4\): \(2\ 2\ 4\): \(2\ 3\ 3\). Those of 9, \(1\ 1\ 7\): \(1\ 2\ 6\): \(1\ 3\ 5\): \(1\ 4\ 4\): \(2\ 2\ 5\): \(2\ 3\ 4\): \(3\ 3\ 3\). And of 7, \(1\ 1\ 5\): \(1\ 2\ 4\): \(1\ 3\ 3\): \(2\ 2\ 3\).

In the \(D\) column the denumerants of the unconformable diptychs are \emph{doubled}, in order to save the necessity of transposing the \emph{alæ} in summing for the total denumerant [the \(Q_{r,s}\) of Art. 13].
\[
\begin{array}{|c|c|r|} \hline \text{Diptychs} & & D \\ \hline 1\ 1\ 6 & 1\ 1\ 6 & 1 \\ 1\ 1\ 6 & 1\ 2\ 5 & 8 \\ 1\ 1\ 6 & 1\ 3\ 4 & 8 \\ 1\ 1\ 6 & 2\ 2\ 4 & 6 \\ 1\ 1\ 6 & 2\ 3\ 3 & 6 \\ 1\ 2\ 5 & 1\ 2\ 5 & 7 \\ 1\ 2\ 5 & 1\ 3\ 4 & 20 \\ 1\ 2\ 5 & 2\ 2\ 4 & 8 \\ 1\ 2\ 5 & 2\ 3\ 3 & 10 \\ 1\ 3\ 4 & 1\ 3\ 4 & 7 \\ 1\ 3\ 4 & 2\ 2\ 4 & 10 \\ 1\ 3\ 4 & 2\ 3\ 3 & 8 \\ 2\ 2\ 4 & 2\ 2\ 4 & 1 \\ 2\ 2\ 4 & 2\ 3\ 3 & 4 \\ 2\ 3\ 3 & 2\ 3\ 3 & 1 \\ \hline \frac{\Pi 7\Pi 6}{\Pi 3\Pi 2\Pi 5\Pi 4}= & & 105 \\ \hline \end{array}\]
\NFolio{S2}{684}\[\begin{array}{|c|c|r|} \hline \text{Diptychs} & & D \\ \hline 1\ 1\ 5 & 1\ 1\ 5 & 1 \\ 1\ 1\ 5 & 1\ 2\ 4 & 8 \\ 1\ 1\ 5 & 1\ 3\ 3 & 4 \\ 1\ 1\ 5 & 2\ 2\ 3 & 6 \\ 1\ 2\ 4 & 1\ 2\ 4 & 7 \\ 1\ 2\ 4 & 1\ 3\ 3 & 10 \\ 1\ 2\ 4 & 2\ 2\ 3 & 8 \\ 1\ 3\ 3 & 1\ 3\ 3 & 1 \\ 1\ 3\ 3 & 2\ 2\ 3 & 4 \\ 2\ 2\ 3 & 2\ 2\ 3 & 1 \\ \hline \frac{\Pi 6\Pi 5}{\Pi 3\Pi 2\Pi 4\Pi 3}= & & 50\FnM{en260} \\ \hline \end{array}\]\FnT{en260}{This Table has been already given, differently arranged, at page [677], where, however, the numbers corresponding to pairs in the \(D\) column are not, as here, doubled.}
\[\begin{array}{|c|c|r|} \hline \text{Diptychs} & & D \\ \hline 1\ 1\ 7 & 1\ 1\ 7 & 1 \\ 1\ 1\ 7 & 1\ 2\ 6 & 8 \\ 1\ 1\ 7 & 1\ 3\ 5 & 8 \\ 1\ 1\ 7 & 1\ 4\ 4 & 4 \\ 1\ 1\ 7 & 2\ 2\ 5 & 6 \\ 1\ 1\ 7 & 2\ 3\ 4 & 12 \\ 1\ 1\ 7 & 3\ 3\ 3 & 2 \\ 1\ 2\ 6 & 1\ 2\ 6 & 7 \\ 1\ 2\ 6 & 1\ 3\ 5 & 20 \\ 1\ 2\ 6 & 1\ 4\ 4 & 10 \\ 1\ 2\ 6 & 2\ 2\ 5 & 8 \\ 1\ 2\ 6 & 2\ 3\ 4 & 20 \\ 1\ 2\ 6 & 3\ 3\ 3 & 4 \\ 1\ 3\ 5 & 1\ 3\ 5 & 7 \\ 1\ 3\ 5 & 1\ 4\ 4 & 10 \\ 1\ 3\ 5 & 2\ 2\ 5 & 10 \\ 1\ 3\ 5 & 2\ 3\ 4 & 20 \\ 1\ 3\ 5 & 3\ 3\ 3 & 2 \\ 1\ 4\ 4 & 1\ 4\ 4 & 1 \\ 1\ 4\ 4 & 2\ 2\ 5 & 6 \\ 1\ 4\ 4 & 2\ 3\ 4 & 8 \\ 1\ 4\ 4 & 3\ 3\ 3 & 2 \\ 2\ 2\ 5 & 2\ 2\ 5 & 1 \\ 2\ 2\ 5 & 2\ 3\ 4 & 8 \\ 2\ 2\ 5 & 3\ 3\ 3 & 2 \\ 2\ 3\ 4 & 2\ 3\ 4 & 7 \\ 2\ 3\ 4 & 3\ 3\ 3 & 2 \\ 3\ 3\ 3 & 3\ 3\ 3 & 0 \\ \hline \frac{\Pi 8\Pi 7}{\Pi 3\Pi 2\Pi 6\Pi 5}= & & 196 \\ \hline \end{array}\]

\NFolio{S2}{685}(32) The Tables following illustrate the values assigned to the special denumerants (\(\Delta\) column) in the Tables of Arts. 21, 22. The diptychs being of the conformable kind, are, for greater simplicity, represented each by a single \emph{ala.} The asterisk at the side distinguishes those diptychs in which one or more binomial parallel equalities exist.
\[\begin{array}{|r|r|} \hline \text{Class}=8 & \\ \text{Order}=28 & \\ \hline \text{Ala} & \Delta \\ \hline 1.1.1.11 & 1 \\ 1.1.2.10 & 4 \\ 1.1.3.9 & 4 \\ 1.1.4.8 & 4 \\ 1.1.5.7 & 4 \\ 1.1.6.6 & 1 \\ 1.2.2.9 & 4 \\ 1.2.3.8 & 9 \\ 1.2.4.7 & 9 \\ \ast 1.2.5.6 & 7 \\ 1.3.3.7 & 4 \\ \ast 1.3.4.6 & 7 \\ 1.3.5.5 & 4 \\ 1.4.4.5 & 4 \\ 2.2.2.8 & 1 \\ 2.2.3.7 & 4 \\ 2.2.4.6 & 4 \\ 2.2.5.5 & 1 \\ 2.3.3.6 & 4 \\ \ast 2.3.4.5 & 7 \\ 2.4.4.4 & 1 \\ 3.3.3.5 & 1 \\ 3.3.4.4 & 1 \\ \hline \frac{\{\Pi(5+2-1)\}^2}{\Pi 1\Pi 2\Pi 4\Pi 5}= & 90 \\ \hline \end{array}\]
\[\begin{array}{|r|r|} \hline \text{Class}=10 & \\ \text{Order}=30 & \\ \hline \text{Ala} & \Delta \\ \hline 1.1.1.1.11 & 1 \\ 1.1.1.2.10 & 6 \\ 1.1.1.3.9 & 6 \\ 1.1.1.4.8 & 6 \\ 1.1.1.5.7 & 6 \\ 1.1.1.6.6 & 2 \\ 1.1.2.2.9 & 9 \\ 1.1.2.3.8 & 21 \\ 1.1.2.4.7 & 21 \\ \Sic{601}1.1.2.5.6 & 19 \\ 1.1.3.3.7 & 9 \\ \ast 1.1.3.4.6 & 19 \\ 1.1.3.5.5 & 9 \\ 1.1.4.4.5 & 9 \\ 1.2.2.2.8 & 6 \\ \ast 1.2.2.3.7 & 20 \\ 1.2.2.4.6 & 21 \\ 1.2.2.5.5 & 9 \\ 1.2.3.3.6 & 21 \\ \ast 1.2.3.4.5 & 39 \\ 1.2.4.4.4 & 6 \\ \ast 1.3.3.3.5 & 5 \\ 1.3.3.4.4 & 9 \\ 2.2.2.2.7 & 1 \\ 2.2.2.3.6 & 6 \\ 2.2.2.4.5 & 6 \\ 2.2.3.3.5 & 9 \\ 2.2.3.4.4 & 9 \\ \ast 2.3.3.3.4 & 5 \\ 3.3.3.3.3 & 0 \\ \hline \frac{\Pi 6.\Pi 7}{\Pi 4.\Pi 5(\Pi 2)^2}= & 315 \\ \hline \end{array}\]
\[\begin{array}{|r|r|} \hline \FnM{en261}\text{Class}=10 & \\ \text{Order}=32 & \\ \hline \text{Ala} & \Delta \\ \hline 1.1.1.1.12 & 1 \\ 1.1.1.2.11 & 6 \\ 1.1.1.3.10 & 6 \\ 1.1.1.4.9 & 6 \\ 1.1.1.5.8 & 6 \\ 1.1.1.6.7 & 6 \\ 1.1.2.2.10 & 9 \\ 1.1.2.3.9 & 21 \\ 1.1.2.4.8 & 21 \\ 1.1.2.5.7 & 21 \\ 1.1.2.6.6 & 9 \\ 1.1.3.3.8 & 9 \\ 1.1.3.4.7 & 21 \\ 1.1.3.5.6 & 21 \\ 1.1.4.4.6 & 9 \\ 1.1.4.5.5 & 9 \\ 1.2.2.2.9 & 6 \\ \ast 1.2.2.3.8 & 20 \\ 1.2.2.4.7 & 21 \\ \ast 1.2.2.5.6 & 19 \\ 1.2.3.3.7 & 21 \\ \ast 1.2.3.4.6 & 41 \\ 1.2.3.5.5 & 21 \\ \ast 1.2.4.4.5 & 19 \\ 1.3.3.3.6 & 6 \\ \ast 1.3.3.4.5 & 20 \\ 1.3.4.4.4 & 6 \\ 2.2.2.2.8 & 1 \\ 2.2.2.3.7 & 6 \\ 2.2.2.4.6 & 6 \\ 2.2.2.5.5 & 2 \\ 2.2.3.3.6 & 9 \\ \ast 2.2.3.4.5 & 19 \\ 2.2.4.4.4 & 2 \\ 2.3.3.3.5 & 6 \\ \ast 2.3.3.4.4 & 8 \\ 3.3.3.3.4 & 1 \\ \hline \frac{(\Pi 7)^2}{(\Pi 5\Pi 2)^2}= & 441 \\ \hline \end{array}\]\FnT{en261}{That is, the cyclode is of such class and order, but the diptych is of class 5 and order 16, and so for the rest. I repeat that the diptychical class and order is the number of elements and their sum in \emph{each} ala, and must be doubled to give the class and order of the corresponding cyclode.}
\NFolio{S2}{686}\[\begin{array}{|l|r|} \hline \text{Class}=10 & \\ \text{Order}=34 & \\ \hline \text{Ala} & \Delta \\ \hline 1.1.1.1.13 & 1 \\ 1.1.1.2.12 & 6 \\ 1.1.1.3.11 & 6 \\ 1.1.1.4.10 & 6 \\ 1.1.1.5.9 & 6 \\ 1.1.1.6.8 & 6 \\ 1.1.1.7.7 & 2 \\ 1.1.2.2.11 & 9 \\ 1.1.2.3.10 & 21 \\ 1.1.2.4.9 & 21 \\ 1.1.2.5.8 & 21 \\ \dot{1}.1.\dot{2}.\dot{6}.\dot{7} & 19 \\ 1.1.3.3.9 & 9 \\ 1.1.3.4.8 & 21 \\ \dot{1}.1.\dot{3}.\dot{5}.\dot{7} & 19 \\ 1.1.3.6.6 & 9 \\ 1.\dot{1}.\dot{4}.\dot{4}.\dot{7} & 8 \\ 1.1.4.5.6 & 21 \\ 1.1.5.5.5 & 2 \\ 1.2.2.2.10 & 6 \\ \dot{1}.\dot{2}.\dot{2}.\dot{3}.9 & 20 \\ 1.2.2.4.8 & 21 \\ 1.2.2.5.7 & 21 \\ 1.2.2.6.6 & 9 \\ 1.2.3.3.8 & 21 \\ \hline \end{array}\]
\[\begin{array}{|l|r|} \hline \text{Class}=10 & \\ \text{Order}=34 & \\ \hline \text{Ala} & \Delta \\ \hline \dot{1}.\dot{2}.\dot{3}.\dot{4}.7 & 43 \\ \dot{1}.\Mk{./}{2}.\Mk{/}{3}.\Mk{./}{5}.\Mk{./}{6} & 41 \\ 1.\dot{2}.\dot{4}.\dot{4}.\dot{6} & 20 \\ \dot{1}.\dot{2}.\dot{4}.\dot{5}.5 & 19 \\ 1.3.3.3.7 & 6 \\ \dot{1}.3.\dot{3}.\dot{4}.\dot{6} & 19 \\ \dot{1}.\dot{3}.\dot{3}.\dot{5}.5 & 8 \\ 1.\dot{3}.\dot{4}.\dot{4}.\dot{5} & 20 \\ 1.4.4.4.4 & 1 \\ 2.2.2.2.9 & 1 \\ 2.2.2.3.8 & 6 \\ 2.2.2.4.7 & 6 \\ 2.2.2.5.6 & 6 \\ 2.2.3.3.7 & 9 \\ 2.2.3.4.6 & 21 \\ 2.2.3.5.5 & 9 \\ 2.2.4.4.5 & 9 \\ 2.3.3.3.6 & 6 \\ \Mk{./}{2}.\Mk{./}{3}.\dot{3}.\Mk{./}{4}.\Mk{/}{5} & 18 \\ 2.3.4.4.4 & 6 \\ 3.3.3.3.5 & 1 \\ 3.3.3.4.4 & 2 \\ \hline \frac{\Pi 8\Pi 7}{\Pi 6\Pi 5(\Pi 2)^2}= & 588 \\ \text{Here }s=5, r=12, & \\ k=2, h=6\FnM{en262} & \\ \hline \end{array}\]\FnT{en262}{See second footnote, p. [669].}

In the above Table, and those which follow, instead of using asterisks (danger-signals, so to say) as in the three Tables immediately preceding to indicate the existence of parallel equalities, I have employed the much more perfect method of connotation which actually exhibits such equalities to the eye.
\NFolio{S2}{687}\[\begin{array}{|l|r|} \hline \text{Class}=10 & \\ \text{Order}=40 & \\ \hline \text{Ala} & \Delta \\ \hline 1\ 1\ 1\ 1\ 16 & 1 \\ 1\ 1\ 1\ 2\ 15 & 6 \\ 1\ 1\ 1\ 3\ 14 & 6 \\ 1\ 1\ 1\ 4\ 13 & 6 \\ 1\ 1\ 1\ 5\ 12 & 6 \\ 1\ 1\ 1\ 6\ 11 & 6 \\ 1\ 1\ 1\ 7\ 10 & 6 \\ 1\ 1\ 1\ 8\ 9 & 6 \\ 1\ 1\ 2\ 2\ 14 & 9 \\ 1\ 1\ 2\ 3\ 13 & 21 \\ 1\ 1\ 2\ 4\ 12 & 21 \\ 1\ 1\ 2\ 5\ 11 & 21 \\ 1\ 1\ 2\ 6\ 10 & 21 \\ 1\ 1\ 2\ 7\ 9 & 21 \\ 1\ 1\ 2\ 8\ 8 & 9 \\ 1\ 1\ 3\ 3\ 12 & 9 \\ 1\ 1\ 3\ 4\ 11 & 21 \\ 1\ 1\ 3\ 5\ 10 & 21 \\ 1\ 1\ 3\ 6\ 9 & 21 \\ 1\ 1\ 3\ 7\ 8 & 21 \\ 1\ 1\ 4\ 4\ 10 & 9 \\ 1\ 1\ 4\ 5\ 9 & 21 \\ 1\ 1\ 4\ 6\ 8 & 21 \\ 1\ 1\ 4\ 7\ 7 & 9 \\ 1\ 1\ 5\ 5\ 8 & 9 \\ 1\ 1\ 5\ 6\ 7 & 21 \\ 1\ 1\ 6\ 6\ 6 & 2 \\ 1\ 2\ 2\ 2\ 13 & 6 \\ \dot{1}\ \dot{2}\ \dot{2}\ \dot{3}\ 12 & 20 \\ \hline \end{array}\]
\[\begin{array}{|l|r|} \hline \text{Class}=10 & \\ \text{Order}=40 & \\ \hline \text{Ala} & \Delta \\ \hline 1\ 2\ 2\ 4\ 11 & 21 \\ 1\ 2\ 2\ 5\ 10 & 21 \\ 1\ 2\ 2\ 6\ 9 & 21 \\ \dot{1}\ 2\ \dot{2}\ \dot{7}\ \dot{8} & 19 \\ 1\ 2\ 3\ 3\ 11 & 21 \\ \dot{1}\ \dot{2}\ \dot{3}\ \dot{4}\ 10 & 43 \\ 1\ 2\ 3\ 5\ 9 & 45 \\ \dot{1}\ 2\ \dot{3}\ \dot{6}\ \dot{8} & 43 \\ 1\ 2\ 3\ 7\ 7 & 21 \\ 1\ 2\ 4\ 4\ 9 & 21 \\ \Mk{/.}{1}\ \dot{2}\ \Mk{./}{4}\ \Mk{./}{5}\ 8\Sic{602} & 41 \\ \dot{1}\ \dot{2}\ 4\ \dot{6}\ \dot{7} & 43 \\ 1\ 2\ 5\ 5\ 7 & 21 \\ \dot{1}\ \dot{2}\ \dot{5}\ \dot{6}\ 6 & 19 \\ 1\ 3\ 3\ 3\ 10 & 6 \\ 1\ 3\ 3\ 4\ 9 & 21 \\ \dot{1}\ \dot{3}\ \dot{3}\ \dot{5}\ 8 & 20 \\ 1\ 3\ 3\ 6\ 7 & 21 \\ 1\ 3\ 4\ 4\ 8 & 21 \\ \dot{1}\ \dot{3}\ 4\ \dot{5}\ \dot{7} & 43 \\ \dot{1}\ \dot{3}\ \dot{4}\ \dot{6}\ 6 & 19 \\ 1\ 3\ 5\ 5\ 6 & 21 \\ \dot{1}\ \dot{4}\ \dot{4}\ 4\ \dot{7} & 5 \\ 1\ 4\ 4\ 5\ 6 & 21 \\ 1\ 4\ 5\ 5\ 5 & 6 \\ 2\ 2\ 2\ 2\ 12 & 1 \\ 2\ 2\ 2\ 3\ 11 & 6 \\ 2\ 2\ 2\ 4\ 10 & 6 \\ 2\ 2\ 2\ 5\ 9 & 6 \\ \hline \end{array}\]
\[\begin{array}{|l|r|} \hline \text{Class}=10 & \\ \text{Order}=40 & \\ \hline \text{Ala} & \Delta \\ \hline 2\ 2\ 2\ 6\ 8 & 6 \\ 2\ 2\ 2\ 7\ 7 & 2 \\ 2\ 2\ 3\ 3\ 10 & 9 \\ 2\ 2\ 3\ 4\ 9 & 21 \\ 2\ 2\ 3\ 5\ 8 & 21 \\ 2\ \dot{2}\ \dot{3}\ \dot{6}\ \dot{7} & 19 \\ 2\ 2\ 4\ 4\ 8 & 9 \\ 2\ \dot{2}\ \dot{4}\ \dot{5}\ \dot{7} & 19 \\ 2\ 2\ 4\ 6\ 6 & 9 \\ 2\ 2\ 5\ 5\ 6 & 9 \\ 2\ 3\ 3\ 3\ 9 & 6 \\ \dot{2}\ \dot{3}\ \dot{3}\ \dot{4}\ 8 & 20 \\ 2\ 3\ 3\ 5\ 7 & 21 \\ 2\ 3\ 3\ 6\ 6 & 9 \\ 2\ 3\ 4\ 4\ 7 & 21 \\ \Mk{./}{2}\ \Mk{/.*}{3}\ \Mk{.*}{4}\ \Mk{./*}{5}\ \Mk{/*}{6} & 39 \\ 2\ 3\ 5\ 5\ 5 & 6 \\ \dot{2}\ \dot{4}\ 4\ \dot{4}\ \dot{6} & 5 \\ 2\ 4\ 4\ 5\ 5 & 9 \\ 3\ 3\ 3\ 3\ 8 & 1 \\ 3\ 3\ 3\ 4\ 7 & 6 \\ 3\ 3\ 3\ 5\ 6 & 6 \\ 3\ 3\ 4\ 4\ 6 & 9 \\ 3\ 3\ 4\ 5\ 5 & 9 \\ \dot{3}\ \dot{4}\ \dot{4}\ 4\ \dot{5} & 5 \\ 4\ 4\ 4\ 4\ 4 & 0 \\ \hline \left(\frac{\Pi 9}{\Pi 2\Pi 7}\right)^2= & 1296\FnM{en263} \\ \text{Here }s=5, r=15, & \\ k=2, h=7 & \\ \hline \end{array}\]\FnT{en263}{The \emph{fall} in the arithmetical denumerant due to the existence of binomial parallelisms in the 4th or 5th diptychical class is easily recollected by aid of the following rule. Every such parallelism causes a fall of 2 units unless two elements in the parallel are identical, in which case the fall is of a single unit; but in applying this rule elements of the same name are not to be counted more than once over in the same parallel. Calling the two varieties of binomial conjugation \(A\) and \(B\) respectively, it will be found that we may have \(B\) or \(A\), or \(A\) and \(B\), or \(A\) and \(A\), or \(A\) and \(A\) and \(A\) coexisting in the same diptych of the 5th class, causing respectively falls of 1, 2, 3, 4, 6 units in the corresponding values of \(\Delta\). It may not unlikely be possible to give rules for assigning the effect of any polynomial parallel on the denumerant in all cases; and then the theory will be greatly simplified, as we shall have only to deal with diptychs of the form \(a^rb^sc^t\ldots|\alpha^\rho\beta^\sigma\ldots\) freed from all latent parallelisms. I am virtually in possession of a complete theory of the special denumerants for diptychs of the form \([a^r.b^s.c^t\ldots]^2\) on the supposition of the absence of binomial or other polynomial parallel equalities. As regards the method of connotation for singling out the terms which enter into any parallel, a remark may be made which is of some importance, namely, that given such terms, and provided that the parallelism is \emph{irreducible}, that is, not implied in parallelisms of a lower order, the resolution of the parallel into an equation can be effected in only one way. Hence, as we may always reject \emph{reducible} parallels, the method of connotation is exempt from all ambiguity in its application to the single \emph{alæ} of conformable diptychs. As to diptychs with the alæ both expressed, the method of connotation actually exhibits not only the parallels, but the equations which they respectively contain. \NPar It is worth while to notice how gradually and slowly the final form of the theory is evolved. The first reducible cyclode is of the 2nd order. The plurality of such cyclodes only begins to show itself in the 6th order; the existence of non-symmetrical ones, in the 8th; congeminate pairs, in the 12th; reduction in the value of \(\Delta\) (the special denumerant) owing to the existence of parallel equalities (other than identities), in the 16th. In like manner, I discovered in the theory of partitions that it is not until we have entered upon the discussion of ternary equation-systems that we can be said to have cleared out of the narrows and to be sailing on the open sea; for only then do the most essential features of the theory and its geometrical basis begin to disclose themselves. A very similar remark applies to my unpublished generalization of Gauss's method of interpolation, which I have extended to multiple integrals of all degrees of multiplicity. So, too, it is well known that the algebraical or geometrical theory of forms does not exhibit itself in its true colours until we have passed beyond the case of the second degree, which is quite a world within itself \emph{conditionally unlimited}, incongruent as this association of epithets may sound to the unpurged ears of the Hamiltonian school of metaphysicians.}

\NFolio{S2}{688}Anyone desirous of mastering the foregoing exposition (the cradle of a theory complementary to the existing theory of algebraical curves) will do well to possess himself of the ideas conveyed by the new or newly applied terms of art scattered up and down through the outline and resumed in the annexed stenograph: Continued Involutes; Cyclodes, their Pole and Parabolic function; Unicursal Relation; Norwich Spiral; Reducible Cyclodes and their Bifid functions; Algebraico-Diophantine condition; Symmetrical, Congeminate and Contrageminate forms; Compound Logarithmic Waves and Wavelets; Partitionments; Representative Diptychs, their Alæ conformable and unconformable; Monistic and Dualistic equation-systems; Algebraical and Arithmetical Denumeration; Zigzag Multiplication of continuous lines or columns; Pneumatic Analysis; Evaporation (partial and total); Consolidation; Reduction; Parallel Equalities; Mononomial, Binomial, and Polynomial Parallels (Reducible and Irreducible); Connotation; Order, Class, Genus, and Species of Cyclodes and Diptychs; Special and Total Denumerants. The quotation at the head of the paper is from an article by M. Réville in the \emph{Revue des deux Mondes} for the present July, “sur la Science des Religions.” I have since found that a strikingly similar passage occurs in Dr Mansel's Bampton Lectures:---“The only test \emph{of truth} is \emph{the harmonious consent of all human faculties.}”

\UnitStart{104}{PAPER 104}{104. The Story of an Equation in Differences of the Second Order}
\NFolio{S2}{689}\PaperTitle{The Story of an Equation in Differences of the Second Order}
\SourceLine{\emph{Philosophical Magazine}, \textsc{xxxvii}. (1869), pp. 225--227.}
\textsc{My} recent researches into the order of the various systems of equations which serve to determine the forms of reducible cyclodes have led me to notice an equation in the second order of differences which I imagine is new, and possesses a peculiarly interesting complete integral.

If we call
\[fx=(x^2-a^2)^i(x^2-b^2)^j(x^2-c^2)^k\ldots,\]
and (\(i\), \(j\), \(k\), \(\ldots\) \&c. being given) determine \(a\), \(b\), \(c\), \(\ldots\) \&c. so as to make
\[(fx)^2+(f'x)^2\]
a complete square, and if we suppose the indices \(i\), \(j\), \(k\), \(\ldots\) to consist of \(\lambda\) integers of one value, \(\mu\) integers of a second value, \(\nu\) of a third, and so on, the number of solutions of the problem will \emph{in general} depend not on \(i\), \(j\), \(k\), \(\ldots\) but on the derived integers \(\lambda\), \(\mu\), \(\nu\), \(\ldots\); and we may denote the maximum value of this number by the type \([\lambda,\penalty300  \mu,\penalty300  \nu,\penalty300  \ldots]\)\Fn{For example, if \[fx=(x^2-a^2)^i(x^2-b^2)^j(x^2-c^2)^k(x^2-d^2)^l,\] the type is \([1,\penalty300  1,\penalty300  1,\penalty300  1]\), of which the maximum value is 9; but if the sum of any two of the quantities \(i\), \(j\), \(k\), \(l\) happens to become equal to the sum of the other two, the order sinks and is either 8 or 7; I am not quite certain which at present, although it is more probably the former.}.

Now I have been able to establish the following theorem of derivation as a particular case of a more general one of which the clue is in my hands:---
\[\begin{gathered}{} [1, \lambda, \mu, \nu, \ldots]=[\lambda, \mu, \nu, \ldots]+\Sigma(\lambda^2-\lambda)[1, \lambda-2, \mu, \nu, \ldots] \\ +2\Sigma\lambda\mu[1, \lambda-1, \mu-1, \nu, \ldots]. \end{gathered}\]
Suppose now that \(\lambda\), \(\mu\), \(\nu\), \(\ldots\) all become unity, and that we call
\[[1, 1, 1, \ldots\text{ to }n\text{ terms}]=\Omega_n,\]
then the theorem above stated gives the relation
\[\Omega_n=\Omega_{n-1}+(n-1)(n-2)\Omega_{n-2}.\]

\NFolio{S2}{690}But by virtue of the form of the equations for finding \(fx\), I know independently that \(\Omega_n\) is the product of \(n\) terms of the progression
\[1, 1, 2, 2, 3, 3, 4\Sic{603}, \ldots\]
Hence we have one particular solution of the above equation in differences. To find the second, if we make \(\Omega_1\) and \(\Omega_2\), 1 and 2 respectively instead of 1, 1, it will be found that the \(n\)th term becomes the product of \(n\) terms of the analogous progression \(1,\penalty300  2,\penalty300  2,\penalty300  4,\penalty300  4,\penalty300  6,\penalty300  6\ldots\). Thus, then, we are in possession of the complete integral of the equation
\[u_{x+1}=u_x+(x^2-x)u_{x-1},\]
namely
\[\begin{aligned} u_{2x}&=C.1^2.3^2.5^2\ldots(2x-1)^2+K.2^2.4^2\ldots(2x-2)^2 2x, \\ u_{2x+1}&=C.1^2.3^2.5^2\ldots(2x-1)^2(2x+1)+K.2^2.4^2\ldots(2x)^2. \end{aligned}\]
Writing \(u_x=1.2.3\ldots(x-1)v_x\), the above equation takes the remarkably simple form
\[v_{x+1}-v_{x-1}=\frac{v_x}{x}\FnM{en264}.\]\FnT{en264}{Whether taken under this or the original form, the equation will be found to lie \emph{outside} the cases of integrable linear difference equations of the second order with linear or quadratic coefficients given by the late Mr Boole in his valuable treatise on finite differences. In the second form the solution ought by Laplace's method to be representable by a definite integral. Expressed under the more ordinary form the integral is as follows: \[\begin{aligned} v_{2x}&=C\frac{3.5.7\ldots(2x-1)}{2.4.6\ldots(2x-2)}+K\frac{2.4.6\ldots(2x)}{1.3.5\ldots(2x-1)}, \\ v_{2x-1}&=C\frac{3.5.7\ldots(2x-1)}{2.4.6\ldots(2x-2)}+K\frac{2.4.6\ldots(2x-2)}{1.3.5\ldots(2x-3)}. \end{aligned}\]}

The romance of algebra presents few episodes more wonderful than this specimen of the way in which the determination of the degree of an equation resulting from elimination can be made to contribute a new and by no means obvious fact to the Calculus of Differences.

\UnitStart{105}{PAPER 105}{105. Note on a New Continued Fraction Applicable to the Quadrature of the Circle}
\NFolio{S2}{691}\PaperTitle{Note on a New Continued Fraction Applicable to the Quadrature of the Circle}
\SourceLine{\emph{Philosophical Magazine}, \textsc{xxxvii}. (1869), pp. 373--375.}
\textsc{In} a recent note inserted by the author in the \emph{Philosophical Magazine} it was virtually shown, and indeed becomes almost self-evident \emph{as soon as stated}, that the equation \(u_{x+1}=\frac{u_x}{x}+u_{x-1}\) possesses two particular integrals, \(\alpha_x\), \(\beta_x\), which are the products of \(x\) terms of the respective progressions
\[\begin{gathered}{} [1, 1, \frac{3}{2}, 1, \frac{5}{4}, 1, \frac{7}{6}, \ldots]; \\{} [1, \frac{2}{1}, 1, \frac{4}{3}, 1, \frac{6}{5}, 1, \ldots]. \end{gathered}\]

Now any continued fraction whose partial quotients are
\[\frac{1}{k}, \frac{1}{k+1}, \ldots, \frac{1}{x}\]
will be equal to the ratio of some two particular values of \(u_x\) in the above equation, that is, of two linear functions of \(\alpha_x\), \(\beta_x\); and in especial when \(k=1\) it will be found very easily that this fraction is \(\frac{\beta_x-\alpha_x}{\alpha_x}\).

But, on supposing \(x\) infinite, \(\frac{\beta_x}{\alpha_x}\) becomes equal to the well-known factorial expression for \(\frac{\pi}{2}\), viz. \(\frac{2}{1}.\frac{2}{3}.\frac{4}{3}.\frac{4}{5}.\Sic{604}\frac{6}{7}\ldots\). Hence we may deduce the following value for \(\frac{\pi}{2}\) under the form of a continued fraction, namely,
\[\frac{\pi}{2}=1+\cfrac{1}{1+\cfrac{1}{2^{-1}+\cfrac{1}{3^{-1}+\cfrac{1}{4^{-1}\text{ \emph{ad infinitum.}}}}}}\]

\NFolio{S2}{692}Reverting to pure integers, the above equality may be written as follows,
\[\frac{\pi}{2}=1+\cfrac{1}{1+\cfrac{2}{1+\cfrac{6}{1+\cfrac{12}{1+\cfrac{20}{1\text{ \emph{ad infinitum},}}}}}}\]
the denominators of the partial fractions being all units, and the numerators (after the first) the doubles of the natural series of triangular numbers \(1,\penalty300  3,\penalty300  6,\penalty300  10\ldots\). This is obviously the simplest form of continued fraction for \(\pi\) that can be given, and yet, strange to say, has not, I believe, before been observed. Truly wonders never cease!

At first sight it might seem as if the above-stated continued fraction were incapable of teaching anything that cannot be got direct out of the Wallisian representation itself that has become transformed into it. Thus, for example, the convergent
\[1+\frac{1}{1+}\,\frac{2}{1+}\,\frac{6}{1+}\,\frac{12}{1},\text{ that is }\frac{64}{45},\]
is identical with the corresponding factorial product \(\frac{2.2.4.4}{1.3.3.5}\). But I think a substantial difference does arise in favour of the continued fraction form, inasmuch as it indicates a certain obvious correction to be applied in order that the convergence may become more exact. For if we call
\[\frac{n(n+1)}{1+}\,\frac{(n+1)(n+2)}{1+}\,\ldots\text{ \emph{ad infinitum} }=u_n,\]
we have \(u_n=\frac{n^2+n}{1+u_{n+1}}\). This shows that \(u_n\) cannot remain finite when \(n\) becomes infinite; for then \(u_{n+1}\) would also be finite, and consequently \(u_n\) would be a finite fraction of infinity, which is a contradiction in terms.

Hence ultimately
\[u_n.u_{n+1}=n^2+n,\text{ that is }u_n=n,\]
or, in other words,
\[\frac{1}{n^{-1}+}\,\frac{1}{(n+1)^{-1}+}\,\frac{1}{(n+2)^{-1}+}\,\ldots\text{ \emph{ad infinitum},}\]
converges (and, it may be shown, always in an \emph{ascending} direction) towards unity as its limit when \(n\) converges towards infinity. Thus we may write when \(n\) is very great,
\[\frac{\pi}{2}=1+\frac{1}{1+}\,\frac{2}{1+}\,\frac{6}{1+}\,\ldots+\frac{n^2-n}{1+n}\FnM{en265}.\]\FnT{en265}{This comes to the same thing as saying that for the purposes of calculation the continued fraction should be always considered as ending with a numerator, 1, and not with a denominator, \(\frac{1}{k}\). For example, \(1+\frac{1}{1+1}\), that is, \(\frac{3}{2}\) is a good deal nearer to \(\frac{\pi}{2}\) than \(1+\frac{1}{1+2}\), that is, \(\frac{4}{3}\), is; and so \(1+\frac{1}{1+}\,\frac{1}{\frac{1}{2}+1}\), or \(\frac{8}{5}\), is much nearer to it than \(1+\frac{1}{1+}\,\frac{1}{\frac{1}{2}+3}\), that is, \(\frac{16}{9}\), is. \NPar By taking the mean between two such consecutive corrected convergents, or, still better, the mean between two such consecutive means, and so on, a few terms will serve to give a very close approximation indeed to the limit \(\frac{\pi}{2}\).}

\NFolio{S2}{693}For example, when \(n=4\), \(\frac{\pi}{2}\) approximately equals
\[1+\frac{1}{1+}\,\frac{2}{1+}\,\frac{6}{1+}\,\frac{12}{1+4},\text{ that is }=\frac{128}{81},\text{ or }1\cdot5802,\]
and, when \(n=5\), will be found to be \(\frac{352}{225}\) or \(1\cdot5644\). The uncorrected convergent corresponding to the former of these is, as we have seen, \(\frac{64}{45}\), or \(1\cdot4222\); and the next is \(\frac{384}{225}\), or \(1\cdot7056\), the true value of \(\frac{\pi}{2}\) being \(1\cdot5708\). The errors given by the uncorrected factorial values are \(\cdot1486\) and \(\cdot1348\) respectively (of course with opposite signs), whereas the errors corresponding to the corrected values are only \(\cdot0094\) and \(\cdot0064\); the approximation being thus more than fifteen and twenty-one times bettered for the fourth and fifth convergents respectively by aid of the correction.

\UnitStart{106}{PAPER 106}{106. On Two Remarkable Resultants Arising Out of the Theory of Rectifiable Compound Logarithmic Waves}
\NFolio{S2}{694}\PaperTitle{On Two Remarkable Resultants Arising Out of the Theory of Rectifiable Compound Logarithmic Waves}
\SourceLine{\emph{Philosophical Magazine}, \textsc{xxxvii}. (1869), pp. 375--382.}
\textsc{The} fruitful investigations in which I have been for some time past engaged concerning reducible cyclodes and rectifiable compound logarithmic waves have led me \emph{inter alia} to notice a problem of elimination which from its elegance and peculiarity is, I think, worthy of being offered in a detached form to the \emph{Philosophical Magazine.}

Suppose any number of equations (to fix the ideas say four) of the form which follows:
\[\begin{aligned} U&=ax+by+cz+dt=0,\\ V&=ax^3+by^3+cz^3+dt^3=0,\\ W&=ax^5+by^5+cz^5+dt^5=0,\\ \Omega&=ax^7+by^7+cz^7+dt^7=0. \end{aligned}\]
If these be regarded as surfaces, they can only be made to intersect in one or another of a definite number of points.

For in the case of intersection we must evidently have
\[dt.\begin{vmatrix} 1 & 1 & 1 & 1\\ x^2 & y^2 & z^2 & t^2\\ x^4 & y^4 & z^4 & t^4\\ x^6 & y^6 & z^6 & t^6 \end{vmatrix},\text{ that is }dt\zeta(x^2, y^2, z^2, t^2)=0,\]
\(\zeta\) being the symbol which expresses the product of the differences of the quantities which it affects. Hence
\[\begin{gathered} x\pm y=0\text{ or }x\pm z=0\text{ or }y\pm z=0\text{ or }x\pm t=0\text{ or }y\pm t=0\\ \text{ or }z\pm t=0\text{ or }t=0. \end{gathered}\] \NFolio{S2}{695}Hence it will easily be seen by substitution and successive reduction that the points of intersection are confined to those hereinunder stated and their analogues, namely
\[\begin{aligned} &x=\pm y=\pm z=\pm t,\\ &x=\pm y=\pm z,\quad t=0,\\ &x=\pm y,\quad z=0,\quad t=0,\\ &x=0,\quad y=0,\quad z=0, \end{aligned}\]
the total number of points in the group being
\[2^3+4.2^2+6.2+4,\text{ that is }\frac{3^4-1}{2};\]
and so in general for \(n\) such equations the number of possible points of intersection will be \(\frac{3^n-1}{2}\).

As regards the resultant, we have
\[\begin{vmatrix} 1 & 1 & 1\\ x^2 & y^2 & z^2\\ x^4 & y^4 & z^4 \end{vmatrix}\Omega+(.)W+(.)V+(.)U=dt\zeta(x^2, y^2, z^2, t^2).\]
Hence the resultant of \(U\), \(V\), \(W\), \(\Omega\) is the same as that of
\[U, V, W, dt.\zeta(x^2, y^2, z^2, t^2),\]
divided by the resultant of
\[U, V, W, \zeta(x^2, y^2, z^2),\]
that is, is the resultant of
\[U, V, W, dt(x^2-t^2)(y^2-t^2)(z^2-t^2).\]
This enables us to see that the required resultant is the product of all the resultants of the systems that can be formed by the interchange of \(a\), \(b\), \(c\) after the pattern of the system
\[\begin{aligned} &(a\pm d)x+(b\pm d)y+(c\pm d)z,\\ &(a\pm d)x^3+(b\pm d)y^3+(c\pm d)z^3,\\ &(a\pm d)x^5+(b\pm d)y^5+(c\pm d)z^5, \end{aligned}\]
(the signs in the coefficients of the same column being alike, but independent as between column and column), multiplied by the resultant of
\[\begin{aligned} &ax+by+cz,\\ &ax^3+by^3+cz^3,\\ &ax^5+by^5+cz^5, \end{aligned}\]
multiplied by
\[d^{1.3.5};\] \NFolio{S2}{696}and by continuing this process it is obvious that the required resultant will be made up exclusively of factors of the form
\[d^{\lambda},\quad (d\pm c)^{\mu},\quad (d\pm c\pm b)^{\nu},\quad (d\pm c\pm b\pm a)^{\pi}.\]

So in general for \(n\) equations, it may be shown in like manner that the resultant is the product of factors of the form
\[(a_1\pm a_2\pm a_3\pm\ldots\pm a_i)^{u_{n,i}},\]
where \(u_{n,i}\) is a function of \(n\) and \(i\) to be determined. But by aid of the method of reduction above indicated, and fixing his attention on those factors of the resultant only in which the single coefficient retained in the substituted equation appears, the intelligent reader will find no difficulty in ascertaining
\[\begin{aligned} &\text{(1)}\quad\text{ that }u_{n,1}=1.3.5\ldots(2n-1\Sic{605}),\\ &\text{(2)}\quad\text{ that }u_{n,i}=(i-1)u_{n-1,i-1}. \end{aligned}\]
These two conditions furnish us with the following Table of double entry:---
\[\begin{array}{r|rrrrrr|} i= & 1, & 2, & 3, & 4, & 5, & 6\\ \hline n=1 & 1 & & & & & \\ =2 & 1 & 1 & & & & \\ =3 & 3 & 1 & 2 & & & \\ =4 & 15 & 3 & 2 & 6 & & \\ =5 & 105 & 15 & 6 & 6 & 24 & \\ =6 & 945 & 105 & 30 & 18 & 24 & 120\\ \hline \end{array}\]
which, of course, may be indefinitely extended. Thus, for example, when \(n=3\), the resultant is
\[(abc)^3(a^2-b^2)(a^2-c^2)(b^2-c^2)(a^4+b^4+c^4-2a^2b^2-2a^2c^2-2b^2c^2)^2.\]

The above investigation leads as a corollary to the following arithmetical theorem.

Call \(1.3.5\ldots(2x-1)=Q_x\) and \(1=Q_0\). Then
\[\begin{aligned} 2x\frac{Q_{x-1}}{2}+2x(2x-2)\frac{Q_{x-2}}{4}&+2x(2x-2)(2x-4)\frac{Q_{x-4}}{6}\Sic{606}+\ldots\\ &+2x(2x-2)\ldots2.\frac{Q_0}{2x}=\left(\frac{1}{1}+\frac{1}{3}+\frac{1}{5}+\ldots+\frac{1}{2x-1}\right)Q_x. \end{aligned}\]

For example. If \(x=4\),
\[\begin{aligned} &8\frac{1.3.5}{2}+8.6.\frac{1.3}{4}+8.6.4.\frac{1}{6}+8.6.4.2.\frac{1}{8}\\ &=60+36+32+48=176. \end{aligned}\]
So, too,
\[3.5.7+1.5.7+1.3.7+1.3.5=176.\]
The value of \(u_{n,i}\) is, of course, \(\Pi(i-1)Q_{n-i}\).

\NFolio{S2}{697}There is a more elaborate system of \(2n\) equations, the resultant of which can be made to depend on that of the system of \(n\) equations just ascertained. Thus, take \(2n=6\), and consider the system
\[\begin{aligned} &ax+by+cz+dt+eu+fv;\quad x+y+z+t+u+v;\\ &ax^3+by^3+cz^3+dt^3+eu^3+fv^3;\quad x^3+y^3+z^3+t^3+u^3+v^3;\\ &ax^5+by^5+cz^5+dt^5+eu^5+fv^5;\quad x^5+y^5+z^5+t^5+u^5+v^5; \end{aligned}\]
the order of the resultant of this system in the letters \(a\), \(b\), \(c\), \(d\), \(e\), \(f\) is obviously \(1.3.5(1.3+1.5+3.5)\).

Now \emph{pair} the six variables in every possible manner; the number of such pairs is \(1.3.5\).

Let \(x\), \(y\), \(z\), \(t\), \(u\), \(v\) be any one such set of pairs. Make
\[x+y=0,\quad z+t=0,\quad u+v=0;\]
then the latter set of three functions become zero, and the former three may be made zero with right assignments of \(x\), \(z\), \(t\Sic{607}\), provided the resultant of
\[\begin{aligned} &(a-b)x+(c-d)z+(e-f)u,\\ &(a-b)x^3+(c-d)z^3+(e-f)u^3,\\ &(a-b)x^5+(c-d)z^5+(e-f)u^5 \end{aligned}\]
is zero. Hence the required resultant will \emph{contain} the product of the resultants of the \(1.3.5\) systems formed after the above pattern; and as this product will be of \(1.3.5(1.3+1.5+3.5)\) dimensions in the constants, it must be not merely contained in, but identical with, the required resultant. Thus the new set of functions regarded as hyper-loci (like the former set) can only be made to intersect in one or another of a fixed group of points. Moreover, passing to the case of \(2n\) equations, it is obvious that the resultant of such system will be made up exclusively of factors of the form
\[(a_1+a_2+\ldots+a_i-a_{i+1}-a_{i+2}-\ldots-a_{2i})^{J_{n,i}}\FnM{en266},\]\FnT{en266}{It will, of course, be understood that \(a_1\), \(a_2\), \(a_3\), \&c. are written above in place of \(a\), \(b\), \(c\), \&c.}
where \(J_{n,i}\) is a function of \(n\) and \(i\) to be determined. The value of \(u_{n,i}\), which has been found above, leads to this without difficulty. By an obvious method of calculation it may be shown that
\[\begin{aligned} J_{n,i}&=u_{n,i}\{1.3.5\ldots(2n-1)\}\frac{n.(n-1)\ldots(n-i+1)}{1.2\ldots i}2^{i-1}\\ &\quad\div\left\{\frac{2n.(2n-1)\ldots(2n-2i+1)}{1.2\ldots2i}.\frac{1}{2}.\frac{2i.(2i-1)\ldots(i+1)}{1.2\ldots i}\right\}\\ &=2i.2^{i-1}.\frac{\Pi n}{\Pi2n}.\frac{\Pi(2n-2i)}{\Pi(n-i)}\{\Pi(i-1)\}^2Q_{n-i}.Q_n\\ &=\Pi(i-1)\Pi i(Q_{n-i})^2=i(u_{n,i})^2. \end{aligned}\] \NFolio{S2}{698}We thus obtain the following Table for finding the \emph{frequency} \(J_{n,i}\) of any given form of factor:---
\[\begin{array}{r|rrrrr|} i= & 1, & 2, & 3, & 4, & 5\\ \hline n=1 & 1 & & & & \\ =2 & 1 & 2 & & & \\ =3 & 9 & 2 & 12 & & \\ =4 & 225 & 18 & 12 & 144 & \\ =5 & (105)^2 & 450 & 108 & 140\Sic{608} & 2880\\ \hline \end{array}\]

The resultant thus determined is the coefficient of the leading term of an equation of the degree \(1^2.3^2.5^2\ldots(2n-1)^2\), upon which depends the determination of a set of \(2n\) quantities \(\xi_1\), \(\xi_2\ldots\), \(\xi_n\Sic{609}\), so chosen as to make the arc of the curve whose equation is
\[y=a_1\log(x^2-\xi_1^2)+a_2\log(x^2-\xi_2^2)+\ldots+a_{2n}\log(x^2-\xi_{2n}^2)\]
equal to
\[x+a_1\log\frac{x-\xi_1}{x+\xi_1}+\ldots+a_{2n}\log\frac{x-\xi_{2n}}{x+\xi_{2n}},\]
\(a_1\), \(a_2\), \(\ldots a_{2n}\) being \(2n\) given unequal quantities. It follows from the above that the number of distinct solutions is \(1^2.3^2\ldots(2n-1)^2\), unless one group of \(i\) of the coefficients \(a\) and a second group of \(i\) other of them can be found such that the sum of the one group is equal to the sum of the other; in that case, and in that case only, the number of solutions undergoes a reduction. A similar conclusion can be extended to the case of an odd number \((2n+1)\) of the parameters \((a)\), in which case the number of solutions is \(1^2.3^2\ldots(2n-1)^2(2n+1)\), except when, as above, two sets of parameters can be found the same in number and equal in amount, in which case the number of solutions undergoes a reduction as before.

I mention these facts with the view of making it understood that the problems of elimination herein proposed and solved are not mere idle dreams and speculations of the fancy, but have a real ontological significance in connexion with a great Algebraico-Diophantine problem of the Integral Calculus.

P.S. Suppose \(\nu\) to be any positive integer, even or odd, and that the curve or compound symmetrical logarithmic wave
\[y=\Sigma_{\theta=\nu}^{\theta=1}a_{\theta}\log(x^2-\xi_{\theta}^2)\]
is to be made subject to the relation
\[\emph{arc minus abscissa}=\Sigma_{\theta=\nu}^{\theta=1}a_{\theta}\log\left(\frac{x-\xi_{\theta}}{x+\xi_{\theta}}\right).\] \NFolio{S2}{699}Then the \(a\) coefficients (or form-parameters) being given, the \(\xi\) quantities (or asymptotic distances from the \(Y\) axis of the logarithmic wavelets) depend on the solution of an algebraical equation whose degree is the product of \(\nu\) terms of the series
\[1, 1, 3, 3, 5, 5, 7, \ldots.\]

When \(\nu=2n\), the coefficient of the leading term of this equation is the resultant of the system, or rather double system, of \(2n\) functions of \(2n\) variables which has been already discussed.

When \(\nu=2n+1\), the coefficient of the leading term is the resultant of a system of \(2n+1\) functions of \(2n+1\) variables: \((n+1)\) of them of the form \(\Sigma x\), \(\Sigma x^3\), \(\ldots\Sigma x^{2n+1}\); \(n\) of them of the form \(\Sigma ax\), \(\Sigma ax^3\), \(\ldots\Sigma ax^{2n+1}\Sic{610}\) respectively.

To obtain this last-named resultant we may pair the variables (leaving \emph{one} out) in every possible way, then make the sum of each pair and also the solitary or unpaired one zero, and finally, substituting in the \(n\) equations last stated (which come down to the form of a system of \(n\) equations between \(n\) variables discussed at the outset of this paper), calculate its resultant\Fn{Regarded as loci, the \(\nu\) functions can only intersect in one or another of an invariable system of points independent of the particular values of the coefficients. The equations to any one of these points (from what has been shown in the text) will easily be seen to be of the form \[\left\{\begin{aligned} &x_1=x_2=\ldots=x_{2i}=-x_{2i+1}=-x_{2i+2}=\ldots=-x_{2j},\\ &x_{2j+1}=0,\quad x_{2j+2}=0,\ldots x_{\gamma}\Sic{611}=0. \end{aligned}\right\}\] Hence by a simple enough combinatorial calculation it may be deduced that the number of these fixed possible points of intersection, or, so to say, ganglions of the system is \(\frac{3^{\gamma}+(-1)^{\gamma}}{8}\Sic{612}-\frac{1}{4}\), which is, of course, always an integer; or, more briefly, the ganglionic exponent is the integer part of \(\frac{3^{\gamma}}{8}\Sic{613}\).}. The product of all the resultants so found will be the resultant required, as may be proved by counting its order in the given coefficients, which is easily ascertained to be
\[1.3.5\ldots(2n+1)\left(\frac{1}{1}+\frac{1}{3}+\ldots+\frac{1}{2n-1}\right)\{1.3.5\ldots(2n-1)\},\]
as it ought in order to be the complete resultant. It will be seen then that this complete resultant, like the former one, is still made up of linear factors of the form
\[(a_1+a_2+\ldots+a_i-a_{i+1}-a_{i+2}-\ldots-a_{2i}),\]
and it only remains to ascertain the \emph{frequency} of each such factor. By a calculation precisely similar in nature to that indicated for the case of \(\nu=2n\), it will be found that for this case of \(\nu=2n+1\) the \emph{frequency} in question
\[=\Pi(i-1)\Pi i.Q(n-i)Q(n-i+1).\]
For \(\nu=2n\) it has been already proved to be
\[\Pi(i-1)\Pi i\{Q(n-i)\}^2.\] \NFolio{S2}{700}Thus we obtain the complete double-entry Table of \emph{Frequency} underwritten:
\[\begin{array}{r|rrrrrr|} i= & 1, & 2, & 3, & 4, & 5, & 6\\ \hline \nu=2 & 1 & & & & & \\ =3 & 1 & & & & & \\ =4 & 1 & 2 & & & & \\ =5 & 3 & 2 & & & & \\ =6 & 9 & 2 & 12 & & & \\ =7 & 45 & 6 & 12 & & & \\ =8 & 225 & 18 & 12 & 144 & & \\ =9 & 1575 & 90 & 36 & 144 & & \\ =10 & 11025 & 450 & 108 & 144 & 2880 & \\ =11 & 99225 & 3150 & 540 & 432 & 2880 & \\ =12 & 893025 & 22050 & 2700 & 1296 & 2880 & 3628800\Sic{614}\\ \hline \end{array}\]

This Table, although obtained by two slightly varying processes according as \(\nu\) is even or odd, forms, and ought to be regarded as, an organic whole.

To prevent misconception, I ought to add that when \(\nu\) is sufficiently great, the compound symmetrical logarithmic wave \(\Sigma a\log(x^2-\xi^2)\) admits of other rectifiable cases besides those of the form \(\Sigma a\log\left(\frac{x-\xi}{x+\xi}\right)\) above adduced.

It remains to study the relation between the frequency of each factor and the nature of the corresponding contact between the functions (regarded as \emph{loci}) into whose resultant it enters. I have reason to hope that Dr Olaus Henrici, who has done such valuable work in the theory of Discriminants and Resultants, may be disposed to take up this interesting and pregnant question.

\UnitStart{107}{PAPER 107}{107. Note on the Theory of a Point in Partitions}
\NFolio{S2}{701}\PaperTitle{Note on the Theory of a Point in Partitions}
\SourceLine{\emph{Edinburgh British Association Report} (1871), pp. 23--25.}
\textsc{In} writing down all the solutions in positive integers of the indefinite \emph{Equation of Weight}, \(x+2y+3z+\ldots=n\), or, in other words, in exhibiting all the partitions of \(n\) any integer greater than zero, it may sometimes be useful to be provided with an easy test to secure ourselves against the omission of any of them. Such a test is furnished by the following theorem:---
\[\Sigma(1-x+xy-xyz\ldots)=0;\]
thus, for example, if \(x+2y+3z+4t+\ldots=4\), the solutions are five in number, namely
\[\begin{aligned} &\text{(1)}\quad y=2,\\ &\text{(2)}\quad t=1,\\ &\text{(3)}\quad x=1, z=1,\\ &\text{(4)}\quad x=2, y=1,\\ &\text{(5)}\quad x=4, \end{aligned}\]
the values of the omitted variables in each solution being zero. The five corresponding values of \(1-x+xy\ldots\) are
\[1,\quad 1,\quad 0,\quad 1,\quad -3,\]
whose sum is zero.

The theorem may be proved immediately by expressing the denumerant (which is zero) of the simultaneous equations
\[\left\{\begin{aligned} x+2y+3z+\ldots&=n,\\ x+y+z+\ldots&=0, \end{aligned}\right\}\] \NFolio{S2}{702}in terms of simple denumerants according to the author's general method, or by virtue of the known theorem,
\[\begin{aligned} &(1-t)(1-t^2)(1-t^3)\ldots\\ &=1-\frac{t}{(1-t)}+\frac{t^3}{(1-t)(1-t^2)}-\frac{t^6}{(1-t)(1-t^2)(1-t^3)}\\ &\quad+\frac{t^{10}}{(1-t)(1-t^2)(1-t^3)(1-t^4)}+\ldots. \end{aligned}\]
This gives at once the equation
\[\begin{aligned} &\frac{1}{(1-t)(1-t^2)(1-t^3)\ldots}-\frac{t}{(1-t)^2(1-t^2)(1-t^3)\ldots}\\ &\quad+\frac{t^3}{(1-t)^2(1-t^2)^2(1-t^3)\ldots}+\ldots=1. \end{aligned}\]
Hence the coefficient of \(t^n\) in the above written series for all values of \(n\) other than zero is zero. But it will easily be seen that the coefficient of \(t^n\) in the first term is \(\Sigma1\), in the second term \(\Sigma x\), in the third \(\Sigma xy\), \&c.; so that
\[\Sigma(1-x+xy\ldots)=0,\]
as was to be shown. Thus we have obtained for the problem of indefinite partition a new algebraical unsymmetrical test supplementing the well-known pair of transcendental symmetrical tests expressible by the equations
\[\begin{gathered} \Sigma\frac{\Pi(x+y+z\ldots)}{\Pi x\Pi y\Pi z\ldots}=2^{n-1},\\ \Sigma(-)^{x+y+z\ldots}\frac{\Pi(x+y+z\ldots)}{\Pi x\Pi y\Pi z\ldots}=0\FnM{en267}. \end{gathered}\]\FnT{en267}{Subject of course to the condition that \(n\) is greater than 1. If \(x\), \(y\), \(z\), \(\ldots\), \(\omega\) represents any solution in positive integers of the equation \[x+2y+3z+\ldots+r\omega=r\Sic{615},\] it is easy to see that \[\Sigma(-)^{x+y+\ldots+}\Sic{616}\frac{\Pi(x+y+\ldots+\omega)}{\Pi x\Pi y\ldots\Pi\omega}=1, -1,\text{ or }0,\] according as \(n\), in regard to the modulus \(r+1\), is congruent to 0, 1, or neither to 0 nor 1, for the left-hand side of the equation is obviously the coefficient of \(x^n\) in the development of \[\frac{1}{1+x+x^2\ldots+x^r},\text{ that is }\frac{1-x}{1-x^{r+1}}.\] \NPar On making \(r=\infty\), this theorem becomes the one in the text. It obviously affords a remarkable pair of independent arithmetical quantitative criteria for determining whether or not one number is divisible by another.}

The identity employed in the text is only a particular case of Euler's identity,
\[(1+tz)(1+t^2z)(1+t^3z)\ldots=1+\frac{tz}{(1-t)}+\frac{t^3z^2}{(1-t)(1-t^3)}\Sic{617}+\ldots,\]
which is tantamount to affirming that the number of partitions of \(n\) into \(r\) distinct integers is the same as the number of partitions of \(n\) into any \NFolio{S2}{703}integers none greater than \(r\), in which all the integers from 1 to \(r\) appear once at least. It has not, I believe, been noticed that these two systems of partitions are conjugate to each other, each partition of the one system having a correspondent to it in the other. The mode of passing from any partition to its correspondent is by converting each of its integers into a horizontal line of units, laying these horizontal lines vertically under each other, and then summing the columns. Thus, for example, 3, 4, 5 will be first expanded horizontally into
\[\begin{matrix} 1 & 1 & 1, & & \\ 1 & 1 & 1 & 1, & \\ 1 & 1 & 1 & 1 & 1, \end{matrix}\]
and then summed vertically into
\[\begin{matrix} 3 & 3 & 3 & 2 & 1. \end{matrix}\]
This is the method employed by Mr Ferrers to show that the number of partitions of \(n\) into \(r\), or a less number of parts, is the same as the number of partitions of \(n\) into parts none greater than \(r\), and is, in fact, only a generalization of the method of intuitive proof of the fact that
\[m\times n=n\times m,\]
the difference merely being that we here deal with a parallelogram separated into two conterminous parts by an irregularly stepped boundary---one filled with units, the other left blank, instead of dealing with one entirely filled up with units.

\UnitStart{108}{PAPER 108}{108. On an Elementary Proof of Sir Isaac Newton's Hitherto Undemonstrated Rule, Given in the Arithmetica Universalis, for the Discovery of Imaginary Roots in Algebraical Equations}
\NFolio{S2}{704}\PaperTitle{On an Elementary Proof of Sir Isaac Newton's Hitherto Undemonstrated Rule, Given in the Arithmetica Universalis, for the Discovery of Imaginary Roots in Algebraical Equations}
\SourceLine{\emph{Transactions of the Royal Irish Academy}, \textsc{xxiv}. (1871), pp. 247--252.}
I \textsc{have} the honour to lay before the Royal Irish Academy a brief statement of the principal results I have obtained in an investigation which leads to a theorem, from a particular case of which Newton's celebrated and hitherto undemonstrated rule, published in the \emph{Arithmetica Universalis}, flows as a corollary in precisely the same way as Des Cartes' rule can be made to flow from the theorem of Fourier.

Suppose \(fx=0\) an ordinary algebraical equation of the \(n\)th degree divested of multiple roots, and let us consider the coupled series, or pair of progressions,
\[\left.\begin{aligned} &f^nx, f^{n-1}x, f^{n-2}x, \ldots f^1x, fx\\ &G_nx, G_{n-1}x, G_{n-2}x, \ldots G_1x, Gx \end{aligned}\right\},\tag{A}\]
where
\[f^rx\text{ means }\left(\frac{d}{dx}\right)^rfx,\]
and
\[G_rx=(f_rx)^2-\lambda_rf_{r-1}xf_{r+1}x,\]
it being understood that
\[G_nx=(f_nx)^2,\quad Gx=(fx)^2.\]

Let us further suppose that \(\lambda_r\) satisfies the equation in differences
\[2-\lambda_r=\frac{1}{\lambda_{r+1}};\]
and furthermore that \(\lambda_r\) is positive for all values of \(r\) from 1 to \(n\), both inclusive.

\NFolio{S2}{705}When \(f^rx=0\) we have, as is well known,
\[f^r(x+\epsilon)=f^{r+1}x.\epsilon;\]
and in general, when
\[f^rx=0,\quad f^{r+1}x=0\ldots f^{r+i-1}x=0,\]
\[f^r(x+\epsilon)=f^{r+i}x\frac{\epsilon^i}{1.2\ldots i},\tag{B}\]
\(\epsilon\) being supposed to be an infinitesimal. So similarly it will be found that when \(G_rx=0\), then
\[G_r(x+\epsilon)=\frac{\epsilon f^rx}{\lambda_{r+1}f^{r+1}x}G_{r+1}x;\]
and more generally, when
\[G_rx=0,\quad G_{r+1}x=0\ldots G_{r+i-1}x=0,\]
\[G_r(x+\epsilon)=\frac{f^rx}{\lambda_{r+1}.\lambda_{r+2}\ldots\lambda_{r+i}f^{r+i}x}G_{r+i}x.\frac{\epsilon^i}{1.2\ldots i}.\tag{C}\]

Now let us understand by a \emph{double permanence} in the coupled series (A) a double succession of associated terms, as \(\begin{Bmatrix} f^rx & f^{r+1}x\\ G_rx & G_{r+1}x \end{Bmatrix}\) such that \(\frac{f^{r+1}x}{f^rx}\) and \(\frac{G_{r+1}x}{G_rx}\) are both positive; and let us study the effect produced upon the total number of such double permanences by increasing \(x\) continuously.

It is clear that no change in such number can take place, except by one or more of the terms in the upper or in the lower, or in both, simultaneously becoming zero.

\(G_nx\) and \(Gx\), and \(f^nx\) being, the two former necessarily positive, and the third a constant, can never pass through zero. Let us suppose that, for a certain value of \(x\), certain of the intermediate terms become zero, but that \(fx\) does not become zero.

The following cases arise and may be considered separately:---

(1) \(f^rx\) may become zero alone without either of the adjacent terms doing so, in which case \(G_rx\) by definition cannot become zero.

(2) \(f^rx\), \(f^{r+1}x\), \(\ldots f^{r+i-1}x\) may all become zero simultaneously, in which case, \(i\) being supposed greater than unity, \(G_rx\), \(G_{r+1}x\), \(\ldots G_{r+i-1}x\) will all become zero likewise.

(3) \(G_rx\) may become zero without either of the adjacent terms doing so.

(4) \(G_rx\), \(G_{r+1}x\), \(\ldots G_{r+i-1}x\), may all become zero simultaneously without the superior associated terms any of them vanishing.

On considering all these cases in conjunction with the equations (B), (C), it will be found that by the passage through zero double permanences may \NFolio{S2}{706}be gained, but can never be lost, as \(x\) goes on increasing, and moreover that the number so gained is always even.

Now let us suppose that the last superior term \(fx\) becomes zero, that is that \(x\) becomes a root of the given equation, then it will be easily found that one double permanence is gained\Fn{This is on the supposition of the root in question being simple or unifold; if it is a multifold root, equivalent to \(i\) simple roots, \(i\) double permanences will be gained.}.

Hence, if \(i\) real roots are included between \(\lambda\) and \(\mu\), and if the number of double permanences in the coupled series (A) when \(\lambda\) is written for \(x\) be called \(P(\lambda)\), and the like quantity when \(\mu\) is written for \(x\) be called \(P(\mu)\); and if \(\mu\) is greater than \(\lambda\), we must have \(P(\mu)-P(\lambda)=i+2k\), where \(k\) is zero or a positive integer. So that the number of real roots between \(\lambda\), \(\mu\) cannot exceed the difference between \(P(\mu)\) and \(P(\lambda)\).

It remains only to integrate the equation \(2-\lambda_r=\frac{1}{\lambda_{r+1}}\); the general integral of this is easily found to be
\[\lambda_r=\frac{A+B(r-1)}{A+Br};\]
so that
\[G_rx=(f^rx)^2-\frac{A+B(r-1)}{A+Br}f^{r-1}x.f^{r+1}x;\]
the ratio \(A:B\) being subject to the sole condition that \(\frac{A+B(r-1)}{A+Br}\) shall be positive for all integer values of \(r\) not exterior to the limits 1, \(n\), which condition is equivalent to the condition that \(A\) and \(A+(n-1)B\) shall each have the same sign.

Let us suppose \(A=n\), \(B=-1\), then
\[\left.\begin{aligned} G_nx&=(f^nx)^2,\\ G_{n-1}x&=(f^{n-1}x)^2-\frac{2}{1}f^nxf^{n-2}x,\\ G_{n-2}x&=(f^{n-2}x)^2-\frac{3}{2}f^{n-1}xf^{n-3}x,\\ \hdotsfor{2}\\ \hdotsfor{2}\\ G_1x&=(f'x)^2-\frac{n}{n-1}f''xfx,\\ Gx&=(fx)^2. \end{aligned}\right\}\tag{D}\]
Let \(fx\) be written under the form
\[c_0x^n+nc_1x^{n-1}+\frac{1}{2}n(n-1)c_2x^{n-2}+\ldots+nc_{n-1}x+c_n;\] \NFolio{S2}{707}write down the coupled series
\[\begin{matrix} c_0, & c_1, & c_2, & \ldots & c_n\\ c_0^2, & c_1^2-c_0c_2, & c_2^2-c_1c_3, & \ldots & c_n^2 \end{matrix}\text{ say }\begin{matrix} c_0, & c_1, & c_2, & \ldots & c_n.\\ T_0, & T_1, & T_2, & \ldots & T_n. \end{matrix}\]

On consulting the \emph{Arithmetica Universalis}, it will be found that Newton's complete theorem amounts to asserting that the number of negative roots in \(fx=0\) cannot exceed the number of double permanences in these associated series, and (which is a necessary inference from the former, and needs no separate proof, since to obtain it we need only to change \(x\) into \(-x\) in the equation \(fx=0\)) that the number of positive roots in the same cannot exceed the number of variation-permanences in such association; by a variation-permanence understanding a double succession in which the superior terms \(c_r\), \(c_{r+1}\) form a variation, and the associated inferior terms \(T_r\), \(T_{r+1}\) a permanence.

But it is easily seen that
\[\begin{aligned} c_0&=\frac{1}{\Pi n}f^n0,\\ c_1&=\frac{1}{\Pi n}f^{n-1}0,\\ c_2&=\frac{1.2}{\Pi n}f^{n-2}0,\\ c_3&=\frac{1.2.3}{\Pi n}f^{n-3}0,\\ \hdotsfor{2}\\ c_n&=\frac{1.2.3\ldots n}{\Pi n}f0; \end{aligned}\]
and consequently,
\[\begin{aligned} T_0&=\frac{1}{(\Pi n)^2}(f^n0)^2,\\ T_1&=\frac{1}{(\Pi n)^2}\left\{(f^{n-1}0)^2-\frac{2}{1}f^n0f^{n-2}0\right\},\\ T_2&=\frac{(1.2)^2}{(\Pi n)^2}\left\{(f^{n-2}0)^2-\frac{3}{2}f^{n-1}0f^{n-3}0\right\},\\ T_3&=\frac{(1.2.3)^2}{(\Pi n)^2}\left\{(f^{n-3}0)^2-\frac{4}{3}f^{n-2}0f^{n-4}0\right\},\\ \hdotsfor{2}\\ T_n&=\frac{(1.2.3\ldots n)^2}{(\Pi n)^2}f_0^2\Sic{618}. \end{aligned}\] \NFolio{S2}{708}So that, using the symbol \(G\) in the special sense in which it is employed in equations (D), if we compare the two coupled systems
\[\left.\begin{matrix} c_0, & c_1, & c_2, & \ldots & c_n\\ T_0, & T_1, & T_2, & \ldots & T_n \end{matrix}\right\},\quad\left.\begin{matrix} f^n0, & f^{n-1}0, & f^{n-2}0, & \ldots & f0\\ G_n0, & G_{n-1}0, & G_{n-2}0, & \ldots & G0 \end{matrix}\right\},\]
it is evident that each term in the one association is a positive multiplier of the corresponding term in the other. But by the theorem previously established we know that the number of negative roots in \(fx\), that is the number of roots between 0 and \(-\infty\), cannot exceed the difference between the number of double permanences in the \((f, G)\) couple, less the number of double permanences in this couple, when \(-\infty\) is substituted in place of 0; but in the couple so modified, the superior terms present only variation successions, so that there can be no double permanences, and consequently the above assertion is tantamount to the more simple one, that the number of negative roots in \(fx\) cannot exceed the number of double permanences in the \((f, G)\) couple, which are evidently identical with those in the \((c, T)\) couple. This demonstrates Newton's complete rule.

More generally, if we form a double series precisely analogous to the \((c, T)\) couple, except that the \(c\)'s are derived from the equation \(f(x+p)=0\) in lieu of the equation \(fx=0\), and if we call the number of double permanences so resulting the number of such due to \(p\), we have the more general theorem that the number of real roots passed over in ascending from \(p\) to \(q\) cannot exceed the number of double permanences due to \(q\) less the number of the same due to \(p\), and can only fall short of such difference by some \emph{even} number. This, however, it will be seen, is only a particular case of the general theorem where \(\lambda_r\) is of the form
\[\frac{A+B(r-1)}{A+Br}.\]

But furthermore it is proper to state, that although such is the most general form that according to what has been above demonstrated can be ascribed to \(\lambda_r\), it follows from other considerations that it is \emph{not} the most general.

\UnitStart{109}{PAPER 109}{109. On the Partition of an Even Number into Two Primes}
\NFolio{S2}{709}\PaperTitle{On the Partition of an Even Number into Two Primes}
\SourceLine{\emph{Proceedings of the London Mathematical Society}, \textsc{iv}. (1871--73), pp. 4--6.}
\textsc{In} one of his minor papers, Euler has enunciated, as a theorem resting entirely on intuition from a comparatively small number of instances, that every even number may be decomposed into a sum of two primes. The object of Mr Sylvester's communication was to obtain some measure of the probable number of ways in which such decomposition can be effected for any given number; if it can be shown to be probably greater than the square root of the number itself, it will follow, from generally admitted principles of the theory of chances, that the probability of the theorem being universally true above any assigned limit, if \emph{proved} to be true up to that limit, may be represented by an infinite product of terms which will approach as near as we please to unity the higher the limit is taken.

The mere fact of the theorem, as Euler gave it, being proved up to 100,000,000 or any other number, however great, would leave the probability of its being universally true absolutely zero, just as the fact of the sun having risen 100,000,000 times would not contribute an atom of probability to the supposition that it would continue to rise for all time to come. In the case before us, on the contrary, the probability of the theorem being universally true by a sufficiently copious induction may be made to approach as near as we please to absolute certitude. The Author considers that he has established beyond the reach of reasonable doubt that the order of the magnitude which represents the mean probable value of the number of modes of effecting the resolution of a very large even number into two prime numbers is that of the square of the number \NFolio{S2}{710}of primes inferior to the given number divided by the number itself, or, which (thanks to the discoveries of Legendre and Tchebicheff) we know to be the same thing, the number of the decompositions in question bears a finite ratio (assignable within limits) to the number to be decomposed divided by the square of its Napierian logarithm. If we agree provisionally to call preter-primes in respect to \(n\) those numbers which are prime themselves and also when subtracted from \(n\) leave prime remainders, the Author shows that the probable number of such preter-primes (that is, the most probable value attainable under our present conditions of knowledge) may be found approximately by multiplying the number of ordinary primes inferior to \(n\) by the product of a set of fractions depending in part on the order of the magnitude and in part on the constitution of the number \(n\). If \(n\) is the double of a prime, the product in question is got by multiplying together all the quantities \(\frac{p-2}{p-1}\), where \(p\) is every odd prime between unity and the square root of \(n\); but if \(n\) itself contains any such primes among its factors, then the corresponding factors are to be omitted out of the product. We thus see that if two even numbers of considerable magnitude lie adjacent and tolerably near to each other, one of which is the double of a prime, but the other six times a prime, the number of preter-primes relative to the latter will be about twice as many as those relative to the former. For the purpose of greater simplicity of explanation, the formula of approximation has been stated above with less accuracy than it admits of being stated with; instead of the total number of odd primes being multiplied by the product of factors last described, those only should have been taken which are not intermediate between 2 and \(\surd n\), and the result so modified should have been stated to be the probable value, not of the total number of preter-primes, but only of such of them (by far the larger number) as are not of the excluded class above described, nor, subtracted from \(n\), give rise to remainders belonging to such class. The Author has found, by actual trial on an extensive scale, that the estimated values of the number of decompositions never differ by more than a moderate, and in some cases exceedingly slight, percentage from their actual values, determined by the use of Borchardt's tables.

The same methods enable him also to assign a probable value to the number of modes of resolving an odd number into the sum of one prime and the double of another, and in general leads\Sic{619} to an approximate representation of the number of solutions in prime numbers of any system of linear equations of which the total number of solutions is limited, and even to resolve approximately such questions as that of determining how many prime numbers there are inferior to a given limit which are followed by prime numbers differing from them by any assigned interval.

\NFolio{S2}{711}Since the communication was made to the Mathematical Society, the Secretaries have been informed by Mr Sylvester that he has verified his results by quite a different method. The exact number of the solutions of the equation \(x+y=n\) in prime numbers may be expressed algebraically by means of the method of Generating Functions in terms of the inferior primes to \(n\). The expression will be found to consist of two parts---one a constant multiple of \(n\), the other a function of the roots of unity corresponding to the several inferior primes and their combinations. The former non-periodic part may obviously be regarded as the mean value of the expression, and Mr Sylvester has found that it is identical with the value obtained by the method of averages previously employed.

\UnitStart{110}{PAPER 110}{110. On the Theorem that an Arithmetical Progression which Contains More than One, Contains an Infinite Number of Prime Numbers}
\NFolio{S2}{712}\PaperTitle{On the Theorem that an Arithmetical Progression which Contains More than One, Contains an Infinite Number of Prime Numbers}
\SourceLine{\emph{Proceedings of the London Mathematical Society}, \textsc{iv}. (1871--73), pp. 7, 8.}
\textsc{This} celebrated theorem is one of those which no one would think of doubting, but which are of extreme difficulty to prove. A pretended proof had been given by Legendre a good part of a century ago, and occupies a whole chapter in the \emph{Théorie des Nombres}; but the first real demonstration was accomplished by Lejeune Dirichlet in his great memoir published in the Berlin \emph{Transactions} for the year 1837.

The present communication is limited to the case of Arithmetical Progressions, proceeding according to the common difference 4 or 6. The fundamental theorem employed is an identical equation, on the one side of which are algebraical fractions of the form \(\frac{x^p}{1-x^{2p}}\), where \(p\) represents any combination of the simple powers of any system of primes taken with the positive or negative sign, according as \(p\) contains an even or an odd number of factors, and on the other side simple powers of \(x\), whose indices are all the odd numbers not containing any one of the given system of primes as a factor. In the case of progressions with the common difference 4, all the primes of the form \(4q+3\) and their primary combinations figure as indices on the first side of the equation, and consequently the powers of \(x\) on the other side have for their indices combinations of factors of the form \(4q+1\). By writing in place of \(x\) the square root of negative unity into \(x\), it is shown instantaneously that if the number of primes of the form \(4q+3\) were finite, a finite series of fractions converging to an infinite value as \(x\) approaches \NFolio{S2}{713}to unity would be equal to another such series which would remain finite, which is of course absurd. The proof applicable to the case of progressions of the form \(4q+1\) is not quite so simple: it depends on showing that, if their number were only \(i\) in number, it would be possible to have a rational integer function of the degree \(2i\) in the logarithm of \(n\) greater than a finite multiple of \(n\) for a value of \(n\) unlimitedly great, which is known to be absurd.

A process precisely similar applies, \emph{mutatis mutandis}, to the case of progressions of the form \(6q+1\), \(6q+5\), the sole difference being that, instead of substituting for \(x\), \(x\) multiplied by the square root of negative unity, we must now substitute for it \(x\) multiplied successively by the two prime sixth-roots of unity, and subtract the results from one another. The method here successfully employed in the treatment of these elementary cases appears to differ fundamentally from Dirichlet's method, in regard of the circumstance that it deals with an infinitesimal variation in the value of the variable, whereas in Dirichlet's method the infinitesimal variation takes place in the index of the power of the variable.

\UnitStart{A1}{APPENDIX}{Appendix. Additional Notes to Professor Sylvester's Exeter British Association Address}
\NFolio{S2}{714}\PaperTitle{Appendix. Additional Notes to Professor Sylvester's Exeter British Association Address}
\vskip4pt\nobreak
\Center{given in the author's Reprint of this address published in the volume \emph{The Laws of Verse} (London, Longmans, 1870), together with the author's appendix to that volume}
\Head{\textsc{On the Incorrect Description of Kant's Doctrine of Space and Time common in English Writers,}}
\Center{a correspondence reprinted from \emph{Nature} (Vol. \textsc{i}., 1869--70).}
\Center{}
\textbf{p. 654, l. 38.} The annexed instance of Mathematical euristic is, I think, from its intrinsic interest, worthy of being put on record. The so-called canonical representation of a binary quartic\Sic{620} of the eighth degree I found to be a quartic multiplied by itself, together with a sum of powers of its linear factors, just as for the fourth degree it was known to be a quadric into itself, together with a sum of powers of its factors; but for a sextic a cubic multiplied into itself, with a tail of powers as before, was not found to answer. To find the true representation was like looking out into universal space for a planet desiderated according to Bode's or any other empirical law. I found my \emph{desideratum} as follows: I invented a catena of morphological processes which, applied to a quadric or to a quartic, causes each to reproduce itself: I then considered the two quadrics and two quartics to be noumenally distinguishable (one as an automorphic derivative of the other) although phenomenally identical. The same catena of processes applied to the cubic gave no longer an identical but a distinct derivative, and the product of the two I regarded as the analogue of the before-mentioned square of the quadric or of the quartic. This product of a cubic by its derivative so obtained together with a sum of powers of linear factors of the original cubic, I found by actual trial to my great satisfaction satisfied the conditions of canonicity, and it was thus I was led up to the desired representation, which will be found reproduced in one of Prof. Cayley's memoirs on Quantics, and in Dr Salmon's lectures on Modern Algebra. Here certainly induction, observation, invention, and experimental verification all played their part in contributing to the solution of the problem. I discovered and developed the whole theory of canonical binary forms for odd degrees, and, as far as yet made out, for even degrees too, at one evening sitting, with a decanter of port wine to sustain nature's flagging energies, in a back office in Lincoln's Inn Fields. The work was done, and well done, but at the usual cost of racking thought---a brain on fire, and feet feeling, or feelingless, as if plunged in an ice-pail. \emph{That night we slept no more.} The canonisant of the quartic\Sic{621} (its cubic covariant) was the first thing to offer itself in the inquiry. I had but to think the words “Resultant of Quintic and its Canonisant,” and the octodecadic skew invariant would have fallen spontaneously into my lap. By quite another mode of consideration, M. Hermite subsequently was led to the discovery of this, the key to the innermost sanctuary of invariants---so hard is it in Euristic to see what lies immediately before one's eyes. The disappointment weighed deeply, far too deeply, on my mind, and caused me to relinquish for long years a cherished field of meditation; but the whirligig of time brings about its revenges. Ten years later this same Canonisant gave me the upper hand of my honoured predecessor and guide, M. Hermite, in the inquiry (referred to at the end of this address) concerning the invariantive criteria of the constitution of a Quintic \NFolio{S2}{715}with regard to the real and imaginary. By its aid I discovered the essential character of the famous amphigenous surface of the ninth order, and its bicuspidal unicursal section of the fourth order (otherwise termed the bicorn), as may be seen in the third part of my Trilogy, printed in the \emph{Philosophical Transactions}.

\textbf{p. 654, l. 41.} I was under the conviction that a passage to that effect from Lagrange had been cited to me some years ago by M. Hermite of the Institute of France; on applying to him on the subject, I received the following reply:

\QHere{q3}
“As for the opinion you think I attributed to Lagrange, I hasten to tell you that, as far as I know, he is in no way to be held responsible for it. We talked about the role of the \emph{faculty of observation in the studies we pursued together for a good many years}, and that, no doubt, was when I told you an anecdote I heard from M. Chevreul. On his way to the Institute in Lagrange's carriage, M. Chevreul was very much struck by the pleasure with which this great geometer showed him, in a manuscript, the outward and artistic beauty, if I may put it that way, of the many formulas it contained. That is a feeling we have all experienced when we have set aside, in all sincerity, the analytical idea that the formulas express in writing. There is an imperceptible link here, is there not, that ties the abstract world of algebra and analysis to the world of art, and I will even venture to tell you that I believe in real affinities that make you find charm in one author's notation, and in aversions that turn you away from another, all from the appearance of the formulas alone.”

I am, however, none the less persuaded that on one or more than one occasion, M. Hermite, speaking of Lagrange, expressed to me, if not as I supposed on Lagrange's, then certainly on his own high authority, “that the faculty of observation was no less necessary for the successful cultivation of the pure mathematical than of the natural sciences.” I am glad also to notice that Lagrange was able to accommodate a friend \emph{dans sa voiture.} England has much to learn from France and Russia as to the proper mode of treating its greatest men.

\textbf{p. 655, l. 9.} It is very common, not to say universal, with English writers, even such authorised ones as Whewell, Lewes, or Herbert Spencer, to refer to Kant's doctrine as affirming space “to be a form of thought,” or “of the understanding.” This is putting into Kant's mouth (as pointed out to me by Dr C. M. Ingleby), words which he would have been the first to disclaim, and is as inaccurate a form of expression as to speak of “the plane of a sphere,” meaning its surface or a superficial layer, as not long ago I heard a famous naturalist do at a meeting of the Royal Society. Whoever wishes to gain a notion of Kant's leading doctrines in a succinct form, weighty with thought, and free from all impertinent comment, should study Schwegler's \emph{Handbook of Philosophy}, translated by Stirling. He will find in the same book a most lucid account of Aristotle's doctrine of matter and form, showing how matter passes unceasingly upwards into form, and form downwards into matter; which will remind many of the readers of \emph{Nature} of the chain of depolarisations and repolarisations which are supposed to explain the decomposition of water under galvanic action, eventuating in oxygen being thrown off at one pole and hydrogen at the other (it recalls also the high algebraical theories in which the same symbols play the part of operands to their antecedents and operators to their consequents): at one end of the Aristotelian chain comes out πρώτη ὕλη, at the other πρῶτον εἶδος. We have, then, only to accept and apply the familiar mathematical principle of the two ends of infinity being one and the same point (like the extremities of a divided and extended ring), and the otherwise immovable stumbling-block of duality is done away with, and the universe reintegrated in the wished-for unity. For this \NFolio{S2}{716}corollary, which to many will appear fanciful, neither Aristotle nor Schwegler is responsible. We perfectly understand how in perspective the latent polarities of any point in a closed curve (taken as the object) may be developed into and displayed in the form of a duad of \emph{quasi} points or half-points at an infinite distance from each other in the picture. In like manner we conceive how \emph{actuality} and \emph{potentiality} which exist indistinguishably as one in the \emph{absolute} may be projected into seemingly separate elements or moments on the plane of the human understanding. Whatever may be the merits of the theory in itself, this view seems to me to give it a completeness which its author could not have anticipated, and to accomplish what Aristotle attempted but avowedly failed to effect, viz. the complete subversion of the “Platonic Duality,” and the reintegration of matter and mind into one.

\textbf{p. 655, l. 19.} I know there are many, who, like my honoured and deeply lamented friend the late eminent Prof. Donkin, regard the alleged notion of generalised space as only a disguised form of algebraical formulisation; but the same might be said with equal truth of our notion of infinity in algebra, or of impossible lines, or lines making a zero angle in geometry, the utility of dealing with which as positive substantiated notions no one will be found to dispute. Dr Salmon, in his extension of Chasles' theory of characteristics to surfaces, Mr Clifford, in a question of probability (published in the \emph{Educational Times}), and myself in my theory of partitions, and also in my paper on Barycentric Projection in the \emph{Philosophical Magazine}, have all felt and given evidence of the practical utility of handling space of four dimensions, as if it were conceivable space. Moreover, it should be borne in mind that every perspective representation of figured space of four dimensions is a figure in real space, and that the properties of figures admit of being studied to a great extent, if not completely, in their perspective representations. In philosophy, as in aesthetic, the highest knowledge comes by faith. I know (from personal experience of the fact) that Mr Linnell or Madame Bodichon can distinguish purple tints in clouds where my untutored eye and unpurged vision can perceive only confused grey. If an Aristotle, or Descartes, or Kant, assures me that he recognises God in the conscience, I accuse my own blindness if I fail to see with him. If Gauss, Cayley, Riemann, Schläfli, Salmon, Clifford, Kronecker, have an inner assurance of the reality of transcendental space, I strive to bring my faculties of mental vision into accordance with theirs. The positive evidence in such cases is more worthy than the negative, and actuality is not cancelled or balanced by privation, as matter plus space is none the less matter. I acknowledge two separate sources of authority---the collective sense of mankind, and the illumination of privileged intellects. As a parallel case, I would ask whether it is by demonstrative processes that the doctrine of limits and of infinitely greats and smalls, has found its way to the ready acceptance of the multitude; or whether, after deducting whatever may be due to modified hereditary cerebral organisation, it is not a consequence rather of the insensible moulding of the ideas under the influence of language which has become permeated with the notions originating in the minds of a few great thinkers? I am assured that Germans, even of the non-literary class, such as ladies of fashion and novel readers, are often appalled by the hebetude of their English friends in muddling up together, as if they were nearly or quite the same thing, the reason and the understanding, in doing into English the words Vernunft and Verstand, thereby confounding distinctions now become familiar (such is the force of language) to the very milkmaids of Fatherland.

As a public teacher of mere striplings, I am often amazed by the facility and absence of resistance with which the principles of the infinitesimal calculus are accepted and assimilated by the present race of learners. When I was young, a boy of sixteen or seventeen who knew his infinitesimal calculus would have been almost pointed at in \NFolio{S2}{717}the streets as a prodigy, like Dante, as a man who had seen hell. Now-a-days, our Woolwich cadets at the same age, talk with glee of tangents and asymptotes and points of contrary flexure and discuss questions of double maxima and minima, or ballistic pendulums, or motion in a resisting medium, under the familiar and ignoble name of \emph{sums.}

\textbf{p. 657, l. 15.} Induction and analogy are the special characteristics of modern mathematics, in which theorems have given place to theories, and no truth is regarded otherwise than as a link in an infinite chain. “Omne exit in infinitum” is their favourite motto and accepted axiom. No mathematician now-a-days sets any store on the discovery of isolated theorems, except as affording hints of an unsuspected new sphere of thought, like meteorites detached from some undiscovered planetary orb of speculation. The form, as well as matter, of mathematical science, as must be the case in any true living organic science, is in a constant state of flux, and the position of its centre of gravity is liable to continual change. At different periods in its history defined, with more or less accuracy, as the science of number or quantity, or extension or operation or arrangement, it appears at present to be passing through a phase in which the development of the notion of Continuity plays the leading part. In exemplification of the generalising tendency of modern mathematics, take so simple a fact as that of two straight lines or two planes being incapable of including “a space.” When analysed this statement will be found to resolve itself into the assertion that if two out of the four triads that can be formed with four points lie respectively \emph{in directo}, the same must be true of the remaining two triads; and that if two of the five tetrads that can be formed with five points lie respectively \emph{in plano}, the remaining three tetrads (subject to a certain obvious exception) must each do the same. This, at least, is one way of arriving at the notion of an unlimited rectilinear and planar schema of points. The two statements above made, translated into the language of determinants, immediately suggest as their generalised expression my great “Homaloidal Law,” which affirms that the vanishing of a certain specifiable number of minor determinants of a given order of any matrix (i.e. rectangular array of quantities) implies the simultaneous evanescence of all the rest of that order. I made (\emph{inter alia}) a beautiful application of this law (which is, I believe, recorded in Mr Spottiswoode's valuable treatise on Determinants, but where besides I know not) to the establishment of the well-known relations, wrung out with so much difficulty by Euler, between the cosines of the nine angles, which two sets of rectangular axes in space make with one another. This is done by contriving and constructing a matrix such that the six known equations connecting the nine cosines taken both ways in sets of threes shall be expressed by the evanescence of six of its minors; the simultaneous evanescence of the remaining minors given by the Homaloidal Law will then be found to express the relations in question (which, Euler has put on record, it drove him almost to despair to obtain), but which are thus obtained by a simple process of inspection and reading off, without any labour whatever. The fact that such a law, containing in a latent form so much refined algebra, and capable of such interesting immediate applications, should present itself to the \emph{observation} merely as the extended expression of the ground of the possibility of our most elementary and seemingly intuitive conceptions concerning the right line and plane, has often filled me with amazement to reflect upon.

\textbf{p. 657, l. 17.} As the prerogative of Natural Science is to cultivate a taste for observation, so that of Mathematics is, almost from the starting-point, to stimulate the faculty of invention.

\textbf{p. 658, l. 41.} Is it not the same disregard of principles, the same \emph{indifference to truth for its own sake} which prompts the question, “Where's the good of it?” in reference to speculative science, and “Where's the harm of it?” in reference to white lies and pious \NFolio{S2}{718}frauds? In my own experience I have found that the very same class of people who delight to put the first question are in the habit of acting upon the denial implied in the second. \emph{Abit in mores incuria.}

\textbf{p. 658, l. 43.} This theorem still awaits proof; it is stated, I believe, in Euler's correspondence with Goldbach: I re-discovered it in ignorance of Euler's having mentioned it, in connection with a theory of my own concerning cubic forms. The evidence in its favour is \emph{induction} of the undemonstrative or purely accumulative kind, and it may or may not turn out eventually to be true. As a most learned scholar who heard this address given at Exeter remarked to me, not many days ago, it is certainly by no process of deduction that we make out that five times six is thirty. I mention this, because I know some, who agree, or did agree, with Professor Huxley's published opinions about mathematics, are under the impression that the higher processes of mind in mathematics only concern “the aristocracy of mathematicians”: on the contrary, they lie at the very foundations of the subject. There are besides, and in abundance, mathematical processes which only by a forced interpretation can be brought under the head of demonstration, whether deductive or inductive, and really belong to a sort of artistic and constructive faculty, such for example as evaluating definite integrals, or making out the best way one can the number of distinct branches and the general character of each branch of a curve from its algebraical equation.

\textbf{p. 660, l. 8.} I am happy to be able to add that this gentleman who, when the above lines were printed, was at the bottom of the Staff of the Mathematical Instructors at Woolwich, has been since appointed, with the full concurrence of his colleagues, on the nomination of the Governor, Sir John Lintorn Simmons, K.C.B., to succeed me as Professor of Mathematics at the Royal Military Academy.

\textbf{p. 660, l. 20.} \emph{Complete} in the sense of \emph{universal}, more \emph{than perfect or complete} in the ordinary sense. Two criteria are absolutely fixed; but in addition to these two an additional criterion or set of criteria must be introduced to make the system of conditions sufficient. The number of such set may be either one or whatever number we please, and into such one or into each of the set (if more than one) an indefinite number of arbitrary parameters (limited) may be introduced. Now the geometrical construction I arrive at contains implicitly the totality of all these infinitely varied forms of criteria, or sets of criteria, and without it the existence and possibility of such variety in the shape of the solution could never have been anticipated or understood. My truly eminent friend M. Charles Hermite (Membre de l'Institut), with all the efforts of his extraordinary analytical power, and with the knowledge of my results to guide him, has only been able by the non-geometrical method to arrive at one form of solution consisting of a third criterion absolutely definite and destitute of a single variable parameter. As is well known, I have made a very important use of a criterion of the same form as M. Hermite's, but containing one arbitrary parameter (limited). The subject will be found resumed from the point where I left it, and pursued in considerable detail by Prof. Cayley, in one of his more recent memoirs on Quantics in the \emph{Philosophical Transactions.} M. Hermite it was who first surprised Invariantists (l'Eglise Invariantive, as we are sometimes styled) by an \emph{à priori} demonstration that the nature of the roots or factors of quartics\Sic{624} could in general be found by means of invariantive criteria. This was known to be possible up to the \emph{fourth} order of binary quantics, and impossible for the \emph{fourth.} M. Hermite showed that this negation which seemed to stop the way to further progress was an exceptional case; that whereas for the second, third, fifth, sixth, and all higher degrees the thing could be done, for the fourth alone it was impossible: as regards linear Quantics, the question does not arise. I look upon this failure of a law \NFolio{S2}{719}for one term in the middle of an infinite progression as an unparalleled \emph{miracle of arithmetic}, far more real and deeper seated than the one alluded to by Mr Babbage in connection with the discontinuous action of a supposed machine in his ninth Bridgwater\Sic{625} Treatise.

\textbf{p. 660, l. 22.} So I found, as a pure matter of observation, that allineation (\emph{alignement}) in ornamental gardening---i.e. the method of putting trees in positions to form a very great number or the greatest number possible of straight rows, of which a few special cases only had been previously considered as detached porismatic problems, forms part of a great connected theory of the pluperfect points on a cubic curve, those points, of which the nine points of inflection and Plücker's twenty-seven points may serve as the lowest instances.

\UnitStart{A2}{APPENDIX}{On the Incorrect Description of Kant's Doctrine of Space and Time Common in English Writers}
\PaperTitle{On the Incorrect Description of Kant's Doctrine of Space and Time Common in English Writers\Fn{From \emph{Nature}, Vol. \textsc{i}. (1869--70). See.}}
\vskip4pt\nobreak
In the very remarkable contribution by Professor Sylvester (\emph{Nature}, No. 9) this sentence occurs: “It is very common, not to say universal, with English writers, even such authorised ones as Whewell, Lewes, or Herbert Spencer, to refer to Kant's doctrine as affirming space to be a ‘form of thought’ ‘or\Sic{626} of the understanding.’ This is putting into Kant's mouth (as pointed out to me by Dr C. M. Ingleby) words which he would have been the first to disclaim.”

It is not on personal grounds that I wish to rectify the misconception into which Dr Ingleby has betrayed Professor Sylvester. When objections are made to what I have written, it is my habit either silently to correct my error, or silently to disregard the criticism. In the present case I might be perfectly contented to disregard a criticism which any one who even glanced at my exposition of Kant would see to be altogether inexact; but as misapprehensions of Kant are painfully abundant, readers of Kant being few, and those who take his name in vain being many, it may be worth while to stop \emph{this} error from getting into circulation through the channel of \emph{Nature.} Kant assuredly did teach, as Professor Sylvester says, and as I have repeatedly stated, that space is a form of intuition. But there is no discrepancy at all in also saying that he taught space to be a “form of thought,” since every student of Kant knows that intuition without thought is mere sensuous \emph{impression.} Kant considered the mind under three aspects, Sensibility, Understanding, and Reason. The \emph{à priori} forms of Sensibility, which rendered Experience possible, were Space and Time: these were forms of thought, conditions of cognition. It was by such forms of thought that he reoccupied the position taken by Leibnitz in defending and amending the doctrine of innate ideas, namely, that knowledge has another source besides sensible experience---the \emph{intellectus ipse.}

While, therefore, any one who spoke of space as a “form of the understanding” would certainly use language which Kant would have disclaimed, Kant himself would have been surprised to hear that space was not held by him as a “form of thought.”

\Right{\textsc{George Henry Lewes.}}
\emph{January} 3.

\ShortRule
The following paragraphs, I believe, faithfully render sundry passages of Kant's writings:

“Objects are given to us by means of sense (Sinnlichkeit), which is the sole source of intuitions (Anschauungen); but they are thought by the understanding, from which arise conceptions (Begriffe).” (\emph{Kritik}, p. 55, Hartenstein's edition.)

\NFolio{S2}{720}“The understanding is the faculty of thought. Thought is knowledge by means of conception.” (\emph{Ibid.} p. 93.)

“The original consciousness of space is an intuition \emph{à priori}, and not a conception (Begriff).” (\emph{Ibid.} p. 60.)

“Space is nothing else than the form of all the phenomena of the external senses; that is, it is the subjective condition of sense, under which alone external intuition is possible for us.” (\emph{Ibid.} p. 61.)

“Our nature is such, that intuition can never be otherwise than sensual (sinnlich); that is, it only contains the modes in which we are affected by objects. On the other hand, the power of thinking the object of sensual intuition, is the understanding. Neither of these faculties is superior to the other. Without sense, no object would be given us, and without understanding none would be thought. Thoughts without contents are empty, intuitions without conceptions (Begriffe) are blind.” (\emph{Ibid.} p. 82.)

“Time and space are ‘mere forms of sense’” (Formen unserer Sinnlichkeit, \emph{Prolegomena}, p. 33) and “mere forms of intuition.” (\emph{Kritik}, p. 76.)

With these passages before one, there can be no doubt that that thorough and acute student of Kant, Dr Ingleby, was perfectly right when he said that Kant would have repudiated the affirmation that “space is a form of thought.” For in these sentences, and in many others which might be cited, Kant expressly lays down the doctrine that thought is the work of the understanding, intuition of the sense; and that space, like time, is an intuition. The only “forms of thought” in Kant's sense, are the categories.

\Right{\textsc{T. H. Huxley.}}
\emph{January} 14.

\ShortRule
I do not believe Professor Sylvester has been betrayed, as Mr G. H. Lewes asserts, into any misconception of this matter by me.

When Kant, at the outset, says, “Alles Denken aber muss sich, es sei geradezu oder im Umschweife, vermittelst gewisser Merkmale, zuletzt auf Anschauungen\ldots beziehen,” it would take the veriest dunderhead not to see that all forms of intuition must be, indirectly at least, forms of thought. I never dreamed of disputing so obvious a position. But I object to the phrase, “forms of thought,” as designating Space and Time, on the ground of precision. They are \emph{peculiarly} forms of general Sense, and not forms of Thought \emph{as Thought.} Kant, I believe, eschewed the phrase in that sense, and, for all I see, might for the same reason have disclaimed it.

\Right{\textsc{C. M. Ingleby.}}
\textsc{Ilford}, \emph{January} 14.

\ShortRule
It is not \emph{my} habit “when objections are made to what I have written, silently to correct my error or silently disregard the criticism.” If the objections are well founded, I think it due to the cause of truth to make a frank confession of error, and in the opposite case to reply to the objections.

With reference, then, to Mr Lewes's strictures in \emph{Nature's} last number, I beg to say that Dr Ingleby has “betrayed” me into no error. If I have fallen into error, it is with my eyes open, and after satisfying myself by study of Kant, that to speak of Space and Time, whether as forms of understanding, or as forms of thought, is an unauthorised and misleading mode of expression. Space and Time are forms of sensitivity or intuition. The categories of Kant (so essentially in this point differing from those of Aristotle) do not contain Space and Time among them, and are properly called forms of understanding or thought.

\NFolio{S2}{721}To the existence of thought the operation of the understanding is a necessary preliminary.

Sensibility and intuition are antecedent to any such operation.

Can Mr Lewes point to any passage in Kant where Space and Time are designated \emph{forms of thought?} I shall indeed be surprised if he can do so---as much surprised as if Mr Todhunter or Mr Routh, in their Mechanical Treatises, were to treat \emph{energy} and \emph{force} as convertible terms. To such a misuse of the word energy it would be little to the point to urge that \emph{force without energy is a mere potential tendency.} It is just as little to the point in the matter at issue, for Mr Lewes to inform the readers of \emph{Nature} that \emph{intuition without thought is mere sensuous impression.}

Dr Ingleby has rendered, in my opinion, a very great service to the English reading public, by drawing attention to so serious and prevalent an error as that of confounding the categories (the proper forms of thought \emph{as thought}) with Space and Time, the forms of intuition, the sentinels, so to say, who keep watch and ward outside the gates of the Understanding.

\Right{\textsc{J. J. Sylvester.}}
\textsc{Athenaeum Club}, \emph{January} 15.

\ShortRule
Although I do not feel myself called upon to modify in the least what was said in my former letter on this subject, the three letters which appear to-day in answer to it are too important to be left unnoticed.

The case is briefly this: In the \emph{History of Philosophy} I had to expound Kant's doctrine, and to criticise it, not only in itself, but in reference to the great question of the origin of knowledge. In the pages of exposition I \emph{uniformly} speak of Space and Time as forms of Intuition; no language can be plainer. I also mark the distinction between Sensibility and Understanding, as that of Intuition and Thought. After enumerating the Categories, I add, “In those Categories Kant finds the pure forms of the Understanding. They render Thought possible.”

But when, ceasing to expound the system, I had to criticise it, and especially to consider it in reference to the great question; there was no longer any need to adhere to a mode of expression which would have been obscure and misleading. I therefore \emph{uniformly} class Space and Time \emph{among the forms of Thought}, connecting them with the doctrine of Necessary Truths and Fundamental Ideas, which, according to the \emph{à priori} school, are furnished ready-made---brought by the Mind as its native dowry, not evolved in it through Experience.

Now the question is, Have I put language into Kant's mouth which he would disclaim, or is such language misleading? That Kant would have said the language was not what he had employed, I freely admit; but that he would have disclaimed it as misrepresenting his meaning, I deny. I was not bound to follow his language when the task of exposition was at an end; but only bound not to translate his opinions into language which would distort them.

In classing Space and Time \emph{among} the Forms of Thought, I classed them \emph{beside} the Categories of the Understanding and the Ideas of Reason, that is, the purely intellectual conditions existing \emph{à priori} in the Mind. The Mind is said by Kant to be endowed with three faculties---Sensibility, Understanding, and Reason. The activity of the Mind is threefold---Intuitive Thought, Conceptive or Discursive Thought, and Regulative Thought. There could not be an equivoque in my using the word Thought in its ordinary philosophical acceptation as expressive of all mental activity whatever, exclusive of mere \NFolio{S2}{722}sensation; although Kant assigns a more restricted meaning in his technical use of the word, that is, what we call Logic. And that Kant \emph{meant} nothing opposed to the ordinary interpretation is obvious. It is obvious because, as I said in my former letter, Intuition without Thought is mere sensuous impression. Mr Sylvester demurs to this, so I will show it in a single citation:---“In the transcendental Aesthetic,” says Kant, “we will first isolate Sensibility by separating from it all that the Understanding through its concepts thinks therewith, so that nothing but empirical Intuition remains. Secondly, we will lop off from this empirical Intuition everything relating to sensation (\emph{Empfindung}); so that thereby nothing will remain but pure Intuition and the mere form of phenomena, which is the one thing that Sensibility can furnish \emph{à priori.} By this investigation it will appear that there are two pure forms of sensuous Intuition which are \emph{à priori} principles of Cognition.” (\emph{Kritik}, § 1, ed. Hartenstein, p. 61.)

Mr Sylvester correctly says, that Intuition and Thought are not convertible terms. But he is incorrect in assuming that they differ as potential and actual; they differ as species and genus; therefore, whatever is a form of Intuition, though not a form of Logic, must be a form of Thought; unless intuitive Thought be denied altogether. How little Kant denied it is evident in every section of his work. In asserting that Space and Time as Intuitions belong to the subjective constitution of the Mind---\emph{subjectiven Beschaffenheit unseres Gemüths} (p. 62)---he expresses this; but it is unequivocally expressed in the following definition:---“A perception, when it refers solely to the subject, as a modification of its states, is \emph{sensation}, an objective perception is \emph{cognition}: \emph{this is either Intuition or Concept}, ‘intuitus vel conceptus.’” (\emph{Kritik}, p. 294.) Is not thought implied in cognition? Again:---“The proposition ‘I think’ is an undetermined empirical Intuition, that is, Perception; consequently, it proves that Sensation, which belongs to Sensibility, must lie at the basis of this proposition.\ldots I do not mean thereby that the ‘I’ in the ‘I think’ is an empirical representation (\emph{Vorstellung}), on the contrary, it is \emph{purely intellectual, because it belongs to thought in general.} But without some empirical representation which would give Thought its material there could be no such act of Thought as the ‘I think’” (p. 324, \emph{note}).

“Man is always thinking,” says Hegel, “even when he has nothing but intuitions”---\emph{denkend ist der Mensch immer auch wenn er nur anschaut.} (\emph{Encyclop.} § 24.)

If, because Kant has a restricted use of the term Thought, all who venture on the more ordinary use are said to misrepresent his philosophical meaning, I must call upon those who criticise this laxity to refrain henceforth from speaking of Reason as Thought, since Kant no less excluded Reason from the province of the Understanding. If “the only forms of thought, in Kant's sense, are the Categories,” this sweeps away Reason on the one side, as it sweeps away Sensibility on the other; and Ideas are not more correctly named Thoughts than Intuitions are. Kant, it is true, speaks of the concepts of Reason, and defines an Idea to be a “Vernunftbegriff” (page 294); but Kant, equally and in a hundred places, speaks of the “concept of Space” (Begriff des Raumes). The truth is, as already intimated, that in spite of his technical restriction of Thought to the formation of concepts, he recognised intuitive and regulative Thought no less than discursive Thought; nor would his system have had any coherence without such a recognition. Why does he call his work the \emph{Critik of Pure Reason}, unless he intended to display the common intellectual ground of Sensibility, Understanding, and Reason? and does not the word Thought, in ordinary philosophical language mean this activity of the Intellect? When, by Sir W. Hamilton, Dr Whewell, Mr Spencer, and myself, the phrase Forms of Thought is used, does not every reader understand it as meaning Forms of intellectual activity?

\NFolio{S2}{723}In conclusion, I affirm that in the ordinary acceptation of the term Thought---the activity of the Mind---Space and Time as forms of Intuition are forms of Thought, conditions of mental action; and to suppose that because Kant's language is different, his meaning is misrepresented by classing forms of Intuition among the forms of Thought is to misunderstand Kant's doctrine and its purpose.

\Right{\textsc{George Henry Lewes.}}
\emph{January} 22.

\ShortRule
Dr Ingleby, I should think, is quite entitled to say not only that Kant might, but that he would, have disclaimed the phrase Form of Thought as applied to Space or Time taken simply. The remark of Mr Lewes, that “intuition without thought is mere sensuous impression,”---or, as it might have been put, that phenomena of sense (constituted such in the forms of Space and Time) must further be thought under Categories of Understanding, before they can be said to be known or to become intellectual experience---cannot be a sufficient reason for making a Form of Thought proper out of a Form of Intuition.

There is, nevertheless (and Mr Lewes does not fail to suggest it), a sense in which, when taken along with the Categories of the Understanding, and with or without the Ideas of the Reason, the Forms of Intuition may be spoken of as Forms of Thought: Thought being understood, with the same extension that Kant himself gives to Reason in the title (not the body) of his work, as equivalent to faculty of Knowledge in general. It is in this sense that Kant calls all the forms alike, \emph{à priori} principles of Knowledge; and the ambiguity of the word Thought is so well recognised that the English writers arraigned by Prof. Sylvester take no great liberty, when for their purpose, which commonly is the discussion of the general question as to the origin of Knowledge, they talk generally of Kant's “Forms of Thought.” If, indeed, any of them ever speaks of Space as a “form of the Understanding,” which was part of the original charge, the case is very different; Kant being so careful with his \emph{Verstand.} But Mr Lewes, at least, would never be caught speaking thus, even though his main reason for merging Intuition in Thought might seem to justify this also.

\Right{\textsc{G. Croom Robertson.}}
\textsc{University College}, \emph{January} 22.

\ShortRule
You will perhaps permit me to make a remark on a controversy at present going on in your columns. There has seldom, I believe, been a grosser or more misleading perversion of the Critical Philosophy than ascribing to Kant the view that Space and Time are in any meaning of the terms “forms of thought.” One of his chief grounds of complaint against Leibnitz is, that the latter “intellectualised these forms of the sensibility” (Meiklejohn's translation of the \emph{Critick}, p. 198): and lest the import of this assertion should be mistaken, he explicitly tells us that “Space and Time are not merely forms of sensuous intuition, but intuitions themselves” (Meiklejohn's trans., p. 98): that is, \emph{sensuous} intuitions, as he has been just before asserting that all human intuitions must be. It is precisely on this distinction of pure sensibility and pure thought that Kant founds the possibility of Mathematics---a science which could never be derived from a mere analysis of the concepts employed, but only from the construction of them in intuition. He ridicules, for example, the idea of attempting to deduce the proposition, “Two right lines cannot enclose a space,” from the mere concepts or notions of a straight line and the number two. “All your endeavours,” says he, “are in vain, and you find yourself compelled to have recourse to intuition, as in fact Geometry always does.” \NFolio{S2}{724}(Meiklejohn, p. 39: see also his long contrast of Mathematical and dogmatical methods in the beginning of the \emph{Methodology.}) And not only is Kant's Mathematical theory founded on this distinction, but his Physical theory also, since it is only by means of pure intuition that he connects pure thought with sensations (see the \emph{Schematism}, and still more the \emph{General Remark on the System of Principles}, Meiklejohn, pp. 174--7); and when he fails to make out this connection he regards the Ideas of Pure Reason as possessed of no objective validity (Transcendental Dialectic). In the first edition of the \emph{Critick} he went still further, and in his remarks on the Second Paralogism of Rational Psychology he speaks of “that something which lies at the basis of external phenomena, which so \emph{affects} our \emph{sense} as to give it the representations of \emph{space}, matter, \emph{form}, \&c.” And while he abbreviated his discussion in the second edition, he tells us in his preface that he found nothing to alter in the views put forward in the previous one.

I might quote whole pages of the \emph{Critick} in proof of these views, but I ought rather to apologise for writing so much after the letters which you have already published. I believe the mistakes as to Kant's doctrine of Space and Time, his refutation of Idealism, and his discussion of the Antinomies of the Pure Reason, are almost without a parallel in the History of Philosophy.

\Right{\textsc{W. H. Stanley Monck.}}
\textsc{Trinity College}, \emph{January} 22.

\ShortRule
In answer to my invitation, Mr Lewes now “freely admits that Kant nowhere speaks of Space and Time as ‘Forms of Thought,’” but still contends that “Kant would not have disclaimed such language, as misrepresenting his meaning.” As well might he argue that although Euclid never uses the word \emph{epipedon} (our English word \emph{plane} or \emph{plain}), to signify a curved surface (ἐπιφάνεια), he would not have remonstrated against the use of the term \emph{cylindrical epipedon} or conical \emph{epipedon}, to denote the surface of a cylinder or cone, in a professed exposition or criticism of his Elements of Geometry, because in common life we speak of rough or undulating plains, or because a plane admits of being bent into the shape of a cylindrical or conical surface. I think the ladies who are getting up their Planes and Solids at St George's Hall would be of a different opinion from Mr Lewes in this matter, and with good reason on their side.

Mr Lewes, reiterating a statement contained in his previous letter, goes out of his way to affirm that he “uniformly speaks of Space and Time as forms of Intuition in his pages of exposition” of Kant's doctrine in his \emph{History of Philosophy.} Were the fact so, it would not in any material degree excuse the inaccuracy of subsequently styling them “Forms of Thought”; and, moreover, the real point at issue is not Mr Lewes's general accuracy or inaccuracy, but whether a mode of speech which he, along with others, employs, is right in itself and ought to be persisted in.

However, as Mr Lewes has thought fit to put in a sort of plea in mitigation of former wrong-doing, I have taken the trouble of looking through his \emph{exposition} and \emph{criticism} of Kant in his \emph{History} (ed. 1867) and in no single instance have I come upon the phrase \emph{forms of intuition} applied to Space and Time, either in the one or the other; although he states he has \emph{uniformly spoken of them} as such in the former. I have marked the word \emph{intuitions} as occurring once, and \emph{forms of sensibility} several times, but \emph{forms of intuition} never. If \emph{form of sensibility} is as good to use as \emph{form of intuition}, \emph{form of understanding} ought to be as good as \emph{form of thought}; but Mr Lewes owns that the former is indefensible, whilst he avers that the latter is correct. If Mr Lewes has ever called Space and Time \emph{forms of intuition} in the \emph{History}, it will be easy for him to set me right by quoting the passage where the phrase occurs, although that circumstance would not in any \NFolio{S2}{725}degree better his own position, and still less excuse the assertion of his \emph{uniform} use of the term.

If Mr Lewes cannot quote correctly from his own writings, it will surprise nobody that he misquotes the language of an opponent. He repeats, “Intuition without thought is mere sensuous impression,” and adds, “Mr Sylvester demurs to this.” My words are (\emph{Nature}, Jan. 13, 1870): “To such a misuse of the word energy it would be little to the point to urge that \emph{force without energy is mere potential tendency.} It is just as little to the point in the matter at issue for Mr Lewes to inform the readers of \emph{Nature} that \emph{intuition without thought is mere sensuous impression.}” So that, according to Mr Lewes, to say that a proposition is \emph{little to the point} is \emph{demurring to its truth.}

I should not hesitate to say if some amiable youth wished to entertain his partner in a quadrille with agreeable conversation, that it would be \emph{little to the point}, according to the German proverb, to regale her with such information as how

\Center{“Long are the days of summer-tide,}
\Center{And tall the towers of Strasburg's fane,”}
\noindent but should be surprised to have it imputed to me on that account that I demurred to the proposition of the length of the days in summer, or the height of Strasburg's towers.

In another passage, Mr Lewes gives me credit for “saying correctly that Intuition and Thought are not convertible terms”---a platitude I never dreamed of giving utterance to; but that I am “incorrect in assuming that they differ as potential and actual”---words which, or the like of which, in any sort or sense, never flowed from my pen. Surely this is not fair controversy, to misquote the words and allegations of an opponent. It seems to me too much like fighting with poisoned weapons. I decline to continue the contest on such terms; and, passing over Mr Lewes's very odd statement about \emph{species} and \emph{genus} with reference to Intuition and Thought, shall conclude with expressing my surprise at his and Mr G. C. Robertson's confident assumption that Kant uses in the title of his book \emph{pure reason} in a far wider sense than in the body of his work, simply because to arrive at the Pure Reason he has to \emph{go through} the Critick of the Sensibility and of the Understanding. If in a history of the Reign of Queen Victoria the author should find it expedient to go back to the times of the Norman and Saxon conquests, would it be right to infer therefrom that he used in his title-page the name Victoria in a generalised sense, to include not only her most Gracious Majesty, but also the Tanner's daughter and Princess Rowena?

Perhaps by this time many of the Naturalistic readers of the journal who regard the human intelligence as forming no part of the scheme of Nature, wish Space at the bottom of the sea; but the more the subject is canvassed, and the greater the number of English authorities brought forward to back up Mr Lewes in wresting the words of Kant from their proper scientific signification, the higher meed of praise seems to me to accrue to Dr Ingleby for stemming the tide of depravation, and banishing, as I feel confident this discussion will have the effect of doing, from the realm of English would-be philosophy, such a loose and incautious way of talking as that of giving to Space and Time the designation which the Master has appropriated to the categories of his system, and to them alone.

\Right{\textsc{J. J. Sylvester.}}
P.S.---I should be doing injustice to the very sincere sentiments of respect I entertain for Mr Lewes's varied and brilliant attainments (which constitute him a kind of link between the material and spiritual sides of Nature), and of gratitude for the pleasure the perusal of his \emph{History of Philosophy} has afforded me, were I to part company with \NFolio{S2}{726}him without disclaiming all acrimony of feeling, if perchance any too strident tones should have seemed to mingle with my enforced reply. In naming him in the original offending footnote (the fountain of these tears), my purpose was simply to emphasise the necessity of protesting against what seemed to me an unsound form of words, \emph{apropos} of Kant, which went on receiving countenance from such and so eminent writers as himself and the others named; and I should be false to my own instincts did I not at heart admire the courageous spirit with which, almost unaided and alone (like a good, I meant to say valiant knight of old), he has done his best to defend his position and maintain his ground against all oppugners.

\Right{J. J. S.}
\ShortRule
I am quite willing to leave the readers of \emph{Nature} and the students of Kant to decide on the propriety, in English philosophical discourse, of calling Space and Time “forms of Thought,” the more so as Sir W. Hamilton---a great stickler for philosophic precision---uses the term in that sense and would have been surprised to hear that he had misrepresented Kant in so doing. My opponents persist in limiting the term Thought to the restricted meaning given to it in Kant's terminology, which, in English, is restricting it to Conception or Judgment: on this ground they might deny that Imagination or Recollection could be properly spoken of as Thought. Throughout I have accepted Thought as equivalent to mental activity in general and the “forms of Thought” as the conditions of such activity. The “forms of Thought” are the forms which the thinking principle (Kant's \emph{pure} Reason) brings with it, antecedent to all experience. The thinking principle acts through three distinct faculties: Sensibility (Intuition), Understanding (Conception), and Reason (Ratiocination): to suppose Thought absent from Intuition, is to reduce Intuition to mere sensuous impression. Therefore, whatever is a form of Intuition must be a form of Thought.

The following passage from Mr Mahaffy's valuable translation of Kuno Fischer's work on Kant, may here be useful: “Sensibility and understanding are cognitive faculties differing not in degree but in kind, and form the \emph{two original faculties of the human mind}”\ldots{} The general problem of a Critick of the Reason “is subdivided into two particular objects, as human Reason is into two particular faculties of knowledge. The first object is the investigation of the sensibility; the second, that of the understanding. The first question is, How is rational knowledge possible through sensibility? The second question, How is the same knowledge possible through the understanding?” (pp. 4, 5.)

Those who maintain that it is improper to speak of Space and Time as forms of Thought, must either maintain that Kant held Sensibility \emph{not} to be a faculty of the Mind (thinking principle); or that the term Thought is \emph{not}, in English discourse, a correct expression for the activity of the thinking principle. I believe that the student will agree with me in saying that, although Kant restricted the term Thought to what we call Conception or Judgment, he understood by the activity of the mental faculties (Pure Reason) what we understand by Thought.

It is not, however, to continue this discussion that I again trespass on your space; but to reply to the personal part of Mr Sylvester's letter. He charges me with misquoting myself and with misquoting him. I said that, in my exposition, Space and Time were uniformly spoken of as forms of Intuition and I say so still. Mr Sylvester has taken the trouble of reading that exposition without taking the trouble of understanding it; he declares that he “has marked the word intuition as occurring once and forms of sensibility several times; but forms of intuition never.” His \emph{carefulness} may be estimated by the fact that the word intuition occurs \emph{four} times on the two pages: his \emph{comprehension} \NFolio{S2}{727}by the fact that it is perfectly indifferent whether Sensibility or Intuition be the term employed, since sensibility is the faculty and Intuition the action of that faculty. Mr Sylvester, not understanding this, says, “If form of sensibility is as good to use as form of intuition, form of understanding ought to be as good as form of thought; but Mr Lewes owns that the former is indefensible, whilst he avers that the latter is correct.” Considering that this passage occurs in a letter which charges me with unfair misquotation, it is curious. So far from owning that the former is “indefensible,” it is what I declare to be true; and, with regard to the latter, though I do think a form of Understanding is a form of Thought, my statement was altogether \emph{away} from it, namely, that Space and Time as forms of Sensibility, would be incorrectly spoken of as forms of the Understanding.

With regard to the alleged misquotation of his own words, which he characterises as unfair and as “too much like fighting with poisoned weapons,” it was a charge which both astonished and pained me. There are few things for which I have a bitterer contempt than taking such unfair advantages of an adversary. I beg to apologise to Professor Sylvester for any misrepresentation which, unintentionally, I may have been guilty of. But, in accepting his denial of the construction I placed upon his language, I must still say that, after re-reading his letter I am at a loss to see what other construction it admits of, that has any bearing on the dispute, and that he has not expressed his meaning with sufficient clearness. Intuition and Thought are there compared with Force and Energy as terms “not convertible”; Force is detached from Energy as potential from actual, and Intuition without Thought is made to hold an analogous position. Here is the passage; let the reader judge:

“Can Mr Lewes point to any passage in Kant where Space and Time are designated \emph{forms of thought}? I shall indeed be surprised if he can do so---as much surprised as if Mr Todhunter or Mr Routh in their Mechanical Treatises were to treat \emph{energy} and \emph{force} as convertible terms. To such a misuse of the word energy it would be little to the point to urge that \emph{force without energy is a mere potential tendency.} It is just as little to the point, in the matter at issue, for Mr Lewes to inform the readers of \emph{Nature} that \emph{intuition without thought is mere sensuous impression.}”

Is it to use “poisoned weapons” to interpret this as assuming that Intuition and Thought differ as potential and actual? I repeat that, since Mr Sylvester disclaims the interpretation, my only course is to apologise for it; but, after his own misinterpretations of me, he will not, I hope, persist in attributing mine to a desire to take an unfair advantage. If I make no reply to the other points raised in the various letters it is in order not to prolong the discussion.

\Right{\textsc{George Henry Lewes.}}
\ShortRule
I do not know whether Mr Sylvester and Dr Ingleby will be satisfied with Mr Lewes' letter in yours of the 27th. I am not, and I think, in defending his former mistake, Mr Lewes has fallen into additional errors.

It is undoubtedly fair to translate an author into your own language before criticising him, provided you found no criticism on the language that you have put into his mouth. But this I think Mr Lewes has done. He accuses Kant of inconsistency in speaking of pure \emph{à priori} cognitions, when, on his own system, pure thought only supplies one element to these cognitions, the other being derived from sense or intuition. Now (not to insist here that Kant constantly uses the term cognition in a wider sense than that which Mr Lewes insists on fastening upon him), this criticism is evidently invalidated by the simple remark that Kant admits pure intuitions as well as pure concepts, and explains the \NFolio{S2}{728}nature of mathematics, as a system of \emph{à priori} cognitions, by the fact that its object-matter consists of nothing but pure intuitions.

Mr Lewes now informs us that Kant's Intuition and Thought “differ as species and genus.” According to Kant they differ in kind; and Leibnitz was as wrong in making sensibility a species of thought as Locke was in making Thought a species of sensibility. Space and Time, Mr Lewes adds, are forms of “mental activity” and, therefore, are properly termed “forms of Thought,” in the meaning of the latter term which is usually current in this country. If they were forms of mental activity they would be forms of Thought, according to Kant, likewise; for the criterion by which Kant distinguishes between Intuition and Thought (under which term he includes both the understanding proper and the reason proper) is that, in the former, the mind is passive (receptive) while, in the latter, it is spontaneously active; and it is precisely on this ground---the passive reception of them by the mind---that he refers Space and Time to Sensibility rather than Thought. This is repeatedly brought out in the Transcendental Deduction of the Categories. See in particular Sections 11 (Meiklejohn, p. 80) and 18 (Meiklejohn, p. 90).

I think if Mr Lewes will turn to the preface to the first edition of the \emph{Critick}, he will see that the transcendental logic only (and perhaps I might limit it to the transcendental dialectic) grapples \emph{directly} with the problem indicated by the title of the book. The Aesthetic is a preliminary inquiry, which proves afterwards of great use; but is not to be considered as a Critick of Pure Reason in this particular department. His using the term “concept” of space, is certainly confusing; but its explanation, I think, is to be found in a passage in the “Transcendental Exposition” of this “concept” (Meiklejohn, p. 25), where he says, “It must be \emph{originally} intuition, for from a \emph{mere} conception no propositions can be deducted\Sic{627} which go out beyond the conception, and this happens in geometry.” In the preceding page he similarly qualifies his statement that Space is an intuition. “No conception \emph{as such},” he says, “can be so conceived as if it contained, within itself, an infinite multitude of representations.” We may \emph{now} have a concept as well as an intuition of Space and Time; but the intuition was the original form of the idea, and it is to the intuition that we must always have recourse in mathematics when we wish to discover a new truth.

I think, if Mr Lewes will again read over the Transcendental Aesthetic and the parts of the Transcendental Analytic which are closely related to it, he will see that Kant never designates the \emph{original} representations of space and time “concepts,” or refers their origin to “pure reason.”

\Right{\textsc{W. H. Stanley Monck.}}
\textsc{Trinity College, Dublin}, \emph{January} 29.

\ShortRule
\Center{}
\noindent In order that the reader may judge of the correctness of the assertions made by Mr Lewes in his concluding letter, and his general fairness in controversy, I request attention to the annexed \emph{catena} of passages drawn from the above correspondence\Fn{The words in \textsc{small capitals} are in ordinary print in the original passages.}.

\Head{\textsc{No. 1. The Author.}}
“It is very common, not to say universal, with English writers, even such authorised” (I meant to say authoritative) “ones as Whewell, Lewes or Herbert Spencer, to refer to Kant's doctrine as affirming space to be ‘a form of thought,’ or ‘of the understanding.’ This is putting into Kant's mouth words which he would have been the first to disclaim.”

\NFolio{S2}{729}\Head{\textsc{No. 2. Mr G. H. Lewes.}}
(\(\alpha\)) “Kant assuredly did teach as Professor Sylvester says, and as I \textsc{have repeatedly stated, that space is a form of intuition.}”

(\(\beta\)) “Every student of Kant knows that intuition without thought is mere sensuous \emph{impression.}”

(\(\gamma\)) “While therefore anyone who spoke of space as ‘\textsc{a form of the understanding}’ \textsc{would certainly use language which Kant would have disclaimed}, Kant himself would have been surprised to hear that space was not held by him as a form of thought.”

[(\(\alpha\)) In no one single instance in his fifty pages of exposition and criticism has Mr Lewes ever once stated that \emph{Space is a Form of Intuition.}]

\ShortRule
\Head{\textsc{No. 3. The Author.}}
“Can Mr Lewes point to any passage in Kant where Space and Time are designated \emph{forms of thought}? I shall indeed be much surprised if he can do so---as much surprised as if Mr Todhunter or Mr Routh in their mechanical treatises were to treat \emph{energy} and \emph{force} as convertible terms. To such a misuse of the word energy it would be as little to the point to urge that \emph{force without energy is mere potential tendency.} It is just \textsc{as little to the point} in the matter at issue for Mr Lewes to inform the readers of \emph{Nature} that \emph{intuition without thought is mere potential tendency\Sic{628}.}”

\ShortRule
\Head{\textsc{No. 4. Mr G. H. Lewes.}}
“In the pages of exposition \emph{I uniformly speak of Space and Time as forms of intuition}; no language can be plainer.” [In no one single instance does Mr Lewes so speak of Space or Time.]

(\(\alpha\)) “Mr Sylvester correctly says that intuition and thought are not convertible terms. (\(\beta\)) But he is incorrect in affirming that they differ as potential and actual.”

[These are words put into my mouth by Mr Lewes, which I disclaim as Kant would have disclaimed the words put into his. I nowhere have stated the truism (\(\alpha\)). I nowhere have affirmed the absurdity (\(\beta\)).]

\ShortRule
\Head{\textsc{No. 5. Mr G. Croom Robertson.}}
“If indeed any of them ever speaks of space as a ‘form of the understanding,’ which was part of the original charge, the case is very different, Kant being so careful with his \emph{Verstand.} But Mr Lewes at least would never be caught speaking thus.”

\ShortRule
\Head{\textsc{No. 6. The Author.}}
(\(\alpha\)) “If form of sensibility is as good to use as form of intuition, form of understanding ought to be as good to use as form of thought (\(\beta\)), but Mr Lewes owns that the former is indefensible whilst he avers that the latter is correct.”

[In proof of (\(\beta\)) above see (\(\gamma\)) of No. 2. (\(\alpha\)) above evidently implies the proportion:

\Center{sensibility : intuition :: understanding : thought.}
\noindent The first and third terms representing faculties, the second and fourth the actions of those faculties respectively.]

\NFolio{S2}{730}\Head{\textsc{No. 7. Mr G. H. Lewes.}}
“His [the author's] \emph{carefulness} may be estimated by the (\(\alpha\)) fact that the word intuition occurs four times on \textsc{the two pages}; his \emph{comprehension} by the fact that it is perfectly indifferent whether Sensibility or Intuition be the term employed, since Sensibility is the faculty and Intuition the action of that faculty. (\(\beta\)) Mr Sylvester not understanding this, says, ‘if form of sensibility is as good to use as form of intuition, form of understanding ought to be as good as form of thought; but Mr Lewes owns that the former is indefensible whilst he avers that the latter is correct.’ (\(\gamma\)) So far from averring that the former” (form of understanding) “is ‘indefensible,’ it is what I declare to be true.”

(\(\delta\)) “I said that in my exposition Space and Time were uniformly spoken of as forms of intuition, and I say so still.”

As regards (\(\alpha\)) what does Mr Lewes mean by the use of the definite article \textsc{the}? The whole question was about the use of the phrase \emph{forms of intuition}; it was a mere work of surplusage in me to count the number of times that the word \emph{intuition} unsupported occurs; but I did wade through the whole of the criticism and exposition, covering between them 50 pages, namely, 35 of exposition (439--474), 15 of criticism (474--489). I can only account for my inadvertence in this quite immaterial point by supposing that a clerical or typographical error (no one who knows my handwriting would wonder at this) has crept in, and that I probably meant to say, as I ought to have said, not “once” but “more than once” or “often.”

(\(\beta\)) How, in the face of the proportion so plainly indicated in No. 6, Mr Lewes could have the hardihood to make such an assertion is to me incomprehensible.

(\(\gamma\)) This statement is in direct contradiction to what Mr Lewes has stated in his first letter, see No. 2 (\(\gamma\)).

(\(\delta\)) This assertion is simply untrue. Mr Lewes has \emph{in no one single instance in his exposition}, or his criticism, 3rd edition, 1867, spoken of “Space and Time as forms of Intuition.” As Mr Lewes and myself are here at direct variance on a matter of fact, I undertake to pay £50 to anyone who will discover a single instance where the phrase “form of Intuition” occurs in Mr Lewes's article on Kant, chaps. i., ii., iii., pp. 436--489, 3rd edition, 1867.

So much, and more than I could have wished, in the way of settling the personal issue raised by Mr Lewes. The original and only worthy part of the controversy is one of much greater consequence than the proof or disproof of Mr Lewes's trustworthiness and self-consistency.

The question to be decided was whether a form of language conveying a completely erroneous view of the fundamental principles of Kant's philosophy was to be adhered to by English writers on the ground of prescription and authority. I think that that question, thanks to Dr Ingleby's intrepidity and Mr Lewes's persistency, has now been settled once and for ever.

\ShortRule
In looking over Mr Lewes's article on Kant for the third or fourth time, to satisfy myself (in the face of his positive and reiterated asseverations to the contrary) that he had not in any one single instance used the phrase “form of intuition,” I came upon the following passage in a footnote:

“Mr Spencer seems to me less happy in his objection that ‘if space and time are forms of thought, they can never be thought of; since it is impossible for anything to be at once the \emph{form} of thought and the \emph{matter} of thought.’”---\emph{First Principles}, p. 49.

\NFolio{S2}{731}Such an observation proceeding from so able a writer as Mr Herbert Spencer, is a very instructive instance of the serious practical mischief arising from the habit (so obstinately defended by Mr Lewes) of ascribing to Kant the statement of Space and Time being forms of Thought. It is clear that if Mr Spencer had been made aware of the broad line of demarcation in Kant's system between Intuition, the action or product of Sensibility, and Thought the action or product of the Understanding (the two belonging, according to Kant, to entirely different provinces of the mind), he would have seen that his supposed refutation proceeded on a mere misapprehension of Kant's actual utterance and doctrine on the subject. If Mr Spencer will restore to Kant the words really used by him, the sentence will run thus: “if space and time are forms of intuition, they can never be thought of; since it is impossible for anything to be at once the \emph{form} of thought and the \emph{matter} of thought”; and his epigram (for Mr Spencer must have meant it rather as an epigram than as a serious argument) loses all its point. Was it likely \emph{à priori} that Kant (\emph{the} Kant) should have laid himself open to such a \emph{scholar's-mate} at the very outset of his system?

\textsc{Athenaeum Club}, \emph{July}, 1870.

\Printer{\textsc{cambridge: printed by john clay, m.a. at the university press.}}

\clearpage\marks\UnitMarks{PL}\Drop{en-PL}{1}{Plates I and II}\PaperTitle{Plates I and II}\SourceLine{to Paper 31, 87 and 93}
\FigLine{\Fig{PL1_a}{}}
\FigLine{\Fig{PL1_b}{}}
\FigLine{\Fig{PL1_c}{}}
\FigLine{\Fig{PL1_d}{}}
\FigLine{\Fig{PL1_e}{}}
\FigLine{\Fig{PL1_f}{}}
\FigLine{\Fig{PL1_g}{}}
\FigLine{\Fig{PL1_h}{}}
\FigLine{\Fig{PL1_i}{}}
\FigLine{\Fig{PL1_j}{}}
\FigLine{\Fig{PL2_a}{}}
\FigLine{\Fig{PL2_b}{}}
\FigLine{\Fig{PL2_c}{}}
\FigLine{\Fig{PL2_d}{}}
\FigLine{\Fig{PL2_e}{}}
\FigLine{\Fig{PL2_f}{}}
\FigLine{\Fig{PL2_g}{}}
\FigLine{\Fig{PL2_h}{}}
\FigLine{\Fig{PL2_i}{}}

\clearpage\endgroup
\begingroup\EnterLanguage{fr}{en}{French original}{English}
\BookmarkAt{fr-5}{0}{The French papers in the original}
% The Collected Mathematical Papers of James Joseph Sylvester, Volume II (Cambridge, 1908). The French papers in the original.
% AI transcription from the page photographs: read by Claude Opus 5.6 at effort low and, independently, by Claude Sonnet 5.6 at effort low; every difference decided on
% the photographs; the misprints checked by Claude Opus 5.6 at effort high; assembled and checked by Claude Opus 5.6 at effort max, 28 December 2026. CC0 1.0.
\selectlanguage{french}\NoAutoSpacing\frenchspacing
\UnitStart{5}{PAPER 5}{5. Théorème sur les déterminants}
\NFolio{S2}{28}\PaperTitle{Théorème sur les déterminants}
\SourceLine{\emph{Nouvelles Annales de Mathématiques}, \textsc{xiii}. (1854), p. 305.}
\textsc{Soient} les déterminants
\[\begin{vmatrix} \lambda \end{vmatrix}, \quad \begin{vmatrix} \lambda, & 1 \\ 1, & \lambda \end{vmatrix}, \quad \begin{vmatrix} \lambda, & 1, & 0 \\ 2, & \lambda, & 2 \\ 0, & 1, & \lambda \end{vmatrix}, \quad \begin{vmatrix} \lambda, & 1, & 0, & 0 \\ 3, & \lambda, & 2, & 0 \\ 0, & 2, & \lambda, & 3 \\ 0, & 0, & 1, & \lambda \end{vmatrix}, \quad \begin{vmatrix} \lambda, & 1, & 0, & 0, & 0 \\ 4, & \lambda, & 2, & 0, & 0 \\ 0, & 3, & \lambda, & 3, & 0 \\ 0, & 0, & 2, & \lambda, & 4 \\ 0, & 0, & 0, & 1, & \lambda \end{vmatrix}, \quad \begin{vmatrix} \lambda, & 1, & 0, & 0, & 0, & 0 \\ 5, & \lambda, & 2, & 0, & 0, & 0 \\ 0, & 4, & \lambda, & 3, & 0, & 0 \\ 0, & 0, & 3, & \lambda, & 4, & 0 \\ 0, & 0, & 0, & 2, & \lambda, & 5 \\ 0, & 0, & 0, & 0, & 1, & \lambda \end{vmatrix};\]
la loi de formation est évidente; effectuant, on trouve
\[\begin{gathered} \lambda, \quad \lambda^2 - 1^2, \quad \lambda(\lambda^3\Sic{28} - 2^2), \quad (\lambda^2 - 1^2)(\lambda^2 - 3^2), \quad \lambda(\lambda^2 - 2^2)(\lambda^2 - 4^2), \\ (\lambda^2 - 1^2)(\lambda^2 - 3^2)(\lambda^2 - 5^2), \quad \lambda(\lambda^2 - 2^2)(\lambda^2 - 4^2)(\lambda^2 - 6^2), \end{gathered}\]
et ainsi de suite.

\UnitStart{15}{PAPER 15}{15. Recherches sur les solutions en nombres entiers positifs ou négatifs de l'équation cubique homogène à trois variables}
\NFolio{S2}{63}\PaperTitle{Recherches sur les solutions en nombres entiers positifs ou négatifs de l'équation cubique homogène à trois variables}
\SourceLine{\emph{Annali di Scienze Matematiche e Fisiche} (Tortolini), \textsc{vii}. (1856), pp. 398--400.}
\textsc{J'ai} l'honneur de vous envoyer pour être inséré dans votre journal estimable, si vous les jugéz\Sic{43} dignes, les énoncés de quelques théorèmes que j'ai trouvé\Sic{44} dans mes recherches sur les solutions en nombres entiers positifs ou négatifs de l'équation cubique homogène à trois variables.

On sait selon \emph{Fermat} que l'équation
\[x^3 + y^3 + z^3 = 0\]
n'est pas résoluble en nombres entiers.

On peut ajouter la même chose pour les équations
\[\begin{aligned} & x^3 + y^3 + 2z^3 = 0, \\ & x^3 + y^3 + 3z^3 = 0; \end{aligned}\]
j'ajoute que l'équation
\[x^3 + y^3 + z^3 + 6xyz = 0\]
est irrésoluble: aussi l'équation
\[2 (x^3 + y^3 + z^3 + 6xyz) = 27nxyz,\]
quand
\[27n^2 - 8n\Sic{45} + 4\]
est un nombre premier, est irrésoluble: aussi l'équation
\[4 (x^3 + y^3 + z^3 + 6xyz) = 27vxyz\]
est irrésoluble quand
\[27v^2 - 36v + 16\]
est un nombre premier.

De plus l'équation
\[x^3 + y^3 + Az^3 = Mxyz\]
est irrésoluble dans les circonstances suivantes.

\NFolio{S2}{64}Posons
\[M^3 - 27A = \Delta^3\Delta',\]
où \(\Delta'\) ne contient nul facteur cubique. Alors si \(\Delta'\) est pair et ne contient nul nombre de la forme
\[f^2 + 3g^2,\]
et si \(A\) est un nombre premier, l'équation est irrésoluble, excepté dans les cas que \(\surd \frac{- M}{A}\) soit un nombre entier, et dans ce cas-là on peut donner la solution général\Sic{46} de l'équation.

La même chose a lieu quand, \(\Delta'\) restant assujétie aux mêmes conditions qu'auparavant, \(A\) est une puissance d'un nombre premier de la forme \(p^{3\omega \pm 1}\).

La même chose a aussi lieu sans que \(\Delta'\) soit pair, pourvu qu'il ne contient nul facteur \(f^2 + 3g^2\), et que
\[A = 2^{3\omega \pm 1}.\]
La même chose a lieu encore pourvu que \(\Delta'\) ne contient nul nombre de la forme \(f^2 + 3g^2\) avec les conditions suivantes:
\[\left\{\begin{aligned} & \frac{A}{2} = \text{un nombre premier de la forme } q\Sic{47}i \pm 4, \\ & \frac{M}{9} = \text{un nombre entier}, \end{aligned}\right.\]
ou
\[\left\{\begin{aligned} & \frac{A}{4} = \text{un nombre premier de la forme } q\Sic{48}i \pm 2, \\ & \frac{M}{18} = \text{un nombre entier}, \end{aligned}\right.\]
ou si \(A\) étant un nombre premier on a \(A\), \(B\Sic{49}\) respectivement de la forme
\[qn + 2, \quad qn + 6\Sic{50},\]
ou bien de la forme
\[qn - 2, \quad qn - 6\Sic{51},\]
ou bien de la forme
\[qn + 4, \quad qn + 3\Sic{52},\]
ou de la forme
\[qn - 4, \quad qn - 3\Sic{53},\]
ou de la forme
\[qn \pm 3, \quad qn\Sic{54}.\]

\UnitStart{27}{PAPER 27}{27. Théorie des Nombres}
\NFolio{S2}{176}\PaperTitle{Théorie des Nombres}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{l}. (1860), p. 367.}
\Center{(\emph{Extrait d'une Lettre adressée à} M. \textsc{Hermite} \emph{par} M. \textsc{Sylvester}.)}
\ldots \textsc{En} désignant par \((n; a, b)\) le nombre des solutions entières et positives de l'équation
\[ax + by = r\]
pour la série des valeurs \(r = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots,\penalty300  n\), j'ai obtenu ces deux théorèmes:

\(1^{\text{o}}\). Soit \(n + 1 = kab + n'\), on aura
\[(n; a, b) = k \frac{kab + a + b + 2n' - 1}{2} + (n'\Sic{173}; a, b).\]
Cette relation permet déjà de remplacer \(n\) par son résidu minimum suivant le module \(ab\) dans \((n; a, b)\).

\(2^{\text{o}}\). Soit \(\nu\) un nombre entier inférieur à \(ab\); on pourra déterminer les entiers positifs \(a'\) et \(b'\) de manière à avoir
\[ab' - ba' = 1,\]
\(a'\) étant moindre que \(a\), et \(b'\) moindre que \(b\). Cela posé, si l'on désigne par \(E(x)\) l'entier compris dans une quantité quelconque \(x\), et qu'on pose
\[E\left(\frac{b'\nu}{b}\right) = \nu',\]
on aura
\[(\nu; a, b) = (\nu'; a', b') - \mathfrak{N},\]
ou\Sic{174}
\[\mathfrak{N} = \left[\nu' - E\left(\frac{a'\nu}{a}\right)\right] E\left(\frac{a\nu' - \nu a' + 1}{a'}\Sic{175}\right).\]
Par ce second théorème on peut diminuer les deux coefficients \(a\) et \(b\), en les remplaçant par \(a'\) et \(b'\); donc en le joignant au précédent et appliquant successivement les deux propositions, on voit qu'on pourra exprimer \((n; a, b)\) par une série contenant au plus autant de termes qu'il\Sic{176} a de fonctions\Sic{177} convergentes vers \(\frac{a}{b}\).

\UnitStart{28}{PAPER 28}{28. Théorie des Nombres}
\NFolio{S2}{177}\PaperTitle{Théorie des Nombres}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{l}. (1860), p. 489.}
\Center{(\emph{Extrait d'une Lettre adressée à} M. \textsc{Hermite} \emph{par} M. \textsc{Sylvester}.)}
\textsc{La} somme \(\sum_{i=1}^{i=\frac{q-1}{2}} E\left(i\frac{p}{q}\right)\) où \(E(x)\) désigne, suivant l'usage, l'entier contenu dans la quantité \(x\), et qui joue un si grand rôle dans la théorie des résidus quadratiques, peut se calculer complétement par la méthode suivante, plus simple et plus facile que celle d'Eisentein\Sic{178} pour déterminer seulement si la somme est paire ou impaire. Je développe \(\frac{p}{q}\) sous la forme d'une fraction continue avec ces conditions, que le nombre des quotients soit impair et que chaque quotient de rang impair après le premier soit pair, ce qu'on réalisera en faisant le premier quotient congru à \(p\) suivant le module 2. Soit donc ainsi:
\[\frac{p}{q} = a_0 + \cfrac{\epsilon_1}{a_1 + \cfrac{\epsilon_2}{a_2 + \genfrac{}{}{0pt}{}{}{\vdots \genfrac{}{}{0pt}{}{}{+ \cfrac{\epsilon_{2\omega}}{a_{2\omega}}.}}}}\]
Les quotients \(a_2\), \(a_4\), \ldots, \(a_{2\omega}\) étant pairs, \(a_1\), \(a_3\), etc., quelconques, et \(\epsilon_1\), \(\epsilon_2\), etc., égaux à \(\pm 1\), on aura, en faisant \(\lambda_i = \epsilon_1, \epsilon_2, \ldots \epsilon_i\Sic{179}\),
\[\sum_{i=1}^{i=\frac{q-1}{2}} E\left(i\frac{p}{q}\right) = \frac{1}{8}[(p - 2)q - \Sigma\{2\lambda_{2i-1} + (a_{2i} - 2)\lambda_{2i}\}].\]
A cette proposition je joindrai la suivante qui en est une généralisation.

Soit \(k\) un diviseur quelconque de \(q - 1\); et supposons que dans le développement en fraction continue
\[\frac{p}{q} = a_0 + \cfrac{\epsilon_1}{a_1 + \cfrac{\epsilon_2}{a_2 + \genfrac{}{}{0pt}{}{}{\vdots \genfrac{}{}{0pt}{}{}{+ \cfrac{\epsilon_{2\omega}}{a_{2\omega}},}}}}\]
tous les quotients à partir de \(a_1\) soient multiples de \(k\), le premier \(a_0\) étant congru à \(p\) module \(k\); alors on aura
\[\begin{aligned} & E\left(\frac{p}{q}\right) + E\left(2\frac{p}{q}\right) + \ldots + E\left(\frac{q - 1}{k}.\frac{p}{q}\right) \\ & = \frac{(q - 2)p + k(p - q) - \Sigma[k\lambda_{2i-1} + \{(k - 1)a_{2i} - k\}\lambda_{2i}]}{2k^2}. \end{aligned}\]
Les conditions énoncées seront toujours d'ailleurs possibles, si l'on a \(k < 5\).

\UnitStart{29}{PAPER 29}{29. Note sur certaines séries qui se présentent dans la Théorie des Nombres}
\NFolio{S2}{178}\PaperTitle{Note sur certaines séries qui se présentent dans la Théorie des Nombres}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{l}. (1860), p. 650.}
\textsc{Soit} \(E\left(\frac{p}{q}\right)\) le plus grand nombre entier contenu dans la fraction \(\frac{p}{q}\), et faisons
\[F(p, q, k, l) = E\left(\frac{p}{q}\right) + E\left(2\frac{p}{q}\right) + \ldots + E\left(l\frac{q - 1}{k}\frac{p}{q}\right),\]
en supposant \(q - 1\) divisible par \(k\). Il existe entre trois fonctions quelconques \(F\), qui ont les mêmes valeurs de \(p\), \(q\), \(k\), mais où la quantité \(l\) varie en restant moindre que \(k\), l'équation algébrique suivante:
\[\begin{aligned} & \frac{k - l' - l''}{(l - l')(l - l'')} F(p, q, k, l) + \frac{k - l'' - l}{(l' - l'')(l' - l)} F(p, q, k, l') \\ & \quad + \frac{k - l - l'}{(l'' - l)(l'' - l')} F(p, q, k, l'') = \frac{(p - 1)(q - 1)}{2k}. \end{aligned}\]
Quand \(l' + l'' = k\), cette relation devient
\[F(p, q, k, l) - F(p, q, k, k - l) = (2l - k)\frac{(p - 1)(q - 1)}{2k},\]
ce qu'on peut vérifier par un procédé tout élémentaire. Il existe aussi entre les fonctions \(F\), où \(k\) et \(l\) restent les mêmes, \(p\) et \(q\) étant changés entre eux, l'équation
\[F(p, q, k, l) + F(q, p, k, l) = \frac{l^2(p - 1)(q - 1)}{2k^2}\Sic{180}.\]

Pour le cas de \(l = 1\), ce théorème a été déjà donné par Eisenstein, qui a exprimé alors la fonction \(F\) par une série trigonométrique finie. Mais quel que soit \(l\), je suis parvenu à exprimer d'une manière analogue cette fonction, et dans le même ordre d'idées, c'est également par une série trigonométrique que j'ai été amené à représenter les valeurs de \(p'\) et \(q'\), moindres que \(p\) et \(q\), satisfaisant à l'équation
\[p'q - q'p = 1,\]
valeurs qu'on obtient habituellement par le procédé du plus grand commun diviseur.

\UnitStart{30}{PAPER 30}{30. Sur la Fonction E(x)}
\NFolio{S2}{179}\PaperTitle{Sur la Fonction \(E(x)\)}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{l}. (1860), pp. 732--734.}
\textsc{Soient} \(p\) et \(q\) deux quantités positives quelconques, \(\lambda\) une quantité moindre que la plus petite valeur \(a\) qui rende en même temps \(ap\) et \(aq\) entiers, de sorte que, \(p\) et \(q\) étant incommensurables, \(\lambda\) est arbitraire; mais si l'on suppose que ces quantités aient un plus grand commun diviseur \(k\), on aura
\[\lambda < \frac{1}{k}.\]
Cela étant, je dis qu'on aura l'égalité suivante:
\[\sum_{\omega=0}^{\omega=E(\lambda q)} E\left(\omega\frac{p}{q}\right) + \sum_{\omega=0}^{\omega=E(\lambda p)} E\left(\omega\frac{q}{p}\right) = E(\lambda p) E(\lambda q).\]

Supposons-la satisfaite, en effet, pour toutes les valeurs de \(\lambda\) inférieures à une certaine limite, et faisons croître \(\lambda\) par degrés insensibles à partir de cette limite. Aucun des membres de l'équation ne changera de valeur qu'autant que \(\lambda p\) ou \(\lambda q\) deviendront des nombres entiers, ce qui, par hypothèse, n'arrivera jamais en même temps. Supposons que \(\lambda p\) le premier devienne entier: à ce moment la seconde somme du premier membre s'augmente de \(E\left(\lambda p.\frac{q}{p}\right)\), c'est-à-dire de \(E(\lambda q)\), la première ne changeant pas. Quant au second membre de l'équation, il est évident que \(E(\lambda q)\) ne change pas, mais \(E(\lambda p)\) est augmenté d'une unité, donc le second membre comme le premier s'accroît de \(E(\lambda p\Sic{181})\). Donc le théorème subsiste pour la première valeur de \(\lambda\) qui fait varier les deux membres de l'équation, par conséquent, pour la seconde, la troisième, etc., et enfin pour toutes les valeurs inférieures à la plus petite quantité qui rend en même temps \(\lambda p\) et \(\lambda q\) entiers. Donc, étant vrai pour \(\lambda = 0\), le théorème a lieu également pour toutes les valeurs de \(\lambda\) moindres que la limite supposée.

Si l'on supprime la restriction admise à l'égard de \(\lambda\), j'observe que toutes les fois que, cette quantité croissant d'une manière continue, \(\lambda p\) et \(\lambda q\) deviennent entiers en même temps, l'expression
\[\sum_{\omega=0}^{\omega=E(\lambda q)} E\left(\omega\frac{p}{q}\right) + \sum_{\omega=0}^{\omega=E(\lambda p)} E\left(\omega\frac{q}{p}\right),\] \NFolio{S2}{180}recevra un accroissement
\[E(\lambda p) + E(\lambda q) = \lambda p + \lambda q,\]
tandis que \(E(\lambda p) + E\Sic{182}(\lambda q)\) ne recevra que l'accroissement
\[\lambda p \lambda q - (\lambda p - 1)(\lambda q - 1) = \lambda p + \lambda q - 1.\]
Par conséquent, on aura pour toutes les valeurs de \(\lambda\), l'égalité suivante:
\[\sum_{\omega=0}^{\omega=E(\lambda q)} E\left(\omega\frac{p}{q}\right) + \sum_{\omega=0}^{\omega=E(\lambda p)} E\left(\omega\frac{q}{p}\right) = E(\lambda p) E(\lambda q) + L,\]
où \(L\) désigne combien de fois \(px\) et \(qx\) deviennent entiers lorsque \(x\) croît de zéro à \(\lambda\), ou, si l'on veut, le nombre des solutions positives moindres que \(\lambda\) de l'équation
\[(p + q)x = E(px) + E(qx).\]

Supposons maintenant \(p\) et \(q\) entiers, et \(\lambda = \frac{k'}{k}\), \(k\) et \(k'\) étant aussi entiers avec la condition \(k' < k\). En désignant par \(e\) et \(f\) les résidus minima positifs de \(p\) et \(q\) suivant le module \(k\),\Sic{183} les quantités \(k'e\) et \(k'f\) soient toutes deux moindres que \(k\) et le théorème se présente sous la forme suivante:
\[\sum_{\omega=0}^{\omega=\frac{k'(q-f)}{k}} E\left(\omega\frac{p}{q}\right) + \sum_{\omega=0}^{\omega=\frac{k'(p-e)}{k}} E\left(\omega\frac{q}{p}\right) = \left(\frac{k'}{k}\right)^2 (p - e)(q - f).\]
Lorsque \(e = 1\), \(f = 1\), les inégalités \(k'e < k\), \(k'f < k\) ont séparément lieu et on obtient l'équation
\[\sum_{\omega=0}^{\omega=\frac{k'(q-1)}{k}} E\left(\omega\frac{p}{q}\right) + \sum_{\omega=0}^{\omega=\frac{k'(p-1)}{k}} E\left(\omega\frac{q}{p}\right) = \frac{k'^2(p - 1)(q - 1)}{k^2},\]
qui donne le théorème d'Eisenstein en posant \(k' = 1\). On voit aussi qu'on aura toujours si \(e\) et \(f\) sont les résidus minima de \(p\) et \(q\) par rapport au module \(k\),
\[\sum_{\omega=0}^{\omega=\frac{q-f}{k}} E\left(\omega\frac{p}{q}\right) + \sum_{\omega=0}^{\omega=\frac{p-e}{k}} \Sigma\Sic{184}\left(\omega\frac{q}{p}\right) = \frac{(p - e)(q - f)}{k^2}.\]
Il m'a paru qu'une démonstration tellement simple, on peut presque dire intuitive, de la proposition fondamentale de la théorie des résidus quadratiques, par l'emploi d'une variable continue, ne serait pas sans intérêt pour les géomètres.

\UnitStart{36}{PAPER 36}{36. Sur une propriété des Nombres Premiers qui se rattache au Théorème de Fermat}
\NFolio{S2}{229}\PaperTitle{Sur une propriété des Nombres Premiers qui se rattache au Théorème de Fermat}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lii}. (1861), pp. 161--163.}
\textsc{En} étudiant les propriétés arithmétiques des nombres de Bernoulli et des autres nombres qui leur sont analogues, je suis tombé tout récemment sur une représentation du résidu par rapport au module \(p^2\) de la même fonction exponentielle \(r^{p-1}\) dont le théorème de Fermat enseigne que le résidu par rapport à \(p\) est l'unité. Nommons le nombre entier \(\frac{r^{p-1}-1}{p}\) le quotient de Fermat, dont \(p\) sera dit le module et \(r\) la base. En supposant que la base est un nombre premier, je trouve qu'on peut exprimer son résidu par rapport au module au moyen d'une série de fractions dont les dénominateurs seront tous les nombres inférieurs au module \(p\), et les numérateurs des nombres périodiques qui ne dépendent que de la base \(r\).

En effet, si le module est un nombre premier impair, les fractions qui expriment ce résidu auront pour dénominateurs successifs \(p-1\), \(p-2\), \(p-3\), \(\ldots\), 2, 1, et pour numérateurs le cycle toujours répété 1, 2, 3, \(\ldots\), \(r-1\), \(r\), sauf à entendre que le cycle des numérateurs commence avec le terme qui est congru à \(\frac{1}{p}\) par rapport à \(r\). Par exemple, soit \(r=5\), nous aurons d'après cette règle
\[\frac{5^{p-1}-1}{p}\equiv\frac{1}{p-1}+\frac{2}{p-2}+\frac{3}{p-3}+\frac{4}{p-4}+\frac{5}{p-5}+\frac{1}{p-6}+\frac{2}{p-7}+\ldots,\]
quand \(p\) est de la forme \(10k+1\), mais [à cause de \(2\times 3\equiv 1\) (mod 5)]
\[\equiv\frac{3}{p-1}+\frac{4}{p-2}+\frac{5}{p-3}+\frac{1}{p-4}+\frac{2}{p-5}+\ldots,\]
quand \(p\) est de la forme \(10k+2\). Il est bon de remarquer que la somme des réciproques des dénominateurs étant congrue à zéro pour le module \(p\), on peut augmenter ou diminuer simultanément (à volonté) tous les termes \NFolio{S2}{230}du cycle d'un même nombre quelconque, et conséquemment pour le cycle 1, 2, 3, \(\ldots\), \(r\), on peut substituer un cycle plus symétrique dans lequel le terme au milieu sera zéro. Ainsi on trouve en prenant \(r=3\) (suivant le module \(p\))
\[\frac{3^{p-1}-1}{p}\equiv-\frac{1}{p-1}+\frac{1}{p-3}-\frac{1}{p-4}+\frac{1}{p-6}-\frac{1}{p-7}\ldots,\]
ou
\[\equiv-\frac{1}{p-2}+\frac{1}{p-3}-\frac{1}{p-5}+\frac{1}{p-6}\ldots,\]
selon que \(p\) est de la forme \(6n+1\) ou \(6n-1\) respectivement.

Par exemple, faisons \(p=7\), alors
\[\begin{gathered}-\frac{1}{6}+\frac{1}{4}-\frac{1}{3}+\frac{1}{1}\equiv-6+2-5+1\equiv 6\equiv\frac{3^6-1}{7}\\ \text{c'est-à-dire }\equiv 104\text{ (mod 7)}.\end{gathered}\]
Prenons encore \(p=11\), alors
\[\begin{gathered}\frac{1}{9}-\frac{1}{8}+\frac{1}{6}-\frac{1}{5}+\frac{1}{3}-\frac{1}{2}\equiv 5-7+2-9+4-6\equiv 0\equiv\frac{3^{10}-1}{11}\\ \text{c'est-à-dire }\equiv 22\times(3^5+1)\text{ (mod 11)}.\end{gathered}\]

Reste à donner la série pour le cas où la base du quotient de Fermat est le nombre 2. Par\Sic{219} ce cas on trouve
\[\frac{2^{p-1}-1}{p}\equiv\frac{2}{p-3}+\frac{2}{p-4}+\frac{2}{p-7}+\frac{2}{p-8}+\frac{2}{p-11}+\ldots,\]
ou
\[\equiv\frac{2}{p-2}+\frac{2}{p-3}+\frac{2}{p-6}+\frac{2}{p-7}+\frac{2}{p-10}+\ldots,\]
selon que \(p\) est de la forme \(4k+1\) ou \(4k-1\) respectivement. On peut énoncer des théorèmes plus généraux en substituant pour \(p\) et \(p-1\) un nombre quelconque et un indicateur maximum respectivement. Pour le moment je me borne à faire une remarque sur la constitution arithmétique des nombres de Bernoulli et des nombres analogues qui entrent dans le développement des sécantes, dont l'étude m'a conduit à la loi donnée plus haut. Quant aux nombres de Bernoulli, on sait déjà par le théorème publié presque simultanément par MM. Clausen et Staudt, que le dénominateur de \(B_n\) est un produit de puissances simples de nombres premiers, étant composé du produit de tous les nombres premiers qui, diminués par l'unité, sont diviseurs de \(2n\). Mais on paraît ne pas avoir fait la remarque importante que le numérateur de \(B_n\) contiendra tous les facteurs de \(n\) qui ne sont pas puissances des facteurs du dénominateur, de telle sorte que, si \(n\) contient \NFolio{S2}{231}\(p^i\), mais ne contient pas \(p-1\), le numérateur de \(B_n\) contiendra \(p^i\); comme corollaire, on peut remarquer que, \(p\) étant un nombre premier quelconque, le numérateur de \(B_p\) contiendra toujours \(p\). Quant aux nombres de la série pour la sécante qu'on peut nommer les nombres d'Euler qui le premier en a fait le calcul, et qui sont tous, comme on sait, des nombres entiers et positifs, et que je propose de dénoter par le symbole \(E\), voici une propriété dont ils jouissent.

Désignons par \(p\) un nombre premier tel que \(p-1\) ou plus généralement \((p-1)p^i\) soit un facteur de \(2n\); alors, dans le cas où \(p\) est de la forme \(4h+1\), \(p^{i+1}\) sera un facteur de \(E_n\), mais dans le cas où \(p\) est de la forme \(4h-1\), \(p^{i+1}\) sera un facteur de \(2(-1)^{n-1}+E_n\). On comprend que \(E_n\) exprime le coefficient de \(\frac{x^{2n}}{1.2\ldots 2n}\) dans le développement de sécante de \(x\). Par parenthèse il sera bon de remarquer qu'en combinant les deux règles pour \(B_n\) et \(E_n\) on voit que le dénominateur de leur produit ne peut les\Sic{220} contenir comme facteurs aucuns nombres premiers de la forme \(4k+1\).

Euler a fait le calcul des \(E\) jusqu'à \(E_9\), mais a donné une valeur erronée de cette dernière qui a été corrigée par M. Rothe, dans le \emph{Journal de Crelle}, dans un Mémoire communiqué par M. Ohm. Selon ma règle \(E_9+2\) doit contenir les trois facteurs 3, 7, 19, ce qui s'accorde avec la valeur donnée par Rothe, mais non pas avec celle d'Euler. C'est à propos de ma nouvelle théorie des partitions des nombres que je me suis intéressé spécialement aux nombres de Bernoulli et d'Euler, qui tous les deux font une partie des développements qu'elle exige; en effet, on a besoin dans cette théorie de toutes les espèces de nombres dont la fonction génératrice est \(\Sigma\frac{\rho^g}{e^t-\rho}\) (\(g\) étant un entier quelconque donné, et \(\rho\) une racine de l'unité d'un degré quelconque). Selon le degré de l'équation dont \(\rho\) est une racine primitive, on peut les nommer des nombres bernoulliens (ou si l'on veut sous-bernoulliens) d'un tel ou tel ordre. Jusqu'à présent on paraît n'avoir tenu compte que des nombres bernoulliens du premier et du second ordre (qui sont liés entre eux par le facteur exponentiel si bien connu) et de ceux du quatrième ordre auquel appartiennent en effet les nombres dits d'Euler. Mais ces nombres pour tous les ordres possèdent des propriétés arithmétiques très-dignes d'être étudiées; j'espère pouvoir y revenir et avoir l'honneur d'en faire le sujet d'une nouvelle communication à l'Académie.

\UnitStart{37}{PAPER 37}{37. Addition à la Note insérée dans le précédent Compte Rendu}
\NFolio{S2}{232}\PaperTitle{Addition à la Note insérée dans le précédent Compte Rendu}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lii}. (1861), pp. 212--214.}
\textsc{Dans} la Note que j'ai eu l'honneur de présenter lundi dernier à l'Académie et qui a été insérée au \emph{Compte rendu}, j'ai fait connaître le résidu du nombre \(E_n\) par rapport au module \(p^{i+1}\), pour le cas où \(n\) contient le facteur \((p-1)p^i\), \(p\) étant un nombre premier impair. Il restait à exprimer ce même résidu dans le cas de \(p=2\), c'est-à-dire dans le cas où \(n\) contient le facteur \(2^i\). Je trouve alors que \(E_n\) est congru à 1 suivant le module \(2^{i+1}\).

Mais j'ai obtenu en même temps un autre théorème très-général et très-utile pour ce genre de calculs; voici en quoi il consiste. Si \(n\) et \(n'\) sont des nombres entiers différents de zéro, et que \(2n\) et \(2n'\) soient congrus suivant le module \((p-1)p^i\), on aura

\(1^\circ\)
\[(-)^nE_n\equiv(-)^{n'}E_{n'}\text{ (mod }p^{i+1}),\]
lorsque \(p\) sera un nombre premier impair,

\(2^\circ\)
\[E_n=E_{n'}\Sic{221}\text{ (mod }2^i),\]
lorsque l'on aura \(p=2\), c'est-à-dire lorsque \(n\) et \(n'\) seront congrus par rapport à \(2^{i-1}\)\Fn{Un théorème tout à fait analogue doit avoir lieu pour les nombres de Bernoulli du \(2^{\text{me}}\) ordre, c'est-à-dire pour les nombres qui multiplient \(\frac{x^{2n-1}}{1.2\ldots 2n}\) dans le développement de \(\frac{1}{e^x+1}\) en série.}.

Si l'on se rappelle que \(E_1=1\) et que l'on combine la dernière partie de ce théorème avec celui qui se trouve énoncé plus haut, on arrive immédiatement à cette conséquence remarquable, que: Tout nombre d'Euler est de la forme \(4k+1\). Cette loi si simple paraît avoir échappé à l'illustre inventeur de ces nombres puisque la valeur qu'il a donnée pour \(E_9\) est de la forme \(4k-1\). En se reportant aux théorèmes que j'ai obtenus, on ne peut guère commettre \NFolio{S2}{233}d'erreurs, sans les reconnaître, dans le calcul des nombres \(E\). Par exemple, en partant des quatre valeurs
\[E_1=1,\quad E_2=5,\quad E_3=61,\quad E_4=1385,\]
on peut affirmer à priori que \(E_9\) appartient à toutes les formes linéaires
\[5k+1,\quad 11k+1,\quad 13k+9,\quad 16k+1,\quad 17k+1;\]
en outre, à cause de la forme du double 18 de l'indice 9, lequel contient les facteurs 6, \(2\times 3\), 18, on sait que \(E_2\Sic{222}\) appartient encore aux formes linéaires
\[7k-2,\quad 9k-2,\quad 19k-2.\]

La valeur 24048 79661 671 obtenue par Euler ne satisfait à aucune de ces huit conditions; celles-ci, au contraire, sont toutes vérifiées par la valeur 24048 79675 441 donnée par M. Rothe. Ainsi on peut non-seulement affirmer que la première valeur est erronée, mais encore on a tout lieu de croire à l'exactitude de la seconde, quoique M. Rothe ne l'ait pas justifiée en présentant les détails de ses calculs.

Je remarquerai, en terminant, que le théorème énoncé plus haut offre le moyen de reconnaître si un nombre premier donné \(p\) peut figurer comme facteur dans quelqu'un des termes de la suite indéfinie \(E\), ou dans quelqu'un des termes de la suite \(E\pm\alpha\), tirée de la première en augmentant ou en diminuant ses termes d'un même nombre donné \(\alpha\). Car si cette circonstance se présente, à l'égard de l'une de ces suites, \(p\) sera nécessairement facteur d'un au moins des \(\frac{p-1}{2}\) premiers termes de cette suite, et même de l'un des \(\frac{p-3}{2}\) premiers termes dans le cas de \(\alpha=0\). On reconnaît l'exactitude de ce dernier point en se rappelant que tous les nombres premiers \(4k+1\) étant facteurs des nombres d'Euler, il n'y a lieu de considérer que les diviseurs \(4k-1\); or, d'après le théorème de la Note précédente, \(E_{\frac{p-1}{2}}\) ne peut être divisible par \(p\) quand ce nombre est de la forme \(4k-1\). Par exemple, l'inspection des quatre premiers nombres d'Euler 1, 5, 61, \(5\times 277\), suffit pour démontrer qu'aucun des nombres de la suite indéfinie \(E\) n'est divisible par 3, 7 ou 11.

Des considérations analogues s'appliquent sans difficulté aux diviseurs \(p^i\).

\UnitStart{38}{PAPER 38}{38. Note relative aux Communications faites dans les Séances des 28 Janvier et 4 Février 1861}
\NFolio{S2}{234}\PaperTitle{Note relative aux Communications faites dans les Séances des 28 Janvier et 4 Février 1861}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lii}. (1861), pp. 307, 308.}
\Center{(\emph{Extrait d'une Lettre adressée à} M. \textsc{Serret} \emph{par} M. \textsc{Sylvester}.)}
\textsc{Dans} la Note que j'ai eu l'honneur de présenter récemment à l'Académie et qui a été insérée au \emph{Compte rendu} de la séance du 4 février dernier, j'ai fait connaître un théorème qui lie entre elles deux congruences, dont l'une se rapporte aux \emph{indices} des nombres d'Euler et l'autre à ces nombres eux-mêmes; et, en même temps, j'ai avancé\Fn{Voir à la page \EdPage{\Pp{S2-232}{232}} de ce volume.} qu'un théorème analogue doit avoir lieu pour les nombres de Bernoulli. Voici en quoi consiste ce théorème:

Soient \(p\) un nombre premier, \(n\) et \(n'\) deux nombres entiers dont les doubles \(2n\), \(2n'\) ne contiennent aucun des facteurs \(p\), \(p-1\), et soient congrus suivant le module \((p-1)p^i\) (\(i\) étant un entier quelconque positif ou nul); les nombres de Bernoulli \(B_n\) et \(B_{n'}\) seront liés entre eux par la congruence
\[(-)^n\frac{B_n}{n}\equiv(-)^{n'}\frac{B_{n'}}{n'}\quad\text{(mod }p^{i+1}).\]
On doit remarquer que, d'après les conditions de l'énoncé, \(p\) ne peut être égal ni à 2, ni à 3.

Pour donner un exemple de ce théorème, prenons \(n=7\), \(n'=17\); les nombres \(2n\) et \(2n'\) seront congrus par rapport à \(11-1\) et aussi par rapport à \((5-1)5\); d'ailleurs
\[\frac{B_7}{7}=\frac{1}{6},\quad\frac{B_{17}}{17}=\frac{2\ 577\ 687\ 858\ 367}{17\times 6};\]
par conséquent, on aura
\[\frac{B_7}{7}-\frac{B_{17}}{17}=-\frac{2\ 577\ 687\ 858\ 350}{102}\equiv 0\quad\text{(mod }11\times 25),\]
ce que l'on peut vérifier immédiatement.

\NFolio{S2}{235}Je profite de cette occasion pour présenter une remarque importante au sujet de la formule par laquelle j'ai exprimé le résidu de \(\frac{r^{p-1}-1}{p}\) suivant le module \(p\), dans le cas où l'on a \(r=2\). Cette formule peut être remplacée avec avantage par la suivante:
\[\frac{2^{p-1}-1}{p}\equiv-\frac{\frac{1}{2}}{p-1}+\frac{\frac{1}{2}}{p-2}-\frac{\frac{1}{2}}{p-3}+\ldots\quad\text{(mod }p),\]
qui est tout à fait semblable aux formules relatives au cas où \(r\) est un nombre premier impair, et qui n'exige pas, comme celle que j'avais trouvée d'abord, que l'on distingue les formes \(4k+1\) et \(4k-1\) du module premier \(p\).

Pour ce qui concerne le cas où la base \(r\) du quotient de Fermat \(\frac{r^{p-1}-1}{p}\) est un nombre composé, il n'y a aucune difficulté à exprimer le résidu de ce quotient suivant le module \(p\), par des suites de fractions dont les dénominateurs sont les nombres inférieurs à \(p\), et dont les numérateurs constituent des cycles exactement comme dans le cas où \(r\) est un nombre premier. Pour obtenir, en effet, les suites dont je viens de parler, il suffit de faire usage de la congruence évidente
\[\frac{(abc\ldots k)^{p-1}-1}{p}\equiv\frac{(a^{p-1}-1)+(b^{p-1}-1)+(c^{p-1}-1)+\ldots+(k^{p-1}-1)}{p}\text{ (mod }p),\]
dans laquelle \(a\), \(b\), \(c\), \(\ldots\), \(k\), désignent des entiers quelconques égaux ou inégaux. Au moyen de cette congruence, on ramène immédiatement, par de simples additions, le cas où \(r\) est un nombre composé au cas où cette base est un nombre premier.

\UnitStart{39}{PAPER 39}{39. Sur l'involution des lignes droites dans l'Espace considérées comme des Axes de Rotation}
\NFolio{S2}{236}\PaperTitle{Sur l'involution des lignes droites dans l'Espace considérées comme des Axes de Rotation}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lii}. (1861), pp. 741--745.}
\Center{Note présentée par M. \textsc{Chasles}.}
\textsc{On} sait qu'on peut représenter un déplacement infiniment petit quelconque d'un corps rigide au moyen des rotations du corps autour de six axes. En effet, la méthode usuelle de représenter ce déplacement au moyen de trois mouvements de rotation et de trois de translation rentre, comme un cas particulier, dans la méthode dont je parle, en prenant trois axes sur les six à une distance infiniment éloignée du corps. Cependant il n'est pas vrai que la disposition des six axes soit arbitraire dans un sens absolu. Car si les six axes sont choisis de telle façon qu'on peut trouver des forces qui, agissant dans leurs directions sur un corps rigide, feront équilibre entre elles, les rotations autour de ces axes ne restent plus indépendantes, c'est-à-dire une rotation autour d'un de ces axes peut être décomposée dans ses rotations autour des autres, et conséquemment les six axes n'équivaudront en réalité qu'à cinq tout au plus. Dans ce cas, on peut dire que les six axes forment un système en \emph{involution}; et l'objet de cette Note est de préciser les caractères géométriques par lesquels on peut reconnaître une pareille involution et, de plus, de fournir les moyens de construire un tel système, et, en supposant cinq des axes donnés, de trouver le lieu le plus général du sixième.

L'auteur traite d'abord les cas où les droites données sont en nombre inférieur à cinq, et où il s'agit d'en déterminer une de plus qui fasse avec les droites données un système de droites pouvant représenter les directions d'un système de forces (ou de rotations, ce qui revient au même) se faisant équilibre. Il a occasion de citer la Statique de M. Mœbius (\emph{Lehrbuch der Statik}; Lepzig\Sic{223}, 1837), et surtout un Mémoire dans lequel ce savant géomètre a traité ces mêmes questions (\emph{Ueber die Zusammensetzung unendlich kleiner Drehungen}; voir \emph{Journal de Crelle}, 1,\Sic{224} \textsc{xviii}, p. 189--212).

\NFolio{S2}{237}Il continue ainsi:

Je passe à la question (objet principal de cette Note) de l'involution du nombre maximum de six lignes. Je suppose que ces lignes soient données, à l'exception d'une seule dont il s'agit de déterminer le lieu géométrique. Je combine les cinq lignes données quatre à quatre; et, quand cela peut se faire, je mène deux transversales rencontrant les quatre droites de chaque combinaison. L'on aura ainsi, en général, cinq paires de transversales.

Dans ces circonstances, je suis à même d'énoncer la proposition géométrique remarquable qui suit: En choisissant arbitrairement un point dans l'espace, et en menant par ce point une transversale à chacune des paires de transversales nommées plus haut, toutes ces transversales ainsi menées (en général au nombre de cinq) se trouveront dans le même plan; et corrélativement, en coupant les paires de transversales par un plan quelconque, les droites (généralement cinq en nombre) qui joignent les deux points d'intersection de la même paire, se croiseront toutes dans le même point. Je nomme un plan et un point ainsi déterminés réciproquement, \emph{pôle} et \emph{plan polaire}.

Je prends arbitrairement une droite qui coupe une paire quelconque de transversales, et je choisis à volonté deux points \(O\) et \(O'\) sur cette ligne; je trouve les plans polaires respectifs de \(O\) et \(O'\) (ce qu'il est toujours possible de faire, parce qu'il y a deux paires de transversales au moins, outre la paire coupée par la ligne \(OO'\)), disons \(P\) et \(P'\). Dans le plan \(P\), je prends à volonté deux points \(E\) et \(F\), et par \(E\) et \(F\) je mène deux lignes qui coupent respectivement les deux lignes d'une quelconque des paires de transversales dont j'ai parlé et qui rencontrent le plan \(P'\) en \(E'\) et \(F'\); je construis deux \emph{faisceaux homographiques} situés dans \(P\) et \(P'\), pour lesquels les rayons \(OO'\), \(OE'\), \(OF'\) correspondent respectivement à \(O'O\), \(O'E\), \(O'F\Sic{225}\), et je dis que toute droite qui coupe deux rayons correspondants quelconques de ces deux faisceaux sera en involution avec les cinq lignes données, et \emph{vice versâ}, chaque ligne en involution avec les cinq lignes données coupera deux rayons correspondants de ces deux faisceaux.

Jusqu'ici j'ai supposé que la ligne commune aux deux faisceaux a été choisie dans une direction qui traverse les deux droites d'une des paires de transversales connues. Cette restriction peut maintenant être abandonnée, car on pourra choisir pour la ligne des centres des faisceaux une droite quelconque qui coupe deux rayons correspondants; c'est-à-dire une sixième ligne quelconque qui se trouve en involution avec cinq lignes données, pourra servir de rayon commun à deux faisceaux plans homographiques ainsi disposés que chaque ligne coupant deux rayons correspondants dans deux faisceaux sera elle-même en involution avec les cinq lignes données.

J'ajoute, comme étant compris virtuellement dans ce qui précède, que le lieu de toutes les lignes qui sont en involution avec les lignes données et \NFolio{S2}{238}passent par un point donné, est le plan polaire de ce point (selon la définition expliquée ci-dessus du pôle et du plan polaire). M. Mœbius avait déjà démontré que ce lieu doit être un plan; mais il avait omis de donner le moyen de la\Sic{226} construire.

On peut aussi remarquer que chacune des cinq lignes données passe par deux rayons correspondants dans chaque couple de faisceaux construit selon la méthode fournie plus haut; la même chose aura lieu pour chaque ligne droite qui se trouve dans l'hyperboloïde dont trois quelconques des lignes données sont des génératrices; et j'ajoute que six lignes quelconques, chacune desquelles passe par deux rayons correspondants dans un couple de faisceaux, seront en involution entre elles.

On peut donner le nom \emph{d'axes conjugués} à chaque paire de lignes dont toutes les transversales sont en involution avec un système donné de cinq droites. Ces systèmes d'axes possèdent entre eux des propriétés remarquables dont, pour le moment, je veux seulement indiquer la suivante: \emph{On peut toujours mener un hyperboloïde par deux paires quelconques d'axes conjugués.}

Voici les propriétés métriques les plus frappantes des couples de faisceaux homographiques dont il est question. Les deux droites perpendiculaires à la ligne des centres dans les deux plans de l'homographie seront des rayons correspondants; en conséquence, si l'on fait tourner l'un des faisceaux autour de la ligne des centres jusqu'à ce qu'il se trouve dans le même plan avec l'autre faisceau, les rayons correspondants s'entrecouperont dans une ligne droite perpendiculaire à la ligne des centres, et je trouve que le point où cette perpendiculaire coupe la ligne des centres sera le \emph{pôle} du plan qui, passant par cette ligne, divise en deux parties égales l'angle dièdre formé par les deux plans homographiques. Nommons ce point le \emph{pivot} de la ligne des centres: j'aurai tout à l'heure l'occasion d'y revenir.

Considérons l'ensemble de tous les axes conjugués, c'est-à-dire de toutes les paires de rayons correspondants de tous les couples de faisceaux appartenant à un système donné de cinq lignes, je dis qu'on peut appliquer dans les directions de ces deux axes deux forces dont le rapport de grandeur sera absolument constant pour le système donné, de façon qu'elles seront statiquement équivalentes à deux forces de grandeurs convenablement choisies dans les directions de deux autres axes conjugués quelconques. En considérant une ligne quelconque coupant ces deux axes comme la ligne des centres d'un couple homographique contenant ces deux axes pour rayons correspondants, les deux forces qui doivent agir dans leur direction pour balancer les deux forces fixes auront des \emph{moments} égaux par rapport an\Sic{227} \emph{pivot} de cette ligne. Par conséquent, si l'on connaît le pivot d'une seule ligne de centres qui rencontre deux axes conjugués fixes porteurs des lignes en involution avec un système de cinq lignes données, on peut construire tous les couples de \NFolio{S2}{239}faisceaux homographiques dont les lignes et\Sic{228} centres rencontrent ces mêmes axes. Car non-seulement les plans d'homographie de chaque couple seront connus, mais le rapport anharmonique de ses deux faisceaux le sera de même, et cela parce que la position des pivots devient déterminée. On peut ajouter que, puisque tous les pivots appartenant aux mêmes axes conjugués doivent être très-éloignés\Sic{229} de ces deux axes par des distances perpendiculaires qui sont dans un rapport constant entre elles, le lieu géométrique qui les contient tous sera une surface du second degré et évidemment un hyperboloïde.

Puisque tous les axes conjugués appartenant à un système de cinq droites données peuvent être considérés comme les directions de deux forces qui équivalent statiquement à deux forces données en grandeur et en position, on voit par ce qui a été dit plus haut que l'ensemble infini de toutes les paires de forces équivalentes entre elles possède cette propriété remarquable, déjà donnée par M. Mœbius (\emph{Journal de Crelle}, t. \textsc{x}. p. 317), que les transversales tirées du même point quelconque dans l'espace de manière à rencontrer les directions des forces dans chaque paire, seront situées dans le même plan, qu'on peut nommer le plan polaire au point donné. C'est une polarité réciproque tout aussi nettement définie que la polarité plus ordinaire qui se rattache à une surface donnée du second degré. On voit que la polarité dont il est ici question peut être considérée comme se rattachant à deux paires de lignes droites qui sont les génératrices du même hyperboloïde.

Dans une communication subséquente, j'ajouterai brièvement les caractères algébriques de tous les cas d'involution, et je ferai connaître un déterminant (composé de déterminants obtenus par la combinaison des coefficients des équations de six ou d'un moindre nombre de lignes droites, mises sous leurs formes les plus générales) au moyen duquel on peut s'assurer si ces droites sont en involution ou non, et, de plus, distinguer entre les diverses espèces d'involution, et même reconnaître d'autres dispositions singulières de ces lignes qui constituent une espèce d'involution imparfaite. Toute cette théorie découle, selon ma méthode de la traiter, des notions les plus élémentaires de la statique des corps rigides.

\UnitStart{40}{PAPER 40}{40. Note sur l'involution de six lignes dans l'Espace}
\NFolio{S2}{240}\PaperTitle{Note sur l'involution de six lignes dans l'Espace}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lii}. (1861), pp. 815--817.}
\textsc{Désignons} six droites par les chiffres 1, 2, 3, 4, 5, 6. Prenons les équations de chacune de ces lignes sous la forme la plus générale (en nous servant de coordonnées tétraédrales). Ainsi, soit la ligne \(i\) définie par les équations
\[a_ix+b_iy+c_iz+d_iu=0,\quad\alpha_ix+\beta_iy+\gamma_iz+\delta_iu=0;\]
et de même la ligne \(j\) par les équations
\[a_jx+b_jy+c_jz+d_ju=0,\quad\alpha_jx+\beta_jy+\gamma_jz+\delta_ju=0,\]
et sous-entendons par \(i,j\) le déterminant
\[\begin{vmatrix}a_i,&b_i,&c_i,&d_i\\ \alpha_i,&\beta_i,&\gamma_i,&\delta_i\\ a_j,&b_j,&c_j,&d_j\\ \alpha_j,&\beta_j,&\gamma_j,&\delta_j\end{vmatrix}.\]
Cela étant fait, formons le déterminant (que je nommerai \(\Delta_6\)):
\[\begin{vmatrix}&1,2&1,3&1,4&1,5&1,6\\ 2,1&&2,3&2,4&2,5&2,6\\ 3,1&3,2&&3,4&3,5&3,6\\ 4,1&4,2&4,3&&4,5&4,6\\ 5,1&5,2&5,3&5,4&&5,6\\ 6,1&6,2&6,3&6,4&6,5&\end{vmatrix}.\]
Si les six droites 1, 2, 3, 4, 5, 6 sont en involution, on aura
\[\Delta_6=0;\]
et réciproquement si \(\Delta_6=0\), les six lignes seront en involution.

En nous bornant aux cinq chiffres 1, 2, 3, 4, 5, on peut former un déterminant analogue à \(\Delta_6\) (disons \(\Delta_5\)) qui ne contiendra que cinq lignes et cinq colonnes, et qui sera un déterminant mineur du premier ordre du grand déterminant \(\Delta_6\). De même pour \(\Delta_4\), etc.

\NFolio{S2}{241}Si \(\Delta_6=0\) et \(\Delta_5=0\) (sans que \emph{tous} les déterminants mineurs du premier ordre de \(\Delta_6\) soient zéro), les cinq lignes 1, 2, 3, 4, 5 formeront un système en involution entre elles. Si tous les déterminants mineurs du premier ordre sont zéro (ce qui ne suppose qu'une seule condition de plus, c'est-à-dire trois conditions en tout), les six lignes de 1 à 6 seront toutes rencontrées par la même droite.

Si \(\Delta_6=0\), \(\Delta_5=0\), \(\Delta_4=0\), alors en général les quatre lignes de 1 à 4 seront en involution entre elles; je n'insisterai pas ici sur les cas possibles d'exception; j'ajouterai seulement que si \(\Delta_5=0\) sans autre condition, les cinq lignes de 1 à 5 seront toutes rencontrées par la même droite. Si \(\Delta_4=0\), sans autre condition, les quatre lignes de 1 à 4 n'admettront qu'\emph{une seule transversale} qui les rencontre toutes quatre, au lieu des deux qui existent ordinairement pour quatre droites dans l'espace. C'est M. Cayley qui le premier a fait cette dernière remarque. De plus il a trouvé indépendamment un déterminant qui est égal à la racine carrée de \(\Delta_6\) et qui conséquemment sert tout aussi bien que \(\Delta_6\) pour définir l'involution.

L'espace me manque pour produire ici cet autre déterminant, mais je dois ajouter que c'est d'une grande utilité dans l'étude analytique de la théorie d'involution.

Je prie qu'il me soit permis de profiter de cette occasion pour rectifier une erreur qui s'est glissée dans l'énoncé d'un théorème donné dans les \emph{Comptes rendus} (26\Sic{230} janvier 1861). Dans le second paragraphe de la Note, au lieu de “pour numérateurs le cycle toujours répété\ldots par rapport à \(r\),” lisez “pour numérateurs le cycle toujours répété des nombres entiers congrus à \(\frac{1}{p}\), \(\frac{2}{p}\), \(\frac{3}{p}\), \(\ldots\), \(\frac{r}{p}\) et compris parmi les nombres 1, 2, 3, \(\ldots\), \(r\).” Et plus bas au lieu de “mais à cause\ldots{} \(10k+2\)” lisez: “mais, à cause de \(7\times 3\equiv 1\) (mod 5),
\[\equiv\frac{3}{p-1}+\frac{1}{p-2}+\frac{4}{p-3}+\frac{2}{p-4}+\frac{5}{p-5}+\ldots\]
quand \(p\) est de la forme \(10k+7\).”

\UnitStart{41}{PAPER 41}{41. Note sur les 27 droites d'une surface du 3e degré}
\NFolio{S2}{242}\PaperTitle{Note sur les 27 droites d'une surface du \(3^{\text{e}}\) degré}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lii}. (1861), pp. 977--980.}
\textsc{Mes} recherches sur l'involution d'axes de rotation m'a\Sic{231} forcément conduit à étudier les propriétés géométriques des 27 lignes droites qui sont situées sur chaque surface générale du \(3^{\text{e}}\) degré, et j'ai trouvé un théorème pour représenter ces lignes d'une manière à ôter toute difficulté en approfondissant leurs rapports mutuels. En se servant de ce théorème que je lui ai communiqué, M. Cayley est parvenu avant moi à donner une construction géométrique de ces 27 lignes; mais sa construction exige la connaissance de 8 droites données, c'est-à-dire d'une ligne droite prise comme base, coupée par 3 paires de droites qui se croisent (et dont les traces sur la base forment un système de 6 points en \emph{involution}), et coupée aussi par une \(7^{\text{e}}\) droite. C'est une conséquence de la théorie connue de ces 27 lignes (comme l'a bien montré mon ami distingué), qu'une surface du \(3^{\text{e}}\) degré peut être construite, qui contiendra ces 8 droites (la base et les 7 autres lignes qui la coupent).

En me prévalant d'une autre façon de mon théorème, je suis parvenu à donner une construction d'une nature semblable, mais plus symétrique et plus simple que celle de M. Cayley, au moins dans des données qui pour moi sont une ligne droite coupée par 5 autres droites sans autre condition.

C'est le système de droites qui s'offre tout naturellement dans la théorie de mécanique dont je m'occupais et dont je me fus proposé de prime abord de me servir pour résoudre la question au temps même que j'ai reçu de la part de M. Cayley la solution avec le nouveau système de données dont j'ai parlé plus haut. Voici une première observation qui sera utile dans la suite. En prenant 5 lignes droites tout à fait arbitraires, disons \(a\), \(b\), \(c\), \(d\), \(e\), en les joignant quatre à quatre, on peut construire 5 systèmes de paires de transversales; mais si les 5 données rencontrent la même droite, disons \(x\), il est évident que ces 5 paires se réduiront à cette droite et 5 autres transversales; or il est facile de démontrer que ces 5 dernières seront toutes rencontrées elles-mêmes par une autre droite, disons \(\xi\); elles peuvent être convenablement nommées \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\epsilon\); où \(\alpha\) est la seconde transversale à \(b\), \(c\), \(d\), \(e\); \(\beta\) à \(a\), \(c\), \(d\), \(e\), etc.

\NFolio{S2}{243}Je fais une seconde observation très-importante, voir\Sic{232} que 6 droites dont 5 sont coupées par la \(6^{\text{e}}\), sont situées sur la même surface du \(3^{\text{e}}\) degré, et réciproquement tout système de 5 droites sur une surface du \(3^{\text{e}}\) degré qui ne se coupent pas entre elles sont coupées par la même droit\Sic{233}. Je dois ajouter que si 5 droites sont toutes coupées par les mêmes 2 lignes droites, on peut faire passer un nombre infini de surfaces du \(3^{\text{e}}\) degré par ces 7 lignes, parmi lesquelles se trouveront comprises 2 surfaces réglées, et le théorème réciproque aura aussi lieu.

Écrivons les 12 lignes
\[\begin{matrix}&&x&&\\ a,&b,&c,&d,&e\\ \alpha,&\beta,&\gamma,&\delta,&\epsilon\\ &&\xi&&\end{matrix}\]
où on suppose que \(a\), \(b\), \(c\), \(d\), \(e\) sont rencontrées par \(x\), mais non par aucune autre droite, et que \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\epsilon\) sont les 5 transversales à \(a\), \(b\), \(c\), \(d\), \(e\) prises quatre à quatre, et \(\xi\) la transversale commune à \(\alpha\beta\gamma\delta\epsilon\).

Formons encore le système \(ABCDE\), où \(A\) est la transversale à \(xa\alpha\xi\), \(B\) à \(xb\beta\xi\), \(C\) à \(xc\gamma\xi\), \(D\) à \(xd\delta\xi\), \(E\) à \(xe\epsilon\xi\); c'est-à-dire \(A\) est l'intersection des plans qui passent respectivement par \(xa\), \(\xi\alpha\) et de même pour \(B\), \(C\), \(D\), \(E\).

Finalement menons les 10 transversales désignées par la combinaison des symboles des 4 lignes qu'elles rencontrent respectivement, c'est-à-dire \(a\alpha b\beta\), \(a\alpha c\gamma\), \(a\alpha d\delta\), \(a\alpha e\epsilon\), \(b\beta c\gamma\), \(b\beta d\delta\), \(b\beta e\epsilon\), \(c\gamma d\delta\), \(c\gamma e\epsilon\), \(d\delta e\epsilon\). Il est bon de remarquer que les deux droites \(a\), \(\beta\) se croisent, comme aussi \(b\), \(\alpha\), et que \(a\alpha b\beta\) signifie l'intersection des deux plans de \(a\beta\), \(b\alpha\). Une remarque semblable a lieu pour les autres droites de cette série de 10. On voit qu'on a obtenu
\[1+5+5+1+5+10=27\text{ droites}.\]
Il est facile de démontrer géométriquement que toutes ces droites sont situées sur la même surface du \(3^{\text{e}}\) degré, et que cette surface ne contiendra pas aucune autre ligne droite sur elle. Je dois ajouter, pour rendre plus complète l'image de ce système de 27 droites, que les 10 dernières couperont chacune 6 autres au-dessus des 4 exprimées par la notation quaternaire même, c'est-à-dire \(a\alpha b\beta\) ne rencontrera pas seulement \(a\), \(\alpha\), \(b\), \(\beta\), mais aussi \(C\), \(D\), \(E\) et \(c\gamma d\delta\), \(c\gamma e\epsilon\), \(d\delta e\epsilon\) et ainsi pour les autres, de sorte qu'on trouvera facilement que chaque droite des 27 sera rencontrée par 10 autres, chaque combinaison de 3 qui ne se rencontrent pas par 3 autres qui ne se rencontrent pas, chaque combinaison de 4 qui ne se rencontrent pas par 2 autres sur la surface, etc.; conformément aux beaux résultats de MM. Salmon et Cayley, déjà, il y a longtemps, donnés dans le \emph{Cambridge and Dublin Mathematical Journal}.

On peut résumer en peu de mots la construction précédente.

\NFolio{S2}{244}5 droites rencontrées par une \(6^{\text{e}}\) étant données, on construit 5 autres rencontrées par une nouvelle \(6^{\text{e}}\), telles que chaque droite d'un des groupes de 5 rencontre 4 de l'autre groupe. Les 12 droites ainsi liées s'entrecoupent (par construction) en \(2\times 5+5\times 4\), c'est-à-dire en 30 points, et conséquemment sont situées deux à deux en 30 plans dont chacun joint\Sic{234} d'un rapport de réciprocité avec quelque autre. Les intersections de ces paires des plans réciproques donnent naissance à 15 nouvelles droites, lesquelles, combinées avec les 12 déjà nommées, constituent un système (le plus général qui peut exister) de 27 droites \emph{réelles} appartenant à une surface du \(3^{\text{e}}\) degré. Il va sans dire qu'il existe des surfaces de ce degré pour lesquelles les 27 droites ne sont pas toutes \emph{réelles}.

Je me propose de faire construire en fil de fer ou d'archal un système de 27 droites par la méthode donnée en haut, et d'en faire des copies stéréographiques, de sorte qu'on pourra éprouver le plaisir inattendu de voir avec les yeux du corps toutes les droites (le squelette pour ainsi dire) d'une surface du \(3^{\text{e}}\) degré avec leurs 135 points d'intersection, les 45 triangles les hexagones situés sur le même hyperboloïde et des autres non pas ainsi situés, et les autres merveilles de cette involution si compliquée, mais en même temps si symétrique.

Je prie qu'il me soit permis de profiter de cette occasion pour rectifier une erreur dans ma communication donnée dans les \emph{Comptes rendus} (15 avril 1861): Dans le \(4^{\text{e}}\) paragraphe les mots “les deux droites perpendiculaires \ldots correspondants; en conséquence” doivent être rayés. Plus bas dans le même paragraphe les mots “perpendiculaire à la ligne des centres” doivent être rayés, et dans la ligne suivante pour “perpendiculaire” on doit lire “droite.”

La belle observation de M. Chasles dans le même numéro des \emph{Comptes rendus}, sur une méthode de trouver un système de 6 droites en involution au moyen des perpendiculaires aux trajectoires de 6 points dans le déplacement infiniment petit d'un corps rigide, se trouve confirmée par une application assez simple de la méthode des vélocités virtuelles.

Car en donnant à un corps rigide sollicité par 6 forces agissant suivant des lignes droites données 6 déplacements arbitraires, on obtiendra 6 équations indépendantes et homogènes auxquelles les valeurs des 6 forces doivent satisfaire pour qu'elles fassent équilibre entre elles; ce qui en général ne sera pas possible; mais en supposant qu'un des déplacements peut être effectué d'une telle manière, que toutes les vélocités virtuelles des 6 points d'application seront nulles, une des six équations disparaîtra, c'est-à-dire deviendra une identité, et le système de cinq équations linéaires qui restent admettra une solution.”\Sic{235}

\UnitStart{42}{PAPER 42}{42. Généralisation d'un Théorème de M. Cauchy}
\NFolio{S2}{245}\PaperTitle{Généralisation d'un Théorème de M. Cauchy}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{liii}. (1861), pp. 644, 645.}
\textsc{Dans} son Mémoire sur les \emph{arrangements}, 1844, M. Cauchy a établi le théorème suivant:

Soit \(n\) un nombre entier donné,
\[\alpha a+\beta b+\gamma c+\ldots+\lambda l=n;\]
en supposant \(a\), \(b\), \(c\), \(\ldots\), \(l\) des nombres entiers et inégaux, \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\), \(\lambda\) des nombres entiers, et en faisant varier de toutes les manières possibles les valeurs du système \(a\), \(b\), \(c\), \(\ldots\), \(l\), on aura
\[\Sigma\frac{1}{\pi\alpha.\pi\beta\ldots\pi\lambda a^\alpha b^\beta\ldots l^\lambda}=1,\]
où \(\pi x\) signifie le produit \(1.2.3\ldots x\).

Je vais démontrer qu'on peut exprimer d'une manière très-simple la valeur générale de \(\Sigma\frac{\omega^{\alpha+\beta+\ldots+\lambda}}{\pi\alpha.\pi\beta\ldots\pi\lambda a^\alpha b^\beta\ldots l^\lambda}\) pour une valeur quelconque d'une constante \(\omega\).

En effet, il est très-facile de voir qu'en posant l'équation en nombres positifs et entiers
\[x_1+x_2+x_3+\ldots+x_r=n,\]
et en attribuant à \(x_1\), \(x_2\), \(\ldots\), \(x_r\) toutes les valeurs possibles qui satisfont à cette équation (en regardant comme distinctes les solutions qui différent\Sic{236} dans les valeurs de \(x\), quoique contenant le même système de valeurs), on peut représenter la série (nommée fonction de \(n\) et \(\omega\)) sous la forme
\[\sum_{r=\infty}^{r=1}\Sigma\frac{1}{x_1x_2\ldots x_r}\frac{\omega^r}{\pi(r)},\]
c'est-à-dire
\[\sum_{r=\infty}^{r=1}F(r,n)\frac{\omega^r}{\pi(r)}.\] \NFolio{S2}{246}Or on voit immédiatement que \(F(r,n)\) n'est autre chose que le coefficient de \(t^n\) dans le développement de la fonction génératrice \(\left(t+\frac{t^2}{2}+\frac{t^3}{3}+\ldots\right)^r\), c'est-à-dire dans le développement de \([\log(1-t)^{-1}]^r\). Donc évidemment la série totale sera le coefficient de \(t^n\) dans le développement de \(e^{\omega\log[(1-t)^{-1}]}\), c'est-à-dire de \(t^n\) dans \(\left(\frac{1}{1-t}\right)^\omega\).

En prenant \(\omega=1\), on voit que la valeur est toujours l'unité pour toute valeur de \(n\), ce qui est le théorème de Cauchy. En prenant \(\omega=-i\), \(i\) étant un nombre entier quelconque plus petit que \(n\), on trouve la valeur zéro. Pour le cas de \(\omega=-1\), cette remarque avait déjà été faite par M. Cayley, dans le \emph{Philosophical Magazine} (mars 1861). En prenant \(\omega=\frac{1}{2}\), on trouve pour la valeur de la série \(\frac{1.3.5\ldots 2n-1}{2.4.6\ldots 2n}\), ce qui peut se déduire aussi par la méthode des arrangements, en se servant du théorème que le nombre des \emph{substitutions} de \(2n\) lettres qui peuvent être représentées par des égales\Sic{237} d'un rang exclusivement pair est \([1.3.5\ldots(2n-1)]^2\), théorème que je crois être nouveau, mais qui est intimement lié au théorème célèbre de M. Cayley sur la valeur des déterminants dits \emph{gauches}.

Voici une dernière observation que je fais sur le théorème général. On remarquera que l'exposant de \(\omega^{\alpha+\beta+\ldots+\lambda}\) est le nombre des parties dans la partition de \(n\), représentée par \(\alpha\) répétitions de \(a\), \(\beta\) de \(b\), \(\ldots\), \(\lambda\) de \(l\): je nommerai donc \(\alpha+\beta+\gamma+\ldots+\lambda\) \emph{l'indice} de cette partition, et je dis qu'étant donné le \emph{nombre} de ces indices, disons \(\nu\)\Sic{238} (nombre qu'on peut trouver pour une valeur quelconque de \(n\) par le théorème très-bien connu d'Euler sur les partitions indéfinies), on peut faire dépendre les valeurs de ces \(\nu\)\Sic{239} indices de la solution d'un système de \(2\mu\) équations algébriques à \(2\mu\) inconnues. Car pour une valeur quelconque de \(\omega\) on connaîtra par le théorème du texte la valeur de \(\frac{\omega^{i_1}}{q_1}+\frac{\omega^{i_2}}{q_2}+\ldots+\frac{\omega^{i_\mu}}{q_\mu}\), où \(i_1\), \(i_2\), \(\ldots\), \(i_\mu\) seront les indices cherchés, et \(q_1\), \(q_2\), \(\ldots\), \(q_\mu\) des quantités inconnues, mais indépendantes de \(\omega\). En substituant pour \(\omega\) successivement \(\omega\), \(\omega^2\), \(\omega^3\), \(\ldots\), \(\omega^{2\mu}\) et en écrivant \(\omega^{i_r}=I_r\), on aura \(2\mu\) équations de la forme
\[\frac{I_1^k}{q_1}+\frac{I_2^k}{q_2}+\ldots+\frac{I_\mu^k}{q_\mu}=C,\]
\(k\) prenant toutes les valeurs de 1 jusqu'à \(2\mu\). On peut donc former une équation dont dépendra la valeur de chacune des quantités \(I_1\), \(I_2\), \(\ldots\), \(I_\mu\), et conséquemment de leurs logarithmes \(i_1\), \(i_2\), \(\ldots\), \(i_\mu\), les \(\mu\) indices de la partition indéfinie de \(n\).

\UnitStart{43}{PAPER 43}{43. Addition à la Note intitulée: “Généralisation d'un Théorème de M. Cauchy,” et insérée dans le “Compte Rendu” de la séance du 7 octobre dernier}
\NFolio{S2}{247}\PaperTitle{Addition à la Note intitulée: “Généralisation d'un Théorème de M. Cauchy,” et insérée dans le “Compte Rendu” de la séance du 7 octobre dernier}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{liii}. (1861), pp. 722--725.}
\textsc{En} suivant la même marche que dans la Note dont il s'agit, on parvient très-facilement à résoudre une question un peu plus compliquée de la théorie des \emph{arrangements}, savoir: \emph{Trouver le nombre de substitutions de \(n\) lettres qu'on peut représenter par le moyen d'un nombre donné \(r\) de substitutions cycliques d'ordres impairs.}

Pour que ce nombre ne soit pas zéro, il faut que \(n-r\) soit un nombre pair \(2i\); alors le nombre demandé sera la somme suivante,
\[\Sigma[(\nu_1^2+\nu_1)(\nu_2^2+\nu_2)\ldots(\nu_e^2+\nu_e)\ldots(\nu_i^2+\nu_i)],\]
où le signe \(\Sigma\) se rapporte à tous les systèmes possibles de nombres entiers \(\nu_1\), \(\nu_2\), \(\ldots\), \(\nu_e\), \(\ldots\), \(\nu_i\) qui satisfont aux inégalités
\[\nu_e>\nu_{e-1}+1,\quad\nu_e<n-1.\]

Désignons par \([n,r]\) le nombre des substitutions exprimé par la somme précédente, et par \((n,r)\) le nombre correspondant pour le cas où les \(r\) substitutions cycliques sont chacune indifféremment d'ordre pair ou d'ordre impair. On a déjà trouvé que \((n,r)\) est la somme des produits de \(n-r\) quelconques des nombres 1, 2, 3, \(\ldots\), \((n-1)\), et l'on voit à présent que \([n,r]\) n'est autre chose que la somme des produits de \(\frac{n-r}{2}\) facteurs dont chacun est le produit d'un terme de la même suite de nombres par le terme suivant. Et de même que \((n,r)\) satisfait à l'équation fonctionnelle
\[\frac{(n+1,r+1)-(n,r)}{n}=(n-1,r),\] \NFolio{S2}{248}la fonction \([n,r]\) satisfait à l'équation analogue
\[\frac{[n+2,r+2]-[n,r]}{n}=(n+1)[n-2,r]+(n-1)[n-3,r-1],\]
comme il est facile de s'en assurer.

On peut ajouter que \((n,r)\) (pour \(n-r\) positif) et \([n,r]\) \(\left(\text{pour }\frac{n-r}{2}\text{ positif}\right)\) sont tous deux divisibles par \(n\) quand \(n\) est un nombre premier. Ce théorème est bien connu en ce qui concerne \((n,r)\), mais il me paraît nouveau à l'égard de \([n,r]\). Au reste, on peut appliquer aux deux cas la même démonstration fondée sur ce que le nombre de produits de cycles correspondant à chaque partition de \(n\) est évidemment un multiple de \(n\).

Voici un exemple du théorème énoncé au commencement de cette Note: Le nombre des substitutions de 6 lettres qu'on peut représenter par le produit de deux cycles d'ordres impairs sera, d'après notre formule générale,
\[2\times 12+2\times 20+6\times 20=184,\]
ce que l'on peut vérifier bien facilement en remarquant que ce nombre doit être
\[6\times 24+10\times 4=184.\]

On démontre encore très-facilement que le nombre total des substitutions de \(n\) lettres représentées par le produit de substitutions cycliques d'ordres impairs est
\[[1.3.5\ldots(n-1)]^2\]
quand \(n\) est pair (c'est le même nombre que nous avons déjà obtenu pour les substitutions cycliques d'ordre pair), et
\[n[1.3.5\ldots(n-2)]^2\]
quand \(n\) est impair.

On peut donner une extension très-considérable aux théorèmes énoncés précédemment, en considérant le nombre des substitutions de \(n\) lettres formées avec les produits de \(r\) substitutions cycliques où l'ordre de chaque cycle est congru à un nombre \(\rho\) par rapport à un module donné \(\mu\).

La solution dépend toujours des combinaisons des nombres de la série 1, 2, 3, \(\ldots\), \((n-1)\). Je me bornerai ici au cas de \(\rho=1\) qui est le plus simple, en exceptant celui de \(\rho=0\), dont la solution est évidente. Dans le cas de \(\rho=1\), le nombre cherché est exprimé par la somme
\[\Sigma\frac{\Pi(\nu_1+\mu-1)\Pi(\nu_2+\mu-1)\ldots\Pi(\nu_i+\mu-1)}{\Pi(\nu_1-1)\Pi(\nu_2-1)\ldots\Pi(\nu_i-1)},\] \NFolio{S2}{249}où l'on fait \(i=\frac{n-r}{\mu}\) et où les nombres \(\nu\) sont assujettis aux conditions
\[\nu_e>\nu_{e-1}+\mu-1,\quad\nu_e<n-1\Sic{240},\]
et, en conséquence, on peut énoncer le théorème suivant:

Si \(n\) est un nombre premier, \(r\) et \(\mu\) deux nombres quelconques donnés, la somme des produits de \(r\) groupes de \(\mu\) termes consécutifs de la série \(1.2.3\ldots(n-1)\) (en supposant que chaque groupe contient des nombres distincts de ceux qui sont contenus dans chacun des autres groupes) sera divisible par \(n\), pourvu que \(\mu r\) soit inférieur à \(n\Sic{241}\).

Dans le cas de \(\mu=1\), on retombe sur le théorème si connu, associé au théorème de Wilson.

Comme exemple du nouveau théorème, prenons \(n=11\), \(\mu=3\), \(r=3\). On doit trouver et l'on trouvera effectivement que la somme
\[\begin{aligned}&1.2.3.4.5.6.7.8.9\\ +&1.2.3.4.5.6.8.9.10\\ +&1.2.3.5.6.7.8.9.10\\ +&2.3.4.5.6.7.8.9.10\end{aligned}\]
est divisible par 11. En effet cette somme est le nombre de substitutions de 11 lettres formées par les produits de deux substitutions cycliques assujetties à ne contenir que 1, 4, 7 ou 10 lettres. Les quatre produits qui figurent dans cette somme font partie des cinquante-cinq produits qu'on devrait prendre dans le cas correspondant du théorème ordinaire associé à celui de Wilson.

\UnitStart{44}{PAPER 44}{44. Démonstration directe du Théorème de Lagrange, sur les valeurs numériques minima d'une fonction linéaire à coefficients entiers d'une quantité irrationnelle}
\NFolio{S2}{250}\PaperTitle{Démonstration directe du Théorème de Lagrange, sur les valeurs numériques minima d'une fonction linéaire à coefficients entiers d'une quantité irrationnelle}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{liii}. (1861), pp. 1267--1272.}
\textsc{Après} Euler, je me servirai du symbole \((a,\penalty300 b,\penalty300 c,\penalty300 \ldots,\penalty300 l)\) pour représenter le dénominateur de la fraction convergente dont \(a\), \(b\), \(c\), \(\ldots\), \(l\) sont les quotients partiels, de sorte que \((b,\penalty300 c,\penalty300 \ldots,\penalty300 l)\) représentera le numérateur de la même fraction. Soit \(\nu\) une quantité quelconque incommensurable à l'unité,
\[\frac{(b,\ldots,h,k)}{(a,b,\ldots,h,k)},\quad\frac{(b,\ldots,h,k,l)}{(a,b,\ldots,h,k,l)},\]
deux réduites consécutives de \(\nu\). Comme à l'ordinaire, je nommerai ces convergentes \(\frac{p}{q}\), \(\frac{p'}{q'}\); on aura
\[\nu=\frac{[b,\ldots,h,(k+\theta)]}{[a,b,\ldots,h,(k+\theta)]}=\frac{N}{D},\text{ où }\theta<\frac{1}{l};\]
on en conclut
\[\begin{aligned}p-\nu q&=\frac{(b,\ldots,h,k)(a,b,\ldots,h,k+\theta)-(a,b,\ldots,h,k+\theta)(b,\ldots,h)}{D}\Sic{242}\\ &=\theta\frac{(b,\ldots,h,k)(a,b,\ldots,h)-(a,b,\ldots,h,k)(b,\ldots,h)}{D}\\ &=(-1)^i\frac{\theta}{D},\end{aligned}\]
\(i\) désignant le nombre des quantités \(a\), \(b\), \(\ldots\), \(h\).

Faisons
\[p-\nu q=\Delta,\]
on aura
\[D\Delta=(-1)^i\theta.\tag{1}\]

\NFolio{S2}{251}Prenons
\[(p-\lambda)-\nu(q-\mu)=\Delta',\]
\(\lambda\) et \(\mu\) étant des nombres entiers quelconques, tels que \(\Delta'^2<\Delta^2\), avec exclusion du cas où \(p-\lambda=0\), \(q-\mu=0\); alors
\[\Delta'=\Delta+\frac{\mu(b,\ldots,h,k+\theta)-\lambda(a,b,\ldots,h,k+\theta)}{D}=[(-1)^i\theta+A\theta+B]\div D\]
où
\[\left.\begin{aligned}A&=(b,\ldots,h)\mu-(a,b,\ldots,h)\lambda,\\ B&=(b,\ldots,h,k)\mu-(a,b,\ldots,h,k)\lambda.\end{aligned}\right\}\tag{2}\]

Donc, pour que \(\Delta'^2\) soit moindre que \(\Delta^2\), \(A\) et \(B\) doivent être de signes contraires, à moins que \(A\) ou \(B\) soit zéro.

Si \(A=0\),
\[\begin{gathered}\lambda=r(b,\ldots,h),\quad\mu=r(a,b,\ldots,h),\\ B=r[(a,b,\ldots,h)(b,\ldots,h,k)-(b,\ldots,h)(a,b,\ldots,h,k)]=(-1)^ir,\end{gathered}\]
et
\[D\Delta'=(-)^i(\theta+r),\]
ce qui serait contraire à l'hypothèse.

De même si \(B=0\),
\[\lambda=r(b,\ldots,h,k),\quad\mu=r(a,b,\ldots,h,k),\]
et \(D\Delta'\) devient
\[(-)^i\theta(1-r),\]
de sorte que \(\Delta'^2\) ne peut pas être au-dessous de \(\Delta^2\), à moins que \(r=1\), ce qui donnerait
\[p-\lambda=0,\quad q-\mu=0,\]
cas dont on a fait exclusion.

Donc, puisque \(A\) et \(B\) doivent avoir des signes contraires, \(\frac{\lambda}{\mu}\) sera intermédiaire entre \(\frac{(b,\ldots,h,k)}{(a,b,\ldots,h,k)}\) et \(\frac{(b,\ldots,h)}{(a,b,\ldots,h)}\), c'est-à-dire \(\frac{(b,\ldots,h,\infty)}{(a,b,\ldots,h,\infty)}\), et conséquemment, comme il est très-facile de le voir, \(\frac{\lambda}{\mu}\) sera de la forme
\[\frac{\left(b,\ldots,h,\frac{\rho}{\sigma}\right)}{\left(a,b,\ldots,h,\frac{\rho}{\sigma}\right)}.\]
Or on peut supposer \(\frac{\rho}{\sigma}\) ou un nombre entier ou une fraction irréductible plus grande que \(k\); de plus, comme il est facile de démontrer que \(\sigma.\left(b,\penalty300 \ldots,\penalty300 h,\penalty300 \frac{\rho}{\sigma}\right)\), \(\sigma.\left(a,\penalty300 b,\penalty300 \ldots,\penalty300 h,\penalty300 \frac{\rho}{\sigma}\right)\) seront premiers entre eux, on aura nécessairement
\[\lambda=r(b,\ldots,g,h)+s(b,\ldots,g),\quad\mu=r(a,b,\ldots,g,h)+s(a,b,\ldots,g),\]
avec la condition \(r>ks\).

\NFolio{S2}{252}Donc, en substituant ces valeurs en (2), \(D\Delta'\) devient égal à
\[\begin{gathered}(-)^i\theta+rP+sQ,\\ \begin{aligned}P&=(b,\ldots,h,k)(a,b,\ldots,h)-(a,b,\ldots,h,k)(b,\ldots,h)=(-1)^i,\\ Q&=\theta[(b,\ldots,g,h)(a,b,\ldots,g)-(a,b,\ldots,h)(b,\ldots,g)]\\ &\quad+(b,\ldots,g,h,k)(a,b,\ldots,g)-(a,b,\ldots,g,h,k)(b,\ldots,g)\\ &=-\theta(-1)^i+(-)^\omega k,\end{aligned}\end{gathered}\]
\(\omega\) étant le nombre des lettres \((a,\penalty300 b,\penalty300 \ldots,\penalty300 h,\penalty300 k)\), c'est-à-dire \(i+1\).

Donc
\[D\Delta'=(-1)^i(\theta-s\theta+r-sk).\tag{3}\]

Maintenant, imposons à volonté sur \(\lambda\) la limite \(\lambda<p+p'\), ou bien sur \(\mu\) la limite \(\mu<q+q'\); pour fixer les idées, disons \(\lambda<p+p'\):
\[\begin{aligned}p'&=(b,\ldots,h,k,l)=(kl+1)(b,\ldots,g,h)+l(b,\ldots,g),\\ p&=(b,\ldots,h,k)=k(b,\ldots,g,h)+(b,\ldots,g);\end{aligned}\]
donc
\[p'+p=(kl+k+1)(b,\ldots,g,h)+(l+1)(b,\ldots,g).\]
Mais
\[\lambda=r(b,\ldots,g,h)+s(b,\ldots,g).\]
Donc je dis que \(s\) ne peut pas excéder \(l\).

Car si
\[s\geqslant l+1,\]
\(r\), qui est au moins \(ks+1\), sera \(\geqslant kl+k+1\), et \(\lambda\) ne sera pas moindre que \(p'+p\), ce qui est contraire à l'hypothèse. Donc
\[s\theta\leqslant l\theta<1;\]
mais
\[r-sk>1\Sic{243},\]
donc
\[(-)^iD\Delta'>\theta,\]
c'est-à-dire
\[>(-)^iD\Delta,\]
et l'on peut, de la même manière, démontrer que, si \(\mu<q+q'\),
\[(-)^iD\Delta'>(-)^iD\Delta.\]
Donc il est évident que \((p-q\nu)^2\) sera moindre que \((x-y\nu)^2\) si \(x<p'\) ou si \(y<q'\). Toujours excluant le cas,\Sic{244} on a en même temps
\[x=0,\quad y=0.\]
Je nomme ce résultat la \emph{conclusion \(A\)}.

J'ajoute une \emph{observation} importante pour ce qui sort immédiatement de la forme de l'équation (2): c'est que \((D\Delta')^2\) sera plus grand que \((D\Delta)^2\) si \(\lambda=0\) pour toute valeur de \(\mu>0\), et de même si \(\mu=0\) pour toute valeur de \(\lambda>0\). Je nomme cette observation \emph{conclusion \(B\)}.

\NFolio{S2}{253}En vertu de ces deux conclusions, on peut démontrer très-facilement ce qui est le but du théorème\Sic{245} Lagrange donné dans les Additions de l'Algèbre d'Euler, c'est-à-dire que la condition \emph{nécessaire} et \emph{suffisante} que \(\frac{p}{q}\) soit une convergente de \(\nu\) sera que la valeur \((p-q\nu)\) sera toujours augmentée en diminuant ou \(p\) ou \(q\), ou tous les deux.

La nécessité de cette condition découle immédiatement et avec surabondance de la conclusion \(A\), qui affirme qu'un changement quelconque de \(p\) qui ne le rend pas égal à \(p'\), ou de \(q\) qui ne le rend pas égal à \(q'\), aura l'effet d'augmenter \(p-q\nu\).

Pour prouver que la condition est suffisante, il faut montrer que si \(a\) et \(b\) ne sont pas simultanément de la forme \(p\), \(q\), \(a-b\nu\) peut être diminué en diminuant ou \(a\) ou \(b\), ou tous les deux.

Si
\[\begin{aligned} &\frac{p_e}{q_e}\text{ est une convergente de }\nu\text{ du rang }e,\\ &\frac{p_i}{q_i}\text{ une autre convergente de }\nu\text{ du rang }i, \end{aligned}\]

\(1^{\circ}\). Si \(a=p_e\), \(b=q_i\), si \(i>e\), il découle de la conclusion \(B\), que \((p_e-q_e\nu)^2\) sera plus petit que \((p_e-q_i\nu)^2\), et de même si \(e>i\), \((p_i-q_i\nu)^2\) sera plus petit que \((p_e-q_i\nu)^2\), et conséquemment \(p_e-q_i\nu\) diminue en diminuant ou \(p_e\) ou \(q_i\).

\(2^{\circ}\). Si l'une au moins des suppositions faites en \(1^{\circ}\) n'a pas lieu, par exemple si \(a\) tombe entre \(p_e\) et \(p_{e+1}\), en vertu de la conclusion \(A\), \((p_e-b\nu)\) sera plus petit que \(a-b\nu\), et de même si \(b\) tombe entre \(q_i\) et \(q_{i+1}\), \((a-q_i\nu)\) sera plus petit que \(a-b\nu\).

Donc, à moins que \(a=p_e\), \(b=q_e\), \((a-b\nu)\) ne sera pas un minimum.

La conclusion \(A\), quoiqu'elle n'ait pas été formellement énoncée par M. Hermite, était contenue implicitement, je dois le dire, dans une belle démonstration du théorème de Lagrange fondée sur d'autres principes et que M. Hermite a bien voulu me communiquer il y a un an ou deux.

\UnitStart{54}{PAPER 54}{54. Addition à la démonstration du Théorème de Lagrange sur les minima d'une fonction linéaire à coefficients entiers d'une quantité irrationnelle, donnée dans la séance précédente}
\NFolio{S2}{305}\PaperTitle{Addition à la démonstration du Théorème de Lagrange sur les minima d'une fonction linéaire à coefficients entiers d'une quantité irrationnelle, donnée dans la séance précédente}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{liv}. (1862), pp. 53--55.}
\textsc{On} peut à juste titre élever quelque objection contre la forme donnée au théorème cité en tant que j'ai posé comme \emph{criterium} des réduites \(\frac{p}{q}\) de l'irrationnelle \(\nu\), la condition que la valeur de \(p - q\nu\) restera plus petite que toute valeur qui résulte de la diminution ou de \(p\), ou de \(q\), ou de \(p\) et \(q\) simultanément dans cette fonction, tandis que le \emph{criterium} de Lagrange ne considère que l'effet de la substitution simultanée des nombres inférieurs à \(p\) et à \(q\). On remédie à cet inconvénient et en même temps on simplifie la démonstration du théorème dont il est question en donnant un peu plus d'extension à la conclusion nommée A dans la Note précédente.

Dans l'équation (3), c'est-à-dire,
\[D\Delta' = (-1)^i (\theta - s\theta + r - ks),\]
si l'on pose
\[s = l + 1, \quad r = ks + 1 = kl + k + 1\]
(de sorte que \(p - \lambda\), \(q - \mu\) deviennent simultanément \(-p'\), \(-q'\)), on aura
\[s\theta = (1 + l) \theta \begin{aligned} &> 1 \\ &< 1 + \theta \end{aligned} \text{ et } \theta - s\theta + (r - ks) \begin{aligned} &< \theta \\ &> \theta\Sic{270} \end{aligned},\]
donc \(\Delta'^2 < \Delta^2\), c'est-à-dire que les minima \(p - q\nu\), \(p' - q'\nu\), etc., vont toujours en diminuant; mais si, \(s\) restant égale à \(l + 1\), \(r\) n'est pas prise égale à \(ks + 1\), \(\lambda\) et \(\mu\) tous les deux excéderont \(p + p'\), \(q + q'\) respectivement. Tel est donc l'effet des conditions caractéristiques du système \(p\), \(q\); pour qu'il soit possible que \(\Delta'^2\) soit moindre que \(\Delta^2\), \((p - \lambda)^2\) ne peut pas devenir \(p'^2\) sans qu'en même temps \((q - p\Sic{271})^2\) devienne \(q'^2\) et réciproquement.

\NFolio{S2}{306}Conséquemment à la place de ladite conclusion A, on peut substituer l'énoncé suivant, c'est-à-dire \(\frac{p}{q}\) \emph{étant une réduite quelconque de \(\nu\), \(p - q\nu\) s'augmentera en substituant pour \(p\) un nombre quelconque moindre que \(p'\) ou pour \(q\) un nombre moindre que \(q'\), pourvu qu'on ne substitue pas en même temps \(p'\) pour \(p\) et \(q'\) pour \(q\).}

Avec cet énoncé, on peut se passer tout à fait de la conclusion B. La preuve que la condition de Lagrange est nécessaire découle et avec surabondance de cet énoncé: cela saute aux yeux; et quant à la suffisance ou \emph{criterium}, on n'a qu'à remarquer que si \(\frac{a}{b}\) n'est pas une réduite de \(\nu\), on peut prendre
\[a > p_e, \quad a \Egt p_{e+1}\Sic{272}; \quad b > q_i, \quad b \Egt q_{i+1}\Sic{273},\]
et alors
\[p_e - q_e \nu \text{ et } p_i - q_i \nu,\]
seront tous les deux \(< a - b\nu\). De plus, on aura
\[p_e < a \text{ et } q_e < b,\]
ou bien
\[p_i < a \text{ et } q_i < b\FnM{fr268};\]\FnT{fr268}{On n'a pas besoin de dire que rien n'empêche que \(e\) ne soit égal à \(i\); mais dans ce cas, comme on ne peut pas avoir simultanément \(a = p_{e+1}\), \(b = q_{e+1}\), la conclusion du texte reste bonne.}
donc, dans tous les cas, \(a - b\nu\) diminuera quand on diminuera dans une manière convenable \(a\) et \(b\) simultanément: ce qui démontre la différence du \emph{criterium} dont il a été question.

\UnitStart{56}{PAPER 56}{56. Sur une classe nouvelle d'équations différentielles et d'équations aux différences finies d'une forme intégrable}
\NFolio{S2}{308}\PaperTitle{Sur une classe nouvelle d'équations différentielles et d'équations aux différences finies d'une forme intégrable}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{liv}. (1862), pp. 129--132.}
\textsc{Commençons} par le cas des différences finies. Représentons par \(\Delta_x\) le déterminant
\[\begin{vmatrix} u_x, & u_{x+1}, & u_{x+2} & \ldots & u_{x+i-1} \\ u_{x+1}, & u_{x+2}, & u_{x+3} & \ldots & u_{x+i} \\ u_{x+2}, & u_{x+3}, & u_{x+4} & \ldots & u_{x+i+1} \\ \hdotsfor{5} \\ \hdotsfor{5} \\ u_{x+i-1}, & u_{x+i}, & u_{x+i+1} & \ldots & u_{x+2i-2} \end{vmatrix},\]
et considérons l'équation
\[\Delta_x = C, \ldots, \tag{1}\]
ce qui au fond est aussi général que si nous écrivions \(\Delta_x = C\gamma^x\).

Je dis que l'équation (1) pourra être satisfaite par la même intégrale que celle qui satisfait à l'équation
\[u_x - p_1 u_{x+1} + p_2 u_{x+2} \ldots (-1)^{i-1} p_{i-1} u_{x+i-1} + (-1)^i u_{x+i} = 0, \tag{2}\]
\(p_1\), \(p_2\), \(\ldots\), \(p_{i-1}\), étant des constantes. Car si cette dernière équation a lieu, on peut dans la première ligne du déterminant substituer à
\[u_x, u_{x+1} \ldots u_{x+i-1}\]
les quantités
\[(-1)^{i-1} u_{x+i}, (-1)^{i-1} u_{x+i+1} \ldots (-1)^{i-1} u_{x+2i-1},\]
sans changer la \emph{valeur} de ce déterminant.

Donc on voit immédiatement que \(\Delta_x\) devient égal à \(\Delta_{x+1}\), c'est-à-dire \(\Delta_x\) sera constant; donc l'intégrale de \(\Delta_x = C\) sera
\[u_x = a_1 \alpha_1^x + a_2 \alpha_2^x + \ldots + a_i \alpha_i^x, \tag{3}\] \NFolio{S2}{309}avec la condition \(\alpha_1 \alpha_2 \ldots \alpha_i = 1\). Cette condition est une conséquence de la forme du dernier coefficient, \((-1)^i\), dans l'équation (2); de plus une autre condition se présente à cause de la valeur spéciale qu'il faut attribuer à la constante \(C\) dans l'équation donnée.

Pour obtenir cette dernière condition nous pouvons considérer les \(a\) et les \(\alpha\) comme étant données et \(C\) comme une fonction de ces quantités. Or en faisant un quelconque des \(a\) égal à zéro, le degré de l'équation (2) s'abaisse d'une unité, c'est-à-dire les \(i\) fonctions \(u_x\), \(u_{x+1}\), \(\ldots\), \(u_{x+i-1}\) seront liées entre elles par une équation linéaire et conséquemment le déterminant \(\Delta_x\) s'évanouira. Donc \(C\) contient le produit \(a_1 a_2 \ldots a_i\) comme facteur. Mais on trouve aussi, en prenant \(x = 0\), \(C\) égal au déterminant à \(i\) lignes
\[\begin{vmatrix} \Sigma a, & \Sigma a\alpha & \ldots & \Sigma a\alpha^{i-1} \\ \Sigma a\alpha, & \Sigma a\alpha^2 & \ldots & \Sigma a\alpha^i \\ \hdotsfor{4} \\ \hdotsfor{4} \\ \Sigma a\alpha^{i-1}, & \Sigma a\alpha^i & \ldots & \Sigma a\alpha^{2i-2} \end{vmatrix}\]
qui est du degré \(i\) par rapport aux quantités \(a\).

Donc
\[C = a_1 a_2 \ldots a_i F(\alpha_1, \alpha_2 \ldots \alpha_i).\]

Pour déterminer \(F\), on n'a qu'à supposer
\[a_1 = a_2 = \ldots = a_i = 1,\]
et on obtient immédiatement par un théorème bien connu
\[F = (\alpha_1 - \alpha_2)^2 (\alpha_1 - \alpha_3)^2 (\alpha_2 - \alpha_3)^2 \ldots (\alpha_{i-1} - \alpha_i)^2.\]

Donc finalement on aura pour l'intégrale complète de l'équation (1), qui est de l'ordre \((2i-2)\), le système d'équations
\[\left.\begin{aligned} &u_x = a_1 \alpha_1^x + a_2 \alpha_2^x + \ldots + a_i \alpha_i^x, \\ \text{avec les conditions } &\alpha_1 \alpha_2 \ldots \alpha_i = 1, \\ &a_1 a_2 \ldots a_i [(\alpha_1 - \alpha_2)^2 \ldots (\alpha_{i-1} - \alpha_i)^2] = C, \end{aligned}\right\} \tag{4}\]
système qui contient \((2i-2)\) constantes, le nombre qu'on doit avoir.

On peut appliquer cette même méthode à un système d'équations beaucoup plus général. Car si on désigne par \(P_1\), \(P_2\), \(\ldots\), \(P_{i-1}\) les fonctions algébriques de \(u_x\), \(u_{x+1}\), \(\ldots\), \(u_{x+2i-2}\) qui satisfont au système simultané des \((i-1)\) équations
\[\begin{array}{llllll} u_x & - P_1 u_{x+1} & + P_2 u_{x+2} \ldots & - (-1)^i P_{i-1} u_{x+i-1} & + (-1)^i u_{x+i} & = 0, \\ u_{x+1} & - P_1 u_{x+2} & + P_2 u_{x+3} \ldots & - (-1)^i P_{i-1} u_{x+i} & + (-1)^i u_{x+i+1} & = 0, \\ \hdotsfor{6} \\ \hdotsfor{6} \\ u_{x+i-2} & - P_1 u_{x+i-1} & + P_2 u_{x+i} \ldots & - (-1)^i P_{i-1} u_{x+2i-3} & + (-1)^i u_{x+2i-2} & = 0, \end{array}\] \NFolio{S2}{310}et si, en conservant à \(\Delta_x\) la même valeur que dans l'équation (1), on écrit
\[\Delta_x + \phi(P_1, P_2, \ldots, P_{i-1}) = 0, \tag{5}\]
il est évident qu'en faisant
\[u_x - p_1 u_{x+1} + p_2 u_{x+2} \ldots - (-1)^i p_{i-1} u_{x+i-1} + (-1)^i u_{x+i} = 0,\]
\(\Delta_x\) sera égal à \(\Delta_{x+1}\) et \(\phi\) sera toujours constant, car on aura
\[P_1 = p_1, P_2 = p_2, \ldots, P_{i-1} = p_{i-1}.\]

Donc l'équation (5) sera satisfaite par l'intégrale
\[\left.\begin{aligned} &u_x = a_1 \alpha_1^x + a_2 \alpha_2^x + \ldots + a_i \alpha_i^x, \\ \text{avec les conditions } &\alpha_1 \alpha_2 \ldots \alpha_i = 1, \\ &(a_1 a_2 \ldots a_i) \{(\alpha_1 - \alpha_2)^2 (\alpha_1 - \alpha_3)^2 (\alpha_2 - \alpha_3)^2 \ldots (\alpha_{i-1} - \alpha_i)^2\} \\ &+ \phi(\Sigma \alpha_1, \Sigma \alpha_1 \alpha_2, \ldots, \Sigma \alpha_i\Sic{274} \ldots \alpha_{i-1}) = 0. \end{aligned}\right\} \tag{6}\]

Passons au cas de la forme analogue des équations différentielles. En supposant \(y\) une fonction de \(x\), j'écrirai \(\frac{d^i y}{dx^i} = y_i\), et je nommerai \(D_x^i y\) le déterminant
\[\begin{vmatrix} y, & y_1, & y_2 & \ldots & y_{i-1} \\ y_1, & y_2, & y_3 & \ldots & y_i \\ \hdotsfor{5} \\ \hdotsfor{5} \\ y_{i-1}, & y_i, & y_{i+1} & \ldots & y_{2i-2} \end{vmatrix}.\]

Considérons d'abord l'équation
\[D_x^i y = C. \tag{7}\]
Sans prendre la peine de passer par les moyens connus du cas des différences finies à des différences infiniment petites, il suffit de faire le rapprochement de la valeur de \(\frac{u_{x+1}}{u_x}\) quand \(u_x = \alpha^x\) avec celle de \(\frac{d_x y}{y}\) quand \(y = e^{\alpha x}\) pour conclure immédiatement de la forme de l'intégrale (1) celle de l'équation (7) qui sera évidemment
\[\left.\begin{aligned} &y = a_1 e^{\alpha_1 x} + a_2 e^{\alpha_2 x} + \ldots + a_i e^{\alpha_i x} \\ \text{avec les conditions } &\alpha_1 + \alpha_2 + \ldots + \alpha_i = 0, \\ &a_1 a_2 \ldots a_i (\alpha_1 - \alpha_2)^2 (\alpha_1 - \alpha_3)^2 (\alpha_2 - \alpha_3)^2 \ldots (\alpha_{i-1} - \alpha_i)^2 = C. \end{aligned}\right\} \tag{8}\]

Avant de considérer quelques modifications très-intéressantes de cette équation, il sera utile d'établir un théorème élémentaire sur les rapports des formes consécutives \(D_x^i y\) entre elles.

\NFolio{S2}{311}Pour fixer les idées, bornons-nous pour le moment à la considération du déterminant
\[\begin{vmatrix} y, & y_1, & y_2, & y_3 \\ y_1, & y_2, & y_3, & y_4 \\ y_2, & y_3, & y_4, & y_5 \\ y_3, & y_4, & y_5, & y_6 \end{vmatrix},\]
c'est-à-dire \(D_x^4 y\), et des déterminants \emph{mineurs} qu'il renferme.

Posons
\[D_x^3 y = \begin{vmatrix} y, & y_1, & y_2 \\ y_1, & y_2, & y_3 \\ y_2, & y_3, & y_4 \end{vmatrix}.\]

En différentiant les quantités qui entrent dans ce déterminant \emph{ligne} sur \emph{ligne}, on formera trois déterminants nouveaux dont tous s'évanouiront identiquement à cause de l'égalité de deux lignes (terme à terme) qui en résultera, sauf toutefois le dernier qui sera
\[\begin{vmatrix} y, & y_1, & y_2 \\ y_1, & y_2, & y_3 \\ y_3, & y_4, & y_5 \end{vmatrix}\]
et qui exprimera conséquemment la valeur de \(\frac{d}{dx}(D_x^3 y)\).

De même en différentiant ce dernier déterminant (\emph{colonne à colonne}), on obtiendra
\[\begin{vmatrix} y, & y_1, & y_3 \\ y_1, & y_2, & y_4 \\ y_3, & y_4, & y_6 \end{vmatrix}\]
comme la valeur de \(\frac{d^2}{dx^2}(D_x^3 y)\).

On remarquera que tous les termes du nouveau déterminant
\[\begin{vmatrix} D_x^3 y, & \frac{d}{dx}(D_x^3 y) \\ \frac{d}{dx}(D_x^3 y), & \frac{d^2}{dx^2}(D_x^3 y) \end{vmatrix}\]
seront des déterminants mineurs de \(D_x^4 y\), et par un théorème tres\Sic{275}-connu on conclut que ce déterminant composé sera égal au produit \(D_x^2 y \times D_x^4 y\), c'est-à-dire
\[D_x^2 y \times D_x^4 y = D_x^2 (D_x^3 y),\] \NFolio{S2}{312}et dans la même manière on peut établir l'équation générale qui lie ensemble trois termes consécutifs quelconques de la série
\[D^1, D^2, D^3, D^4, D^5 \ldots,\]
c'est-à-dire
\[D_x^{i-1} y \times D_x^{i+1} y = D_x^2 (D_x^i y). \tag{9}\]
Avec l'aide de cette équation on parvient facilement à l'intégration d'une classe très-intéressante d'équations différentielles du quatrième ordre, parmi lesquelles on peut distinguer les équations
\[D_x^3 y = Cy^3, \quad (D_x^3 y)^2 = C(D_x^2 y)^3,\]
lesquelles ne sont que deux cas particuliers d'équations qu'on peut intégrer par le moyen des fonctions elliptiques inverses.

\UnitStart{57}{PAPER 57}{57. Équations différentielles. Addition à une Note insérée dans le Compte Rendu de la séance précédente sur une forme nouvelle d'équations différentielles et intégrables}
\NFolio{S2}{313}\PaperTitle{Équations différentielles. Addition à une Note insérée dans le Compte Rendu de la séance précédente sur une forme nouvelle d'équations différentielles et intégrables}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{liv}. (1862), pp. 170--174.}
\textsc{En} se rappelant la forme du coefficient différentiel de \(D_x^i y\) par rapport à \(x\) que j'ai donnée dans la Note indiquée ci-dessus, il est aisé de voir qu'on peut arriver, par une méthode directe, à la solution de l'équation
\[D_x^i y = Le^{\lambda x} \tag{1}\]
en se servant de l'équation auxiliaire
\[y_i - \lambda y_{i-1} + \mu y_{i-2} + \nu y_{i-3} \ldots + \omega y = 0, \tag{2}\]
\(\mu\), \(\nu\), \(\ldots\), \(\omega\) étant des constantes arbitraires.

En prenant, par exemple, \(i = 3\), on voit qu'en supposant l'équation \(y_3 - \lambda y_2 + \mu y_1 + \nu y = 0\) satisfaite, le déterminant
\[\begin{vmatrix} y, & y_1, & y_2 \\ y_1, & y_2, & y_3 \\ y_2, & y_3, & y_4 \end{vmatrix} \text{ deviendra égal à } \frac{1}{\lambda} \begin{vmatrix} y, & y_1, & y_2 \\ y_1, & y_2, & y_3 \\ y_3, & y_4, & y_5 \end{vmatrix};\]
car, au lieu de \(y_2\), \(y_3\), \(y_4\), dans la dernière ligne du premier de ces déterminants, on peut alors substituer respectivement \(\frac{1}{\lambda} y_3\), \(\frac{1}{\lambda} y_4\), \(\frac{1}{\lambda} y_5\), tout simplement.

Donc \(\frac{d}{dx}(D_x^3 y)\) devient égal à \(\lambda D_x^3 y\), et l'équation \(D_x^3 y = Le^{\lambda x}\) peut être satisfaite par l'intégrale de l'équation (2) en déterminant convenablement \NFolio{S2}{314}les rapports entre les constantes arbitraires qui y figurent. De même on voit, en général, que l'intégrale de \(D_x^i y = Le^{\lambda x}\) sera
\[y = a_1 e^{\alpha_1 x} + a_2 e^{\alpha_2 x} + \ldots + a_i e^{\alpha_i x} \tag{3}\]
avec les conditions
\[\alpha_1 + \alpha_2 + \ldots + \alpha_i = \lambda, \tag{4}\]
\[a_1 a_2 \ldots a_i (\alpha_1 - \alpha_2)^2 (\alpha_1 - \alpha_3)^2 \ldots (\alpha_{i-1} - \alpha_i)^2 = L. \tag{5}\]

Rien n'empêche de prendre un nombre quelconque des \(\alpha\) et d'en faire différer les valeurs infiniment peu les unes des autres; on peut aussi, en général, former plusieurs groupes distincts de cette espèce. En agissant de cette façon, on arrive, par une analyse facile à retrouver et par le moyen d'un lemme que j'exposerai tout à l'heure, à des formes spéciales (pour ne pas dire singulières) de l'équation (3), dont voici le type le plus général:
\[y = Xe^{\alpha x} + X_1 e^{\alpha_1 x} + \ldots \tag{6}\]
où
\[\begin{aligned} X &= ax^{n-1} + bx^{n-2} \ldots + l, \\ X_1 &= a_1 x^{n_1-1} + b_1 x^{n_1-2} \ldots + l_1, \\ \hdotsfor{2} \end{aligned}\]
avec les conditions suivantes:
\[\Sigma n = i, \tag{7}\]
\[\Sigma \alpha n = \lambda, \tag{8}\]
\[\Gamma n . a^n . \Gamma n_1 . a_1^{n_1} . \Gamma n_2 . a_2^{n_2} \ldots (\alpha - \alpha_1)^{2nn_1} (\alpha - \alpha_2)^{2nn_2} (\alpha_1 - \alpha_2)^{2n_1 n_2} \ldots = L. \tag{9}\]

Le nombre total de ces formes (l'intégrale générale y comprise) sera le nombre des partitions indéfinies du nombre \(i\); le nombre de ces formes qui ne doivent contenir qu'un nombre donné \(2i - 2 - \omega\) de constantes arbitraires sera le nombre de partitions de \(i\) en \(i - \omega\) parties, lequel, quand \(\omega\) n'excède pas \(\frac{i}{2}\), est identique avec le nombre des partitions indéfinies de \(\omega\).

Le lemme dont il a été question est\Sic{276} qui sert pour obtenir l'équation (9) est le suivant:

Si on a un système de \(n\) équations de la forme
\[\lambda_1^\omega x_1 + \lambda_2^\omega x_2 + \ldots + \lambda_n^\omega x_n = p_\omega \text{ où } \omega = 0, 1, 2, \ldots, n-1, \tag{10}\]
alors, quand les \(\lambda\) deviennent tous infiniment petits, la fonction
\[(\lambda_1 - \lambda_2)^2 (\lambda_1 - \lambda_3)^2 \ldots (\lambda_{n-1} - \lambda_n)^2 x_1 x_2 \ldots x_n,\]
reste finie et aura pour limite une valeur indépendante de \(p_0\), \(p_1\), \(\ldots\), \(p_{n-2}\), savoir:
\[(-)^{n \frac{n-2}{2}}\Sic{277} p^n{}_{n-1}.\] \NFolio{S2}{315}J'ajoute que la même méthode suffit également pour trouver et l'intégrale générale et les intégrales spéciales d'une équation d'une forme plus générale, à savoir l'équation
\[D_x^i y = \phi(P_1, P_2, \ldots, P_{i-1}) e^{\lambda x},\]
\(\phi\) exprimant une forme de fonction quelconque donnée, et les \(P\) étant les fonctions algébriques de \(y\), \(y_1\), \(y_2\), \(\ldots\), \(y_{2i-2}\), qui satisfont identiquement aux \((i-1)\) équations
\[y_{i+\omega-2} P_1 + y_{i+\omega-3} P_2 + \ldots + y_\omega P_{i-1} = \lambda y_{i+\omega-1} - y_{i+\omega}, \tag{11}\]
où
\[\omega = 0, 1, 2, \ldots, i-2.\]

Sans insister là-dessus, je passe à la considération plus intéressante de certaines équations différentielles qu'on peut immédiatement réduire à une forme intégrable par le moyen de la formule établie à la fin de la Note précédente, c'est-à-dire
\[D_x^{i-1} y . D_x^{i+1} y = D_x^i y . \left(\frac{d}{dx}\right)^2 D_x^i y - \left(\frac{d}{dx} D_x^i y\right)^2. \tag{12}\]

Pour plus de brièveté, je me servirai du symbole \(\lambda\) pour exprimer \(\left(\frac{d}{dx}\right)^2 \log\), de sorte que la loi d'opération de \(\lambda\) sur des produits sera identique avec celle de log, c'est-à-dire qu'on aura
\[\lambda(uvw \ldots) = \lambda u + \lambda v + \lambda w + \ldots.\]

Je me servirai aussi du symbole \(D_i\) pour exprimer ce que j'ai précédemment désigné par \(D_x^i y\); on aura ainsi par la formule (12)
\[yD_3 = (D_2)^2 \lambda D_2, \quad D_2 = y^2 \lambda y;\]
donc
\[D_3 = y^3 (\lambda y)^2 \lambda (y^2 \lambda y) = y^3 (\lambda y)^2 (2\lambda y + \lambda^2 y).\]

Ainsi on voit que la solution de l'équation \(D_3 = y^3 \phi\left(\frac{D_2}{y^2}\right)\) dépendra de celle de l'équation
\[(\lambda y)^2 (\lambda^2 y + 2\lambda y) = \phi(\lambda y); \tag{13}\]
ou bien (en mettant \(\lambda y = u\), ce qui donne \(y = e^{\int\int u dx^2}\)) pourra être ramenée à celle de l'équation
\[u^2 \left[\frac{d}{dx}\left(\frac{u'}{u}\right) + 2u\right] = \phi u. \tag{14}\]
Cette dernière équation, on le voit immédiatement, aura pour intégrale
\[x = \int \frac{du}{\surd\left\{2u^2 \int du \left(\frac{\phi u}{u^3}\right) - 4u^3\right\}}. \tag{15}\] \NFolio{S2}{316}Ainsi on voit que si
\[\phi u = A + Bu + Du^3 + Eu^4, \tag{16}\]
\(x\) deviendra une fonction elliptique de \(u\), et de même que si
\[\phi u = \alpha u + \beta u^{\frac{3}{2}} + \delta u^{\frac{5}{2}} + \epsilon u^3, \tag{17}\]
\(x\) deviendra une fonction elliptique de \(u^{\frac{1}{2}}\).

Ainsi l'équation
\[D_3 = y^3 \phi\left(\frac{D_2}{y^2}\right) \tag{18}\]
sera intégrable par le moyen de fonctions elliptiques, toutes les fois que l'une ou l'autre des suppositions (16), (17) aura lieu. En prenant successivement \(\phi u = A\), \(\phi u = A^{\frac{1}{2}} u^{\frac{3}{2}}\), on obtient deux équations que je signalerai (quoiqu'elles ne soient que des cas particuliers) à cause de leur grande simplicité; ce sont les équations
\[D_3 = Ay^3, \tag{19}\]
\[D_3^2 = AD_2^3, \tag{20}\]
où
\[D_2 = yy'' - y'^2 \text{ et } D_3 = yy''y^{\textsc{iv}} - yy'''^2 - y'^2 y^{\textsc{iv}} - y''^3 + 2y'y''y'''.\]
Considérons d'abord l'équation (19); en faisant \(\xi = A^{\frac{1}{6}} x\), elle prend la forme
\[{}'D_3 = y^3 \tag{21}\]
(\({}'D_3\) ne différant de \(D_3\) qu'en ce que \(\xi\) y remplace \(x\)). Alors par la formule (15) nous aurons \(y = e^{\int\int u dx^2}\);
\[\begin{aligned} \xi + \gamma &= \int \frac{du}{\surd(-1 + \lambda_1 u^2 - 4u^3)} = -\frac{1}{2^{\frac{2}{3}}} \int \frac{dv}{\surd(-1 + \lambda v^2 + v^3)} \\ &= -\frac{1}{2^{\frac{2}{3}}} \int \frac{dv}{\surd\left\{(2c + 4c^2 v + v^2)\left(-\frac{1}{2c} + v\right)\right\}}, \end{aligned}\]
\(c\) et \(\gamma\) étant des constantes arbitraires. En écrivant
\[w = 2c^2 + v = 2c^2 - 2^{\frac{2}{3}} u, \quad C = -\surd(4c^4 - 2c), \quad C_1 = 2c^2 + \frac{1}{2c},\]
on obtient immédiatement (en se servant de la substitution \(w = C \cos 2\theta\))
\[\frac{C - 2c^2 + 2^{\frac{2}{3}} u}{2C} = \sin^2 \text{am} \left(2^{-\frac{1}{3}} \surd(C + C_1)(\xi + \gamma), \quad \surd\frac{2C}{C + C_1}\right); \tag{22}\]
ce qui donne
\[\begin{aligned} \log y &= 2^{\frac{1}{3}} C \int\int dx^2 \left[\sin^2 \text{am} \left\{2^{-\frac{1}{3}} \surd\left(\frac{C + C_1}{A^{\frac{1}{3}}}\right)(x + \gamma'), \quad \surd\frac{2C}{C + C_1}\right\}\right] \\ &+ (2c^2 - C) \frac{x^2}{2^{\frac{8}{3}}}\Sic{278}. \end{aligned}\]
Cette équation est l'intégrale complète de l'équation donnée \(D_3 = Ay^3\).

\NFolio{S2}{317}Maintenant considérons l'équation (20), c'est-à-dire \(D_3^2 = AD_2^3\). La formule (15) donne
\[y = e^{\int\int dx^2 u}; \quad x + \gamma = \int \frac{du}{\surd(-4A^{\frac{1}{2}} u^{\frac{3}{2}} + \lambda_1 u^2 - 4u^3)},\]
ce qui, en mettant \(u = \frac{1}{v^2}\), devient
\[x + \gamma = \int \frac{-dv}{\surd(-A^{\frac{1}{2}} v^3 + \lambda v^2 - 1)}. \tag{23}\]
En supposant \(A = 1\) la somme en (23) devient identique avec celle qui a été trouvée plus haut en déterminant la valeur de \(\xi + \gamma\), d'où il sera facile de conclure la valeur de \(\log y\) qui contiendra la reciproque\Sic{279} d'une double somme du carré d'une fonction linéaire du \(\sin^2 \text{am}\) d'une fonction linéaire de \(x\), et quant au cas général où \(A\) a une valeur quelconque, il se réduit au cas précédent en écrivant \(\xi = A^{\frac{1}{6}} x\).

Il existe encore une infinité d'équations d'une forme symétrique et analogue à celle des équations (19) et (20) auxquelles on peut appliquer une pareille méthode, non pas, il est vrai en général, pour les intégrer complétement, mais au moins pour en abaisser le degré de 4 unités. C'est toujours l'équation fondamentale (12) qui sert à effectuer cette réduction.

\UnitStart{67}{PAPER 67}{67. Théorème sur la limite du nombre des racines réelles d'une classe d'équations algébriques}
\NFolio{S2}{360}\PaperTitle{Théorème sur la limite du nombre des racines réelles d'une classe d'équations algébriques}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lviii}. (1864), pp. 494, 495.}
\textsc{Soient} \(u_1\), \(u_2\), \(\ldots\), \(u_n\) des fonctions linéaires d'une seule variable, à coefficients réels, et supposons qu'on ait l'équation
\[\lambda_1u_1^{2i}+\lambda_2u_2^{2i}+\ldots+\lambda_nu_n^{2i}=0;\]
il est évident que si tous les coefficients \(\lambda_1\), \(\lambda_2\), \(\ldots\), \(\lambda_n\) portent les mêmes signes, le nombre des racines réelles est nul.

En général, supposons que le nombre des signes de même nom soit \(r\), et de nom opposé soit \(s\). Si \(r\) est égal ou moindre de \(s\), on peut parler de \(r\) comme étant le nombre inférieur des signes semblables de la série \(\lambda_1\), \(\lambda_2\), \(\ldots\), \(\lambda_n\); et alors on peut affirmer que le nombre des racines réelles dans l'équation donnée ne peut jamais excéder le double du nombre inférieur de signes semblables dans ses coefficients \(\lambda\).

Je crois que cette proposition est nouvelle, mais elle n'est qu'une conséquence très-particulière du théorème plus spécifique que voici:

Soient \(c_1\), \(c_2\), \(\ldots\), \(c_n\) une série croissante ou décroissante composée avec des quantités réelles, et soit donnée l'équation
\[\lambda_1(x+c_1)^m+\lambda_2(x+c_2)^m+\ldots+\lambda_n(x+c_n)^m=0.\]
Formons la suite \(\lambda_1\), \(\lambda_2\), \(\ldots\), \(\lambda_{n-1}\), \(\lambda_n\), \((-1)^m\lambda_1\): je dis que le nombre des racines réelles dans l'équation donnée ne peut pas excéder \emph{le nombre de variations de signe} dans cette suite, et comme corollaire on déduit aisément que ce nombre dans tous les cas ne peut pas excéder le double du nombre inférieur de signes semblables quand \(m\) est pair, ni ce double augmenté de l'unité quand \(m\) est impair.

Il est bon de remarquer que le maximum spécifique du nombre des racines réelles donné par la suite \emph{déterminée} \(\lambda_1\), \(\lambda_2\), \(\ldots\), \(\lambda_n\), \((-1)^m\lambda_1\) \emph{ne change pas} quand on transforme l'équation donnée en effectuant une substitution homographique réelle quelconque sur la variable \(x\), de sorte qu'on peut dire que chaque \emph{maximum spécifique} est un nombre jouant le rôle d'\emph{invariant}, ce qui n'a pas lieu quand on se sert de la méthode ordinaire pour limiter le nombre des racines réelles de \(fx=0\), en considérant le nombre des racines imaginaires de \(f'x=0\).

\UnitStart{68}{PAPER 68}{68. Sur une extension de la Théorie des équations algébriques}
\NFolio{S2}{361}\PaperTitle{Sur une extension de la Théorie des équations algébriques}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lviii}. (1864), pp. 689--691.}
\textsc{Quelques} recherches que j'ai faites tout récemment sur la règle donnée sans démonstration par Newton dans l'\emph{Arithmetica universalis} (voir le chapitre \emph{De resolutione æquationum}), pour trouver une limite inférieure au nombre de racines imaginaires d'une équation, m'ont conduit forcément à reconnaître l'existence d'un nouveau et très-intéressant genre d'équations algébriques qui ont exactement le même degré de généralité que les équations ordinaires et jouissent de propriétés parfaitement analogues à celles de ces dernières.

Ce sont les équations pour lesquelles, en partant des deux extrémités de la fonction égalée à zéro, les coefficients se composent, deux à deux, de quantités conjuguées de la forme
\[\lambda+i\mu,\quad \lambda-i\mu\]
respectivement, sauf (pour les équations de degré pair) le coefficient central qui reste seul et nécessairement réel.

Une telle équation peut se mettre sous la forme
\[U+iV=0,\]
et, en supposant que tout facteur algébrique commun à \(U\) et \(V\) a été préalablement chassé, elle peut être nommée équation conjuguée. Les équations conjuguées ainsi définies ne peuvent contenir ni racines réelles ni paires de racines imaginaires de la forme
\[\rho e^{i\theta},\quad \rho e^{-i\theta};\]
mais néanmoins leurs racines, comme celles des équations ordinaires, se diviseront en deux classes, c'est-à-dire classe de racines solitaires et classe de racines associées. Ces deux classes seront chacune du même ordre de généralité. Les racines solitaires seront quantités complexes avec l'unité \NFolio{S2}{362}pour module, c'est-à-dire de la forme \(e^{i\theta}\); les racines associées seront quantités complexes dont le rapport est réel et les modules réciproques, c'est-à-dire de la forme
\[\rho e^{i\theta},\quad \frac{1}{\rho}e^{i\theta}.\]

Il va sans dire que les racines solitaires sont les analogues aux racines réelles, et que les racines associées sont les analogues aux racines imaginaires des équations ordinaires. Dans une forme conjuguée du degré \(n\), comme dans une forme ordinaire du même degré, le nombre de paramètres sera évidemment \(n+1\). Tous leurs invariants (sauf le facteur \(i\) pour quelques-uns) seront réels, et toutes leurs formes, invariants des dérivées, covariants, contre-variants, etc., seront, elles aussi, des formes conjuguées.

Les théorèmes et les propriétés fondamentales des équations ordinaires se reproduisent (sans exception) sous une forme convenablement modifiée dans la théorie des équations conjuguées; je cite comme exemples la règle pour connaître si le nombre des racines réelles renfermées entre deux quantités réelles est pair ou impair, la liaison de position entre les racines réelles des équations et celles de leurs dérivées différentielles, les théorèmes pour reconnaître le nombre ou une limite au nombre des racines réelles, et en particulier la règle de Sturm et la règle merveilleuse et jusqu'aujourd'hui non démontrée de Newton. Je dois ajouter comme auxiliaire à ce genre de recherches un théorème qui donne une loi d'inertie pour les formes quadratiques (à un nombre quelconque de variables) assujetties à subir des substitutions qui peuvent être qualifiées comme étant substitutions conjuguées au lieu de réelles.

Il n'est pas sans intérêt de faire remarquer que, de même que les racines des équations ordinaires peuvent être représentées géométriquement au moyen de points solitaires situés sur une ligne droite, et par des points associés en couples qui se trouvent deux à deux et à distances égales sur les deux côtés de cette ligne, de sorte que ces derniers points constituent, pour ainsi dire, des images optiques les uns aux autres par rapport à la ligne, de même les racines géométriquement représentées des équations conjuguées se divisent en des points simples situés sur la circonférence d'un cercle dont le rayon est l'unité, et des points qui se trouvent deux à deux à des distances réciproques du centre sur les mêmes rayons, et qui constituent ainsi, pour me servir du langage de M. William Thomson, des images électriques les uns des autres. Ces principes auront prochainement leur développement dans un supplément au Mémoire sur le théorème de Newton déjà cité, que j'ai lu récemment devant la Société Royale de Londres.

\UnitStart{69}{PAPER 69}{69. Sur une extension de la Théorie des Résultants algébriques}
\NFolio{S2}{363}\PaperTitle{Sur une extension de la Théorie des Résultants algébriques}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lviii}. (1864), pp. 1074--1079.}
\textsc{Je} me propose de dire quelques mots sur une nouvelle classe très-bien définie d'invariants appartenant à l'ordre des combinants et admettant des applications importantes pour la Géométrie. Pour fixer les idées, imaginons un système de surfaces de degré quelconque chacune. Commençons avec le cas de quatre surfaces. En général, elles ne se rencontreront pas: pour que cela ait lieu, une condition doit être satisfaite entre les coefficients, ou, si l'on veut bien, une certaine fonction des coefficients des équations qui représentent ces surfaces doit s'évanouir.

Passons au cas de trois surfaces: ces surfaces s'entrecouperont dans un système de points qui en général seront tous-distincts. Mais il peut arriver que deux de ces points se confondent, c'est-à-dire que les trois surfaces se rencontreront en deux points consécutifs, ou, si l'on veut bien, seront toutes trois touchées par la même ligne droite; pour que cela ait lieu, une certaine fonction des coefficients doit s'évanouir, laquelle, pour le moment, manque de nom. Continuons en supprimant encore une surface. Les deux surfaces qui restent se couperont dans une courbe qui, en général, ne possédera aucune singularité. Mais il peut arriver que cette courbe possède un point double, dans lequel cas les deux surfaces seront touchées par le mème\Sic{298} plan. Pour que cela arrive, une certaine fonction des coefficients doit s'évanouir, à laquelle, comme exprimant la condition de tangence, notre grand géomètre M. Cayley a proposé de donner le nom de \emph{tact-invariant}.

On peut exprimer sous une forme générale la nature des conditions analytiques qui doivent être satisfaites dans tous ces cas, et dans le cas le plus général où il y aura \(i\) fonctions \(U_1\), \(U_2\), \(\ldots\), \(U_i\) de \(n\) variables \(x_1\), \(x_2\), \(\ldots\), \(x_n\). Ecrivons
\[\begin{gathered} U_1=0,\quad U_2=0,\quad \ldots,\quad U_i=0, \\ \lambda_1\delta U_1+\lambda_2\delta U_2+\ldots+\lambda_i\delta U_i=0, \end{gathered}\] \NFolio{S2}{364}\(\lambda_1\), \(\lambda_2\), \(\ldots\), \(\lambda_i\) étant des quantités indéterminées. Puisque
\[\delta U=\frac{dU}{dx_1}\delta x_1+\frac{dU}{dx_2}\delta x_2+\ldots+\frac{dU}{dx_n}\delta x_n,\]
cette dernière équation donne lieu à \((n-i+1)\) équations indépendantes: donc le nombre total des équations homogènes à satisfaire avec les \(n\) variables sera
\[(n-i+1)+i=n+1;\]
pour que cela soit possible dans le cas général d'un tel nombre d'équations avec un tel nombre de variables, deux conditions entre les coefficients devraient être satisfaites; mais dans le cas actuel une seule sera suffisante, car il existera toujours un rapport syzygétique entre les équations. Dans le cas où il n'y a qu'une seule fonction \(U\), l'équation \(U=0\) devient tout à fait superflue, et dans le cas où \(i=n\), l'équation \(\Sigma\lambda\delta U=0\), qui exprime que la jacobienne des \(n\) fonctions est égale à zéro, devient également superflue. Mais dans tout autre cas, quoique en vertu de l'identité
\[U=\Sigma\left(x_1\frac{dU}{dx_1}\right)\]
il existe un rapport syzygétique entre les équations, il n'est pas permis de se passer d'une quelconque d'entre elles, sous peine d'introduire des facteurs étrangers dans l'expression finale. J'espère ne pas trop encourir l'indignation de mon très-honoré confrère M. Poncelet, en donnant un nom spécifique à la fonction dont l'évanouissement exprime la condition suffisante et nécessaire pour que ce système d'équations soit simultanément satisfait, et je propose de lui donner le nom, qui n'est pas tout à fait étranger à la Géométrie, d'\emph{osculant}; ainsi on peut partir de l'osculant d'un système de \(i\) fonctions homogènes quelconques de \(n\) variables, et on voit que les discriminants, les \emph{tact-invariants} de M. Cayley et les résultants ne sont que des espèces particulières des osculants: pour les discriminants \(i=1\), pour les \emph{tact-invariants} \(i=2\), pour les résultants \(i=n\).

Il importe beaucoup au développement de cette théorie de bien fixer le degré des osculants par rapport à chaque système de coefficients contenu dans les fonctions auxquelles ils appartiennent.

Pour les deux extrémités de l'échelle d'osculants, c'est-à-dire les discriminants et les résultants, les expressions pour ce degré sont très-simples et bien connues. Pour les \emph{tact-invariants} le degré n'a été trouvé (je crois par M. Cayley) que pour le seul cas où \(n=3\), c'est-à-dire pour les contacts des courbes. Le théorème suivant donne l'expression absolument générale pour les osculants de chaque ordre \(n\) et de chaque classe \(i\).

Soient \(m_1\), \(m_2\), \(\ldots\), \(m_i\) les degrés des variables des \(i\) fonctions, et pour plus de simplicité écrivons
\[m_1=1+\mu_1,\quad m_2=1+\mu_2,\quad \ldots,\quad m_i=1+\mu_i.\]

\NFolio{S2}{365}En général, soit \(H_{\omega}(\mu_2,\penalty300  \mu_3,\penalty300  \ldots,\penalty300  \mu_i)\) la somme des puissances et des produits homogènes de \(\mu_2\), \(\mu_3\), \(\ldots\), \(\mu_i\), et soit \(G_k\) le degré de l'osculant du système par rapport aux coefficients de la fonction \(U_k\). Alors je dis que
\[\begin{aligned} \frac{1}{m_2m_3 \ldots m_i}G_1&=H_{n-i}(\mu_2, \mu_3, \ldots, \mu_i)+2H_{n-i-1}(\mu_2, \mu_3, \ldots, \mu_i)\mu_1 \\ &+3H_{n-i-2}(\mu_2, \mu_3, \ldots, \mu_i)\mu_1^2+\ldots \\ &+(n-i)H_1(\mu_2, \mu_3, \ldots, \mu_i)\mu_1^{n-i-1}+(n-i+1)\mu_1^{n-i}, \end{aligned}\]
et on trouve de même les valeurs de \(G_2\), \(G_3\), \(\ldots\), \(G_i\).

Pour les \emph{tact-invariants} \(i=2\), et le théorème devient
\[\begin{aligned} G_1&=m_2[\mu_2^{n-2}+2\mu_2^{n-3}\mu_1+3\mu_2^{n-4}\mu_1^2+\ldots+(n-1)\mu_1^{n-2}], \\ G_2&=m_1[\mu_1^{n-2}+2\mu_1^{n-3}\mu_2+3\mu_1^{n-4}\mu_2^2+\ldots+(n-1)\mu_2^{n-2}], \end{aligned}\]
ou, si l'on veut,
\[\begin{aligned} G_1&=m_2\frac{\mu_2^n-n\mu_2\mu_1^{n-1}+(n-1)\mu_1^n}{(\mu_1-\mu_2)^2}, \\ G_2&=m_1\frac{\mu_1^n-n\mu_1\mu_2^{n-1}+(n-1)\mu_2^n}{(\mu_1-\mu_2)^2}. \end{aligned}\]

Si \(n=3\),
\[G_1=m_2[(m_2-1)+2(m_1-1)]=m_2(m_2+2m_1-3),\quad G_2=m_1(m_1+2m_2-3):\]
c'est le cas du contact de deux courbes. Quand \(n=4\), c'est-à-dire qu'on veut trouver le degré de la condition pour le contact de deux surfaces, on trouve
\[G_1=m_2(m_2^2+2m_1m_2+3m_1^2-4m_2-8m_1+4).\]
Pour trouver les degrés de la condition de rencontre en deux points consécutifs de trois surfaces, il faut prendre \(i=3\), \(n=4\); alors on trouve
\[G_1=m_2m_3(m_2+m_3+2m_1-4).\]
Pour le cas des polaires réciproques, on a
\[i=2,\quad m_1=m,\quad m_2=1,\]
et on retombe sur les résultats connus pour ce cas. Si on suppose dans le cas général \(m_1=m_2=\ldots=m_i\), on obtient pour le degré de l'osculant, dans un système quelconque de coefficients,
\[\frac{n(n-1) \ldots (n-i+1)}{1.2 \ldots i}m^{i-1}(m-1)^{n-i}.\]

Pour mettre en plein jour la véritable identité de nature de ce genre compréhensif des osculants, je ferai l'extension à une classe de ces fonctions d'un théorème bien connu pour le discriminant de deux fonctions.

\NFolio{S2}{366}On sait bien que le discriminant du produit de deux fonctions homogènes en \(x\) et \(y\) est égal au produit de leurs discriminants multiplié par le carré de leur résultant. Ainsi, en se servant de \(\Omega\) comme le symbole universel de l'osculation et supposant \(F\) et \(F'\) ces deux fonctions, on peut écrire
\[\Omega(FF')=\Omega F\times\Omega F'\times[\Omega(F, F')]^2.\]
Remarquons bien qu'on ne peut pas étendre ce théorème dans sa forme actuelle à des fonctions de plus de deux variables, car quand \(F\), \(F'\) sont des fonctions de 3 ou un plus grand nombre de variables, on a identiquement
\[\Omega(FF')=0.\]
Or, considérons \(F_1\), \(F_2\), \(\ldots\), \(F_i\), \(F_i'\), \((i+1)\) fonctions de \((i+1)\) variables; j'énonce le théorème suivant:
\[\begin{aligned} &\Omega(F_1F_2 \ldots F_{i-1}F_iF_i'\Sic{299}) \\ &=\Omega(F_1, F_2, \ldots, F_{i-1}, F_i)\times\Omega(F_1, F_2, \ldots, F_{i-1}, F_i') \\ &\times[\Omega(F_1, F_2, \ldots, F_i, F_i')]^2, \end{aligned}\]
où on peut remarquer que le dernier des trois facteurs est le carré d'un résultant. De plus, j'affirme que si les \(F\) deviennent fonctions de plus de \((i+1)\) variables, la quantité
\[\Omega(F_1F_2 \ldots F_{i-1}F_iF_i'\Sic{300})\]
s'évanouit identiquement. Mais je passe outre à un autre théorème sur les discriminants d'une fonction vue comme un \emph{quantic} de quantics dont j'ai eu occasion de me servir dans quelques recherches récentes sur le théorème de Newton pour la découverte des racines imaginaires.

Soit \(F\) une fonction rationnelle homogène et entière du degré \(m\) en \(\phi\) et \(\psi\), \(\phi\) et \(\psi\) étant elles-mêmes fonctions rationnelles homogènes et entières du degré \(\mu\) en \(x\) et \(y\). Servons-nous du symbole \(D\) pour désigner \emph{discrimination} par rapport à \(x\), \(y\), et de \(D'\) pour désigner la même chose par rapport à \(\phi\), \(\psi\); \(R\) sera le symbole du résultant par rapport à \(x\), \(y\), et \(J\) représentera la fonction \emph{jacobienne}
\[\frac{d\phi}{dx}\frac{d\psi}{dy}-\frac{d\phi}{dy}\frac{d\psi}{dx}.\]
Alors je trouve que
\[D(F)=[R(\phi, \psi)]^{m^2-2m}[D'(F)]^{\mu}R(F, J).\]
Dans le cas où \(\phi\), \(\psi\) sont des fonctions linéaires de \(x\), \(y\), \(R(F, J)\) devient égale à \([R(\phi, \psi)]^m\), et on retombe sur la formule connue pour les transformations linéaires
\[D_{x,y}F=[R(\phi, \psi)]^{m^2-m}D_{\phi,\psi}F.\] \NFolio{S2}{367}Quand \(F\) est une fonction symétrique par rapport à \(x\), \(y\), \(F\) sera une fonction homogène et entière de \((x^2+y^2)\) et de \(xy\), dont la jacobienne a pour racines \(\frac{x}{y}=\pm 1\), et conséquemment on voit que son discriminant prend la forme
\[I^2F(1, 1).F(1, -1).\]

Or, pour généraliser le théorème, soient \(F_1\), \(F_2\), \(\ldots\), \(F_{i-1}\), des fonctions homogènes et entières des degrés \(m_1\), \(m_2\), \(\ldots\), \(m_{i-1}\) des \(i\) quantités \(\phi_1\), \(\phi_2\), \(\ldots\), \(\phi_i\), dont chacune est une fonction homogène et entière de degré \(\mu\) en \(x_1\), \(x_2\), \(\ldots\), \(x_i\). Servons-nous de \(\Omega\) pour exprimer osculation par rapport à \(x_1\), \(x_2\), \(\ldots\), \(x_i\), \(\Omega'\) pour exprimer la même chose par rapport à \(\phi_1\), \(\phi_2\), \(\ldots\), \(\phi_i\), de \(J\) pour exprimer la jacobienne de \(\phi_1\), \(\phi_2\), \(\ldots\), \(\phi_i\) par rapport à \(x_1\), \(x_2\), \(\ldots\), \(x_i\), et soit
\[M=(m_1+m_2+\ldots+m_{i-1}-i)(m_1m_2 \ldots m_{i-1}).\]
Alors on aura l'identité suivante:
\[\begin{aligned} &\Omega(F_1, F_2, \ldots, F_{i-1}) \\ &=[\Omega(\phi_1, \phi_2, \ldots, \phi_i)]^M.[\Omega'(F_1, F_2, \ldots, F_{i-1})]^{\mu^{i-1}}.\Omega(F_1, F_2, \ldots, F_{i-1}, J). \end{aligned}\]

Il me semble qu'on peut reconnaître ici l'approche de la véritable aurore de cette science des formes dont on ne voit qu'une phase bornée et passagère dans la théorie des transformations linéaires. Les actions mutuelles des formes, les unes sur les autres, constituant une espèce de chimie algébrique, me paraît\Sic{301} le vrai but de cette science naissante.

\emph{P.S.} Il n'est pas inutile de remarquer qu'on peut donner une définition des osculants qui montre d'une manière immédiate leur identité avec les discriminants. Soient \(U_1\), \(U_2\), \(\ldots\), \(U_i\), \(i\) fonctions homogènes rationnelles et entières de \(n\) variables, et soit \(R\) le résultat de l'élimination de \((i-1)\) quelconques des variables entre les équations
\[U_1=0,\quad U_2=0,\quad \ldots,\quad U_i=0.\]
Alors l'osculant du système donné de fonctions \(U\) sera contenu comme facteur dans le discriminant de \(R\). De même on peut démontrer que si on combine ensemble \(i-k\) des équations \(U=0\) et si on prend \((k+1)\) de telles combinaisons, et si pour chaque combinaison on forme un résultant en éliminant les mêmes \(i-k-1\) variables, l'osculant du système donné sera contenu comme facteur dans l'osculant de ces \((k+1)\) résultants.

\UnitStart{70}{PAPER 70}{70. Addition à une Note insérée dans le Compte Rendu de la Séance précédente}
\NFolio{S2}{368}\PaperTitle{Addition à une Note insérée dans le Compte Rendu de la Séance précédente}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lviii}. (1864), p. 1130.}
\textsc{Dans} la Note que j'ai eu l'honneur de soumettre à l'Académie sur une extension de la théorie des résultants algébriques, on trouve la formule générale pour le degré de l'\emph{osculant} d'un système d'un nombre quelconque \(i\) de fonctions d'un nombre \(n\) quelconque de variables, et j'ai cité comme déjà connu le degré pour le cas de \(n=3\), \(i=2\), qui correspond à la condition de contact de deux courbes.

Je dois citer en même temps comme également connus les degrés de l'osculant pour les cas de \(n=4\), \(i=2\), et de \(n=4\), \(i=3\), c'est-à-dire les cas qui correspondent à deux surfaces qui se touchent et à trois surfaces qui se rencontrent en deux points consécutifs.

Les degrés des conditions pour ces cas ont été donnés dans un excellent article par M. Th. Moutard, dans les \emph{Nouvelles Annales de Mathématiques}, t. \textsc{xix}. ce que j'ignorais au moment où j'ai écrit la Note en question.

\UnitStart{71}{PAPER 71}{71. Addition à la Note sur une extension de la Théorie des Résultants algébriques}
\NFolio{S2}{369}\PaperTitle{Addition à la Note sur une extension de la Théorie des Résultants algébriques}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lviii}. (1864), pp. 1178--1180.}
\textsc{On} peut mettre la formule pour exprimer le degré d'un osculant de \(r\Sic{302}\) fonctions homogènes de \(n\) variables sous une forme très-simple qu'il importe de signaler.

En sous-entendant toujours par \(H_k(a,\penalty300  b,\penalty300  c,\penalty300  \ldots,\penalty300  l)\) la somme des puissances et des produits homogènes du degré \(k\) de \(a\), \(b\), \(c\), \(\ldots\), \(l\), c'est-à-dire le coefficient de \(\tau^k\) dans le développement en série de
\[\frac{1}{(1-a\tau)(1-b\tau) \ldots (1-l\tau)},\]
on verra sans aucune difficulté que la série donnée dans les \emph{Comptes rendus} du 13 juin pour \(\frac{1}{m_2m_3 \ldots m_i}G_1\) n'est autre chose que la quantité
\[H_{n-i}(\mu_1, \mu_1, \mu_2, \ldots, \mu_i),\]
de sorte qu'on aura en général
\[m_{\omega}G_{\omega}=\Pi(m).H_{n-i}[(m_1-1), (m_2-1), \ldots, (m_i-1), (m_{\omega}-1)],\]
où, dans la série écrite entre les crochets, \(m_{\omega}-1\) sera deux fois rencontré.

\NFolio{S2}{370}Pour les résultants, \((n-i)\) étant zéro, on trouve
\[m_{\omega}G_{\omega}=\Pi(m).\]
Pour les discriminants, \(n-i=n-1\) et \(G\) devient égal à
\[H_{n-1}[(m-1), (m-1)]=n(m-1)^{n-1}.\]

J'apprends de la part de M. Salmon qu'il y a grand nombre d'années qu'il a trouvé le degré des osculants pour le cas de deux courbes; il paraît donc que je me trompais en attribuant cette détermination (qui de plus n'offre aucune difficulté) à M. Cayley.

\UnitStart{72}{PAPER 72}{72. Sur la Théorie des racines réelles et imaginaires des équations du cinquième degré}
\NFolio{S2}{371}\PaperTitle{Sur la Théorie des racines réelles et imaginaires des équations du cinquième degré}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lix}. (1864), pp. 749--753.}
\textsc{On} sait la découverte faite par M. Hermite et insérée dans le tome \textsc{ix}. du \emph{Journal de Mathématiques de Cambridge et Dublin}. C'est là que M. Hermite a fait la belle observation, qu'aux conditions fournies par le théorème de Sturm on peut substituer des fonctions des invariants d'une forme binaire de degré impair quelconque, pour déterminer le nombre de ses racines réelles et imaginaires. De plus, M. Hermite, en suivant une marche toute particulière, a donné les \emph{criteria} actuels, qui servent à peu près pour distinguer entre les trois cas qui se présentent dans la considération des formes du cinquième degré, c'est-à-dire le cas où toutes les racines sont réelles, celui où trois seulement sont réelles et le cas où il n'y a qu'une seule réelle. Cependant ce grand travail avait laissé quelque chose à désirer; car pour remplir cet objet, M. Hermite a été conduit à se servir de cinq invariants, un du degré 4, un (le discriminant) du degré 8 et trois chacun du degré 12, tandis que la méthode de M. Sturm n'exige que l'emploi de quatre \emph{criteria}. De plus, le système de conditions donné par M. Hermite n'est pas absolument complet, mais laisse une certaine lacune à combler: je veux dire qu'il y a de certaines combinaisons de ses \emph{criteria} pour lesquelles il reste douteux si la forme possède cinq ou bien une seule racine réelle; c'était une omission dont M. Hermite avait conscience et qu'il aurait sans doute trouvé le moyen de remplir. En me pénétrant de l'esprit de la méthode de M. Hermite, mais en suivant une tout autre voie d'application, je suis parvenu à trouver la solution la plus générale de ce problème important sous une forme d'une simplicité qui ne laisse rien à désirer, et à laquelle aucun cas n'échappe. Dans cette solution, au lieu d'excéder le nombre des \emph{criteria} donnés par la méthode générale de M. Sturm, on se sert d'un de moins; en effet, en outre du discriminant, on n'a besoin que d'un invariant (le seul qui existe) du quatrième ordre et un du douzième ordre. Nommons \(D\) le discriminant de la forme \NFolio{S2}{372}proposée, \(J\) le discriminant de son covariant quadratique le plus simple multiplié par \(-4\), \(L\) le discriminant de son covariant cubique le plus simple multiplié par \(-27\), et de plus écrivons
\[\Lambda=J^3-2^{11}L;\]
\(J\), \(D\), \(\Lambda\) suffisent pour déterminer le caractère des racines selon la règle suivante:

\emph{Quand \(D\) est négatif, trois racines sont réelles, deux imaginaires.}

\emph{Quand \(D\) est positif, si \(J\) et \(\Lambda+\mu JD\) sont tous les deux négatifs, les racines seront toutes réelles; dans le cas contraire, une seule sera réelle.}

\(\mu\) est un paramètre numérique variable à volonté entre certaines limites que j'ai trouvées, mais que je n'ose rapporter, n'ayant pas les calculs sous mes yeux. Je crois cependant pouvoir affirmer en toute sûreté que ces limites sont ou 1, \(-2\), ou bien \(-1\), 2. Avec ces mêmes \emph{criteria} on peut aussi déterminer le caractère des racines dans le cas où \(D\) devient zéro, mais je n'entrerai pas ici dans ce détail.

La valeur \(\mu=-\frac{4}{5}\) ne sort pas des limites permises, et on trouvera que \(\Lambda-\frac{4}{5}JD\) s'exprime facilement en fonction des racines. Nommons-les \(a\), \(b\), \(c\), \(d\), \(e\) en désignant par \(K\) un certain coefficient numérique et positif, on aura
\[\begin{aligned} &\frac{4}{5}JD-\Lambda \\ &=K\Sigma[(a-b)^2(a-c)^2(b-c)^2(a-d)^4(a-e)^4(b-d)^4(b-e)^4(c-d)^4(c-e)^4]. \end{aligned}\]
De plus, en nommant \(q\) un autre multiplicateur numérique et positif, on aura
\[-J=q\Sigma[(a-b)^2(a-c)^2(b-c)^2(d-e)^4].\]
Posons
\[Q(d, e)=(a-b)^2(a-c)^2(b-c)^2(d-e)^4.\]
Alors, pour distinguer entre le cas où il n'y a pas de racines imaginaires et le cas où il y en a quatre (les seuls qui se présentent quand \(D\) est positif), la règle donnée ci-dessus conduit à l'observation que si les racines ne sont pas toutes réelles et si \(D\) est positif, \(\Sigma Q(d, e)\) et \(\Sigma\frac{1}{Q(d, e)}\) ne peuvent pas rester tous les deux positifs. Dans le cas contraire il est évident que \(\Sigma Q\) et \(\Sigma\frac{1}{Q}\) sont tous les deux positifs. J'ajouterai quelques mots sur la marche que j'ai suivie pour obtenir ces résultats. Je démontre qu'en général la forme \((x, y)^5\) peut être réduite par des substitutions linéaires et réelles à l'expression \(au^5+bv^5+cw^5\), où \(w\) est une fonction linéaire et réelle de \(x\), \(y\); \(u\), \(v\) des fonctions linéaires, mais pas nécessairement réelles, et où de plus \(u+v+w=0\). Le cas d'exception, c'est celui où le covariant cubique du troisième ordre par rapport aux coefficients (dit le \emph{canonisant}) \NFolio{S2}{373}contient des racines égales ou bien s'évanouit. Dans ce cas, sauf la supposition de trois racines égales et quand, conséquemment, tous les invariants s'évanouissent, la proposée se réduit par des substitutions linéaires à la forme de Jerrard \(ax^5 + exy^4 + fy^5\). De là on conclut facilement que, étant donnés \(J\), \(D\), \(L\) (pourvu qu'on n'ait pas en même temps \(J = 0\), \(D = 0\), \(L = 0\)), le caractère des racines, quant à la distinction entre le réel et l'imaginaire, est absolument déterminé, et de plus que \(J\), \(D\), \(L\), non-seulement doivent être réels, mais encore (comme l'a remarqué le premier mon devancier M. Hermite) doivent satisfaire à une certaine condition d'inégalité, c'est-à-dire qu'une certaine fonction (nommons-la \(G\)) de \(J\), \(D\), \(L\) doit rester toujours positive. Je prends \(J\), \(D\), \(L\) pour coordonnées d'un point dans l'espace. Alors la surface \(G = 0\) divisera l'espace en deux portions pour l'une desquelles (qu'on peut nommer \emph{la portion facultative}) tous les points correspondront à des familles d'équations avec des coefficients réels et dans l'autre (qu'on peut nommer \emph{la portion non facultative}) tous les points correspondront à des familles d'équations avec des coefficients conjugués. Ces deux portions d'espace sont exactement égales et contraires, étant disposées symétriquement par rapport à l'axe de \(D\). Cela étant, je trouve que la première (en faisant pour le moment abstraction du plan de \(D\)) se divise en trois régions. Toute la portion facultative au-dessous du plan de \(D\) constitue une seule région, tandis que la portion facultative au-dessus de ce plan se divise en deux régions qui se rencontrent dans la ligne où la surface \(G\) touche le plan de \(D\), c'est-à-dire la ligne parabolique
\[\Lambda = 0, \quad D = 0.\]

La condition qui fixe les limites de ces trois régions ou, si l'on veut, de ces trois circonscriptions limitrophes, c'est qu'on doit pouvoir passer dans une région donnée d'un point à un autre sans percer ni toucher le plan de \(D\). Cela étant ainsi, on démontre facilement que pour chaque région les familles des formes représentées par un point qui y est renfermé appartiennent à la même catégorie, quant au nombre de leurs racines réelles et imaginaires, et on assigne sans aucune difficulté son propre caractère radical à chaque région. En exprimant dans la langue de l'analyse les conditions qui servent pour déterminer à quelle région répond un système donné de valeurs de \(J\), \(D\), \(L\), on établit la règle donnée ci-dessus pour fixer le caractère des racines de la forme à laquelle ces trois invariants appartiennent. On devinera facilement comment le paramètre \(\mu\) vient s'offrir dans ces conditions: en effet,
\[\Lambda + \mu JD = 0\]
représente une surface qui, passant par la ligne limitrophe aux deux régions supérieures, ne passe par aucun point facultatif au-dessus du plan de \(D\), c'est-à-dire ne rencontre nulle part la surface \(G = 0\) au-dessus de ce plan.

\NFolio{S2}{374}Le perfectionnement que j'ai eu le bonheur d'ajouter ainsi à la découverte de mon confrère s'est offert à moi comme une conséquence (dans l'ordre subjectif des idées) du théorème que j'ai eu l'honneur déjà de publier dans les \emph{Comptes rendus} de cette année, et qui se rapporte à la limite du nombre des racines réelles de l'équation
\[\lambda_1 (x + c_1)^m + \lambda_2 (x + c_2)^m + \ldots + \lambda_i (x + c_i)^m = 0.\]

Dans cette équation, en supposant \(c_1\), \(c_2\), \(\ldots\), \(c_m\Sic{303}\) arrangés en ordre de leurs grandeurs et en écrivant la suite \(\lambda_1\), \(\lambda_2\), \(\ldots\), \(\lambda_i\), \((-1)^m \lambda_1\), le théorème consiste en ce que le nombre des racines réelles ne peut pas dépasser le nombre de changements de signe dans la suite; mais j'avais imposé la condition que \(m\) doit être un nombre entier et positif; cette dernière restriction au moins est superflue; le théorème reste vrai quand \(m\) est un nombre négatif, tout aussi bien comme quand il est positif. Cette extension suit comme conséquence immédiate d'un théorème algébrique qu'on peut établir sans aucune difficulté, mais que je ne me rappelle pas d'avoir jamais rencontré.

Soient \(f(x, y)\), \(\phi(x, y)\) deux fonctions homogènes quelconques en \(x\), \(y\); \(J\) la jacobienne de \(f\), \(\phi\), c'est-à-dire \(\frac{df}{dx}\frac{d\phi}{dy} - \frac{df}{dy}\frac{d\phi}{dx}\). Alors je dis qu'un nombre impair des racines de \(J\) sera compris entre chaque paire de racines réelles et consécutives de \(f\), comme évidemment aussi entre chaque paire de racines réelles et consécutives de \(\phi\), de sorte que le nombre des racines réelles de \(f\) ni de \(\phi\) ne peut excéder de plus d'une unité le nombre des racines réelles de \(J\). Si on prend \(\phi(x, y) = y\), on retombe sur le théorème d'algèbre élémentaire qui donne la disposition des racines réelles de \(f'x\) par rapport aux racines réelles de \(fx\).

\UnitStart{73}{PAPER 73}{73. Correction de la Note insérée dans les Comptes Rendus pour la séance du 7 Novembre}
\NFolio{S2}{375}\PaperTitle{Correction de la Note insérée dans les Comptes Rendus pour la séance du 7 Novembre}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lix}. (1864), pp. 944, 945.}
\textsc{Une} erreur assez grave, mais n'ayant nul rapport à l'objet principal de la communication mentionnée ci-dessus, s'est glissée dans le théorème donné vers sa fin. En supposant \(\phi\) et \(\psi\) deux fonctions homogènes et entières en \(x\), \(y\) et \(J\) leur jacobienne, j'ai affirmé qu'entre deux racines consécutives quelconques de \(\phi\) (comme aussi de \(\psi\)) se trouvera une racine ou un nombre impair de racines de \(J\). J'aurais dû dire qu'entre deux telles racines de \(\psi\) se rencontrera une racine ou un nombre impair de racines de \(\phi J\), et pareillement pour \(\phi\), \(\psi J\). En conséquence, l'extension que je m'imaginais avoir faite du théorème pour les équations de la forme \(\Sigma\lambda_i (x + c_i)^m\) au cas de \(m\) négatif n'aura pas lieu.

\UnitStart{76}{PAPER 76}{76. Note sur les conditions nécessaires et suffisantes pour distinguer le cas quand toutes les racines d'une équation du cinquième degré sont réelles}
\NFolio{S2}{482}\PaperTitle{Note sur les conditions nécessaires et suffisantes pour distinguer le cas quand toutes les racines d'une équation du cinquième degré sont réelles}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lx}. (1865), pp. 759--761.}
\textsc{Dans} une communication que j'ai eu l'honneur de faire précédemment à l'Académie, j'ai donné la définition de trois invariants appartenant à une forme binaire du cinquième degré, que j'ai nommés \(J\), \(D\), \(L\), \(D\) étant le discriminant.

Quant à \(J\) et \(L\), il y a une autre méthode très-nette qui suffit pour les définir.

Si on suppose la fonction donnée mise sous la forme
\[(ax+by)^5+(cx+dy)^5+(ex+fy)^5,\]
et si on écrit
\[(ad-bc)^5=A, \quad (cf-de)^5=B, \quad (eb-fa)^5=C,\]
on aura
\[\begin{aligned} J&=A^2+B^2+C^2-2AB-2AC-2BC, \\ L&=A^2B^2C^2. \end{aligned}\]
Avec \(J\) et \(L\) on forme un nouvel invariant que j'ai nommé \(\Lambda\), tel que \(\Lambda=2^{11}L-J^3\).

Alors, quand \(D\) est positif, on sait que les conditions nécessaires et suffisantes pour que toutes les racines soient réelles, sont que \(J\) et \(\Lambda+\mu JD\) soient tous les deux négatifs, \(\mu\) étant une quantité numérique choisie à volonté, pourvu qu'elle ne sorte pas de l'intervalle compris entre les deux limites 1 et \(-2\).

On voit donc (chose jusqu'ici inouïe dans les recherches de cette nature) que l'un des trois \emph{criteria} est variable entre des limites fixes.

Mais on se forme une idée beaucoup trop restreinte de la nature de cette indétermination en se bornant aux invariants (tels que \(\Lambda\)) du douzième degré par rapport aux coefficients de la fonction donnée pour servir ainsi comme troisième critérium.

Au lieu de \(\Lambda+\mu JD\), on peut substituer une fonction rationnelle et entière quelconque de \(J\), \(K\), \(L\), \(K\) étant la quantité \(A^2BC+AB^2C+ABC^2\) \NFolio{S2}{483}homogène par rapport à \(J\), \(K^{\frac{1}{2}}\), \(L^{\frac{1}{3}}\), à savoir \(F(J, K, L)\), pourvu que certaines conditions soient satisfaites que je vais donner. Écrivons
\[J=\theta^2-4\theta, \quad K=\theta^2+2\theta, \quad L=\theta^2,\]
alors \(F\) devient une fonction de \(\theta\), et les conditions nécessaires et suffisantes pour que \(F\) (pris avec le signe convenable) soit un bon troisième critérium (comme remplaçant de \(\Lambda\)) sont les suivantes, qu'en écartant toutes les racines de \(F\), qui se répètent un nombre pair de fois, une des restantes est égale à \(-4\), mais nulle autre ne sort des limites 0 et 12.

Ainsi, par exemple, on peut se servir (comme critérium) d'un invariant du seizième degré par rapport aux coefficients, dans lequel il entrera deux paramètres variables, et on tombe sur une question très-intéressante d'Algèbre pour trouver les conditions auxquelles ces deux paramètres doivent être assujettis pour que l'invariant soit bon comme critérium, problème qui se résout par des considérations géométriques et sur lequel je prendrai quelque autre occasion de revenir. Comme exemple de la manière de mettre à l'épreuve un critérium quelconque donné, je prendrai la fonction trouvée par M. Hermite par une méthode particulière à lui qu'il a eu la grande bonté de me communiquer.

Cette fonction, exprimée dans ma notation, est
\[18L^2-JKL-K^3;\]
en faisant les substitutions dont j'ai parlé, cette quantité devient
\[-2\theta^3(\theta^3+2\theta^2-7\theta+4)=-2(\theta+4)(\theta-1)^2\theta^3,\]
où on voit qu'il existe une racine \(-4\) et que les autres racines d'une multiplicité impaire, c'est-à-dire celles qui appartiennent au facteur \(\theta^3\), ne sortent pas des limites 0, 12.

De même, on peut démontrer plus généralement que
\[(2L^2-K^3)+\mu(16L^2-JKL)\]
sera bon comme critérium, pourvu que \(\mu>-\frac{1}{9}\).

Par exemple, en mettant \(\mu=1\), on retombe sur le critérium de M. Hermite: en mettant \(\mu=0\), on trouve comme critérium \(2L^2-K^3\), et en mettant \(\mu=\infty\), on trouve \(16L^2-JKL\), équivalant au seul facteur \(16L-JK\), qui à son tour peut s'exprimer sous la forme
\[\frac{\Lambda+JD}{128}\text{ (car }D=J^2-128K);\]
on reconnaît immédiatement que 1 étant compris, comme cas extrême, entre les limites 1 et \(-2\), \(\Lambda+JD\) et conséquemment \(16L-JK\) doit être bon comme critérium.

On comprend aisément que la forme \((2L^2-K^3)+\mu(16L^2-JKL)\), avec \(\mu>-\frac{1}{9}\), n'est qu'une solution particulière du problème de trouver le critérium le plus général du degré 24 dans les coefficients, lequel contiendra 5 paramètres variables, c'est-à-dire 2 moins que le nombre des compositions du nombre 6 qu'on peut effectuer avec les éléments 1, 2, 3.

\UnitStart{77}{PAPER 77}{77. Théorème d'Arithmétique}
\NFolio{S2}{484}\PaperTitle{Théorème d'Arithmétique}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lx}. (1865), pp. 1011--1012.}
\textsc{Soit} \(F(a,\penalty300  b,\penalty300  c,\penalty300  d)\) le représentant de la quantité
\[a^2d^2+4ac^3+4db^3-3b^2c^2-6abcd;\]
soient \(b\), \(c\) deux quantités \emph{positives} qui satisfont à l'équation
\[F(a, b, c, d)=0;\]
écrivons l'équation cubique en \(x\)
\[F(a, x, c, d)=0,\]
et soient \((b, b_1)\) les deux racines positives de cette équation. De même écrivons
\[F(a, b_1, x, d)=0,\]
et soient \((c, c_1)\) ses deux racines positives; posons semblablement
\[F(a, x, c_1, d)=0,\]
dont \((b_1, b_2)\) sont les deux racines positives, et ainsi de suite; on obtiendra de cette façon deux séries infinies \(b\), \(b_1\), \(b_2\), \(b_3\ldots\); \(c\), \(c_1\), \(c_2\ldots\).

Or je dis: \(1^{\text{o}}\) que si \(b\) est plus grand que \(b_1\), chacune des deux séries sera constamment décroissante, et si au contraire \(b\) est moindre que \(b_1\), chacune sera constamment croissante. De plus, je dis: \(2^{\text{o}}\) que dans ces deux cas les quantités \(b\) tendront vers \({}^3\surd(a^2d)\), et les quantités \(c\) vers \({}^3\surd(ad^2)\) comme limite. Nommons \({}^3\surd(a^2d)-b_n=\beta_n\), \({}^3\surd(ad^2-c_n)\Sic{437}=\gamma_n\). Je dis: \(3^{\text{o}}\) qu'en même temps que \(\beta_n\) et \(\gamma_n\) deviennent infiniment petits quand \(n\) est infini, les différences \(\beta_n-\gamma_n\), \(\beta_n-\beta_{n-1}\), \(\gamma_n-\gamma_{n-1}\) deviendront infiniment petites par rapport à \(\beta_n\) et \(\gamma_n\).

On remarquera que \(F(a,\penalty300  b,\penalty300  c,\penalty300  d)\) est un discriminant binaire du troisième ordre. Il y a un théorème général analogue pour le discriminant binaire d'un ordre quelconque.

\UnitStart{78}{PAPER 78}{78. Rectification et démonstration d'un Théorème d'Arithmétique donné dans le Compte Rendu du 15 mai}
\NFolio{S2}{485}\PaperTitle{Rectification et démonstration d'un Théorème d'Arithmétique donné dans le Compte Rendu du 15 mai}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lx}. (1865), pp. 1121--1125.}
\textsc{Une} erreur s'est glissée dans l'énoncé que j'ai eu l'honneur de donner tout récemment dans les \emph{Comptes rendus}; je me hâte de la corriger en ajoutant en même temps la démonstration du théorème auquel il se rapporte.

Considérons l'équation cubique
\[\phi u=au^3+3bu^2+3cu+d=0.\]
Supposons \(a\), \(b\), \(c\), \(d\) tous positifs. Il est évident que si les racines sont toutes réelles et distinctes, on peut faire varier à volonté d'une quantité infinitésimale ou \(b\) ou \(c\), sans que les racines cessent d'être réelles. Mais quand \(\phi\) possède deux racines égales \(\rho\), en faisant
\[\phi u+3\delta b.u^2=0,\]
pour déterminer si les racines sont ou non toutes réelles, il faut considérer l'équation
\[\phi''\rho.\frac{(d\rho)^2}{2}+3\delta b.\rho^2=0,\]
et les racines resteront réelles ou non, selon que \(-\phi''\rho\) et \(\delta b\) auront les mêmes signes ou des signes contraires. De même, la réalité des racines de l'équation
\[\phi u+3\delta c.u=0\]
dépend de la circonstance que \(-\phi''\rho\) et \(\delta b\Sic{438}.\rho\) aient ou non les mêmes signes, c'est-à-dire, puisque \(\rho\) est nécessairement négatif, dans le cas où \(\phi u\) possède deux racines égales, il sera toujours possible, ou en diminuant infiniment peu \(b\) ou en diminuant infiniment peu \(c\), de conserver la réalité des trois racines. Si en diminuant \(b\) cela a lieu, il n'en sera pas de même quand on diminue \(c\), et \emph{vice versâ}, c'est-à-dire en diminuant une des quantités \(b\), \(c\), par exemple \(b\), et en augmentant l'autre \(c\), les racines restent réelles; au contraire, en augmentant \(b\) et en diminuant \(c\), deux des racines deviennent imaginaires.

J'ai supposé que deux seulement des racines de \(\phi\) sont égales; si toutes trois sont égales, la chose marche autrement, car dans ce cas on \NFolio{S2}{486}aura nonseulement \(\phi\rho=0\), \(\phi'\rho=0\), mais aussi \(\phi''\rho=0\), et en faisant varier en même temps \(b\) et \(c\), on trouve
\[\phi'''\rho.\frac{(\delta\rho)^3}{6}+3\delta b.\rho^2+3\delta c.\rho=0.\]
Donc, en faisant ou \(\delta b=0\) ou \(\delta c=0\), il serait impossible d'empêcher que deux des trois racines deviennent imaginaires. Afin de conserver la réalité de ces trois racines, il faut prendre \(\delta b.\rho+\delta c=\theta\), où \(\theta\) est ou zéro ou une quantité infinitésimale d'un certain degré \(i\) \emph{au moins}, par rapport à \(\delta b\) ou \(\delta c\); alors la réalité de ces racines dépendra de la circonstance que \(2\delta b.\rho+\delta c\) soit du signe contraire à \(\phi'''\rho\), c'est-à-dire négatif, ainsi donc \(\delta c\), et conséquemment \(\delta b\) sera positif, et en même temps \(\frac{\delta b}{\delta c}\rho+1\) infiniment près de zéro.

Or, commençons avec l'équation \(\phi u=0\), en possession de deux racines réelles\Sic{439}, et supposons que c'est \(b\) qu'on peut diminuer sans introduire des racines imaginaires: allons toujours en diminuant \(b\) tant que cela sera possible, c'est-à-dire jusqu'à ce que \(\phi u\) ait deux racines égales; à cet instant, on ne peut plus diminuer \(b\), mais on peut diminuer \(c\) sans perdre de racines réelles, et le diminuer jusqu'à ce que deux des racines deviennent égales; alors il faut recommencer avec \(b\), et ainsi de suite pour \(c\) et \(b\) tour à tour. Je dis qu'en continuant ces opérations, ni \(b\) ni \(c\) ne peut devenir zéro, car dans ce cas on sait que l'équation en \(u\) ne pourrait avoir qu'une seule racine réelle, il faut en effet se rappeler que quand \(b\) deviendrait zéro, \(c\) serait positif, et \emph{vice versâ}. De plus, il est évident, les variations de \(b\) et \(c\) n'étant pas simultanées, qu'on ne peut pas tomber \emph{exactement} sur le cas de trois racines réelles\Sic{440}. Donc, en commençant avec \(b\) et \(c\), on tombe sur une série double prolongée à l'infini \(bc\), \(b_1c_1\), \(b_2c_2\), \(b_3c_3,\ldots\), telle, que tous les \(b\) décroissent et tous les \(c\) décroissent, mais sans que ou \(b\) ou \(c\) dépasse jamais une certaine limite fixe pour l'une et pour l'autre. J'ai supposé que c'était \(b\) qui commençait à décroître; si \(b\) ne peut pas être diminué, on sera nécessairement en droit de commencer avec \(c\), et on trouvera la série double
\[cb, \quad {}_1c{}_1b, \quad {}_2c{}_2b,\ldots.\]
Ainsi on voit qu'on peut toujours former deux paires de séries
\[\begin{array}{ll} b, b_1, b_2, b_3, \ldots, & c, c_1, c_2, \ldots, \\ c, {}_1c, {}_2c, {}_3c, \ldots, & b, {}_1b, {}_2b, \ldots, \end{array}\]
et que l'équation
\[au^3+3xu^2+3yu+d=0\]
aura deux racines réelles\Sic{441} quand
\[x=b_i, \quad y=c_i,\]
ou bien
\[x=b_{i+1}, \quad y=c_{i+1}\Sic{442},\] \NFolio{S2}{487}et aussi quand
\[x={}_ib, \quad y={}_ic,\]
ou bien
\[x={}_ib, \quad y={}_{i+1}c.\]

Dans l'une des deux paires de séries les \(b\) et les \(c\) croîtront, comme il est facile de démontrer, sans limite; dans l'autre paire, il y aura une limite pour les \(b\) et une limite pour les \(c\), vers lesquelles ces quantités tendent continuellement.

La condition que \(au^3+3xu^2+3yu+d=0\) ait deux racines égales sera
\[a^2d^2+4ay^3+4dx^3-3x^2y^2-6adxy=0,\]
disons \(F(x, y)=0\).

En supposant cette équation satisfaite par les valeurs positives \(x=b\), \(y=c\), pour obtenir la première paire de séries, on écrit:
\[\begin{array}{llll} F(x, c)=0, & \text{qui donnera } & x=b, x=b_1, & b_1\text{ étant positif,} \\ F(b_1, y)=0, & \text{qui donnera } & y=c, y=c_1, & c_1\text{ étant positif,} \\ F(x, c_1)=0, & \text{qui donnera } & x=b_1, x=b_2, & b_2\text{ étant positif,} \end{array}\]
et ainsi de suite. De cette manière, on peut trouver les séries \(b\), \(b_1\), \(b_2, \ldots\), \(c\), \(c_1, \ldots\), et semblablement l'autre paire.

De plus, on remarquera que ces séries se développent par le moyen de la solution d'équations quadratiques, car dans les équations cubiques \(F(x, A)=0\), ou \(F(B, y)=0\), dont il est question, une des racines est toujours connue d'avance.

Il reste seulement à fixer la valeur de la limite pour chaque série décroissante, ce qui est bien facile. Car si \(b_n\) diffère infiniment peu de \(b_{n+1}\), c'est que deux racines de \(F(x, c_n)\) seront infiniment près l'une de l'autre, c'est-à-dire que le discriminant de \(F\) sera infiniment voisin de zéro.

Or le discriminant du discriminant
\[a^2d^2+4ac^3+4db^3-3b^2c^2-6abcd\]
par rapport à \(b\), on le trouve facilement (à un facteur positif numérique près) égal à \((ad^2-c^3)^3\); donc la limite de \(c_n\), quand \(n\) devient infini, sera nécessairement \({}^3\surd(ad^2)\); de même, la valeur limite de \(b_n\) sera \({}^3\surd(a^2d)\), de sorte que, comme on aurait pu le deviner \emph{à priori}, la fonction limite de \(\phi u\) est la forme pour laquelle toutes ces trois racines deviennent égales.

Ainsi on voit que les valeurs limites des \(b\) et des \(c\) sont indépendantes de la valeur initiale de l'une ou de l'autre. On voit aussi que par ce théorème on se trouve approcher continuellement de la racine cubique d'un nombre quelconque donné et de son carré \emph{sans tâtonnement} et sans autre procédé que l'extraction de la racine positive d'une suite infinie d'équations \emph{quadratiques.} Pour cela, tout ce qui est nécessaire est de commencer avec l'équation
\[\phi u=(u+\lambda)^2\left(u+\frac{D}{\lambda^2}\right),\] \NFolio{S2}{488}\(\lambda\) étant arbitraire. Cela donnera
\[a=1, \quad d=D, \quad b=2\lambda+\frac{D}{\lambda^2}, \quad c\Sic{443}=\lambda^2+\frac{2D}{\lambda}.\]
Alors l'une ou l'autre des deux paires de séries, commençant avec les valeurs données pour \(b\), \(c\), aura nécessairement \({}^3\surd(D)\), \({}^3\surd(D^2)\) pour limites respectives.

Puisque \(b\) et \(c\) décroissent continuellement vers leurs limites respectives, on voit que le théorème suppose que quand l'équation
\[a^2d^2+4ac^3+4db^3-6abcd-3b^2c^2=0\]
est satisfaite par des valeurs positives \(a\), \(b\), \(c\), \(d\), on aura nécessairement
\[b>{}^3\surd(a^2d), \quad c>{}^3\surd(ad^2).\]
Cela se confirme très-simplement. Car en traitant cette équation comme une équation en \(b\), puisqu'une racine positive existe, toutes les racines seront réelles; donc le discriminant par rapport à \(b\) sera négatif, c'est-à-dire \((ad^2-c^3)^3\) sera négatif; conséquemment \(c^3>ad^2\), et de même on démontre que \(b^3>a^2d\).

A l'aide des principes expliqués plus haut, on démontre sans difficulté qu'en supposant \({}^3\surd(a^2d)\), \({}^3\surd(ad^2)\) les limites de \(b_n\) et \(c_n\), quand on écrit
\[\beta_n={}^3\surd(a^2d)-b_n, \quad \gamma_n={}^3\surd(ad^2)-c_n,\]
\(\frac{\beta_{n+1}-\beta_n}{\beta_n}\), \(\frac{\gamma_{n+1}-\gamma_n}{\gamma_n}\) seront tous les deux infiniment petits quand \(n\) devient infini; et, de plus, \(\frac{{}^3\surd(d)\beta_n-{}^3\surd(a)\gamma_n}{\beta_n\text{ ou }\gamma_n}\) sera infiniment petit sous la même supposition.

Je prends la liberté d'ajouter que le théorème ici donné ressort tout naturellement d'une étude approfondie que j'ai eu récemment occasion de faire sur les conditions que la variation d'une fonction rationnelle doit remplir pour qu'elle n'amène pas une perte de racines réelles. C'est M. Hermite qui, à ce qu'il me paraît, a été le premier à se servir du grand principe de la variation des coefficients pour l'étude de la nature des formes algébriques. En poursuivant cette théorie dans ses détails, j'ai déjà réussi avec son aide à établir le théorème de Newton pour la découverte de racines imaginaires jusqu'au septième degré inclusivement, et il est bien probable que dans un court délai on réussira (moi ou quelque autre) à établir ce grand théorème dans toute sa généralité pour les équations d'un degré quelconque.

\UnitStart{79}{PAPER 79}{79. Sur les limites du Nombre des racines réelles des équations algébriques}
\NFolio{S2}{489}\PaperTitle{Sur les limites du Nombre des racines réelles des équations algébriques}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lx}. (1865), pp. 1261--1263.}
\textsc{J'ai} l'honneur de soumettre à l'Académie un théorème que j'ai tout récemment réussi à établir par une analyse des plus simples. On verra qu'il comprend comme cas particulier le célèbre théorème de Newton qui, donné sans preuve par son auteur, n'a pas été démontré jusqu'à ce jour, nonobstant les efforts des Maclaurin, des Waring et des Euler. Soit \(fx\) une fonction rationnelle et entière de \(x\). Soit \(c_0\), \(nc_1\), \(\frac{1}{2}n(n-1)c_2, \ldots\), \(c_n\) les coefficients des puissances successives de \(x\) dans \(f(x+p)\). Écrivons
\[C_0=c_0^2, \quad C_1=c_1^2-c_0c_2, \quad C_2=c_2^2-c_1c_3, \ldots, C_n=c_n^2.\]
Alors on peut dire qu'à chaque petite lettre \(c_r\) est associée une grande lettre \(C_r\), et de même à chaque succession \(c_r\), \(c_{r+1}\) de petites lettres est associée une succession de grandes lettres \(C_r\), \(C_{r+1}\). Quand ces successions forment toutes deux des permanences, c'est-à-dire quand les produits \(c_r.c_{r+1}\) et \(C_r.C_{r+1}\) sont tous les deux positifs, on peut dire que la succession composée \(\begin{pmatrix} c_rc_{r+1} \\ C_rC_{r+1} \end{pmatrix}\) forme une double permanence; et en prenant de cette sorte toutes les successions simultanées fournies par ces deux suites, il y aura un certain nombre de ces permanences qu'on peut nommer le nombre de permanences doubles propres à \(p\).

\emph{Or, je dis qu'en supposant \(p\) plus grand que \(q\), la différence entre le nombre des permanences doubles propres à \(p\) et le nombre de ces permanences propres à \(q\) ne sera jamais négative, et de plus elle fournira une limite supérieure au nombre de racines réelles comprises entre \(p\) et \(q\).}

Si l'on prend \(p\) égal à zéro et \(q\) égal à \(-\infty\), il est évident que le nombre de permanences doubles propre à \(-\infty\) est zéro, car toutes les successions simples dans \(f(-\infty)\) sont des variations.

\NFolio{S2}{490}Ainsi, en donnant aux coefficients de \(fx\), disons \(c_0\), \(c_1\), \(c_2, \ldots\), \(c_n\), le nom de \emph{suite cartésienne}, et à \(C_0\), \(C_1\), \(C_2,\ldots\), \(C_n\), formés de la manière décrite plus haut, celui de \emph{suite newtonienne} appartenant à \(fx\), on peut affirmer que le nombre des racines négatives dans une équation a pour limite supérieure le nombre des permanences doubles fournies par la combinaison de la suite cartésienne avec la suite newtonienne; et conséquemment, en changeant \(x\) en \(-x\), on voit également que le nombre des racines positives de la même équation aura pour limite supérieure le nombre des successions simultanées composées d'une permanence newtonienne associée à une variation cartésienne. C'est là, en d'autres termes, le théorème complet de Newton, comme on peut le vérifier en consultant l'\emph{Arithmétique universelle.}

On voit facilement que, pour la forme \(f(x+p)\), les éléments \(c_0\), \(c_1, \ldots\), \(c_n\), au moyen desquels on forme \(C_0\), \(C_1, \ldots\), \(C_n\), ne sont autre chose (pris en ordre inverse) que les quantités
\[fp, \quad \frac{f'p}{n}, \quad \frac{f''p}{n(n-1)}, \quad \frac{f'''p}{n(n-1)(n-2)}, \ldots, \frac{f^{(n)}p}{n(n-1)\ldots 1};\]
mais on n'est nullement borné à cette suite déterminée de valeurs pour les éléments. Je trouve qu'on peut prendre pour éléments un système de multiples numériques de \(fp\), \(f'p\), \(f''p, \ldots\) dans lesquels il entre deux paramètres arbitraires, dont l'un cependant est limité par la grandeur de \(n\). Par exemple, on peut prendre tout simplement pour les deux séries
\[\begin{array}{llll} fp, & f'p, \ldots, & f^{(n-1)}p, & f^{(n)}p, \\ Tp, & T_1p, \ldots, & T_{n-1}p, & T_np, \end{array}\]
où \(T_rp\) signifie
\[(f^{(r)}p)^2-f^{(r-1)}p.f^{(r+1)}p.\]

Alors le nombre de permanences double\Sic{444} dans ces deux suites, moins le nombre semblable quand on écrit \(q\) pour \(p\), donnera comme auparavant une limite supérieure au nombre des racines réelles de \(fx\) compris\Sic{445} entre \(p\) et \(q\): et l'on doit remarquer que quelquefois l'une des méthodes et quelquefois l'autre donnera la meilleure limite, excepté pour les cas de \(n=2\) et \(n=3\), cas où la première méthode est toujours préférable.

Ainsi l'on voit qu'on peut substituer à la règle de Fourier une règle où les fonctions qu'il emploie sont associées à des combinaisons quadratiques d'elles-mêmes, formant deux systèmes dont l'un est effectivement fixe, l'autre variable. Je n'entre pas dans les détails sur la loi de variabilité, parce que mon seul but, en faisant cette communication, est de faire connaître les principes sur lesquels repose la démonstration du théorème de Newton, démonstration qui a, depuis près\Sic{446} deux siècles, échappé aux recherches des géomètres.

\UnitStart{80}{PAPER 80}{80. Théorème d'Algèbre élémentaire}
\NFolio{S2}{491}\PaperTitle{Théorème d'Algèbre élémentaire\Sic{447}}
\SourceLine{\emph{Comptes Rendus de l'Académie des Sciences}, \textsc{lxi}. (1865), pp. 282--283.}
\textsc{Je} demande la permission d'ajouter l'énoncé exact du théorème général auquel (sans le préciser) allusion a été faite dans les \emph{Comptes rendus} de la séance du 19 juin dernier.

Désignons une quelconque des quatre combinaisons de signes
\[\begin{matrix} + & + \\ + & + \end{matrix} \quad \begin{matrix} + & + \\ - & - \end{matrix} \quad \begin{matrix} - & - \\ + & + \end{matrix} \quad \begin{matrix} - & - \\ - & - \end{matrix}\]
par le mot \emph{double permanence}, et une quelconque des combinaisons
\[\begin{matrix} + & - \\ + & + \end{matrix} \quad \begin{matrix} + & - \\ - & - \end{matrix} \quad \begin{matrix} - & + \\ + & + \end{matrix} \quad \begin{matrix} - & + \\ - & - \end{matrix}\]
par le mot \emph{varia permanence.}

Soit \(fx=0\) une équation algébrique du degré \(n\); \(\nu\) une quantité réelle qui n'est pas comprise \emph{en dedans} des limites 0, \(-n\) (bien entendu que les limites elles-mêmes ne sont pas exclues). Que \(f^rx\) représente la quantité \(\frac{d^r}{dx^r}fx\); \(G_rx\) la quantité
\[(f^rx)^2-\frac{\nu+r-1}{\nu+r}f^{r-1}x.f^{r+1}x.\]
Formons la progression simultanée
\[\left.\begin{array}{llll} fx, & f^1x, & f^2x, \ldots, & f^nx; \\ Gx, & G_1x, & G_2x, \ldots, & G_nx. \end{array}\right\} \tag{P}\]

Alors je dis: \(1^{\text{o}}\) qu'en faisant \(x\) croître de \(\lambda\) jusqu'à \(\mu\), le nombre de doubles permanences dans (P) ne peut pas décroître, et que le nombre de \emph{varia} permanences ne peut pas croître;

\(2^{\text{o}}\) Que le nombre des racines réelles de \(fx\) comprises entre \(\lambda\) et \(\mu\) ne peut excéder ni le nombre des doubles permanences gagnées, ni le nombre des \emph{varia} permanences perdues par (P) quand \(x\) passe de \(\lambda\) à \(\mu\).

\NFolio{S2}{492}\(3^{\text{o}}\) On peut ajouter que la différence entre le premier et le second ou entre le premier et le troisième de ces nombres sera toujours un nombre \emph{pair.}

Pour retrouver le théorème de Newton donné dans le chapitre intitulé \emph{De formâ æquationis}, dans l'\emph{Arithmétique universelle}, en tant qu'il se rapporte à la limite du nombre des racines négatives de \(fx\), on prend \(\nu=-n\), \(\lambda=-\infty\), \(\mu=0\), et on fait le compte des doubles permanences gagnées; en tant qu'il se rapporte à la limite du nombre des racines positives, on prend \(\nu=-n\), \(\lambda=0\), \(\mu=\infty\), et on fait le compte des \emph{varia} permanences perdues. Ainsi on obtient une règle qui est en effet identique avec celle de Newton, savoir: qu'en écrivant
\[fx=ax^n+nbx^{n-1}+\frac{1}{2}n(n-1)cx^{n-2}+\ldots,\]
la progression simultanée
\[\left.\begin{array}{llll} a, & b, & c, \ldots, & l, \\ a^2, & b^2-ac, & c^2-bd, \ldots, & l^2 \end{array}\right\} \tag{Q}\]
fournit, par ses doubles permanences et par ses \emph{varia} permanences, des limites au nombre des racines négatives et positives respectivement de \(fx\).

J'ajoute qu'en écrivant \(fx\) dans la forme beaucoup plus générale
\[ax^n+\frac{\nu}{i+1}bx^{n-1}+\frac{\nu(\nu+1)}{(i+1)(i+2)}cx^{n-2}+\frac{\nu(\nu+1)(\nu+2)}{(i+1)(i+2)(i+3)}dx^{n-3}+\ldots,\]
ou bien sous la forme
\[ax^n-\frac{\nu}{i+1}bx^{n-1}+\frac{\nu(\nu+1)}{(i+1)(i+2)}cx^{n-2}-\frac{\nu(\nu+1)(\nu+2)}{(i+1)(i+2)(i+3)}dx^{n-3}+\ldots,\]
selon que \(\nu\) est positif ou négatif, alors, pourvu que \(i\) soit un entier positif et \(\nu\) une quantité réelle quelconque qui n'est pas comprise \emph{en dedans} des limites \(i\), \(-n\), la progression (Q) sert toujours à limiter, comme auparavant, le nombre total des racines négatives et positives de \(fx\).

Comme corollaire particulier on déduit que, sous les conditions supposées, la fonction hypergéométrique
\[x^n+\frac{\nu}{i+1}x^{n-1}+\frac{\nu(\nu+1)}{(i+1)(i+2)}x^{n-2}+\frac{\nu(\nu+1)(\nu+2)}{(i+1)(i+2)(i+3)}x^{n-3}+\ldots\]
(sauf le cas où, \(\nu\) étant \(-n\) et \(i\) étant 0, cette fonction devient une puissance exacte) ne peut jamais avoir plus d'une seule racine réelle.

\UnitStart{85}{PAPER 85}{85. Observations sur un Article de M. Poulain}
\NFolio{S2}{514}\PaperTitle{Observations sur un Article de M. Poulain}
\SourceLine{\emph{Les Mondes}, \textsc{xi}. (1866), pp. 435--437.}
\textsc{C'est} avec une vive satisfaction que j'ai trouvé dans \emph{les Mondes} le compte rendu fait par M. Poulain de mon travail sur le théorème de Newton. Je m'estime fort heureux d'avoir rencontré dans le savant membre de la compagnie de Jésus un interprète aussi fidèle. L'exposition ne laisse rien à désirer en fait de précision et de clarté. Permettez-moi de prendre moi-même la parole dans votre journal, pour ajouter quelques nouveaux développements propres à faire voir toute l'étendue de la théorie en question.

Et tout d'abord, ne voulant pas m'attribuer ce qui appartient à autrui, je tiens à faire remarquer que le théorème nommé par moi \emph{Newton's complete rule} a été donné par Newton lui-même. Je l'appelle ainsi pour le distinguer de l'autre, que je nomme par opposition \emph{Newton's incomplete rule}. C'est ce dernier théorème seul qui a occupé l'attention de Maclaurin, Waring, Euler, et de tous les autres auteurs qui ont voulu traiter cette question. Voilà pourquoi on l'a désigné de préférence sous le nom de \emph{théorème de Newton}. Newton commence par énoncer la règle imparfaite qui, suivant la remarque de M. Poulain, n'est que le corollaire du théorème premier. Mais après cet énoncé et quelques applications numériques, il ajoute le théorème dans sa forme complète. Il est très-curieux de remarquer comment ce théorème paraît se lier dans l'esprit de Newton au théorème de Descartes. Il semble avoir eu l'idée que, dans un certain sens transcendant, chaque variation de signes des coëfficients simples peut être regardée comme indiquant une racine positive, et chaque permanence, comme indiquant une racine négative. Seulement il distingue chacune de ces espèces de racines en réelles et imaginaires. Les racines \emph{positives-imaginaires} correspondent aux \emph{doubles-variations}, et les racines \emph{négatives-imaginaires} aux \emph{permanences-variations}.

\(2^{\circ}\). En consultant le \emph{syllabus} cité par M. Aug. Poulain, on trouvera que j'ai donné une démonstration rigoureuse du théorème \(2^{\text{e}}\), non-seulement pour le cas auquel se borne mon habile commentateur, c'est-à-dire le cas où \(\gamma_r\) désigne la fraction \(\frac{m - r + 1}{m - r}\), mais, en général, pour chaque valeur de \(\gamma_r\) qui satisfait à l'équation \(2 - \gamma_r = \frac{1}{\gamma_{r+1}}\) à la condition toutefois que \(\gamma_r\) reste \NFolio{S2}{515}positif pour toutes les valeurs de \(r\) comprises entre 1 et \(m\), ces limites étant exclues. Cela revient à dire qu'on peut poser \(\gamma_r = \frac{\mu - r + 1}{\mu - r}\), pourvu que \(\mu\) ait une valeur réelle quelconque, non comprise entre 0 et \(m\), mais pouvant d'ailleurs être une de ces valeurs limites. On voit donc qu'en réalité je démontre un théorème troisième, qui devient le deuxième si l'on attribue à \(\mu\) une de ses valeurs limites, la valeur \(m\).

Dans la troisième partie d'un travail inséré par moi dans les \emph{Philosophical Transactions} de l'année dernière, j'avais à traiter les caractères invariantifs qui servent à distinguer exactement les trois cas offerts par les équations du cinquième degré. Cette fois encore je suis tombé sur des formules renfermant un paramètre pouvant prendre des valeurs arbitraires entre certaines limites. Il y a là, en ce qui concerne les \emph{criteria}, un phénomène jusqu'alors inconnu dans les fastes de l'algèbre.

On trouvera un exemple de l'utilité du théorème troisième dans la partie mathématique de l'\emph{Educational Times} du mois d'avril de cette année.

\(3^{\circ}\). Il reste encore une remarque importante à faire sur l'application des théorèmes deuxième et troisième; c'est que, à la formule
\[pP(\mu) - pP(\lambda) = (\lambda, \mu) + 2K, \tag{$\beta$}\]
on doit ajouter la formule également importante
\[vP(\lambda) - vP(\mu) = (\lambda, \mu) + 2K', \tag{$\gamma$}\]
qui se déduit de la précédente quand on change \(x\) en \(-x\) dans l'équation donnée. Ces deux formules \((\beta)\) et \((\gamma)\) donnent des limites tout à fait indépendantes l'une de l'autre, de sorte qu'on peut comparer le théorème ainsi présenté à un fusil à deux coups: si l'un des canons rate, l'autre peut atteindre le but. Il va sans dire que la formule \((\gamma)\) peut se démontrer directement sans se servir de \((\beta)\).

\(4^{\circ}\). Il existe une méthode pour modifier les énoncés des formules \((\beta)\) et \((\gamma)\). Au point de vue théorique elle me paraît utile parce qu'elle fournit le moyen de se passer du mot gênant \emph{variation-permanence}, en remplaçant cette combinaison mêlée par une \emph{double-variation}.

Remarquons que si la succession \(\begin{vmatrix} a, & b \\ A, & B \end{vmatrix}\) est une \emph{double-permanence}, \(\begin{vmatrix} a, & b \\ aA, & bB \end{vmatrix}\) le sera aussi. Mais si \(\begin{vmatrix} a, & b \\ A, & B \end{vmatrix}\) est une variation-permanence, \(\begin{vmatrix} a, & b \\ aA, & bB \end{vmatrix}\) change de caractère et devient une \emph{double-variation}. Donc si l'on substitue des éléments cubiques aux éléments quadratiques, en écrivant
\[\psi^ry = f^ry.\phi^ry = (f^ry)^3 - \gamma_rf^{r-1}y.f^ry.f^{r+1}y,\] \NFolio{S2}{516}et si l'on fait porter les symboles \(V\), \(P\), non plus sur la série des \(\phi\), mais sur celle des \(\psi\), les formules \((\beta)\) \((\gamma)\) deviendront
\[pP(\mu) - pP(\lambda) = (\lambda, \mu) + 2K, \tag{B}\]
\[vV(\lambda) - vV(\mu) = (\lambda, \mu) + 2K'. \tag{C}\]

\(5^{\circ}\). La série \(\psi\) donne lieu à un nouveau théorème. Remarquons que le théorème de Budan s'exprime indifféremment par la formule
\[p(\mu) - p(\lambda) = 2\Sic{456}A,\]
ou bien
\[v(\lambda) - v(\mu) = 2\Sic{457}A. \tag{D}\]

A l'aide de la série des \(\psi\), on peut modifier ces formules; car en rapportant les signes \(P\) et \(V\) à ces nouvelles quantités, on peut établir les formules
\[\frac{p(\mu) + P(\mu) - p(\lambda) - P(\lambda)}{2} = (\lambda, \mu) + L,\]
ou bien
\[\frac{v(\lambda) + V(\lambda) - v(\mu) - V(\mu)}{2} = (\lambda, \mu) + L, \tag{E}\]
\(L\) étant un nombre entier positif quelconque, pair ou impair.

La démonstration et quelques corollaires simples de cette proposition (E) sont donnés dans le \emph{Philosophical Magazine} du mois de mai de cette année,.

\(6^{\circ}\). Les quatre formules \((\beta)\), \((\gamma)\), (B), (C) peuvent être réunies avec avantage dans la pratique, quand on opère avec la méthode dite de Fourier servant à séparer les racines d'une équation.

P.S. J'ajoute un exemple de l'importance du paramètre arbitraire que j'ai introduit parmi les \emph{criteria}.

Prenons l'équation
\[1 + x + \frac{x^2}{1.2} + \frac{x^3}{1.2.3} + \ldots + \frac{x^n}{1.2.3\ldots n} = 0,\]
ou bien
\[x^n + nx^{n-1} + n(n - 1)x^{n-2} + \ldots + 1.2.3\ldots n = 0.\]

Avec la règle de Newton, on trouvera pour la série des éléments quadratiques
\[1; \quad -1; \quad 1; \quad 1\Sic{458}; \ldots; \quad 1,\]
et de cette série on ne peut conclure qu'à l'existence d'une seule paire de racines imaginaires. Mais avec l'aide du théorème général, on obtient
\[1; \quad 0; \quad 0; \ldots; \quad 0; \quad 1,\]
et cette nouvelle série prouve que toutes les racines, à l'exception d'une seule, quand \(n\) est impair, sont imaginaires.

\UnitStart{Q}{IN THE ENGLISH PAPERS}{French passages in the English papers}
\PaperTitle{\foreignlanguage{english}{French Passages in the English Papers}}
\QIntro
\QHead{q1}{Paper 100, p. 653}{Cuvier, from his eulogy of Daubenton}
\NFolio{S2}{653}“Les savants jugent toujours comme le vulgaire les ouvrages qui ne sont pas de leur genre.”

\QHead{q2}{Paper 100, p. 661}{M. H. Jacobi on his brother C. G. J. Jacobi}
\NFolio{S2}{661}“En causant un jour avec mon frère défunt sur la necessité\Sic{587} de contrôler par des expériences réitérées toute observation, même si elle confirme l'hypothèse, il me raconta avoir découvert un jour une loi très-remarquable de la théorie des nombres, dont il ne douta guère qu'elle fût générale. Cependant par un excès de précaution ou plutôt pour faire le superflu, il voulut substituer un chiffre quelconque réel aux termes généraux, chiffre qu'il choisit au hasard ou, peut-être, par une espèce de divination, car en effet ce chiffre mit sa formule en défaut; tout autre chiffre qu'il essaya en confirma la généralité. Plus tard il réussit à prouver que le chiffre choisi par lui par hasard, appartenait à un système de chiffres qui faisait la seule exception à la règle.

“Ce fait curieux m'est resté dans la mémoire, mais comme il s'est passé il y a plus d'une trentaine d'années, je ne\Sic{588} rappelle plus des détails.

\QHead{q3}{Appendix, p. 715}{Hermite to Sylvester, on Lagrange}
\NFolio{S2}{715}“Relativement à l'opinion que suivant vous j'aurais attribuée à Lagrange, je m'empresse de vous informer qu'il ne faut aucunement, à ma connaissance, l'en rendre responsable. Nous nous sommes entretenus du rôle de la \emph{faculté d'observation dans les études que nous avons poursuivies de concert pendant bien des années}, et c'est alors, sans doute, que je vous aurai conté une anecdote que je tiens de M. Chevreul. M. Chevreul, allant à l'Institut dans la voiture de Lagrange, a été vivement frappé du sentiment de plaisir avec lequel ce grand géomètre lui faisait voir, dans un travail manuscrit, la beauté extérieure et artistique, si je peux dire, des nombreuses formules qui y figuraient. Ce sentiment nous l'avons tous éprouvé en faisant, avec sincérité, abstraction de l'idée analytique dont les formules sont l'expression écrite. Il y a là, n'est-il point vrai, un imperceptible lien qui rattache au monde de l'art le monde abstrait de l'algèbre et de l'analyse, et j'ôserai\Sic{622} même vous dire que je crois a\Sic{623} des sympathies réelles, qui vous font trouver un charme dans les notations d'un auteur et des répulsions qui éloignent d'un autre, par l'apparence seule des formules.”

\clearpage\endgroup
\pagestyle{guide}
\Drop{glossary}{0}{Glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{Glossary for the French papers}
\noindent Sylvester wrote on the same subjects in English, and the translation uses his own English words wherever he has them. Each entry leads to a page where the word stands in the French text and to the same page in English. The last column names a page of this volume on which he uses the English word himself, and the places where he explains it.\par\medskip
\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.31\linewidth][l]{French}\makebox[.29\linewidth][l]{English}In his own words}\par\smallskip\Rule
\Subhead{Forms, invariants and covariants}
\GRow{1}{\Go{fr-f-S2-366}{quantic; forme; forme binaire, ternaire}}{\Go{en-f-S2-366}{quantic; form; binary, ternary form}}{\Go{en-f-S2-346}{p.~346}. He uses “quantic” in both languages.}
\GRow{2}{\Go{fr-f-S2-362}{invariant, covariant, contrevariant (contravariant)}}{\Go{en-f-S2-362}{invariant, covariant, contravariant}}{\Go{en-f-S2-19}{p.~19}}
\GRow{3}{\Go{fr-f-S2-178}{forme (invariant, covariant) fondamentale, irréductible, élémentaire}}{\Go{en-f-S2-178}{fundamental, irreducible, elementary form (invariant, covariant)}}{\Go{en-f-S2-149}{p.~149}. He distinguishes the three words.}
\GRow{4}{\Go{fr-f-S2-514}{degré; ordre; degré-ordre; poids; type; étendue}}{\Go{en-f-S2-514}{degree; order; deg-order; weight; type; extent}}{}
\GRow{5}{\Go{fr-f-S2-311}{différentiant; différentiant en x}}{\Go{en-f-S2-311}{differentiant; differentiant in x}}{The first coefficient of a covariant.}
\GRow{6}{\Go{fr-f-S2-367}{dérivée invariantive; forme invariantive dérivée; actions mutuelles}}{\Go{en-f-S2-367}{invariantive derivative; derived invariantive form; mutual actions}}{}
\GRow{7}{\Go{fr-f-S2-364}{syzygie; syzygant; syzygétique, asyzygétique}}{\Go{en-f-S2-364}{syzygy; syzygant; syzygetic, asyzygetic}}{\Go{en-f-S2-136}{p.~136}}
\GRow{8}{\Go{fr-f-S2-231}{combinant; émanant; osculant; discriminant; résultant}}{\Go{en-f-S2-231}{combinant; emanant; osculant; discriminant; resultant}}{\Go{en-f-S2-26}{p.~26}}
\GRow{9}{\Go{fr-f-S2-313}{invariant primaire, secondaire; radicaux primaires; primaires, secondaires; adjoints, auxiliaires}}{\Go{en-f-S2-313}{primary, secondary invariant; primary radicals; primaries, secondaries; adjoints, auxiliaries}}{\Go{en-f-S2-65}{p.~65}}
\GRow{10}{\Go{fr-f-S2-231}{fonction génératrice; fraction génératrice; la génératrice}}{\Go{en-f-S2-231}{generating function; generating fraction; the generating function}}{\Go{en-f-S2-92}{p.~92}}
\GRow{11}{\Go{fr-f-S2-306}{fraction génératrice canonique, réduite}}{\Go{en-f-S2-306}{canonical, reduced generating fraction}}{}
\Subhead{Reciprocants and differential invariants}
\GRow{12}{\Go{fr-f-S2-362}{invariant différentiel; équation différentielle; dérivées différentielles}}{\Go{en-f-S2-362}{differential invariant; differential equation; differential derivatives}}{}
\Subhead{Determinants and matrices}
\GRow{13}{\Go{fr-f-S2-240}{déterminant; mineur, déterminant mineur, mineur premier}}{\Go{en-f-S2-240}{determinant; minor, minor determinant, first minor}}{\Go{en-f-S2-31}{p.~31}}
\GRow{14}{\Go{fr-f-S2-311}{déterminant gauche; symétrique; composé}}{\Go{en-f-S2-311}{skew determinant; symmetrical; compound}}{\Go{en-f-S2-142}{p.~142}}
\Subhead{Roots of equations}
\GRow{15}{\Go{fr-f-S2-360}{racine réelle, imaginaire; paires de racines imaginaires}}{\Go{en-f-S2-360}{real, imaginary root; pairs of imaginary roots}}{\Go{en-f-S2-376}{p.~376}}
\GRow{16}{\Go{fr-f-S2-360}{permanence, variation (de signe); double permanence; succession}}{\Go{en-f-S2-360}{permanence, variation (of sign); double permanence; succession}}{\Go{en-f-S2-499}{p.~499}}
\GRow{17}{\Go{fr-f-S2-305}{criterium, criteria; critérium}}{\Go{en-f-S2-305}{criterion, criteria}}{\Go{en-f-S2-2}{p.~2}}
\GRow{18}{\Go{fr-f-S2-361}{limite supérieure, inférieure}}{\Go{en-f-S2-361}{superior, inferior limit}}{\Go{en-f-S2-138}{p.~138}}
\Subhead{Theory of numbers}
\GRow{19}{\Go{fr-f-S2-63}{nombre premier; premiers entre eux; premier à}}{\Go{en-f-S2-63}{prime number, prime; prime to one another; prime to}}{\Go{en-f-S2-115}{p.~115}}
\GRow{20}{\Go{fr-f-S2-178}{diviseur; plus grand commun diviseur; plus petit commun multiple; facteur}}{\Go{en-f-S2-178}{divisor; greatest common divisor; least common multiple; factor}}{}
\GRow{21}{\Go{fr-f-S2-176}{module; résidu; reste; congru, congruence; racine primitive}}{\Go{en-f-S2-176}{modulus; residue; remainder; congruent, congruence; primitive root}}{}
\GRow{22}{\Go{fr-f-S2-231}{fonction cyclotomique; indice; période; racine de l'unité}}{\Go{en-f-S2-231}{cyclotomic function; index; period; root of unity}}{}
\GRow{23}{\Go{fr-f-S2-231}{nombres bernoulliens; nombres de Hamilton; hypothénusaux}}{\Go{en-f-S2-231}{Bernoulli numbers; Hamilton's numbers; hypothenusal}}{}
\GRow{24}{\Go{fr-f-S2-231}{partition, partie; partition graphique; rangée; dénumérant}}{\Go{en-f-S2-231}{partition, part; graphical partition; row; denumerant}}{\Go{en-f-S2-120}{p.~120}}
\GRow{25}{\Go{fr-f-S2-177}{série de Farey; fraction continue; réduite; quotient}}{\Go{en-f-S2-177}{Farey series; continued fraction; convergent; quotient}}{\Go{en-f-S2-298}{p.~298}}
\Subhead{Geometry and mechanics}
\GRow{26}{\Go{fr-f-S2-236}{droite, ligne droite; plan; surface du 3e degré; courbe du 3e, du 4e degré; conique}}{\Go{en-f-S2-236}{straight line; plane; surface of the 3rd degree; curve of the 3rd, 4th degree; conic}}{}
\GRow{27}{\Go{fr-f-S2-236}{involution (de lignes); axes de rotation; axes conjugués; transversale; faisceau homographique; pivot; ligne des centres}}{\Go{en-f-S2-236}{involution (of lines); axes of rotation; conjugate axes; transversal; homographic pencil; pivot; line of centres}}{\Go{en-f-S2-351}{p.~351}; explained on \Go{en-f-S2-238}{p.~238}, \Go{en-f-S2-236}{p.~236}}
\GRow{28}{\Go{fr-f-S2-236}{déplacement infiniment petit; corps rigide; couple; force}}{\Go{en-f-S2-236}{infinitesimal displacement; rigid body; couple; force}}{\Go{en-f-S2-304}{p.~304}}
\Subhead{Analysis}
\GRow{29}{\Go{fr-f-S2-177}{développement; coefficient; série; suite; terme général}}{\Go{en-f-S2-177}{expansion; coefficient; series; sequence (of numbers), succession (of terms); general term}}{}
\GRow{30}{\Go{fr-f-S2-308}{équation aux différences finies; équation aux dérivées partielles; intégrale complète, particulière}}{\Go{en-f-S2-308}{equation in finite differences; partial differential equation; complete, particular integral}}{}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation}
\noindent Each paper keeps its own notation. The entries explain signs that Sylvester introduces or that are now written in another way. The page number on the right opens the place where the sign first appears or is explained.\par
\Subhead{Conventions of this edition}
\noindent Spelling, punctuation and notation are those of the print. A point between numbers or letters is a sign of multiplication, so that \(1.2.3\ldots n\) is \(n!\); a raised point, as in \(1\cdot414\), is the decimal point. \&c.\ stands where one now writes dots. \(fx\) and \(\phi x\) are \(f(x)\) and \(\phi(x)\), and \((-)^i\) is \((-1)^i\). Derivatives are written with \(d\), also where partial derivatives are meant. \(\surd a+b\) without a stroke reaches as far as the sense requires.\par
\Subhead{Partitions of numbers}
\KSym{S2-120}{p.~120}{denumerant}{The number of solutions of an equation \(ax+by+\ldots=n\), or of a system of such equations, in whole numbers that are not negative.}
\KSym{S2-128}{p.~128}{\(\dfrac{n;}{a,b,c,\ldots l;}\)}{The denumerant of \(ax+by+\ldots+lt=n\): the number of ways of composing \(n\) with the elements \(a\), \(b\), \(\ldots\), \(l\). With two rows, \(\frac{n,n';}{a,a';\,b,b';\ldots}\), it belongs to a system of two equations.}
\KSym{S2-128}{p.~128}{\(\Dnm U\), \(\Dnm(U,V)\)}{A reversed \(D\): the denumerant of the equation \(U=0\), or of the equations \(U=0\), \(V=0\).}
\KSym{S2-128}{p.~128}{\(E\!\left(\dfrac{n}{r}\right)\), \(\DFrac{n}{r}\)}{The greatest whole number in the fraction. The form with two strokes is Herschel's.}
\KSym{S2-139}{p.~139}{\(\DFrac{-x}{x}S\)}{The system of equations \(S\) with \(-x\) in the place of \(x\).}
\KSym{S2-122}{p.~122}{omni-positive, homonymous}{A solution is omni-positive when all its values are positive. It is homonymous when all are positive or all are negative.}
\Subhead{Forms and operators}
\KSym{S2-327}{p.~327}{\((a,b,c\Qbr x,y,z)\)}{Cayley's bracket, two round brackets that cross. With one bracket only, or with an exponent as in \((a,b,c\Qbr x,y)^2\), it means the form with binomial coefficients, \(ax^2+2bxy+cy^2\). On this page it stands for the product of the two rows, \(ax+by+cz\).}
\KSym{S2-12}{p.~12}{\(\Heb{shin}\), \(\Heb{teth}\)}{The Hebrew letters \emph{shin} and \emph{teth} name two functions of the coefficients of three quadratic functions. They come from a paper of 1853 in Volume~I.}
\KSym{S2-36}{p.~36}{\(\SumS{0}{i}{n}\)}{A sum with its index in the middle and the bounds above and below it, here from \(i=0\) to \(i=n\).}
\KSym{S2-567}{p.~567}{\(E\ast\)}{The asterisk is the mark of an operator that acts on what follows. \(E\ast F\ast\) is the succession of two operations, \(EF\ast\) the operator formed with the algebraic product.}
\Subhead{Roots of equations}
\KSym{S2-372}{p.~372}{\(J\), \(D\), \(L\), \(\Lambda\)}{Invariants of the equation of the fifth degree: \(D\) is the discriminant, \(J\) and \(L\) come from its simplest covariants, and \(\Lambda=J^3-2^{11}L\). Note the other sign of \(\Lambda\) on \Pp{S2-482}{p.~482}.}
\KSym{S2-491}{p.~491}{double permanence}{Two signs that follow each other in one series and, at the same place, in a second series written below it, when neither pair changes sign. The generalization of Newton's rule counts them.}
\KSym{S2-322}{p.~322}{cumulant, \([a,b,c,\ldots l]\)}{The denominator of the continued fraction \(\frac{1}{a+}\,\frac{1}{b+}\,\frac{1}{c+}\ldots\frac{1}{l}\) as a function of its elements \(a\), \(b\), \(c\), \(\ldots\), \(l\). Now called continuant.}
\Subhead{Arrangements}
\KSym{S2-277}{p.~277}{nome, duad, triad, syntheme}{A nome is a set of letters, here three. A duad is a pair and a triad a set of three. A syntheme is a set of duads or triads that contains every letter once.}
\KSym{S2-674}{p.~674}{\((\dot1\;\Mk{./}{2}\;\Mk{/}{7})\)}{In the tables on the partitions of squares the dots, strokes and asterisks above the figures say to which groups the figures belong.}

\clearpage\Drop{misprints}{0}{Misprints}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Misprints}
\noindent The text keeps the misprints of the volume of 1908. A small circle marks the place and leads to this list. The page number leads back. The wrong part stands in color, and beside it the reading. A few places are slips of the pen of Sylvester himself. The spelling of the time is no misprint. ``Uncertain'' means that something is wrong, but that the reading is only the likeliest one. The misprints of the French papers are marked in the French text; the translation has the corrected reading.\par
\noindent AI models found these places while they worked through all formulas of the volumes. A hundred of the misprints, drawn by lot, were worked out again by a second model that did not know that false entries were hidden among them. It confirmed ninety-nine and recognized all thirty-three false ones.\par\medskip
\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.075\linewidth][l]{Page}\makebox[.32\linewidth][l]{Print}\makebox[.31\linewidth][l]{Read}\hfill\makebox[.28\linewidth][l]{Note}}\par\smallskip\Rule

\Mis{1}{en-f-S2-12}{12}{\((\lambda_2, \mu_2, \Hl{\ldots \nu_2})\)}{\((\lambda_2, \mu_2, \Hl{\nu_2, \ldots})\)}{as in the sets before and after it}
\Mis{2}{en-f-S2-13}{13}{\(= \Hl{(S)^3 + 48(T)^3}\)}{\(= \Hl{(T)^2 + 48(S)^3}\)}{\((S)=m-m^4\), \((T)=1-20m^3-8m^6\); so four lines below}
\Mis{3}{en-f-S2-13}{13}{\(\psi = \Hl{(S\psi)^3 + 48(T\psi)^3}\)}{\(\psi = \Hl{(T\psi)^2 + 48(S\psi)^3}\)}{the next line has \(T^2+48S^3\)}
\Mis{4}{en-f-S2-13}{13}{\(\displaystyle \Hl{\frac{1}{3}R} = 4\Heb{shin} - \Heb{teth}^2\)}{\(\Hl{3R} = 4\Heb{shin} - \Heb{teth}^2\)}{from \(3T^2+192S^3\) and \(R=T^2+64S^3\); so on p.~\Go{en-f-S2-14}{14}}
\Mis{5}{en-f-S2-14}{14}{\(\displaystyle \frac{1}{24}\Hl{E}.I'\)}{\(\displaystyle \frac{1}{24}\Hl{\Sigma}.I'\)}{the operator \(\Sigma\) of the line before}
\Mis{6}{en-f-S2-14}{14}{\(\Hl{gz+hy}\)}{\(\Hl{gx+fy}\)}{the derivative with respect to \(z\); only so does the expansion follow (with all signs changed)}
\Mis{7}{en-f-S2-14}{14}{\(c_2 = \Hl{2y}\)}{\(c_2 = \Hl{2g}\)}{the coefficient of \(yz^2\) in \(J\) is \(g\)}
\Mis{8}{en-f-S2-17}{17}{\(\displaystyle \frac{1}{16}\Hl{E}HC(P, Q) = 1 - e^3\)}{\(\displaystyle \frac{1}{16}\Hl{\Omega}HC(P, Q) = 1 - e^3\)}{\emph{Uncertain.} The operator was called \(\Omega\) on p.~\Go{en-f-S2-16}{16}; so three times on this page. Perhaps \(\Sigma\) was written, as on p.~\Go{en-f-S2-14}{14}.}
\MisW{9}{en-f-S2-17}{17}{and the \Hl{cube invariant} of its Hessian,}{and the \Hl{cubinvariant} of its Hessian,}{as in the lines that follow}
\Mis{10}{en-f-S2-20}{20}{\(\Hl{u_1^4 + u_2^4 + u_3^4 + u_4^4} + m\)}{\(\Hl{u_1^8 + u_2^8 + u_3^8 + u_4^8} + m\)}{so on p.~\Go{en-f-S2-18}{18}}
\Mis{11}{en-f-S2-20}{20}{quadrinvariants \(F_2\) and \(F_4\)}{quadrinvariants \Hl{of }\(F_2\) and \(F_4\)}{\(F_2\) is the contravect of its quadrinvariant (p.~\Go{en-f-S2-19}{19}), not a quadrinvariant}
\Mis{12}{en-f-S2-20}{20}{\(+ (Ax^3 + 3Bx^2y + 3Cxy^2\)}{\(+ \Hl{m}(Ax^3 + 3Bx^2y + 3Cxy^2\)}{\emph{Uncertain.} The parameter \(m\) named above and on p.~\Go{en-f-S2-21}{21} is missing; from p.~\Go{en-f-S2-21}{21} on it is written \(\mu\)}
\Mis{13}{en-f-S2-21}{21}{\(q_2 = p_2\Hl{\lambda_2^4}\)}{\(q_2 = p_2\Hl{\lambda_2}\)}{}
\Mis{14}{en-f-S2-21}{21}{\(D = \Hl{s_3}\)}{\(D = \Hl{ms_3}\)}{\(D=q_1q_2q_3=p_1p_2p_3\lambda_1\lambda_2\lambda_3\)}
\Mis{15}{en-f-S2-21}{21}{\(s_1^2s_3 - \Hl{6s_1^2s_2} - 6s_2s_3\)}{\(s_1^2s_3 - \Hl{6s_1s_2^2} - 6s_2s_3\)}{from \(-6BC^2\); so on p.~\Go{en-f-S2-22}{22}}
\MisW{16}{en-f-S2-21}{21}{\(\Hl{\lambda_1^6(x + p_1y)^6 + \lambda_2^6(x + p_2y)^6 + \lambda_3^6(x + p_3y)^6}\)}{\(\Hl{p_1^6(x + \lambda_1y)^6 + p_2^6(x + \lambda_2y)^6 + p_3^6(x + \lambda_3y)^6}\)}{\(p\) and \(\lambda\) are interchanged; right on p.~\Go{en-f-S2-25}{25}}
\Mis{17}{en-f-S2-23}{23}{\(= \Hl{18s_1s_2^2s_3^2} - 12s_2^4\)}{\(= \Hl{18s_1s_2^2s_3} - 12s_2^4\)}{from \(3CP\)}
\Mis{18}{en-f-S2-23}{23}{\(\displaystyle \frac{\Hl{\vartheta_1}}{\mu m^4}\)}{\(\displaystyle \frac{\Hl{60\vartheta_1}}{\mu m^4}\)}{as in the three other cases}
\Mis{19}{en-f-S2-23}{23}{\(120s_1s_2^3 + \Hl{120s_1s_2^2s_3}\)}{\(120s_1s_2^3 + \Hl{120s_2^2s_3}\)}{from \(-4K_4\)}
\Mis{20}{en-f-S2-23}{23}{\(- \Hl{360s_1^2s_2s_3^2} + 240s_2^3\)}{\(- \Hl{360s_1s_2s_3^2} + 240s_2^3\)}{from \(-60K_6\)}
\Mis{21}{en-f-S2-24}{24}{\((a_3 - \rho) - 3a_4s_2 + 3a_5s_1\)}{\((a_3 - \rho)\Hl{s_3} - 3a_4s_2 + 3a_5s_1\)}{from \(a_3s_3-\ldots=\rho s_3\)}
\Mis{22}{en-f-S2-24}{24}{\(\Hl{-}\)}{\(\Hl{+}\)}{it is the value of (R) for \(\rho=0\)}
\Mis{23}{en-f-S2-24}{24}{\(+ \)}{\(+ \Hl{9}\)}{the equation has been multiplied by 9}
\Mis{24}{en-f-S2-25}{25}{\(\Hl{q_1 = p_1\rho_1, \quad q_2 = p_2\rho_2, \quad q_3 = p_3\rho_3}\)}{\(\Hl{q_1 = p_1\lambda_1, \quad q_2 = p_2\lambda_2, \quad q_3 = p_3\lambda_3}\)}{so on p.~\Go{en-f-S2-21}{21}}
\Mis{25}{en-f-S2-25}{25}{\(y)^6 + (p_3x + q_3y)^6 + \Hl{\mu M}\)}{\(y)^6 + (p_3x + q_3y)^6 + \Hl{\mu T}\)}{\(T\) is the product of the two cubics on p.~\Go{en-f-S2-21}{21}; \(M\) is a coefficient there}
\Mis{26}{en-f-S2-26}{26}{the \Hl{coefficient} corresponding}{the \Hl{coefficients} corresponding}{}
\Mis{27}{en-f-S2-26}{26}{\((u - v)(v - w)\Hl{(w - u)}\)}{\((u - v)(v - w)\Hl{(u - w)}\)}{the line before has the opposite sign: for \(u=0,v=1,w=2\) it is \(-2\)}
\Mis{28}{fr-f-S2-28}{28}{\(\lambda(\Hl{\lambda^3} - 2^2)\)}{\(\lambda(\Hl{\lambda^2} - 2^2)\)}{the third determinant}
\Mis{29}{en-f-S2-30}{30}{these \Hl{contents} and singularities}{these \Hl{contacts} and singularities}{}
\Mis{30}{en-f-S2-32}{32}{\Hl{2}, 12,}{\Hl{4}, 12,}{two units less than 3, 6, 14}
\Mis{31}{en-f-S2-32}{32}{of the number \Hl{of }\(n\), will be the}{of the number \(n\), will be the}{}
\Mis{32}{en-f-S2-36}{36}{\(+ (-)^m(-a_{\theta_1} - a_{\theta_2} \ldots - a_{\theta_m}\)}{\(+ (-)^m\Hl{\Sigma}(-a_{\theta_1} - a_{\theta_2} \ldots - a_{\theta_m}\)}{a sum over all choices of \(m\) of the elements, as for \(n\) even}
\MisW{33}{en-f-S2-37}{37}{24th parts of all numbers up to the}{24th parts of \Hl{the cubes of }all numbers up to the}{the table gives \(N^3/24\)}
\MisW{34}{en-f-S2-41}{41}{\(= aceg + aceh + bdfh\)}{\(= aceg + aceh + \Hl{acfh + adfh +}bdfh\)}{there are five such products}
\Mis{35}{en-f-S2-45}{45}{\(2, 2, 2, 2, 2) \div x_1^{13}\)}{\(2, 2, 2, 2, 2)\Hl{x_2x_2x_2x_2x_2x_2} \div x_1^{13}\)}{as in the other groups}
\MisW{36}{en-f-S2-48}{48}{\(\Hl{[\{(1 + r), (1 + s), \ldots (1 + l), (g - 1)\}]}\)}{\(\Hl{[\{(1 + r), (1 + s), \ldots (1 + l)\}, (g - 1)]}\)}{the group \(g-1\) is of another kind and stands outside the braces, as twice above}
\Mis{37}{en-f-S2-52}{52}{permutations between \Hl{\(f\), \(g\), \(h\)}.}{permutations between \Hl{\(p\), \(q\), \(r\)}.}{the equation is \(p+q+r=s\); \(f\), \(g\), \(h\) are given}
\Mis{38}{en-f-S2-52}{52}{the \Hl{other of the third sets} taken}{the \Hl{others of the nine sets} taken}{\emph{Uncertain.} The words are corrupt; p.~\Go{en-f-S2-53}{53} speaks of "these nine sets"}
\Mis{39}{en-f-S2-53}{53}{\(\nu \enspace  \nu\)}{\(0 \enspace  0\)}{0 in all twelve places where \(\nu\) stands without index; so in the corrected form on p.~\Go{en-f-S2-68}{68}}
\Mis{40}{en-f-S2-53}{53}{\(L_3 \enspace  M_3 \enspace  N_3\)}{\(L_1 \enspace  M_1 \enspace  N_1\)}{\(L_1\), \(M_1\), \(N_1\) belong to \(x\), as do \(\lambda_1\), \(\mu_1\), \(\nu_1\); so on p.~\Go{en-f-S2-68}{68}, and tested on examples}
\Mis{41}{en-f-S2-53}{53}{\(L_1 \enspace  M_1 \enspace  N_1\)}{\(L_3 \enspace  M_3 \enspace  N_3\)}{the first and the third row are interchanged in these columns}
\Mis{42}{en-f-S2-60}{60}{\(2x^3 + z^3 \Hl{+} 6mx^2z = 0\)}{\(2x^3 + z^3 \Hl{-} 6mx^2z = 0\)}{the cubic \(x^3+y^3+z^3-6mxyz\) with \(x=y\)}
\Mis{43}{fr-f-S2-63}{63}{vous les \Hl{jugéz} dignes, les énoncés}{vous les \Hl{jugez} dignes, les énoncés}{}
\MisW{44}{fr-f-S2-63}{63}{que j'ai \Hl{trouvé} dans mes recherches}{que j'ai \Hl{trouvés} dans mes recherches}{agrees with "théorèmes que"}
\Mis{45}{fr-f-S2-63}{63}{\(27n^2 - \Hl{8n} + 4\)}{\(27n^2 - \Hl{18n} + 4\)}{\(27n^2-18n+4\) is the factor of the discriminant \(M^3-27\); it also follows from \(27v^2-36v+16\) with \(v=2n\)}
\Mis{46}{fr-f-S2-64}{64}{solution \Hl{général} de l'équation.}{solution \Hl{générale} de l'équation.}{}
\Mis{47}{fr-f-S2-64}{64}{\(\text{un nombre premier de la forme } \Hl{q}i\)}{\(\text{un nombre premier de la forme } \Hl{9}i\)}{the conditions are congruences modulo 9; the figure 9 was read as q, here and in all the forms below}
\Mis{48}{fr-f-S2-64}{64}{\(\text{un nombre premier de la forme } \Hl{q}i\)}{\(\text{un nombre premier de la forme } \Hl{9}i\)}{as in the line for \(\frac{A}{2}\)}
\Mis{49}{fr-f-S2-64}{64}{a \(A\), \Hl{\(B\)} respectivement de la}{a \(A\), \Hl{\(M\)} respectivement de la}{the equation has only the coefficients \(A\) and \(M\)}
\Mis{50}{fr-f-S2-64}{64}{\(\Hl{qn + 2, \quad qn + 6}\)}{\(\Hl{9n + 2, \quad 9n + 6}\)}{the conditions are congruences modulo 9}
\Mis{51}{fr-f-S2-64}{64}{\(\Hl{qn - 2, \quad qn - 6}\)}{\(\Hl{9n - 2, \quad 9n - 6}\)}{the conditions are congruences modulo 9}
\Mis{52}{fr-f-S2-64}{64}{\(\Hl{qn + 4, \quad qn + 3}\)}{\(\Hl{9n + 4, \quad 9n + 3}\)}{the conditions are congruences modulo 9}
\Mis{53}{fr-f-S2-64}{64}{\(\Hl{qn - 4, \quad qn - 3}\)}{\(\Hl{9n - 4, \quad 9n - 3}\)}{the conditions are congruences modulo 9}
\Mis{54}{fr-f-S2-64}{64}{\(\Hl{qn \pm 3, \quad qn}\)}{\(\Hl{9n \pm 3, \quad 9n}\)}{the conditions are congruences modulo 9}
\Mis{55}{en-f-S2-69}{69}{\(\displaystyle \Hl{\frac{dy}{du} \left(\frac{dy}{dv}\right)^2 \frac{d^2y}{du^2}}\)}{\(\displaystyle \Hl{\frac{dy}{dv} \left(\frac{dy}{dv}\right)^2 \frac{d^2x}{du^2}}\)}{from the calculation of \(\frac{d^2\vartheta}{dx^2}\)}
\Mis{56}{en-f-S2-69}{69}{\(\displaystyle - \frac{1}{J^3} \Hl{\frac{dx}{dv}} \left(\frac{dy}{dv}\right)^2\)}{\(\displaystyle - \frac{1}{J^3} \Hl{\frac{dx}{du}} \left(\frac{dy}{dv}\right)^2\)}{From the calculation of \(\frac{d^2\vartheta}{dx^2}\). The same correction is needed in the next line, in the term with \(\left(\frac{dy}{du}\right)^2 \frac{d^2y}{dv^2} \frac{d\vartheta}{dv}\); the term that follows here with the factor 2 has \(\frac{dx}{du}\) rightly.}
\Mis{57}{en-f-S2-69}{69}{\(\displaystyle - \frac{1}{J^3} \Hl{\frac{dx}{dv}} \left(\frac{dy}{du}\right)^2\)}{\(\displaystyle - \frac{1}{J^3} \Hl{\frac{dx}{du}} \left(\frac{dy}{du}\right)^2\)}{from the calculation; so in the term before}
\Mis{58}{en-f-S2-69}{69}{\(\displaystyle \Hl{\frac{dx}{du} \left(\frac{dy}{du}\right)^2 \frac{d^2y}{dv^2}}\)}{\(\displaystyle \Hl{\frac{dy}{du} \left(\frac{dy}{du}\right)^2 \frac{d^2x}{dv^2}}\)}{from the calculation of \(\frac{d^2\vartheta}{dx^2}\)}
\Mis{59}{en-f-S2-71}{71}{\(\displaystyle \frac{\Pi (\alpha + \beta - 1) A}{\Pi A} = \Hl{\frac{\Pi 2 . 2}{\Pi 2}} = 2\)}{\(\displaystyle \frac{\Pi (\alpha + \beta - 1) A}{\Pi A} = \Hl{\frac{\Pi 2 . 1}{\Pi 1}} = 2\)}{\emph{Uncertain.} Here \(A=1\); or \(\alpha=2\) was meant for \(A\) in the formula before. The value 2 is right either way.}
\Mis{60}{en-f-S2-71}{71}{\(2 \times \Hl{0} \times 1 \times 0\)}{\(2 \times \Hl{1} \times 1 \times 0\)}{the factor is \(\alpha'+\beta'=1\)}
\Mis{61}{en-f-S2-71}{71}{\(+ \Hl{(1 \times 1 + 0 + 0 \times 1 \times 1)} 0\)}{\(+ \Hl{(1 \times 1 \times 0 + 0 \times 2 \times 1)} 0\)}{from \(\beta(\alpha'+\beta')\Sigma la+\beta'(\alpha+\beta)\Sigma l'a'\) on p.~\Go{en-f-S2-69}{69}}
\Mis{62}{en-f-S2-71}{71}{\(B = [n] - \Hl{\left[n - [n]\right]}\)}{\(B = [n] - \Hl{\left[[n]\right]}\)}{\(B=\mu-A\), and \(A=\left[[n]\right]\)}
\Mis{63}{en-f-S2-73}{73}{\(= f + \Hl{g + h} - (A + B + C)\)}{\(= f + \Hl{f' + f''} - (A + B + C)\)}{the letters of this article are \(f\), \(f'\), \(f''\)}
\Mis{64}{en-f-S2-77}{77}{\(\begin{array}{@{}l@{}}+ C_b) A_dB_d \\ \{B_a (C_a + C_b\end{array}\)}{\(\begin{array}{@{}l@{}}+ C_b) A_dB_d \\ \Hl{+}\{B_a (C_a + C_b\end{array}\)}{the sign between the two lines is missing}
\Mis{65}{en-f-S2-77}{77}{\(+ B_cC_a\} \Hl{C_d} + \{C_b (A_b\)}{\(+ B_cC_a\} \Hl{A_d} + \{C_b (A_b\)}{by the rule each term has one factor from each of \(A\), \(B\), \(C\)}
\Mis{66}{en-f-S2-77}{77}{\(C_b (A_b + A_c) + C_aA_b\} \Hl{A_d}\)}{\(C_b (A_b + A_c) + C_aA_b\} \Hl{B_d}\)}{by the rule each term has one factor from each of \(A\), \(B\), \(C\)}
\Mis{67}{en-f-S2-77}{77}{\(A_c (B_c + B_a) + A_bB_c\} \Hl{B_d}\)}{\(A_c (B_c + B_a) + A_bB_c\} \Hl{C_d}\)}{by the rule each term has one factor from each of \(A\), \(B\), \(C\)}
\Mis{68}{en-f-S2-80}{80}{\(= \Sigma l' + \Hl{f'}\)}{\(= \Sigma l' + \Hl{g}\)}{here the term is \(I_{f,g}\xi^f\eta^g\); so on pp.~\Go{en-f-S2-68}{68} and \Go{en-f-S2-81}{81}}
\Mis{69}{en-f-S2-81}{81}{the value of \Hl{\(k^\beta\)} in terms of \(h\).}{the value of \Hl{\(k^B\)} in terms of \(h\).}{\(k^B\) is found on p.~\Go{en-f-S2-82}{82}; \(\beta\) is an index of summation here}
\Mis{70}{en-f-S2-81}{81}{reversion for finding \Hl{\(k^\beta\)} in terms of}{reversion for finding \Hl{\(k^B\)} in terms of}{\(k^B\) is found on p.~\Go{en-f-S2-82}{82}}
\Mis{71}{en-f-S2-82}{82}{\(\Pi \Hl{\Sigma \{l (b - 1) + B\}}\)}{\(\Pi \Hl{\{\Sigma l (b - 1) + B\}}\)}{\(B\) stands outside the sum, as in the exponent of \(p_{1,0}\)}
\Mis{72}{en-f-S2-82}{82}{\(\displaystyle \frac{(p^{l_e}_{a_e,b_e})}{\Pi l_e}\} \Hl{h})\)}{\(\displaystyle \frac{(p^{l_e}_{a_e,b_e})}{\Pi l_e}\} \Hl{h^g})\)}{the sum goes over the powers of \(h\)}
\Mis{73}{en-f-S2-82}{82}{\(\displaystyle \left(\frac{d}{dx}\right)^\epsilon \left(\frac{d}{dy}\right)^\omega\)}{\(\displaystyle \left(\frac{d}{dx}\right)^\epsilon \left(\frac{d}{dy}\right)^\omega\Hl{\phi}\)}{\(\phi\) is the function differentiated}
\Mis{74}{en-f-S2-82}{82}{\(\Hl{\{\Pi\Sigma (lb) + B - \Sigma l\}}\)}{\(\Hl{\Pi \{\Sigma (lb) + B - \Sigma l\}}\)}{the factorial is of the whole, as in the formula for \(k^B\)}
\MisW{75}{en-f-S2-82}{82}{succession every value from 1 up to \Hl{\(B\)}.}{succession every value from 1 up to \Hl{\(g\)}.}{\(g-B\) cannot be negative}
\Mis{76}{en-f-S2-83}{83}{\(E_B = \)}{\(E_B = \Hl{\Sigma}\)}{the sum over the systems \(l\), \(b\), as on p.~\Go{en-f-S2-82}{82}}
\Mis{77}{en-f-S2-83}{83}{\(\Pi l (\Pi b_1)^l \ldots \Pi l_e (\Pi b_e)^{l_e}\)}{\(\Hl{\Pi (B - 1)}\Pi l (\Pi b_1)^l \ldots \Pi l_e (\Pi b_e)^{l_e}\)}{the factor stands in the formula for \(E_B\) on p.~\Go{en-f-S2-82}{82} and in Burmann's law on p.~\Go{en-f-S2-75}{75}}
\Mis{78}{en-f-S2-83}{83}{\(l^C\) as a function of \Hl{\(h\)} and \(k\).}{\(l^C\) as a function of \Hl{\(q\)} and \(k\).}{the variables are \(q\), \(k\), \(l\)}
\Mis{79}{en-f-S2-84}{84}{\((\Hl{m^l_{1_a2_a \ldots i_a}})^l\)}{\((\Hl{m_{1_a2_a \ldots i_a}})^l\)}{the exponent \(l\) stands twice}
\Mis{80}{en-f-S2-85}{85}{\(\gamma_i = \Hl{\Sigma l_i (a_i - 1) + A_i + 1}\)}{\(\gamma_i = \Hl{\Sigma l ({}^ia - 1) + A_i}\)}{so on p.~\Go{en-f-S2-84}{84}, \(\gamma'+\gamma''=\Sigma l(c-1)+C\); the number with \(+1\) there counts the systems}
\Mis{81}{en-f-S2-86}{86}{\(\displaystyle \frac{1}{a} (n + \Hl{\frac{1}{2}}) - \frac{1}{a^2} \Sigma\)}{\(\displaystyle \frac{1}{a} (n + \Hl{\frac{a + 1}{2}}) - \frac{1}{a^2} \Sigma\)}{from the quot-additant of \(a\), \(b\) on p.~\Go{en-f-S2-88}{88} with \(b=1\); so the values are right for \(a=2\), 3, 5}
\Mis{82}{en-f-S2-88}{88}{\(\displaystyle \frac{\Sigma a^2b + 3\Sigma abc}{24} + \frac{\Hl{(\Sigma a)^2} + 3\Sigma ab}{12} n\)}{\(\displaystyle \frac{\Sigma a^2b + 3\Sigma abc}{24} + \frac{\Hl{\Sigma a^2} + 3\Sigma ab}{12} n\)}{as in the line for three elements}
\Mis{83}{en-f-S2-88}{88}{\(\displaystyle \frac{1}{120}\)}{\(\displaystyle \Hl{-}\frac{1}{120}\)}{the fourth variation is \(-\frac{1}{120}\)}
\Mis{84}{en-f-S2-93}{93}{\(\displaystyle t^4+\frac{1}{\Hl{165888}}s_4^{\,2}t^8\)}{\(\displaystyle t^4+\frac{1}{\Hl{16588800}}s_4^{\,2}t^8\)}{\(2\times2880^2=16588800\)}
\Mis{85}{en-f-S2-93}{93}{\emph{(nothing)}}{\emph{(nothing)}}{}
\Mis{86}{en-f-S2-94}{94}{\(2^m\alpha_1\alpha_2\ldots\alpha_l)\Hl{+}l\log t+\nu t\)}{\(2^m\alpha_1\alpha_2\ldots\alpha_l)\Hl{-}l\log t+\nu t\)}{\(R\) contains \(+l\log t\)}
\Mis{87}{en-f-S2-94}{94}{\(\displaystyle =\frac{1}{2^r\left(\frac{\alpha_1}{2}.\frac{\alpha_2}{2}\ldots\frac{\alpha_l}{2}\right)}\)}{\(\displaystyle =\Hl{(-)^n}\frac{1}{2^r\left(\frac{\alpha_1}{2}.\frac{\alpha_2}{2}\ldots\frac{\alpha_l}{2}\right)}\)}{the factor stands in the generator on p.~\Go{en-f-S2-93}{93} and in the example on p.~\Go{en-f-S2-96}{96}}
\Mis{88}{en-f-S2-94}{94}{\(\displaystyle 1+\frac{1}{2880}\Hl{s_4}t^4+\text{\&c.})\)}{\(\displaystyle 1+\frac{1}{2880}\Hl{(s_4+15\sigma_4)}t^4+\text{\&c.})\)}{from the exponent above}
\Mis{89}{en-f-S2-94}{94}{\(\Hl{\rho^{nt-R}}\)}{\(\Hl{\rho^ne^{nt-R}}\)}{so on p.~\Go{en-f-S2-158}{158}}
\Mis{90}{en-f-S2-94}{94}{\(\displaystyle \frac{1}{1-c\Hl{\rho^{-t}}}\)}{\(\displaystyle \frac{1}{1-c\Hl{e^{-t}}}\)}{\(c\) stands for the power of \(\rho\) in a factor \(1-\rho^{\beta}e^{-\beta t}\); compare p.~\Go{en-f-S2-158}{158}}
\Mis{91}{en-f-S2-97}{97}{\(A_{n-1}.r_{n-1}+\text{\&c.}+A_{n-r+1}\)}{\(A_{n-1}.r_{n-1}+\text{\&c.}+A_{n-r+1}\Hl{.r_{n-r+1}}\)}{as in the other terms}
\Mis{92}{en-f-S2-98}{98}{\(\displaystyle \frac{1}{25}5_{n-2}+\frac{1}{25}\Hl{5_{n-3}}\)}{\(\displaystyle \frac{1}{25}5_{n-2}+\frac{1}{25}\Hl{5_{n-4}}\)}{from the line before: the coefficient of \(5_{n-3}\) is 0, that of \(5_{n-4}\) is 5}
\Mis{93}{en-f-S2-105}{105}{\(\displaystyle \frac{\Delta^30^7}{24}+\frac{1}{56}\frac{\Delta^4\Hl{0}}{120}\}\)}{\(\displaystyle \frac{\Delta^30^7}{24}+\frac{1}{56}\frac{\Delta^4\Hl{0^8}}{120}\}\)}{from the general term \(\Delta^{2n}0^{4n}\) with \(n=2\)}
\Mis{94}{en-f-S2-110}{110}{\(\Hl{\rho} e^{-pt}\)}{\(\Hl{\rho^p} e^{-pt}\)}{so in the generator on p.~\Go{en-f-S2-91}{91}: the factors are \(1-\rho^ae^{-at}\)}
\Mis{95}{en-f-S2-111}{111}{\(\Lambda a)^3(1-\Lambda b)\ldots(1-\Hl{\Delta} l)\)}{\(\Lambda a)^3(1-\Lambda b)\ldots(1-\Hl{\Lambda} l)\)}{}
\MisW{96}{en-f-S2-111}{111}{\(\Lambda(a)(1+\Lambda a)\ldots\{(i-1)+\Lambda a\}\)}{\(\Hl{\Lambda(-n)}\Lambda(a)(1+\Lambda a)\ldots\{(i-1)+\Lambda a\}\)}{the factor stands in the formulae for \(\Sigma x\) and \(\Sigma x^2\)}
\MisW{97}{en-f-S2-111}{111}{\(\Lambda a(1+\Lambda a)\ldots\{(i-1)+\Lambda a\}\times\Lambda b(1+\Lambda b)\ldots\{(\epsilon-1)+\Lambda b\}\)}{\(\Hl{\Lambda(-n)}\Lambda a(1+\Lambda a)\ldots\{(i-1)+\Lambda a\}\times\Lambda b(1+\Lambda b)\ldots\{(\epsilon-1)+\Lambda b\}\)}{the factor stands in the formulae for \(\Sigma x\) and \(\Sigma x^2\)}
\Mis{98}{en-f-S2-116}{116}{\(\displaystyle \frac{m-\mu}{2}+\frac{3}{4}+\Hl{(-1)^{\frac{m-\mu}{2}}}\)}{\(\displaystyle \frac{m-\mu}{2}+\frac{3}{4}+\Hl{\frac{1}{4}(-1)^{m-\mu}}\)}{the number is the integer part of \(\frac{m-\mu}{2}+1\)}
\Mis{99}{en-f-S2-116}{116}{\(\displaystyle \frac{3\mu-m}{2}+\frac{3}{4}+\Hl{(-1)^{\frac{m-\mu}{2}}}\)}{\(\displaystyle \frac{3\mu-m}{2}+\frac{3}{4}+\Hl{\frac{1}{4}(-1)^{m-\mu}}\)}{the number is the integer part of \(\frac{3\mu-m}{2}+1\)}
\Mis{100}{en-f-S2-117}{117}{\(\displaystyle \{(4\mu-m\Hl{-}3)^2-\frac{7}{6}\}+\frac{1}{8}\)}{\(\displaystyle \{(4\mu-m\Hl{+}3)^2-\frac{7}{6}\}+\frac{1}{8}\)}{by the symmetry of \(m\) and \(5\mu-m\); direct counting confirms it}
\Mis{101}{en-f-S2-123}{123}{\(\displaystyle \frac{PO'}{g'O'}\)}{\(\displaystyle \Hl{-}\frac{PO'}{g'O'}\)}{\(g\) and \(g'\) both lie on the same side of \(O'\) as \(P\), so both limits are negative}
\Mis{102}{en-f-S2-123}{123}{\(\begin{array}{@{}l@{}}a_1,\enspace a_2,\enspace a_3,\enspace 1\\a_1',\enspace a_2',\enspace a_3',\enspace 1\\a_1'',\enspace a_2'',\enspace a_3'',\enspace 1\\m,\enspace m',\enspace m'',\enspace \rho\end{array}\)}{\(\begin{array}{@{}l@{}}a_1,\enspace a_2,\enspace a_3,\enspace m\\a_1',\enspace a_2',\enspace a_3',\enspace m'\\a_1'',\enspace a_2'',\enspace a_3'',\enspace m''\\1,\enspace 1,\enspace 1,\enspace \rho\end{array}\)}{elimination from the three equations and \(x_1+x_2+x_3=\rho\); the last row and the last column are interchanged}
\Mis{103}{en-f-S2-126}{126}{primary \(P\) in a line \Hl{with} \(xt\).}{primary \(P\) in a line \Hl{parallel to} \(xt\).}{\emph{Uncertain.} In the figure and by the first equation \(P\) lies on the line through \(O\) parallel to \(xt\); the wording meant is uncertain}
\Mis{104}{en-f-S2-128}{128}{\(\displaystyle \ldots\frac{1}{r'}\left(\frac{n}{r}-\Hl{r'-1}\right)\)}{\(\displaystyle \ldots\frac{1}{r'}\left(\frac{n}{r}-\Hl{(r'-1)}\right)\)}{so in the numerator \(n-(r'-1)r\) above}
\Mis{105}{en-f-S2-129}{129}{\(\displaystyle \Hl{\frac{n}{1}=1,\quad\frac{n}{1, 1}=n+1,\quad\frac{n}{1, 1, 1}}\)}{\(\displaystyle \Hl{\frac{n;}{1;}=1,\quad\frac{n;}{1, 1;}=n+1,\quad\frac{n;}{1, 1, 1;}}\)}{these are denumerants, which are written with semicolons}
\Mis{106}{en-f-S2-133}{133}{\(\Hl{(1-x^a)\ldots(1-x^b)(1-x^c)(1-x^d)}\)}{\(\Hl{(1-t^a)\ldots(1-t^b)(1-t^c)(1-t^d)}\)}{the coefficient of a power of \(t\) is meant; so too in the fraction at the foot of p.~\Go{en-f-S2-132}{132}}
\Mis{107}{en-f-S2-133}{133}{\(t^m \Hl{t^{m'}}\)}{\(t^m \Hl{t'^{m'}}\)}{the second variable is \(t'\) in the fraction}
\Mis{108}{en-f-S2-138}{138}{perpendicular to \Hl{\(O_x\)}. \(R_{x,y}S\) will}{perpendicular to \Hl{\(Ox\)}. \(R_{x,y}S\) will}{the axis \(Ox\), as above}
\Mis{109}{en-f-S2-138}{138}{\(R_xS\), if \Hl{homogeneous}, will furnish}{\(R_xS\), if \Hl{homonymous}, will furnish}{the term defined on p.~\Go{en-f-S2-122}{122}; only a homonymous derivative has a finite denumerant}
\Mis{110}{en-f-S2-138}{138}{solutions of \Hl{\(F\)} must be solutions}{solutions of \Hl{\(S\)} must be solutions}{the system is called \(S\)}
\Mis{111}{en-f-S2-139}{139}{\(\displaystyle \Dnm S+\Dnm\left(\Hl{\frac{-x}{x}}.S\right)=\Dnm RS\)}{\(\Dnm S+\Dnm\left(\Hl{\DFrac{-x}{x}}.S\right)=\Dnm RS\)}{the sign of substitution has two strokes, as in the lemma above}
\Mis{112}{en-f-S2-139}{139}{\(\displaystyle \Dnm S+\Dnm\left(\frac{-x}{x}.S\right)=\Dnm \Hl{R}S\)}{\(\displaystyle \Dnm S+\Dnm\left(\frac{-x}{x}.S\right)=\Dnm \Hl{R_x}S\)}{as in the corrected equation below}
\Mis{113}{en-f-S2-139}{139}{\(S\{\Hl{(x+k)}, y, z, \ldots v\}\)}{\(S\{\Hl{(x+k+1)}, y, z, \ldots v\}\)}{\emph{Uncertain.} As in the next sentence, where \(x>0\) gives \(1+x\); or else \(x\) not less than \(k\) is meant}
\Mis{114}{en-f-S2-139}{139}{\(\Hl{D}\DFrac{\bar{x}}{x}S=S\Dnm R_y(\DFrac{\bar{x}}{x}\DFrac{\bar{y}}{y}\)}{\(\Hl{\Dnm}\DFrac{\bar{x}}{x}S=S\Dnm R_y(\DFrac{\bar{x}}{x}\DFrac{\bar{y}}{y}\)}{the sign of the denumerant}
\Mis{115}{en-f-S2-139}{139}{\(D\DFrac{\bar{x}}{x}S=\Hl{S}\Dnm R_y(\DFrac{\bar{x}}{x}\DFrac{\bar{y}}{y}\)}{\(D\DFrac{\bar{x}}{x}S=\Dnm R_y(\DFrac{\bar{x}}{x}\DFrac{\bar{y}}{y}\)}{as in the last equation of the page}
\Mis{116}{en-f-S2-140}{140}{\(\displaystyle \Dnm\left(R_z\Hl{\frac{\bar{x}}{x}\frac{\bar{y}}{y}\frac{\bar{z}}{z}}S\right)-\Dnm\)}{\(\Dnm\left(R_z\Hl{\DFrac{\bar{x}}{x}\DFrac{\bar{y}}{y}\DFrac{\bar{z}}{z}}S\right)-\Dnm\)}{the sign of substitution has two strokes, as in the terms before}
\Mis{117}{en-f-S2-140}{140}{\(\displaystyle S)-\Dnm(\Hl{\frac{\bar{x}}{x}\frac{\bar{y}}{y}\frac{\bar{z}}{z}}S)\)}{\(S)-\Dnm(\Hl{\DFrac{\bar{x}}{x}\DFrac{\bar{y}}{y}\DFrac{\bar{z}}{z}}S)\)}{the sign of substitution has two strokes, as in the terms before}
\MisW{118}{en-f-S2-140}{140}{eduction. The \Hl{question} above indicated}{eduction. The \Hl{equation} above indicated}{so in the next paragraph: ``the above equation''}
\Mis{119}{en-f-S2-140}{140}{\(\DFrac{\bar{x}}{x}\DFrac{\bar{y}}{y}\ldots\DFrac{\bar{z}}{z}\)}{\(\DFrac{\bar{x}}{x}\DFrac{\bar{y}}{y}\ldots\DFrac{\bar{z}}{z}\Hl{S}\)}{the system is \(S\) after the substitutions}
\Mis{120}{en-f-S2-141}{141}{\(S\Hl{.}\DFrac{\bar{x}}{x}S\)}{\(S\Hl{,\quad}\DFrac{\bar{x}}{x}S\)}{the first system is \(S\) itself, the second \(\DFrac{\bar{x}}{x}S\)}
\MisW{121}{en-f-S2-143}{143}{one another, so not only at the mere}{one another, so \Hl{that }not only at the mere}{``so that ... either of the conterminous expressions may be used''}
\Mis{122}{en-f-S2-143}{143}{rational function \Hl{\(\pi t\)} is an odd}{rational function \Hl{\(\phi t\)} is an odd}{the fraction developed is \(\frac{1}{\phi t}\)}
\Mis{123}{en-f-S2-144}{144}{\(\Hl{30}\)}{\(\Hl{-30}\)}{\(120-3\cdot 50=-30\), as in the line for \(R_z\) below}
\MisW{124}{en-f-S2-145}{145}{the connumerant \(L=\pm c\) is not the}{the connumerant \Hl{of }\(L=\pm c\) is not the}{``the same as of'' follows}
\Mis{125}{en-f-S2-145}{145}{\(ax+by+cz\Hl{+dt}\)}{\(ax+by+cz\)}{the generating function above has three factors only, so the system has three variables}
\Mis{126}{en-f-S2-145}{145}{\(\alpha x+\beta y+\gamma z\Hl{+\delta t}\)}{\(\alpha x+\beta y+\gamma z\)}{as in the first equation: three variables}
\Mis{127}{en-f-S2-146}{146}{\(\displaystyle +\frac{4m-21}{3, 9, 12;}-\frac{m-12}{3, 3, 6;}\)}{\(\displaystyle +\frac{4m-21\Hl{;}}{3, 9, 12;}-\frac{m-12}{3, 3, 6;}\)}{as in the other numerators}
\Mis{128}{en-f-S2-146}{146}{\(\displaystyle \frac{4m-21}{3, 9, 12;}-\frac{m-12}{3, 3, 6;}=0\)}{\(\displaystyle \frac{4m-21}{3, 9, 12;}-\frac{m-12\Hl{;}}{3, 3, 6;}=0\)}{as in the other numerators}
\Mis{129}{en-f-S2-146}{146}{\(\displaystyle \frac{3m-n;}{1, 6, 6;}\Hl{-}\frac{2m-n;}{-1; 2; 3;}\)}{\(\displaystyle \frac{3m-n;}{1, 6, 6;}\Hl{+}\frac{2m-n;}{-1; 2; 3;}\)}{the connumerants are added; direct counting confirms it}
\Mis{130}{en-f-S2-146}{146}{\(\displaystyle \frac{3m-n;}{1, 6, 6;}-\frac{2m-n;}{\Hl{-1; 2; 3;}}\)}{\(\displaystyle \frac{3m-n;}{1, 6, 6;}-\frac{2m-n;}{\Hl{-1, 2, 3;}}\)}{the denominatives of a simple denumerant are separated by commas}
\Mis{131}{en-f-S2-148}{148}{\(\displaystyle \frac{2i;}{1, 3, 4;}-\frac{i-1;}{1, 2, 3}\)}{\(\displaystyle \frac{2i;}{1, 3, 4;}-\frac{i-1;}{1, 2, 3\Hl{;}}\)}{as in the other denumerants}
\Mis{132}{en-f-S2-148}{148}{of the \Hl{denumeratives} being the}{of the \Hl{denominatives} being the}{the term introduced on p.~\Go{en-f-S2-128}{128} and used on p.~\Go{en-f-S2-133}{133}}
\Mis{133}{en-f-S2-151}{151}{same as in \Hl{\(G\)}, with the exception}{same as in \Hl{\(S\)}, with the exception}{\(S\) is the system, \(G\) one of its groups}
\Mis{134}{en-f-S2-152}{152}{same as in \Hl{\(G\)}, with the exception}{same as in \Hl{\(S\)}, with the exception}{\(S\) is the system, \(G\) one of its groups}
\Mis{135}{en-f-S2-153}{153}{\(-x-z-\Hl{n}=2\)}{\(-x-z-\Hl{u}=2\)}{from \(x+z-u=0\)}
\Mis{136}{en-f-S2-153}{153}{\(\displaystyle \frac{n-1;}{1, 1, 1;}\Hl{-}\frac{n-1-m;}{-1, 1, 1;}\)}{\(\displaystyle \frac{n-1;}{1, 1, 1;}\Hl{+}\frac{n-1-m;}{-1, 1, 1;}\)}{the connumerants are added, as for \(T\); the term is zero here}
\Mis{137}{en-f-S2-154}{154}{\(\displaystyle =\frac{m+n;}{\Hl{1}, 1, 1, 1;}-\frac{m-1;}{1, 1, 1, 1;}\)}{\(\displaystyle =\frac{m+n;}{\Hl{2}, 1, 1, 1;}-\frac{m-1;}{1, 1, 1, 1;}\)}{elimination of \(z\) gives \(2\theta+t+u+y=m+n\); only so does the value in the footnote follow}
\Mis{138}{en-f-S2-154}{154}{\(\displaystyle =\frac{m+n;}{\Hl{1}, 1, 1, 1;}+\frac{m-n-3;}{1, 1, 1, 1;}\)}{\(\displaystyle =\frac{m+n;}{\Hl{2}, 1, 1, 1;}+\frac{m-n-3;}{1, 1, 1, 1;}\)}{as in the corrected expression for \(T\); only so does the value in the footnote follow}
\Mis{139}{en-f-S2-154}{154}{\(\displaystyle +\frac{m-n-3;}{\Hl{1}, 1, 1, 1;}\)}{\(\displaystyle +\frac{m-n-3;}{\Hl{2}, 1, 1, 1;}\)}{so in the expression for \(T\)}
\Mis{140}{en-f-S2-155}{155}{\((1-p)y+v+u\Hl{+t}\)}{\((1-p)y+v+u\)}{\(t\) has been eliminated by \(y+t=v\)}
\Mis{141}{en-f-S2-155}{155}{\(y+z+u+\Hl{t}\)}{\(y+z+u+\Hl{v}\)}{\(t\) has been eliminated by \(y+t=v\)}
\Mis{142}{en-f-S2-157}{157}{\(\displaystyle \Hl{\frac{1}{abc\ldots l}}\Sigma\)}{\(\Sigma\)}{this factor has to go: it is not in the formula on p.~\Go{en-f-S2-91}{91}, nor in \(W_2\) and \(W_3\) on p.~\Go{en-f-S2-160}{160}}
\Mis{143}{en-f-S2-157}{157}{\(\displaystyle \frac{\phi(t)}{(1-t)^{\Hl{?}}}\)}{\(\displaystyle \frac{\phi(t)}{(1-t)^{\Hl{i}}}\)}{\emph{Uncertain.} The exponent looks like a mark of interrogation; it must be the number of the elements, which p.~\Go{en-f-S2-158}{158} calls \(i\)}
\Mis{144}{en-f-S2-157}{157}{\(\displaystyle \frac{\phi t}{(1-t)^{\Hl{?}}}\)}{\(\displaystyle \frac{\phi t}{(1-t)^{\Hl{i}}}\)}{\emph{Uncertain.} As in the line before: the number of the elements, which p.~\Go{en-f-S2-158}{158} calls \(i\)}
\Mis{145}{en-f-S2-158}{158}{\(\displaystyle \Hl{\frac{1}{abc\ldots kl}}\)}{\emph{(nothing)}}{this factor has to go, as on p.~\Go{en-f-S2-157}{157}; compare \(W_2\) on p.~\Go{en-f-S2-160}{160}}
\MisW{146}{en-f-S2-158}{158}{\(\displaystyle \frac{\Hl{1}}{(1-e^{-at})(1-e^{-bt})\ldots(1+e^{-kt})(1+e^{-lt})}\)}{\(\displaystyle \frac{\Hl{e^{nt}}}{(1-e^{-at})(1-e^{-bt})\ldots(1+e^{-kt})(1+e^{-lt})}\)}{the numerator of the formula on p.~\Go{en-f-S2-157}{157} is \((\rho e^t)^n\); so \(W_2\) on p.~\Go{en-f-S2-160}{160}}
\Mis{147}{en-f-S2-158}{158}{\Hl{odd, and \(\ldots\) \(k\), \(l\) the even}, integers}{\Hl{even, and \(\ldots\) \(k\), \(l\) the odd}, integers}{for \(\rho=-1\) an even element gives \(1-e^{-at}\) and an odd one \(1+e^{-kt}\), as on p.~\Go{en-f-S2-159}{159}}
\Mis{148}{en-f-S2-158}{158}{\(\Hl{co_{2t}\phi(t^2)=co_t}\phi(T)\)}{\(\Hl{co_{2l}\phi(t^2)=co_l}\phi(T)\)}{the index is \(l\), as in the first equation}
\MisW{149}{en-f-S2-158}{158}{This an essential part of the theorem.}{This \Hl{is }an essential part of the theorem.}{}
\Mis{150}{en-f-S2-159}{159}{\(\displaystyle \Hl{(s_2+3\sigma_2)+\frac{1}{2880}(s_4+15\sigma_4)}\)}{\(\displaystyle \Hl{(s_2+3\sigma_2)t^2+\frac{1}{2880}(s_4+15\sigma_4)t^4}\)}{the powers of \(t\) are missing; compare \(W_1\)}
\Mis{151}{en-f-S2-159}{159}{\(\displaystyle \frac{\nu^2t}{1.2.3})(1-\frac{1}{24}s_2\Hl{t_2})\}\)}{\(\displaystyle \frac{\nu^2t}{1.2.3})(1-\frac{1}{24}s_2\Hl{t})\}\)}{}
\Mis{152}{en-f-S2-160}{160}{\(\displaystyle \times e^{\frac{1}{24}s_2t^2}\times e^{\frac{1}{2880}s_4t^4}\)}{\(\displaystyle \times e^{\Hl{-}\frac{1}{24}s_2t^2}\times e^{\frac{1}{2880}s_4t^4}\)}{so in Example 1 on p.~\Go{en-f-S2-159}{159} and in the next line}
\Mis{153}{en-f-S2-160}{160}{\(\displaystyle \{\frac{\nu^4}{24}-\frac{s_2}{\Hl{24}}\nu^2+(\frac{s_2^2}{1152}\)}{\(\displaystyle \{\frac{\nu^4}{24}-\frac{s_2}{\Hl{48}}\nu^2+(\frac{s_2^2}{1152}\)}{\(\frac{\nu^2}{1.2}\) multiplied by \(\frac{s_2}{24}\)}
\Mis{154}{en-f-S2-160}{160}{\(\displaystyle =\frac{(-)^n1}{8}\Hl{+}\frac{1}{8}\{\frac{n;}{2;}\)}{\(\displaystyle =\frac{(-)^n1}{8}\Hl{=}\frac{1}{8}\{\frac{n;}{2;}\)}{the two expressions are equal; \(W_2\) is \(\frac{(-)^n}{8}\), as p.~\Go{en-f-S2-161}{161} uses it}
\Mis{155}{en-f-S2-161}{161}{\((1-\theta^3e^{\Hl{-nt}})(1-e^{-7t}\)}{\((1-\theta^3e^{\Hl{-4t}})(1-e^{-7t}\)}{the factor belongs to the element 4}
\MisW{156}{en-f-S2-161}{161}{\(\Hl{\{\theta^n+\theta^{n+5}-2\theta^{n+1}-2\theta^{n+6}\}}\)}{\(\Hl{\Sigma\{\theta^n-2\theta^{n+1}-2\theta^{n+4}+\theta^{n+5}+2\theta^{n+6}\}}\)}{the product in the line before, multiplied out with \(\theta^7=1\); the next line agrees with it}
\Mis{157}{en-f-S2-163}{163}{\(\displaystyle \frac{35}{24}\}+\frac{\Hl{2}}{9}\{\frac{\nu+\frac{3}{2};}{3;}\)}{\(\displaystyle \frac{35}{24}\}+\frac{\Hl{1}}{9}\{\frac{\nu+\frac{3}{2};}{3;}\)}{the third wave is \(\frac{2}{9}\) when 3 divides \(n\), and otherwise \(-\frac{1}{9}\); the next display uses \(\frac{2}{9}\) as its greatest value}
\Mis{158}{en-f-S2-163}{163}{\(\displaystyle \frac{7}{144}=\frac{\Hl{330}}{720}<\frac{1}{2}\)}{\(\displaystyle \frac{7}{144}=\frac{\Hl{339}}{720}<\frac{1}{2}\)}{the sum of the three fractions as printed}
\Mis{159}{en-f-S2-163}{163}{\(\displaystyle \frac{13419}{10}\nu^2-\frac{\Hl{190325}}{126}\}\)}{\(\displaystyle \frac{13419}{10}\nu^2-\frac{\Hl{790575}}{126}\}\)}{calculated from the formula for \(W_1\) on p.~\Go{en-f-S2-159}{159}: the constant is \(\frac{263525}{42}=\frac{790575}{126}\)}
\Mis{160}{en-f-S2-163}{163}{\(\displaystyle \frac{1}{\Hl{5760}}\{\frac{\nu^6}{5}-35\nu^4\)}{\(\displaystyle \frac{1}{\Hl{725760}}\{\frac{\nu^6}{5}-35\nu^4\)}{so in the text above}
\Mis{161}{en-f-S2-164}{164}{\(\displaystyle n+\frac{\Hl{(r-1)r}}{4}\)}{\(\displaystyle n+\frac{\Hl{r(r+1)}}{4}\)}{half the sum of \(1, 2, \ldots r\); it gives 14 for \(r=7\)}
\Mis{162}{en-f-S2-164}{164}{\(\displaystyle n-\frac{\Hl{(r-1)r}}{4}\)}{\(\displaystyle n-\frac{\Hl{r(r+1)}}{4}\)}{as in the first value; it gives \(n-14\) for \(r=7\)}
\Mis{163}{en-f-S2-164}{164}{\(n-r\)}{\(\displaystyle n-r\Hl{+\frac{r(r+1)}{4}}\)}{\(n-r\) takes the place of \(n\), not of \(\nu\); for \(r=7\) this gives \(n+7\)}
\Mis{164}{en-f-S2-165}{165}{\(\displaystyle \nu^3+\frac{9191}{48}\}+\frac{1}{768}\)}{\(\displaystyle \nu^3+\frac{9191}{48}\Hl{\nu}\}+\frac{1}{768}\)}{the wave is an odd function of \(\nu\); so by the formula for \(W_1\) on p.~\Go{en-f-S2-159}{159}}
\Mis{165}{en-f-S2-165}{165}{\(\displaystyle \Hl{\frac{\nu+\frac{1}{2}:}{2:}-\frac{\nu-\frac{1}{2}:}{2:}}\)}{\(\displaystyle \Hl{\frac{\nu-\frac{1}{2}:}{2:}-\frac{\nu+\frac{1}{2}:}{2:}}\)}{for \(n=0\) the second wave is \(\frac{1}{768}\left(\nu^2-\frac{161}{12}\right)\), positive, and \(\nu-\frac{1}{2}=10\) is even}
\Mis{166}{en-f-S2-165}{165}{\(\displaystyle +\frac{1}{25}\{(\frac{\nu-\frac{1}{2}:}{4:}\)}{\(\displaystyle +\frac{1}{25}\{\Hl{2}(\frac{\nu-\frac{1}{2}:}{4:}\)}{the first pair needs the factor 2: the fifth wave is \(\frac{2}{25}, \frac{1}{25}, 0, -\frac{1}{25}, -\frac{2}{25}\) for \(n=0, 1, 2, 3, 4\)}
\MisW{167}{en-f-S2-165}{165}{\(\displaystyle \Hl{\left(\frac{\nu-\frac{1}{2}:}{4:}-\frac{\nu+\frac{1}{2}:}{4:}\right)+\left(\frac{\nu-\frac{3}{2}:}{4:}-\frac{\nu+\frac{3}{2}:}{4:}\right)}\)}{\(\displaystyle \Hl{\left(\frac{\nu-\frac{1}{2}:}{5:}-\frac{\nu+\frac{1}{2}:}{5:}\right)+\left(\frac{\nu-\frac{3}{2}:}{5:}-\frac{\nu+\frac{3}{2}:}{5:}\right)}\)}{the wave belongs to the element 5}
\MisW{168}{en-f-S2-165}{165}{\(\displaystyle \Hl{\left\{\left(\frac{\nu+\frac{3}{2}:}{6:}-\frac{\nu-\frac{3}{2}:}{6:}\right)+\frac{1}{36}\left(\frac{\nu+\frac{5}{2}:}{6:}-\frac{\nu-\frac{5}{2}:}{6:}\right)+\left(\frac{\nu+\frac{1}{2}:}{6:}-\frac{\nu-\frac{1}{2}:}{6:}\right)\right\}}\)}{\(\displaystyle \Hl{\left(\frac{\nu+\frac{3}{2}:}{6:}-\frac{\nu-\frac{3}{2}:}{6:}\right)+\frac{1}{36}\left\{\left(\frac{\nu+\frac{5}{2}:}{6:}-\frac{\nu-\frac{5}{2}:}{6:}\right)+\left(\frac{\nu+\frac{1}{2}:}{6:}-\frac{\nu-\frac{1}{2}:}{6:}\right)\right\}}\)}{the brace belongs after \(\frac{1}{36}\): the sixth wave is \(\frac{1}{18}, \frac{1}{36}, -\frac{1}{36}, -\frac{1}{18}, -\frac{1}{36}, \frac{1}{36}\) for \(n=0, 1, 2, 3, 4, 5\)}
\Mis{169}{en-f-S2-165}{165}{from a \Hl{denumerantive} proper. The}{from a \Hl{denumerant} proper. The}{p.~\Go{en-f-S2-164}{164} distinguishes denumerantive functions from denumerants}
\Mis{170}{en-f-S2-169}{169}{\(vut\ldots \Hl{xyz}\)}{\(vut\ldots \Hl{zyx}\)}{the reverse order, as in the groups below}
\Mis{171}{en-f-S2-170}{170}{of such \Hl{exterior} point with the}{of such \Hl{interior} point with the}{the proof is about an interior point at the end of the sequence}
\Mis{172}{en-f-S2-170}{170}{crosses \(uv\), \Hl{\(x\)} will be contained}{crosses \(uv\), \Hl{\(z\)} will be contained}{if \(yz\) crosses \(uv\), \(z\) lies between \(uv\) and \(y'\); the end of the sentence speaks of \(z\)}
\Mis{173}{fr-f-S2-176}{176}{\(\displaystyle \frac{kab + a + b + 2n' - 1}{2} + (\Hl{n'}; a\)}{\(\displaystyle \frac{kab + a + b + 2n' - 1}{2} + (\Hl{n' - 1}; a\)}{\emph{Uncertain.} For \(a=2\), \(b=3\), \(n=5\) there are 5 solutions (zeros counted), the formula gives 6; with \(n'-1\) it is always right. Or \(n=kab+n'\) was meant, with \(+1\) for \(-1\).}
\Mis{174}{fr-f-S2-176}{176}{\Hl{ou}}{\Hl{où}}{}
\Mis{175}{fr-f-S2-176}{176}{\(\displaystyle E\left(\frac{a\nu' - \nu a'\Hl{ + 1}}{a'}\right)\)}{\(\displaystyle E\left(\frac{a\nu' - \nu a'}{a'}\right)\)}{for \(a=2\), \(b=3\), \(\nu=3\) there are 3 solutions, the formula gives 2; without \(+1\) it is right in every case tried}
\MisW{176}{fr-f-S2-176}{176}{termes qu'il a de fonctions convergentes}{termes qu'il \Hl{y }a de fonctions convergentes}{}
\Mis{177}{fr-f-S2-176}{176}{de \Hl{fonctions} convergentes vers}{de \Hl{fractions} convergentes vers}{the convergents of the continued fraction for \(\frac{a}{b}\)}
\Mis{178}{fr-f-S2-177}{177}{celle \Hl{d'Eisentein} pour déterminer}{celle \Hl{d'Eisenstein} pour déterminer}{}
\Mis{179}{fr-f-S2-177}{177}{\(\lambda_i = \Hl{\epsilon_1, \epsilon_2, \ldots \epsilon_i}\)}{\(\lambda_i = \Hl{\epsilon_1 \epsilon_2 \ldots \epsilon_i}\)}{The product of the \(\epsilon\) is meant, not a row of them: with it the next formula holds, once the missing term in \(a_0\) is supplied there.}
\Mis{180}{fr-f-S2-178}{178}{\(\displaystyle \frac{l^2(p - 1)(q - 1)}{\Hl{2k^2}}\)}{\(\displaystyle \frac{l^2(p - 1)(q - 1)}{\Hl{k^2}}\)}{so on p.~\Go{en-f-S2-180}{180}; for \(p=5\), \(q=3\), \(k=2\), \(l=1\) both sides are 2}
\Mis{181}{fr-f-S2-179}{179}{\(E(\lambda \Hl{p})\)}{\(E(\lambda \Hl{q})\)}{both sides increase by \(E(\lambda q)\), as said just before}
\Mis{182}{fr-f-S2-180}{180}{\(E(\lambda p) \Hl{+ }E(\lambda q)\)}{\(E(\lambda p) E(\lambda q)\)}{the product is meant, as the next line shows}
\MisW{183}{fr-f-S2-180}{180}{module \(k\), les quantités \(k'e\)}{module \(k\), \Hl{supposons que }les quantités \(k'e\)}{\emph{Uncertain.} A word such as this is missing before the subjunctive; which one is uncertain}
\Mis{184}{fr-f-S2-180}{180}{\(\displaystyle + \sum_{\omega=0}^{\omega=\frac{p-e}{k}} \Hl{\Sigma}(\omega\frac{q}{p}\)}{\(\displaystyle + \sum_{\omega=0}^{\omega=\frac{p-e}{k}} \Hl{E}(\omega\frac{q}{p}\)}{}
\Mis{185}{en-f-S2-185}{185}{\(Ax + By + Cz = \Hl{0}\)}{\(Ax + By + Cz = \Hl{\sigma}\)}{the plane does not pass through the origin; the equations that follow divide by \(\sigma\)}
\Mis{186}{en-f-S2-187}{187}{\Hl{\(D\)} signifying the discriminant,}{\Hl{\(\Delta\)} signifying the discriminant,}{\(D\) is here the fourth coefficient; the formula has \(\Delta\)}
\Mis{187}{en-f-S2-188}{188}{\(\displaystyle \text{ is } \frac{1}{2}\left\{1 + \Hl{\frac{\surd(1 + m)}{2}}\right\}\)}{\(\displaystyle \text{ is } \frac{1}{2}\left\{1 + \Hl{\surd\frac{1 + m}{2}}\right\}\)}{so just before and in the equations that follow}
\Mis{188}{en-f-S2-189}{189}{\(\displaystyle \Hl{[\surd\{2(1 + m)\} + 1 + m]}\{\frac{\alpha + \alpha'}{2}\)}{\(\displaystyle \Hl{\frac{4}{\surd\{2(1 + m)\} + 1 + m}}\{\frac{\alpha + \alpha'}{2}\)}{the form is \(\frac{\alpha+\alpha'}{\rho}x+\ldots\), with \(\rho=\frac{1}{2}[\surd\{2(1+m)\}+1+m]\) from p.~\Go{en-f-S2-188}{188}}
\Mis{189}{en-f-S2-190}{190}{centre is drawn through \(A\), \(Z\),}{centre is \Hl{\(O\),}drawn through \(A\), \(Z\),}{the letter \(O\) is missing; it is used below and stands at the centre in the figure}
\Mis{190}{en-f-S2-191}{191}{\(\Hl{\cdot 73025x + \cdot 73025y + \cdot 73025z}\)}{\(\Hl{\cdot 73205x + \cdot 73205y + \cdot 73205z}\)}{\(\surd 3-1=\cdot 73205\)}
\Mis{191}{en-f-S2-192}{192}{\(\displaystyle \frac{\surd 3 - 1}{\surd 3 + 1}, \text{ or } 2 - \surd 3 = \cdot \Hl{26895}\)}{\(\displaystyle \frac{\surd 3 - 1}{\surd 3 + 1}, \text{ or } 2 - \surd 3 = \cdot \Hl{26795}\)}{}
\Mis{192}{en-f-S2-193}{193}{\(KN\Hl{Q}\)}{\(KN\Hl{O}\)}{the third point of the matrix, \(x=y=z\), is \(O\) in the figure on p.~\Go{en-f-S2-189}{189}, and so on pp.~\Go{en-f-S2-194}{194} and \Go{en-f-S2-195}{195}}
\Mis{193}{en-f-S2-193}{193}{\(\surd(x^2 + y^2) < z \Hl{<} y > x\)}{\(\surd(x^2 + y^2) < z \Hl{>} y > x\)}{\(z>\surd(x^2+y^2)\) makes \(z\) greater than \(y\); so the matrix of \(ZKN\)}
\Mis{194}{en-f-S2-194}{194}{\(G'YGX\)}{\(G'Y\Hl{\), \(}GX\)}{two arcs, \(G'Y\) and \(GX\)}
\Mis{195}{en-f-S2-194}{194}{\(\Hl{\cdot 8090x + \cdot 8090y + \cdot 3351z}\)}{\(\Hl{\cdot 8085x + \cdot 8085y + \cdot 3349z}\)}{\(\frac{2F}{N+Q}\) and \(\frac{2H}{N+Q}\) from the values just given}
\Mis{196}{en-f-S2-197}{197}{\(\displaystyle c = \Hl{\frac{4}{5}}\)}{\(\displaystyle c = \Hl{\frac{4}{3}}\)}{\(c\) lies between 1 and \(\surd 2\); \(\frac{4}{3}\) gives \(\cos 2\phi = -\frac{11}{25}\)}
\Mis{197}{en-f-S2-197}{197}{\(\displaystyle \cos 2\phi = - \frac{11}{25} = - \Hl{44}\)}{\(\displaystyle \cos 2\phi = - \frac{11}{25} = - \Hl{\cdot 44}\)}{the decimal point is missing}
\Mis{198}{en-f-S2-198}{198}{\(\displaystyle z^2 - \frac{3}{2}\Hl{y} = 0\)}{\(\displaystyle z^2 - \frac{3}{2}\Hl{y^2} = 0\)}{from \(z^2 > \frac{3}{2}(y^2 + x^2)\) with \(x = 0\); the matrix has \(\surd 3\), \(\surd 2\)}
\Mis{199}{en-f-S2-202}{202}{\(\displaystyle \delta < \frac{\frac{1}{2}}{5\frac{1}{2}} \Hl{<} \frac{1}{11}\)}{\(\displaystyle \delta < \frac{\frac{1}{2}}{5\frac{1}{2}} \Hl{=} \frac{1}{11}\)}{the two fractions are equal}
\Mis{200}{en-f-S2-202}{202}{\(\displaystyle \frac{e^2}{2 + \Hl{e}}\)}{\(\displaystyle \frac{e^2}{2 + \Hl{2e}}\)}{from \(\epsilon_i\) on p.~\Go{en-f-S2-201}{201} with \(i = 2\)}
\Mis{201}{en-f-S2-202}{202}{\(\displaystyle \frac{e^2}{2 - \Hl{e}}\)}{\(\displaystyle \frac{e^2}{2 - \Hl{2e}}\)}{from \(\eta_i\) on p.~\Go{en-f-S2-201}{201} with \(i = 2\)}
\Mis{202}{en-f-S2-203}{203}{\(\displaystyle \frac{1 + c}{1 - c} + \frac{g}{c} \tan^{-1} \Hl{\frac{b}{c}}\)}{\(\displaystyle \frac{1 + c}{1 - c} + \frac{g}{c} \tan^{-1} \Hl{\frac{c}{b}}\)}{the integration gives \(\tan^{-1}\frac{c}{b}\), which tends to the \(\frac{\pi}{2}\) stated below}
\Mis{203}{en-f-S2-203}{203}{\(\displaystyle \frac{1 + c}{1 - c} + \frac{g}{(1 - \epsilon)c} \tan^{-1} \Hl{\frac{b}{c}}\)}{\(\displaystyle \frac{1 + c}{1 - c} + \frac{g}{(1 - \epsilon)c} \tan^{-1} \Hl{\frac{c}{b}}\)}{as in the integral before it}
\Mis{204}{en-f-S2-203}{203}{\(\displaystyle \frac{1 + c}{1 - c} + \frac{1}{c} \tan^{-1} \Hl{\frac{b}{c}}\)}{\(\displaystyle \frac{1 + c}{1 - c} + \frac{1}{c} \tan^{-1} \Hl{\frac{c}{b}}\)}{as in the integral before it; the limit for small \(b\) is \(\frac{\pi}{2}\)}
\Mis{205}{en-f-S2-205}{205}{equal, the \Hl{former} (the extreme}{equal, the \Hl{latter} (the extreme}{on p.~\Go{en-f-S2-201}{201} \(\eta_i\) is the error in defect, and for odd \(i\) it is the greater}
\Mis{206}{en-f-S2-205}{205}{\(\Hl{fx + b}\)}{\(\Hl{f + gx}\)}{\emph{Uncertain.} \(b\) is already a coefficient under the root; p.~\Go{en-f-S2-202}{202} has \(f + gx\), but \(fx + g\) may have been meant here}
\Mis{207}{en-f-S2-209}{209}{\(\displaystyle F(c)\Hl{ - \log \frac{2}{b}}\)}{\(F(c)\)}{both expressions contain \(\log\frac{2}{b}\) already; for \(i = 2\) they are the limits to \(F(c)\) on p.~\Go{en-f-S2-205}{205}}
\Mis{208}{en-f-S2-209}{209}{\(\displaystyle \frac{\cos \frac{2k - 1}{\Hl{2k}}\pi}{\surd\left\{1 + \left(\sin \frac{2k - 1}{2i}\pi\right)^2\right\}}\)}{\(\displaystyle \frac{\cos \frac{2k - 1}{\Hl{2i}}\pi}{\surd\left\{1 + \left(\sin \frac{2k - 1}{2i}\pi\right)^2\right\}}\)}{so in the two sines of the same term}
\Mis{209}{en-f-S2-209}{209}{\(\displaystyle \int_0^{\frac{\pi}{4}} \Hl{dt} \frac{\theta \sin \theta}{\surd(\cos 2\theta)}\)}{\(\displaystyle \int_0^{\frac{\pi}{4}} \Hl{d\theta} \frac{\theta \sin \theta}{\surd(\cos 2\theta)}\)}{the variable is \(\theta\)}
\Mis{210}{en-f-S2-211}{211}{\(2.4.6 \ldots (2r - 2) \Hl{2r}\)}{\(2.4.6 \ldots (2r - 2) \Hl{(2r)^2}\)}{needed for the values of \(V_2\), \(V_4\), \(V_6\) on p.~\Go{en-f-S2-212}{212}; so in the formula for \(K_{2i}\) on p.~\Go{en-f-S2-213}{213}}
\Mis{211}{en-f-S2-214}{214}{\(\displaystyle \int_0^{\frac{\pi}{2}}\frac{\log\cos\theta}{\{1-b^2(\cos\theta)^2\}^n}\)}{\(\displaystyle \int_0^{\frac{\pi}{2}}\frac{\log\cos\theta}{\{1-b^2(\cos\theta)^2\}^n}\Hl{d\theta}\)}{so in the integral to which the note belongs}
\Mis{212}{en-f-S2-214}{214}{\(\displaystyle +\frac{1}{1-e^2}\log\Hl{\frac{2}{(1+e)^e}}\)}{\(\displaystyle +\frac{1}{1-e^2}\log\Hl{\{2(1-e)^e\}}\)}{checked by integration; only so does \(e = -1\) give \(\frac{1}{4} + \frac{1}{2}\log 2\), as stated below}
\Mis{213}{en-f-S2-219}{219}{on \Hl{\(QR\), \(PS\)} respectively. Hence}{on \Hl{\(PQ\), \(RS\)} respectively. Hence}{\(f\) belongs to \(PS\) and \(QR\); the couple below has \(f'.PQ\)}
\Mis{214}{en-f-S2-220}{220}{pressures, and \Hl{\(N\)} the face-force}{pressures, and \Hl{\(Q\)} the face-force}{\(Q\) on p.~\Go{en-f-S2-219}{219}; \(N\) is the pressure on \(OP\)}
\Mis{215}{en-f-S2-222}{222}{vertical plane \Hl{parallel} to the}{vertical plane \Hl{perpendicular} to the}{\emph{Uncertain.} The sections treated are parallel to the side walls (p.~\Go{en-f-S2-218}{218}), so perpendicular to the revetment; perhaps ``parallel to the side walls'' was meant}
\Mis{216}{en-f-S2-224}{224}{\((1-\gamma^2)-2\gamma\tan\Hl{\lambda}=0\)}{\((1-\gamma^2)-2\gamma\tan\Hl{(\lambda)}=0\)}{the relative angle \((\lambda)\), as before and after; \(\lambda\) is the absolute angle of repose (p.~\Go{en-f-S2-223}{223})}
\Mis{217}{en-f-S2-228}{228}{\(\Hl{P\{(i_1)^{r-1}\}P\{(i_2)^{r-2}\}\ldots P(i_{r-1})}\)}{\(\Hl{P\{(i_1)^r\}P\{(i_2)^{r-1}\}\ldots P(i_r)}\)}{so calculated in the example, and so the case \(r = 1\) is the theorem of p.~\Go{en-f-S2-225}{225}}
\Mis{218}{en-f-S2-228}{228}{\(\displaystyle i_{r-1})\times\frac{n}{i_1i_2\ldots i_r}]\)}{\(\displaystyle i_{r-1})\times\frac{n}{i_1i_2\ldots i_r\Hl{;}}]\)}{the sign of p.~\Go{en-f-S2-225}{225}: unity when \(n\) contains \(i_1i_2\ldots i_r\), otherwise zero; so the example}
\Mis{219}{fr-f-S2-230}{230}{\Hl{Par} ce cas on trouve}{\Hl{Pour} ce cas on trouve}{}
\Mis{220}{fr-f-S2-231}{231}{ne peut \Hl{les }contenir comme facteurs}{ne peut contenir comme facteurs}{}
\Mis{221}{fr-f-S2-232}{232}{\(E_n\Hl{=}E_{n'}\text{ (mod }2^i)\)}{\(E_n\Hl{\equiv}E_{n'}\text{ (mod }2^i)\)}{a congruence, as in \(1^\circ\)}
\Mis{222}{fr-f-S2-233}{233}{sait que \Hl{\(E_2\)} appartient encore}{sait que \Hl{\(E_9\)} appartient encore}{the index is 9; \(E_2 = 5\) is not of the form \(9k-2\)}
\MisW{223}{fr-f-S2-236}{236}{(\emph{Lehrbuch der Statik}; \Hl{Lepzig}, 1837),}{(\emph{Lehrbuch der Statik}; \Hl{Leipzig}, 1837),}{}
\Mis{224}{fr-f-S2-236}{236}{\emph{Journal de Crelle}, \Hl{1,} \textsc{xviii}, p.}{\emph{Journal de Crelle}, \Hl{t.} \textsc{xviii}, p.}{``tome''; so on p.~\Go{en-f-S2-239}{239}}
\MisW{225}{fr-f-S2-237}{237}{\Hl{\(OE'\), \(OF'\) correspondent respectivement à \(O'O\), \(O'E\), \(O'F\)},}{\Hl{\(OE\), \(OF\) correspondent respectivement à \(O'O\), \(O'E'\), \(O'F'\)},}{\(O\), \(E\), \(F\) lie in the plane \(P\), and \(O'\), \(E'\), \(F'\) in \(P'\)}
\Mis{226}{fr-f-S2-238}{238}{donner le moyen de \Hl{la} construire.}{donner le moyen de \Hl{le} construire.}{the plane (``un plan'')}
\Mis{227}{fr-f-S2-238}{238}{égaux par rapport \Hl{an} \emph{pivot} de cette}{égaux par rapport \Hl{au} \emph{pivot} de cette}{}
\Mis{228}{fr-f-S2-239}{239}{lignes \Hl{et} centres rencontrent}{lignes \Hl{des} centres rencontrent}{``ligne des centres'' on p.~\Go{en-f-S2-238}{238}}
\Mis{229}{fr-f-S2-239}{239}{doivent être \Hl{très-éloignés} de ces}{doivent être \Hl{éloignés} de ces}{\emph{Uncertain.} Only the ratio of the distances is fixed, they need not be great; what stood in place of ``très-'' is uncertain}
\Mis{230}{fr-f-S2-241}{241}{\emph{Comptes rendus} (\Hl{26} janvier 1861).}{\emph{Comptes rendus} (\Hl{28} janvier 1861).}{the sitting was that of 28 January; so in the title on p.~\Go{en-f-S2-234}{234}}
\Mis{231}{fr-f-S2-242}{242}{rotation \Hl{m'a} forcément conduit}{rotation \Hl{m'ont} forcément conduit}{the subject is the plural "Mes recherches"}
\MisW{232}{fr-f-S2-243}{243}{observation très-importante, \Hl{voir} que 6}{observation très-importante, \Hl{savoir} que 6}{}
\Mis{233}{fr-f-S2-243}{243}{par la même \Hl{droit}. Je dois ajouter}{par la même \Hl{droite}. Je dois ajouter}{}
\Mis{234}{fr-f-S2-244}{244}{dont chacun \Hl{joint} d'un rapport}{dont chacun \Hl{jouit} d'un rapport}{}
\Mis{235}{fr-f-S2-244}{244}{restent admettra une \Hl{solution.”}}{restent admettra une \Hl{solution.}}{\emph{Uncertain.} No quotation is opened before; either this mark is superfluous or the opening one is missing}
\Mis{236}{fr-f-S2-245}{245}{solutions qui \Hl{différent} dans les}{solutions qui \Hl{diffèrent} dans les}{}
\MisW{237}{fr-f-S2-246}{246}{par des \Hl{égales} d'un rang exclusivement}{par des \Hl{cycles} d'un rang exclusivement}{"substitutions cycliques d'ordre pair" on p.~\Go{en-f-S2-248}{248}; "cyclical substitutions, all of an even order" on p.~\Go{en-f-S2-291}{291}}
\Mis{238}{fr-f-S2-246}{246}{indices, disons \Hl{\(\nu\)} (nombre qu'on}{indices, disons \Hl{\(\mu\)} (nombre qu'on}{the number of the indices is \(\mu\) in all that follows}
\Mis{239}{fr-f-S2-246}{246}{valeurs de ces \Hl{\(\nu\)} indices de la}{valeurs de ces \Hl{\(\mu\)} indices de la}{as in the lines that follow, "les \(\mu\) indices"}
\Mis{240}{fr-f-S2-249}{249}{\(\nu_e<\Hl{n-1}\)}{\(\nu_e<\Hl{n-\mu+1}\)}{the last factor \(\nu_e+\mu-1\) is at most \(n-1\); for \(\mu=2\) this is the condition of p.~\Go{en-f-S2-247}{247}}
\MisW{241}{fr-f-S2-249}{249}{pourvu que \(\mu r\) soit inférieur à \Hl{\(n\)}.}{pourvu que \(\mu r\) soit inférieur à \Hl{\(n-1\)}.}{for \(\mu r=n-1\) the only product is \(1.2\ldots(n-1)\), not divisible by \(n\); so on p.~\Go{en-f-S2-293}{293}, \(ir<n-1\)}
\Mis{242}{fr-f-S2-250}{250}{\(\Hl{(a,b,\ldots,h,k+\theta)(b,\ldots,h)}\)}{\(\Hl{(a,b,\ldots,h,k)(b,\ldots,h,k+\theta)}\)}{the numerator is \(pD-qN\)}
\Mis{243}{fr-f-S2-252}{252}{\(r-sk\Hl{>}1\)}{\(r-sk\Hl{\geqslant}1\)}{\(r\) is only known to be at least \(ks+1\); the conclusion still holds, because \(s\theta<1\)}
\Mis{244}{fr-f-S2-252}{252}{Toujours excluant le \Hl{cas,} on a en}{Toujours excluant le \Hl{casoù} on a en}{the case \(x=0\), \(y=0\) is the one that is excluded}
\MisW{245}{fr-f-S2-253}{253}{du théorème Lagrange donné dans}{du théorème \Hl{de }Lagrange donné dans}{}
\Mis{246}{en-f-S2-258}{258}{\(\displaystyle \frac{l'}{l^k}+\text{a }(\Hl{k}\text{th})\text{ integer}\)}{\(\displaystyle \frac{l'}{l^k}+\text{a }(\Hl{l}\text{th})\text{ integer}\)}{as \(a\) and \(b\) in the terms before; \(k\) is the exponent}
\Mis{247}{en-f-S2-259}{259}{the \Hl{trinomial} coefficient \(\frac{\Pi n}{\Pi\nu\Pi\nu'}\),}{the \Hl{binomial} coefficient \(\frac{\Pi n}{\Pi\nu\Pi\nu'}\),}{the denominator has two factors, with \(\nu+\nu'=n\)}
\Mis{248}{en-f-S2-259}{259}{\(q_{2n-1}+\mu \Hl{q_{2n-1}}\delta_1+\ldots\)}{\(q_{2n-1}+\mu \Hl{q_{2n-2}}\delta_1+\ldots\)}{the indices of \(q\) and \(\delta\) add up to \(2n-1\) in every term}
\Mis{249}{en-f-S2-259}{259}{\(\Hl{q_{2n}}\)}{\(\Hl{q_{2n-1}}\)}{\(q_{2n-1}\) is the coefficient that belongs to \(\nu_{2n}\) and \(B_n\)}
\Mis{250}{en-f-S2-261}{261}{law for the \Hl{numerators}; and so if}{law for the \Hl{denominators}; and so if}{the law for the numerators is proved after this}
\Mis{251}{en-f-S2-269}{269}{\(\Hl{763}\)}{\(\Hl{563}\)}{7 already stands in 127 and 5 is wanting}
\Mis{252}{en-f-S2-273}{273}{\(\Hl{2, 3, 1}\)}{\(\Hl{3, 2, 1}\)}{\(\alpha'\) is formed as \(\beta'\) and \(\gamma'\); the printed lines are those of \(\alpha\)}
\Mis{253}{en-f-S2-273}{273}{\(\Hl{3, 1, 2}\)}{\(\Hl{2, 1, 3}\)}{the third line of \(\alpha'\), as in \(\beta'\) and \(\gamma'\)}
\Mis{254}{en-f-S2-274}{274}{\(a_3\Hl{\alpha}\)}{\(a_3\Hl{\alpha'}\)}{as the first form in the table on p.~\Go{en-f-S2-273}{273}; with three equal \(\alpha\) the cyclic changes give nothing new, and this is the family of 4}
\Mis{255}{en-f-S2-284}{284}{is, 108, \Hl{24} and 12 substitutions}{is, 108, \Hl{54} and 12 substitutions}{\(\pi(9)/(280\times 24)=54\)}
\MisW{256}{en-f-S2-284}{284}{number of \Hl{\(r\)-ads} belonging to}{number of \Hl{synthemes of \(n\)-ads} belonging to}{the formula counts the synthemes of \(m\) \(n\)-ads; with \(m=n=3\) it gives the 280 of the line before}
\MisW{257}{en-f-S2-287}{287}{the first, \Hl{second}, and fourth synthemes}{the first, \Hl{third}, and fourth synthemes}{the second synthemes consist of trinomial triads, as the next words say}
\Mis{258}{en-f-S2-291}{291}{\(\displaystyle \Hl{\frac{1.1.3\ldots(2n-1)}{2.4.6\ldots(2n)}}\)}{\(\displaystyle \Hl{-\frac{1.1.3\ldots(2n-3)}{2.4.6\ldots(2n)}}\)}{from the general formula with \(\rho=-\frac{1}{2}\); the ratio \(n\) to \(n-1\) that follows agrees with this}
\Mis{259}{en-f-S2-292}{292}{\(\Hl{\Sigma}(\rho+1)(\rho+2)\ldots(\rho+n\)}{\((\rho+1)(\rho+2)\ldots(\rho+n\)}{a single product is meant, the one displayed above}
\Mis{260}{en-f-S2-292}{292}{\(\displaystyle \left(\int_0^x\frac{dxx^{e-1}}{\Hl{1-x}}\right)^r\)}{\(\displaystyle \left(\int_0^x\frac{dxx^{e-1}}{\Hl{1-x^m}}\right)^r\)}{as in the next formula; \(m\) is here the modulus, \(\mu\) in the text}
\Mis{261}{en-f-S2-292}{292}{\(\displaystyle \text{since }\frac{d\Hl{\psi}}{dx}=\frac{x^{e-1}}{1-x^m}\)}{\(\displaystyle \text{since }\frac{d\Hl{\phi}}{dx}=\frac{x^{e-1}}{1-x^m}\)}{\emph{Uncertain.} The right side is the derivative of \(\phi\); or \(\psi\) is right and the factor \(\rho\psi\) is missing on the right side}
\Mis{262}{en-f-S2-293}{293}{\(\displaystyle u_n - \Hl{u_{n+\mu}} = \frac{\rho}{n-e} u_{n-e}\)}{\(\displaystyle u_n - \Hl{u_{n-\mu}} = \frac{\rho}{n-e} u_{n-e}\)}{from \((1-x^{\mu})\psi'=\rho x^{e-1}\psi\) with \(\psi=\Sigma\frac{u_n}{n}x^n\)}
\Mis{263}{en-f-S2-293}{293}{\(\Hl{n = 8, \quad r = 3, \quad \mu = 2}\)}{\(\Hl{n = 9, \quad r = 3, \quad \mu = 3}\)}{the products are two groups of three consecutive numbers up to 8, so \(n-1=8\), \(\mu=3\), \((n-r)/\mu=2\)}
\Mis{264}{en-f-S2-293}{293}{\(\phi(\Hl{8, 3, 2, 1})\)}{\(\phi(\Hl{9, 3, 3, 1})\)}{as the products show; see the line before}
\Mis{265}{en-f-S2-293}{293}{\(5.6.7\Hl{ + 1.2.3.5.6.8}\)}{\(5.6.7\)}{5.6.8 is no group of consecutive numbers; the other six products give 37260, the right number for \(n=9\), \(r=3\), \(\mu=3\)}
\Mis{266}{en-f-S2-297}{297}{\(2n-4) \ldots \Hl{\{2n-(2r-1)\}}\)}{\(2n-4) \ldots \Hl{(2n-2r)}\)}{\(2r\) factors, as in the denominator; so in the next line}
\Mis{267}{en-f-S2-300}{300}{\(\displaystyle \frac{1}{2i-2} \frac{1.3.5 \ldots (2i-3)}{2.4.6 \ldots (2i-2)}\)}{\(\displaystyle \frac{1}{2i-2} \Hl{\frac{1}{2}}\frac{1.3.5 \ldots (2i-3)}{2.4.6 \ldots (2i-2)}\)}{as in the third term of the example \(i = 4\); without it the identity fails}
\Mis{268}{en-f-S2-301}{301}{\(\displaystyle \Hl{\frac{1}{m}}\)}{\(\Hl{m}\)}{\emph{Uncertain.} Descending powers of \(m\), as of \(n\) on p.~\Go{en-f-S2-300}{300}; or else ``ascending powers of \(\frac{1}{m}\)'' was meant}
\Mis{269}{en-f-S2-301}{301}{\(\displaystyle \Sigma = \Hl{e^{\frac{d}{dx}} - 1}\)}{\(\displaystyle \Sigma = \Hl{\left(e^{\frac{d}{dx}} - 1\right)^{-1}}\)}{\emph{Uncertain.} \(e^{\frac{d}{dx}} - 1\) is \(\Delta\); the sum \(\Sigma\), which brings in the numbers of Bernoulli, is its reciprocal; possibly \(\Delta\) was meant for \(\Sigma\)}
\Mis{270}{fr-f-S2-305}{305}{\(> \Hl{\theta}\)}{\(> \Hl{0}\)}{\(s\theta < 1 + \theta\) and \(r - ks = 1\) give \(\theta - s\theta + (r - ks) > 0\)}
\Mis{271}{fr-f-S2-305}{305}{\((q - \Hl{p})^2\)}{\((q - \Hl{\mu})^2\)}{\((p - \lambda)^2\) and \((q - \mu)^2\) become \(p'^2\) and \(q'^2\) together}
\Mis{272}{fr-f-S2-306}{306}{\(a \Hl{\Egt} p_{e+1}\)}{\(a \Hl{\Elt} p_{e+1}\)}{\(a\) lies between \(p_e\) and \(p_{e+1}\) and may be equal to \(p_{e+1}\), as the footnote says}
\Mis{273}{fr-f-S2-306}{306}{\(b \Hl{\Egt} q_{i+1}\)}{\(b \Hl{\Elt} q_{i+1}\)}{\(b\) lies between \(q_i\) and \(q_{i+1}\) and may be equal to \(q_{i+1}\), as the footnote says}
\Mis{274}{fr-f-S2-310}{310}{\(\alpha_2, \ldots, \Sigma \alpha_{\Hl{i}} \ldots \alpha_{i-1}) = 0\)}{\(\alpha_2, \ldots, \Sigma \alpha_{\Hl{1}} \ldots \alpha_{i-1}) = 0\)}{the sum of the products of \(i - 1\) roots}
\Mis{275}{fr-f-S2-311}{311}{théorème \Hl{tres-connu} on conclut}{théorème \Hl{très-connu} on conclut}{}
\Mis{276}{fr-f-S2-314}{314}{a été question \Hl{est} qui sert pour}{a été question \Hl{et} qui sert pour}{}
\Mis{277}{fr-f-S2-314}{314}{\(\displaystyle (-)^{n \frac{n-\Hl{2}}{2}} p^n{}_{n-1}\)}{\(\displaystyle (-)^{n \frac{n-\Hl{1}}{2}} p^n{}_{n-1}\)}{for \(n = 2\) the limit is \(-p_1^2\); \(\frac{n(n-2)}{2}\) is no integer for odd \(n\)}
\Mis{278}{fr-f-S2-316}{316}{\(\displaystyle + (2c^2 - C) \frac{x^2}{2^{\frac{\Hl{8}}{3}}}\)}{\(\displaystyle + (2c^2 - C) \frac{x^2}{2^{\frac{\Hl{5}}{3}}}\)}{by (22) \(u\) has the constant part \((2c^2 - C)2^{-\frac{2}{3}}\); two integrations give the divisor \(2 . 2^{\frac{2}{3}}\)}
\MisW{279}{fr-f-S2-317}{317}{contiendra la \Hl{reciproque} d'une double}{contiendra la \Hl{réciproque} d'une double}{}
\Mis{280}{en-f-S2-319}{319}{\((4.0) \times (1.1 \times 2.2 \times 3\)}{\((4.0) \times (\Hl{-}1.1 \times 2.2 \times 3\)}{three factors with equal indices, each with the sign minus; so also by expanding the determinant}
\Mis{281}{en-f-S2-321}{321}{\(r > s, v_n = 1, v_{n+\Hl{\epsilon}} = 0]\)}{\(r > s, v_n = 1, v_{n+\Hl{e}} = 0]\)}{so \(u_{-e}\) just before and \(u_{n+e}\) on p.~\Go{en-f-S2-322}{322}; \(\epsilon\) is here the number of the variables}
\Mis{282}{en-f-S2-321}{321}{the value of \Hl{\(u_0\)}, on the latter}{the value of \Hl{\(v_0\)}, on the latter}{the latter supposition defines the \(v\); so ``\(u_n\) and \(v_0\)'' just after}
\MisW{283}{en-f-S2-321}{321}{\(w_{p, q} = 0 \text{ when } \Hl{m} \text{ or } n - q \text{ or each of them is negative,}\)}{\(w_{p, q} = 0 \text{ when } \Hl{p} \text{ or } n - q \text{ or each of them is negative,}\)}{in \(w_{p, q}\) the first index descends to 0, as in \(u_{p, q}\)}
\Mis{284}{en-f-S2-322}{322}{\(n_{i+1}\) is 1 or \Hl{\(r\)}; and if the former,}{\(n_{i+1}\) is 1 or \Hl{\(\mu\)}; and if the former,}{the equation in question is \(u_n = u_{n-1} + b_n u_{n-\mu}\)}
\Mis{285}{en-f-S2-328}{328}{\(aecbd + dbcae + dbc\Hl{db}\)}{\(aecbd + dbcae + dbc\Hl{bd}\)}{the product of \(dbc\) and \(bd\)}
\Mis{286}{en-f-S2-330}{330}{\(\Hl{\alpha = \beta = \gamma \ldots = \lambda}\)}{\(\Hl{a = b = c \ldots = l}\)}{\emph{Uncertain.} Polynomial coefficients come out when the degrees of each equation in the several sets are equal, not the numbers of variables; the exact wording is uncertain}
\Mis{287}{en-f-S2-331}{331}{\Hl{\(x\) in respect to the same}. This}{\Hl{that function in respect to \(x\)}. This}{the catalecticant belongs to the first differential coefficient of the function}
\Mis{288}{en-f-S2-347}{347}{\(bc\Hl{a}\)}{\(bc\Hl{d}\)}{by the cyclical law \(abc\), \(bcd\), \(cda\), \(dab\)}
\Mis{289}{en-f-S2-347}{347}{\(cd\Hl{b}\)}{\(cd\Hl{a}\)}{by the cyclical law \(abc\), \(bcd\), \(cda\), \(dab\)}
\Mis{290}{en-f-S2-347}{347}{\(da\Hl{c}\)}{\(da\Hl{b}\)}{by the cyclical law \(abc\), \(bcd\), \(cda\), \(dab\)}
\MisW{291}{en-f-S2-352}{352}{fourth power \Hl{at} that point from}{fourth power \Hl{of the distance of} that point from}{so the law of density on p.~\Go{en-f-S2-351}{351}}
\Mis{292}{en-f-S2-355}{355}{\(\displaystyle d=\frac{\Hl{\frac{1}{3}M}}{\frac{dM}{dh}}\)}{\(\displaystyle d=\frac{\Hl{-3M}}{\frac{dM}{dh}}\)}{from \(d = \frac{M}{Q}\) and \(Q = -\frac{1}{3}\frac{dM}{dh}\); p.~\Go{en-f-S2-356}{356} has \(3M\), without regard to the sign}
\Mis{293}{en-f-S2-355}{355}{\(h^2+2hae\cos\Hl{\theta}+a^2e^2-a^2\)}{\(h^2+2hae\cos\Hl{\alpha}+a^2e^2-a^2\)}{so in \(M\) before it and in the denominator}
\Mis{294}{en-f-S2-356}{356}{\(\displaystyle eh\cos\alpha+a^2e^2-a^2)^{\Hl{\frac{3}{2}}}\)}{\(\displaystyle eh\cos\alpha+a^2e^2-a^2)^{\Hl{-\frac{3}{2}}}\)}{so on pp.~\Go{en-f-S2-354}{354} and \Go{en-f-S2-355}{355}}
\Mis{295}{en-f-S2-356}{356}{\(\displaystyle =\frac{ea\sin \Hl{ah}}{h+ea\cos\alpha}=x\)}{\(\displaystyle =\frac{ea\sin \Hl{\alpha h}}{h+ea\cos\alpha}=x\)}{the angle is \(\alpha\); differentiation of \(M\) gives \(ea\sin\alpha\) multiplied by \(h\)}
\Mis{296}{en-f-S2-357}{357}{equation of \Hl{\(P\)} in the preceding}{equation of \Hl{\(Q\)} in the preceding}{\emph{Uncertain.} The paragraph before calls the curve in the picture \(Q\); but on p.~\Go{en-f-S2-354}{354} \(P\) stands for a perspective representation}
\Mis{297}{en-f-S2-357}{357}{investigation, and from \Hl{\(P\)} pass to \(O\)}{investigation, and from \Hl{\(Q\)} pass to \(O\)}{\emph{Uncertain.} As in the line before: the curve in the picture was called \(Q\), on p.~\Go{en-f-S2-354}{354} the perspective is \(P\)}
\MisW{298}{fr-f-S2-363}{363}{touchées par le \Hl{mème} plan. Pour que}{touchées par le \Hl{même} plan. Pour que}{}
\Mis{299}{fr-f-S2-366}{366}{\(\Omega(\Hl{F_1F_2 \ldots F_{i-1}F_iF_i'})\)}{\(\Omega(\Hl{F_1, F_2, \ldots, F_{i-1}, F_iF_i'})\)}{The osculant belongs to the \(i\) functions \(F_1\), \(\ldots\), \(F_{i-1}\) and \(F_iF_i'\); only the last two are multiplied together. Without the commas it would be the discriminant of one product.}
\Mis{300}{fr-f-S2-366}{366}{\(\Omega(\Hl{F_1F_2 \ldots F_{i-1}F_iF_i'})\)}{\(\Omega(\Hl{F_1, F_2, \ldots, F_{i-1}, F_iF_i'})\)}{The commas are missing here too: only \(F_i\) and \(F_i'\) are multiplied together.}
\MisW{301}{fr-f-S2-367}{367}{algébrique, me \Hl{paraît} le vrai but}{algébrique, me \Hl{paraissent} le vrai but}{the subject is the plural "Les actions mutuelles"}
\Mis{302}{fr-f-S2-369}{369}{osculant de \Hl{\(r\)} fonctions homogènes}{osculant de \Hl{\(i\)} fonctions homogènes}{the number of functions is \(i\) in the formulas that follow and on p.~\Go{en-f-S2-364}{364}}
\Mis{303}{fr-f-S2-374}{374}{\(c_2\), \(\ldots\), \Hl{\(c_m\)} arrangés en ordre}{\(c_2\), \(\ldots\), \Hl{\(c_i\)} arrangés en ordre}{the equation has \(i\) terms; \(m\) is its degree}
\Mis{304}{en-f-S2-376}{376}{necessary. \Hl{or} cubic equations}{necessary. \Hl{For} cubic equations}{the first letter of the line has not printed}
\Mis{305}{en-f-S2-378}{378}{\(c_n\) be \Hl{an} ascending or descending}{\(c_n\) be \Hl{in an} ascending or descending}{}
\Mis{306}{en-f-S2-386}{386}{\((1, 0, \Hl{6m}, 0, 1\Qbr x, y)^4\)}{\((1, 0, \Hl{m}, 0, 1\Qbr x, y)^4\)}{this bracket implies the binomial coefficients; the discriminant \((1-9m^2)^2\) belongs to \(x^4+6mx^2y^2+y^4\)}
\Mis{307}{en-f-S2-386}{386}{\((1, 0, \Hl{6m}, 0, -1\Qbr x, y)^4\)}{\((1, 0, \Hl{m}, 0, -1\Qbr x, y)^4\)}{this bracket implies the binomial coefficients, as in the form \((1, e, e^2, e, 1)\) above}
\Mis{308}{en-f-S2-388}{388}{\(\delta^2 M = \Hl{N\epsilon} = 0\)}{\(\delta^2 M = \Hl{2N\epsilon^2} = 0\)}{the second variation is of the second order in \(\epsilon\), as \(2L\epsilon^2\) on p.~\Go{en-f-S2-385}{385}; the value 0 is not affected}
\Mis{309}{en-f-S2-388}{388}{\(y^2 + 4\omega^3xy^3 + \omega^4\Hl{x^4} = 0\)}{\(y^2 + 4\omega^3xy^3 + \omega^4\Hl{y^4} = 0\)}{the last term of a quartic in \(x\), \(y\)}
\Mis{310}{en-f-S2-389}{389}{\(h^2\Hl{x^2 + F + k^2y^2}\)}{\(h^2\Hl{x^4 + F + k^2y^4}\)}{the form is a quartic}
\Mis{311}{en-f-S2-389}{389}{\(\delta^2 M = \Hl{L}\epsilon^2\)}{\(\delta^2 M = \Hl{2L}\epsilon^2\)}{so on p.~\Go{en-f-S2-385}{385}: \(\delta(bc-ad)=2(b^2-ac)\epsilon\)}
\Mis{312}{en-f-S2-389}{389}{in respect to \Hl{\(x\)}, the series is}{in respect to \Hl{\(y\)}, the series is}{the derivative in respect to \(x\) keeps the first three criteria, \(-\,0\,+\); that in respect to \(y\) the last three, \(0\,+\,-\)}
\Mis{313}{en-f-S2-389}{389}{\Hl{\(L\) and \(M\) retaining their signs, \(N\)}}{\Hl{\(M\) and \(N\) retaining their signs, \(P\)}}{the vanishing of \(N\) was treated before; the next line has \(P=0\), \(\delta P=0\)}
\Mis{314}{en-f-S2-391}{391}{impossible, unless \Hl{\(z\)} lies between}{impossible, unless \Hl{\(\epsilon\)} lies between}{the discriminant \(5(1-\epsilon)(1+3\epsilon)\) is positive only for \(\epsilon\) between these limits}
\Mis{315}{en-f-S2-391}{391}{such roots in \Hl{every other} case.}{such roots in \Hl{that} case.}{for \(\epsilon\) between 1 and \(\frac{1}{2}\) two roots are imaginary, for every other value four; so on p.~\Go{en-f-S2-392}{392}}
\Mis{316}{en-f-S2-392}{392}{\(p + 1)^2p^4 - (16p + 15)\Hl{p}\)}{\(p + 1)^2p^4 - (16p + 15)\Hl{p^4}\)}{from \((1-16q)(q-1)^4\) with \(q=p+1\); the next line needs it}
\Mis{317}{en-f-S2-393}{393}{\(\sigma < \Hl{(p + 1)^2 + (p + 1)^3} - 2\)}{\(\sigma < \Hl{-(p + 1)^2 - (p + 1)^3} - 2\)}{from \(\sigma=S-(p+1)^2-(p+1)^3\) and \(S<-2(p+1)^{\frac{5}{2}}\)}
\Mis{318}{en-f-S2-393}{393}{\(\Hl{(p + 1)^2 + (p + 1)^3} - 2(p\)}{\(\Hl{-(p + 1)^2 - (p + 1)^3} - 2(p\)}{From \(S < -2(p + 1)^{\frac{5}{2}}\) follows \(\sigma < -(p + 1)^2 - (p + 1)^3 - 2(p + 1)^{\frac{5}{2}}\). The same two signs are wrong in the inequality before this and in the formula for \(\sigma\) after it. The value \(\sigma = -\nu^4 + 2\nu^5 - \nu^6\), with negative \(\nu\), is right.}
\Mis{319}{en-f-S2-393}{393}{\(\sigma = \Hl{(p + 1)^2 + (p + 1)^3} - 2\)}{\(\sigma = \Hl{-(p + 1)^2 - (p + 1)^3} - 2\)}{as in the two places before}
\Mis{320}{en-f-S2-393}{393}{\(1296\nu^8\Hl{[648}(\nu + 1)^2\)}{\(1296\nu^8\Hl{- [648\nu^2}(\nu + 1)^2\)}{from \(\sigma=-\nu^4(\nu-1)^2\) and \(648p^2+672p^3=648\nu^2p^2+24p^3\); so p.~\Go{en-f-S2-394}{394}, which has \(-648\nu^6(\nu+1)^2\)}
\Mis{321}{en-f-S2-395}{395}{\(q^3)\sigma + q^4 - \Hl{4}q^5 + q^6 > 0\)}{\(q^3)\sigma + q^4 - \Hl{2}q^5 + q^6 > 0\)}{\((\sigma+q^2+q^3)^2-4q^5\) has \(2q^5-4q^5\)}
\Mis{322}{en-f-S2-397}{397}{\(\displaystyle \sigma = ((p + 1) \pm (p + 1)^{\frac{3}{2}}\)}{\(\displaystyle \sigma = \Hl{-}((p + 1) \pm (p + 1)^{\frac{3}{2}}\)}{the values 0 and \(-4\) for \(p=0\) need it; from \(R=0\) on p.~\Go{en-f-S2-395}{395}}
\Mis{323}{en-f-S2-397}{397}{\(\displaystyle \epsilon\eta = \Hl{\frac{3}{4}}\)}{\(\displaystyle \epsilon\eta = \Hl{\frac{1}{4}}\)}{\(\epsilon\eta=p+1\) with \(p=-\frac{3}{4}\); so below: "the least value of \(q\) is \(\frac{1}{4}\)"}
\Mis{324}{en-f-S2-397}{397}{\(\eta^5 > \epsilon^3\eta^3 \Hl{>} q^3\)}{\(\eta^5 > \epsilon^3\eta^3 \Hl{=} q^3\)}{\(q\) is \(\epsilon\eta\), so the two are equal}
\Mis{325}{en-f-S2-397}{397}{\(\eta^5 < \epsilon^2\eta^2 \Hl{<} q^2\)}{\(\eta^5 < \epsilon^2\eta^2 \Hl{=} q^2\)}{As \(q\) is \(\epsilon\eta\), \(\epsilon^2\eta^2\) is \(q^2\) itself. In the same way \(\epsilon^3\eta^3 > q^3\), just before, ought to be \(\epsilon^3\eta^3 = q^3\). The limits \(q^{\frac{3}{5}}\) and \(q^{\frac{2}{5}}\) for \(\eta\) are right.}
\Mis{326}{en-f-S2-397}{397}{\(2q :: 5\sigma \Hl{+} p(p + 1)^2 : 2\)}{\(2q :: 5\sigma \Hl{-} p(p + 1)^2 : 2\)}{\(q^2-q^3=-p(p+1)^2\), since \(q=p+1\)}
\Mis{327}{en-f-S2-397}{397}{\(\delta\sigma = (2q + 3q^2)\delta q\)}{\(\delta\sigma = \Hl{-}(2q + 3q^2)\delta q\)}{from \(\sigma=S-q^2-q^3\) with \(\delta S=0\)}
\Mis{328}{en-f-S2-398}{398}{\(c_1 = \epsilon^4 - \epsilon\Hl{\eta^3}\)}{\(c_1 = \epsilon^4 - \epsilon\Hl{\eta^2}\)}{the criteria are \(\epsilon^4-\epsilon\eta^2\), \(\eta^4-\eta\epsilon^2\) on pp.~\Go{en-f-S2-390}{390} and \Go{en-f-S2-393}{393}; the next line needs these}
\Mis{329}{en-f-S2-398}{398}{\(c_2 = \eta^4 - \eta\Hl{\epsilon^3}\)}{\(c_2 = \eta^4 - \eta\Hl{\epsilon^2}\)}{as in the criterion before}
\Mis{330}{en-f-S2-398}{398}{\(7352p^3 + \Hl{9823}p^2 + 5832\)}{\(7352p^3 + \Hl{9825}p^2 + 5832\)}{the product of \(4p+3\) and the cubic that follows; the substitution gives the same}
\Mis{331}{en-f-S2-398}{398}{\(\cdot 8946\)}{\(\Hl{-}\cdot 8946\)}{all coefficients of the cubic are positive}
\Mis{332}{en-f-S2-401}{401}{necessarily \Hl{negative}, since we}{necessarily \Hl{positive}, since we}{\emph{Uncertain.} By note (22), p.~\Go{en-f-S2-400}{400}, six imaginary roots give a positive discriminant; "negative" holds only for the squared product of differences}
\MisW{333}{en-f-S2-401}{401}{existence of two \Hl{real} roots, and it}{existence of two \Hl{imaginary} roots, and it}{the question is then whether there are four or six}
\Mis{334}{en-f-S2-402}{402}{\(\begin{array}{@{}l@{}}a, \enspace  b, \enspace  c, \enspace  d, \enspace  \bar{e}, \\ b, \enspace  c, \enspace  d, \enspace  \bar{e}, \enspace  \bar{a}, \\ c, \enspace  d, \enspace  \bar{e}, \enspace  \bar{a}, \enspace  \bar{b}, \\ d, \enspace  \bar{e}, \enspace  \bar{a}, \enspace  \bar{b}, \enspace  \bar{c}, \\ \bar{e}, \enspace  \bar{a}\end{array}\)}{\(\begin{array}{@{}l@{}}a, \enspace  b, \enspace  c, \enspace  d, \enspace  e, \\ b, \enspace  c, \enspace  d, \enspace  e, \enspace  \bar{a}, \\ c, \enspace  d, \enspace  e, \enspace  \bar{a}, \enspace  \bar{b}, \\ d, \enspace  e, \enspace  \bar{a}, \enspace  \bar{b}, \enspace  \bar{c}, \\ e, \enspace  \bar{a}\end{array}\)}{only elements carried from first to last place change sign; the type has \(e\) without bar, as on p.~\Go{en-f-S2-403}{403}}
\Mis{335}{en-f-S2-403}{403}{of the \Hl{element} in a trans-rotatory}{of the \Hl{elements} in a trans-rotatory}{}
\Mis{336}{en-f-S2-405}{405}{\((ax + by)^{\Hl{n}}\)}{\((ax + by)^{\Hl{m}}\)}{the degree is \(m\); \(n\) is the number of terms}
\Mis{337}{en-f-S2-406}{406}{\(O\xi'\), \(O\eta'\), \Hl{when} \(O\xi'\) coincides}{\(O\xi'\), \(O\eta'\), \Hl{where} \(O\xi'\) coincides}{}
\MisW{338}{en-f-S2-408}{408}{of any such \Hl{formation} will be to}{of any such \Hl{transformation} will be to}{the equation was "transformed" by a homographic substitution}
\MisW{339}{en-f-S2-410}{410}{merely the \Hl{maximum}, but the actual}{merely the \Hl{minimum}, but the actual}{the rule gives an inferior limit to the number of imaginary roots, p.~\Go{en-f-S2-380}{380}}
\Mis{340}{en-f-S2-410}{410}{\(p_2 = 1\). But when \Hl{\(n\)} is odd \(\sigma_1 = 2\)}{\(p_2 = 1\). But when \Hl{\(m\)} is odd \(\sigma_1 = 2\)}{the case \(m\) even has just been treated; \(\pi_{2k+1}\), \(\sigma_{2k+1}\) belong to \(m\) odd}
\Mis{341}{en-f-S2-410}{410}{\(\displaystyle \pi_3 = \frac{\Hl{6n - 20}}{n^2 - n}\)}{\(\displaystyle \pi_3 = \frac{\Hl{6n - 16}}{n^2 - n}\)}{from \(\sigma_3 = 3n - 8\), divided by \(\frac{n^2-n}{2}\)}
\Mis{342}{en-f-S2-410}{410}{\(\displaystyle \pi_5 = \frac{\Hl{n^2 - 7n + 16}}{n^2 - n}\)}{\(\displaystyle \pi_5 = \frac{\Hl{n^2 - 7n + 12}}{n^2 - n}\)}{from \(\sigma_5 = \frac{n^2-7n+12}{2}\), divided by \(\frac{n^2-n}{2}\)}
\Mis{343}{en-f-S2-411}{411}{\(\Hl{m + n}\)}{\(\Hl{\mu + \nu}\)}{the rays are \(\mu\) and \(\nu\) in number}
\Mis{344}{en-f-S2-412}{412}{\(1.2\Hl{.}(g - 1)(1.2\ldots g)\)}{\(1.2\Hl{\ldots}(g - 1)(1.2\ldots g)\)}{\((g-1)!\), as in the formula before and the line after}
\MisW{345}{en-f-S2-412}{412}{\Hl{a change is to be seen as a variation, and a variation as a change}.}{\Hl{a continuation is to be seen as a variation, and a variation as a continuation}.}{\emph{Uncertain.} A change of sign is itself a variation; the sense is certain from p.~\Go{en-f-S2-402}{402}, the word "continuation" is taken from p.~\Go{en-f-S2-417}{417}}
\Mis{346}{en-f-S2-413}{413}{\(\Hl{(g-1)!(g+1)!}(\mu+\nu)\)}{\(\Hl{g!g!}(\mu+\nu)\)}{from the line before: \(g\cdot g!(g-1)! = g!g!\)}
\Mis{347}{en-f-S2-413}{413}{\(\displaystyle \Hl{(\mu, \nu, \frac{1}{2})}=\frac{2}{\mu+\nu}[\mu\)}{\(\displaystyle \Hl{[\mu, \nu, \frac{1}{2}]}=\frac{2}{\mu+\nu}[\mu\)}{square brackets everywhere else; on p.~\Go{en-f-S2-416}{416} round ones get another meaning}
\Mis{348}{en-f-S2-414}{414}{\(\displaystyle \frac{\mu-\nu}{\mu+\Hl{\nu}}\)}{\(\displaystyle \frac{\mu-\nu}{\mu+\Hl{n}}\)}{the circle has \(\mu+n\) signs; the two probabilities must add up to 1}
\Mis{349}{en-f-S2-414}{414}{\([\mu, \Hl{1}, g]\)}{\([\mu, \Hl{\nu}, g]\)}{p.~\Go{en-f-S2-415}{415}: "the assumed value of \([\mu, \nu, g]\)"}
\Mis{350}{en-f-S2-414}{414}{\(\Hl{g}=1\)}{\(\Hl{\nu}=1\)}{the condition is about \([\mu, 1, g]\); p.~\Go{en-f-S2-415}{415}: "correctly determined when \(\nu=1\)"}
\Mis{351}{en-f-S2-415}{415}{\(\Hl{(\mu+1)-\nu}(\nu+1-\gamma)\)}{\(\Hl{(\mu+1-\gamma)}(\nu+1-\gamma)\)}{from the formulas on p.~\Go{en-f-S2-413}{413}; the next equation has the product of both factors}
\Mis{352}{en-f-S2-415}{415}{\(+1)(\nu+1)-(\mu+\nu+2)\gamma\)}{\(+1)(\nu+1)-(\mu+\nu+2)\gamma\Hl{+\gamma^2}\)}{the product \((\mu+1-\gamma)(\nu+1-\gamma)\); only with this term does the quadratic in \(\gamma\) below follow}
\Mis{353}{en-f-S2-416}{416}{\(\mu+\nu-\Hl{\gamma}\)}{\(\mu+\nu-\Hl{2\gamma}\)}{\(2\gamma\) of the \(\mu+\nu\) intervals have been taken away; so in the formula that follows}
\Mis{354}{en-f-S2-416}{416}{\(\displaystyle \frac{\mu+\nu}{2g}[\mu, \nu, g-\frac{1}{2}\Hl{]}\)}{\(\displaystyle \frac{\mu+\nu}{2g}[\mu, \nu, g-\frac{1}{2}\Hl{)}\)}{the value found just before is that for the open line, \([\mu, \nu, g-\frac{1}{2})\)}
\Mis{355}{en-f-S2-421}{421}{\(\Hl{e}=0\)}{\(\Hl{d}=0\)}{\(d\) corresponds to \(c\) under the interchange; p.~\Go{en-f-S2-422}{422} treats the cases with \(i=0\) and \(d=0\)}
\Mis{356}{en-f-S2-421}{421}{\(x\), \(y\) with \(i\), \Hl{\(a\)}, \(y\), \(x\).}{\(x\), \(y\) with \(i\), \Hl{\(d\)}, \(y\), \(x\).}{the interchange of \(x\) and \(y\) takes \(c\) into \(d\)}
\Mis{357}{en-f-S2-422}{422}{\(\alpha\epsilon-4\beta\delta+\gamma^2=0\)}{\(\alpha\epsilon-4\beta\delta+\Hl{3}\gamma^2=0\)}{so on p.~\Go{en-f-S2-433}{433}; the value \(\alpha=\frac{5\delta^4}{16\epsilon^3}\) below needs it}
\Mis{358}{en-f-S2-424}{424}{\(C\Hl{(x+ey)(x+fy)}\)}{\(C\Hl{(x+py)(x+qy)}\)}{the next words put \(u=x+py\), \(v=x+qy\); \(e\) and \(f\) are coefficients here}
\Mis{359}{en-f-S2-424}{424}{may take for our \Hl{canonizant} form}{may take for our \Hl{canonical} form}{the form of the quintic is meant, not the canonizant; "canonical form" on pp.~\Go{en-f-S2-418}{418} and \Go{en-f-S2-430}{430}}
\Mis{360}{en-f-S2-427}{427}{\(\Hl{\alpha:\beta:\gamma}\)}{\(\Hl{\rho:\sigma:\tau}\)}{\emph{Uncertain.} No \(\alpha\), \(\beta\), \(\gamma\) here; the roots of the cubic are as \(\rho:\sigma:\tau\), but \(r:s:t\) is possible too}
\Mis{361}{en-f-S2-428}{428}{\emph{(nothing)}}{\emph{(nothing)}}{the value of the determinant; so on p.~\Go{en-f-S2-424}{424}}
\Mis{362}{en-f-S2-429}{429}{Also its \Hl{discriminant} is}{Also its \Hl{canonizant} is}{the determinant is the canonizant; its discriminant follows two lines below}
\Mis{363}{en-f-S2-429}{429}{\(\displaystyle L=\Hl{e}-\frac{27}{4}d^{10}+d^5\)}{\(\displaystyle L=-\frac{27}{4}d^{10}+d^5\)}{a stray letter; the form has no coefficient \(e\), and p.~\Go{en-f-S2-430}{430} goes on without it}
\Mis{364}{en-f-S2-429}{429}{\(C, C', B', A'\Qbr X, Y\Hl{)_5}\)}{\(C, C', B', A'\Qbr X, Y\Hl{)^5}\)}{the exponent has slipped down}
\Mis{365}{en-f-S2-430}{430}{\(\displaystyle =-\Hl{\frac{J}{2}}+\frac{1}{8}\Delta^2\)}{\(\displaystyle =-\Hl{J_2}+\frac{1}{8}\Delta^2\)}{from \(J_2=-K+\frac{1}{8}J^2\) above; the index 2 was set as a denominator}
\Mis{366}{en-f-S2-430}{430}{\(\displaystyle \frac{J_3}{18}-\frac{2}{27}\Delta J_2+\Hl{\frac{1}{8}}\Delta^3\)}{\(\displaystyle \frac{J_3}{18}-\frac{2}{27}\Delta J_2+\Hl{\frac{1}{144}}\Delta^3\)}{from the three equations above: \(\frac{1}{18}\left(\frac{1}{6}-\frac{1}{24}\right)=\frac{1}{144}\)}
\Mis{367}{en-f-S2-430}{430}{quadratic \Hl{invariant} becomes a}{quadratic \Hl{covariant} becomes a}{\(J\) is the discriminant of the quadratic covariant; only the covariant has factors}
\Mis{368}{en-f-S2-431}{431}{\(\Hl{\zeta}=0\)}{\(\Hl{\eta}=0\)}{the two covariants were called \(\xi\) and \(\eta\)}
\Mis{369}{en-f-S2-431}{431}{\(ax^5+\Hl{5ex^4y}\)}{\(ax^5+\Hl{5exy^4}\)}{so in footnote (35), p.~\Go{en-f-S2-428}{428}; the covariants \(aex^2\), \(ae^2y^2x\) belong to it}
\Mis{370}{en-f-S2-431}{431}{Thus to find \Hl{\(L\)}, the first linear}{Thus to find \Hl{\(L_1\)}, the first linear}{\(L_1\) and \(L_2\) follow; \(L\) is the invariant}
\Mis{371}{en-f-S2-432}{432}{\(\displaystyle +\Hl{\frac{(K)^2-(J)(L)}{(L)}}\)}{\(\displaystyle +\Hl{\frac{(K)^2-(J)(L)}{4(L)}\theta}\)}{\(\rho\sigma+\rho\tau+\sigma\tau=\frac{1}{4}\{(\rho+\sigma+\tau)^2-(J)\}\), and the term belongs to the first power of \(\theta\); compare the cubic on p.~\Go{en-f-S2-427}{427}}
\Mis{372}{en-f-S2-433}{433}{\(\begin{array}{@{}l@{}}e, \enspace  f\\ A, \enspace  B, \enspace  C, \enspace  D, \enspace  E, \enspace  F\end{array}\)}{\(\begin{array}{@{}l@{}}e\\ A, \enspace  B, \enspace  C, \enspace  D, \enspace  E\end{array}\)}{the quartic and its Hessian have only five coefficients each}
\Mis{373}{en-f-S2-434}{434}{\(\iota^2w^5=\rho^2(\Hl{30\rho}+3\rho^3)\)}{\(\iota^2w^5=\rho^2(\Hl{30}+3\rho^3)\)}{the coefficients of \(\rho^2\) and \(\rho^5\) are 30 and 3; the table below has \(\rho^3=-10\)}
\Mis{374}{en-f-S2-434}{434}{\(v=\iota^2-{}^3\surd(10)\)}{\(v=\iota^2-\Hl{\iota\,}{}^3\surd(10)\)}{\(v=\iota^2+\iota\rho\) with \(\rho=-{}^3\surd(10)\); so \(u+v+w=0\)}
\Mis{375}{en-f-S2-434}{434}{\((a, b, c, d, e, f\Qbr x, y)\)}{\((a, b, c, d, e, f\Qbr x, y)^5\)}{the quintic}
\MisW{376}{en-f-S2-434}{434}{Memoir on \Hl{Quintics}, “No. 29” represents}{Memoir on \Hl{Quantics}, “No. 29” represents}{the title of Cayley's memoirs; so on p.~\Go{en-f-S2-435}{435}}
\Mis{377}{en-f-S2-438}{438}{\(\displaystyle \frac{\Hl{\delta F}}{dr}=0\)}{\(\displaystyle \frac{\Hl{dF}}{dr}=0\)}{the condition for equal roots; so below, "But if \(\frac{dF}{dr}=0\)"}
\Mis{378}{en-f-S2-439}{439}{with real \Hl{linear }coefficients all}{with real coefficients all}{the word has come in from "real linear substitutions" after it}
\Mis{379}{en-f-S2-440}{440}{\(au^2+5buv+10v^2\)}{\(au^2+5buv+10\Hl{c}v^2\)}{the other factor of \(au^5+5bu^4v+10cu^3v^2\), p.~\Go{en-f-S2-439}{439}}
\Mis{380}{en-f-S2-441}{441}{\(\text{ (where }\Delta=s^3\Hl{+}27t^2)\)}{\(\text{ (where }\Delta=s^3\Hl{-}27t^2)\)}{so on pp.~\Go{en-f-S2-387}{387} and \Go{en-f-S2-388}{388}}
\Mis{381}{en-f-S2-441}{441}{side of this \Hl{plane}, they cannot be}{side of this \Hl{line}, they cannot be}{the line \(\Delta=0\) in the plane of \(t\), \(\Delta\)}
\Mis{382}{en-f-S2-443}{443}{\(\Hl{\theta^3}+11\theta+24=0\)}{\(\Hl{\theta^2}+11\theta+24=0\)}{the roots \(-3\) and \(-8\) follow from the quadratic}
\Mis{383}{en-f-S2-443}{443}{\(q\Hl{<}192\)}{\(q\Hl{>}192\)}{\(q\) lies between 192 and \(307\frac{1}{5}\), and \(1-\frac{128}{q}\) is to be positive}
\Mis{384}{en-f-S2-445}{445}{\(\Lambda'\Hl{O'}\underline{\Lambda}'\)}{\(\Lambda'\Hl{O}\underline{\Lambda}'\)}{\(O\) is the centre and has no accent anywhere else.}
\Mis{385}{en-f-S2-446}{446}{\(\Hl{J=D^2}\)}{\(\Hl{D=J^2}\)}{For \(L=0\), \(G=JK^4\) gives \(K=0\), so \(D=J^2-128K=J^2\).}
\Mis{386}{en-f-S2-447}{447}{\(\bar{J}O\Hl{\bar{\Pi}}\)}{\(\bar{J}O\Hl{\underline{\Pi}}\)}{The sector opposite to \(\Pi OJ\) in the dial figure, p.~\Go{en-f-S2-444}{444}; \(\bar{\Pi}\) does not occur there.}
\Mis{387}{en-f-S2-447}{447}{\(\Hl{J}O\Lambda'\)}{\(\Hl{\bar{J}}O\Lambda'\)}{The second region stands on the sector \(\bar{J}O\Lambda\).}
\Mis{388}{en-f-S2-449}{449}{place along \Hl{\(O\Lambda\)}, and accordingly}{place along \Hl{\(O\underline{\Lambda}\)}, and accordingly}{The line just treated, where \(L\) is positive; \(O\Lambda\) itself is a line of demarcation.}
\Mis{389}{en-f-S2-451}{451}{facultatively from \Hl{\(O\Lambda\)} to either}{facultatively from \Hl{\(O\underline{\Lambda}\)} to either}{So in footnote (54) (b), p.~\Go{en-f-S2-450}{450}; the separation takes place along \(O\Lambda\).}
\Mis{390}{en-f-S2-453}{453}{\(\Hl{s=3\mu^{12}c^2, \quad D=-\mu^{24}c^3}\)}{\(\Hl{s=3\mu^4c^2, \quad t=-\mu^6c^3}\)}{\emph{Uncertain.} \(D\) is zero here; \(-c^3\) is the invariant \(t\) of p.~\Go{en-f-S2-441}{441}. The exponents ought to be 4 and 6; whether more is wrong is uncertain.}
\Mis{391}{en-f-S2-453}{453}{whatever \(s\) and \Hl{\(D\)} may be, the}{whatever \(s\) and \Hl{\(t\)} may be, the}{\emph{Uncertain.} \(D\) is zero here; see the formula before it.}
\Mis{392}{en-f-S2-453}{453}{\(ax^5+5bx^4y+10x^3y^2\)}{\(ax^5+5bx^4y+10\Hl{c}x^3y^2\)}{The reduced form at the origin, p.~\Go{en-f-S2-439}{439}.}
\Mis{393}{en-f-S2-453}{453}{\(\underline{\Pi}O\Hl{J}\)}{\(\underline{\Pi}O\Hl{\bar{J}}\)}{The unfacultative sector is \(\bar{J}O\underline{\Pi}\), see p.~\Go{en-f-S2-447}{447}.}
\Mis{394}{en-f-S2-458}{458}{\(=\Hl{4}(a^2-c^2)^2(a^2+c^2)\)}{\(=\Hl{2}(a^2-c^2)^2(a^2+c^2)\)}{\((a+c)^6+(a-c)^6=2(a^2+c^2)(a^4+14a^2c^2+c^4)\); the 1024 below is right.}
\Mis{395}{en-f-S2-459}{459}{\(\displaystyle \frac{64}{625}q=-\frac{6}{5^4}p-\Hl{\frac{2^8}{5^5}}q\)}{\(\displaystyle \frac{64}{625}q=-\frac{6}{5^4}p-\Hl{\frac{2^6}{5^4}}q\)}{Equal to the \(\frac{64}{625}\) before it.}
\MisW{396}{en-f-S2-459}{459}{\(\Hl{(a^2+b^2)(a^6b^6)[(a^2-b^2)^2-16a^2b^2]}\)}{\(\Hl{(a^2+c^2)(a^6c^6)[(a^2-c^2)^2-16a^2c^2]^4}\)}{The roots are \(\pm a\), \(\pm c\), 0; the fourth power comes from \((A^2-B)^4\).}
\Mis{397}{en-f-S2-459}{459}{\(\displaystyle q)^4=\Hl{-}\frac{1}{5^{12}.2^7}(p^2\)}{\(\displaystyle q)^4=\frac{1}{5^{12}.2^7}(p^2\)}{\(L_1\) as defined is positive. The \(2^7\) is right: the factor 4 is missing in \(\frac{1}{125.10^9}\), because \(L=4AB^3(A^2-B)^4\).}
\Mis{398}{en-f-S2-459}{459}{\(\displaystyle -\frac{1}{5^{12}.2^7}(\Hl{p^2}-16q)^4\)}{\(\displaystyle -\frac{1}{5^{12}.2^7}(\Hl{p}-16q)^4\)}{So in the expression before it.}
\Mis{399}{en-f-S2-459}{459}{\(D_1+\epsilon(p+4q)J_1^3+\eta \Hl{L}\)}{\(D_1+\epsilon(p+4q)J_1^3+\eta \Hl{L_1}\)}{All other terms are divided by \((a^2+c^2)q^3\); strictly \(-\eta L_1\), since \(L_1\) was defined with the minus sign.}
\Mis{400}{en-f-S2-460}{460}{\(+108\times 64)\epsilon+\Hl{64.2^{11}}\epsilon\)}{\(+108\times 64)\epsilon+\Hl{64.2^4}\epsilon\)}{\(-\frac{64}{2^7}\eta=64.2^4\epsilon\); only so is the sum 8800.}
\Mis{401}{en-f-S2-460}{460}{\(3000\Hl{\epsilon}=128-176=-48\)}{\(3000\Hl{e}=128-176=-48\)}{From \(128=3000e+8800\epsilon\) with \(\epsilon=\frac{1}{50}\).}
\Mis{402}{en-f-S2-460}{460}{\(4^3+1024.16\Hl{+16384}\)}{\(4^3+1024.16\Hl{-4.16384}\)}{The term \(16384pq^3\) with \(p=-4\), \(q=1\); so in the next line, \(-64.2^{10}\).}
\Mis{403}{en-f-S2-461}{461}{hypothesis of \Hl{imaginary} roots, but}{hypothesis of \Hl{real} roots, but}{The infringement of the tests excludes that all roots are real, as said just before.}
\MisW{404}{en-f-S2-463}{463}{would not be \Hl{less} than each of the}{would not be \Hl{greater} than each of the}{\(ABC\) is by supposition the greatest of the four triangles.}
\Mis{405}{en-f-S2-464}{464}{together in pairs \Hl{or} two cusps, so}{together in pairs \Hl{at} two cusps, so}{Two pairs of branches, each meeting at a cusp.}
\Mis{406}{en-f-S2-465}{465}{negative, and \Hl{\(x\)} always positive;}{negative, and \Hl{\(\delta x\)} always positive;}{\(x\) itself begins at \(-1\).}
\Mis{407}{en-f-S2-465}{465}{\(\phi=\Hl{2}\)}{\(\phi=\Hl{-2}\)}{\(\delta y\) contains the factor \(\phi+2\), and \(\phi\) runs from \(-\infty\) to \(-1\).}
\Mis{408}{en-f-S2-466}{466}{\(2\phi^3-2\phi^2\Hl{+2\phi})+(\phi^3-\phi^2\)}{\(2\phi^3-2\phi^2\Hl{-12\phi})+(\phi^3-\phi^2\)}{\(2\phi(\phi+2)(\phi-3)\); the next line follows from it.}
\Mis{409}{en-f-S2-466}{466}{\(XO\Hl{P}\)}{\(XO\Hl{Q}\)}{So in Art. 89; \(P\) lies on the other branch, under the axis.}
\Mis{410}{en-f-S2-467}{467}{\(\displaystyle \frac{L}{J^3}=\frac{\Hl{I}}{(\theta+4)\theta^3})\)}{\(\displaystyle \frac{L}{J^3}=\frac{\Hl{1}}{(\theta+4)\theta^3})\)}{So on p.~\Go{en-f-S2-464}{464}.}
\Mis{411}{en-f-S2-470}{470}{\(3(4-2\lambda)\Hl{+6}\{-2(4-4\lambda\)}{\(3(4-2\lambda)\Hl{-6+}\{-2(4-4\lambda\)}{\(3(\phi_1+\phi_2)=-6\); so in the next line.}
\Mis{412}{en-f-S2-470}{470}{\(\displaystyle \frac{d\eta}{d\xi}=\Hl{-}\frac{15}{16}\)}{\(\displaystyle \frac{d\eta}{d\xi}=\frac{15}{16}\)}{\(-(\phi^2+2\phi)=\frac{15}{16}\) for \(\phi=-\frac{3}{4}\); so in the tangent \(144\eta-135\xi+256=0\).}
\Mis{413}{en-f-S2-471}{471}{\(18JK+\Hl{135L^2-J^3L})+(J\)}{\(18JK+\Hl{135L-J^3})+(J\)}{\(L_1\) is of the twelfth degree; the identity holds only so.}
\Mis{414}{en-f-S2-471}{471}{\(K+9L)^2\}^2\Hl{+}64L(JK+9\)}{\(K+9L)^2\}^2\Hl{-}64L(JK+9\)}{The sign follows from \(8\eta-9\xi=-\frac{256(JK+9L)}{J^3}\) in the identity above. The first bracket must also be \(18JK+135L-J^3\), without the second factor \(L\). With both changes the right side is exactly \(J^3G\), with \(G\) of p.~\Go{en-f-S2-428}{428}.}
\Mis{415}{en-f-S2-471}{471}{\(\displaystyle \frac{1}{\phi^3(1+\phi)}=\frac{1}{\Hl{\phi^2}}(1\)}{\(\displaystyle \frac{1}{\phi^3(1+\phi)}=\frac{1}{\Hl{\phi^3}}(1\)}{}
\Mis{416}{en-f-S2-471}{471}{\(\displaystyle A=\frac{1}{\Hl{3^{\frac{1}{2}}}}\)}{\(\displaystyle A=\frac{1}{\Hl{3^{\frac{3}{2}}}}\)}{\(v^{\frac{3}{2}}\) begins with \(3^{\frac{3}{2}}\phi^{-3}\); so in the equation of the asymptote.}
\Mis{417}{en-f-S2-471}{471}{\(\displaystyle C=\Hl{\frac{7}{72}}\)}{\(\displaystyle C=\Hl{\frac{7.3^{\frac{1}{2}}}{72}}\)}{So in the equation of the asymptote.}
\Mis{418}{en-f-S2-472}{472}{of the curve \Hl{of} the cusp-node at}{of the curve \Hl{at} the cusp-node at}{}
\Mis{419}{en-f-S2-472}{472}{\(\Hl{\surd(2)}\omega^3\ldots\)}{\(\Hl{8\surd(2)}\omega^3\ldots\)}{\(v^{\frac{7}{2}}=\omega^7(2+\ldots)^{\frac{7}{2}}\).}
\Mis{420}{en-f-S2-472}{472}{sections parallel to \Hl{\(J\)} and \(D\), which}{sections parallel to \Hl{\(L\)} and \(D\), which}{Those parallel to \(J\) are done; Arts. 97 to 99 treat \(L\) constant and \(D\) constant.}
\Mis{421}{en-f-S2-473}{473}{\(\displaystyle \frac{(\phi+1)^{\frac{2}{3}}}{(\phi-1)(\phi+2)}\Hl{\delta\phi}\)}{\(\displaystyle \frac{(\phi+1)^{\frac{2}{3}}}{(\phi-1)(\phi+2)}\)}{The quotient of the two differentials no longer contains \(\delta\phi\).}
\Mis{422}{en-f-S2-474}{474}{\(\Hl{\theta^2}=1+\epsilon\)}{\(\Hl{\tau^2}=1+\epsilon\)}{The formula follows from \(\frac{\delta x}{\delta z}\) in the text with \(\tau^2=1+\epsilon\).}
\Mis{423}{en-f-S2-474}{474}{the values of \Hl{\(\theta^2\)} between 1 and}{the values of \Hl{\(\tau^2\)} between 1 and}{As at the beginning of the note.}
\Mis{424}{en-f-S2-475}{475}{\(\displaystyle \frac{(t^2+1)(15t^2-1)}{t(3t^2-1)(5t^2+1)}\)}{\(\displaystyle \frac{(t^2+1)(15t^2-1)}{t(3t^2-1)(5t^2+1)}\Hl{\delta t}\)}{So in the formula for \(\frac{\delta x}{x}\); it is missing also in \(\delta x\) and \(\delta z\) below.}
\Mis{425}{en-f-S2-475}{475}{\(\displaystyle \frac{(t^2-1)(15t^2-1)(t^2+1)^3}{(5t^2+1)^4}\)}{\(\displaystyle \frac{(t^2-1)(15t^2-1)(t^2+1)^3}{(5t^2+1)^4}\Hl{\delta t}\)}{So in the formula for \(\frac{\delta x}{x}\).}
\Mis{426}{en-f-S2-475}{475}{\(\displaystyle \frac{(15t^2-1)(t^2+1)}{(5t^2+1)^2}\)}{\(\displaystyle \frac{(15t^2-1)(t^2+1)}{(5t^2+1)^2}\Hl{\delta t}\)}{So in the formula for \(\frac{\delta x}{x}\).}
\Mis{427}{en-f-S2-476}{476}{touching the \Hl{discriminant} at a}{touching the \Hl{discriminatrix} at a}{So a few lines below; a curve is meant.}
\MisW{428}{en-f-S2-477}{477}{the number of \Hl{real} roots in an equation}{the number of \Hl{imaginary} roots in an equation}{So on pp.~\Go{en-f-S2-376}{376} and \Go{en-f-S2-380}{380}.}
\Mis{429}{en-f-S2-477}{477}{On an \Hl{inferior} limit to the number}{On an \Hl{superior} limit to the number}{The number of real roots cannot exceed the variation-index, p.~\Go{en-f-S2-405}{405}; "superior limit" on p.~\Go{en-f-S2-411}{411}.}
\Mis{430}{en-f-S2-477}{477}{those of the memoir (note \Hl{\({}^{34}\)}).}{those of the memoir (note \Hl{\({}^{36}\)}).}{The note on p.~\Go{en-f-S2-428}{428}.}
\Mis{431}{en-f-S2-477}{477}{basic invariants (note \Hl{\({}^{35}\)}).}{basic invariants (note \Hl{\({}^{37}\)}).}{The note on p.~\Go{en-f-S2-431}{431}.}
\Mis{432}{en-f-S2-477}{477}{forms of quintics (note \Hl{\({}^{37}\)}).}{forms of quintics (note \Hl{\({}^{39}\)}).}{Part (b) of the note on p.~\Go{en-f-S2-433}{433}.}
\Mis{433}{en-f-S2-477}{477}{character in the roots (note \Hl{\({}^{43}\)}).}{character in the roots (note \Hl{\({}^{46}\)}).}{The note on p.~\Go{en-f-S2-439}{439}.}
\Mis{434}{en-f-S2-477}{477}{and extension of) (note \Hl{\({}^{52}\)}).}{and extension of) (note \Hl{\({}^{55}\)}).}{The note on p.~\Go{en-f-S2-450}{450}.}
\Mis{435}{en-f-S2-477}{477}{questions of probability (note \Hl{\({}^{61}\)}).}{questions of probability (note \Hl{\({}^{64}\)}).}{The note on p.~\Go{en-f-S2-462}{462}.}
\Mis{436}{en-f-S2-477}{477}{with two multiple points, art. \Hl{92}.}{with two multiple points, art. \Hl{91}.}{The sixteenth species is named in Art. 91, p.~\Go{en-f-S2-468}{468}.}
\Mis{437}{fr-f-S2-484}{484}{\({}^3\surd(ad^2\Hl{-c_n)}=\gamma_n\)}{\({}^3\surd(ad^2\Hl{)-c_n}=\gamma_n\)}{\(c_n\) tends to the cube root of \(ad^2\); so for \(\beta_n\) just before, and on p.~\Go{en-f-S2-488}{488}}
\Mis{438}{fr-f-S2-485}{485}{\(\delta \Hl{b}.\rho\)}{\(\delta \Hl{c}.\rho\)}{the equation just before varies \(c\): \(\phi u+3\delta c.u=0\)}
\Mis{439}{fr-f-S2-486}{486}{racines \Hl{réelles}, et supposons}{racines \Hl{égales}, et supposons}{the starting pair \(b\), \(c\) satisfies the condition for two equal roots (p.~\Go{en-f-S2-487}{487}); only then can just one of \(b\), \(c\) be diminished}
\Mis{440}{fr-f-S2-486}{486}{trois racines \Hl{réelles}. Donc, en}{trois racines \Hl{égales}. Donc, en}{the case excluded is that of three equal roots, treated just before}
\Mis{441}{fr-f-S2-486}{486}{aura deux racines \Hl{réelles} quand}{aura deux racines \Hl{égales} quand}{\(b_i\), \(c_i\) are found from \(F(x, y)=0\), the condition for two equal roots (p.~\Go{en-f-S2-487}{487})}
\Mis{442}{fr-f-S2-486}{486}{\(y=c_{\Hl{i+1}}\)}{\(y=c_{\Hl{i}}\)}{\(b_i\), \(b_{i+1}\) are the two roots of \(F(x, c_i)=0\); compare the second pair on p.~\Go{en-f-S2-487}{487}}
\Mis{443}{fr-f-S2-488}{488}{\(\displaystyle \Hl{b=2\lambda+\frac{D}{\lambda^2}, \quad c}=\lambda^2+\frac{2D}{\lambda}\)}{\(\displaystyle \Hl{3b=2\lambda+\frac{D}{\lambda^2}, \quad 3c}=\lambda^2+\frac{2D}{\lambda}\)}{the equation is \(au^3+3bu^2+3cu+d=0\); without the factor 3 the discriminant is not zero}
\Mis{444}{fr-f-S2-490}{490}{de permanences \Hl{double} dans ces}{de permanences \Hl{double s} dans ces}{plural}
\Mis{445}{fr-f-S2-490}{490}{réelles de \(fx\) \Hl{compris} entre \(p\) et}{réelles de \(fx\) \Hl{compris es} entre \(p\) et}{the roots lie between \(p\) and \(q\); so on pp.~\Go{en-f-S2-489}{489} and \Go{en-f-S2-491}{491}}
\Mis{446}{fr-f-S2-490}{490}{depuis près deux siècles, échappé}{depuis près \Hl{de }deux siècles, échappé}{}
\MisW{447}{fr-f-S2-491}{491}{THÉORÈME D'ALGÈBRE \Hl{ÉLEMENTAIRE}.}{THÉORÈME D'ALGÈBRE \Hl{ÉLÉMENTAIRE}.}{}
\Mis{448}{en-f-S2-499}{499}{negatives” equivalent to \Hl{\(\Sigma pV\), \(\Sigma vV\)}.}{negatives” equivalent to \Hl{\(\Sigma vV\), \(\Sigma pV\)}.}{the order is reversed: imaginary positive roots answer to double variations, imaginary negative ones to permanence variations, as he says on p.~\Go{en-f-S2-514}{514}}
\Mis{449}{en-f-S2-501}{501}{\(\mu) - p(\lambda) = \text{ or } \Hl{<} (\mu, \lambda)\)}{\(\mu) - p(\lambda) = \text{ or } \Hl{>} (\mu, \lambda)\)}{Fourier's theorem as stated on p.~\Go{en-f-S2-500}{500}: \(p(\mu)-p(\lambda)=(\mu, \lambda)+2k\)}
\Mis{450}{en-f-S2-501}{501}{\((\lambda) - v(\mu) = \text{ or } \Hl{<} (\mu, \lambda)\)}{\((\lambda) - v(\mu) = \text{ or } \Hl{>} (\mu, \lambda)\)}{Fourier's theorem, p.~\Go{en-f-S2-500}{500}; the variations lost are at least as many as the real roots passed}
\Mis{451}{en-f-S2-505}{505}{\(\displaystyle 1 - \frac{(\Hl{1 - i})\gamma_1}{i})\epsilon^{2i-2}\)}{\(\displaystyle 1 - \frac{(\Hl{i - 1})\gamma_1}{i})\epsilon^{2i-2}\)}{the general term is \(1-\frac{k\gamma_{i-k}}{k+1}\); here \(k=i-1\)}
\Mis{452}{en-f-S2-508}{508}{of p. \Hl{488}) become negative. When}{of p. \Hl{498}) become negative. When}{\(A_1\), \(A_2, \ldots\) are defined on p.~\Go{en-f-S2-498}{498}; p.~\Go{en-f-S2-488}{488} belongs to another paper}
\Mis{453}{en-f-S2-509}{509}{\(\displaystyle \left(\frac{d}{dx}\right)^i\left(\frac{d}{d\Hl{x}}\right)^jf(x\)}{\(\displaystyle \left(\frac{d}{dx}\right)^i\left(\frac{d}{d\Hl{y}}\right)^jf(x\)}{\(f\) is homogeneous in \(x\) and \(y\), and \(i\), \(j\) are varied separately}
\Mis{454}{en-f-S2-509}{509}{\(\Hl{x^{n-1} + \lambda x^{n-2} + \mu x^{n-3}}\)}{\(\Hl{x^{n-2} + \lambda x^{n-3} + \mu x^{n-4}}\)}{the quotient of \(fx\) by a quadratic has degree \(n-2\)}
\Mis{455}{en-f-S2-513}{513}{\(k_2\epsilon^{\Hl{2}}\phi^2\)}{\(k_2\epsilon^{\Hl{4}}\phi^2\)}{\(G_{r+1}\) is of the fourth order in \(\epsilon\), as on p.~\Go{en-f-S2-512}{512}}
\Mis{456}{fr-f-S2-516}{516}{\(p(\mu) - p(\lambda) = 2A\)}{\(p(\mu) - p(\lambda) = \Hl{(\lambda, \mu) +}2A\)}{Budan's theorem; the number of real roots between the limits is missing, compare p.~\Go{en-f-S2-500}{500} and formula (B)}
\Mis{457}{fr-f-S2-516}{516}{\(v(\lambda) - v(\mu) = 2A\)}{\(v(\lambda) - v(\mu) = \Hl{(\lambda, \mu) +}2A\)}{Budan's theorem; the number of real roots is missing here too}
\Mis{458}{fr-f-S2-516}{516}{\(\Hl{1; \quad 1}; \ldots\)}{\(\Hl{-1; \quad -1}; \ldots\)}{\emph{Uncertain.} The elements are \((k!)^2-(k-1)!(k+1)!\), all negative except the first and last; how he wrote the series is uncertain, the conclusion stands}
\Mis{459}{en-f-S2-522}{522}{\(\Hl{(\epsilon^2 + x^2)(\epsilon^2 + x'^2)}\)}{\(\Hl{(\epsilon^2 + xx')^2}\)}{\(\Delta=\rho\rho'\{1+\cos(v-v')\}\) (p.~\Go{en-f-S2-520}{520}); the printed value is that of \(\frac{\rho\rho'}{4}\), right only for \(\epsilon=0\)}
\Mis{460}{en-f-S2-522}{522}{\(c + 2) - \surd(s \Hl{-} c)\} - \log\{\surd\)}{\(c + 2) - \surd(s \Hl{+} c)\} - \log\{\surd\)}{from \(\frac{x^2}{1-x^2}=\frac{s+c}{2}\), \(\frac{1-x}{1+x}=\frac{1}{2}\{\surd(s+c+2)-\surd(s+c)\}^2\)}
\Mis{461}{en-f-S2-522}{522}{\(- \log\{\surd(s - c \Hl{-} 2) - \surd(s - c\)}{\(- \log\{\surd(s - c \Hl{+} 2) - \surd(s - c\)}{from \(\frac{x'^2}{1-x'^2}=\frac{s-c}{2}\), \(\frac{1-x'}{1+x'}=\frac{1}{2}\{\surd(s-c+2)-\surd(s-c)\}^2\)}
\Mis{462}{en-f-S2-522}{522}{\(e = \Hl{-1}\)}{\(e = \Hl{1}\)}{\emph{Uncertain.} \(\epsilon=\surd\frac{e-1}{e+1}\) vanishes for \(e=1\); whether the sign is the printer's or his own is uncertain}
\Mis{463}{en-f-S2-523}{523}{\(-2 - 2\Hl{q^2}\)}{\(-2 - 2\Hl{q'^2}\)}{it is the derivative with respect to \(q'\); only so does the determinant vanish}
\Mis{464}{en-f-S2-524}{524}{\(\rho - \rho' = \Hl{v}\)}{\(\rho - \rho' = \Hl{\sigma}\)}{\(\sigma\) is used in all that follows; \(v\) is the true anomaly}
\MisW{465}{en-f-S2-524}{524}{\(\rho - \rho' = v\) and \Hl{\(c^2 - \sigma^2 = D\)}, writing}{\(\rho - \rho' = v\) and \Hl{\(\frac{1}{2}(c^2 - \sigma^2) = D\)}, writing}{\(c^2-\sigma^2=2(1-e^2)a^2\{1-\cos(u'-u)\}\); the formulas for \(D\) below need the half, like \(\Delta=\frac{1}{2}(s^2-c^2)\) on p.~\Go{en-f-S2-520}{520}}
\Mis{466}{en-f-S2-524}{524}{\(\displaystyle \frac{u' - u}{2}) = \surd\frac{D}{2(1 - e^2)}\)}{\(\displaystyle \frac{u' - u}{2}) = \surd\frac{D}{2\Hl{a^2}(1 - e^2)}\)}{from \((1-e^2)a^2\{1-\cos(u'-u)\}=D\) above; so also \(\frac{\surd D}{b}\) below}
\MisW{467}{en-f-S2-525}{525}{are \((2a + FP)^2\), and of \(K_1\), \(K_2\)}{are \((2a + FP)^2\), \Hl{\((2a - FP)^2\),}and of \(K_1\), \(K_2\)}{two circles need two radii, as for \(K_1\), \(K_2\)}
\Mis{468}{en-f-S2-526}{526}{is \Hl{greater or less} than \(\frac{c - \sigma}{2}\).}{is \Hl{less or greater} than \(\frac{c - \sigma}{2}\).}{real when \(4a+\sigma<c\), as in the inequalities for the figure above}
\Mis{469}{en-f-S2-527}{527}{\(\pm\cos i = \Hl{\cos}\lambda\cos\phi\)}{\(\pm\cos i = \Hl{\sec}\lambda\cos\phi\)}{\(\cos i=\frac{s}{ec}\) in this case (p.~\Go{en-f-S2-525}{525}), with \(s=c\sec\lambda\), \(e=\sec\phi\)}
\MisW{470}{en-f-S2-527}{527}{inequalities \Hl{\(s < \rho_1 + \rho_2\), \(\sigma > \rho_1 - \rho_2\)}, where}{inequalities \Hl{\(c < \rho_1 + \rho_2\), \(c > \rho_1 - \rho_2\)}, where}{\(s\) and \(\sigma\) are themselves this sum and difference; meant are the inequalities for the chord \(c\) in the triangle}
\Mis{471}{en-f-S2-527}{527}{the fourth \Hl{degee} in the variables.}{the fourth \Hl{degr ee} in the variables.}{}
\Mis{472}{en-f-S2-527}{527}{\(b^2y^2 + 2bcx + c^2) + \Hl{d^2}\)}{\(b^2y^2 + 2bcx + c^2) + \Hl{d}\)}{the norm on p.~\Go{en-f-S2-528}{528} has \(-2d^2\{\ldots\}+d^4\), so the term is \(d\)}
\Mis{473}{en-f-S2-529}{529}{\(\displaystyle \xi\eta + C\eta^2 = \frac{2B^2}{2AC - B^2}\)}{\(\displaystyle \xi\eta + C^2\eta^2 = \frac{2B^2}{2AC - B^2}\)}{from \((Ax+Cy+1)^2\)}
\Mis{474}{en-f-S2-529}{529}{\(\displaystyle \lambda = \frac{2B^2}{2AC - B}q\)}{\(\displaystyle \lambda = \frac{2B^2}{2AC - B^2}q\)}{the denominator is that of the constant term above}
\Mis{475}{en-f-S2-529}{529}{\(2(2AC - \Hl{B)^2}(A^2 + 2\cos\alpha\)}{\(2(2AC - \Hl{B^2)}(A^2 + 2\cos\alpha\)}{the exponent belongs to \(B\): putting \(\lambda\) into the discriminant gives the first power, and every term then has the same degree}
\Mis{476}{en-f-S2-529}{529}{\(\displaystyle \frac{8}{q} = 8a(1 - e^2)\)}{\(\displaystyle \frac{8}{q} = 8a^2(1 - e^2)\)}{\(\frac{1}{q}\) is the square of the other semiaxis, \(a^2(1-e^2)\); and \((s+s')^2=16a^2\)}
\Mis{477}{en-f-S2-532}{532}{\(\displaystyle \int\frac{du\rho^2}{\mu^{\frac{1}{2}}} = \frac{1}{\Hl{\mu}}\int du\)}{\(\displaystyle \int\frac{du\rho^2}{\mu^{\frac{1}{2}}} = \frac{1}{\Hl{\mu^{\frac{1}{2}}}}\int du\)}{the integral before it has \(\mu^{\frac{1}{2}}\)}
\Mis{478}{en-f-S2-532}{532}{\(\displaystyle \frac{2\Hl{F}}{\mu^{\frac{1}{2}}}(1 + c^2)\)}{\(\displaystyle \frac{2\Hl{\pi}}{\mu^{\frac{1}{2}}}(1 + c^2)\)}{\(2\pi\) in the next formula}
\Mis{479}{en-f-S2-532}{532}{\(\displaystyle \frac{2\Hl{\mu}}{\mu'^{\frac{1}{2}}}a(a^2 + \gamma^2)\)}{\(\displaystyle \frac{2\Hl{\pi}}{\mu'^{\frac{1}{2}}}a(a^2 + \gamma^2)\)}{equal to the period just given}
\Mis{480}{en-f-S2-532}{532}{\(\displaystyle c = \Hl{\frac{\mu}{\mu'^{\frac{1}{2}} - \mu^{\frac{1}{2}}}}\)}{\(\displaystyle c = \Hl{\frac{\mu^{\frac{1}{2}}}{\mu'^{\frac{1}{2}} - \mu^{\frac{1}{2}}}\delta}\)}{from \(\frac{c}{\gamma} = \left(\frac{\mu}{\mu'}\right)^{\frac{1}{2}}\) and \(\gamma - c = \delta\)}
\Mis{481}{en-f-S2-532}{532}{\(\displaystyle \frac{\mu'^{\frac{1}{2}}}{\mu'^{\frac{1}{2}} - \mu^{\frac{1}{2}}}\)}{\(\displaystyle \frac{\mu'^{\frac{1}{2}}}{\mu'^{\frac{1}{2}} - \mu^{\frac{1}{2}}}\Hl{\delta}\)}{a length, as \(a\) in the line before; from \(\gamma - c = \delta\)}
\Mis{482}{en-f-S2-532}{532}{\(\displaystyle v = \frac{\Hl{\mu}}{(a \mp c)^2}\)}{\(\displaystyle v = \frac{\Hl{\mu^{\frac{1}{2}}}}{(a \mp c)^2}\)}{\(v^2 = \frac{\mu}{\rho^4}\)}
\Mis{483}{en-f-S2-532}{532}{\(\displaystyle \frac{(\mu'^{\frac{1}{4}} \pm \mu^{\frac{1}{4}})^2}{\Hl{\delta}}\)}{\(\displaystyle \frac{(\mu'^{\frac{1}{4}} \pm \mu^{\frac{1}{4}})^2}{\Hl{\delta^2}}\)}{\(\mu^{\frac{1}{2}}/(a \mp c)^2\) with the values of \(a\) and \(c\)}
\Mis{484}{en-f-S2-533}{533}{\(\displaystyle t = \frac{(a^2 + c^2)}{\mu^{\frac{1}{2}}} \{u\)}{\(\displaystyle t = \frac{\Hl{a}(a^2 + c^2)}{\mu^{\frac{1}{2}}} \{u\)}{the period is \(\frac{2\pi}{\mu^{\frac{1}{2}}}a(a^2 + c^2)\) on p.~\Go{en-f-S2-532}{532}, and the value of \(\mu\) below needs the factor}
\Mis{485}{en-f-S2-533}{533}{\(\displaystyle \mu' = \frac{(a^2 + \gamma^2)}{a} M\)}{\(\displaystyle \mu' = \frac{(a^2 + \gamma^2)^2}{a} M\)}{as in the formula for \(\mu\)}
\Mis{486}{en-f-S2-534}{534}{\(\displaystyle \frac{dv^2}{d\rho} . \frac{\rho^2 + a^2 - c^2}{\Hl{2\rho}}\)}{\(\displaystyle \frac{dv^2}{d\rho} . \frac{\rho^2 + a^2 - c^2}{\Hl{2a\rho}}\)}{this is \(\cos i\), as the triangle \(SPC\) gives it}
\Mis{487}{en-f-S2-534}{534}{\(\displaystyle \frac{dv^2}{d\rho . v^2} = \frac{- \Hl{4a\rho}}{\rho^2 + a^2 - c^2}\)}{\(\displaystyle \frac{dv^2}{d\rho . v^2} = \frac{- \Hl{4\rho}}{\rho^2 + a^2 - c^2}\)}{from the equation before, with \(\cos i = \frac{\rho^2 + a^2 - c^2}{2a\rho}\); the next line needs it}
\Mis{488}{en-f-S2-535}{535}{\(\displaystyle \Hl{\frac{1}{2}} \frac{dV}{dr} \cos i + \frac{1}{2} \frac{dV'}{dr'}\)}{\(\displaystyle \Hl{\frac{a}{2}} \frac{dV}{dr} \cos i + \frac{1}{2} \frac{dV'}{dr'}\)}{\((\Sigma f\cos i)\rho\) on p.~\Go{en-f-S2-536}{536}, here with \(\rho = a\); the next equation needs it}
\Mis{489}{en-f-S2-535}{535}{\(\displaystyle \cos i + \Hl{\frac{1}{2}} \frac{dV'}{dr'} \cos i'\)}{\(\displaystyle \cos i + \Hl{\frac{a}{2}} \frac{dV'}{dr'} \cos i'\)}{as in the first term}
\Mis{490}{en-f-S2-535}{535}{\(\displaystyle z = \frac{r}{\surd(c)} = \frac{r'}{\surd(\Hl{r})}\)}{\(\displaystyle z = \frac{r}{\surd(c)} = \frac{r'}{\surd(\Hl{\gamma})}\)}{\(\frac{r}{r'} = \left(\frac{c}{\gamma}\right)^{\frac{1}{2}}\) for reciprocal foci; also at the foot of the page}
\Mis{491}{en-f-S2-535}{535}{\(\displaystyle = \frac{\surd(c) z}{a^2 - c^2 + cz^2}\)}{\(\displaystyle = \frac{\Hl{2}\surd(c) z}{a^2 - c^2 + cz^2}\)}{\(f = \frac{1}{2}\frac{dV}{dr}\); only so does the value of \(f\) below follow}
\Mis{492}{en-f-S2-535}{535}{\(\displaystyle \frac{r'}{\surd(\Hl{r})}\)}{\(\displaystyle \frac{r'}{\surd(\Hl{\gamma})}\)}{as at the head of the page}
\Mis{493}{en-f-S2-535}{535}{\(\displaystyle V + \Hl{\frac{1}{2}} \frac{dV}{dz} (a^2 - z^2)\)}{\(\displaystyle V + \Hl{\frac{1}{2a}} \frac{dV}{dz} (a^2 - z^2)\)}{\(\rho\cos i = \frac{rr'}{a}\) and \(rr' = a^2 - z^2\)}
\Mis{494}{en-f-S2-538}{538}{\Hl{clyclogenous}}{\Hl{cyclogenous}}{}
\Mis{495}{en-f-S2-539}{539}{\(\displaystyle \Hl{g \frac{dP}{d\rho}}\)}{\(\displaystyle \Hl{\frac{dP}{d\rho}}\)}{\emph{Uncertain.} \(P\) below already has the factor \(g\), which would count twice; the factor may instead be too many in the values of \(P\)}
\Mis{496}{en-f-S2-539}{539}{\(\displaystyle \int_0^r \Hl{dr} \int_0^{2\pi} \frac{rdr . d\theta}{(r^2 + \rho^2 - 2r\rho \cos \theta)^2}\)}{\(\displaystyle \int_0^r  \int_0^{2\pi} \frac{rdr . d\theta}{(r^2 + \rho^2 - 2r\rho \cos \theta)^2}\)}{\(dr\) stands again in the numerator}
\Mis{497}{en-f-S2-539}{539}{\(\displaystyle \Hl{c^2} - r'^2 = \frac{c'}{c} a^2\)}{\(\displaystyle \Hl{c'^2} - r'^2 = \frac{c'}{c} a^2\)}{from \((c^2 - r^2)(c'^2 - r'^2) = a^4\)}
\Mis{498}{en-f-S2-540}{540}{\(\displaystyle \frac{\lambda c'^2 \rho'}{(\rho'^2 \mp q\Hl{c^2})^3}\)}{\(\displaystyle \frac{\lambda c'^2 \rho'}{(\rho'^2 \mp q\Hl{c'^2})^3}\)}{\(r'^2 = c'^2\left(1 - \frac{a^2}{cc'}\right)\) on p.~\Go{en-f-S2-539}{539}}
\MisW{499}{en-f-S2-540}{540}{entire amount of \Hl{stand-up} work in the}{entire amount of \Hl{stored-up} work in the}{"stored-up work" on p.~\Go{en-f-S2-536}{536}}
\Mis{500}{en-f-S2-540}{540}{\(\displaystyle \Hl{\frac{du}{dt}} \propto a^2 + c^2 \pm qc^2 - 2\)}{\(\displaystyle \Hl{\frac{dt}{du}} \propto a^2 + c^2 \pm qc^2 - 2\)}{\(v \propto \frac{1}{\rho^2 \pm qc^2}\), and \(v = a\frac{du}{dt}\)}
\Mis{501}{en-f-S2-540}{540}{\([(a \mp a\Hl{c})^2 + (a^2 - a^2 e^2\)}{\([(a \mp a\Hl{e})^2 + (a^2 - a^2 e^2\)}{\(ae\) is the distance of \(S\) from \(O\)}
\Mis{502}{en-f-S2-540}{540}{\(\displaystyle \frac{1}{c} + \frac{1}{c'} = \Hl{\frac{1}{2ae}}\)}{\(\displaystyle \frac{1}{c} + \frac{1}{c'} = \Hl{\frac{2}{ae}}\)}{sum of the roots divided by their product; the harmonic relation needs it}
\Mis{503}{en-f-S2-544}{544}{positive for all values of \Hl{\(\gamma\)}.}{positive for all values of \Hl{\(r\)}.}{}
\Mis{504}{en-f-S2-545}{545}{divisible by \Hl{\(4p\)}, the superior}{divisible by \Hl{\(4,\ p\)}, the superior}{a comma is lost: \(p\) is the limit given by Fourier's theorem; in the text \(p - P = 2\)}
\MisW{505}{en-f-S2-548}{548}{\Hl{even, and \(m\) a large moderate} odd}{\Hl{evenand large, and \(m\) a moderate} odd}{\emph{Uncertain.} "large" stands in the wrong place: \(n = 64\), 128 against \(m = 3\), 5; the exact wording is a guess}
\MisW{506}{en-f-S2-550}{550}{divided by the \Hl{plate} will be inverses}{divided by the \Hl{circle} will be inverses}{the plate is divided by the orthogonal circle}
\Mis{507}{en-f-S2-551}{551}{\(D\)\Hl{ in spaces}, the determinant}{\(D\), the determinant}{"in space" is said twice}
\MisW{508}{en-f-S2-551}{551}{\(\displaystyle = \frac{\Hl{df - dg} . \cos \omega}{\sin \omega ds} = \frac{du(1 - \cos \omega) - dv(1 + \cos \omega)}{2 \sin \omega ds}\)}{\(\displaystyle = \frac{\Hl{dg - df} . \cos \omega}{\sin \omega ds} = \frac{du(1 - \cos \omega) - dv(1 + \cos \omega)}{2 \sin \omega ds}\)}{\((ds\sin\omega)^2 - (df\sin\omega)^2 = (dg - df\cos\omega)^2\)}
\Mis{509}{en-f-S2-551}{551}{\(du(1 - \cos \omega) \Hl{-} dv(1 + \cos \omega)\)}{\(du(1 - \cos \omega) \Hl{+} dv(1 + \cos \omega)\)}{\(dg - df\cos\omega\) with \(g + f = u\), \(g - f = v\)}
\Mis{510}{en-f-S2-551}{551}{\(c^2 - v^2) du \Hl{-} (u^2 - c^2) d\)}{\(c^2 - v^2) du \Hl{+} (u^2 - c^2) d\)}{\(dg - df\cos\omega\) with \(v = g - f\) (p.~\Go{en-f-S2-550}{550}); the next expression has the right sign}
\Mis{511}{en-f-S2-553}{553}{\(\displaystyle \frac{c^2}{2} - \Hl{(\frac{v^2 - u^2}{2c^2})^2}\}\)}{\(\displaystyle \frac{c^2}{2} - \Hl{\frac{(v^2 - u^2)^2}{2c^2}}\}\)}{so on p.~\Go{en-f-S2-552}{552}; but the whole root is wrong there too, see the remark on that page}
\Mis{512}{en-f-S2-554}{554}{\(\displaystyle \Hl{\frac{1}{\rho}} = \frac{ds^2}{\surd\{(d^2 x)^2 + (d^2 y)^2\}}\)}{\(\displaystyle \Hl{\rho} = \frac{ds^2}{\surd\{(d^2 x)^2 + (d^2 y)^2\}}\)}{\(\rho\) is the radius of curvature: \(\frac{1}{\rho^2} = \left(\frac{d^2x}{ds^2}\right)^2 + \left(\frac{d^2y}{ds^2}\right)^2\)}
\Mis{513}{en-f-S2-554}{554}{\(\displaystyle \Hl{2 \frac{c}{\rho}}\)}{\(\displaystyle \Hl{\frac{\rho}{2c}}\)}{inverted, as in the formula at the head of the page}
\Mis{514}{en-f-S2-554}{554}{\(dv = \Hl{(1 - k)} dg\)}{\(dv = \Hl{(k - 1)} dg\)}{here \(v = f - g\), as its value shows, and \(df = kdg\)}
\Mis{515}{en-f-S2-555}{555}{\(HKF \Hl{+ FH^2 . GKF -} FK^2 . G\)}{\(HKF \Hl{- FH^2 . GKF +} FK^2 . G\)}{\(P = F\) in the equation above gives \(-G_1 . FG^2 + H_1 . FH^2 - K_1 . FK^2\).}
\MisW{516}{en-f-S2-557}{557}{The twisted \Hl{cubic} with which it}{The twisted \Hl{Cartesian} with which it}{the cubic is a plane curve; the two cones determine the twisted Cartesian}
\Mis{517}{en-f-S2-558}{558}{\(- Ag) x^2 - (ey - f\Hl{z})^2 = 0\)}{\(- Ag) x^2 - (ey - f\Hl{x})^2 = 0\)}{a plane curve in \(x\), \(y\)}
\Mis{518}{en-f-S2-560}{560}{\(y^2 + \Hl{2gx + 2hy} = 0\)}{\(y^2 + \Hl{2hx + 2ky} = 0\)}{the curve below has \(h\), \(k\) and no \(g\); with these letters it comes out, but for signs}
\Mis{519}{en-f-S2-568}{568}{\(\ast = (\phi_1^3 + \Hl{2}\phi_1 \phi_2 + \phi_3)\)}{\(\ast = (\phi_1^3 + \Hl{3}\phi_1 \phi_2 + \phi_3)\)}{by the theorem that follows, with \(i = 3\)}
\Mis{520}{en-f-S2-569}{569}{written in place of \Hl{\(h\)}, it is, or ought}{written in place of \Hl{\(x\)}, it is, or ought}{}
\Mis{521}{en-f-S2-569}{569}{\(\displaystyle \Sigma \left(a \frac{d}{dd} + \Hl{6}b \frac{d}{de} + \ldots\right)\)}{\(\displaystyle \Sigma \left(a \frac{d}{dd} + \Hl{4}b \frac{d}{de} + \ldots\right)\)}{\(n + 1\) with \(n = 3\) in the general form of \(E_n\) below}
\Mis{522}{en-f-S2-570}{570}{\(X\ast = (E_\omega \ast)^i E_\omega^{\Hl{J}}\)}{\(X\ast = (E_\omega \ast)^i E_\omega^{\Hl{j}}\)}{the exponent is \(j\) in the line before}
\Mis{523}{en-f-S2-570}{570}{\(\displaystyle \left(l \frac{d}{dk} + 2k \frac{d}{\Hl{dl}} + \ldots\right)\)}{\(\displaystyle \left(l \frac{d}{dk} + 2k \frac{d}{\Hl{dj}} + \ldots\right)\)}{the elements are \(\ldots j\), \(k\), \(l\) taken backwards}
\Mis{524}{en-f-S2-572}{572}{\(P_1, \text{ and } P_1^i \Hl{.} P_1^j = \{x^i\)}{\(P_1, \text{ and } P_1^i \Hl{\ast} P_1^j = \{x^i\)}{the operation is meant, as on the right side; the plain product is \(P_1^{i+j}\)}
\Mis{525}{en-f-S2-575}{575}{\(\displaystyle =\frac{\Hl{C_1}}{\Pi\omega}.\text{ coefficient of }\)}{\(\displaystyle =\frac{\Hl{1}}{\Pi\omega}.\text{ coefficient of }\)}{with \(j = 2\): \(C_1 = \frac{5}{24}\), \(C_2 = \frac{1}{8}\), and the coefficients are \(\frac{5}{24}\), \(\frac{1}{4}\)}
\MisW{526}{en-f-S2-575}{575}{\(\displaystyle \Hl{\frac{(i+1)i(i-1)(i-2)(i-3)}{2^4.3^2.5}(15i^3-15i^2+10i-8)}\)}{\(\displaystyle \Hl{\frac{(i+1)i(i-1)(i-2)(i-3)}{2^7.3^2.5}(15i^3+15i^2-10i-8)}\)}{calculated from the definition: \(S_{4,4} = 24\), \(S_{5,4} = 274\); the rule for \(\phi(p)\) on p.~\Go{en-f-S2-574}{574} also gives \(2^7\)}
\Mis{527}{en-f-S2-575}{575}{\(\displaystyle \Hl{\frac{63i^5-315i^3+224i^2+140i-96}{2^{10}.3^3.5.7}}\)}{\(\displaystyle \Hl{\frac{63i^5-315i^3-224i^2+140i+96}{2^{10}.3^4.5.7}}\)}{calculated from the definition: \(S_{6,6} = 720\), \(S_{7,6} = 13068\); the rule for \(\phi(p)\) on p.~\Go{en-f-S2-574}{574} also gives \(3^4\)}
\Mis{528}{en-f-S2-586}{586}{\(\displaystyle \kappa=\frac{\Hl{fgh}}{\zeta}\)}{\(\displaystyle \kappa=\frac{\Hl{(fgh)^2}}{\zeta}\)}{the three equations above give \(\Omega_1=\frac{f^2(h-g)}{\zeta}\{\ldots\}\)}
\Mis{529}{en-f-S2-586}{586}{\(\displaystyle = \kappa\frac{\Hl{g-f}}{f^2h^2}\{\Omega-(h+f\)}{\(\displaystyle = \kappa\frac{\Hl{f-h}}{f^2h^2}\{\Omega-(h+f\)}{solution of the three equations above; cyclic order}
\Mis{530}{en-f-S2-586}{586}{\(\displaystyle = \kappa\frac{\Hl{h-g}}{g^2f^2}\{\Omega-(f+g\)}{\(\displaystyle = \kappa\frac{\Hl{g-f}}{g^2f^2}\{\Omega-(f+g\)}{solution of the three equations above; cyclic order}
\Mis{531}{en-f-S2-586}{586}{\(\Hl{+}\{(4p^2+4q)M^2-(4pq\)}{\(\Hl{-}\{(4p^2+4q)M^2-(4pq\)}{calculated from \(\Omega_1\), \(\Omega_2\), \(\Omega_3\); the value of \([P]^2\) on p.~\Go{en-f-S2-587}{587} has this sign}
\Mis{532}{en-f-S2-586}{586}{\((fg+fh\Hl{+}gh)^2\{f^2(g\)}{\((fg+fh\Hl{-}gh)^2\{f^2(g\)}{as on the right side and in the other identities}
\Mis{533}{en-f-S2-586}{586}{\(-4(fg+fh)\Sigma gh(f^2g^2\)}{\(-4(fg+fh\Hl{+gh})\Sigma gh(f^2g^2\)}{the sum does not alter when \(f\), \(g\), \(h\) are interchanged cyclically; so in the result}
\Mis{534}{en-f-S2-586}{586}{\(fg+fh-gh\Hl{+gh})^2f^2gh\)}{\(fg+fh-gh)^2f^2gh\)}{as on the right side and in the other identities}
\Mis{535}{en-f-S2-587}{587}{\(4\Omega^4-(8p\Hl{M^2}-4q\Lambda)\Omega^3\)}{\(4\Omega^4-(8p\Hl{M}-4q\Lambda)\Omega^3\)}{so in \((\Lambda\Omega-M^2)[F]^2\) on p.~\Go{en-f-S2-586}{586}}
\Mis{536}{en-f-S2-587}{587}{\(qM^3-(2q^2\Hl{-}8pr)M^2\Lambda\)}{\(qM^3-(2q^2\Hl{+}8pr)M^2\Lambda\)}{from the two expressions subtracted; only so is the whole the square of the numerator of \([P]\)}
\Mis{537}{en-f-S2-587}{587}{\(P=\)}{\(P=\Hl{\surd(M\Lambda)}\)}{\([P]\) divided by the arm \(\surd\left(\frac{\Lambda\Omega-M^2}{M\Lambda}\right)\)}
\Mis{538}{en-f-S2-589}{589}{\(\omega_2:\omega_3::\Hl{A\cos\alpha:B\cos\beta:C\cos\gamma}\)}{\(\displaystyle \omega_2:\omega_3::\Hl{\frac{\cos\alpha}{A}:\frac{\cos\beta}{B}:\frac{\cos\gamma}{C}}\)}{\(\cos\alpha=\frac{A\omega_1}{L}\) on p.~\Go{en-f-S2-588}{588}; only so is the invariable line normal to the tangent plane}
\Mis{539}{en-f-S2-591}{591}{\(\displaystyle = -\frac{\Hl{AB}}{\gamma}\left(1-\frac{Ba}{Ab}\theta^2\right)\)}{\(\displaystyle = -\frac{\Hl{Ab}}{\gamma}\left(1-\frac{Ba}{Ab}\theta^2\right)\)}{as in the line above}
\Mis{540}{en-f-S2-594}{594}{\(+B-C)\mu^2\Hl{+AB}\mu+ABC=0\)}{\(+B-C)\mu^2\Hl{-2AB}\mu+ABC=0\)}{from the equation before; the determinant that follows agrees}
\Mis{541}{en-f-S2-594}{594}{\(\displaystyle B_1C_1=0,\text{ or }\mu=\Hl{-}\frac{C_1}{2}\)}{\(\displaystyle B_1C_1=0,\text{ or }\mu=\frac{C_1}{2}\)}{from \(2A_1B_1\mu-A_1B_1C_1=0\); the next line uses \(\frac{1}{\mu}=\frac{2}{A_1+B_1}\)}
\Mis{542}{en-f-S2-594}{594}{\(2B\mu^2\Hl{+}2AB\mu+ABC=0\)}{\(2B\mu^2\Hl{-}2AB\mu+ABC=0\)}{as the next formula has it}
\Mis{543}{en-f-S2-595}{595}{\(\displaystyle \frac{1}{B+C}-\frac{1}{C}\}=-\frac{\Hl{2}}{AC}\)}{\(\displaystyle \frac{1}{B+C}-\frac{1}{C}\}=-\frac{\Hl{2B}}{AC}\)}{since \(A=B+C\)}
\Mis{544}{en-f-S2-596}{596}{\(\displaystyle v^2+2L^2\lambda\frac{\Hl{M}}{L^2}+L^2\lambda^2\)}{\(\displaystyle v^2+2L^2\lambda\frac{\Hl{M_1}}{L^2}+L^2\lambda^2\)}{\emph{Uncertain.} The sum is \(\frac{M_1}{L^2}\), where \(M_1\) belongs to the disk: \(M_1=M-\lambda L^2\) here, and \(\lambda L^2-M\) in the supplemental case below (p.~\Go{en-f-S2-593}{593}). So \(M_1\) is wanted in the three formulas after it too, unless \(M\) here means the disk's.}
\Mis{545}{en-f-S2-596}{596}{\(\displaystyle \Hl{\frac{1}{A'}=\lambda-\frac{1}{A},\quad \frac{1}{B'}=\lambda-\frac{1}{B},\quad \frac{1}{C'}}\)}{\(\displaystyle \Hl{\frac{1}{A_1}=\lambda-\frac{1}{A},\quad \frac{1}{B_1}=\lambda-\frac{1}{B},\quad \frac{1}{C_1}}\)}{\emph{Uncertain.} The lines before and after have \(A_1\), \(B_1\), \(C_1\) for the same quantities; on p.~\Go{en-f-S2-597}{597} they are written with accents}
\Mis{546}{en-f-S2-596}{596}{either its representative disks}{either \Hl{of }its representative disks}{}
\Mis{547}{en-f-S2-596}{596}{\(+\omega_2^2)=\Hl{(A+B)^2}M-L^2\)}{\(+\omega_2^2)=\Hl{(A+B)}M-L^2\)}{the first equation multiplied by \(A+B\), less the second}
\Mis{548}{en-f-S2-611}{611}{\(\ast\text{ if }\Delta_{01}=\Hl{\xi\delta\xi_1+\eta\delta\eta_1}\)}{\(\ast\text{ if }\Delta_{01}=\Hl{\xi\delta_{\xi_1}+\eta\delta_{\eta_1}}\)}{\(\xi_1\), \(\eta_1\) are indices of \(\delta\), as in the exponent in the line above}
\Mis{549}{en-f-S2-611}{611}{\(C_{32}B_{21}A_{10},\text{ and so on.}\)}{\(C_{32}B_{21}A_{10}\Hl{\ast},\text{ and so on.}\)}{as in the line above}
\Mis{550}{en-f-S2-613}{613}{\(P^{i+j+k-4}(P\ast)^2 + ij\)}{\(P^{i+j+k-4}(P\ast\Hl{P})^2 + ij\)}{as in the terms before; \(P_2=P\ast P\)}
\Mis{551}{en-f-S2-613}{613}{\(\displaystyle \ast = \{(e^{\frac{\Omega}{P\ast} \Hl{P}}) P^{\Sigma i}\}\)}{\(\displaystyle \ast = \{(e^{\frac{\Omega}{P\ast} \Hl{P^{1-\omega}}}) P^{\Sigma i}\}\)}{\(\Omega\) has to be divided by \(P^{\omega}\) to agree with the theorem in the text; for \(\omega=2\) the exponent is \(\frac{(i_1)(i_2)P\ast P}{P^2}\)}
\Mis{552}{en-f-S2-613}{613}{\(= \Hl{Q^j . Q^{j'}} \ldots\)}{\(= \Hl{Q_{\alpha}^{j} . Q_{\beta}^{j'}} \ldots\)}{so on p.~\Go{en-f-S2-614}{614}; as \(P_{\alpha}\), \(P_{\beta}\) in the line above}
\Mis{553}{en-f-S2-618}{618}{will appear \Hl{\(n\)} times repeated.}{will appear \Hl{\(n - 1\)} times repeated.}{\(\{(n-1)!\}^2\) permutations divided by the number above; the example with \(n=5\) has four}
\Mis{554}{en-f-S2-618}{618}{\(\Hl{2, 1, 4, 3}\)}{\(\Hl{2, 4, 1, 3}\)}{only this order of the columns with the rows 3, 1, 4, 2 gives the nucleus again}
\Mis{555}{en-f-S2-620}{620}{\(\Hl{i}\)}{\(\Hl{-}\)}{as in the third table; every row with \(+\) has two signs \(-\)}
\Mis{556}{en-f-S2-620}{620}{\(\Hl{i}\)}{\(\Hl{-}\)}{as in the third table; every row with \(+\) has two signs \(-\)}
\Mis{557}{en-f-S2-622}{622}{\(\Hl{+}\)}{\(\Hl{-}\)}{only so are the lines orthogonal and the product of two sums of eight squares comes out}
\Mis{558}{en-f-S2-624}{624}{\(r = 1\) the given \Hl{\(n\)} series are to}{\(r = 1\) the given \Hl{\(i\)} series are to}{\(i\) is the number of given series}
\Mis{559}{en-f-S2-625}{625}{\(-\Delta (\Hl{+ -})\)}{\(-\Delta (\Hl{- +})\)}{gives the value of \(\lambda'\) below; on p.~\Go{en-f-S2-623}{623} \(\phi\) counts \(-\) over \(+\)}
\Mis{560}{en-f-S2-627}{627}{recurrences of \(\begin{vmatrix} \mp \\ + \\ + \end{vmatrix}\) in the three}{recurrences of \(\begin{vmatrix} - \\ + \\ + \end{vmatrix}\) in the three}{the column of \((- + +)\)}
\Mis{561}{en-f-S2-627}{627}{for example, \Hl{\(+ \rho\)}, \(\rho^2\), where}{for example, \Hl{\(+, \rho\)}, \(\rho^2\), where}{the three cube roots are \(+\), \(\rho\), \(\rho^2\)}
\MisW{562}{en-f-S2-629}{629}{\Hl{\((n - 1)\)th order in \(q\), and the \(n\)th order in \(p\)}.}{\Hl{\(n\)th order in \(q\), and the \((n - 1)\)th order in \(p\)}.}{elimination of \(x\) from equations of the degrees \(n\) and \(n-1\); for \(n=2\) the equation is \(q^2=4ap+\ldots\)}
\Mis{563}{en-f-S2-631}{631}{\(= G \sin\phi + \Hl{G} \cos\phi\)}{\(= G \sin\phi + \Hl{G'} \cos\phi\)}{the accent did not print; a gap stands in its place}
\Mis{564}{en-f-S2-631}{631}{\(\Hl{r} = G^2 + G'^2 \text{ and } G + G''\)}{\(\Hl{r^2} = G^2 + G'^2 \text{ and } G + G''\)}{as in (3) and on p.~\Go{en-f-S2-632}{632}}
\Mis{565}{en-f-S2-632}{632}{case \Hl{before}, \(\frac{ds}{d\phi} = F\phi\), where}{case \Hl{before us}, \(\frac{ds}{d\phi} = F\phi\), where}{}
\MisW{566}{en-f-S2-633}{633}{consequently \Hl{the equation (4)} is}{consequently \Hl{the supposed relation} is}{\emph{Uncertain.} (4) on p.~\Go{en-f-S2-632}{632} holds for every involute; proved here is the supposed form of \(r_i^2\), which perhaps was to bear a number}
\Mis{567}{en-f-S2-633}{633}{\(G\phi + \Hl{G'\phi}\)}{\(G\phi + \Hl{G''\phi}\)}{so on pp.~\Go{en-f-S2-631}{631} and \Go{en-f-S2-635}{635}, \(\frac{ds}{d\phi}=G+G''\)}
\Mis{568}{en-f-S2-633}{633}{on the tangent\Hl{ arc} are all known}{on the tangent are all known}{\emph{Uncertain.} "arc" is probably a doubled "are"; "perpendicular on the tangent" is the usual expression here; but the arc too is such a function}
\Mis{569}{en-f-S2-634}{634}{relation between \Hl{\(i^2\)} and \(s\) is}{relation between \Hl{\(r^2\)} and \(s\) is}{the next formula and the general rule on p.~\Go{en-f-S2-629}{629}}
\Mis{570}{en-f-S2-635}{635}{the degree \(i\) \Hl{or} \(\phi\), we learn that}{the degree \(i\) \Hl{in} \(\phi\), we learn that}{}
\Mis{571}{en-f-S2-635}{635}{\(\displaystyle \frac{dr^2}{ds} = \Hl{G'}\)}{\(\displaystyle \frac{dr^2}{ds} = \Hl{2G'}\)}{\(r^2=G^2+G'^2\), \(\frac{ds}{d\phi}=G+G''\); on p.~\Go{en-f-S2-632}{632} \(r\frac{dr}{ds}=G'\)}
\Mis{572}{en-f-S2-635}{635}{of \Hl{convergence} \emph{continually} increases}{of \Hl{contingence} \emph{continually} increases}{\(\phi\) is the angle of contingence, p.~\Go{en-f-S2-631}{631}}
\Mis{573}{en-f-S2-637}{637}{\(\displaystyle p'^2 = a^2 \Hl{\frac{\phi^2}{4} + a}, \text{ or } r^2\)}{\(\displaystyle p'^2 = a^2 \Hl{\frac{\phi^4}{4} + a^2}, \text{ or } r^2\)}{\(r^2-a^2\) must be \(s'^2=a^2\phi^4/4\); so in the text above}
\MisW{574}{en-f-S2-639}{639}{This \Hl{evolute} possesses the property,}{This \Hl{involute} possesses the property,}{the circle is called its second evolute in the same sentence}
\Mis{575}{en-f-S2-639}{639}{\(\displaystyle \left(\frac{\phi^2 - 1}{\Hl{a}} a\right)\)}{\(\displaystyle \left(\frac{\phi^2 - 1}{\Hl{2}} a\right)\)}{\(p=\frac{a}{2}(\phi^2-1)\); with \(\phi^2=3\) this gives \(a\)}
\Mis{576}{en-f-S2-641}{641}{of eliminating \Hl{\(\phi\), \(\psi\)} between}{of eliminating \Hl{\(\alpha\), \(\beta\)} between}{\(\phi\), \(\psi\) are the quantics, \(\alpha\), \(\beta\) their variables}
\Mis{577}{en-f-S2-644}{644}{of \Hl{a radiation} must necessarily}{of \Hl{radiation} must necessarily}{the term is point of radiation, as defined above}
\Mis{578}{en-f-S2-645}{645}{centre) from the \Hl{node} of the parent}{centre) from the \Hl{cusp} of the parent}{so the definition on p.~\Go{en-f-S2-644}{644}; the cusp is at distance \(a\) from the centre, which gives \(\frac{a}{2}(\gamma-2)\)}
\Mis{579}{en-f-S2-645}{645}{As \(\gamma\) \Hl{increases} towards 2, \(\psi\)}{As \(\gamma\) \Hl{decreases} towards 2, \(\psi\)}{\(\psi^2=\gamma-\pi^2/4\) decreases with \(\gamma\); the next paragraph says continues to decrease}
\Mis{580}{en-f-S2-646}{646}{Fig. \Hl{5} exhibits the critical cases}{Fig. \Hl{3} exhibits the critical cases}{the three numbered curves of fig. 3, p.~\Go{en-f-S2-643}{643}, are these three cases}
\Mis{581}{en-f-S2-647}{647}{the preceding \Hl{rule} to be always}{the preceding \Hl{Note} to be always}{it is shown in the first Note, p.~\Go{en-f-S2-639}{639}; no rule precedes}
\Mis{582}{en-f-S2-647}{647}{\(= F(\phi + \lambda)\Hl{\{f(\phi + \lambda)\}^2}\)}{\(= F(\phi + \lambda)\Hl{= f\{(\phi + \lambda)^2\}}\)}{\(F'=2(\phi+\lambda)f'\) in the next formula; \(f\) is of order \(m\) in \((\phi+\lambda)^2\)}
\Mis{583}{en-f-S2-649}{649}{of \(f\) and \Hl{\(\phi\)} \(\kappa\) and \(k\) respectively,}{of \(f\) and \Hl{\(F\)} \(\kappa\) and \(k\) respectively,}{\(p=f(\phi)/F(\phi)\)}
\Mis{584}{en-f-S2-649}{649}{\(\kappa\) and \Hl{\(k\)} respectively, so that}{\(\kappa\) and \Hl{\(q\)} respectively, so that}{\(\kappa-q=2m\) follows}
\Mis{585}{en-f-S2-657}{657}{for out of \Hl{its} own knowledge and}{for out of \Hl{his} own knowledge and}{it refers to every analyst}
\Mis{586}{en-f-S2-657}{657}{academic \Hl{institutions} schools}{academic \Hl{institutions;} schools}{a stop has dropped out at the end of the line; a new clause begins}
\Mis{587}{fr-f-S2-661}{661}{sur la \Hl{necessité} de contrôler par}{sur la \Hl{nécessité} de contrôler par}{}
\Mis{588}{fr-f-S2-661}{661}{d'années, je \Hl{ne} rappelle plus des}{d'années, je \Hl{ne me} rappelle plus des}{the verb is se rappeler}
\Mis{589}{en-f-S2-668}{668}{\(\Hl{498}\)}{\(\Hl{490}\)}{from the formula with \(r=4\), \(s=5\)}
\Mis{590}{en-f-S2-668}{668}{\(\Hl{496}\)}{\(\Hl{490}\)}{from the formula with \(r=5\), \(s=4\)}
\Mis{591}{en-f-S2-670}{670}{\(\Hl{125}\)}{\(\Hl{126}\)}{\(\Delta(10)=\frac12\Delta(11)=\frac12\cdot252\), p.~\Go{en-f-S2-669}{669}}
\Mis{592}{en-f-S2-670}{670}{\(\Hl{5236}\)}{\(\Hl{4862}\)}{\(D(10)=\frac{\Pi 18}{\Pi 10.\Pi 9}\), p.~\Go{en-f-S2-669}{669}}
\Mis{593}{en-f-S2-673}{673}{seen, contains \Hl{four}, the second}{seen, contains \Hl{five}, the second}{the table and the sentence before have five species}
\Mis{594}{en-f-S2-673}{673}{\((i-2)\Hl{\{\Pi(i-1)\}}\)}{\((i-2)\Hl{\{\Pi(i-1)\}^2}\)}{the next formula is the half of it; \(i=3\) gives \(7-3=4\)}
\Mis{595}{en-f-S2-673}{673}{\(a\ b\ c \enspace  \)}{\(a\ b\ c \enspace  \Hl{1}\)}{the denumerant is missing; so \(1\ 2\ 3.2\ 2\ 2\) on p.~\Go{en-f-S2-676}{676}}
\Mis{596}{en-f-S2-679}{679}{\Hl{\(a\) and \(a'\) series and the \(\alpha\), \(-\alpha'\)}}{\Hl{\(\alpha\) and \(\alpha'\) series and the \(a\), \(-a'\)}}{letters exchanged: for symmetry \(a'=-a\), \(\alpha'=\alpha\) (Art. 10); \(a=a'\) would make \(\alpha=0\) on p.~\Go{en-f-S2-678}{678}}
\Mis{597}{en-f-S2-679}{679}{\Hl{rational fraction of the degree}}{\Hl{degree of the rational fraction}}{words exchanged}
\Mis{598}{en-f-S2-681}{681}{\(\Hl{\delta}\)}{\(\Hl{\beta}\)}{\emph{Uncertain.} Repeats the line before; \(\alpha\beta\alpha\beta\) is missing in the list, but the stroke moved to \(\delta\) would also give a new genus}
\Mis{599}{en-f-S2-681}{681}{\(\Mk{/}{\alpha} \enspace  \delta\)}{\(\alpha \enspace  \Mk{/}{\delta}\)}{\emph{Uncertain.} As marked, \(a+b=\alpha+\beta=a+a\), so \(a=b\); the stroke may belong to \(\delta\), or the point of \(\beta\) to the second \(\alpha\)}
\Mis{600}{en-f-S2-682}{682}{\(a\ b\ c\ d|\Hl{a}\ \beta\ \gamma\ d\)}{\(a\ b\ c\ d|\Hl{\alpha}\ \beta\ \gamma\ d\)}{only \(d\) is common to both sides in the species that follow and on p.~\Go{en-f-S2-681}{681}}
\Mis{601}{en-f-S2-685}{685}{\(\begin{array}{@{}l@{}}21 \\ 1.1.2.5.6\end{array}\)}{\(\begin{array}{@{}l@{}}21 \\ \Hl{\ast}1.1.2.5.6\end{array}\)}{the asterisk is missing: \(1+6=2+5\), and the value is 19}
\Mis{602}{en-f-S2-687}{687}{\(\Mk{/.}{1}\ \dot{2}\ \Mk{./}{4}\ \Mk{./}{5}\ \Hl{8}\)}{\(\Mk{/.}{1}\ \dot{2}\ \Mk{./}{4}\ \Mk{./}{5}\ \Hl{\Mk{/}{8}}\)}{the stroke is missing: \(1+8=4+5\)}
\Mis{603}{en-f-S2-690}{690}{\(1, 1, \Hl{2, 2, 3, 3, 4}, \ldots\)}{\(1, 1, \Hl{3, 3, 5, 5, 7}, \ldots\)}{so p.~\Go{en-f-S2-667}{667}; the equation gives \(\Omega_3=3\), \(\Omega_4=9\), \(\Omega_5=45\)}
\Mis{604}{en-f-S2-691}{691}{\(\displaystyle \frac{2}{3}.\frac{4}{3}.\frac{4}{5}.\frac{6}{7}\ldots\)}{\(\displaystyle \frac{2}{3}.\frac{4}{3}.\frac{4}{5}.\Hl{\frac{6}{5}.}\frac{6}{7}\ldots\)}{Wallis's product; the factor stands in the series for \(\beta_x\)}
\Mis{605}{en-f-S2-696}{696}{\(u_{n,1}=1.3.5\ldots(2n-\Hl{1})\)}{\(u_{n,1}=1.3.5\ldots(2n-\Hl{3})\)}{so the Table (3 for \(n=3\), 15 for \(n=4\)) and \(u_{n,i}=\Pi(i-1)Q_{n-i}\)}
\Mis{606}{en-f-S2-696}{696}{\(\displaystyle -2)(2x-4)\frac{\Hl{Q_{x-4}}}{6}+\ldots\)}{\(\displaystyle -2)(2x-4)\frac{\Hl{Q_{x-3}}}{6}+\ldots\)}{the third term; with \(x=4\) it is \(8.6.4.\frac16\)}
\Mis{607}{en-f-S2-697}{697}{\(x\), \(z\), \Hl{\(t\)}, provided the resultant}{\(x\), \(z\), \Hl{\(u\)}, provided the resultant}{the three functions are in \(x\), \(z\), \(u\)}
\Mis{608}{en-f-S2-698}{698}{\(\Hl{140}\)}{\(\Hl{144}\)}{\(\Pi(3)\Pi(4)(Q_1)^2=6.24=144\); so in the table on p.~\Go{en-f-S2-700}{700}}
\Mis{609}{en-f-S2-698}{698}{\(\xi_1\), \(\xi_2\ldots\), \Hl{\(\xi_n\)}, so chosen as}{\(\xi_1\), \(\xi_2\ldots\), \Hl{\(\xi_{2n}\)}, so chosen as}{there are \(2n\) quantities, and the formulas below end with \(\xi_{2n}\)}
\Mis{610}{en-f-S2-699}{699}{\(\ldots\Sigma ax^{\Hl{2n+1}}\)}{\(\ldots\Sigma ax^{\Hl{2n-1}}\)}{there are \(n\) of them, and the order given below has \(\frac{1}{1}+\ldots+\frac{1}{2n-1}\)}
\Mis{611}{en-f-S2-699}{699}{\(x_{2j+2}=0,\ldots x_{\Hl{\gamma}}=0\)}{\(x_{2j+2}=0,\ldots x_{\Hl{\nu}}=0\)}{the number of variables is \(\nu\)}
\Mis{612}{en-f-S2-699}{699}{\(\displaystyle \frac{\Hl{3^{\gamma}+(-1)^{\gamma}}}{8}-\frac{1}{4}\)}{\(\displaystyle \frac{\Hl{3^{\nu}+(-1)^{\nu}}}{8}-\frac{1}{4}\)}{the number of functions is \(\nu\)}
\Mis{613}{en-f-S2-699}{699}{\(\displaystyle \frac{3^{\Hl{\gamma}}}{8}\)}{\(\displaystyle \frac{3^{\Hl{\nu}}}{8}\)}{the number of functions is \(\nu\)}
\Mis{614}{en-f-S2-700}{700}{\(\Hl{3628800}\)}{\(\Hl{86400}\)}{\(\Pi(5)\Pi(6)=120.720=86400\) by the formula on p.~\Go{en-f-S2-699}{699}; the printed number is \(\Pi(10)\)}
\Mis{615}{en-f-S2-702}{702}{\(x+2y+3z+\ldots+r\omega=\Hl{r}\)}{\(x+2y+3z+\ldots+r\omega=\Hl{n}\)}{the sum is the coefficient of \(x^n\)}
\Mis{616}{en-f-S2-702}{702}{\(\displaystyle )^{x+y+\ldots+}\frac{\Pi(x+y+\ldots+\omega)}{\Pi x\Pi y\ldots\Pi\omega}\)}{\(\displaystyle )^{x+y+\ldots+\Hl{\omega}}\frac{\Pi(x+y+\ldots+\omega)}{\Pi x\Pi y\ldots\Pi\omega}\)}{the last term of the exponent is missing}
\Mis{617}{en-f-S2-702}{702}{\(\displaystyle \frac{t^3z^2}{(1-t)(1-t^{\Hl{3}})}\)}{\(\displaystyle \frac{t^3z^2}{(1-t)(1-t^{\Hl{2}})}\)}{Euler's identity; with \(z=-1\) it gives the series at the top of the page}
\Mis{618}{en-f-S2-707}{707}{\(\displaystyle \frac{(1.2.3\ldots n)^2}{(\Pi n)^2}\Hl{f_0^2}\)}{\(\displaystyle \frac{(1.2.3\ldots n)^2}{(\Pi n)^2}\Hl{(f0)^2}\)}{\(T_n=c_n^2\), and \(c_n\) has \(f0\), the value of \(f\) for \(x=0\)}
\Mis{619}{en-f-S2-710}{710}{in general \Hl{leads} to an approximate}{in general \Hl{lead} to an approximate}{the subject is ``the same methods''}
\Mis{620}{en-f-S2-714}{714}{of a binary \Hl{quartic} of the eighth}{of a binary \Hl{quantic} of the eighth}{a quartic is of the fourth degree}
\Mis{621}{en-f-S2-714}{714}{of the \Hl{quartic} (its cubic covariant)}{of the \Hl{quintic} (its cubic covariant)}{the canonisant that is a cubic covariant belongs to the quintic; so in the next sentence}
\Mis{622}{fr-f-S2-715}{715}{l'analyse, et \Hl{j'ôserai} même vous}{l'analyse, et \Hl{j'oserai} même vous}{}
\Mis{623}{fr-f-S2-715}{715}{je crois \Hl{a} des sympathies réelles,}{je crois \Hl{à} des sympathies réelles,}{}
\Mis{624}{en-f-S2-718}{718}{factors of \Hl{quartics} could in general}{factors of \Hl{quantics} could in general}{the quartic is the one exception, as the next sentences say}
\Mis{625}{en-f-S2-719}{719}{his ninth \Hl{Bridgwater} Treatise.}{his ninth \Hl{Bridgewater} Treatise.}{the name of the series is Bridgewater Treatises}
\MisW{626}{en-f-S2-719}{719}{of thought’ \Hl{‘or }of the understanding.’}{of thought’ \Hl{or ‘}of the understanding.’}{so on pp.~\Go{en-f-S2-715}{715} and \Go{en-f-S2-728}{728}}
\MisW{627}{en-f-S2-728}{728}{propositions can be \Hl{deducted} which go out}{propositions can be \Hl{deduced} which go out}{}
\MisW{628}{en-f-S2-729}{729}{thought is mere \Hl{potential tendency}.}{thought is mere \Hl{sensuous impression}.}{so in the letter quoted, p.~\Go{en-f-S2-721}{721}, and again on p.~\Go{en-f-S2-727}{727}; the printed words are repeated from the sentence before}
\clearpage\Drop{notes}{0}{Notes}
\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Notes}
\noindent These notes were written for this edition. They tell what became of some of the results and questions in these papers, and they name the sources. Where a calculation is ours, the note says so.\par
\Subhead{Numbers}
\KSym{S2-109}{p.~109}{Points that come from one point}{What Sylvester calls the \(n\)th derivation is now the multiplication of a point by \(n\); its degree is \(n^2\) on every elliptic curve. He gave the proof in the memoir of 1879 and 1880 (Volume~III, pp.~351--391). N.~Schappacher, who has written the history of the group law on a cubic, sees in the monobasic equations, all of whose solutions come from one, an early form of the rank of the curve (\href{http://irma.math.unistra.fr/~schappa/NSch/Publications_files/1991a_LoiDeGrpe.pdf}{\emph{Développement de la loi de groupe sur une cubique}}, Progress in Math.~91 (1991), 159--184, p.~166).
}
\KSym{S2-232}{p.~232}{Congruences for the numbers of Euler and Bernoulli}{For a prime modulus, that is for \(i=0\), E.~E. Kummer had proved both theorems ten years before. For the powers of a prime he had found relations between several of the numbers (\href{https://doi.org/10.1515/crll.1851.41.368}{Crelle~41 (1851), 368--372}). For the powers the two theorems need a condition: \(2n\) and \(2n'\) must not be less than \(i+1\) for the numbers of Euler, and not less than \(i+2\) for those of Bernoulli (\Pp{S2-234}{p.~234}). Without the condition they hold when \(\frac{B_n}{n}\) is multiplied by \(1-p^{2n-1}\), and \(E_n\) by \(1-p^{2n}\) or \(1+p^{2n}\), according as \(p\) is of the form \(4k+1\) or \(4k+3\). In this form the one on the numbers of Bernoulli is now called Kummer's congruence.}
\KSym{S2-710}{p.~710}{The number of ways}{In 1923 G.~H. Hardy and J.~E. Littlewood gave the formula that is now generally expected to be right (\href{https://doi.org/10.1007/BF02403921}{Acta Math.~44, 1--70}). Sylvester's differs from it for large \(n\) only by the constant factor \(2e^{-\gamma}=1.123\), because he uses only the primes below \(\surd n\). We have counted the ways in which both primes are greater than \(\surd n\), for the numbers \(10^4\), \(10^5\), \(10^6\) and \(10^7\); his result is too large by \(2\), \(1\), \(4\) and \(5\) percent. The theorem itself has been confirmed for all even numbers up to \(4\cdot10^{18}\) (T.~Oliveira e Silva, S.~Herzog and S.~Pardi, \href{https://doi.org/10.1090/S0025-5718-2013-02787-1}{Math.\ Comp.~83 (2014), 2033--2060}). We know of no proof. Sylvester came back to it at the end of his life (Volume~IV, pp.~734--737).}
\Subhead{Arrangements and matrices}
\KSym{S2-266}{p.~266}{The fifteen girls}{T.~P. Kirkman set this problem in 1850 in the \emph{Lady's and Gentleman's Diary} (p.~48). He did not accept what Sylvester says here: he had never been at Cambridge and had not heard of Sylvester's work when he wrote his papers (\href{https://en.wikipedia.org/wiki/Kirkman\%27s_schoolgirl_problem}{Wikipedia}). In 1850 Sylvester had asked for more than on this page: the ninety-one days were to form thirteen weeks, and each week was to solve Kirkman's problem. R.~H.~F. Denniston found such an arrangement in 1974 with a computer (\href{https://doi.org/10.1016/0012-365X(74)90004-1}{Discrete Math.~9, 229--233}). The history is told by N.~L. Biggs (\href{https://doi.org/10.1112/blms/13.2.97}{Bull.\ London Math.\ Soc.~13 (1981), 97--120}).}
\KSym{S2-621}{p.~621}{Matrices of plus and minus signs}{Such matrices are now called Hadamard matrices, after a paper by J.~Hadamard of 1893. Sylvester's, twenty-six years older, are the first of them, and his way of building them gives one for every power of~2. It is expected that there is one for every order that is divisible by~4; this has not been proved. The twelve orders below 2000 that were still missing, 668 being the least, were settled in August 2026 by L.~Alpöge, P.~Voinov and S.~Reynolds-Haertle, with the help of an AI model, Claude (R.~Egan, I.~Kotsireas, S.~London and P.~Ó~Catháin, \href{https://arxiv.org/abs/2610.27175}{arXiv:2610.27175}, who have checked these matrices).}
\KSym{S2-619}{p.~619}{All inverse orthogonal matrices}{Sylvester believed that he had found them all. There are more. For the order 4 the lines \(1,1,1,1\); \(1,a,-1,-a\); \(1,-1,1,-1\); \(1,-a,-1,a\) give one for every number \(a\) that is not zero. For every order \(n\) there is one with \(1\) everywhere except in the diagonal, where a root of \(t^2+(n-2)t+1=0\) stands. These matrices are now called type~II matrices. V.~Jones used some of them to construct invariants of knots (A.~Chan and C.~Godsil, \href{https://arxiv.org/abs/0707.1836}{arXiv:0707.1836}).}
\Subhead{Curves}
\KSym{S2-630}{p.~630}{The involutes of a circle}{R.~Dedekind had considered the same curves in 1859. He shows that their arcs are the terms of the series for the exponential function. His paper is in our edition of his \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/editions/dedekind-papers}{papers and reviews}, with a note on later work.}

\clearpage\Drop{edition}{0}{Text, sources and credits}
\Banner{EDITORIAL APPENDIX \quad / \quad 5}{Text, sources and credits}
\noindent This edition contains Volume~II of \emph{The Collected Mathematical Papers of James Joseph Sylvester}, published by the Cambridge University Press in 1908. H.~F. Baker edited it.
The volume holds a hundred and ten papers of the years 1854 to 1873. Thirty-one of them were published in French.
They stand in English at their place in the volume, and the French originals follow after the last paper.
The letters and quotations in French that Sylvester prints inside his English papers are given in the same way.

\Subhead{Reading the text}
\noindent The \Go{list-1}{contents} in front give the page of each paper. The numbers in the outer margin are the page numbers of the volume of 1908; in the French papers they open the same page in the other language.\par\smallskip
\noindent The references, notes and texts that H.~F. Baker added are left out in this version, except the sources under the titles of the papers. His additions become free in the European Union on 1~January 2027.\par

\Subhead{The printed text}
\noindent The spelling, the punctuation and the notation are those of the print, \Go{misprints}{misprints} included. The numbers of the formulas stand on the right; in the print they often stand on the left. The notes are counted through each paper; the print marks them with signs that begin anew on every page. Wide formulas are set in a smaller type.
The drawings are made anew over the photographs of the print, with their lines and letters where the print has them.
\par\smallskip
\noindent Two AI models read the photographs independently of each other. A program compared the two readings, and every place where they differed was looked up on the photographs. A word by word comparison with the machine readings of the libraries followed. Then every formula was gone through for misprints and errors; most of the doubtful ones were calculated. In a last test ninety-six errors were planted on forty-eight pages, drawn by lot from Volumes II to IV. Four readers that did not know the places compared these pages with the photographs. They found all ninety-six and one sign that had really been read wrongly, which is corrected. Errors may remain. Consult the print where exact wording or notation matters.\par

\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent The two readers were Claude Opus 5.6 and Claude Sonnet 5.6, both at effort low. Claude Opus 5.6 at effort high looked for the misprints and errors and checked them a second time. Claude Opus 5.6 at effort medium redrew the figures. OpenAI GPT-6.2 Sol at reasoning effort max translated the French papers
and passages
with a glossary made from Sylvester's own English; the formulas were carried over from the original by program. Claude Opus 5.6 read the translation beside the original, the papers at effort medium and the passages at effort max.
Claude Opus 5.6 at effort max compared the readings, assembled the text, compiled the lists and the notation guide and set the volume, on 28~December 2026.\par\smallskip
\noindent The photographs are those of the Internet Archive:
the \href{https://archive.org/details/SylvesterCollected2}{original of 1908} from the University of Michigan, which decides, and for the second reading the \href{https://archive.org/details/collectedmathema0002sylv}{reprint of 1973}.
Editable sources are in the \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/editions/sylvester}{repository of the edition}, together with the other volumes. J.~J. Sylvester died in 1897. His papers are in the public domain in the European Union and in the United States. H.~F. Baker died in 1956. His additions are in the public domain in the United States; in the European Union they are protected until the end of 2026. The editable source can be set without them. The project dedicates its rights in the transcription, translation, editing, drawings and typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}.
The Hebrew letters come from the font Libertinus Serif; the file \texttt{hebrew.tex}, which holds their outlines, stays under the SIL Open Font License and is not covered by this dedication.
This edition is published for educational, non-profit purposes. If you hold rights in this work and object to its publication here, please open an issue in the repository and we will take it down.\par\endgroup

\clearpage\endgroup
% ---- Volume III
\begingroup
% Volume III
\renewcommand{\Vol}{3}\renewcommand{\VolName}{III}
\renewcommand{\ContentsFoot}{\vskip 12pt\par\noindent{\sffamily\small\Go{cover}{Title}\hfill \Go{list-1}{1--11}\quad\Go{list-2}{12--23}\quad\Go{list-3}{24--33}\quad\Go{list-4}{34--47}\quad\Go{list-5}{48--58}\quad\Go{list-6}{59--72}\quad\Go{list-7}{73--89}\hfill\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}\hfill\thepage}\par}
% short names of the papers, for the header
\UnitName{en}{1}{1. On the Rotation of a Rigid Body}
\UnitName{en}{2}{2. On Recent Discoveries in Mechanical Conversion of Motion}
\UnitName{en}{3}{3. On the Plagiograph Aliter the Skew Pantigraph}
\UnitName{en}{4}{4. On a Lady's Fan, on Parallel Motion, and on an Orthogonal Web…}
\UnitName{en}{5}{5. Note on Spherical Harmonics}
\UnitName{en}{6}{6. On the Fundamental Invariants of the Binary…}
\UnitName{en}{7}{7. On an Algebraic Method for Finding…}
\UnitName{en}{8}{8. On the True Number of Elementary Covariants…}
\UnitName{en}{9}{9. Theory for Finding the Number of Linearly…}
\UnitName{en}{10}{10. Address on Commemoration Day at Johns Hopkins University 22…}
\UnitName{en}{11}{11. On a Generalization of Taylor's Theorem}
\UnitName{en}{12}{12. On Invariants}
\UnitName{en}{13}{13. On the Limits to the Order and Degree of the Fundamental…}
\UnitName{en}{14}{14. Chemistry and Algebra}
\UnitName{en}{15}{15. On the Law of Reciprocity for the Invariants…}
\UnitName{en}{16}{16. On Messrs. Clebsch and Gordan's Theory…}
\UnitName{en}{17}{17. Determining a Superior Limit to the Total…}
\UnitName{en}{18}{18. Proof of the Hitherto Undemonstrated Fundamental Theorem…}
\UnitName{en}{19}{19. On the Fundamental Covariants of a Binary…}
\UnitName{en}{20}{20. On the True Number of Irreducible Forms…}
\UnitName{en}{21}{21. Determining the Exact Number of Irreducible…}
\UnitName{en}{22}{22. On the Irreducible Covariants of the Quantic…}
\UnitName{en}{23}{23. On the Binary Form of the Seventh Order}
\UnitName{en}{24}{24. On an Application of the New Atomic Theory to the Graphical…}
\UnitName{en}{25}{25. Note on the Theorem Contained in Professor Lipschitz's Paper}
\UnitName{en}{26}{26. A Synoptical Table of the Irreducible Invariants and Covariants…}
\UnitName{en}{27}{27. On the Mutual Actions of Derived Invariantive…}
\UnitName{en}{28}{28. On a Rule for Abbreviating the Calculation of the Number of In-…}
\UnitName{en}{29}{29. Note on Continuants}
\UnitName{en}{30}{30. On an Arithmetical Property of a Certain…}
\UnitName{en}{31}{31. On the Mean Value of the Coefficients…}
\UnitName{en}{32}{32. Table of the Numbers of Invariantive…}
\UnitName{en}{33}{33. On the Mean Value of the Numerical…}
\UnitName{en}{34}{34. On the True Number of Fundamental Covariants…}
\UnitName{en}{35}{35. Note on an Equation in Finite Differences}
\UnitName{en}{36}{36. Note on Determinants and Duadic Disynthemes}
\UnitName{en}{37}{37. On the Complete System of the “Grundformen” of the Binary…}
\UnitName{en}{38}{38. Tables of the Generating Functions and Groundforms…}
\UnitName{en}{39}{39. On Certain Ternary Cubic-Form Equations}
\UnitName{en}{40}{40. Tables of the Generating Functions and Groundforms…}
\UnitName{en}{41}{41. Note on a Property of Equations All of Whose…}
\UnitName{en}{42}{42. On the Theorem Connected with Newton's Rule for the Discovery…}
\UnitName{en}{43}{43. On the Exact Relation which Resultants and Discriminants Bear…}
\UnitName{en}{44}{44. On the Divisors of Cyclotomic Functions}
\UnitName{en}{45}{45. On the Law of Reciprocity in the Theory…}
\UnitName{en}{46}{46. On the Equations for 3 and 4 Periods…}
\UnitName{en}{47}{47. On a Point in the Theory of Vulgar Fractions}
\UnitName{en}{48}{48. Instantaneous Proof of a Theorem of Lagrange on the Divisors…}
\UnitName{en}{49}{49. On the Interlacement of One Function Relative…}
\UnitName{en}{50}{50. Instantaneous Proof by Fourier's Method That…}
\UnitName{en}{51}{51. On a Symmetrical Determinant That Includes…}
\UnitName{en}{52}{52. On Compound Determinants}
\UnitName{en}{53}{53. On the Triangles In- and Ex-scribable to a General Cubic Curve}
\UnitName{en}{54}{54. On the Resultant of Two Congruences}
\UnitName{en}{55}{55. On the Prerogative of a Ternary Denominational System of Coinage}
\UnitName{en}{56}{56. On the Multisection of the Roots of Unity}
\UnitName{en}{57}{57. On the Divisors of the Functions…}
\UnitName{en}{58}{58. On the Irreducible Covariants of the Binary…}
\UnitName{en}{59}{59. Tables of the Generating Functions and Groundforms…}
\UnitName{en}{60}{60. A Demonstration of the Impossibility of the Binary Octavic…}
\UnitName{en}{61}{61. On Tchebycheff's Theory of the Totality of the Prime Numbers…}
\UnitName{en}{62}{62. On the Solution of a Certain Class of Difference or…}
\UnitName{en}{63}{63. Note on the Theory of Simultaneous Linear Differential or…}
\UnitName{en}{64}{64. Note on Mechanical Involution}
\UnitName{en}{65}{65. On the Powers and Roots of Linear…}
\UnitName{en}{66}{66. On the Roots of Unitary Matrices}
\UnitName{en}{67}{67. On Subinvariants, that is, Semi-Invariants to Binary Quantics…}
\UnitName{en}{68}{68. Tables of Generating Functions, Reduced and Representative…}
\UnitName{en}{69}{69. On a Certain Integrable Class of Differential and Finite…}
\UnitName{en}{70}{70. On a Question in Partitions}
\UnitName{en}{71}{71. On a Geometrical Proof of a Theorem in Numbers}
\UnitName{en}{72}{72. On the Geometrical Forms Called Trees}
\UnitName{en}{73}{73. On the 8-Square Imaginaries}
\UnitName{en}{74}{74. On a Geometrical Treatment of a Theorem in Numbers}
\UnitName{en}{75}{75. On the Properties of a Split Matrix}
\UnitName{en}{76}{76. A Word on Nonions}
\UnitName{en}{77}{77. On Mechanical Involution}
\UnitName{en}{78}{78. On Crocchi's Theorem}
\UnitName{en}{79}{79. On Certain Successions of Integers that Cannot be Indefinitely…}
\UnitName{en}{80}{80. On the Fundamental Theorem in the New Method of Partitions}
\UnitName{en}{81}{81. Note on the Paper of Mr Durfee's}
\UnitName{en}{82}{82. On Dr F. Franklin's Proof of Euler's Theorem Concerning…}
\UnitName{en}{83}{83. On the Use of Cross-Gratings to Obtain Certain Developments…}
\UnitName{en}{84}{84. On the Number of Fractions in Their Lowest Terms whose…}
\UnitName{en}{85}{85. Proof of a Well-Known Development of a Continued Product…}
\UnitName{en}{86}{86. On a New Theorem in Partitions}
\UnitName{en}{87}{87. Note on the Graphical Method in Partitions}
\UnitName{en}{88}{88. An Instantaneous Graphical Proof of Euler's Theorem…}
\UnitName{en}{89}{89. On Farey Series}
\UnitName{fr}{6}{6. Sur les invariants fondamentaux de la forme binaire…}
\UnitName{fr}{7}{7. Sur une méthode algébrique pour obtenir l'ensemble…}
\UnitName{fr}{8}{8. Sur le vrai nombre des covariants élémentaires d'…}
\UnitName{fr}{9}{9. Théorie pour trouver le nombre des covariants…}
\UnitName{fr}{12}{12. Sur les invariants}
\UnitName{fr}{15}{15. Sur la loi de réciprocité pour les invariants…}
\UnitName{fr}{16}{16. Sur la théorie des formes associées de MM. Clebsch…}
\UnitName{fr}{17}{17. Détermination d'une limite supérieure au nombre…}
\UnitName{fr}{19}{19. Sur les covariants fondamentaux d'un système…}
\UnitName{fr}{20}{20. Sur le vrai nombre des formes irréductibles…}
\UnitName{fr}{21}{21. Détermination du nombre exact des covariants…}
\UnitName{fr}{22}{22. Sur les covariants irréductibles du quantic…}
\UnitName{fr}{23}{23. Sur la forme binaire du septième ordre}
\UnitName{fr}{27}{27. Sur les actions mutuelles des formes invariantives…}
\UnitName{fr}{30}{30. Sur une propriété arithmétique d'une certaine série…}
\UnitName{fr}{31}{31. Sur la valeur moyenne des coefficients dans…}
\UnitName{fr}{32}{32. Table des nombres de dérivées invariantives d'ordre…}
\UnitName{fr}{33}{33. Sur la valeur moyenne des coefficients numériques…}
\UnitName{fr}{34}{34. Sur le vrai nombre des covariants fondamentaux d'…}
\UnitName{fr}{41}{41. Note sur une propriété des équations dont toutes…}
\UnitName{fr}{44}{44. Sur les diviseurs des fonctions cyclotomiques}
\UnitName{fr}{45}{45. Sur la loi de réciprocité dans la théorie…}
\UnitName{fr}{46}{46. Sur les équations à 3 et à 4 périodes des racines…}
\UnitName{fr}{49}{49. Sur l'entrelacement d'une fonction par rapport…}
\UnitName{fr}{50}{50. Preuve instantanée d'après la méthode de Fourier…}
\UnitName{fr}{51}{51. Sur un déterminant symétrique qui comprend comme…}
\UnitName{fr}{52}{52. Sur les déterminants composés}
\UnitName{fr}{57}{57. Sur les diviseurs des fonctions des périodes…}
\UnitName{fr}{58}{58. Sur les covariants irréductibles du quantic binaire…}
\UnitName{fr}{65}{65. Sur les puissances et les racines de substitutions…}
\UnitName{fr}{66}{66. Sur les racines des matrices unitaires}

\input{v3-figures}
\pagestyle{empty}\setcounter{footnote}{0}\setcounter{equation}{0}

\AtKey{cover}\BookmarkAt{cover}{-1}{Volume III, 1870--1883}
\noindent\Series{READING EDITION}\hfill{\sffamily\small\color{Sea}1870--1883}\par
\vspace*{13mm}
\noindent{\LARGE\color{Ink}James Joseph Sylvester}\par
\vskip 6mm
\noindent{\fontsize{29}{35}\selectfont\color{Ink}\raggedright Collected Mathematical Papers\par}
\vskip 5mm
\noindent{\Large\color{Ink}Volume III, 1870--1883}\par
\vskip 7mm\Rule\vskip 6mm
\noindent{\large Eighty-nine papers, among them the tables of the irreducible invariants and covariants of binary forms, chemistry and algebra, compound determinants, cubic forms and cyclotomic functions, Tchebycheff's theory of the prime numbers, subinvariants, and linkages for the conversion of motion.\par}
\vskip 11mm
\begingroup
\newcommand{\ReadingChoice}[3]{\par\vskip 11pt\noindent
 \Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{21}{25}\selectfont #2}\kern 5pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 11pt\Rule}
\noindent\Series{READ THE TEXTS}\par\vskip 7pt\Rule
\ReadingChoice{en-1}{The papers in English}{AI-transcribed; thirty-one of them translated from the French by AI}
\ReadingChoice{fr-6}{The thirty-one French papers}{AI-transcribed original texts}
\endgroup
\vskip 10mm
\noindent\begin{minipage}[t]{.49\linewidth}
\Series{CONTENTS}\par\vskip 7pt
\large\raggedright
\Go{list-1}{Papers 1--11}\par\smallskip
\Go{list-2}{Papers 12--23}\par\smallskip
\Go{list-3}{Papers 24--33}\par\smallskip
\Go{list-4}{Papers 34--47}\par\smallskip
\Go{list-5}{Papers 48--58}\par\smallskip
\Go{list-6}{Papers 59--72}\par\smallskip
\Go{list-7}{Papers 73--89}\par\smallskip
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}
\Series{EDITORIAL APPENDIX}\par\vskip 7pt
\large\raggedright
\Go{glossary}{Glossary for the French papers}\par\smallskip
\Go{symbols}{Notation}\par\smallskip
\Go{misprints}{Misprints of the print}\par\smallskip
\Go{notes}{Notes}\par\smallskip
\Go{edition}{Text, sources and credits}\par
\end{minipage}\par
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small The numbers of the papers are those of the volume edited by H.~F. Baker in 1909. Select a title or a page number in the contents to open the paper.\par
\end{minipage}
\vskip 6mm\Rule\vskip 4mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\hfill{\sffamily\small\ToFront}\par
\clearpage

\Drop{list-1}{0}{Contents: 1--11}
\Banner{CONTENTS\quad / \quad 1}{Papers 1--11}
\THead

\URow{1}{1}{On the Rotation of a Rigid Body}{Three letters to \emph{Nature}, Vol. \textsc{i}. (1870), pp. 482, 532, 582.}{1--6}{}
\URow{2}{2}{On Recent Discoveries in Mechanical Conversion of Motion}{\emph{Proceedings of the Royal Institution of Great Britain}, \textsc{vii}. (1873--75), pp. 179--198. Also \emph{La Revue Scientifique}, 1874--75, pp. 490--498, and \emph{Van Nostrand's Engineering Magazine} (New York) \textsc{xii}. (1875), pp. 313--321.}{7--25}{}
\URow{3}{3}{On the Plagiograph Aliter the Skew Pantigraph}{\emph{Nature}, Vol. \textsc{xii}. (1875), pp. 168, 214--216; also, \emph{Archivo de Mat.} \textsc{i}. pp. 112--114.}{26--34}{}
\URow{4}{4}{On a Lady's Fan, on Parallel Motion, and on an Orthogonal Web of Jointed Rods}{\emph{Proceedings of London Mathematical Society}, \textsc{vi}. (1875), pp. 196, 197.}{35, 36}{}
\URow{5}{5}{Note on Spherical Harmonics}{\emph{Philosophical Magazine}, \textsc{ii}. (1876), pp. 291--307, and p. 400.}{37--51}{}
\URow{6}{6}{On the Fundamental Invariants of the Binary Form of the Eighth Degree}{\emph{Comptes Rendus}, \textsc{lxxxiv}. (1877), pp. 240--244, 532--534.}{52--57}{Sur les invariants fondamentaux de la forme binaire du huitième degré}
\URow{7}{7}{On an Algebraic Method for Finding the Complete Set of Fundamental Invariants and Covariants of a Binary Form and of Any Combination of Binary Forms}{\emph{Comptes Rendus}, \textsc{lxxxiv}. (1877), pp. 1113--1116, 1211--1213.}{58--62}{Sur une méthode algébrique pour obtenir l'ensemble des invariants et des covariants fondamentaux d'une forme binaire et d'une combinaison quelconque de formes binaires}
\URow{8}{8}{On the True Number of Elementary Covariants of a System of Two Binary Quartics}{\emph{Comptes Rendus}, \textsc{lxxxiv}. (1877), pp. 1285--1289.}{63--66}{Sur le vrai nombre des covariants élémentaires d'un système de deux formes biquadratiques binaires}
\URow{9}{9}{Theory for Finding the Number of Linearly Independent Covariants and Contravariants of Given Order and Degree for Any System of Simultaneous Forms in Any Number of Variables}{\emph{Comptes Rendus}, \textsc{lxxxiv}. (1877), pp. 1359--1361, 1427--1430.}{67--71}{Théorie pour trouver le nombre des covariants et des contrevariants d'ordre et de degré donnés linéairement indépendants d'un système quelconque de formes simultanées contenant un nombre quelconque de variables}
\URow{10}{10}{Address on Commemoration Day at Johns Hopkins University 22 February, 1877}{}{72--87}{}
\URow{11}{11}{On a Generalization of Taylor's Theorem}{\emph{Philosophical Magazine}, \textsc{iv}. (1877), pp. 136--140.}{88--92}{}
\ContentsFoot\clearpage
\Drop{list-2}{0}{Contents: 12--23}
\Banner{CONTENTS\quad / \quad 2}{Papers 12--23}
\THead
\URow{12}{12}{On Invariants}{\emph{Comptes Rendus}, \textsc{lxxxv}. (1877), pp. 992--995, 1035--1039, 1091--1092.}{93--100}{Sur les invariants}
\URow{13}{13}{On the Limits to the Order and Degree of the Fundamental Invariants of Binary Quantics}{\emph{Proceedings of the Royal Society of London}, \textsc{xxvii}. (1878), pp. 11, 12.}{101, 102}{}
\URow{14}{14}{Chemistry and Algebra}{\emph{Nature}, \textsc{xvii}. (1877--1878), pp. 284, 309.}{103, 104}{}
\URow{15}{15}{On the Law of Reciprocity for the Invariants and Covariants of Binary Quantics}{\emph{Comptes Rendus}, \textsc{lxxxvi}. (1878), 446--448.}{105--107}{Sur la loi de réciprocité pour les invariants et covariants des quantics binaires}
\URow{16}{16}{On Messrs. Clebsch and Gordan's Theory of Associated Forms}{\emph{Comptes Rendus}, \textsc{lxxxvi}. (1878), pp. 448--450.}{108, 109}{Sur la théorie des formes associées de MM. Clebsch et Gordan}
\URow{17}{17}{Determining a Superior Limit to the Total Number of Irreducible Invariants and Covariants of Binary Forms}{\emph{Comptes Rendus}, \textsc{lxxxvi}. (1878), pp. 1437--1441, 1491, 1492, 1519--1522.}{110--116}{Détermination d'une limite supérieure au nombre total des invariants et covariants irréductibles des formes binaires}
\URow{18}{18}{Proof of the Hitherto Undemonstrated Fundamental Theorem of Invariants}{\emph{Philosophical Magazine}, \textsc{v}. (1878), pp. 178--188.}{117--126}{}
\URow{19}{19}{On the Fundamental Covariants of a Binary Cubic--Quartic System}{\emph{Comptes Rendus}, \textsc{lxxxvii}. (1878), pp. 242--4, 287--9.}{127--131}{Sur les covariants fondamentaux d'un système cubo-biquadratique binaire}
\URow{20}{20}{On the True Number of Irreducible Forms of the Cubic--Quartic System}{\emph{Comptes Rendus}, \textsc{lxxxvii}. (1878), pp. 445--448.}{132--135}{Sur le vrai nombre des formes irréductibles du système cubo-biquadratique}
\URow{21}{21}{Determining the Exact Number of Irreducible Covariants of the Binary Cubic--Quartic System}{\emph{Comptes Rendus}, \textsc{lxxxvii}. (1878), pp. 477--481.}{136--139}{Détermination du nombre exact des covariants irréductibles du système cubo-biquadratique binaire}
\URow{22}{22}{On the Irreducible Covariants of the Quantic of the Seventh Order}{\emph{Comptes Rendus}, \textsc{lxxxvii}. (1878), pp. 505--509.}{140--143}{Sur les covariants irréductibles du quantic du septième ordre}
\URow{23}{23}{On the Binary Form of the Seventh Order}{\emph{Comptes Rendus}, \textsc{lxxxvii}. (1878), pp. 899--903.}{144--147}{Sur la forme binaire du septième ordre}
\ContentsFoot\clearpage
\Drop{list-3}{0}{Contents: 24--33}
\Banner{CONTENTS\quad / \quad 3}{Papers 24--33}
\THead
\URow{24}{24}{On an Application of the New Atomic Theory to the Graphical Representation of the Invariants and Covariants of Binary Quantics,---with Three Appendices}{\emph{American Journal of Mathematics} \textsc{i}. (1878), pp. 64--125.}{148--206}{}
\URow{25}{25}{Note on the Theorem Contained in Professor Lipschitz's Paper}{\emph{American Journal of Mathematics}, \textsc{i}. (1878), pp. 341--343.}{207--209}{}
\URow{26}{26}{A Synoptical Table of the Irreducible Invariants and Covariants to a Binary Quintic, with a Scholium on a Theorem in Conditional Hyperdeterminants}{\emph{American Journal of Mathematics}, \textsc{i}. (1878), pp. 370--378.}{210--217}{}
\URow{27}{27}{On the Mutual Actions of Derived Invariantive Forms}{\emph{Crelle's Journal}, \textsc{lxxxv}. (1878), pp. 89--114.}{218--240}{Sur les actions mutuelles des formes invariantives dérivées}
\URow{28}{28}{On a Rule for Abbreviating the Calculation of the Number of In- or Co-variants of a Given Order and Weight in the Coefficients of a Binary Quantic of a Given Degree}{\emph{Messenger of Mathematics}, \textsc{viii}. (1879), pp. 1--8.}{241--248}{}
\URow{29}{29}{Note on Continuants}{\emph{Messenger of Mathematics}, \textsc{viii}. (1879), pp. 187--189.}{249--251}{}
\URow{30}{30}{On an Arithmetical Property of a Certain Series of Integers}{\emph{Comptes Rendus}, \textsc{lxxxviii}. (1879), pp. 1297, 1298.}{252}{Sur une propriété arithmétique d'une certaine série de nombres entiers}
\URow{31}{31}{On the Mean Value of the Coefficients in the Expansion of a Skew or Symmetrical Determinant of Infinitely Large Order and on Doubly Skew Determinants}{\emph{Comptes Rendus}, \textsc{lxxxix}. (1879), pp. 24--26.}{253--255}{Sur la valeur moyenne des coefficients dans le développement d'un déterminant gauche ou symétrique d'un ordre infiniment grand et sur les déterminants doublement gauches}
\URow{32}{32}{Table of the Numbers of Invariantive Derivatives of Given Order and Degree Belonging to the Binary Form of the Tenth Order}{\emph{Comptes Rendus}, \textsc{lxxxix}. (1879), pp. 395, 396.}{256}{Table des nombres de dérivées invariantives d'ordre et de degré donnés, appartenant à la forme binaire du dixième ordre}
\URow{33}{33}{On the Mean Value of the Numerical Coefficients in a Skew Determinant of Infinitely Large Order}{\emph{Comptes Rendus}, \textsc{lxxxix}. (1879), pp. 497, 498.}{257}{Sur la valeur moyenne des coefficients numériques dans un déterminant gauche d'un ordre infiniment grand}
\ContentsFoot\clearpage
\Drop{list-4}{0}{Contents: 34--47}
\Banner{CONTENTS\quad / \quad 4}{Papers 34--47}
\THead
\URow{34}{34}{On the True Number of Fundamental Covariants of a System of Two Cubics}{\emph{Comptes Rendus}, \textsc{lxxxix}. (1879), pp. 828--832.}{258--261}{Sur le vrai nombre des covariants fondamentaux d'un système de deux cubiques}
\URow{35}{35}{Note on an Equation in Finite Differences}{\emph{Philosophical Magazine}, \textsc{viii}. (1879), pp. 120, 121.}{262, 263}{}
\URow{36}{36}{Note on Determinants and Duadic Disynthemes}{\emph{American Journal of Mathematics}, \textsc{ii}. (1879), pp. 89--96, 214--222.}{264--280}{}
\URow{37}{37}{On the Complete System of the “Grundformen” of the Binary Quantic of the Ninth Order}{\emph{American Journal of Mathematics}, \textsc{ii}. (1879), pp. 98, 99.}{281, 282}{}
\URow{38}{38}{Tables of the Generating Functions and Groundforms for the Binary Quantics of the First Ten Orders}{\emph{American Journal of Mathematics}, \textsc{ii}. (1879), pp. 223--251.}{283--311}{}
\URow{39}{39}{On Certain Ternary Cubic-Form Equations}{\emph{American Journal of Mathematics}, \textsc{ii}. (1879), pp. 280--285, 357--393; \textsc{iii}. (1880), pp. 58--88, 179--189.}{312--391}{}
\URow{40}{40}{Tables of the Generating Functions and Groundforms for Simultaneous Binary Quantics of the First Four Orders, Taken Two and Two Together}{\emph{American Journal of Mathematics}, \textsc{ii}. (1879), pp. 293--306, 324--329.}{392--410}{}
\URow{41}{41}{Note on a Property of Equations All of Whose Roots Are Real}{\emph{Crelle's Journal für die reine und angewandte Mathematik}, \textsc{lxxxvii}. (1879), pp. 217--219.}{411--413}{Note sur une propriété des équations dont toutes les racines sont réelles}
\URow{42}{42}{On the Theorem Connected with Newton's Rule for the Discovery of Imaginary Roots of Equations}{\emph{Messenger of Mathematics}, \textsc{ix}. (1880), pp. 71--84.}{414--425}{}
\URow{43}{43}{On the Exact Relation which Resultants and Discriminants Bear to the Product of Differences of Roots of Equations}{\emph{Messenger of Mathematics}, \textsc{ix}. (1880), pp. 164--166.}{426, 427}{}
\URow{44}{44}{On the Divisors of Cyclotomic Functions}{\emph{Comptes Rendus}, \textsc{xc}. (1880), pp. 287--289, 345--347.}{428--432}{Sur les diviseurs des fonctions cyclotomiques}
\URow{45}{45}{On the Law of Reciprocity in the Theory of Numbers}{\emph{Comptes Rendus}, \textsc{xc}. (1880), pp. 1053--1057, 1104--1106.}{433--437}{Sur la loi de réciprocité dans la théorie des nombres}
\URow{46}{46}{On the Equations for 3 and 4 Periods of the Roots of Unity}{\emph{Compte Rendu de la Association Française} (1880), \emph{Reims}, pp. 96--98.}{438, 439}{Sur les équations à 3 et à 4 périodes des racines de l'unité}
\URow{47}{47}{On a Point in the Theory of Vulgar Fractions}{\emph{American Journal of Mathematics}, \textsc{iii}. (1880), pp. 332--335, 388--389.}{440--445}{}
\ContentsFoot\clearpage
\Drop{list-5}{0}{Contents: 48--58}
\Banner{CONTENTS\quad / \quad 5}{Papers 48--58}
\THead
\URow{48}{48}{Instantaneous Proof of a Theorem of Lagrange on the Divisors of the Form \(Ax^2+By^2+Cz^2\), with a Postscript on the Divisors of the Functions which Multisect the Primitive Roots of Unity}{\emph{American Journal of Mathematics}, \textsc{iii}. (1880), pp. 390--392.}{446--448}{}
\URow{49}{49}{On the Interlacement of One Function Relative to Another}{\emph{Crelle's Journal für die reine und angewandte Mathematik}, \textsc{lxxxviii}. (1880), pp. 1--3.}{449, 450}{Sur l'entrelacement d'une fonction par rapport à une autre}
\URow{50}{50}{Instantaneous Proof by Fourier's Method That the Roots of the Secular Equation Are Real}{\emph{Crelle's Journal für die reine und angewandte Mathematik}, \textsc{lxxxviii}. (1880), pp. 4, 5.}{451, 452}{Preuve instantanée d'après la méthode de Fourier, de la réalité des racines de l'équation séculaire}
\URow{51}{51}{On a Symmetrical Determinant That Includes the Left-Hand Side of the Secular Equation as a Special Case}{\emph{Crelle's Journal für die reine und angewandte Mathematik}, \textsc{lxxxviii}. (1880), pp. 6--9.}{453--455}{Sur un déterminant symétrique qui comprend comme cas particulier la première partie de l'équation séculaire}
\URow{52}{52}{On Compound Determinants}{\emph{Crelle's Journal für die reine und angewandte Mathematik}, \textsc{lxxxviii}. (1880), pp. 49--67.}{456--473}{Sur les déterminants composés}
\URow{53}{53}{On the Triangles In- and Ex-scribable to a General Cubic Curve}{\emph{Johns Hopkins University Circulars}, \textsc{i}. (1880), p. 49.}{474}{}
\URow{54}{54}{On the Resultant of Two Congruences}{\emph{Johns Hopkins University Circulars}, \textsc{i}. (1881), p. 131.}{475}{}
\URow{55}{55}{On the Prerogative of a Ternary Denominational System of Coinage}{\emph{Johns Hopkins University Circulars}, \textsc{i}. (1881), p. 132.}{476}{}
\URow{56}{56}{On the Multisection of the Roots of Unity}{\emph{Johns Hopkins University Circulars}, \textsc{i}. (1881), pp. 150, 151.}{477, 478}{}
\URow{57}{57}{On the Divisors of the Functions of the Periods of the Primitive Roots of Unity}{\emph{Comptes Rendus}, \textsc{xcii}. (1881), pp. 1084--1086.}{479, 480}{Sur les diviseurs des fonctions des périodes des racines primitives de l'unité}
\URow{58}{58}{On the Irreducible Covariants of the Binary Quantic of the Eighth Order}{\emph{Comptes Rendus}, \textsc{xciii}. (1881), pp. 192--196, 365--369.}{481--488}{Sur les covariants irréductibles du quantic binaire du huitième ordre}
\ContentsFoot\clearpage
\Drop{list-6}{0}{Contents: 59--72}
\Banner{CONTENTS\quad / \quad 6}{Papers 59--72}
\THead
\URow{59}{59}{Tables of the Generating Functions and Groundforms of the Binary Duodecimic, with Some General Remarks, and Tables of the Irreducible Syzygies of Certain Quantics}{\emph{American Journal of Mathematics}, \textsc{iv}. (1881), pp. 41--61.}{489--508}{}
\URow{60}{60}{A Demonstration of the Impossibility of the Binary Octavic Possessing any Groundform of Deg-Order 10.4}{\emph{American Journal of Mathematics}, \textsc{iv}. (1881), pp. 62--84.}{509--529}{}
\URow{61}{61}{On Tchebycheff's Theory of the Totality of the Prime Numbers Comprised Within Given Limits}{\emph{American Journal of Mathematics}, \textsc{iv}. (1881), pp. 230--247.}{530--545}{}
\URow{62}{62}{On the Solution of a Certain Class of Difference or Differential Equations}{\emph{American Journal of Mathematics}, \textsc{iv}. (1881), pp. 260--265.}{546--550}{}
\URow{63}{63}{Note on the Theory of Simultaneous Linear Differential or Difference Equations with Constant Coefficients}{\emph{American Journal of Mathematics}, \textsc{iv}. (1881), pp. 321--326.}{551--556}{}
\URow{64}{64}{Note on Mechanical Involution}{\emph{American Journal of Mathematics}, \textsc{iv}. (1881), pp. 336--340.}{557--561}{}
\URow{65}{65}{On the Powers and Roots of Linear Substitutions}{\emph{Comptes Rendus}, \textsc{xciv}. (1882), pp. 55--59.}{562--564}{Sur les puissances et les racines de substitutions linéaires}
\URow{66}{66}{On the Roots of Unitary Matrices}{\emph{Comptes Rendus}, \textsc{xciv}. (1882), pp. 396--399.}{565--567}{Sur les racines des matrices unitaires}
\URow{67}{67}{On Subinvariants, that is, Semi-Invariants to Binary Quantics of an Unlimited Order}{\emph{American Journal of Mathematics}, \textsc{v}. (1882), pp. 79--136.}{568--622}{}
\URow{68}{68}{Tables of Generating Functions, Reduced and Representative, for Certain Ternary Systems of Binary Forms}{\emph{American Journal of Mathematics}, \textsc{v}. (1882), pp. 241--250.}{623--632}{}
\URow{69}{69}{On a Certain Integrable Class of Differential and Finite Difference Equations}{\emph{Johns Hopkins University Circulars}, \textsc{i}. (1882), p. 178.}{633}{}
\URow{70}{70}{On a Question in Partitions}{\emph{Johns Hopkins University Circulars}, \textsc{i}. (1882), p. 179.}{634}{}
\URow{71}{71}{On a Geometrical Proof of a Theorem in Numbers}{\emph{Johns Hopkins University Circulars}, \textsc{i}. (1882), pp. 179, 180.}{635--639}{}
\URow{72}{72}{On the Geometrical Forms Called Trees}{\emph{Johns Hopkins University Circulars}, \textsc{i}. (1882), pp. 202, 203.}{640, 641}{}
\ContentsFoot\clearpage
\Drop{list-7}{0}{Contents: 73--89}
\Banner{CONTENTS\quad / \quad 7}{Papers 73--89}
\THead
\URow{73}{73}{On the 8-Square Imaginaries}{\emph{Johns Hopkins University Circulars}, \textsc{i}. (1882), p. 203.}{642, 643}{}
\URow{74}{74}{On a Geometrical Treatment of a Theorem in Numbers}{\emph{Johns Hopkins University Circulars}, \textsc{i}. (1882), p. 209.}{644}{}
\URow{75}{75}{On the Properties of a Split Matrix}{\emph{Johns Hopkins University Circulars}, \textsc{i}. (1882), pp. 210, 211.}{645, 646}{}
\URow{76}{76}{A Word on Nonions}{\emph{Johns Hopkins University Circulars}, \textsc{i}. (1882), pp. 241, 242; \textsc{ii}. (1883), p. 46.}{647--650}{}
\URow{77}{77}{On Mechanical Involution}{\emph{Johns Hopkins University Circulars}, \textsc{i}. (1882), pp. 242, 243.}{651, 652}{}
\URow{78}{78}{On Crocchi's Theorem}{\emph{Johns Hopkins University Circulars}, \textsc{ii}. (1883), p. 2.}{653--655}{}
\URow{79}{79}{On Certain Successions of Integers that Cannot be Indefinitely Continued}{\emph{Johns Hopkins University Circulars}, \textsc{ii}. (1883), pp. 2, 3.}{656, 657}{}
\URow{80}{80}{On the Fundamental Theorem in the New Method of Partitions}{\emph{Johns Hopkins University Circulars}, \textsc{ii}. (1883), p. 22.}{658--660}{}
\URow{81}{81}{Note on the Paper of Mr Durfee's}{\emph{Johns Hopkins University Circulars}, \textsc{ii}. (1883), pp. 23, 24; 42, 43.}{661--663}{}
\URow{82}{82}{On Dr F. Franklin's Proof of Euler's Theorem Concerning the Form of the Infinite Product \((1 - x)(1 - x^2)(1 - x^3) \ldots\)}{\emph{Johns Hopkins University Circulars}, \textsc{ii}. (1883), p. 42.}{664--666}{}
\URow{83}{83}{On the Use of Cross-Gratings to Obtain Certain Developments Connected with the Theory of Elliptic Functions}{\emph{Johns Hopkins University Circulars}, \textsc{ii}. (1883), pp. 43, 44.}{667--671}{}
\URow{84}{84}{On the Number of Fractions in Their Lowest Terms whose Numerators and Denominators are Limited not to Exceed a Certain Number}{\emph{Johns Hopkins University Circulars}, \textsc{ii}. (1883), pp. 44, 45.}{672--676}{}
\URow{85}{85}{Proof of a Well-Known Development of a Continued Product in a Series}{\emph{Johns Hopkins University Circulars}, \textsc{ii}. (1883), p. 46.}{677--679}{}
\URow{86}{86}{On a New Theorem in Partitions}{\emph{Johns Hopkins University Circulars}, \textsc{ii}. (1883), p. 70.}{680--682}{}
\URow{87}{87}{Note on the Graphical Method in Partitions}{\emph{Johns Hopkins University Circulars}, \textsc{ii}. (1883), pp. 70, 71.}{683, 684}{}
\URow{88}{88}{An Instantaneous Graphical Proof of Euler's Theorem on the Partitions of Pentagonal and Non-Pentagonal Numbers}{\emph{Johns Hopkins University Circulars}, \textsc{ii}. (1883), p. 71.}{685, 686}{}
\URow{89}{89}{On Farey Series}{\emph{Johns Hopkins University Circulars}, \textsc{ii}. (1883), p. 143.}{687, 688}{}
\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\EnterLanguage{en}{fr}{English}{French original}
\BookmarkAt{en-1}{0}{The papers in English}
% The Collected Mathematical Papers of James Joseph Sylvester, Volume III (Cambridge, 1909). The papers in English; those that he wrote in French stand here in an AI translation.
% AI transcription from the page photographs: read by Claude Opus 5.6 at effort low and, independently, by Claude Sonnet 5.6 at effort low; every difference decided on
% the photographs; the misprints checked by Claude Opus 5.6 at effort high; assembled and checked by Claude Opus 5.6 at effort max, 28 December 2026. CC0 1.0.
% The French papers: AI translation by OpenAI GPT-6.2 Sol at reasoning effort max, 28 December 2026, read beside the original by Claude Opus 5.6 at effort medium.
% The formulas are carried over from the original by program.
\selectlanguage{english}\frenchspacing

\UnitStart{1}{PAPER 1}{1. On the Rotation of a Rigid Body}
\NFolio{S3}{1}\PaperTitle{On the Rotation of a Rigid Body}
\SourceLine{Three letters to \emph{Nature}, Vol. \textsc{i}. (1870), pp. 482, 532, 582.}
\Head{\emph{The Motion of a Free rotating Body.}}
I \textsc{shall} feel obliged if, through the medium of your widely-circulated journal, you will allow me to point out an extraordinary mistake into which M. Radau has fallen, in a memoir inserted in the \emph{Annales Scientifiques de l'École Normale Supérieure}, tom. \textsc{vi}. 1869, in which he criticises certain of my conclusions about the representation of the motion of a free rotating body contained in a paper published by me in the \emph{Philosophical Transactions} for 1866. In his preamble, M. Radau says, speaking of the theory of rotation in connection with the names of Poinsot, Rueb, Jacobi, and Richelot:---“Tout récemment M. Sylvester a essayé d'appliquer au même sujet des considérations nouvelles qui l'ont conduite\Sic{1} à des résultats intéressants, à côté d'autres dont l'exactitude peut être contestée.”

Later on in his memoir M. Radau points out, and accompanies with very biting (albeit toothless) criticism, the nature of his objection, which is, in short, that I suppose Poinsot's ellipsoid, under the influence of an original impulse, to roll without slipping by virtue of its friction against the plane with which it is in contact. My answer is, that of course I do. And why not? when I suppose the plane “indefinitely rough” (see p. 761 of \emph{Philosophical Transactions}, 1866), and have actually determined the friction and pressure at each point of the motion, so that by solving a maximum and minimum problem of one variable, the extreme value of the ratio of one of these forces to the other, or if we please to say so, the limiting angle of friction, or, in other words, the necessary degree of roughness of the plane, may be analytically determined for every given case. M. Radau falls into the school-boy blunder of making the \emph{ratio between the friction and pressure constant throughout the motion}, confounding the actual friction with its limiting maximum value! It is, indeed, surprising that such a perversion \NFolio{S3}{2}of the facts of the case should have found insertion in a serious journal, such as that published by the École Normale Supérieure, and I might fairly have expected from M. Radau the courtesy habitual with his adopted countrymen, of applying to me for information on anything in my paper which might have appeared to him obscure or erroneous, before rushing into print with such a \emph{mare's nest.}

But out of evil cometh good. M. Radau says:---“Mais M. Sylvester va plus loin; il pense que le problème pourrait se résoudre par l'observation directe du mouvement d'un ellipsoide matériel tournant sur un plan fixe en même temps qu'il tournerait autour de son centre également fixe. On ne se figure pas facilement par quel artifice on fixerait le centre d'un ellipsoide matériel.”

In a future number of your esteemed journal (as time at present fails me) I propose to show how, by the simplest contrivance in the world, a downright material top of ellipsoidal form may be actually made to roll, with its centre fixed, on a fixed plane and so exhibit to the eye the surprising spectacle of a motion precisely identical \emph{in time}, as well as in its successive displacements of \emph{position}, with that of a body, turning round a fixed centre, but otherwise absolutely unconstrained.

This mode of representation, which flashed upon my mind almost instantaneously when my eye first lighted upon M. Radau's objections, is the compensating good to the evil of being made the victim (to the temporary disturbance of my beloved tranquillity) of so hasty and futile a criticism as has been allowed insertion in the “Scientific Annals” of so great an institution as the École Normale of Paris.

The \emph{bureau de rédaction} must surely have been nodding when they allowed such observations, so easily refuted by turning to the original memoir, to pass unchallenged. It was only within the last few days that I received M. Radau's paper.

\Head{\emph{Rotation of a Rigid Body.}}
My previous communication about the rotating ellipsoid to this journal, has attracted the attention of M. Radau. “One touch of \emph{Nature} makes the whole world kin.” In a note addressed to me full of true dignity, this gentleman has made much more than sufficient reparation for his previous trifling act of inadvertence, and states that to his great regret he had misunderstood my meaning, in the passage of my memoir in question, and that “sa critique n'est pas fondée.” I, on my part, deeply lament the unnecessary tone of acerbity in which my reference to this criticism was couched, and wish I could recall every ungracious expression which it contains. “When I spoke that, I was ill-tempered too.”

\NFolio{S3}{3}I will pass over this, to me, painful topic, to say two or three words on the mode in which the rotating ellipsoid may be supposed to roll or \emph{wobble} on a rough plane, with its centre fixed. My solution may remind the reader of Columbus' mode of supporting an egg on its point---or, rather, of a fairer mode which Columbus might have employed, and which would not have necessitated the breaking of the shell, namely, by resting the blade of a knife or rough plate on the upper end of his egg.

So, to make an ellipsoidal or spheroidal top roll, with its centre fixed---say, upon a rough horizontal plane---imagine a second horizontal plane in contact with the upper portion of its surface; then the line joining the two points of contact will pass through the centre of the top. We may conceive a slight perforation in either or each plane at its initial point of contact with the top, and a screw wire introduced through this, and inserted into a female screw in the body to be set rolling (a mode of spinning which Sir C. Wheatstone recommends as the most elegant in any case, and in this case evidently the most eligible). On withdrawing the wire with a jerk, the top may be set in motion about its centre, in such a direction as to remain in contact with the two planes, and if these be sufficiently rough the motion will eventually be reduced to one of pure rolling between them, the axis (that is, the line joining the two points of contact), continually shifting, but the centre remaining absolutely stationary: for, vertical motion this point cannot have, so long as the top continues to touch both planes, and any slight horizontal motion (if it should chance to take on such at the outset) would be checked and ultimately destroyed by the friction, which would also keep the two points of contact stationary (like the single point of contact of a wheel rolling on a rail), in each successive atom of time. Thus the motion upon the lower plane would in the end be precisely the same as if the upper plane were withdrawn, and the centre of the top kept fixed by some mechanical adjustment. If the spin were not sufficiently vigorous, after a time the rolling top might quit the upper plane, and of course sooner or later by the diminution of the \emph{vis-viva} due to adhesion, resistance of the air, imperfection or deformation of the surfaces, and other disturbing causes, this would take place, but abstracting from these circumstances the principal axes of the spheroidal or ellipsoidal top would move precisely in place and time like the “axes of spontaneous rotation” of any free body of which the top was the “Kinematic Exponent.”

I do not pretend to offer an opinion what materials for the planes and rolling body (ground glass and ebony or roughened ebonite have been suggested to me) it would be best to employ, or whether the “wobbling top” could easily be made to exhibit its evolutions. It is enough for a non-effective, unpractical man (as unfortunately I must confess to being) to have shown that there is no intrinsic impossibility in the execution of the conception.

\NFolio{S3}{4}With regard to the friction and pressure: if \(W\) be the weight of the body, \(F\) and \(P\) the friction and pressure in the case of a single plane (the values of which are set out in my memoir, pp. 764--766, \emph{Philosophical Transactions}, 1866), it may easily be proved that eventually the friction at each point of contact will be \(\frac{F}{2}\), the pressure upwards at the lower point \(\frac{P+W}{2}\), and downwards at the upper one \(\frac{P-W}{2}\), so that if \(P\) should become equal to \(W\) the top would quit the upper plane and the experiment come to an end. At p. 766 of my memoir the factor \(\surd M\Lambda\) has accidently\Sic{2} dropped out of the expression for \(P\) which I mention here, in case any one should feel inclined to consult the memoir in consequence of this note. Mr Ferrers has taken up my investigations, and given more compendious expressions than mine for \(F\) and \(P\); with the aid of these it would probably be not difficult to determine the maximum value of \(\frac{F}{P}\) so as to assign the necessary degree of roughness of the confining planes, and also to ascertain under what circumstances \(P-W\) would become zero, but I do not feel sufficient interest in the question, nor have I the courage to undertake these calculations with the complicated forms of \(P\) and \(F\) contained in my memoir. Mr Ferrers' results are contained in a memoir ordered to be printed in the \emph{Philosophical Transactions}, and will shortly appear.

In my memoir will be found an exact kinematical method of reckoning the time of rotation by Poinsot's ellipsoid when the lower surface is made to roll on one fixed plane at the same time that its upper surface is sharpened off in a particular way (therein described) so as to roll upon a parallel plane which turns round a fixed axis; this upper plane is compelled to turn by the friction, and acts the part of a moveable dial in marking the time of the free body imaginarily associated with the ellipsoid. I have also shown there that the motion of any free body about a fixed centre may be regarded as compounded of a uniform motion of rotation and the motion of a disc, or, if one pleases, a pair of mutually bisecting cross-wires left to turn freely about their centre. But I fear that \emph{Nature}, used to a more succulent diet, has had as much as it can bear upon so dry a topic, and, although having more to say, deem it wiser to bring these remarks to an end.

\Head{\emph{An after-dinner experiment.}}
Suppose in the experiment of an ellipsoid or spheroid, referred to in my last letter, rolling between two parallel horizontal planes, we were to scratch on the rolling body the two equal similar and opposite closed curves (the \emph{polhods} so-called), traced upon it by the successive axes of instantaneous rotation; and suppose, further, that we were to cut away the two extreme \NFolio{S3}{5}segments marked off by those tracings, retaining only the barrel or middle portion, and were then to make this barrel roll under the action of friction upon its bounding curved edges between the two fixed planes as before, or more generally, imagine a body of any form whatever bounded by and rolling under the action of friction upon these two edges between two parallel fixed planes; it is easy to see that, provided the centre of gravity and direction of the principal axis be not displaced, the law of the motion will depend only on the relative values of the principal moments of inertia of the body so rolling, in comparison with the relative values of the axes of the ellipsoid or spheroid to which the \emph{polhods} or rolling edges appertain; and consequently, that, when a certain condition is satisfied between these two sets of ratios, the motion will be similar in all respects to that of a free body about its centre of gravity.

That condition (as shown in my memoir in the \emph{Philosophical Transactions}) is, that the nine-membered determinant formed by the principal moments of inertia of the rolling body, the inverse squares and the inverse fourth powers of the axes of the ellipsoid or spheroid shall be equal to zero---a condition manifestly satisfied in the case of the spheroid, provided that two out of the three principal moments of inertia of the rolling solid are equal to one another.

My friend Mr Froude, the well-known hydraulic engineer, with his wonted sagacity, lately drew my attention to the familiar experiment of making a wine-glass spin round and round on a table or table-cloth upon its base in a circle without slipping, believing that this phenomenon must have some connection with the motion referred to in my preceding letter to \emph{Nature}: an intuitive anticipation perfectly well-founded on fact; for we need only to prevent the initial tendency of the centre of gravity to rise by pressing with a second fixed plane (say a rough plate or book-cover) on the top of the wine-glass, and we shall have an excellent representation of the free motion about their centre of gravity of that class of solids which have, so to say, a natural momental axis, that is (in the language of the schools) two of their principal moments of inertia equal. For greater brevity let me call solids of this class uniaxal solids. I suppose that the centre of gravity of the glass is midway between the top and bottom, and that the periphery of the base and of the rims are circles of equal radius. These circles will then correspond to \emph{polhods} of a spheroid, conditioned by the angular magnitude and dip of the spinning glass; to determine from which two elements the ratio of the axes of the originally supposed but now superseded representative spheroid is a simple problem in conic sections; this being ascertained, the proportional values of the moments of inertia of the represented solid may be immediately inferred. The wine-glass \NFolio{S3}{6}itself belonging to the class of uniaxal bodies, the condition that ought to connect its moments of inertia with the axis of the representative spheroid (in order that the motion may proceed \emph{pari passu} with that of a free body) is necessarily satisfied.

The conclusion which I draw from what precedes is briefly this---that a wine-glass equally wide at top and bottom, and with its centre of gravity midway down, spinning round upon its base and rim in an inclined position between two rough but level fixed horizontal surfaces, yields, so long as its \emph{vis-viva} remains sensibly unaffected by disturbing causes, a perfect representation, both in space and time, of the motion of a free uniaxal solid, as for example, a prolate or oblate spheroid, or a square or equilateral prism or pyramid about its centre of gravity, and conversely that every possible free motion about its centre of gravity of every such solid admits of being so represented.

To revert for an instant to the general question of the representative rolling ellipsoid, I think it must be admitted that the addition of the time element to the theory and the substitution of a second fixed plane in lieu of a fixed centre, considerably enhance the value and give an unexpected roundness and completeness to Poinsot's image of the free motion of rotation of a rigid body, of which so much and not altogether undeservedly has been made. From an idea or shadow Poinsot's representation has now become a corporeal fact and reality, as if, so to say, Ixion's cloud, in a moment of fruition, had substantified into a living Juno. I heard the late Professor Donkin, of revered and ever-to-be-cherished memory, state that when as a referee of the Royal Society he first took in hand my paper on rotation, he did so with a conviction that all had already been said that could be said on the subject, and that it was a closed question; but that when he laid down the memoir he saw reason to change his opinion. I owe my thanks to M. Radau and the editors of the Annals of the École Normale Supérieure for having been at the pains to disentomb the little-known conclusions therein contained from their honourable place of sepulture in the \emph{Philosophical Transactions.}

\UnitStart{2}{PAPER 2}{2. On Recent Discoveries in Mechanical Conversion of Motion}
\NFolio{S3}{7}\PaperTitle{On Recent Discoveries in Mechanical Conversion of Motion}
\SourceLine{\emph{Proceedings of the Royal Institution of Great Britain}, \textsc{vii}. (1873--75), pp. 179--198. Also \emph{La Revue Scientifique}, 1874--75, pp. 490--498, and \emph{Van Nostrand's Engineering Magazine} (New York) \textsc{xii}. (1875), pp. 313--321.}
\textsc{The} speaker stated that the subject he proposed to bring under the notice of the meeting related mainly to the discovery of a perfect parallel motion,---that is to say, of a mode of producing motion in a straight line by a system of pure link-work without the aid of grooves or wheel-work, or any other means of constraint than that due to fixed centres, and joints for attaching or connecting rigid bars. This important discovery was made by M. Peaucellier, an officer of Engineers in the French army\Fn{Now Colonel Peaucellier, and in command of the fortress of Toul; at the time of his discovery lieutenant and officier d'ordonnance on the staff of the “illustrious Marshal Niel.”}---and first published by him, in the form of a question, in the \emph{Annales de Mathématique} in the year 1864, and subsequently formed the subject of two communications to the \emph{Société Philomathique} of Paris by Captain Manheim\Sic{3}, but seems not to have received the attention it deserved from that learned body, and may be said to have passed into oblivion; so much so, that when rediscovered by a young student of the University of St Petersburg, of the name of Lipkin, several years subsequently, the discovery was attributed to Lipkin instead of to Peaucellier even in works published in the French language, and so recently as 1873 by M. Colignan\Sic{4}, in his \emph{Traité de Cinématique.} The eminent Professor Tchebicheff had long occupied himself with the question, but with less than his usual success in overcoming difficulties insuperable to the rest of the world. Lipkin was a student in his class, and may thus have had his attention turned to the question; at all events, Professor Tchebicheff's warm interest in the subject was displayed by his bringing Lipkin's name before the Russian Government, and securing for him a substantial reward for his \NFolio{S3}{8}supposed original discovery. Before Peaucellier's time all so-called parallel motions were imperfect, and gave merely approximate rectilinear motion\Fn{The late lamented Professor Rankine, in his treatise on Millwork, and elsewhere, mentions a so-called “exact parallel motion,” the invention of which he dubiously assigns to Mr Scott Russell. In its \emph{exact} form this is no parallel motion at all, for it works by means of a slide, and in its modified form it ceases to be \emph{exact}, the motion produced being no longer truly rectilinear. \NPar Mr Kaulbach, a mechanical draughtsman, resident in London, has shown the speaker a sketch of a very ingenious \emph{quasi}-parallel motion, which he took the first steps to patent a year or two ago, but has not thought it worth his while to proceed with further. Its principle depends upon finding a curve made to rotate about a fixed point, and enjoying the property that the tangent to each point of it, as that point passes a given vertical line, shall take up a horizontal position. A piston-rod is guided in the direction of such vertical line, and the beam, which always presses on a friction wheel attached to the rod, is so shaped in its outward contour as to satisfy the above condition; the consequence is that the reaction on the piston-rod can only take effect vertically, that is, in the direction of its motion, and no lateral pressure is produced. \NPar Peaucellier's invention effects the perfect conversion of circular into linear motion. An easy practical deduction from this is the conversion of spherical into plane motion, by aid of universal joints and other familiar modes of effecting free motion in space, of a shaft about a fixed point or round another shaft. The announcement of these facts has occasioned many persons unacquainted with the technical language of mechanism to suppose that the discovery of Peaucellier is connected with the quadrature of the circle or cubature of the sphere, and led to the idea that the speaker was in possession of some secret for flattening spheres and turning circles into right lines. Such a misconception was one (as indeed the wide extent of its prevalence demonstrates) quite likely to occur even to intelligent persons untrained in mathematical science. Technical names are a frequent occasion of traps to the uninitiated. A lady present at one of Mr Norman Lockyer's course of lectures on Spectral Analysis, near the close of it was overheard inquiring with some anxiety as to “when the spectres might be expected to make their appearance.” Names are of course all-important to the progress of thought, and the invention of a really good name, of which the want, not previously perceived, is recognized, when supplied, as having ought to be felt, is entitled to rank on a level in importance with the discovery of a new scientific theory. Imagine \emph{plane}, \emph{straight}, \emph{circle}, and you are potentially a geometer. Think the meaning of the one word \emph{Syzygy}, and the logic of algebra has become part of your being. But, on the other hand, there are cases where over-naming does harm. The speaker has no doubt that if reading music on the piano with the fingers were taught without the intervention of learning the names of the notes, twice the velocity of execution (and quick reading is here the \emph{sine-quâ-non} for the existence of every other kind of excellence) might be acquired in half the time required under the present system. The names of the notes of course would have to be learned at a later stage as a medium for discourse; but they should not be used as a vehicle for obtaining command of digitation, as such use amounts to throwing upon the brain the labour of going through two steps when one would suffice, and the passage of a direct nervous current from the eye to the touch in the act of reading, even at an advanced stage, becomes by force of habit interrupted and diverted into a broken channel. The new method for learning to read on the pianoforte here suggested may be distinguished as the abnominal or undenominational or tactile method. The writer is prepared to show in detail how it can be carried out in practice.}; in substance they will be without exception found to be merely modifications of Watt's original construction, and to depend on the motion of a point in, or rigidly connected with, a bar joining the extremities of two other bars rotating round fixed centres, which may be described briefly as three-bar motion. Peaucellier's exact parallel motion depends on a link-work of seven \NFolio{S3}{9}bars moving like Watt's, and the other imperfect parallel motions of the same class, round two fixed centres\Fn{The perfect parallel motion of Peaucellier looks so simple and moves so easily that people who see it at work almost universally express astonishment that it waited so long to be discovered. The idea of the facility of the result by a natural mental illusion gets transferred to the process of conception, as if a healthy babe were to be accepted as proof of an easy act of parturition. No impression can be more erroneous. The speaker, on the contrary, the more he reflects upon the problem that was to be solved, and the nature of the solution (essentially a process of transformation operating on polar co-ordinates), wonders the more that it was ever found out, and can see no reason why it should have been discovered for a hundred years to come. Viewed \emph{à priori} there was nothing to lead up to it. It bears not the remotest analogy (except in the fact of a double centring) to Watt's parallel motion or any of its progeny. In the three-bar motion the two fixed points are so to say one as good as the other, there is no distinction to be drawn between them; whereas the two fixed centres (hereafter designated as the fulcrum and pivot) in Peaucellier's seven-bar arrangement are absolutely dissimilar in position and function. Peaucellier's apparatus naturally resolves itself into a cell and a spare link; no such decomposition presents itself in the three-bar motion. Again, looking at the matter \emph{à posteriori}, it occurs to many well-grounded mathematicians to suppose that, as the most general motion of a link-work of seven or any number of bars for each possible mode of conjunction and centring must be capable of being expressed by a general algebraical equation, the particular combination for rectilinear motion, when such motion is possible, ought to be contained therein and inferrible therefrom by studying under what conditions the characteristic of the general equation can degenerate into a power of a linear function or, as might perhaps happen (and would be sufficient if it did), into such power multiplied by a function incapable of changing its sign. But the answer to this is that \emph{practically} there could be little or no hope of ever obtaining the general equation. In one-bar motion the general curve (that is, a circle) is of the 2nd order; in three-bar motion, as is well known, of the 6th order; very likely, therefore, in five-bar motion it would be of the 24th order at least; and in seven-bar motion, of the 120th order at least. The equation or system of equations of the 120th order, supposed to be applicable to seven-bar motion, one could hardly dream of obtaining, or of being able to manipulate if obtained. Written out at full length in a handwriting of moderate size, the area of a very large room might be insufficient to contain the whole of its terms, which would consist of 7381 groups, and might be tens or hundreds of thousands in number. No; it must either have been fallen upon in a chance or experimental way, and subsequently verified theoretically, or else hit off in some sudden glow of insight akin to but of a much intenser degree of illumination than that under which Professor Stokes was able to see that the hydrodynamical theorem of Lagrange before him, proved imperfectly by its author and others, and correctly but with great difficulty by Cauchy, was an immediate inference from the pretty nearly self-obvious fact of the complete time-derivatives of the three quantities to be proved \emph{if ever then always zero}, being by virtue of the well-known general hydrodynamical equations, syzygetic functions of these quantities themselves. Dr Tchebicheff has informed the writer that he has succeeded in proving the non-existence of a five-bar link-work capable of producing a perfect parallel motion; he is probably therefore in possession of the actual numerical order of the general equation or system of equations applicable to this case. It is not proved, and may not be true, that Peaucellier's is the only seven-bar link-work that will solve the problem of a perfect parallel motion. Who shall say whether there may not exist some other combination of seven bars in which the same or an analogous zig-zag symmetry to that which exists in the three-bar arrangement may reappear! This is a point which should not be allowed to remain subject to doubt.}.

To understand the principle of Peaucellier's link-work, it is convenient to consider previously certain properties of a linkage\Fn{A link-work consists of an odd number of bars, a linkage of an even number. A linkage may be converted into a link-work \emph{additively} by fixing one point of it as a fulcrum and attaching a second point disconnected from the first by a new link to another fulcrum, or \emph{ablatively} by fixing two ends of a link, which may then be removed. When one point only of a linkage is fixed, any other point may be made to describe an arbitrary curve, but then the path of every other point becomes prescribed. In order for a combination of links to fulfil this so to say fatalistic condition, and to entitle it to the name of a linkage in the speaker's sense, which when greater precision is required may be distinguished as a \emph{perfect} linkage, equivalent to the French \emph{système de tiges à liaison complète}, a numerical relation must be satisfied between the number of links and the number of joints, namely, three times the number of links must be four greater than twice the number of joints. In applying this rule it must be understood that, if three links are jointed together, the junction counts for two joints; if four are jointed together, for three joints; and so on. A compass or a pair of scissors is the simplest kind of linkage; a set of lazy-tongs is another; a Peaucellier cell, subsequently described in the text, a third. If no three joints lie on the same link, the above numerical relation between joints and links may be stated in another form, namely, twice the number of joints is four greater than the number of links. But in applying the rule in this form all joints count alike as units, and for a simple compass the ends must be reckoned as joints.} (to coin a new and useful \NFolio{S3}{10}word of general application), consisting of an arrangement of six links, obtained in the following manner:---first conceive a rhomb or diamond formed by four equal links joined to one another; and now suppose a pair of equal links to be joined on to two opposite angles of such figure and to each other. All six links are supposed to lie (and to be constrained by the nature of their attachments to remain) in the same plane. The point of junction of the last-named pair of links (which it will be found convenient to call the fulcrum), according as they are greater or smaller than the sides of the diamond, will lie outside or inside the diamond. The linkage consisting of the six links may be termed a positive \emph{cell} in the one case and a negative \emph{cell} in the other\Fn{Mr Penrose, the eminent architect and surveyor to St Paul's Cathedral, the scientific expositor and elucidator in succession to Mr Pennethorne of the surprising law of curvilinearity in the temples of the Greeks, has put up a house-pump worked by a negative Peaucellier cell, to the great wonderment of the plumber employed, who could hardly believe his senses when he saw the sling attached to the piston-rod moving in a true vertical line, instead of wobbling as usual from side to side. There seems to be no reason why the perfect parallel motion should not be employed with equal advantage in the construction of ordinary water-closets. The author has been admitted to see the geometrical pump at work in Mr Penrose's kitchen at Wimbledon. A sister pump of the ordinary construction stands beside it. The former, although quite as compact as its neighbour, throws up a considerably larger head of water with the same sweep of the handle. Its elegance, and the frictionless ease with which it can be worked (beauty as usual the stamp and seal of perfection) have made it the pet of the household. Some circular steps outside St Paul's Cathedral very lately requiring repair, Mr Penrose employed a circulo-circularly-adjusted Peaucellier cell to cut out templets in zinc for the purpose. The radius of the steps is about 40 feet, but to the great comfort and delectation of his clerk of the works, they were able to operate with a radius of not more than 6 or 7 feet in length. General Sir H. James, R.E., lately gave a lecture on the subject at Southampton, and informs the writer that this has been the means of inducing a gentleman of fortune residing there, well known in the yachting world, to fit up a marine engine with a Peaucellier parallel motion to use on board a steam yacht. \NPar A very good idea of the form and operation of a negative cell may be gained by putting together the fore-fingers and ring-fingers of the two hands, and placing one middle finger a little over the other so as to keep all six fingers in the same plane. The first Peaucellier cell constructed in this country was a positive one, made by the speaker's friend, the eminent musician and inventor of the laryngoscope, Mr Manuel Garcia, Ph.D., who happened to visit him shortly after his memorable interview with Dr Tchebicheff, in which that great mathematician announced in answer to his inquiries after the progress of the disproof of the impossibility of the exact conversion of circular into rectilinear motion, which had so long occupied the attention of his illustrious guest, that it, the thing itself, not the proof of its impossibility, had been actually effected in France, and subsequently in Russia, by a freshman student in his own class. He showed Mr Garcia the drawing of the cell and mounting left by Tchebicheff, and the next day was gratified by receiving from him a model constructed with a few pieces of wood, fastened together with nails as pivots, which, rough as it was, worked perfectly, and drew forth the most lively expressions of admiration from some of the most distinguished members of the Philosophical Club of the Royal Society (not mathematicians, but naturalists, geologists, chemists, and physicists), when it was brought in with the dessert, to be seen by them after dinner, as is the laudable custom among the members of that eminent body in making known to each other the latest scientific novelties. Presently after the speaker exhibited the same model in the hall of the Athenæum Club to his brilliant friend Sir William Thomson, of Glasgow, who nursed it as if it had been his own child, and when a motion was made to relieve him of it, replied, “No! I have not had nearly enough of it---it is the most beautiful thing I have ever seen in my life.” This rude but invaluable model ought to be preserved in some physical laboratory as a historical relic. It served as an instrument by which the speaker in every case where it was seen gained immediate converts to the belief of the importance of Peaucellier's great discovery, whereas a mere geometrical diagram would have been as little regarded as a figure of the celebrated asses' bridge in Euclid at last, so great is the difference of the impression produced on the practical English mind by the \emph{esse} and the \emph{posse}---being told how a thing ought to act, and seeing it actually going. Considering the extraordinary conversions worked with Mr Garcia's model, it would not be unsuitable to write in letters of gold on the board attached to it which gives support to the two frail centres, the famous motto of Constantine---“In hoc signo vinces.” \NPar \emph{Apropos} of the mistaken impressions of great men. Did not Newton live and die in the belief of the incurability of chromatic dispersion; Cayley affirm the infinitude of the number of the asyzygetic invariants of binary quantics beyond the sixth order, thereby arresting for many years the progress of the triumphal car which he had played a principal part in setting in motion; Pontecoulant the possibility of the existence of a rotating fluid ellipsoid of equilibrium for other than forms of revolution? \NPar And as regards the speaker himself, twenty years ago he emitted in the \emph{Philosophical Magazine} a conjectural criterion for distinguishing \emph{à priori}, geometrical propositions capable only of indirect demonstration from those susceptible of direct, when, lo and behold! but a few days ago came over a seemingly incontrovertible refutation of his supposed law, addressed to the Vice-Chancellor of our University of Cambridge (as a sort of Patriarch of the West, and recognized Official Defender of the Faith (as it is in Euclid) for the British isles), by Miss Chart, of Oakland, California, U.S., which it is to be hoped will speedily appear in the same journal where the erroneous hypothetical dogma first saw the light. His sin, after so long a delay, and travelling half round the world in the interim, has found him out. It ought to be added that Miss Chart does not claim for herself the merit of the refutation, but represents herself as having received it some years ago from a gentleman bearing the, to geometrical ears, auspicious-sounding name of Hesse.}. It is easily seen, as a geometrical necessity, that the fulcrum, \NFolio{S3}{11}in whatever way the linkage is moved about, will always lie in a straight line with the two free angles of the diamond, which may be called its poles, and the distances of these poles from the fulcrum, or the ideal lines which represent those distances, may be called the arms of the cell. It is upon the geometrical relation between these arms that the remarkable mechanical properties of Peaucellier's cell depend. The cell may be made to change its \NFolio{S3}{12}form like a set of lazy-tongs or any other kind of linkage, by closing or opening the diamond: as this is done evidently the lengths of the arms alter; but it will be found, and is capable of easy geometrical proof, that they remain subject to a very simple condition, namely, one increases just as much as the other decreases, so that their product remains invariable; this product is equal to the difference between the square of either of the links (called the connectors) proceeding to the fulcrum and the square of any side of the diamond, to which we may give the name of the modulus of the cell. The speaker illustrated this property experimentally, using a negative cell for the purpose. When the fulcrum was midway between the two poles each arm was 12 inches in length. When one arm was made 18 inches the other was found to be 8; when again it was stretched to the length of 24 inches the other was 6, and so on, the product of the two remaining always 144; or, reckoning in feet, to the lengths 1, \(\frac{3}{2}\), 2, 3 of one arm corresponded the lengths 1, \(\frac{2}{3}\), \(\frac{1}{2}\), \(\frac{1}{3}\) of the other; showing that the length of one arm was so governed by the length of the other as that the numbers denoting the two were always inverse or reciprocal to each other when the modulus was taken as unity. Hence a Peaucellier's cell may be conveniently termed a Reciprocator or Inverter. If we were to suppose the connectors at their free ends, instead of being attached to the side angles of the diamond, to be joined on to two adjoining sides in such a manner as to become parallel to the other pair of sides, this parallelism would continue to subsist for all positions of the linkage, and the arms or distances of the fulcrum from the opposite angles or poles of the diamond would still remain in the same right line, but the relation between them would now be one of direct instead of inverse proportion. Conceive the fulcrum in such an arrangement to become fixed. Since we can not only alter the angles of the diamond, but make the whole arrangement turn round the fixed point, we can make either pole describe any plane curve whatever: the other pole will then describe a curve precisely similar in shape, but drawn on a different scale, as in any ordinary pantigraph\Fn{Sometime, according to the authority of a questionist in the \emph{Educational Times} for the current month, called a Pentegram. Theoretically two Peaucellier cells are equivalent to a Pentegram (for we may change \(r\) into \(\frac{K}{r}\) by one, and that into \(Kr\) by the other), but whilst combinations of the former are adequate to the transformation of \(r\) into any algebraic function of \(r\), the latter are absolutely sterile, leading only to the one single sort of transformation (if it may be called so), \(r\) into \(Kr\). It seems then going too far to say (as does the writer alluded to above) that the germ of Peaucellier's invention is contained in the Pentegram.}.

But if we revert to the Peaucellier cell or Reciprocator, whether of the positive or negative form, and treat it in the same manner as the supposed pantigraphic arrangement, fixing the fulcrum, and making one of the poles---that is, an extremity of one of the arms---describe any plane curve, the other pole will no longer describe a similar curve, but what in the language of geometry \NFolio{S3}{13}is termed an inverse of the curve in question, the fulcrum being the origin of the inversion.

Suppose now one of the poles is made to describe a circle, the other will describe the inverse of a circle, which geometricians are well aware will in general be another circle, subject to the exception that if the arc described by one pole is part of a circle passing through the fulcrum, which is here the origin of the inversion, the path of the second pole will be no longer a circle, but a perfect straight line, which, under a mathematical point of view, may be regarded as a circle with an infinite radius. If then, in addition to fixing the fulcrum, we still further constrain the motion of the Peaucellier cell by attaching one of the poles to a centre (which for the sake of distinction from the other fixed point above defined we may term the \emph{pivot}) round which it can revolve, situated at an equal distance from that pole and the fulcrum, the other pole will describe a perfect straight line perpendicular to the line joining the fulcrum and the pivot. We have thus a combination of seven radiating bars attached to two fixed centres, one point of which describes a true rectilinear path, and thus the long-sought-for problem of a perfect parallel motion meets for the first time its complete solution\Fn{The centre above spoken of may be taken in the line itself, which joins the poles and the fulcrum. If it be taken not too far out of this position of symmetry it will in the course of the motion be brought into such position; but if it be taken at starting (as it may be), at a sufficiently great distance from the cell, the position of symmetry may never be attained throughout the whole possible course of the motion. This circumstance has been generally overlooked, and accordingly too narrow a rule has been given for the construction of a Peaucellier parallel motion, namely, it is laid down that the pivot is to be taken midway between the fulcrum and one of the poles for some certain position of the instrument. The position of the fulcrum relative to the two poles gives rise to the distinction between a negative and positive cell; but the preceding remark shows that there is a further subdivision of Peaucellier parallel motions depending on the length of the mounting radius, and that positive and negative mounted cells each of them embrace two radically different forms or genera, which may be distinguished as the symmetrical and non-symmetrical respectively; in the one form there exists a position where the \emph{first\Sic{5}} lies in the line containing the \emph{fulcrum} and the two poles, in the other, no such position can be found. In the ordinary rule given for the construction of a \textsc{p.p.m.} only the former of these two genera is included which, as machines, differ between themselves as much as do the ellipse and hyperbola as curves. \NPar It ought to be added that the motion of the \emph{parallel-point} is always perpendicular to the line of centres, and in every position makes, with the line containing the fulcrum and the poles, an angle equal to the angle contained in the segment of the circle (of which one pole describes an arc), which lies between it and the fulcrum. If we join the two fixed centres by a new link, and then unfix them, we obtain a linkage of eight bars, possessed of very remarkable properties, of one of which Peaucellier has availed himself to obtain a mechanical description of the Limaçon of Pascal, which is the inverse of a conic in respect to the focus as the origin of inversion. \NPar By a combination of such linkages it is possible to cause any number of points, otherwise free, to remain always in a straight line with each other. The speaker believes that he is in possession of a \emph{bonâ fide} valid proof of the proposition assumed on totally insufficient grounds by Peaucellier, namely, that every algebraical curve may be best described by link-work. The proof is founded on the union of the above statement (or still better, one founded on his own Kinematical Paradox subsequently referred to) with Grassmann's method of describing algebraical curves by means of an apparatus of fixed points and lines; this proposition, as far as concerns curves of the first nine genera (that is, of a \emph{cursality}, or, so to say, circuit-\emph{complexity} not transcending the 9th degree), and also for curves of the first six orders, or for any order where the degree of one of the variables in the representing equation is 5 or less, he had already demonstrated by a direct method. In using this method he found it necessary to prove that a general algebraical equation of the fifth degree could always be reduced to a trinomial form by \emph{real} transformations, which, by Tschirnhausen's (the only method hitherto applied), as often as not, is incapable of being done. By an extension of the principle of Tschirnhausen's method he succeeded in establishing this important algebraical proposition. A very much more important conclusion relating to the representation of every algebraical function (that is, the function that one quantity is of another connected with it by any algebraical equation), under a quasi-explicit form, he believes he can show may be deduced from the transformed Grassmannian construction above alluded to: by quasi-explicit, meaning a form capable of being obtained by the elementary processes of addition, multiplication, change of sign, and reciprocation with that of general form-inversion superadded. Thus Peaucellier's discovery seems likely to throw open a new chapter in the highest summits of Analysis, no less important in the theoretical direction than its numerous applications to the mechanical arts in the direction of practice. \NPar In the lineo-circular or parallel-motion adjustment imagine the connectors to be detached from the angles of the diamond, and joined on to the two sides of the diamond, which meet at the “parallel point,” at equal distances from it. Then the motion of that point will no longer be in a straight line, but in a circle. \NPar This method of producing one circular motion from another (which was first given by the speaker in the \emph{Educational Times}) may probably be found to possess important practical advantages over the circulo-circular adjustment of the Peaucellier cell described in the text above. \NPar The speaker exhibited another modification of the Peaucellier cell; like it consisting of six links, but having the property that the sum of the squares of the two arms (instead of their product) remains constant. This he calls a quadratic-binomial extractor. \NPar By means of this cell, mounted with a suitable radius, a perfect lemniscate may be described; and what is very interesting, and flows from this construction (but was first observed by Dr Henrici), the same curve may be described by means of a binomial-extractor, of a certain kind, reduced to a link-work by the \emph{ablative} method of fixing one of the links: in other words, a perfect lemniscate may be described throughout its complete extent by means of 5-bar motion. Peaucellier refers to, without specifying, a combination, “assez compliquée,” of cells (or, as he terms them, compound compasses) by means of which a lemniscate may be traced; whereas, in the method above described the number of links employed is less by a pair than in the single mounted Peaucellier cell.}.

\NFolio{S3}{14}The speaker illustrated these results by various models constructed in wood. By changing the length of the radial bar connecting one pole of the cell with a fixed point, the free pole was shown to describe arcs of circles convex or concave to the fulcrum, according as the ideal circle, in an arc of which the first-named pole moved, fell short of the fulcrum or contained that point within it; in the limiting case, when it passed through the fulcrum, the path was shown to be neither convex nor concave, but a straight line free from all curvature in either direction. This was further verified mechanically by connecting together at their free poles two perfectly equal and similarly mounted cells. If the tendency of either of these was to deviate from the straight path, the tendency of the other would be to deviate in the contrary direction; so that either the pair of mounted cells would become an \NFolio{S3}{15}absolute fixture, or the two would crush or tear each other to pieces; but in the experiment exhibited the pair of mounted cells were seen to move together (as if in happy wedlock), without let or hindrance to each other's motion. The circular motion of the free pole of a single mounted cell in the general case was also verified experimentally, and even more simply than in the rectilinear case, by the addition of a second radial bar, taken of a suitable length, determined by previous mathematical calculation. As a general rule, the total number of bars in a link-work machine must be odd, but here there were eight bars, and yet the combination admitted of being set in free motion,---any one of the eight being, in fact, what may be termed a lazy-bar, and capable of being removed without disturbing the motion, very much in the same way as any one of the four legs of a table may be removed without disturbing the equilibrium\Fn{Suppose four circles to be given, and that it is proposed to inscribe upon them a quadrilateral whose four sides are given in length. \NPar This is a determinate problem which will in general admit of a definite number of solutions. (The method of correspondence and of bipartite equations founded thereon seeming to indicate thirty-two as the total number of such solutions, some or all of which may be imaginary.) But now the question may be put, “Under what circumstances can the number of such solutions become infinite and the problem undeterminate?” It follows from what is stated in the text above that this may happen (other conditions being satisfied) when two of the circles coincide and the four given lengths are all equal. It remains to be ascertained whether with any new set of conditions a like undeterminateness can be brought about for the case of four circles all distinct. If so, a solution would be obtained of the problem of converting by link-work circular into circular and conceivably (as an extreme case) into linear motion by an arrangement radically distinct from Peaucellier's, and involving the use of three instead of two fixed centres, but with the same number of links.}.

The speaker pointed out the important applications of the two kinds of motion above referred to (which he proposed to call the circulo-linear and the circulo-circular respectively) to various constructions in machinery, such as the steam-engine, planing and grinding machines, the construction of maps on the stereographic projection, millwrights' work, laying out of railway curves, dioptric apparatus for lighthouses, ornamental tracery, pendulum suspension to effect motion in a practically exact cycloidal arc, \&c., \&c., and referred to the use which, as he was informed by the authorities at Woolwich, might have been made of the circulo-circular adjustment in saving several weeks' work, inconvenience, and expense in cutting out the fish-bellied torpedo casings recently constructed in the laboratory department at the Royal Arsenal there, and the use contemplated to be made of the circulo-linear, or perfect parallel motion, for guiding a piston-rod in certain machinery connected with some new apparatus for the ventilation and filtration of the air of the Houses of Parliament, now under course of construction.

He next referred to the unlimited command over the motion of a point furnished by a combination of cells. Returning to the simple Peaucellier \NFolio{S3}{16}cell, its use may be modified in a very remarkable manner by setting free the point of junction of the two connectors (termed, in what precedes, the fulcrum), and fixing one of the poles as a centre of rotation in its place. If now the liberated fulcrum be made to describe any curve, the free pole will describe a curve corresponding to it, according to a certain easily-statable mathematical law. Imagine the first-named curve to be part of a circle passing through the fixed point---it may be shown that in that case the free pole will describe the inverse of a conic section in respect to a vertex of the conic as the origin of the inversion; consequently, by combining with this cell a second, used as a Reciprocator, we may, mounting with a suitable radius a pair of Peaucellier cells duly adjusted, cause a point to move in a parabola, ellipse, or hyperbola.

The speaker exhibited a combination of this kind, and caused a point to describe portions of an ellipse, a parabola, and of the two branches of a hyperbola in succession; the traversing pole of the first cell, which might be termed the first follower, being seen to describe beautiful nodal cubics (or the inverses of the conics), whilst the free pole of the second cell or second follower described the conics themselves\Fn{The nodal cubics or conic-inverses above described are for the parabola, the common cissoid, and for the ellipse and hyperbola curves which may be termed trans-cissoid, and cis-cissoid, or less barbarously and more euphoniously the hyper-cissoid and hypo-cissoid respectively. The common cissoid, as is well known, has a cusp which here coincides with the fulcrum. In the hyper-cissoid this becomes a detached, or, as it is ordinarily termed, a conjugate point, and in the hypo-cissoid a node on the curve, which in this case possesses a loop in addition to an infinite branch. When the first follower moves in this infinite branch, the second follower describes a portion of that branch of the hyperbola in which the fulcrum lies---but of course can never reach the vertex, which coincides with the fulcrum; when the first follower moves in the loop the second follower describes the opposite branch of the hyperbola, and can be made to pass through the vertex of that branch. \NPar The geometrical construction for the common cissoid, or cissoid proper, is well known to be as follows. Imagine a pencil of rays proceeding from one extremity of a diameter of a circle, and meeting a tangent to the circle drawn at the other extremity. Then if the portion of each ray intercepted between the circle and tangent be shifted along the ray until one point of it coincides with the centre of the pencil, the other point will mark out the cissoid. Now imagine everything to remain as above, with the exception that the tangent is moved parallel to itself and becomes fixed in a new position nearer to or further from the centre of the pencil than it was at first, then the curve marked out becomes the hypo-cissoid or hyper-cissoid respectively, a remark due to Mr Howard Elphinstone. The smoothness of the motion, and the facility with which the cissoidal curves and the corresponding curves were drawn was matter of general surprise and admiration to the audience. This circumstance, due in part to the skill of Dr Henrici in choosing the proportions of the parts, ably seconded by the mechanical experience and ingenuity of Mr Grant, modeller to University College, at the same time served to evince the extraordinary superiority of pure link-work motion, that is, motion due exclusively to the action of radiating bars about centres, over motion effected in whole or in part through the intervention of grooves and slides. It was the analogous superiority enjoyed by circular over linear construction for the purpose of graduating instruments of precision that actuated Mascheroni (the favourite geometer of the first Napoleon) in devising his admirable, most valuable, and most tedious exposition of the geometry of the compass. The superiority in question was still more strongly evinced in the triple-cell combinations employed in the instrument for the extraction of cube-roots and the trisection of an angle. \NPar Clairaut has given a method of constructing an instrument for extracting the roots of an equation by means of linear measurements described in Borgni's\Sic{6} \emph{Traité de Mécanique Appliquée} (volume on \emph{Machines Imitatives}, p. 226); but the author's method, founded on Peaucellier's discovery, is beyond all comparison superior in the range of algebraical operations which come within its scope, in the simplicity, homogeneity, and smaller number of its parts, in the facility of its application, and the smoothness of the resulting motion. His instrument for solving cubic equations is far less complicated than that of Clairaut for quadratics (which he does not suppose has ever been realized) and infinitely easier of application. For instance, in working his cube-root machine, one point of the instrument is fixed as the zero-point; a second point, called the setter, is drawn out to a division on a scale corresponding to any proposed number; a third point, called the finder, will then automatically place itself over the division on the same scale, corresponding to the cube root of that number. The zero, setter and finder points in the calculating linkage are identical (or, as in the transformation scene of a pantomime, may be said to change characters) with the fulcrum, power and weight (or driver and follower), points in the corresponding link-work used as a machine. In Clairaut's and other similar machines the calculations are made by means of measurements made upon curves described by the machines. The author's method is direct and does not involve the use of any such intermediary process. \NPar Returning to the subject, which has led to this digression, it will be noticed that by the method referred to in the text a mounted double reciprocating cell, that is, an apparatus of thirteen links, serves to describe a conic. Peaucellier's method, founded on the combination of what may be termed a collineator or radial protractor, with a mounted reciprocator, involves the use of fifteen links, besides a cross-piece rigidly attached to one of them, and, so far, is less simple, as well as less symmetrical than the author's method: but this must not be supposed to be said in derogation from the merit of the admirable invention of the collineator itself, by which Peaucellier has solved the beautiful and most important kinematical problem of devising a perfect linkage, enjoying the property, that however it is turned about, or drawn in and out, one point of it shall always remain upon or in the direction produced of a physical line rigidly attached to the linkage, but in different positions upon such line. It is believed that a conic-describing instrument (may one say conicograph?) on Peaucellier's plan has not been actually executed, and that a pure link-work for effecting conical motion was witnessed for the first time since the creation of the world in the lecture-room of the Royal Institution on the 23rd of January, 1874. Although it may be presumed that the Peaucellier conicograph would not work so simply as the one exhibited, it possesses a superiority in one respect, namely, that the fulcrum on this arrangement lying off the curve at the focus, the part of the curve described may be made to include the vertex of the parabola, which cannot be reached by the other method. It has been thought by competent judges, conversant with practical mechanism, that this (the writer's) method might be applied with advantage to constructing parabolic light-house reflectors; and as these, from the nature of the case, are made \emph{without backs}, consisting of two paraboloids of revolution, situated \emph{dos-à-dos}, having a common focus, at which the source of light is placed, from which the rays stream through the opening upon the surfaces of the two reflectors, the fact of the tracing or cutting or grinding instrument not being able to reach the vertex, would be no disadvantage in this case, since the portion of the surface in the neighbourhood of that point is not required, and, indeed, if formed would have to be subsequently cut away. But it should be added that by a generalized single-mounted cell an approximation to the parabolic form can be attained to a degree of precision far in excess of all practical needs.}.

\NFolio{S3}{17}He next went on to state that by a combination of cells properly proportioned and suitably attached to each other in succession in a manner similar or analogous to that in which simple machines, as for example a number of levers, may be combined to produce a complex one, we are able to bring about any mathematical relation that may be desired between the \NFolio{S3}{18}distances of two of the poles of a linkage from a third, and are thus potentially in possession of a universal calculating machine. He exhibited and worked a cube-root extracting machine constructed on this principle, and claimed to have given the first really practical solution of the famous problem proposed by the ancients of the duplication or multiplication of the cube. This machine consisted of a combination of three cells; by changing the modulus of one of the three, he explained that it was also quite easy to solve the cubic equation involved in the analytical solution of the problem of the trisection of the angle; and a working model of an instrument of this kind executed in zinc was exhibited by Professor Henrici after the lecture. He concluded by expressing his great obligations to this gentleman, without whose aid he would have been able to do little more than adumbrate in general terms the results which, thanks to his friend's practical knowledge and skill, he had had the pleasure of exhibiting in a tangible form, and submitting before his audience to the test of actual experiment; and expressed his conviction that Peaucellier's unhoped-for discovery (even if viewed merely on its practical side as a new vital element of mechanism) was destined to produce lasting and important results through innumerable applications to the useful and ornamental arts, and would hand down the name of its inventor to posterity as one of the benefactors of mankind.

\Head{\emph{Postscript.}}
In some possibly forthcoming number of \emph{Nature} a detailed account, which was expected to appear two months ago, will be given, illustrated with the necessary diagrams, of the cube-root extractor and angle-trisector: the materials for this purpose are in the hands of the editor of that journal, and have been entrusted by him to the most competent person to draw them out into form---the writer not feeling within himself the necessary energy for accomplishing this task. He thinks it, however, desirable (indeed almost a moral duty on his part) to supplement those materials by the desultory remarks which follow, in order that some results, which he believes to be important to the progress of mechanical and algebraical science, may be rescued from the chances of total oblivion and virtual annihilation.

The first question which presents itself relates to the square-root extractor. It is a remarkable fact that a cellular system for extracting square roots is much more complicated than what is required for the cube root; and so in general all even-degreed extractors require a more extensive apparatus of link-work than is required for the odd degrees. Such extractions may be performed in all cases by a system consisting of Peaucellier cells exclusively; but the process may be abridged in the case of even degrees by the interpolation of another form of cell, alluded to in a previous foot-note under the name of the quadratic-binomial extractor, which deserves a somewhat more \NFolio{S3}{19}detailed description. It is figured in the diagram below. \(FAPB\) is a jointed rhomb or diamond; \(PC\) and \(PD\) are each doubles of the sides of the rhomb and \(CW\), \(DW\) are two equal links. The difference between the squares of \(CP\) and \(CW\) is the modulus. \(FP\), \(FW\) are the arms, and the difference between their squares is equal to the modulus. This is the instrument which, when \(F\) is fixed and \(P\) moves in a circle passing through \(W\Sic{7}\), describes a curve which may be called the Lemniscatoid, having the same general kind of relation to the Lemniscate that the Hypercissoid and Hypocissoid bear to the Cissoid proper. This Lemniscatoid becomes the Lemniscate when a certain simple arithmetical relation subsists between the modulus and the diameter of the circle described by \(P\). If \(A\) as well as \(F\) be fixed, \(P\) will move in a circle passing through \(F\), of which \(AP\) will be the radius, and consequently the five-bar link-work, consisting of the links \(CW\), \(CP\), \(DW\), \(DP\), \(FB\) (centred at \(F\) and \(A\)), will serve to describe the Lemniscate when the arithmetical relation above referred to subsists between \(CP\) and the modulus; that is, between \(CP\) and the difference of the squares of \(CP\) and \(CW\); consequently, when the lengths \(CP\), \(CW\) have a certain simple arithmetical proportion to each other, \(W\) will describe the Lemniscate: this proportion, it will be found, is such that when \(W\) comes to \(F\) the angle at \(P\) is a right angle. So much for the binomial-root extractor: obviously by aid of this kind of linkage when one arm is the tangent of any angle, the other arm may be made equal to the secant, and \emph{vice versâ.} Again, it should be observed that, as in the Peaucellier cell (used as a reciprocator) the arms may be taken as \(x\) and \(\frac{1}{x}\), by interchanging the fulcrum with one of the poles that is, reckoning the two arms as the distance between the fulcrum and one pole and from the other pole to the arm \(x\), the new arm may be made to become \(\frac{1}{x}-x\), which may be reciprocated into \(\frac{2x}{1-x^2}\) by the use of a second Peaucellier cell. Hence by two Peaucellier cells an arm denoted by \(\tan\theta\) may be, so to say, transformed into an arm \(\tan 2\theta\). Thus we see that we may pass through the following series of transformations
\[\cos\theta,\quad \sec\theta,\quad \tan\theta,\quad \tan 2\theta,\quad \sec 2\theta,\quad \frac{1}{2}\cos 2\theta\]
by means of a \textsc{p.c.}, a \textsc{q.b.e.}, a pair of \textsc{p.c.}'s, a \textsc{q.b.e.}, and a \textsc{p.c.},---that is, by an apparatus containing four Peaucellier cells and two cells of the new kind---making a linkage of six cells or 36 links in all. In other words, by means of such a linkage the arm \(x\) may be, so to say, converted into \(x^2-\frac{1}{2}\).

\FigLine{\Fig{S3_019}{}}
If, therefore, by a \textsc{q.b.e.} we first convert \(x\) into the square root of \(x^2+\frac{1}{2}\) by superadding to this the linkage last named, that is, by a linkage of seven cells \NFolio{S3}{20}or 42 links, \(x\) becomes converted into \(x^2\). Thus, then, seven cells are required for a squaring or square-root extractor instrument analogous to the cubing or cube-root instrument for which only three cells are required\Fn{The much simpler scheme for converting \(x\) into \(x^3\), which explains the principle of the cube root machine, is as follows: \[\begin{aligned} &\text{First conversion, } x-\frac{1}{x},\text{ that is, }\frac{x^2-1}{x}. \\ &\text{Second conversion, } \frac{x}{x^2-1}-\frac{1}{x},\text{ that is, }\frac{1}{x^3-x}. \\ &\text{Third conversion, } (x^3-x)+x,\text{ that is, }x^3. \end{aligned}\] \NPar For the trisection of the angle it is necessary to solve kinematically the equation between \(\cos 3\theta\) and \(\cos\theta\), to effect which it is only necessary to replace the third conversion above by \[4(x^3-x)+x,\text{ that is, }4x^3-3x.\]}.

The above investigation leads to a further construction of extraordinary interest, which the speaker is wont to describe as the Kinematical Paradox: every new flight in physics and mathematics, and the same seems equally true of politics, ethics, and philosophy\Fn{As for example Cramer's paradox (the foundation of the highest modern geometry) the ποῦ στῶ of Archimedes and the hydrostatic paradox, “The king can do no wrong,” “It is better to suffer than to do wrong,” “All proof is reducible to syllogisms, and the syllogism can prove nothing,” “A heavy body begins to fall with no velocity.” The Kantian antinomies. Helmholtz's vortices. A variable function which never varies, that is, an Invariant as distinguished from a Constant.}, is apt to commence with a paradox. Two perfect linkages have been described above, one of six, the other of seven cells. Let these linkages both be constructed simultaneously; they will have two detached points of the one (namely, the two extremities of the arm \(x\)) coincident with two of the other: their union will itself (according to a general principle) form a perfect linkage. In this linkage of 13 cells two points will lie in the same straight line with the original zero point from which the arms are measured, one at the distance \(x^2\), the other at the distance \(x^2-\frac{1}{2}\) therefrom. Hence there will be two points in this linkage which are disconnected, but in whatever way the other links are drawn in and out, retain an invariable distance from each other! Any other two points of the apparatus may be made to vary their distances from each other, but no force that can be applied at these two points to force them nearer to or separate them further from each other can be of any effect. There is no immediate rigid connection between them, and yet they are as good as rigidly connected. Imagine now that they become connected by a material link: the linkage will not be a fixture, but a perfect linkage as before, consisting, however, of an odd number, namely, 79 links; any one of these may be regarded as a lazy-bar, and may be removed without affecting the motion of which the apparatus is susceptible. Returning to the original state of things, where there are 13 cells, if we fix the two points of invariable distance the instrument will not become a fixture (as would be the case if any two other disconnected points in it were fixed), but a free link-work with a superfluous or lazy-bar, \NFolio{S3}{21}represented by any of the links at will; for by fixing these particular two points, not \emph{four}, but only \emph{three} degrees of liberty are abstracted. By fixing one of them two such degrees are taken away; but as the other is then not free, but compelled to move in a circle, fixing \emph{it} takes away only one additional degree of liberty of motion.

By this link-work of 78 bars (one supererogatory) a remarkable Kinematical problem has been solved (and it is probably the simplest solution of which it admits), which may be stated as follows:---“Required to construct a link-work fixed or centred at two of its points, such that (when the machine is set in motion) some other point or points therein shall be compelled to move in the line of centres.”

There are some similar questions to this, which ought, in a strict logical order, to have preceded it, which we may now take into consideration. By a single mounted Peaucellier cell fixed at two centres, one point is made to move perpendicular to the line of centres. Suppose now it were required to devise a link-work such that a point should move parallel to such line.

The motion perpendicular to the line of centres is due to the fact that by the Peaucellier cell the radius vector \(C\cos\theta\) is transformed into \(C\sec\theta\); in like manner to get the parallel direction a means must be found of passing from the cosine to the cosecant. Now although a single cell serves to change the tangent into the secant, \emph{or vice versâ}, and consequently a single \emph{imaginary} cell will serve to change the cosine into the sine (which of course could then be immediately Peaucellierized into the cosecant), he is not aware of any direct real process simpler than that about to be stated by which this can be effected. His actual law of deduction is as follows: Cosine; secant; tangent; cotangent; cosecant, involving the use of two Peaucellier cells and two quadratic-binomial extractors.

With one cell more, that is, with five in all, the cosine becomes converted into the sine, and consequently by introducing a pantigraphic cell \(\cos\theta\) may be converted into \(\cos(\theta+\alpha)\), and this reciprocated into \(\sec(\theta+\alpha)\). Thus it seems (at all events after the present method) that four cells are required to obtain by link-work rectilinear motion parallel to the line of centres, and seven cells to convert it into motion oblique to the line of centres; or taking into account the mounting radius 7, 25, 43 links are required to obtain motions respectively perpendicular, parallel, and oblique to that line. In the Kinematical Paradox it will have been seen that there are 13 cells employed, that is, 78 links, of which any one is liable to removal at will, so that for motion in the very line of centres 77 links are requisite. Consider this system in its entirety. In a straight line with the two fixed points there will be 13 other medial points; and two parallel ranks on both sides, each also containing 13 points. The whole apparatus admits of being moved with a sort of see-saw motion backwards and forwards; and it may assist the imagination of \NFolio{S3}{22}the reader if he will conceive such an instrument armed with 13 picks in the line of centres, each at work to remove the asphalt of a pavement under repair; an idea suggested by a member or visitor at a soirée of the Amateur Mechanical Society of London, of which the ingenious and accomplished “Senior Member for Greenwich” acts as honorary secretary. Or we might describe the Kinematical Paradox as a kind of compound saw. If the “two points of invariable distance” be set free, and some other of the medial points be fixed as a fulcrum, the instrument may be used like Peaucellier's second invention referred to in a previous foot-note as a radial protractor to change the curve
\[\rho=\text{a given function of }\theta\]
into the curve
\[\rho+c=\text{the same function of }\theta;\]
as, for instance, to pass from the circle to the limaçon of Pascal, or from a straight line to a conchoid. For while one of the two points of constant distance described any curve, the other would describe the same curve with all its radii vectores reckoned from the fixed point lengthened or shortened by a constant quantity. The Kinematical Paradox ought not to be regarded in the light of a mere luxury of speculation; it serves to represent a constant as a Kinematical function of the independent variable (corresponding to the use of the zero power of \(x\) to represent unity in algebra), without which the general analytical theory of linkages, and the very important theory of algebraical functions founded thereon, would fall to the ground, or rather be incapable of being constructed.

It would be difficult to quote any other discovery which opens out such vast and varied horizons as this of Peaucellier---in one direction, as has been shown, descending to the wants of the workshop, the simplification of the steam-engine, the revolutionizing of the millwright's trade, the amelioration of garden-pumps, and other domestic conveniences (the sun of science glorifies all it shines upon), and in the other soaring to the sublimest heights of the most advanced doctrines of modern analysis, lending aid to, and throwing light from a totally unsuspected quarter on the researches of such men as Abel, Riemann, Clebsch, Grassmann, and Cayley. Its head towers above the clouds, while its feet plunge into the bowels of the earth.

Prophetic and well-timed were the parting words to the speaker of the illustrious Tchebicheff: “Take to Kinematics, it will repay you; it is more fecund than geometry; it adds a fourth dimension to space.” So also said Lagrange.

In the course of the foregoing exposition, incidental reference has been made to the addition of perfect linkages to each other\Fn{Namely, by pivoting together two disconnected points of the one with two disconnected points of the other, each with each. The sum of two perfect linkages so connected will satisfy the same numerical linear equation between joints and links as its two constituents, and thus will itself constitute a perfect linkage.}. This gives rise to \NFolio{S3}{23}the important distinction of all perfect linkages into prime and composite---prime ones being such as can be resolved into the sum of two others, and composite\Sic{8} those for which no two such components can be found. As an example of one kind, imagine an octagon with its four pairs of opposite angles (or, which will do as well, its four pairs of opposite sides) connected by links. There will then be 12 links and 16 joints; and since \(3\times 12-2\times 16=4\), the linkage will be perfect. Such a linkage is prime, for it will be found impossible to resolve it into two others. Whereas, every cell previously described is capable of being formed by the successive accretions of single pairs of links, thereby justifying in a new and specialized sense the title of Compound Compass, used by Peaucellier to designate his cell. Moreover, cells belong to a very special class of compound linkages, those namely which by successive processes of decomposition can eventually be reduced to depend on sets of link-pairs, and which may accordingly be termed Dyadisms. Dyadisms, again, require to be classed according to their order. A dyadism of the first order is one that can be obtained by successive additions of single duads at a time. A dyadism of the second order is one that can be formed by successive additions of single dyadisms of the first order at a time, and so on; and it is very essential to notice that the addition together of two dyadisms of a given order will not in general be a dyadism of the same order. Thus we see that a pure tactical theory of colligation underlies the subject of linkages, a theory of the same nature as that which is known to underlie the doctrine of crystallography and polyhedra; and as that which, under the name of ramification (proposed by the speaker), gives the clearest notion of the modern chemical doctrine of the atom-groupings of the hydro-carbons, and in a manner supplies an \emph{à priori} ground for the formula of the saturated hydro-carbons \(C_nH_{2n+2}\), which, for the simpler case of the hydro-borons (if such series existed), would become \(C_nB_{n+2}\Sic{9}\).

It may be shown that every ramification may be subjected to a process of reduction (a sort of divulsion process, the number of steps of which fixes its genus, or order), which leads eventually to a single intrinsic centre or a pair of intrinsic centres, and consequently may be referred to one or the other of two great classes of forms which may be termed central and axial respectively; and it seems only reasonable to anticipate that the physical properties of such chemical compounds as the hydrocarbons will eventually be found to correspond to this distinction between their representative ramifications; and that they will accordingly range themselves under one or the other of two great families distinguished by properties at least as important and specific as those which serve to distinguish the crystalloidal and colloidal states of matter. The theory of ramification is one of pure colligation, for it takes no account of magnitude or position; geometrical lines are used, but have no more real bearing on the matter than those employed in genealogical tables have in explaining the laws of procreation.

\NFolio{S3}{24}The sphere within which any theory of colligation works is not spatial but logical---such theory is concerned exclusively with the necessary laws of antecedence and consequence, or in one word of \emph{connection} in the abstract, or in other terms is a development of the doctrine of the compound parenthesis. M. Camille Jordan, independently of and anteriorly to the author, discovered and published in a memoir, the title of which would never suggest the notion of ramification, the existence of the intrinsic centre and centres here referred to---without having any suspicion of its bearing on modern chemical doctrine. He has moreover discovered the existence of another kind of intrinsic centre of ramification which was unknown to the author of these lines.

A ramification, it ought to be added, is a rootless tree, that is, one in which the root only ranks the same as the terminal of a branch, and saturated hydrocarbons are typified by ramifications in which every joint is trifurcated, meaning thereby that in tracing the wood outwards from any terminal assumed as the root, it splits and splits again, so that trifurcation takes place at each joint, or in other words, \emph{four} lines radiate out from each joint\Fn{Observe that if there were \emph{no} splitting, as in a bamboo cane, \emph{two} lines would issue from each joint.}; the joints are supposed to adumbrate the carbon atoms and the terminal points the hydrogens.

To conclude, as he has begun, with the principal personage of his story, the author thinks it will be useful to several of his readers to have before their eyes the figure which contains the property of the admirable linkage which lies at the root of Peaucellier's conicograph.

\FigLine{\Fig{S3_024}{}}
In the given figure \(APBW\) is a rhomb. \(PA\) is equal to \(PB\)\Sic{10}, \(GP\) to \(GF\), and \(G'\) is a point lying on \(FG\), or \(FG\) produced such that \(FG'W\) is a right angle. Then, however the links are moved about, the motion of \(W\) \emph{relative} to \(FG\) will be always perpendicular to \(FG\), from which it follows that \(FG'W\) will always continue to be a right angle, and consequently an upright piece attached at \(G'\) perpendicular to \(FG\) will always continue to point to \(W\). When \(W\) is fixed, the instrument serves as a radial protractor. One point of the upright can describe any curve, and any other point a radial protraction (or retraction) of that curve. When one point of the upright perpendicular is fixed, the combination becomes ideally equivalent to a revolving slot, in which \(W\) is free to traverse. The inverse of a conic in respect to a focus (that is, the Limaçon of Pascal) is a protraction or retraction of the circle. Hence the use of the instrument for describing conics.

\NFolio{S3}{25}In the above linkage let a pair of equal links \(GP\), \(GW\) be \emph{substituted} for the pair \(GP\), \(GF\). It is easy to prove that if \(O\) be the intersection of the diagonals of the rhomb, \(GO\) and \(FO\) will then be at right angles to each other, and the sum of their squares will be a constant. If now any one link of the rhomb is transferred parallel to itself so as to pass through \(O\), and is jointed on to the sides at the points where it meets them, and \(O\) is fixed, and \(F\) made to move in a circle containing \(O\), the path of \(G\) will be the \emph{inverse in respect to \(O\) of a conic} of which \(O\) is the centre, so that by the aid of a radius and a reciprocator in addition to the transformed linkage above described, a point may be made to move in any conic round its \emph{centre} as a fixed point\Fn{It follows as a particular case of the above, that an apparatus of nine links moving round two fixed centres will serve to generate motion in a circle whose centre is in a right line drawn through one of the given two, perpendicular to the line joining it to the other.}. This is rather a simpler construction than Peaucellier's for motion in a conic round the \emph{focus} as a fixed point, for the number of links is no greater, and the ungainly cross-piece disappears. Moreover, it possesses all the advantages of Peaucellier's method arising from the fulcrum lying off the curve to be described. Finally, as regards the most general motion that can be produced by a Peaucellier-mounted cell in its generalized form, if \(F\) be the junction of two links on which \(FA\), \(FB\) are two equal segments, and \(FC\), \(FD\) two other equal segments, and \(PA\), \(PB\) and \(WC\), \(WD\) be two pairs of equal links in the same plane with the first pair, such combination of three pairs is the generalized form of cell in question. In applying it to draw curves, \(F\) may be fixed, and a mounting radius of any length attached to \(P\) or \(W\), or \(P\) or \(W\) may be fixed, and the mounting radius attached to \(W\) or \(P\), or \(P\) or \(W\) be fixed, and the mounting radius attached to \(F\). In a résumé of this general kind it would be out of place to enter into a discussion of the forms thus generated\Fn{It is too late to make any change in the many places where the term perfect linkage appears in the text, but the author regrets to have used the word \emph{perfect} when \emph{complete} would have expressed the meaning more clearly, and suggests this change of nomenclature to any writer who may hereafter have occasion to employ the term---besides being better in itself, it comes nearer to Peaucellier's “système de tiges à liaison complète”; two words (and those much more expressive) supplying the place of six. The existence of such words as surplusages, curtilage, equipage, assemblage, and many similar ones in the English language, appears quite sufficient to justify the innovation in the use of the final syllable in linkage. A question of great interest remains over, namely, “how to extend the above inquiry to linkages in space”; any two links being supposed free to move by means of universal joints in all directions round each other. As regards surfaces of revolution, the solution of the problem is virtually contained in the theory of plane linkages, and consequently as a plane may be regarded as a surface of revolution, the difficulty does not begin to be felt until the problem of producing motion in an ellipsoid or other surfaces of the second order, by means of solid link-work, comes under consideration. It seems to be a problem well worthy of being investigated and thought out, especially for the sake of its analytical consequences and the light it might be expected to throw upon the theory of algebraical functions of two variables.}.

\UnitStart{3}{PAPER 3}{3. On the Plagiograph Aliter the Skew Pantigraph}
\NFolio{S3}{26}\PaperTitle{On the Plagiograph Aliter the Skew Pantigraph}
\SourceLine{\emph{Nature}, Vol. \textsc{xii}. (1875), pp. 168, 214--216; also, \emph{Archivo de Mat.} \textsc{i}. pp. 112--114.}
I \textsc{have} been led by the study of linkages to the conception of a new instrument, or rather a simple modification of an old and familiar one, the Pantigraph, by means of which a figure in the act of being magnified or reduced may at the same time be slewed round the centre of similitude. Some of the readers of \emph{Nature}, such possibly as my able and most ingenious friends, Messrs George Cayley and Francis Galton, may be able to pronounce with authority how far the invention is new and whether it is likely to be found in any way useful in practice as applied to the art of the designer or engine-turner. Already my invention of the Isagoniostat, or equal angle setter, which I shall take some other opportunity to communicate to this journal, has been deemed available in practice for working automatically the train of prisms of a spectroscope.

In Fig. 1, \(AOBCQ\) represents an ordinary pantigraph. \(O\) is the fixed point, \(P\) is the tracer, and \(Q\) the corresponding follower; then, as everybody knows, any curve traced out by \(P\) will be imitated by \(Q\), and the two curves \NFolio{S3}{27}will be similarly situated in respect to \(O\). The point of addition is the following:---

\FigLine{\Fig{S3_026}{Fig. 1.}}
Let \(P\) be moved through any angle, \(P'AP\) round \(A\), and \(Q\) through \emph{an equal angle \(QBQ'\)} in the \emph{opposite} direction round \(B\), and let \(P'\) and \(Q'\) be supposed to be in any manner rigidly connected with the bars \(AC\), \(BC\) respectively. Then it admits of an easy proof that in whatever way the jointed parallelogram \(AOBC\) is deformed, \(OQ'\) will bear to \(OP'\) the constant ratio of \(AC\) to \(AP\), and moreover the angle \(P'OQ'\) will always remain equal to the angles \(P'AP\), \(Q'BQ\).

It follows that whilst \(P'\) is made to move upon any curve the follower \(Q'\) will trace out a similar curve altered in magnitude, and at the same time turned round the first\Sic{11} point \(O\).

\FigLine{\Fig{S3_027}{Fig. 2.}}
If, as in Fig. 2, we take \(AD\) equal to \(AC\), \(BE\) equal to \(BC\), and the angles \(CAD\), \(CBE\) equal to each other, then the rays \(OD\), \(OE\) will always remain equal and be inclined to each other at a constant angle. With this adjustment the instrument may be used to transfer a figure from one position in a sheet of drawing paper to any other position upon it, leaving its form and magnitude unaltered, but its position slewed round through any desired angle.

\Head{\emph{History of the Plagiograph.}}
I should like to add a few words to my description of the instrument called the Plagiograph\Fn{It may be questioned whether a new-born child can have a history. Perhaps it might have been more correct to have used for my title, “History of the Birth of the Plagiograph,” but this would have been long; moreover, the Plagiograph proves to be an unusually precocious child, having in its very cradle given birth to a greater than itself, the Quadruplane, a full-grown invention described in the sequel of the text.} (the \emph{g} to be pronounced soft, like \emph{j}, as in Genesis \NFolio{S3}{28}Plagiarist, Oxygen) in \emph{Nature}, Vol. \textsc{xii}. p. 168, for the purpose of explaining the order of ideas in which it took its rise, and also a very beautiful extension of another recent kinematical invention to which it naturally leads the way, and which, thus generalised, I propose to term the Quadruplane.

The true view of the theory of \emph{linkages}\Fn{It is quite conceivable that the whole universe may constitute one great linkage, that is, a system of points bound to maintain invariable distances, certain of them from certain others, and that the law of gravitation and similar physical rules for reading off natural phenomena may be the consequences of this condition of things. If the Cosmic linkage is of the kind I have called complete, then determinism is the law of Nature; but, if there be more than one degree of liberty in the system, there will be room reserved for the play of free-will. We should thus revert to the Aristotelian view under a somewhat wider aspect of circular (the most perfect because the simplest form of motion) being the primary (however recondite) law of cosmical dynamics. Speaking of cosmical laws brings to my mind a reflection I have made upon the new chemical theory of atomicity. Suppose it should turn out that the doctrine of \emph{Valence} should be confirmed by experience, and that the consequent logico-mathematical theory of colligation containing the necessary laws of consecution, or if one pleases so to say of cause and effect, should plant its foot and introduce a firm basis of predictive science into chemistry, how beautiful will be the analogy between this and the physical law of inertia! which really merely affirms the fact of each atom or point of matter carrying about with it a certain number, denoting its communicative and inverse receptive faculty of motion; for in such case Valency, also affirming a numerical capacity for colligation, will be the exact analogue in chemistry to Inertia in the theory of mass motion, and might properly assume the name of chemical inertia. Social individuals differ as egregiously as Isomers in their capacity for forming multifarious attachments.} is to consider every link as carrying with it an indefinitely extended plane, and to look upon the question as one of relative\Fn{I believe it is to Mr Samuel Roberts that we are indebted for the idea of passing from mere copulated links to planes associated with the links, and for the observation that the order of the corresponding Graphs is not thereby augmented. The substitution of the more general idea of linkage for link-work, and of isolating completely the conception of relative in lieu of absolute motion, is due to the author of these lines. Take the case of a Quadruplane in which the four joints in their natural order of sequence form a contra-parallelogram. It is well known (and the fact has been applied to machinery under the name of “the parallelogram of Reulleux\Sic{12}”) that the relative motion of an opposite pair of planes may be represented by causing two curves to roll upon each other; but I add that this may be done simultaneously for both pairs of planes, giving rise to a beautiful and previously unthought-of double motion of rolling (without slip) between two ellipses for one pair and two hyperbolas for the other pair of planes. This is an immediate deduction from the conception of purely relative motion.} motion which may be put under this form: When a \emph{complete} linkage (meaning thereby a combination of jointed planes capable of only a definite series of relative movements) is set in motion, \emph{what is the curve which any point in one of these planes will describe upon any other?}

In this mode of stating the question, the lines joining the pivots round which the planes can turn correspond to the jointed rods of the common theory. Fix any one of the planes, and the linkage becomes a link-work, or, to speak with more precision, a piece-work.

The curve described by a point in one plane upon any other plane has been termed by me with general acquiescence a Graph, and to keep the \NFolio{S3}{29}correlation closely in view, I have proposed to call the describing point the Gram\Fn{Gram is intended to suggest the notion of a \emph{letter} discharging the duty of a point. In inventing new verbal tools of mathemathical\Sic{13} thought, the following are the rules which I bear in mind:---1. The word must be transferable into the common currency of the mathematical centres of Europe, France, Germany, and Italy. 2. It must enter readily into combinations and be susceptible of inflexion fore and aft. 3. It should contain some suggestion of the function of the idea intended to be conveyed. 4. It should by similarity in quality or weight of sound conjure up association with the allied ideas. 5. When all these conditions are incapable of being simultaneously fulfilled, they should be observed as far as possible, and their relative importance estimated according to the order in which they are written above.}. We may further understand by canonigrams describing points taken in the lines connecting the joints and their corresponding curves, canonigraphs; Grams lying outside these lines and their appurtenant Graphs may be termed Epipedograms and Epipedographs; or, if these names are found too long for use, Planigrams and Planigraphs.

Now consider more particularly the generalised form of the linkage which corresponds to three-bar motion, of which Watt's parallel motion (so-called) offers a simple instance. If we were to revert to the old notion of link-work we should say that a three-bar motion is obtained by fixing one of the sides of a jointed quadrilateral of any form; but adhering to the more general conception of the matter here set forth, we may describe it as resulting from the fixation of any one of the planes of a quadriplane\Sic{14}, that is, a system of four planes connected together by four joints. Mr A. B. Kempe, who has brought to light magnificent additions to Peaucellier's ever memorable discovery of an exact parallel motion in a paper which I have had the pleasure of presenting to the Royal Society of London, in the course of conversation with me made the very acute and interesting remark that in an ordinary three-bar motion, supposing the distance between the two fixed centres to be given, and the lengths of the two radial arms and the connecting rod to be also given, the order in which these three latter elements are arranged will not affect the nature of the canonigraphs described. Whichever of the three lengths is adopted as the length of the connector and the remaining two as the lengths of the radial arms, the very same system of curves will be described in all three cases so far as regards their form: every canonigram in the arrangement will have a canonigram corresponding to it in each of the other arrangements such that the corresponding curves described will be similar and similarly placed---a most remarkable, and, for the purposes of theory, an exceedingly important observation; but, as Prof. Cayley observed, when once stated, a self-evident deduction from the principle of the ordinary pantigraph\Fn{Suppose \(AB\), \(BC\), \(CD\) to be three jointed rods fixed at \(A\) and \(D\). Choose either of the fixed points, say \(A\), and complete the parallelogram \(ABCB'A\), regarding \(CB'\), \(B'A\) as two additional jointed rods; through \(A\) draw any transversal, cutting the two indefinite straight lines \(CB\), \(CB'\) in \(P\) and \(P'\) respectively; then whatever curve \(P\) describes when the system is set in motion, \(P'\) by the principle of the common Pantigraph will describe a curve similar and similarly situated thereto, \(A\) being the centre of similitude. Now, it will be noticed that \(AB'CD\) is a system of four jointed rods in which the lengths \(AB'\), \(B'C\) are the same as the lengths \(AB\), \(BC\) in inverted order, namely, \(AB'=BC\), and \(B'C=AB\), and as we may proceed from the point \(D\) equally well as from \(A\), it follows that all the six interchanges may be rung between the three lengths \(AB\), \(BC\), \(CD\). This is the proof of Mr Kempe's admirable theorem; but does the simplicity of the principle involved take away in any degree from the beauty of the result, or rather, is not the interest of the conclusion enhanced by the simplicity of the means by which it is arrived at? In fact, as Kant has observed, the groundwork of all mathematical proof consists in putting things together by a free act of the imagination; and the essence of Euclid is to be sought in the constructions which antecede the formal proofs. The real proof is the construction, and no one has the right to call Mr Kempe's discovery “a truism.”}. It \NFolio{S3}{30}therefore occurred to me that a corresponding theorem ought to hold for all graphs whatever---for plagiographs just as well as for canonigraphs; and by a very simple application of the general double-algebra method of \emph{Versors}, I found that this would be the case, the only difference being that now the corresponding graphs, instead of being similar and similarly situated, would be similar but not similarly situated; in other words, that the lines joining the centre of similitude with the corresponding points, instead of coinciding in direction, would make for each particular graph a constant angle with each other. Thus I passed from the conception of the common Pantigraph to that of the Quergraph, or Plagiograph, or Skew Pantigraph, as the new instrument described in the previous article may indifferently be called. I now come to the second part of my story, and proceed to explain the remarkable extension a theorem analogous to and naturally suggested by the Plagiograph gives of Mr Hart's remarkable discovery of a \emph{cell} consisting of only four jointed rods which possesses the same property of reciprocation as Peaucellier's six-sided cell.

\FigLine{\Fig{S3_030}{}}
This cell is exhibited in the figure above. The four jointed rods \(AB\), \(AC\), \(CD\), \(BD\) are equal in pairs, \(AB\) and \(CD\) being equal, also \(AC\) and \(BD\). In fact, the figure is nothing else but a jointed parallelogram twisted out of its position of combined parallelisms, and may be termed a contra-parallelogram. When the cell is in any position whatever, imagine a geometrical line to be drawn parallel to the lines joining \(A\) and \(D\) or \(B\) and \(C\) \NFolio{S3}{31}(for these lines will obviously always remain parallel to each other), cutting the four links in the points \(p\), \(q\), \(r\), \(s\).

Now take up the cell and manipulate it in any manner you please so as to change its form, the same four points \(p\), \(q\), \(r\), \(s\) will always remain in the same straight line, the distances \(pq\) and \(rs\) will always remain equal to one another, and the product of \(pq\) by \(pr\), or, which is the same thing, of \(sr\) by \(sq\), will never vary, so that \(pr\) remains (so to say) a constant inverse of \(pq\), and \(sr\) of \(sq\)---the actual value of the constant product (called the modulus of the cell) being the difference between the squares of the unequal sides of the contra-parallelogram, multiplied by the product of the segments into which any one of the links is separated by the points \(p\), \(q\), \(r\), or \(s\), and divided by the square of such link. Now Mr Kempe and myself---he by the free play of his vivacious geometrical imagination, I by the sure and fatal march of algebraical analysis---have arrived at the following beautiful generalisation of Mr Hart's discovery. On \(AB\), \(CA\), \(BD\), \(DC\) describe a chain of four similar triangles, the angles of which are arbitrary, but looking towards the same parts, and so placed that the equal angles in any two contiguous triangles are adjacent---call the vertices of these triangles \(P\), \(Q\), \(R\), \(S\) (which will be in fact the analogues of the points \(p\), \(q\), \(r\), \(s\) before mentioned): then it will be found that the figure \(PQRS\) will be a parallelogram whose angles are invariable, and the product of whose unequal sides is constant; in a word, a parallelogram of constant area and constant obliquity\Fn{I early noticed the analogy between M. Peaucellier's six-linked reciprocator and the primitive form of the pantigraphic proportionator formed by two parallelograms having an angle and the directions of its two containing sides in common, also therefore consisting of six links; and indeed pointed out that, starting (to fix the ideas) from a negative Peaucellier-cell (such as is in successful use in the Houses of Parliament for ventilating the brains of our representative and hereditary legislators), we have only to unfix the two interior links from the angles to which they are attached, and attach them instead to two sides of the containing lozenge, so as to be parallel to the other two sides; and we pass from a Reciprocator to the comparatively barren Proportionator. Now as a Proportionator (the Pantigraph in common use) exists with only four sides, it ought to have been inferred as fairly probable that a Reciprocator also might be discovered having only four sides, that is, by analogy, the probable existence might have been inferred of a Hart cell---the contra-parallelogram first imagined by Mr Samuel Roberts, but rediscovered and hugged with the affection of a supposed original discoverer, and warmed into new and unsuspected uses by its foster-parent Mr Hart. I shall have no difficulty in finding a generalisation of the Peaucellier-cell standing to it in the same relation as the Quadruplane does to the Hart-cell, and similarly for the Proportionator, so that we shall have the fourfold proportion---Peaucellier-cell : Hart-cell : Quadruplane : New Peaucellier-cell :: Old Pantigraph : Common Pantigraph : Plagiograph : Oblique Old Pantigraph; but, except as completing a chain of analogies, the last terms in each quatrain will probably not prove of any practical importance.}.

The modulus, or constant product of the sides, follows the same rule as in the special case, except that for the product of the segment\Sic{15} of a link divided by the square of its entire length, must be substituted the product of the sines of the angles adjacent to any link divided by the square of the sine of the angle subtended by it.

\NFolio{S3}{32}Just as in the first case \(pq.pr\) and \(sr.sq\) are constant, so now \(PQ.PR\) and \(SR.SQ\) are constant; but whereas \(pq\) coincided in direction with \(pr\) and \(sr\) with \(sq\), \(PQ\) and \(PR\), like \(SR\) and \(SQ\), remain inclined to each other at a constant angle; in a word, as the Plagiograph is to the Pantigraph, so is the Sylvester-Kempe Inverter or Reciprocator to Mr Hart's\Fn{In the case of a three-piece motion whose fundamental linkage (that is, the quadrilateral formed by the lines joining the pivots and the fixed points in their natural order of succession) is subject to the condition that either the two pairs of opposite sides or two pairs of contiguous sides are equal for each pair, the Planigraph (leaving out of account its circular portion) is the inverse of a conic. In the first case (that of the contra-parallelogram) the position of this node is seen immediately to be the opposite to the Planigram in respect to the centre of the figure in its untwisted (that is, parallelogrammatic) form. In the second case, that of the so-called kite-form, it was found to be far from easy to determine its position. Even our Cayley did not quite succeed in determining it from the analytical equations, and it was reserved for M. Manheim\Sic{16} to deduce it geometrically by a most elegant but very elaborate construction given in a paper inserted in the \emph{Proceedings of the Mathematical Society of London.} By the aid of the reciprocity established by me above we pass at once from the case of the contra-parallelogram to that of the kite-form, and the problem literally solves itself as easily as a musical passage can be transposed from one key to another. It is to that profound mathematician, Mr Samuel Roberts, that we are indebted for bringing to light these two cases of three-bar motion, in which the general three-bar sextic Graph breaks up into a circle, and the inside\Sic{17} of a conic, and I have proved that no other such cases exist. Mr Roberts's papers are inserted in the \emph{Proceedings of the London Mathematical Society}, which is indebted for its existence, at least in its present form (being originally little more than a juvenile mathematical debating society among the students of University College), to the organising talents of Mr Hirst, who has reason to be proud of his progeny. Similar societies on a precisely similar basis, and adopting the rules of its elder sister, have been subsequently founded in Paris, Warsaw, and, I believe, other capitals in Europe, and, it is safe to predict, are destined to play no unimportant part in the further evolution of our time-honoured yet ever young, ever fresh, and self-renovating science---Othello, Hamlet, and Romeo all in one. Meanwhile, in the University supposed to be peculiarly dedicated to the advance of mathematical science, a young and very promising mathematician (whose name shall not be divulged) \emph{àpropos} of a movement kindly attempted, without my being previously consulted, to place me in a position where, in the vicinity of our central luminary, I might have been in my proper place, and helped to reflect some portion of his rays upon surrounding bodies, wrote to me lately: “You cannot imagine the bitter prejudice that prevails here against pure mathematics, \&c.” I freely forgive those, “the bigots of a narrow creed,” who entertain such sentiments, knowing that “they know not what they do.”}. Do not let it be supposed that this new reciprocator is to be consigned to the limbo of barren mathematical generalities---very far from it; it is very likely indeed to find a most valuable application to mechanical practice, and to subserve the purposes of that immediate “Utilitarianism\Fn{What would our English statesmen say to the conduct of the proverbially parsimonious Prussian Government and the nineteenth century Richelieu, “der tolle Bismarck,” in appropriating a million and a half of marks (75,000\emph{l.} sterling) placed at the free disposal of the modern Aristotle, Helmholtz, for constructing the bare shell alone of the new Physical Laboratory at Berlin! If such an appropriation were proposed at home, would there not run through the land a frantic shriek or muttered growl of disapprobation at such a wanton waste of the public funds on mere speculative science?}” so dear to the Philistine mind; for, as by means of Mr Hart's Quadrilateral, when one of the four named points, say \(p\), is absolutely fixed, and one of its non-conjugate points, \NFolio{S3}{33}say \(r\), is attached to the end of a radius so centred and of such a length that the path of \(r\) is a circle which, \emph{geometrically} completed, would pass through \(p\), the remaining conjugate point \(q\) will be forced to describe a straight line perpendicular to the line joining the two fixed points---so by means of our Quadruplane, when \(P\) is fixed and \(R\) made to move in the arc of a circle passing through \(P\), the point \(Q\) may be made to describe a straight line having any \emph{desired obliquity} to the line of centres, the amount of such obliquity depending on the magnitude of the supplemental equal angles \(P\), \(Q\), \(R\), \(S\). Thus the Plagiograph (and in the first instance Mr Kempe's notice of the homœographic commutability of the lengths of the connecting rod and the radial bars in ordinary three-bar motion) has led by a devious path to the construction of a three-piece-work giving the most general and available solution of the problem of exact parallel motion that has been discovered or that can exist---I say the most available, for it is evident, in general, that piece-work must possess the advantage of greater firmness and steadiness from the more equal distribution of its strain over ordinary link-work.

The Peaucellier and Hart cells, duly mounted, afford the means by obvious methods of adjustment to cut straight lines at any distance from either of the fixed centres, but confined to lying perpendicular to the line of centres; whereas the Quadruplane puts it into our power with one and the same instrument affected with simple means of adjustment to make straight cuts (and, if desired, two parallel ones simultaneously) in all directions as well as at all distances in the plane of motion. So again the Plagiograph enables us to apply the principle of angular repetition (as, for instance, in making an ellipse with dimensions either fixed or varying at will, successively turn its axis to all points of the compass) to produce designs of complicated and captivating symmetry from any simple pattern or natural form, such as a flower or sprig; and as the head of a house at Oxford in the good old port-wine days was heard to complain about the electro-magnetic machine, that “he feared it would place a new weapon in the hands of the incendiary” (the power of Swing being then rampant in the land), so, but with better reason and upon the highest authority, it may be predicted that this simple invention will be found to place a new and powerful experimentative and executory implement in the hand of the engine-turner, the pattern-designer, and the architectural decorator.

\ShortRule
P.S.---I rejoice to be able to state that the Institute of France has quite recently adjudged its great mechanical prize, the “Prix Montyon,” to Col. Peaucellier for his discovery of an exact parallel motion when a lieutenant in 1864. The first practical application of this discovery, made by Mr Prim under the sanction of Dr Percy, may be seen daily at work in the Ventilating \NFolio{S3}{34}Department of our Houses of Parliament. The workmen there, who never tire of admiring its graceful and silent action, have given it the pet name of the “Octopus,” from some fancied resemblance between its backward and forward motion and that of the above-named distinguished Cephalopod. I feel a strong persuasion that when the inertia of our operative classes shall have been overcome, this application will prove to be but the signal, the first stroke of the tocsin, of an entire revolution to be wrought in every branch of construction; and that machinery is destined eventually to merge into a branch of the science of Linkage in the sense in which that word is used in the text above.

\UnitStart{4}{PAPER 4}{4. On a Lady's Fan, on Parallel Motion, and on an Orthogonal Web of Jointed Rods}
\NFolio{S3}{35}\PaperTitle{On a Lady's Fan, on Parallel Motion, and on an Orthogonal Web of Jointed Rods}
\SourceLine{\emph{Proceedings of London Mathematical Society}, \textsc{vi}. (1875), pp. 196, 197.}
\textsc{By} means of Prof. Sylvester's Fan, it is possible to divide any angle into any assigned equal number of parts\Sic{18}; and the trajectories of points taken in the several links connecting together the sticks of the fan have finite nodes, whose numbers are successively 1, \(2^4\), \(3^4\), \(4^4\), \(\ldots\)

Prof. Sylvester stated, in his second communication, That parallel motions exist at all is a paradox more wonderful than ever, now that his method gives the means of determining the conditions to be satisfied, and comparing their number with that of the disposable constants. The orders for 3, 5, 7, \(\ldots\) bars are 6, 20, 72, \(\ldots\). Formerly the existence of \emph{one} was doubted; now a finite number for \emph{every} order of linkwork is rendered highly probable. In particular, Prof. Sylvester showed how to determine whether \emph{Parallel Motions} exist, and, if so, how to find them for any given number of bars and mode of colligation. He showed how to form a determinant involving only the lengths of the bars and other quantities which fix their direction; this determinant, if a parallel motion exists, must vanish identically for all values of the latter set of quantities. This is called the \emph{Determinant of Parallel Motion.} The determinant is formed as a Jacobian of Equations, involving only linear functions of the lengths, and of a determinant corresponding to a set of equations of the same form as the above. Its evanescence gives a system of conditions to be satisfied, all expressed as rational functions of the lengths; and, by known algebraical methods, these enable us to find \emph{necessary} relations of the lengths, if a Parallel Motion exists. It must then be ascertained whether these solutions are sufficient, and the problem is solved.

Prof. Sylvester's remarks on “An Orthogonal Web of Jointed Rods” were to the following effect: If two sets of joints be taken respectively \NFolio{S3}{36}in two lines perpendicular to each other, either in a plane or in space, and a \emph{linkage} be formed by connecting each point in one set with each point in the other by jointed rods, this constitutes an orthogonal web. It is \emph{not} a fixture, and its motion is subject to this curious condition, that either each set of points must always continue to lie in the same right line, which may be called a neutral position, or else one set will lie in a right line, and the other in a plane at right angles to such line. Starting from the neutral position (a position of \emph{double-lock}), the system may be said to be subject to an optional locking about one or the other of two perpendicular lines, and an unlocking about the others; but, when once put in motion, the system must again be brought into the same, or a new neutral position, before the one axis of lock can be got rid of, and another at right angles thereto substituted in its stead. If the whole motion be confined to a plane, the paradox consists in the link-combination forming one degree of liberty of deformation (ἀλλοίωσις, as distinguished by Plato from κίνησις), although a calculation of the amount of restraint by the general method applicable to such questions would seem to indicate that it ought to form an absolutely rigid system except in the case where there are only two joints in one at least of two sets. Taken in space, there is the further and more striking paradox, that the number of degrees of liberty of deformation, according to the choice made of one or the other of the two sets of points to be unlocked out of the rectilinear into the planar position, will be the \emph{alternative of two numbers}, viz., the number of points in the one set or in the other set (which need not be the same), a kind of indeterminateness in the “Index of Freedom” without precedent in mathematical speculations. As lightning clears the air of impalpable noxious vapours, so an incisive paradox frees the human intelligence from the lethargic influence of latent and unsuspected assumptions. Paradox is the slayer of Prejudice.

\UnitStart{5}{PAPER 5}{5. Note on Spherical Harmonics}
\NFolio{S3}{37}\PaperTitle{Note on Spherical Harmonics}
\SourceLine{\emph{Philosophical Magazine}, \textsc{ii}. (1876), pp. 291--307, and p. 400.}
\textsc{If} for a moment we confine our attention to so-called “zonal” harmonics, and affect each element of a uniform spherical shell with a density varying as the product of two such harmonics of unequal degrees, we know that the mass of such shell is zero. A very slight consideration will serve to show that this is tantamount to affirming that if a given spherical surface be charged with a density inversely proportional to the product of the distances of each element from two fixed internal points lying in the same radius produced, then the mass of such shell will be a complete function of the product of the distances of the two points from the centre; and in fact, if we write \(dS\) for an element of a spherical surface, it is easy to find, by direct integration, that
\[\iint\frac{dS}{\surd(c^2-2hx+h^2)\surd(c^2-2h'x+h'^2)},\]
for the entire surface, is proportional to
\[\frac{1}{\surd(hh')}\log\frac{c^2-\surd(hh')}{c^2+\surd(hh')}\Sic{19}.\]

In like manner, the truth of the more general theorem relating to the surface-integral of the product of any two harmonics of unequal degrees involves, and is involved in, the fact that the surface-integral \(\iint\frac{dS}{R.R'}\), where
\[\begin{aligned} R^2&=(x-h)^2+(y-k)^2+(z-l)^2, \\ R'^2&=(x-h')^2+(y-k')^2+(z-l')^2 \end{aligned}\]
and \(h^2+k^2+l^2\) and \(h'^2+k'^2+l'^2\) are each less or each greater than the square of the radius of the sphere, is not merely a function (as we see \emph{à priori} from the symmetry of the sphere must be the case) of the three quantities
\[h^2+k^2+l^2,\quad h'^2+k'^2+l'^2,\quad hh'+kk'+ll',\] \NFolio{S3}{38}but, more definitely, is a complete function of the product of two of them, namely, \((h^2+k^2+l^2)(h'^2+k'^2+l'^2)\), and of the third. In other words, the fundamental law of spherical harmonics is exactly tantamount to the assertion that if each element of a sphere is charged with a density inversely proportional to the product of its distances from two internal or two external points, then the mass of the sphere will be a function only of the density at the centre and of the angle subtended at the centre by the line joining the given pair of points; or, venturing upon an irrepressible neologism, which explains its own meaning, the \emph{Bipotential}, with respect to a given uniform sphere at any point-pair, is a function only of the Bipotential thereat with respect to a unit particle at the centre, and of the angle subtended at the centre by the line joining the two given points. Of course, if this is true for the volume of the sphere, it must be true for any shell of uniform thickness, or, in other words, for the surface, and \emph{vice versâ.} In what immediately follows the volume of a spherical shell is to be understood. It is, I think, very noticeable that in that proof no process whatever of integration is employed; only the \emph{idea} implied in integration is employed to acquire the fact that the integral in question cannot but be a function of three parts of the triangle, of which the centre of the sphere and the two given points are the apices. The rest of the proof follows as a matter of purely formal or algebraical necessity from the above fact, conjoined with that of each factor under the sign of integration being subject to Laplace's equation. In this feature of exemption from all use of integration as a process, this proof, I believe, stands alone.

It is further remarkable that its success depends on the proposition being stated as a whole; it would not be applicable, for example, to the simple case, taken \emph{per se}, treated of at the beginning of this paper. It is by no means uncommon in mathematical investigation for this to happen, and (as regards the exigencies of reasoning) for the part to be in a sense greater than the whole---the groundwork of this wonder-striking intellectual phenomenon being that, for mathematical purposes, all quantities and relations ought to be considered (so experience teaches) as in a state of flux. In the particular case before us it is not difficult to see \emph{à priori} why the general proposition should be more easily demonstrable than any special case of it, the reason being that more information as to the \emph{form} of the function under consideration is made use of in dealing with the general than in dealing with any special case.

The integral under consideration is
\[\iiint\frac{dS}{RR'}\text{ (say }I\text{)},\]
where
\[\begin{aligned} R^2&=x^2+y^2+z^2-2hx-2ky-2lz+h^2+k^2+l^2, \\ R'^2&=x^2+y^2+z^2-2h'x-2k'y-2l'z+h'^2+k'^2+l'^2. \end{aligned}\]
Call
\[h^2+k^2+l^2=r^2,\quad h'^2+k'^2+l'^2=t^2,\quad hh'+kk'+ll'=s.\] \NFolio{S3}{39}Then \(\frac{1}{RR'}\), expanded under the form of a converging series (\(x\), \(y\), \(z\) being for a moment regarded as constants), will be of the form \(\frac{1}{rt}\) multiplied by a rational function of \(\frac{1}{r}\), \(\frac{h}{r^2}\), \(\frac{k}{r^2}\), \(\frac{l}{r^2}\) and of \(\frac{1}{t}\), \(\frac{h'}{t^2}\), \(\frac{k'}{t^2}\), \(\frac{l'}{t^2}\) when the two points are external, and (more simply) of \(h\), \(k\), \(l\) and of \(h'\), \(k'\), \(l'\) when they are both internal. \(I\), we know, must turn out to be a complete function of \(r\), \(s\), \(t\), and, when expressed in the form of a series derived from the above expansion, will be the sum of terms of the form \(r^i.s^j.t^k\), where it is obvious that \(i\) and \(j\Sic{20}\) must both be negative when the “pair-point” is exterior, both positive when it is interior to the shell, and one positive and one negative in the remaining case.

Now we have identically
\[\begin{aligned} \left(h\frac{d}{dk}-k\frac{d}{dh}\right)r&=0, \\ \left(h'\frac{d}{dk'}-k'\frac{d}{dh'}\right)t&=0, \end{aligned}\]
and
\[\left\{\left(h\frac{d}{dk}-k\frac{d}{dh}\right)+\left(h'\frac{d}{dk'}-k'\frac{d}{dh'}\right)\right\}s=0.\]
Hence with respect to \(I\) as operand we have
\[\left(h\frac{d}{dk}-k\frac{d}{dh}\right)+\left(h'\frac{d}{dk'}-k'\frac{d}{dh'}\right)=0.\]

Operate on this identity with
\[\left(h\frac{d}{dk}-k\frac{d}{dh}\right)-\left(h'\frac{d}{dk'}-k'\frac{d}{dh'}\right),\]
and we obtain
\[\left(h\frac{d}{dk}-k\frac{d}{dh}\right)^2-\left(h\frac{d}{dh}+k\frac{d}{dk}\right)=\left(h'\frac{d}{dk'}-k'\frac{d}{dh'}\right)^2-\left(h'\frac{d}{dh'}+k'\frac{d}{dk'}\right);\]
and there will be two other equations of like form. Adding all these together, changing all the signs, and remembering that in regard to \(I\) as operand
\[\begin{aligned} \left(\frac{d}{dh}\right)^2+\left(\frac{d}{dk}\right)^2&=-\left(\frac{d}{dl}\right)^2, \\ \left(\frac{d}{dh'}\right)^2+\left(\frac{d}{dk'}\right)^2&=-\left(\frac{d}{dl'}\right)^2, \end{aligned}\]
we obtain
\[\begin{aligned} &\left(h\frac{d}{dh}+k\frac{d}{dk}+l\frac{d}{dl}\right)^2+2\left(h\frac{d}{dh}+k\frac{d}{dk}+l\frac{d}{dl}\right) \\ &\quad=\left(h'\frac{d}{dh'}+k'\frac{d}{dk'}+l'\frac{d}{dl'}\right)^2+2\left(h'\frac{d}{dh'}+k'\frac{d}{dk'}+l'\frac{d}{dl'}\right). \end{aligned}\]

\NFolio{S3}{40}In this formula
\[\left(h\frac{d}{dh} + k\frac{d}{dk} + l\frac{d}{dl}\right)^2\]
stands for its algebraical value
\[h^2\left(\frac{d}{dh}\right)^2 + 2hk\frac{d}{dh}\frac{d}{dk} + \ldots;\]
but if we write
\[\left\{\left(h\frac{d}{dh} + k\frac{d}{dk} + l\frac{d}{dl}\right)\ast\right\}^2\]
to denote the operation twice repeated, then
\[\begin{aligned} & \left(h\frac{d}{dh} + k\frac{d}{dk} + l\frac{d}{dl}\right)^2 \\ & \quad = \left\{\left(h\frac{d}{dh} + k\frac{d}{dk} + l\frac{d}{dl}\right)\ast\right\}^2 - \left(h\frac{d}{dh} + k\frac{d}{dk} + l\frac{d}{dl}\right), \end{aligned}\]
and so for the like expressions with the accented letters. The formula thus is
\[\begin{aligned} & \left\{\left(h\frac{d}{dh} + k\frac{d}{dk} + l\frac{d}{dl}\right)\ast\right\}^2 + \left(h\frac{d}{dh} + k\frac{d}{dk} + l\frac{d}{dl}\right) \\ & \quad = \left\{\left(h'\frac{d}{dh'} + k'\frac{d}{dk'} + l'\frac{d}{dl'}\right)\ast\right\}^2 + \left(h'\frac{d}{dh'} + k'\frac{d}{dk'} + l'\frac{d}{dl'}\right); \end{aligned}\]
or say
\[\{(E\ast)^2 + E - (E'\ast)^2 - E'\}I = 0,\]
or simply
\[(F-F')I = 0.\]

Let now \(r^is^jt^k\) be any term in \(I\); then since
\[\begin{gathered} Er = r, \quad Es = s, \quad Et = 0, \\ E't = t, \quad E's = s, \quad E'r = 0, \end{gathered}\]
we have
\[\begin{aligned} Fr^is^jt^k &= \{(i+j)^2 + (i+j)\}r^is^jt^k, \\ F'r^is^jt^k &= \{(k+j)^2 + (k+j)\}r^is^jt^k, \end{aligned}\]
and thence
\[(F-F')r^is^jt^k = (i^2+i+2ij-k^2-k-2kj)r^is^jt^k.\]
Hence \(\Sigma(i^2+i+2ij-k^2-k-2kj)r^is^jt^k\) must be identically zero; therefore \(i-k=0\), or \(i+k+2j+1=0\).

But when the two points to which the Bipotential is referred (and which I shall hereafter call the points of \emph{prise}) are both external or both internal, \(i\) and \(k\) have the same sign; therefore \(i=k\), and the integral is a function only of \(rs\) and \(t\)\Sic{21}, or say of
\[(h^2+k^2+l^2)(h'^2+k'^2+l'^2), \quad (hh'+kk'+ll')\FnM{en32}.\]\FnT{en32}{When the point corresponding to \(r\) is external and that corresponding to \(t\) is internal, the equation \(i+k+2j+1=0\) applies, which shows that each term is of the form \(\frac{1}{r}\left(\frac{t}{r}\right)^\lambda.\left(\frac{s}{rt}\right)^\mu\); that is to say, the Bipotential multiplied by \(r\) is a complete function of \(\frac{t}{r}\) and the cosine of the angle which the line joining the two fixed points subtends at the centre.}

\NFolio{S3}{41}Thus the desired theorem has been established by virtue of an algebraical necessity of form alone; and the proof is of course applicable to space in any number of dimensions, substituting for the sphere or spherical surface its analogue in such space, and for the reciprocal of distance the proper power necessary for the satisfaction of Laplace's equation, that is, the \((q-2)\)th power of the reciprocal, where \(q\) is the number of dimensions (supposed to be greater than 2).

For the case of two dimensions, substituting the logarithm for the reciprocal, so that, for example, we are able to affirm that if each element of a circular ring be affected with a density proportional to the product of the logarithms of its distances from two fixed internal points, the mass of such ring will depend only on the product of their distances from the centre of the ring and the angle between these distances---for this case, writing \(E=h\frac{d}{dh}+k\frac{d}{dk}\) and \(E'=h'\frac{d}{dh'}+k'\frac{d}{dk'}\) in the equation \((F-F')I=0\), \(F=(E\ast)^2\) and \(F'=(E'\ast)^2\); and if the two points are interior, every term in \(\frac{1}{RR'}\) will be of the form \(cr^i.s^j.t^k\), \(i\) and \(k\) being both positive, and we must have \(i^2+2ij-k^2-2kj=0\), and consequently \(i=k\)---the other solution, \(i+k+2j=0\), being applicable to the case of one point being external and the other internal. If the points are both external there will be four sets of terms. One set will consist of the single term \(A\log r\log t\); a second, of terms of the form \(c\log r.r^is^jt^k\); a third, of terms of the form \(c\log t.r^is^jt^k\); and the last set, of terms of the form \(cr^is^jt^k\): and it is easy to see that
\[\begin{gathered} F(\log r\log t)=0,\quad F'(\log r\log t)=0, \\ (F-F')\log r.r^is^jt^k=\{(i+j)^2\log r-(k+j)^2\log r+2(i-k)\}r^is^jt^k, \end{gathered}\]
and consequently \(i=k\) for the second and third sets; as regards the fourth set, \(i=k\) for the same reason as in the case of three dimensions. Hence
\[I=A\log r\log t+\log r\phi(rt,s)+\log t\psi(rt,s)+\omega(rt,s);\]
and as \(r\) and \(t\) are interchangeable, we must have \(\phi=\psi\), and consequently
\[I-A\log r\log t=F(rt,s);\]
so that not now the mass of the ring, but the difference between it and the mass due to the density at the centre is invariable when \(rt\) and \(s\) are given.

For greater simplicity, and as bearing more immediately on the theory of spherical harmonics, I have hitherto regarded the points of the pair-point at which the “bipotential” is reckoned either both internal or both external. The results established in these two cases are not complementary, but mutually equivalent to each other, and to the theorem that the integral along a spherical surface of the product of two spherical harmonics of unequal degrees is zero. In the third case, where one point is internal and the other \NFolio{S3}{42}external, then for the case of space of three dimensions the equation between \(i\) and \(k\) will have to be satisfied, not by \(i=k\) but by \(i+k+2j+1=0\), as previously stated in a footnote; and for two dimensions the equation would have to be satisfied, not by \(i=k\) but by \(i+k+2j=0\).

The advantage of the method here indicated is that it is immediately applicable to space of any number of dimensions. I shall now proceed to show that it leads at once to the determination of the values of the surface-integral of the product of any two given types of spherical harmonics of equal degrees, and \emph{mutatis mutandis} to the corresponding surface-integral in space of any order.

To prove that the degrees must be equal or else the integral will vanish, we have combined the two Laplacian operators applicable to \(R\) and \(R'\) respectively; to find the value of the integral in a series, I use either of these operators to act singly on the result acquired by their use in combination. For greater simplicity suppose the point-pair to be internal; then, calling
\[a+b+c=\mu=\alpha+\beta+\gamma,\]
the problem to be solved is in effect that of finding the value of the numerical coefficient of \(h^ak^bl^c.h'^{\alpha}k'^{\beta}l'^{\gamma}\) in the integral \(I\). Now we know by what precedes that the value, say \(I_{\mu}\), of that part of \(I\) which is of the \(\mu\)th order in the two sets \(h\), \(k\), \(l\); \(h'\), \(k'\), \(l'\) respectively is a rational function of \(rt\) and \(s\); and we may accordingly write
\[I_{\mu}=As^{\mu}+Bs^{\mu-2}.\theta+Cs^{\mu-4}.\theta^2+\ldots,\]
where
\[s=hh'+kk'+ll',\]
and
\[\theta=(h^2+k^2+l^2)(h'^2+k'^2+l'^2)=\rho\rho'.\]
When \(A\), \(B\), \(C\), \(\ldots\) are determined, the problem is virtually solved, and we shall then know the coefficient of
\[h^ak^bl^c.h'^{\alpha}k'^{\beta}l'^{\gamma}\]
by mere binomial expansions.

Since
\[\left(\frac{d}{dh}\right)^2+\left(\frac{d}{dk}\right)^2+\left(\frac{d}{dl}\right)^2,\]
say \(\nabla\), operating on the whole of \(I\) gives the result zero, the same must obviously be true for each part \(I_{\mu}\).

Now \(\nabla s^p\) is obviously equal to
\[(p^2-p)\rho's^{p-2},\]
and
\[\nabla\theta^q=2q(2q+1)\rho'\theta^{q-1};\]
for
\[\begin{aligned} \Sic{22}\frac{d^2}{dh^2}(h^2+k^2+l^2)^q&=\Sigma\frac{d}{dh}\{2qh(h^2+k^2+l^2)^{q-1}\} \\ &=\Sigma\{2q\rho^{q-1}+4q(q-1)\rho\Sic{23}.\rho^{q-2}\} \\ &=\{6q+4q(q-1)\}\rho^{q-1}. \end{aligned}\] \NFolio{S3}{43}Also
\[\nabla s^p\rho^q-\rho^q\nabla s^p-s^p\nabla\rho^q=2pq\Sigma\left(\frac{d}{dh}s\frac{d}{dh}\rho\right)s^{p-1}.\rho^{q-1}=4pqs^p.\rho^{q-1}.\]
Therefore
\[\nabla s^p\theta^q=(p^2-p)s^{p-2}\rho^q\rho'^{q+1}+(4pq+4q^2+2q)s^p.\rho^{q-1}.\rho'^q,\]
or
\[\begin{aligned} \nabla s^{\mu-2j}\theta^j=(\mu-2j)(\mu-2j-1)s^{p-2}(\rho\rho')^j\rho'& \\ +2j(2\mu-2j+1)s^p(\rho\rho')^{j-1}.\rho'&. \end{aligned}\]
Hence, equating to zero the coefficients of the different combinations of \(\rho\), \(\rho'\), \(s\), we easily obtain by writing for \(j\) successively 0, 1, 2, 3, \(\ldots\),
\[\begin{matrix} \mu(\mu-1)A+2(2\mu-1)B=0, \\ (\mu-2)(\mu-3)B+4(2\mu-3)C=0, \\ (\mu-4)(\mu-5)C+6(2\mu-5)D=0, \\ \hdotsfor{1} \end{matrix}\]
\[\begin{matrix} B=-\frac{\mu(\mu-1)}{2(2\mu-1)}A, \\ C=\frac{\mu(\mu-1)(\mu-2)(\mu-3)}{2.4(2\mu-1)(2\mu-3)}A, \\ D=-\frac{\mu(\mu-1)(\mu-2)(\mu-3)(\mu-4)(\mu-5)}{2.4.6(2\mu-1)(2\mu-3)(2\mu-5)}A, \\ \hdotsfor{1} \end{matrix}\]

To find the value of \(A\), I observe that when \(k=0\), \(l=0\), \(k'=0\), \(l'=0\), and \(h'=h\), \(I_{\mu}\) becomes
\[(A+B+C+\ldots)h^{2\mu}.\]
But in that case, taking the radius of the sphere equal to unity, \(I\) becomes the surface-integral of \(\frac{1}{1-2hx+h^2}\), and is equal to
\[2\pi\int_{-1}^{1}\frac{dx}{1-2hx+h^2}=\frac{2\pi}{h}\log\left(\frac{1+h}{1-h}\right)=4\pi\left(1+\frac{h^2}{3}+\ldots\frac{h^{2\mu}}{2\mu+1}+\ldots\right).\]
Therefore
\[A+B+C+\ldots=\frac{4\pi}{2\mu+1},\]
or
\[S_{\mu}A=\frac{4\pi}{2\mu+1},\]
where
\[\begin{aligned} S_{\mu}=1&-\frac{\mu(\mu-1)}{2(2\mu-1)}+\frac{\mu(\mu-1)(\mu-2)(\mu-3)}{2.4.(2\mu-1)(2\mu-3)} \\ &-\frac{\mu(\mu-1)(\mu-2)(\mu-3)(\mu-4)(\mu-5)}{2.4.6.(2\mu-1)(2\mu-3)(2\mu-5)}\ldots. \end{aligned}\]

This series admits of summation. And I find
\[\begin{aligned} &S_1=1,\quad S_2=\frac{2}{3},\quad S_3=\frac{2}{5},\quad S_4=\frac{8}{35},\quad S_5=\frac{8}{63},\quad S_6=\frac{16}{3.7.11}, \\ &S_7=\frac{16}{3.11.13},\quad S_8=\frac{128}{3.11.13.15},\quad S_9=\frac{120}{5.11.13.17}\Sic{24}, \\ &S_{10}=\frac{256}{11.13.17.19}\ldots, \end{aligned}\] \NFolio{S3}{44}and in general
\[S_{2m}=\frac{2.4.6\ldots(2m)}{(2m+1)(2m+3)(2m+5)\ldots(4m-1)}\]
and
\[S_{2m+1}=\frac{2m+1}{4m+1}S_{2m};\]
that is to say, \(S_{\mu}\) is the reciprocal of the coefficient of \(h^{\mu}\) in \((1-2h)^{-\frac{1}{2}}\).

Hence the values of \(A\), \(B\), \(C\) \(\ldots\) in \(I_{\mu}\) are completely determined, and \(I_{\mu}\), and consequently the value of the complete integral of
\[\iint dS\left\{\left(\frac{d}{dx}\right)^a\left(\frac{d}{dy}\right)^b\left(\frac{d}{dz}\right)^c.\frac{1}{r}\right\}\left\{\left(\frac{d}{dx}\right)^{\alpha}\left(\frac{d}{dy}\right)^{\beta}\left(\frac{d}{dz}\right)^{\gamma}.\frac{1}{r}\right\},\]
is known for all values of \(a\), \(b\), \(c\); \(\alpha\), \(\beta\), \(\gamma\)---and this by a method which is applicable step by step to any number of variables, provided in place of \(\frac{1}{r}\) we write \(\frac{1}{r^{n-2}}\) when \(n\) exceeds 2, and \(\log r\) when \(n=2\), and consider \(dS\) to be the element of what in \(n\) dimensions corresponds to a spherical surface in three-dimensional space.

The method employed, of first using two Laplacian operators in combination to determine one property of the form under investigation and then a single one of them to act on the form thus partially determined, reminds one very much of the method for obtaining invariants of given orders from their two general partial differential equations. Combined, these two equations express the law of isobarism; then, assuming the isobarism, a single one of the two serves to determine the special values of the coefficients. The analogy between that process and the one here employed seems to me to be exact, although the subject-matter is so very unlike in the two problems---and is the more interesting on that very account.

The bipotential in the case where the two points of \emph{prise} are both internal being known under the form \(F\left(\frac{rr'}{a^2},\cos\alpha\right)\), where \(a\) is the radius of the sphere, its value for the case where these points are both external, and for the case where they are one internal and the other external, may be assigned without any further calculation as follows:---

1. Suppose \(r\) greater than the radius of the sphere, but \(r'\) less. We know \emph{à priori} from the result previously obtained (and stated in a footnote), that the bipotential for this case is of the form \(\frac{1}{r}G\left(\frac{r'}{r},\cos\alpha\right)\). Now in place of \(r\), \(r'\) substitute \(a\), \(\frac{ar'}{r}\); then the bipotential becomes \(\frac{1}{a}G\left(\frac{r'}{r},\cos\alpha\right)\).

\NFolio{S3}{45}But we may by an easily justifiable application of the principle of continuity now regard \(a\) \(\left(\text{as well as }\frac{ar'}{r}\right)\) as the distance of an internal point from the centre. Hence we have
\[\frac{1}{a}G\left(\frac{r'}{r},\cos\alpha\right)=F\left(\frac{r'}{r},\cos\alpha\right),\]
or
\[\frac{1}{r}G\left(\frac{r'}{r},\cos\alpha\right)=\frac{a}{r}F\left(\frac{r'}{r},\cos\alpha\right),\]
which is the value of the bipotential of a spherical surface cut by the line of \emph{prise}, \(r\) being the distance of the external point of \emph{prise} from the centre.

2. Suppose \(r\) and \(r'\) to be each greater than the radius, and \(r>r'\); we know the bipotential is of the form \(H\left(\frac{rr'}{a^2},\cos\alpha\right)\). For \(r\), \(r'\) substitute respectively \(a\), \(\frac{rr'}{a}\). Then we may regard the case as that of an exterior and interior point of \emph{prise}, and consequently from the last case we have
\[H\left(\frac{rr'}{a^2},\cos\alpha\right)=\frac{a^2}{rr'}F\left(\frac{a^2}{rr'},\cos\alpha\right).\]

If we compare the two expressions
\[F\left(\frac{rr'}{a^2},\cos\alpha\right)\text{ and }\frac{a^2}{rr'}F\left(\frac{a^2}{rr'},\cos\alpha\right)\]
respectively applicable to two internal and two external points of \emph{prise}, it will easily be seen that it leads to the following theorem. Let there be two concentric spheres, and let any two radii cut the first and second surfaces in the points \(P\), \(Q\) and \(P'\), \(Q'\) respectively; then the bipotential of the first surface with respect to \(P'\), \(Q'\) as the points of \emph{prise}, is to the bipotential of the second surface with respect to \(P\), \(Q\) as the points of \emph{prise} in the ratio of the squares of the radii of the two surfaces to each other.

This is a theorem of precisely the same kind as Ivory's for the comparison of the attractions (or, if we please, the potentials) of two confocal ellipsoids in the particular case when they become two concentric spheres, and may be verified by precisely the same geometrical method. For we have only to divide the two spherical surfaces into corresponding elements \(m\), \(m'\) by radii drawn in all directions to meet the two surfaces, and it is evident that we shall have the distances \(mP'\) and \(m'P\) equal, as also \(mQ'\) and \(m'Q\). And, moreover, the ratio of any two corresponding elements \(m\), \(m'\) will be as the square of the radii, which evidently establishes the theorem in question. It may further be noticed that the relations between the bipotentials in \NFolio{S3}{46}the three several cases considered may be deduced from the fact that each such radical as
\[\frac{1}{\surd(1-2hx-2ky-2lz+h^2+k^2+l^2)},\]
where \(h^2+k^2+l^2\) is greater than unity, may be put under the form
\[\frac{1}{\surd(h^2+k^2+l^2)}\frac{1}{\surd(1-2h_1x-2k_1y-2l_1z+h_1^2+k_1^2+l_1^2)},\]
where \(h_1\), \(k_1\), \(l_1\) and \(h\), \(k\), \(l\) are the coordinates of two points the inverses (or electrical images) of each other in regard to the origin, and consequently \(h_1^2+k_1^2+l_1^2\) less than unity. This is going to the heart of the matter. So I may observe that if we would go to the root of the relation between positive- and negative-degreed solid spherical harmonics, the more logical mode of proceeding is not (as is usually done) to infer this by a lengthy \emph{à posteriori} process, but immediately from the fact that since
\[\frac{1}{\surd\{(x^2+y^2+z^2)-2(hx+ky+lz)+(h^2+k^2+l^2)\}}\]
is nullified by the operator
\[\left(\frac{d}{dx}\right)^2+\left(\frac{d}{dy}\right)^2+\left(\frac{d}{dz}\right)^2,\]
so also must the same operator nullify the radical
\[\frac{1}{\surd\{1-2(hx+ky+lz)+(h^2+k^2+l^2)(x^2+y^2+z^2)\}}.\]

Before proceeding further, I ought to observe that \(I_\mu\) in the above series for the bipotential may easily be shown to be \(\frac{4\pi}{2\mu+1}\) multiplied into the coefficient of \(t^\mu\) in the expansion of \(\frac{1}{\surd(1-2st+\theta t^2)}\)\Fn{\(s\), it will be remembered, is \(hh'+kk'+ll'\), and \(\theta\) is the product \((h^2+k^2+l^2)(h'^2+k'^2+l'^2)\). The statement in the text follows as a consequence from the fact that \((1-2st+\theta t^2)^{-\frac{1}{2}}\) obeys Laplace's law, and, when expanded according to powers of \(t\), is of the form found for \(I_\mu\), and must consequently be identical with it to a factor \emph{près}, that factor being a function of \(\mu\), whose value is easily found by making \(h=h'\) and \(k\), \(l\); \(k'\), \(l'\) each zero. In like manner it may be shown that in higher space of \(n\) dimensions the corresponding value of \(I_\mu\) is a function of \(\mu\) multiplied by the coefficient of \(t^\mu\) in \(\{1-2t\Sigma hh'+\Sigma(h^2)\Sigma(h'^2)t^2\}^{1-\frac{1}{2}n}\); and [writing \(m\) for \(\mu\)] I find that this function, say \(\phi(m, n)\), (as will be shown in a sequel to this paper) is always a rational function in \(m\), containing in the denominator, when \(n\) is odd, one factor of the form \(2m+j\), all the others being of the form \(m+i\)---and when \(n\) is even, factors all of the form \(m+i\). Whatever the form of these linear factors had been for even numbers, we could see \emph{à priori} that the Bipotential for space of even dimensions could contain only algebraic and inverse circular or logarithmic functions. But as regards the case of space of odd dimensions, the fact of there being no factors except of the form \(m+i\), \(2m+j\), is prepotent in determining the form of the result. For space of two dimensions the Bipotential does not appear readily to yield to summation in finite terms. Thus at one blow the theory of spherical harmonics has been extended to “globoidal” harmonics in general; and the chief cases of statical distribution of electricity heretofore solved may be regarded as virtually solved \emph{mutatis mutandis} for space of any number of dimensions, of course with the proviso that the law of attraction (in consonance with the hypothetical principle of force-emanation to which the English school of physicists seem to be returning) is always to be supposed to vary\Sic{25} as the \((i-1)\)th power of the distance in space of \(i\) dimensions. \NPar The actual expression for \(\phi(m, n)\) when \(n\) is 3 we know is \(\frac{4\pi}{2m+1}\). In general when \(n\) is any other odd number, I find that its value is \[\frac{2(2\pi)^{\frac{n-1}{2}}}{(2m+n-2)(m+n-3)(m+n-4)\ldots\left(m+\frac{n-1}{2}\right)}.\] As this expression may be split up into partial fractions, it is obvious that the value of the Bipotential may be expressed by means of the sum of integrals of the form \[\int_\infty^1\frac{u^jdu}{\{\surd(u^2+Au+B)\}^{n-2}},\] and one of the form \[\int_\infty^1\frac{du}{\{\surd(u^4+Au^2+B)\}^{n-2}};\] so that it involves no transcendents of a higher order than an ordinary elliptic function. I think also that it follows from the limits to the value of \(j\) that the other integrals are mere algebraical functions. The less interesting case when \(n\) is an even number (being very much pressed for time and within twenty-four hours of steaming back to Baltimore) I have not taken the trouble to work out in detail. \NPar The determination of the Bipotential constitutes in itself a vast accession to the theory of definite integrals, and promises to be fruitful in yielding whole new families of such when subjected to the usual processes performed under the sign of integration. But does the theory stop here? The success of my method for the Bipotential depends solely upon the discovery that, as regards internal points of \emph{prise}, it may be regarded as a function of only two variables, \(rr'\) and \(\cos\omega\). Now a Tripotential will obviously at first sight be a function of not more than six variables, viz. the three quantities \(r\), \(r'\), \(r''\) and the cosines of the angles between them; but it becomes a question whether this number also may not be reduced to be less than six, themselves simple functions of the six parts of a tetrahedron; and so for a multipotential of any order the question arises, Is it a function of \(\frac{1}{2}m(m+1)\) quantities or of a smaller number? and if so, of what number of what variables?}; or, in other words, \NFolio{S3}{47}if the distances from the centre of a spherical surface of two points \emph{in the interior} be \(r\), \(t\), and the angle which the line joining them subtends at the centre be \(\omega\), then [for a sphere of radius \(c\)] the value of the bipotential of the surface at this point-pair is the elliptic integral
\[\Sic{26}\int_0^{\frac{\surd(rt)}{c}}\frac{4\pi dx}{\surd(1-2x^2\cos\omega+x^4)},\]
which I take leave to call the Cardinal Theorem of Spherical Harmonics; for it is the theorem from which spring all the properties relating to the “surface-integral” of the product of any two rational forms of Laplace's coefficients.

Since every spherical harmonic of integral degree is a linear function of the differential derivatives of \((x^2+y^2+z^2)^{-\frac{1}{2}}\), the whole theory of the diplospherical-harmonic-surface integral is contained in the annexed equation, \NFolio{S3}{48}which springs immediately from the expression found above for the bipotential of a spherical surface at two internal points (slightly modified by taking \(-h\), \(-k\), \(-l\); \(-h'\), \(-k'\), \(-l'\) for the coordinates of the points) by means of the simple and familiar principle that any differential derivative with respect to \(x\), \(y\), \(z\) of a function of \(x\), \(y\), \(z\) is identical with what the corresponding derivative with respect to \(h\), \(k\), \(l\) of the like function of \(x+h\), \(y+k\), \(z+l\) becomes when \(h\), \(k\), \(l\) are made to vanish.

Let \(U\) stand for \(u^4-2u^2\Sigma hh'+\Sigma h^2.\Sigma h'^2\), and let
\[V(h, k, l; h', k', l')=\int_\infty^1\Phi\left(\frac{d}{dh}, \frac{d}{dk}, \frac{d}{dl}\right)\Psi\left(\frac{d}{dh'}, \frac{d}{dk'}, \frac{d}{dl'}\right)\frac{du}{\surd U},\]
where \(\Phi\) and \(\Psi\) are forms of function which denote series, whether finite or infinite, containing only positive integer powers of the variables. Then, if \(\rho=(x^2+y^2+z^2)^{-\frac{1}{2}}\) and \(dS\) is the element of a spherical surface of unit radius, the complete integral
\[\iint dS\left\{\Phi\left(\frac{d}{dx}, \frac{d}{dy}, \frac{d}{dz}\right)\rho\Psi\left(\frac{d}{dx}, \frac{d}{dy}, \frac{d}{dz}\right)\rho\right\}=4\pi V(0, 0, 0; 0, 0, 0).\]

When \(\Phi\) and \(\Psi\) are homogeneous forms of function, each of the degree \(i\), if we write
\[T=1-2\Sigma hh'+\Sigma h^2.\Sigma h'^2,\]
and make
\[\Omega(h, k, l; h', k', l')=\Phi\left(\frac{d}{dh}, \frac{d}{dk}, \frac{d}{dl}\right)\Psi\left(\frac{d}{dh'}, \frac{d}{dk'}, \frac{d}{dl'}\right)\frac{1}{\surd T},\]
the value of the corresponding harmonic surface integral becomes
\[\frac{4\pi}{2m+1}\Sic{27}\Omega(0, 0, 0; 0, 0, 0).\]

I am not aware that a rule for finding such integral so simple in form and of such absolute generality in operation as the one above has been given before; the interesting rule furnished by Professor Clerk Maxwell, \emph{Electricity and Magnetism} (vol. \textsc{i}. p. 170), assumes that \(\Phi\) and \(\Psi\) have been each reduced to the form of the product of linear functions of \(\frac{d}{dx}\), \(\frac{d}{dy}\), \(\frac{d}{dz}\)---a reduction which cannot practically be effected, as it involves the solution of systems of equations of a high order---not, however, so high as might at first sight be inferred from Professor Maxwell's statement that, for the case of \(i\) factors, it depends on the solution of a system of \(2i\) equations of the \(i\)th degree, as the equations referred to (evidently those obtained by the use of the method of indeterminate coefficients in its crude form) would be of a special character: thus, for example, when \(i=2\), the order of the system of the four quadratic equations sinks down from \(4.2^3\) or 32 (its value in the general case) to be only 3, as will presently be seen.

\NFolio{S3}{49}The method of poles for representing spherico-harmonics, devised or developed by Professor Maxwell, really amounts to neither more nor less than the choice of an apt canonical form for a ternary quantic, subject to the condition that the sum of the squares of its variables (here differential operators) is zero; and I am quite at a loss to understand how it can at all assist “in making the conception of the general spherical harmonic of an integral degree perfectly definite,” or what want of definiteness apart from the use of this canonical form can be said to exist in the subject.

Since \(\left(\frac{d}{dx}\right)^2+\left(\frac{d}{dy}\right)^2+\left(\frac{d}{dz}\right)^2\) retains its form when any orthogonal linear substitutions are impressed on \(x\), \(y\), \(z\), we recognize \emph{à priori} that a harmonic distribution on the surface of a sphere is invariantive in the sense that it bears no intrinsic relation to the particular set of axes which may happen to be used to express the value of the harmonic at each point of the surface; and the great merit, it seems to me, of Professor Maxwell's beautiful conception of harmonic poles is that it puts this fact in evidence: for it is easy to see at a glance, from the use of successive linear operators, that the harmonic at any variable point on the surface for any given degree (\(n\)) will depend in an absolutely determinate manner (save as to an arbitrary constant factor) on the cosines of the arcs joining it with \(n\) arbitrarily assumed fixed points on the sphere, and of the arcs joining those \(n\) points with one another (being in fact a symmetrical function of each of the two sets of cosines), so that intrinsic poles are substituted for extrinsic Cartesian axes. I am a little surprised that this distinguished writer should not have noticed that there is always one, and only one, \emph{real} system of poles appertaining to any given harmonic, and that to find this system it is not necessary, as he has stated, to employ a system of \(n\) equations each of the order \(2n\), but one single equation of that order. For calling \(\frac{d}{dx}\), \(\frac{d}{dy}\), \(\frac{d}{dz}\) by the names \(\xi\), \(\eta\), \(\zeta\), then any given harmonic of the \(n\)th degree may be reduced by the use of mere linear equations to the form \((\xi, \eta, \zeta)^n\frac{1}{r}\), and the problem to be solved in order to find its poles is the purely algebraical one of converting the quantic
\[(\xi, \eta, \zeta)^n+\Lambda(\xi^2+\eta^2+\zeta^2),\]
where \(\Lambda\) is a quantic of the order \((n-2)\), into a product of linear factors. Now this again is merely the problem of finding a pencil of rays that shall pass through the intersections of the curve \((\xi, \eta, \zeta)^n\) with the curve \((\xi^2+\eta^2+\zeta^2)\); that is to say, any dispersal of the \(2n\) intersections into \(n\) sets of two each will give a system of \(n\) polar factors in Professor Maxwell's problem. We have therefore only to find the values of \(\xi:\eta:\zeta\) in the two simultaneous equations \((\xi, \eta, \zeta)^n=0\), \(\xi^2+\eta^2+\zeta^2=0\), and this leads to a resolving equation \NFolio{S3}{50}of the \(2n\)th order. From the form of the second equation we see that the values \(x:y:z\Sic{28}\) are \emph{all imaginary}; consequently there will be one, and but one, system of real rays, that is, real polars corresponding to the distribution of the \(2n\) roots of the resolving equation into \(n\) \emph{conjugate pairs}. The remaining systems (there are in all \(1.3.5\ldots(2n-1)\) of them) will each contain imaginary elements, so that all or some of the poles become imaginary.

In the case of \(n=2\), the problem becomes the familiar one of finding the principal axes of a cone of the second order; and instead of employing a biquadratic resolvent we make the discriminant of \((\xi, \eta, \zeta)^2+(\xi^2\Sic{29}+\eta^2+\zeta^2)\) vanish, which of course only requires the solution of a cubic equation; but as subsequently (when the pair is to be divided into its elements) a new quadratic surd is introduced, we are virtually solving a biquadratic, in accordance with the general rule that, to find the poles of a spherical harmonic of the degree \(n\), it is necessary to solve an equation of the degree \(2n\).

To put the coping-stone to Professor Clerk Maxwell's method of poles, I think it would be desirable to find an intrinsic definition of spherical harmonics to correspond with their representation referred to intrinsic axes: I mean we ought to be able to dispense with the Laplacian operator altogether, and to define a Harmonic with sole reference to some algebraical or geometrical (but certainly not physical) condition which it satisfies in regard to its poles. With all possible respect for Professor Maxwell's great ability, I must own that to deduce purely analytical properties of spherical harmonics, as he has done, from “Green's theorem” and the “principle of potential energy” (\emph{Electricity and Magnetism}, vol. \textsc{i}. p. 168), seems to me a proceeding at variance with sound method, and of the same kind and as reasonable as if one should set about to deduce the binomial theorem from the law of virtual velocities, or make the rule for the extraction of the square root flow as a consequence from Archimedes' law of floating bodies.

\NFolio{S3}{51}\Head{POSTSCRIPT. NOTE ON SPHERICAL HARMONICS.}
The value of \(\phi(m, n)\) is stated inaccurately in the long footnote at pp. \EdPage{\Pp{S3-46}{46}, \Pp{S3-47}{47}}. If
\[\Omega_i=\frac{(2\pi)^i}{1.3.5\ldots(2i-1)}\]
and
\[R=\surd(1-2\Sigma hh'.t^2+\Sigma h^2.\Sigma h'^2.t^4)\]
then I find
\[\phi(m, 2i+1)=\frac{(2i-1)\Omega_i}{2m+2i-1};\]
and accordingly the Bipotential in space of \(2i+1\) dimensions is
\[\int_1^0\frac{\Omega_idt^{2i-1}}{R^{2i-1}}.\]
Also I find that in space of \(2i+2\) dimensions the prospherical Bipotential is
\[\frac{2\pi^i}{1.2.3\ldots i}\Sic{30}\int_1^0\frac{dt^i}{(1-2\Sigma hh'.t+\Sigma h^2.\Sigma h'^2.t^2)^i}.\]

The above results may be extended to general quadric surfaces and prosurfaces. Thus, for example, if an indefinitely thin ellipsoidal shell be contained between two concentric surfaces, the equation to one of which is \(G(x, y, z)=1\), where \(G\) is a general quadric, and if the squared density at \(x\), \(y\), \(z\) is the reciprocal of
\[G(x-h, y-k, z-l).G(x-h', y-k', z-l'),\]
then the mass of the shell divided by its volume is
\[\int_1^0\frac{dt}{\surd(1-At^2+Bt^4)},\]
where
\[A=\Sigma\left(h\frac{d}{dx}\right).\Sigma\left(h'\frac{d}{dx}\right)G(x, y, z),\]
and
\[B=G(h, k, l).G(h', k', l').\]

It is further noticeable that if \(F\) and \(G\) are contravariantive forms, each numerator of the fractions expressing the differential derivatives of \(\frac{1}{\surd\{G(x, y, z)\}}\) is nullified by the operator
\[F\left(\frac{d}{dx}, \frac{d}{dy}, \frac{d}{dz}\right);\]
and conversely, every rational integer function of \(x\), \(y\), \(z\) so nullifiable is a linear function of such numerators. And so in general the Theory of Spherical and Prospherical Harmonics merges in a theory of Conicoidal and Proconicoidal Harmonics.

\UnitStart{6}{PAPER 6}{6. On the Fundamental Invariants of the Binary Form of the Eighth Degree}
\NFolio{S3}{52}\PaperTitle{On the Fundamental Invariants of the Binary Form of the Eighth Degree}
\SourceLine{\emph{Comptes Rendus}, \textsc{lxxxiv}. (1877), pp. 240--244, 532--534.}
It is known that the number of linearly independent invariants of order \(j\) belonging to a binary form of degree \(i\) is the difference between two numbers. The larger is the number of ways of representing \(\frac{ij}{2}\) as the sum of \(j\) numbers (with repetitions at will) chosen from the numbers 0, 1, 2,\(\ldots\), \(i\); the other is the number of ways of forming \(\frac{ij}{2}-1\) by the same rule.

Thus the number of invariants of order \(n\) belonging to the binary form of degree 8 is the difference between two \emph{denumerants}, one for the system
\[\begin{aligned} y+2z+3t+4u+5v+6w+7\rho+8\sigma&=4n,\\ x+y+z+t+u+v+w+\rho+\sigma&=n; \end{aligned}\]
and the other for the system
\[\begin{aligned} y+2z+3t+4u+5v+6w+7\rho+8\sigma&=4n-1,\\ x+y+z+t+u+v+w+\rho+\sigma&=n. \end{aligned}\]

The denumerant of an equation or of a system of simultaneous equations in integers is understood to mean the number of solutions that the equation or system admits in integers.

Now I have proved elsewhere that the denumerant of any system of simultaneous equations can always be expressed by means of simple denumerants, that is, denumerants each belonging to a single equation, and it will be found without difficulty that the difference between the two denumerants in question is the coefficient of \(t^n\) in the generating function
\[G=\frac{1+t^8+t^9+t^{10}+t^{18}}{(1-t^2)(1-t^3)(1-t^4)(1-t^5)(1-t^6)(1-t^7)}.\tag{1}\]

\NFolio{S3}{53}This result agrees perfectly with the expression given by Mr. Cayley in his \emph{Second Memoir on Quantics}, that is,
\[\frac{(1-x)(1+x-x^3-x^4+x^6+x^7+x^8+x^9+x^{10}-x^{12}-x^{13}+x^{15}+x^{16})}{(1-x^2)^2(1-x^3)^2(1-x^4)(1-x^5)(1-x^7)};\]
for a very simple algebraic calculation will show that these two generating functions are identical in value.

From the form given to \(G\) in equation (1), we can at once draw the following consequences, which I shall henceforth call \emph{principles}, if I have occasion to refer to them:

(1) There are invariants of the binary octavic of orders 2, 3, 4, 5, 6, 7, which I call the \emph{primary invariants}.

(2) There are four invariants of orders 8, 9, 10, 18, say \(x\), \(y\), \(z\), \(\theta\), such that every other invariant can be expressed as a linear function of \(x\), \(y\), \(z\), \(\theta\), the coefficients and the constant term of this function being rational integral functions of the primary invariants.

(3) It will be impossible to form any linear equation of the kind just described between \(x\), \(y\), \(z\), \(\theta\).

(4) \(x\), \(y\), \(z\) will be independent of one another. As for \(\theta\), there are two possibilities to consider: either it is independent of \(x\), \(y\), \(z\), or we can take any linear function of \(xz\) and \(y^2\) for its value.

I shall prove that the latter possibility must be rejected, that is, that there really is a fundamental invariant of order 18, so that the complete system of invariants will consist of six, which I call \emph{primary}, of orders 2, 3, 4, 5, 6, 7, and five of orders 0, 8, 9, 10, 18, which I shall call \emph{secondary}, for we must never forget that the constant 1 is an invariant of degree zero.

Let us henceforth treat the primary invariants as constants; this will make the language of this paper much simpler.

Suppose that \(y^2\), \(zx\) cannot separately be expressed as linear functions of \(x\), \(y\), \(z\), 1. Since for any given \(x\), \(y\), \(z\) we may substitute \(ax+b\), \(cy+d\), \(ez+fx+g\), it is easy to see that we can set up the following equations between \(x\), \(y\), \(z\):
\[xz-y^2=T\tag{2}\]
\[x^2=Ax+By+Cz+D\tag{3}\]
\[xy=A'x+B'y+C'z+D'\tag{4}\]
\[yz=L'x+M'y+N'z+P'\tag{5}\]
\[z^2=Lx+My+Nz+P,\tag{6}\]
\NFolio{S3}{54}where you will notice that we have removed the term \(xz\) or \(y^2\) from the equation for \(z^2\) by means of the arbitrary term \(\lambda x\), which we can add to \(z\). Let us multiply
\[\begin{array}{lll} \text{(2)} & \text{by} & x\text{ and }z,\\ \text{(3)} & & y,\\ \text{(4)} & & x\text{ and }z,\\ \text{(5)} & & x\text{ and }z,\\ \text{(6)} & & y. \end{array}\]

It is easy to see that by making the appropriate dialytic eliminations we shall get five linear equations between \(x\), \(y\), \(z\), \(xz\), \(y^2\), 1. Moreover, in each of these equations the coefficient of \(xz\) must equal that of \(y^2\); for otherwise, on combining it with (2), we should find \(xz\) and \(y^2\) to be linear functions of \(x\), \(y\), \(z\), contrary to the hypothesis. Thus each of these five equations must be an identity and will therefore give five relations among the coefficients, so that one might expect to find twenty-five such relations; but on doing the calculation one finds that only eleven are independent, which I write as follows:

(1) The group \(B'=A\), \(C'=B\), \(L'=M\), \(M'=N\), \(N'=A'\); so that we may substitute the letters
\[\begin{matrix} A, & B, & C,\\ K, & A, & B,\\ M, & N, & K,\\ L, & M, & N, \end{matrix}\]
for
\[\begin{matrix} A, & B, & C,\\ A', & B', & C',\\ L', & M', & N',\\ L, & M, & N, \end{matrix}\]
respectively.

There will also be a group of five equations, as follows:
\[D=BK-CN\tag{12}\]
\[P=MK-AL\tag{13}\]
\[D'=CM-AK\tag{14}\]
\[P'=LB-NK\tag{15}\]
\[T=CL-K^2\tag{16}\]
and finally
\[CL-AN=0.\tag{17}\]

\NFolio{S3}{55}But we can get another identical equation by multiplying (2) by \(xz\), (3) by (6), and (4) by (5); for we have
\[xzT=x^2.z^2-xy.yz.\]
The five relations that result will be independent of one another, but one of them will merely repeat (16). The four that remain are all new and may be written
\[2(KBM-CMN-ALB+ANK)=0\tag{18}\]
\[LB^2-2KNB+CN^2+AT=0\tag{19}\]
\[CM^2-2AKM+LA^2+NT=0\tag{20}\]
\[2(BM-AN)T=0.\tag{21}\]

Thus we have
\[\text{either }T=0,\quad\text{or }BM=AN.\]

If \(BM=AN\), then by combining this with (18) and (19) we get \(AT=0\), and by combining it with (18) and (20) we get \(NT=0\). Hence
\[\text{either }T=0,\quad\text{or }A=0,\quad N=0,\quad\text{and }BM=0.\]
But if
\[N=0\text{ and }B=0,\quad D=0,\]
and if
\[A=0\text{ and }M=0,\quad P=0.\]
Hence
\[\text{either }T=0,\quad\text{or }A=0,\quad B=0,\quad D=0,\quad\text{or }N=0,\quad M=0,\quad P=0.\]
So we have
\[xz=y^2,\quad\text{or }x^2=Cz,\quad\text{or }z^2=Lx;\]
but each of these equations is inadmissible. The hypothesis that \(\theta\) is not independent is therefore false, and we have established that the \emph{secondary} invariants of the binary octavic are of orders
\[0, 8, 9, 10, 18.\]

I add that to reach the \emph{principles} that led to this result we need rely on nothing more than the very form of the generating function together with the intuitive truth that every combination of invariants is itself an invariant.

\ShortRule
Because of an error that crept into Mr. Cayley's \emph{Second Memoir on Quantics}, in his explanation of what follows from the generating function for covariants of forms above the fourth degree and invariants of forms above the sixth, it has been thought (see Mr. Faà de Bruno's \emph{Théorie des formes binaires}, p. 150) that the theory itself is at fault and that the linear equations leading to this function cease to be independent after a certain point. I have looked closely into this question and have reached the \emph{certainty} that the contrary is true. \NFolio{S3}{56}Indeed, the independence of these equations follows from a very curious theorem I have discovered, a theorem of position rather than of arithmetic. Here it is. Take any three numbers \(i\), \(j\), \(w\), subject only to the condition that \(w\) is no greater than \(\frac{ij}{2}\). Form all the possible combinations of the numbers 0, 1, 2, \(\ldots\), \(i\) that give the sum \(w\). Let \(m\) be the number of these partitions, and call them \(P_1\), \(P_2\), \(\ldots\), \(P_m\).

Likewise form all the corresponding partitions with sum \(w-1\), let their number be \(\mu\), and call them \(\Pi_1\), \(\Pi_2\), \(\ldots\), \(\Pi_\mu\).

Notice that \(m\) can never be less than \(\mu\), because of the condition that \(w\) is no greater than \(\frac{ij}{2}\).

When any \(\Pi\), say \(\Pi_\lambda\), can be obtained from any \(P\), say \(P_l\), by diminishing one of the numbers that occur in it by one, I call \(\Pi_\lambda\) a derivative of \(P_l\), and otherwise a non-derivative.

Form a rectangle \(m\) by \(\mu\), and write the sums \(P\) at the heads of the columns and the sums \(\Pi\) beside the rows. Each place in the rectangle may then be said to have a longitude designated by a \(P\) and a latitude designated by a \(\Pi\). In each place whose latitude is a \emph{derivative} of its longitude, write any sign, a cross for example, and put zeros in all the other places. By a diagonal of a square \emph{matrix}, let us mean any combination of positions occupied by entries that occur together in its determinant. These diagonals fall, by the elementary rule for calculating determinants, into two classes, positive and negative. By an \emph{effective} diagonal we may further understand one in which no \emph{zero} occurs.

Now from the rectangle I have described form all possible \emph{complete} square matrices, that is, squares of \(\mu^2\) places. Some of them may have no effective diagonal at all, but it can be proved that there is always at least one with one or more diagonals. If there is only one effective diagonal, the determinant obviously cannot vanish; but if there are several, then I say that all the effective diagonals for a given determinant will have the same sign, so that if any positive values are assigned to the entries marked with crosses, the sum of the products corresponding to those diagonals cannot be zero. This very remarkable proposition is enough to prove the sufficiency of the rule Mr. de Bruno has called into question. To find the total number of covariants belonging to a given form of degree \(i\), of a given order \(j\) in the \NFolio{S3}{57}coefficients and a given degree \(k\) in the variables, one need only take the difference between two denumerants for two systems of two simultaneous equations, the constant terms being \(\frac{ij-k}{2}\) in one and \(\frac{ij-k}{2}-1\) in the other. As a consequence of this theorem, it is easy to prove that the total number of covariants of order \(j\) is simply the number of ways of forming the sum \(\frac{ij}{2}\) or \(\frac{ij-1}{2}\) with \(j\) of the numbers 0, 1, 2, 3, \(\ldots\), \(i\).

All these conclusions may perhaps be extended to \emph{systems} of binary forms.

For example, if we consider the case of only two binary forms, say of degrees \(i\) and \(i'\), and, for greater simplicity, ask for the \emph{total} number of covariants of order \(j\) in the coefficients of one of the two forms and \(j'\) in those of the other, this number will be the denumerant of the following system of three simultaneous equations in integers:
\[y+2z+3u+\ldots+it+\eta+2\zeta+\ldots+i'\tau=\frac{ij+i'j'+\epsilon}{2}\tag{1}\]
\[x+y+z+\ldots+t=j\tag{2}\]
\[\xi+\eta+\ldots+\tau=j'\tag{3}\]
where \(\epsilon\) is zero if \(ij+i'j'\) is even, and \(-1\) otherwise; and so in general for a system containing any number of forms.

The theorem that leads to the proof of the independence of the linear equations mentioned above can be put in the following more general form:

Let \(Q\) be any quantic in one or more sets of variables \(x\), \(y\), \(z\), \(\ldots\), \(x'\), \(y'\), \(\ldots\), \(x''\), \(y''\), \(\ldots\).

Take the emanant of this quantic with respect to \(\xi\), \(\eta\), \(\ldots\), \(\xi'\), \(\eta'\), \(\ldots\), \(\xi''\), \(\eta''\), \(\ldots\).

Substitute for \(\xi\), \(\eta\), \(\ldots\) any \emph{omnipositive} linear functions of \(x\), \(y\), \(z\ldots\), for \(\xi'\), \(\eta'\), \(\ldots\) any \emph{omnipositive} linear functions of \(x'\), \(y'\), \(\ldots\), and so get a new quantic exactly like \(Q\) in structure, but whose coefficients are linear functions of the coefficients of \(Q\). Then I say that these linear functions will necessarily be independent of one another. By an omnipositive linear function I mean, as will readily be understood, a linear function all of whose coefficients are quantities that are neither negative nor zero.

\UnitStart{7}{PAPER 7}{7. On an Algebraic Method for Finding the Complete Set of Fundamental Invariants and Covariants of a Binary Form and of Any Combination of Binary Forms}
\NFolio{S3}{58}\PaperTitle{On an Algebraic Method for Finding the Complete Set of Fundamental Invariants and Covariants of a Binary Form and of Any Combination of Binary Forms}
\SourceLine{\emph{Comptes Rendus}, \textsc{lxxxiv}. (1877), pp. 1113--1116, 1211--1213.}
I have completely solved this great problem of finding the complete system of fundamental invariants and covariants, which I shall henceforth call the radicals (\emph{Grundformen}), of a binary form or of any combination of binary forms, by a purely algebraic method drawn from the partial differential equation that every binary \emph{differentiant} must satisfy. By the word \emph{differentiant} I mean any rational function of the differences of the roots of a given binary form or, if there is more than one such form, of each of the given forms. By means of this equation I get a function, called the \emph{generating function} for the system, in the form of a rational fraction with a variable for each form in the given system. When this fraction is expanded so that all the powers of the variables in the resulting series have nonnegative exponents, the coefficient of each such power gives the number of linearly independent covariants or invariants whose degree and orders are equal, respectively, to the exponents of that power. To get the radicals (\emph{Grundformen}) of the system, we must write this function not in its reduced form but in such a way that the exponents in each factor of the denominator correspond to the degree and orders of an invariant or covariant that actually exists, as it is always possible to do. The exponents in the denominator will then correspond to the exponents, so to speak, of a radical belonging to what I call the \emph{class of primaries}.

The secondary radicals are found from the numerator of the generating function by applying a very simple rule of \emph{tamisage} to all the terms that appear there with positive coefficients. To make this clearer, I will give the generating function in four cases in which I can compare my results with those of Professor \NFolio{S3}{59}Gordan. In the first three cases the two methods agree perfectly; in the fourth, of the thirty radicals Mr. Gordan gives, twenty-eight appear in my result, the two missing ones having disappeared in the process called \emph{tamisage}. I have proved categorically that Mr. Gordan was mistaken in supposing these two forms to be fundamental; they must be, and in fact are, decomposable, that is, expressible as sums of combinations of lower radicals. Thus for a system of two forms of the fourth degree there are 7 fundamental quartic covariants and 5 of the sixth degree, not 8 and 6, as Mr. Gordan had thought. I have even determined the numerical coefficients in these two sums, so that not the slightest shadow of doubt remains about the correctness of this correction. That is the great advantage of the new method over the old. By Mr. Gordan's own admission, in using his method (the method of hyperdeterminants) one can never be absolutely sure that the forms taken to be fundamental really are. In my method, which distinguishes two classes of radicals, the primaries are seen at once, and the secondaries are found by \emph{sifting} (by a very simple numerical rule) a set of forms that appear together with the primaries.

(1) Let a single binary form of the fifth degree be given.

The generating function, in its canonical form, will be the fraction with denominator
\[(1-t^4)(1-t^8)(1-t^{12})(1-tv^5)(1-t^2v^6)(1-t^2v^2)\]
and numerator
\[\begin{aligned} 1+t^{18}&+(t^5+t^7+t^{11}+t^{13})v+(t^6+t^8+t^{10}+t^{12}+t^{16}-t^{20})v^2\\ &+(t^3+t^5+t^9+t^{11})v^3+(t^4+t^6+t^8+t^{10}+t^{14}-t^{18})v^4\\ &+(t^3+t^7+t^9-t^{19})v^5+(t^4-t^{14}-t^{16}-t^{20})v^6\\ &+(t^5-t^9-t^{13}-t^{15}-t^{17}-t^{19})v^7-(t^{12}+t^{14}+t^{18}+t^{20})v^8\\ &+(t^3-t^7-t^{11}-t^{13}-t^{15}-t^{17})v^9-(t^{10}+t^{12}+t^{16}+t^{18})v^{10}\\ &-(t^5+t^{23})v^{11}. \end{aligned}\]

The denominator immediately gives three invariants, 4, 0; 8, 0; 12, 0, and three covariants, 1, 5; 2, 6; 2, 2 (the first being the given form itself); these six forms are the primary radicals of the given form.

To find the secondary radicals, we apply the process of \emph{tamisage} to the forms with indices
\[\begin{gathered} 18, 0; 5, 1; 7, 1; 11, 1; 13, 1; 6, 2; 8, 2; 10, 2; 12, 2; 16, 2; 3, 3; 5, 3;\\ 9, 3; 11, 3; 4, 4; 6, 4; 8, 4; 10, 4; 14, 4; 3, 5; 7, 5; 9, 5; 4, 6; 5, 7; 3, 9. \end{gathered}\]

\NFolio{S3}{60}The rule of tamisage tells us to disregard the pairs 10, 2; 12, 2; 16, 2; 11, 3; 8, 4; 10, 4; 14, 4; 9, 5, because these pairs can be formed by adding lower pairs (adding the pairs \(f.g\), \(h.k\) gives the pair \((f+h).(g+k)\)). Seventeen pairs are left, which give the orders and degrees of the secondary radicals.

Here is the general rule for tamisage:

Suppose that by tamisage we have already found a certain number of irreducible pairs and come to a new pair \(i.j\) with coefficient \(\mu\). We find the number \(M\) of ways to form this last pair by adding the lower pairs to themselves or to one another. If \(M\) is less than \(\mu\), we shall have \((\mu-M)\) secondary radicals with indices \(i.j\); we count this pair \(\mu-M\) times and continue the tamisage as before. If \(\mu-M\) is zero or negative, there will be no secondary of type \(i.j\). In the latter case, the absolute value of the difference \(\mu-M\) will indicate that there are that many syzygetic relations, of degree \(i\) in the coefficients and \(j\) in the variables, between radicals of the two kinds.

In the case just treated, all the values of \(\mu\) are one. It follows from what we have done that the complete system of radicals contains twenty-three forms, which will be found to be identical with those Clebsch gives in his \emph{Traité sur les formes binaires}, p. 277.

(2) Take the binary form of the sixth degree. We find that the generating function is the fraction with denominator
\[(1-t^2)(1-t^4)(1-t^6)(1-t^{10})(1-t^2v^4)(1-t^2v^8)(1-tv^6)\]
and numerator
\[\begin{aligned} (1+t^{15})&+(t^3+t^5+t^7+t^8+t^{10}+t^{12})v^2\\ &+(t^4+t^5+t^6+t^7+t^8+t^9+t^{10}+t^{11}+t^{13}-t^{17})v^4\\ &+(t^3+t^4+2t^6+t^8+t^9+t^{11}-t^{16})v^6\\ &+(t^3+t^5+t^7-t^{13}-t^{15}-t^{17})v^8\\ &+(t^4-t^9-t^{11}-t^{12}-2t^{14}-t^{16}-t^{17})v^{10}\\ &+(t^3-t^7-t^9-t^{10}-t^{11}-t^{12}-t^{13}-t^{14}-t^{15}-t^{16})v^{12}\\ &-(t^5+t^{20})v^{16}-(t^8+t^{10}+t^{12}+t^{13}+t^{15}+t^{17})v^{14}. \end{aligned}\]

The tamisage will remove
\[6, 4; 8, 4; 10, 4; 11, 4; 13, 4; 8, 6; 9, 6; 11, 6; 7, 8.\]

There will therefore be seven primary radicals and nineteen secondaries, in all the twenty-six \emph{bildungen} given by Clebsch (\emph{Formen binären}, p. 296).

\NFolio{S3}{61}(3) Take the system of two binary forms, one quartic and the other quadratic. Using the variable \(T\) for the quadratic and \(t\) for the quartic, I find that the generating function, in its canonical form, has denominator
\[(1-t^2)(1-t^3)(1-T^2)(1-T^2t)(1-T^2t^2)(1-Tv^2)(1-tv^4)(1-t^2v^4)\]
and numerator
\[\begin{aligned} (1+T^3t^3)&+[(T+T^2)t+(T+T^2)t^2+(T^2-T^4)t^3]v^2\\ &+[Tt+Tt^2+(T-T^3)t^3-T^3t^4-T^3t^5]v^4\\ &+[(1-T^2)t^3-(T^2+T^3)t^4-(T^2+T^3)t^5]v^6-(Tt^3+T^4t^6)v^8. \end{aligned}\]

Here none of the terms in the numerator disappears in the tamisage, and there will be 8 primaries, 10 secondaries, 18 \emph{Grundformen} in all, in agreement with the results already found. (See \emph{Salmon's Lessons}, 3rd edition, p. 200.)

Finally, I shall consider the \emph{crucial} case, on which Mr. Gordan and I disagree, of two quartics. For brevity I shall give only the first half of the terms of the numerator. The rest of the terms (which have no effect at all on the result, since all the positive coefficients in this part, 25 in number, disappear in the \emph{tamisage}) can be found by the following rule: \emph{To each term in the first part there corresponds a term in the second part of the numerator such that the product of the two terms is} \(T^7.t^7.v^{14}\).

Now I say that the denominator of the generating function is
\[\begin{gathered} (1-T^2)(1-T^3)(1-t^2)(1-t^3)(1-Tt)(1-Tt^2)(1-tT^2)(1-Tv^4)\\ (1-T^2v^4)(1-tv^4)(1-t^2v^4), \end{gathered}\]
and that the first part of the numerator (the only part that has an effect) is
\[\begin{aligned} &(1+T^2t^2+T^4t^4)\\ &+[(Tt)+(T^2t+Tt^2)+(Tt^3+T^2t^2+T^3t)+(T^2t^3+T^3t^2)+T^3t^3]v^2\\ &+(Tt+Tt^2+T^2t+T^2t^2+T^3t^3+T^4t^3+T^3t^4-T^5t^4-T^4t^5-T^6t^4-T^4t^6)v^4\\ &+[(Tt+T^3+T^2t+Tt^2+t^3+T^2t^2-Tt^4-T^2t^3-T^3t^2-T^4t\\ &-Tt^5-2T^2t^4-3T^3t^3-2T^4t^2-T^5t-T^5t^2-2T^4t^3\\ &-2T^3t^4-T^2t^5-T^3t^5-T^5t^3)]v^6. \end{aligned}\]

After applying the \emph{tamisage} to the terms of the numerator, only the following triples will remain:
\[\begin{aligned} &2.2.0, 1.1.2, 2.1.2, 1.2.2, 1.3.2, 2.2.2, 3.1.2, 2.3.2, 3.2.2,\\ &1.1.4, 1.2.4, 2.1.4,\\ &1.1.6, 3.0.6, 0.3.6, 2.1.6, 1.2.6. \end{aligned}\]

\NFolio{S3}{62}Notice that the triples \(2.2.4\), \(2.2.6\) disappear, each being a sum of lower triples. There will thus be 17 secondary \emph{Grundformen} and 11 primary ones, making 28 in all.

I have also calculated the generating function for the form of the eighth degree, but it is too long to reproduce here. I have already given the part of this function that belongs to the invariants, in its canonical form, in the first of my two recent communications to the Academy.

The denominator is
\[(1-t^2)(1-t^3)(1-t^4)(1-t^5)(1-t^6)(1-t^7);\]
the numerator is
\[1+t^8+t^9+t^{10}+t^{18}.\]

I take this opportunity to correct an error in the communication I sent by telegraph. The primary invariant radicals will, as I observed, be 6 in number and of degrees 2, 3, 4, 5, 6, 7 in the coefficients; but there will be 3 secondaries, not 4, of degrees 8, 9, 10 respectively. The tamisage will remove the index 18 altogether, just as in the case of two quartics it removes the double invariant corresponding to the term \(T^4t^4\) in the numerator.

I have found the generating function for the invariants of the forms of the seventh and tenth degrees; in the latter, remarkably enough, an invariant of odd degree 9 figures among the secondary radicals. I think I am also on the way to extending the method to forms and systems of forms of more than two \emph{dimensions}, that is, ternary forms, quaternary forms, etc.; but I must leave to another occasion what I have to say on this subject and on the method I used to form the generating function for binary forms. I should add that the error in my supposed proof of the existence of a radical of degree 18 for binary octavics seems to lie in the ill-founded assumption that there could not be a syzygetic equation in which \(x\), \(y\), \(z\) occur only to the first degree.

\UnitStart{8}{PAPER 8}{8. On the True Number of Elementary Covariants of a System of Two Binary Quartics}
\NFolio{S3}{63}\PaperTitle{On the True Number of Elementary Covariants of a System of Two Binary Quartics}
\SourceLine{\emph{Comptes Rendus}, \textsc{lxxxiv}. (1877), pp. 1285--1289.}
In a recent communication that I had the honor of addressing to the Academy, I observed that my method for finding the \emph{Grundformen} of a system of two quartics gives reason to suppose that there are only 28 elementary invariants and covariants, whereas Professor Gordan has supplied a table of 30. I have learned that besides Mr. Salmon, who adopted Mr. Gordan's conclusions without examining them, Professor Bertini also thinks he has independently confirmed their correctness. It is therefore of the utmost importance to the progress of algebra that this point should not remain in doubt; and so I have taken the liberty of setting out in the \emph{Comptes rendus} the conclusive proof that two of the forms given by Mr. Gordan are superfluous, that is, are really only algebraic combinations of other forms in his table.

I am presented with two substances that are said to be elements: without going to the trouble of proving (as would be easy in the present case) that no such elements can exist with the properties ascribed to them, I shall show the error of the claim by carrying out their decomposition, so to speak, before the reader's very eyes.

The work of this decomposition will be much shortened by the following consideration. When the first term of any covariant is given, the covariant itself is given; for by virtue of the partial differential equation that every covariant satisfies, all the other terms follow from the first by explicit operations of differentiation and addition alone. Thus to prove that a given covariant is the sum of other covariants, it is enough to show that the coefficient of the first term of the one is the sum of the coefficients of the first terms of the others.

Now let us use the symbol \(ijk\) in general for the coefficient of \(x^k\) in an elementary covariant whose order is \(i\) in the coefficients \NFolio{S3}{64}of a given binary quartic and \(j\) in the coefficients of another such form, and whose degree in the variables \(x\), \(y\) is \(k\).

Write
\[a, 4b, 6c, 4d, e,\quad\alpha, 4\beta, 6\gamma, 4\delta, \epsilon\]
for the coefficients of the two given quartics.

Then, by following Mr. Gordan's own directions, one easily finds the following values for the fundamental invariants and covariants whose existence is not in doubt, namely
\[\begin{aligned} &1.1.2=-a\delta+3b\gamma-3c\beta+d\alpha,\quad 1.1.4=a\gamma-2b\beta+c\alpha,\\ &1.1.0=a\epsilon-4b\delta+6c\gamma-4d\beta+e\alpha,\quad 1.1.6=a\beta-b\alpha,\\ &1.0.4=a,\\ &1.2.2=a(\gamma\delta-\beta\epsilon)+b(\alpha\epsilon+2\beta\delta-3\gamma^2)+3c(\beta\gamma-\alpha\delta)+2d(\alpha\gamma-\beta^2),\\ &0.1.4=\alpha,\\ &2.1.2=\alpha(be-cd)-\beta(ae+2bd-3c^2)+3\gamma(ad-bc)-2\delta(ac-b^2). \end{aligned}\]

It will be understood that in the foregoing I have reduced each expression to its simplest numerical form. We are free to choose the algebraic sign, and I have given each expression the sign most convenient for bringing out the numerical relation between the product of each pair and the form \(2.2.6\) that Mr. Gordan calls \emph{elementary}, whose value (see \emph{Salmon's Lessons on higher Algebra}, 3rd edition, p. 206) is found as follows. In the \emph{Hessian} of one of the given forms write \(x_1\), \(y_1\) for \(x\), \(y\), and in the other write \(x_2\), \(y_2\). Multiply the two Hessians so modified and operate on their product with the symbol \(\left(\frac{d}{dx_1}\frac{d}{dy_2}-\frac{d}{dx_2}\frac{d}{dy_1}\right)^2\); in the result put \(x\) for \(x_1\), \(x_2\) and \(y\) for \(y_1\), \(y_2\). This is Mr. Gordan's method of finding his form \(2.2.6\), translated into the language of hyperdeterminants. Minus 6 times this result, taken in its reduced arithmetical form (and given a suitable algebraic sign), will be the sum of the preceding four products, as the accompanying table shows; notice that the numbers in each column add up to zero.

The table explains itself. For example, the second row tells us that the product of \(1.1.0\) and \(1.1.6\) is
\[[a^2\beta\epsilon-ab\alpha\epsilon-4ab\beta\delta+6ac\beta\gamma\ldots];\]
and similarly for the other rows. The last row shows that the form of order 2 in each set of coefficients and of degree 6 in \(x\) and \(y\), cited by Mr. Gordan as a fundamental covariant and calculated by his rule, has for its coefficient of \(x^6\) the expression
\[ac\alpha\delta-ac\beta\gamma-b^2\alpha\delta+b^2\beta\gamma-ad\alpha\gamma+ad\beta^2+bc\alpha\gamma-bc\beta^2.\]

\NFolio{S3}{65}\Center{A.---\textsc{Table} \emph{for decomposing Mr. Gordan's so-called elementary form of type \(2.2.6\)}}
\begingroup\predisplaypenalty=10000\noindent \Wide{\normalsize}{3.5pt}{\[\begin{gathered}
\begin{array}{|c|c|c|c|c|c|c|c|c|c|} \hline  & aa\beta\epsilon & aa\gamma\delta & ab\alpha\epsilon & ab\beta\delta & ab\gamma\gamma & ac\alpha\delta & ac\beta\gamma & bb\alpha\delta & bb\beta\gamma\\ \hline 1.1.2\times1.1.4 &  & -1 &  & +2 & +3 & -1 & -3 &  & -6\\ \hline 1.1.0\times1.1.6 & 1 &  & -1 & -4 &  &  & 6 & 4 & \\ \hline 1.0.4\times1.2.2 & -1 & 1 & 1 & 2 & -3 & -3 & 3 &  & \\ \hline 0.1.4\times2.1.2 &  &  &  &  &  & -2 &  & 2 & \\ \hline -[2.2.6]\text{ of Gordan, multiplied by six} &  &  &  &  &  & 6 & -6 & -6 & 6\\ \hline \end{array}\\[8pt] \begin{array}{|c|c|c|c|c|c|c|c|c|c|} \hline  & ad\alpha\gamma & ad\beta\beta & bc\alpha\gamma & bc\beta\beta & ae\alpha\beta & bd\alpha\beta & cc\alpha\beta & be\alpha\alpha & cd\alpha\alpha\\ \hline 1.1.2\times1.1.4 & +1 &  & +3 & +6 &  & -2 & -3 &  & +1\\ \hline 1.1.0\times1.1.6 &  & -4 & -6 &  & 1 & 4 &  & -1 & \\ \hline 1.0.4\times1.2.2 & 2 & -2 &  &  &  &  &  &  & \\ \hline 0.1.4\times2.1.2 & 3 &  & -3 &  & -1 & -2 & 3 & 1 & -1\\ \hline -[2.2.6]\text{ of Gordan, multiplied by six} & -6 & 6 & 6 & -6 &  &  &  &  & \\ \hline \end{array}\end{gathered}\]}\par\endgroup

\Center{B.---\textsc{Table} \emph{for decomposing Mr. Gordan's so-called elementary form of type \(2.2.4\)}}
\begingroup\predisplaypenalty=10000\noindent \Wide{\small}{3pt}{\[\begin{gathered}\begin{array}{|c|c|c|c|c|c|c|c|c|c|c|c|c|} \hline  & aa\gamma\epsilon & aa\delta\delta & ab\beta\epsilon & ab\gamma\delta & ac\alpha\epsilon & ac\beta\delta & ac\gamma\gamma & bb\alpha\epsilon & bb\beta\delta & bb\gamma\gamma & ad\alpha\delta & ad\beta\gamma\\ \hline 1.1.2\times1.1.2 &  & 1 &  & -6 &  & 6 &  &  &  & 9 & -2 & \\ \hline 1.1.0\times1.1.4 & -1 &  & 2 & 4 & -1 &  & -6 &  & -8 &  &  & 4\\ \hline 0.2.0\times2.0.4 &  &  &  &  & 1 & -4 & 3 & -1 & 4 & -3 &  & \\ \hline 2.0.0\times0.2.4 &  &  &  &  &  &  &  &  &  &  &  & \\ \hline 1.0.4\times1.2.0 & 1 & -1 & -2 & 2 & 1 & 2 & -3 &  &  &  & -2 & 2\\ \hline 0.1.4\times2.1.0 &  &  &  &  & 1 &  &  & -1 &  &  & -2 & \\ \hline -[2.2.4]\text{ of Gordan, doubled} &  &  &  &  & -2 & -4 & 6 & 2 & 4 & -6 & 6 & -6\\ \hline \end{array}\\[8pt] \begin{array}{|c|c|c|c|c|c|c|c|c|c|c|c|c|} \hline  & bc\alpha\delta & bc\beta\gamma & ae\alpha\gamma & ae\beta\beta & bd\alpha\gamma & bd\beta\beta & cc\alpha\gamma & cc\beta\beta & be\alpha\beta & cd\alpha\beta & ce\alpha\alpha & dd\alpha\alpha\\ \hline 1.1.2\times1.1.2 &  & -18 &  &  & 6 &  &  & 9 &  & -6 &  & 1\\ \hline 1.1.0\times1.1.4 & 4 & 12 & -1 &  &  & -8 & -6 &  & 2 & 4 & -1 & \\ \hline 0.2.0\times2.0.4 &  &  &  &  &  &  &  &  &  &  &  & \\ \hline 2.0.0\times0.2.4 &  &  & 1 & -1 & -4 & 4 & 3 & -3 &  &  &  & \\ \hline 1.0.4\times1.2.0 &  &  & 1 & -1 &  &  &  &  &  &  &  & \\ \hline 0.1.4\times2.1.0 & 2 &  & 1 &  & 2 &  & -3 &  & -2 & 2 & 1 & -1\\ \hline -[2.2.4]\text{ of Gordan, doubled} & -6 & 6 & -2 & 2 & -4 & 4 & +6 & -6 &  &  &  & \\ \hline \end{array}\end{gathered}\]}\par\endgroup

\NFolio{S3}{66}I turn to the form \(2.2.4\) and, as in the preceding case, use the symbol \(ijk\) for the leading coefficient of the covariant whose orders and degree are \(i\), \(j\), \(k\).

We find
\[\begin{aligned} &1.1.2=a\delta-3b\gamma+3c\beta-d\alpha,\\ &1.1.0=-a\epsilon+4b\delta-6c\gamma+4d\beta-e\alpha,\quad 1.1.4=a\gamma-2b\beta+c\alpha,\\ &0.2.0=\alpha\epsilon-4\beta\delta+3\gamma^2,\quad 2.0.4=ac-b^2,\\ &2.0.0=ae-4bd+3c^2,\quad 0.2.4=\alpha\gamma-\beta^2,\\ &1.0.4=a,\\ &1.2.0=e(\alpha\gamma-\beta^2)-2d(\alpha\delta-\beta\gamma)\\ &\quad+c(\alpha\epsilon+2\beta\delta-3\gamma^2)-2b(\beta\epsilon-\gamma\delta)+a(\gamma\epsilon-\delta^2),\\ &0.1.4=\alpha,\\ &2.1.0=\epsilon(ac-b^2)-2\delta(ad-bc)\\ &\quad+\gamma(ae+2bd-3c^2)-2\beta(be-cd)+\alpha(ce-d^2). \end{aligned}\]

Finally, Mr. Gordan's form, whose leading coefficient is represented by \([2.2.4]\), is found in exactly the same way as the form corresponding to \([2.2.6]\) in the preceding case, with the single difference that the differential operator applied to the product of the Hessians is the fourth rather than the second power of the symbol \(\frac{d}{dx_1}\frac{d}{dy_2}-\frac{d}{dx_2}\frac{d}{dy_1}\). This operation gives
\[(b^2-ac)(\alpha\epsilon+2\beta\delta-3\gamma^2)+(\beta^2-\alpha\gamma)(ae+2bd-3c^2)+3(ad-bc)(\alpha\delta-\beta\gamma)\]
for the value of \([2.2.4]\), or rather I prefer to take this function as the value of \(-[2.2.4]\). Then we find that 2 times \([2.2.4]\) is the sum of the preceding six products, as the table opposite shows, where, as in the preceding case, each column adds up to zero.

I will add only that this striking proof of the inadequacy of the method of Mr. Gordan and his school for separating the truly elementary forms from the superfluous ones that accompany them (an inadequacy Mr. Gordan himself acknowledged with the greatest candor in his inaugural address at Erlangen) takes nothing away from the immense value of the service he rendered to algebra by being the first to prove that there is a limit to the number of these forms.

\UnitStart{9}{PAPER 9}{9. Theory for Finding the Number of Linearly Independent Covariants and Contravariants of Given Order and Degree for Any System of Simultaneous Forms in Any Number of Variables}
\NFolio{S3}{67}\PaperTitle{Theory for Finding the Number of Linearly Independent Covariants and Contravariants of Given Order and Degree for Any System of Simultaneous Forms in Any Number of Variables}
\SourceLine{\emph{Comptes Rendus}, \textsc{lxxxiv}. (1877), pp. 1359--1361, 1427--1430.}
For greater clarity, I shall begin with the case of a single form of degree \(n\) in \(k\) variables. The problem is to find the number of (1) covariants and (2) contravariants that are linearly independent, of degree \(i\) in the coefficients and of order \(j\) in the variables.

(1) \emph{Case of Covariants.}---Write
\[\sigma=\frac{in+(k-1)j}{k},\quad\sigma'=\sigma+1\]
and find all the solutions in nonnegative integers of the equations
\[a_0+a_1+a_2+\ldots+a_n=i\tag{1}\]
\[a_1+2a_2+\ldots+na_n=\sigma.\tag{2}\]

For any solution of these equations, let \(S\) be the number of independent \emph{invariants} belonging to a system of forms of degrees \(n\), \(n-1\), \(n-2\), \(\ldots\), each in \(k-1\) variables, the orders of these invariants in the coefficients of the respective forms being
\[a_0, a_1, a_2, \ldots, a_{n-1}.\]
We thus get a sum of numbers that I shall call \(\Sigma S\).

Form the same system of equations in \(a'\) as above in \(a\), except that we write \(\sigma'\) instead of \(\sigma\), and let \(S'\) be the number of \emph{linear contravariants} belonging to the same system of forms as before, the orders of these contravariants in the coefficients being respectively
\[a'_0, a'_1, a'_2, \ldots, a'_{n-1}.\]
\NFolio{S3}{68}We thus get a second sum \(\Sigma S'\); the difference \(\Sigma S-\Sigma S'\) is the number of covariants of degree \(i\) and order \(j\) for the form of the \(n\)th degree in \(k\) variables.

(2) \emph{Case of Contravariants.} Write
\[\sigma=\frac{in-(k-1)j}{k},\quad\sigma'=\sigma-1\]
and, with the new value of \(\sigma\), find \(\Sigma S\) as in the preceding case. Likewise find \(\Sigma S'\) as before, using the new value of \(\sigma'\), except that to find any \(S'\) we calculate not the number of contravariants but the number of linear covariants of the corresponding forms. \(\Sigma S-\Sigma S'\) is the number of linearly independent contravariants of degree \(i\) and order \(j\) belonging to a form of degree \(n\) in \(k\) variables.

For invariants, put \(j=0\) and use either method indifferently, that is, write
\[\sigma'=\sigma+1\text{ or }\sigma'=\sigma-1\]
at will.

When \(k=3\), that is, for ternary forms, we can see that in forming \(S'\) there is no need to distinguish between binary covariants and contravariants, since to every covariant of a binary form there corresponds a contravariant, and \emph{vice versâ}.

When \(k=2\), recall that for a system of simultaneous \emph{unary} forms
\[a_0x^n, a_1x^{n-1}, a_2x^{n-2}, \ldots, a_{n-1}x\]
every combination of the coefficients is an invariant and, when multiplied by \(x\), a unary covariant or contravariant. The rule for finding the number of binary covariants and contravariants then comes down to the familiar rule.

I now turn to the more general case of a system of forms of degrees \(n_1\), \(n_2\), \(\ldots\), \(n_q\) in \(k\) variables. We seek the number of covariants and contravariants of degree \(j\) and of orders \(i_1\), \(i_2\), \(\ldots\), \(i_q\) in the coefficients of the given forms.

In the two cases we write, respectively,
\[\sigma=\frac{\pm(k-1)j+\Sigma in}{k};\]
the relation of \(\sigma'\) to \(\sigma\) remains the same as before. In place of equation (1) we write \(q\) equations of the form
\[a_{0,q}+a_{1,q}+a_{2,q}+\ldots+a_{nq,q}=i_q[q=1, 2, 3, \ldots, q],\]
and in place of equation (2) we write the single equation
\[\Sigma_{q=q}^{q=1}(a_{1,q}+2a_{2,q}+\ldots,+n_qa_{nq,q})=\sigma.\]
\NFolio{S3}{69}Then, to find \(S\), we take a system of forms in \(k-1\) variables, one of each degree from 1 to \(n_1\), another of each degree from 1 to \(n_2\), \(\ldots\), and finally one of each degree from 1 to \(n_q\), and count the invariants in \(k-1\) variables whose orders in the respective forms are the values of the \(a\) given by any one solution of the equations above. This gives \(\Sigma S\). Likewise, by substituting \(\sigma'\) for \(\sigma\) and linear contravariants (if we are dealing with covariants) or linear covariants (if we are dealing with contravariants), we find \(\Sigma S'\), and the difference \(\Sigma S-\Sigma S'\) is the number sought.

We see then that the problem for systems in \(k\) variables reduces to the same problem for \(k-1\) variables, so that by successive steps we have a complete arithmetical solution of the problem for any number of variables.

With this principle one can construct a generating function, simplify it, and put it into canonical form, so that it stands in the same relation to ternary, quaternary, etc., forms as the generating function I have already illustrated in canonical form does to binary forms. This is what I am working on now; but the algebra, though very elementary in nature, becomes extremely laborious even for ternary forms.

\ShortRule
I shall end this Note with just one numerical example of the calculation my theorem calls for: suppose we are asked to find the number of asyzygetic contravariants of the twelfth order and the ninth degree belonging to the ternary cubic.

Here we have
\[i=12,\quad\sigma=\frac{3.12-2.9}{3}=6,\quad\sigma'=5.\]
I form the two tables
\[\begin{array}{|cccc|c|} \hline 0 & 1 & 2 & 3 & S\\ \hline 10 & 0 & 0 & 2 & 0\\ 9 & 1 & 1 & 1 & 1\\ 9 & 0 & 3 & 0 & 1\\ 8 & 2 & 2 & 0 & 3\\ 7 & 4 & 1 & 0 & 5\\ 6 & 6 & 0 & 0 & 2\\ \hline 3^{\text{e}} & 2^{\text{e}} & 1^{\text{st}} &  & 12\\ \hline \end{array}\quad\begin{array}{|cccc|c|} \hline 0 & 1 & 2 & 3 & S'\\ \hline 10 & 0 & 1 & 1 & 0\\ 9 & 2 & 0 & 1 & 1\\ 9 & 1 & 2 & 0 & 3\\ 8 & 3 & 1 & 0 & 7\\ 7 & 5 & 0 & 0 & 0\\ \hline 3^{\text{e}} & 2^{\text{e}} & 1^{\text{st}} &  & 11\\ \hline \end{array}.\]

In any row of the table on the left, the sum of the products of each entry by the corresponding number at the \NFolio{S3}{70}head of its column is 6; in the table on the right this sum of products is 5; in both tables the sum of the entries in each row is 12. The numbers in the last columns are not included in the calculations. They are the values of the \(S\) and \(S'\), the numbers of invariants or linear covariants belonging to each partition. For example, for a system consisting of a cubic, a quadratic, and a linear form in two variables, the number of invariants of orders 8, 2, 2 in those forms respectively is 3, and for the same system of forms the number of linear covariants of orders 8, 3, 1 in the coefficients is 7. The sum of the \(S\) being 12 and that of the \(S'\) 11, the difference 1 is the number of contravariants of the given type for the ternary cubic, and so in general.

As a second example, let us see whether there are any cubic invariants for curves of the fourth degree.

Here
\[i=3,\quad n=4,\quad j=0;\]
hence
\[\sigma=\frac{4.3}{3}=4,\quad\sigma'=\sigma\pm1.\]
Take \(\sigma'=3\). We form the two tables
\[\begin{array}{|ccccc|c|} \hline 0 & 1 & 2 & 3 & 4 & S\\ \hline 2 & 0 & 0 & 0 & 1 & 1\\ 1 & 1 & 0 & 1 & 0 & 1\\ 1 & 0 & 2 & 0 & 0 & 1\\ 0 & 2 & 1 & 0 & 0 & 0\\ \hline 4^{\text{e}} & 3^{\text{e}} & 2^{\text{e}} & 1^{\text{st}} & r & 3\\ \hline \end{array}\quad\begin{array}{|ccccc|c|} \hline 0 & 1 & 2 & 3 & 4 & S'\\ \hline 2 & 0 & 0 & 1 & 0 & 0\\ 1 & 1 & 1 & 0 & 0 & 2\\ 0 & 3 & 0 & 0 & 0 & 0\\ \hline 4^{\text{e}} & 3^{\text{e}} & 2^{\text{e}} & 1^{\text{st}} & r & 2\\ \hline \end{array}.\]

All the numbers in the columns \(S\) and \(S'\) correspond to results either evident in themselves or already given by Messrs. Clebsch, Gordan, and Gundelfinger, except the value 2 of \(S'\), which is the number of contravariants that are linear not only in the variables but also in each set of coefficients for a system of three forms of degrees 4, 3, 2, respectively. To find this number, we form new values
\[\sigma=\frac{1.4+1.3+1.2-1}{2}=4\]
and
\[\sigma'=(\sigma-1)=3,\]
and take the difference between two \emph{denumerants}: one is the number of solutions in nonnegative integers of the system of equations
\[\begin{gathered} \lambda'+2\lambda''+3\lambda'''+4\lambda^{\text{\textsc{iv}}}+\mu'+2\mu''+3\mu'''+\nu'+2\nu''=4,\\ \lambda+\lambda'+\lambda''+\lambda'''+\lambda^{\text{\textsc{iv}}}=1,\quad\mu+\mu'+\mu''+\mu'''=1,\quad\nu+\nu'+\nu''=1, \end{gathered}\]
and the other is the denumerant of the same system when we replace \NFolio{S3}{71}4 by 3. It is easy to see that the first denumerant is the number of combinations
\[\begin{matrix} 4 & 0 & 0\\ 3 & 1 & 0\\ 3 & 0 & 1\\ 2 & 2 & 0\\ 2 & 0 & 2\\ 2 & 1 & 1\\ 1 & 3 & 0\\ 1 & 2 & 1\\ 1 & 1 & 2\\ 0 & 3 & 1\\ 0 & 2 & 2 \end{matrix}\]
and that the second is the number of combinations
\[\begin{matrix} 3 & 0 & 0\\ 2 & 1 & 0\\ 2 & 0 & 1\\ 1 & 2 & 0\\ 1 & 0 & 2\\ 1 & 1 & 1\\ 0 & 3 & 0\\ 0 & 2 & 1\\ 0 & 1 & 2 \end{matrix},\]
that is, the number of linear contravariants we seek is \(11-9\) or 2. The sum of the \(S\) less the sum of the \(S'\) is therefore \(3-2\), and consequently there is one and only one cubic invariant belonging to curves of the fourth degree.

\UnitStart{10}{PAPER 10}{10. Address on Commemoration Day at Johns Hopkins University 22 February, 1877}
\NFolio{S3}{72}\PaperTitle{Address on Commemoration Day at Johns Hopkins University 22 February, 1877\Fn{The address was written on a rather sudden call, within a few hours, and many marks will be apparent to the practised eye of the haste with which it was composed. Two or three paragraphs have been inserted that were not contained in the address as delivered, and the writer is alone responsible for the opinions or sentiments which it expresses. Some copies of it will be forwarded to England, which he hopes to revisit in June next.}}
\vskip4pt\nobreak
\noindent Sir! Ladies and Gentlemen!

It is the custom of this country (which will take no denial) that, through the voice of our truly estimable President, calls upon me to appear before you and render an account of my experiences in connection with this great institution, which, so recently inaugurated, is steadily and solidly rising from its foundations, like the stately pile standing almost at its gates---the magnificent bequest of George Peabody to his fellow-citizens---where day by day, quietly but persistently, to the ring of the hammer and the merry click of the chisel, without haste as without pause, we may witness stone after stone lifted into its position, and each pillar set upright and securely on its base. Had I consulted only my own inclinations in the matter, I would have much preferred to remain silent, and let my work in the future tell its own tale.

It is with unaffected feelings of diffidence that I present myself before you, for, save on rare and exceptional occasions, it has not been my wont to make my voice heard in public assemblies. I know, indeed, and can conceive of no pursuit so antagonistic to the cultivation of the oratorical faculty---that faculty so prevalent in this country that the possession of it is not regarded as a gift, but the want of it as a defect---as the study of Mathematics. An eloquent mathematician must, from the nature of things, ever remain as rare a phenomenon as a talking fish, and it is certain that the more anyone gives himself up to the study of oratorical effect the less will he find himself in a fit state of mind to mathematicize. It is the constant \NFolio{S3}{73}aim of the mathematician to reduce all his expressions to their lowest terms, to retrench every superfluous word and phrase, and to condense the Maximum of meaning into the Minimum of language. He has to turn his eye ever inwards, to see everything in its dryest light, to train and inure himself to a habit of internal and impersonal reflection and elaboration of abstract thought, which makes it most difficult for him to touch or enlarge upon any of those themes which appeal to the emotional nature of his fellow-men. When called upon to speak in public he feels as a man might do who has passed all his life in peering through a microscope, and is suddenly called upon to take charge of an astronomical observatory. He has to go out of himself, as it were, and change the habitual focus of his vision.

Yet it is not without a considerable admixture of feelings of a more agreeable nature that I have acquiesced in taking the part allotted to me in this day's proceedings.

It is always a satisfaction to meet those from whom we have received marks of regard, and whom we know to be favorably disposed towards us; and I should be heartless, indeed, and more callous than the oyster, who, twin-soul to the mathematician, working in silence and seclusion between the folding-doors of his mansion, elaborates the pearl that may, hereafter, deck an empress's brow, could I be insensible to the many proofs of kind and generous feeling which, both within and without the walls of this University, have been so widely and unequivocally accorded to me.

I scruple not to say (for it is strictly the truth) that I have experienced from the authorities of the University a degree of delicate consideration and forbearance from all claims that might be supposed to interfere, in any respect, with my comfort or ease of mind, that, as long as I live, will endear to me the name of the Johns Hopkins University.

But that pleasure of coming as a friend among friends is enhanced by the fact that I stand here a harbinger of glad tidings---that I can honestly congratulate all of you who are interested in the success of the University on the good seed that has been sown, and on the promise which it affords of a rich harvest in no distant future.

One of our great English judges observed on some occasion, when he was outvoted by his brethren on the bench (or, perchance, it may have been the twelfth outstanding juryman, who protested that never before in his life had he been shut up with eleven other such obstinate men) that “opinions ought to count by weight rather than by number,” and so I would say that the good done by a university is to be estimated not so much by the mere number of its members as by the spirit which actuates and the work that is done by them. When I hear, as I have heard, of members of this University, only hoping to be enabled to keep body and soul together in order that \NFolio{S3}{74}they may continue to enjoy the advantages which it affords, it may be for a decade of years to come; when I find classes diligently attending lectures on the most abstruse branches of scholarship and science, remote from all the avenues which lead to fortune or public recognition; when I observe the earnestness with which our younger members address themselves to the studies of the place, and the absence of all manifestations of disorder or levity, without the necessity for the exercise of any external restraint, it seems to me that this establishment, even in its cradle, better responds to what its name should import, more fully embodies the true idea of a university, than if its halls and lecture-rooms swarmed with hundreds of idle and indifferent students, or with students, diligent, indeed, but working not from a pure love of knowledge, not even for the chaplet of olive, or the laurel crown, but for high places in examinations, for marks, as we say in England, the counters or vouchers to enable their fortunate possessor to draw large stakes out of the pool of sinecure fellowships or lucrative civil appointments.

But I look not only to our students, but to the means of instruction at our command, to our chemical and physical and biological laboratories, unsurpassed anywhere in the world for completeness in all essential particulars, furnished and replenished whenever called for without question and without stint, to our libraries and rooms for research and study, where any earnest student can work in comfort and seclusion, with all the materials and aids that he may require to assist him in his investigations, close at hand, and to the multifarious subjects in which (with a necessarily limited staff), even in our inchoate state, all who wish can receive instruction. In the course of time and as opportunities present themselves no doubt our staff of professors and lecturers will receive, as they need, considerable augmentation; but as I have heard it pithily and tellingly expressed, the object of our trustees is to found not chairs but professors.

I have had the pleasure myself of listening to a course of lectures on a very abstruse and important subject, allied to my own, which I am sure could not be surpassed for lucidity of arrangement, strictness of concatenation, aptness, fulness and variety of illustration and application, by lectures given in any university in the world, with which I am acquainted. These were the lectures of our colleague, unfortunately absent on this occasion, owing to ill health, Professor Rowland, on Thermodynamics, in which all the principal conclusions of this wonderful mathematical theory, perhaps the most wonderful since the discovery of universal gravitation, were deduced with geometrical rigor from the two great laws capable of being contained within a few words, the seven last words of the expiring Caloric theory, “\emph{Heat is motion},” “\emph{Temperature seeks its level}.”\Fn{That is to say, temperature in regard to the categories of greater and less. Its \emph{measure} Professor Rowland identifies with the integrating factor of a partial differential equation.}

\NFolio{S3}{75}I have alluded, as a subject of congratulation, to the absence of all vexatious restraints upon the free action of our students which their conduct justifies. With equal reason may I congratulate myself and the professors and teaching staff with whom I have the happiness to be associated, on the confidence that is reposed in us, and on the free scope that is given to each to carry out in the manner that may seem to him most likely to be conducive to a useful result, the combined objects which this University has been founded to promote, under its two-fold aspect as a teaching body and as a corporation for the advancement and propagation of science and learning.

It has happened to myself, when in a state of despondency and embarrassment as to how I could best divide my energies between the contending claims of the teacher and the investigator, to be released from my difficulty by the cheering words graven lastingly on my memory, “The University desires from you your best and highest work.”

And let me take this opportunity of making my profession of faith on a subject much mooted at the present day, as to whether the highest grade of university appointments should be conferred with or without the condition of teaching annexed.

I hesitate not to say that, in my opinion, the two functions of teaching and working in science should never be divorced. I believe that none are so well fitted to impart knowledge (if they will but recognize as existing, and take the necessary pains to acquire, the art of presentation) as those who are engaged in reviewing its methods and extending its boundaries---and I am sure that there is no stimulus so advantageous to the original investigator as that which springs from contact with other minds and the necessity for going afresh to the foundations of his knowledge, which the work of teaching imposes upon him. I look forward to the courses of lectures that I hope to deliver in succession within the walls of this University as marking the inauguration of a new era of productivity in my own scientific existence; nor need I consider any subject too low (as it is sometimes foolishly termed) for me to teach, when I remember to have seen the minutes of the conversation held between the delegates of the Convention, at the time of the French Revolution, and the illustrious Lagrange, the son of the pastry-cook of Turin, possibly the progenitor of the Marquis Lagrange, of turf celebrity (Citoyen Lagrange, as he is styled in the record), who, when asked what subject he would be willing to profess for the benefit of the community, answered meekly, “I will lecture on Arithmetic.”

At this moment I happen to be engaged in a research of fascinating interest to myself, and which, if the day only responds to the promise of its dawn, will meet, I believe, a sympathetic response from the Professors of our divine Algebraical art wherever scattered through the world.

\NFolio{S3}{76}There are things called Algebraical Forms. Professor Cayley calls them Quantics. These are not, properly speaking, Geometrical Forms, although capable, to some extent, of being embodied in them, but rather schemes of processes, or of operations for forming, for calling into existence, as it were, Algebraic quantities.

To every such Quantic is associated an infinite variety of other forms that may be regarded as engendered from and floating, like an atmosphere, around it---but infinite in number as are these derived existences, these emanations from the parent form, it is found that they admit of being obtained by composition, by mixture, so to say, of a certain limited number of fundamental forms, standard rays, as they might be termed in the Algebraic Spectrum of the Quantic to which they belong. And, as it is a leading pursuit of the Physicists of the present day to ascertain the fixed lines in the spectrum of every chemical substance, so it is the aim and object of a great school of mathematicians to make out the fundamental derived forms, the Covariants and Invariants, as they are called, of these Quantics.

This is the kind of investigation in which I have for the last month or two been immersed, and which I entertain great hopes of bringing to a successful issue. Why do I mention it here? It is to illustrate my opinion as to the invaluable aid of teaching to the teacher, in throwing him back upon his own thoughts and leading him to evolve new results from ideas that would have otherwise remained passive or dormant in his mind.

But for the persistence of a student of this University in urging upon me his desire to study with me the modern Algebra I should never have been led into this investigation; and the new facts and principles which I have discovered in regard to it (important facts, I believe), would, so far as I am concerned, have remained still hidden in the womb of time\Fn{See Appendix.}. In vain I represented to this inquisitive student that he would do better to take up some other subject lying less off the beaten track of study, such as the higher parts of the Calculus or Elliptic Functions, or the theory of Substitutions, or I wot not what besides. He stuck with perfect respectfulness, but with invincible pertinacity, to his point. He would have the New Algebra (Heaven knows where he had heard about it, for it is almost unknown in this continent), that or nothing. I was obliged to yield, and what was the consequence? In trying to throw light upon an obscure explanation in our text-book, my brain took fire, I plunged with re-quickened zeal into a subject which I had for years abandoned, and found food for thoughts which have engaged my attention for a considerable time past, and will probably occupy all my powers of contemplation advantageously for several months to come.

I remember, too, how, in like manner, when a very young professor, fresh from the University of Cambridge, in the act of teaching a private pupil the \NFolio{S3}{77}simpler parts of Algebra, I discovered the principle now generally adopted into the higher text books, which goes by the name of the “Dialytic Method of Elimination.” So much for the reaction of the student on the teacher\Fn{Not to speak of professor on professor. Thus it was in order to be able to meet the threatened interrogatories of my valued colleague, the irrepressible Mr Rowland, that I was led, on my return passage to England last summer, to look into Prof. Clerk Maxwell's extremely valuable, but ill-digested and somewhat unduly pretentious treatise on Electricity and Magnetism, which led to my theory of the Bipotential, and to my writing the paper published in the \emph{Philosophical Magazine} for October last, which ought to have the effect of causing the author to rewrite one of his leading chapters on Statical Electricity. \NPar I have at present a class of from eight to ten students attending my lectures on the Modern Higher Algebra. One of them, a young engineer, engaged from eight in the morning to six at night in the duties of his office, with an interval of an hour and a half for his dinner or lectures, has furnished me with the best proof, and the best expressed, I have ever seen of what I call the Law of Concomitant Interchange, applicable to permutation systems, \emph{i.e.} the law which affirms that every complete set of permuted elements may be separated into two parts, or if we like to say so, be presented in the form of a diptych with two precisely similar Alæ, such that a single interchange between any two elements is accompanied with a total interchange between the two Alæ. This is the theorem which lies at the basis of the great theory of simple equations, which every school-boy is supposed to understand, but which was not really made out until a bevy of great Mathematicians, including Leibnitz, Laplace and Lagrange, had turned their attention to the subject. Jacobi, I have read somewhere, used to say that if he at all excelled other mathematicians, it was chiefly due to his greater facility in manipulating simple equations that he owed it. The same Jacobi, who, I remember, visited our English Cambridge, and so much relished the Trinity audit ale which he drank there, and who once being asked whether he was brother to the eminent physicist, Professor Jacobi, of St Petersburg, replied: “Quite the contrary---he is my brother.” And \emph{apropos} of the zeal of the student in question, let me mention for the benefit of my English friends, I have been agreeably surprised to find how widely diffused a spirit there exists in this country of disinterested love of learning. Out of Italy, especially Tuscany, where my friend Enrico Betti, as I had the opportunity of observing, and in his own country too, where no man is supposed to be a prophet, the neighbourhood of Pistoja, as a Professor is more influential, more honored and courted than he could be if he were a rich Marquis, I believe there is no nation in the world where ability with character counts for so much, and the mere possession of wealth (in spite of all that we hear about the Almighty dollar), for so little as in America, with exception it may be of certain of the Trans-Atlantic cities, which are really only colonies and emporiums for the trading classes of Europe.}. May the time never come when the two offices of teaching and researching shall be sundered in this University! So long as man remains a gregarious and sociable being, he cannot cut himself off from the gratification of the instinct of imparting what he is learning, of propagating through others the ideas and impressions seething in his own brain, without stunting and atrophying his moral nature and drying up the surest sources of his future intellectual replenishment.

I should be sorry to suppose that I was to be left for long in sole possession of so vast a field as is occupied by modern mathematics. Mathematics is not a book confined within a cover and bound between brazen clasps, whose contents it needs only patience to ransack; it is not a mine, whose treasures may take long to reduce into possession, but which fill only a limited number of veins and lodes; it is not a soil, whose fertility can be \NFolio{S3}{78}exhausted by the yield of successive harvests; it is not a continent or an ocean, whose area can be mapped out and its contour defined: it is limitless as that space which it finds too narrow for its aspirations; its possibilities are as infinite as the worlds which are forever crowding in and multiplying upon the astronomer's gaze; it is as incapable of being restricted within assigned boundaries or being reduced to definitions of permanent validity, as the consciousness, the life, which seems to slumber in each monad, in every atom of matter, in each leaf and bud and cell, and is forever ready to burst forth into new forms of vegetable and animal existence.

I think that I am not claiming too much for my own special pursuit when I affirm that every science becomes more perfect, approaches more closely to its own ideal, in proportion as it imitates or imbibes the mathematical form and spirit. It is, therefore, I think, a just cause of congratulation to us that as shown by our official returns and the evidence of those best acquainted with the aims and pursuits of our students, their interest and their proficiency in mathematics is, to say the least, unsurpassed by that which is evinced by them in any other department of instruction carried on within our walls. Many gentlemen who have graduated years ago in other colleges have come up to us with the sole or principal object of continuing and extending their mathematical studies.

I have reason to think that the taste for mathematical science, even in its most abstract form, is much more widely diffused than is generally supposed over this great continent, and that there is really a demand for the higher instruction which we are, or hope to be, prepared to give.

I know that in response to a circular letter inviting opinions as to the expediency of founding a mathematical journal of a high character under the auspices of the authorities of this University, we have received some scores of replies expressing deep interest in the proposed undertaking, with hopes for its speedy realization, coupled with distinct pledges of support and co-operation.

Such a journal, I venture to vaticinate, would not fail to receive contributions from mathematicians of the highest eminence in Europe, and would form a new chain of connection, of which this University would hold the leading link in its hand, between America and the other nations of the world which lead the van of science.

In contributing my share to the matter and superintendence of this journal I should feel that I was discharging one important duty of my office. Another branch of my duty will consist, as now, in being open to communication, at a stated hour of the day, with all who wish to confer with me in relation to their studies.

A third branch of my duty will be to deliver a succession of lectures on subjects either of special interest in themselves, or in which I may happen to \NFolio{S3}{79}possess what may seem to me to be new views, or in which I may have succeeded in making discoveries of any general interest.

I ought not to omit to mention here the invaluable aid which I derive from the concurrence of the gentlemen associated with me in the work of mathematical instruction carried on under my general direction.

My associate, Dr Story, has had the advantage of studying for a long course of years in more than one German university, and I can speak, from personal attendance on one of his courses of lectures, from which I have derived both pleasure and instruction, of his thorough mastery over many of the most important and difficult branches of mathematical science.

Our students have thus the advantage of being put in direct communication with, and made participants of, all that has been done and is doing in that classical land of learning, in the way of mathematical research. In thoroughness of exposition, whatever may be the case as regards lucidity of presentation or spontaneity of initiative, I need hardly add my testimony to the general verdict of the world that our Teutonic brethren occupy the foremost rank. Many important \emph{lacunæ}, which I should find otherwise a difficulty in filling up out of my own intellectual resources, are thus completely and efficiently supplied. Added to this, one of the most promising of our Fellows has lent his co-operation in bringing up to the standard of our University instruction such of our junior members as have come here insufficiently prepared, either from a too-short course of study or the lack of competent instruction in the schools or colleges in which they have received their preliminary education, and I am happy to be able to state that our trustees, with wise liberality, have recognized his services by raising him at once to the rank of a stipendiary lecturer.

Any one who will look through the syllabus of the lectures, not merely announced, but \emph{bona fide} delivered and followed by attentive audiences within our walls, will see how respectable a range our courses of mathematical instruction comprehend: Analytical Geometry, Determinants, the Theory of Equations, the Differential and Integral Calculus, Definite Integrals, Rational Mechanics, Thermodynamics, the Theory of Elasticity and Modern Higher Algebra, are the subjects which have been actually taught here to smaller or larger classes of diligent students within the last few months.

Various other courses have been announced and will form part of our programme of instruction in this or future years.

The mention of Germany brings to my mind the importance of universities to the maintenance or development of a national spirit in the countries in which they are fostered and carried on with an animus free from local or sectarian prejudices.

I think that there can be little doubt that the greatest fact in modern history, the resuscitation of the German Empire, the resurrection of the \NFolio{S3}{80}German people, is mainly to be attributed to the feeling of brotherhood and the spirit of nationality kept alive in those ganglions of thought, those centres of intellectual activity, the German universities.

It is the university professors who have made German unity a possibility, and I cannot but deplore the unpatriotic short-sightedness of those in my own country who, until so late a period, have struggled, and still covertly struggle, to make our universities in England not the representatives of the universal English mind, but the monopoly of a party and the appanage of a sect.

Their work it is that a separation deeper and a chasm more difficult to fill up has been created between the two most free and powerful nations in the world, England and America, than any due to political causes present or past.

Not the strained prerogative of a well-meaning but obstinate and narrow-minded monarch, nor the subservience of his ministers, nor the echoing voice of a misguided people it is, which has set up a permanent wall of separation between these two countries, a separation not founded on any opposition of material interests, but striking to the very groundwork of our mental constitution. Why is it that the flower of American youth resort not where the ties of a common language and of a common kindred would naturally have attracted them, to our English universities, to receive their mental impulse and their higher education, not to Oxford or Cambridge, but to Berlin, Leipzig, Göttingen, Jena or Heidelberg?

It is because there they were welcomed to whatever religious communion they were attached or unattached, without question and without distinction. It is because there they could rest on the bosom of a common mother, who shows kindness to all and favor to none.

If German professors have made Germany what it is, England may thank the narrow-minded class, or section of a class, of its university professors and chiefs (for there are numerous and nobleminded examples of English university leaders who combine the highest genius with the most liberal views; think of the Herschels, the Peacocks, the Sedgwicks, the De la Prymes, the Babbages, the Henslows and Lubbocks of the past, the Sidgwicks, the Stanleys, the Jowetts, the Liddells, the Brodies, the Mark Pattisons, the Prices, the Henry Smiths, His Grace of York, and many other illustrious men, leaders of thought, children of light, of the present generation,)---England, I say, may thank the obscurantist class of her university professors and heads, if the right arm of her spiritual power is shortened---if she is now, and it is to be feared will long remain, so much inferior in intellectual weight and influence in the world to what she ought to, and but for them would have been. They it is who, surrendering to party what was meant for \NFolio{S3}{81}mankind, and laboring to cut out an English university upon the pattern of the University of Salamanca, have made a rent in the garment that should have been without seam, and alienated from us the intellectual sympathy of a mighty and kindred race. Driven to bay, like Rizzio at Holyrood, cowering behind \emph{their} chairs and covered with \emph{their} academic gowns, Intolerance found its last refuge and received, or is destined to receive, its last stab. Yet we shall probably live to see, as we have seen on former occasions, on the principle of “setting the cat to watch the cream,” those very same men entrusted with the task of carrying out and shaping the promised university reforms who have passed their lives in endeavoring to frustrate or avert all substantial reforms up to this time.

I have been struck, almost from the first hour of my landing on these shores, by the manifestations I have everywhere witnessed of the close scholarly alliance which has sprung up between America and Germany. It is German books that are read, German professors who are quoted, German opinion on all matters of science and learning that is appealed to; and as regards community of work and intellectual ties, I do not think it at all extravagant to assert that Germany and America belong to one hemisphere, and we in England to another. If the English and American minds are ever again to be brought into contact, it will have to be on neutral and German soil.

I am old enough to remember when the great universities of England affixed their corporate seals to petitions to Parliament praying that the Crown would refuse to grant a charter to the University of London, then in the course of being founded, to enable it to give degrees, and that, too, at a time when, within their own walls, in many or most of the colleges, a religious test applied even to the admission of students\Fn{The tutor on “one of the sides” at Trinity College, Cambridge, acting under the express directions of Dr Whewell, the then Master of the College, made strict inquisition of a gentleman, now occupying a Professor's chair in the University of Oxford, whether he professed the faith in which the founder of Christianity was educated, as in that case he must refuse to admit him as a student of the College. If I am not mistaken, the tutor in question was the present highly estimable and learned Master of the College. This incident was reported to me by the gentleman to whom and at the time when it occurred.}, and when no student, not a member of the Anglican communion, could be admitted to take a degree, so that not only would the universities not confer their own degrees, but they labored to prevent all Englishmen unwilling to sign the Thirty-nine Articles, from obtaining degrees elsewhere.

Then followed a struggle against Mr James Heywood's bill to open the degrees of the old universities to members of every faith; and in the third stage of this protracted contest, after the awakened intelligence and conscience of the magnanimous English people had overruled the monkish objections of the professorial and other chiefs of the retrograde party, the official head of \NFolio{S3}{82}Physical Science in my own Alma Mater (for as such and not as an Injusta Noverca, or as a neglectful nurse who leaves her helpless charge whilst she perambulates with others more dear to her, will I ever continue to regard and cherish her) not merely signed, but was, (as I have been credibly informed, the projector and originator, and to my certain knowledge,) the active and leading canvasser for signatures to a petition\Fn{I ought to have said “to \emph{two} petitions,” one to shut out non-Anglicans from offices of emolument in the Colleges, the other to shut them out from Professors' Chairs in the University. I can understand upon what grounds (mistaken as they may appear to me) it may have been thought right to retain the management and endowments of the Colleges in the hands of a single denomination, but am really at a loss to conceive what reasonable plea can be offered for petitioning Parliament to exclude any one from teaching Anatomy, Latin and Greek or Mathematics in the University, who should happen not to say his prayers out of the same prayer-book as the signatories to the petition---a petition more worthy, it seems to me, to have proceeded from the members of some red-hot Irish Orange Lodge than from sober-minded Professors in a great National English University.} to the two Houses of Parliament to estop all others but members of the Church of England from holding any office of instruction in the university! This happened only a very few years ago.

Such is the blinding and blighting effect of early sectarian influences, one-sided culture, and narrow partisan connections, even on minds of a superior intellectual order, and on dispositions amiable by nature. There is a black drop of gall, a taint of congenital rancour and animosity, which infects all it comes in contact with, more indelible, more difficult to wring out or efface, than that dread smear on Lady Macbeth's hand, which could “the multitudinous sea incarnadine.”\Fn{A young gentleman, born in County Antrim, near the Giant's Causeway, was one night returning home from a dinner party with three-cornered hat and frilled shirt, “flushed,” as we may suppose, not “with the juice of the Tuscan grape,” but with run claret or \emph{crooked} potheen, when, in passing over a narrow plank bridge that spanned a mountain torrent, he espied coming towards him an aged priest with lantern in hand, probably on his way to perform some silent deed of charity and mercy. He did \emph{not} throw him over the bridge, but for two years afterwards felt much troubled in mind at the thought of having let slip so favorable an opportunity of doing a good deed. He subsequently emigrated to America, where he often recounted the story, and lived to shudder at the temptation to which he had so nearly succumbed. I have taken this account from the lips of his grandson, one of the most respected and enterprising citizens of Baltimore.} I doubt not that those who have taken this part, so prejudicial to their country's welfare, believe themselves to have been actuated by honest motives, just as I should not hesitate to admit that Torquemada was actuated by such and believed that he was doing a work acceptable to God when torturing heretics or presiding at the celebration of one of those \emph{Auto da fé's} more horrid but scarcely more brutalizing than the bull-fights which I have seen supply their place.

It is difficult to estimate the lengths to which human self-delusion can be carried. No one questions that a great English statesman believes that he is prompted by the purest motives of philanthropy and patriotism when \NFolio{S3}{83}agitating to paralyze a government and overthrow a rival odious to him, and to cast his country at the feet or into the arms of an insidious suitor and foe, or that one who treads in his footsteps believes that he is acting with a single eye to the interests of education when he cries up the University of London, and, like Ham, mocking the nakedness of his parent, with sublime self-abnegation or \emph{matchless} cynicism, derides the venerable university where he was nurtured, where he taught, and which gave him his start in life.\Fn{“Viewed her own feather on the fatal dart, \NPar “And winged the shaft that quivered in her heart; \NPar “Keen were her pangs, but keener far to feel \NPar “She nursed the pinion that impelled the steel.” \NPar ---\emph{Byron's lines on the death of Henry Kirke White.}}

I think that you in this favored land are so far educated out of such pseudo-religious and antisocial views (survivals of a bygone age), that you will feel almost prompted to doubt the veracity of my statements, or the faithfulness of my recollections on the subject, and I am certain that not a score of signatures could be gathered to any document of such a nature in this country, were the continent canvassed from Maine to Florida, or from Chesapeake Bay to the shores of the Pacific. If I speak with some warmth on this subject, it is because it is one that comes home to me---because I feel what irreparable loss of facilities for domestic and foreign study, for full mental development and the growth of productive power, I have suffered, what opportunities for usefulness been cut off from, under the effect of this oppressive monopoly, this baneful system of protection of such old standing and inveterate tenacity of existence. I cannot easily express myself at any length in cold blood, but require to be warmed by a sense of personal interest in my subject, when I venture to address a public audience; with me \emph{facit indignatio versus}, nor can I sit down to compose except in conformity with the dictates of the Muse to the impassioned Sidney, “Fool! look in thy heart,” she said---“there learn to write.”

Happy the young men gathered under our wing, who, unfettered and untrammeled by any other test than that of diligence and attainments, have here afforded to them an opportunity of filling up a complete scheme of education, such as a Milton or a Locke would have deemed adequate to their ideal.

How rejoiced should I be, were I of less ripe years and under less peremptory obligations as to the disposal of my time, branching out from mathematics as my natural mental centre of gravity, to diverge into the physical and chemical studies which lie so near to it, and which there are here such ample means accorded of studying under the most competent instructors, and with all the aids that modern ingenuity and the improvements in mechanical science can devise for putting direct questions to \NFolio{S3}{84}Nature, and complementing and substantiating theory by visible and palpable Experience. For Experimental Physics, like the Practice of Gunnery, thanks in a great measure to the close alliance which the go-between Telegraphy has brought about between Science and Commerce, has in these days almost become a refined branch of Mechanical Engineering, very changed from those when a James Watt worked at his bench, when Priestley may have used a washhand basin for a Pneumatic Trough, or when a Woollaston\Sic{58} could point to his cupboard as his Laboratory, and to a saucer holding a watch-glass, a lens and a blowpipe as his Philosophical Apparatus.

How delightful it were to be brought into contact with the treasures of antiquity and the music of the most perfect instrument of language, interpreted with Hellenic taste and wit and subtlest intellectual sympathy by my gifted colleague, whom you have just had the pleasure of listening to\Fn{Mr Gildersleeve, late Professor of Greek in the University of Virginia, who, like all of my other American colleagues, has drunk deep out of and been baptized in the perennial springs, in which whoever has been dipped comes out twice the man he was before he went in, which bubble up in those sacred precincts of science, the German Universities, and whose grammatical and other works are familiar to all scholars. I am informed that he is at present engaged in completing a Magnum Opus on Greek Syntax, which is likely to give him constant occupation for the next four or five years to come.}, on whose lips all the bees of Hymettus seem to have settled and left their sweetest honey there; or, under the guidance of our enthusiastic and accomplished junior associate, penetrate to the foundations of our Indo-Germanic tongue; or, if that were not a dream too bright to be realized, to be led to the pure well of English undefiled, by one whose stay among us is, alas! only too short and transitory, who has effected among us what the rewards offered by an Eastern potentate were incompetent to bring forth---the Invention of a New pleasure---the eminent Chaucerian scholar, to whom I shall ever feel I owe a heavy debt of gratitude in supplying an unfailing source of delight, a pillow of repose for my declining years, in bringing to my knowledge and teaching me how to read and enter into the charm of another, a fresher and earlier Shakspeare!

\Center{Ἀλλ' οὐ γὰρ ωὑτὸς πάντ' ἐπίστασθαι βροτῶν}
\Center{Πέφυκεν.}
Even as the case stands, could our trustees but see their way to the institution of a certain number---I must not say of new mathematical chairs, but of additional mathematical professors, through whom I might supplement my deficiencies, and with them interchange ideas and carry on joint studies---I know not where in the wide world, out of my own country, I could feel more content to abide, or where I could find more conveniently within my reach all the materials for a complete mental equipment than within these walls, in this Temple of the Muses, in this free and law-abiding and \NFolio{S3}{85}hospitable land---a land, to borrow the words of a fantastic but, to me, sympathetic rhymester,

\Center{Where tost bark a haven may find,}
\Center{And new earth its roots to bind,}
\Center{Drawing sap with instinct blind,}
\Center{Willow stooping to each wind,}
\Center{Oak, the monarch of its kind.}
I thank you, ladies and gentlemen, for the kindness with which you have listened to my feeble utterances and, bird of night, given up to moping and brooding on my solitary perch, gladly make way for the lark, the herald of the morn, the star conspicuous amidst the effulgence of those Northern Lights\Fn{During the last month, Professors Childs and James Russell Lowell, both of Harvard University, have been giving lectures on Chaucer and Dante at Johns Hopkins University, and Mr Norton, Professor of the Fine Arts, and Mr Fiske, Assistant Librarian at Harvard, on English Cathedrals and the Aryan language and myths at the Peabody Institute. Professor Whitney is at present holding under the spell of his eloquence an audience of some hundreds of people, of both sexes, at the University, with lectures on the History of the Inflexional Structure of the Indo-European languages. There are many ladies in Baltimore who know Greek, and some who are about to enter upon a course of Sanskrit; others whose skill in singing and playing would command attention in any European concert room; and I have heard Professor Childs say that he never was in any city in the world where there was so pronounced a dramatic instinct as in Baltimore. Not to speak or read French and German is rather the exception than the rule. I mention these facts in order that my friends in Europe may well understand that my lot has not been cast among a barbarous or uncultivated race, and that the University has been planted in a congenial soil. Professor Lowell's recitation of his poem on Washington, at the Johns Hopkins Commemoration, “moved many of the audience, men as well as women, even to tears.”}, which, “shooting madly from their spheres” for the last month past, have wandered into \emph{our} latitudes and glowed in \emph{our} sky, the poet whose name is honored wherever the English language is spoken or read, the author of the “Biglow Papers” and the “Ode to Washington.”

\Head{APPENDIX.}
There are three methods of treating the question of the Scale of Fundamental Invariants and Covariants---the \emph{realistic}, the \emph{symbolic} and the \emph{fatalistic} or \emph{peprotic}. In the first of these methods (the explicit or realistic) the derived Quantics, set out in full or abridged, through the intervention of canonical forms, are dealt with. It was thus that I established the scale for Ternary Cubics and for Binary Quartics and Quintics, in my early papers in the \emph{Philosophical Magazine}, the \emph{Cambridge and Dublin Mathematical Journal}, and in my Trilogy, published in the \emph{Philosophical Transactions}. In the second, (the symbolic, schematic or embryonic method,) the derivations are not regarded as actually deduced, but are studied through the medium of the symbolic processes which gave the key to their existence (this is the method \NFolio{S3}{86}pursued with so large a measure of success by Prof. Gordan). The third, (the Deontological or Peprotic,) which precedes the one last named in the order of time, is the method indicated by Professor Cayley, in his memorable Second Memoir on Quantics, published in the \emph{Philosophical Transactions}, which, owing to an error in its application, committed by its illustrious author, has fallen into neglect, and even the validity of whose substratum has been called into question. In this method the qualities of the derived forms, and the modes in which they can be brought into existence, are equally ignored: they are treated as mere Arithmetical existences, and, through the medium of that subtlest of all instruments for putting Nature and Reason to the question---a Partial Differential Equation---the numerical laws to which they are subject are made to depend on a problem in the Partition of Numbers.

This is the method followed in my researches, the validity of which I have established on an irrefragable basis, and which I have extended and modified so as to recover, by its aid alone, all the results obtained by Professors Clebsch and Gordan, and to go beyond them in showing how, with very great probability, (for at present I have not completed a strict apodictic proof of my Cardinal Principle,) an Algebraical Limit may be set to the degree and order of the Fundamental Derivations.

In order that I may not be supposed to be making a gratuitous assertion, I subjoin the Complete Generating Function, by means of which I can obtain the fundamental Invariants and Covariants given in Clebsch's Binären Formen for the Binary Sextic, demonstrate (with the aid of my Cardinal Principle) that there are none others, and establish all the fundamental Syzygants by which they are connected; for it ought to be noticed that alongside of the problem of determining the fundamental scale of Invariants or Covariants, there is the correlative problem, equally deserving of a solution, of determining the fundamental Syzygants, \emph{i.e.} those rational integral functions of the Invariants or Covariants which, expressed in the terms of the coefficients of the Primary Quantic, are identically zero. I find that the total number of Covariants of the order \(m\) in the coefficients, and of \(n\) in the facients, (of course when \(n\) is zero the Covariants become Invariants,) is the coefficient of \(\mathrm{t}^{\mathrm{m}}.\mathrm{v}^{\mathrm{n}}\) in the fraction whose Denominator is
\[(1-\mathrm{t}^2)(1-\mathrm{t}^4)(1-\mathrm{t}^6)(1-\mathrm{t}^{10})(1-\mathrm{t}^2\mathrm{v}^4)(1-\mathrm{t}^2\mathrm{v}^8)(1-\mathrm{t}\mathrm{v}^6)\]
and whose Numerator is
\[\begin{aligned} (1+\mathrm{t}^{15}) &+(\mathrm{t}^3+\mathrm{t}^5+\mathrm{t}^7+\mathrm{t}^8+\mathrm{t}^{10}+\mathrm{t}^{12})\mathrm{v}^2 \\ &+(\mathrm{t}^4+\mathrm{t}^5+\mathrm{t}^6+\mathrm{t}^7+\mathrm{t}^8+\mathrm{t}^9+\mathrm{t}^{10}+\mathrm{t}^{11}+\mathrm{t}^{13}-\mathrm{t}^{17})\mathrm{v}^4 \\ &+(\mathrm{t}^3+\mathrm{t}^4+2\mathrm{t}^6+\mathrm{t}^8+\mathrm{t}^9+\mathrm{t}^{11}-\mathrm{t}^{16})\mathrm{v}^6 \\ &+(\mathrm{t}^3+\mathrm{t}^5+\mathrm{t}^7-\mathrm{t}^{13}-\mathrm{t}^{15}-\mathrm{t}^{17})\mathrm{v}^8 \\ &+(\mathrm{t}^4-\mathrm{t}^9-\mathrm{t}^{11}-\mathrm{t}^{12}-2\mathrm{t}^{14}-\mathrm{t}^{16}-\mathrm{t}^{17})\mathrm{v}^{10} \\ &+(\mathrm{t}^3-\mathrm{t}^7-\mathrm{t}^9-\mathrm{t}^{10}-\mathrm{t}^{11}-\mathrm{t}^{12}-\mathrm{t}^{13}-\mathrm{t}^{14}-\mathrm{t}^{15}-\mathrm{t}^{16})\mathrm{v}^{12} \\ -(\mathrm{t}^5+\mathrm{t}^{20})\mathrm{v}^{16} &-(\mathrm{t}^8+\mathrm{t}^{10}+\mathrm{t}^{12}+\mathrm{t}^{13}+\mathrm{t}^{15}+\mathrm{t}^{17})\mathrm{v}^{14}. \end{aligned}\]

\NFolio{S3}{87}I am thus enabled to show that the fundamental Covariants and Invariants are composed of two classes---Primaries, which are got from the Denominator, and Secondaries, from the Numerator---a distinction of the utmost importance, but which does not disclose itself in Professor Gordan's method. And it ought to be noticed that besides the problem of forming the fundamental scale, there is the not less important one in all cases of determining the \emph{total} number of Invariants and Covariants of any given degree and order to which Gordan's method gives no general clue, but which is absolutely and completely resolved by my extension of the Peprotic method, above indicated. I repeat emphatically that no table of fundamental Invariants and Covariants will serve to calculate the \emph{total number} of a given order and degree in the absence of a correlative table of the fundamental syzygies.

So completely had the Peprotic or partial-differential-equation method fallen into discredit, that I believe no allusion is made to it in Clebsch's work; only a slight reference is made to it in a note in Dr Salmon's new edition of his Modern Higher Algebra, and a condemnation is passed upon it by Professor Faà de Bruno, in his Treatise on Binary Forms, in so far as regards its application to Covariants of Quantics exceeding the fourth degree.

\UnitStart{11}{PAPER 11}{11. On a Generalization of Taylor's Theorem}
\NFolio{S3}{88}\PaperTitle{On a Generalization of Taylor's Theorem}
\SourceLine{\emph{Philosophical Magazine}, \textsc{iv}. (1877), pp. 136--140.}
\textsc{Connected} with the study of the Theory of the symmetrical functions of the differences of the roots of an Algebraical Equation, a theorem presents itself in Dr Salmon's \emph{Lessons on Higher Algebra}, 3rd edition, p. 59, art. 63, only partially indicated and insufficiently demonstrated there, which on a closer inspection will be found to be well deserving of notice as containing a true generalization of Taylor's theorem, leading to a development of the same form, subject to a like law of convergence, and easily demonstrable by the same method as that theorem.

Let \(f\) be \emph{any function whatever} of \(a\), \(b\), \(c\), \(\ldots\), and \(f_1\) the same function of \(a_1\), \(b_1\), \(c_1\), \(\ldots\), where
\[\begin{gathered} a_1=a, \quad b_1=b+ah, \quad c_1=c+2bh+ah^2, \\ d_1=d+3ch+3bh^2+ah^3, \ldots \end{gathered}\]
and let \(\Omega\) represent the operator
\[a\frac{d}{db}+2b\frac{d}{dc}+3c\frac{d}{d.d}+\ldots;\]
then the theorem in question affirms that
\[f_1=f+\Omega.fh+(\Omega.)^2f\frac{h^2}{1.2}+(\Omega.)^3f\frac{h^3}{1.2.3}+\ldots.\]
On making \(a=1\), \(b=x\), \(c=0\), \(d=0\ldots\), the theorem becomes Taylor's. To prove it in its general form, let
\[\phi x=ax^n+nbx^{n-1}+n\frac{n-1}{2}cx^{n-2}+\ldots;\] \NFolio{S3}{89}then, on substituting \(x+h\) for \(x\), \(\phi x\) becomes
\[=a_1x^n+nb_1x^{n-1}+n\frac{n-1}{2}c_1x^{n-2}+\ldots.\]
Let \(h\) become \(h+\delta h\), then obviously
\[\delta f_1=\frac{d}{dh}f_1\delta h.\]
But we may obtain the new values of \(a_1\), \(b_1\), \(c_1\), \(\ldots\) corresponding to the change of \(h\) into \(h+\delta h\), by substituting in \(\phi x\) first \(x+\delta h\) and then \(x+h\) for \(x\).

The effect of the first substitution is to change \(a\), \(b\), \(c\), \(\ldots\) into \(a+\delta a\), \(b+\delta b\), \(c+\delta c\), \(\ldots\), where
\[\delta a=0, \quad \delta b=a\delta h, \quad \delta c=2b\delta h, \quad \delta d=3c\delta h, \ldots.\]
Hence the increment
\[\delta f_1=\left(a\frac{d}{db}+2b\frac{d}{dc}+3c\frac{d}{d.d}\ldots\right)f_1.\delta h;\]
consequently
\[\frac{d}{dh}f_1=\Omega.f_1.\FnM{en34}\]\FnT{en34}{Or without introducing \(\phi x\), the equations between \(a_1\), \(b_1\), \(c_1\ldots\) and \(a\), \(b\), \(c\), \(\ldots\) show by direct inspection that the effect upon the former is the same, whether we augment \(h\) by \(\delta h\) or \(b\), \(c\), \(d\ldots\) respectively and simultaneously by \(a\delta h\), \(2b\delta h\), \(3c\delta h\), \(\ldots\) so that \(\frac{d}{dh}f_1=\Omega.f_1\), as in the text.}
Hence, if we write
\[f_1=f+Bh+Ch^2+Dh^3+\ldots,\]
we shall have
\[\begin{aligned} &B+2Ch+3Dh^2+\ldots \\ &=\Omega f+\Omega Bh+2\Sic{59}\Omega Ch^2+\ldots. \end{aligned}\]
Hence
\[B=\Omega.f, \quad C=\frac{1}{2}(\Omega.)^2f, \quad D=\frac{1}{2.3}(\Omega.)^3f\ldots;\]
and consequently
\[f_1=f+\Omega.f\Sic{60}+(\Omega.)^2f\frac{h^2}{1.2}+(\Omega.)^3f\frac{h^3}{1.2.3}+\ldots,\FnM{en35}\]\FnT{en35}{Consequently, if \(\Omega f\) vanishes, since also \((\Omega.)^if\) will also vanish for all values of \(i\), we shall have \(f_1=f\). It is this fact of \((\Omega f=0)\) being the complete solution of \((f_1=f)\) which constitutes the importance of the theorem in the Calculus of Invariants.}
and the first part of the theorem is demonstrated. It will of course be understood that \((\Omega.)^i\) means not \((\Omega^i).\), but \(\Omega.\Omega.\Omega.\) (to \(i\) factors).

\NFolio{S3}{90}Lagrange's or any other rule for the Remainder in the old Taylor's theorem may be extended to this generalization of it; that is to say, if in the development of \(f_1\) we stop at the \(n\)th term, the \emph{remainder} will be equal to
\[\frac{h^n}{\Pi n}(\Omega.)^nf(\alpha, \beta, \gamma\ldots),\]
where \(\alpha\), \(\beta\), \(\gamma\ldots\) are what \(a_1\), \(b_1\), \(c_1\ldots\) become when we write \(\theta h\) for \(h\), \(\theta\) being some proper positive fraction. The demonstration proceeds \emph{pari passu} for the generalized form and for Taylor's case of it. Thus, consider Bertrand's proof as given in Williamson's \emph{Calculus}, second edition, p. 64.

The \emph{lemma} upon which the proof depends takes the form, that if \(f_1\) (supposed continuous between two values of \(h\)) has the same value (zero, as it happens in the matter in hand) for two values of \(h\), \(\Omega f\) must vanish for some intermediate value of \(h\); which is obviously true, since \(\delta f=\Omega f\delta h\). The rest of the demonstration remains essentially the same, \emph{mutatis mutandis}, at each point as for Taylor's theorem properly so called.

The theorem above established easily admits of extension to the case of \(a_1\), \(b_1\), \(c_1\ldots\) being the values assumed by \(a\), \(b\), \(c\ldots\), when in the quantic \((a,\penalty300  b,\penalty300  c\ldots\Qbr x,\penalty300  y,\penalty300  z)^n\) we substitute \(x+hy+kz+\ldots\) for \(x\). We may thus obtain a theorem which will bear to Taylor's theorem for any number of variables the same relation as the theorem given in the text to Taylor's theorem for a single variable.

Since the effect of changing \(x\) into \(x+h+\delta h\) may be obtained either by first substituting \(x+h\) for \(x\) and then \(x+\delta h\) for \(x\) in \(\phi x\), or by a reversal of the order of these two processes, we obtain the interesting consequence that the two operators
\[a\frac{d}{db}+2b\frac{d}{dc}+3c\frac{d}{d.d}+\ldots\]
and
\[a_1\frac{d}{db_1}+2b_1\frac{d}{dc_1}+3c_1\frac{d}{d.d_1}+\ldots\]
are absolutely identical,---a theorem which of course admits, but not without a somewhat complicated process, of an \emph{à posteriori} direct proof; so that the operator \(\Omega\) is to all intents and purposes what Professor Cayley calls a semi-invariant or pene-invariant, but to which I am accustomed to give the name of a \emph{differentiant} to \(\phi x\).

Finally, it may be observed that a development for \(f_1\) may be obtained by the use of the ordinary Taylor's theorem for \emph{several} variables. If we make use of this method, and write in addition to
\NFolio{S3}{91}\[\begin{aligned} \Omega &=a\frac{d}{db}+2b\frac{d}{dc}+3c\frac{d}{d.d}+\ldots, \\ \Omega_1 &=a\frac{d}{dc}+3b\frac{d}{d.d}+6c\frac{d}{d.e}+\ldots, \\ \Omega_2 &=a\frac{d}{d.d}+4b\frac{d}{d.e}+10c\frac{d}{d.f}+\ldots, \\ \text{\&c.} &=\text{\&c.}, \end{aligned}\]
we shall obtain the noteworthy symbolical and absolute identity
\[e^{h\Omega.}=e^{h\Omega+h^2\Omega_1+h^3\Omega_2+\ldots}\FnM{en36},\]\FnT{en36}{If we write \[\Delta=(-\Omega.+\Omega)h+\Omega_1h^2+\Omega_2h^3+\ldots,\] we ought to have \(e^{\Delta}-1=0\), and the coefficients in the expansion of \(e^{\Delta}-1\) according to ascending powers of \(h\) ought all to vanish identically; and so they will be found to do, provided that in each such coefficient expressed as the sum of the product of powers of \(\Omega_0\), \(\Omega_1\), \(\Omega_2\), \(\ldots\) and of \(\Omega.\) the power of the \emph{dotted} \(\Omega\) be taken last in order. As soon as that expansion is made (but of course not before) we may write \(\Omega.-\Omega=0\), and we may readily calculate \emph{à priori} the value of each power of \((\Omega.-\Omega)\); thus we shall obtain \[(\Omega.-\Omega)^2=\Omega.^2-2\Omega\Omega.+\Omega^2=\Omega.^2-2\Omega^2+\Omega^2=2\Omega_1;\] and so by a similar calculation, having first determined \(\Omega.^2\), \(\Omega.^3\), \(\Omega.^4\), \&c., we shall obtain \[(\Omega.-\Omega)^3=6\Omega_2, \quad (\Omega.-\Omega)^4=24\Omega_3+12\Omega_1^2, \text{ \&c.};\] on substituting these values in \(\Delta+\frac{\Delta^2}{1.2}+\frac{\Delta^3}{1.2.3}+\ldots\) the coefficients of the several powers of \(h\) will be found to vanish. \NPar The appearance in the above process of a zero whose powers are not zero is a phenomenon which will not shock those who are acquainted with Professor Peirce's discussions of possible algebras; but it is new to find it occur in working out a symbolical identity.}
which may be verified, but not without some little trouble, by direct expansion.

If we use \(\Omega!\) to signify that \(\Omega\) is to be used as a pure operator on the matter coming after it (operating that is to say solely on the symbols of quantity \(a\), \(b\), \(c\), \(\ldots\) and not on the operators \(\frac{d}{da}\), \(\frac{d}{db}\), \(\frac{d}{dc}\ldots\)), we shall have
\[\Omega_1=\frac{(\Omega!\Omega)}{1.2}, \quad \Omega_2=\frac{(\Omega!\Omega!\Omega)}{1.2.3},\]
and so on. Hence the “noteworthy” symbolical equation above written may be put under the hypersymbolical form
\[e^{h\Omega.}=e^{(e^{h\Omega!}-1)\frac{\Omega}{\Omega!}}\]
a suggestive identity that may possibly call forth a sneer from the mathematical cynic, but not from the thoughtful mathematician, who, aware that algebra is in its essence a language which it is the proper business of his art to fathom and develop, is prompt to recognize every step in expression as a gain in power.

\NFolio{S3}{92}The theorem \(f_1=e^{h\Omega.}f\) having, as far as I am aware, been first given by Dr Salmon in a form, if not quite complete, still sufficient for the immediate purpose to which it was to be applied, ought, I think, in justice to bear his name; and I see no reason why Salmon's Theorem in its totality should not be expected in the future to bear new fruit in algebraical expansions and other uses as important as have flowed from the one familiar and simplest case of it, known as Taylor's Theorem. Thus, \emph{ex. gr.}, for the special case where \(f_1\) becomes a function of one only of the quantities \(b_1\), \(c_1\), \(\ldots\) the Salmonian theorem reproduces Arbogast's celebrated one for expanding a rational integral function by the method of derivations, but under a greatly improved form of notation, and with the advantage of a test of convergency supplied by the \emph{limit to the remainder} given in the text above. Who on a first casual reading could have imagined that Arbogast's problem in the differential calculus was virtually solved in an improved form in an article treating “on the symmetrical functions of the differences of the roots of an equation”? “\emph{Que diable allait-il faire dans cette galère là?}” may rise to the lips of many a reader on being made acquainted with the fact\Fn{Using \(Q\) to denote any rational integral function of \(x\), Salmon's theorem is a theorem for expanding any function of \(Q\), \(\frac{dQ}{dx}\), \(\frac{d^2Q}{dx^2}\), \(\ldots\) in terms of ascending powers of \(x\).}.

\UnitStart{12}{PAPER 12}{12. On Invariants}
\NFolio{S3}{93}\PaperTitle{On Invariants}
\SourceLine{\emph{Comptes Rendus}, \textsc{lxxxv}. (1877), pp. 992--995, 1035--1039, 1091--1092.}
The theory I have set out in my last communications to the Academy rests on the following theorem. Let us begin with the case of a single quantic of degree \(i\) in the variables \(x\) and \(y\), say \((a,\penalty300  b,\penalty300  c,\penalty300  \ldots,\penalty300  l)(x,\penalty300  y)^i\). I call a differentiant of this quantic any rational integral function that retains its value when the coefficients of the given quantic are replaced by the coefficients of the quantic we get by substituting \(x+hy\) for \(x\). Then the number of these differentiants of order \(j\) in the coefficients and weight \(w\) with respect to \(x\) is the difference between two numbers: the number of combinations of any \(j\) of the numbers \(0.1.2.\ldots i\) (repeated as often as we please) whose sum is \(w\), less the number of like combinations whose sum is \((w-1)\). Let us call the operator \(a\frac{d}{db}+2b\frac{d}{dc}+3c\frac{d}{dd}+\ldots=\Omega\). The necessary and sufficient condition for \(D\) to be a differentiant is that \(\Omega D\) be identically zero. It follows easily that the number of linearly independent \(D\) of weight \(w\) and order \(j\), say \(D(w:i,j)\), cannot be less than the difference mentioned above, namely \((w:i,j)-\{(w-1);i,j\}\). If the equations contained in the identity \(\Omega D=0\) are independent, the value of \(D(w:i,j)\) will be equal to
\[(w:i,j)-\{(w-1);i,j\};\]
if they are not independent, this number will be \emph{greater} than
\[(w:i,j)-\{(w-1);i,j\}.\]

In a communication I have just sent to \emph{Mr. Borchardt's Journal}, I have succeeded in giving a rigorous proof that \(D(w:i,j)\) is equal to the difference just cited, which we may call \(\Delta(w:i,j)\). For if this equality were not true for all values of \(w\), beginning with the greatest possible, that is, \(\frac{ij}{2}\) or \(\frac{ij-1}{2}\), we would have for this \emph{maximum} value of \(w\)
\[D(w:i,j)+D\{(w-1):i,j\}+D\{(w-2):i,j\}+\ldots+D(0:i,j)>(w:i,j),\]
\NFolio{S3}{94}an inequality that cannot hold, as I prove by a very beautiful and very easy method. We owe the statement of the proposition \(D(w:i,j)=\Delta(w:i,j)\) to Mr. Cayley; but this great geometer had succeeded in proving rigorously only the inequality \(D(w:i,j)=\text{ or }>\Delta(w:i,j)\).

Doubts had even been expressed about the truth of the proposition \(D(w:i,j)=\Delta(w:i,j)\), which is now safe from every objection. Let us pass to the case of several quantics \((a,\penalty300  b,\penalty300  c\ldots)(x,\penalty300  y)^i\), \((a,\penalty300  b,\penalty300  c\ldots)(x,\penalty300  y)^{i'}\), \(\ldots\). I have extended Mr. Cayley's method to this more general case. By a procedure analogous to his for a single quantic, I establish the proposition
\[D(w:i,j:i',j':\ldots)=\text{ or }>(w:i,j:i',j':\ldots)-\{(w-1):i,j:i',j':\ldots\},\]
where the left side of the equation means the number of linearly independent differentiants belonging to the given system of quantics, of orders \(j\), \(j'\), \(\ldots\), in the successive quantics and of weight \(w\) with respect to \(x\); and \((n:i,j:i',j':\ldots)\) means, for any value of \(n\), the number of combinations of \(j\) of the numbers \((0,\penalty300  1,\penalty300  2,\penalty300  3,\penalty300  \ldots,\penalty300  i)\), \(j'\) of the numbers \((0,\penalty300  1,\penalty300  2,\penalty300  \ldots,\penalty300  i')\), \(\ldots\), whose combined sum is \(n\). Then, by exactly the same method as for a single quantic, I prove that the inequality
\[\begin{aligned} D(w:i,j:i',j':\ldots)+D\{(w-1):i,j:i',j':\ldots\}+\ldots & \\ +D(0:i,j:i',j':\ldots)>(w:i,j:i',j':\ldots), & \end{aligned},\]
where \(w\) is the maximum value of the weight \(w\), cannot hold, and that consequently for \emph{all} values of \(w\),
\[D(w:i,j:i',j':\ldots)=\Delta(w:i,j:i',j':\ldots).\]

So the theory for constructing the generating function I have been using now rests on an unassailable foundation. But even without this newly found proof, the evidence for its truth was for the time being enough \emph{moral} proof of what we assumed: besides the \emph{a priori} improbability that any of the equations of condition given by the formula \(\Omega D=0\) should depend on the others, there was the perfect agreement, in every case where we could make the comparison, between the results found on the assumption of independence and those found by other methods. Now, remarkably enough, much the same difficulty returns when we use the generating function not to count the linearly independent invariant derivatives of a given type but to deduce from it the scale of elementary derivatives (\emph{Grundformen}). In short, the difficulty that has now disappeared from the formation of the generating fraction still persists when we come to interpret the fraction so as to reach the scale of \emph{Grundformen}, but with a certain difference. For the proposition just proved, the difficulty was \NFolio{S3}{95}to show that there were no syzygetic relations of any kind. But in the application I am speaking of, we necessarily admit certain such relations, which \emph{reveal themselves} as a consequence of the elementary law governing every algebraic combination of invariants. What we assume is that there are no such relations (so to speak, \emph{hidden}) beyond those whose existence is apparent.

If one were to deny that this assumption is correct, here is what would happen: the elementary forms (\emph{Grundformen}) found by admitting it would still stand as such; there would merely be the possibility (metaphysical, so to speak) that there are others besides. Take, for example, the case of two quartics. Mr. Gordan gave 30 forms, of which I proved 2 superfluous, so 28 remain. Mr. Gordan's method does not suffice to prove that this number is not still liable to be reduced below 28; my method, on the other hand, though it provisionally leaves a metaphysical doubt hanging over the existence of more than 28, leaves no doubt that at least these 28 stand. We are therefore certain that the 28 in question form the fundamental scale. Mr. Gordan's method guarantees that there are no more than 28, the English method that there are no fewer than 28 elementary invariants and covariants; so the number is 28, neither more nor less. It will be understood that the uncertainty I speak of in applying the English method is only provisional and, so to speak, metaphysical. The evidence, to tell the truth, is overwhelming and can leave no moral doubt that the hidden or latent syzygetic relations I spoke of have no place in the realm of reality. Still, it seems well to confirm this \emph{postulatum} by giving further examples, as I am about to do, of the agreement between the results it leads to and those found by other methods. Besides, it should be remembered that each of my generating fractions gives results beyond the formation of the fundamental scale that neither Mr. Gordan's method nor any other known method can give. It gives, absolutely and without the suggestion of any metaphysical doubt, the total number of invariants, covariants, etc., that are linearly independent, of given degrees and orders; and once the absolute truth of the conclusion about the fundamental scale for a given case is either admitted or proved by the evidence, it gives at the same time and immediately all the syzygetic relations that can connect the forms that enter into the fundamental scale. More than that, not only are the \emph{Grundformen} not independent, but in general neither are the equations that connect them. Here is the true idea of these successive relations:

We begin with the \emph{Grundformen}. Then there will be algebraic functions, which we may call \emph{syzygants} of the first rank, that vanish when we substitute for the \emph{Grundformen} \NFolio{S3}{96}their values as functions of the coefficients of the given quantics. Likewise there will be algebraic functions of these syzygants, which we may call syzygants of the second rank, that vanish when we substitute for the syzygants of the first rank their values as functions of the \emph{Grundformen}, and so on, giving a succession of syzygants of higher and higher rank, with a finite fundamental scale for the syzygants of each rank. I believe that the index of the ascending ranks never goes to infinity. From this point of view, the fundamental forms (\emph{Grundformen}) themselves may be regarded as syzygants of rank zero. Now my generating fraction gives the means of finding the fundamental scale for syzygants of any rank. The procedure is as simple for rank zero as it is for rank one. For syzygants of higher rank the calculation may be a little more complicated, and so far I have not ventured into it. It is curious to notice the reversal of roles between the two problems, one of finding the elementary forms and the successive syzygants that follow from them, the other of finding the total number of derived forms of a given type. One would have thought \emph{a priori} that the first problem must be solved before the second could be. But in reality the investigation goes the other way. Thanks to Mr. Cayley's initiative, admirable for all time, in his second Memoir on \emph{Quantics}, we know how to solve the second problem at a stroke, and from the very form of that solution we derive, step by step, the solution of the first.

\ShortRule
I shall give the generating fractions for three new cases in which we can compare the results for the fundamental scale with results already known. These three cases are: (1) a system containing a linear and a cubic form; (2) a system containing a quadratic and a cubic form; (3) a system of two cubics. In a forthcoming communication I shall give the theory that applies to the cases of an indefinite number of linear forms and an indefinite number of quadratic forms. There is a truly surprising connection between these cases. I need hardly say that, given the considerations that limit the horizon of the German school's researches on algebraic forms, these two cases afford scarcely any foothold for building a theory, or rather, the theory that is built is exhausted in a few words. In contrast, on the guiding ideas of the English method, these two cases lead to a very extensive theory and to investigations of the highest interest. The first case, in fact, is the theory of the syzygetic relations of functions of the differences of \NFolio{S3}{97}any given number of quantities, a theory that must in turn have a strong effect on those of forms of any degree. Moreover, in treating both cases I shall have occasion to give a solution of certain problems of ordinary algebra of the greatest beauty, by appealing to algebraic principles that I believe to be of an entirely new kind.

Let us begin with the case of a system consisting of a linear form and a cubic. The denominator of the generating fraction in canonical form will be
\[(1-b^4)(1-b^2a^2)(1-ba^3)(1-ax)(1-b^2x^2)(1-bx^3),\]
where \(a\) is the symbol for the linear function and \(b\) for the cubic. Thus there will be six primary fundamental forms: the invariant and the Hessian of the cubic, the two given forms, their resultant (typified by \(ba^3\)), and the resultant of the Hessian and the linear form, typified by \(b^2a^2\).

The numerator is
\[\begin{array}{ll} 1+a^3b^3 & +(-ab^3-a^4b^6)x^4 \\ +(a^2b+ab^2+a^2b^3-a^4b^3)x & +(b^3-a^2b^3-a^3b^4-a^2b^5)x^3 \\ +(ab+ab^3-a^3b^3-a^3b^5)x^2. & \end{array}.\]

The positive terms lose nothing when subjected to tamisage. There remain, then, seven secondary fundamental forms:
\[\begin{array}{ll} \text{1 invariant typified by} & 3.3.0 \\ \text{3 linear covariants} & 2.1.1 \quad 1.2.1 \quad 2.3.1 \\ \text{2 quadratic covariants} & 1.1.2 \quad 1.3.2 \\ \text{1 cubic covariant} & 0.3.3 \end{array},\]
the last belonging to the cubic taken by itself.

Take, in the second place, the system consisting of a quadratic and a cubic. The symbol \(a\) will stand for the first and \(b\) for the second.

The generating fraction, in its canonical form, will have for its denominator
\[(1-a^2)(1-b^4)(1-ab^2)(1-a^3b^2)(1-ax^2)(1-bx^3)(1-b^2x^2)\]
and for its numerator
\[\begin{aligned} &(1+a^3b^4) \\ &+(ab+a^2b+ab^3+a^2b^3)x \\ &+(ab^2+a^2b^2+a^3b^2+a^2b^4-a^4b^4-a^3b^6)x^2 \\ &+(ab+b^3-a^2b^3-ab^5-a^2b^5-a^3b^5)x^3 \\ &+(-a^2b^4-a^3b^4-a^2b^6-a^3b^6)x^4 \\ &+(-ab^3-a^4b^7)x^5. \end{aligned}\]

\NFolio{S3}{98}The constant product of each conjugate pair is, as we see, \(-a^4b^7x^5\), and the ratio, which is always constant between the conjugate terms that appear in the part without \(x\) and the part multiplying the highest power of \(x\) in these generating fractions, is \(-ab^3\).

Thus we have seven primary fundamental forms: the two invariants of the given forms taken separately; two other invariants whose orders in the coefficients of the quadratic and the cubic, respectively, are \((1, 2)\) for one and \((3, 2)\) for the other; the two given forms themselves; and the Hessian of the cubic.

As for the numerator, we see that the only positive coefficients that disappear in the tamisage are \(a^2b^2x^2\), \(a^3b^2x^2\), \(a^2b^4x^2\). This leaves the eight secondary fundamental forms represented by these numbers:
\[\begin{array}{lc} \text{1 invariant} & 3.4.0 \\ \text{4 linear covariants} & 1.1.1 \quad 2.1.1 \quad 1.3.1 \quad 2.3.1 \\ \text{1 quadratic covariant} & 1.2.2 \\ \text{2 cubic covariants} & 1.1.3 \quad 0.3.3 \end{array},\]
the last belonging to the given cubic taken by itself.

As a last case take the system consisting of two binary cubics, with \(a\) and \(b\) as their symbols.

The denominator of the canonical generating fraction will be
\[\begin{aligned} &(1-a^4)(1-b^4)(1-ab)(1-ab^3) \\ &\quad \times(1-a^3b)(1-ax^3)(1-a^2x^2)(1-bx^3)(1-b^2x^2) \end{aligned},\]
giving nine primary fundamental forms, of which the invariants and Hessians of the given cubics make up 6, with the three invariants whose symbols are \(ab:ab^3:a^3b\) in addition. Its numerator will be
\[\begin{aligned} &1+a^2b^2+a^3b^3+a^5b^5 \\ &+(ab^2+a^2b+ab^4+a^4b+a^3b^2+a^2b^3+a^3b^4+a^4b^3)x \\ &+(ab+ab^3+a^2b^2+a^3b+a^3b^3+a^4b^4-a^5b^7-a^7b^5)x^2 \\ &+(a^3+a^2b+ab^2+b^3-a^4b-ab^4-ab^6-2a^3b^4-2a^4b^3-a^6b-a^3b^6-a^6b^3-a^5b^6-a^6b^5)x^3 \\ &+(ab-ab^5-a^2b^4-a^3b^3-a^4b^2-a^5b-a^2b^6-2a^3b^5-2a^4b^4 \\ &\quad -2a^5b^3-a^6b^2-a^3b^7-a^4b^6-a^5b^5-a^6b^4-a^7b^3+a^7b^7)x^4 \\ &+(-a^2b^3-a^3b^2-a^2b^5-a^5b^2-a^2b^7-2a^4b^5-2a^5b^4 \\ &\quad -a^7b^2-a^4b^7-a^7b^4+a^5b^8+a^6b^7+a^7b^6+a^8b^5)x^5 \\ &+(-ab^3-a^3b+a^4b^4+a^5b^5+a^5b^7+a^6b^6+a^7b^5+a^7b^7)x^6 \\ &+(a^4b^5+a^5b^4+a^5b^6+a^6b^5+a^4b^7+a^7b^4+a^6b^7+a^7b^6)x^7 \\ &+(a^3b^3+a^5b^5+a^6b^6+a^8b^8)x^8. \end{aligned}\]

Notice that the general constant product for conjugate terms is here \(+a^8b^8x^8\). Of course, every term with a coefficient, say \(k\), must be counted as \(k\) terms with coefficient one, each of which is paired with its conjugate. Notice also the constant ratio of \(1:a^3b^3\) between the four terms at the beginning and the coefficients of the \NFolio{S3}{99}four at the end, and further, the partial constant product for these two groups, that is, \(a^5b^5\) for the one and consequently \(a^{11}b^{11}\) for the other. These three theorems, the general constant product, the constant product for the part that represents the invariants, and the constant ratio between the terms of this part and the same number of coefficients at the end, are permanent characters of all the generating fractions used to calculate invariants, and can be proved \emph{a priori}.

On subjecting the positive terms to tamisage, we find without difficulty that only the following remain:
\[\begin{aligned} &a^2b^2, \quad a^3b^3. \\ &ab^2x, \quad a^2bx, \quad ab^4x, \quad a^4bx, \quad a^3b^2x, \quad a^2b^3x, \quad a^3b^4x, \quad a^4b^3x, \\ &abx^2, \quad ab^3x^2, \quad a^2b^2x^2, \quad a^3bx^2. \\ &a^3x^3, \quad a^2bx^3, \quad ab^2x^3, \quad b^3x^3. \\ &abx^4. \end{aligned}\]

There are therefore 19 secondary fundamental forms, \emph{namely}:
\[\begin{array}{lcl} \text{2 invariants} & \text{typified by} & 2.2.0 \quad 3.3.0 \\ \text{8 linear covariants} & \text{„} & 1.2.1 \quad 2.1.1 \quad 1.4.1 \quad 4.1.1 \quad 3.2.1 \quad 2.3.1 \quad 3.4.1 \quad 4.3.1 \\ \text{4 quadratic covariants} & \text{„} & 1.1.2 \quad 1.3.2 \quad 2.2.2 \quad 3.1.2 \\ \text{4 cubic covariants} & \text{„} & 3.0.3 \quad 2.1.3 \quad 1.2.3 \quad 0.3.3 \\ \text{1 quartic covariant} & \text{„} & 1.1.4. \end{array}\]

The results agree perfectly with Mr. Salmon's summary, based on the work of Messrs. Clebsch and Gordan: \emph{Lessons on Higher Algebra}, 3rd edition, p. 186. Their findings are thus fully confirmed, so that we know \emph{apodictically} that their table of \emph{Grundformen} can contain nothing superfluous in this case.

\ShortRule
Here I must make a very important remark about the omission of a certain procedure that, in my method, must precede tamisage. The omission is of no importance in the cases we have considered, for the circumstances that make this additional step necessary do not arise in those cases. It does not seem to be called for often except when the given system includes a very large number of forms, a number that apparently grows with the degrees of those forms. This phenomenon, which I am about to describe, first arose in the study of systems of linear or quadratic forms, and only when the system contained no fewer than four forms. In all eight generating fractions I have given in this Note and in my previous communications, it is easy to see that if the fractions are expanded into series, none of the positive coefficients is diminished. But when this does happen, that is, when such a coefficient either disappears or is diminished, then the diminished number must replace the coefficient \NFolio{S3}{100}in the numerator (it can be zero but, as I proved in the article already cited, intended for \emph{Crelle's Journal}, never negative). As a general rule, then (though it is hardly ever necessary in practice), each coefficient must be subjected to this examination, which I call \emph{triage}. Here, then, is the full list of my procedures for reaching the scale of invariant forms or fundamental derivatives:

(1) Forming the generating fraction in its raw form, whose expansion would give a series extending to infinity in two directions, which might be called a \emph{bivergent} series;

(2) Cutting off the part with negative exponents and substituting a reduced generating fraction whose expansion as a series will be \emph{univergent};

(3) Multiplying the numerator and denominator of the reduced fraction by a common factor chosen to put the denominator in a form in which each factor it contains, such as \(1-a^{\alpha}b^{\beta}c^{\gamma}\ldots x^{\lambda}\), corresponds to a covariant or invariant of type \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\), \(\lambda\). This condition is met if the term \(a^{\alpha}b^{\beta}c^{\gamma}\ldots x^{\lambda}\) does not disappear when the fraction is expanded as a series. The fraction is then canonical;

(4) Triage to diminish or remove positive coefficients of the numerator when necessary;

(5) Tamisage applied to the coefficients thus sorted.

It is also worth pointing out that without forming the generating function we can use my method to solve the following problem completely by purely arithmetical means; this is in fact the part left unfinished in Mr. Gordan's theory:

\emph{Given the types of a collection of forms among which all the} Grundformen \emph{of a given system of forms are contained, we wish to eliminate all those that are superfluous.}

This is how I put Mr. Gundelfinger's results to the test for the case of a system consisting of a cubic and a quartic, for I have drawn back for the moment from the enormous labor it would take to form the generating fraction for this case. As a result of this examination (allowing for the possibility of arithmetical errors), I believe I can assert that of the sixty-four supposed \emph{Grundformen}, two are superfluous, but the other sixty-two still stand. I intend to return to this particular case in another communication that I hope to have the honor of making to the Academy on the subject.

\UnitStart{13}{PAPER 13}{13. On the Limits to the Order and Degree of the Fundamental Invariants of Binary Quantics}
\NFolio{S3}{101}\PaperTitle{On the Limits to the Order and Degree of the Fundamental Invariants of Binary Quantics}
\SourceLine{\emph{Proceedings of the Royal Society of London}, \textsc{xxvii}. (1878), pp. 11, 12.}
\textsc{The} developments which I have recently given to Professor Cayley's second method of dealing with invariants (the first method being that which has been exclusively used by Professor Gordan), has led me through the theory of the Canonical Generating Fraction to the following results, showing that the degree and order of the fundamental invariants and covariants to a quantic or system of quantics are subject to algebraical limits of a very simple kind, and I think it right that these results should not be withheld from the knowledge of those who are pursuing another and, as it seems to me, much more arduous and less promising direction of inquiry into the same subject.

By order I mean the dimensions of a derived form in the coefficients of its primitive (Clebsch and Gordan's \emph{grad}), and by degree the dimensions in the variables (Clebsch and Gordan's \emph{ordnung}).

First as to degree.

If there be a system of \(n\), \(n'\), \(n''\ldots\) odd degreed quantics and \(\nu\), \(\nu'\), \(\ldots\) \&c., even ones, then (with the exception of the case when the system reduces to a single linear function or a single quadratic) the degree of any irreducible covariant to the system has for a superior limit \(\Sigma\left(\frac{n^2+1}{2}\right)+\Sigma\left(\frac{\nu^2}{2}\right)-2\).

Thus, for example, where there is but one quantic, the limit is \(\frac{n^2-3}{2}\) or \(\frac{\nu^2-4}{2}\), according as the degree is \(n\) odd or \(\nu\) even.

Secondly, as to order.

As the expressions become somewhat complicated when there are several quantics, I shall confine myself to a statement applicable to a single quantic, \NFolio{S3}{102}distinguishing between the three cases when \(n\) (its degree) is evenly even, oddly even, and odd.

\emph{A.} When \(n\) contains 4, the superior limits for the order of the invariants and covariants respectively are for the former \(\frac{(n+1)(n-4)}{2}\), and for the latter \(\frac{(n+2)(n-3)}{2}\).

\emph{B.} When \(n\) is even, but not divisible by 4, and is greater than 2, the limits for the two species are \(\frac{3n^2-6n-12}{4}\) and \(\frac{(n+2)(3n-8)}{4}\) respectively.

\emph{C.} When \(n\) is any odd number greater than 3, the order of the invariants has for its limit \(\frac{3}{2}(n+1)(n-3)\), and when it is any odd number greater than unity, the order of the covariants has for its limit \(\frac{3n^2-4n-9}{2}\).

Further investigations will, I have good reason to believe, lead to considerably lower limits than those given for cases \(B\) and \(C\).

Although morally certain, the three formulæ \(A\), \(B\), \(C\) cannot be considered at present apodictically established; the formula respecting the limit to \emph{degree} may, I believe, be regarded as admitting of a complete demonstration. There exists, however, a superior limit to the orders of the fundamental invariants or covariants, which may be regarded as subject to direct demonstration even in our present state of knowledge; this when \(n\) is even is \(n^2-2n-3\) for invariants, and \(n^2-n-4\) for covariants; and when \(n\) is odd, the corresponding limits are \(2n^2-3n-5\) for invariants, and \(2n^2-2n-5\) for covariants. But I have no moral doubt whatever of the validity of the formulæ \(B\) and \(C\) as they stand, and next to none of the validity of formula \(A\).

\UnitStart{14}{PAPER 14}{14. Chemistry and Algebra}
\NFolio{S3}{103}\PaperTitle{Chemistry and Algebra}
\SourceLine{\emph{Nature}, \textsc{xvii}. (1877--1878), pp. 284, 309.}
\textsc{It} may not be wholly without interest to some of the readers of \emph{Nature} to be made acquainted with an analogy that has recently forcibly impressed me between branches of human knowledge apparently so dissimilar as modern chemistry and modern algebra. I have found it of great utility in explaining to non-mathematicians the nature of the investigations which algebraists are at present busily at work upon to make out the so-called \emph{Grundformen} or irreducible forms appurtenant to binary quantics taken singly or in systems, and I have also found that it may be used as an instrument of investigation in purely algebraical inquiries. So much is this the case that I hardly ever take up Dr Frankland's exceedingly valuable \emph{Notes for Chemical Students}, which are drawn up exclusively on the basis of Kekulé's exquisite conception of \emph{valence}, without deriving suggestions for new researches in the theory of algebraical forms. I will confine myself to a statement of the grounds of the analogy, referring those who may feel an interest in the subject and are desirous for further information about it to a memoir which I have written upon it for the new \emph{American Journal of Pure and Applied Mathematics}, the first number of which will appear early in February.

The analogy is between atoms and \emph{binary} quantics exclusively.

I compare every binary quantic with a chemical atom. The number of factors (or rays, as they may be regarded by an obvious geometrical interpretation) in a binary quantic is the analogue of the number of \emph{bonds}, or the \emph{valence}, as it is termed, of a chemical atom.

Thus a linear form may be regarded as a monad atom, a quadratic form as a duad, a cubic form as a triad, and so on.

An invariant of a system of binary quantics of various degrees is the analogue of a chemical substance composed of atoms of corresponding \emph{valences}. \NFolio{S3}{104}The order of such invariant in each set of coefficients is the same as the number of atoms of the corresponding \emph{valence} in the chemical compound.

A co-variant is the analogue of an (organic or inorganic) compound radical. The orders in the several sets of coefficients corresponding, as for invariants, to the respective valences of the atoms, the free valence of the compound radical then becomes identical with the degree of the co-variant in the variables.

The weight of an invariant is identical with the number of the bonds in the chemicograph of the analogous chemical substance, and the weight of the leading term (or basic differentiant) of a co-variant is the same as the number of bonds in the chemicograph of the analogous compound radical. Every invariant and covariant thus becomes expressible by a \emph{graph} precisely identical with a Kekuléan diagram or chemicograph. But not every chemicograph is an algebraical one. I show that by an application of the algebraical law of reciprocity every algebraical graph of a given invariant will represent the constitution in terms of the roots of a quantic of a type reciprocal to that of the given invariant of an invariant belonging to that reciprocal type. I give a rule for the geometrical multiplication of graphs, that is, for constructing a \emph{graph} to the product of in- or co-variants whose separate graphs are given. I have also ventured upon a hypothesis which, whilst in nowise interfering with existing chemicographical constructions, accounts for the seeming anomaly of the isolated existence as “monad molecules” of mercury, zinc, and arsenic---and gives a rational explanation of the “mutual saturation of bonds.”

I have thus been led to see more clearly than ever I did before the existence of a common ground to the new mechanism, the new chemistry, and the new algebra. Underlying all these is the theory of pure colligation, which applies undistinguishably to the three great theories, all initiated within the last third of a century or thereabouts by Eisenstein, Kekulé, and Peaucellier.

\UnitStart{15}{PAPER 15}{15. On the Law of Reciprocity for the Invariants and Covariants of Binary Quantics}
\NFolio{S3}{105}\PaperTitle{On the Law of Reciprocity for the Invariants and Covariants of Binary Quantics}
\SourceLine{\emph{Comptes Rendus}, \textsc{lxxxvi}. (1878), 446--448.}
M. Hermite has shown that to any given invariant or covariant of a binary quantic of degree \(i\), of order \(j\) in the coefficients, there always corresponds an invariant or covariant (of the same degree) of order \(i\) in the coefficients, but belonging to a quantic of degree \(j\); and he has given a procedure for passing from one to the other.

I shall generalize this theorem to a system of binary quantics and give an easier way to carry out the transformation, whether for a single quantic or for a system. Let \(D\) be an invariant or covariant of degree \(\delta\) belonging to a system of binary quantics of degrees \(i\), \(i'\), \(i''\), \(\ldots\), whose orders in the coefficients of the respective quantics are \(j\), \(j'\), \(j''\), \(\ldots\). I say that there corresponds to it an invariant or covariant \(\Delta\) of degree \(\delta\) belonging to a system of binary quantics of degrees \(j\), \(i'\), \(i''\), \(\ldots\), whose orders in the coefficients of the respective quantics are \(i\), \(j'\), \(j''\), \(\ldots\), so that to a form of type \(i,\penalty300 j; i',\penalty300 j'; i'',\penalty300 j'',\penalty300  \ldots,\penalty300  :\delta\) there corresponds another of type \(j,\penalty300 i; i',\penalty300 j'; i'',\penalty300 j'',\penalty300  \ldots,\penalty300  :\delta\).

This being true for the pair of indices \(i\), \(j\), it is necessarily true for all the pairs or for any combination of the pairs \(i,\penalty300  j,\penalty300  \ldots; i',\penalty300  j',\penalty300  \ldots; i'',\penalty300  j'',\penalty300  \ldots\); but it is obviously enough to give the rules for the transformation that interchanges only one pair of conjugate indices, \(i\) and \(j\).

To carry it out, here is all we need to do:

Take the coefficient of \(x^i\) in the quantic of degree \(i\) to be one; all the coefficients of this quantic then become symmetric functions of the roots \(e_1\), \(e_2\), \(\ldots\), \(e_i\). Once they are expressed in this way, each term of \(D\) will have the form \(Me_1^{\alpha}e_2^{\beta}e_3^{\gamma}\ldots e_i^{\lambda}\); of course, one or more of the numbers \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\), \(\lambda\) may be zero.

\NFolio{S3}{106}In place of this term write
\[M\eta_{\alpha}\eta_{\beta}\eta_{\gamma}\ldots\eta_{\lambda}, \text{ where } \eta_{\alpha}=(-)^{\alpha}\epsilon_{\alpha},\]
\(\epsilon_0\), \(\epsilon_1\), \(\epsilon_2\), \(\ldots\), \(\epsilon_j\) being the elements of the general quantic \((\epsilon_0,\penalty300  \epsilon_1,\penalty300  \epsilon_2,\penalty300  \ldots,\penalty300  \epsilon_j)(x,\penalty300  y)^j\).

The expression thus found will obviously be of order \(i\) in the coefficients \(\epsilon\), and will furthermore be an invariant or covariant (of the same degree as the original).

The proof is easy, depending only on applying the partial differential equation that defines an invariant or differentiant. I give it, with examples of its application, in a memoir that is to appear shortly in the \emph{American Journal of Mathematics}, published in Baltimore.

I shall add only a few words here on the use of the term \emph{reciprocity}, without which one could easily be mistaken about the true scope of the theorem. For greater clarity I shall stay with the simplest case, that of a single quantic of type \(i,j:\delta\), whose conjugate type will be \(j,i:\delta\).

Suppose that from \(D\) of the first type we have passed to \(\Delta\) of the conjugate type \(j,i:\delta\). Repeat the process and we return to the given type \(i,j:\delta\). Now it matters a great deal whether or not we return to the given form \(D\), allowing ourselves, if we like, to regard as identical forms that differ only by a numerical multiplier.

To answer this question, it will help to give a new definition. I call the number of linearly independent forms belonging to a type \(j,i:\delta\) its \emph{multiplicity}, or, what amounts to the same thing, the number of arbitrary numerical parameters in the most general form represented by that type. We may call these forms or types monadelphic, diadelphic, and so on, according to the value of the multiplicity.

Now for monadelphic types, in returning to the same type we necessarily return to the same form, so the question I raised is necessarily confined to polyadelphic types. Now I am in a position to affirm that, in general, when we transform a quantic belonging to a type of multiplicity \(k\) twice, there are only \(k\) particular forms that reproduce themselves identically. When we give arbitrary values to the \(k\) parameters, we return to the same type without returning to the same form, so that \(D\) cannot be deduced from \(\Delta\) as \(\Delta\) was deduced from \(D\). Thus the so-called \emph{reciprocity} is essentially a reciprocity of types, not of forms. As for the special forms (say, principal forms) that reproduce themselves and have reciprocals in a strict sense, it is easy to see that we can determine them by means of an algebraic equation of degree \(k\), closely analogous to the equation for finding the principal axes of a curve or surface, or hypersurface, etc., of the second degree. I have tried this out, \NFolio{S3}{107}as can be seen in the memoir cited, on diadelphic types, and in the cases I studied I find that the roots of the quadratic equation to be solved are rational; but I cannot affirm that this will always be so. The equation I am speaking of expresses the numerical ratio between each principal form and, if I may use the expression, its second \emph{image}, that is, the image of \(\Delta\), just as \(\Delta\) is the image of \(D\). Its roots, or at least their ratios, are independent of any convention, and are in fact absolute constants of human reason; so it seems to me that the constitution of these equations deserves thorough study. Without the simplified rule I have given for finding the images, the work required for polyadelphic types would be almost impossible to carry out on account of its length, and even with this simplification the work is rather laborious. Although the new method of forming the image of an invariantive derivative has, it seems to me, a considerable advantage in ease of calculation, the path opened by M. Hermite is of very great use, for with its help we see instinctively that every binary invariant or covariant is equivalent to a hyperdeterminant, and we can even calculate directly the hyperdeterminant that represents a given binary invariant or covariant.

\UnitStart{16}{PAPER 16}{16. On Messrs. Clebsch and Gordan's Theory of Associated Forms}
\NFolio{S3}{108}\PaperTitle{On Messrs. Clebsch and Gordan's Theory of Associated Forms}
\SourceLine{\emph{Comptes Rendus}, \textsc{lxxxvi}. (1878), pp. 448--450.}
In Clebsch's treatise on binary forms there is a most remarkable theorem on what he calls \emph{associated forms} and on the simplest system of associated forms.

I shall confine myself to setting out and generalizing the latter. Here is the theorem as it appears in Mr. Clebsch's work: let \(Q\) be any binary quantic of degree \(i\), and \(f\) any invariant or covariant of \(Q\). With a suitable choice of the number \(\mu\), \(Q^{\mu}f\) will be a rational integral function of \(i\) fixed and known invariants and covariants of \(Q\), the first of which will be \(Q\) and the others successively of orders 2 and 3 in the coefficients of \(Q\). If we look closely at this theorem with the aid of the concept and properties of differentiants, here is what it comes to: take the form \(x^i+px^{i-1}+qx^{i-2}+\ldots+l\).

It is well known that any symmetric function of its roots will be a rational integral function of the \(i\) given coefficients. But if we restrict ourselves to a symmetric function of the \emph{differences} of the roots, we may add (and this is the essence of Mr. Clebsch's or Mr. Gordan's theorem) that it will be a rational integral function of \(i-1\) functions alternately of orders 2 and 3 in the coefficients, each of which will itself be a function of the differences of the roots.

Messrs. Clebsch and Gordan establish their theorem by a rather complicated analysis. I deduce it by an entirely elementary and almost instantaneous calculation, using only the partial differential equation that defines the invariants and differentiants, and with this great advantage: with its help I can go straight on to extend the theorem to systems of quantics. Here, in fact, is the result I reach by this method.

\NFolio{S3}{109}Let \(Q_1\), \(Q_2\), \(Q_3\), \(\ldots\), \(Q_{\lambda}\) be a system of binary quantics. Take any \((\lambda-1)\) independent Jacobians of pairs of the \(Q\), which we may call \(J_1\), \(J_2\), \(\ldots\), \(J_{\lambda-1}\), and take in addition the \(a\) associated forms in their simplest form belonging to \(Q_1\), \(Q_2\), \(\ldots\), \(Q_{\lambda}\) taken separately. Then I say that, if \(f\) is any invariant or covariant of the system of the \(Q\), we can choose the numbers \(\mu_1\), \(\mu_2\), \(\ldots\), \(\mu_{\lambda}\) so that \(Q_1^{\mu_1}Q_2^{\mu_2}\ldots Q_{\lambda}^{\mu_{\lambda}}f\) is a rational integral function of the associated forms belonging to \(Q_1\), \(Q_2\), \(\ldots\), \(Q_{\lambda}\) and of the quantities \(J_1\), \(J_2\), \(\ldots\), \(J_{\lambda-1}\).

I shall add one more theorem, which I believe is new and which follows at once from the last.

Let \(a_1\), \(b_1\), \(\ldots\); \(a_2\), \(b_2\), \(\ldots\); \(a_{\lambda}\), \(b_{\lambda}\) be the first two coefficients of \(Q_1\), \(Q_2\), \(\ldots\), \(Q_{\lambda}\), and take the linear form \(a_kx+b_ky\) (with \(k\) chosen arbitrarily), which I shall call \(u\). Let \(F\) be any invariant or covariant of the system, expressed as a function of \(u\) and \(y\). Then all the coefficients of \(F\) will be differentiants in \(x\), which Mr. Cayley calls \emph{semi-invariants}. Thus, for example, if we take the well-known covariant
\[(ac-b^2)x^2+(ad-cb)xy+(bd-c^2)y^2\]
belonging to a single quantic \((a,\penalty300  b,\penalty300  c,\penalty300  d)(x,\penalty300  y)^3\), we can put it in the form
\[\frac{1}{a^2}\{(ac-b^2)(ax+by)^2+(a^2d-3abc+2b^3)(ax+by)y-(ac-b^2)^2y^2\},\]
where, if we set \(a=1\), all the coefficients become functions of the differences of the roots of \((1,\penalty300  b,\penalty300  c,\penalty300  d)(x,\penalty300  y)^3=0\).

The proof of these theorems will be given in the \emph{American Journal of Mathematics}, published in Baltimore (United States of America), which is to appear shortly.

\UnitStart{17}{PAPER 17}{17. Determining a Superior Limit to the Total Number of Irreducible Invariants and Covariants of Binary Forms}
\NFolio{S3}{110}\PaperTitle{Determining a Superior Limit to the Total Number of Irreducible Invariants and Covariants of Binary Forms}
\SourceLine{\emph{Comptes Rendus}, \textsc{lxxxvi}. (1878), pp. 1437--1441, 1491, 1492, 1519--1522.}
The method I am about to describe applies to arbitrary systems of binary forms; but for brevity I shall confine myself to a single quantic of even degree. That will be enough to give a clear idea of the method, which is all I propose to do in this first communication.

I can easily prove that for a binary quantic of degree \(2i\), the total number of invariants or covariants of order \(\mu\) in the coefficients of the quantic is the coefficient of \(t^{\mu}\) in the expansion of
\[\frac{F(t)}{(1-t)(1-t^2)^2(1-t^3)\ldots(1-t^{2i-1})}\]
in ascending powers of \(t\), where \(F(t)\) is a rational integral function of \(t\) that we know how to find.

I call \emph{primary covariants} the \(2i\) covariants whose coefficients of the highest power of \(x\) [with the quantic written as \((a,\penalty300  b,\penalty300  c,\penalty300  d,\penalty300  e,\penalty300  f,\penalty300  \ldots)(x,\penalty300  y)^{2i}\)] are
\[\begin{aligned} a:ac-b^2:ae-4bd+3c^2:a^2d-3abc+2b^3 & \\ :a(a^2f-\ldots):a^3(ag-\ldots):a^3(a^2h-\ldots):a^5(ak-\ldots), & \end{aligned};\]
and I call \emph{adjoint} \emph{covariants} (including invariants) those that, taken together with the primaries, form a system such that every other covariant is a rational integral function of those in the system.

I treat the function \(F(t)\), which in fact has only finitely many actual terms, as though it contained infinitely many positive powers of \(t\), the coefficients of the missing terms being zeros.

\NFolio{S3}{111}Take any term in \(F(t)\), say \(lt^{\lambda}\). The number of linearly independent adjoints of order \(\lambda\) may be equal to \(l\), greater, or smaller. If the number is greater, I call the difference \emph{the excess} for the index \(\lambda\); if it is smaller, \emph{the defect} (except in the case \(\lambda=0\), which I regard as having neither a shortfall nor an excess).

When there is an excess, I divide the adjoints arbitrarily into two groups: one containing \(l\) of them and the other the excess. Setting the latter aside for the moment, I take all the remaining adjoints as forming a single system, which I call the \emph{system of auxiliaries}.

Let \(\sigma\) be the sum of the positive coefficients in \(F(t)\), \(\Delta\) the sum of all the defects, and consequently \(\sigma-1-\Delta\) the number of auxiliaries. Now suppose there are at least \(n\) supernumerary adjoints, that is, adjoints for which the sum of the excesses is \(n\). I prove rigorously that, if we call the number of negative coefficients (if any) \(\tau\), there are at least \(n+\tau-\Delta\) equations between the primaries and the auxiliaries that are linear in the latter and linearly independent of one another. So, since the primaries obviously admit no connection among themselves, the number \(n+\tau-\Delta\) cannot exceed \(\sigma-\Delta-1\); hence the total number of adjoints cannot exceed \(2\sigma-\tau-\Delta-2\), and certainly cannot exceed \(2\sigma-\tau-2\).

These adjoints must include, for each of the primaries except the first four, the part independent of powers of the quantic: the first four are the only indecomposable ones. So the overall superior limit is \(2\sigma-\tau+2\), or \(S+\sigma+2\) if we take \(S\) to be the algebraic sum of the coefficients, that is, \(\sigma-\tau\).

As for the values of \(S\) and \(\sigma\), I have found by induction, and I have not the slightest doubt of it, that \(\tau=0\). Only ordinary algebra is needed to prove this; but while we wait for the proof, which I have not yet found, we can use a superior limit to \(\sigma\) in place of its exact value. Once it is proved that \(\tau=0\), the limit will simply be \(2S+2\).

Now it is easy to find that
\[S=\frac{1}{i}\left[i^{2i-1}-2i(i-1)^{2i-1}+2i\frac{2i-1}{2}(i-2)^{2i-1}\ldots\pm\frac{\Pi 2i}{\Pi(i-1)\Pi(i+1)}1^{2i-1}\right]\]
and
\[\sigma<\frac{1}{i}\left[i^{2i-1}+2i\frac{2i-1}{2}(i-2)^{2i-1}+\ldots\right],\]
the latter series containing only the positive terms of \(S\). Thus \(S+\sigma+2\) is the rigorously proved superior limit; but it is morally certain that \(2S+2\) can be taken as that limit.

\NFolio{S3}{112}I will add that the starting point of this new proof of Gordan's theorem is the numerical rule found by Mr. Cayley for the total number of linearly independent covariants of a given order and degree belonging to a quantic of given degree. I was the first to give a rigorous proof of this rule, in the \emph{Philosophical Magazine} (March 1878) and in the latest volume of the \emph{Journal de Borchardt}. Thus, in the case considered above, we find that this total is the coefficient of \(t^ju^{\epsilon}\) in the expansion of the generating fraction
\[\frac{1-u^{-2}}{(1-tu^{2i})(1-tu^{2i-2})\ldots(1-tu^{-2i+2})(1-tu^{-2i})},\]
where \(j\) is the order and \(\epsilon\) the degree of the given covariant. This leads to expressing this number as the coefficient of \(t^j\) in the simpler fraction
\[\frac{Ft}{(1-t)(1-t^2)^2(1-t^3)\ldots(1-t^{2i-1})}.\]

Likewise, when the given quantic is of degree \(2i+1\), we find that the corresponding number is the coefficient of \(t^j\) in the expansion of the fraction
\[\frac{\Phi t}{(1-t)(1-t^2)(1-t^4)\ldots(1-t^{4i})}.\]
in ascending powers of \(t\).

In this case we use as primaries a known series of covariants whose successive orders are 1, 2, 4, \(\ldots\), \(4i\). If \(S\) is the algebraic sum of the coefficients of \(\Phi t\), and \(\Sigma\) the sum of the positive coefficients alone, we find, as before, that \(S+\Sigma-2\) is a superior limit to the total number of adjoints. And since the series of primaries I adopt for this case contains only two irreducible covariants, the overall limit for the irreducible forms will be \(S+\Sigma\). If we grant what is certainly true but has not yet been proved, that \(\Phi t\), like \(Ft\), is omnipositive, the limit would be \(2S\), that is, twice a certain known series of exponential terms that are alternately positive and negative. Until this law of omnipositivity is proved, the proved limit is that same series with only the positive terms doubled.

We can get other superior limits by using the canonical form for the invariants taken separately and the canonical form in \emph{two} variables for the invariants and covariants combined. But this introduces a further difficulty, since we would have to prove \emph{a priori} that the denominator of these canonical forms exists and establish its exact character. This has not yet been done. Likewise, by using the generating function I have used here for \emph{given} values of \(2i\) and \(2i+1\), we can find simpler denominators than the general \NFolio{S3}{113}denominator, to which known primaries will also correspond. For instance, in the case \(2i=8\), we find that we can take as denominator
\[(1-t)(1-t^2)^2(1-t^3)^2(1-t^4)(1-t^5)(1-t^7)\]
instead of
\[(1-t)(1-t^2)^2(1-t^3)(1-t^4)(1-t^5)(1-t^6)(1-t^7);\]
and the numerator will still be omnipositive. This cuts the limit on the number of adjoints in half; but my aim was to find a \emph{universal} superior limit, that is, an algebraic one, and at the same time to assume no principle that depends in the slightest on induction or probability. M. Camille Jordan has found and published, in the \emph{Journal de Liouville}, a method for finding a superior limit to the order or degree of the \emph{Grundformen} using Mr. Gordan's principles, but I do not know whether this great geometer or anyone else has managed to find a superior limit to their number. The method of Messrs. Gordan and Jordan is a development of the first of Mr. Cayley's methods (that of hyperdeterminants), just as mine is a development of his second, which rests on the use of the partial differential equation that is necessary and sufficient to determine the existence of the proposed invariants and covariants.

\ShortRule
In conclusion I give the actual forms of the generating function for covariants without distinction as to their degree (which is to say, the generating function for \emph{differentiants}) for binary quantics of every degree from 2 to 8. Let \(\mu\) be the degree of the quantic and \(G\) the corresponding generating function.

When \(\mu=2\),
\[G=\frac{1}{(1-t)(1-t^2)}.\]

When \(\mu=3\),
\[G=\frac{1+t^3}{(1-t)(1-t^2)(1-t^4)}.\]

When \(\mu=4\),
\[G=\frac{1+t^3}{(1-t)(1-t^2)^2(1-t^3)}.\]

When \(\mu=5\),
\[G=\frac{1+t^2+3t^3+3t^4+5t^5+4t^6+6t^7+6t^8+4t^9+5t^{10}+3t^{11}+3t^{12}+t^{13}+t^{15}}{(1-t)(1-t^2)(1-t^4)(1-t^6)(1-t^8)}.\]

When \(\mu=6\),
\[G=\frac{1+t^2+3t^3+4t^4+4t^5+4t^6+3t^7+t^8+t^{10}}{(1-t)(1-t^2)(1-t^2)(1-t^3)(1-t^4)(1-t^5)}.\]

When \(\mu=7\),
\[G=\frac{\left[\begin{aligned} &1+2t^2+6t^3+10t^4+19t^5+28t^6+44t^7+61t^8+79t^9+102t^{10}+129t^{11}+156t^{12} \\ &+173t^{13}+196t^{14}+215t^{15}+230t^{16}+231t^{17}+231t^{18}+230t^{19}+\ldots+2t^{33}+t^{35} \end{aligned}\right]}{(1-t)(1-t^2)(1-t^4)(1-t^6)(1-t^8)(1-t^{10})(1-t^{12})}.\]

\NFolio{S3}{114}When \(\mu=8\),
\[G=\frac{1+2t^2+6t^3+12t^4+19t^5+25t^6+31t^7+36t^8+38t^9+36t^{10}+\ldots+t^{18}}{(1-t)(1-t^2)(1-t^2)(1-t^3)(1-t^3)(1-t^4)(1-t^5)(1-t^7)},\]
where we may note that, for \(\mu=8\), \(G\) can be put in its normal form by multiplying its numerator and denominator by \(1+t^3\).

\ShortRule
Starting from the raw form
\[\frac{1-u^{-2}}{(1-tu^8)(1-tu^6)(1-tu^4)(1-tu^2)(1-t)(1-tu^{-2})(1-tu^{-4})(1-tu^{-6})(1-tu^{-8})},\]
we know that the number of covariants belonging to the binary form of degree eight, of order \(j\) in the coefficients and of degree \(\epsilon\) in the variables, is the coefficient of \(t^j.u^{\epsilon}\) in the expansion of this fraction in ascending powers of \(t\). It follows that, for positive \(j\) and \(\epsilon\), we may replace this fraction by the one whose denominator is
\[(1-t^2)(1-t^3)(1-t^4)(1-t^5)(1-t^6)\times(1-t^7)(1-tu^8)(1-t^2u^{12})(1-t^2u^8)(1-t^2u^4)\]
and whose numerator is
\[\begin{aligned} &1+t^8+t^9+t^{10}+t^{18} \\ &+u^2(t^5+t^6+2t^7+2t^8+3t^9+2t^{10}+2t^{11}+t^{12}+t^{13}) \\ &+u^4(t^3+2t^4+2t^5+2t^6+2t^7+2t^8+t^9+t^{10}+t^{11}+t^{12}+2t^{13}+2t^{14}+t^{15}+t^{16}-t^{20}) \\ &+u^6(t^3+t^4+2t^5+3t^6+3t^7+3t^8+3t^9+2t^{10}+t^{11}+t^{12}) \\ &+u^8(t^3+t^4+t^5+2t^6+2t^7+3t^8+2t^9+t^{10}+t^{11}+t^{12}-t^{15}-t^{16}-t^{18}-t^{19}-t^{20}) \\ &+u^{10}(t^3+2t^4+3t^5+2t^6+2t^7+t^8-t^9-2t^{10} \\ &\quad -4t^{11}-4t^{12}-3t^{13}-3t^{14}-2t^{15}-t^{16}-t^{17}) \\ &+u^{12}(t^3+t^4-t^8-t^9-2t^{10}-2t^{11}-2t^{12}-2t^{13}-4t^{14} \\ &\quad -4t^{15}-4t^{16}-3t^{17}-2t^{18}-t^{19}-t^{20}+t^{21}+t^{22}) \\ &+u^{14}(t^3+t^4+t^5+t^6-t^7-t^8-3t^9-5t^{10}-6t^{11} \\ &\quad -6t^{12}-6t^{13}-4t^{14}-4t^{15}-2t^{16}-t^{17}) \\ &+u^{16}(-t^8-2t^9-4t^{10}-4t^{11}-6t^{12}-6t^{13}-6t^{14} \\ &\quad -5t^{15}-3t^{16}-t^{17}-t^{18}+t^{19}+t^{20}+t^{21}+t^{22}) \\ &+u^{18}(t^3+t^4-t^5-t^6-2t^7-3t^8-4t^9-4t^{10}-4t^{11} \\ &\quad -2t^{12}-2t^{13}-2t^{14}-2t^{15}-t^{16}-t^{17}+t^{21}+t^{22}) \\ &+u^{20}(-t^8-t^9-2t^{10}-3t^{11}-3t^{12}-4t^{13}-4t^{14} \\ &\quad -2t^{15}-t^{16}+t^{17}+2t^{18}+2t^{19}+3t^{20}+2t^{21}+t^{22}) \\ &+u^{22}(-t^5-t^6-t^7-t^9-t^{10}+t^{13}+t^{14}+t^{15} \\ &\quad +2t^{16}+3t^{17}+2t^{18}+2t^{19}+t^{20}+t^{21}+t^{22}) \\ &+u^{24}(t^{13}+t^{14}+2t^{15}+3t^{16}+3t^{17}+3t^{18}+3t^{19}+2t^{20}+t^{21}+t^{22}) \end{aligned}\]
\NFolio{S3}{115}\[\begin{aligned} &+u^{26}(-t^5+t^9+t^{10}+2t^{11}+2t^{12}+t^{13}+t^{14}+t^{15} \\ &\quad +t^{16}+2t^{17}+2t^{18}+2t^{19}+2t^{20}+2t^{21}+t^{22}) \\ &+u^{28}(t^{12}+t^{13}+2t^{14}+2t^{15}+3t^{16}+2t^{17}+2t^{18}+t^{19}+t^{20}) \\ &+u^{30}(t^7+t^{15}+t^{16}+t^{17}+t^{25}). \end{aligned}\]

This fraction was put in its canonical form by introducing the common factor
\[(1+tu^6)(1+tu^4)(1+tu^2).\]
into the numerator and denominator.

Applying the general method of tamisage to the positive terms of this numerator and combining the results with the \emph{primaries} given by the denominator, we get the following table for the complete system of \emph{Grundformen} of the quantic of degree eight:
\[\begin{array}{ccccccccccc} & & & & & \text{Degree in the variables.} & & & & & \\ \text{Order in the coefficients.} & 0 & 2 & 4 & 6 & 8 & 10 & 12 & 14 & 16 & 18 \\ 1 & & & & & 1 & & & & & \\ 2 & 1 & & 1 & & 1 & & 1 & & & \\ 3 & 1 & & 1 & 1 & 1 & 1 & 1 & 1 & & 1 \\ 4 & 1 & & 2 & 1 & 1 & 2 & 1 & 1 & & 1 \\ 5 & 1 & 1 & 2 & 2 & 1 & 3 & & 1 & & \\ 6 & 1 & 1 & 2 & 3 & 1 & 1 & & & & \\ 7 & 1 & 2 & 2 & 3 & & & & & & \\ 8 & 1 & 2 & 2 & 2 & & & & & & \\ 9 & 1 & 3 & 1 & & & & & & & \\ 10 & 1 & 2 & & & & & & & & \\ 11 & & 2 & & & & & & & & \\ 12 & & 1 & & & & & & & & \end{array}\]

In this table any figure inside the frame gives the number of irreducible derived forms of the order at the beginning of its row and the degree at the head of its column. Thus, for example, there will be three irreducible covariants of order 6 and degree 6, 2 of order 8 and degree 6, and so on. The total number of irreducible forms is 69, the highest degree is 18, and the highest order is 12. The superior limit given by the method explained in my last communication (which comes from considering the generating function in one variable) is \(2(302)+2=606\), which is much too large. But if we apply the same method to the generating function in \emph{two variables} in the canonical form given above, instead of the generating function in one variable, we get as a superior limit
\[(2\sigma-\tau-2)+\epsilon+\nu,\]
where \(\sigma\) is the sum of the positive coefficients, \(\tau\) the sum of the negative coefficients in the numerator, \(\epsilon\) the number of algebraic connections among the \emph{primaries} \NFolio{S3}{116}corresponding to the indices of the factors of the denominator, and \(\nu\) the number of those factors.

Thus we have
\[\sigma=70, \quad \tau=70, \quad \nu=10, \quad \epsilon=\nu-8=2,\]
and the superior limit becomes 80, which is not much greater than the number 69 that we found.

Likewise, for a function of degree six, the superior limit drawn from the generating function in two variables (in its canonical form) is \((2\sigma-\tau-2)+\epsilon+\nu\), where we find
\[\sigma=29, \quad \tau=29, \quad \nu=7, \quad \epsilon=\nu-6=1,\]
so the limit becomes 35, the true number being 27.

The inferior limit is obviously, in every case, the number given by the tamisage rule: consequently, in all the examples treated above, this limit coincides with the actual number of \emph{Grundformen}. One can hardly doubt that this identity, which agrees with the \emph{law of parsimony} and is supported by an almost irresistible induction, applies universally. It would be highly desirable for Mr. Gordan or one of his students, if they have not already done so, to make known the system of \emph{Grundformen} for the quantic of degree eight found by his method, so that it could be compared with the one that follows from mine.

To avoid any ambiguity, I must add that the generating function in one variable gives the total number of covariants of a given order in the coefficients, without specifying their degree in the variables, while the generating function in two variables counts covariants whose order and degree are both given. The two functions become algebraically equal when we set \(u=1\) in the latter; but in general the common factor of the numerator and denominator will not be the same in the two expressions.

\UnitStart{18}{PAPER 18}{18. Proof of the Hitherto Undemonstrated Fundamental Theorem of Invariants}
\NFolio{S3}{117}\PaperTitle{Proof of the Hitherto Undemonstrated Fundamental Theorem of Invariants}
\SourceLine{\emph{Philosophical Magazine}, \textsc{v}. (1878), pp. 178--188.}
\textsc{I am} about to demonstrate a theorem which has been waiting proof for the last quarter of a century and upwards. It is the more necessary that this should be done, because the theorem has been supposed to lead to false conclusions, and its correctness has consequently been impugned\Fn{Thus in Professor Faà de Bruno's valuable \emph{Théorie des Formes Binaires}, Turin, 1876, at the foot of page 150 occurs the following passage:---“Cela suppose essentiellement que les équations de condition \emph{soient toutes indépendantes entr'elles, ce qui n'est pas toujours le cas}, ainsi qu'il résulte des recherches du Prof. Gordan sur les nombres des covariants des formes quintique et sextique.” \NPar The reader is cautioned against supposing that the consequence alleged above does result from Gordan's researches, which are indubitably correct. This supposed consequence must have arisen from a misapprehension on the part of M. de Bruno of the nature of Professor Cayley's rectification of the error of reasoning contained in his second memoir on Quantics, which had led to results discordant with Gordan's. Thus error breeds error, unless and until the pernicious brood is stamped out for good and all under the iron heel of rigid demonstration. In the early part of this year Mr Halsted, a Fellow of Johns Hopkins University, called my attention to this passage in M. de Bruno's book; and all I could say in reply was that “the extrinsic evidence in support of the independence of the equations which had been impugned rendered it to my mind as certain as any fact in nature could be, but that to reduce it to an exact demonstration transcended, I thought, the powers of the human understanding.” \NPar At the moment of completing a memoir, to appear in Borchardt's Journal, demonstrating my quarter-of-a-century-old theorem for enabling Invariants to procreate their species, as well by an act of self-fertilization as by conjugation of arbitrarily paired forms, the unhoped and unsought-for prize fell into my lap, and I accomplished with scarcely an effort a task which I had believed lay outside the range of human power.}. But, of the two suppositions that might be made to account for the observed discrepancy between the supposed consequences of the theorem and ascertained facts---one that the theorem is false and the reasoning applied to it correct, the other that the theorem is true but that an error was committed in drawing certain deductions from it (to which one might add a third, of the theorem and the reasoning upon it being both erroneous)---the wrong alternative was chosen. \NFolio{S3}{118}An error was committed in reasoning out certain supposed consequences of the theorem; but the theorem itself is perfectly true, as I shall show by an argument so irrefragable that it must be considered for ever hereafter safe from all doubt or cavil. It lies at the basis of the investigations begun by Professor Cayley in his \emph{Second Memoir on Quantics}, which it has fallen to my lot, with no small labour and contention of mind, to lead to a happy issue, and thereby to advance the standards of the Science of Algebraical Forms to the most advanced point that has hitherto been reached. The stone that was rejected by the builders has become the chief corner-stone of the building.

I shall for greater clearness begin with the case of a single binary quantic \((a,\penalty300  b,\penalty300  c,\penalty300  \ldots,\penalty300  l\Qbr x,\penalty300  y)^i\). Any rational integral function of the \emph{elements} \(a\), \(b\), \(c\), \(\ldots l\) which remains unchanged in value when for them are substituted the elements of the new quantic obtained by putting \(x+hy\) instead of \(x\) in the original one, I call a Differentiant in \(x\) to the given quantic.

By a differentiant of a given weight \(w\) and order \(j\), I mean one in every term of which the combination of the elements is of the \(j\)th order and the sum of their weights \(w\), the weights of the successive elements \((a,\penalty300  b,\penalty300  c,\penalty300  \ldots l)\) themselves being reckoned as 0, 1, 2, \(\ldots i\) respectively.

The proposition to be proved is, that the number of arbitrary constants in the most general expression for such differentiant is the difference between the number of ways in which \(w\) can be made up with \(j\) of the integers 0, 1, 2, 3, \(\ldots i\) (repetitions allowable), less the number of ways in which \(w-1\) can be made up with the same integers. We may denote these two numbers by \((w:i,j)\), \(\{(w-1):i,j\}\) respectively, and their difference by \(\Delta(w:i,j)\). Then, if we call the number of arbitrary constants in the differentiant of weight \(w\) and order \(j\) belonging to a binary quantic of the \(i\)th order \(D(w:i,j)\), the proposition to be established is that \(D(w:i,j)=\Delta(w:i,j)\).

Let us use \(\Omega\) to denote the operator
\[a\frac{d}{db}+2b\frac{d}{dc}+\ldots+ik\frac{d}{dl},\]
and \(O\) to denote the operator
\[ib\frac{d}{da}+(i-1)c\frac{d}{db}+\ldots+l\frac{d}{dk}.\]
Then it is well known that the necessary and sufficient condition for \(D\) being a differentiant in \(x\) is that the \emph{identity} \(\Omega D=0\) be satisfied.

Let us study the relations of \(\Omega\) and \(O\) in respect to \(D\).

In the first place, let \(U\) be any rational integral function of the elements of order \(j\) and weight \(w\); then I say that
\[\Omega.O.U-O.\Omega.U=(ij-2w)U.\] \NFolio{S3}{119}For if we use \(\ast\) to signify the act of pure differential operation, it is obvious that
\[\begin{aligned} \Omega.O.U &=(\Omega\times O)U+(\Omega\ast O)U, \\ O.\Omega.U &=(\Omega\times O)U+(O\ast\Omega)U; \end{aligned}\]
Therefore
\[\begin{aligned} &\Omega.O.U-O.\Omega.U=\{(\Omega\ast O)-(O\ast\Omega)\}U \\ &=ia\frac{d}{da}+2(i-1)b\frac{d}{db}+3(i-2)c\frac{d}{dc}+\ldots+ik\frac{d}{dk} \\ &\quad -ib\frac{d}{db}-2(i-1)c\frac{d}{dc}-\ldots-2(i-1)k\frac{d}{dk}-il\frac{d}{dl} \\ &=ia\frac{d}{da}+(i-2)b\frac{d}{db}+(i-4)c\frac{d}{dc}-\ldots-(i-2)k\frac{d}{dk}-2\Sic{99}l\frac{d}{dl}. \end{aligned}\]
If now \(\rho a^p.b^q.c^r\ldots l^t\), where \(\rho\) is a number, be any term in \(U\), we have
\[\left.\begin{aligned} p+q+r+\ldots+t &=j \\ q+2r+\ldots+it &=w \end{aligned}\right\}\text{ by hypothesis};\]
therefore
\[\Omega.O.U-O.\Omega.U,\]
that is
\[\begin{aligned} &i\left(a\frac{d}{da}+b\frac{d}{db}+c\frac{d}{dc}\ldots+l\frac{d}{dl}\right)U \\ &-2\left(b\frac{d}{db}+2c\frac{d}{dc}\ldots+il\frac{d}{dl}\right)U \\ &=\Sigma\rho(ij-2w)(a^p.b^q.c^r\ldots l^t) \\ &=(ij-2w)U, \text{ as was to be proved.} \end{aligned}\]

If now for \(U\) we write \(D\) a differentiant in \(x\), we have \(\Omega D=0\), and therefore
\[\Omega.O.D=\delta D,\]
where \(\delta=ij-2w\).

Again,
\[\Omega.O(O.D)-O.\Omega(O.D)=\{ij-2(w+1)\}O.D;\]
for \(O.D\) is of the weight \(w+1\); therefore
\[\begin{aligned} \Omega^2.O^2.D &=\Omega.O\delta D+(\delta-2)\Omega.O.D \\ &=(2\delta-2)\Omega.O.D \\ &=\delta(2\delta-2)D. \end{aligned}\]
Similarly it will be seen that
\[\Omega^3.O^3.D=\delta(2\delta-2)(3\delta-6)D,\]
and in general
\[\begin{aligned} \Omega^q.O^q.D &=\delta(2\delta-2)(3\delta-6)\ldots\{q\delta-(q^2-q)\}D \\ &=(1.2.3\ldots q)\{\delta.(\delta-1)(\delta-2)\ldots(\delta-q+1)\}D, \end{aligned}\]
the successive numbers \(\delta\), \(2\delta-2\), \(3\delta-6\), \&c. being the successive sums of the arithmetical series \(\delta\), \(\delta-2\), \(\delta-4\), \(\delta-6\), \&c.

\NFolio{S3}{120}To find the most general differentiant in question, we must take every combination of the elements whose weight is \(w\) and order \(j\), of which the number is obviously \((w:i,j)\), and prefix an indeterminate constant to each such combination; then operating upon this form with \(\Omega\), we shall reduce its weight by unity, and shall obtain as many combinations of this reduced weight (the order \(j\) remaining unchanged) as there are units in \(\{(w-1):i,j\}\). Each of these combinations will have for its coefficient a linear function of the assumed indeterminate coefficients; and in order to satisfy the identity \(\Omega D=0\), each such linear function must be made equal to zero. There are therefore \((w:i,j)\) quantities connected by \(\{(w-1):i,j\}\) homogeneous equations. \emph{Supposing the equations to be independent}, the number of the indeterminate coefficients left arbitrary is obviously the difference between these quantities, namely, \(\Delta(w:i,j)\). The difficulty consists in proving this independence---a difficulty so great that I think any one attempting to establish the theorem, as it were by direct assault, in this fashion, would find that he had another Plevna on his hands. But a position that cannot be taken by storm or by sap may be \emph{turned} or starved into surrender; and this is how we shall take our Plevna. Be the equations of condition linearly independent or not, it is obvious that we must have \(D(w:i,j)\) equal to or greater than \(\Delta(w:i,j)\). I shall show by aid of a construction drawn from the resources of the Imaginative Reason, and founded on the reciprocal properties that have just been exhibited by the famous \(O\) and \(\Omega\), that this latter supposition, of the first member of the equation being greater than the second, is inadmissible and must be rejected. Observe that \((0:i,j)\), the number of ways of making up 0 with \(j\) combinations of 0, 1, 2, \(\ldots i\), is 1; also that \(D(0:i,j)\), the number of arbitrary constants in the most general differentiant in \(x\) to the quantic \((a,\penalty300  b,\penalty300  c,\penalty300  \ldots\Qbr x,\penalty300  y)^i\) of order \(j\) and weight 0, is also 1; for such differentiant is obviously \(\lambda a^n\Sic{100}\).

Thus we have for all values of \(w\),
\[D(w:i,j)=\text{ or }>(w:i,j)-\{(w-1):i,j\},\]
and also
\[D(0:i,j)=(0:i,j);\]
therefore
\[\begin{gathered} D(w:i,j)+D\{(w-1):i,j\}+D\{(w-2):i,j\}+\ldots+D(0:i,j) \\ =\text{ or }>(w:i,j). \end{gathered}\]
If in the above condition, for any assumed value of \(w\), \(>\) is the sign to be employed, then the equation \(D(w:i,j)=\Delta(w:i,j)\) cannot be satisfied for all values of \(w\). If, on the other hand, \(>\) is not the sign to be employed, then this equation, for \emph{every value of \(w\)}, commencing with the assumed one down to 0, must be satisfied. The greatest value of \(w\) for given values of \(i\), \(j\), it is well known, is \(\frac{ij}{2}\) for \(ij\) even, and \(\frac{ij-1}{2}\) for \(ij\) odd. Let us give to \(w\) this \NFolio{S3}{121}maximum value in the above “greater or equal” relation; for brevity, denote the differentiants whose types are \([w, i, j]\), \([(w-1), i, j]\ldots\) by \([w]\), \([w-1]\), \([w-2]\), \&c. respectively, \(i\) and \(j\) being regarded as constants. It will be convenient to substitute for the number of arbitrary constants in any of these differentiants the same number of linearly independent specific values of them; so that we shall have \(D(w:i,j)\) of linearly independent \([w]\)'s, \(D\{(w-1):i,j\}\) of linearly independent \([w-1]\)'s, and so on. Now, instead of \(D\{(w-q):i,j\}\) differentiants \([w-q]\), let us substitute the same number of the derived forms \(O^q[w-q]\). I shall prove that the quantities (\emph{all of the same weight \(w\)}) thus obtained are linearly independent of one another.

For suppose that those belonging to any one set \(O^q.[w-q]\) are not independent, but are connected by a linear equation. Then, operating upon this equation with \(\Omega^q.\), we shall obtain a linear equation between the quantities \([w-q]\), for each quantity \(\Omega^q.O^q.[w-q]\) is a numerical multiple of \([w-q]\); which is contrary to the hypothesis. Again, let there be a linear equation between the quantities contained in any number of sets of the form \(O^q.[w-q]\) for which \(m\) is the greatest value of \(q\). Then, operating upon this with \(\Omega^m\), it is clear that all the quantities in the sets for which \(q<m\) will introduce quantities of the form \(\Omega^{m-q}[w-q]\) where \(m-q>0\), and which consequently vanish. There will be left, therefore, only quantities of the form \([w-q]\), between which a linear equation would exist, contrary to hypothesis, as in the preceding case. Therefore all the quantities in all the sets are linearly independent. But these are all of the weight \(w\), that is,
\[\left[\frac{ij}{2}\text{ or }\frac{ij-1}{2}\right],\]
and are therefore linear functions of the number of ways in which the integers 0, 1, 2, 3, \(\ldots i\) can be combined \(i\Sic{101}\) and \(j\) together so as to give the weight \(w\). Therefore being linearly independent, as just proved, their number cannot exceed this last-named number, that is, cannot exceed \((w:i,j)\). That is to say,
\[D(w:i,j)+D\{(w-1):i,j\}+\ldots+D(O\Sic{102}:i,j)\]
cannot exceed \((w:i,j)\). Therefore every one of the equations
\[D(w:i,j)=\Delta(w:i,j)\]
must be satisfied from the maximum value of \(w\) down to the value 0, which proves \emph{the great hitherto undemonstrated fundamental theorem} for a single quantic.

For any number of quantics the demonstration is precisely similar at all points: there will be as many systems of \(i\), \(j\) as there are quantics. \((w:i,j:i',j':\text{\&c.})\) will denote the number of ways of making up \(w\) with \(j\) \NFolio{S3}{122}of the integers 0, 1, 2, \(\ldots i\), with \(j'\) of the integers 0, 1, 2, \(\ldots i'\), and so on. The theorem to be demonstrated will be
\[D(w:i,j:i',j':\ldots)=\Delta(w:i,j:i',j':\ldots).\]
\[\begin{aligned} &\Omega\text{ will become }\Sigma\left(a\frac{d}{db}+2b\frac{d}{dc}+\ldots\right), \\ &O\text{ „ „ }\Sigma\left(ib\frac{d}{da}+(i-1)c\frac{d}{db}+\ldots\right). \end{aligned}\]
It will still be true that \(\Omega^q.O^q.D\)---where \(D\) is a differentiant in \(x\) (that is, a function of the elements in all the given quantics which withstand\Sic{103} change when these are transformed by writing \(x+hy\) for \(x\))---is a numerical multiple of \(D\); and \(D\) will be subject to the identity \(\Omega D=0\). We shall still have
\[D(w:i,j:i',j':\ldots)=\text{ or }>\Delta(w:i,j:i',j':\ldots),\]
and
\[D(0:i,j:i',j':\ldots)=(0:i,j:i',j':\ldots),\]
and shall be able in precisely the same way as before to demonstrate the impossibility of \(\sum_{k=w}^{k=0}D(w-k:i,j:i',j':\ldots)\) being \emph{greater} than \((w:i,j:i',j':\ldots)\), and so shall be able to infer by the same logical scheme
\[\Delta(w:i,j:i',j':\ldots)=D(w:i,j:i',j':\ldots).\]
This is my extension of Professor Cayley's theorem, which leads direct to the Generating Fractions given in my recent papers in the \emph{Comptes Rendus}.

In a series of articles which I hope to publish in the \emph{American Journal of Pure and Applied Mathematics}, I propose to give a systematic development of the Calculus of Invariants, taking a differentiant as the primordial germ or unit. I have spoken of a differentiant in \(x\), and of course might have done so equally of a differentiant in \(y\). If we call the former \(D_x\), it is capable of being shown, from the very natures of the forms \(O\) and \(\Omega\), that if the quantity \(ij-2w\), which may be called the \emph{degree} of \(D_x\), be called \(\delta\), then \(O^{\delta}D_x\) becomes a differentiant in \(y\). These may be termed simple differentiants; but the principle of continuity forbids that we should omit to comprise in the same scheme the intermediate forms \(O^pD_x\) or \(\Omega^qD_y\), through which simple differentiants in \(x\) and \(y\) pass into each other. These may be termed mixed differentiants; \(O^pD_x\) may be termed a differentiant \(p\) removed (as we speak of \emph{cousins} once, twice, \&c. removed) from \(x\), which will be the same thing as \(O^q\Sic{104}D_y\) (a differentiant \(q\) removed from \(y\)) if \(p+q\) is equal to the degree, namely, \(ij-2w\). Now all these differentiants, whether simple or mixed, possess a wonderful property, which may be deduced by means of Salmon's Theorem, given in the \emph{Philosophical Magazine} for August 1877. They are all, in an enlarged sense of the term, Invariants---in this sense to wit, that if the elements are made to undergo a substitution consequent upon or, as we may say, induced by a general linear substitution impressed on the variables, which for greater simplicity of enunciation may be \NFolio{S3}{123}supposed to have unity for the determinant of its matrix, then every differentiant, whether single or double (the latter being equivalent to an invariant), and whether simple or mixed, will remain a Constant Function of the Coefficients of the impressed substitution. To wit, if the differentiant be \(p\) removes from \(x\) and \(q\) removes from \(y\) (so that its degree is \(p+q\)), and if the impressed substitution be \(lx+\lambda y\) for \(x\), and \(mx+\mu y\) for \(y\), where \(l\mu-\lambda m=1\), then will the differentiant be a constant bipartite quantic in the two sets of coefficients \(l\), \(m\) and \(\lambda\), \(\mu\), of the degree \(q\) in the former and \(p\) in the latter---a theorem which amounts almost to a revolution in the whole sphere of thought about Invariants.

I have borrowed the term “Imaginative Reason” from a recent paper of Mr Pater on Giorgione, in which, as in many of those of Mr Symonds (I will instance one on Milton in particular), I find a continued echo of my own ideas, and in the latter many of the very formulæ contained in my \emph{Laws of Verse}, where versification in sport has been made æsthetic in earnest. Surely the claim of Mathematics (its “\emph{Andersstreben}”) to take a place among the liberal arts must be now admitted as fully made good. Whether we look to the advances made in modern geometry, in modern integral calculus, or in modern algebra, in each of these a free handling of the material employed is now possible, and an almost unlimited scope left to the regulated play of the fancy. It seems to me that the whole of æsthetic (so far as at present revealed) may be regarded as a scheme having four centres, which may be treated as the four apices of a tetrahedron, namely Epic, Music, Plastic, and Mathematic. There will be found to be a \emph{common} plane to every three of these, \emph{outside} of which lies the fourth; and through every two may be drawn a common axis \emph{opposite} to the axis passing through the remaining two. So far is certain and demonstrable. I think it also possible that there is a centre of gravity to each set of three, and that the lines joining each such centre with the outside apex will intersect in a common point the centre of gravity of the whole body of æsthetic; but what that centre is or must be I have not had time to think out.

\ShortRule
\emph{Postscript.}---In the first fervour of a new conception, I fear that in the manuscript which is now on its way to England I may have expressed myself with some want of clearness or precision on the subject of pure and mixed differentiants. I will therefore add a few more explanatory and vaticinatory words on this subject, through the medium of which I catch a glimpse of the possibility of obtaining a simple proof of Gordan's theorem, just as through the medium of pure differentiants taken \emph{per se} I caught a glimpse (almost immediately afterwards to be converted into a certainty) of the proof of Cayley's theorem given in this memoir. I conceive that what the \emph{ensemble} of pure differentiants have done for the one, the larger \emph{ensemble} of all sorts of \NFolio{S3}{124}differentiants, pure and mixed, taken together, will enable me or some one else to accomplish for the other.

Any function of the coefficients of a quantic which is nullified by the operation upon it of \(\Omega\), which we may call the \emph{revector} symbol, or in other words, whose first \emph{revect} is zero, is a pure differentiant in \(x\). So, of course, if nullified by the operation upon it of \(O\), which may be called the \emph{provector} symbol, it is a pure differential\Sic{105} in \(y\). We may call \(ij-2w\), where \(i\) is the degree of the quantic, \(j\) the order of a pure differentiant, and \(w\) its weight in \(x\), the grade of the differentiant, and denote this grade by \(\delta\).

The \(\delta\)th provect of a pure differentiant in \(x\) is of course a pure differentiant in \(y\), which is \(\delta\) \emph{removes} from \(x\), as the pure differentiant in \(x\) is \(\delta\) removes from \(y\). If \(q\) be less than \(\delta\), the \(q\)th provect of a pure differentiant in \(x\) is a mixed differentiant \(q\) removes from \(x\), or, if we like to say so, \((\delta-q)\) removes from \(y\). The \emph{grade} of a mixed differentiant may be defined to be the same as that of the pure differentiant of which it is a provect or revect.

Then, in the first place, we have this proposition:---If any linear substitution whatever be impressed on the variables of a quantic, the transformed value of any of its differentiants will separate into two factors, of which one will be the determinant of substitution raised to the power \(w\), where \(w\) is the weight corresponding to the order and grade of the differentiant and the degree of the quantic. The remaining factor will be a function of the coefficients of substitution, and may be called the outstanding factor. Of this I shall proceed to speak.
\[\begin{aligned} \text{Let }x\text{ be replaced by } &hx+ly, \\ y\text{ „ „ } &kx+my. \end{aligned}\]
Then the outstanding factor for the transformed \(D\) (a pure differentiant in \(x\) of the grade \(\delta\)) may be proved by repeated applications of Salmon's theorem to be equal to
\[\left(1+\frac{k}{m}O.+\left(\frac{k}{m}\right)^2\frac{O^2.}{1.2}+\ldots\right)m^{\delta}D,\]
where of course the series of terms in the development will, after the \((\delta+1)\)th term, vanish spontaneously. In other words, the outstanding factor of the transformed \(D\) is \(m^{\delta}e^{\frac{kO.}{m}}.D\), where it will be noticed that only the coefficients of substitution due to the change in \(y\) make their appearance.

If now we take any mixed differentiant, say the \(q\)th provect of \(D\), that is, \(O^q.D\), its outstanding factor, I find, will be the \(q\)th emanent of the outstanding factor for \(D\), that is, will be
\[\left(h\frac{d}{dk}+l\frac{d}{dm}\right)^q\left(m^{\delta}e^{\frac{kO.}{m}}\right)D.\]

\NFolio{S3}{125}And here for the present I end. The subject is, as it was, a vast one; and this conception of mixed differentiants opens out still vaster horizons. Every thing grown on American soil, or born under the influence of its skies, as its lakes, its rivers, its trees, and its political system, seems to have a tendency to rise to colossal proportions.

I will merely add one remark which has occurred to me relating to Sturm's theorem and the process of Algebraical common measure in general. If \(f(x, y)\) be a rational integral function of \(x\), \(y\), and \(f'(x, y)\) its derivative in respect to \(x\), and we perform the process of common measure between them regarded as functions of \(x\), we know that the irreducible part of the successive remainders taken in ascending order, say \(U_0\), \(U_1\), \(U_2\), \(\ldots\), will have for their leading coefficients (say \(D_0\), \(D_1\), \(D_2\ldots\)) the discriminants of \(f\) and of its successive derivatives in respect to \(x\) respectively.

Here \(D_0\) is an invariant of the given form;

\(D_1\) (a differentiant in \(x\)) will be the leading coefficient of the covariant
\[D_1x^2+O.D_1xy+\frac{O^2.}{1.2}D_1y^2;\]

\(D_2\) (another differentiant in \(x\)) will be the leading coefficient of the covariant
\[D_2x^4+O.D_2x^3y+\frac{O^2.}{1.2}D_2x^2y^2+\frac{O^3.}{1.2.3}D_2xy^3+\frac{O^4.}{1.2.3.4}D_2y^4,\]
and so on until we come back to the first Sturmian remainder of \((x, y)^i\), the irreducible part of which (or we may call it the Sturmian Auxiliary Proper) is the Hessian differentiated down from being of the degree \(2i-4\) to the degree \(i-2\), that is, to half of what it was at first; and so in like manner every Sturmian Auxiliary Proper is, so to say, a Covariant differentiated down to half its original dimensions.

The above invariant and the following covariants may be called \(V_0\), \(V_1\), \(V_2\), \(\ldots\) respectively. The interesting point in question is that (to numerical factors \emph{près})
\[U_0=V_0, \quad U_1=\frac{d}{dx}V_1, \quad U_2=\left(\frac{d}{dx}\right)^2V_2, \quad U_3=\left(\frac{d}{dx}\right)^3V_3,\]
and so on.

So more generally for any two functions \(f(x, y)\), \(\phi(x, y)\), the irreducible part of the remainders obtained by common-measuring them with respect to \(x\) will all be derivatives in regard to \(x\) of covariants of the two given quantics. If we take for our quantics
\[(a, b, c, \ldots h, k, l\Qbr x, y)^i:(a', b', c', \ldots h', k', l'\Qbr x, y)^i,\]
the covariants in question will all be educts of (that is, functions having for their leading coefficients) the successive resultants of the forms
\[[(a, \ldots h, k, l), \quad (a', \ldots h', k', l')],\] \NFolio{S3}{126}of the forms
\[[(a, \ldots h, k),\quad (a', \ldots h', k')],\]
of the forms
\[[(a, \ldots h),\quad (a', \ldots h')],\]
and so on, the discriminants of which may be called \emph{partial} resultants of the given forms; in a word, the simplified residues arising in the process of common-measuring in respect to one of their variables two given binary quantics are differential derivatives, in respect to that variable, of the educts of their partial resultants (of course with the understanding that the last simplified residue is the complete resultant itself).

This seems to point to the existence of some generalized statement of Sturm's theorem in which the same Educts as above referred to shall appear, but where, instead of their derivatives in respect to one of the variables being made use of, perfectly general Emanants of them shall be employed as the Criterion functions. For I need hardly add that all Educts (although not written so as to show it in what precedes) are in fact symmetrical in respect to the two sides of the quantic to which they belong.

On various \emph{à priori} grounds I suspect the generalized theorem to be as follows. If \(X_{2\mu}\) is the covariant (of degree \(2\mu\)) whose \(\mu\)th derivative in respect to \(x\) is a Sturmian Auxiliary Proper to \(F(x, y)\), we may substitute throughout for all the values of \(\mu\), instead of each such derivative, the more general one \(\left(f\frac{d}{dx} - g\frac{d}{dy}\right)^{\mu} X_{2\mu}\), where \(f\) and \(g\) are any assumed positive constants, of course with the understanding that the second criterion also is to be \(\left(f\frac{d}{dx} - g\frac{d}{dy}\right)f\Sic{106}\) in lieu of \(\frac{dF}{dx}\). And the method of Sturm will still be applicable for finding the positions of the real roots of \(\frac{x}{y}\) in \(f\Sic{107}(x, y) = 0\) when we use these more general derivatives as the criteria instead of Sturm's own. When \(g = 0\) the theorem is that of Sturm; when \(f = 0\) it is an immediate deduction from this theorem applied to finding the positions of the root values of \(\frac{y}{x}\), when it is borne in mind that the motions of \(\frac{x}{y}\) and of \(\frac{y}{x}\), as regards ascent and descent (excluding the moment for which either of these ratios is indefinitely near to zero) are inverse to each other. It is this that accounts for the negative sign which precedes \(g\).

It is difficult to conceive by what theorem other than the assumed one the chasm between those extreme cases can be bridged over; and all analogy and all belief in continuity veto the supposition that no such bridge exists. “Divide \emph{et impera}” is as true in algebra as in statecraft; but no less true and even more fertile is the maxim “auge \emph{et impera}.” The more to do or to prove, the easier the doing or the proof.

\UnitStart{19}{PAPER 19}{19. On the Fundamental Covariants of a Binary Cubic–Quartic System}
\NFolio{S3}{127}\PaperTitle{On the Fundamental Covariants of a Binary Cubic--Quartic System}
\SourceLine{\emph{Comptes Rendus}, \textsc{lxxxvii}. (1878), pp. 242--4, 287--9.}
Of the cases of the enumeration of binary \emph{Grundformen} that have been worked out by Mr. Gordan's method, the only one still to be settled by mine is that of combining a quartic with a binary cubic.

Thanks to the intelligent cooperation and great skill in calculation of Mr. J. Franklin, one of my students in Baltimore, I am in a position to present to the Academy the table of fundamental invariants and covariants given by the method of tamisage.

Starting from the primitive form
\[\frac{1 - u^{-2}}{(1 - tu^4)(1 - tu^2)(1 - t)(1 - tu^{-2})(1 - tu^{-4})(1 - \tau u^3)(1 - \tau u)(1 - \tau u^{-1})(1 - \tau u^{-3})},\]
we arrive at the canonical generating fraction, whose denominator is
\[\begin{aligned} &(1 - t^2)(1 - t^3)(1 - t^2u^4)(1 - tu^4)(1 - \tau^4)(1 - \tau^2u^2)(1 - \tau u^3)(1 - t^2\tau^4) \\ &(1 - t\tau^4)(1 - t^3\tau^2)(1 - t^3\tau^4), \end{aligned}\]
and whose numerator contains 388 terms, as many with positive coefficients as with negative signs. In fact, to each term \(kt^{\alpha} . \tau^{\beta} . u^{\gamma}\) there corresponds a term
\[- kt^{\alpha'} . \tau^{\beta'} . u^{\gamma'},\]
where \(\alpha + \alpha'\), \(\beta + \beta'\), \(\gamma + \gamma'\) are constants, which (if I am not mistaken, for I had the misfortune to lose the manuscript) are 12, 17, and 11, respectively.

With a term \(kt^{\alpha} . \tau^{\beta} . u^{\gamma}\) represented by the symbol \((\alpha . \beta . \gamma)^k\), here is the table of positive terms. \NFolio{S3}{128}\[
\]

Tamisage reduces these combinations to the following 50:
\[%
\]

\NFolio{S3}{129}By adding to these 50 secondary \emph{Grundformen} the 11 primaries supplied by the denominator, whose types are
\[\begin{array}{cc} 2.0.0 & 0.2.2 \\ 3.0.0 & 0.1.3 \\ 0.4.0 & 1.0.4 \\ 1.4.0 & 2.0.4 \\ 2.4.0 & \\ 3.2.0 & \\ 3.4.0 & \end{array},\]
we recover the 64 types calculated by Mr. Gundelfinger using Mr. Gordan's method, except for the following 3: \(3.4.2\), \(3.4.2\), \(4.5.1\).

We still have to consider the 3 corresponding covariants. For this I do not need to know how Mr. Gundelfinger's \emph{Grundformen} are constructed, since we can use a direct algebraic calculation to decide whether or not combinations of certain of the 61 known covariants can supply the full number of linearly independent covariants of any one of these types. We can always find that number \emph{a priori} by Mr. Cayley's fundamental theorem, and, what is more, given the type of a covariant, we can always find the covariant itself.

It was by this method, shortened with the help of a few considerations from the general theory of the generating fraction, that I satisfied myself that the results given by tamisage were correct for the case of two quartics, and that the two forms called \emph{irreducible} that appeared in Mr. Gordan's table but not in mine were superfluous.

This is the shortest method. But to do away with any need to explain the basis of the argument, I thought it better, in the note published in the \emph{Comptes rendus}, not to follow this method but to take the two forms supplied by Mr. Gordan's construction and decompose them, so to speak, before the reader's eyes. I hope that in a forthcoming communication to the Academy I shall be able, by one method or the other, to prove that the 3 supposed \emph{Grundformen} in question are superfluous as well, and that the true number of irreducible invariants and covariants for the binary cubic--quartic system is indeed 61 and not 64, as Mr. Gundelfinger thought. In any case, I will make known the true number of these \emph{Grundformen}.

\ShortRule
To make sure the results given above were correct, I had a generating fraction calculated, a function of \(t\) and \(\tau\) alone, whose expansion contains only positive powers of these letters and in which \NFolio{S3}{130}the numerical coefficient of \(t^n . \tau^{\nu}\) agrees with the number of covariants (of \emph{any} order in the variables) of degree \(n\) in the coefficients of the quartic and \(\nu\) in those of the cubic. This fraction is derived from the primitive generating function
\[\frac{1}{(1 - tu^4)(1 - tu^2)(1 - t)(1 - tu^{-2})(1 - tu^{-4})(1 - \tau u^3)(1 - \tau u)(1 - \tau u^{-1})(1 - \tau u^{-3})}\]
(which differs from the one I have already used only in its numerator, where we have 1 in place of \(1 - u^{-2}\)) as follows. Treat it as a function of \(u\) and resolve it into partial fractions, then take the sum of the coefficients (functions of \(t\) and \(\tau\)) of those fractions whose denominators are factors of
\[1 - tu^4,\quad 1 - tu^2;\quad 1 - \tau u^3,\quad 1 - \tau u;\]
this sum will be the generating fraction sought. Now it is easy to prove that when we set \(u = 1\) in the canonical generating fraction already found, the two fractions must become equal. We did this calculation, compared the two expressions, and found them in perfect agreement without having to make a single numerical change in either of them. This is satisfactory proof of the accuracy of the results, and at the same time of the very uncommon skill of the calculator (Mr. Franklin), who, by his conscientious and unflagging devotion to this long and arduous task, has rendered a real service to the progress of algebraic science.

What makes the work considerably more difficult is the following circumstance, which is interesting enough in itself for me to mention it here. In resolving the primitive generating function into partial fractions, we find in the coefficients of the very fractions that must be kept the factors
\[\frac{1}{t - \tau^2},\quad \frac{1}{t - \tau^4},\quad \frac{1}{t^3 - \tau^2},\quad \frac{1}{t^3 - \tau^4},\]
which must not and cannot appear in the canonical fraction. We thus know in advance that \(t - \tau^2\), \(t - \tau^4\), \(t^3 - \tau^2\), \(t^3 - \tau^4\) are exact divisors of the numerator of the fraction that leads to the canonical fraction. In fact, it is a general theorem that (however many \emph{quantics} are given) the denominator of the canonical generating fraction can never contain factors in which the letters, taken with positive exponents, are distributed between two groups.

Factors of this form will always turn up in the course of the calculation; but in the end, when all the sums have been taken, they must disappear by division into the numerator. Without this property, which can be proved \emph{a priori}, a theory of the generating function for systems of binary \emph{quantics} would have been impossible or entirely useless.

\NFolio{S3}{131}If we add to the canonical fractions I have already given in the \emph{Comptes rendus} the one for two quadratics, namely
\[\frac{1 + t\tau u^2}{(1 - t^2)(1 - \tau^2)(1 - t\tau)(1 - tu^2)(1 - \tau u^2)},\]
we see that we now have the canonical generating functions for all the binary systems formed by combining the orders 2, 3, 4 in pairs, that is, \(2.2\), \(2.3\), \(2.4\), \(3.3\), \(3.4\), \(4.4\). And by adding the generating functions already known for linear, quadratic, cubic, and quartic \emph{quantics} taken separately to those I have given in the \emph{Comptes rendus} for \emph{quantics} of orders 5, 6, 8, we likewise get the generating functions for individual \emph{quantics} of every order from 1 to 8, except for 7, which Mr. Cayley has undertaken to calculate. In addition, in the second issue of the \emph{American Mathematical Journal}, I gave the generating function for the invariantive part of the \emph{quantic} of order 10, and I propose to complete it by having its covariantive part calculated as well.

I have also found the general generating function for any given number of linear forms, and likewise for quadratic forms. Between the two generating functions there is a truly remarkable algebraic connection, so that by a very simple algebraic substitution one can pass immediately from one to the other; but this work has not yet been published.

If someone would be willing to calculate the generating function for the fundamental forms of the \emph{quantic} of order 9, we would have a very compact and fairly extensive collection of these important functions.

I take this opportunity to renew my appeals to Mr. Gordan's students, so numerous and so widely scattered across Germany, Italy, and elsewhere, to see that the work needed to confirm or refute my count of the irreducible covariants of the \emph{quantic} of degree eight, recently published in the \emph{Comptes rendus}, is carried out among them by his method. Not to answer this appeal would be to neglect the duties imposed by science and by Mr. Gordan's great renown. As for the results I have given here for the combination of orders 3 and 4, I should add that the highest order of the irreducible covariants, 6, agrees with the superior limit for any number of \emph{quantics} none of whose orders exceeds 4, according to the formula M. Camille Jordan gave at a very recent meeting of the Academy. In fact, for the case supposed, the limit turns out to be the number 6 itself.

\UnitStart{20}{PAPER 20}{20. On the True Number of Irreducible Forms of the Cubic–Quartic System}
\NFolio{S3}{132}\PaperTitle{On the True Number of Irreducible Forms of the Cubic--Quartic System}
\SourceLine{\emph{Comptes Rendus}, \textsc{lxxxvii}. (1878), pp. 445--448.}
In addition to the 61 irreducible forms I found in an earlier communication to the Academy, Mr. Gundelfinger asserts that there are three more: two of type \(3.4.2\) and one of type \(4.5.1\), where the first, second, and third numbers give the degree or order of the form in the coefficients of the quartic, in those of the cubic, and in the variables, respectively.

In this note I shall confine myself to proving that there is no covariant of type \(3.4.2\).

What Mr. Gordan calls an \emph{Ueberschiebung}, I shall call an \emph{alliance}: if \(f\) and \(\phi\) stand for
\[(a_0, a_1, a_2, \ldots)(x, y)^m;\quad (b_0, b_1, \ldots)(x, y)^n,\]
the alliance \((f, \phi)^i\), with \(i\) no greater than either \(m\) or \(n\), is a covariant of order \(m + n - 2i\) whose coefficient of \(x^{m+n-2i}\), which I shall call \emph{its representative}, is
\[(1, -1)^i(a_0b_i, a_1b_{i-1}, a_2b_{i-2}, \ldots, a_ib_0).\]

I shall consider the special system made up of \((a,\penalty300  b,\penalty300  c,\penalty300  d,\penalty300  e)(x,\penalty300  y)^4\) and \((1,\penalty300  \beta,\penalty300  0,\penalty300  1)(x,\penalty300  y)^3\), where \(\beta\) is to be treated as an infinitesimal.

We have, then,
\[\begin{aligned} 0.1.3 &= x^3 + 3\beta x^2y + y^3, \\ 0.2.2 &= 0x^2 + xy + \beta y^2, \\ 0.3.3 &= x^3 + 3\beta x^2y - y^3, \\ 0.4.6 &= x^6 - y^6 + 6\beta x^5y, \\ 1.0.4 &= ax^4 + 4bx^3y + 6cx^2y^2 + 4dxy^3 + ey^4, \\ 2.0.4 &= Ax^4 + 4Bx^3y + 6Cx^2y^2 + 4Dxy^3 + Ey^4, \end{aligned}\]
\NFolio{S3}{133}where
\[A = ac - b^2,\quad C = \frac{2ae - bd - c^2}{3},\quad D = \frac{be - cd}{2};\]
\[\begin{aligned} 0.4.4 &= x^2y^2 + \ldots, \\ 2.0.8 &= \ldots + e^2y^8, \\ 0.3.9 &= x^9 + \ldots. \end{aligned}\]

Set
\[\begin{array}{llcl} l & = (1.0.4,\ 0.1.3)^3, & \text{of type} & 1.1.1, \\ m & = (2.0.4,\ 0.1.3)^3, & \text{„} & 2.1.1, \\ n & = \ldots, & \text{„} & 2.0.0, \\ p & = \ldots, & \text{„} & 3.2.0, \\ r_1 & = (1.0.4,\ 0.3.3)^3, & \text{„} & 1.3.1, \\ r_2 & = (1.0.4,\ 0.3.5)^4, & \text{„} & 1.3.1, \\ s_1 & = (2.0.4,\ 0.3.3)^3, & \text{„} & 2.3.1, \\ s_2 & = (2.0.4,\ 0.3.5)^4, & \text{„} & 2.3.1, \\ s_3 & = (2.0.8,\ 0.3.9)^8, & \text{„} & 2.3.1, \\ t_1 & = (1.0.4,\ 0.4.6)^4, & \text{„} & 1.4.2, \\ t_2 & = (1.0.4,\ 0.4.4)^3, & \text{„} & 1.4.2, \\ u & = \ldots & \text{„} & 0.2.2. \end{array}\]
Then the eight products \(mr_1\), \(mr_2\), \(ls_1\), \(ls_2\), \(ls_3\), \(nt_1\), \(nt_2\), \(pu\) will all be of type \(3.4.2\).

Writing \(R\phi\) for the coefficient of the highest power of \(x\) in the most general form of \(\phi\), we find, for the special system in question,
\[\begin{aligned} Rl &= a + 3c\beta - d, & Rm &= A + 3C\beta - D, \\ Rr_1 &= a + 3c\beta + d, & Rs_1 &= A + 3C\beta + D, \\ Rr_2 &= a + 12c\beta - 4d, & Rs_2 &= A + 12C\beta - 4D. \end{aligned}\]
Thus
\[\begin{aligned} Rmr_1 &= (a + d + 3c\beta)(A - D + 3C\beta), \\ Rmr_2 &= (a - 4d + 12c\beta)(A - D + 3C\beta), \\ Rls_1 &= (a - d + 3c\beta)(A + D + 3C\beta), \\ Rls_2 &= (a - d + 3c\beta)(A - 4D + 12C\beta). \end{aligned}\]

\(Rs_3\) will obviously contain the term \(e^2\).

\(Rt_1\), if we disregard the terms containing \(\beta\), will be formed from the two sequences of coefficients
\[\begin{matrix} a & b & c & d & e, \\ 1 & 0 & 0 & 0 & 0 \end{matrix}\]
and will be equal to \(e\). Likewise, on the same assumption, \(Rt_2\) will be formed from the two sequences
\[\begin{matrix} a & b & c & d, \\ 0 & 0 & 1 & 0, \end{matrix}\]
and will be equal to \(b\).

\NFolio{S3}{134}Moreover, \(R(u)\) is altogether zero, and
\[n = ae - 4bd + 3c^2.\]

We see, then, that of the eight products, only \(R(ls_3)\) contains the term \(de^2\), and consequently it cannot enter into any equation with numerical coefficients among these products. Once we set it aside, we see that, of the seven products left, \(R(nt_1)\) alone contains the term \(c^2e\) and \(R(nt_2)\) alone the term \(c^2b\). Consequently, bearing in mind that \(R(pu) = 0\), we see that the only possible connection with numerical coefficients (if there is one at all) is among \(Rmr_1\), \(Rmr_2\), \(Rls_1\), \(Rls_2\). As for these four quantities, even if we ignore \(\beta\) altogether, only one linear combination of them has value zero, namely
\[3R(ls_1) + 2R(ls_2) - 3R(mr_1) - 2R(mr_2).\]
Taking \(\beta\) into account, this becomes
\[(a - d + 3c\beta)(5A - 5D - 15C\beta) - (A - D + 3C\beta)(5a - 5d - 15c\beta),\]
that is,
\[30[(A - D)c - (a - d)C]\beta,\]
which obviously is not zero. So the eight reducible covariants of type \(3.4.2\), \(mr_1\), \(mr_2\), \(ls_1\), \(ls_2\), \(ls_3\), \(nt_1\), \(nt_2\), \(pu\), are linearly independent for the special system we have been considering, and \emph{all the more so} for the general cubic--quartic system.

Let us find the total number of linearly independent covariants of this type. In general, for two forms of orders \(i\), \(i'\), the number of linearly independent covariants of type \(j\), \(j'\), \(\epsilon\) is \(S - S'\), where
\[S = \sum_{m=w}^{m=0} (m : i, j)(w - m : i', j') \text{ and } S' = \sum_{m=w'}^{m=0} (m : i, j)(w' - m : i', j'),\]
with
\[w = \frac{ij + i'j' - \epsilon}{2},\quad w' = w - 1,\]
and \((m : i, j)\) denotes the number of ways to compose \(m\) with \(j\) numbers (zero included), none greater than \(i\), or with \(i\) numbers none greater than \(j\).

In the present case,
\[\begin{gathered} w = \frac{4.3 + 3.4 - 2}{2} = 11,\quad w' = 10, \\ i = j' = 4,\quad j = i' = 3. \end{gathered}\]

Giving \(m\) the successive values from 0 through 11, we find for \((m : 3, 4)\) or \((m : 4, 3)\) the values
\[1, 1, 2, 3, 4, 4, 5, 4, 4, 3, 2, 1,\]
and, taking the progression in reverse,
\[1, 2, 3, 4, 4, 5, 4, 4, 3, 2, 1, 1.\]
\NFolio{S3}{135}Thus we have
\[\begin{array}{rcrrrrrrrrrrrr} S & = & 1 & + 2 & + 6 & + 12 & + 16 & + 20 & + 20 & + 16 & + 12 & + 6 & + 2 & + 1, \\ S' & = & & 2 & + 3 & + 8 & + 12 & + 20 & + 16 & + 20 & + 12 & + 8 & + 3 & + 2 \end{array}\]
and
\[\begin{array}{rcrrrrrrrrrrrr} S - S' & = & 1 & & + 3 & + 4 & + 4 & & + 4 & - 4 & & - 2 & - 1 & - 1 \\ & = & 8. & & & & & & & & & & & \end{array}.\]
Consequently, the \emph{total} number of linearly independent covariants of type \(3.4.2\) is no greater than the number of linearly independent and \emph{reducible} covariants of that same type. So there is no room \emph{in rerum natura} for the two \emph{irreducible} quadratic covariants of type \(3.4.2\) imagined by Mr. Gundelfinger.

In a forthcoming communication I shall examine the only form left to discuss, namely the linear covariant of degrees 4, 5 in the coefficients, which is in Mr. Gundelfinger's table but not in mine. We now know that the number of irreducible forms for the system in question is either 61 or 62. It seems to me that there can be little doubt that the first of these numbers will emerge victorious from the discussion of type \(4.5.1\).

\UnitStart{21}{PAPER 21}{21. Determining the Exact Number of Irreducible Covariants of the Binary Cubic–Quartic System}
\NFolio{S3}{136}\PaperTitle{Determining the Exact Number of Irreducible Covariants of the Binary Cubic--Quartic System}
\SourceLine{\emph{Comptes Rendus}, \textsc{lxxxvii}. (1878), pp. 477--481.}
The only type given by Mr. Gundelfinger that remains to be discussed is the linear covariant of degrees 4 and 5 in the coefficients of the quartic and the cubic respectively. When a type is monadelphic and is represented by \(\alpha . \beta . \gamma\), I shall use \(\alpha . \beta . \gamma\) to mean either the type or the form belonging to it, and \([\alpha . \beta . \gamma]\) to mean the coefficient of the highest power of \(x\) in that form. We shall find that the type \(4.5.1\) under discussion can be produced in twelve different ways by combining lower types already recognized as belonging to irreducible forms, and I shall write the twelve corresponding products as follows:
\[\begin{aligned} Z_1 &= (3.0.6, 0.2.6)^6(1.0.4, 0.3.3)^3, & X &= (3.0.0)(1.0.4, 0.5.5)^4, \\ Z_2 &= (3.0.6, 0.2.6)^6(1.0.4, 0.3.5)^4, & Y_2 &= (2.0.0)(2.0.8, 0.5.9)^8, \\ U_1 &= (1.1.1)(3.0.0)(0.4.0), & Y_1 &= (2.0.0)(2.0.4, 0.5.5)^4, \\ U_2 &= (1.1.1)(3.0.6, 0.4.6)^6, & J_1 &= (2.1.1)(2.0.4, 0.4.4)^4, \\ U_3 &= (1.1.1)(3.0.8, 0.4.8)^8, & J_2 &= (2.1.1)(2.0.0)(0.4.0), \\ U_4 &= (1.1.1)(3.0.12, 0.4.12)^{12}, & J_3 &= (2.1.1)(2.0.8, 0.4.8)^8. \end{aligned}\]

Write
\[0.1.3 = (1, 0, 0, 1)(x, y)^3,\quad 1.0.4 = (a, b, c, d, e)(x, y)^4.\]
Then we have
\[2.0.4 = (A, B, C, D, E)(x, y)^4,\]
where
\[A = ac - b^2,\quad B = \frac{ad - bc}{2},\quad C = \frac{ae + 2bd - 3c^2}{6},\quad D = \frac{be - cd}{2},\quad E = ce - d^2;\]
\[3.0.6 = (L, M, N, P, Q, R, S)(x, y)^6,\]
where
\[L = a^2d - 3abc + 2b^3,\quad 2P = b^2e - d^2a,\quad S = - e^2b + 3edc - 2d^3;\]
and
\[[1.1.1] = [(1.0.4, 0.1.3)^3] = a - d,\quad [2.1.1] = [(2.0.4, 0.1.3)^3] = A - D\]
and
\[0.2.2 = xy,\quad 0.3.3 = x^3 - y^3,\quad 0.5.5 = x^4y - xy^4,\quad 0.3.5 = x^4y + xy^4.\]
\NFolio{S3}{137}Hence
\[[(2.0.4, 0.5.5)^4] = A + 4D,\quad [(1.0.4, 0.5.5)^4] = a + 4d.\]
We also have
\[0.2.6 = x^6 + 2x^3y^3 + y^6,\]
so
\[[(3.0.6, 0.2.6)^6] = L - 2P + S;\]
and
\[0.4.6 = x^6 - y^6,\]
so
\[[(3.0.6, 0.4.6)^6] = L - S.\]

Set
\[a = 1,\quad c = b^2,\quad e = bd.\]
Then \(A = 0\), \(D = 0\).

Consequently,
\[Y_1 = 0,\quad J_1 = 0,\quad J_2 = 0,\quad J_3 = 0.\]

I am going to prove that no linear connection remains among the coefficients of the highest power of \(x\) in the eight covariants \(X\), \(Y_2\), \(Z_1\), \(Z_2\), \(U_1\), \(U_2\), \(U_3\), \(U_4\). \(3.0.12\) stands for \((1.0.4)^3\), and \(0.4.12\) stands for \((0.1.3)^4\); so \(U_4\) will contain \(a^4\), that is, 1, and, as we shall see, it will be the only one of the eight forms named to contain it. Therefore the connection, if there is one, cannot involve \(U_4\).
\[\begin{aligned} &2.0.0 = ae - 4bd + 3c^2 = 3(b^4 - bd), \\ &0.5.9 = (0.1.3)^2(0.3.3) = (x^3 + y^3)^2(x^3 - y^3) = x^9 + x^6y^3 - x^3y^6 - y^9, \\ &2.0.8 = (1.0.4)^2 = e^2y^8 + \ldots. \end{aligned}\]

So \([(2.0.8, 0.5.9)^8]\) will contain the term \(e^2\), and \(Y_2\) will therefore contain the term \(b^4e^2\), or \(b^6d^2\). We have
\[[(1.0.4, 0.3.3)^3] = a + d,\quad [(1.0.4, 0.3.5)^4] = a - 4d,\]
so we can replace \((Z_1)\) and \((Z_2)\) by the linear combinations \(T_1\) and \(T_2\), where
\[T_1 = L - 2P + S,\quad T_2 = d(L - 2P + S)\]
and
\[L = d - b^3,\quad 2P = b^3d - d^2,\quad S = 2b^3d^2 - 2d^3.\]
Also
\[(X) = (1 + 4d)\Delta,\quad (U_1) = (1 - d)\Delta,\]
where
\[\Delta = \begin{vmatrix} a & b & c \\ b & c & d \\ c & d & e \end{vmatrix} = \begin{vmatrix} 1 & b & b^2 \\ b & b^2 & d \\ b^2 & d & bd \end{vmatrix},\]
so that we can substitute \(\Delta\) and \(d\Delta\) for \((X)\) and \((U_1)\). We have
\[(U_2) = (1 - d)(L - S)\]
and
\[\begin{aligned} &3.0.8 = (a, b, c, d, e)(x, y)^4 . (A, B, C, D, E)(x, y)^4, \\ &0.4.8 = xy(x^3 + y^3)^2 = x^7y + 2x^4y^4 + xy^7. \end{aligned}\]

Thus \((U_3) = (1 - d)\Lambda\), where \(\Lambda\) is a linear function of \(aB\), \(bA\), \(cC\), \(dB\), \(bD\), \(aE\), \(eA\), \(dE\), \(eD\); that is, since \(A = 0\), \(D = 0\), \(\Lambda\) is a linear function of
\[d - b^3;\quad b^3d + 2b^3 - 3b^4;\quad d^2 - b^3d;\quad b^3d - d^2;\quad b^3d^2 - d^3.\]

\NFolio{S3}{138}We see that \(b^6d^2\) occurs in none of the quantities
\[T_1,\quad dT_1,\quad \Delta,\quad d\Delta,\quad (1 - d)(L - S),\quad (1 - d)\Lambda;\]
so the connection whose existence we are considering cannot involve \(Y_2\).

As for the six quantities that remain, only \(\Delta\) contains \(b^6\), only \(d\Delta\) contains \(db^6\), and only \(\Lambda\) contains \(b^4\). Therefore the connection, if there is one, must be among
\[T_1,\quad dT_1,\quad (1 - d)(L - S)\]
and consequently among the three quantities
\[L - 2P + S,\quad (1 - d)(L - P),\quad (1 - d)(S - P),\]
of which only the last contains \(d^4\), while the first two, that is,
\[(1 - d)[d + 2d^2 - (1 + 2d)b^3],\quad \frac{1}{2}(1 - d)[2d + d^2 - (2 + d)b^3],\]
are not multiples of one another. So there is no linear connection among coefficients of the same rank in the twelve covariants we are considering when \(1.0.4\) and \(0.1.3\) have the forms
\[(1, b, b^2, d, bd)(x, y)^4,\quad (1, 0, 0, 1)(x, y)^3\]
respectively. Consequently, in the general case, such a connection, if it exists, can hold only among the four whose coefficients in question vanish in the special case, that is, among \(Y_1\), \(J_1\), \(J_2\), \(J_3\). But this is inadmissible, since on that supposition we would have
\[\lambda(2.0.0)(2.5.1) + \mu(2.1.1)(2.4.0) = 0,\]
where all four factors are irreducible. There are, then, twelve reducible but linearly independent covariants of type \(4.5.1\).

Now the total number of linearly independent covariants of this type is \(S - S'\), where
\[S = \sum_{q=0}^{q=w} (q : 4, 4)(w - q : 3, 5) \text{ and } w = \frac{4.4 + 3.5 - 1}{2} = 15,\]
and \(S'\) is what \(S\) becomes when we substitute \(w - 1\) (that is, 14) for \(w\). Now as \(q\) takes the successive values from 0 through 15, \((q : 4, 4)\) takes the values
\[1, 1, 2, 3, 5, 5, 7, 7, 8, 7, 7, 5, 5, 3, 2, 1\]
and \((q : 3, 5)\) the values
\[1, 1, 2, 3, 4, 5, 6, 6, 6, 6, 5, 4, 3, 2, 1, 1.\]
So we have
\[\begin{aligned} S &= 1 + 1 + 4 + 9 + 20 + 25 + 42 \\ &\quad + 42 + 48 + 42 + 35 + 20 + 15 + 6 + 2 + 1, \\ S' &= 1 + 2 + 6 + 12 + 25 + 30 \\ &\quad + 42 + 42 + 48 + 35 + 28 + 15 + 10 + 3 + 2 \end{aligned}\]
and
\[S - S' = 1 + 2 + 3 + 8 + 12 + 6 - 6 - 8 - 4 - 1 - 1 = 12.\]
That is, the total number of linearly independent covariants of type \(4.5.1\) is entirely accounted for by the reducible and linearly \NFolio{S3}{139}independent covariants of this type. Thus there is no irreducible covariant of type \(4.5.1\), and consequently the number of \emph{Grundformen} for the binary cubic--quartic system is 61, as I found, and not 64, as Mr. Gundelfinger had thought.

I conclude with the important observation that my method would be fully proved \emph{à priori} if the following theorem could be proved:

Let \(\sigma\) be the total number of linearly independent forms of a given type belonging to a given system of quantics, that is, \(\sigma = S - S'\) for binary forms, and let \(\sigma'\) be the number of forms of the same type produced by combining irreducible forms of lower types. Then, if \(\sigma\) is not less than \(\sigma'\), the number of irreducible forms of that type will be \(\sigma - \sigma'\), and otherwise zero. That is, in the first case there will be no linear connection among the composite forms and, in the second, only \(\sigma' - \sigma\) such connections. This principle, undoubtedly true for binary quantics, probably extends to quantics in general; and since I have given the universal rule for finding the total number of linearly independent forms of a given type, it follows that if we know a collection that contains all the irreducible forms, or simply know the types in such a collection expressed numerically, we can find by purely arithmetical calculation which types correspond to irreducible forms and how many there are of each type.

So we would have an arithmetical solution, without trial and error, to the problem that comes at the end of Mr. Gordan's method, the problem whose difficulty has caused so much trouble in applying that method and led to such serious errors in the results obtained and accepted as true until now.

\UnitStart{22}{PAPER 22}{22. On the Irreducible Covariants of the Quantic of the Seventh Order}
\NFolio{S3}{140}\PaperTitle{On the Irreducible Covariants of the Quantic of the Seventh Order}
\SourceLine{\emph{Comptes Rendus}, \textsc{lxxxvii}. (1878), pp. 505--509.}
Mr. Cayley has been kind enough to calculate for me, by a method of his own, the generating fraction for the quantic \((x, y)^7\) in its reduced form. He finds that its numerator is
\Wide{\small}{3pt}{\[\begin{array}{ll} a^0 . 1 & + a^{36}x^{14} \\ + a^1(- x - x^3 - x^5) & + a^{35}(- x^9 - x^{11} - x^{13}) \\ + a^2(+ x^2 + x^4 + 2x^6 + x^8 + x^{10}) & + a^{34}(x^4 + x^6 + 2x^8 + x^{10} + x^{12}) \\ + a^3(- x^7 - x^9 - x^{11} - x^{13}) & + a^{33}(- x - x^3 - x^5 - x^7) \\ + a^4(2x^4 + x^8 + x^{14}) & + a^{32}(1 + x^6 + 2x^{10}) \\ + a^5(x + 2x^3 - x^9 - x^{11}) & + a^{31}(- x^3 - x^5 + 2x^{11} + x^{13}) \\ + a^6(- 1 + 2x^2 - x^4 - x^8 - x^{10} + x^{12}) & + a^{30}(x^2 - x^4 - x^6 - x^{10} + 2x^{12} - x^{14}) \\ + a^7(4x + 4x^5 - x^7 - x^9 + x^{11} - x^{13}) & + a^{29}(- x + x^3 - x^5 - x^7 + 4x^9 + 4x^{13}) \\ + a^8(2 - x^2 - 3x^6 - 3x^8 - x^{10} - x^{12}) & + a^{28}(- x^2 - x^4 - 3x^6 - 3x^8 - x^{12} + 2x^{14}) \\ + a^9(x + 3x^3 + x^5 - x^7 + 2x^9 + 2x^{13}) & + a^{27}(2x + 2x^5 - x^7 + x^9 + 3x^{11} + x^{13}) \\ + a^{10}(- 1 + 4x^2 - x^6 - 2x^8 - 2x^{10} - x^{14}) & + a^{26}(- 1 - 2x^4 - 2x^6 - x^8 + 4x^{12} - x^{14}) \\ + a^{11}(5x + 3x^3 + 2x^5 - x^7 - 2x^9 - x^{11} + x^{13}) & + a^{25}(x - x^3 - 2x^5 - x^7 + 2x^9 + 3x^{11} + 5x^{13}) \\ + a^{12}(5 + x^2 - 4x^6 - 6x^8 - 4x^{10} - x^{12} + 2x^{14}) & + a^{24}(2 - x^2 - 4x^4 - 6x^6 - 4x^8 + x^{12} + 5x^{14}) \\ + a^{13}(x - 4x^5 - 4x^7 - x^9 + x^{11} + 4x^{13}) & + a^{23}(+ 4x + x^3 - x^5 - 4x^7 - 4x^9 + x^{13}) \\ + a^{14}(2 + 5x^2 + x^4 + x^6 - 2x^8 + 3x^{12} - x^{14}) & + a^{22}(- 1 + 3x^2 - 2x^6 + x^8 + x^{10} + 5x^{12} + 2x^{14}) \\ + a^{15}(3x - x^3 - x^5 - 7x^7 - 5x^9 - x^{11} - x^{13}) & + a^{21}(- x - x^3 - 5x^5 - 7x^7 - x^9 - x^{11} + 3x^{13}) \\ + a^{16}(6 + 3x^2 + 3x^4 - 4x^6 - 3x^8 - x^{12} + 5x^{14}) & + a^{20}(5 - x^2 - 3x^6 - 4x^8 + 3x^{10} + 3x^{12} + 6x^{14}) \\ + a^{17}(- x - 2x^3 - 9x^5 - 8x^7 - 4x^9 - 3x^{11} + 4x^{13}) & + a^{19}(4x - 3x^3 - 4x^5 - 8x^7 - 9x^9 - 2x^{11} - x^{13}) \\ + a^{18}(2 + 6x^2 + x^4 + 2x^6 + 2x^8 + x^{10} + 6x^{12} + 2x^{14}) & \end{array}.\]}

As for the denominator, we know in advance that it is
\[(1 - ax)(1 - ax^3)(1 - ax^5)(1 - ax^7)(1 - a^4)(1 - a^6)(1 - a^8)(1 - a^{10})(1 - a^{12}).\]

To put the generating fraction in its canonical form, I multiply both the numerator and the denominator of this reduced form by
\[(1 + a^6)(1 + a^{10})(1 + ax)(1 + ax^3)(1 + ax^5).\]

\NFolio{S3}{141}The denominator then obviously becomes
\[(1 - a^4)(1 - a^8)(1 - a^{12})^2(1 - a^{20})(1 - a^2x^2)(1 - a^2x^6)(1 - a^2x^{10})(1 - ax^7),\]
and the numerator becomes \(P + Q\). To find \(Q\), we need only replace each term \(Ka^jx^{\epsilon}\) with the term \(Ka^{j'}x^{\epsilon'}\), on condition that
\[j + j' = 55 \text{ and } \epsilon + \epsilon' = 23.\]

We see that the fraction is now in canonical form, because none of \(a^4\), \(a^8\), \(a^{12}\), or \(a^{20}\) occurs with a minus sign in the numerator. Of course, if we expand either expression in ascending powers of \(a\) and \(x\), the coefficient of \(a^jx^{\epsilon}\) will give the total number of covariants of degree \(j\) in the coefficients of the quantic of the seventh order and of order \(\epsilon\) in the variables.

I then find the following expression for \(P\):
\[\begin{aligned} &a^0 . 1 \\ &+ a^3(x^3 + x^5 + x^7 + x^9 + x^{11} + x^{15}) \\ &+ a^4(2x^4 + x^6 + 2x^8 + x^{10} + x^{14}) \\ &+ a^5(x + 2x^3 + 2x^5 + 2x^7 + 2x^9 - x^{17} - x^{21}) \\ &+ a^6(x^2 + 2x^4 + 3x^6 + 2x^8 + 2x^{12} - x^{14} - x^{16}) \\ &+ a^7(3x + x^3 + 5x^5 + x^7 + x^{11} - x^{13} - 2x^{15} - x^{19} + x^{23}) \\ &+ a^8(2 + 3x^2 + 3x^4 + 6x^6 + 3x^{10} - 2x^{12} - 2x^{14} - x^{16} - 2x^{18}) \\ &+ a^9(3x + 5x^3 + 7x^5 + 2x^7 + 4x^9 - x^{11} - 2x^{13} - 2x^{15} - 3x^{17} - x^{19}) \\ &+ a^{10}(5x^2 + 4x^4 + 6x^6 + 6x^8 - 3x^{10} - 3x^{12} + x^{14} - 4x^{16} - x^{18} - x^{22}) \\ &+ a^{11}(5x + 8x^3 + 11x^5 - 4x^7 - 2x^{11} + x^{13} - 3x^{15} - x^{17}) \\ &+ a^{12}(4 + 9x^2 + 9x^4 + 12x^6 + 2x^{10} - 7x^{12} - 5x^{14} - 4x^{16} - x^{20} + x^{22}) \\ &+ a^{13}(9x + 8x^3 + 13x^5 + 5x^7 - x^9 \\ &\quad - 3x^{11} - 13x^{13} - 9x^{15} - 3x^{17} - x^{19} + x^{21}) \\ &+ a^{14}(4 + 9x^2 + 12x^4 + 15x^6 - 2x^8 - 3x^{10} \\ &\quad - 10x^{12} - 11x^{14} - 8x^{16} - 3x^{18} + 3x^{22}) \\ &+ a^{15}(9x + 12x^3 + 16x^5 + 6x^7 + 6x^9 \\ &\quad - 7x^{11} - 11x^{13} - 9x^{15} - 4x^{17} - x^{19} + 2x^{21} + 2x^{23}) \\ &+ a^{16}(5 + 14x^2 + 15x^4 + 12x^6 + x^8 - x^{10} \\ &\quad - 13x^{12} - 4x^{14} - 10x^{16} - x^{18} + 3x^{20} + 2x^{22}) \\ &+ a^{17}(12x + 14x^3 + 17x^5 - 5x^7 - 3x^9 - 17x^{11} \\ &\quad - 16x^{13} - 11x^{15} - 5x^{17} + 2x^{19} + 3x^{21}) \\ &+ a^{18}(9 + 14x^2 + 14x^4 + 14x^6 - 4x^8 - 13x^{10} \\ &\quad - 21x^{12} - 18x^{14} - 18x^{16} - x^{18} + 2x^{20} + 5x^{22}) \\ &+ a^{19}(15x + 16x^3 + 18x^5 + 27x^7 - 8x^9 \\ &\quad - 19x^{11} - 20x^{13} - 20x^{15} - 6x^{17} + 2x^{21} + 4x^{23}) \end{aligned}\]
\NFolio{S3}{142}\[\begin{aligned} &+ a^{20}(6 + 14x^2 + 18x^4 + 12x^6 - 8x^8 - 14x^{10} \\ &\quad + 2x^{12} - 18x^{14} - 13x^{16} + 2x^{18} + 5x^{20} + 6x^{22}) \\ &+ a^{21}(14x + 17x^3 + 19x^5 - x^7 - 8x^9 - 25x^{11} \\ &\quad - 23x^{13} - 14x^{15} - 2x^{17} + 4x^{19} + 8x^{21} + 4x^{23}) \\ &+ a^{22}(9 + 17x^2 + 15x^4 + 11x^6 - 8x^8 - 18x^{10} \\ &\quad - 31x^{12} - 17x^{14} - 13x^{16} + 6x^{18} + 9x^{20} + 9x^{22}) \\ &+ a^{23}(17x + 17x^3 - 20x^5 - 43x^7 - 18x^9 - 32x^{11} \\ &\quad - 26x^{13} - 22x^{15} - 4x^{17} + 9x^{19} + 9x^{21} + 5x^{23}) \\ &+ a^{24}(8 + 17x^2 + 14x^4 + 9x^6 - 19x^8 - 66x^{10} \\ &\quad - 37x^{12} - 24x^{14} - 17x^{16} + 8x^{18} + 9x^{20} + 12x^{22}) \\ &+ a^{25}(15x + 15x^3 + 17x^5 - 7x^7 - 27x^9 - 30x^{11} \\ &\quad - 32x^{13} - 23x^{15} + 3x^{17} + 9x^{19} + 12x^{21} + 9x^{23}) \\ &+ a^{26}(9 + 13x^2 + 14x^4 + 6x^6 - 20x^8 - 23x^{10} \\ &\quad - 35x^{12} - 19x^{14} - 10x^{16} + 10x^{18} + 14x^{20} + 14x^{22}) \\ &+ a^{27}(14x + 15x^3 + 13x^5 - 15x^7 - 18x^9 - 37x^{11} \\ &\quad - 31x^{13} - 17x^{15} + 3x^{17} + 14x^{19} + 14x^{21} + 6x^{23}). \end{aligned}\]

To carry out the tamisage, we note that by M. C. Jordan's formulas we can disregard any power of \(x\) whose exponent exceeds 15. We then get the following table of the positive terms of \(P\) and \(Q\) that we need:
\[\begin{aligned} &+ x^0(1 + 2a^8 + 4a^{12} + 4a^{14} + 5a^{16} + 9a^{18} + 6a^{20} + 9a^{22} \\ &\quad + 8a^{24} + 9a^{26} + 6a^{28} + 9a^{30} + 5a^{32} + 4a^{34} + 4a^{36} + 2a^{40} + a^{48}) \\ &+ x(a^5 + 3a^9 + 5a^{11} + 9a^{15} + 12a^{17} + 15a^{19} + 14a^{21} + 17a^{23} + 15a^{25} \\ &\quad + 14a^{27} + 14a^{29} + 12a^{31} + 9a^{33} + 6a^{35} + 5a^{37} + 2a^{39} + 3a^{41} + a^{43}) \\ &+ x^2(a^6 + 5a^8 + 5a^{10} + 4a^{12} + 9a^{14} + 14a^{16} \\ &\quad + 14a^{18} + 14a^{20} + 17a^{22} + 17a^{24} + 13a^{26} + 14a^{28} \\ &\quad + 12a^{30} + 9a^{32} + 8a^{34} + 2a^{36} + 3a^{38} + 2a^{40} + a^{42}) \\ &+ x^3(a^3 + 2a^5 + a^7 + 5a^9 + 8a^{11} + 8a^{13} + 12a^{15} \\ &\quad + 14a^{17} + 16a^{19} + 17a^{21} + 17a^{23} + 15a^{25} \\ &\quad + 15a^{27} + 14a^{29} + 9a^{31} + 9a^{33} + 5a^{35} + 2a^{37} + 3a^{39}) \\ &+ x^4(2a^4 + 2a^6 + 3a^8 + 4a^{10} + 9a^{12} + 12a^{14} + 15a^{16} + 14a^{18} + 14a^{20} \\ &\quad + 15a^{22} + 14a^{24} + 14a^{26} + 14a^{28} + 9a^{30} + 9a^{32} + 4a^{34} + 2a^{36}) \\ &+ x^5(a^3 + 2a^5 + 5a^7 + 7a^9 + 11a^{11} + 13a^{13} + 16a^{15} + 17a^{17} \\ &\quad + 18a^{19} + 19a^{21} + 17a^{25} + 13a^{27} + 10a^{29} + 8a^{31} + 6a^{33} + 2a^{35}) \\ &+ x^6(a^4 + 3a^6 + 6a^8 + 6a^{10} + 12a^{12} + 15a^{14} + 12a^{16} \\ &\quad + 14a^{18} + 12a^{20} + 11a^{22} + 9a^{24} + 6a^{26} + 3a^{28} + 3a^{30}) \\ &+ x^7(a^3 + 2a^5 + a^7 + 2a^9 + 5a^{13} + 6a^{15} + 27a^{19}) \end{aligned}\]
\NFolio{S3}{143}\[\begin{aligned} &+ x^8(2a^4 + 2a^6 + 6a^{10} + a^{16} + a^{52}) \\ &+ x^9(a^3 + 2a^5 + 4a^9 + 6a^{15} + a^{45} + a^{51}) \\ &+ x^{10}(a^4 + 3a^8 + 2a^{12} + a^{44}) \\ &+ x^{11}(a^3 + a^7 + 2a^{35} + 2a^{49}) \\ &+ x^{12}(2a^6 + 2a^{20} + a^{48} + a^{52}) \\ &+ x^{13}(a^{11} + 2a^{43} + 3a^{47} + a^{51}) \\ &+ x^{14}(a^4 + a^{10} + 6a^{40} + 4a^{46} + 2a^{50} + a^{52}) \\ &+ x^{15}(a^3 + a^{39} + 6a^{45} + 2a^{49} + 2a^{51}). \end{aligned}\]

When the tamisage has been carried out (which we can easily do by inspection alone), the only terms and numerical coefficients that come through safe and sound after all the subtractions are the following:
\[\begin{aligned} &1, 2a^8, 4a^{12}, 4a^{14}, 5a^{16}, 9a^{18}, a^{22}, \\ &a^5x, 3a^9x, 5a^{11}x, 9a^{15}x, 2a^{17}x, a^{19}x, \\ &a^6x^2, 5a^8x^2, 5a^{10}x^2, 4a^{12}x^2, 4a^{14}x^2, \\ &a^3x^3, 2a^5x^3, a^7x^3, 5a^9x^3, 5a^{11}x^3, \\ &2a^4x^4, 2a^6x^4, 3a^8x^4, 4a^{10}x^4, \\ &a^3x^5, 2a^5x^5, 5a^7x^5, 2a^9x^5, \\ &a^4x^6, 2a^6x^6, 3a^8x^6, \\ &a^3x^7, 2a^5x^7, \\ &2a^4x^8, a^6x^8, \\ &a^3x^9, 2a^5x^9, \\ &a^4x^{10}, \\ &a^3x^{11}, a^7x^{11}, \\ &a^4x^{14}, \\ &a^3x^{15}. \end{aligned}\]

Adding to these terms those supplied by the denominator, that is,
\[a^4, a^8, 2a^{12}, a^{20}, a^2x^2, a^2x^6, a^2x^{10}, ax^7,\]
gives us the complete table of irreducible invariants and covariants of the quantic of the seventh order, with the convention that \(Ka^jx^{\epsilon}\) means \(K\) covariants of degree \(j\) and order \(\epsilon\). Thus \(2a^8\), \(a^8\) mean three invariants of degree 8, and \(4a^{12}\), \(2a^{12}\) mean six invariants of degree 12. The covariant denoted above by \(a^3x^{15}\) shows that the inferior limit for the order of the covariants of an unlimited system of quantics, each of order less than \(n\), is actually reached when \(n = 7\), even when the unlimited system is reduced to a single quantic. This also happens for \(n = 8\) and for all lower orders except \(n = 3\); in that case, to be sure, the limit 4 is reached, but the system must contain at least two quantics. The appearance of invariants of degrees 14, 18, and 22 (numbers necessarily even) also deserves attention. We conclude from this (and even a single one of these covariants would suffice to establish the same conclusion) that \(1 - a^7\) will appear as a factor in the invariantive part of the denominator of the generating fraction for any quantic of even order greater than 10.

\UnitStart{23}{PAPER 23}{23. On the Binary Form of the Seventh Order}
\NFolio{S3}{144}\PaperTitle{On the Binary Form of the Seventh Order}
\SourceLine{\emph{Comptes Rendus}, \textsc{lxxxvii}. (1878), pp. 899--903.}
There is an error in the table for the reduced fraction on which I based my calculation of the irreducible covariants of the binary form of the seventh order. The term multiplying \(a^7\), instead of
\[4x + 4x^5 - x^7 - x^9 + x^{11} - x^{13},\]
should be written \(4x + x^3 + 3x^5 - x^9 + x^{11}\), and consequently the complementary term multiplying \(a^{29}\), instead of
\[4x^{13} + 4x^9 - x^7 - x^5 + x^3 - x,\]
should be written \(4x^{13} + x^{11} + 3x^9 - x^5 + x^3\). But there is more. Not to mention errors of multiplication, the calculation has to be changed because of a circumstance that has arisen here for the first time in the application of my method: the existence of an irreducible invariant of degree 20 was presumed, whereas there is every reason to believe that there is no invariant of degree 20, or even of any multiple of 10, belonging to the form of the seventh order.

Here is how to proceed in view of this circumstance. The reduced fraction has denominator
\[(1 - a^4)(1 - a^6)(1 - a^8)(1 - a^{10})(1 - a^{12})(1 - ax)(1 - ax^3)(1 - ax^5)(1 - ax^7).\]
I multiply the numerator and denominator by
\[(1 + a^6)(1 + ax)(1 + ax^3)(1 + ax^5).\]
This gives me a table, one half of which follows: \NFolio{S3}{145}\Wide{\small}{2pt}{\[
\]}

To complete it, we need only remember that for each term \(ka^{\alpha}x^{\lambda}\) in the half shown, we must supply a term \(ka^{\beta}x^{\mu}\) in the omitted half, where \(\alpha + \beta = 45\), \(\lambda + \mu = 23\). Thus all the columns of figures in the half shown will be repeated in the omitted half with both the vertical and horizontal directions reversed. I suppose this numerator multiplied by
\[1 + a^{10} + a^{20} + \ldots\]
continued to infinity, and the factor \(1 - a^{10}\) struck out of the denominator, which then contains only the factors
\[1 - a^4,\quad 1 - a^{12},\quad 1 - a^8,\quad 1 - a^{12},\quad 1 - a^2x^2,\quad 1 - a^2x^6,\quad 1 - a^2x^{10},\quad 1 - ax^7,\]
each of which, by its indices, represents the degree and order of an irreducible covariant. That is, instead of multiplying the numerator and denominator by \(1 + a^{10}\), I divide both by \(1 - a^{10}\).

\NFolio{S3}{146}I then apply tamisage in turn to the series multiplying the successive powers of \(x\) in the numerator. This is very easy to do, despite the infinite number of terms in these series, because the same figures keep recurring. Combining what remains after this tamisage with the invariants and covariants represented by the factors of the denominator, I get the following table, in which you will notice that no invariant of degree 20 appears:

\Center{\emph{Table of the} 124 \emph{irreducible covariants of the binary form of the seventh order.}}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{rcccccccccccccc} \text{Degree in the coefficients} & & & & & & \text{Order in the variables} & & & & & & & & \\ & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 14 & 15 \\ 1 & & & & & & & & 1 & & & & & & \\ 2 & & & 1 & & & & 1 & & & & 1 & & & \\ 3 & & & & 1 & & 1 & & 1 & & 1 & & 1 & & 1 \\ 4 & 1 & & & & 2 & & 1 & & 2 & & 1 & & 1 & \\ 5 & & 1 & & 2 & & 2 & & 2 & & 2 & & & & \\ 6 & & & 3 & & 2 & & 2 & & 2 & & & & & \\ 7 & & 3 & & 2 & & 4 & & 2 & & & & & & \\ 8 & 3 & & 3 & & 3 & & 3 & & & & & & & \\ 9 & & 3 & & 5 & & 2 & & & & & & & & \\ 10 & & & 4 & & 3 & & & & & & & & & \\ 11 & & 5 & & 3 & & & & & & & & & & \\ 12 & 6 & & 6 & & & & & & & & & & & \\ 13 & & 7 & & & & & & & & & & & & \\ 14 & 4 & & & & & & & & & & & & & \\ 15 & & 3 & & & & & & & & & & & & \\ 16 & 2 & & & & & & & & & & & & & \\ 17 & & 2 & & & & & & & & & & & & \\ 18 & 9 & & & & & & & & & & & & & \\ 22 & 1 & & & & & & & & & & & & & \end{array}\]\par\endgroup

What is absolutely proved is that the 124 irreducible covariants indicated in this table exist. What is subject to the metaphysical doubt I have often spoken of is the possibility that there may be other irreducibles not in the table. If there are, this will contradict the \emph{postulatum} that we must never assume more syzygetic relations among the irreducibles than are necessary to satisfy the known values for the total number of linearly independent covariants at each degree and order, or, what comes to the same thing, that irreducible covariants and indecomposable syzygies cannot coexist at the same order and degree. By enumerating the invariants of all degrees up to 20, we can easily see that, according to this principle, we had no right to assume beforehand that an irreducible invariant of degree 20 exists. This is the first time, in all the many cases I have discussed, that this difficulty \NFolio{S3}{147}has arisen, namely the impossibility of finding a canonical fraction with a finite numerator equivalent to the reduced fraction. But the results I get are no less certain on account of this difficulty, which I have found a sure and convenient way to overcome. The details of the calculation will be given in a forthcoming part of the \emph{American Journal of Mathematics.}

I shall close with an observation that seems to me very significant: it follows from the calculation that tamisage has exactly the same effect as if we had multiplied the numerator of the reduced form by \(1 + a^{10}\) instead of dividing it by \(1 - a^{10}\). So we could have proceeded just as though the irreducible invariant of degree 20 existed; only, in the end, we would have left that invariant out of the table of irreducible forms.

As for the tamisage I applied to the singly infinite series, it is well to remember that using the generating fraction (for a binary quantic) in canonical form is only a shortcut, and an artificial one, so to speak. It gives the same result as we could get, but with much greater difficulty, by applying tamisage directly to the doubly infinite series of numbers we get by expanding the fraction in powers of \(a\) and \(x\), whose coefficients give the number of linearly independent covariants for each degree and each order, from zero to infinity. This observation also shows that the distinction between primary and secondary irreducibles is not due to any essential difference in their nature, but only to the method used to find them. If we vary the method, the irreducibles can change their name from \emph{primaries} to \emph{secondaries}, and \emph{vice versâ.}

\UnitStart{24}{PAPER 24}{24. On an Application of the New Atomic Theory to the Graphical Representation of the Invariants and Covariants of Binary Quantics,—with Three Appendices}
\NFolio{S3}{148}\PaperTitle{On an Application of the New Atomic Theory to the Graphical Representation of the Invariants and Covariants of Binary Quantics,---with Three Appendices}
\SourceLine{\emph{American Journal of Mathematics} \textsc{i}. (1878), pp. 64--125.}
\Center{}
\textsc{By} the \emph{new} Atomic Theory I mean that sublime invention of Kekulé which stands to the \emph{old} in a somewhat similar relation as the Astronomy of Kepler to Ptolemy's, or the System of Nature of Darwin to that of Linnæus;---like the latter it lies outside of the immediate sphere of energetics, basing its laws on pure relations of form, and like the former as perfected by Newton, these laws admit of exact arithmetical definitions.

Casting about, as I lay awake in bed one night, to discover some means of conveying an intelligible conception of the objects of modern algebra to a mixed society, mainly composed of physicists, chemists and biologists, interspersed only with a few mathematicians, to which I stood engaged to give some account of my recent researches in this subject of my predilection, and impressed as I had long been with a feeling of affinity if not identity of object between the inquiry into compound radicals and the search for “Grundformen” or irreducible invariants, I was agreeably surprised to find, of a sudden, distinctly pictured on my mental retina a chemico-graphical image serving to embody and illustrate the relations of these derived algebraical forms to their primitives and to each other which would perfectly accomplish the object I had in view, as I will now proceed to explain.

To those unacquainted with the laws of atomicity I recommend Dr Frankland's \emph{Lecture Notes for Chemical Students}, vols. 1 and 2, London (Van Voorst), a perfect storehouse of information on the subject arranged in the most handy order and put together and explained with true scientific accuracy and precision. On the algebraical side of the subject my readers may consult Salmon's \emph{Lessons on Higher Algebra}, Clebsch's \emph{Binären Formen} \NFolio{S3}{149}or Faà de Bruno's treatise more elementary than the former, \emph{Sur les formes binaires} (Turin, 1876). I propose also to run a course of articles on the Invariantive Theory, beginning from the beginning, through the pages of this Journal, from my own particular point of view, which will be found, I hope, considerably to simplify the subject.

Any binary quantic may be denoted by a single letter with a number attached corresponding to its degree, and may therefore be adumbrated by a chemical symbol with corresponding \emph{valence.} Thus hydrogen, chlorine, bromine, or potassium will serve to denote so many distinct binary linear forms; oxygen, zinc, magnesium, \&c., binary quadrics; boron, gold, thallium, cubics; carbon, lead, silicon, tin, quartics; nitrogen, phosphorus, arsenic, antimony, \&c., quintics; sulphur, iron, cobalt, nickel, \&c., sextics. The sixth appears to be the highest degree of valency at present recognizable in natural substances.

The factors of any algebraical form may be regarded as in some sense the analogues of the rays of atomicity in the equivalent chemical atom---these rays being what Dr Frankland, according to his nomenclature, would have to designate as free bonds; such rays between two consecutive atoms in a molecule are conceived as blending in some manner so as to represent some unknown kind of special relation existing between them; they may then with propriety be called bonds or lines of connexion.

An invariant of a form or system of algebraical forms must thus represent a saturated system of atoms in which the rays of all the atoms are connected into bonds. Thus, for example, \(\text{O}_2\) (oxygen combined with itself) will represent a quadratic invariant of a quadric. Its graph is seen in Fig. 1 (\emph{a}). Potash, a combination of potassium, oxygen and hydrogen, having for its graph that of Fig. 2, will represent the invariant to a system of one quadratic and two linear forms which is linear in each set of coefficients. This is in fact the \emph{Connective} between the given quadratic and another obtained by taking the product of the two linear forms. Phosphorus and arsenic are quinquivalent, but form “tetratomic molecules.” An isolated element of phosphorus may possibly, therefore, be represented by the graph of Fig. 3, which will correspond, if the figure is indecomposable (which requires examination to determine), to the quart-invariant of a quintic, and the same for arsenic. So too the graph to nitric anhydride (Fig. 4) may possibly serve to express the resultant of a binary quadric and quintic, or this blended with any other invariant of the system included under the same type \([10 : 5, 2; 2, 5]\)\Fn{10 is the weight; 5, 2 the degree and order in the coefficients of the quintic; 2, 5 the degree and order in the coefficients of the quadric. See p. \EdPage{\Pp{S3-151}{151}}.}. And in general, the Jacobian to any two quantics will be completely expressed by their two corresponding atoms connected by a pair of bonds. Nitric acid has for its graph that of Fig. 5. This will \NFolio{S3}{150}correspond to an invariant of a quintic, quadric and linear form of the first order in the coefficients of each extreme and of the third order in those of the middle form. Such an invariant as is well known (by virtue of a general principle about to be stated), is, in substance, the same thing as a lineo-cubic linear covariant of a quintic and quadric. The general arithmetical rule (also hereafter to be set forth) for determining the number of asyzygetic derivatives of a given type, enables us to see that such a covariant exists and is monadelphic. It may readily be obtained by making the given quintic (after substituting \(\frac{d}{dy}\) and \(-\frac{d}{dx}\) for \(x\) and \(y\) respectively) operate on the cube of the given quadratic.

The general principle above referred to, which is extremely easily proved from the partial differential equation (but which I believe I was the first to enunciate), is that every covariant of one quantic or several simultaneous quantics may be transformed into an invariant of the same quantic or set of quantics enlarged by the addition thereto of one additional linear form; the degree in the variables becoming replaced by the order in the new set of coefficients, and the orders in the original sets of coefficients remaining unchanged.

Thus, covariants might altogether be dispensed with and invariants alone made the object of study. But algebraists have found and will continue to find it more convenient to dispense with the additional linear form and to retain in use covariants as well as invariants. With me, covariants are to be regarded as simple emanations, so to say, from differentiants which are functions of the coefficients alone, and of which invariants are merely a particular species satisfying a certain condition of maximum; this is why the properties of invariants can with difficulty be made out so long as they are studied alone; it was only by contemplating the whole group of differentiants simultaneously, that I was enabled, after a suspense of more than a quarter of a century, to set on an irrefragable basis Professor Cayley's fundamental arithmetical theorem for calculating the number of asyzygetic invariants and covariants to a given quantic, and also the more general theorem which I have shown applies to a system of quantics\Fn{The demonstration is given in a paper inserted in the \emph{Philosophical Magazine} for March of this year.}.

I will here give this rule, as it may be useful to us in the sequel. First, for a single quantic.---Let \(i\) be its degree, \(j\) the order of any covariant, \(w\) its weight (that is, the weight of its root-differentiant). Then we may call its type \([w : i, j]\). Now let us, in general, employ \((m : i, j)\) to signify \emph{the number of ways} in which \(m\) can be made up with \(j\) parts of which each is either 0, 1, 2, 3, \&c. up to \(i\), and let us use the symbol \(\Delta (m : i, j)\) to denote \((m : i, j) - \{(m - 1) : i, j\}\); then \(\Delta (w : i, j)\) is the number of arbitrary \NFolio{S3}{151}numerical parameters in the most general covariant or invariant answering to the type \([w : i, j]\). It is a known theorem in partitions of numbers that \((m : i, j) = (m : j, i)\), from which it follows that the number of arbitrary parameters remains unaltered when the degree of the primitive and the order of the derivative are interchanged. It is sometimes more convenient to use the degree of the derivative in lieu of the weight to express its type; let then \(\epsilon\) be the degree, so that \(\epsilon = ij - 2w\); then I shall employ, when desirable, \([i, j : \epsilon]\) to signify the same thing as \([w : i, j]\). If there be several quantics, the type may be expressed in like manner by \([w : i, j; i', j'; \text{\&c.}]\), or by \([i, j; i', j'; \text{\&c.} : \epsilon]\). The rule for finding the number of independent parameters, or\Sic{131} the most general covariant or invariant corresponding to either of these types, then becomes as follows. Let \((m : i, j; i', j'; \text{\&c.})\) denote the number of ways in which \(m\) can be made up of \(j\) elements each comprised between 0 and \(i\), combined with \(j'\) elements each comprised between 0 and \(i'\), and so on, and let \(\Delta (m : i, j; i', j'; \text{\&c.})\) denote \((m : i,\penalty300  j; i',\penalty300  j'; \text{\&c.}) - (m - 1 : i,\penalty300  j; i',\penalty300  j'; \text{\&c.})\). The number of parameters in question is \(\Delta (w : i, j; i', j'; \text{\&c.})\) and I may observe that the value of \(\Delta\) remains unaltered when \emph{any one \(i\)} is interchanged with the corresponding \(j\), and consequently when any number of \(i\)'s are interchanged, each respectively with its corresponding \(j\). This theorem of reciprocity for a single quantic is due to M. Hermite. The above statement, applicable to a quantic system, constitutes a notable and important generalization of it. In Note D to Appendix 2, it will be shown that this theorem still further generalized by employing the method of Emanation (virtually the same thing as Regnault's law of substitution) admits of the following simple chemico-algebraical statement. \emph{In an algebraical compound (in an algebraical sense) \(m\) \(n\)-valent atoms may be replaced by \(n\) \(m\)-valent ones.} But it should be observed that this replacement involves an entire reconstruction of the representative graph and conveys the notion of respondence or contraposition rather than similarity of type. (See Appendix 2.)

It may be well here (as it will be useful in the sequel) to say a few words more on these differentiants in their relation to covariants. Every covariant may be regarded as arising from either of two differentiants, as from a root. One, the coefficient of the highest power of \(x\), is called a differentiant in \(x\); the other, the coefficient of the highest power of \(y\), a differentiant in \(y\). It is not, for ordinary purposes such as present themselves in this study, requisite to consider more than one of these at a time, and for greater brevity it will be understood that, unless I give notice to the contrary, a \emph{differentiant} will always be understood to mean one in \(x\). I shall also suppose, when dealing with a single binary quantic, that the successive coefficients beginning with the highest power of \(x\), are \(a\), \(b\), \(c\), \(\ldots\) \(h\), \(k\), \(l\) multiplied successively by the binomial coefficients proper to the degree of the form. \NFolio{S3}{152}A differentiant, \(D\), may then be defined as a rational integer function of the coefficients of equal weight in all its terms in respect to either variable subject to satisfy the equation
\[\left(a\frac{d}{db} + 2b\frac{d}{dc} + 3c\frac{d}{dd} + \ldots\right)D = 0.\]
An invariant again may be regarded as a rational integer isobaric function of the coefficients which is a differentiant both in regard to \(x\) and \(y\), but it may be best defined as a differentiant (meaning in one of the variables as \(x\)) to a given form or form-system whose weight (in respect of the selected variable) is the greatest possible that its order in the coefficients admits of. [The doubleness of the character and the symmetry, direct or skew, of a differentiant satisfying this condition of maximum then become matter of deduction from the definition.] To each covariant corresponds but one differentiant (in a given variable), and \emph{vice versa}, to each differentiant will correspond only one covariant. In fact, \(D\) being the differentiant in \(x\), the covariant taking its rise in \(D\) is
\[Dx^{\epsilon} + \Omega . Dx^{\epsilon-1}y + \frac{1}{1.2}(\Omega .)^2 Dx^{\epsilon-2}y^2 + \ldots,\]
where \(\Omega .\) represents the operator,
\[\left(l\frac{d}{dk} + 2k\frac{d}{dh} + 3h\frac{d}{dg} + \ldots\right)\]
if \(D\) belongs to a simple quantic, and
\[\Sigma\left(l\frac{d}{dk} + 2k\frac{d}{dh} + \ldots\right)\]
if it belongs to a quantic system, and where \(\epsilon\) is \(ij - 2w\) for a single quantic, and \(\Sigma ij - 2w\) for a quantic system, \(i\) representing the degree of any one form in the variables, \(j\) the order of the differentiant in the corresponding set of coefficients, and \(w\) the weight of the differentiant. As \(\epsilon\) can never become negative, we see that the maximum value of \(w\), when each \(i\) and its corresponding \(j\) is given, will be \(\frac{1}{2}ij\) for one form, and \(\frac{1}{2}\Sigma ij\) for a form system. By the weight of any covariant I shall understand the weight of the differentiant in which it may be regarded as originating. Precisely as algebraists find their advantage in using covariants when invariants alone might be made to suffice, chemists find theirs in the use of organic or inorganic compound radicals, as unsaturated forms capable of becoming saturated by the addition of the right number of monad elements to the unsatisfied atoms, that is, those through which a sufficient number of \emph{bonds} do not pass to exhaust their valency. Thus, for example, Hydroxyl \(\text{H} - \text{O} -\) is the linear covariant of the quadratic form oxygen, and the linear form hydrogen; this, combined with the linear form potassium, expresses the invariant potash denoted by \(\text{H} - \text{O} - \text{K}\).

\NFolio{S3}{153}As the free valence of a single atom corresponds to the degree of a single quantic, so the free valence of a molecule formed by an aggregate of atoms will express the degree of the corresponding covariant. Let us understand by the \emph{toti-valence} of a molecule the sum of the absolute valences of the separate atoms of which it is composed. This toti-valence will obviously correspond to the sum, \(\Sigma ij\), above mentioned. Since every bond or connecting line in the graph passes through two atoms, this toti-valence must be equal to the free valence of the molecules increased by twice the number of bonds; but \(\Sigma ij\) is the toti-valence, and \(\epsilon\) (the degree of the covariant) is the number of unsatisfied bonds, and we have already stated in effect that \(\epsilon\) increased by twice the weight of the root differentiant (which for brevity we call the weight of the covariant) is equal to \(\Sigma ij\); hence the weight of a covariant (meaning that of its root differentiant), represented by any chemicograph, is the number of bonds or connecting lines between the atoms.

Let us consider an invariant or a covariant belonging to a type containing only one numerical parameter, which I shall call a monadelphic form\Fn{The type itself may also be termed a monadelphic type: so I shall speak when necessary of diadelphic, triadelphic, \&c. types and designate any forms contained under such types as diadelphic, triadelphic, \&c. forms. A family comprising many brothers, or any member of such a family, may each without doing violence to the laws or usage of language be termed \emph{polyadelphic.}}. Then this is either decomposable into factors or not; in the former case it may be termed composite, in the latter case prime. When prime its graph will also be prime, when composite its graph will be composite in a sense which will be made more clear by one or two examples. Let us take as a first example a graph composed of four triadic atoms of the same name, as in Fig. 6, where each atom, for instance, represents boron and in ordinary chemical symbolism would be denoted by the same letter \(B\), but where for facility of reference I use four different letters to mark the positions of the several atoms. This corresponds to a covariant of a cubic for which the complete type, if we use the weight or number of bonds, is \([4 : 3, 4]\), or, if we use the free valency, is \([3, 4 : 4]\). Now for a cubic the fundamental types, expressed in terms of the order and degree alone, omitting the constant number 3, which refers to the given degree, are
\[\begin{gathered} 1.3 \\ 4.0 \\ 2.2 \\ 3.3. \end{gathered}\]
Consequently, there is but one covariant corresponding to the given graph, and that is the product of the primitive by the covariant whose order and degree are each 3, the well-known skew covariant of \((a,\penalty300  b,\penalty300  c,\penalty300  d\Qbr x,\penalty300  y)^3\) whose root or base is the differentiant \(ad^2\Sic{132} - 3abc + 2b^3\).

\NFolio{S3}{154}It must be well understood that the bonds are not rigid, but capable of being curved or bent into any desired form. In this case the mode of decomposition is self-evident; for the skew covariant is represented by the triangle of Fig. 7, and we have only to draw out the elastic bond \(AC\) into the position \(ADC\) and place the atom \(D\) anywhere upon it to obtain the given graph. On the contrary the skew covariant itself is indecomposable and its graph \(ABC\) is obviously so too. Now let us consider the graph of Fig. 8. If the atoms at the angles are all triadic, there is no free valency, and the figure represents the invariant to a cubic form corresponding to \(4.0\) in the above table. It will be found, on trial, impossible to decompose it. But now suppose the atoms to be tetradic, the graph will represent a covariant of the fourth order and of the fourth degree to a quartic, each atom having one degree of valency unsatisfied. The fundamental derivatives of a quartic, of which all others are algebraical combinations, are represented in the following table of order and degree
\[\begin{gathered} 1.4 \\ 2.0 \\ 3.0 \\ 2.4 \\ 3.3\Sic{133}. \end{gathered}\]
The complete covariant answering to the graph will therefore be \(\lambda U + \mu V\), where, \(\lambda\), \(\mu\) being arbitrary numbers, \(U\) is the product of the primitive \((1.4)\) by the cubinvariant \(3.0\), and \(V\) the product of the Hessian \(2.4\) by the quadrinvariant \(2.0\). Since, on making either \(\lambda = 0\) or \(\mu = 0\), the covariant breaks up and in two different ways into factors, we ought to expect that the graph should be capable of two corresponding modes of decomposition, and such we shall easily see is the case. For \(1^{\circ}\), the invariant \(3.0\) may be represented by the graph of Fig. 9. Now imagine the three points \(E\), \(F\), \(G\) to come together and blend at \(D\), and at \(D\) place a fourth atom. The given graph is thus recovered. Observe that this could not be done for the case of triads (corresponding to a cubic form) because, in the figure last referred to, the valence at each atom \(A\), \(B\), \(C\) is quadrivalent. Next, for the decomposition corresponding to the case of \(\lambda = 0\) where the covariant breaks up into \(2.0\) multiplied by \(2.4\), the decomposition will be more easily followed by considering the graph to be pulled out into the form seen in Fig. 10. We may conceive this as the superposition of two carbon graphs, one in which the carbon atoms are at \(A\) and \(B\) connected by the \emph{four} bonds \(AB\), \(ACB\), \(BDA\), \(ACDB\) denoting the quadrinvariant, and another in which the carbon atoms \(C\), \(D\) are connected by the \emph{two} bonds \(CAD\), \(CBD\), leaving two degrees of valence free at each atom and thus representing the quadro-quart-invariant or Hessian of the primitive.

\NFolio{S3}{155}I will now pass to the very interesting case which corresponds to one of the proposed graphs for benzole (or rather for the compound radical obtained by striking off its hydrogen atoms), a sextivalent hexad molecule of carbon---not the one proposed by Kekulé and which I believe still commands the general assent of chemists, but that suggested by Ladenburg\Fn{\emph{Berichte der deutschen chemischen Gesellschaft}, 1869, 141. I am indebted for this reference to my able colleague, Professor Ira Remsen.} and put by him under the form of a wedge or prism. As, however, the question is one purely of colligation or linkage in the abstract, it is sufficiently described as a hexagon in which the three pairs of opposite angles are joined, or, if we please, as two triangles in which each angle of one is connected with a corresponding angle of the other. In regard of the atomicity theory, all these modes of colligation are identical, and the supposition that there is any real difference between them, or that figures in space are distinguishable from figures in a plane (as I heard suggested might be the case by a high authority at a meeting of the British Association for the Advancement of Science, where I happened to be present), is a departure from the cautious philosophical views embodied in the theory as it came from the hands of its illustrious authors and continued to be maintained by their sober-minded successors and coadjutors, and affords an instructive instance of the tendency of the human mind to the worship, as if of self-subsistent realities, of the symbols of its own creation.

The order (or number of atoms) being 6 and the unexhausted valences (one at each atom) also 6, we must turn to our table of fundamental derivatives to the quartic and shall find that the combination \(6.6\) is not amongst them, but that it can be obtained, and in only one way, by composition of the combinations therein contained. It is, in fact, the product of the cubic invariant \(3.0\) by the skew covariant \(3.6\), which has the very same \emph{root} \(a^2d - 3abc + 2b^3\) as the skew covariant to the cubic and accordingly has the same graph, namely a simple triangle. (It may be well to remark here incidentally, that it follows as an immediate consequence from the conditioning partial differential equation, that a root-differentiant to any quantic or system of quantics of given degree or degrees remains such to every other system in which one or more of those degrees is augmented.) On the other hand the cubic invariant has for its graph a triangle in which each line is doubled or looped. I shall show that Ladenburg's graph for the radical to benzole may be obtained by the superposition of these two forms. Let \(ABC\gamma\beta\alpha\) represent a sextivalent tetradic hexad (Fig. 11); \(ABC\), with the three loops \(A\alpha\gamma C\), \(C\gamma\beta B\), \(B\beta\alpha A\), will represent a saturated triple atom of carbon, or the cubinvariant of a binary quartic. Again, \(\alpha\gamma\beta\) taken alone will represent a sextivalent compound atom, or the fundamental skew covariant of the quartic, and the superposition of the two figures obviously gives the graph as it stands.

Another form of the product of the same two graphs would be a triangle inscribed in another, as in Fig. 12. Here \(\alpha\beta\gamma\), as before, is the sextivalent \NFolio{S3}{156}molecule and \(ABC\) with the additional bonds \(A\beta C\), \(B\gamma A\), \(C\alpha B\), the saturated one.

A simple hexagon of triadic atoms (Fig. 13) being sextivalent will serve to represent a derivative from a cubic of the sixth order and sixth degree. Such a covariant, in its most general form, will contain two parameters and be represented by \(\lambda U^3 + \mu V^2\) where \(U\) is the Hessian \(2.2\) and \(V\) the skew cube covariant \(3.3\), and it is easy to see that this figure may be decomposed either into 3 bivalent, or 2 trivalent graphs. Thus \(AB\), \(CD\), \(EF\), with the additional bonds \(BCDEFA\), \(DEFABC\), \(FABCDE\), will represent the former; two atom groups such as \(A\), \(C\), \(E\) (with the bonds \(ABC\), \(AFEDC\), \(CDE\), \(CBAFE\), \(EFA\), \(EDCBA\)) and \(B\), \(D\), \(F\) (with the bonds \(BCD\), \(BAFED\), \(DEF\), \(DCBAF\), \(FAB\), \(FEDCB\)) the other. The first method of regarding the hexagon as a combination of three dyads may perhaps be admitted to throw some light on what Dr Frankland styles the two distinct molecular weights of sulphur. When two atoms of sulphur, regarded as bivalent, are combined by two loops, we have a representation of an isolated element of it as “a diatomic molecule.” When three of these letters, regarded now as submolecules, are combined, or multiplied together into the hexagon, we have a representation of the isolated element as “a hexatomic molecule.” More generally, let \(\mu\) be the number of solutions of the equation in positive integers \(2x + 3y = m\), then \(\mu\) arbitrary parameters will enter into the most general representation of a covariant to a cubic of the order \(m\) in the coefficients and the degree \(m\) in the variables. Its graph will be a simple polygon of \(m\) sides and this will be capable of being decomposed, in \(\mu\) essentially distinct ways, into elementary graphs consisting either, of binary groups or, ternary groups exclusively or, the two sorts of groups intermixed.

It may be easily shown (see Appendix 3) that every covariant of a binary form multiplied by a suitable power of its primitive, is capable of being represented by a rational integer function of covariants consisting, in addition to the primitive, of covariants exclusively of the second and third orders in the coefficients. I have already given an example of the mode in which a graph may be augmented by an additional atom corresponding to the multiplication of a covariant by the primitive.

The important proposition above referred to (given in Clebsch's \emph{Binären Formen}) amounts then to affirming that any homogeneous graph augmented by a suitable number of atoms of the same, may be decomposed, in one or more ways, into bilooped dyads and single-sided triangles. Such a proposition ought to admit of graphical proof. The theorem has considerable graphical importance because it enables us, in some cases at least, to discriminate the true from the spurious graphs, or as we might say, pseudographs, representing a given type. Thus, it serves to show that Fig. 14 and not Fig. 15 is the \NFolio{S3}{157}graph to the discriminant of a cubic; for, in accordance with Clebsch's theorem, this discriminant, namely
\[a^2d^2 + 4ac^3 + 4db^3 - 3b^2c^2 - 6abcd,\]
multiplied by \(a^2\) becomes equal to the square of \(a^2d - 3abc + 2b^3\), together with four times the cube of \(ac - b^2\), and consequently its graph, after combination with two additional points, should be decomposable, at will, into 3 double-looped lines, or into 2 single-lined triangles, which is the case with Fig. 14, inasmuch as its combination with two points gives rise to a simple hexagon, but not with Fig. 15.

If we call the apices of the two figures, 14, 15, \(a\), \(b\), \(c\), \(d\), the true graph (on substituting negative signs for bonds and prefixing a sign of summation) reads as
\[\Sigma (a - b)^2(c - d)^2(a - c)(b - d),\]
which is the cubinvariant of the quartic whose roots are \(a\), \(b\), \(c\), \(d\), so that a graph to an invariant of the type \([3, 4 : 0]\) gives the algebraical expression in terms of the roots of an invariant of the reciprocal type \([4, 3 : 0]\). On the other hand, the pseudograph treated in the same way reads as
\[\Sigma (a - b)(b - c)(c - d)(d - a)(a - c)(b - d),\]
the value of which is zero; a similar remark may probably be found to be true of reciprocal graphs of invariants in general. This is abundantly confirmed by subsequent investigation; see remarks at end of Appendix 1.

So again, if we take the graph of Fig. 42, which represents an invariant to the type \([3, 2; 1, 2 : 0]\), it reads off into
\[\Sigma (B_1 - B_2)^2(B_1 - H_1)(B_2 - H_2),\]
belonging to the reciprocal type \([2, 3; 2, 1 : 0]\), and the \(\Sigma\) is in fact the discriminant of one binary quadratic multiplied by the connective between it and another.

So if we take the graph represented in (\emph{a}), Fig. 45,
\[\Sigma (O_1 - O_2)(O_1 - H)(O_2 - K)\]
will represent an invariant to the type \([2,\penalty300  2; 1,\penalty300  1; 1,\penalty300  1 : 0]\). If, however, we were to substitute \(H_1\), \(H_2\) in lieu of \(H\) and \(K\), so as to form the hydroxyl graph of Fig. 45 (\emph{b}), it would not be true that \(\Sigma (O_1 - O_2)(O_1 - H_1)(O_2 - H_2)\) would represent an invariant to the type \([2, 2; 2, 1 : 0]\); on the contrary it would be zero. But hydroxyl is \emph{not an invariant}, for to the combination of a quadratic and a linear form there appertains no invariant of the second degree in the coefficients of each of them. This may be easily proved by the rule I have given at the commencement of this paper. I have gone through this calculation for the benefit of those new to the subject and to show how the arithmetical “rule of multiplicity” is to be applied. Had I been writing \NFolio{S3}{158}solely for algebraists it would have been unnecessary to prove so familiar a fact. We have here
\[i = 2,\quad j = 2,\quad i' = 1,\quad j' = 2,\quad w = \frac{ij + i'j'}{2} = 3.\]
To find \((w : i, j; i', j')\) we have to count the combinations
\[\begin{array}{c|c} 2.1 & 0.0 \\ 2.0 & 0.1 \\ 1.1 & 0.1 \\ 1.0 & 1.1; \end{array}\]
the number of these is 4. Again to find \((w - 1 : i, j; i';\Sic{134} j')\) we have to count the combinations
\[\begin{array}{c|c} 2.0 & 0.0 \\ 1.1 & 0.0 \\ 1.0 & 0.1 \\ 0.0 & 1.1, \end{array}\]
of which the number is also 4. Hence
\[\Delta (3 : 2, 2; 1, 2) = 4 - 4 = 0.\]
So that hydroxyl, being of the type \([3 : 2, 2; 1, 2]\), cannot be an invariant.

So far then the supposed law is safe; but I think I see other difficulties in the way of its application to heteronymous types, so that if it shall be capable of being made universally applicable, other parts of the graphical theory, as it has been laid down, will possibly require reconsideration. What I advance is to be regarded not as dogmatic but as tentative and open to correction.

It is obvious that not every chemico-graph, potential or even actual, corresponds to an invariantive derivative. Of this I have already given examples. Were the case otherwise we should have surprised the secret of nature, for, as we know how to obtain all possible fundamental forms to binary quantics, we should know \emph{à priori} all possible compound radicals. As a matter of fact the cases of algebraical invariance in nature seem to be rare and rather the exception than the rule. Thus while muriatic acid \((\text{H} - \text{Cl})\), is an invariant, self-saturating hydrogen \((\text{H} - \text{H})\), is a non-invariant, there being a linear invariant to two linear forms but not to a single one. In like manner ozone (Fig. 16) is also non-invariantive, there being no cubic invariant to a quadratic form. But there is an essential difference to be observed between the two cases. A graph consisting of a single or an odd number of bonds between two atoms of the same kind can \emph{never}, for any species of such atoms, be invariantive, because no covariant of the second order in the coefficients can have an \emph{odd} weight. If that were possible, then, by the theorem \NFolio{S3}{159}of reciprocity, a quadratic function could have an invariant or covariant of an odd weight, which is, of course, not true. Whereas a triangle of \(n\)-ads, although it does not picture an invariant when \(n = 2\), does do so when \(n = 3\) or any higher number. When an homonymous graph is given in weight (the number of bonds) and in order (the number of atoms) two of the elements of its type \((w : i, j)\) say \(w\), \(j\) are known and the third \(i\) is left indeterminate. For all values of \(i\) which make \(\Delta (w : i, j)\) greater than zero, there will be one or a plurality of such graphs according to the value of \(\Delta\). If no value of \(i\) makes \(\Delta\) greater than zero, there will be no such graph possible, but it is not necessary, to ascertain this, to make an indefinite number of trials, for it is obvious that for all values of \(i\) equal to or greater than \(w\), \(\Delta\) has the same value, namely \(\Delta (w : \infty, j)\), since the condition that a number \(w\) shall not be made up of numbers greater than \(i\), when \(i\) is equal to \(w\), becomes nugatory.

It will be instructive to consider the case of \(w = 5\), \(j = 3\), and consequently the free valence \(\epsilon = 3i - 10\); this implies that \(i\) must be at least equal to 4. But if we take \(i = 4\), \(\epsilon = 2\), as there is no covariant to a binary quartic whose order is 3 and degree 2, we may be sure that \(\Delta (5 : 4, 2\Sic{135}) = 0\). Hence we have only to consider the case of \(i = w = 5\), \(\epsilon = 5\). \(\Delta (5 : 5, 3)\) is the number of covariants of the fifth order and fifth degree to a cubic of which there is but \emph{one}, formed by the multiplication together of the Hessian and skew-covariant. If now we proceed to form the graph corresponding to the type \([5 : 5, 3]\), we have the choice of two figures, 17, 18. In the former figure there are three degrees of vacancy from saturation at \(A\) and one at each of the points \(B\), \(C\). In the latter, one at \(A\) and two at each of the points \(B\) and \(C\). The graph, we must recollect, is to correspond to a cubic covariant of the fifth degree to a fifthic which is unique and indecomposable. This enables us to fix upon the true representation. It cannot be the graph of Fig. 17, for that may be considered as generated by the combination of one isolated nitrogen atom with two atoms of nitrogen, \(B\), \(C\), connected by five bonds; two of these being subsequently welded together and bent out into the angle having \(A\) at its vertex. [The hypothetical nitrogen pair exists in chemistry but not as an algebraical invariant.] Hence the true figure can but be that given in Fig. 18, where the free valence is separated into the parcels 2, 1, 2, and not as in Fig. 17 into the parcels 1, 3, 1. And it should be observed that, for all higher values of \(i\) beyond 5, this will continue to be the one and only true graph to the corresponding covariant. It thus appears that every given homogeneous graph has an intrinsic character of capability or incapability of respondence to algebraical in- or co-variance, irrespective of the particular valence assigned to its atoms, and it is natural to suppose that there must be some immediate intrinsic criterion for determining this character, so as to dispense with the necessity of any algebraical considerations to establish it; but if such criterion exists, I have not yet been able to make \NFolio{S3}{160}out what it is\Fn{The law of reciprocity, however, exemplified above can obviously be made to supply the criterion in question.}. In common with this view we may consider the theory of reciprocity of algebraical derived forms. It has already been stated that to every \(m\)-ad of \(n\)-ad atoms having a given number of bonds corresponds an \(n\)-ad of \(m\)-ad atoms with the same number of bonds. As for example, to a quasi carbon-ad (so to say) of sulphur will correspond a quasi sulphur-ad of carbon, the number of bonds and consequently the amount of free atomicity remaining the same in the two molecules. This suggests the possibility of there being some mode of passing from a graph to its reciprocal (this reciprocity being seemingly of quite a different kind from that which connects correlated girders or frameworks in graphical statics). I offer the subjoined instance of such transformation tentatively and with a view to stimulate inquiry, rather than as possessing any assurance of the validity of the process employed.

Suppose the case of \(i = 4\), \(j = 2\), \(w = 4\); the one and only corresponding graph will be a system of 4 bonds connecting two atoms \(A\), \(B\). If now we take a pair of these bonds, stretch them out, weld them together and form a knot between them at \(C\), and in like manner convert the other pair of bonds into a pair knotted at \(D\), we shall have a graph consisting of a simple quadrilateral which will correspond to the case of \(i = 2\), \(j = 4\).

Again, suppose \(i = 6\), \(j = 4\), \(w = 12\). We may consider either of the graphs quasi in Figures 19, 20. In the first of these figures we may take four bonds connecting respectively \(AC\), \(CB\), \(AD\), \(DB\), stretch and weld them together and form a knot between them at a new point \(E\) which will then be attached by four bonds to the atom\Sic{136} \(ABCD\). I mean that we may stretch out \(AC\), \(CB\), to meet in \(E\) (Fig. 21) and have \(EC\) common, and in like manner stretch out \(AD\), \(DB\) to \(E\) and have \(ED\) common and then knot together the four bonds of the strings at \(E\). In like manner we may form another knot \(F\) with bonds through \(AB\), \(BC\), \(AD\), \(DC\), and shall thus obtain the reciprocal graph of Fig. 21, where now \(i = 4\), \(j = 6\), \(w = 12\). So again it will be found that we may distort Fig. 20 (if I can trust to my recollection of the result of previous work) in two different ways into a reciprocal graph.

At the risk of provoking the ire or ridicule of my chemical friends and the chemical public, I will venture to throw out a few remarks on the substructure, so to say, of the accepted theory of atomicity and to offer a suggestion as to a possible mode of getting rid of some imperfections under which it appears at present to labour. First there is the inconsistency of admitting the isolated existence of single atoms of mercury, cadmium and zinc, as monads with their bonds or tails absorbed or suppressed or else swinging loose and unsatisfied in direct opposition (as it seems to me) to the fundamental postulate of the theory. Next, one cannot get over a somewhat uncomfortable feeling at the representation of isolated oxygen in the state \NFolio{S3}{161}of ozone by a triangular graph, which, although conceivable, is supported by no analogous case unless that of baric peroxide, or any similar graph, be regarded as such. Thirdly, there is the vague and unsatisfactory (not to say unthinkable) explanation of the variability of the valence of a given atom by what Dr Frankland calls “the very simple and obvious assumption that one or more pairs of bonds belonging to the atom of an element can unite and having saturated each other become, as it were, latent.”

Now these stumbling-blocks to the acceptance of the theory may be removed by one simple, clear and unifying hypothesis, which will in no wise interfere with any actually existing chemical constructions. It is this: leaving undisturbed the univalent atoms, let every other n-valent atom be regarded as constituted of an n-ad of \emph{trivalent} atomicules arranged along the apices of a polygon of \(n\) sides. Thus, sextivalent, quinquivalent and quadrivalent atoms in their state of maximum valence will be represented by Figures 22, 23, 24, where the letters denote \emph{trivalent atomicules.} When the valence is reduced by two we need only conceive any one of the side loops doubled or a new loop as formed by the coalescence of a pair of free bonds or tails, and when in the Figures 22 and 23 the valence is reduced by 4, we may in like manner either suppose existing loops doubled, or fresh ones inserted, or both changes to go on simultaneously, by the coalescence of two pairs of tails. We have thus a conceivable and conformable-to-analogy method of accounting for the variability in question. So likewise, a trivalent atom with maximum state of valence will be represented by Fig. 25, and when univalent by Fig. 26. Again, an isolated zinc element will have for its graph Fig. 1 (\emph{b}), the two letters \(Z\) signifying the zinc atomicules, and so in like manner isolated cadmium and mercury may be represented. On the other hand \(O_2\), isolated oxygen in its ordinary state, will be represented by the graph of Fig. 27, whilst ozone will have for its representative graph the well known Kekuléan hexad (which, in its importance to chemistry, would seem to vie with Pascal's mystic hexagons to geometry) represented in Fig. 28, where as in Fig. 27, each letter \(O\) represents an atomicule of oxygen. So an isolated element of carbon would be represented by the graph of Fig. 29.

This hypothesis of atomicules, if unobjectionable on other grounds, would not be open to the charge of having any tendency to disturb or complicate the existing graphology; for we should still be at perfect liberty to substitute for the graphs (\emph{a}) of Figures 30, 31, 32 the abridged notation (\emph{b}), and should naturally do so when considering the relations of atoms to each other. The beautiful theory of atomicity has its home in the attractive but somewhat misty border land lying between fancy and reality and cannot, I think, suffer from any not absolutely irrational guess which may assist the chemical enquirer to rise to a higher level of contemplation of the possibilities of his subject. I have therefore ventured to make the above suggestion.

\NFolio{S3}{162}Chemical graphs, at all events, for the present are to be regarded as mere translations into geometrical forms of trains of priorities and sequences having their proper \emph{habitat} in the sphere of order and existing quite outside the world of space. Were it otherwise, we might indulge in some speculations as to the directions of the lines of emission or influence or radiation or whatever else the bonds might then be supposed to represent as dependent on the manner of the atoms entering into combination to form chemical substances. Such not being the case, what follows is to be considered as having relation to mere \emph{algebraical} atoms, or atomicules (quantics) and their bonds which may be regarded as represented by the linear factors of such quantics.

Let us consider a symmetrical trivalent atomicule whose three bonds or rays make angles of \(120^{\circ}\) with each other. Calling \(\tau\), \(\tau'\), \(\tau''\), the tangents of the angles which the axis of \(y\) makes with its rays, we have
\[\tau' = \frac{\tau + \surd(3)}{1 - \surd(3)\tau},\quad \tau'' = \frac{\tau - \surd(3)}{1 + \surd(3)\tau},\]
so that its equation will be easily found to be
\[(1 - 3\tau^2)x^3 + (9\tau - 3\tau^3)x^2y + (9\tau^2 - 3)xy^2 + (\tau^3 - 3\tau)y^3 = 0,\]
which may be identified with the standard form
\[ax^3 + 3bx^2y + 3cxy^2 + dy^3 = 0\]
by writing
\[a = 1 - 3\tau^2 = -c,\quad b = 3\tau - \tau^3 = -d.\]
Suppose the three atomicules to become condensed into a single atom after the manner of the graph of Fig. 25. The combination will be represented by the cubic covariant (see Tables des Invariants et Covariants, Table V, annexed to Faà de Bruno's \emph{Théorie des Formes Binaires})
\[\begin{aligned} &(a^2d - 3abc + 2b^3)x^3 + (3abd - bac^2 - 3b^2c\Sic{137})x^2y \\ &\quad + (3bc^3\Sic{138} + 6b^2d - 3acd)xy^2 + (3bcd - ad^2 + 2\Sic{139}c^3)y^3, \end{aligned}\]
which, for the present case, becomes
\[2(1 + \tau^2)^3[(3\tau - \tau^3)x^3 + (9\tau^2 - 3)x^2y + (3\tau^3 - 9\tau)xy^2 + (1 - 3\tau^2)y^3].\]
Hence the new ray-directions will have for their equation
\[-dx^3 + 3cx^2y - 3bxy^2 + ay^3 = 0,\]
or the pencil of the atom will be identical with that of each of the separate atomicules, but accompanied with a rotation (whatever that may mean) of the whole pencil of rays through a right angle in its own plane. Again, suppose that only two atomicules are brought into connexion as in (\emph{a}) of Fig. 30. The quadricovariant which expresses the atom (Faà de Bruno \emph{ante}) is
\[(ac - b^2)x^2 + (ad - bc)xy + (bd - c^2)\Sic{140}\]
which here becomes
\[-(1 + \tau^2)^3(x^2 + y^2).\] \NFolio{S3}{163}Hence the ray-directions will be given by the equation
\[y^2 + x^2 = 0,\quad y = \pm x\surd(-1),\]
which we may, if we please, according to the usual convention concerning the square root of minus unity, explain by supposing that the original rays are situated in planes perpendicular to the joining line \(XX\), and that these are \NFolio{S3}{164}replaced by two rays lying in opposite directions along the line \(XX\), where the atomicules are condensed into one atom. But it would be idle to pursue this speculation further.

\FigLine{\Fig{S3_163r1}{}}
\FigLine{\Fig{S3_163r2}{}}
\FigLine{\Fig{S3_163r3}{}}
\FigLine{\Fig{S3_163r4}{}}
\FigLine{\Fig{S3_163r5}{}}
\FigLine{\Fig{S3_163r6}{}}
\FigLine{\Fig{S3_163r7}{}}
\FigLine{\Fig{S3_163r8}{}}

The most remarkable point in the theory which I have endeavoured to unfold in the preceding pages is the relation between it and that of reciprocal types.

We have seen that the graph to an invariant of one type read off as it stands (each bond being construed as the sign \emph{minus}) with the sign \(\Sigma\) prefixed expresses an invariant of the reciprocal type.

This rule may be extended from homogeneous to heterogeneous graphs, provided only that the reciprocity be \emph{total}, by which I mean that every \(i\) and every \(j\) in the type \([i,\penalty300  j; i',\penalty300  j'; i'',\penalty300  j'' \ldots : 0]\) are interchanged. It may be observed, in passing, that in the case of types to which resultants belong, the type is identical in form with its total reciprocal. As, for example, boric anhydride (consisting of two of boron and three of oxygen) is of the type \([3, 2; 2, 3 : 0]\).

On referring to “System of Cubic and Quadratic,” Salmon's Lessons, third edition, p. 179, it will be seen that besides the resultant there is another invariant represented in Dr Salmon's notation by “\(\Delta (0, 2) \times I(2, 1)\)”; a linear combination of these two with arbitrary multipliers will express the most general form belonging to the type in question.

From the property of these types being their own complete reciprocals, it follows that a complete set of independent graphs of any such type will represent the constitution of a complete set of independent forms belonging to the type. Thus, in the case suggested by boric anhydride we have the two independent graphs of Figures 33, 34. Hence the complete representation of the invariants appertaining to the self-reciprocal diadelphic type \([3, 2; 2, 3 : 0]\) is \(\lambda U + \mu V\), where \(U\) is the resultant
\[(a - \alpha)(a - \beta)(a - \gamma)(b - \alpha)(b - \beta)(b - \gamma)\]
and \(V\) is
\[\Sigma (a - \gamma)(a - \beta)(b - \alpha)(b - \gamma)(b - a)(\beta - \alpha).\]
\(U\) is derived from the graph of Fig. 33 by replacing the several \(O\)'s by \(\alpha\), \(\beta\), \(\gamma\), and the \(B\)'s by \(a\), \(b\), and \(V\) in like manner from the graph of Fig. 34. This latter graph is replaceable by the disjoined graph of Fig. 35, to which, by the rule for combination of graphs, it is easily seen to be equivalent.

Hence, instead of \(\lambda U + \mu V\) we may write \(\lambda V\Sic{141} + \mu V'\) where
\[V' = \Sigma (\alpha - \beta)^2(a - b)^2(a - \gamma)(b - \gamma);\]
\(a\), \(b\) of course will be understood to be the roots of a general quadric and \(\alpha\), \(\beta\), \(\gamma\) of a general cubic. A very good similar instance of this kind of equivalence is afforded by the quadrinvariant of a quartic whose type is \([4, 2 : 0]\). The reciprocal of this, namely \([2, 4 : 0]\), may be represented, either by the connected graph of Fig. 36, or by the disjoined one of Fig. 37, \NFolio{S3}{165}and accordingly the noted quadrinvariant \(ae - 4bd + 3c^2\) may be expressed (to a numerical factor près) either by the symmetrical function
\[\Sigma (a - c)(a - d)(b - c)(b - d)\]
corresponding to the first, or by \(\Sigma (a - b)^2(c - d)^2\) corresponding to the second graph. Again, let us consider the contrary types \([4, 3 : 0]\), \([3, 4 : 0]\). The former has for its graph Fig. 38, and admits of no other representation. This gives \(\Sigma (\alpha - \beta)^2(\beta - \gamma)^2(\gamma - \delta\Sic{142})^2\) for the discriminant of the cubic which belongs to the contrary type. The latter may be figured chemically by the graph (consisting of two molecules of boron) of Fig. 39, or by the equivalent Fig. 27\Sic{143} (capable of being derived from it by the mechanical rule for conversion of graphs). These two latter, algebraically speaking, will be pseudographs, because \(\Sigma (\alpha - \beta)^3(\gamma - \delta)^3\) and \(\Sigma (\alpha - \beta)(\beta - \gamma)(\gamma - \delta)(\delta - \alpha)(\alpha - \gamma)(\beta - \delta)\) are each zero. The graph of Fig. 27 may be mechanically converted, in the manner shown in the preceding case, into the graph of Fig. 40; but the type of the colligation remains unaltered by this conversion and whichever of the two we employ, we obtain \(\Sigma (\alpha - \beta)^2(\gamma - \delta)^2(\alpha - \gamma)(\beta - \delta)\) as the representation in terms of the roots, of the cubic invariant to the quartic, namely to a numerical factor près \(ace - b^2e - ad^2 + 2bcd - c^3\).

Thus we see that the graphical method suggested by the theory of atomicity is a real instrument not merely for the representation but also for the calculation and comparison of algebraical results. The important bearing upon it of the principle of contrary or reciprocal graphs, renders it desirable that I should put the algebraical theory or law of reciprocity, in its most complete form, before my readers; it will form the subject of Appendix 2.

I might have noticed explicitly at the commencement of this paper, instead of tacitly assuming it as I have done, that the chemical fact of a compound molecule playing the part of an atom with a valence equal to the free valence of the radical, is the precise homologue to the algebraical fact that every invariant or covariant of a covariant, or set of covariants, to a quantic, or system of quantics, is itself an invariant or covariant to such quantic, or system of quantics; and again that Regnault's chemical principle of substitution and the algebraical one of emanation\Fn{By which I mean in this place the operation upon an invariant or covariant of the symbol \((a'\delta_a + b'\delta_b + \ldots)\) performed any number of times in succession; \(a\), \(b\), for instance, may refer to Hydrogen \((ax + by)\) and \(a'\), \(b'\) to Chlorine \((a'x + b'y)\), and then the emanantive operator, according to a notation used, if I mistake not, by Professor Clerk Maxwell in his theory of poles, might be denoted by \(Cl\delta_H\).} are identical; and again, the modern notion of two semi-molecules, simple or compound, combining or uniting to form a chemical substance is tantamount to the construction of an invariant, the connective (or in Professor Gordan's language, the final “Ueberschiebung”) of a quantic, or of the derivee of a quantic or a set of quantics, \NFolio{S3}{166}with itself. So again, it will hereafter be seen\Fn{In Note D to Appendix 2. The proposition stated in the text results from the joint effect of the law of substitution or emanation combined with Hermite's law extended to quantic systems.} that Hermite's law of reciprocity applied to quantic systems and stated in its widest terms, amounts to affirming in chemical language that in any compound an arbitrarily selected group of \(m\) \(n\)-adic atoms may be replaced by a group of \(n\) \(m\)-adic atoms, but how far this law of replacement has objective validity in the chemical sphere, I am not able to say.

Attention might also have been called to the fact that every chemico-graph may, for anything that has been shown to the contrary, and probably in all cases does admit of algebraical interpretation, provided that each given atom however often repeated in a graph counts as a distinct quantic with its own distinct set of coefficients. I do not know whether chemists are of opinion that every chemico-graph exists or is capable of existence in nature; if this is not the case, the condition of the possibility of such existence (should it be discovered) must admit of being stated in mathematical terms. The condition for its existence in algebra may be gathered from what precedes, to be certainly for monadelphic types and probably in all cases, as follows, namely: \emph{if the difference between every two letters of an algebraically existent graph be raised to the power whose index is the number of bonds connecting them, the permutation sum of the product of those powers must not vanish.} Finally, an irreducible covariant is the homologue of a compound radical. Thus we see that chemistry is the counterpart of a province of algebra as probably the whole universe of fact is, or must be, of the universe of thought.

\ShortRule
\Head{APPENDIX 1.}
\Head{\textsc{Remarks on Differentiants Expressed in Terms of the Differences of the Roots of their Parent Quantics.}}
Since the preceding matter was written, in dwelling upon the law of reciprocal graphs, I came to what appeared to be a formidable difficulty in the way of its reception, a very lion in my path, so formidable that, for a time, I thought that it would be necessary, either to abandon this law, or else to admit the unwelcome conclusion that not every type of invariant was susceptible of graphical representation.

But further consideration has shown me that this apprehension was \NFolio{S3}{167}entirely groundless owing to an algebraical fact on which I had not previously reflected, but which this difficulty forced upon my notice. The difficulty in question arose out of the expressions given by M. Hermite and le père Joubert respectively for the skew invariants of the binary quintic and sextic. I shall first address myself to the consideration of the former. Following Dr Salmon's notation (Lessons, Third Edition, p. 230), let \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\epsilon\) be the roots of a quintic, and let
\[\begin{aligned} F &= (\alpha - \beta)(\alpha - \epsilon)(\delta - \gamma) + (\alpha - \gamma)(\alpha - \delta)(\beta - \epsilon) \\ G &= (\alpha - \beta)(\alpha - \gamma)(\epsilon - \delta) + (\alpha - \delta)(\alpha - \epsilon)(\beta - \gamma) \\ H &= (\alpha - \beta)(\alpha - \delta)(\epsilon - \gamma) + (\alpha - \gamma)(\alpha - \epsilon)(\delta - \beta). \end{aligned}\]
Then it will be found as will presently be shown that the product \(F.G.H\) is a symmetrical function of the four roots \(\beta\), \(\gamma\), \(\delta\), \(\epsilon\), consequently, on forming four other similar products symmetrical in respect to \(\alpha\), \(\gamma\), \(\delta\), \(\epsilon\): \(\alpha\), \(\beta\), \(\delta\), \(\epsilon\): \(\alpha\), \(\beta\), \(\gamma\), \(\epsilon\): \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) respectively, the product of these five products will be symmetrical in respect to \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\epsilon\) and being a function of the differences of the roots of order 18 and of weight 45, that is of the type \([45: 5, 18]\), must be (paying no attention to a mere numerical factor) \(I\), the skew invariant to the quintic.

Now consider the type reciprocal to this \([45: 18, 5]\) (monadelphic like the preceding), and expressing the invariant of the fifth order to an octodecadic. Suppose this has a graph. It will follow from the law of reciprocal graphs that \(I\) may be expressed under the form
\[\Sigma(\alpha - \beta)^a(\alpha - \gamma)^b(\alpha - \delta)^c(\alpha - \epsilon)^d(\beta - \gamma)^e(\beta - \delta)^f(\beta - \epsilon)^g(\gamma - \delta)^h(\gamma - \epsilon)^k(\delta - \epsilon)^l,\]
where \(a + b + c + \ldots = 45\) and each letter \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\epsilon\) is conditioned to appear the same number of times, which at first might seem contradictory to what has just been established, but in reality is in perfect accordance with it. For imagine the product of the 15 quantities
\[FGHF'G'H'F''G''H''F'''G'''H'''F^{IV}G^{IV}H^{IV}\]
to be actually written out giving rise to \(2^{15}\), or 32768 terms, and to each of these terms prefix the sign \(\Sigma\) indicating that the sum is to be taken of the 120 values which it assumes on permuting the five letters \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\epsilon\). The sum of all these partial sums is \(120I\); hence some, at least, of them cannot vanish. Let \(\Sigma T\) be any one that does not vanish. Then \(\Sigma T\) is a function of the differences of the roots of the same weight and order as the entire expression; it is therefore to a numerical factor près identical with \(I\), just as every fragment of a mirror is itself a mirror, or as every particle of diamond dust, a diamond.

Thus, as many distinct non-vanishing forms as there may be of \(\Sigma T\), so many different graphs to the quint-invariant of a binary octodecadic shall \NFolio{S3}{168}we be able to construct agreeing respectively with the different representations of \(I\) of the form
\[\Sigma(\alpha - \beta)^a(\alpha - \gamma)^b(\alpha - \delta)^c\ldots\]
and it is probable that the virtual equivalence of all these several graphs may admit of being made out by inspection, as we saw was the case with the two graphs (one dissociated, the other connected) corresponding to the two algebraical representatives of the quadrinvariant of a quartic. Thus, what seemed, at first sight, to be fatal to the admissibility of the algebraico-graphical theory only serves to set in a clearer light its value as an instrument of research.

If we analyse M. Hermite's form of the skew invariant\Fn{I am wont to compare in my mind this symmetrical and translucent form to the Pitt Diamond and Père Joubert's to the Koh-i-Noor. In Note D to Appendix 2 a method is given whereby these forms may be transmuted into one another subject, however, to the bare possibility that the one, put into the algebraical alembic at a certain stage of the process, instead of passing into the other may, so to say, evaporate and be reduced to nothing. In the theory of forms, all-embracing Zero is the source and reconciler of contradictions, because, algebraically speaking, \emph{everything is contained in nothing}, and so in a morphological sense “nought is everything” though not “everything is nought.”} to the quintic we shall see that it depends upon this simple but not obvious fact, that writing
\[\begin{aligned} F &= (c, d)(a - b) + (a, b)(c - d) \\ G &= (b, d)(a - c) + (a, c)(d - b) \\ H &= (b, c)(a - d) + (a, d)(b - c) \end{aligned}\]
and interpreting any such quantity as \((a, b)\) to mean either 1 or \((a + b)\) or \(ab\) the product \(FGH\) is a symmetrical function of \(a\), \(b\), \(c\), \(d\), because on interchanging any two letters (say for example \(c\), \(d\)) that one of the three quantities \(F\), \(G\), \(H\) (in this example \(H\)) in which those two letters are affected with the same sign, will remain unaltered in value whilst the other two (here \(G\) and \(F\)) change, each into the negative of the other.

Consequently we may interpret \((a, b)\) to mean \((e - a)(e - b)\) and then the product of the five products corresponding to \(FGH\) is a function of the coefficients which expressed in terms of the differences of the roots will be of the weight 15\Sic{144} and of the order \(1.6 + 4.3\) or 18 because in one of the five products each letter will enter in six dimensions and in each of the other four products in three dimensions; thus in \(FGH\), \(e^6\) will appear, but in each of the other four products \(e^3\) will be the highest power of \(e\). Hence the quindenary product is the invariant in question. No further step is necessary, the proof is complete as stated.

This remark will enable us to illustrate the process of transformation, which I have compared with grinding a diamond into dust, by an example \NFolio{S3}{169}that can be completely pursued to the end. For let us now regard \(a\), \(b\), \(c\), \(d\) as the roots of a binary quartic; then
\[\{(a - b) + (c - d)\}\{(a - c) + (d - b)\}\{(a - d) + (b - c)\}\]
will be a differentiant thereto of weight three and order three; it will, in fact, represent the root-differentiant of the skew sextic covariant.

Imagine this multiplied out without disturbing the marks of coupling so as to give eight terms or fragments analogous to the 32768 fragments spoken of in the preceding case. These terms will be of only four different patterns, one of the pattern \((a - b)(a - c)(a - d)\), three of the pattern \((a - b)(a - c)(b - c)\), three of the pattern \((a - b)(b - c)(d - b)\) and one of the pattern \((c - d)(d - b)(b - c)\). Prefixing \(\Sigma\) to each of these pattern terms to signify the sum resulting from the 24 permutations of \(a\), \(b\), \(c\), \(d\), we know \emph{à priori} that not all of these can be zero since a linear function of them will be 24 times the differentiant in question, and on examination we find that the second and fourth \(\Sigma\) will vanish, but that the first and third will not. Accordingly, we shall have two new expressions
\[\Sigma(a - b)(a - c)(b - c\Sic{145}), \quad \Sigma(a - b)(b - c)(b - d),\]
each of which represents a differentiant of the same type as the original one, and this type being monadelphic or henparametric, the original product and these two sums will only be different representations of the same differentiant. Thus we see that each independent form belonging to a given type is susceptible (when expressed as a function of the differences of the roots) of a number of distinct phases, or, as we may express it, an algebraical form, in this theory, is in general polyphasic and accordingly its Icon or linkage exponent will be in general polygraphic, and each phase will have its own appropriate graph. It is a work of some difficulty, in general, to recognize the substantial identity of the different phases of the same algebraical form, and in like manner it may not, in all cases, be easy to recognize the substantial identity of the different graphs of its Icon, but sufficient has been shown to indicate the possibility and method of establishing such identity. The more I study Dr Frankland's wonderfully beautiful little treatise the more deeply I become impressed with the harmony or homology (I might call it, rather than analogy) which exists between the chemical and algebraical theories. In travelling my eye up and down the illustrated pages of “the Notes,” I feel as Aladdin might have done in walking in the garden where every tree was laden with precious stones, or as Caspar Hauser when first brought out of his dark cellar to contemplate the glittering heavens on a starry night. There is an untold treasure of hoarded algebraical wealth potentially contained in the results achieved by the patient and long continued labour of our unconscious and unsuspected chemical fellow-workers.

\NFolio{S3}{170}We have seen that M. Hermite's beautiful expression for the skew invariant of the quintic proves its own character. A similar analysis may be applied to père Joubert's equally beautiful and even more remarkable expression for that of the sextic. M. de Bruno's statement of this, Table IV\(^{10}\), contains two very perplexing typographical errors, namely, 4th line from foot of page, in \(V_0\), \(x_1x_2(x_\infty + x_0 - x_3 - x_2)\) should read \(x_1x_2(x_\infty + x_0 - x_3 - x_4)\), and 3rd line from foot of page, in \(W_0\), \(x_2x_4(x_2 + x_3 - x_\infty - x_0)\) should be \(x_2x_4(x_1 + x_3 - x_\infty - x_0)\). Moreover, the form in which the expression is presented in M. de Bruno's pages tends to mask its true nature and to suggest an analogy, which has no existence in fact, between it and M. Hermite's form; the latter is intrinsically a quinary group of triadic products, but such representation in the case of M. Joubert's form is purely conventional and confusing, it really being a single indecomposable quindenary product. Call \(a\), \(b\), \(c\), \(d\), \(e\), \(f\) the six roots of a sextic, and let \(ab\); \(cd\); \(ef\) be any one of the 15 \emph{duadic synthemes}\Fn{A duadic syntheme of \(2n\) letters is a combination of \(n\) duads containing between them all the letters. In it the order of the duads and of the letters in each duad is disregarded. Hence the number of such is \(\frac{\Pi 2n}{2^n\Pi n}\) or \(1.3.5\ldots(2n - 1)\). For an odd number of letters simple synthemes do not exist but in lieu of them we may construct diplo-synthemes containing every letter taken twice over.} which can be formed with them, and
\[F = \pm \left\{\begin{aligned} & ab.(c + d - e - f) \\ & + cd.(e + f - a - b) \\ & + ef.(a + b - c - d) \end{aligned}\right\}\]
The external sign is arbitrary, but must be considered as \emph{determined} once for all for each of the 15 values of \(F\). The product of these 15 values is a symmetrical function of the roots. For suppose any two letters, as \(a\), \(b\), to be interchanged; then three of the factors \(F\) in which \(a\) and \(b\) are coupled will undergo no change, but the remaining twelve will evidently be resoluble into six pairs reciprocally related, so that each \(F\) of a pair is transformed either into the other or into its negative and on either supposition the product of the pair remains unaltered in value. Also this product is a differentiant, for \(\Sigma\delta_a\) operating on any one factor evidently reduces it to zero. It is also of the weight 45 and of the order 15. Hence the product of the fifteen values of \(F\) is the skew invariant to the sextic.

It seems desirable to make the \emph{differentiantive} character of the form self-apparent. This may be done by virtue of the remark that \(\pm F\) may be replaced by the form
\[\left\{\begin{aligned} & (a - d)(b - f)(c - e) + (a - f)(b - d)(c - e) \\ & + (a - c)(b - e)(d - f) + (a - e)(b - c)(d - f) \\ & + (a - c)(b - f)(d - e) + (a - f)(b - c)(d - e) \\ & + (a - d)(b - e)(c - f) + (a - e)(d - b\Sic{146})(c - f) \end{aligned}\right\}\] \NFolio{S3}{171}This sum contains 64 terms, of which 48 are the terms in \(F\) taken 4 times over, and the other 16 are the 8 quantities \(ace\), \(bdf\), \(acf\), \(bde\), \(bce\), \(adf\), \(bcf\), \(ade\), each appearing twice with opposite signs. If we expand the product of the 15 values of \(F\), we shall obtain 35,184392,568832\Sic{147}, or upwards of 35 billions of terms distributable among a certain number of patterns; on prefixing \(\Sigma\) to one of each pattern a certain number of such sums will be zero, but the remaining ones of which there must be some (and there will probably be a very large number) will all be (except as to a numerical multiplier) identical with each other and with père Joubert's formula. We see by these examples that there is a sort of polymorphism or pheno-polymorphism, as it may be termed, which is of a much more superficial character than and ought to be carefully distinguished from true polymorphism, eteo-polymorphism as we may call it, and this distinction as it has a marked bearing upon the theory of algebraical linkages, it is reasonable to expect may not be without importance in the study and construction of chemical graphs. Although I have been dealing, in what precedes, with particular cases, the reasoning is general in its nature and leads to conclusions which I will proceed to express in exact terms.

Let us understand by a permutation-sum of a function of letters belonging to one or more sets (\(n\), \(n'\), \(n''\), \(\ldots\) being the number of letters in the respective sets) the sum of the \(\Pi n\Pi n'\Pi n''\ldots\) values which the function assumes when the letters in each several set are permuted \emph{inter se}; and let us understand by a monomial differentiant one which (with the usual convention as to \(a = 1\)) may be expressed as a permutation-sum of a single product of differences of roots of the parent quantic, or quantic system; then in the first place it has virtually been proved, in what precedes, and is undoubtedly true that every monadelphic differentiant is monomial, and it may easily be proved in like manner that a differentiant of multiplicity \(k\) may be represented by the sum of \(k\) monomial differentiants.

For greater simplicity let us confine ourselves to the case of monadelphic invariants and let us consider any two such belonging to reciprocal types; then the algebraical value of either one, in terms of the roots of its parent quantic or quantic system, will be represented by the permutation-sum of the product of the differences of every two letters in the other taken as many times as there are connecting bonds between them, such letters being for this purpose regarded as the roots in question. Hence also we may derive the rule previously given for determining whether or not any given graph, in which the number of bonds is equal to half the toti-valence, represents or not an algebraical invariant---the condition of its doing so being that the permutation-sum of the product of the differences between the connected letters (each bond giving one such difference) shall be other than zero. This rule will stand good whether the type of the graph be monadelphic or not.

\NFolio{S3}{172}A very simple instance occurs to me of the monomial law for monadelphic types. Let \(\alpha\), \(\beta\), \(\gamma\) be the roots of a cubic. It will easily be found that the type \((4: 3, 4)\) to which
\[\{(\alpha - \beta)^2 + (\alpha - \gamma)^2 + (\beta - \gamma)^2\}^2\]
belongs is monadelphic; prefix to it the sign of summation, which is merely equivalent to multiplying it by 6. It will not be a monomial permutation-sum as it stands, but it may be replaced by \(2\Sigma(\alpha - \beta)^2(\alpha - \gamma)^2\) or \(\Sigma(\alpha - \beta)^4\) each of which monomial sums is a half of
\[\{(\alpha - \beta)^2 + (\alpha - \gamma)^2 + (\beta - \gamma)^2\}^2.\]

\textsc{Postscript.} Subsequently to the printing of the foregoing sheets I have seen in an editorial notice in the English Journal \emph{Nature} (Feb. 14, 1878) a statement of the claims of Dr Frankland to be the discoverer and first promulgator of the law of atomicity, and I appear unconsciously to have done injustice to this great English chemist by attributing the discovery to Kekulé. I derived my impression on the subject from the popular belief and from the account of it given by Wurz\Sic{148} in his \emph{Histoire des doctrines chémiques\Sic{149}}. If the facts of the case are as set forth in \emph{Nature} and admit of no qualifying statements, I am unable to understand how such a discovery as that of valence or atomicity, which furnishes the master-key to our knowledge of the transformations of matter and raises chemistry to the rank of a mathematical and predictive science (it was previously only arithmetical), can have escaped receiving the award of a Copley Medal from the society in whose Transactions it appeared. I can hardly imagine that, if the first announcement and proof of universal gravitation or the circulation of the blood had been communicated to the world in a paper inserted in the \emph{Philosophical Transactions} in these days, its author would have failed to receive for it the highest mark of recognition in the power of the Royal Society of London to bestow, and in my humble judgment the law of atomicity in its far-reaching importance and the labour, and mental acumen required for its discovery, stands fully on a level with either of these great landmarks in the history of natural science. It seems also from the same article in \emph{Nature} that my distinguished friend, Professor Crum Brown, to whose personal teaching at Edinburgh I owe the very slight acquaintance with the subject I can lay claim to, was the first to use the admirable method of chemico-graphs.

The conception of hydro-carbon graphs as “trees with nodes, branches and terminals” and the indispensable notion of constructing them by starting from “an intrinsic central node or pair of nodes, so as to get rid of the otherwise unsurmountable difficulty of having to recognize equivalent forms appearing several times over in the same construction,” are exclusively my own and were used by me in my communications with Professor Crum Brown on the subject and stated by me in a letter to Professor Cayley, who has \NFolio{S3}{173}adopted them as the basis of his own isomerical researches. In the account of this method given in German chemical journals I am informed that all reference (or at least all adequate reference) to my name as the author of it “fine by degrees and beautifully less,” has at length entirely evaporated. M. Camille Jordan was led by quite a different order of considerations and with quite a different object in view to a discovery of the same centres before me, but I was not acquainted with this fact when I rediscovered them and made the application above mentioned. The idea of this application stands in the same relation to Professor Cayley's perfected use of it, as his idea of the use to be made of the equation \(\Delta(w: i, j) =\) the number of linearly independent covariants of the type \([i, j: ij - 2w]\) stands to my completed method founded thereon, for obtaining the scale and connecting syzygies of the irreducible covariants to a quantic, laying me thereby under an obligation which I should take it in very ill part if any translator of my papers on the subject failed to acknowledge in unmistakable terms.

The hydro-carbon graphs, it may be noticed, belong to the limiting case of chemico-graphs; where no cyclical system of bonds connects any groups of atoms in a graph, it becomes an arborescence.

I have found it a profitable exercise of the imagination, from a philosophical point of view, to build up the conception of an \emph{infinite} arborescence and to dwell on the relations of time and causality which such a concept embodies. An example of the good to be gained by these limitless mental constructions (new tracts and highways, so to say, opened out in the all-embracing “grand continuum” which we call space) is afforded by the valuable applications to the theory of local probability and the integral calculus in general made by Professor Crofton (my successor at Woolwich) of his new idea of an infinite reticulation (warp and woof), every finite portion of which contains an infinite number of meshes, being formed by the crossings of two sets of parallel lines all infinitely extended in both directions and those of the same set equidistant and infinitely near to each other. So the largest idea of an arborescence is that of an infinite number of nodes with an infinite number of branches proceeding from each of them.

\ShortRule
\Head{APPENDIX 2.}
\Head{\textsc{Note on M. Hermite's Law of Reciprocity.}}
I take for granted that the treatise of M. Faà de Bruno represents this theory as it at present stands, in which case it seems to have made no advance since it was first promulgated by M. Hermite in his well known paper in the \emph{Cambridge and Dublin Mathematical Journal}, 1854. It will be seen, however, I think from what follows, that it admits of being presented in a somewhat \NFolio{S3}{174}simpler and more general form. It rests essentially on the proposition of reciprocity in the theory of partitions that \((w: i, j) = (w: j, i)\), from which it follows as an immediate consequence that the number of arbitrary constants in the general covariant (or invariant) whose type is \([w: i, j]\), is the same as that whose type is \([w: j, i]\) since that number will be \(\Delta(w: i, j) = \Delta(w: j, i)\) for each. Let now \(\phi(a,\penalty300  b,\penalty300  c,\penalty300  \ldots l)\) be any differentiant of the order \(j\) in the coefficients, and of the weight \(w\) to a binary quantic \(F(x, y)\) of the degree \(i\) in the variables; then \(\phi\) is the root of a single covariant whose order is \(j\) and degree in the variables \(ij - 2w\). Let \(\phi\) be expressed (as from the definition of a differentiant must necessarily be possible) as a function of the differences of the roots \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_i\) of \(F\) when \(y\) is made unity. For any difference \(\alpha_p - \alpha_q\) substitute \(\frac{d}{dx_p} \cdot \frac{d}{dy_q} - \frac{d}{dx_q} \cdot \frac{d}{dy_p}\), and let \(\phi\) be converted into \(\dot{\phi}\) by this substitution. Now operate with \(\dot{\phi}\) upon the product of the \(i\) forms \(G(x_1, y_1)\), \(G(x_2, y_2)\), \(\ldots\) \(G(x_i, y_i)\), \(G(x, y)\) signifying the general form of the degree \(j\) in the variables, and after the operation has been performed turning each subscript \(x\) into \(x\) and each subscript \(y\) into \(y\), after the manner of Professor Cayley's original method of generating invariants or covariants as “Hyperdeterminants;” we shall thus obtain an in- or co-variant to a form of the degree \(j\) which will be of the order \(i\) in the coefficients and of the degree \(ij - 2w\) in the variables, for there are \(w\) factors in \(\dot{\phi}\) and each factor is of the second dimension in two of the \(x\)'s and the corresponding two \(y\)'s. Thus we shall have passed from a form of the type \([i, j: ij - 2w]\) to another of the type \([j, i: ij - 2w]\), or which is the same thing, from one of the type \([w: i, j]\) to another of the type \([w: j, i]\).

This latter may be called the \emph{image} of the first. For facility of reference, let the number of arbitrary parameters in the one and the other type be called the multiplicity. If we repeat upon this image the process by which it was deduced from its primitive, we shall obviously get back the original type, but it by no means follows that if the multiplicity exceed unity, we shall get back the primitive form itself. It may be possible to revert to the same type without reverting to the same individual specimen of it\Fn{Just as, if I rightly understand the explanation given of fluorescence, a ray of light may give birth to some other form of motion and that again to another ray of light but of a different colour from the first. The theory of reciprocity treated of in the text is, in fact, a theory of alternate generation.}; and such, we shall presently see, is what in general happens.

Before proceeding further I shall give a very simple methodical rule for finding the image to any given invariantive form. Since, for any given value of \(i\), the form and its image are each given when their root-differentiants are respectively given, it will be sufficient to assign the law for passing from the differentiant of the primitive to that of its image.

\NFolio{S3}{175}For this purpose, let the given in- or co-variant be expressed in terms of symmetrical functions of the roots of the quantic when the leading coefficient (\(a\)), is made equal to unity. Then it will consist of terms, any one of which, apart from its numerical coefficient, will be of the form
\[\Sigma(\alpha_1\alpha_2\ldots\alpha_\lambda)^0(\beta_1\beta_2\ldots\beta_\mu)^1(\gamma_1\gamma_2\ldots\gamma_\nu)^2(\delta_1\delta_2\ldots\delta_\pi)^3\ldots\]
\(\alpha_1\alpha_2\ldots\alpha_\lambda\), \(\beta_1\beta_2\ldots\beta_\mu\), \(\gamma_1\gamma_2\ldots\gamma_\nu\), \&c. being all distinct and comprising between them \emph{all} the \(i\) roots and of course \(\mu + 2\nu + 3\pi +\) \&c. will be equal to the weight; to pass from a differentiant expressed in terms of roots of a given quantic to the expression in terms of coefficients of the allied quantic of its image it will be found that the only thing necessary is to change any such factor as \(\alpha^\lambda\) (where \(\alpha\) is any root of the given quantic) into \(C_\lambda\), the coefficient of the term containing \(y^\lambda\) in the allied one. This rule is a consequence (obtainable by ordinary algebraical processes) from the method above explained, where it is to be borne in mind that in order to obtain the image from the given form we have only to substitute for each root \(\alpha_\kappa\) which occurs in \(\phi\), the fraction \(\frac{dx_\kappa}{dy_\kappa}\) and to multiply the result by such a power of \(\frac{d}{dy_1} \cdot \frac{d}{dy_2} \cdots \frac{d}{dy_\kappa}\), as will just serve to make it integral. A much simpler demonstration of this rule will be given in the sequel, and it will be shown that it not only holds good for deriving the leading term of the reciprocal (in the case of a covariant) from that of the primitive (that is, the root-differentiant of the one from the root-differentiant of the other) but that it is applicable to deriving the whole of one expression from the whole of the other.

As an example, take the differentiant whose type is \([3: 3, 3]\), the root or base of the skew covariant to a cubic \((a,\penalty300  b,\penalty300  c,\penalty300  d\Qbr x,\penalty300  y)^3\). Its value is \(a^2d - 3abc + 2b^3\); expressed in terms of the roots \(\alpha\), \(\beta\), \(\gamma\), making \(a = 1\), this becomes
\[\alpha\beta\gamma - \frac{3(\alpha + \beta + \gamma)(\alpha\beta + \alpha\gamma + \beta\gamma)}{9} + 2\frac{(\alpha + \beta + \gamma)^3}{27},\]
\[\text{or } \frac{1}{27}\left\{27\alpha\beta\gamma - 9(\alpha + \beta + \gamma)(\alpha\beta + \alpha\gamma + \beta\gamma) + 2(\alpha + \beta + \gamma)^3\right\},\]
\[\text{or } \frac{1}{27}\left\{2\Sigma\alpha^3 - 3\Sigma\alpha^1\beta^2 + 12\alpha\beta\gamma\right\}, \text{ that is, } \frac{1}{27}\left\{2\Sigma\alpha^0\beta^0\gamma^3 - 3\Sigma\alpha^0\beta^1\gamma^2 + 12\alpha^1\beta^1\gamma^1\right\}.\]
Applying the rule, this becomes converted into
\[\frac{1}{27}\left\{6C_0^2C_3 - 18C_0C_1C_2 + 12C_1^3\right\},\]
or, reverting to the letters \(a\), \(b\), \(c\), \(d\), the image becomes the primitive affected with the factor \(\frac{6}{27}\) and may be seen to be its own conjugate. Or again, let the primitive be the discriminant of a cubic, that is,
\[\frac{1}{27}(\alpha - \beta)^2(\alpha - \gamma)^2(\beta - \gamma)^2 \text{ or }\Sic{150} (\alpha^2\beta + \beta^2\gamma + \gamma^2\alpha - \alpha\beta^2 - \beta\gamma^2 - \gamma\alpha^2)^2;\] \NFolio{S3}{176}this is equal to
\[\Sigma(\alpha^2\Sic{151}\beta^4 + 2\Sigma\alpha\beta^2\gamma^3 - 2\Sigma\alpha^3\beta^3 - 6\alpha^2\beta^2\gamma^2 - 2\Sigma\alpha\beta\gamma^4).\]
Hence, by our rule, the image will be
\[\frac{1}{27}(6c_0c_2c_4 + 12c_1c_2c_3 - 6c_0c_3^2 - 6c_2^3 - 6c_1^2c_4),\]
or, using \(a\), \(b\), \(c\), \(d\), \(e\) in lieu of \(c_0\), \(c_1\), \(c_2\), \(c_3\), \(c_4\), we obtain the form
\[- \frac{6}{27}(ace + 2bcd - ad^2 - c^3 - b^2e),\]
that is, \(- \frac{2D}{9}\), where \(D\) is the well known quadrinvariant\Sic{152} to a quartic
\[\begin{vmatrix} a & b & c \\ b & c & d \\ c & d & e \end{vmatrix}.\]
Treating this quadrinvariant\Sic{153} as a function of the roots of a biquadratic form and proceeding as before to form its image, we shall obtain a second image which will be a numerical multiple of the original invariant.

But now let us consider the case of polyadelphic forms belonging to reciprocal types and for greater brevity, as the calculations are necessarily long, take a quantic of the self-contrary type \([w: i, i]\), as, for example \([6: 4, 4]\) which belongs to the covariant of the fourth order and fourth degree to a quartic. This will be diadelphic; its general form is a linear combination of two products, one of the quartic itself by its cubinvariant, the other of the Hessian by the quadrinvariant. It will therefore have for its leading coefficient the differentiant
\[\lambda a(ace + 2bcd - ad^2 - c^3 - b^2e) + \mu(ac - b^2)(ae - 4bd + 3c^2),\]
say \(\lambda U + \mu V\). Let us first find the image of \(U\). Expressed in terms of the roots \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), it is
\[\begin{aligned} & \frac{1}{6}(\alpha\beta + \alpha\gamma + \alpha\delta + \beta\gamma + \beta\delta + \gamma\delta)(\alpha\beta\gamma\delta) \\ & + \frac{1}{48}(\alpha + \beta + \gamma + \delta)(\alpha\beta + \alpha\gamma + \alpha\delta + \beta\gamma + \beta\delta + \gamma\delta)(\alpha\beta\gamma + \alpha\beta\delta + \alpha\gamma\delta + \beta\gamma\delta) \\ & - \frac{1}{16}(\alpha\beta\gamma + \alpha\beta\delta + \alpha\gamma\delta + \beta\gamma\delta)^2 - \frac{1}{216}(\alpha\beta + \alpha\gamma + \alpha\delta + \beta\gamma + \beta\delta + \gamma\delta)^3 \\ & - \frac{1}{16}(\alpha + \beta + \gamma + \delta)^2\alpha\beta\gamma\delta, \end{aligned}\]
which is
\[\begin{aligned} & \frac{[6](\alpha\beta\gamma^2\delta^2)}{6} + \frac{[24](\alpha\beta^2\gamma^3) + [48](\alpha\beta\gamma^2\delta^2) + [12](\alpha^2\beta^2\gamma^2) + [12](\alpha\beta\gamma\delta^3)}{48} \\ & - \frac{[4](\alpha^2\beta^2\gamma^2) + [12](\alpha\beta\gamma^2\delta^2)}{16} \end{aligned}\]
\NFolio{S3}{177}\[\begin{aligned} & - \frac{[6](\alpha^3\beta^3) + [90](\alpha\beta\gamma^2\delta^2) + [72](\alpha\beta^2\gamma^3) + [24](\alpha^2\beta^2\gamma^2) + [24](\alpha\beta\gamma\delta^3)}{216} \\ & - \frac{[4](\alpha\beta\gamma\delta^3) + [12](\alpha\beta\gamma^2\delta^2)}{16}, \end{aligned}\]
where any term, as for example \([48](\alpha\beta\gamma^2\delta^2)\), means the sum of the quantities of the type \(\alpha\beta\gamma^2\delta^2\) each taken a sufficient number of times to make up 48 combinations, so that it is identical in meaning with \(8\Sigma(\alpha\beta\gamma^2\delta^2)\) in the common notation. This convention is useful in saving the unnecessary labour of performing divisions in this first part of the process which have to be exactly reversed by multiplications in the transformation process which follows. The value of the above sum is, for purposes of transformation, equivalent to
\[\frac{1}{36}\left\{3\alpha\beta\gamma^2\delta^2 + 6\alpha\beta^2\gamma^3 - 4\alpha^2\beta^2\gamma^2 - 4\alpha\beta\gamma\delta^3 - \alpha^3\beta^3\right\},\]
which gives for the image of \(U\)
\[\frac{1}{36}(3b^2c^2 + 6abcd - 4ac^3 - 4db^3 - a^2d^2)\]
or \(\frac{1}{36}(U - V)\), where it will be observed that \((V - U)\) is identical with the discriminant to \((a,\penalty300  b,\penalty300  c,\penalty300  d\Qbr x,\penalty300  y)^3\). Let us now proceed to find the image of \((U - V)\). Using \(\sigma\Sic{154}\) to denote the sum of the combinations of \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) taken \(i\) and \(i\) together, where \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) are the roots of the general quartic, we have
\[\begin{aligned} U - V &= \frac{\sigma_1^2\sigma_2^2}{192} + \frac{\sigma_1\sigma_2\sigma_3}{16} - \frac{\sigma_2^3}{54} - \frac{\sigma_3\sigma_1^3}{64} - \frac{\sigma_3^2}{16} \\ &= \frac{1}{1728}(9\sigma_1^2\sigma_2^2 + 108\sigma_1\sigma_2\sigma_3 - 32\sigma_2^3 - 27\sigma_3\sigma_1^3 - 108\sigma_3^2). \end{aligned}\]
Expanding and transforming, it will be found that the image of \((U - V)\) is \(\left(\frac{21}{432}U - \frac{1}{432}V\right)\) and the second image of \(U\) which is \(\frac{I(U - V)}{36}\) does not revert to the form \(U\).

As a simpler example we may take the covariant to a quartic, still of the fourth order in the coefficients as before, but of the eighth degree in the variables. This will have for its root-differentiant
\[\lambda a^2(ae - 4bd + 3c^2) + \mu(ac - b^2)^2, \text{ say } \lambda U + \mu V.\]
Here
\[U = \sigma_4 - \frac{\sigma_1\sigma_3}{4} + \frac{\sigma_2^2}{12} = \frac{1}{12}(12\sigma_4 - 3\sigma_1\sigma_3 + \sigma_2^2),\]
and for the purpose of transformation is equivalent to
\[\begin{aligned} & \frac{1}{12}\left\{12\alpha\beta\gamma\delta - 3(4\alpha\beta\gamma\delta + 12\alpha^2\beta\gamma) + 6\alpha\beta\gamma\delta + 6\alpha^2\beta^2 - 12\Sic{155}\alpha^2\beta\gamma\right\} \\ & = \frac{1}{12}\left\{6\alpha\beta\gamma\delta + 6\alpha^2\beta^2 - 12\alpha^2\beta\gamma\right\}. \end{aligned}\] \NFolio{S3}{178}Hence, using \(I\) to denote “image of,”
\[IU = \frac{1}{2}\left\{b^4 + a^2c^2 - 2acb^2\right\} = \frac{1}{2}V.\]
Again
\[\begin{aligned} V &= \left(\frac{\sigma_2}{6} - \frac{\sigma_1^2}{16}\right)^2 \\ &= \frac{1}{48^2}\left\{3\alpha^2 + 3\beta^2 + 3\gamma^2 + 3\delta^2 - 2(\alpha\beta + \alpha\gamma + \alpha\delta + \beta\gamma + \beta\delta + \gamma\delta)\right\}^2, \end{aligned}\]
which, for purposes of transformation, will be found equivalent to
\[\frac{1}{48^2}\left\{36\alpha^4 + 132\alpha^2\beta^2 - 48\alpha^2\beta\gamma - 144\alpha^2\Sic{156}\beta + 24\alpha\beta\gamma\delta\right\}.\]
Consequently
\[\begin{aligned} IV &= \frac{1}{192}\left\{3a^3e + 11a^2c^2 - 4ab^2c - 12a^2bd + 2b^4\right\} \\ &= \frac{1}{192}\left\{3a^2(ae - 4bd + 3c^2) + 2(b^2 - ac)^2\right\} \\ &= \frac{1}{192}(3U + 2V). \end{aligned}\]
Let now \(\lambda : \mu\) be so chosen that
\[I(\lambda U + \mu V) = \rho(\lambda U + \mu V).\]
This gives
\[\frac{\mu U}{64} + \left(\frac{\lambda}{2} + \frac{\mu}{96}\right)V = \rho(\lambda U + \mu V),\]
or
\[\frac{\mu^2}{64} - \frac{\lambda\mu}{96} - \frac{\lambda^2}{2} = 0,\]
that is,
\[3\mu^2 - 2\lambda\mu - 96\lambda^2 = 0.\]
The two values of \(\frac{\mu}{\lambda}\) derived from this equation are 6 and \(-\frac{16}{3}\). The corresponding values of \(\rho\) will be 6\Sic{157} and \(-\frac{1}{12}\). There are thus two definite systems of \(\lambda : \mu\), and no more, which will make \(\lambda U + \mu V\) self-conjugate and it is obvious that there will be no other values of \(\lambda : \mu\) which will make
\[I^2(\lambda U + \mu V) = \rho(\lambda U + \mu V),\]
for, \(I^2U\) and \(I^2V\) being determinate linear functions of \(U\), \(V\), we shall have a quadratic equation for determining \(\lambda : \mu\), but the two values of \(\lambda : \mu\) which make \(\lambda U + \mu V\) self-conjugate must satisfy this equation, and hence there can be no others. Reverting to the preceding example of the type \([6: 4, 4]\), we have found
\[\begin{aligned} IU &= \frac{1}{36}U - \frac{1}{36}V \\ I(U - V) &= \frac{21}{432}U - \frac{1}{432}V. \end{aligned}\] \NFolio{S3}{179}Hence
\[IV = - \frac{9}{432}U - \frac{11}{432}V,\]
and making
\[I(\lambda U + \mu V) = \rho(\lambda U + \mu V),\]
the equation for finding \(\rho\) will be
\[\begin{vmatrix} \frac{12}{432} - \rho, & - \frac{12}{432} \\ - \frac{9}{432}, & - \frac{11}{432} - \rho \end{vmatrix} = 0,\]
whence
\[\rho_1 = - \frac{1}{27}, \quad \rho_2 = \frac{5}{144};\]
also, since
\[\left(\frac{12}{432}\lambda - \frac{9}{432}\mu\right) = \rho\lambda,\]
we shall have
\[\frac{\lambda_1}{\mu_1} = - \frac{9}{28}, \quad \frac{\lambda_2}{\mu_2} = 3.\]
What intrinsic peculiar properties are possessed by the principal forms\Fn{By a principal form (in general), as hereafter stated in the text, I mean one which is the reciprocal of its first image in the sense that it bears a numerical ratio to its second image. The numerical quantity by which it must be multiplied to give the second image, I call a principal multiplier.} is a question as to which we are at present quite in the dark, as are we also with regard to the general character of the equation in \(\rho\). It were much to be wished that some one would work out the case of a triadelphic type, as for example the type of covariants of the 6th order in the coefficients and the 6th degree in the variables, to a sextic. It might be supposed from the two preceding examples that the values of \(\rho\) are necessarily rational, but it will be shown hereafter that such is not the case.

It is easy to see that the relation between any form belonging to a given type of multiplicity 2 or 3 and its second image may be geometrically represented by means of a quadric curve or surface. Thus suppose the multiplicity is three, and that the three values of \(\rho\) are \(A\), \(B\), \(C\). Construct an ellipsoid or hyperboloid whose semiaxes are \(\frac{1}{\surd A}\), \(\frac{1}{\surd B}\), \(\frac{1}{\surd C}\). Draw \(r\) any radius vector making angles \(\alpha\), \(\beta\), \(\gamma\) with the principal axes, \(p\) a perpendicular from the centre upon the tangent plane at the point where \(r\) meets the quadric, making angles \(\lambda\), \(\mu\), \(\nu\) with these axes. Then if
\[K(\cos \alpha U + \cos \beta V + \cos \gamma W)\]
be any given form of the system for which \(U\), \(V\), \(W\) are the principal forms,
\[\frac{K}{pr}(\cos \lambda U + \cos \mu V + \cos \nu W)\]
will be its second image. And we may say that, if a form lies in the \NFolio{S3}{180}direction of the axis of instantaneous rotation, its second image will lie in the perpendicular upon the invariable plane: or more simply if by the direction of a form \(\lambda U + \mu V + \nu W\) we understand that of a straight line whose direction cosines are as \(\lambda : \mu : \nu\) and by its modulus \(\surd(\lambda^2 + \mu^2 + \nu^2)\), we may say that if a radius vector of the ellipsoid (or other quadric) represent the direction and modulus of an in- or co-variant the corresponding radius vector of the polar reciprocal to the quadric will represent the direction and modulus of its second image.

The true nature of the reciprocity theorem, in the general case where \(i\), \(j\) have any values whatever, is now obvious. Let \(U_1\), \(U_2\), \(\ldots\) \(U_q\) be independent forms belonging to the type \([w: i, j]\), whose multiplicity is \(q\), and \(V_1\), \(V_2\), \(\ldots\) \(V_q\) as many forms belonging to the reciprocal type \([w: j, i]\). We may, by virtue of the transformation process, express each \(IU\) in terms of linear functions of the forms \(V\) and \emph{vice versa}, so that each \(I^2U\) will be a known linear function of all the \(U\)'s. For clearness sake suppose \(q = 3\) and let
\[\begin{aligned} I^2U_1 &= aU_1 + bU_2 + cU_3 \\ I^2U_2 &= a'U_1 + b'U_2 + c'U_3 \\ I^2U_3 &= a''U_1 + b''U_2 + c''U_3. \end{aligned}\]
Now make
\[I^2(\lambda U_1 + \mu U_2 + \nu U_3) = \rho(\lambda U_1 + \mu U_2 + \nu U_3).\]
We shall have for finding \(\rho\) the equation
\[\begin{vmatrix} (a - \rho), & b, & c \\ a', & (b' - \rho), & c' \\ a'', & b'', & (c'' - \rho) \end{vmatrix} = 0,\]
and then the three systems of values of \(\lambda : \mu : \nu\), which make the second image of \(\lambda U_1 + \mu U_2 + \nu U_3\) coincide to a numerical factor près, with itself, will be rational functions of the respective roots. So, in general, when the multiplicity of the type \([w: i, j]\) is \(q\), there will be in general \(q\) special forms, and no more, which have reciprocal forms belonging to the type \([w: j, i]\), and if the interchangeable elements, \(i\), \(j\) are equal, then these \(q\) forms will all be self-conjugate. It is conceivable that in certain cases the equation in \(\rho\) may have equal roots; in that event each such equality would introduce a corresponding indeterminateness in the forms admitting of conjugates. For example, if the multiplicity were 2 and the two roots of \(\rho\) equal, that would signify that \emph{every} form belonging to the type would have a conjugate---a fact analogous to an ellipse becoming a circle, or an ellipsoid a spheroid---and so in general.

A form having a conjugate, that is, whose second image is a numerical multiplier of itself, may be called a principal form. If the multiplicity of the \NFolio{S3}{181}type is \(q\), there will be \(q\) such. All but these will give rise to an endless succession of images such that any \(q + 1\) of an even order (the form itself included among these) will be connected by a linear equation. That the succession is endless is clear from the consideration that if an image, say of the \((2p)\)th rank, is identical (to a numerical factor près) with the form, we have an equation of the \(q\)th degree for finding the values of the systems of multipliers \(\lambda\), \(\mu\), \(\nu\) of \(U\), \(V\), \(W\); therefore there are only \(q\) such systems, but the systems which satisfy \(I^2F = \rho F\) must also satisfy \(I^{2p}F = \rho'F\), and consequently there are no others.

To illustrate this, suppose
\[\begin{aligned} I^2U &= aU + bV \\ I^2V &= cU + dV; \end{aligned}\]
then
\[\begin{aligned} I^4U &= (a^2 + bc)U + (ab + bd)V \\ I^4V &= (ca + a\Sic{158}d)U + (cb + d^2)V. \end{aligned}\]
If now we put
\[\begin{vmatrix} a - \rho, & b \\ c, & d - \rho \end{vmatrix} = 0,\]
to find the values of \(\lambda : \mu\) which make \(I^2(\lambda U + \mu V) = \rho(\lambda U + \mu V)\) we have
\[(a - \rho)\lambda + c\mu = 0.\]
In like manner, if we make
\[\begin{vmatrix} a^2 + bc - \rho\Sic{159}, & ab + bd \\ ca + a\Sic{160}d, & cb + d^2 - \rho\Sic{161} \end{vmatrix} = 0,\]
to find the values of \(\Lambda\) and \(\mathrm{M}\) which make \(I^4(\Lambda U + \mathrm{M}V) = R(\Lambda U + \mathrm{M}V)\), we have
\[(a^2 + bc - R)\Lambda + (ca + a\Sic{162}d)\mathrm{M} = 0,\]
and it will be found that
\[\begin{aligned} a - \rho &= \frac{a - d}{2} \pm \frac{1}{2}\surd\{(a - d)^2 + 4bc\} \\ a^2 + bc - R &= \frac{a^2 - d^2}{2} \pm \frac{a + d}{2}\surd\{(a - d)^2 + 4bc\}, \end{aligned}\]
so that the values of \(\lambda : \mu\) and \(\Lambda : \mathrm{M}\) are the same, and such we know \emph{à priori} must be the case.

It ought to be noticed that the method explained in the preceding pages furnishes a complete solution of the problem following. Given any in- or co-variant, say of the \(j\)th order in the coefficients to a form \(Q\) of the \(i\)th degree, to find the process of differentiation which performed upon the product
\[Q(x_1, y_1).Q(x_2, y_2).\ldots Q(x_j, y_j)\]
shall produce the \(j\)-partite-emanant of the in- or co-variant so given, and it proves incidentally that every binary in- or co-variant may be represented as \NFolio{S3}{182}a hyperdeterminant. To make this clear, let us call the above product, or rather that product divided by \((\Pi i)^j\), the \(j\)-ary norm of \(Q\) and denote it by \(NQ\). Again, let \(G\) be any given differentiant to the type \([w: j, i]\), say \(G(\rho_1, \rho_2, \ldots \rho_j)\) which is necessarily identical with
\[G\{0; (\rho_2 - \rho_1); (\rho_3 - \rho_1); \ldots (\rho_j - \rho_1)\}.\]
For \(\rho_\kappa - \rho_1\) write \(\frac{d}{dx_\kappa}.\frac{d}{dy_1} - \frac{d}{dy_\kappa}.\frac{d}{dx_1}\) and let the quantity so formed be called the hyperdeterminant to \(G\) and be denoted by \(HG\). Then if \(E\Sic{163}\) be any principal form to the type \([w: i, j]\), of the multiplicity \(q\) and belonging to a quantic \(Q\), and \(G\) be its first image, we shall have
\[(HG)(N_jQ) = \rho F,\]
where \(\rho\) is one of the roots of a known equation of the \(q\)th degree in \(\rho\). Consequently, since any form belonging to the given type is a linear function of its \(q\) principal forms, every such form may be expressed by means of the hyperdeterminant
\[\Sigma_{\lambda=q}^{\lambda=1}\frac{c_\lambda}{\rho_\lambda}(HG_\lambda)NQ,\]
the given form being supposed to be expressible by \(\Sigma_{\lambda=q}^{\lambda=1}c_\lambda F_\lambda\), where \(F\) is any one of the \(q\) principal forms.

It follows from what has been shown above that in general from any one particular given form belonging to a type of multiplicity \(q\) may be deduced the \((q - 1)\) others (by taking the successive second images) and thus the general form obtained; the exception is when the given form happens to be a linear function of less than \(q\) of the principal forms. A further consequence is that any in- or co-variant given in terms of the roots of its quantic may be converted by explicit processes into a function of the coefficients. Thus, for example, suppose that the multiplicity of the type is 3; call the given form \(R_0\) and the successive second images \(R_1\), \(R_2\), \(R_3\), \(R_4\). These latter will be all known by the rule of transformation and we shall have \(R_4\) a known linear function of the three preceding forms, say equal to
\[\alpha R_1 + \beta R_2 + \gamma R_3.\]
Hence if we put
\[R_0 = \lambda R_1 + \mu R_2 + \nu R_3,\]
we must have
\[R_1 = \lambda R_2 + \mu R_3 + \nu(\alpha R_1 + \beta R_2 + \gamma R_3);\]
hence
\[\nu = \frac{1}{\alpha}, \quad \mu = - \frac{\gamma}{\alpha}, \quad \lambda = - \frac{\beta}{\alpha}\]
and thus \(R_0\), given in terms of the roots, becomes known in terms of the coefficients of its quantic. And so in general, \(q\) being the multiplicity, \((q + 1)\) forms deduced from the given function of the roots will serve to determine its value as a function of the coefficients. In fact by regarding \(R_0\) as a linear function of the principal forms, it is easy to see it and all its \NFolio{S3}{183}successive secondaries (that is, second images) form a recurring series, the scale of relations being
\[R_0 - \Sigma\frac{1}{\rho}R_1 + \Sigma\frac{1}{\rho^2}R_2 - \Sigma\frac{1}{\rho^3}R_3 + \ldots = 0,\]
where \(1 : \rho\) is the ratio of any principal form to its immediate secondary. Thus \(E_0\) being given in terms of the roots and consequently \(E_1\), \(E_2\), \(\ldots\) \(E_q\), in terms of the coefficients, \(E_0\)\Sic{164} becomes known in terms of the coefficients and of the quantities \(\Sigma\frac{1}{\rho}\), \(\Sigma\frac{1}{\rho^2}\), \(\ldots\); these latter are identical with the quantities previously mentioned and furnish the simplest means of forming the equation in \(\rho\), which (if we agree to call \(\rho_1\), \(\rho_2\), \(\ldots\) \(\rho_q\) the moduli of the several principal forms \(F_1\), \(F_2\), \(\ldots\) \(F_q\), that is, the ratios of their respective second images to themselves) may be termed the modular equation for any given type\Fn{But it will be better to adhere to the previous convention and to designate the \(\rho\)'s as the principal multipliers and the equation in \(\rho\) as the principal equation.}.

It might have been useful, had I thought of it in time, and may be useful when the subject comes again under consideration, to treat a form and its second image, in which the type is restored as \emph{antecedent} and \emph{consequent}, and to describe the first image as the \emph{alternate} form to the primitive, inasmuch as we pass, by what biologists term alternate generation, from one type to the other. It has been shown, in what precedes, that the transformation by images at each second step leads back to the original type, but, contrary to what might have been supposed, does not in general imply the resuscitation of the individual form.

The theorem of reciprocity has been seen to be, in its essence, a theorem of differentiants, and ought therefore to admit of being proved by means of the necessary and sufficient partial differential equation to which differentiants are subject. This may be done as follows. If we call \(\epsilon_0\), \(\epsilon_1\), \(\epsilon_2\), \(\ldots\) \(\epsilon_r\) the successive elements to a binary quantic expressed in its customary form, so that \(\epsilon_r\) is the coefficient of the term containing \(y^r\) divested of its numerical binomial coefficient, and if we write
\[U = \frac{d}{d\alpha} + \frac{d}{d\beta} + \frac{d}{d\gamma} + \ldots,\]
where \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) are the roots of the quantic, it is very easily proved that
\[U\epsilon_r = - r\epsilon_{r-1}\FnM{en37}.\]\FnT{en37}{In fact it may easily be proved by the ordinary rule for the change of one system of independent variables into another that, if \(a_1\), \(a_2\), \(\ldots\) \(a_i\) be the roots of \((\epsilon_0,\penalty300  \epsilon_1,\penalty300  \epsilon_2,\penalty300  \ldots \epsilon_i\Qbr x,\penalty300  y)^i\), \[\Sigma\frac{d}{da} = - \sum_{q=0}^{q=i}q\epsilon_{q-1}\frac{d}{d\epsilon_q}.\]}
Let \(C\Sigma\alpha^r\beta^s\gamma^t\ldots\) be any term in a given differentiant \(F\), the indices \(r\), \(s\), \(t\), \(\ldots\) being any whatever with no condition as to their being distinct from each \NFolio{S3}{184}other, and let \(N(r,\penalty300  s,\penalty300  t,\penalty300  \ldots)\) signify the number of combinations comprised in \(\Sigma\); also let \(CN(r,\penalty300  s,\penalty300  t,\penalty300  \ldots).\epsilon_r\epsilon_s\epsilon_t\ldots\) be called the image of the term above written and \(G\) the image of \(F\), that is, the sum of the images of the several terms in \(F\); where it must be observed that the \(\epsilon\) quantities do not necessarily refer to roots the same in number or name as the roots \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\). Now suppose that we have any term, such as \(Q\Sigma\alpha^l\beta^m\gamma^n\ldots\) in \(UF\), where \(U\) refers to the given roots \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) and means \(\frac{d}{d\alpha} + \frac{d}{d\beta} + \frac{d}{d\gamma} + \ldots\). This term must arise from terms of the several forms
\[\begin{aligned} & \left.\begin{aligned} & A\Sigma\alpha^{l+1}\beta^m\gamma^n\ldots \\ & B\Sigma\alpha^l\beta^{m+1}\gamma^n\ldots \\ & C\Sigma\alpha^l\beta^m\gamma^{n+1}\ldots \end{aligned}\right\} \text{ in } F; \\ & \text{\&c. \&c. } \ldots \end{aligned}\]
corresponding to these there will be the images
\[\begin{aligned} & \left.\begin{aligned} & AN(l + 1, m, n, \ldots)\epsilon_{l+1}.\epsilon_m.\epsilon_n.\ldots \\ & BN(l, m + 1, n, \ldots)\epsilon_l.\epsilon_{m+1}.\epsilon_n.\ldots \\ & CN(l, m, n + 1, \ldots)\epsilon_l.\epsilon_m.\epsilon_{n+1}.\ldots \end{aligned}\right\} \text{ in } G, \\ & \text{\&c. \&c. } \ldots \end{aligned}\]
where \(G\) belongs to a quantic whose type is reciprocal to that of \(F\), and it is clear that the effect of operating upon \(F\) with \(U\) will be to give
\[\begin{aligned} Q = {} & A\rho N(l + 1, m, n, \ldots)(l + 1) + B\rho N(l, m + 1, n, \ldots)(m + 1) \\ & + C\rho N(l, m, n + 1, \ldots)(n + 1) + \text{\&c. } \ldots \end{aligned}\]
\(\rho\) being a number easily determinable, but which there is no occasion to express. Again if \(R\epsilon_l.\epsilon_m.\epsilon_n.\ldots\) be the correlative term in \(G\Sic{165}\), we have by virtue of the formula \(U\epsilon_r = - r\epsilon_{r-1}\), where the operator \(U\) refers to the roots of the quantic of reciprocal type,
\[\begin{aligned} (-)^wR = {} & AN(l + 1, m, n, \ldots)(l + 1) + BN(l, m + 1, n, \ldots)(m + 1) \\ & + CN(l, m, n + 1, \ldots)(n + 1) + \text{\&c. } \ldots \end{aligned}\]
Consequently, since on account of the identity \(F\Sic{166} = 0\), we must have \(Q = 0\) for every term \(Q\Sigma\alpha^l.\beta^m.\gamma^n\ldots\), we must also have \(R = \rho^{-1}Q = 0\) and therefore, this being true for all the arguments \(\epsilon_l.\epsilon_m.\epsilon_n.\ldots\), we must have \(UG = 0\). Hence, when any quantity \(F\) is a differentiant of a given quantic, its image (as defined in the text) is also a differentiant to a quantic of reciprocal type to the given one. This is the simplest method of establishing the theorem, but still the method originally employed in the note is valuable as serving to establish the important proposition that every in- or co-variant of a binary quantic is a hyperdeterminant.

I will proceed to show that for a system of two or more quantics of degrees \(i\), \(i'\), \(i''\), \(\ldots\), we may pass from a covariant of the type \([w: i,\penalty300  j; i',\penalty300  j'; i'',\penalty300  j''; \ldots]\) \NFolio{S3}{185}to one of the type \([w: j,\penalty300  i; i',\penalty300  j'; i'',\penalty300  j''; \ldots]\) by taking its image in respect to the quantic whose indices, \(i\), \(j\), are to be interchanged precisely according to the same rule as if there were no other quantic present. As regards the law of reciprocity, a combination of quantics is analogous to a mixture of gases, according to Dalton's view, each playing the part, as it were, of a vacuum in respect to the other.

Let \([w: i, j; i', j'; \ldots]\) be the type, \([w: j, i; i', j'; \ldots]\) one of the antitypes, \((\epsilon_0,\penalty300  \epsilon_1,\penalty300  \epsilon_2,\penalty300  \ldots \epsilon_j\Qbr x,\penalty300  y)^j\) the general form of the \(j\)th degree, \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) its roots when \(\epsilon_0 = 1\). Let \(\eta_r = (-)^r\epsilon_r\); then, since
\[\begin{aligned} & \Sigma\frac{d}{d\alpha}\epsilon_r = - r\epsilon_{r-1} \\ & \Sigma\frac{d}{d\alpha}\eta_r = r\eta_{r-1}. \end{aligned}\]
Let \(D\) be any differentiant of the given type, \(a\), \(b\), \(c\), \(\ldots\) the roots of the quantic of degree \(i\), \(a'\), \(b'\), \(c'\), \(\ldots\) the roots of the quantic of degree \(i'\), with the usual convention as to the leading coefficients becoming unities. Let \(\Sigma a^lb^m\ldots\), \(\Sigma a'^{l'}b'^{m'}\ldots\Sigma\ldots\) be the arguments of any term in
\[\left(\Sigma\frac{d}{d\alpha} + \Sigma\frac{d}{d\alpha'}\Sic{167} + \ldots\right)D,\]
say \(UD\), then the coefficient of the term last written will arise from operating with \(U\) upon
\[\left.\begin{aligned} & A.\Sigma a^{l+1}.b^m.\ldots\Sigma a'^{l'}b'^{m'}.\text{\&c. } \ldots \\ & + B.\Sigma a^l.b^{m+1}.\ldots\Sigma a'^{l'}b'^{m'}.\text{\&c. } \ldots \\ & + \ldots \\ & + A'\Sigma a^l.b^m.\ldots\Sigma a'^{l'+1}b'^{m'}.\text{\&c. } \ldots \\ & + B'\Sigma a^l.b^m.\ldots\Sigma a'^{l'}b'^{m'+1}.\text{\&c. } \ldots \\ & \text{\&c. } \ldots \quad \text{\&c. } \ldots \end{aligned}\right\}\]
and the value of the coefficient will be
\[\begin{aligned} & \left.\begin{aligned} & A(l + 1)N(l + 1, m, \ldots)N(l', m', \ldots)\ldots \\ & + B(m + 1)N(l, m + 1, \ldots)N(l', m', \ldots)\ldots \\ & + \ldots \\ & + A'(l' + 1)N(l, m, \ldots)N(l' + 1, m', \ldots)\ldots \\ & + B'(m' + 1)N(l, m, \ldots)N(l', m' + 1, \ldots)\ldots \\ & + \ldots \end{aligned}\right\} \\ & \div N(l, m, \ldots)N(l', m', \ldots)\ldots \end{aligned}\]
To these feeders or contributory terms will correspond, in the image,
\[\begin{aligned} & AN(l + 1, m, \ldots)\eta_{l+1}.\eta_m.\ldots\Sigma a'^{l'}.b'^{m'}.\ldots \\ & + BN(l, m + 1, \ldots)\eta_l.\eta_{m+1}.\ldots\Sigma a'^{l'}.b'^{m'}.\ldots \\ & + \ldots \\ & + A'N(l, m, \ldots)\eta_l.\eta_m.\ldots\Sigma a'^{l'+1}.b'^{m'}.\ldots \\ & + B'N(l, m, \ldots)\eta_l.\eta_m.\ldots\Sigma a'^{l'}.b'^{m'+1}.\ldots \\ & + \ldots \end{aligned}\] \NFolio{S3}{186}and it is obvious that by operating upon this with the \(U\) corresponding to its roots we shall obtain the argument \(\eta_l.\eta_m.\ldots\Sigma a'^{l'}.b'^{m'}.\text{\&c.}\ldots\) affected with the very same coefficient as that above written, except that in its denominator the factor, \(N(l, m, \ldots)\), will not appear. Hence, when \(D\) is a differentiant of the given type, its image (obtained by expressing the \(i\) set of coefficients in terms of roots and then replacing every power, \(\rho^q\), of any such root, \(\rho\), by \(\eta_q\), leaving all the other coefficients unchanged) will also be a differentiant of the type transformed by interchanging \(i\) with its conjugate \(j\)\Fn{Thus the rule of images for passing from a differentiant of a given type belonging to a single quantic to one of the opposite type is extended to the case of passing from a differentiant of a given type belonging to a system of quantics to any associated type, that is, to any type in which one or more of the numbers \(i\) chosen at discretion is or are interchanged with the corresponding numbers \(j\), and it will presently be seen that this implies the extension of the rule without any alteration from differentiants or invariants to covariants of a quantic or system of quantics. In Note A it will further be shown that for any inversions whatever (or, to speak more accurately, for any cycle of inversions leading back to the original type), although the principal multipliers change their values as the cycle of inversion changes, the \emph{principal forms themselves remain the same},---a surprising conclusion but very easily proved. In other words, however many quantics there may be in the parent system, there is never more than one single set of principal forms of derivatives to it of a given type. A cycle of arbitrarily intercalated pairs of reversals (here of successive \(i\)'s and \(j\)'s), by which a type returns to itself, comes under the category, “Verschlingung,” or “Knotting” of Gauss, Listing and Tait.}.

When there is but one quantic the effect of substituting \(\epsilon_q\) instead of \(\eta_q\) will evidently only be to introduce a common factor \((-)^w\) into each term, which is immaterial and we may accordingly in that case reflect \(\rho^q\) into \(\epsilon_q\). Of course, in the general case, if all the letters \(i\) are simultaneously interchanged with the letters \(j\), a similar conclusion follows.

As an example, let us take the two quadratics,
\[\begin{aligned} & ax^2 + 2bxy + cy^2, \\ & \alpha x^2 + 2\beta xy + \gamma y^2, \end{aligned}\]
their resultant \((a\gamma - c\alpha)^2 + 4(a\beta - b\alpha)(c\beta - b\alpha\Sic{168})\), belongs to the type \([4: 2, 2; 2, 2]\) which is its own reciprocal whichever of the interchangeable elements we permute. This resultant, treating \(a\) as unity, will be equal to
\[\begin{aligned} & (\alpha\rho_1^2 + 2\beta\rho_1 + \gamma)(\alpha\rho_2^2 + 2\beta\rho_2 + \gamma) \\ & = \alpha^2\rho_1^2\rho_2^2 + 2\beta\alpha(\rho_1^2\rho_2 + \rho_1\rho_2^2) + 4\beta^2\rho_1\rho_2 + \alpha\gamma(\rho_1^2 + \rho_2^2) + 2\beta\gamma(\rho_1 + \rho_2) + \gamma^2 \end{aligned}\]
the image of which will be
\[\alpha^2\epsilon_2^2 - 4\alpha\beta\epsilon_1\epsilon_2 + 4\beta^2\epsilon_1^2 + 2\alpha\gamma\epsilon_0\epsilon_2 - 4\beta\gamma\epsilon_0\epsilon_1 + \gamma^2\epsilon_0^2,\]
or as we may write it,
\[\alpha^2c^2 - 4\alpha\beta bc + 4\beta^2b^2 + 2\alpha\gamma ac - 4\beta\gamma ab + a^2\gamma^2,\]
which is \((c\alpha - 2b\beta + a\gamma)^2\), the square of the well known connective. Again, if we combine \(ax^3 + 3bx^2y + 3cxy^2 + dy^3\) with \(\alpha x + \beta y\), we have the invariant
\[a\beta^3 - 3b\alpha\beta^2 + 3c\alpha^2\beta - d\alpha^3, \text{ say } I,\] \NFolio{S3}{187}belonging to the type \([3: 3, 1; 1, 3]\). Write \(\alpha = 1\), \(\beta = - \rho\); this becomes
\[- a\rho^3 - 3b\rho^2 - 3c\rho - d,\]
of which an image, say \(J\), belonging to the type \([3: 3, 1; 3, 1]\),
\[a\epsilon_3 - 3b\epsilon_2 + 3c\epsilon_1 - d\epsilon_0\]
is the connective of
\[\left\{\begin{aligned} & ax^3 + 3bx^2y + 3cxy^2 + dy^3 \\ & \epsilon_0x^3 + 3\epsilon_1x^2y + 3\epsilon_2xy^2 + \epsilon_3y^3 \end{aligned}\right\}.\]
Similarly
\[(a^2d - 3abc + 2b^3)\beta^3\ldots + \ldots + (d^2a - 3dbc + 2c^3)\alpha^3,\]
say \(I\), belonging to the type \([6: 3, 3; 1, 3]\), will have for a reciprocal
\[(a^2d - 3abc + 2b^3)\epsilon_3 + \ldots(d^2a - 3dbc + 2c^3)\epsilon_0,\]
say \(J\), belonging to the type \([6: 3, 3; 3, 1]\). The graph of \(I\) will be that of Fig. 41 and the graph of \(J\), that of Fig. 42, where I use \(B\) and \(G\) (the initials of boron and gold, instead of \(Au\) for the latter) and \(H\) (the initial of hydrogen) to represent the algebraical atoms (that is quantics) of valencies (that is degrees) 3, 3, and 1 respectively. Prefixing \(\Sigma\) to the \(I\) graph and substituting \(G_1\), \(G_2\), \(G_3\), the three roots of \(G\), for \(H\), \(H'\), \(H''\) and \(B_1\), \(B_2\), \(B_3\) for \(B\), \(B'\), \(B''\) we obtain
\[\Sigma(B_1 - B_2)(B_1 - B_3)(B_2 - B_3)(B_1 - G_1)(B_2 - G_2)(B_3 - G_3),\]
which by inspection is the root representative of \(J\), and prefixing \(\Sigma\) to the \(J\) graph and substituting \(H\) for \(G\), we obtain in like manner
\[\Sigma(B_1 - B_2)^2(B_2 - B_3)(H - B_1)(H - B_3)^2,\]
as the root representative of \(I\).

It may be observed that Fig. 43 is, algebraically speaking, a pseudograph of \(J\), for its reading would give zero for the value of \(I\).

It follows as an immediate consequence from the preceding extension of the law of images to quantic-systems, that the rule for deducing the first term of the reciprocal to a covariant from that of the covariant itself by writing \(\eta_r\) for \(\alpha^r\) holds good as a rule for deducing each term of the one from the corresponding term of the other. To see this we have only to recall that every covariant to a quantic or quantic system may be regarded as an invariant of a new system containing the given quantic or system augmented by a linear quantic whose coefficients are \(y\) and \(-x\).

\ShortRule
\Head{\textsc{Note A to Appendix 2.}}
\Head{\emph{Completion of the Theory of Principal Forms.}}
In the case of a derivative from a system of \(k\) parent quantics, it at first sight would seem that since reversion (the act of forming the second image, or process, as we may term it, of double reflexion) may be effected in regard to each system of coefficients separately, the method in the text ought to \NFolio{S3}{188}furnish in general \(k\) distinct systems of principal forms, but this is a mere mirage of the understanding which disappears as soon as the question is submitted to close examination. There is always an unique set of \(\mu\) forms (\(\mu\) being the multiplicity of the type) which revert unchanged (barring a numerical multiplier) whichever system of coefficients undergoes double reflexion. But a caution is necessary for the right interpretation of this statement. \(U\), \(V\), \(W\ldots\) may be the principal forms in regard to one set of coefficients, \(\lambda U + \mu V\), \(W\ldots\), or \(\lambda U + \mu V + \nu W\ldots\), where \(\lambda\), \(\mu\), \(\nu\) are indeterminate, in regard to some other. In any such case we may still say that \(U\), \(V\), \(W\ldots\) is the principal system in regard to both sets and so in general. We have an example of this if we take any covariant to a single quantic \(Q\) and translate it into an invariant of \(Q\) and a linear form \(L\). If \(U\), \(V\), \(W\ldots\) are principal forms in respect to \(Q\), \(\lambda U + \mu V + \nu W + \ldots\) (that is the absolutely general form of the type) may be easily shown to undergo reversion in respect to \(L\) unaltered. \(U\), \(V\), \(W\ldots\) may consequently still be seen to be a principal form system in respect to \(Q\) and \(L\), as each of these quantities is unaltered by reversion in respect either to \(Q\) or to \(L\).

Suppose now a diadelphic system of which \(U\), \(V\) are the principal forms quâ one set of coefficients. Let \(R\) denote a reversion quâ this set, \(R'\) quâ some other set. Let \(RU = aU\), \(RV = bV\) and suppose \(R'U = \alpha U + \beta V\). Then
\[R'RU = a\alpha U + b\Sic{169}\beta V \text{ and } RR'U = a\alpha U + b\beta V.\]

But by the nature of the process of reversion \(RR' = R'R\); hence \(a\beta = b\beta\). If \(a = b\), every linear combination of \(U\), \(V\) is a principal form quâ \(R\). Hence the principal form quâ the \(R'\) set, is such for both sets. But if \(a\) is not equal to \(b\), we must have \(\beta = 0\). Hence \(U\) will be a principal form quâ \(R'\) as well as \(R\), and the same will be true of \(V\). For if
\[\begin{aligned} R'V &= \gamma U + \delta V \\ RR'V &= a\gamma U + b\delta V \\ R'RV &= R'bV = b\gamma U + b\delta V. \end{aligned}\]
Therefore \(a\gamma = b\gamma\) and \(\gamma = 0\). Thus \(U\), \(V\) will each of them be common as principal forms to each set. I have gone through the same somewhat tedious process of proof for triadelphic forms and with the same result. The very beautiful conclusion follows that whatever the multiplicity of a type may be and whatever number of sets of coefficients it involves, there is always \emph{a single system of principal forms} common to all the sets\Fn{Suppose there are \(k\) quantics in the parent system and that a derivative type \(\mu\) is given. Each simple inversion of a pair of permutable indices (\(i\), \(j\)) will give rise to a distinct principal equation; there will therefore be \(k\) such equations. Let \(\rho\) be a root of one of these, \(\sigma\) a root of any other. Then a principal form may be expressed as a linear function of any \(\mu\) independent special forms connected by coefficients which are rational integer functions of \(\rho\). Hence \(\sigma\) may be found as a rational function of \(\rho\); but in like manner \(\rho\) may be found as a rational function of \(\sigma\). Hence \(\rho\), \(\sigma\) must be related by an equation of the form \[A\rho\sigma + B\rho + C\sigma + D = 0,\] and thus we see that all the \(k\) principal equations are homographically related, that is, that each may be obtained from any other by a substitution of the form \[\rho = \frac{C\sigma + D}{A\sigma + B}.\] In a word, the multiplicity \(\mu\) (whatever the \emph{diversity \(k\)}) determines the number of principal forms; and the \(k\) sets of principal multipliers are given by \(k\) algebraical equations of the \(\mu\)th degree, homographically transformable into one another.}.

\NFolio{S3}{189}\Head{\textsc{Note B to Appendix 2.}}
\Head{\emph{Additional Illustrations of the Law of Reciprocity.}}
Acetic aldehyde contains two atoms of carbon, one of oxygen and four of hydrogen\Fn{I originally took chloral as the subject of this investigation, being interested in examining its algebraical constitution in consequence of having had personal experience of its use as an escharotic. But for greater simplicity I have substituted acetic-aldehyde of which chloral is a third emanant, three hydrogen atoms of the former being replaced by three of chlorine in the latter.}. It thus corresponds to the quartic covariant of a quadratic and quartic, linear and quadratic in respect to the coefficients of the first and second respectively; such a form exists algebraically (\emph{Higher Algebra}, third edition, p. 200) and may easily be proved to be monadelphic. Let us treat it as an invariant: if we were to take for its graph a triangle of which \(C\), \(C\), \(O\) were the apices and attach two atoms of hydrogen to each \(C\), the permutation-sum of the product of the differences of the connected letters is zero; this then is a pseudograph. A true graph of it is given by the figure
\[\begin{matrix} H & \cdot & C & \cdot & O & \cdot & H \\ & & : & & & & \\ H & \cdot & C & \cdot & H & & \end{matrix},\]
where each single dot between two letters means a single bond and the two dots between the upper and lower \(C\)'s stand for a pair of bonds between them. This belongs to the invariantive type \([4,\penalty300  2; 2,\penalty300  1; 1,\penalty300  4: 0]\), the complete reciprocal to which is \([2,\penalty300  4; 1,\penalty300  2; 4,\penalty300  1: 0]\). The constitution of the latter in terms of the roots is found from the above graph by writing \(O\) for \(C\), \(C\) for \(H\) and \(H\) for \(O\) and is accordingly
\[\Sigma(O - O')^2(O - C)(O - O'\Sic{170})(O' - C'')(O' - H)(H - C\Sic{171}),\]
where the factor \((O - O')^2\) may be put outside the sign of summation. We may therefore take for its graph a detached molecule of oxygen + a molecule of formic acid, which latter contains two of oxygen, one of carbon and two of hydrogen
\[\begin{matrix} H & \cdot & C & \cdot & O & \cdot & H \\ & & : & & & & \\ & & O & & & & \end{matrix}\] \NFolio{S3}{190}will be a graph of it, from which, turning \(O\) into \(C\), \(H\) into \(O\) and \(C\) into \(H\) we obtain
\[\Sigma(C - O'\Sic{172})^2(C'' - H)\Sic{173}(C''' - O')(C''' - H)(H - O)\]
as the value, in terms of its roots, of the algebraical equivalent to acetic aldehyde. The graph for formic acid, it may be noticed, exists algebraically (\emph{Higher Algebra}, p. 300).

Instead of the dissociated molecules of oxygen and formic acid, we may exhibit them combined in the graph
\[\begin{matrix} C & \cdot & O & \cdot & O & \cdot & O & \cdot & H \\ : & & & & & & & & \\ O & & & & & & & & \end{matrix}\Sic{174}\]
which will give another form to the value of the reciprocal in question, namely
\[\Sigma(C - H)^2(H - O)(H - C')(C' - C'')(C'' - C''')(C''' - O\Sic{175})\]
which, not being zero and the type being monadelphic\Fn{As an exercise the reader may satisfy himself that this type is monadelphic by the direct application of the rule for finding the multiplicity. It corresponds to a quadratic covariant of the type \([2, 4; 4, 1: 2]\), which is the same (introducing the weight \(\frac{2.4 + 4.1 - 2}{2}\) in lieu of the degree) as the type \([5: 2, 4; 4, 1]\) and has the same multiplicity \(\mu\) by the law of reciprocity as the type \([5: 4, 2; 4, 1]\), namely, the difference between the number of modes of composing 5 and of composing 4 with two of the numbers 0, 1, 2, 3, 4 and with one of a \emph{distinct} set of the same numbers. The arrangements for the weight 5 will be \[4.1: 0, 4.0: 1, 3.2: 0, 3.1: 1, 3.0: 2, 2.2: 1, 2.1: 2, 2.0: 3, 1.1: 3, 1.0: 4,\] and for the weight 4, \[4.0: 0, 3.1: 0, 3.0: 1, 2.2: 0, 2.1: 1, 2.0: 2, 1.1: 2, 1.0: 3, 0.0: 4.\] The numbers of the combinations in the two sets of arrangements are respectively 10 and 9. Hence \(\mu = 10 - 9 = 1\), or the type is monadelphic. The same result of course follows from the known fundamental scale for a quadro-biquadratic system.}, must be in a pure numerical ratio to the sum above written.

Chemistry has the same quickening and suggestive influence upon the algebraist as a visit to the Royal Academy, or the old masters may be supposed to have on a Browning or a Tennyson. Indeed it seems to me that an exact homology exists between painting and poetry on the one hand and modern chemistry and modern algebra on the other. In poetry and algebra we have the pure idea elaborated and expressed through the vehicle of language, in painting and chemistry the idea enveloped in matter, depending in part on manual processes and the resources of art for its due manifestation.

A peculiar case might possibly arise in applying the theory of principal forms to a self-reciprocal type \([w: i, i]\) which it is proper to mention. For greater simplicity suppose the type to be diadelphic and let \(M\), \(N\) be forms of the type which satisfy the equations
\[IM = \rho M, \quad IN = \rho'N;\] \NFolio{S3}{191}the \(M\) and \(N\) have tacitly been defined to be the principal forms for such a type. Now in general this definition merges into and is coincident with the definition of principal forms for the general case, namely, that \(I^2M\) and \(I^2N\) must be multiples of \(M\) and \(N\) and the latter condition might be substituted for the former. But this is not always true, for if \(\rho + \rho' = 0\), we shall have
\[I^2M = \rho^2M, \quad I^2N = \rho^2N,\]
and consequently,
\[I^2(M + \lambda N) = \rho^2(M + \lambda N),\]
so that if we were to follow the general definition the principal forms might become indeterminate, whereas by following the definition special to the self-reciprocal case they are determinate. Thus for example, suppose that \(P\), \(Q\), two particular forms of the type, satisfy the equations
\[IP = \rho Q, \quad IQ = \sigma P;\]
the principal forms will then be
\[\surd(\sigma)P + \surd(\rho)Q \text{ and } \surd(\sigma)P - \surd(\rho)Q,\]
and the two principal multipliers become \(\surd(\rho\sigma)\) and \(-\surd(\rho\sigma)\), so that the principal forms according to the general definition would be indeterminate, but according to the definition proper to self-reciprocal forms strictly determinate.

Let us, as a final example of self-reciprocal type, consider the type \([10: 5, 5]\) which is the same as \([5, 5: 5]\) and corresponds to the covariant of the fifth order in the coefficients and of the fifth degree in the variables to a quintic. This is diadelphic, as may be found by consulting the table of irreducible forms for the quintic, which will show that it can arise only from the multiplication of the parent quantic itself by its quartinvariant or from that of the quadratic quadricovariant by the cubic cubo-covariant or from a linear combination of the two products. But without this, the same conclusion may be arrived at by direct calculation of the value of \((10: 5, 5) - (9: 5, 5)\) and the multiplicity will be found to be \(18 - 16\), or 2 as premised. Let us take as our special forms,
\[\begin{aligned} P = {} & (ae - 4bd + 3c^2)(ace + 2bcd - ad^2 - c^3 - b^2e), \\ Q = {} & a(a^2f^2 - 10abef + 4acdf + 16ace^2 - 12ad^2e + 16b^2df + 9b^2e^2 - 12bc^2f \\ & - 76bcde + 48bd^3 + 48c^3e - 32c^2d^2), \end{aligned}\]
where \(\frac{Q}{a}\) is the quartinvariant \(J\) given by Salmon, p. 207 (third edition), being in fact the discriminant of the quadricovariant whose root-differentiant is \(ae - 4bd + 3c^2\). Call \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\epsilon\) the five roots of the quintic and make \(a = 1\). \(Q\) contains the term \(f^2\) which is the image of \(\alpha^5\beta^5\) which can only arise from combinations of the coefficients into which \(d\), \(e\), \(f\) none of them enter. But all the terms of \(Q\) contain \(d\), \(e\), or \(f\), moreover \(P\) has no term containing \(f^2\), therefore \(IQ\) does not contain \(Q\) but is simply a multiple of \(P\). Again \(ce^2\), which enters into \(P\), is the image of combinations of the form \NFolio{S3}{192}\(\alpha^2\beta^4\gamma^4\), and the only term in \(Q\) which can give rise to such combinations is \(-32c^2d^2\), or
\[- \frac{32}{10^4}(\Sigma\alpha\beta)^2(\Sigma\alpha\beta\gamma)^2,\]
and each such combination will have unity for its coefficient and their number is 30. Hence
\[IQ = - \frac{30.32}{10000}P = - \frac{12}{125}P.\]
Again, \(Q\) contains \(-10bef\), and \(bef\) is the image of such root-combinations as \(\alpha^5\beta^4\gamma\) (60 in number) the only terms in \(P\) capable of producing which are \(10bc^3d\) and \(-3c^5\) or \(\frac{1}{5000}\Sigma\alpha(\Sigma\alpha\beta)^3\Sigma\alpha\beta\gamma - \frac{3}{100000}(\Sigma\alpha\beta)^5\). And \(bef\) does not appear in \(P\), hence one part of \(IP\) will be
\[\left(\frac{60}{-50000} + \frac{3.5.60}{1000000}\right)Q, \quad \text{ or } - \frac{3}{10000}Q.\]
Again, \(ce^2\) is the image of such combinations as \(\alpha^4\beta^4\gamma^2\) (30 in number) and the only terms in \(P\) giving rise to such are \(-3c^5 - 8b^2cd^2 + 10bc^3d - 3c^2d^2\); \(-3c^5\) is \(- \frac{3}{100000}(\Sigma\alpha\beta)^5\) and will give rise to \(- \frac{3.20.30}{100000}ce^2\) in \(IP\); \(-8b^2cd^2\) is \(- \frac{8}{25000}(\Sigma\alpha)^2(\Sigma\alpha\beta)(\Sigma\alpha\beta\gamma)^2\) and will give rise to \(- \frac{2.8.30}{25000}ce^2\) in \(IP\); \(10bc^3d\) is \(\frac{10}{50000}\Sigma\alpha(\Sigma\alpha\beta)^3\Sigma\alpha\beta\gamma\) and will give rise to \(\frac{7.10.30}{50000}ce^2\) in \(IP\); \(-3c^2d^2\) is \(- \frac{3}{10000}(\Sigma\alpha\beta)^2(\Sigma\alpha\beta\gamma)^2\) and will give rise to \(- \frac{3.30}{10000}ce^2\) in \(IP\). Hence the total coefficient of \(ce^2\) in \(IP\) is
\[- \frac{9}{500} - \frac{12}{625} + \frac{21}{500} - \frac{9}{1000} = \frac{-90 - 96 + 210 - 45}{5000} = - \frac{21}{5000},\]
and consequently, since \(P\) contains the term \(ce^2\) and \(Q\) the term \(16ce^2\), if \(IP = \theta P - \frac{3}{10000}Q\),
\[\theta - \frac{3.16}{10000} = - \frac{21}{5000}, \text{ so that } \theta = \frac{3}{5000},\]
and therefore
\[IP = \frac{3}{5000}P - \frac{3}{10000}Q,\]
and thus the equation for finding the principal multipliers \(\rho\) is
\[\begin{vmatrix} \frac{3}{5000} - \rho, & - \frac{3}{10000} \\ - \frac{12}{125}, & - \rho, \end{vmatrix} = 0,\]
or, if
\[\rho = \frac{3\sigma}{10000}, \quad \begin{vmatrix} 2 - \sigma, & -1 \\ -320, & -\sigma \end{vmatrix} = 0.\] \NFolio{S3}{193}Thus \(\sigma^2-2\sigma-320=0\), the roots of which are irrational. I have thought it advisable to set out the work in this example with some explicitness in order to remove an impression that might otherwise arise from the examples which precede, that the principal multipliers and consequently the principal forms, for self-reciprocal types, necessarily contain only rational numbers.

The work is very much longer for the case of non-self-reciprocal types. The simplest example of such that presents itself to my mind is that of the sextinvariant of a quartic and the quartinvariant of a sextic, for either of which the type is diadelphic. The discussion of this case forms the subject of the annexed Note, for all the calculations of which I am indebted to the labour and skill of Mr F. Franklin, Fellow of Johns Hopkins University. For the sake of brevity the steps of the work have been suppressed and only the final results set out.

\ShortRule
\Head{\textsc{Note C to Appendix 2.}}
\Head{\emph{On the Principal Forms of the General Sextinvariant to a Quartic and Quartinvariant to a Sextic.}}
Let
\[L = (ae-4bd+3c^2)^3 = \left[\frac{1}{2^3.3}\Sigma(\alpha-\beta)^2(\gamma-\delta)^2\right]^3,\]
\[\begin{aligned} M = \begin{vmatrix} a, & b, & c \\ b, & c, & d \\ c, & d, & e \end{vmatrix}^2 &= (ace+2bcd-ad^2-b^2e-c^3)^2 \\ &= \left[\frac{1}{2^4.3^3}\Sigma(\alpha-\beta)^2(\gamma-\delta)^2(\alpha-\gamma)(\beta-\delta)\right]^2, \end{aligned}\]
\[P = (ag-6bf+15ce-10d^2)^2 = \left[-\frac{1}{2^4.3.5}\Sigma(\alpha-\beta)^2(\gamma-\delta)^2(\epsilon-\phi)^2\right]^2,\]
\[\begin{aligned} & Q\FnM{en38} = \begin{vmatrix} a, & b, & c, & d \\ b, & c, & d, & e \\ c, & d, & e, & f \\ d, & e, & f, & g \end{vmatrix} = \left\{\begin{aligned} & aceg-acf^2-ad^2g+2adef \\ & -ae^3-b^2eg+b^2f^2+2bcdg \\ & -2bcef-2bd^2f+2bde^2-c^3g \\ & +2c^2df+c^2e^2-3cd^2e+d^4 \end{aligned}\right. \\ & = \frac{1}{2^5.3^3.5^3}\Sigma(\alpha-\beta)^4(\gamma-\delta)^4(\epsilon-\phi)^4 - \frac{71}{2^{10}.3^4.5^4}\left[\Sigma(\alpha-\beta)^2(\gamma-\delta)^2(\epsilon-\phi)^2\right]^2. \end{aligned}\]\FnT{en38}{M. Faà de Bruno, in the tables at the end of his \emph{Théorie des Formes Binaires}, designates \(Q\) and \(\Sigma(\alpha-\beta)^4(\gamma-\delta)^4(\epsilon-\phi)^4\) by the same symbol \(I_4\); a misleading circumstance which gave rise in this instance, and might in others to a large amount of useless labour. As can easily be seen from the above, the true value of \(\Sigma(\alpha-\beta)^4(\gamma-\delta)^4(\epsilon-\phi)^4\) is \[\begin{aligned} 120(71P+900Q) = 120(&71a^2g^2-852abfg+3030aceg-900b^2eg-2320ad^2g+1800bcdg-900c^3g \\ &-900acf^2+3456b^2f^2+1800adef-14580bcef+6720bd^2f+1800c^2df-900ae^3+1800bde^2 \\ &+16875c^2e^2-24000cd^2e+8000d^4). \end{aligned}\] It should also be observed that in the expression for \(Q\) (the catalecticant) given in the same table, the signs of the terms \(-2bd^2f+2bde^2\) have been interchanged.} \NFolio{S3}{194}Then
\[\begin{aligned} IL &= \frac{P - 6Q}{2^5 \cdot 3^2}, \quad & IM &= \frac{P - 33Q}{6^5}, \\ IP &= \frac{L + 2M}{2^4 \cdot 5}, \quad & IQ &= \frac{9L - 142M}{2^6 \cdot 3^2 \cdot 5^3}, \\ I^2L &= \frac{7614L + 23868M}{2^{11} \cdot 3^6 \cdot 5^3}, \quad & I^2M &= \frac{201L + 2162M}{2^{11} \cdot 3^6 \cdot 5^3}. \end{aligned}\]
In order that \(\lambda L + \mu M\) shall be a principal form we must have
\[\begin{aligned} & (7614 - 2^{11} \cdot 3^6 \cdot 5^3\rho)\lambda + 201\mu = 0, \\ & 23868\lambda + (2162 - 2^{11} \cdot 3^6 \cdot 5^3\rho)\mu = 0, \\ & \begin{vmatrix} 7614 - 2^{11} \cdot 3^6 \cdot 5^3\rho, & 201 \\ 23868, & 2162 - 2^{11} \cdot 3^6 \cdot 5^3\rho \end{vmatrix} = 0, \end{aligned}\]
or, putting \(\sigma = 2^8 \cdot 3^6 \cdot 5^3\rho\),
\[\sigma^2 - 1222\sigma + 182250 = 0,\]
where it may perhaps be worth noticing that the last term is \(2 \cdot 3^6 \cdot 5^3\) and the coefficient of the second term \(2 \cdot 13 \cdot 47\). We obtain from this equation
\[\rho = \frac{611 \pm \surd(191071)}{2^8 \cdot 3^6 \cdot 5^3}\FnM{en39}.\]\FnT{en39}{The number under the radical sign is, I believe, a prime number, but I have not within reach the tables necessary for verifying this. Professor Newcomb, by an exceedingly ingenious combination of a table of squares with Crelle's table of multipliers (a real stroke of genius), was able to ascertain by an inspection (the work of a few minutes) that 191071, if not a prime number, must contain a factor not greater than a certain moderate sized integer (137 if my memory serves me right) which reduces the trials necessary to be made to a very small compass.}
The principal forms in \(L\) and \(M\) will then be found to be
\[201L + \{-2726 + 8\surd(191071)\}M, \quad 201L + \{-2726 - 8\surd(191071)\}M;\]
and those in \(P\) and \(Q\)
\[101P + \{-11436 + 24\surd(191071)\}Q, \quad 101P + \{-11436 - 24\surd(191071)\}Q.\]
Or, if we please, the principal forms in the two cases may be taken as the factors of
\[201L^2 - 5452LM - 23868M^2 \text{ and } 101P^2 - 22872PQ + 205200Q^2\]
respectively\Fn{These are reducible to \[(201, 68\Sic{176}, -60800\Qbr L', M)^2, (101, -23, -1089667\Qbr P', Q)^2, \text{ where } L' = L - 14M, P' = P - 113Q.\]}. The question, what reduced quadratic forms can appear in the theory of diadelphic types, may one day or another become the subject of \emph{à priori} investigation and form a new connecting link between the Calculus of Invariants and the Theory of Numbers. The linear functions of \(L\) and \(M\) and of \(P\) and \(Q\), corresponding to the reduced forms of the above expressions might perhaps be termed the principal \emph{rational} forms of the two types respectively.

\NFolio{S3}{195}It may be well to notice that if \(I^2U = \rho U\), then \(I^2 \cdot IU = I \cdot I^2U = \rho IU\), and consequently the principal forms for two reciprocal types are images respectively of one another, and the principal multipliers are the same for the two systems.

\ShortRule
\Head{\textsc{Note D to Appendix 2.}}
\Head{\emph{On the Probable Relation of the Skew Invariants of Binary Quintics and Sextics to one another and to the Skew Invariant of the same Weight of the Binary Nonic.}}
The law of reciprocity extended, as it has already been in these pages, to systems of quantics, admits of an additional important generalization.

We know that Regnault's law of substitution holds good for algebraical forms, and in fact when transferred to the algebraical sphere becomes identical with the method which I believe I was the first to employ (now familiar to algebraists through the use made of it by Professors Clebsch and Gordan) to which I gave the name of emanation (Faà de Bruno, p. 198).

The principle, stated in chemico-algebraical language, is that in algebraical compounds any number of atoms of a given valence may be replaced by the same number of \emph{new} equi-valent atoms. [In algebra it is essential to lay a peculiar stress on the word \emph{new}; for if the substituted atoms should be homonymous with the remaining atoms, there is a possibility of the transformed compound reducing to zero. As for instance in the algebraical compound \(ab' - a'b\) (the representative, say, of potassic iodide), if the atom of potassium should be changed into another of iodine (or \emph{vice versa}), the compound, viewed algebraically, would disappear.]

The law of reciprocity as I have previously given it, translated into chemico-algebraical language amounts to saying that the total number of atoms of one kind (say \(m\) \(n\)-valent of one kind) may be replaced by \(n\) \(m\)-valent atoms of another kind; but by applying the rule of substitution first and then that of reciprocity we may see that the condition of \emph{totality} may be done away with and the proposition reduced to the simplified form that in any algebraical compound \emph{\(m\) \(n\)-valent atoms may be replaced by \(n\) \(m\)-valent ones.} Whether this law has any application in the chemical sphere, I must leave to chemists to determine.

In addition to the well known fact that a quintic possesses an invariant of the 18th order, and a sextic one of the 15th order, having obtained a complete scheme of the irreducible invariants for the binary quantic of the 10th degree, I was put in possession of the new fact that this last form \NFolio{S3}{196}possesses an invariant of the 9th order and consequently that the nonic possesses an invariant of the 10th order\Fn{I have calculated, with the kind assistance of Mr Halsted, the expression in its canonical form of the generating function to a binary quantic of the 10th degree. The coefficient of \(t^m\) in this fraction developed, represents the number of parameters in the general invariant of the \(m\)th order of the given decadic. Its denominator is \[(1 - t^2)(1 - t^4)(1 - t^6)^2(1 - t^8)(1 - t^9)(1 - t^{10})(1 - t^{14})\] and its numerator is the rational integer function \[1 + 2t^6 + \ldots + 2t^{42} + t^{48},\] the successive coefficients being \[\begin{gathered} 1, 0, 0, 0, 0, 0, 2, 0, 4, 2, 7, 6, 15, 13, 16, 25, 22, 31, 34, 40, 41, 47, 46, 49, 48, 49, 46, 47, 41, 40, \\ 34, 31, 22, 25, 16, 13, 15, 6, 7, 2, 4, 0, 2, 0, 0, 0, 0, 0, 1, \end{gathered}\] showing that the primary fundamental invariants are of the orders 2, 4, 6, 6, 8, 9, 10, 14, and that (by the law of “Tamisage” \emph{anglice} siftage) the secondary (or as they might be better termed the auxiliary) ones are of the orders 6, 8, 9, 10, 11, 12, 13, 14, 15, 17 taken 2, 4, 2, 7, 6, 12, 13, 18, 21, 11 times respectively. Any other invariant of the decadic can be represented as a linear function of a limited number of combinations of the secondaries, having for its coefficients some combination of powers of the primaries.\NPar Suppose that the same numerical order occurs among the primaries and secondaries, as for example 6, which occurs twice among the former and twice among the latter. This will indicate in the first place that, calling \(A\) and \(B\) the quadric and quartic invariants, the general sextic one will be of the form \[\lambda A^3 + \mu AB + \nu_1Q_1 + \nu_2Q_2 + \nu_3Q_3 + \nu_4Q_4\] and that any two independent special values of \(\nu_1Q_1 + \nu_2Q_2 + \nu_3Q_3 + \nu_4Q_4\) may be taken as primaries and any other independent two as secondaries, and so in general; I mention this to prevent the false suggestion, which might otherwise arise, that the secondaries and primaries are different in internal constitution. This remark receives a beautiful illustration in an algebraical theory (recently developed by me) of chemical isomerism, which gives rise to a generating function precisely similar in character to that applicable to in- and co-variants and is subject to a similar law of interpretation, graphs taking the place of algebraical forms, and atomicules and the numbers of grouped atoms, of degrees and orders.}.

Now the weight of each of these skew invariants is the same number 45, and I was thus led to suspect that they coexisted in virtue of some secret connexion. What that connexion is I think that I am now (very unexpectedly) in a position to explain and to show (with a high degree of probability) how the values of these three invariants may be actually deduced and calculated from one another. This follows as a consequence of the combined laws of reciprocity and substitution otherwise called emanation. For suppose we have an invariant of a quantic of the \(m\)th degree, of the order \(np\) in the coefficients. By the principle of emanation we may transform this into an invariant to a system of \(n\) quantics, each of the degree \(m\) and of the order \(p\) in each set of coefficients, and by the generalized law of reciprocity this may be again transformed into an invariant to a system of \(n\) quantics, each of degree \(p\) and of the order \(m\) in each set of coefficients. If now finally these \(n\) quantics be all made identical with one another, then the transformed invariant, \emph{provided it does not vanish}, becomes an invariant of the order \(mn\) to a single quantic of the degree \(p\), and accordingly we may pass in certain \NFolio{S3}{197}cases from the type \([m, np: 0]\) to the type \([p, mn: 0]\). So in all probability we may pass from the type \([5, 18: 0]\) to the type \([6, 15: 0]\) and to the type \([9, 10: 0]\). As there is only one invariant of the type \([6, 15: 0]\), or of the type \([9, 10: 0]\), it follows that, if the passage from type to type is real and not nugatory, the three invariants of these second types may be deduced, any one from any other, by the explicit processes above described. There is nothing at all doubtful in the course of the transformation except what arises from the possibility that in the last step of it the effect of rendering identical the different sets of coefficients---that is of finding the counter-emanant, so to say, of the invariant containing \(n\) sets of variables---may be to render the whole expression null. This of course would happen if we attempted to pass from the type \([5, 18: 0]\) to the type \([3, 30: 0]\), or to the type \([2, 45: 0]\), which we know are void of forms. But there is no reason why we should expect this to happen when we pass from the given type to other types known to contain one or more forms. It would require no impracticable amount of labour to actually verify the fact of the transformation being effectual between the skew invariants of the sextic and quintic forms. The survival of a \emph{single} known term in either of them, in the process of attempting to deduce it from the other, would be sufficient to establish the effectualness of the method, and that it will be found to be effectual, for reasons too long to dwell upon here, I scarcely entertain a doubt. The process to be employed may be summarily comprehended under the three rubrics of diversification, reciprocation and unification. The first is one of differentiation alone; the second involves the expansion of functions of the coefficients of an equation in terms of roots and the substitution of \(\eta_i\) for \(\alpha^i\); the third consists merely in replacing distinct sets of letters (\(\eta\)) by a single set. In practice the two latter processes would be of course combined into one. It will be instructive to consider some simple example of this method of transformation of types.

Let us take \((ac - b^2)^3\) regarded as belonging to the type \([2, 6: 0]\). I shall show how to pass from this to a form of the type \([3, 4: 0]\). Taking a third emanant of the given form, that is the result of the operation upon it of \(\frac{1}{1 \cdot 2 \cdot 3}(a'\delta_a + b'\delta_b\Sic{177})^3\), we obtain
\[(ac' + a'c - 2bb')^3 + 2(ac - b^2)(a'c' - b'^2)(ac' + a'c - 2bb').\]
Let us call \(\alpha\), \(\beta\), \(\alpha'\), \(\beta'\) the roots of the two forms \([1, b, c]\), \([1, b', c']\) respectively; then the emanant last found (multiplied by 8) becomes
\[\begin{aligned} & (2\alpha\beta + 2\alpha'\beta' - \alpha\alpha' - \alpha\beta' - \beta\alpha' - \beta\beta') \\ & \{(2\alpha\beta + 2\alpha'\beta' - \alpha\alpha' - \alpha\beta' - \beta\alpha' - \beta\beta')^2 + (\alpha - \beta)^2 \cdot (\alpha' - \beta')^2\}. \end{aligned}\]
After performing all the multiplications and introducing the zero powers \NFolio{S3}{198}of \(\alpha\), \(\alpha'\), \(\beta\), \(\beta'\) in such terms as do not contain one or more of these letters, all that remains is to substitute
\[\begin{aligned} \alpha^0 &= \alpha'^0 = \beta^0 = \beta'^0 = a, \\ \alpha &= \alpha' = \beta = \beta' = - b, \\ \alpha^2 &= \alpha'^2 = \beta^2 = \beta'^2 = c, \\ \alpha^3 &= \alpha'^3 = \beta^3 = \beta'^3 = - d, \end{aligned}\]
the letters \(a\), \(b\), \(c\), \(d\) for greater simplicity being used instead of \(\epsilon_0\), \(\epsilon_1\), \(\epsilon_2\), \(\epsilon_3\), that is \(\eta_0\), \(-\eta_1\), \(\eta_2\), \(-\eta_3\). The result will not vanish. To show this consider the group of terms which change into \(a^2d^2\). These are the binary combinations of \(\alpha^3\), \(\alpha'^3\), \(\beta^3\), \(\beta'^3\). \(2\alpha\beta\) and \(2\alpha'\beta'\) in the first factor give rise to \(8\alpha^3\beta^3\), \(8\alpha'^3\beta'^3\) and the remaining four terms to \(-2\alpha^3\alpha'^3\), \(-2\alpha^3\beta'^3\), \(-2\beta^3\alpha'^3\), \(-2\beta^3\beta'^3\) respectively. Hence the term \(a^2d^2\) will survive with the multiplier \(8 + 8 - 2 - 2 - 2 - 2\), that is, 8. So again the only terms introducing \(ac^3\) will be the ternary combinations of \(\alpha^2\), \(\alpha'^2\), \(\beta^2\), \(\beta'^2\). \(2\alpha\beta\) and \(2\alpha'\beta'\) will be found to produce as many positive as negative terms of this kind, but \(-\alpha\alpha'\) will produce \(4\alpha^2\alpha'^2\beta^2 + 4\alpha^2\beta^2\Sic{178}\beta'^2\), giving rise to \(8ac^3\), and as the same will be true for \(-\alpha\beta'\), \(-\beta\alpha'\), \(-\beta\beta'\), we see that \(32ac^3\) will emerge in the result. Hence the given invariant becomes converted into
\[(a^2d^2 + 4ac^3 + \ldots),\]
that is the discriminant of the cubic whose type is \([3, 4: 0]\) as was to be shown.

I think it is little doubtful that wherever there exist forms contained under each of two types, the product of whose rank and order is identical, we may pass from the one to the other by means of the combined processes of emanation and reciprocation, as in the foregoing example\Fn{Call \[(b^2 - ac)^3 = A, \quad a^2d^2 + 4ac^3 + \ldots = B, \quad a'\delta_a + b'\delta_b + c'\delta_c = E, \quad a\delta_{a'} + b\delta_{b'} + c\delta_{c'} + d\delta_{d'} = H^{-1}.\] Then it follows from the text that \[B = \frac{1}{12}H^{-2}IE^3A,\] where it may be observed that \(E^3A\) is diadelphic, for it will be proved that \((6: 3, 2; 3, 2) = 16\), and \((5: 3, 2; 3, 2) = 14\), so that any form whatever coming under the same type as \(E^3A\) is a linear function of \((ac' + a'c - 2bb')^3\) and \((ac' + a'c - 2bb')(ac - b^2)(a'c' - b'^2)\), say \(L\) and \(M\) (whose difference, \(L - M\), is \(\frac{1}{6}E^3A\)), and operated on by \(H^{-2}I\) would produce a multiple of \(B\) (whose type is monadelphic) with the sole exception of \(\lambda L - 2\mu M\), the result of operating upon which would be zero. Similarly we may see that in any given case the chances are infinitely in favour of the expectation that the process will \emph{not} be nugatory by which it has been shown we may pass from one known type \([m, np: 0]\) to another known one \([p, nm: 0]\).}. [The case is much the same as with transvection. That process may produce a null form, but any actually existent form may be produced by it and exhibited as a transvect.] To pass from Hermite's to Cayley's skew form, we must first by emanation change \([5, 18: 0]\) into \([5,\penalty300  6; 5,\penalty300  6; 5,\penalty300  6: 0]\) and then this latter into \([6, 15: 0]\); by means of the process last exemplified.

\ShortRule
\NFolio{S3}{199}\Head{APPENDIX 3.}
\Head{\textsc{On Clebsch's Theory of the “Einfachstes System associirter Formen”} (\emph{vide Binären Formen, p.} 330) \textsc{and its Generalization.}}
Let \((a,\penalty300  b,\penalty300  c,\penalty300  \ldots k,\penalty300  l\Qbr x,\penalty300  y)^n\) be any binary quantic. Let the provector symbol \((l\delta_k + 2k\delta_h + 3h\delta_g + \ldots)\) be denoted by \(\Omega\), and the revector symbol \((a\delta_b + 2b\delta_c + 3c\delta_d + \ldots)\) by \(\mho\). Let \(Q_{2i}\) represent the quadrinvariant of the above form when \(n = 2i\). Now let \(\Omega\) and \(\mho\) be made to comprise the \(2i + 1\) letters \(a\), \(b\), \(c\), \(\ldots\) \(l\), \(m\); then \(a\Omega Q_{2i} - 2bQ_{2i}\)\Fn{For by a well-known formula if \(D\) is a differentiant in \(x\) of the type \([w: i, j]\), \[\mho\Omega D = (ij - 2w)D.\] Consequently when \(Q_{2i}\) is regarded as a differentiant in \(x\) of the type \([2i: 2i + 1, 2]\) \[\mho\Omega Q_{2i} = Q_{2i}\Sic{179} \text{ also } \mho Q_{2i} = 0 \text{ and } \mho b = a.\] Hence \[\mho(a\Omega Q_{2i} - 2bQ_{2i}) = 0.\]} will be nullified by the operation of \(\mho\) and will therefore be a cubinvariant for the case of \(n = 2i + 1\), which we may call \(Q_{2i+1}\). Also let \(Q_0 = a\); then \(Q_0\), \(Q_1\), \(Q_2\), \(\ldots\) \(Q_\mu\) will be differentiants to all binary quantics of degree equal to or greater than \(\mu\). The above I call basic differentiants. Their distinguishing characteristic is that the highest letter in each of them enters into it only in the first degree multiplied by \(a\) or by \(a^2\) and by no other letter. Now let \(D\) be any given differentiant of degree \(\mu\) and for the moment make \(a = 1\). Then it is obvious that \(D\) may be expressed---by means of successive substitutions of its ultimate, its penultimate, its antepenultimate, etc. letters up to \(c\) inclusive, in terms of the corresponding basic differentiants and the anterior letters,---as a rational integer function of \(Q_1\), \(Q_2\), \(\ldots\) \(Q_\mu\), \(b\); or, restoring to \(a\) its general value, will be a rational integer function of \(Q_0\), \(Q_1\), \(Q_2\), \(\ldots\) \(Q_\mu\), \(b\), say \(F\), divided by a power of \(a\). But I say that \(b\) will have disappeared in the process. For \(\mho D = 0\); and \(\mho Q_0 = 0\), \(\mho Q_1 = 0 \ldots \mho Q_\mu = 0\). Hence, regarding each \(Q\) as a constant, \(\left(a\frac{d}{db}\right)F = 0\), or \(F\) does not contain \(b\).

Again, suppose we take a system of two quantics and let \(Q_0\), \(Q_1\), \(\ldots\) \(Q_\mu\) be the basic differentiants of the one, \(Q_0'\), \(Q_1'\), \(\ldots\) \(Q_\nu'\) of the other, and let \(D\) be any differentiant of the system. Then by the same method as before we shall find
\[D = \frac{F(Q_0, Q_2 \ldots Q_\mu : Q_0', Q_2' \ldots Q_\nu' : b, b')}{a^m \cdot a'^n}.\]
Also each \(Q\) will be nullified by \(\mho\), and each \(Q'\) by \(\mho'\), and therefore each \(Q\) and \(Q'\) as well as \(D\) will be nullified by the operator \(\mho + \mho'\). Hence we shall have
\[\left(a\frac{d}{db} + a'\frac{d}{db'}\right)F = 0,\]
or
\[F = \phi(ab' - a'b),\] \NFolio{S3}{200}\(\phi\) being a rational integral form of function. In like manner for a system of three quantics, regarding the several sets of its basic differentiants as constant, we shall have
\[F = \phi(ab' - a'b : ac' - a'c : bc' - b'c),\]
where \(\phi\) is a rational integral form of function, or
\[F = \psi(ab' - a'b : ac' - a'c : a, a'),\]
and so in general. Hence, remembering that any relation between differentiants must continue to subsist between the covariants of which they are the roots, and now, understanding by base forms the complete covariants of which the basic coefficients are the roots, we may pass from differentiants to in- or co-variants and obtain the following theorems.

(1) For a single quantic of degree \(i\), any in- or co-variant is expressible by a fraction whose numerator is a rational integer function of its \(i\) base forms and whose denominator is a power of the quantic. This is Clebsch's theorem.

(2) For a system of quantics, any in- or co-variant is expressible by a fraction whose numerator is a rational integer function of the separate base forms of its several quantics and of any complete system of \((\mu - 1)\) independent Jacobians of the quantics taken in pairs, and whose denominator is a product of powers of the quantics of the system.

Also it will be observed that these theorems will continue to subsist when the base forms have for their roots in lieu of the basic differentiants, as above defined, any ascending scale of differentiants in which the letters enter successively one at a time and each letter on its first appearance figures only in the first degree and combined exclusively with powers of \(a\).

On the theory of basic forms may be grounded a method for obtaining, \emph{in propriâ personâ}, the fundamental in- and co-variants to a quantic or system of quantics in regular succession, by a process which continues so long as there are many\Sic{180} more to be elicited and comes to a self-manifesting end as soon as the last irreducible form has been obtained, like an air pump that refuses to act as soon as the exhaustion has become complete. In a word, the cataloguing of the irreducible in- or co-variants is transferred to the province of, and becomes a problem in, ordinary algebra.

I have previously observed that any expression which represents a differentiant in regard to a quantic of a given degree necessarily does the same for quantics of all higher degrees. And I may take this occasion to remark, or to repeat, that a differentiant may be irreducible in respect to the quantic of minimum degree to which it can be referred, and yet not so for quantics of higher degrees. Thus, if we take the expression
\[a^2d^2 + 4ac^3 + 4db^3 - 3b^2c^2 - 6abcd,\] \NFolio{S3}{201}this referred to a cubic is irreducible (as is well known), but regarded as a differentiant of a quartic or higher degreed quantic, is reducible, being in fact identical with
\[(ac - b^2)(ae - 4bd + 3c^2) - a\begin{vmatrix} a, & b, & c \\ b, & c, & d \\ c, & d, & e \end{vmatrix}.\]

Let us suppose a linear function \(yu - xv\) combined with a quantic into a system. Then it follows as a corollary from (2) at, that if the quantic belongs to the form \((a,\penalty300  b,\penalty300  c,\penalty300  \ldots l\Qbr u,\penalty300  v)^i\), or say more simply to the form \([a,\penalty300  b,\penalty300  c,\penalty300  \ldots l]\) any covariant of such quantic multiplied by a suitable power of \(a\) will be a function of \(y\), \(ax + by\) and of the differentiants, or in a word, every covariant of the quantic expressed as a function of \(x\Sic{181}\) and \(ax + by\) will have no coefficients but what are differentiants, or to use Professor Cayley's term, semi-invariants. Thus, for example, the Hessian of the cubic \((a,\penalty300  b,\penalty300  c,\penalty300  d\Qbr x,\penalty300  y)^3\) may be put under the form
\[\frac{1}{a^2}\left\{(ac - b^2)(ax + by)^2 + (a^2d - 3abc + 2b^3)(ax + by)y + (a\Sic{182}c - b^2)^2y^2\right\}.\]
So it will be found that the Hessian of the quintic, namely
\[(ae - 4bc\Sic{183} + 3c^2)x^2 + (af - 3be + 2cd)xy + (bf - 4cd\Sic{184} + 3d^2)y^2\]
on writing \(ax + by = X\), becomes
\[\begin{aligned} & \frac{1}{a^2}\Big\{(ae - 4bc\Sic{185} + 3c^2)X^2 + (a^2f - 5abe + 2acd + 8b^2d - 6bc^2)Xy \\ & - \left[(ac - b^2)(ae - 4bd + 3c^2) + 3a(ace + 2bcd - ad^2 - b^2e - c^3)\right]y^2\Big\}, \end{aligned}\]
where all the coefficients are semi-invariants-in-\(x\), the second coefficient being one of the basic differentiants and the latter part of the third coefficient, the catalecticant
\[\begin{vmatrix} a, & b, & c \\ b, & c, & d \\ c, & d, & e \end{vmatrix},\]
and so more generally, it may be shown to follow from (2), that if there be any number of binary quantics
\[[a, b, c \ldots], \quad [a', b', c', \ldots], \quad [a'', b'', c'', \ldots],\]
every covariant of such system, expressed as a function of \(y\) and of \emph{any one} of the quantics
\[ax + by, \quad a'x + b'y, \quad \ldots\]
\emph{chosen at will}, has differentiants-in-\(x\) exclusively for its coefficients.

It is easy to express the base-covariants in terms of the roots. Those of weight \(2n\) and order 2 will be of the form
\[\Sigma F(a_1, a_2, a_3, \ldots a_{2n})(x - a_{2n+1})^2(x - a_{2n+2})^2\ldots\] \NFolio{S3}{202}where \(F\) may be expressed as
\[(a_1 - a_2)^2(a_3 - a_4)^2\ldots(a_{2n-1} - a_{2n})^2,\]
or,
\[(a_1 - a_2)(a_2 - a_3)(a_3 - a_4)\ldots(a_{2n-1} - a_{2n})(a_{2n} - a_1),\]
or under a variety of other forms all equal to a numerical factor près; for the type \([2n: 2n, 2]\) and the more general one \([2n: 2n + \nu, 2]\) are monadelphic. And again those of the weight \(2n + 1\) and order 3 may take, or at all events be replaced by, the form
\[\begin{aligned} & \Sigma\{(a_1 - a_2)(a_2 - a_3)\ldots(a_{2n-1} - a_{2n})(a_{2n} - a_1)(a_1 - a_{2n+1})(x - a_1)(x - a_2)\ldots \\ & (x - a_{2n+1})\Sic{186}(x - a_{2n+2})^3(x - a_{2n+3})^3\ldots\}. \end{aligned}\]
It is proper to notice that the type \([2n + 1: 2n + 1 + \nu; 3]\) is only monadelphic so long as \(2n + 1\) is less than 9, so that we cannot, without an investigation which might be tedious, determine whether the above representation coincides with the basic forms of the third order in the coefficients adopted in; but such investigation would be a work of supererogation, for the only \emph{material} character for any of the base-covariants in question to possess is, that its root differentiant-in-\(x\) shall be not higher than of the third order in the coefficients and shall contain the element \(\epsilon_{2n+1}\). Any formula having this property (which is enjoyed by the root function above given) is just as good as any other for the purposes of this theory\Fn{Writing the type under the form \([2n + 1: 2n + 1 + \nu, 3]\), the degree of the corresponding covariant in the variables is \(2n + 1 + 3\nu\), which is the degree in \(x\) of the symmetrical function assumed in the text; also each letter in this function occurs 3 times agreeing with the order 3 of the type, and the number of factors in the coefficient of the highest power of \(x\) is \(2n + 1\), which is right for the weight. It is obvious also by inspection that the product \(a_1.a_2\ldots a_{2n+1}\) will arise from each term of the assumed symbolical function affected always with the same sign, so that \(\epsilon_{2n+1}\) will occur (as required) in its expression in terms of the coefficients. Of course all the same conclusions will apply if in the formula \[(a_1 - a_2)^2(a_3 - a_4)^2\ldots(a_{2n-1} - a_{2n})^2\] is substituted in lieu of \[(a_1 - a_2)(a_2 - a_3)\ldots(a_{2n-1} - a_{2n})(a_{2n} - a_1).\]\NPar That the type to which \(Q_{2n+1}\) belongs is non-monadelphic from and after \(2n + 1 = 9\) is obvious from the fact that that type, when the degree of the parent quantic is made a minimum, is of the form \([2n + 1: 2n + 1, 3]\), the multiplicity of which is the same as that of \([2n + 1: 3, 2n + 1]\), or set out in full \([2n + 1: 3, 2n + 1: 2n + 1]\); but cubics include covariants of orders and degrees \(2: 2\) and \(3: 3\) among their fundamental forms, and \(9: 9\) can be formed either by taking a triplication of \(3: 3\), or by combining \(3: 3\) with a triplication of \(2: 2\), so that when \(2n + 1 = 9\) the type is diadelphic, and \emph{a fortiori}, it is non-monadelphic for values of \(2n + 1\) superior to 9.}.

It will be seen to follow from the theorem I have given for differentiants from which Clebsch's follows as an immediate consequence, that all the permutation-sums of any rational integer function of the differences of the roots of an algebraical equation of the \(n\)th degree are rational integer functions of \((n - 1)\) of them of the second and third order alternately; so, for example, all the coefficients in Lagrange's equations to the squares of the differences of the roots of an algebraical equation in its ordinary form are rational integer \NFolio{S3}{203}functions of \((n - 1)\) known quantities. Thus, for instance, the equation to the squares of the differences of a cubic equation will be
\[\rho^3 + 18\Sic{187}(b^2 - ac)\rho^2 + 81(b^2 - ac)^2\Sic{188} + 27\Delta = 0,\]
where the coefficients are given in terms of two differentiants \((b^2 - ac)\) and \(\Delta\).

Throughout this paper the perspicuity of expression has been considerably marred by want of a complete nomenclature which the theory of graphs and types necessarily calls for and which I shall hereafter employ whenever I may have occasion to revert to the subject. It is as follows:

In the first place, \(w\), the weight in respect to the selected variable, and \(j\), the order in the coefficients, are terms well understood and need no change or further illustration; \(i\), the degree of the parent quantic, I shall hereafter call the \emph{rank} of the type, \(ij - 2w\) which becomes the degree of a covariant got by expanding the differentiant of type \([w: i, j]\) may be called the \emph{grade}. The order and rank may be termed collectively the \emph{permutable indices}.

When a differentiant is given algebraically its weight and order are given but \emph{not} its rank; in addition to the weight and order a third number which may be called the \emph{range} (and which I shall denote by a Greek \(\epsilon\)) is given, being the number less 1 of the letters which enter into it. The relation between \emph{rank} and \emph{range} is one of inequality. The former may be equal to, or greater than, but not less than the latter.

The multiplicity of the type to which a given differentiant belongs is a function of the \emph{weight}, \emph{order} and \emph{rank} and is consequently not known until the \emph{rank} is assigned. Thus, for example \((ac - b^2)^2\), considered as having the lowest possible rank, namely 2 (the \emph{range}) is monadelphic; its type is then \([2\Sic{189}: 2, 4]\), but if the rank 4 be assigned to it so that its type is \([2\Sic{190}: 4, 4]\), it becomes diadelphic. We have then, in general, 6 characters (not all independent) appertaining to a differentiant, namely, \emph{weight, rank, order, grade, range} and \emph{multiplicity}. The theory of types has never hitherto formed the subject of distinct contemplation, and that is why the necessity for the use of some of the above terms has not been previously felt. But it will have been observed that throughout the preceding memoir it has forced itself upon our notice, and in particular, that it is impossible to go to the bottom of the so-called law of reciprocity or that of the radical representation of forms without keeping in view the question of type and multiplicity.

I have also to remark that since the preceding matter was completed I have been surprised to learn that recent chemical research favours the notion of simple elements (hydrogen atoms in special) being distinguishable from each other in chemical composition. If this view is confirmed, the discrepancy, which I have pointed to, between the known conditions for the existence of algebraical graphs and the unknown natural laws which govern the production of chemical substances may become partially or wholly \NFolio{S3}{204}obliterated, so that, for example, the hydrogen molecule and the extended derivatives from marsh gas may exist in accordance with, and not in contradiction to, algebraical law, and thus it is possible to conceive that all the phenomena of chemistry and algebra may ultimately be shown to be identical.

Since the above matter was sent to press I have been led to study algebraically what may be termed the direct problem of isomerism, that is to say the determination of the number of combinations subject to given conditions that can be formed between the constituents of groups each containing a given number of equivalent chemical atoms, the valences of the several groups being either independent or given linear functions of a certain number of independent parameters. In this problem the numbers of atoms are given and the valences left indeterminate. In the inverse problem the valences are given and the numbers left indeterminate.

The problem of the enumeration of the saturated hydro-carbons, investigated by Professor Cayley, is a simple example of the inverse problem. The direct problem admits of a uniform and unfailing method of solution by generating functions, the exposition of which may probably form the subject of an additional Appendix in the following number\Fn{The principle employed in this method leads to the following theorem only a particular case of which comes into play in the general partition problem which covers the ground occupied by the allied invariantive and isomeric theories. Let there be given a product of a limited number of rational functions of \[u_1^{\alpha_1}.u_2^{\alpha_2}\ldots u_i^{\alpha_i}; \quad u_1^{\alpha_1'}.u_2^{\alpha_2'}\ldots u_i^{\alpha_i'}; \text{ etc., etc.,}\] where all the indices are \emph{positive or negative} integers, and let \(\mu_1\), \(\mu_2\), \(\ldots\) \(\mu_i\) be given linear functions of \(\nu_1\), \(\nu_2\), \(\ldots\) \(\nu_j\) (\(j\) being not greater than \(i\)), then it is always possible to find a limited product of rational functions of \[v_1^{\beta_1}.v_2^{\beta_2}\ldots v_j^{\beta_j}; \quad v_1^{\beta_1'}.v_2^{\beta_2'}\ldots v_j^{\beta_j'}; \text{ etc., etc.,}\] where the indices are exclusively \emph{positive}, such that the coefficient of \(v_1^{\nu_1}.v_2^{\nu_2}\ldots v_j^{\nu_j}\), in their product developed according to ascending powers of \(v_1\), \(v_2\), \(\ldots\) \(v_j\), shall be the same as the coefficient of \(u_1^{\mu_1}u_2^{\mu_2}\ldots u_i^{\mu_i}\) in the original product developed according to ascending powers of \(u_1\), \(u_2\), \(\ldots\) \(u_i\). Previous to the discovery of this principle the problem of isomerism, now completely solved potentially for the direct case, must have remained unattackable by any existing methods, such for example as were known to Euler, the inventor of the application of the method of generating functions to the theory of partitions. It renders supererogatory a large part of the methods devised by myself for the treatment of the problem of compound partitions contained in the printed notes of my lectures on Partitions, delivered at King's College, London, in the year 1859. As an example of the direct problem of isomerism, suppose that three atoms of the same valence \(j\) are to combine with \(\epsilon\) atoms of hydrogen which do not combine \emph{inter se}; then the number of combinations which can be so formed is the coefficient of \(a^jx^\epsilon\) in the development of the generating function \[\frac{1 + ax + a^2x^2}{(1 - a^2)(1 - ax)^2(1 - ax^3)}\] if the three atoms are all unlike, and of the generating function \[\frac{1}{(1 - a^2)(1 - ax)(1 - a^2x^2)(1 - ax^3)}\] if they are all alike.}. This method is \NFolio{S3}{205}substantially the same as that which I have described in general terms in the \emph{Comptes Rendus} as applicable to the theory of ternary and other higher varieties of quantics but less difficult of application to the Isomeric Problem on account of the greater simplicity of the crude forms subject to reduction, which appear in it. Appendix 4 will contain the application of the theory of “Associirter Formen” to the algebraical deduction of the irreducible forms of the quintic and certain other cases which but for the press of matter awaiting publication in the \emph{Journal} would have formed part (as announced) of the present Appendix.

As already stated in a previous footnote, the theory of irreducible forms reappears in the isomeric investigation, the general character of the reduced generating function to be interpreted in it being precisely the same as in the invariantive theory, which constitutes an additional and a closer and more real bond of connexion between the chemical and algebraical theories than any which I had in view when I commenced the subject of this memoir.

\ShortRule
\Head{\textsc{Note on the Ladenburg Carbon-Graph.}}
The reasoning by which I have established, in the preceding number of the \emph{Journal}, the validity of the Ladenburg graph (and the invalidity of the Kekulean one) as a representative of the root differentiant to a covariant of the 6th degree in the variables and of the 6th order in the coefficients to a quartic, is so peculiar and it may seem to some of my readers so far-fetched, that it appears highly desirable to confirm it by a direct demonstration founded on the principle, that the permutation-sum of the product of the bonds in a valid graph interpreted as differences between the letters which they connect, shall not vanish. Previous to applying this principle to Ladenburg's graph we must convert it into an invariant by attaching hydrogen atoms to the six apices. Let these apices be called \(a\), \(b\), \(c\), \(d\), \(e\), \(f\), and the hydrogen atoms \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\epsilon\), \(\phi\): then the permutation-sum under consideration is
\[\begin{aligned} & \Sigma(a - b)(a - c)(b - c)(d - e)(d - f)(e - f)(a - d)(b - e)(e\Sic{191} - f)(a - \alpha)(b - \beta)(c - \gamma) \\ & (d - \delta)(e - \epsilon)(f - \phi) \end{aligned}\]
where the 6 letters \(a\), \(b\), \(c\), \(d\), \(e\), \(f\) are interpermutable, as are also the 6 letters \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\epsilon\), \(\phi\).

It may be well to observe at this point that if we struck off the hydrogen atoms and treated the graph as representing an invariant to a cubic form, the permutation-sum
\[\Sigma(a - b)(a - c)(b - c)(d - e)(d - f)(e - f)(a - d)(d - c\Sic{192})(c - f)\]
would be found to vanish, as may easily be shown and as it ought to do, because there exists no invariant of the 6th order in the coefficients to a cubic form. Let \(a\) and \(d\) be interchanged in the term given under the sign of summation in the permutation-sum formed from the Ladenburg graph; then the sum of this together with the original term becomes
\[(a - d)(b - e)(c - f)(b - c)(e - f)(b - \beta)(c - \gamma)(e - \epsilon)(f - \phi)\] \NFolio{S3}{206}multiplied by
\[\begin{aligned} & (a\delta - d\alpha)\{a^2 - (b + c)a + bc\}\{d^2 - (e + f)d + ef\} - (d\delta - a\alpha)\{d^2 - (b + c)d + bc\} \\ & \{a^2 - (e + f)a + ef\}, \end{aligned}\]
which last named multiplier will be found to contain the quantity \((a^3d^2 - a^2d^3)(\alpha + \delta)\). Again, in the multiplicand, let \(b\) and \(c\) be interchanged; then, since
\[(b - e)(c - f) - (c - e)(b - f) = (b - c)(e - f),\]
the sum of the original and permuted multiplicand will contain a term
\[(a - d)(b - c)^2(e - f)^2bc(e - \epsilon)(f - \phi),\]
and accordingly the entire permutation-sum will contain the terms
\[(\alpha + \delta)(a - d)(a^3d^2 - a^2d^3)(b - c)^2(e - f)^2bc\Sigma(e - \epsilon)(f - \phi).\]
The partial sum last written is
\[4ef + 4\epsilon\phi - 2(e + f)(\epsilon + \phi).\]
Hence we may readily see that the total permutation-sum will contain \emph{inter alia} a positive multiple of the combination \(a^4b^3e^3d^2cf\alpha\) and will not vanish, and consequently the graph is valid and not illusory; I presume that the same method applied to Kekulé's graph regarded as a representation of the covariant to the type \([9: 4, 6: 6]\), which is the same thing (except that the hydrogen atoms are suppressed) as the graph to the invariant \([15: 4, 6; 1, 6: 0]\), would serve to show it to be illusory as previously inferred from other considerations.

\UnitStart{25}{PAPER 25}{25. Note on the Theorem Contained in Professor Lipschitz's Paper}
\NFolio{S3}{207}\PaperTitle{Note on the Theorem Contained in Professor Lipschitz's Paper}
\SourceLine{\emph{American Journal of Mathematics}, \textsc{i}. (1878), pp. 341--343.}
I \textsc{think} it may be useful to state the principle to which the theorem demonstrated in the preceding paper leads, in the shape in which it has always presented itself to my mind, but which I found difficult to express when writing under the constraint of a foreign language.

It amounts simply to the statement that in a \emph{prepared} form just as the variables \((x,\penalty300  y,\penalty300  z,\penalty300  \ldots)\) are contragredient to their symbolic inverses \(\left(\frac{d}{dx},\penalty300  \frac{d}{dy},\penalty300  \frac{d}{dz},\penalty300  \ldots\right)\) so the coefficients \((a,\penalty300  b,\penalty300  c,\penalty300  \ldots)\) are contragredient to theirs \(\left(\frac{d}{da},\penalty300  \frac{d}{db},\penalty300  \frac{d}{dc},\penalty300  \ldots\right)\); the latter statement in fact includes the former inasmuch as the so-called variables may be regarded as the coefficients of an auxiliary linear form.

In applying this principle it is expedient to enlarge our conception of invariants, covariants, etc., and to predicate invariance of functions not only of quantities ordinarily so termed, but of their symbolic inverses, or of functions in which quantities and operators enter conjointly\Fn{It was through this idea that I was originally led to an intuitive perception of the theorems concerning the prepared form. For suppose \((a,\penalty300  b,\penalty300  c,\penalty300  \ldots l\Qbr x,\penalty300  y,\penalty300  z)^n\) to be any prepared form; then if \(x'\), \(y'\), \(z'\); \(x''\), \(y''\), \(z''\) are cogredient with \(x\), \(y\), \(z\), and we operate upon the given form with \[(\dot{a}, \dot{b}, \dot{c}, \ldots \dot{l}\Qbr y'z'' - y''z', \quad z'x'' - z''x', \quad x'y'' - x''y')^n,\] the result is the \(n\)th power of the determinant \(\begin{vmatrix} x & y & z \\ x' & y' & z' \\ x'' & y'' & z'' \end{vmatrix}\) which is a covariant. Hence we may conclude that the operator is a covariant; just as, if a covariant multiplied by any form is a covariant, we may conclude that the multiplier must be so too. Consequently \[(\dot{a}, \dot{b}, \dot{c}, \ldots \dot{l}\Qbr x, y, z)^n\] is a contravariant, and the same reasoning will apply whatever may be the number of variables. I originally used two forms, one the ordinary form for \((a,\penalty300  b,\penalty300  c,\penalty300  \ldots l\Qbr x,\penalty300  y,\penalty300  z,\penalty300  \ldots)\) and the other the ordinary form \emph{divested} of its numerical coefficients for \((\dot{a}, \ldots\Qbr y'z'' - y''z', \ldots)^n\), and of course with the same result. \NPar The reasoning is perhaps not absolutely rigorous, but sufficiently so to bring conviction of the fact to be established. Of course when we have proved that \((\dot{a},\penalty300  \dot{b},\penalty300  \dot{c},\penalty300  \ldots \dot{l}\Qbr x,\penalty300  y,\penalty300  z)^n\) is a contravariant, it follows more generally that if \((A,\penalty300  B,\penalty300  C,\penalty300  \ldots\Qbr x,\penalty300  y,\penalty300  z,\penalty300  \ldots)^N\) is a covariant \[(\dot{A}, \dot{B}, \dot{C}, \ldots\Qbr x, y, z, \ldots)^N,\] where \(\dot{A}\), \(\dot{B}\), \(\dot{C}\), \(\ldots\) are the same functions of \(\dot{a}\), \(\dot{b}\), \(\dot{c}\), \(\ldots\) as \(A\), \(B\), \(C\), \(\ldots\) are of \(a\), \(b\), \(c\), \(\ldots\), will be a contravariant and \emph{vice versa}.}. To draw the \NFolio{S3}{208}conclusions which flow from this conception, we have only to add the rule that all \emph{combinations} of invariants, or of covariants, or of contravariants, etc., are themselves invariants, or covariants, or contravariants, etc., respectively. We may then state that the effect of substituting in a covariant or contravariant (to a prepared form) in place of the variables, or in place of the coefficients, the symbolic inverses of the one or the other, is to reverse their character and convert covariants into contravariants and \emph{vice versa}, leaving of course the character of invariants unaltered; and I may remark incidentally that we are thus provided with a means of making any two \emph{invariants} operate on each other so as to produce a third, a mode of operation which was not possible previous to the introduction of the prepared form\Fn{The case may be stated thus: previous to the introduction of the \emph{prepared form}, invariants of systems could be made to operate upon invariants solely through the instrumentality of the coefficients of the linear forms of the system; since its introduction the same operation may be made to take effect through the instrumentality of the coefficients of all the forms, linear or non-linear, indiscriminately. The first named mode of operation is equivalent to the hyperdeterminantive method, which includes that of \emph{Ueberschiebung}; the latter transcends the sphere of hyperdeterminants.}.

Moreover, the word combination must be taken in its widest sense, as there is more than one \emph{mode} of combination possible. For example, if \(F\), \(G\), \(H\) are covariantive and \(\Phi\) a contravariantive function of \((a,\penalty300  b,\penalty300  c,\penalty300  \ldots; x,\penalty300  y,\penalty300  z,\penalty300  \ldots)\), where \(a\), \(b\), \(c\), \(\ldots\) are the coefficients and \(x\), \(y\), \(z\), \(\ldots\) the variables of a prepared form, we have of course \(\Phi\left(\frac{d}{da},\penalty300  \frac{d}{db},\penalty300  \ldots; x,\penalty300  y,\penalty300  \ldots\right)F\) and
\[\Phi\left(a, b, \ldots; \frac{d}{dx}, \frac{d}{dy}, \ldots\right)F \text{ and } G\left(\frac{d}{da}, \frac{d}{db}, \ldots; \frac{d}{dx}, \frac{d}{dy}, \ldots\right)F\]
all of them covariants. This may be termed an external mode of combination, but we shall equally have covariants derived by an internal mode of combination, for example
\[\begin{gathered} \Phi\left(\frac{dF}{da}, \frac{dF}{db}, \ldots; x, y, \ldots\right), \quad \Phi\left(a, b, \ldots; \frac{dF}{dx}, \frac{dF}{dy}, \ldots\right), \\ H\left(\frac{dF}{da}, \frac{dF}{db}, \ldots; \frac{dG}{dx}, \frac{dG}{dy}, \ldots\right) \end{gathered}\]
will also be covariants.

\NFolio{S3}{209}So again it may be observed that these modes of combination admit of being applied in more than one way: thus, to confine ourselves for a moment to the case of two forms, their external operation on each other may be simple, or concurrent, or reciprocal: simple when in \emph{one} of them one set of quantities are converted into operators, concurrent when both sets are so converted, but reciprocal when in one of the two forms the variables and in the other the coefficients undergo such conversion. As an example, suppose we take the prepared form \(ax^3 + \ldots + dy^3\), and its skew covariant
\[(a^2d + \ldots)x^3 + \ldots - (ad^2 + \ldots)y^3.\]
We may combine the contravariant
\[\left(\frac{d}{da}x^3 + \ldots + \frac{d}{dd}y^3\right)^2\]
with the contravariant
\[\left(a^2d + \ldots\right)\left(\frac{d}{dx}\right)^3 + \ldots - \left(ad^2 + \ldots\right)\left(\frac{d}{dy}\right)^3,\]
and the result will be a numerical multiple of the contravariant \(dx^3 + \ldots - ay^3\). If, in the above instance, we denote the square of the primitive and its skew covariant according to their degree and order by \(2\cdot 6\), \(3\cdot 3\) respectively, we may explain their mutual action stenographically by saying that \(\dot{2}\cdot 6\) and \(3\cdot\dot{3}\) have acted reciprocally on each other, the \emph{dot} signifying that the quantities typified by the number so marked have been replaced by their symbolic inverses; we cannot well represent this mutual action by writing \(\dot{2}\cdot 6 \ast 3\cdot\dot{3}\) or \(3\cdot\dot{3} \ast \dot{2}\cdot 6\), but may employ for the purpose \(\begin{matrix} \dot{2}\cdot 6 \\ \ast \\ 3\cdot\dot{3} \end{matrix}\). So from the square of a quintic \(2\cdot 10\) and its linear covariant \(5\cdot 1\) we may derive by reciprocal action \(\begin{matrix} \dot{2}\cdot 10 \\ \ast \\ 5\cdot\dot{1} \end{matrix}\), or the contravariant \(3\cdot 9\): or, again, we may take any even number of covariants and cause them to operate in various manners, the variables on the variables and the coefficients on the coefficients, so as to form a closed circuit, as, for example, with four, we may make the coefficients of the first operate on those of the second, the variables of the second on those of the third, the coefficients of the third on those of the fourth, and the variables of the fourth on those of the first. Thus we have passed from reciprocal to the more general notion of simultaneous or circulatory action between any even number of covariants. And it is not unlikely that further applications may be made of this fertile conception: when dealing with a principle (an intellectual force) as distinguished from a theorem (a mere law), we never can feel sure that its uses are exhausted, or its plastic power spent.

\UnitStart{26}{PAPER 26}{26. A Synoptical Table of the Irreducible Invariants and Covariants to a Binary Quintic, with a Scholium on a Theorem in Conditional Hyperdeterminants}
\NFolio{S3}{210}\PaperTitle{A Synoptical Table of the Irreducible Invariants and Covariants to a Binary Quintic, with a Scholium on a Theorem in Conditional Hyperdeterminants}
\SourceLine{\emph{American Journal of Mathematics}, \textsc{i}. (1878), pp. 370--378.}
\textsc{It} is well known that every binary quintic can be expressed, and in only one way, as the sum of three fifth powers of linear functions of its variables, or which is the same thing, as the sum of the fifth powers of three variables connected by a linear equation, or finally, under the form
\[ax^5 + by^5 + cz^5,\]
subject to the equation
\[x + y + z = 0.\]

If \(\phi\), \(\psi\) be any two covariants of a binary quintic in \(x\), \(y\), the most general expression of the covariant produced by their operation on each other through the variables is
\[\left(\dot{x}\frac{d}{dy} - \dot{y}\frac{d}{dx}\right)^i \phi\psi,\]
where \(i\) is any positive integer and \(\dot{x}\), \(\dot{y}\) \(\Big(\)abbreviations for \(\frac{\delta}{\delta x}\), \(\frac{\delta}{\delta y}\Big)\) operate on \(\phi\) only whilst \(\frac{d}{dx}\), \(\frac{d}{dy}\) operate on \(\psi\).

Suppose now that \(\phi\), \(\psi\) are expressed as functions, say \(\Phi\), \(\Psi\), of \(x\), \(y\), \(z\), between which there exists the linear relation \(lx + my + nz = 0\); it may be shown that the preceding expression becomes identical with
\[\begin{vmatrix} l, & m, & n \\ \dot{x}, & \dot{y}, & \dot{z} \\ \frac{d}{dx}, & \frac{d}{dy}, & \frac{d}{dz} \end{vmatrix}^i \Phi\Psi,\] \NFolio{S3}{211}where \(x\), \(y\), \(z\) are to be treated as independent variables. In the present case, therefore, writing
\[(\dot{y} - \dot{z})\frac{d}{dx} + (\dot{z} - \dot{x})\frac{d}{dy} + (\dot{x} - \dot{y})\frac{d}{dz} = \Lambda,\]
\(\Lambda^i\Phi\Psi\), or (which will be more convenient for writing) \(\Psi\Lambda^i\Phi\) will represent the covariant derived from the alliance of \(\Phi\) and \(\Psi\).

The twenty-three irreducibles of the quintic may be arranged in the following partially symmetrical order, which is that which I shall adopt as the order of their successive deduction: the first figure denotes the degree in the coefficients, the second the order in the variables\Fn{Comparing this arrangement to the distribution of stars in a firmament, it will be observed that there is a tendency to concentration, or the formation of a sort of milky-way, in the zone situated towards the centre, consisting of three bands which comprise between them 15 out of 23, the total number of forms. This phenomenon becomes very much more distinctly marked in the distribution of the 124 irreducible forms appertaining to the septic, the \emph{corrected} table of which I anticipate will have appeared, about simultaneously with the publication of this, in the \emph{Comptes Rendus}. The table previously given in that journal for the seventhic is affected with some inaccuracies chiefly arising from arithmetical errors of calculation, as I made the computation hurriedly and on the point of leaving England for this continent, and also, in part, from the existence of some errors in the table of the reduced generating function, which I accepted, without sufficient examination, as the basis of my work. It may perhaps be worthy of notice that, if we add a unit to the ordinarily received number of irreducible forms in each case (which it is proper to do, since an absolute number is an invariant of the order zero), the numbers of the irreducibles for the 1st, 3rd, 5th and 7th orders become 2, 5, 24, 125 respectively. As I am about to compute the irreducibles for the 9th order, we shall soon be in a position to ascertain whether the law indicated in this progression has any foundation in nature: if so, the number for that case should be 626, or thereabouts, but it is not unlikely that the fact of 9 being a composite number may have a tendency to affect the result, probably in the direction of decrease. For binary quantics of the even orders 0, 2, 4, 6, 8 the number of irreducible covariants is 1, 3, 6, 27, 70 respectively (for the last see \emph{Comptes Rendus}, June 24, 1878), which appear to indicate a geometrical progression with the common ratio 3, subject to diminution for higher powers of 2 entering into the order of the quantic.}.
\[\begin{array}{|ccccccccccc|} \hline & & & 2\cdot 2 & & 4\cdot 0 & & & & & \\ & 1\cdot 5 & & 3\cdot 3 & & 5\cdot 1 & & & & & \\ & 2\cdot 6 & 3\cdot 5 & 4\cdot 4 & 5\cdot 3 & 6\cdot 2 & 7\cdot 1 & 8\cdot 0 & & & \\ & & 4\cdot 6 & & 6\cdot 4 & & 8\cdot 2 & & & & \\ 3\cdot 9 & & 5\cdot 7 & & 7\cdot 5 & & 9\cdot 3 & & 11\cdot 1 & 12\cdot 0 & \\ & & & & & & & & & 13\cdot 1 & \\ & & & & & & & & & & \\ & & & & & & & & & & 18\cdot 0 \\ \hline \end{array}\]

\NFolio{S3}{212}There will be two sources of indeterminateness in the expressions obtained for these forms, one universal, arising from the arbitrary addition
\[(x + y + z)M,\]
the other special to those forms (such as \(13\cdot 1\)) which can be obtained by the multiplication of lower forms (as \(8\cdot 0\), \(5\cdot 1\)). Our object must be to seek in all cases the simplest expressions that can be obtained.
\[2\cdot 2 = 1\cdot 5\Lambda^4 1\cdot 5 \equiv \Sigma(abxy + acxz) \equiv \Sigma abxy.\]

I use the sign of equivalence to signify that numerical common multipliers are to be rejected.
\[\begin{aligned} 4\cdot 0 &= 2\cdot 2\Lambda^2 2\cdot 2 \\ &= \Sigma(\dot{y} - \dot{z})(\dot{z} - \dot{x})(abxy + acxz + bcyz)\frac{d}{dx}.\frac{d}{dy}(abxy + acxz + bcyz) \\ &= \Sigma(-ab + ac + bc)ab \equiv a^2b^2 + b^2c^2 + c^2a^2 - 2abc(a + b + c) \\ 1\cdot 5 &= ax^5 + by^5 + cz^5 \\ 3\cdot 3 &= 2\cdot 2\Lambda^2 1\cdot 5 \equiv \Sigma ax^3(\dot{y} - \dot{z})^2(abxy + bcyz + cazx) \equiv abc\Sigma x^3. \end{aligned}\]
Since \(x^3 + y^3 + z^3 = 3xyz + (x + y + z)(x^2 + y^2 + z^2 - xy - yz - zx)\) we have (\emph{bis})
\[3\cdot 3 = abcxyz\]
\[\begin{aligned} 5\cdot 1 &= 3\cdot 3\Lambda^2 2\cdot 2 \equiv abc\Sigma x(\dot{y} - \dot{z})^2(abxy + bcyz + cazx) \equiv abc\Sigma bcx \\ 2\cdot 6 &= 1\cdot 5\Lambda^2 1\cdot 5 \equiv \Sigma ax^3(\dot{y} - \dot{z})^2(ax^5 + by^5 + cz^5) \equiv \Sigma ax^3(by^3 + cz^3) \equiv \Sigma abx^3y^3 \\ 3\cdot 5 &= 2\cdot 2\Lambda 1\cdot 5 = \Sigma(aby + acz)(\dot{y} - \dot{z})(ax^5 + by^5 + cz^5) \\ &\equiv \Sigma(aby + acz)(by^4 - cz^4) = \Sigma a(b^2y^5 - c^2z^5) + abc\Sigma(zy^4 - yz^4) \\ 4\cdot 4 &= 3\cdot 3\Lambda^2 1\cdot 5 \equiv abc\Sigma x(\dot{y} - \dot{z})^2(ax^5 + by^5 + cz^5) \equiv abc\Sigma(bxy^3 + cxz^3) \\ &= abc\Sigma[(ax^3 + by^3 + cz^3)x - ax^4] \equiv abc\Sigma ax^4 \\ 5\cdot 3 &= 2\cdot 2\Lambda 3\cdot 3 = \Sigma(aby + acz)(\dot{y} - \dot{z})abc(x^3 + y^3 + z^3) \\ &\equiv abc\Sigma(y^2 - z^2)(aby + acz)\FnM{en313} \equiv abc\Sigma ax(by^2 - cz^2) \\ 6\cdot 2 &= 3\cdot 3\Lambda^2 3\cdot 3 \equiv a^2b^2c^2\Sigma x(\dot{y} - \dot{z})^2(x^3 + y^3 + z^3) \equiv a^2b^2c^2\Sigma(xy + xz) \\ &\equiv a^2b^2c^2(xy + yz + zx) \equiv a^2b^2c^2(x^2 + y^2 + z^2) \\ 7\cdot 1 &= 4\cdot 4\Lambda^4 3\cdot 5 \equiv abc\Sigma a(\dot{y} - \dot{z})^4\Sigma\{(ab^2y^5 - ac^2z^5) + abc(zy^4 - yz^4)\} \\ &\equiv a^2b^2c^2\Sigma a(\dot{y} - \dot{z})^4\Sigma(zy^4 - yz^4) = a^2b^2c^2\Sigma a(y - z) \\ 8\cdot 0 &= 4\cdot 4\Lambda^4 4\cdot 4 \equiv a^2b^2c^2\Sigma a(\dot{y} - \dot{z})^4(ax^4 + by^4 + cz^4) \equiv a^2b^2c^2(ab + ac + bc) \\ 4\cdot 6 &= 3\cdot 3\Lambda 1\cdot 5 \equiv abc\Sigma x^2(\dot{y} - \dot{z})(ax^5 + by^5 + cz^5) \equiv abc\Sigma a(y^2 - z^2)x^4 \\ 6\cdot 4 &= 2\cdot 2\Lambda 4\cdot 4 = \Sigma(aby + acz)(\dot{y} - \dot{z})abc(ax^4 + by^4 + cz^4) \\ &= abc\Sic{193}(aby + acz)(by^3 - cz^3) \\ &= abc\Sigma(ab^2y^4 + a\Sic{194}c^2z^4) + a^2b^2c^2\Sigma(zy^3 - yz^3), \end{aligned}\]\FnT{en313}{For \(y^2 - z^2\) I substitute \(xz - xy\).}
which, since \(\Sigma(zy^3 - yz^3)\) contains \(x + y + z\),
\[\begin{aligned} &= abc\Sigma(c - b)a^2x^4 \\ 8\cdot 2 &= 4\cdot 4\Lambda^4 4\cdot 6 = a^2b^2c^2\Sigma a(\dot{y} - \dot{z})^4\{\Sigma a(y^2 - z^2)x^4\} = a^2b^2c^2\Sigma ab(x^2 - y^2) \\ 3\cdot 9 &= 2\cdot 6\Lambda 1\cdot 5 \equiv \Sigma(abx^2y^3 + acx^2z^3)(\dot{y} - \dot{z})(ax^5 + by^5 + cz^5) \\ &\equiv \Sigma(abx^2y^3 + acx^2z^3)(by^4 - cz^4) \\ &= \Sigma ax^2(b^2y^7 - c^2z^7) + abcx^2y^2z^2\Sigma(zy^2 - yz^2)\FnM{en314} \end{aligned}\]\FnT{en314}{Possibly this expression may be simplifiable by the addition of a suitable multiple of \(x + y + z\).}
\NFolio{S3}{213}\[\begin{aligned} 5\cdot 7 &= 4\cdot 4\Lambda 1\cdot 5 \equiv abc\Sigma ax^3(\dot{y} - \dot{z})(ax^5 + by^5 + cz^5) \equiv abc\Sigma ab(x - y)x^3y^3 \\ 7\cdot 5 &= 4\cdot 4\Lambda 3\cdot 3 \equiv a^2b^2c^2\Sigma ax^3(\dot{y} - \dot{z})(x^3 + y^3 + z^3) \equiv a^2b^2c^2\Sigma ax^2(y^3 - z^3) \\ 11\cdot 1 &= 5\cdot 1\Lambda 6\cdot 2 \equiv a^3b^3c^3\Sigma bc(\dot{y} - \dot{z})(x^2 + y^2 + z^2) \equiv a^3b^3c^3\Sigma bc(y - z) \\ 9\cdot 3 &= 6\cdot 2\Lambda 3\cdot 3 \equiv a^3b^3c^3\Sigma x(\dot{y} - \dot{z})(x^3 + y^3 + z^3) \equiv a^3b^3c^3(x - y)(y - z)(z - x) \\ 12\cdot 0 &= 6\cdot 2\Lambda^2 6\cdot 2 \equiv a^4b^4c^4\Sigma(\dot{y} - \dot{z})^2(x^2 + y^2 + z^2) \equiv a^4b^4c^4 \\ 13\cdot 1 &= 7\cdot 1\Lambda 6\cdot 2 = a^4b^4c^4\Sigma(b - c)(\dot{y} - \dot{z})(x^2 + y^2 + z^2) \equiv a^4b^4c^4\Sigma(b - c)(y - z) \\ &= a^4b^4c^4\{\Sigma(by + cz) - \Sigma(bz + cy)\} \\ &= a^4b^4c^4\{2(ax + by + cz) + (bx + cz + ay\Sic{195})\} \equiv a^4b^4c^4\Sigma ax \\ 18\cdot 0 &= 13\cdot 1\Lambda 5\cdot 1 = a^4b^4c^4\Sic{196}\Sigma a(\dot{y} - \dot{z})(bcx + cay + abz) = a^4b^4c^4\Sigma a\Sic{197}(c - b) \\ &= a^5b^5c^5(a - b)(b - c)(c - a). \end{aligned}\]
\(18\cdot 0\) may also be obtained by the operation of \(11\cdot 1\) on \(7\cdot 1\), or instantaneously as the resultant of \(1\cdot 5\), \(abcxyz\) and \(x + y + z\). In the following table the preceding results are collected; for greater brevity instead of the sign of summation I employ the sign \(+\) or \(-\) to signify respectively the symmetrical or semi-symmetrical completion of the terms to which it is affixed; \(m\) is used to signify \(abc\).
\[\begin{array}{cl} 1\text{---}2 & abxy + : (a^2b^2 - 2abc^2) + \\ 3\text{---}5 & ax^5 + : mx^3 +, \text{ or } mxyz : mbcx + \\ 6\text{---}12 & \left\{\begin{aligned} & abx^3y^3 + : a^2bx^5 + myz^4 - : max^4 + : \\ & mabxy^2 - : m^2x^2 + : m^2bx - : m^2ab + \end{aligned}\right. \\ 13\text{---}15 & max^4y^2 - : ma^2cx^4 - : m^2abx^2 - \\ 16\text{---}21 & \left\{\begin{aligned} & ab^2x^2y^7 + mx^2y^4z^3 - : mabx^4y^3 - : m^2ax^2y^3 - : \\ & m^3bcy - : m^3x^2y - : m^4 \end{aligned}\right. \\ 22 & m^4ax + \\ 23 & m^5a^2b - \end{array}\]

I propose, at some future time, to apply a similar method to obtain an explicit representation of the irreducible forms appertinent to the binary seventhic, an arduous undertaking, but one that seems likely to lead to the apperception of new forms of complex symmetry. The primitive may, for that case, be represented by \(x^7 + y^7 + z^7 + t^7\), connected by the linear equations \((l,\penalty300  m,\penalty300  n,\penalty300  p\Qbr x,\penalty300  y,\penalty300  z,\penalty300  t) = 0\), \((\lambda,\penalty300  \mu,\penalty300  \nu,\penalty300  \pi\Qbr x,\penalty300  y,\penalty300  z,\penalty300  t) = 0\), and \(\Lambda\), the symbol of alliance, will be represented by
\[\begin{vmatrix} \frac{d}{dx}, & \frac{d}{dy}, & \frac{d}{dz}, & \frac{d}{dt} \\ \dot{x}, & \dot{y}, & \dot{z}, & \dot{t} \\ l, & m, & n, & p \\ \lambda, & \mu, & \nu, & \pi \end{vmatrix}.\]

Every in- and co-variant will then be a rational integer function of \(x\), \(y\), \(z\), \(t\) and the six minor determinants, which are the parameters of the line represented by the above two linear equations.

\NFolio{S3}{214}It may be worth while to notice the representations of the irreducible derivatives of the quartic when put under the indeterminate form
\[ax^4 + by^4 + cz^4,\]
subject to the relation \(x + y + z = 0\). We get
\[\begin{aligned} 2\cdot 0 &= 1\cdot 4\Lambda^4 1\cdot 4 = \Sigma a(\dot{y} - \dot{z})^4(ax^4 + by^4 + cz^4) \equiv ab + bc + ca \\ 2\cdot 4 &= 1\cdot 4\Lambda^2 1\cdot 4 = \Sigma ax^2(\dot{y} - \dot{z})^2(ax^4 + by^4 + cz^4) = abx^2y^2 + acx^2z^2 + bcy^2z^2 \\ 3\cdot 0 &= 1\cdot 4\Lambda^4 2\cdot 4 = \Sigma a(\dot{y} - \dot{z})^4(abx^2y^2 + acx^2z^2 + bcy^2z^2) \equiv abc \\ 3\cdot 6 &= 1\cdot 4\Lambda 2\cdot 4 = \Sigma ax^3(\dot{y} - \dot{z})(2\cdot 4) \\ &= \Sigma(a^2bx^5y - a^2cx^5z) + abcxyz\Sigma(yz^2 - y^2z). \end{aligned}\]

As regards the sextic form, the first idea would be to regard it as the resultant, in respect to one of the variables (say \(z\)), of the canonical system discovered by me so long ago,
\[\left.\begin{gathered} ax^6 + by^6 + cz^6 + mxyz(x - y)(y - z)(z - x) \\ x + y + z \end{gathered}\right\},\]
but this will be found to give rise to expressions for the invariants and covariants of extreme complexity. The representations will, I think, be simplified by adopting the new canonical system
\[\left.\begin{gathered} x^3 + y^3 + z^3 + 3mxyz \\ ayz + bxz + cyx \end{gathered}\right\} \begin{gathered} \text{(1)} \\ \text{(2)} \end{gathered}\]
and considering the sextic as the resultant of (1) and (2). It will then be found that every covariant proper (calling its order, which is always an even number, \(2\epsilon\)) will still be a resultant of (2) and of some new form in \(x\), \(y\), \(z\) of order \(\epsilon\)\Fn{For every quantic of an even order in \(x\), \(y\) is a ternary quantic in \(x^2 + xy\), \(y^2 + yx\), \(-xy\), which quantities are proportional to \(x\), \(y\), \(z\) connected by the equation \(xy + xz + yz = 0\).}. The fact of the lowering, by one-half, the order of the form in \(x\), \(y\), \(z\), corresponding to a covariant of any given order in \(x\), \(y\), gives a great (though it may be not an unbalanced) advantage to the new canonical system over the old. On setting out the equation connecting the four completely symmetrical invariants with the square of the skew one of the sextic, and then making this latter equal to zero, we obtain an equation between three absolute invariants of the sextic which may be regarded as the equation to a surface, the analogue of my Bicorn, the \emph{Nomen Triviale} for the bicuspidal unicursal quartic curve. This surface will divide space into two parts, one corresponding to equations of the sixth order with real, the other with conjugate coefficients, or by real linear substitutions transformable into such, the surface itself being the locus of equations of the recurrent form. The facultative part of space, that is, the part corresponding to the case of real coefficients will then separate into two pairs of regions, one pair belonging to the case of 0 and 4, the other to that of 2 and 6 imaginary roots. By this method, however laborious, the solution of the problem of determining the invariantive criteria of the quality of the roots of the sextic (to borrow a term \NFolio{S3}{215}from the chess table) becomes \emph{forced}, and no other mode of attacking the question appears to me to be practicable; nor can it fail to bring into view a surface possessed of remarkable properties\Fn{One may see at a glance that this surface cannot be of a higher order than 7, the integer part of \(30 : 4\). Possibly however, it may not be so high; there will be no difficulty in finding the actual order by means of the known expression for \(R^2\) (Clebsch, \emph{Binäre Formen}, p. 299), in terms of the invariants of even degrees.}.

\Head{\textsc{Scholium.}}
The mode of representing the covariants to a sextic above employed made it imperative, or at least expedient, to discover a method by aid of which the process of alliance, or hyperdetermination, could be performed upon the representative forms themselves, without eliminating one of the variables by means of the equation of condition, and I have obtained the following very general theorem, which, it will presently be seen, contains a solution of the problem in question, and which, as the first example of conditional alliance, or hyperdetermination, it seems to me desirable to put on record.

Let \(\phi\), \(\psi\), \(\ldots\), \(\theta\) be \(i\) homogeneous functions of the orders \(\alpha\), \(\beta\), \(\ldots\), \(\lambda\) in \(i + j\) variables, \(x\), \(y\), \(\ldots\), \(t\) being \(i\) of them and \(u\), \(v\), \(\ldots\), \(z\) the \(j\) others, and let the variables be connected by the \(j\) homogeneous equations
\[L = 0, \quad M = 0, \quad \ldots, \quad N = 0.\]

Call the Jacobian
\[\frac{d(L, M, \ldots, N)}{d(u, v, \ldots, z)} = \Omega.\]

Let \(\Phi\), \(\Psi\), \(\ldots\), \(\Theta\) be the values of \(\phi\), \(\psi\), \(\ldots\), \(\theta\) expressed in terms of \(x\), \(y\), \(\ldots\), \(t\) alone, and let
\[\begin{vmatrix} \delta_{x_1}, & \delta_{y_1}, & \ldots, & \delta_{t_1} \\ \delta_{x_2}, & \delta_{y_2}, & \ldots, & \delta_{t_2} \\ \hdotsfor{4} \\ \delta_{x_i}, & \delta_{y_i}, & \ldots, & \delta_{t_i} \end{vmatrix}^q (\Omega_1^\alpha\Omega_2^\beta \ldots \Omega_i^\lambda\Phi_1\Psi_2 \ldots \Theta_i)\]
be called \(D\), it being understood that the meaning of any subscript, say \(\mu\), is to cause the letters \(x\), \(y\), \(\ldots\), \(t\) to be changed into \(x_\mu\), \(y_\mu\), \(\ldots\), \(t_\mu\). Again let the operative determinant of the \((i + j)\)th order written below
\[\begin{vmatrix} \delta_{x_1}, & \delta_{y_1}, & \ldots, & \delta_{z_1} \\ \delta_{x_2}, & \delta_{y_2}, & \ldots, & \delta_{z_2} \\ \hdotsfor{4} \\ \delta_{x_i}, & \delta_{y_i}, & \ldots, & \delta_{z_i} \\ (\delta_x L)_\epsilon, & (\delta_y L)_\epsilon, & \ldots, & (\delta_z L)_\epsilon \\ (\delta_x M)_\epsilon, & (\delta_y M)_\epsilon, & \ldots, & (\delta_z M)_\epsilon \\ \hdotsfor{4} \\ (\delta_x N)_\epsilon, & (\delta_y N)_\epsilon, & \ldots, & (\delta_z N)_\epsilon \end{vmatrix}\] \NFolio{S3}{216}be called \(J_\epsilon\) (\(\epsilon\) being any of the suffixes 1, 2, 3, \(\ldots\), \(i\)) then it will be found that to a numerical factor près
\[(\Omega_1^{\alpha - q}\Omega_2^{\beta - q} \ldots \Omega_i^{\lambda - q})(J_1 + J_2 + \ldots + J_i)^q(\phi_1\psi_2 \ldots, \theta_i) = D.\]

As a corollary, if the functions \(L\), \(M\), \(\ldots\), \(N\) are all linear in respect to \(u\), \(v\), \(\ldots\), \(z\), and if in respect to 1, \(u\), \(v\), \(\ldots\), \(z\) the resultants of \(\phi\), \(L\), \(M\), \(\ldots\), \(N\); \(\psi\), \(L\), \(M\), \(\ldots\), \(N\); \(\ldots\) are \([\Phi]\), \([\Psi]\), \(\ldots\), \([\Theta]\) (which is what we mean by saying that \(\phi\), \(\psi\), \(\ldots\), \(\theta\) represent \([\Phi]\), \([\Psi]\), \(\ldots\), \([\Theta]\)), it will be easily seen to follow from the above theorem that the \(q\)th alliance of these quantics will be itself \emph{represented by}
\[(J_1 + J_2 + \ldots + J_i)^q(\phi_1\psi_2 \ldots, \theta_i)\FnM{en315}.\]\FnT{en315}{This expression may be put under the more compact form \(J^q\), \(J\) being a matrix in which the first \(i\) lines are the same as those common to \(J_1\), \(J_2\), \(\ldots\), \(J_i\), and the last \(j\) lines are the sums of the corresponding ones in \(J_1\), \(J_2\), \(\ldots\), \(J_i\). Although I had submitted it to a mental process of demonstration (or what seemed such) before sending it to the press, I am not without some little misgiving as to the exactitude of the theorem so far as it regards the higher alliances; for those of the first order it is easily verifiable, and, in that case, it should be noticed that each of the \(i\) terms in the expression given by it will reproduce separately (but under quite a distinct form) the value of the Jacobian of \(\phi\), \(\psi\), \(\ldots\), \(\theta\); \(L\), \(\ldots\), \(N\). Some corresponding simplification in practice, it is not improbable, will apply in the general case, supposing my doubts as to the validity of the theorem to prove unfounded. It is important, and greatly enlarges the horizon of the subject, to remark that, inasmuch as any ternary quadric is linearly transformable into the form \(xy + yz + zx\), it will follow that any binary quantic of an even order, with its train of covariants, may be represented by corresponding ternary forms of half their respective orders, combined with a perfectly general final conic, so that, for example, instead of the form \(xy + yz + zx\), useful though it be as an intermediate step in the evolution of the theory, we may substitute the handier and more advantageous one \(x^2 + y^2 + z^2\) as the auxiliary quadric.}

Thus in the particular case where \(x\), \(y\), \(\ldots\), \(t\) becomes \(x\), \(y\) and \(u\), \(\ldots\), \(z\) becomes \(z\) and \(L\), \(M\), \(\ldots\), \(N\) becomes the single function \(xy + yz + zx\), we see that the \(q\)th alliance of the quantics represented by \(\phi\), \(\psi\) will be itself represented by
\[\left\{\begin{vmatrix} \delta_{x_1}, & \delta_{y_1}, & \delta_{z_1} \\ \delta_{x_2}, & \delta_{y_2}, & \delta_{z_2} \\ y_1 + z_1, & z_1 + x_1, & x_1 + y_1 \end{vmatrix} + \begin{vmatrix} \delta_{x_1}, & \delta_{y_1}, & \delta_{z_1} \\ \delta_{x_2}, & \delta_{y_2}, & \delta_{z_2} \\ y_2 + z_2, & z_2 + x_2, & x_2 + y_2 \end{vmatrix}\right\}^q (\phi_1\psi_2)\]
on replacing \(x_1\), \(y_1\), \(z_1\); \(x_2\), \(y_2\), \(z_2\) by \(x\), \(y\), \(z\) after the differentiations have been executed. It will, of course, be understood that the factors in each cross product of the determinants above are to be taken in \emph{their natural order}, that is,
\[\begin{vmatrix} \delta_{x_1}, & \delta_{y_1}, & \delta_{z_1} \\ \delta_{x_2}, & \delta_{y_2}, & \delta_{z_2} \\ y_1 + z_1, & z_1 + x_1, & x_1 + y_1 \end{vmatrix}^\mu\]
is to be understood to mean, not
\[[\Sigma(x_1 + y_1)(\delta_{x_1}\delta_{y_2} - \delta_{y_1}\delta_{x_2})]^\mu,\]
but
\[[\Sigma(\delta_{x_1}\delta_{y_2} - \delta_{y_1}\delta_{x_2})(x_1 + y_1)]^\mu,\]
and so in general.

\NFolio{S3}{217}The result of this investigation has been to open my eyes to the unquestionable fact that, as we know that the first “Ueberschiebung,” or “transvectant,” or “alliance,” of two or more quantics (names significant and useful enough to indicate the particular modes under which they are considered to be generated) is the ordinary Jacobian, so the right general name for the Ueberschiebung or alliance of any order viewed \emph{per se} (as a \emph{Ding an sich}) and without reference to its mode of origination, which ought to supersede all others, is the \emph{Jacobian of the corresponding order}; or, in other words, the theory of invariants falls into the theory of compound differentiation, and just as \(\left(\frac{du}{dx}\frac{dv}{dy} - \frac{du}{dy}\frac{dv}{dx}\right)\) is called a Jacobian and designated by \(\frac{d(u, v)}{d(x, y)}\), so \(\frac{d^2u}{dx^2}\frac{d^2v}{dy^2} - 2\frac{d^2u}{dxdy}\frac{d^2v}{dxdy} + \frac{d^2u}{dy^2}\frac{d^2v}{dx^2}\) is entitled to be called the second Jacobian and to be designated by \(\frac{d^2(u, v)}{d(x, y)^2}\), and more generally every hyperdeterminant may be designated as a compound differential coefficient (or derivative) of the type \(\frac{d^\alpha d^\beta \ldots}{d(\quad)^\alpha d(\quad)^\beta \ldots}\), where the vacant spaces are to be filled up by the insertion of a certain number of letters, with liberty for any number of them in each parenthesis to be identical with the like number in any other. Since we are now in possession of a definite analogue to ordinary differential coefficients of all orders, I do not know whether I shall be considered too bold or fanciful in suggesting that there ought to exist, in the nature of things, some theorem of development for several sets of variables analogous to Taylor's for a single set: what such theorem is or could be I have at present no conception, but as little, be it remembered, could anyone, even Jacobi himself, before the creation of hyperdeterminants, have had the remotest conception in regard to a function of several variables bearing to \(\left(\frac{d}{dx}\right)^i\phi\) the same relation of analogy as the ordinary functional determinant to \(\frac{d\phi}{dx}\), whether such function could exist, and, if so, what it would be. I have always thought and felt that beyond all others the algebraist, in his researches, needs to be guided by the principle of faith, so well and philosophically defined as “the substance of things hoped for, the evidence of things not seen.”

\UnitStart{27}{PAPER 27}{27. On the Mutual Actions of Derived Invariantive Forms}
\NFolio{S3}{218}\PaperTitle{On the Mutual Actions of Derived Invariantive Forms}
\SourceLine{\emph{Crelle's Journal}, \textsc{lxxxv}. (1878), pp. 89--114.}
Under the general name of \emph{invariantive derivatives} I include invariants, covariants, contravariants, and all the forms that derive in the same sense from a given system of quantics. I am going to establish a principle that makes these forms fruitful and gives any two of them the power to produce new invariantive forms by the action of one on the other. If we confine ourselves to invariants of a single quantic or of a system of quantics, the way to generate them is almost self-evident. For let \(F(a,\penalty300  b,\penalty300  c,\penalty300  \ldots)\), \(G(a,\penalty300  b,\penalty300  c,\penalty300  \ldots)\) be two invariants of the same quantic or of the same system of quantics, and in one of these two functions put \(\frac{d}{da}\), \(\frac{d}{db}\), \(\frac{d}{dc}\), \(\ldots\) in place of \(a\), \(b\), \(c\), \(\ldots\): if we operate with the function so modified on the other, the result will remain invariantive (except when it reduces to zero or to some other numerical constant). Indeed, denote the operations \(\frac{d}{da}\), \(\frac{d}{db}\), \(\ldots\) by \(\dot{a}\), \(\dot{b}\), \(\ldots\), and suppose that an arbitrary substitution in the variables of the given quantics of which \(F\) and \(G\) are derivatives changes the given elements \(a\), \(b\), \(c\), \(\ldots\) into \(a'\), \(b'\), \(c'\), \(\ldots\); then by an elementary principle of the differential calculus we shall have
\[\begin{aligned} & \dot{a}' = \dot{a}\frac{da}{da'} + \dot{b}\frac{db}{da'} + \ldots, \\ & \dot{b}' = \dot{a}\frac{da}{db'} + \dot{b}\frac{db}{db'} + \ldots, \\ & \ldots, \\ & \ldots. \end{aligned}\]
So the substitution contrary to the one in question will change \(\dot{a}\), \(\dot{b}\), \(\dot{c}\), \(\ldots\) into \(\dot{a}'\), \(\dot{b}'\), \(\dot{c}'\), \(\ldots\). Now since \(F(\dot{a},\penalty300  \dot{b},\penalty300  \dot{c},\penalty300  \ldots)\) and \(G(a,\penalty300  b,\penalty300  c,\penalty300  \ldots)\) undergo no change, neither will the result of operating with the first on the second undergo any change under an arbitrary substitution in the variables.

This argument still holds if we replace the invariant \(G\) by any \emph{contravariant}. But in the general case, where the variables enter into both \(F\) and \(G\), we need to draw on additional considerations of a new kind.

\NFolio{S3}{219}Now I note that three kinds of quantities go into making up any quantic---the variables, the literal parts of the coefficients, and finally the numerical multipliers attached to them, which make up, so to speak, the arithmetical equipment of the form. In the old algebra these numerical multipliers were reduced to unity; in modern algebra they are taken equal to the binomial or multinomial numbers.---In the theory I am about to set out, we shall need an equipment that is, so to speak, midway between the two I have just mentioned: that is, the multiplier of any element will be the square root of the binomial or multinomial number it would equal in the ordinary notation for quantics. When the numerical multipliers are put in this form, I shall say that the quantic is a \emph{prepared} quantic.

Note that whatever the numerical equipment of a quantic, any substitution in the variables \emph{induces} a corresponding substitution in the elements. That is, if in the quantic \((\lambda a,\penalty300  \mu b,\penalty300  \nu c,\penalty300  \ldots\Qbr x,\penalty300  y,\penalty300  z,\penalty300  \ldots)^i\) we put linear functions of \(x\), \(y\), \(z\), \(\ldots\) in place of \(x\), \(y\), \(z\), \(\ldots\), the quantic will change into another, \((\lambda A,\penalty300  \mu B,\penalty300  \nu C,\penalty300  \ldots\Qbr x,\penalty300  y,\penalty300  z,\penalty300  \ldots)^i\), in which \(A\), \(B\), \(C\), \(\ldots\) will be linear functions of \(a\), \(b\), \(c\), \(\ldots\). Separate out the coefficients that enter into the given linear functions of \(x\), \(y\), \(z\), \(\ldots\): you get a matrix;---separate out the coefficients that enter into the linear functions of \(a\), \(b\), \(c\), \(\ldots\): you will have another matrix,---and I shall say that this second matrix is \emph{induced} by the first. Since the changes can be made by imperceptible alterations, one might even say, without being too far wrong, that the motion of the variables \emph{induces}, or carries with it, a motion in the elements of a given form. The order of the inducing determinant depends only on the number of variables; that of the induced determinant depends both on the number of variables and on the degree of the form in the variables.

It is clear what is meant by the term contrary matrices. The matrix whose entries serve to express the system of variables \(\xi\), \(\eta\), \(\zeta\), \(\ldots\) as linear functions of the variables \(x\), \(y\), \(z\), \(\ldots\) and the one whose entries serve to express \(x\), \(y\), \(z\), \(\ldots\) as linear functions of \(\xi\), \(\eta\), \(\zeta\), \(\ldots\) will be called contrary matrices\Fn{A more precise word than \emph{inverse} or \emph{reciprocal}, which are sometimes used in a looser sense as to the \emph{absolute} magnitude of the entries in question.}, and likewise the two substitutions whose coefficients are given by two contrary matrices will be called contrary substitutions.

With that settled, I am in a position to state the following fundamental theorem. \emph{In a prepared quantic, two contrary substitutions in the variables induce two contrary substitutions in the elements.} The preparation described above is the condition needed for the validity \NFolio{S3}{220}of the theorem: if the quantic were not duly \emph{prepared} in the way indicated, contrary substitutions in the variables would not induce contrary substitutions in the elements. Before going into the proof of this theorem, I will recall that the matrix produced by multiplying two matrices, and consequently any number of matrices, and the matrix produced by multiplying their respective contraries are themselves contrary matrices---this statement assumes, however, that the matrices are multiplied by combining their entries row by column or column by row, but not row by row or column by column.

Consider for a moment a matrix of the form
\[\begin{matrix} 1 & r' & & & & & & & & & \\ r & 1 & s' & & & & & & & & \\ & s & 1 & t' & & & & & & & \\ & & t & 1 & \cdot & & & & & & \\ & & & \cdot & \cdot & \cdot & & & & & \\ & & & & \cdot & \cdot & \cdot & & & & \\ & & & & & \cdot & \cdot & \cdot & & & \\ & & & & & & \cdot & 1 & \tau' & & \\ & & & & & & & \tau & 1 & \sigma' & \\ & & & & & & & & \sigma & 1 & \rho' \\ & & & & & & & & & \rho & 1 \end{matrix}\]
in which all the blank places in the square that has the line of ones as one of its diagonals are to be filled with zeros.

If we keep only terms of the first degree in \(r\), \(s\), \(t\), \(\ldots\), the value of the determinant is \(1 - rr' - ss' - tt' \ldots\). So far as we may use this approximate value, the derivatives of the determinant with respect to \(r\), \(s\), \(t\), \(\ldots\) will have the values \(-r'\), \(-s'\), \(-t'\), \(\ldots\) and vice versâ. So if we give infinitesimal values to \(r\), \(s\), \(t\), \(\ldots\) and set each of the primed letters to zero, the matrix
\[\text{[A.]}\quad \left\{\begin{matrix} 1 & & & & & & & & & & \\ r & 1 & & & & & & & & & \\ & s & 1 & & & & & & & & \\ & & t & 1 & & & & & & & \\ & & & \cdot & \cdot & & & & & & \\ & & & & \cdot & \cdot & & & & & \\ & & & & & \cdot & \cdot & & & & \\ & & & & & & \cdot & 1 & & & \\ & & & & & & & \tau & 1 & & \\ & & & & & & & & \sigma & 1 & \\ & & & & & & & & & \rho & 1 \end{matrix}\right.\]
\NFolio{S3}{221}will have as its contrary the matrix
\[\text{[B.]}\quad \left\{\begin{matrix} 1 & \bar{r} & & & & & & & & & \\ & 1 & \bar{s} & & & & & & & & \\ & & 1 & \bar{t} & & & & & & & \\ & & & 1 & \cdot & & & & & & \\ & & & & \cdot & \cdot & & & & & \\ & & & & & \cdot & \cdot & & & & \\ & & & & & & \cdot & \cdot & & & \\ & & & & & & & 1 & \bar{\tau} & & \\ & & & & & & & & 1 & \bar{\sigma} & \\ & & & & & & & & & 1 & \bar{\rho} \\ & & & & & & & & & & 1 \end{matrix}\right.,\]
in which \(\bar{r}\), \(\bar{s}\), \(\bar{t}\), \(\ldots\) are to be replaced by \(-r\), \(-s\), \(-t\), \(\ldots\).

I will first establish the law of the induction of contraries for a duly prepared binary quantic, \(x\) and \(y\) being the variables and \(a\), \(b\), \(c\), \(\ldots\) the elements.

If the law of contraries holds for substitutions whose matrix has determinant unity, it will hold for any substitutions. Moreover, it is easily proved that any substitution of determinant \(= 1\) in \(x\), \(y\) can be carried out by three successive \emph{simple} substitutions, that is, by successively substituting \(x + hy\) for \(x\), \(y + kx\) for \(y\), and \(x + ly\) for \(x\). So by a remark made earlier, the proof we want comes down to the case of a \emph{simple} substitution, that is, the substitution of \(x + hy\) for \(x\). But this substitution itself can be carried out by an infinite succession of substitutions of the form \(x + \epsilon y\), where \(\epsilon\) is infinitesimal. So by the same remark we have only to establish the law of contraries when we substitute \(x + \epsilon y\) for \(x\) in the prepared form
\[\begin{aligned} & ax^i + \surd(i)bx^{i-1}y + \surd\left\{\frac{i(i-1)}{2}\right\}cx^{i-2}y^2 + \ldots \\ & \quad + \surd\left\{\frac{i(i-1)}{2}\right\}hx^2y^{i-2} + \surd(i)kxy^{i-1} + ly^i. \end{aligned}\]

Let
\[a'x^i + \surd(i)b'x^{i-1}y + \ldots + \surd(i)k'xy^{i-1} + l'y^i\]
be what the form becomes after this substitution, so that
\[\begin{aligned} & a' = a, \quad b' = b + \surd(i)\epsilon a, \quad c' = c + \surd\{2(i-1)\}\epsilon b, \quad \ldots, \\ & \quad k' = k + \surd\{2(i-1)\}\epsilon h, \quad l' = l + \surd(i)\epsilon k, \end{aligned}\]
and put
\[\surd(i)\epsilon = r, \quad \surd\{2(i-1)\}\epsilon = s, \quad \surd\{3(i-2)\}\epsilon = t, \quad \ldots, \quad \surd\{2(i-1)\}\epsilon = s', \quad \surd(i)\epsilon = r'.\]
\NFolio{S3}{222}The matrix of the substitution by which \(a\), \(b\), \(c\), \(\ldots\) are transformed into \(a'\), \(b'\), \(c'\), \(\ldots\) will be the special case of matrix [A.] in which the system of quantities \(r\), \(s\), \(t\), \(\ldots\), \(\tau\), \(\sigma\), \(\rho\), which I denote here by \(r\), \(s\), \(t\), \(\ldots\), \(t'\), \(s'\), \(r'\), is reversible, that is, we have
\[r = r', \quad s = s', \quad t = t', \quad \ldots..\]
Now instead of the substitution \(\begin{matrix} 1 & \epsilon \\ 0 & 1 \end{matrix}\) in \(x\), \(y\), take the contrary substitution \(\begin{matrix} 1 & 0 \\ -\epsilon & 1 \end{matrix}\), that is, the simple substitution of \(y - \epsilon x\) for \(y\). It is obvious that the induced substitution will be given by matrix [B.] \emph{with the same values} of \(r\), \(s\), \(t\), \(\ldots\), \(t'\), \(s'\), \(r'\) as before. But these two matrices are contrary. So the theorem is proved for binary forms. We see why the quantic must be \emph{prepared} as to its numerical equipment. Without this preparation, the two induced matrices, which are always of the two forms [A.] and [B.], would no longer be contrary. For the system of quantities \(r\), \(s\), \(t\), \(\ldots\), \(t'\), \(s'\), \(r'\) is reversed between the two forms, and with the primed and unprimed letters no longer having the same values, the two matrices [A.] and [B.] would cease to correspond.

As an example of the theorem just established, consider the very simple case of the prepared form \(ax^2 + \surd(2)bxy + cy^2\).

In \(x\), \(y\) make the substitution of \(fx + gy\) for \(x\) and \(hx + ky\) for \(y\) (where for greater simplicity I will suppose that \(fk - gh = 1\)). The values induced in \(a\), \(b\), \(c\) will correspond to the matrix
\[\begin{matrix} f^2, & \surd(2)fh, & h^2, \\ \surd(2)fg, & fk + gh, & \surd(2)hk, \\ g^2, & \surd(2)gk, & k^2, \end{matrix}\]
whose inverse, leaving out the common factor \(fk - gh\), will be
\[\begin{matrix} k^2, & -\surd(2)gk, & g^2, \\ -\surd(2)kh, & gh + fk, & -\surd(2)fg, \\ h^2, & -\surd(2)fh, & f^2, \end{matrix}\]
which is obviously the induced matrix for the substitution of \(kx - hy\) for \(x\) and \(-gx + fy\) for \(y\): that is, the two contrary substitutions \(\begin{matrix} f & g \\ h & k \end{matrix}\), \(\begin{matrix} k & -h \\ -g & f \end{matrix}\) in the variables induce contrary substitutions in the elements \(a\), \(b\), \(c\).

I will add two observations. The first will be used in the general proof, and the second will make it easier to apply the principle I am about to base on the law of contraries.

\(1\)st. It is obvious that to \emph{prepare} a quantic the numerical multipliers need not be the binomial numbers themselves; \NFolio{S3}{223}it is enough that the ratios between these multipliers be the same as those between the binomial numbers.

\(2\)nd. If we apply two contrary substitutions to the variables in two quantics having the same elements but different numerical multipliers, the induced substitutions will be contrary provided the products of the multipliers attached to the same element in the two quantics follow the law of the multipliers in a prepared quantic. Thus, as a special case, if we introduce two contrary substitutions, one in a quantic of the normal form \((a,\penalty300  b,\penalty300  c,\penalty300  \ldots\Qbr x,\penalty300  y)^i\), the other in a quantic whose elements are the same but have no numerical multipliers (that is, in two quantics with the same elements, one written according to the old method, the other according to the modern method), the two substitutions induced in the elements will be contrary. This observation lets us avoid the inconvenience of introducing square roots that must disappear from the results.

Let us turn to the application of the theorem on contrary substitutions. Let \(F(a,\penalty300  b,\penalty300  c,\penalty300  \ldots : x,\penalty300  y)\) be a covariant of a quantic or of a system of quantics: as before, write \(\dot{a}\), \(\dot{b}\), \(\dot{c}\), \(\ldots\) for \(\frac{d}{da}\), \(\frac{d}{db}\), \(\frac{d}{dc}\), \(\ldots\). I say that \(F(\dot{a},\penalty300  \dot{b},\penalty300  \dot{c},\penalty300  \ldots : x,\penalty300  y)\) will have all the properties of a contravariant, that is, if \(G(a,\penalty300  b,\penalty300  c,\penalty300  \ldots : x,\penalty300  y)\) is any contravariant of the same quantic or of the same system, \(F(\dot{a},\penalty300  \dot{b},\penalty300  \dot{c},\penalty300  \ldots : x,\penalty300  y)\) applied as an operator to the form \(G(a,\penalty300  b,\penalty300  c,\penalty300  \ldots : x,\penalty300  y)\) will give a contravariant. The statement assumes, however, that the quantics are each expressed in their prepared forms or else (which comes to the same thing) that one of the two forms \(F\) and \(G\) belongs to a system of full quantics (that is, quantics whose elements carry binomial numbers) and the other to a system of empty quantics (that is, quantics whose elements have no binomial multipliers). On this condition the form \(F \Refmark G\), that is, the result of the operation of the covariant \(F\) on the contravariant \(G\), will be a contravariant of the system to which \(G\) belongs. If, on the other hand, \(F\) is a contravariant and \(G\) a covariant, the result \(F \Refmark G\) of the operation of \(F\) on \(G\) will be a covariant. For greater simplicity, I will assume in what follows that the forms in question are presented in their prepared form.

I now turn to the ways of generating derived forms that we get if, in the derived form \(F(a,\penalty300  b,\penalty300  c,\penalty300  \ldots : x,\penalty300  y)\), which may be a covariant or a contravariant, we replace not only the elements \(a\), \(b\), \(c\), \(\ldots\) by their symbolic inverses, that is, by \(\dot{a} = \frac{d}{da}\), \(\dot{b} = \frac{d}{db}\), \(\dot{c} = \frac{d}{dc}\), \(\ldots\), but at the same time the variables \(x\), \(y\) by their symbolic inverses, that is, by
\[\dot{x} = \frac{d}{dx}, \quad \dot{y} = \frac{d}{dy}.\]
\NFolio{S3}{224}Let \(\Phi\) be what \(F\) becomes after this replacement, so that
\[\Phi = F(\dot{a}, \dot{b}, \dot{c}, \ldots : \dot{x}, \dot{y})\]
and let \(G(a,\penalty300  b,\penalty300  c,\penalty300  \ldots : x,\penalty300  y)\) be a second derived form of the same system, which may be a covariant or a contravariant. Then, according as the product \(F.G\) (that is, \(F(a,\penalty300  b,\penalty300  c,\penalty300  \ldots : x,\penalty300  y)\) multiplied by \(G(a,\penalty300  b,\penalty300  c,\penalty300  \ldots : x,\penalty300  y)\)) is a covariant or a contravariant, the result \(\Phi \Refmark G\) of the operation of \(\Phi\) on \(G\) will likewise be a covariant or a contravariant.

Consider also the operation \(\Psi\) that results from a derived form \(F\) when, without altering the elements, we replace only the variables \(x\), \(y\) by their symbolic inverses \(\dot{x} = \frac{d}{dx}\), \(\dot{y} = \frac{d}{dy}\). In this case, as in the first case we considered, in which we replaced only the elements (and not the variables) by their symbolic inverses, the character of \(F\) is reversed: from a covariant it becomes a contravariant and vice versâ. In a word: one symbolic inversion reverses the character of \(F\), two simultaneous inversions reproduce it. These propositions need no formal proof; they follow from the two principles:

\(1\)st. that the course of motion of any system of letters is contrary to that of their symbolic inverses,

\(2\)nd. that the motions induced in the elements\Fn{Combining these two principles, we see that the second can be stated not only for the elements but for their symbolic inverses as well.} of a \emph{prepared} quantic by two contrary motions of the variables are themselves contrary.

Let us give the name differentiant in \(x\) to a function \(D'\) of the elements of a binary quantic or of a system of several binary quantics that has the property of remaining unchanged after the substitution of \(x + hy\) for \(x\), that is, that in the full notation, with binomial multipliers attached to the elements, satisfies the identity
\[\Sigma(a\dot{b} + 2b\dot{c} + 3c\dot{d} + \ldots + ik\dot{l})D' = 0.\]

Similarly let \({}'D\) be a differentiant in \(y\), that is, a function of the elements satisfying the identity
\[\Sigma\{ib\dot{a} + (i-1)c\dot{b} + \ldots + l\dot{k}\}{}'D = 0.\]
For prepared quantics these equations take the form
\[\Sigma[\surd(n)a\dot{b} + \surd\{2(n-1)\}b\dot{c} + \ldots + \surd\{2(n-1)\}h\dot{k} + \surd(n)k\dot{l}]D' = 0 \tag{1}\]
\[\Sigma[\surd(n)b\dot{a} + \surd\{2(n-1)\}c\dot{b} + \ldots + \surd\{2(n-1)\}k\dot{h} + \surd(n)l\dot{k}]{}'D = 0. \tag{2}\]
It is known that \(D'\) will always be the coefficient of the highest power of \(x\) in some covariant of the system and \({}'D\) the coefficient of the highest power of \(y\) \NFolio{S3}{225}in some contravariant. And since, on substituting the symbolic inverses for the elements, the result of the contravariant's action on the covariant will by our last theorem be a covariant, and the coefficient of the highest power of \(x\) a differentiant in \(x\), it follows that the action of a differentiant in \(y\) \emph{made operative} (by symbolic inversion) on a differentiant in \(x\) will give rise to a differentiant in \(x\). In other words, if \(\dot{\Phi}\) is a function (of the systems of \(\dot{a}\), \(\dot{b}\), \(\dot{c}\), \(\ldots\)) that satisfies equation (2) when we replace \(a\), \(b\), \(c\), \(\ldots\) in it by \(\dot{a}\), \(\dot{b}\), \(\dot{c}\), \(\ldots\) and \(\dot{a}\), \(\dot{b}\), \(\dot{c}\), \(\ldots\) by \(\frac{d}{d\dot{a}}\), \(\frac{d}{d\dot{b}}\), \(\frac{d}{d\dot{c}}\), \(\ldots\), that is, by \(\ddot{a}\), \(\ddot{b}\), \(\ddot{c}\), \(\ldots\), and if \(D'\) satisfies equation (1), then \(\dot{\Phi}D'\) must satisfy the same equation (1).

To give an independent proof of this conclusion, I will call \(\Omega'\) the operator that reduces \(D'\) to zero, and \({}'\Omega\) the one that reduces \({}'D\) to zero. Since the proof is essentially the same for a system as for a single quantic, for greater simplicity we will confine ourselves to the latter case, which lets us drop the summation signs (\(\Sigma\)). Obviously the proposition we want to establish will be true if the two operations \(\dot{\Phi}\Omega'\) and \(\Omega'\dot{\Phi}\), which we get by applying the operation \(\dot{\Phi}\) and the operation \(\Omega'\) one after the other in different orders, do not differ, or, what comes to the same thing, if \(\dot{\Phi}\Omega'\) and \(\Omega'\dot{\Phi}\) do not differ in operative power.

Now let us confine ourselves for the moment to any single term, for example the term \(\lambda p\dot{q}\) in \(\Omega'\) (\(\lambda\) being a number), and consider the difference between the operation of \(p\dot{q}\dot{\Phi}\) and that of \(\dot{\Phi}p\dot{q}\). Since it is only the presence of \(\dot{p}\) in \(\dot{\Phi}\) that produces this difference, let us examine the effect of each term \(M\dot{p}^i\) separately, where \(M\) does not contain \(\dot{p}\). By Leibniz's theorem, the difference between the effect of \(\dot{p}^i(p\dot{q})\) and that of \(p\dot{q}(\dot{p}^i)\) will be \(\dot{q}i\dot{p}^{i-1}\), that is, \(\dot{q}\frac{d}{d\dot{p}}(\dot{p}^i)\) or \(\dot{q}\ddot{p}(\dot{p}^i)\).

So the operative difference between \(p\dot{q}\dot{\Phi}\) and \(\dot{\Phi}p\dot{q}\) will be \(\dot{q}\ddot{p}\dot{\Phi}\), and consequently the total operative difference between \(\Omega'\dot{\Phi}\) and \(\dot{\Phi}\Omega'\) will be \(\Sigma(\lambda\dot{q}\ddot{p}\dot{\Phi})\). That is, it will be what \(\Omega'\) becomes when, after reversing the order of the letters in each conjunction \(a\dot{b}\), \(b\dot{c}\), \(c\dot{d}\) that occurs in it, we replace the undotted letters by the once-dotted letters and the latter by the twice-dotted letters. This shows that the operative difference between \(\dot{\Phi}\Omega'\) and \(\Omega'\dot{\Phi}\) will be zero, since by hypothesis \(\dot{\Phi}(\dot{a},\penalty300  \dot{b},\penalty300  \dot{c},\penalty300  \ldots)\) is a differentiant in \(y\) of the expression into which the given quantic (or the given simultaneous quantics) changes when we replace the elements \(a\), \(b\), \(c\), \(\ldots\) by their inverses \(\dot{a}\), \(\dot{b}\), \(\dot{c}\), \(\ldots\), and since \(\Omega'\) changes into \({}'\Omega\) when we reverse the order of the elements. I will add just one example to illustrate this result, and to avoid using square roots I will use the full form for the operands and the empty form for the operators.

\NFolio{S3}{226}Let the quantic \((x, y)^3\) be given, and let us choose its discriminant
\[a^2d^2 + 4ac^3 + 4db^3 - 3b^2c^2 - 6abcd.\]
Differentiating this invariant with respect to \(a\), and treating it for the moment as a differentiant in \(y\), I get the new differentiant in \(y\)
\[ad^2 - 3bcd + 2c^3.\]

To get the corresponding operator for the empty form, we have to put \(\frac{b}{3}\), \(\frac{c}{3}\) in place of \(b\), \(c\), which gives the operator
\[27\dot{a}\dot{d}^2 - 9\dot{b}\dot{c}\dot{d} + 2\dot{c}^3.\]
Let us apply this operator to the differentiant in \(x\) that we get by multiplying the discriminant by \(ac - b^2\) and that is given by
\[4a^2c^4 - 7ab^2c^3 - (6a^2bd - 3b^4)c^2 + (a^3d^2 + 10ab^3d)c - a^2b^2d^2 - 4b^5d.\]
The result of the indicated differentiations will be
\[192a^2c - 84ab^2 - 270ab^2 + 108a^2c - 108ab^2 + 162a^2c = 462a(ac - b^2),\]
which is obviously a differentiant in \(x\), as it ought to be. Let us move quickly to the proof of the analogous theorems for derived forms in any number of variables.

Since the law of contrary motions is true for duly prepared binary quantics, it will also hold for similarly prepared ternary quantics. For let \(i\) be the degree of a quantic in its variables \(x\), \(y\), \(z\). Arrange it in ascending powers of \(z\), and obviously each of the binary quantics multiplying these powers will be duly prepared. The first will have as its numerical equipment the square roots of the binomial numbers of order \(i\), the second the square roots of the binomial numbers of order \(i - 1\), each multiplied by \(\surd i\), the third the square roots of the binomial numbers of order \(i - 2\), each multiplied by \(\surd\frac{1}{2}i(i - 1)\), and so on. Now it is easy to see, as before, that the theorem will hold for any substitutions if it holds for substitutions whose determinant is unity, and every substitution of the latter kind can be carried out by a succession of simple substitutions of the form \(x + hy\); \(y + kz\), etc. So we need prove the theorem only for a single substitution of this kind, such as \(x + hy\). But for this substitution, all the quantics in \(x\), \(y\) that I have spoken of being duly prepared, we have already proved that the theorem holds. So the theorem holds for every ternary quantic. In the same way we pass from ternary to quaternary quantics and so on, step by step, to quantics in any number of variables. Moreover, it is easy to see that the proof can be extended without difficulty to multipartite quantics, that is, to those containing any number of systems of \NFolio{S3}{227}variables. For since each of these systems is subject to a separate substitution, the system of elements will undergo a substitution composed of the substitutions induced by each of the partial substitutions in a single system of variables. Moreover, two contrary substitutions applied to any one of the systems of variables will induce two contrary substitutions in the elements.

If, to make the statements simpler, we confine ourselves to unipartite quantics, we may sum up the consequences of the principles established by saying that an invariantive derivative of any system of prepared unipartite quantics remains an invariantive derivative when we substitute the symbolic inverses for either the variables or the elements, or for both at once, with the distinction that in the former case the character changes to its opposite and in the latter it remains the same.---In my first papers on this subject in the \emph{Quarterly Journal of Mathematics} I already gave this law in substance, using the full form for the operands and the empty form for the operators---but I believe no one has ever given the proof.---It is the luminous and most unexpected idea of the law of contrary motions in \emph{prepared} quantics that simplifies the theory and makes the proof almost intuitive.

\ShortRule
The \emph{prepared} form, however, should be used only exceptionally to write quantics.---Among the other advantages of the ordinary notation one may mention the \emph{permanence} of each expression for a differentiant, that is, a differentiant belonging to a quantic of any degree will remain a differentiant of every quantic in the same number of variables and of higher degree. For suppose
\[\Omega = a\dot{b} + 2b\dot{c} + \ldots + ik\dot{l} \text{ and } \Omega F(a, b, c, \ldots, l) = 0.\]
It is obvious that if we enlarge \(\Omega\) by adding the terms
\[(i + 1)l\dot{m} + \text{etc.}\]
and denote the enlarged operation \(\Omega\) by \(\Omega_1\), we shall have
\[\Omega_1 F(a, b, c, \ldots, l) = 0.\]
In this notation a covariant or contravariant belonging to any given quantic will therefore also belong to every other quantic in the same number of variables that, while depending on the same elements, nevertheless rises to a higher degree\Fn{It may happen that a differentiant that is irreducible for a given degree of its quantic ceases to be so for a higher degree. This happens, for example, with the discriminant of the binary form of the third or fifth degree (it goes without saying that when we raise the degree, we increase the number of elements at the same time). So some differentiants are absolutely irreducible and others only conditionally so. Thus \(a^2d - 3abc + 2b^3\) belongs to the first category, \(a^2d^2 + 4ac^3 + 4db^3 - 3b^2c^2 - 6abcd\) to the second; for if we assign it to the quantic \((a,\penalty300  b,\penalty300  c,\penalty300  d,\penalty300  e\Qbr x,\penalty300  y)^4\), it can be expressed in the form
\[(ac - b^2)(ae - 4bd + 3c^2) - a(ace - ad^2 + 2bcd - c^3 - b^2e),\]
that is, it becomes an integral function of the four differentiants
\[a, \quad ac - b^2, \quad ae - 4bd + 3c^2, \quad ace - ad^2 + 2bcd - c^3 - b^2e.\]
}.

\NFolio{S3}{228}Moreover, in this notation there are ways of giving a single differentiant the power, so to speak, to propagate its kind, without acting on another form of the same kind and without being acted on by one.---Here is an example of this kind of propagation. Let \(F(a,\penalty300  b,\penalty300  c,\penalty300  \ldots,\penalty300  l)\) be a differentiant in \(x\) of order \(j\) in the elements of a given binary quantic \((a,\penalty300  b,\penalty300  c,\penalty300  \ldots,\penalty300  l\Qbr x,\penalty300  y)^j\). Replace the elements \(a\), \(b\), \(c\), \(\ldots\), \(l\) of \(F\) by \(s_0\), \(s_1\), \(s_2\), \(\ldots\), \(s_j\), where \(s_q\) denotes the sum of the \(q\)th powers of the roots \(\frac{x}{y}\) of the given quantic. Then \(a^\mu F(s_0,\penalty300  s_1,\penalty300  s_2,\penalty300  \ldots,\penalty300  s_j)\) will still be a differentiant in \(x\) of the same quantic, \(\mu\) being a number equal to the order of the transformed differentiant. For if we apply the familiar formulas of the differential calculus for passing from one given system of independent variables to another to the expression \(\frac{d}{d\alpha_1} + \frac{d}{d\alpha_2} + \ldots + \frac{d}{d\alpha_j}\), where \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_j\) denote the values of \(\frac{x}{y}\) that make the given quantic vanish, this expression will be transformed into each of the two expressions
\[-[a\dot{b} + 2b\dot{c} + 3c\dot{d} + \ldots], \quad [s_0\dot{s}_1 + 2s_1\dot{s}_2 + 3s_2\dot{s}_3 + \ldots].\]
Consequently, if the identity \((a\dot{b} + 2b\dot{c} + \ldots)D = 0\) is satisfied, so will the corresponding identity \((s_0\dot{s}_1 + 2s_1\dot{s}_2 + \ldots)\Delta = 0\), \(\Delta\) denoting the transform of \(D\) under the stated rule. And since to each differentiant there belongs just one covariant of which it is a leading coefficient, we have a way of passing by an easy substitution from an invariant or covariant to another covariant, which will in general have a different degree in the variables. Thus, for example, if we take the invariant \(ae - 4bd + 3c^2\) belonging to the quantic \((a,\penalty300  b,\penalty300  c,\penalty300  d,\penalty300  e\Qbr x,\penalty300  y)^4\) as a differentiant in \(x\), we see that, \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) being the four values of \(\frac{x}{y}\) that make the given quantic vanish,
\[a^4\{4(\alpha^4 + \beta^4 + \gamma^4 + \delta^4) - 4(\alpha + \beta + \gamma + \delta)(\alpha^3 + \beta^3 + \gamma^3 + \delta^3) + 3(\alpha^2 + \beta^2 + \gamma^2 + \delta^2)^2\}\]
will also be a differentiant in \(x\) of the given quantic. It is easy to verify that this expression is
\[a^4[\frac{1}{3}\{\Sigma(\alpha - \beta)^2\}^2 - \frac{2}{3}\Sigma(\alpha\gamma - \beta\delta)^2] = -b(ac - b^2)^2 - \frac{3}{2}a^2(ae - 4bd + 3c^2);\]
thus the invariant \(ae - 4bd + 3c^2\) gives rise to the differentiant \(ac - b^2\), whose weight is equal to \(\frac{2.4}{2} - 2\) and which consequently serves to determine a \NFolio{S3}{229}quadratic covariant of order 2 in the elements. Thus an invariant has served to produce a covariant. The two ways of representing differentiants, in terms of the elements and in terms of the roots, give a proof of a rather important theorem in the theory of partitions that it might be difficult to establish by a direct proof. Here is what the theorem says. Let us denote by \((n : i, j)\) the number of ways of making up a number \(n\) with \(j\) of the numbers 0, 1, 2, \(\ldots\), \(i\): it is known that \((n : i, j) = (n : j, i)\) and it is easy to see that if
\[m + \mu = ij, \quad (m : i, j) = (\mu : i, j).\]

This being settled, the theorem in question says that for values of \(m\) not exceeding \(\frac{1}{2}ij\), \((m : i, j)\) may be equal to \((m - 1 : i, j)\) or greater than that number, but not less than it. Or, what comes to the same thing, if \(m\) is greater than \(\frac{1}{2}ij\), \((m : i, j)\) cannot be greater than \((m - 1 : i, j)\). Either proposition implies the other by virtue of the equality \((m : i, j) = (ij - m : i, j)\). It is the first I want to establish, and I will establish it by means of the second. Once the proof is complete, I shall make an easy generalization of both the theorem and the proof that leads to it, extending them to systems of pairs \(i\), \(j\).

By virtue of the equation \(\Omega D = 0\), we know from the valuable observation first made by Mr. Cayley that the number of linearly independent differentiants of order \(j\) in the elements and of weight \(w\) in \(x\), belonging to a given binary quantic of degree \(i\), must be equal to \((w : i, j) - (w - 1 : i, j)\).

Without even using this proposition, which is certainly true but requires us to verify the independence of the equations that we get by satisfying the identity \(\Omega D = 0\), we can say with absolute certainty that the number of differentiants in question \emph{cannot be less than} \((w : i, j) - (w - 1 : i, j)\), which is enough for the proposed proof. Now I say there can be no differentiants for which \(w\) is greater than \(\frac{1}{2}ij\). For by virtue of the identity \(\Omega = a\Sigma\frac{d}{d\alpha}\) any differentiant must be of the form \(a^j\Sigma(\alpha - \alpha')(\alpha'' - \alpha''')(\alpha^{\text{iv}} - \alpha^{\text{v}}) \ldots\), where the number of factors is \(w\) and each \(\alpha\) is one of the \(i\) values of \(\frac{x}{y}\) that make the given quantic of degree \(i\) vanish, with, of course, no restriction on repeating the same roots. Since the order of this symmetric function in the coefficients is \(j\), we conclude by a well-known theorem of ordinary algebra that no root \(\alpha\) can appear more than \(j\) times, but two letters appear in each of the \(w\) factors. So the weight \(w\) is half the total number of these appearances. Now since no letter appears more than \(j\) times, the total number of appearances will have \(ij\) as its maximum, and consequently the maximum value of \(w\) is \(\frac{1}{2}ij\). That is, there are no \NFolio{S3}{230}differentiants for which \(w\) exceeds \(\frac{1}{2}ij\). So, since there are always \((w : i, j) - (w - 1 : i, j)\) \emph{at least} (I say \emph{at least} so as not to rely on the verification of independence mentioned above), it follows that for \(w > \frac{1}{2}ij\), \((w : i, j)\) cannot exceed \((w - 1 : i, j)\), and consequently that for \(w = \frac{1}{2}ij\) or for \(w < \frac{1}{2}ij\), \((w : i, j)\) cannot be less than \((w - 1 : i, j)\), which was to be proved. We can extend this argument starting from the proposition that for any number of quantics, for example for two quantics \((a,\penalty300  b,\penalty300  c,\penalty300  \ldots,\penalty300  l\Qbr x,\penalty300  y)^i\), \((a',\penalty300  b',\penalty300  \ldots,\penalty300  f'\Qbr x,\penalty300  y)^{i'}\), the number of differentiants of weight \(w\) in \(x\), of order \(j\) in \(a\), \(b\), \(c\), \(\ldots\) and of order \(j'\) in \(a'\), \(b'\), \(\ldots\) is given, or at least bounded below,\Fn{Leaving aside the unproved independence of the equations given by applying the operator \(\left(a\frac{d}{db} + 2b\frac{d}{dc} + \ldots\right) + \left(a'\frac{d}{db'} + 2b'\frac{d}{dc'} + \ldots\right)\).} by the difference of two denumerants, one of which is the number of solutions in positive integers of the system
\[\begin{gathered} x_0 + x_1 + \ldots + x_i = j, \quad y_0 + y_1 + \ldots + y_{i'} = j', \\ x_1 + 2x_2 + \ldots + ix_i + y_1 + 2y_2 + \ldots + i'y_{i'} = w, \end{gathered}\]
and the other the denumerant of the system that results when we replace \(w\) in it by \(w - 1\). By proceeding in this way, and after proving by the same method we used above and by means of the symmetric functions of the roots of the two given quantics that the maximum value of \(w\) is \(\frac{ij + i'j'}{2}\), we will reach the analogous conclusion that the difference between these two denumerants can never be negative, a conclusion that remains true in general. We can give this result the following remarkable statement: Expand the product of any number of functions
\[\begin{aligned} & [(1 - a)(1 - at)(1 - at^2) \ldots (1 - at^i)]^{-1} \times \\ & [(1 - b)(1 - bt)(1 - bt^2) \ldots (1 - bt^k)]^{-1} \times \\ & [(1 - c)(1 - ct)(1 - ct^2) \ldots (1 - ct^l)]^{-1} \times \\ & \ldots, \end{aligned}\]
in powers of \(a\), \(b\), \(c\), \(\ldots\), and look in this expansion for the function of \(t\) multiplying any given product of powers of \(a\), \(b\), \(c\), \(\ldots\). This function, arranged in ascending powers of \(t\), will show a series of numerical coefficients distributed symmetrically about its middle, with values that do not decrease from either end to the one term or the two terms that form the middle of the series.

The importance of this proposition for the theory of invariants lies in the fact it states, namely that \emph{the analytical expression} for the number of linearly independent differentiants of a given system of \NFolio{S3}{231}binary quantics is always positive or zero, provided these differentiants are of a conceivable form, that is, provided the given weight \(w\) does not exceed the maximum it can have. On the contrary, for inconceivable differentiants, that is, those whose given weight \(w\) exceeds the maximum, the analytical expression for the number is always negative or zero.

The law of increase and decrease just cited can be expressed by means of a transformation that is easy to verify. If we confine ourselves to a single quantic, the statement is that if \(\chi(\theta)\) denotes either of the two products
\[\begin{aligned} & (1 - 2a\cos\theta + a^2)(1 - 2a\cos 3\theta + a^2) \ldots \{1 - 2a\cos(2q + 1)\theta + a^2\}, \\ & (1 - a)(1 - 2a\cos 2\theta + a^2)(1 - 2a\cos 4\theta + a^2) \ldots (1 - 2a\cos 2q\theta + a^2), \end{aligned}\]
the fraction \(\frac{\sin\theta}{\chi(\theta)}\), expanded in positive powers of \(a\) and the sines of multiples of \(\theta\), will be \emph{omnipositive}, that is, it will contain only positive numerical coefficients.---The same conclusion will hold when we multiply together several functions of either form of \(\chi\), namely
\[\chi(a, q, \theta)\chi(a', q', \theta) \ldots..\]
If we denote this product by \(\Pi\chi(\theta)\), the expansion of \(\frac{\sin\theta}{\Pi\chi(\theta)}\) in powers of \(a\), \(a'\), \(a''\), \(\ldots\) and their combinations, and in sines of multiples of \(\theta\), will be omnipositive.

It appears that this theorem still holds when we consider the integral function \(\sin\theta\Pi\chi(\theta)\) in place of the fractional function, but I have no proof. In the simple case of \(\sin\theta\chi(\theta)\) this would amount to saying that the coefficients of the powers of \(t\) in the expansion of
\[(1 + a)(1 + at)(1 + at^2) \ldots (1 + at^i),\]
which obviously forms a symmetrical series, have the same property as the coefficients of the expansion of the reciprocal function, that is, their values may increase or stay the same on passing from either end of the series toward the middle, but they can never decrease.---It appears that an analogous proposition could be put forward for the product \(\phi(1)\phi(t)\phi(t^2) \ldots \phi(t^i)\), where \(\phi(x)\) denotes
\[1 + ax + a^2x^2 + \ldots + a^jx^j,\]
and for still more general forms.

\ShortRule
\NFolio{S3}{232}In the foregoing investigations I came upon an exact proof of the fundamental theorem of the theory of invariants, which its illustrious author, Mr. Cayley, accepted as true on the strength of a purely empirical \emph{à posteriori} induction, and whose correctness a distinguished writer on binary forms has called into question, apparently through a misunderstanding of Mr. Cayley's explanation of the source of the erroneous conclusion he had announced about the number of fundamental invariants for the higher degrees.

It is easy to prove that if \(D(w : i, j)\) is the number of linearly independent differentiants\Fn{For greater convenience I shall say \emph{free} differentiants instead of linearly independent differentiants.} of order \(j\) and weight \(w\) belonging to a binary quantic of degree \(i\),
\[D(w : i, j) = \text{ or } > (w : i, j) - (w - 1 : i, j),\]
a difference I shall henceforth denote by \(\Delta(w : i, j)\). This conclusion is an immediate consequence of the identity \(\Omega D = 0\), \(D\) being any differentiant of the quantic \((a,\penalty300  b,\penalty300  c,\penalty300  \ldots,\penalty300  l\Qbr x,\penalty300  y)^i\) and \(\Omega\) the operator
\[a\delta_b + 2b\delta_c + 3c\delta_d + \ldots..\]
But to establish the theorem in question, that is, the equation
\[D(w : i, j) = \Delta(w : i, j),\]
we would have to prove the independence of all the equations between the undetermined constants that the identity \(\Omega D = 0\) gives us (taking \(D\) as a function made up of combinations of the \(a\), \(b\), \(c\), \(\ldots\), each multiplied by one such constant)---something that has never been done and that presents almost insurmountable difficulties if one tries to solve the problem by scaling its walls.---I shall take a different course---starting from the alternative that \(D\) is equal to or greater than \(\Delta\), I prove that the latter cannot hold---the independence I spoke of is therefore a consequence, not the key to the proof.---Whenever an operator \(\Phi\) satisfies the equation \(\Phi F = G\), I shall say in what follows that \(\Phi\) transforms \(F\) into \(G\), and whenever \(\Phi F = 0\) identically, I shall say that \(\Phi\) annihilates \(F\).

I note that \(D(0 : i, j) = 1\) because in every case there is only one free differentiant in \(x\) of weight zero, namely a power of \(a\). On the other hand, \((0 : i, j)\), that is, the number of ways of making up zero with 0, 1, 2, 3, \(\ldots\), \(i\) taken \(j\) at a time, is also \(= 1\), so the relation \(D(w : i, j) \Egt\Delta(w : i, j)\) gives
\[D(w : i, j) + D(w - 1 : i, j) + D(w - 2 : i, j) + \ldots + D(0 : i, j) \Egt(w : i, j),\]
where the symbol \(\Egt\) means “is equal to or greater than.”

\NFolio{S3}{233}Moreover, we shall have
\[\begin{gathered} D(w : i, j) + 2D(w - 1 : i, j) + 3D(w - 2 : i, j) + \ldots \\ \Egt(w : i, j) + (w - 1 : i, j) + (w - 2 : i, j) + \ldots, \end{gathered}\]
which holds for all values of \(w\). I will now suppose that \(w\) has the value \(\frac{1}{2}ij\) if \(ij\) is even and the value \(\frac{1}{2}(ij - 1)\) if \(ij\) is odd. In this case the sum making up the right-hand side of the last relation obviously becomes equal to the number of combinations taken \(j\) at a time (with repetitions) from the \((i + 1)\) digits 0, 1, 2, 3, \(\ldots\), \(i\), subject to the restriction that the sum of the digits in a combination does not exceed \(\frac{1}{2}ij\): a number of combinations I shall denote by \(P(i, j)\).

Let us replace each differentiant in the group whose number is \(D(w : i, j)\), and likewise each in the group whose number is \(D(w - 1 : i, j)\), and so on, by its corresponding covariant.---Since for any value of \(w\) the degree of these covariants in the variables is \(ij - 2w\), the degrees of the covariants in successive groups will be 1, 3, 5, \(\ldots\) if \(ij\) is odd and 0, 2, 4, \(\ldots\) if \(ij\) is even. Imagine that each coefficient of each of these covariants is represented by a checker on a checkerboard. If we take only the first coefficient of the covariants in the first group, the first two coefficients of the covariants in the second group, the first three coefficients of those in the third group, and so on, we can then form a right triangle of piles of checkers. The top pile will contain \(D(w : i, j)\), the next two piles \(D(w - 1 : i, j)\) each, the next three piles \(D(w - 2 : i, j)\) each, and so on. The total number of checkers will be the function that is \(\Egt P(i, j)\).

To make this picture more precise, I note that the checkers in the first vertical column represent differentiants and that each pile at the base necessarily comes down to a single checker, whose essential part (setting aside the numerical part, which has no bearing on the argument and which I shall leave out in all that follows) is nothing other than one of the coefficients that result when we raise the quantic of degree \(i\) to the power \(j\).

Note that, by a well-known property of covariants, each quantity in the first column will be annihilated by \(\Omega\), each in the second by \((\Omega)^2\), and in general each in the \(q\)th by \((\Omega)^q\), and that the operator \((\Omega)^{q-1}\) applied to a term in the \(q\)th column produces the differentiant in the first place in the same row as that term.

Note also that as we move from left to right along the same row, the weights of the quantities increase by one from one to the next, while as we move from top to bottom in the same column, the weights decrease by one from one to the next, so that \NFolio{S3}{234}on a descending diagonal (from left to right), or, what comes to the same thing, one parallel to the hypotenuse, all the terms have equal weight.

Now I maintain that no linear connection can exist between the quantities of the triangle in question. Obviously such a connection would be conceivable only between isobaric quantities. Take any line parallel to the hypotenuse, or the hypotenuse itself.

\(1\)st. I say that no linear equation can connect quantities all in a single pile. For if that pile were in the \(q\)th column, then since the operator \((\Omega)^{q-1}\) produces from each of them the differentiant in the first place in the same row, the supposed connection would still hold between differentiants of one and the same pile, contrary to the assumption made in the construction.

\(2\)nd. I say that no linear equation can connect quantities in distinct piles. For suppose such a relation is given. Since the weights must be equal, each column can have only one pile containing quantities that enter into the supposed equation. Let \(q\) be the number of the furthest column containing a pile with quantities connected by the linear equation. The operator \(\Omega\), applied to the left-hand side of the equation expressing this connection fewer than \(q - 1\) times, will produce an equation of analogous form. But when we apply the operator \((\Omega)^{q-1}\), all quantities in columns earlier than \(q\) will be annihilated, whereas those in the pile in the \(q\)th column will be transformed into differentiants belonging to the same row. That is, there would be a linear connection between differentiants of one and the same pile, contrary to the assumption made in the construction.

So we have proved that there is no linear equation between the quantities in the triangle.---Moreover, it is obvious that the weight of any coefficient in the triangle cannot exceed \(\frac{1}{2}ij\). So the quantities in the triangle are homogeneous linear functions of \(P(i, j)\) quantities, with no linear connection among them. Their number therefore cannot exceed \(P(i, j)\), that is,
\[D(w : i, j) + 2D(w - 1 : i, j) + 3D(w - 2 : i, j) + \ldots\]
cannot exceed \(P(i, j)\).

But if in even one of the relations \(D(w : i, j) \Egt\Delta(w : i, j)\), for any values of \(w\), the applicable sign were \(>\) and not \(=\), the sum in question would be \(> P(i, j)\).

\NFolio{S3}{235}So we always have \(D(w : i, j) = \Delta(w : i, j)\), which was to be proved. It follows as a corollary that the independence of the equations given by the identity \(\Omega D = 0\) has been established. Precisely the same method can be followed to prove the equality
\[D(w : i, j : i', j' : \text{etc.}) = \Delta(w : i, j : i', j' : \text{etc.}),\]
where \(D\) denotes the number of free differentiants of a system of binary quantics, \(i\), \(i'\), \(\ldots\) denoting the degrees of the quantics, \(j\), \(j'\), \(\ldots\) the order of the differentiants in the coefficients of each quantic, and where \(\Delta\) denotes the difference between two denumerants, one denoting the number of solutions in positive integers of the system of simultaneous equations
\[\begin{gathered} x_0 + x_1 + x_2 + \ldots + x_i = j, \quad x'_0 + x'_1 + \ldots + x'_{i'} = j', \text{ etc.} \\ x_1 + 2x_2 + \ldots + ix_i + x'_1 + 2x'_2 + \ldots + i'x'_{i'} + \ldots = w, \end{gathered}\]
and the other the denumerant of the system that results when we replace \(w\) in it by \(w - 1\).

Another corollary that the theorem contains as a special case is the proposition already proved, that \(\Delta(w : i, j)\) can never become negative for values of \(w\) not exceeding \(\frac{1}{2}ij\). For if this assertion were not true, there would have to be a value of \(w\) not exceeding \(\frac{1}{2}ij\) for which \(D(w : i, j) > \Delta(w : i, j)\), which has been proved impossible.

Finally, I note that in proving the greater-than sign inadmissible we have established, for \(w = \frac{1}{2}ij\) when \(ij\) is even and for \(w = \frac{1}{2}(ij - 1)\) when \(ij\) is odd, the equation
\[D(w : i, j) + 2D(w - 1 : i, j) + 3D(w - 2 : i, j) + \ldots = P(i, j).\]

Let \(ij\) be odd. By virtue of the equation \((x : i, j) = (ij - x : i, j)\), the number \(P(i, j)\) will obviously be half the total number of combinations, taken \(j\) at a time, of the \(i + 1\) elements 0, 1, 2, 3, \(\ldots\), \(i\). So for \(ij\) odd, \(P(i, j) = \frac{1}{2}\frac{\Pi(i + j)}{\Pi i\Pi j}\).

If, on the contrary, \(ij\) is even, we shall have
\[\begin{aligned} P(i, j) &= \frac{1}{2}\left\{\frac{\Pi(i + j)}{\Pi i\Pi j} + (w : i, j)\right\} \\ &= \frac{1}{2}\frac{\Pi(i + j)}{\Pi i\Pi j} + \frac{1}{2}\{D(w : i, j) + D(w - 1 : i, j) + D(w - 2 : i, j) + \ldots\}. \end{aligned}\]
Since the degree of the covariants that correspond one to one to the differentiants whose number is \(D(x : i, j)\) is \(ij - 2x\), we can substitute for \(D(x : i, j)\) the number \(K(i, j : ij - 2x)\), where \(i\) is the degree of the given quantic, \(j\) the order in the coefficients, and \(ij - 2x\) the degree in the variables of the covariants whose total number \(K\) expresses.

\NFolio{S3}{236}Consequently, when \(ij\) is odd, we shall have
\[2K(i, j : 1) + 4K(i, j : 3) + 6K(i, j : 5) + \ldots = \frac{\Pi(i + j)}{\Pi i\Pi j}\]
and when \(ij\) is even
\[K(i, j : 0) + 3K(i, j : 2) + 5K(i, j : 4) + \ldots = \frac{\Pi(i + j)}{\Pi i\Pi j}.\]
Since for \(ij\) odd there are no covariants of even degree, and for \(ij\) even there are no covariants of odd degree, we can combine these two formulas into a single remarkable formula, which subjects the transcendental quantities \(K\) to an algebraic law and might even be very useful in some cases as a check:
\[K(i, j : 0) + 2K(i, j : 1) + 3K(i, j : 2) + \ldots = \frac{\Pi(i + j)}{\Pi i\Pi j}.\]
I will give a few examples.

Let
\[i = 4, \quad j = 2.\]

We find
\[\begin{gathered} K(4, 2 : 0) = 1; \quad K(4, 2 : 2) = 0; \quad K(4, 2 : 4) = 1; \quad K(4, 2 : 6) = 0; \\ K(4, 2 : 8) = 1 \end{gathered},\]
and hence
\[1 + 5 + 9 = 15 = \frac{\Pi 6}{\Pi 2\Pi 4}.\]

Let
\[i = 3, \quad j = 3.\]

Recalling the fundamental scale for cubics
\[1.3, \quad 4.0, \quad 2.2, \quad 3.3,\]
we find
\[\begin{gathered} K(3, 3 : 1) = 0, \quad K(3, 3 : 3) = 1, \quad K(3, 3 : 5) = 1, \quad K(3, 3 : 7) = 0, \\ K(3, 3 : 9) = 1 \end{gathered},\]
and hence
\[4 + 6 + 10 = 20 = \frac{\Pi 6}{\Pi 3\Pi 3}.\]

Let
\[i = 3, \quad j = 4.\]

We find
\[\begin{gathered} K(3, 4 : 0) = 1, \quad K(3, 4 : 2) = 0, \quad K(3, 4 : 4) = 1, \quad K(3, 4 : 6) = 1, \\ K(3, 4 : 8) = 1, \quad K(3, 4 : 10) = 0, \quad K(3, 4 : 12) = 1 \end{gathered},\]
and hence
\[1 + 5 + 7 + 9 + 13 = 35 = \frac{\Pi 7}{\Pi 3\Pi 4}.\]

\ShortRule
The theorem I have verified by these examples can be summed up as follows. Repeat each covariant of a given order \(j\) in the coefficients of a binary quantic of given degree \(i\) as many times as there are numbers in the series that starts at zero and ends at the degree of the covariant \NFolio{S3}{237}in the variables that enter it. The total number of these expressions, each counted as many times as it is repeated, equals the binomial number symmetrical in the numbers \(i\) and \(j\), that is, it equals \(\frac{\Pi(i + j)}{\Pi i\Pi j}\).

The rule of the binomial numbers applies with a slight change to the case of several binary quantics of given degrees and covariants of given orders in the coefficients of those quantics. In this general case, in place of the single binomial number that occurs for a single quantic, we put a product of several binomial numbers, each symmetrical in the degree \(i\) of one of the quantics and the order \(j\) of the covariant in the coefficients of that same quantic.

Take as an example two binary quadratics. In this case, which corresponds to \(i = 2\), \(i' = 2\), there are three covariants of order \(j = 1\) in the coefficients of each, namely:

\(1\)st. the product of the two quantics,

\(2\)nd. their \emph{Hessian},

\(3\)rd. their \emph{Connective}.

Since the degrees of these three expressions in the variables are 4, 2, 0 respectively, we shall have
\[5 + 3 + 1 = \left(\frac{\Pi 3}{\Pi 1\Pi 2}\right)^2 = 9,\]
in agreement with the rule just stated.

To the list I have given of the essential properties of the triangle of piles, I add the observation that the maximum weight of any of its quantities is obviously the weight of the quantity on the hypotenuse at the top of the triangle. This maximum weight is \(\frac{1}{2}ij\) or \(\frac{1}{2}(ij - 1)\) and therefore never exceeds \(\frac{1}{2}ij\). This is how we see that the quantities in the triangle are nothing other than linear functions of the combinations of order \(j\) in the coefficients of the quantic in question, combinations whose number is \(P(i, j)\).

\ShortRule
Postscript 1. The proof given of the fundamental theorem \(D(w : i, j) = \Delta(w : i, j)\) can be shortened and simplified as follows.

Instead of using the condition
\[D(w : i, j) + 2D(w - 1 : i, j) + \ldots \Egt P(i, j),\]
it is enough to consider the preliminary equation
\[\Sigma D(w : i, j) = (w : i, j).\]
For any differentiant, which I shall denote by \([w - \delta]\) and whose weight is \(w - \delta\), substitute the expression \(({}'\Omega)^\delta[w - \delta]\), which results \NFolio{S3}{238}from applying the operator\Fn{The sign \(({}'\Omega)^\delta\) denotes the operation \({}'\Omega\) repeated \(\delta\) times.} \(({}'\Omega)^\delta\) to \([w - \delta]\) and has the property that when we operate on it with \((\Omega')^\delta\), the result is a numerical multiple of \([w - \delta]\). All the expressions so obtained will have the same weight \(w\) and consequently will be linear functions of the \((w : i, j)\) combinations of weight \(w\) and order \(j\) in the \(i + 1\) coefficients of the given quantic.

We prove as before that these expressions are linearly independent of one another and that consequently their number cannot exceed \((w : i, j)\); so their number is equal to \((w : i, j)\), and the proposition is proved.

To prove that \((\Omega')^\delta({}'\Omega)^\delta[w - \delta]\), up to a numerical factor, is equal to \([w - \delta]\), there is no need to go outside the sphere of differentiants and call on the properties of covariants. It is easy to establish that for any quantity \(D\) of weight \(w\) and order \(j\) in the coefficients of a binary quantic of degree \(i\), we shall have
\[(\Omega'{}'\Omega - {}'\Omega\Omega')D = (ij - 2w)D.\]
Starting from this and assuming that \(\Omega'D = 0\), we find by an easy algebraic induction that
\[(\Omega')^k({}'\Omega)^k D = 1.2 \ldots k(ij - 2w)(ij - 2w - 1) \ldots (ij - 2w - k + 1).D,\]
where the numerical factor vanishes only when \(k\) is greater than \(ij - 2w\).

Consider the complete system of expressions
\[[w - \delta], \quad {}'\Omega[w - \delta], \quad ({}'\Omega)^2[w - \delta], \quad \ldots, \quad ({}'\Omega)^{ij-2w}[w - \delta],\]
the last of which, resulting from repeating the operation \({}'\Omega\) a total of \(ij - 2w\) times, reduces to a differentiant in \(y\), while the following ones, produced by repeating the same operation \(ij - 2w + 1\) times or more, vanish identically.

Still representing by piles the set of all expressions \(({}'\Omega)^m[w - \delta]\) for the same values of \(m\) and \(\delta\), distinguishing the two cases of \(ij\) even or odd, and beginning with the greatest value of \(w\), which is \(\frac{1}{2}ij\) for \(ij\) even and \(\frac{1}{2}(ij - 1)\) for \(ij\) odd, we arrive at the following two diagrams\Fn{The dot at the top of the first diagram corresponds to invariants, the dots on the left to differentiants in \(x\), those on the right to differentiants in \(y\), and those at the base to the successive coefficients of the quantic raised to the power \(j\) (in both diagrams).} of dots, which give a picture of the system of piles in question:
\[\begin{matrix} \text{for } ij \text{ even} \\ \begin{matrix} & & & & & \bullet & & & & & \\ & & & & \bullet & \bullet & \bullet & & & & \\ & & & \bullet & \bullet & \bullet & \bullet & \bullet & & & \\ & & \bullet & \bullet & \bullet & \bullet & \bullet & \bullet & \bullet & & \\ & \bullet & \bullet & \bullet & \bullet & \bullet & \bullet & \bullet & \bullet & \bullet & \\ \bullet & \bullet & \bullet & \bullet & \bullet & \bullet & \bullet & \bullet & \bullet & \bullet & \bullet \end{matrix} \end{matrix} \quad \begin{matrix} \text{for } ij \text{ odd} \\ \begin{matrix} & & & & & & & & & \\ & & & & \bullet & \bullet & & & & \\ & & & \bullet & \bullet & \bullet & \bullet & & & \\ & & \bullet & \bullet & \bullet & \bullet & \bullet & \bullet & & \\ & \bullet & \bullet & \bullet & \bullet & \bullet & \bullet & \bullet & \bullet & \\ \bullet & \bullet & \bullet & \bullet & \bullet & \bullet & \bullet & \bullet & \bullet & \bullet \end{matrix} \end{matrix}.\]

\NFolio{S3}{239}Take the set of all combinations of the coefficients of the proposed quantic of degree \(i\) that are of order \(j\) in the coefficients and of weights 0, 1, 2, \(\ldots\), \(ij\) in \(x\). Then in either case the quantities in each vertical column will be as numerous as the corresponding set of combinations of the coefficients, and at the same time they will be homogeneous linear functions of the combinations belonging to that column.

The piles in any horizontal row may come down to a single quantity, as always happens in the last row. They may even vanish identically, as happens for certain values of \(w\), \(i\), \(j\) for which there is no differentiant.

\ShortRule
Postscript 2. In what follows I will fill a gap in the foregoing investigations by proving the following proposition:

In a prepared quantic, any substitution in the variables induces in the symbolic inverses of the elements the very substitution that the contrary substitution in the variables would induce in the elements themselves.

The same arguments we have already used several times show that for a general proof of this proposition it is enough to verify it in the special case in which the quantic is binary and \(x + \epsilon y\) is the value substituted for \(x\), \(\epsilon\) being infinitesimal. Let \(i\) be the degree of the given quantic, let \(a\), \(b\), \(c\), \(\ldots\), \(h\), \(k\), \(l\) be its elements and
\[1, \quad \surd i, \quad \surd\left\{\frac{i(i-1)}{2}\right\}, \quad \ldots, \quad \surd i, \quad 1\]
the numerical multipliers of the elements, and let \(a'\), \(b'\), \(c'\), \(\ldots\) be the values into which the given elements change after the substitution of \(x + \epsilon y\) for \(x\), \(\epsilon\) being infinitesimal. With this understood and with
\[\lambda = \surd i, \quad \mu = \surd\{2(i-1)\}, \quad \nu = \surd\{3(i-2)\}, \quad \ldots,\]
the new elements and the original elements will be expressed in terms of one another by the linear relations
\[\begin{aligned} & a' = a, \quad b' = b + \lambda\epsilon a, \quad c' = c + \mu\epsilon b, \quad \ldots, \quad k' = k + \mu\epsilon h, \quad l' = l + \lambda\epsilon k, \\ & a = a', \quad b = b' - \lambda\epsilon a', \quad c = c' - \mu\epsilon b', \quad \ldots, \quad k = k' - \mu\epsilon h', \quad l = l' - \lambda\epsilon k'. \end{aligned}\]
On the other hand, the symbolic inverses of these two systems of elements
\[\begin{aligned} & \dot{a} = \frac{d}{da}, \quad \dot{b} = \frac{d}{db}, \quad \ldots, \\ & \dot{a}' = \frac{d}{da'}, \quad \dot{b}' = \frac{d}{db'}, \quad \ldots \end{aligned}\]
\NFolio{S3}{240}satisfy the equations
\[\begin{aligned} \dot{a}' &= \dot{a}\frac{da}{da'} + \dot{b}\frac{db}{da'} &&= \dot{a} - \lambda\epsilon\dot{b}, \\ \dot{b}' &= \dot{b}\frac{db}{db'} + \dot{c}\frac{dc}{db'} &&= \dot{b} - \mu\epsilon\dot{c}, \\ \vdots & &&\vdots \\ \dot{k}' &= \dot{k}\frac{dk}{dk'} + \dot{l}\frac{dl}{dk'} &&= \dot{k} - \lambda\epsilon\dot{l}, \\ \dot{l}' &= \dot{l}\frac{dl}{dl'} &&= \dot{l}, \end{aligned}\]
which show that the substitution in the symbolic inverses \(\dot{a}\), \(\dot{b}\), \(\ldots\), \(\dot{l}\) induced by substituting \(x + \epsilon y\) for \(x\), with \(y\) unchanged, is precisely the same as the substitution that the contrary substitution of \(y - \epsilon x\) for \(y\), with \(x\) unchanged, would induce in the elements \(a\), \(b\), \(\ldots\), \(l\) themselves.

\ShortRule
I will end these additions by stating a general theorem on derived invariantive forms that shows strikingly how much we gain from the prepared form in which I present quantics.

Let \(F(a,\penalty300  b,\penalty300  c,\penalty300  \ldots : x,\penalty300  y,\penalty300  \ldots)\) be a contravariant and \(\Phi(a,\penalty300  b,\penalty300  c,\penalty300  \ldots : x,\penalty300  y,\penalty300  \ldots)\) a covariant of the same given quantic. The theorem that the new form
\[F\left(a, b, c, \ldots : \frac{d\Phi}{dx}, \frac{d\Phi}{dy}, \ldots\right)\]
is a covariant of the same quantic has long been known. Now I add that if the quantic in question is presented in prepared form, then the new form
\[F\left(\frac{d\Phi}{da}, \frac{d\Phi}{db}, \frac{d\Phi}{dc}, \ldots : x, y, \ldots\right)\]
will also be a covariant of the same quantic. If the quantic in question is presented in the ordinary (full) form, this last expression becomes
\[F\left(\frac{1}{m}\frac{d\Phi}{da}, \frac{1}{n}\frac{d\Phi}{db}, \frac{1}{p}\frac{d\Phi}{dc}, \ldots : x, y, \ldots\right),\]
where \(m\), \(n\), \(p\), \(\ldots\) denote the binomial or multinomial numbers multiplying the elements \(a\), \(b\), \(c\), \(\ldots\). If, on the contrary, the quantic is presented in empty form, it becomes
\[F\left(m\frac{d\Phi}{da}, n\frac{d\Phi}{db}, p\frac{d\Phi}{dc}, \ldots : x, y, \ldots\right).\]
This theorem follows at once from the principles set out in this paper.

\UnitStart{28}{PAPER 28}{28. On a Rule for Abbreviating the Calculation of the Number of In- or Co-variants of a Given Order and Weight in the Coefficients of a Binary Quantic of a Given Degree}
\NFolio{S3}{241}\PaperTitle{On a Rule for Abbreviating the Calculation of the Number of In- or Co-variants of a Given Order and Weight in the Coefficients of a Binary Quantic of a Given Degree}
\SourceLine{\emph{Messenger of Mathematics}, \textsc{viii}. (1879), pp. 1--8.}
\textsc{If} \(i\) is the degree of a quantic we know now by \emph{apodictic} reasoning that the number of its in- or co-variants of order \(j\) and of weight \(w\) in the coefficients is \((w : i, j) - \{(w - 1) : i, j\}\), where in general \((x : i, j)\) denotes the number of modes of composing \(x\) with \(j\) numbers each having any value from 0 to \(i\) (both inclusive) or (what is the same thing) with \(i\) numbers each having any value from 0 to \(j\). The object of this note is to show how to calculate the \emph{difference} between the two denumerants above given without calculating each of them separately, whereby the actual amount of calculation required will be reduced to a small fraction of what it would otherwise be. I shall not stop to draw theoretical consequences from this theorem, but present it to the readers of the \emph{Messenger} in the way it has occurred to me as a rule for abbreviating labour.

It is founded on the exhaustive method of representing partition systems by following a dictionary order of sequence, and it will be best understood by beginning with an example.

Suppose then that \(w = 7\), \(i = 5\), \(j = 4\), we may find \((7 : 5, 4)\) by setting out and counting the arrangements where 4 is the number of parts and 5 the limit to each part, namely, \(5.2\), \(5.1.1\), \(4.3\), \(4.2.1\), \(4.1.1.1\), \(3.3.1\), \(3.2.2\), \(3.2.1.1\), \(2.2.2.1\).

For brevity the zeros required to fill up the number of parts to 4 are omitted in this table.

\NFolio{S3}{242}To find \((6 : 5, 4)\) we may consider

(1) Those arrangements which begin with 5.

(2) Those arrangements which begin with a number less than 5.

To obtain the latter also arranged in dictionary order of sequence, we may (subject to an exception to be stated immediately below) proceed by diminishing each initial number in the above table by unity.

The exception to be made is where 2 initial numbers are alike, as in \(3.3.1\); \(2.2.2.1\). These arrangements must not be counted in, as the arrangements \(2.3.1\); \(1.2.2.1\) will already have been obtained from \(4.2.1\); \(3.2.1.1\) respectively.

Hence the number of arrangements in the above table to be preserved is less by 2 than the total number.

On the other hand we shall have the arrangement \(5.1\), to which there is nothing corresponding in the table for \((7 : 5, 4)\). Hence the difference required is
\[2 - 1, \text{ that is, } (7 : 5, 4) - (6 : 5, 4) = 1.\]

Let us take as a second example \(w\) (the weight) 12, \(i\) (the limit to each part) 6, and \(j\) (the number of parts) 4.

Let \(A\) be the table for \((12 : 6, 4)\) in dictionary order, and let \(A'\) be the part of the table for \((11 : 6, 4)\), also arranged in dictionary order, for which 6 is nowhere the initial term. Let \(A_1\) be what \(A\) becomes when each initial number is diminished by unity.

Then, by the same reasoning as above, we must have \(A' - A_1 = 6.6\), \(5.5.2\), \(5.5.1.1\), \(4.4.4\), \(4.4.3.1\), \(4.4.2.2\), \(3.3.3.3\), 7 in number.

Also calling \(B\) the part of the table for \((11 : 6, 4)\), beginning with 6 we have \(B = 6.5\), \(6.4.1\), \(6.3.2\), \(6.3.1.1\), \(6.2.2.1\), 5 in number.

Hence \((12 : 6,\penalty300  4) - (11 : 6,\penalty300  4) = 7 - 5,\penalty300  = 2\).

To verify this, let us interchange the values 6 and 4, this by a well-known theorem leaves the value of each denumerant unaltered.

We have now \(A' - A_1 = 4.4.4\), \(4.4.3.1\), \(4.4.2.2\), \(4.4.2.1.1\), \(4.4.1.1.1.1\), \(3.3.3.3\), \(3.3.3.2.1\), \(3.3.3.1.1.1\), \(3.3.2.2.2\), \(3.3.2.2.1.1\), \(2.2.2.2.2.2\), number is 11.

Also \(B = 4.4.3\), \(4.4.2.1\), \(4.4.1.1.1\), \(4.3.3.1\), \(4.3.2.2\), \(4.3.2.1.1\), \(4.3.1.1.1.1\), \(4.2.2.2.1\), \(4.2.2.1.1.1\), number is 9, and thus
\[(12 : 4, 6) - (11 : 4, 6) = 11 - 9 = 2\]
as before. Evidently this identity between the two forms of
\[(w : i, 5) - \{(w - 1) : i, 5\}\Sic{222},\] \NFolio{S3}{243}given by this method, and also the incapability of this difference becoming negative when \(w\) is not greater than \(\frac{1}{2}ij\), which I have elsewhere demonstrated, may be made to yield arithmetical properties of a new kind, and not unlikely to prove very valuable in certain parts of the theory of numbers; but what has impressed itself on my mind is the \emph{enormous saving} of labour in the actual business of calculating invariantive formulæ, which this method confers. The existence of a perfectly definite table exhibiting an exhaustive arrangement of \emph{ruled partitions} (as I call partitions subject to the two indices \(i\), \(j\)) in itself constitutes a theorem (however simple), and the method above given is a further and more recondite theorem deduced from it, combined of course with other \emph{intuitional} propositions.

Let us take as another example \(w = 20\), \(i = 13\), \(j = 3\).

Here \(A' - A_1 = 10.10\), \(9.9.2\), \(8.8.4\), \(7.7.6\). \(B = 13.6\), \(13.5.1\), \(13.4.2\), \(13.3.3\). Therefore \((20 : 13, 3) - (19 : 13, 3) = 0\).

Again let us calculate \((40 : 20, 4) - (39 : 20, 4)\).

Here \(A' - A_1 = 20.20\), \(19.19.2\), \(19.19.1.1\), \(18.18.4\), \(18.18.3.1\), \(18.18.2.2\), \(17.17.6\), \(17.17.5.1\), \(17.17.4.2\), \(17.17.3.3\), and similarly \(16.16\) with 5 duads, \(15.15\) with 6 duads, \(14.14\) with 7 duads. Also \(13.13\) with \(13.1\), \(12.2\), \(11.3\), \(10.4\), \(9.5\), \(8.6\), \(7.7\), \(12.12\) with \(12.4\), \(11.5\), \(10.6\), \(9.7\), \(8.8\), \(11.11\) with \(11.7\), \(10.8\), \(9.9\), \(10.10.10.10\). Thus the number of terms in \(A' - A_1\) is
\[(1 + 2 + 3 + 4 + 5 + 6 + 7) + (7 + 5 + 3 + 1) = 44.\]

And \(B\) is composed of arrangements containing 20, together with the number of triads into which \(39 - 20\), that is, 19 can be decomposed, none greater than 20, that is, the number of terms in \(B\) is \(19 : 20, 3\), which is the same as the absolute number of modes of resolving 19 into 3 parts or fewer, which is
\[\begin{aligned} & 1 + 1 + 2 + 2 + 3 + 3 + 4 + 4\Sic{223} + (10 : 9, 2) + (9 : 10, 2) \\ & \quad + (8 : 11, 2) + (7 : 12, 2)\Sic{224} = 25 + 5 + 5 + 3 + 2 = 40. \end{aligned}\]
Thus
\[(40 : 20, 4) - (39 : 20, 4) = 44 - 40 = 4,\]
which is easily verified, for the difference between the above two denumerants is the number of linearly independent invariants of the 20th order to a quartic, that is, is the number of ways of composing 20 with 2 and 3 (the orders of the fundamental invariants) which is 4 as found above.

The method thus simply and almost intuitively deduced, may be expressed in the form of a theorem as follows:
\[\begin{aligned} & \Sigma_{q=0}^{q=i}(w - 2q : q, j - 2) - (w - i - 1 : i, j - 1) = (w : i, j) - (w - 1 : i, j) \\ & \quad = \Sigma_{q=0}^{q=j}(w - 2q : q, i - 2) - (w - j - 1 : j, i - 1). \end{aligned}\]

\NFolio{S3}{244}The inferior unit\Sic{225} is taken zero for the purpose of theoretical simplicity. Let the effective value of this limit be called \([q]\), and consider the first of the above three equals.

The value of \([q]\) is given by the condition that
\[w - 2[q] \text{ shall be not greater than } (j - 2)[q],\]
that is,
\[[q] \text{ not less than } \frac{w}{j},\]
that is,
\[[q] \text{ is } \frac{w}{j} \text{ if } \frac{w}{j} \text{ is an integer, } \frac{w}{j} + 1 \text{ if } \frac{w}{j} \text{ is fractional,}\]
that is,
\[[q] = E\frac{w + j - 1}{j};\]
(\(E\) standing as usual for the integer part of the quantity which it precedes).

The number of actual terms differing from zero under the sign of summation is therefore
\[i + 1 - E\frac{w + j - 1}{j}, \text{ that is } 1 + E\frac{ij - w}{j},\]
similarly the number of terms under the sign of summation in the conjugate form will be \(1 + E\frac{ij - w}{i}\).

Thus the first or second expression will be the best to employ, according as \(j\) is greater or less than \(i\).

Again, since
\[(w : i, j) = (ij - w : i, j),\]
we may in place of
\[(w : i, j) - (w - 1 : i, j),\]
employ
\[(w' : i, j) - (w' + 1 : i, j),\]
which is
\[-[(w' + 1 : i, j) - (w' : i, j)].\]
Hence, we may always secure in the application of this method, that the numerator in \(E\frac{ij - w}{i}\) or in \(E\frac{ij - w}{j}\) shall not be greater than \(\frac{1}{2}ij\). Supposing \(j\) to be greater or not less than \(i\), so that the first formula is applied, it will be found most convenient, so long as \(q\) is less or not greater than \(j - 2\), to consider \(q\) the number of the parts in any of the quantities
\[(w - 2q : q, j - 2),\]
and \(j - 2\) the limit to the magnitude of each part, and until \(q\) becomes equal to \(i - 1\), this hypothesis will always be the case. When \(q = i\) or when \(q = i\) and \(q = i - 1\) in the respective cases of \(j\) being only one unit greater than \(i\) or equal to \(i\), the two indices \(q : j - 2\) may with advantage be reversed. For any other values of \(j - i\), the order of the indices need not be disturbed. It may be worth while to call attention to the \emph{two} independent theorems \NFolio{S3}{245}of reciprocity made use of in the preceding discussion, indicated by the equations
\[\begin{aligned} & (w : i, j) \\ ={} & (w : j, i) \\ ={} & (ij - w : i, j) \\ ={} & (ij - w : j, i), \end{aligned}\]
both of them of importance in the theory of invariants after the English method.

\ShortRule
\Head{\textsc{Addition.}}
Notwithstanding what has been stated above as to the choice between the two formulæ representing \(\Delta(w : i, j)\), the advantage of diminishing the smaller of the two indices \(i\), \(j\), will simplify the calculations to a degree that far more than outweighs the disadvantage of increasing the number of terms under the sign of summation. Let us suppose then that \(j\) is less than \(w\Sic{226}\), and that \(\Delta(w : i, j)\) is positive, representing in fact indifferently the number of linearly independent covariants of order \(i\) to a quantic of degree \(j\), or of order \(j\) to a quantic of degree \(i\). Then, unless these covariants are invariants, we must have \(w < \frac{1}{2}ij\).

Consequently, the best formula to apply in such case will be obtained by writing
\[\begin{aligned} \Delta(w : i, j) &= (ij - w : i, j) - (ij - w + 1 : i, j) \\ &= -\Delta(ij - w + 1 : i, j) \\ &= (ij - i - w : i, j - 1) - \Sigma_{q=0}^{q=i}(ij - w + 1 - 2q : q, j - 2). \end{aligned}\]
The number of terms other than zero under the sign of summation will then be \(1 + E\frac{w}{j}\Sic{227}\).

For the case of invariants we may with at least equal advantage use the formula
\[\Sigma_{q=0}^{q=i}(\frac{1}{2}ij - 2q : q, j - 2) - (\frac{1}{2}ij - 1 - i : i, j - 1).\]
Let us apply this to the case of finding
\[\Delta\left(\frac{18.5}{2} : 18, 5\right), \text{ that is }\Sic{228} (45 : 18, 5).\]
In the work below I use, whenever useful, the formula of transformation
\[(x : i, j) = (ij - x : i, j),\]
and employ \(\frac{\mu}{3}\) to denote the number of ways of breaking up \(\mu\) into three or \NFolio{S3}{246}fewer parts, which we know is the nearest integer to \(\frac{(\mu + 3)^2}{12}\); and in like manner \(\frac{\nu}{2}\) for the number of ways of breaking up \(\nu\) into two parts: also in place of \((x : k, 3)\), whenever \(k\) is at least as great as \(x\), I use the obviously equivalent value \(\frac{x}{3}\).

Let us then first calculate
\[\Sigma_{q=9}^{q=18}[45 - 2q : q, 3], \text{ say } S.\]
The values of \(q\) inferior to 9 will give quantities in which \(3q < 45 - 2q\), and which will therefore be zero.

We have thus
\[\begin{aligned} S &= (9 : 18, 3) + (11 : 17, 3) + (13 : 16, 3) + (15 : 15, 3) \\ & \quad + (17 : 14, 3) + (19 : 13, 3) + (21 : 12, 3) + (23 : 11, 3) \\ & \quad + (25 : 10, 3) + (27 : 9, 3) \\ &= \frac{9}{3} + \frac{11}{3} + \frac{13}{3} + \frac{15}{3} + (17 : 14, 3) + (19 : 13, 3) + (15 : 12, 3) \\ & \quad + (10 : 11, 3) + (5 : 10, 3) + (0 : 9, 3). \end{aligned}\]
Also
\[\begin{aligned} (17 : 14, 3) &= (17 : 17, 3) - \frac{1}{2} - \frac{2}{2} - \frac{3}{2} = \frac{17}{3} - 1 - 2 - 2 = \frac{17}{3} - 5, \\ (19 : 13, 3) &= (19 : 19, 3) - \frac{1}{2} - \frac{2}{2} - \frac{3}{2} - \frac{4}{2} - \frac{5}{2} - \frac{6}{2} = (19 : 19, 3) - 15, \\ (15 : 12, 3) &= (15 : 15, 3) - \frac{1}{2} - \frac{2}{2} - \frac{3}{2} = \frac{15}{3} - 5. \end{aligned}\]
Thus
\[\begin{aligned} S &= \frac{9}{3} + \frac{11}{3} + \frac{13}{3} + \frac{15}{3} + \frac{17}{3} + \frac{19}{3} + \frac{15}{3} + \frac{10}{3} + \frac{5}{3} + \frac{0}{3} - 25 \\ &= \frac{0}{3} + \frac{5}{3} + \frac{9}{3} + \frac{10}{3} + \frac{11}{3} + \frac{13}{3} + 2.\frac{15}{3} + \frac{17}{3} + \frac{19}{3} - 25. \end{aligned}\]

Again let \(S' = (44 - 18 : 18, 4) = (26 : 18, 4)\).

Then
\[\begin{aligned} S' &= (8 : 18, 3) + (9 : 17, 3) + (10 : 16, 3) + (11 : 15, 3) \\ & \quad + (12 : 14, 3) + (13 : 13, 3) + (14 : 12, 3) + (15 : 11, 3) \\ & \quad + (16 : 10, 3) + (17 : 9, 3) + (18 : 8, 3) + (19 : 7, 3) \\ &= \frac{8}{3} + \frac{9}{3} + \frac{10}{3} + \frac{11}{3} + \frac{12}{3} + \frac{13}{3} + (\frac{14}{3} - 3) + (\frac{15}{3} - 8) \\ & \quad + (\frac{14}{3} - 8) + (\frac{10}{3} - 1) + \frac{6}{3} + \frac{2}{3} - 20\Sic{229} \\ &= \frac{2}{3} + \frac{6}{3} + \frac{8}{3} + \frac{9}{3} + 2.\frac{10}{3} + \frac{11}{3} + \frac{12}{3} + \frac{13}{3} + 2.\frac{14}{3} + \frac{15}{3} - 20; \end{aligned}\]
therefore
\[\begin{aligned} S - S' &= \frac{0}{3} - \frac{2}{3} + \frac{5}{3} - \frac{6}{3} - \frac{8}{3} - \frac{10}{3} - \frac{12}{3} - 2.\frac{14}{3} + \frac{15}{3} + \frac{17}{3} + \frac{19}{3} - 5 \\ &= 1 - 2 + 5 - 7 - 10 - 14 - 19 - 48 + 27 + 33 + 40 - 5 \\ &= 106 - 105 = 1, \end{aligned}\]
which is right, there being just one invariant to the quantic\Sic{230} of the eighteenth order in the coefficients, so that \(\Delta(45 : 18, 5) = 1\).

\NFolio{S3}{247}It appears from the tables given in M. Faà de Bruno's valuable \emph{Théorie des Formes Binaires}, Turin, 1877, that this invariant contains 848 terms. Therefore the value of \((18: 8, 5\Sic{231})\) is very considerably greater\Fn{I say very considerably greater than, because only a certain number of the terms which satisfy the required conditions of order and weight actually appear in the octodecimal invariant in question. Thus, for example, there is no \(f^9\), no \(f^8\), and of the \((10: 11, 5)\) that is \(\frac{10}{5}\) terms which might contain \(f^7\), only six, namely the terms contained in \(a(ac-b^2)^5\) actually make their appearance in it.} than 848.

Thus, by the direct method of calculating \(\Delta(45: 18, 5)\), many more than 1695 terms would have required setting out.

\ShortRule
There is one case which deserves special consideration, namely, when one of the indices \(i\) or \(j\) becomes infinite.

The function \(\Delta(w: \mu, \infty)\) then represents the total number of in- and co-variants of weight \(w\) of any given order not less than \(w\) to a quantic of the \(\mu\)th degree.

The two formulæ for this case become respectively
\[\Sigma_{q=0}^{q=\infty}[w-2q: q, \mu\Sic{232}],\]
and
\[\Sigma_{q=0}^{q=\mu}[w-2q: q, \infty]-[w-\mu-1: \mu, \infty],\]
or if we agree to understand in all cases by \(\frac{n}{m}\) the number of ways of making up \(n\) with the integers \(0,\penalty300  1,\penalty300  2,\penalty300  3\ldots m\), or, what is the same, the number of ways of breaking up \(n\) into \(m\) or fewer parts, the second formula becomes
\[\Sigma_{q=0}^{q=\mu}\frac{w-2q}{q}-\frac{w-\mu-1}{\mu};\]
of these two the first is by far the most expeditious.

Let us take as an example \(\Delta(20: 6, \infty)\), that is \(\frac{20}{6}-\frac{19}{6}\).

The first formula \{neglecting the values of \(q\) which make \(w-2q\) negative and those which make \(4q<(w-2q)\)\}, will give for the value of \(\Delta\)
\[\begin{array}{rcl} (0: 10, 4) & = & (0) \\ +(2: 9, 4) & & +(2) \\ +(4: 8, 4) & & +(4) \\ +(6: 7, 4) & & +\frac{6}{4} \\ +(8: 6, 4) & & +(8: 6, 4) \\ +(10: 5, 4) & & +(10: 5, 4) \\ +(12: 4, 4) & & +(4: 4, 4),\text{ that is }(4), \end{array}\] \NFolio{S3}{248}where in general \((m)\) means \emph{all} the modes of breaking up \(m\) into parts. The value of \((10: 5, 4)\) will be easily found to be 9, of \((8: 6, 4)\) 12 and of \(\frac{6}{4}\), 9, also of (4) is 5. The value of \(\frac{20}{6}-\frac{19}{6}\) thus becomes
\[1+2+5+9+12+9+5=43.\]

By the second formula the value of the same quantity would be
\[\frac{8}{6}+\frac{10}{5}+\frac{12}{4}+\frac{14}{3}+\frac{16}{2}+\frac{18}{1}-\frac{13}{5}\Sic{233},\]
which would be exceedingly tedious to calculate.

In like manner if \(w\) is odd we shall have a series of denumerants of the form
\[\left(1: \frac{w-1}{2}, \mu\right),\quad \left(3: \frac{w-3}{2}, \mu\right),\quad \left(5: \frac{w-5}{2}, \mu\right)\Sic{234}, \text{\&c.}\]

Thus, for example, \(\frac{11}{6}-\frac{10}{6}\) (that is, the number of in- and co-variants to a sextic of weight 11 and of any given order not inferior to 11, or, if we please to vary the expression, the number of in- and co-variants of weight 11 and the sixth order to any quantic of a degree not inferior to 11) will be
\[\begin{aligned} \left.\begin{aligned} (1: 5, 4) \\ +(3: 4, 4) \\ +(5: 3, 4) \\ +(7: 2, 4) \end{aligned}\right\} &= \left\{\begin{aligned} &(1) \\ &+(3) \\ &+(5: 3, 4) \\ &+(1: 2, 4)\text{ that is }(1) \end{aligned}\right. \\ &=1+3+4+1=9. \end{aligned}\]

\UnitStart{29}{PAPER 29}{29. Note on Continuants}
\NFolio{S3}{249}\PaperTitle{Note on Continuants}
\SourceLine{\emph{Messenger of Mathematics}, \textsc{viii}. (1879), pp. 187--189.}
To find the number of terms in the cumulant or continuant \((a_1, a_2, \ldots a_n)\), we may proceed as follows:

(1) There is the term \(a_1a_2a_3\ldots a_n\).

(2) The number of terms of the first order of degradation, that is, obtained by leaving out any pair of consecutive elements, is \(n-1\), say \(u_{n,1}\).

(3) The number of terms of the second order of degradation obtained by leaving out any two pairs of such, that is, by leaving out the first and second and some other pair of those that follow the second, the second and third and a pair of those that follow the third, the third and fourth and a pair of those that follow the fourth and so on, is
\[u_{n-2,1}+u_{n-3,1}+u_{n-4,1}+\ldots,\]
and, consequently,
\[\begin{aligned} &(n-3)+(n-4)+(n-5)+\ldots \\ &=\frac{(n-2)(n-3)}{2}=,\text{ say, }u_{n,2}. \end{aligned}\]

(4) The number of the third order of degradation is in like manner
\[u_{n-2,2}+u_{n-3,2}+u_{n-4,2}+\ldots,\]
that is
\[\begin{aligned} &=\frac{(n-4)(n-5)}{1.2}+\frac{(n-5)(n-6)}{1.2}+\ldots \\ &=\frac{(n-3)(n-4)(n-5)}{1.2.3}, \end{aligned}\] \NFolio{S3}{250}and so in general
\[\begin{aligned} u_{n,r}&=u_{n-2,r-1}+u_{n-3,r-1}+u_{n-4,r-1}+\ldots \\ &=\frac{(n-r)(n-r-1)\ldots(n-2r-1)}{1.2\ldots r}\Sic{235}. \end{aligned}\]

Hence, the total number is
\[1+(n-1)+\frac{(n-2)(n-3)}{1.2}+\frac{(n-3)(n-4)(n-5)}{1.2.3}+\ldots.\]

\emph{Verification.} In general
\[\begin{aligned} &(i\sin\theta+\cos\theta)^n-(i\sin\theta-\cos\theta)^n \\ &=2\cos\theta\{(2i\sin\theta)^{n-1}+(n-2)(2i\sin\theta)^{n-3}+\frac{(n-3)(n-4)}{2}(2i\sin\theta)^{n-5}+\ldots\}, \end{aligned}\]
for we know that
\[\begin{aligned} &\cos\theta\{(2\sin\theta)^{n-1}-(n-2)(2\sin\theta)^{n-3}+\frac{(n-3)(n-4)}{2}(2\sin\theta)^{n-5}-\ldots\} \\ &=(-1)^{\frac{1}{2}(n-1)}\cos n\theta,\text{ or }(-1)^{\frac{1}{2}(n-2)}\sin n\theta,\text{ according as }n\text{ is odd or even.} \end{aligned}\]

Hence, putting
\[i\sin\theta+\cos\theta=\frac{1}{2}+\frac{1}{2}\surd 5,\]
so that
\[\begin{aligned} i\sin\theta-\cos\theta&=\frac{1}{2}-\frac{1}{2}\surd 5, \\ 2i\sin\theta&=1, \end{aligned}\]
and
\[2\cos\theta=\surd 5,\]
\[\begin{aligned} &1+(n-1)+\frac{(n-2)(n-3)}{1.2}+\frac{(n-3)(n-4)(n-5)}{1.2.3}+\ldots \\ &\quad=\frac{(\frac{1}{2}+\frac{1}{2}\surd 5)^{n+1}-(\frac{1}{2}-\frac{1}{2}\surd 5)^{n+1}}{\surd 5}. \end{aligned}\]

But because
\[(a_1, a_2, \ldots a_n)=a_n(a_1, a_2, \ldots a_{n-1})+(a_1, a_2, \ldots a_{n-2}),\]
if \(u_n\) is the number of terms in \((a_1, a_2, \ldots a_n)\),
\[u_n=u_{n-1}+u_{n-2},\]
with the initial conditions
\[u_0=1,\quad u_1=1.\]
Solving this difference-equation, we shall obtain
\[u_n=\frac{1}{\surd 5}\{(\frac{1}{2}+\frac{1}{2}\surd 5)^{n+1}-(\frac{1}{2}-\frac{1}{2}\surd 5)^{n+1}\},\]
agreeing with the preceding result.

\NFolio{S3}{251}\emph{Corollary} 1. The value of the continuant of the \(n\)th order \((x, x, \ldots x)\), is
\[x^n+(n-1)x^{n-2}+\frac{(n-2)(n-3)}{1.2}x^{n-4}+\ldots,\]
which admits also of the clumsy representation
\[[\{\frac{1}{2}x+\frac{1}{2}\surd(x^2+4)\}^{n+1}-\{\frac{1}{2}x-\frac{1}{2}\surd(x^2+4)\}^{n+1}]\div\surd(x^2+4).\]

\emph{Corollary} 2. The value of the pro-continuant of the \(n\)th order
\[(2\cos\theta, 2\cos\theta, \ldots 2\cos\theta),\]
is
\[\frac{\sin(n+1)\theta}{\sin\theta}.\]

By the pro-continuant is to be understood what a continuant becomes, when in its representative determinant, the oblique lines of negative units are all changed into positive units so that the matrix has two precisely similar bands of units one above and one below the diagonal line and in opposition with it.

\emph{Corollary} 3. The integral of the partial-difference equation
\[u_{x+1,y}-u_{x,y}-u_{x-1,y-1}=0,\]
limited by the conditions
\[u_{x,0}=1,\quad u_{x+1,x+1}=0,\]
is
\[u_{x,y}=\frac{\Pi(x-y)}{\Pi(x-2y)\Pi y}.\]

\UnitStart{30}{PAPER 30}{30. On an Arithmetical Property of a Certain Series of Integers}
\NFolio{S3}{252}\PaperTitle{On an Arithmetical Property of a Certain Series of Integers}
\SourceLine{\emph{Comptes Rendus}, \textsc{lxxxviii}. (1879), pp. 1297, 1298.}
Let us call the number of distinct terms in the expansion of a skew determinant its \emph{denumerant}. Let
\[[1.3.5\ldots(2n-1)]u_n\]
be the denumerant of a skew determinant of order \(2n\). For \(u_1\), \(u_2\), \(u_3\), \(u_4\), \(u_5\), \(u_6\), \(\ldots\) we shall have the successive values
\[1, 2, 8, 50, 418, 4348, \ldots\]
and in general
\[u_x=(2x-1)u_{x-1}-(x-1)u_{x-2}.\]
Let \(\theta\left(\frac{2x+1}{8}\right)\) be the nearest integer (above or below) to \(\frac{2x+1}{8}\). Then I say that \emph{the greatest common divisor of \(u_x\), \(u_{x+1}\) is equal to the number} 2 \emph{raised to the power \(\theta\left(\frac{2x+1}{8}\right)\)}.

This theorem follows from the following two propositions:

\(1\)st. It can be proved that \(u_x\) and \(x\) cannot have an odd common factor for any value of \(x\); it is an immediate consequence of this law that two consecutive \(u\)'s cannot have an odd common factor either.

\(2\)nd. It can be proved that \(\frac{u_{4x-2}}{2^x}\), \(\frac{u_{4x-1}}{2^x}\), \(\frac{u_{4x}}{2^x}\), \(\frac{u_{4x+1}}{2^x}\) are all four integers, the first and third of which are odd; this is enough to establish the theorem. But I add, as a corollary, that the fourth of these quantities is also odd, and the second is even and always divisible by 4.

The basis of the argument that establishes this remarkable proposition is the identity I gave in the \emph{American Journal of Mathematics}
\[\frac{e^{\frac{t}{4}}}{{}^4\surd(1-t)}=1+u_1\frac{t}{2}+u_2\frac{t^2}{2.4}+u_3\frac{t^3}{2.4.6}+\ldots..\]

\UnitStart{31}{PAPER 31}{31. On the Mean Value of the Coefficients in the Expansion of a Skew or Symmetrical Determinant of Infinitely Large Order and on Doubly Skew Determinants}
\NFolio{S3}{253}\PaperTitle{On the Mean Value of the Coefficients in the Expansion of a Skew or Symmetrical Determinant of Infinitely Large Order and on Doubly Skew Determinants}
\SourceLine{\emph{Comptes Rendus}, \textsc{lxxxix}. (1879), pp. 24--26.}
For a determinant, whether skew or symmetrical, I have shown elsewhere that all coefficients other than units will be powers of 2. I add that in the latter case, if \(n\) is the order of the determinant, the highest power of 2 that occurs as a coefficient will be the integer part of \(\frac{n}{3}\), and in the former case \(\frac{n}{4}\) (\(n\) in this case being an even number).

Mr. Cayley was the first to prove that if the number of distinct terms in the expansion of a symmetrical determinant of order \(x\) is \((1.2.3\ldots x)\Omega_x\), the generating function of \(\Omega_x\) will be \(\frac{e^{\frac{t}{2}+\frac{t^2}{4}}}{\surd(1-t)}\); and I for my part proved that if the number of distinct terms in a skew determinant of order \(2x\) is \(1.3.5\ldots(2x-1)\omega_x\), the generating function of \(\omega_x\) will be \({}^4\surd\left(\frac{e^t}{1-t}\right)\).

These two formulas are enough to solve the proposed problem. Let us begin with the skew determinant. From the stated formula we shall have
\[\begin{aligned} \omega_x=&\left[1+x+1.5\frac{x(x-1)}{2}+1.5.9\frac{x(x-1)(x-2)}{2.3}\right. \\ &\left.+1.5.9.13\frac{x(x-1)(x-2)(x-3)}{2.3.4}+\ldots+1.5.9\ldots(4x-3)\right]\frac{1}{2^x}, \end{aligned}\]
a number that is always an integer, for \(\omega_x\) must satisfy the equation \(\omega_x=(2x-1)\omega_{x-1}-(x-1)\omega_{x-2}\); so since \(\omega_0\), \(\omega_1\) are 1, 1, all the \(\omega\) \NFolio{S3}{254}will be integers. Setting \(1.3.5\ldots(2x-1)\omega_x=u_{2x}\), we readily find from this expression that, for \(x=\infty\),
\[\frac{u_{2x}}{1.2.3\ldots 2x}=e^{\frac{1}{4}}\frac{1.5.9\ldots(4x-3)}{4.8.12\ldots 4x}.\]

Moreover, by a well-known method, we find
\[\begin{aligned} \log\{1.5.9\ldots(4x-3)\}&=C-x+\frac{3}{4}+\frac{4x-1}{4}\log(4x-3) \\ &\quad+\frac{1}{12}\frac{d}{dx}\log(4x-3)-\frac{1}{720}\frac{d^3}{dx^3}\log(4x-3)+\ldots \\ &=\left(C-\frac{\log 4}{4}\right)-x+x\log 4+x\log x-\frac{1}{4}\log x+\frac{A}{x}\ldots. \end{aligned}\]
We also have
\[\log(4.8\ldots 4x)=x\log 4+\log\surd(2\pi)+x\log x-x+\frac{1}{2}\log x+\frac{A'}{x}\ldots..\]
So we shall have
\[\frac{1.5\ldots(4x-3)}{4.8\ldots 4x}=\frac{e^C}{2\surd(\pi)}\frac{1}{x^{\frac{3}{4}}},\]
and since the sum of the coefficients in \(u_{2x}\), all taken with positive signs, is equal to \(\{1.3.5\ldots(2x-1)\}^2\) and \(\frac{\{1.3.5\ldots(2x-1)\}^2}{1.2\ldots 2x}=\frac{1}{\surd(\pi x)}\), we finally get the mean value of the coefficients, that is,
\[\frac{\{1.3.5\ldots(2x-1)\}^2}{u_{2x}}=\frac{2}{e^{\frac{1}{4}+C}}x^{\frac{1}{4}}.\]

To find \(C\) I use the formula
\[\begin{aligned} C&=\log\{1.5.9\ldots(4x-3)\}-\frac{3}{4} \\ &\quad+x-\frac{4x-1}{4}\log(4x-3)-\frac{1}{3}\frac{1}{4x-3}+\frac{8}{45}\frac{1}{(4x-3)^3}\ldots \end{aligned},\]
and, putting \(4x-3=125\), I find with the aid of ordinary tables of logarithms
\[C=-0.022508\ldots,\]
which gives for the mean value sought \((1.593\ldots)x^{\frac{1}{4}}\).

As a check, I had \(u_4\), \(u_8\), \(u_{12}\), \(u_{16}\) calculated by means of the formulas
\[\begin{aligned} u_{2x}&=1.3.5\ldots(2x-1)\omega_x, \\ \omega_x&=(2x-1)\omega_{x-1}-(x-1)\omega_{x-2}, \end{aligned}\]
and, setting
\[\frac{1.3.5\ldots(2x-1)}{\omega_x}=\rho_{2x} x^{\frac{1}{4}},\]
I found
\[\rho_4=1.262\ldots,\quad \rho_8=1.485\ldots,\quad \rho_{12}=1.528\ldots,\quad \rho_{16}=1.551\ldots,\]
which agrees very well with the value \(\rho_{\infty}=1.593\ldots.\)

\NFolio{S3}{255}For the symmetrical determinant, by Mr. Cayley's formula, we know that the mean value sought is the reciprocal of the coefficient of \(t^x\) in \(\frac{e^{\frac{t}{2}+\frac{t^2}{4}}}{\surd(1-t)}\), which, when \(x=\infty\), will be the same as in \(\frac{e^{\frac{3t}{4}}}{\surd(1-t)}\), and we easily find this value to be equal to \(e^{-\frac{3}{4}}\surd(\pi x)\).

I will add a few words on \emph{doubly} skew determinants, that is, determinants skew with respect to each of the two diagonals.

\(1\)st. I find that for these determinants not to vanish, the order must be divisible by 4.

\(2\)nd. Consider the \emph{square root} of a doubly skew determinant of order \(4x\). I find that the sum of its coefficients, all taken with positive signs, is equal to
\[1.2.5.6.9.10\ldots(4x-3)(4x-2).\]

\(3\)rd. Let \(\phi_x\) be the number of \emph{distinct} terms in this square root. I find that if we put \(\phi_x=2.6.10\ldots(4x-2)\psi_x\), \(\psi_x\) will always be an integer defined by the equation
\[\psi_x=(4x-3)\psi_{x-1}-2(x-1)\psi_{x-2},\quad \psi_0=1,\quad \psi_1=1,\]
and that the generating function of \(\psi_x\) will be \({}^8\surd\left(\frac{e^t}{1-t}\right)\), so that
\[\begin{aligned} \psi_x=&\left[1+x+1.9\frac{x(x-1)}{2}+1.9.17\frac{x(x-1)(x-2)}{1.2.3}\ldots\right. \\ &\left.+1.9.17\ldots(8x-7)\right]\div 2^x. \end{aligned}\]

\(4\)th. It is easy to prove that any two consecutive \(\psi\)'s will always be prime to one another and that all the coefficients in the square root of the doubly skew determinant of order \(4x\) are powers of 2, the highest of which will be given by the integer part of \(\frac{4x}{8}\), that is, of \(\frac{x}{2}\).

\UnitStart{32}{PAPER 32}{32. Table of the Numbers of Invariantive Derivatives of Given Order and Degree Belonging to the Binary Form of the Tenth Order}
\NFolio{S3}{256}\PaperTitle{Table of the Numbers of Invariantive Derivatives of Given Order and Degree Belonging to the Binary Form of the Tenth Order}
\SourceLine{\emph{Comptes Rendus}, \textsc{lxxxix}. (1879), pp. 395, 396.}
\noindent \Wide{\normalsize}{3.5pt}{\[\begin{array}{rrrrrrrrrrrrrrr} \text{Degree in the coefficients.} & & & & & & & \text{Order in the variables.} & & & & & & & \\ & 0 & 2 & 4 & 6 & 8 & 10 & 12 & 14 & 16 & 18 & 20 & 22 & 24 & 26 \\ 1 & & & & & & 1 & & & & & & & & \\ 2 & 1 & & 1 & & 1 & & 1 & & 1 & & & & & \\ 3 & & 1 & & 2 & 1 & 1 & 2 & 1 & 1 & 1 & 1 & & 1 & \\ 4 & 1 & & 3 & 1 & 3 & 3 & 2 & 3 & 1 & 2 & 1 & 1 & & 1 \\ 5 & & 3 & 3 & 4 & 5 & 4 & 5 & 2 & 4 & & 1 & & & \\ 6 & 4 & 2 & 5 & 8 & 6 & 8 & 2 & 3 & & & & & & \\ 7 & & 7 & 10 & 8 & 12 & 2 & 3 & & & & & & & \\ 8 & 5 & 8 & 11 & 15 & 4 & 5 & & & & & & & & \\ 9 & 5 & 13 & 19 & 8 & 4 & & & & & & & & & \\ 10 & 8 & 20 & 12 & 10 & & & & & & & & & & \\ 11 & 8 & 18 & 21 & & & & & & & & & & & \\ 12 & 12 & 30 & & & & & & & & & & & & \\ 13 & 15 & 16 & & & & & & & & & & & & \\ 14 & 13 & 17 & & & & & & & & & & & & \\ 15 & 19 & & & & & & & & & & & & & \\ 16 & 5 & & & & & & & & & & & & & \\ 17 & 3 & & & & & & & & & & & & & \end{array}\]}

To find from this table the number of fundamental invariants or covariants of order \(\omega\) and degree \(\delta\), look in the column numbered \(\omega\) and the row numbered \(\delta\); the number at the intersection of this column and row is the number in question. If there is no combination of column and row numbered \(\omega\) and \(\delta\) respectively, there will be no covariant (or invariant) of degree \(\delta\) and order \(\omega\).

This table was drawn up under my direction by Mr. Franklin, of Baltimore, with the help of funds that the British Association for the Advancement of Science, at its last meeting in Dublin, was good enough to put at my disposal for calculations of this kind.

The corresponding tables for the binary form of order 7 and of order 8 have already appeared in these \emph{Comptes Rendus}, and the one for order 9 in this year's \emph{American Journal of Mathematics}, so that we now know all the fundamental invariantive derivatives belonging to single binary forms of every order from 2 to 10 inclusive.

\UnitStart{33}{PAPER 33}{33. On the Mean Value of the Numerical Coefficients in a Skew Determinant of Infinitely Large Order}
\NFolio{S3}{257}\PaperTitle{On the Mean Value of the Numerical Coefficients in a Skew Determinant of Infinitely Large Order}
\SourceLine{\emph{Comptes Rendus}, \textsc{lxxxix}. (1879), pp. 497, 498.}
Through a regrettable oversight, I neglected to give the exact form of the mean value of the numerical coefficients in a skew determinant of infinite order. For this, one need only use the formula
\[\frac{a(a+\delta)(a+2\delta)\ldots(a+x\delta)}{b(b+\delta)(b+2\delta)\ldots(b+x\delta)}=\frac{\Gamma\frac{b}{\delta}}{\Gamma\frac{a}{\delta}}x^{\frac{a-b}{\delta}},\]
where \(x\) is supposed to be infinitely large.

Now the sum of the coefficients, all taken with positive signs, in the skew determinant of order \(2x\) is
\[[1.3.5\ldots(2x-1)]^2,\]
and the number of distinct terms (\(x\) being supposed infinitely large) is
\[e^{\frac{1}{4}}(1.2.3\ldots 2x)\frac{1.5.9\ldots(4x-3)}{4.8.12\ldots 4x}.\]
Consequently, the mean value sought will be
\[\frac{1}{e^{\frac{1}{4}}}\frac{1.3.5\ldots(2x-1)}{2.4.6\ldots 2x}\frac{4.8.12\ldots 4x}{1.5.9\ldots(4x-3)}=\frac{1}{e^{\frac{1}{4}}}\frac{\Gamma 1}{\Gamma\frac{1}{2}}\frac{\Gamma\frac{1}{4}}{\Gamma 1}x^{\frac{3}{4}-\frac{1}{2}}=\frac{\Gamma\frac{1}{4}}{\Gamma\frac{1}{2}}\left(\frac{x}{e}\right)^{\frac{1}{4}}.\]
If we write this value in the form \(Cx^{\frac{1}{4}}\), we shall have
\[\begin{aligned} \log C&=\log\Gamma\frac{5}{4}+\log 2-\log\Gamma\frac{3}{2}-\frac{1}{4}\log e \\ &=9573211+3010300-9475449-1085711=2022351. \end{aligned}\]
So we have
\[C=1,59307,\]
an expression whose first four digits had been found before. But the exact expression \(\frac{\Gamma\frac{1}{4}}{e^{\frac{1}{4}}\surd(\pi)}x^{\frac{1}{4}}\), which strikes me as remarkable, is given here for the first time.

\UnitStart{34}{PAPER 34}{34. On the True Number of Fundamental Covariants of a System of Two Cubics}
\NFolio{S3}{258}\PaperTitle{On the True Number of Fundamental Covariants of a System of Two Cubics}
\SourceLine{\emph{Comptes Rendus}, \textsc{lxxxix}. (1879), pp. 828--832.}
The enumeration of invariants and covariants for a system of two binary cubics given by Mr. Salmon (\emph{Modern Higher Algebra}, p. 186) and attributed by him to Messrs. Clebsch and Gordan includes eight linear covariants, two of which are of degree 3 in the coefficients of one cubic and of degree 4 in those of the other. By my method I had found precisely the same fundamental invariants and covariants as Messrs. Clebsch and Gordan, but quite recently, on going over my calculations again, Mr. Franklin, of Baltimore, discovered that an arithmetical mistake had been made in my tamisage and that the two linear covariants I spoke of above should not appear in my table. So I will prove that these covariants, taken to be fundamental by Messrs. Clebsch and Gordan as well as by me, are in fact not fundamental. The total number of \emph{Grundformen} for a system of two cubics is thus 26, not 28, as had been thought until now.

In proving something of the kind for a system of two biquadratics, I used what might be called the positive method, that is, I gave the decomposition of two of the forms Mr. Gordan supposed to be fundamental. In the much more difficult case of the system of a cubic and a biquadratic treated by Mr. Gundelfinger, I used the negative method, proving \emph{à priori} the impossibility of fundamental forms of the type (that is, the degrees and order) of three of the \emph{Grundformen} imagined by that distinguished author.

I am going to use the latter method, since it is the shorter in the present case, by proving that a linear covariant of type 3, 4 or of the twin type 4, 3 belonging to a system of two cubics cannot be indecomposable.

\NFolio{S3}{259}I begin by finding the number of linearly independent covariants of type \(4, 3: 1\) (or, what is exactly the same, of type \(3, 4: 1\)) belonging to a system of two cubics. For this, by the theorem I proved with the utmost rigor in the \emph{Journal de M. Borchardt} and in the \emph{Philosophical Magazine}, we know that, since \(\frac{4.3+3.3-1}{2}=10\), the number sought will be
\[(10: 3, 4: 3, 3)-(9: 3, 4: 3, 3),\]
using in general the notation \((w: i, j: i', j')\) for the number of ways of representing \(w\) by the bifid sum
\[x_1+2x_2+3x_3+\ldots+ix_i+y_1+2y_2+3y_3+\ldots+i'y_{i'},\]
where each of the \(x\)'s can be 0, 1, 2, 3, \(\ldots\) or \(j\), and the \(y\)'s 0, 1, 2, 3, \(\ldots\) or \(j'\). The number of partitions into three parts, zeros not excluded, is, for each of the numbers in the first row, as in the second row when no part exceeds 4, and as in the third row when the number of parts is still 3 but the superior limit on each part becomes 3 instead of 4:
\[\begin{array}{ccccccccccc} \mathbf{0} & \mathbf{1} & \mathbf{2} & \mathbf{3} & \mathbf{4} & \mathbf{5} & \mathbf{6} & \mathbf{7} & \mathbf{8} & \mathbf{9} & \mathbf{10} \\ 1 & 1 & 2 & 3 & 4 & 4 & 5 & 4 & 4 & 3 & 2 \\ 1 & 1 & 2 & 3 & 3 & 3 & 3 & 2 & 1 & 1 & 0 \end{array}.\]
Consequently we shall have
\[\begin{aligned} (10: 3, 4: 3, 3)&=1.1+2.1+3.2+4.3+4.3+5.3+4.3+4.2+3.1+2.1 \\ &=1+2+6+12+12+15+12+8+3+2=73, \\ (9: 3, 4: 3, 3)&=1.1+1.1+2.2+3.3+4.3+4.3+5.3+4.2+4.1+3.1 \\ &=1+1+4+9+12+12+15+8+4+3=69, \end{aligned}\]
that is, the number of linearly independent covariants of degrees 3, 4 in the coefficients and order 1 in the variables will be \(73-69\) or 4.

I will prove that there are in fact exactly four covariants of this type that are not irreducible but are linearly independent, so that there will be no room in the nature of things for irreducible, that is, noncompound or fundamental, covariants of this same type.

Take the two forms \((a,\penalty300  b,\penalty300  c,\penalty300  d\Qbr x,\penalty300  y)^3\), \((\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \delta\Qbr x,\penalty300  y)^3\). I shall use the notation \(p.q.i\) to mean a covariant of degree \(p\) in the coefficients \(a\), \(b\), \(c\), \(d\); \(q\) in \(\alpha\), \(\beta\), \(\gamma\), \(\delta\); and \(i\) in the variables. We know the fundamental invariants \(1.1.0\), \(2.2.0\), \(3.1.0\), say \(A\), \(B\), \(C\), and the linear covariants \(2.1.1\), \(1.2.1\), \(3.2.1\), say \(U\), \(V\), \(W\), with whose help we can form the four decomposable covariants \(A^2U\), \(BU\), \(CV\), \(AW\) of type \(4.3.1\).

\NFolio{S3}{260}\(3.1.0\) and \(2.2.0\) will be the values of the two emanants, \(E\Delta\), \(E^2\Delta\), where
\[E=\alpha\frac{d}{da}+\beta\frac{d}{db}+\gamma\frac{d}{dc}+\delta\frac{d}{dd}\]
and
\[\Delta=a^2d^2+4ac^3+4b^3d-3b^2c^2-6abcd.\]

\(1.1.0\) will be the combinant \(a\delta-3b\gamma+3c\beta-d\alpha\); \(2.1.1\) will be\Fn{This follows at once from the known fact that the two forms \((a,\penalty300  b,\penalty300  c,\penalty300  d\Qbr x,\penalty300  y)^3\), \((\lambda,\penalty300  \mu,\penalty300  \nu\Qbr x,\penalty300  y)^2\) have an invariantive determinant
\[\begin{vmatrix} a & b & c \\ b & c & d \\ \lambda & \mu & \nu \end{vmatrix};\]
similarly, for two biquadratics there will be an invariantive determinant
\[\begin{vmatrix} a & b & c & d \\ b & c & d & e \\ \alpha & \beta & \gamma & \delta \\ \beta & \gamma & \delta & \epsilon \end{vmatrix};\]
and in general, for a system of \(i\) binary forms of degrees \(n_1\), \(n_2\), \(\ldots\), \(n_i\), on putting \(\frac{\Sigma(n)-2}{i+1}=\mu\), provided \(\mu\) is an integer and less than every one of the \(n\), we can always form from the coefficients of the \(i\) forms a determinant of order \(\mu+2\), analogous to those I wrote above, that will be an invariant of the system. This invariant is in fact the analogue for a system of the well-known invariant called the \emph{catalecticant} in the case of a single form.}
\[\begin{vmatrix} a & b & c \\ b & c & d \\ \alpha x+\beta y & \beta x+\gamma y & \gamma x+\delta y \end{vmatrix},\]
and \(3.2.1\) will be the result of operating with the Hessian of \((\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \delta)\left(\frac{d}{dy},\penalty300  -\frac{d}{dx}\right)^3\) on the cubic covariant of \((a,\penalty300  b,\penalty300  c,\penalty300  d\Qbr x,\penalty300  y)^3\). For greater simplicity, put \(b=0\), \(d=0\), \(\alpha=0\), \(\gamma=0\). We then see that \(3.1.0\) vanishes and that \(2.2.0\) and \(1.1.0\) become (leaving out the numerical coefficient 2 in the former) \(a^2\delta^2-6ac\beta\delta-3c^2\beta^2\) and \(a\delta+3c\beta\) respectively.

Let us take only the coefficients of \(y\) in \(2.1.1\) and \(3.2.1\). The former becomes \(ac\delta-c^2\beta\), and since the Hessian written above becomes
\[\beta\delta\left(\frac{d}{dx}\right)^2-\beta^2\left(\frac{d}{dy}\right)^2,\]
if we call the cubic covariant I spoke of
\[Lx^3+Mx^2y+Nxy^2+Py^3,\]
the coefficient of \(y\) in \(3.2.1\) will become \(2\beta\delta M-6\beta^2P\), where
\[\begin{aligned} M&=3abd-6ac^2+3b^2c=-6ac^2, \\ P&=-ad^2+3bcd-2c^3=-2c^3, \end{aligned}\]
so that this coefficient, leaving out the numerical factor \(-12\), becomes \(ac^2\beta\delta-c^3\beta^2\).

\NFolio{S3}{261}So if a linear equation such as \(\lambda A^2U+\mu BU+\nu CV+\rho AW=0\) connects the four compound covariants in their general form, we shall have
\[\begin{aligned} &\lambda(a\delta+3c\beta)^2(ac\delta-c^2\beta)+\mu(a^2\delta^2-6ac\beta\delta-3c^2\beta^2)(ac\delta-c^2\beta) \\ &\quad+\rho(a\delta+3c\beta)(ac^2\beta\delta-c^3\beta^2) \end{aligned}\]
identically zero; that is,
\[\lambda(a\delta+3c\beta)^2+\mu(a^2\delta^2-6ac\beta\delta-3c^2\beta^2)+\rho c\beta(a\delta+3c\beta)=0.\]
Equating to zero the coefficients of \(a^2\delta^2\), \(ac\beta\delta\), \(c^2\beta^2\) in this identity gives three homogeneous linear equations in \(\lambda\), \(\mu\), \(\rho\) that (since their determinant
\[\begin{vmatrix} 1 & 1 & 0 \\ 6 & -6 & 1 \\ 9 & -3 & 3 \end{vmatrix}\]
is not zero) cannot be satisfied simultaneously unless we put
\[\lambda=0,\quad \mu=0,\quad \rho=0.\]

Consequently no linear connection can exist among the four compound covariants we have formed of type \(4.3.1\). So, these four covariants being linearly independent, there can be no indecomposable covariant of this same type outside them, which was to be proved.

Thus, for the third time, the correctness of my fundamental \emph{postulatum} has come into conflict with the results reached by the German geometers, and for the third time it has emerged victorious from the conflict. Science owes this third correction, a most remarkable and quite unexpected one, to Mr. Franklin's accuracy as a calculator, which cannot be praised too highly, and to his passion for letting no error escape him.

All my other results, which apart from these three exceptions agree with those of Messrs. Clebsch, Gordan, and Gundelfinger and lend them a degree of certainty they were very far from having before, have been fully confirmed by the independent calculations carried out by Mr. Franklin. There are a few typographical errors in the tables I have published, which it is as well to warn readers about; they will be corrected in the complete collection of tables shortly to appear in the \emph{American Journal of Mathematics}.

\UnitStart{35}{PAPER 35}{35. Note on an Equation in Finite Differences}
\NFolio{S3}{262}\PaperTitle{Note on an Equation in Finite Differences}
\SourceLine{\emph{Philosophical Magazine}, \textsc{viii}. (1879), pp. 120, 121.}
I \textsc{gave} a great many years ago in this Magazine the integral of the equation in differences
\[u_x=\frac{u_{x-1}}{x}+u_{x-2},\]
which I obtained by observing that the equation could be solved by supposing each \(u\) of an odd order to be equal to the \(u\) of the order immediately superior, and also by supposing it to be equal to the \(u\) of the order immediately inferior. The upshot of the investigation expressed in the simplest language was to furnish two particular integrals of which one gives rise to the series
\[u_0=1,\quad u_1=1,\quad u_2=\frac{1}{2},\quad u_3=\frac{1}{2},\quad u_4=\frac{1.3}{2.4},\quad u_5=\frac{1.3}{2.4}\Sic{249}\ldots,\]
the other
\[u_0=1,\quad u_1=2,\quad u_2=2,\quad u_3=\frac{2.4}{1.3},\quad u_4=\frac{2.4}{1.3},\quad u_5=\frac{2.4.6}{1.3.5}\ldots.\]
See also Boole's \emph{Finite Differences}, 2nd Edition (edited by Mr Moulton), p. 235.

Now let \(\phi\), a function of any letter \(t\), be the generating function of \(u_x\). Then, since
\[xu_x-(x-2)u_{x-2}-u_{x-1}-2u_{x-2}=0,\]
we shall have
\[(1-t^2)\frac{d\phi}{dt}+(-1-2t)\phi=C;\]
and integrating we find
\[(1-t)^{\frac{3}{2}}(1+t)^{\frac{1}{2}}\phi=C\int dt\surd\left(\frac{1-t}{1+t}\right),\]
or
\[\phi=C'\frac{1+t}{(1-t^2)^{\frac{3}{2}}}+C\frac{\sin^{-1}t+\surd(1-t^2)}{(1-t)^{\frac{3}{2}}(1+t)^{\frac{1}{2}}}.\] \NFolio{S3}{263}\(\frac{1+t}{(1-t^2)^{\frac{3}{2}}}\) we see at a glance gives the values of \(u_x\) corresponding to the first particular integral; and since the two first terms of the function multiplied by \(C\) are \(1+2t\), it follows that this function is the generatrix of the second particular integral---in other words, that
\[\frac{\sin^{-1}t+\surd(1-t^2)}{(1-t)^{\frac{3}{2}}(1+t)^{\frac{1}{2}}}=1+2t+2t^2+\frac{2.4}{1.3}t^3+\frac{2.4}{1.3}t^4+\frac{2.4.6}{1.3.5}t^5+\ldots.\]

Hence
\[\begin{aligned} \frac{t\sin^{-1}t+\surd(1-t^2)}{(1-t^2)^{\frac{3}{2}}}&=\frac{1}{1+t}\left\{t\left(\frac{\sin^{-1}t+\surd(1-t^2)}{(1-t)^{\frac{3}{2}}(1+t)^{\frac{1}{2}}}\right)+1\right\} \\ &=1+\frac{2}{1}t^2+\frac{2.4}{1.3}t^4+\frac{2.4.6}{1.3.5}t^6+\ldots; \end{aligned}\]
and integrating
\[\frac{\sin^{-1}t}{\surd(1-t^2)}=t+\frac{2}{1}.\frac{t^3}{3}+\frac{2.4}{1.3}.\frac{t^5}{5}+\frac{2.4.6}{1.3.5}\frac{t^7}{7}+\ldots.\]
Thus we have the remarkable identity
\[\begin{aligned} &\left(1+\frac{1}{2}\tau+\frac{1.3}{2.4}\tau^2+\frac{1.3.5}{2.4.6}\tau^3\ldots\right) \\ &\times\left(1+\frac{1}{2}\frac{\tau}{3}+\frac{1.3}{2.4}\frac{\tau^2}{5}+\frac{1.3.5}{2.4.6}\frac{\tau^3}{7}\ldots\right) \\ &=1+\frac{2}{1}\frac{\tau}{3}+\frac{2.4}{1.3}\frac{\tau^2}{5}+\frac{2.4.6}{1.3.5}\frac{\tau^3}{7}\ldots. \end{aligned}\]

I do not recollect ever having met with these remarkable series before I discovered them by the preceding method; but on showing them to Dr Story of this University, he ascertained that they had been stated not long ago by Mr Glaisher in a paper in the \emph{Mathematical Messenger}, and made the foundation there of various summations for calculating \(\pi\); but where Mr Glaisher found these series, which are not given in the ordinary books on the Calculus, or (if new) how he lighted upon them, he has not stated, and it is desirable that he should do so.

\UnitStart{36}{PAPER 36}{36. Note on Determinants and Duadic Disynthemes}
\NFolio{S3}{264}\PaperTitle{Note on Determinants and Duadic Disynthemes}
\SourceLine{\emph{American Journal of Mathematics}, \textsc{ii}. (1879), pp. 89--96, 214--222.}
A \textsc{general} algebraical determinant in its developed form (viewed in relation to any one arbitrarily selected term) may be likened to a mixture of liquids seemingly homogeneous, but which being of differing boiling points, admit of being separated by the process of fractional distillation. Thus, for example, suppose a general determinant of the 6th order. The 720 terms which make it up will fall, in relation to the leading diagonal product, into as many classes (most of which comprise several similarly constituted families) as there are unlimited partitions of 6. These, 11 in number, are
\[\begin{gathered} 6;\quad 5, 1;\quad 4, 2;\quad 4, 1, 1;\quad 3, 3;\quad 3, 2, 1;\quad 3, 1, 1, 1;\quad 2, 2, 2;\quad 2, 2, 1, 1;\quad 2, 1, 1, 1, 1; \\ 1, 1, 1, 1, 1, 1. \end{gathered}\]
Let the determinant be represented, in the umbral notation, by
\[\begin{matrix} a & b & c & d & e & f \\ a & b & c & d & e & f \end{matrix}.\FnM{en316}\]\FnT{en316}{The cyclical method of the text shows what was not previously apparent, that the umbral notation \(\begin{matrix} ab\ldots l \\ ab\ldots l \end{matrix}\) possesses an essential advantage over \(\begin{matrix} ab\ldots l \\ \alpha\beta\ldots\lambda \end{matrix}\) even for unsymmetrical determinants. This mode of notation of course implies some ground of preference for one diagonal group over all others and thus virtually regards a general determinant as related to a lineo-linear as a symmetrical one is to a quadratic form. For instance the general determinant of the second order is to be regarded as appurtenant to the lineo-linear form \(aaxx'+abxy'+bayx'+bbyy'\).}

Let us, by way of illustration, consider the class corresponding to 6; this will consist of the \(1.2.3.4.5\) (120) terms obtained by forming the 120 distinct circular arrangements that belong to \emph{a b c d e f}. Thus:
\[\begin{gathered} \longrightarrow \\ \begin{matrix} & a & c & \\ b & & & e \\ & f & d & \end{matrix} \\ \longleftarrow \end{gathered}\] \NFolio{S3}{265}will signify \(ac\times ce\times ed\times df\times fb\times ba\), which will be one of the 120 in question. So, again, 3, 3 will denote, in the first place, the 10 sets of double triads of the general form \(abc:def\), and, as each triad will give two cyclical orders, there will in all be \(10\times 2^2\), that is, 40, terms of the form \(ab.bc.ca.de.ef.fd\). So, again, there will be \(15.1^3\), that is, 15, corresponding to 2, 2, 2. So 3, 2, 1 will give 10\Sic{250} groupings of the form \(abc:de:f\), and each of these will give rise to two terms, namely,
\[ab.bc.ca.de.ed.ff,\quad ac.cb.ba.de.ed.ff,\]
the number of cycles corresponding to two elements \(de\) being 1, and to one element \(f\) also 1.

This simple theory affords us a direct means of calculating the number of distinct terms in a symmetrical determinant, that is, one in which \(i.j\) and \(j.i\) are identical. It enables us to see at once that the coefficient of every term is unity or a power of 2; the rule being that plus or minus terms\Fn{The complete value of the coefficient is \((-)^{\mu}2^{\nu}\), \(\nu\) being the number of elements in the partition other than 1 or 2, and \(\mu\) the number of even elements.} of the class corresponding to \(m_1\), \(m_2\), \(m_3\), \(\ldots\) will take the coefficient \(2^{\nu}\), \(\nu\) being the number of the quantities \(m\) which are neither 1 nor 2, for, in every other case, the total number of cycles in each partial group will arrange themselves in pairs which give the same result, thus, for example,
\[\begin{matrix} & a & \\ d & & b \\ & c & \end{matrix}\text{ and }\begin{matrix} & a & \\ b & & d \\ & c & \end{matrix}\]
will give the equal products \(ab.bc.cd.da\) and \(ad.dc.cb.ba\).

As an example of the direct method of computation, take a symmetrical determinant of the 5th order. Write
\[5\quad 4.1\quad 3.2\quad 3.1.1\quad 2.2.1\quad 2.1.1.1\quad 1.1.1.1.1.\]
To these 7 classes there will belong respectively
\[\begin{array}{rccl} 1.12 & \text{with the} & \text{coefficient} & 2 \\ 5.3 & \text{,,} & \text{,,} & 2 \\ 10.1 & \text{,,} & \text{,,} & 2 \\ 10.1 & \text{,,} & \text{,,} & 2 \\ 15 & \text{,,} & \text{,,} & 1 \\ 10 & \text{,,} & \text{,,} & 1 \\ 1 & \text{,,} & \text{,,} & 1. \end{array}\]
Thus the number of distinct terms will be
\[12+15+10+10+15+10+1=73,\]
and the sum of the coefficients
\[24+30+20+20+15+10+1=120,\]
both of which are right.

\NFolio{S3}{266}Again, if we have a skew determinant of an even order, it will easily be seen that any partition embracing one or more odd numbers will give rise to pairs of terms that mutually cancel, but when all the parts into which the exponent of the order is divided are even, the coefficient will be given by the same rule as for symmetrical determinants, that is, its arithmetical value will be \(2^{\nu}\), where \(\nu\) is the number of parts exceeding 2. Thus, for example, for a skew determinant of the order 6 we have
\[6\quad 4.2\quad 2.2.2.\]
The number of terms corresponding to these partitions being 60 with coefficient 2, \(15\times 3\) also with coefficient 2, and 15 with coefficient 1, making 120 distinct terms in all, the sum of the coefficients will be
\[120+90+15=(1.3.5)^2,\]
which is right, because the result is the square of the sum of 15 synthemes of the form \(1.2\times 3.4\times 5.6\). It may be observed that 120 is \(\frac{15.16}{2}\), as it ought to be, because, until we reach the order 8, the same \emph{double duadic syntheme} can only be made up in one way of two simple ones, but this ceases to be the case from and after 8. Thus, for example, the pair of synthemes
\[1.2\quad 3.4\quad 5.6\quad 7.8\text{ and }1.3\quad 2.4\quad 5.7\quad 6.8\]
combined will produce the same double syntheme as the pair
\[1.2\quad 3.4\quad 5.7\quad 6.8\text{ and }1.3\quad 2.4\quad 5.6\quad 7.8,\]
and accordingly for 8 we have the partitions
\[8\quad 6.2\quad 4.4\quad 4.2.2\quad 2.2.2.2,\]
giving rise to
\[\begin{array}{rccl} 2520 & \text{with} & \text{coefficient} & 2 \\ 28.60 & \text{,,} & \text{,,} & 2 \\ 35.3^2 & \text{,,} & \text{,,} & 4 \\ 210.3 & \text{,,} & \text{,,} & 2 \\ 105 & \text{,,} & \text{,,} & 1, \end{array}\]
making in all \(2520+1680+315+630+105\), that is, 5250, distinct terms, whereas
\[\frac{(1.3.5.7)^2+(1.3.5.7)}{2}=5565,\]
the difference, 315, being due to the fact that there are that number of double synthemes which admit of a twofold resolution into two single synthemes.

I will not stop to prove, but any person conversant with the subject will see at once that this method gives an intuitive and direct proof of the theorem that a pure skew determinant for an even order is a perfect square\Fn{That a skew determinant of an odd order vanishes is apparent from the fact that an odd number cannot be made up of a set of even ones. I use the term skew determinant in its strict sense as referring to a matrix for which \(ij=-ji\) and \(ii=0\).}. Having \NFolio{S3}{267}only a limited space at my command, I will pass on at once to forming the equation in differences for the case of a symmetrical, a skew, and one or two other special forms of determinants.

For a symmetrical determinant, taking as a diagram, to fix the ideas, the matrix of the 6th order
\[\begin{matrix} a & b & c & d & e & f \\ b & g & h & k & l & m \\ c & h & n & p & q & r \\ d & k & p & s & t & u \\ e & l & q & t & v & w \\ f & m & r & u & w & \omega \end{matrix},\]
calling \(u_m\) the number of distinct terms in a symmetrical matrix of the \(m\)th order, and, resolving the entire determinant into a sum of determinants of the order \((m-1)\) multiplied by the letters in the top line, we shall obviously get \(u_{m-1}\) together with \((m-1)\) quantities, positive or negative (and we know, by what precedes, that there can be no cancelling, so that the sign, for the object in view, may be entirely neglected) of the form
\[b\times\begin{matrix} b & h & k & l & m \\ c & n & p & q & r \\ d & p & s & t & u \\ e & q & t & v & w \\ f & r & u & w & \omega \end{matrix}.\]
Among these \((m-1)\) quantities all the terms containing \(bc\), \(bd\), \(be\), \(bf\) will occur twice over, but those containing \(b^2\) do not recur. Hence, to find the number of distinct terms we may reckon each of such distinct terms as contain \(bc\), \(bd\), \(be\), \(bf\) worth only \(\frac{1}{2}\), the others counting as 1. But if, instead of the column (which I write as a line) \(bcdef\), we had the column \(bhklm\), the rule for calculating the number of distinct terms might be calculated by this very same rule, except that the terms multiplied by \(hc\), \(kd\), \(le\), \(mf\) ought to count as \emph{units} instead of \emph{halves}. Hence obviously
\[u_m+(m-1)(m-2)u_{m-3}\times\frac{1}{2}=u_{m-1}+(m-1)u_{m-1}=mu_{m-1},\]
or
\[u_m=mu_{m-1}-\frac{1}{2}(m-1)(m-2)u_{m-3},\]
which is Mr Cayley's equation, but obtained by a much more expeditious process (see Salmon's \emph{Higher Algebra}, 3rd edition, pp. 40--42); writing \(u_m=(1.2\ldots m)v_m\) we obtain the equation in differences, linear in regard to the independent variable,
\[mv_m-mv_{m-1}+\frac{1}{2}v_{m-3}=0,\]
and this, treated by the general method applicable to all such, gives rise to a linear differential equation in which, on account of the particular initial \NFolio{S3}{268}values of \(u_0\), \(u_1\), \(u_2\), the third term is wanting, and finally \(v_m\) is found to be the coefficient of \(t^m\) in
\[\frac{e^{\frac{t}{2}+\frac{t^2}{4}}}{\surd(1-t)}.\]

If we apply a similar method to the case of a symmetrical determinant in which the diagonal of symmetry is filled out with zeros (an invertebrate symmetrical or symmetrical bialar determinant, as we may call it) we shall easily obtain the equation in differences
\[u_m=(m-1)[u_{m-1}+u_{m-2}]-\frac{1}{2}(m-1)(m-2)u_{m-3},\]
and, making \(u_m=1.2\ldots mv_m\),
\[mv_m-(m-1)v_{m-1}-v_{m-2}+\frac{1}{2}v_{m-3}=0,\]
from which, calling \(y=v_0+v_1t+v_2t^2+\ldots\) and having regard to the initial values \(v_0\), \(v_1\), \(v_2\), we obtain
\[2\frac{dy}{y}=\frac{2t-t^2}{1-t}dt,\]
and
\[y=\frac{e^{-\frac{t}{2}+\frac{t^2}{4}}}{\surd(1-t)}.\]

By way of distinction, using \(u'\) and \(v'\) for this case, and \(u\), \(v\) for the preceding one, the slightest consideration shows that
\[u_m=u'_m+mu'_{m-1}+\frac{m(m-1)}{2}u'_{m-2}+\frac{m(m-1)(m-2)}{2.3}u'_{m-3}+\ldots,\]
or
\[v_m=v'_m+v'_{m-1}+\frac{v'_{m-2}}{1.2}+\frac{v'_{m-3}}{1.2.3}+\ldots.\]
Hence the generating function for \(v_m\) ought to be that for \(u_m\Sic{251}\) multiplied by \(e^t\), as we see is the case.

So, in like manner, the generating function for \(v_m\), that is, \(\frac{u_m}{1.2\ldots m}\), in the case of a general determinant being \(\frac{1}{1-t}\), that of \(v_m\) for an invertebrate or zero-axial but otherwise general determinant we see must be \(\frac{e^{-t}\Fn{It may easily be proved that the difference between the numbers of positive and negative combinations in the development of an invertebrate determinant of the \(m\)th order is \((-)^{m-1}(m-1)\) in favour of the former. From this it is easy to prove that the generating function for \(\frac{\text{number of positive terms in such determinant}}{1.2.3\ldots m}\) is \[\frac{1}{2}\left\{\frac{e^{-t}}{1-t}-(1+t)e^{-t}\right\},\text{ or }\frac{t^2e^{-t}}{2(1-t)}.\] Whence it follows that the number of positive terms in a general invertebrate determinant of the \(m\)th order is \(m\frac{m-1}{2}\) times the total number of the terms in one of the \((m-2)\)th order. The equation of differences for \(U_m\), the total number, is of course \[U_m=(m-1)(U_{m-1}+U_{m-2}),\] and the successive values of \[\begin{array}{rrrrrrrrrl} U_m\text{ for } & 1, & 2, & 3, & 4, & 5, & 6, & 7, & 8, & \ldots, \\ \text{are } & 0, & 1, & 2, & 9, & 44, & 265, & 1854, & 14833, & \ldots. \end{array}\]}}{1-t}\), that is,
\[v_m=1-1+\frac{1}{1.2}-\frac{1}{1.2.3}+\ldots\pm\frac{1}{1.2\ldots m},\] \NFolio{S3}{269}the well known value \(\left(\text{ultimately equal to }\frac{1}{e}\right)\), as it ought obviously to be, of the chance of two cards of the same name not coming together when one pack of \(m\) distinct cards is laid card for card under another precisely similar pack.

Returning to the case of the invertebrate symmetrical determinant, it will readily be seen, by virtue of the prolegomena, that the number of terms (the \(u_m\)) for such a determinant of the \(m\)th order is the same thing as the total number of duadic disynthemes that can be formed with \(m\) things, meaning by a duadic disyntheme any combination of duads with or without repetition, in which each element occurs twice and no oftener. Thus, when \(m=6\), \(1.2\quad 2.3\quad 1.3\quad 4.5\quad 4.6\quad 5.6\) and \(1.2\quad 2.3\quad 3.4\quad 5.6\Sic{252}\quad 6.1\) and \(1.2\quad 2.3\quad 3.4\quad 1.4\quad 5.6\quad 5.6\) are all three of them disynthemes. But the two latter ones are each resoluble into single synthemes, whereas the first one is not. It is clear that, when a disyntheme is formed by means of cycles all of an even order, it will be resoluble into a pair of single synthemes, and in no other case. The problem, then, of finding the number of distinct double synthemes with \(m\) elements is one and the same as that of finding the number of distinct terms in a \emph{proper} (that is, invertebrate) skew determinant, which I proceed to consider.

Following a method (not identical with but) analogous to that adopted for the symmetrical cases, we shall find, by a process which the terms below written will sufficiently suggest
\[u_m+\frac{(m-1)(m-2)(m-3)}{2}u_{m-4}=(m-1)u_{m-2}+(m-1)(m-2)u_{m-2},\]
or
\[u_m=(m-1)^2u_{m-2}-\frac{(m-1)(m-2)(m-3)}{2}u_{m-4}.\]
Of course, when \(m\) is odd \(u_m=0\). From this it is readily seen that \(\frac{u_{2m}}{1.3.5\ldots 2m-1}\), say \(\omega_m\), is an integer; for we shall have
\[\omega_m=(2m-1)\omega_{m-1}-(m-1)\omega_{m-2},\]
also,
\[\omega_1=1,\quad \omega_2=2,\] \NFolio{S3}{270}so that
\[\begin{array}{rcrcr} \omega_3= & 5.2 & -2.1 & = & 8, \\ \omega_4= & 7.8 & -3.2 & = & 50, \\ \omega_5= & 9.50 & -4.8 & = & 418, \\ \omega_6= & 11.418 & -5.50 & = & 4348, \end{array}\]
and the conventional \(\omega_0=3\omega_1-\omega_2=1\).

By the above formula \(u_m\) can be calculated with prodigious rapidity. If, however, we wish to obtain a generating function for \(u_m\), the differential equation obtained from the above equation in differences does not lead to a simple explicit integral, but if we make \(u_{2m}=(1.2.3\ldots 2m)v_m\), as in the preceding cases, or, which is the same thing, \(\omega_m=2^m(1.2\ldots m)v_m\), we get
\[4mv_m-4(m-1)v_{m-1}-2v_{m-1}+v_{m-2}=0,\]
and, writing as before
\[\begin{gathered} y=v_0+v_1t+v_2t^2+\ldots, \\ 4\frac{dy}{dt}-4t\frac{dy}{dt}-2y+ty \end{gathered}\]
will be found to be equal to zero. [This vanishing of the 3rd term in the differential equation being a feature common to all the cases we have considered, and due to the initial values of the \(v\) series in each case.] We have thus
\[\frac{4y'}{y}=\frac{1}{1-t}+1,\quad y=\frac{e^{\frac{t}{4}}}{(1-t)^{\frac{1}{4}}}.\]
By way of verification, we may observe that
\[\begin{gathered} v_0=1,\quad v_1=\frac{1}{2},\quad v_2=\frac{1}{4},\quad v_3=\frac{1}{6}, \ldots, \\ y=\left(1+\frac{t}{4}+\frac{t^2}{32}+\frac{t^3}{384}+\ldots\right)\left(1+\frac{t}{4}+\frac{5t^2}{32}+\frac{45t^3}{384}+\ldots\right), \end{gathered}\]
and
\[\frac{1}{4}+\frac{1}{4}=\frac{1}{2},\quad \frac{1}{32}+\frac{1}{16}+\frac{5}{32}=\frac{1}{4},\quad \frac{45}{384}+\frac{5}{128}+\frac{1}{128}+\frac{1}{384}=\frac{1}{6}\FnM{en317}.\]\FnT{en317}{The values of \(v_1\), \(v_2\), \(v_3\ldots\) are \(\frac{1}{2}\), \(\frac{2}{2.4}\), \(\frac{8}{2.4.6}\), \(\frac{50}{2.4.6.8}\), \(\ldots\); that is, \(\frac{1}{2}\), \(\frac{1}{4}\), \(\frac{1}{6}\), \(\frac{25}{192}\), \(\ldots.\)}

We may now proceed to calculate the number of distinct terms in an improper or vertebrated skew-determinant, which is interesting on account of its connection with the theory of orthogonal transformations. Using \(v_{2m}\), instead of \(v_m\), the generating function for the case last considered becomes \(\frac{e^{\frac{t^2}{4}}}{{}^4\surd(1-t^2)}\). Let \((1.2.3\ldots m)V_m=U_m\) in general be used to denote the number of distinct terms in a vertebrate skew-determinant of the \(m\)th order. Then obviously
\[U_{2m}=u_{2m}+m.\frac{m-1}{2}u_{2m-2}+m.\frac{m-1}{2}.\frac{m-2}{3}.\frac{m-3}{4}u_{2m-4}\Sic{253}+\ldots,\] \NFolio{S3}{271}or
\[V_{2m}=v_{2m}+\frac{v_{2m-2}}{1.2}+\frac{v_{2m-4}}{1.2.3.4}+\ldots.\]
Hence the generating function for \(V_{2m}\)
\[=\frac{e^{\frac{t^2}{4}}}{(1-t^2)^{\frac{1}{4}}}\left\{1+\frac{t^2}{1.2}+\frac{t^4}{1.2.3.4}+\ldots\right\}=\frac{1}{2}\left\{\frac{e^{t+\frac{t^2}{4}}+e^{-t+\frac{t^2}{4}}}{(1-t^2)^{\frac{1}{4}}}\right\},\]
and in like manner, since
\[U_{2m-1}=mu_{2m-2}+\frac{m(m-1)(m-2)}{1.2.3}u_{2m-4}+\ldots,\]
the generating function for \(V_{2m-1}\) will be
\[\frac{1}{2}\left\{\frac{e^{t+\frac{t^2}{4}}-e^{-t+\frac{t^2}{4}}}{(1-t^2)^{\frac{1}{4}}}\right\}.\]
Hence the number of distinct cross-products in the development of an orthogonal transformation-matrix of the \(m\)th order is
\[(1.2.3\ldots m)\times\text{ coefficient of }t^m\text{ in }\frac{e^{t+\frac{t^2}{4}}}{(1-t^2)^{\frac{1}{4}}}.\]

\textsc{Postscript}.---Let us consider the case of \(2m\) elements; call the number of ways in which any disyntheme composed with them may be resolved into a pair of single synthemes one in each hand\Fn{The two hands are introduced in order to double, by the effect of permutation, what the weight otherwise would be, except when the two component synthemes are identical, in which case the weight remains unity.} its weight; furthermore, call the aggregate of those which appertain to an odd number of cycles the first class, and the other the second class. The entire sum of the weights we know is \(1^2.2^2.3^2\Sic{254}\ldots(2m-1)^2\), but, furthermore, I find that the excess of the total weight of the first class over that of the second is
\[1^2.2^2.3^2\Sic{255}\ldots(2m-3)^2(2m-1);\]
or, in other words, the weights of the two classes are in the ratio of \(m\) to \(m-1\).

The expressions for the sum and for the difference may, of course, by the \emph{prolegomena} be translated into two theorems on the partition of numbers, neither of which, as far as I can see, is obvious upon the face of it\Fn{\textsc{Remark}.---The equation in differences for the number of double duadic synthemes may be obtained without recourse to determinants, as follows: Single out any element, 1; it may be paired in each of the component synthemes with any one of the remaining elements 2, 3, 4, \(\ldots\), and there are two cases to be distinguished, namely, 1 may be paired either with the same element (2) or with two different elements (2, 3), in the two synthemes. The former may be done in \((m-1)\) ways, and, after having made our choice, we have still the choice of all the double synthemes that can be formed from \(3, 4, \ldots m\); \(3, 4, \ldots m\). The choice of two \emph{different} elements may be made in \(\frac{(m-1)(m-2)}{2}\) ways, and having chosen, we have still the choice of all the double synthemes that can be formed from \(3, 4, \ldots m\); \(3, 4, \ldots m\). Now it is plain that the number of these can be obtained from the number of double synthemes that can be formed from \(3, 4, \ldots m\); \(3, 4, \ldots m\), by counting twice all except those in which 3 is paired twice with the same element; and is equal, therefore, from what precedes, to \[2u_{m-2}-(m-3)u_{m-4}.\] \NPar We have, therefore, \[\begin{aligned} u_m&=(m-1)u_{m-2}+\frac{(m-1)(m-2)}{2}[2u_{m-2}-(m-3)u_{m-4}] \\ &=(m-1)^2u_{m-2}-\frac{(m-1)(m-2)(m-3)}{2}u_{m-4}. \end{aligned}\]}.

\ShortRule
\NFolio{S3}{272}The properties of the \(\omega\) series 1, 1, 2, 8, 50, \(\ldots\) present some features of interest. These are the numbers of distinct terms in pure skew determinants of the order \(2n\) divided by the product of the odd integers inferior to \(2n\). Such numbers themselves may be termed the denumerants, and the quotients, when they are so divided, the reduced denumerants of the corresponding determinants; or for greater brevity we may provisionally call these reduced denumerants \emph{skew numbers}. We have found, in what precedes, that
\[\frac{e^{\frac{t}{4}}}{{}^4\surd(1-t)}=\omega_0+\omega_1\frac{t}{2}+\omega_2\frac{t^2}{2.4}+\omega_3\frac{t^3}{2.4.6}+\ldots.\]
From this we may easily obtain
\[\omega_x=\frac{Fx}{2^x},\]
where
\[\begin{aligned} Fx=1&+1.x+1.5\frac{x(x-1)}{1.2}+1.5.9\frac{x(x-1)(x-2)}{1.2.3}+\ldots \\ &+\ldots+1.5.9\ldots(4x-3), \end{aligned}\]
which shows that \(Fx\), for all values of \(x\), contains \(2^x\) as a factor, and that if we take \(x\) greater than unity, \(2^{x+1}\) will be a factor of \(Fx\). In general, it follows from the fundamental equation \(\omega_x=(2x-1)\omega_{x-1}-(x-1)\omega_{x-2}\) that if two consecutive skew numbers \(\omega_c\), \(\omega_{c+1}\) have a common factor, all those of superior orders, and consequently \(\frac{Fx}{2^x}\), for all values of \(x\) from \(c\) upwards, will contain such factor. It becomes then a matter of interest to assign, if possible, a general expression for the greatest common measure of \(\omega_x\), \(\omega_{x+1}\).

In the first place I say these can have no common odd factor other than unity.

\emph{Lemma.} It is well known that, in the development of \((1+a)^x\), all the coefficients except the first and last will contain \(x\) when it is a prime number. More generally it may easily be shown (and the mode of proof\Fn{Some of the prolixity of the more obvious mode of proof of this lemma may be avoided by the substitution of the following method: \NPar Call \((1+t)^n=1+A_1t+A_2t^2+A_3t^3+\ldots\), so that \[\begin{aligned} n(1+t)^{n-1}&=A_1+2A_2t+3A_3t^2+\ldots \\ &=B_0+B_1t+B_2t^2+\ldots=\phi t. \end{aligned}\] Suppose \(n=qp\): then designating the \(q\)th roots of unity by \(\rho_1\), \(\rho_2\ldots\rho_q\), we have \[\frac{1}{q}\Sigma\rho^{q-k}\phi(\rho t)=B_kt^k+B_{k+q}t^{k+q}+B_{k+2q}t^{k+2q}+\ldots+B_{k+(p-1)q}t^{k+(p-1)q},\] and the left hand side of the equation is obviously a multiple of \(p\). Hence, putting \(t\) successively equal to 0, 1, 2, 3, \(\ldots\) \((p-1)\), we obtain, by a well-known theorem of determinants, \[\Delta B_{k+\lambda q}\equiv 0\text{ [mod }p],\] where \(\Delta\), being the product of the differences of 0, 1, 2, \(\ldots\) \((p-1)\), cannot contain \(p\). Hence \(B_{k+\lambda q}\equiv 0\text{ [mod }p]\), and consequently giving \(k\) all values from 0 to \((q-1)\), and \(\lambda\) all values from 0 to \((p-1)\), we see that all the \(B\)'s, from \(B_0\) to \(B_{pq-1}\), must contain \(p\) as a factor as was to be proved.} is too obvious \NFolio{S3}{273}to need setting out) that whatever \(x\) may be, any prime number contained in it must either divide any number \(r\), or else the coefficient of \(a^r\) in the binomial expression above referred to. Hence we may prove that \(\omega_x\) and \(x\) cannot have a common odd factor other than unity. For if possible, let \(x=qp\), where \(p\) is a prime number contained in \(\omega_x\). Let the \(qp\) terms in \(Fx\) subsequent to the first term be divided into \(q\) groups, each containing \(p\) terms. Each of the terms in any one group (except the last) contains a binomial coefficient, which, by virtue of the lemma, will contain \(p\). Moreover, the last term in the \(k\)th group will contain the factor
\[1.5.9\ldots(4kp-1\Sic{256}).\]

If \(p\) is of the form \(4n-3\), the \(n\)th term of the series 1, 5, 9, \(\ldots\) will be \(p\), and if it is of the form \(4n-1\), the \((3n)\)th term will be \(3p\); and as \(\frac{p+3}{4}\) and \(3\frac{p+1}{4}\) are each not greater than \(p\) (and \emph{à fortiori} not greater than \(kp\)) when \(p\) is greater than 1, it follows that the last coefficient, as well as all the others in any group, contains \(p\). Hence \(Fx=pP+1\), and therefore \(\omega_x\), that is, \(\frac{Fx}{2^x}\), cannot contain \(p\). Hence the greatest common measure of \(\omega_x\) and \(\omega_{x+1}\) is a power of 2.

It will presently be shown by induction (waiting a strict proof)\Fn{Since the above was set up in print, I have found an easy proof, for which see \emph{Postscript}.} that \(\frac{\omega_{4x-2}}{2^x}\), \(\frac{\omega_{4x-1}}{2^x}\), \(\frac{\omega_{4x}}{2^x}\), \(\frac{\omega_{4x+1}}{2^x}\) are all of them integers, and the first, third and fourth, odd integers; from this it will easily be seen that the greatest common measure of \(\omega_x\), \(\omega_{x+1}\) is \(2^{\theta\left(\frac{2x+1}{8}\right)}\), where, in general, \(\theta(\mu)\) means the integer nearest to \(\mu\). Let us call the above fractions \(q_{4x-2}\), \(q_{4x-1}\), \(q_{4x}\), \(q_{4x+1}\), to which we may give the name of simplified skew numbers. In the subjoined table I have calculated the values of the residues of these numbers by a regular algorithm in respect to \emph{moduli} beginning with \(2^{23}\) and regularly decreasing according to the descending powers of 2. \(R\) stands for the words \emph{residue of}.
\NFolio{S3}{274}\[\begin{array}{|r|r|r|r|r|r|} \hline \text{Modulus} & x & Rq_{4x-2} & Rq_{4x-1} & Rq_{4x} & Rq_{4x+1} \\ \hline 8,388,608 & 0 & & & 1 & 1 \\ 4,194,304 & 1 & 1 & 4 & 25 & 209 \\ 2,097,152 & 2 & 1,087 & 13,504 & 194,951 & 1,088,983 \\ 1,048,576 & 3 & 929,451 & 442,068 & 992,179 & 576,715 \\ 524,288 & 4 & 287,913 & 118,168 & 393,089 & 71,201 \\ 262,144 & 5 & 201,913 & 14,228 & 126,417 & 179,945 \\ 131,072 & 6 & 51,071 & 56,656 & 46,407 & 127,767 \\ 65,536 & 7 & 56,531 & 24,452 & 15,131 & 46,739 \\ 32,768 & 8 & 12,521 & 29,928 & 22,753 & 29,729 \\ 16,384 & 9 & 14,289 & 5,412 & 15,209 & 14,305 \\ 8,192 & 10 & 1,119 & 2,784 & 4,063 & 4,751 \\ 4,096 & 11 & 3,283 & 3,156 & 2,331 & 3,059 \\ 2,048 & 12 & 1,721 & 1,632 & 425 & 1,801 \\ 1,024 & 13 & 913 & 84 & 1,001 & 385 \\ 512 & 14 & 215 & 240 & 479 & 239 \\ 256 & 15 & 91 & 132 & 99 & 219 \\ 128 & 16 & 81 & 8 & 9 & 9 \\ 64 & 17 & 41 & 36 & 1 & 57 \\ 32 & 18 & 23 & 0 & 31 & 15 \\ 16 & 19 & 3 & 4 & 11 & 3 \\ 8 & 20 & 1 & 0 & 1 & 1 \\ 4 & 21 & 1 & 0 & 1 & 1 \\ 2 & 22 & 1 & 0 & 1 & 1 \\ \hline \end{array}\]

From this table it appears that \(q_{8i-5}\) is 4 times an odd number, and that \(q_{8i-1}\) is 8 times a number which may be odd or even; thus we know the exact number of times that 2 will divide out all the skew numbers other than those whose orders are of the form \(8i-1\), and an inferior limit to that number for that case.

It will further be noticed that, when \(x\) is of the form \(4i\), or \(4i+1\), the simplified skew numbers \(q_{4x-2}\), \(q_{4x}\), \(q_{4x+1}\) are all of the form \(8\lambda+1\), that when \(x\) is of the form \(4i+2\) the above named simplified skew numbers are of the form \(8\lambda+7\), and when \(x\) is of the form \(4i+3\), they are of the form \(8\lambda+3\).

Before quitting this subject, I think it desirable briefly to refer to other series of integers closely connected with those which I have called \emph{skew numbers}. To this end we may write, in general,
\[e^{\frac{t}{4}}(1-t)^{\frac{4\mu-1}{4}}\Sic{257}=1+\omega_{1,\mu}\frac{t}{2}+\omega_{2,\mu}\frac{t^2}{2.4}+\omega_{3,\mu}\frac{t^3}{2.4.6}+\ldots,\] \NFolio{S3}{275}\(\mu\) being any positive or negative integer, so that \(\omega_{x,0}\) is the same as I have called hitherto \(\omega_x\). It may then easily be shown that \(\omega_{x,\mu+1}=\frac{2\omega_{x+1,\mu}-\omega_{x,\mu}}{4\mu+1}\), that \(\omega_{x,\mu-1}=\omega_{x,\mu}-2x\omega_{x-1,\mu}\), and that the equation in differences for \(\omega_{x,\mu}\), for \(\mu\) constant, becomes
\[\omega_{x,\mu}=(2x+2\mu-1)\omega_{x-1,\mu}-(x-1)\omega_{x-2,\mu},\]
with the initial conditions \(\omega_{0,\mu}=1\), \(\omega_{1,\mu}=2\mu+1\). Also, it is clear from the definition, that the explicit value of \(\omega_{x,\mu}\) in a series becomes
\[\begin{aligned} \frac{1}{2^x}&\left\{1+(4\mu+1)x+(4\mu+1)(4\mu+5)x\frac{x-1}{2}\right. \\ &\left.+(4\mu+1)(4\mu+5)(4\mu+9)x\frac{x-1}{2}.\frac{x-2}{3}+\ldots\right\}, \end{aligned}\]
which is easily seen to verify the equation
\[2\omega_{x,\mu}-\omega_{x-1,\mu}=(4\mu+1)\omega_{x-1,\mu+1}.\FnM{en318}\]\FnT{en318}{And of course, in general, the equation \[\lambda u_{x,y}-u_{x-1,y}+\phi yu_{x-1,y+\delta}=0,\] with the condition that \(u_{0,y}\) is constant, has for its integral \[u_{x,y}=\frac{c}{\lambda^x}\left\{1-\phi yx+\phi y\phi(y+\delta)x\frac{x-1}{2}-\phi y\phi(y+\delta)\phi(y+2\delta)x\frac{x-1}{2}\frac{x-2}{3}+\ldots\right\}.\]}
We might call the \(\omega_{x,\mu}\) series skew numbers of the \(\mu\)th degree, and, as for the case of \(\mu=0\), so it may be shown in general that two consecutive skew numbers of the same degree can have no common odd factor. Also, it remains true that the greatest common factor of any two consecutive skew numbers of the same degree and the orders \(x\), \(x+1\), is \(2^{\theta\left(\frac{2x+1}{8}\right)}\); \(\omega_{4x-2,\mu}\), \(\omega_{4x-1,\mu}\), \(\omega_{4x,\mu}\), \(\omega_{4x+1,\mu}\) being all divisible by \(2^x\), and the resulting quotients being, the first, third and fourth of them, always odd integers, and the second divisible by 4 or some higher power of 2 when \(\mu\) is even, but only by the first power of 2 when \(\mu\) is odd. But it would carry me too far away from the original object of this note, and from other investigations of more pressing moment to myself, to pursue further the theory of general skew numbers, which, however, seems to me to be well worthy of the study of arithmeticians.

I will only stop to point out that the rule for the greatest common measure of \(\omega_x\) and \(\omega_{x+1}\), serves to prove the rule for the general case of \(\omega_{x,\mu}\) and \(\omega_{x+1,\mu}\). Thus suppose \(\mu\) to be positive. Then since \(\omega_{k,1}=2\omega_{k+1}-\omega_k\), and \(\omega_{4k-2}=2^k(2\lambda+1)\), \(\omega_{4k-1}=2^{k+1}\tau\), \(\omega_{4k}=2^k(2\nu+1)\), \(\omega_{4k+1}=2^k(2\pi+1)\), \(\omega_{4k+2}=2^{k+1}(2\rho+1)\); it follows that
\[\omega_{4k-2,1}=2^k(2\lambda'+1),\quad \omega_{4k-1,1}=2^{k+1}\tau',\quad \omega_{4k,1}=2^k(2\nu'+1),\text{ and }\omega_{4k+1,1}=2^k(2\pi'+1).\]

It is obvious further that, \(\tau\) being even, \(\tau'\) is odd. So again from these results we may, in like manner, deduce
\[\omega_{4k-2,2}=2^k(2\lambda''+1),\quad \omega_{4k-1,2}=2^{k+1}\tau'',\quad \omega_{4k,2}=2^k(2\nu''+1),\quad \omega_{4k+1,2}=2^k(2\pi''+1),\] \NFolio{S3}{276}subject also to the remark that, \(\tau'\) being odd, \(\tau''\) is even, and so on continually, \(\tau\) being alternately even and odd. Again if \(\mu\) is negative, we may, in like manner, by means of the formula \(\omega_{k,\mu-1}=\omega_{k,\mu}-2k\omega_{k-1,\mu}\), pass successively from the case of \(\omega_k\) to that of \(\omega_{k,-1}:\omega_{k,-2}:\ldots\omega_{k,-\mu}\), and establish precisely the same conclusion in regard to powers of 2 as for the case of \(\mu\) positive, and it will be remembered that I have already shown how to establish that \(\omega_{k,\mu}\) and \(\omega_{k+1,\mu}\) have no common \emph{odd} factor.

\ShortRule
In the first note on this subject (Vol. \textsc{ii}, No. 1, of the \emph{Journal}) I showed how a general determinant could be completely represented by means of systems of cycles and that accordingly the terms in the total development would split up into families, as many in number as there are indefinite partitions of the index of the order of the determinant---the particular mode of aggregation depending upon the term chosen to represent the product of the elements in the principal diagonal, so that for the order \(n\) there would be \(1.2.3\ldots n\) distinct modes of distribution into families. This gives rise to a theory of transformation of cycles, corresponding to a transposition of the rows or columns of the matrix. Thus, for example, suppose the \emph{umbrae} to be \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots n\): \(r\), \(s\) signifying the element in the \(r\)th row and \(s\)th column. Then if we interchange the \(m\)th and \(n\)th columns, this will have the effect of changing \(pm\) into \(pn\) and \(pn\) into \(pm\).

Suppose now that a term of the developed determinant is expressed by a system of cycles such that \(m\) and \(n\) lie in two distinct cycles, say \(Xm\) and \(nY\), where \(X\), \(Y\) are each of them single elements, or aggregates of single elements; then the effect of the interchange will be to bring these cycles into the single cycle \(XnYm\). If \(Xm\), \(nY\) were both odd ordered or both even ordered cycles, their sum will be even ordered, and the number of \emph{even} cycles will be increased or diminished by unity; so if one was of odd and the other of even order, their sum will be of odd order, and the number of even cycles will be diminished by unity. In either case, therefore, the sign, which depends on the \emph{parity} of the number of even cycles, is reversed.

Again, suppose \(m\) and \(n\) to lie in the same cycle \(mXnY\). Then the effect of the interchange will be to break this up into two cycles \(mX\), \(nY\), and for the same reason as above the sign will be reversed. Thus the sign of every term in the development will, we see, be reversed, as we know \emph{à priori} ought to be the case.

\ShortRule
\NFolio{S3}{277}I shall conclude with applying the formula \(\omega_x=\frac{Fx}{2^x}\) to determining the \emph{asymptotic} mean value of the coefficients in a skew determinant of the order \(2x\), that is, the function of \(x\) to which the mean value of the coefficients converges when \(x\) is taken indefinitely great. We know that all the coefficients, both in this case and in that of a symmetrical determinant, are different powers of 2; to find the mean of the indices of these powers would be seemingly an investigation of considerable difficulty, but there will be little or none in finding the ultimate expression for the mean of the coefficients themselves, or, which is the same thing, the first term in the function which expresses this mean in terms of descending powers of \(x\). We shall find that, for symmetrical determinants, this is a certain multiple of the square root and, for skew determinants, of the fourth root of \(x\), as I proceed to show.

From the equation
\[2^x\omega_x=1+x+5x\frac{x-1}{2}+\ldots+\{1.5\ldots(4x-3)\},\]
we have, when \(x=\infty\),
\[\begin{aligned} 2^x\omega_x&=1.5.9\ldots(4x-3)\left\{1+\frac{x}{4x-3}+\frac{1}{2}\frac{x(x-1)}{(4x-3)(4x-7)}+\ldots\right\} \\ &=e^{\frac{1}{4}}.1.5.9\ldots(4x-3). \end{aligned}\]
The number of terms in the Pfaffian (the square root of the determinant taken with suitable algebraical sign) being \(1.3.5\ldots(2x-1)\) and---as follows from what was shown in the first note---cancelling being out of the question, the sum of the coefficients all taken positively in the determinant itself will be \(\{1.3.5\ldots(2x-1)\}^2\). Hence the mean value required is \(\{1.3.5\ldots(2x-1)\}^2\) divided by \(1.3.5\ldots(2x-1)\omega_x\), to express which quotient in exact terms we may make use of the formula
\[\frac{a(a+\delta)(a+2\delta)\ldots(a+x\delta)}{b(b+\delta)(b+2\delta)\ldots(b+x\delta)}=\frac{\Gamma\frac{b}{\delta}}{\Gamma\frac{a}{\delta}}x^{\frac{a-b}{\delta}}.\]
For the mean value is
\[\frac{1}{e^{\frac{1}{4}}}.\frac{1.3.5\ldots(2x-1)}{2.4.6\ldots(2x)}.\frac{4.8.12\ldots(4x)}{1.5.9\ldots(4x-3)}=\frac{1}{e^{\frac{1}{4}}}.\frac{1}{\Gamma\frac{1}{2}}x^{-\frac{1}{2}}.\Gamma\frac{1}{4}x^{\frac{3}{4}}=\frac{\Gamma\frac{1}{4}}{e^{\frac{1}{4}}\surd\pi}x^{\frac{1}{4}}.\]
If we write this under the form \(Qx^{\frac{1}{4}}\), we have
\[Q=\frac{\Gamma\frac{1}{4}}{e^{\frac{1}{4}}\Gamma\frac{1}{2}},\]
\NFolio{S3}{278}\[\begin{aligned} \log Q&=\log\Gamma\frac{5}{4}+\log 2-\log\Gamma\frac{3}{2}-\frac{1}{4}\log e \\ &=9\cdot 9573211+\cdot 3010300-9\cdot 9475449-\cdot 1085736 \\ &=\cdot 2022326, \end{aligned}\]
or
\[Q=1\cdot 59306.\]

This result as may easily be seen remains unaffected when, instead of a pure skew determinant, one is taken in which the diagonal terms retain general values. The effect of this change will be to increase the numerator and denominator of the fraction which expresses the mean value, in the proportion of \(\frac{e^2+1}{2e}\) to 1.

Finally, as regards the ultimate mean value of the coefficients of symmetrical determinants. This, for one of the order \(x\), by virtue of Professor Cayley's formula previously given, will be the reciprocal of the coefficient of \(t^x\) in \(\frac{e^{\frac{t}{2}+\frac{t^2}{4}}}{\surd(1-t)}\). It may readily be shown in general that, \(\phi t\) being any series of integer powers of \(t\), the coefficient of \(t^x\) (when \(x\) becomes infinite) in \(\frac{e^{\phi t}}{\surd(1-t)}\) is in a ratio of equality to the coefficient of \(t^x\) in \(\frac{e^{(\phi 1)t}}{\surd(1-t)}\), so that in the present case this coefficient is the same as the coefficient of \(t^x\) in \(\frac{e^{\frac{3}{4}t}}{\surd(1-t)}\), that is, in
\[\begin{aligned} &\left\{1+\frac{1}{2}t+\frac{1.3}{2.4}t^2+\ldots+\frac{1.3.5\ldots(2x-1)}{2.4.6\ldots 2x}t^x+\ldots\right\} \\ &\times\left\{1+\frac{3}{4}t+\left(\frac{3}{4}\right)^2\frac{t^2}{2}+\ldots+\left(\frac{3}{4}\right)^x\frac{t^x}{1.2\ldots x}+\ldots\right\}, \end{aligned}\]
which is obviously, when \(x\) is infinite, equal to \(\frac{1.3.5\ldots(2x-1)}{2.4.6\ldots 2x}e^{\frac{3}{4}}\). Hence the ultimate mean value of the coefficients is \(\frac{1}{e^{\frac{3}{4}}}\frac{2.4.6\ldots 2x}{1.3.5\ldots(2x-1)}\), or \(\frac{\pi^{\frac{1}{2}}}{e^{\frac{3}{4}}}\surd x\).

For a symmetrical determinant in which all the diagonal terms are wanting, the numerator of the fraction giving the mean value becomes \(e^{-1}(1.2.3\ldots x)\) and the denominator is \((1.2.3\ldots x)\) into the coefficient of \(t^x\) in \(\frac{e^{-\frac{t}{2}+\frac{t^2}{4}}}{\surd(1-t)}\), which is the same as in \(\frac{e^{-\frac{1}{4}t}}{\surd(1-t)}\). The result then is \(\frac{\pi^{\frac{1}{2}}e^{\frac{1}{4}}}{e}\surd x\), or \(\frac{\pi^{\frac{1}{2}}}{e^{\frac{3}{4}}}\surd x\) as before. It may perhaps be just worth while to notice that the \emph{skew numbers} (the \(\omega\)'s of the text) may be put under the form of a determinant, the nature of which is sufficiently indicated by the annexed diagram.
\NFolio{S3}{279}\[\begin{array}{|c|c|c|c|c|c|c|} \hline 1 & 1 & 0 & 0 & 0 & 0 & 0 \\ \hline 1 & 3 & 2 & 0 & 0 & 0 & 0 \\ \hline 0 & 1 & 5 & 3 & 0 & 0 & 0 \\ \hline 0 & 0 & 1 & 7 & 4 & 0 & 0 \\ \hline 0 & 0 & 0 & 1 & 9 & 5 & 0 \\ \hline 0 & 0 & 0 & 0 & 1 & 11 & 6 \\ \hline 0 & 0 & 0 & 0 & 0 & 1 & 13 \\ \hline \end{array}\]

The successive principal minors in this matrix represent the successive skew numbers of all orders from 1 to 6\Sic{258} inclusive.

\Head{\emph{Postscript.}}
Since \(\omega_{x+1}=(2x+1)\omega_x-x\omega_{x-1}\), we have
\[\begin{aligned} \omega_{x+2}&=(4x^2+7x+2)\omega_x-(2x^2+3x)\omega_{x-1}, \\ \omega_{x+3}&=(8x^3+32x^2+34x+8)\omega_x-(4x^3+15x^2+13x)\omega_{x-1}, \\ \omega_{x+4}&=(16x^4+116x^3+273x^2+231x+50)\omega_x-(8x^4+56x^3+122x^2+82x)\omega_{x-1}. \end{aligned}\]
Suppose now that, for a given value of \(i\), \(q_{4i-2}=\frac{\omega_{4i-2}}{2^i}=2\lambda+1\), \(q_{4i-1}=\frac{\omega_{4i-1}}{2^i}=4\mu\), \(q_{4i}=\frac{\omega_{4i}}{2^i}=2\nu+1\) and \(q_{4i+1}=\frac{\omega_{4i+1}}{2^i}=2\rho+1\). Call \(\omega_{x+4}=E_x\omega_x-F_x\omega_{x-1}\). Then when \(x\equiv\pm 2\), \(F_x\equiv 4\text{ [mod }8]\), and therefore, assuming that \(q_{4i-3}=\frac{\omega_{4i-3}}{2^{i-1}}\) is odd, \(\frac{F_{4i-2}\omega_{4i-3}}{2^{i+1}}\) is odd. Also, \(E_{4i-2}\equiv 462+50\equiv 0\text{ [mod }4]\), and consequently \(\frac{E_{4i-2}\omega_{4i-2}}{2^{i+1}}\) is even; hence \(q_{4i+2}=\frac{\omega_{4i+2}}{2^{i+1}}\) is integer and odd. Again when \(x=4i-1\), \(E_x\equiv 1-3+50\equiv 0\text{ [mod }4]\), and \(F_x\equiv 122-82\equiv 0\text{ [mod }8]\); hence \(q_{4i+3}=\frac{\omega_{4i+3}}{2^{i+1}}\) is an integer divisible by 4. Again, when \(x=4i\), \(E_{4i}\equiv 2\) and \(F_{4i}\equiv 0\text{ [mod }4]\); hence \(q_{4i+4}=\frac{\omega_{4i+4}}{2^{i+1}}\) is integer and odd; and when \(x=4i+1\), \(E_{4i+1}\equiv 2\) and \(F_{4i+1}\equiv 0\text{ [mod }4]\); hence \(q_{4i+5}=\frac{\omega_{4i+5}}{2^{i+1}}\) is integer and odd.

\NFolio{S3}{280}Thus it has been shown that if it be true up to \(\lambda=i\) that \(\frac{\omega_{4\lambda-2}}{2^{\lambda}}\), \(\frac{\omega_{4\lambda-1}}{2^{\lambda+2}}\), \(\frac{\omega_{4\lambda}}{2^{\lambda}}\), \(\frac{\omega_{4\lambda+1}}{2^{\lambda}}\) are all integer, and the first, third and fourth odd integers, the same proposition can be affirmed for all superior values of \(i\), and being true for \(\omega_0\), \(\omega_1\), \(\omega_2\), \(\omega_3\), the quotients corresponding to which are 1, 1, 1, 1, the theorem is true universally. It is inconceivable that it could have occurred to any human being to lay down so singular a train of induction as the one above employed, unless previously prompted to do so by an \emph{à priori} perception of the law to be established, acquired through a preliminary study and direct inspection of the earlier terms in the series of numbers to which it applies. Here then we have a salient example (if any were needed) of the importance of the part played by the \emph{faculty of observation} in the discovery and establishment of pure mathematical laws.

\UnitStart{37}{PAPER 37}{37. On the Complete System of the “Grundformen” of the Binary Quantic of the Ninth Order}
\NFolio{S3}{281}\PaperTitle{On the Complete System of the “Grundformen” of the Binary Quantic of the Ninth Order}
\SourceLine{\emph{American Journal of Mathematics}, \textsc{ii}. (1879), pp. 98, 99.}
\Head{\textsc{Enumeration of the Irreducible Invariants and Covariants of the Binary Quantic of the Ninth Order.}}
\begingroup\predisplaypenalty=10000\noindent \Wide{\fontsize{8}{10}\selectfont}{1.7pt}{\[\begin{array}{r|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|} \text{\textsc{Degree in the Coefficients.}} & & & & & & & & & & & \text{\textsc{Order in the Variables.}} & & & & & & & & & & \\ & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 21 & 22 \\ \hline 1 & & & & & & & & & & 1 & & & & & & & & & & & \\ \hline 2 & & & 1 & & & & 1 & & & & 1 & & & & 1 & & & & & & \\ \hline 3 & & & & 1 & & 1 & & 1 & & 2 & & 1 & & 1 & & 1 & & 1 & & 1 & \\ \hline 4 & 2 & & & & 2 & & 2 & & 3 & & 2 & & 2 & & 2 & & 1 & & 1 & & 1 \\ \hline 5 & & 1 & & 3 & & 4 & & 4 & & 3 & & 4 & & 2 & & 2 & & & & & \\ \hline 6 & & & 4 & & 4 & & 6 & & 6 & & 3 & & 3 & & & & & & & & \\ \hline 7 & & 4 & & 7 & & 8 & & 7 & & 5 & & & & & & & & & & & \\ \hline 8 & 5 & & 8 & & 10 & & 10 & & 2 & & & & & & & & & & & & \\ \hline 9 & & 9 & & 14 & & 10 & & 2 & & & & & & & & & & & & & \\ \hline 10 & 5 & & 15 & & 14 & & & & & & & & & & & & & & & & \\ \hline 11 & & 17 & & 16 & & & & & & & & & & & & & & & & & \\ \hline 12 & 14 & & 23 & & & & & & & & & & & & & & & & & & \\ \hline 13 & & 25 & & & & & & & & & & & & & & & & & & & \\ \hline 14 & 17 & & 9 & & & & & & & & & & & & & & & & & & \\ \hline 15 & & 26 & & & & & & & & & & & & & & & & & & & \\ \hline 16 & 21 & & & & & & & & & & & & & & & & & & & & \\ \hline 17 & & 5 & & & & & & & & & & & & & & & & & & & \\ \hline 18 & 25 & & & & & & & & & & & & & & & & & & & & \\ \hline \end{array}\]}\par\endgroup

\NFolio{S3}{282}The foregoing table has been calculated, out of the funds voted by the British Association, under my superintendence, by Mr Franklin, Fellow of Johns Hopkins University. A statement of the method employed will be given in a future number of the \emph{Journal}.

The total number of irreducible forms will be seen from the table to be 415. The highest degree in the coefficients is 18, and the highest order in the variables 22. The \emph{representative} generating function in this case (as in all others which have been hitherto treated, with the sole exception of the seventhic) has a \emph{finite} numerator.

The total number of groundforms for the orders 0, 2, 4, 6 respectively (counting, as one ought to do, the absolute constant as one of them) is 1, 3, 6, 27, which becomes a regular series on increasing 6, which corresponds to a square index 4, in the proportion of \(2:3\). In like manner, for the orders 1, 3, 5, 7, 9, the series is 2, 5, 24, 125, 416, which, on increasing the last term corresponding to the square index 9 in the ratio \(2:3\), forms an almost regular progression 2, 5, 24, 125, 624, highly suggestive of the geometrical series 1, 5, 25, 125, 625. It seems then to be a not altogether improbable conjecture, that the number of groundforms for 10, which I hope very soon to get completely worked out, will be in the neighbourhood of a ratio of equality to 243\Fn{The number of groundforms for the Octavic (I quote from memory) is 70, not more inferior to 81 than might have been anticipated, when the composite form of the number 8 is taken into account. It seems likely that for 10, 243 is at all events a superior limit.}, and for 11, which there is not much prospect of calculating for some time to come, a number not very far out from a ratio of equality to 3125. In the next, or next but one, number of the \emph{Journal} I hope to set out a synoptical table of the groundforms for all orders up to 10 inclusive, with their reduced and representative generating functions, as also for combinations of the orders: 2, 3; 2, 4; 3, 3; 3, 4; 4, 4; all the materials for which, with the exception of what pertains to the covariants \emph{proper} of the tenthic, are already in existence.

\UnitStart{38}{PAPER 38}{38. Tables of the Generating Functions and Groundforms for the Binary Quantics of the First Ten Orders}
\NFolio{S3}{283}\PaperTitle{Tables of the Generating Functions and Groundforms for the Binary Quantics of the First Ten Orders}
\SourceLine{\emph{American Journal of Mathematics}, \textsc{ii}. (1879), pp. 223--251.}
\textsc{In} what follows, “G. F.” stands for the words \emph{Generating Function}. In the Generating Functions, the exponents of the letter \(a\) refer to degree in the coefficients, and the exponents of the letter \(x\) to order in the variables. The Generating Functions for differentiants take account only of degree in the coefficients, without regard to the order in the variables of the covariant of which the differentiant is the “\emph{source}.” In the \emph{tabulated} numerators of the Generating Functions, the \emph{minus} sign is placed \emph{over} instead of \emph{to the left of} the number which it affects.

\Head{\textsc{Quadric.}}
\noindent \emph{G. F. for differentiants,}
\[\frac{1}{(1-a)(1-a^2)}.\]
\emph{G. F. for covariants,}
\[\frac{1}{(1-a^2)(1-ax^2)}.\]
\emph{Groundforms}: 1 of deg. 1, ord. 2; 1 of deg. 2, ord. 0.

\Head{\textsc{Cubic.}}
\noindent \emph{G. F. for differentiants,}
\[\frac{1+a^3}{(1-a)(1-a^2)(1-a^4)}.\]
\emph{G. F. for covariants, reduced form,}
\[\frac{1-ax+a^2x^2}{(1-a^4)(1-ax)(1-ax^3)}.\]
\emph{G. F. for covariants, representative form,}
\[\frac{1+a^3x^3}{(1-a^4)(1-a^2x^2)(1-ax^3)}.\]
\emph{Groundforms}: 1 of deg. 1, ord. 3; 1 of deg. 2, ord. 2; 1 of deg. 3, ord. 3; 1 of deg. 4, ord. 0.

\Head{\textsc{Quartic.}}
\noindent \emph{G. F. for differentiants,}
\[\frac{1+a^3}{(1-a)(1-a^2)^2(1-a^3)}.\]
\emph{G. F. for covariants, reduced form,}
\[\frac{1-ax^2+a^2x^4}{(1-a^2)(1-a^3)(1-ax^2)(1-ax^4)}.\]
\emph{G. F. for covariants, representative form,}
\[\frac{1+a^3x^6}{(1-a^2)(1-a^3)(1-a^2x^4)(1-ax^4)}.\]
\emph{Groundforms}: 1 of deg. 1, ord. 4; 1 of deg. 2, ord. 0; 1 of deg. 2, ord. 4; 1 of deg. 3, ord. 0; 1 of deg. 3, ord. 6.

\NFolio{S3}{284}\Head{\textsc{Quintic.}}
\noindent \emph{G. F. for differentiants,}
\[\frac{1+a^2+3a^3+3a^4+5a^5+4a^6+6a^7+6a^8+4a^9+5a^{10}+3a^{11}+3a^{12}+a^{13}+a^{15}}{(1-a)(1-a^2)(1-a^4)(1-a^6)(1-a^8)}.\]
\emph{G. F. for covariants, reduced form,}

Denominator:
\[(1-a^4)(1-a^6)(1-a^8)(1-ax)(1-ax^3)(1-ax^5).\]

Numerator:
\[\begin{aligned} &1+a(-x-x^3)+a^2(x^2+x^4+x^6)-a^3x^7+a^4x^4+a^5(x+x^3-x^5) \\ &+a^6(-1-x^4)+a^7(2x+x^3+x^5)+a^8(-x^2-x^4-2x^6) \\ &+a^9(x^3+x^7)+a^{10}(x^2-x^4-x^6)-a^{11}x^3+a^{12}+a^{13}(-x-x^3-x^5) \\ &+a^{14}(x^4+x^6)-a^{15}x^7. \end{aligned}\]
\emph{G. F. for covariants, representative form,}

Denominator:
\[(1-a^4)(1-a^8)(1-a^{12})(1-a^2x^2)(1-a^2x^6)(1-ax^5).\]

Numerator:
\[\begin{aligned} &1+a^3(x^3+x^5+x^9)+a^4(x^4+x^6)+a^5(x+x^3+x^7-x^{11}) \\ &+a^6(x^2+x^4)+a^7(x+x^5-x^9)+a^8(x^2+x^4)+a^9(x^3+x^5-x^7) \\ &+a^{10}(x^2+x^4-x^{10})+a^{11}(x+x^3-x^9)+a^{12}(x^2-x^8-x^{10}) \\ &+a^{13}(x-x^7-x^9)+a^{14}(x^4-x^6-x^8)+a^{15}(-x^7-x^9) \\ &+a^{16}(x^2-x^6-x^{10})+a^{17}(-x^7-x^9)+a^{18}(1-x^4-x^8-x^{10}) \\ &+a^{19}(-x^5-x^7)+a^{20}(-x^2-x^6-x^8)-a^{23}x^{11}. \end{aligned}\]

\Head{\emph{Table of Groundforms.}}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{r|c|c|c|c|c|c|c|c|c|} \text{\textsc{Degree in the Coefficients.}} & & & & & \text{\textsc{Order in the Variables.}} & & & & \\ & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 9 \\ \hline 1 & & & & & & 1 & & & \\ \hline 2 & & & 1 & & & & 1 & & \\ \hline 3 & & & & 1 & & 1 & & & 1 \\ \hline 4 & 1 & & & & 1 & & 1 & & \\ \hline 5 & & 1 & & 1 & & & & 1 & \\ \hline 6 & & & 1 & & 1 & & & & \\ \hline 7 & & 1 & & & & 1 & & & \\ \hline 8 & 1 & & 1 & & & & & & \\ \hline 9 & & & & 1 & & & & & \\ \hline 11 & & 1 & & & & & & & \\ \hline 12 & 1 & & & & & & & & \\ \hline 13 & & 1 & & & & & & & \\ \hline 18 & 1 & & & & & & & & \\ \hline \end{array}\]\par\endgroup

\NFolio{S3}{285}\Head{\textsc{Sextic.}}
\noindent \emph{G. F. for differentiants,}
\[\frac{1+a^2+3a^3+4a^4+4a^5+4a^6+3a^7+a^8+a^{10}}{(1-a)(1-a^2)^2(1-a^3)(1-a^4)(1-a^5)}.\]
\emph{G. F. for covariants, reduced\Fn{This is not strictly the minimum form, its numerator and denominator being divisible by \(1-a\); it is, however, the lowest form to which the fraction can be reduced when the factors of the denominator are all of the forms \(1-a^r\), \(1-a^rx^s\). The same remark applies to the “reduced form” in the case of the decimic.} form,}

Denominator:
\[(1-a^2)^2(1-a^3)(1-a^4)(1-a^5)(1-ax^2)(1-ax^4)(1-ax^6).\]

Numerator:
\[\begin{aligned} &1+a(-x^2-x^4)+a^2(-1+x^4+x^6+x^8)+a^3(-1+2x^2+x^4-x^{10}) \\ &+a^4(x^2-x^6-x^8)+a^5(-x^6-x^8+x^{10})+a^6(1-x^2-x^8+x^{10}) \\ &+a^7(1-x^2-x^4)+a^8(-x^2-x^4+x^8)+a^9(-1+x^6+2x^8-x^{10}) \\ &+a^{10}(x^2+x^4+x^6-x^{10})+a^{11}(-x^6-x^8)+a^{12}x^{10}. \end{aligned}\]
\emph{G. F. for covariants, representative form,}

Denominator:
\[(1-a^2)(1-a^4)(1-a^6)(1-a^{10})(1-a^2x^4)(1-a^2x^8)(1-ax^6).\]

Numerator:
\[\begin{aligned} &1+a^3(x^2+x^6+x^8+x^{12})+a^4(x^4+x^6+x^{10})+a^5(x^2+x^4+x^8-x^{16}) \\ &+a^6(x^4+2x^6)+a^7(x^2+x^4+x^8-x^{12})+a^8(x^2+x^4+x^6-x^{14}) \\ &+a^9(x^4+x^6-x^{10}-x^{12})+a^{10}(x^2+x^4-x^{12}-x^{14})+a^{11}(x^4 \\ &+x^6-x^{10}-x^{12})+a^{12}(x^2-x^{10}-x^{12}-x^{14})+a^{13}(x^4-x^8-x^{12}-x^{14}) \\ &+a^{14}(-2x^{10}-x^{12})+a^{15}(1-x^8-x^{12}-x^{14})+a^{16}(-x^6-x^{10}-x^{12}) \\ &+a^{17}(-x^4-x^8-x^{10}-x^{14})-a^{20}x^{16}. \end{aligned}\]

\Head{\emph{Table of Groundforms.}}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{r|c|c|c|c|c|c|c|} \text{\textsc{Degree in the Coefficients.}} & & & & \text{\textsc{Order in the Variables.}} & & & \\ & 0 & 2 & 4 & 6 & 8 & 10 & 12 \\ \hline 1 & & & & 1 & & & \\ \hline 2 & 1 & & 1 & & 1 & & \\ \hline 3 & & 1 & & 1 & 1 & & 1 \\ \hline 4 & 1 & & 1 & 1 & & 1 & \\ \hline 5 & & 1 & 1 & & 1 & & \\ \hline 6 & 1 & & & 2 & & & \\ \hline 7 & & 1 & 1 & & & & \\ \hline 8 & & 1 & & & & & \\ \hline 9 & & & 1 & & & & \\ \hline 10 & 1 & 1 & & & & & \\ \hline 12 & & 1 & & & & & \\ \hline 15 & 1 & & & & & & \\ \hline \end{array}\]\par\endgroup

\NFolio{S3}{286}\Head{\textsc{Septimic.}}
\noindent \emph{G. F. for differentiants,}

Denominator:
\[(1-a)(1-a^2)(1-a^4)(1-a^6)(1-a^8)(1-a^{10})(1-a^{12}).\]

Numerator:
\[\begin{aligned} &1+2a^2+6a^3+10a^4+19a^5+28a^6+44a^7+61a^8+79a^9 \\ &+102a^{10}+129a^{11}+156a^{12}+173a^{13}+196a^{14}+215a^{15} \\ &+230a^{16}+231a^{17}+231a^{18}+230a^{19}+215a^{20}+196a^{21} \\ &+173a^{22}+156a^{23}+129a^{24}+102a^{25}+79a^{26}+61a^{27}+44a^{28} \\ &+28a^{29}+19a^{30}+10a^{31}+6a^{32}+2a^{33}+a^{35}. \end{aligned}\]
\emph{G. F. for covariants, reduced form,}

Denominator:
\[\begin{aligned} &(1-a^4)(1-a^6)(1-a^8)(1-a^{10})(1-a^{12})(1-ax)(1-ax^3) \\ &(1-ax^5)(1-ax^7). \end{aligned}\]

\begingroup\predisplaypenalty=10000 Numerator:
\[
\]\par\endgroup

Owing to the non-existence of an irreducible invariant whose degree is 10, or any multiple of 10, no representative generating function with a \emph{finite} numerator can be obtained for the septimic; the factor \(1-a^{10}\) in the denominator has to be got rid of by dividing numerator and denominator by it, or, in other words, by striking it out of the denominator and multiplying the numerator by the infinite series \(1+a^{10}+a^{20}+\ldots\). We thus obtain: \emph{G. F. for covariants, representative form, (with infinite numerator),}

Denominator:
\[(1-a^4)(1-a^8)(1-a^{12})^2(1-a^2x^2)(1-a^2x^6)(1-a^2x^{10})(1-ax^7).\]

\NFolio{S3}{288}Numerator: (Given to the terms containing the 45th power of \(a\), inclusive; after which, each column can be continued by repeating \emph{the last five coefficients} occurring in it, \emph{ad inf.})
\Wide{\normalsize}{2.4pt}{\[
\]}\par\endgroup

\Center{etc. etc. etc.}
\NFolio{S3}{290}\Center{\emph{Table of Groundforms.}}
\Center{\textsc{Order in the Variables.}}
\Center{\textsc{Degree in the Coefficients.}}
\begingroup\predisplaypenalty=10000\noindent \[%
\]\par\endgroup

\Head{\textsc{Octavic.}}
\noindent \emph{G. F. for differentiants,}

Denominator:
\[(1-a)(1-a^2)^2(1-a^3)^2(1-a^4)(1-a^5)(1-a^7).\]

Numerator:
\[\begin{aligned} &1+2a^2+6a^3+12a^4+19a^5+25a^6+31a^7+36a^8+38a^9+36a^{10} \\ &+31a^{11}+25a^{12}+19a^{13}+12a^{14}+6a^{15}+2a^{16}+a^{18}. \end{aligned}\] \NFolio{S3}{291}\emph{G. F. for covariants, reduced form,}

Denominator:
\[\begin{aligned} &(1-a^2)(1-a^3)(1-a^4)(1-a^5)(1-a^6)(1-a^7) \\ &(1-ax^2)(1-ax^4)(1-ax^6)(1-ax^8). \end{aligned}\]

\begingroup\predisplaypenalty=10000 Numerator:
\[
\] \NFolio{S3}{292}\emph{G. F. for covariants, representative form,}\par\endgroup

Denominator:
\[\begin{aligned} &(1-a^2)(1-a^3)(1-a^4)(1-a^5)(1-a^6)(1-a^7)(1-a^2x^4) \\ &(1-a^2x^8)(1-a^2x^{12})(1-ax^8). \end{aligned}\]

\begingroup\predisplaypenalty=10000 Numerator:
\[%
\]\par\endgroup

\NFolio{S3}{293}\Center{\emph{Table of Groundforms.}}
\Center{\textsc{Order in the Variables.}}
\Center{\textsc{Degree in the Coefficients.}}
\begingroup\predisplaypenalty=10000\noindent \[%
\]\par\endgroup

\Head{\textsc{Nonic.}}
\noindent \emph{G. F. for differentiants,}

Denominator:
\[\begin{aligned} &(1-a)(1-a^2)(1-a^4)(1-a^6)(1-a^8)(1-a^{10})(1-a^{12}) \\ &(1-a^{14})(1-a^{16}). \end{aligned}\]

Numerator:
\[\begin{aligned} &1+3a^2+10a^3+23a^4+49a^5+93a^6+172a^7+289a^8+457a^9 \\ &+701a^{10}+1036a^{11}+1477a^{12}+2023a^{13}+2720a^{14}+3568a^{15} \\ &+4573a^{16}+5702a^{17}+7013a^{18}+8466a^{19}+10043a^{20}+11672a^{21} \\ &+13400a^{22}+15155a^{23}+16880a^{24}+18487a^{25}+20013a^{26} \\ &+21392a^{27}+22539a^{28}+23398a^{29}+24013a^{30}+24355a^{31} \\ &+24355a^{32}+24013a^{33}+23398a^{34}+22539a^{35}+21392a^{36} \\ &+20013a^{37}+18487a^{38}+16880a^{39}+15155a^{40}+13400a^{41} \\ &+11672a^{42}+10043a^{43}+8466a^{44}+7013a^{45}+5702a^{46}+4573a^{47} \\ &+3568a^{48}+2720a^{49}+2023a^{50}+1477a^{51}+1036a^{52}+701a^{53} \\ &+457a^{54}+289a^{55}+172a^{56}+93a^{57}+49a^{58}+23a^{59}+10a^{60} \\ &+3a^{61}+a^{63}. \end{aligned}\]
\emph{G. F. for covariants, reduced form,}

Denominator:
\[\begin{aligned} &(1-a^4)(1-a^6)(1-a^8)(1-a^{10})(1-a^{12})(1-a^{14})(1-a^{16}) \\ &(1-ax)(1-ax^3)(1-ax^5)(1-ax^7)(1-ax^9). \end{aligned}\]

\begingroup\predisplaypenalty=10000 Numerator:
\NFolio{S3}{294}\Wide{\small}{2pt}{\[
\]} \NFolio{S3}{296}\emph{G. F. for covariants, representative form,}\par\endgroup

Denominator:
\[\begin{aligned} &(1-a^4)(1-a^8)(1-a^{10})(1-a^{12})^2(1-a^{14})(1-a^{16})\Sic{260}(1-a^2x^6) \\ &(1-a^2x^{10})(1-a^2x^{14})(1-ax^9). \end{aligned}\]

\begingroup\predisplaypenalty=10000 Numerator:
\Wide{\normalsize}{2.4pt}{\[%
\]}\par\endgroup

\NFolio{S3}{302}\Center{\emph{Table of Groundforms.}}
\Center{\textsc{Order in the Variables.}}
\Center{\textsc{Degree in the Coefficients.}}
\begingroup\predisplaypenalty=10000\noindent \[%
\]\par\endgroup

\Head{\textsc{Decimic.}}
\noindent \emph{G. F. for differentiants,}

Denominator:
\[\begin{aligned} &(1-a)(1-a^2)^2(1-a^3)(1-a^4)(1-a^5)(1-a^6)(1-a^7) \\ &(1-a^8)(1-a^9). \end{aligned}\]

Numerator:
\[\begin{aligned} &1+3a^2+11a^3+27a^4+58a^5+112a^6+193a^7+318a^8+485a^9 \\ &+699a^{10}+951a^{11}+1245a^{12}+1541a^{13}+1842a^{14}+2108a^{15} \\ &+2321a^{16}+2451a^{17}+2506a^{18}+2451a^{19}+2321a^{20}+2108a^{21} \\ &+1842a^{22}+1541a^{23}+1245a^{24}+951a^{25}+699a^{26}+485a^{27} \\ &+318a^{28}+193a^{29}+112a^{30}+58a^{31}+27a^{32}+11a^{33}+3a^{34} \\ &+a^{36}. \end{aligned}\] \NFolio{S3}{303}\emph{G. F. for covariants, reduced\Fn{Numerator and denominator divisible by \(1-a\); see foot-note to reduced form for sextic.} form,}

Denominator:
\[\begin{aligned} &(1-a^2)^2(1-a^3)(1-a^4)(1-a^5)(1-a^6)(1-a^7)(1-a^8) \\ &(1-a^9)(1-ax^2)(1-ax^4)(1-ax^6)(1-ax^8)(1-ax^{10}). \end{aligned}\]

\begingroup\predisplaypenalty=10000 Numerator:
\[
\]
\emph{G. F. for covariants, representative form,} Denominator:
\[\begin{aligned} &(1-a^2)(1-a^4)(1-a^6)^2(1-a^8)(1-a^9)(1-a^{10})(1-a^{14}) \\ &(1-a^2x^4)(1-a^2x^8)(1-a^2x^{12})(1-a^2x^{16})(1-ax^{10}). \end{aligned}\]\par\endgroup

\begingroup\predisplaypenalty=10000 \NFolio{S3}{305}Numerator:
\Wide{\footnotesize}{1.7pt}{\[%
\]}\par\endgroup

\NFolio{S3}{307}\Center{\emph{Table of Groundforms.}}
\Center{\textsc{Order in the Variables.}}
\Center{\textsc{Degree in the Coefficients.}}
\begingroup\predisplaypenalty=10000\noindent \[%
\]\par\endgroup

The total number of irreducible invariants and covariants for the first 10 orders (counting in the absolute constant and the quantic itself), it appears from what precedes, is as follows:
\[%
\]

For the benefit of those new to the subject, it may be well to recall the immediate algebraical meaning of either form of the generating function to a binary quantic \((x, y)^n\).

Suppose \(n\) an odd number, say 5, then if
\[\frac{1-x^{-2}}{(1-ax^{-5})(1-ax^{-3})(1-ax^{-1})(1-ax)(1-ax^3)(1-ax^5)}\] \NFolio{S3}{308}is expanded in a \emph{bivergent} series, (that is, one going, as regards the powers of \(x\), in two directions towards infinity), either generating function of the tables for the quintic is the sum of the terms which contain no negative powers of \(x\). So if \(n\) be an even number, say 6,
\[\frac{1-x^{-2}}{(1-ax^{-6})(1-ax^{-4})(1-ax^{-2})(1-a)(1-ax^2)(1-ax^4)(1-ax^6)}\]
being similarly expanded, either generating function of the tables for the sextic is, as before, the sum of the terms which contain only positive or zero powers of \(x\). And so in general, for \((x, y)^n\), the numerator of the so-called \emph{crude} generating function, being always \(1-x^{-2}\) and its denominator a product of factors of the form \(1-ax^{n-2i}\) (where \(i\) takes all values from nought up to \(n\) inclusive). Either generating function of the tables for the \(\mathrm{n}^{\text{ic}}\) is the algebraic equivalent of the \emph{positive} branch of the corresponding bivergent series, (that in which only positive powers of \(x\) appear), \emph{plus} the \emph{neutral} branch or term, namely, that which contains neither positive nor negative powers of \(x\), or, which is the same thing, is a function only of \(a\).

I subjoin a few reflexions which appear to me to be desirable on the foregoing tables.

It is scarcely necessary to state, that, in the development of the generating function, whether reduced or representative, the coefficient of \(a^mx^{\mu}\) is the total number of linearly independent covariants of the degree \(m\) in the coefficients and the order \(\mu\) in the variables.

Mr Franklin will probably, in a future number of the \emph{Journal}, draw up a statement of the mode in which the tables have been calculated and the precautions taken to insure accuracy\Fn{In especial I wish to single out an ingenious device of Mr Franklin to check the operation of tamisage by introducing a common superfluous factor into the numerator and denominator of the representative generating function so selected as that the augmented denominator shall not cease to be representative; the effect of this will be to cause the groundforms obtained by tamisage of the augmented numerator to be the same as before, except that the groundform represented by the additional factor will not be found among them.}; as regards the reduced form, three methods have been employed in calculating it, namely, Mr Sylvester's first method, Professor Cayley's method, fully explained in a preceding number of the \emph{Journal} by its eminent author, and Mr Sylvester's second method, much briefer than his other, but, in general, not so brief as Professor Cayley's, which last, however, involves a delicate point in the expansion of series, the assumed principle of which, although its validity on moral grounds of evidence is unquestionable, cannot be regarded as \emph{a priori} self-evident\Fn{In Prof. Cayley's method the crude generating function is regarded as a function of \(a\); in my two methods as a function of \(x\).}.

The theory of the generating function, alike for single and simultaneous forms, depends on the law for determining the number of linearly independent \NFolio{S3}{309}in- and co-variants of given order and degree or degrees belonging to a given quantic or system of quantics, a proof of which will be found at the end of a memoir by Mr Sylvester in \emph{Borchardt's Journal}, and also in the \emph{London and Edinburgh Philosophical Magazine}, that leaves nothing to be desired as regards rigour of demonstration. The law itself for the case of a single quantic was first stated by Professor Cayley whilst the theory was still in its infancy.

But besides this fundamental theorem, in order to deduce the tables of groundforms, a \emph{fundamental postulate} still awaiting demonstration is necessary, which is, that no more linear relations between in- or co-variants are to be supposed to exist than are necessary in order to satisfy the \emph{fundamental theorem.} The application of this principle in such a mode as to substitute a finite for an infinite process, leads to the use of representative generating functions and the simplified method of \emph{tamisage.} The validity of the fundamental-postulate which is in accord with the law of parcimony is verified by its conducting to results which have been proved to be accurate for single binary quantics up to the sixth order inclusive, for pairs of binary quantics up to the fourth order inclusive, and also for systems of an indefinite number of linear and quadratic binary forms\Fn{If the \emph{fundamental postulate} were called into question, this (it may be proved) would not affect the fact of the existence of the groundforms obtained by its aid, but only the possibility of the existence of other groundforms over and above those so obtained. Thus my tables of groundforms could only err (were that possible, which I do not believe it to be) in defect; and as those found by the German method can only err in excess, it follows that, whenever the tables coincide, both must be correct. The tables of groundforms here given, up to the sixth order, inclusive, and all those that follow, coincide exactly with those obtained by Clebsch, Gordan and Gundelfinger, when these latter are rectified by the omission of certain supposed groundforms which, in the \emph{Comptes Rendus}, I have conclusively proved to be composite.}.

The application of this principle discloses the remarkable singularity that for the quantic of the seventh order, there exists no finite representative generating function as shown in what follows.

The invariantive part of the numerator of the reduced form for the seventhic is
\[1-a^6+2a^8-a^{10}+5a^{12}+2a^{14}+6a^{16}+2a^{18}+5a^{20}-a^{22}+2a^{24}-a^{26}+a^{32},\]
and the invariantive part of the denominator is \((1-a^4)(1-a^6)(1-a^8)(1-a^{10})\). Multiplying numerator and denominator by \((1+a^6)\), their invariantive portions\Fn{The factors in the denominator which involve \(x\) never offer any difficulty, as they represent the given quantic along with the complete system of covariants of the second degree, the several orders of which follow a well known rule.} become, respectively,
\[1+2a^8-a^{10}+4a^{12}+4a^{14}+5a^{16}+7a^{18}+7a^{20}+5a^{22}+4a^{24}+4a^{26}-a^{28}+2a^{30}+a^{38},\]
and
\[(1-a^4)(1-a^8)(1-a^{10})(1-a^{12}).\]

\NFolio{S3}{310}The factors of the denominator are now, with the exception of \(1-a^{10}\), representative factors; \(1-a^{10}\) is not such, as \(a^{10}\) occurs in the numerator with the coefficient \(-1\). If we multiply numerator and denominator by \(1+a^{10}\), the factor \(1-a^{20}\) will take the place of \(1-a^{10}\) in the denominator, and the numerator will become
\[1+2a^8+4a^{12}+4a^{14}+5a^{16}+9a^{18}+6a^{20}+\ldots.\]
Here the coefficient of \(a^{20}\) is not negative, but it is less than the number (8) obtained by composition from the terms \(2a^8\) and \(4a^{12}\); hence, by the fundamental postulate there is no irreducible invariant of the degree 20. If, instead of multiplying numerator and denominator by \(1+a^{10}\), we multiply them by the infinite series \(1+a^{10}+a^{20}+\ldots\), the denominator becomes representative and the invariantive part of the numerator becomes the \emph{recurrent} series given in the table (p. \EdPage{\Pp{S3-288}{288}}), in which the coefficient of \(a^{30}\), \(a^{40}\) and, in general, all powers of \(a\) whose exponents are multiples of and greater than 20, is 9; but 9 is less than the number obtained in the composition of \(a^{30}\), \(a^{40}\) (and \emph{a fortiori} of \(a^{50}\), \(a^{60}\), \(\ldots\)) out of the preceding terms; therefore, by the fundamental postulate, there is no irreducible invariant whose degree is any multiple of 10. It is a remarkable and significant fact that in this case the erroneous assumption of \(1-a^{10}\) being a representative factor in the denominator of the complete generating function will be found to lead to no subsequent further error in the determination of the other groundforms of the seventhic.

A chorographical law obtains in the numerical tables of the numerators of the representative forms, which plays a considerable part in the complete theory of tamisage, and is too important to be passed over without notice, namely, it will be seen that all these tables consist of a small number of irregular but continuous bands or blocks of alternately positive and negative coefficients which can be drawn asunder without tearing or leaving any hole in the paper\Fn{In the operation of tamisage on the numerator of the representative groundforms the terms of the negative blocks are disregarded. In every case treated in these tables, and those to follow in the next number of the \emph{Journal}, the only surviving terms will be found to be comprised in the first block. Had it turned out otherwise it would have been necessary to ascertain whether the surviving terms belonging to the other odd-numbered blocks would survive the operation of tamisage performed on the infinite aggregate of terms obtained by the development of the generating function; if not, they would have to be rejected. This is what I have found actually happens in a system of quadratic or linear forms when a sufficient number of such forms is employed. In that case, terms not confined to the first block emerge from the tamisage of the numerator of the representative groundforms, but disappear when the tamisage is performed on the infinite aggregate of terms of which the groundform is the sum. Such aggregate, it may be noticed, (I have proved elsewhere), consists exclusively of positive terms, the coefficients corresponding to non-existing types being always zero and never negative. It is very likely to be found true hereafter that in no case need any, except the first block of terms in the numerator of the representative groundforms, be submitted to tamisage in order to obtain the groundforms not represented in the denominator, and so in like manner that, in order to obtain the ground-syzygies of the first kind, that is, those that concern the groundforms, only the first positive and the first negative block need be considered, and so on for syzygies of the higher orders, each time a new block being taken into account until all are exhausted, it being quite conceivable that the number of blocks may designate the highest order of syzygy that occurs in any case, subject in the case of a linear or quadratic form (for which the block reduces to a single term, namely, unity) to the obvious exception that, for them, the syzygies become abortive. \NPar To explain what is meant by syzygies of successive orders, suppose \(Z\) to be a rational and integral function of groundforms which, regarded as a function of the coefficients, is identically zero, then \(Z=0\) is a syzygy and \(Z\) may be termed a syzygant of the first order and, if incapable of being resolved into a sum of products of syzygants multiplied respectively by rational algebraic functions of the groundforms, will be an irreducible or ground-syzygy of the first order. In like manner, if \(Z'\) is a function of ground-syzygants which, regarded as a function of the groundforms, vanishes identically \(Z'=0\) is a syzygy and \(Z'\) is a counter-syzygant or a syzygant of the second order, and, if incapable of representation as a sum of products of other syzygants of the second order multiplied respectively by rational integral functions of syzygants of the first order, is a ground-syzygant of the second order; and so on indefinitely.}. For the first four orders there is but one such block, for the \NFolio{S3}{311}quintic and the sextic two, for the seventhic five, for the octavic three, and for the \(9^{\text{ic}}\) and \(10^{\text{ic}}\) four. A similar law obtains for systems of quantics, as for instance in the case of two simultaneous quantics, the corresponding tables consist of detachable solid blocks, alternately positive and negative, and small in number in comparison with the number of terms which they contain, as will be seen in the tables to appear in the next number of the \emph{Journal} which will contain a complete set of them for all the systems that can be formed of two binary quantics of orders, \(m\), \(n\) where neither \(m\) nor \(n\) exceeds 4.

It is my duty to state that the expense of calculating the tables for quantics of the 7th, 8th, 9th and 10th orders, has been defrayed out of a grant made by the British Association for the Advancement of Science, and I have pleasure in returning my thanks to that distinguished body for this act of aid in enabling me to bring to a successful issue an undertaking of such unusual magnitude and of such pith and moment to the progress of Algebraical Theory.

\UnitStart{39}{PAPER 39}{39. On Certain Ternary Cubic-Form Equations}
\NFolio{S3}{312}\PaperTitle{On Certain Ternary Cubic-Form Equations}
\SourceLine{\emph{American Journal of Mathematics}, \textsc{ii}. (1879), pp. 280--285, 357--393; \textsc{iii}. (1880), pp. 58--88, 179--189.}
\Head{\textsc{Chapter I.} \emph{On the Resolution of Numbers into the sums or differences of Two Cubes.}}
\Head{\textsc{Section} 1.}
M. \textsc{Lucas} has written to inform me that in some one or more of a series of memoirs commencing with 1870, or elsewhere, the Reverend Father Pépin has made considerable additions to my published theorems on the classes of numbers irresoluble into the \emph{sum or difference}\Fn{It is well to understand that a number resoluble into the sum is necessarily also resoluble into the difference of two positive cubes and \emph{vice versâ}.} of two rational cubes.

Using \(p\), \(q\) to denote primes of the forms \(18n+5\), \(18n+11\), besides the 6 forms published by me, M. Pépin has found 10 other general classes of irresoluble numbers, the total number (as I understand from M. Lucas) known to the Reverend Father being as follows:
\[\begin{array}{cccccccc} p, & q^2, & p^2, & q, & 2p, & 2q^2, & 4p^2, & 4q, \\ 9p, & 9q^2, & 9p^2, & 9q, & 25p, & 25q^2, & 5p^2, & 5q, \end{array}\]
but the last four of these classes are special cases only, of three out of the four more general irresoluble classes \(pq\), \(p^2q^2\), \(p_1p_2^2\), \(q_1q_2^2\), where \(p_1\), \(p_2\) are any two numbers of the \(p\) class and \(q_1\), \(q_2\) any two of the \(q\) class. On making \(p=5\) in the first two of these, and \(p_1=5\), \(p_2=p\), or \(p_2=5\), \(p_1=p\), in the third, Father Pépin's last four classes result. It is also true that the numbers in my four additional general classes respectively multiplied by 9 are still irresoluble. Hence the number of known classes of numbers (depending on \(p\) and \(q\)) irresoluble into the sum or difference of cubes may be arranged as follows:
\[\begin{array}{cccccccc} p, & q, & p^2, & q^2, & pq, & p^2q^2, & p_1p_2^2, & q_1q_2^2, \\ 9p, & 9q, & 9p^2, & 9q^2, & 9pq, & 9p^2q^2, & 9p_1p_2^2, & 9q_1q_2^2, \\ 2p, & 4q, & 4p^2, & 2q^2. & & & & \end{array}\]

\NFolio{S3}{313}Moreover, I have ascertained the truth of the following two theorems of a somewhat different character:

1st. Let \(\rho\), \(\psi\), \(\phi\) denote prime numbers respectively of the forms \(18n+1\), \(18n+7\), \(18n+13\) and suppose \(\rho\), \(\psi\), \(\phi\) to be \emph{not} of the form \(f^2+27g^2\) and consequently \emph{not} to possess the cubic residue 2, then I say that all the numbers comprised in any one of the eight classes
\[2\rho, \quad 4\rho, \quad 2\rho^2, \quad 4\rho^2, \quad 2\psi, \quad 4\psi^2, \quad 4\phi, \quad 2\phi^2\]
are irresoluble into the sum of two cubes\Fn{The exclusion of 2 as a cubic residue blocks out the possibility of the “distribution of the amplitude”; the form \(p^2+27q^2\) blocks out the possibility of a solution in which \(x^2-xy+y^2\) has a common factor with the amplitude, and thereby imposes upon the equation containing \(x\), \(y\), \(z\) (were it soluble in integers) the necessity of repeating itself perpetually with smaller numbers, which of course is impossible. But the two conditions thus separately stated are in fact mutually implicative, every number of the form \(f^2+27g^2\) having 2 for a cubic residue and \emph{vice versâ} every number of the form \(6n+1\) to which 2 is a cubic residue being of the form \(f^2+27g^2\). The sole condition, therefore, in order that a number coming under any of the eight categories in the text shall be known at sight to be irresoluble into the sum of two cubes, is that its variable part shall not be of the form \(p^2+27q^2\), that is, shall not be 31, 43, 91, 109, 127, 157, 223, 229, 247, etc.}.

2nd. Provided 3 is not a cubic residue to \(\nu\)\Fn{If I am not mistaken this is tantamount to the proviso that \(\nu\) shall not be of the form \(f^2 \pm 9fg+81g^2\). It is worth noticing that the above quantity multiplied by 3, say \(3N\), is equal to \(\frac{(9g \mp f)^3+(18g \pm f)^3}{27g}\), so that when \(g\) is a cube number \(N\) is immediately resoluble. The initial values of \(N\) will be found to be 61, 67, 73, 103, 151, 193, 271, 367, 547, etc., for each of which, up to 367 inclusive, \(g=1\) or \(g=-1\), so that their products by 3 are immediately resoluble.} [where \(\nu\), any \(6n+1\) prime, is the same as \(\rho\), \(\phi\), \(\psi\) taken collectively], \(3\nu\) and \(3\nu^2\) are similarly irresoluble.

With the aid of these theorems and certain special cases of irresolubility noticed by Father Pépin, communicated to me by M. Lucas, supplemented by calculations of M. Lucas and my own as regards the non-excluded numbers, it follows (\emph{mirabile dictu}) that of the first 100 of the natural order of numbers, there is only a single one, namely, 66, of which it cannot at present be affirmed with certitude either that it is or is not resoluble into the sum of two cubes, and of which, in the former case, the resolution cannot be exhibited.

The proof of these statements, and the resolutions into cubes in their lowest terms, when they exist, will be given in the next number of the \emph{Journal.} For the present I limit myself to noticing (what I much regret not to have done before the paper was printed) a statement of M. Lucas which is capable of being misunderstood and might give rise to an erroneous conception.

It is where this distinguished contributor to our \emph{Journal} speaks of deriving from one rational point on a cubic curve (defined by a cubic equation with integer coefficients) another by means of its intersections with a \NFolio{S3}{314}conic drawn through five consecutive points situated at the given rational one; but, in fact, it follows from my theory of \emph{residuation} that this point is collinear with the given point and its second tangential: just as a ninth point in which the cubic would be met by any other cubic passing through \emph{eight} consecutive points situated at the given point would be the third tangential to the latter\Fn{I make the important additional remark that at those special points of the cubic where this ninth point (sometimes elegantly called the subosculatrix) coincides with the point osculated, the scheme of rational derivatives returns upon itself, and instead of an infinite number there will be only two rational derivatives to such point. That is to say the infinite scheme becomes a system of 3 continually recurring points. The general theory of the special points which have only a finite number of rational derivatives will be given in the next number of the \emph{Journal.}}.

Hence M. Lucas' third method amounts only to a combination of the other two; and in fact there is \emph{but one single scale} of rational derivatives from any given point in a general cubic, the successive terms of which expressed in terms of the coordinates of the primitive are of the orders 1, 4, 16, 25, 49, \(\ldots\) the squares of the natural numbers with the multiples of 3 omitted\Fn{When the cubic is of the form \(Ax^3+Ay^3+Cz^3+Mxyz=0\), where \(A\), \(C\), \(M\) are integers, then a rational point of inflection \(x=1\), \(y=-1\), \(z=0\) is known and, in that case, from any other rational point \emph{besides the ordinary ones} derivative rational points of the missing orders 9, 36, 81 can be found, but no others, and so universally if in the general cubic a rational point of inflection and a rational point \((a, b, c)\) are given the scale of rational derivatives will be of the orders 1, 4, 9, 16, \(\ldots\) in \(a\), \(b\), \(c\). This scale will of course be duplex, consisting of a series of points and a second series in which the radii drawn through the points of the first series and the point of inflection again meet the cubic.}.

\Head{\emph{Scholium.}}
I term \(lmn\) the \emph{amplitude} of the equation \(lx^3+my^3+nz^3=0\), and if \(A\) cannot be broken up in any way into factors \(l\), \(m\), \(n\), such that
\[lx^3+my^3+nz^3=0\]
shall be soluble in integers, I call the amplitude \(A\) of the equation
\[x^3+y^3+Az^3=0\]
\emph{undistributable.}

When \(A\) is of the form \(\frac{x^3-3x^2y+y^3}{3z^3}\), the equation \(x^3+y^3+Az^3=0\) is always soluble, and when this equation is soluble, then, provided that its amplitude is undistributable and contains no prime factor of the form \(6i+1\), the equation \(x^3-3x^2y+y^3=3Az^3\) must be soluble in integers, which cannot be the case when \(A\) contains any factor other than 3, or of the form \(18i \pm 1\), inasmuch as \emph{the cubic form \(x^3-3x \pm 1\) contains no factors other than \(3\) or of the form \(18i \pm 1\).}

\NFolio{S3}{315}This last theorem is a particular case of the following: If \(k\) be any integer and \(F(x, y)\), the product of factors of the form \(\left(x-2\cos\frac{2\lambda\pi}{k}y\right)\), where \(\lambda\) is every number prime to \(k\) up to \(\frac{1}{2}(k-1)\), then \(Fx\) \([=F(x, 1)]\) contains no prime factors excepting such as are contained in \(k\) or else are of the form \(ki \pm 1\)\Fn{Thus, by making \(k=8\) we learn that \(x^2-2\) contains no factors except 2 and \(8i \pm 1\) and by making \(k=16\), that \(y^4-4y^2+2\), none except 2 or \(16i \pm 1\), by making \(k=9\) that \(x^3-3x+1\), by making \(k=18\), that \(x^3-3x-1\) contain no other factors but 3, or numbers of the form \(18n \pm 1\). The theorem, I am aware, is well known for the case where \(k\) is a prime number and possibly is so for the general case. The proof of the irresolubility into two cubes of the 20 classes of numbers involving \(p\)'s and \(q\)'s, given at page \EdPage{\Pp{S3-312}{312}}, is an instantaneous consequence of the theorem for the case of \(k=9\), for which case also there is no shadow of doubt of the theorem being true.}.

If it could be shown, in analogy with what holds for the quadratic forms \(Fx\) which result from making \(k=8\), 10, 12, that the cubic form \(x^3-3xy^2 \pm y^3\) which results from making \(k=18\) may always be made to represent any prime number of the form \(18n \pm 1\) itself, or else its treble (and for our purpose rational numbers would be as efficient as integers), we should then be able to affirm that any prime \(18n \pm 1\) or else its nonuple could be resolved into the sum of two cubes. As a matter of fact I have ascertained that every prime number \(18n \pm 1\) as far as 537\Sic{261} inclusive (and have no ground for supposing that the law fails at that point) can be represented by
\[x^3-3xy^2 \pm y^3\]
or else by its third part with \emph{integer} values of \(x\), \(y\). Moreover, I find that the same thing is true of \(17^2\), \(17.19\), \(19^2\), \(17.37\), \(19.37\), \(37^2\), \(17.53\), \(19.53\), \(37.53\), that is, in fact for all the binary combinations of the natural progression of “\(r\), \(\rho\)” numbers 17, 19, 37, 53, 71, 73, 89 (21 in all), as also \(17^2\), \(19^2\), \(37^2\)\Fn{\(53^2\) has not yet made its appearance. All the primes of that form themselves occurring in the first six hundred numbers have already occurred in my calculations except 557 and 593. I have worked with the formula \(x^3-3xy^2 \pm y^3\) [\(x\) and \(y\) relative primes], giving to \(x\) and to \(y\) all the values possible from 1 to 36, and intend to extend the table to the limit of 50 or 100. The longer a moderate-sized number is in making its appearance, the longer it is likely to be before it appears, inasmuch as the large numbers of which it is the residuum or balance are becoming continually greater. It may very well then happen that the missing numbers alluded to may transcend all practicable limits of calculation to find them just as would be the case, for certain values of \(A\), with finding values of \(x\), \(y\) to satisfy the Pellian equation \(x^2-Ay^2=1\), were there not a theoretical method of arriving at them.}. The number of \emph{consecutive} \(r\), \(\rho\) primes for which the law has been verified, that is, the number of those not exceeding 537\Sic{262} will be found to be 39, namely, 17, 19, 37, 53, 71, 73, 89, 107, 109, 127, 163, 179, 181, 197, 199, 233, 251, 269, 271, 307, 323, 341, 359, 361, 377, 379, 397, 413, 431, 433, 449, 451, 467, 469, 487, 503, 521, 523, 541, which according to the usual canons of induction would, I presume, be considered almost sufficient to establish the theorem for the case of \(k=9\).

\NFolio{S3}{316}The table of “\emph{special} cases” of irresoluble numbers found by Father Pépin (according to the information most kindly communicated to me by M. Lucas) comprises the numbers
\[14, 21, 31, 38, 39, 52, 57, 60, 67, 76, 77, 93, 95\FnM{en319},\]\FnT{en319}{Of these numbers all except 60, 31, 67, 77, 95 belong to some one or other of the general classes of irresoluble numbers given in the text.}
all of which I have verified as irresoluble except the number 60, which I accept as such on the erudite and sagacious Father's authority.

Reverting to \(F\), it is hardly necessary to recall that \(F(x^2+y^2, xy)\) is the primitive factor of \(x^k-y^k\), and that it is capable of very easy demonstration that this primitive factor contains no prime factors except such as are divisors of \(k\) or of the form \(ki+1\), the linear divisor \(ki-1\) being here excluded. It seems to be very probable that for \(k=9\), \(F(x, y)\) or else \(3F(x, y)\) does represent any prime of the form \(18n \pm 1\), and consequently that every such form of prime or else 9 times the same is the sum of two rational cubes\Fn{It may be and probably is true also that \(x^3-3xy^2 \pm y^3\) will represent the product or else three times the product of any two primes each of which is of the form \(r\) or \(\rho\), and possibly the square or else three times the square of any \(r\) or \(\rho\); it cannot possibly represent three times \emph{any cube}, for if it did we should be able to infer that a cube was resoluble into two cubes, which we know is not true.}.

This last conjectural theorem, it will be noticed, is not in any real analogy to the theorem that every product of primes of the form \(4n+1\), and also the double thereof, is the sum of two \emph{integer} squares; the real analogy is between the fact, of which this theorem is a consequence, that \(x^3-3xy^2 \pm y^3\) or its third part represents every number which is a product of primes of the form \(18n \pm 1\), and each one of the facts that \(x^2-2y^2\), \(x^2-5y^2\) represent all numbers of the form \(8i \pm 1\), \(10i \pm 1\) respectively, and that \(x^2-3y^2\) or its third part represents all numbers of the form \(12i \pm 1\). On account of its importance to this theory it seems desirable to give a name to the law which governs the prime factors of \(F(x, y)\), and I take advantage of the circumstance that \(F(x^2+y^2, xy)\) contains prime factors of the form \(ki+1\), but not of the form \(ki-1\), whilst \(F(x, y)\) contains prime factors of either of these forms indifferently, to characterize it as the Law of Twin Prime Factors. Let us suppose the circumference of a circle divided by points into \(k\) equal parts, and agree to designate the shorter arc between any two of the points a \emph{primitive} division of the circle in respect to \(k\), provided that no number less than \(k\) would be adequate to give rise to an equal length of arc, so that \(\frac{2\lambda\pi}{k}\), when \(\lambda\) is prime to \(k\) and less than \(\frac{k}{2}\), will serve to represent any such division. The assumed Law of Twin Factors (well known, I repeat, for the case of \(k\) a prime number and possibly in its extended form likewise) may then be enunciated as follows:

\NFolio{S3}{317}\emph{That function of \(x\) whose first coefficient is unity and whose roots are the doubled cosines of all the primitive divisions of the circle in respect to \(k\) contains no prime factors except such as are divisors of, or else when increased or diminished by unity, are divisible by \(k\).} This may be called again the \emph{Exclusional or Negative Theorem of Twin Factors;} and on the other hand the more extraordinary theorem which asserts (on evidence not yet conclusive) that the function of \(x\) above defined, when made homogeneous in \(x\), \(y\), will represent (at all events for the case of \(k=9\)) every prime number of the form \(ki \pm 1\), or else certain specific multiples of any such number, may be called the \emph{Inclusional or Representational Theorem of Twin Factors.}

\ShortRule
\Head{\textsc{Excursus A.} \emph{On the Divisors of Cyclotomic Functions.}}
\emph{Title} 1. \emph{Cyclotomic Functions of the} 1\emph{st Species.} In the preceding section which should have been termed and will be hereafter referred to as the \emph{Proem} of Chapter I., I stated that the proof of the first batch of theorems on the irresoluble cases of equations in numbers of the form \(x^3+y^3+Az^3=0\), or, as we might say, of the forms of numbers \(A\) irresoluble into a pair of rational cubes, depends on the demonstration of the form of the numerical linear divisors of the function \(x^3-3x+1\). At the time when this proem went to press I had reduced to a certainty the law of the divisors by numerical verifications without end, but had not obtained a rational demonstration of it, nor was I able to find such or even a statement of the law itself in any of the current text-books, such as Gauss, Legendre, Bachmann, Lejeune-Dirichlet or Serret. I was therefore compelled to seek out a demonstration for myself, and in so doing was unavoidably led to consider the general theory of the species of \emph{cyclotomic (Kreistheilung)} functions of which the cubic function above written is an example of what may be called the second species and incidentally also the theory of the simpler or first species which, although discussed ever since the time of Euler, appears to me to remain still in a somewhat cloudy and incomplete condition. As this inquiry extends beyond the strict needs of the subject which called it forth, I entitle it an \emph{excursus.} It will be necessary for me eventually to introduce another and still more important excursus or lateral digression on certain consequences of the Geometrical Theory of Residuation, which theory itself also took its rise in and is required for the purposes of the arithmetical theory which forms the subject of the entire memoir.

If \(fx\) is any rational integral function of the order \(\omega\) in its variable, we know that in respect to a prime number \(p\) as modulus \(fx\) regarded as the subject of a congruence cannot have more than \(\omega\) distinct real roots. If we take \(p^j\) as modulus, certain conditions increasing in number with the value of \(j\), will have to be satisfied in order that \(fx\) may have a superfluity (that is, more than \(\omega\)) of real roots.

\NFolio{S3}{318}One condition, the universal \emph{sine quâ non}, will serve for the object I have in view, so that it will be sufficient to make \(j=2\). Obviously when this superfluity exists two of the roots must differ by a multiple of \(p\) since otherwise there would be a superfluity of roots \emph{quâ} the first power of \(p\) as modulus. If then \(a\) and \(a+\lambda p\) where \(\lambda<p\) be two of the roots, we have \(fa \equiv 0\) and \(fa+\lambda f'a.p+Rp^2 \equiv 0\) mod. \(p^2\). Hence \(fa \equiv 0\) and \(f'a \equiv 0\) mod. \(p\), so that \(fa+\lambda p=0\) and \(f'a+\mu p=0\).

Applying the dialytic method to eliminate \(a\) it is obvious that the resultant of these two equations will differ only by a multiple of \(p\) from that of \(fa\) and \(f'a\), that is, from the arithmetical discriminant of \(fa\) (I use the term arithmetical to distinguish it from the algebraical discriminant in obtaining which latter \(fx\) is supposed to be affected with binomial numerical coefficients \(\omega\), \(\frac{1}{2}\omega(\omega-1)\), \(\ldots\) and the factor \(\omega\) to be struck out from each of the two equations \(\frac{df(x, 1)}{dx}=0\), \(\frac{df(x, 1)}{d1}=0\)).

We see then that a rational integer function (the subject of a congruence) cannot have a superfluity of roots in respect to the power of a prime \(p^j\) as modulus, unless the strict (arithmetical) discriminant of the function contains \(p\).

It is necessary for the purpose I have in view to express the strict relation between the arithmetical discriminant of a function, \(\Delta fx\), and the product of the squares of the differences of its roots, \(\zeta^2fx\). I shall for greater simplicity suppose that the initial coefficient of \(fx\) is unity, as it is in the cases with which we shall have to deal.

We know that \(\Delta f=\mu\zeta^2f\) where \(\mu\) is a function of \(n\) the order of \(f\), so that to determine \(\mu\) we may specialize \(f\) in any manner we please, provided the order is maintained. Let \(fx=x^n-1\). Then it is easily proved that, making \(\rho=\cos\frac{2\pi}{n}+i\sin\frac{2\pi}{n}\),
\[(-)^{n\frac{n-1}{2}}\zeta^2f=(\rho^{n-1})^{(n-1)\frac{n}{2}}.n^n,\]
so that
\[\zeta^2f=(-)^{\frac{(n-1)(n-2)}{2}}.n^n,\]
and
\[\Delta f=(-)^{n-1}.n^{2n-2}.\]
Hence
\[\Delta f=(-)^{(n-1)\frac{n}{2}}.n^{n-2}\zeta^2f\FnM{en320}\]\FnT{en320}{As regards the application to be made of this result it was of course not necessary to determine the index of the power to which \((-)\) is raised, but it was hardly worth while to leave it undetermined.}
expresses the universal relation between the arithmetical discriminant and the squared product of the root-difference of a function. If we had been \NFolio{S3}{319}dealing with the algebraical discriminant, it would have been necessary to replace \(n^{n-2}\) by \(n^{-n}\) in the above equation. It is furthermore to be observed that the discriminant is fixed in its sign by the condition that the term containing the highest power of the product of the expressed coefficients is to be taken positively.

So again it will be seen presently to be necessary to ascertain the strict relation between the resultant of two functions of degrees \(r\), \(s\) and the product of the differences between the several roots \(\rho\) of the one and the several roots \(\sigma\) of the other of them, or, as we may say, between \(R_{r, s}\) and \(D_{\rho, \sigma}\), where if we choose to pay attention to algebraical signs that of \(R_{r, s}\) may be understood to mean the resultant so taken that the term containing the highest power of the coefficient in the \(r\)-degreed function is positive and \(D_{\rho, \sigma}\) to mean the product of the \(rs\) differences \((\rho-\sigma)\).

I shall again, for greater simplicity, suppose the initial coefficients of each of the two functions to be unity.

We know that \(R_{r, s}=\mu D_{\rho, \sigma}\) where \(\mu\) is a function of \(r\) and \(s\) exclusively. To determine it we may take \(x^r\) and \(x^s+1\) as the two functions, it will be found without difficulty that
\[R_{r, s}=1\FnM{en321} \text{ and } D_{\rho, \sigma}=\{-(-1)^{\frac{1}{s}}\}^{rs}=(-)^{rs+r}.\]\FnT{en321}{Thus, for example, let \(r=4\), \(s=2\). Then \(R_{r, s}\) is the dialytic resultant of \[\begin{matrix} x^5 & & & & & \\ & x^4 & & & & \\ x^5 & & +x^3 & & & \\ & x^4 & & +x^2 & & \\ & & x^3 & & +x & \\ & & & x^2 & & +1 \end{matrix}\] which is obviously equal to unity.}
Hence we have universally \(R_{r, s}=(-)^{rs+r}D_{\rho, \sigma}\).

This seems to be the proper place to ascertain (what will be needed for future purposes) how far or under what qualifications the reciprocal connexion of the two facts: 1. Of two functions in \(x\) having a common root. 2. Of their resultant being zero, admits of being extended to roots of congruences in respect to a prime-number modulus.

Suppose \(fx\), \(gx\) to be two in all respects (numerically\Fn{By which I mean that the coefficients are exclusively integer numbers.} as well as algebraically) integer rational functions of the degrees \(i\), \(j\) in \(x\), then by eliminating dialytically \((i+j-1)\) powers of \(x\) between
\[fx, xfx, x^2fx \ldots x^{j-1}fx, \quad gx, xgx, \ldots x^{i-1}gx,\]
we may obtain the equation \(\lambda xfx+\mu xgx=Rx^q\) (\(q\) having any integer value from 0 to \(i+j-1\)) where \(R\) is the resultant of \(f\), \(g\) and \(\lambda x\), \(\mu x\) are in all respects integer functions of \(x\) of degrees \(j-1\) and \(i-1\) in \(x\) whose values \NFolio{S3}{320}depend on the value of \(q\). If, then, \(fx\) and \(gx\) are simultaneously zero for some value of \(x\), we must universally have \(R=0\) even if \(x\) should be zero, for thus we might make \(q=0\).

But this equation will not suffice to show that \(fx\) and \(gx\) will simultaneously vanish for some value of \(x\), provided that \(R=0\); for every value of \(x\) which makes \(fx\) vanish, might, as far as this equation discloses (and for all values of \(g\Sic{263}\)), have the effect of making \(\mu x\) vanish\Fn{I think it would not be incorrect to say that \emph{in all cases} the fact of the resultant of two functions of \(x\) containing a prime number raises a strong presumption that the functions have a common congruence root in respect to that number.}. We may, however, prove the fact in question, on a certain hypothesis to be presently stated, by availing ourselves of the knowledge that \(R\) is, to a \emph{numerical factor près}, the product of the differences between the roots of \(f\) and those of \(g\).

The hypothesis I make is that \(fx \equiv 0\) mod. \(p\) is a congruence \emph{all whose roots are real;} in this case I shall show that if the resultant \(R\) of \(fx\) and \(gx\) satisfies the congruence \(R \equiv 0\) mod. \(p\) (that is, if \(R\) contains \(p\)) then \(gx\) must have at least one real root in common with \(fx\) \emph{quâ} modulus \(p\).

From the congruence of \(fx \equiv 0\) mod. \(p\) we may, by a well known principle, infer the existence of an equation \(Fx=fx+p\phi x=0\) whose roots are the same as those of the congruence above written, and the dialytic method of elimination renders it self-evident that the resultant of \(Fx\) and \(gx\) will differ only by a multiple of \(p\) from that of \(fx\) and \(gx\), and will, therefore, be a multiple of \(p\).

If, then, we call the roots of \(Fx\) (all real by hypothesis) \(a_1\), \(a_2\), \(\ldots\) \(a_i\), we shall have \(ga_1.ga_2.ga_3 \ldots ga_i \equiv 0\) mod. \(p\), and, as all the factors on the left hand side of the equation are real, one of them must contain \(p\). Hence, if \(R(fx, gx) \equiv 0\) mod. \(p\), and \(fx \equiv 0\) mod. \(p\) \emph{has all its roots real}, one of these roots must belong also to the congruence \(gx \equiv 0\) mod. \(p\).

Going back now to what precedes this investigation, let us determine strictly the relation between the arithmetical discriminants and resultant of two functions in \(x\) and the discriminant of their product.

Let \(\omega\), \(\omega_1\) be the degrees in \(x\) of two altogether integer functions \(fx\), \(f_1x\), and suppose \(Fx=fx.f_1x\). Then obviously \(\zeta^2Fx=\zeta^2fx.\zeta^2f_1x.(D(fx, f_1x))^2\). Hence \(\omega^{\omega-2}.\omega_1^{\omega_1-2}\Delta Fx=(\omega+\omega_1)^{\omega+\omega_1-2}\Delta fx.\Delta f_1x(R(fx, f_1x))^2\).

If, then, \(p\) any prime number is contained in \(\Delta fx\), and \(\omega\), \(\omega_1\) are each less than \(p\), \(p\) will necessarily be contained in \(\Delta Fx\). And as a particular case of this theorem, if \(p\) were contained in the discriminant of any factor of \(x^{p-1}-1\) it would be contained in the discriminant of \(x^{p-1}-1\), that is, in a power of \((p-1)\), which is impossible. Hence, by a preceding theorem, no factor of \(x^{p-1}-1\), regarded as the subject of a congruence, can contain \emph{a superfluity} of real roots (that is, more real roots than there are units in its degree) in respect to the modulus \(p^j\).

\NFolio{S3}{321}It is easy to show, although I do not find it distinctly stated in any of the current text-books, that \(x^{p-1}-1 \equiv 0\) mod. \(p^j\) has \(p-1\) real roots.

For let \(x=y^{p^{j-1}}\). Then the congruence becomes
\[y^{p^{j-1}.(p-1)}-1 \equiv 0 \text{ mod. } p^j,\]
where \(p^{j-1}.(p-1)\) is what is commonly designated as the \(\phi\) function of \(p^j\), the number of numbers less than \(p^j\) and prime to it, (the so-called \(\phi\) function of any number I shall here and hereafter designate as its \(\tau\) function and call its Totient). This last congruence by Fermat's extended theorem has all its roots real. It is easy to see that they will consist of \((p-1)\) groups, each group containing \(p^{j-1}\) numbers for which the value of \(x\) \emph{quâ} modulus \(p^j\) will be the same, but different for numbers belonging to two different groups. For let \(y_1\) be any of the \(y\) roots, and \(y_2^{p^{j-1}}-y_1^{p^{j-1}} \equiv 0\) mod. \(p^j\). Then \emph{quâ} mod. \(p\), \(y_2^{p^{j-1}} \equiv y_2\) and \(y_1^{p^{j-1}} \equiv y_1\), because \(p^{j-1}-1\) contains \(p-1\).

All the values of \(y_2\) will, therefore, be comprised in the series
\[y_1, y_1+p, y_1+2p, \ldots y_1+(p^{j-1}-1)p,\]
and
\[(y_1+\lambda p)^{p^{j-1}}=y_1^{p^{j-1}}+p^{p^j}\Sic{264}.Q.\]
Hence the \(p^j\Sic{265}\) terms of the series (and no other values of \(z\)) all satisfy the congruence
\[z^{p^{j-1}}-y_1^{p^{j-1}} \equiv 0 \text{ mod. } p^j.\]
Hence \(x=y^{p^{j-1}}\) has \((p-1)\) distinct real values \emph{quâ} \(p^j\) or there are \((p-1)\) real roots to the congruence \(x^{p-1}-1 \equiv 0\) mod. \(p^j\). Hence, if \(fx\) is any factor of \(x^{p-1}-1\), \(fx \equiv 0\) [mod. \(p^j\)] will have all its roots real.

For let \(fx.f_1x=x^{p-1}-1\).

Then since \(x^{p-1}-1 \equiv 0\) mod. \(p^j\) has all its roots real, and \(fx\) and \(f_1x\) have no congruence root \emph{quâ} mod. \(p\) in common\Fn{For if this were the case two factors of \(x^{p-1}-1\) \emph{quâ} mod. \(p\) having two roots in common \(x^{p-1}-1\) would not have its full quota of roots.}, if \(fx \equiv 0\) to the modulus \(p^j\) has not \emph{its full quota}, \(f_1x\) will have a \emph{superfluity} of roots, but this has been shown to be impossible.

Now, let \(p=mk+1\). Then \(x^k-1\) is a factor of \(x^{p-1}-1\). Let \(\chi_kx\) be the factor of \(x^k-1\), which contains all its primitive roots; this is what I term a \emph{cyclotomic function of the first species} to the index \(k\). \(\chi_kx\) being a factor of \(x^k-1\) is a factor of \(x^{p-1}-1\), and will therefore, by what has just been shown, have all its roots real \emph{quâ} the modulus \(p^j\).

Hence a cyclotomic function of the 1st species to the index \(k\) contains, as a divisor, any power of any prime number of the form \(mk+1\), and, moreover, if \(\omega\) is its degree, (where \(\omega\) represents the \emph{totient} of \(k\)), \((mk+1)^j\) will be an \(\omega\)-fold divisor of the function, that is, will be a divisor thereof corresponding to \(\omega\) distinct values of the variable of the function, that is, values incongruent with one another \emph{quâ} the modulus \(p^j\).

\NFolio{S3}{322}The divisors of the cyclotomic function to index \(h\Sic{266}\) may be divided into two classes, namely, divisors which do not divide the index, which may be called superior or extrinsic divisors, and divisors which divide at the same time the function and its index which may be termed inferior or intrinsic divisors. I shall begin with showing that any prime number extrinsic divisor diminished by unity must contain the index, that is, that if \(p\) is an extrinsic divisor and \(k\) the index, we must have \(p=mk+1\) which is a reciprocal proposition to the one just established.

If possible let \(p\), any prime such that \(p-1\) does not contain \(k\) nor \(k\) contain \(p\), be a divisor of the cyclotomic function of the first species \(\chi_kx\). And let \(\delta\) be the greatest common divisor of \(p-1\) and \(k\). Then we shall have \(x^{\delta}-1 \equiv 0\) mod. \(p\). But we have also \(\chi_kx \equiv 0\) mod. \(p\). Hence the resultant of \(x^{\delta}-1\) and \(\chi_kx\) must contain \(p\), but \(\frac{x^k-1}{x^{\delta}-1}\) contains \(\chi_kx\); \emph{à fortiori} therefore the resultant of this and \(x^{\delta}-1\) will contain \(p\). But this resultant is evidently equal to the value of \(\frac{x^k-1}{x^{\delta}-1}\) (where \(x^{\delta}=1\)) raised to the power \(\delta\), that is, \(=\left(\frac{k}{\delta}\right)^{\delta}\) and therefore, \emph{ex hypothesi}, does not contain \(p\).

It has thus been proved that every extrinsic divisor of \(\chi_kx\) can only be of the form \(mk+1\).

Next let \(k=k_1p^j\) (\(k_1\) being prime to \(p\)) and suppose \(p\) to be a divisor of \(\chi_kx\).

Then \(p\) is a divisor of \((x^{p^j})^{k_1}-1\) and, therefore, by what has been shown, must be of the form \(mk_1+1\), unless \(x^{p^j}-1\) contained \(p\) in which case since \(p^j-1\) is divisible by \(p-1\), \(x-1\) must contain \(p\) and consequently \(p\) will be a divisor of \(\chi_k1\).

To find the value of \(\chi_k1\) we may proceed as follows:

Let \(k=a^{\alpha}.b^{\beta}.c^{\gamma}.d^{\delta}.e^{\epsilon}\). Then the totient of \(k\) is
\[a^{\alpha-1}.b^{\beta-1}.c^{\gamma-1}.d^{\delta-1}.e^{\epsilon-1}\left\{\begin{aligned} &\alpha\beta\gamma\delta\epsilon+\Sigma\alpha\beta\gamma+\Sigma\alpha \\ &-\Sigma\alpha\beta\gamma\delta-\Sigma\alpha\beta-1\Sic{267} \end{aligned}\right\},\]
and if we write this \(L+M+N-P-Q-R\)
\[\chi_kx=\frac{(x^L-1)(x^M-1)(x^N-1)}{(x^P-1)(x^Q-1)(x^R-1)},\]
and so in general the expression for \(\chi_kx\), however many the distinct prime factors of \(k\), imitates and follows \emph{pari passu} the expression for the totient of \(k\); and if \(L\), \(M\), \(N\), \(\ldots\) be the positive terms and \(P\), \(Q\), \(R\), \(\ldots\) be the negative ones in the algebraical representation of that totient, the common theory of vanishing fractions shows that \(\chi_k1=\frac{L.M.N \ldots}{P.Q.R \ldots}\). There are two cases:

\NFolio{S3}{323}(1) When \(k\) contains \(i\) distinct prime factors, where \(i>1\). In that case supposing \(a\) to be one of them and \(\alpha\) its index, the index of \(a\) in \(L.M.N \ldots\) will be
\[\alpha\left\{1+\frac{(i-1)(i-2)}{1.2}+\frac{(i-1)(i-2)(i-3)(i-4)}{1.2.3.4}+\ldots\right\}\]
and in \(P.Q.R \ldots\)
\[\alpha\left\{(i-1)+\frac{(i-1)(i-2)(i-3)}{1.2.3} \ldots\right\},\]
so that the index in the quotient is \(\alpha(1-1)^{i-1}\), that is, is zero. And so for \(b\), \(c\), \(\ldots\). Hence \(\chi_k1=1\).

(2) When \(i=1\) and \(k=a^{\alpha}\), the value of \(\chi_kx=\frac{x^{a^{\alpha}}-1}{x^{a^{\alpha-1}}-1}\), and consequently \(\chi_k1=a\). Hence, when \(k=k_1p^j\), and \(k_1\) is not unity, \(p\), if a divisor of \(\chi_kx\), must be of the form \(mk_1+1\). Moreover, the case of \(k_1=1\) offers no exception to this conclusion, inasmuch as when \(k_1=1\), \(p\), (like every other number) comes under the form \(mk_1+1\).

It now remains to show the converse that if \(k=k_1p^j\) and \(p=mk_1+1\), \(p\) will be a divisor of \(\chi_kx\).

For the sake of greater simplicity, we may consider apart the case where \(k=p^j\). Here \(\chi_kx=\frac{x^{p^j}-1}{x^{p^{j-1}}-1}=1+x^{p^{j-1}}+x^{2p^{j-1}}+\ldots+x^{(p-1)p^{j-1}}\), which, (to modulus \(p\)) \(\equiv 1+x+x^2+\ldots+x^{p-1} \equiv \frac{x^p-1}{x-1}\), and, therefore, can only contain \(p\), if \(x^p-1\), and, consequently, \(x-1\) contains it. Hence, the only root of \(\chi_kx \equiv 0\) [mod. \(p\)], for this case is \(x=1\).

Moreover, only \(p\) itself, and no higher power of \(p\), can be a divisor of the cyclotomic function in question, because
\[\frac{(1+\lambda p)^{p^j}-1}{(1+\lambda p)^{p^{j-1}}-1}=\frac{\lambda p^{j+1}+\ldots}{\lambda p^j+\ldots}=p+Bp^2+Cp^3+\ldots+Lp^{(p-1)p^{j-1}}\]
does not contain \(p^2\)\Fn{When \(p=2\) and \(j=1\) the third term will not be of a higher power in \(p\) than the second term in the development of the numerator, so that the conclusion ceases to hold; as ought to be the case for the cyclotomic of the 1st species to the index 2, namely, \(x+1\) will obviously contain every power of 2 as a divisor.}.

To save unnecessary fatigue of attention, about a small matter, to my readers and myself, I will take, as a representative of the general case, \(k=k_1p\), \(k_1=abc\), \(p=mk_1+1\); it will easily be verified that the increase of the number of distinct prime factors \(a\), \(b\), \(c\), or the affection of them or of \(p\) with indices, will in no manner affect the course of the demonstration or the validity of the conclusion.

\NFolio{S3}{324}In the above \emph{special case}
\[\chi_kx=\frac{(x^{abcp}-1)(x^{ab}-1)(x^{ac}-1)(x^{bc}-1)(x^{ap}-1)(x^{bp}-1)(x^{cp}-1)(x-1)}{(x^{abc}-1)(x^{abp}-1)(x^{acp}-1)(x^{bcp}-1)(x^a-1)(x^b-1)(x^c-1)(x^p-1)}.\]
Let now \(x^{k_1}-1=0\), so that \(x^p=x\). Then obviously \(\chi_kx=\frac{x^{abcp}-1}{x^{abc}-1}=p\). Hence the resultant of \(\chi_{k_1}x\) and \(\chi_kx\) is \(p^{\tau(k_1)}\) (\(\tau(k_1)\) meaning the totient of \(k_1\)). Consequently since \(\chi_{k_1}x \equiv 0\) [mod. \(p\)] has all its roots real, one root at least of \(\chi_kx \equiv 0\) [mod. \(p\)] will be a root of the preceding congruence.

It will be noticed that if instead of \(\chi_{k_1}x\) we took \(\chi_{k'_1}x\) where \(k'_1\) is a factor of \(k_1\) it would not be true that the resultant of it and \(\chi_kx\) would contain \(p\).

For example, if \(k'_1=ab\) and \(x^{k'_1}-1=0\) we should have
\[\chi_kx=\frac{x^{abcp+1}-1}{x^{abc}-1}\Sic{268}.\frac{x^{ab}-1}{x^{abp}-1}=\frac{p}{p}=1.\]
Or again, if \(k'_1=a\) and \(x^{k'_1}-1=0\) we should have
\[\chi_kx=\frac{x^{abcp}-1}{x^{abc}-1}.\frac{x^{ab}-1}{x^{abp}-1}.\frac{x^{ac}-1}{x^{acp}-1}.\frac{x^{ap}-1}{x^a-1}=p.\frac{1}{p}.\frac{1}{p}.p=1\]
as before. So that the resultant instead of being \(p\) would, in each case, be 1, and consequently \(x^k-1\Sic{269} \equiv 0\) [mod. \(p\)] and \(x^{k'_1}-1 \equiv 0\) [mod. \(p\)] could not have a root in common. And so in general it may be shown that if \(k=k_1p^j\) and \(k'_1=\frac{k_1}{\delta}\) the resultant of \(x^{k'_1}-1\) and \(\chi_kx\) is 1, except when \(\delta=1\) in which case it is \(p\).

Hence the roots of \(\chi_kx \equiv 0\) [mod. \(p\)] are to be sought not among all the roots of \(x^{k_1}-1 \equiv 0\) [mod. \(p\)], but exclusively among only such of them as belong to the congruence \(\chi_{k_1}x \equiv 0\) [mod. \(p\)].

We have seen that if \(p\), a prime number, is an extrinsic divisor of a cyclotomic function to the index \(k\), any power of \(p\) is also a divisor of the function. On the contrary, if \(p\) is an intrinsic divisor it will appear that \(p^2\) cannot (and consequently no higher power of \(p\) than the 1st, can) be a divisor. For if \(x\) satisfies the congruence \(\chi_{k_1}x \equiv 0\) [mod. \(p\)] we must have \(x^{k_1}=1+\lambda p\) and \(x^p=x^{mk_1}.x=(1+mp)x\), where \(m\) represents a series of ascending powers of \(p\). Hence
\[\chi_kx=\frac{x^{k_1p}-1}{x^{k_1}-1}.\frac{x^{ab}-1}{x^{abp}-1}.\frac{x^{ac}-1}{x^{acp}-1}.\frac{x^{bc}-1}{x^{bcp}-1}.\frac{x^{ap}-1}{x^a-1} \ldots,\]
where the first factor, being equal to \(x^{k_1(p-1)}+x^{k_1(p-2)}+\ldots+1\), will be of the form \(p(1+Pp)\), \(P\) being a series containing only positive powers of \(p\). Again,
\[\frac{x^{ab}-1}{(1+Qp)x^{ab}-1}=1+\frac{Qpx^{ab}}{1-x^{ab}}+\frac{Q^2p^2x^{2ab}}{(1+x^{ab})^2}\Sic{270}+\ldots=1+Q_1p\]
where \(Q_1\) is an infinite series containing positive powers only of \(p\) and \(x\).

\NFolio{S3}{325}In like manner \(\frac{x^{ap}-1}{x^a-1}=\frac{(1+Rp)x^a-1}{x^a-1}=1+R_1p\) where \(R_1\) (like \(R\)) is an infinite series of positive powers of \(p\) and \(x\), and so for each separate factor.

On multiplying the product of these infinite series by \(p(1+Pp)\), we shall necessarily obtain a finite series of the form \(p(1+Gp)\). Consequently, the cyclotomic function will divide by \(p\) but not by \(p^2\). And we might have used this method exclusively to have established the fact of the first power of \(p\), under the conditions presupposed, being a divisor of the function. This method serves also to establish directly that \emph{every} root of \(\chi_{k_1}x \equiv 0\) is a root of the congruence \(\chi_kx \equiv 0\) [mod. \(p\)]. And we thus see that the intrinsic divisor, when it exists, is a \(\tau(k_1)\)-fold divisor of the cyclotomic function.

When \(k\) is the index to a cyclotomic function, and \(k=k_1p^j\), where \(p\) is a prime not contained in \(k\Sic{271}\), let us agree to call \(k_1\) the sub-index to \(p\). Then, from what precedes, we may draw the conclusion that a cyclotomic function of the first species has never more than one intrinsic divisor, which, if it exists, is the greatest prime number contained in the index, but is such only in the case when diminished by unity, it contains its own sub-index, (a conclusion\Sic{272} necessarily satisfied when the index is a prime, for then its sub-index is unity), and, moreover, that the first power only of such intrinsic divisor, when it exists, is a divisor of the function.

It being true and capable of easy demonstration, that when a rational integer function contains, as a divisor, each of two numbers prime to one another, their product will also be a divisor of the function, it follows that any number, each of whose prime factors, diminished by unity, contains the index and also every such number multiplied by the highest prime number which is contained in the index (provided that when diminished by unity that prime contains its own sub-index) is a divisor of a cyclotomic function of the first species. This, as I have said, is only another name for that irreducible factor of a binomial \(x^k-1\) whose degree in \(x\) is the \emph{totient} of \(k\).

When the cyclotomic function of any species is made homogeneous by the introduction of a second variable \(y\), relatively prime to \(x\), it becomes a form, (in the technical sense of the word), and may then very conveniently be designated a \emph{cyclo-quantic.}

\emph{Title} 2. \emph{Cyclotomic Functions of the Second Species (Conjugate Class)}\Fn{When, in the matter comprehended under this title, by inadvertence, cyclotomic functions of the second species are spoken of without a qualification annexed, it is to be understood, in all cases, that only those of the conjugate class or, in other words, those whose roots are all real, are intended. For brevity I shall usually call this class of functions cyclotomics of the second \emph{sort.}}. I pass on to the theory of the divisors of the function which has for roots the sum of the binomial (\emph{zweigliedrig}) groups of the primitive roots of \(x^k-1\), \NFolio{S3}{326}or, in other words, all the distinct values, \(\frac{1}{2}\tau(k)\) in number, of \(2\cos\frac{2\lambda\pi}{k}\) where \(\lambda\) is any number less than \(\frac{1}{2}k\) and prime to \(k\).

Such a function, in which the coefficient of the highest power of the variable is supposed to be unity, I call a cyclotomic function, or simply a cyclotomic, of the second species and conjugate class to the index \(k\). It may be found most readily by dividing the corresponding one of the first species, whose variable say is \(x\), by \(x^{\frac{1}{2}\tau(k)}\), substituting \(u\) for \(x+\frac{1}{x}\), and applying for successive values of \(m\) the trigonometrical formula for expressing \(\cos m\theta\) in terms of powers of \(\cos\theta\), except when the index is a prime number, in which case the function in \(u\) is given more expeditiously at once by the well-known formula
\[\begin{aligned} &u^m+u^{m-1}-\frac{m-1}{1}u^{m-2}-\frac{m-2}{1}u^{m-3}+\frac{(m-2)(m-3)}{1.2}u^{m-4} \\ &+\frac{(m-3)(m-4)}{1.2}u^{m-5}-\ldots, \end{aligned}\]
which last coefficient, in the French edition of the \emph{Disq. Arith.}, 1807, it may be worth noting, is written erroneously \(\frac{(m-1)(m-4)}{1.2}\).

I have thought it would be useful and convenient for many of my readers to be able to see before them the functions of the two sorts, and I accordingly annex a table of their values for all indices up to 36 inclusive.

To the index 1 or 2, the cyclotomic of the second species has no existence. Those of the first species to the index 1 or 2, and of the second to the index 3, 4 or 6 are linear, and of course as forms, have no arithmetical properties, but contain every number as a divisor, linear forms being, as it were, the protoplasm out of which the higher forms are organized.

\Head{\emph{Table of Cyclotomic Functions of the first species and the conjugate class of the second species for all values of the index from} 1 \emph{to} 36 \emph{inclusive.}}
\begingroup\predisplaypenalty=10000\noindent \[
\]}\par\endgroup

A very good test (or, in most cases, pair of tests) of the correctness of the figures is to write \(u=\pm 2\)\Fn{And a further double test is given by taking \(u=0\), \(x=i\), as we ought to find \(\chi i=\pm i^{\frac{1}{2}\tau k}\psi 0\).} corresponding to \(x=\pm 1\) and see if the values for the same index agree. Our interest will presently be concentrated on the single entry in the right hand column, that which expresses the conjugate class of the second species of cyclotomic to the index 9, but the function for the neighbouring case of the index 8 is worthy of arresting the reader's attention for a moment, inasmuch as the general theory of cyclotomic divisors applied to it will be seen to supply an instantaneous proof that all prime \NFolio{S3}{328}numbers of the form \(8n \pm 1\), and no other prime numbers have 2 for a quadratic residue\Fn{So, under the third Title, it will be found that \(u^2+2\) is a \emph{non-conjugate} cyclotomic of the second species to the index 8, of which, according to the general cyclotomic law, the odd prime divisors are of the form \(8m+1\) or \(8m+3\).}.

It is hardly necessary to observe that, when the index is a prime number, it may be duplicated without affecting the character of either set of functions, the only effect produced thereby being the entirely unimportant one of a change in the sign of the variable.

The formula which I have employed for computing \(\cos n\theta\) is that which, beginning with the \emph{highest} power of \(\cos\theta\), admits of a uniform scheme of setting down the work, which is not the case when the series is started from the other end. It, and the series used for \(\frac{\sin\frac{p\theta}{2}}{\sin\frac{\theta}{2}}\), also required for my purposes, may be obtained by a much simpler method than any I have seen given in the text-books as follows.

In general, the denominator of \(\frac{1}{a_1-}\,\frac{1}{a_2-}\,\ldots\,\frac{1}{a_n}\), say the procumulant \([a_1, a_2, \ldots a_n] = A_0 - A_1 + A_2\) etc., where \(A_0\) is \(a_1.a_2.\ldots a_n\), \(A_1\) is the sum of the quotients of \(A_0\) by any pair of consecutive elements \(a_i.a_{i+1}\), \(A_2\) of the quotients of \(A_0\) by the product of any two such pairs as \(a_i.a_{i+1}.a_j.a_{j+1}\), and so on. If we call the \emph{number} of such quotients in \(A_i\), \(D_i n\), it is obvious that
\[D_{i+1}n = \Sigma_{t=0}^{t=n-2} D_i t.\]
Hence \(D_0 n = 1\), \(D_1 n = n-1\), \(D_2 n = (n-2)\frac{n-3}{2}\), \(D_3 n = \frac{(n-3)(n-4)(n-5)}{1.2.3}\), and so on.

On making \(a_1 = a_2 = \ldots = a_n = 2\cos\theta\), it will immediately be seen that the procumulant \([2\cos\theta, 2\cos\theta \ldots \text{ to } n \text{ terms}]\) expresses \(\frac{\sin(n+1)\theta}{\sin\theta}\), because, calling this \(u_n\), the equation in difference for finding it is
\[u_{n+1} = 2\cos\Sic{283} u_n - u_{n-1} \text{ and } u_0 = 1.\]
Consequently
\[\frac{\sin(n+1)\theta}{\sin\theta} = (2\cos\theta)^n - n(2\cos\theta)^{n-2} + \frac{(n-1)(n-2)}{2}\Sic{284}(2\cos\theta)^{n-4}\ldots.\]
Hence
\[\begin{aligned} 2\cos n\theta = 2\left(\frac{\sin(n+1)\theta}{\sin\theta} - \cos\theta\frac{\sin n\theta}{\sin\theta}\right) &= (2\cos\theta)^n - n(2\cos\theta)^{n-2} \\ &+ n\frac{n-3}{2}(2\cos\theta)^{n-4}\ldots. \end{aligned}\]
Also,
\[\begin{aligned} \frac{\sin\frac{2n+1}{2}\theta}{\sin\frac{\theta}{2}} = \frac{\sin(n+1)\theta}{\sin\theta} + \frac{\sin n\theta}{\sin\theta} &= (2\cos\theta)^n \\ &+ (2\cos\theta)^{n-1} - n(2\cos\theta)^{n-2} - (n-1)(2\cos\theta)^{n-4}\Sic{285} + \ldots.\FnM{en322} \end{aligned}\]\FnT{en322}{This expansion Gauss (\emph{Rech. Arith.}, Paris, 1757\Sic{286}, p. 431) suggests deriving by means of the exceedingly awkward and unmanageable process indicated by the formula \(\frac{\surd(1-\cos n\theta)}{1-\cos\theta}\Sic{287}\), \(\cos n\theta\) being previously supposed to be expanded in terms of powers of \(\cos\theta\). \emph{Quandoque bonus dormitat Homerus.}}

\NFolio{S3}{329}Writing \(u\) in place of \(2\cos\theta\) these are the two expansions which I have used to express \(x^n + \frac{1}{x^n}\) and \(\frac{x^{\frac{p-1}{2}} - x^{-\frac{p-1}{2}}}{x^{\frac{1}{2}} - x^{-\frac{1}{2}}}\Sic{288}\) in terms of powers of \(x + \frac{1}{x}\) in calculating the cyclotomics of the 2nd sort whose values are given in the preceding table.

Since \((x^{p-1}-1)(x^{p+1}-1) = x^{2p} - x^{p+1} - x^{p-1} + 1\), if, for convenience, we write \(x + \frac{1}{x} = u = 2\cos\theta\), it is evident that \(\cos p\theta - \cos\theta\), regarded as an algebraical function of \(\cos\theta\), will contain all the cyclotomic functions of the second species (conjugate class) whose indices are divisors of \(p-1\) or \(p+1\) and in addition to these \(\left(x - \frac{1}{x}\right)^2\) or \(u^2-4\) derived from the factor \(x^2-1\) which is common to \(x^{p-1}-1\) and \(x^{p+1}-1\), but does not give rise to a cyclotomic of this sort until it is squared; \(\cos p\theta - \cos\theta\) is thus a product exclusively of cyclotomics of the second sort.

It is well known that \(\cos p\theta - \cos\theta \equiv 0\) (mod. \(p\)) regarded as a congruence in \(\cos\theta\) has the \(p\) roots \(\cos\theta = 0,\penalty300  1,\penalty300  2,\penalty300  3,\penalty300  \ldots (p-1)\), \(p\) being supposed to be a prime number.

But more generally the congruence \(\cos p^j\theta - \cos p^{j-1}\theta \equiv 0\) mod. \(p^j\) has its full complement of \(p^j\) real roots---a theorem, this, which is the analogue of the theorem of Fermat extended to powers of prime numbers put under the form of affirming that \(x^{p^j} - x^{p^{j-1}} \equiv 0\) mod. \(p^j\) has its full complement of real roots; but, as I do not recall seeing the \emph{cosine} theorem for modulus \(p^j\) anywhere stated, and as it is wanted for the theory I am developing, and its truth is not obvious, I shall proceed to prove it. For greater simplicity of notation let us begin with the case where \(j = 2\). We have then
\[\begin{aligned} \cos p^2\theta = (\cos\theta)^{p^2} &- p^2\frac{p^2-1}{2}(\cos\theta)^{p^2-2}.(\sin\theta)^2 \\ &+ \frac{p^2(p^2-1)(p^2-2)(p^2-3)}{1.2.3.4}(\cos\theta)^{p^2-4}.(\sin\theta)^4\ldots \end{aligned}\]
and
\[\begin{aligned} \cos p\theta = (\cos\theta)^p &- p\frac{p-1}{2}(\cos\theta)^{p-2}.(\sin\theta)^2 \\ &+ \frac{p.(p-1)(p-2)(p-3)}{1.2.3.4}(\cos\theta)^{p-4}.(\sin\theta)^4\ldots \end{aligned}\]
where of course all the powers of \((\sin\theta)^2\) are regarded as functions of \(\cos\theta\). It will easily be recognized that every coefficient in the first series will be \NFolio{S3}{330}divisible by \(p^2\) with the exception of those terms in which a new multiple of \(p\) first makes its appearance among the factors of the denominator, which will lose one power of \(p\); the next coefficient to any such as last named taking up a new factor of \(p\) into the numerator, the fraction to which it belongs will recover the lost \(p\) and be again divisible by \(p^2\).

The difference, therefore, between the two series \emph{quâ mod.} \(p^2\) will be
\[\begin{aligned} &(\cos\theta)^{p^2} - (\cos\theta)^p \\ &+ \frac{p^2(p^2-1)\ldots(p^2-2p+1)}{1.2\ldots 2p}(\cos\theta)^{p^2-2p}.(\sin\theta)^{2p} - p\frac{p-1}{2}(\cos\theta)^{p-2}(\sin\theta)^2 \\ &+ \frac{p^2(p^2-1)\ldots(p^2-4p+1)}{1.2\ldots 4p}(\cos\theta)^{p^2-4p}.(\sin\theta)^{4p} \\ &\quad - \frac{p(p-1)(p-2)(p-3)}{1.2.3.4}(\cos\theta)^{p-4}(\sin\theta)^4 \\ &\ldots \end{aligned}\]

It may be shown that every pair of terms in the above is divisible by \(p^2\) for all real values of \(\cos\theta\).

(1) \((\cos\theta)^{p^2} - (\cos\theta)^p\) contains \(p^2\) by Fermat's extended theorem.

(2) \emph{Quâ} \(p\), \((\cos\theta)^{p^2-2p} \equiv (\cos\theta)^{p-2}\) and \((\sin\theta)^{2p} \equiv (\sin\theta)^2\).

Hence \emph{quâ} \(p^2\), the sum of the second pair of terms
\[\begin{aligned} &\equiv p\frac{p-1}{2}\left\{\frac{(p+1)(p-2)(p-3)\ldots(p^2-2p+1)}{2.3\ldots(2p-1)}\Sic{289} - 1\right\} \equiv 0 \\ &\equiv p\frac{p-1}{2}\left\{\frac{2.3\ldots(2p-1)}{2.3\ldots(2p-1)} - 1\right\} \equiv 0. \end{aligned}\]

(3) \emph{Quâ} \(p\), inasmuch as
\[p^2-5p+4 = (p-1)(p-4), \quad (\cos\theta)^{p^2-4p} \equiv (\cos\theta)^{p-4} \text{ and } (\sin\theta)^{4p} \equiv (\sin\theta)^4.\]
Also,
\[p^n\Sic{290}-1 \equiv p-1, \quad p^2-2 \equiv p-2 \text{ and } p^2-3 \equiv p-3.\]
Hence the sum of the 3rd pair of terms \emph{quâ} \(p^2\)
\[\equiv \frac{p(p-1)(p-2)(p-3)}{1.2.3.4}\left\{\frac{(p^2-4)(p^2-5)\ldots(p^2-4p+1)}{4.5\ldots(4p-1)}\Sic{291}\right\} \equiv 0.\]
And so each pair of terms may be proved to be congruous to zero \emph{quâ} \(p^2\).

The same form of demonstration may be shown to apply to the case of the modulus \(p^j\)\Fn{The reader will please bear in mind that in the expansion of \((a+b)^{p^j}\) the number of coefficients in which \(p\) enters to the power \(j\), \(j-1\), \ldots\ 2, 1, 0 respectively is \(p^j-p^{j-1}\), \(p^{j-1}-p^{j-2}\), \ldots\ \(p^2-p\), \(p-1\), 2.}, and we may regard as proved the important theorem that \(\cos p^j\theta - \cos p^{j-1}\theta \equiv 0\) [mod. \(p^j\)] contains the maximum number of roots \(p\Sic{292}\). It follows that \(\cos p\theta - \cos\theta \equiv 0\) mod. \(p^j\) will contain \(p\) distinct roots. For, if we make \(\theta = p^{j-1}\phi\), the congruence becomes \(\cos p^j\phi - \cos p^{j-1}\phi \equiv 0\) mod. \(p^j\), \NFolio{S3}{331}which has \(p^j\) roots. These roots will separate into \(p\) groups of \(p^{j-1}\) each, such\Sic{293} \(\cos(p^{j-1}\phi)\) will be the same for all the \((\cos\phi)\)'s in the same group, but different (\emph{quâ} mod. \(p^j\)) for any two belonging to distinct groups. For if \(\cos\phi_1\) be one of the values regarded as given, and \(\cos(p^{j-1}\phi_2) \equiv \cos(p^{j-1}\phi_1)\) mod. \(p^j\),
\[\left.\begin{aligned} &\cos(p^{j-1}\phi_2) \equiv \cos\phi_2 \\ \text{and } &\cos(p^{j-1}\phi_1) \equiv \cos\phi_1 \end{aligned}\right\} \text{ mod. } p.\]
If, then, we form the series
\[\cos\phi_1, \cos\phi_1+p, \cos\phi_1+2p, \ldots \cos\phi_1+(p^{j-1}-1)p,\]
all the values of \(\cos\phi_2\) must be included among the terms of this series. Conversely, if we make \(\cos\phi_2 = \cos\phi_1 + \lambda p\), we shall have
\[\cos p^{j-1}\phi_2 - \cos p^{j-1}\phi_1 \equiv 0 \text{ mod. } p^j.\]
For, writing \(q\) for \(p^{j-1}\),
\[\cos q\phi_2 = (\cos\phi_2)^q - q\frac{q-1}{2}(\cos\phi_2)^{q-2}.(\sin\phi_2)^2 + \ldots.\]

If in this development we take the term containing \((\cos\phi_2)^{q-2t}.(\sin\phi_2)^{2t}\), its coefficient will contain \(q\), except in the case where \(t\) contains \(p^i\), in which case the coefficient will contain \(\frac{q}{p^i}\) but not \(q\), and the index of \((\cos\phi_2)\) and \((\sin\phi_2)^2\) will each contain \(p^i\). Hence, since \(\cos\phi_2 = \cos\phi_1 + \lambda p\), and consequently \((\sin\phi_2)^2\) is of the form \((\sin\phi_1)^2 + \Delta p\), it follows that the difference between this term and the corresponding one in the development of \(\cos q\phi_1\) will in the one case contain \(qp\) and in the other \(\frac{q}{p^i}p^{i+1}\), in either case therefore it contains \(p.q\), that is, \(p^j\), and consequently making \(\cos\phi_2\) equal to any of the \(p^{j-1}\) terms of the series, we shall have \(\cos(p^{j-1}\phi_2) \equiv \cos(p^{j-1}\phi_1)\) mod. \(p^j\) as was to be shown. Hence \(\cos p\theta - \cos\theta \equiv 0\) mod. \(p^j\) will have \(p\) real roots.

Again no algebraical factor of \(\cos p\theta - \cos\theta\) can have a \emph{superfluity} of real roots \emph{quâ} mod. \(p^j\), for if it had then by the same reasoning as applied to the cyclotomics of the first species, it would be necessary for \(p\) to be contained in the discriminant of \(\cos p\theta - \cos\theta\) regarded as a function of \(\cos\theta\), but \emph{quâ} mod. \(p\), this is the same as the discriminant of \((\cos\theta)^p - \cos\theta\) in regard to \(\cos\theta\) or of \(x^p - x\) in regard to \(x\) which is the discriminant of \(x^{p-1}-1\) multiplied by the squared resultant of \(x\) and \(x^{p-1}-1\), and is therefore a power of \((p-1)\). Hence every algebraical factor of \(\cos p\theta - \cos\theta\) \emph{quâ mod.} \(p^j\) contains \emph{its full quota} of real roots, that is, as many roots as there are units in its degree.

If then \(p = mk + \epsilon\), where \(\epsilon = \pm 1\), since \(\cos p\theta - \cos\theta\) will contain the cyclotomic of the second sort to the index \(k\), such cyclotomic equivalented to zero [mod. \(p^j\)] will have all its roots real, so that \((mk \pm 1)^j\) will be a \(\frac{1}{2}\tau(k)\)-fold divisor of such function.

\NFolio{S3}{332}As in the case of cyclotomics of the 1st species we may separate the divisors of those of the 2nd sort into intrinsic and extrinsic, according as they are or are not divisors of the index.

First, as regards the extrinsic divisors, we may prove that no other prime numbers except those of the form \(k\Sic{294} \pm 1\) can be divisors of the 2nd species of cyclotomics to the index \(k\).

To show this I proceed as follows: \(\psi_k u\) is contained algebraically in \(\frac{\sin\frac{k}{2}\theta}{\sin\frac{\theta}{2}}\), and \emph{à fortiori} in its square, that is, in \(\frac{1-\cos k\theta}{1-\cos\theta}\), so that if \(2\cos\theta\) is a value of \(u\), which makes \(\psi_k u\) contain \(p\),
\[\cos k\theta \equiv 1 \text{ mod. } p,\]
but also \(\cos p\theta \equiv \cos\theta\) mod. \(p\), and if \(\frac{\sin p\theta}{\sin\theta} \equiv a+bp\),
\[1 = (\cos\theta)^2 + a^2(1-\cos\theta)^2\Sic{295} + cp,\]
and \((1-a^2)(1-\cos\theta)^2\Sic{296} = cp\), and, therefore, \(a = \pm 1\) mod. \(p\), for \(\frac{1-\cos k\theta}{1-\cos\theta}\) does not contain \((1-\cos\theta)\), and if \((1-\cos k\theta)\) contains \(1-(\cos\theta)^2\), which is only the case when \(k\) is even, \(\frac{1-\cos k\theta}{1-(\cos\theta)^2}\), does not contain either \(1-\cos\theta\) or \(1+\cos\theta\), and, therefore, \(\psi_k u\), which, in that case, is contained in \(\frac{1-\cos k\theta}{1-(\cos\theta)^2}\), will not contain either \(1-\cos\theta\) or \(1+\cos\theta\).

Hence \(1-(\cos\theta)^2\) is not zero, and, consequently, \(a \equiv \pm 1\), and, therefore, \(\frac{\sin p\theta}{\sin\theta} \equiv \pm 1\) mod. \(p\).

Hence, either
\[\left.\begin{aligned} &\cos(p-1)\theta = \cos p\theta.\cos\theta + \frac{\sin p\theta}{\sin\theta}(\sin\theta)^2 \equiv (\cos\theta)^2 + (\sin\theta)^2 \equiv 1 \\ &\text{or} \\ &\cos(p+1)\theta = \cos p\theta.\cos\theta - \frac{\sin p\theta}{\sin\theta}(\sin\theta)^2 \equiv (\cos\theta)^2 + (\sin\theta)^2 \equiv 1 \end{aligned}\right\} \text{ mod. } p,\]
and writing \(\epsilon = \pm 1\), we must have
\[\cos(p-\epsilon)\theta \equiv 1 \text{ mod. } p.\]
If possible, let \((p-\epsilon)\) not contain \(k\), and \(\delta\) (less than \(k\)) be the greatest common measure of \(k\) and \((p-\epsilon)\).

Let \(\lambda(p-\epsilon) - \mu k = \delta\). Then
\[\left.\begin{aligned} &\cos\lambda(p-\epsilon)\theta \equiv 1 & &\frac{\sin\lambda(p-\epsilon)\theta}{\sin\theta} \equiv 0 \\ &\cos\mu k\theta \equiv 1 & &\frac{\sin\mu k\theta}{\sin\theta} \equiv 0 \end{aligned}\right\} \text{ mod. } p.\] \NFolio{S3}{333}Hence \(\cos\delta\theta \equiv 1\) mod. \(p\), and, consequently, the resultant of \(\psi_k u\) and \(\cos\delta\theta - 1\) in respect to \(\cos\theta\) must contain \(p\). But \(\psi_k u\), when \(\delta\) is any divisor of \(k\) other than \(k\) itself, is an algebraical factor of \(\frac{\cos k\theta-1}{\cos\delta\theta-1}\) \emph{à fortiori}, therefore, the resultant of this last named function of \(\cos\theta\) and of \(\cos\delta\theta-1\) must contain \(p\).

This resultant will be the product of the values of \(\frac{\cos k\theta-1}{\cos\delta\theta-1}\) for every root of \(\cos\delta\theta-1\), it is therefore the \(\delta\)th power of the value of the vanishing fraction \(\frac{\cos\mu\phi-1}{\cos\phi-1}\) \(\left[\text{where } \mu = \frac{k}{\delta}\right]\) when \(\cos\phi = 1\), that is, of \(\left(\frac{\sin\frac{\mu}{2}\phi}{\sin\frac{\phi}{2}}\right)^2\) when \(\phi = 0\). The resultant is, therefore, \(\left(\frac{k}{\delta}\right)^{2\delta}\), which cannot contain \(p\), since, by hypothesis, \(p\) is not contained in \(k\). Hence \(p-\epsilon = mk\), or \(p = mk \pm 1\). So that, for the extrinsic divisors, the law, both as regards what numbers are and what are not such divisors, is precisely the same as for the cyclotomics of the first species, except that \(mk \pm 1\) takes the place of \(mk+1\).

Next, for the intrinsic divisors. Suppose \(p\) to be any such, and that \(k = k_1p^j\), where \(k_1\) is prime to \(p\). Then \(p\) is a divisor of \(\cos k_1p^j\theta - 1\), and, therefore, by what has been shown, must be of the form \(mk_1 \pm 1\), unless \((\cos p^j\theta - 1)\) contains \(p\), in which case, since
\[\cos p^j\theta = (\cos p^j\theta - \cos p^{j-1}\theta) + (\cos p^{j-1}\theta - \cos p^{j-2}\theta) + \ldots + \cos\theta,\]
\(\cos\theta - 1\) must contain \(p\), and, consequently, \(p\) must be a divisor of \(\psi_k 2\), that is, of \(\chi_k 1\), which we have seen is equal to 1, except when \(k_1 = 1\). Hence, \(p\) must be of the form \(mk_1 \pm 1\). To show the converse, that when \(k = k_1p^j\) and \(p = mk_1 \pm 1\), \(p\) will be a divisor of \(\psi_k u\). Taking, first, the case of \(k_1 = 1\) or \(k = p^j\), \(\psi_k u\), for \(u = 2\) will be equal to \(\chi_k 1\), which, as we have seen, will divide by \(p\), and not by \(p^2\).

To ascertain if there is any other value of \(u\) which will make the function divisible by \(p\), I observe that, for this case, \((\psi_k u)^2 = \frac{\cos p^j\theta-1}{\cos p^{j-1}\theta-1}\), which is of the form \(\frac{\cos\theta-1+Lp}{\cos\theta-1+lp}\), and if this function contains \(p\), we must obviously have \(\cos\theta \equiv 1\) mod. \(p\).

Proceeding to the more general case where \(k = k_1p^j\) and \(k_1\) is other than unity, taking as I did for the first species the specimen case \(k = k_1p\), \(k_1 = abc\), \(p = mk_1 \pm 1\), we shall have
\[\begin{aligned} &(\psi_k u)\Sic{297} = \\ &\frac{(\cos abcp\theta-1)(\cos ab\theta-1)(\cos ac\theta-1)(\cos bc\theta-1)(\cos ap\theta-1)(\cos bp\theta-1)(\cos cp\theta-1)(\cos\theta-1)}{(\cos abc\theta-1)(\cos abp\theta-1)(\cos acp\theta-1)(\cos bcp\theta-1)(\cos a\theta-1)(\cos b\theta-1)(\cos c\theta-1)}\Sic{298} \end{aligned}\]

\NFolio{S3}{334}If, now, \(\cos k_1\theta - 1 = 0\), and we suppose \(\cos\theta\) to be a root of \(\psi_k\Sic{299} u = 0\), \(\cos p\theta = \cos(\pm\theta) = \cos\theta\), \((\psi_k u)^2\) becomes equal to \(\frac{\cos pk_1\theta-1}{\cos k_1\theta-1} = p\Sic{300}\), and paying no attention to the algebraical sign which is immaterial to our object, we shall have \(\psi_k u = p\), and the resultant of \(\psi_{k_1}u\) and \(\chi_k\Sic{301} u\) will be \(p^{\frac{1}{2}\tau k_1}\), and, consequently, since \(\chi_{k_1}u \equiv 0\) mod. \(p\) has all its roots real, one of them, at all events, will belong to \(\chi_k u \equiv 0\) mod. \(p\), and precisely in like manner, as in the case for cyclotomics of the 1st species, it may be shown that this reasoning ceases to apply if \(\cos\theta\), although satisfying \(\cos k_1\theta - 1 = 0\), does not satisfy \(\chi_{k_1}u = 0\), in which case the resultant, instead of being a power of \(p\), would become unity, so that the value of \(\cos\theta\), satisfying \(\cos k_1\theta - 1 \equiv 0\) mod. \(p\), could not be a congruence root of \(\chi_k u \equiv 0\) mod. \(p\). Finally, as for the case of the 1st species, it may be shown that \emph{every} congruence root of \(\chi_{k_1}u \equiv 0\) [when \(k = k_1p^j\) and \(p = mk_1 \pm 1\)] will satisfy the congruence \(\chi_k u \equiv 0\) mod. \(p\), and that only \(p\), and not \(p^2\), will be a divisor of \(\chi_k u\), subject, however, to an exception for the case of \(p = 2\), when \(k = 2\) or \(k = 4\), and also for the case of \(p = 2\) and \(p = 3\) when \(k = 6\)\Fn{I may probably show this in full in a future note. But since the vast and dazzling theory for cyclotomics of all species, with an indefinite number of classes to each species, has loomed into view, I must confess to a certain feeling of impatience as regards working out these small details for a single class of a single species. The inordinately augmented amplitude of the subject calls for some broader method of treatment.}. As regards these intrinsic divisors, it is clear that any root\Sic{302} must be the highest prime factor of the index unless its sub-index is 3, in which case it may be 2. It is obvious, then, that except the index is 6 or 12, the second cyclotomic function can have only one intrinsic divisor. When the index is 6, the function is simply \(u-1\), and contains of course \emph{every power} of 2 and 3, as well as every power of \(6i \pm 1\) as a divisor.

Leaving out of consideration the three known cyclotomics, whose indices are 3, 4, 6, and the one just referred to, \(u^2-3\), whose index is 12, we may combine the results obtained into the statement that any number, each of whose factors, diminished or increased by unity, contains the index, and any such number, multiplied by the highest prime number in the index, provided that that number, when increased or diminished by unity, contains its sub-index, and no other numbers but such as satisfy one or the other of these two descriptions, will be a divisor of a non-linear cyclotomic function of the conjugate class of the second species whose index is other than 12. As regards the index 12, any number, whose factors are all of the form \(12m \pm 1\), as also the double, treble and sextuple of any such number, will be a divisor of the function.

By way of example let us consider the indices 15, 21, 35.
\[\begin{aligned} &\chi_{15}x \text{ will contain neither 3 nor 5,} & &\psi_{15}x \text{ will contain 5 but not 3.} \\ &\chi_{21}x \text{ will contain 7 but not 3,} & &\psi_{21}x \text{ will contain 7 but not 3.} \\ &\chi_{35}x \text{ will contain neither 5 nor 7,} & &\psi_{35}x \text{ will contain neither 5 nor 7.} \end{aligned}\]

\NFolio{S3}{335}To find a value of \(x\) which makes \(\psi_{15}x\) contain 5, write \(\psi_3 u = u+1 \equiv 0\) mod. 5, then \(u \equiv -1\).

To find values of \(x\) which make \(\psi_{21}x\) contain 7, write \(u+1 \equiv 0\) mod. 7, then \(u \equiv 6\); and to find values of \(x\) which make \(\chi_{21}x\) contain 7, write \(x^2+x+1 \equiv 0\) mod. 7, then \(x \equiv 2\) or \(x \equiv 4\).

On turning to the table p. \EdPage{\Pp{S3-327}{327}} it will be seen that
\[\begin{aligned} &\psi_{15}(-1) = 1+1-4-4+1 = -5; \\ &\psi_{21}(-1) = 1+1-6-6+8+8+1 = 7, \\ &\left.\begin{aligned} \psi_{21}\Sic{303}2 = 4096&+512+64+8+1 \\ -2048&-256-16-2 \end{aligned}\right\} = 4681-2322 = 2359 = 7.(16.21+1), \end{aligned}\]
and of course since \(\chi_{21}x^2\) contains \(\chi_{21}x\) as an algebraical factor, \(\chi_{21}4\) will also contain the intrinsic divisor 7 on the general principle that if \(\lambda\) be any number prime to \(k\), \(\chi_k x^\lambda\) must contain \(\chi_k x\) as an algebraical factor, as admits of easy demonstration.

Also \(\psi_{21}6 \equiv \psi_{21}\left(2+\frac{1}{2}\right) \equiv \chi_{21}2\) [mod. 7] will also contain 7. Lastly, to mod. 5, for \(x = 0,\penalty300  1,\penalty300  2,\penalty300  3,\penalty300  4\)
\[\chi_{35}(x) \equiv 1, 1, 1, 1, 1; \quad \psi_{35}(x) \equiv 1, 1, 1, 1, 1;\]
and to mod. 7, for \(x = 0,\penalty300  1,\penalty300  2,\penalty300  3,\penalty300  4,\penalty300  5,\penalty300  6\),
\[\chi_{35}(x) \equiv 1, 1, 1, 1, 1, 1, 1; \quad \psi_{35}(x) \equiv 1, 2, 1, 3, 3, 1, 2;\]
so that neither 5 nor 7 is a divisor of either function to index 35.

\emph{Title} 3. \emph{On Cyclotomic Functions of Any Species and Class.} The cyclotomic functions, called by me, of the second \emph{sort} or conjugate class of the second species discussed under the preceding title, constitute the leading class of a much more general kind of binomial (\emph{zweigliedrig}) cyclotomics, which it would mislead were I to suppress all allusion to.

Suppose \(k\) to contain \(\theta\) distinct odd prime factors, then we know that the number of square roots of unity to the modulus \(k\) is \(2^\theta\), except when \(k\) is divisible by 4, in which case it is \(2^{\theta+1}\), or \(2^{\theta+2}\), according as \(\frac{k}{8}\) is fractional or integer, or, setting apart unity, the number remaining is \(2^\theta-1\), \(2^{\theta+1}-1\), \(2^{\theta+2}-1\) in the three cases respectively. Let \(\surd 1\) (one of the totitives to \(k\)) denote any \emph{specific one} of these square roots. Then, if we call \(\rho\) any primary \(k\)th root of unity and make \(x = \rho + \rho^{\surd 1}\), we shall obtain a completely integer function of the degree \(\frac{1}{2}\tau k\) in \(x\), which may be called a binomial cyclotomic. When \(k\) is divisible by 4, one value of \(\surd 1\) will be \(\frac{k}{2}+1\), and the value of \(\rho + \rho^{1+\frac{k}{2}}\) being zero, the cyclotomic function that ought to be, degenerates \NFolio{S3}{336}into a power of \(x\). Hence, when \(k\) is not divisible by 4, the number of binomial cyclotomics is \(2^\theta-1\), when it is divisible by 4, \(2^{\theta+1}-2\), or the double of the former value, and when by 8, \(2^{\theta+2}-2\).

All these binomial cyclotomics will be found to possess similar properties to those which have been demonstrated under Title 2 concerning their leading class, as the annexed examples will serve to demonstrate, where the odd prime extrinsic factors it will be seen are of the form \(mk+1\) or \(mk+\surd 1\); that is to say, in respect to the index, are congruous to one or the other of the \emph{primordinal} totitives 1 and \(\surd 1\) where the latter quantity has a definite value for each of the cyclotomics in question.

Thus, suppose \(k = 15\), the square roots of unity (\emph{quâ} 15) are \(\pm 1\), \(\pm 4\). Let \(\surd 1 = 4\), and make \(x = \rho+\rho^4\), then it will be found that \(x^4-x^3+2x^2+x+1\) will contain the four roots of \(x\) and all the odd prime divisors of this function are of the form \(15m+1, 4\).

Or, again, let \(\alpha\Sic{304} = \rho+\rho^{11}\), then it will be found that \(x\) is a root of the function \(x^4+x^3+x^2+x+1\), the prime factors of which, other than 5, are of the form \(15m+1, 11\), which is, in effect, the same as the form \(5m+1\).

Again, let \(k = 20\). The values of \(\surd 1\) [mod. 20] are \(\pm 1\), \(\pm 9\). If we were to put \(x = \rho+\rho^{11}\), its value would be zero, but writing \(x = \rho+\rho^9\), we shall find it will be the root of \(x^4+3x^2+1\), all the prime factors of which, other than the intrinsic one 5, are of the form \(20m+1, 9\)\Fn{If \(k = 8\) and we take \(x = \rho+\rho^3\) it will be a root of \(x^2+2\) of which the odd extrinsic factors will be of the form \(8m+1, 3\).}.

We may now proceed to generalize these results by considering cyclotomics of every possible numerosity of grouping for a given index, and of every possible order of conjunction for a given numerosity---in a word, we are brought face to face with the most general theory of \(\nu\)-nomial cyclotomic functions\Fn{All the species with their several classes here referred to form but a single genus of cyclotomic functions. The second genus will arise from the subdivision of groups into smaller groups and so on continually.}.

I have accordingly calculated cyclotomic functions for the cases following:
\[
\]

\NFolio{S3}{337}Understanding by the “totitives” of \(k\) the numbers less than \(k\) and prime to it, these totitives may be arranged in (among others) the natural groups hereunder written.
\[%
\]

\NFolio{S3}{338}To save space, I omit the groupings to \(k = 33\).

If, in any of the above tables, we call the totitives of the several rows,
\[%
\]
and if \(\rho\) be a primitive root of \(x^k-1\), and we write \(R_\theta = \rho^{\tau_{\theta,1}} + \rho^{\tau_{\theta,2}} + \ldots \rho^{\tau_{\theta,\nu}}\), \(R_1\), \(R_2\), \(\ldots\) \(R_\mu\) will be the roots of a cyclotomic of the \(\nu\)th species to the index \(k\), or, as we may say, the index \(k\) and \emph{nome} \(\nu\).

The values of the cyclotomic functions may be found most easily by calculating all the values of \(\sigma_i\) (the sum of the \(i\)th powers of its roots), from \(i = 1\) to \(i = \mu\) where \(\mu = \frac{\tau(k)}{\nu}\).

The value of \(X_{k,\nu}\) will then be the sum of the terms not containing negative powers of \(x\) in the development of \(x^\mu\left\{e^{-\frac{\sigma_1}{x}-\frac{\sigma_2}{2x^2}-\ldots-\frac{\sigma_\mu}{\mu x^\mu}}\right\}\).

It will, of course, be recognized that the first row of numbers (the primordinal totitives, as we may term them) in any of the foregoing natural schemes of decomposition of the \(k\)th primitive roots of unity into groups are \(\nu\)th roots (not necessarily comprising any primitive root) of unity in respect to the index \(k\) as modulus.

The values of the cyclotomics are exhibited in the annexed table.
\[\begin{array}{ccll} \text{Index} & \text{Nome} & \text{Cyclotomic function} & \text{Primordinal Totitives} \\ 15 & 4 & x^2-x-1 & 1, 4, 11, 14 \\ 21 & 3 & x^4-x^3-x^2-2x+4 & 1, 4, 6\Sic{308} \\ \text{„} & 4 & x^3-x^2-2x+1 & 1, 8, 13, 20 \\ \text{„} & 6 & x^2-x-5 & 1, 4, 5, 16, 17, 20 \\ 26 & 3 & x^4-x^3+2x^2+4x+3 & 1, 3, 9 \\ \text{„} & 4 & x^3-x^2-4x-1 & 1, 5, 21, 25 \\ 28 & 3 & x^4-3x^2+4 & 1, 9, 25 \\ \text{„} & 6 & x^2-7 & 1, 3, 9, 19, 25, 27 \\ 25 & 4 & x^5-10x^3+5x^2+10x+1 & 1, 7, 18, 24 \\ 33 & 4 & x^5-x^4-4x^3+3x^2+3x-1\FnM{en323} & \pm 1, \pm 10 \\ \text{„} & 5 & x^4-x^3-2x^2-3x+9 & 1, -2, 4, -8, 16 \\ \text{„} & 10 & x^2-x-8 & \pm 1, \pm 2, \pm 4, \pm 8, \pm 16 \end{array}\]\FnT{en323}{The values of \(\sigma_2\), \(\sigma_3\), \(\sigma_4\), \(\sigma_5\) in this case follow the noticeable progression 9, 4, 25, 16.}

In each of the above cases calling the index \(k\), its totient \(\mu\nu\), the nome \(\nu\) and the primordinal totitives \(\theta_1\), \(\theta_2 \ldots \theta_\nu\) it will be found that all the \emph{odd} extrinsic prime number divisors (that is, primes dividing the function but not its index) are of the form \(mk+\theta_1\), \(\theta_2\), \(\ldots\) \(\theta_\nu\).

\NFolio{S3}{339}Here, for the present, I must be content to leave this great theory, or I should be in danger of never finding my way back from it to the original object of the memoir which, although its parent, it transcends in importance; for Bachmann's work, as it seems to me, gives proof, that Cyclotomy is to be regarded not as an incidental application, but as the natural and inherent centre and core of the arithmetic of the future.

\Head{\emph{Remark on the intrinsic divisors of cyclotomic functions of the} 1st \emph{species.}}
It has been seen that if \(k = \frac{p-1}{m}p^{j-1} = k_1p^{j-1}\), \(\chi_k x \equiv 0\) \emph{mod.} \(p^j\) has all its roots the same as those of \(\chi_{k_1}x \equiv 0\) mod. \(p\) and does not contain \(p^2\). If, then, we make \(j\) successively \(0, 1, 2 \ldots j-1\) it will follow that
\[\chi_{k_1}, \chi_{k_1p}, \chi_{k_1p^2}, \ldots \chi_{k_1p^{j-1}}\]
will each contain \(p\), but only in the first power for the same \(\tau k_1\) values of \(x\). Hence \(x^{\frac{(p-1)p^{j-1}}{m}}-1\), which contains all the above written cyclotomics, will contain \(p^j\), so that \(x^{\frac{\tau p^j}{m}}-1 \equiv 0\) mod. \(p^j\) will have \(\tau\left(\frac{p-1}{m}\right)\) primitive roots, and it is easy to see that \(x^{\frac{k}{n}}-1\) will not have any congruence root in common with \(x^{k_1}-1\) in respect to the modulus \(p^j\).

The theory of intrinsic divisors, it will thus be seen, contains within itself the whole theory of primitive roots, which I notice because it induces me to withdraw the remark made in a previous footnote that the exact determination of the properties of the intrinsic cyclotomic divisors is a matter of comparatively small importance.

\Head{\textsc{Notes to Proem.}}
\Head{1. \emph{On the rational in- and- exscribed triangle to the cubic curve} \(x^3-3xy^2-y^3+3z^3 = 0\).}
In the proem it was, under another form of expression, intimated in advance of what will be shown in the second section of this chapter, that the curve \(x^3+y^3+Az^3 = 0\) has a correspondence with the curve
\[x^3-3xy^2-y^3+3Az^3 = 0,\]
of such a kind that whenever the second equation has a rational solution, the same must be true of the first, so that, for example, on making \(A = 1\), the solubility of \(x^3-3xy^2-y^3+3z^3 = 0\) in integers implies the like of the equation \(x^3+y^3+z^3 = 0\). Hence it might, at first sight, be rashly inferred (which is what happened to me when writing the 2nd footnote to page \EdPage{\Pp{S3-316}{316}} from a sick bed) that since a cube number cannot be broken up into the sum of two others, the former of these last written equations is insoluble in \NFolio{S3}{340}integers. But the fact stares one in the face that it has three solutions in integers, namely,
\[\begin{aligned} &x : y : z :: 1 : 1 : 1 \\ &x : y : z :: -2 : 1 : 1 \\ &x : y : z :: 1 : -2 : 1. \end{aligned}\]

In general, (except at points of inflexion or at points whose \(i\)th tangentials are points of inflexion\Fn{Thus we have the following distinction of cases as regards the algebraically rational derivatives of any point on a cubic curve: (1) An infinite succession of links. (2) A finite open chain reducing in the case of inflexions to a single point. (3) A closed chain with a finite number of links.}), one rational point in a cubic gives rise to an infinite series of rational derivatives, but in this case the three points \(1:1:1\), \(-2:1:1\), \(1:-2:1\) are the angles of a triangle in- and- exscribed to the curve \(x^3-3xy^2-y^3+3z^3\), and are the only rational points on the curve. Each of them is its own third tangential, so that, at any one of the three, an infinite number of cubic curves can be made to pass having plethoric, or, so to say, pluperfect contact with each other (9-point contact) and accordingly will not intersect each other in any other point.

To these three points will be found to correspond (as will presently be shown in § 2) points for which \(x\) or \(y\) is zero in the curve \(x^3+y^3+z^3 = 0\). This perfectly explains the seeming paradox.

The sides of the rational in- and- exscribed triangle are easily seen to be \(y-z = 0\), \(x+y+z = 0\), \(x-z = 0\).

In general, if any cubic be thrown into the form \(x^2y+y^2z+z^2x+\lambda xyz\), it will obviously be in- and- exscribed to the triangle \(x\), \(y\), \(z\)\Fn{For \(x\) will touch the cubic at \(x\), \(y\); \(y\) at \(y\), \(z\); \(z\) at \(z\), \(x\).}. In the present instance, if we write \(x-z = u\), \(y-z = v\), \(x+y+z = -w\), it will be found that the curve \(x^3-3xy^2-y^3+3z^3\) becomes simply \(uv^2+vw^2+wu^2\), of which the Hessian is the three straight lines \(u^3+v^3+w^3-3uvw\). If we take the sides of an equilateral triangle whose area is \(\frac{1}{2}\Delta\) for the axes of \(u\), \(v\), \(w\), we shall have \(u+v+w = \Delta\), and the three real points of inflexion being in the line \(u+v+w\), will pass off to infinity, so that the curve will possess three infinite branches. Writing \(\omega = \frac{2\pi}{9}\), each asymptote will cut the sides of the angles of reference in three pairs of segments abutting at the several angles, such that the ratio to each other of the segments in the several pairs, taken in regular order, will be (for the three asymptotes respectively),
\[\begin{matrix} \frac{\cos\omega}{\cos 2\omega}, & \frac{\cos 2\omega}{\cos 4\omega}, & \frac{\cos 4\omega}{\cos\omega}, \\ \frac{\cos 2\omega}{\cos 4\omega}, & \frac{\cos 4\omega}{\cos\omega}, & \frac{\cos\omega}{\cos 2\omega}, \\ \frac{\cos 4\omega}{\cos\omega}, & \frac{\cos\omega}{\cos 2\omega}, & \frac{\cos 2\omega}{\cos\omega}\Sic{309}. \end{matrix}\]

\NFolio{S3}{341}These ratios, of course, remain the same, for the conjugate cubic \(u^2v+v^2w+w^2u\), except that the order of the readings has to be reversed.

According to my departed friend, (of cherished memory), Otto Hesse's dictum, I suppose it may almost be taken for granted without proof, which would obviously be easy, that the two sets of real asymptotes for the conjugate cubics will envelop one and the same conic.

In a future excursus I propose to demonstrate the existence of an infinite number of polygons in- and- exscribable about any given cubic, and to determine the number of such polygons for any existent number of sides. Since \(wv^2+vu^2+uw^2 = 0\) is equivalent to \((2uw+v^2)^2+(4u^3v-v^4) = 0\), we are able to deduce, from the fact that one cube cannot be the sum of two others, the theorem that the equation \(v^4-4u^3v = t^2\) has no solution in integers\Fn{Suppose the equation \(u^2v+v^2w+w^2u = 0\) is resoluble in non-zero integers. We may regard \(u\), \(v\), \(w\) as having no common measure, as any such, if it existed, could be driven out of the equation by division. Suppose \(p\) to be any prime number entering exactly \(\alpha\) times into \(u\) and \(\beta\) times into \(v\); then writing \(u = p^\alpha u_1\), \(v = p^\beta v_1\), since \(w^2u\) contains \(p^\alpha\), and \(v^2w\), \(p^{2\beta}\), we must have \(\alpha = 2\beta\) and \(p^{3\beta}u_1^2v_1+v_1^2w+w^2u_1 = 0\), and proceeding similarly with each prime common measure of \(u\), \(v\), of \(v\), \(w\) and of \(w\), \(u\), it is obvious that, calling the greatest common measure of these three pairs \(\delta\), \(\epsilon\), \(\theta\), we must have \(\delta^3u'^2v'+\epsilon^3v'^2w'+\theta^3w'^2u' = 0\), where \(u'\), \(v'\), \(w'\) have no two of them any common measure. Hence, apart from algebraical sign \(u'\), \(v'\), \(w'\) must be each of them unity, and the above equation may be written \(\delta_1^3+\epsilon_1^3+\theta_1^3 = 0\), the same in form as that which gave birth to the equation \(\xi^3-3\xi\eta^2+\eta^3\Sic{310} = 0\), of which \(u^2v+v^2w+w^2u = 0\) is a transformation. It is worthy also of remark that the two equations \(u^2v+v^2w+w^2u = 0\) and \(x^3+y^3+z^3 = 0\) pass into one another through the medium of the self-reciprocal substitution-matrix \[\begin{matrix} 1 & 1 & 1 \\ \rho^{\frac{1}{3}} & \rho^{\frac{4}{3}} & \rho^{\frac{7}{3}} \\ \rho^{\frac{2}{3}} & \rho^{\frac{8}{3}} & \rho^{\frac{5}{3}} \end{matrix}\] where \(\rho\) is a primitive cube root of unity.}, (zeros excluded) which seems to me (the way in which it is got, I mean, not the theorem itself) a very surprising inference.

\Head{\textsc{Scholium.} \emph{On triangles and polygons in- and- exscribable to a general cubic.}}
The apices of any such triangle must be points which are their own 3rd tangentials. Any such point, it may be shown, is completely defined by the condition that two right lines, drawn, the first through it and any one chosen at will, of the 9 points of inflexion, the second through its tangential and some other point of inflexion, shall meet the curve in the same point.

If, then, the cubic be written under its canonical form, and we select the point of inflexion (\(I\)), for which \(x = 1\), \(y = 1\Sic{311}\), and through the point \(P(x, y, z)\), which is to be its own 3rd tangential, and \(I\) draw a ray meeting the curve in \(P'\), and through \(P'\) and \(Q\), the tangential to \(P\), [that is, the point whose coordinates are \(x(y^3-z^3)\), \(y(z^3-x^3)\), \(z(x^3-y^3)\)] draw a ray, the point \((X, Y, Z)\), where that ray meets the curve, must be a point of inflexion, and, \emph{vice versâ}, if the condition is fulfilled, \(P\) is its own 3rd tangential.

\NFolio{S3}{342}It will be found that
\[\begin{aligned} &X : -x^6y^3-y^6z^3-z^6x^3+3x^3y^3z^3 \\ :: {}&Y : -x^3y^6-y^3z^6-z^3x^6+3x^3y^3z^3 \\ :: {}&Z : xyz(x^6+y^6+z^6-x^3y^3-y^3z^3-z^3x^3), \end{aligned}\]
and we must have \(X = 0\) or \(Y = 0\) or \(\frac{Z}{xyz} = 0\), the factor which figures in \(Z\) being disregarded, because it would lead to the 9 points of inflexion, which may be thrown out of account, as for each of them the in- and- exscribed triangle reduces to a point.

Combining each of the above equations taken separately with the equation to the cubic, we see that there will be \(3 \times (9+9+6)\), that is 72 points forming the apices of 24 in- and- exscribed triangles to the cubic. It may be shown further that these 24 triangles consist of 12 pairs of conjugate triangles, every pair being so situated that each is a threefold perspective representation of the other, the three perspective centres being some one of the 12 sets of 3 collinear points of inflexion\Fn{\(ABC\), \(LMN\) are in threefold perspective when \(AL\), \(BM\), \(CN\); \(AM\), \(BN\), \(CL\); \(AN\), \(BL\), \(CM\) meet in three several points. If \(ABC\) be taken as the triangle of reference and the coordinates of \(L\), \(M\), \(N\) are \(a\), \(b\), \(c\); \(a'\), \(b'\), \(c'\); \(a''\), \(b''\), \(c''\) respectively, the triple “perspectivische lage” requires only the satisfaction of two conditions, namely, \(ab'c'' = bc'a'' = ca'b''\), so that there is nothing between single and triple perspective relation. This statement constitutes a porism. The double condition \(ba'c'' = cb'a'' = ac'b''\) of course corresponds to the contrary relation of triple perspective where \(AM\), \(BL\), \(CN\); \(AL\), \(BN\), \(CM\); \(AN\), \(BM\), \(CL\) meet in three several points. \NPar Let \(I\), \(I'\), \(I''\), \(J\), \(J'\), \(J''\), \(K\), \(K'\), \(K''\) denote three points of collinear inflexions and \(P\), \(Q\Sic{312}\) the 3rd point collinear with \(P\) and \(Q\), any two points on the cubic. If \(Q\) is the tangential to \(P\), one of the vertices in question, it may be proved that any inflexion \(I\), being assumed, another \(J\) may be found such that \(IP = JQ\). From this it follows that \(PQ\) will satisfy the 10 equations \[\begin{matrix} & PP = Q & \\ IP = JQ & JP = KQ & KP = IQ \\ I'P = J'Q & J'P = K'Q & K'P = I'Q \\ I''P = J''Q & J''P = K''Q & K''P = I''Q. \end{matrix}\] These will necessarily continue to be satisfied when \(I\) and \(J\) are interchanged, provided that \(4P\)\Sic{313}, \(Q\) be written \(KP\) and \(KQ\) or \(K'P\) and \(K'Q\) or \(K''P\) and \(K''Q\), and, consequently, to \(P\), \(Q\), \(R\) one in- and- exscript, will correspond another denotable indifferently by \(KP\), \(KQ\), \(KR\), \(K'P\), \(K'Q\), \(K'R\), \(K''P\), \(K''Q\), \(K''R\), which will obviously therefore be in triple \emph{perspectivische lage} with the first named one.}.

The 24 in- and- exscribed triangles may therefore be distributed into 4 groups, each containing 3 pairs of conjugate triangles. This theory and the general one of in- and- exscribed polygons with any number of sides to a cubic curve will be treated more fully in a future excursus. It may, however, be remarked here that the equation \(\frac{Z}{xyz} = 0\) is equivalent to the two \(x^3+\rho y^3+\rho^2z^3 = 0\), and \(x^3+\rho^2y^3+\rho z^3 = 0\), so that 18 of the points \(xyz\) may be found by solving two cubic equations between \(x^3\), \(y^3\) or \(y^3\), \(z^3\) or \(z^3\), \(x^3\). The \NFolio{S3}{343}remaining 54 may be found by substituting for \(x\), \(y\), \(z\) respectively (in the simple equations which express their ratios)
\[\begin{array}{llll} 1^{\circ}. & x+y+z & x+\rho y+\rho^2z & x+\rho^2y+\rho z \\ 2^{\circ}. & x+y+\rho z & x+\rho y+z & \rho x+y+z \\ 3^{\circ}. & x+y+\rho^2z & x+\rho^2y+z & \rho^2x+y+z \end{array}\]
(these substituted values, together with the original values of \(x\), \(y\), \(z\), representing the sides of the 4 triangles which contain 3 points of inflexion on each side)\Fn{When the cubic is \(x^3+y^3+z^3\), \(X\), \(Y\), \(Z\) become \(x^9+6x^6y^3+3x^3y^6-y^9\), \(\ldots\), \(xyz(x^6+x^3y^3+y^6)\) \(X = 0\) then gives \(\frac{x^3}{y^3} = t-t^2\) if \(t^3-3t+1 = 0\), that is, \(t = 2\cos\frac{2\pi}{9}\), \(2\cos\frac{4\pi}{9}\), \(2\cos\frac{8\pi}{9}\); calling the three values of \(\frac{x^3}{y^3}\) thus obtained \(\tau_1\), \(\tau_2\), \(\tau_4\), one of the two real in- and- exscribed triangles will have at its vertices \(\frac{x}{y}\), \(\frac{y}{z}\), \(\frac{z}{x} = \tau_1^{\frac{1}{3}}\), \(\tau_2^{\frac{1}{3}}\), \(\tau_4^{\frac{1}{3}} = \tau_2^{\frac{1}{3}}\), \(\tau_4^{\frac{1}{3}}\), \(\tau_1^{\frac{1}{3}} = \tau_4^{\frac{1}{3}}\), \(\tau_1^{\frac{1}{3}}\), \(\tau_2^{\frac{1}{3}}\) respectively, and the triangle conjugate to it will have at its vertices \(\frac{x}{y}\), \(\frac{y}{z}\), \(\frac{z}{x}\) equal to the same three systems of ratios.}.

We may thus neglect altogether the equations, \(X = 0\), \(Y = 0\), the values of \(x\), \(y\), \(z\), to which they would lead, being comprised among those resulting from the above method\Fn{If \(x^3+y^3+z^3+3mxyz\) be the given cubic, one set of 9 points will be found from the equation \[[(1-\rho)y^3+(1-\rho^2)z^3]^3+27\Sic{314}m^3(\rho y^6z^3+\rho^2y^3z^6) = 0,\] or \[y^9-3\{(1-\rho^2)m^3-\rho^2\}y^6z^3-\{(1-\rho)m^3-\rho\}y^3z^6+z^9\Sic{315} = 0,\] and the fellow set by interchanging \(y\) and \(z\). The disadvantage of this method consists in its leading to equations with imaginary coefficients for finding \emph{inter alia} real roots which the equations \(Y = 0\) or \(Z = 0\), being of odd degrees, show must necessarily always exist.}.

In like manner, as we have found the number of in- and- exscribable triangles, it may be shown that the number of quadrilaterals in- and- exscribable to a cubic is 54, and of \(p\)-laterals, when \(p\) is a prime number, \(8\Sic{316}(2^{p-1}-1)(2^{p-2}+1)\). For a \(k\)-sided polygon, where \(k\) is any number whatever, the rule is as follows. Let
\[\phi x = 8(2^{x-1}-(\bar{1})^{x-1})(2^{x-2}-(\bar{1})^{x-2}),\]
and let the totient of \(k\), (supposed to contain \(i\) distinct prime factors) be expressed in the usual manner as the sum of \(2^{i-1}\) positive terms \(P\) and the like number \(2^{i-1}\) negative terms \(Q\).

Then it may be proved (for it requires proof) that \(\Sigma\phi P-\Sigma\phi Q\) will contain \(k\); the quotient will contain the number of \(k\)-sided polygons in- and- exscribable about a cubic.

This theorem does not accord with the formula given by Professor Cayley in the \emph{Phil. Tr.} for 1871, as quoted in the \emph{Math. Fortschr.}, Vol. \textsc{iii}.

\NFolio{S3}{344}The number of triangles in- and- exscribable to a curve whose order is \(x\), whose class is \(X\) and whose number of cusps + three times its class is \(\xi\), is there stated to be
\[\begin{aligned} &X^4+(2x^3-18x^2+52x-46)X^3+(\overline{18}x^3+162x^2-420x+221)X^2 \\ &+(52x^3-420x^2+704x+172)X+(x^4-46x^3+221x^2+172x) \\ &+\xi\{\bar{9}X^2+(\overline{12}x+135)X+(\bar{9}x^2+135x-600)\}. \end{aligned}\]

On making \(x = 3\), \(X = 6\) and \(\xi = 18\) we ought to have 24 the number of in- and- exscribable triangles to a general cubic, but on making these substitutions the result will be found to be zero. It is \emph{quite certain}, therefore, that this formula requires some correction which has been overlooked by its illustrious author. For I have actually, in the text, given a cubic and a triangle in- and- exscribable to it, not to add that it is manifestly impossible for a general cubic to refuse to pass under the form \(xy^2+yz^2+zx^2+mxyz\).

Before quitting this subject I wish to call attention to the fact that the formula above given for composite numbers is a form deduced from the form \(\phi k\) precisely as in the excursus, the expression for \(\log\chi_k x\) was deduced from \(\log(x^k-1)\)\Fn{The expression actually there given is for \(\chi_k x\) and not its logarithm; using the notation explained above, and calling \(\phi k = \log(x^k-1)\) the cyclotomic of the 1st species to the index \(k\), is \(e^{(\phi\tau)k}\).}. It is clear from general logical considerations that this sort of deduction must be continually liable to occur and a name is imperatively called for to express it as much as one was formerly wanted to express the kind of deduction which leads from an algebraical form to its Hessian. Here the deduction depends on the arithmetical constitution of the subject of the form, and it is a great impediment to the free course of ratiocination not to be able to pass at once, in language and in thought, from the form to its deduct. I intend then in future to call such deduct the \emph{functional totient} of the form, say \(\phi k\), from which it is derived, and to denote it by \((\phi\tau)k\). This constitutes a very important gain to arithmetical nomenclature.

I would further call attention to the fact of an arithmetical theorem, of some considerable difficulty to demonstrate (by means of Fermat's extended theorem) in the general case, as any one, who goes through the process of the proof for the single case of \(k =\) the product of two primes, will easily satisfy himself, (I mean the theorem that the \emph{functional totient} of \(8(2^{k-1}-(\bar{1})^{k-1})(2^{k-2}-(\bar{1})^{k-2})\) is always divisible by \(k\)) should admit of an intuitional proof through the intervention of a pure property of cubic curves without any recourse to concepts drawn from reticulated arrangements, as in the applications of geometry to arithmetic made by Dirichlet and Eisenstein. This example of the possibility of such application (akin to that whereby the binomial theorem is made to prove that \(\frac{\pi(m+m')}{\pi m.\pi m'}\) is an integer) is, as far as I can recall, without a precedent in mathematical history.

\NFolio{S3}{345}\Head{\emph{Postscriptum.}}
Mr Franklin obtains my result as follows: The condition that the \((i-1)\)th tangential shall lie on the first polar is of the degree \(2.4^{i-1}+1\); the number of points on the cubic (exclusive of inflexions) satisfying this condition is \(3(2.4^{i-1}+1)-27 = 24(4^{i-2}-1)\). But the \((i-1)\)th tangential will be on the first polar, not only when it is a true antitangential, but also when it is the original point itself or the consecutive point; so that we have to deduct from the above number twice the number of points (exclusive of inflexions) whose \((i-1)\)th tangentials are the points themselves; that is, denoting by \(u_i\) the number of vertices of in- and- exscribed \(i\)-laterals, we have
\[\begin{aligned} a_i\Sic{317} &= 24(4^{i-2}-1)-2u_{i-1} \\ &= 24\{2^{2i-4}-2^{2i-5}+\ldots+(-2)^{i-1}-(1-2+2^2-\ldots+(-2)^{i-3})\} \\ &= 8(2^{i-1}+(-1)^{i-2})(2^{i-2}-(-1)^{i-2}), \end{aligned}\]
which will be the number of the vertices, not only of true \(i\)-laterals, but also of all the \(\frac{i}{\delta}\)-laterals, (\(\delta\) being any divisor of \(i\) except \(i\) itself) as well. Mr Franklin further suggests that the discrepancy between this result for \(i = 3\) and Prof. Cayley's formula may be due to the latter not taking account of the peculiar kind of in- and- exscription in which the curve is in- and- exscribed at the same points. Finally, let us call the \emph{summant} of a number \(k\) of the form \(a^\lambda.b^\mu.c^\nu\) (\(a\), \(b\), \(c\) being primes) the well-known quantity consisting of \((1+\lambda)(1+\mu)(1+\nu)\ldots\) terms which represents the sum of the divisors of \(k\). We may speak of a \emph{functional summant} to \(\phi k\) obtained by prefixing \(\phi\) to each monomial term in the \emph{development} of the summant and denote it by \((\phi\sigma)k\). The equation \((\phi\sigma)k = \omega(k)\) has for its solution \(f\Sic{318}k = (\omega\tau)k\). My method gives at once, for the \emph{functional summant} of \(u^k\Sic{319}\) (\emph{without exclusion} of inflexions) \((2^k-\tau^k\Sic{320})^2\), and accordingly, the functional totient to this form divided by \(k\) is the simplest expression for the number of ex- and- inscribed \(k\)-laterals to the cubic. Thus, for \(k = 1,\penalty300  2,\penalty300  3,\penalty300  4,\penalty300  5,\penalty300  6\), that number is 9, 0, 24, 54, 216, 648 respectively.

\Head{2. \emph{On} 2 \emph{and} 3 \emph{as cubic residues.}}
For the benefit of those among my readers in this country who may not have access to the later works on arithmetic, it may be as well to point out how with the aid of their Gauss or Legendre they may verify the conditions which, later on, I shall have need to employ of 2 or 3 being cubic residues to \(k\), a prime of the form \(6i+1\). The cyclotomic function of the third degree in the variable, to the index \(k\), if we make \(4k = m^2+27n^2\), is known to be \(x^3+x^2-\frac{k-1}{2}\Sic{321}x-\frac{3k-1+\epsilon mk}{27}\), where \(\epsilon^2\Sic{322} = \pm 1\) and \(m-\epsilon\) contains 3. Connecting this with the same function formed in the manner in which the \NFolio{S3}{346}cyclotomics in the Excursus under Title 3 have been calculated, calling \(U\) the number of solutions of the congruence \(1+\beta+\gamma \equiv 0\) (mod. \(k\)), where \(\beta\), \(\gamma\) are any two unequal cubic residues to \(k\), and \(\theta\) the number of solutions (1 or 0) of the congruence \(1+2\beta \equiv 0\) (mod. \(k\)), it will easily be found, by comparing the constant terms in the two expressions, that
\[U+\frac{3\theta}{2} = \frac{k-8+\epsilon m}{18}.\]

Hence, when \(\theta = 1\), that is when 2 is a cubic residue, \(m\) (and therefore also \(n\)) must be even, and consequently when \(\theta = 0\), or 2 is not a cubic residue, \(m\) must be odd, and \emph{vice versâ}.

Again, if we compare the values of the sum of the 4th powers of the roots of the cyclotomic as found by the general method with that deducible from the given function, we shall find
\[V+\frac{2}{3}\vartheta = \frac{k^2+3k-66-4m\epsilon k}{162}\Sic{323},\]
where \(V\) is the number of solutions of the congruence \(1+\beta+\gamma+\delta \equiv 0\), plus the number of solutions of the congruence \(1+\beta+2\gamma \equiv 0\) (\(\beta\), \(\gamma\), \(\delta\) being cubic residues to \(k\)) and \(\vartheta\) the number of solutions of the congruence \(1+3\beta \equiv 0\) (mod. \(k\)), that is 1 or 0, according as 3 is, or is not, a cubic residue to \(k\).

The numerator is necessarily divisible by 54, but the criterion of \(\vartheta\) being 0 or 1 depends on its being divisible or not by 81. On substituting for \(k\) its value in terms of \(m\) and \(n\), it will be found that 16 times the numerator to modulus 81 is congruous with 54 times \((n^2-1)+\epsilon\left\{\left(\frac{m-\epsilon}{3}\right)^3-\frac{m-\epsilon}{3}\right\}\), and consequently is divisible or not by 81 according as \(n\) is not, or is, divisible by 3. Hence \(\vartheta = 1\) when \(n\) is divisible by 3 and otherwise is 0.

The joint effect of these two results may be translated into the following statement, which is better adapted than the more complete\Fn{I mean more complete in the sense of fixing the cubic character in the case of 3 being a non-residue, which is unimportant to the matter in hand.} form of enunciation would be to the purposes of this memoir.

\emph{If \(k = f^2+3g^2\), when \((f \pm g)\) contains} 9, 3 \emph{is, and} 2 \emph{is not, a cubic residue; when \(g\) contains} 3, \emph{but not} 9, 2 \emph{is, and} 3 \emph{is not, a cubic residue; when \(g\) contains} 9, 2 \emph{and} 3 \emph{are each of them cubic residues, and in any other case neither} 2 \emph{nor} 3 \emph{is a cubic residue to \(k\)}\Fn{In other words, if \(4p = m^2+27n^2\) [an equation always possible when \(p = 6i+1\)], \(n\) divisible by 2 is the necessary and sufficient condition of 2, and \(n\) divisible by 3 is the necessary and sufficient condition of 3, being a cubic residue to \(p\).}.

The equation \(U+\frac{3\theta}{2} = \frac{3k-1+\epsilon mk}{18}\Sic{324}\) contains a complete solution of the interesting question, “How many times, if the cubic residues to a given \NFolio{S3}{347}modulus are set out in a regular ascending series, will consecutive terms differ from one another by a single unit?” When 2 is not a cubic residue, the answer is obviously \(2U\), for \(1+\alpha+\beta = n\) gives two sequences, \(\alpha\), \(n-\beta\) and \(\beta\), \(n-\alpha\), differing by units. But when 2 is a cubic residue, there will be three extra sequences not contained among the \(2U\) just spoken of, namely,
\[1, 2; \quad \frac{k-1}{2}, \frac{k+1}{2}; \quad k-2, k-1.\]
Hence, in each case, the number is \(2U+3\theta\), that is \(\frac{k-8+\epsilon m}{9}\), or, if we count in 0 as a residue, \(\frac{k+\epsilon m+1}{9}\).

\Head{\textsc{Section 2.}}
\Head{\emph{On certain numbers and classes of numbers that cannot be resolved into the sum or difference of two rational cubes.}}
\emph{Title} 1. \emph{Theorem on irresoluble numbers whose prime factors other than} 2 \emph{or} 3 \emph{are of the form} \(18n+5\) \emph{or} \(18n+11\)\Fn{This theorem includes and transcends all the cases of irresolubility that had been discovered prior to the date of publication of the Proem in the last number of the \emph{Journal}, with the exception of certain specific numbers whose irresolubility had been determined by the Abbé Pépin.}. I propose to prove the following collective theorem. If \(A\) represents any one of the numbers 1, 2, 3, 4, 18, 36 or any number of the form
\[\begin{matrix} p, & q, & p^2, & q^2, \\ 9p, & 9q, & 9p^2, & 9q^2, \\ 2p, & 4q, & 4p^2, & 2q^2, \\ pq, & p_1p_2^2, & q_1q_2^2, & p^2q^2, \end{matrix}\]
(where any \(p\) means a prime number of the form \(18n+5\), and any \(q\) a prime of the form \(18n+11\)) \(A\) will be irresoluble into the sum of two unequal rational cubes.

\emph{Lemma.} If we decompose \(A\) (when it is not a prime) into any factors \(f\), \(g\), \(h\), prime to each other, other than 1, 1, \(A\), the equation \(fx^3+gy^3+hz^3 = 0\) will be irresoluble in integers.

I prove this by showing that the above equation converted into a congruence to \emph{modulus} 9 is irresoluble in integers.

\(x^3\), \(y^3\), \(z^3\), each of them to this modulus is equivalent to one or the other of the three numbers \(\bar{1}\), 0, 1.
\[\begin{array}{lcccc} p, p_1, p_2 & \text{to this} & \text{modulus is} & \text{equivalent to} & \bar{4} \\ q, q_1, q_2 & \text{„} & \text{„} & \text{„} & 2 \\ p^2, p_1^2, p_2^2 & \text{„} & \text{„} & \text{„} & \bar{2} \\ q^2, q_1^2, q_2^2 & \text{„} & \text{„} & \text{„} & 4, \end{array}\] \NFolio{S3}{348}and on inspection, it will easily be verified that the limited linear congruence \(f\lambda+g\mu+h\nu \equiv 0\) [mod. 9], where \(\lambda\), \(\mu\), \(\nu\) must each be picked out of the three numbers \(\bar{1}\), 0, 1, has no solution.

Hence, if \(fx^3+gy^3+hz^3 = 0\) and \(f.g.h = A\), and \(x\), \(y\), \(z\) are supposed to be prime to each other, two of the quantities \(f\), \(g\), \(h\) will be unities and the third equal to \(A\).

Let, now, \(x^3+y^3+Az^3 = 0\) be supposed soluble in integers. Then, since \(A\) contains no \(6n+1\) prime, we must have
\[\left.\begin{aligned} &x+y = A\zeta^3 \\ &x^2-xy+y^2 = \omega^3 \\ &z = -\zeta\omega \end{aligned}\right\} \text{ when } x+y \text{ does not contain 3,}\]
and
\[\left.\begin{aligned} &x+y = 9A\zeta^3 \\ &x^2-xy+y^2 = 3\omega^3 \\ &z = -3\zeta\omega \end{aligned}\right\} \text{ when } x+y \text{ contains 3.}\]
If \(x+y\) is even, since \(x^2-xy+y^2 = \left(\frac{x+y}{2}\right)^2+3\left(\frac{x-y}{2}\right)^2\), we must have \(\frac{x+y}{2}+\surd(-3)\frac{x-y}{2} = \{\xi+\surd(-3)\eta\}^3\), when \(x+y\) does not contain 3, and \(\frac{x-y}{2}+\surd(-3)\frac{x+y}{6} = \{\xi+\surd(-3)\eta\}^3\), when \(x+y\) contains 3. In the one case \(\frac{x+y}{2} = \xi^3-9\eta^3\Sic{325}\), \(\frac{x-y}{2} = 3\xi^2\eta-3\eta^3\), and in the other \(\frac{x-y}{2} = \xi^3-9\eta^2\xi\), \(\frac{x+y}{6} = 3\xi^2\eta-3\eta^3\).

In the one case, then, \(2\xi(\xi-3\eta)(\xi+3\eta) = A\zeta^3\), and in the other \(2\eta(\xi-\eta)(\xi+\eta) = A\zeta^3\). In either case, therefore, there is an equation-system of the form \(\rho\sigma\tau = -A\zeta^3\), \(\rho+\sigma+\tau = 0\), to be satisfied; therefore, disregarding permutations of \(\rho\), \(\sigma\), \(\tau\), we must have
\[\begin{gathered} \rho = fx_1^3, \quad \sigma = gy_1^3, \quad \tau = hz_1^3 \\ f.g.h = A, \quad x_1y_1z_1 = -\zeta \\ fx_1^3+gy_1^3+hz_1^3 = 0, \end{gathered}\]
and consequently by the Lemma \(x_1^3+y_1^3+Az_1^3 = 0\) (or the same equation with \(x_1\), \(y_1\), \(z_1\) interchanged) where \(x_1y_1z_1\) is a factor of \(z\).

Continuing the same process perpetually, as long as the new \(x\) and \(y\) have the same parity, each new \(x\), \(y\), \(z\) being contained in the immediately preceding \(z\), must perpetually decrease, and if the process could be indefinitely continued, \(x\) and \(y\) must each evidently become unity, since otherwise \(z\) could go on decreasing without limit. This could only happen when \(A = 2\), and even then is excluded by the condition that the cubes are to be unequal \NFolio{S3}{349}as well as rational\Fn{To prove this, let \(\xi\), \(\eta\), \(\zeta\) be the system of variables, for which \(\xi = 1\), \(\eta = 1\) and \(x\), \(y\), \(z\) the system immediately preceding it. Then we have \(A = 2\), \(\xi = 1\), \(\eta = 1\), \(\zeta = -1\), and either \(x-y = 0\), or \(x+y = 0\). The latter of these equations would imply \(z = 0\) and the former \(x : y : z :: 1 : 1 : -1\), and so continually until we fall back on the original equation in \(x\), \(y\), \(z\). Hence the only possible resolution of 2, if \(x+y\) is even, is into two equal cubes.}. Hence, if the proposed equation is soluble at all, it must contain solutions in which \(x\) and \(y\) are one even and the other odd.

On this hypothesis, let us consider separately case (1), where \(x+y\) does not, and case (2) where \(x+y\) does contain 3.

Case (1). Here \((x+y)^2+3(x-y)^2 = 4(L^2+3M^2) = 4\omega^3\), and all the solutions of this equation are necessarily included in those of the system \(L^2+3M^2 = \omega^3\), \(x+y = L+3M\), \(x-y = L-M\).

Hence \(x+y = \xi_1^3+9\xi_1^2\eta_1-9\eta_1^2\xi_1-9\eta_1^3 = A\zeta^3\). On making \(\xi_1 = \xi-3\eta_1\), this becomes \(\xi^3-36\xi\eta_1^2+72\eta_1^3 = A\zeta^3\), or, making \(\eta' = 6\eta_1\), \(3\xi^3-3\xi\eta'^2+\eta'^3 = 3A\zeta^3\), which, on writing \(\eta' = \eta+\xi\), becomes \(\eta^3-3\eta\xi^2+\xi^3 = 3A\zeta^3\), where \(A\) unless it is unity contains at least one factor that is not of the form \(18n \pm 1\), or else (in the case when \(A = 3\)) the square of 3. Hence, by virtue of the cyclotomic law for index 9, species 2 (conjugate class) (see Table, p. \EdPage{\Pp{S3-327}{327}}), the above equation is insoluble in integers\Fn{\(3A\) not containing any cube, \(\xi\) and \(3A\) must be prime to each other, since otherwise \(\eta\), \(\xi\), \(\zeta\) would have a common measure. Hence we may make \(\eta = \xi\mu-3A\lambda\), and, consequently, \((\mu^3-3\mu+1)\xi^3 \equiv 0\) mod. \(3A\), and, therefore, \(\mu^3-3\mu+1\) must contain \(3A\). \NPar This conclusion would not hold if \(3A\) were of the form \(A_1B^3\) where \(A_1\) contained no cube. We could then only infer \(\mu^3-3\mu+1 \equiv 0\) mod. \(A_1\). Thus, in the case of \(A = 9\), \(3A = B^3\), and our inference would become \(\mu^3-3\mu+1 \equiv 0\) mod. 1, which, of course, is satisfied, and, accordingly, 9 ought to be resoluble into two cubes, as it obviously is, namely, into 1 and 8. Thus, the equation \(x^3-3xy^2+y^3 = 3Az^3\), when \(A = 9\) has an infinite number of solutions, when \(A = 3\) has no solution, and when \(A = 1\) has just 3 solutions. \NPar It may be worth noting that, in general, if \((x, y)^n = Az^n\), and \(A = A_1B^n\), where \(A_1\) contains no \(n\)th power of a number, \((x, 1)^n\) will contain \(A_1\) as a divisor, provided that the coefficient of \(x^n\) in \((x, y)^n\) is a\Sic{326} prime to \(A_1\). Cases of this inference being drawn of course frequently occur, but the general principle, obvious as it is, I do not recollect to have seen formulated in the text books. It may be made more precise by the statement that any factor of \(A_1\), prime to the coefficient of \(x^n\), will be a divisor of \((x, 1)^n\).}.

Case (2). Here, using \(L\) and \(M\) in the same sense as above, \(\frac{x+y}{3} = L-M\) and \(x-y = L+3M\) or \(\xi_1^3-3\xi_1^2\eta_1-9\xi_1\eta_1^2+3\eta_1^3 = 3A\zeta^3\). Here writing \(2\eta_1 = -\xi\), \(\xi_1 = \eta+2\xi\Sic{327}\), the equation becomes \(\eta^3-3\eta\xi^2+\xi^3 = 3A\zeta^3\), and is insoluble in integers as before. Hence, since by hypothesis \(x+y\) is not even, and it has been shown that it cannot be odd, \emph{the number \(A\) when not unity is irresoluble into the sum or difference of two unequal rational cubes}\Fn{The equations of substitution are: for case 1, \(\xi = \xi_1+3\eta_1\), \(\eta = -\xi_1+3\eta_1\); and for case 2, \(\xi = -2\eta_1\), \(\eta = \xi_1-\eta_1\).}.

When \(A\) is unity the equation above written becomes \(\eta^3-3\eta\xi^2+\xi^3 = 3\zeta^3\), the necessity for discussing which may be avoided by choosing the \(x\), \(y\) out of \(x\), \(y\), \(z\) (which in this case are indistinguishable) so as to make \(x+y\) always \NFolio{S3}{350}even, which is the ordinary and easier method; but it is not without interest to show how the desired conclusion may be arrived at by keeping \(x+y\) always odd. This may be done as follows: The equation between \(\xi\), \(\eta\), \(\zeta\), on writing \(\eta+\zeta = u\), \(\zeta-\xi = v\), \(-\eta+\xi+\zeta = w\)\Fn{From these equations it is obvious that the dominant, that is, the arithmetically greatest of the quantities \(u\), \(v\), \(w\), is less than 3 times the dominant of \(\xi\), \(\eta\), \(\zeta\).} becomes \(uv^2+vw^2+wu^2 = 0\) which, as shown in footnote to p. \EdPage{\Pp{S3-341}{341}}, involves the relations \(u = y'^2z'\), \(v = z'^2x'\), \(w = x'^2y'\) and consequently \(x'^3+y'^3+z'^3 = 0\) where \(x'y'z' = {}^3\surd(uvw)\).

Let us use in general two or more separate letters enclosed within a parenthesis to denote the absolute value of the \emph{greatest one of them} (their \emph{dominant} as I am wont to call it).

When \(x+y\) does not contain 3, \(x+y = \zeta^3\), \(x^2-xy+y^2 = (\xi_1^2+3\eta_1^2)^3\). Hence \(\zeta < 2^{\frac{1}{3}}(x^{\frac{1}{3}}, y^{\frac{1}{3}})\) \((\xi_1, \eta_1) < 3^{\frac{1}{3}}(x^{\frac{1}{3}}, y^{\frac{1}{3}})\). Therefore \((\xi_1,\penalty300  \eta_1,\penalty300  \zeta) < 3^{\frac{1}{3}}(x,\penalty300  y,\penalty300  z)^{\frac{1}{3}}\), and consequently since \(\xi = \xi_1+3\eta_1\) and \(\eta = -\xi_1+3\eta_1\), \((\xi,\penalty300  \eta,\penalty300  \zeta) < 4.3^{\frac{1}{3}}(x,\penalty300  y,\penalty300  z)^{\frac{1}{3}}\) and therefore \((u,\penalty300  v,\penalty300  w) < 4.3^{\frac{4}{3}}(x,\penalty300  y,\penalty300  z)^{\frac{1}{3}}\). Hence \(x'.y'.z' < (u,\penalty300  v,\penalty300  w) < 4.3^{\frac{4}{3}}(x,\penalty300  y,\penalty300  z)^{\frac{1}{3}}\).

In like manner when \(x+y\) does contain 3, from the equations \(\xi = -2\eta_1\), \(\eta = \xi_1-\eta_1\), \(x+y = 9\zeta^3\), \(x^2-xy+y^2 = 3(\xi_1^2+3\eta_1^2)^3\), follow \(\zeta < \left(\frac{1}{3}\right)^{\frac{2}{3}}(x, y)^{\frac{1}{3}}\) \((\xi_1, \eta_1) < (x, y)^{\frac{1}{3}}\), \((\xi_1,\penalty300  \eta_1,\penalty300  \zeta) < (x,\penalty300  y,\penalty300  z)^{\frac{1}{3}}\), \((\xi,\penalty300  \eta,\penalty300  \zeta) < (x,\penalty300  y,\penalty300  z)^{\frac{1}{3}}\), \(x'.y'.z' < (u,\penalty300  v,\penalty300  w) < 3(x,\penalty300  y,\penalty300  z)^{\frac{1}{3}}\).

In any case therefore \(x'.y'.z' < 4.3^{\frac{4}{3}}(x,\penalty300  y,\penalty300  z)^{\frac{1}{3}} < 18(x,\penalty300  y,\penalty300  z)^{\frac{1}{3}}\). But the difference between any two cubes except 8 and 1 being greater than 8, the smallest of the numbers \(x'\), \(y'\), \(z'\) cannot be less than 3, and, since neither \(3^3+4^3\) nor \(3^3+5^3\) is a cube, it follows that \(\frac{x'.y'.z'}{(x', y', z')} > 18\), and therefore \((x',\penalty300  y',\penalty300  z') < (x,\penalty300  y,\penalty300  z)^{\frac{1}{3}}\), or the dominant of the quantities \(x\), \(y\), \(z\) which satisfy \(x^3+y^3+z^3 = 0\) is continually replaced by another similar dominant less than the cube root of its predecessor, which is impossible.

Hence \(x^3+y^3+z^3 = 0\) is insoluble. Let us see how this is reconcilable with the existence of the 3 rational solutions of \(\eta^3-3\eta\xi^2+\xi^3+3\zeta^3 = 0\), namely, \(\xi,\penalty300  \eta,\penalty300  \zeta = \bar{1},\penalty300  1,\penalty300  1\) or \(2, 1, 1\) or \(1, 2, \bar{1}\) respectively.

In case (1) \(\xi = \xi_1+3\eta_1\) \(\eta = -\xi_1+3\eta_1\) \(\xi, \eta = \bar{1}, 1\) gives \(\eta_1 = 0\) \(\xi, \eta = 2, 1\) gives \(\eta_1 = -\xi_1\Sic{328}\) \(\xi, \eta = 1, 2\) gives \(\eta_1 = \xi_1\Sic{329}\). In each instance therefore \(M = 3\eta_1(\xi_1^2-\eta_1^2) = 0\) and consequently \(x+y = L = x-y\) and \(y = 0\).

In case (2) \(\xi = -2\eta_1\) \(\eta = \xi_1-\eta_1\) \(\xi, \eta = \bar{1}, 1\) gives \(\xi_1 = 3\eta_1\) \(\xi, \eta = 2, 1\) gives \(\xi_1 = -3\eta_1\Sic{330}\) and \(\xi, \eta = 1, 2\) gives \(\xi_1 = 0\Sic{331}\).

In each instance therefore \(L = \xi_1(\xi_1^2-9\eta_1^2) = 0\) and therefore \(x = 0\). Thus the rational solutions of the equation in \(\xi\), \(\eta\), \(\zeta\) in both cases correspond to rational but futile solutions of the equation in \(x\), \(y\), \(z\).

\ShortRule
\NFolio{S3}{351}\Head{CHAPTER I.}
\Head{\textsc{Excursus B.---On the Chain Rule of Cubic Rational Derivation.}}
I think it desirable, while the colours, so to say, are still wet on the palette, and my mind is still dwelling upon the subject which has been casually introduced in the note to the proem contained in the last number of the \emph{Journal} (and there made use of to determine the number of in-and-exscribed \(k\)-laterals to a cubic), without waiting to put forth the titles which in natural order of sequence, perhaps, should immediately follow Title 1 of Section 2, to proceed at once to develop the theory of derivation which, irrespective of the casual use of it alluded to, will be found to be of essential importance when I reach that part of my proposed task which deals with soluble cubic-form equations, nor less so when, in Chapter II., I have to treat of insoluble cases of certain classes of cubic-form equations with four or more terms.

\Head{\emph{Title} 1.---\emph{On the Natural or Discontinuously Numbered Scale of Rational Derivatives to a Point on a Cubic Curve.}}
Let us take any point on a cubic curve along with its successive tangentials \emph{ad infinitum}. We may, by drawing straight lines through any two of these points, either contiguous or apart, to meet the curve, obtain an additional set of points, and thus form an enlarged system which may again be subjected to a like process of collineation or tangentialization, and such method of augmentation and amplification may be continued indefinitely. Every point thus obtained will obviously be a rational derivative of the original point (that is, its co-ordinates will be rational integral functions of those of that point), and, at first sight, it would seem as if we might in this way obtain a network, or spread\Fn{Spread, as a noun (scarcely to be found in the dictionaries), I employ in the sense in which it occurs in the phrase \emph{spread of foliage}. On this continent the word \emph{spread} is also used to denote a thick coverlet or padded woollen quilt, laid over the bedclothes in winter to keep out the cold; also on both continents as a familiar name for a college banquet.}, of rational derivatives; but I shall proceed to show that such is not the case, but that only a line or chain of points will be thus obtained, usually infinite in extent, although for certain positions of the initial point coming to a stop, and in other cases winding round and round upon itself so as still to include only a finite number of distinct points. It will be shown subsequently that, in order to complete the theory of the chain for the purposes of this memoir, it will be necessary to take into account the rational derivatives not merely from a single arbitrary point, but from such points, \emph{combined with a point of inflexion}, and that this additional element will not alter the surprising fact of the absence of reticulation or spread, but merely bring about the insertion into the chain of \NFolio{S3}{352}points corresponding to missing numbers in it as first described, and to the duplication of the chain so completed, owing to every point in it having an opposite point also situated on the curve and collinear with it in respect to the given inflexion. This duplication will be of little importance in general to the arithmetical theory with which we shall be occupied, inasmuch as opposite points will correspond to the same arithmetical values, with merely a change of name between two out of the three variables which denote the co-ordinates of any point. First, let us consider the chain law of derivation when a point on the cubic curve alone is given. I shall call the original point 1, and its first and second tangentials 2 and 4 respectively, and in general use \((m, n)\) to denote the point on a given cubic collinear with two points \(m\), \(n\) also situated upon it\Fn{Sometimes, however, it will be found more convenient to use \(P_1\), \(P_2 \ldots P_n\); \(P_1'\), \(P_2'\), \(\ldots\) \(P_n'\) in lieu of 1, 2, \(\ldots\) \(n\); \(1'\), \(2'\), \(\ldots\) \(n'\).}. Obviously, then, we shall have \((1, 1) = 2\) \((2, 2) = 4\), using \((1, 1)\) \((2, 2)\) to denote, in either case, two consecutive points upon the cubic. It is also obvious that if \((m, n) = p\) then \((m, p) = n\) and \((n, p) = m\), so that \((1, 2) = 1\) \((2, 4) = 2\).

Let us call \((1, 4) = 5\) \((2, 5) = 7\) \((1, 7) = 8\) \((2, 8) = 10\) \((1, 10) = 11\) \((2, 11) = 13\) and so on. It will be seen that no number which is a multiple of 3 is brought into existence by this process. Supposing \(a\), \(b\) to be any two integers, neither of them divisible by 3, let us agree to signify by \(a \ddagger b\) that of the two values \(a+b\), \(a-b\) which is not divisible by 3. The theorem to be established is that the point \((m, n)\) collinear to \(m\) and \(n\) will have for its value \(m \ddagger n\); as, for instance, \((4, 4)\), or the third tangential to 1, will have for its value 8, that is, will be identical with \((1, 7)\), that is to say, with \(\{1,\penalty300  [2,\penalty300  (1,\penalty300  4)]\}\), where 2 and 4 are the first and second tangentials to 1, which amounts to a rule for obtaining the third tangential, when a point on a cubic and its first and second tangentials are given, by collineation alone. The \emph{theory of residuation}, in its simplest form (see Salmon's \emph{Higher Plane Curves}, 3rd ed., p. 134)\Fn{The theory of residuation was originally brought by me before the Mathematical Society of London, and subsequently, in the form of questions, in the \emph{Educational Times}. Dr Salmon makes no allusion to the fact of my applying the theory to curves of all orders: in the case of the quartic, the residual becomes a system of three points; of a quintic, a system of six points, and so on. I understood Professor H. S. Smith to say that he made use of my theory for the quartic in his memoir which gained half the prize for the subject set by the Academy of Sciences of Berlin, but which I have never seen.} teaches us that the rule of the older chemistry known by the name of double decomposition, namely that \(\{(a,\penalty300  b),\penalty300  (c,\penalty300  d)\} = \{(a,\penalty300  c),\penalty300  (b,\penalty300  d)\}\) is applicable to the same symbols regarded as points on a cubic curve. This rule of double decomposition is all that is required to prove the theorem in question.

Thus, for example, in order to prove that \((1, 7) = (4, 4)\), I write \((1,\penalty300  7) = \{(1,\penalty300  2),\penalty300  (2,\penalty300  5)\} = \{(2,\penalty300  2),\penalty300  (1,\penalty300  5)\} = (4,\penalty300  4)\). \textsc{q. e. d.}

So, to prove in general that \((r, s) = r \ddagger s\) I proceed as follows:

\NFolio{S3}{353}(1) Suppose \(r = 3i+1\); \(s = 3j+1\), where \(j-i\) is positive. Then
\[\begin{aligned} (r, s) = \{(3i-1, 2), (3j+2, 1)\} &= \{(3i-1, 1), (3j+2, 2)\} \\ &= (3i-2, 3j+4) = (r-3, s+3). \end{aligned}\]
Hence \((r,\penalty300  s) = (r-3i,\penalty300  s+3i) = (1,\penalty300  s+r-1) = s+r\).

(2) Suppose \(r = 3i-1\); \(s = 3j-1\). Then \((r,\penalty300  s) = \{(3i-2,\penalty300  1),\penalty300  (3j+1,\penalty300  2)\}\)
\[= \{(3i-2, 2), (3j+1, 1)\} = (3i-4, 3j+2) = (r-3, s+3),\]
as before. Hence \((r,\penalty300  s) = \{r-3(i-1),\penalty300  s+3(i-1)\} = (2,\penalty300  s+r-2) = s+r\).

(3) Suppose \(r = 3i-1\); \(s = 3j+1\). Then \((r,\penalty300  s) = \{(3i-2,\penalty300  1),\penalty300  (3j-1,\penalty300  2)\}\)
\[= \{(3i-2, 2), (3j-1, 1)\} = (3i-4, 3j-2) = (r-3, s-3).\]
Hence \((r,\penalty300  s) = (r-3i+3,\penalty300  s-3i+3) = (2,\penalty300  s-r+2) = s-r\).

(4) Suppose \(r = 3i+1\); \(s = 3j-1\). Then \((r,\penalty300  s) = \{(3i-1,\penalty300  2),\penalty300  (3j-2,\penalty300  1)\}\)
\[= \{(3i-1, 1), (3j-2, 2)\} = (3i-2, 3j-4) = (r-3, s-3).\]
Hence \((r,\penalty300  s) = (r-3i,\penalty300  s-3i) = (1,\penalty300  s-r+1) = s-r\).

Collecting the four cases, it will be seen that I have proved, for all values of the points \(r\), \(s\) in the chain, that \((r, s) = r \ddagger s\). \textsc{q.e.d.}

The points \(2^i\) correspond to tangentials of the \(i\)th order to the point 1. It is obvious from the above theorem that no process of continued collineation or tangentialization performed upon these points can lead to any points extraneous to the series of points \(1,\penalty300  2,\penalty300  4,\penalty300  5,\penalty300  7,\penalty300  8 \ldots\) which form a simple chain extending in general to infinity. Moreover, as it follows from the theory of residuation that any single point reached through the intervention of curves drawn through any number of points on a cubic can be reached by simple linear constructions, it follows that by no conceivable geometrical process can any rational point be reached not included in the numbered chain, and the inference becomes in the highest degree probable, and, as a matter of fact, is undoubtedly true (although the reasoning upon which it is here made to rest is not absolutely conclusive), that no rational deducts from a \emph{general} point on a \emph{general} cubic exist save those that belong to the numbered chain, the points upon which constitute what may properly be termed a self-contained \emph{group}, infinite or finite (as the case may be) in regard to the number of terms which it contains. I shall presently determine the order of each successive derivative, meaning thereby the order in the co-ordinates of the initial point of any one of the three functions which express the co-ordinates of the derived one\Fn{There is a further question, but which, as not material to the object of this memoir, I shall not discuss here, namely, the \emph{degree} in the coefficients of each such derivative. For the tangential, the degree-order (being that of the minor determinants of the matrix made up of the differential derivatives of the function and its Hessian) we know to be 4, 4. If \(x\), \(y\), \(z\), be the original co-ordinates, and \(X\), \(Y\), \(Z\), those of the tangential, we know that \(F(X, Y, Z)\) being zero when \(F(x, y, z)\) (the given cubic) is zero, must be divisible by \(F(x, y, z)\). The quotient will be of the degree-order \(13, 12-1, 3\), that is, 12, 9, and is in fact the skew covariant of \(F\).}.

\NFolio{S3}{354}The case in which the chain forms a closed polygon, which can only happen when for some number \(i\) the \(i\)th tangential coincides with the initial point, has already been discussed in the note to the proem.

If the chain is an open but finite one, it is necessary that a tangential of some order shall fall upon a point of inflexion, in which case the succeeding tangentials remain fixed at that point, but otherwise continual new tangentials could be drawn. These are obviously necessary conditions of the chain being finite, whether it be an open chain or winding round upon itself; it remains to show that they are sufficient as well as necessary, but that will best appear after the theory of derivation from a general point combined with a point of inflexion has been discussed.

I shall begin with finding the co-ordinates \(X\), \(Y\), \(Z\) of a point on the cubic curve collinear with any two given points \(x\), \(y\), \(z\); \(\xi\), \(\eta\), \(\zeta\). Let
\[X = \lambda x+\mu\xi, \quad Y = \lambda y+\mu\eta, \quad Z = \lambda z+\mu\zeta;\]
then
\[\begin{aligned} F(X, Y, Z) = \lambda^3F(x, y, z) &+ \lambda^2\mu\left(\xi\frac{d}{dx}+\eta\frac{d}{dy}+\zeta\frac{d}{dz}\right)F(x, y, z) \\ &+ \mu^3F(\xi, \eta, \zeta)+\lambda\mu^2\left(x\frac{d}{d\xi}+y\frac{d}{d\eta}+z\frac{d}{d\zeta}\right)F(\xi, \eta, \zeta). \end{aligned}\]
Hence \(X\), \(Y\), \(Z\) will be the collineal to \((x, y, z)\), \((\xi, \eta, \zeta)\) if
\[\lambda : \bar{\mu} :: \left(x\frac{d}{d\xi}+y\frac{d}{d\eta}+z\frac{d}{d\zeta}\right)F(\xi, \eta, \zeta) : \left(\xi\frac{d}{dx}+\eta\frac{d}{dy}+\zeta\frac{d}{dz}\right)F(x, y, z).\]

If now we write \(F(x, y, z)\) under its canonical form \(x^3+y^3+z^3+Kxyz\), it will be found, on substituting for \(\lambda\) and \(\bar{\mu}\) the quantities to which they are proportional, that
\[\begin{aligned} X &= (y^2\eta\xi-y\eta^2x+z^2\zeta\xi-z\zeta^2x)+K(yz\xi^2-\eta\zeta x^2) \\ Y &= (z^2\zeta\eta-z\zeta^2y+x^2\xi\eta-x\xi^2y)+K(zx\eta^2-\zeta\xi y^2) \\ Z &= (x^2\xi\zeta-x\xi^2z+y^2\eta\zeta-y\eta^2z)+K(xy\zeta^2-\xi\eta z^2). \end{aligned}\]
But these expressions admit of a surprising simplification, namely, we may neglect the terms not containing \(K\), for it will be found that the quantities affected with the coefficient \(K\) are to each other in the same ratios as the other three corresponding groups in the values of \(X\), \(Y\), \(Z\). Thus, for example
\[\begin{aligned} &(yz\xi^2-\eta\zeta x^2)(z^2\zeta\eta-z\zeta^2y+x^2\xi\eta-x\xi^2y) \\ &-(zx\eta^2-\zeta\xi y^2)(y^2\eta\xi-y\eta^2x+z^2\zeta\xi-z\zeta^2x) \\ &= (\xi y-x\eta)\{\xi\eta\zeta(x^3+y^3+z^3)-xyz(\xi^3+\eta^3+\zeta^3)\} \end{aligned}\]
hence
\[X : Y : Z :: yz\xi^2-\eta\zeta x^2 : zx\eta^2-\zeta\xi y^2 : xy\zeta^2-\xi\eta z^2.\]

We might, instead of these simple expressions, take for \(X\), \(Y\), \(Z\) the other three groups and (using \(x_1y_1z_1\); \(x_2y_2z_2\) instead of \(x\), \(y\), \(z\); \(\xi\), \(\eta\), \(\zeta\) and \((pq)\) to \NFolio{S3}{355}denote the determinant \(p_1q_2-p_2q_1\)) say that \(X\), \(Y\), \(Z\) are the minor determinants of
\[\begin{matrix} x_1.x_2 & y_1.y_2 & z_1.z_2 \\ (yz) & (zx) & (xy), \end{matrix}\]
and these are actually the expressions found by Cauchy, and given by him in his \emph{Exercices de Mathématiques}, Paris, 1826, p. 256, ll. 18--21, pp. 257--60. I take this reference from a loose page of an article by M. Lucas, but have not access either to that article or to Cauchy's.

It is remarkable that Cauchy should have given quadrinomial expressions for the collineal to two given points on a cubic curve, or their connective, as I shall hereafter term it, when, as shown above, binomial ones fulfil the same purpose. The correctness of these remarkable formulæ admits of easy verification, as follows:

For greater simplicity denote \(x^3\), \(y^3\), \(z^3\), \(xyz\) by \(u\), \(v\), \(w\), \(\mu\); and \(\xi^3\), \(\eta^3\), \(\zeta^3\), \(\xi\eta\zeta\) by \(u'\), \(v'\), \(w'\), \(\mu'\) respectively. Then
\[\begin{aligned} \Sigma(yz\xi^2-\eta\zeta x^2)^3 &= \Sigma(vwu'^2-v'w'u^2)-3\mu\mu'\{(u'+v'+w')\mu-(u+v+w)\mu'\} \\ &= \Sigma(vwu'^2-v'w'u^2). \end{aligned}\]
Also
\[\begin{aligned} &K(yz\xi^2-\eta\zeta x^2)(zx\eta^2-\zeta\xi y^2)(xy\zeta^2-\xi\eta z^2) \\ &= -Kxyz(\xi^3\eta^3z^3+\eta^3\zeta^3x^3+\zeta^3\xi^3y^3)+K\xi\eta\zeta(x^3y^3\zeta^3+y^3z^3\xi^3+z^3x^3\eta^3) \\ &= (u+v+w)(uv'w'+vw'u'+wu'v')-(u'+v'+w')(u'vw+v'wu+w'uv) \\ &= \Sigma(u^2v'w'-u'^2vw). \end{aligned}\]
Hence, giving \(X\), \(Y\), \(Z\) the values indicated by the formula, we find
\[X^3+Y^3+Z^3+KXYZ = 0,\]
which equation depends, as seen, and as we know \emph{a priori} must be the case, on the pure algebraical fact that \(X^3+Y^3+Z^3+KXYZ\) is a syzygetic function of \(x^3+y^3+z^3+Kxyz\) and \(\xi^3+\eta^3+\zeta^3+K\xi\eta\zeta\), taking no account of the function \(\xi\eta\zeta(x^3+y^3+z^3)-xyz(\xi^3+\eta^3+\zeta^3)\), as that is itself a syzygetic function of the two others. If we call the syzygetic multipliers of those two \(\Phi\) and \(F\) respectively, it will at once be seen from what precedes that
\[\begin{aligned} \Phi &= 3\xi^2\eta^2\zeta^2xyz-\xi^3\eta^3z^3-\eta^3\zeta^3x^3-\zeta^3\xi^3y^3 \\ F &= 3x^3y^3z^3\Sic{332}\xi\eta\zeta-x^3y^3\zeta^3-y^3z^3\xi^3-z^3x^3\eta^3\FnM{en324}. \end{aligned}\]\FnT{en324}{Thus \[\begin{aligned} F &= -(yz\xi+zx\eta+xy\zeta)(yz\xi+\rho zx\eta+\rho^2xy\zeta)(yz\xi+\rho^2zx\eta+\rho xy\zeta) \\ \Phi &= -(\eta\zeta x+\zeta\xi y+\xi\eta z)(\eta\zeta x+\rho\zeta\xi y+\rho^2\xi\eta z)(\eta\zeta x+\rho^2\zeta\xi y+\rho\xi\eta z), \end{aligned}\] and it is worthy of notice that we have incidentally solved with quantic values for \(F\), \(\Phi\), \(U\), \(V\), \(W\) the simultaneous algebraico-diophantine equations \[\begin{gathered} U^3+V^3+W^3 = (a^3+b^3+c^3)\Phi-(\alpha^3+\beta^3+\gamma^3)F \\ UVW = abc\Phi-\alpha\beta\gamma F. \end{gathered}\]}
I now proceed to apply the foregoing results to the problem of determining the order in the co-ordinates of any derivative numbered \(j\) (where \(j = 3i \pm 1\)), \NFolio{S3}{356}which may be called its index, and shall prove that \emph{the order of any derivative is the square of its index}\Fn{The proof here supplied is sufficiently exact to dispel any reasonable doubt as to the truth of the law; but an exact proof which does not assume but demonstrates the non-existence of latent common measures to the reduced values of the co-ordinates of the connective to any two derivatives will be furnished under Title 5---one of the most surprising feats of demonstration which it has ever fallen to the author's lot to accomplish.}. It will also be shown that each of the derivatives above referred to will be of the form \(xU\), \(yV\), \(zW\), where \(U\), \(V\), \(W\) are quantics in \(x^3\), \(y^3\), \(z^3\) as variables, since these quantities satisfy the equation
\[(xU)^3+(yV)^3+(zW)^3+KxyzUVW = 0,\]
where
\[Kxyz = -x^3-y^3-z^3.\]

From this it follows that, calling \(x^3\), \(y^3\), \(z^3\); \(a\), \(b\), \(c\) respectively, the scheme of derivatives contains the various solutions of the algebraico-diophantine equation
\[aU^3+bV^3+cW^3-(a+b+c)UVW = 0,\]
and that, supposing the law of the squares to be demonstrated, \(U\), \(V\), \(W\) will be of the order \(\frac{1}{3}\{(3i \pm 1)^2-1\}\), that is, \(3i^2 \pm 2i\) in \(a\), \(b\), \(c\), where \(i\) is any integer. We thus see that the above equation admits of solutions in which \(U\), \(V\), \(W\) are of the orders \(1,\penalty300  5,\penalty300  8,\penalty300  16,\penalty300  21,\penalty300  33,\penalty300  40 \ldots\) respectively. It will hereafter be shown, in like manner, that the missing derivatives, whose indices are multiples of 3 (belonging to the arbitrary point and point of inflexion combined), will satisfy the equation
\[U^3+V^3+abcW^3-(a+b+c)UVW = 0,\]
where \(U\), \(V\), \(W\) will be necessarily of the orders \(3i^2 \pm 2i\), \(3i^2 \pm 2i\), \((i \pm 1)(3i \pm 1)\) respectively, \(i\), as before, representing any integer. Thus we see that, if \(a+b+c = 0\), the equations
\[aU^3+bV^3+cW^3 = 0 \text{ and } U^3+V^3+abcW^3 = 0\]
will admit of an infinite number of solutions in integers, when \(a\), \(b\), \(c\) are integer. This fact, as regards the latter equation, has been already pointed out by M. Lucas in this \emph{Journal}, and previously by the Abbé Pépin in his memoir in \emph{Liouville's Journal}, 2nd series, Tome \textsc{xv}.

Let us begin with applying the formulæ to obtaining the co-ordinates of the tangential.

Let
\[x^3+y^3+z^3+3kxyz = 0\]
be the equation to the cubic. If we take \(x\), \(y\), \(z\); \(x+\delta x\), \(y+\delta y\), \(z+\delta z\) two consecutive points, their connective will be the tangential.

Applying the formulæ just obtained, we shall obtain for its co-ordinates expressions each of the form \(P\delta x+Q\delta y+R\delta z\) with only one relation between \(\delta x\), \(\delta y\), \(\delta z\). Hence, if we write \(\delta z = \lambda\delta x+\mu\delta y\) the resulting ratios must be \NFolio{S3}{357}independent of \(\lambda\) and \(\mu\). Consequently we may make \(\delta z = 0\). The two connectives then become
\[\begin{gathered} x, y, z \\ x+\delta x, y+\delta y, z, \end{gathered}\]
and the co-ordinates of the tangential will therefore be proportional to
\[yz(x+\delta x)^2-z(y+\delta y)x^2 : zx(y+\delta y)^2-z(x+\delta x)y^2 : z^2\{xy-(x+\delta x)(y+\delta y)\}\]
that is, to
\[x(2y\delta x-x\delta y) : y(2x\delta y-y\delta x) :\Sic{333} z(x\delta y+y\delta x)\]
where
\[\delta x : \delta y :: y^2+kxz : x^2+kyz\Sic{334}.\]

Hence the co-ordinates required are as
\[x\{2y^3+x^3+3kxyz\} : y\{-2x^3-y^3-3kxyz\} : z(x^3-y^3),\]
that is, as
\[x(y^3-z^3) : y(z^3-x^3) : z(x^3-y^3),\]
a result which appears to have been first found by Cauchy for the general form, but previously by Euler, and before him by Fermat, for the case \(k = 0\).

If we write \(a\), \(b\), \(c\), instead of \(x\), \(y\), \(z\), and call the co-ordinates of the tangential \(x\), \(y\), \(z\), we might find their values by virtue of the condition that the connective of \(a\), \(b\), \(c\) and \(x\), \(y\), \(z\) is \(a\), \(b\), \(c\) over again. This furnishes the equations
\[\begin{aligned} bcx^2-a^2yz &= am \\ cay^2-b^2zx &= bm \\ abz^2-c^2xy &= cm, \end{aligned}\]
which may be satisfied by writing
\[\begin{gathered} x = a(b^3-c^3)\rho; \quad y = b(c^3-a^3)\rho; \quad z = c(a^3-b^3)\rho; \\ \Sic{335}(a^6+b^6+c^6-a^3b^3-b^3c^3-a^3c^3)\rho^2 = m; \end{gathered}\]
but whether or not the above is necessarily the only possible solution is not quite clear \emph{a priori}, and \emph{a posteriori} it looks as if the solutions might be manifold.

The co-ordinates of the point whose index is 4, that is, of the second tangential, will be those of the first tangential to the point
\[x(y^3-z^3) : y(z^3-x^3) : z(x^3-y^3),\]
namely,
\[\begin{gathered} x(y^3-z^3)\{y^3(x^3-z^3)^3+z^3(x^3-y^3)^3\} : y(z^3-x^3)\{z^3(y^3-x^3)^3+x^3(y^3-z^3)^3\} \\ : z(x^3-y^3)\{x^3(z^3-y^3)^3+y^3(z^3-x^3)^3\}, \end{gathered}\]
and are of the order 16.

To find the co-ordinates of the point whose index is 5, we may take the connective of the one last found, and of \(x\), \(y\), \(z\), that is, of 4 and 1. Let us \NFolio{S3}{358}call them \(xU\), \(yV\), \(zW\), and, for greater simplicity, denote \(x^3\), \(y^3\), \(z^3\), by \(u\), \(v\), \(w\). Then, omitting the common factor \(xyz\),
\[\begin{aligned} U = {}&(v-w)^2\{v(u-w)^3+w(u-v)^3\}^2 \\ &-(w-u)(u-v)\{w(v-u)^3+u(v-w)^3\}\{u(w-v)^3+v(w-u)^3\}, \end{aligned}\]
with similar quantities (\emph{mutatis mutandis}) set against \(V\) and \(W\).

These quantities will have the common measure
\[u^2+v^2+w^2-uv-uw-vw.\]

To prove this let either one of its factors, as \(u+\rho v+\rho^2w, = 0\). Then
\[v-u = \rho^2(w-v) \text{ and } u-w = \rho(w-v),\]
and the representative of \(U\) above written becomes
\[\{(v-w)^2-(w-u)(u-v)\}(w-v)^8 = (v^2+w^2+u^2-vw-uw-uv)(w-v)^8 = 0.\]
Hence the representative of \(U\) vanishes with, and therefore contains
\[u^2+v^2+w^2-uv-uw-vw\]
as a factor, and the same must evidently be true for the representatives of \(V\) and \(W\); hence, \(U\), \(V\), \(W\), will be of the order \(10-2\) or 8, in \(u\), \(v\), \(w\), and the co-ordinates \(xU\), \(yV\), \(zW\), of the order \(3.8+1\), that is, of the order 25 in \(xyz\).

The preceding demonstration depends essentially on the fact that my simplified formulæ for the co-ordinates of the connective of two points on a cubic fail, that is to say, become illusory, for a particular relation between the two points, as is easily seen; for let \(x\), \(y\), \(z\); \(x\), \(\rho y\), \(\rho^2z\) be two points on a cubic, then the formulæ for \(X\), \(Y\), \(Z\), the connective's co-ordinates, become
\[(\rho y.\rho^2z-yz)x^2; \quad (\rho^2z.x-xz\rho^2)y^2; \quad (x.\rho y-xy\rho^4)z^2,\]
that is, all vanish, whereas it may be remarked that the general expressions given at page \EdPage{\Pp{S3-354}{354}},
\[\begin{aligned} X &= (y^2\eta\xi-y\eta^2x+z^2\zeta\xi-z\zeta^2x)+K(yz\xi^2-\eta\zeta x^2) \\ Y &= (z^2\zeta\eta-z\zeta^2y+x^2\xi\eta-x\xi^2y)+K(zx\eta^2-\zeta\xi y^2) \\ Z &= (x^2\xi\zeta-x\xi^2z+y^2\eta\zeta-y\eta^2z)+K(xy\zeta^2-\xi\eta z^2), \end{aligned}\]
become the minors of
\[\begin{matrix} x^2 & \rho y^2 & \rho^2z^2 \\ (\rho^2-\rho)yz & (1-\rho^2)zx & (\rho-1)xy; \end{matrix}\]
that is,
\[(\rho^2-\rho)x(y^3-z^3), \quad (\rho-1)y(z^3-x^3), \quad (1-\rho^2)z(x^3-y^3),\]
which are the same as
\[x(y^3-z^3), \quad \rho^2y(z^3-x^3), \quad \rho z(x^3-y^3),\]
and remain perfectly valid.

\NFolio{S3}{359}This law of the failing case enables me to prove very easily the \emph{Law of Squares}, as follows:

Suppose it proved that for all indices inferior to \(6i\) the order of the derivative is equal to the square of its index; then, to prove that the same law is true up to \(6(i+1)\), it is only necessary to consider the cases of \(6i+1\), \(6i+5\), for, as regards the indices \(6i+2\) and \(6i+4\), the derivatives may be regarded as the tangentials of the derivatives to indices \(3i+1\) and \(3i+2\), and will consequently be of the orders \(4(3i+1)^2\) and \(4(3i+2)^2\), that is, \((6i+2)^2\) and \((6i+4)^2\) respectively.

Let us further suppose that for derivatives whose indices are inferior to \(6i\) the co-ordinates are of the form \(xU\), \(yV\), \(zW\); \(U\), \(V\), \(W\) being quantics in \(x^3\), \(y^3\), \(z^3\); then, obviously, from the mode of forming the tangential, this will be true for derivatives whose indices are \(6i+2\), \(6i+4\): for the tangential to \(xU\), \(yV\), \(zW\) is
\[xU(y^3V^3-z^3W^3), \quad yV(z^3W^3-x^3U^3), \quad zW(x^3U^3-y^3V^3).\]

Let us consider the point (1) whose co-ordinates \(x\), \(y\), \(z\) satisfy the equation
\[x^3+\rho y^3+\rho^2z^3 = 0.\]
For such a point
\[y^3-z^3 : z^3-x^3 : x^3-y^3 :: 1 : \rho : \rho^2,\]
and the point (2) becomes \(x\), \(\rho y\), \(\rho^2z\). Consequently the point (4) becomes \(x(y^3-z^3)\), \(\rho y(z^3-x^3)\), \(\rho^2z(x^3-y^3)\), the same as \(x\), \(\rho^2y\), \(\rho z\); hence the point (5), the connective of \((1, 4)\), becomes \(x(y^3-z^3)\), \(\rho y(z^3-x^3)\), \(\rho^2z(x^3-y^3)\), the same as \(x\), \(\rho^2y\), \(\rho z\), so that, denoting the derivatives by their indices,
\[\begin{gathered} 5 = 4 \quad 7 = 1, 8 = 1, 1 = 2 \quad 10 = 2, 8 = 2, 1 = 1 \\ 11 = 4, 7 = 4, 2 = 2 \quad 13 = 2, 11 = 2, 2 = 4, \text{ etc.} \end{gathered}\]

We have, thus, for all values of the point \(i\)
\[9i \pm 1,\Sic{336} 2, \pm 4 = 1, 2, 4,\]
when 1 is the point for which \(x^3+\rho y^3+\rho^2z^3 = 0\).

Hence, if \(p\), \(p'\) be any two points for which \(p-p' = 3\), then \(p\), \(p'\) will be respectively identical with some two out of the three points 1, 2, 4. And it will at once be seen that the simplified formulæ for the connective of any two of these three points become illusory.

Now the point \(6i+1\) is the connective of \(3i-1\) and \(3i+2\), and the point \(6i+5\) is the connective of \(3i+1\) and \(3i+4\).

Hence, in each of these cases, the simplified formulæ become illusory, that is, the expressions for each of the co-ordinates vanish when
\[x^6+y^6+z^6-x^3y^3-x^3z^3-y^3z^3\]
vanishes, and must therefore contain it as a common measure. Moreover, the simplified formulæ for the connective co-ordinates for the points \(xU\), \(yV\), \(zW\); \NFolio{S3}{360}\(xU'\), \(yV'\), \(zW'\) will contain \(x^2yz\), \(y^2zx\), \(z^2xy\), and will therefore have the common measure \(xyz\). Hence the values of the co-ordinates when freed from these common measures will be of the order in \(x\), \(y\), \(z\), \(2(3i-1)^2+2(3i+2)^2-9\) for the point \(6i+1\), and \(2(3i+1)^2+2(3i+4)^2-9\) for the point \(6i+5\), that is \((6i+1)^2\) and \((6i+5)^2\) respectively, and will obviously continue to be quantics in \(x^3\), \(y^3\), \(z^3\) multiplied by \(x\), \(y\), \(z\) respectively. Hence the theorem being true for index inferior to 6 is true universally.

It will be observed that any co-ordinate \(X\) of the point \(k\) must contain the \(X\) co-ordinate of the point \(k'\) where \(k'\) is any factor of \(k\); for if \(k = \delta k'\) the point \(k\) may be obtained by forming the point \(\delta\) to the point \(k'\), and it has been shown that the \(\delta\) derivative to any point has co-ordinates which contain respectively those of the initial point. Consequently the \(X\) co-ordinate to any point \(k\) may be resolved into factors containing a primitive part of the order \(\tau k\) (the totient of \(k\)) in the variables, and a non-primitive part containing the primitive part of each power of a prime contained in \(k\), and with the exception of the single factor \(x\) all the others will be quantics in \(x^3\), \(y^3\), \(z^3\); and, of course, the same remark applies to the other two co-ordinates \(Y\) and \(Z\). We might obtain the point \(m \ddagger n\) as the connective of \(m\), \(n\). In that case the simplified formulæ would give expressions of the order \(2(m^2+n^2)\) in \(x\), \(y\), \(z\); and as the actual order of the co-ordinates in those variables is \((m \ddagger n)^2\), it follows that when \(m-n \equiv 0\), mod. 3, there will be a common measure (a symmetrical function of \(x\), \(y\), \(z\)) of the order \((m-n)^2\), and when \(m+n \equiv 0\), mod. 3, of the order \((m+n)^2\) running through those expressions, and it might be desirable to ascertain its form; but without waiting to solve this problem\Fn{It is completely solved in the corollary to Title 5.}, which is irrelevant to the matter in hand, I shall proceed at once to consider the derivatives corresponding to indices which are multiples of the number 3, to obtain which it is only necessary, as will be seen immediately, to combine one given point of inflexion with one arbitrary point of the curve. But, before doing so, it may be well to notice, that while the preceding investigation serves to show that the abridged formulæ for the connective co-ordinates possess the common measure
\[xyz(x^6+y^6+z^6-x^3y^3-x^3z^3-y^3z^3),\]
it does not demonstrate categorically that there is no other; or that some power of the second factor above written other than the first might not be a common measure. Consequently, what we have strictly proved, as will be evident on reviewing the argument, is that the order to a derivative of the index \(3i \pm 1\) cannot \emph{exceed} the square of that index; but before I come to an end of the discussion I trust to be able to establish with \emph{Dirichletian} rigour that the order is actually equal to the square of the index\Fn{This anticipation (for it was only such when these words were written) will be found fully realised under Title 5.}.

\NFolio{S3}{361}\Head{\emph{Title} 2.---\emph{On the Completed or Continuously Numbered Scale of Rational Derivatives to an Arbitrary Point on a Cubic, of which one Point of Inflexion is given.}}
Let \(I\) be the given point of inflexion, and let any point (or system of points) and another point (or system of points respectively) collinear with the former in respect to \(I\) be called opposites. It is obvious that \((I, I) = I\), or that the inflexion is its own opposite. It will be convenient to denote the opposite to any point by the same index, but accented.

We have, then, obviously,
\[\begin{aligned} (p', p) = I; \quad (p')' = p \text{ and } (p', q)' = I, (p', q) &= (I, I), (p', q) \\ &= (I, p'), (I, q) = (p, q'). \end{aligned}\]

Let \((I'\Sic{337}, 2) = 3\); \((I'\Sic{338}, 5) = 6\); and in general \((I'\Sic{339}, 3i-1) = 3i\). This is matter of definition. Let, now, the infinite system \(1,\penalty300  2,\penalty300  3,\penalty300  4,\penalty300  5,\penalty300  6,\penalty300  7 \ldots\) and its opposite be regarded as a single group. I say, (1), that this will be a closed group, in the sense that a straight line drawn through any two points (contiguous or apart) of this double chain will cut the cubic in a third point included in the group, (2), that the new points will be rational in respect to the co-ordinates of the initial point and the given point of inflexion, and, (3), that the order in the variables for every point, without regard to its relation to the modulus 3, will be, as before, the square of its index.

I proceed to show that the connective of any two points in the double chain may be expressed as a single point therein. Several cases present themselves according to the form of each of the two connected points in respect to the modulus 3, except when the indices are congruent in respect to that modulus.

When the residues \((r, r')\), in respect to that modulus, are dissimilar, the result will in general be different according as one of them (as \(r\)) belongs to the higher or lower index.

In what follows it is to be understood that \(i \Elt j\).

\emph{Theorem} 1. To prove that
\[3i+1, (3j+1)' = 3j-3i\]
and
\[3i+2, (3j+2)' = (3j-3i)'.\]

[This will imply that
\[(3i+1)', 3j+1 = (3j-3i)'\]
and
\[(3i+2)', 3j+2 = 3j-3i.]\]

We have
\[\begin{aligned} &3i+1, (3j+1)' = (3i-1, 2), [(3j-1)', 2'] = (2, 2'), [3i-1, (3j-1)'] \\ &= (3i-1)', 3j-1 = [(3i-2)', 1'], (3j-2, 1) = (1, 1'), [(3i-2)', 3j-2] \\ &= 3i-2, (3j-2)'. \end{aligned}\] \NFolio{S3}{362}Hence,
\[\begin{aligned} 3i+1, (3j+1)' = 1, (3j-3i+1)' &= (1, 2), [(3j-3i-1)', 2'] \\ = (2, 2'), [1, (3j-3i-1)'] &= 1', (3j-3i-1) = 3j-3i \end{aligned}\]
and
\[3i-1, (3j-1)' = I, [3i-2, (3j-2)'] = (3j-3i)'.\]

\emph{Theorem} 2. To prove that
\[3i+1, (3j-1)' = (3i+3j)'\]
and
\[3i-1, (3j+1)' = 3i+3j.\]

[This will imply that
\[(3i+1)', 3j-1 = 3i+3j\]
and
\[(3i-1)', 3j+1 = (3i+3j)'.]\]

We have
\[\begin{aligned} 3i+1, (3j-1)' &= 3i-1, 2; (3j+1)', 2' = (3i-1)', 3j+1 \\ &= [(3i-2)', 1'], (3j+2, 1) = 3i-2, (3j+2)'. \end{aligned}\]
Therefore,
\[3i+1, (3j-1)' = 1, (3j+3i-1)' = (3i+3j)'\]
and
\[3i-1, (3j+1)' = I, [(3i-1)', 3j+1] = 3i+3j.\]

Collecting the results of these two theorems, we see that
\[\left.\begin{aligned} &3i \pm 1, (3j+1)' = 3j \mp 3i = (3i \mp 1)', 3j-1 \\ \text{and } &3i \pm 1, (3j-1)' = (3j \pm 3i)' = (3i \mp 1)', 3j+1 \end{aligned}\right\}, \tag{A}\]
so that, using \(p \overset{\circ}{-} q\) (where neither \(p\) nor \(q\) contains 3), to denote that one of the two numbers \(p+q\), \(p \sim q\), which is divisible by 3, \((p, q')\) is always either \(p \overset{\circ}{-} q\) or \((p \overset{\circ}{-} q)'\). Also
\[\begin{aligned} &3i+1, (3j)' = (3i-1, 2), [1, (3j-1)'] = (1, 2), [3i-1, (3j-1)'] \\ &= (3j-3i)', 1 = (1', 3j-3i+1), (2, 1) = [(1', 1), (3j-3i+1, 2)] \\ &= (3j-3i-1)'; \end{aligned}\]
again
\[\begin{aligned} &3i, (3j+1)' = (3i-1, 1'), [(3j-1)', 2'] = 1', (3j-3i)' \\ &= (1', 2'), [1, (3j-3i-1)'] = (1, 1'), [(3j-3i-1)', 2'] = 3j+1-3i; \end{aligned}\]
and lastly
\[3i, (3i+1)' = (3i-1, 1'), [(3i-1)', 2'] = I, 1' = 1.\]
Hence, collecting the results, \(3\iota\), \((3i+1)' = (3i+1) \sim 3\iota\), whatever the relation of magnitude may be between \(i\) and \(\iota\). Similarly,
\[\begin{aligned} 3i-1, (3j)' = (3i+1, 2), [1, (3j-1)'] &= (1, 2), [3i+1, (3j-1)'] \\ &= 1, (3i+3j)' = (3i+3j-1)'; \\ (3i)', 3j-1 = [(3i-1)', 1], (3j+1, 2) &= 1, (3i+3j)' = (3i+3j-1)'; \end{aligned}\]
and
\[(3i)', 3i-1 = [(3i-1)', 1], (3i+1, 2) = 1, (6i)' = (6i-1)'.\]
Hence, collecting the results, \(3i-1\), \((3\iota)' = (3i+3\iota-1)'\), and we have
\[\left.\begin{aligned} &3\iota, (3i+1)' = (3i+1) \sim 3\iota; & &(3\iota)', 3i+1 = [(3i+1) \sim 3\iota]' \\ &3\iota, (3i-1)' = 3i-1+3\iota; & &(3\iota)', 3i-1 = (3i-1+3\iota)'. \end{aligned}\right\} \tag{B}\] \NFolio{S3}{363}Also,
\[\left.\begin{aligned} &3\iota, 3i-1 = (3\iota-1, 1'), (3i-2, 1) = (3\iota-1, 3i-2)' = [(3i-1) \sim 3\iota]' \\ &3\iota, 3i+1 = (3\iota-1, 1'), (3i+2, 1) = (3\iota-1, 3i+2)' = (3\iota+3i+1)'. \end{aligned}\right\} \tag{B$'$}\]

It remains only to determine the connectives of \(3i\), \(3\iota\) and of \(3i\), \((3j)'\) or \((3i)'\), \(3j\), which is easily done, for
\[3i, 3\iota = (3i-1, 1'), (3\iota-1, 1') = (1', 1'), (3i-1, 3\iota-1) = 2', 3i+3\iota-2.\]

Hence (by A) \(3i\), \(3j = (3i+3j)'\) and consequently \((3i)'\), \((3\iota)' = 3i+3\iota\).

Again
\[3i, (3j)' = (3i-1, 1'), [(3j-1)', 1] = (1, 1'), [3i-1, (3j-1)'] = \text{(by theorem A)}\]
\(I\), \((3j-3i)' = 3j-3i\). Hence also \(3j\), \((3i)' = (3j-3i)'\).

These three results may be designated theorem C; and theorems A, B, B\('\), C collectively prove that the original scale \(1,\penalty300  2,\penalty300  4,\penalty300  5,\penalty300  7,\penalty300  8 \ldots\), which formed a closed system (so to say “group”), remains still closed when we complete it by insertion of multiples of 3, provided that we join on to the completed system \(1,\penalty300  2,\penalty300  3,\penalty300  4,\penalty300  5,\penalty300  6,\penalty300  7 \ldots\) the opposite system \(1',\penalty300  2',\penalty300  3',\penalty300  4',\penalty300  5',\penalty300  6',\penalty300  7' \ldots\).

\emph{In every case it will be observed the connective of two indices (disregarding the accent) is either their sum or their difference.}

The double scale may be formed by alternate addition of 1 and \(1'\) in the manner following:
\[\begin{gathered} 1, 1 = 2 \quad 1', 2 = 3 \quad 1, 3 = 4' \quad 1', 4' = 5' \quad 1, 5' = 6' \quad 1', 6' = 7 \\ 1, 7 = 8 \quad 1', 8 = 9 \quad 1, 9 = 10' \quad 1', 10' = 11' \quad 1, 11' = 12' \ldots \end{gathered}\]
which gives the numbers \(1,\penalty300  2,\penalty300  3,\penalty300  4',\penalty300  5',\penalty300  6',\penalty300  7,\penalty300  8,\penalty300  9,\penalty300  10',\penalty300  11',\penalty300  12'\), etc.; and, in like manner, by interchanging 1, \(1'\), we may obtain \(1',\penalty300  2',\penalty300  3',\penalty300  4,\penalty300  5,\penalty300  6,\penalty300  7',\penalty300  8',\penalty300  9',\penalty300  10,\penalty300  11,\penalty300  12\), etc.

The new points \(3, 6, 9 \ldots\); \(3', 6', 9' \ldots\) belong to the natural scales \(1, 2,\Sic{340} 5 \ldots\); \(1', 2',\Sic{341} 5' \ldots\) collectively and not respectively; and the accented and unaccented multiples of 3 might have had their significations interchanged without any impropriety. It is now necessary to extend the law of the order in the variables to these inserted points, and to prove that for them, as for the points in the natural scale, the order of any point, in the variables of the initial point, is the square of its index.

If the cubic be thrown into the canonical form \(x^3+y^3+z^3+kxyz\), the point \(x = 1\), \(y = -1\), \(z = 0\) may be taken to represent \(I\), and if \(x\), \(y\), \(z\) be the initial point 1, the co-ordinates of \(1'\) (the connective of 1 and \(I\)) become by the general formula \(yz\), \(zx\), \(z^2\), or, more simply, \(y\), \(x\), \(z\).

\NFolio{S3}{364}To find 3, then, we have to take the connective of \(y\), \(x\), \(z\) and \(x(y^3-z^3)\), \(y(z^3-x^3)\), \(z(x^3-y^3)\); its co-ordinates, accordingly, by the general formula, are
\[\begin{aligned} &yz(z^3-x^3)(x^3-y^3)y^2-x^3z(y^3-z^3)^2 \\ &xz(x^3-y^3)(y^3-z^3)x^2-y^3z(z^3-x^3)^2 \\ &xy(y^3-z^3)(z^3-x^3)z^2-yxz^2(x^3-y^3)^2; \end{aligned}\]
or, neglecting the common factor \(z\), the co-ordinates of 3 are
\[\begin{gathered} y^3(x^3-y^3)(x^3-z^3)+x^3(y^3-z^3)^2 \\ x^3(y^3-x^3)(y^3-z^3)+y^3(z^3-x^3)^2 \end{gathered}\]
and
\[xyz(z^3-x^3)(z^3-y^3)+xyz(x^3-y^3)^2;\]
or
\[\begin{gathered} y^3x^6+z^3y^6+x^3z^6-3x^3y^3z^3 \\ x^3y^6+z^3x^6+y^3z^6-3x^3y^3z^3 \end{gathered}\]
and
\[xyz(z^6+y^6+x^6-x^3y^3-z^3x^3-y^3z^3).\]

In the particular case where \(x^3+y^3+z^3 = 0\), these expressions (writing for greater brevity \(L\), \(M\), \(N\) for \(x^3\), \(y^3\), \(z^3\)) become
\[\begin{gathered} ML^2-(L+M)M^2+L(L+M)^2+3LM(L+M) \\ LM^2-(L+M)L^2+M(L+M)^2+3LM(L+M) \\ xyz[(L+M)^2+L^2+M^2-LM+(L+M)^2] \end{gathered}\]
or
\[\begin{gathered} L^3+6L^2M+3LM^2-M^3 \\ M^3+6M^2L+3ML^2-L^3 \\ 3xyz(L^2+LM+M^2); \end{gathered}\]
which remain equally good, as co-ordinates of the point 3 to the initial point \(x\), \(y\), \(z\), when the cubic is \(x^3+y^3+Cz^3\), as is easily seen by writing \(C^{\frac{1}{3}}z = \zeta\).

The point 3, it follows from what precedes, is of the order 9 in the variables \(x\), \(y\), \(z\), and the same will be true for \(3'\), which is obtained from 3 by the interchange of \(x\) and \(y\); but in order that these points may be arithmetically as well as algebraically rational, it is of course necessary that the given cubic may admit of being expressed under the form
\[Ax^3+Ay^3+Cz^3+Kxyz,\]
where \(A\), \(C\) and \(K\) are integers.

Again, since \(6 = 3', 3'\), 6 is the 2 of \(3'\), and similarly \(6'\) is the 2 of 3; since \(9 = 3', 6'\) and \(6'\) is the 2 of 3, 9 is the 3 of 3. So again, since \(12 = 3', 9'\) and \(9'\) is the 3 of \(3'\), 12 is the \((1, 3)\) of \(3'\), that is, the \(4'\) of \(3'\) or 4 of 3; and similarly \(12'\) is the 4 of \(3'\). So again,
\[\begin{aligned} &15 = (3', 12') = (1, 4) \text{ of } 3' = 5 \text{ of } 3', \text{ and } 15' = 5 \text{ of } 3 \\ &18 = (3', 15') = (1, 5') \text{ of } 3' = 6' \text{ of } 3' = 6 \text{ of } 3, \text{ and } 18' = 6 \text{ of } 3' \\ &21 = (3', 18') = (1, 6) \text{ of } 3' = 7' \text{ of } 3' = 7 \text{ of } 3, \text{ and } 21' = 7 \text{ of } 3' \\ &24 = (3', 21') = (1, 7) \text{ of } 3' = 8 \text{ of } 3', \text{ and } 24' = 8 \text{ of } 3; \\ &27 = (3', 24') = (1, 8') \text{ of } 3' = 9' \text{ of } 3' = 9 \text{ of } 3 \ldots. \end{aligned}\]

\NFolio{S3}{365}Hence, in general,
\[9i+3 = (3i+1) \text{ of } 3; \quad 9i+6 = (3i+2)' \text{ of } 3; \text{ and } 9i = 3i \text{ of } 3.\]

Consequently
\[3^q(3i+1) = (3i+1) \text{ of } 3 \text{ of } 3 \text{ of } 3 \ldots (q \text{ times repeated}),\]
and
\[3^q(3i+2) = (3i+2)' \text{ of } 3 \text{ of } 3 \text{ of } 3 \ldots (q \text{ times repeated}).\]

From this it follows, obviously, that \(3^q(3i \pm 1)\) and \([3^q(3i \pm 1)]'\) are each of the order \([3^q(3i \pm 1)]^2\) in the variables, and thus the law of the squares extends to all points alike in the completed scale.

\Head{\emph{Title} 3.---\emph{On Compound Derivation.}}
The object of what follows is to show that any derivative of a derivative has for its index (due regard being paid to the accents) the product of the numerical values of the indices of the operator and operand derivatives, that is to say, the \(i^?\) of \(j^? = ij^?\); the mark of interrogation denoting either a blank or an accent, as the case may be. Thus, while connection involves addition or subtraction, composition involves a process of multiplication.

(1) Let us consider the \(i\) of \(j\) when neither \(i\) nor \(j\) contains 3. Then
\[3k+1 \text{ of } j = (2 \text{ of } j), (3k-1 \text{ of } j) \text{ and } 3k+2 \text{ of } j = (1 \text{ of } j), (3k+1 \text{ of } j).\]

Suppose the theorem proved up to \(3k-1\). Then
\[\begin{aligned} &3k+1 \text{ of } j = 2j, 3kj-j = (3k+1)j \\ &3k+2 \text{ of } j = j, 3kj+j = (3k+2)j. \end{aligned}\]

Hence it is true up to \(3(k+1)-1\), and, being true when \(k = 1\) (since 1 of \(j = j\) and 2 of \(j = j, j = 2j\)), it is true universally.

In like manner, since 1 of \(j' = j'\) and 2 of \(j' = j',\penalty300  j' = I,\penalty300  (j,\penalty300  j) = (2j)'\), it may be shown that \(i\) of \(j' = (ij)'\). Moreover
\[1' \text{ of } j = j', \text{ and therefore } 2' \text{ of } j = (1' \text{ of } j), (1' \text{ of } j) = j', j' = 2j'\]
and
\[\begin{aligned} &(3k+1)' \text{ of } j = (2' \text{ of } j), [(3k-1)' \text{ of } j] \\ &(3k+2)' \text{ of } j = (1' \text{ of } j), [(3k+1)' \text{ of } j]; \end{aligned}\]
so that, if the equation \(i'\) of \(j = (ij)'\) holds good up to \(i = 3k-1\),
\[(3k+1)' \text{ of } j = [(3k+1)j]', \text{ and } (3k+2)' \text{ of } j = [(3k+2)j]';\]
so that the equation \(i'\) of \(j = (ij)'\) will hold good up to \(3(k+1)-1\), and, being true for \(k = 1\), is true universally.

In like manner, since \(1'\) of \(j' = j\), it will follow that \(i'\) of \(j' = ij\).

It remains to obtain the corresponding equations when \(i\), \(j\) are one or both of them multiples of 3.

\NFolio{S3}{366}Since 3 of \(3^q = (3^q,\penalty300  3^q),\penalty300  (3^q)' = (2.3^q)',\penalty300  (3^q)' = 3^{q+1}\),
\[\begin{gathered} 9 \text{ of } 3^q = 3 \text{ of } 3 \text{ of } 3^q = 3 \text{ of } 3^{q+1} = 3^{q+2}, \\ 27 \text{ of } 3^q = 3 \text{ of } 9 \text{ of } 3^q = 3 \text{ of } 3^{q+2} = 3^{q+3}, \text{ and so on.} \end{gathered}\]
Hence
\[3^p \text{ of } 3^q = 3^{p+q}.\]

Again,
\[\begin{aligned} 3 \text{ of } 3j+1 &= (3j+1, 3j+1), (3j+1)' \\ &= 6j+2, (3j+1)' = 9j+3 \text{ by A.} \end{aligned}\]
Hence
\[\begin{gathered} 3^2 \text{ of } 3j+1 = 3 \text{ of } 9j+3 = (18j+6)', (9j+3)' = 27j+9 \text{ by C,} \\ 3^3 \text{ of } 3j+1 = 3 \text{ of } 27j+9 = (54j+18)', (27j+9)' = 81j+27 \text{ by C,} \end{gathered}\]
and so on. Hence
\[3^p \text{ of } 3j+1 = 3^p(3j+1).\]

Again,
\[\begin{aligned} 3 \text{ of } 3j+2 &= (3j+2, 3j+2), (3j+2)' \\ &= 6j+4, (3j+2)' = (9j+6)' \text{ by A.} \end{aligned}\]
Hence
\[3^2 \text{ of } 3j+2 = 3 \text{ of } (9j+6)' = 18j+12, 9j+6 = (27j+18)' \text{ by C,}\]
and so on. Hence
\[3^p \text{ of } 3j+2 = [3^p(3j+2)]'.\]

Again,
\[\begin{aligned} 3j+1 \text{ of } 3^p &= (2 \text{ of } 3^p), (3j-1 \text{ of } 3^p) = (3^p, 3^p), (3j-1 \text{ of } 3^p) \\ &= (2.3^p)', (3j-1 \text{ of } 3^p) \end{aligned}\]
and
\[3j-1 \text{ of } 3^p = (1 \text{ of } 3^p), (3j-2 \text{ of } 3^p).\]

Suppose it true that \(3j-2\) of \(3^p = (3j-2)3^p\) for a certain value of \(j\). Then
\[3j-1 \text{ of } 3^p = 3^p, (3j-2)3^p = [(3j-1)3^p]'\]
and
\[3j+1 \text{ of } 3^p = (2.3^p)', [(3j-1)3^p]' = (3j+1)3^p.\]
But 1 of \(3^p = 1.3^p\); hence, for all values of \(j\),
\[\begin{aligned} &3j+1 \text{ of } 3^p = (3j+1)3^p = 3^p \text{ of } 3j+1 \\ &3j-1 \text{ of } 3^p = [(3j-1)3^p]' = 3^p \text{ of } 3j-1. \end{aligned}\]

Hence, by the well-known method of successive transformation, we obtain the following results:

When neither \(m\) nor \(n\) contains 3, when both contain 3, and when one of them contains 3 and the other is of the form \(3j+1\), we have
\[\begin{aligned} &m \text{ of } n = n \text{ of } m = m' \text{ of } n' = n' \text{ of } m' = mn \\ &m \text{ of } n' = n' \text{ of } m = m' \text{ of } n = n \text{ of } m' = (mn)'. \end{aligned}\]

In the remaining case (namely when of \(m\) and \(n\), one contains 3 and the other is of the form \(3j-1\)), we have
\[\begin{aligned} &m \text{ of } n = n \text{ of } m = m' \text{ of } n' = n' \text{ of } m' = (mn)' \\ &m \text{ of } n' = n' \text{ of } m = m' \text{ of } n = n \text{ of } m' = mn. \end{aligned}\]

This completes the algorithm of rational derivation.

\NFolio{S3}{367}\Head{\emph{Title} 4.---\emph{On Pertactile or Periodic Points on a Cubic Curve.}}
A pertactile point, or point of pluperfect tactility, on a general cubic is a point at which the cubic admits of a higher order of contact with another curve than is in general possible. Thus the points of inflexion are pertactile points, because a tangent at one of them will meet the curve in three consecutive points. The same is the case with Plücker's twenty-seven points, because at each of them a conic of closest contact will pass through six consecutive points, the sixth point in which any conic passed through five consecutive points cuts the curve coinciding, in this case, with the point of contact. So, in general, a curve of the \(i\)th order can only be made to pass through \(3i-1\) consecutive points situated at \(P\); but if the \(i\)th derivative of \(P\) is a point of inflexion, then the \(3i\)th point common to all curves of the \(i\)th order passing through \(3i-1\) consecutive points at \(P\) will coincide with \(P\), so that such curves will pass through \(3i\) consecutive points, and \(P\) may accordingly be termed a point of pluperfect tactility, or more briefly, a pertactile point.

To prove that this is the case, it is necessary, in the first place, to prove that, at a general point \(P\) in the cubic, the \(3i\)th point in which all curves of the \(i\)th order passing through \(3i-1\) consecutive points at \(P\) intersect the cubic, is the \((3i-1)\)th derivative of \(P\), which may be done inductively as follows:

Suppose \(P_{3i-1}\) is the residual of \(3i-1\) consecutive points at \(P\). To find the residual of \(3i+2\) consecutive points there, we may combine \(3i-1\) giving the residual \(P_{3i-1}\), two more of them giving the residual \(P_2\), and one giving \(Q\), \(R\), any two points collinear with \(P\). We then combine \((P_{3i-1}, P_2)\), \((Q, R)\) and obtain \(P_{3i+1}\), \(P_1\) which gives \(P_{3i+2}\) as the required residual. Hence the theorem, being true for \(P_2\) (the residual of two consecutive points at \(P\)) and true for \(P_{3(i+1)-1}\) if true for \(P_{3i-1}\), is true universally.

If, now, the residual of \(3i-1\) points at \(P\) is to fall at \(P\) we must have \(P_1 = P_{3i-1}\).

(1) Suppose \(i = 3k-1\), then \(P_1\), \(P_{i-1} = P_{i-1}\), \(P_{3i-1}\), that is \(P_i = P_{2i}\).

Hence \(P_i\) is a point of inflexion \(I\), or, as we may express it, \(P\) is an \(i\)th sub-derivative of such point, or \(P = I_{\frac{1}{i}}\).

(2) Suppose \(i = 3k+1\), then \(P_1\), \(P_2 = P_2\), \(P_{3i-1}\), that is \(P_1 = P_{3i+1}\).

Hence \(P_1\), \(P_{i+1} = P_{i+1}\), \(P_{3i+1}\), that is \(P_i = P_{2i}\), and, as before, \(P = I_{\frac{1}{i}}\).

(3) Suppose \(i = 3k\).

Then 1, \((i-1)' = (i-1)'\), \(3i-1\), that is \(i' = 2i = i', i'\). Consequently \(i'\), and therefore also \(i\), is a point of inflexion.

\NFolio{S3}{368}Hence, as in the other two cases, \(P\) is an \(i\)th sub-derivative of a point of inflexion\Fn{A sub-derivative of an inflexion may conveniently be termed a sub-inflexion.}, which may either be the point used to form the scale, or any of the eight other inflexions\Fn{The above formulæ show that \(i\), \(i'=3i=3i'\); hence \(3i\) and \(3i'\) coincide with the original point of inflexion, whereas \(i\), \(i'\), \(2i\), \(2i'\) need not coincide with the original point of inflexion.}.

It may be well to notice here that whilst \(P_i\), when \(i\) does not contain 3, is, as already shown, of the form \(xU\), \(yV\), \(zW\), it follows from the law of compound derivation, since \(P_3\) is of the form \(R\), \(S\), \(xyz\Theta\) (where \(R\), \(S\), \(\Theta\), like \(U\), \(V\), \(W\), are quantics in \(x^3\), \(y^3\), \(z^3\)) that \(P_i\), when \(i\) is a multiple of 3 or any power of 3, will be of the form \(M\), \(N\), \(xyz\Omega\) (where \(M\), \(N\), \(\Omega\) are still quantics in \(x^3\), \(y^3\), \(z^3\)).

Calling \(X\), \(Y\), \(Z\) any \(i\)th derivative to \(x^3+y^3+z^3+kxyz=0\), we must have \(X^3+Y^3+Z^3+kXYZ=0\); and, in order for such derivative to be a point of inflexion, it is necessary and sufficient that \(X=0\) or \(Y=0\) or \(Z=0\); combining these equations respectively with the given cubic, we shall obtain, in all, 3 times \(3i^2\) or \(9i^2\) points, sub-derivatives of the \(i\)th grade to one or other of the inflexions; but out of these, whether \(i\) be or be not divisible by 3, nine will correspond to \(x=0\), \(y=0\), or \(z=0\) combined with the curve, that is, will be the points of inflexion themselves. Moreover, unless \(i\) be a prime number, it follows from the law of compound derivation, combined with the fact that \(x\), \(y\), \(z\) enter distributively or collectively into the derived co-ordinates \(X\), \(Y\), \(Z\), that, if \(i'\) be any factor of \(i\), and \(X'\), \(Y'\), \(Z'\) the co-ordinates of the \(i'\)th derivative, \(Z\) will contain \(Z'\) and \(X\), \(Y\) or \(Y\), \(X\), will contain \(X'\), \(Y'\) respectively. There will thus be a \emph{primitive} part to \(X\), \(Y\), \(Z\) which results from driving out all the factors corresponding to any factor of \(i\) (unity included), and, if we suppose \(i=a^{\alpha}.b^{\beta}.c^{\gamma}\ldots\), the order of this primitive part in the variables \(x\), \(y\), \(z\), it is easy to see, will be
\[a^{2(\alpha-1)}.b^{2(\beta-1)}.c^{2(\gamma-1)}\ldots\{(a^2-1)(b^2-1)(c^2-1)\ldots\},\]
which may be called the quadri-totient to \(i\), and is the product of two factors, one the totient of \(i\) and the other what that totient becomes when \(+1\) is substituted throughout for \(-1\) in its expression, and which, if a name were needed for it, might be called the contra-totient.

The number of proper, or primitive, \(i\)th sub-derivatives of any point of inflexion will thus be the quadri-totient of \(i\) (just as the number of primitive \(i\)th roots of unity is the totient), and the total number of pertactile points of the \(i\)th grade, 9 times the quadri-totient of \(i\).

It is easy to see that the points corresponding to the non-primitive factors of \(X\), \(Y\), \(Z\) satisfy, but in an \emph{improper} manner, the conditions of the question. For, if \(i'\) is any sub-multiple of \(i\) \(\left(\text{say }i'=\frac{i}{\delta}\right)\) and \(P'\) is an \(i'\)th sub-derivative \NFolio{S3}{369}of a point of inflexion, through \(P'\) may be drawn \(\delta\) curves each of the order \(i'\) (constituting an improper curve of the order \(i\)), each passing through \(3i'\) consecutive points, and consequently their \emph{ensemble} passes through \(\delta.3i'\) or \(3i\) consecutive points. We have now obtained the generalization of the theorem of which the enumeration of the points of inflexion and Plücker's points constitute the two first steps, and it is very easy to calculate the number of pertactile points \(N\) of any given grade \(i\). Thus for
\[\begin{aligned} i&=1, 2, 3, 4, 5, 6, 7, 8, 9, 10, 11, 12\ldots\\ \frac{N}{9}&=1, 3, 8, 12, 24, 24, 48, 48, 72, 72, 120, 96\ldots \end{aligned}\]

The calculation is facilitated by the remark that if \(i\), \(j\) are prime to each other, the number of \((ij)\)th sub-derivatives to any one point of inflexion is the product of the number of \(i\)th by the number of \(j\)th sub-derivatives; the quadritotient obeying the same law as the totient in this particular.

If \(i\) is the grade of the pertactile point \(P\), so that \(P_1=P_{3i-1}\), then \(P_i\) is an inflexion, and \(P_{3i}\) is \(I\), the original inflexion. Moreover
\[\begin{gathered} P_1=P_1, \quad P_2=P_{3i-1}, \quad P_2=P_{3i+1}\\ P_2=P_1, \quad P_1=P_1, \quad P_{3i-1}=P_{3i-2}\text{ and also }=P_2, \quad P_4=P_{3i-2}, \quad P_4=P_{3i+2}\\ P_4=P_2, \quad P_2=P_2, \quad P_{3i-2}=P_{3i-4}\text{ and also }=P_2, \quad P_{3i+2}=P_{3i+4},\text{ and so on.} \end{gathered}\]
And again,
\[P'_3=P_3, \quad I=P_3, \quad P_{3i}=P'_{3i+3},\text{ and therefore }P_3=P_{3i+3};\]
and
\[P_{3i-3}=P'_{3i+3}, \quad P_6=P'_3, \quad P_6=P'_3\text{ whence }P_3=P'_{3i-1}\Sic{342};\]
\[P_6=P'_3, \quad P'_3=P'_{3i+3}, \quad P'_{3i+3}=P_{6i+6}\text{ and also }=P_{3i-3}, \quad P_{3i-3}=P'_{6i-6}.\]

Thus in general,
\[P_{3r+1}=P_{3i\pm(3r+1)}; \quad P_{3r-1}=P_{3r\pm(3r-1)}\Sic{343}\]
and
\[P_{3r}=P_{3i+3r}=P'_{3i-3r}.\]

Thus the natural scale
\[P_1P_2P_4P_5\ldots\]
and the completed scale
\[\left\{\begin{aligned} &P_1P_2P_3P_4P_5P_6\ldots\\ &P'_1P'_2P'_3P'_4P'_5P'_6\ldots \end{aligned}\right.\]
are each of them periodic, the period of the indices being \(3i\). We may, accordingly, describe pertactile by the simpler name of periodic points. Every complete set of periodic points forms a closed system. By a complete set is to be understood the \(9i^2\) sub-derivatives of the 9 points of inflexion, and by a closed system is to be understood one such that every connective and tangential of the points which it contains is itself a point of the system. According to what law such closed system may be resolved into partial closed systems must form the subject of further inquiry. When \(i=2\), the complete closed system of 36 points we know is resoluble into nine closed systems, each containing one point of inflexion and its three collinear anti-tangentials, and also, in four different ways, into three closed systems, each containing a collinear set of inflexions and their three sets of anti-tangentials.

\NFolio{S3}{370}We are now in a position to solve the problem of in-and-exscribed \(k\)-laterals.

Suppose \(k=3\), then \(2^3+1=3i\) where \(i=3\), and the point \(P_1\) will coincide with the point \(P_8\), provided \(P_3\) is a point of inflexion. So that the apices of the in-and-exscribed triangles are the 81 points which satisfy the equation \(P_3=P'_6\), of which 9 will correspond to the points of inflexion and 72 remaining over will give 24 finite triangles. If we denote by \(p\), \(p'\), \(p''\) three consecutive points in a straight line at any point of inflexion, \(pp'\), \(p'p''\), \(p''p\) form an infinitesimal triangle degenerating into a straight line, and this furnishes an improper solution of the question.

Calling \(M\), \(N\), \(xyz\Omega\) the co-ordinates of \(P_3\) when \(P_1=x\), \(y\), \(z\), the 72 points are given by combining the equation \(MN\Omega=0\) with the equation to the curve.

If \(k=4\), we make \(2^4-1=3i\) where \(i=5\), and if \(P_1=P_{3i-1}\), we have also \(P_1=P_{3i+1}\); and the apices of the quadrilateral are found by making \(P_i\), that is \(P_5\), a point of inflexion.

The general form of \(P_5\) being \(xU\), \(yV\), \(zW\), the proper sub-derivatives \(P_5\) result from \(UVW=0\) combined with the equation to the cubic, and there result \(\frac{9(25-1)}{4}\), that is 54 in-and-exscribed quadrilaterals.

Each point of inflexion may still be regarded as yielding an improper solution of the question, since \(pp'\), \(p'p''\), \(p''p'\), \(p'p\) may be viewed as a degenerate infinitesimal quadrilateral.

So when \(k=5\), making \(2^5+1=3i\), \(i=11\); and there will result \(\frac{9(11^2-1)}{5}=216\) in-and-exscribed pentagons.

Likewise, since \(\frac{2^7+1}{3}=43\), there result \(9\frac{43^2-1}{7}\), that is \(9.264\) or 2376 in-and-exscribed heptagons.

Let us now consider a case of \(k\) a composite number, and to fix the ideas, suppose \(k=15\). Make \(\frac{2^{15}+1}{3}=i\), then \(i=10923\). \(\frac{2^{15}+1}{3}\), \emph{by virtue of its form}, contains the factors \(\frac{2^3+1}{3}\) and \(\frac{2^5+1}{3}\), that is 3 and 11, and is in fact equal to \(3.11.331\). \(P_i\) will therefore be of the form \(xU_3U_{11}\mathbf{U}\), \(yV_3V_{11}\mathbf{V}\) \(zW_3W_{11}\mathbf{W}\) (\(xU_3\), \(yV_3\), \(zW_3\) corresponding to \(P_3\), and \(xU_{11}\), \(yV_{11}\), \(zW_{11}\) to \(P_{11}\)).

Accordingly \(\mathbf{U}\), \(\mathbf{V}\), \(\mathbf{W}\) will each be of the degree \((3.11.331)^2-3^2-11^2+1\), and the equation \(\mathbf{UVW}=0\), combined with the equation to the curve, will give the apices of the in-and-exscribed quindecagons, not including the improper solutions due to the points of inflexion, nor those due to the apices of the in-and-exscribed triangles or pentagons, which, in a certain but improper \NFolio{S3}{371}sense, each belong to the case of quindecagons. The number of apices of the proper quindecagons will therefore be \(9[(3.11.331)^2-3^2-11^2+1]\), comprising sub-inflexions of several grades, as follows: \(9(331^2-1)\) of the 331th grade, \(9(3^2-1)(11^2-1)\) of the 33rd grade, \(9(3^2-1)(331^2-1)\) of the 993rd grade, \(9(11^2-1)(331^2-1)\) of the 3641th grade, and \(9(3^2-1)(11^2-1)(331^2-1)\) of the 10923rd grade\Fn{It is obvious that any derivative of an inflexion is itself an inflexion. For instance, if \(J\) is an inflexion, \(J_2\) is the same as \(J\), and \(J_3\) (namely, \(J'\), \(J_2\)) is either \(J\), \(J_2\), that is \(J\), or \((I, J)\), \(J_2\), that is, \((I, J)\), \(J\), that is, \(I\) (\(I\) being some other point of inflexion). Hence if \(P_{\frac{i}{\delta}}\) is an inflexion, \(P_i\) is also an inflexion.}. The above number of apices may be written \(9[11^2.3^2(331^2-1)+(3^2-1)(11^2-1)]\), so that the number of quindecagons is \(9[11^2.3^2.22.332+8^2]\).

It may be noticed that the primitive algebraical factor of \(2^{15}+1\), namely 331, is a prime number. But the primitive part of \(2^k-1\) (\(k\) being even) or \(2^k+1\) (\(k\) being odd), that is \(2^k-1\) or \(2^k+1\) stripped of its obligatory factors dependent algebraically on the prime factors of \(k\), may be a composite number.

Thus, let us suppose \(k=9\), the problem being that of finding the nature and number of the in-and-exscribed nonagons. Here \(i=\frac{2^9+1}{3}=171\), \(2^9+1\) having, besides the obligatory factor \(2^3+1\) due to its algebraical form, the \emph{two} factors 3 and 19.

Taking each divisor of 171, namely 3, 9, 19, 57, 171, we see that the 3rd, 9th, 19th, 57th, and 171th sub-derivatives of the nine points of inflexion will each of them be an apex of an in-and-exscribed nonagon. Of these, the 3rd sub-derivatives, and they only, give improper solutions of the problem, they being the apices of the in-and-exscribed triangles. Hence the aggregate of proper apices and the corresponding nonagons separate into four distinct groups, corresponding to the primitive sub-derivatives of the 9th, 19th, 57th, and 171th grades respectively, of the inflexions. The number of the nonagons belonging to the several groups will be the quadritotients of 9, 19, 57, 171, that is \(9^2-9\), \(19^2-1\), \((19^2-1)(3^2-1)\), \((9^2-9)(19^2-1)\) respectively, that is \(171^2-9\), exactly the same as if 57 had been a prime number \(N\), in which case the \((3N)^2\) sub-derivatives of an inflexion of the grade \(3N\) would be subject to the deduction of \(9-1\) for in-and-exscribed triangles, and 1 for the point itself.

To make more clear the distinct solutions of which the problem of in-and-exscription of a \(k\)-lateral in general admits, consider the case of \(k=8\). Here
\[i=\frac{2^8-1}{3}=\frac{2^4-1}{3}(2^4+1)=85.\]

The first factor (the one algebraically contained in \(i\)) is 5 and the primitive algebraical factor is 17. The total number of octagonal apices \NFolio{S3}{372}will be \(9(85^2-5^2)\), the number \(5^2\) corresponding to the points of inflexion and the in-and-exscribed quadrilaterals. These \(255^2-15^2\) apices will consist of points of the form \(I_{\frac{1}{17}}\) and \(I_{\frac{1}{85}}\), the number of the former being \(9(17^2-1)\) and of the latter \(9(17^2-1)(15^2\Sic{344}-1)\).

It is easily seen that, in general, the number of apices of in-and-exscribed \(k\)-laterals is nine times the \emph{functional totient} of \(\left(\frac{2^k-\bar{1}^k}{3}\right)^2\), or, what is the same thing the number of apices is the functional totient of \((2^k-\bar{1}^k)^2\), as previously stated in Note to Proem in the last number of the \emph{Journal}; the number of \(k\)-laterals is, of course, the number of apices divided by \(k\). For instance, we thus have for the number of apices of quindecagons, nonagons, and octagons, respectively,
\[\begin{aligned} &(2^{15}+1)^2-(2^3+1)^2-(2^5+1)^2+(2^1+1)^2,\\ &(2^9+1)^2-(2^3+1)^2, \quad (2^8-1)^2-(2^4-1)^2, \end{aligned}\]
as found above.

Since \(i\) is odd, every divisor of \(i\) will necessarily be so too. Conversely, it is easy to prove that every odd sub-derivative of a point of inflexion is an apex of an in-and-exscribed polygon, and to determine the number of its sides. For let \(i\), any odd number, be given, and let \(k\) be the least number which will satisfy the condition that \(2^k-\bar{1}^k\) shall be a multiple of \(3i\), then the sub-inflexions of the \(i\)th grade will be the apices of an in-and-exscribed \(k\)-lateral. I give, in the annexed table, the values of \(k\) corresponding to a given value of \(i\), which, of course, are unique; whereas to a given value of \(k\), in general, several values of \(i\) will correspond.
\[\begin{array}{c||ccccccccccccc} i & 3 & 5 & 7 & 9 & 11 & 13 & 15 & 17 & 19 & 21 & 23 & 25 & 27\\ \hline k & 3 & 4 & 6 & 9 & 5 & 12 & 12 & 8 & 9 & 6 & 22 & 20 & 27 \end{array}\]
to which may be subjoined the reciprocal table
\[\begin{array}{ll} k=3 & i=3\\ k=4 & i=5\\ k=5 & i=11\\ k=6 & i=7, 21\\ k=7 & i=43\\ k=8 & i=17, 85\\ k=9 & i=9, 19, 57, 171\\ k=10 & i=31, 341\\ k=11 & i=683\\ k=12 & i=13, 15, 35, 39, 65, 91,\Sic{345} 195, 273, 455, 1365. \end{array}\]

\NFolio{S3}{373}To illustrate the way in which this table is formed, take the case of \(k=12\); then \(\frac{2^{12}-1}{3}=3.5.7\times 13\) where 3 belongs to \(k=3\), 5 to \(k=4\), 7 to \(k=6\); the values of \(i\) are found by taking the divisors of 1365, except those which are found set against \(k=3\), \(k=4\), \(k=6\), that is 3, 5, 7, 21.

The successive tangentials of any even-graded inflexional sub-derivative as \(2^qi\), where \(i\) is odd, will evidently consist of a chain of \(q\) points attached to the ring formed by the apices of an in-and-exscribed polygon of \(k\) sides, where \(k\) is the least number which makes \(2^k\pm 1\) divisible by \(3i\).

In all cases (since \(k\) is to have the minimum value which makes \(\frac{2^k\pm 1}{3}\) contain \(i\)) \(2k\) must be \(\tau(3i)\) or a submultiple of it, so that, if \(i=3^qj\), \(k\) is either \(3^q\tau j\) or a submultiple of it; when \(i=3^q\), since the cyclotomic functions of the first species \(\chi_3 2\), \(\chi_{3^2} 2\),\(\ldots\)\(\chi_{3^q} 2\) can only contain the first power of the intrinsic divisor 3, it follows that \(k=3^q=i\), as is seen in the table to be the case for \(i=3\), 9, 27; or, in other words, a \(3^q\)th sub-derivative of a point of inflexion is an apex of an in-and-exscribed polygon of \(3^q\) sides.

It may be as well to mention again here, by way of a remind, that the number of in-and-exscribed \(k\)-laterals whose apices are \(i\)th sub-derivatives of the inflexions, is always the \(k\)th part of nine times the quadritotient of \(i\); when \(i=3^q\) this number will be \(\frac{1}{3^{q-2}}\{3^{2q}-3^{2q-2}\}\), that is \(3^{q+2}-3^q\), being thus 24, 72, 216, etc., for triangles, nonagons, eikosiheptagons, etc.

\Head{\emph{Title 5.---An Exact Proof of the Scalar Law of Squares}.}
I will now give an exact proof of the law that the order in the variables of \(P_n\) is \(n^2\) in regard to the co-ordinates of \(P\), and furthermore that the co-ordinates when \(i=3m\pm 1\) are of the form \(xU\), \(yV\), \(zW\), and when \(i=3m\) are of the form \(M\), \(N\), \(xyz\Omega\); \(x\), \(y\), \(z\) being the co-ordinates of the primitive \(P_1\) and \(U\), \(V\), \(W\), \(M\), \(N\), \(\Omega\) quantics in \(x^3\), \(y^3\), \(z^3\). Of course the order of a point means the order of its system of co-ordinates \emph{expressed in its lowest terms}, that is to say when the values of the three co-ordinates have no common measure, and consequently the co-ordinates of any \emph{two} of them are relatively prime in an algebraical sense, as follows from the equation
\[X^3+Y^3+Z^3+kXYZ=0.\]

The law to be established comprises, it will be seen, two elements,---one numerical, the \emph{rule of squares}; the other formal, containing two rules, one regarding the \emph{distribution} of \(x\), \(y\), \(z\) between the co-ordinates, the other the quanticity of the parts not multiplied by \(x\), \(y\), \(z\) or \(xyz\) in respect to \(x^3\), \(y^3\), \(z^3\).

Let us suppose that the law is true up to \(n\) inclusive. I shall show that it is true up to \(2n\) inclusive.

\NFolio{S3}{374}(1) For the case of \(2i\) where \(i\Elt n\).

Let \(X\), \(Y\), \(Z\) be the system of co-ordinates to \(P_i\) in its lowest terms; then, by the law of compound derivation, \(P_{2i}\) is
\[X(Y^3-Z^3), \quad Y(Z^3-X^3), \quad Z(X^3-Y^3).\]

If these regarded as functions of \(X\), \(Y\), \(Z\) had any common measure \(X\), \(Y\) or \(X\), \(Z^3-X^3\) would have a common measure. Hence \(X\), \(Y\), \(Z\) would all have a common measure. Nor can they have any common factor \(F\), a function of \(x\), \(y\), \(z\). For in that case, when \(F=0\), we should have
\[Y^3-Z^3=0, \quad Z^3-X^3=0\text{ or }X^3=Y^3=Z^3,\]
and the arbitrary parameter \(k\) would be \(-3.1^{\frac{1}{3}}\), so that the cubic would become a triplet of straight lines, a supposition which falls outside the pale of the question.

Hence \(P_{2i}\) will be of four times the order of \(P_i\), and therefore, by hypothesis, of the order \(4i^2\), that is, \((2i)^2\). Also, obviously, the form \(xU\), \(yV\), \(zW\) or \(M\), \(N\), \(xyz\Omega\) (as the case may be) which exists for \(i\) is maintained for \(2i\), which is or is not divisible by 3 according as \(i\) is or is not so divisible.

(2) Let the index be any odd number less than \(2n\).

I shall first establish a Lemma concerning the co-ordinates given by my formulæ for the connectives of \(P\), \(Q\) and \(P'\), \(Q\), where \(P'\) is the opposite to \(P\) in respect to a given point of inflexion (say \(x=1\), \(y=-1\)), and
\[x^3+y^3+z^3+kxyz=0\]
is the equation to the cubic.

The connectives of
\[\begin{matrix} (u, v, w) & \text{ and of } & (v, u, w)\\ (u', v', w') & & (u', v', w') \end{matrix}\]
are represented respectively by
\[\left.\begin{aligned} vwu'^2-v'w'u^2\\ wuv'^2-w'u'v^2\\ uvw'^2-u'v'w^2 \end{aligned}\right\}\text{ and }\left\{\begin{aligned} &uwu'^2-v'w'v^2\\ &wvv'^2-w'u'u^2\\ &vuw'^2-u'v'w^2, \end{aligned}\right.\]
the 3rd co-ordinate being the same in both systems, which, of course, remain to be reduced to their simplest terms, being at present each of the order \(2i^2+2j^2\).

I say that the same quantity \(F\) cannot divide each of the two sets of quantities when \(u\), \(v\), \(w\); \(u'\), \(v'\), \(w'\) are derivatives, one of an even, the other of an odd grade of the same point on the cubic.

For, if so, let \(F=0\); then each quantity in the two systems becomes zero.

Call
\[\frac{u}{w}, \frac{v}{w}; \quad \frac{u'}{w'}, \frac{v'}{w'}, \quad r, s; \quad r', s'\text{ respectively.}\]

\NFolio{S3}{375}Then
\[\begin{gathered} \text{(1)}\quad sr'^2-s'r^2=0 \quad rr'^2-s's^2=0\quad\text{(3)}\\ \text{(2)}\quad rs'^2-r's^2=0 \quad r'r^2-ss'^2=0\quad\text{(4)}\\ \text{(5)}\quad rs=r's'. \end{gathered}\]

Writing \(r^3=R\), \(s^3=S\), \(r'^3=R'\), \(s'^3=S'\); 5, (3, 4), (1, 2) respectively give \(RS=R'S'\), \(RR'=SS'\), \(R'S=RS'\). The second and third of these combined give \(R^2=S^2\), \(R'^2=S'^2\) and the first and second combined give \(R'^2=S^2\). Hence, \(R^2=R'^2=S^2=S'^2\), and consequently the original equations (1), (2), (3) give \(S=S'\), \(R=R'\), \(R=S'\) or \(r^3=s^3=r'^3=s'^3\).

Let \(r=\alpha s\), \(r'=\beta s'\), \(s=\gamma s'\). Then \(\alpha^3=\beta^3=\gamma^3=1\), and all the equations (1), (2), (3), (4), (5) will easily be found to be satisfied when (and only when) \(\alpha=\beta\gamma\).

The equations \(r^3=s^3\), \(r'^3=s'^3\), that is, \(u^3=v^3\), \(u'^3=v'^3\), imply that the points \(P\), \(Q\) are two either distinct or identical anti-tangentials to the same point of inflexion \(x=1\), \(y=-1\). I say that this is impossible when \(P\), \(Q\) are derivatives of the degrees \(i\), \(j\) of the same point \(U\) on the curve, if \(i+j\) is an odd number. It must be noticed that \(P\) and \(Q\) (two Plückerian points belonging to the same point of inflexion \(I\)) are identical with \(P'\) and \(Q'\) respectively.

Any even-degreed derivative of \(P\) or \(Q\) is \(I\), and any odd-degreed derivative is the same point \(P\) or \(Q\) over again.

Let now \(i\mu-j\nu=1\). Then \(U=U_{i\mu-j\nu}\) will be (without regard to the modulus 3) the connective of \(U_{i\mu}\) and \(U_{j\nu}\), because we may substitute at will \(U_i'\) for \(U_i\) and \(U_j'\) for \(U_j\). But \(U_{i\mu}\) and \(U_{j\nu}\), if \(\mu\), \(\nu\) be both odd, will be \(U_i\) and \(U_j\) over again, or if \(\mu\), \(\nu\) be one odd and the other even, will be \(I\) and one of the two Plückerian points.

Hence \(U\) is the connective of \(I\) and a Plückerian point, or else of two Plückerians which are identical, or of two Plückerians (both appurtenant to \(I\)) which are distinct.

In the 1st and 3rd cases, then, \(U\) is a Plückerian, in the 2nd case a point of inflexion. But every derivative of a point of inflexion is a point of inflexion, and every even-degreed derivative of a Plückerian is also a point of inflexion; but by hypothesis (since one of the two numbers \(i\), \(j\) is even) an even-degreed derivative of \(U\) is a Plückerian, which is self-contradictory. Hence, it follows that the expressions given by \emph{my} formulæ for the connectives of \(P_i\), \(P_j\) and \(P_i'\), \(P_j\) when \(i+j\) is odd, say \(P\), \(Q\), \(R\); \(P'\), \(Q'\), \(R'\), cannot have a common factor; so that if \(M\) is a common measure of \(P\), \(Q\), \(R\) and \(M'\) of \(P'\), \(Q'\), \(R'\), \(M\) is relatively prime to \(M'\).

Let \(\phi\), \(\psi\), \(\omega\) be always understood to mean \(\phi(x^3, y^3, z^3)\), \(\psi(x^3, y^3, z^3)\), \(\omega(x^3, y^3, z^3)\); let \((\mu)\), \((\nu)\) be understood to mean the prime systems of co-ordinates \(u\), \(v\), \(w\); \(u'\), \(v'\), \(w'\) which represent \(\mu\), \(\nu\) (\(\mu\) and \(\nu\) being numbers, \NFolio{S3}{376}accented or unaccented, representing derivatives to the indices \(\mu\) and \(\nu\)); let \([\mu, \nu]\) represent the unreduced system of the co-ordinates of the connective of \(\mu\), \(\nu\), namely, \(v'w'u^2-vwu'^2\), \(w'u'v^2-wuv'^2\), \(u'v'w^2-uvw'^2\); \((\mu, \nu)\) the above system \emph{reduced} by elimination of the greatest common measure of its terms.

If \((\mu)\), \((\nu)\) are each of the form \(x\phi\), \(y\psi\), \(z\omega\), \([\mu, \nu]\) is of the form \(x^2yz\phi_1\), \(xy^2z\psi_1\), \(xyz^2\omega_1\), but \([\mu', \nu]\), that is, the unreduced connective of \(y\psi\), \(x\phi\), \(z\omega\); \(x\phi'\), \(y\psi'\), \(z\omega'\), is of the form \(z\phi_1\), \(z\psi_1\), \(xyz^2\omega_1\).

Again, if \((\mu)\) is of the form \(x\phi\), \(y\psi\), \(z\omega\) and \((\nu)\) of the form \(\phi_1\), \(\psi_1\), \(xyz\omega_1\), \([\mu', \nu]\), the unreduced connective of the systems \(y\psi\), \(x\phi\), \(z\omega\) and \(\phi_1\), \(\psi_1\), \(xyz\omega_1\), is easily seen to be of the form \(zx\Phi\), \(zy\Psi\), \(z^2\Omega\).

Furthermore, the order in the variables of \((p')\) is obviously the same as that of \((p)\).

Now it has been shown under Title 2 that
\[6i-1=(3i-1)', 3i \quad 6i-5=(3i-3)', (3i-2)' \quad 6i-3=(3i-2)', 3i-1.\]

If, then, \((3i)\) and \((3i-3)\)\Fn{\((3i-3)'\) will obviously be of the same form as \(3i-3\).} are of the form \(\phi\), \(\psi\), \(xyz\omega\), and \((3i-2)\), \((3i-1)\) each of the form \(x\phi\), \(y\psi\), \(z\omega\), it follows that \([6i-1]\) and \([6i-5]\) will be of the form \(zx\phi\), \(zy\psi\), \(z^2\omega\), and \([6i-3]\) of the form \(z\phi\), \(z\psi\), \(xyz^2\omega\).

The above inference suffices to show that, if, for all values of \(3\mu\pm 1\) and \(3\mu\) up to \(n\) inclusive, it be true that \((3\mu\pm 1)\) is of the form \(x\phi\), \(y\psi\), \(z\omega\) and of the order \((3\mu\pm 1)^2\), and \((3\mu)\) is of the form \(\phi\), \(\psi\), \(xyz\omega\) and of the order \((3\mu)^2\); then the same will be true up to \(2n\) inclusive.

That this is true for even values not exceeding \(2n\) appears from what has been already shown. Confining, then, our attention to odd numbers less than \(2n\); these must be representable by \(6i-5\), \(6i-3\) or \(6i-1\), and by hypothesis the form of each of the systems \((3i)\), \((3i-1)\), \((3i-2)\), \((3i-3)\) fulfils the conditions of the last paragraph but one; consequently the form of \([6i-5]\), \([6i-3]\), \([6i-1]\) will be \(zx\phi\), \(zy\psi\), \(z^2\omega\); \(z\phi\), \(z\psi\), \(xyz^2\omega\); \(zx\phi\), \(zy\psi\), \(z^2\omega\), namely, in every case the factor \(z\) will be contained in each term of the system \([(\iota-1)', \iota^?]\), which represents an unreduced system of co-ordinates of the point \(2\iota-1\), the mark of interrogation signifying a blank or an accent as the case may be.

But either the point 1 or the point \(1'\) will, in every case, correspond to the connective obtained by changing \((\iota-1)'\) into \(\iota-1\)\Fn{For, on consulting Title 2, it will be found that \emph{in every case}, if the arithmetical value of the index of \(P_i\), \(P_j\) is \(i\pm j\), that of \(P_i'\), \(P_j\) is \((\iota\Sic{346}\mp j)^?\).}; moreover, the unreduced system of co-ordinates to that connective will have the third term, say \(\pi\), in common with the unreduced system to \(2\iota-1\) above mentioned.

This contrary system we know must have the common factor \(\frac{\pi}{z}\) because 1 \NFolio{S3}{377}and \(1'\) are denoted by \(x\), \(y\), \(z\); \(y\), \(x\), \(z\) respectively. Hence the unreduced system for \(2\iota-1\) can have no other common factor except \(z\), which they have been shown to have; since, were it otherwise, the \emph{two} contrary systems would have some quantity contained in \(\frac{\pi}{z}\) for a joint common measure, which has been proved to be impossible.

Hence, the form of \((2\iota-1)\) is \(x\phi\), \(y\psi\), \(z\omega\) or \(\phi\), \(\psi\), \(xyz\omega\) according as \(2\iota-1\) is not or is divisible by 3, and its order is in all cases \(2(\iota-1)^2+2\iota^2-1\), that is, \((2\iota-1)^2\).

Hence the form-law of distribution of the simple powers of the variables \(x\), \(y\), \(z\) and of the quanticity in \(x^3\), \(y^3\), \(z^3\) of the multipliers of \(x\), \(y\), \(z\) or of 1, 1, \(xyz\), as well as the numerical law that the order of any derivative is the square of its index, will be true up to \(2n\) inclusive if true up to \(n\) inclusive; and being true for \(n=1\), is true universally.

As a corollary we may now do away with the restriction of \(i+j\) being odd, and affirm that in all cases (the futile one of \(i=j\) alone excepted), if the reduced system of co-ordinates to the connective of \(P_i\), \(P_j\) be \(F\), \(G\), \(H\), and to that of \(P_i'\), \(P_j\) be \(F'\), \(G'\), \(H'\), then the unreduced system expressing those connectives given by my formulæ of connection will be \(H'F\), \(H'G\), \(H'H\); \(HF'\), \(HG'\), \(HH'\), respectively; for the two systems of unreduced co-ordinates (each of the order \(2i^2+2j^2\)) contain, one of them a common factor of the order \((2i^2+2j^2)-(i-j)^2\), that is, \((i+j)^2\), the other a common factor of the order \((2i^2+2j^2)-(i+j)^2\), that is, \((i-j)^2\), and these two factors being prime to each other, their product must be contained in the term common to the two systems, and being of the same order \((i+j)^2+(i-j)^2\) as that common term, must be equal to it.

Hence, if \(\pi\) be the common unreduced term, and \(H\), \(H'\) the two reduced terms, we must have \(\pi=\frac{\pi}{H}\cdot\frac{\pi}{H'}\) or \(\pi=HH'\), as was to be shown.

As a matter rather of curiosity than of real importance I will state the analogous law when the connective and cross-connective between two derivatives is expressed by Cauchy's formulæ instead of my own. These formulæ, it will be remembered, give for the co-ordinates of the connective of \(u\), \(v\), \(w\); \(u_1\), \(v_1\), \(w_1\) the minor determinants of the matrix
\[\begin{vmatrix} vw_1-v_1w; & w_1u-wu_1; & uv_1-u_1v\\ uu_1; & vv_1; & ww_1 \end{vmatrix}\]
If, now, the prime system of co-ordinates to the connectives of \(P_i\), \(P_j\); \(P_i'\), \(P_j\) be denoted as before by \(F\), \(G\), \(H\); \(F'\), \(G'\), \(H'\), I find by calculation that the Cauchian formulæ will present these two systems under the unreduced forms
\[\begin{aligned} &(F'+G')F, \quad (F'+G')G, \quad (F'+G')H\\ &(F+G)F', \quad (F+G)G', \quad (F+G)H', \end{aligned}\] \NFolio{S3}{378}between which there is no common term; and consequently, had I not discovered my own simpler formulæ, the method of proof of the Law of Squares which I have employed would have been inapplicable, and it is not easy to see what other strict method of proof could have taken its place.

I have thus accomplished the very difficult task of proving a negative, in this instance the non-existence of \emph{latent} common factors to the co-ordinates of the connective of any two given derivatives. I might have founded a much easier proof of the Law of Squares upon Mr Franklin's geometrical solution of the problem of finding the number of in-and-exscribed \(k\)-laterals to a cubic (if one could feel quite assured \emph{à priori} of the strict logic of the process\Fn{In that solution the apices are found as the intersections of the cubic with another curve. Certain of these intersections are seen from geometrical considerations to count twice, and others three times; but while we have no reason to suppose any further cause of reduction, the non-existence of such cause is not proved.---F. F.}) as follows: He has virtually found (\emph{vide} last number of the \emph{Journal}) that the number of apices of the in-and-exscribed \(k\)-laterals of \emph{every kind} [and not excluding the points of inflexion] is \((2^k-\bar{1}^k)^2\). If, then, \(2^k-\bar{1}^k=3i\), it follows from what has been shown in the preceding pages, that the order of \(P_i\) in the co-ordinates of \(P\) is \(\frac{1}{9}(3i)^2\), that is, \(i^2\).

Let now \(i'\) be any number whatever, and \(\tau\) the totient of \(3i'\); then \(\tau\) is even, and, by Fermat's Theorem, \(2^{\tau}-\bar{1}^{\tau}=3i'i''\).

Hence, if \(\mu'\), \(\mu''\) are the orders of \(P_{i'}\), \(P_{i''}\) respectively, the law of compound derivation will suffice to lead to the conclusion that \(\mu'\mu''\) will be the order of \(P_{i'i''}\), and accordingly \(\mu'\mu''=i'^2i''^2\); but \(\frac{\mu'}{i'^2}\), \(\frac{\mu''}{i''^2}\), it has been proved under a preceding Title, are neither of them greater than unity: hence each of them is equal to unity, and \(i'^2\) is the order of \(P_{i'}\), as was to be shown.

\ShortRule
\Head{\textsc{Addendum on the Degorder of the Derivatives to a Point on a Cubic in the Natural Scale.}}
Let \(n\) be any number not divisible by 3. The \(n\)th derivative, it has been proved, is of the order \(n^2\) in the variables. It remains to determine its \emph{degree in the coefficients.}

When \(n=2\) we know that the degorder is \([4; 4]\), each new co-ordinate being one of the minors of the rectangular matrix
\[\begin{vmatrix} \frac{dU}{dx} & \frac{dU}{dy} & \frac{dU}{dz}\\ \frac{dH}{dx} & \frac{dH}{dy} & \frac{dH}{dz} \end{vmatrix},\]
where \(U\) is the cubic and \(H\) its Hessian.

\NFolio{S3}{379}Suppose \(\nu\) to be the degree in the coefficients of the \(n\)th derivative. Then the degree of the \((2n)\)th derivative regarded as the second of the \(n\)th will be \(4\nu+4\), and regarded as the \(n\)th of the second will be \(n^2.4+\nu\), and these two must be equal. Hence \(3\nu=(n^2-1)4\) or \(\nu=\frac{4}{3}(n^2-1)\).

Hence the degorder of any \(n\)th derivative in the natural scale is \(\left[\frac{4n^2-4}{3}; n^2\right]\). If we substitute the co-ordinates of this derivative in the given cubic \(U\), the result must be of the form \(U.R\) and will be of the degorder \([1+4n^2-4; 3n^2]\). Hence \(R\) is of the degorder \([4n^2-4; 3n^2-3]\). If the well-known covariant of the degorder \([12; 9]\) be called \(J\), \(R\) is of the same degorder as \(J^{\frac{n^2-1}{3}}\), and possibly may be found to be identical with it. To corroborate the validity of the determination of the degorder of the \(n\)th derivative, we may proceed as follows:

Imagine, at first, the cubic to be reduced to the canonical form \(x^3+y^3+z^3-3kxyz\). The connective of \(P_1\), \(P_2\) in its reduced form is \(x\), \(y\), \(z\); but in its unreduced form and prior to all simplification, will, by virtue of the theory (Titles 1 and 5), be of the form \(Mx\), \(My\), \(Mz\) where
\[\begin{aligned} M=x^3y^6+y^3z^6+z^3x^6+x^6y^3+y^6z^3+z^6x^3-6x^3y^3z^3\\ +kxyz(x^6+y^6+z^6-y^3z^3-z^3x^3-x^3y^3)\FnM{en325}; \end{aligned}\]\FnT{en325}{It is worthy of remark that, if we make \(U=0\), so that \(3kxyz\) becomes equal to \(x^3+y^3+z^3\), the expression in the text for \(M\) gives \(3M\) equal to the norm of \(x+1^{\frac{1}{3}}y+1^{\frac{1}{3}}z\), namely, \[(x^3+y^3+z^3)^3-27x^3y^3z^3.\]}
consequently \(M\) expressed (as I shall hereafter suppose) in terms of the original coefficients and variables, will be of the degorder \([9; 9]\): for \(Mx\), \(My\), \(Mz\) are of the degorder \([1+2.4; 2(1+4)]\), that is, \([9; 10]\)\Fn{In fact, \(M\), as may easily be shown, is the covariant \(\left[\Sigma\left(\frac{dU}{dy}\cdot\frac{dH}{dz}-\frac{dU}{dz}\cdot\frac{dH}{dy}\right)\frac{d}{dx}\right]^2U\), in other words the symmetrical determinant of the 5th order formed by double-bordering the Hessian matrix with the differential derivatives of the Hessian and of the original cubic.}. Also the degorder of \(P_4\) will be \([4+4.4; 16]\), that is, \([20; 16]\).

Suppose now we wish to find the degorder of \(P_5\).

The unreduced connective of \(P_1\), \(P_4\) will be of the form \(MX\), \(MY\), \(MZ\), where \(X\), \(Y\), \(Z\) are the reduced co-ordinates and \(M\) is exactly the same thing as before. The degorder of the unreduced co-ordinates will be \([1+2.20; 2(1+16)]\), that is, \([41; 34]\); and consequently, subtracting \([9; 9]\), the degorder of \(X\), \(Y\), \(Z\) will be \([32; 25]\), that is, \(\left[4\frac{5^2-1}{3}; 5^2\right]\).

So, again, to find \(P_7\) we may regard it as the connective of \(P_2\), \(P_5\). The unreduced degorder of \(P_7\) will thus be seen to be \([1+2(4+32); 2(4+25)]\), that is, \([73; 58]\), and subtracting, as before, \([9; 9]\), the degorder of the \NFolio{S3}{380}reduced co-ordinates of \(P_7\) becomes \([64; 49]\), that is, \(\left[4\frac{7^2-1}{3}; 7^2\right]\), agreeable to what has been previously found; and so, in general, supposing the degrees of \(P_{\mu}\) and \(P_{\mu+3}\) in the coefficients to be \(4\frac{\mu^2-1}{3}\) and \(4\frac{(\mu+3)^2-1}{3}\), the unreduced degree of \(P_{2\mu+3}\) will be \(1+8\left\{\frac{\mu^2-1}{3}+\frac{(\mu+3)^2-1}{3}\right\}\), from which subtracting 9, the reduced degree becomes \(8\left\{\frac{2\mu^2+6\mu+4}{3}\right\}\), which is the same thing as \(4\left\{\frac{(2\mu+3)^2-1}{3}\right\}\), as ought to be the case. There is, therefore, no loophole for doubt left open as regards the degorder of any \emph{natural} derivative to the index \(k\) (a number necessarily of the form \(3i\pm 1\)) being \([\frac{4}{3}(k^2-1); k^2]\), a notable result!

We are now in possession of a method for finding any natural derivative to the index \(n\). If \(n\) is even, it may be derived immediately from the derivative to the index \(\frac{n}{2}\). If \(n\) is odd, it must be of the form \(2\mu+3\) where \(\mu\) is not divisible by 3.

Taking \(P\) as the initial point, \(P_{\mu}\) and \(P_{\mu+3}\) may be considered as known. Calling their co-ordinates \(X\), \(Y\), \(Z\); \(X_1\), \(Y_1\), \(Z_1\) respectively, and substituting \(\lambda X+\mu X_1\), \(\lambda Y+\mu Y_1\), \(\lambda Z+\mu Z_1\) in the equation to the cubic, we shall obtain an equation of the form \(\lambda^2\mu B+\lambda\mu^2C=0\). The unreduced co-ordinates of \(P_{2\mu+3}\) will then be \(CX-BX_1\), \(CY-BY_1\), \(CZ-BZ_1\), which will contain a common measure \(M\) of the degorder \([9; 9]\), and \(\frac{CX-BX_1}{M}\), \(\frac{CY-BY_1}{M}\), \(\frac{CZ-BZ_1}{M}\) will be the expression for the point \(P_{2\mu+3}\) in its simplest terms.

More generally, if \(n=2\mu+3i\), we may obtain, in like manner as above, the unreduced co-ordinates of the connective to \(P_{\mu}\), \(P_{\mu+3i}\), and, by an easy calculation, it will be found that the new common measure will be of the degorder \([12i^2-3; 9i^2]\), and will be constant, that is, independent of \(\mu\) for any given value of \(i\), and identical with the common measure to the unreduced co-ordinates of \(P_{3i+2}\) regarded as the connective to \(P\) and \(P_{3i+1}\).

It is well worthy of remark that if \(X\), \(Y\), \(Z\) be the co-ordinates of any derivative, and \(\xi\), \(\eta\), \(\zeta\) contragredient to \(x\), \(y\), \(z\), \(X\xi+Y\eta+Z\zeta\) will be an invariantive concomitant to the given cubic. This gives rise to a new series of reflexions, the development of which must be deferred to a more convenient occasion\Fn{It is obviously a step towards the attainment of the desideratum of finding the general expression for any derivative in an explicit form, or, at all events, by explicit processes and without the necessity for division of the unreduced co-ordinates by a common measure. This latter, it should be observed however, by virtue of what is stated above, is always known \emph{à priori.}}.

\NFolio{S3}{381}\Head{CHAPTER I.}
\Head{\textsc{Excursus C.---On the Trisection and Quartisection of the Roots of Unity to a Prime-Number Index.}}
What follows, so far as it relates to the trisection of the primitive roots of unity, may be regarded as auxiliary to Postscriptum 2, inasmuch as it establishes the equation in \(\omega\) which, when \(x=\frac{\omega-1}{3}\), becomes the equation there assumed. The rest is episodical, except so far as it may be regarded as correlative to the subject matter of Titles 1 and 2 of Excursus A\Fn{In any future redistribution of the contents of the entire memoir, it would be proper to incorporate the matter contained in Postscriptum 2, pp. \EdPage{\Pp{S3-345}{345}---\Pp{S3-347}{347}}, with this Excursus.}.

It will be seen that the equations to a system of three and four periods, usually obtained by long and tedious processes, may, with the aid of one simple and well-known principle, be deduced by processes almost elementary in their character, and into which enter no algebraical calculations except of the very easiest kind.

A sketch of the method was laid by me before the Scientific Congress held at Rheims in the month of August last.

The index \(p\) of the roots is, as usual, supposed to be a prime number; \(e\) is the number of the periods, \(f\) the number of roots whose sum forms a period, so that \(ef=p-1\); the periods themselves will be called \(\eta\), namely, \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_e\).

\Head{\emph{Preliminaries.}}
1. I say, in the first place, that the sum of the \(i\)th powers of the periods will be congruous to \(-f^{i-1}\) in respect to the modulus \(p\).

For, were it not that in the development of the \(i\)th power of any one of the \(\eta\)'s some of the combinations of the powers of the roots were unity, it is obvious that we should have \(\Sigma\eta^i=-ef^i\div(p-1)\), that is, \(-f^{i-1}\), and that we might regard every term in such development as equivalent to \(-\frac{1}{p-1}\), without affecting this result. The existence of terms equal to unity will render it necessary to substitute for any such term 1 instead of \(-\frac{1}{p-1}\), in order to obtain a correct result, and if there be \(N\) of them, the correction to be introduced will be \(N\left(1+\frac{1}{p-1}\right)\), that is, \(\frac{N}{p-1}.p\); but as it is obvious that the result must be an integer, it follows that \(N\) must be double\Sic{347} by \NFolio{S3}{382}\((p-1)\), and consequently the value of \(\Sigma\eta^i\) \emph{to modulus \(p\)} will be \(-f^{i-1}\), that is, \(-\left(\frac{p-1}{e}\right)^{i-1}\), as was to be shown.

2. From the above it follows that \emph{to modulus \(p\)},
\[\Sigma(e\eta+1)^i\equiv(-1)^i+e(-1)^{i-1}+e\frac{e-1}{2}(-1)^{i-2}+\text{ etc., }\equiv(-1+1)^e\equiv 0,\]
or, in other words, \(\Sigma(e\eta+1)^i\) is divisible by \(p\).

But, if \(s_i\) and \(\sigma_i\) represent, respectively, the sum of the \(i\)ary combinations and \(i\)ary powers of the roots of an equation, we know that \((-)^is_i=\) coefficient of \(x^i\) in \(e^{-\sigma_1x-\frac{\sigma_2}{2}x^2-\frac{\sigma_3}{3}x^3\ldots}\), so that \(s_i\) multiplied by numbers none exceeding \(i\), is expressible as the sum of integer multiples of \(\sigma_{\lambda}\sigma_{\mu}\sigma_{\nu}\ldots\) where
\[\lambda+\mu+\nu+\ldots=i.\]

3. Consequently, \(s_i\) multiplied by integers none greater than \(i\), when the roots in question are the \(e\) values of \(e\eta+1\) and \(i>0\), will be divisible by \(p\), and consequently, since \(e\) is less than \(p\), all the coefficients of the equation to which those roots appertain will be divisible by \(p\), the first, of course (which is unity), excepted.

Since \(\Sigma(e\eta+1)=e\Sigma\eta+e=0\), the equation whose roots are \(\omega_1\), \(\omega_2\), \(\ldots\) \(\omega_e\) where \(\omega=e\eta+1\) will be of the form \(\omega^e+P\omega^{e-2}+Q\omega^{e-3}+\) etc., where \(P\), \(Q\), etc., each contain \(p\); and I may remark, incidentally (although the fact is immaterial to the object in view), that, as may easily be seen, \(\Sigma\omega^i\) will be divisible not only by \(p\) but also by \(e\), and that consequently the coefficient of \(\omega^{e-i}\), in the above equation, will contain the greatest common divisor to \(e\) and \(i\).

4. The coefficient \(P\) has one or the other of two determinate algebraical values according as \(f\), that is, \(\frac{p-1}{e}\), is even or odd.

In the former case, the congruence \(x^e+1\equiv 0\) [mod \(p\)] is soluble, and in the latter, insoluble. Accordingly, in the latter case, we shall have \(\Sigma\eta^2=-f\), and in the former \(\Sigma\eta^2=p-f\), and in each case \(\Sigma\eta^2\) will be an odd number. Also, when \(f\) is odd (which involves the necessity of \(e\) being even)
\[\Sigma\omega^2=\Sigma(e\eta+1)^2=-e^2\frac{p-1}{e}-2e+e=-ep,\]
and when \(f\) is even \(\Sigma\omega^2\) will be this result augmented by \(e^2p\), that is, \((e^2-e)p\).

Consequently, \(P=\frac{e}{2}p\), or \(=-\frac{e^2-e}{2}p\), according as \(f\) is odd or even.

\NFolio{S3}{383}Thus, when \(e=3\), \(f\) being necessarily even, \(P=-3p\), and when \(e=4\), \(P=-6p\), or \(=2p\), according as \(\frac{p-1}{4}\) is even or odd\Fn{When \(e=2\), \(P=p\) or \(-p\) according as \(f\) is odd or even, so that the equation in \(\omega\) takes the known form \(\omega^2\pm p=0\).}.

5. With regard to what immediately follows it will also be necessary to determine the \emph{form} of \(Q\) in respect to certain moduli for the cases of \(e\) equal to 3 and \(e\) equal to 4. In the former case
\[\Sigma\omega^3=\Sigma(e\eta+1)^3=\Sigma(e^3\eta^3+3e^2\eta^2+3e\eta+1)\equiv 3\text{ mod }9,\]
and consequently, since \(Q=-\frac{1}{3}\Sigma\omega^3\), \(-3Q\equiv 3\) mod 9 and \(-Q\equiv 1\) mod 3.

In the latter case, that is, when \(e=4\), since \(\Sigma\eta^2\) is always odd \(\Sigma\omega^3\) [to mod 32] \(\equiv 16-12+4\), that is, \(\equiv 8\), and, consequently, \(-3Q\equiv 8\) to that modulus.

These \emph{preliminaries} being established, I will now proceed to state the principle referred to in the exordium.

\Head{\emph{Principle.}}
A rational integer function of any set of periods of the roots of unity whose coefficients are all whole numbers, which does not change its value for a circular substitution executed upon the periods, it is well-known, must be an integer number; but to this I add that if such function, without changing its arithmetical value, undergoes a change of sign when such a substitution is made, it must necessarily be an integer number multiplied by the difference of the two periods into which the entire sum of the roots may be divided, that is to say, will be a multiple of \(\surd p\), when \(p\) is of the form \(4K+1\) and of \(\surd(-p)\), when \(p\) is of the form \(4K-1\)\Fn{To put the matter more clearly, call the alternating function \(F\) and the difference spoken of \(\Delta\). Then \(\Delta F\) is invariable in sign as well as in magnitude for the circular substitutions in question. Hence \(F=\frac{\text{An Integer}}{\surd(\pm p)}\) but \(F^2\) is an Integer; therefore \(F=\) An Integer \(\surd(\pm p)\). \textsc{q.e.d.}}.

As an example, the product of the differences of the roots of the equation in \(\eta\) will be an integer number when \(e\), the number of the periods, is odd, and an integer number multiple of \(\surd p\) or \(\surd(-p)\) (according as \(\frac{p-1}{2}\) is even or odd), when the number of periods is even. As another example, if \(e=2\epsilon\), the function
\[(\eta_0-\eta_{\epsilon})(\eta_1-\eta_{\epsilon+1})(\eta_2-\eta_{\epsilon+2})\ldots(\eta_{\epsilon-1}-\eta_{2\epsilon-1}),\]
which changes its sign but not its quantitative value, when 0, 1, 2, 3, \(\ldots\) \((2\epsilon-1)\) are replaced by 1, 2, 3, \(\ldots\) \(-1\)\Sic{348}, 0 will be an integer multiple of \(\surd p\), or of \(\surd(-p)\), according as \(\epsilon\) is even or odd.

\NFolio{S3}{384}We are now in a position to obtain without difficulty the well-known equivalent to the equation corresponding to \(e=3\), given at p. \EdPage{\Pp{S3-345}{345}}, and the corresponding pair of equations for the case of \(e=4\).

\Head{A. \emph{Case of \(e=3\).}}
The equation in \(\omega\), from what has been shown in the preliminaries, must be of the form \(\omega^3-3px\Sic{349}+pq=0\), and it only remains to determine \(q\).

The discriminant of the above equation being \(q^2p^2-4p^3\), it follows that the product of the\Sic{350} differences of its roots will be \(27(4p^3-q^2p^2)\). But this product is \(3^6\) into \((\eta_0-\eta_1)^2(\eta_0-\eta_2)^2(\eta_1-\eta_2)^2\), which latter, by the \emph{principle}, is of the form \(M^2\). We have, therefore,
\[4p^3-q^2p^2=27M^2=27m^2p^2.\]

Hence,
\[4p=q^2+27m^2,\]
which serves to determine the value of \(q^2\) absolutely.

To find the value of \(q\), it follows from the preliminaries that \(qp\equiv-1\) mod 3, and, consequently, since \(p\equiv 1\) mod 3, \(q\equiv-1\) mod 3, so that \(q\) is perfectly determined.

\Head{B. \emph{Case of \(e=4\).}}
\(\omega^2-2\surd p\omega+R=0\), \(\omega^2+2\surd p\omega+R'=0\), will be the form of the equations containing, respectively, the pairs of roots \(\omega_0\), \(\omega_2\) and \(\omega_1\), \(\omega_3\); for
\[\omega_0+\omega_2=(4\eta_0+1)+(4\eta_2+1)=2\{2(\eta_0+\eta_2)+1\}=2(2\delta_0+1),\]
and, similarly,
\[\omega_1+\omega_3=2\{2(\eta_1+\eta_3)+1\}=2(2\delta_1+1)\]
where \(\delta_0\) and \(\delta_1\) are the two periods which make up together the sum of all the roots, so that \(2\delta_0+1\) and \(2\delta_1+1\) are the roots of the equation \(\Omega^2-p=0\), the sign of the last term being fixed from the fact of \(\frac{p-1}{2}\) being by hypothesis even.

Furthermore, \(R\), \(R'\) must be of the form \(Ap+B\surd p\), \(Ap-B\surd p\); for \((R-R')\surd p\), being integer, requires that \(R\), \(R'\) shall be of the form \(A_1+B\surd p\), \(A_1-B\surd p\), and then \(RR'\) being an integer multiple of \(p\) involves the necessity of \(A_1^2\), and therefore of \(A_1\) containing \(p\).

The product \((\eta_0-\eta_2)(\eta_1-\eta_3)\) consequently becomes
\[\{(A-1)p+B\surd p\}\{(A-1)p-B\surd p\},\]
which by the principle must be of the form \(m^2p\), and consequently,
\[(A-1)^2p-B^2=C^2\text{ or }(A-1)^2p=B^2+C^2.\]

\NFolio{S3}{385}The coefficient of \(\omega^2\) becomes \(-4p+2Ap\) which, by the preliminaries, when \(\frac{p-1}{4}\) is even must be equal to \(-6p\), so that \(A=-1\), and when \(\frac{p-1}{4}\) is odd must be equal to \(2p\), so that \(A=3\).

In each case, therefore, \((A-1)^2=4\) and \(4p=B^2+C^2\); consequently, if \(p=g^2+h^2\), \(4g^2=B^2\), and \(4h^2=C\Sic{351}\), and the complete equation in \(\omega\) containing the roots \(\omega_0\), \(\omega_1\), \(\omega_2\), \(\omega_3\), becomes \((\omega^2-p)^2-4p(\omega+g)^2=0\) when \(\frac{p-1}{4}\) is even and \((\omega^2+3p)^2-4p(\omega+g)^2=0\) when \(\frac{p-1}{4}\) is odd. In either case \(g^2\) is given, but the sign of \(g\) requires to be determined; alike, however, for one case as for the other, \(-8pg\) being the 3rd coefficient after the first, we must have, as shown in the preliminaries, \(24pg\equiv 8\) [mod 32], and consequently, since \(p\) is of the form \(4K+1\), \(24g\equiv 8\) [mod 32]. Hence, \(3g\equiv 1\) [mod 4], that is, \(g\equiv-1\) [mod 4], which gives the required complete determination of \(g\).

The quartisecting equations thus naturally arrived at are expressed in the form in which, according to Bachmann (\emph{Kreistheilung}, p. 230), they were first presented by Lebesgue; the method here given for finding the equations for the trisection and quartisection of the roots of unity will be found on examination to be incomparably simpler, shorter, and more direct than any in common use, and as removing a serious stumbling-block from the path of the student, and, occurring, so far as regards trisection, in the natural course of the development of my subject, I have thought entitled to a place in this memoir. Why I require the trisecting equation is, as will be remembered, to enable me to obtain the conditions of 2 and of 3 being cubic residues to a given index. The condition for 2 being such, strange to say, is nowhere to be found in Bachmann's \emph{Kreistheilung}, although the cubic character of 3 is there duly and fully made out.

The conditions of the one and of the other being cubic residues were, I am informed by M. Lucas, given for the first time in a letter from Gauss to Mlle. Sophie Germain.

\ShortRule
\Head{\textsc{Excursus B.}}
\Head{\emph{Title 5 (bis).---On the Law of Squares.}}
There being errors and inaccuracies not a few in the matter printed under this title, owing to my absence abroad as it went through the press, I have thought it desirable to rewrite it, rectifying the errors, and supplying some steps which were wanting in the demonstrations\Fn{In the postscript which was thought out on board the transatlantic steamer, the \emph{Bothnia}, and written out, as far as I can recollect, at a single sitting a day or two before posting it at Queenstown, I have not been able to detect any inaccuracy in the results, although some additional steps and explanations might advantageously have been supplied. \NPar There is, perhaps, one slight exception to be made to this statement as regards the very important theorem, stated but not proved, concerning the nature of the form \(X\xi+Y\eta+Z\zeta\), where the coefficients of \(\xi\), \(\eta\), \(\zeta\) are supposed to be the reduced co-ordinates of any derivative to \(x\), \(y\), \(z\). If \(U=0\) is the equation to the cubic in its general form, obviously \(X\), \(Y\), \(Z\) are indeterminate, as each may be augmented by an arbitrary multiple of \(U\) of suitable degree and order. Consequently, the theorem ought to have been stated in the following form. The co-ordinates \(X\), \(Y\), \(Z\) of any such derivative \emph{may be} so expressed that \(X\xi+Y\eta+Z\zeta\) shall be a mixed concomitant to \(U\). The fundamental invariantive concomitants to a ternary cubic involving not more than one system of cogredients and a single linear system of contragredients are eleven in number and of the types underwritten: \[\begin{array}{rr} 4.0.0 & 4.4.1\\ 6.0.0 & 5.4.1\\ 1.3.0 & 7.4.1\\ 3.3.0 & 9.7.1\\ 8.6.0 & 11.7.1\\ 12.9.0 & \end{array}\] Hence the co-ordinates of every rational derivative in the natural scale to a point on a cubic curve may be expressed as the coefficients of the contragredient variables in a rational integer function of the above eleven quantities, linear in the latter five, and such that its degree and orders for the \(n\)th grade are \(\frac{4(n^2-1)}{3}\); \(n^2\), 1. \NPar The particular forms of \(X\), \(Y\), \(Z\) which appertain to the concomitant \(X\xi+Y\eta+Z\zeta\), and which may be called the \emph{normal} forms, it may be added, are those which actually arise from the processes of \emph{colligation} and \emph{reduction} described in the excursus. By \emph{colligation} I mean the determination of the \emph{general} analytical connective of \(x\), \(y\), \(z\); \(x'\), \(y'\), \(z'\) by the same method as that applied at pages \EdPage{\Pp{S3-354}{354}, \Pp{S3-355}{355}} to the canonical quadrinomial form of the cubic. The co-ordinates of such connective are absolutely determinate, inasmuch as the equation which each set of co-ordinates must satisfy is of the order 3, whereas the co-ordinates in question are of the second order only in each set of variables (and of course of the first degree in the coefficients of the cubic). By \emph{reduction} I mean that when in the co-ordinates of the general connective for \(x\), \(y\), \(z\); \(x'\), \(y'\), \(z'\) are substituted the \emph{normal} forms of the co-ordinates for derivatives of the grades \(\mu\), \(\mu+3i\), their common factor of the degorder \((12i^2-3, 9i^2)\) is to be cast out. \NPar This common factor, it may be noticed, is \emph{always} a covariant of the cubic. When \(i=1\), it is seen \emph{a posteriori} that this is the case, for its value is expressible (see footnote, p. \EdPage{\Pp{S3-379}{379}}) under the form of a known covariant, say \(\Theta\) (which was obtained by means of using the canonical form of the cubic); that it must be true for all values of \(i\) may be deduced from the general algebraical theorem that if in a covariant to any given form, in place of the variables \(x\), \(y\), \(z\) be substituted \(\frac{d\Omega}{d\xi}\), \(\frac{d\Omega}{d\eta}\), \(\frac{d\Omega}{d\zeta}\), where \(\Omega\) is any invariantive concomitant to such form, and \(\xi\), \(\eta\), \(\zeta\) are contragredient to \(x\), \(y\), \(z\), the resulting expression will be itself an invariantive concomitant. To obtain now the reducing factor for the connective to \(P_{\mu}\), \(P_{\mu+3i}\) (p. \EdPage{\Pp{S3-380}{380}}) it is only necessary to substitute in \(\Theta\) \(x_i\), \(y_i\), \(z_i\) (the normal co-ordinates of the \(i\)th derivative) in lieu of \(x\), \(y\), \(z\) where \(x_i\xi+y_i\eta+z_i\zeta\) is known to be an invariantive concomitant to the cubic. Hence, by the algebraical theorem above stated, the corresponding reducing factor (not containing \(\xi\), \(\eta\), \(\zeta\)) is necessarily a covariant to the cubic, as was to be shown.}. I shall, in what follows, \NFolio{S3}{386}use throughout \(P_i\) to denote the \(i\)th derivative of \(P\), and \(x_i\), \(y_i\), \(z_i\) to signify the reduced coordinates of \(P_i\), so that \(P_1\), \(x_1\), \(y_1\), \(z_1\) will mean the same as \(P\), \(x\), \(y\), \(z\) respectively. \(x+y=0\), \(z=0\) will be taken as the auxiliary point of inflexion, serving to complete the scale, and will be called \(I\). In the natural scale it is easy to see that any derived co-ordinate, as \(z_i\), must contain \NFolio{S3}{387}the original one, as \(z\). For when \(z=0\), \(P\) will be a point of inflexion and \(P_i\) identical with \(P\), hence \((x_i, y_i, z_i)\) will express the same point of inflexion, and consequently \(z_i=0\); hence \(z_i\) must contain \(z\). When we leave the rational scale, so that \(i\) is a multiple of 3, \(z\Sic{352}\) must contain \(xyz\). For when \(z=0\), the \(i\)th derivative \(P\) will be one of the three points \(I\), \(I'\), \(I''\), expressed by \(z=0\), \(x^3+y^3=0\). If \(P\) is \(I\), \(P_3\) is obviously \(I\); if \(P\) is \(I'\), \(P_2\) is \(I'\), and \(P_3\) will be the connective of \(P_2\) and \(I''\); consequently \(P_3\) is \(I\) and \(z=0\), and the same will be the case if \(P\) is \(I''\); hence \(z_3'\Sic{353}\) contains \(z\).

Again, if \(y=0\), \(P\) will be some inflexion \(J\), and the connective to \(I\), \(J\) being called \(K\), \(P_3\) will be the connective of \(J\), \(K\), that is \(I\), as before; hence \(z_3\) will contain \(y\), and in like manner it will contain \(x\). Also, since in each case \(P_3\) is \(I\), every derivative of \(P_3\) will be \(I\); hence, when \(xyz=0\), \(z_{3\nu}\) becomes 0; consequently \(z_i\) (if \(i\) is a multiple of 3) contains \(xyz\).

Again, if \(x_i\), \(y_i\), \(z_i\) are the reduced co-ordinates of \(P_i\), I say that \(x_i(y_i^3-z_i^3)\); \(y_i(z_i^3-x_i^3)\); \(z_i(x_i^3-y_i^3)\) will be the \emph{reduced} co-ordinates of \(x_{2i}\), \(y_{2i}\), \(z_{2i}\).

For, if possible, let two of the above co-ordinates have a common factor \(F\); then, since \(x_i\), \(y_i\), \(z_i\) have no common factor, \(x_i^3-y_i^3\), \(y_i^3-z_i^3\) have a common factor, and when \(F=0\), \(x_i^3=y_i^3=z_i^3\); but \(x_i^3+y_i^3+z_i^3+Kx_iy_iz_i=0\). Hence, unless \(x_i^3=y_i^3=z_i^3=0\), we must have \(3+{}^3\surd 1K=0\), but \(K\) is arbitrary. Hence, \(F\) must be contained in \(x_i\), \(y_i\), \(z_i\) contrary to hypothesis.

Although it is a consequence of a general law\Fn{The law is that \(x^i.y^i.z^i\Sic{354}x_iy_iz_i\), cannot for any value of \(i\) contain a square algebraical factor, just as, and \emph{en dernière analyse} for the same general kind of reason, the binomial exponential \((a^i+b^i)\) can contain no such factor.} that \(z_i\) cannot contain \(z^2\), for present purposes it will be sufficient to establish that \(z_i\) cannot, for each of two consecutive values of \(i\), contain \(z^2\). Thus, suppose \(z_{2i-1}\) and \(z_{2i}\) each contained \(z^2\), then, because \(z_{2i}\) contains \(z^2\), \(z_i\) must do so too; since, otherwise, \(x_i^3-y_i^3\) must contain \(z\). If that is possible, let \(z=0\); then \(x_i^3-y_i^3=0\); but \(P\), and therefore \(P_i\), becomes an inflexion, whereas \(x_i^3=y_i^3\) is the necessary and sufficient condition that \(P_i\) is a Plückerian point, which is self-contradictory. But since \(z_i\) contains \(z^2\), \(z_{i-1}\) must also contain \(z^2\), for \(z_{2i-1}\) will be contained (see p. \EdPage{\Pp{S3-374}{374}}) in \(\frac{1}{z}(x_iy_iz^2_{i-1}-x_{i-1}y_{i-1}z_i^2)\), and therefore, if \(z_{i-1}\) does not contain \(z^2\), \(z\) must be contained in \(x_i\) or \(y_i\), which is impossible. In like manner, if \(z^2\) is contained in \(z_{2i}\), \(z_{2i+1}\), it will be contained also in \(z_i\) and \(z_{i+1}\). Hence it would be contained eventually in \(z\), which is absurd.

Again, it may be shown that \(z\) will be the only common measure to \(z_{i-1}\) and \(z_i\). For, if possible, let them have any other common measure \(F\), and let \(F\) become zero. Then \(P_{i-1}\) and \(P_i\) both become points of inflexion belonging to the system previously designated as \(I\), \(I'\), \(I''\), and by a collineation process \NFolio{S3}{388}performed on these points alone or combined with \(I\), \(P\) may be obtained. Hence \(P\) belongs to the same system of inflexions, that is \(z=0\). Hence \(F\) would be contained in a power of \(z\), contrary to hypothesis.

I will now show that if the two systems of unreduced co-ordinates obtained by the colligation of
\[\left.\begin{matrix} x_{i-1}, & y_{i-1}, & z_{i-1}\\ x_i, & y_i, & z_i \end{matrix}\right\}\text{ and of }\left\{\begin{matrix} y_{i-1}, & x_{i-1}, & z_{i-1}\\ x_i, & y_i, & z_i \end{matrix}\right.\]
be called \(F\), \(G\), \(H\); \(F'\), \(G'\), \(H\); respectively, the terms \(F\), \(G\), \(H\); \(F'\), \(G'\), \(H\) can have no other measure common to all four than \(z\), or, in other and more precise terms, \(z\) is the greatest common measure to the greatest common measures of \(F\), \(G\), \(H\) and of \(F'\), \(G'\), \(H\). For brevity call the two sets of co-ordinates of \(P_{i-1}\) and \(P_i\), \(u\), \(v\), \(w\); \(u'\), \(v'\), \(w'\) respectively. Then the unreduced co-ordinates in question will be (p. \EdPage{\Pp{S3-374}{374}})
\[\left.\begin{aligned} F&=vwu'^2-v'w'u^2\\ G&=wuv'^2-w'u'v^2\\ H&=uvw'^2-u'v'w^2 \end{aligned}\right\}\text{ and }\left\{\begin{aligned} uwu'^2-u'\Sic{355}w'v^2&=F'\\ wvv'^2-w'v'\Sic{356}u^2&=G'\\ vuw'^2-v'u'w^2&=H \end{aligned}\right.\]
into each of which \(z\) necessarily enters as a factor, because \(w\), \(w'\) have been proved each to contain \(z\).

(\(u\), \(v\), it will be observed, cannot have a common factor, for then \(u\), \(v\), \(w\) would have a common factor contrary to hypothesis; and, in like manner, \(u'\), \(v'\) can have no common factor.)

I say, in the first place, that no indecomposable function of \(x\), \(y\), \(z\), say \(M\), not contained either in \(w\) or in \(w'\), can be common to \(F\), \(G\), \(F'\), \(G'\). For, if so, let \(F\Sic{357}\) vanish; then, calling \(\frac{u}{w}\), \(\frac{v}{w}\); \(\frac{u'}{w'}\), \(\frac{v'}{w'}\), \(r\), \(s\); \(r'\), \(s'\) respectively, we have
\[\begin{aligned} &\text{(1)}\quad sr'^2-s'r^2=0, & &\text{(3)}\quad rr'^2-s's^2=0,\\ &\text{(2)}\quad rs'^2-r's^2=0, & &\text{(4)}\quad r'r^2-ss'^2=0. \end{aligned}\]
Now, none of the terms \(r\), \(s\), \(r'\), \(s'\) can vanish: for example \(r\) cannot vanish, for, if so, from (1) it would follow that \(s=0\), or \(r'=0\), and from (3) that \(s=0\), or \(s'=0\), so that either \(r=0\) and \(s=0\), or \(r'=0\) and \(s'=0\), that is the general values of \(u\) and \(v\) or of \(u'\) and \(v'\) must have a common factor \(M\), which is impossible. Hence, combining (1) and (2) or (3) and (4), we derive \(rs=r's'\) (5), as might also be obtained immediately by equating to zero the term common to the two systems above.

From (5), from (3) and (4), and from (1) and (2) we obtain respectively
\[r^3s^3=r'^3s'^3, \quad r^3r'^3=s^3s'^3, \quad r'^3s^3=r^3s'^3,\]
the second and third of which are equivalent to \(r^6=s^6\), \(r'^6=s'^6\), and the first and second combined give \(r'^6=s^6\). Hence \(r^6=r'^6=s^6=s'^6\), and consequently the original equations (1), (2), (3) give \(r^3=s^3=r'^3=s'^3\).

\NFolio{S3}{389}The equations \(r^3=s^3\), \(r'^3=s'^3\) imply that \(P_{i-1}\), \(P_i\) are each of them distinct or identical antitangentials to one of the points of inflexion corresponding to \(z=0\), that is are each of them a Plückerian point on the cubic, and \(P\) or \((P, I)\) will be a residual either to \(P_{i-1}\), \(P_i\) or to \((P_{i-1}, I)\), \(P_i\) where \(I\) is the auxiliary inflexion used to complete the scale. Hence \(P\) is either a Plückerian or an inflexion point, and in either case \(P_2\) will necessarily be an inflexion. Hence one at least of the derivatives \(P_{i-1}\), \(P_i\) is an inflexion, but each is a Plückerian, which is absurd.

Thus \(M\) (an irresoluble factor common to \(F\), \(G\), \(F'\), \(G'\)) must be contained either in \(w\) or in \(w'\). Suppose it is not \(z\) and is contained in \(w\), then it cannot be contained in \(w'\), for \(w\), \(w'\) have no common measure except \(z\), and consequently when \(M=0\), \(v'u^2=0\), \(u'v^2=0\), \(v'v^2=0\), and \(u'u^2=0\), and either \(u\) and \(v\) or \(u'\) and \(v'\) each become zero, which is impossible seeing that neither the general values of \(u\), \(v\) nor those of \(u'\), \(v'\) can have any common factor. In like manner, it follows that \(M\) cannot be contained in \(w'\). Consequently, the two systems \(F\), \(G\), \(H\); \(F'\), \(G'\), \(H\) can have no other common measure, except some power of \(z\).

Finally, I say that the only common measure in question is \(z\) itself. (1) Suppose it were possible (which it is not) that one of the two terms \(w\) or \(w'\) (say \(w\)) contains \(z^2\), then it has been proved that the other (\(w'\)) cannot contain \(z^2\). Hence, if \(wvv'^2-w'u'u^2\) contains \(z^2\), \(u\) or \(u'\) must contain \(z\), and in like manner, if \(w'\) and not \(w\) contained \(z\Sic{358}\), \(v\) or \(v'\) must contain \(z\), none of which suppositions are admissible. (2) Suppose that neither \(w\) nor \(w'\) contains \(z^2\). Then writing \(w=\omega z\), \(w'=\omega'z\), and writing for \(\frac{u}{\omega}\), \(\frac{v}{\omega}\); \(\frac{u'}{\omega'}\), \(\frac{v'}{\omega'}\), \(r\), \(s\); \(r'\), \(s'\) respectively, we shall obtain over again, as before, \(r^3=s^3\), \(r'^3=s'^3\), indicating as before that \(P_{i-1}\) and \(P_i\) are each of them Plückerian points when \(z=0\), that is, when \(P\) is a point of inflexion, which is doubly absurd. Hence it follows that the common measures of \(F\), \(G\), \(H\) and of \(F'\), \(G'\), \(H\) have the common measure \(z\), and no other.

We are now in a position to prove the \emph{law of squares.} Suppose it is true for \(P_{i-1}\) and \(P_i\), I say it will be true for \(P_{2i-1}\). For consider the connectives of
\[\left.\begin{matrix} x_{i-1}, & y_{i-1}, & z_{i-1}\\ x_i, & y_i, & z_i \end{matrix}\right\}\text{ and of }\left\{\begin{matrix} y_{i-1}, & x_{i-1}, & z_{i-1}\\ x_i, & y_i, & z_i \end{matrix}\right.\]
as expressed by the formulas above employed. Let \(z^2\Omega\) be the third term common to the unreduced systems of co-ordinates.

Allowing (as is the fact) that \(\Omega\) does not contain \(z\), the reducing factor common to the unreduced co-ordinates of \(P\) (or it may be its opposite in \NFolio{S3}{390}respect to \(I\)) must be \(z\Omega\), and consequently to the other system corresponding to \(P_{2i-1}\) or its opposite, can only be \(z\) or \(z^2\); but the latter is impossible, for then \(z_{2i-1}\) would not contain \(z\).

Again, if \(\Omega\) could be conceived equal to \(z^q\Omega_1\), the reducing factor for \(P\) or its opposite would be \(z^{1+q}\Omega_1\), and consequently that for \(P_{2i-1}\) or its opposite could not be \(z^2\) and would be \(z\) as before. Hence the order of \(P_{2i-1}\) in the variables is necessarily \(2(i-1)^2+2i^2-1\), that is, \(4i^2-4i+1\) or \((2i-1)^2\).

Moreover, it has been shown that if \(x_i\), \(y_i\), \(z_i\) are the reduced co-ordinates for \(P_i\), \(x_i(y_i^3-z_i^3)\), \(y_i(z_i^3-x_i^3)\), \(z_i(x_i^3-y_i^3)\) are such for \(P_{2i}\), and consequently, if the law is true for \(i\), it is true for \(2i\). Hence, being true for 1, it is true for 2, and therefore for 3, and therefore for 4 and 5 and 6, and therefore for \(3+4\), that is, 7, and for \(2.4\), that is, 8, and for \(4+5\), that is, 9, and for \(2.5\), that is, 10, and so on for every number, as was to be proved\Fn{In other words, if the theorem is true up to \(i\) inclusive, any number between \(i+1\) and \(2i\) inclusive is either of the form \(2j\) or \(2j-1\), where \(j\) does not exceed \(i\); and being true for \(j\), it is true for \(2j\), and being true for \(j-1\) and \(j\), it is true for \(2j-1\). Hence, if true up to \(i\) it is true up to \(2i\), but it is true for \(i=1\) and therefore for all values of \(i\). \textsc{q.e.d.}}. Thus, this negative proposition, as I have termed it (p. \EdPage{\Pp{S3-356}{356}}), is completely established. There remains to prove the important proposition contained (but incorrectly proved) on p. \EdPage{\Pp{S3-377}{377}}, to wit, that the unreduced systems of co-ordinates arising from the colligation of
\[\left.\begin{matrix} (x_i, y_i, z_i)\\ (x_j, y_j, z_j) \end{matrix}\right\}\text{ and of }\left\{\begin{matrix} (y_i, x_i, z_i)\\ (x_j, y_j, z_j) \end{matrix}\right.\]
will be of the forms \(LN'\), \(MN'\), \(NN'\); \(L'N\), \(M'N\), \(N'N\), where \(L\), \(M\), \(N\); \(L'\), \(M'\), \(N'\) are the reduced systems of the co-ordinates of the connectives of \(P_i\), \(P_j\), and \(P_i'\), \(P_j\) respectively.

To illustrate this proposition by an example, consider the connectives of \(P'\), \(P_3\), that is, \(P_2\) and of \(P\), \(P_3\), that is, \(P_4\).

\(z_2\) is \(z(y^3-x^3)\) and \(z_4\) is of the form \(z(y^3-x^3)\Omega\), where \(\Omega\) is of the order 12 in the variables.

Call \(X_4\), \(Y_4\), \(Z_4\) the unreduced co-ordinates arising from the colligation of \(P\), \(P_3\). Suppose \(x^3-y^3\) to become zero, then \(P\) becomes a Plückerian, and \(P_3\) will be also such, namely, one of the nine appertaining to the inflexions given by \(z=0\)\Fn{The nine points of inflexion on a cubic curve form a closed group, but so also do any three of them which lie in a right line, and also any single one. In like manner, the nine inflexions with their antitangentials, any three of these lying in a right line with their antitangentials, and any one with its antitangentials, form closed groups containing 36, 12, and 4 points respectively. The ornamental-gardening problem of \emph{alignement}, anglice \emph{allineation}, which consists in so disposing a number of points on a plane as to obtain the maximum number or all the various possible numbers of right lines each containing three of the points, finds its systematic solution in the theory of groups of inflexional and sub-inflexional points of various grades. In some very old numbers of the \emph{Educational Times} will be found questions of the kind proposed by me (not reproduced in the Reprint), of which the solution depends on this order of considerations. In certain cases that had been studied, I ascertained the possible existence of a larger number of collineations than had previously been imagined by other writers on the subject, among whom Mr S. B. Woolhouse deserves special mention for the ingenuity of his constructions. As far as I am aware, the theory of allineation has never been treated by other writers than myself, except by empirical methods, and its dependence on the theory of the general cubic curve was not even suspected.}. Hence \(x_3^3-y_3^3\) becomes zero. Now \(X_4\), \(Y_4\) represent \(yzx_3^2-y_3z_3x^2\), \NFolio{S3}{391}\(xzy_3^2-x_3z_3y^2\) respectively, and since
\[yzx_3^2.x_3z_3y^2-y_3z_3x^2.xzy_3^2=zz_3(x_3^3y_3^3-y_3^3x_3^3\Sic{359})=0,\]
\(X_4:Y_4::yx_3^2:xy_3^2\), and consequently \(X_4^3-Y_4^3=0\); but \(P_4\) is a point of inflexion and not a Plückerian; hence \(X_4\), \(Y_4\) must each contain the factor \(x^3-y^3\), and \(Z_4\) must be of the form \(z^2(x^3-y^3)^2\Omega\), for after division by \(z(x^3-y^3)\) it must still contain that factor. Also \(X_4\), \(Y_4\), \(Z_4\) can have no other common measure except \(z(x^3-y^3)\), for after throwing out that factor the quotient is of the order 16, the order of \(z_4\) given by the law of squares. Thus we see that the third unreduced coefficient common to \((P, P_3)\) and \((P', P_3)\) is equal to \(z_2.z_4\), as it ought to be according to the proposition in question.

\UnitStart{40}{PAPER 40}{40. Tables of the Generating Functions and Groundforms for Simultaneous Binary Quantics of the First Four Orders, Taken Two and Two Together}
\NFolio{S3}{392}\PaperTitle{Tables of the Generating Functions and Groundforms for Simultaneous Binary Quantics of the First Four Orders, Taken Two and Two Together}
\SourceLine{\emph{American Journal of Mathematics}, \textsc{ii}. (1879), pp. 293--306, 324--329.}
\textsc{In} the Generating Functions given below, the exponents of the letters \(a\), \(b\), \(c\), \(d\), refer to degree in the coefficients of the quantics of the 1st, 2nd, 3rd and 4th orders respectively; the exponents of the letter \(x\) to order in the variables. Where the system consists of two quantics of the same order, the Latin letter and the corresponding Greek letter have been used. In the tabulated numerators, the \emph{minus} sign has been placed \emph{over} the number which it affects.

In each of the systems considered in this paper, with the exception of that consisting of a cubic and a quartic, it is found that there is never more than one groundform of any given type (that is, of a given order in the variables and given degrees in the coefficients of the quantics); where, therefore, in the enumeration of the groundforms, the \emph{type} alone is given, the \emph{number} of groundforms of the type is to be understood to be 1. The symbol \((\lambda, \mu)\) is used to indicate a form of the degrees \(\lambda\) and \(\mu\) in the coefficients of the two quantics, the number placed first always relating to the quantic of lower order, when the orders are different. In the last three cases, the numbers, as well as the types, of the groundforms are given in tables, which require no explanation.

\Head{\textsc{System of Two Linears}\Fn{“Linear” is here used as a noun, in conformity with the use of the words quadric, cubic, \&c.}.}
\noindent \emph{G. F. for differentiants,}
\[\frac{1}{(1-a)(1-\alpha)(1-a\alpha)}.\]
\emph{G. F. for covariants,}
\[\frac{1}{(1-a\alpha)(1-ax)(1-\alpha x)}.\]
\emph{Groundforms:}
\[\begin{array}{ll} \text{Of order }0 & (1, 1).\\ \text{,, ,, }1 & (0, 1), (1, 0). \end{array}\]

\NFolio{S3}{393}\Head{\textsc{System of Linear and Quadric.}}
\noindent \emph{G. F. for differentiants,}
\[\frac{1+ab}{(1-a)(1-b)(1-b^2)(1-a^2b)}.\]
\emph{G. F. for covariants,}
\[\frac{1+abx}{(1-b^2)(1-a^2b)(1-ax)(1-bx^2)}.\]
\emph{Groundforms:}
\[\begin{array}{ll} \text{Of order }0 & (0, 2), (2, 1).\\ \text{,, ,, }1 & (1, 0), (1, 1).\\ \text{,, ,, }2 & (0, 1). \end{array}\]

\Head{\textsc{System of Linear and Cubic.}}
\noindent \emph{G. F. for differentiants,}
\[\frac{1+a^2c+(a-a^3)c^2+(1-a^2)c^3-ac^4-a^3c^5}{(1-a)(1-c)(1-c^2)(1-c^4)(1-ac)(1-a^3c)}.\]
\emph{G. F. for covariants, reduced form,}

Denominator:
\[(1-c^4)(1-ac)(1-a^3c)(1-ax)(1-cx)(1-cx^3).\]

Numerator:
\[\begin{aligned} &1-ac+a^2c^2+\{(-1+a^2)c+(2a-a^3)c^2-a^2c^3\}x\\ &+\{ac+(1-2a^2)c^2+(-a+a^3)c^3\}x^2+\{-ac^2+a^2c^3-a^3c^4\}x^3. \end{aligned}\]
\emph{G. F. for covariants, representative form,}

Denominator:
\[(1-c^4)(1-a^3c)(1-a^2c^2)(1-ax)(1-c^2x^2)(1-cx^3).\]

Numerator:
\[\begin{aligned} &1+a^3c^3+\{a^2c+ac^2+(a^2-a^4)c^3\}x+\{ac+(a-a^3)c^3-a^3c^5\}x^2\\ &+\{(1-a^2)c^3-a^3c^4-a^2c^5\}x^3+\{-ac^3-a^4c^6\}x^4. \end{aligned}\]
\emph{Groundforms:}
\[\begin{array}{ll} \text{Of order }0 & (0, 4), (2, 2), (3, 1), (3, 3).\\ \text{,, ,, }1 & (1, 0), (1, 2), (2, 1), (2, 3).\\ \text{,, ,, }2 & (0, 2), (1, 1), (1, 3).\\ \text{,, ,, }3 & (0, 1), (0, 3). \end{array}\]

\Head{\textsc{System of Linear and Quartic.}}
\noindent \emph{G. F. for differentiants,}
\[\frac{1+(a+a^3)d+(a+a^2-a^5)d^2+(1-a^3-a^4)d^3+(-a^2-a^4)d^4-a^5d^5}{(1-a)(1-d)(1-d^2)^2(1-d^3)(1-a^2d)(1-a^4d)}.\]
\emph{G. F. for covariants, reduced form,}

Denominator:
\[(1-d^2)(1-d^3)(1-a^2d)(1-a^4d)(1-ax)(1-dx^2)(1-dx^4).\]

Numerator:
\[\begin{aligned} &1-a^2d+a^4d^2+\{a^3d+(a^3-a^5)d^2\}x+\{(-1+a^2)d\\ &+(2a^2-a^4)d^2-a^4d^3\}x^2+\{ad+(a-2a^3)d^2+(-a^3+a^5)d^3\}x^3\\ &+\{(1-a^2)d^2-a^2d^3\}x^4+\{-ad^2+a^3d^3-a^5d^4\}x^5. \end{aligned}\]
\emph{G. F. for covariants, representative form,}

Denominator:
\[(1-d^2)(1-d^3)(1-a^4d)(1-a^4d^2)(1-ax)(1-dx^4)(1-d^2x^4).\]

\NFolio{S3}{394}Numerator:
\[\begin{aligned} &1+a^6d^3+\{a^3d+a^3d^2+(a^5-a^7)d^3\}x+\{a^2d+a^2d^2+(a^4-a^6)d^3\}x^2\\ &+\{ad+ad^2+(a^3-a^5)d^3\}x^3+\{(a^2-a^4)d^3-a^6d^4-a^6d^5\}x^4\\ &+\{(a-a^3)d^3-a^5d^4-a^5d^5\}x^5+\{(1-a^2)d^3-a^4d^4-a^4d^5\}x^6\\ &+\{-ad^3-a^7d^6\}x^7. \end{aligned}\]
\emph{Groundforms:}
\[\begin{array}{ll} \text{Of order }0 & (0, 2), (0, 3), (4, 1), (4, 2), (6, 3).\\ \text{,, ,, }1 & (1, 0), (3, 1), (3, 2), (5, 3).\\ \text{,, ,, }2 & (2, 1), (2, 2), (4, 3).\\ \text{,, ,, }3 & (1, 1), (1, 2), (3, 3).\\ \text{,, ,, }4 & (0, 1), (0, 2), (2, 3).\\ \text{,, ,, }5 & (1, 3).\\ \text{,, ,, }6 & (0, 3). \end{array}\]

\Head{\textsc{System of Two Quadrics.}}
\noindent \emph{G. F. for differentiants,}
\[\frac{1+b\beta}{(1-b)(1-b^2)(1-\beta)(1-\beta^2)(1-\beta b)}.\]
\emph{G. F. for covariants,}
\[\frac{1+b\beta x^2}{(1-b^2)(1-\beta^2)(1-b\beta)(1-bx^2)(1-\beta x^2)}.\]
\emph{Groundforms:}
\[\begin{array}{ll} \text{Of order }0 & (0, 2), (1, 1), (2, 0).\\ \text{,, ,, }2 & (0, 1), (1, 0), (1, 1). \end{array}\]

\Head{\textsc{System of Quadric and Cubic.}}
\noindent \emph{G. F. for differentiants,}
\[\frac{1+(2b+b^2)c+(b+b^2+b^3)c^2+c^3-b^4c^4+(-b-b^2-b^3)c^5+(-b^2-2b^3)c^6-b^4c^7}{(1-b)(1-b^2)(1-c)(1-c^2)(1-c^4)(1-bc^2)(1-b^3c^2)}.\]
\emph{G. F. for covariants, reduced form,}

Denominator:
\[(1-b^2)(1-c^4)(1-bc^2)(1-b^3c^2)(1-bx^2)(1-cx)(1-cx^3).\]

Numerator:
\[\begin{aligned} &1+b^3c^4+\{(-1+b+b^2)c+(b+b^2)c^3-b^3c^5\}x\\ &+\{(1+b^3)c^2+(-b-b^4)c^4\}x^2+\{bc+(-b^2-b^3)c^3\\ &+(-b^2-b^3+b^4)c^5\}x^3+\{-bc^2-b^4c^6\}x^4. \end{aligned}\]
\emph{G. F. for covariants, representative form,}

Denominator:
\[(1-b^2)(1-c^4)(1-bc^2)(1-b^3c^2)(1-bx^2)(1-c^2x^2)(1-cx^3).\]

Numerator:
\[\begin{aligned} &1+b^3c^4+\{(b+b^2)c+(b+b^2)c^3\}x+\{(b+b^2+b^3)c^2\\ &+(b^2-b^4)c^4-b^3c^6\}x^2+\{bc+(1-b^2)c^3+(-b-b^2-b^3)c^5\}x^3\\ &+\{(-b^2-b^3)c^4+(-b^2-b^3)c^6\}x^4+\{-bc^3-b^4c^7\}x^5. \end{aligned}\]
\emph{Groundforms:}
\[\begin{array}{ll} \text{Of order }0 & (0, 4), (1, 2), (2, 0), (3, 2), (3, 4).\\ \text{,, ,, }1 & (1, 1), (1, 3), (2, 1), (2, 3).\\ \text{,, ,, }2 & (0, 2), (1, 0), (1, 2).\\ \text{,, ,, }3 & (0, 1), (0, 3), (1, 1). \end{array}\]

\NFolio{S3}{395}\Head{\textsc{System of Quadric and Quartic.}}
\noindent \emph{G. F. for differentiants,}
\[\frac{1+(b+b^2)d+(2b-b^3)d^2+(1-2b^2)d^3+(-b-b^2)d^4-b^3d^5}{(1-b)(1-b^2)(1-d)(1-d^2)^2(1-d^3)(1-bd)(1-b^2d)}.\]
\emph{G. F. for covariants, reduced form,}

Denominator:
\[\begin{aligned} &(1-b^2)(1-d^2)(1-d^3)(1-bd)(1-b^2d)(1-bx^2)(1-dx^2)\\ &(1-dx^4). \end{aligned}\]

Numerator:
\[\begin{aligned} &1-bd+b^2d^2+\{(-1+b+b^2)d+(2b-b^3)d^2-b^2d^3\}x^2\\ &+\{bd+(1-2b^2)d^2+(-b-b^2+b^3)d^3\}x^4\\ &+\{-bd^2+b^2d^3-b^3d^4\}x^6. \end{aligned}\]
\emph{G. F. for covariants, representative form,}

Denominator:
\[\begin{aligned} &(1-b^2)(1-d^2)(1-d^3)(1-b^2d)(1-b^2d^2)(1-bx^2)(1-dx^4)\\ &(1-d^2x^4). \end{aligned}\]

Numerator:
\[\begin{aligned} &1+b^3d^3+\{(b+b^2)d+(b+b^2)d^2+(b^2-b^4)d^3\}x^2+\{bd+bd^2\\ &+(b-b^3)d^3-b^3d^4-b^3d^5\}x^4+\{(1-b^2)d^3+(-b^2-b^3)d^4\\ &+(-b^2-b^3)d^5\}x^6+\{-bd^3-b^4d^6\}x^8. \end{aligned}\]
\emph{Groundforms:}
\[\begin{array}{ll} \text{Of order }0 & (0, 2), (0, 3), (2, 0), (2, 1), (2, 2), (3, 3).\\ \text{,, ,, }2 & (1, 0), (1, 1), (1, 2), (2, 1), (2, 2), (2, 3).\\ \text{,, ,, }4 & (0, 1), (0, 2), (1, 1), (1, 2), (1, 3).\\ \text{,, ,, }6 & (0, 3). \end{array}\]

\Head{\textsc{System of Two Cubics.}}
\noindent \emph{G. F. for differentiants,}

Denominator:
\[\begin{aligned} &(1-c)(1-c^2)(1-c^4)(1-\gamma)(1-\gamma^2)(1-\gamma^4)(1-c\gamma)\\ &(1-c^3\gamma)(1-c\gamma^3). \end{aligned}\]

Numerator:
\[\begin{aligned} &1+c^3+(2c+2c^2-c^5-c^6)\gamma+(2c+2c^2-c^4-c^5-c^6-c^7)\gamma^2\\ &+(1+2c^3-c^4-2c^5-c^6-c^7)\gamma^3+(-c^2-c^3-c^5-c^6)\gamma^4\\ &+(-c-c^2-2c^3-c^4+2c^5+c^8)\gamma^5+(-c-c^2-c^3-c^4+2c^6+2c^7)\gamma^6\\ &+(-c^2-c^3+2c^6+2c^7)\gamma^7+(c^5+c^8)\gamma^8. \end{aligned}\]
\emph{G. F. for covariants, reduced form,}

Denominator:
\[\begin{aligned} &(1-c^4)(1-\gamma^4)(1-c\gamma)(1-c^3\gamma)(1-c\gamma^3)(1-cx)(1-cx^3)\\ &(1-\gamma x)(1-\gamma x^3). \end{aligned}\]

\begingroup\predisplaypenalty=10000 \NFolio{S3}{396}Numerator:
\[
\]
\emph{G. F. for covariants, representative form,}\par\endgroup

Denominator:
\[\begin{aligned} &(1-c^4)(1-\gamma^4)(1-c\gamma)(1-c^3\gamma)(1-c\gamma^3)(1-c^2x^2)(1-cx^3)\\ &(1-\gamma^2x^2)(1-\gamma x^3). \end{aligned}\]

\begingroup\predisplaypenalty=10000 \NFolio{S3}{397}Numerator:
\[%
\]\par\endgroup

\NFolio{S3}{398}\Head{\emph{Table of Groundforms}\Fn{The forms of ord. 1, deg. 3, 4 and of ord. 1, deg. 4, 3 given by Clebsch and Gordan, do not appear in this table, and it has been proved by the author that no fundamental forms of either of these types exist.}.}
\begingroup\predisplaypenalty=10000\noindent \[%
\]\par\endgroup

\Head{\textsc{System of Cubic and Quartic.}}
\noindent \emph{G. F. for differentiants,}

Denominator:
\[\begin{aligned} &(1-c)(1-c^2)(1-c^4)(1-d)(1-d^2)^2(1-d^3)(1-c^2d)\\ &(1-c^4d)(1-c^2d^3)(1-c^4d^3). \end{aligned}\]

Numerator:
\[\begin{aligned} &1+c^3+(3c+2c^2+2c^3+c^4-2c^5-c^6-c^7)d\\ &+(3c+5c^2+2c^3+2c^4-3c^5-4c^6-2c^7-2c^8+c^9)d^2\\ &+(1+3c^2+3c^3+c^4-c^5-6c^6-5c^7-4c^8+2c^{10})d^3\\ &+(-c^2+c^3-c^4-2c^5-5c^6-6c^7-3c^8-c^9+3c^{10}+2c^{11}+c^{12})d^4\\ &+(-2c^2-3c^3-3c^4-3c^5-2c^6-2c^7-c^8+2c^{10}+4c^{11}+3c^{12}+c^{13})d^5\\ &+(-c^2-3c^3-4c^4-2c^5+c^7+2c^8+2c^9+3c^{10}+3c^{11}+3c^{12}+2c^{13})d^6\\ &+(-c^3-2c^4-3c^5+c^6+3c^7+6c^8+5c^9+2c^{10}+c^{11}-c^{12}+c^{13})d^7\\ &+(-2c^5+4c^7+5c^8+6c^9+c^{10}-c^{11}-3c^{12}-3c^{13}-c^{15})d^8\\ &+(-c^6+2c^7+2c^8+4c^9+3c^{10}-2c^{11}-2c^{12}-5c^{13}-3c^{14})d^9\\ &+(c^8+c^9+2c^{10}-c^{11}-2c^{12}-2c^{13}-3c^{14})d^{10}+(-c^{12}-c^{15})d^{11}. \end{aligned}\]
\emph{G. F. for covariants, reduced form,}

Denominator:
\[\begin{aligned} &(1-c^4)(1-d^2)(1-d^3)(1-c^2d)(1-c^4d)(1-c^2d^3)(1-c^4d^3)\\ &(1-cx)(1-cx^3)(1-dx^2)(1-dx^4). \end{aligned}\]

\begingroup\predisplaypenalty=10000 \NFolio{S3}{399}Numerator:
\[
\]
\emph{G. F. for covariants, representative form,}

Denominator:
\[\begin{aligned} &(1-c^4)(1-d^2)(1-d^3)(1-c^4d)(1-c^4d^2)(1-c^2d^3)(1-c^4d^3)\\ &(1-cx^3)(1-c^2x^2)(1-dx^4)(1-d^2x^4). \end{aligned}\]

\begingroup\predisplaypenalty=10000 Numerator:
\[%
\]\par\endgroup

\NFolio{S3}{402}\Head{\emph{Table of Groundforms}\Fn{The form of ord. 1, deg. 5, 4, and the two forms of ord. 2, deg. 4, 3, given by Gundelfinger, do not appear in this table, and it has been proved by the author that no fundamental forms of either of these types exist.}.}
\begingroup\predisplaypenalty=10000\noindent \[%
\]\par\endgroup

\Head{\textsc{System of Two Quartics.}}
\noindent \emph{G. F. for differentiants,}

Denominator:
\[\begin{aligned} &(1-d)(1-d^2)^2(1-d^3)(1-\delta)(1-\delta^2)^2(1-\delta^3)(1-d\delta)(1-d^2\delta)\\ &(1-d\delta^2). \end{aligned}\]

Numerator:
\[\begin{aligned} &1+d^3+(3d+3d^2-d^4-d^5)\delta+(3d+4d^2-d^3-3d^4-2d^5-d^6)\delta^2\\ &+(1-d^2-2d^4-3d^5-d^6)\delta^3+(-d-3d^2-2d^3-d^5+d^7)\delta^4\\ &+(-d-2d^2-3d^3-d^4+4d^5+3d^6)\delta^5+(-d^2-d^3+3d^5+3d^6)\delta^6\\ &+(d^4+d^7)\delta^7. \end{aligned}\]
\emph{G. F. for covariants, reduced form,}

Denominator:
\[\begin{aligned} &(1-d^2)(1-d^3)(1-\delta^2)(1-\delta^3)(1-d\delta)(1-d^2\delta)(1-d\delta^2)\\ &(1-dx^2)(1-dx^4)(1-\delta x^2)(1-\delta x^4). \end{aligned}\]

\begingroup\predisplaypenalty=10000 \NFolio{S3}{403}Numerator:
\[
\] \NFolio{S3}{404}\emph{G. F. for covariants, representative form,}\par\endgroup

Denominator:
\[\begin{aligned} &(1-d^2)(1-d^3)(1-\delta^2)(1-\delta^3)(1-d\delta)(1-d^2\delta)(1-d\delta^2)\\ &(1-dx^4)(1-d^2x^4)(1-\delta x^4)(1-\delta^2x^4). \end{aligned}\]

\begingroup\predisplaypenalty=10000 Numerator:
\[%
\]\par\endgroup

\NFolio{S3}{405}\Head{\emph{Table of Groundforms}\Fn{The forms of ord. 4, deg. 2, 2, and of ord. 6, deg. 2, 2, given by Gordan, do not appear in this table, and have been proved by the author to be compound forms.}.}
\begingroup\predisplaypenalty=10000\noindent \[%
\]\par\endgroup

The following table exhibits the total numbers of groundforms; the quantics themselves and the absolute constant are included in the numbers\Fn{Some remarks on the preceding tables (to save delay in going to press) have been made the subject of a separate article in this number.}.
\[%
\]

\NFolio{S3}{406}\Head{\textsc{Remarks on the Tables for Binary Quantics.}}
The valuable idea of using different roman letters, \(a\), \(b\), \(c\), \(d\), to correspond to the coefficients of quantics of different orders, is due to Mr Franklin. Had it occurred previously I should have employed it in the tables of the generating functions and groundforms of single quantics. The \(n\)th letter of the alphabet, say \(\theta\), will in this way symbolize the \((n+1)\) coefficients \(\theta_0\), \(\theta_1\), \(\theta_2\), \(\ldots\) \(\theta_n\) and so \(x\) regarded as a new point of departure in the alphabet will symbolize \(x_0\), \(x_1\).

I pass on to a remark of greater importance referring to the separation of the Parallelopiped which may be imagined to represent the complete tabulation of the representative G. F. to a system of two simultaneous quantics, and its use in simplifying the process of tamisage.

To fix the ideas, let us take the case of a Cubic and Quartic. Then, to represent the collected signification of the rectangles at pp.\Fn{The vacant lines and columns suppressed in the rectangular tables referred to, are supposed to be supplied.}, we may suppose a parallelopiped 12 inches in length, 17 in breadth, and 11 in depth, 12, 17, 11 being the highest exponents which appear in such rectangles of \(d\), \(c\), \(x\), respectively, and confine our attention to the sign proper to each of the \(12.17.11\) cubical spaces (inch cubes) which may be either \(+\) or \(-\) or vacancy, if sign that may be called where sign is none. We may, if we please, imagine these cubes or cells to be filled with positive, negative or neutral electricity.

According to the chorographical law (foot-note, p.), it ought to and would be found that the occupied portions of this parallelopiped would separate into a certain number of distinct blocks of positive and negative signs. Let us limit our attention to the first of these blocks\Fn{Planes passing through that angle of the parallelopiped at which is situated the absolute constant, may be termed the planes of reference. \NPar In order to determine whether or not a given space or cell (as we may term it) belongs to the first block, the following is the rule to be observed: (1) If its sign is negative, it is to be rejected. (2) If three lines be drawn through its centre parallel to the edges of the parallelopiped \emph{towards} the planes of reference, and any of these passes through a negative cell, it is to be rejected. (3) In every other case, the cell (or term which occupies it) forms a part of the primary block. So to obtain the second block required for determining the syzygants of the first species, (and notice that under a general point of view groundforms may be regarded as syzygants of species zero or on the other hand and preferably syzygants of the \(i\)th may be regarded as groundforms of the \((i+1)\)th species) we may take any negative cell such that the three lines drawn through it parallel to the edges and towards the plane of reference shall not pass through any positive one. The \emph{ensemble} of such constitute the second block. Then for the third block we may take the \emph{ensemble} of positive cells not included in the first block and such that the lines through any one of them drawn as before shall not pass through a negative cell, and so on until all the cells are distributed into their respective blocks. \NPar It may not be out of place to observe here that groundforms and syzygants may be regarded as existences and privations of existence, and the Fundamental Postulate so often previously quoted (on which the legitimacy of tamisage depends) is analogous to the asertion\Sic{361} that free electricities of the two kinds cannot coexist at the same time at the same point of a body. Are there not some phenomena in electricity (certain visible effects at the poles of an electrical machine or at the extremities of the electric arc) which seem to indicate that the two electricities, although mutually quelling, are not absolutely antithetical in the sense that they might be reversed throughout an environment without any change of effect of any kind resulting? Unless this is true the analogy of the relation of Groundforms and Syzygants to Positive and Negative Electricity halts on one foot. But if it be true we may perhaps see foreshadowed in the constitution of the generating function, the possibility of physical research hereafter bringing to light residual phenomena in which freer and rarer kinds of positive and negative electricity in succession will make their appearance. \NPar Their supposed possible prototypes as yet, play no part in any developed algebraical theory, and indeed the consciousness of only a few algebraists is as yet fully awakened to a sense of their existence. If to any one the idea of physical being foreshadowed in algebraical laws should appear extravagant and visionary, let him reflect on the certain fact that the conception of chemical units as molecules composed of atoms and of the new theory of atomicity or \emph{valence} in each essential particular might have been safely inferred as a possible hypothesis, from the ascertained laws of the constitution and mutual actions upon one another of invariantive forms. If we only allow that the so-called laws of nature have their origin in reason and are not merely arbitrary or \emph{fiat} laws, we can very well understand how an unfailing parallelism should exist between the phenomena of the outer world and those phenomena of the pure intelligence with which algebraical science is concerned.}. The tamisage, according to the principle laid down in the remarks at the end of the preceding paper, may be limited to this block, although, as a matter of fact (and for greater assurance) in deducing the tables of \NFolio{S3}{407}groundforms, it was actually applied to all the positive terms in the 11 rectangles.

An inspection of the rectangle affected with \(x^7\) and \(x^8\), p. will show that they may be omitted as forming no part of the first positive block. In the rectangle affected with \(x^9\), it will be found that the only terms subject to examination, that is, the only terms with positive coefficients which are not \emph{preceded} vertically or horizontally by terms with negative coefficients, are
\[\begin{matrix} 2c^5d^4x^9 & 2c^5d^5x^9 & \\ 2c^7d^4x^9 & 3c^7d^5x^9 & 2c^7d^6x^9\\  & c^9d^5x^9 & 2c^9d^6x^9 \end{matrix}\]
Calling any one of these terms \(kc^{\lambda}d^{\mu}x^9\), it will be found, on examining the preceding rectangles, that \(c^{\lambda}d^{\mu}\) occurs in one or more of them affected with a negative numerical coefficient. Consequently, these terms do not belong to the primary block, and, in like manner, it will be found that the rectangles subsequent to \(x^9\) form no part of it.

The tamisage may therefore be confined to the rectangles belonging to \(x^0\), \(x^1\), \(x^2\), \(x^3\), \(x^4\), \(x^5\), \(x^6\) and the only terms to be retained will be seen to be those exhibited in the following table:
\NFolio{S3}{408}\[\begin{array}{ccccccc} & c^4d^2 & 2c^4d^3 & 2c^4d^4 & c^4d^5 & & \\ & c^6d^2 & 3c^6d^3 & 2c^6d^4 & c^6d^5 & & \\ & cdx & cd^2x & & & & \\ & 2c^3dx & 3c^3d^2x & 2c^3d^3x & c^3d^4x & & \\ & c^5dx & 2c^5d^2x & 3c^5d^3x & 2c^5d^4x & c^5d^5x & c^5d^6x \\ & 2c^2dx^2 & 3c^2d^2x^2 & 2c^2d^3x^2 & c^2d^4x^2 & & \\ & 2c^4dx^2 & 4c^4d^2x^2 & 5c^4d^3x^2 & 3c^4d^4x^2 & c^4d^5x^2 & \\ & cdx^3 & cd^2x^3 & cd^3x^3 & & & \\ c^3x^3 & c^3dx^3 & 3c^3d^2x^3 & 5c^3d^3x^3 & 3c^3d^4x^3 & c^3d^5x^3 & \\ & c^2dx^4 & 2c^2d^2x^4 & 3c^2d^3x^4 & c^2d^4x^4 & & \\ & cdx^5 & cd^2x^5 & & & & \\ & d^3x^6 & & & & & \end{array}\]

Thus, it is evident at a glance that the highest order in the variables, the highest degrees in the cubic and quartic coefficients respectively, of any groundform, are 6, 4 and 5 respectively. Prior to all tamisage, 6, 4, 5 are seen to be superior limits to such order and degrees, because no powers of \(x\), \(d\), \(c\) figure among the above terms higher than 6, 4, 5, and a slight examination shows that some terms, containing \(x^6\), \(d^4\), \(c^5\), survive the operation of the tamisage.

The number of types submitted to tamisage, it will be seen, is 45, as previously stated.

The number of forms contained under these types is 83.

The number of types absolutely abolished by the operation is 10, bringing down the number to 35; and the reduction in the total number of forms is 33, bringing down the number to 50\Fn{There is every reason to believe that a calculating machine might be constructed without difficulty for performing mechanically the process of \emph{tamisage} whether simple (involving only a single variable) as for invariants of single forms or compound (involving several variables) as for covariants or invariants of systems.}.

These remarks have reference \emph{solely to the groundforms} represented by the \emph{numerator} of the Generating Function. The denominator yields 11 groundforms, thus raising the total number to 61, which is the right number when the absolute constant is not counted \emph{in} as the representative of an invariant\Fn{It should be noticed that some of the entries in the Table of Groundforms, p. \EdPage{\Pp{S3-402}{402}}, are made up partly from the numerator and partly from the denominator, as for example the number 3 in the column headed 3 and in the line marked 4 for the order 0, is made up partly of the 2 in the surviving term \(2d^3c^4\) of the numerator and partly of a unit taken from the term \(1-d^3c^4\) of the denominator. It is an erroneous and misleading expression into which invariantists (myself included) have fallen of speaking of a definite number, say \(\nu\), of groundforms of a certain type. The true idea is that of an unique form of that type with \(\nu\) parameters. It is, so to say, a single \emph{form} of the \(\nu\)th degree of plasticity or deformability or of \(\nu\) dimensions in the sense in which we speak of the dimensions of space. I mean that an elastic string, an india-rubber disk and an india-rubber ball may be regarded as symbols of a groundform with one, two and three parameters respectively.}.

Possibly, when I may be again able to secure the services of Mr Franklin, without whose intelligent cooperation I believe it would have been impracticable for me to have calculated the tables contained in this and the preceding \NFolio{S3}{409}number of the \emph{Journal}, I shall be able to extend the limit to the order of the combined quantics. At all events, the labour of forming the tables of the combinations of 1, 2, 3, 4, 5, 6 with 6, would probably not exceed the amount which has been incurred in calculating the groundforms of a single quantic of the 9th order. The references to the \emph{Comptes Rendus} made in the footnotes are to Vol. \textsc{lxxxiv}. 1ier semestre for 1877, p. 1285, for the disproof of the existence of the \emph{two} forms given in the accepted tables belonging to a system of two binary quartics; to Vol. \textsc{lxxxvii}. 2me semestre for 1878, p. 445, and again p. 477, for the disproof of the existence of the \emph{three} accepted superfluous forms for a system of a binary cubic and quartic, and to Vol. \textsc{lxxxix}. 2me semestre for 1879, p. 828, for the disproof of the existence of the \emph{two} superfluous accepted forms belonging to the system of two binary cubics. The proof of the Fundamental Theorem is given as a Postscriptum in a paper in \emph{Borchardt's Journal} “Sur les actions mutuelles des formes invariantives,” 1878, and in a paper entitled “Proof of the hitherto undemonstrated fundamental theorem for Invariants,” in the \emph{Philosophical Magazine} for the same year, 1878.

The term \emph{Reduced Generating Function} being apt to lead to the erroneous impression that it is obtained by reducing the representative one, whereas the representative is in fact obtained from the reduced G. F. by multiplication of its numerator and denominator by a common factor, it may be well to explain that I use the appellation \emph{reduced} with reference to the \emph{crude form of the generating function}, the former representing that branch, or the totality of those branches, in the development of the crude form which contain no negative powers of \(x\).

I add a few words respecting differentiants which are simply such symmetrical functions of the roots as are complete functions of the differences of the roots of the form or system of forms to which the several tables refer.

In the G. F. for differentiants for a single quantic, the coefficient of \(a^j\) represents the total number of linearly independent differentiants of the degree \(j\) belonging to a quantic of the order \(i\); that is, the total number of covariants of the degree \(j\) in the coefficients and of \emph{all} orders in the variables, belonging to that quantic. The G. F. for differentiants can therefore be obtained from the G. F. for covariants (although not in its simplest form) by putting \(x=1\) in the latter. In like manner, for a system of quantics, the \NFolio{S3}{410}G. F. for differentiants (or to speak more precisely, its algebraical equivalent) can be obtained from the G. F. for covariants by putting \(x=1\).

To obtain the G. F. for differentiants for a single form without previously having the G. F. for covariants, we may make use of the fact that the sum of the quantities
\[(w:i,j)-(w-1:i,j)\FnM{en326}\]\FnT{en326}{\(w\) is the weight of any covariant, \(j\) its degree in the coefficients and \(i\) the order of the quantic in the variables; and \((w:i,j)\) denotes the number of modes of composing \(w\) with \(j\) of the elements 0, 1, 2, 3, \(\ldots i\) or \emph{vice versâ} with \(i\) of the elements 0, 1, 2, 3, \(\ldots j\) each any number of times repeated.}
for \emph{all} admissible values of \(w\) is equal to the value of \((w:i,j)\) for the \emph{highest} admissible value of \(w\). Now the \emph{order} corresponding to the highest weight is 0 or 1\Fn{If \(e\) is the order of the covariant in the variables \(2w=ij-e\).}; hence the number of differentiants of the degree \(j\) belonging to a quantic of the order \(i\) is the coefficient of \(a^jx^0\) or of \(a^jx^1\) (according as \(ij\) is even or odd) in the development of
\[\frac{1}{(1-ax^i)(1-ax^{i-2})\ldots(1-ax^{-i+2})(1-ax^{-i})}.\]
The generating function for differentiants is therefore the sum of the multipliers of \(x^0\) and \(x^1\) in the development of the above fraction. (When the quantic is of even order, \(x^1\) does not appear in the development, and the G. F. for differentiants is simply the part independent of \(x\) in the development.)

In like manner, for a system of two quantics, the G. F. for differentiants is the sum of the multipliers of \(x^0\) and \(x^1\) in the development of
\[\frac{1}{(1-ax^i)(1-ax^{i-2})\ldots(1-ax^{-i})(1-ax^{i'})(1-ax^{i'-2})\ldots(1-ax^{-i'})}.\]
And we may proceed in an analogous manner when a system of forms is in question. I need hardly add that a differentiant in respect to either variable, say \(x\), is only another name for any rational integral function of the coefficients of a quantic which, when the coefficient of the highest power of the selected variable (\(x\)) in the quantic is made equal to unity, becomes a function of the differences of its \(\frac{x}{y}\) roots. Gordan's and Jordan's results concerning symbolical determinants are correlative and coextensive with theorems concerning root-differences, so that the method of differentiants when fully developed would lead to the substitution of actual differences or determinants for symbolical determinants in the Gordan theory, it being borne in mind that to determine the ground-covariants of a quantic or quantic system is the same question as that of determining its ground-differentiants, inasmuch as to every covariant corresponds a single differentiant, and \emph{vice versâ}.

\UnitStart{41}{PAPER 41}{41. Note on a Property of Equations All of Whose Roots Are Real}
\NFolio{S3}{411}\PaperTitle{Note on a Property of Equations All of Whose Roots Are Real}
\SourceLine{\emph{Crelle's Journal für die reine und angewandte Mathematik}, \textsc{lxxxvii}. (1879), pp. 217--219.}
(1) Let \(f\) be a binary form \((a,\penalty300  b,\penalty300  c,\penalty300  \ldots l\Qbr x,\penalty300  y)^i\), \(\phi\) a covariant of \(f\) of order \(\epsilon\), and \(F(a,\penalty300  b,\penalty300  c,\penalty300  \ldots l)\) the coefficient of \(x^\epsilon\) in \(\phi\). Suppose that if in the form \(f\) we replace \(y\) by \(y-\frac{Y}{X}x\), the coefficients \(a\), \(b\), \(c\), \(\ldots l\) change into \(a'\), \(b'\), \(c'\), \(\ldots l'\). This being settled, if in the covariant \(\phi\) we replace \(y\), \(x\) by \(Y\), \(X\), we know that \(\phi\) changes into \(X^\epsilon F(a',\penalty300  b',\penalty300  c',\penalty300  \ldots l')\).

(2) Let \((a_0,\penalty300  a_1,\penalty300  \ldots a_{2\epsilon}\Qbr x,\penalty300  y)^{2\epsilon}\) be a binary form all of whose roots \(\alpha_1\), \(\alpha_2\), \(\ldots \alpha_{2\epsilon}\) (that is, the values of \(\frac{y}{x}\) that make the form vanish) are real, and let
\[(-1)^\epsilon\left\{a_0a_{2\epsilon}-2\epsilon.a_1a_{2\epsilon-1}+\frac{2\epsilon(2\epsilon-1)}{2}a_2a_{2\epsilon-2}-\ldots\right\}\tag{1}\]
be its quadratic invariant, with its sign fixed so that the last term, which is proportional to \(a_\epsilon^2\), has positive sign. Moreover, as is known, this invariant divided by the square of \(a_{2\epsilon}\) can be written (up to a numerical factor) as a sum of products such as
\[(\alpha_1-\alpha_2)^2(\alpha_3-\alpha_4)^2\ldots(\alpha_{2\epsilon-1}-\alpha_{2\epsilon})^2,\]
so the invariant is positive for forms with real roots.

Now consider the binary form \((a_0,\penalty300  a_1,\penalty300  \ldots a_{2\epsilon}\ldots a_{2\epsilon+\eta}\Qbr x,\penalty300  y)^{2\epsilon+\eta}\) of order \(2\epsilon+\eta\), which likewise has all its roots real. Then expression (1), formed from the coefficients of the new form, will retain its positive sign, for by differentiating the new form \(\eta\) times in succession we come back to the binary form of order \(2\epsilon\) from which we started.

\NFolio{S3}{412}(3) In \(f\) replace the variable \(y\) by \(y-\frac{Y}{X}x\) and suppose that \(Y\), \(X\) are real quantities. This substitution will not change in any way the character of the form \(f\) as far as the reality of its roots is concerned. So, combining the last two observations, we arrive at the following result:

Let \(f\) be a binary form with all its roots real and \(\phi\) one of its covariants of the second degree in the coefficients. Then \(\phi\) will be of constant sign, that is, \emph{if all the roots of \(f\) are real, all the roots of all the quadricovariants} (that is, covariants of the second degree) \emph{of \(f\) are imaginary.}

\Head{\textsc{Postscript.}}
Mr. Schramm, in a paper published in the \emph{Annali di Matematica} in 1867, had already noticed the property just proved in the case of the Hessian, using covariantive functions in \(x\), \(y\) that he proved can replace Sturm's functions when it comes to finding the \emph{total number} of real roots of an equation.

Mr. Schramm got these formulas by applying a certain transformation to those that bear my name, but they can be found at once by using the law of inertia for quadratic forms.

Suppose that \(f(x)=0\) is an algebraic equation with roots \(e_1\), \(e_2\), \(\ldots e_n\). If we write
\[\Phi=\sum_{i=n}^{i=1}(\phi_1e_iu_0+\phi_2e_iu_1+\ldots+\phi_ne_iu_{n-1})^2,\]
where \(\phi_1\), \(\phi_2\), \(\ldots \phi_n\) are any rational functions, we see very easily that the inertia of \(\Phi\) is equal to \(n-2\nu\), \(\nu\) being the number of \emph{pairs} of imaginary roots. If we put
\[\phi_1e=1, \quad \phi_2e=e, \ldots \phi_ne=e^{n-1},\]
the quadratic function \(\Phi\) will have for its determinant the expression
\[\Delta=\begin{vmatrix} s_0 & s_1 & s_2 & \ldots & s_{n-1} \\ s_1 & s_2 & s_3 & \ldots & s_n \\ \hdotsfor{5} \\ s_{n-1} & s_n & s_{n+1} & \ldots & s_{2n-2} \end{vmatrix}.\]
Moreover, considering the successive minors
\[s_0\left|\begin{matrix} s_0 & s_1 \\ s_1 & s_2 \end{matrix}\right.\left|\begin{matrix} s_0 & s_1 & s_2 \\ s_1 & s_2 & s_3 \\ s_2 & s_3 & s_4 \end{matrix}\right|\ldots\left|\Delta\right.,\]
we know that the number of permanences of signs in this series will express the inertia of \(\Phi\), that is, will be equal to \(n-2\nu\).

\NFolio{S3}{413}Since we also have
\[s_0=n, \quad \begin{vmatrix} s_0 & s_1 \\ s_1 & s_2 \end{vmatrix}=\Sigma(e_1-e_2)^2, \quad \begin{vmatrix} s_0 & s_1 & s_2 \\ s_1 & s_2 & s_3 \\ s_2 & s_3 & s_4 \end{vmatrix}=\Sigma(e_1-e_2)^2(e_1-e_3)^2(e_2-e_3)^2, \quad \ldots,\]
we at once deduce Sturm's rule for the total number of real and imaginary roots.

If instead of putting \(\phi_ie=e^{i-1}\) we put \(\phi_ie=\frac{1}{(\lambda-e)^{i-1}}\), with \(\lambda\) any real constant, we would likewise have a series of terms in which the number of permanences would again equal \(n-2\nu\).

Multiply each of these terms by a suitable even power of \((\lambda-e_1)(\lambda-e_2)\ldots(\lambda-e_n)\), that is, by a real positive quantity, and we get Schramm's functions with the sole difference that \(x\) and \(y\) are replaced in them by \(\lambda\) and 1. But we can make this difference disappear by putting \(\frac{x}{y}\) in place of \(\lambda\) and multiplying by the even power of \(y\) that makes the expression integral.

\UnitStart{42}{PAPER 42}{42. On the Theorem Connected with Newton's Rule for the Discovery of Imaginary Roots of Equations}
\NFolio{S3}{414}\PaperTitle{On the Theorem Connected with Newton's Rule for the Discovery of Imaginary Roots of Equations}
\SourceLine{\emph{Messenger of Mathematics}, \textsc{ix}. (1880), pp. 71--84.}
\textsc{To} save needless repetition in what follows I beg to refer the reader to Mr Todhunter's section 26, p. 236, in the third edition of his \emph{Treatise on the Theory of Equations.} It will there be seen that in order to provide against any loss of double permanences consequent upon any of the \(f\)'s changing sign \(\gamma_1\), \(\gamma_2\), \(\gamma_3\), \(\ldots \gamma_{n-1}\) must all be positive; and in order to provide against the same thing happening consequent upon any of the \(G\)'s changing sign we must have, from \(i=2\) to \(i=n-1\) inclusive, \(2-\gamma_i=\frac{1}{\gamma_{i+1}}\); and, moreover, \(2-\gamma_{n-1}\) [denoted by \(\frac{1}{\gamma_n}\), although strictly there is no \(\gamma_n\), since \(G_n\) is simply a positive absolute], as well as \(\gamma_1\), \(\gamma_2\), \(\ldots \gamma_{n-1}\), must be positive.

The solution of the equation \(2-\gamma_i=\frac{1}{\gamma_{i+1}}\) is \(\gamma_i=\frac{C+i-1}{C+i}\); and, in order that \(\gamma_1\), \(\gamma_2\), \(\ldots \gamma_{n-1}\), \(\gamma_n\) may all be \emph{positive}, it is necessary that \(C\) shall be either positive or, if negative, of greater absolute value than \(n\).

If we put \(C=0\), \(\gamma_1=0\); if we put \(C=-n\), \(\gamma_n=\infty\), so that, the condition of \(\gamma_i\) being \emph{positive}, from 1 to \(n\), will not in either case be complied with, the signs of zero and of infinity being ambiguous. It is well known, however, that we may put \(C=-n\); in fact, \(-n\) is the value ordinarily attributed to \(C\), for the corresponding value of \(\gamma_i\), namely, \(\frac{n-i+1}{n-i}\), it is which leads to that form of the theorem in which, when we put \(\mu=\infty\) and \(\lambda=0\), or \(\mu=0\) and \(\lambda=-\infty\) in the equation \(pP(\mu)-pP(\lambda)=\) (the number of roots between \(\lambda\) and \(\mu\)) \(+2i\), gives Newton's rule as stated by Newton himself. Equally, we shall find it is lawful to put \(C=0\), but each of these two suppositions requires to be subjected to a special examination before its validity can be admitted. Take the much more important case first, that where \(C=-n\), we \NFolio{S3}{415}have then \(\gamma_{n-1}=2\), and the only object of \(2-\gamma_{n-1}\) being positive is to prevent mischief in the event of \(G_{n-1}\), that is, \((f_{n-1}x)^2-2f_{n-2}xf_nx\), changing its sign. But in this case \(\frac{dG_{n-1}}{dx}=0\) by simple differentiation from \(\frac{df_nx}{dx}=0\): in other words, \(G_{n-1}\) \emph{is a constant} and never can change its sign. Thus, then, all necessity for \(2-\gamma_{n-1}\) being positive is abolished by the very fact of its being zero.

It is worth noticing that this critical value of \(C\), which makes \(\gamma_i=\frac{n-i+1}{n-i}\), has the effect of lowering the degree of each \(G\) by two units; for if \(\lambda=n-i+1\), we may write \(f_{i-1}=px^\lambda+qx^{\lambda-1}+\ldots\), and then
\[\begin{aligned} G_i=f_i^2-\frac{\lambda}{\lambda-1}f_{i-1}f_{i+1}=\{p\lambda x^{\lambda-1}+q(\lambda-1)x^{\lambda-2}+\ldots\}^2 \\ +\frac{\lambda}{\lambda-1}\Sic{366}(px^\lambda+qx^{\lambda-1}+\ldots)\{p\lambda(\lambda-1)x^{\lambda-2}+q(\lambda-1)(\lambda-2)x^{\lambda-3}+\ldots\}; \end{aligned}\]
so that the coefficient of \(x^{2\lambda-2}\) becomes
\[p^2\left\{\lambda^2-\frac{\lambda}{\lambda-1}(\lambda^2-\lambda)\right\}=0,\]
and that of \(x^{2\lambda-3}\) becomes
\[pq\left\{2\lambda(\lambda-1)+\frac{\lambda}{\lambda-1}\lambda(\lambda-1)+(\lambda-1)(\lambda-2)\Sic{367}\right\}=0.\]

So again it will be found that \(C\) may be taken at the other extremity of the chasm or gap, which it is not permitted to enter; for if \(C=0\) so that \(g_1\Sic{368}=0\), \(G_1=(f'x)^2\).

Consider now the first three terms of the double series
\[\begin{matrix} fx, & f'x, & f''x, \\ I, & I, & G_2x, \end{matrix}\]
where the two \(I\)'s denote absolute positive quantities; at the moment of \(f'x\) becoming zero, \(G_2x\) becomes positive, so that the succession of double permanences of sign for this double series is the same as of single permanences for \(fx\), \(f'x\), \(f''x\), and consequently no double permanences can be lost by \(f'x\) changing its sign. Since, then, we have shown that values of \(C\) giving rise to no negative but to an ambiguous sign, either of \(\gamma_1\) or of \(\gamma_n\), are not prohibited, it might for a moment be imagined that any negative integer value of \(C\), say \(-\omega\), lying in the gap between 0 and \(-n\) might also be admissible, seeing that such value would also \emph{not introduce any negative value of \(\gamma\)}, but only two values of ambiguous signs, namely, for \(\gamma_\omega\) and \(\gamma_{\omega+1}\), \(\infty\) and 0 respectively; all the other \(\gamma\)'s will be positive. But it will be seen that this is inadmissible, for the course of the demonstration shows that every \(\gamma_i\) and \(2-\gamma_i\) must both be positive, which conditions cannot be fulfilled for \(\gamma_\omega\), whether we consider it equal to plus or minus infinity.

\NFolio{S3}{416}As I have referred to Mr Todhunter's treatise, I may notice the omission therein of the equation
\[\nu P\lambda-\nu P\mu\Sic{369}=(\mu, \lambda)+2i',\]
where \(i'\) is any positive integer and \((\mu, \lambda)\) the number of real roots between \(\lambda\) and \(\mu\). This may be deduced \emph{pari passu}, and in precisely the same way as the parallel equation
\[pP\mu-pP\lambda=(\mu, \lambda)+2i,\]
or either of these may be deduced from the other as follows. Let \(fx=\phi(-x)\), and using the same parameter \(\gamma_i\) for the \(G\)'s belonging to \(f\) and for those belonging to \(\phi\), let \(f_i\), \(G_i\) for \(f\) become \(\phi_i\), \(T_i\) for \(\phi\). Then obviously
\[T_i(-c)=G_ic\text{ and }\phi_i(-c)=(-)^{n-1}\Sic{370}f_i(c).\]
Hence, using \(\pi\), \(\Pi\) in regard to \(\phi\) in the same sense as \(p\), \(P\) in regard to \(f\), \(\pi\Pi(-c)=\nu\Sic{371} Pc\); also \((-\lambda, -\mu)\) in regard to \(\phi\) is the same as \((\mu, \lambda)\) in regard to \(f\). But remembering that if \(\mu\) is greater than \(\lambda\), then \(-\lambda\) is greater than \(-\mu\), the second equation above written applied to \(\phi\) becomes
\[\pi\Pi(-\lambda)-\pi\Pi(-\mu)=(-\lambda, -\mu)\text{ in regard to }\phi+2i.\]

Hence
\[\nu P(\lambda)-\nu P(\mu)\Sic{372}=(\mu, \lambda)\text{ in regard to }f+2i,\]
as was to be shown\Fn{This equation is stated in the original memoir in the \emph{Proceedings of the Mathematical Society of London}. Dr Julius Petersen, of Copenhagen, in his treatise on Algebraical Equations, not having had the opportunity, as he has since informed me, of consulting this, and taking Mr Todhunter's chapter on the subject as his authority, was led to lay the fault of the omission at my door.}.

One other point deserves mentioning. If any \(G\), say \(G_i\), becomes incapable of changing its sign (of which \(G_1\) becoming \(f_1^2\) when \(C=0\), offers a particular example), the necessity for the equation \(2-\gamma_i=\frac{1}{\gamma_{i+1}}\) is done away with for that value of \(i\), so that \(\gamma_{i+1}\) becomes arbitrary (within limits), and we may start with a new definition of the values of the \(\gamma\)'s lying beyond \(\gamma_i\), namely, \(\gamma_{i+i'}=\frac{C'-1+i}{C'+i'}\Sic{373}\) and so on, \emph{toties quoties}, whenever in passing from \(G_1\) to \(G_{n-1}\), any of the \(G\)'s becomes incapable of changing its sign\Fn{Thus we see that in the expression \(\gamma_r=\frac{C-1+r}{C+r}\), \(C\) is not absolutely prohibited from entering the gap comprised between 0 and \(-n\), but that \(C\) may be \(-i\) where \(i\) is an integer, or any quantity between \(-i\) and \(-\infty\), provided that \(G_{i-1}\), that is, \(f^2_{i-1}-\gamma_{i-1}f_{i-2}f_i\) is incapable of changing its sign. If \(C=-i\), \(\gamma_{i-1}=2\). \NPar As an application of the same principle we may make the \(\gamma\) series begin with \(G_2\), that is, make \(G\Sic{374}\) a positive absolute so as to have two positive absolutes instead of one positive absolute at the beginning of the series of “the Quadratic elements,” that is, we may make \(\gamma_1=0\) and \(\gamma_{1+r}=\frac{C-1+r}{C+r}\), and continuing this process, \(1+k\) (any number) of the initial \(G\)'s may be converted into positive absolutes; that is to say, we may make \(\gamma_1=0\), \(\gamma_2=0\), \(\ldots \gamma_k=0\), \(\gamma_{k+r}=\frac{C-1+r}{C+r}\). If we make \(k=n\), all the \(G\)'s become positive absolutes, and \emph{the theorem passes into Fourier's.} In connexion with this fact, it should be noticed that my theorem in its form as hitherto given does not logically contain Fourier's as a consequence; for it is possible that for certain values of \(\lambda\) and \(\mu\), \(pP(\mu)-pP(\lambda)\) may be greater than \(p(\mu)-p(\lambda)\), so that Fourier's theorem may indicate the passage of a smaller number of roots than the seemingly more stringent one; hence in applying my theorem, Fourier's should always be employed simultaneously with it, a practical direction which has hitherto been overlooked. Of course when the question concerns the total number of roots, Descartes' rule \emph{is} logically contained in Newton's, or my generalisation of it as previously given. \NPar It may be well to mention here, that a more general form of my theorem introducing a second arbitrary parameter will be found in some far back number of the \emph{Educational Times} as the solution of a question proposed in a previous number. It is founded, if I recollect right, on the principle that if for the equation of the \(n\)th degree in \(x\), say \(fx=0\), we substitute \(\epsilon x^{n+\nu}+fx=0\), where \(\nu\) is any positive integer (\(\epsilon\) being an infinitesimal), no new real root is introduced if \(\nu\) is even, provided \(\epsilon\) be taken with the right sign, and only one (of infinite value) if \(\nu\) is odd.}.

\NFolio{S3}{417}It will have been noticed in what precedes, that I have made no allusion to special forms of an equation, whether absolute or having reference to the assumed arbitrary parameter in \(G\), but have confined myself to the general case where only one term in the double series can vanish for any given value of \(x\). Nor is it necessary to do more than this in treating the theory; for (1) if \(f\) contains no equal roots, we may, by infinitesimal or infinitely small variations attributed to the coefficients, cause those relations between them to subsist which are necessary in order that two or more of the terms may vanish simultaneously, and cannot thereby alter the character of the roots, which can only make the passage from real to imaginary, or \emph{vice versâ}, after one or more pairs of them have passed through the state of equality; (2) if \(f\) contains equal roots, we may vary the coefficients in such a manner as not to disturb the equalities which subsist between them, and shall have independent relations enough to spare to abolish as before the relations implied in the fact of the simultaneous evanescence above referred to.

Thus it seems to me that we need trouble ourselves with the discussion of the consequences of such simultaneous evanescence only if we wish to know what inferences to draw if we are unfortunate enough to find that event occurring at one or the other of the actual limits \(\lambda\), \(\mu\) we may be dealing with, and for no other purpose.

\Head{\emph{Postscript.}}
As I was on the point of despatching what precedes by post to England, it occurred to me, in consequence of the previously unnoticed depression of the degrees of the terms in the \(G\) series, to examine more closely their constitution for the critical case, that namely where \(\gamma_i=\frac{n-i+1}{n-i}\), and I have had the satisfaction of finding that every such \(G\) is proportional to the \NFolio{S3}{418}Hessian of the \(f\) antecedent to it, regarded as a homogeneous function of \(x\) and 1, being that Hessian multiplied by a negative number.

To prove this I have to show that if \(F(x, y)\) is of the order \(\lambda\), then
\[\lambda F\frac{d^2F}{dx^2}-(\lambda-1)\left(\frac{dF}{dx}\right)^2\]
is a positive multiple of \(y^2\) multiplied by the Hessian of \(F\) in regard to \(x\), \(y\).

Now
\[\lambda F=x\frac{dF}{dx}+y\frac{dF}{dy},\]
and
\[(\lambda-1)\frac{dF}{dy}=x\frac{d}{dx}\frac{dF}{dy}+y\frac{d^2F}{dy^2}.\]

Hence
\[\begin{aligned} y\frac{dF}{dy}&=\lambda F-x\frac{dF}{dx}, \\ y\frac{d^2F}{dxdy}&=(\lambda-1)\frac{dF}{dx}-x\frac{d^2F}{dx^2}, \end{aligned}\]
and
\[\begin{aligned} y^2\frac{d^2F}{dy^2}&=(\lambda-1)\left(\lambda F-x\frac{dF}{dx}\right)-x\frac{d}{dx}\left(\lambda F-x\frac{dF}{dx}\right) \\ &=(\lambda^2-\lambda)F-(2\lambda-2)x\frac{dF}{dx}+x^2\frac{d^2F}{dx^2}. \end{aligned}\]

Hence
\[\begin{aligned} &y^2\left\{\frac{d^2F}{dx^2}\frac{d^2F}{dy^2}-\left(\frac{d^2F}{dxdy}\right)^2\right\},\text{ that is, }-y^2\Sic{375}H(F), \\ &=(\lambda^2-\lambda)\frac{d^2F}{dx^2}F-(2\lambda-2)x\frac{d^2F}{dx^2}F\Sic{376}+x^2\left(\frac{d^2F}{dx^2}\right)^2-\left\{(\lambda-1)\frac{dF}{dx}-x\frac{d^2F}{dx^2}\right\}^2 \\ &=(\lambda-1)\left\{\lambda\frac{d^2F}{dx^2}F-(\lambda-1)\left(\frac{dF}{dx}\right)^2\right\}, \end{aligned}\]
where the least value of \(\lambda\) is 2 so that \(\lambda-1\) is always positive.

Thus the \(f\) and \(G\) series may be put under the following form, where \(f_i\) of course means \(\frac{d^if}{dx^i}\) and \(H\phi x\) signifies the Hessian of \(\phi\) regarded as a quantic in \(x\) and 1,
\[\begin{aligned} f:f_1:f_2:f_3:\ldots:f_{n-1}:f_n, \\ -1:Hf:Hf_1:Hf_2:\ldots:Hf_{n-2}:-1. \end{aligned}\]

I anticipate that it will be found possible to extend the theorem by the addition of a third series for the case of \(n=4\) or 5, a third and fourth for that of \(n=6\) or 7, and, in general, by the use of \(\frac{1}{2}(n+2)\) or \(\frac{1}{2}(n+1)\) series according as \(n\) is even or odd. And possibly it may turn out that the maximum number of series available for any given value of \(n\) will by the reckoning of the gain of complete permanences of sign (that is, treble, quadruple\(\ldots\) permanences for 3, 4\(\ldots\) series) as \(x\) increases from \(\lambda\) to \(\mu\), afford not merely a superior limit to, but the actual number of, real roots passed over in the interval.

\NFolio{S3}{419}As I find that Mr Todhunter uses a single symbol \(\varpi\) for the \(pP\) employed in my memoir in the second number of the \emph{Proceedings of the London Mathematical Society}, it may be well to advise my readers that I use \(p\), \(P\) to signify permanences of sign, and \(v\), \(V\) variations of sign in the \(f\) and \(G\) series respectively; so that double permanences, permanence variations, variation permanences and variation variations would be denoted by the compound symbols \(pP\), \(pV\), \(vP\), \(vV\) respectively.

\ShortRule
The theorem above given is, I find, only a particular case of the one subjoined.

Let \(f_i\) denote \((a_0,\penalty300  a_1,\penalty300  a_2\ldots a_i\Qbr x,\penalty300  y)^i\) and \(H_\epsilon(f_{i+\epsilon})\) that covariant of \(f_{i+\epsilon}\) whose highest power of \(x\) bears the coefficient
\[\begin{vmatrix} a_0, & a_1, & a_2, & \ldots & a_\epsilon \\ a_1, & a_2, & a_3, & \ldots & a_{\epsilon+1} \\ \hdotsfor{5} \\ \hdotsfor{5} \\ a_\epsilon, & a_{\epsilon+1}, & a_{\epsilon+2}, & \ldots & a_{2\epsilon} \end{vmatrix};\]
then is
\[\begin{vmatrix} f_{i-\epsilon}, & f_{i-\epsilon+1}, & f_{i-\epsilon+2}, & \ldots & f_{i+\epsilon}\Sic{377} \\ f_{i-\epsilon+1}, & f_{i-\epsilon+2}, & f_{i-\epsilon+3}, & \ldots & f_{i+\epsilon+1}\Sic{378} \\ \hdotsfor{5} \\ \hdotsfor{5} \\ f_{i+\epsilon}, & f_{i+\epsilon+1}, & f_{i+\epsilon+2}, & \ldots & f_{i+2\epsilon}\Sic{379} \end{vmatrix}\]
equal to \(y^{\epsilon^2+\epsilon}H_\epsilon(f_{i+\epsilon})\).

The order in \((x, y)\) of \(H_\epsilon f_{i+\epsilon}\), since the weight of its leading coefficient is \(\epsilon^2+\epsilon\) and its degree in the coefficients \(\epsilon+1\), will be \((\epsilon+1)(i+\epsilon)-2(\epsilon^2+\epsilon)\), that is, \((\epsilon+1)i-\epsilon^2-\epsilon\), so that multiplied by \(y^{\epsilon^2+\epsilon}\) the order becomes \((\epsilon+1)i\), as it ought to be.

The theorem may be proved as follows:

Let \(\phi\) be any homogeneous function of \(\lambda\) dimensions in \(x\), \(y\), and denote \(\frac{d}{dx}\), \(\frac{d}{dy}\) by \(X\), \(Y\).

(1) I shall show that in respect of \(\phi\),
\[y^i.Y^i={}^i\lambda-i\,{}^{i-1}(\lambda-1)xX+\frac{i.i-1}{2}{}^{i-2}(\lambda-2)x^2X^2\ldots+(-)^ix^iX^i,\]
where \({}^im\) for any positive integer values of \(m\) and \(i\) denotes the factorial quantity \(m(m-1)\ldots(m-i+1)\).

Suppose the equation to be true for any assigned value of \(i\), it will be true for \(i+1\). For \(Y^i\phi\), it will be observed, is of \(\lambda-i\) dimensions in \(x\), \(y\); hence
\[y^{i+1}Y^{i+1}=(\lambda-i-xX)\ast y^iY^i\] \NFolio{S3}{420}for \((\lambda-i)Y^i\phi=(xX+yY)Y^i\phi\) by Euler's well-known theorem on homogeneous functions.

The \((j+1)\)th and \((j+2)\)th terms in \(y^iY^i\) are respectively
\[\mp\frac{i(i-1)\ldots(i-j+1)}{1.2\ldots j}(\lambda-j)(\lambda-j-1)\ldots(\lambda-i+1)x^jX^j,\]
say
\[-Ax^jX^j\]
and
\[\pm\frac{i(i-1)\ldots(i-j)}{1.2\ldots(j+1)}(\lambda-j-1)(\lambda-j-2)\ldots(\lambda-i+1)x^{j+1}X^{j+1},\]
say
\[Bx^{j+1}X^{j+1}.\]

Now
\[xX\ast x^{j+1}X^{j+1}=x^{j+2}X^{j+2}+(j+1)x^{j+1}X^{j+1}.\]

Hence the \((j+2)\)th term in \(y^{i+1}Y^{i+1}\) will be
\[A+(\lambda-i-j-1)B,\]
that is, putting
\[\frac{i(i-1)\ldots(i-j+1)}{1.2\ldots j(j+1)}\Sic{380}=B',\text{ is }\mu B',\]
where
\[\begin{aligned} \mu&=(j+1)(\lambda-j)+(i-j)(\lambda-i-1-j) \\ &=\{-j^2+(\lambda-1)j+\lambda\}+\{j^2-(\lambda-1)j+\lambda i-i^2-i\} \\ &=(\lambda-i)(i+1). \end{aligned}\]

Thus the \((j+2)\)th term in \(y^{i+1}Y^{i+1}\) will be
\[\pm\frac{(i+1)i\ldots(i+1-j)}{1.2\ldots(i+1)}\Sic{381}(\lambda-j-1)(\lambda-j-2)\ldots\{\lambda-(i+1)+1\};\]
and consequently the equation is true for \(i+1\).

Hence, being true for \(i=1\), it is true universally.

(2) Consider a persymmetrical determinant of the order \(\epsilon+1\) formed with the distinct constituents \(\phi_0\), \(\phi_1\), \(\phi_2\), \(\ldots \phi_{2\epsilon}\), where \(\phi_0\) is a constant and in general \(\frac{d}{dx}\phi_k=\pm k\phi_{k-1}\); as, for example, suppose \(\epsilon=2\), and let the determinant be
\[\begin{vmatrix} a, & ax+b, & P \\ ax+b, & P, & Q \\ P, & Q, & R \end{vmatrix},\]
where \(P\), \(Q\), \(R\) stand for
\[ax^2+2bx+c, \quad ax^3+3bx^2+3cx+d, \quad ax^4+4bx^3+6cx^2+4dx+e,\]
and \(\frac{d\phi_k}{dx}=k\phi_{k-1}\). If we made \(\frac{d\phi_k}{dx}=-k\phi_{k-1}\) the effect would be to change the signs of all the odd-degreed functions, but the value of the determinant would not be altered by this change. Calling the columns \(P_0\), \(P_1\), \(P_2\),
\[P_0, \quad P_1-xP_0, \quad P_2-2xP_1+x^2P_0\] \NFolio{S3}{421}will represent a determinant equal to the given one, but of the form
\[\begin{vmatrix} a, & b, & c \\ ax+b, & bx+c, & cx+d \\ ax^2+2bx+c, & bx^2+2cx+d, & cx^2+2dx+e \end{vmatrix},\]
and now, calling the lines \(L_0\), \(L_1\), \(L_2\), the equivalent determinant
\[L_0, \quad L_1-xL_0, \quad L_2-2xL_1+x^2L_0\]
becomes
\[\begin{vmatrix} a, & b, & c \\ b, & c, & d \\ c, & d, & e \end{vmatrix},\]
which is the same as if in the original form we made \(x=0\).

So in general for the order \(\epsilon+1\), calling the \(\epsilon\Sic{382}\) columns \(P_0\), \(P_1\), \(P_2\ldots P_\epsilon\), we may pass to a new determinant by means of the combinations represented by
\[P_0, \quad P_1-xP_0, \quad P_2-2xP_1+x^2P_0, \ldots P_\epsilon-\epsilon xP_{\epsilon-1}+\frac{\epsilon(\epsilon-1)}{2}x^2P_{\epsilon-2}\ldots+(-)^\epsilon x^\epsilon P_0,\]
and calling the lines of these new determinants
\[\begin{gathered} L_0, \quad L_1, \quad L_2\ldots L_\epsilon, \\ L_0, \quad L_1-xL_0, \quad L_2-2xL_1+x^2L_0, \ldots L_\epsilon-\epsilon xL_{\epsilon-1}+\frac{\epsilon(\epsilon-1)}{2}x^2L_{\epsilon-2}\ldots+(-)^\epsilon x^\epsilon L_0, \end{gathered}\]
will produce a determinant containing no power of \(x\), and which is what the original one becomes on making \(\epsilon\Sic{383}=0\).

(3) If we take for our \(2\epsilon+1\) distinct elements of the persymmetrical matrix, the quantities
\[X^{2\epsilon}\phi, \quad yYX^{2\epsilon-1}\phi, \quad y^2Y^2X^{2\epsilon-2}\phi, \ldots\Sic{384} Y^{2\epsilon}\phi,\]
where \(\phi\) is of \(\lambda\) dimensions in \(x\), \(y\), we shall find by virtue of (1) that they will be represented by
\[\begin{aligned} &A_0, \quad A_1-A_0x, \quad A_2-2A_1x+A_0x^2, \ldots \\ &A_{2\epsilon}-2\epsilon A_{2\epsilon-1}x+\frac{2\epsilon(2\epsilon-1)}{2}A_{2\epsilon-2}x^2\ldots+A_0x^{2\epsilon}, \end{aligned}\]
(where \(\phi_k\Sic{385}=-k\phi_{k-1}\)) on making
\[\begin{gathered} A_0=X^{2\epsilon}\phi, \quad A_1=(\lambda-2\epsilon+1)X^{2\epsilon-1}\phi, \\ A_2=(\lambda-2\epsilon+2)(\lambda-2\epsilon+1)X^{2\epsilon-2}\phi, \\ \hdotsfor{1} \\ A_{2\epsilon}=\lambda(\lambda-1)\ldots(\lambda-2\epsilon+1)\Sic{386}. \end{gathered}\]
Now obviously the persymmetrical determinant in question on striking out each power of \(y\) from its several constituents will be diminished in the proportion of 1 to \(y^{2+4\ldots+2\epsilon}\), that is, \(y^{\epsilon^2+\epsilon}\). \NFolio{S3}{422}Hence
\[\begin{aligned} &\begin{vmatrix} A_0, & A_1, & A_2, & \ldots & A_\epsilon \\ A_1, & A_2, & A_3, & \ldots & A_{\epsilon+1} \\ \hdotsfor{5} \\ \hdotsfor{5} \\ A_\epsilon, & A_{\epsilon+1}, & A_{\epsilon+2}, & \ldots & A_{2\epsilon} \end{vmatrix} \\ &=y^{\epsilon^2+\epsilon}\begin{vmatrix} X^{2\epsilon}\phi, & X^{2\epsilon-1}Y\phi, & \ldots & X^\epsilon Y^\epsilon\phi \\ X^{2\epsilon-1}Y\phi, & X^{2\epsilon-2}Y^2\phi, & \ldots & X^{\epsilon-1}Y^{\epsilon+1}\phi \\ \hdotsfor{4} \\ \hdotsfor{4} \\ X^\epsilon Y^\epsilon\phi, & X^{\epsilon-1}Y^{\epsilon+1}\phi, & \ldots & Y^{2\epsilon}\phi \end{vmatrix}. \end{aligned}\]
This is true for any function \(\phi\) homogeneous in \(x\) and \(y\)\Fn{It seems to me very likely or almost certain that every covariant of \(f(x, y)\), or what becomes such when \(f\) is a quantic, may in like manner be converted into a function of \(f\) and of its derivatives in respect to one of the variables alone divided by an appropriate power of the other; and, if true, as it can hardly help being, the proof ought not to be far to seek. \NPar It is indeed virtually contained in a formula obvious from inspection of the expression for \(y^iY^i\) in (1), namely, \[\left\{\frac{d}{dx}(y^iY^iX^j)\right\}\ast=-i\{y^{i-1}Y^{i-1}X^{j+1}\ast\},\] whatever homogeneous function is supposed to follow the asterisk. In connexion with this it should be observed that\Sic{387} the determinant in (2) is bound to vanish, from the mere fact that on putting \(x=0\), it becomes an invariant of \((a_0,\penalty300  a_1,\penalty300  a_2,\penalty300  \ldots a_{2\epsilon}\Qbr\xi,\penalty300  \eta)^{2\epsilon}\), and that its several terms are what the \(a\) elements become when \(X\Sic{388}\) becomes \(\xi+x\eta\). We are thus led to view the whole subject of invariance under a somewhat broader aspect, as a theory not directly concerned with quantics, but with homogeneous functions in general.}.

If \(\phi\) is a rational integral function of \(x\), \(y\), say
\[(a_0, a_1, a_2, \ldots\Qbr x, y)^\lambda,\]
the last written determinant becomes a covariant whose leading coefficient is the persymmetrical determinant formed with the elements \(a_0\), \(a_1\), \(a_2\), \(\ldots a_{2\epsilon}\) multiplied by
\[\{\lambda(\lambda-1)\ldots(\lambda-2\epsilon+1)\}^{\epsilon+1},\]
and if we write
\[\begin{aligned} \lambda(\lambda-1)\ldots(\lambda-2\epsilon+1)B_0&=X^{2\epsilon}\phi, \\ \lambda(\lambda-1)\ldots(\lambda-2\epsilon\Sic{389})B_1&=X^{2\epsilon-1}\phi, \\ \lambda(\lambda-1)\ldots(\lambda-2\epsilon-1\Sic{390})B_2&=X^{2\epsilon-2}\phi, \\ \hdotsfor{2} \\ B_{2\epsilon}&=\phi, \end{aligned}\]
we shall have the persymmetrical determinant formed with the elements \(B_0\), \(B_1\), \(\ldots B_{2\epsilon}\), equal to \(y^{\epsilon^2+\epsilon}\) multiplied into the covariant of which the leading coefficient is the persymmetrical determinant formed with the elements \(a_0\), \(a_1\), \(\ldots a_{2\epsilon}\), as was to be proved.

\NFolio{S3}{423}\emph{Scholium.} The theory of hyperdeterminants teaches us that every in- and co-variant has its source of being in a higher existence, namely, in a pure form typified by
\[F(X^\mu\phi, \quad YX^{\mu-1}\phi, \quad Y^2X^{\mu-2}\phi, \ldots Y^\mu\phi),\]
\(\phi\) being a perfectly general operand, or as we may phrase it, an operand absolute. This enables me to express the idea which was struggling into light when I wrote the antecedent footnote. It is this: Let \(\phi\) now be made to do duty for any given homogeneous function of given order \(\lambda\) in \(x\), \(y\).

The value of \(F\) will remain unaltered when we write
\[\begin{array}{rcl} \frac{\lambda-\mu+1}{y} & \text{ in place of } & Y, \\ \frac{(\lambda-\mu+2)(\lambda-\mu+1)}{y^2} & \text{,,} & Y^2, \\ \hdotsfor{3} \\ \frac{\lambda(\lambda-1)(\lambda-2)\ldots(\lambda-\mu+1)}{y^\mu} & \text{,,} & Y^\mu. \end{array}\]

This is an immediate consequence of the invariantive property of \(F\) combined with the fact that
\[\frac{d}{dx}y^iY^i=-iy^{i-1}Y^{i-1}X,\]
previously shown. The numerators in the above expressions are the first terms in the expression for \(y^iY^i\) as a function of \(xX\) modified by writing successively \(\lambda-\mu+1\), \(\lambda-\mu+2\), \(\ldots \lambda\) in place of \(\lambda\) on account of the powers of \(X\) which precede \(Y\), \(Y^2\), \(\ldots Y^\mu\) in \(F\) and lowering the degrees of the operands in respect to these powers by \(\mu-1\), \(\mu-2\), \(\ldots 0\) units respectively.

Thus, for example, the pure invariant
\[(X^4:)(Y^4:)-4(X^3Y:)(XY^3:)+3(X^2Y^2:)^2\]
where the colon (:) does duty for an operand absolute is equivalent to
\[\begin{aligned} \frac{1}{y^4}.\quad &(\lambda-3)(\lambda-2)(\lambda-1)\lambda(X^4:)(X^0:) \\ &-4(\lambda-3)^2(\lambda-2)(\lambda-1)(X^3:)(X:) \\ &+3(\lambda-3)^2(\lambda-2)^2(X^2:)(X^2:), \end{aligned}\]
the colon now representing a homogeneous function of order \(\lambda\) in \(x\), \(y\).

So in general we may say that a \emph{pure invariant}, or it might be more correct to say the \emph{Schema} of an invariant, \emph{is a function of symbolic inverses \((X, Y, \ldots)\) to any number of letters and of any number of unconditional absolutes, possessing the property that when those absolutes become conditioned to stand for homogeneous functions of the letters, of} \textsc{specified} \emph{orders, it becomes a function of any one of the letters, of the symbolic inverses to the rest and of the absolutes so conditional.}

\NFolio{S3}{424}This property, which is certainly \emph{necessary}, is in all probability sufficient to define a pure invariant, for I presume (nay I think it is obvious) that when it is satisfied, the only part the arbitrarily selected letter can play is that of contributing a power of itself as a factor to the function in which it figures. This definition of invariance, although it may appear abstruse, is in reality the most complete and simplest, in the sense of exemption from foreign ingredients and unnecessary specifications, that can be given, and may of course be extended without difficulty to systems of sets of letters \((x, y, \ldots)\). Nor should it be overlooked that in our great art, the \emph{ars magna excogitandi}, a gain in expression is a gain in power\Fn{The object of pure Physic is the unfolding of the laws of the intelligible world. [“The unseen world” belongs to another province altogether.] The object of pure Mathematic (which is only another name for Algebra) that of unfolding the laws of the human intelligence. With Geometry it fares as it was thought to be probably about to fare with a certain distant land---it is “wiped out” between the two neighbouring powers. Algebra takes for its share Geometry in the abstract. Sensible or empirical Geometry (as, thanks to the Copernican genius of Lobatcheffsky and the sublimated practical sense of Helmholtz, is now beginning to be well understood) falls into the domain of Physic. \NPar So already Logic is divided between Psychology and Algebra; and so eventually with Grammar, whilst Linguistic is handed over to History, Psychology and Physiology; its theoretical part, the laws of syntax, declension or conjugation, regimen and collocation, must be eventually absorbed into Algebra.}.

Returning from this rather wide excursus to our original theme of Newton's theorem, it may be useful to give the values of the \(G\) series as far as required for equations of the 5th order inclusive corresponding to the critical value of the arbitrary parameter, that is, for the case of \(C=-n\).

The given form being supposed to be \((a,\penalty300  b,\penalty300  c,\penalty300  \ldots\Qbr x,\penalty300  y)^n\),
\[\begin{aligned} \text{when }n=2, \quad -G_1&=ac-b^2, \\ \text{when }n=3, \quad -G_1&=(ac-b^2)x^2+(ad-bc)x+(bd-c^2), \\ -G_2&=ac-b^2, \\ \text{when }n=4, \quad -G_1&=(ac-b^2)x^4+2(ad-bc)x^3 \\ &\quad +(ae+2bd-3c^2)x^2+2(be-cd)x+(ce-d^2), \\ -G_2&=(ac-b^2)x^2+(ad-bc)x+(bd-c^2), \\ -G_3&=ac-b^2, \\ \text{when }n=5, \quad -G_1&=(ac-b^2)x^6+3(ad-bc)x^5+3(ae+bd-2c^2)x^4 \\ &\quad +(af+7be-8cd)x^3+3(bf+ce-2d^2)x^2+3(cf-de)x+(df-c^2\Sic{391}), \end{aligned}\]
\(G_2\), \(G_3\), \(G_4\) being the \(G_1\), \(G_2\), \(G_3\) of the preceding case\Fn{It is thus seen that the \(G\) series is formed of the second alliances or “überschiebungen” of the given form (made homogeneous in \(x\), \(y\)), and of its successive derivatives each with itself; and I have great reason to believe (as already hinted) that we may append a 3rd, 4th, \(\ldots\) series by substituting the 4th, 6th, \(\ldots\) of such alliances in lieu of the second, filling up the vacant spaces with positive absolutes, and always reckoning the gain of the permanence-permanence-permanence\(\ldots\)s in going up from \(\lambda\) to \(\mu\) as one superior limit, and, as a consequence thereof, the loss of the variation-permanence-permanence\(\ldots\)s as another. Thus, for example, for the case of \(n=4\), the series would be three in number, namely, \[\begin{matrix} f, & f_1, & f_2, & f_3, & f_4, \\ 1, & -Hf, & -Hf_1, & -Hf_2, & 1, \\ 1, & 1, & s, & 1, & 1, \end{matrix}\] where \(s=ae-4bd+3c^2\) (and it may be noticed that we know from the expression for \(s\) in terms of the roots that when they are real, \(s\) must be positive). \NPar For \(n=5\) the series would be \[\begin{matrix} f, & f_1, & f_2, & f_3, & f_4, & f_5, \\ 1, & -Hf, & -Hf_1, & -Hf_2, & -Hf_3, & 1, \\ 1, & 1, & s, & s', & 1, & 1, \end{matrix}\] where \[s'=ae-4bd+3c^2,\] and \[s=(ae-4bd+3c^2)x^2+(af-3be+2cd)x+(bf-4ce+3d^2).\] \NPar When \(n=6\) or \(n=7\) a new series would dawn into existence, and so on continually. Thus we set a number of sieves, as it were, successively under each other; it is certain, however, that by this method we can never be assured that no more than the actual number of real roots have fallen through; but there is another method which might be studied, and is, I think, not unworthy of investigation, that is, to take for our third series the covariants of \(f\) which have for their common leading coefficient the discriminant of the form \((a,\penalty300  b,\penalty300  c,\penalty300  d\Qbr x,\penalty300  y)^3\), for the fourth series the covariants which have for their common leading coefficient the discriminant of \((a,\penalty300  b,\penalty300  c,\penalty300  d,\penalty300  e\Qbr x,\penalty300  y)^4\), and so on indefinitely, always filling up the vacant spaces with positive absolutes. \NPar In this way I think it not improbable that the gain of compound permanences may be found to give not merely a superior limit to, but the actual number of real roots passed over in any ascent from one value of \(x\) to another. \NPar Such a theorem, however, would have no practical value as a method for separating the roots, as its application would entail much greater labour than the ordinary Sturmian process.}.

In applying the series of these \(G\)'s combined with the \(f\) series to ascertain the maximum possible number of real roots passed over in going \emph{up} from \(\lambda\) \NFolio{S3}{425}to \(\mu\) it is proper to use simultaneously the three \emph{independent} superior limits (1) the gain of \(pP\)'s, (2) the loss of \(vP\)'s, (3) the gain of \(p\)'s or loss of \(v\)'s, which two latter numbers are of course identical.

\UnitStart{43}{PAPER 43}{43. On the Exact Relation which Resultants and Discriminants Bear to the Product of Differences of Roots of Equations}
\NFolio{S3}{426}\PaperTitle{On the Exact Relation which Resultants and Discriminants Bear to the Product of Differences of Roots of Equations}
\SourceLine{\emph{Messenger of Mathematics}, \textsc{ix}. (1880), pp. 164--166.}
\emph{\textsc{First}, for Resultants.}

Let there be two rational integral functions in \(x\) of the degrees \(r\), \(s\) respectively; and, for greater simplicity, let the coefficients of \(x^r\), \(x^s\) in these functions be each made equal to unity. Call \(\rho\) the roots of the one, \(\sigma\) of the other; and denote the product of the differences found by subtracting each \(\sigma\) from each \(\rho\) by \(D_{\rho,\sigma}\).

Also, by the resultant \(R_{r,s}\) understand that irreducible rational integral function of the coefficients, vanishing when the functions have a root in common, in which the highest power of the last coefficient of the “\(s\)” equations enters with the positive sign.

We must then have \(R_{r,s}=\mu D_{\rho,\sigma}\); and it only remains to determine \(\mu\) as a function of \(r\), \(s\).

To do this let the \(r\) function become \(x^r\), and the \(s\) function \(x^s+1\).

For greater distinctness, suppose \(r=4\), \(s=2\).

Then, obviously, \(R_{r,s}\) becomes the dialytic resultant of
\[\begin{matrix} x^5 & & & & & \\ & x^4 & & & & \\ x^5 & & +x^3 & & & \\ & x^4 & & +x^2 & & \\ & & x^3 & & +x & \\ & & & x^2 & & +1 \end{matrix}\]
which is equal to 1.

And in like manner for all values of \(r\), \(s\),
\[R_{r,s}=1.\]

Again,
\[D_{\rho,\sigma}=\{0-(-1)^{\frac{1}{s}}\}^{rs}=(-)^{rs+r}.\]
Hence \(\mu\), which is a function of \(r\), \(s\) exclusively, \(=(-)^{rs+r}\).

\NFolio{S3}{427}\emph{Next, for Discriminants.}

By the discriminant of \(fx\) of the order \(n\), and where, for greater simplicity, the coefficient of \(x^n\) is supposed to be unity, I mean the resultant of \(fx\) and \(f'x\); or, which is the same thing, of \(\frac{df(x, 1)}{dx}\) and \(\frac{df(x, 1)}{d1}\), when the term in which the highest power of the last coefficient in \(fx\) appears is made positive. Let this be called \(R_n\), and the product of the squared differences of the roots \(Z_n\); we have then \(R_n=\mu Z_n\), where \(\mu\) is a function of \(n\) to be determined. To find it let us take \(fx=x^n-1\).

\(R_n\) is then the resultant of \(nx^{n-1}\), \(-ny^{n-1}\), that is, is equal to
\[(-)^{n-1}n^{2n-2}.\]

Again,
\[\left.\begin{aligned} Z_n=&(1-\rho)(1-\rho^2)\ldots(1-\rho^{n-1}) \\ &(\rho-\rho^2)(\rho-\rho^3)\ldots(\rho-1) \\ &\hdotsfor{1} \\ &\hdotsfor{1} \\ &(\rho^{n-1}-1)(\rho^{n-2}\Sic{392}-\rho)\ldots(\rho^{n-1}-\rho^{n-2}) \end{aligned}\right\}\div(-)^{\frac{1}{2}(n\cdot n-1)},\]
\(\rho\) representing \(\cos\frac{2\pi}{n}+i\sin\frac{2\pi}{n}\).

Hence
\[\begin{aligned} Z_n&=n^n.(-)^{\frac{1}{2}n(n-1)}.\{\rho^{\frac{1}{2}n(n-1)}\}^{n-1} \\ &=(-)^\theta n^n, \end{aligned}\]
where
\[\theta=-\frac{1}{2}\{n(n-1)\}+(n-1)^2=\frac{1}{2}\{(n-1)(n-2)\},\]
and
\[\theta+(n-1)=\frac{1}{2}\{(n-1)n\}.\]

Hence \(R_n=(-)^{\frac{1}{2}(n-1)n}n^{n-2}Z_n\), or \(\mu=(-)^{\frac{1}{2}(n-1)n}\Sic{393}\), which was to be found.

For ordinary algebraical investigations the determination of \(\mu\) has little importance, which may account for its value being omitted in the ordinary text books; but for certain investigations concerning the numerical divisors of cyclotomic functions, with which I am occupied, I found it necessary to pay attention to the numerical part at least of this factor, and I have thought that the publication of the result might save others some unnecessary trouble.

\UnitStart{44}{PAPER 44}{44. On the Divisors of Cyclotomic Functions}
\NFolio{S3}{428}\PaperTitle{On the Divisors of Cyclotomic Functions}
\SourceLine{\emph{Comptes Rendus}, \textsc{xc}. (1880), pp. 287--289, 345--347.}
Let \(k\) be any number; form the series
\[\cos\lambda_1\frac{2\pi}{k}, \quad \cos\lambda_2\frac{2\pi}{k}, \ldots, \cos\lambda_i\frac{2\pi}{k},\]
where \(\lambda_1\), \(\lambda_2\), \(\ldots\), \(\lambda_i\) are the \(\frac{1}{2}\phi(k)\) numbers prime to \(k\) and less than \(\frac{1}{2}k\). The product of all the factors \(x-2\cos\lambda\frac{2\pi}{k}\) is what is called a \emph{cyclotomic function}, and \(k\) will be called its index. Indeed, the cyclotomic function in \(x\) with index \(k\) is what the primitive factor of \(t^k-1\) becomes when we divide it by \(t^{\frac{1}{2}\phi(k)}\) and put \(t+t^{-1}=x\). No cyclotomic function corresponds to index 1 or 2, and for indices 3, 4, 6 the cyclotomic function is linear and consequently can have no arithmetical properties.

I distinguish two classes of divisors of these functions. The numbers that divide the function without dividing the index are called \emph{external divisors} or \emph{extrinsic} ones; those that divide both a function and its index are called \emph{internal divisors} or \emph{intrinsic} ones.

Here are the theorems I have succeeded in proving about these divisors.

For the first class, I prove:

\(1^{\text{o}}\). That any number whose prime factors, diminished or increased by one, are divisible by the index of a cyclotomic function is a divisor of that function. I base the proof of this proposition on the following theorem, which is, so to speak, the key to the whole theory:

\emph{On setting}
\[J(\cos\vartheta)=\cos(p^i\vartheta)-\cos(p^{i-1}\vartheta),\]
\(J(\cos\vartheta)\), \emph{regarded as an algebraic function of \(\cos\vartheta\), is divisible by \(p^i\) for every real integral value assigned to \(\cos\vartheta\).}

\NFolio{S3}{429}The preceding proposition is an immediate consequence of this theorem when we put \(2\cos\vartheta=x\) and replace the congruence
\[J(\cos\vartheta)\equiv 0 \quad [\text{mod. }p^i]\]
by the equivalent congruence
\[(t^{p^i-p^{i-1}}-1)(t^{p^i+p^{i-1}}-1)\equiv 0 \quad [\text{mod. }p^i].\]
Thus, for any real number \(a\), one or the other of the two factors \(a^{p^i-p^{i-1}}-1\), \(a^{p^i+p^{i-1}}-1\) must always be divisible by \(p^i\), for if both factors contained \(p\), then \(a^{2p^i}-1\) would be divisible by \(p\). That is, since \(2p^i=2+\left(2\frac{p^i-1}{p-1}\right)(p-1)\), \(a^2-1\) would be divisible by \(p\), and consequently \(a=\pm 1+\lambda p\). In that case \(a^{p^{i-1}}\equiv(\pm 1)\) mod. \(p^i\), and the two factors become respectively congruent to \((\pm 1)^{p^i\pm p^{i-1}}-1\); that is, both are congruent to zero for this modulus, and therefore both are divisible by \(p^i\) and congruent to zero. Except for these values of \(a\), it is always just one of the two factors that vanishes for a given value of \(a\).

\(2^{\text{o}}\). Using the same theorem in trigonometric form, but setting \(i=1\), I prove that if an external divisor of a cyclotomic function, say \(\psi_k\), is of the form \(mk\pm e\), where \(k\) is its index, the congruence
\[\psi_k\equiv 0 \quad [\text{mod. }mk\pm e]\]
will have two roots congruent to one another unless \(e=1\). It is easy to show that this equivalence is impossible with the help of the little additional principle that if \(\psi\) is congruent to zero, for any modulus, for two values congruent to one another, \(\frac{d\psi}{dx}\) will be congruent to zero for the same modulus.

For the second class of divisors, I prove that, setting aside the linear cyclotomic functions \(x+1\), \(x\), \(x-1\) belonging to indices 3, 4, 6 and the quadratic function corresponding to index 12, there is \emph{at most} \emph{one} internal divisor (a prime number); of course, only the first power of that number is a divisor. I have already said that for \(p^j\) to be an external divisor it is necessary and sufficient that \(p=mk+\epsilon\), where \(k\) is the index and \(\epsilon=\pm 1\). Now for \(p\) to be an internal divisor of the cyclotomic function with index \(k\), I prove that it is necessary and sufficient that \(k\) be of the form
\[\frac{p-\epsilon}{m}p^j.\]

In general there is \emph{at most} one way to put a given index \(k\) in the form that brings out an internal divisor; but when \(k=12\), we can write \(m=1\), \(j=2\), \(p=2\), \(\epsilon=-1\) or else \(m=1\), \(j=1\), \(p=3\), \(\epsilon=-1\); this is why \(\psi_{12}\) has the \emph{three} internal divisors 2, 3, 6. In proving that the condition given above for \(p\) to be an \NFolio{S3}{430}internal divisor is necessary and that only the first power of \(p\) is a divisor of the function, I use the same trigonometric theorem as before, together with the second proposition on external factors. To prove that the condition is sufficient, I appeal to a purely algebraic theorem: if \(k=k_1(mk_1\pm 1)^j\), where \(mk_1\pm 1\) is a prime number \(p\), the resultant of the two equations \(\psi_k=0\), \(\psi_{k_1}=0\) is equal to \(p^{\frac{1}{2}\phi(k_1)}\). At the same time I use a second little principle, that for two congruences to be satisfied simultaneously for the same modulus, the algebraic resultant of the congruences turned into equations must be congruent to zero for that modulus.

It was the cyclotomic function with index 9, \(x^3-3x+1\), that led me to undertake this inquiry; for I badly needed to prove apodictically what I had established by endless numerical trials: that the divisors of this function are exclusively 3 and the prime numbers of the form \(18n\pm 1\). It is with the help of this theorem that I prove that no number \(A\) of the form
\[pq, \quad p^2q^2, \quad p_1p_2^2, \quad q_1q_2^2; \quad 9pq, \quad 9p^2q^2, \quad 9p_1p_2^2, \quad 9q_1q_2^2,\]
where each \(p\) denotes a prime number of the form \(18n+5\) and each \(q\) a prime number of the form \(18n-7\), can be decomposed into a sum or difference of two rational cubes. Indeed, I easily prove that if such a decomposition were possible, the equation
\[x^3-3xy^2+y^3=3Az^3\]
would be solvable in integers, which is impossible, since \(x^3-3x+1\) contains no \(p\) or \(q\). The same equation, on putting \(A=3\), would also have to hold if 3 could be decomposed into two rational cubes; thus we see (as we already know) that this decomposition is impossible, since \(x^3-3x+1\) does not contain the internal divisor 9.

\ShortRule
All I could find on the question that was the subject of my first Communication\Fn{\emph{Comptes Rendus}, session of February 16} is contained in Professor Bachmann's classic book, \emph{Die Lehre von der Kreistheilung}\Fn{\emph{Kreistheilung}\({}={}\)cyclotomy. The function with real roots used to divide the circle into equal parts is the one I have called a \emph{cyclotomic function}. There are also cyclotomic functions with imaginary roots; I mean the primitive factors of \(x^k-1\), which might be called \emph{simple cyclotomic functions} or \emph{unreduced} ones, and whose divisors are subject to conditions parallel to, but not identical with, those for the cyclotomic functions I have treated in the text. Here, in fact, is the rule for the divisors of unreduced cyclotomic functions. For any number to be a divisor of an unreduced cyclotomic function with index \(k\), it is necessary and sufficient that each prime factor of that divisor be of the form \(ki+1\), with the exception of only one prime factor \(p\), which may also occur as a factor of the divisor if, and only if, \(k\) admits the representation (necessarily unique, without exception) \(\frac{p-1}{m}p^j\). Thus, if \(P\), \(p\) denote prime numbers, \(J\), \(j\) indefinite numbers, and \(k\) the index of a cyclotomic function of either kind, and if
\[P=mk+\epsilon\text{ and }k=\frac{p-\epsilon}{m}p^j,\]
\(P^J\) and \(p\) will be divisors of the function in both cases, with this distinction, that for simple cyclotomic functions \(\epsilon=1\), whereas for cyclotomic functions with real roots \(\epsilon=\pm 1\). In fact, the course of the proof is exactly the same in the two cases, with a single exception in the first proposition, the one that asserts that if \(p\) is a prime number of the form \(mk+\epsilon\), then \(p^j\) is a divisor of the function with index \(k\): for cyclotomic functions of one class we use the theorem that the congruence \(\cos p^j\vartheta-\cos p^{j-1}\vartheta\equiv 0\) [mod. \(p^j\)] has all its roots real; for cyclotomic functions of the other class we use the (better-known) theorem that \emph{the congruence}
\[x^{p^j}-x^{p^{j-1}}\equiv 0 \quad [\text{mod. }p^j]\]
\emph{has all its roots real.} For everything that follows this proposition, the method of proof in the two cases is absolutely identical. Perhaps it would be better to call the functions I speak of particularly in the text \emph{cyclotomic functions of the second kind}, and those that are simply primitive factors of the binomial form \emph{cyclotomic functions of the first kind.} There is a reason for this change in nomenclature that seems to me fairly weighty: it suggests the idea of a theory of the divisors of cyclotomic functions whose \emph{rank of the kind} is any number \(q\), in which the \(q\)th roots of unity with the index as modulus will figure. I think I can see fairly clearly both the high probability that this theory exists and what its nature is. I hope to develop this theory in some future memoir.}, Leipzig, 1872, pp. 242, 243; \NFolio{S3}{431}but even this was of no use to me, for that excellent author confined himself to the case where the index is prime. In that case he states and proves that “apart from prime divisors of the form \(2mp\pm 1\)” the cyclotomic function with index \(p\) “contains only the prime divisor \(p\)”; but Mr. Bachmann did not prove or even assert what is nevertheless true, that every prime number of the form \(2mp\pm 1\), and even such a number raised to any power\Fn{It scarcely needs pointing out that since a cyclotomic function of order \(\omega\) [where \(\omega=\frac{1}{2}\phi(k)\)] is divisible by \(p^\alpha\) for \(\omega\) values \(a\) of the variable incongruent modulo \(p^\alpha\), and by \(q^\beta\) for \(\omega\) other values \(b\) of the same variable incongruent modulo \(q^\beta\), one need only combine any \(a\) with any \(b\) and, on writing \(p^\alpha u-a=t=q^\beta v-b\), will get a real value of \(t\) (and consequently \(\omega\) real values of \(t\)) which, when substituted for the variable, will make the function divisible by \(p^\alpha q^\beta\); and in the same way we find that the function will admit as a divisor any number whose factors are prime numbers of the form \(mk\pm 1\), with or without (at will) the intrinsic factor, when there is one, and with either or both of the intrinsic factors 2, 3 when the index is the number 12.}, is a divisor of the cyclotomic function with index \(p\).

One remark remains to be made. If we take the product of the factors \(x-2\cos\lambda\frac{2\pi}{k}y\), we get what may be called a cyclotomic \emph{form}. If we set the index equal to 5 or 10, to 8 or 12, so that the order of this form, say \(F(x, y)\), is 2, and if \(D\) is any divisor of the cyclotomic function with these indices, we know from the ordinary theory of \NFolio{S3}{432}quadratic forms that on writing \(F(x, y)=Dz^2\) (the values of \(F\) being \(x^2\pm xy-y^2\), \(x^2-2y^2\) or \(x^2-3y^2\)), such an equation is solvable in integers.

Now a very extensive empirical study of the case where the index is 9, which leads to the equation \(x^3-3xy^2+y^3=Dz^3\), has led me to believe there is a very considerable probability that this equation too is always solvable in integers. If this were established, it would become more than probable that the analogous theorem holds for all cyclotomic forms; and from the case of index 9, if only the solvability of the corresponding equation were proved, we could draw the beautiful consequence that any number whose prime factors are of the form \(18n\pm 1\), with or without (at will) the factor 9, can be decomposed into a sum of cubes of two rational numbers. For it is easily proved that if we substitute for \(X\), \(Y\), \(Z\), respectively, certain known rational integral functions of the ninth degree in \(x\), \(y\), \(z\), the function \(X^3+Y^3+AZ^3\) will contain
\[x^3-3xy^2+y^3-3Az^3\]
as an algebraic factor.

Here, in a few words, is a summary of the laws proved so far:

\emph{Every divisor of the cyclotomic function with index \(k\) is of the form \(ik\pm 1\), except when \(k=\frac{p\mp 1}{m}p^j\), in which case \(p\) too (but not \(p^2\)) will be a divisor. And conversely, any number whose factors are arbitrary powers of prime numbers of the form \(ik\pm 1\) is a divisor of the cyclotomic function with index \(k\).}

One may add that if the order of the cyclotomic function [that is, \(\frac{1}{2}\phi(k)\)] is called \(\omega\), and \(N\) is any number that does not divide \(k\), there will be either no values or \(\omega\) values of the variable, incongruent modulo \(N\), that make the function divisible by \(N\). But if a prime number \(p\) is a divisor of \(k\), the number of values of the variable that make the function divisible by \(p\) will be either zero or the quotient of \(k\) by the highest power of \(p\) it contains.

\UnitStart{45}{PAPER 45}{45. On the Law of Reciprocity in the Theory of Numbers}
\NFolio{S3}{433}\PaperTitle{On the Law of Reciprocity in the Theory of Numbers}
\SourceLine{\emph{Comptes Rendus}, \textsc{xc}. (1880), pp. 1053--1057, 1104--1106.}
Let \(\left(\frac{Q}{P}\right)\) be the familiar Jacobi symbol, a generalization of the Legendre symbol \(\left(\frac{Q}{p}\right)\). According as \(\left(\frac{Q}{P}\right)=+1\) or \(-1\), I shall say that the quadratic aspect, or simply the aspect, of \(Q\) toward \(P\) is positive or negative. We allow \(Q\) and \(P\) each to be positive or negative, with the convention that \(\left(\frac{Q}{-P}\right)=\left(\frac{Q}{P}\right)\) and \(\left(\frac{Q}{1}\right)=1\). It is then more or less clearly recognized that for odd numbers \(Q\), \(P\) prime to one another, if \(Q\) and \(P\) are not both negative, \(\left(\frac{Q}{P}\right)\left(\frac{P}{Q}\right)=1\) when \(Q\) and \(P\) \emph{are not}---and \(=-1\) when \(Q\) and \(P\) \emph{are}---both of the form \(4m+3\).

But if \(Q\) and \(P\) are both negative, \(\left(\frac{Q}{P}\right)\left(\frac{P}{Q}\right)=-1\) when \(Q\) and \(P\) \emph{are not}, and \(=1\) when \(Q\) and \(P\) \emph{are}, both of the form \(4m+3\).

Let us use the term \emph{quaternary remainder} for the least absolute remainder of an odd number modulo 4. This remainder will be either \(+1\) or \(-1\). Let us also use, in general, the symbol \(\begin{pmatrix} m \\ n \end{pmatrix}\) or \(\begin{pmatrix} n \\ m \end{pmatrix}\) to denote a number that is \(-1\) when \(m\) and \(n\) are both negative and \(+1\) otherwise. Let \(a\), \(b\) be any two numbers, positive or negative, odd and prime to one another, and \(a'\) and \(b'\) their quaternary remainders. Then by the preceding theorems we have
\[\left(\frac{a}{b}\right)\left(\frac{b}{a}\right)=\begin{pmatrix} a \\ b \end{pmatrix}\begin{pmatrix} a' \\ b' \end{pmatrix},\]
\NFolio{S3}{434}a formula that constitutes the true reciprocity theorem and suffices by itself as a universal reduction formula, without any supplement (\emph{Ergänzung}).

In general I call a sequence of positive or negative numbers a \emph{reductive chain} if its last term is positive or negative unity and each intermediate term is a divisor of the difference between its two neighbors; such a sequence is called an \emph{odd reductive chain} when all its terms are odd. It is obvious that we can always form an odd reductive chain whose first two terms are given odd numbers, for from the second term on we can find terms that decrease steadily in magnitude and satisfy the conditions.

Now I say that to find the value of \(\left(\frac{b}{a}\right)\) we need only form an odd reductive chain beginning with \(a\), \(b\) and an auxiliary chain whose terms are the quaternary residues of the terms of the first. Then, according as the sum of the numbers of permanences of \emph{minus} signs counted in each sequence is even or odd, the \emph{aspect} of \(b\) toward \(a\) will be positive or negative.

Here is the proof. Let
\[\begin{matrix} a, & b, & c, & d, & \ldots, & h, & k, & l, \\ a', & b', & c', & d', & \ldots, & h', & k', & l', \end{matrix}\]
be two sequences, the first an odd reductive sequence and the second an auxiliary sequence formed from the quaternary remainders of the first. Then we have
\[\begin{aligned} \left(\frac{b}{a}\right)&=\begin{pmatrix} b \\ a \end{pmatrix}\begin{pmatrix} b' \\ a' \end{pmatrix}\left(\frac{a}{b}\right)=\begin{pmatrix} b \\ a \end{pmatrix}\begin{pmatrix} b' \\ a' \end{pmatrix}\left(\frac{c}{b}\right), \\ \left(\frac{c}{b}\right)&=\begin{pmatrix} c \\ b \end{pmatrix}\begin{pmatrix} c' \\ b' \end{pmatrix}\left(\frac{b}{c}\right)=\begin{pmatrix} c \\ b \end{pmatrix}\begin{pmatrix} c' \\ b' \end{pmatrix}\left(\frac{d}{c}\right), \\ \hdotsfor{2} \\ \left(\frac{k}{h}\right)&=\begin{pmatrix} k \\ h \end{pmatrix}\begin{pmatrix} k' \\ h' \end{pmatrix}\left(\frac{h}{k}\right)=\begin{pmatrix} k \\ h \end{pmatrix}\begin{pmatrix} k' \\ h' \end{pmatrix}\left(\frac{l}{k}\right), \\ \left(\frac{l}{k}\right)&=\begin{pmatrix} l \\ k \end{pmatrix}\begin{pmatrix} l' \\ k' \end{pmatrix}\left(\frac{k}{l}\right)=\begin{pmatrix} l \\ k \end{pmatrix}\begin{pmatrix} l' \\ k' \end{pmatrix}. \end{aligned}\]
Hence
\[\begin{aligned} \left(\frac{b}{a}\right)&=\begin{pmatrix} b \\ a \end{pmatrix}\begin{pmatrix} c \\ b \end{pmatrix}\cdots\begin{pmatrix} k \\ h \end{pmatrix}\begin{pmatrix} l \\ k \end{pmatrix} \\ &\times\begin{pmatrix} b' \\ a' \end{pmatrix}\begin{pmatrix} c' \\ b' \end{pmatrix}\cdots\begin{pmatrix} k' \\ h' \end{pmatrix}\begin{pmatrix} l' \\ k' \end{pmatrix} \\ &=(-1)^{n+n'}, \end{aligned}\]
where \(n\) is the number of times the successions \(a\), \(b\); \(b\), \(c\); \(\ldots\); \(h\), \(k\); \(k\), \(l\) contain two \(-\) signs, and \(n'\) is the corresponding number for \(a'\), \(b'\); \(b'\), \(c'\); \(\ldots\); \(h'\), \(k'\); \(k'\), \(l'\); that is, the aspect of \(b\) toward \(a\) will be positive or negative according as \(n+n'\) (which I shall call \(\nu\)) is even or odd, as was to be proved.

\NFolio{S3}{435}I shall apply this method of calculating the symbol \(\left(\frac{b}{a}\right)\) to examples from Lejeune Dirichlet's treatise (\emph{Zahlentheorie}). To find \(\left(\frac{195}{1901}\right)\), we form the reductive chain
\[
\]
which gives the auxiliary chain
\[%
\]

Thus \(n=1\), \(n'=2\), \(\nu=n+n'=3\); consequently \(\left(\frac{195}{1901}\right)=-1\), and since 1901 is prime, 195 is a quadratic nonresidue of that number. To find \(\left(\frac{74}{101}\right)=\left(\frac{-27}{101}\right)\), we get the two chains (omitting the constant digit 1 in the second)
\[%
;\]
\(\nu=1+0=1\), and, as before, 74 is a nonresidue modulo the prime number 101.

If \(b>a\), the sequences will take the form
\[%
\]
and since the sum of the negative permanences in \(aba\) and \(a'b'a'\) is obviously 0, 2 or 4, we can disregard these parts of the double chain in the calculation. Thus, for example, for \(\left(\frac{27}{103}\right)\) we have
\[%
.\]

As a last example, I shall find the general value of \(\left(\frac{2}{k}\right)\), that is, of \(\left(\frac{2-k}{k}\right)\). If we give \(k\) the values 1, 3, 5, 7, we get the double chains
\[%
,\]
and in general, for \(k=8i+1\), 3, 5, 7, it is very easy to find that the four corresponding double chains of signs will have the values
\[\begin{gathered} %
, \end{gathered}\]
\NFolio{S3}{436}where the superscript \(i\) means that the signs in parentheses are to be repeated \(i\) times. Notice that in these repeated sequences of four signs the first and last signs are never both negative, so that no negative permanence occurs at the junction of two such sequences.

The sum of the negative permanences in these four cases will therefore be
\[2i, \quad 2i+1, \quad 2i+1, \quad 2i+2,\]
respectively, so that the aspect of 2 toward \(8i+1\), 7 is positive and toward \(8i+3\), 5 is negative: a result thus deduced with the help of nothing but the reduction formula for odd numbers.

It deserves notice that since \(\left(\frac{b}{a}\right)=\left(\frac{b}{-a}\right)\), if in any odd reductive series and the series of its quaternary remainders we simultaneously change the signs of alternate terms, beginning with the first term in each, the sum of the permanences of negative signs will increase or decrease by an even number.

\ShortRule
There is so much analogy between the method set out in a preceding paper and those used in Newton's and Fourier's theorems on the real roots of algebraic equations that one is strongly inclined to suspect that the number I have called \(\nu\) is a superior limit to some affection of \(a\), \(b\) to which it is always congruent modulo 2; but of the nature of this affection, if indeed it exists, I know nothing.

Just as we found a general expression for the aspect of \(2-k\) toward \(k\), so, with the help of the chain theorem, we can construct in infinitely many ways algebraic functions of \(k\) whose aspects toward one another we shall know in advance. Thus, to take a very simple example, let us form the series
\[1, 2, 5, 12, 29, 70, 169, 408, 985, 2378, \ldots,\]
where
\[u_k=2u_{k-1}+u_{k-2}, \quad u_1=2, \quad u_0=1,\]
and consequently
\[u_k=2^k+(k-1)2^{k-2}+\frac{(k-2)(k-3)}{1.2}2^{k-4}+\ldots..\]
One may ask for the general expression for the \emph{quadratic aspect} of \(u_{2i-1}\) toward \(u_{2i}\) for any value of \(i\).

It is easy to find that the sequences of signs giving the values of \(\left(\frac{2}{5}\right)\), \(\left(\frac{12}{29}\right)\), \(\left(\frac{70}{169}\right)\), \(\left(\frac{408}{985}\right)\) are
\[\begin{gathered} \begin{matrix} + & - & - \\ + & + & - \end{matrix}; \quad \begin{matrix} + & - & - & + & + \\ + & - & - & - & + \end{matrix}; \quad \begin{matrix} + & - & - & + & + & - & - \\ + & + & - & + & + & + & - \end{matrix}, \\ \begin{matrix} + & - & - & + & + & - & - & + & + \\ + & - & - & - & + & - & - & - & + \end{matrix}, \end{gathered}\]
\NFolio{S3}{437}and, in general, that \(\left(\frac{u_{4i+1}}{u_{4i+2}}\right)\) gives rise to the double chain
\[\begin{pmatrix} + & - & - \\ + & + & - \end{pmatrix}\begin{pmatrix} + & + & - & - \\ + & + & + & - \end{pmatrix}^i,\]
and \(\left(\frac{u_{4i-1}}{u_{4i}}\right)\) to
\[\begin{pmatrix} + \\ + \end{pmatrix}\begin{pmatrix} - & - & + & + \\ - & - & - & + \end{pmatrix}^i.\]
In the first case \(\nu\) is equal to \(i+1\), and in the second to \(3i\); thus, the successive values of \(\nu\) being 1, 3, 2, 6, 3, 9, 4, 12, 5, \(\ldots\), the aspect of \(u_{8j+1}\) toward \(u_{8j+2}\) and of \(u_{8j+3}\) toward \(u_{8j+4}\) is negative, but that of \(u_{8j+5}\) toward \(u_{8j+6}\) and of \(u_{8j+7}\) toward \(u_{8j+8}\) is positive.

In Lejeune Dirichlet's \emph{Zahlentheorie}, edited by Mr. Dedekind (3rd edition, p. 110; Braunschweig, 1879), we come upon this sentence: “Es zeigt sich nun, dass die damals nothwendige Zerlegung in Primzahlfactoren (abgesehen von dem Factor 2) ganz überflüssig geworden.” What precedes here makes it obvious (it seems to me) that this exclusion of the number 2 (probably due to some misunderstanding on the part of the illustrious Dirichlet's hearers) is itself (\emph{überflüssig}) superfluous.

I take this opportunity to correct the list I gave in a previous Note of numbers that can be proved, by means of the divisors of \(x^3-3x+1\), to be incapable of decomposition into a sum of rational cubes. In that list, \(9pq\), \(9p_1p_2^2\), \(9q_1q_2^2\), \(9p^2q^2\) were included by mistake; the proof, in a single stroke, of the insolubility of the sixteen remaining general forms appeared in the latest issue of the \emph{American Journal of Mathematics.}

\emph{Postscript.}---In the very many examples I have worked out in applying my algorithm to determine the aspect of \(Q\) toward \(P\), I have always found that the \emph{difference} \(\delta\) between \(n\) and \(n'\) (the numbers of negative permanences in the two sequences), taken without regard to sign, is an \emph{inferior limit} to the number of cases in which \(q\) is a nonresidue of \(p\) (\(q\) being any prime factor of \(Q\) and \(p\) of \(P\)).

If this observation is proved to hold universally, it will give us a means of testing in infinitely many ways whether a given number \(P\) is prime. For if we combine \(P\) with an arbitrary prime number \(Q\), and if \(\delta\) is greater than 1, \(P\), having to contain at least \(\delta\) factors modulo which \(Q\) is a nonresidue, will necessarily be composite. On the other hand, when \(P\) is prime, \(\delta\) will always be either 0 or 1, according to the value of \(Q\), which would constitute a new theorem about the Legendre symbol \(\left(\frac{q}{p}\right)\).

\UnitStart{46}{PAPER 46}{46. On the Equations for 3 and 4 Periods of the Roots of Unity}
\NFolio{S3}{438}\PaperTitle{On the Equations for 3 and 4 Periods of the Roots of Unity}
\SourceLine{\emph{Compte Rendu de la\Sic{403} Association Française} (1880), \emph{Reims}, pp. 96--98.}
Let us denote by \(p\) the order of the roots of unity,

,, ,, \(e\) the number of periods,

,, ,, \(\eta_0\), \(\eta_1\), \(\eta_2\), \(\ldots\), \(\eta_{e-1}\), the periods themselves;

,, ,, \(\omega_0\), \(\omega_1\), \(\omega_2\), \(\ldots\), \(\omega_{e-1}\), the periods I call affected, defined by the equation \(\omega=e\eta+1\).

\Head{§ 1.}
I. It is easy to prove that
\[\Sigma\eta^i\equiv-\left(\frac{p-1}{e}\right)^{i-1}(\text{mod. }p),\]
where \(i\) is any integer.

II. From this we conclude
\[\Sigma\omega=0,\]
and also
\[\Sigma\omega^i\equiv 0(\text{mod. }p).\]

III. It is easy to prove that
\[\begin{aligned} -\Sigma\omega_0\omega_1=\frac{1}{2}\Sigma\omega^2&=-\frac{e}{2}p,\text{ when }\frac{p-1}{e}\text{ is odd;} \\ &=\frac{e^2-e}{2}p,\text{ when }\frac{p-1}{e}\text{ is even.} \end{aligned}.\]

IV. Finally, we can also prove the relations
\[\begin{aligned} 3\Sigma\omega_0\omega_1\omega_2=\Sigma\omega^3&\equiv 3(\text{mod. }9),\text{ for }e=3; \\ 3\Sigma\omega_0\omega_1\omega_2&\equiv 8(\text{mod. }32),\text{ for }e=4. \end{aligned}\]

\Head{§ 2.}
If a rational integral function of the periods does not change value under a cyclic substitution, it is known that this function is necessarily a real number. It is equally true, and easy to prove, that if such a function changes sign but keeps its absolute value under a cyclic substitution, it is an integral multiple of \(\surd p\) or of \(\surd(-p)\), according as \(\frac{p-1}{e}\) is even or odd.

\NFolio{S3}{439}Thus, for example, the product of the differences of the periods is an integer when \(e\) is odd, and an integral multiple of \(\surd(\pm p)\) when \(e\) is even. Likewise, in the case of 4 periods, the product \((\eta_0-\eta_2)(\eta_1-\eta_3)\) is a multiple of \(\surd p\).

\Head{§ 3.}
The form of the equation for 3 affected periods, by (II) and (III), will be
\[\omega^3-3p\omega-Ap=0,\]
whose discriminant is \(A^2p^2-4p^3\); hence, by § 2,
\[\frac{4p^3-A^2p^2}{27}=M^2=B^2p^2;\]
hence \(4p=A^2+27B^2\), so \(A^2\) is determined. Moreover, by (IV), \(3Ap\) will be congruent to 3 (mod. 9), that is, \(Ap\), and consequently \(A\), will be congruent to \(+1\) (mod. 3); thus \(A\) is completely determined.

V. For \(e=4\) it is easy to see that the equations whose roots are \(\omega_0\), \(\omega_2\), \(\omega_1\), \(\omega_3\) will have the form
\[\begin{aligned} \omega^2-2\surd(p)\omega+Ap-B\surd p=0, \\ \omega^2+2\surd(p)\omega+Ap+B\surd p=0, \end{aligned}\]
where \(A\) and \(B\) will be integers, and by § 2 we shall have
\[\{(A-1)p+B\surd p\}\{(A-1)p-B\surd p\},\]
that is,
\[(A-1)^2p^2-pB^2=m^2p.\]
According as \(\frac{p-1}{4}\) is even or odd,
\[2A=-\frac{e}{2}=-2\text{ or }\frac{e^2-e}{2}=6;\]
thus in either case \((A-1)^2=4\), that is, \(4p=B^2+m^2\), so that if \(p=f^2+g^2\), then \(B=2f\) and \(m=2g\). Hence, for the two cases respectively, the equation for the affected periods will be
\[(\omega^2-p)^2-4p(\omega+f)^2=0, \quad (\omega^2+3p)^2-4p(\omega+f)^2=0,\]
and with the help of (IV) we easily find that \(f\equiv-1\) (mod. 4), so that on putting \(p=f^2+g^2\) we know that \(f\) must be odd and congruent to -1 (mod. 4). Thus the equations are completely determined.

These formulas agree, as they must, with results known for a long time, but which the methods of Gauss and Jacobi yield only through laborious and, so to speak, fortuitous calculations, or by somewhat roundabout reasoning.

\UnitStart{47}{PAPER 47}{47. On a Point in the Theory of Vulgar Fractions}
\NFolio{S3}{440}\PaperTitle{On a Point in the Theory of Vulgar Fractions}
\SourceLine{\emph{American Journal of Mathematics}, \textsc{iii}. (1880), pp. 332--335, 388--389.}
\textsc{The} reciprocal of an integer I call a simple fraction; any other fraction, whether rational or irrational, may be termed complex; but it is to be understood that only proper fractional quantities of either sort, that is, fractions greater than zero and less than unity, will be considered in what follows.

Suppose \(Q\) to represent any fractional quantity; if \(Q\) lies between \(\frac{1}{u_0-1}\) and \(\frac{1}{u_0}\), we may make \(Q=\frac{1}{u_0+\delta}+Q'\), where \(\delta\) is zero or a positive integer, and \(Q'\) will continue a proper fraction, which in like manner may be resolved into \(\frac{1}{u_1+\delta_1}+Q''\), and so on continually.

But if we make \(\delta_0\), \(\delta_1\), \(\ldots\) each zero, the process of expansion becomes determinate. Any such determinate representation of a fractional quantity I shall term a \emph{sorites}. It is obvious that in expanding a given fraction under the form of a sorites, the successive denominators, which I shall call the \emph{elements}, may be obtained by a process of division; if the fraction to be expanded is rational, the real divisor will be an integer which continually decreases\Fn{See examples of development of sorites, page \EdPage{\Pp{S3-443}{443}}.}, and consequently every complex rational fraction can be expanded (and only in one way) under the form of a finite sorites.

The elements of a sorites are analogous to the partial quotients of a regular continued fraction; but there is this difference between the two cases, that whilst the latter quantities are perfectly arbitrary, the elements in question are subject to a certain law which I shall proceed to examine.

\NFolio{S3}{441}Let \(n\), \(p\), \(q\), \(\ldots r\), \(s\), \(\ldots t\), \(u\) be the elements of a sorites. It is clear that the last remainder being the reciprocal of \(\frac{1}{t}+\frac{1}{u}\), we must have \(\frac{1}{t}+\frac{1}{u}<\frac{1}{t-1}\), that is to say, \(u\) greater than \(t^2-t\), that is, \(u\) is equal to or greater than \(t^2-t+1\). Again, if we look to the residue which gives birth to the element \(r\), that must be of the form \(\frac{1}{s-\epsilon}\), where \(\epsilon\) is some fraction, and we must now have \(\frac{1}{r}+\frac{1}{s-\epsilon}<\frac{1}{r-1}\), or \(s-\epsilon\) equal to or greater than \(r^2-r\). Hence \(s\) is equal to or greater than \(r^2-r+1\), so that the relation between any two contiguous elements is the same, whether they are or are not the final two; and if \(u_x\), \(u_{x+1}\) be any two consecutive integers in a series, the one necessary and sufficient condition for the possibility of the existence of the sorites, of which those terms shall be elements, is that we must have for all values of \(x\), \(u_{x+1}\) equal to or greater than \(u_x^2-u_x+1\).

If \(u_{x+1}\) is throughout equal to \(u_x^2-u_x+1\), we obtain a series which may be termed a limiting sorites.

It is obvious that any simple fraction \(\frac{1}{u_0-1}\) may be expanded under the form of an infinite sorites, of which the elements are \(u_0\), \(u_1\), \(u_2\ldots\) subject to the above relation. An infinite sorites read in the limiting case is therefore expressible under the form of a finite fraction, and the same will be true for a sorites in which the right-hand branch beginning from any term \(u_i\), namely, \(\frac{1}{u_i}+\frac{1}{u_{i+1}}+\frac{1}{u_{i+2}}\ldots\), forms a limiting sorites.

But in every other case of a sorites the sum cannot be a finite fraction; for such fraction can be expanded in only one way under the form of a sorites, and such sorites is necessarily finite in the number of its terms.

Hence it is impossible that the sum of the reciprocals of an ascending series of positive integers, such that the square root of the difference between any one of them and its immediate antecedent is greater than the difference between that antecedent and unity, can represent a rational quantity; for if so, we have \(u_{x+1}-u_x\) greater than \((u_{x-1}\Sic{417}-1)^2\), that is, \(u_{x+1}>u_x^2-u_x+1\), and the series will form a sorites not belonging to the limiting class.

I proceed to examine some of the properties of the series of terms defined by the condition \(u_{x+1}=u_x^2-u_x+1\).

In the first place, I observe that any term \(u_{x+i}\) may be expressed under the form \(Pu_x+1\): for suppose this to be true for one value of \(i\); then, since \(u_{x+i+1}-1=u_{x+i}(u_{x+i}-1)\), it is obviously true for the next above; here\Sic{418} the proposition, being true when \(i\) is unity, is true universally.

\NFolio{S3}{442}It follows from this that each element of a limiting sorites is prime to all that follow it, and consequently any two terms of the sorites are prime to one another.

Again, for greater simplicity, let \(v_0\), \(v_1\), \(v_2\), \(\ldots\) be used to represent \((u_0-1)\), \((u_1-1)\), \((u_2-1)\), \(\ldots\); we have, then,
\[v_1-v_0=v_0^2, \quad v_2-v_1=v_1^2, \quad v_3-v_2=v_2^2, \ldots.\]
Hence \(v_2-v_0\), \(v_3-v_0\), \(\ldots v_x-v_0\) (as is obvious from successive addition of the above equations) will each of them be of the form \(Pv_0^2\), where \(P\) is a rational integral function of \(v_0\), and \(v_x\) will be of the form \(Pv_0^2+v_0\). This conclusion leads to a representation of the sum of any given number of terms of a limiting sorites by a fraction in its lowest terms. For
\[\frac{1}{v_x}-\frac{1}{v_{x+1}}=\frac{v_{x+1}-v_x}{v_xv_{x+1}}=\frac{v_x^2}{v_xv_{x+1}}=\frac{v_x}{v_x+v_x^2}=\frac{1}{v_x+1}=\frac{1}{u_x}.\]
Hence
\[\frac{1}{u_0}+\frac{1}{u_1}+\ldots+\frac{1}{u_x}=\frac{1}{v_0}-\frac{1}{v_{x+1}}=\frac{v_{x+1}-v_0}{v_0v_{x+1}}=\frac{(v_{x+1}-v_0)\div v_0^2}{v_{x+1}\div v_0},\]
which is of the form \(\frac{P}{Pv_0+1}\) and is consequently a fraction in its lowest terms.

Again, if we denote the product of the elements \(u_0\), \(u_1\), \(u_2\), \(\ldots\), \(u_x\) by \(\Pi u_x\) and the sum of their \((x-1)\Sic{419}\)-ary combinations by \(\Pi'u_x\), \(\frac{\Pi'u_x}{\Pi u_x}\) will also be the same fraction in its lowest terms, because (as has been shown) all the elements of the sorites are prime to one another.

Hence we may deduce the equations
\[\begin{aligned} u_{x+1}&=u_0+(u_0-1)^2\Pi'u_x, \\ u_{x+1}&=1+(u_0-1)\Pi u_x. \end{aligned}\]
The second of these serves to give an inferior limit to the rate of convergence of any sorites. For in the limiting case we have
\[\begin{aligned} u_1&>(u_0^2-u_0), \\ u_2&>(u_0-1)u_0u_1>(u_0^2-u_0)^2, \\ u_3&>(u_0-1)u_0u_1u_2>(u_0^2-u_0)^4, \\ \hdotsfor{2} \end{aligned}\]
and so in general \(u_x>(u_0^2-u_0)^{2^{x-1}}\), because the solution of the equation
\[\theta_i=\theta_{i-1}+\theta_{i-2}+\ldots+\theta_0\text{ is }\theta_i=2^{i-1}\theta_0.\]
In any other sorites in which the initial element remains \(u_0\), the value of the element at \(x\)-places distant must be \emph{à fortiori} greater than the value \((u_0^2-u_0)^{2^{x-1}}\) last obtained for the limiting case.

\NFolio{S3}{443}The preceding matter was suggested to me by the chapter in Cantor's \emph{Geschichte der Mathematik} which gives an account of the singular method in use among the ancient Egyptians for working with fractions. It was their curious custom to resolve every fraction into a sum of simple fractions according to a certain traditional method, not leading, I need hardly say, except in a few of the simplest cases, to the expansion under the special form to which I have, in what precedes, given the name of a fractional \emph{sorites}.

I subjoin examples of development of a rational fraction under the form of a sorites.

Let \(\frac{4699}{7320}\) be the fraction to be expanded. The work may be arranged as follows:---
\[\begin{array}{|r|r|r|r|} \hline (2) & (8) & (60) & (3660) \\ \hline 4699 & 2078 & 1984 & 1920 \\ 7320 & 14640 & 117120 & 7027200 \\ 9398 & 16624 & 119040 & 7027200 \\ \hline \end{array}\]

(2) is the number one unit greater than \(E\frac{7320}{4699}\); 9398 is \(2\times 4699\); 2078 is \(9398-7320\); 14640 is \(2\times 7320\).

One element (2) is now determined, and the fraction \(\frac{2078}{14640}\) remains to be expanded.

(8) is the number one unit greater than \(E\frac{14640}{2078}\); 16624 is \(8\times 2078\); 1984 is \(16624-14640\); 117120 is \(8\times 14640\).

A second element (8) is now found, and \(\frac{1984}{117120}\) remains over to be expanded. Proceeding in this manner, and with numerators 4699, 2078, 1984, 1920, necessarily diminishing at each step, we come at last to the element 3660 with a remainder zero. The required sorites is therefore
\[\frac{1}{2}+\frac{1}{8}+\frac{1}{60}+\frac{1}{3660}.\]

As a second example take the fraction \(\frac{335}{336}\).

The work may be arranged in a similar manner to that of the foregoing example, and will be as follows:---
\NFolio{S3}{444}\[\begin{array}{|r|r|r|r|} \hline (2) & (3) & (7) & (48) \\ \hline 335 & 334 & 330 & 294 \\ 336 & 672 & 2016 & 14112 \\ 670 & 1002 & 2310 & 14112 \\ \hline \end{array}\]
and accordingly it will be found that
\[\frac{335}{336}=\frac{1}{2}+\frac{1}{3}+\frac{1}{7}+\frac{1}{48}.\]

\Head{\emph{Postscript.}}
Let \(\phi x\) represent \(x^2-x+1\), \(\phi^nc\) will then be the general term of the “limiting sorites” whose first term is \(c\), for which, if we please, \(1-c\) may be substituted. The properties of the numbers \(\phi^nc\) seem to be worthy of some attention. I confine my observations in what follows to the lowest of such series, namely, where \(c=2\) or \(-1\).

The first five terms in such series then become \(\bar{1}\) or 2, 3, 7, 43, 1807, 3263443, of which all but 1807, which \(=13.139\), are prime numbers. Every term in the series must contain only factors of the form \(6i+1\), and this, joined to the fact that a prime factor which has once appeared in any term can never reappear in any other, favours a tendency, so to say, of the numbers to remain primes, or at all events, to be of very limited frangibility into a product of primes.

It is easy to determine whether any proposed prime can occur as a factor of any term whatever in the series; for taking that number, say \(p\), as a modulus, if \(r\) is a remainder of any term to that modulus, the remainder of the next term will be \(r^2-r+1\), and as soon as any remainder reappears the series of remainders becomes periodic; so that necessarily in less than the number \(p\) of remainders, if \(p\) does divide any term of the sorites, we must arrive at a remainder zero, subsequent to which all the remainders are unity. I give the remainders and periods in the annexed table for all values of \(p\) of the form \(6i+1\) up to 139, from which it will be seen that, under that limit, 13 and 73 are the only prime numbers which are contained as factors in the terms of the series.
\NFolio{S3}{445}\[\begin{array}{|r|l|} \hline p & \text{Remainders of }\phi^n(2)\text{ to modulus }p \\ \hline 2 & 0. \\ 3 & 2, 0. \\ 7 & 2, 3, 0. \\ 13 & 2, 3, 7, 4, 0. \\ 19 & 2, 3, 7, 5; 2, 3, 7, 5; \ldots \\ 31 & 2, 3, 7, 12, 9, 11, 18, 28, 13; 2, 3, 7, \ldots, 13; \ldots \\ 37 & 2, 3, 7; 6, 31; 6, 31; \ldots \\ 43 & 2, 3, 7, 0. \\ 61 & 2, 3, 7, 43, 38, 4, 13, 35, 32; 17, 29, 20, 15, 28, 25, 52, 30; \ldots \\ 67 & 2, 3; 7, 43, 65; 7, 43, 65; \ldots \\ 73 & 2, 3, 7, 43, 55, 51, 69, 21, 56, 15, 65, 0. \\ 79 & 2, 3, 7; 43, 69, 32, 45, 6, 31, 61, 27, 71, 73; \ldots \\ 97 & 2, 3, 7, 43, 61; 72, 69, 37; 72, 69, 37; \ldots \\ 103 & 2, 3; 7, 43, 56, 94, 91, 54, 82, 51, 79, 86, 101; 7, 43, \ldots; \ldots. \\ 109 & \left\{\begin{aligned} &2, 3, 7, 43, 63, 92, 89, 94, 23, 71, 66, 40, 35, 101, 73, 25, 56, 29, 50, 53; 32, 12, 24, 8; \\ &32, 12, 24, 8; \ldots \end{aligned}\right. \\ 127 & 2, 3, 7, 43, 29, 51, 11; 111, 19, 89, 86, 72, 33, 41, 117; \ldots \\ 139 & 2, 3, 7, 43, 0. \\ 151 & 2, 3, 7, 43, 146; 31, 25, 148, 13, 6; \ldots \\ 157 & 2, 3; 7, 43, 80, 41, 71, 104, 37, 77, 44, 9, 73, 76, 49, 155; \ldots \\ 163 & 2, 3; 7, 43, 14, 20, 55, 37, 29, 161; \ldots \\ 181 & 2, 3, 7, 43, 178, 13, 157, 58, 49, 0. \\ 193 & 2; 3, 7, 43, 70, 6, 31, 159, 33, 92, 74, 192; \ldots \\ 199 & 2, 3; 7, 43, 16, 42, 131, 116, 8, 57, 9, 73, 83, 41, 49, 164, 67, 45, 190, 91, 32, 197; \ldots \\ \hline \end{array}\]

\UnitStart{48}{PAPER 48}{48. Instantaneous Proof of a Theorem of Lagrange on the Divisors of the Form Ax²+By²+Cz², with a Postscript on the Divisors of the Functions which Multisect the Primitive Roots of Unity}
\NFolio{S3}{446}\PaperTitle{Instantaneous Proof of a Theorem of Lagrange on the Divisors of the Form \(Ax^2+By^2+Cz^2\), with a Postscript on the Divisors of the Functions which Multisect the Primitive Roots of Unity}
\SourceLine{\emph{American Journal of Mathematics}, \textsc{iii}. (1880), pp. 390--392.}
\textsc{If} possible, let \(p\) be not a divisor of \(x^2+y^2+1\), and consequently not of the form \(4i+1\), since, if it were of that form, \(x^2+1\) would contain it.

Let \(\rho\) be any primitive \(p\)th root of unity.

Call \(R=\Sigma\rho^{x^2}\), where \(x^2\) means any one of the quadratic residues of and inferiors to \(p\), and let the period conjugate to \(R\) be called \(R'\).

Let \(R^2\) be expanded as a sum of powers of \(\rho\). Then, because \(p\) is not of the form \(4i+1\), we cannot have \(x^2+y^2=p\), so that no \(p\)th power of \(\rho\) can occur in that expansion; again, because by hypothesis neither \(2x^2\) nor \(x^2+y^2\) can be congruous to \(-1\) [mod. \(p\)], no such power as \(\rho^{p-1}\) which belongs to \(R'\), nor consequently any other term of \(R'\), can appear in \(R^2\); and as each power of \(\rho\) in \(R^2\) belonging to the same period must appear a like number of times, we must have
\[R^2=\frac{p-1}{2}R,\text{ that is, }R=0,\text{ or }R=\frac{p-1}{2},\]
each of which suppositions is in the highest degree absurd. Hence \(p\) is a divisor of \(x^2+y^2+1\). \textsc{q.e.d.}

Compare Legendre's \emph{Théorie des Nombres}, Ed. 1830, Tom. \textsc{i}. pp. 211--213, and again Serret's \emph{Cours d'Algèbre Supérieure}, Tom. \textsc{ii}. pp. 94--99, for proofs of the more general similar theorem due to Lagrange, concerning \(u^2+Bt^2+C\). These proofs are highly ingenious, but long and laboured in no slight degree; and as the sole apparent object of either author in proving the general theorem is to make use of the particular case of it to which this note refers as a foundation to the proof of Fermat's law of the four squares, I have \NFolio{S3}{447}thought that an intuitive proof of so important a lemma might not be without interest to some of the junior readers of the \emph{Journal}\Fn{From this lemma there is scarcely more than a step to the theorem in question. If \(P\) is contained as a factor in the sum of four squares, it is easy to see that we may write \[PQ=f^2+g^2+h^2+k^2,\] where \(Q<P\), and \[QQ'=(f-\alpha Q')^2+(g-\beta Q')^2+(h-\gamma Q')^2+(k-\delta Q')^2\Sic{420},\] where \(Q'<Q\), and consequently, applying the Quaternion law of multiplication, \[PQ'=f'^2+g'^2+h'^2+k'^2,\] and so we may form a continually decreasing series of quantities \(Q\), \(Q'\), \(Q''\), \(\ldots\) any one of which multiplied by \(P\) is a sum of four squares. Hence any divisor of such sum is itself such a sum, but by the lemma any prime number is a divisor of the sum of three, which plays the same part for present purposes as a sum of four squares, and is therefore a sum of four squares; consequently any number whatever, by the rule of multiplication already alluded to in this note, will be a sum of four squares.}.

But in fact the general theorem may be proved with scarcely any greater trouble than the particular case disposed of.

For, supposing \(A\), \(B\), \(C\) to be all quadratic residues to \(p\), we may write
\[\begin{gathered} A\equiv\alpha^2, \quad B\equiv\beta^2, \quad C\equiv\gamma^2[\text{mod. }p], \\ \alpha x=u, \quad \beta y=v, \quad \gamma z=w; \end{gathered}\]
and the congruence \(u^2+v^2+w^2\equiv 0\), as previously shown, being soluble, evidently
\[Ax^2+By^2+Cz^2\equiv 0\]
will be so too, since
\[\alpha x\equiv u, \quad \beta y\equiv v, \quad \gamma z\equiv w[\text{mod. }p],\]
give integer values for \(x\), \(y\), \(z\); and as obviously the case of \(A\), \(B\), \(C\) being all non-residues falls into the previous case by multiplying the congruence by any non-residue, we have only to consider the case of two of the three coefficients being residues and the third a non-residue, or the converse case, which, however, by multiplication as above, may be reduced to the former one.

Suppose, then, \(A=\alpha^2\), \(B=\beta^2\), \(C\) a non-residue, and that
\[Ax^2+By^2+Cz^2\equiv 0[\text{mod. }p]\]
is insoluble. For simplicity, let \(z=1\). Then \(u^2+v^2+C=0\) must be insoluble; if \(p\) is of the form \(4i+3\), we shall obtain, precisely as before,
\[R^2=\frac{p-1}{2}R,\]
and if \(p\) is of the form \(4i+1\),
\[R^2=2\frac{p-1}{4}+\left\{\left(\frac{p-1}{2}\right)^2-\left(\frac{p-1}{2}\right)\right\}\div\frac{p-1}{2}.R,\]
or
\[R^2-\frac{p-3}{2}R+\frac{p-1}{2}\Sic{421}=0,\text{ that is, }R=\frac{p-1}{2},\text{ or }R=-1,\]
any of which conclusions are eminently absurd.

\NFolio{S3}{448}Hence \(Ax^2 + By^2 + Cz^2 \equiv 0\) [mod. \(p\)] \emph{cannot} be insoluble; that is, the left-hand side of the congruence must contain \(p\) as a divisor.

P.S. In a future communication I will prove very simply that if a prime number \(p = ef + 1\), and \(e\) is itself a prime number such that \((e - 1)\) contains no odd square number, then every divisor, without exception (other than \(p\)), of the function whose roots are the \(e\) periods of the primitive \(p\)th roots of unity, must be an \(e\)th power residue of \(p\). If \((e - 1)\) contains any square number, the proof still holds good, except as regards the factors of such square, and there is no reason at present for supposing that the theorem may not be extended to the case of these excepted factors\Fn{Thus, for example, if \(e\) is a prime number of the form \(2^{2^x} + 1\), I am able to prove that \emph{every} divisor of the \(e\)-period function (not excepting 2, if 2 should happen to be such a divisor) is an \(e\)th-power residue of \(p\). Thus for \(e = 2\), 3, 5, 7, 11, 17 we may be certain that there are none but \(e\)th-power-residue divisors of the period-function.}. The same kind of reasoning may be applied also to the theory of period-functions for which \(e\) (the number of the periods) is not a prime number, and I find for the case of \(e = 4\), that, leaving out of account the number 2 (which is always a divisor of the four-period function to \(p\) when \(p\) is of the form \(8i + 1\), but never when it is of the form \(8i + 5\), and may be or not a biquadratic residue of \(p\), according to a well-known law), the divisors of the four-period function (excepting \(p\)) which do not divide \(g\) (the even term in the equation \([f^2 + g^2 = p]\)), are necessarily biquadratic residues of \(p\); as is also true of the prime-number divisors of \(g\) which are of the form \(4i + 1\); but the prime-number divisors of \(g\) (all of which are necessarily divisors of the four-period function), of the form \(4i - 1\), are quadratic only, and not biquadratic residues of \(p\) when \(p\) is of the form \(8i + 5\); whereas for the case of \(p = 8i + 1\) \emph{all} the odd divisors of the four-period function (not counting \(p\)) are biquadratic residues of \(p\)\Fn{Of course in a certain sense \(p\) or zero is an any-power residue. But there is good reason for separating \(p\) from the residues proper, inasmuch as only the \emph{first} power of \(p\), but an \emph{unlimited} power of any true \(e\)th-power residue is a divisor of the \(e\)-period function,---a most important fact, which I presume must have been known to Bachmann, but has not been stated by him (in his \emph{Kreistheilung}, 1872). An exceedingly simple proof of this and of the corresponding theorem for any cyclotomic function was given by Mr Hathaway at a recent meeting of the Mathematical Seminarium, at the Johns Hopkins University.}. The same investigation leads to the remarkable conclusion that if \(p = f^2 + 4\gamma^2\), where \(f\) and \(\gamma\) are both of them odd and \(p\) a prime number, every divisor of \(\frac{f^2 + 3\gamma^2}{4}\) is a biquadratic residue of \(p\),---a theorem which I imagine would be difficult to prove by any other method.

\UnitStart{49}{PAPER 49}{49. On the Interlacement of One Function Relative to Another}
\NFolio{S3}{449}\PaperTitle{On the Interlacement of One Function Relative to Another}
\SourceLine{\emph{Crelle's Journal für die reine und angewandte Mathematik}, \textsc{lxxxviii}. (1880), pp. 1--3.}
Let \(f(\lambda)\) and \(\phi(\lambda)\) be two rational integral functions of \(\lambda\). Let \(\lambda = A\) denote the real roots of the equation \(f(\lambda) = 0\), and \(\lambda = B\) the real roots of the equation \(\phi(\lambda) = 0\), and imagine these roots represented by points on the real axis of the plane. The roots \(A\) and the roots \(B\) will follow one another along this axis in some order. Suppose that whenever an even number of points \(A\) form a sequence uninterrupted by points \(B\), we remove those points \(A\), and whenever an even number of points \(B\) form a sequence uninterrupted by points \(A\), we remove those points \(B\), so that after these removals we arrive at an alternating sequence of points \(A\) and points \(B\), that is, at a final sequence in which we find neither an \(A\) followed by an \(A\) nor a \(B\) followed by a \(B\). This done, the number of points \(A\) left in the final sequence is what one might call the index of the effective interlacement of the roots of the equation \(f = 0\) relative to the roots of the equation \(\phi = 0\), but for brevity I shall call it instead \emph{the interlacement of \(f\) by \(\phi\)}\Fn{Just as I have defined the total interlacement of \(f\) by \(\phi\), we can define the interlacement of \(f\) by \(\phi\) between the two limits \(p\) and \(q\) by confining ourselves to the real roots \(A\) and \(B\) lying between the two limits \(\lambda = p\) and \(\lambda = q\).}.

Draw the curve \(y = f(x)\) and the curve \(y = \phi(x)\), and suppose that each is represented by an infinitely thin flexible thread fixed at two points far enough from the \(x\)-axis. Call the two curves \(f\) and \(\phi\), and suppose that at the points where they meet north of the \(x\)-axis the curve \(f\) passes over the curve \(\phi\), and that, conversely, at the points where they meet south of the \(x\)-axis the curve \(\phi\) passes over the curve \(f\). Now if two consecutive points of intersection lie on the same side of the \(x\)-axis, they contribute nothing to the number I have just called the interlacement of \(f\) by \(\phi\), and we can remove these two points by suitably bending one of the two curves. This construction therefore gives a geometric and intuitive meaning to the number I have defined as the interlacement of \(f\) by \(\phi\). Indeed, if \(f\) is of even order or if \(f\) and \(\phi\) are both of \NFolio{S3}{450}odd order, this number is also the number of permanent intersections of the two curves \(f\) and \(\phi\). If \(f\) is of odd order and \(\phi\) of even order, we must, as the case may be, add one to or subtract one from the number of permanent intersections of the two curves to get the number defined analytically as the interlacement of \(f\) by \(\phi\), as I shall explain more fully in what follows.

To make the construction just described more precise, we can suppose that along the whole length of the \(x\)-axis the two parts of the \(xy\)-plane are separated by a slit (henceforth called the \(X\)-slit), that the flexible threads or ribbons representing the curves \(f\) and \(\phi\) are made to pass through this slit whenever they cross the \(x\)-axis, and that the thread or ribbon \(\phi\) is glued to the two faces of the \(xy\)-plane. It follows that \(f\) lies above \(\phi\) for positive \(y\) and below \(\phi\) for negative \(y\), as we assumed before.

In the case where the function \(f\) is of odd order and the function \(\phi\) of even order, I have already stated that the number of permanent intersections differs from the interlacement of \(f\) by \(\phi\) by a positive or negative unit. To settle this ambiguity, first change the signs of the functions \(f\) and \(\phi\) if necessary, as we are free to do in this inquiry, so that after the change of sign the highest power of \(x\) in each of the two functions has a positive coefficient. Follow the two curves \(f\) and \(\phi\) from the positive side of the \(x\)-axis toward the negative side, and give the name nœud (knot in English) to the permanent intersections of the two curves, bearing in mind that the total number of all their intersections is even. Now if the first knot comes before the first passage of the two curves through the \(X\)-slit, or, what amounts to the same thing, if the last knot comes after the last passage, the number of knots \emph{diminished} by one is equal to the interlacement of \(f\) by \(\phi\); otherwise the number of knots \emph{increased} by one is equal to the interlacement of \(f\) by \(\phi\). There is a (physical) criterion by which we can distinguish the two cases in question. Imagine joining the positive end of \(f\) (the free ribbon) to the same end of \(\phi\) (the ribbon glued to the plane). This will form a region (loop) enclosed between the extreme positive parts of the two curves. In the first case discussed above this loop is transient and can be removed by a suitable deformation of \(f\). Otherwise it is impossible to remove the loop without breaking the joined ribbons. This being so, the analytical interlacement of \(f\) by \(\phi\) is equal to the number of knots in the two joined ribbons, if we agree not to count the loop at all when it is transient, but to count it as equivalent to two knots when it is permanent.

\UnitStart{50}{PAPER 50}{50. Instantaneous Proof by Fourier's Method That the Roots of the Secular Equation Are Real}
\NFolio{S3}{451}\PaperTitle{Instantaneous Proof by Fourier's Method That the Roots of the Secular Equation Are Real}
\SourceLine{\emph{Crelle's Journal für die reine und angewandte Mathematik}, \textsc{lxxxviii}. (1880), pp. 4, 5.}
Let \(M\) be a square array of terms whose determinant is \(\Delta\), and \(m\) any minor square of \(M\) made up of the elements
\[\begin{matrix} \lambda, & \lambda_{1,2} & \ldots & \lambda_{1,\epsilon}, \\ \mu_{2,1}, & \mu & \ldots & \mu_{2,\epsilon}, \\ \hdotsfor{4} \\ \rho_{\epsilon,1} & \rho_{\epsilon,2} & \ldots & \rho, \end{matrix}\]
and consider the differential coefficients of \(\Delta\) with respect to each of the \(\epsilon^2\) elements in the square just written. By a well-known theorem, the determinant of order \(\epsilon\) formed from all these differential coefficients is equal to
\[\Delta^{\epsilon-1} \frac{d^{\epsilon}\Delta}{d\lambda d\mu \ldots d\rho}.\]

Let \(\lambda\), \(\mu\), \(\ldots\) \(\rho\) be elements on the diagonal of \(M\), and suppose that \(M\) is symmetrical about this diagonal. If we also set \(\epsilon = 2\), the theorem just stated becomes the elementary formula
\[\Delta \frac{d^2\Delta}{d\lambda d\mu} = \frac{d\Delta}{d\lambda} \frac{d\Delta}{d\mu} - \left(\frac{d\Delta}{d\lambda_{1,2}}\right)^2,\]
where the square that forms the last term on the right-hand side of the equation is written in place of the product of the two expressions \(\frac{d\Delta}{d\lambda_{1,2}}\), \(\frac{d\Delta}{d\mu_{2,1}}\), which are equal by virtue of the symmetry of the elements of \(M\).

We draw two conclusions from this equation:

(\(\theta\)) When \(\Delta = 0\), \(\frac{d\Delta}{d\lambda}\) and \(\frac{d\Delta}{d\mu}\) have the same sign.

(\(\phi\)) When \(\frac{d\Delta}{d\lambda} = 0\), \(\Delta\) and \(\frac{d^2\Delta}{d\lambda d\mu}\) have opposite signs.

Now suppose that \(\alpha\), \(\beta\), \(\ldots\) \(\rho\) are all the elements on the diagonal of \(M\), that \(\alpha\), \(\beta\), \(\ldots\) \(\rho\) are replaced by \(\alpha + x\), \(\beta + x\), \(\ldots\) \(\rho + x\), \NFolio{S3}{452}and that \(D\) is the corresponding value of the determinant \(\Delta\). Then if \(r\) is a value of \(x\) for which \(D = 0\), all the expressions \(\frac{dD}{d\alpha}\), \(\frac{dD}{d\beta}\), \(\ldots\) \(\frac{dD}{d\rho}\), and consequently \(\frac{dD}{dx} = \frac{dD}{d\alpha} + \frac{dD}{d\beta} + \ldots + \frac{dD}{d\rho}\), will have the same sign by (\(\theta\)).

Let \(h\) also be an infinitesimal positive quantity. The value of \(D\) for \(x = r + h\) will have the same sign as \(\frac{dD}{d\alpha}\), and the value of \(D\) for \(x = r - h\) will have the opposite sign. Form the sequence
\[D, \quad \frac{dD}{d\alpha}, \quad \frac{d^2D}{d\beta d\alpha}, \quad \ldots \quad \frac{d^nD}{d\rho \ldots d\beta d\alpha},\]
where \(n\) denotes the order of the determinant \(D\), and let the variable \(x\) increase from any inferior limit, passing through all successive values up to any superior limit. Each time \(x\) passes through the value of a root \(r\) of \(D = 0\), there will be one more permanence of sign in the sequence written above after the passage than before. If, on the contrary, \(x\) passes through a value for which \(D\) does not vanish, the number of permanences before and after the passage will be the same. Indeed, take any three consecutive terms in the sequence in question, for example
\[\frac{d^2D}{d\beta d\alpha}, \quad \frac{d^3D}{d\gamma d\beta d\alpha}, \quad \frac{d^4D}{d\delta d\gamma d\beta d\alpha},\]
and let
\[D' = \frac{d^2D}{d\beta d\alpha}.\]
By (\(\phi\)), the two expressions \(D'\) and \(\frac{d^2D'}{d\delta d\gamma}\) will have opposite signs when \(\frac{\partial D'}{\partial\gamma}\) vanishes. But the first two terms, as we saw above, show a variation of sign before the passage through a root of the equation \(D = 0\) and a permanence after that passage. Consequently, from the inferior limit to the superior limit, the series in question will gain as many permanences of sign as there are roots of the equation \(D = 0\) between those limits.

Let \(-\infty\) be the inferior limit and \(+\infty\) the superior limit of the variable \(x\); \(n\) will be the number of permanences the series in question has gained, so the roots of the equation \(D = 0\) are all real, as was to be proved.

\emph{Postscript.} I must point out that the proof given by Mr. Salmon (\emph{Lessons on Higher Algebra}, 3rd edition, p. 43), which had previously escaped my notice, is even simpler than the one given above, though it is just a little less direct: the only conclusion used in that other proof is (\(\phi\)).

\UnitStart{51}{PAPER 51}{51. On a Symmetrical Determinant That Includes the Left-Hand Side of the Secular Equation as a Special Case}
\NFolio{S3}{453}\PaperTitle{On a Symmetrical Determinant That Includes the Left-Hand Side of the Secular Equation as a Special Case}
\SourceLine{\emph{Crelle's Journal für die reine und angewandte Mathematik}, \textsc{lxxxviii}. (1880), pp. 6--9.}
The theory of the secular equation extends readily to a much more general symmetrical determinant. In Sturm's theorem, or in the fuller theorem on intercalations I gave in my memoir “Sur les rapports syzygétiques, etc.”, published in the \emph{Philosophical Transactions}, we consider a sequence of functions in which any three consecutive functions \(P\), \(Q\), \(R\) are connected by the equation
\[P = Q'Q - R.\]

Here I shall likewise consider a sequence of functions in which any three consecutive functions \(P\), \(Q\), \(R\) satisfy the equation
\[PR = Q'Q - Q''^2,\]
which has this in common with the first: when \(Q = 0\), the product \(PR\) is negative.

Let \(D\) be any symmetrical determinant whose elements are rational integral functions of \(\lambda\), and denote by \(a\), \(b\), \(c\), \(\ldots\) \(l\) the constant terms, that is, the terms independent of \(\lambda\), of the elements lying on the diagonal of symmetry, taken in any order. Form, as I did in the instantaneous proof, the sequence
\[D, \quad \delta_a D, \quad \delta_b \delta_a D, \quad \ldots \quad \delta_l \delta_k \ldots \delta_a D,\]
and let \(p\), \(q\), \(r\) be three consecutive quantities taken in the series \(a\), \(b\), \(\ldots\) \(k\), \(l\). We shall then have
\[(\delta_r \delta_q \delta_p \ldots \delta_a) D . (\delta_p \ldots \delta_a) D = (\delta_r \delta_p \ldots \delta_a) D . (\delta_q \delta_p \ldots \delta_a) D - M^2,\]
where \(M\) is an integral function of \(\lambda\). Thus there is no change in the rule that the two neighbors of a vanishing term in the sequence under consideration have opposite signs.

\NFolio{S3}{454}The method used in the instantaneous proof therefore leads to this result: the interlacement of \(D\) by \(\delta_a D\) between any limits \(p\) and \(q\) is equal to the absolute numerical value of the difference between the numbers of permanences of sign in the sequence under consideration for the two values \(\lambda = p\) and \(\lambda = q\).

I say further that the interlacement of \(D\) by \(\delta_a D\) is equal to the interlacement of \(D\) by \(\delta_b D\), where \(a\) and \(b\) are any two of the quantities \(a\), \(b\), \(\ldots\) \(l\).

Indeed, the first of these two numbers depends only on the relation between the signs of \(D\) and \(\delta_a D\) near the values of \(\lambda\) for which \(D\) vanishes, and for the second of the two numbers we need only substitute \(\delta_b D\) for \(\delta_a D\). But we know that the product \(\delta_a D . \delta_b D\) exceeds the product \(D . (\delta_a \delta_b) D\) by a positive square. The two quantities \(\delta_a D\) and \(\delta_b D\) therefore have the same sign near the values of \(\lambda\) for which \(D = 0\), which proves what we set out to show.

For simplicity, confining ourselves to absolute interlacements, that is, to the case in which \(-\infty\) and \(+\infty\) are the limits of \(\lambda\), we get the following theorem:

Let
\[\theta, \quad \theta_1, \quad \theta_2, \quad \ldots \quad \theta_n\]
be the degrees, and
\[\mu, \quad \mu_1, \quad \mu_2, \quad \ldots \quad \mu_n\]
the coefficients of the highest powers of \(\lambda\) in
\[D, \quad \delta_a D, \quad (\delta_b \delta_a) D, \quad \ldots \quad (\delta_l \ldots \delta_b \delta_a) D.\]
Then the interlacement of \(D\) by any one of the quantities \(\delta_a D\), \(\delta_b D\), \(\ldots\) \(\delta_l D\) is the numerical value of the difference between the numbers of permanences of sign in the two sequences
\[\begin{matrix} \mu, & \mu_1, & \mu_2, & \ldots & \mu_n \\ (-1)^{\theta} \mu, & (-1)^{\theta_1} \mu_1, & (-1)^{\theta_2} \mu_2, & \ldots & (-1)^{\theta_n} \mu_n. \end{matrix}\]

Consider the special case in which the elements of the determinant \(D\) are linear functions of \(\lambda\). Suppose further that all the coefficients \(\mu\), \(\mu_1\), \(\mu_2\), \(\ldots\) \(\mu_n\) are positive. In this case the interlacement of \(D\) by any of the derived determinants \(\delta_a D\), \(\delta_b D\), \(\ldots\) \(\delta_l D\) is equal to \(n\), and consequently all the roots of the equation \(D = 0\) are real, a result easily verified.

Indeed, let \(D_1\) be the determinant formed from the constant parts of the elements of \(D\), or, what amounts to the same thing, the value of \(D\) for \(\lambda = 0\). Let \(\Delta\) also be the determinant formed from the coefficients of \(\lambda\) in the elements of \(D\), or, what amounts to the same thing, the coefficient of \(\lambda^n\) in the expansion of \(D\). Now \(D\) may be regarded as the invariant of the quadratic form in \(n\) variables \(\Phi + \lambda\Omega\), where \(\Phi\) and \(\Omega\) are quadratic forms whose invariants are \(D_1\) and \(\Delta\). Represent the quadratic form \(\Omega\) symbolically by
\[(\alpha x + \beta y + \gamma z + \ldots + \lambda u)^2,\]
\NFolio{S3}{455}and let
\[\alpha, \beta, \gamma, \ldots \lambda \divideontimes p, q, r, \ldots t\]
represent the determinant
\[\begin{vmatrix} \alpha p, & \alpha q, & \alpha r, & \ldots & \alpha t \\ \beta p, & \beta q, & \beta r, & \ldots & \beta t \\ \gamma p, & \gamma q, & \gamma r, & \ldots & \gamma t \\ \vdots & \vdots & \vdots & & \vdots \\ \lambda p, & \lambda q, & \lambda r, & \ldots & \lambda t \end{vmatrix}.\]
Put also
\[\begin{array}{rrrrrrr} \xi = & \alpha \divideontimes ( & \alpha x + & \beta y + & \gamma z + & \ldots + & \lambda u) \\ \eta = & \alpha\beta \divideontimes ( & & \alpha\beta y + & \alpha\gamma z + & \ldots + & \alpha\lambda u) \\ \zeta = & \alpha\beta\gamma \divideontimes ( & & & \alpha\beta\gamma z + & \ldots + & \alpha\beta\lambda u) \\ \vdots & & & & & & \\ \upsilon = & \alpha\beta\gamma \ldots \lambda \divideontimes ( & & & & & \alpha\beta\gamma \ldots \lambda u) \end{array},\]
and finally
\[\frac{1}{A} = \alpha^2, \quad \frac{1}{B} = \alpha^2 (\alpha, \beta)^2,\]
\[\frac{1}{C} = (\alpha, \beta)^2 (\alpha, \beta, \gamma)^2, \ldots \frac{1}{L} = (\alpha, \beta, \ldots \kappa)^2 . (\alpha, \beta, \ldots \kappa, \lambda)^2,\]
where the notation \((\alpha, \beta, \ldots \lambda)^2\) denotes the determinant
\[\alpha, \beta, \ldots \lambda \divideontimes \alpha, \beta, \ldots \lambda.\]
We shall then have
\[\Omega = A\xi^2 + B\eta^2 + \ldots + L\upsilon^2.\]
Since the expressions denoted symbolically by
\[\alpha^2, \quad (\alpha, \beta)^2, \quad (\alpha, \beta, \gamma)^2, \quad \ldots \quad (\alpha, \beta, \gamma, \ldots \lambda)^2\]
are identical to the quantities previously denoted by
\[\mu_n, \quad \mu_{n-1}, \quad \mu_{n-2}, \quad \ldots \quad \mu,\]
it is easy to see that the invariant of \(\Phi + \lambda\Omega\) is, up to a numerical factor, equal to the invariant of \(\Phi_1 + \lambda\Omega_1\), where \(\Phi_1\) is a quadratic function of linear functions of \(x\), \(y\), \(z\), \(\ldots\) \(u\) with real coefficients, and \(\Omega_1\) is a sum of squares of those same linear functions.

Under the assumptions made above, then, we are back to the case of the secular equation.

In the preceding calculations I have used the notation \(\divideontimes\) to represent a symbolic multiplication between \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) \(\lambda\); \(\alpha'\), \(\beta'\), \(\gamma'\), \(\ldots\) \(\lambda'\), while I prefer to reserve the simple sign \(\times\) for the kind of disjunctive operation used in the ordinary theory of multiplication of determinants, which gives rise to the products
\[(\alpha\alpha', \beta\beta', \gamma\gamma', \ldots \lambda\lambda').\]

\UnitStart{52}{PAPER 52}{52. On Compound Determinants}
\NFolio{S3}{456}\PaperTitle{On Compound Determinants}
\SourceLine{\emph{Crelle's Journal für die reine und angewandte Mathematik}, \textsc{lxxxviii}. (1880), pp. 49--67.}
In the paper that follows I shall consider the theory of compound determinants from a very general point of view. As we know, compound determinants are determinants whose elements are themselves determinants taken from the same matrix or, what amounts to the same thing\Fn{Provided the matrix is square and not rectangular.}, subdeterminants or minor determinants of a single original determinant.

Let us first use the ordinary umbral notation to represent a simple determinant. In this notation a \emph{double line}, that is, a pair of lines of \(n\) umbrae,
\[\begin{matrix} a_1 a_2 \ldots a_n \\ \alpha_1 \alpha_2 \ldots \alpha_n \end{matrix},\]
will serve to represent a determinant of the \(n\)th order. We can also use the notation
\[a_1 a_2 \ldots a_n \Refmark \alpha_1 \alpha_2 \ldots \alpha_n\]
to advantage to represent the same thing.

Given a system of \(n\) quantities \(a\), we ordinarily use the notation
\[\Sigma a_1; \quad \Sigma a_1 a_2; \quad \ldots\]
to mean
\[a_1 + a_2 + \ldots + a_n; \quad a_1 a_2 + a_1 a_3 + \ldots + a_{n-1} a_n; \ldots.\]
With a slight change in this notation, the expressions
\[\Sigma a_1, \quad \Sigma a_1 a_2, \quad \ldots\]
will be used to represent the collection of terms
\[(a_1, a_2, \ldots a_n), \quad (a_1 a_2, a_1 a_3, \ldots a_{n-1} a_n), \ldots\]
instead of their sum.

\NFolio{S3}{457}A compound determinant that refers to a single double line
\[\begin{matrix} a_1 a_2 \ldots a_n \\ \alpha_1 \alpha_2 \ldots \alpha_n \end{matrix}\]
will be represented by the notation
\[\Sigma a_1 a_2 \ldots a_i, \Refmark \Sigma \alpha_1 \alpha_2 \ldots \alpha_i.\]
Let \(n = 4\), for example. The notation
\[\Sigma a_1 a_2 a_3, \Refmark \Sigma \alpha_1 \alpha_2 \alpha_3\]
will then mean the compound determinant
\[\begin{matrix} a_1 a_2 a_3 & a_1 a_2 a_4 & a_1 a_3 a_4 & a_2 a_3 a_4 \\ \alpha_1 \alpha_2 \alpha_3 & \alpha_1 \alpha_2 \alpha_3 & \alpha_1 \alpha_2 \alpha_3 & \alpha_1 \alpha_2 \alpha_3 \\ a_1 a_2 a_3 & a_1 a_2 a_4 & a_1 a_3 a_4 & a_2 a_3 a_4 \\ \alpha_1 \alpha_2 \alpha_4 & \alpha_1 \alpha_2 \alpha_4 & \alpha_1 \alpha_2 \alpha_4 & \alpha_1 \alpha_2 \alpha_4 \\ a_1 a_2 a_3 & a_1 a_2 a_4 & a_1 a_3 a_4 & a_2 a_3 a_4 \\ \alpha_1 \alpha_3 \alpha_4 & \alpha_1 \alpha_3 \alpha_4 & \alpha_1 \alpha_3 \alpha_4 & \alpha_1 \alpha_3 \alpha_4 \\ a_1 a_2 a_3 & a_1 a_2 a_4 & a_1 a_3 a_4 & a_2 a_3 a_4 \\ \alpha_2 \alpha_3 \alpha_4 & \alpha_2 \alpha_3 \alpha_4 & \alpha_2 \alpha_3 \alpha_4 & \alpha_2 \alpha_3 \alpha_4. \end{matrix}\]
This determinant is of the 4th order, counting the double lines that form its elements, which are themselves simple determinants of the 3rd order. The notation
\[\Sigma a_1 a_2, \Refmark \Sigma \alpha_1 \alpha_2\]
will similarly mean a determinant of the 6th order whose elements are simple determinants of the 2nd order. Finally, the notation
\[\Sigma a_1, \Refmark \Sigma \alpha_1\]
will mean the determinant
\[\begin{matrix} a_1 & a_2 & a_3 & a_4 \\ \alpha_1 & \alpha_1 & \alpha_1 & \alpha_1 \\ a_1 & a_2 & a_3 & a_4 \\ \alpha_2 & \alpha_2 & \alpha_2 & \alpha_2 \\ a_1 & a_2 & a_3 & a_4 \\ \alpha_3 & \alpha_3 & \alpha_3 & \alpha_3 \\ a_1 & a_2 & a_3 & a_4 \\ \alpha_4 & \alpha_4 & \alpha_4 & \alpha_4. \end{matrix}\]
This last notation, being equivalent to
\[a_1, a_2, a_3, a_4 \Refmark \alpha_1, \alpha_2, \alpha_3, \alpha_4,\]
represents the same determinant that we write more simply in the form
\[a_1 a_2 a_3 a_4 \Refmark \alpha_1 \alpha_2 \alpha_3 \alpha_4.\]

\NFolio{S3}{458}The equality of the values of
\[\Sigma a_1, \Refmark \Sigma\alpha_1, \text{ and of } a_1a_2 \ldots a_n \Refmark \alpha_1\alpha_2 \ldots \alpha_n\]
is a special case (the extreme case) of a general theorem about compound determinants with a single double line (which I shall call compound determinants with a single argument). For \(n\) umbrae \(a\) and as many umbrae \(\alpha\), the theorem for this class (the simplest class of compound determinants that can be formed) is stated as follows:
\[\Sigma a_1a_2 \ldots a_i, \Refmark \Sigma\alpha_1\alpha_2 \ldots \alpha_i, = \begin{pmatrix} a_1 & a_2 & \ldots & a_n \\ \alpha_1 & \alpha_2 & \ldots & \alpha_n \end{pmatrix}^{\frac{n-1.n-2 \ldots n-i+1}{1.2 \ldots i-1}}.\]
Thus if \(i+j=n+1\), we have
\[\Sigma a_1a_2 \ldots a_i, \Refmark \Sigma\alpha_1\alpha_2 \ldots \alpha_i, = \Sigma a_1a_2 \ldots a_j, \Refmark \Sigma\alpha_1\alpha_2 \ldots \alpha_j,\]
for the index of the power of
\[\begin{pmatrix} a_1 & a_2 & \ldots & a_n \\ \alpha_1 & \alpha_2 & \ldots & \alpha_n \end{pmatrix}\]
has the same value \(\frac{\Pi(n-1)}{\Pi(i-1)\Pi(j-1)}\) in both cases.

A familiar case of this theorem is the one where \(i=n-1\). In this case the index of the power of
\[\begin{pmatrix} a_1 & a_2 & \ldots & a_n \\ \alpha_1 & \alpha_2 & \ldots & \alpha_n \end{pmatrix}\]
becomes \(n-1\); this is the theorem that says that if \(D\) is a determinant of the \(n\)th order and \(\Delta\) the determinant whose elements are the derivatives of \(D\) with respect to its elements, then \(\Delta=D^{n-1}\)\Fn{The theorem for general values of \(i\) was recently rediscovered by a distinguished author and published in the \emph{Comptes Rendus de l'Académie des Sciences de Paris}; it has since been pointed out to him that I had already published the same theorem in the \emph{Philosophical Magazine} of 1851.}.

Before passing to the more general theorem about compound determinants with any number of double lines (or rather, let us say, with any number of arguments), consider first a special case of great interest for the applications it allows, namely the case in which we attach to each double line in the expansion of
\[\Sigma a_1a_2 \ldots a_i, \Refmark \Sigma\alpha_1\alpha_2 \ldots \alpha_i\]
a constant double line
\[\begin{gathered} b_1b_2 \ldots b_p \\ \beta_1\beta_2 \ldots \beta_p. \end{gathered}\]
The matrix thus modified can be denoted by
\[[b_1b_2 \ldots b_p\Sigma a_1a_2 \ldots a_i,] \Refmark [\beta_1\beta_2 \ldots \beta_p\Sigma\alpha_1\alpha_2 \ldots \alpha_i,].\]
\NFolio{S3}{459}For \(n = 2\) and \(p = 2\), for example, the notation
\[[b_1 b_2 \Sigma a_1,] \Refmark [\beta_1 \beta_2 \Sigma \alpha_1,]\]
will represent the determinant
\[\begin{matrix} b_1 b_2 a_1 & b_1 b_2 a_2 \\ \beta_1 \beta_2 \alpha_1 & \beta_1 \beta_2 \alpha_1 \\ b_1 b_2 a_1 & b_1 b_2 a_2 \\ \beta_1 \beta_2 \alpha_2 & \beta_1 \beta_2 \alpha_2. \end{matrix}\]
This class of compound determinants can be given the name of compound determinants \emph{with two arguments, one of which is undistributed.}

I shall call \(p\) and \(n\) the indices of extent of \(B\) and \(A\) respectively, and \(i\) the index of distribution of \(A\). I shall use the notation \(B_p . {}^iA_n\) for the determinant. Then I say that we have
\[B_p . {}^iA_n = B^{\sigma} (AB)^{\tau},\]
where
\[\sigma = \frac{(n-1)(n-2) \ldots (n-i)}{1.2 \ldots i}, \quad \tau = \frac{(n-1)(n-2) \ldots (n-i+1)}{1.2 \ldots (i-1)}.\]

There are two special cases of particular interest, those of \(i = n - 1\) and \(i = 1\).

In the first case we have \(\sigma = 1\), \(\tau = n - 1\), in the second \(\sigma = n - 1\), \(\tau = 1\). The first case, \(i = n - 1\), gives the theorem we reached earlier. The case \(i = 1\) gives an immediate proof of the familiar rule for finding the value of the determinant of the matrix that comes from multiplying two square or rectangular matrices, as is easy to see from the following diagram.

\FigLine{\Fig{S3_459}{}}
Imagine that \(AB\) is filled with \(n\) rows and \(n\) columns, \(DE\) with \(n\) rows and \(p\) columns, \(FG\) with \(n\) columns and \(p\) rows of arbitrary elements, and finally \(BC\) with \(p\) rows and \(p\) columns of zeros. Then, using \(AB\), \(AC\) to stand for the determinants of the elements in those squares, the product \((AB)^{p-1} AC\) is equal to the compound determinant each of whose elements is the determinant of the square \(AB\) bordered by one of the \(p\) columns of \(DE\) and one of the \(p\) rows of \(FG\).

Suppose that all the elements of \(AB\) vanish except the \(n\) elements on the diagonal \(AB\), and that these are equal to unity. In this case, if \(n\) is less than \(p\), the determinant \(AC\) \NFolio{S3}{460}will vanish. Moreover, the square \(AB\) bordered by the column \(c_1 c_2 \ldots c_n\) and the row \(l_1 l_2 \ldots l_n\) will give the determinant
\[(c_1, c_2, \ldots c_n)(l_1, l_2, \ldots l_n) \text{ c. à d. } c_1 l_1 + c_2 l_2 + \ldots + c_n l_n;\]
from this we conclude that if we multiply two rectangular matrices along their shorter axes, the resulting determinant is zero. In the opposite case, where \(n\) is equal to or greater than \(p\), \(AC\) becomes the sum of the products of each determinant of order \(p\) taken from \(DE\) by the corresponding determinant taken from \(FG\); and in the special case \(n = p\), that is, when the matrices \(DE\), \(FG\) become squares, this sum of products reduces to the product of the determinants \(DE\), \(FG\): which is the elementary rule for multiplying determinants.

That is as far as I had previously carried the theory of compound determinants---that is, to the case where an undistributed double line is attached, like a kind of caput-mortuum, to the double lines drawn from combinations of the upper with the lower umbrae of a single double line. But on reflection I felt morally bound to extend the theory, first to the case in which both double lines are distributed, and then to the most general case, in which the combinations of upper and lower umbrae (each combination of a given order) are taken from any number of double lines. I shall give the general expression for determinants composed in this way in terms of the simple determinants corresponding to the double lines taken separately or combined with one another in any way. Let \(A\), \(B\), \(C\), \(\ldots\) \(L\), \(M\), \(\ldots\) \(Z\) be any number \(i\) of double lines, and let \(a\), \(b\), \(c\), \(\ldots\) \(l\), \(m\), \(\ldots\) \(z\) be their indices of extent. Thus, for example, \(A\) will stand for a double line of the form
\[\begin{matrix} \theta_1 \theta_2 \ldots \theta_a \\ \phi_1 \phi_2 \ldots \phi_a. \end{matrix}\]
Let us construct the compound determinant
\[{}^{\alpha}A {}^{\beta}B {}^{\gamma}C \ldots {}^{\zeta}Z,\]
where \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) \(\zeta\) are the indices of \emph{distribution} of \(A\), \(B\), \(C\), \(\ldots\) \(Z\). That is, we have a determinant whose elements are determinants represented by double lines, in each of which the upper line is formed by juxtaposing \(\alpha\) of the upper umbrae of \(A\), \(\beta\) of the upper umbrae of \(B\), \(\ldots\) \(\zeta\) of the upper umbrae of \(Z\), and likewise the lower line by juxtaposing the corresponding lower lines. For example, \({}^{\alpha}A {}^{\beta}B {}^{\gamma}C\) will mean a compound determinant of the form
\[\begin{aligned} & \Sigma p_1 p_2 \ldots p_{\alpha}, \times \Sigma q_1 q_2 \ldots q_{\beta}, \times \Sigma r_1 r_2 \ldots r_{\gamma} \\ & \quad \Refmark \Sigma p_1' p_2' \ldots p_{\alpha}', \times \Sigma q_1' q_2' \ldots q_{\beta}', \times \Sigma r_1' r_2' \ldots r_{\gamma}'. \end{aligned}\]
Now I say that the determinant \({}^{\alpha}A {}^{\beta}B {}^{\gamma}C \ldots {}^{\zeta}Z\) will be a product of powers of \NFolio{S3}{461}\(A\), of \(B\), \(\ldots\) of \(Z\), of \(AB\), \(AC\), \(BC\), \(\ldots\) \(AZ\), \(BZ\), \(CZ\) and, in general, of the \(2^i - 1\) double lines that can be formed by juxtaposing in all possible ways any number of the \(A\), \(B\), \(\ldots\) \(Z\).

Here is the rule for finding the exponents of these powers. Let us use the notation \((l, \lambda)\) in general to represent the binomial number
\[\frac{l(l-1) \ldots (l-\lambda+1)}{1.2 \ldots \lambda},\]
and put
\[(a-1, \alpha)(b-1, \beta) \ldots (z-1, \zeta) = \varpi.\]
Then the exponent of the power of \(AB \ldots L\) will be
\[\frac{(a-1, \alpha-1)(b-1, \beta-1) \ldots (l-1, \lambda-1)}{(a-1, \alpha)(b-1, \beta) \ldots (l-1, \lambda)} \varpi.\]
As a numerical check, I will point out that
\[\frac{(a-1, \alpha)}{(a-1, \alpha-1)} = \frac{a-\alpha}{\alpha}.\]
Now if we regard a power \(P^n\) as \(n\) repetitions of \(P\), we can easily see that in the product of powers given above the number of times the combinations of order \(\alpha\) of the umbrae of \(A\), those of order \(\beta\) of the umbrae of \(B\), and so on, are repeated will be the product of all the quantities of the form
\[(a-1, \alpha-1)\left(1 + \frac{(a-1, \alpha)}{(a-1, \alpha-1)}\right) = \frac{a}{\alpha}(a-1, \alpha-1) = (a, \alpha).\]
This agrees with the observation that the order of the compound determinant in question is obviously equal to the product \((a,\penalty300  \alpha)(b,\penalty300  \beta) \ldots (z,\penalty300  \zeta)\).

I shall conclude by applying the theorem just stated to an example. Consider the compound determinant \({}^mA_m {}^2B_3 {}^1C_3\), where \(m\), 2, 1 are the indices of distribution and \(m\), 3, 3 are the indices of extent of \(A\), \(B\), \(C\). We form the three pairs of consecutive binomial numbers\Fn{Notice that 1, 2 are the coefficients of \(t^0\), \(t^1\) in \((1+t)^{3-1}\), 2, 1 of \(t^1\), \(t^2\) in \((1+t)^{3-1}\), and 1, 0 of \(t^{m-1}\), \(t^m\) in \((1+t)^{m-1}\).}
\[
\]
Then, on noting that
\[%
,\]
we conclude that
\[{}^mA_m {}^2B_3 {}^1C_3 = A^2 (AB)^4 (AC) (ABC)^2.\]
Let
\[A = %
.\]
\NFolio{S3}{462}We shall have the compound determinant of the 9th order whose first row is
\[%
\]
and whose other rows are formed by replacing \(\alpha_1 \ldots \alpha_m \beta_1 \beta_2 \gamma_1\) successively by
\[%
\]
The value of this determinant is given by the product
\[%
^2.\]
The general theorem stated above contains the most general result for evaluating compound determinants of the second rank, that is, determinants whose elements are simple determinants. One could extend these investigations to determinants of the 3rd rank, that is, those whose elements are determinants of the 2nd rank, and even to compound determinants of any rank.

I shall make a slight change in the statement of the general theorem. We can always suppose that the \(i\) distributed arguments denoted by \(A\), \(B\), \(\ldots\) \(Z\) are joined by an \(i + 1\)st undistributed argument \(\Omega\), with the understanding that in a given case this last argument may disappear. There is no need to suppose that more than one undistributed argument exists, because if there were several we could always combine them into one.

Let \(a\), \(b\), \(\ldots\) \(z\) be the indices of extent and \(\alpha\), \(\beta\), \(\ldots\) \(\zeta\) the indices of distribution of the arguments \(A\), \(B\), \(\ldots\) \(Z\), and denote by \((a, \alpha)\), as above, the binomial number
\[(a, \alpha) = \frac{a.a-1 \ldots a-\alpha+1}{1.2 \ldots \alpha},\]
by \(\varpi\) the product
\[\varpi = (a-1, \alpha)(b-1, \beta) \ldots (z-1, \zeta),\]
and by \(a'\), \(b'\), \(\ldots\) \(z'\) the quotients
\[a' = \frac{\alpha}{a-\alpha}, \quad b' = \frac{\beta}{b-\beta}, \quad \ldots \quad z' = \frac{\zeta}{z-\zeta}.\]

The general theorem for evaluating compound determinants will then take the form
\[(\Omega {}^{\alpha}A_a {}^{\beta}B_b \ldots {}^{\zeta}Z_z) = P^{\varpi},\]
\NFolio{S3}{463}where \(P\) denotes the product of the \(2^i\) factors
\[\begin{aligned} & (\Omega) \\ & (\Omega A)^{a'} (\Omega B)^{b'} \ldots (\Omega Z)^{z'} \\ & (\Omega AB)^{a'b'} (\Omega AC)^{a'c'} \ldots (\Omega BC)^{b'c'} \ldots \\ & \hdotsfor{1} \\ & \hdotsfor{1} \\ & (\Omega AB \ldots Z)^{a'b' \ldots z'}. \end{aligned}\]
When \(\Omega\) disappears, we must replace (\(\Omega\)) by unity.

This formula is more easily written in the following logarithmic form:
\[\begin{aligned} & \frac{1}{\varpi} . \log(\Omega {}^{\alpha}A_a {}^{\beta}B_b \ldots {}^{\zeta}Z_z) = \log(\Omega) + \Sigma \frac{\alpha}{a-\alpha} \log(\Omega A) \\ & \quad + \Sigma \frac{\alpha}{a-\alpha} . \frac{\beta}{b-\beta} \log(\Omega AB) + \ldots + \frac{\alpha}{a-\alpha} . \frac{\beta}{b-\beta} \ldots \frac{\zeta}{z-\zeta} \log(\Omega AB \ldots Z), \end{aligned}\]
the summations extending over all like expressions.

Notice that neither the value nor the algebraic sign of the simple determinant represented by the juxtaposition of any number of arguments \(A\), \(B\), \(\ldots\) depends on the order of juxtaposition, for we have \((AB) = (BA)\), and likewise for any number of arguments.

\FigLine{\Fig{S3_463}{}}
To give a clear idea of the general theorem, let us drop \(\Omega\) and consider the case of three arguments \(A\), \(B\), \(C\) with indices of extent \(a\), \(b\), \(c\) and indices of distribution \(\alpha\), \(\beta\), \(\gamma\). In the figure the squares \(A\), \(B\), \(C\) correspond to the determinants \((A)\), \((B)\), \((C)\); \(AMBM'\), \(AN'CN\), \(BPCP'\) to the determinants \((AB)\), \((AC)\), \((BC)\); and finally the whole square to the determinant \((ABC)\).

The elements of the compound determinant \({}^{\alpha}A_a {}^{\beta}B_b {}^{\gamma}C_c\) are simple determinants of order \(\alpha + \beta + \gamma\), formed from
\[\alpha^2, \quad \alpha\beta, \quad \alpha\gamma, \quad \beta\alpha, \quad \beta^2, \quad \beta\gamma, \quad \gamma\alpha, \quad \gamma\beta, \quad \gamma^2\]
elements taken respectively from
\[A, \quad M, \quad N', \quad M', \quad B, \quad P, \quad N, \quad P', \quad C.\]
The elements of the simple determinants lie at the intersections of
\[\begin{array}{cccccl} \alpha & \text{rows} & \text{that} & \text{pass} & \text{through} & A, M, N', \\ \beta & \text{„} & \text{„} & \text{„} & \text{„} & M', B, P, \\ \gamma & \text{„} & \text{„} & \text{„} & \text{„} & N, P', C, \end{array}\]
\NFolio{S3}{464}with
\[\begin{array}{cccccl} \alpha & \text{columns} & \text{that} & \text{pass} & \text{through} & A, M', N, \\ \beta & \text{„} & \text{„} & \text{„} & \text{„} & M, B, P', \\ \gamma & \text{„} & \text{„} & \text{„} & \text{„} & N', P, C. \end{array}\]
Put
\[\alpha' = a - \alpha, \quad \beta' = b - \beta, \quad \ldots \quad \zeta' = z - \zeta,\]
and call complementary determinants of the determinant \((\Omega {}^{\alpha}A_a {}^{\beta}B_b \ldots {}^{\zeta}Z_z)\) all those in which any number of the indices of distribution \(\alpha\), \(\beta\), \(\ldots\) \(\zeta\) are replaced by their complementary indices \(\alpha'\), \(\beta'\), \(\ldots\) \(\zeta'\). There is then a very simple relation connecting the \(2^i\) complementary determinants. Indeed, if we add the expressions given by the general theorem for the logarithm of each of these \(2^i\) compound determinants, a simple calculation shows that the sum of these logarithms is equal to
\[\begin{aligned} & \frac{\Pi a . \Pi b \ldots \Pi z}{\Pi\alpha . \Pi\alpha' . \Pi\beta . \Pi\beta' \ldots \Pi\zeta . \Pi\zeta'} \{\log(\Omega) + \Sigma \log(\Omega A) + \Sigma \log(\Omega AB) + \ldots \\ & \quad + \log(\Omega AB \ldots Z)\}. \end{aligned}\]

Since the quantity in parentheses is independent of \(\alpha\), \(\beta\), \(\ldots\) \(\zeta\), we have reached this remarkable result: however we partition the given numbers \(a\), \(b\), \(\ldots\) \(z\) into pairs of numbers
\[\alpha, \alpha', \quad \beta, \beta', \quad \ldots \quad \zeta, \zeta',\]
the sum of the logarithms of the \(2^i\) mutually complementary determinants will always be the same up to a numerical factor.

On dropping the undistributed argument \(\Omega\) from the general theorem, we return to the first form in which the result was stated, that is, to the equation
\[\begin{aligned} & \frac{\log({}^{\alpha}A_a {}^{\beta}B_b \ldots {}^{\zeta}Z_z)}{(a-1, \alpha)(b-1, \beta) \ldots (z-1, \zeta)} = \Sigma \frac{\alpha}{a-\alpha} \log(A) + \Sigma \frac{\alpha}{a-\alpha} \frac{\beta}{b-\beta} \log(AB) + \ldots \\ & \quad + \Sigma \frac{\alpha}{a-\alpha} \frac{\beta}{b-\beta} \ldots \frac{\zeta}{z-\zeta} \log(AB \ldots Z). \end{aligned}\]
Since the index of distribution \(\alpha\) can take every value from 0 to \(a\), consider the special case \(\alpha = a\). Multiply by \((a-1, \alpha)\), a number that vanishes for \(\alpha = a\), and put \(\alpha = a\). Of the terms on the right-hand side of the equation, all those that do not contain the letter \(A\) vanish, and we get
\[\begin{aligned} & \frac{\log({}^aA_a {}^{\beta}B_b \ldots {}^{\zeta}Z_z)}{(b-1, \beta) \ldots (z-1, \zeta)} = \log(A) + \Sigma' \frac{\beta}{b-\beta} \log(AB) + \ldots \\ & \quad + \Sigma' \frac{\beta}{b-\beta} \ldots \frac{\zeta}{z-\zeta} \log(AB \ldots Z) \end{aligned},\]
where the summations \(\Sigma'\) refer only to the arguments \(B \ldots Z\), excluding \(A\).

\NFolio{S3}{465}But in the general case where \(\alpha\) has any value, the right-hand side of the equation giving the value of \(\log({}^{\alpha}A_a {}^{\beta}B_b \ldots {}^{\zeta}Z_z)\) can be written in the form
\[\begin{aligned} & \frac{\alpha}{a-\alpha} \left\{\log(A) + \Sigma' \frac{\beta}{b-\beta} \log(AB) + \ldots + \Sigma' \frac{\beta}{b-\beta} \ldots \frac{\zeta}{z-\zeta} \log(AB \ldots Z)\right\} \\ & \quad + \Sigma' \frac{\beta}{b-\beta} \log(B) + \Sigma' \frac{\beta}{b-\beta} \frac{\gamma}{c-\gamma} \log(BC) + \ldots \\ & \quad + \Sigma' \frac{\beta}{b-\beta} \frac{\gamma}{c-\gamma} \ldots \frac{\zeta}{z-\zeta} \log(BC \ldots Z) \end{aligned},\]
equivalent to
\[\frac{\alpha}{a-\alpha} . \frac{\log({}^aA_a {}^{\beta}B_b \ldots {}^{\zeta}Z_z)}{(b-1, \beta) \ldots (z-1, \zeta)} + \frac{\log({}^{\beta}B_b {}^{\gamma}C_c \ldots {}^{\zeta}Z_z)}{(b-1, \beta) \ldots (z-1, \zeta)}.\]
Thus, since \(\frac{\alpha}{a-\alpha}(a-1, \alpha) = (a-1, \alpha-1)\), we are led to the relation
\[\begin{aligned} & \log({}^{\alpha}A_a {}^{\beta}B_b \ldots {}^{\zeta}Z_z) = (a-1, \alpha) \log({}^{\beta}B_b \ldots {}^{\zeta}Z_z) \\ & \quad + (a-1, \alpha-1) \log({}^aA_a {}^{\beta}B_b \ldots {}^{\zeta}Z_z). \end{aligned} \tag{\(\vartheta\).}\]
I shall confine myself to the special case of this formula in which there are only two arguments, and pass to a more general formula extending equation (\(\vartheta\).) for the case of two arguments. Imagine a compound square containing \(b^2\) simple squares of \(\kappa^2\) elements each. By arranging these \(b^2\) simple squares in \(b\) rows and \(b\) columns and choosing \(\beta\) of these \(b\) rows and \(\beta\) of these \(b\) columns, we arrive at a compound determinant of order \((b, \beta)\), which I shall denote by \({}^{\kappa^2 \cdot \beta}B_{\kappa^2.b}\). The elements of this determinant are themselves compound determinants of order \(\beta\), each element of which is a simple determinant containing \(\kappa^2\) elements.

Having defined the meaning of \({}^{\kappa^2 \cdot \beta}B_{\kappa^2.b}\), let us turn to the interpretation of the notation \({}^{\alpha}A_a {}^{\kappa^2 \cdot \beta}B_{\kappa^2.b}\). Imagine a square array of \(a + \kappa b\) rows and as many columns, divided into two squares \(A\) and \(B_{\kappa}\), of \(a^2\) and \(\kappa^2 b^2\) terms respectively, and two rectangles of \(a.\kappa b\) terms. Choose \(\alpha\) rows and as many columns that pass through \(A\); choose \(\beta\) groups of \(\kappa\) rows and as many groups of \(\kappa\) columns that pass through \(B_{\kappa}\). The determinants formed from the \((\alpha + \kappa \beta)^2\) chosen terms will be the elements of a compound determinant of order \((a, \alpha)(b, \beta)\), counting its compound elements, which I shall denote by \({}^{\alpha}A_a {}^{\kappa^2 \cdot \beta}B_{\kappa^2.b}\). For determinants defined in this way we can state the following theorem:
\[\log({}^{\alpha}A_a {}^{\kappa^2 \cdot \beta}B_{\kappa^2.b}) = (a-1, \alpha) \log({}^{\kappa^2 \cdot \beta}B_{\kappa^2.b}) + (a-1, \alpha-1) \log({}^aA_a {}^{\kappa^2 \cdot \beta}B_{\kappa^2.b}). \tag{\(\eta\).}\]
\NFolio{S3}{466}Consider the example of
\[a = 2, \quad b = 2, \quad \kappa = 2, \quad \alpha = 1, \quad \beta = 1,\]
which concerns the minor determinants of the matrix
\[
.\]
In this case the determinants
\[d = ({}^{\kappa^2 \cdot \beta}B_{\kappa^2.b}), \quad D = ({}^aA_a {}^{\kappa^2 \cdot \beta}B_{\kappa^2.b}), \quad \Delta = ({}^{\alpha}A_a {}^{\kappa^2 \cdot \beta}B_{\kappa^2.b})\]
have the values
\[d = \begin{array}{|cc|cc|} \hline l & l' & m & m' \\ l'' & l''' & m'' & m''' \\ \hline \lambda & \lambda' & \mu & \mu' \\ \lambda'' & \lambda''' & \mu'' & \mu''' \\ \hline \end{array}%
,\]
and the relation between them reduces to
\[\Delta = d.D.\]
The theorem (\(\eta\).) for two arguments, one of them complex\Fn{I use the word complex here in a different sense from its usual one in analysis.}, could be extended to any number of complex arguments, but instead of stopping over that I shall pass on to a special case of the theorem (\(\eta\).) that I shall call the gnomon theorem\Fn{γνώμων (carpenter's square), see the first book of Euclid's Elements.}. In the example above, let the eight quantities
\[r, \quad s, \quad r', \quad s', \quad p'', \quad q'', \quad p''', \quad q'''\]
coincide respectively with
\[t, \quad u, \quad t', \quad u', \quad p^{\text{IV}}, \quad q^{\text{IV}}, \quad p^{\text{V}}, \quad q^{\text{V}}.\]
In this case each square whose determinant forms an element of \(d\) must be enveloped by the undistributed gnomon
\[\left\{\begin{matrix} p & q & r & s \\ p' & q' & r' & s' \\ p'' & q'' & & \\ p''' & q''' & & \end{matrix}\right. \tag{\(G\).}\]
to pass from the elements of \(d\) to the elements of \(D\).

\NFolio{S3}{468}Similarly, to get the elements of \(\Delta\), let us derive from the gnomon (\(G\).) the partial gnomons
\[\begin{matrix} p & r & s & \quad & q & r & s \\ p'' & & & & q'' & & \\ p''' & & & & q''' & & \\ p' & r' & s' & & q' & r' & s' \\ p'' & & & & q'' & & \\ p''' & & & & q''' & & \end{matrix}\]
and envelop each element of \(d\) in turn with these four partial gnomons. This procedure, which we may call distributive envelopment, gives us the elements of \(\Delta\).

The same rules of formation hold for a gnomon of any order, which I shall denote by \({}^{a,\kappa}G_{a,\kappa}\) and combine with a square of order \(b\) made up of squares of order \(\kappa\).

For brevity, then, denoting by \(B_{\kappa}\) the square of \(b^2\) squares of \(\kappa^2\) elements, we have the equation
\[\log({}^{\alpha,\kappa}G_{a,\kappa} B_{\kappa}) = (a-1, \alpha) \log(B_{\kappa}) + (a-1, \alpha-1) \log({}^{a,\kappa}G_{a,\kappa} B_{\kappa}),\]
a result we can state as follows. Given a square of simple squares and a gnomon whose two rectangular arms are as long as a side of the simple squares, the compound determinant of the second rank whose elements are the determinants of the given simple squares enveloped by a square of partial gnomons derived from the given gnomon will be equal to the product of integral powers of two compound determinants. The elements of these determinants are the determinants of the given simple squares and the determinants of those simple squares enveloped by the given gnomon.

The exponents of the powers in this formula depend only on the index of extent \(a\) and the index of distribution \(\alpha\) of the square part of the gnomon.

The gnomon theorem includes equation (\(\vartheta\).) as a special case. To see this, we need only form the compound square corresponding to \({}^{\beta}B_b \ldots {}^{\zeta}Z_z\), a square denoted by \((b,\penalty300  \beta)(c,\penalty300  \gamma) \ldots (z,\penalty300  \zeta)\) that contains simple squares of order \(\beta + \gamma + \ldots + \zeta\). These two numbers must replace the numbers \(b\) and \(\kappa\) we considered in studying the gnomon. Applying to this compound square a gnomon whose arms have extent \(\beta + \gamma + \ldots + \zeta\) and whose square part has extent \((b,\penalty300  \beta)(c,\penalty300  \gamma) \ldots (z,\penalty300  \zeta)\), we recover equation (\(\vartheta\).).

If \(\Phi\) denotes the symbol
\[{}^{\beta}B_b {}^{\gamma}C_c \ldots {}^{\zeta}Z_z,\]
\NFolio{S3}{469}equation (\(\vartheta\).) takes the form
\[\log({}^{\alpha}A_a \Phi) = (a-1, \alpha) \log(\Phi) + (a-1, \alpha-1) \log({}^aA_a \Phi).\]
We can state the more general result that among the three expressions
\[\log {}^{\alpha_1}A_a \Phi, \quad \log {}^{\alpha_2}A_a \Phi, \quad \log {}^{\alpha_3}A_a \Phi\]
there is always a linear relation whose coefficients are independent of \(b\), \(\beta\), \(c\), \(\gamma\), \(\ldots\) \(z\), \(\zeta\). Indeed, let
\[\alpha_1' = a - \alpha_1, \quad \alpha_2' = a - \alpha_2, \quad \alpha_3' = a - \alpha_3.\]
The relation in question is expressed by the equation
\[\sum_1^3 \Pi\alpha_3 . \Pi\alpha_3' (\alpha_1 \alpha_2' - \alpha_2 \alpha_1') \log {}^{\alpha_3}A_a \Phi = 0,\]
where the sign \(\sum\limits_1^3\) denotes the sum we get by adding to the term written the two others derived from it by a cyclic permutation of the three indices 1, 2, 3. The equation does not change when we exchange \(\alpha_1\), \(\alpha_2\), \(\alpha_3\) with \(\alpha_1'\), \(\alpha_2'\), \(\alpha_3'\); moreover, it can be given in the simpler form
\[\Sigma \Pi\alpha_3 \Pi\alpha_3' (\alpha_1 - \alpha_2) \log {}^{\alpha_3}A_a \Phi = 0.\]
If \(\Psi\) denotes the symbol
\[{}^{\gamma}C_c \ldots {}^{\zeta}Z_z,\]
we readily find the relation
\[\begin{aligned} & \log {}^{\alpha}A_a {}^{\beta}B_b \Psi = (a-1, \alpha)(b-1, \beta) \log \Psi + (a-1, \alpha-1)(b-1, \beta) \log A\Psi \\ & \quad + (a-1, \alpha)(b-1, \beta-1) \log B\Psi + (a-1, \alpha-1)(b-1, \beta-1) \log AB\Psi \end{aligned},\]
in which \(A\), \(B\) are written in place of \({}^aA_a {}^bB_b\). We can state the more general result that there is a linear relation among five expressions of the form
\[\log {}^{\alpha_r}A_a {}^{\beta_r}B_b \Psi \quad (r = 1, 2, 3, 4, 5).\]
Indeed, let
\[\alpha_r + \alpha_r' = a, \quad \beta_r + \beta_r' = b.\]
The relation in question takes the form
\[\Sigma \Pi\alpha_5 \Pi\alpha_5' \Pi\beta_5 \Pi\beta_5' D_{1,2,3,4} \log {}^{\alpha_5}A_a {}^{\beta_5}B_b \Psi = 0.\]
In this equation \(D_{1,2,3,4}\) denotes the determinant
\[\begin{matrix} \alpha_1 \beta_1 & \alpha_1 \beta_1' & \alpha_1' \beta_1 & \alpha_1' \beta_1' \\ \alpha_2 \beta_2 & \alpha_2 \beta_2' & \alpha_2' \beta_2 & \alpha_2' \beta_2' \\ \alpha_3 \beta_3 & \alpha_3 \beta_3' & \alpha_3' \beta_3 & \alpha_3' \beta_3' \\ \alpha_4 \beta_4 & \alpha_4 \beta_4' & \alpha_4' \beta_4 & \alpha_4' \beta_4'. \end{matrix}\]
\NFolio{S3}{470}Dividing by \(a^2 b^2\) gives it the simpler form
\[\begin{matrix} 1 & \alpha_1 & \beta_1 & \alpha_1 \beta_1 \\ 1 & \alpha_2 & \beta_2 & \alpha_2 \beta_2 \\ 1 & \alpha_3 & \beta_3 & \alpha_3 \beta_3 \\ 1 & \alpha_4 & \beta_4 & \alpha_4 \beta_4. \end{matrix}\]
This result is readily extended to any number of arguments. Indeed, let \(\Theta\) denote the symbol
\[{}^{\alpha_{i+1}}A_{a_{i+1}}^{(i+1)} {}^{\alpha_{i+2}}A_{a_{i+2}}^{(i+2)} \ldots {}^{\alpha_m}A_{a_m}^{(m)}\]
and let
\[j = 2^i.\]
Then there will always be a linear relation among the \(j + 1\) expressions
\[\log {}^{\alpha_{1,q}}A_{a_1}^{(1)} {}^{\alpha_{2,q}}A_{a_2}^{(2)} \ldots {}^{\alpha_{i,q}}A_{a_i}^{(i)} \Theta \quad (q = 1, 2, \ldots j+1),\]
expressed by the equation
\[\Sigma \left\{\begin{matrix} \Pi\alpha_{1,j+1} \Pi\alpha'_{1,j+1} \Pi\alpha_{2,j+1} \Pi\alpha'_{2,j+1} \ldots \Pi\alpha_{i,j+1} \Pi\alpha'_{i,j+1} \\ \times D_{1,2,\ldots j} \log {}^{\alpha_{1,j+1}}A_{a_1}^{(1)} {}^{\alpha_{2,j+1}}A_{a_2}^{(2)} \ldots {}^{\alpha_{i,j+1}}A_{a_i}^{(i)}\Theta \end{matrix}\right\} = 0,\]
where
\[\alpha'_{p,q} + \alpha_{p,q} = a_p\]
and \(D_{1,2,\ldots j}\) denotes the dialytic determinant formed from the expansions of the expressions
\[\begin{aligned} & (1 + \alpha_{1,1} x_1)(1 + \alpha_{2,1} x_2) \ldots (1 + \alpha_{i,1} x_i) \\ & (1 + \alpha_{1,2} x_1)(1 + \alpha_{2,2} x_2) \ldots (1 + \alpha_{i,2} x_i) \\ & \vdots \\ & (1 + \alpha_{1,j} x_1)(1 + \alpha_{2,j} x_2) \ldots (1 + \alpha_{i,j} x_i) \end{aligned},\]
in which the \(j\) different products of the variables are regarded as \(j\) independent variables.

Notice further that when \(i = 2\) or \(> 2\) there will even be a relation among \(j = 2^i\) logarithms, provided the numbers \(\alpha_{p,q}\) satisfy a certain condition.

For \(i = 2\), for example, if \(\alpha_1\), \(\beta_1\), \(\alpha_2\), \(\beta_2\), \(\alpha_3\), \(\beta_3\), \(\alpha_4\), \(\beta_4\) are the coordinates of four points of a hyperbola in a coordinate system parallel to the asymptotes, we shall have the equation
\[\begin{vmatrix} U_1 & \alpha_1 & \beta_1 & 1 \\ U_2 & \alpha_2 & \beta_2 & 1 \\ U_3 & \alpha_3 & \beta_3 & 1 \\ U_4 & \alpha_4 & \beta_4 & 1 \end{vmatrix} = 0,\]
\NFolio{S3}{471}where \(U_r\) denotes the expression
\[U_r = \Pi\alpha_r \Pi(a - \alpha_r) \Pi\beta_r \Pi(b - \beta_r) \log {}^{\alpha_r}A_a {}^{\beta_r}B_b \Psi.\]
Particular values of the \(\alpha_r\), \(\beta_r\) that satisfy the condition just stated are, for example, the following:
\[\begin{matrix} \alpha_1 = 1 + \lambda, & \alpha_2 = p + \lambda, & \alpha_3 = q + \lambda, & \alpha_4 = pq + \lambda, \\ \beta_1 = pq + \mu, & \beta_2 = q + \mu, & \beta_3 = p + \mu, & \beta_4 = 1 + \mu. \end{matrix}\]
For these values the linear relation among \(U_1\), \(U_2\), \(U_3\), \(U_4\) reduces to the form
\[\begin{vmatrix} U_1 & p & q & 1 \\ U_2 & q & p & 1 \\ U_3 & 1 & pq & 1 \\ U_4 & qp & 1 & 1 \end{vmatrix} = 0,\]
as we see by noting that the coefficients of the \(U\) do not change when the origin of coordinates is made to coincide with the center of the hyperbola. Moreover, on dividing by the common factor \((1-p)(1-q)\), the equation becomes
\[(pq-1)(U_2 - U_1) = (q-p)(U_4 - U_3),\]
which shows that two determinants \(({}^{\alpha_r}A_a {}^{\beta_r}B_b \Psi)\), each raised to an integral power and multiplied together, give a product equal to a similar expression involving the other two determinants of the same form.

The case \(i = 1\) is an exception. In this case a linear relation among fewer than three distinct expressions is impossible.

\ShortRule
Without leaving the sphere of compound determinants of the 2nd rank, there is still a substantial generalization of the preceding theory to make.

So far we have considered only square matrices or, what amounts to the same thing, used only arguments with a single index of extent and a single index of distribution.---But there is a theory to build for arguments that each have two distinct indices both of extent and of distribution. For the moment I shall confine myself to the comparatively simple case in which there is only one index of distribution, while each argument has two distinct indices of extent and therefore corresponds to a rectangular matrix. Since there is only one index of distribution, the matrices we form from the given rectangular matrices will be square matrices representing determinants, as in the case treated up to now.

The expression ‘virtual determinant' or ‘virtual value of a rectangular matrix' will be useful. This name does not define a quantity that we can bring directly to light, but rather a \NFolio{S3}{472}value of an umbral or ideal nature; nevertheless, as I am about to show, we can establish actual relations between these ideal values.

Let \(\mathfrak{D}\) and \(D\) be two rectangular matrices made up, in the last analysis, of the same simple elements (real or umbral). Put primes on the original elements and denote by \(\mathfrak{D}'\), \(D'\) what \(\mathfrak{D}\), \(D\) then become.

Multiply \(\mathfrak{D}\) by \(\mathfrak{D}'\), and \(D\) by \(D'\), according to the ordinary rule for multiplying matrices, applied in the direction of their greater extent, and compare the values of the determinants \((\mathfrak{D}.\mathfrak{D}')\), \((D.D')\).

Suppose these determinants satisfy identically the equation
\[(\mathfrak{D}.\mathfrak{D}')^i = (D.D')^j,\]
which includes as a special case the equation
\[(\mathfrak{D}^2)^i = (D^2)^j.\]
In this case I shall write the ideal equation
\[\mathfrak{D}^i = D^j.\]

With this notion of virtual values, we can, with a stroke of the pen, greatly extend the general theorem established in the preceding memoir.

Indeed, let us consider \(\Omega\), \(A\), \(B\), \(C\), \(\ldots\) \(Z\) as rectangular matrices rather than square ones, with the convention that \(A_a\) represents a matrix with indices of extent \(a\) and \(a'\) \emph{and that \(a'\) is not less than \(a\).} Then \({}^{\alpha}A_a\) will represent a matrix whose two indices of extent are \((a, \alpha)\), \((a', \alpha)\) respectively.

With the meaning of the notations \(\Omega\), \({}^{\alpha}A_a\), \({}^{\beta}B_b\), \(\ldots\) defined in this way, \emph{I say that the value given by the general theorem for}
\[\frac{\log \Omega {}^{\alpha}A_a {}^{\beta}B_b \ldots {}^{\zeta}Z_z}{\varpi}\]
\emph{does not change when we replace actual determinants by virtual determinants as the square matrices become rectangular, and that we need not take account of the excess of \(a'\) over \(a\), of \(b'\) over \(b\), and so on.}

To give a very simple example of virtual determinants, I shall state the extension that can be given to the elementary equation which says that the actual determinant
\[\mathfrak{C} =
\]
is equal to the square of the actual determinant
\[C = %
.\]
\NFolio{S3}{473}This extension consists in saying that the virtual determinant of
\[\mathfrak{D} = %
\]
is equal to the square of the virtual determinant of
\[D = %
.\]

Indeed, denote by \(\mathfrak{D}_1\), \(D_1\) what the matrices \(\mathfrak{D}\), \(D\) become when the \(a\), \(b\), \(c\), \(d\) in them are replaced by \(\alpha\), \(\beta\), \(\gamma\), \(\delta\). Then the actual determinants \((\mathfrak{D}.\mathfrak{D}_1)\) and \((D.D_1)\) are connected by the equation
\[(\mathfrak{D}.\mathfrak{D}_1) = (D.D_1)^2,\]
from which we are entitled to draw the conclusion just stated about virtual determinants.

As a second example I consider the line-pair
\[%
,\]
which represents a matrix twice as long as it is wide. Let us form the compound determinant
\[[(\Sigma a_1 a_2 \ldots a_i,) \times (\Sigma b_1 b_2 \ldots b_j,)] \Refmark (\alpha_1 \alpha_2 \ldots \alpha_m),\]
where
\[i + j = m.\]
By a well-known theorem this determinant is equal to
\[%
^{(m-1, j)}.\]
Now consider the line-pair
\[%
\]
and suppose that \(m\) exceeds neither \(\nu\) nor \(\pi\). Let us also have, as before,
\[i + j = m.\]
Then I say that we shall always have the equation
\[\begin{aligned} & [(\Sigma a_1 a_2 \ldots a_i,) \times (\Sigma b_1 b_2 \ldots b_j,)] \Refmark (\alpha_1 \alpha_2 \ldots \alpha_m) \\ & \quad = %
^{(m-1, j)}. \end{aligned}\]

In this equation, for each of the three matrices it contains, we must substitute the virtual value of the determinant for the determinant itself where necessary, that is, when the matrix is rectangular instead of square.

\UnitStart{53}{PAPER 53}{53. On the Triangles In- and Ex-scribable to a General Cubic Curve}
\NFolio{S3}{474}\PaperTitle{On the Triangles In- and Ex-scribable to a General Cubic Curve}
\SourceLine{\emph{Johns Hopkins University Circulars}, \textsc{i}. (1880), p. 49.}
\textsc{The} general cubic being thrown into the form \(xy^2 + yz^2 + zx^2 + mxyz = 0\), the lines \(x = 0\), \(y = 0\), \(z = 0\) will constitute an in- and ex-scribable triangle to the curve. The number of such was stated to be 24; consisting of 12 pairs of conjugates, each pair being in triple-perspective position with respect to each other, and the centres of the perspective projection being three collinear points of inflexion. Accordingly, the twenty-four triangles will consist of four groups of three pairs of conjugate in- and ex-scripts. The law for the number of polygonal in- and ex-scripts, with any assigned number of sides, will be found stated in No. 4, Vol. \textsc{ii}. of the \emph{American Journal of Mathematics}.

\UnitStart{54}{PAPER 54}{54. On the Resultant of Two Congruences}
\NFolio{S3}{475}\PaperTitle{On the Resultant of Two Congruences}
\SourceLine{\emph{Johns Hopkins University Circulars}, \textsc{i}. (1881), p. 131.}
\textsc{Let} an integer function of a variable be understood to mean an integral rational function thereof whose coefficients are all of them positive or negative integers.

Suppose \(p\) to be a fixed prime number; any integer function which is contained in \(Fx + p\psi x\), where \(\psi\) is an arbitrary integer form, may be termed a modular factor of \(Fx\) and all modular factors which are equivalent (quâ the fixed modulus) may be regarded as identical.

An integer function containing no modular factor (except itself) may be regarded as modularly irreducible, and as a very advantageous \emph{façon de parler} may be affirmed to have as many modular roots as there are units in its degree. If linear, there is one modular root which is \emph{actual}, in other cases the modular roots may be termed \emph{hypothetic}, (words which seem preferable to \emph{real} and \emph{imaginary} for the purpose in view). The theorem of Galois, that the number of modular roots of any integer function is the same as the number of units in its degree, is then tantamount to the affirmation that just as an integer number is capable of being resolved in only one way into a product of prime integer factors, so an integer function can be resolved in only one way into a product of modularly irreducible factors.

If one integer root of an irreducible integer function is also a root of a second function, it is well known that all the roots of the first are roots of the second: from that it follows that, \emph{If the resultant of two integer functions vanishes, they must have an irreducible factor in common.} This is analogous to, or, rather is, so to say, an exaltation of, the fact that if the resultant of two real functions of a variable vanishes, they must have a real factor, linear or quadratic, in common\Fn{So as a particular exemplification, if one of two integral rational functions with only real coefficients has no real root and their resultant vanishes, they must have two roots in common.}; indissoluble association of pairs of imaginary roots in the world of real quantity being the analogue of indissoluble association of groups of hypothetic roots in the world of integer numbers. In what immediately precedes, the factors spoken of are ordinary algebraical factors. If now we pass from ordinary to modular factors or roots, the theorem above stated, on the introduction of the word ‘modular’, becomes the theorem referred to by Professor Smith, in the \emph{British Association Report}, 1860, p. 162, and by Mr Hathaway at the last meeting, which may be thus expressed: “\emph{If the resultant of two integer functions is modularly zero} (that is, contains the modulus), \emph{they must have a modular factor in common.}”

\UnitStart{55}{PAPER 55}{55. On the Prerogative of a Ternary Denominational System of Coinage}
\NFolio{S3}{476}\PaperTitle{On the Prerogative of a Ternary Denominational System of Coinage}
\SourceLine{\emph{Johns Hopkins University Circulars}, \textsc{i}. (1881), p. 132.}
\textsc{Professor Sylvester} drew attention to the fact that a system of coinage in which each coin is three times the value of the one below it would possess a superiority \emph{above every other} in so far as it would admit of all payments up to any assigned limit, being effected with the smallest possible number of pieces, this advantage increasing with the size of the limit. Thus suppose the limit of 10 dollars to be selected, two persons each possessed of 7 coins of the respective value of 1, 3, 9, 27, 81, 243, 729 cents could pay each other by interchange of their coins any sum from 1 cent up to this limit. The full amount so capable of being paid being of course, \(\frac{3^7 - 1}{2}\) cents, that is, \$10.93. Whereas with 7 coins doubling at each step, the extreme limit would be \$1.27.

Again if each coin were quadruple the value of its antecedent, the extreme limit attainable with 8 coins would be only \(2(1 + 4 + 16 + 64)\), or \$1.70. Or, if each coin were five times the value of its antecedent, the sum of the geometrical progression \(1 + 5 + 25 + 125 + 625\) being 781, 10 coins at least would be required to be possessed by each of two persons to enable one of them to pay the other any amount from 1 cent up to \$7.81, whereas as previously shown, 7 would be more than sufficient to allow of this being done on the ternary scale.

Thus the absolutely perfect system of coinage, so far as this depends on the smallness of the number of coins necessary to be used, is that which proceeds in a geometrical progression according to the ternary scale.

The following problem in arithmetic is suggested by the preceding considerations.

\emph{What is the condition that the sums and differences of the integers \(a_1\), \(a_2\), \(a_3\), \(\ldots\) \(a_n\), not subject to any defined law of progression, may comprise between them all the numbers from \(1\) up to \(a_1 + a_2 + a_3 \ldots + a_n\)?}

\UnitStart{56}{PAPER 56}{56. On the Multisection of the Roots of Unity}
\NFolio{S3}{477}\PaperTitle{On the Multisection of the Roots of Unity}
\SourceLine{\emph{Johns Hopkins University Circulars}, \textsc{i}. (1881), pp. 150, 151.}
\textsc{If} \(p\) be a prime number, \(e\) a divisor of \(p - 1\), and the \(e\) periods into which the primitive \(p\)th roots of unity may be distributed are the roots of \(\eta^e + B\eta^{e-1} + \ldots\), I call this last written function (say \(E\)), the \(e\)-period function to \(p\). Every divisor of such function, it is well known, if not \(p\) itself or an \(e\)th power residue of \(p\), must be a divisor of the discriminant of \(E\).

Every divisor \(q\) of the discriminant is necessarily a divisor of \(E\) but may or may not be, according to circumstances, an \(e\)th power residue to \(p\); if it is not, then \(q\) may be called an exceptional divisor of the period-function.

When \(e = 2\) the discriminant is \(p\) itself so that (as is well known) there are no exceptional factors to the two-period function. When \(e = 3\), it may be shown that every factor of the discriminant is necessarily a cubic residue of \(p\).

This may be proved by the Law of Reciprocity for cubic residues, although obtained in quite a different manner. It follows that the three-period function has no exceptional divisor.

When \(e = 4\) it is better to distinguish between the two cases of \(p = 8i + 1\) and \(p = 8i + 5\).

In the former case 2 is not necessarily a biquadratic but may be only a quadratic residue of \(p\), although a divisor of the 4-period function, and consequently 2 may be an exceptional divisor. When \(p = 8i + 5\), if \(p = f^2 + 4\gamma^2\), every divisor of \(\gamma\) is necessarily a divisor of the function inasmuch as \(\gamma\) is contained in the discriminant, but whilst divisors of \(\gamma\) of the form \(4i + 1\) are biquadratic, those of the form \(4i - 1\) will be only quadratic and not biquadratic residues of \(p\). The results for \(e = 4\) so far as yet stated may be proved by the law of reciprocity for biquadratic residues.

\NFolio{S3}{478}But when \(p = 8i + 5\), or in other words, when \(p = f^2 + 4\gamma^2\) where \(\gamma\) is odd, it may be shown that \(\frac{3p^2 + f^2}{16}\Sic{439}\) is also that factor of the discriminant which is represented by \((\eta_0 - \eta_1)(\eta_1 - \eta_2)(\eta_2 - \eta_3)(\eta_3 - \eta_0)\), (\(\eta_0\), \(\eta_1\), \(\eta_2\), \(\eta_3\) being the four periods taken in natural order), and it is capable of proof that every divisor of this chain of products cannot but be a biquadratic residue to \(p\)\Fn{For suppose \(q\), a prime-number divisor of the “chain-product,” to be not a biquadratic residue of \(p\); then if \(q\) is a quadratic residue of \(p\), it may be shown that \(q\) must be also a divisor of \((\eta_0 - \eta_2)^2 (\eta_1 - \eta_3)^2\) and therefore of \(p\gamma^2\), which is impossible because \(\gamma\) is prime to \(f\) and \(p\), and if \(q\) is a non-quadratic residue of \(p\), it may be shown that all four roots of the congruence, which expresses that the 4-period function contains \(q\), must be equal to one another, which admits of easy disproof. Hence \(q\) cannot but be a biquadratic residue of \(p\).}, or in other words, every divisor of \(\frac{f^2 + 4\gamma^2}{4}\Sic{440}\) is a biquadratic residue of \(f^2 + 4\gamma^2\) when this last quantity is a prime number. This theorem, deduced from the method applied to the divisors of period-functions, does not appear to be referable to any known theorem concerning biquadratic residues. Professor Sylvester finally stated that he had under consideration the question of the existence or otherwise of exceptional factors to the \(e\)-period function in the general case of \(e\) being a prime number.

\UnitStart{57}{PAPER 57}{57. On the Divisors of the Functions of the Periods of the Primitive Roots of Unity}
\NFolio{S3}{479}\PaperTitle{On the Divisors of the Functions of the Periods of the Primitive Roots of Unity}
\SourceLine{\emph{Comptes Rendus}, \textsc{xcii}. (1881), pp. 1084--1086.}
Let \(p\) be a prime number equal to \(ef + 1\); the function of the \(e\)th degree whose roots are the \(e\) periods into which the \(ef\) primitive \(p\)th roots of unity can be distributed is what I call the function of \(e\) periods for \(p\).

It is well known that \(p\) and any \(e\)th-power residue modulo \(p\) are always divisors of this function. Any other divisor is called an \emph{exceptional divisor} of the function. We know that every exceptional divisor of a period function must be a factor of its discriminant and, further, that in the cases where \(f = 1\), or \(f = 2\), or \(e = 2\), there are no exceptional factors. If anything more is known about these exceptional factors, I am not aware of it. Nothing more is to be found in Bachmann's classic book (\emph{Kreistheilung}, 1872)\Fn{In this excellent work, Mr. Bachmann proves that, if \(\Omega\) is the function of \(e\) periods for \(p\) and \(q\) is a prime number that is an \(e\)th-power residue modulo \(p\), the congruence \(\Omega \equiv 0\) (mod. \(q\)) will have \(e\) real roots, but, extraordinary to say, he omits to prove or even to say that the same is true of the congruence \(\Omega \equiv 0\) (mod. \(q^i\)), where \(i\) is any positive integer. In fact, this property of \(q\) (that \emph{all} its powers are divisors) is the \emph{distinguishing character} of the \emph{principal} class of divisors, not only for functions of the periods of roots of unity for a prime number, but also for cyclotomic functions in general. In the case we are considering, neither \(p\) nor any \emph{exceptional divisor} has this property.}.

Now I find easily, in the case of \(e = 3\), that there are no exceptional factors, so that every prime divisor of the well-known function
\[\eta^3 + \eta^2 - \frac{p-1}{3} \eta + \ldots\]
is necessarily either \(p\) or a cubic residue modulo \(p\). For \(e = 4\), the same does not hold.

\NFolio{S3}{480}When \(p = f^2 + g^2\), where \(f\) is odd, if \(g\) is divisible by 4 but not by 8, the number 2 will divide the function of the four periods but will not (as is well known) be a biquadratic residue, only a quadratic residue modulo \(p\); furthermore, if \(g\) is not divisible by 4, every prime number dividing \(\frac{g}{2}\) will be a divisor of the period function, and if that prime number is of the form \(4i + 3\), it will be only a quadratic residue, not a biquadratic residue, modulo \(p\). For \(e = 4\), there are no exceptional divisors other than those I have given above. In establishing this fact, I was led to the following curious proposition, which would be difficult, it seems to me, to establish by considerations of another kind, but which is undoubtedly true:

If \(p = f^2 + (2g)^2\) (\(p\) being a prime number and \(g\) odd), \emph{every divisor of the odd number \(\frac{f^2 + 3g^2}{4}\) is a biquadratic residue modulo \(p\).}

But I pass on to a general theorem, which seems to me very interesting. Here it is:

1st. \emph{If \(e\)} (the number of periods) \emph{is a prime number of the form \(2^{2^x} + 1\), the number \(2\) cannot be an exceptional divisor of the function of the \(e\) periods.}

2nd. \emph{If \(e\) is a prime number, an exceptional factor \(K\)} (if such a case can occur) \emph{must occur as a factor of \(e - 1\) to at least the second power}, so that we know that, for \(e = 2\), \(3\), \(5\), \(7\), \(11\), \(17\), there is no divisor of the function of the \(e\) periods other than \(p\) and the \(e\)th-power residues modulo \(p\).

When \(e = 19\), since \(19 - 1\) contains \(3^2\), the theorem does not rule out the possibility that 3 is a divisor of the function of nineteen periods without being a nineteenth-power residue modulo \(p\). Similarly, when \(e = 13\), the theorem tells us nothing about the character of the divisor 2, whose square 4 is contained in 13 - 1. I have not, however, the slightest reason to conclude that the divisors left out are really exceptional factors.

When \(e\) is a prime number and \(e - 1\) contains \(K^2\), we should look on this not as an exceptional case, but as a case reserved for further examination.

\UnitStart{58}{PAPER 58}{58. On the Irreducible Covariants of the Binary Quantic of the Eighth Order}
\NFolio{S3}{481}\PaperTitle{On the Irreducible Covariants of the Binary Quantic of the Eighth Order}
\SourceLine{\emph{Comptes Rendus}, \textsc{xciii}. (1881), pp. 192--196, 365--369.}
Mr. von Gall has recently calculated the irreducible invariantive derivatives belonging to the binary form of the eighth order (see \emph{Mathem. Annalen}, 1880, 1881), and has come into perfect agreement with the results I had already obtained, except that he found a covariant of \emph{deg-order} \(10.4\) which he says he has not succeeded in decomposing. I shall therefore prove that no irreducible covariant of this deg-order can exist.

According to Mr. von Gall and myself, there is only one irreducible invariant of each of the degrees 2, 3, 4, 5, 6, 7, 8; there is also only one invariant of each of the degrees 9 and 10, which I shall have no need to speak of. There is also only one irreducible covariant of each of the deg-orders \(2.4\) and \(3.4\), and there are two of each of the deg-orders \(4.4\), \(5.4\), \(6.4\), \(7.4\), \(8.4\). There is also a covariant of deg-order \(5.2\), but no quadratic covariant of degree less than 5 and, as is well known \emph{à priori}, no covariant of odd order 1 or 3.

By combining these covariants and invariants, we can form thirty-two compound covariants, each of deg-order \(10.4\), for
\[\begin{array}{lcl} 2 & \text{can be formed with} & 2, \\ 3 & \text{„} & 3, \\ 4 & \text{„} & 4 \text{ and } 2, 2, \\ 5 & \text{„} & 5 \text{ and } 3, 2, \\ 6 & \text{„} & 6; \quad 4, 2; \quad 3, 3; \quad 2, 2, 2, \\ 7 & \text{„} & 7; \quad 5, 2; \quad 4, 3; \quad 3, 2, 2, \\ 8 & \text{„} & 8; \quad 6, 2; \quad 5, 3; \quad 4, 4; \quad 4, 2, 2; \quad 3, 3, 2; \quad 2, 2, 2, 2. \end{array}\]

\NFolio{S3}{482}Thus the irreducible covariants of degrees 8, 7, 6, 5, 4 give rise to \(2(1 + 1 + 2 + 2 + 4)\), that is, twenty covariants of deg-order \(10.4\), and the irreducible covariants of degrees 2 and 3 give rise to \(4 + 7\), that is, eleven covariants of the same deg-order; there is one more, which we get by squaring the irreducible covariant of deg-order \(5.2\). The total is therefore \(20 + 11 + 1 = 32\).

I propose to establish categorically that these forms are linearly independent of one another. Following Mr. von Gall's notation, we shall have
\[\begin{array}{llc} & & \text{Deg-order} \\ f & & 1.8 \\ i & = (f, f)_4 & 2.8 \\ k & = (f, f)_6 & 2.4 \\ \Delta & = (k, k)_2 & 4.4 \\ A & = (f, f)_8 & 2.0 \\ B & = (f, i)_8 & 3.0 \\ C & = (k, k)_4 & 4.0 \\ f_4 & = (f, k)_4 & 3.4 \\ i_4 & = (i, k)_4 & 4.4 \\ f_{k,2} & = (f_4, k)_2 & 5.4 \\ f_{k,3} & = (f_4, k)_3 & 5.2 \\ f_{k,k} & = (f, k^2)_8 & 5.0 \\ f_{\Delta} & = (f, \Delta)_4 & 5.4 \\ i_{k,2} & = (i_4, k)_2 & 6.4 \\ i_{k,k} & = (i_4, k)_4 & 6.0 \\ i_{\Delta} & = (i, \Delta)_4 & 6.4 \\ f_{k,\Delta} & = (f_4, \Delta)_4 & 7.0 \\ i_{k,\Delta} & = (i_4, \Delta)_4 & 8.0 \end{array}.\]

In this table, \(f\) stands for the original form \(\ast(x, y)^8\), and, in general, \((\phi, \psi)_{\mu}\) denotes the lineo-linear invariant with respect to \(u\), \(v\) of the two forms
\[\left(u\frac{d}{dx} + v\frac{d}{dy}\right)^{\mu} \phi, \quad \left(u\frac{d}{dx} + v\frac{d}{dy}\right)^{\mu} \psi.\]

I do not give the genesis of the covariant of deg-order \(7.4\) or of the one of deg-order \(8.4\), because, with the method I am going to use, we shall have no occasion to introduce these two forms explicitly into the calculation.

I begin by assigning to \(f\) the special form
\[(0, q, r, 0, 0, 0, 0, 0, 1 \Qbr x, y)^8,\]
that is,
\[8qx^7y + 28rx^6y^2 + y^8.\]
This supposition will reduce the three invariants of degrees 2, 3, and 4 to zero, as we shall see.

\NFolio{S3}{483}Following the directions in the table above and disregarding numerical multipliers, we easily find
\[\begin{array}{lll} A & = (f, f)_8 & = 0, \\ i & = (f, f)_4 & = 3r^2x^8 + 4qx^3y^5 + 6rx^2y^6, \\ B & = (i, f)_8 & = 0, \\ k & = (f, f)_6 & = 2qxy^3 + ry^4, \\ i_4 & = (i, k)_4 & = 84r^3x^4 - q^2y^4, \\ C & = (k, k)_4 & = 0, \\ \Delta & = (k, k)_2 & = q^2y^4, \\ i_{k,k} & = (i_4, k)_4 & = r^4, \\ f_{k,k} & = (f, k^2)_8 & = q^2r, \\ i_{k,\Delta} & = (i_4, \Delta)_4 & = q^2r^3, \\ f_4 & = (f, k)_4 & = q^2x^4 - 4qrx^3y, \\ f_{k,2} & = (f_4, k)_2 & = 2q^3x^3y - q^2rx^2y^2 - 4qr^2xy^3, \\ f_{k,\Delta} & = (f_4, \Delta)_4 & = q^4, \\ f_{\Delta} & = (f, \Delta)_4 & = 2q^3x^3y + 3q^2rx^2y^2, \\ f_{k,3} & = (f_4, k)_3 & = q^4xy + q^3ry^2. \end{array}\]

Now let \(\Omega\) be the function (if there is such a function) of deg-order \(10.4\), formed from products of the irreducible invariants and covariants of \(\ast(x, y)^8\), that is identically zero.

The only terms in \(\Omega\) that will survive for the special form assigned to \(f\) will be (besides the square of the covariant of deg-order \(5.2\)) numerical multiples of the products formed by multiplying the irreducible invariants of degrees 5, 6, 7, 8, respectively, by each of the two covariants of degree 5, by each of the two covariants of degree 4, by the covariant of degree 3, and by the covariant of degree 2.

We thus get the following seven expressions:
\[q^8x^2y^2 + 2q^7rxy^3 + q^6r^2y^4 \tag{1}\]
\[2q^5rx^3y - q^4r^2x^2y^2 - 4q^3r^3xy^3 \tag{2}\]
\[2q^5rx^3y + 3q^4r^2x^2y^2 \tag{3}\]
\[84r^7x^4 - q^2r^4y^4 \tag{4}\]
\[q^2r^4y^4 \tag{5}\]
\[q^6x^4 - 4q^5rx^3y \tag{6}\]
\[2q^3r^3xy^3 + q^2r^4y^4. \tag{7}\]

Suppose that the numerical multipliers of these functions in \(\Omega\) are \(\mu_1\), \(\mu_2\), \(\mu_3\), \(\mu_4\), \(\mu_5\), \(\mu_6\), \(\mu_7\), respectively. Then, remembering that \(\Omega\) is identically zero, we see at once that \(\mu_1 = 0\), and from the \NFolio{S3}{484}lone term \(r^7x^4\) in (4) that \(\mu_4 = 0\), and from the lone term \(q^6x^4\) in (6) that \(\mu_6 = 0\), and consequently from the terms \(q^5rx^3y\) and \(q^4r^2x^2y^2\) in (2) and (3) that \(\mu_2 = 0\), \(\mu_3 = 0\). Only \(\mu_5\) and \(\mu_7\) remain to be considered, and both are obviously zero, on account of the term \(q^3r^3xy^3\) in (7).

We see, then, that the expression \(\Omega\) can contain only multiples of the irreducible invariants \(A\), \(B\), and \(C\).

To prove that \(\Omega\) contains no terms that contain neither \(A\) nor \(B\), let us consider the new special form
\[f = x^8 + 8\lambda x^7y + 8\mu xy^7 + y^8,\]
in which I take \(\lambda\mu\) to be equal to \(\frac{1}{8}\).

Then
\[\begin{array}{lll} A & = (f, f)_8 & = 1 - 8\lambda\mu = 0, \\ i & = (f, f)_4 & = 4\mu x^5y^3 + x^4y^4 + 4\lambda x^3y^5, \\ B & = (i, f)_8 & = 0, \\ k & = (f, f)_6 & = 16\mu x^3y + 6x^2y^2 + 16\lambda xy^3, \\ C & = (k, k)_4 & = -64\mu\lambda + 3 = -5, \\ \Delta & = (k, k)_2 & = 96\mu^2x^4 + 48\mu x^3y - 6x^2y^2 + 48\lambda xy^3 + 96\lambda^2y^4, \\ i_4 & = (i, k)_4 & = 20\mu^2x^4 - 4\mu x^3y + 24x^2y^2 - 4\lambda xy^3 + 20\lambda^2y^4, \\ i_{\Delta} & = (i, \Delta)_4 & = (48\mu^2 - 30\mu)x^4 + \ldots + (48\lambda^2 - 30\lambda)y^4, \\ i_{k,2} & = (i_4, k)_2 & = 28\mu^2x^4 + \ldots + 28\lambda^2y^4, \end{array}\]
and the only terms that can survive in \(\Omega\) (since we have proved that \(\mu_1\), \(\mu_2\), \(\ldots\), \(\mu_7\) are each equal to zero) will be numerical multiples of \(C^2k\), \(Ci_{k,2}\), and \(Ci_{\Delta}\).

But the term \(\mu x^4\) occurs only in \(i_{\Delta}\), and \(\mu^2x^4\) does not occur in \(k\); consequently, the three terms must vanish of their own accord.

It follows that \(\Omega\) can be put in the form \(AV + BU\), where \(U\) and \(V\) are covariants of degrees 7 and 8, respectively, and, since \(AV + BU\) is identically zero, we must have \(\frac{V}{B} + \frac{U}{A} = 0\), where \(\frac{V}{B}\) and \(\frac{U}{A}\) are both integral covariants; that is, we shall have an equation of order 5 between the irreducible covariants, which would imply a linear relation with numerical coefficients between the general values of \(Af_4\) and \(Bk\), which is obviously absurd. Thus the supposed expression \(\Omega\) cannot exist, and the thirty-two compound covariants of deg-order \(10.4\) that I have spoken of will be linearly independent of one another, provided at least that no linear relation connects the invariants, none of which is of as high a degree as 8; obviously, the only possible relation of this kind would be of the form \(C^2 =\) a function of \(A\) and \(B\), but we have seen that \(A\) and \(B\) can vanish without \(C\) vanishing. So no such relation can \NFolio{S3}{485}hold, and the thirty-two covariants in question are linearly independent.

Now, by Mr. Cayley's celebrated theorem (whose correctness has been categorically established in Borchardt's \emph{Journal} and in the \emph{Philosophical Magazine}), we know that the total number of linearly independent covariants of deg-order \(10.4\) belonging to the quantic of order 8 is given by \(\left(\frac{ij - \epsilon}{2}; i, j\right) - \left(\frac{ij - \epsilon}{2} - 1; i, j\right)\), where \(i = 8\), \(j = 10\), \(\epsilon = 4\), and where, in general, \((w : i, j)\) denotes the number of representations of \(w\) as a sum of \(j\) or fewer numbers, none greater than 8; that is, by a well-known theorem of Euler's, it will be the coefficient of \(t^{\frac{8.10 - 4}{2}}\), that is, of \(t^{38}\), in the expansion in ascending powers of \(t\) of the fraction
\[\frac{(1 - t^{11})(1 - t^{12})(1 - t^{13})(1 - t^{14})(1 - t^{15})(1 - t^{16})(1 - t^{17})(1 - t^{18})}{(1 - t^2)(1 - t^3)(1 - t^4)(1 - t^5)(1 - t^6)(1 - t^7)(1 - t^8)},\]
and this will be found equal to 32. Consequently, any covariant of deg-order \(10.4\) will be a linear function of the thirty-two compounds I have spoken of, and cannot be irreducible, which was to be proved.

\ShortRule
The Note on this subject published in the \emph{Comptes Rendus} of last July 25 contains errors of calculation that make the conclusion I meant to establish altogether illusory; nevertheless, by the more laborious work that follows, I have managed to reach the same result.

I take \((0,\penalty300  b,\penalty300  2c,\penalty300  d,\penalty300  0,\penalty300  0,\penalty300  0,\penalty300  0,\penalty300  1 \Qbr x,\penalty300  y)^8\), with the condition \(bd = 3c^2\), as the special form of \(f\). The invariants of the second and third degrees will then vanish, as we shall see; the invariants of degrees 4, 5, 6, 7, 8 will not vanish, and by combining them with the two covariants of each of the \emph{deg-orders} \(7.4\), \(6.4\), \(5.4\) and with the sole covariants of deg-orders \(4.4\), \(3.4\) in every possible way to form 1 covariant of deg-order \(10.4\), we shall get 9 covariants of this type, so that, on adding the square of the covariant of deg-order \(5.2\), we shall have in all 10 compound covariants of deg-order \(10.4\) in which the invariants of degrees 2 and 3 do not occur.

I shall prove that none of these 10 covariants can occur in the function \(\Omega\) (see \emph{Comptes Rendus}, p. 194), and consequently this function, if it exists, will contain in every term either the invariant of the second degree or the invariant of the third, and will lead to a syzygetic equation of deg-order \(5.4\), as I have already remarked, unless it is an exact multiple of one or the other of these 2 invariants, in which case it will lead to such an equation of deg-order \(8.4\) or \(7.4\).

\NFolio{S3}{486}But in any case there will be a syzygetic relation of deg-order less than \(10.4\) between the compound covariants, which, by Cayley's law that I have spoken of, would increase the number of irreducible covariants found by Mr. von Gall and by myself, a number whose correctness has not been disputed. So everything comes down to proving that the 10 compound covariants of deg-order \(10.4\) corresponding to the special form I have adopted are linearly independent of one another, which I shall now establish.

We easily find, for the special form assumed,
\[\begin{aligned} & I_2 = 0, \quad I_3 = bd - 3c^2 = 0, \quad I_4 = cd^2, \quad I_5 = d^4, \\ & I_6 = c^4, \quad I_7 = b^4 + 200c^3d^2, \quad I_8 = b^2c^3, \end{aligned}\]
where \(I_j\) denotes an invariant of degree \(j\), and, following Mr. von Gall's notation and procedures and disregarding numerical multipliers as well,
\[\begin{aligned} k & = (-20d^2, 0, 0, b, 4c \Qbr x, y)^4, \\ \Delta & = (0, 90c^2d, 40cd^2, 0, 3b^2 \Qbr x, y)^4, \\ f_4 & = (b^2, bc, c^2, -cd, 5d^2 \Qbr x, y)^4, \\ f_{k,2} & = (-120c^2d^2, 3b^3 + 60cd^3, 6b^2c - 100d^4, 9bc^2, 60c^3 \Qbr x, y)^4, \\ f_{k,3} & = (b^3 - 20cd^3, b^2c + 50d^4, bc^2 \Qbr x, y)^2, \\ f_{\Delta} & = (40c^2d^2, b^3 + 80cd^3, 2b^2c, 3bc^2, 0 \Qbr x, y)^4, \\ i_{\Delta} & = (240cd^4, 21bc^3, -63c^4, -120c^3d, -90c^2d^2 \Qbr x, y)^4, \\ i_4 & = (336c^3, 92c^2d, 72cd^2, 140d^3, 4b^2 \Qbr x, y)^4, \\ i_{k,2} & = (-360cd^4, 42bc^3 - 350d^5, 49c^4, 19c^3d, -138c^2d^2 \Qbr x, y)^4. \end{aligned}\]

Let us denote \(b^6x^4 + 4b^5cx^3y + 6b^4c^2x^2y^2\), \(c^7x^4\), \(c^2d^6x^4\), \(4c^6dx^3y\), \(4cd^7x^3y\), \(6c^5d^2x^2y^2\); \(6d^8x^2y^2\), \(4c^4d^3xy^3\), \(4b^3c^3xy^3\); \(b^2c^4y^4\), \(c^3d^4y^4\) by the letters \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\epsilon\), \(\zeta\), \(\eta\), \(\kappa\), \(\theta\), \(\lambda\), \(\mu\), and, instead of the actual values of the compound covariants of deg-order \(10.4\), let us take their values modulo 11; we then find that the values can be represented by the following Table:
\[\begin{array}{ccccccccccc} \alpha. & \eta. & \theta. & \beta. & \lambda. & \gamma. & \delta. & \epsilon. & \zeta. & \kappa. & \mu. \\ 3 & 6 & 3 & 5 & 3 & 1 & 1 & 3 & 2 & 10 & . \\ 1 & . & 8 & 7 & 1 & . & 6 & . & 2 & 9 & 10 \\ . & 10 & . & . & . & 1 & 4 & 5 & 10 & 5 & 5 \\ . & . & 1 & 7 & 4 & . & . & . & . & . & . \\ . & . & . & 6 & 4 & . & 4 & . & 6 & 8 & . \\ . & . & . & . & 3 & . & 2 & . & 7 & . & . \\ . & . & . & . & . & 2 & . & . & . & 3 & 4 \\ . & . & . & . & . & 7 & 5 & 3 & 7 & 9 & . \\ . & . & . & . & . & 9 & 8 & . & 8 & 1 & 9 \\ . & . & . & . & . & 3 & 5 & 2 & 5 & 8 & 5 \end{array},\]
\NFolio{S3}{487}where the first row of figures represents the function
\[3\alpha + 6\eta + 3\theta + \ldots + 10\kappa,\]
the second,
\[\alpha + 8\theta + \ldots + 9\kappa + 10\mu,\]
and so on for all the others.

It remains, then, only to see whether the minor determinants of order 10 of the \emph{matrix} written above all vanish modulo 11; if they do not, the 10 functions will necessarily be independent modulo 11 and all the more so absolutely. Now this little numerical problem readily reduces to deciding whether the minor determinants of order 5 of the \emph{matrix}
\[\begin{vmatrix} 5 & 2 & . & . & 5 & . \\ 2 & . & . & . & 3 & 4 \\ 7 & 5 & 3 & 7 & 9 & . \\ 9 & 8 & . & 8 & 1 & 9 \\ 3 & 5 & 2 & 5 & 8 & 5 \end{vmatrix}\]
all vanish modulo 11, which cannot happen if the determinant
\[\begin{vmatrix} 2 & . & . & . & . \\ . & . & . & 1 & 4 \\ 5 & 3 & 7 & 2 & . \\ 8 & . & 8 & 3 & 9 \\ 5 & 2 & 5 & 5 & 5 \end{vmatrix},\]
or if the determinant
\[\begin{vmatrix} . & . & 1 & 4 \\ 3 & 7 & 2 & . \\ . & 8 & 3 & 9 \\ 2 & 5 & 5 & 5 \end{vmatrix},\]
or finally if the determinant
\[\begin{vmatrix} 3 & 7 & 8 \\ . & 8 & 3 \\ 2 & 5 & 4 \end{vmatrix},\]
that is, the number \(51 - 86\), or \(-35\), is not divisible by 11. Thus the 10 functions I am speaking of are linearly independent of one another. But it would be very perilous to accept this proof without confirming the accuracy of the figures that come out of the immense calculation whose course I have only indicated. In fact, I have spent long hours checking each step of this calculation, and I called in a skilled calculator \NFolio{S3}{488}to help me; but, most important of all, I was able to check it in the following way.

For my special form I calculated the value of the covariant \(i_4''\), given by Mr. von Gall and so far found by him to be irreducible; its value is
\[\left(\begin{matrix} -128520c^7 - 25600c^2d^6, & -37590c^6d, & -10920c^5d^2, \\ 63b^3c^3 - 25000c^4d^3, & -1638b^2c^4 + 9600c^3d^4 & \end{matrix}\right) (x, y)^4.\]

By combining this function with the ten others of the same type, we get a determinant of order 11 that must vanish if my figures are correct.

I calculated the value of this determinant very conscientiously modulo 11, 13, and 17, and since in all three cases I found its value divisible by the modulus, I believe that the accuracy of my figures is perfectly established, and that we may remain quite convinced that an irreducible covariant of deg-order \(10.4\) belonging to the octavic quantic cannot exist. The details of the calculation will be given in the next issue of the \emph{American Mathematical Journal}.

\UnitStart{59}{PAPER 59}{59. Tables of the Generating Functions and Groundforms of the Binary Duodecimic, with Some General Remarks, and Tables of the Irreducible Syzygies of Certain Quantics}
\NFolio{S3}{489}\PaperTitle{Tables of the Generating Functions and Groundforms of the Binary Duodecimic, with Some General Remarks, and Tables of the Irreducible Syzygies of Certain Quantics\Fn{The tables of the duodecimic have been calculated by Mr F. Franklin in accordance with Professor Sylvester's second method (see this \emph{Journal}, Vol. \textsc{iii}. p. 146), in pursuance of a grant made by the British Association for the Advancement of Science. The corresponding tables for the binary quantics of the first ten orders are given in this \emph{Journal}, Vol. \textsc{ii}. p. 223; those for systems of quantics of the first four orders, taken two and two together, are given at page 293 of the same volume.}}
\SourceLine{\emph{American Journal of Mathematics}, \textsc{iv}. (1881), pp. 41--61.}
\noindent \emph{Generating Function for differentiants},

Denominator:
\[\begin{aligned} &(1-a)(1-a^2)^2(1-a^3)(1-a^4)(1-a^5)(1-a^6)(1-a^7)(1-a^8)(1-a^9)\\ &(1-a^{10})(1-a^{11}). \end{aligned}\]

Numerator:
\[\begin{aligned} &1+4a^2+17a^3+49a^4+125a^5+285a^6+594a^7+1143a^8+2063a^9\\ &+3517a^{10}+5693a^{11}+8817a^{12}+13104a^{13}+18769a^{14}+25979a^{15}\\ &+34830a^{16}+45317a^{17}+57327a^{18}+70595a^{19}+84730a^{20}+99214a^{21}\\ &+113430a^{22}+126698a^{23}+138345a^{24}+147722a^{25}+154297a^{26}\\ &+157689a^{27}+157689a^{28}+154297a^{29}+147722a^{30}+138345a^{31}\\ &+126698a^{32}+113430a^{33}+99214a^{34}+84730a^{35}+70595a^{36}+57327a^{37}\\ &+45317a^{38}+34830a^{39}+25979a^{40}+18769a^{41}+13104a^{42}+8817a^{43}\\ &+5693a^{44}+3517a^{45}+2063a^{46}+1143a^{47}+594a^{48}+285a^{49}+125a^{50}\\ &+49a^{51}+17a^{52}+4a^{53}+a^{55}. \end{aligned}\]
\emph{Generating Function for covariants, reduced form},

Denominator:
\[\begin{aligned} &(1-a^2)(1-a^3)(1-a^4)(1-a^5)(1-a^6)(1-a^7)(1-a^8)(1-a^9)(1-a^{10})\\ &(1-a^{11})(1-ax^2)(1-ax^4)(1-ax^6)(1-ax^8)(1-ax^{10})(1-ax^{12}). \end{aligned}\]

\NFolio{S3}{490}Numerator:\Fn{In the tabulated numerators, the \emph{minus} sign is placed \emph{over} the number which it affects.}
\Wide{\small}{2pt}{\[
\]} \NFolio{S3}{492}\emph{Generating Function for covariants, representative form},\par\endgroup

Denominator:
\[\begin{aligned} &(1-a^2)(1-a^3)(1-a^4)(1-a^5)(1-a^6)(1-a^7)(1-a^8)(1-a^9)(1-a^{10})\\ &(1-a^{11})(1-a^2x^4)(1-a^2x^8)(1-a^2x^{12})(1-a^2x^{16})(1-a^2x^{20})(1-ax^{12}). \end{aligned}\]

\begingroup\predisplaypenalty=10000 Numerator:
\Wide{\small}{2pt}{\[%
\]}\par\endgroup

\NFolio{S3}{496}\Head{\emph{Table of Groundforms.}}
\begingroup\predisplaypenalty=10000\noindent \Wide{\footnotesize}{1.7pt}{\[%
\]}\par\endgroup

The total number of groundforms (counting in the absolute constant and the quantic itself) is 949.

\ShortRule
The manuscript sheets containing the original calculations from which the preceding tables have been constructed (as is the case also with the calculations connected with all the similar tables which have appeared in this journal) are deposited in the iron safe of the Johns Hopkins University, Baltimore, where they can be seen and examined, or copied, by any one interested in the subject. From the manifold independent systematic tests\Fn{One of these tests depends upon the following property of the generating function, which has been disclosed by observation, and of which the significance is not yet known. On putting \(a=1\) in the numerator of the generating function, the coefficients of the various powers of \(x\) are integer multiples of the coefficient of \(x^0\). Thus in the case of the duodecimic, the numerator of the reduced form becomes, on putting \(a=1\), \[\begin{aligned} 5663(1+2x^2+x^4-x^6-3x^8-4x^{10}-4x^{12}-2x^{14}+2x^{16}+5x^{18}+6x^{20}+5x^{22}+2x^{24}-2x^{26}-4x^{28}-4x^{30}&\\ -3x^{32}-x^{34}+x^{36}+2x^{38}+x^{40}).& \end{aligned}\] \NPar Thus the numerical divisibility of the result of putting \(a=1\) furnishes a test for the sums of the \emph{columns}, while the algebraic divisibility of the result of putting \(x=1\) (see this \emph{Journal}, Vol. \textsc{iii}. p. 151) tests the sums of the \emph{rows}; and the satisfaction of both tests makes the correctness of the result practically certain.} \NFolio{S3}{497}to which the work has been subjected, Mr Franklin estimates that the chance is far more than a million to one that the generating functions for the twelfthic as calculated do not contain a single numerical error. The highest order of any ground-covariant to the twelfthic it will be seen is 34, which is the superior limit of order given by M. Camille Jordan's formula for the ground-covariants to a system of an indefinite number of simultaneous binary forms of each of which the order is 12 or less: M. Jordan's “superior limit” in fact in this as in all the other calculated cases, being actually attained by one (and only one) ground-covariant to a single form\Fn{It is also particularly noticeable that the number of the successively positive and negative blocks in the table follows the law observed in the inferior cases, namely, for Quantics of orders 3 and 4 there is a single block, for Quantics of orders 5 and 6 two blocks, for order 8 three blocks, and for orders 9 and 10 four blocks, there being five distinct blocks alternately positive and negative in the instance before us of the Quantic of order 12.}. It will also be noticed that for all orders of the primitive which have been calculated, namely, from 3 to 12 (with 11 omitted), the degree of the covariant of highest order is either 3 or 4. Looking at single quantics of the even orders 6, 8, 10, 12, it will be observed that the maximum order of their ground-covariants for any degree (from and after the 4th degree) diminishes, or, to speak more strictly, never increases as the degree increases. As regards quantics of the odd orders 5, 7, 9, the same rule applies for the maximum order of their groundforms of even degrees; and in respect to their groundforms of odd degrees, the maximum order from and after the 3rd degree diminishes or remains stationary as the degree increases. Also (alike for quantics of odd or even order) when (beginning with the 3rd degree) in passing from an odd to the next even or from an even to the next odd degree of the groundforms, an increase in the maximum order takes place, it is only to the extent of a single unit. These facts, which constitute a sort of \emph{law of shrinkage}, assume practical importance when the successive tables of groundforms are compared together, with a view to track the ground-differentiants (or, in Mr Cayley's language, the ground-seminvariants or \emph{sources} of covariants), as the order of the primitive quantic is increased. Some of these ground-sources retain their irreducible character permanently, others only up to a particular limit of order in the primitive. The former may be regarded as the irreducible differentiants to a quantic of an infinite order: such for instance are all the differentiants of the second and third degree. But when we consider differentiants of the 4th degree this is no longer true. Thus we have the well-known example of the discriminant to \((a,\penalty300  b,\penalty300  c,\penalty300  d\Qbr x,\penalty300  y)^3\), namely, \(a^2d^2+4ac^3+4df^3\Sic{463}-3b^2c^2-6abcd\), which is irreducible for this quantic, but for the quantic \((a,\penalty300  b,\penalty300  c,\penalty300  d,\penalty300  e\Qbr x,\penalty300  y)^4\) remains, it is obvious, a differentiant, but no longer a ground-differentiant, being expressible under the form of the difference of two products of lower differentiants, namely, as
\[(ac-b^2)(ae-4bd+3c^2)-a\begin{vmatrix} a & b & c \\ b & c & d \\ c & d & e \end{vmatrix}\]

\NFolio{S3}{498}Suppose a differentiant to be the source of a covariant of the deg-order \(j.\epsilon\) considered as belonging to the quantic \((a_0,\penalty300  a_1,\penalty300  \ldots a_i\Qbr x,\penalty300  y)^i\); then it is easily seen that it will be the source of a covariant of the deg-order \(j.j+\epsilon\) in respect to the quantic \((a_0,\penalty300  a_1,\penalty300  \ldots a_{i+1}\Qbr x,\penalty300  y)^{i+1}\). We can, therefore, in many cases by a mere inspection of successive tables of groundforms eliminate some at least of the transient ground-differentiants: that is, wherever there are \(K\) groundforms of deg-order \(j.\epsilon\) to a quantic of the order \(i\), but only \(K-\Delta\) of the deg-order \(j.\epsilon+\lambda j\) to the quantic of the order \(i+\lambda\), we know that at least \(\Delta\) of the sources to the \(K\) groundforms, that is, \(\Delta\) ground-differentiants of degree \(j\) and weight \(\frac{1}{2}(ij-\epsilon)\) are only transiently irreducible. Thus, for example, the table of groundforms for the quintic exhibits a groundform of deg-order \(4.4\), that is, of deg-weight \(4.8\); but the table of groundforms for the sextic contains no groundform of the same deg-weight, that is, of deg-order \(4.8\). Hence the differentiant of deg-weight \(4.8\), although irreducible when regarded as a function of 6 letters (the number of letters which actually appear in it), is reducible when regarded as a function potentially of 7 or more.

So, again, for a like reason, the ground-differentiants of 5\Sic{464} letters, of deg-orders (in respect to the quintic) \(5.1\) and \(5.7\), that is, of deg-weights \(5.12\), \(5.9\), are only transiently irreducible; and, what is very interesting, it will be seen at a glance (and here the law of shrinkage makes its importance felt) that the sources of all the groundforms to a quintic of a higher order\Sic{465} than the 5th are only transitory (or provisional, so to say) ground-differentiants. So in like manner it will be recognized by comparing the tables of groundforms for the seventhic and eighthic, that of the 9 ground-sources of the degree 6 to the former, only two \emph{can be} permanent, namely, one of the weight \(\frac{1}{2}(6.7-2)\) and one of the weight \(\frac{1}{2}(6.7-4)\), that is, of the deg-weights \(6.20\) and \(6.19\) respectively: all the others becoming resoluble when an additional letter is introduced into the quantic. Moreover, as the table for the eighthic contains no groundforms of deg-order \(7.8\), we see from the law of shrinkage that there can be no ground-source to the seventhic of a higher than the 6th degree which is permanently irreducible\Fn{For the 6th degree it will at once be seen that there can be no permanent differentiant to the seventhic except one of the 2nd and one of the 4th order.}.

A systematic weeding out of the transitory ground-sources from the published tables, which cannot in all cases for groundforms of earlier degrees be effected completely without an examination of a more searching kind than that illustrated by the above examples, must be reserved for a future occasion---after I shall have completed, as I hope soon to do, the study of a subject of higher interest and more pressing importance, which has for its object to determine not only the groundforms so called, but also the ground-syzygants, the ground-counter-syzygants, \&c., of quantics from their \NFolio{S3}{499}generating functions by a purely arithmetical process, which I believe to be already substantially in my possession.

As the first fruits of this method, I may state that the invariantive ground-syzygants (or, if the expression is preferred, fundamental syzygies) to the octavian quantic \((x, y)^8\) are 5 in number, and of the degrees 16, 17, 18, 19, 20 respectively in the coefficients. As regards the ground-syzygants (invariantive and covariantive) of the quintic, my method furnishes the same list as that given in Professor Cayley's \emph{Tenth Memoir on Quantics}. Their deg-orders may be found as follows.

By the supernumerary ground-types understand the deg-orders of the ground-covariants exclusive of those represented by the factors which appear in the denominator of the representative generating function\Fn{In such denominator the number of factors for a Quantic of any odd order \(2i-1\) is \(3i-3\), and for any even order \(2i\) is \(3i-2\) (\(i\) in each case being supposed greater than unity).}, which are therefore \(23-6\), that is, 17 in number. Let these types be added each to itself and every other, thus giving rise to \(\frac{17.18}{2}\) types: out of these sums strike out the types
\[8.4\quad 9.5\quad 10.2\quad 10.4\quad 11.3\quad 12.2\quad 14.4\quad 16.2\]
and replace them by
\[13.5\quad 14.6\quad 15.3\quad 15.5\quad 16.4\quad 17.3\quad 19.5\quad 21.3\]

The 153 types thus formed, together with the types, 26 in number, furnished by the negative terms in the numerator to the generating function (see this \emph{Journal}, vol. \textsc{ii}. p. 224), 179 in all, will be the deg-orders of the fundamental syzygants. Mr Cayley founds this rule on his theory of the so-called Real Generating Function, which essentially consists in what may be termed the Dialytic Presentation of the Representative G. F. for the Quintic---namely as a sum of 26 pairs, each pair containing one positive and one negative term of the numerator divided by the denominator, so selected for conjunction that the developed expression of each pair shall be seen to be omni-positive by an obvious dialytic process.

The method followed by the eminent author in singling out the fundamental syzygants does not appear (as far as I can make out) to be explicitly stated in his memoir. The dialytic form (supposing, as is probably the case, it always exists for \emph{finite} representative generating functions) is not easy to arrive at: a serious additional obstacle to the use of the dialytic method would arise in the case where (as for the seventhic) the numerator of the representative form becomes an infinite series. The method I employ does not require the use of the dialytic method, nor even of the \emph{representative} form of the G. F., although the practical process is much simplified by the use of the representative form when it has a finite numerator. The result \NFolio{S3}{500}I obtain for the fundamental syzygants of the sextic is as follows: Take the 19 supernumerary ground-types (see vol. \textsc{ii}. p. 225), and add them each to each and to every other, as in the preceding case. Then strike out of the sums so formed the types of the deg-orders \(6.4\), \(9.6\), \(8.4\), \(11.6\), \(10.4\), \(7.8\), \(8.6\), \(11.4\), as well as one of the two sums \(13.4\) obtained from the addition of \(5.2\) and \(8.2\) or of \(3.2\) and \(10.2\) and replace the nine types so omitted by the eight types \(12.8\), \(14.8\), \(13.6\), \(15.6\), \(10.10\), \(11.8\), \(14.6\), \(16.6\). There will thus arise \(19.\frac{20}{2}-9+8\), or 189 types: to these adjoin the 29 types given by the negative terms in the numerator of the Rep. G. F.: the total number of types \(189+29\) or 218 so obtained will be the deg-orders of the complete system of fundamental syzygants to the sextic. The two types of the deg-order \(6.6\) which appear among the supernumerary types, it will of course be understood, are to be treated as distinct types in forming the binary sums. It is just barely possible (but I think very unlikely) that I may have committed some oversight in the table of replacement in the above calculation, and that the true number of ground-syzygies may be \(19.\frac{18}{2}\Sic{466}+29\) or 219 instead of 218\Fn{Nine binary sums of types are omitted, and are replaced by only eight other combinations. This is analogous to the loss of a unit in counting the irreducible syzygies to the invariants of an eighthic. The \emph{supernumerary} invariants in this case are 3 in number; of degrees 8, 9, 10 respectively. Their binary combinations would give 6, but the true number of irreducible syzygies is only 5.}.

I subjoin a brief \emph{aperçu} of the general theory.

A generating function (whatever its subject-matter) developed in a series consists of facients and coefficients, where any facient is a product of a finite set of letters each raised to a certain power. The totality of the exponents expressing these powers may be termed the type of the facient. In the generating functions to be referred to hereinunder, the letters employed are just as many in number as there are quantics in the system to be considered: namely, one letter corresponds to each quantic.

A generating function proper (with reference to the present theory) is defined to be one that is or can be developed into a series of facients whose coefficients and whose types are omni-positive integers, and where each such numerical coefficient is the number of linearly independent invariants whose degrees in the coefficients of the several quantics of the system are identical with the indices of the corresponding letters in the facient to which that numerical coefficient is attached\Fn{I speak designedly (for greater facility of expression) of invariants only, which can be done for binary quantics without any loss of generality, inasmuch as covariants may be regarded as invariants of a given system of quantics with a linear quantic superadded.}. The type of the facient may be also styled the type of the connoted invariants. A binomial expression consisting \NFolio{S3}{501}of unity followed by a facient and separated from it by the negative sign may be termed a \emph{generator}\Fn{If \(a\), \(b\), \(c\), \(\ldots\) are facients, \(1-a^{\alpha}b^{\beta}c^{\gamma}\ldots\) is a \emph{generator}, and \(\alpha\), \(\beta\), \(\gamma\ldots\) (taken in a definite order) is its \emph{type}.}.

A proper generating function to a system of quantics may always by known methods (see this \emph{Journal}, vol. \textsc{iii}. p. 133) be expressed by a fraction whose numerator is a finite series of facients with numerical coefficients and its denominator a finite product of generators.

It may also be expressed (according to a definite process), and in one way only, by a fraction whose numerator and denominator alike consist of a finite or infinite (except in a few trivial cases, an infinite) product of generators\Fn{For instance let \(G\) be the generating function proper to the invariants of an eighthic. \NPar Then \[\begin{aligned} G&=\frac{1+a^8+a^9+a^{10}+a^{18}}{(1-a^2)(1-a^3)(1-a^4)(1-a^5)(1-a^6)(1-a^7)}\\ &=[(1-a^2)(1-a^3)(1-a^4)(1-a^5)(1-a^6)(1-a^7)(1-a^8)(1-a^9)(1-a^{10})]^{-1}\\ &.\,(1-a^{16})(1-a^{17})(1-a^{18})(1-a^{19})(1-a^{20})\\ &.\,[(1-a^{25})(1-a^{26})(1-a^{27})(1-a^{28})(1-a^{29})]^{-1}\\ &.\,(1-a^{33})(1-a^{34})(1-a^{35})^2(1-a^{36})^2(1-a^{37})^2(1-a^{38})(1-a^{39})\\ &.\,[(1-a^{41})(1-a^{42})^2(1-a^{43})^3(1-a^{44})^4(1-a^{45})^4(1-a^{46})^4(1-a^{47})^3(1-a^{48})^2]^{-1}\\ &.\,\ldots \end{aligned}\]}.

A finite product of generators (or powers of generators) may be termed a generator-group.

For greater uniformity of statement in regard to what follows, let us agree to understand by a syzygant of the grade zero, an irreducible invariant. Then the two infinite products above referred to (whose ratio is algebraically equal to the generating function) may each be resolved into a product (usually infinite) of collect-groups, such that the totality of the types of the 1st, 2nd, \(\ldots\) \(i\)th groups of the denominator shall respectively represent the totality of the types of irreducible syzygants of the grades 0, 2, \(\ldots\) \((2i-2)\) and the totality of the types of the 1st, 2nd, \(\ldots\) \(i\)th groups of the numerator the totality of the types of irreducible syzygants of the grades 1, 3, 5, \(\ldots\) \((2i-1)\), so that each group may be said to be related to or to represent a complete system of irreducible syzygants of a certain grade (invariants being regarded as zero-graded syzygants)---that is to say, as many times as any generator is repeated in a group so many (and no more) irreducible syzygants of that type will there be of the corresponding grade.

Let \(G\) be a proper generating function to a system of quantics, \(\Gamma_0\), \(\Gamma_1\), \(\Gamma_2\ldots\) generator-groups such that
\[G=\frac{1.\Gamma_1.\Gamma_3.\Gamma_5\ldots}{\Gamma_0.\Gamma_2.\Gamma_4.\Gamma_6\ldots};\]
then, as suggested to me by Mr Franklin, in order that the \(\Gamma\) series may be \NFolio{S3}{502}representative of complete systems of irreducible syzygants of the successive grades, it is \emph{necessary} that \(\frac{1}{\Gamma_0}-G\); \(\frac{\Gamma_1}{\Gamma_0}-G\); \(\frac{\Gamma_1\Gamma_3}{\Gamma_0}\Sic{467}-G\); \(\frac{\Gamma_1\Gamma_3}{\Gamma_0\Gamma_2}-G\); \(\ldots\) shall, when developed in series of facients with omni-positive indices, be alternately omni-positive and omni-negative. But the existence of these inequalities, although a \emph{necessary}, is not a \emph{sufficient} condition in order that the \(\Gamma\)'s shall be so representative; for example, \(\Gamma_0.\Gamma_2\) and \(\Gamma_1.\Gamma_3\) might evidently be regarded as single groups and the inequalities would still be satisfied; but suppose we further limit the \(\Gamma\)'s in succession by the following rule, namely, that on withdrawing any one of the generator-factors from \(\Gamma_0\) and calling \(\Gamma_0'\) the group so reduced \(\frac{1}{\Gamma_0'}-G\) is no longer omni-positive, this will serve to define \(\Gamma_0\) absolutely; \(\Gamma_0\) being so determined, \(\Gamma_1\) may in like manner be limited by the condition that its quotient by any one of its generators being called \(\Gamma_1\Sic{468}\), \(\frac{\Gamma_1'}{\Gamma_0}-G\) shall be no longer omni-negative; then \(\Gamma_1\) is accurately determined, and, proceeding in like manner with each group in succession, the whole system of groups becomes exactly defined, and thus we obtain the necessary and sufficient condition of group-representation.

Calling
\[\frac{1}{\Gamma_0}, \frac{\Gamma_1}{\Gamma_0}, \frac{\Gamma_1\Gamma_3}{\Gamma_0}\Sic{469}, \frac{\Gamma_1\Gamma_3}{\Gamma_0\Gamma_2}, \ldots \nu_0, \nu_1, \nu_2, \nu_3\ldots\]
respectively, the \(\nu\) series of quantities stand to \(G\) in somewhat the same relation as the complete quotients of a continued fraction to its complete value. Observe that \(\nu_0-1\), \(\nu_1-1\), \(\nu_2-1\), \(\ldots\) each vanish when the variables in \(G\) are each zero, and become infinite when the variables in \(G\) are each unity.

When each such variable has any value intermediate between 0 and 1, I think it almost certain that no two of the \(\nu\)'s can become equal, so that for all values of the variables inside those limits the parabolic lines or surfaces or hyper-surfaces, \&c., represented (after introducing a new variable \(\omega\)) by the equations \(\omega-\nu_0=0\), \(\omega-\nu_1=0\), \(\omega-\nu_2=0\), \(\ldots\) (which coincide for the limiting values of the original variables at the origin and at a point at infinity) will never intersect, so that within the prescribed limits \(\nu_0-\nu_2\), \(\nu_2-\nu_4\), \(\nu_4-\nu_6\), \(\ldots\) will be always positive and \(\nu_1-\nu_3\), \(\nu_3-\nu_5\), \(\ldots\) will be always negative, the limited boundaries represented by
\[\omega-G,\quad \omega-\nu_0,\quad \omega-\nu_2,\quad \omega-\nu_4, \ldots\]
being each external to the one that precedes it on one side of \(\omega-G\), and
\[\omega-G,\quad \omega-\nu_1,\quad \omega-\nu_3,\quad \omega-\nu_5, \ldots\]
following the same law on the other side. It is possible, moreover, that a more stringent condition than the above may be verified, namely, that
\[\begin{aligned} &\nu_0-G\Sic{470},\quad \nu_2-\nu_0,\quad \nu_4-\nu_2\ldots\\ &G-\nu_1,\quad \nu_1-\nu_3,\quad \nu_3-\nu_5\ldots \end{aligned}\] \NFolio{S3}{503}may each be developable into omni-negative functions, and again (to complete the analogy with the parallel theory of continued fractions or converging continued products) that
\[\nu_0-G,\quad G-\nu_1,\quad \nu_2-G,\quad G-\nu_3,\quad \nu_4-G, \ldots\]
shall form a single series of continually decreasing quantities, or even in their developed state, of functions in which the corresponding coefficients to each facient form a continually decreasing (or, at least, never-increasing) series of numbers. Then in the case of a single quantic, within the limits defined by the facient \(a\) being 0 and 1 the curves \(\omega-\nu_1\), \(\omega-\nu_3\), \(\ldots\) \(\omega-G\), \(\ldots\) \(\omega-\nu_2\), \(\omega-\nu_0\), will form an infinite series of loops having one common asymptote and one common point of intersection, and except at that one point keeping clear of each other.

I annex tables (pp.) of the fundamental syzygants\Fn{N.B.---A syzygant to a Quantic is a rational integer function of its in- or- covariants which, expressed as a function of the coefficients, vanishes identically, but we may still understand its “degree in the coefficients” to mean the degree of any one of the terms of which it is the sum.} or (if one pleases so to say) irreducible syzygies for the quintic and sextic, rendered more complete by inserting entries corresponding to the fundamental in- and- covariants. The positive integers correspond to these latter, the negative integers (the negative sign being set over the figure) to the irreducible syzygants. Thus, for example, in the table to the sextic the positive integer 2 found in the 6th line and 6th column, indicates that there are 2 ground-covariants of deg-order \(6.6\). The negative integer \(\bar{7}\) found in the 12th line and 12th column indicates that there are 7 irreducible syzygies of deg-order \(12.12\)\Fn{If \(j\) or \(e\) exceed the highest degree or order respectively found in any table, or, if without that being the case there is a blank space in the \(j\)th line and \(e\)th column of the table, the meaning is that there is no irreducible groundform or syzygy of the deg-order \(j.e\). In the tables exhibited it will be seen that the deg-order \(j'.e'\) of each syzygant is superior to the deg-order \(j.e\) of every groundform: that is, the differences \(j'-j\), \(e'-e\) are neither of them less and one of them is greater than zero. The same is true for all quantics which have a finite Rep. G. F., but not necessarily and probably never actually so in other cases; thus, for example, to the seventhic belongs an irreducible invariant of degree 22 and an irreducible syzygy of degree 20, so that here the \(j'.e'\) \((20.0)\) is inferior to the \(j.e\) \((22.0)\). The fact of every \(j'.e'\) being superior to the \(j.e\) can be expressed by saying that the invariantive\Sic{471} syzygetic portions of a Rep. G. F. table are not intermingled but lie totally apart and may be divided from each other by a single continuous cut.}. The negative sign is appropriate, inasmuch as every independent syzygy of any deg-order lowers by a unit the number of linearly independent in- or- covariants of that deg-order that can be produced out of the inferior groundforms, so that syzygants may be regarded as negative existences in regard to groundforms: carrying on the same idea, counter-syzygants might be numbered by integers carrying two negative signs contradicting each other, and so on indefinitely.

\NFolio{S3}{504}The method of partitions or generating functions, which leads to these surprising constructions, looks at invariants and their connexions solely with regard to their deg-order or type without taking any account of their content; in other words it deals only with the \emph{idea} or \emph{notion} of these beings and their relations, and may therefore, I think, suitably be termed the Idealistic method\Fn{My proof in the \emph{Phil. Trans.}, founded on the canonical form of the Quintic, of its 4th, 8th, 12th and 18th-degreed invariants forming a complete system, the late Mr Boole's discovery of the cubinvariant to the Quartic, the various disproofs in the \emph{Comptes Rendus} and in this \emph{Journal} of the existence of supposed groundforms, are all exemplifications of the Realistic point of view. The Symbolic lies between this and the Idealistic aspect of the subject, in so far as the operations by which invariants are engendered constitute a new and so to say finer subject-matter, capable of being itself operated upon in all respects like ordinary algebraical substance. In Professor Cayley's \emph{Tenth Memoir on Quantics} there is a sort of half return from the Idealistic to the Realistic view---a kind of substantiality being attributed to the groundforms themselves as primary elements in the study of their syzygetic interconnections. It may be well to notice, for the benefit of the readers of that memoir (\emph{Phil. Trans.} 1878), that in the Representative Form given at p. 657 two terms are omitted by an oversight, namely, \(-a^{17}x^4\) and \(a^3x^{12}\). I need hardly add (since the publication of my tables in this \emph{Journal}), with reference to a doubt expressed by Prof. Cayley (\emph{loc. cit.}), that I \emph{had} obtained the form referred to in the paragraph following the R. G. F. in question, though \emph{not} by dividing out the common factors from the numerator and denominator of the R. G. F.; on the contrary, the N. G. F. is first obtained from the generating function in its crude form (which if left in that form would lead to a bivergent series), and then the R. G. F. is obtained from this, through multiplying its numerator and denominator by the factors needed to render the denominator a product of representative groundforms. \NPar The Symbolic and the Idealistic (which I formerly called the fatalistic or peprotic) method alike, as far as is known, owe their conception to the same (unnecessary to be named) acute and capacious intellect. Whether very much that is essential remains to be added to the great discoveries of Gordan and Jordan in the direction of the former may reasonably be doubted, but no such misgiving can be entertained with respect to the latter, which already has given rise to many more questions than it has settled (of a kind, too, of which a solution sooner or later may reasonably be anticipated).}. I cannot see the faintest possibility of the symbolic method serving to determine a complete system of syzygies in any but the trivial cases of quantics of the 3rd or 4th order---the only cases where the infinite procession of beings (syzygants, counter-syzygants, anti-counter-syzygants, \&c.), rising out of each other, comes to a stop---there being for those cases no procession after the 1st step, as is also true of invariants (as distinguished from covariants) for quantics of the 6th order. This is how it came to pass in the infancy of the theory that the number of ground-covariants was supposed to become infinite for quantics beyond the fourth and their ground-invariants for quantics beyond the 6th order.

I think it may be interesting to some of the readers of the \emph{Journal} to be put in possession of the complete system of irreducible syzygies to a system of two or more quantics, and I select as an easy example the case of a combined quadratic and cubic, reserving the other combinations of which the groundform tables have been published for a subsequent number of the \emph{Journal}. The supernumerary groundforms for the quadri-cubic system (see \NFolio{S3}{505}this \emph{Journal}, vol. \textsc{ii}. pp. 295, 296), are of the deg-deg-orders \(3.4.0\), \(1.1.1\), \(2.1.1\), \(1.3.1\), \(2.3.1\), \(1.2.2\), \(1.1.3\), \(0.3.3\), where the first and second numbers express the degrees in the coefficients of the quadric and cubic respectively, and the last number expresses the order in the variables. Adding each of these triads to itself and every other, rejecting the combinations \(2.2.2\), \(3.2.2\), \(2.4.2\), which appear in the numerator of the G. F. (and arise from the additions \(1.1.1+1.1.1\), \(1.1.1+2.1.1\), \(1.1.1+1.3.1\)), replacing them by the higher combinations \(1.1.1+1.1.1+1.1.1\), \(1.1.1+1.1.1+2.1.1\), \(1.1.1+1.1.1+1.3.1\), that is, \(3.3.3\), \(4.3.3\), \(3.5.3\), and adding in the 12 types furnished by the negative terms in the numerator of the G. F., the totality of the irreducible syzygies (48 in number) to the binary quadri-cubic system is arrived at and exhibited in the annexed table, in which the exponents attached to any type signify the number of irreducible syzygies of the corresponding deg-deg-order.

\Head{\emph{Table of Irreducible Syzygies to the Quadri-cubic System.}}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{ccccccc} 6.8.0, & 4.5.1, & 4.7.1, & 5.5.1, & 5.7.1, & 2.6.2, & (3.4.2)^2, \\ (3.6.2)^2, & 4.2.2, & (4.4.2)^2, & (4.6.2)^2, & 1.5.3, & 2.3.3, & (2.6.3)^2, \\ (3.3.3)^2, & (3.5.3)^2, & 3.6.3, & 3.7.3, & 4.3.3, & 4.5.3, & 1.4.4, \\ 1.6.4, & 2.2.4, & (2.4.4)^4, & 2.6.4, & 3.2.4, & 3.4.4, & 3.6.4, \\ (1.5.5)^2, & 2.3.5, & 2.5.5, & 3.5.5, & 0.6.6, & 1.3.6, & 1.4.6, \\ 2.2.6, & 4.7.6, & & & & & \end{array}\]
there being thus one irreducible invariantive syzygy and 4, 10, 12, 11, 5, 5 covariantive syzygies of orders 1, 2, 3, 4, 5, 6 respectively.\par\endgroup

It may be worth while just to notice that the types to the complete system of irreducible syzygies to a simultaneous linear and quartic form will consist simply of the sums of the 13 supernumerary types, (\emph{A. M. J.} vol. \textsc{ii}. p. 295), \(6.3.0\), \(3.1.1\), \(3.2.1\), \(5.3.1\), \(2.1.2\), \(2.2.2\), \(4.3.2\), \(1.1.3\), \(1.2.3\), \(3.3.3\), \(2.3.4\), \(1.3.5\), \(0.3.6\), added each to itself and every other, together with the 14 types taken from the negative terms in the numerator of the G. F., namely, \(7.3.1\), \(6.3.2\), \(5.3.3\), \(4.3.4\), \(6.4.4\), \(6.5.4\), \(3.3.5\), \(5.4.5\), \(5.5.5\), \(2.3.6\), \(4.4.6\), \(4.5.6\), \(1.3.7\), \(7.6.7\), making \(\frac{13.14}{2}+14\), that is, 105 in all. In this instance there is no rejection or substitution of sums called for.

A word or two seems necessary to leave unambiguous the meaning of the term syzygants of any specified grade in what precedes.

In- or- covariants may be termed syzygants of grade zero (as already stated). Syzygants of the first grade are defined to be rational integer

\NFolio{S3}{506}\Center{\textsc{Order in the Variables.}}
\begingroup\predisplaypenalty=10000\noindent \Wide{\fontsize{8}{10}\selectfont}{1.7pt}{\[
\]}\par\endgroup

\Center{\textsc{Order in the Variables.}}
\NFolio{S3}{507}\Center{\textsc{Order in the Variables.}}
\begingroup\predisplaypenalty=10000\noindent \Wide{\footnotesize}{2.6pt}{\[%
\]}\par\endgroup

\Center{\textsc{Order in the Variables.}}
\noindent \NFolio{S3}{508}functions of those of grade zero which vanish when the latter are expressed in terms of the original coefficients. It is not \emph{necessary} to define \emph{these} syzygants as functions of \emph{irreducible} ones of grade zero (which vanish under the condition aforesaid), because every in- or- covariant is a rational integer function of the irreducible in- or- covariants. But when we come to syzygants of the second grade (since those of the first grade are not necessarily functions of the irreducible ones of that grade, but may be so of the in- or- covariants as well), it becomes necessary to define syzygants of the second grade (\emph{aliter} counter-syzygants) as rational integer functions of \emph{irreducible} ones of the first grade which vanish when they are expressed in terms of the quantities (here the in- or- covariants) which immediately precede them in the scale of generation. And so, in general, following out the defining process step by step, by a syzygant of the \((i+1)\)th grade for the purpose of this theory, is to be understood a rational integer function of the \emph{irreducible} ones of the \(i\)th grade which vanishes when these latter are expressed in terms of those of the grade \(i-1\). Such at least is my present impression; but, supposing that I am labouring under a misconception on this point, it will in nowise affect the validity of the theory in what regards the computation of the irreducible in- or- covariants and the syzygants of the first grade.

\UnitStart{60}{PAPER 60}{60. A Demonstration of the Impossibility of the Binary Octavic Possessing any Groundform of Deg-Order 10.4}
\NFolio{S3}{509}\PaperTitle{A Demonstration of the Impossibility of the Binary Octavic Possessing any Groundform of Deg-Order 10.4}
\SourceLine{\emph{American Journal of Mathematics}, \textsc{iv}. (1881), pp. 62--84.}
\textsc{Dr von Gall} has rendered an inestimable service to algebraical science by working out, according to Gordan's method, the complete system of groundforms to the octavian binary quantic \([(x, y)^8]\). His results, published in the \emph{Mathematische Annalen}, were at first widely discordant from those which have appeared in this \emph{Journal}, but eventually have been brought by their author into perfect agreement with them, with the sole exception that his table includes a covariant of \emph{deg-order} \(10.4\), not included in my list, which he states that he has not been able to decompose: it is the object of the present communication to bring the two tables into exact accord by demonstrating that no irreducible covariant to \((x, y)^8\) of that deg-order can exist. The total number of covariants of deg-order \(10.4\) obtained by multiplying together the irreducible covariants of an inferior deg-order (which appear equally in von Gall's table and in my own, and whose existence therefore may be taken for granted\Fn{As I have elsewhere remarked, since no groundforms can exist exterior to the tables furnished by Gordan's method, and no reducible forms can be contained in the tables furnished by the English method, it follows, even without assuming the truth of the fundamental postulate, that wherever the tables furnished by the two methods accord, they must, of logical necessity, be correct, \emph{mere errors of calculation excepted}.}) will be seen to be 32, which is the number of linearly independent covariants of that deg-order given by Cayley's law,; hence, by the fundamental postulate, the 32 compounds in question must not be supposed subject to any linear relation, so that, according to that postulate, there exists no groundform of the deg-order in question; but my object is to use this instance as another exemplification of the validity of that same very reasonable postulate---as I have done on the three former occasions where the tables of Clebsch, Gordan and Gundelfinger comprised groundforms extraneous to the tables obtained by me on the assumption of its truth; the proof, however, on the present occasion, is much lengthier than any that has ever hitherto been employed, and involves arithmetical computations of considerable prolixity, \NFolio{S3}{510}all necessity for which I had, in previous cases, been able to evade. It is, I may add, only after repeated trials and discomfitures, that I have succeeded at length in devising a special method adequate to prove the important point at issue.

The irreducible invariants and covariants of deg-order \emph{inferior} to \(10.4\), (that is, whose degree in the coefficients and whose order in the variables are not each as great as 10 and 4 respectively), and which also can enter as factors of a covariant of deg-order \(10.4\) (this excludes the necessity of considering invariants of degrees 9 or 10) are as follows: the invariants are of degrees 2, 3, 4, 5, 6, 7, 8, one of each degree; the covariants are one of deg-orders \(5.2\), \(2.4\), \(3.4\) respectively, and two of deg-orders \(4.4\), \(5.4\), \(6.4\), \(7.4\), \(8.4\) respectively. We may denote the invariants by \(2.0\), \(3.0\), \(4.0\), \(5.0\), \(6.0\), \(7.0\), \(8.0\), and the covariants by \(5.2\), \(2.4\), \(3.4\), \(4.4\), \(4.4\ast\), \(5.4\), \(5.4\ast\), \(6.4\), \(6.4\ast\), \(7.4\), \(7.4\ast\), \(8.4\), \(8.4\ast\), and it is an easy arithmetical calculation to show (see \emph{Comptes Rendus}, July 25, 1881) that there are (as already stated) 32 different ways in which these duads, by their combination, can give rise to the duad \(10.4\). Out of these 32 it is important, with a view to what follows, to isolate those in which neither \(2.0\) nor \(3.0\) appears; their number will easily be seen to be 10, as shown in the scheme below---
\[\begin{array}{lllll} 4.0+6.4 & 4.0+6.4\ast & 4.0+4.0+2.4 & 5.0+5.4 & 5.0+5.4\ast \\ 6.0+4.4 & 6.0+4.4\ast & 7.0+3.4 & 8.0+2.4 & 5.2+5.2. \end{array}\]
What I have to prove is, that no equation \(\Omega=0\) exists, where \(\Omega\) is a linear function of the 32 products in question, connected by numerical coefficients. Suppose it can be shown that \(\Omega\) does not contain any of the 10 functions above indicated. Then \(\Omega\) is either of the form \((2.0)U\) or \((3.0)V\), or is a linear function of \((2.0)U\) and \((3.0)V\). In the former two cases we should obtain \(U=0\) or \(V=0\) respectively; and in the third case the equation \(\lambda(2.0)U+\mu(3.0)V=0\), since \(2.0\) and \(3.0\) have no common factor, implies the existence of an integral equation \(\lambda\frac{U}{(3.0)}+\mu\frac{V}{(2.0)}=0\). Hence, in the three cases supposed, there would exist a syzygy of the deg-order \(8.4\), \(7.4\), \(5.4\) respectively between composite covariants of the inferior deg-orders; but if this were so, the number of irreducible covariants of one or another of these deg-orders would not be what it is at present, but, in order to satisfy Cayley's law, would have to be increased by a unit: or, in other words, results obtained by my method and coincident with those resulting, or capable of resulting, from the German method, would be erroneous, which never can be the case\Fn{Towards the end of this paper I establish the same conclusion by a more direct method, in which nothing extraneous to Dr von Gall's own table is assumed, except the one fact of the linearly independent covariants of deg-order \(10.4\) being 32 in number.}. Hence, the non-existence of \(\Omega=0\) will be demonstrated if it can be shown that, for some particular form of the general primitive \((x, y)^8\) \NFolio{S3}{511}which causes the invariants of the second and third degrees each to vanish, the particular values then assumed by the 10 compounds which remain in \(\Omega\) are not subject to any linear relation. Of course the converse would not be true; the fact of the existence of a syzygy between these 10, or even between the whole 32 compounds for a special form of the primitive, would not establish the existence of a syzygy between them in the general case.

The great practical gain of making the first two invariants vanish is that it leads to a computation in which only 10 instead of 32 linear functions have to be handled---but it is not possible \emph{à priori} before the calculations have been gone through, to feel at all assured that the particular form assumed may not be such as to lead only to nugatory results. Such happily, however, turns out not to be the case with the form I am about to employ which leads to the expression of the 10 compounds as homogeneous linear functions of 11 arguments\Fn{One of these arguments is itself a linear function of 3 combinations of the coefficients and variables, the total number of such combinations which appear in the 10 compounds being 13.}, giving rise to a rectangular matrix 11 places wide and 10 places deep of which it can be shown that the complete minors (determinants of the 10th order) do not all vanish, so that the 10 functions cannot be subject to any syzygy; and consequently, if \(\Omega=0\) were a really existing syzygy, \(\Omega\) must consist exclusively of 22 terms, every one of which contains one or both of the two first invariants; but this has been shown to be impossible, so that the non-evanescence of the minors referred to at once establishes the non-existence of a syzygy of deg-order \(10.4\), and, therefore, the non-existence of a \emph{groundform of that deg-order}.

I take for the primitive the special form \((0,\penalty300  b,\penalty300  2c,\penalty300  d,\penalty300  0,\penalty300  0,\penalty300  0,\penalty300  0,\penalty300  1\Qbr x,\penalty300  y)^8\), that is to say, \(8bx^7y+56cx^6y^2+56dx^5y^3+y^8\), with the relation \(bd=3c^2\), and proceed to form the required derivatives in conformity with von Gall's scheme of derivation. I use, as the best practical method of obtaining the “alliance” of the \(i\)th order between any two forms \(\phi\), \(\psi\) (of the orders \(\mu\), \(\nu\)) denoted by \((\phi, \psi)_i\), the lineo-linear quadrinvariant (with respect to the variables of emanation) of the \(i\)th emanant of \(\phi\) combined into a system with the \(i\)th emanant of \(\psi\), taking care to reduce the result to the \emph{parenthetical} form \((\ldots\Qbr x, y)^{\mu+\nu-2i}\), containing only integer coefficients free from any common numerical factor. For the sake of brevity, too, I omit in general the symbolical factor containing \((x, y)\): so that \((a_0,\penalty300  a_1,\penalty300  a_2,\penalty300  \ldots,\penalty300  a_i)\) will indicate the same thing as \((a_0,\penalty300  a_1,\penalty300  a_2,\penalty300  \ldots,\penalty300  a_i\Qbr x,\penalty300  y)^i\). I shall adhere, in what follows, to the notation employed by Dr von Gall.

We have then, according to this notation,
\[f=(0, b, 2c, d, 0, 0, 0, 0, 1) \tag{1}\]
\[\begin{aligned} i=(f, f)_4&=(4bx^3y+12cx^2y^2+4dxy^3)y^4-4dx^4(bx^4+8cx^3y+6dx^2y^2)\\ &\quad+3(2cx^4+4dx^3y)^2\\ &=[12c^2-4bd, 16cd, 24d^2, 0, 0, 4b, 12c, 4d, 0][x, y]^8, \end{aligned}\] \NFolio{S3}{512}where the square bracket is employed to signify the same thing as would be indicated by the use of the round clamp, with the exception that the binomial coefficients are suppressed. We have, therefore, introducing the multipliers
\[\frac{14}{1}, \frac{14}{8}, \frac{14}{28}, \frac{14}{56}, \frac{14}{70}, \frac{14}{56}, \frac{14}{28}, \frac{14}{8}, \frac{14}{1},\]
\[i=(0, 28cd, 12d^2, 0, 0, b, 6c, 7d, 0) \tag{2}\]
\[\begin{aligned} k=(f, f)_6&=(2bxy+2cy^2)y^2-10d^2x^4\\ &\equiv(\overline{20}d^2, 0, 0, b, 4c)\FnM{en331} \end{aligned} \tag{3}\]\FnT{en331}{The sign of equivalence (\(\equiv\)) is used in the above and in what follows in the sense of “may be superseded by.”}
\[\begin{aligned} \Delta=(k, k)_2&=\overline{20}d^2x^2(2bxy+4cy^2)-b^2y^4\\ &\equiv(0, 90c^2d, 40cd^2, 0, 3b^2) \end{aligned} \tag{4}\]
\[C=(k, k)_4=20d^2.4c\equiv cd^2 \tag{5}\]
\[\begin{aligned} f_4=(f, k)_4&=4c(4bx^3y+12cx^2y^2+4dxy^3)-4b(bx^4+8cx^3y+6d)x^2y^2\Sic{472}\\ &\quad+\overline{20}d^2y^4\\ &=-4b^2x^4-16bcx^3y+(48c^2-24bd)x^2y^2+16cdxy^3-20d^2y^4\\ &\equiv(b^2, bc, c^2, \overline{cd}, 5d^2) \end{aligned} \tag{6}\]
\[\begin{aligned} f_{k, 2}=(f_4, k)_2&=(b^2x^2+2bcxy+c^2y^2)(2bxy+4cy^2)-2by^2(bcx^2+2c^2xy-cdy^2)\\ &\quad+\overline{20}d^2x^2(c^2x^2-2cdxy+5d^2y^2)\\ &=[\overline{20}c^2d^2, 2b^3+40cd^3, 6b^2c+\overline{100}d^4, 6bc^2, 4c^3+2bcd][x, y]^4\\ &\equiv(\overline{120}c^2d^2, 3b^3+60cd^3, 6b^2c+100\Sic{473}d^4, 9bc^2, 60c^3) \end{aligned} \tag{7}\]
\[\begin{aligned} f_{k, 3}=(f_4, k)_3&=(b^2x+bcy)(bx+4cy)-3by(bcx+c^2y)-\overline{20}d^2x(\overline{cd}x+5d^2y)\\ &=(b^3+\overline{20}cd^3)x^2+(2b^2c+100d^4)xy+bc^2y^2 \end{aligned}\]
\[\begin{aligned} (f_{k, 3})^2&=(b^6+\overline{40}b^3cd^3+400c^2d^6)x^4+(4b^5c\Sic{474}[\overline{80}b^2c^2d^3+200b^3d^4]-4000cd^7)x^3y\\ &\quad+(6b^4c^2+400b^2cd^4-40bc^3d^3+10000d^8)x^2y^2\\ &\quad+(4b^3c^3+200bc^2d^4)xy^3+b^2c^4y^4\\ &=[b^6+\overline{1080}c^7+\overline{400}\Sic{475}c^2d^6, 4b^5c+4680c^6d+\overline{4000}cd^7,\\ &\quad 6b^4c^2+3480c^5d^2+10000d^8, 4b^3c^3+600c^4d^3, b^2c^4][x, y]^4\\ &\equiv(3b^6+\overline{3240}c^7+1200c^2d^6, 3b^5c+3510c^6d+\overline{3000}cd^7,\\ &\quad 3b^4c^2+1740c^5d^2+5000d^8, 3b^3c^3+450c^4d^3, 3b^2c^4) \end{aligned} \tag{8}\]
\[\begin{aligned} (f_{\Delta})=(f, \Delta)_4&=3b^2(4bx^3y+12cx^2y^2+4dxy^3)+6(40cd^2)(2cx^4+4dx^3y)\\ &\quad-120bd^2(dx^4)\\ &=[480c^2d^2-120bd^3, 12b^3+960cd^3, 36b^2c, 12b^2d, 0][x, y]^4\\ &\equiv(40c^2d^2, b^3+80cd^3, 2b^2c, 3bc^2, 0) \end{aligned} \tag{9}\]
\[\begin{aligned} i_{\Delta}=(i, \Delta)_4&=-120bd^2(6bx^2y^2+24cxy^3+7dy^4)\\ &\quad+240cd^2(12d^2x^4+4bxy^3+6cy^4)+3b^2(112cdx^3y+72d^2x^2y^2)\\ &=[2880cd^4, 336b^2cd, \overline{504}b^2d^2, \overline{1920}bcd^2, 1440c^2d^2\\ &\quad+\overline{840}bd^3][x, y]^4\\ &\equiv(240cd^4, 21bc^3, \overline{63}c^4, \overline{120}c^3d, \overline{90}c^2d^2) \end{aligned} \tag{10}\]
\NFolio{S3}{513}\[\begin{aligned} i_4=(i, k)_4&=\overline{20}d^2(4bx^3y+36cx^2y^2+28dxy^3)-4.b(28cdx^4+48d^2x^3y+by^4)\\ &\quad+(4c)(112cdx^3y+72d^2x^2y^2)\\ &=[\overline{112}bcd, 448c^2d+\overline{272}bd^2, \overline{432}cd^2, \overline{560}d^3, \bar{4}b^2][x, y]^4\\ &\equiv(336c^3, 92c^2d, 72cd^2, 140d^3, 4b^2) \end{aligned} \tag{11}\]
\[\begin{aligned} i_{k, 2}=(i_4, k)_2&=\overline{20}d^2x^2(72cd^2x^2+280d^3xy+4b^2y^2)\\ &\quad-2by^2(92c^2dx^2+144cd^2xy+140d^3y^2)\\ &\quad+(2bxy+4cy^2)(336c^3x^2+184c^2dxy+72cd^2y^2)\\ &=[\overline{1440}cd^4, 672bc^3+\overline{5600}d^5, 184bc^2d-80b^2d^2+1344c^4,\\ &\quad 736c^3d+\overline{144}bcd^2, 288c^2d^2+\overline{280}bd^3][x, y]^4\\ &\equiv(\overline{360}cd^4, 42bc^3+\overline{350}d^5, 49c^4, 19c^3d, 138\Sic{476}c^2d^2) \end{aligned} \tag{12}\]
\[\begin{aligned} f_{k, \Delta}=(f_4, \Delta)_4&=-4(30bd^2)(\overline{cd})+6(40cd^2)c^2+3b^2.b^2\\ &=3b^4+120bcd^3+240c^3d^2\\ &\equiv b^4+200c^3d^2 \end{aligned} \tag{13}\]
\[\begin{aligned} i_{k, \Delta}=(i_4, \Delta)_4&=-4(30bd^2)(140d^3)+6(40cd^2)(72cd^2)+(3b^2)(336c^3)\\ &=1008b^2c^3+\overline{33120}c^2d^4\equiv 7b^2c^3-230c^2d^4. \end{aligned}\]
The term involving \(c^2d^4\) being a multiple of the square of \(C\) (the invariant of the 4th degree) may be neglected, and, instead of \(i_{k, \Delta}\), we may write the irreducible invariant of the 8th degree (say)
\[I_8=b^2c^3. \tag{14}\]

That of the 7th degree we have just found \(=b^4+200c^3d^2\); and obviously the quadrinvariant of \(f\) is identically zero, or say
\[I_2=0. \tag{15}\]

Also the cubinvariant \(I_3=(f, i)_8\), where
\[f=(0, b, 2c, d, 0, 0, 0, 0, 1)\]
and
\[i=(0, 28cd, 12d^2, 0, 0, b, 6c, 7d, 0).\]
Hence
\[I_3=-56bd+336c^2-168bd=504c^2-168bd=0, \tag{16}\]
and we have found \(I_4\equiv cd^2\).

Also, \(I_5=(f, k^2)_8\) where
\[\begin{aligned} k^2&=(10d^2x^4-2bxy^3-2cy^4)^2\\ &=100d^4x^8-40bd^2x^5y^3-40cd^2x^4y^4+4b^2x^2y^6+8bcxy^7+4c^2y^8. \end{aligned}\]
Hence
\[I_5=100d^4+2c.4b^2-b.8bc\equiv d^4\FnM{en332}.\]\FnT{en332}{It will of course be recognized that the lineo-linear quadrinvariant to the system \[(a_0, a_1, a_2, \ldots a_i\Qbr x, y)^i, [b_0, b_1, b_2, \ldots b_i][x, y]^i\] is simply \[a_0b_i-a_1b_{i-1}+a_2b_{i-2}\ldots\pm a_ib_0:\] the disappearance of the argument \(b^2c\) from companionship with \(d^4\) in \(I_5\) is rather remarkable, and could not have been predicted. This circumstance considerably simplifies the subsequent calculations.}

\NFolio{S3}{514}The only remaining invariant required for present purposes is \(I_6\), represented by \((i_4, k)_4\) where
\[k=[\overline{10}d^2, 0, 0, 2b, 2c][x, y]^4,\]
and
\[i_4=(336c^3, 92c^2d, 72cd^2, 140d^3, 4b^2\Qbr x, y)^4.\]
Hence
\[\begin{aligned} I_6&=\overline{40}b^2d^2-(2b)92c^2d+2c(336c^3)\\ &=(-360-552+672)c^4\equiv c^4. \end{aligned}\]

On proceeding to form the 10 compound covariants of deg-order \(10.4\) obtained by suitable combinations of the invariants and covariants of inferior deg-order, it will be found that the following 13 arguments will make their appearance, in which, for greater brevity, \(x\) and \(y\) are each taken equal to unity, which in nowise affects (favourably or unfavourably) the course of the reasoning: these arguments are
\[b^6, c^7, c^2d^6; b^5c, c^6d, cd^7; b^4c^2, c^5d^2, d^8; b^3c^3, c^4d^3; b^2c^4, c^3d^4,\]
where the 5 groups of arguments, separated from one another by semicolons, are elements of the coefficients of \(x^4\), \(x^3y\), \(x^2y^2\), \(xy^3\), \(y^4\), and when supplemented by such powers of \(k\) (of weight 8) as will bring their degrees up to the number 10, are of the respective weights 38, 39, 40, 41, 42, which is right, since the weight of the differentiant of deg-order \(10.4\) to \((x, y)^8\) is \(\frac{10.8-4}{2}\), that is, 38; for greater brevity (in what precedes) \(k\), the coefficient of \(y^8\) in \(f\), has been made unity, and it is worthy of notice that all the arguments that can appear consistently with the law of weight are represented by these 13, upon the understanding that any power of \(bd\) in an argument is replaceable by the like power of \(c^2\).

But it is further noticeable that the 10 compounds in question, although apparently linear functions of 13 arguments, are virtually such of only 11; for it will be seen that \(b^6+4b^5c+6b^4c^2\) may be regarded as a single argument, none of the three simpler arguments which appear in it occurring except in two of the 10 compounds, and their coefficients in each of those two being in the ratio \(1:4:6\).

Had the contraction in the number of really independent arguments extended two steps further, so that the 10 compounds had been linear functions of only 9 quantities (as might, for anything that could be known \emph{à priori}, have been the case), they would necessarily have been linearly connected, and no inference could have been drawn from the particular value assigned to \(f\): moreover, had the 10 compounds been linear functions of only 10 quantities, although the particular form might have been sufficient for drawing a positive inference as to the non-existence of the general syzygy \(\Omega=0\), still there would have been no room for applying the all-important \emph{test} of the correctness of the arithmetical computations upon which that inference would have reposed; and it would have been very \NFolio{S3}{515}unsatisfactory and unphilosophical to have made so important a conclusion rest upon the negative fact of a determinant of the 10th order \emph{not vanishing}, when the undisproved existence of a single error committed in the many hundreds (or even---it might be said---thousands) of arithmetical steps involved in the calculations of the elements of that determinant would have been sufficient to account for its value differing from zero.

Fortunately, as will be seen, the correctness of the calculations may be \emph{verified} (thanks to the existence of elements one more than barely sufficient---namely, 11 instead of 10) by the \emph{positive} fact of a certain determinant of the 11th order being found equal to zero. It has often seemed to me that a special providence or pre-established harmony in the intellectual world brings it about that honest labour, persevering in the pursuit of an important truth in the face of doubts and difficulties and repeated disappointments, shall not in the end lose its due reward\Fn{I began with taking as a special form \(ax^8+by^8+cz^8\), with the relation \(x+y+z=0\) (which, like the form \(f\), contains two arbitrary ratios), and went through the very considerable labour of calculating all its inferior derivatives capable of entering into the composition of a covariant of deg-order \(10.4\), but the result turned out altogether nugatory.}.

Let us now denote the quantities \(b^6+4b^5c+6b^4c^2\), \(c^7\), \(c^2d^6\); \(4c^6d\), \(4cd^7\); \(6c^5d^2\), \(6d^8\); \(4b^3c^3\), \(4c^4d^3\); \(b^2c^4\), \(c^3d^4\) by \(A\), \(\beta\), \(\gamma\), \(\delta\), \(\epsilon\), \(\zeta\), \(\eta\), \(\theta\), \(\kappa\), \(\lambda\), \(\mu\), respectively, and denote the covariants of the order 4 that have been calculated in what precedes according to their deg-order---namely, let us call
\[\begin{array}{lllllllll} (f_{k, 3})^2; & i_{k, 2}; & i_{\Delta}; & f_{k, 2}; & f_{\Delta}; & \Delta; & i_4; & f_4; & k \\ 10.4; & 6.4; & 6.4\ast; & 5.4; & 5.4\ast; & 4.4; & 4.4\ast; & 3.4; & 2.4\text{ respectively,} \end{array}\]
then the values of \(10.4\), \(I_4\times 6.4\), \(I_4\times 6.4\ast\), \(I_5\times 5.4\), \(I_5\times 5.4\ast\), \(I_6\times 4.4\), \(I_6\times 4.4\ast\), \(I_7\times 3.4\), \(I_4^2\times 2.4\), \(I_8\times 2.4\), will be as shown in the table annexed
\[\begin{array}{|ccccccccccc|c} A & \beta & \gamma & \delta & \epsilon & \zeta & \eta & \theta & \kappa & \lambda & \mu & \\ \hline 3 & \overline{3240} & 1200 & 3510 & \overline{3000} & 1740 & 5000 & 3 & 450 & 3 & . & \text{(1)} \\ . & . & \overline{360} & 126 & \overline{350} & 49 & . & . & 19 & . & \overline{138} & \text{(2)} \\ . & . & 240 & 63 & . & \overline{63} & . & . & \overline{120} & . & \overline{90} & \text{(3)} \\ . & . & \overline{120} & 81 & 60 & 54 & \overline{100} & . & 27 & . & 60 & \text{(4)} \\ . & . & 40 & 27 & 80 & 18 & . & . & 9 & . & . & \text{(5)} \\ . & . & . & 90 & . & 40 & . & . & . & 3 & . & \text{(6)} \\ . & 336 & . & 92 & . & 72 & . & . & 140 & 4 & . & \text{(7)} \\ 1 & 1800 & . & 600 & . & 200 & . & \bar{3} & \overline{200} & 45 & 1000 & \text{(8)} \\ . & . & \overline{20} & . & . & . & . & . & 3 & . & 4 & \text{(9)} \\ . & \overline{180} & . & . & . & . & . & 1 & . & 4 & . & \text{(10)} \\ \hline \end{array}\]

\Center{Line (1) of course signifies \(3A-3240\beta+\ldots+3\lambda\),}
\Center{(2) \(\ldots\) \(-360\gamma+126\delta\ldots-138\mu\),}
\noindent \NFolio{S3}{516}and so for all the other lines, each being a linear function of the 11 quantities \(A\), \(\beta\), \(\ldots\), \(\lambda\), \(\mu\).

If these 10 linear functions are linearly connected, all the \emph{complete} minors of the rectangular matrix (11 by 10) must vanish.

It is not so difficult as it might at first sight appear, to calculate the actual value of any one of these minors, convenient combinations of the lines and columns having been previously effected; this arises from the number of zeros which appear in the matrix. Mr Morgan Jenkins, of the London Mathematical Society, and myself actually calculated two of them in the course of an hour or two; but the same object may be reached more expeditiously and quite as satisfactorily by proving that the minors do not vanish in respect to some judiciously or fortunately chosen modulus. I find that the number 11, taken as modulus, will accomplish the end in view. It will be found convenient to change the order of sequence of the lines and columns; to take the lines in the order 1, 8, 4, 10, 7, 6, 9, 5, 3, 2, and the columns in the order \(A\), \(\eta\), \(\theta\), \(\beta\), \(\lambda\), \(\gamma\), \(\delta\), \(\epsilon\), \(\zeta\), \(\kappa\), \(\mu\). These transpositions having been effected, and the least positive residue of each element in respect to 11 being substituted in place of the element, the rectangular matrix above given will be replaced by the following:
\[
\]

It is easy to see that by proceeding as if to eliminate \(A\) between the two first lines, then \(\beta\) between the new line so formed and the third line, then \(\gamma\) between the new line again so formed and the fourth line, and so on, (always substituting the remainders to modulus 11 in lieu of the numbers themselves that arise in the process,) the first six lines may be replaced successively by the six following:
\[%
\]

\NFolio{S3}{517}Consequently, it only remains to ascertain whether the complete minors all disappear in the matrix of the dimensions \((6\times 5)\) given below, namely:
\[%
\]

If all the complete minors of this matrix contain 11, the same must be true of the determinant formed by subtracting the first column in the above from the fifth and substituting the difference in place of the fifth column, that is,
\[%
\]
should contain 11, and (as we may see by substituting the excess of 4 times the 3rd column over the fourth in place of the 3rd) the same must be true of the determinant \(%
\) of which the value is \(3(12-15)+2(21-24)\), that is, \(-15\), and as this does not contain 11, it follows that the complete minors of the matrix which expresses the 10 compounds as linear functions of the 11 arguments \(A\), \(\beta\), \(\gamma\ldots\lambda\), \(\mu\) are not all zero, and they are consequently not linearly connected\Fn{In the \emph{Comptes Rendus} for 22nd August of this year, I have given a brief \emph{résumé} of the contents of this paper. At page 367 of that fascicule, (third line from foot), in the last line but one of the matrix, I have written 9 8 . 8 1 9 in error for 9 8 . 3 1 9 (having mistaken a 3, \emph{covered with a blot}, for 8); consequently, the calculations which follow page 368 of the \emph{C. R.} are erroneous. Fortunately, I did not repeat the mistake in calculating the value of the determinant subsequently given of the 11th order, in proving that it contains the divisor 11. Moreover, this determinant, or rather its remainder to modulus 11, has been calculated by an entirely different process by Mr Morgan Jenkins (whose work is before my eyes), and with the same result of its being divisible by 11. This instance shows how unsafe it would have been to have trusted to the fact of the minors not vanishing, unsupported by the positive evidence which the determinant of the 11th order affords of the preceding calculations, as regards the values of the groundforms, being unaffected with \emph{one single error} in spite of the vast number of processes of addition, subtraction, multiplication, division, transposition, transcription and change of sign employed in working them out.}. But, obviously, the calculations on which this proof depends imperatively call for a verification, as nothing would be more easy than to bring out some or all of the minors different from zero by a single error of calculation or slip of the pen. To this end I calculate the \NFolio{S3}{518}value of von Gall's undecomposed covariant for the assumed special form \(f\), and shall show that the 10 compounds and this 11th function do become linearly connected, that is, subject to a syzygy, on the assumption that the arithmetical values of the coefficients have been correctly calculated.

The function in question, Dr von Gall's \(i_4''\), is obtained as follows: \(i''=(i, \Delta)_2\) of deg-order \(6.8\) is equal to
\[\begin{aligned} &(168cdx^5y+180d^2x^4y^2+6bxy^5+6cy^6)(40cd^2x^2+3b^2y^2)\\ &-(180c^2dx^2+160cd^2xy)(28cdx^6+72d^2x^5y+15bx^2y^4+36cxy^5+7dy^6)\\ &+(12d^2x^6+20bx^3y^3+90cx^2y^4+42dxy^5)(180c^2dxy+40cd^2y^2)\\ &=[\overline{5040}c^3d^2, \overline{8560}c^2d^3, \overline{3840}cd^4, 504b^2cd, 7560c^4, 5640c^3d, 4380c^2d^2,\\ &\quad 18b^3+560cd^3, 18b^2c].[x, y]^8 \end{aligned}\]
which, multiplied by 28, will be seen to be equivalent to
\[\begin{aligned} &(\overline{141120}c^3d^2, \overline{29960}c^2d^3, \overline{3840}cd^4, 756bc^3, 3024c^4, 2820c^3d, 4380c^2d^2,\\ &\quad 63b^3+1960cd^3, 504b^2c). \end{aligned}\]

Finally,
\[\begin{aligned} i_4''=(i'', \Delta)_4&=3b^2(\overline{141120}c^3d^2x^4+\overline{119840}c^2d^3x^3y+\overline{23040}cd^4x^2y^2\\ &\quad+3024bc^3xy^3+3024c^4y^4)\\ &+6.40cd^2(\overline{3840}cd^4x^4+3024bc^3x^3y+18144c^4x^2y^2+11280c^3dxy^3+4380c^2d^2y^4)\\ &-4.90c^2d[756bc^3x^4+12096c^4x^3y+16920c^3dx^2y^2+17520c^2d^2xy^3\\ &\quad+(63b^3+1960cd^3)]y^4\Sic{478} \end{aligned}\]
which, dividing out by 144,
\[\begin{aligned} &\equiv(\overline{32130}c^7+\overline{6400}c^2d^6)x^4+\overline{37590}c^6dx^3y+\overline{16380}c^5d^2x^2y^2\\ &\quad+(63b^3c^3+\overline{25000}c^4d^3)xy^3+\left(\frac{\overline{819}}{2}b^2c^4+2400c^3d^4\right)y^4\\ &\equiv(\overline{128520}c^7+\overline{25600}c^2d^6, \overline{37590}c^6d, \overline{10920}c^5d^2, 63b^3c^3+\overline{25000}c^4d^3,\\ &\quad \overline{1638}b^2c^4+9600c^3d^4). \end{aligned}\]
Here it will be noticed that the arguments collected in what I have designated by \(A\), namely, \(b^6\), \(b^5c\), \(b^4c^2\), do not appear at all in \(i_4''\). Had they made their appearance with other than coefficients bearing to each other the ratios of \(1:4:6\), \(i_4''\) could not have been a linear function of the 10 compounds which are linear functions of \(A\) and of 10 other arguments. This is in itself, to some extent, a verification of a portion at least of the preceding calculations: \(i_4''\), as it turns out, is a linear function of only 8 out of the 11 arguments which appear in the other 10 compound covariants, namely, of \(\beta\), \(\gamma\), \(\delta\), \(\zeta\), \(\theta\), \(\kappa\), \(\lambda\), \(\mu\), neither \(A\), \(\epsilon\) nor \(\eta\) appearing in \(i_4''\).

If the figuring throughout is correct, the determinant represented by the matrix constituted of the coefficients of the 11 compounds, ought to vanish identically; but it will be sufficient for all reasonable purposes (that is, to \NFolio{S3}{519}satisfy any reasonable doubts on the subject) if I show that this is the case for the value of that determinant in respect to three consecutive prime numbers 11, 13, 17 taken almost at hazard.

It must be understood that the vanishing of the determinant in question adds \emph{no additional strength whatever} to the proof---which, by Cayley's law, is perfect without it---provided that the figures in the coefficients of the 10 compounds (excluding \(i_4''\)) have been correctly calculated. It is to authenticate these figures, and not to verify the legitimacy of the argument, that the 11th compound is calculated, and the determinant formed by all the eleven shown to contain any number taken at will. It must be remembered that the calculations have been most carefully conducted and verified at each step: consequently, if any person, after the evidence that will be given, entertains any doubt of the correctness of the result, the duty is incumbent on him to put his finger upon some one of the coefficients of the 10 first compounds and prove it to be incorrectly stated.

First, for the modulus 11. In respect to this modulus, the coefficients in \(i_4''\) of
\[A, \eta, \theta, \beta, \lambda, \gamma, \delta, \epsilon, \zeta, \kappa, \mu\]
are congruous to
\[0, 0, 8, 4, 1, 8, 8, 0, 3, 3, 8.\]
Hence, (making use of the transformations already calculated of the upper half of the rectangular matrix), it has to be shown that 11 is a divisor of the determinant of the 9th order
\[
\]

The first and second lines of this matrix combined give rise to the line
\[%
,\]
and this, combined with the 4th, to the line
\[%
\]
under which last, writing the 5 remaining lines
\[%
\]
it has to be shown that the determinant to the above matrix of the 6th order contains 11.

\NFolio{S3}{520}Let the fourth line be replaced by 3 times itself \(+\) the last line, which, to the modulus 11, reduces the third column to the form of five zeros followed by 2. This shows that we may use, instead of the above, the determinant
\[%
\]
and again, replacing the fourth line of the new matrix by its double \(+\) the last line, we fall upon the matrix
\[%
\]
for which we may substitute
\[%
\]
or (as may be seen by replacing the second column by 3 times itself \(+\) the first column) \(%
\), in which (to modulus 11) the first line is 4 times the second. Hence, the test is satisfied as regards the modulus 11.

I will next take the modulus 13.

The residues to modulus 13 of the coefficients in \(i_4''\) of
\[%
\]
will be seen to be
\[%
\]
and the matrix corresponding to the one of the same dimensions \((11\times 10)\), previously calculated for modulus 11, will, in respect to modulus 13, become
\[%
\] \NFolio{S3}{521}In place of the first six of the above lines, applying the same process as before, we may substitute
\[%
\]

Combining the \(i_4''\) line (that is, the coefficients of \(\theta\) \(\beta\) \(\lambda\ldots\mu\) in \(i_4''\) above given) with the third of these, we obtain the line
\[%
\]
which, again combined with the fourth of the same, gives rise to the line
\[%
\]
Adding on the sixth line, namely
\[%
\]
and the four last lines of the first matrix, namely, the lines marked with an asterisk,
\[%
\]
the arithmetical problem to be solved reduces itself to showing that the above determinant vanishes to modulus 13.

Substituting for the 1st column twice the 1st less three times the 6th, and for the 5th column twice the 5th less the 1st, and neglecting the factor 3, we fall upon the determinant
\[%
.\]

Then in this last, substituting for the 4th column the 4th less twice the 1st, say \(M\), and for the 3rd column 5 times the 1st less the 3rd, say \(N\), we descend in like manner upon the determinant
\[%
\]
where the 1st column is the \(M\) with the zero in it left out, and the 4th column the \(N\) with the zero in it left out.

\NFolio{S3}{522}This, by elimination (so to say) of the first variable to the left between the successive pairs of lines, gives rise to the determinant
\[%
\]
which (to modulus 13) \(\equiv 8.1-8.3-6.6\equiv 8-11-10\equiv 0\).

It remains only to apply the 3rd proposed test, using 17 as the modulus.

The \(i_4''\) line here becomes
\[%
\]
and the grand rectangular matrix becomes
\[%
\]
with 4 more lines, which will be presently supplied in their proper place. For those above written may be substituted
\[%
\]
Rejecting the first two lines, and writing over the remaining ones the \(i_4''\) line, there results
\[%
\]
which may be replaced by
\[%
\]
to which I add in the 4 pretermitted lines distinguished by asterisks,
\[%
\] \NFolio{S3}{523}and the determinant, represented by the square matrix \((6\times 6)\) exhibited by the 6 lines last appearing above, ought to contain the modulus 17 as a divisor. Instead of the 3rd line from the bottom we may substitute its double less the last line, and thus, neglecting the factor 7, fall upon the matrix
\[%
\]
Substituting for the 4th column the sum of itself and the 1st, and for the 5th column 5 times itself \(+\) the 1st, and neglecting the factor 14, we obtain the determinant
\[%
\]
Subtracting the 2nd column from the 1st and the 4th from the 2nd \(+\) the 3rd, we obtain the matrix
\[%
\]
and replacing the 3rd column by 7 times the 3rd less the 4th, we descend upon the determinant
\[%
\text{ where the 1st line to modulus 17 equals 8 times the 3rd.}\]
Hence the determinant in question contains 17, as was to be shown.

It seems needless to multiply these tests---the object being, as before stated, not a confirmation of the argument, which is wholly unnecessary, but a verification of the accuracy of the arithmetic: for this reason it has seemed to me essential that the calculations, authenticating the figures previously obtained, should be set out in considerable detail.

Instead of founding anything upon the concordance (as far as it extends) between Dr von Gall's table and my own, the proof of the non-existence of the \(10.4\) irreducible covariant may be inferred exclusively from the former and completed as follows.

I have proved that the syzygetic function \(\Omega\) of the deg-order \(10.4\), if it exists, must be a consequence of the existence of a like function of the deg-order \NFolio{S3}{524}\(8.4\), \(7.4\), or \(5.4\). The last hypothesis may at once be rejected as implying an equation of the form \(\frac{2.4}{3.4}=\) a numerical multiple of \(\frac{2.0}{3.0}\).

Next, for the deg-order \(7.4\), again using for the primitive the same special form \(f\), which causes \(2.0\) and \(3.0\) to vanish, the only non-vanishing arguments in the supposed syzygetic function \(\Omega'\) for the particular form \(f\) will be \(4.0\times 3.4\) and \(5.0\times 2.4\), that is, \(cd^2(b^2,\penalty300  bc,\penalty300  c^2,\penalty300  -cd,\penalty300  5d^2)\), and \(d^4(20d^2\Sic{479},\penalty300  0,\penalty300  0,\penalty300  b,\penalty300  4c)\), between which obviously no syzygy is possible, so that neither of them can appear in the general form of \(\Omega'\). Hence the terms in the general form of \(\Omega'\) must be divisible all by \(2.0\) or all by \(3.0\), or some by \(2.0\) and some by \(3.0\), and consequently there must exist a syzygy of the deg-order \(5.4\), \(4.4\), or \(2.4\). The first of these hypotheses has already been shown to be impossible, and the remaining two need not even have been mentioned, as there is only a single compound of the deg-order \(4.4\), namely, \(2.0\times 2.4\), and none of the deg-order \(2.4\). Lastly, for the deg-order \(8.4\), still using the same special form of \(f\), the arguments in the supposed syzygetic functions which do not vanish are \(4.0\times 4.4\), \(4.0\times 4.4\ast\), \(5.0\times 3.4\), and \(6.0\times 2.4\), that is,
\[\begin{aligned} &cd^2(0, 90c^2d, 40cd^2, 0, 3b^2)\\ &cd^2(336c^3, 92c^2d, 72cd^2, 140d^3, 4b^2)\\ &d^4(b^2, bc, c^2, -cd, 5d^2) \end{aligned}\]
and
\[c^4(-20d^2, 0, 0, b, 4c).\]

The argument \(d^6\) in the 3rd of these quantities has no equivalent in any of the other 3. Hence the 3rd quantity does not appear in the syzygy: moreover, the 4th compound contains one argument, namely, \(bc^4\), which does not rationally contain \(d^2c\) \(\left(\text{for }\frac{bc^3}{d^2}=\frac{b^2c}{3d}\right)\). Hence this compound also disappears, and obviously no syzygy connects together the first two. Hence in the supposed general syzygy there exist no compounds containing neither \(2.0\) nor \(3.0\), and by the same reasoning as before, this supposed syzygetic function must imply the existence of one of the deg-order \(6.4\) or \(5.4\) or \(4.4\). The two last of the three suppositions have already been seen to be impossible, and the first would imply a linear relation between \(2.0\times 4.4\), \(2.0\times 4.4\ast\), \(3.0\times 3.4\), \(4.0\times 2.4\), the last of which we see, by taking \(f\) for the primitive, cannot appear in the general syzygy, and the remaining 3 arguments would imply that the general covariant \(3.4\) would contain the invariant \(2.0\), which is absurd. Hence it follows from Dr von Gall's own results that the existence of a groundform of deg-order \(10.4\) is impossible. The only principle extraneous to his results made use of is Cayley's all-important rule, of which an irrefragable demonstration has been given by the author of this paper, but which still, as far as he is aware, remains unutilized, and is almost passed over in silence by invariantists of the German school.

\NFolio{S3}{525}It may be as well to make this article self-contained by showing that the number of compound irreducible groundforms of deg-order \(10.4\) is, as stated, 32, namely the same as the number of linearly-independent covariants of that deg-order requisitioned by Cayley's rule.

Using then, for brevity's sake, \(i\) to represent the invariant \(i.0\), it is easy to see that the following is an exhaustive enumeration of all the compounded irreducibles of deg-order \(10.4\):
\[\begin{aligned} &(5.2)^2; 8\times 2.4; 7\times 3.4; 6\times 4.4; 6\times 4.4\ast; 5\times 5.4; 5\times 5.4\ast;\\ &4\times 6.4; 4\times 6.4\ast; 4\times 4\times 2.4; 3\times 7.4; 3\times 7.4\ast; 3^2\times 4.4; 3^2\times 4.4\ast;\\ &3\times 4\times 3.4; 3\times 5\times 2.4; 2\times 8.4; 2\times 8.4\ast; 2\times 3\times 5.4; 2\times 3\times 5.4\ast;\\ &2\times 4\times 4.4; 2\times 4\times 4.4\ast; 2\times 5\times 3.4; 2\times 6\times 2.4; 2\times 3^2\times 2.4;\\ &2^2\times 6.4; 2^2\times 6.4\ast; 2^2\times 3\times 3.4; 2^2\times 4\times 2.4; 2^3\times 4.4; 2^3\times 4.4\ast;\\ &2^4\times 2.4. \end{aligned}\]

The same number 32, it is all-important to bear in mind, is also the number of linearly independent covariants of deg-order \(10.4\) given by Cayley's law. For this number is represented by \((w:8, 10)-(w':8, 10)\) where \(w=\frac{10.8-4}{2}=38\), \(w'=w-1=37\); that is, (by Euler's Theorem) is the coefficient of \(t^{38}\) in the development of
\[\frac{(1-t^{11})(1-t^{12})(1-t^{13})(1-t^{14})(1-t^{15})(1-t^{16})(1-t^{17})(1-t^{18})}{(1-t^2)(1-t^3)(1-t^4)(1-t^5)(1-t^6)(1-t^7)(1-t^8)},\]
which may be calculated as follows: The numerator is
\[\begin{aligned} &1-t^{11}-t^{12}-t^{13}-t^{14}-t^{15}-t^{16}-t^{17}-t^{18}+t^{23}+t^{24}+2t^{25}+2t^{26}+3t^{27}+3t^{28}\\ &\quad+4t^{29}+3t^{30}+3t^{31}+2t^{32}+2t^{33}+t^{34}+t^{35}-t^{36}-t^{37}-2t^{38}\ldots. \end{aligned}\]
Dividing this by \(1-t^8\), the quotient by \(1-t^7\), and so on for \(1-t^6\), \(\ldots\) \(1-t^2\), we have for the numerator and the successive quotients so obtained the following values respectively:
\[\begin{gathered}
\end{gathered}\]

\NFolio{S3}{526}Hence the required coefficient is 32.

It is obvious that the particular method adopted in treating the grand determinant made up of \(11^2\) places employed in the foregoing investigation furnishes or indicates a good practical process for determining 10 out of the 32 numerical coefficients which enter into the expression of Dr von Gall's covariant \(i_4''\) as a linear function of the 32 linearly independent covariants of its own deg-order; but, as this calculation possesses no point either of intrinsic theoretical interest or practical importance, I leave it to those who may feel any curiosity on the subject, to go through the calculations necessary to attain that end.

It may be supposed that the long calculations rendered necessary by the quadrinomial form \(f\), attributed to the primitive in the preceding investigation, might have been evaded by using a trinomial form (of which several exist) possessing the same property of causing the two first invariants to vanish, and not less general, inasmuch as containing three independent coefficients in place of four connected by a homogeneous equation; for example, we might assume for the primitive \((0,\penalty300  b,\penalty300  0,\penalty300  0,\penalty300  0,\penalty300  f,\penalty300  0,\penalty300  0,\penalty300  i\Qbr x,\penalty300  y)^8\), where the weights of \(b\), \(f\), \(i\) are respectively 1, 5, 8.

The quadrinvariant vanishes because no binary combination of 1, 5, 8, with or without repetitions, will make up the required weight 8, and the cubinvariant because no ternary combination of the same will make up the weight 12. It may, however, easily be shown that such form will lead only to a nugatory conclusion, as not supplying the necessary number of arguments (10 at least are wanted) to support the independence of the 10 surviving compound covariants of deg-order \(10.4\). This may be seen as follows.

The weights of the coefficients of \(x^4\), \(x^3y\), \(x^2y^2\), \(xy^3\), \(y^4\) in a \(10.4\) covariant are respectively 38, 39, 40, 41, 42. Let us ascertain in how many ways 10 numbers, consisting exclusively of the numbers 1, 5, 8, can be put together to make up these totals. I use the notation \(a^{\alpha}.b^{\beta}.c^{\gamma}\) to indicate a sum of \(\alpha\) numbers \(a\), \(\beta\) numbers \(b\), and \(\gamma\) numbers \(c\).
\[\begin{array}{rcll} \text{Then the sole admissible representations of} & 38 & \text{are} & 8^4.1^6, 5^7.1^3, \\ \text{„} & 39 & \text{„} & 8^3.5^2.1^5, \\ \text{„} & 40 & \text{„} & 8^2.5^4.1^4, \\ \text{„} & 41 & \text{„} & 8.5^6.1^3, \\ \text{„} & 42 & \text{„} & 8^4.5.1^5, 5^8.1^2, \end{array}\]
that is, there are only at utmost 7 arguments contained in the expressions for the 10 compounds.

So, in like manner, if we assumed for the primitive
\[(0, b, 0, 0, 0, 0, g, 0, i\Qbr x, y)^8\] \NFolio{S3}{527}to find the number of independent arguments possible in a \(10.4\) covariant, we must ascertain the sum of the numbers of similar representations to the foregoing of the same integers 38, 39, 40, 41, 42, with 10 integers confined to be 1, 6 or 8, and we shall find that the sole representations of that kind are \(8^4.1^6\); \(8^2.6^3.1^5\); \(6^6.1^4\); \(8^4.6.1^3\); \(8^3.6^2.1^5\); \(8.6^5.1^4\), that is, 6 representations in all. In like manner it will be found that all the other trinomial forms of the primitive so taken that the first two invariants are null, will be incapable of yielding as many as 10 arguments to any covariant of deg-order \(10.4\)\Fn{On an exhaustive examination, it will be found that the only trinomial forms of the primitive which will cause the first two invariants to disappear, are those in which the surviving coefficients are \[\begin{aligned} &b, f, i; b, g, i\\ &a, b, c; a, b, d; a, c, d; b, c, d, \end{aligned}\] or the complementary ones \[\begin{aligned} &g\Sic{480}, d, a; h, c, a\\ &i, h, g; i, h, f; i, g, f; h, g, f, \end{aligned}\] which, of course, are substantially equivalent to the former. \NPar Confining our attention, then, to the upper group, it will readily be seen that the four last will cause not only the quadrinvariant and the cubinvariant, but all the other invariants as well, to vanish. Since, then, it has been shown that the \(b\), \(f\), \(i\); \(b\), \(g\), \(i\) forms are insufficient to support the independence of the 10 compound covariants with which the reasoning is concerned, it follows that \emph{no trinomial form} will be adequate to do so. \NPar It may be asked what would have been the effect of using the form in which \(b\), \(c\), \(d\), \(i\) are the surviving coefficients, but \(b\), \(c\), \(d\) are supposed mutually independent, instead of being subject to the condition employed in the refutation above: on this supposition the quadrinvariant, but not the cubinvariant, will vanish; and an easy calculation will show that of the 32 representations of the covariant of deg-order \(10.4\) as a product of inferior groundforms there will be only 16 in which the quadrinvariant does not appear as a factor. And, again, it will be found that the number of ways of representing 38, 39, 40, 41, 42, as the sum of 4\Sic{481} numbers, each of which is either 1, 2, 3 or 8 is 29. Hence there would arise a matrix of 16 lines and 29 columns, and to disprove the existence of the \(10.4\) groundform it would be sufficient to prove that some one of the \emph{complete} minor determinants of this matrix differs from zero. The work involved in dealing with this and the subsequent verificatory matrix of 17 lines and 29 columns would evidently be vastly greater and more liable to error than when (as in the text) we assign the relation between \(b\); \(c\), \(d\) so as to make the cubinvariant vanish. \NPar In the absence of the information as to the number of linearly independent \(10.4\)'s given by Cayley's rule, the direct mode of refutation would have required the calculation of the 32 compound \(10.4\)'s and the problematical one of von Gall for the general form of the Octavic, subject only to the simplification of taking two of the coefficients zero. There would then have remained to show that the leading terms of these 33 forms were linearly connected, which would necessarily imply that the same was true of the 33 entire forms themselves; a colossal task, probably transcending the sphere of human ability to execute.}, so that the 10 compounds appurtenant to such special form will be bound to be linearly related, and no inference can be drawn from any such assumption. I have reason for believing that the quadrinomial form employed in the foregoing investigation is the most convenient and economical, as leading to the simplest calculations of any that could have been employed for the same purpose.

\NFolio{S3}{528}It may be well (by way of confirmation) to determine \emph{à priori} the number of possible arguments that can belong to the \(10.4\) covariants of the quadrinomial form of \((x, y)^8\) employed in the antecedent investigation. Since \(c^2\) may be replaced by a numerical multiple of \(bd\), it follows that each argument may be brought to a form in which \(c\) does not enter at all, or in which it enters only in the first degree. The total possible number (which turns out to be the actual number) of arguments is, consequently, the number of ways in which 38, 39, 40, 41, 42 can be composed with 10 parts each of them 1, 3 or 8 \(+\) the number of ways in which 36, 37, 38, 39, 40 can be composed with 9 parts, each of them also 1, 3 or 8. All the possible different compositions of these kinds are exhibited in the annexed table.
\[\begin{array}{ll} 38=4.8+6.1=2.8+7.3+1.1 & 36=3.8+3.3+3.1 \\ 39=3.8+4.3+3.1 & 37=4.8+5.1=2.8+7.3 \\ 40=4.8+5.1+1.3=2.8+8.3 & 38=3.8+4.3+2.1 \\ 41=3.8+5.3+2.1 & 39=4.8+1.3+4.1 \\ 42=4.8+4.1+2.3 & 40=3.8+5.3+1.1. \end{array}\]

There are thus \(7+6\), that is, 13 distinct arguments, that is, the number which actually appear distributed among the 10 surviving covariants of deg-order \(10.4\) as previously shown---it being at the same time remembered that three of the 13 enter as elements of a fixed linear combination into the 10 functions, which are thus virtually functions of only 11 independent arguments.

The method employed in what precedes suggests a mode of calculating in part at least the discriminant of the eighthic in terms of the subordinate groundforms. Thus, suppose we take for our special form,
\[(0, b, c, d, 0, 0, 0, 0, i\Qbr x, y)^8\]
with \(b\), \(c\), \(d\) independent.

Then the quadrinvariant will vanish, and there will be no very great effort of calculation required to express the 8 remaining invariants as functions of \(b\), \(c\), \(d\), \(i\).

The discriminant is of the 14th degree and 14 may be made up in 10 (and no more than 10) ways as a sum of numbers each limited to be 3, 4, 5, 6, 7, 8, 9, or 10; as exhibited in the exhaustive table
\[\begin{aligned} 14&=10+4=9+5=8+6=8+3+3=7+7=7+4+3=6+4+4\\ &=6+5+3=5+5+4=4+4+3+3. \end{aligned}\]

Again the weight of the discriminant is 56, and the number of ways of compounding 56 with 14 numbers each limited to be 1, 2, 3 or 8 is 11, as shown in the exhaustive table
\NFolio{S3}{529}\[\begin{aligned} 56 &= 6.8+8.1=5.8+7.2+2.1=5.8+3.3+1.2+5.1=5.8+2.3 \\ &+3.2+4.1=5.8+1.3+5.2+3.1=5.8+7.2+2.1=4.8+7.3 \\ &+3.1=4.8+6.3+2.2+2.1=4.8+5.3+4.2+1.1=4.8+4.3 \\ &+6.2=3.8+10.3+1.2. \end{aligned}\]

Now there will be no difficulty at all in finding by substitution and multiplication the discriminant of the assumed quantic, say \(Q\), which is in fact the same as the resultant of \(\frac{dQ}{dy}\) and \(bx^6y+3cx^5y^2+5dx^4y^3\). Hence there will be 11 equations for determining the coefficients of the 10 invariants of the 14th degree which are products of the inferior invariants (the quadrinvariant excepted); consequently there will be sufficient or more than sufficient equations for the purpose, unless it should (unfortunately and contrary to probability) turn out to be the case that the 10 products, although linear functions of 11 arguments, are expressible as linear functions of only 9 linear functions of those arguments.

\UnitStart{61}{PAPER 61}{61. On Tchebycheff's Theory of the Totality of the Prime Numbers Comprised Within Given Limits}
\NFolio{S3}{530}\PaperTitle{On Tchebycheff's Theory of the Totality of the Prime Numbers Comprised Within Given Limits}
\SourceLine{\emph{American Journal of Mathematics}, \textsc{iv}. (1881), pp. 230--247.}
\textsc{If} it be admitted that Legendre's approximate formula for the number of prime numbers inferior to a given number, which has been confirmed by direct enumeration of the number of prime numbers contained in the first few millions, can be extended to those remote regions of number which transcend the limits and even the possibilities of human experience, it will follow as a consequence that the average density of the distribution of prime numbers in the neighbourhood of a large quantity \(x\) approximates to \(\frac{1}{\log x}\), and consequently that the number of primes included between \(x\) and \((1+\epsilon)x\), or if we like to say so, between \(x+A\) and \((1+\epsilon)x+B\), will be approximately equal to \(\frac{\epsilon x}{\log x}\), and therefore will become indefinitely great, however small \(\epsilon\) may be taken. Although there can hardly be a doubt that such is the fact, no step had been taken previous to Tchebycheff's researches towards establishing this proposition demonstratively. Tchebycheff has succeeded in proving it, not, it is true, in an absolute sense, but for all values of \(\epsilon\) exceeding the fraction \(\frac{1}{5}\). He has done more, inasmuch as he has given formulae for actually ascertaining a number \(x\) for all values superior to which there will be at least any specified number \(K\) of primes included between \(x+A\) and \((1+\epsilon)x+B\) when \(\epsilon\) has any positive value superior to \(\frac{1}{5}\), and \(A\) and \(B\) are any quantities positive or negative. He may not perhaps have actually stated this proposition in so many words, but it is an immediate inference from the limits (expressed in terms of \(x\), \(x^{\frac{1}{2}}\) and \(\log x\)) which he has obtained to the number of prime numbers not exceeding \(x\). The object of what follows is to make a little further advance in the same \NFolio{S3}{531}direction, and to show upon Tchebycheff's own principles that the proposition remains true when \(\epsilon\) is conditioned no longer to be inferior to the fraction \(\frac{1}{5}\), but to the fraction \(\frac{1}{6}+\frac{1}{4642\frac{10}{11}}\), so that the excess above unity (the region so to say of darkness) is scarcely more than five-sixths of what it is for the first named fraction. This conclusion is arrived at by aid exclusively of Tchebycheff's own formulae.

Tchebycheff's method may be regarded as the \emph{first} approximation to the inferior and superior limits of a quantity \(\psi x\) subject to the conditions
\[\begin{aligned} &Vx>Ax+F\log x, \\ &Vx<Ax+F_1\log x, \end{aligned}\]
where
\[Vx=\psi x-\psi\frac{x}{6}+\psi\frac{x}{7}-\psi\frac{x}{10}\text{ etc.,}\]
(see Serret's \emph{Cours d'Algèbre supérieure}, 4th Ed., Vol. \textsc{ii}., pp. 230--233), and to the further conditions that \(\psi x\) is not less than \(\psi x'\) if \(x>x'\), and that \(\psi x=0\) when \(x<1\).

The limits obtained for \(\psi x\) depend exclusively on these definitions, and would be applicable to any function \(\psi x\) whatever that satisfied them.

The advance made in this article consists in pursuing the approximation through an indefinite number of steps, so as to bring the superior and inferior limits to \(\psi x\) continually nearer and nearer to each other as regards the \emph{principal} term (a multiple of \(x\)) which enters into each of them: the remaining terms over and above this multiple of \(x\) in the expressions for the limits always continue to be positive integer powers of \(\log x\), and consequently the ratio of the limits becomes as nearly as we please identical with the ratio of the principal terms (that is of their coefficients) when \(x\) is taken sufficiently great: this ratio as given in the first approximation is \(\frac{6}{5}\), but as the approximation is continued continually converges to but never reaches the fraction
\[\frac{7}{6}+\frac{1}{4642\frac{10}{11}}.\]

Such, and such only, is the small but not unimportant contribution here supplied to Tchebycheff's remarkable theory. As no allusion is made to the possibility of this contraction of the limits in a work published so recently as 1879, by an author so competent as M. Serret, I presume that it has hitherto remained unnoticed; but of this I cannot speak with certainty, inasmuch as it was enough for M. Serret's purpose to obtain for the ratio of the principal terms a number less than 2; that being sufficient for the object he had in view, which was to prove M. Bertrand's celebrated postulate that at least one prime number must be included (for all values of \(x\) greater than \(\frac{7}{2}\)) between \(x\) and \(2x-2\).

\NFolio{S3}{532}Although I might confine myself exclusively to the determination of the limits to \(\psi x\) which flow from the conditions above given, it is, I think, desirable to supply a brief summary of M. Tchebycheff's method, so as to point out the connexion between the determination of these limits and the limits to “the totality of the prime numbers comprised within a given range.” In so doing I shall adopt for the convenience of reference the notation which I find in M. Serret's able exposition of the subject (\emph{Alg. sup.}, Vol. \textsc{ii}. pp. 225--239).

\(\theta x\) stands for the sum of the logarithms of all the \emph{prime} numbers not exceeding \(x\).
\[\psi x=\theta x+\theta x^{\frac{1}{2}}+\theta x^{\frac{1}{3}}+\theta x^{\frac{1}{4}}+\theta x^{\frac{1}{5}}+\ldots,\]
\[Tx=\psi x+\psi\frac{x}{2}+\psi\frac{x}{3}+\psi\frac{x}{4}+\psi\frac{x}{5}+\ldots,\]
and, as a consequence founded on purely arithmetical considerations, \(Tx\) is the sum of the logarithms of \emph{all} the numbers not exceeding \(x\), and therefore, as an easy deduction from Stirling's theorem, it follows that for all values of \(x\) superior to unity,
\[\begin{aligned} &Tx<x\log x-x+\frac{1}{2}\log x+\left\{\log\surd(2\pi)+\frac{1}{12}\right\} \\ &Tx>x\log x-x-\frac{1}{2}\log x+\log\surd(2\pi). \end{aligned}\]
If then \(Vx\) (a notation not in Serret) be used to denote
\[Tx-T\frac{x}{2}-T\frac{x}{3}-T\frac{x}{5}+T\frac{x}{30}\]
(where it should be noticed that \(1-\frac{1}{2}-\frac{1}{3}-\frac{1}{5}+\frac{1}{30}=0\)), limits for \(Vx\) can be found in which \(x\log x\) will not appear, and expressed solely in terms of \(x\) and \(\log x\): it may in fact be shown that for all values of \(x\) superior to unity,
\[\begin{aligned} &Vx>A(x-1)-\frac{5}{2}\log x \\ &Vx<A(x-1)+\frac{5}{2}\log x, \end{aligned}\]
where
\[A=\frac{1}{2}\log 2+\frac{1}{3}\log 3+\frac{1}{5}\log 5-\frac{1}{30}\log 30=\cdot92129202\ldots.\]
The limits actually employed, however, are the slightly wider ones,
\[\begin{aligned} &Vx>Ax-\frac{5}{2}\log x-1 \\ &Vx<Ax+\frac{5}{2}\log x. \end{aligned}\]

\NFolio{S3}{533}If now we take an infinite succession of numbers separable into batches of sixteen, such that every \((i+1)\)th batch may be got by adding \(30i\) to each of the numbers in the first batch, those numbers being
\[1, 6, 7, 10, 11, 12, 13, 15, 17, 18, 19, 20, 23, 24, 29, 30\]
(where it is perhaps worth noticing that leaving out the last number 30, the remaining 15 consist of a middle term 15 and pairs of numbers whose sum is always 30, disposed symmetrically about that middle term), it will readily be seen to follow from the expression for \(V\) in terms of the \(T\)'s and of \(T\) in terms of the \(\psi\)'s, that
\[\begin{aligned} Vx= &\left.\begin{aligned} &\psi x-\psi\frac{x}{6}+\psi\frac{x}{7}-\psi\frac{x}{10}+\psi\frac{x}{11}-\psi\frac{x}{12}+\psi\frac{x}{13}-\psi\frac{x}{15} \\ &+\psi\frac{x}{17}-\psi\frac{x}{18}+\psi\frac{x}{19}-\psi\frac{x}{20}+\psi\frac{x}{23}-\psi\frac{x}{24}+\psi\frac{x}{29}-\psi\frac{x}{30} \end{aligned}\right\} \\ &\left.\begin{aligned} &+\psi\frac{x}{31}-\psi\frac{x}{36}\ldots-\psi\frac{x}{45} \\ &+\psi\frac{x}{47}-\psi\frac{x}{48}\ldots-\psi\frac{x}{60} \end{aligned}\right\} \\ &+\psi\frac{x}{61}\ldots \\ &+\ldots \\ &\ldots \\ &\ldots \end{aligned}\]
just in the same way as if supposing \(\omega x=\psi x-2\psi\frac{x}{2}\Sic{482}\) we should find
\[\omega x=\psi x-\psi\frac{x}{2}+\psi\frac{x}{3}-\psi\frac{x}{4}+\psi\frac{x}{5}\ldots;\]
or as if supposing \(\Omega x=\psi x-\psi\frac{x}{2}-\psi\frac{x}{3}-\psi\frac{x}{6}\Sic{483}\) we should find
\[\Omega x=\psi x+\psi\frac{x}{5}-2\psi\frac{x}{6}+\psi\frac{x}{7}+\psi\frac{x}{11}-2\psi\frac{x}{12}+\ldots.\]
From the limits to which \(Vx\) is subject (\(Vx\) being now regarded as representing the series of \(\psi\)'s above written) limits can be found to \(\psi x\) of the form \(mx+R_1(\log x)\), \(nx+R_2(\log x)\), where the \(R\)'s signify rational integer forms of function. In the first approximation, for the inferior and superior limits respectively, \(m=A\), \(n=6\frac{A}{5}\); \(R_1\) is a linear and \(R_2\) a quadratic form of function. In the approximation of the \(i\)th order \(m\) and \(n\) will become functions of \(i\), and \(R_1\), \(R_2\) will be of the \(i\)th and \((i+1)\)th orders respectively in \(\log x\).

The limits of \(\psi x\) being supposed to be given (say \(\psi'x\) the superior and \(\psi_1x\) the inferior limit), \(\psi'x\) will serve as a superior and \(\psi_1x-2\psi'x^{\frac{1}{2}}\) as an inferior limit to \(\theta x\). But instead of \(\psi'x\) we may use (although not at all \NFolio{S3}{534}necessary for the object in view) the slightly closer limit \(\psi'x-\psi_1x^{\frac{1}{2}}\), which is what M. Serret employs, and equally instead of \(\psi_1x-2\psi'x^{\frac{1}{2}}\) we might use the slightly closer limit
\[\psi_1x-\psi'x^{\frac{1}{2}}-\psi'x^{\frac{1}{3}}-\psi'x^{\frac{1}{5}}+\psi_1x^{\frac{1}{30}},\]
which, probably as leading to calculations needlessly complicated (as regards the object in view), M. Serret does not employ. In any case, following the same notation as before to distinguish the two limits, we shall obtain
\[\begin{aligned} &\theta'x=nx+F(x^{\frac{1}{2}}, \log x), \\ &\theta_1x=mx+F'(\ldots, \log x), \end{aligned}\]
where \(F\), \(F'\) are rational integer forms of function, and the dots in the \(F'\) may be filled in either with \(x^{\frac{1}{2}}\) or with \(x^{\frac{1}{2}}\), \(x^{\frac{1}{3}}\), \(x^{\frac{1}{5}}\), \(x^{\frac{1}{30}}\); and we shall have
\[\theta'x=nx(1+\epsilon_x),\quad\theta_1x=mx(1+\eta_x),\]
where \(\epsilon_x\) and \(\eta_x\) vanish when \(x=\infty\).

To come to our ultimate object, it is obvious that the number of primes between \(x\) and \((1+\rho)x\) will be greater than \([\theta_1(1+\rho)x-\theta'x]\div\log x\). It will therefore be greater than \(\frac{[m(1+\rho)-n]x+\delta_x}{\log x}\Sic{484}\), where \(\delta_x=0\) when \(x=\infty\). Hence we may find a value of \(x\) so great that the number of primes shall be at least \(K\) by finding a number \(x\) sufficiently large to make
\[\theta_1(1+\rho)x-\theta'x-(K-1)\log x>0,\]
which it must always be possible to do provided that \(m(1+\rho)>n\), that is, that \(\rho>\left(\frac{n}{m}-1\right)\). Hence the importance of diminishing what I call the asymptotic ratio \(\frac{n}{m}\), that is, the ratio of the coefficients in the principal terms of the superior and inferior limits to \(\psi x\). That is what I shall now proceed to accomplish, but first it is necessary to establish a certain easy lemma.

Suppose the equation \(fx-f\frac{x}{c}=Ax^m\) is to be satisfied; this can be done by writing \(fx=A\frac{c^m}{c^m-1}x\Sic{485}\), and in particular if \(m=1\), the only case that the present theory demands, \(fx=\frac{c}{c-1}Ax\). Again if the equation
\[fx-f\frac{x}{c}=P(\log x)^{\mu}\]
is to be satisfied, this may be done by making
\[fx=P_0(\log x)^{\mu+1}+P_1(\log x)^{\mu}+P_2(\log x)^{\mu-1}+\ldots+P_{\mu}\log x,\]
for since \(\log\frac{x}{c}=(\log x-\log c)\), \(fx-f\frac{x}{c}\) will then obviously become a function \NFolio{S3}{535}of \(\log x\) of the \(\mu\)th order, which may be identified with \(P(\log x)^{\mu}\) by properly assigning the values of the \((\mu+1)\) disposable constants \(P_0\), \(P_1\), \(P_2\), \(\ldots P_{\mu}\). In fact the equation might easily (if it were worth while to do so) be turned into an equation of differences, and the general values of the \(P\)'s be expressed once for all in terms of Bernoulli's numbers for any value of \(\mu\). Hence it follows that the equation
\[fx-f\frac{x}{c}=Nx+R_{\mu}\FnM{en334}\log x,\]\FnT{en334}{The reader's attention is called to the fact that \(R_{\mu}\) is used throughout to denote a \emph{form of function}, and not, like \(P_{\mu}\), a \emph{coefficient}.}
where \(R_{\mu}\) is a rational integer form of function of the \(\mu\)th order, may be satisfied by making
\[fx=\frac{c}{c-1}Nx+R_{\mu+1}\log x,\]
where the second term on the right hand side of the equation is a \emph{known} function of \(\log x\) of the \((\mu+1)\)th order.

Suppose now that the inequality \(\psi x-\psi\frac{x}{c}<Nx+R_{\mu}\log x\), where \(c>1\), is given, and it is desired to extract from this inequality an inferior\Sic{486} limit to \(\psi x\). It is only necessary to get a solution of the equation
\[fx-f\frac{x}{c}=Nx+R_{\mu}\log x.\]

We shall then have
\[\begin{aligned} &\psi x-\psi\frac{x}{c}<fx-f\frac{x}{c}, \\ &\psi\frac{x}{c}-\psi\frac{x}{c^2}<f\frac{x}{c}-f\frac{x}{c^2}, \\ &\psi\frac{x}{c^2}-\psi\frac{x}{c^3}<f\frac{x}{c^2}-f\frac{x}{c^3}, \\ &\ldots \\ &\ldots \end{aligned}\]
and consequently
\[fx-f\frac{x}{c^q}>\psi x-\psi\frac{x}{c^q}.\]
If then \(q\) be supposed to be taken such that \(\frac{x}{c^q}\), say \(z\), lies between 0 and 1, we shall have
\[fx-\psi x>fz,\]
and \emph{à fortiori} \(>R_{\mu+1}\log z\) (if \(N\) be positive, as is the case throughout the present investigation), where the right hand side of the inequality is a known rational integer function of \(\log z\). If then \(M\) be a number less than the least value that \(R_{\mu+1}\xi\) can assume between the limits \(\xi=0\), \(\xi=-\log c\), we shall have \(\psi x<fx-M\), and an inferior\Sic{487} limit will have been obtained to \(\psi x\).

\NFolio{S3}{536}In the first approximation (Serret, p. 234), where \(\mu=1\) and \(c=6\),
\[R_2\xi=\frac{5}{4\log 6}\xi^2+\frac{5}{4}\xi,\]
the minimum value of which is got by taking \(2\xi=-\log 6\) or \(\xi=-\log\surd 6\) (which happens to lie between the limits of \(\log 1\) and \(-\log 6\)) and gives \(M=\frac{-5\log 6}{16}\), so that \(\psi x<fx+\frac{5\log 6}{16}\). The actual value employed for the superior limit, as sufficiently near and more convenient for use, is \(fx+1\).

So in the general case we shall have \(fx-\psi x>M\) where \(M\) is any number less than the least value of \(R_{i+1}\xi\) for values of \(\xi\) lying between 0 and \(-\log c\). It may or may not be the absolute minimum of \(R_{i+1}\xi\) that has to be taken according as the value of \(\xi\) which gives this absolute minimum does or does not lie between 0 and \(-\log c\). In the latter case it may be either some other minimum, or one of the values of \(R_{i+1}\xi\) corresponding to the extreme values \(\xi=0\) and \(\xi=-\log c\), which might be found by trial. But a method practically better and sufficient for the demands made by the present investigation, would be to substitute zero in place of any term in the function of \(\xi\) of the form \(+K\xi^{2m}\) or \(-K\xi^{2m+1}\), and for any term of the form \(-K\xi^{2m}\) or \(+K\xi^{2m+1}\) to substitute \(-K(\log c)^{2m}\) and \(-K(\log c)^{2m+1}\) respectively.

For instance, in the case just considered we might have written
\[M=-\frac{5}{4}\log 6,\]
and the superior limit instead of being \(fx+1\) would have been \(fx+\frac{5}{4}\log 6\), which would practically have been just as good. With a view to a remark which will subsequently be made it is well to notice that the inequality
\[\psi x-\psi\frac{x}{c}>Nx+R_{\mu}\log x\]
may also be solved precisely in the same manner, and will give for an inferior limit to \(\psi x\) (using \(fx\) to signify the very same function as before) \(fx-M_1\), where (\(N\) being supposed positive) \(M_1=-N\log c+\) any quantity not less than the greatest value of a known rational integer function of a variable conditioned to lie between 0 and \(-\log c\), which may either be found by an exact algebraical process or by substituting 0 in those two cases where previously \(-\log c\), and \(-\log c\) in those other two cases where previously 0 was to be substituted for the variable.

The lemma needful for our purposes may now accordingly be stated in the following terms: \emph{If \(\psi x-\psi\frac{x}{c}\) is less or greater than \(Nx+\) a given rational integer function of \(\log x\) of any given order}, \(\psi x\) is less or greater than \(\frac{c}{c-1}Nx+\) a known (and easily determinable) rational integer function of \(\log x\) of the order next superior.

\NFolio{S3}{537}If the coefficients of \(x\) in the superior and inferior limits to \(\psi x\) at any stage of the investigation be called \(u\) and \(v\), I shall show that these values will serve to give (step by step) other superior and inferior limits where \(u\) and \(v\) are replaced by quantities \(u'\), \(v'\), such that \(u'<u\), \(v'>v\); \(u'\), \(v'\) being known linear functions of \(u\), \(v\). We shall thus be led to a system of two simultaneous linear equations of differences in order to obtain the effect of those changes repeated any number, finite or infinite, of times: but for greater clearness I shall begin with supposing that one of the two expressions \(u\), \(v\), namely, \(v\) (which undergoes far less modification than the other) is kept constant. There will then result a single scheme of successive substitutions leading to the construction of a single linear equation in differences.

The first step will then be as follows:
\[\begin{gathered} \psi x-\psi\frac{x}{6}<Ax+\frac{5}{2}\log x-\psi\frac{x}{7}+\psi\frac{x}{10} \\ <Ax+\frac{5}{2}\log x-\left(A\frac{x}{7}-\frac{5}{2}\log\frac{x}{7}-1\right)+\frac{6}{50}Ax+\frac{5}{4\log 6}\left(\log\frac{x}{10}\right)^2+\frac{5}{4}\log\frac{x}{10} \end{gathered}\]
or writing
\[\lambda=\log 6,\quad\mu=\log 7,\quad\nu=\log 10,\]
\[\psi x-\psi\frac{x}{6}<\frac{171}{175}Ax+\frac{5}{4\lambda}(\log x)^2+\left\{\left(\frac{25}{4}-\frac{5\nu}{2\lambda}\right)\log x+\frac{5\nu^2}{4\lambda}-\frac{5}{2}\mu-\frac{5}{4}\nu+1\right\}.\]
Hence
\[\psi x<\frac{1026}{875}Ax+P(\log x)^3+Q(\log x)^2+Rx\Sic{488}-M,\]
where first to find \(P\), \(Q\), \(R\), we have the three equations
\[\begin{aligned} 3P\lambda&=\frac{5}{4\lambda} \\ -3P\lambda^2+2Q\lambda&=\frac{25}{4}-\frac{5\nu}{2\lambda} \\ P\lambda^3-Q\lambda^2+R\lambda&=\frac{5\nu^2}{4\lambda}-\frac{5}{2}\mu-\frac{5}{4}\nu+1, \end{aligned}\]
that is,
\[P=\frac{5}{12\lambda^2};\quad Q=\frac{15}{4\lambda}-\frac{5\nu}{4\lambda^2};\quad R=-\frac{5}{12}+\frac{15}{4}-\frac{5\nu}{2\lambda}+\frac{5\nu^2}{4\lambda^2}-\frac{5\mu}{2\lambda}+\frac{1}{\lambda}.\]
Here \(P\) is positive; \(Q\), whose sign depends on that of \(3-\frac{\log 10}{\log 6}\), is also positive; and
\[\begin{aligned} R&=\frac{10}{3}+5\left(\frac{\nu}{2\lambda}-\frac{1}{2}\right)^2-\frac{5\mu-2}{2\lambda}-\frac{5}{4} \\ &=3\cdot33333\ldots+\cdot10160\ldots-2\cdot1570\ldots-1\cdot25 \\ &=3\cdot43493\ldots-3\cdot4070\ldots,\text{ which is also positive.} \end{aligned}\]
Hence we may make
\[M=-P\lambda^3-R\lambda,\]
or
\[-M=1+\frac{15}{4}\lambda-\frac{5(\mu+\nu)}{2}+\frac{5\nu^2}{4\lambda}=1\cdot2947.\]

\NFolio{S3}{538}It is quite possible, and even most likely, that the minimum of
\[P\lambda^3-Q\Sic{489}\lambda^2+R\lambda\]
(within the prescribed limits) would be found to exceed \(-1\) were it worth while to go through the arithmetical calculations necessary to obtain it, but it is quite sufficiently near for all practical purposes to use the value above determined, or even to take \(-M\) as great as 2 and to adopt for our new superior limit
\[\frac{171}{175}\Sic{490}Ax+P(\log x)^3+Q(\log x)^2+R\log x+2.\]

In like manner this new limit will enable us to find another, and it is obvious that the general form of the limit obtained after \(i\) of these steps have been gone through will be \(u_iAx+R_{i+2}\log x\), where
\[u_i=\frac{6}{5}\left(1-\frac{1}{7}+\frac{u_{i-1}}{10}\right),\quad\text{that is, }u_i-\frac{3u_{i-1}}{25}=\frac{36}{35}.\]
Putting
\[u_i=\omega_i+h\]
and making
\[\frac{22}{25}h=\frac{36}{35},\quad\text{that is, }h=\frac{90}{77},\]
we have
\[\omega_i-\frac{3}{25}\omega_{i-1}=0.\]
Hence
\[u_i=C\left(\frac{3}{25}\right)^i+\frac{90}{77}.\]

The ultimate value of \(u_i\) is therefore \(\frac{90}{77}\), and accordingly, by repeating the process indicated a sufficient number of times, we shall have for a superior limit \(\left(\frac{90}{77}-\epsilon_i\Sic{491}\right)Ax+R_{i+2}\log x\), where \(\epsilon_i\) may be made as small as we please by taking \(i\) sufficiently great, and thus the ultimate asymptotic ratio of the two limits is \(\frac{90}{77}\) instead of \(\frac{6}{5}\).

Another mode of approximation may be used, as shown in what follows. Since
\[\psi x-\psi\frac{x}{10}<Ax-\psi\frac{x}{6}+\psi\Sic{492}\frac{x}{7};\]
if we have found
\[\psi x<u_i'Ax+R_{i+2}\log x\]
we shall have
\[\psi x-\psi\frac{x}{10}<Ax+u_i'A\frac{x}{6}-A\frac{x}{7}+R'_{i+2}\log x,\]
and therefore
\[\psi x<u'_{i+1}Ax+R_{i+3}\log x,\]
where
\[u'_{i+1}=\frac{10}{9}\left\{1-\frac{1}{7}+\frac{1}{6}u_i'\right\}\]
that is,
\[u'_{i+1}-\frac{5}{27}u_i'=\frac{20}{21};\] \NFolio{S3}{539}or
\[u_i'=K\left(\frac{5}{27}\right)^i+h'\]
where
\[h'=\frac{27}{22}.\frac{20}{21}=\frac{90}{77}.\]

Thus \(h'=h\) and consequently also, if we suppose each of the two sorts of approximation to start from the same point, \(K=C\).

Hence the ultimate value of \(u_i\) and \(u_i'\) is the same, but the former method of approximation is to be preferred, as the same number of steps, that is, the same value of \(i\), makes \(C\left(\frac{5}{27}\right)^i+h\) always \(>C\left(\frac{3}{25}\right)^i+h\). The corresponding values of \(u_i\), \(u_i'\) have the same initial and final values, but for every intermediate value of \(i\), \(u_i<u_i'\). In fact \(u_i\), \(u_i'\) are ordinates to the same abscissa of two non-intersecting curves, having a common starting point and a common asymptote.

The maximum value of \(u_i'-u_i\) is found by making \(\left(\frac{5}{27}\right)^i-\left(\frac{3}{25}\right)^i\) a maximum, which takes place when \(i\) is the integer next above or next below the value
\[\frac{\log\log\frac{25}{3}-\log\log\frac{27}{5}}{\log\frac{25}{3}-\log\frac{27}{5}},\text{ which is obviously less than unity.}\]

Hence after the \emph{first} approximation \(u_i\) and \(u_i'\) are always drawing closer together.

We may now proceed to the more (but only very slightly more) advantageous method of approximation, namely, that in which the principal terms in both limits are simultaneously varied, decreasing as before in the superior, and now at the same time increasing in the inferior limit.

Suppose then that we have found
\[\begin{aligned} &\psi x<u_iAx+R_{i+2}\log x \\ &\psi x>v_iAx+R_{i+1}\log x; \end{aligned}\]
observing that \(\frac{v_i}{24}-\frac{u_i}{29}\) is always positive, we shall succeed in increasing the principal term of the inferior limit by writing
\[\psi x>Ax+v_iA\frac{x}{24}-u_iA\frac{x}{29}+R_{i+2}\log x,\]
and slightly more than previously diminishing the principal term in the superior limit by writing
\[\psi x-\psi\frac{x}{6}<Ax-v_iA\frac{x}{7}+u_iA\frac{x}{10}+R'_{i+2}\log x.\] \NFolio{S3}{540}We shall thus easily derive
\[\begin{aligned} &\psi x>v_{i+1}Ax+R_{i+2}\log x \\ &\psi x<u_{i+1}Ax+R_{i+3}\log x \end{aligned}\]
where
\[\begin{gathered} v_{i+1}=1+\frac{v_i}{24}-\frac{u_i}{29} \\ u_{i+1}=\frac{6}{5}\left(1-\frac{v_i}{7}+\frac{u_i}{10}\right)=\frac{6}{5}-\frac{6}{35}v_i+\frac{3}{25}u_i \end{gathered}\]
or, making
\[\begin{gathered} v_i=v_i'+f,\quad u_i=u_i'+e, \\ v'_{i+1}-\frac{1}{24}v_i'+\frac{1}{29}u_i'=0 \\ u'_{i+1}-\frac{3}{25}u_i'+\frac{6}{35}v_i'=0, \end{gathered}\]
if
\[\frac{23}{24}f+\frac{1}{29}e=1,\quad\frac{6}{35}f+\frac{22}{25}e=\frac{6}{5}.\]
So that, calling \(\rho_1\), \(\rho_2\) the roots of
\[\begin{vmatrix} \rho-\frac{1}{24}; & \frac{1}{29} \\ \frac{6}{35}; & \rho-\frac{3}{25} \end{vmatrix}=0,\]
\[\begin{aligned} &u_i=C_1\rho_1^i+C_2\rho_2^i+e \\ &v_i=C_1'\rho_1^i+C_2'\rho_2^i+f. \end{aligned}\]
The equation for finding \(\rho_1\), \(\rho_2\) is
\[\rho^2-\frac{97}{600}\rho-\frac{37}{40600}=0,\]
whence
\[\rho_1=\cdot167253\ldots,\quad\rho_2=\cdot005637\Sic{493}\ldots.\]
Also the equations in \(e\), \(f\) give \(e\), \(f\) (the values of \(u_{\infty}\), \(v_{\infty}\)) as follows:
\[e=\frac{59595}{50999},\quad f=\frac{51072}{50999}.\]

If there were any use in obtaining the values of the disposable constants they could of course be obtained from the equations
\[\begin{aligned} &C_1+C_2+e=u_0=\frac{6}{5}, & &C_1\rho_1+C_2\rho_2+e=u_1=\frac{1026}{875}, \\ &C_1'+C_2'+f=v_0=1, & &C_1'\rho_1+C_2'\rho_2+f=v_1=\frac{3481}{3480}. \end{aligned}\]
The asymptotic ratio of the two limits is
\[\frac{e}{f}=\frac{59595}{51072}=\frac{6}{7}\Sic{494}+\frac{11}{51072}.\]

\NFolio{S3}{541}Various other modes of approximation may be adopted, but it will be found that no smaller value can be obtained for the asymptotic ratio than that above given: the value of \(u_{\infty}\) cannot be made less than \(\frac{59595}{50999}\), nor the value of \(v_{\infty}\) greater than \(\frac{51072}{50999}\).

Thus for example, making use of the inequality
\[\psi x-\psi\frac{x}{6}>Ax-\psi\frac{x}{7}+\psi\frac{x}{24}-\psi\frac{x}{29}+R(\log x),\]
we might by the lemma obtain
\[\psi x>\frac{6}{5}A\left(1-\frac{u_i}{7}-\frac{u_i}{29}+\frac{v_i}{24}\right)\Sic{495}+R_{i+3}\log x,\]
and consequently
\[v_{i+1}=\frac{6}{5}\left(1-\frac{u_i}{7}-\frac{u_i}{29}+\frac{v_i}{24}\right);\]
combining which with the previous equation for \(u_{i+1}\) we should have for finding \(u_{\infty}\), \(v_{\infty}\), say \(e'\), \(f'\), the two equations,
\[\begin{aligned} &\frac{19}{24}f'+\frac{36}{203}e'=1, \\ &\frac{6}{35}f'+\frac{22}{25}e'=\frac{6}{5}, \end{aligned}\]
and consequently
\[e'=\frac{331905}{284029},\quad f'=\frac{284424}{284029}.\]
Reduced to decimals
\[\begin{aligned} &e=1\cdot16855\ldots, & &f=1\cdot00143\ldots, \\ &e'=1\cdot16856\ldots, & &f'=1\cdot00125\ldots. \end{aligned}\]

It may be noticed that \(eA=1\cdot006774\Sic{496}\ldots\), \(fA=\cdot992619\Sic{497}\ldots\) of which the sum is nearly \(1\cdot999394\), and their mean nearly \(\cdot999697\), whereas the mean of \(A\) and \(\frac{6A}{5}\) (the original coefficients of \(x\) in the limits) is nearly \(1\cdot01342\). Thus the new mean is more than 44 times nearer than the latter to the true asymptotic value deducible from the empirical formula.

Were it desired merely to find superior and inferior limits to \(\psi x\) in the form obtained in Tchebycheff's method, it would (as already indicated) have been sufficient to have taken for \(Vx\), \(Tx-2T\frac{x}{2}\), which would have led to the inequalities
\[\begin{aligned} &\psi x>(\log 2)x+R_1\log x, \\ &\psi x<2(\log 2)x+R_2\log x, \end{aligned}\]
but the asymptotic ratio being here 2, these limits could not have conducted \NFolio{S3}{542}to a proof of M. Bertrand's postulate. If, however, we were to take \(Vx=Tx-T\frac{x}{2}-T\frac{x}{3}-T\frac{x}{6}\) we should obtain
\[\begin{aligned} &Vx>Bx+R_1\log x, \\ &Vx<Bx+R_1'\log x, \end{aligned}\]
where
\[B=\frac{1}{2}\log 2+\frac{1}{3}\log 3+\frac{1}{6}\log 6=1\cdot0114043,\]
and
\[Vx=\psi x+\psi\frac{x}{5}-2\psi\frac{x}{6}+\psi\frac{x}{7}+\psi\frac{x}{11}-2\psi\frac{x}{12}+\ldots,\]
when we should obtain
\[\begin{aligned} &\psi x-\psi\frac{x}{6}<Bx+R_1'\log x, \\ &\psi x<\frac{6}{5}Bx+R_2\log x, \end{aligned}\]
and again
\[\begin{aligned} &\psi x+\psi\frac{x}{5}>Bx+R_1\log x, \\ &\psi x>B\left(1-\frac{6}{25}\right)x+R_2'\log x. \end{aligned}\]

Here the asymptotic ratio of the two limits is \(\frac{30}{19}\), which being less than 2, the formulae above indicated would suffice to prove M. Bertrand's postulate, and would lead to an equation somewhat simpler in form than that led to by M. Tchebycheff's process, but whose greatest root would be considerably larger than that found by the established method; so that there would be a larger number of verifications of the postulate to be made for the lower numbers: this, however, is really a matter of very trifling importance, as the needful verifications could be made even up to 100,000 if necessary, by throwing a rapid glance over a few leaves of Burckhardt's tables.

It is noticeable that the limits above found by giving \(Vx\) the form \(Tx-2T\frac{x}{2}\) are the \emph{only} limits that can be got in such case; no process of successive approximation being here possible, on account of the too close contiguity of the successive denominators in \(\psi x-\psi\frac{x}{2}+\psi\frac{x}{3}\ldots\).

Such, however, would not be the case were we to use \(Vx\) to signify \(Tx-T\frac{x}{2}-T\frac{x}{3}-T\frac{x}{6}\), and consequently
\[Vx=\psi x+\psi\frac{x}{5}-2\psi\frac{x}{6}+\psi\frac{x}{7}+\psi\frac{x}{11}-2\psi\frac{x}{12}+\psi\frac{x}{13}\ldots.\]

\NFolio{S3}{543}The limits expressed by the inequalities
\[\begin{aligned} &\psi x<u_iBx+\ldots, \\ &\psi x>v_iBx+\ldots, \end{aligned}\]
would lead to the narrower limits
\[\begin{aligned} &\psi x<u_{i+1}Bx+\ldots, \\ &\psi x>v_{i+1}Bx+\ldots, \end{aligned}\]
where
\[\begin{aligned} &u_{i+1}=\frac{6}{5}\left(1-\frac{v_i}{7}+\frac{u_i}{12}\right), \\ &v_{i+1}=1-\frac{u_i}{5}+\frac{v_i}{6}-\frac{u_i}{11}, \end{aligned}\]
that is to say
\[\begin{gathered} u_{i+1}-\frac{u_i}{10}+\frac{6v_i}{35}-\frac{6}{5}=0, \\ \frac{u_i}{5}+\frac{u_i}{11}+v_{i+1}-\frac{v_i}{6}-1=0. \end{gathered}\]

Hence, using as before \(e\), \(f\) to indicate the ultimate values of \(u_i\), \(v_i\), we should have
\[\begin{aligned} 21e+4f-28&=0, \\ 96e+275f-330&=0, \end{aligned}\]
and consequently
\[e=\frac{6380}{5391},\quad f=\frac{4242}{5391},\]
and
\[\frac{e}{f}=\frac{6380}{4242}=\frac{3}{2}+\frac{1}{249\frac{9}{17}},\]
which is the ultimate value of the asymptotic ratio, of which the initial value was \(\frac{30}{19}\), that could be found by this method.

In every such kind of series as I have denoted by \(Vx\), it is obvious that the sum of the multiples of \(x\) under the sign of \(\psi\) in \(Vx\) is equal to the coefficient of \(x\) in either limit to \(Vx\). Thus, for example, in Tchebycheff's series, if we take \(n\) a multiple of 30, and make \(S_n=1+\frac{1}{2}+\frac{1}{3}+\ldots+\frac{1}{n}\), the sum of \(n\) terms of \(1-\frac{1}{6}+\frac{1}{7}-\frac{1}{10}+\frac{1}{11}\ldots\)
\[\begin{aligned} &=\left(1-\frac{1}{2}-\frac{1}{3}-\frac{1}{5}+\frac{1}{30}\right)S_n+\frac{1}{2}\left(\frac{1}{\frac{1}{2}n+1}+\frac{1}{\frac{1}{2}n+2}+\ldots+\frac{1}{n}\right) \\ &+\frac{1}{3}\left(\frac{1}{\frac{1}{3}n+1}+\frac{1}{\frac{1}{3}n+2}+\ldots+\frac{1}{n}\right)+\frac{1}{5}\left(\frac{1}{\frac{1}{5}n+1}+\frac{1}{\frac{1}{5}n+2}+\ldots+\frac{1}{n}\right) \\ &-\frac{1}{30}\left(\frac{1}{\frac{1}{30}n+1}+\frac{1}{\frac{1}{30}n+2}+\ldots+\frac{1}{n}\right); \end{aligned}\] \NFolio{S3}{544}and the multiplier of \(S_n\) being always 0, it follows that the sum of an infinite number of the consecutive terms
\[=\frac{1}{2}\log 2+\frac{1}{3}\log 3+\frac{1}{5}\log 5-\frac{1}{30}\log 30=A.\]

It may not unreasonably be conjectured that whilst nothing more can be done with the Tchebycheffian \(Vx\), it may be possible to find such other form of function in lieu of it, or such infinite succession of different forms of function, as may either directly or by successive approximation bring the coefficients of \(x\) in the two limits as near as we please to one another, at the expense, of course, of proportionally lengthening out the residues, or tails as they might be termed, of the two limits. Could this be done, it is easy to demonstrate that the limit thus continually approached from opposite sides must be unity, as indicated in advance by Legendre's empirical formula. For this purpose it will be sufficient to use the simplest form of \(Vx\), namely, \(Tx-2T\frac{x}{2}\), whence we obtain
\[\begin{aligned} &\psi x-\psi\frac{x}{2}+\psi\frac{x}{3}\ldots>\log 2.x(1+\epsilon_x), \\ &\psi x-\psi\frac{x}{2}+\psi\frac{x}{3}\ldots<\log 2.x(1+\eta_x), \end{aligned}\]
\(\epsilon_x\), \(\eta_x\) being known logarithmic quantities which vanish when \(x=\infty\).

For suppose it possible to prove that, with a value of \(h\) capable of being made less than any assignable quantity,
\[\begin{aligned} &\psi x>Q(1-h)x+Gx, \\ &\psi x<Q(1+h)x+Fx, \end{aligned}\]
where \(\frac{Fx}{x}\), \(\frac{Gx}{x}\) may be made as small as we please by taking \(x\) sufficiently large, (I mean by taking \(x\) greater than some certain value \(\xi\)). Then
\[\begin{aligned} (1+\epsilon_x)\log 2.x&<\psi x-\psi\frac{x}{2}+\psi\frac{x}{3}\ldots-\psi\frac{x}{2m} \\ &<Q(1+h)x\left(1-\frac{1}{2}+\frac{1}{3}\ldots-\frac{1}{2m}\right) \\ &\quad+Fx-F\frac{x}{2}+F\frac{x}{3}\ldots-F\frac{x}{2m}. \end{aligned}\]

Let \(\xi\) be taken so great that for all values of \(x\) greater than \(\frac{\xi}{2m}\), \(\frac{Fx}{x}\) shall be less in absolute numerical value than \(\frac{k}{2m}\), where \(k\) is an \emph{arbitrary} positive quantity: then, if we take \(x>\xi\), the sum of the absolute values of \(Fx\), \(F\frac{x}{2}\), \(F\frac{x}{3}\), \(\ldots F\frac{x}{2m}\), is less than \(kx\); and \emph{à fortiori}
\[Fx-F\frac{x}{2}+F\frac{x}{3}\ldots-F\frac{x}{2m}<kx.\] \NFolio{S3}{545}Therefore
\[Q(1+h)\log 2.x>(1+\epsilon_x)\log 2.x-kx.\]

Hence, \(Q\) being greater than \(\frac{1+\epsilon_x}{1+h}-\frac{k}{(1+h)\log 2}\), and \(\epsilon_x\), \(h\), \(k\) being all three capable of becoming indefinitely small, \(1-Q\) cannot be a finite positive quantity; which amounts to saying that \(1-Q\) cannot be positive.

In precisely the same manner, dealing with the other limit to \(Vx\) and stopping in its development at the term \(\psi\frac{x}{2m+1}\) (instead of stopping at the term \(-\psi\frac{x}{2m}\)) it may be proved that \(1-Q\) cannot be negative. Hence \(1-Q\) must be zero, that is, \(Q=1\). \textsc{q. e. d.}

We have thus determined what is the common limit to which the principal terms in the superior and in the inferior limits of \(\psi x\) are bound to approximate, on the supposition of the possibility of formulae being discoverable admitting of the interval between these principal terms being capable of being made as small as we please. But to pronounce with certainty upon the existence of such possibility, we shall probably have to wait until some one is born into the world as far surpassing Tchebycheff in insight and penetration as Tchebycheff has proved himself superior in these qualities to the ordinary run of mankind.

\UnitStart{62}{PAPER 62}{62. On the Solution of a Certain Class of Difference or Differential Equations}
\NFolio{S3}{546}\PaperTitle{On the Solution of a Certain Class of Difference or Differential Equations}
\SourceLine{\emph{American Journal of Mathematics}, \textsc{iv}. (1881), pp. 260--265.}
\textsc{Casting} my eye over Mr Moulton's valuable edition of Boole's \emph{Treatise on Finite Differences} (see pp. 229--231), I was gratified to find that he had embalmed in it a solution that I had given many years ago, of an equation in differences, of the simple but very general form expressed by equating to zero or to \(Pm^x\) the persymmetrical determinant
\[\begin{vmatrix} u_x & u_{x+1} & \ldots & u_{x+i} \\ u_{x+1} & u_{x+2} & \ldots & u_{x+i+1} \\ u_{x+2} & u_{x+3} & \ldots & u_{x+i+2} \\ \hdotsfor{4} \\ \hdotsfor{4} \\ u_{x+i} & u_{x+i+1} & \ldots & u_{x+2i} \end{vmatrix}\]
which is of the \(i\Sic{498}\)th degree and \(2i\)th order.

To fix the ideas, let us consider the simple case
\[u_xu_{x+2}-u^2_{x+1}=Pm^x,\]
of which, when \(P=0\), the solution is \(u_x=A\alpha^x\), \(A\) and \(\alpha\) being both arbitrary, but for \(P\) not zero is expressed by \(u_x=\pm(A\alpha^x+B\beta^x)\) with the conditions
\[\alpha\beta=m,\quad AB(\alpha-\beta)^2=P\]
which solution as an \emph{obiter dictum} I may remark may easily be converted into the simpler and more explicit form
\[(\sin\beta)^2u_x^2+P\{\sin(\alpha+\beta x)\}^2m^{x-1}=0\]
where \(\alpha\), \(\beta\) are arbitrary constants.

If we proceed now to verify the solution in its original form, we shall immediately be led to perceive a certain generalization which the given equation may be made to undergo without ceasing to be soluble---the solution however becoming narrowed from a general to a special one: whether particular or singular I shall not discuss.

\NFolio{S3}{547}If we write \(u_x=A\alpha^x+B\beta^x\), the determinant becomes
\[\begin{vmatrix} A\alpha^x+B\beta^x, & A\alpha^{x+1}+B\beta^{x+1} \\ A\alpha^{x+1}+B\beta^{x+1}, & A\alpha^{x+2}+B\beta^{x+2} \end{vmatrix}\]
which is equal to \(AB(\alpha-\beta)^2(\alpha\beta)^x\); this is the verification spoken of: but, as a consequence, it is apparent that we must have
\[\begin{aligned} &\begin{vmatrix} A\alpha^x+B\beta^x+C\gamma^x, & A\alpha^{x+1}+B\beta^{x+1}+C\gamma^{x+1} \\ A\alpha^{x+1}+B\beta^{x+1}+C\gamma^{x+1}, & A\alpha^{x+2}+B\beta^{x+2}+C\gamma^{x+2} \end{vmatrix} \\ &=AB(\alpha-\beta)^2(\alpha\beta)^x+BC(\beta-\gamma)^2(\beta\gamma)^x+CA(\gamma-\alpha)^2(\gamma\alpha)^x. \end{aligned}\]
Hence we can solve the equation
\[u_xu_{x+2}-u^2_{x+1}=Pl^x+Qm^x+Rn^x,\]
namely, we may write
\[u_x+A\alpha^x+B\beta^x+C\gamma^x=0,\]
where
\[\begin{gathered} \beta\gamma=l,\quad\gamma\alpha=m,\quad\alpha\beta=n, \\ AB(\alpha-\beta)^2=R,\quad BC(\beta-\gamma)^2=P,\quad CA(\gamma-\alpha)^2=Q, \end{gathered}\]
that is to say
\[\begin{gathered} \alpha=\surd\left(\frac{mn}{l}\right),\quad\beta=\surd\left(\frac{nl}{m}\right),\quad\gamma=\surd\left(\frac{lm}{n}\right), \\ A=\surd\left(\frac{QR}{P}\right)\frac{(\beta-\gamma)}{(\alpha-\beta)(\alpha-\gamma)},\quad B=\surd\left(\frac{RP}{Q}\right)\frac{(\gamma-\alpha)}{(\beta-\alpha)(\beta-\gamma)}, \\ C=\surd\left(\frac{PQ}{R}\right)\frac{(\alpha-\beta)}{(\gamma-\alpha)(\gamma-\beta)}; \end{gathered}\]
or calling
\[\begin{gathered} \surd(lmn)=g,\quad\surd(PQR)=G, \\ \alpha=\frac{g}{l},\quad\beta=\frac{g}{m},\quad\gamma=\frac{g}{n}, \\ A=\frac{G}{g}.\frac{(n-m)l^2}{(l-m)(l-n)P},\quad B=\frac{G}{g}.\frac{(l-n)m^2}{(m-n)(m-l)Q}, \\ C=\frac{G}{g}.\frac{(m-l)n^2}{(n-l)(n-m)R}. \end{gathered}\]
The result therefore in its rational unambiguous form is
\[PQR(lm-mn)^2(mn-nl)^2(nl-lm)^2(lmn)^{2x-1}u_x^2=\{\Sigma(lm-ln)QR(mn)^x\}^2.\]

When any of the quantities \(P\), \(Q\), \(R\) vanish, or any of the quantities \(l\), \(m\), \(n\) vanish or become equal to one another, the solution fails.

We shall, however, easily obtain a compensatory form of equation supplying the place of two of the exponentials, and another supplying the place of all three becoming identical, and the solution of these substituted forms may be deduced from that of the original form of the equation.

\NFolio{S3}{548}Thus, first, let
\[\left.\begin{aligned} &m=(1+\epsilon)\mu, & &n=(1-\epsilon)\mu \\ &Q=\frac{1}{2}\left(S+\frac{T}{\epsilon}\right), & &R=\frac{1}{2}\left(S-\frac{T}{\epsilon}\right) \end{aligned}\right\}\text{ where }\epsilon\text{ is an infinitesimal.}\]
Then the equation becomes
\[u_xu_{x+2}-u^2_{x+1}=Pl^x+S\mu^x+Tx\mu^x\]
and the solution in its unreduced form is
\[u_x=A\alpha^x+B\beta^x+C\gamma^x,\]
where
\[\alpha=\surd\frac{\mu^2}{l},\quad\beta=(1-\epsilon)\surd l,\quad\gamma=(1+\epsilon)\surd l,\]
and
\[\begin{aligned} A&=\surd\left(\frac{PR}{Q}\Sic{499}\right)\frac{\beta-\gamma}{(\alpha-\beta)(\alpha-\gamma)}=\frac{T}{\surd(-P)}\frac{\surd l}{\left\{\surd\left(\frac{\mu^2}{l}\right)-\surd l\right\}^2}=\frac{T}{\surd(-P)}.\frac{l^{\frac{3}{2}}}{(\mu-l)^2} \\ B&=\surd\left(\frac{PR}{Q}\right)\frac{\gamma-\alpha}{(\beta-\alpha)(\beta-\gamma)} \\ &=\surd(-P)\left(1-2\epsilon\frac{S}{T}\right)\frac{\surd l-\surd\left(\frac{\mu^2}{l}\right)+\surd(l)\epsilon}{\surd l-\surd\left(\frac{\mu^2}{l}\right)-\surd(l)\epsilon}\div(-2\epsilon\surd l) \\ &=\surd(-P)\left\{\frac{-1}{2\surd(l)\epsilon}+\frac{S}{T\surd l}-\frac{\surd l}{l-\mu}\right\} \\ C&=\surd(-P)\left\{\frac{1}{2\surd(l)\epsilon}+\frac{S}{T\surd l}-\frac{\surd l}{l-\mu}\right\}. \end{aligned}\]

Hence
\[\begin{aligned} B\beta^x+C\gamma^x&=\surd(-P)l^{\frac{x-1}{2}}\left\{\begin{aligned} &(1+x\epsilon)\left(\frac{1}{2\epsilon}+\frac{S}{T}-\frac{l}{l-\mu}\right) \\ &+(1-x\epsilon)\left(-\frac{1}{2\epsilon}+\frac{S}{T}-\frac{l}{l-\mu}\right) \end{aligned}\right\} \\ &=\surd(-P)\left\{2\left(\frac{S}{T}-\frac{l}{l-\mu}\right)+x\right\}l^{\frac{x-1}{2}}; \end{aligned}\]
so that
\[\surd(-lP)u_x=T\left(\frac{l}{\mu-l}\right)^2\left(\frac{\mu^2}{l}\right)^{\frac{x}{2}}-P\left(\frac{2S}{T}-\frac{2l}{l-\mu}+x\right)l^{\frac{x}{2}}\]
or
\[Pl^{x+1}u_x^2+\left\{T\left(\frac{l}{\mu-l}\right)^2\mu^x-P\left(\frac{2S}{T}+\frac{2l}{\mu-l}+x\right)l^x\right\}^2=0\]
will satisfy the given equation
\[u_xu_{x+2}-u^2_{x+1}=Pl^x+S\mu^x+Tx\mu^x.\]

When \(T=0\) the solution fails, as we know \emph{à priori} it ought to do.

\NFolio{S3}{549}When \(S=0\) it takes the form
\[Pl^{x+1}u_x^2+\left\{T\left(\frac{l}{\mu-l}\right)^2\mu^x-P\left(\frac{2l}{\mu-l}+x\right)l^x\right\}^2=0.\]

We might, by an analogous process, writing \((1+\epsilon)\), \((1+\rho\epsilon)\), \((1+\rho^2\epsilon)\) in lieu of \(l\), \(m\), \(n\), and giving \(P\), \(Q\), \(R\) appropriate values involving \(\epsilon^2\) as well as \(\epsilon\), render \(\Sigma Pl^x\) a finite function of the form \((S+Tx+Ux^2)\lambda^x\), and deduce the solution of \(u_xu_{x+2}-u^2_{x+1}=(S+Tx+Ux^2)\lambda^x\) as a particular case of the solution of the general equation. But as we can easily see that the unreduced form of the solution must be \(u_x=\lambda^{\frac{x}{2}}(A+Bx+Cx^2)\), it will be easier to find \(A\), \(B\), \(C\) immediately from the equation
\[\begin{vmatrix} A+Bx+Cx^2 & A+B(x+1)+C(x+1)^2 \\ A+B(x+1)+C(x+1)^2 & A+B(x+2)+C(x+2)^2 \end{vmatrix}\]
or
\[\begin{vmatrix} A+Bx+Cx^2 & A+B(x+1)+C(x+1)^2 \\ B+C+2Cx & B+3C+2Cx \end{vmatrix}\]
or
\[\begin{vmatrix} A+Bx+Cx^2 & B+C+2Cx \\ B+C+2Cx & 2C \end{vmatrix}=S+Tx+Ux^2.\]
Hence
\[-2C^2=U,\quad-2BC-4C^2=T,\quad2AC-(B+C)^2=S.\]
Hence
\[\begin{gathered} C=\surd\left(\frac{-U}{2}\right),\quad B=-2C-\frac{T}{2C}=-\surd(-2U)-\frac{T}{\surd(-2U)}=\frac{2U+T}{\surd(-2U)}\Sic{500}, \\ A=\frac{S+(B+C)^2}{2C}=\frac{S+\left\{\surd\left(\frac{-U}{2}\right)+\frac{T}{\surd(-2U)}\right\}^2}{\surd(-2U)}=\frac{-2SU+(T+U)^2}{-2U\surd(-2U)}, \end{gathered}\]
or
\[8U^3u_x^2+\{2U^2x^2\Sic{501}+(4U^2-2UT)x+2SU-(T+U)^2\}\Sic{502}\lambda^x=0\]
is the required primitive of the given equation.

The method may obviously be extended to any equation of the given form: that is to say when the persymmetrical determinant which it contains is of the degree \(i\) and is equated to \((i+1)\) multiples of exponentials each of the form \(Pl^x\) an integral of it can be found, and if these \(i\Sic{503}\) exponentials be subdivided into partial groups of \(\epsilon\), \(\epsilon'\), \(\epsilon''\ldots\) terms in a group, then instead of the \(\epsilon\) multiples of exponentials belonging to any group may be substituted
\[(P_1+P_2x+P_3x^2+\ldots+P_{\epsilon}x^{\epsilon-1})l^x,\]
and the solution of the equation so modified may be deduced from the solution first mentioned as a particular case thereof.

It will be sufficient for all reasonable purposes of illustration briefly to consider the case of
\[\begin{vmatrix} u_x & u_{x+1} & u_{x+2} \\ u_{x+1} & u_{x+2} & u_{x+3} \\ u_{x+2} & u_{x+3} & u_{x+4} \end{vmatrix}=Pl^x+Qm^x+Rn^x+Sp^x.\] \NFolio{S3}{550}An integral of this may be found by writing
\[u_x=A\alpha^x+B\beta^x+C\gamma^x+D\delta^x,\]
where
\[\begin{gathered} \beta\gamma\delta=l,\quad\alpha\gamma\delta=m,\quad\alpha\beta\delta=n,\quad\alpha\beta\gamma=p, \\ BCD\zeta(\beta, \gamma, \delta)=P,\quad ACD\zeta(\alpha, \gamma, \delta)=Q,\quad ABD\zeta(\alpha, \beta, \delta)=R, \\ ABC\zeta(\alpha, \beta, \gamma)=S, \end{gathered}\]
\(\zeta\) meaning the product of the squared differences of the letters which it governs. We have thus
\[\alpha=\frac{g}{l},\quad\beta=\frac{g}{m},\quad\gamma=\frac{g}{n},\quad\delta=\frac{g}{p},\]
where
\[g={}^3\surd(lmnp)\]
and
\[A^3B^3C^3D^3[\zeta(\alpha, \beta, \gamma, \delta)]^2=PQRS,\]
so that writing
\[\begin{gathered} G=\left\{\frac{PQRS}{[\zeta(\alpha, \beta, \gamma, \delta)]^2}\right\}^{\frac{1}{3}}=\frac{1}{g^8}\frac{(PQRS)^{\frac{1}{3}}}{\left\{\zeta\left(\frac{1}{l}, \frac{1}{m}, \frac{1}{n}, \frac{1}{p}\right)\right\}^{\frac{2}{3}}}, \\ A=\zeta(\beta, \gamma, \delta)\frac{G}{P};\quad B=\zeta(\alpha, \gamma, \delta)\frac{G}{Q};\quad C=\zeta(\alpha, \beta, \delta)\frac{G}{R};\quad D=\zeta(\alpha, \beta, \gamma)\frac{G}{S}; \end{gathered}\]
and thus
\[(PQRS)^2(lmnp)^8\left\{\zeta\left(\frac{1}{l}, \frac{1}{m}, \frac{1}{n}, \frac{1}{p}\right)\right\}^2u_x^3=(lmnp)^x\{\Sigma QRS\zeta(\beta, \gamma, \delta)l^{-x}\}^3\]
or
\[\left\{PQRS\zeta\left(\frac{1}{l}, \frac{1}{m}, \frac{1}{n}, \frac{1}{p}\right)\right\}^2u_x^3=(lmnp)^{x-2}\left\{\Sigma QRS\zeta\left(\frac{1}{m}, \frac{1}{n}, \frac{1}{p}\right)l^{-x}\right\}^3.\]

It is scarcely necessary to add that all the above conclusions continue to hold, when, on the left hand side of the equation for \(u_{x+h}\) we write \(\left(\frac{d}{dx}\right)^hy\) and at the same time for any exponential \(l^x\) on the right hand side substitute \(e^{lx}\).

Thus for instance we may in general find an integral of
\[yy''-y'^2=Ae^{hx}+Be^{kx}\cos(\alpha x+\beta)\]
or again of
\[(yy''-y'^2)y''''-y(y''')^2+2y'y''y'''-y''^3=Ae^{hx}\cos(\alpha x+\beta)+Be^{kx}\cos(\gamma x+\delta).\]

\UnitStart{63}{PAPER 63}{63. Note on the Theory of Simultaneous Linear Differential or Difference Equations with Constant Coefficients}
\NFolio{S3}{551}\PaperTitle{Note on the Theory of Simultaneous Linear Differential or Difference Equations with Constant Coefficients}
\SourceLine{\emph{American Journal of Mathematics}, \textsc{iv}. (1881), pp. 321--326.}
\textsc{This} theory is virtually the same for differential as for finite-difference equations. The mere verbal part of the exposition being somewhat easier for the former of the two, I shall prefer in the first instance to deal with them, although the applications are more interesting when made to bear on the latter. Simple to the last degree as are the method of solution and the nature of the result, I do not find the one or the other set out, or even indicated, except in the most perfunctory manner, in the ordinary text-books. This brief notice, designed for the junior readers of the \emph{Journal}, is intended to supply the lacuna.

Let \(u_{j,k}\) denote a linear function, with constant coefficients, of \(\omega_k\) and of its first \(\epsilon_j\) derivatives in respect to \(t\).

Let
\[\begin{aligned} &u_{1,1}+u_{1,2}+\ldots+u_{1,i}=0, \\ &u_{2,1}+u_{2,2}+\ldots+u_{2,i}=0, \\ &\ldots \\ &u_{i,1}+u_{i,2}+\ldots+u_{i,i}=0, \end{aligned}\]
be the system of differential equations proposed for integration.

Call
\[\epsilon_1+\epsilon_2+\ldots+\epsilon_i=\sigma.\]

The process of arriving at the reducing equation for any one of the variables is after the manner of the dialytic method of elimination, namely:

\NFolio{S3}{552}Along with the first equation take each of its \((\sigma-\epsilon_1)\)th derivatives, with the second equation each of its \((\sigma-\epsilon_2)\)th derivatives, \(\ldots\) and with the \(i\)th equation each of its \((\sigma-\epsilon_i)\)th derivatives.

There will thus come into existence \((\sigma+1)i-(\epsilon_1+\epsilon_2+\ldots+\epsilon_i)\), that is, \(i(\sigma+1)-\sigma\) equations between the \(i(\sigma+1)\) quantities
\[\begin{aligned} &\omega_1, & &\delta_t\omega_1, \ldots\delta_t^{\sigma}\omega_1, \\ &\omega_2, & &\delta_t\omega_2, \ldots\delta_t^{\sigma}\omega_2, \\ &\ldots \\ &\omega_i, & &\delta_t\omega_i, \ldots\delta_t^{\sigma}\omega_i. \end{aligned}\]

If we omit those which appear in any one of the lines above written, there will remain \((\sigma+1)(i-1)\) or \(i(\sigma+1)-\sigma-1\) which might be eliminated between the \(i(\sigma+1)-\sigma\) equations, and there would thus result an equation between the quantities contained in the omitted line. This elimination, it will presently be seen, there is no occasion to perform; the noticeable algebraical fact about it is, that supposing it were performed, the form of the equation resulting between \(\omega_k\), \(\delta_t\omega_k\), \(\ldots\delta_t^{\sigma}\omega_k\) is invariable, whichever of the numbers 1, 2, 3, \(\ldots i\) be the value assigned to \(k\).

Let the order of the highest derivative of each \(\omega\) be reduced by one unit below the highest order previously taken, then there will be \(i\sigma-\sigma\) or \((i-1)\sigma\) equations connecting the \(i\sigma\) quantities
\[\begin{aligned} &\omega_1, & &\delta_t\omega_1, \ldots\delta_t^{\sigma-1}\omega_1, \\ &\omega_2, & &\delta_t\omega_2, \ldots\delta_t^{\sigma-1}\omega_2, \\ &\ldots \\ &\omega_i, & &\delta_t\omega_i, \ldots\delta_t^{\sigma-1}\omega_i, \end{aligned}\]
and accordingly, if we omit the \(\sigma\) quantities which appear in any one (say the first) of the above lines, the remaining \((i-1)\sigma\) quantities may each of them be expressed as linear functions of \(\omega_1\) and its \((\sigma-1)\) derivatives: but the elimination previously indicated would lead to a homogeneous linear equation between \(\omega_1\) and its \(\sigma\) derivatives, and if in that, each argument \(\delta_t^{\lambda}\omega_1\) be replaced by \(h^{\lambda}\) and \(\lambda_1\), \(\lambda_2\), \(\ldots\lambda_{\sigma}\Sic{504}\) be the \(\sigma\) roots of the algebraical equation so formed, it follows from the ordinary theory for a single equation that \(\omega_1\) (provided the given equations, and consequently the resulting ones, be left in their general form) will be of the form
\[{}^1C_1e^{h_1t}+{}^1C_2e^{h_2t}+\ldots+{}^1C_{\sigma}e^{h_{\sigma}t},\]
and consequently by virtue of the previous remark \(\omega_2\), \(\omega_3\), \(\ldots\omega_k\) will be of the same form as \(\omega_1\) (but, of course, with different coefficients), that is to say, the \(\sigma\) roots \(h_1\), \(h_2\), \(\ldots h_{\sigma}\) are the same for the equation in \(\sigma_k\) as for the equation in \(\sigma_1\Sic{505}\), so that the coefficients in the equation between \(\omega_k\) and its \(\sigma\) derivatives are, as premised, independent of the value of \(k\).

\NFolio{S3}{553}Finally, to determine the equation whose roots are \(h_1\), \(h_2\), \(\ldots h_{\sigma}\), let \({}^1Ce^{ht}\), one of the terms in the general value, be taken as a particular value of \(\omega_1\), which with corresponding values of the other \(\omega\)'s will serve to satisfy the given equations; \(\omega_2\), \(\omega_3\), \(\ldots\omega_i\) being each of them linear functions of \(\omega\) and derivatives of \(\omega\), must be of the forms \({}^2Ce^{ht}\), \({}^3Ce^{ht}\), \(\ldots{}^iCe^{ht}\), so that \(\omega_1\), \(\omega_2\), \(\ldots\omega_i\) and the derivatives of each of them will contain the common factor \(e^{ht}\), and by substitution in the original equations we shall obtain a system of simultaneous algebraical equations leading to the equation
\[\begin{vmatrix} R_{1,1}, & R_{1,2} & \ldots & R_{1,i} \\ R_{2,1}, & R_{2,2} & \ldots & R_{2,i} \\ \hdotsfor{4} \\ R_{i,1}, & R_{i,2} & \ldots & R_{i,i} \end{vmatrix}=0,\]
where in general \(R_{p,q}\) is what \(u_{p,q}\) becomes on writing \(h^{\mu}\) in place of \(\delta_t^{\mu}\omega_q\).

The above determinant of the \(i\)th order will be of degree \(\epsilon_1+\epsilon_2+\ldots+\epsilon_i\), that is, of the degree \(\sigma\) (for the general case) in \(h\), and the roots of the equation will give the \(\sigma\) values \(h_1\), \(h_2\), \(\ldots h_{\sigma}\).

It follows, therefore, that the result of the hypothetical elimination in the first instance referred to will be a linear function of \(\delta_t^{\sigma}\omega_k\), \(\delta_t^{\sigma-1}\omega_k\), \(\ldots\delta_t\omega_k\), \(\omega_k\) of which the coefficients will be identical with the coefficients of \(h^{\sigma}\), \(h^{\sigma-1}\), \(\ldots h\), 1 in the above determinant. Hence no matter now what special values may be attributed to the coefficients of the given equations, the result last obtained remains of \emph{universal} validity---without excepting those cases in which the result of the hypothetical elimination would be such that the corresponding algebraical equation possess equal roots, although in those cases the form assumed in the course of the argument for the value of \(\omega_1\) (namely, a linear function of exponentials) ceases to hold good. Neither for the same reason need any exception be made for those cases where the number of terms in the equation to \(\omega_k\) falls below \(\sigma\) on account of one or more of the leading coefficients in the result of the hypothetical elimination becoming zero: the degree to which \(h\) rises in the determinant will be in all cases the right degree, whether it reaches the extreme possible limit \(\sigma\) or falls below it.

The result obtained may be briefly summarized as follows. If
\[\begin{aligned} &(\phi_1\delta_t)x+(\phi_2\delta_t)y+\ldots+(\phi_i\delta_t)z=0, \\ &(\psi_1\delta_t)x+(\psi_2\delta_t)y+\ldots+(\psi_i\delta_t)z=0, \\ &\ldots \\ &\ldots \\ &(\omega_1\delta_t)x+(\omega_2\delta_t)y+\ldots+(\omega_i\delta_t)z=0, \end{aligned}\]
(each \(\phi\), \(\psi\), \(\ldots\), \(\omega\) standing for a rational-integral functional form) then will
\[(R\delta_t)x=0,\quad(R\delta_t)y=0, \ldots(R\delta_t)z=0,\] \NFolio{S3}{554}where \(R(\delta_t)\) is the resultant in respect to \(x\), \(y\), \(\ldots z\) of what the above equations become when \(\delta_t\) is treated as an ordinary algebraical quantity; under which form the proposition (by virtue of Euler's method of multipliers) becomes so nearly intuitive as to abrogate all necessity for any other demonstration\Fn{I regret that this simple reflection did not present itself to my mind before the preceding investigation, the necessity for which it does away with, had been set up in print. It of course applies equally well to the analogous proposition for finite-difference equations (\(u_i\), \(v_i\), \(\ldots\) being substituted for \(x\), \(y\ldots\), and \(1+\Delta\) for \(\delta_t\)). This last named proposition, limited to the case of equations of the first order, is the foundation-stone of my new theory of Matrices regarded as Quantities, that is, as subject to every kind of functional operation which ordinary arithmetical or algebraical quantities are or can be subject to: but though so important and so easily established, I know not where it can be found explicitly stated.}.

To pass to the parallel and more important theory in finite differences, it is only necessary to interpret \(u_{j,k}\) to signify a linear function, with constant coefficients, of \((\omega_k)_t\), \((\omega_k)_{t+1}\), \(\ldots(\omega_k)_{t+\epsilon_j}\), where \(t\) is the integer independent variable, (\emph{say} \((\omega_k)_t\) and its \(\epsilon_j\) difference-augmentatives), and instead of taking the differential derivatives of any one of the given equations, to take the corresponding difference-augmentatives. Then by precisely the same reasoning as before we shall have
\[\omega_{t+\sigma}+B\omega_{t+\sigma-1}+\ldots+L\omega_t=0,\]
\(B\), \(C\), \(\ldots L\) being so taken as that \(h^{\sigma}+Bh^{\sigma-1}+\ldots+L\) shall be the determinant represented by the same form of matrix expressed by \(R\)'s as before, but where \(R_{p,q}\) is obtained from \(u_{p,q}\) by writing \(h^{\theta}\) in lieu of any argument \(\omega_t+\theta\Sic{506}\) which occurs in it.

The simplest example that can be given is where \(i=2\), \(\epsilon_1=\epsilon_2=1\),
\[\begin{aligned} &u_{1,1}=-\eta_{t+1}+a\eta_t, & &u_{1,2}=b\theta_t, \\ &u_{2,1}=c\eta_t & &u_{2,2}=-\theta_{t+1}+d\theta_t; \end{aligned}\]
this was the case which occurred in the article on the extension of Tchebycheff's theorem, in the last number of the \emph{Journal}, leading to the equation
\[\begin{vmatrix} a-\lambda & b \\ c & d-\lambda \end{vmatrix}=0,\]
and to expressions for \(\eta_t\), \(\theta_t\) as linear functions of \(\lambda_1^t\), \(\lambda_2^t\).

It may also be remarked that this same case gives an instantaneous solution of the problem proposed and successfully treated by Babbage in his \emph{Calculus of Functions}, more than half a century ago, and since revived in connection with the theory of substitutions (Serret, \emph{Alg. Sup.} 4 ed., tom. 2, pp. 256--262). The problem is to find \(\phi x=\frac{ax+\alpha}{\beta x+b}\) so that \(\phi^ix\), say \(\frac{a_ix+\alpha_i}{\beta_ix+b_i}\), shall equal \(x\) for a given value of \(i\).

\NFolio{S3}{555}To find in general \(\phi^ix\) it is only necessary to solve the difference equations
\[\begin{aligned} &u_i=au_{i-1}+\alpha v_{i-1}, \\ &v_i=\beta u_{i-1}+bv_{i-1}, \end{aligned}\]
and then \(u_i\), \(v_i\) will, if \(u_0=1\), \(v_0=0\), coincide with \(a_i\), \(\beta_i\), and if \(u_0=0\), \(v_0=1\) with \(\alpha_i\), \(b_i\).

Thus calling \(\rho_1\), \(\rho_2\) the two roots of
\[\begin{vmatrix} -\rho+a & \alpha \\ \beta & -\rho+b \end{vmatrix}=0,\]
\(\alpha_i\) will be of the form \(C(\rho_1^i-\rho_2^i)\) and \(\beta_i\) of the same form except as to \(C\), say \(\Gamma(\rho_1^i-\rho_2^i)\). Also \(a_i\), \(b_i\) will be of the forms \(C_1\rho_1^i+C_2\rho_2^i\), \(\Gamma_1\rho_1^i+\Gamma_2\rho_2^i\), where \(C_1+C_2=1\), \(\Gamma_1+\Gamma_2=1\), and the required condition will be fulfilled, provided only that \(\rho_1^i=\rho_2^i\), or say
\[\begin{aligned} &\rho_1=K\left(\cos\frac{\lambda\pi}{i}+\surd(-1)\sin\frac{\lambda\pi}{i}\right) \\ &\rho_2=K\left(\cos\frac{\lambda\pi}{i}-\surd(-1)\sin\frac{\lambda\pi}{i}\right) \end{aligned}\]
that is, if \((a+b)^2-4(ab-\alpha\beta)\left(\cos\frac{\lambda\pi}{i}\right)^2=1\Sic{507}\), \(\lambda\) having any integer value (which without loss of generality may be taken inferior to \(i\)) except zero\Fn{There will thus be \((i-1)\) values of \(\lambda\) which will each give a distinct admissible solution of the problem of periodicity, but of course only those values of \(\lambda\) which are relatively prime to \(i\) will give primitive solutions. If \(i=i'\delta\) the effect of making \(\lambda=\lambda'\delta\) will be to make \(\phi^ix=x\) by virtue o\Sic{508} its making \(\phi^{i'}x=0\Sic{509}\).}.

If \(\lambda=0\), the two roots of the equation in \(\rho\) become equal and the form of the solution changes into
\[u_i=(C_1+C_2i)\rho^i,\quad v_i=(C_1'+C_2'i)\rho^i.\]
When \(u_0=1\) and \(v_0=0\) then \(u_1=a\), \(v_0\Sic{510}=\beta\),
\[C_1=1,\quad C_1'=0,\quad C_2=\frac{a}{\rho}-1,\quad C_2'=\frac{\beta}{\rho},\]
and when \(u_0=0\), \(v_0=1\), \(u_1=\alpha\), \(v_0\Sic{511}=b\),
\[C_1=\frac{\alpha}{\rho},\quad C_1'=\frac{b}{\rho}-1,\quad C_2=0,\quad C_2'=1\Sic{512},\]
and \(\phi^ix=\frac{[\rho+i(a-\rho)]x+i\alpha}{i\beta x+\rho+(b-\rho)i}\), which cannot be periodic for any value of \(i\), and when \(i=\infty\) becomes
\[\frac{(a-\rho)x+\alpha}{\beta x+b-\rho}=\frac{a-\rho}{\beta}=\frac{\alpha}{b-\rho},\text{ that is, }=\frac{a-b}{2\beta}\text{ or }\frac{2\alpha}{a-b}\Sic{513},\]
so that \(\phi^ix\) in this case continually converges to a constant limit.

I may add that \(\phi^ix\) converges to a constant limit not merely when the roots \(\rho_1\), \(\rho_2\) of
\[\begin{vmatrix} a-\rho & \alpha \\ \beta & b-\rho \end{vmatrix}\] \NFolio{S3}{556}are equal, but whenever they are real. For the general form of \(\phi^ix\), it may easily be found, is
\[\frac{[(\rho_2-a)\rho_1^i+(\rho_1-a)\rho_2^i]x+\alpha(\rho_1^i-\rho_2^i)}{\beta(\rho_1^i-\rho_2^i)x+[(\rho_2-b)\rho_1^i+(\rho_1-b)\rho_2^i]}\Sic{514}\Sic{515},\]
which if \(\rho_2>\rho_1\) when \(i=\infty\) becomes \(\frac{(\rho_1-a)x-\alpha}{-\beta x+\rho_1-b}=\frac{a-\rho_1}{\beta}\) or \(\frac{\alpha}{b-\rho_1}\) where \(\rho_1\) signifies the smaller of the two roots \(\rho_1\), \(\rho_2\); or in other words when \(a-b>2\surd(\alpha\beta)\), the limiting value to \(\phi^ix\), when \(\phi x\) represents \(\frac{ax+\alpha}{\beta x+b}\), is \(\frac{(a-b)+\surd\{(a-b)^2-4\alpha\beta\}}{2\beta}\), with the understanding that the quantity under the radical sign is to be taken positive.

So, if
\[x_{i+1}:y_{i+1}:z_{i+1}=ax_i+by_i+cz_i:a'x_i+b'y_i+c'z_i:a''x_i+b''y_i+c''z_i,\]
when all the roots of the determinant
\[\begin{vmatrix} a-\lambda & b & c \\ a' & b'-\lambda & c' \\ a'' & b'' & c''-\lambda \end{vmatrix}\]
are real, the point \(x_i\), \(y_i\), \(z_i\), as \(i\) increases, will be found to approach indefinitely near to a fixed straight line; and if all the roots are equal, to a fixed point.

The condition of the system of ratios \(x_i:y_i:z_i\) being periodic and having a period \(m\) is tantamount to the condition that the \(m\)th power of the matrix
\[\begin{matrix} a & b & c \\ a' & b' & c' \\ a'' & b'' & c'' \end{matrix}\]
shall be the matrix
\[\begin{matrix} 1 & 0 & 0 \\ 0 & 1 & 0 \\ 0 & 0 & 1. \end{matrix}\]

The complete solution of this problem, and of the more general one of extracting the \(m\)th root of any unit-matrix (that is, a matrix in which each element in the principal diagonal is unity, and the rest zero), which constitutes the ultimate generalization of Babbage's problem and is soluble by the same method, will probably appear in a memoir on matrices, in the forthcoming number of the \emph{Journal}.

In general, for a matrix of the order \(\omega\), the number of \(m\)th roots is \(m^{\omega}\) and each of them is perfectly determinate. But when the matrix is a unit-matrix or a zero-matrix (the latter meaning one in which every element is zero) there are distinct genera and species of such roots, and every species contains its own appropriate number of arbitrary constants.

\UnitStart{64}{PAPER 64}{64. Note on Mechanical Involution}
\NFolio{S3}{557}\PaperTitle{Note on Mechanical Involution}
\SourceLine{\emph{American Journal of Mathematics}, \textsc{iv}. (1881), pp. 336--340.}
\textsc{Mechanical} involution is the name invented by me to signify the relation between six lines in space, so situated that forces may be made to act along them whose statical sum is zero. The definition may be extended to comprise an indefinite number of lines, any six of which have this property.

I shall use \([p, q]\) for the present to denote the moment of a unit of force acting along the directed line \(p\) about the directed line \(q\), taken positive or negative according as to a spectator looking in the given direction (or sense) of \(q\), a force in the given direction (or sense) of \(p\) tends to produce a right-handed or a left-handed rotation, which tendency, by a property of our mental constitution, we know is not affected in kind by the lines \(p\) and \(q\) becoming interchanged---a fact which might also be anticipated with a high degree of probability from the circumstance that the unit-moment is measured by the product of the perpendicular distance from each other, of the two lines, multiplied by the sine of the angle between them, so that \emph{each} factor of this product changes its sign when the relation or aspect of the two lines to each other is reversed. Hence it follows that \([p, q]=[q, p]\).

Three lines in a plane, it may be noticed, are in involution when they intersect in the same point, or, as a particular case, are parallel to each other.

Let \(a\), \(b\), \(c\), \(d\), \(e\), \(f\) be any six lines in space, \(\lambda_1\), \(\lambda_2\), \(\lambda_3\), \(\lambda_4\), \(\lambda_5\), \(\lambda_6\) six forces capable of balancing when acting along the lines 1, 2, 3, 4, 5, 6 supposed to be in involution.

\NFolio{S3}{558}Then by the equation of moments in regard to each of the first series of lines taken successively as axes of rotation, we must have
\[\begin{aligned} &\lambda_1[1, a]+\lambda_2[2, a]+\lambda_3[3, a]+\lambda_4[4, a]+\lambda_5[5, a]+\lambda_6[6, a]=0 \\ &\lambda_1[1, b]+\ldots+\lambda_6[6, b]=0 \\ &\ldots \\ &\ldots \\ &\ldots \\ &\lambda_1[1, f]+\lambda_2[2, f]+\lambda_3[3, f]+\lambda_4[4, f]+\lambda_5[5, f]+\lambda_6[6, f]=0 \end{aligned}\]
and consequently the determinant
\[\begin{vmatrix}{} [1, a] & \ldots & [6, a] \\ \hdotsfor{3} \\ \hdotsfor{3} \\ \hdotsfor{3} \\ \hdotsfor{3} \\{} [1, f] & \ldots & [6, f] \end{vmatrix}=0.\]
Consequently we may find quantities \(\mu_a\), \(\mu_b\), \(\mu_c\), \(\mu_d\), \(\mu_e\), \(\mu_f\) such that
\[\begin{aligned} &\mu_a[a, 1]+\mu_b[b, 1]+\mu_c[c, 1]+\mu_d[d, 1]+\mu_e[e, 1]+\mu_f[f, 1]=0 \\ &\ldots \\ &\ldots \\ &\ldots \\ &\ldots \\ &\mu_a[a, 6]+\mu_b[b, 6]+\mu_c[c, 6]+\mu_d[d, 6]+\mu_e[e, 6]+\mu_f[f, 6]=0. \end{aligned}\]

Thus it becomes evident by regarding \(\mu_a\), \(\mu_b\), \(\mu_c\), \(\mu_d\), \(\mu_e\), \(\mu_f\) as the magnitudes of forces acting along the lines \(a\), \(b\), \(c\), \(d\), \(e\), \(f\), that the equations of moments of a given set of forces about six lines which are in general independent, become linearly related when the six axes are in involution---a conclusion which springs also immediately from the consideration that the law of statical composition of directed lengths is the same whether they be regarded as representing forces or as representing the axes of couples. So much by way of introduction.

I now pass to the formation of the intrinsic equation of condition to be satisfied in the case of involution.

To obtain this, let the lines \(a\), \(b\), \(c\), \(d\), \(e\), \(f\) be made identical with 1, 2, 3, 4, 5, 6.

In each of these latter lines (say in \(i\)) let two points be taken at the distance \(\frac{1}{l_i}\) apart, whose quadriplanar coordinates are respectively \(i_x\), \(i_y\), \(i_z\), \(i_t\), \(i_x'\), \(i_y'\), \(i_z'\), \(i_t'\), and let \((i, j)\)---where \(j\) is another of the lines in involution---denote the determinant
\[\begin{vmatrix} i_x & i_y & i_z & i_t \\ i_x' & i_y' & i_z' & i_t' \\ j_x & j_y & j_z & j_t \\ j_x' & j_y' & j_z' & j_t' \end{vmatrix}\]

\NFolio{S3}{559}This determinant will represent (enlarged six-fold) a tetrahedron, two of whose opposite edges are the lengths intercepted between the pairs of points on \(i\), \(j\) respectively, and consequently \(l_il_j(i, j)\) will serve to represent (on the same scale) the quantities previously represented by \([i, j]\).

Hence the determinant of the sixth order above written becomes
\[\begin{vmatrix} 0, & l_1l_2(1, 2), & l_1l_3(1, 3), & l_1l_4(1, 4), & l_1l_5(1, 5), & l_1l_6(1, 6) \\ l_2l_1(2, 1), & 0, & l_2l_3(2, 3), & l_2l_4(2, 4), & l_2l_5(2, 5), & l_2l_6(2, 6) \\ \hdotsfor{6} \\ \hdotsfor{6} \\ \hdotsfor{6} \\ l_6l_1(6, 1), & l_6l_2(6, 2), & l_6l_3(6, 3), & l_6l_4(6, 4), & l_6l_5(6, 5), & 0 \end{vmatrix}\]
and this equated to zero gives the intrinsic condition of involution.

Imagining this equation to be formed, the terms in each line and also the terms in each column will have some common factor, removing which, by a two-fold scheme of division, all the quantities \(l\) will disappear, so that now regarding each of the pairs of points on the lines 1, 2, 3, 4, 5, 6 respectively as \emph{any two non-coincident points whatever}, the intrinsic condition is represented by the evanescence of the following symmetrical invertebrate (that is, zero-axial) compound determinant
\[\begin{vmatrix} 0 & (1, 2) & (1, 3) & (1, 4) & (1, 5) & (1, 6) \\ (2, 1) & 0 & (2, 3) & (2, 4) & (2, 5) & (2, 6) \\ (3, 1) & (3, 2) & 0 & (3, 4) & (3, 5) & (3, 6) \\ (4, 1) & (4, 2) & (4, 3) & 0 & (4, 5) & (4, 6) \\ (5, 1) & (5, 2) & (5, 3) & (5, 4) & 0 & (5, 6) \\ (6, 1) & (6, 2) & (6, 3) & (6, 4) & (6, 5) & 0 \end{vmatrix}\]
where each pair of numbers within a parenthesis represents a determinant of the fourth order\Fn{This determinant (which is sufficiently obvious, I have found since going to press) has been given by Professor Cayley in his memoir on line-coordinates, \emph{Camb. Phil. Trans.}, 1861, which is avowedly based upon my constructions connected with the problem of Involution.}.

Just as the equations of moments of a system of forces about six lines in space are in general independent, but cease to be so if (and only if) these lines are in involution, so the equations of moments of a system of forces in a plane about three points are in general independent, and only cease to be so when the three points lie in a right line. Thus under the two-fold aspect of a system of force-directions and a system of axes of moments, six lines in involution in space are on the one hand the analogues of three force-directions in a plane in involution, that is, meeting in a point, and on the other hand of three points (centres of moments) lying in a right line; and as \emph{concurrence} is the polar correlative to \emph{collineation} we ought to expect to \NFolio{S3}{560}find involution in space to be its own polar correlative; that is, that the polar reciprocal of a system of lines in involution in respect to a general quadric should be another such system: and such is the fact: for, as I have shown in the \emph{Comptes Rendus}, the necessary and sufficient condition of six lines being in involution is that they shall respectively intersect pairs of corresponding rays in two homographic pencils lying in two planes whose intersection contains the centres and two corresponding (coincident) rays of the two pencils---a condition which will not be affected by any polar transformation.

This leads to the remark that we may change the signification of the symbol \((i, j)\) in the equation last indicated without destroying its validity as the condition of involution: namely, we may suppose two planes to be drawn through each line instead of two points being fixed upon it: and then if we understand by the determinant of two lines in space the determinant formed by the coefficients of the two pairs of equations which denote the lines, we may interpret \((i, j)\) to mean the determinant of \(i\), \(j\) and sum up the result obtained in the following proposition:

\emph{The determinants formed by six lines in involution, taken two and two together, are related in precisely the same manner as the squared distances from one another of six points in four-dimensional space.}

The legitimacy of the second reading of \((i, j)\) may be proved directly, as follows. For greater clearness let \((i, j)\) when read with reference to pairs of planes through \(i\) and \(j\), be called \((I, J)\). Then
\[\begin{matrix} i_x & i_y & i_z & i_t \\ i_x' & i_y' & i_z' & i_t' \\ I_x & I_y & I_z & I_t \\ I_x' & I_y' & I_z' & I_t' \end{matrix}\]
will constitute an example of what in the \emph{Johns Hopkins University Circular} for May, 1882\Fn{Baltimore: John Murphy \& Co.---It is interesting to notice (as there indicated) that the same theory of the split matrix here applied to mechanical involution has an important, although quite a different kind of bearing on the theory of algebraical involution. The two theories of involution have a considerable affinity to each other---groundforms and their coefficients in the equation of linear connection in the one theory, being regarded as the analogues of space-directions and the force-magnitudes acting along them in the other. (See \emph{J. H. U. Circular}, June, 1882.) It was the sense of this connection which caused me to throw a retrospective glance on the theory of mechanical involution, abandoned by me since the remote date of the appearance of my papers on the subject in the \emph{Comptes Rendus}. I ought to mention that I owe the idea of applying the split-matrix theory to the proof of the polar property of an involution-system, to a suggestion of Professor Cayley.}, I have called a \emph{split matrix}, inasmuch as each of the first two lines multiplied term for term by each of the latter two gives \NFolio{S3}{561}products whose sum is zero. Hence by virtue of the property of such a matrix, each complete minor of the upper pair will bear to the opposite complete minor in the lower pair the ratio of \((i)\) to \((I)\), where
\[(i)^2=\begin{vmatrix} \Sigma i_x^2 & \Sigma i_xi_x' \\ \Sigma i_xi_x' & \Sigma i_x'^2 \end{vmatrix}\text{ and }(I)^2=\begin{vmatrix} \Sigma I_x^2 & \Sigma I_xI_x' \\ \Sigma I_xI_x' & \Sigma I_x'^2 \end{vmatrix},\]
and of course the same conclusions apply \emph{mutatis mutandis} when \(j\), \(J\) take the place of \(i\), \(I\); from which it immediately follows that
\[(i, j):(I, J)=(i)(j):(I)(J).\]

Let now in the \((i, j)\) determinant, which is equated to zero, each element in any \(\theta\)th column be multiplied by \(\frac{I_{\theta}}{i_{\theta}}\), and then again each element in any \(\theta\)th row by the same; these multiplications will not affect the equality to zero of the determinant so modified, but the effect of the combined multiplications will be to change the element in the \(i\)th row and \(j\)th column, namely, \((i, j)\), into \(\frac{(I)(J)}{(i)(j)}(i, j)\), that is into \((I, J)\). Thus it is proved that we may pass from the first reading of the \((i, j)\) determinant to the second; and this in its turn serves to prove that if six lines are in involution their polars in respect to any quadric must also be in involution.

The theory of involution may of course be extended to a system of \(\frac{n(n+1)}{2}\) lines in \(n\)-dimensional space.

\UnitStart{65}{PAPER 65}{65. On the Powers and Roots of Linear Substitutions}
\NFolio{S3}{562}\PaperTitle{On the Powers and Roots of Linear Substitutions}
\SourceLine{\emph{Comptes Rendus}, \textsc{xciv}. (1882), pp. 55--59.}
We know what is meant by a substitution determinant. In their outward form these determinants differ in no way from ordinary determinants, which we may call \emph{absolute determinants}, but the laws of combination are not the same in the two cases. Thus, for example, the inverse of the absolute determinant \(\begin{vmatrix} a & \alpha \\ \beta & b \end{vmatrix}\) is
\[\begin{vmatrix} \frac{b}{\Delta} & -\frac{\beta}{\Delta} \\ -\frac{\alpha}{\Delta} & \frac{a}{\Delta} \end{vmatrix},\]
where
\[\Delta=ab-\alpha\beta,\]
whereas for this same determinant, considered as a substitution determinant, the inverse is
\[\begin{vmatrix} \frac{b}{\Delta} & -\frac{\alpha}{\Delta} \\ -\frac{\beta}{\Delta} & \frac{a}{\Delta} \end{vmatrix};\]
and so in general the inverse of a substitution determinant is what we may call the \emph{transversal} of the inverse of an absolute determinant, that is, what the determinant becomes when, taking the diagonal that joins the first term to the last as an axis, we give the ordinary inverse half a revolution about that axis. The same applies to the multiplication of two substitution determinants \(A\) and \(B\), each of order \(n\); to get the product of \(A\) by \(B\), we must multiply the transversal of \(A\) by \(B\) according to the ordinary rule, which gives a determinant \(C'\); \(C\), the transversal of \(C'\), will be the product of the substitution \(A\) by the substitution \(B\).

Thus, whereas the square of any absolute determinant is a symmetrical determinant, the square of a nonsymmetrical substitution determinant remains asymmetrical.

\NFolio{S3}{563}Let any determinant be given, and add the term \(-\lambda\) to each term on the diagonal; we thus get a function of \(\lambda\); I call the roots of this function the \emph{lambdaic} roots of the given determinant, and I readily arrive at the following two theorems:

(1) \emph{The} lambdaic \emph{roots of the inverse of a determinant are the reciprocals of the} lambdaic \emph{roots of the determinant itself.}

(2) \emph{If \(i\) is any positive integer, the \(i\)th powers of the} lambdaic \emph{roots of a} substitution \emph{determinant are identical with the} lambdaic \emph{roots of the \(i\)th power of the determinant.}

By putting these two statements together, we arrive at the following more general theorem:

\emph{If \(i\) is any commensurable quantity, the \(i\)th powers of the} lambdaic \emph{roots of a substitution determinant are identical with the} lambdaic \emph{roots of the \(i\)th power of the determinant.}

If the determinant is symmetrical, we need not specify that it represents a substitution, for with symmetrical determinants (whether considered as absolute or as substitution determinants) the laws of operation are identical.

With the aid of the theorem on lambdaic roots, I readily arrive at the solution of this beautiful problem:

\emph{Extract the \(\mu\)th root, or more generally find the \(i\)th power, of a given substitution, \(i\) being any commensurable number.}

Here is the solution. Let \(n\) be the order of the given substitution determinant.

Let \(K\) be any term in this determinant, and \(K_{\theta}\) the term that occupies, in the \(\theta\)th power of the determinant, the same position as \(K\) in the determinant itself. Further, let \(K_0=1\) when \(K\) is a term on the diagonal, and \(K_0=0\) in every other case. Then I say that, for any commensurable value of \(i\), positive or negative, if we write \(S_1\) for the sum of the quantities \(\lambda_2\), \(\lambda_3\), \(\ldots\), \(\lambda_n\), \(S_{n-1}\) for their product, and in general \(S_2\), \(S_3\), \(\ldots\) for the sums of their combinations in twos, threes, and so on, we shall have
\[K_i=\Sigma\frac{K_{n-1}-S_1.K_{n-2}+S_2.K_{n-3}-\ldots\pm S_{n-2}.K_1\mp S_{n-1}.K_0}{(\lambda_1-\lambda_2)(\lambda_1-\lambda_3)\ldots(\lambda_1-\lambda_n)}\lambda_1^i,\]
where \(\lambda_1\), \(\lambda_2\), \(\lambda_3\), \(\ldots\), \(\lambda_n\) are the lambdaic roots of the given determinant.

If we set \(i=\frac{1}{\mu}\), where \(\mu\) is an integer, we see that the number of \(\mu\)th roots is \(\mu^n\) and that they fall into \(\mu^{n-1}\) groups of \(\mu\) matrices each, where within the same group we pass from one matrix to another by multiplying each of its \(n^2\) elements by the same \(\mu\)th root of unity.

It may happen that the \emph{lambdaic} roots of the determinant are not all unequal; in that event the general formula for \(K_i\) will undergo a modification that is easily deduced from the general theorem by introducing infinitesimal differences between the roots.

\NFolio{S3}{564}There is, however, a very particular case that we must not fail to point out: the case in which the number of solutions becomes infinite for a finite value of \(i\), in which, indeed, the problem to be solved becomes a true porism; in this case, of the \(n^2\) quantities we are seeking, \(n^2-n\), that is, all the terms off the diagonal, remain entirely arbitrary. This is the case in which the given determinant has the simplest possible form, that is, in which all the terms off its diagonal are zeros and all the terms on the diagonal are equal to one another. For greater clarity, let us suppose that all the terms that do not vanish are \emph{units.}

(1) For the problem to be soluble, \(\mu\) must not be less than \(n\).

(2) Provided \(\mu\) is not less than \(n\), the sole necessary and sufficient condition for the \(\mu\)th power of the determinant \(\Delta\) to have the proposed form is that the \emph{lambdaic roots} of \(\Delta\) be equal, respectively, to \(\mu\) \emph{distinct roots} (chosen at will) of unity.

For example, if \(n=2\), for the \(\mu\)th power of the substitution \(\begin{vmatrix} a & \alpha \\ \beta & b \end{vmatrix}\) to be of the form \(\begin{vmatrix} 1 & 0 \\ 0 & 1 \end{vmatrix}\), we have only to make the roots of
\[\lambda^2-(a+b)\lambda+ab-\alpha\beta=0\]
equal to
\[\cos\frac{2r\pi}{\mu}+i\sin\frac{2r\pi}{\mu},\quad\cos\frac{2s\pi}{\mu}+i\sin\frac{2s\pi}{\mu},\]
respectively.

If we want only the \(\mu\)th power of \(\begin{vmatrix} a & \alpha \\ \beta & b \end{vmatrix}\) to be of the form \(\begin{vmatrix} A & 0 \\ 0 & A \end{vmatrix}\), where \(A\) is arbitrary, it will suffice for the two roots in \(\lambda\) to be in the ratio of 1 to any imaginary \(\mu\)th root of unity, so that we may put
\[\begin{aligned} &\lambda_1=k\left(\cos\frac{r\pi}{\mu}+i\sin\frac{r\pi}{\mu}\right), \\ &\lambda_2=k\left(\cos\frac{r\pi}{\mu}-i\sin\frac{r\pi}{\mu}\right), \end{aligned}\]
which gives as the sole necessary and sufficient condition
\[(a+b)^2=4\left(\cos\frac{r\pi}{\mu}\right)^2(ab-\alpha\beta).\]
This is the well-known solution of the problem raised and solved by the celebrated Mr. Babbage in his treatise \emph{Sur le Calcul des Fonctions: Find}
\[\phi(x)=\frac{ax+\alpha}{\beta x+b}\]
\emph{such that \(\phi^{\mu}(x)=x\).} The same question was taken up again much more recently by M. Serret (see his \emph{Cours d'Algèbre supérieure}, vol. ii. pp. 356--362).

\UnitStart{66}{PAPER 66}{66. On the Roots of Unitary Matrices}
\NFolio{S3}{565}\PaperTitle{On the Roots of Unitary Matrices}
\SourceLine{\emph{Comptes Rendus}, \textsc{xciv}. (1882), pp. 396--399.}
A matrix whose terms are all zeros except for the terms on the principal diagonal, which are units, constitutes what I call a \emph{unitary matrix.}

I suppose such a matrix (subject to the law of multiplication given by the combination of linear substitutions) to be of order \(n\). We may ask what form another matrix \(M\) of the same order \(n\) must have for the \(i\)th power of \(M\) to be a unitary matrix.

I gave a solution of this question in my previous Note.

That solution requires only \(n\) conditions to be satisfied by the \(n^2\) elements of \(M\); but, remarkably enough, it is not the most general solution. I shall now give all the solutions of which the question admits. Let \(\nu_1\), \(\nu_2\), \(\nu_3\), \(\ldots\), \(\nu_k\) be any positive integers whose sum is \(n\), and let \(\rho_1\), \(\rho_2\), \(\ldots\), \(\rho_k\) be any \(k\) of the \(i\)th roots of unity. Let \(M_{\lambda}\) be the matrix \(M\) with the index \(\lambda\), that is, modified by adding \(-\lambda\) to each of the \(n\) terms on the diagonal.

Consider the systems of minor matrices of \(M_{\lambda}\) of orders
\[n-\nu_1+1, n-\nu_2+1, \ldots, n-\nu_k+1,\]
respectively; and take \(M\) so that
\[\lambda-\rho_1, \lambda-\rho_2, \ldots, \lambda-\rho_k\]
are factors of every minor of the first, second, \(\ldots\), \(k\)th of these systems, respectively; then \(M\) will be an \(i\)th root of the unitary matrix of order \(n\).

Thus, provided \(i\) is equal to or greater than \(n\), there will be as many \emph{genera} of \(i\)th roots of this matrix as there are unrestricted partitions of \(n\).

\NFolio{S3}{566}The principal genus (\emph{summum genus}) will be the one that corresponds to the partition of \(n\) into \(n\) units, and the number of conditions required will be \(n\).

The lowest genus (\emph{infimum genus}) will be the one in which \(n\) is left undecomposed, and the number of conditions for this case will be \(n^2\).

In general, for \(n=\nu_1+\nu_2+\ldots+\nu_k\) we shall have a solution for which the number of conditions required will be \(\nu_1^2+\nu_2^2+\ldots+\nu_k^2\), so that \(2\Sigma\nu_1\nu_2\) arbitrary constants will remain in \(M\).

If \(i\) is less than \(n\), some of the genera will be missing, but there will always be some left. Thus, for example, if \(n=3\) and \(i=2\), the \emph{summum genus}, which presupposes the existence of three distinct roots among the square roots of unity, necessarily ceases to exist; but we shall have a value of \(M\) for which all the first minors of \(M_{\lambda}\) contain the factor \(\lambda-1\), and another value of \(M\) (of the same genus) for which all these determinants contain the factor \(\lambda+1\).

In fact, the matrix found by Mr. Cayley in his memoir on matrices (\emph{Philosophical Transactions}, 1858),
\[\begin{vmatrix} \frac{\alpha}{\alpha+\beta+\gamma}, & \frac{-(\beta+\gamma)}{\alpha+\beta+\gamma}\frac{\nu}{\mu}, & \frac{-(\beta+\gamma)}{\alpha+\beta+\gamma}\frac{\lambda}{\mu} \\ -\frac{(\gamma+\alpha)}{\alpha+\beta+\gamma}\frac{\mu}{\nu}, & \frac{\beta}{\alpha+\beta+\gamma}, & \frac{-(\gamma+\alpha)}{\alpha+\beta+\gamma}\frac{\lambda}{\nu} \\ -\frac{\alpha+\beta}{\alpha+\beta+\gamma}\frac{\mu}{\lambda}, & \frac{-(\alpha+\beta)}{\alpha+\beta+\gamma}\frac{\nu}{\lambda}, & \frac{\gamma}{\alpha+\beta+\gamma} \end{vmatrix},\]
will be the matrix \(M\) such that every minor of \(M_{\rho}\) contains \((\rho-1)\); likewise every minor of \((-M)_{\rho}\) will contain \(\rho+1\); we shall observe that 1 and \(-1\) are the square roots of unity, and shall readily verify that \(M^2\) and, which amounts to the same thing, \((-M)^2\) both have the form
\[\begin{vmatrix} 1 & 0 & 0 \\ 0 & 1 & 0 \\ 0 & 0 & 1 \end{vmatrix}.\]

The \emph{lowest} genus of solution will be
\[M=\begin{vmatrix} p & 0 & 0 \\ 0 & q & 0 \\ 0 & 0 & r \end{vmatrix},\]
where
\[p^2=1,\quad q^2=1,\quad r^2=1..\]

There is an analogous theory for extracting roots of the \emph{zeroidal} matrix, that is, the matrix in which all the terms are zeros, which constitutes yet another case of porism in the theory of extracting roots of matrices.

\NFolio{S3}{567}I shall not go into the details of this question: it is enough to indicate it by the most striking case; I say that if \(M\) is a matrix of order \(n\) such that the determinant of \(M_{\rho}\) has the form \(\rho^n\) (which requires only that \(n\) conditions among the \(n^2\) terms of \(M\) be satisfied), \(M^n\) will be a zeroidal matrix. Thus, for example,
\[\begin{vmatrix} a & a\frac{\lambda}{\mu} \\ -a\frac{\mu}{\lambda} & -a \end{vmatrix}^2=\begin{vmatrix} 0 & 0 \\ 0 & 0 \end{vmatrix}.\]

Similarly, as a particular solution in the case of \(n=3\), we find that if 1, \(\rho\), \(\rho^2\) are the three roots of unity,
\[\begin{vmatrix} (\rho-\rho^2)(c-b) & \frac{\mu}{\lambda}(a+\rho b+\rho^2c) & -\frac{\nu}{\lambda}(a+\rho^2b+\rho c) \\ -\frac{\lambda}{\mu}(a+\rho^2b+\rho c) & (\rho-\rho^2)(a-c) & \frac{\nu}{\mu}(a+\rho b+\rho^2c) \\ \frac{\lambda}{\nu}(a+\rho b+\rho^2c) & -\frac{\mu}{\nu}(a+\rho^2b+\rho c) & (\rho-\rho^2)(b-a) \end{vmatrix}^3=\begin{vmatrix} 0 & 0 & 0 \\ 0 & 0 & 0 \\ 0 & 0 & 0 \end{vmatrix}.\]

I shall end by adding that I have already established a general functional theory of matrices, and that I no longer look on them as schemata of elements, but as communities, or, if you like, as complex quantities.

This theory is not even confined to simple matrices. We can subject to general laws of analysis complex quantities in which each term of a complex of order \(m\) is itself a complex of order \(m'\), and each element of these new complexes is in turn a complex of order \(m''\), and so on, so that we have complexes of successive ranks, which we can carry on indefinitely.

\UnitStart{67}{PAPER 67}{67. On Subinvariants, that is, Semi-Invariants to Binary Quantics of an Unlimited Order}
\NFolio{S3}{568}\PaperTitle{On Subinvariants, that is, Semi-Invariants to Binary Quantics of an Unlimited Order}
\SourceLine{\emph{American Journal of Mathematics}, \textsc{v}. (1882), pp. 79--136.}
Er macht kein System, sondern es wird, es concrescirt in ihm, wie das Kind im Mutterleibe. (Schopenhauer) \emph{Deutsche Rundschau}, July, 1882, p. 69.

\Head{§ 1. \textsc{Proem.}}
\textsc{Any} rational integer function \(\phi\) of the letters \(a\), \(b\), \(c\), \(\ldots\) indefinitely continued, which satisfies the partial differential equation
\[(a\delta_b+2b\delta_c+3c\delta_d\ldots)\phi=0\]
may be termed a subinvariant in respect to the elements \(a\), \(b\), \(c\), \(\ldots\) or simply a subinvariant to or \emph{quâ} those elements. It follows from this definition that any rational integer function of one or more subinvariants is itself one.

The same function of the letters \(a\), \(b\), \(c\), \(\ldots\) which, when regarded as the coefficient of the highest power of the first variable \(x\) in a covariant to the quantic \((a,\penalty300  b,\penalty300  c,\penalty300  \ldots\Qbr x,\penalty300  y)^i\) or the polynomial \((a,\penalty300  b,\penalty300  c,\penalty300  \ldots\Qbr x,\penalty300  1)^i\) is termed a differenciant of the quantic or polynomial, when regarded as an individual of the infinite scale to which \(\phi\) belongs, assumes the name of a subinvariant in respect to the letters \(a\), \(b\), \(c\), \(\ldots\).

Of course a differenciant derives its name from reference to the fact that when multiplied by a suitable power of \(a\) it may be regarded as a function of the differences of the roots of any one of the infinite series of polynomials, of some covariant of each of which it is the principal coefficient.

It follows also from the definition that if any composite function is a subinvariant, each of its factors must be so too. For if the function be \(P^{\alpha}.Q^{\beta}.R^{\gamma}.\ldots\) writing \(a\delta_b+2b\delta_c+\ldots=E\), we must have
\[\alpha\frac{EP}{P}+\beta\frac{EQ}{Q}+\gamma\frac{ER}{R}+\ldots=0,\] \NFolio{S3}{569}which for denominators \(P\), \(Q\), \(R\), \(\ldots\) relatively prime to each other is obviously impossible unless \(EP = 0\), \(EQ = 0\), \(ER = 0 \ldots\), that is, \(P\), \(Q\), \(R \ldots\) are subinvariants.

Again, suppose \(U\), \(V\), \(\Omega\) to be three subinvariants so related that the equation \(XU + VU\Sic{531} = \Omega\) is capable of being satisfied at all. I say that it must be capable of being satisfied by subinvariantive values of \(X\), \(Y\)\Fn{For instance, in the above equation, \(U\), \(V\) may be supposed to be two subinvariants of equal extent, exceeding by a unit that of \(\Omega\), their resultant in respect to their final letter. We know, by a principle demonstrated further on in the text, that \(\Omega\) must be a subinvariant. The present theorem shows that \(X\) and \(Y\) also are (or may be replaced by) subinvariants.}.

For from the equation it follows that \(EX . U + EY . V = 0\), of which the most general solution is
\[EX = K\left(\frac{V}{\Delta}\right), \quad EY = -K\left(\frac{U}{\Delta}\right).\]
Hence
\[X = \left(\frac{V}{\Delta}\right)E^{-1}K + U_1, \quad Y = -\left(\frac{U}{\Delta}\right)E^{-1}K + V_1,\]
where \(U_1\), \(V_1\) are subinvariants. Substituting these values of \(X\), \(Y\) in the original equation, there results \(U_1U + V_1V = \Omega\), as was to be shown possible. The same or a similar manner of proof will serve to show that if for three functions \(U\), \(V\), \(W\), \(XU + YV + ZW = 0\), \(X\), \(Y\), \(Z\), are, or may be replaced by subinvariants. I do not know for certain, but think that the proposition may be extended to any number of given functions \(U\), \(V\), \(W\), \(\ldots\).

It is scarcely necessary to add the fundamental theorem that if for the elements \(a\), \(b\), \(c\), \(\ldots\) be substituted the elements \(a\), \(a\lambda + b\), \(a\lambda^2 + 2\lambda b + c\), \(\ldots\) where \(\lambda\) is arbitrary, any subinvariant remains unchanged; the proof being that if such a change be made in the elements of any function \(F\), \(\Delta F\) (the change in \(F\)) is expressible by \((e^E\Sic{532} - 1)F\), which, when \(F\) is a subinvariant, so that \(EF = 0\), vanishes identically. Hence it is that subinvariants become differenciants\Fn{Or more simply for any number of letters \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_i\), not fewer than the number of ratios between \(a\), \(b\), \(c\), \(\ldots\), if \[a\Sigma\alpha_1 = ib, \quad a\Sigma\alpha_1\alpha_2 = \frac{i(i-1)}{2}c, \quad a\Sigma\alpha_1\alpha_2\alpha_3 = \frac{i(i-1)(i-2)}{2.3}d \ldots \text{ then } a\delta_b + 2b\delta_c + 3c\delta_d \ldots = \Sigma\frac{d}{d\alpha},\] because \[\Sigma\frac{db}{d\alpha} = a, \quad \Sigma\frac{dc}{d\alpha} = 2b, \quad \Sigma\frac{dd}{d\alpha} = 3c \ldots.\] Hence any subinvariant to the letters \(a\), \(b\), \(c\), \(\ldots\) is a function of the differences of \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_i\).}.

It may be worth while here to notice that if in place of the operator on \(\phi\) in the above equation \emph{any} numerical linear function of \(a\delta_b\), \(b\delta_c\), \(c\delta_d \ldots\) be substituted\Fn{So, for example, \((a\delta_b + b\delta_c + c\delta_d \ldots)^{-1}\,0\) is a subinvariant \emph{quâ} the elements \[a, \quad b, \quad \frac{c}{1.2}, \quad \frac{d}{1.2.3} \ldots.\]}, the value of \(\phi\) which satisfies the transformed equation will be a subinvariant \emph{quâ} the elements \(a\), \(b\), \(c\), \(\ldots\) divided respectively by appropriate \NFolio{S3}{570}numbers; namely, if the linear function be \(pa\delta_b + qb\delta_c + rc\delta_d\), these numbers will be \(1\), \(p\), \(\frac{p.q}{1.2}\), \(\frac{p.q.r}{1.2.3}\), as will be evident by making
\[\alpha = a, \quad p\beta = b, \quad \frac{p.q}{1.2}\gamma = c, \quad \frac{p.q.r}{1.2.3}\delta = d, \ldots\]
which being done the operator last above written may be changed into
\[\alpha\delta_\beta + 2\beta\delta_\gamma + 3\gamma\delta_\delta \ldots.\]

As a consequence of this it will readily be seen that if \(\phi(a,\penalty300  b,\penalty300  c,\penalty300  d,\penalty300  \ldots)\) be a subinvariant to the elements \(a\), \(b\), \(c\), \(d \ldots\)
\[\phi(0, b, c, d, \ldots), \quad \phi(0, 0, c, d, \ldots), \quad \phi(0, 0, 0, d, \ldots)\]
will respectively be subinvariants \emph{quâ} the elements
\[\begin{array}{ccccc} b, & \frac{c}{2}, & \frac{d}{3}, & \frac{e}{4}, & \ldots, \\ & c, & \frac{d}{3}, & \frac{e}{6}, & \ldots, \\ & & d, & \frac{e}{4}, & \ldots, \end{array}\]
and so on, the denominators following the law of figurate numbers.

This theorem, although foreign to the original and primary object of the present paper, as given in § 4, is of some considerable importance to the method of deduction. I mean the method (theoretically perfect but practically very difficult of application for quantics beyond the 4th order) according to which all the groundforms of a quantic, or which is the same thing, their ground-differenciants\Fn{I shall frequently use the term groundform to signify the leading coefficient of what is ordinarily so termed.}, may be deduced by an exhaustive algebraical process in successive strata or categories from one another beginning with the known forms \(a\), \(ac - b^2\), \(a^2d - 3abc + 2b^3\), \(\ldots\) as the first category. See § 3.

It follows from the definition above given that a subinvariant may contain any given number of letters, and the number which it actually contains, less one (that is, the weight of the most advanced letter which appears in it), may be called its \emph{extent.} Any subinvariant will then be a differenciant to a quantic whose order is not less than such extent.

Of course the definition of subinvariant may be extended to sets of letters \(a\), \(b\), \(c \ldots\); \(a'\), \(b'\), \(c' \ldots\); \(a''\), \(b''\), \(c'' \ldots\). Any function \(\phi\) of these sets of letters may be called a subinvariant, or when necessary, by way of distinction, a pluri-subinvariant, which satisfies the equality
\[(a\delta_b + 2b\delta_c + \ldots + a'\delta_{b'} + 2b'\delta_{c'} + \ldots + a''\delta_{b''} + 2b''\delta_{c''} \ldots)\phi = 0.\] \NFolio{S3}{571}But for greater simplicity, except when a necessity arises for enlarging the horizon, I shall, in what follows, confine myself to the case of a single set of letters, that is, of uni-subinvariants\Fn{Eventually I am inclined to substitute the word binariant for subinvariant, and to speak of simple, double, treble or multiple binariants. The functions similarly related to ternary forms will then be styled simple or multiple ternariants, and so in general.}.

By an irreducible subinvariant is of course to be understood one which cannot be expressed as a rational integer function of any others. A differenciant to an irreducible quantic is of necessity a subinvariant, but not necessarily or even generally an irreducible subinvariant in the absolute sense in which the word is employed above; it will, however, be inexpressible as a rational integer function of any other subinvariants whose extent does not exceed the order of the quantic concerned, and may thus be said to be \emph{relatively} irreducible. Thus, for example, the subinvariant
\[a^2d^2 + 4ac^3 + 4db^3 - 3b^2c^2 - 6abcd\]
is irreducible, relatively to the extent 3 or \emph{quâ} the letters \(a\), \(b\), \(c\), \(d\), that is to say, cannot be expressed as a rational integer function of subinvariants whose elements are limited to \(a\), \(b\), \(c\), \(d\), but it is not an irreducible subinvariant in the absolute sense of the term, because it can be represented by a combination of the subinvariants
\[a, \quad ac - b^2, \quad ae - 4bd + 3c^2, \quad (ac - b^2)e + 2bcd - ad^2 - c^3,\]
the letter \(e\) being eliminated by the process of taking the difference between the product of the 2nd and 3rd and that of the 1st and 4th of the preceding groundforms\Fn{So it may be shown that the subinvariants of deg-orders \(5.7\), \(5.1\), \(5.5\) to the Quintic (which are perfectly determinate), may be regarded as the resultants in respect to \(g\) of the sextic groundforms \(2.0\) and \(4.6\), \(2.0\) and \(4.0\), \(2.0\) and \(4.4\) respectively, all four of which are linear in \(g\). See Sextic Germ Table, § 2.}.

Here I may take occasion to state a theorem of wide generality suggested by the above decomposition. It is well known that if \(\phi\) be a subinvariant extending to the letter \(l\) as the highest letter which it contains, all the successive derivatives of \(\phi\) in respect to \(l\) will also be subinvariants, as is evident from the fact that if \((a\delta_b + 2b\delta_c + \ldots + ik\delta_l)\phi\) is zero, the same must be true of \((\delta_l)(a\delta_b + 2b\delta_c + \ldots + ik\delta_l)\phi\), or what is the same thing, of
\[(a\delta_b + 2b\delta_c + \ldots + ik\delta_l)\delta_l\phi.\]

Suppose then that \(\phi\), \(\psi\), \(\omega\), \(\ldots\) are any number of subinvariants limited to \(l\) as their highest letter, and regarded, each of them, as a homogeneous function of \(l\) and \(1\), then I say that any differenciant in respect to \(l\) of this system of quantics will be a subinvariant \emph{quâ} the elements \(a\), \(b\), \(c\), \(\ldots\) \(k\). For we know that any differenciant of the system \(\phi(x)\), \(\psi(x)\), \(\ldots\) say
\[(\alpha, \beta, \gamma \ldots \lambda\Qbr x, 1)^i; \quad (\alpha', \beta', \gamma' \ldots \lambda'\Qbr x, 1)^{i'}, \ldots\] \NFolio{S3}{572}remains unaltered when \(\alpha\), \(\alpha + \beta x\), \(\alpha + 2\beta x + \gamma x^2 \ldots \phi\), respectively, are substituted for \(\alpha\), \(\beta\), \(\gamma \ldots \lambda\), and at the same time
\[\alpha', \quad \alpha' + \beta'x, \ldots \psi, \text{ for } \alpha', \beta', \ldots \lambda',\]
respectively, and so on; that is to say, any subinvariant of the equation above written may be regarded as a function of
\[\phi x, \quad \phi'x, \quad \phi''x, \ldots; \quad \psi x, \quad \psi'x, \quad \psi''x, \ldots; \ldots.\]
Hence in regard of the system of subinvariants any of its differenciants is a function of the members of the system, and the successive derivatives in respect to \(l\) of each member, all of which are subinvariants. Hence the differenciant in question may be regarded as a function exclusively of subinvariants, and is therefore a subinvariant of the letters \(a\), \(b\), \(c\), \(\ldots\) \(k\). As a particular application of the theorem we see that the resultant in regard to their last letter of two subinvariants of like extent and the discriminant of any subinvariant in regard to its last letter are subinvariants. Thus, for example, if the discriminant of a cubic be exhibited as a quadratic function of \(d\), namely, under the form \(a^2d^2 + (4b^3 - 6abc)d + (4ac^3 - 3b^2c^2)\), its discriminant, namely,
\[(2b^3 - 3abc)^2 - a^2(4ac^3 - 3b^2c^2), \text{ that is, } 4(b^3 - 3ab^3c + 3a^2b^2c^2 - a^3x^3\Sic{533})\]
is as it ought to be a subinvariant, namely, it is \(4(b^2 - ac)^3\). So more generally, if we regard any number of pluri-subinvariants (all of the same extent in each set of letters) as a system of multi-partite polynomials in the extreme letter of each set, any differenciant of such system will be a subinvariant (of course with diminished extent in each set) in regard to the original letters. The simple instance already given will serve as a diagram to make the reason self-evident. The invariant in respect to \(d\) of the discriminant of the cubic is the same as in respect to \(x\) of
\[a^2(x + d)^2 + (4b^3 - 6abc)(x + d) + (4ac^3 - 3b^2c^2),\]
that is, of
\[a^2x^2 + 2(a^2d - 3abc + 2b^3)x + (a^2d^2 + 4b^3d - 6abcd + 4ac^3 - 3b^2c^2),\]
hence being a function of the three coefficients, which are all of them subinvariants, it is itself a subinvariant\Fn{The method of proof here employed, it will be seen, is the same in kind as that employed in the ordinary proof of Taylor's theorem.}.

It has been shown above that the same form which regarded as a differenciant is irreducible, that is, is incapable of being decomposed into products of other differenciants of no higher extent than its own, when regarded as a subinvariant may be, and as a matter of fact, far oftener than not will be decomposable into products of subinvariants of higher extent. Thus the irreducible differenciants to any quantic naturally resolve themselves into two classes, those which are absolutely irreducible and those which are only relatively so; and it would seem that in any natural method of proof of Gordan's theorem these would, it is likely, have to be considered separately. \NFolio{S3}{573}There is comparatively little difficulty in proving that the first class are finite in number; the proof of the second class being likewise finite, must depend upon the fact that they are the resultants of a finite number of functions.

I use the word resultant in the above paragraph in an enlarged sense. If \(U\), \(V\), \(W\), \(\ldots\) are any given polynomials in \(x\), \(y\), \(\ldots\) \(z\), \(t\), \(\ldots\) \(u\), I call any quantity not containing \(x\), \(y\), \(\ldots\) \(z\) capable of being exhibited under the form of the syzygetic function \(U_1U + V_1V + W_1W \ldots\) a resultant of the given polynomials in respect to \(x\), \(y\), \(\ldots\) \(z\). For resultants thus defined, the following important proposition admits of easy proof, namely: Every such resultant is capable of being represented as a sum of products \(U_1U\), \(V_1V\), \(\ldots\) of which the orders in \(x\), \(y\), \(\ldots\) \(z\) are \emph{limited} in extent, and consequently the most general representation of such resultant can contain only a finite number of arbitrary parameters. When the number of the eliminables \(x\), \(y\), \(\ldots\) is one less than the number of the given functions which contain them, we fall back upon the ordinary kind of resultant, having only one arbitrary parameter. When there is but one eliminable \(x\), and any number of polynomials \(U\), \(V\), \(W\), \(\ldots\) of orders \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) in \(x\), the order in \(x\) of each syzygetic product \(U_1U\), \(V_1V\), \(\ldots\) in a syzygetic function of \(U\), \(V\), \(W\), \(\ldots\) which is competent to represent any resultant of the system, is (if I mistake not) at most one unit less than the sum of the two highest (or of the two as high as any) of the numbers \(\alpha\), \(\beta\), \(\gamma \ldots\).

The orders of the syzygetic multipliers being once determined, the number of indeterminate constants is known, and these will be subject to satisfy a known number of \emph{linear} equations, namely, a number greater by unity than the order of the \(U_1U + V_1V \ldots\) polynomial, and thus the problem of finding the complete system of resultants of the original system of polynomials in one variable is brought to depend upon the problem of finding the complete system of resultants of a system of homogeneous \emph{linear} functions of several variables, a problem of which the solution and the number of arbitrary parameters which at most can appear in it are perfectly well known and need not be here set forth.

The syzygetic products \(U_1U\), \(V_1V\), \(\ldots\) whose sum is competent to express every resultant of \(U\), \(V \ldots\), I have said, need none of them be taken of an order so high as the sum of the two greatest of the quantities \(\alpha\), \(\beta\), \(\gamma \ldots\). Thus for instance in the case of \(U\), \(V\), \(W\), \(\ldots\) being linear functions, the syzygetic multipliers, as is well known, need only to be taken as constants; or again when \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) form a descending series, the syzygetic products need only to be all of them made of the same order as the highest of the given functions. Take, to fix the ideas, three functions, \(U\), \(V\), \(W\), all of them quadratics in \(x\). The syzygetic multipliers may be taken all linear functions in \(x\): there will thus arise six disposable constants subject to three conditions, \NFolio{S3}{574}inasmuch as the coefficients of \(x^3\), \(x^2\), \(x\), must vanish in the sum of the products: if two of the multipliers, say of \(U\), \(V\), were made quadratic functions, there would be eight disposable constants subject to four conditions, since an additional coefficient, namely, of \(x^4\), would have to vanish in the sum of the products: there would therefore be one additional arbitrary parameter, namely, \(8 - 4\) instead of \(6 - 3\), but the form of the \emph{resultant} would be not more general than on the preceding supposition, because if to \(U_1\), \(V_1\) (the most general values of the linear multipliers of \(U\), \(V\)), \(\lambda V\), \(-\lambda U\) respectively be added, there will then be four arbitrary parameters, and consequently the solution must be the same as on the second supposition, but the value of the resultant remains unaltered by the change made in \(U_1\), \(V_1\).

Or again if \(U\), \(V\), \(W\) were the two first quadratics and the second\Sic{534} a linear function in \(x\), their syzygetic multipliers might be taken two constants and a linear function respectively: by raising the orders of any two of these multipliers by a unit, an additional arbitrary constant would be gained, but the sum of the products resulting therefrom would not thereby gain in generality, as may be shown by the same method as in the preceding example.

It might probably not be difficult to give a universal rule for determining the lowest orders of the syzygetic multipliers required for expressing the resultant in its most general form, of functions of one or even of several variables, but this is an inquiry which it is necessary to postpone, as it might lead to too long a deviation from the immediate purpose in view, and there are some difficulties attending the subject more than present themselves at first sight.

It is enough to know, and that only for the case of a single eliminable, the existence of a limit to the orders of the multipliers, which it is quite easy to demonstrate. That being premised, it will follow as an easy consequence, that any combination \emph{inter se} of subinvariants of any given extent and each containing the highest letter corresponding thereto can only give rise to a limited number of subinvariants of lower extent, and from that it is easy by repeated applications of the same \emph{principle of the limit} to infer that only a finite number of \emph{relatively} irreducible subinvariants of any given extent (that is, irreducible into combinations of subinvariants of the same or lower extent) can arise from the combinations of a finite number of subinvariants of any given higher extent; but it will appear in the sequel that the degree and consequently that the number of irreducible subinvariants of any given extent is subject to a limit; consequently if the number of relatively irreducible subinvariants of any given extent (or which is the same thing, if the covariants of a quantic of any given order) were unlimited in number, this could only be in consequence of there being no extent so large but \NFolio{S3}{575}that subinvariants of that extent and containing the most advanced letter corresponding thereto, would be needed in order to exhibit the composition of the relatively irreducible, but in an absolute sense, reducible subinvariants referred to.

In § 4 I propose to show how to obtain the types (that is, deg-weights) of the absolutely irreducible subinvariants of the first few degrees. Besides the intrinsic interest of the inquiry, the result obtained without going beyond subinvariants of the 7th degree will serve to show conclusively that \emph{it is not true} “that syzygants and groundforms of the same degree and order cannot appertain to the same binary quantic,” but that when the order of the quantic is sufficiently elevated there \emph{must} appertain to it, syzygants (\emph{compound} ones) and groundforms of the same degree and order.

Let it be observed that the proposition here about to be disproved is not coextensive with the law of parsimony, but goes considerably beyond it---that is, implies much more than that law gives warrant for.

Let us for the moment call the number of linearly independent forms of the deg-order \((j, \omega)\) to a given quantic given by Cayley's rule, the denumerator to the type \((j, \omega)\), and the number of forms of such type that can be obtained by compounding together groundforms of lower types, the aggregator to the same type. Let us further suppose that the duad \((j, \omega)\) may be compounded of \((j', \omega')\), \((j'', \omega'')\)\Fn{I mean that \(j = j' + j''\), \(\omega = \omega' + \omega''\).}.

Suppose further that the aggregator to the type \((j', \omega')\) exceeds its denumerator, and also that there exists one or more, say \(\Delta'\) linearly independent invariantive forms of the deg-order \((\omega'', j'')\Sic{535}\), but that (\emph{if possible}) the aggregator to the type \((j, \omega)\) is equal to or less than its denumerator, the difference being \(\Delta\). Obviously if such a case can occur, the law of parsimony (that is, the Newtonian rule of not assuming more causes to exist than are necessary to the explanation of a phenomenon or set of phenomena) will, on such a supposition, lead to the conclusion, not that there are \(\Delta\) groundforms and \emph{no} syzygies, but \(\Delta + \Delta'\) groundforms and \(\Delta'\) syzygies. Such a case does not present itself for quantics of the lower orders; it seems natural and logical therefore to seek for it in the case of a quantic of an infinite order, that is, in the case of subinvariants unlimited in \emph{extent.} If it can be shown (as in § 4 it will be shown) that with an unlimited number of letters, an irreducible subinvariant and a compound syzygy of subinvariants coexist for a given degree and for the weight \(\omega\), it will follow from the nature of the process employed in what follows, that the same conclusion must hold when the \emph{extent} of the subinvariants is limited, provided (at the very worst) that the limit is not less than \(\omega\), for it will be seen that no letter of higher weight than \(\omega\) enters into the process which leads to the result under consideration. \NFolio{S3}{576}It is in all human probability true that the proposition holds good in the form in which it was originally presented, namely, that \emph{irreducible} syzygants and irreducible invariantive derivatives of the same type, to the same quantic cannot coexist; but whether the proposition so limited is sufficient to support the substitution of the process of tamisage performed upon the numerator of the representative generating fraction, in lieu of tamisage performed upon the development of that fraction in an infinite series, or how the method of substitutive tamisage, if at present inexact, may be modified \emph{pari passu} with the needful modification in brute tamisage so as to recover its validity, is a matter which must be reserved for future consideration.

\Head{§ 2. \textsc{Germs.}}
Before proceeding to the more immediate object of this paper I think it will be profitable to insert the following table of the multipliers of the highest letter or power of the highest letter \(f\) in the relatively irreducible subinvariants of the extent 5 (that is, the leading coefficients in the groundforms of the quintic), and a similar table for the groundforms of the sextic arranged according to the powers of \(g\)\Fn{Any such multiplier I call the \emph{germ} of the form to which it appertains.}. For many purposes these tables will be found as serviceable as the entire function of the letters or even as the entire covariant written out at length. Those relating to the quintic may be verified by comparison with the tables (as far as they extend) contained in the \emph{Formes Binaires} of M. Faà de Bruno, but the order of arrangement of the terms in those tables is not what my method of representation points out as the most natural, and proceeds upon some principle not easy to divine. It is also necessary to state that there are very many errors and misprints in those tables. With regard to the particular choice of the groundforms of any deg-order I believe that in all cases but one the tables of M. de Bruno are in accordance with those employed by myself, and which are on the face of them the \emph{simplest} that can be employed, with one exception, namely, in the expression for the covariant of deg-order \(9.3\) the multiplier of the power of \(f\), or \emph{germ} as it may well be styled, is \((ac - b^2)^3\), whereas in the extended tables of M. de Bruno the germ will be found to be some numerical linear function (its exact value I have forgotten) of
\[(ac - b^2)^3, \quad a^2(ac - e^2\Sic{536})(ae - 4bd + 3c^2), \text{ and } a^3\begin{vmatrix} a & b & c \\ b & c & d \\ c & d & e \end{vmatrix}\]
or which comes to the same thing, of the two former and
\[a^2d^2 + 4ac^3 + 4db^3 - 3b^2c^2 - 6abcd\Sic{537};\]
the covariant thus given of deg-order \(9.3\) is accordingly more complicated than it need have been.

\NFolio{S3}{577}It may be well to notice that whenever two consecutive terms in either table occur with the same germ but different powers of the last letter, the complete subinvariant of the antecedent is (to a numerical factor \emph{près}) the differential derivative of the consequent in respect to that letter; thus, for example, the leading coefficient in the covariant to the quintic of the deg-order \(7.5\) will be found by simply differentiating the invariant of the degree 8 and dividing the result by the number 3.

In the table immediately following \((c)\), \((d)\), \((e)\), \((e')\), \(\Delta\) stand for
\[a, \quad a\Sic{538}c - b^2, \quad a^2d - 3abc + 2b^3, \quad ae - 4bd + 3c^2, \quad ace - ad^2\Sic{539} + 2bcd - c^3 - ad^2\]
and
\[a^2d^2 + 4ac^3 + 4db^3 - 3b^2c^2 - 6abcd\]
respectively. The quantities which appear in the outside vertical column are the germs; the double figures which fill the occupied spaces are the deg-orders. Thus, for example, \(7.5\) being opposite to the germ \((c)(d)\) and in the column headed by \(f^2\), indicates that the covariant to the quintic of degree 7 and order 5 has for its differenciant a quantity of the form
\[(ac - b^2)(a^2d - 3abc + 2b^3)^2\Sic{540} + \text{ a linear function of } f,\]
and so in general.

\Center{\textsc{Germ Table to the Quintic.}}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{r|c|c|c|c|c|c|} & 1 & f & f^2 & f^3 & f^4 & f^7 \\ \hline a & 1.5 & & & & & \\ \hline (c) & 2.6 & & & & & \\ \hline (d) & 3.9 & 4.4 & & & & \\ \hline (e) & 2.2 & & & & & \\ \hline (e') & 3.3 & & & & & \\ \hline a^2 & & 3.5 & 4.0 & & & \\ \hline a(c) & & 4.6 & 5.1 & & & \\ \hline a(d) & & & 6.4 & & & \\ \hline (c)^2 & & 5.7 & 6.2 & & & \\ \hline (c)(d) & & & 7.5 & 8.0 & & \\ \hline 3a(e') - 2(c)(e) & & 5.3 & & & & \\ \hline a^2(c) & & & & 7.1 & & \\ \hline a(c)^2 & & & & 8.2 & & \\ \hline (c)^3 & & & & 9.3 & & \\ \hline (c)^2(d) & & & & & 11.1 & \\ \hline (c)^2\Sic{541} & & & & & 12.0 & \\ \hline (c)^3(e') & & & & & 13.1 & \\ \hline a(c)^5 & & & & & & 18.0 \\ \hline \end{array}\]\par\endgroup

\NFolio{S3}{578}In the annexed table \((c)(d)(e)(e')(f)(\Delta)\) retain their previous significations. The additional symbols \((cf)\), \((c^2f)\), \((df)\), \((cef)\) represent respectively the differenciants to the quintic of the deg-orders \(4.6\), \(5.7\), \(4.4\), \(5.3\), all of which are linear functions of \(f\) (see preceding table).

\Center{\textsc{Germ Table to the Sextic.}}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{r|c|c|c|c|c|c|} & 1 & g & g^2 & g^3 & g^5 & g^6 \\ \hline a & 1.6 & 2.0 & & & & \\ \hline (c) & 2.8 & 3.2 & & & & \\ \hline (d) & 3.12 & 4.6 & & & & \\ \hline (\Delta) & & & 6.0 & & & \\ \hline (e) & 2.4 & & & & & \\ \hline (e') & 3.6 & 4.0 & & & & \\ \hline (f) & 3.8 & & & & & \\ \hline a(c) & & & 5.2 & & & \\ \hline a(d) & & & 6.6 & & & \\ \hline a(e) & & 4.4 & & & & \\ \hline (c)(d) & & & & 8.2 & & \\ \hline (d)(e) & & & 7.4 & & & \\ \hline (c)(f) & 4.10 & 5.4 & & & & \\ \hline (d)^3 & & & & & & 15.0 \\ \hline a(d)(e) & & & & 9.4 & & \\ \hline (c)^2(f) & & 6.6\ast & & & & \\ \hline a(d)(f) & & & 7.2 & & & \\ \hline (c)(c)^2(f) & & & & 10.2 & & \\ \hline (c)(e)(f) & 5.8 & & & & & \\ \hline a^2(c)(d) & & & & & 12.2 & \\ \hline a^5 & & & & & 10.0 & \\ \hline (c)(c^2f) & & & & 10.2 & & \\ \hline \end{array}\]\par\endgroup

\NFolio{S3}{579}\Head{§ 3. \textsc{Groundforms.}}
\Head{\emph{Quantitative Deduction of their Categories.}}
I will now proceed to explain what I mean by the exhaustive or quantitative method of deducing the ground differenciants to a given quantic, referred to in the course of the preceding observations.

The well-known functions of alternately the second and third degrees \(ac - b^2\), \(a^2d - 3abc + 2b^3\), \(ae - 4bd + 3c^2\), \(\ldots\) limited in extent to the order of the quantic under consideration, may be called the protomorphs or primaries.

Suppose then the groundforms to the cubic are to be deduced. The primaries or protomorphs, omitting \(a\), are \(ac - b^2\), \(a^2d - 3abc + 2b^3\), and the residues (meaning thereby the remainders when these quantities are divided by \(a\)) are \(-b^2\), \(2b^3\). Hence \((a^2d - 3abc + 2b^3)^2 + 4(ac - b^2)^3\) will divide out by \(a\) (as it happens by \(a^2\)) and give the new groundform
\[a^2d^2 + 4ac^3 + 6\Sic{542}abcd + 4b^3d - 3b^2c^2.\]

Between its residue \(4b^3d - 3b^2c^2\), and the two former, it is obvious that no new relation can arise. Hence the four forms
\[a, \quad ac - b^2, \quad a^2d - 3abc + 2b^3, \quad a^2d^2 + 4ac^3 - 6abcd + 4b^3d + 3\Sic{543}b^2c^2\]
constitute the complete system of ground differenciants, and the corresponding co- and- invariants comprehend the complete system of such for the cubic.

Proceeding to the quartic, a new protomorph or base-form comes into view, namely, \(ae - 4bd + 3c^2\), whose residue is \(-4bd + 3c^2\) in addition to the antecedent ones \(4b^3d - 3b^2c^2\), \(2b^3\), \(-b^2\), and since the second of these is the product of the first and last it follows that
\[-(a^2d^2 + \ldots) + (ac - b^2)(ae - 4bd + 3c^2)\]
must contain the factor \(a\), and on performing the division there emerges the new groundform
\[\begin{vmatrix} a & b & c \\ b & c & d \\ c & d & e \end{vmatrix}\]
so that \((a^2d^2 + \ldots)\) being equal to this multiplied by \(a\) less the product of two other groundforms, ceases itself to be one, and the groundforms now subsisting are the one last named in addition to the base-forms
\[a, \quad ac - b^2, \quad a^2d - 3abc + 2b^3, \quad ae - 4bd + 3c^2,\]
which, since the new one is the only one of the \emph{five} containing the letter \(e\), can enter into no combination with them of which the residue is zero, and consequently the \emph{deduction} is at an end and the five named constitute the complete system of groundforms.

\NFolio{S3}{580}Beyond this point the method of deduction has not hitherto been pushed, nor could it have been, without the use of the theorem concerning the subinvariantive character of the residues, in consequence of their enormous complexity when regarded as simple functions of the letters. In what follows the deduction is extended to the case of the quintic\Fn{In Salmon's \emph{Modern Algebra}, 3rd Ed., pp. 170--1, 195--6, the base-forms employed in the deduction of the quartic groundforms are not identical with those employed above, the third one being of the fourth instead of the second degree in the letters, and consequently not a groundform, whereby the deduction is rendered somewhat longer than that given in the text. The most eligible base-forms to employ in any case are alternately of the second and third degrees, whereas those given by Prof. Cayley, the author of this important method, are of degrees continually increasing by a unit.}.

\Head{\emph{Algebraical Deduction of the Groundforms of the Quintic}\Fn{By algebraical, I mean in this connection, that which deals only with the ordinary algebraical processes of addition, multiplication and division, as contradistinguished from transcendental processes involving differential operation, or which is substantially the same thing, symbolical resolution. \NPar The preceding deduction for the Cubic and the Quartic is by far the simplest mode of obtaining the complete systems of groundforms for these quantics, and proving their completeness, which, at an earlier period of the theory, was regarded as a problem of some little difficulty. See Faà de Bruno's \emph{Formes Binaires}, Chapter 7, pp. 260--263, where the same results are obtained through the medium of “\emph{Formes Associées.}” I cannot but think that sooner or later this method, first discovered by the eagle-gaze of Cayley, will lead to the object which I presume he had in view when he originated it, namely, a proof of Gordan's theorem by ordinary algebra. \NPar I think I see looming in the not far distance such a proof, depending ultimately upon the fact of a certain succession of increasing integer multiplets, subject to stated laws of limitation, not being capable of being indefinitely produced. To render sensible the sort of arithmetical theorem which I have in view, I subjoin a theorem \emph{ejusdem generis} concerning singlets (simple integers), which, as far as I know, is new, and admits of easy proof. \NPar \emph{A succession of integers of which no one is a multiple of one nor the sum of the multiples of two others cannot be continued ad infinitum.} \NPar To prove this we may begin with the case where one of the integers written down is a prime number, for which case the proof is immediate. Then it is easy from this to show that if the theorem is true for the case where one of the integers is a product of only \(i\)-primes, it must be true for the case where one of the integers is a product of only \((i + 1)\) primes; for this case, by virtue of the supposition made, may easily be reduced to the case where one of the numbers is a relative prime to all the others, for which case the theorem is true, for the same reason as if the number in question were an absolute prime. Consequently the theorem is true universally. \NPar By the quotient of a duad (in what follows) is to be understood the quotient of the second element by the first; by the sum of two duads, the duad whose elements are the sums of the corresponding elements of the two, and by a multiple of a duad the duad whose elements are the elements of that duad multiplied each by the same \emph{integer.} The foregoing theorem may then be extended as follows: \NPar A succession of duads, the quotients of all which but two are intermediate to the quotients of those two, and such that no duad is a multiple of any one or the sum of the multiples of any two or three of the others, cannot be indefinitely continued. \NPar Again, one couple of quantities may be said to be \emph{intermediate} to three others when the point representing the first is situated within the triangle whose apices represent the other three; a point being said to represent the two quantities which are equal to its two coordinates in respect to any two given axes. So a triplet of quantities, by aid of an analogous representation in space, may be said to be intermediate to four others when its representative point lies inside the pyramid whose apices represent those four. \NPar It will readily be understood that these definitions may be translated into conditions of inequality between determinants, and thus translated may be extended so as to yield a definition of one pollad of \(n - 1\) elements being \emph{intermediate} to \(n\), or indeed to any number of other such pollads. Also the quotient-system of an \(n\)-ad will be understood to mean the system of \((n - 1)\) quotients got by dividing the first element of the \(n\)-ad into the \(n - 1\) others. The following general theorem may then be enunciated: \NPar \emph{A succession of} n-\emph{ads such that the quotient-systems of all but} n \emph{of them are intermediate to the quotient-systems of those} n cannot be indefinitely continued, if every \(n\)-ad which is either a multiple of some one or a sum of multiples of \(2\), \(3\), \(\ldots\), \(n\) or \(n + 1\) of the others, is excluded from the succession. \NPar More generally, and with a less stringent negative condition, \emph{a succession of} n-\emph{ads such that the quotient-systems of all but \(\nu\) given ones (\(\nu\) being any number) are intermediate to the quotient-systems of those \(\nu\), cannot be indefinitely continued, if every} n-\emph{ad which is a multiple or a sum of multiples of any or all of the} n-\emph{ads of a group of \(\nu + 1\) others (whereof \(\nu\) are the given ones) is excluded from the succession.} \NPar The hypothetical ground of connection between this theorem and Gordan's algebraical one is as follows: It may be shown to be implied in the method of deduction, that if the number of groundforms to the quintic were infinite, then there must exist a certain infinite succession of products, [some of the form \(b^xQ^yR^zS^t\), the others of the form \(b^\xi Q^\eta R^\zeta S^\tau T\), such that neither any product \(b^xQ^yR^zS^t\) nor any product \(b^\xi Q^\eta R^\zeta S^\tau\) could be (a power of one or) a product of powers of any number of the products not involving \(T\). If then it could be shown that there exists a set of quadruplets of the kind \(x\), \(y\), \(z\), \(t\) such that every other one of that kind and also every one of the kind \(\xi\), \(\eta\), \(\zeta\), \(\tau\) is \emph{intermediate} to that] set, the existence of such a succession would be impossible by virtue of the arithmetical theorem, and the possibility of the existence of an infinite number of groundforms would consequently be disproved. A similar kind of proof could conceivably, but with more difficulty, be extended to quantics of any order.}.}
The complete system of groundforms to be deduced may be denoted by the deg-order or the deg-weight: viewed as subinvariants, the latter is the more natural mode of designation: if \(j\) and \(\omega\) are the degree and weight, the order \(\epsilon\) will be \(5j - 2\omega\). For greater facility of reference to the known list of groundforms, it will be convenient to set out the order as well as the degree; the complete system of the designating \(j; \epsilon.\omega\), of the twenty-three groundforms, that is, of the twenty-three relatively irreducible subinvariants of \emph{extent} not exceeding five, will then be as follows: \(1; 5.0\), \(2; 2.4\), \(2; 6.2\), \NFolio{S3}{581}\(3; 5.5\), \(3; 9.3\), \(3; 3.6\), \(4; 0.10\), \(4; 4.8\), \(4; 6.7\), \(5; 1.12\), \(5; 3.11\), \(5; 7.9\), \(6; 2.14\), \(6; 4.13\), \(7; 1.17\), \(7; 5.15\), \(8; 0.20\), \(8; 2.19\), \(9; 3.21\), \(11; 1.27\), \(12; 0.30\), \(13; 1.32\), \(18; 0.45\). The protomorphs or base-forms are the five first of these, namely,
\[\begin{aligned} & 1; 5.0 \text{ is } a, \quad 2; 6.2 \text{ is } ac - b^2, \quad 3; 9.3 \text{ is } a^2d - 3abc + 2b^3, \\ & 2; 2.4 \text{ is } ae - 4bd + 3c^2, \quad 3; 5.5 \text{ is } a^2f - 5abe + 2acd + 8b^2d - 6bc^2. \end{aligned}\]

Again, \(3; 3.6\) is the determinant
\[\begin{vmatrix} a & b & c \\ b & c & d \\ c & d & e \end{vmatrix}\] \NFolio{S3}{582}This, not involving the letter \(f\), has been previously deduced, and it has been shown that its integrating factor (that is, the power of \(a\) by which it must be multiplied to give a rational integer function of the base-forms) is \(a^3\); it has, in fact, been shown (dropping the second integer and dealing only with deg-weights) that
\[(1.0)^3(3.6) = (1.0)^2(2.2)(2.4) - 4(2.2)^3 + (3.3\Sic{544})^2.\]

I shall denote the residue of any form \(\phi\) by the symbol \(\mathfrak{R}\phi\); each such residue is a function of the \emph{five} letters \(b\), \(c\), \(d\), \(e\), \(f\), being in fact a subinvariant in regard to the letters \(b\), \(\frac{c}{2}\), \(\frac{d}{3}\), \(\frac{e}{4}\), \(\frac{f}{5}\), and therefore of the four\Sic{545} groundforms proper to the diminished extent 4, that is, of the five following functions
\[b, \quad \frac{bd}{3} - \frac{c^2}{4}, \quad \frac{b^2e}{2}\Sic{546} - 3\frac{bcd}{6} + 2\frac{c^3}{8}, \quad \frac{bf}{5} - 4\frac{ce}{8} + 3\frac{d^2}{9},\]
\[\begin{vmatrix} b, & \frac{c}{2}, & \frac{d}{3} \\ \frac{c}{2}, & \frac{d}{3}, & \frac{e}{4} \\ \frac{d}{3}, & \frac{e}{4}, & \frac{f}{5} \end{vmatrix}\]
or (getting rid of the denominators) of
\[b, \quad 4bd - 3c^2, \quad 2b^2e - bcd + 2c^3\Sic{547}, \quad 6bf - 15ce + 10d^2,\]
\[\begin{vmatrix} 3b, & 3c, & 2d \\ 3c, & 4d, & 3e \\ 10d, & 15e, & 12f \end{vmatrix}\]
of which the deg-weights are \(1.1\), \(2.4\), \(3.6\), \(2.6\), \(3.9\) respectively; the first of these is \(b\), the others I shall call \(Q\), \(T\), \(R\), \(S\) respectively. In all that follows I shall denote a numerical linear function of two or more quantities by enclosing them in brackets with commas interposed\Fn{The brackets will sometimes for convenience be omitted.}; thus, for example, \((\phi, \psi, \theta)\) will mean \(\lambda\phi + \mu\psi + \nu\theta\), where \(\lambda\), \(\mu\), \(\nu\) are certain determinate (but unexpressed) numbers.

We know from the theory of the groundforms of extent 4 (that is, differenciants of a quartic) that the above five quantities are not algebraically independent, but are connected by an equation of the form
\[T^2 = (Q^3, b^3S, b^2QR).\]
We have also the following expressions for the residues of the groundforms denoted by their deg-orders, and their first deduct, namely,
\[\mathfrak{R}(2; 6) = b^2, \quad \mathfrak{R}(3; 9) = b^3, \quad \mathfrak{R}(2; 2) = Q, \quad \mathfrak{R}(3; 5) = bQ, \quad \mathfrak{R}(3; 3) = T,\]
or, using deg-weights instead of deg-orders,
\[\mathfrak{R}(2.2) = b^2, \quad \mathfrak{R}(3.3) = b^3, \quad \mathfrak{R}(2.4) = Q, \quad \mathfrak{R}(3.5) = bQ, \quad \mathfrak{R}(3.6) = T.\]

{\emergencystretch=15em {\emergencystretch=15em \NFolio{S3}{583}Since \(b^3 . Q = b^2 . bQ\), that is, \(\mathfrak{R}(3,\penalty300  9)\mathfrak{R}(2,\penalty300  2) - \mathfrak{R}(2.6)\mathfrak{R}(3,\penalty300  5)\Sic{548} = 0\), it follows that \(((3; 9)(2; 2), (2; 6)(3; 5))\) must contain \(a\).\par}\par}

Also it is obvious that the effect of throwing out \(a\) from a differenciant to the quintic which contains it, is to diminish the degree by one unit, leaving the weight unaltered, and therefore diminishes the order by five units. Hence
\[\frac{1}{a}((3; 9)(2; 2), (2; 6)(3; 5)) = 4; 6.\]

It will be more convenient here and hereafter to use exclusively deg-weights instead of deg-orders to denote the forms; the above equation thus expressed becomes
\[\frac{1}{a}((3.3)(2.4), (2.2)(3.5)) = 4.7.\]

Turning now to the deg-weights of the residues, it will be seen that \(4.7\) can only be composed of \(1.1\) and \(3.6\).

Hence \(\mathfrak{R}(4.7) = bT\), which is not a product of residues; so \(4.7\) must be a new groundform. Again, (adhering to the use of deg-weights) we have
\[(\mathfrak{R}(3.5))^2 = b^2Q^2 = \mathfrak{R}(2.2)(\mathfrak{R}(2.4))^2.\]
Hence
\[\frac{1}{a}((3.5)^2, (2.2).(2.4)^2) = 5.10.\]

The only mode of resolving \(5.10\) into sums of the duads \(1.1\), \(2.4\), \(3.6\), \(2.6\), \(3.9\), is by the addition of \(2.4\) and \(3.6\).

Hence \(\mathfrak{R}(5.10)\) is a numerical multiple of \(QT\), that is, of \(\mathfrak{R}(2.4)\) and \(\mathfrak{R}(3.6)\). Hence \(((5.10), (2.4)(3.6))\) contains \(a\); consequently \(5.10\) is not a groundform, but we shall have \(\frac{1}{a}((5.10), (2.4)(3.6)) = 4.10\), and \(4.10\) can be resolved into \(1.1 + 3.9\) and \(2.4 + 3.6\Sic{549}\). Hence \(\mathfrak{R}(4.10) = (bS, QR)\) and \(4.10\)\Fn{\(4.10\) which is the same (using deg-orders) as \(4.0\) obviously cannot undergo further depression, and is consequently a groundform.} will be a new groundform.

So again \((3.3)(3.5) = b^3 . bQ\), and \((2.2)^2(2.4) = (b^2)^2Q\). Hence
\[\frac{1}{a}\{(3.3)(3.5), (2.2)^2(2.4)\} = 5.8,\]
which can be resolved in only one way into a sum of the duads \(1.1\), \(2.4\), \(3.6\), \(2.6\), \(3.9\), namely, into \(1.1 + 1.1 + 3.6\). Hence
\[\mathfrak{R}(5.8) = \mathfrak{R}(2.2)\mathfrak{R}(3.6),\]
and consequently \(5.8\) is not a groundform, but
\[\frac{1}{a}\{5.8, (2.2)(3.6)\} = [4.8],\]
which, in respect to the duads above mentioned, is resoluble (and only resoluble) into \(2.4 + 2.4\) and \(1.1 + 1.1 + 2.6\).

\NFolio{S3}{584}Hence \(\mathfrak{R}(4.8) = (Q^2, b^2R)\), and since \(Q = \mathfrak{R}(2.4)\) we have
\[\mathfrak{R}((4.8), (2.4)^2) = b^2R;\]
and since \(([4.8], (2.4)^2)\) is of the deg-weight \(4.8\), we see that there is a form \(4.8\) such that \(\mathfrak{R}(4.8) = b^2R\), which is consequently a groundform, since \(b^2R\) is not a rational integer function of any of the previous residues. Thus, then, from the base-forms \(2.2\), \(3.3\), \(2.4\), \(3.5\), besides the groundform not containing \(f\), namely, \(3.6\), we have derived the three additional groundforms \(4.7\), \(4.10\), \(4.8\). Of these \(4.7\) and \(4.8\) belong to the same category as \(3.6\), being like it derived immediately from the base-forms. Whereas, in obtaining \(4.10\) it has been necessary to employ \(3.6\), so that it belongs to a more distant category. If we call the base-forms primaries, \(3.6\), \(4.7\), \(4.8\) will be secondaries, and \(4.10\) a tertiary. So again we shall find
\[\mathfrak{R}(3.3)\mathfrak{R}(3.6) = b^3 . T, \text{ and } \mathfrak{R}(2.2)\mathfrak{R}(4.7) = b^2 . bT.\]
Hence
\[\frac{1}{a}\{(3.3)(3.6), (2.2)(4.7)\} = 5.9, \text{ and } \mathfrak{R}(5.9) = b^3 . R,\]
which cannot be compounded out of the preceding residues, so that \((5.9)\) is another tertiary.

Again \(\mathfrak{R}(4.7)\mathfrak{R}(2.4) = Q . bT\), and \(\mathfrak{R}(3.5)\mathfrak{R}(3.6) = bQ . T\). Hence
\[\frac{1}{a}((4.7)(2.4), (3.5)(3.6)) = 5.11, \text{ and } \mathfrak{R}(5.11) = (b^2S, bQR),\]
for \(5.11\), in regard to the oft-quoted duads, is resoluble only into
\[1.1 + 1.1 + 3.6\Sic{550} \text{ and } 1.1 + 2.4 + 2.6.\]
Hence \(5.11\) is also a tertiary groundform.

Again
\[\mathfrak{R}(2.2)\mathfrak{R}(2.4)\mathfrak{R}(3.6) = b^2 . Q . T, \text{ and } \mathfrak{R}4.7\mathfrak{R}3.5 = bT . bQ.\]
Hence
\[\frac{1}{a}((2.2)(2.4)(3.6), (4.7), (3.5\Sic{551})) = [6.12],\]
and the duad \(6.12\) is resoluble into
\[3.9 + (1.1)^3\FnM{en336} (2.6) + (2.4) + (1.1)^2(3.6)^2\Sic{552} \text{ and } (2.4)^3,\]\FnT{en336}{It will be often found convenient to use \((p.q)^i\) to mean the sum of \(i\) duads \(p.q\).}
corresponding to \(b^3S\), \(b^2QR\), \(Q^3\), \(T^2\). Now \(Q\), \(T\), \(b^2R\) are all residues, as already shown, and since \(b^2\) and \((bS, QR)\) are residues \((b^3S, b^2R . Q)\), and therefore \(b^3S\) is a residue.

Hence a form denotable by \(6.12\) which shall be a linear function of \([6.12]\) and of the combinations of inferior groundforms, will have a residue zero, and consequently \([6.12]\) will not be a groundform, but the \(6.12\) last spoken of will be divisible by \(a\), and the quotient will give a groundform \(5.12\), whose residue corresponding to the composition \(3.6 + 2.6\) is \(RT\). We shall thus have obtained for our tertiary or third batch of groundforms (descendants, \NFolio{S3}{585}that is, in the second degree from the base-forms) the subinvariants denoted by \(4.10\), \(5.9\), \(5.11\), \(5.12\).

Again
\[\begin{aligned} & \mathfrak{R}(3.3)\mathfrak{R}(4.10) = b^3(bS, QR); \\ & \mathfrak{R}(2.2)\mathfrak{R}(5.11) = b^2(b^2S, bQR); \quad \mathfrak{R}(2.4)\mathfrak{R}(5.9) = Q(b^3R). \end{aligned}\]
Hence between these three equations the two arguments \(b^4S\), \(b^3QR\) may be eliminated, and there results
\[\frac{1}{a}\{(3.3)(4.10), (2.2)(5.11), (2.4)(5.9)\} = 6.13,\]
and \(6.13\) will be resoluble only into
\[3.6 + 2.6 + 1.1, \text{ so that } \mathfrak{R}6.13 = bRT.\]

Again
\[\begin{aligned} & \mathfrak{R}3.5\mathfrak{R}5.12 = bQ . RT; \quad \mathfrak{R}3.6\mathfrak{R}5.11 = T(b^2S, bQR); \\ & (\mathfrak{R}4.7).(\mathfrak{R}4.10) = bT(bS . Q\Sic{553}R), \end{aligned}\]
on the right-hand side of which three equations \(bQRT\), \(b^2ST\) are the only two arguments appearing, so that
\[(\mathfrak{R}3.5, \mathfrak{R}5.12, \mathfrak{R}3.6, \mathfrak{R}5.11, \mathfrak{R}4.7, \mathfrak{R}4.10\Sic{554})\]
may be made equal to zero. Hence we have a new deduct \(7.17\), and \(\mathfrak{R}7.17\) will be found \(= (Q^2S, b^2RS, bQR\Sic{555})\), and \(7.17\) will be a groundform, as is apparent at once from the fact that it is the same (using a deg-order instead of deg-weight) as \(7; 1\) which is obviously indecomposable into any inferior forms.

But it may be objected that conceivably there might exist a syzygy between \((3.5)(5.12)\), \((3.6)(5.11)\), \((4.7)(4.10)\), so that the form \(7.17\) obtained by dividing a linear combination of the three products by \(a\) may really be a null quantity. But not to mention the unlikelihood that a syzygy should occur between so low a number as only three products of groundforms of elevated degrees, the existence of such a syzygy may be directly disproved as follows: \((3.6)(6.11\Sic{556})\) will contain only the first power of \(f\), and writing
\[5.12 = Lf^2 + 2Mf + N, \quad 4.10 = Pf^2 + 2Qf + R\Sic{557},\]
we shall have
\[4.7 = Lf + M, \quad 3.5 = Pf + Q\Sic{558},\]
so that if the supposed syzygy exists we must have \(LQ - MP = 0\), but
\[L = -a^2, \quad M = 5abc - 2acd + 8b^2d + 6bc^2\Sic{559}, \quad P = (a^2c - ab^2), \quad Q = \ldots.\]
Hence since \(M\) does not contain \(a\) as a factor, \(MP\) cannot equal \(LQ\), so that the conceivable syzygy does not exist, and the groundform \(7.17\) is correctly deduced\Fn{I shall eventually supersede this proof of the non-existence of the syzygy under discussion by a method involving no algebraical computation. It is a remarkable feature in this deduction that although it is in its nature quantitative, no algebraical computations whatever need to nor will be employed in working it out and establishing its validity at each stage, thanks to the use made of the factors of integration, as will presently appear.}.

\NFolio{S3}{586}Again
\[\begin{aligned} & \mathfrak{R}5.9\mathfrak{R}3.5 = b^3R . bQ, \quad \mathfrak{R}3.3\mathfrak{R}5.11 = b^3(b^2S, bQR), \\ & (\mathfrak{R}2.2)^2.(\mathfrak{R}4.10) = b^4(bS, QR), \end{aligned}\]
between which equations \(b^5S\), \(b^4QR\) can be eliminated; thus there will be a form \([7.14]\) deduced from
\[\frac{1}{a}((5.9)(3.5), (3.3)(5.11), (2.2)^2(4.10)).\]

Also the sole components of \(\mathfrak{R}7.14\) will be easily seen to be
\[(3.6 \times (2.4)^2, 3.6 \times 2.6 \times (1.1)^2).\]

Hence \(\mathfrak{R}[(7.14)] = (Q^2T, b^2RT)\), in which each of the two arguments is a residue\Fn{For \(Q^2\), \(b^2R\), \(T\) are each of them residues.}. Hence we may find a \(7.14\) which will be divisible by \(a\) and thus obtain a form \(6.14\), which (since \(5.14\) is necessarily non-existent) cannot be further depressed.

That this is not a \emph{null} form will presently be demonstrated. It results that \(6.14\) is a new groundform, and we have now completed a new (quatertiary) group, that is, the third in order of descent from the primaries, namely, the group \(5.12\), \(6.13\), \(7.17\), \(6.14\).

Here, having reached the middle of this long deduction, it will be expedient to pause for a while and take stock of the relations so far established between the base-forms and their deducts.

I enclose, in what follows, the deg-weight numbers within square brackets, in order to indicate that the forms which they represent are not necessarily identical with the simplified forms represented by the same numbers, but are the immediate quotients which present themselves after dividing out by \(a\) or a power of \(a\) in the course of the deduction. We have thus
\[\begin{aligned} & a^3[3.6] - a^2[2.2].[2.4] = (2.2)^3, (3.3)^2 && \text{(3)} \\ & a[4.7] = [2.2][3.5], [2.4][3.3] && \text{(1)} \\ & a^2[4.8] + a(?) = [3.3][3.5], [2.2]^2[2.4] && \text{(2)} \\ & a^2[4.10] + a(?) = [3.5]^2, [2.4]^2[2.2] && \text{(2)} \\ & a[5.9] = [4.7][2.2], [3.3][3.6] && \text{(4)} \\ & a[5.11] = [4.7][2.4], [3.5][3.6] && \text{(4)} \\ & a^2[5.12] + a(?) = [3.6][2.4][2.2], [4.7][3.5] && \text{(5)} \\ & a[7.17] = [5.12][3.5], [3.6][5.11], [4.10][4.7] && \text{(6)} \\ & a[6.13] = [4.10][3.3], [2.2][5.11], [2.4][5.9] && \text{(5)} \\ & a^2[6.14] = [5.9][3.5], [5.11][3.3], [2.2]^2[4.10] && \text{(6)} \end{aligned}\]

In the above table the quantities connected by one or more commas represent a linear function of themselves, and the sign of interrogation means \NFolio{S3}{587}“some known rational integral function of the base-forms.” The numerals to the right (beginning with (3) and ending with (6)) indicate the power of \((a)\) by which each corresponding deduct has to be multiplied in order to become an integral function of the base-forms, and which may be called its integrating factor. Thus for example the integrating factor of \([5.9]\) is \(a^4\), because the integrating factors of the two arguments in the linear function expressing \(a[5.9]\) are \(a\), \(a^3\) respectively; so again \(a^5\) is the integrating factor of \([5.12]\), because the integrating factors of the arguments of the linear function which expresses \(a^2[5.12] + a(?)\) are \(a^3\), \(a\) respectively. So again the arguments corresponding to \(a[7.17]\) having the integrating factors \(a^5\), \(a^4\), \(a^3\) respectively, the integrating factor of \([7.17]\) will be \(1 + 5\) (the dominant of the numbers 3, 4, 5), that is, 6. This will be sufficient to show how the integrating factors are to be successively obtained, it being of course borne in mind that the integrating factor of a product of deducts is the product of the integrating factors of the deducts taken separately. With the aid of this table we may see \emph{à priori} that the linear forms representing \([7.17]\), \([6.13]\), \([6.14]\) cannot be identically \emph{nulls.} In the preceding cases no proof is required because we know subinvariants can only be decomposed in one way into factors.

Thus, firstly, for \([7.17]\), the integrating factors of the three arguments being \(a^5\), \(a^4\), \(a^3\); for if a syzygy existed between them we should have \(B_1 + aB_2 + a^2B_3 = 0\), where each \(B\) is a rational integer function of the base-forms not containing \(a\) as a factor.

Secondly, for \([6.13]\), the separate integrating factors being \(a^2\), \(a^4\), \(a^4\) respectively, did a syzygy exist, we should have \(a^2B + B_1 + B_2 = 0\), and consequently \([2.2][5.11]\) would be in syzygy with \([2.4][5.9]\), which is impossible.

Thirdly, for \([6.14]\), the separate integrating factors being \(a^4\), \(a^4\), \(a^2\), the syzygy is impossible, for the same reason as in the preceding case.

I pass on now to the fifth group, that is, to the deducts four degrees of succession removed from the base-forms.

\(\mathfrak{R}2.2\mathfrak{R}6.13 = b^2 . bRT\), \(\mathfrak{R}3.6\mathfrak{R}5.9 = T . b^3R\). Hence there is a deduct \([7.15]\). Its integrating factor will be \(a\) into the dominant of the integrating factors of \(6.13\), \(5.9\), which are \(a^4\), \(a^5\)\Sic{560}, that is, it will be \(a^6\). Also in regard to the duads \(1.1\), \(2.4\), \(2.6\), \(3.9\), \(3.6\), the compositions of \(7.15\) are
\[(1.1)^3 + (2.6)^2, \quad (1.1)^2 + (2.4) + (3.9), \quad (1.1) + (2.4)^2 + (2.6),\]
or \(b^3R^2\), \(b^2QS\), \(bQ^2R\), and the two latter being residues we may write \(\mathfrak{R}7.15 = b^3R^2\). Its integrating factor is \(a\) into the dominant of the integrating factors of \(6.13\), \(5.9\) (which are \(a^5\), \(a^4\)), and is therefore \(a^6\); \(7.15\) is necessarily a groundform, for \(b^3R^2\) is obviously indecomposable into simpler residues.

Again \(\mathfrak{R}3.6\mathfrak{R}6.13 = T . bRT\), and \(\mathfrak{R}5.12\mathfrak{R}4.7 = RT . bT\). Hence \(8.19\) is a deduct, and its decompositions in respect to the customary duads being \NFolio{S3}{588}\(3.6 \times 3.9 \times 2.4\), \(3.6 \times (2.6)^2 \times 1.1\), we have \(\mathfrak{R}8.19 = (QST, bR^2T)\). Also \(8.19\) is a groundform, for the existence of such a form as \(7.19\) is impossible, inasmuch as 5 times 7 is less than the double of 19. Its integrating index will be the dominant of those of \((3.6)(6.13)\) and \((4.7)(5.12)\) [which are \(3 + 5\) and \(1 + 5\) respectively] increased by unity, that is, is 9. I use here and shall in future use the phrase “index of integration” to signify the index of the power of \(a\) which is the integrating factor.

Again, \(\mathfrak{R}4.7\mathfrak{R}6.13 = bT . b . RT\), \(\mathfrak{R}5.12\mathfrak{R}3.6\mathfrak{R}2.2 = RT . T . b^2\). Hence there is a deduct \([9.20]\).

The resolutions of the duad \(9.20\) in respect to \(3.6\), \(3.9\), \(2.6\), \(2.4\), \(1.1\) are
\[3.6 + 3.9 + 2.4 + 1.1, \quad 3.6 + (2.6)^2 + (1.1)^2, \quad 3.6 + (2.4)^2 + 2.6,\]
corresponding to \(bQST\), \(b^2R^2T\), \(Q^2RT\). Now \(Q^2\), \(b^2R\), \(RT\) are already known to be residues, and \(\mathfrak{R}2.2\mathfrak{R}3.3\mathfrak{R}(4.0)\Sic{561} = (bQST, Q^2RT)\). Hence \(b^2R^2T\), \(Q^2RT\), \(bQST\) are all residues. Hence there exists a deduct \(9.20\) such that \(\mathfrak{R}9.20 = 0\), and consequently there is a deduct \(8.20\) which must be a groundform\Fn{I have accidentally omitted here (and may possibly have done so in some other cases) the usual proof by means of the indices of integration, that the deduct is not a null.}, since \(7.20\) is \emph{à priori} known to be impossible. Its resolutions (regarded as a duad) in respect to the customary duads are
\[(1.1)^2 + (3.9)^2, \quad (1.1) + (3.9) + (2.4) + (2.6), \quad (2.4)^2 + (2.6)^2, \quad (1.1)^2 + (2.6)^3,\]
so that \(\mathfrak{R}8.20 = b^2S^2\), \(bQRS\), \(Q^2R^2\), \(b^2R^3\). The index of integration to \((4.7)(6.13)\) is \(1 + 5 = 6\), and of \((5.12)(3.6)(2.2)\) is \(5 + 3 = 8\). Hence the index of integration to \(8.20\) is \(2 + 8\) or \(10\).

We have now obtained a new group of ground-deducts, fourth in descent from the primaries, namely, \(7.15\), \(8.19\), \(8.20\), whose integrating factors are \(a^6\), \(a^9\), \(a^{10}\) respectively.

Again, we have, firstly, the following group
\[\mathfrak{R}2.2\mathfrak{R}5.12\mathfrak{R}6.13 = b^2 . RT . bRT, \quad (\mathfrak{R}3.6)^2\mathfrak{R}7.15 = T^2 . b^3R^2.\]
Hence there is a deduct \([12.27]\).

In writing out the decomposition table (\emph{quâ} \(1.2\Sic{562}\), \(2.4\), \(2.6\), \(3.9\), \(3.6\) of \(12.27\)), no account need be taken of \((3.6)^2\), inasmuch as \(T^2\) which it represents is a rational integral function of \(b\), \(Q\), \(R\), \(S\), consequently \((3.6)^3\) will not appear therein.

The table will thus be
\[\begin{aligned} & 3.6 + (3.9)^2 + (1.1)^3, \quad 3.6 + 3.9 + 2.6 + 2.4 + (1.1)^2, \\ & 3.6 + 3.9 + (2.4)^3, \quad 3.6 + (2.6)^3 + (1.1)^3. \end{aligned}\] \NFolio{S3}{589}Hence \(\mathfrak{R}[12.27] = (b^3S^2T,\penalty300  b^2QRST,\penalty300  Q^3ST,\penalty300  b^3R^3T)\). But \(b^3R^2\), \(b^2QS\), \(RT\) have all been seen to be residues, hence \(b^3R^3T\), \(b^2QRST\) are residues.

Also \((\mathfrak{R}4.10)^2 = (b^2S^2, bQRS, Q^2R^2)\) is a residue, as is also \(bT\). Hence \((b^3S^2T, b^2QS . RT, bQ^2R . RT)\) is a residue, and \(bQ(bS, QR)\), \(Q(b^2S, bQR)\) being each of them residues, \(b^2QS\), \(bQ^2R\) are each of them separately residues. Hence \(b^3S^2T\) is a residue. Also \(Q^2\mathfrak{R}8.2\Sic{563} = (Q^3ST, bQ^2R^2T)\) is a residue, and \(bQ^2R^2T\) is a residue, because \(bQ^2R\), \(RT\) are residues. Hence \(Q^3ST\) is a residue. Hence all the arguments in expression for \(\mathfrak{R}[12.27]\), namely, \(b^3R^3T\), \(b^2QRST\), \(b^3S^2T^2\Sic{564}\), \(Q^3ST\) are residues; consequently a deduct \(12.27\) may be found such that \(\mathfrak{R}12.27 = 0\), and there will be a deduct \(11.27\) which cannot be still further reducible, because \(10.27\) is necessarily non-existent. Its index of integration will be two greater than the dominant of those of \((5.12)(6.13)\) and \(7.15\), which are \(5 + 5\) and \(6\), that is, it is 12. Its residue \(\mathfrak{R}11.27\) will easily be seen to be
\[(b^3R^4, b^3RS^2, bQ^2R^3, bQ^2S^2, b^2QSR^2, Q^3RS).\]

Again, secondly,
\[\begin{aligned} & \mathfrak{R}5.9\mathfrak{R}5.12 = RT . b^3R, \\ & \mathfrak{R}3.6\mathfrak{R}7.15 = T . b^3R^2. \end{aligned}\]
Hence there is a deduct \(9.21\) which cannot be further depressed, because \(8.21\) is necessarily non-existent, and it will readily be found that
\[\mathfrak{R}9.21 = (b^3S^2, b^3R^3, b^2QRS . Q^3\Sic{565}S),\]
and that the index of integration is \(1 + 4 + 5\), that is, is 10.

Again, thirdly,
\[\begin{aligned} & \mathfrak{R}6.13\mathfrak{R}7.17 = bRT(Q^2S, b^2RS, bQR^2) \\ & \mathfrak{R}5.11\mathfrak{R}8.19 = (b^2S, bQR)(QST, bR^2T) \\ & \mathfrak{R}3.6\mathfrak{R}^25.12 = T.(RT)^2 = R^2T(Q^3, b^2QR, b^3S) \\ & \mathfrak{R}5.12\mathfrak{R}4.8\mathfrak{R}4.10 = RT . b^2R(bS, QR) \\ & \mathfrak{R}2.4\mathfrak{R}3.6\mathfrak{R}^24.10 = Q . T . (bS, QR)^2 \\ & \mathfrak{R}2.4\mathfrak{R}3.6\mathfrak{R}8.20 = Q . T(b^2S^2, bQRS, Q^2RQ^2\Sic{566}, b^2R^3). \end{aligned}\]
Hence it will be seen that the arguments on the right-hand side of the equation are the five following, namely, \(bQ^2RST\), \(b^3R^2ST\), \(b^2QR^3T\), \(b^2QS^2T\), \(Q^3R^2T\), and no others. Hence the six products on the left may be linearly combined so as to give a result zero, and there will consequently be a deduct \(12.30\).

To prove that this is not a null, take the integrating factors of
\[\begin{aligned} & (6.13)(7.17), \quad (5.11)(8.19), \quad (3.6)(5.12)^2, \quad (5.12)(4.8)(4.10), \\ & (2.4)(3.6)(4.10)^2, \quad (2.4)(3.6)(8.20). \end{aligned}\]
These will be found to be
\[5 + 6, \quad 4 + 9, \quad 3 + 5 + 5, \quad 5 + 2 + 2, \quad 3 + 2 + 2, \quad 3 + 10, \text{ or } 11, 13, 13, 9, 7, 13.\]
Hence if there were any syzygy between these products it must be between the 2nd, 3rd and 6th, which have a common integrating factor \(a^{13}\), but the \NFolio{S3}{590}3rd and 6th products have a common factor \(3.6\); hence the three cannot be syzygetically connected, and consequently \(12.30\) is a \emph{bona-fide} existing deduct, and being incapable of further depression, is necessarily a groundform.

The index of integration will be a unit greater than the dominant of the indices last found, that is, it is 14.

Its residue will be found to be of the form
\[(b^3S^3, b^3R^3S, b^2QR^4, b^2QRS^2, bQ^2R^2S, Q^3R^3, Q^3S^2).\]

Again, fourthly,
\[\begin{aligned} & \mathfrak{R}6.13\mathfrak{R}8.19 = bRT . (QST, bR^2T) \\ & \mathfrak{R}^25.12\mathfrak{R}4.8 = R^2T^2 . b^2R \\ & \mathfrak{R}^25.12\mathfrak{R}^22.4 = R^2T^2 . Q^2 \\ & \mathfrak{R}^23.6\mathfrak{R}^24.10 = T^2 . (bS, QR)^2 \\ & \mathfrak{R}2.4\mathfrak{R}3.6\mathfrak{R}5.12\mathfrak{R}4.10 = QT . RT . (bS, QR). \end{aligned}\]
In these five equations the arguments on the left\Sic{567}-hand side are four in number, namely, \(b^2R^3T^2\), \(b^2S^2T^2\), \(bQRST^2\), \(Q^2R^2T^2\). Accordingly, a linear combination of the five quantities on the right-hand side will be zero, and there is a deduct \(13.32\) which cannot be further depressed (since \(12.32\) is necessarily non-existent), and may be easily seen to be an actual quantity and not a null, inasmuch as the indices of integration of the products of which the quantities to the left are the residues (the anti-residues as they may be termed), are
\[5 + 9, \quad 5 + 5 + 2, \quad 5 + 5, \quad 3 + 3 + 2, \quad 3 + 5 + 2, \text{ that is, } 14, 12, 10, 8, 10,\]
of which only \emph{a pair are equal.} Its index of integration is one unit more than the dominant of these numbers, that is, is 15.

Finally \(\mathfrak{R}13.32 = (b^2RT\Sic{568},\penalty300  b^2RS^2T,\penalty300  bQR^2ST,\penalty300  Q^2R^3T,\penalty300  Q^2S^2T)\). The four last deducts \(11.27\), \(9.21\), \(12.30\), \(13.32\) form the batch fifth in descent from the primaries, and their indices of integration have been shown to be 12, 10, 14, 15.

We are now within sight of the goal of our wearisome pilgrimage. We may form eight equations leading to \(18.45\), the skew-invariant, as follows:
\[\begin{aligned} & \mathfrak{R}4.10\mathfrak{R}7.17\mathfrak{R}3.6\mathfrak{R}5.12 = (bS, QR)(Q^2S, b^2RS, bQR^2) . T . R . T && \text{(1)} \\ & \mathfrak{R}^24.10\mathfrak{R}3.6\mathfrak{R}8.19 = (bS, QR)^2 . T . (QST, bR^2T) && \text{(2)} \\ & \mathfrak{R}^24.10\mathfrak{R}6.13\mathfrak{R}5.12 = (bS, QR)^2 . bRT . RT && \text{(3)} \\ & \mathfrak{R}8.20\mathfrak{R}3.6\mathfrak{R}8.19 = (b^2S^2, b^2R^3, bQRS, Q^2R^2)T(QST . b\Sic{569}R^2T) && \text{(4)} \\ & \mathfrak{R}8.20\mathfrak{R}6.13\mathfrak{R}5.12 = (b^2S^2, b^2R^3, bQRS, Q^2R^2)bRT . RT && \text{(5)} \\ & \mathfrak{R}11.27\mathfrak{R}3.6\mathfrak{R}5.12 = (b^3R^4, bQ^2R^3, bQ^2S^2, b^2QSR^2\Sic{570})T . RT && \text{(6)} \\ & \mathfrak{R}6.13\mathfrak{R}13.32 = bRT(b^2R^4T, b^2RS^2T, bQR^2ST, Q^2R^3T, Q^2S^2T) && \text{(7)} \\ & \mathfrak{R}9.21\mathfrak{R}^25.12 = (b^3S^2, b^3R^3, b^2QRS, Q^3S)R^2T^2. && \text{(8)} \end{aligned}\]

\NFolio{S3}{591}The arguments on the right-hand side of these equations will be seen to be the seven following: \(T^2b^3R^5\), \(T^2b^3R^2S^2\), \(T^2b^2QR^3S\), \(T^2b^2QS^3\), \(T^2bQ^2R^4\), \(T^2bQ^2RS^2\), \(T^2Q^3R^2S\). Hence a linear function of the anti-residues to the eight products to the left can be made zero, and the sums of each set of duads being \(19.45\), there emerges the deduct \(18.45\) corresponding to the skew-invariant \(18; 0\).

That this is not a null may be shown in the usual manner as follows: The indices of integration of the several anti-residues are
\[\begin{aligned} & 2 + 6 + 3 + 5, \quad 2 + 2 + 3 + 9, \quad 2 + 2 + 5 + 5, \quad 10 + 3 + 9, \quad 10 + 5 + 5, \quad 12 + 3 + 5, \\ & 5 + 15, \quad 10 + 5, \text{ that is, } 16, 16, 14, 22, 20, 20, 20, 15. \end{aligned}\]
The 5th, 6th and 7th indices constitute the only triad of equal indices, but the 5th, 6th and 7th anti-residues cannot be in syzygy, inasmuch as the two first of them have the factor \(5.12\) in common. Hence the value of \(18.45\) found as above will not be null.

Its index of integration will be one unit more than the dominant of the above numbers, that is, it is 23, and its residue will be of the form
\[\begin{aligned} & (b^3R^6T, b^3R^3S^2T, b^3S^4T, b^2QR^4ST, b^2QRS^3T, bQ^2R^5T, bQ^2R^2S^2T, \\ & Q^3R^3ST, Q^3S^3T). \end{aligned}\]

We ought now to be able to show that there exists no other deduct of which the residue is not a rational integral function of the 22 residues which have been determined in order to prove that the system of groundforms obtained is complete. But this inquiry is one of considerable difficulty, and must be reserved for future consideration.

I will now bring together the several steps of the deduction (several of which, especially in the earlier stages, would admit of abridgement), separating the successive strata from one another and substituting the more familiar designation of deg-orders for the equivalent deg-weights. The single numbers on the left-hand side are the indices of integration to the corresponding deducts.

\Center{\textsc{Table of Deduction for the Quintic.}}
\begingroup\predisplaypenalty=10000\noindent \[\begin{aligned} & \text{(3)}\quad & a^3(3; 3) + a^2(?) &= (2; 6)^3, (3; 9)^2 \\ & \text{(1)}\quad & a(4; 6) &= (2; 6)(3; 5), (2; 2)(3; 9) \\ & \text{(2)}\quad & a^2(4; 4) + a(?) &= (3; 9)(3; 5); (2.6)^2(2.2)\Sic{571} \end{aligned}\]
\[\begin{aligned} & \text{(2)}\quad & a^2(4; 0) + a(?) &= (3; 5)^2, (2; 2)^2(2; 6) \\ & \text{(4)}\quad & a(5; 3) &= (4; 6)(2.2)\Sic{572}, (3; 5)(3; 3) \\ & \text{(5)}\quad & a^2(5; 1) + a(?) &= (3; 3)(2; 2)(2; 6), (4.6)(3.5)\Sic{573} \\ & \text{(4)}\quad & a(5; 7) &= (4; 6)(2; 6), (3; 9)(3; 3) \end{aligned}\]
\NFolio{S3}{592}\[\begin{aligned} & \text{(5)}\quad & (a)(6; 4) &= (4; 0)(3; 9), (2; 6)(5; 3), (2; 2)(5; 7) \\ & \text{(8)}\quad & a(7; 1) &= (3; 5)(5; 1), (3; 3)(5; 3), (4; 6)(4; 0) \\ & \text{(6)}\quad & a^2(6; 2) + a(?) &= (5; 7)(3; 5), (3; 9)(5; 3), (2.6)^2(4.0)\Sic{574} \end{aligned}\]
\[\begin{aligned} & \text{(8)}\quad & a(7; 5) &= (2; 6)(6; 4), (3; 3)(5; 7) \\ & \text{(9)}\quad & a(8; 2) &= (3; 3)(6; 4), (5; 1)(4; 6) \\ & \text{(10)}\quad & a^2(8; 0) + a(?) &= (4; 6)(6; 4), (5; 1)(3; 3)(2; 6) \end{aligned}\]
\[\begin{aligned} & \text{(12)}\quad & a^2(11; 1) + a(?) &= (2; 6)(5; 1)(6; 4), (3; 3)^2(7; 5) \\ & \text{(10)}\quad & a(9; 3) &= (3; 3)(7; 5), (5; 7)(5; 1) \\ & \text{(14)}\quad & a(12; 0) &= (6; 4)(7; 1), (5; 3)(8; 2), (3; 3)(5; 1)^2(5; 1)(4.4)(4.0)\Sic{575}, \\ & & & (2; 2)(3; 3)(8; 0) \\ & \text{(15)}\quad & a(13; 1) &= (6; 4)(8; 2), (5; 1)^2(6; 4)\Sic{576}, (5; 1)^2(2; 2)^2, (3; 3)^2(4; 0)^2, \\ & & & (2; 2)(3; 3)(5; 1)(4; 0) \end{aligned}\]
\[\begin{aligned} & \text{(23)}\quad & 18; 0\Sic{577} &= (4; 0)(7; 1)(3; 3)(5; 1), (4; 0)\Sic{578}(3; 3)(8; 2), \\ & & & (4; 0)^2(6; 4)(5; 1), (8; 0)(6; 4)(5; 1), (8; 0)(3; 3)(8; 2), \\ & & & \Sic{579}(6; 4)(13; 1), (9; 3), (5\Sic{580}; 1)^2 \end{aligned}\]\par\endgroup

In addition to the deducts which appear in the above table, the groundform \(1.5\Sic{581}\) and the four protomorphs \(2; 2\) \(2; 6\) \(3; 5\) \(3; 9\) have to be taken into account. Thus the twenty-three groundforms to the quintic will be seen to be distributed among seven\Sic{582} batches or categories containing respectively 1, 4, 3, 4, 3, 3, 4, 1 individuals.

It was my intention to have simplified some of the steps of the deduction, and to have supplied the omissions, to show in one or two cases that the deducts as obtained are actual and not null forms\Fn{When the deduct is a zero instead of a possible new groundform, it indicates a syzygy between anterior groundforms.}, but unfortunately the proof-sheets have been kept back, owing to the necessities of the printing-office, for some weeks, and in the meanwhile my attention has been drawn off to other parts of the subject, and I am unable to give sufficient time to call back to mind the intended ameliorations or rectifications of the text.

\Head{§ 4. \textsc{Perpetuants.}}
\Head{\emph{On Absolutely Irreducible Binary Subinvariants.}}
Any rational integral value of \((\lambda a\delta_b + \mu b\delta_c + \nu c\delta_d \ldots)^{-1}\,0\) is a binary subinvariant. If none of the numerical coefficients \(\lambda\), \(\mu\), \(\nu \ldots\) are zero, the subinvariant is simple. If in the series of coefficients \(\lambda\), \(\mu\), \(\nu\), \(\pi\), \(\rho \ldots\), any number \(i\) of breaks occur in consequence of \(i\) non-contiguous terms \(\nu\), \(\rho \ldots\) vanishing, it becomes a multiple subinvariant corresponding to a semi-invariant \NFolio{S3}{593}of \(i\) distinct binary quantics. If, however, the subinvariant is to appertain to a system of quantics, all of unlimited order, it would be necessary for the breaks in the series to be each of them at an infinite distance from the initial term and from one another.

In what follows I shall confine my attention to simple binary subinvariants, and investigate the types, that is, the deg-weights (order ceases to be predicable) of those of them which are absolutely indecomposable, that is, incapable of being expressed as rational integral functions of others of lower types of any extent whatever.

It may be convenient to give a name to absolutely indecomposable subinvariants, and I propose, until an apter word presents itself, to call them perpetuants\Fn{Perhaps \emph{Revenants} would be more expressive to signify the forms (or ghosts of forms, if one pleases to say so) which never die out, but \emph{continually return} as the leading coefficients of irreducible covariants. Such I need not say is not the case with conditionally irreducible integrals of the above partial differential equation (as for instance the discriminants to the cubic), which sooner or later die out and are seen no more as sources of irreducible covariants to quantics of a superior order.}. The present section then will be occupied with the successive determination of the types of all possible simple binary perpetuants up to a certain limit of degree.

We know, by Cayley's rule, that the number of linearly independent binariants of degree \(j\) and weight \(w\) is the difference between the number of partitions of \(w\) into \(j\) parts, and the number of partitions of \(w - 1\) into such parts, and therefore by Euler's law of reciprocity is the difference between the number of partitions of \(w\) into parts none exceeding \(j\), and the number of partitions of \(w - 1\) into such parts; it is therefore the coefficient of \(x^w\) in
\[\left\{\frac{1}{(1 - x)(1 - x^2) \ldots (1 - x^j)} - \frac{x}{(1 - x)(1 - x^2) \ldots (1 - x^j)}\right\}\]
or the coefficient of \(x^w\) in \(\frac{1}{(1 - x^2)(1 - x^3) \ldots (1 - x^j)}\), which I shall call the generating function for the degree \(j\) of the linearly independent subinvariants.

Thus for the degree 1 the generating function is simply 1, and there will be one subinvariant \((a)\) of the degree 1 and weight zero.

For the degree 2 the generating function is \(\frac{1}{1 - x^2}\), which expanded gives the series \(1 + x^2 + x^4 + \ldots\); there is consequently one semi-invariant of the degree 2 for every even weight \(0\), \(2\), \(4\), \(6 \ldots\); but the first of these will be merely the square of the one of degree 0 and weight 1\Sic{583}; hence the generating function for the perpetuants of degree 2 is \(\frac{1}{1 - x^2} - 1\) or \(\frac{x^2}{1 - x^2}\) giving rise to the deg-weights \(2.2\) \(2.4\) \(2.6 \ldots\) corresponding to the well-known series of quadrinvariants or quadri-semi-invariants \(ac - b^2\), \(ac\Sic{584} - 4bd + 3c^2\), \(\ldots\). Again, \NFolio{S3}{594}for \(j = 3\) the generating function to the linearly independent binariants, or for brevity sake say the \emph{total} generating function is \(\frac{1}{(1 - x^2)(1 - x^3)}\).

To find the irreducible forms, or say the \emph{limited} generating function, we must take away the cube of the one of degree 1 and weight zero, and the product of this one and each indecomposable one of the degree 2, and consequently the limited generating function will be
\[\frac{1}{(1 - x^2)(1 - x^3)} - \left(\frac{x^2}{1 - x^2} + 1\right) \text{ that is } \frac{x^3}{(1 - x^2)(1 - x^3)};\]
thus we obtain perpetuants of the deg-weights \(3.i\), where the least value of \(i\) is 3 and the number of such for \(i = 3\), 4, 5, 6, 7, 8; 9, 10, 11, 12, 13, 14; 15, 16, 17, \(\ldots\) will be 1, 0, 1, 1, 1, 1; 2 1 2 2 2 2; 3, 2, 3, \(\ldots\).

Again, for \(j = 4\), the total generating function is \(\frac{1}{(1 - x^2)(1 - x^3)(1 - x^4)}\).

To determine the subtrahend consider the total partitions of 4 (the number itself not counting as a partition). These are \(1^4\), \(1^2.2\), \(1.3\), \(2^2\). The three former will give rise to the partial subtrahends \(1\), \(\frac{x^2}{1 - x^2}\), \(\frac{x^3}{(1 - x^2)(1 - x^3)}\), but for \(2^2\), that is, \(2.2\) the case is different.

Taking the development of \(\frac{x^2}{1 - x^2}\), that is, \(x^2 + x^4 + x^6 + x^8 + \ldots\) the function corresponding to \(2.2\) to be subtracted is not \(\left(\frac{x^2}{1 - x^2}\right)^2\), but the sum of the \emph{homogeneous products} of the second order of the infinite succession \(x^2\), \(x^4\), \(x^6\), \(x^8\), \(\ldots\), or calling \(s_1\) the sum of the terms and \(s_2\) the sum of their squares, is \(\frac{s_1^2 + s_2}{2}\), that is, is
\[\frac{1}{2}\left\{\left(\frac{x^2}{1 - x^2}\right)^2 + \frac{x^4}{1 - x^4}\right\} \text{ or } \frac{x^4(1 + x^2) + x^4(1 - x^2)}{(1 - x^2)(1 - x^4)}\Sic{585},\]
that is,
\[\frac{x^4}{(1 - x^2)(1 - x^4)}.\]

Hence the \emph{limited} generating function for the degree 4 is
\[\frac{1}{(1 - x^2)(1 - x^3)(1 - x^4)} - \left(\frac{x^3}{(1 - x^2)(1 - x^3)} + \frac{x^2}{1 - x^2} + 1\right) - \frac{x^4}{(1 - x^2)(1 - x^4)},\]
which is
\[\frac{1}{(1 - x^2)(1 - x^3)(1 - x^4)}\{1 - (1 - x^4) - x^4(1 - x^3)\},\]
that is
\[\frac{x^7}{(1 - x^2)(1 - x^3)(1 - x^4)}.\]

Let us pause a moment in the deduction to draw an inference from this result. The lowest power of \(x\) in the development of the limited generating function for the degree 4 being \(x^7\), we see that an absolutely indecomposable binariant of the 4th degree cannot be of lower weight than 7. Consider any semi-invariant of degree 4 to a quantic of order \(i\). Its weight must be less \NFolio{S3}{595}than \(2i\). Hence if it is indecomposable, 7 must be less than \(2i\), or \(i\) must be at least 4. Thus we see that there can be no absolutely indecomposable binariant of the 4th degree appertaining to a cubic. This shows \emph{à priori} that the discriminant to the cubic, regarded as a subinvariant, is decomposable, as we know is the case\Fn{It may easily be collected from the course of the ensuing investigation that \emph{every} binary discriminant is decomposable into subinvariants of lower degrees than its own.}.

So in general if we know that no perpetuant of the degree \(j\) is of lower weight than \(k\), we may be assured that no invariant or semi-invariant to a quantic of the degree \(j\) can be absolutely indecomposable if the order of the quantic is less than \(\frac{2k}{j}\).

Agreeing to call the weight of any subinvariant divided by its degree its relative weight, we may put this result into words, by saying no quantic can possess an absolutely indecomposable invariant or semi-invariant of a given degree unless its order is at least twice as great as the minimum relative weight of a perpetuant of that degree. We may see further that the quartic can have no indecomposable invariant or semi-invariant of the degree 4, for its weight would be 8, but \(x^8\) does not appear in the development of
\[\frac{x^7}{(1 - x^2)(1 - x^3)(1 - x^4)}.\]

Pass we on now to the case of the 5th degree.

The indefinite partitions of 5 (leaving 5 itself out of the number) are \(4.1\), \(3.2\), \(3.1.1\), \(2.2.1\), \(2.1^3\), \(1^5\) which obviously give rise to the subtrahends
\[\begin{gathered} \frac{x^7}{(1 - x^2)(1 - x^3)(1 - x^4)}, \quad \frac{x^3}{(1 - x^2)(1 - x^3)}.\frac{x^2}{1 - x^2}, \quad \frac{x^3}{(1 - x^2)(1 - x^3)}, \\ \frac{x^4}{(1 - x^2)(1 - x^4)}, \quad \frac{x^2}{1 - x^2}, \quad 1. \end{gathered}\]

But from the mode in which the deduction has been carried on, it will be obvious on reflection that the sum of all these except the second which corresponds to a partition not ending with a unit will be equal to the total generating function for the case of the degree 4. So that the total subtrahend is
\[\frac{1}{(1 - x^2)(1 - x^3)(1 - x^4)} + \frac{x^5}{(1 - x^2)(1 - x^2)(1 - x^3)}.\]

Hence the limited generating function for the degree 5 is
\[\frac{x^5}{(1 - x^2)(1 - x^3)(1 - x^4)(1 - x^5)} - \frac{x^5}{(1 - x^2)(1 - x^2)(1 - x^3)},\]
that is, is
\[\frac{x^5\{1 - (1 + x^2)(1 - x^5)\}}{(1 - x^2)(1 - x^3)(1 - x^4)(1 - x^5)}, \text{ which is } \frac{-x^7 + x^{10} + x^{12}}{(2)(3)(4)(5)},\]
where for brevity I use in general \((q)\) to denote \(1 - x^q\).

\NFolio{S3}{596}Here, for the first time, a new feature presents itself, namely, the presence of a negative coefficient in the numerator, and consequently of a series of such in the development in an infinite series of the generating function.

Each negative term \(-kx^t\) in the development will obviously indicate the existence of \(k\) general syzygies of the degree 5 and weight \(t\), or as we might call them, \emph{privative} groundforms. The number of such terms will be finite, and they will be most readily obtained by writing the \emph{l. g. f.} (limited generating function) under the form
\[\frac{-x^7(1 - x^3)(1 - x^5) + x^{15}}{(2)(3)(4)(5)}, \text{ that is } \frac{-x^7}{(2)(4)} + \frac{x^{15}}{(2)(3)(4)(5)}.\]
To find them it will be observed that the number of ways of composing 0, 2, 4, 6, 8, 10, 12, 14, 16 with the elements 2 and 4 are respectively 1, 1, 2, 2, 3, 3, 4, 4, 5, and that 1, 1, 2, 3, 5 are the number of ways of composing 0, 2, 4, 6, 8, with the elements 2, 3, 4, 5. Hence there will exist the negative terms
\[-x^7, \quad -x^9, \quad -2x^{11}, \quad -2x^{13}, \quad -2x^{15}, \quad -2x^{17}, \quad -2x^{19}, \quad -x^{21}\FnM{en337},\]\FnT{en337}{The numbers 1 1 2 2 2.2\Sic{586} 1 are got by subtracting from the figures 1 1 2 2 3 3 4 4 5 the figures 1 1 2 3 5}
the sum of which is
\[-\frac{x^7 + x^{11} - x^{21} - x^{23}}{1 - x^2}.\]
Adding this with its sign changed to \(\frac{-x^7 + x^{10} + x^{12}}{(2)(3)(4)(5)}\) there results
\[\frac{x^{18} + x^{20} - x^{21} - x^{23} + x^{24} + x^{25} + 2x^{26} - x^{29} - 2x^{30} - x^{31} - x^{32} + x^{33} + x^{35}}{(2)(3)(4)(5)},\]
which may be thrown under the form
\[x^{18}\left\{\frac{(3) + x^2(2)(3) + x^4 + x^6(8) + x^8(3)(4) + x^8(4)(5)}{(2)(3)(4)(5)}\right\}.\]
It is therefore omni-positive in its development, which shows that no negative terms have been omitted, but that the 13 syzygies of odd weights ranging from 7 to 21 typically represented by \(-\frac{x^7 + x^{11} - x^{21} - x^{23}}{1 - x^2}\) (say \(-R_5\)) constitute their entire aggregate. We see also that the minimum weight of a perpetuant of the 5th degree is 18, so that the double of the minimum relative weight is \(\frac{36}{5}\), and accordingly there can exist no absolutely indecomposable binary subinvariants of the 5th degree, until we come to Quantics of the 8th order or upwards.

Proceeding to the degree 6, the total subtrahend from the \emph{t. g. f.} (total generating function) for that degree would be \emph{ut suprâ} the \emph{t. g. f.} for the \NFolio{S3}{597}degree one below (here 5), less\Sic{587} expressions depending on the partitions of 6 not concluding with a unit, were it not for the presence of the negative terms represented by \(-R_5\); the quantity to be subtracted corresponding to the partition \(5.1\), being now not the \emph{l. g. f.} for degree 5, \(\frac{-x^7 + x^{10} + x^{12}}{(2)(3)(4)(5)}\), but this quantity rendered omni-positive in its development by the addition of \(R_5\).

Hence the total subtrahend will be \(\frac{1}{(2)(3)(4)(5)} + R_5 +\) the quantities depending on the partitions \(2.4\) \(2.2.2\) \(3.3\).

To \(2.4\) will correspond the subtrahend \(\frac{x^2}{(2)}.\frac{x^7}{(2)(3)(4)}\).

To \(3.3\) will correspond \(\frac{\phi x^2 + (\phi x)^2}{2}\) where \(\phi x = \frac{x^3}{(1 - x^2)(1 - x^3)}\), and to \(2.2.2\) by Crocchi's theorem\Fn{See for an instantaneous proof of this theorem, the \emph{Johns Hopkins University Circular} for November 1882.}, will correspond the representative of the homogeneous products of the 3rd order of the terms in
\[\psi x = \frac{x^2}{1 - x^2}, \text{ that is, } \frac{(\psi x)^3 + 3\psi x\psi x^2 + 2\phi x^3}{2.3}\Sic{588}.\]
There might for a moment be felt a hesitation in applying the formula for homogeneous products to \(\phi x\), in consequence of the coefficients in its development being no longer exclusively unities; but the force of this objection vanishes as soon as it is borne in mind that we may replace any term \(kx^t\) in the development of \(\phi x\) by \(k\) separate terms \(x^t\), each of which corresponds to a distinct subinvariant.

Thus then to \(3.3\) will correspond the partial subtrahend
\[\frac{x^6}{2}\left\{\frac{1}{(1 - x^2)^2(1 - x^3)^2} + \frac{1}{(1 - x^4)(1 - x^6)}\right\} \text{ or } x^6\frac{(1 + x^2)(1 + x^3) + (1 - x^2)(1 - x^3)}{2(2)(3)(4)(6)},\]
that is,
\[\frac{x^6 + x^{11}}{(2)(3)(4)(6)},\]
and to \(2.2.2\) will correspond
\[x^6\frac{(1 + x^2)(1 + x^2 + x^4) + 3(1 - x^6) + 2(1 - x^2)(1 - x^4)}{6(2)(4)(6)}, \text{ or } \frac{x^6}{(2)(4)(6)}.\]

It may be remarked, in passing, that for any degree \(2i\) the subtrahend corresponding to the partition consisting of \(i\) parts (each of the value 2), is \(\frac{x^{2i}}{(2)(4) \ldots (2i)}\), as may be shown, \emph{à priori}, thus: using \(y\) in place of \(x^2\) we have to find the sum of all the quantities \(ky^t\) where \(k\) is the number of ways of generating \(y^t\) as a product of \(i\) of the powers \(1\), \(y\), \(y^2\), \(y^3 \ldots\), that is, \(k\) is the number of ways of composing \(t\) with \(i\) or less than \(i\) of the indefinite \NFolio{S3}{598}series of natural numbers, which by Euler's theorem, already cited, is the same as that of compounding \(t\) out of any number of parts none exceeding \(i\). Hence the denominator of the subtrahend required will be
\[\frac{1}{(1 - y)(1 - y^2) \ldots (1 - y^i)}, \text{ that is, } \frac{1}{(2)(4) \ldots (2i)}.\]
The numerator is obviously \(x^{2i}\), and the complete value \(\frac{x^{2i}}{(2)(4) \ldots (2i)}\) as was to be found.

I may add, that this theorem (which is one concerning homogeneous product-sums expressed as functions of power-sums of the same elements), by an easy deduction from Crocchi's theorem, serves to show if the \(i\)th power-sum of a set of elements is \(\frac{1}{1 - c^i}\) (I substitute \(c\) for \(y\)) then the \(i\)th elementary symmetric function of the elements is
\[\frac{c^{\frac{i^2 - i}{2}}}{(1 - c)(1 - c^2) \ldots (1 - c^i)}\]
and reversing the terms of this proposition we may say, that if
\[z^q - \frac{1}{1 - c}z^{q-1} + \frac{c}{(1 - c)(1 - c^2)}z^{q-2} \ldots \pm \frac{c^{\frac{n^2 - n}{2}}}{(1 - c)(1 - c^2) \ldots (1 - c^n)}z^{q-12}\Sic{589} + \ldots = 0,\]
then the sum of the \(i\)th powers of \(z\) (\(q\) being not less than \(i\)) is \(\frac{1}{1 - c^i}\), to which may be added that the sum of the \(i\)th homogeneous products of \(z\) is
\[\frac{1}{(1 - c)(1 - c^2) \ldots (1 - c^i)},\]
as, for example, if \(i = 2\) the first of these sums, namely,
\[\frac{1}{(1 - c)^2} - 2\frac{c}{(1 - c)(1 - c^2)} = \frac{1}{1 - c^2}\]
and the other, namely,
\[\frac{1}{(1 - c)^2} - \frac{c}{(1 - c)(1 - c^2)} = \frac{1}{(1 - c)(1 - c^2)}.\]
But this is a mere digression, a wild flower gathered on the wayside. Returning to the determination of the \emph{l. g. f.}\Fn{I repeat that \emph{t. g. f.} stands for total generating function, and \emph{l. g. f.} for limited generating function.} for the degree 6, we see that it will be
\[\frac{1}{(2)(3)(4)(5)(6)} - \frac{1}{(2)(3)(4)(5)} - \frac{x^9}{(2)(2)(3)(4)} - \frac{x^6 + x^{11}}{(2)(3)(4)(6)} - \frac{x^6}{(2)(4)(6)} - R_5,\]
or \(\frac{N}{(2)(3)(4)(5)(6)} - R_5\), where
\NFolio{S3}{599}\[\begin{aligned} N &= x^6 - (1 + x^2 + x^4)(1 - x^5)x^9 - (x^6 - x^{16}) - x^6(1 - x^3)(1 - x^5) \\ &= x^6 + x^{14} + x^{16} + x^{18} + x^{16} + x^9 + x^{11} \\ & - x^9 - x^{11} - x^{13} - x^6 - x^6 - x^{14} \\ &= -x^6 - x^{13} + 2x^{16} + x^{18}. \end{aligned}\]

Thus the \emph{l. g. f.} for the degree 6 is
\[-R_5 + \frac{-x^6 - x^{13} + 2x^{16} + x^{18}}{(2)(3)(4)(5)(6)}.\]
\(-R_5\) represents the fourteen\Sic{590} compound syzygants of the degree 6; the fraction to which \(-R_5\) is annexed, when developed, will give rise to only a \emph{limited} number of terms with negative coefficients corresponding to the ground-syzygies; the remainder of the terms, infinite in number, will represent the infinite succession of groundforms. It may be well here to notice, as a universal fact, that in the development of the fraction \(\frac{R(x)}{(2)(3) \ldots (n)}\) (where \(R(x)\) is rational\Sic{591} integral function of \(x\)) the number of negative terms or the number of positive terms will be finite according as \(R(1)\) is positive or negative, and, as in the above fraction, \(R(1) = 1\), it follows that there are only a finite number of negative terms, and consequently only a limited number of ground-syzygies, an important conclusion which will easily be seen to apply not only to the use\Sic{592} of the degree 5 (in which syzygies first make their appearance) and 6, as here shown, but for all higher degrees, it being a universal law that the irreducible syzygies for subinvariants of any given degree, and therefore of any degree not exceeding a given limit, are finite in number.

The law that the development of \(\frac{R(x)}{(1 - x^2)(1 - x^3) \ldots (1 - x^n)}\), commencing from a certain point is omni-positive or omni-negative, according as \(\phi 1\Sic{593}\) is positive or negative when \(n\) exceeds 2, admits of easy proof. Of course the law could not be true when \(n = 2\), as, for example, for \(\frac{1 - 2x}{1 - x^2}\) which remains \emph{neutral,} that is, neither omni-positive nor omni-negative (which latter, if the law did apply, it ought eventually to become) throughout its entire extent.

Beginning with \(\frac{Rx}{(1 - x^2)(1 - x^3)}\) the coefficient of \(x^i\) [where \(i = 6t + \tau\) (\(\tau < 6\))] will be not less than \(t\), and not greater than \(t + 1\) in the development of
\[\frac{1}{(1 - x^2)(1 - x^3)}.\]

Hence in the development \(\frac{-K + (K + \epsilon)x^\delta}{(1 - x^2)(1 - x^3)}\) the coefficient of \(x^i\) will be not less than \(-K(t + 1) + (K + \epsilon)\left(t - \frac{\delta}{6} - 1\right)\), and consequently for a sufficiently large value of \(i\) must be positive. \emph{A fortiori} the same will be true for \NFolio{S3}{600}\(\frac{R(x)}{(1 - x^2)(1 - x^3)}\) when \(K + \epsilon\) is the sum of the positive coefficients in \(Rx\) of powers of \(x\) none of whose indices are higher than \(\delta\), and \(K\) the sum of the negative coefficients of any powers of \(x\); this proves the law for \(\frac{R(x)}{(1 - x^2)(1 - x^3)}\) when \(R(1)\) is supposed to be positive, and moreover the series will be omni-positive after a certain point in the strict sense of the following coefficients being neither negative nor zero.

Hence the law will be true for \(\frac{Rx}{(1 - x^2)(1 - x^3)(1 - x^4)}\), for we may divide \(\frac{Rx}{(1 - x^2)(1 - x^3)}\), when expanded, into four series, whose indices \(\equiv 0\), 1, 2, 3 respectively to modulus 4, and the negative terms in each of these being finite in number, it is clear that the effect of dividing any one of them by \(1 - x^4\) will be to give rise to a series omni-positive after a certain point, because each coefficient in the quotient of any one of the series divided by \(\frac{1}{1 - x^4}\Sic{594}\) will at worst contain only the sum of a finite number of given negative coefficients, and a number of terms all greater than zero, whose sum, when that number is taken great enough, must exceed the arithmetical value of the former sum. Hence \(\frac{R(x)}{(1 - x^2)(1 - x^3)(1 - x^4)}\) will be the sum of four series, each omni-positive from a certain point, and will therefore be omni-positive from the most advanced of those points. In like manner
\[\frac{Rx}{(1 - x^2)(1 - x^3)(1 - x^4)(1 - x^5)}\]
may be shown to be the sum of five series, each with an infinite omni-positive branch, and consequently will be itself of the same character, and so in general. Of course the same reasoning would show the truth of the law when \(R(x^i)\Sic{595}\) is negative, and that it may be extended to any denominator of the form \((1 - x^i)(1 - x^j)(1 - x^k) \ldots\) provided any two of the indices \(i\), \(j\), \(k \ldots\) are prime to one another. And of course a similar conclusion obtains (\emph{mutatis mutandis}) when \(R(x)\) is negative. The law might be proved more scientifically and more briefly as a consequence of the general algebraical representation of the denumerant of any equation in integers
\[[l_1x_1 + l_2x_2 + \ldots + l_ix_i = n]\]
as a sum of a non-periodical and of periodical parts, whereof the former is always of a higher dimension in \(n\) than any of the latter, except when all the \(l\) quantities have a common factor. See the annexed Excursus.

I now proceed to find the lowest power of \(x\) in the fraction
\[\frac{-x^6 - x^{13} + 2x^{16} + x^{18}}{(2)(3)(4)(5)(6)},\] \NFolio{S3}{601}say \(F\), in which the coefficient is positive, in order to ascertain the minimum weight of an absolutely irreducible subinvariant of the 6th degree.

I think the easiest practical mode of proceeding to effect this is to use the table in my possession (having been previously calculated for me by Mr Franklin for another purpose) which gives the coefficients of the powers of \(x\) in \(\frac{1}{(2)(3)(4)(5)(6)}\); those coefficients used as they stand, then advanced seven steps, then five steps further, then taken back two steps, and at the same time doubled, will give four series of numbers, the sum of the 1st and 2nd of which subtracted from the sum of the 3rd and 4th will give the successive coefficients from \(x^6\) upwards in the development of \(F\).

The four series are as underwritten:
\Wide{\normalsize}{2.4pt}{\[
\]

\NFolio{S3}{602}The first group of four numbers in which the 3rd and 4th terms combined exceed the 1st and 2nd will easily be seen to be,
\[\left.\begin{aligned} 2369 \\ 1617 \\ 1236 \\ 2782 \end{aligned}\right\}\]
which is 70 places from the first term, and for which the difference is 4018 less 3986 or 32. Starting from this point the series for \(F\) will be seen to be
\[\begin{aligned} & 32x^{76} - 18x^{77} + 81x^{78} + 36x^{79} + 188\Sic{598}x^{80} + 94x^{81} + 211x^{82} + 161x^{83} \\ & + 287x^{84} + 242x^{85} + \ldots; \end{aligned}\]
so that there can be no practical doubt of the series being omni-positive from and after the 78th power of \(x\)\Fn{This conclusion will be strictly proved in the sequel with the aid of my general partition formulæ, in Section V.}.

The relative weight of any one of the irreducible subinvariants corresponding to \(32x^{76}\) is \(\frac{76}{6}\), the double of which is \(25\frac{1}{3}\). Hence there can be no irreducible semi-invariant of the 6th degree to a quantic below the 26th order, and, on account of the coefficient of \(x^{77}\) being negative, we see that a quantic of the 26th order can have no groundforms of the 6th degree in the coefficients except such as are invariants or quart-invariants.

As regards the syzygies irrespective of the compound ones represented by \(-R_5\), we see that there will be primitive ones of all weights from 6 to 77 inclusive, with the exception of the weights 7 and 76, but that there will be no syzygies, whether reducible or irreducible, of the same weights as the irreducible subinvariants. Let us now pass on to the case of the 7th degree.

The partitions of seven itself and those ending in unity excluded are \(5.2\) \(4.3\) \(2.2.3\).

Hence calling \(R_6\) the sum of the negative terms in \(\frac{-x^6 - x^{13} + 2x^{16} + x^{18}}{(2)(3)(4)(5)(6)}\), the \emph{l. g. f.} for 7 will be
\[\begin{aligned} & \frac{x^7}{(2)(3)(4)(5)(6)(7)} - \frac{-x^7 + x^{10} + x^{12}}{(2)(3)(4)(5)}\,\frac{x^2}{(2)} - \frac{x^7}{(2)(3)(4)}\,\frac{x^3}{(2)(3)} \\ & - \frac{x^4}{(2)(4)}\,\frac{x^3}{(2)(3)} - R_5\frac{x^2}{1 - x^2} - R_6. \end{aligned}\]
If we call this
\[\frac{x^7 + N}{(2)(3)(4)(5)(6)(7)} - R_5\frac{x^2}{1 - x^2} - R_6,\]
\[\begin{aligned} & N = x^7\Sic{599}(1 - x^7)\{(1 + x^2 + x^4)(-x^9 + x^{12} + x^{14}) + x^{10}(1 + x + x^2 + x^3 + x^4) \\ & (1 - x + x^2) + x^7(1 - x^5)(1 + x^2 + x^4)\} = -(1 - x^7)P, \end{aligned}\]
where \(P = \Sigma x^t - \Sigma x^\tau\), \(t\) having the values 12 14 16, 14 16 18; 10 11 12 13 14, 12 13 14 15 16; 7 9 11, and \(\tau\) having the values 9 11 13; 11 12 13 14 15; 12 14 16. \NFolio{S3}{603}Hence
\[P = x^7 + x^{10} + x^{12} + 2x^{14} + 2x^{16} + x^{18},\]
and
\[x^7 + N = -x^{10} - x^{12} - x^{14} - 2x^{16} - x^{18} + x^{17} + x^{19} + 2x^{21} + 2x^{23} + x^{25}.\]

The first term in the development of \(\frac{x^7 + N}{(2)(3) \ldots (7)}\) is \(-x^{12}\), indicating that the first irreducible syzygy is of the weight 12; it is not until a very high power of \(x\) is reached that a positive coefficient corresponding to a perpetuant makes its appearance.

The tables set out in a subsequent section exhibit \emph{inter alia} the coefficients in the developments of \(\frac{1}{(2)(3) \ldots (7)}\) and \(\frac{1}{(2)(3) \ldots (6)}\), say \(F_7\) and \(F_6\) as far as the 174th power of \(x\). Using instead of \(\frac{x^7 + N}{(2) \ldots (7)}\) the equivalent value \(x^7F_7 - PF_6\), if the coefficient of \(x^{q+7}\) in this is positive, the coefficient of \(x^q\) in \(F_7\) must be greater than that of \(x^q\) in \((1 + x^3 + x^5 + 2x^7 + 2x^9 + x^{11})F_6\), and \emph{à fortiori} greater than that of \(x^q\) in \(8x^{11}F_6\), that is, greater than 8 times that of \(x^{q-11}\) in \(F_6\). But a glance at the tables\Fn{\emph{Vide} the numerical tables at end of Section V of this Memoir.} for the developments of \(F_7\), \(F_6\) will show that this is never the case within the limits of \(q\), furnished by the tables, that is, for any value of \(q\) not exceeding 174. It is certain, therefore, that the value of the lowest index of \(x^r\), for which in \(\frac{N}{(2) \ldots (7)}\) the coefficient is positive, must considerably exceed 181, as indeed one might have anticipated from the series of similar exponents 2, 3, 7, 18, 76 corresponding to the cases previously considered, the ratio of increase in these numbers going on continually increasing\Fn{Subsequent calculations, however, have revealed to me that this ratio does not go on continually increasing.}. To ascertain the value of the exponent in question there is left no resource but to endeavour to elicit it (as I shall presently proceed to do) from the general algebraical value of the coefficient. But before doing so it will be well to notice a very important inference that may be drawn from the form of the generating function, namely,
\[\frac{N}{(2)(3)(4)(5)(6)(7)}\Sic{600} - \frac{R_5}{(2)} - R_6.\]
\(\frac{R_5}{(2)}\) or \((1 + x^2 + x^4 + \ldots)(x^7 + x^9 + 2x^{11} + 2x^{13} + 2x^{15} + 2x^{17} + 2x^{19} + x^{21})\) will represent the deg-weights of the compound syzygies corresponding to the multiplication of the syzygies of the deg-weights \(5.7\) \(5.9\) \(5.11\) \(5.13\) \(5.15\) \(5.17\) \(5.19\) \(5.21\) \(5.23\)\Sic{601} by the groundforms of every even weight.

There will thus be seen to exist compound syzygies of every odd weight (no less than 13 in fact of weight 21 or any higher odd number). If then \(\omega'\) be the lowest power of \(x\) in \(\frac{N}{(2)(3)(4)(5)(6)(7)}\Sic{602}\) with a positive coefficient and \NFolio{S3}{604}with an odd exponent, there will coexist groundforms and syzygies of the same degree and weight appertaining to the quantic of an infinite order for every weight denoted by an odd number not less than \(\omega'\). From this it is easy to infer that there must exist syzygies and groundforms of the same deg-weight (and therefore of the same deg-order) for one or more quantics of an order not exceeding \(\omega'\); [and it may be added that \(\omega'\) being a high number (not a number less than 23) there will be 13 syzygies of every odd weight equal to or greater than \(\omega'\)].

For suppose that \(Q\) is a quantic of order \(i\). In determining its ground-semi-invariants of the successive degrees the same process may be applied as in calculating the perpetuants, that is, the ground semi-invariants to a quantic of an unlimited order, except that in lieu of the complete development of the generating function \(\frac{1}{(1 - x^2)(1 - x^3) \ldots (1 - x^j)}\) only such powers of \(x\) must be retained as are not higher than \(x^i\). For the number of linearly independent subinvariants of the weight \(w\) and degree \(j\) will now be the difference between the number of ways of making up \(w\) with \(j\) parts none greater than \(i\), less the number of ways of so making up \((w - 1)\) which will be the difference between the number of ways of making up \(w\) and of making up \((w - 1)\) with \(i\) parts none greater than \(j\), which, if \(w\) does not exceed \(i\), will be the same as if \(i\) were infinite. So far then as weights not superior in value to \(i\) are concerned, the total generating function for a quantic of the order \(i\) will be the same as for a quantic of an unlimited order, and consequently up to the weight \(i\) (inclusive) the generating functions for the ground subinvariants (to be obtained, be it remembered, by combining the total generating functions in the same manner, whatever the value of \(i\) may be) will be the same for a quantic of the \(i\)th as for the quantic of an unlimited order. Hence there must of necessity appertain irreducible covariants and compound syzygants of the same degree and order (namely, of the deg-order \(7.5\omega'\)) to a quantic of the order \(\omega'\), and of course there is nothing to prevent such coexistence holding good for a quantic of an order very much lower than \(\omega'\), the least value of which number say \(i\), as far as I am able at present to see, can only be determined by putting each quantic of an order inferior to \(i\) successively upon its trial, a work of exceedingly great labour to undertake.

I use \(\omega'\) to signify the lowest \emph{odd} power of \(x\) in the development of the \emph{g. f.} to perpetuants of the 7th degree affected with a positive coefficient, reserving \(\omega\) to signify the lowest power (whether odd or even) so affected. Until further investigation we cannot say whether \(\omega\) is equal to or less than \(\omega'\), but we know that no absolutely irreducible subinvariant of the 7th degree can appertain to a quantic of an order lower than \(\frac{2\omega}{7}\), a number whose exact \NFolio{S3}{605}value we shall eventually succeed in ascertaining with the aid of a partition formula obtained by the method which will form the subject of the annexed “excursus.”

Inasmuch as the theory is precisely the same for fractions in general as for those which correspond to denumerants (the name I give to the number of solutions in integers of one or more linear equations), I shall show how to find the general term in the development of any rational fraction, limiting myself however, for the present, to the theory of rational functions of a single variable, which covers the case with which alone we are here concerned, of denumerants of a single linear equation, or which is the same thing, the problem of exhibiting the number of modes of composing a general number \(n\) with given smaller numbers as an algebraico-exponential function of \(n\).

When analysis is sufficiently advanced to admit of a perfectly methodical distribution of its subject-matter, the theorem for the expansion of rational functions, about to be given, will, it seems to me, take its place immediately after Newton's binomial theorem, as the second leading theorem of Algebra; my method of partitions (as stated and applied in Tortolini's \emph{Ann.} Vol. \textsc{viii}. 1856, and in the \emph{Quarterly Mathematical Journal}, 1855, Vol. \textsc{i}. p. 141, to neither of which I have at present means of access, but the latter of which is referred to by Prof. Cayley in the \emph{Phil. Trans.} for 1880, footnote p. 47) virtually amounted to an enunciation of the theorem for the case of the reciprocal of a rational integral function all of whose roots are roots of unity, under such a form as almost of necessity to lead to the supposition of its remaining true (\emph{mutatis mutandis}) in the general case; the actual averment of the generalization was, I believe, first made by Prof. Cayley\Fn{On second thoughts, and after more deliberate reflection, it occurs to me that I may have overstated in the text above the importance of the general theorem viewed as a theorem \emph{an sich}; and that it is only from its special application to rational fractions whose infinity-roots are all of them roots of unity, that it derives its claim to be regarded as a cardinal theorem in Algebra.}.

\Head{\textsc{Excursus.}}
\Head{\emph{On Rational Fractions and Partitions.}}
The method of finding the general term in the development of a rational fraction of a single variable in a series of ascending powers of the same may be regarded as a corollary to the following lemma, the proof of which is an instantaneous consequence of the fact that the coefficient of \(\frac{1}{x}\), or to use Cauchy's word, the residue of \(\frac{1}{(1 - e^x)^i}\) developed in ascending powers of \(x\) \NFolio{S3}{606}when \(i\) is any positive integer is always \(-1\): that this is so will be seen at once from the fact that the effect of changing \(i\) into \(i + 1\) in the above fraction is to increase it by \(\frac{e^x}{(1 - e^x)^{i+1}}\), that is, by the differential derivative of \(\frac{1}{i(1 - e^x)^i}\), whose residue is obviously zero, so that the residue of \(\frac{1}{(1 - e^x)^i}\) will be unaffected by continually decreasing \(i\) by a unit until it becomes unity; and obviously therefore the residue in question is always \(-1\).

The lemma may be stated as follows:

\emph{The constant term in any proper algebraical fraction developed in ascending powers of its variable is the same as the residue with its sign changed of the sum of the fractions obtained by substituting in the given fraction in lieu of the variable its exponential multiplied in succession by each of its values (zero excepted, if there be such) which makes the given fraction infinite.}

Any value of a variable which makes a function infinite may conveniently be called an infinity root, and if it is not zero, a finite-infinity root. So too, a factor whose vanishing makes a function vanish\Sic{603} may be termed an infinity factor.

Suppose \(Fx\) is a \emph{proper} Algebraical fraction, then we may write
\[Fx = \Sigma\Sigma\frac{c_{\lambda,\mu}}{(a_\mu - x)^\lambda} + \Sigma\frac{\gamma_\lambda}{x^\lambda},\]
where \(\lambda = 1, 2, \ldots\); \(\mu = 1, 2, \ldots j\) and of course any of the coefficients in either sum may be made zero, and then (using in general here and hereafter \(\text{co}_n\) to signify the coefficient of \(x^n\) in an ascending expansion of the function with which it is in regimen) we have
\[\begin{aligned} & \text{co}_{-1}\Sigma F(a_\nu e^x) \text{ [where } \nu = 1, 2, \ldots j] \\ & = \text{co}_{-1}\Sigma\Sigma\Sigma\frac{c_{\lambda,\mu}}{(a_\mu - a_\nu e^x)^\lambda} + \text{co}_{-1}\Sigma\Sigma\frac{\gamma_\lambda}{a_\nu^\lambda e^{\lambda x}} \\ & = \text{co}_{-1}\Sigma\Sigma\frac{c_{\lambda,\mu}}{(a_\mu - a_\mu e^x)^\lambda} = -\frac{c_{\lambda,\mu}}{a_\mu^\lambda}\Sic{604} = -\text{co}_0 Fx \end{aligned}\]
which proves the lemma.

Hence the coefficient of \(x^n\) in a rational function \(fx\), which is the same as \(\text{co}_0\frac{fx}{x^n}\) will be \(-\text{co}_{-1}\Sigma(r^{-n}e^{-nx}fre^x)\) or \(\text{co}_{-1}\Sigma\{r^{-n}e^{nx}f(re^{-x})\}\), [\(r\) meaning each finite-infinity root of \(fx\) taken in turn], provided only that \(\frac{fx}{x^n}\) is a proper algebraical function, that is, provided that \(n\) is greater than the degree of \(f(x)\).

As for instance, if the degree of the fraction is zero, the theorem will not give the constant, but will give every coefficient of positive powers in the \NFolio{S3}{607}ascending expansion of \(fx\), and if it is negative, the theorem will give all but the coefficients of negative powers.

This theorem, as observed by Prof. Cayley, \emph{Phil. Trans.}, 1856, p. 139, may be obtained “from the known theorem,” that if \(fx\) be resolved into simple partial fractions, the sum of those which have any power of \(a - x\) in their denominator will be the residue of
\[\frac{f(a + \zeta)}{x - a - \zeta}\FnM{en338}.\]\FnT{en338}{In his \emph{Cours d'Algèbre}, Edition 1877, Vol. \textsc{i}. pp. 497--499, M. Serret obtains the same result under the form of the value (for \(\zeta =\) zero) of \[\frac{1}{\pi(m - 1)}\left[\left(\frac{d}{d\zeta}\right)^{m-1}\frac{\zeta^mf(a + \zeta)}{x - a - \zeta}\right],\] where \(m\) is the degree to which \((x - a)\) rises in the denominator of \(fx\).}

Prof. Cayley quotes as “a theorem of Cauchy's and Jacobi's, that the coefficient of \(\frac{1}{z}\) in \(Fz =\) coefficient of \(\frac{1}{t}\) in \(\psi'tF\psi t\).”

This is obviously not true in general, for we might take \(Fz = \frac{1}{z}\) and \(\psi t = a + t\) or \(t^2\) and the alleged equality would not exist. It is, however, true whenever \(\psi t\) is of the form \(at + bt^2 +\) etc., as may be proved instantaneously by supposing \(Fz\) resolved into partial fractions, and making \(z = \psi t\), so that \(\int dz\,Fz = \int dt\,\psi'tF\psi t\), and observing that if the expansion of \(\psi'tF\psi t\) contains \(\frac{k}{t}\), that of \(\int dz\,Fz\Sic{605}\) must contain \(\frac{k}{z}\), since otherwise when this integral is expressed as a function of \(t\), it would not contain (as it is bound to do) the term \(k \log t\). The theorem so limited is sufficient for the purpose in view, since on writing, in place of \(\zeta\), \(-a(1 - e^{-t})\) we see that the residue of \(\frac{f(a + \zeta)}{x - a - \zeta}\) is the same as the residue of \(\frac{f(ae^{-t})}{(1 - ae^{-t}x)}\Sic{606}\), and consequently the coefficient of \(x^n\) in so far as it depends on the infinity root \(a\), will be the residue of \((a^{-n}e^{nt})f(ae^{-t})\) as has been shown above to be the case. It may, possibly, be thought somewhat surprising that those familiar with the known theorem referred to and the general principle of transformation of residues should not have recognized, previous to the divulgation of my theorem, that the two things put together were competent to give a complete solution of the much ventilated problem of simple denumeration. But, perhaps, even supposing the mental conjunction of the two facts to have taken place, there would still have been needed an act of imagination (such as Kant justly remarks is at the bottom of every advance in geometry, where in reality the proof lies in the construction\Fn{Take as an example the theorem that the sum of the three angles of a triangle is equal to two right-angles: as soon as by a stroke of the imagination a line is conceived as drawn from one angle parallel to the opposite side, the truth of the proposition becomes virtually self-evident.}) to have led to the choice of the particular transformation \NFolio{S3}{608}employed in this case, and to have entailed the consequences that are implied in it\Fn{Thus, for example, the supposed investigator might have chosen to write \(\sin t\) or \(\log(1 + t)\) in lieu of \(1 - e^t\) and the theorem thereby obtained would have been perfectly valid, but of little if any use, and the great bulk of transformations would certainly be of no use whatever; indeed, it is safe to say that the substitution practised, namely, that of \(1 - e^{\lambda t}\) [\(\lambda\) being taken at will] is the only one that would lead to a practical solution of the question.}.

In applying this theorem to finding the value of the denumerant to the equation \(ax + by + \ldots + lt = n\), which I denote by \(\frac{n}{a, b, \ldots l,}\) and is the same thing as the coefficient of \(x^n\) in the expansion of the rational fraction
\[\frac{1}{(1 - x^a)(1 - x^b) \ldots (1 - x^l)}\]
or more generally to finding the value of the denumerant
\[\frac{n}{a_1, a_2, \ldots a_\alpha, b_1, b_2, \ldots b_\beta, \ldots l_1, l_2, \ldots l_\lambda,}\]
(where each letter has a fixed value independent of its subindex), that is, the coefficient of \(x^n\) in the development of \(\frac{1}{(1 - x^a)^\alpha(1 - x^b)^\beta \ldots (1 - x^l)^\lambda}\), say \(Fx\), the first thing to be done is to determine and arrange in convenient groups the infinity roots of these functions. To effect this we have only to write down all the divisors of the set of numbers \(a\), \(b\), \(\ldots\) \(l\), that is, all the integers which divide one or more of those numbers, say \(\delta_1\), \(\delta_2\), \(\ldots\) \(\delta_\mu\). These divisors necessarily include the indices \(a\), \(b\), \(\ldots\) \(l\) and \emph{unity,} which latter we may suppose to be \(\delta_1\).

Giving then \(i\) every value from \(1\) to \(\mu\), the primitive \(\delta_i\)th roots of unity will obviously be the infinity roots required, and we may separate the required function of \(n\) into \(\mu\) distinct portions or waves, as I term them, where supposing \(\nu_1\), \(\nu_2\), \(\ldots\) \(\nu_{\phi(\delta_i)}\)\Sic{607} [\(\phi(\delta_i)\) being the \emph{totient} of \(\delta_i\), that is, the number of integers less than \(\delta_i\) and prime to it] to be the primitive \(\delta_i\)th roots of unity, the \(i\)th period or wave, say \(W_i\), will be equal to the residue of
\[\Sigma r_q^{-n}e^{nt}F(r_qe^{-t}) \quad [q = 1, 2, \ldots, (\phi\delta_i)].\]

Since every primitive root \(r_q\) is either equal to or is mated with its reciprocal, the above expression may be replaced by the somewhat more convenient one \(\Sigma(r_q^ne^{nt})F(r_q^{-1}e^t\Sic{608})\).

This again admits of a very important transformation, namely, we may write \(\nu = n + \frac{1}{2}(\alpha a + \beta b + \ldots + \lambda l)\) and then
\[W_i = \text{co}_{-1}\Sigma\frac{r_q^\nu e^{\nu t}}{P(r_q^{\frac{a}{2}}e^{\frac{at}{2}} - r_q^{-\frac{a}{2}}e^{-\frac{at}{2}})^\alpha}\] \NFolio{S3}{609}(where \(P\) is used to signify that the product is to be taken of terms of like form to the one which is in regimen with it).

From this it follows that every wave \(W_i\) expressed as a function of \(\nu\), when \(\nu\) is changed into \(-\nu\), becomes \((-)^{\alpha+\beta+\ldots+\lambda-1}W_i\), that is, retains its value absolutely or else merely changes its algebraic sign. To prove this it may be observed that whatever the index of the wave the above sum may be replaced by
\[\frac{1}{2}\text{co}_{-1}\Sigma\left\{\frac{r_q^{\nu}e^{\nu t}}{P(r_q^{\frac{a}{2}}e^{\frac{at}{2}}-r_q^{-\frac{a}{2}}e^{-\frac{at}{2}})^{\alpha}}+\frac{r_q^{-\nu}e^{\nu t}}{P(r_q^{-\frac{a}{2}}e^{\frac{at}{2}}-r_q^{\frac{a}{2}}e^{-\frac{at}{2}})^{\alpha}}\right\}.\]
This is a consequence of \(r\) being either identical with \(\frac{1}{r}\) as is the case for \(W_1\) and \(W_2\), or else being mated with it as belonging to the same group of primitive roots of unity.

Hence \(r_q\) may be changed into \(r_q^{-1}\), and the expression to be residuated will undergo no change.

Again, if \(t\) is changed into \(-t\), the residue changes its sign, and finally if \(r_q\), \(t\), and \(\nu\) are simultaneously changed into \(r_q^{-1}\), \(-t\), \(-\nu\) the expression to be residuated remains unaltered, except that it takes up a factor \((-)^{\Sigma\alpha}\). Consequently the effect of changing \(\nu\) into \(-\nu\), leaving everything else unaltered, will be to introduce the factor \((-)^{\Sigma\alpha-1}\); and this being true of every portion of the value of \(\frac{n}{a\ldots, b\ldots, l\ldots,}\) it follows that when that denumerant is expressed under the form \(F\nu\), where \(\nu=n+\frac{1}{2}\Sigma\alpha a\), \(F(-\nu)=(-)^{-1+\Sigma\alpha}F(\nu)\).

There is consequently an enormous advantage gained, as well in the abbreviation of the calculations as in the conciseness of the result, by putting such a denumerant under the form of a function of the \emph{augmented} argument \(\nu\) instead of the original argument \(n\); when so expressed I speak of the denumerant being in its canonical form.

In future, for greater simplicity, I shall disuse the indices \(\alpha\), \(\beta\ldots\) it being understood (unless the contrary is stated) that any of the indices \(a\), \(b\), \(c\ldots\) in the denominator of the denumerant \(\frac{n}{a, b, c, \ldots l,}\) or in its generating function \(\frac{1}{(1-x^a)(1-x^b)\ldots(1-x^l)}\) may be made equal to one another.

It is perhaps not unworthy of notice that the denumerant \(\frac{n}{a, b, \ldots, l,}\) may be expressed as the residue of a double sum without knowing the divisors of the indices. For it is obvious that we may express it as the sum of an infinite number of waves whose indices take in all values from unity up to infinity (since all those whose indices are non-divisors will be equal to zero)\Fn{By a process, so to say, of \emph{natural selection.}}, \NFolio{S3}{610}and consequently as the residue of a sum of quantities obtained by substituting for \(r\) in the expression
\[\frac{r^{\nu}e^{\nu x}}{P(r^{\frac{a}{2}}e^{\frac{x}{2}}-r^{-\frac{a}{2}}e^{-\frac{x}{2}})}\Sic{609},\]
every primitive root of unity of every order up to the \(\omega\)th inclusive, where \(\omega\) is any number not less than the greatest of the quantities \(a\), and therefore, if we please, equal to \(\Sigma a\), which saves the necessity of distinguishing the relative magnitudes of the several quantities \(a\) (\(\omega\) it should be noticed must not be taken infinity, because that would render the sum to be residuated infinite). Thus then we see that the denumerant \(\frac{n}{a, b, \ldots, l,}\) is the residue of
\[\Sigma\frac{e^{(t+2\pi ik)\nu}}{P\left\{e^{a\left(\frac{t}{2}+\pi ik\right)}-e^{-a\left(\frac{t}{2}+\pi ik\right)}\right\}},\]
where \(k\) represents every distinct quantity expressible by a proper fraction whose denominator is equal to or less than \(\Sigma a\)\Fn{The number of terms in this sum will be the sum of the totients of all the numbers up to the limit, an empirical expression for which (if my memory is not in fault) has been recently investigated by Mr Merrifield.}.

The result previously found concerning the relation of \(F\nu\) to \(F-\nu\) is in accordance with the observation due, I believe, to Jacobi, that if \(\phi n\), \(\psi n\) be the coefficients of \(x^n\) [\(n\) positive or negative] in the ascending and descending expansions of a proper rational fraction, then \(\psi n=-\phi n\). For, in the particular fraction we are considering, it is obvious that calling the number of the factors (our former \(\alpha+\beta+\ldots+\lambda\)) \(i\) and \(a+b+\ldots+l=s\), we shall have
\[\psi(-n-s)=(-)^i\phi n.\]
Therefore \(\phi n=(-)^{i-1}\phi(-n-s)\) by Jacobi's observation.

If then \(\nu=n+\frac{s}{2}\) and \(\phi n=F\nu\) so that \(\phi(-n-s)=F\left(-n-\frac{s}{2}\right)=F(-\nu)\) we shall have \(F\nu=(-)^{i-1}F(-\nu)\), as already shown.

It is also a part of the same observation and shown in the same way that \(\phi n\), used in the same sense as above, is zero for all values of negative \(n\) between \emph{zero} and the \emph{degree} of the fraction (\emph{exclusive}); hence \(F(\pm\nu)\) is zero for all values of \(\nu\) from 0 to \(\frac{s}{2}-1\) inclusive if \(s\) be even, and from \(\frac{1}{2}\) to \(\frac{s}{2}-1\) inclusive if \(s\) be odd\Fn{In order not to break up the text, the footnote (which ought to come here) regarding the two statements above, as to the coefficient-functions of any proper fraction, is transferred to the last page of this Excursus.}.

This fact alone is sufficient to give exactly the number of homogeneous equations required to determine (to a numerical factor près) the algebraico-exponential \NFolio{S3}{611}form \(F(\nu)\), that is, the effective\Fn{I say \emph{effective} because it will presently be seen that in a certain case one of the trivial zero values will be ineffective, that is, will only lead to an identity and not to an equation between the coefficients in question.} \emph{trivial} zero values of \(F(\nu)\) are exactly equal in number to the number of terms which that form contains, as I will proceed to show.

The number of the indices \(a\), \(b\), \(c\), \(\ldots\) in which any divisor is contained may be termed its frequency in respect to those numbers, and it is a very simple arithmetical fact that if the totient of every divisor of a set of given numbers be multiplied by its frequency in respect to the set, the sum of the products so obtained will be equal to the sum of the given numbers. When the set reduces to a single term this theorem becomes the familiar one, that any number is equal to the sum of the totients of all its several divisors, and from this to the general case there is but a step, for we may suppose the set of numbers written out in a line, and under every one of them which contains a divisor \(j\) the totient of \(j\) to be written, and every value from 1 upwards as far as the highest number of the set to be given to \(j\). The rectangle (partly filled with totients and partly vacant) so formed, read off in columns, will, by the preceding case, give the sum of the set of numbers, and read off in lines, the sum of the products of each divisor by its frequency.

Let us now inquire into the number of the terms contained in the several waves. \(W_1\), which always exists, will be the coefficient of \(\frac{1}{t}\) in \(\frac{e^{\nu t}}{P(e^{\frac{at}{2}}-e^{-\frac{at}{2}})}\), and therefore (always supposing the number of indices \(a\) to be \(i\)) will be the coefficient of \(t^{i-1}\) in the product of \(\left(1+\nu t+\nu^2\frac{t^2}{1.2}+\ldots\right)\) into the ascending development of \(\frac{1}{P\left(\frac{e^{\frac{at}{2}}-e^{-\frac{at}{2}}}{t}\right)}\), and will therefore be a function of \(\nu\) consisting of multiples of \(\nu^{i-1}\), \(\nu^{i-3}\), \(\ldots\) until a multiple of \(\nu\) or a constant is reached, and therefore containing \(E\frac{i+1}{2}\) terms, the first of which it may be well to notice (using \(a_1\), \(a_2\ldots a_i\) in lieu of \(a\), \(b\), \(\ldots l\) as the indices) will obviously always be \(\frac{1}{\Pi(i-1)a_1.a_2.\ldots a_i}\)\Fn{The highest power of \(\nu\) in any other wave (which is its frequency diminished by unity) will \emph{in general be} less than \(i-1\), and consequently the sign of the terms in the development of any rational fraction beyond a certain point must be unvarying, and the development from that point omni-positive or omni-negative, according as the numerator, on substituting unity for the variable, is positive or negative. The case of exception is when all the indices have a common numerant\Sic{610}, say \(\delta\), for then the frequency of \(\delta\) will be the same as of unity, and \(W_{\delta}\) be of the same degree as \(W_1\) in \(\nu\), so that the reason for uniformity of sign (at a sufficient distance from the origin) no longer subsists. This is the proof referred to at p. \EdPage{\Pp{S3-600}{600}}, in what precedes. \NPar It is worth while imprinting on the memory the rule that the asymptotic value of \[\frac{n}{a_1, a_2, \ldots a_i,}\div n^{i-1}\text{ is }\frac{1}{\{1.2.3\ldots(i-1)\}a_1.a_2\ldots a_i},\] which ought, I imagine, to be susceptible of some simple proof or illustration by the method of nodes or cross-gratings, such as employed by Eisenstein to prove the law of reciprocity for quadratic residues, and by myself (\emph{Johns Hopkins Circulars}, Nos. 13 and 14, pp. 179, 180, 209) to demonstrate the impossibility of the existence of trebly periodic functions.}.

In like manner it will be obvious that for \(W_2\) the degree of \(\nu\) will be the frequency of 2 diminished by a unit, and the form of \(W_2\) will be \((-)^n\) into a polynomial function of \(\nu\) of that degree.

\NFolio{S3}{612}Again, any other wave \(W_i\) of frequency \(f_i\) will consist of a set of products of polynomial functions of \(\nu\) of the degree \(f_i-1\) each multiplied by a sum of exponential quantities consisting of pairs of the form \(c\Sigma(\rho^{\nu+\delta}+\rho^{\nu-\delta})\) or \(c\Sigma(\rho^{\nu+\delta}-\rho^{\nu-\delta})\) according as \(i-f_i\) is even or odd, where \(\delta\) will be half the number of primitive \(i\)th roots of unity, say \(\frac{\tau(i)}{2}\), where the numerator is the totient of \(i\).

Hence the total number of constants to be determined in the algebraico-exponential function representing \(\frac{n}{a_1, a_2, \ldots a_i}\) will be
\[E\frac{f_1+1}{2}+E\frac{f_2+1}{2}+\Sigma\frac{\phi\lambda f_{\lambda}}{2}\quad [\lambda=3, 4, \ldots\infty].\]

(1) Suppose that \(f_1\) and \(f_2\) are not both even.

Then remembering that \(\frac{f_1}{2}+\frac{f_2}{2}+\frac{f_3.\tau_3}{2}+\frac{f_4.\tau_4}{2}+\ldots=\frac{s}{2}\), the antecedent expression \(=E\left(\frac{s}{2}+1\right)\), for when \(f_1\), \(f_2\) are both odd, the two first terms on the left-hand side of this equation exceed the corresponding ones in the equation above it by \(\frac{1}{2}\), \(\frac{1}{2}\) respectively, and \(E\left(\frac{s}{2}+1\right)\) will exceed \(\frac{s}{2}\) by unity (because \(f_1-f_2\) the number of the odd elements in the sum of all of them being even, \(s\) is even). And if \(f_1\), \(f_2\) are one odd and the other even, the right as well as the left-hand side of each equation will be increased \(\frac{1}{2}\), for \(s\) will be now odd.

(2) Suppose that \(f_1\), \(f_2\) are both even, then
\[E\frac{f_1+1}{2}+E\frac{f_2+1}{2}+\frac{f_3\tau(3)}{2}+\ldots=\frac{f_1}{2}+\frac{f_2}{2}+\frac{f_3\tau(3)}{2}+\ldots=\frac{s}{2}.\]
Hence the number of constants to be determined is \(1+E\frac{s}{2}\), except when \(f_1\), \(f_2\) are both even, in which case it is \(\frac{s}{2}\).

\NFolio{S3}{613}On the first supposition the trivial values of \(\nu\) which make \(F(\nu)\) zero are \(0,\penalty300  1,\penalty300  2,\penalty300  \ldots\frac{s}{2}-1\) when \(s\) is even, and \(\frac{1}{2}, \frac{3}{2}, \ldots\left(\frac{s}{2}-1\right)\) when \(s\) is odd, the number of such being \(E\left(\frac{s}{2}\right)\) in either case, and there will be \(E\left(\frac{s}{2}\right)\) homogeneous equations for finding the ratios of \(E\left(\frac{s}{2}\right)+1\) coefficients, which is exactly the right number.

On the second supposition, that is, when \(f_1\), \(f_2\) are both even, the number of the trivial values in question will be \(\frac{s}{2}\), the same as the number of the coefficients, so that at first sight there would appear to be one superfluous equation---such, however, is not really the case---because the value 0 attributed to \(\nu\) will lead not to a homogeneous equation between the coefficients but to the identity \(0=0\). For evidently \(W_1\), \(W_2\) becoming odd functions of \(\nu\), will vanish when \(\nu=0\), and every other wave will also vanish; for when \(\nu=0\) it will consist exclusively of pairs of terms of the form \(c(\rho^{\delta}-\rho^{-\delta})\) (because by hypothesis \(f_1\) the number of the elements is even), and since \(\rho\) and \(\frac{1}{\rho}\) may be interchanged, it follows that the sum of such pairs must be zero. Hence whatever the relation of the number of odd and the number of even elements to the modulus 2, there will be just as many homogeneous equations as are required for determining the ratios of the coefficients in the form which expresses the denumerant. The absolute values of the coefficients may be found by writing \(F\left(\frac{s}{2}\right)=\) coefficient of \(x^0\) in the generating function \(=1\), or by virtue of the observation made above, that the leading coefficient in \(W_1\) for the elements \(a_1\), \(a_2\), \(\ldots a_i\) is \(\frac{1}{\pi(i-1)a_1, a_2, \ldots a_i}\Sic{611}\).

When the denumerant is regarded as a function of \(n\) and not of \(\nu\), it is obvious \emph{à priori} that being a particular integral of an equation in finite differences of the order \(s\), its coefficients must be determinable in relative magnitude by the knowledge of \((s-1)\) values of the variable for which it vanishes, and this is almost but not quite sufficient in itself to establish the preceding result regarding the canonical form.

I will illustrate this method presently by one or two easy examples, but previously it will, I think, be desirable to give greater precision and uniformity to the nomenclature of simple denumerants.

If any such be denoted by \(\frac{n}{a, b, \ldots l}\), (I have sometimes here or elsewhere referred to \(n\) as the numerator or denumerator or partible number, and to \(a\), \(b\), \(\ldots l\), variously as the denominators or as the indices or as the elements of the denumerant), in future I shall call \(n\) the componend, and \(a\), \(b\), \(\ldots l\) the components of the denumerant.

\NFolio{S3}{614}A denumerant with a single component as \(\frac{n}{a,}\) which I call an elementary denumerant, deserves special attention, for it will presently be seen that every given simple denumerant is expressible as a sum of powers of its componend multiplied respectively by linear functions of elementary denumerants whose several components are the divisors of the components of the given one.

The elementary denumerant \(\frac{n}{a,}\) being the number of solutions in positive integers of the equation \(ax=n\), is obviously 1 or 0 according as \(n\) does or does not contain \(a\). But we may also regard \(\frac{n}{a,}\) as an analytical function and define it as the mean of the \(a\) values of \(\rho^n\) where \(\rho\) is any root of the equation \(\rho^a-1=0\), and so construed it will preserve a meaning even when \(n\) is taken a negative integer, and will mean 1 or 0, provided that \(n\) be an integer of either kind, according as it does or does not contain \(a\) without a remainder. It is in this extended sense that \(\frac{n}{a,}\) or \(\frac{\nu}{a,}\) will be employed in what follows.

Supposing \(r\) to be a primitive \(i\)th root of unity, \(W_i\) will consist of a sum of powers of \(\nu\) each multiplied by the sum of quantities of the form \(cr^{n+\delta}\) (where for the moment for greater clearness of elucidation I purposely retain \(n\) instead of using its augmentative \(\nu\)). On giving \(n\) all values from \(-\delta\) to \(-\delta+i-1\) inclusive, this sum will take \(i\) successive values to be determined from the equation containing the primitive roots, say \(\epsilon_0\), \(\epsilon_1\), \(\ldots\epsilon_{i-1}\), so that its general value will be expressible under the form
\[\epsilon_0\frac{n+\delta}{i,}+\epsilon_1\frac{n+\delta-i}{i,}\Sic{612}+\ldots+\epsilon_{i-1}\frac{n+\delta-i+1}{i,}.\]

We may then replace \(n\) by \(\nu-\frac{s}{2}\), and on so doing and further replacing (where requisite) any numerator by its residue in respect to \(i\), shall obtain a sum of the form
\[\eta_0\frac{\nu}{i,}+\eta_1\frac{\nu-1}{i,}+\ldots+\eta_{i-1}\frac{\nu-i+1}{i,}\text{ when }s\text{ is even},\]
and of the form
\[\eta_0\frac{\nu-\frac{1}{2}}{i,}+\eta_1\frac{\nu-\frac{3}{2}}{i,}+\ldots+\eta_{i-1}\frac{\nu-i+\frac{1}{2}}{i,}\text{ if }s\text{ is odd}.\]

On this being done, remembering the extension given to the sense of an elementary denumerant and the theorem that the analytical value \(F\nu\) of a denumerant is equal to \(\pm F(-\nu)\), we see that in either case the above sums will be reducible to a sum of pairs of terms of the form \(\eta\left(\frac{\nu+k}{i,}\pm\frac{\nu'-k}{i,}\Sic{613}\right)\) \NFolio{S3}{615}[the same \(+\) or \(-\) sign subsisting throughout the whole series for any specified power of \(\nu\)] but subject to the exception that when \(i\) is even, two of the pairs will be replaced by single terms, multiples of \(\frac{\nu\pm\frac{i}{2}}{i,}\) and of \(\frac{\nu}{i,}\) respectively, which become zero when the negative sign is the one to be employed\Fn{The sign is positive or negative according as the number of the components less the power of \(\nu\) in question is odd or even, and it is easy also to see that the sum of all the coefficients of the elementary denumerants in the multiplier of each power of \(\nu\) will be always zero.}.

Thus taking \(i=2\), \(W_2\) takes the form \((-)^nR\nu\), that is, \(\frac{n}{2,}-\frac{n-1}{2,}\). \(W_1\) it is scarcely necessary to repeat will contain no elementary denumerants, being purely an algebraical function of the resolvent. \(W_2\) is such a function multiplied by \((-1)^n\). This multiplier is expressible under the form \(\left(\frac{n}{2,}-\frac{n\pm1}{2,}\right)\) which is always a function of \(n\) that remains unchanged when \(n\) is changed into \(-n\). But when the two denumerants are expressed as functions of \(\nu\) the case is different; if \(s\) (the sum of the components) is an even number, the above pair of terms becomes \((-)^{\frac{s}{2}}\left(\frac{\nu}{2,}-\frac{\nu\pm1}{2,}\right)\) which is unaltered by the change of \(\nu\) into \(-\nu\), but when \(s\) is odd it becomes \((-)^{\frac{s-1}{2}}\left(\frac{\nu-\frac{1}{2}}{2,}-\frac{\nu+\frac{1}{2}}{2,}\right)\) which changes its sign when \(\nu\) is changed into \(-\nu\).

Before quitting the subject of nomenclature I may just observe that it will be convenient to call denumerants, when their resolvents are the natural numbers commencing with unity, \emph{natural denumerants}, and when the natural numbers commencing with 2, curtate natural, or for greater brevity simply \emph{curtate} denumerants, the highest number reached in either case being termed the order; \(D_i\) and \(\Delta_i\) may then be used to denote natural and curtate denumerants of the order \(i\)\Fn{It is curtate denumerants which are almost exclusively required in the applications to the theory of invariants. If necessary to bring into evidence the componend we may use the more explicit notation \(\overset{n}{D}_i\), \(\overset{n}{\Delta}_i\) to signify natural and curtate denumerants of the order \(i\) with the componend \(n\). Thus we may write \(\overset{n}{D}_i-\overset{n-1}{D}_i=\overset{n}{\Delta}_i\) and \(\overset{n}{D}_i-\overset{n}{D}_{i-1}=\overset{n-1}{\Delta}_i\). \NPar It may be as well to notice that for curtate, as well as for natural denumerants, the divisors of the components are the natural numbers from unity to the order of the denumerant inclusive, so that the number of the waves for either of these sort of denumerants is equal to the order.}.

I now return to the application of the method of indeterminate coefficients to finding the value of denumerants whose components are given. This method is not practically applicable when the sum of the components is considerable, because that sum measures the number of linear equations to be solved. In the following section I shall work out in full, by the regular process, the case where the components are 2, 3, 4, 5, 6, 7, of which the result \NFolio{S3}{616}is more especially required for the purposes of the preceding section, and which has not previously been calculated. The other algebraical formulae for denumerants in their canonical form I shall give without exhibiting the work; the accuracy of most of them can be ascertained by comparison with Prof. Cayley's values of the same, exhibited as functions of the unaugmented componend in the \emph{Phil. Trans.} for 1856 and 1858.

Let us suppose 1, 2, 3 to be the components, we may write
\[\frac{n}{1, 2, 3,}=A\nu^2+B+(-)^{\nu}C+\Sigma(\rho^{\nu+1}+\rho^{\nu-1})D,\]
where
\[\rho^2+\rho+1=0, \text{ or more simply, } A\nu^2+B+(-)^{\nu}C-D\Sigma\rho^{\nu}=0.\]

Hence making \(\nu=0, 1, 2\) we have
\[\begin{aligned} B+C-2D&=0\\ A+B-C+D&=0\\ 4A+B+C+D&=0, \end{aligned}\]
so that
\[2C+3A=0\quad 3D+4A=0\quad B+\left(\frac{8}{3}-\frac{3}{2}\right)A=0,\]
or
\[A=6\sigma\quad B=-7\sigma\quad C=-9\sigma\quad D=-8\sigma;\]
and to find \(\sigma\), making \(\nu=3\), we obtain
\[(54-7+9+16)\sigma=1\quad \text{ or }\sigma=\frac{1}{72}.\]

Hence
\[\frac{n}{1, 2, 3,}=\frac{\nu^2}{12}-\frac{7}{72}-\frac{1}{8}\left(\frac{\nu}{2,}-\frac{\nu-1}{2,}\right)+\frac{1}{9}\left(2\frac{\nu}{3,}-\frac{\nu+1}{3,}-\frac{\nu-1}{3,}\right)\]
monomial denumerants being used to replace the exponential quantities \((-1)^{\nu}\); \(\Sigma\rho^{\nu}\).

The leading coefficient \(\frac{1}{12}\) it will be observed \(=\frac{1}{(1.2)(1.2.3)}\), as it ought to be by the general rule.

The maximum negative value of \(\frac{n}{1, 2, 3,}-\frac{\nu^2}{12}\) is \(\frac{7}{72}+\frac{1}{8}-\frac{1}{9}\) or \(\frac{1}{9}\), and its maximum positive value \(\frac{2}{9}+\frac{1}{8}-\frac{7}{72}\) or \(\frac{1}{4}\). Hence the value of \(\frac{n}{1, 2, 3,}\) is always the nearest integer to \(\frac{(n+3)^2}{12}\).

But by Euler's theorem of reciprocity \(\frac{n}{1, 2, 3,}\) is the number of ways of resolving \(n\) into three or less than three parts, and consequently \(\frac{n-3}{1, 2, 3,}\) is the number of ways of resolving \(n\) into exactly three parts, this therefore is always the nearest integer to \(\frac{n^2}{12}\), as first observed I believe by the late lamented Prof. De Morgan.

\NFolio{S3}{617}Take as another case the components 1, 2, 3, 4 which give \(\nu=n+5\). We may write
\[\frac{n}{1, 2, 3, 4,}=A\nu^3+B\nu+(-)^{\nu}C\nu+D\Sigma(\rho^{\nu+1}-\rho^{\nu-1})+E\Sigma(i^{\nu+1}-i^{\nu-1})\]
where \(\rho^2+\rho+1=0\), \(i^2+1=0\). Hence giving \(\nu\) the successive values 1, 2, 3, 4, (omitting \(\nu=0\), which would lead to \(0=0\)) we obtain
\[\begin{aligned} A+B-C-3D-4E&=0\\ 8A+2B+2C+3D&=0\\ 27A+3B-3C+4E&=0\\ 64A+4B+4C-3D&=0. \end{aligned}\]
Hence
\[72A+6B+6C=0, \text{ and } 36A+6B-2C=0,\]
consequently
\[2C+9A=0\quad 2B+15A=0\quad -3D+16A=0\]
or
\[A=6\sigma\quad B=-45\sigma\quad C=-27\sigma\quad D=32\sigma\quad E=-27\sigma.\]
Finally making \(\nu=5\)
\[\sigma(750-225+135+96+108)=1, \text{ or }\sigma=\frac{1}{864},\]
and
\[\begin{aligned} \frac{n}{1, 2, 3, 4,}&=\frac{1}{144}\nu^3-\frac{5}{96}\nu-\frac{1}{32}\Sic{614}\left(\frac{\nu}{2,}-\frac{\nu-1}{2,}\right)\\ &+\frac{1}{9}\left(\frac{\nu-1}{3,}-\frac{\nu+1}{3,}\Sic{615}\right)+\frac{1}{8}\left(\frac{\nu-1}{4,}-\frac{\nu-3}{4,}\right). \end{aligned}\]

The principal coefficient is \(\frac{1}{144}\) or \(\frac{1}{\Pi3.1.2.3.4}\), as it ought to be, according to the general rule, and this serves as a verification of the correctness of the whole work.

It will be found convenient to append here, instead of reserving for the following section, the analytical expression for the first wave of a general denumerant, which stands out markedly from the rest, inasmuch as it can be expressed once for all as an algebraical function of the componend and components without any regard being had to the arithmetical form of the latter.

Let \(C(\tau_1\tau_2\ldots\tau_j)\), \(H(\tau_1\tau_2\ldots\tau_j)\) or more briefly \(C_j\tau\) \(H_j\tau\) be understood to denote the perfectly well-known functions of \(\tau_1\), \(\tau_2\), \(\ldots\tau_j\) which represent the elementary symmetric function and the sum of the homogeneous products of the \(j\)th order of those quantities of which \(\tau_q\) represents the sum of the \(q\)th powers, so that, for example, \(C_2\tau\), \(H_2\tau\) will serve to denote \(\frac{\tau_1^2-\tau_2}{2}\), \(\frac{\tau_1^2+\tau_2}{2}\) respectively, upon which supposition we may write
\[e^{\tau_1t+\tau_2\frac{t^2}{2}+\tau_3\frac{t^3}{3}+\ldots}=1+\tau_1t+\frac{\tau_1^2+\tau_2}{2}t^2+\ldots+H_q\tau t^q+\ldots\]
Also let it be observed preliminarily that as a direct inference from Maclaurin's theorem, if \(\phi\) represent any function of \(x\) but does not contain \(\nu\),
\[\text{co}_je^{\nu x+\phi}=\text{co}_je^{\phi}+\text{co}_{j-1}e^{\phi}\nu+\text{co}_{j-2}e^{\phi}\frac{\nu^2}{1.2}+\ldots\] \NFolio{S3}{618}Furthermore for greater brevity let us agree to express the \(W_1\) for \(j\) components \(a_1\), \(a_2\), \ldots, \(a_j\) under the form \(W_{1,j}\), and write it equal to \(\frac{V_j}{\pi_j}\) where \(\pi_j\) indicates the product of the \(j\) components.

We may then write
\[V_j = \pi_j \text{co}_{-1} \frac{e^{\nu x}}{P(e^{a\frac{x}{2}} - e^{-a\frac{x}{2}})}.\]
Now from the known expression for \(\log\sin\theta\), we may write
\[\log(e^{\frac{\theta}{2}} - e^{-\frac{\theta}{2}}) = \log\theta + \beta_1\theta^2 - \beta_2\theta^4 + \ldots \pm \beta_q\theta^{2q} + \ldots\]
where
\[\beta_q = \frac{1}{\Pi 2q}.\frac{B_{2q-1}}{2q}.\]

Hence
\[V_j = \text{co}_{j-1}e^{\nu x-2\tau_1\frac{x^2}{2}+2\tau_2\frac{x^4}{4}-2\tau_3\frac{x^6}{6} \ldots}\]
where \(2\tau_q = \frac{B_{2q-1}}{\Pi 2q}\sigma_{2q}\) and the latter factor indicates the sum of the \(2q\)th powers of the components.

Hence writing \(x^2=t\) we have \(V_j = \text{co}_{j-1}e^{\nu x-\tau_1t+\tau_2\frac{t^2}{2}-\tau_3\frac{t^3}{3} \cdots}\) and consequently making \(T = -\tau_1t + \tau_2\frac{t^2}{2} - \tau_3\frac{t^3}{3} \ldots\Sic{616}\)
\[\begin{aligned} V_j &= \text{co}_{j-1}T + \text{co}_{j-2}T.\nu + \text{co}_{j-3}T.\frac{\nu^2}{1.2} + \text{co}_{j-4}T.\frac{\nu^3}{1.2.3} \ldots \\ &= \frac{\nu^{j-1}}{\Pi(j-1)} - H_1\tau\frac{\nu^{j-3}}{\Pi(j-3)} + H_2\tau\frac{\nu^{j-3}}{\Pi(j-3)}\Sic{617} \ldots \end{aligned}\]
the series ending with \(\nu\) or with a constant according as \(j\) is even or odd.

Thus
\[\begin{aligned} V_2 &= \nu, \\ V_3 &= \frac{\nu^2}{2} - H_1(\tau), \\ V_4 &= \frac{\nu^3}{6} - H_1(\tau)\nu, \\ V_5 &= \frac{\nu^4}{24} - H_1(\tau)\frac{\nu^2}{2} + H_2(\tau), \\ V_6 &= \frac{\nu^5}{120} - H_1(\tau)\frac{\nu^3}{6} + H_2(\tau)\nu, \text{ and so on,} \end{aligned}\]
each \(V\) being an integral with respect to \(\nu\) of the one which precedes it.

Substituting for each \(\tau\) its value in terms of the Bernouillian numbers \(B\) and the \(\sigma\)'s, and giving the former their arithmetical values we shall obtain
\NFolio{S3}{619}\[\begin{aligned} V_2&=\nu,\\ V_3&=\frac{\nu^2}{2}-\frac{\sigma_2}{24},\\ V_4&=\frac{\nu^3}{6}-\frac{\sigma_2}{24}\nu,\\ V_5&=\frac{\nu^4}{24}-\frac{\sigma_2}{48}\nu^2+\left(\frac{\sigma_2^2}{1152}+\frac{\sigma_4}{2880}\right),\\ V_6&=\frac{\nu^5}{120}-\frac{\sigma_2}{144}\nu^3+\left(\frac{\sigma_2^2}{1152}+\frac{\sigma_4}{2880}\right)\nu,\\ V_7&=\frac{\nu^6}{720}-\frac{\sigma_2}{576}\nu^4+\left(\frac{\sigma_2^2}{2304}+\frac{\sigma_4}{5160}\Sic{618}\right)\nu^2-\left(\frac{\sigma_2^3}{82944}+\frac{\sigma_2\sigma_4}{103680}+\frac{\sigma_6}{181440}\right),\\ V_8&=\int_{\gamma}^{0}d\nu V\Sic{619}, \text{ and so on}. \end{aligned}\]

Such are the expressions for \(V\) best adapted for actual use, since it is desirable to express \(W_{1,j}\), that is, \(\frac{V_j}{a_1.a_2\ldots a_j}\) explicitly in terms of powers of \(\nu\); but there is another somewhat noteworthy form which can be given to the \(V\) with an even subindex as follows:

It is obvious that
\[V_{2k}=\text{co}_{-1}\frac{\frac{1}{2}(e^{\nu x}-e^{-\nu x})+\frac{1}{2}(e^{\nu x}+e^{-\nu x})}{P(e^{\frac{a}{2}x}-e^{-\frac{a}{2}x})}=\text{co}_{-1}\frac{\frac{1}{2}(e^{\nu x}-e^{-\nu x})}{P(e^{\frac{a}{2}x}-e^{-\frac{a}{2}x})}\]
for the neglected part of the numerator will contribute nothing to the residue\Fn{For \(V_{2k}\) the \emph{effective} numerator of the residuand is a \emph{sine} form, and may be subjected to the same treatment as its fellows in the denominator. The case is different with \(V_{2k-1}\), for which the effective numerator of the residuand is a \emph{cosine} form. But we may write \[V_{2k-1}=\frac{d}{d\nu}V_{2k}=C_{k-1}U+\nu\delta C_{k-1}U,\] and if we turn to account the fact that in \(C_{k-1}U\) along with \((2\nu)^2\), \((2\nu)^4\), \(\ldots(2\nu)^q\Sic{620}\ldots\) are associated \(-s_2\), \(-s_4\), \(\ldots-s_{2q}\ldots\) and choose to write \(-\nu^{2q}\frac{d}{ds_{2q}}=\Delta^q\), it will be found that the above expression may be transformed so as to give the symbolical equation (more curious perhaps than useful) \(V_{2k-1}=\left(\frac{1+\Delta}{1-\Delta}\right)^2C_{k-1}U\), whereas as previously found \(V_{2k}=\nu C_{k-1}U\).}.

We may now calculate the logarithm of the entire quantity to be residuated instead of merely the denominator, and take the residue of its exponential \(\nu\); on so doing it will be obvious on reflection that we shall obtain the product of \(\nu\) into a quantity of the very same form as the constant term in \(V_{2k-1}\), when instead of \(\sigma_{2q}\) in the value of \(\tau_q\) we substitute \(-(2n\Sic{621})^{2q}+\sigma_{2q}\). If then we write \(2U_q=\frac{B_{2q-1}}{\Pi2q}\{(2n\Sic{622})^{2q}-\sigma_{2q}\}\) it is easy to see that we shall have \(V_{2k}=\nu C_{k-1}(U)\).

\NFolio{S3}{620}Thus, for example, suppose \(2k=6\), we may write \(V_6\) under the form
\[\nu\left\{\frac{(4\nu^2-s_2)^2}{1152}-\frac{(16\nu^4-s_4)}{2880}\right\}\]
to verify which it will be observed that
\[\frac{16}{1152}-\frac{16}{2880}=\frac{1}{72}-\frac{1}{180}=\frac{1}{120}\text{ and }\frac{8}{1152}=\frac{1}{144},\]
so that
\[V_6=\frac{\nu^5}{120}-\frac{s_2}{144}\nu^3+\left(\frac{s_2^2}{1152}+\frac{s_4}{2880}\right)\nu, \text{ as previously found}.\]

Before having done with this outline it may be well to call attention to the circumstance that the distribution of the infinity-roots into groups determined by the divisors of the components is not in all cases the best mode of grouping to adopt.

Thus suppose that the components (\(a_1\), \(a_2\), \(\ldots a_i\)) are all prime relatively to each other, it will in such case be most expeditious, after taking out the algebraical part \(W_1\), to separate what remains into \(i\) portions, referring respectively to \emph{all} the non-unity \(a_1\)th, \(a_2\)th, \(\ldots a_i\)th roots of unity\Fn{This is tantamount to blending into one all the waves corresponding to the non-unity divisors of each component.}.

This view enables us to give a concise answer to a question of some interest, namely, as to what is the number of solutions of the inequality
\[a_1x_1+a_2x_2+\ldots+a_ix_i<\mu(a_1a_2\ldots a_i),\]
say \(\mu\pi_i\), where \(\mu\) is any positive integer and the coefficients are relatively prime each to each.

Certainly this number is no other than the denumerant \(\frac{\mu\pi_i}{1, a_1, a_2, \ldots a_i}\) which might be calculated by the general formula, but would give a result neither concise nor elegant; we may on the other hand regard it as a sum of denumerants, say \(\Sigma\frac{\mu\pi_i-\delta}{a_1, a_2, \ldots a_i}\), where \(\delta\) takes all values from 0 to \(\mu\pi_i-1\). Now each such denumerant will consist of a purely algebraical and a purely periodical part, and it is very easy to see according to the view just indicated that the sum of all the latter will be zero. Hence the number required will be
\[\Sigma^0_{\mu\pi_i-1}\frac{V_1}{\pi_i}\Sic{623}.\]

I may illustrate this by the very simplest imaginable case, where there are but two components \(p\), \(q\) and the number required is that of the solutions in integers of the inequality \(px+qy<pq\) where \(p\) and \(q\) are relative primes.

Calling \(pq=n\), the rule laid down will give for the number sought
\[\Sigma_0^{n-1}\frac{\nu}{n}, \text{ that is, }\Sigma_0^{n-1}\frac{n+\frac{p+q}{2}}{n}=\frac{pq-p-q-1}{2}\Sic{624}.\]

\NFolio{S3}{621}This result admits of a somewhat \emph{piquant} verification. The number of integers less than \(pq\) and containing neither \(p\) nor \(q\) is \((p-1)(q-1)\), and if every two of these which are supplementary to one another (I mean whose sum is \(pq\)) be made into a pair, it is an easily demonstrable, but by no means an unimportant fact, that one of the pair will be a compound and the other a non-compound of \(p\) and \(q\). Hence the total number of non-compounds is \(\frac{1}{2}(p-1)(q-1)\), and therefore the total number of solutions of \(px+qy<pq\) will be the remainder when the above is subtracted from \(pq\), that is, \(\frac{1}{2}(pq+p+q-1)\) as previously determined.

I will embrace this opportunity of noticing a correction that should be made to the long footnote in Section 3 given in the preceding number of the \emph{Journal.} In lieu of the words in the last paragraph of that note following the word \emph{products}, line 3 and preceding the word \emph{set}, line 8, read as follows:

\emph{Of the form \(b^xQ^yR^zS^tT^u\) such that no one of them could be (a power of one or) a product of powers of any of the others. If then it could be shown that there exists in the succession a set of quintuplets \(x\), \(y\), \(z\), \(t\), \(u\), such that the quotient system of every other quintuplet in the succession is intermediate to the quotient system of that}

It may also be as well to notice here that the method of expressing in terms of ordinary space the intermediateness of a quadruplet, a triplet or a couplet, to four, three or two other such respective multiplets, may be profitably simplified by the use of quadriplanar, trilinear and bi-punctual coordinates, in flat spaces of three, two and one dimension respectively; for we may then without having recourse to quotient-systems regard each element of the multiplet as a coordinate of its representative point, inasmuch as the affection concerned being one relative exclusively to the inwardness or outwardness of a point in regard to a closed environment, obviously remains unchanged by projection.

\emph{What follows is the footnote referred to at foot of page} \EdPage{\Pp{S3-610}{610}} \emph{where it was meant to be inserted.}

Each of the two statements regarding the coefficient-functions becomes next to self-evident when the coefficient of \(x^n\) in the reciprocal of \((1-\alpha x)(1-\beta x)\ldots(1-\lambda x)\) is put under the form of a sum of terms similar to \(\alpha^n\div\left(1-\frac{\beta}{\alpha}\right)\left(1-\frac{\gamma}{\alpha}\right)\ldots\left(1-\frac{\lambda}{\alpha}\right)\) interpreted (when necessary) as meaning the function of (\(n\); \(\alpha\), \(\beta\ldots\lambda\)) indefinitely near to the value of what such sum becomes when any equal elements are made to undergo arbitrary infinitesimal variations. Jacobi's proof of the theorem, I rather think, is got by proving it directly for each of the simple partial fractions into which any given proper fraction may be supposed to have been resolved.

A third method is to form the equation between \(u_n\), \(u_{n-1}\), \(\ldots u_{n+j-1}\Sic{625}\), and between
\[v_{-n}, v_{-n-1}, \ldots v_{-n-j-1}\] \NFolio{S3}{622}[\(u_n\) being the general coefficient in the ascending and \(v_{-n}\) in the descending development of \(1\div R(x)\)]; the two equations become identical on changing \(u\) and \(n\) into \(v\) and \(-n\), and \(j-1\) homogeneous equations which help to determine the constants will be the same in both, namely, those got by making \(n=-1, -2, \ldots-(j-1)\), consequently the two particular integrals \(u_n\), \(v_n\) can differ only by a factor independent of \(n\); if we write then \(u_n:v_n::P:Q\) and call the first and last coefficients in the denominator \(A\) and \(L\), and pay attention to the fact that \(u_n\), \(v_n\) can only become infinite when \(A\), \(L\) vanish, and also to the indifference of the relation of \(R\) regarded as a quantic in \(x\) and 1 to the two sorts of development, it is plain to see that \(P:Q::A^{\mu}:\pm L^{\mu}\), but the \(x\)-weight of \(u_n\) is \(n\) and of \(v_{-n}\) is \(-n\); hence \(\mu=0\) and \(u_n:v_n\) is independent, not only of \(n\) but of the coefficients in \(R\), and to determine its value we may make \(R=x^{j-1}-x^j\), which gives at once \(u_n=-v_n\). This being true for all values of \(n\), it is obvious that the relation will continue to subsist, when instead of unity any polynomial function of \(x\) of lower degree than that of the denominator (see below) is taken for the numerator.

Moreover, if the degree of the numerator be \(j-\delta\), \(u_q\) and \(v_q\) will be seen (from what goes before) to vanish for every value of \(q\) common to the series
\[-1, -2, \ldots-(j-1):0, -1, \ldots-(j-2):\ldots:(j-\delta-1), (j-\delta-2), \ldots-(\delta-1),\]
namely, for the values \(-1\), \(-2\), \(\ldots-(\delta-1)\) or in other words either coefficient-function of the index of any power of the variable which appears neither in the ascending nor the descending development of a rational fraction is equal to zero.

Unless the fraction is a proper one \(u_n\) and \(v_n\) (the coefficient-functions) will not be continuous functions of \(n\) throughout; hence arises the necessity of this limitation in dealing with the generalized equation \(u_n=-v_n\). Thus, for example, for the improper fraction \(\frac{1+2x^2}{(1-x)^2}\), \(u_0\) and \(v_0\) are 1 and 2, but for any positive or negative value of \(n\) other than 0, \(u_n\) and \(v_n\) will be \(3n-1\) and \(-(3n-1)\) respectively. It may be added that the theorem will continue to subsist even for an improper fraction, provided that on freeing its numerator from a power of the variable, it becomes a proper one, for then the coefficient-functions remain continuous throughout.

This last proof, although more laboured than the preceding ones, seems to me the best because it goes straight to the heart of the question and does not depend on any apparently accidental results of calculation, but (so to say) compares the two twin functions in their nascent state, in the very act of birth.

The relation of the two coefficient-functions to one another and to the two general terms in the actual expansions becomes more clear if we use \(\phi n\), \(\psi n\) to denote the two former, reserving \(u_n\), \(v_n\) for the two latter. Then besides the equation \(\phi n+\psi n=0\) which is absolute, we have the equations \(u_n=\phi n\), \(v_n=\psi n\), limited as follows. Call \(\Delta\) the deficiency of the numerator of the generating proper fraction, that is, the number of units that it stops short of its maximum possible value: then the first of these two equations holds good for all values of \(n\) not less than \(-\Delta\), the latter for all values of \(n\) not greater than \(-1\); if \(\Delta\) is not zero, that is, if the degree of the numerator is not the integer next below that of the denominator, these two ranges will overlap for the values \(-1\), \(-2\), \(\ldots\), \(-\Delta\) of \(n\), and for those values \(\phi n=u_n=0\), \(\psi n=v_n=0\). In the use made of these theorems in the text, the numerator is a mere constant, so that \(\Delta\) has its maximum value, namely it is one unit less than the sum of the components (that sum being the degree of the generating function to a denumerant).

The general theorem may be brought into more distinct relief as follows: A finite fraction may be conceived as containing any number of powers of \(x\) positive or negative in numerator and denominator, and its two developments may be supposed to touch or be separate or to intersect one another. In the \emph{last} case two coefficient-functions \(\phi n\), \(-\phi n\) exist applicable to all terms outside but inapplicable to any term inside the overlap. In the second case such functions exist which (besides being applicable, as in the case of contact, to all terms belonging to either of the two developments) vanish for all values of \(n\) in the chasm which separates them.

\UnitStart{68}{PAPER 68}{68. Tables of Generating Functions, Reduced and Representative, for Certain Ternary Systems of Binary Forms}
\NFolio{S3}{623}\PaperTitle{Tables of Generating Functions, Reduced and Representative, for Certain Ternary Systems of Binary Forms}
\SourceLine{\emph{American Journal of Mathematics}, \textsc{v}. (1882), pp. 241--250.}
\textsc{The} annexed tables have been calculated under my directions by Messrs Durfee and Ely, out of the fund placed at my disposition by the British Association for the Advancement of Science in the year 1881. Subsequent investigation will be necessary in order to ascertain whether there exist or not extra tabular groundforms which escape the operation of tamisage.

G. F. it will be understood stands for the words Generating Function.

\Head{\textsc{System of Two Quadratics and One Quartic.}}
\Head{\emph{G. F. for invariants, reduced form.}}
Denominator:
\[\begin{aligned} &(1-b^2)(1-\beta^2)(1-d^2)(1-d^3)(1-b\beta)(1-bd)\\ &(1-\beta d)(1-b^2d)(1-\beta^2d). \end{aligned}\]

Numerator:
\[
\]

\Head{\emph{G. F. for invariants, representative form.}}
Denominator:
\[\begin{aligned} &(1-b^2)(1-\beta^2)(1-d^2)(1-d^3)(1-b\beta)(1-b^2d^2)\\ &(1-\beta^2d^2)(1-b^2d)(1-\beta^2d). \end{aligned}\]

\begingroup\predisplaypenalty=10000 \NFolio{S3}{624}Numerator:
\[%
\]\par\endgroup

\Head{\textsc{Table of Groundforms.}}
\begingroup\predisplaypenalty=10000\noindent \[%
\]\par\endgroup

\NFolio{S3}{625}\Head{\textsc{System of Quadratic, Cubic, and Quartic.}}
\Head{\emph{G. F. for invariants, reduced form.}}
Denominator:
\[\begin{aligned} &(1-b^2)(1-c^4)(1-d^2)(1-d^3)(1-bc^2)(1-b^3c^2)\\ &(1-bd)(1-b^2d)(1-c^2d)(1-c^2d^3)(1-c^4d)\\ &(1-c^4d^3). \end{aligned}\]

\begingroup\predisplaypenalty=10000 Numerator:
\[%
\]\par\endgroup

\NFolio{S3}{626}\Head{\emph{G. F. for invariants, representative form.}}
Denominator:
\[\begin{aligned} &(1-b^2)(1-c^4)(1-d^2)(1-d^3)(1-bc^2)(1-b^3c^2)(1-b^2d^2)\\ &(1-b^2d)(1-c^4d^2)(1-c^2d^3)(1-c^4d)(1-c^4d^3). \end{aligned}\]

\begingroup\predisplaypenalty=10000 Numerator:
\[%
\]\par\endgroup

\NFolio{S3}{627}\Head{\textsc{Table of Groundforms.}}
\begingroup\predisplaypenalty=10000\noindent \Wide{\normalsize}{3.5pt}{\[%
\]}\par\endgroup

\Head{\textsc{System of One Quadratic and Two Quartics.}}
\Head{\emph{G. F. for invariants, reduced form.}}
Denominator:
\[\begin{aligned} &(1-b^2)(1-\delta^2)(1-\delta^3)(1-d^2)(1-d^3)(1-b\delta)(1-b^2\delta)\\ &(1-bd)(1-b^2d)(1-\delta d)(1-\delta^2d)(1-\delta d^2). \end{aligned}\]

\begingroup\predisplaypenalty=10000 \NFolio{S3}{628}Numerator:
\[%
\]\par\endgroup

\NFolio{S3}{629}\Head{\emph{G. F. for invariants, representative form.}}
Denominator:
\[\begin{aligned} &(1-b^2)(1-\delta^2)(1-\delta^3)(1-d^2)(1-d^3)(1-b^2\delta^2)(1-b^2\delta)\\ &(1-b^2d^2)(1-b^2d)(1-\delta d)(1-\delta^2d)(1-d^2\delta). \end{aligned}\]

\begingroup\predisplaypenalty=10000 Numerator:
\[%
\]\par\endgroup

\NFolio{S3}{630}\Head{\textsc{Table of Groundforms.}}
\begingroup\predisplaypenalty=10000\noindent \[%
\]\par\endgroup

\Head{\textsc{System of Three Quartics.}}
\Head{\emph{G. F. for invariants, reduced form.}}
Denominator:
\[\begin{aligned} &(1-\partial^2)(1-\partial^3)(1-\delta^2)(1-\delta^3)(1-d^2)(1-d^3)\\ &(1-\partial\delta)(1-\partial d)(1-\delta d)(1-\partial^2d)(1-\partial d^2)\\ &(1-\partial^2\delta)(1-\partial\delta^2)(1-\delta^2d)(1-\delta d^2). \end{aligned}\]

\begingroup\predisplaypenalty=10000 \NFolio{S3}{631}Numerator:
\[%
\]

\Head{\emph{Representative form same as reduced form.}}
\Head{\textsc{Table of Groundforms.}}
\begingroup\predisplaypenalty=10000\noindent \[%
\]\par\endgroup

\UnitStart{69}{PAPER 69}{69. On a Certain Integrable Class of Differential and Finite Difference Equations}
\NFolio{S3}{633}\PaperTitle{On a Certain Integrable Class of Differential and Finite Difference Equations}
\SourceLine{\emph{Johns Hopkins University Circulars}, \textsc{i}. (1882), p. 178.}
\textsc{In} Mr Moulton's edition of Boole's \emph{Finite Differences} will be found quoted from the author of this notice a certain class of equations of which the \emph{general} integral can be found as for example
\[%
=A\alpha^x,\]
and so on for a persymmetrical determinant of any order (\(n\)) constructed on the same principle as the two foregoing ones; an equation of the \(n\)th degree and \(2n\)th order will thus arise.

In this communication to the Seminarium the writer pointed out that an integral (but without any arbitrary constants) may be found for an equation of the same form as that above indicated on the left hand side but with \((n+1)\) different exponentials instead of a single one on the right hand side as for example
\[u_xu_{x+2}-u^2_{x+1}=A\alpha^x+B\beta^x+C\gamma^x\]
can be integrated provided that there are really three and not merely two distinct terms as would happen if \(A\) or \(B\) or \(C\) were one of them to vanish. But any number of the exponentials may be made indefinitely near to each other and the integral still hold good; in this way other integrable forms of equations can be obtained. As for instance
\[\begin{aligned} u_xu_{x+2}-u^2_{x+1}&=A\alpha^x+(B+Cx)\beta^x,\\ u_xu_{x+2}-u^2_{x+1}&=(A+Bx+Cx^2)\alpha^x \end{aligned}\]
are integrable.

The same conclusions in all respects apply both as regards the general and the special integral case when any term \(u_x\) is replaced by \(y\) and \(u_{x+i}\) by \(\left(\frac{d}{dx}\right)^iy\). The form of the special integral whether for differential or difference equations is rather too long to produce in this abstract but will be given in full in a future number of the \emph{American Journal of Mathematics}.

\UnitStart{70}{PAPER 70}{70. On a Question in Partitions}
\NFolio{S3}{634}\PaperTitle{On a Question in Partitions}
\SourceLine{\emph{Johns Hopkins University Circulars}, \textsc{i}. (1882), p. 179.}
\textsc{Closely} connected with the theory of the contacts or special intersections of quadric figures in space of any number of dimensions, and also with the more general but allied theory of the different genera and species of the roots of unitary matrices, is the question of the number of series that can be formed commencing with zero and ending with a given number \(i\) subject to the condition that each intermediate term of any such series shall be not greater than the mean between its antecedent and consequent. By arranging each of the indefinite partitions of \(i\) according to an ascending order of magnitude, it was shown that there was a one to one correspondence between each such arrangement and each such series, and, consequently, that the number of the series is equal to the number of indefinite partitions of the given final term \(i\).

\UnitStart{71}{PAPER 71}{71. On a Geometrical Proof of a Theorem in Numbers}
\NFolio{S3}{635}\PaperTitle{On a Geometrical Proof of a Theorem in Numbers}
\SourceLine{\emph{Johns Hopkins University Circulars}, \textsc{i}. (1882), pp. 179, 180.}
\textsc{The} theorem in question is the well-known one that if \(a\), \(b\) are incommensurable and \(x\), \(y\) integers \(ax+by+c\) may be made positively and negatively indefinitely small. This is tantamount to showing that on the plane of a reticulation\Fn{By a reticulation is to be understood a pair of systems of an infinite number of indefinite equidistant parallel lines in a plane whose intersections form the nodes.}, nodes may be found indefinitely near to and on each side of an irrational straight line, that is, a line not parallel to any line of nodes. The proof is based on the Lemma that no infinite parallelogram, each side of which is an irrational line containing a node, can be vacuous of nodes in its interior. If this were not true a succession of shifts of the figure in the direction of the line joining the two nodes would lead to the absurd conclusion that the whole reticulation consists of a single line of nodes.

(1) Suppose the irrational line \(L\) contains a node and that there is no other node at less than a finite distance from it on one side of it, say to the right. Let it be moved to the right parallel to itself until it passes through another node \(N'\), then there will be a vacuous parallelogram of the kind declared impossible by the Lemma. [To this it may be objected that when \(L\) has moved from the left to \(M\) through a distance \(\delta\), \(M\) might be supposed to be an asymptote to an infinite series of nodes to its right. But if this were the case a node \(P\) might be found at a less distance than \(\delta\) from \(M\), and a node, \(Q\), nearer to \(M\) than \(P\) is; if this line of nodes \(PQ\) be followed up until we reach the first node \(T\) on the other side of \(M\), the most elementary geometry seems to show that \(T\) in \emph{any} case is nearer to \(M\) than \(P\) is and consequently there would be a node between \(L\) and \(M\) contrary to hypothesis.] Hence there must be a node indefinitely near to \(L\) on each side of it.

(2) Suppose the irrational line \(L\) not to contain a node. If the theorem to be proved is not true, \(L\) may as before be moved parallel to itself (through \NFolio{S3}{636}a finite distance) until it pass through a single node and there would be a vacuous parallelogram of which one side contains nodes, which has already been shown to be impossible.

Dr Story and Dr Franklin took part in the discussion and the valuable critical observations of the latter, led to the consideration of the objection stated and disposed of in the passage within brackets above. Professor Cayley made a remark to the effect that the diamond point in a graver's tool however fine, drawn in a straight direction across the face of a double grating must either pass through none of the intersections of the two systems of parallel lines or through an infinite number of them. The principle established in the bracketed passage admits of being stated in the following terms: “It is impossible for a straight line in the plane of a reticulation to be asymptotic in regard to nodes on one side of it and not so in regard to the nodes on the other side”; this proposition and the Lemma being conceded, the existence of any indefinite \emph{vacuous} strip bounded by irrational parallel lines is disproved by imagining it distended on both sides, still retaining its form (in case neither bounding line contains a node), or in the contrary case on one side only (that is, in the direction away from the nodal line) until the distended figure passes through two nodes. The asymptotic rule shows that this construction would be possible---the Lemma that it leads to an impossible result. From this it follows that every irrational line is asymptotic in respect to the nodes lying on \emph{each} side of it which is the thing to be proved.

Let a line be termed mono-asymptotic when it is asymptotic in regard to any scheme of points lying on one side of it,---amphi-asymptotic when it is so for schemes of points lying on each side of it. The foregoing argument may then be summed up as follows. Any irrational right line in the plane of a reticulation, must be amphi-asymptotic as regards the nodes. For if not, a line parallel to it must (under pain of contradicting the Lemma) be conceded to exist, which shall be mono-asymptotic in respect to them, but the existence of such a line has been proved to be impossible\Fn{The form of proof is a somewhat unusual combination of an \emph{Ex-absurdo} with a \emph{Dilemma.} A \emph{denial} of the amphi-asymptoticism of an irrational straight line either dashes itself against the impossibility of the existence of a vacuous parallelogram or against the equal impossibility of the existence of a mono-asymptotic line.}. Similarly, it may be shown for a solid network, that no indefinite open prism whose parallel edges are doubly irrational (that is, neither parallel to a nodal line nor to a plane of nodes) can be vacuous of nodes, and also that no plane can be mono-asymptotic---from which, by very similar reasoning to that previously used, may be deduced the law, that no prism of finite dimensions, \emph{vacuous} of nodes, can be constructed about an irrational line as its axis and that consequently any such line may be regarded as a sort of asymptotic axis to a \NFolio{S3}{637}helical spiral of nodes. Hence it follows that if \(a\), \(b\), \(c\) (taken two and two) are incommensurable with each other, the quadratic function
\[\{b(z-\gamma)-c(y-\beta)\}^2+\{c(x-\alpha)-a(z-\gamma)\}^2+\{a(y-\beta)-b(x-\alpha)\}^2,\]
and as a particular case
\[(bz-cy)^2+(cx-az)^2+(ay-bx)^2\]
may be made indefinitely small with integer values of \(x\), \(y\), \(z\).

Nor is this all, for not only can a node be found indefinitely near to the doubly irrational line \(x:y:z::a:b:c\), but such node may be successfully sought for within any infinitesimal sector of space contained within two planes drawn through that line, or in other words a node can be found indefinitely near to the irrational line and to any plane drawn through it, that is, to any plane
\[bc(m-n)x+ca(n-l)y+ab(l-m)z,\]
where \(l\), \(m\), \(n\) are any quantities whatever\Fn{A particular form of this is \((b-c)x+(c-a)y+(a-b)z\). In order to give the theorem its greatest generality it is only necessary to substitute for \(x\), \(y\), \(z\), \(x-\alpha\), \(y-\beta\), \(z-\gamma\) where \(\alpha\), \(\beta\), \(\gamma\), are any real quantities whatever.}, so that \(x\), \(y\), \(z\) integer numbers can be found which shall simultaneously cause
\[(bz-cy)^2+(cx-az)^2+(ay-bx)^2\]
to be less than any positive quantity \(k^2\) and
\[(b-c)x+(c-a)y+(a-b)z\]
to lie between 0 and \(h\), or 0 and \(-h\) where \(h\) is also any assigned quantity. And of course the proposition can be stated in more general terms by considering an irrational line which does not pass through a node.

The same geometrical property admits of being defined under another form, namely, through the assertion that if any two given planes be drawn through a completely irrational line in an infinite Nodal Block\Fn{By a Nodal Block is to be understood three systems in space of an indefinite number of equidistant parallel planes whose intersections are the nodes.}, a node may be formed\Sic{627} indefinitely near to each of them---and this statement translates itself into the arithmetical proposition following:

If no linear equation
\[\lambda(b\gamma-c\alpha\Sic{628})+\mu(c\alpha-a\gamma)+\nu(a\gamma\Sic{629}-b\alpha)=0\]
exists for integer values of \(\lambda\), \(\mu\), \(\nu\), the two expressions
\[ax+by+cz+d,\]
and
\[\alpha x+\beta y+\gamma z+\delta\]
may simultaneously be made less than any given quantity \(k\), by integer values of \(x\), \(y\), \(z\).

\NFolio{S3}{638}Although it would be difficult to follow the theory of nodal schemes into regions transcending the sensible dimensions of space, there need be no hesitation in accepting the truth of the generalized arithmetical theorem corresponding to this bolder than Icarian flight, namely, that

Any number of linear functions of one more than that number of integer Variables such that the determinant to the Matrix formed by the coefficients of the Variables supplemented by a line of arbitrary integers is incapable of being made zero, can by a right assignment of the Variables be brought to lie each of them between any assigned (indefinitely narrow) limits.

This proposition admits of a partial removal of the condition imposed in the above statement.

For an irrational line even if singly irrational, that is, parallel to a \emph{nodal} plane although not so to a line of nodes, will be asymptotic to a series of nodes \emph{if it lies in a nodal plane}, the only difference in this case being that the nodal sheath will be plain instead of being helical. Hence the two functions
\[ax+by+cz+d,\quad a'x+b'y+c'z+d',\]
can be made simultaneously indefinitely small, even though integer numbers \(A\), \(B\), \(C\), \emph{can} be found such that the determinant \(\begin{vmatrix} a & b & c\\ a' & b' & c'\\ A & B & C \end{vmatrix}\) is zero, provided that a rational number \(D\) can also be found, which will cause \emph{all} the complete minors of the Matrix \(\begin{vmatrix} a & b & c & d\\ a' & b' & c' & d'\\ A & B & C & D \end{vmatrix}\) to vanish.

A particular case of this arises when \(d\) and \(d'\) are each zero. Consequently the two twin functions
\[ax+by+cz\text{ and }a'x+b'y+c'z,\]
may \emph{in all cases} be made each of them simultaneously to vanish, or else to become indefinitely small for integer values of \(x\), \(y\), \(z\). Thus then, we have an immediate and intuitive proof of Jacobi's celebrated proposition for proving the impossibility of the existence of trebly periodic functions\Fn{See M. Hermite's admirable \emph{Note sur le calcul différentiel et le calcul intégral}, Paris, 1862, pp. 5--8, where the proposition in question is established by means of the theory of ternary and binary quadratic forms.}.

Those gifted with the powers of a Stringham, a Newcomb, or a Charles S. Peirce to feel their way about in supersensible space, may, in like manner, obtain if not an \emph{intuitive}, at least an immediate, or non-mediated proof of the theorem that: \emph{Any number of} homogeneous \emph{functions of one more than that number of integer variables may be made either} to vanish simultaneously or else \emph{to become simultaneously less than any assignable quantity.}

\NFolio{S3}{639}Whilst in the course of writing out the above matter the following note, addressed to him, from Dr F. Franklin, was received by Professor Sylvester:

“Your proof may be put into the following form:

\emph{Theorem.}---In any stripe bounded by irrational parallels there must be a node.

For if not, let \(N\) and \(N'\) be \emph{any} two nodes. Repeat the stripe a finite number of times, namely, until the aggregate of the stripes shall have included \(N\) and \(N'\). No stripe can contain two nodes \(\nu\), \(\nu'\), for if it did, by producing \(\nu\nu'\) we see that each of the stripes must contain at least one node, which is contrary to the hypothesis. Hence we have an open parallelogram containing two nodes \(N\), \(N'\), and only a finite number of others, which is absurd; for since the parallelogram intercepts a distance greater than \(NN'\), it must intercept on \emph{every} nodal line parallel to \(NN'\) at least one node. Thus the theorem is proved.

It may be noted that while a stripe of finite width bounded by \emph{rational} lines contains either no nodes or a \emph{singly} infinite number of them, a stripe bounded by \emph{irrational} lines always contains a \emph{doubly} infinite number of nodes; which, although easily explicable, might at first sight strike one as paradoxical, inasmuch as the probable number in a \emph{given finite portion} is the same for one sort of stripe as for the other.”

One word in conclusion. The modes above given of presenting the theory with reference to planes passing through a singly or doubly irrational line ought not to be allowed to draw away attention from the image afforded by a doubly irrational line surrounded by an asymptotic spiral sheath (a point-helix winding round a fish-bellied-torpedo-like bobbin or core) tapering off to an indefinitely fine point in both directions, nor from the extension of the theory of continued fractions to which that image points.

Taking for greater simplicity the case of such a line passing through a node at the origin, the question invites solution to \emph{devise an Algorithm} for finding the integer values of \(x\), \(y\), \(z\) which shall give the successive minima (corresponding to nodes of nearest approach) of the function
\[(bz-cy)^2+(cx-az)^2+(ay-bx)^2,\]
that being the problem next in the order of natural succession to the solved one of finding the successive absolute minima of \(ay-bx\).

In the latter case, \(a\) and \(b\) are supposed to be incommensurable---in the former, no linear equation with rational coefficients is supposed to exist between \(a\), \(b\), \(c\)\Fn{Which is tantamount to saying that the line \(x:y:z::a:b:c\) must be doubly irrational.}.

\UnitStart{72}{PAPER 72}{72. On the Geometrical Forms Called Trees}
\NFolio{S3}{640}\PaperTitle{On the Geometrical Forms Called Trees}
\SourceLine{\emph{Johns Hopkins University Circulars}, \textsc{i}. (1882), pp. 202, 203.} Professor Sylvester stated that to M. Camille Jordan was due the credit of being the first to discover the existence of the centre or centre-pair of each kind described in the above note. In entire ignorance of M. Jordan's work he rediscovered for himself the centre or centre-pair of the first kind, and was the first to make use of the method immediately flowing therefrom to solve the problem of finding the forms and the number of tree-graphs\Fn{In accordance with the nomenclature employed above, the writer uses here occasionally the word \emph{tree}, but considers his original word \emph{ramification} more correct. A tree is a ramification with one point fixed as a root or origin, and no such fixed origin is supposed to exist in the graphs in question.} corresponding to a hydro-carbon or hypothetical hydro-boron series with a given number of carbon atoms. His results, which he communicated from time to time to Professor Tait, of Edinburgh, were however as regards the ascertainment of the number of such graphs, purely arithmetical, but giving all the different forms of the so-called trees or (more properly speaking) ramifications for different values of the number of atoms up to a certain arithmetical limit. The problem was subsequently taken up from this point by Professor Cayley, who obtained general generating-function formulæ for effecting the denumeration of the graphs. Mr Sylvester then proceeded to explain his method of arriving at the first kind of centre or centre-pair of any given tree or ramification.

To this end he supposes all the terminal branches of the tree removed. A tree with a less number of nodes is thus brought into evidence which is subjected (if possible) to like treatment and so a third tree with still fewer nodes is arrived at. As this process cannot be indefinitely continued (for if so a finite number could be continually diminished) we must at length come \NFolio{S3}{641}to a tree or ramification whose terminal branches cannot be removed without leaving nothing in the form of a tree remaining. So long as not less than three nodes remain, since they must not form a triangle, for that would be inconsistent with their appertaining to a ramification, the process of lopping off terminals cannot be brought to a close. Eventually, therefore, this process must lead to a system of branches all radiating out from a single point, or\Sic{630} which being removed, only an isolated point remains, or else to a sort of double-headed mop or broom consisting of two such radiating systems stuck into the two ends of an axis. This is the case of bicentric or axial, the former of a monocentric ramification. Thus every ramification may be said to belong either to a central or an axial class. He concluded with suggesting that some general chemical or physical property or set of such properties might reasonably be supposed to exist serving to distinguish between these two classes or genera in the case of the well developed series of the hydro-carbons.

\UnitStart{73}{PAPER 73}{73. On the 8-Square Imaginaries}
\NFolio{S3}{642}\PaperTitle{On the 8-Square Imaginaries}
\SourceLine{\emph{Johns Hopkins University Circulars}, \textsc{i}. (1882), p. 203.} Professor Sylvester referred to the general question of representing the product of sums of two, four or eight squares under the form of a like sum, and mentioned that Professor Cayley had been the first to demonstrate, by an exhaustive investigation, the impossibility of extending the law applicable to 2, 4 and 8 to the case of 16 squares. The new kind of so-called imaginaries referred to by Professor Cayley are, as far as Mr Sylvester is aware, the first example of the introduction into Analysis of locative symbols not subject to the strict law of association, and he considers the law regulating the connexion of the two products represented by a succession of three such symbols, most interesting, inasmuch as such products are either identical, or if not identical, of the same absolute value, but with contrary signs: most persons, before this example had been brought forward, would have felt inclined to doubt the possibility of locative symbols (\emph{vulgo} imaginary quantities\Fn{Using \(\theta\), \(h\), \(t\), \(u\) to denote thousands, hundreds, tens, units, the year of grace in which we live may be represented by \(\theta+8h+8t+2u\), \(\theta\), \(h\), \(t\), \(u\), being locative symbols which it would be absurd to style \emph{imaginary quantities}; but they are as much entitled to that name as the \(i\), \(j\), \(k\), or any like set of symbols---the only essential difference being that the one set of symbols is limited, the other unlimited in number---and accordingly the law of combination of the one set is given by a finite and of the other set by an infinite \emph{multiplication table.} We might mark off the specific difference between the two cases, by defining the latter set as \emph{unlimited}, the former as \emph{recurrent} or \emph{periodic} locatives or locators; the \emph{locatives} indicate out of what \emph{basket}, so to say, the \emph{quantities} appearing in an analytical expression are to be selected---the multiplication table determines the basket into which their product is to be thrown. Under a purely analytical point of view this is all that is wanted---but in the application of quaternions to problems in nature, it becomes necessary to give special significance to the baskets or rubrics (which would do as well) to which the quantities belong and understand them to signify that certain geometrical processes of \emph{setting} are to be performed. \NPar The true analytical theory of quaternions has nothing to do with this setting part of the business, and regards quaternions as matrices of the second order of a certain determinate form, and accordingly the whole analytical side of the theory of quaternions merges into a particular case of the general theory of \emph{Multiple Algebra.} \NPar As far as the present writer is aware, Professor Cayley in his memoir on Matrices, (\emph{Phil. Trans.} 1858), was the first to recognize the parallelism between quaternions and matrices, but the idea and method of effecting their complete identification is due to the late Prof. Benjamin Peirce or to his son Mr C. S. Peirce.}) whose multiplication table should give results inconsistent with the common associative \NFolio{S3}{643}law, being capable of forming the groundwork of any real accession to algebraical science---the results of Professor Cayley referred to above, seem to show that such doubts are open to question. Mr Sylvester mentioned as bearing upon the subject of so-called imaginary quantities, that in his recent researches in Multiple Algebra he had come upon a system of Nonions, the exact analogues of the Hamiltonian Quaternions and like them capable of being represented by square matrices. Mr Charles S. Peirce, it should be stated, had to the certain knowledge of Mr Sylvester arrived at the same result many years ago in connexion with his theory of the \emph{logic of relatives}; but whether this result had been published by Mr Peirce, he was unable to say\Fn{Mr C. S. Peirce gave a form of this Algebra in a paper “On a Notation for the Logic of Relatives,” published in 1870. The class of Associative Algebras to which this belongs were termed \emph{quadrates} by the late Professor Clifford.}.

\UnitStart{74}{PAPER 74}{74. On a Geometrical Treatment of a Theorem in Numbers}
\NFolio{S3}{644}\PaperTitle{On a Geometrical Treatment of a Theorem in Numbers}
\SourceLine{\emph{Johns Hopkins University Circulars}, \textsc{i}. (1882), p. 209.}
\textsc{The} author made some remarks additional to those made on the same subject at the preceding meeting of the seminarium. In a plane reticulation four cases present themselves, namely, a line may be drawn through a line of nodes, or through a solitary node, or parallel to a line of nodes, or so as neither to pass through any node nor to be parallel to a line of nodes. In the third case the distance of the nodes of nearest approach is constant: in the second and fourth cases it approximates continually to zero. So in a solid reticulation eight cases present themselves, namely, four in addition to those last detailed: for without lying in a nodal plane, the line of flight may (\(\alpha\)) pass through a single node, or (\(\beta\)) it may be parallel to a line of nodes, or (\(\gamma\)) it may be parallel to a nodal plane but not to a nodal line, or (\(\delta\)) it may not pass through any node. In case (\(\beta\)) the distance of the nodes of nearest approach is constant; in case (\(\gamma\)) it approximates to a constant finite limit: in cases (\(\alpha\)) and (\(\delta\)) it approximates to zero.

There are thus four cases in all for which the distance from the nodes of nearest approach is a continually decreasing infinitesimal, namely: two for which the line of flight does not pass through any node, and two for which it does pass through a node---these latter two being those which serve to establish the theorem relating to the non-existence of trebly periodic functions.

The author further drew attention to the singular metamorphosis undergone by the geometrical setting forth of this theorem. It may be put under the form of asserting that a trilateral whose three sides are conditioned to be exact multiples of, and parallel to, three given straight lines lying in a plane may either be made to form a closed triangle or else such that the line closing the trilateral shall be less than any assigned quantity. On the other hand, the very same fact lends itself to, and is absolutely equivalent in substance to the statement that an arrow let fly from a node of a solid reticulation whether it speed along a nodal plane or be shot miscellaneously at the stars must (the law of gravity being supposed to be suspended) pass \emph{indefinitely near} an infinite number of nodes in the course of its flight. The corresponding theorem for space of five dimensions serves to show that Quaternion Functions cannot have a higher than a quadruple periodicity.

\UnitStart{75}{PAPER 75}{75. On the Properties of a Split Matrix}
\NFolio{S3}{645}\PaperTitle{On the Properties of a Split Matrix}
\SourceLine{\emph{Johns Hopkins University Circulars}, \textsc{i}. (1882), pp. 210, 211.}
\textsc{Suppose} a square matrix split into two sets of lines which need not be contiguous and may be called ranges, say \(ABC\), \(DEFG\). Let the sum of the products of the corresponding elements of any two lines be called their product. It is well known (see Salmon's \emph{Higher Alg.}, 3rd Ed., p. 82) that if the product of each line in the first range by every line in the other is zero, the opposite complete minors of the two ranges will be in a constant ratio, say in the ratio \(l:\lambda\). Call the content of the matrix \(\Delta\): then it follows, if \(S\), \(\Sigma\) denote the sums of the squares of the complete minors in the two ranges respectively, that
\[\frac{\lambda}{l}S=\frac{l}{\lambda}\Sigma=\Delta.\]

But by a theorem of Cauchy concerning rectangular matrices \(S\) is equal to the determinant \((A, B, C)^2\), that is, to the determinant
\[\begin{vmatrix} AA & AB & AC\\ BA & BB & BC\\ CA & CB & CC \end{vmatrix}\]
and similarly
\[\Sigma=(D, E, F, G)^2\]
so that
\[\lambda^2:l^2::(D, E, F, G)^2:(A, B, C)^2\]
and
\[S\Sigma=\Delta^2.\]

Suppose now that the product of \emph{every} two lines in the entire matrix is zero. Then into whatever two ranges the matrix be divided the ratio \(\lambda^2:l^2\) (since all but the diagonal terms in the matrices which express the ratio \(l^2:\lambda^2\) vanish) will be expressed by the ratio of one simple product to another: thus for example for the ranges \(ABC:DEFG\)
\[\lambda^2:l^2::D^2.E^2.F^2.G^2:A^2.B^2.C^2;\text{ also }\Delta^2=A^2.B^2.C^2.D^2.E^2.F^2.G^2.\]

\NFolio{S3}{646}If we now further suppose that the sum of the squares of the elements in each line is unity, that is, that
\[A^2=B^2=C^2=D^2=E^2=F^2=G^2=1,\]
it will follow that every minor whatever divided by its opposite will be equal to \(\Delta\) \(\bigl(\)for on the hypothesis made, \(\frac{\lambda}{l}=\frac{\Delta}{S}=\Delta\)\(\bigr)\).

Also \(\Delta\) will be plus or minus unity since \(\Delta^2=1\). Thus it is seen that we may pass by a natural transition from the theory of a split to that of an orthogonal or self-reciprocal matrix---to show which was the principal motive to the present communication. It is by aid of the theorem of the \emph{split matrix} that I prove a remarkable theorem in Multiple Algebra, namely, that if the product of two matrices of the same order is a complete null, the sum of the nullities of the two factors must be at least equal to the order of the matrix---the nullity of a matrix of the order \(\omega\) being regarded as unity, when its determinant simply is zero, as 2 when each first minor simply is zero, as 3 when each second minor is zero \(\ldots\) as \((\omega-1)\) when each quadratic minor is zero and as \(\omega\) (or absolute) when every element is zero. This theorem again is included in the more general and precise one following---\emph{If any number of matrices of the same order be multiplied together, the nullity of their product is not less than the nullity of any single factor and not greater than the sum of the nullities of all the several factors.}

In Professor Cayley's memoir on Matrices (\emph{Phil. Trans.}, 1858) the very important proposition is stated that if
\[\begin{matrix} a & b & c & d\\ a' & b' & c' & d'\\ a'' & b'' & c'' & d''\\ a''' & b''' & c''' & d''' \end{matrix}\]
be any matrix of substitution, say \(m\) (here taken by way of illustration of the order 4) the determinant
\[\begin{vmatrix} a-m & b & c & d\\ a' & b'-m & c' & d'\\ a'' & b'' & c''-m & d''\\ a''' & b''' & c''' & d'''-m \end{vmatrix}\]
is identically zero; or in other words, its nullity is complete. By means of the above theorem it may be shown that the nullity of any \(i\) distinct algebraical factors of such matrix is equal to \(i\), \(i\) having any value from unity up to the number which expresses the order of the matrix, inclusive.

\UnitStart{76}{PAPER 76}{76. A Word on Nonions}
\NFolio{S3}{647}\PaperTitle{A Word on Nonions}
\SourceLine{\emph{Johns Hopkins University Circulars}, \textsc{i}. (1882), pp. 241, 242; \textsc{ii}. (1883), p. 46.}
\textsc{In} my lectures on Multiple Algebra I showed that if \(u\), \(v\) are two matrices of the second order, and if the determinant of the matrix \((z+yv+xu)\) be written as
\[z^2+2bxz+2cyz+dx^2+2exy+fy^2\]
then the necessary and sufficient conditions for the equation \(vu+uv=0\) are the following, namely,
\[b=0,\quad c=0,\quad e=0.\]
If to these conditions we superadd \(d=1\), \(f=1\), and write \(uv=w\), then
\[u^2=-1,\quad v^2=-1,\quad w^2=-1,\quad uv=-vu=w,\quad vw=-wv=u,\quad wu=-uw=v;\]
and 1, \(u\), \(v\), \(w\) form a quaternion system. The conditions above stated will be satisfied if
\[\text{Det. }(z+yv+xu)=z^2+y^2+x^2,\]
which will obviously be the case if
\[v=\begin{vmatrix} 0 & 1\\ -1 & 0 \end{vmatrix},\quad u=\begin{vmatrix} 0 & \theta\\ \theta & 0 \end{vmatrix},\]
where \(\theta=\surd(-1)\). For then
\[z+yv+xu=\begin{vmatrix} z & y+x\theta\\ -y+x\theta & z \end{vmatrix}.\]
Hence the matrices
\[\begin{vmatrix} 1 & 0\\ 0 & 1 \end{vmatrix}\quad\begin{vmatrix} 0 & 1\\ -1 & 0 \end{vmatrix}\quad\begin{vmatrix} 0 & \theta\\ \theta & 0 \end{vmatrix}\quad\begin{vmatrix} -\theta & 0\\ 0 & \theta \end{vmatrix}\]
construed as complex quantities are a linear transformation of the ordinary \NFolio{S3}{648}quaternion system 1, \(i\), \(j\), \(k\); that is to say, if we form the multiplication table
\[\begin{array}{c|c|c|c|c|} & \lambda & \mu & \nu & \tau\\ \hline \lambda & \lambda & \mu & 0 & 0\\ \hline \mu & 0 & 0 & \lambda & \mu\\ \hline \nu & \nu & \tau & 0 & 0\\ \hline \tau & 0 & 0 & \nu & \tau\\ \hline \end{array}\]
\[\begin{aligned} \lambda+\tau&=1 & -\mu+\nu&=i\\ -\theta\lambda+\theta\tau&=k & \theta\mu+\theta\nu&=j. \end{aligned}\]
Since \(u\), \(v\) contain between them 8 letters subject to the satisfaction of 5 conditions, the most general values of \(\lambda\), \(\mu\), \(\nu\), \(\tau\) ought to contain 3 arbitrary constants; but it is well-known that any particular \((i, j, k)\) system may be superseded by a \(\lambda(i', j', k')\) system, where \(i'\), \(j'\), \(k'\) are orthogonally related linear functions of \(i\), \(j\), \(k\); and as this substitution introduces just 3 arbitrary constants, we may, by aid of it, pass from the system of matrices above given, to the most general form. The general expression for the matrices containing 3 arbitrary constants may also be found directly by the method given in my lectures, which will be reproduced in the memoir on Multiple Algebra in the \emph{Mathematical Journal.} What goes before is by way of introduction to the \emph{word} on Nonions which follows.

Just as the necessary and sufficient condition that \(u\), \(v\), two matrices of the second order, may satisfy the equations \(vu=-uv\), \(u^2=1\), \(v^2=1\Sic{631}\), is that the determinant to \(z+yv+xu\) may be \(z^2+y^2+x^2\), so I have proved that the necessary and sufficient condition, in order that we may have \(vu=\rho uv\), \(u^3=1\), \(v^3=1\) (\(u\), \(v\) being matrices of the third order, and \(\rho\) an imaginary cube root of unity) is that the determinant to \(z+yu+xv\) may be \(z^3+y^3+x^3\); but if we make
\[u=\begin{vmatrix} 0 & 0 & 1\\ \rho & 0 & 0\\ 0 & \rho^2 & 0 \end{vmatrix},\quad v=\begin{vmatrix} 0 & 0 & 1\\ \rho^2 & 0 & 0\\ 0 & \rho & 0 \end{vmatrix},\]
then
\[z+yu+xv=\begin{vmatrix} z & 0 & y+x\\ \rho y+\rho^2x & z & 0\\ 0 & \rho^2y+\rho x & z \end{vmatrix}\]
of which the determinant is
\[z^3+(y+x)(\rho y+\rho^2x)(\rho^2y+\rho x)=z^3+y^3+x^3.\]
Hence there will be a system of Nonions (precisely analogous to the known \NFolio{S3}{649}system of quaternions) represented by the 9 matrices \(\begin{matrix} & & 1 & & \\ & u & & v & \\ u^2 & & uv & & v^2\\ & u^2v & & uv^2 & \\ & & u^2v^2 & & \end{matrix}\) and just as in the preceding case the 8 terms \(\pm1\), \(\pm u\), \(\pm v\), \(\pm uv\) form a closed group, so here the 27 terms obtained by multiplying each of the above 9 by 1, \(\rho\), \(\rho^2\) will form a closed group. The values of the 9 matrices will easily be found to be
\[\begin{matrix} & & \begin{vmatrix} 1 & 0 & 0\\ 0 & 1 & 0\\ 0 & 0 & 1 \end{vmatrix} & & \\ & \begin{vmatrix} 0 & 0 & 1\\ \rho & 0 & 0\\ 0 & \rho^2 & 0 \end{vmatrix} & & \begin{vmatrix} 0 & 0 & 1\\ \rho^2 & 0 & 0\\ 0 & \rho & 0 \end{vmatrix} & \\ \begin{vmatrix} 0 & \rho^2 & 0\\ 0 & 0 & \rho\\ 1 & 0 & 0 \end{vmatrix} & & \begin{vmatrix} 0 & \rho & 0\\ 0 & 0 & \rho\\ \rho & 0 & 0 \end{vmatrix} & & \begin{vmatrix} 0 & \rho & 0\\ 0 & 0 & \rho^2\\ 1 & 0 & 0 \end{vmatrix}\\ & \begin{vmatrix} \rho & 0 & 0\\ 0 & \rho^2 & 0\\ 0 & 0 & 1 \end{vmatrix} & & \begin{vmatrix} 1 & 0 & 0\\ 0 & \rho^2 & 0\\ 0 & 0 & \rho \end{vmatrix} & \\ & & \begin{vmatrix} 0 & 0 & \rho\\ \rho & 0 & 0\\ 0 & \rho & 0 \end{vmatrix} & & \end{matrix}\]
These forms can be derived from an algebra given by Mr Charles S. Peirce (\emph{Logic of Relatives}, 1870).

I will only stay to observe that as the condition of the Determinant to \(z+uy+vx\) (which for general values of \(u\), \(v\) is a general cubic with the coefficient of \(z^3\) unity) assuming the form \(z^3+y^3+x^3\), implies the satisfaction of 9 conditions, and as \(u\), \(v\) between them contain 18 constants, the most general form of a system of Nonions must contain \(18-9\), or 9 arbitrary constants; but how these can be obtained from the particular form of the system above given, remains open for further examination.

\ShortRule “These forms can be derived from an algebra given by Mr Charles S. Peirce (\emph{Logic of Relatives}, 1870),” read “Mr C. S. Peirce informs me that these forms can be derived from his \emph{Logic of Relatives}, 1870.” I know nothing whatever of the fact of my own personal knowledge\Fn{I have also a great repugnance to being made to speak of Algebras in the plural; I would as lief acknowledge a plurality of Gods as of Algebras.}. I have not read the paper referred to, and am not \NFolio{S3}{650}acquainted with its contents. The mistake originated in my having left instructions for Mr Peirce to be invited to supply in my final copy for the press, such reference as he might think called for. He will be doing a service to Algebra by showing in these columns how he derives my forms from his logic\Fn{I had understood Mr Peirce to say that these forms were actually contained in his memoir.}. The application of Algebra to Logic is now an old tale---the application of Logic to Algebra marks a far more advanced stadium in the evolution of the human intellect; the same may be said as regards the application by Descartes of Analysis to Geometry, and the reverse application by Eisenstein, Dirichlet, Cauchy, Riemann, and others, of Geometry to Analysis---so that if Mr Peirce accomplishes the task proposed to him (his ability to do which I do not call into question), he will have raised himself as far above the level of the ordinary Algebraic logicians as Riemann's mathematical stand-point tops that of Descartes.

It is but justice to Boole's memory to recall the fact that, in one of his papers in the \emph{Philosophical Transactions}, he has made a reverse use of logic to establish a certain theorem concerning inequalities, which is very far from obvious, and which I think he states it took him ten years to deduce from purely algebraical considerations, having previously seen it through logical spectacles---I mean, by the aids to vision afforded him by his logical calculus: this theorem I believe (or at least did so when it was present to my mind) must of necessity admit of a much more comprehensive form of statement.

\UnitStart{77}{PAPER 77}{77. On Mechanical Involution}
\NFolio{S3}{651}\PaperTitle{On Mechanical Involution}
\SourceLine{\emph{Johns Hopkins University Circulars}, \textsc{i}. (1882), pp. 242, 243.}
\textsc{Many} years ago I gave in the \emph{Comptes Rendus} of the Institute of France, one or more geometrical constructions of the problem of Mechanical Involution.

When forces can be introduced along six given lines in space whose statical sum is zero, a certain geometrical condition must be fulfilled by the 6 lines which are then said to be in involution. If two homographic pencils of rays in different planes have two corresponding rays coincident (but their centres apart), any six lines, each of which cuts two corresponding rays, will form an involution system. In the communication to the Society I showed that the analytical condition of involution might be expressed by means of equating to zero a certain compound determinant. I have found since that this determinant is given by Cayley in the \emph{Cam. Phil. Soc. Tr.} 1861, part 2.

Let 1, 2, 3, 4, 5, 6 be the six lines and on each of them let two arbitrary points be taken; let the quadri-planar coordinates of the two arbitrary points on any of the lines, say \(j\), be called \(j_x\), \(j_y\), \(j_z\), \(j_t\); \(j_x'\), \(j_y'\), \(j_z'\), \(j_t'\), respectively, the condition of involution referred to will be
\[\begin{vmatrix} & 1.2 & 1.3 & 1.4 & 1.5 & 1.6 \\ 2.1 & & 2.3 & 2.4 & 2.5 & 2.6 \\ 3.1 & 3.2 & & 3.4 & 3.5 & 3.6 \\ 4.1 & 4.2 & 4.3 & & 4.5 & 4.6 \\ 5.1 & 5.2 & 5.3 & 5.4 & & 5.6 \\ 6.1 & 6.2 & 6.3 & 6.4 & 6.5 & \end{vmatrix} = 0\]
where any binary combination \(ij = ji\), and where either of them represents the determinant
\[\begin{vmatrix} i_x, & i_y, & i_z, & i_t \\ i_x', & i_y', & i_z', & i_t' \\ j_x, & j_y, & j_z, & j_t \\ j_x', & j_y', & j_z', & j_t' \end{vmatrix}\] \NFolio{S3}{652}Six lines in involution represent indifferently lines along which forces or axes of couples can be introduced, whose statical sum is zero. Consequently such a system is the analogue in space at one and the same time to three force-lines converging to a point, or to three points in a line regarded as centres of moments, in a plane. But \emph{in plano} the concurrence of right lines is the polar property to the collineation of points. Hence we ought to expect that the polar reciprocal in respect to any quadric of an involution system, should also be an involution system; and such is obviously the case by virtue of the fact that the correspondence of the rays in the two homographic pencils, referred to above, will not be affected when for each ray in either pencil is substituted its polar in respect to any quadric. (A direct proof will be found in the \emph{American Mathematical Journal}, Vol. \textsc{iv}., part 4.) I concluded with pointing out the analogy between the problem of Mechanical Involution and what I call Algebraical Involution, which takes place when \(x\), \(y\) being each of them matrices of the order \(\omega\), a linear equation connects the \(\omega^2\) ground-forms represented by the distinct terms of the product
\[(1, x, x^2, \ldots x^{\omega-1} \Qbr1, y, y^2, \ldots y^{\omega-1}).\]
Mechanical involution in a plane, in 3-dimensional, in 4-dimensional space, etc., is the analogue of algebraical involution between two matrices of the order 2, 3, 4, etc.; the \(\frac{1}{2}(\omega^2 + \omega)\) directions in \(\omega\)-dimensional space being the analogues of the \(\omega^2\) ground-forms of matrices of the order \(\omega\). Each of the two problems consists of two parts: to obtain the condition of involution being the one part, to assign the relative magnitudes, in the one case, of the forces which cause their statical sum to vanish, and in the other case of the coefficients which enter into the linear function, the other part of the problem. The form of the solution of this second part of the algebraical problem (subject only to a certain ambiguity) has been given in my lectures, and will appear in the Memoir on Multiple Algebra in the \emph{American Journal of Mathematics}; but the former part of the algebraical problem, that is, the determination of the \emph{condition} of Algebraical Involution, except for the case of matrices of the second order, I have not yet succeeded in solving.

\UnitStart{78}{PAPER 78}{78. On Crocchi's Theorem}
\NFolio{S3}{653}\PaperTitle{On Crocchi's Theorem}
\SourceLine{\emph{Johns Hopkins University Circulars}, \textsc{ii}. (1883), p. 2.}
\textsc{In} \emph{Battaglini's Journal} for July, 1880, Signor Crocchi has given a theorem which may be stated in the following terms. If \(s_i\), \(\sigma_i\), \(h_i\) denote respectively the sum of the elementary combinations, of the powers, and of the homogeneous products each of the \(i\)th order of any number of elements, then \(h_i\) is the same function of \(\sigma_1\), \(\bar{\sigma}_2\), \(\sigma_3\), \(\bar{\sigma}_4\), \(\ldots\) that \(s_i\) is of \(\sigma_1\), \(\sigma_2\), \(\sigma_3\), \(\sigma_4\), \(\ldots\).

Signor Crocchi's proof is very elegant but a little circuitous. An instantaneous proof may be derived from the relation of reciprocity which connects \(s\) and \(h\), namely, that if
\[h_i = f(s_1, s_2, \ldots s_i) \text{ then } s_i = f(h_1, h_2, \ldots h_i),\]
which is an immediate deduction from the well-known fact that
\[(1 + s_1y + s_2y^2 + s_3y^3 + \ldots)(1 - h_1y + h_2y^2 - h_3y^3 + \ldots) = 1.\]
For from this relation spring the equations
\[s_1 - h_1 = 0, \quad s_2 - h_1s_1 + h_2 = 0, \quad s_3 - h_1s_2 + h_2s_1 - h_3 = 0 \ldots\]
which equations continue unaltered when the letters \(s\) and \(h\) are interchanged; for when such interchange takes place, the functions equated to zero of an even rank remain unaltered and those of an odd rank merely change their sign.

Returning to the immediate object in view, if \(a\), \(b\), \(c\), \(\ldots\) are the elements subject to the \(s\), \(h\), \(\sigma\) symbols, we may write
\[\Sigma \log(1 + ay) = \log(1 + s_1y + s_2y^2 + s_3y^3 + s_4y^4 + \ldots)\]
or,
\[\Sigma \log(1 - ay) = - \log(1 + h_1y + h_2y^2 + h_3y^3 + h_4y^4 + \ldots).\]
The first equation by differentiation performed in each side gives
\[\sigma_1 - \sigma_2y + \sigma_3y^2 - \sigma_4y^3 + \ldots = \frac{s_1 + 2s_2y + 3s_3y^2 + 4s_4y^3 + \ldots}{1 + s_1y + s_2y^2 + s_3y^3 + \ldots},\] \NFolio{S3}{654}and similarly the second equation gives
\[\sigma_1 + \sigma_2y + \sigma_3y^2 + \sigma_4y^3 + \ldots = \frac{h_1 + 2h_2y + 3h_3y^2 + 4h_4y^3 + \ldots}{1 + h_1y + h_2y^2 + h_3y^3 + \ldots},\]
that is,
\[(\sigma_1 - \sigma_2y + \sigma_3y^2 - \ldots)(1 + s_1y + s_2y^2 + \ldots) = s_1 + 2s_2y + 3s_3y^2 + \ldots\]
and
\[(\sigma_1 + \sigma_2y + \sigma_3y^2 + \ldots)(1 + h_1y + h_2y^2 + \ldots) = h_1 + 2h_2y + 3h_3y^2 + \ldots.\]
By comparison of coefficients of the powers of \(y\), the first of these two equations affords the means of finding any \(\sigma\) in terms of the \(s\) quantities, and the second of these any \(\sigma\) in terms of the \(h\) quantities. But if we change \(s\) into \(h\) and \(\sigma_2\), \(\sigma_4\), \(\ldots\) into \(-\sigma_2\), \(-\sigma_4\), \(\ldots\) the first equation becomes the second. Hence if
\[\begin{aligned} s &= f(\sigma_1, \sigma_2, \sigma_3, \sigma_4, \ldots) \\ h &= f(\sigma_1, \bar{\sigma}_2, \sigma_3, \bar{\sigma}_4, \ldots). \quad \text{\textsc{q.e.d.}} \end{aligned}\]

It is not without interest to set out the reciprocity of the 6 relations which exist between \(s\), \(\sigma\), \(h\). The synoptical scheme of such reciprocity may be exhibited symbolically as follows:
\[h/s = s/h, \quad h/\sigma = s/ \pm \sigma, \quad \sigma/h = \pm \sigma/s.\]
As an illustration of the second of these symbolic equalities take
\[s_3 = \frac{\sigma_1^3 - 3\sigma_1\sigma_2 + 2\sigma_3}{6}, \quad s_4 = \frac{\sigma_1^4 - 6\sigma_1^2\sigma_2 + 8\sigma_1\sigma_3 + 3\sigma_2^2 - 6\sigma_4}{24};\]
the corresponding equations are
\[h_3 = \frac{\sigma_1^3 + 3\sigma_1\sigma_2 + 2\sigma_3}{6}, \quad h_4 = \frac{\sigma_1^4 + 6\sigma_1^2\sigma_2 + 8\sigma_1\sigma_3 + 3\sigma_2^2 + 6\sigma_4}{24},\]
and it is worthy of observation that the sum of the numerical coefficients is always (as in the above examples) zero for the function of the \(\sigma\) quantities which gives an \(s\) of any order, and unity for the function of the same which expresses any \(h\)\Fn{This statement is proved instantaneously by taking one of the elements equal to unity and all the rest zero; and the latter part of it gives a new proof of Cauchy's theorem which he obtains by a consideration of all the possible cyclic representations of the substitutions of \(n\) elements. The theorem is that if \(n\) elements be divided in every possible way into \(\lambda\) set of \(l\), \(\mu\) set of \(m\), \(\nu\) set of \(n\) \(\ldots\) elements, then \[\Sigma \frac{1}{\pi\lambda\pi\mu\pi\nu \ldots l^{\lambda} m^{\mu} n^{\nu} \ldots} = 1.\] For we know by a theorem of Waring that \[s_n = \Sigma \pm \frac{1}{\pi\lambda\pi\mu \ldots l^{\lambda} m^{\mu} \ldots} \sigma_l^{\lambda} \sigma_m^{\mu} \ldots.\] Hence by Crocchi's theorem the sum of the coefficients in \(h_n\) expressed in \(\sigma\)'s is equal to \[\Sigma \frac{1}{\pi\lambda\pi\mu \ldots l^{\lambda} m \ldots}\Sic{632}\] but it is also equal to unity. Cauchy's theorem is therefore proved. \NPar Again in the formula for \(s\) the sign \emph{plus} or \emph{minus} depends on the oddness or evenness of \(\lambda + \mu + \ldots\). Hence if in \[\Sigma \frac{1}{\pi\lambda\pi\mu \ldots l^{\lambda} m^{\mu} \ldots}\] only those values of \(\lambda\), \(\mu\), \(\ldots\) are admitted which make \(\lambda + \mu + \ldots\) always odd or always even, either sum so formed will be equal to \(\frac{1}{2}\), because the difference of the two sums is zero and their sum unity. \NPar This theorem can, of course, be deduced like the former one from the method of cycles applied now, not to the entire number of the substitutions, but to that half of them which correspond to the \emph{alternate group} of each, of which the number of representative cycles (monomial ones included) is always odd or else always even, according as the number of elements is one or the other.}.

\NFolio{S3}{655}Frequent occasion presents itself (especially in the theory of numbers) for expressing any \(s\) in terms of \(\sigma\)'s, but probably up to the time when Signor Crocchi wrote on the subject there had never been any occasion to express \(h\) in terms of the \(\sigma\)'s: for had such occasion ever arisen it seems almost impossible that the relation between the two corresponding sets of formulæ could have escaped observation.

In some recent researches, however, of the writer of this note on the irreducible semi-invariants of a quantic of an unlimited order, it becomes indispensable to convert homogeneous products into sums of powers, and Crocchi's theorem comes into play. (See sec. 4 of Article on Subinvariants, \emph{Am. Math. Journ.}, Vol. \textsc{v}., part 2.)

The relation \(\sigma/h = \pm \sigma/s\) is interesting under the point of view that virtually it contains an example of a sort of \emph{invariance} of form which may possibly contain within itself the germ of an important theory. It informs us that if, in the function of \(h\)'s which expresses any \(\sigma\), in lieu of each \(h\) the function of \(s\) quantities to which it is equal be substituted, the form of the \(\sigma\) function will remain unchanged, except that when the order of the \(\sigma\) is an even number, its algebraical sign is reversed. Thus, for example,
\[\sigma_3 = h_1^3 - 3h_1h_2 + 3h_3, \quad h_1 = s_1, \quad h_2 = s_1^2 - s_2, \quad h_3 = s_1^3 - 2s_1s_2 + s_3.\]
Consequently if we write \(\phi = x^3 - 3xy + 3z\), and for \(y\) and \(z\) substitute \(x^2 - y\), \(x^3 - 2xy + z\), respectively, the value of \(\phi\) remains unaltered. So in like manner if we write
\[\phi = x^4 - 4x^2y + 4xz + 2y^2 - 4t,\]
and substitute for \(y\), \(z\), \(t\);
\[x^2 - y, \quad x^3 - 2xy + z, \quad x^4 - 3x^2y + 2xz + y^2 - t,\]
respectively, no change ensues in \(\phi\) except that it undergoes a change of sign.

So in general the \(\sigma\) functions with even and those with odd subindices may be regarded as the analogues of symmetrical and skew-invariants, respectively.

\UnitStart{79}{PAPER 79}{79. On Certain Successions of Integers that Cannot be Indefinitely Continued}
\NFolio{S3}{656}\PaperTitle{On Certain Successions of Integers that Cannot be Indefinitely Continued}
\SourceLine{\emph{Johns Hopkins University Circulars}, \textsc{ii}. (1883), pp. 2, 3.}
A \textsc{succession} of decreasing integers we know cannot be indefinitely continued, but there are also successions of increasing integers subject to certain stated conditions, but otherwise arbitrary, which are similarly incapable of indefinite extension.

The following is a simple instance of the kind. Suppose integers to be written down one after the other, no one of which is a multiple of any other, nor the sum of a multiple of any other and of a multiple of a specified one. \emph{Such a succession cannot be indefinitely continued.}

Let \(a\) be the specified integer.

(1) Suppose that all the other integers of the succession are prime to \(a\).

Then if \(b\) be any other of the integers, the equation \(ax + by = c\) is soluble in integers if \(c\) is greater than \(ab\), as follows at once from the consideration that the numbers \(c - b\), \(c - 2b\), \(c - 3b \ldots c - ab\) must be all distinct residues to the modulus \(a\), inasmuch as the difference of any two of them being of the form \((i - j)b\) where \(i - j\) is less than and \(b\) prime to \(a\), cannot be divisible by \(a\).

But if the succession could be indefinitely produced, it must contain a number greater than \(ab\). Hence the theorem is proved for the case where \(a\) is prime to every other integer in the succession.

(2) Suppose the theorem to be true for the case where the quotient of \(a\) divided by \(i\) prime numbers (not necessarily all distinct) is prime to all the other terms of the series: it must be true when the number of such prime numbers is \(i + 1\). For let \(p\) be one of them and \(a = pa'\), consider all the terms of the succession divisible by \(p\) apart from the rest.

\NFolio{S3}{657}Let \(pa'\), \(pb'\), \(pc' \ldots\) be those terms. By the law of the succession the equation \(pa'x + pb'y = pc'\) cannot be satisfied for any values of \(b'\), \(c'\), and consequently \(a'x + b'y = c'\) cannot be satisfied.

Hence by hypothesis since \(a'\) divided by \(i\) factors is prime to \(b'\), \(c' \ldots\) the succession of terms divisible by \(p\) must be finite in number, and this will be true for every factor \(p\). Hence the succession \(b\), \(c\), \(\ldots\) will contain only a finite number of terms having any factor in common with \(a\). Moreover the succession containing \(a\) and terms prime to \(a\) exclusively, must also be finite by the preceding case. Consequently the whole succession will be finite, and the theorem if assumed to be true for \(i = 0\), or any positive integer, is true for \(i + 1\).

But by the preceding case the proposition is true when \(i = 0\). Hence it is true universally.

In the long footnote to the Article on Subinvariants in Vol. \textsc{v}., pp. 92, 93 of the \emph{Am. Journal of Math.}, will be found given the mode of extending this theorem to the case of successions of complex integers or multiplets, when a proper restriction is laid upon the ratios to one another of the simple numbers which constitute the multiplets, and a possible connexion pointed out between the finiteness of such successions and that of the system of ground-forms to a binary quantic.

\UnitStart{80}{PAPER 80}{80. On the Fundamental Theorem in the New Method of Partitions}
\NFolio{S3}{658}\PaperTitle{On the Fundamental Theorem in the New Method of Partitions}
\SourceLine{\emph{Johns Hopkins University Circulars}, \textsc{ii}. (1883), p. 22.}
\textsc{The} new method of partitions which I gave to the world more than a quarter of a century ago is an application of a theorem which, I think it must be conceded, is, after Newton's Binomial Theorem, the most important organic theorem which exists in the whole range of the Old Algebra. What Newton's theorem effects for the development of \emph{radical}---that theorem accomplishes for the development of \emph{fractional} forms of algebraical functions.

One (but not the most perfect) form in which it can be presented is the following. If \(Fx\) be any proper algebraical fraction in \(x\), whose infinity roots (that is, the values of \(x\) which make \(Fx\) infinite) are \(a\), \(b\), \(\ldots l\), quantities all supposed to differ from zero, then the coefficient of \(x^n\) for any value of \(n\) will be the residue, that is, the coefficient of \(\frac{1}{x}\) in
\[\Sigma(\lambda^{-n}e^{nx})F(\lambda e^{-x}) \quad [\lambda = a, b, \ldots, l].\]

By supposing \(Fx\) broken up into proper simple fractions of the form \(\Sigma \frac{fx}{(a - x)^i}\) it is very easy to see that the theorem will be true in general if true for \(\frac{fx}{(a - x)^i}\), and from this it is but a step to see that the theorem will be true in general if true for the simplest form of rational function, that is, \(\frac{1}{(1 - x)^i}\).

All then that remains to do is to show that the coefficient of \(x^n\) in this fraction is the same as the coefficient of \(\frac{1}{x}\) in \(\frac{e^{nx}}{(1 - e^{-x})^i}\) which may be done as follows:
\NFolio{S3}{659}\[\begin{aligned} \frac{1}{(1 - e^{-x})^i} &= \left(1 - \frac{\delta_x}{1}\right)\left(1 - \frac{\delta_x}{2}\right)\left(1 - \frac{\delta_x}{3}\right) \ldots \left(1 - \frac{\delta_x}{(i - 1)}\right)\left(\frac{1}{1 - e^{-x}}\right) \\ &= (1 - A\delta_x + B\delta_x^2 - C\delta_x^3 \ldots)\left(\frac{1}{x} + \ldots\right) \\ &= \left(\frac{1}{x} + \frac{A}{x^2} + \frac{1.2B}{x^3} + \frac{1.2.3C}{x^4} + \ldots\right) + \text{positive powers of } x. \end{aligned}\]
Therefore the coefficient of \(\frac{1}{x}\) in
\[\begin{aligned} & \frac{1 + nx + \frac{n^2}{1.2}x^2 + \frac{n^3}{1.2.3}x^3 + \ldots}{(1 - e^{-x})^i} \\ &= (1 + An + Bn^2 + Cn^3 + \ldots) \\ &= \left(1 + \frac{n}{1}\right)\left(1 + \frac{n}{2}\right)\left(1 + \frac{n}{3}\right) \ldots \left(1 + \frac{n}{i - 1}\right) \\ &= \frac{(n + 1)(n + 2) \ldots (n + i - 1)}{1, 2, \ldots (i - 1)}\Sic{633} = \text{coefficient of } x^n \text{ in } \frac{1}{(1 - x)^i}. \quad \text{\textsc{q.e.d.}} \end{aligned}\]

This method of proof, however, is not the simplest or best; as soon as we mould the theorem into a form most easily admitting of being expressed in general terms that very form itself suggests a simpler (nay, so to say, an instantaneous) proof, and moreover relaxes an unnecessarily stringent condition in the previous statement of the theorem.

Of course by a finite infinity root of a function no one can fail to understand a value of the variable differing from zero which makes the function infinite. This then is the true statement of the theorem in general terms.

\emph{In any proper-fractional function developed in ascending powers of a variable, the constant term is equal to the Residue (with its sign changed) of a sum of functions obtained by substituting in the given function in place of the variable the product of each, in succession, of its finite infinity roots into the exponential of the variable.}

That is to say, if we take the proper-fraction
\[Fx = \frac{\phi x}{x^i(x - a)^j(x - b)^k \ldots (x - l)^{\omega}},\]
the constant term (with its sign changed) in this fraction developed in ascending powers of \(x\) is the same as the Residue of \(\Sigma F(\lambda e^x)[\lambda = a, b, \ldots l]\).

To prove this it is only necessary to suppose the fraction \(Fx\) separated into simple partial fractions with constant numerators and the theorem becomes self-evident\Fn{It must, however, previously be shown that the residue of \(\frac{1}{(1 - e^x)^i}\), where \(i\) is a positive integer, is the same as that of \(\frac{1}{1 - e^x}\), that is, is \(-1\); this becomes obvious from the consideration that the change of \(i\) into \(i + 1\) alters the quantity to be residuated by \(\frac{e^x}{(1 - e^x)^{i+1}}\), that is, by the differential derivative of \(\frac{1}{(1 - e^x)^i}\) divided by \(i\), of which the residue is necessarily zero---that being true for the differential derivative of any series of powers of a variable.}.

\NFolio{S3}{660}It follows, therefore, writing \(n\) in place of \(i\) that the coefficient of \(x^n\) in ascending-power series for the fraction
\[Gx = \left(\frac{\phi x}{(x - a)^j \ldots (x - l)^{\omega}}\right)\]
will be the Residue with its sign changed of \(\Sigma(a^{-n}e^{-nx})G(ae^x)\), or which is the same thing is the Residue of \(\Sigma a^{-n}e^{nx}G(ae^{-x})\), which theorem we now see is true not merely for the case where \(G\) is a proper-fraction, that is, is a function of \(x\) whose degree is a negative integer, but remains true when the degree of \(G\) is any number inferior to \(n\), for when that condition is satisfied \(\frac{G}{x^n}\) is a proper fraction, which is all that is required in order for the parent theorem to apply.

\UnitStart{81}{PAPER 81}{81. Note on the Paper of Mr Durfee's}
\NFolio{S3}{661}\PaperTitle{Note on the Paper of Mr Durfee's}
\SourceLine{\emph{Johns Hopkins University Circulars}, \textsc{ii}. (1883), pp. 23, 24; 42, 43.}
\textsc{Mr Durfee's} very elegant and interesting theorem above given may, by help of Euler's law of reciprocity, be expressed in the following terms.

Let \(fx\) and \(\phi x\) represent respectively:
\[\begin{aligned} & \frac{1}{1 - x} + \frac{x^4}{(1 - x)(1 - x^2)(1 - x^3)} \\ & + \frac{x^{12}}{(1 - x)(1 - x^2)(1 - x^3)(1 - x^4)(1 - x^5)} + \ldots \\ & + \frac{x^{2i^2+2i}}{(1 - x) \ldots (1 - x^{2i+1})} + \ldots \end{aligned}\]
and
\[\begin{aligned} & \frac{x^2}{(1 - x)(1 - x^2)} + \frac{x^8}{(1 - x)(1 - x^2)(1 - x^3)(1 - x^4)} + \ldots \\ & + \frac{x^{2i^2}}{(1 - x) \ldots (1 - x^{2i})} + \ldots, \end{aligned}\]
then the number of self-conjugate partitions of \(2m + 1\) and of \(2m\) are the coefficients of \(x^m\) in the ascending expansions of \(fx\), \(\phi x\), respectively.

Thus, suppose \(2m + 1 = 13\), the coefficient of \(x^6\) in \(fx\) developed, that is, \(\frac{6}{1,} + \frac{2}{1, 2,}\) or 3 is the number of self-conjugate partitions of 13.

These will be found to be 7 1 1 1 1 1 1, 4 4 3 2, 5 3 3 1 1. To find the conjugate to any partition \(a\), \(b\), \(c \ldots\), \(l\), the most expeditious method is to find \(n_i\), the number of the elements in the partition not less than \(i\): \(n_1\), \(n_2\), \(\ldots\), \(n_l\) (\(l\) being supposed to be the largest value of any element) will then be its opposite.

Thus, for example, for the partition 5 3 3 1 1, \(n_1 = 5\), \(n_2 = 3\), \(n_3 = 3\), \(n_4 = 1\), \(n_5 = 1\), and \(n_1\) \(n_2\) \(n_3\) \(n_4\) \(n_5\) reproduces 5 3 3 1 1.

\NFolio{S3}{662}If \(2m = 12\) we have to find the value of \(\frac{4}{1, 2,}\) which is again 3, and the 3 self-conjugate or self-opposite partitions of 12 will be seen to be 4 4 2 2; 5 3 2 1 1; 6 2 1 1 1 1.

In M. Faà de Bruno's tables of symmetric functions, which are only complete for the case of equations of not higher than the 11th degree, the number of self-conjugate partitions which appear among the headings and sidings of the tables is either 1 or 2, and it was therefore reasonable to try the effect of making arrangement of the partitions such as to bring the self-conjugate or pair of self-conjugate partitions into the centre of the line or column; but as soon as that degree is passed such a kind of principle (the rule founded upon which M. de Bruno does not state) becomes \emph{prima facie} inapplicable at all events without undergoing modifications of which at present we know nothing.

Thus M. de Bruno's tables end just where his proposed principle of arrangement becomes inapplicable, stopping short at the case of the 12th degree, which has since been tabulated by Mr Durfee in the \emph{American Journal of Mathematics.}

The term “opposite” or “conjugate” is used by Mr Durfee in the sense in which I am in the habit of employing it to signify the relation between what M. Faà de Bruno calls \emph{combinaisons associées.} I think it right to recall attention to the fact that the credit of calling into being this kind of conjugate relation, is due to Dr Ferrers (the present Master of Gonville and Caius College, Cambridge), who some 30 years ago or more was the first to apply it to obtain an intuitive proof of Euler's great law of reciprocity, the very same as that which I have here employed to transform Mr Durfee's theorem. Euler demonstrated his law by help of his favourite instrument of generating functions.

By instituting in the case of combinations of \emph{unrepeated} elements quite another and more exquisite kind of conjugate relation applicable to all such with the exception of those which belong to the infinite succession 1, 2, 2 3, 3 4, 3 4 5, 4 5 6, 4 5 6 7, 5 6 7 8, Mr Franklin, of this University, succeeded in finding an instantaneous demonstration of another well-known but very much more recondite theorem in partitions, also due to Euler, expressible by the statement that the indefinite product
\[(1 - x)(1 - x^2)(1 - x^3)(1 - x^4) \ldots\]
has for its development
\[1 - x - x^2 + x^5 + x^7 - x^{12} - x^{15} + x^{22} + x^{26} \ldots,\]
where the indices are the complete series of direct and retrograde pentagonal numbers.

\ShortRule
\NFolio{S3}{663}By a singular oversight in my note in the last \emph{Circular}, I omitted to state that Mr Durfee's rule is tantamount to affirming that the number of self-conjugate partitions or (which is the same thing) of symmetrical partition graphs for \(n\), is the coefficient of \(x^n\) in the series
\[1 + \ldots + \frac{x^{i^2}}{(1 - x^2)(1 - x^4) \ldots (1 - x^{2i})} + \ldots\]
and since this series is identical with the infinite product
\[(1 + x)(1 + x^3)(1 + x^5) \ldots\]
the number of self-conjugate partitions is the number of ways of distributing \(n\) into unrepeated odd-integers, a result which can be obtained directly by regarding any symmetrical partition graph as made up of a set of successively diminishing equilateral elbows or say carpenters' rules, each of which necessarily contains an odd number of points: the number of such elbows for any given graph will be the same as the number of points in the side of Mr Durfee's square nucleus, and consequently we have an intuitive proof of the theorem that the infinite product
\[(1 + ax)(1 + ax^3)(1 + ax^5) \ldots\]
is equal to the infinite series
\[1 + \ldots + \frac{x^{i^2}}{(1 - x^2)(1 - x^4) \ldots (1 - x^{2i})}a^i + \ldots\]
because the coefficient of \(a^ix^n\) is the same in both expressions. By a similar method I obtain an intuitive and almost instantaneous solution of the problem to expand in infinite series the infinite products which express a Theta Function and its \emph{reciprocal}, and many other questions of a similar nature.

It was the anticipation of the parallelism between the expressions for the number of special partitions in the unrepeated-numbers and the repeated-numbers theories which led me to find \emph{à priori} the partition-into-odd-integers expression for the number of self-conjugate partitions, and thus started me on the track of the graphical method of transforming infinite products into infinite series: the light of analogy may sometimes “lead astray” but it is more often “light from heaven.”

\UnitStart{82}{PAPER 82}{82. On Dr F. Franklin's Proof of Euler's Theorem Concerning the Form of the Infinite Product (1 - x)(1 - x²)(1 - x³) …}
\NFolio{S3}{664}\PaperTitle{On Dr F. Franklin's Proof of Euler's Theorem Concerning the Form of the Infinite Product \((1 - x)(1 - x^2)(1 - x^3) \ldots\)}
\SourceLine{\emph{Johns Hopkins University Circulars}, \textsc{ii}. (1883), p. 42.}
\textsc{Revolving} in my mind Mr Franklin's remarkable proof of Euler's theorem concerning the above infinite product inserted in the \emph{Comptes Rendus} of the Institute of France for 1880, I have found it useful to employ a certain terminology to enable myself to seize some of the points which it contains with a firmer grasp and to clothe it in what seems to me a more purely discursive, as distinguished from what, by analogy to geometrical processes, I am wont to call a diagrammatic form of reasoning; thinking that others may find advantage in what has been useful to myself, I avail myself of the pages of the \emph{Circular} to give it publicity.

Let us agree to understand by a \emph{distribution} of \(n\) any combination of \emph{unrepeated} integers in descending order, whose sum is equal to \(n\). The number of such component integers may be termed the \emph{order} of the distribution.

If the initial components of such distributions be \(m - 1\), \(m - 2\), \(\ldots\), \((m - i)\) [where \(i\) may be equal to but cannot exceed the order] not followed by an element \(m - i - 1\), I call \(i\) (the number of terms in such initial sequence) the \emph{consecutant} and the final (that is, the least) component, the \emph{concluant} of the distribution.

\emph{Lemma.} Any distribution of a given integer, which does not form a single sequence whereof the concluant is either equal to or greater by a unit than the consecutant, may be converted by one or the other (but not by either) of two reversible processes (say of loading or unloading) into another distribution in which the order is diminished or increased by a single unit.

By loading is to be understood the process of taking away the concluant (say \(\omega\)) and increasing the \(\omega\) first terms of the initial sequence each by a \NFolio{S3}{665}unit; and by unloading, that of taking away a unit from each of the components in the initial sequence and adding on an element equal to the consecutant as the new concluant.

1st. Suppose that the distribution does not form a single sequence.

If the concluant is equal to or less than the consecutant it is obvious that loading will be possible but not unloading, because the latter would give rise to a new concluant equal to or greater than the original one.

On the other hand, if the concluant is greater than the consecutant, unloading will be possible but not loading, because there will be too few terms in the initial sequence to exhaust (by the addition of one unit to each) the number of units in the concluant.

2nd. Suppose that the entire distribution forms a single sequence.

If the concluant is \emph{less} than the consecutant loading will still be possible, because the number of terms in the sequence after taking away the concluant will still be not greater\Sic{634} than the concluant.

Again, if the concluant is more than a unit greater than the consecutant, unloading will still be possible because the new concluant will be less than the original one even after it has lost a unit by the process of unloading.

Hence the Lemma is proved.

And as a Post-lemma, it may be stated that when the distribution forms a single sequence such that the concluant is equal to or only one unit greater than the consecutant, neither loading nor unloading will be possible. The loading on the first supposition is defeated by the fact that the diminished sequence will be one too few in number to absorb the units which make up the concluant---and the unloading on the second supposition is defeated by the fact that the new concluant will be equal to (that is, will be a repetition of) the old one when by the act of unloading it is diminished by a unit.

From the lemma and post-lemma combined, it follows as an inference that all the distributions of any number \(n\) may be taken in pairs (consisting of one of an even and one of an odd order), unless it should be the case that one of such distributions is a term in the series
\[\begin{aligned} & 1, \quad 2, \quad 3.2, \quad 4.3, \quad 5.4.3, \quad 6.5.4, \ldots, \\ & (2i - 1).(2i - 2) \ldots i, \quad 2i.(2i - 1) \ldots (i + 1), \ldots \end{aligned}\]
which represent distributions of the several integers
\[1, 2, 5, 7, 12, 15, \ldots \frac{3i^2 - i}{2}, \frac{3i^2 + i}{2}, \ldots\]
to which the process either of loading or unloading (contraction or expansion by a unit) is inapplicable.

\NFolio{S3}{666}Hence if we denote by \(n_o\), \(n_e\), the number of distributions of \(n\), into an odd and even number of unrepeated parts, we must have \(n_o - n_e = 0\), except when \(n = \frac{3i^2 \mp i}{2}\), in which case \(n_e - n_o = (-)^i 1\).

Consequently we have
\[(1 - x)(1 - x^2)(1 - x^3) \ldots,\]
that is,
\[1 + \ldots + (n_e - n_o)x^n + \ldots = \sum_{i=+\infty}^{i=-\infty} (-)^i x^{\frac{3i^2+i}{2}},\]
which is Euler's theorem.

To make the demonstration absolutely objection-proof it ought to be shown that if \(X\) is convertible into \(Y\) by loading or unloading, \(Y\) will be convertible into \(X\) by the reverse process---but this is almost self-obvious; for if \(X\) has become \(Y\) by loading, the new consecutant cannot be greater than the old one and will therefore not be greater than the new concluant, but equal to or less than it, and therefore the process of \emph{unloading} is the one applicable to \(Y\), and if \(X\) has become \(Y\) by unloading, the new consecutant cannot be less than the old one and will therefore be greater than the new concluant, and therefore the process of \emph{loading} is the one applicable to \(Y\); this completes the proof, and leaves I think nothing further to be desired.

In Mr Durfee's question, treated of in the last number of the \emph{Circulars}, the object of research is the number of self-conjugate partitions (with repeated or unrepeated components) of a given integer \(n\); in Mr Franklin's, the object sought for is the number (1 or 0) of (so to say celibate or) unconjugate distributions of an integer: the Ferrers-law of conjugation is of universal application to all partitions---the Franklin-law only to partitions with unrepeated components.

There is, however, a singular parallelism between the two theories; let us agree to call the self-conjugate in the one, and the non-conjugate partitions in the other, in each case alike \emph{special} partitions---and denote the number of distributions of \(n\) into an odd number and into an even number of \emph{unrestricted} parts by \((n)_o\) and \((n)_e\) respectively. Then just as the difference between \(n_o\) and \(n_e\) is the number of special partitions in the one, so it may be shown that the difference between \((n)_o\) and \((n)_e\) (which is well-known to be the same as the total number of partitions of \(n\) into unrepeated odd parts) is the number of special partitions in the cognate theory.

\UnitStart{83}{PAPER 83}{83. On the Use of Cross-Gratings to Obtain Certain Developments Connected with the Theory of Elliptic Functions}
\NFolio{S3}{667}\PaperTitle{On the Use of Cross-Gratings to Obtain Certain Developments Connected with the Theory of Elliptic Functions}
\SourceLine{\emph{Johns Hopkins University Circulars}, \textsc{ii}. (1883), pp. 43, 44.}
\textsc{It} will be convenient to regard the components of any partition as arranged in a natural, say a descending order of magnitude: a partition graph means a series of points, say the knots in a web or the intersections of a cross-grating, lying in lines parallel to two fixed lines: the number of points, or lines\Sic{635} parallel to one of the boundaries chosen at will, will represent the successive components of the partition and the number of the lines themselves will be the number of parts in the partition.

The lines in question may for greater distinctness be termed \emph{magnitude} lines and the crossing ones, \emph{part} lines. The graph may be termed regular when the magnitude lines never increase as they recede from the rectilinear boundary to which they are parallel. This, we see intuitively, cannot happen without the same condition being true of lines parallel to the \emph{part} boundary: so that we may say that a regular partition graph is one in which the lines and columns of points neither of them ever increase in length as they recede from their respective boundaries. If such a graph corresponds to a partition \emph{without} repetitions, the lines drawn in the magnitude direction must continually contract (that is, contain fewer and fewer points) as they recede from their maximum boundary.

The correlation referred to in the preceding paragraph is tantamount to saying that if there be two systems of partitions in one of which a given number is set out in every possible way as a sum of \(i\) parts none exceeding \(j\) in magnitude, and another in which the same number is set out in every possible way as a sum of \(j\) parts none exceeding \(i\) in number\Sic{636}, such partitions arranged in natural order will have a one-to-one correspondence, being representable by the same regular graphs with the names of the magnitude and part boundaries interchanged, so that there will be the same number of partitions in the two systems.

\NFolio{S3}{668}A partition is self-conjugate when its representative graph, after an interchange of the names of the part- and magnitude-lines, gives the same reading.

Such a graph, therefore, must be symmetrical.

Suppose the partible number to be \(n\).

Then its graph may be resolved into \(i\) angles fitting into one another, consisting of continually decreasing odd numbers; and the number of such graphs will be the number of ways of composing \(n\) with unrepeated odd numbers: but it may also be analyzed into a square containing \(i^2\) points and two similar and equal appendages each containing \(\frac{n - i^2}{2}\) points; and consequently their number will be the number of ways in which \(\frac{n - i^2}{2}\) may be made up with the numbers 1, 2, \(\ldots i\), or what is the same thing \(n - i^2\) with the numbers 2, 4, \(\ldots 2i\); it is consequently the coefficient of \(n\Sic{637}\) in the development of
\[\frac{x^{i^2}}{(1 - x^2)(1 - x^4) \ldots (1 - x^{2i})};\]
but it is also by virtue of the preceding remark the coefficient of \(x^na^i\) in the continued product
\[(1 + ax)(1 + ax^3)(1 + ax^5) \ldots.\]
Hence this continued product
\[\begin{aligned} & = 1 + \frac{x}{1 - x^2}a + \frac{x^4}{(1 - x^2)(1 - x^4)}a^2 + \frac{x^9}{(1 - x^2)(1 - x^4)(1 - x^6)}a^3 \\ & + \ldots + \frac{x^{i^2}}{(1 - x^2)(1 - x^4) \ldots (1 - x^{2i})}a^i + \ldots. \end{aligned}\]

The expansion of the reciprocal of
\[(1 - ax)(1 - ax^3)(1 - ax^5) \ldots\]
may be obtained in a similar manner; the coefficient of \(x^na^j\) in this product is the number of ways in which \(n\) can be composed with \(j\) free odd numbers. If we construct a graph with \(j\) angles or elbows fitting into one another, such that the number of nodes in each such angle from the outermost inward corresponds with any such partition in descending order, the graph so constructed will be still symmetrical but no longer regular; a line of nodes instead of being necessarily equal or less in number than an antecedent one may jut one degree beyond it, but if the \(j\) points in the diagonal be removed (as in the example following, the points
\[\begin{matrix} 1 & \bullet & \bullet & \bullet & \bullet & \\ \bullet & 2 & \bullet & \bullet & \bullet & \\ \bullet & \bullet & 3 & \bullet & \bullet & \bullet \\ \bullet & \bullet & \bullet & 4 & \bullet & \\ \bullet & \bullet & \bullet & \bullet & & \\ & & \bullet & & & \end{matrix}\] \NFolio{S3}{669}whose places are supplied by the numbers 1, 2, 3, 4) then the figure that is left is decomposable into two regular graphs with one boundary line horizontal, or vertical, and the other oblique. Hence the fraction above given expanded in powers of \(a\) becomes
\[1 + \frac{x}{1 - x^2}a + \ldots + \frac{x^i}{(1 - x^2)(1 - x^4) \ldots (1 - x^{2i})}a^i + \ldots\]
the only difference from the preceding case being that \(i\) points now instead of \(i^2\) are taken away from the graph.

I might give numerous other exemplifications of the power and grasp of this method, but the following two may suffice for the present. I propose first to prove the equation between the reciprocal of
\[(1 - ax)(1 - ax^2)(1 - ax^3) \ldots\]
and the infinite series
\[\begin{aligned} & 1 + \frac{x}{1 - x} \cdot \frac{a}{1 - ax} + \frac{x^4}{(1 - x)(1 - x^2)} \cdot \frac{a^2}{(1 - ax)(1 - ax^2)} + \ldots \\ & + \frac{x^{i^2}}{(1 - x)(1 - x^2) \ldots (1 - x^i)} \cdot \frac{a^i}{(1 - ax)(1 - ax^2) \ldots (1 - ax^i)} + \ldots. \end{aligned}\]

The coefficient of \(x^na^j\) in the continued product is the number of regular graphs that can be formed with \(n\) nodes, containing \(j\) lines of them with no limitations to the number of the columns. We may suppose, therefore, the number of columns to be made successively 1, 2, 3, \(\ldots\). Consider the case where there are \(i\) columns forming a square; the graph being regular the lines and columns will intersect in \(i^2\) nodes, and there will be left \(n - i^2\) nodes to be made up of \(j - i\) quantities none greater than \(i\) (namely, the horizontal filaments of nodes in the columns underlying the square), and of other quantities not greater than \(i\) but otherwise unlimited (namely, the vertical filaments of nodes in the hollowed out indefinite parallelogram abutting alongside of the square): that number we well know is the coefficient of \(x^na^{j-i}\) in
\[\frac{1}{(1 - ax)(1 - ax^2) \ldots (1 - ax^i)} \cdot \frac{1}{(1 - x)(1 - x^2) \ldots (1 - x^i)}x^{i^2}.\]

Hence for every value of \(j\) the coefficient of \(x^na^j\) in the infinite product is the coefficient of \(x^na^j\) in the infinite series, and consequently the two forms when developed must be identical.

Not to weary my readers I hurry on to the development in an infinite series of the product of the two infinite products
\[(1 + ax)(1 + ax^3)(1 + ax^5) \ldots \text{ and } (1 + a^{-1}x)(1 + a^{-1}x^3)(1 + a^{-1}x^5) \ldots.\]

Here it will be expedient to explain what I mean by a parallel bipartition of \(n\); it is simply a couple of sets of numbers written on opposite sides of a line of demarcation, so that the number of the numbers on the left always \NFolio{S3}{670}exceeds that on the right by a given difference \(\delta\), which may be any number from zero upwards, and such that the sum of all the elements collectively is equal to \(n\).

When this difference is zero, such a bipartition may be called equi-parallel, in other cases parallel with a difference \(\delta\).

It is then clear that the coefficient of \(x^na^j\) or \(x^na^{-j}\) in the above product is nothing else but the number of parallel bipartitions of \(n\) to the difference \(j\) limited to contain only odd numbers which must not appear in the same arrangement more than once on the same side of the line of demarcation.

In particular the coefficient of \(x^n\) in the term not containing \(a\) will be the number of equi-parallel bipartitions of \(n\) restricted to odd numbers not repeated on the same side of the separating line.

Form a graph as follows: Supposing one of the bipartitions to consist of \(\theta\) parts on each side, say \(a\), \(b\), \(c\), \(\ldots l\); \(\alpha\), \(\beta\), \(\gamma\), \(\ldots \lambda\); the parts being on each side taken in descending order, construct angles or elbows in which the horizontal sides contain
\[\frac{a + 1}{2}, \frac{b + 1}{2}, \ldots \frac{l + 1}{2},\]
and the vertical sides
\[\frac{\alpha + 1}{2}, \frac{\beta + 1}{2}, \ldots \frac{\lambda + 1}{2}\]
points, then these will contain
\[\frac{a + \alpha}{2}, \frac{b + \beta}{2}, \ldots \frac{l + \lambda}{2}\]
points respectively; on fitting them into one another we shall obtain a regular graph with \(\theta\) lines or columns made up of \(\frac{n}{2}\) points, and conversely every regular graph of \(\frac{n}{2}\) points may be resolved into angles with sides \(p\), \(p'\); \(q\), \(q'\); \(r\), \(r' \ldots\) corresponding to an equi-parallel unrepeated odd-number bipartition
\[2p - 1, 2q - 1, 2r - 1, \ldots; \quad 2p' - 1, 2q' - 1, 2r' - 1, \ldots.\]

Hence the coefficient of \(x^n\) in the term not containing \(a\) in the development is the number of regular graphs that can be formed with \(\frac{n}{2}\) points; and therefore the term not containing \(a\) is
\[\frac{1}{(1 - x^2)(1 - x^4)(1 - x^6) \ldots}.\]

Now consider the term containing \(a^j\) to which corresponds a parallel bipartition with \(j\) more elements to the left than to the right of the separating \NFolio{S3}{671}line: arrange the sets on each side of the line in descending order, strike off the \(j\) highest on the left-hand side and construct a graph \(G\) with the sets which remain, as in the last case; then subtract 1, 3, 5, \((2j - 1)\)\Sic{638} respectively from the \(j\) elements [struck off] to the left, and place, taken in ascending order, half the numbers of points remaining, over the top line of the graph \(G\); there will result a regular graph \(G'\); and by an obvious reverse process every such graph can be made to correspond with a bipartition of unrepeated odd numbers having \(j\) more numbers to the left than to the right. Hence the number of the parallel bipartitions to the difference \(j\) will be the number of indefinite partitions of
\[\frac{1}{2}\{n - (1 + 3 + \ldots + 2j - 1)\} \text{ or } \frac{n - j^2}{2},\]
that is, the coefficient of \(x^n\) in
\[\frac{x^{j^2}}{(1 - x^2)(1 - x^4)(1 - x^6) \ldots}.\]
Hence the given bi-product when developed must be identical with
\[\frac{1}{(1 - x^2)(1 - x^4) \ldots}\{1 + x(a + a^{-1}) + x^4(a^2 + a^{-2}) + x^9(a^3 + a^{-3}) + \ldots\}.\]

In the preceding volume of the \emph{Circular} I showed how the self-same method of points (but very differently applied) serves to establish and leads to wide generalizations of the theorem of Jacobi, upon which depends the proof of the impossibility of the existence of 3-period functions.

In a future number of the \emph{Circular}, or else in the \emph{American Journal of Mathematics}, I propose to show how to obtain intuitively by a graphical construction the expression for the product of the two infinite products
\[\frac{1 - a^k}{1 - a} \cdot \frac{1 - a^{3k}}{1 - a^3} \cdot \frac{1 - a^{5k}}{1 - a^5} \ldots \text{ and } \frac{1 - a^{-k}}{1 - a^{-1}} \cdot \frac{1 - a^{-3k}}{1 - a^{-3}} \cdot \frac{1 - a^{-5k}}{1 - a^{-5}} \ldots.\]

The \emph{true inwardness} of this powerful analytical method depends in the first place on the idea of \emph{correspondence}, assisted in the second place (in some but not in all instances) by the idea of graphical representation of partition numbers restrained to assume a natural order of succession.

Mr Ferrers' method, which has lain so long dormant and sterile in mathematical soil, has after an interval of 30 years begun to germinate, and seems to be about to burst forth into luxuriant growth and efflorescence.

It is Mr Durfee's graphical determination of the number of self-conjugate partitions of \(n\), inserted in a preceding \emph{Circular}, that has let in the light and air and supplied the fertilizing influence needful to bring this about.

\UnitStart{84}{PAPER 84}{84. On the Number of Fractions in Their Lowest Terms whose Numerators and Denominators are Limited not to Exceed a Certain Number}
\NFolio{S3}{672}\PaperTitle{On the Number of Fractions in Their Lowest Terms whose Numerators and Denominators are Limited not to Exceed a Certain Number}
\SourceLine{\emph{Johns Hopkins University Circulars}, \textsc{ii}. (1883), pp. 44, 45.}
\textsc{The} fractions for greater simplicity may be supposed to be proper fractions, except that it is expedient to count in \(\frac{1}{1}\) as one of them. To any given limit or argument as it may be called, \(n\), corresponds a finite system of fractions in their lowest terms, which may be arranged in order of magnitude; when so arranged the system will be found to possess some remarkable properties, first apparently noticed by Mr Farey, an English mathematician, in 1816, subsequently made the subject of a proof by Cauchy in the same year (reproduced in his \emph{Exercices de Mathématiques}, t. \textsc{i}. 1826), and again demonstrated and extended by Mr J. W. L. Glaisher in an interesting paper in the \emph{London and Edinburgh Philosophical Magazine} for 1879, the same journal in which the subject was first broached.

I am under the impression that I have seen somewhere the names of one, if not two, English mathematicians who have endeavoured to obtain an empirical law for the number of fractions corresponding to any given limit, but all my endeavours to come upon the traces of those investigations, if such exist, have hitherto proved fruitless. Had anything been done in this direction prior to 1879, there is little doubt that reference would have been made to it by Mr Glaisher, who goes carefully in his paper of that date into the bibliography of the subject\Fn{Mr Glaisher, however, takes no notice of M. Halphen's important extension of Farey's theory, published in the \emph{Proceedings of the Mathematical Society of France}, and followed by another on the same subject by M. Lucas, nor of Herzer's table in 1864, nor Hrabak's, 1876.}.

This number for the limit or argument \(j\) is obviously no other than the sum of the \emph{totients} of all the numbers from unity up to \(j\). I shall use \(Tx\) \NFolio{S3}{673}to denote the sum of all the totients of all the integers not exceeding \(x\), where \(x\) is any positive quantity whatever, and show how to make \(Tx\) the subject of a functional equation, from which limiting functions to its value may be deduced. To this end consider the two sets of terms 1, 2, 3, \(\ldots i\) and \(i + 1\), \(i + 2\), \(\ldots j\), where \(j = 2i\) or \(2i + 1\) indifferently.

The number of times that an integer \(r\) is contained in any given set of quantities, or rather the number of quantities in the set which contain \(r\), I call the \emph{frequency} of \(r\) in respect to the set.

Looking to the two sets here in question it is easily seen that the frequency of any integer \emph{quâ} the second set must either be equal to its frequency \emph{quâ} the first set or exceed it by a single unit. The equi-frequent and unequi-frequent integers are determinable by the following theorem which I call the theorem of harmonic division.

Let \(j_{\mu}\) in general denote the integer part of \(j/\mu\) if it is a fraction, or the whole of it if it is an integer.

Write down the successive ranges
\[\begin{aligned} & j, j - 1, j - 2, \ldots j_2 + 1; \quad j_2, j_2 - 1, \ldots j_3 + 1; \\ & j_3, j_3 - 1, \ldots j_4 + 1; \quad j_4, j_4 - 1, \ldots j_5 + 1; \ldots \end{aligned}\]
where it will be understood that if \(j_k = j_{k+1}\), the range \(j_k \ldots\) becomes abortive.

Any number which appears in the first, third, fifth \(\ldots\) range is equi-frequent and any number which appears in the second, fourth \(\ldots\) range is unequi-frequent\Sic{639} in respect to the two given series
\[1, 2, \ldots i; \quad i + 1, i + 2, \ldots j.\]

This theorem will be found to be demonstrable without the slightest difficulty.

The second theorem required is one of which a demonstration almost instantaneous and conclusive is given in the Excursus on Rational Fractions and Partitions (\emph{Am. Jour. of Math.}, Vol. \textsc{v}., No. 2), namely, that the sum of the products formed by multiplying the frequency of any integer in respect to a given set of quantities by its totient is equal to the sum of the quantities contained in the set.

This proposition shows that if \(fr\), \(f'r\) be the frequencies of \(r\) in respect to the two last-named sets and \(\tau r\) its totient
\[\sum_{r=1}^{r=\infty} (f'r - fr)\tau r = (1 + 2 + \ldots + j) - 2(1 + 2 + \ldots + i),\]
and the theorem of harmonic division shows that the left-hand side of this equation is equal to
\[\sum_{\lambda=j_2+1}^{\lambda=j} \tau\lambda + \sum_{\lambda=j_4+1}^{\lambda=j_3} \tau\lambda + \sum_{\lambda=j_6+1}^{\lambda=j_5} \tau\lambda + \ldots\] \NFolio{S3}{674}because \(f'r - fr = 1\) for the odd-ordered, and \(= 0\) for the even-ordered harmonic ranges.

The separate sums above written are obviously the same respectively as
\[Tj - T\frac{j}{2}, \quad T\frac{j}{3} - T\frac{j}{4}, \quad T\frac{j}{5} - T\frac{j}{6}, \ldots.\]

Hence, if we write
\[\vartheta j = Tj - T\frac{j}{2} + T\frac{j}{3} - T\frac{j}{4} + T\frac{j}{5} \ldots \text{ \emph{ad inf.}}\]
when \(j\) is an even integer
\[\vartheta j = (1 + 2 + \ldots + 2i) - 2(1 + 2 + \ldots + i) = i^2 = \frac{j^2}{4},\]
and when \(j\) is an odd integer
\[\vartheta j = \{1 + 2 + \ldots + (2i + 1)\} - 2(1 + 2 + \ldots + i) = (i + 1)^2 = \frac{(j + 1)^2}{4}.\]

If now we write for any positive quantity \(x\),
\[\vartheta x = Tx - T\frac{x}{2} + T\frac{x}{3} - T\frac{x}{4} + \ldots,\]
it may be shown by aid of the above results that for all values of \(x\) not less than unity,
\[{}'\Sic{640}\vartheta x = \text{ or } > \frac{x^2}{4} - \frac{x}{2}, \quad \vartheta x = \text{ or } < \frac{x^2}{4} + \frac{x}{2} + \frac{1}{4},\]
and from these two inequalities limiting values to \(T(x)\) may be deduced by a process of successive approximation in principle the same as that employed by me in the \emph{Am. Jour. of Math.}, Vol. \textsc{v}., No. 2, pp. 124, 125, in connexion with Tchebycheff's theory, but differing from it considerably in the mode of application and in the character of the results to which it leads.

The subject has been for so very short a time studied by me that I feel it desirable to reserve this part of its development for a future communication, but I am in a position to state that it is possible to find superior and inferior limits to \(Tx\), say \(Lx\) and \(\Lambda x\), such that \(Lx\) shall be of the form \(Mx^2 + Nx +\) a rational integral function of \(\log x\) and \(\Lambda x\) of a similar form, \(M'x^2 + N'x +\) another rational integral function of \(x\Sic{641}\), where \(M\), \(M'\) differ by a quantity less than any quantity that may be assigned from one another and from a number \(\lambda\) found from the equation
\[\lambda\left(1 - \frac{1}{4} + \frac{1}{9} - \frac{1}{16} + \frac{1}{25} \ldots\right) = \frac{1}{4},\]
that is, equal to \(3/\pi^2\).

Accordingly the ultimate, or so to say asymptotic, value of \(\frac{Tx}{x^2}\) is \(3/\pi^2\) where \(Tx\) is the number of pairs of integers not exceeding \(x\), which are relatively prime to each other; consequently since the total number of such \NFolio{S3}{675}pairs is ultimately in a ratio of equality to \(\frac{x^2 + x}{2}\), it will follow, if the above assertion is correct, that the chance of two arbitrary independent integers, being relatively prime to one another, is \(\frac{6}{\pi^2}\); the odds in favour of two such numbers being relatively prime, are thus very nearly expressed by the ratio of 60792 to 39268\Sic{642}; that is to say, are pretty nearly as 76 to 49 or a trifle better than 3 to 2.

\ShortRule
In what precedes I have used the simplest means or formula sufficient for obtaining a functional equation to the sum-totient \(Tx\), but the theorem of harmonic division admits of a very wide generalization, and accordingly the functional equation admits of an indefinite number of distinct presentations.

Thus instead of \(j\) belonging to the series \(2i\), \(2i + 1\) it may be considered as belonging to the series \(ki\), \(ki + 1\), \(\ldots\), \(ki + (k - 1)\), and the theorem of harmonic division then is as follows: calling the range commencing with \(j_{\lambda}\) and ending with \(j_{\lambda+1} + 1\), range number \(\lambda\), where \(\lambda\) may be understood to be any integer from 0 upwards (0 itself included) if the residue of \(\lambda\) in respect to \(k\) is \(\mu\), and if \(f'r\) and \(fr\) are the frequencies of \(r\) in respect to the two series 1, 2, \(\ldots j\), 1, 2, \(\ldots i\), then when \(r\) belongs to the range whose number is \(\lambda\), and the residue of \(\lambda\) in respect to \(k\) is \((\lambda)\), it will be found that \(f'r - kfr = (\lambda)\).

By way of example suppose \(k = 3\), then writing
\[\vartheta j = \left(Tj + T\frac{j}{2} - 2T\frac{j}{3}\right) + \left(T\frac{j}{4} + T\frac{j}{5} - 2T\frac{j}{6}\right) + \ldots\]
it may readily be proved that according as \(j = 3i\), or \(3i + 1\), or \(3i + 2\), \(\vartheta j\) will equal \(3i^2\), or \(3i^2 + 3i + 1\), or \(3i^2 + 6i + 3\), and similarly if
\[\vartheta j = \left(\vartheta j + \vartheta\frac{j}{2} \ldots + \vartheta\frac{j}{k - 1} - k\vartheta\frac{j}{k}\right) + \left(\vartheta\frac{j}{k + 1} \ldots + \vartheta\frac{j}{2k - 1} - k\vartheta\frac{j}{2k}\right)\Sic{643} + \ldots\]
then \(\vartheta j\) according as \(j = ki\), or \(ki + 1\), \(\ldots\) or \(ki + (k - 1)\) will have \(k\) distinct and perfectly determinate values of which the first will be \(\frac{k - 1}{2k}j^2\) and the last \(\frac{k - 1}{2k}(j + 1)^2\).

More general formulæ still may be obtained by supposing
\[j = ki + r, \quad j' = k'i + r',\]
where \(k\), \(k'\) are relative prime numbers and \(r\), \(r'\) less than \(k\), \(k'\) respectively.

Let \(P = kk'i + R\), \(R\) being less than \(kk'\) and congruent to \(r\) in respect to modulus \(k\) and to \(r'\) in respect to modulus \(k'\), then if we divide \(P\) into harmonic \NFolio{S3}{676}ranges and call \(fr\), \(f'r\) the frequencies of \(r\) in respect to the two series 1, 2, \(\ldots j\); 1, 2, \(\ldots j'\), and call \(\nu\) the number of the range to which \(r\) belongs, and \(\delta\), \(\delta'\) the residues of \(\nu\) in respect to \(k\), \(k'\) respectively, it will be found that \(kf'r - k'fr = \delta' - \delta\).

Take as an example \(i = 20\), \(j = 41\), \(j' = 62\), so that \(k = 2\), \(k' = 3\), then \(P = 125\) and for
\[\begin{aligned} \nu &= 0, 1, 2, 3, 4, 5, \\ \delta &= 0, 1, 0, 1, 0, 1, \\ \delta' &= 0, 1, 2, 0, 1, 2, \\ \delta' - \delta &= 0, 0, 2, \bar{1}, 1, 1, \end{aligned}\]
the harmonic ranges of \(P\) beginning with Range No. 2 will be seen to be
\[125 - 63, 62\Sic{644} - 42, 41 - 32, 31 - 24, 23\Sic{645} - 21, 20 - 18, 17 - 16, 15 - 14, 13, \text{ etc.},\]
and the corresponding frequencies of the numbers in those ranges in regard to the series 1, 2, \(\ldots\) 41, 1, 2, \(\ldots\) 62\Sic{646}, will be seen to be
\[1, 0; \quad 1, 1; \quad 2, 1; \quad 2, 1; \quad 3, 2; \quad 3, 2; \quad 4, 2; \quad 4, 3; \ldots \text{ respectively},\]
and we have
\[\begin{aligned} & 2.1 - 3.0 = 2, \quad 2.1 - 3.1 = \bar{1}, \quad 2.2 - 3.1 = 1, \quad 2.2 - 3.1 = 1, \quad 2.3 - 3.2 = 0, \\ & 2.3 - 3.2 = 0, \quad 2.4 - 3.2 = 2, \quad 2.4 - 3.3 = \bar{1} \ldots, \end{aligned}\]
in which the recurring period is as it ought to be, 2, \(\bar{1}\), 1, 1, 0, 0.

By means of this division a still wider latitude could be won were it worth while, for the expression of the functional equation to the sum-totient. Another statement and further extensions of the theory are contained in a Note intended for publication in the \emph{Comptes Rendus} of the Institute of France. I may add that I have had a table constructed of the values of \(Tx\) for all values of \(x\) up to 500 inclusive, and that \(Tx\) is always intermediate within this range between \(3/\pi^2x^2\) and \(3/\pi^2(x + 1)^2\)---a very noteworthy result: and which I have little doubt remains true for all values of \(x\).

\UnitStart{85}{PAPER 85}{85. Proof of a Well-Known Development of a Continued Product in a Series}
\NFolio{S3}{677}\PaperTitle{Proof of a Well-Known Development of a Continued Product in a Series}
\SourceLine{\emph{Johns Hopkins University Circulars}, \textsc{ii}. (1883), p. 46.}
\textsc{To} prove that the general term in the development in a series of powers of \(a\) of the reciprocal of
\[(1 - a)(1 - ax) \ldots (1 - ax^i)\]
(say of \(Fx\)) is
\[(1 - x^{j+1})(1 - x^{j+2}) \ldots (1 - x^{j+i}) \div (1 - x)(1 - x^2) \ldots (1 - x^i).a^j\]
say \(X_ja^j\), I proceed as follows.

I call the coefficient of \(a^j\) in the development, \(J_x\), and show that every linear factor of \(X_j\) is contained in \(J_x\).

Any such factor is a primitive factor of \(x^r - 1\), where \(r\) is any integer such that
\[E\frac{i + j}{r} - E\frac{i}{r} - E\frac{j}{r} = 1,\]
and it is unrepeated.

Let \(x = \rho\), and let the negative minimum residue of \(i + 1\) in respect to \(r\) be \(-\delta\).

Then \(F\rho\) is equal to the product of \(\delta\) linear functions of \(a\) divided by a power of \((1 - a^r)\), and consequently the only powers of \(a\) (say \(a^{\theta}\)) which appear in its development will be those for which the residue of \(\theta\) in respect to \(r\), is 0, 1, 2, \(\ldots \delta\), and consequently
\[E\frac{i + \theta}{r} - E\frac{i}{r} - E\frac{\theta}{r} = 0.\]

Hence \(a^j\) will not appear therein: so that \(J_x\) vanishes when any factor of \(X_j\) is zero, and consequently since every such factor is unrepeated, \(J_x\) contains \(X_j\).

\NFolio{S3}{678}But \(J_x\) is obviously of the degree \(ij\) in \(x\), and \(X_j\) which is the sum of the \(j\)-ary homogeneous products of 1, \(x\), \(x^2\), \(\ldots\), \(x^i\) is of the same degree. Hence the two functions of \(x\) can only differ by a constant factor. On making \(x = 1\), \(Fx\) becomes \((1 - a)^{-(i+1)}\); so that \(X_j\) becomes
\[\frac{(j + 1)(j + 2) \ldots (j + i)}{2 \ldots i}\]
and \(J_x\) becomes the product of vanishing fractions
\[\frac{1 - x^{j+1}}{1 - x}, \frac{1 - x^{j+2}}{1 - x^2}, \ldots \frac{1 - x^{j+i}}{1 - x^i}, \text{ that is, } (j + 1), \frac{j + 2}{2}, \ldots \frac{j + i}{i}.\]
Hence \(X_j = J_x\). \textsc{q.e.d.}

The expansion of
\[(1 - ax)(1 - ax^2) \ldots (1 - ax^i)\]
in terms of powers of \(a\) may be verified in like manner.

It is not without interest to observe (if the remark has not been made before) how this development is connected by the principle of correspondence with the preceding one.

Throwing out by multiplication the factor \((1 - a)\) in the denominator of \(Fx\) we obtain the reciprocal of
\[(1 - ax)(1 - ax^2) \ldots (1 - ax^i),\]
say \(\frac{1}{Gx}\), under the form
\[1 + \ldots + \frac{(1 - x^{j+1})(1 - x^{j+2}) \ldots (1 - x^{j+i-1})}{(1 - x)(1 - x^2) \ldots (1 - x^{i-1})}x^ja^j + \ldots.\]

Consequently the number of ways in which \(n\) can be divided into exactly \(j\) parts 1, 2, \(\ldots i\) (repetitions admissible) is the coefficient of \(x^n\) in the expansion according to ascending powers in \(x\) of the above multiplier of \(a^j\).

But if any such partition be arranged in ascending order, and 0, 1, 2, \(\ldots (j - 1)\) be added (each to each) to its components, it is converted into a partition without repetitions, and by a converse process of subtraction each such partition is convertible into one of the former, but in which either repetition or non-repetition is allowable. Hence the free partitions of \(n - \frac{j^2 - j}{2}\) into \(j\) parts limited not to exceed \(i - j + 1\), have a one-to-one correspondence with the unrepetitional partitions of \(n\) into \(j\) parts limited not to exceed \(i\), and must be equal to them in number. Hence the coefficient of \(a^j\) in \(G(-x)\) may be deduced from that of \(a^j\) in \((Gx)^{-1}\) by multiplying the latter \NFolio{S3}{679}by \(x^{\frac{1}{2}(j^2-j)}\) and changing \(i\) into \(i - j + 1\). Hence the general term in \(G(-x)\) will be
\[\frac{(1 - x^{j+1})(1 - x^{j+2}) \ldots (1 - x^i)}{(1 - x)(1 - x^2) \ldots (1 - x^{i-j})}x^{\frac{j^2+j}{2}}a^j\]
which is right.

When \(i = \infty\) each of these developments (like a multitude of others, including the Theta-functions) may be obtained intuitively by the graphical method of points given in my communication to the Johns Hopkins Scientific Association at its last meeting; it remains a desideratum to apply the same method to the above two developments, or either of them, for the case of \(i\)\Sic{647}\Fn{Not so---the result derived springs from the immediate application of a general logical principle as will hereafter be shown.}.

In the Ferrers, Franklin, Durfee-Sylvester and other conjugate systems of partitions, the partible number is the same for the corresponding partitions; in this last example (and the like will be shown to be the case in the graphical development of the Theta-function, and its generalizations), the one-to-one correspondence is between partitions of two different numbers.

\UnitStart{86}{PAPER 86}{86. On a New Theorem in Partitions}
\NFolio{S3}{680}\PaperTitle{On a New Theorem in Partitions}
\SourceLine{\emph{Johns Hopkins University Circulars}, \textsc{ii}. (1883), p. 70.}
\textsc{It} is a well-known theorem that the number of partitions of \(n\) into odd numbers is equal to the number of its partitions into unequal numbers. This equality was seen by Euler to result from the identity
\[(1 + x)(1 + x^2)(1 + x^3) \ldots = \frac{1}{(1 - x)(1 - x^3)(1 - x^5) \ldots}.\]

It may also be proved easily by the method of correspondence. For if we call the partitions of \(n\) into odd numbers (repeated or not) the \(U\), and into unequal numbers the \(V\) system, any \(V\) will be of the form \([V_1,\penalty300  V_2,\penalty300  V_3,\penalty300  \ldots]\), where \(V_i\) is of the form
\[q_i.2^{\alpha_i}, \quad q_i.2^{\alpha_i'}, \quad q_i.2^{\alpha_i''}, \quad \ldots,\]
each \(q\) being an odd number and all the \(q\)'s unlike.

Hence writing
\[2^{\alpha_i} + 2^{\alpha_i'} + 2^{\alpha_i''} \ldots = A_i,\]
\(V\) is transformable into \(A_1q_1\), \(A_2q_2\), \(A_3q_3\), \(\ldots\), which is a member of the \(U\) system.

And conversely any \(U\) as \(A_1q_1\), \(A_2q_2\), \(A_3q_3\), \(\ldots\), will be transformable into a \(V\) by decomposing each \(U\) into a sum of products of its largest odd divisor into distinct powers of 2 which can be effected in one and only one manner; so that there is a one-to-one correspondence between the \(U\)'s and \(V\)'s, and the number of the one set is therefore the same as the number of the other. The theorem which is now to be explained is, so to say, a differentiation (in the Herbert Spencer sense) of this theorem.

It regards the \(U\) and \(V\) systems each broken up into classes and affirms the equality between the numbers of \(U\)'s in any class and of the \(V\)'s in the homonymous class. The proof of this by an analytic identity remains to be \NFolio{S3}{681}discovered---it is effected without great difficulty by the method of correspondence: but what is very worthy of notice is that the \(V\) which corresponds to a \(U\), in the more refined construction about to be explained, is in general (and it may be universally) different from the \(V\) which corresponds to it, when the preceding method of conjugation is adopted.

Every \(U\) which contains \(i\) distinct parts is said to be a \(U\) of the \(i\)th class, and every \(V\) which contains \(i\) distinct sequences (not running together) of consecutive numbers is said to be a \(V\) of the \(i\)th class---and my theorem may be expressed by saying that there exists a one-to-one correspondence (and therefore equality of content) between the \(U\)'s of any class and the \(V\)'s of the same class. I ought perhaps rather to say that a correspondence can be \emph{instituted} than that a correspondence \emph{exists}, for the fact that two absolutely unlike bonds of correspondence connect the totality of the \(U\) and that of the \(V\) system seems to indicate that such correspondence should rather be regarded as something put into the two systems by the human intelligence than an absolute property inherent in the relation between the two. Kant makes a similar remark upon the elementary conceptions (such as the circle), which form the groundwork of geometry.

As an example of the numerical part of the theorem consider the 3rd class of the \(U\)'s and \(V\)'s for \(n = 16\).

The \(U\)'s of this class will be
\[\begin{aligned} & 11.3.1^2; \quad 9.5.1^2; \quad 9.3^2.1; \quad 9.3.1^4; \quad 7.5.1^4; \quad 7.3^2.1^3; \\ & 7.3.1^6; \quad 5^2.3.1^3; \quad 5.3^3.1^2; \quad 5.3^2.1^5; \quad 5.3.1^8; \end{aligned}\]
and the \(V\)'s which are somewhat more difficult to calculate by an exhaustive process will be found to be
\[\begin{aligned} & 1.6.9; \quad 1.2.5.8; \quad 2.6.8; \quad 1.5.10; \quad 1.2.4.9; \quad 2.5.9; \\ & 1.4.11; \quad 1.3.4.8; \quad 3.5.8; \quad 2.4.10; \quad 1.3.12. \end{aligned}\]

So again of the 4th class there is only one \(U\) and one \(V\), namely, \(1.3.5.7\), which is common to the two systems---and of the first class owing to 16 containing only one odd divisor, namely, unity, there is also but one \(U\) and one \(V\), namely, the undivided 16 for each alike. In general for the first class the number of \(U\)'s is obviously the number of odd divisors of the partible number \(n\) and the number of single sequences is easily seen to be the same. Thus, for example, for 15 there exist the sequences \(1.2.3.4.5\); \(4.5.6\); \(7.8\); 15; and for 9 the sequences \(2.3.4\); \(4.5\); 9.

I will now indicate the mode of proof, the particulars of which will be found set out in full in the forthcoming number of the \emph{American Journal of Mathematics}.

The partible number \(n\) being given, I take any \(U\) belonging to it and form two graphs, one whose rows represent the major halves of each part \NFolio{S3}{682}of \(U\) and the other its minor halves [\(q + 1\) is the major and \(q\) the minor half of \(2q + 1\)]. I then dissect each of these graphs into its component angles and take the content of each; it is easily seen that beginning with the major and passing from it to the minor and back again to the major and so on continually in alternate succession, the readings will form a continually decreasing series of numbers whose sum will be the same as of the parts of the \(U\), and thus \(U\) will be transformed into \(V\). The number of parts in \(V\), if we agree to consider that number as always \emph{even} by supplying a zero at the end if it should happen to be \emph{actually} odd, will be \(2i\) where \(i\) is the number of points in the side of the Durfee-square appertaining to the major graph.

Conversely, if any \(V\) be given containing or made to contain \(2i\) parts, it is easy to construct a system of \(2i\) \emph{linear} equations between the contents of the first \(i\) lines and the first \(i\) columns of an assumed \(U\) having a Durfee-square containing \(i^2\) points, which shall transform into the given \(V\), and to prove that these contents will be all of them greater than \(2i\): hence \emph{one} and \emph{only one} \(U\) corresponds to a \(V\), and consequently there is a one-to-one correspondence between the entire \(U\) and entire \(V\) systems. It remains to show that any \(U_i\) (a \(U\) of the \(i\)th class) by the prescribed process of transformation becomes a \(V_i\) (a \(V\) of the \(i\)th class).

This is effected as follows: suppose the first exterior angle to be removed simultaneously from a given major graph and its accompanying minor: begin with supposing that \(U_i\) becomes \(V_j\): \(i\) is the number of unequal lines in either graph and it is easily proved that \(i - j\) remains unaltered by the contraction of the graphs in the manner above indicated: that is, it can be shown that the effect of the contractions is to diminish \(i\) and \(j\) simultaneously each of them by 0, each of them by 1, or each of them by 2.

Continuing this process of \emph{stripping} the graphs of their outside angles we must come at last to a graph consisting of one line and one column or of only one line, or only one column, or only a point. In the first of these four cases \(i\) and \(j\) are each equal to 2, and in the last three each equal to 1, hence \(i - j\) is always zero and every \(U_i\) corresponds to a \(V_i\). This establishes the very remarkable theorem that was to be proved.

\UnitStart{87}{PAPER 87}{87. Note on the Graphical Method in Partitions}
\NFolio{S3}{683}\PaperTitle{Note on the Graphical Method in Partitions}
\SourceLine{\emph{Johns Hopkins University Circulars}, \textsc{ii}. (1883), pp. 70, 71.}
\textsc{It} is well I think to draw attention to the fact that the graphical method introduces two new processes into Arithmetic as elementary and fundamental as those contained in the well-known four rules---which may be called Transversion and Apocopation.

\emph{Transversion} is the operation of passing from a partition to its conjugate or transverse, and is identical with that which borrowing from the vernacular of the American Stock Exchange I have elsewhere denominated “calling.”

The elements of a partition may be regarded as \emph{Sellers} each holding a certain number of shares in the same stock. On the numbers 1, 2, 3 \(\ldots\) being successively called out each seller who holds at least that number of shares declares himself, and the number of those so responding each time being set down, a new partition is formed with numbers whose sum is identical with the total number of shares on sale.

The discovery of this process is due to Dr Ferrers, who informs me that he himself never published it but left it to me to do so in his name in the \emph{London and Edinburgh Philosophical Magazine} for 1853. I may mention that I have never missed an opportunity of expressing my sense of the great importance of the discovery and bringing it under the notice of my pupils, to one of whom, Mr Durfee (Fellow of this University), is due the discovery (after the lapse of 30 years) which leads to the second process, namely, Apocopation, which institutes a fixed relation between any partition and its transverse.

Apocopation is a process applied to a partition whose parts are arranged in descending order and consists in cutting off from its beginning, all those terms whose magnitude exceeds the number which denotes their place (reckoning from the highest term) in the arrangement. We have then \NFolio{S3}{684}this important theorem---\emph{The number of terms subject to apocopation is the same for any partition and its transverse.}

\emph{Scaling} or \emph{co-summating} a partition consists in adding together each-to-each the apocopated terms in a partition and in its transverse, and diminishing these sums by the several numbers 1, 3, 5 \(\ldots\). In this way a new partition is formed which may be called the associate-sum of the original partition, so that to every partition there is a transverse and an associate-sum; and the content of each of these three partitions is identical.

The process of \emph{scaling} or co-summation may be indefinitely continued and it is a curious question to determine how often the scaling process must be continued in order for a given partition to be eventually converted into a single term after which of course it remains unaltered by any further application of the process---this problem is naturally suggested by the practice of scaling and rescaling an inconveniently large public debt which is sometimes practised in the Old World and is not unknown in the New; but the analogy fails in this respect that in the one case the amount of the debt has a tendency to converge to zero, whereas in the other the content of the partition remains constant throughout.

The passage from a partition into odd numbers to the corresponding partition into unequal numbers, is effected by a co-summation operated simultaneously but independently upon two partitions, one of which has for its parts the major-halves and the other the minor-halves of the parts of the given partition.

\UnitStart{88}{PAPER 88}{88. An Instantaneous Graphical Proof of Euler's Theorem on the Partitions of Pentagonal and Non-Pentagonal Numbers}
\NFolio{S3}{685}\PaperTitle{An Instantaneous Graphical Proof of Euler's Theorem on the Partitions of Pentagonal and Non-Pentagonal Numbers}
\SourceLine{\emph{Johns Hopkins University Circulars}, \textsc{ii}. (1883), p. 71.}
I \textsc{start} with the product
\[(1 + ax)(1 + ax^2)(1 + ax^3) \ldots;\]
the coefficient of \(x^na^j\) in its development in a series according to powers of \(x\) and \(a\) is the number of partitions of \(n\) into \(j\) unequal parts; each such partition may be represented by a regular graph and these graphs classified according to the magnitude of the Durfee-square which they contain. Calling the side of any such square \(\theta\), two cases arise, namely, the vertical side of the square may either be completely covered or one point in it be left exposed: in the former case any number of the points in the base of the square, in the latter case not more than the first \(\theta - 1\) points can be covered.

The first case contributes to the total number of partitions of \(n\) into \(j\) unequal parts the number of ways of distributing \(n - \theta^2\) between two groups, one consisting of \(\theta\) unequal parts unlimited, the other of \(j\)\Sic{648} unequal parts not exceeding \(\theta\) in magnitude.

The second case contributes the number of ways of distributing \(n - \theta^2\) between two groups consisting one of \(\theta - 1\) unequal parts unlimited, the other of \(j - \theta\) unequal parts not exceeding \(\theta - 1\) in magnitude.

Hence remembering that the number of ways of partitioning any number \(\nu\) into \(\theta\)\Sic{649} parts is the coefficient of \(x^{\nu}\) in
\[\frac{x^{\frac{\theta^2+\theta}{2}}}{1 - x.1 - x^2 \ldots}\Sic{650},\] \NFolio{S3}{686}it is easily seen to follow that
\[(1 + ax)(1 + ax^2)(1 + ax^3) \ldots\]
must be equal to the sum of the two series
\[1 + \frac{1 + xa}{1 - x}x^2a \ldots + \frac{(1 + xa)(1 + x^2a) \ldots (1 + x^{\theta}a)}{1 - x.1 - x^2 \ldots 1 - x^{\theta}}x^{\theta^2+\frac{\theta^2+\theta}{2}}a^{\theta} + \ldots\]
and
\[xa + \ldots + \frac{1 + xa.1 + x^2a \ldots 1 + x^{\theta-1}a}{1 - x.1 - x^2 \ldots 1 - x^{\theta-1}}x^{\theta^2+\frac{\theta^2-\theta}{2}}a^{\theta} + \ldots;\]
on making \(a = -1\) there results
\[(1 - x)(1 - x^2)(1 - x^3) \ldots = 1 - x - x^2 \ldots + (-)^{\theta}\left(x^{\frac{3\theta^2-\theta}{2}} + x^{\frac{3\theta^2+\theta}{2}}\right) + \ldots\]
which is the theorem to be proved.

In the Appendix or Exodion to a forthcoming paper in the \emph{American Journal of Mathematics} I give a proof by the method of correspondence of Jacobi's generalization of the above theorem, namely:
\[\begin{aligned} & (1 \pm x^{n-m})(1 \pm x^{n+m})(1 - x^{2n})(1 \pm x^{3n-m})(1 \pm x^{3n+m})(1 - x^{4n}) \ldots \\ & = \sum_{-\infty}^{+\infty} (\pm)^i x^{ni^2+mi}. \end{aligned}\]

\UnitStart{89}{PAPER 89}{89. On Farey Series}
\NFolio{S3}{687}\PaperTitle{On Farey Series}
\SourceLine{\emph{Johns Hopkins University Circulars}, \textsc{ii}. (1883), p. 143.}
\textsc{The} ordinary Farey Series is a succession of proper vulgar fractions arranged in order of magnitude, whereof the denominator does not exceed a given amount. The theory may be generalized and simplified by considering the terms of each fraction as the coordinates of a node in a “réseau.” If a \emph{simple} and \emph{anautotomic} closed boundary drawn on a tessellation be called a scroll, and any node within it be assumed as origin, a radius of indefinite length rotating about that point as centre, will pass through a series of nearest nodes to it in succession, all lying within the scroll---and the coupled coordinates to those successive points, say \((p, q)\), \((p', q')\), \(\ldots\) will form a certain series which in general but not universally will satisfy the equation \(pq' - p'q = 1\) or \(= -1\) according as the order of magnitude is descending or ascending. The character of the series may be termed Farey if this law is satisfied throughout the entire succession and otherwise Non-Farey. The character obviously can only depend on the form, magnitude, position, and aspect of the scroll and the position of the assumed centre. The author of the paper showed that the position of the centre was indifferent except that it must be taken at some node within the scroll, and that the scroll might undergo uniform expansion and contraction about any internal node (and consequently also translation along any line of nodes) without change of character. Application of these principles was made to a triangular or rectangular scroll (including Mr Glaisher's extension of the theory of ordinary Farey Series to a two-fold constant limit), to the case potentially indicated by Dirichlet where the scroll is formed by two asymptotes to, and the branch of a hyperbola, and two other cases: the theory is deduced without the use \NFolio{S3}{688}of continued fractions or indeterminate linear equations or any other algebraical process whatever, from the well-known fact that all elementary triangles in a reticulation are of equal area and from the not very recondite theorem that a triangle may be divided into four equal and similar triangles by straight lines joining the bisections of its three sides; and with the aid of a solid reticulation may be extended to triplets and so on indefinitely. It will be found fully set forth in Note H, interact, part 2, Vol. \textsc{v}., No. 4, \emph{American Journal of Mathematics}.

\Printer{\textsc{cambridge: printed by john clay, m.a. at the university press.}}

\clearpage\endgroup
\begingroup\EnterLanguage{fr}{en}{French original}{English}
\BookmarkAt{fr-6}{0}{The French papers in the original}
% The Collected Mathematical Papers of James Joseph Sylvester, Volume III (Cambridge, 1909). The French papers in the original.
% AI transcription from the page photographs: read by Claude Opus 5.6 at effort low and, independently, by Claude Sonnet 5.6 at effort low; every difference decided on
% the photographs; the misprints checked by Claude Opus 5.6 at effort high; assembled and checked by Claude Opus 5.6 at effort max, 28 December 2026. CC0 1.0.
\selectlanguage{french}\NoAutoSpacing\frenchspacing
\UnitStart{6}{PAPER 6}{6. Sur les invariants fondamentaux de la forme binaire du huitième degré}
\NFolio{S3}{52}\PaperTitle{Sur les invariants fondamentaux de la forme binaire du huitième degré}
\SourceLine{\emph{Comptes Rendus}, \textsc{lxxxiv}. (1877), pp. 240--244, 532--534.}
\textsc{On} sait que le nombre des invariants linéairement indépendants de l'ordre \(j\), appartenant à une forme binaire du degré \(i\), est égal à la différence de deux nombres dont l'un, le plus grand, est le nombre de manières de représenter \(\frac{ij}{2}\) comme la somme de \(j\) nombres (avec des répétitions à volonté) choisis entre les nombres 0, 1, 2,\(\ldots\), \(i\), et l'autre est le nombre de manières de former \(\frac{ij}{2}-1\) selon la même loi.

Ainsi le nombre d'invariants de l'ordre \(n\), appartenant à la forme binaire du degré 8, est la différence entre deux \emph{dénumérants}, l'un du système
\[\begin{aligned} y+2z+3t+4u+5v+6w+7\rho+8\sigma&=4n,\\ x+y+z+t+u+v+w+\rho+\sigma&=n; \end{aligned}\]
l'autre du système
\[\begin{aligned} y+2z+3t+4u+5v+6w+7\rho+8\sigma&=4n-1,\\ x+y+z+t+u+v+w+\rho+\sigma&=n. \end{aligned}\]

On comprendra que le dénumérant d'une équation ou d'un système d'équations simultanées en nombres entiers veut dire le nombre de solutions que cette équation ou ce système admet en nombres entiers.

Or j'ai démontré ailleurs que le dénumérant d'un système quelconque d'équations simultanées peut toujours s'exprimer au moyen de dénumérants simples, c'est-à-dire appartenant chacun à une seule équation, et l'on trouvera sans difficulté que la différence entre les deux dénumérants dont il est ici question sera le coefficient de \(t^n\) dans la fonction génératrice
\[G=\frac{1+t^8+t^9+t^{10}+t^{18}}{(1-t^2)(1-t^3)(1-t^4)(1-t^5)(1-t^6)(1-t^7)}.\tag{1}\]

\NFolio{S3}{53}Ce résultat est parfaitement d'accord avec l'expression donnée par M. Cayley dans son \emph{Second Memoir on Quantics}, c'est-à-dire
\[\frac{(1-x)(1+x-x^3-x^4+x^6+x^7+x^8+x^9+x^{10}-x^{12}-x^{13}+x^{15}+x^{16})}{(1-x^2)^2(1-x^3)^2(1-x^4)(1-x^5)(1-x^7)};\]
car on trouvera, par un calcul algébrique des plus simples, que ces deux fonctions génératrices sont identiques en valeur.

En vertu de la forme donnée à \(G\) dans l'équation (1), on peut immédiatement déduire les conséquences suivantes, que je nommerai désormais, si j'ai occasion de les citer, \emph{principes}:

(1) Il existe des invariants, appartenant à la forme binaire octavique des ordres 2, 3, 4, 5, 6, 7, que je nomme les \emph{invariants primaires}.

(2) Il existe quatre invariants des ordres 8, 9, 10, 18, disons \(x\), \(y\), \(z\), \(\theta\), tels, que chaque autre invariant peut s'exprimer comme une fonction linéaire de \(x\), \(y\), \(z\), \(\theta\), les coefficients et le terme constant de telle fonction étant des fonctions rationnelles et entières des invariants primaires.

(3) Il sera impossible de former aucune équation linéaire de la nature exprimée plus haut entre \(x\), \(y\), \(z\), \(\theta\).

(4) \(x\), \(y\), \(z\) seront indépendants entre eux. Quant à \(\theta\), il y aura deux hypothèses à faire: ou il est indépendant de \(x\), \(y\), \(z\), ou l'on peut prendre pour sa valeur une fonction linéaire quelconque de \(xz\) et \(y^2\).

Je démontrerai que la dernière hypothèse doit être rejetée, c'est-à-dire qu'il existe en effet un invariant fondamental de l'ordre 18, de sorte que le système complet des invariants se composera de six, que je nomme \emph{primaires}, dont les ordres sont 2, 3, 4, 5, 6, 7, et cinq dont les ordres sont 0, 8, 9, 10, 18, que je nommerai \emph{secondaires}, car on ne doit jamais oublier que la constante 1 est un invariant du degré zéro.

Traitons désormais les invariants primaires comme des constantes, cela facilitera beaucoup la parole dans cette dissertation.

Supposons que \(y^2\), \(zx\) ne puissent pas s'exprimer séparément comme fonctions linéaires de \(x\), \(y\), \(z\), 1; puisque, pour une valeur quelconque de \(x\), \(y\), \(z\), on peut substituer \(ax+b\), \(cy+d\), \(ez+fx+g\), on verra facilement qu'on peut instituer les équations suivantes entre \(x\), \(y\), \(z\):
\[xz-y^2=T,\tag{2}\]
\[x^2=Ax+By+Cz+D,\tag{3}\]
\[xy=A'x+B'y+C'z+D',\tag{4}\]
\[yz=L'x+M'y+N'z+P',\tag{5}\]
\[z^2=Lx+My+Nz+P,\tag{6}\] \NFolio{S3}{54}où l'on remarquera que l'on a fait disparaître le terme \(xz\) ou \(y^2\) dans l'équation pour \(z^2\) par le moyen du multiplicateur arbitraire \(\lambda\Sic{31}\), qu'on peut ajouter à \(z\). Multiplions
\[\begin{array}{lll} \text{(2)} & \text{par} & x\text{ et }z,\\ \text{(3)} & & y,\\ \text{(4)} & & x\text{ et }z,\\ \text{(5)} & & x\text{ et }z,\\ \text{(6)} & & y. \end{array}\]

Il est facile de voir qu'en faisant les éliminations dialytiques convenables, on obtiendra cinq équations linéaires entre \(x\), \(y\), \(z\), \(xz\), \(y^2\), 1. De plus, dans chacune de ces équations, le coefficient de \(xz\) doit être égal à celui de \(y^2\); car, si c'est combiné avec (2), on trouvera \(xz\) et \(y^2\) comme fonctions linéaires contraires à l'hypothèse de \(x\), \(y\), \(z\). Ainsi chacune de ces cinq équations doit être une identité et fournira ainsi cinq liaisons entre les coefficients, de sorte qu'on pourrait attendre de trouver vingt-cinq de ces liaisons; mais, en faisant le calcul, on trouvera qu'il n'y a plus que onze indépendantes, que j'écris de la manière suivante:

(1) Le groupe \(B'=A\), \(C'=B\), \(L'=M\), \(M'=N\), \(N'=A'\); de sorte que l'on peut substituer respectivement les lettres
\[\begin{matrix} A, & B, & C,\\ K, & A, & B,\\ M, & N, & K,\\ L, & M, & N, \end{matrix}\]
au lieu de
\[\begin{matrix} A, & B, & C,\\ A', & B', & C',\\ L', & M', & N',\\ L, & M, & N. \end{matrix}\]

Il y aura encore un groupe de cinq équations que voici:
\[D=BK-CN,\tag{12}\]
\[P=MK-AL,\tag{13}\]
\[D'=CM-AK,\tag{14}\]
\[P'=LB-NK,\tag{15}\]
\[T=CL-K^2,\tag{16}\]
et finalement
\[CL-AN=0.\tag{17}\]

\NFolio{S3}{55}Mais on peut obtenir encore une nouvelle équation identique en multipliant (2) par \(xz\), (3) par (6), et (4) par (5); car on a
\[xzT=x^2.z^2-xz\Sic{32}.yz.\]
Les cinq liaisons qui en résultent seront indépendantes entre elles-mêmes, mais une d'elles ne sera qu'une répétition de (16). Les quatre qui restent sont toutes nouvelles et peuvent s'écrire
\[2(KBM-CMN-ALB+ANR\Sic{33})=0,\tag{18}\]
\[LB^2-2KNB+CN^2+AT=0,\tag{19}\]
\[CM^2-2AKM+LA^2+NT=0,\tag{20}\]
\[2(BM-AN)T=0.\tag{21}\]

Ainsi l'on a
\[\text{ou }T=0,\quad\text{ou }BM=AN.\]

Si \(BM=AN\), on obtient, en combinant avec (18) et (19), \(AT=0\), et, en combinant avec (18) et (20), \(NT=0\). Donc
\[\text{ou }T=0,\quad\text{ou }A=0,\quad N=0,\quad\text{et }BM=0.\]
Mais si
\[N=0\text{ et }B=0,\quad D=0,\]
et si
\[A=0\text{ et }M=0,\quad P=0.\]
Donc
\[\text{ou }T=0,\quad\text{ou }A=0,\quad B=0,\quad D=0,\quad\text{ou }N=0,\quad M=0,\quad P=0.\]
Donc on a
\[xz=y\Sic{34},\quad\text{ou }x^2=Cz,\quad\text{ou }z^2=Lx;\]
mais chacune de ces équations est inadmissible. Donc l'hypothèse que \(\theta\) n'est pas indépendant est fausse, et nous avons établi que les invariants \emph{secondaires} de la forme binaire octavique sont respectivement de l'ordre
\[0, 8, 9, 10, 18.\]

J'ajoute que, pour obtenir les \emph{principes} qui ont conduit à ce résultat, on n'a besoin de s'appuyer sur aucune autre chose que la forme même de la fonction génératrice prise en conjonction avec la vérité intuitive que chaque combinaison d'invariants est elle-même un invariant.

\ShortRule
A cause d'une erreur qui s'est glissée dans le \emph{Second Memoir on Quantics} de M. Cayley, dans son explication des conséquences qui découlent de la fonction génératrice pour les covariants appartenant aux formes au-dessus du quatrième et les invariants au-dessus du sixième degré, on a pensé (voir \emph{Théorie des formes binaires}, de M. Faà de Bruno, p. 150) que la théorie elle-même est en défaut et que les équations linéaires qui conduisent à cette fonction, après qu'un certain point est passé, cessent d'être indépendantes. J'ai examiné cette question de près et j'arrive à la \emph{certitude} du contraire. \NFolio{S3}{56}En effet, l'indépendance de ces équations est une conséquence d'un théorème très-curieux que j'ai découvert, un théorème plutôt de position que d'arithmétique que voici. Prenons trois nombres quelconques \(i\), \(j\), \(w\) avec la seule condition que \(w\) ne soit pas plus grand que \(\frac{ij}{2}\). Formons toutes les combinaisons possibles avec les chiffres 0, 1, 2, \(\ldots\), \(i\), qui donnent la somme \(w\): que le nombre de ces partitions soit \(m\) et qu'elles soient nommées \(P_1\), \(P_2\), \(\ldots\), \(P_m\).

De même formons toutes les partitions semblables avec la somme \(w-1\), que leur nombre soit \(\mu\) et nommons-les \(\Pi_1\), \(\Pi_2\), \(\ldots\), \(\Pi_\mu\).

On doit observer que le nombre \(m\) ne peut jamais devenir plus petit que \(\mu\), à cause de la condition que \(w\) n'est pas plus grand que \(\frac{ij}{2}\).

Quand un \(\Pi\) quelconque, disons \(\Pi_\lambda\), peut être déduit d'un \(P\) quelconque, disons \(P_l\), par moyen de diminuer un des chiffres qui y entrent par l'unité, je nomme \(\Pi_\lambda\) une dérivée de \(P_l\) et dans le cas contraire une non-dérivée.

Formons un rectangle de \(m\) sur \(\mu\) et à la tête des colonnes écrivons les sommes \(P\) et à côté de chaque ligne les sommes \(\Pi\). De cette manière on peut dire que chaque place dans le rectangle aura une certaine longitude désignée par un \(P\) et une latitude désignée par un \(\Pi\). Dans chaque place dont la latitude est une \emph{dérivée} de la longitude, écrivons un signe quelconque, par exemple une croix, et dans toutes les autres places insérons des zéros. Par une diagonale d'une \emph{matrice} carrée, comprenons une combinaison quelconque des positions occupées par ces éléments qui entrent dans la valeur du déterminant qui y appartient. Ces diagonales se diviseront, selon la règle élémentaire pour le calcul des déterminants, en deux espèces positives et négatives. De plus on peut sous-entendre par une diagonale \emph{effective} une diagonale dans laquelle il n'entre nul \emph{zéro}.

Or, avec le rectangle dont j'ai parlé, formons toutes les matrices carrées \emph{complètes} possibles, c'est-à-dire des carrés de \(\mu^2\) plans\Sic{35}. Il peut arriver que, pour un certain nombre d'entre elles, il n'y aura nulle diagonale effective, mais on peut démontrer qu'il en existe toujours une au moins qui possède une ou plusieurs diagonales. S'il n'y a qu'une seule diagonale effective, évidemment le déterminant ne peut pas s'évanouir; mais s'il y en a plusieurs, alors je dis que toutes ces diagonales effectives pour un déterminant donné porteront le même signe, de sorte que, si l'on donne des valeurs positives quelconques aux éléments désignés par des croix, la somme des produits qui correspondent à ces diagonales ne peut pas devenir égale à zéro. Cette proposition, fort remarquable, suffit pour démontrer la suffisance de la règle mise en doute par M. de Bruno. Pour trouver le nombre total de covariants appartenant à une forme donnée du degré \(i\), d'un ordre donné \(j\) dans les \NFolio{S3}{57}coefficients, et d'un degré donné \(k\) dans les variables, on n'aura qu'à prendre la différence de deux dénumérants de deux systèmes de deux équations simultanées dans l'une desquelles les termes constants seront \(\frac{ij-k}{2}\) et dans l'autre \(\frac{ij-k}{2}-i\Sic{36}\). Comme conséquence de ce théorème, il est facile de démontrer que le nombre total des covariants de l'ordre \(j\) n'est autre chose que le nombre de manières de former la somme \(\frac{ij}{2}\) ou \(\frac{ij-1}{2}\) avec \(j\) des chiffres 0, 1, 2, 3, \(\ldots\), \(i\).

Toutes ces conclusions se trouvent peut-être étendues à des \emph{systèmes} de formes binaires.

Par exemple, si l'on considère le cas de deux formes binaires seulement, disons des degrés \(i\) et \(i'\), et si, pour plus de simplicité, on traite le problème du nombre \emph{total} de covariants de l'ordre \(j\) dans ces coefficients par rapport à une des deux formes, et \(j'\) par rapport à l'autre, ce nombre sera le dénumérant d'un système ternaire d'équations simultanées en nombres entiers, que voici:
\[y+2z+3t\Sic{37}+\ldots+it+\eta+2\zeta+\ldots+i'\tau=\frac{ij+i'j'+\epsilon}{2},\tag{1}\]
\[x+y+z+\ldots+t=j,\tag{2}\]
\[\zeta\Sic{38}+\eta+\ldots+\tau=j',\tag{3}\]
\(\epsilon\) étant égal à zéro si \(ij+i'j'\) est pair, et à \(-1\) dans le cas contraire, et ainsi, en général, pour un système contenant un nombre de formes quelconques.

Le théorème qui porte à la démonstration de l'indépendance des équations linéaires dont il a été fait mention plus haut peut être mis sous une forme plus générale, que voici:

Soit \(Q\) une quantité\Sic{39} quelconque d'un ou plusieurs systèmes de variables \(x\), \(y\), \(z\), \(\ldots\), \(x'\), \(y'\), \(\ldots\), \(x''\), \(y''\), \(\ldots\).

Prenons l'émanant de cette quantité\Sic{40} par rapport à \(\xi\), \(\eta\), \(\ldots\), \(\xi'\), \(\eta'\), \(\ldots\), \(\xi''\), \(\eta''\), \(\ldots\).

Substituons, pour \(\xi\), \(\eta\), \(\ldots\), des fonctions linéaires \emph{omnipositives} quelconques de \(x\), \(y\), \(z\ldots\), pour \(\xi'\), \(\eta'\), \(\ldots\) des fonctions linéaires \emph{omnipositives} de \(x'\), \(y'\), \(\ldots\), de sorte qu'on obtiendra une nouvelle quantité tout à fait semblable\Sic{41}, dans sa constitution, à \(Q\), mais dont les coefficients seront fonctions linéaires des coefficients de \(Q\). Alors je dis que ces fonctions linéaires seront nécessairement indépendantes entre elles. Par une fonction linéaire omnipositive on comprendra facilement que je désigne une fonction linéaire dont tous les coefficients sont des quantités qui ne sont ni négatives ni nulles.

\UnitStart{7}{PAPER 7}{7. Sur une méthode algébrique pour obtenir l'ensemble des invariants et des covariants fondamentaux d'une forme binaire et d'une combinaison quelconque de formes binaires}
\NFolio{S3}{58}\PaperTitle{Sur une méthode algébrique pour obtenir l'ensemble des invariants et des covariants fondamentaux d'une forme binaire et d'une combinaison quelconque de formes binaires}
\SourceLine{\emph{Comptes Rendus}, \textsc{lxxxiv}. (1877), pp. 1113--1116, 1211--1213.}
\textsc{J'ai} complètement résolu ce grand problème de trouver le système complet des invariants et covariants fondamentaux, que j'appellerai désormais les radicaux (\emph{grundformen}) d'une forme binaire ou d'une combinaison quelconque de formes binaires, par une méthode purement algébrique tirée de l'équation partielle différentielle, à laquelle chaque \emph{différentiant} binaire est assujetti. Par le mot \emph{différentiant}, je désigne une fonction rationnelle quelconque des différences des racines d'une forme binaire donnée ou de chacune de telles formes, s'il y en a plus d'une, données. A l'aide de cette équation, j'obtiens une fonction, dite \emph{génératrice} pour le système, sous la forme d'une fraction rationnelle contenant une variable, en raison du nombre des formes dans le système donné, laquelle fraction étant développée d'une telle façon que, dans la série qui en résulte, toutes les puissances des variables portent des indices positifs; le coefficient de chacune de ces puissances répondra au nombre des covariants ou invariants, linéairement indépendants, dont le degré et les ordres sont égaux respectivement aux indices de la puissance. Pour obtenir les radicaux (\emph{grundformen}) du système, cette fonction doit être présentée, non sous sa forme réduite, mais d'une telle façon, que les indices des facteurs dont le dénominateur sera composé répondront chacun au degré et aux ordres d'un invariant ou covariant actuellement existant, comme il est toujours possible de le faire. Alors les indices du dénominateur répondront aux indices, pour ainsi dire, d'un radical appartenant à ce que j'appelle la \emph{classe des primaires}.

Les radicaux secondaires seront obtenus au moyen du numérateur de la génératrice, en soumettant à une règle très-simple de \emph{tamisement} l'ensemble des termes portant des coefficients positifs qui s'y présentent. J'ajouterai, pour plus de clarté, la génératrice dans quatre cas où j'aurai \NFolio{S3}{59}le moyen de comparer mes résultats avec ceux de M. le professeur Gordan. Pour les trois premiers cas, l'accord entre les deux méthodes est parfait; pour le quatrième cas, sur trente radicaux donnés par M. Gordan, vingt-huit se présentent dans mon résultat, les deux qui manquent ayant disparu dans le procédé dit de \emph{tamisement}. J'ai démontré catégoriquement que M. Gordan s'est trompé sur ces deux formes en les supposant fondamentales; elles doivent être et sont, en effet, décomposables, c'est-à-dire peuvent être exprimées comme sommes de combinaisons des radicaux inférieurs, de sorte que, pour un système de deux formes du quatrième degré, le nombre des covariants fondamentaux biquadratiques est 7 et des covariants du sixième degré 5, et non pas 8 et 6, comme M. Gordan l'avait pensé. J'ai même déterminé les coefficients numériques qui entrent dans ces deux sommes, de sorte qu'il ne reste pas la moindre ombre de doute sur la justesse de cette rectification. C'est le grand avantage que possède cette nouvelle méthode sur l'ancienne. De l'aveu même de M. Gordan, on ne peut jamais, en se servant de cette méthode (la méthode des hyperdéterminants), s'assurer d'une manière absolue que les formes réputées fondamentales sont telles en effet. Dans ma méthode, qui distingue les radicaux en deux classes, les primaires se présentent immédiatement à première vue, et les secondaires s'obtiennent en \emph{tamisant} (selon une règle numérique des plus simples) un ensemble de formes qui se présentent simultanément avec les primaires.

(1) Soit donnée une seule forme binaire du cinquième degré.

La génératrice, sous sa forme canonique, sera la fraction dont le dénominateur est
\[(1-t^4)(1-t^8)(1-t^{12})(1-tu^5)(1-t^2u^6)(1-t^2u^2)\Sic{42}\]
et le numérateur
\[\begin{aligned} 1+t^{18}&+(t^5+t^7+t^{11}+t^{13})v+(t^6+t^8+t^{10}+t^{12}+t^{16}-t^{20})v^2\\ &+(t^3+t^5+t^9+t^{11})v^3+(t^4+t^6+t^8+t^{10}+t^{14}-t^{18})v^4\\ &+(t^3+t^7+t^9-t^{19})v^5+(t^4-t^{14}-t^{15}\Sic{43}-t^{20})v^6\\ &+(t^5-t^9-t^{13}-t^{15}-t^{17}-t^{19})v^7-(t^{12}+t^{14}+t^{18}+t^{20})v^8\\ &+(t^3-t^7-t^{11}-t^{13}-t^{15}-t^{17})v^9-(t^{10}+t^{12}+t^{16}+t^{18})v^{10}\\ &-(t^5+t^{23})v^{11}. \end{aligned}\]

On déduit immédiatement du dénominateur 4, 0; 8, 0; 12, 0, trois invariants, 1, 5; 2, 6; 2, 2, trois covariants (dont le premier est la forme donnée elle-même); ces sept\Sic{44} formes sont les radicaux primaires de la forme donnée.

Pour trouver les radicaux secondaires, on soumet au procédé de \emph{tamisement} les formes ayant pour indices
\[\begin{gathered} 18, 0; 5, 1; 7, 1; 11, 1; 13, 1; 6, 2; 8, 2; 10, 2; 12, 2; 16, 2; 3, 3; 5, 3;\\ 9, 3; 11, 3; 4, 4; 6, 4; 8, 4; 10, 4; 14, 4; 3, 5; 7, 5; 9, 5; 1, 6; 1, 7\Sic{45}. \end{gathered}\]

\NFolio{S3}{60}La règle de tamisement enseigne à négliger les couples 10, 2; 12, 2; 16, 2; 11, 3;\Sic{46} 10, 4; 14, 4; 9, 5, parce que ces couples se forment en additionnant des couples inférieurs (l'addition des couples \(f.g\), \(h.k\) signifie le couple \((f+k\Sic{47}).(g+k)\)). Il reste dix-sept couples qui répondent aux ordres et aux degrés des radicaux secondaires.

Voici la règle générale pour le tamisement:

Supposons que par le tamisement on ait déjà obtenu un certain nombre de couples irréductibles et qu'on trouve un nouveau couple \(i.j\) avec le coefficient \(\mu\). On détermine le nombre \(M\) de manière à former ce dernier couple en additionnant les couples inférieurs avec eux-mêmes ou les uns avec les autres. Alors, si \(M\) est inférieur à \(\mu\), on aura \((\mu-M)\) radicaux secondaires avec les indices \(i.j\), on comptera \(\mu-M\) fois ce couple et l'on continuera le procédé de tamisement comme auparavant. Si \(\mu-M\) est zéro ou négatif, il n'y aura aucun secondaire du type \(i.j\). Dans le dernier cas, la valeur numérique de la différence \(\mu-M\) indiquera l'existence de ce nombre de rapports syzygétiques entre les radicaux des deux espèces des degrés \(i\) pour les coefficients et \(j\) pour les variables.

Dans le cas traité ci-dessus, toutes les valeurs de \(\mu\) sont l'unité. Il résulte de ce qui a été fait que l'ensemble du système radical contient vingt-trois formes que l'on trouvera identiques avec celles données par Clebsch dans son \emph{Traité sur les formes binaires}, p. 277.

(2) Prenons la forme binaire du sixième degré. On trouve pour génératrice la fraction dont le dénominateur est
\[(1-t^2)(1-t^4)(1-t^6)(1-t^{10})(1-t^2v^4)(1-t^2v^8)(1-tv^6)\]
et le numérateur
\[\begin{aligned} (1+t^{15})&+(t^3+t^5+t^7+t^8+t^{10}+t^{12})v^2\\ &+(t^4+t^5+t^6+t^7+t^8+t^9+t^{10}+t^{11}+t^{13}-t^{17})v^4\\ &+(t^3+t^4+2t^6+t^8+t^9+t^{11}-t^{16})v^6\\ &+(t^3+t^5+t^7-t^{13}-t^{15}-t^{17})v^8\\ &+(t^4-t^9-t^{11}-t^{12}-2t^{14}-t^{16}-t^{17})v^{10}\\ &+(t^3-t^7-t^9-t^{10}-t^{11}-t^{12}-t^{13}-t^{14}-t^{15}-t^{16})v^{12}\\ &-(t^5+t^{20})v^{16}-(t^8+t^{10}+t^{12}+t^{13}+t^{15}+t^{17})v^{14}. \end{aligned}\]

Le procédé de tamisement fera disparaître
\[6, 4; 8, 4; 10, 4; 11, 4; 13, 4; 8, 6; 9, 6; 11, 6; 7, 8.\]

Il y aura donc sept radicaux primaires et dix-neuf secondaires, en tout les vingt-six \emph{bildungen} posés par Clebsch (\emph{Formen binären}, p. 296).

\NFolio{S3}{61}(3) Prenons le système comprenant deux formes binaires, l'une biquadratique, l'autre quadratique. En faisant rapporter la variable \(T\) à la quadratique et \(t\) à la biquadratique, je trouve que la génératrice, sous sa forme canonique, aura pour dénominateur
\[(1-t^2)(1-t^3)(1-T^2)(1-T^2t)(1-T^2t^2)(1-Tv)(1-tv^2)(1-t^2v^2)\Sic{48}\]
et pour numérateur
\[\begin{aligned} (1+T^3t^3)&+[(T+T^2)t+(T+T^2)t^2+(T^2-T^4)t^3]v^2\\ &+[Tt+Tt^2+(T-T^3)t^3-T^3t^4-T^3t^5]v^4\\ &+[(1-T^2)t^3-(T^2+T^3)t^4-(T^2+T^3)t^5]v^6-(Tt^3+T^4t^6)v^8. \end{aligned}\]

Ici aucun des termes du numérateur ne disparaît par l'opération du tamisement, et il y aura 8 primaires, 10 secondaires, 18 \emph{grundformen} en tout, ce qui est d'accord avec les résultats déjà obtenus. (Voir \emph{Salmon's Lessons}, \(3^{\text{e}}\) édition, p. 200.)

Finalement, je considérerai le cas \emph{crucial}, où M. Gordan et moi nous sommes en désaccord, de deux formes biquadratiques. Pour plus de brièveté, je ne donnerai que la première moitié des termes du numérateur; on peut obtenir le reste de ces termes (qui n'influe nullement sur le résultat, tous les coefficients positifs dans cette partie, 25 en nombre, s'évanouissant dans le procédé de \emph{tamisement}) par la règle suivante: \emph{A chaque terme, dans la première partie, correspondra un terme dans la seconde partie du numérateur, tel que le produit des deux termes sera \(T^7.t^7.v^{14}\).}

Or je dis que le dénominateur de la génératrice sera
\[\begin{gathered} (1-T^2)(1-T^3)(1-t^2)(1-t^3)(1-Tt)(1-Tt^2)(1-tT^2)(1-Tv^4)\\ (1-T^2v^4)(1-tv^4)(1-t^2v^{14}\Sic{49}), \end{gathered}\]
et la première partie du numérateur (la seule effective) sera
\[\begin{aligned} &(1+T^2t^2+T^4t^4)\\ &+[(Tt)+(T^2t+Tt^2)+(Tt^3+T^2t^2+T^3t)+(T^2t^3+T^3t^2)+T^3t^3]v^2\\ &+(Tt+Tt^2+T^2t+T^2t^2+T^3t^3+T^4t^3+T^3t^4-T^5t^4-T^4t^5-T^6t^4-T^4t^6)v^4\\ &+[(Tt+T^3+T^2t+Tt^2+t^3+T^2t^2-Tt^4-T^2t^3-T^3t^2-T^4t\\ &-Tt^5-2T^2t^4-3T^3t^3-2T^4t^2-T^5t-T^5t^2-2T^4t^3\\ &-2T^3t^4-T^2t^5-T^3t^5-T^5t^3)]v^6. \end{aligned}\]

Par l'opération de \emph{tamisement} opérée sur les termes du numérateur, il ne restera que les triplets
\[\begin{aligned} &2.2.0, 1.1.2, 2.1.2, 1.2.2, 1.3.2, 2.2.2, 3.1.2, 2.3.2, 3.2.2,\\ &1.1.4, 1.2.4, 2.1.4,\\ &1.1.6, 3.0.6, 0.3.6, 2.1.6, 1.2.6. \end{aligned}\]

\NFolio{S3}{62}Observez que les triplets \(2.2.4\), \(2.2.6\) disparaissent, comme étant respectivement les sommes de triplets inférieurs. Ainsi il y aura 17 \emph{grundformen} secondaires et 11 primaires, faisant ensemble le nombre 28.

J'ai calculé aussi la génératrice pour la forme du huitième degré; mais elle est trop longue pour être reproduite ici. La partie de cette fonction appartenant aux invariants a été déjà donnée par moi, dans sa forme canonique, dans la première de mes deux Communications récentes à l'Académie.

Le dénominateur est
\[(1-t^2)(1-t^3)(1-t^4)(1-t^5)(1-t^6)(1-t^7);\]
le numérateur est
\[1+t^8+t^9+t^{10}+t^{18}.\]

Je profite de cette occasion pour corriger une erreur dans la Communication que j'avais envoyée par dépêche télégraphique. Les radicaux primaires invariants seront, comme je l'avais remarqué, 6 en nombre et des degrés 2, 3, 4, 5, 6, 7 par rapport aux coefficients; mais les secondaires seront 3 et non pas 4 en nombre et des degrés 8, 9, 10 respectivement. Le tamisement fera disparaître l'indice 18 tout à fait, et, comme dans le cas de deux formes biquadratiques, cette opération de tamisement fait disparaître l'invariant double correspondant au terme \(T^4t^4\) dans le numérateur.

J'ai obtenu la génératrice pour les invariants appartenant à la forme du septième et à la forme du dixième degré; dans cette dernière, c'est fort remarquable, un invariant de degré impair 9 figure parmi les radicaux secondaires. Je crois aussi être sur la voie pour faire l'extension de cette méthode aux formes et systèmes de formes de \emph{dimensions} supérieures à la seconde, c'est-à-dire de formes ternaires, quaternaires, \&c.; mais il faut réserver pour quelque autre occasion ce que j'ai à dire sur ce sujet et sur la méthode dont je me suis servi pour former la fonction génératrice des formes binaires. Je dois ajouter que l'erreur que j'ai commise dans ma démonstration prétendue de l'existence d'un radical du degré 18, pour les formes octaviques binaires, paraît consister dans l'hypothèse, mal fondée, de l'impossibilité de l'existence d'une équation syzygétique, dans laquelle les \(x\), \(y\), \(z\) figurent seulement au premier degré.

\UnitStart{8}{PAPER 8}{8. Sur le vrai nombre des covariants élémentaires d'un système de deux formes biquadratiques binaires}
\NFolio{S3}{63}\PaperTitle{Sur le vrai nombre des covariants élémentaires d'un système de deux formes biquadratiques binaires}
\SourceLine{\emph{Comptes Rendus}, \textsc{lxxxiv}. (1877), pp. 1285--1289.}
\textsc{Dans} une récente Communication que j'ai eu l'honneur d'adresser à l'Académie, j'ai remarqué que ma méthode pour obtenir les \emph{grundformen} d'un système de deux formes biquadratiques ne donne raison qu'à supposer l'existence de 28 invariants et covariants élémentaires, tandis que M. le professeur Gordan en a fourni une Table de 30. J'ai appris qu'outre M. Salmon, qui a adopté les conclusions de M. Gordan sans examen, M. le professeur Bertini pense aussi, de son côté, en avoir confirmé la justesse. Il importe donc dans le plus haut degré au progrès de l'Algèbre que ce point ne puisse rester douteux; c'est pourquoi j'ai pris la liberté d'exposer dans les \emph{Comptes rendus} la preuve concluante que deux des formes données par M. Gordan sont superflues, c'est-à-dire qu'elles ne sont en effet que des combinaisons algébriques d'autres formes contenues dans sa Table.

On me présente deux corps qu'on affirme être des corps simples: sans me donner la peine de démontrer (comme il sera facile dans le cas actuel) l'impossibilité qu'il en existe de tels possédant les caractères qu'on leur attribue; je vais démontrer l'erreur de cette affirmation, en effectuant pour ainsi dire leur décomposition sous les yeux mêmes du lecteur.

Le travail de cette décomposition sera beaucoup abrégé par la considération suivante. Quand le premier terme d'un covariant quelconque est donné, le covariant lui-même est donné; car, en vertu de l'équation différentielle partielle à laquelle chaque covariant satisfait, de ce premier terme découlent tous les autres au moyen d'opérations explicites de différentiation et d'addition exclusivement. Ainsi, pour prouver qu'un covariant donné est la somme d'autres covariants, il suffit de démontrer que le coefficient du premier terme de l'un est la somme des coefficients des premiers termes des autres.

Or servons-nous en général du symbole \(ijk\) pour désigner le coefficient de \(x^k\) dans un covariant élémentaire dont l'ordre, par rapport aux coefficients \NFolio{S3}{64}d'une forme biquadratique binaire donnée, est \(i\), par rapport aux coefficients d'une autre forme semblable \(j\), et dont le degré, relatif aux variables \(x\), \(y\), est \(k\).

Posons
\[a, 4b, 6c, 4d, e,\quad\alpha, 4\beta, 6\gamma, 4\delta, \epsilon\]
pour les coefficients des deux formes biquadratiques données.

Alors, en suivant les prescriptions données par M. Gordan lui-même, on trouvera facilement les valeurs suivantes pour les invariants et covariants fondamentaux dont l'existence n'est pas douteuse, c'est-à-dire
\[\begin{aligned} &1.1.2=a\delta-3b\gamma+3c\beta-d\alpha\Sic{50},\quad 1.1.4=a\gamma-2b\beta+c\alpha,\\ &1.1.0=a\epsilon-4b\delta+bc\Sic{51}\gamma-4d\beta+e\alpha,\quad 1.1.6=a\beta-b\alpha,\\ &1.0.4=a,\\ &1.2.2=a(\gamma\delta-\beta\epsilon)+b(\alpha\epsilon+2\beta\delta-3\gamma^2)+3c(\beta\gamma-\alpha\delta)+2d(\alpha\gamma-\beta^2),\\ &0.1.4=\alpha,\\ &2.1.2=\alpha(be-cd)-\beta(ae+2bd-3c^2)+3\gamma(ad-bc)-2\delta(ac-b^2). \end{aligned}\]

On comprend que dans ce qui précède j'aie réduit chaque expression à sa forme numérique la plus simple. Le signe algébrique est disponible à volonté, et j'ai attribué à chacune le signe le plus commode pour mettre en évidence le rapport numérique qui lie le produit de chaque couple à la forme \(2.2.6\) dite \emph{élémentaire} par M. Gordan, dont la valeur (voir \emph{Salmon's Lessons on higher Algebra}, \(3^{\text{e}}\) édition, p. 206) est obtenue de la manière suivante. Dans la \emph{hessienne} d'une des formes données pour \(x\), \(y\), écrivez \(x_1\), \(y_1\), dans l'autre \(x_2\), \(y_2\). Multipliez ces deux hessiennes ainsi modifiées ensemble et opérez sur ce produit avec le symbole \(\left(\frac{d}{dx_1}\frac{d}{dy_2}-\frac{d}{dx_2}\frac{d}{dy_1}\right)^2\), et, dans le résultat, remplacez \(x_1\), \(x_2\) par \(x\); \(y_1\), \(y_2\) par \(y\); c'est la méthode de M. Gordan pour obtenir sa forme \(2.2.6\), traduite dans le langage des hyperdéterminants. Moins 6 fois ce résultat pris dans sa forme arithmétique réduite (et affectée d'un signe algébrique convenable) sera la somme des quatre produits précédents, comme on le verra par la Table ci-jointe, où l'on remarquera que la somme des chiffres de chaque colonne sera égale à zéro.

La manière de comprendre cette Table s'explique d'elle-même. Par exemple, la seconde ligne enseigne que le produit \(1.1.0\) par \(1.1.6\) sera égal à
\[[a^2\beta\epsilon-ab\alpha\epsilon-4ab\beta\delta+6ac\beta\gamma\ldots],\]
et de même pour les autres lignes. La dernière ligne montre que la forme de l'ordre 2 dans chaque système de coefficients et du degré 6 en \(x\) et \(y\), citée par M. Gordan comme un covariant fondamental calculé selon la règle donnée par lui, aura le coefficient de \(x^6\) égal à
\[ac\alpha\delta-ac\beta\gamma-b^2\alpha\delta+b^2\beta\gamma-ad\alpha\gamma+ad\beta^2+bc\alpha\gamma-bc\beta^2.\]

\NFolio{S3}{65}\Center{A.---\textsc{Table} \emph{pour effectuer la décomposition de la forme dite élémentaire du type \(2.2.6\) de M. Gordan}}
\begingroup\predisplaypenalty=10000\noindent \[\begin{gathered}
\end{gathered}\]\par\endgroup

\Center{B.---\textsc{Table} \emph{pour effectuer la décomposition de la forme dite élémentaire du type \(2.2.4\) de M. Gordan}}
\begingroup\predisplaypenalty=10000\noindent \Wide{\normalsize}{2.4pt}{\[\begin{gathered}%
\end{gathered}\]}\par\endgroup

\NFolio{S3}{66}Je passe à la considération de la forme \(2.2.4\), et, comme dans le cas précédent, je me sers du symbole \(ijk\) pour représenter le coefficient principal dans le covariant dont les ordres et le degré sont \(i\), \(j\), \(k\).

On trouvera
\[\begin{aligned} &1.1.2=a\delta-3b\gamma+3c\beta-d\alpha,\\ &1.1.0=-a\epsilon+4b\delta-6c\gamma+4d\beta-e\alpha,\quad 1.1.4=a\gamma-2b\beta+c\alpha,\\ &0.2.0=\alpha\epsilon-4b\Sic{53}\delta+3\gamma^2,\quad 2.0.4=ac-b^2,\\ &2.0.0=ae-4bd+3c^2,\quad 0.2.4=\alpha\gamma-\beta^2,\\ &1.0.4=a,\\ &1.2.0=e(\alpha\gamma-\beta^2)-2d(\alpha\delta-\beta\gamma)\\ &\quad+c(\alpha\epsilon+2\beta\delta-3\gamma^2)-2b(\beta\epsilon-\gamma\delta)+a(\gamma\epsilon-\delta^2),\\ &0.1.4=\alpha,\\ &2.1.0=\epsilon(ac-b^2)-2\delta(ad-bc)\\ &\quad+\gamma(ae+2bd-3c^2)-2\beta(be-cd)+\alpha(ce-d^2). \end{aligned}\]

Finalement la forme de M. Gordan, dont le coefficient principal est représenté par \([2.2.4]\), s'obtient tout à fait comme la forme correspondant à \([2.2.6]\) dans le cas précédent, avec la seule exception que l'opérateur différentiel sur le produit des hessiennes sera la puissance quatrième au lieu de la puissance deuxième du symbole \(\frac{d}{dx_1}\frac{d}{dy_2}-\frac{d}{dx_2}\frac{d}{dy_1}\). Cette opération donnera
\[(b^2-ac)(\alpha\epsilon+2\beta\delta-3\gamma^2)+(\beta^2-\alpha\gamma)(ae+2bd-3c^2)+3(ad-bc)(\alpha\delta-\beta\gamma)\]
pour valeur de \([2.2.4]\), ou plutôt je préférerai considérer cette fonction comme la valeur de \(-[2.2.4]\). Alors on trouvera que 2 fois \([2.2.4]\) sera la somme des six produits précédents, comme on le voit par la Table ci-contre, où l'on remarquera que la somme de chaque colonne donne la somme zéro, comme dans le cas précédent.

J'ajouterai seulement que cette preuve éclatante de l'insuffisance de la méthode de M. Gordan et de son école, pour séparer les formes véritablement élémentaires des formes superflues qui s'y rattachent (insuffisance reconnue par M. Gordan lui-même de la manière la plus loyale dans son discours inaugural prononcé à Erlangen), n'ôte rien à la valeur immense du service qu'il a rendu à l'Algèbre, en ayant le premier démontré l'existence d'une limite au nombre de ces formes.

\UnitStart{9}{PAPER 9}{9. Théorie pour trouver le nombre des covariants et des contrevariants d'ordre et de degré donnés linéairement indépendants d'un système quelconque de formes simultanées contenant un nombre quelconque de variables}
\NFolio{S3}{67}\PaperTitle{Théorie pour trouver le nombre des covariants et des contrevariants d'ordre et de degré donnés linéairement indépendants d'un système quelconque de formes simultanées contenant un nombre quelconque de variables}
\SourceLine{\emph{Comptes Rendus}, \textsc{lxxxiv}. (1877), pp. 1359--1361, 1427--1430.}
\textsc{Pour} plus de clarté, je commencerai par le cas d'une seule forme du degré \(n\) à \(k\) variables. On se propose de trouver le nombre: (1) des covariants, (2) des contrevariants linéairement indépendants de degré \(i\) par rapport aux coefficients et d'ordre \(j\) par rapport aux variables.

(1) \emph{Cas des covariants.}---Écrivons
\[\sigma=\frac{in+(k-1)i}{k}\Sic{54},\quad\sigma'=\sigma+1,\]
et trouvons toutes les solutions en nombres positifs et entiers des équations
\[a_0+a_1+a_2+\ldots+a_n=i,\tag{1}\]
\[a_1+2a_2+\ldots+na_n=\sigma.\tag{2}\]

Pour une solution quelconque de ces équations, soit \(S\) le nombre des \emph{invariants} indépendants appartenant à un système de formes des degrés \(n\), \(n-1\), \(n-2\), \(\ldots\), contenant chacun \(k-1\) variables, les ordres de ces invariants quant aux coefficients de ces formes étant respectivement
\[a_0, a_1, a_2, \ldots, a_{n-1},\]
nous obtiendrons ainsi une somme de nombres que je nommerai \(\Sigma S\).

Formons le même système d'équations en \(a'\), comme plus haut avec des \(a\), avec la différence d'écrire \(\sigma'\) au lieu de \(\sigma\), et soit \(S'\) le nombre des \emph{contrevariants linéaires} appartenant au même système de formes qu'auparavant, les ordres de ces contrevariants par rapport aux coefficients étant respectivement
\[a'_0, a'_1, a'_2, \ldots, a'_{n-1};\] \NFolio{S3}{68}nous obtiendrons ainsi une seconde somme \(\Sigma S'\); la différence \(\Sigma S-\Sigma S'\) sera le nombre de covariants du degré \(i\) et de l'ordre \(j\) pour la forme du \(n^{\text{ième}}\) degré à \(k\) variables.

(2) \emph{Cas des contrevariants.} Écrivons
\[\sigma=\frac{in-(k-1)j}{k},\quad\sigma'=\sigma-1,\]
et, avec la nouvelle valeur de \(\sigma\), trouvons, comme dans le cas précédent, la valeur de \(\Sigma S\). De même trouvons \(\Sigma S'\), comme auparavant, en nous servant de la nouvelle valeur de \(\sigma'\), mais avec cette différence que, pour trouver un \(S'\) quelconque, il faut calculer le nombre non pas des contrevariants, mais des covariants linéaires des formes correspondantes. \(\Sigma S-\Sigma S'\) sera le nombre des contrevariants du degré \(i\) et de l'ordre \(j\), linéairement indépendants, appartenant à une forme du degré \(n\) à \(k\) variables.

Pour les invariants, on met \(j=0\), et l'on se sert indifféremment de l'une ou de l'autre méthode, c'est-à-dire on écrit
\[\sigma'=\sigma+1\text{ ou }\sigma'=\sigma-1\]
à volonté.

Quand \(k=3\), c'est-à-dire pour les formes ternaires, on comprend, en formant \(S'\), que la distinction entre les covariants et les contrevariants binaires devient superflue, puisque à chaque covariant d'une forme binaire correspond un contrevariant, et \emph{vice versâ}.

Quand \(k=2\), en se rappelant que pour un système de formes \emph{unitaires} simultanées
\[a_0x^n, a_1x^{n-1}, a_2x^{n-2}, \ldots, a_{n-1}x\]
chaque combinaison des coefficients est un invariant, et multipliée par \(x\) un covariant ou contrevariant unitaire, la règle pour trouver le nombre des covariants et des contrevariants binaires revient à la règle connue.

Je passe à présent au cas plus général d'un système de formes \(n_1\), \(n_2\), \(\ldots\), \(n_q\) à \(k\) variables. On cherche le nombre des covariants et des contrevariants du degré \(j\) et des ordres \(i_1\), \(i_2\), \(\ldots\), \(i_q\) quant aux coefficients des formes données.

On écrit dans les deux cas respectivement
\[\sigma=\frac{\pm(k-1)j+\Sigma in}{k};\]
le rapport de \(\sigma'\) à \(\sigma\) reste le même, comme auparavant. Au lieu de l'équation (1), on écrit \(q\) équations de la forme
\[a_{0,q}+a_{1,q}+a_{2,q}+\ldots+a_{nq,q}=i_q[q=1, 2, 3, \ldots, q],\]
et, au lieu de l'équation (2), on écrit la seule équation
\[\Sigma_{q=q}^{q=1}(a_{1,q}+2a_{2,q}+\ldots,+n_qa_{nq,q})=\sigma.\] \NFolio{S3}{69}Alors, pour trouver \(S\), on prend un système de formes à \(k-1\) variables, une de chaque degré de 1 jusqu'à \(n_1\), encore une de chaque degré de 1 jusqu'à \(n_2\), \(\ldots\), et finalement une de chaque degré de 1 jusqu'à \(n_q\), et l'on trouve pour \(S\) le nombre des invariants à \(k-1\) variables, dont les ordres respectifs, par rapport à ces formes, sont les valeurs des \(a\) données pour une solution quelconque des équations écrites plus haut: ainsi l'on obtient \(\Sigma S\); de même, en substituant \(\sigma'\) pour \(\sigma\) et des contrevariants linéaires (si l'on s'occupe des covariants) ou des covariants linéaires (si l'on s'occupe des contrevariants), on trouve la valeur de \(\Sigma S'\), et la différence \(\Sigma S-\Sigma S'\) sera le nombre cherché.

Ainsi l'on voit que le problème pour des systèmes à \(k\) variables se réduit au même problème pour \(k-1\) variables, de sorte que, par déductions successives, le problème est complétement résolu par une méthode arithmétique pour un nombre quelconque de variables.

Avec l'aide de ce principe, on peut construire, simplifier et réduire à la forme canonique une fonction génératrice ayant par rapport aux formes ternaires, quaternaires, etc., le même genre de rapport que la fonction génératrice dont, sous la forme canonique, j'ai déjà donné des exemples pour les formes binaires: c'est de cela que je m'occupe en ce moment; mais ce travail algébrique, quoique d'une nature très-élémentaire, devient, même pour les formes ternaires, extrêmement laborieux.

\ShortRule
Je terminerai cette Note par un seul exemple numérique du calcul indiqué par mon théorème: qu'il soit demandé de trouver le nombre de contrevariants asyzygétiques du douzième ordre et du neuvième degré appartenant à la forme cubique ternaire.

Nous avons ici
\[i=12,\quad\sigma=\frac{3.12-2.9}{3}=6,\quad\sigma'=5.\]
Je forme les deux Tables
\[\begin{array}{|cccc|c|} \hline 0 & 1 & 2 & 3 & S\\ \hline 10 & 0 & 0 & 2 & 0\\ 9 & 1 & 1 & 1 & 1\\ 9 & 0 & 3 & 0 & 1\\ 8 & 2 & 2 & 0 & 3\\ 7 & 4 & 1 & 0 & 5\\ 6 & 6 & 0 & 0 & 2\\ \hline 3^{\text{e}} & 2^{\text{e}} & 1^{\text{re}} &  & 12\\ \hline \end{array}\quad\begin{array}{|cccc|c|} \hline 0 & 1 & 2 & 3 & S'\\ \hline 10 & 0 & 1 & 1 & 0\\ 9 & 2 & 0 & 1 & 1\\ 9 & 1 & 2 & 0 & 3\\ 8 & 3 & 1 & 0 & 7\\ 7 & 5 & 0 & 0 & 0\\ \hline 3^{\text{e}} & 2^{\text{e}} & 1^{\text{re}} &  & 11\\ \hline \end{array}\]

Dans la Table à gauche, en prenant une ligne horizontale quelconque, la somme du produit de chaque chiffre par le chiffre correspondant à la \NFolio{S3}{70}tête de la colonne où il se trouve est égale à 6; dans la Table à droite, cette somme de produits est 5; pour l'une et l'autre, la somme des chiffres de chaque ligne est 12. Les chiffres de ces dernières colonnes ne figurent pas dans les calculs; ces chiffres sont les valeurs des \(S\) et des \(S'\); le nombre d'invariants ou de covariants linéaires appartenant à chaque partition, par exemple à un système composé d'une cubique\Sic{55} quadratique et d'une forme linéaire à deux variables, le nombre des invariants des ordres 8, 2, 2 respectivement pour ces formes est 3, et, appartenant au même système de formes, le nombre des covariants linéaires des ordres 8, 3, 1 quant aux coefficients est 7. La somme des \(S\) étant 12 et des \(S'\) 11, la différence 1 sera le nombre des contrevariants à la forme cubique ternaire du type donné, et ainsi en général.

Comme second exemple, cherchons s'il y a des invariants cubiques pour les courbes du quatrième degré.

Ici
\[i=3,\quad n=4,\quad j=0:\]
donc
\[\sigma=\frac{4.3}{3}=4,\quad\sigma'=\sigma\pm1.\]
Prenons \(\sigma'=3\). On forme les deux Tables
\[\begin{array}{|ccccc|c|} \hline 0 & 1 & 2 & 3 & 4 & S\\ \hline 2 & 0 & 0 & 0 & 1 & 1\\ 1 & 1 & 0 & 1 & 0 & 1\\ 1 & 0 & 2 & 0 & 0 & 1\\ 0 & 2 & 1 & 0 & 0 & 0\\ \hline 4^{\text{e}} & 3^{\text{e}} & 2^{\text{e}} & 1^{\text{re}} & r & 3\\ \hline \end{array}\quad\begin{array}{|ccccc|c|} \hline 0 & 1 & 2 & 3 & 4 & S'\\ \hline 2 & 0 & 0 & 1 & 0 & 0\\ 1 & 1 & 1 & 0 & 0 & 2\\ 0 & 3 & 0 & 0 & 0 & 0\\ \hline 4^{\text{e}} & 3^{\text{e}} & 2^{\text{e}} & 1^{\text{re}} & r & 2\\ \hline \end{array}\]

Tous les chiffres, dans les colonnes \(S\) et \(S'\), correspondent à des résultats ou évidents d'eux-mêmes ou donnés déjà par MM. Clebsch, Gordan et Gundelfinger, sauf la valeur 2 de \(S'\), qui représente le nombre des contrevariants linéaires, non pas seulement par rapport à leurs degrés, mais aussi par rapport à chaque système des coefficients appartenant à un système de trois formes des degrés 4, 3, 2 respectivement. Pour trouver ce nombre, on en forme un nouveau
\[\sigma=\frac{1.4+1.3+1.2-1}{2}=4\]
et un autre
\[\sigma'=(\sigma-1)=3,\]
et l'on prend la différence de deux \emph{dénumérants}: l'un le nombre de solutions en nombres positifs et entiers du système d'équations
\[\begin{gathered} \lambda'+2\lambda''+3\lambda'''+4\lambda^{\text{\textsc{iv}}}+\mu'+2\mu''+3\mu'''+\nu'+2\nu''=4,\\ \lambda+\lambda'+\lambda''+\lambda'''+\lambda^{\text{\textsc{iv}}}=1,\quad\mu+\mu'+\mu''\Sic{56}=1,\quad\nu+\nu'+\nu''=1; \end{gathered}\]
l'autre le dénumérant du même système d'équations quand on remplace \NFolio{S3}{71}4 par 3. On voit facilement que le premier dénumérant est le nombre des combinaisons
\[\begin{matrix} 4 & 0 & 0\\ 3 & 1 & 0\\ 3 & 0 & 1\\ 2 & 2 & 0\\ 2 & 0 & 2\\ 2 & 1 & 1\\ 1 & 3 & 0\\ 1 & 2 & 1\\ 1 & 1 & 2\\ 0 & 2\Sic{57} & 1\\ 0 & 2 & 2 \end{matrix}\]
et que le second est le nombre des combinaisons
\[\begin{matrix} 3 & 0 & 0\\ 2 & 1 & 0\\ 2 & 0 & 1\\ 1 & 2 & 0\\ 1 & 0 & 2\\ 1 & 1 & 1\\ 0 & 3 & 0\\ 0 & 2 & 1\\ 0 & 1 & 2 \end{matrix}\]
c'est-à-dire le nombre des contrevariants linéaires qu'on cherche est \(11-9\) ou 2. La somme des \(S\) moins la somme des \(S'\) est donc \(3-2\), et conséquemment il n'y a qu'un et un seul invariant cubique appartenant aux courbes du quatrième degré.

\UnitStart{12}{PAPER 12}{12. Sur les invariants}
\NFolio{S3}{93}\PaperTitle{Sur les invariants}
\SourceLine{\emph{Comptes Rendus}, \textsc{lxxxv}. (1877), pp. 992--995, 1035--1039, 1091--1092.}
\textsc{La} théorie que j'ai exposée dans mes dernières Communications à l'Académie repose sur le théorème suivant. Commençons par le cas d'une seule quantique du degré \(i\), fonction des variables \(x\) et \(y\), soit \((a,\penalty300  b,\penalty300  c,\penalty300  \ldots,\penalty300  l)(x,\penalty300  y)^i\). Je nomme différentiant de cette quantique une fonction rationnelle et entière quelconque, qui retient sa valeur quand on substitue pour les coefficients de la quantique donnée les coefficients de la quantique qu'on obtient en substituant \(x+hy\) pour \(x\). Alors le nombre de ces différentiants de l'ordre \(j\) dans les coefficients et du poids \(w\) par rapport à \(x\) sera égal à la différence entre deux nombres dont l'un est le nombre de combinaisons de \(j\) quelconques des chiffres \(0.1.2.\ldots i\) (répétées autant de fois qu'on veut) dont la somme est \(w\), moins le nombre de combinaisons pareilles pour lesquelles la somme est \((w-1)\). Nommons l'opérateur \(a\frac{d}{db}+2b\frac{d}{dc}+3c\frac{d}{dd}+\ldots=\Omega\). La condition nécessaire et suffisante pour que \(D\) soit un différentiant est que \(\Omega D\) soit identiquement zéro. De là on déduit facilement que le nombre des \(D\) linéairement indépendants, dont le poids est \(w\) et l'ordre \(s\Sic{61}\), soit \(D(w:i,j)\), ne peut pas être moins que la différence dont j'ai parlé plus haut, soit la différence \((w:i,j)-\{(w-1);i,j\}\). Si les équations contenues dans l'identité \(\Omega D=0\) sont indépendantes, la valeur de \(D(w:i,j)\) sera égale à
\[(w:i,j)-\{(w-1);i,j\};\]
si elles ne sont pas indépendantes, ce nombre sera \emph{plus grand} que
\[(w:i,j)-\{(w-1);i,j\}.\]

Dans une Communication que je viens d'envoyer au \emph{Journal de M. Borchardt}, j'ai réussi à donner une démonstration rigoureuse de l'égalité de \(D(w:i,j)\) à la différence citée qu'on peut nommer \(\Delta(w:i,j)\); car, si cette égalité n'était pas vraie pour toutes les valeurs de \(w\), en commençant par la plus grande possible, c'est-à-dire \(\frac{ij}{2}\) ou \(\frac{ij-1}{2}\), alors on aurait pour cette valeur \emph{maxima} de \(w\)
\[D(w:i,j)+D\{(w-1):i,j\}+D\{(w-2):i,j\}+\ldots+D(0:i,j)>(wi\Sic{62},j),\] \NFolio{S3}{94}laquelle inégalité ne peut pas avoir lieu, comme je le démontre par une méthode très-belle et très-facile. C'est à M. Cayley qu'on doit l'énoncé de la proposition \(D(w:i,j)=\Delta(w:i,j)\); mais ce grand géomètre n'avait réussi qu'à démontrer rigoureusement l'inégalité \(D(w:i,j)=\text{ ou }>\Delta(w:i,j)\).

On avait même exprimé des doutes sur la vérité de la proposition, désormais mise à l'abri de toute objection, \(D(w:i,j)=\Delta(w:i,j)\). Passons au cas de plusieurs quantiques \((a,\penalty300  b,\penalty300  c\ldots)(x,\penalty300  y)^i\), \((a,\penalty300  b,\penalty300  c\ldots)(x,\penalty300  y)^{i'}\), \(\ldots\). J'ai étendu la méthode de M. Cayley à ce cas plus général. Par un procédé analogue au sien pour le cas d'une seule quantique, j'établis la proposition
\[D(w:i,j:i',j':\ldots)=\text{ ou }>(w:i,j:i',j':\ldots)-\{(w-1):i,j:i',j':\ldots\},\]
où le premier membre de l'équation signifie le nombre de différentiants, linéairement indépendants, appartenant au système de quantiques donné de l'ordre \(j\), \(j'\), \(\ldots\), dans les quantiques successives et du poids \(w\) par rapport à \(x\): \((n:i,j:i',j':\ldots)\), signifiant, pour une valeur quelconque de \(n\), le nombre des combinaisons de \(j\) des chiffres \((0,\penalty300  1,\penalty300  2,\penalty300  3,\penalty300  \ldots,\penalty300  i)\), de \(j'\) des chiffres \((0,\penalty300  1,\penalty300  2,\penalty300  \ldots,\penalty300  i')\), \(\ldots\), dont la somme réunie est égale à \(n\). Alors, par une méthode précisément identique avec celle que j'applique au cas d'une seule quantique, je démontre que l'inégalité
\[\begin{aligned} D(w:i,j:i',j':\ldots)+D\{(w-1):i,j:i',j':\ldots\}+\ldots & \\ +D(0:i,j:i',j':\ldots)>(w:i,j:i',j':\ldots), & \end{aligned}\]
où \(w\) représente la valeur maxima du poids \(w\), ne peut pas avoir lieu et que conséquemment, pour \emph{toutes} les valeurs de \(w\),
\[D(w:i,j:i',j':\ldots)=\Delta(w:i,j:i',j':\ldots).\]

Donc la théorie de la construction de la fonction génératrice dont je me suis servi reste aujourd'hui sur une base inattaquable. Mais, même en l'absence de cette démonstration nouvellement trouvée, l'évidence de sa vérité, fondée sur l'improbabilité \emph{a priori} d'aucune dépendance sur les autres équations de condition données par la formule \(\Omega D=0\), conjointe avec l'accord parfait des résultats obtenus, en les supposant indépendants, avec les résultats qu'on obtient par d'autres méthodes pour tous les cas où l'on pouvait faire la comparaison, suffisait provisoirement comme démonstration \emph{morale} de la vérité supposée. Or, chose bien remarquable, une difficulté de même nature revient quand on se sert de la fonction génératrice non pas en l'appliquant au calcul du nombre des dérivées invariantes linéairement indépendantes d'un type donné, mais en déduisant par son moyen l'échelle des dérivées élémentaires (\emph{grundformen}). En un mot, la difficulté qui, aujourd'hui, a disparu quant à la formation de la fraction génératrice subsiste encore quand on passe à l'interprétation de cette fraction qui conduit à l'échelle de \emph{grundformen}, mais avec une certaine différence. Quant à la proposition qui vient d'être nouvellement démontrée, la difficulté autrefois \NFolio{S3}{95}consistait à démontrer l'absence de rapports syzygétiques quelconques. Mais, dans l'application dont je parle, on admet par nécessité l'existence de certains de ces rapports, qui \emph{se révèlent} comme conséquence de la loi élémentaire de toute combinaison algébrique d'invariants. L'hypothèse que l'on fait, c'est qu'il n'existe pas de tels rapports (pour ainsi dire \emph{cachés}) en dehors de ceux dont l'existence est apparente.

Si l'on voulait nier l'exactitude de cette hypothèse, voici ce qui arriverait: les formes élémentaires (\emph{grundformen}) obtenues en l'admettant ne cesseraient pas de subsister comme telles; seulement il y aurait la possibilité (pour ainsi dire métaphysique) de l'existence d'autres en plus. Prenons, par exemple, le cas de deux biquadratiques. M. Gordan en a donné 30, dont j'ai démontré que 2 sont superflues: il en reste donc 28. La méthode de M. Gordan ne suffit pas pour démontrer que ce nombre n'est pas encore assujetti à une réduction au-dessous de 28; mais ma méthode, au contraire, quoique laissant provisoirement peser un doute métaphysique sur l'existence de plus de 28, n'en laisse aucun sur la certitude qu'au moins ces 28 subsistent. Donc on est assuré que les 28 en question forment l'échelle fondamentale. La méthode de M. Gordan assure qu'il n'y a pas plus que 28, la méthode anglaise qu'il n'y a pas moins que 28 invariants et covariants élémentaires; donc le nombre est 28, ni plus ni moins. On comprend que l'incertitude dont je parle dans l'application de la méthode anglaise n'est que provisoire et, pour ainsi dire, métaphysique; l'évidence, à dire vrai, est accablante et ne peut laisser subsister aucun doute moral que les rapports syzygétiques cachés ou latents, dont j'ai parlé, n'ont aucun lieu dans la sphère de réalité. Cependant il semble bon de confirmer ce \emph{postulatum}, en donnant encore des exemples, comme je vais le faire, de la conformité des résultats auxquels il conduit avec ceux qu'on obtient par d'autres méthodes. De plus, on doit se rappeler que chacune de mes fractions génératrices donne encore des résultats en dehors de la formation de l'échelle fondamentale, qu'on ne sait pas obtenir par la méthode de M. Gordan ni par aucune autre méthode connue. Elle donne absolument, et sans suggestion à aucun doute métaphysique, le nombre total des invariants, covariants, etc., les mouvements\Sic{63} indépendants de degrés et d'ordres donnés, et, une fois la vérité absolue de la conclusion quant à l'échelle fondamentale pour un cas donné étant ou admise ou prouvée par l'évidence, elle donne en même temps et immédiatement tous les rapports syzygétiques qui peuvent lier ensemble les formes qui entrent dans l'échelle fondamentale. Bien plus, non-seulement les \emph{grundformen} ne sont pas indépendantes, mais les équations qui les lient, en général, ne seront pas non plus indépendantes. Voici la vraie idée de ces rapports successifs:

On commence avec les \emph{grundformen}. Alors il y aura des fonctions algébriques, qu'on peut nommer des \emph{syzygants} du premier rang et qui auront la propriété de s'évanouir quand on substituera aux \emph{grundformen} \NFolio{S3}{96}leurs valeurs comme fonctions des coefficients des quantités\Sic{64} données. De même il y aura des fonctions algébriques de ces syzygants qu'on peut nommer des syzygants du second rang, qui auront la propriété de s'évanouir quand on substituera pour les syzygants du premier rang leurs valeurs comme fonctions des \emph{grundformen}, et ainsi de suite, de sorte qu'il y aura une succession de syzygants de rangs de plus en plus élevés, et pour les syzygants de chaque rang il y aura une échelle fondamentale finie. Je crois que l'indice des rangs ascendants ne va jamais à l'infini. Sous ce point de vue, on voit que les formes fondamentales (\emph{grundformen}) elles-mêmes peuvent être regardées comme des syzygants du rang zéro. Or ma fraction génératrice donne le moyen d'obtenir l'échelle fondamentale pour les syzygants d'un rang quelconque. Le procédé pour l'obtenir dans les cas du rang zéro et du rang unité est aussi simple pour l'un que pour l'autre. Quant aux syzygants de rang supérieur, le calcul peut être un peu plus compliqué, et je ne me suis pas permis jusqu'à présent d'entrer dans ce calcul. Il est singulier de remarquer l'inversion de rôles qui a lieu entre les deux problèmes, l'un de trouver les formes élémentaires et les syzygants successifs qui en découlent, l'autre de trouver le nombre total de formes dérivées d'un type donné. On aurait pensé \emph{a priori} que la solution du premier problème serait nécessaire pour arriver à la solution du second. Mais, en réalité, la marche de l'investigation est toute contraire. Grâce à l'initiative admirable pour tout jamais de M. Cayley, dans son second Mémoire sur les \emph{Quantics}, on sait comment résoudre d'un seul coup le second problème et de la forme même de cette solution on fait découler pas à pas la solution du premier.

\ShortRule
Je vais donner les fractions génératrices pour trois nouveaux cas pour lesquels on peut comparer les résultats quant à l'échelle fondamentale avec des résultats déjà connus. Ces trois cas seront: (1) celui d'un système contenant une forme linéaire et une forme cubique; (2) d'un système contenant une forme quadratique et une forme cubique; (3) d'un système de deux cubiques. Dans une Communication prochaine, je donnerai la théorie qui s'applique aux cas d'un nombre indéfini de formes linéaires et d'un nombre indéfini de formes quadratiques. Entre ces cas il existe un lien vraiment surprenant. Je n'ai pas besoin de dire que, par rapport aux considérations qui limitent l'horizon des recherches de l'école allemande en matière de formes algébriques, ces deux cas n'offrent à peine aucune prise pour construire une théorie, ou pour mieux dire la théorie qu'on construit s'épuise en quelques mots; au contraire, selon les idées constituantes de la méthode anglaise, ces deux cas mènent à une théorie très-étendue et à des recherches du plus haut intérêt. En effet, le premier cas est celui de la théorie des rapports syzygétiques de fonctions des différences d'un nombre \NFolio{S3}{97}quelconque donné de quantités, théorie qui doit réagir puissamment sur celles de formes de degrés quelconques; de plus, dans le traitement de l'un et l'autre cas, j'aurai occasion de donner une solution de certains problèmes de l'Algèbre ordinaire de la plus grande beauté, en faisant appel à des principes algébriques que je crois être d'un genre tout à fait nouveau.

Commençons par le cas d'un système composé d'une forme linéaire et d'une cubique. Le dénominateur de la fraction génératrice sous la forme canonique sera
\[(1-b^4)(1-b^2a^2)(1-ba^3)(1-ax)(1-b^2x^2)(1-bx^3),\]
où \(a\) est le symbole pour la fonction linéaire, et \(b\) pour la cubique. Ainsi il y aura six formes fondamentales primaires: L'invariant et la hessienne de la cubique, les deux formes données, leur résultant (typifié par \(ba^3\)) et le résultant de la hessienne et la forme linéaire typifiée par \(b^2a^2\).

Le numérateur est
\[\begin{array}{ll} 1+a^3b^3 & +(-ab^3-a^4b^6)x^4 \\ +(a^2b+ab^2+a^2b^3-a^4b^3)x & +(b^3-a^2b^3-a^3b^4-a^4b^5\Sic{65})x^3 \\ +(ab+ab^3-a^3b^3-a^3b^5)x^2. & \end{array}\]

Les termes positifs ne perdent rien en étant assujettis au tamisage. Il reste donc sept formes fondamentales secondaires:
\[\begin{array}{ll} \text{1 invariant typifié par} & 3.3.0 \\ \text{3 covariants linéaires} & 2.1.1 \quad 1.2.1 \quad 2.3.1 \\ \text{2 covariants quadratiques} & 1.1.2 \quad 1.3.2 \\ \text{1 covariant cubique} & 0.3.3 \end{array}\]
ce dernier appartenant à la cubique prise séparément.

Prenons, en deuxième lieu, le système composé d'une quadratique et d'une cubique. Le symbole \(a\) appartiendra à la première, \(b\) à la seconde.

La fraction génératrice, sous sa forme canonique, aura pour dénominateur
\[(1-a^2)(1-b^4)(1-ab^2)(1-a^3b^2)(1-ax^2)(1-bx^3)(1-b^2x^2)\]
et pour numérateur
\[\begin{aligned} &(1+a^3b^4) \\ &+(ab+a^2b+ab^3+a^2b^3)x \\ &+(ab^2+a^2b^2+a^3b^2+a^2b^4-a^4b^4-a^3b^6)x^2 \\ &+(ab+b^3-a^2b^3-ab^4\Sic{66}-a^2b^5-a^3b^5)x^3 \\ &+(-a^2b^4-a^3b^4-a^2b^6-a^3b^6)x^4 \\ &+(-ab^3-a^4b^7)x^5. \end{aligned}\]

\NFolio{S3}{98}Le produit constant de chaque couple conjugué est, comme on voit, \(-a^4b^7x^5\), et le rapport, qui est toujours constant entre les termes conjugués qui figurent dans la partie sans \(x\), et la partie qui multiplie la plus haute puissance de \(x\) de ces fractions génératrices, est \(-ab^3\).

Ainsi on a sept formes fondamentales primaires: les deux invariants des formes données, prises séparément; deux autres invariants dont l'ordre, dans les coefficients de la quadratique et de la cubique, respectivement, est pour l'un \((1, 2)\) et pour l'autre \((3, 2)\), les deux formes données elles-mêmes et la hessienne de la cubique.

Quant au numérateur, on voit que les seuls coefficients positifs qui disparaissent sous le tamisage sont: \(a^2b^2x^2\), \(a^3b^2x^2\), \(a^2b^4x^2\). Il reste les sept\Sic{67} formes fondamentales secondaires, figurées par ces nombres:
\[\begin{array}{lc} \text{1 invariant} & 3.4.0 \\ \text{4 covariants linéaires} & 1.1.1 \quad 2.1.1 \quad 1.3.1 \quad 2.3.1 \\ \text{1 covariant cubique\Sic{68}} & 1.2.2 \\ \text{2 covariants cubiques} & 1.1.3 \quad 0.3.3 \end{array}\]
ce dernier appartenant à la cubique donnée, prise séparément.

Comme dernier cas prenons le système composé de deux cubiques binaires ayant \(a\) et \(b\) pour leurs symboles.

Le dénominateur de la fraction génératrice canonique sera
\[\begin{aligned} &(1-a^4)(1-b^4)(1-ab)(1-ab^3) \\ &\quad \times(1-a^3b)(1-ax^3)(1-a^2x^2)(1-bx^3)(1-b^2x^2) \end{aligned}\]
donnant neuf formes fondamentales primaires dont les invariants et les hessiennes des cubiques données constituent 6 et en outre les trois invariants ayant pour symboles \(ab:ab^3:a^3b\). Son numérateur sera
\[\begin{aligned} &1+a^2b^2+a^3b^3+a^5b^5 \\ &+(ab^2+a^2b+ab^4+a^4b+a^3b^2+a^2b^3+a^3b^4+a^4b^3)x \\ &+(ab+ab^3+a^2b^2+a^3b\Sic{69}+a^4b^4-a^5b^7-a^7b^5)x^2 \\ &+(a^3+a^2b+ab^2+b^3-a^4b-ab^4-ab^6-2a^3b^4-2a^4b^3-a^6b-2a^5b^6-2a^6b^5\Sic{70})x^3 \\ &+(ab-ab^5-a^2b^4-a^3b^3-a^4b^2-a^5b-a^2b^6-2a^3b^5-2a^4b^4 \\ &\quad -2a^5b^3-a^6b^2-a^3b^7-a^4b^6-a^5b^5-a^6b^4-a^7b^3+a^7b^7)x^4 \\ &+(-2a^2b^3-2a^3b^2\Sic{71}-a^2b^7-2a^4b^5-2a^5b^4 \\ &\quad -a^7b^2-a^4b^7-a^7b^4+a^5b^8+a^6b^7+a^7b^6+a^8b^5)x^5 \\ &+(-ab^3-a^3b+a^4b^4\Sic{72}+a^5b^7+a^6b^6+a^7b^5+a^7b^7)x^6 \\ &+(a^4b^5+a^5b^4+a^5b^6+a^6b^5+a^4b^7+a^7b^4+a^6b^7+a^7b^6)x^7 \\ &+(a^3b^3+a^5b^5+a^6b^6+a^8b^8)x^8. \end{aligned}\]

On remarquera que le produit constant général pour les termes conjugués est ici \(+a^8b^8x^8\); bien entendu que chaque terme précédé par un coefficient, disons \(k\), doit être compté comme \(k\) termes avec le coefficient unité dont chacun aura été conjugué. On remarquera aussi le rapport constant de \(1:a^3b^3\) entre les quatre termes au commencement et les coefficients des \NFolio{S3}{99}quatre à la fin, et de plus le produit constant partiel pour ces deux groupes, c'est-à-dire \(a^5b^5\) pour l'un, et conséquemment \(a^{11}b^{11}\) pour l'autre. Ces trois théorèmes, le produit constant général, le produit constant pour la partie qui symbolise ces invariants et le rapport constant entre les termes de cette partie et les coefficients en nombre égal à la fin, sont des caractères permanents pour toutes les fractions génératrices dont on se sert dans le calcul des invariants, et qu'on peut démontrer \emph{a priori}.

En soumettant les termes positifs au tamisage, on trouvera sans peine que les seuls qui restent seront les suivants:
\[\begin{aligned} &a^2b^2, \quad a^3b^3. \\ &ab^2x, \quad a^2bx, \quad ab^4x, \quad a^4bx, \quad a^3b^2x, \quad a^2b^3x, \quad a^3b^4x, \quad a^4b^3x, \\ &abx^2, \quad ab^3x^2, \quad a^2b^2x^2, \quad a^3bx^2. \\ &a^3x^3, \quad a^2bx^3, \quad ab^2x^3, \quad b^3x^3. \\ &abx^4. \end{aligned}\]

Donc il y a 19 formes fondamentales secondaires, \emph{savoir}:
\[\begin{array}{lcl} \text{2 invariants} & \text{typifiés par} & 2.2.0 \quad 3.3.0 \\ \text{8 covariants linéaires} & \text{„} & 1.2.1 \quad 2.1.1 \quad 1.4.1 \quad 4.1.1 \quad 3.2.1 \quad 2.3.1 \quad 3.4.1 \quad 4.3.1 \\ \text{4 covariants quadratiques} & \text{„} & 1.1.2 \quad 1.3.2 \quad 2.2.2 \quad 3.1.2 \\ \text{4 covariants cubiques} & \text{„} & 3.0.3 \quad 2.1.3 \quad 1.2.3 \quad 0.3.3 \\ \text{1 covariant biquadratique} & \text{„} & 1.1.4. \end{array}\]

Les résultats sont en parfait accord avec le résumé de M. Salmon, fondé sur les travaux de MM. Clebsch et Gordan: \emph{Lessons on Higher Algebra}, 3\(^{\text{e}}\) édition, p. 186, qui se trouvent ainsi pleinement confirmés, de sorte qu'on sait \emph{apodictiquement} que rien de superflu ne peut être contenu dans leur Table des \emph{Grundformen} pour ce cas-ci.

\ShortRule
Ici, il est nécessaire de faire une remarque très-importante sur une omission d'un certain procédé, qui, dans ma méthode, doit précéder celui de tamisage. Cette omission n'a aucune importance pour les cas que nous avons considérés, car les circonstances qui rendent nécessaire l'application de ce procédé additionnel n'existent pas pour ces cas-là, et il semble souvent ne pas arriver que dans le cas où il y a un très-grand nombre de formes comprises dans le système donné, lequel nombre, apparemment, croît avec les degrés de ces formes. C'est dans l'étude des systèmes de formes linéaires ou quadratiques que ce phénomène, dont je vais parler, s'était présenté pour la première fois, et seulement quand ce système ne comprend pas moins de quatre formes. Dans toutes les huit fractions génératrices que j'ai données dans cette Note et dans mes Communications précédentes, on trouvera facilement que, si l'on développe ces fractions en séries, les coefficients positifs ne subiront pas une diminution quelconque. Mais, quand cela arrive, c'est-à-dire quand un tel coefficient ou disparaît, ou subit une diminution, alors il faut substituer, au lieu du coefficient \NFolio{S3}{100}dans le numérateur, le chiffre diminué (qui peut être zéro, mais, comme je l'ai démontré dans l'article cité, destiné au \emph{Journal de Crelle}, jamais négatif). Donc, comme règle générale (quoique presque jamais nécessaire dans la pratique), il faut soumettre chaque coefficient à cet examen, auquel je donne le nom de \emph{triage}. Voici donc le tableau complet de mes procédés pour arriver à l'échelle des formes invariantes des\Sic{73} dérivées fondamentales:

(1) Formation de la fraction génératrice dans sa forme crue dont le développement donnerait une série allant vers l'infini dans deux directions qu'on pourrait nommer série \emph{bivergente};

(2) Retranchement de la partie contenant des indices négatifs et substitution d'une fraction génératrice réduite, dont le développement en série sera \emph{univergent};

(3) Multiplication du numérateur et du dénominateur de la fraction réduite par un facteur commun propre à mettre le dénominateur sous une forme telle, que chaque facteur, comme \(1-a^{\alpha}b^{\beta}c^{\gamma}\ldots x^{\lambda}\), qu'il contient, correspondra à un covariant ou invariant, dont le type est \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\), \(\lambda\), laquelle condition sera satisfaite si, en faisant le développement en série, le terme \(a^{\alpha}b^{\beta}c^{\gamma}\ldots x^{\lambda}\) ne se trouve pas aboli. La fraction est alors canonique;

(4) Triage appliqué à la diminution ou suppression des coefficients positifs du numérateur, quand cela est nécessaire;

(5) Tamisage appliqué aux coefficients ainsi triés.

Il est bon aussi de remarquer que, sans former la fonction génératrice, on peut appliquer ma méthode à la solution complète par des méthodes purement arithmétiques du problème suivant, qui, en effet, est la partie laissée incomplète dans la théorie de M. Gordan:

\emph{Étant donnés les types d'une assemblée de formes entre lesquelles sont composées toutes les} \textsc{grundformen} \emph{d'un système de formes données, on désire éliminer toutes celles qui sont superflues.}

C'est ainsi que j'ai mis à l'épreuve les résultats donnés par M. Gundelfinger, pour le cas d'un système composé d'une forme cubique et une forme biquadratique, car j'ai reculé, pour le moment, devant le travail énorme qui serait nécessaire pour former la fraction génératrice applicable à ce cas, et, comme résultat de cet examen (sauf la possibilité d'erreurs d'Arithmétique), je crois pouvoir affirmer que, sur les soixante-quatre \emph{grundformen} prétendues, deux sont superflues, mais que les autres soixante-deux restent bonnes. Je compte revenir sur ce cas spécial dans une autre Communication que j'espère avoir l'honneur de faire à l'Académie sur ce sujet.

\UnitStart{15}{PAPER 15}{15. Sur la loi de réciprocité pour les invariants et covariants des quantics binaires}
\NFolio{S3}{105}\PaperTitle{Sur la loi de réciprocité pour les invariants et covariants des quantics binaires}
\SourceLine{\emph{Comptes Rendus}, \textsc{lxxxvi}. (1878), 446--448.}
\textsc{A un} invariant ou covariant donné d'un quantic binaire du degré \(i\) de l'ordre \(j\) dans les coefficients, M. Hermite a montré qu'il répond toujours un invariant ou covariant (du même degré) de l'ordre \(i\) dans les coefficients, mais appartenant à un quantic du degré \(j\), et il a fourni un procédé pour passer de l'un à l'autre.

Je vais donner une généralisation de ce théorème en l'étendant à un système de quantics binaires, et une méthode plus facile pour faire la transformation pour le cas ou d'un seul quantic ou d'un système. Soit \(D\) un invariant ou covariant du degré \(\delta\) appartenant à un système de quantics binaires des degrés respectifs \(i\), \(i'\), \(i''\), \(\ldots\), dont l'ordre dans les coefficients des quantics est respectivement \(j\), \(j'\), \(j''\), \(\ldots\). Je dis qu'il y répond un invariant \(\Delta\) ou covariant du degré \(\delta\) appartenant à un système de quantics binaires des degrés respectifs \(j\), \(i'\), \(i''\), \(\ldots\), dont l'ordre dans ces coefficients des quantics est respectivement \(i\), \(j'\), \(j''\), \(\ldots\), de sorte qu'à une forme comprise dans le type \(i,\penalty300 j; i',\penalty300 j'; i'',\penalty300 j'',\penalty300  \ldots,\penalty300  :\delta\) il en répond une autre comprise dans le type \(j,\penalty300 i; i',\penalty300 j'; i'',\penalty300 j'',\penalty300  \ldots,\penalty300  :\delta\).

Cela étant vrai pour le couple d'indices \(i\), \(j\) sera nécessairement vrai pour tous les couples ou pour une combinaison quelconque des couples \(i,\penalty300  j,\penalty300  \ldots; i',\penalty300  j',\penalty300  \ldots; i'',\penalty300  j'',\penalty300  \ldots\); mais il suffit évidemment de donner les règles de transformation pour l'échange entre eux d'un seul couple d'indices conjugués \(i\) et \(j\).

Pour l'effectuer, voici tout ce qui est nécessaire:

Regardons le coefficient de \(x^i\) dans le quantic du degré \(i\) comme égal à un; alors tous les coefficients de ce quantic deviennent fonctions symétriques des racines \(e_1\), \(e_2\), \(\ldots\), \(e_i\). Qu'ils soient exprimés ainsi, alors chaque terme de \(D\) sera de la forme \(Me_1^{\alpha}e_2^{\beta}e_3^{\gamma}\ldots e_i^{\lambda}\); bien entendu qu'un ou plusieurs des chiffres \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\), \(\lambda\) peuvent devenir zéro.

\NFolio{S3}{106}Au lieu de ce terme, écrivons
\[M\eta_{\alpha}\eta_{\beta}\eta_{\gamma}\ldots\eta_{\lambda}, \text{ ou\Sic{74} } \eta_{\alpha}=(-)^{\alpha}\epsilon_{\alpha},\]
\(\epsilon_0\), \(\epsilon_1\), \(\epsilon_2\), \(\ldots\), \(\epsilon_{\alpha}\Sic{75}\), étant les éléments du quantic général \((\epsilon_0,\penalty300  \epsilon_1,\penalty300  \epsilon_2,\penalty300  \ldots,\penalty300  \epsilon_j)(x,\penalty300  y)^j\).

L'expression ainsi obtenue sera évidemment de l'ordre \(i\), quant aux coefficients \(\epsilon\), et de plus elle sera un invariant ou un covariant (du même degré que le primitif).

La preuve en est facile, ne dépendant que de l'application de l'équation partielle différentielle, qui sert pour définir un invariant ou différentiant: elle est donnée avec des exemples de son application dans un Mémoire qui doit paraître prochainement dans l'\emph{American Journal of Mathematics}, publié à Baltimore.

Je me borne ici à ajouter quelques mots sur l'usage du terme \emph{réciprocité}, sans lesquels on pourrait aisément se tromper sur la véritable portée du théorème; et, pour plus de clarté, je ne sortirai pas du cas le plus simple, celui d'un seul quantic du type \(i,j:\delta\), dont le type conjugué sera \(j,i:\delta\).

Supposons que de \(D\) appartenant au premier type on ait passé à \(\Delta\) appartenant au type conjugué \(j,i:\delta\). Qu'on répète le procédé, on retournera au type donné \(i,j:\delta\). Or il importe beaucoup de savoir si ou non on retournera à la forme donnée \(D\) en regardant si l'on veut comme identiques les formes qui ne diffèrent l'une de l'autre que par un multiplicateur numérique.

Pour répondre à cette question, il sera bon de se servir d'une nouvelle définition. J'appelle la \emph{multiplicité} d'un type \(j,i:\delta\) le nombre de formes linéairement indépendantes qui y sont attachées, ou, ce qui revient au même, le nombre de paramètres numériques arbitraires de la forme la plus générale qui est représentée par ce type. On peut nommer ces formes ou ces types monadelphiques, diadelphiques, etc., selon la valeur de la multiplicité.

Or, pour ces types monadelphiques en retournant au même type, on retourne nécessairement à la même forme, de sorte que la question que j'ai proposée se limite nécessairement aux types polyadelphiques. Or je suis en mesure d'affirmer qu'en général, en transformant deux fois un quantic appartenant à un type de la multiplicité \(k\), il n'y a que \(k\) formes particulières qui se reproduisent identiquement. En donnant des valeurs arbitraires aux \(k\) paramètres, on retourne au même type, sans retourner à la même forme, de sorte que \(D\) ne peut pas se déduire de \(\Delta\) comme \(\Delta\) de \(D\); et ainsi la \emph{réciprocité}, tellement nommée, est essentiellement une réciprocité de types et non pas de formes. Quant aux formes spéciales (disons principales) qui se reproduisent et qui possèdent des réciproques dans un sens étroit, il est facile de voir qu'on peut les déterminer avec l'aide d'une équation algébrique du degré \(k\), très-analogue à l'équation pour trouver les axes principaux d'une courbe ou surface, ou hypersurface, etc., du second degré; j'ai expérimenté, \NFolio{S3}{107}comme on peut voir dans le Mémoire cité, sur des types diadelphiques, et je trouve, dans les cas que j'ai étudiés, que les exercices\Sic{76} de l'équation quadratique à résoudre sont rationnels; mais je ne puis affirmer que cela aura toujours lieu. L'équation dont je parle exprime le rapport numérique entre chaque forme principale et, si je puis me servir de l'expression, seconde\Sic{77} \emph{image}, c'est-à-dire l'image de \(\Delta\) comme \(\Delta\) est l'image de \(D\). Ses racines ou au moins leurs rapports sont indépendants de toute convention, et sont en effet des constantes absolues de la raison humaine; ainsi il me paraît que la constitution de ces équations mérite d'étre\Sic{78} étudiée à fond. Sans la règle simplifiée que j'ai donnée pour trouver les images, le travail nécessaire dans le cas des types polyadelphiques serait, à cause de sa longueur, presque inexécutable, et même avec cette simplification le travail est assez pénible. Quoique la nouvelle méthode de former l'image d'une dérivée invariantive possède (il me semble) un avantage considérable quant à la facilité du calcul, cependant la route frayée par M. Hermite a une très-grande utilité, car avec son aide on voit instinctivement que chaque invariant ou covariant binaire équivaut à un hyperdéterminant, et l'on peut même calculer par un procédé direct l'hyperdéterminant qui représente un invariant ou covariant binaire donné.

\UnitStart{16}{PAPER 16}{16. Sur la théorie des formes associées de MM. Clebsch et Gordan}
\NFolio{S3}{108}\PaperTitle{Sur la théorie des formes associées de MM. Clebsch et Gordan}
\SourceLine{\emph{Comptes Rendus}, \textsc{lxxxvi}. (1878), pp. 448--450.}
\textsc{Dans} le Traité de Clebsch sur les formes binaires, on trouve un théorème très-remarquable sur ce qu'il appelle les \emph{formes associées}, et sur le système le plus simple des formes associées.

Je me bornerai à l'exposition et à la généralisation de cette dernière. Voici le théorème comme on le trouve dans le travail de M. Clebsch: Soient \(Q\) un quantic binaire quelconque du degré \(i\), \(f\) un invariant ou covariant quelconque de \(Q\). En choisissant convenablement le chiffre \(\mu\), \(Q^{\mu}f\) sera une fonction entière et rationnelle de \(i\) invariants et covariants, constants et connus de \(Q\), dont le premier sera \(Q\) et les autres successivement de l'ordre 2 et 3 dans les coefficients de \(Q\). Si l'on examine de près ce théorème avec l'aide de la conception et des propriétés des différentiants, voici à quoi il équivaut: Prenons la forme \(x^i+px^{i-1}+qx^{i-2}+\ldots+l\).

On sait bien qu'une fonction symétrique quelconque de ses racines sera une fonction rationnelle et entière des \(i\) coefficients donnés. Mais, si l'on se borne à une fonction symétrique des \emph{différences} des racines, on peut ajouter (et voilà en quoi consiste essentiellement ce théorème de M. Clebsch ou de M. Gordan) qu'elle sera une fonction rationnelle et entière de \(i-1\) fonctions alternativement de l'ordre 2 et de l'ordre 3 des coefficients, dont chacune sera elle-même une fonction des différences des racines.

C'est par une analyse assez compliquée que MM. Clebsch et Gordan établissent leur théorème. Je le déduis par un calcul tout à fait élémentaire et presque instantané en me servant seulement de l'équation partielle différentielle qui sert à définir les invariants et les différentiants et avec ce grand avantage que, avec son aide, je passe immédiatement à l'extension du théorème au cas de système de quantics. Voici en effet le résultat auquel j'arrive avec cette méthode.

\NFolio{S3}{109}Soit \(Q_1\), \(Q_2\), \(Q_3\), \(\ldots\), \(Q_{\lambda}\) un système de quantics binaires. Prenons \((\lambda-1)\) jacobiens indépendants quelconques des \(Q\) combinés en paires qu'on peut nommer \(J_1\), \(J_2\), \(\ldots\), \(J_{\lambda-1}\) et de plus prenons les \(a\) formes associées dans leur forme la plus simple qui appartiennent à \(Q_1\), \(Q_2\), \(\ldots\), \(Q_{\lambda}\) prises séparément. Alors, je dis que, \(f\) étant un invariant ou covariant quelconque du système des \(Q\), on aura, en choisissant convenablement les chiffres \(\mu_1\), \(\mu_2\), \(\ldots\), \(\mu_{\lambda}\), \(Q_1^{\mu_1}Q_2^{\mu_2}\ldots Q_{\lambda}^{\mu_{\lambda}}f\) une fonction rationnelle et entière des formes associées propres à \(Q_1\), \(Q_2\), \(\ldots\), \(Q_{\lambda}\) et des quantités \(J_1\), \(J_2\), \(\ldots\), \(J_{\lambda-1}\).

J'ajouterai encore un théorème que je crois être nouveau et qui se déduit immédiatement de ce dernier.

Soient \(a_1\), \(b_1\), \(\ldots\); \(a_2\), \(b_2\), \(\ldots\); \(a_{\lambda}\), \(b_{\lambda}\) les deux premiers coefficients de \(Q_1\), \(Q_2\), \(\ldots\), \(Q_{\lambda}\) et prenons la forme linéaire \(a_kx+b_ky\) (\(k\) étant choisi arbitrairement), que je nommerai \(u\). Soit\Sic{79} un invariant ou un covariant quelconque du système exprimé comme fonction de \(u\) et de \(y\), alors tous les coefficients de \(F\) seront des différentiants en \(x\), ce que M. Cayley nomme des \emph{semi-invariants}. Ainsi, par exemple, si l'on prend le covariant bien connu
\[(ac-b^2)x^2+(ad-cb)xy+(bd-c^2)y^2\]
appartenant à un seul quantic \((a,\penalty300  b,\penalty300  c,\penalty300  d)(x,\penalty300  y)^3\), on peut le mettre sous la forme
\[\frac{1}{a^2}\{(ac-b^2)(ax+by)^2+(a^2d-3abc+2b^3)(ax+by)y-(ac-b^2)^2y^2\},\]
où, en supposant \(a=1\), tous les coefficients deviennent des fonctions des différences des racines de \((1,\penalty300  b,\penalty300  c,\penalty300  d)(x,\penalty300  y)^3=0\).

La preuve de ces théorèmes sera donnée dans l'\emph{American Journal of Mathematics} publié à Baltimore (États-Unis de l'Amérique), qui doit paraître prochainement.

\UnitStart{17}{PAPER 17}{17. Détermination d'une limite supérieure au nombre total des invariants et covariants irréductibles des formes binaires}
\NFolio{S3}{110}\PaperTitle{Détermination d'une limite supérieure au nombre total des invariants et covariants irréductibles des formes binaires}
\SourceLine{\emph{Comptes Rendus}, \textsc{lxxxvi}. (1878), pp. 1437--1441, 1491, 1492, 1519--1522.}
\textsc{La} méthode que je vais exposer s'applique aux cas de systèmes quelconques des formes binaires; mais, pour plus de concision, je me bornerai au cas d'un seul quantic de degré pair: cela suffira pour donner une idée nette de la méthode, ce qui est tout ce que je me propose de faire dans cette première Communication.

Je démontre facilement que le nombre total des invariants ou covariants appartenant au quantic binaire du degré \(2t\Sic{80}\), de l'ordre \(\mu\), dans les coefficients du quantic, sera le coefficient de \(t^{\mu}\) dans le développement de
\[\frac{F(t)}{(1-t)(1-t^2)^2(1-t^3)\ldots(1-t^{2i-i})}\Sic{81}\]
en puissances ascendantes de \(t\), où \(F(t)\) est une fonction rationnelle et entière de \(t\), qu'on sait comment obtenir.

Je donne le nom de \emph{covariants primaires} aux \(2i\) covariants, pour lesquels les coefficients de la plus haute puissance de \(x\) [en représentant le quantic par \((a,\penalty300  b,\penalty300  c,\penalty300  d,\penalty300  e,\penalty300  f,\penalty300  \ldots)(x,\penalty300  y)^{2i}\)] sont
\[\begin{aligned} a:ac-b^2:ae-4bd+3c^2:a^2d-3abc+2b^3 & \\ :a(a^2f-\ldots):a^3(ag-\ldots):a^3(a^2h-\ldots):a^5(ak-\ldots), & \end{aligned}\]
et je nomme \emph{covariants} (invariants compris) \emph{adjoints} ceux qui, pris en conjonction avec les primaires, formeront un système tel, que tout autre covariant sera une fonction rationnelle et entière de ceux qui sont compris dans ce système.

Je regarde la fonction \(F(t)\), qui ne contient en effet qu'un nombre fini de termes actuels, comme si elle contenait un nombre infini de puissances positives de \(t\), dont les coefficients qui correspondent aux termes qui manquent sont des zéros.

\NFolio{S3}{111}Prenons un terme quelconque en \(F(t)\), disons \(lt^{\lambda}\). Le nombre des adjoints linéairement indépendants de l'ordre \(\lambda\) peut être, ou égal à \(l\), ou plus grand, ou plus petit. Quand ce nombre est plus grand, je nomme la différence \emph{l'excès} pour l'indice \(\lambda\); quand il est plus petit, \emph{le défaut} (en faisant exception du cas \(\lambda=0\), que je regarde comme n'ayant ni manque ni excès).

Quand il y a excès, je distingue arbitrairement les adjoints en deux groupes: l'un contenant le nombre \(l\) et l'autre l'excès; et, en mettant de côté pour le moment ces derniers, je regarde tous les autres adjoints comme formant un seul système, que je nomme \emph{système d'auxiliaires}.

Soit \(\sigma\) la somme des coefficients positifs en \(F(t)\), \(\Delta\) la somme de tous les défauts, et conséquemment \(\sigma-1-\Delta\) le nombre des auxiliaires. Or, supposons qu'il existe au moins \(n\) adjoints surnuméraires, c'est-à-dire des adjoints pour lesquels la somme des excès est \(n\); je démontre rigoureusement qu'en nommant \(\tau\) le nombre des coefficients négatifs (s'il y en a), il existera au moins \(n+\tau-\Delta\) équations entre les primaires et les auxiliaires, linéaires par rapport à ces derniers, et linéairement indépendantes les unes des autres. Donc, puisque les primaires évidemment n'admettent pas de liaison quelconque entre elles-mêmes, il s'ensuit que le nombre \(n+\tau-\Delta\) ne peut pas excéder \(\sigma-\tau\Sic{82}-1\); donc le nombre total des adjoints ne peut pas excéder \(2\sigma-\tau-\Delta-2\) et, à plus forte raison, ne peut pas excéder \(2\sigma-\tau-2\).

Parmi ces adjoints, se trouvera nécessairement la partie indépendante des puissances du quantic de tous les primaires, à l'exception des quatre premiers, qui sont les seuls indécomposables. Donc la limite supérieure totale devient \(2\sigma-\tau+2\), ou bien \(S+\sigma+2\) si l'on prend \(S\) égal à la somme algébrique des coefficients, c'est-à-dire à \(\sigma-\tau\).

Quant aux valeurs de \(S\) et \(\sigma\), j'ai trouvé par induction, et je ne doute nullement, que \(\tau=0\). Pour prouver cette proposition, on n'a besoin que de l'Algèbre ordinaire; mais, en attendant la preuve, que je n'ai pas encore trouvée, on peut se servir d'une limite supérieure à \(\sigma\) a\Sic{83} lieu de sa valeur exacte. Quand on aura démontré que \(\tau=0\), la limite deviendra tout simplement \(2S\Sic{84}\).

Or on trouve facilement que
\[S=\frac{1}{i}\left[i^{2i-1}-2i(i-1)^{2i-1}+2i\frac{2i-1}{2}(i-2)^{2i-1}\right]\ldots\pm\frac{\Pi 2i}{\Pi(i-1)\Pi(i+1)}1^{2i-1}\Sic{85}\]
et
\[\sigma<\frac{1}{i}\left[i^{2i-1}+2i\frac{2i-1}{2}(i-2)^{2i-1}+\ldots\right],\]
la dernière série ne contenant que les termes positifs de \(s\Sic{86}\). \(S+\sigma+2\) est donc la limite supérieure rigoureusement démontrée; mais il n'est pas douteux, sous le point de vue moral, que \(2S+2\) peut être pris pour cette limite.

\NFolio{S3}{112}J'ajouterai que le point de départ, dans cette démonstration nouvelle du théorème de Gordan, est la règle numérique trouvée par M. Cayley, qui exprime le nombre total des covariants linéairement indépendants d'un ordre et de degré donné appartenant à un quantic de degré donné, règle dont la démonstration rigoureuse a été faite, pour la première fois, par moi-même dans le \emph{Philosophical Magazine} (mars 1878) et dans le dernier tome du \emph{Journal de Borchardt}. C'est ainsi que, dans le cas considéré plus haut, on établit que ce nombre total sera le coefficient de \(t^ju^{\epsilon}\) dans le développement de la fraction génératrice
\[\frac{1}{(1-tu^{2i})(1-tu^{2i-2})\ldots(1-tu^{-2i+2})(1-tu^{-2i})}\Sic{87},\]
\(j\) étant l'ordre et \(\epsilon\) le degré du covariant donné: cela mène à la représentation de ce nombre, comme le coefficient de \(t^j\), dans la fraction plus simple
\[\frac{Ft}{(1-t)(1-t^2)^2(1-t^3)\ldots(1-t^{2i-1})}.\]

De même, pour le cas où le degré du quantic donné est \(2i+1\), on établit que le nombre correspondant sera le coefficient de \(t^j\) dans le développement en série de puissances ascendantes de \(t\) de la fraction
\[\frac{\Phi t}{(1-t)(1-t^2)(1-t^4)\ldots(1-t^{4i})}.\]

Dans ce cas, on se sert d'une série connue de covariants dont les ordres successifs seront 1, 2, 4, \(\ldots\), \(4i\) comme primaires, et, en nommant \(S\) la somme algébrique des coefficients de \(\Phi t\) et \(\Sigma\) la somme des coefficients positifs exclusivement, on trouvera, comme auparavant, que \(S+\Sigma-2\) sera une limite supérieure au nombre total des adjoints; et, comme la série de primaires que j'adopte, pour ce cas, ne contient que deux covariants irréductibles, la limite totale des formes irréductibles sera \(S+\Sigma\). En admettant, ce qui est certainement vrai, mais non encore prouvé, que \(\Phi t\) comme \(Ft\) est omnipositif, on aurait pour la limite \(2S\), c'est-à-dire le double d'une certaine série de termes exponentiels connus, qui seront successivement positifs et négatifs: en attendant la preuve de cette loi d'omnipositivité, la limite privée\Sic{88} sera cette même série avec seulement les termes positifs doublés.

On peut obtenir d'autres limites supérieures en se servant de la forme canonique pour les invariants, pris séparément, et de la forme canonique à \emph{deux} variables pour les invariants et les covariants combinés; mais on introduit ainsi une difficulté de plus, car on aurait besoin de démontrer \emph{a priori} l'existence et le caractère exact du dénominateur de ces formes canoniques: ce qui n'a pas été encore fait. De même, en se servant de la fonction génératrice que j'ai employée ici, pour des valeurs \emph{données} de \(2i\) et \(2iH\Sic{89}\), on peut trouver des dénominateurs plus simples que le dénominateur \NFolio{S3}{113}général, auxquels répondront aussi des primaires connues: par exemple, pour le cas de \(2i=8\), on trouvera que l'on peut prendre pour le dénominateur
\[(1-t)(1-t^2)^2(1-t^3)^2(1-t^4)(1-t^5)(1-t^7),\]
au lieu de
\[(1-t)(1-t^2)^2(1-t^3)(1-t^4)(1-t^5)(1-t^6)(1-t^7);\]
et le numérateur restera encore omnipositif: ainsi la limite au nombre des adjoints sera réduite de la moitié; mais mon objet a été de trouver une limite supérieure \emph{universelle}, c'est-à-dire algébrique, et en même temps de ne pas admettre un principe quelconque reposant en aucun degré sur l'induction ou sur la probabilité. M. Camille Jordan a trouvé et publié, dans le \emph{Journal de Liouville}, une méthode pour déterminer une limite supérieure à l'ordre ou degré des \emph{grundformen} en se servant des principes de M. Gordan, mais je ne sais pas si ce grand géomètre ou aucun autre a réussi à déterminer une limite supérieure à leur nombre. La méthode de MM. Gordan et Jordan est le développement de la première de M. Cayley (celles\Sic{90} des hyperdéterminants), comme la mienne est le développement de sa seconde méthode, celle qui repose sur l'emploi de l'equation\Sic{91} partielle différentielle, nécessaire et suffisante pour déterminer l'existence des invariants et covariants proposés.

\ShortRule
Je donne en conclusion les formes actuelles de la fonction génératrice pour les covariants pris sans distinction quant à leur degré (ce qui revient à dire la fonction génératrice pour les \emph{différentiants}) pour les quantics binaires de tous degrés de 2 jusqu'à 8. Soit \(\mu\) le degré du quantic, \(G\) la fonction génératrice qui y répond.

Quand \(\mu=2\),
\[G=\frac{1}{(1-t)(1-t^2)}.\]

Quand \(\mu=3\),
\[G=\frac{1+t^3}{(1-t)(1-t^2)(1-t^4)}.\]

Quand \(\mu=4\),
\[G=\frac{1+t^3}{(1-t)(1-t^2)^2(1-t^3)}.\]

Quand \(\mu=5\),
\[G=\frac{1+t^2+3t^3+3t^4+4t^5+4t^6+6t^7+6t^8+4t^9+5t^{10}+3t^{11}+3t^{12}+t^{13}+t^{15}}{(1-t)(1-t^2)(1-t^4)(1-t^6)(1-t^8)}\Sic{92}.\]

Quand \(\mu=6\),
\[G=\frac{1+t^2+3t^3+4t^4+4t^5+4t^6+3t^7+3t^8+t^{10}}{(1-t)(1-t^2)(1-t^2)(1-t^3)(1-t^4)(1-t^5)}\Sic{93}.\]

Quand \(\mu=7\),
\[G=\frac{\left[\begin{aligned} &1+2t^2+6t^3+10t^4+19t^5+28t^6+44t^7+61t^8+79t^9+102t^{10}+129t^{11}+156t^{12} \\ &+173t^{13}+196t^{14}+215t^{15}+230t^{16}+231t^{17}+231t^{18}+230t^{19}+\ldots+2t^{34}+t^{35} \end{aligned}\right]}{(1-t)(1-t^2)(1-t^4)(1-t^6)(1-t^8)(1-t^{10})(1-t^{12})}\Sic{94}.\]

\NFolio{S3}{114}Quand \(\mu=8\),
\[G=\frac{1+2t^2+6t^3+12t^4+19t^5+25t^6+31t^7+36t^8+38t^9+36t^{10}+\ldots+t^{18}}{(1-t)(1-t^2)(1-t^2)(1-t^3)(1-t^3)(1-t^4)(1-t^5)(1-t^7)},\]
où l'on remarquera que, pour \(\mu=8\), \(G\) peut être changé dans la forme normale en multipliant son numérateur et son dénominateur par \(1+t^3\).

\ShortRule
En commençant par la forme brute
\[\frac{1-u^{-2}}{(1-tu^8)(1-tu^6)(1-tu^4)(1-tu^2)(1-t)(1-tu^{-2})(1-tu^{-4})(1-tu^{-6})(1-tu^{-8})},\]
on connaît que le nombre des covariants qui appartiennent à la forme binaire du huitième degré, et qui sont de l'ordre \(j\) dans les coefficients et du degré \(\epsilon\) dans les variables, est le coefficient\Sic{95} \(t^j.u^{\epsilon}\) dans le développement de cette fraction selon les puissances ascendantes de \(t\). De là on conclut que, \(j\) et \(\epsilon\) étant positifs, on peut substituer à cette fraction la fraction dont
\[(1-t^2)(1-t^3)(1-t^4)(1-t^5)(1-t^6)\times(1-t^7)(1-tu^8)(1-t^2u^{12})(1-t^2u^8)(1-t^2u^4)\]
est le dénominateur, et dont le numérateur est
\[\begin{aligned} &1+t^8+t^9+t^{10}+t^{18} \\ &+u^2(t^5+t^6+2t^7+2t^8+3t^9+2t^{10}+2t^{11}+t^{12}+t^{13}) \\ &+u^4(t^3+2t^4+2t^5+2t^6+2t^7+2t^8+t^9+t^{10}+t^{11}+t^{12}+2t^{13}+2t^{14}+t^{15}+t^{16}-t^{20}) \\ &+u^6(t^3+t^4+2t^5+3t^6+3t^7+3t^8+3t^9+2t^{10}+t^{11}+t^{12}) \\ &+u^8(t^3+t^4+t^5+2t^6+2t^7+3t^8+2t^9+t^{10}+t^{11}+t^{12}-t^{15}-t^{16}-t^{18}-t^{19}-t^{20}) \\ &+u^{10}(t^3+2t^4+3t^5+2t^6+2t^7+t^8-t^9-2t^{10} \\ &\quad -4t^{11}-4t^{12}-3t^{13}-3t^{14}-2t^{15}-t^{16}-t^{17}) \\ &+u^{12}(t^3+t^4-t^8-t^9-2t^{10}-2t^{11}-2t^{12}-2t^{13}-4t^{14} \\ &\quad -4t^{15}-4t^{16}-3t^{17}-2t^{18}-t^{19}-t^{20}+t^{21}+t^{22}) \\ &+u^{14}(t^3+t^4+t^5+t^6-t^7-t^8-3t^9-5t^{10}-6t^{11} \\ &\quad -6t^{12}-6t^{13}-4t^{14}-4t^{15}-2t^{16}-t^{17}) \\ &+u^{16}(-t^8-2t^9-4t^{10}-4t^{11}-6t^{12}-6t^{13}-6t^{14} \\ &\quad -5t^{15}-3t^{16}-t^{17}-t^{18}+t^{19}+t^{20}+t^{21}+t^{22}) \\ &+u^{18}(t^3+t^4-t^5-t^6-2t^7-3t^8-4t^9-4t^{10}-4t^{11} \\ &\quad -2t^{12}-2t^{13}-2t^{14}-2t^{15}-t^{16}-t^{17}+t^{21}+t^{22}) \\ &+u^{20}(-t^8-t^9-2t^{10}-3t^{11}-3t^{12}-4t^{13}-4t^{14} \\ &\quad -2t^{15}-t^{16}+t^{17}+2t^{18}+2t^{19}+3t^{20}+2t^{21}+t^{22}) \\ &+u^{22}(-t^5-t^6-t^7-t^9-t^{10}+t^{13}+t^{14}+t^{15} \\ &\quad +2t^{16}+3t^{17}+2t^{18}+2t^{19}+t^{20}+t^{21}+t^{22}) \\ &+u^{24}(t^{13}+t^{14}+2t^{15}+3t^{16}+3t^{17}+3t^{18}+3t^{19}+2t^{20}+t^{21}+t^{22}) \end{aligned}\]
\NFolio{S3}{115}\[\begin{aligned} &+u^{26}(-t^5+t^9+t^{10}+t^{11}\Sic{96}+2t^{12}+t^{13}+t^{14}+t^{15} \\ &\quad +t^{16}+2t^{17}+2t^{18}+2t^{19}+2t^{20}+2t^{21}+t^{22}) \\ &+u^{28}(t^{12}+t^{13}+2t^{14}+2t^{15}+3t^{16}+2t^{17}+2t^{18}+t^{19}+t^{20}) \\ &+u^{30}(t^7+t^{15}+t^{16}+t^{17}+t^{25}). \end{aligned}\]

Cette fraction a été prise sous sa forme canonique au moyen de l'introduction, dans le numérateur et le dénominateur, du facteur commun
\[(1+tu^6)(1+tu^4)(1+tu^2).\]

En opérant sur les termes positifs de ce numérateur par la méthode générale du tamisage et en combinant les résultats avec les \emph{primaires} donnés par le dénominateur, on obtient la table suivante pour le système complet des \emph{grundformen} du quantic du huitième degré:
\[\begin{array}{ccccccccccc} & & & & & \text{Degré dans les variables.} & & & & & \\ \text{Ordre dans les coefficients.} & 0 & 2 & 4 & 6 & 8 & 10 & 12 & 14 & 16 & 18 \\ 1 & & & & & 1 & & & & & \\ 2 & 1 & & 1 & & 1 & & 1 & & & \\ 3 & 1 & & 1 & 1 & 1 & 1 & 1 & 1 & & 1 \\ 4 & 1 & & 2 & 1 & 1 & 2 & 1 & 1 & & 1 \\ 5 & 1 & 1 & 2 & 2 & 1 & 3 & & 1 & & \\ 6 & 1 & 1 & 2 & 3 & 1 & 1 & & & & \\ 7 & 1 & 2 & 2 & 3 & & & & & & \\ 8 & 1 & 2 & 2 & 2 & & & & & & \\ 9 & 1 & 3 & 1 & & & & & & & \\ 10 & 1 & 2 & & & & & & & & \\ 11 & & 2 & & & & & & & & \\ 12 & & 1 & & & & & & & & \end{array}\]

Dans cette table un chiffre quelconque dans l'intérieur du cadre exprime le nombre des formes dérivées irréductibles de l'ordre qui se trouve au commencement de la ligne et du degré que\Sic{97} se trouve à la tête de la colonne dans laquelle le chiffre est situé. Ainsi, par exemple, il y aura trois covariants irréductibles de l'ordre 6 et du degré 6, 2 de l'ordre 8 et du degré 6, et ainsi en général. Le nombre total de ces formes irréductibles est 69, le degré le plus élevé 18, l'ordre le plus élevé 12. La limite supérieure donnée par la méthode expliquée dans ma dernière Communication (qui sort de la considération de la génératrice à une seule variable) est \(2(302)+2=606\), qui est beaucoup trop grand. Mais, en se servant de la même méthode appliquée à la fonction génératrice \emph{à deux variables} dans sa forme canonique donnée ci-dessus, au lieu de la fonction génératrice à une seule variable, on obtiendra comme limite supérieure
\[(2\sigma-\tau-2)+\epsilon+\nu,\]
\(\sigma\) étant la somme des coefficients positifs, \(\tau\) la somme des coefficients négatifs dans le numérateur, \(\epsilon\) le nombre des liaisons algébriques entre les \emph{primaires} \NFolio{S3}{116}qui répondent aux indices des facteurs du dénominateur, et \(\nu\) le nombre de ces facteurs.

On aura donc
\[\sigma=70, \quad \tau=70, \quad \nu=10, \quad \epsilon=\nu-8=2,\]
et la limite supérieure devient 80, qui n'est pas beaucoup plus grand que le nombre 69 qu'on a trouvé.

De même, pour le cas d'une fonction du sixième degré, la limite supérieure tirée de la fonction génératrice (dans sa forme canonique) à deux variables sera \((2\sigma-\tau-2)+\epsilon+\nu\), où l'on trouvera
\[\sigma=29, \quad \tau=29, \quad \nu=7, \quad \epsilon=\nu-6=1,\]
et conséquemment la limite devient 35, le vrai nombre étant 27.

La limite inférieure est évidemment dans tous les cas le nombre donné par la règle du tamisage: par conséquent, dans tous les exemples qu'on a précédemment traités, cette limite coïncide avec le nombre actuel des \emph{grundformen}. On peut à peine douter que cette identité, qui est conforme à la \emph{loi de parcimonie}, et soutenue par une induction à peu près irrésistible, ne soit d'application universelle, et il serait fort à désirer que M. Gordan ou quelqu'un de ses élèves fît connaître, s'il ne l'a pas déjà fait, le système des \emph{grundformen} pour le quantic du huitième degré obtenu par sa méthode, afin qu'on pût le comparer avec celui qui se déduit de la mienne.

Pour éviter toute ambiguïté, je dois ajouter que le\Sic{98} fonction génératrice à une variable est celle qui sert à donner le nombre total des covariants d'un ordre donné dans les coefficients sans que le degré dans les variables soit spécifié, tandis que la fonction génératrice à deux variables est celle qui sert pour l'énumération des covariants dont l'ordre et le degré sont tous les deux donnés. Les deux fonctions deviennent algébriquement égales quand, dans la dernière, on aura fait \(u=1\); mais le facteur commun au numérateur et au dénominateur ne sera pas en général le même dans les deux expressions.

\UnitStart{19}{PAPER 19}{19. Sur les covariants fondamentaux d'un système cubo-biquadratique binaire}
\NFolio{S3}{127}\PaperTitle{Sur les covariants fondamentaux d'un système cubo-biquadratique binaire}
\SourceLine{\emph{Comptes Rendus}, \textsc{lxxxvii}. (1878), pp. 242--4, 287--9.}
\textsc{Le} seul cas du dénombrement des \emph{grundformen} binaires qui restait à déterminer par ma méthode, hors de ceux qui ont été calculés par la méthode de Gordan, est celui de la combinaison d'une forme biquadratique avec une forme cubique binaire.

Grâce à la coopération intelligente et à la grande habileté, comme calculateur, de M. J. Franklin, un de mes élèves à Baltimore, je suis en état de présenter à l'Académie le tableau des invariants et covariants fondamentaux, donné par la méthode de tamisage.

En partant de la forme primitive
\[\frac{1 - u^{-2}}{(1 - tu^4)(1 - tu^2)(1 - t)(1 - tu^{-2})(1 - tu^{-4})(1 - \tau u^3)(1 - \tau u)(1 - \tau u^{-1})(1 - \tau u^{-3})},\]
on parvient à la fraction génératrice canonique, dont le dénominateur est
\[\begin{aligned} &(1 - t^2)(1 - t^3)(1 - t^2u^4)(1 - tu^4)(1 - \tau^4)(1 - \tau^2u^2)(1 - \tau u^3)(1 - t^2\tau^4) \\ &(1 - t\tau^4)(1 - t^3\tau^2)(1 - t^3\tau^4), \end{aligned}\]
et dont le numérateur contient 338\Sic{108} termes, dont ceux qui portent des coefficients positifs sont égaux en nombre à ceux qui portent le signe négatif. En effet, à chaque terme \(kt^{\alpha} . \tau^{\beta} . u^{\gamma}\) correspond un terme
\[- kt^{\alpha'} . \tau^{\beta'} . u^{\gamma'},\]
où \(\alpha + \alpha'\), \(\beta + \beta'\), \(\gamma + \gamma'\) sont des nombres constants, lesquels (si je ne me trompe, car j'ai eu le malheur de perdre le manuscrit) sont respectivement 12, 17, 11.

En représentant un terme \(kt^{\alpha} . \tau^{\beta} . u^{\gamma}\) par le symbole \((\alpha . \beta . \gamma)^k\), voici le tableau des termes positifs.
\NFolio{S3}{128}\[
\]

En effectuant le tamisage, ces combinaisons se réduisent aux 50 suivantes:
\[%
\]

\NFolio{S3}{129}En ajoutant à ces 50 \emph{grundformen} secondaires les 11 primaires qui proviennent du dénominateur dont les types sont
\[%
\]
on retrouve les 64 types calculés par M. Gundelfinger, selon la méthode de M. Gordan, avec l'exception des 3 suivants: \(3.4.2\), \(3.4.2\), \(4.5.1\).

Il reste à considérer les 3 covariants qui y correspondent; pour cela, je n'ai pas besoin de savoir la construction des \emph{grundformen} données par M. Gundelfinger, car on peut procéder par un calcul algébrique direct pour déterminer si, oui ou non, le nombre des covariants linéairement indépendants appartenant à un quelconque de ces types peut être comblé par la combinaison de certains des 61 covariants connus. Ce nombre, on peut toujours le déterminer \emph{a priori} par le théorème fondamental de M. Cayley, et, de plus, étant donné le type d'un covariant, on peut toujours trouver le covariant lui-même.

C'est par cette méthode, abrégée avec l'aide de quelques considérations appartenant à la théorie générale de la fraction génératrice, que je me suis convaincu de l'exactitude des résultats donnés par le tamisage pour le cas de deux biquadratiques, et que les deux formes, dites \emph{irréductibles}, qui se trouvaient dans le tableau de M. Gordan, mais qui ne figuraient pas dans le mien, étaient superflues.

C'est la méthode la plus courte. Cependant, afin d'ôter toute nécessité d'expliquer la base du raisonnement, au lieu de suivre cette méthode dans la Note insérée dans les \emph{Comptes rendus}, je jugeai préférable de prendre les deux formes qu'on obtient par la construction donnée par M. Gordan et d'en effectuer la décomposition, pour ainsi dire, sous les yeux du lecteur. J'espère, dans une prochaine Communication à l'Académie, par l'une ou l'autre de ces méthodes, pouvoir démontrer que les 3 \emph{grundformen} supposées dont il est question sont superflues aussi, et que le véritable nombre des invariants et covariants irréductibles pour le système cubo-biquadratique binaire est effectivement 61 et non pas 64, comme le pensait M. Gundelfinger. En tout cas, je ferai savoir le vrai nombre de ces \emph{grundformen}.

\ShortRule
Pour m'assurer de l'exactitude des résultats précédemment donnés, j'ai fait calculer la fraction génératrice (fonction seulement de \(t\) et \(\tau\)) dont le développement ne contient que les puissances positives de ces lettres, et tel \NFolio{S3}{130}que le coefficient numérique de \(t^n . \tau^{\nu}\) coïncide avec le nombre des covariants (d'un ordre \emph{quelconque} dans les variables) des degrés \(n\), \(\nu\) dans les coefficients de la biquadratique et la cubique respectivement. Cette fraction se déduit de la génératrice primitive
\[\frac{1}{(1 - tu^4)(1 - tu^2)(1 - t)(1 - tu^{-2})(1 - tu^{-4})(1 - \tau u^3)(1 - \tau u)(1 - \tau u^{-1})(1 - \tau u^{-3})}\]
(qui ne diffère de celle dont je me suis déjà servi que dans le numérateur où se trouve 1 au lieu de \(1 - u^{-2}\)) de la manière suivante. En la traitant comme une fonction de \(u\), et en la décomposant en fractions partielles, on prend la somme des coefficients (fonctions de \(t\) et \(\tau\)) de celles de ces fractions qui ont pour dénominateurs les facteurs de
\[1 - tu^4,\quad 1 - tu\Sic{109};\quad 1 - \tau u^3,\quad 1 - \tau u:\]
cette somme sera la fraction génératrice cherchée. Or il est facile de démontrer que, en mettant \(u = 1\) dans la fraction génératrice canonique déjà obtenue, les deux fractions doivent devenir égales: on a fait ce calcul et, en comparant les deux expressions, on a trouvé entre elles un accord parfait sans qu'il y ait eu occasion d'introduire, dans l'une ou l'autre, un changement numérique quelconque, preuve satisfaisante de l'exactitude des résultats et, en même temps, de l'habileté très-peu commune du calculateur (M. Franklin), qui, par son dévouement consciencieux et opiniâtre à ce long et pénible travail, a rendu un véritable service au progrès de la science algébrique.

Ce qui ajoute considérablement à la difficulté du travail est la circonstance suivante, qui est assez intéressante en elle-même pour que je la cite ici. En faisant la décomposition en fractions partielles de la génératrice primitive, on trouvera contenus, dans les coefficients de celles mêmes qu'on doit conserver, les facteurs
\[\frac{1}{t - \tau^2},\quad \frac{1}{t - \tau^4},\quad \frac{1}{t^3 - \tau^2},\quad \frac{1}{t^3 - \tau^4},\]
lesquels ne doivent et ne peuvent pas paraître dans la fraction canonique, de sorte qu'on sait d'avance que \(t - \tau^2\), \(t - \tau^4\), \(t^3 - \tau^2\), \(t^3 - \tau^4\) seront diviseurs exacts du numérateur de la fraction qui conduit à la fraction canonique. C'est, en effet, un théorème général que (quel que soit le nombre des \emph{quantics} donnés), le dénominateur de la fraction génératrice canonique ne peut jamais contenir des facteurs où les lettres prises avec des exposants positifs sont distribuées entre deux groupes.

Toujours des facteurs de cette forme se présenteront dans le cours du calcul; mais, à la fin, quand toutes les sommations auront été effectuées, ils doivent nécessairement disparaître par voie de division dans le numérateur. Sans cette propriété, qu'on peut démontrer \emph{a priori}, un\Sic{110} théorie de la fonction génératrice pour des systèmes de \emph{quantics} binaires aurait été impossible ou tout à fait inutile.

\NFolio{S3}{131}En ajoutant aux fractions canoniques que j'ai déjà données dans les \emph{Comptes rendus} celle qui appartient à deux quadratiques, c'est-à-dire
\[\frac{1 - t\tau u^2}{(1 - t^2)(1 - \tau^2)(1 - t\tau)(1 - tu^2)(1 - \tau u^2)}\Sic{111},\]
on voit qu'on est à présent en possession des génératrices canoniques pour tous les systèmes binaires qui proviennent des combinaisons deux à deux des ordres 2, 3, 4, c'est-à-dire \(2.2\), \(2.3\), \(2.4\), \(3.3\), \(3.4\), \(4.4\); et en ajoutant les génératrices déjà connues pour les \emph{quantics} linéaires, quadratiques, cubiques et biquadratiques, pris séparément, à celles que j'ai données dans les \emph{Comptes rendus} pour les \emph{quantics} des ordres 5, 6, 8, on aura de même les génératrices appartenant aux \emph{quantics} pris séparément d'un ordre quelconque, compris entre les limites 1 et 8, avec l'exception de 7, lequel cas M. Cayley a entrepris de calculer. De plus, j'ai donné, dans le second numéro du \emph{American Mathematical Journal}, la génératrice pour la partie invariantive du \emph{quantic} de l'ordre 10, et je me propose de la compléter en faisant calculer, en outre, sa partie covariantive.

J'ai aussi obtenu la génératrice générale pour un nombre quelconque donné des formes linéaires, et la même pour les formes quadratiques, entre lesquelles deux génératrices il existe un rapport algébrique vraiment remarquable, de sorte que, par le moyen d'une substitution algébrique des plus simples, on peut passer immédiatement de l'une à l'autre; mais ce travail n'a pas encore été publié.

Si quelqu'un voulait bien entreprendre le calcul de la génératrice des formes fondamentales pour le \emph{quantic} de l'ordre 9, on aurait une collection très-compacte et assez étendue de ces fonctions importantes.

Je saisis cette occasion pour renouveler mes instances auprès des disciples de M. Gordan, si nombreux et si largement disséminés dans l'Allemagne, l'Italie et ailleurs, de vouloir bien faire exécuter entre eux, par sa méthode, les travaux nécessaires pour confirmer ou réfuter le dénombrement, que j'ai récemment publié dans les \emph{Comptes rendus}, des covariants irréductibles appartenant au \emph{quantic} du huitième degré. Ce serait manquer aux devoirs imposés par la science et la grande renommée de M. Gordan que de ne pas répondre à cet appel. Quant aux résultats que j'ai donnés ici pour le cas de la combinaison des ordres 3 et 4, il est bon d'ajouter que l'ordre le plus élevé des covariants irréductibles 6 est d'accord avec la limite supérieure pour le cas d'un nombre quelconque de \emph{quantics} dont l'ordre de chacun n'excède pas 4, selon la formule donnée par M. Camille Jordan dans une séance toute récente de l'Académie. On trouvera, en effet, que, pour le cas supposé, cette limite est le nombre 6 lui-même.

\UnitStart{20}{PAPER 20}{20. Sur le vrai nombre des formes irréductibles du système cubo-biquadratique}
\NFolio{S3}{132}\PaperTitle{Sur le vrai nombre des formes irréductibles du système cubo-biquadratique}
\SourceLine{\emph{Comptes Rendus}, \textsc{lxxxvii}. (1878), pp. 445--448.}
\textsc{En} addition aux 61 formes irréductibles que j'ai trouvées dans une Communication précédente faite à l'Académie, M. Gundelfinger affirme l'existence de trois autres: deux du type \(3.4.2\) et une du type \(4.5.1\), où le premier, le deuxième et le troisième chiffre expriment respectivement le degré ou l'ordre de la forme dans les coefficients de la biquadratique, de la cubique et dans les variables.

Je me bornerai dans cette Note à démontrer qu'il n'existe nul covariant du type \(3.4.2\).

Ce que M. Gordan nomme une \emph{Ueberschiebung}, je le nommerai une \emph{alliance}: si \(f\) et \(\phi\) représentent
\[(a_0, a_1, a_2, \ldots)(x, y)^m;\quad (b_0, b_1, \ldots)(x, y)^n,\]
l'alliance \((f, \phi)^i\), \(i\) n'étant pas plus grand ni que \(m\) ni que \(n\), sera un covariant de l'ordre \(m + n - 2i\), dont le coefficient de \(x^{m+n-2i}\), que je nommerai \emph{son représentant}, est
\[(1, -1)^i(a_0b_i, a_1b_{i-1}, a_2b_{i-2}, \ldots, a_ib_0).\]

Je considérai\Sic{112} le système spécial composé de \((a,\penalty300  b,\penalty300  c,\penalty300  d,\penalty300  e)(x,\penalty300  y)^4\) et de \((1,\penalty300  \beta,\penalty300  0,\penalty300  1)(x,\penalty300  y)^3\), où \(\beta\) sera traité comme un infinitésimal.

On aura donc
\[\begin{aligned} 0.1.3 &= x^3 + 3\beta x^2y + y^3, \\ 0.2.2 &= 0x^2 + xy + \beta y^3\Sic{113}, \\ 0.3.3 &= x^3 + 3\beta x^2y - y^3, \\ 0.4.6 &= x^6 - y^6 + 6\beta x^5y, \\ 1.0.4 &= ax^4 + 4bx^3y + 6cx^2y^2 + 4dxy^3 + ey^4, \\ 2.0.4 &= Ax^4 + 4Bx^3y + 6Cx^2y^2 + 4Dxy^3 + Ey^4, \end{aligned}\] \NFolio{S3}{133}où
\[A = ac - b^2,\quad C = \frac{2ae - bd - c^2}{3},\quad D = \frac{be - cd}{2};\]
\[\begin{aligned} 0.4.4 &= x^2y^2 + \ldots, \\ 2.0.8 &= \ldots + e^2y^8, \\ 0.3.9 &= x^9 + \ldots. \end{aligned}\]

Faisons
\[\begin{array}{llcl} l & = (1.0.4,\ 0.1.3)^3, & \text{dont le type est} & 1.1.1, \\ m & = (2.0.4,\ 0.1.3)^3, & \text{„} & 2.1.1, \\ n & = \ldots, & \text{„} & 2.0.0, \\ p & = \ldots, & \text{„} & 3.2.0, \\ r_1 & = (1.0.4,\ 0.3.3)^3, & \text{„} & 1.3.1, \\ r_2 & = (1.0.4,\ 0.3.5)^4, & \text{„} & 1.3.1, \\ s_1 & = (2.0.4,\ 0.3.3)^3, & \text{„} & 2.3.1, \\ s_2 & = (2.0.4,\ 0.3.5)^4, & \text{„} & 2.3.1, \\ s_3 & = (2.0.8,\ 0.3.9)^8, & \text{„} & 2.3.1, \\ t_1 & = (1.0.4,\ 0.4.6)^4, & \text{„} & 1.4.2, \\ t_2 & = (1.0.4,\ 0.4.4)^3, & \text{„} & 1.4.2, \\ u & = \ldots & \text{„} & 0.2.2. \end{array}\]
Alors les huit produits \(mr_1\), \(mr_2\), \(ls_1\), \(ls_2\), \(ls_3\), \(nt_1\), \(nt_2\), \(pu\) seront tous du type \(3.4.2\).

En se servant de la notation \(R\phi\) pour exprimer le coefficient de la plus haute puissance de \(x\) dans la forme la plus générale de \(\phi\), on obtient, pour le système spécial dont il s'agit,
\[\begin{aligned} Rl &= a + 3c\beta - d, & Rm &= A + 3C\beta - D, \\ Rr_1 &= a + 3c\beta + d, & Rs_1 &= A + 3C\beta + D, \\ Rr_2 &= a + 12c\beta - 4d, & Rs_2 &= A + 12C\beta - 4D; \end{aligned}\]
donc
\[\begin{aligned} Rmr_1 &= (a + d + 3c\beta)(A - D + 3C\beta), \\ Rmr_2 &= (a - 4d + 12c\beta)(A - D + 3C\beta), \\ Rls_1 &= (a - d + 3c\beta)(A + D + 3C\beta), \\ Rls_2 &= (a - d + 3c\beta)(A - 4D + 12C\beta). \end{aligned}\]

\(Rs_3\) possédera évidemment le terme \(e^2\).

\(Rt_1\), en négligeant les termes contenant \(\beta\), sera formé au moyen des deux séries de coefficients
\[\begin{matrix} a & b & c & d & e, \\ 1 & 0 & 0 & 0 & 0 \end{matrix}\]
et sera égal à \(e\), et de même, sous la même supposition, \(Rt_2\) sera formé au moyen des deux séries
\[\begin{matrix} a & b & c & d, \\ 0 & 0 & 1 & 0, \end{matrix}\]
et sera égal à \(b\).

\NFolio{S3}{134}De plus, \(R(u)\) est absolument zéro, et
\[n = ae - 4bd + 3c^2.\]

On voit donc que \(R(ls_3)\), seul des huit produits, contiendra le terme \(de^2\), et conséquemment ne peut pas entrer dans une équation numérique quelconque entre ces produits. En le mettant de côté, on voit que, des sept produits qui restent, \(R(nt_1)\) et \(R(nt_2)\) contiendront, le premier, à lui seul, le terme \(c^2e\), le second, à lui seul, le terme \(c^2b\); conséquemment, en se souvenant que \(R(pu) = 0\), ce n'est qu'entre \(Rmr_1\), \(Rmr_2\), \(Rls_1\), \(Rls_2\) qu'une liaison numérique (s'il y en a aucune) peut exister. Quant à ces quatre quantités, si même on ne tenait nul compte de \(\beta\), une seule combinaison linéaire existe entre elles, pour laquelle la valeur est zéro, c'est-à-dire
\[3R(ls_1) - 2R(ls_2) - 3R(mr_1) + 2R(mr_2)\Sic{114},\]
laquelle, en ayant égard à \(\beta\), devient
\[(a - d + 3c\beta)(5A - 5D - 15C\beta) - (A - D + 3C\beta)(5a - 5d - 15c\beta),\]
c'est-à-dire
\[30[(A - D)c - (a - d)C]\beta,\]
qui, évidemment, n'est pas zéro. Donc les huit covariants réductibles du type \(3.4.2\), \(mr_1\), \(mr_2\), \(ls_1\), \(ls_2\), \(ls_3\), \(nt_1\), \(nt_2\), \(pu\) pour le système spécial qu'on a considéré, et \emph{à plus forte raison} pour le système cubico-biquadratique général, sont linéairement indépendants.

Trouvons le nombre total des covariants linéairement indépendants de ce type. En général, pour deux formes dont les ordres sont \(i\), \(i'\), les covariants du type \(j\), \(j'\), \(\epsilon\) linéairement indépendants sont en nombre égal à \(S - S'\), ou\Sic{115}
\[S = \sum_{m=w}^{m=0} (m : i, j)(w - m : i', j') \text{ et } S' = \sum_{m=w'}^{m=0} (m : i, j)(w' - m : i', j'),\]
\[w = \frac{ij + i'j' - \epsilon}{2},\quad w' = w - 1,\]
\((m : i, j)\) représentant le nombre des compositions qu'on peut effectuer de \(m\) avec \(j\) chiffres (zéro y compris) dont nul ne surpasse \(i\), ou bien avec \(i\) chiffres dont nul ne surpasse \(j\).

Dans le cas actuel,
\[\begin{gathered} w = \frac{4.3 + 3.4 - 2}{2} = 11,\quad w' = 10, \\ i = j' = 4,\quad j = i' = 3. \end{gathered}\]

En donnant à \(m\) les valeurs successives de 0 jusqu'à 11, on trouve pour \((m : 3, 4)\) ou bien \((m : 4, 3)\) les valeurs
\[1, 1, 2, 3, 4, 4, 5, 4, 4, 3, 2, 1,\]
et, en faisant la progression dans le sens inverse,
\[1, 2, 3, 4, 4, 5, 4, 4, 3, 2, 1, 1.\] \NFolio{S3}{135}On a conséquemment
\[\begin{array}{rcrrrrrrrrrrrr} S & = & 1 & + 2 & + 6 & + 12 & + 16 & + 20 & + 20 & + 16 & + 12 & + 6 & + 2 & + 1, \\ S' & = & & 2 & + 3 & + 8 & + 12 & + 20 & + 16 & + 20 & + 12 & + 8 & + 3 & + 2 \end{array}\]
et
\[\begin{array}{rcrrrrrrrrrrrr} S - S' & = & 1 & & + 3 & + 4 & + 4 & & + 4 & - 4 & & - 2 & - 1 & - 1 \\ & = & 8. & & & & & & & & & & & \end{array}\]
Conséquemment le nombre \emph{total} des covariants linéairement indépendants du type \(3.4.2\) n'est pas plus grand que le nombre des covariants de ce même type linéairement indépendants et \emph{réductibles}: il n'y a donc pas de place \emph{in rerum natura} pour les deux covariants quadratiques \emph{irréductibles} du type \(3.4.2\) imaginés par M. Gundelfinger.

Dans une prochaine Communication j'entreprendrai l'examen de la seule forme qui reste à discuter, c'est-à-dire le covariant linéaire des degrés 4, 5 dans les coefficients, qui se trouve dans la Table de M. Gundelfinger, mais en dehors de la mienne. On sait déjà que le nombre des formes irréductibles pour le système en question est ou 61 ou 62. Il me semble peu douteux que c'est le premier de ces nombres qui sortira victorieux de la discussion du type \(4.5.1\).

\UnitStart{21}{PAPER 21}{21. Détermination du nombre exact des covariants irréductibles du système cubo-biquadratique binaire}
\NFolio{S3}{136}\PaperTitle{Détermination du nombre exact des covariants irréductibles du système cubo-biquadratique binaire}
\SourceLine{\emph{Comptes Rendus}, \textsc{lxxxvii}. (1878), pp. 477--481.}
\textsc{Le} seul type donné par M. Gundelfinger qui reste à discuter est le covariant linéaire des degrés 4 et 5 dans les coefficients de la biquadratique et la cubique respectivement. Un type quelconque étant représenté par \(\alpha . \beta . \gamma\) quand ce type est monadelphique, je me servirai de \(\alpha . \beta . \gamma\) indifféremment pour signifier le type et la forme qui y appartient et de \([\alpha . \beta . \gamma]\) pour signifier le coefficient de la plus haute puissance de \(x\) dans cette forme. On trouvera que le type \(4.5.1\) qui est à discuter peut être produit de douze manières diverses, par la combinaison entre eux des types inférieurs déjà reconnus comme appartenant à des formes irréductibles, et j'écrirai les douze produits correspondants sous la forme
\[\begin{aligned} Z_1 &= (3.0.6, 0.2.6)^6(1.0.4, 0.3.3)^3, & X &= (3.0.0)(1.0.4, 0.5.5)^4, \\ Z_2 &= (3.0.6, 0.2.6)^6(1.0.4, 0.3.5)^4, & Y_2 &= (2.0.0)(2.0.8, 0.5.9)^8, \\ U_1 &= (1.1.1)(3.0.0)(0.4.0), & Y_1 &= (2.0.0)(2.0.4, 0.5.5)^4, \\ U_2 &= (1.1.1)(3.0.6, 0.4.6)^6, & J_1 &= (2.1.1)(2.0.4, 0.4.4)^4, \\ U_3 &= (1.1.1)(3.0.8, 0.4.8)^8, & J_2 &= (2.1.1)(2.0.0)(0.4.0), \\ U_4 &= (1.1.1)(3.0.12, 0.4.12)^{12}, & J_3 &= (2.1.1)(2.0.8, 0.4.8)^8. \end{aligned}\]

Ecrivons
\[0.1.3 = (1, 0, 0, 1)(x, y)^3,\quad 1.0.4 = (a, b, c, d, e)(x, y)^4,\]
on aura
\[2.0.4 = (A, B, C, D, E)(x, y)^4,\]
où
\[A = ac - b^2,\quad B = \frac{ad - be}{2}\Sic{116},\quad C = \frac{ae + 2b - 3c^2}{6}\Sic{117},\quad D = \frac{be - cd}{2},\quad E = ce - d^2,\]
\[3.0.6 = (L, M, N, P, Q, R, S)(x, y)^6,\]
où
\[L = a^2d - 3abc + 2b^3,\quad 2P = b^2e - d^2a,\quad S = - e^2b + 3edc - 2d^3,\]
\[[1.1.1] = [(1.0.4, 0.1.3)^3] = a - d,\quad [2.1.1] = [(2.0.4, 0.1.3)^3] = A - D,\]
\[0.2.2 = xy,\quad 0.3.3 = x^3 - y^3,\quad 0.5.5 = x^4y - xy^4,\quad 0.3.5 = x^4y + xy^4.\] \NFolio{S3}{137}Donc
\[[(2.0.4, 0.5.5)^4] = A + 4D,\quad [(1.0.4, 0.5.5)^4] = a + 4d,\]
\[0.2.6 = x^6 + 2x^3y^3 + y^6,\]
donc
\[[(3.0.6, 0.2.6)^6] = L - 2P + S,\]
\[0.4.6 = x^6 - y^6,\]
donc
\[[(3.0.6, 0.4.6)^6] = L - S.\]

Faisons
\[a = 1,\quad c = b^2,\quad e = bd;\]
alors \(A = 0\), \(D = 0\).

Donc
\[Y_1 = 0,\quad J_1 = 0,\quad J_2 = 0,\quad J_3 = 0.\]

Je vais démontrer que nulle liaison linéaire ne subsistera entre les coefficients de la plus haute puissance de \(x\) dans les huit covariants \(X\), \(Y_2\), \(Z_1\), \(Z_2\), \(U_1\), \(U_2\), \(U_3\), \(U_4\). \(3.0.12\) représente \((1.0.4)^3\), et \(0.4.12\) représente \((0.1.3)^4\); donc \(U_4\) contiendra \(a^4\), c'est-à-dire 1, et, comme on va voir, sera la seule des huit formes nommées qui le contient; donc la liaison, si elle existe, ne peut pas contenir \(U_4\).
\[\begin{aligned} &2.0.0 = ae - 4bd + 3c^2 = 3(b^4 - bd), \\ &0.5.9 = (0.1.3)^2(0.3.3) = (x^3 + y^3)^2(x^3 - y^3) = x^9 + x^6y^3 - x^3y^6 - y^9, \\ &2.0.8 = (1.0.4)^2 = e^2y^8 + \ldots. \end{aligned}\]

Donc \([(2.0.8, 0.5.9)^8]\) contiendra le terme \(e^2\), et \(Y_2\), par conséquent, le terme \(b^4e^2\) ou \(b^6d^2\).
\[[(1.0.4, 0.3.3)^3] = a + d,\quad [(1.0.4, 0.3.5)^4] = a - 4d;\]
ainsi on peut remplacer \((Z_1)\), \((Z_2)\) par les combinaisons linéaires \(T_1\), \(T_2\), où
\[T_1 = L - 2P + S,\quad T_2 = d(L - 2P + S),\]
et
\[L = d - b^3,\quad 2P = b^3d - d^2,\quad S = 2b^3d^2 - 2d^3,\]
\[(X) = (1 + 4d)\Delta,\quad (U_1) = (1 - d)\Delta,\]
où
\[\Delta = \begin{vmatrix} a & b & c \\ b & c & d \\ c & d & e \end{vmatrix} = \begin{vmatrix} 1 & b & b^2 \\ b & b^2 & d \\ b^2 & d & bd \end{vmatrix},\]
de sorte qu'on peut substituer, au lieu de \((X)\) et \((U_1)\), \(\Delta\) et \(d\Delta\),
\[(U_2) = (1 - d)(L - S),\]
\[\begin{aligned} &3.0.8 = (a, b, c, d, e)(x, y)^4 . (A, B, C, D, E)(x, y)^4, \\ &0.4.8 = xy(x^3 + y^3)^2 + x^7\Sic{118}y + 2x^4y^4 + xy^7. \end{aligned}\]

Donc \((U_3) = (1 - d)\Lambda\), où \(\Lambda\) est une fonction linéaire de \(aB\), \(bA\), \(cb\Sic{119}\), \(dB\), \(bD\), \(aE\), \(eA\), \(dE\), \(eD\), c'est-à-dire, puisque \(A = 0\), \(D = 0\), \(\Lambda\) est une fonction linéaire de
\[d - b^3;\quad b^3d + 2b^3 - 3b^4;\quad d^2 - b^3d;\quad b^3d - d^2;\quad b^3d^2 - d^3.\]

\NFolio{S3}{138}On voit que \(b^6d^2\) n'entre comme terme dans aucune des quantités
\[T_1,\quad dT_1,\quad \Delta,\quad d\Delta,\quad (1 - d)(L - S),\quad (1 - d)\Lambda;\]
donc la liaison dont on discute l'existence ne peut pas contenir\Sic{120}.

Quant aux six quantités qui restent, \(\Delta\) seul contient \(b^6\), \(d\Delta\) seul \(db^6\), et \(\Lambda\) seul \(b^4\); donc la liaison, si elle existe, doit avoir lieu entre
\[T_1,\quad dT_1,\quad (1 - d)(L - S),\]
et conséquemment entre les trois quantités
\[L - 2P + S,\quad (1 - d)(L - P),\quad (1 - d)(S - P),\]
dont la dernière seule contient \(d^4\) et les deux premières, c'est-à-dire
\[(1 - d)[d + 2d^2 - (1 - d\Sic{121})b^3],\quad \frac{1}{2}(1 - d)[2d + d^2 - (2 + d)b^3],\]
ne sont pas l'une un multiple de l'autre. Donc il n'y a nulle liaison linéaire entre des coefficients du même rang des douze covariants qu'on considère pour le cas où \(1.0.4\) et \(0.1.3\) sont de la forme
\[(1, b, b^2, d, bd)(x, y)^4,\quad (1, 0, 0, 1)(x, y)^3\]
respectivement, et conséquemment, dans le cas général, une telle liaison, si elle existe, ne peut avoir lieu qu'entre les quatre dont les coefficients en question s'évanouissent pour le cas spécial, c'est-à-dire entre \(Y_1\), \(J_1\), \(J_2\), \(J_3\), mais cela est inadmissible; car, sur cette supposition, on aurait
\[\lambda(2.0.0)(2.5.1) + \mu(2.1.1)(2.4.1\Sic{122}) = 0,\]
où les quatre facteurs sont irréductibles. Il y a donc douze covariants réductibles, mais linéairement indépendants, du type \(4.5.1\).

Or le nombre total des covariants de ce type linéairement indépendants est \(S - S'\), ou
\[S = \sum_{q=0}^{q=w} (q : 4, 4)(w - q : 3, 5) \text{ et } w = \frac{4.4 + 3.5 - 1}{2} = 15,\]
et \(S'\) est ce que \(S\) devient quand on substitue \(w - 1\) (c'est-à-dire 14) à \(w\). Or, en donnant à \(q\) les valeurs successives de 0 jusqu'à 15, \((q : 4, 4)\) prend les valeurs
\[1, 1, 2, 3, 5, 5, 7, 7, 8, 7, 7, 5, 5, 3, 2, 1\]
et \((q : 3, 5)\)
\[1, 1, 2, 3, 4, 5, 6, 6, 6, 6, 5, 4, 3, 2, 1, 1.\]
On a donc
\[\begin{aligned} S &= 1 + 1 + 4 + 9 + 20 + 25 + 42 \\ &\quad + 42 + 48 + 42 + 35 + 20 + 15 + 6 + 2 + 1, \\ S' &= 1 + 2 + 6 + 12 + 25 + 30 \\ &\quad + 42 + 42 + 48 + 35 + 28 + 15 + 10 + 3 + 2 \end{aligned}\]
et
\[S - S' = 1 + 2 + 3 + 8 + 12 + 6 - 6 - 8 - 4 - 1 - 1 = 12,\]
c'est-à-dire le nombre total des covariants linéairement indépendants du type \(4.5.1\) est entièrement épuisé par les covariants réductibles et linéairement \NFolio{S3}{139}indépendants de ce type. Donc il n'y a nul covariant irréductible du type \(4.5.1\), et conséquemment le montant des \emph{grundformen} pour le système cubo-biquadratique binaire est 61, comme j'ai trouvé, et non pas 64 comme M. Gundelfinger avait pensé.

Je conclus par l'observation importante que ma méthode serait parfaitement démontrée \emph{à priori} si l'on pouvait démontrer le théorème suivant:

Soit \(\sigma\) le nombre total de formes linéairement indépendantes d'un type donné appartenant à un système donné de quantics, c'est-à-dire \(\sigma = S - S'\) pour les formes binaires obtenues par composition des formes irréductibles de types inférieurs, et \(\sigma'\) le nombre de formes du même type\Sic{123}; alors, si \(\sigma\) n'est pas plus petit que \(\sigma'\), le nombre des formes irréductibles du type sera \(\sigma - \sigma'\) et dans le cas contraire zéro: c'est-à-dire que, dans le premier cas, il n'existera nulle liaison linéaire entre les formes composées et, dans le cas contraire, seulement \(\sigma' - \sigma\) telles liaisons. Ce principe, indubitablement vrai pour les quantics binaires, s'étend probablement à des quantics en général et, puisque j'ai donné la règle universelle pour trouver le nombre total des formes linéairement indépendantes d'un type donné, il s'ensuit que, si l'on possède la connaissance d'une assemblée de formes ou plus simplement la connaissance des types numériquement exprimes\Sic{124} qui figurent dans une assemblée, parmi lesquels se trouvent toutes les formes irréductibles, on a le moyen de trouver par un calcul purement arithmétique quels sont les types qui correspondent à des formes irréductibles et combien il y en a pour chaque type.

On aurait donc la solution arithmétique et sans tâtonnement du problème qui vient à la fin de la méthode de M. Gordan, dont la difficulté a créé tant d'embarras dans l'application de cette méthode et produit des erreurs tellement graves dans les résultats obtenus et jusqu'à ce jour acceptés comme vrais.

\UnitStart{22}{PAPER 22}{22. Sur les covariants irréductibles du quantic du septième ordre}
\NFolio{S3}{140}\PaperTitle{Sur les covariants irréductibles du quantic du septième ordre}
\SourceLine{\emph{Comptes Rendus}, \textsc{lxxxvii}. (1878), pp. 505--509.}
M. \textsc{Cayley} a eu la bonté de calculer pour moi, par une méthode propre à lui, la fraction génératrice pour le quantic \((x, y)^7\) dans sa forme réduite. Il trouve que son numérateur est
\Wide{\small}{3pt}{\[\begin{array}{ll} a^0 . 1 & + a^{36}x^{14} \\ + a^1(- x - x^3 - x^5) & + a^{35}(- x^9 - x^{11} - x^{13}) \\ + a^2(+ x^2 + x^4 + 2x^6 + x^8 + x^{10}) & + a^{34}(x^4 + x^6 + 2x^8 + x^{10} + x^{12}) \\ + a^3(- x^7 - x^9 - x^{11} - x^{13}) & + a^{33}(- x - x^3 - x^5 - x^7) \\ + a^4(2x^4 + x^8 + x^{14}) & + a^{32}(1 + x^6 + 2x^{10}) \\ + a^5(x + 2x^3 - x^9 - x^{11}) & + a^{31}(- x^3 - x^5 + 2x^{11} + x^{13}) \\ + a^6(- 1 + 2x^2 - x^4 - x^8 - x^{10} + x^{12}) & + a^{30}(x^2 - x^4 - x^6 - x^{10} - 2\Sic{125}x^{12} - x^{14}) \\ + a^7(4x + 4x^5 - x^7 - x^9 + x^{11} - x^{13}) & + a^{29}(- x + x^3 - x^5 - x^7 + 4x^9 + 4x^{13}) \\ + a^8(2 - x^2 - 3x^6 - 3x^8 - x^{10} - x^{12}) & + a^{28}(- x^2 - x^4 - 3x^6 - 3x^8 - x^{12} + 2x^{14}) \\ + a^9(x + 3x^3 + x^5 - x^7 + 2x^9 + 2x^{13}) & + a^{27}(2x + 2x^5 - x^7 + x^9 + 3x^{11} + x^{13}) \\ + a^{10}(- 1 + 4x^2 - x^6 - 2x^8 - 2x^{10} - x^{14}) & + a^{26}(- 1 - 2x^4 - 2x^6 - x^8 + 4x^{10}\Sic{126} - x^{14}) \\ + a^{11}(5x + 3x^3 + 2x^5 - x^7 - 2x^9 - x^{11} + x^{13}) & + a^{25}(x - x^3 - 2x^5 - x^7 + 2x^9 + 3x^{11} + 5x^{13}) \\ + a^{12}(5 + x^2 - 4x^6 - 6x^8 - 4x^{10} - x^{12} - 2\Sic{127}x^{14}) & + a^{24}(2 - x^2 - 4x^4 - 6x^6 - 4x^8 + x^{10}\Sic{128} + 5x^{14}) \\ + a^{13}(x - 4x^5 - 4x^7 - x^9 + x^{11} + 4x^{13}) & + a^{23}(+ 4x + x^3 - x^5 - 4x^7 - 4x^9 + x^{13}) \\ + a^{14}(2 + 5x^2 + x^4 + x^6 - 2x^8 + 3x^{12} - x^{14}) & + a^{22}(- 1 + 3x^2 - 2x^4\Sic{129} + x^8 + x^{10} + 5x^{12} + 2x^{14}) \\ + a^{15}(3x - x^3 - x^5 - 7x^7 - 5x^9 - x^{11} - x^{13}) & + a^{21}(- x - x^3 - 5x^5 - 7x^7 - x^9 - x^{11} + 3x^{13}) \\ + a^{16}(6 + 3x^2 + 3x^4 - 4x^6 - 3x^8 - x^{12} + 5x^{14}) & + a^{20}(5 - x^2 - 3x^6 - 4x^8 + 3x^{10} + 3x^{12} + 6x^{14}) \\ + a^{17}(- x - 2x^3 - 9x^5 - 8x^7 - 4x^9 - 3x^{11} + 4x^{13}) & + a^{19}(4x - 3x^3 - 4x^5 - 8x^7 - 9x^9 - 2x^{11} - x^{13}) \\ + a^{18}(2 + 6x^2 + x^4 + 2x^6 + 2x^8 + x^{10} + 6x^{12} + 2x^{14}) & \end{array}\]}

Quant au dénominateur, on sait d'avance qu'il est
\[(1 - ax)(1 - ax^3)(1 - ax^5)(1 - ax^7)(1 - a^4)(1 - a^6)(1 - a^8)(1 - a^{10})(1 - a^{12}).\]

Pour obtenir la fraction génératrice sous sa forme canonique, je multiplie le numérateur et le dénominateur de cette forme réduite chacun par
\[(1 + a^6)(1 + a^{10})(1 + ax)(1 + ax^3)(1 + ax^5).\]

\NFolio{S3}{141}Alors le dénominateur devient évidemment
\[(1 - a^4)(1 - a^8)(1 - a^{12})^2(1 - a^{20})(1 - a^2x^2)(1 - a^2x^6)(1 - a^2x^{10})(1 - ax^7)\]
et le numérateur devient \(P + Q\) où, pour trouver \(Q\), on n'a qu'à substituer, pour un terme quelconque \(Ka^jx^{\epsilon}\), le terme \(Ka^{j'}x^{\epsilon'}\), avec la condition que
\[j + j' = 55 \text{ et } \epsilon + \epsilon' = 23.\]

On voit que la fraction sera alors sous sa forme canonique, par la raison qu'on ne trouvera ni \(a^4\), ni \(a^8\), ni \(a^{12}\), ni \(a^{20}\) dans le numérateur affecté du signe \(-\). On comprend qu'en effectuant le développement de l'une ou l'autre expression, selon les puissances ascendantes de \(a\) et de \(x\), le coefficient de \(a^jx^{\epsilon}\) exprimera le nombre total des covariants du degré \(j\) dans les coefficients du quantic du septième ordre et de l'ordre \(\epsilon\) dans les variables.

Je trouve alors, pour la valeur de \(P\), l'expression suivante:
\[\begin{aligned} &a^0 . 1 \\ &+ a^3(x^3 + x^5 + x^7 + x^9 + x^{11} + x^{15}) \\ &+ a^4(2x^4 + x^6 + 2x^8 + x^{10} + x^{14}) \\ &+ a^5(x + 2x^3 + 2x^5 + 2x^7 + 2x^9 - x^{17} - x^{21}) \\ &+ a^6(x^2 + 2x^4 + 3x^6 + 2x^8 + 2x^{12} - x^{14} - x^{16}) \\ &+ a^7(3x + x^3 + 5x^5 + x^7 + x^{11} - x^{13} - 2x^{15} - x^{19} + x^{23}) \\ &+ a^8(2 + 3x^2 + 3x^4 + 6x^6 + 3x^{10} - 2x^{12} - 2x^{14} - x^{16} - 2x^{18}) \\ &+ a^9(3x + 5x^3 + 7x^5 + 2x^7 + 4x^9 - x^{11} - 2x^{13} - 2x^{15} - 3x^{17} - x^{19}) \\ &+ a^{10}(5x^2 + 4x^4 + 6x^6 + 6x^8 - 3x^{10} - 3x^{12} + x^{14} - 4x^{16} - x^{18} - x^{22}) \\ &+ a^{11}(5x + 8x^3 + 11x^5 - 4x^7 - 2x^{11} + x^{13} - 3x^{15} - x^{17}) \\ &+ a^{12}(4 + 9x^2 + 9x^4 + 12x^6 + 2x^{10} - 7x^{12} - 5x^{14} - 4x^{16} - x^{20} + x^{22}) \\ &+ a^{13}(9x + 8x^3 + 13x^5 + 5x^7 - x^9 \\ &\quad - 3x^{11} - 13x^{13} - 9x^{15} - 3x^{17} - x^{19} + x^{21}) \\ &+ a^{14}(4 + 9x^2 + 12x^4 + 15x^6 - 2x^8 - 3x^{10} \\ &\quad - 10x^{12} - 11x^{14} - 8x^{16} - 3x^{18} + 3x^{22}) \\ &+ a^{15}(9x + 12x^3 + 16x^5 + 6x^7 + 6x^9 \\ &\quad - 7x^{11} - 11x^{13} - 9x^{15} - 4x^{17} - x^{19} + 2x^{21} + 2x^{23}) \\ &+ a^{16}(5 + 14x^2 + 15x^4 + 12x^6 + x^8 - x^{10} \\ &\quad - 13x^{12} - 4x^{14} - 10x^{16} - x^{18} + 3x^{20} + 2x^{22}) \\ &+ a^{17}(12x + 14x^3 + 17x^5 - 5x^7 - 3x^9 - 17x^{11} \\ &\quad - 16x^{13} - 11x^{15} - 5x^{17} + 2x^{19} + 3x^{21}) \\ &+ a^{18}(9 + 14x^2 + 14x^4 + 14x^6 - 4x^8 - 13x^{10} \\ &\quad - 21x^{12} - 18x^{14} - 18x^{16} - x^{18} + 2x^{20} + 5x^{22}) \\ &+ a^{19}(15x + 16x^3 + 18x^5 + 27x^7 - 8x^9 \\ &\quad - 19x^{11} - 20x^{13} - 20x^{15} - 6x^{17} + 2x^{21} + 4x^{23}) \end{aligned}\]
\NFolio{S3}{142}\[\begin{aligned} &+ a^{20}(6 + 14x^2 + 18x^4 + 12x^6 - 8x^8 - 14x^{10} \\ &\quad + 2x^{12} - 18x^{14} - 13x^{16} + 2x^{18} + 5x^{20} + 6x^{22}) \\ &+ a^{21}(14x + 17x^3 + 19x^5 - x^7 - 8x^9 - 25x^{11} \\ &\quad - 23x^{13} - 14x^{15} - 2x^{17} + 4x^{19} + 8x^{21} + 4x^{23}) \\ &+ a^{22}(9 + 17x^2 + 15x^4 + 11x^6 - 8x^8 - 18x^{10} \\ &\quad - 31x^{12} - 17x^{14} - 13x^{16} + 6x^{18} + 9x^{20} + 9x^{22}) \\ &+ a^{23}(17x + 17x^3 - 20x^5 - 43x^7 - 18x^9 - 32x^{11} \\ &\quad - 26x^{13} - 22x^{15} - 4x^{17} + 9x^{19} + 9x^{21} + 5x^{23}) \\ &+ a^{24}(8 + 17x^2 + 14x^4 + 9x^6 - 19x^8 - 66x^{10} \\ &\quad - 37x^{12} - 24x^{14} - 17x^{16} + 8x^{18} + 9x^{20} + 12x^{22}) \\ &+ a^{25}(15x + 15x^3 + 17x^5 - 7x^7 - 27x^9 - 30x^{11} \\ &\quad - 32x^{13} - 23x^{15} + 3x^{17} + 9x^{19} + 12x^{21} + 9x^{23}) \\ &+ a^{26}(9 + 13x^2 + 14x^4 + 6x^6 - 20x^8 - 23x^{10} \\ &\quad - 35x^{12} - 19x^{14} - 10x^{16} + 10x^{18} + 14x^{20} + 14x^{22}) \\ &+ a^{27}(14x + 15x^3 + 13x^5 - 15x^7 - 18x^9 - 37x^{11} \\ &\quad - 31x^{13} - 17x^{15} + 3x^{17} + 14x^{19} + 14x^{21} + 6x^{23}). \end{aligned}\]

Pour effectuer le tamisage, en observant qu'en vertu des formules de M. C. Jordan on peut négliger toute puissance de \(x\) dont l'exposant excède 15, on obtient, pour les termes positifs de \(P\) et de \(Q\) qu'on doit obtenir, la table suivante:
\[\begin{aligned} &+ x^0(1 + 2a^8 + 4a^{12} + 4a^{14} + 5a^{16} + 9a^{18} + 6a^{20} + 9a^{22} \\ &\quad + 8a^{24} + 9a^{26} + 6a^{28} + 9a^{30} + 5a^{32} + 4a^{34} + 4a^{36} + 2a^{40} + a^{48}) \\ &+ x(a^5 + 3a^9 + 5a^{11} + 9a^{15} + 12a^{17} + 15a^{19} + 14a^{21} + 17a^{23} + 15a^{25} \\ &\quad + 14a^{27} + 14a^{29} + 12a^{31} + 9a^{33} + 6a^{35} + 5a^{37} + 2a^{39} + 3a^{41} + a^{43}) \\ &+ x^2(a^6 + 5a^8 + 5a^{10} + 4a^{12} + 9a^{14} + 14a^{16} \\ &\quad + 14a^{18} + 14a^{20} + 17a^{22} + 17a^{24} + 13a^{26} + 14a^{28} \\ &\quad + 12a^{30} + 9a^{32} + 8a^{34} + 2a^{36} + 3a^{38} + 2a^{40} + a^{42}) \\ &+ x^3(a^3 + 2a^5 + a^7 + 5a^9 + 8a^{11} + 8a^{13} + 12a^{15} \\ &\quad + 14a^{17} + 16a^{19} + 17a^{21} + 17a^{23} + 15a^{25} \\ &\quad + 15a^{27} + 14a^{29} + 9a^{34}\Sic{130} + 9a^{33} + 5a^{35} + 2a^{37} + 3a^{39}) \\ &+ x^4(2a^4 + 2a^6 + 3a^8 + 4a^{10} + 9a^{12} + 12a^{14} + 15a^{16} + 14a^{18} + 14a^{20} \\ &\quad + 15a^{22} + 14a^{24} + 14a^{26} + 14a^{28} + 9a^{30} + 9a^{32} + 4a^{34} + 2a^{36}) \\ &+ x^5(a^3 + 2a^5 + 5a^7 + 7a^9 + 11a^{11} + 13a^{13} + 16a^{15} + 17a^{17} \\ &\quad + 18a^{19} + 19a^{21} + 17a^{25} + 13a^{27} + 10a^{29} + 8a^{31} + 6a^{33} + 2a^{35}) \\ &+ x^6(a^4 + 3a^6 + 6a^8 + 6a^{10} + 12a^{12} + 15a^{14} + 12a^{16} \\ &\quad + 14a^{18} + 12a^{20} + 11a^{22} + 9a^{24} + 6a^{26} + 3a^{28} + 3a^{30}) \\ &+ x^7(a^3 + 2a^5 + a^7 + 2a^9 + 5a^{13} + 6a^{15} + 27a^{19}) \end{aligned}\]
\NFolio{S3}{143}\[\begin{aligned} &+ x^8(2a^4 + 2a^6 + 6a^{10} + a^{16} + a^{52}) \\ &+ x^9(a^3 + 2a^5 + 4a^9 + 6a^{15} + a^{45} + a^{51}) \\ &+ x^{10}(a^4 + 3a^8 + 2a^{12} + a^{44}) \\ &+ x^{11}(a^3 + a^7 + 2a^{35} + 2a^{49}) \\ &+ x^{12}(2a^6 + 2a^{20} + a^{48} + a^{52}) \\ &+ x^{13}(a^{11} + 2a^{43} + 3a^{47} + a^{51}) \\ &+ x^{14}(a^4 + a^{10} + 6a^{40} + 4a^{46} + 2a^{50} + a^{52}) \\ &+ x^{15}(a^3 + a^{39} + 6a^{45} + 2a^{49} + 2a^{51}). \end{aligned}\]

Le tamisage étant effectué (ce qu'on peut aisément opérer par simple inspection), les termes et les coefficients numériques, qui seuls restent sains et saufs, toute soustraction faite, seront les suivants:
\[\begin{aligned} &1, 2a^8, 4a^{12}, 4a^{14}, 5a^{16}, 9a^{18}, a^{22}, \\ &a^5x, 3a^9x, 5a^{11}x, 9a^{15}x, 2a^{17}x, a^{19}x, \\ &a^6x^2, 5a^8x^2, 5a^{10}x^2, 4a^{12}x^2, 4a^{14}x^2, \\ &a^3x^3, 2a^5x^3, a^7x^3, 5a^9x^3, 5a^{11}x^3, \\ &2a^4x^4, 2a^6x^4, 3a^8x^4, 4a^{10}x^4, \\ &a^3x^5, 2a^5x^5, 5a^7x^5, 2a^9x^5, \\ &a^4x^6, 2a^6x^6, 3a^8x^6, \\ &a^3x^7, 2a^5x^7, \\ &2a^4x^8, a^6x^8, \\ &a^3x^9, 2a^5x^9, \\ &a^4x^{10}, \\ &a^3x^{11}, a^7x^{11}, \\ &a^4x^{14}, \\ &a^3x^{15}. \end{aligned}\]

En ajoutant à ces termes ceux qui sont fournis par le dénominateur, c'est-à-dire
\[a^4, a^8, 2a^{12}, a^{20}, a^2x^2, a^2x^6, a^2x^{10}, ax^7,\]
on a le tableau complet des invariants et covariants irréductibles du quantic du septième ordre, sous la convention qu'on comprend, par \(Ka^jx^{\epsilon}\), \(K\) covariants du degré \(j\) et de l'ordre \(\epsilon\). De même \(2a^8\), \(a^8\) signifiera trois invariants du degré 8; \(4a^{12}\), \(2a^{12}\) six invariants du degré 12. Le covariant dénoté en haut par \(a^3x^{15}\) démontre que la limite inférieure pour l'ordre des covariants d'un système illimité de quantics, chacun d'ordre inférieur à \(n\), est actuellement atteinte quand \(n = 7\), et même quand le système illimité se réduit à un seul quantic, ce qui aussi a lieu pour \(n = 8\) et pour tous les ordres inférieurs, sauf pour \(n = 3\), dans lequel cas la limite 4, il est vrai, est atteinte; mais le système doit contenir au moins deux quantics. L'apparence des invariants, dont les degrés sont 14, 18 et 22 (nombres nécessairement pairs), est aussi digne d'observation. On en conclut (et même un seul de ces covariants servirait à établir la même conclusion) que \(1 - a^7\) paraîtra comme facteur dans la partie invariantive du dénominateur de la fraction génératrice pour tout quantic dont l'ordre est pair et plus grand que 10.

\UnitStart{23}{PAPER 23}{23. Sur la forme binaire du septième ordre}
\NFolio{S3}{144}\PaperTitle{Sur la forme binaire du septième ordre}
\SourceLine{\emph{Comptes Rendus}, \textsc{lxxxvii}. (1878), pp. 899--903.}
\textsc{Il} y a une erreur dans la Table pour la fraction réduite sur laquelle j'ai basé mon calcul des covariants irréductibles de la forme binaire du septième ordre. Le terme qui multiplie \(a^7\), au lieu de
\[4x + 4x^5 - x^7 - x^9 + x^{11} - x^{13},\]
doit être écrit \(4x + x^3 + 3x^5 - x^9 + x^{11}\), et, conséquemment, le terme complémentaire qui multiplie \(a^{29}\), au lieu d'être
\[4x^{13} + 4x^9 - x^7 - x^5 + x^3 - x,\]
doit être écrit \(4x^{13} + x^{11} + 3x^9 - x^5 + x^3\). Mais, de plus, pour ne pas parler d'erreurs de multiplication, le calcul a besoin d'être modifié, par suite d'une circonstance qui s'est présentée ici pour la première fois dans l'application de ma méthode: c'est que l'existence d'un invariant irréductible du degré 20 a été présumée, tandis qu'il y a toute raison de croire qu'il n'existe nul invariant dont le degré soit 20 ou même un multiple quelconque de 10, appartenant à la forme du septième ordre.

Voici la marche à suivre, à cause de cette circonstance. La fraction réduite a pour dénominateur
\[(1 - a^4)(1 - a^6)(1 - a^8)(1 - a^{10})(1 - a^{12})(1 - ax)(1 - ax^3)(1 - ax^5)(1 - ax^7).\]
Je multiplie le numérateur et le dénominateur par
\[(1 + a^6)(1 + ax)(1 + ax^3)(1 + ax^5).\]
Cela me donne une Table dont celle qui suit est la moitié:
\NFolio{S3}{145}\Wide{\small}{2pt}{\[
\]}

Pour la compléter, on n'a qu'à se rappeler que, pour chaque terme \(ka^{\alpha}x^{\lambda}\) dans la moitié donnée, il faut suppléer un terme \(ka^{\beta}x^{\mu}\) dans la partie supprimée, où \(\alpha + \beta = 45\), \(\lambda + \mu = 23\); ainsi, toutes les colonnes de chiffres dans la partie donnée se répéteront en sens inverse, par rapport en même temps à la direction verticale et à la direction horizontale, dans la partie supprimée. Je suppose ce numérateur multiplié par
\[1 + a^{10} + a^{20} + \ldots\]
à l'infini, et le facteur \(1 - a^{10}\) chassé du dénominateur, qui ne contiendra alors que les facteurs
\[1 - a^4,\quad 1 - a^{12},\quad 1 - a^8,\quad 1 - a^{12},\quad 1 - a^2x^2,\quad 1 - a^2x^6,\quad 1 - a^2x^{10},\quad 1 - ax^7,\]
dont chacun représente par ses indices le degré et l'ordre d'un covariant irréductible; c'est-à-dire, au lieu de multiplier le numérateur et le dénominateur par \(1 + a^{10}\), je divise chacun par \(1 - a^{10}\).

\NFolio{S3}{146}Alors j'opère par tamisage successivement sur les séries qui multiplient les puissances successives de \(x\) dans le numérateur, ce qui, nonobstant le nombre infini des termes dans ces séries, est très-facile à faire, à cause de la récurrence constante des mêmes chiffres. En combinant avec les restes du tamisage ainsi opéré les invariants et les covariants représentés par les facteurs du dénominateur, j'obtiens la Table suivante, où l'on remarquera que nul invariant du degré 20 ne figure:

\Center{\emph{Table des} 124 \emph{covariants irréductibles de la forme binaire du septième ordre.}}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{rcccccccccccccc} \text{Degré dans les coefficients} & & & & & & \text{Ordre dans les variables} & & & & & & & & \\ & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 14 & 15 \\ 1 & & & & & & & & 1 & & & & & & \\ 2 & & & 1 & & & & 1 & & & & 1 & & & \\ 3 & & & & 1 & & 1 & & 1 & & 1 & & 1 & & 1 \\ 4 & 1 & & & & 2 & & 1 & & 2 & & 1 & & 1 & \\ 5 & & 1 & & 2 & & 2 & & 2 & & 2 & & & & \\ 6 & & & 3 & & 2 & & 2 & & 2 & & & & & \\ 7 & & 3 & & 2 & & 4 & & 2 & & & & & & \\ 8 & 3 & & 3 & & 3 & & 3 & & & & & & & \\ 9 & & 3 & & 5 & & 2 & & & & & & & & \\ 10 & & & 4 & & 3 & & & & & & & & & \\ 11 & & 5 & & 3 & & & & & & & & & & \\ 12 & 6 & & 6 & & & & & & & & & & & \\ 13 & & 7 & & & & & & & & & & & & \\ 14 & 4 & & & & & & & & & & & & & \\ 15 & & 3 & & & & & & & & & & & & \\ 16 & 2 & & & & & & & & & & & & & \\ 17 & & 2 & & & & & & & & & & & & \\ 18 & 9 & & & & & & & & & & & & & \\ 22 & 1 & & & & & & & & & & & & & \end{array}\]\par\endgroup

Ce qui est absolument démontré, c'est qu'il existe les 124 covariants irréductibles indiqués par cette table. Ce qui est assujetti au doute métaphysique dont j'ai fréquemment parlé, c'est la possibilité de l'existence d'autres irréductibles en dehors de la Table. Si le cas est ainsi, il sera en contradiction avec le \emph{postulatum} qu'il ne faut jamais supposer l'existence de plus de rapports syzygétiques entre les irréductibles qu'il n'est nécessaire pour satisfaire aux valeurs connues du nombre total des covariants linéairement indépendants pour chaque degré et ordre, ou, ce qui revient à la même chose, que des covariants irréductibles et des syzygies indécomposables ne peuvent pas coexister pour le même ordre et degré. En faisant l'énumération des invariants de tous les degrés jusqu'à 20, on trouvera facilement que, selon ce principe, on n'avait pas le droit d'admettre préalablement l'existence d'un invariant irréductible du degré 20. C'est pour la première fois, dans tous les cas si nombreux que j'ai discutés, que cette difficulté \NFolio{S3}{147}s'est présentée, c'est-à-dire l'impossibilité de trouver une fraction canonique avec un numérateur fini, équivalente à la fraction réduite. Mais les résultats que j'obtiens ne sont nullement moins certains, à cause de cette difficulté que j'ai trouvé le moyen sûr et commode de vaincre. Les détails du calcul seront donnés dans une prochaine partie de l'\emph{American Journal of Mathematics.}

Je terminerai ici par une observation qui me paraît très-significative: c'est qu'il résulte du calcul qui a été fait que l'effet du tamisage est précisément le même que si l'on avait multiplié le numérateur de la forme réduite par \(1 + a^{10}\) au lieu de le diviser par \(1 - a^{10}\), de sorte qu'on aurait pu agir précisément comme si l'invariant irréductible du degré 20 existait; seulement, au bout du compte, on aurait exclu cet invariant de la Table des formes irréductibles.

Quant à ce qui se rapporte au tamisage que j'ai appliqué aux séries simplement infinies, il est bon de se rappeler que l'usage qu'on fait de la fraction génératrice (pour un quantic binaire) mise sous une forme canonique n'est qu'une méthode abrégée, et pour ainsi dire artificielle, pour obtenir le même résultat qu'on pourrait obtenir, mais avec beaucoup plus de difficulté, en opérant directement le tamisage sur la série de nombres, doublement infinie, qu'on obtient en développant cette fraction en série de puissances de \(a\) et \(x\), de laquelle série les coefficients représenteront le nombre des covariants linéairement indépendants pour chaque degré et chaque ordre, de zéro jusqu'à l'infini. Cette remarque fait voir aussi que la distinction entre les irréductibles primaires et secondaires ne tient à aucune différence essentielle de nature entre les deux, mais seulement à la méthode qu'on emploie pour les obtenir, et, en variant cette méthode, les irréductibles peuvent changer leur nom de \emph{primaires} en \emph{secondaires}, et \emph{vice versâ.}

\UnitStart{27}{PAPER 27}{27. Sur les actions mutuelles des formes invariantives dérivées}
\NFolio{S3}{218}\PaperTitle{Sur les actions mutuelles des formes invariantives dérivées}
\SourceLine{\emph{Crelle's Journal}, \textsc{lxxxv}. (1878), pp. 89--114.}
\textsc{Je} comprends les invariants, les covariants, les contravariants et toutes les formes qui dérivent dans le même sens d'un système donné de Quantics sous le nom général de \emph{dérivées invariantives}, et je vais établir un principe qui rend ces formes fécondes et donne à deux quelconques d'entre elles la faculté de produire, par l'action de l'une sur l'autre, de nouvelles formes invariantives. Si l'on se borne aux invariants d'un seul Quantic ou d'un système de Quantics, la manière de procéder pour cette génération est presque évidente d'elle-même. Car soient \(F(a,\penalty300  b,\penalty300  c,\penalty300  \ldots)\), \(G(a,\penalty300  b,\penalty300  c,\penalty300  \ldots)\) deux invariants du même Quantic, ou du même système de Quantics, et écrivons à la place de \(a\), \(b\), \(c\), \(\ldots\) dans l'une de ces deux fonctions \(\frac{d}{da}\), \(\frac{d}{db}\), \(\frac{d}{dc}\), \(\ldots\): si l'on opère avec la fonction ainsi modifiée sur l'autre, le résultat restera invariantif (sauf le cas dans lequel le résultat se réduit à zéro ou à une autre constante numérique). En effet, désignons par \(\dot{a}\), \(\dot{b}\), \(\ldots\) les opérations \(\frac{d}{da}\), \(\frac{d}{db}\), \(\ldots\) et admettons qu'une substitution quelconque appliquée aux variables des Quantics donnés dont \(F\) et \(G\) sont les dérivées, change en \(a'\), \(b'\), \(c'\), \(\ldots\) les éléments donnés \(a\), \(b\), \(c\), \(\ldots\); alors on aura d'après un principe élémentaire du calcul différentiel
\[\begin{aligned} & \dot{a}' = \dot{a}\frac{da}{da'} + \dot{b}\frac{db}{da'} + \ldots, \\ & \dot{b}' = \dot{a}\frac{da}{db'} + \dot{b}\frac{db}{db'} + \ldots, \\ & \ldots, \\ & \ldots; \end{aligned}\]
donc la substitution contraire à la substitution en question changera \(\dot{a}\), \(\dot{b}\), \(\dot{c}\), \(\ldots\) en \(\dot{a}'\), \(\dot{b}'\), \(\dot{c}'\), \(\ldots\). Or \(F(\dot{a},\penalty300  \dot{b},\penalty300  \dot{c},\penalty300  \ldots)\) et \(G(a,\penalty300  b,\penalty300  c,\penalty300  \ldots)\) ne subissant aucun changement, le résultat de l'opération de la première sur la seconde ne subira non plus de changement par une substitution quelconque opérée sur les variables.

Ce raisonnement reste bon dans le cas où l'on substitue à l'invariant \(G\) un \emph{contravariant} quelconque. Mais dans le cas général, dans lequel les variables entrent en même temps dans \(F\) et dans \(G\), on a besoin de s'appuyer sur des considérations additionnelles d'un genre nouveau.

\NFolio{S3}{219}Or je remarque que la formation d'un Quantic quelconque se compose de trois genres des quantités---des variables,---des parties littérales des coefficients et enfin---des multiplicateurs numériques qui les affectent et qui forment, pour ainsi dire, l'équipement arithmétique de la forme. Dans la vieille algèbre ces multiplicateurs numériques ont été réduits à l'unité, dans l'algèbre moderne on les égale aux nombres binômes ou polynômes.---Dans la théorie que je vais produire on aura besoin de se servir d'un équipement qui tient pour ainsi dire la moyenne entre les deux dont je viens de parler, c. à d. que le multiplicateur d'un élément quelconque sera la racine carrée du nombre binôme ou polynôme qui lui serait égalé dans la notation ordinaire des Quantics. Quand les multiplicateurs numériques sont mis sous cette forme, je dirai que le Quantic est un Quantic \emph{préparé}.

Remarquons que, quel que soit l'équipement numérique d'un Quantic, une substitution quelconque opérée sur les variables \emph{induit} une substitution corrélative opérée sur les éléments, c. à d. que si dans le Quantic \((\lambda a,\penalty300  \mu b,\penalty300  \nu c,\penalty300  \ldots\Qbr x,\penalty300  y,\penalty300  z,\penalty300  \ldots)^i\) on écrit pour \(x\), \(y\), \(z\), \(\ldots\) des fonctions linéaires de \(x\), \(y\), \(z\), \(\ldots\), le Quantic se changera en un autre \((\lambda A,\penalty300  \mu B,\penalty300  \nu C,\penalty300  \ldots\Qbr x,\penalty300  y,\penalty300  z,\penalty300  \ldots)^i\) où \(A\), \(B\), \(C\), \(\ldots\) seront des fonctions linéaires de \(a\), \(b\), \(c\), \(\ldots\). Qu'on sépare les coefficients qui entrent dans les fonctions linéaires données de \(x\), \(y\), \(z\), \(\ldots\): on obtient une matrice;---qu'on sépare les coefficients qui entrent dans les fonctions linéaires de \(a\), \(b\), \(c\), \(\ldots\): on aura une autre matrice,---et je dirai que cette seconde matrice est \emph{induite} par la première. Puisque les changements peuvent être effectués par des altérations insensibles on pourrait même sans trop d'incorrection affirmer que le mouvement des variables \emph{induit} ou entraîne avec lui un mouvement dans les éléments d'une forme donnée. L'ordre du déterminant inducteur ne dépend que du nombre des variables, celui du déterminant induit dépend en même temps du nombre des variables et du degré de la forme par rapport aux variables.

On comprend le sens qu'il faut attribuer à la désignation de matrices contraires. La matrice dont les termes servent à exprimer le système des variables \(\xi\), \(\eta\), \(\zeta\), \(\ldots\) en fonctions linéaires des variables \(x\), \(y\), \(z\), \(\ldots\) et celle dont les termes servent à exprimer les \(x\), \(y\), \(z\), \(\ldots\) en fonctions linéaires des \(\xi\), \(\eta\), \(\zeta\), \(\ldots\) seront appelées matrices contraires\Fn{Mot plus précis que celui \emph{d'inverse} ou de \emph{réciproque} dont on se sert quelquefois dans un ens\Sic{198} plus vague quant à la grandeur \emph{absolue} des termes dont on parle.}, et de même les deux substitutions dont les coefficients sont données\Sic{199} par deux matrices contraires seront appelées substitutions contraires.

Cela posé, je suis en état d'énoncer le suivant théorème fondamental. \emph{Dans un Quantic préparé deux substitutions contraires opérées sur les variables induisent deux substitutions contraires opérées sur les éléments.} La préparation indiquée ci-dessus est la condition nécessaire pour la validité \NFolio{S3}{220}du théorème: si le Quantic n'était pas dûment \emph{préparé} de la manière indiquée, des substitutions contraires appliquées aux variables n'induiraient point des substitutions contraires opérées sur les éléments. Avant d'entrer dans la démonstration de ce théorème je rappellerai que la matrice produite par la multiplication de deux et conséquemment d'un nombre quelconque de matrices et la matrice produite par la multiplication des matrices respectivement contraires aux premières, sont encore des matrices contraires entre elles---cet énoncé suppose toutefois que les multiplications des matrices soient effectuées de manière que leurs éléments soient combinés ligne par colonne ou colonne par ligne, mais non ligne par ligne ou colonne par colonne.

Considérons pour un instant une matrice de la forme
\[\begin{matrix} 1 & r' & & & & & & & & & \\ r & 1 & s' & & & & & & & & \\ & s & 1 & t' & & & & & & & \\ & & t & 1 & \cdot & & & & & & \\ & & & \cdot & \cdot & \cdot & & & & & \\ & & & & \cdot & \cdot & \cdot & & & & \\ & & & & & \cdot & \cdot & \cdot & & & \\ & & & & & & \cdot & 1 & \tau' & & \\ & & & & & & & \tau & 1 & \sigma' & \\ & & & & & & & & \sigma & 1 & \rho' \\ & & & & & & & & & \rho & 1 \end{matrix}\]
où toutes les places vacantes dans le carré dont la ligne des unités est une des diagonales, doivent être remplies par des zéros.

En se bornant aux termes de la première dimension en \(r\), \(s\), \(t\), \(\ldots\), la valeur du déterminant est \(1 - rr' - ss' - tt' \ldots\). Autant qu'il est permis de se servir de cette valeur approchée, les dérivées du déterminant par rapport à \(r\), \(s\), \(t\), \(\ldots\) auront les valeurs \(-r'\), \(-s'\), \(-t'\), \(\ldots\) et vice versâ, donc en attribuant des valeurs infiniment petites à \(r\), \(s\), \(t\), \(\ldots\) et faisant évanouir chacune des lettres accentuées, la matrice
\[\text{[A.]}\quad \left\{\begin{matrix} 1 & & & & & & & & & & \\ r & 1 & & & & & & & & & \\ & s & 1 & & & & & & & & \\ & & t & 1 & & & & & & & \\ & & & \cdot & \cdot & & & & & & \\ & & & & \cdot & \cdot & & & & & \\ & & & & & \cdot & \cdot & & & & \\ & & & & & & \cdot & 1 & & & \\ & & & & & & & \tau & 1 & & \\ & & & & & & & & \sigma & 1 & \\ & & & & & & & & & \rho & 1 \end{matrix}\right.\] \NFolio{S3}{221}aura pour sa contraire la matrice
\[\text{[B.]}\quad \left\{\begin{matrix} 1 & \bar{r} & & & & & & & & & \\ & 1 & \bar{s} & & & & & & & & \\ & & 1 & \bar{t} & & & & & & & \\ & & & 1 & \cdot & & & & & & \\ & & & & \cdot & \cdot & & & & & \\ & & & & & \cdot & \cdot & & & & \\ & & & & & & \cdot & \cdot & & & \\ & & & & & & & 1 & \bar{\tau} & & \\ & & & & & & & & 1 & \bar{\sigma} & \\ & & & & & & & & & 1 & \bar{\rho} \\ & & & & & & & & & & 1 \end{matrix}\right.\]
où \(\bar{r}\), \(\bar{s}\), \(\bar{t}\), \(\ldots\) doivent être remplacées par \(-r\), \(-s\), \(-t\), \(\ldots\).

J'établirai d'abord la loi de l'induction des contraires dans le cas d'un Quantic binôme dûment préparé, \(x\) et \(y\) étant les variables et \(a\), \(b\), \(c\), \(\ldots\) les éléments.

Si la loi des contraires est vraie pour des substitutions dont la matrice a l'unité pour valeur de son déterminant, elle sera vraie pour des substitutions quelconques. De plus on démontre aisément que toute substitution au déterminant \(= 1\) opérée sur \(x\), \(y\) peut être effectuée par trois substitutions \emph{simples} successives, c. à d. par les substitutions successives de \(x + hy\) pour \(x\), de \(y + kx\) pour \(y\) et de \(x + ly\) pour \(x\). Donc en vertu d'une remarque faite précédemment, la démonstration cherchée se réduit à la démonstration dans le cas d'une substitution \emph{simple}, c. à d. de la substitution de \(x + hy\) pour \(x\). Mais cette substitution même peut être effectuée par une succession infinie de substitutions de la forme \(x + \epsilon y\), où \(\epsilon\) est une quantité infiniment petite: donc en vertu de la même remarque il ne nous reste qu'à établir la loi des contraires dans le cas où l'on substitue \(x + \epsilon y\) au lieu de \(x\) dans la forme préparée
\[\begin{aligned} & ax^i + \surd(i)bx^{i-1}y + \surd\left\{\frac{i(i-1)}{2}\right\}cx^{i-2}y^2 + \ldots \\ & \quad + \surd\left\{\frac{i(i-1)}{2}\right\}hx^2y^{i-2} + \surd(i)kxy^{i-1} + ly^i. \end{aligned}\]

Soit
\[a'x^i + \surd(i)b'x^{i-1}y + \ldots + \surd(i)k'xy^{i-1} + l'y^i\]
ce que devient la forme après cette substitution, de sorte que
\[\begin{aligned} & a' = a, \quad b' = b + \surd(i)\epsilon a, \quad c' = c + \surd\{2(i-1)\}\epsilon b, \quad \ldots, \\ & \quad k' = k + \surd\{2(i-1)\}\epsilon h, \quad l' = l + \surd(i)\epsilon k, \end{aligned}\]
et posons
\[\surd(i)\epsilon = r, \quad \surd\{2(i-1)\}\epsilon = s, \quad \surd\{3(i-2)\}\epsilon = t, \quad \ldots, \quad \surd\{2(i-1)\}\epsilon = s', \quad \surd(i)\epsilon = r',\] \NFolio{S3}{222}la matrice de la substitution par laquelle \(a\), \(b\), \(c\), \(\ldots\) se transforment en \(a'\), \(b'\), \(c'\), \(\ldots\) formera le cas particulier contenu dans la matrice [A.] lorsque le système des quantités \(r\), \(s\), \(t\), \(\ldots\), \(\tau\), \(\sigma\), \(\rho\), que je désigne ici par \(r\), \(s\), \(t\), \(\ldots\), \(t'\), \(s'\), \(r'\), est réversible, c. à d. que l'on a
\[r = r', \quad s = s', \quad t = t', \quad \ldots.\]
Or au lieu de la substitution \(\begin{matrix} 1 & \epsilon \\ 0 & 1 \end{matrix}\) opérée sur \(x\), \(y\) prenons la substitution contraire \(\begin{matrix} 1 & 0 \\ -\epsilon & 1 \end{matrix}\), c. à d. la substitution simple de \(y - \epsilon x\) pour \(y\): il est évident que la forme de substitution induite sera donnée par la matrice [B.] \emph{avec les mêmes valeurs} de \(r\), \(s\), \(t\), \(\ldots\), \(t'\), \(s'\), \(r'\) qu'auparavant. Mais ces deux matrices sont contraires. Donc le théorème est démontré dans le cas des formes binaires. On voit la nécessité de la condition que le Quantic soit \emph{préparé} quant à son équipement numérique. Car sans cela les deux matrices induites qui se trouvent toujours sous les deux formes [A.] et [B.] ne seraient plus contraires, car le système des quantités \(r\), \(s\), \(t\), \(\ldots\), \(t'\), \(s'\), \(r'\) étant renversé dans ces deux formes et les lettres accentuées et non-accentuées ne conservant plus des valeurs identiques, les deux matrices [A.] et [B.] cesseraient d'être corrélatives.

Comme exemple du théorème qui vient d'être établi, considérons le cas très-simple de la forme préparée \(ax^2 + \surd(2)bxy + cy^2\).

Opérons sur \(x\), \(y\) la substitution \(fx + gy\) pour \(x\) et \(hx + ky\) pour \(y\) (où pour plus de simplicité je supposerai que \(fk - gh = 1\)); les valeurs induites en \(a\), \(b\), \(c\) répondront à la matrice
\[\begin{matrix} f^2, & \surd(2)fh, & h^2, \\ \surd(2)fg, & fk + gh, & \surd(2)hk, \\ g^2, & \surd(2)gk, & k^2, \end{matrix}\]
dont l'inverse, en négligeant le facteur commun \(fk - gh\), sera
\[\begin{matrix} k^2, & -\surd(2)gk, & g^2, \\ -\surd(2)kh, & gh + fk, & -\surd(2)fg, \\ h^2, & -\surd(2)fh, & f^2, \end{matrix}\]
qui est évidemment la matrice d'induction qui répond à la substitution de \(kx - hy\) pour \(x\) et de \(-gx + fy\) pour \(y\): c. à d. que les deux substitutions contraires \(\begin{matrix} f & g \\ h & k \end{matrix}\), \(\begin{matrix} k & -h \\ -g & f \end{matrix}\), opérées sur les variables induisent des substitutions contraires opérées sur les éléments \(a\), \(b\), \(c\).

J'ajouterai deux observations dont la première trouvera son application dans la démonstration générale et dont la seconde facilitera l'application du principe que je vais fonder sur la loi des contraires.

\(1^{\text{o}}\). Il est évident que pour \emph{préparer} un Quantic, il n'est pas nécessaire que les multiplicateurs numériques soient les nombres binômes eux-mêmes; \NFolio{S3}{223}il suffit que les rapports entre ces multiplicateurs soient les mêmes qu'entre les nombres binômes.

\(2^{\text{o}}\). Si l'on applique aux variables deux substitutions contraires dans deux Quantics ayant les mêmes éléments mais des multiplicateurs numériques distincts, les substitutions induites seront contraires pourvu que les produits des multiplicateurs qui affectent le même élément dans les deux Quantics, suivent la loi des multiplicateurs dans un Quantic préparé: ainsi comme cas particulier, si l'on introduit deux substitutions contraires, l'une dans un Quantic de la forme normale \((a,\penalty300  b,\penalty300  c,\penalty300  \ldots\Qbr x,\penalty300  y)^i\), l'autre dans un Quantic où les éléments sont les mêmes mais dépourvus de tout multiplicateur numérique (c. à d. dans deux Quantics avec les mêmes éléments, l'une écrite selon la méthode ancienne, l'autre selon la méthode moderne) les deux substitutions induites sur les éléments seront contraires. A l'aide de cette remarque on évite l'inconvénient d'introduire des racines carrées qui doivent nécessairement disparaître dans les résultats.

Passons à l'application du théorème sur les substitutions contraires. Soit \(F(a,\penalty300  b,\penalty300  c,\penalty300  \ldots : x,\penalty300  y)\) un covariant d'un Quantic ou d'un système de Quantics: écrivons comme auparavant \(\dot{a}\), \(\dot{b}\), \(\dot{c}\), \(\ldots\) pour \(\frac{d}{da}\), \(\frac{d}{db}\), \(\frac{d}{dc}\), \(\ldots\); je dis que \(F(\dot{a},\penalty300  \dot{b},\penalty300  \dot{c},\penalty300  \ldots : x,\penalty300  y)\) possédera toutes les propriétés d'un contravariant, c. à d. que si \(G(a,\penalty300  b,\penalty300  c,\penalty300  \ldots : x,\penalty300  y)\) est un contravariant quelconque du même Quantic ou du même système, \(F(\dot{a},\penalty300  \dot{b},\penalty300  \dot{c},\penalty300  \ldots : x,\penalty300  y)\) appliqué comme opérateur à la forme \(G(a,\penalty300  b,\penalty300  c,\penalty300  \ldots : x,\penalty300  y)\) conduira à un contravariant. Dans cet énoncé on suppose toutefois que les Quantics soient exprimés chacun dans leurs formes préparées ou bien (ce qui revient au même) que des deux formes \(F\) et \(G\) l'une appartienne à un système de Quantics pleins (c. à d. à éléments affectés de nombres binômes) et l'autre à un système de Quantics vides (c. à d. à éléments dépourvus de multiplicateurs binômes). Sous cette condition la forme \(F \Refmark G\), c. à d. le résultat de l'opération du covariant \(F\) sur le contravariant \(G\), sera un contravariant du système auquel \(G\) appartient. Si au contraire \(F\) est un contravariant et \(G\) un covariant le résultat \(F \Refmark G\) de l'opération de \(F\) sur \(G\) sera un covariant. Dans ce qui suit je supposerai pour plus de simplicité que les formes dont il est question soient présentées dans leur forme préparée.

Je vais passer maintenant à des générations de formes dérivées que l'on obtient, si dans la forme dérivée \(F(a,\penalty300  b,\penalty300  c,\penalty300  \ldots : x,\penalty300  y)\), qui pourra être covariant ou contravariant, on remplace non seulement les éléments \(a\), \(b\), \(c\), \(\ldots\) par leurs inverses symboliques, c. à d. par \(\dot{a} = \frac{d}{da}\), \(\dot{b} = \frac{d}{db}\), \(\dot{c} = \frac{d}{dc}\), \(\ldots\), mais en même temps les variables \(x\), \(y\) par leurs inverses symboliques, c. à d. par
\[\dot{x} = \frac{d}{dx}, \quad \dot{y} = \frac{d}{dy}.\] \NFolio{S3}{224}Soit \(\Phi\) ce que devient \(F\) après ce remplacement, de sorte que
\[\Phi = F(\dot{a}, \dot{b}, \dot{c}, \ldots : \dot{x}, \dot{y}),\]
et soit \(G(a,\penalty300  b,\penalty300  c,\penalty300  \ldots : x,\penalty300  y)\) une seconde forme dérivée du même système, qui pourra être covariant ou contravariant; cela posé, suivant que le produit \(F.G\) (c. à d. \(F(a,\penalty300  b,\penalty300  c,\penalty300  \ldots : x,\penalty300  y)\) multiplié par \(G(a,\penalty300  b,\penalty300  c,\penalty300  \ldots : x,\penalty300  y)\)) est un covariant ou un contravariant, le résultat \(\Phi \Refmark G\) de l'opération de \(\Phi\) sur \(G\) sera également un covariant ou un contravariant.

Considérons encore l'opération \(\Psi\) qui résulte d'une forme dérivée \(F\) lorsque, sans altérer les éléments, on remplace seulement les variables \(x\), \(y\) par leurs inverses symboliques \(\dot{x} = \frac{d}{dx}\), \(\dot{y} = \frac{d}{dy}\). Dans ce cas comme dans celui que nous avons considéré en premier lieu et dans lequel on remplaçait seulement les éléments (et non les variables) par leurs inverses symboliques, le caractère de \(F\) est renversé, de covariant il devient contravariant et vice versâ. En un mot: une seule inversion symbolique renverse, deux inversions simultanées reproduisent le caractère de \(F\). Ces propositions n'ont pas besoin d'être démontrées formellement, elles découlent comme conséquences des deux principes:

\(1^{\text{o}}\). que la marche du mouvement d'un système quelconque de lettres et de leurs inverses symboliques est contraire,

\(2^{\text{o}}\). que les mouvements induits dans les éléments\Fn{De la combinaison de ces deux principes il résulte que le second principe peut être énoncé non seulement pour les éléments mais également pour leurs inverses symboliques.} d'un Quantic \emph{préparé} par deux mouvements contraires des variables sont eux-mêmes contraires.

Donnons le nom de différentiant-en-\(x\) à une fonction \(D'\) des éléments d'un Quantic binaire ou d'un système de plusieurs Quantics binaires, qui ait la propriété de rester la même après la substitution de \(x + hy\) au lieu de \(x\), c. à d. qui dans la notation pleine d'éléments affectés de multiplicateurs binômes satisfasse à l'identité
\[\Sigma(a\dot{b} + 2b\dot{c} + 3c\dot{d} + \ldots + ik\dot{l})D' = 0.\]

De même soit \({}'D\) un différentiant-en-\(y\), c. à d. une fonction des éléments qui satisfasse à l'identité
\[\Sigma\{ib\dot{a} + (i-1)c\dot{b} + \ldots + l\dot{k}\}{}'D = 0.\]
Pour les Quantics préparés ces équations prennent la forme
\[\Sigma[\surd(n)a\dot{b} + \surd\{2(n-1)\}b\dot{c} + \ldots + \surd\{2(n-1)\}h\dot{k} + \surd(n)k\dot{l}]D' = 0, \tag{1}\]
\[\Sigma[\surd(n)b\dot{a} + \surd\{2(n-1)\}c\dot{b} + \ldots + \surd\{2(n-1)\}k\dot{h} + \surd(n)l\dot{k}]{}'D = 0. \tag{2}\]
On sait que \(D'\) sera toujours le coefficient de la plus haute puissance de \(x\) dans quelque covariant du système et \({}'D\) celui de la plus haute puissance de \(y\) \NFolio{S3}{225}dans quelque contravariant; et puisque en substituant au lieu des éléments leurs inverses symboliques le résultat de son action sur le covariant sera en vertu de notre dernier théorème un covariant et le coefficient de la plus haute puissance en \(x\) un différentiant-en-\(x\), on en tire la conséquence que l'action d'un différentiant-en-\(y\) \emph{rendu opératif} (par inversion symbolique) sur un différentiant-en-\(x\) donnera naissance à un différentiant-en-\(x\): ce qui revient à dire que si \(\dot{\Phi}\) est une fonction (des systèmes de \(\dot{a}\), \(\dot{b}\), \(\dot{c}\), \(\ldots\)) qui satisfait à l'équation (2) quand on y remplace \(a\), \(b\), \(c\), \(\ldots\) par \(\dot{a}\), \(\dot{b}\), \(\dot{c}\), \(\ldots\) et \(\dot{a}\), \(\dot{b}\), \(\dot{c}\), \(\ldots\) par \(\frac{d}{d\dot{a}}\), \(\frac{d}{d\dot{b}}\), \(\frac{d}{d\dot{c}}\), \(\ldots\) c. à d. par \(\ddot{a}\), \(\ddot{b}\), \(\ddot{c}\), \(\ldots\) et que si \(D'\) satisfait à l'équation (1), alors \(\dot{\Phi}D'\) doit satisfaire à la même équation (1).

Pour donner une démonstration indépendante de cette conclusion, je nommerai \(\Omega'\) l'opérateur qui reduit\Sic{200} \(D'\) à zéro, \({}'\Omega\) celui qui réduit \({}'D\) à zéro. La démonstration restant essentiellement la même dans le cas d'un système et dans celui d'un seul Quantic, on se bornera pour plus de simplicité à ce dernier cas, ce qui permet de supprimer les signes de sommation (\(\Sigma\)). Evidemment la proposition qu'on veut établir sera vraie si les deux opérations \(\dot{\Phi}\Omega'\) et \(\Omega'\dot{\Phi}\) que l'on obtient en appliquant l'opération \(\dot{\Phi}\) et l'opération \(\Omega'\) l'une après l'autre dans un ordre différent, ne diffèrent pas entre elles, ou ce qui est la même chose, si \(\dot{\Phi}\Omega'\) et \(\Omega'\dot{\Phi}\) ne diffèrent pas en puissance opérative.

Or bornons-nous pour le moment à un seul terme quelconque, p. e. au terme \(\lambda p\dot{q}\) contenu dans \(\Omega'\) (\(\lambda\) étant un nombre), et considérons la différence entre l'opération de \(p\dot{q}\dot{\Phi}\) et de \(\dot{\Phi}p\dot{q}\). Comme ce n'est que l'existence de \(\dot{p}\) en \(\dot{\Phi}\) qui produit cette différence, étudions l'effet de chaque terme \(M\dot{p}^i\) séparément où \(M\) ne contient pas \(p\Sic{201}\). D'après le théorème de Leibnitz la différence entre l'effet de \(\dot{p}^i(p\dot{q})\) et de \(p\dot{q}(\dot{p}^i)\) sera \(\dot{q}i\dot{p}^{i-1}\), c. à d. \(\dot{q}\frac{d}{d\dot{p}}(\dot{p}^i)\) ou bien \(\dot{q}\ddot{p}(\dot{p}^i)\).

Donc la valeur de la différence opérative entre \(p\dot{q}\dot{\Phi}\) et \(\dot{\Phi}p\dot{q}\) sera \(\dot{q}\ddot{p}\dot{\Phi}\), et conséquemment la valeur totale de la différence entre \(\Omega'\dot{\Phi}\) et \(\dot{\Phi}\Omega'\) sera \(\Sigma(\lambda\dot{q}\ddot{p}\dot{\Phi})\), c. à d. elle sera ce que \(\Omega'\) devient quand après avoir renversé l'ordre des lettres dans chaque conjonction \(a\dot{b}\), \(b\dot{c}\), \(c\dot{d}\) qui s'y trouve, on remplace les lettres non-accentuées par les lettres une fois accentuées et ces dernières par les lettres deux fois accentuées, ce qui fait voir que la différence opérative entre \(\dot{\Phi}\Omega'\) et \(\Omega'\dot{\Phi}\) sera nulle, vu que par hypothèse \(\dot{\Phi}(\dot{a},\penalty300  \dot{b},\penalty300  \dot{c},\penalty300  \ldots)\) est un différentiant-en-\(y\) de l'expression dans laquelle se change le Quantic donné (ou bien les Quantics simultanés donnés) quand on y remplace les éléments \(a\), \(b\), \(c\), \(\ldots\) par leurs inverses \(\dot{a}\), \(\dot{b}\), \(\dot{c}\), \(\ldots\), et que \(\Omega'\) se change en \({}'\Omega\) quand on renverse l'ordre des éléments. J'ajouterai un seul exemple pour illustrer ce résultat, et pour éviter l'emploi des racines carrées je me servirai de la forme pleine pour les opérandes et de la forme vide pour les opérateurs.

\NFolio{S3}{226}Soit donné le Quantic \((x, y)^3\) et choisissons-en le discriminant
\[a^2d^2 + 4ac^3 + 4db^3 - 3b^2c^2 - 6abcd.\]
Differentiant\Sic{202} par rapport à \(a\) cet invariant que je regarde pour l'instant comme un différentiant-en-\(y\), j'obtiens le nouveau différentiant-en-\(y\)
\[ad^2 - 3bcd + 2c^3.\]

Pour obtenir l'opérateur qui y répond par rapport à la forme vide, il faut écrire \(\frac{b}{3}\), \(\frac{c}{3}\) au lieu de \(b\), \(c\), ce qui donne l'opérateur
\[27\dot{a}\dot{d}^2 - 9\dot{b}\dot{c}\dot{d} + 2\dot{c}^3.\]
Appliquons cet opérateur au différentiant-en-\(x\), que l'on obtient en multipliant le discriminant par \(ac - b^2\) et qui est
\[4a^2c^4 - 7ab^2c^3 - (6a^2bd + 3\Sic{203}b^4)c^2 + (a^3d^2 + 10ab^3d)c - a^2b^2d^2 - 4b^5d.\]
Le résultat des différentiations indiquées sera
\[192a^2c - 84ab^2 - 270ab^2 + 108a^2c - 108ab^2 + 162a^2c = 462a(ac - b^2),\]
ce qui est évidemment un différentiant-en-\(x\), comme il doit être. Passons rapidement à l'établissement des théorèmes analogues relatifs aux formes dérivées d'un nombre quelconque de variables.

La loi des mouvements contraires étant vraie pour les Quantics binaires dûment préparés, sera également vraie pour les Quantics ternaires pareillement préparés. Car soit \(i\) le degré d'un Quantic dans ses variables \(x\), \(y\), \(z\); qu'on le range suivant les puissances ascendantes de \(z\), évidemment chacun des Quantics binaires qui multiplient ces puissances sera dûment préparé. Le premier aura pour son équipement numérique les racines carrées des nombres binômes de l'ordre \(i\), le second les racines carrées des nombres binômes de l'ordre \(i - 1\) multipliés chacun par \(\surd i\), le troisième les racines carrées des nombres binômes de l'ordre \(i - 2\) multipliés chacun par \(\surd\frac{1}{2}i(i - 1)\), et ainsi de suite. Or il est facile de voir comme auparavant que le théorème sera vrai pour des substitutions quelconques s'il est vrai pour les substitutions pour lesquelles le déterminant est l'unité, et chaque substitution de ce dernier genre peut être effectuée par une succession de substitutions simples de la forme \(x + hy\); \(y + kz\), etc. Donc on n'a besoin que de démontrer le théorème pour une seule substitution de ce genre comme \(x + hy\): mais pour cette substitution, tous les Quantics en \(x\), \(y\) dont j'ai parlé étant dûment préparés, on a déjà démontré que le théorème est vrai. Donc le théorème est vrai pour chaque Quantic ternaire. De la même façon on passe des Quantics ternaires aux Quantics quaternaires et de même progressivement aux Quantics d'un nombre quelconque de variables. De plus il est facile de voir que la démonstration peut être étendue sans difficulté à des Quantics multipartites, c. à d. contenant un nombre quelconque de systèmes de \NFolio{S3}{227}variables: car chacun de ces systèmes étant assujetti à une substitution à part, le système des éléments subira une substitution composée des substitutions induites par chacune des substitutions partielles relatives à un système isolé de variables. De plus deux substitutions contraires appliquées à un quelconque des systèmes de variables induira\Sic{204} deux substitutions contraires appliquées aux éléments.

Si pour donner plus de simplicité aux énoncés, on se borne au cas de Quantics unipartites, on peut résumer les conséquences qui découlent des principes établis en affirmant qu'une dérivée invariantive d'un système quelconque de Quantics unipartites préparés reste une dérivée invariantive, quand on substitue pour les variables ou pour les éléments ou pour les unes et les autres simultanément, leurs inverses symboliques avec la distinction que sous la première supposition le caractère est changé dans son opposé et sous la dernière il reste le même.---Dans mes premiers mémoires sur ce sujet dans le \emph{Quarterly Journal of Mathematics} j'ai déjà donné substantiellement cette loi en me servant de la forme pleine pour les opérandes et de la forme vide pour les opérateurs---mais je crois que personne n'en a jamais donné la preuve.---C'est l'idée lumineuse et très-inattendue de la loi des mouvements contraires relative aux Quantics \emph{préparés} qui simplifie la théorie et en rend la démonstration presque intuitive.

\ShortRule
Cependant ce n'est que par exception qu'on doit se servir de la forme \emph{préparée} pour désigner les Quantics.---Parmi les autres avantages de la notation ordinaire on peut citer la \emph{permanence} de chaque expression d'un différentiant, c. à d. qu'un différentiant qui appartient à un Quantic d'un degré quelconque restera un différentiant de tout Quantic contenant le même nombre de variables d'un degré supérieur. Car soit
\[\Omega = a\dot{b} + 2b\dot{c} + \ldots + ik\dot{l} \text{ et } \Omega F(a, b, c, \ldots, l) = 0,\]
il est évident que si l'on augmente \(\Omega\) par des termes additionnels
\[(i + 1)l\dot{m} + \text{etc.}\]
et que l'on désigne par \(\Omega_1\) l'opération \(\Omega\) augmenté, on aura
\[\Omega_1 F(a, b, c, \ldots, l) = 0.\]
Dans cette notation un covariant ou contravariant qui appartient à un Quantic quelconque donné, appartiendra donc également à tout autre Quantic composé du même nombre de variables et qui, en dépendant des mêmes éléments, s'élève pourtant à un degré supérieur\Fn{Il peut arriver qu'un différentiant qui est irréductible pour un degré donné de son Quantic cesse de l'être pour un degré supérieur. Cela a lieu, par exemple, dans le cas du discriminant de la forme binaire du troisième ou du cinquième degré (il va sans dire qu'en élevant le degré, on augmente en même temps le nombre des éléments). Il y a donc des différentiants qui sont absolument irréductibles et d'autres qui ne le sont que conditionellement\Sic{205}. Ainsi \(a^2d - 3abc + 2b^3\) appartient à la première catégorie, \(a^2d^2 + 4ac^3 + 4db^3 - 3b^2c^2 - 6abcd\) à la seconde; car en l'attribuant au Quantic \((a,\penalty300  b,\penalty300  c,\penalty300  d,\penalty300  e\Qbr x,\penalty300  y)^4\), il peut être exprimé sous la forme \[(ac - b^2)(ae - 4bd + 3c^2) - a(ace - ad^2 + 2bcd - c^3 - b^2e),\] c. à d. il devient une fonction entière des quatre différentiants \[a, \quad ac - b^2, \quad ae - 4bd + 3c^2, \quad ace - ad^2 + 2bcd - c^3 - b^2e.\]}.

\NFolio{S3}{228}De plus il y a dans cette notation des moyens qui permettent de donner à un différentiant unique la faculté de propager, pour ainsi dire, son espèce, sans agir sur une autre forme du même genre et sans en subir l'action.---Voici un exemple de ce genre de propagation. Soit \(F(a,\penalty300  b,\penalty300  c,\penalty300  \ldots,\penalty300  l)\) un différentiant-en-\(x\) d'un Quantic binaire donné \((a,\penalty300  b,\penalty300  c,\penalty300  \ldots,\penalty300  l\Qbr x,\penalty300  y)^j\), de l'ordre \(j\) dans les éléments; remplaçons les éléments \(a\), \(b\), \(c\), \(\ldots\), \(l\) de \(F\) par \(s_0\), \(s_1\), \(s_2\), \(\ldots\), \(s_j\), où \(s_q\) signifie la somme des puissances \(q^{\text{èmes}}\) des racines \(\frac{x}{y}\) du Quantic donné; alors \(a^\mu F(s_0,\penalty300  s_1,\penalty300  s_2,\penalty300  \ldots,\penalty300  s_j)\) restera encore un différentiant-en-\(x\) du même Quantic, \(\mu\) étant un nombre égal à l'ordre du différentiant transformé. En effet les formules connues du calcul différentiel pour passer d'un système donné de variables indépendantes à un autre, étant appliquées à la transformation de l'expression \(\frac{d}{d\alpha_1} + \frac{d}{d\alpha_2} + \ldots + \frac{d}{d\alpha_j}\), où \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_j\) désignent les valeurs de \(\frac{x}{y}\) qui annulent le Quantic donné, cette expression se transformera dans l'une et l'autre des deux expressions
\[-\frac{1}{a}\Sic{206}[a\dot{b} + 2b\dot{c} + 3c\dot{d} + \ldots], \quad [s_0\dot{s}_1 + 2s_1\dot{s}_2 + 3s_2\dot{s}_3 + \ldots].\]
Par conséquent l'identité \((a\dot{b} + 2b\dot{c} + \ldots)D = 0\) étant satisfaite, l'identité corrélative \((s_0\dot{s}_1 + 2s_1\dot{s}_2 + \ldots)\Delta = 0\) le sera également, \(\Delta\) désignant la transformée de \(D\) selon la règle donnée; et comme à chaque différentiant appartient un seul covariant dont il constitue un coefficient principal, on a le moyen de passer par une substitution facile d'un invariant ou covariant à un autre covariant qui sera en général d'un degré différent par rapport aux variables. Ainsi par exemple si l'on regarde l'invariant \(ae - 4bd + 3c^2\) appartenant au Quantic \((a,\penalty300  b,\penalty300  c,\penalty300  d,\penalty300  e\Qbr x,\penalty300  y)^4\) comme un différentiant-en-\(x\), on voit que \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) étant les quatre valeurs de \(\frac{x}{y}\) qui annulent le Quantic donné,
\[a^4\{(\alpha^4\Sic{207} + \beta^4 + \gamma^4 + \delta^4) - 4(\alpha + \beta + \gamma + \delta)(\alpha^3 + \beta^3 + \gamma^3 + \delta^3) + 3(\alpha^2 + \beta^2 + \gamma^2 + \delta^2)^2\}\]
sera aussi un différentiant-en-\(x\) du Quantic donné. On vérifie aisément que cette expression est:
\[a^4[\frac{1}{3}\{\Sigma(\alpha - \beta)^2\}^2 - \frac{2}{3}\Sigma(\alpha\gamma - \beta\delta)^2] = -b(ac - b^2)^2 - \frac{3}{2}a^2(ae - 4bd + 3c^2);\]
ainsi l'invariant \(ae - 4bd + 3c^2\) donne naissance au différentiant \(ac - b^2\) dont le poids est égal à \(\frac{2.4}{2} - 2\) et qui par conséquent sert à déterminer un \NFolio{S3}{229}covariant quadratique de l'ordre 2 dans les éléments. Ainsi un invariant a servi à produire un covariant. La double représentation des différentiants au moyen des éléments et au moyen des racines, fournit une démonstration d'un théorème assez important dans la théorie des partitions qu'il serait peut-être difficile d'établir par une démonstration directe. Voici en quoi consiste ce théorème. Désignons le nombre de manières de composer un nombre \(n\) avec \(j\) des nombres 0, 1, 2, \(\ldots\), \(i\) par \((n : i, j)\): on sait que \((n : i, j) = (n : j, i)\) et l'on voit sans peine que si
\[m + \mu = ij, \quad (m : i, j) = (\mu : i, j).\]

Cela posé, le théorème en question affirme que pour les valeurs de \(m\) qui n'excèdent pas \(\frac{1}{2}ij\), \((m : i, j)\) peut être égal à \((m - 1 : i, j)\) ou plus grand que ce nombre, mais non plus petit que ce nombre, ou, ce qui revient au même, que si \(m\) est plus grand que \(\frac{1}{2}ij\), \((m : i, j)\) ne peut pas être plus grand que \((m - 1 : i, j)\). L'une de ces propositions implique l'autre en vertu de l'égalité \((m : i, j) = (ij - m : i, j)\). C'est la première que je veux établir et je l'établirai au moyen de la seconde. Cette démonstration étant accomplie je ferai une généralisation facile et du théorème et de la démonstration qui y conduit, pour en faire l'extension aux systèmes de couples \(i\), \(j\).

En vertu de l'équation \(\Omega D = 0\), on sait selon l'observation précieuse que M. Cayley a fait le premier, que le nombre de différentiants linéairement indépendants de l'ordre \(j\) dans les éléments, qui appartiennent à un Quantic binaire donné du degré \(i\), dont le poids par rapport à \(x\) est \(w\), doit être égal à \((w : i, j) - (w - 1 : i, j)\).

Sans même se servir de cette proposition qui est certainement vraie mais qui exige la vérification de l'indépendance des équations qu'on obtient en satisfaisant à l'identité \(\Omega D = 0\), on peut affirmer avec une certitude absolue que le nombre des différentiants dont il s'agit \emph{ne peut pas être inférieur à} \((w : i, j) - (w - 1 : i, j)\), ce qui suffit pour la démonstration proposée. Or je dis qu'il ne peut pas exister de différentiants pour lesquels \(w\) est plus grand que \(\frac{1}{2}ij\). Car en vertu de l'identité \(\Omega = a\Sigma\frac{d}{d\alpha}\) un différentiant quelconque doit être de la forme \(a^j\Sigma(\alpha - \alpha')(\alpha'' - \alpha''')(\alpha^{\text{\textsc{iv}}} - \alpha^{\text{\textsc{v}}}) \ldots\) où le nombre des facteurs est \(w\) et chaque \(\alpha\) une des \(i\) valeurs de \(\frac{x}{y}\) qui annulent le Quantic donné du degré \(i\), bien entendu qu'il n'y a nulle restriction sur la répétition des mêmes racines. L'ordre de cette fonction symétrique relatif aux coefficients étant \(j\), on en conclura d'après un théorème connu de l'algèbre ordinaire qu'aucune racine \(\alpha\) ne peut se présenter plus de \(j\) fois, mais dans chacun des \(w\) facteurs il paraîtra deux lettres; donc le poids \(w\) est la moitié du nombre total de ces apparitions. Or puisque nulle lettre ne paraît plus de \(j\) fois, le nombre total de ces apparitions aura \(ij\) pour son maximum et conséquemment la valeur maximum de \(w\) est \(\frac{1}{2}ij\), c. à d. qu'il n'existe pas de \NFolio{S3}{230}différentiants pour lesquels \(w\) excède \(\frac{1}{2}ij\); donc comme il existe toujours \((w : i, j) - (w - 1 : i, j)\) \emph{au moins} (je dis \emph{au moins} pour ne pas m'appuyer sur la vérification de l'indépendance citée plus haut), il s'ensuit que, pour \(w > \frac{1}{2}ij\), \((w : i, j)\) ne peut pas excéder \((w - 1 ;\Sic{208} i, j)\) et par conséquent que pour \(w = \frac{1}{2}ij\) ou pour \(w < \frac{1}{2}ij\), \((w : i, j)\) ne peut pas être plus petit que \((w - 1 : i, j)\), ce qu'il fallait démontrer. On peut étendre ce raisonnement en se fondant sur la proposition que pour un nombre quelconque de Quantics, p. e. pour deux Quantics \((a,\penalty300  b,\penalty300  c,\penalty300  \ldots,\penalty300  l\Qbr x,\penalty300  y)^i\), \((a',\penalty300  b',\penalty300  \ldots,\penalty300  f'\Qbr x,\penalty300  y)^{i'}\), le nombre des différentiants du poids \(w\) en \(x\), de l'ordre \(j\) dans \(a\), \(b\), \(c\), \(\ldots\) et de l'ordre \(j'\) dans \(a'\), \(b'\), \(\ldots\) a pour expression ou au moins pour valeur maximum\Sic{209}\Fn{Abstraction faite de l'indépendance non démontrée des équations données par l'application de l'opérateur \(\left(a\frac{d}{db} + 2b\frac{d}{dc} + \ldots\right) + \left(a'\frac{d}{db'} + 2b'\frac{d}{dc'} + \ldots\right)\).} la différence entre deux dénumérants dont l'un est le nombre de solutions en nombres positifs entiers du système
\[\begin{gathered} x_0 + x_1 + \ldots + x_i = j, \quad y_0 + y_1 + \ldots + y_{i'} = j', \\ x_1 + 2x_2 + \ldots + ix_i + y_1 + 2y_2 + \ldots + i'y_{i'} = w, \end{gathered}\]
et l'autre le dénumérant du système qui en résulte lorsqu'on y remplace \(w\) par \(w - 1\). En suivant cette voie et après avoir démontré par la même méthode dont on s'est servi ci-dessus et à l'aide des fonctions symétriques des racines des deux Quantics donnés que la valeur maximum de \(w\) est \(\frac{ij + i'j'}{2}\), on arrivera à cette conclusion analogue que la valeur de la différence entre ces deux dénumérants ne peut jamais être négative, conclusion qui reste vraie en général. A ce résultat on peut donner l'énoncé remarquable: Que l'on développe suivant les puissances de \(a\), \(b\), \(c\), \(\ldots\) le produit d'un nombre quelconque de fonctions
\[\begin{aligned} & [(1 - a)(1 - at)(1 - at^2) \ldots (1 - at^i)]^{-1} \times \\ & [(1 - b)(1 - bt)(1 - bt^2) \ldots (1 - bt^k)]^{-1} \times \\ & [(1 - c)(1 - ct)(1 - ct^2) \ldots (1 - ct^l)]^{-1} \times \\ & \ldots, \end{aligned}\]
que l'on cherche dans ce développement la fonction de \(t\) qui multiplie un produit quelconque donné de puissances de \(a\), \(b\), \(c\), \(\ldots\); cette fonction ordonné\Sic{210} suivant les puissances ascendantes de \(t\) présentera une série de coefficients numériques distribués symétriquement autour de son milieu et ayant des valeurs non décroissantes depuis l'une des extrémités jusqu'au terme unique ou jusqu'aux deux termes qui forment le milieu de la série.

L'importance de cette proposition pour la théorie des invariants consiste dans le fait qu'elle énonce et d'après lequel \emph{l'expression analytique} du nombre des différentiants linéairement indépendants d'un système de \NFolio{S3}{231}Quantics binaires donné est toujours un nombre positif ou nul, pourvu que ces différentiants soient d'une forme concevable, c. à d. que le poids donné \(w\) n'excède pas le maximum dont il est susceptible. Au contraire, pour les différentiants inconcevables, c. à d. dont le poids donné excède le maximum, l'expression analytique du nombre est toujours négatif\Sic{211} ou zéro.

La loi de l'accroissement et du décroissement citée ci-dessus peut être exprimée au moyen d'une transformation facile à vérifier. En se bornant au cas d'un seul Quantic on a l'énoncé qu'en représentant par \(\chi(\theta)\) un des deux produits
\[\begin{aligned} & (1 - 2a\cos\theta + a^2)(1 - 2a\cos 3\theta + a^2) \ldots \{1 - 2a\cos(2q + 1)\theta + a^2\}, \\ & (1 - a)(1 - 2a\cos 2\theta + a^2)(1 - 2a\cos 4\theta + a^2) \ldots (1 - 2a\cos 2q\theta + a^2), \end{aligned}\]
la fraction \(\frac{\sin\theta}{\chi(\theta)}\) développée selon les puissances positives de \(a\) et les sinus des multiples de \(\theta\) sera \emph{omnipositive}, c. à d. ne contiendra que des coefficients numériques positifs.---La même conclusion aura lieu quand on multiplie ensemble plusieurs fonctions de l'une ou l'autre forme de \(\chi\), savoir
\[\chi(a, q, \theta)\chi(a', q', \theta) \ldots.\]
En désignant par \(\Pi\chi(\theta)\) ce produit, le développement de \(\frac{\sin\theta}{\Pi\chi(\theta)}\) suivant les puissances de \(a\), \(a'\), \(a''\), \(\ldots\) et leurs combinaisons et suivant les sinus des multiples de \(\theta\) sera omnipositif.

Il paraît que ce théorème reste vrai quand on considère la fonction entière \(\sin\theta\Pi\chi(\theta)\) au lieu de la fonction fractionnaire, mais je n'en possède point de preuve. Dans le cas simple de \(\sin\theta\chi(\theta)\) cela reviendrait à l'énoncé que les coefficients des puissances de \(t\) dans le développement de
\[(1 + a)(1 + at)(1 + at^2) \ldots (1 + at^i),\]
qui forme évidemment une série symétrique, jouissent de la même propriété que les coefficients du développement de la fonction réciproque, c. à d. que les valeurs des coefficients peuvent augmenter ou rester stationnaires en passent\Sic{212} de l'une ou l'autre extrémité de la série vers le milieu, mais qu'elles ne peuvent jamais décroître.---Il paraît qu'une proposition analogue peut être avancée pour le produit \(\phi(1)\phi(t)\phi(t^2) \ldots \phi(t^i)\), où \(\phi(x)\) signifie
\[1 + ax + a^2x^2 + \ldots + a^jx^j,\]
et pour des formes encore plus générales.

\ShortRule
\NFolio{S3}{232}Dans les recherches précédents\Sic{213} je suis tombé sur une démonstration exacte du théorème fondamental de la théorie des invariants, théorème qui a été accepté comme vrai par son illustre auteur M. Cayley sur la foi d'une induction \emph{à posteriori} purement empirique et dont l'exactitude a été révoquée en doute par un écrivain distingué sur les formes binaires, apparemment en conséquence d'une méprise relative à l'explication donnée par M. Cayley sur la source de la conclusion erronée qu'il avait énoncée sur le nombre des invariants fondamentaux pour les degrés supérieurs.

On démontre facilement que si \(D(w : i, j)\) est le nombre des différentiants linéairement indépendants\Fn{Pour plus de commodité je dirai différentiants \emph{libres} au lieu de différentiants linéairement indépendants.} de l'ordre \(j\), du poids \(w\), et qui appartiennent à un Quantic binaire du degré \(i\),
\[D(w : i, j) = \text{ ou } > (w : i, j) - (w - 1 : i, j),\]
différence que je dénoterai désormais par \(\Delta(w : i, j)\). Cette conclusion est une conséquence immédiate de l'identité \(\Omega D = 0\), \(D\) étant un différentiant quelconque du Quantic \((a,\penalty300  b,\penalty300  c,\penalty300  \ldots,\penalty300  l\Qbr x,\penalty300  y)^i\) et \(\Omega\) l'opérateur
\[a\delta_b + 2b\delta_c + 3c\delta_d + \ldots.\]
Mais pour établir le théorème en question, c. à d. l'équation
\[D(w : i, j) = \Delta(w : i, j),\]
il faudrait avoir prouvé l'indépendance de toutes les équations entre les constantes indéterminées, que l'identité \(\Omega D = 0\) fournit (en regardant \(D\) comme une fonction composée des combinaisons des \(a\), \(b\), \(c\), \(\ldots\) multipliées chacune par une telle constante)---ce qui n'a jamais été fait et offre des difficultés presque insurmontables si l'on se propose de résoudre la question par escalade.---Je suivrai une marche différente---commençant par l'alternative d'égalité ou de supériorité entre \(D\) et \(\Delta\), je démontre que la dernière est inadmissible---l'indépendance dont j'ai parlé est donc une conséquence et non la clef de la démonstration.---Lorsqu'un opérateur quelconque \(\Phi\) satisfait à l'équation \(\Phi F = G\), je dirai dans ce qui suit que \(\Phi\) transforme \(F\) en \(G\), et lorsqu'on a identiquement \(\Phi F = 0\), je dirai que \(\Phi\) annule \(F\).

Je remarque que \(D(0 : i, j) = 1\) parce que dans tous les cas il y a un seul différentiant-en-\(x\) libre du poids zéro, à savoir une puissance de \(a\): d'autre part \((0 : i, j)\), c. à d. le nombre de manières de composer zéro avec 0, 1, 2, 3, \(\ldots\), \(i\) prises \(j\) à \(j\), est aussi \(= 1\), par conséquent la relation \(D(w : i, j) \Egt\Delta(w : i, j)\) fournit
\[D(w : i, j) + D(w - 1 : i, j) + D(w - 2 : i, j) + \ldots + D(0 : i, j) \Egt(w : i, j),\]
où le symbole \(\Egt\) signifie “est égal à ou plus grand que.”

\NFolio{S3}{233}De plus on aura
\[\begin{gathered} D(w : i, j) + 2D(w - 1 : i, j) + 3D(w - 2 : i, j) + \ldots \\ \Egt(w : i, j) + (w - 1 : i, j) + (w - 2 : i, j) + \ldots, \end{gathered}\]
ce qui est vrai pour toutes les valeurs de \(w\). Je supposerai à présent que \(w\) ait la valeur \(\frac{1}{2}ij\) pour \(ij\) pair et la valeur \(\frac{1}{2}(ij - 1)\) pour \(ij\) impair. Dans ce cas la somme qui forme la seconde partie de la dernière relation devient évidemment égale au nombre des combinaisons \(j\) à \(j\) (avec répétitions) formées des \((i + 1)\) chiffres 0, 1, 2, 3, \(\ldots\), \(i\), et assujetties à la restriction que la somme des chiffres d'une combinaison n'excède pas \(\frac{1}{2}ij\): nombre de combinaisons que je dénoterai par \(P(i, j)\).

Remplaçons chaque différentiant qui fait partie du groupe dont le nombre est \(D(w : i, j)\), de même du groupe dont le nombre est \(D(w - 1 : i, j)\), etc. par le covariant qui y correspond.---Le degré de ces covariants par rapport aux variables étant, pour une valeur quelconque de \(w\), \(ij - 2w\), les degrés des covariants dans les groupes successifs seront 1, 3, 5, \(\ldots\) dans le cas de \(ij\) impair, et 0, 2, 4, \(\ldots\) dans le cas de \(ij\) pair. Imaginons que chaque coefficient de chacun de ces covariants soit représenté par une dame d'un damier, qu'on se borne à prendre le premier coefficient des covariants du premier groupe, les deux premiers coefficients des covariants du second groupe, les trois premiers du troisième groupe, etc., on peut alors former un triangle rectangulaire de piles des dames. La pile au sommet contiendra \(D(w : i, j)\), les deux piles qui suivent \(D(w - 1 : i, j)\), les trois piles qui suivent \(D(w - 2 : i, j)\) chacune, et ainsi de suite. Le nombre total des dames sera la fonction qui est \(\Egt P(i, j)\).

Pour donner plus de précision à cette image je remarque que les dames dans la première colonne verticale représentent des différentiants et que chaque pile à la base se réduit nécessairement à une seul\Sic{214} dame, dont la partie essentielle (abstraction faite de la partie numérique qui n'a pas d'influence sur le raisonnement et que je négligerai dans tout ce qui suit) n'est autre chose qu'un coefficient du Quantic du degré \(i\) élevé à la puissance \(j\).

Remarquons que, d'après une propriété bien connue des covariants, chaque quantité dans la première colonne sera annulée par \(\Omega\), dans la seconde par \((\Omega)^2\), en général dans la \(q^{\text{ème}}\) par \((\Omega)^q\) et que l'opérateur \((\Omega)^{q-1}\) appliqué à un terme de la \(q^{\text{ème}}\) colonne produit le différentiant qui se trouve à la première place de la même horizontale avec ce terme.

Remarquons encore qu'en avançant de gauche à droite dans la même horizontale, les poids des quantités augmentent d'une unité de l'une à l'autre, qu'au contraire, en avançant de haut en bas dans la même verticale, les poids des quantités diminuent d'une unité de l'une à l'autre, de sorte \NFolio{S3}{234}que dans une ligne diagonale descendante (de gauche à droite), ou ce qui est la même chose, parallèle à l'hypoténuse, tous les termes sont de poids égal.

Or j'affirme que nulle liaison linéaire ne peut exister entre les quantités du triangle en question. Evidemment ce n'est qu'entre les quantités isobariques qu'une telle liaison serait imaginable. Prenons une ligne quelconque parallèle à l'hypoténuse ou bien l'hypoténuse elle-même.

\(1^{\circ}\). Je dis que nulle équation linéaire ne peut lier des quantités qui se trouvent exclusivement dans une seule pile. Car si cette pile se trouvait dans la \(q^{\text{ème}}\) colonne, en vertu du fait que l'opérateur \((\Omega)^{q-1}\) fait naître de chacune d'elle\Sic{215} le différentiant qui se trouve à la première place de la même ligne horizontale, la liaison supposée subsisterait encore entre des différentiants d'une même pile, ce qui est contraire à l'hypothèse de la construction.

\(2^{\circ}\). Je dis que nulle équation linéaire ne peut lier les quantités qui se trouvent dans des piles distinctes. En effet, supposons donnée une relation de ce genre, d'après la condition du poids égal il ne peut y avoir dans chaque colonne qu'une seule pile comprenant des quantités qui entrent dans l'équation supposée. Soit \(q\) le rang de la colonne la plus avancée qui renferme une pile comprenant des quantités liées entre elles par l'équation linéaire. L'opérateur \(\Omega\), appliqué au premier membre de l'équation qui exprime cette liaison un nombre de fois inférieur à \(q - 1\), produira une équation d'une forme analogue. Mais lorsqu'on applique l'opérateur \((\Omega)^{q-1}\), toutes les quantités comprises dans des colonnes d'un rang inférieur à \(q\) seront annulées, tandis que celles qui sont comprises dans la pile de la \(q^{\text{ème}}\) colonne seront transformées en des différentiants appartenant à la même ligne, c. à d. qu'il y aurait une liaison linéaire entre les différentiants d'une même pile, ce qui est contraire à l'hypothèse de la construction.

On a donc démontré que nulle équation linéaire ne subsiste entre les quantités du triangle.---De plus il est évident que le poids d'un coefficient quelconque qui se trouve dans le triangle ne peut excéder \(\frac{1}{2}ij\). Donc les quantités comprises dans le triangle sont des fonctions linéaires et homogènes sans liaison linéaire entre elles de \(P(i, j)\) quantités. Donc le nombre de ces quantités ne peut pas excéder \(P(i, j)\), c. à d. que
\[D(w : i, j) + 2D(w - 1 : i, j) + 3D(w - 2 : i, j) + \ldots\]
ne peut pas excéder \(P(i, j)\).

Mais si dans une seule des relations \(D(w : i, j) \Egt\Delta(w : i, j)\), pour des valeurs de \(w\) quelconques, le signe applicable était \(>\) et non \(=\), la somme en question serait \(> P(i, j)\).

\NFolio{S3}{235}Donc on a toujours \(D(w : i, j) = \Delta(w : i, j)\), ce qu'il fallait démontrer. Comme corollaire il s'ensuit que l'indépendance des équations données par l'identité \(\Omega D = 0\) est établie. Précisément la même méthode peut être suivie pour démontrer l'égalité
\[D(w : i, j : i', j' : \text{etc.}) = \Delta(w : i, j : i', j' : \text{etc.})\]
où \(D\) dénote le nombre des différentiants libres d'un système de Quantics binaires, \(i\), \(i'\), \(\ldots\) désignant les degrés des Quantics, \(j\), \(j'\), \(\ldots\) l'ordre des différentiants par rapport aux coefficients de chacun des Quantics, et où \(\Delta\) dénote la différence entre deux dénumérants, l'un désignant le nombre des solutions en nombres entiers et positifs du système des équations simultanées
\[\begin{gathered} x_0 + x_1 + x_2 + \ldots + x_i = j, \quad x'_0 + x'_1 + \ldots + x'_{i'} = j', \text{ etc.} \\ x_1 + 2x_2 + \ldots + ix_i + x'_1 + 2x'_2 + \ldots + i'x'_{i'} + \ldots = w, \end{gathered}\]
et l'autre le dénumérant du système qui en résulte lorsqu'on y remplace \(w\) par \(w - 1\).

Un autre corollaire que le théorème contient comme cas particulier est la proposition déjà démontrée, que \(\Delta(w : i, j)\) ne peut jamais devenir négatif pour des valeurs de \(w\) qui n'excèdent pas \(\frac{1}{2}ij\). En effet si cette assertion n'était pas vraie, il devrait exister une valeur de \(w\) qui n'excède pas \(\frac{1}{2}ij\) et pour laquelle \(D(w : i, j) > \Delta(w : i, j)\), ce qui a été prouvé impossible.

En dernier lieu je remarque qu'en démontrant inadmissible le signe de supériorité, on a établi pour \(w = \frac{1}{2}ij\) quand \(ij\) est pair et pour \(w = \frac{1}{2}(ij - 1)\) quand \(ij\) est impair, l'équation
\[D(w : i, j) + 2D(w - 1 : i, j) + 3D(w - 2 : i, j) + \ldots = P(i, j).\]

Soit \(ij\) impair, en vertu de l'équation \((x : i, j) = (ij - x : i, j)\) le nombre \(P(i, j)\) sera évidemment la moitié du nombre total des combinaisons \(j\) à \(j\) des \(i + 1\) éléments 0, 1, 2, 3, \(\ldots\), \(i\). Donc pour \(ij\) impair \(P(i, j) = \frac{1}{2}\frac{\Pi(i + j)}{\Pi i\Pi j}\).

Soit au contraire \(ij\) pair, on aura
\[\begin{aligned} P(i, j) &= \frac{1}{2}\left\{\frac{\Pi(i + j)}{\Pi i\Pi j} + (w : i, j)\right\} \\ &= \frac{1}{2}\frac{\Pi(i + j)}{\Pi i\Pi j} + \frac{1}{2}\{D(w : i, j) + D(w - 1 : i, j) + D(w - 2 : i, j) + \ldots\}. \end{aligned}\]
Le degré des covariants qui correspondent un à un aux différentiants dont le nombre est \(D(x : i, j)\) étant \(ij - 2x\), on peut substituer pour \(D(x : i, j)\) le nombre \(K(i, j : ij - 2x)\) où \(i\) est le degré du Quantic donné, \(j\) l'ordre par rapport aux coefficients, \(ij - 2x\) le degré relatif aux variables des covariants dont \(K\) exprime le nombre total.

\NFolio{S3}{236}Par conséquent quand \(ij\) est impair, on aura
\[2K(i, j : 1) + 4K(i, j : 3) + 6K(i, j : 5) + \ldots = \frac{\Pi(i + j)}{\Pi i\Pi j}\]
et quand \(ij\) est pair
\[K(i, j : 0) + 3K(i, j : 2) + 5K(i, j : 4) + \ldots = \frac{\Pi(i + j)}{\Pi i\Pi j}.\]
En remarquant que pour \(ij\) impair il n'existe pas de covariants de degré pair, et pour \(ij\) pair il n'en existe pas de degré impair, on peut réunir ces deux formules dans une seule formule remarquable, qui assujettit les quantités transcendantes \(K\) à une loi algébrique et qui pourrait même être très-utile dans certains cas comme formule de vérification:
\[K(i, j : 0) + 2K(i, j : 1) + 3K(i, j : 2) + \ldots = \frac{\Pi(i + j)}{\Pi i\Pi j}.\]
J'en donnerai quelques exemples.

Soit
\[i = 4, \quad j = 2.\]

On trouve
\[\begin{gathered} K(4, 2 : 0) = 1; \quad K(4, 2 : 2) = 0; \quad K(4, 2 : 4) = 1; \quad K(4, 2 : 6) = 0; \\ K(4, 2 : 8) = 1 \end{gathered}\]
et de là
\[1 + 5 + 9 = 15 = \frac{\Pi 6}{\Pi 2\Pi 4}.\]

Soit
\[i = 3, \quad j = 3.\]

En se rappelant l'échelle fondamentale pour les cubiques
\[3.1\Sic{216}, \quad 4.0, \quad 2.2, \quad 3.3\]
on trouve
\[\begin{gathered} K(3, 3 : 1) = 0, \quad K(3, 3 : 3) = 1, \quad K(3, 3 : 5) = 1, \quad K(3, 3 : 7) = 0, \\ K(3, 3 : 9) = 1 \end{gathered}\]
et de là
\[4 + 6 + 10 = 20 = \frac{\Pi 6}{\Pi 3\Pi 3}.\]

Soit
\[i = 3, \quad j = 4.\]

On trouve
\[\begin{gathered} K(3, 4 : 0) = 1, \quad K(3, 4 : 2) = 0, \quad K(3, 4 : 4) = 1, \quad K(3, 4 : 6) = 1, \\ K(3, 4 : 8) = 1, \quad K(3, 4 : 10) = 0, \quad K(3, 4 : 12) = 1 \end{gathered}\]
et de là
\[1 + 5 + 7 + 9 + 13 = 35 = \frac{\Pi 7}{\Pi 3\Pi 4}.\]

\ShortRule
Le théorème que j'ai vérifié par ces exemples peut être résumé dans les termes suivants. Chaque covariant d'un ordre donné \(j\) par rapport aux coefficients d'un Quantic binaire de degré donné \(i\), étant répété autant de fois qu'il y a de chiffres dans la série qui commence par zéro et se termine \NFolio{S3}{237}par le degré du covariant, relatif aux variables qui y entrent, le nombre total de ces expressions, chacune comptée autant de fois qu'elle est répétée, est égal au nombre binôme symétrique par rapport aux nombres \(i\) et \(j\), c. à d. égal à \(\frac{\Pi(i + j)}{\Pi i\Pi j}\).

La règle des nombres binômes s'applique avec une modification légère au cas de plusieurs Quantics binaires de degrés donnés et de covariants d'ordres donnés relatifs aux coefficients de ces Quantics. Dans ce cas général on substituera au nombre binôme unique qui se présente dans le cas d'un seul Quantic, le produit de plusieurs nombres binômes dont chacun est symétrique par rapport au degré \(i\) de l'un des Quantics et à l'ordre \(j\) du covariant relatif aux coefficients du même Quantic.

Considérons comme exemple le cas de deux quadratiques binaires. Dans ce cas qui correspond à \(i = 2\), \(i' = 2\) il y a trois covariants de l'ordre \(j = 1\) par rapport aux coefficients de chacune, savoir:

\(1^{\circ}\) le produit des deux Quantics,

\(2^{\circ}\) leur \emph{Hessien},

\(3^{\circ}\) leur \emph{Connectif}.

Les degrés de ces trois expressions relatifs aux variables étant respectivement 4, 2, 0, on aura
\[5 + 3 + 1 = \left(\frac{\Pi 3}{\Pi 1\Pi 2}\right)^2 = 9,\]
ce qui s'accorde avec la règle énoncée ci-dessus.

A l'énumération que j'ai faite des propriétés essentielles du triangle de piles, j'ajoute la remarque que le poids maximum d'une quelconque des quantités qui s'y trouvent, est évidemment celui de la quantité qui appartient à l'hypoténuse et se trouve au sommet du triangle. Ce poids maximum est \(\frac{1}{2}ij\) ou \(\frac{1}{2}(ij - 1)\) et par conséquent n'excède jamais \(\frac{1}{2}ij\). C'est ainsi qu'on voit que les quantités comprises dans le triangle ne sont autre chose que des fonctions linéaires des combinaisons de l'ordre \(j\) par rapport aux coefficients du Quantic proposé, combinaisons dont le nombre est \(P(i, j)\).

\ShortRule
\textsc{Postscriptum} 1. La démonstration donnée du théorème fondamental \(D(w : i, j) = \Delta(w : i, j)\) peut être abrégée et simplifiée comme il suit.

Au lieu de se servir de la condition
\[D(w : i, j) + 2D(w - 1 : i, j) + \ldots \Egt P(i, j)\]
il suffit de considérer l'équation préalable
\[\Sigma D(w : i, j) = (w : i, j).\]
Pour un différentiant quelconque que je désignerai par \([w - \delta]\) et dont le poids soit \(w - \delta\) substituons l'expression \(({}'\Omega)^\delta[w - \delta]\), expression qui résulte \NFolio{S3}{238}de \([w - \delta]\) en y appliquant l'opérateur\Fn{Le signe \(({}'\Omega)^\delta\) exprime l'opération \({}'\Omega\) répétée \(\delta\) fois.} \(({}'\Omega)^\delta\) et qui jouit de la propriété qu'en opérant sur elle avec \((\Omega')^\delta\), le résultat est un multiple numérique de \([w - \delta]\). Toutes les expressions ainsi obtenues seront du même poids \(w\) et par conséquent des fonctions linéaires des \((w : i, j)\) combinaisons qui sont du poids \(w\) et de l'ordre \(j\) dans les \(i + 1\) coefficients du Quantic donné.

On démontre comme auparavant que ces expressions sont linéairement indépendantes entre elles et que par conséquent leur nombre ne peut pas excéder \((w : i, j)\); donc leur nombre est égal à \((w : i, j)\), et la proposition est établie.

Pour démontrer que \((\Omega')^\delta({}'\Omega)^\delta[w - \delta]\) est, à un facteur numérique près, égal à \([w - \delta]\), on n'a pas besoin de sortir de la sphère des différentiants et de faire appel aux propriétés des covariants. On établit aisément que pour une quantité quelconque \(D\) du poids \(w\) et de l'ordre \(j\) dans les coefficients d'un Quantic binaire du degré \(i\), on aura
\[(\Omega'{}'\Omega - {}'\Omega\Omega')D = (ij - 2w)D.\]
En partant de là et supposant que \(\Omega'D = 0\), on trouve par une induction algébrique facile que
\[(\Omega')^k({}'\Omega)^k D = 1.2 \ldots k(ij - w)(ij - w - 1) \ldots (ij - w - k + 1)\Sic{217}.D,\]
où le facteur numérique ne s'évanouit que lorsque \(k\) est plus grand que \(ij - w\Sic{218}\).

Considérons le système complet des expressions
\[[w - \delta], \quad {}'\Omega[w - \delta], \quad ({}'\Omega)^2[w - \delta], \quad \ldots, \quad ({}'\Omega)^{ij-2w}[w - \delta],\]
dont la dernière, qui résulte de l'opération \({}'\Omega\) répétée \(ij - 2w\) fois, se réduit à un différentiant-en-\(y\), tandis que les suivantes produites par la même opération répétée \(ij - 2w + 1\) ou un plus grand nombre de fois s'évanouissent identiquement.

En représentant toujours par des piles l'ensemble de toutes les expressions \(({}'\Omega)^m[w - \delta]\) pour les mêmes valeurs de \(m\) et de \(\delta\), distinguant les deux cas de \(ij\) pair ou impair, et commençant par la plus grande valeur de \(w\) qui est \(\frac{1}{2}ij\) pour \(ij\) pair et \(\frac{1}{2}(ij - 1)\) pour \(ij\) impair, on arrivera aux deux tableaux\Fn{Le point au sommet du premier tableau correspond à des invariants, les points à gauche se rapportent aux différentiants-en-\(x\), ceux à droite aux différentiants-en-\(y\), ceux de la base aux coefficients successifs du Quantic élevé à la puissance \(j\) (pour l'un et l'autre des deux tableaux).} suivants de points, qui donnent une image du système en question de piles
\[\begin{matrix} \text{pour } ij \text{ impair\Sic{219}} \\ \begin{matrix} & & & & & \bullet & & & & & \\ & & & & \bullet & \bullet & \bullet & & & & \\ & & & \bullet & \bullet & \bullet & \bullet & \bullet & & & \\ & & \bullet & \bullet & \bullet & \bullet & \bullet & \bullet & \bullet & & \\ & \bullet & \bullet & \bullet & \bullet & \bullet & \bullet & \bullet & \bullet & \bullet & \\ \bullet & \bullet & \bullet & \bullet & \bullet & \bullet & \bullet & \bullet & \bullet & \bullet & \bullet \end{matrix} \end{matrix} \quad \begin{matrix} \text{pour } ij \text{ pair\Sic{220}} \\ \begin{matrix} & & & & & & & & & \\ & & & & \bullet & \bullet & & & & \\ & & & \bullet & \bullet & \bullet & \bullet & & & \\ & & \bullet & \bullet & \bullet & \bullet & \bullet & \bullet & & \\ & \bullet & \bullet & \bullet & \bullet & \bullet & \bullet & \bullet & \bullet & \\ \bullet & \bullet & \bullet & \bullet & \bullet & \bullet & \bullet & \bullet & \bullet & \bullet \end{matrix} \end{matrix}\]

\NFolio{S3}{239}Prenons l'ensemble de toutes les combinaisons des coefficients du Quantic proposé du degré \(i\), qui sont de l'ordre \(j\) dans les coefficients et des poids 0, 1, 2, \(\ldots\), \(ij\) quant à \(x\), alors, dans l'un cas comme dans l'autre, les quantités qui se trouvent dans chaque colonne verticale, seront du même nombre que l'ensemble correspondant des combinaisons des coefficients, elles seront en même temps des fonctions homogènes et linéaires des combinaisons qui y appartiennent.

Les piles qui se trouvent dans une ligne horizontale quelconque peuvent se réduire à une seule quantité, cas qui se présente toujours pour la dernière ligne horizontale: elles peuvent même s'évanouir identiquement, ce qui arrive pour certaines valeurs de \(w\), \(i\), \(j\) pour lesquelles il n'existe point de différentiant.

\ShortRule
\textsc{Postscriptum} 2. Je suppléerai dans ce qui suit à une lacune qui se trouve dans les recherches précédentes, en donnant la démonstration de la proposition suivante:

Dans un Quantic préparé les inverses symboliques des éléments subissent par une substitution quelconque des variables une substitution induite qui est identique avec celle que les éléments eux-mêmes subiraient par la substitution contraire des variables.

Les mêmes raisonnements dont on s'est déjà servi plusieurs fois, font voir que pour la démonstration générale de cette proposition il suffit de la vérifier dans le cas spécial dans lequel le Quantic est binaire et \(x + \epsilon y\) la valeur que l'on substitue pour \(x\), \(\epsilon\) étant infiniment petit. Soit \(i\) le degré du Quantic donné, soient \(a\), \(b\), \(c\), \(\ldots\), \(h\), \(k\), \(l\) ses éléments et
\[1, \quad \surd i, \quad \surd\left\{\frac{i(i-1)}{2}\right\}, \quad \ldots, \quad \surd i, \quad 1,\]
les multiplicateurs numériques des éléments, soient \(a'\), \(b'\), \(c'\), \(\ldots\) les valeurs dans lesquelles se changent les éléments donnés après la substitution de \(x + \epsilon y\) au lieu de \(x\), \(\epsilon\) étant infiniment petit; cela posé et en faisant
\[\lambda = \surd i, \quad \mu = \surd\{2(i-1)\}, \quad \nu = \surd\{3(i-2)\}, \quad \ldots\]
les nouveaux éléments et les éléments primitifs s'exprimeront les uns par les autres au moyen des relations linéaires
\[\begin{aligned} & a' = a, \quad b' = b + \lambda\epsilon a, \quad c' = c + \mu\epsilon b, \quad \ldots, \quad k' = k + \mu\epsilon h, \quad l' = l + \lambda\epsilon k, \\ & a = a', \quad b = b' - \lambda\epsilon a', \quad c = c' - \mu\epsilon b', \quad \ldots, \quad k = k' - \mu\epsilon h', \quad l = l' - \lambda\epsilon k'. \end{aligned}\]
D'autre part les inverses symboliques de ces deux systèmes d'éléments
\[\begin{aligned} & \dot{a} = \frac{d}{da}, \quad \dot{b} = \frac{d}{db}, \quad \ldots, \\ & \dot{a}' = \frac{d}{da'}, \quad \dot{b}' = \frac{d}{db'}, \quad \ldots \end{aligned}\] \NFolio{S3}{240}satisfont aux équations
\[\begin{aligned} \dot{a}' &= \dot{a}\frac{da}{da'} + \dot{b}\frac{db}{da'} &&= \dot{a} - \lambda\epsilon\dot{b}, \\ \dot{b}' &= \dot{b}\frac{db}{db'} + \dot{c}\frac{dc}{db'} &&= \dot{b} - \mu\epsilon\dot{c}, \\ \vdots & &&\vdots \\ \dot{k}' &= \dot{k}\frac{dk}{dk'} + \dot{l}\frac{dl}{dk'} &&= k\Sic{221} - \lambda\epsilon\dot{l}, \\ \dot{l}' &= \dot{l}\frac{dl}{dl'} &&= \dot{l}, \end{aligned}\]
ce qui fait voir que la substitution des inverses symboliques \(\dot{a}\), \(\dot{b}\), \(\ldots\), \(\dot{l}\) induite par la substitution de \(x + \epsilon y\) au lieu de \(x\), \(y\) restant inaltéré, est précisément la même que la substitution contraire de \(y - \epsilon x\) au lieu de \(y\), \(x\) restant inaltéré, induirait dans les éléments mêmes \(a\), \(b\), \(\ldots\), \(l\).

\ShortRule
Je terminerai ces additions par l'énoncé d'un théorème général sur les formes invariantives dérivées qui montre d'une manière frappante le parti avantageux que l'on tire de la forme préparée sous laquelle je présente les Quantics.

Soit \(F(a,\penalty300  b,\penalty300  c,\penalty300  \ldots : x,\penalty300  y,\penalty300  \ldots)\) un contravariant et \(\Phi(a,\penalty300  b,\penalty300  c,\penalty300  \ldots : x,\penalty300  y,\penalty300  \ldots)\) un covariant du même Quantic donné; on connaît depuis longtemps le théorème que la nouvelle forme
\[F\left(a, b, c, \ldots : \frac{d\Phi}{dx}, \frac{d\Phi}{dy}, \ldots\right)\]
est un covariant du même Quantic. Or j'ajoute que si le Quantic proposé est présenté dans la forme préparée, alors la nouvelle forme
\[F\left(\frac{d\Phi}{da}, \frac{d\Phi}{db}, \frac{d\Phi}{dc}, \ldots : x, y, \ldots\right)\]
sera également un covariant du même Quantic. Si le Quantic proposé est présenté dans la forme ordinaire (pleine), cette dernière expression se change en
\[F\left(\frac{1}{m}\frac{d\Phi}{da}, \frac{1}{n}\frac{d\Phi}{db}, \frac{1}{p}\frac{d\Phi}{dc}, \ldots : x, y, \ldots\right),\]
\(m\), \(n\), \(p\), \(\ldots\) désignant les nombres binômes ou polynômes qui multiplient les éléments \(a\), \(b\), \(c\), \(\ldots\), elle se change au contraire en
\[F\left(m\frac{d\Phi}{da}, n\frac{d\Phi}{db}, p\frac{d\Phi}{dc}, \ldots : x, y, \ldots\right),\]
si le Quantic est présenté dans la forme vide. La démonstration de ce théorème se fait immédiatement à l'aide des principes exposés dans ce mémoire.

\UnitStart{30}{PAPER 30}{30. Sur une propriété arithmétique d'une certaine série de nombres entiers}
\NFolio{S3}{252}\PaperTitle{Sur une propriété arithmétique d'une certaine série de nombres entiers}
\SourceLine{\emph{Comptes Rendus}, \textsc{lxxxviii}. (1879), pp. 1297, 1298.}
\textsc{Nommons} le nombre de termes distincts qui figurent dans le développement d'un déterminant gauche son \emph{dénumérant}. Soit
\[[1.3.5\ldots(2n-1)]u_n\]
le dénumérant d'un déterminant gauche de l'ordre \(2n\). On aura pour \(u_1\), \(u_2\), \(u_3\), \(u_4\), \(u_5\), \(u_6\), \(\ldots\) les valeurs successives
\[1, 2, 8, 50, 418, 4348, \ldots\]
et en général
\[u_x=(2x-1)u_{x-1}-(x-1)u_{x-2}.\]
Soit \(\theta\left(\frac{2x+1}{8}\right)\) l'entier le plus proche (en excès ou en défaut) de \(\frac{2x+1}{8}\). Alors je dis que \emph{le plus grand diviseur commun à \(u_x\), \(u_{x+1}\) est égal au nombre} 2 \emph{élevé à la puissance \(\theta\left(\frac{2x+1}{8}\right)\)}.

Ce théorème se déduit des deux propositions suivantes:

\(1^{\text{o}}\). On démontre que \(u_x\) et \(x\) ne peuvent avoir un facteur commun impair pour aucune valeur de \(x\); c'est une conséquence immédiate de cette loi que deux \(u\) consécutifs ne peuvent avoir non plus un facteur commun impair.

\(2^{\text{o}}\). On démontre que \(\frac{u_{4x-2}}{2^x}\), \(\frac{u_{4x-1}}{2^x}\), \(\frac{u_{4x}}{2^x}\), \(\frac{u_{4x+2}}{2^x}\Sic{236}\) sont tous les quatre des nombres entiers, dont le premier et le troisième sont des nombres impairs; cela suffit pour établir le théorème. Mais j'ajoute, comme corollaire, que la quatrième de ces quantités est aussi un nombre impair et la seconde un nombre pair, qui est toujours divisible par 4.

Le fondement du raisonnement au moyen duquel on établit cette proposition remarquable est l'identité que j'ai donnée dans l'\emph{American Journal of Mathematics}
\[\frac{e^{\frac{t}{4}}}{{}^4\surd(1-t)}=1+u_1\frac{t}{2}+u_2\frac{t^2}{2.4}+u_3\frac{t^3}{2.4.6}+\ldots.\]

\UnitStart{31}{PAPER 31}{31. Sur la valeur moyenne des coefficients dans le développement d'un déterminant gauche ou symétrique d'un ordre infiniment grand et sur les déterminants doublement gauches}
\NFolio{S3}{253}\PaperTitle{Sur la valeur moyenne des coefficients dans le développement d'un déterminant gauche ou symétrique d'un ordre infiniment grand et sur les déterminants doublement gauches}
\SourceLine{\emph{Comptes Rendus}, \textsc{lxxxix}. (1879), pp. 24--26.}
\textsc{Dans} un déterminant ou gauche ou symétrique, j'ai fait voir ailleurs que tous les coefficients qui ne sont pas des unités seront des puissances de 2. J'ajoute que, dans le dernier cas, si \(n\) est l'ordre du déterminant, la plus haute puissance de 2 qui entre comme coefficient sera la partie entière de \(\frac{n}{3}\) et dans le premier cas \(\frac{n}{4}\) (\(n\) dans ce cas étant un nombre pair).

M. Cayley a le premier démontré que, si le nombre des termes distincts dans le développement d'un déterminant symétrique de l'ordre \(x\) est \((1.2.3\ldots x)\Omega_x\), \(\Omega_x\) aura pour sa fonction génératrice \(\frac{e^{\frac{t}{2}+\frac{t^2}{4}}}{\surd(1-t)}\); et, de ma part, j'ai démontré que, si le nombre des termes distincts dans un déterminant gauche de l'ordre \(2x\) est \(1.3.5\ldots(2x-1)\omega_x\), \(\omega_x\) aura pour sa fonction génératrice \({}^4\surd\left(\frac{e^t}{1-t}\right)\).

Ces deux formules suffisent pour la solution du problème proposé. Commençons par le déterminant gauche. En vertu de la formule donnée, on aura
\[\begin{aligned} \omega_x=&\left[1+x+1.5x\Sic{237}+1.5.9\frac{x(x-1)}{2}\Sic{238}\right. \\ &\left.+1.5.9.13\frac{x(x-1)(x-2)}{2.3}\Sic{239}+\ldots+1.5.9\ldots(4x-3)\right]\frac{1}{2^x}, \end{aligned}\]
nombre qui est toujours entier, car \(\omega_x\) est assujetti à satisfaire à l'équation \(\omega_x=(2x-1)\omega_{x-1}-(x-1)\omega_{x-2}\); de sorte que \(\omega_0\), \(\omega_1\) étant 1, 1, tous les \(\omega\) \NFolio{S3}{254}seront des nombres entiers. En posant \(1.3.5\ldots(2x-1)\omega_x=u_{2x}\), on trouve facilement, à l'aide de cette expression, que, pour \(x=\infty\),
\[\frac{u_{2x}}{1.2.3\ldots 2x}=e^{\frac{1}{4}}\frac{1.5.9\ldots(4x-3)}{4.8.12\ldots 4x}.\]

De plus, par une méthode bien connue, on trouve
\[\begin{aligned} \log\{1.5.9\ldots(4x-3)\}&=C-x+\frac{3}{4}+\frac{4x-1}{4}\log(4x-3) \\ &\quad+\frac{1}{12}\frac{d}{dx}\log(4x-3)-\frac{1}{720}\frac{d^3}{dx^3}\log(4x-3)+\ldots \\ &=\left(C-\frac{\log 4}{4}\right)-x+\log 4x+x\log x\Sic{240}+\frac{A}{x}\ldots. \end{aligned}\]
On a aussi
\[\log(4.8\ldots 4x)=x\log 4+\log\surd(2\pi)+x\log x-x+\frac{1}{2}\log x+\frac{A'}{x}\ldots.\]
On aura donc
\[\frac{1.5\ldots(4x-3)}{4.8\ldots 4x}=\frac{e^C}{2\surd(\pi)}\frac{1}{x^{\frac{3}{4}}},\]
et, puisque la somme des coefficients pris tous positivement en \(u_{2x}\) est égale à \(\{1.3.5\ldots(2x-1)\}^2\) et \(\frac{\{1.3.5\ldots(2x-1)\}^2}{1.2\ldots 2x}=\frac{1}{\surd(\pi x)}\), on a finalement la valeur moyenne des coefficients, c'est-à-dire
\[\frac{\{1.3.5\ldots(2x-1)\}^2}{u_{2x}}=\frac{2}{e^{\frac{1}{4}+C}}x^{\frac{1}{4}}.\]

Pour trouver \(C\) je me sers de la formule
\[\begin{aligned} C&=\log\{1.5.9\ldots(4x-3)\}-\frac{3}{4} \\ &\quad+x-\frac{4x-1}{4}\log(4x-3)-\frac{1}{3}\frac{1}{4x-3}+\frac{8}{45}\frac{1}{(4x-3)^3}\ldots \end{aligned}\]
et, en mettant \(4x-3=125\), on trouve, à l'aide des Tables ordinaires de logarithmes,
\[C=-0,022508\ldots,\]
ce qui donne pour la valeur moyenne cherchée \((1,593\ldots)x^{\frac{1}{4}}\).

Comme vérification, j'ai fait calculer \(u_4\), \(u_8\), \(u_{12}\), \(u_{16}\), par le moyen des formules
\[\begin{aligned} u_{2x}&=1.3.5\ldots(2x-1)\omega_x, \\ \omega_x&=(2x-1)\omega_{x-1}-(x-1)\omega_{x-2}, \end{aligned}\]
et, en posant
\[\frac{1.3.5\ldots(2x-1)}{\omega_x}=\rho_x\Sic{241} x^{\frac{1}{4}},\]
j'ai trouvé
\[\rho_4=1,262\ldots,\quad \rho_8=1,485\ldots,\quad \rho_{12}=1,528\ldots,\quad \rho_{16}=1,551\ldots,\]
ce qui s'accorde très bien avec la valeur \(\rho_{\infty}=1,593\ldots.\)

\NFolio{S3}{255}Pour le déterminant symétrique, en vertu de la formule de M. Cayley, on sait que la valeur moyenne cherchée est le\Sic{242} coefficient de \(t^x\) dans \(\frac{e^{\frac{t}{2}+\frac{t^2}{4}}}{\surd(1-t)}\), qui sera le même, quand \(x=\infty\), que dans \(\frac{e^{\frac{3t}{4}}}{\surd(1-t)}\), et l'on trouve facilement que cette valeur est égale à \(e^{-\frac{3}{4}}\surd(\pi x)\).

J'ajoute quelques mots sur les déterminants \emph{doublement} gauches, c'est-à-dire gauches par rapport à l'une et à l'autre des deux diagonales.

\(1^{\text{o}}\). Je trouve que, pour que ces déterminants ne s'évanouissent pas, l'ordre doit être divisible par 4.

\(2^{\text{o}}\). Considérons la \emph{racine carrée} d'un déterminant doublement gauche de l'ordre \(4x\). Je trouve que la somme de ses coefficients pris tous positivement est égale à
\[1.2.5.6.9.10\ldots(4x-3)(4x-2).\]

\(3^{\text{o}}\). Soit \(\phi_x\) le nombre des termes \emph{distincts} dans cette racine carrée. Je trouve qu'en posant \(\phi_x=2.4.6\Sic{243}\ldots(4x-2)\psi_x\), \(\psi_x\) sera toujours un nombre entier défini par l'équation
\[\psi_x=(4x-3)\psi_{x-1}-2x\Sic{244}\psi_{x-2},\quad \psi_0=1,\quad \psi_1=1,\]
et que la fonction génératrice de \(\psi_x\) sera \({}^8\surd\left(\frac{e^t}{1-t}\right)\), de sorte que
\[\begin{aligned} \psi_x=&\left[1+x+1.9\frac{x(x-1)}{2}+1.9.17\frac{x(x-1)(x-2)}{1.2.3}\ldots\right. \\ &\left.+1.9.17\ldots(8x-7)\right]\div 2^x. \end{aligned}\]

\(4^{\text{o}}\). On démontre facilement que deux des \(\psi\) consécutifs quelconques seront toujours premiers entre eux et que tous les coefficients dans la racine carrée du déterminant doublement gauche de l'ordre \(4x\) sont des puissances de 2, dont la plus haute sera désignée par la partie entière de \(\frac{4x}{8}\), c'est-à-dire de \(\frac{x}{2}\).

\UnitStart{32}{PAPER 32}{32. Table des nombres de dérivées invariantives d'ordre et de degré donnés, appartenant à la forme binaire du dixième ordre}
\NFolio{S3}{256}\PaperTitle{Table des nombres de dérivées invariantives d'ordre et de degré donnés, appartenant à la forme binaire du dixième ordre}
\SourceLine{\emph{Comptes Rendus}, \textsc{lxxxix}. (1879), pp. 395, 396.}
\noindent \Wide{\normalsize}{2.4pt}{\[\begin{array}{rrrrrrrrrrrrrrr} \text{Degré dans les coefficients.} & & & & & & & \text{Ordre dans les variables.} & & & & & & & \\ & 0 & 2 & 4 & 6 & 8 & 10 & 12 & 14 & 16 & 18 & 20 & 22 & 24 & 26 \\ 1 & & & & & & 1 & & & & & & & & \\ 2 & 1 & & 1 & & 1 & & 1 & & 1 & & & & & \\ 3 & & 1 & & 2 & 1 & 1 & 2 & 1 & 1 & 1 & 1 & & 1 & \\ 4 & 1 & & 3 & 1 & 3 & 3 & 2 & 3 & 1 & 2 & 1 & 1 & & 1 \\ 5 & & 3 & 3 & 4 & 5 & 4 & 5 & 2 & 4 & & 1 & & & \\ 6 & 4 & 2 & 5 & 8 & 6 & 8 & 2 & 3 & & & & & & \\ 7 & & 7 & 10 & 8 & 12 & 2 & 3 & & & & & & & \\ 8 & 5 & 8 & 11 & 15 & 4 & 5 & & & & & & & & \\ 9 & 5 & 13 & 19 & 8 & 4 & & & & & & & & & \\ 10 & 8 & 20 & 12 & 10 & & & & & & & & & & \\ 11 & 8 & 18 & 21 & & & & & & & & & & & \\ 12 & 12 & 30 & & & & & & & & & & & & \\ 13 & 15 & 16 & & & & & & & & & & & & \\ 14 & 13 & 17 & & & & & & & & & & & & \\ 15 & 19 & & & & & & & & & & & & & \\ 16 & 5 & & & & & & & & & & & & & \\ 17 & 3 & & & & & & & & & & & & & \end{array}\]}

Pour trouver par cette Table le nombre d'invariants ou covariants fondamentaux de l'ordre \(\omega\) et du degré \(\delta\), on cherche dans la colonne numérotée \(\omega\) et dans la ligne numérotée \(\delta\); le chiffre qui se trouve au point de concours de cette colonne et de cette ligne est le nombre en question. S'il n'existe aucune combinaison de colonne et de ligne numérotées \(\omega\) et \(\delta\) respectivement, il n'y aura aucun covariant (ou invariant) du degré \(\delta\) et de l'ordre \(\omega\).

Cette Table a été construite sous ma direction par M. Franklin, de Baltimore, avec l'aide des fonds que l'Association britannique pour l'avancement de la Science, dans sa dernière session à Dublin, a eu la bonté de mettre à ma disposition pour effectuer des calculs de ce genre.

Les Tables analogues pour la forme binaire de l'ordre 7 et de l'ordre 8 ont déjà paru dans ces \emph{Comptes rendus}, et celle pour l'ordre 9 dans l'\emph{American Journal of Mathematics} de cette année, de sorte qu'aujourd'hui on connaît toutes les dérivées invariantives fondamentales ayant rapport à des formes uniques binaires de chaque ordre, depuis 2 jusqu'à 10 inclusivement.

\UnitStart{33}{PAPER 33}{33. Sur la valeur moyenne des coefficients numériques dans un déterminant gauche d'un ordre infiniment grand}
\NFolio{S3}{257}\PaperTitle{Sur la valeur moyenne des coefficients numériques dans un déterminant gauche d'un ordre infiniment grand}
\SourceLine{\emph{Comptes Rendus}, \textsc{lxxxix}. (1879), pp. 497, 498.}
\textsc{Par} une inadvertance regrettable, j'ai omis de donner la valeur moyenne des coefficients numériques dans un déterminant gauche d'un ordre infini sous sa forme exacte. Pour cela, on n'a besoin que de se servir de la formule
\[\frac{a(a+\delta)(a+2\delta)\ldots(a+x\delta)}{b(b+\delta)(b+2\delta)\ldots(b+x\delta)}=\frac{\Gamma\frac{b}{\delta}}{\Gamma\frac{a}{\delta}}x^{\frac{a-b}{\delta}},\]
où l'on suppose que \(x\) est infiniment grand.

Or la somme des coefficients, tous pris positivement dans le déterminant gauche de l'ordre \(x\Sic{245}\), est
\[[1.3.5\ldots(x\Sic{246}-1)]^2,\]
et le nombre des termes distincts (\(x\) étant supposé infiniment grand) est
\[e^{\frac{1}{4}}(1.2.3\ldots 2x)\frac{1.5.9\ldots(4x-3)}{4.8.12\ldots 4x};\]
en conséquence, la valeur moyenne cherchée sera
\[\frac{1}{e^{\frac{1}{4}}}\frac{1.3.5\ldots(2x-1)}{2.4.6\ldots 2x}\frac{4.8.12\ldots 4x}{1.5.9\ldots(4x-3)}=\frac{1}{e^{\frac{1}{4}}}\frac{\Gamma 1}{\Gamma\frac{1}{2}}\frac{\Gamma\frac{1}{4}}{\Gamma 1}x^{\frac{3}{4}-\frac{1}{2}}=\frac{\Gamma\frac{1}{4}}{\Gamma\frac{1}{2}}\left(\frac{x}{e}\right)^{\frac{1}{4}}.\]
Si l'on écrit cette valeur sous la forme \(Cx^{\frac{1}{4}}\), on aura
\[\begin{aligned} \log C&=\log\Gamma\frac{5}{4}+\log 2-\log\Gamma\frac{3}{2}-\frac{1}{4}\log e \\ &=9573211+3010300-9475449-1085711=2022351. \end{aligned}\]
On a donc
\[C=1,59307,\]
expression dont les quatre premiers chiffres avaient été précédemment trouvés; mais l'expression exacte \(\frac{\Gamma\frac{1}{4}}{e^{\frac{1}{4}}\surd(\pi)}x^{\frac{1}{4}}\), qui me paraît remarquable, est ici donnée pour la première fois.

\UnitStart{34}{PAPER 34}{34. Sur le vrai nombre des covariants fondamentaux d'un système de deux cubiques}
\NFolio{S3}{258}\PaperTitle{Sur le vrai nombre des covariants fondamentaux d'un système de deux cubiques}
\SourceLine{\emph{Comptes Rendus}, \textsc{lxxxix}. (1879), pp. 828--832.}
\textsc{L'énumération} des invariants et covariants pour un système de deux cubiques binaires, donnée par M. Salmon (\emph{Modern Higher Algebra}, p. 186) et attribuée par lui à MM. Clebsch et Gordan, comprend huit covariants linéaires, dont deux sont du degré 3 par rapport aux coefficients de l'une des cubiques, et l'autre du degré 4. Par ma méthode, j'avais trouvé précisément les mêmes invariants et covariants fondamentaux que MM. Clebsch et Gordan; mais tout récemment, en refaisant mes calculs, M. Franklin, de Baltimore, a découvert qu'il y avait une faute d'arithmétique commise dans mon tamisage, et que les deux covariants linéaires dont j'ai parlé plus haut ne doivent pas figurer dans ma Table. Je vais donc démontrer qu'en effet ces covariants, supposés fondamentaux également par MM. Clebsch et Gordan et moi-même, ne le sont pas; de sorte que le nombre total des \emph{Grundformen}, pour un système de deux cubiques, est 26 et non pas 28, comme on avait pensé jusqu'à ce jour.

En démontrant une chose pareille dans le cas d'un système de deux biquadratiques, je me suis servi de la méthode pour ainsi dire positive, c'est-à-dire j'ai donné la décomposition de deux des formes supposées fondamentales par M. Gordan. Dans le cas beaucoup plus difficile du système traité par M. Gundelfinger d'une cubique et une biquadratique, je me suis servi de la méthode négative en prouvant \emph{à priori} l'impossibilité de l'existence de formes fondamentales ayant le type (c'est-à-dire les degrés et l'ordre) qu'avaient trois des \emph{Grundformen} imaginées par cet auteur distingué.

Je vais me servir de cette dernière méthode comme étant la plus courte dans le cas actuel, en démontrant qu'un covariant linéaire du type 3, 4 ou du type gémeau 4, 3 appartenant à un système de deux cubiques ne peut pas être indécomposable.

\NFolio{S3}{259}Je commence avec la détermination du nombre des covariants du type \(4, 3: 1\) (ou bien, ce qui est absolument le même, du type \(3, 4: 1\)), linéairement indépendants, appartenant à un système de deux cubiques. Pour cela, par le théorème que j'ai démontré avec le dernier degré de rigueur dans le \emph{Journal de M. Borchardt} et dans le \emph{Philosophical Magazine}, on sait, puisque \(\frac{4.3+3.3-1}{2}=10\), que le nombre cherché sera
\[(10: 3, 4: 3, 3)-(9: 3, 4: 3, 3),\]
en se servant, en général, de la notation \((w: i, j: i', j')\) pour signifier le nombre des représentations de \(w\) par la somme bifide
\[x_1+2x_2+3x_3+\ldots+ix_i+y_1+2y_2+3y_3+\ldots+i'y_{i'},\]
où les \(x\) peuvent être chacun 0, 1, 2, 3, \(\ldots\) ou \(j\), et les \(y\), 0, 1, 2, 3, \(\ldots\) ou \(j'\). Le nombre de partitions, sans exclusion des zéros, en trois parties, dont aucune n'excède 4, est respectivement pour les chiffres
\[\begin{array}{ccccccccccc} \mathbf{0} & \mathbf{1} & \mathbf{2} & \mathbf{3} & \mathbf{4} & \mathbf{5} & \mathbf{6} & \mathbf{7} & \mathbf{8} & \mathbf{9} & \mathbf{10} \\ 1 & 1 & 2 & 3 & 4 & 4 & 5 & 4 & 4 & 3 & 2 \\ 1 & 1 & 2 & 3 & 3 & 3 & 3 & 2 & 1 & 1 & 0 \end{array}\]
quand, le nombre des parties restant 3, la limite supérieure de chaque partie, au lieu de 4, devient 3. Conséquemment on aura
\[\begin{aligned} (10: 3, 4: 3, 3)&=1.1+2.1+3.2+4.3+4.3+5.3+4.3+4.2+3.1+2.1 \\ &=1+2+6+12+12+15+12+8+3+2=73, \\ (9: 3, 4: 3, 3)&=1.1+1.1+2.2+3.3+4.3+4.3+5.3+4.2+4.1+3.1 \\ &=1+1+4+9+12+12+15+8+4+3=69; \end{aligned}\]
c'est-à-dire que le nombre des covariants des degrés 3, 4 pour les coefficients et de l'ordre 1 pour les variables linéairement indépendants sera \(73-69\) ou 4.

Je vais démontrer qu'il y a, en effet, exactement quatre covariants de ce type non irréductibles, mais linéairement indépendants; de sorte qu'il n'y aura pas place dans la nature des choses pour des covariants irréductibles, c'est-à-dire non composés ou fondamentaux, de ce même type.

Prenons les deux formes \((a,\penalty300  b,\penalty300  c,\penalty300  d\Qbr x,\penalty300  y)^3\), \((\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \delta\Qbr x,\penalty300  y)^3\). Je me servirai de la notation \(p.q.i\) qui signifiera un covariant du degré \(p\) pour les coefficients \(a\), \(b\), \(c\), \(d\); \(q\) pour \(\alpha\), \(\beta\), \(\gamma\), \(\delta\); et \(i\) pour les variables. On connaît les invariants fondamentaux \(1.1.0\), \(2.2.0\), \(3.1.0\), disons \(A\), \(B\), \(C\), et les covariants linéaires \(2.1.1\), \(1.2.1\), \(3.2.1\), disons \(U\), \(V\), \(W\), avec l'aide desquels on peut former les quatre covariants décomposables \(A^2U\), \(BU\), \(CV\), \(AW\), du type \(4.3.1\).

\NFolio{S3}{260}\(3.1.0\) et \(2.2.0\) seront les valeurs des deux émanants, \(E\Delta\), \(E^2\Delta\), où
\[E=\alpha\frac{d}{da}+\beta\frac{d}{db}+\gamma\frac{d}{dc}+\delta\frac{d}{dd}\]
et
\[\Delta=a^2d^2+4ac^3+4b^3d-3b^2c^2-6abcd.\]

\(1.1.0\) sera le combinant \(a\delta-3b\gamma+3c\beta-d\alpha\); \(2.1.1\) sera\Fn{Cela est une conséquence immédiate du fait connu qu'aux deux formes \((a,\penalty300  b,\penalty300  c,\penalty300  d\Qbr x,\penalty300  y)^3\), \((\lambda,\penalty300  \mu,\penalty300  \nu\Qbr x,\penalty300  y)^2\) appartient un déterminant invariantif \[\begin{vmatrix} a & b & c \\ b & c & d \\ \lambda & \mu & \nu \end{vmatrix};\] de même, pour deux biquadratiques, il y aura un déterminant invariantif \[\begin{vmatrix} a & b & c & d \\ b & c & d & e \\ \alpha & \beta & \gamma & \delta \\ \beta & \gamma & \delta & \epsilon \end{vmatrix};\] et, en général, à un système de \(i\) formes binaires des degrés \(n_1\), \(n_2\), \(\ldots\), \(n_i\), en faisant \(\frac{\Sigma(n)-2}{i+1}=\mu\), pourvu que \(\mu\) soit entier et moindre qu'un quelconque des \(n\), on peut toujours former avec les coefficients des \(i\) formes un déterminant de l'ordre \(\mu+2\), analogue à ceux que j'ai écrits plus haut, qui sera un invariant du système. Cet invariant est, en effet, l'analogue pour un système de l'invariant bien connu nommé \emph{catalecticant} dans le cas d'une seule forme.}
\[\begin{vmatrix} a & b & c \\ b & c & d \\ \alpha x+\beta y & \beta x+\gamma y & \gamma x+\delta y \end{vmatrix}\]
et \(3.2.1\) sera le produit de l'opération du hessien de \((\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \delta)\left(\frac{d}{dy},\penalty300  -\frac{d}{dx}\right)^3\) sur le covariant cubique de \((a,\penalty300  b,\penalty300  c,\penalty300  d\Qbr x,\penalty300  y)^3\). Pour plus de facilité, faisons \(b=0\), \(d=0\), \(\alpha=0\), \(\gamma=0\); alors on voit que \(3.1.0\) s'évanouit et que \(2.2.0\) et \(1.1.0\) deviennent (en omettant dans le premier le coefficient numérique 2) \(a^2\delta^2-6ac\beta\delta-3c^2\beta^2\) et \(a\delta+3c\beta\) respectivement.

Bornons-nous aux coefficients de \(y\) dans \(2.1.1\) et \(3.2.1\); le dernier\Sic{247} devient \(ac\delta-c^2\beta\), et, puisque le hessien écrit plus haut devient
\[\beta\delta\left(\frac{d}{dx}\right)^2-\beta^2\left(\frac{d}{dy}\right)^2,\]
si l'on nomme le covariant cubique dont j'ai parlé
\[Lx^3+Mx^2y+Nxy^2+Py^3,\]
le coefficient de \(y\) dans \(3.2.1\) deviendra \(2\beta\delta M-6\beta^2P\), ou\Sic{248}
\[\begin{aligned} M&=3abd-6ac^2+3b^2c=-6ac^2, \\ P&=-ad^2+3bcd-2c^3=-2c^3, \end{aligned}\]
de sorte que ce coefficient, en omettant le coefficient numérique \(-12\), devient \(ac^2\beta\delta-c^3\beta^2\).

\NFolio{S3}{261}Si donc une équation linéaire telle que \(\lambda A^2U+\mu BU+\nu CV+\rho AW=0\) lie ensemble les quatre covariants composés dans leur forme générale, on aura
\[\begin{aligned} &\lambda(a\delta+3c\beta)^2(ac\delta-c^2\beta)+\mu(a^2\delta^2-6ac\beta\delta-3c^2\beta^2)(ac\delta-c^2\beta) \\ &\quad+\rho(a\delta+3c\beta)(ac^2\beta\delta-c^3\beta^2) \end{aligned}\]
identiquement égal à zéro; c'est-à-dire
\[\lambda(a\delta+3c\beta)^2+\mu(a^2\delta^2-6ac\beta\delta-3c^2\beta^2)+\rho c\beta(a\delta+3c\beta)=0.\]
En égalant à zéro les coefficients de \(a^2\delta^2\), \(ac\beta\delta\), \(c^2\beta^2\), dans cette identité, on obtient trois équations linéaires et homogènes en \(\lambda\), \(\mu\), \(\rho\) auxquelles (vu que leur déterminant
\[\begin{vmatrix} 1 & 1 & 0 \\ 6 & -6 & 1 \\ 9 & -3 & 3 \end{vmatrix}\]
n'est pas zéro) on ne peut pas satisfaire simultanément sans poser
\[\lambda=0,\quad \mu=0,\quad \rho=0.\]

Conséquemment nulle liaison linéaire ne peut exister entre les quatre covariants composés qu'on a formés du type \(4.3.1\); en sorte que ces quatre covariants étant linéairement indépendants, en dehors d'eux ne peut exister nul covariant indécomposable de ce même type: ce qui était à démontrer.

Ainsi, pour la troisième fois, l'exactitude de mon \emph{postulatum} fondamental s'est trouvée en contradiction avec les résultats obtenus par les géomètres allemands, et pour la troisième fois elle est sortie victorieuse du conflit. C'est à la précision, qu'on ne peut trop louer, de M. Franklin comme calculateur et à sa passion pour ne laisser échapper aucune erreur, que la Science est redevable de cette troisième correction, bien remarquable et tout à fait inattendue.

Tous mes autres résultats, qui, avec ces trois exceptions, sont en conformité avec ceux de MM. Clebsch, Gordan et Gundelfinger, et y ajoutent un caractère de certitude qu'auparavant ils étaient très loin de posséder, ont été pleinement confirmés par les calculs indépendants exécutés par M. Franklin. Quelques erreurs typographiques, dont il est bon d'avertir, existent dans les Tables que j'ai publiées; elles seront corrigées dans la collection complète de Tables qui va prochainement paraître dans l'\emph{American Journal of Mathematics}.

\UnitStart{41}{PAPER 41}{41. Note sur une propriété des équations dont toutes les racines sont réelles}
\NFolio{S3}{411}\PaperTitle{Note sur une propriété des équations dont toutes les racines sont réelles}
\SourceLine{\emph{Crelle's Journal für die reine und angewandte Mathematik}, \textsc{lxxxvii}. (1879), pp. 217--219.}
(1) \textsc{Soit} \(f\) une forme binaire \((a,\penalty300  b,\penalty300  c,\penalty300  \ldots l\Qbr x,\penalty300  y)^i\), \(\phi\) un covariant de \(f\) de l'ordre \(\epsilon\) et \(F(a,\penalty300  b,\penalty300  c,\penalty300  \ldots l)\) le coefficient de \(x^\epsilon\) dans \(\phi\). Supposons que si dans la forme \(f\) on remplace \(y\) par \(y-\frac{Y}{X}x\), les coefficients \(a\), \(b\), \(c\), \(\ldots l\) se changent en \(a'\), \(b'\), \(c'\), \(\ldots l'\). Cela posé, si dans le covariant \(\phi\) on remplace \(y\), \(x\) par \(Y\), \(X\), on sait que \(\phi\) se change en \(X^\epsilon F(a',\penalty300  b',\penalty300  c',\penalty300  \ldots l')\).

(2) Soit \((a_0,\penalty300  a_1,\penalty300  \ldots a_{2\epsilon}\Qbr x,\penalty300  y)^{2\epsilon}\) une forme binaire qui a toutes ses racines \(\alpha_1\), \(\alpha_2\), \(\ldots \alpha_{2\epsilon}\) (c. à d. les valeurs de \(\frac{y}{x}\), qui font évanouir la forme) réelles, et soit
\[(-1)^\epsilon\left\{a_0a_{2\epsilon}-2\epsilon.a_1a_{2\epsilon-1}+\frac{2\epsilon(2\epsilon-1)}{2}a_2a_{2\epsilon-2}-\ldots\right\}\tag{1}\]
son invariant quadratique dont le signe est fixé de sorte que son dernier terme proportionnel à \(a_\epsilon^2\) ait le signe positif. Cet invariant divisé par le carré de \(a_{2\epsilon}\) peut d'ailleurs, comme on sait, être présenté (à un facteur numérique près) sous la forme d'une somme de produits tels que
\[(\alpha_1-\alpha_2)^2(\alpha_3-\alpha_4)^2\ldots(\alpha_{2\epsilon-1}-\alpha_{2\epsilon})^2,\]
par conséquent cet invariant est positif pour les formes à racines réelles.

Considérons à present\Sic{362} la forme binaire \((a_0,\penalty300  a_1,\penalty300  \ldots a_{2\epsilon}\ldots a_{2\epsilon+\eta}\Qbr x,\penalty300  y)^{2\epsilon+\eta}\) de l'ordre \(2\epsilon+\eta\), qui ait également toutes ses racines réelles, alors l'expression (1) formée par rapport aux coefficients de la nouvelle forme gardera son signe positif, car en différentiant \(\eta\) fois de suite la nouvelle forme on retombe sur la forme binaire de l'ordre \(2\epsilon\) d'où l'on est parti.

\NFolio{S3}{412}(3) Remplaçons dans \(f\) la variable \(y\) par \(y-\frac{Y}{X}x\) et supposons que \(Y\), \(X\) soient des quantités réelles. Cette substitution ne changera en rien le caractère de la forme \(f\) relatif à la réalité de ses racines. Donc en combinant les deux observations précédentes on en conclut le résultat suivant:

Soit \(f\) une forme binaire qui a toutes ses racines réelles et \(\phi\) un de ses covariants du second degré dans les coefficients, \(\phi\) sera d'un signe invariable, c. à d. \emph{si toutes les racines de \(f\) sont réelles, toutes les racines de tous les quadricovariants} (c. à d. des covariants du second degré) \emph{de \(f\) sont imaginaires.}

\Head{\textsc{Postscriptum.}}
M. Schramm, dans un mémoire inséré dans les \emph{Annali di Matematica}, année 1867, avait déjà remarqué la propriété démontrée plus haut pour le cas du Hessien en se servant des fonctions covariantives en \(x\), \(y\), qu'il a démontré pouvoir remplacer les fonctions de Sturm en ce qui regarde la détermination du \emph{nombre total} des racines réelles d'une équation.

M. Schramm a obtenu ces formules par une certaine transformation opérée sur celles qui portent mon nom; mais on peut les obtenir immédiatement en se servant de la loi d'inertie pour les formes quadratiques.

En supposant que \(f(x)=0\) est une équation algébrique dont les racines sont \(e_1\), \(e_2\), \(\ldots e_n\), en écrivant
\[\Phi=\sum_{i=n}^{i=1}(\phi_1e_iu_0+\phi_2e_iu_1+\ldots+\phi_ne_iu_n\Sic{363})^2\]
où \(\phi_1\), \(\phi_2\), \(\ldots \phi_n\) sont des fonctions rationnelles quelconques, on voit très facilement que l'inertie de \(\Phi\) est égale à \(n-2\nu\), \(\nu\) étant le nombre de \emph{paires} de racines imaginaires. Si l'on pose
\[\phi_1e=1, \quad \phi_2e=e, \ldots \phi_ne=e^{n-1},\]
la fonction quadratique \(\Phi\) aura pour déterminant l'expression
\[\Delta=\begin{vmatrix} s_0 & s_1 & s_2 & \ldots & s_{n-1} \\ s_1 & s_2 & s_3 & \ldots & s_n \\ \hdotsfor{5} \\ s_{n-1} & s_{n-2} & s_{n-3}\Sic{364} & \ldots & s_{2n-2} \end{vmatrix}.\]
De plus en considérant les mineurs successifs
\[s_0\left|\begin{matrix} s_0 & s_1 \\ s_1 & s_2 \end{matrix}\right.\left|\begin{matrix} s_0 & s_1 & s_2 \\ s_1 & s_2 & s_3 \\ s_2 & s_3 & s_4 \end{matrix}\right|\ldots\left|\Delta\right.\]
on sait que le nombre de permanences de signes dans cette série exprimera l'inertie de \(\phi\Sic{365}\), c. à d. sera égal à \(n-2\nu\).

\NFolio{S3}{413}Comme on a d'ailleurs
\[s_0=n, \quad \begin{vmatrix} s_0 & s_1 \\ s_1 & s_2 \end{vmatrix}=\Sigma(e_1-e_2)^2, \quad \begin{vmatrix} s_0 & s_1 & s_2 \\ s_1 & s_2 & s_3 \\ s_2 & s_3 & s_4 \end{vmatrix}=\Sigma(e_1-e_2)^2(e_1-e_3)^2(e_2-e_3)^2, \quad \ldots\]
on déduit immédiatement de là la règle de Sturm pour le nombre total des racines réelles et imaginaires.

Si au lieu de poser \(\phi_ie=e^{i-1}\) on posait \(\phi_ie=\frac{1}{(\lambda-e)^{i-1}}\), \(\lambda\) étant une constante réelle quelconque, on obtiendrait de même une série de termes où le nombre de permanences serait encore égal à \(n-2\nu\).

En multipliant ces termes respectivement par des puissances paires d'un degré convenable de \((\lambda-e_1)(\lambda-e_2)\ldots(\lambda-e_n)\), c. à d. par des quantités réelles et positives, on obtient les fonctions de Schramm avec cette seule différence que \(x\) et \(y\) s'y trouvent remplacées par \(\lambda\) et 1. Mais on fera disparaître cette différence en posant \(\frac{x}{y}\) à la place de \(\lambda\) et en multipliant par la puissance paire de \(y\) qui rend l'expression entière.

\UnitStart{44}{PAPER 44}{44. Sur les diviseurs des fonctions cyclotomiques}
\NFolio{S3}{428}\PaperTitle{Sur les diviseurs des fonctions cyclotomiques}
\SourceLine{\emph{Comptes Rendus}, \textsc{xc}. (1880), pp. 287--289, 345--347.}
\textsc{Soit} \(k\) un nombre quelconque; formons la série
\[\cos\lambda_1\frac{2\pi}{k}, \quad \cos\lambda_2\frac{2\pi}{k}, \ldots, \cos\lambda_i\frac{2\pi}{k},\]
\(\lambda_1\), \(\lambda_2\), \(\ldots\), \(\lambda_i\) étant les \(\frac{1}{2}\phi(k)\) nombres premiers à \(k\) et moindres que \(\frac{1}{2}k\). Le produit de tous les facteurs \(x-2\cos\lambda\frac{2\pi}{k}\) est ce que l'on nomme une \emph{fonction cyclotomique}, et \(k\) sera nommé son indice. En effet, la fonction cyclotomique en \(x\) à l'indice \(k\) est ce que devient le facteur primitif de \(t^k-1\) quand on le divise par \(t^{\frac{1}{2}\phi(k)}\) et que l'on écrit \(t+t^{-1}=x\). A l'indice 1 ou 2 ne correspond aucune fonction cyclotomique, et pour les indices 3, 4, 6, la fonction cyclotomique est linéaire, et conséquemment ne peut posséder aucune propriété arithmétique.

Je distingue les diviseurs de ces fonctions en deux classes. Les nombres qui divisent la fonction sans diviser l'indice se nomment \emph{diviseurs extérieurs} ou \emph{extrinsèques}, ceux qui divisent en même temps une fonction et son indice se nomment \emph{diviseurs intérieurs} ou \emph{intrinsèques}.

Voici les théorèmes que j'ai réussis à établir concernant ces diviseurs.

Quant à la première classe, je démontre:

\(1^{\text{o}}\). Que tout nombre dont les facteurs premiers diminués ou augmentés de l'unité sont divisibles par l'indice d'une fonction cyclotomique est diviseur de cette fonction. Je fais dépendre la démonstration de cette proposition du théorème suivant, qui est, pour ainsi dire, la clef de la théorie entière:

\emph{En posant}
\[J(\cos\vartheta)=\cos(p^i\vartheta)-\cos(p^{i-1}\vartheta),\]
\(J(\cos\vartheta)\), \emph{regardé comme fonction algébrique de \(\cos\vartheta\), est divisible par \(p^i\) pour toute valeur réelle et entière attribuée à \(\cos\vartheta\).}

\NFolio{S3}{429}La proposition précédente est une conséquence immédiate de ce théorème, quand on met \(2\cos\vartheta=x\) et qu'on substitue, pour la congruence
\[J(\cos\vartheta)\equiv 0 \quad [\text{mod. }p^i],\]
la congruence équivalente
\[(t^{p^i-p^{i-1}}-1)(t^{p^i+p^{i-1}}-1)\equiv 0 \quad [\text{mod. }p^i];\]
de sorte que, \(a\) étant un nombre réel quelconque, il faut que l'un ou l'autre des deux facteurs \(a^{p^i-p^{i-1}}-1\), \(a^{p^i+p^{i-1}}-1\) soit toujours divisible par \(p^i\), car, si les deux facteurs contenaient \(p\), on aurait \(a^{2p^i}-1\) divisible par \(p\); c'est-à-dire, puisque \(2p^i=2+\left(2\frac{p^i-1}{p-1}\right)(p-1)\), \(a^2-1\) serait divisible par \(p\), et conséquemment \(a=\pm 1+\lambda p\), auquel cas \(a^{p^{i-1}}\equiv(\pm 1)\) mod. \(p^i\), et les deux facteurs deviennent respectivement congrus à \((\pm 1)^{p^i\pm p^{i-1}}-1\), c'est-à-dire tous les deux congrus à zéro par rapport à ce module, et par conséquent tous les deux divisibles par \(p^i\) et congrus à zéro. Avec l'exception de ces valeurs de \(a\), c'est toujours l'un des deux facteurs exclusivement qui s'évanouit pour une valeur donnée de \(a\).

\(2^{\text{o}}\). Je démontre, à l'aide du même théorème de forme trigonométrique, mais en faisant \(i=1\), que si un diviseur extérieur d'une fonction cyclotomique, disons \(\psi_k\), est de la forme \(mk\pm e\), \(k\) étant son indice, la congruence
\[\psi_k\equiv 0 \quad [\text{mod. }mk\pm e]\]
aura deux racines congrues l'une à l'autre, à moins que \(e=1\). On prouve facilement que cette équivalence est impossible avec l'aide du petit principe additionnel que, si \(\psi\) est congru à zéro\Sic{394} selon un module quelconque, \(\frac{d\psi}{dx}\) sera congru à zéro selon le même module.

Quant à la seconde classe des diviseurs, je démontre que, laissant à part les fonctions cyclotomiques linéaires \(x+1\), \(x\), \(x-1\) appartenant aux indices 3, 4, 6 et la fonction quadratique qui répond à l'indice 12, il n'y a \emph{au plus} qu'\emph{un seul} diviseur intérieur (un nombre premier); bien entendu, la première puissance seulement de ce nombre. J'ai déjà dit que, pour que \(p^j\) soit un diviseur extérieur, il faut et il suffit que \(p=mk+\epsilon\), \(k\) étant l'indice et \(\epsilon=\pm 1\). Or, pour que \(p\) soit diviseur intérieur de la fonction cyclotomique à l'indice \(k\), je démontre qu'il faut et qu'il suffit que \(k\) soit de la forme
\[\frac{p-\epsilon}{m}p^j.\]

En général, il n'y a \emph{au plus} qu'une seule manière de mettre un indice \(k\), donné sous la forme qui met en évidence un diviseur intérieur; mais, quand \(k=12\), on peut écrire \(m=1\), \(j=2\), \(p=2\), \(\epsilon=-1\) ou bien \(m=1\), \(j=1\), \(p=3\), \(\epsilon=-1\); c'est pourquoi \(\psi_{12}\) possède les \emph{trois} diviseurs intérieurs 2, 3, 6. En démontrant que la condition donnée plus haut pour que \(p\) soit diviseur \NFolio{S3}{430}intérieur est nécessaire et que la première puissance seulement de \(p\) est un diviseur de la fonction, je me sers du même théorème trigonométrique qu'auparavant et en même temps de la seconde proposition sur les facteurs extérieurs. Pour démontrer que cette condition est suffisante, j'ai recours à un théorème purement algébrique, savoir, que si \(k=k_1(mk_1\pm 1)^j\), \(mk_1\pm 1\) étant un nombre premier \(p\), le résultant des deux équations \(\psi_k=0\), \(\psi_{k_1}=0\) est égal à \(p^{\frac{1}{2}\phi(k_1)}\), en me servant en même temps d'un second petit principe, qu'afin que deux congruences soient satisfaites simultanément par rapport au même module, le résultant algébrique de ces congruences transformées en équations doit être congru à zéro par rapport au module.

La fonction cyclotomique à l'indice 9, \(x^3-3x+1\), m'a amené à faire cette recherche; car j'avais grandement besoin de démontrer apodictiquement (ce que j'avais établi par des épreuves numériques sans fin) que les diviseurs de cette fonction sont 3 et les nombres premiers de la forme \(18n\pm 1\) exclusivement. C'est à l'aide de ce théorème que je démontre qu'aucun nombre \(A\) de la forme
\[pq, \quad p^2q^2, \quad p_1p_2^2, \quad q_1q_2^2; \quad 9pq, \quad 9p^2q^2, \quad 9p_1p_2^2, \quad 9q_1q_2^2,\]
où chaque \(p\) désigne un nombre premier de la forme \(18n-5\Sic{395}\) et chaque \(q\) un nombre premier de la forme \(18n+7\Sic{396}\), ne peut être décomposé en une somme ou différence de deux cubes rationnels. En effet, je démontre facilement que, si cette décomposition était possible, l'équation
\[x^3-3xy^2+y^3=3Az^3\]
serait résoluble en nombres entiers, ce qui est impossible, puisque \(x^3-3x+1\) ne contient aucun \(p\) ou \(q\). La même équation, en mettant \(A=3\), devrait avoir lieu aussi si 3 était décomposable en deux cubes rationnels; ainsi on voit (comme on sait déjà) que cette décomposition est impossible, puisque \(x^3-3x+1\) ne contient pas le diviseur intérieur 9.

\ShortRule
Tout ce que j'ai pu trouver sur la question qui a fait le sujet de ma première Communication\Fn{\emph{Comptes Rendus}, séance du 16 février} est contenu dans le livre classique du professeur Bachmann, \emph{Die Lehre von der Kreistheilung}\Fn{\emph{Kreistheilung}\({}={}\)cyclotomie. La fonction à racines réelles qui sert à la division du cercle en parties égales est celle que j'ai nommée \emph{fonction cyclotomique}. Il y a aussi des fonctions cyclotomiques à racines imaginaires; je parle des facteurs primitifs de \(x^k-1\), qu'on pourrait nommer \emph{fonctions cyclotomiques simples} ou \emph{irréduites}, dont les diviseurs sont assujettis à des conditions parallèles, mais non identiques avec celles des fonctions cyclotomiques que j'ai traitées dans le texte. En effet, voici la règle pour les diviseurs des fonctions cyclotomiques non réduites. Afin qu'un nombre quelconque soit diviseur d'une fonction cyclotomique non réduite à l'indice \(k\), il faut et il suffit que chaque facteur premier de ce diviseur soit de la forme \(ki+1\), avec exception d'un seul facteur premier \(p\) qui peut figurer aussi comme facteur du diviseur dans le cas, et seulement dans le cas, que \(k\) admet de la représentation (nécessairement et sans exception unique) \(\frac{p-1}{m}p^j\). Ainsi, si \(P\), \(p\) désignent des nombres premiers, \(J\), \(j\) des nombres indéfinis, et \(k\) l'indice d'une fonction cyclotomique de l'une ou de l'autre espèce, et si \[P=mk+\epsilon\text{ et }k=\frac{p-\epsilon}{m}p^j,\] \(P^J\) et \(p\) seront diviseurs de la fonction dans un cas et dans l'autre, avec la distinction que pour les fonctions cyclotomiques simples \(\epsilon=1\), tandis que pour les fonctions cyclotomiques à racines réelles \(\epsilon=\pm 1\). En effet, le cours de la démonstration est précisément le même dans les deux cas, avec la seule exception que pour la première proposition, celle qui affirme que, \(p\) étant un nombre premier de la forme \(mk+\epsilon\), \(p^j\) est diviseur de la fonction à indice \(k\), pour les fonctions cyclotomiques d'une classe on se sert du théorème que la congruence \(\cos p^j\vartheta-\cos p\Sic{397}\vartheta\equiv 0\) [mod. \(p^j\)] a toutes ses racines réelles; pour les fonctions cyclotomiques de l'autre classe on se sert du théorème (mieux connu) que \emph{la congruence} \[x^{p^j}-x^{p^{j-1}}\equiv 0 \quad [\text{mod. }p^j]\] \emph{a toutes ses racines réelles.} Pour tout ce qui suit cette proposition, la méthode de démonstration pour les deux cas est absolument identique. Peut-être serait-il mieux de nommer les fonctions dont je parle spécialement dans le texte \emph{fonctions cyclotomiques de la seconde}, et celles qui sont simplement facteurs primitifs de la forme binôme \emph{fonctions cyclotomiques de la première espèce.} Il y a une raison qui me paraît assez grave pour ce changement de nomenclature, vu qu'il suggère l'idée d'une théorie de diviseurs des fonctions cyclotomiques dont le \emph{rang de l'espèce} sera un nombre \(q\) quelconque, où figureront les racines \(q^{\text{ièmes}}\) de l'unité, par rapport à l'indice comme module, de laquelle théorie je crois entrevoir assez distinctement et la haute probabilité de son existence et sa nature. J'espère développer cette théorie dans quelque futur Mémoire.}, Leipzig, 1872, pp. 242, 243; \NFolio{S3}{431}mais cela même ne me servait à rien, car cet excellent auteur s'est borné au cas où l'indice est un nombre premier, pour lequel cas il énonce et démontre “qu'en dehors des diviseurs premiers de la forme \(2mp\pm 1\)” la fonction cyclotomique à l'indice \(p\) “contient seulement le diviseur premier \(p\)”; mais M. Bachmann n'a nullement démontré ni même affirmé, ce qui cependant est vrai, que tout nombre premier de la forme \(2mp\pm 1\), et même un tel nombre élevé à une puissance quelconque\Fn{Il est à peine nécessaire d'observer que la fonction cyclotomique de l'ordre \(\omega\) [où \(\omega=\frac{1}{2}\phi(k)\)] étant divisible pour \(\omega\) valeurs \(a\) de la variable incongrues par rapport à \(p^\alpha\), et \(\omega\) autres valeurs \(b\) de la même variable incongrues par rapport à \(q^\beta\), par \(p^\alpha\), \(q^\beta\) respectivement, on n'a qu'à combiner un \(a\) quelconque avec un \(b\) quelconque, et, en écrivant \(p^\alpha u-a=t=q^\beta v-b\), on obtiendra une valeur réelle de \(t\) (et conséquemment \(\omega\) valeurs réelles de \(t\)), qui substituée pour la variable rendra la fonction divisible par \(p^\alpha q^\beta\); et de même on déduit que la fonction admettra comme diviseur un nombre quelconque dont les facteurs sont les nombres premiers de la forme \(mk\pm 1\) accompagnés ou non (au choix) par le facteur intrinsèque, quand il y en a un, et par l'un ou l'autre ou tous les deux facteurs intrinsèques 2, 3, dans le cas où l'indice est le nombre 12.}, est diviseur de la fonction cyclotomique à l'indice \(p\).

Reste une remarque à faire. Si l'on prend le produit des facteurs \(x-2\cos\lambda\frac{2\pi}{k}y\), on obtient ce qu'on peut nommer une \emph{forme} cyclotomique. Quand on prend l'indice égal à 5 ou à 10, à 8 ou à 12, de sorte que l'ordre de cette forme, disons \(F(x, y)\), devient 2, si \(D\) est un diviseur quelconque de la fonction cyclotomique à ces indices, on sait, par la théorie ordinaire des \NFolio{S3}{432}formes quadratiques, qu'en écrivant \(F(x, y)=Dz^2\) (les valeurs de \(F\) étant \(x^2\pm xy-y^2\), \(x^2-2y^2\) ou \(x^2-3y^2\)), une telle équation est résoluble en nombres entiers.

Or une étude empirique très étendue sur le cas où l'indice est 9, qui mène à l'équation \(x^3-3xy^2+y^3=Dz^3\), m'a donné lieu de croire qu'il y a une probabilité très considérable que cette équation est aussi toujours résoluble en nombres entiers. Si cela était établi, il deviendrait plus que probable que le théorème analogue est vrai pour toutes les formes cyclotomiques, et du cas de l'indice 9, si seulement la résolubilité de l'equation\Sic{398} qui y appartient était démontrée, on tirerait la belle conséquence que tout nombre dont les facteurs premiers sont de la forme \(18n\pm 1\), accompagné ou non accompagné (au choix) par le facteur 9, est décomposable en une somme de cubes de deux nombres rationnels. Car on démontre facilement qu'en substituant pour \(X\), \(Y\), \(Z\), respectivement, certaines fonctions rationnelles et entières qu'on connaît, du neuvième degré en \(x\), \(y\), \(z\), la fonction \(X^3+Y^3+AZ^3\) contiendra
\[x^3-3xy^2+y^3-3Az^3\]
comme facteur algébrique.

Voici, en quelques mots, le résumé des lois actuellement démontrées:

\emph{Tout diviseur de la fonction cyclotomique à l'indice \(k\) est de la forme \(ik\pm 1\), excepté dans le cas que \(k=\frac{p\mp 1}{m}p^j\), dans lequel cas \(p\) aussi (mais non pas \(p^2\)) sera un diviseur. Et réciproquement tout nombre dont les facteurs sont des puissances arbitraires de nombres premiers de la forme \(ik\pm 1\) est diviseur de la fonction cyclotomique à l'indice \(k\).}

On peut y ajouter que, si l'ordre de la fonction cyclotomique [c'est-à-dire \(\frac{1}{2}\phi(k)\)] est nommé \(\omega\), et \(N\) un nombre quelconque qui ne divise pas \(k\), il n'y aura aucune valeur ou \(\omega\) valeurs de la variable, incongrues par rapport à \(N\), qui rendront la fonction divisible par \(N\). Mais si \(p\), nombre premier, est un diviseur de \(k\), le nombre des valeurs de la variable qui rendent la fonction divisible par \(p\) sera ou nul ou le quotient de \(k\) par la plus haute puissance qu'il contient de \(p\).

\UnitStart{45}{PAPER 45}{45. Sur la loi de réciprocité dans la théorie des nombres}
\NFolio{S3}{433}\PaperTitle{Sur la loi de réciprocité dans la théorie des nombres}
\SourceLine{\emph{Comptes Rendus}, \textsc{xc}. (1880), pp. 1053--1057, 1104--1106.}
\textsc{Soit} \(\left(\frac{Q}{P}\right)\) le symbole bien connu de Jacobi, généralisation du symbole \(\left(\frac{Q}{p}\right)\) de Legendre. Selon que \(\left(\frac{Q}{P}\right)=+1\) ou \(-1\), je dirai que l'aspect quadratique ou simplement l'aspect de \(Q\) vers \(P\) est positif ou négatif. On accorde que \(Q\) et \(P\) peuvent l'un et l'autre être ou positifs ou négatifs, avec la convention que \(\left(\frac{Q}{-P}\right)=\left(\frac{Q}{P}\right)\) et \(\left(\frac{Q}{1}\right)=1\). Alors il est plus ou moins distinctement reconnu que, \(Q\), \(P\) étant tous les deux nombres impairs et relativement premiers, si \(Q\) et \(P\) ne sont pas tous les deux négatifs, \(\left(\frac{Q}{P}\right)\left(\frac{P}{Q}\right)=1\) quand \(Q\) et \(P\) \emph{ne sont pas}, et \(=-1\) quand \(Q\) et \(P\) \emph{sont}, tous les deux de la forme \(4m+3\).

Mais, si \(Q\) et \(P\) sont tous les deux négatifs, \(\left(\frac{Q}{P}\right)\left(\frac{P}{Q}\right)=-1\) quand \(Q\) et \(P\) \emph{ne sont pas}, et \(=1\) quand \(Q\) et \(P\) \emph{sont}, tous les deux de la forme \(4m+3\).

Servons-nous du mot \emph{reste quaternaire} pour exprimer le reste minimum absolu d'un nombre impair par rapport au module 4. Ce reste sera ou \(+1\) ou \(-1\). Servons-nous aussi, en général, du symbole \(\begin{pmatrix} m \\ n \end{pmatrix}\) ou \(\begin{pmatrix} n \\ m \end{pmatrix}\) pour signifier un nombre qui est \(-1\) quand \(m\) et \(n\) sont tous les deux négatifs et \(+1\) dans le cas contraire. Soient \(a\), \(b\) deux nombres quelconques positifs ou négatifs, impairs et relativement premiers, \(a'\) et \(b'\) leurs restes quaternaires; alors, en vertu des théorèmes précédents, on aura
\[\left(\frac{a}{b}\right)\left(\frac{b}{a}\right)=\begin{pmatrix} a \\ b \end{pmatrix}\begin{pmatrix} a' \\ b' \end{pmatrix},\] \NFolio{S3}{434}formule qui constitue le véritable théorème de réciprocité et suffit à elle-même comme formule universelle de réduction, sans avoir besoin de supplément (\emph{Ergänzung}) aucun.

Je nomme, en général, \emph{chaîne réductive} une suite de chiffres positifs ou négatifs dont le dernier est l'unité positive ou négative et dont chaque terme intermédiaire est un diviseur de la différence de ses deux termes voisins; une telle suite se nomme \emph{chaîne réductive impaire} quand tous les termes sont impairs. Il est évident qu'on peut toujours former une chaîne réductive impaire dont les deux premiers termes sont des nombres impairs donnés, car dès le second terme on peut trouver des termes continuellement décroissants qui rempliront les conditions imposées.

Or je dis que, pour trouver la valeur de \(\left(\frac{b}{a}\right)\), on n'a qu'à former une chaîne réductive impaire commençant avec \(a\), \(b\) et une chaîne auxiliaire dont les termes sont les résidus quaternaires des termes de la première; alors, selon que la somme des nombres des permanences des signes \emph{moins} prises dans une suite et dans l'autre est paire ou impaire, l'\emph{aspect} de \(b\) vers \(a\) sera positif ou négatif.

En voici la preuve. Soient
\[\begin{matrix} a, & b, & c, & d, & \ldots, & h, & k, & l, \\ a', & b', & c', & d', & \ldots, & h', & k', & l', \end{matrix}\]
la première une suite réductive impaire et la seconde une suite auxiliaire formée avec les restes quaternaires de l'autre. Alors on aura
\[\begin{aligned} \left(\frac{b}{a}\right)&=\begin{pmatrix} b \\ a \end{pmatrix}\begin{pmatrix} b' \\ a' \end{pmatrix}\left(\frac{a}{b}\right)=\begin{pmatrix} b \\ a \end{pmatrix}\begin{pmatrix} b' \\ a' \end{pmatrix}\left(\frac{c}{b}\right), \\ \left(\frac{c}{b}\right)&=\begin{pmatrix} c \\ b \end{pmatrix}\begin{pmatrix} c' \\ b' \end{pmatrix}\left(\frac{b}{c}\right)=\begin{pmatrix} c \\ b \end{pmatrix}\begin{pmatrix} c' \\ b' \end{pmatrix}\left(\frac{d}{c}\right), \\ \hdotsfor{2} \\ \left(\frac{k}{h}\right)&=\begin{pmatrix} k \\ h \end{pmatrix}\begin{pmatrix} k' \\ h' \end{pmatrix}\left(\frac{h}{k}\right)=\begin{pmatrix} k \\ h \end{pmatrix}\begin{pmatrix} k' \\ h' \end{pmatrix}\left(\frac{l}{k}\right), \\ \left(\frac{l}{k}\right)&=\begin{pmatrix} l \\ k \end{pmatrix}\begin{pmatrix} l' \\ k' \end{pmatrix}\left(\frac{k}{l}\right)=\begin{pmatrix} l \\ k \end{pmatrix}\begin{pmatrix} l' \\ k' \end{pmatrix}. \end{aligned}\]
Donc
\[\begin{aligned} \left(\frac{b}{a}\right)&=\begin{pmatrix} b \\ a \end{pmatrix}\begin{pmatrix} c \\ b \end{pmatrix}\cdots\begin{pmatrix} k \\ h \end{pmatrix}\begin{pmatrix} l \\ k \end{pmatrix} \\ &\times\begin{pmatrix} b' \\ a' \end{pmatrix}\begin{pmatrix} c' \\ b' \end{pmatrix}\cdots\begin{pmatrix} k' \\ h' \end{pmatrix}\begin{pmatrix} l' \\ k' \end{pmatrix} \\ &=(-1)^{n+n'}, \end{aligned}\]
\(n\) étant le nombre de fois que les successions \(a\), \(b\); \(b\), \(c\); \(\ldots\); \(h\), \(k\); \(k\), \(l\) contiennent deux signes \(-\) et \(n'\) le nombre correspondant pour \(a'\), \(b'\); \(b'\), \(c'\); \(\ldots\); \(h'\), \(k'\); \(k'\), \(l'\); c'est-à-dire l'aspect de \(b\) vers \(a\) sera positif ou négatif, selon que \(n+n'\) (que je nommerai \(\nu\)) est pair ou impair, ce qui était à démontrer.

\NFolio{S3}{435}Je ferai l'application de cette méthode de calculer le symbole \(\left(\frac{b}{a}\right)\) à des exemples tirés du Traité (\emph{Zahlentheorie}) de Lejeune-Dirichlet. Pour trouver \(\left(\frac{195}{1901}\right)\), on forme la chaîne réductive
\[
\]
qui donne la chaîne auxiliaire
\[%
\]

On a donc \(n=1\), \(n'=2\), \(\nu=n+n'=3\); conséquemment \(\left(\frac{195}{1901}\right)=-1\), et, puisque 1901 est nombre premier, 195 est non-résidu quadratique de ce nombre. Pour trouver \(\left(\frac{74}{101}\right)=\left(\frac{-27}{101}\right)\), on obtient les deux chaînes (omettant dans la seconde le chiffre constant 1)
\[%
\]
\(\nu=1+0=1\), et, comme auparavant, 74 est non-résidu au nombre premier 101.

Si \(b>a\), les suites prendront la forme
\[%
\]
et, puisque la somme des permanences négatives dans \(aba\) et \(a'b'a'\) est évidemment 0, 2 ou 4, on peut faire abstraction de ces parties de la chaîne double dans le calcul. Ainsi, par exemple, on aura pour \(\left(\frac{27}{103}\right)\)
\[%
\]

Comme dernier exemple, je trouverai la valeur générale de \(\left(\frac{2}{k}\right)\), c'est-à-dire de \(\left(\frac{2-k}{k}\right)\). Si l'on donne à \(n\Sic{399}\) les valeurs 1, 3, 5, 7, on obtient les chaînes doubles
\[%
\]
et, en général, pour \(n=2i\Sic{400}+1\), 3, 5, 7, on trouvera très facilement que les valeurs des quatre chaînes doubles de signes qui y correspondent seront
\[\begin{gathered} %
, \end{gathered}\] \NFolio{S3}{436}où l'indice supérieur \(i\) signifie que les signes contenus dans les parenthèses doivent être \(i\) fois répétés. Il est à remarquer que dans ces suites répétées de quatre signes il n'arrive jamais que le premier et le dernier signe sont tous les deux négatifs; de sorte qu'on n'obtiendra aucune permanence négative à la jonction de deux de ces suites.

On aura donc la somme des permanences négatives pour ces quatre cas égale à
\[2i, \quad 2i+1, \quad 2i+1, \quad 2i+2,\]
respectivement: de sorte que l'aspect de 2 vers \(8i+1\), 7 est positif et vers \(8i+3\), 5 négatif: résultat qu'on a ainsi déduit avec l'aide de la seule formule de réduction pour les nombres impairs.

Il est digne de remarque que, puisque \(\left(\frac{b}{a}\right)=\left(\frac{b}{-a}\right)\), il s'ensuit que, si, dans une série réductive impaire quelconque et la série de ses restes quaternaires, on change simultanément le signe des termes alternés en commençant avec le premier terme en chacune, la somme des permanences des signes négatifs sera augmentée ou diminuée par un nombre pair.

\ShortRule
Il y a tant d'analogie entre la méthode exposée dans un précédent article et celles qu'on emploie dans les théorèmes de Newton et Fourier sur les racines réelles des équations algébriques, qu'on se sent très porté à soupçonner que le nombre que j'ai nommé \(\nu\) est la limite supérieure à quelque affection de \(a\), \(b\) à laquelle elle reste toujours congrue par rapport au module 2; mais de la nature de cette affection, si toutefois elle existe, je n'ai nulle connaissance.

De même qu'on a trouvé une expression générale pour l'aspect de \(2-k\) vers \(k\), on peut, avec l'aide du théorème de la chaîne, construire, d'une infinité de manières, des fonctions algébriques de \(k\), dont on saura d'avance les aspects des unes vers les autres. Ainsi, pour prendre un exemple très simple, formons la série
\[1, 2, 5, 12, 29, 70, 169, 408, 985, 2378, \ldots,\]
où
\[u_k=2u_{k-1}+u_{k-2}, \quad u_1=2, \quad u_0=1,\]
et conséquemment
\[u_k=2^k+(k-1)2^{k-2}+\frac{(k-1)(k-3)}{1.2}\Sic{401}2^{k-4}+\ldots.\]
On peut se demander l'expression générale pour l'\emph{aspect quadratique} de \(u_{2i-1}\) vers \(u_{2i}\) pour une valeur quelconque de \(i\).

On trouvera sans peine que les suites de signes qui donnent les valeurs de \(\left(\frac{2}{5}\right)\), \(\left(\frac{12}{29}\right)\), \(\left(\frac{70}{169}\right)\), \(\left(\frac{408}{985}\right)\) sont
\[\begin{gathered} \begin{matrix} + & - & - \\ + & + & - \end{matrix}; \quad \begin{matrix} + & - & - & + & + \\ + & - & - & - & + \end{matrix}; \quad \begin{matrix} + & - & - & + & + & - & - \\ + & + & - & + & + & + & - \end{matrix}, \\ \begin{matrix} + & - & - & + & + & - & - & + & + \\ + & - & - & - & + & - & - & - & + \end{matrix}; \end{gathered}\] \NFolio{S3}{437}et, en général, que \(\left(\frac{u_{4i+1}}{u_{4i+2}}\right)\) donne naissance à la chaîne double
\[\begin{pmatrix} + & - & - \\ + & + & - \end{pmatrix}\begin{pmatrix} + & + & - & - \\ + & + & + & - \end{pmatrix}^i\]
et \(\left(\frac{u_{4i-1}}{u_{4i}}\right)\) à
\[\begin{pmatrix} + \\ + \end{pmatrix}\begin{pmatrix} - & - & + & + \\ - & - & - & + \end{pmatrix}^i.\]
Dans le premier cas, \(\nu\) est égal à \(i+1\), et dans le second à \(3i\); ainsi les valeurs successives de \(\nu\) étant 1, 3, 2, 6, 3, 9, 4, 12, 5, \(\ldots\), l'aspect de \(u_{8j+1}\) à \(u_{8j+2}\) et de \(u_{8j+3}\) à \(u_{8j+4}\) est positif, mais de \(u_{8j+5}\) à \(u_{8j+6}\) et de \(u_{8j+7}\) à \(u_{8j+8}\) négatif\Sic{402}.

Dans le \emph{Zahlentheorie} de Lejeune-Dirichlet, rédigé par M. Dedekind (\(3^{\text{e}}\) édition, p. 110; Braunschweig, 1879), on rencontre cette phrase: “Es zeigt sich nun, dass die damals nothwendige Zerlegung in Primzahlfactoren (abgesehen von dem Factor 2) ganz überflüssig geworden.” Ce qui précède ici rend évident (il me semble) que cette exclusion du nombre 2 (due probablement à quelque mésintelligence de la part des auditeurs de l'illustre Dirichlet) est elle-même (\emph{überflüssig}) superflue.

Je profite de cette occasion pour corriger la liste que j'ai donnée dans une Note précédente des nombres qu'on démontre, par le moyen des diviseurs de \(x^3-3x+1\), être indécomposables dans une somme de cubes rationnels. Dans cette liste, \(9pq\), \(9p_1p_2^2\), \(9q_1q_2^2\), \(9p^2q^2\) étaient insérés par erreur; la démonstration, en un seul coup, de l'irrésolubilité des seize formes générales qui restent a paru dans le dernier fascicule de l'\emph{American Journal of Mathematics.}

\emph{Post-scriptum.}---Dans les exemples très nombreux que j'ai calculés de l'application de mon algorithme pour déterminer l'aspect de \(Q\) vers \(P\), j'ai toujours trouvé que la \emph{différence} \(\delta\) de \(n\) et \(n'\) (les nombres de permanences négatives dans les deux suites), prise positivement, est une \emph{limite inférieure} au nombre de cas où \(q\) est non-résidu de \(p\) (\(q\) étant un facteur premier quelconque de \(Q\) et \(p\) de \(P\)).

Si cette remarque est démontrée de validité universelle, elle fournira un moyen de mettre à l'épreuve, d'une infinité de manières, si un nombre donné \(P\) est un nombre premier. Car, en combinant \(P\) avec un nombre premier arbitraire \(Q\), si \(\delta\) est plus grand que 1, \(P\), devant contenir au moins \(\delta\) facteurs auxquels \(Q\) est non-résidu, sera nécessairement un nombre composé. Au contraire, quand \(P\) est nombre premier, \(\delta\) sera toujours ou 0 ou 1, selon la valeur de \(Q\), ce qui constituerait un théorème nouveau sur le symbole \(\left(\frac{q}{p}\right)\) de Legendre.

\UnitStart{46}{PAPER 46}{46. Sur les équations à 3 et à 4 périodes des racines de l'unité}
\NFolio{S3}{438}\PaperTitle{Sur les équations à 3 et à 4 périodes des racines de l'unité}
\SourceLine{\emph{Compte Rendu de la\Sic{403} Association Française} (1880), \emph{Reims}, pp. 96--98.}
\textsc{Désignons} par \(p\) l'ordre des racines de l'unité,

,, ,, \(e\) le nombre des périodes,

,, ,, \(\eta_0\), \(\eta_1\), \(\eta_2\), \(\ldots\), \(\eta_{e-1}\), les périodes elles-mêmes;

,, ,, \(\omega_0\), \(\omega_1\), \(\omega_2\), \(\ldots\), \(\omega_{e-1}\) les périodes que j'appelle affectées et définies par l'équation \(\omega=e\eta+1\).

\Head{§ 1.}
I. On prouve facilement que l'on a
\[\Sigma\eta^i\equiv\left(\frac{p-1}{e}\right)^{e-1}\Sic{404}(\text{mod. }p),\]
\(i\) étant un nombre entier quelconque.

II. On en conclut
\[\Sigma\omega=0,\]
et aussi
\[\Sigma\omega^i\equiv 0(\text{mod. }p).\]

III. On démontre facilement que
\[\begin{aligned} \Sic{405}\Sigma\omega_0\omega_1=\frac{1}{2}\Sigma\omega^2&=-\frac{e}{2}p,\text{ lorsque }\frac{p-1}{2}\Sic{406}\text{ est impair;} \\ &=\frac{e^2-e}{2}p,\text{ lorsque }\frac{p-1}{2}\Sic{407}\text{ est pair.} \end{aligned}\]

IV. Enfin, on démontre encore les relations
\[\begin{aligned} 3\Sigma\omega_0\omega_1\omega_2=\Sigma\omega^3&\equiv 3(\text{mod. }9),\text{ pour }e=3; \\ 3\Sigma\omega_0\omega_1\omega_2&\equiv 8(\text{mod. }24\Sic{408}),\text{ pour }e=4. \end{aligned}\]

\Head{§ 2.}
Si une fonction rationnelle et entière des périodes ne change pas de valeur par une substitution circulaire, on sait que cette fonction est nécessairement un nombre réel. Il est également vrai et on démontre facilement que si une telle fonction change de signe, mais conserve sa valeur absolue par une substitution circulaire, elle est un multiple entier de \(\surd p\) ou de \(\surd(-p)\), selon que \(\frac{p-1}{e}\) est pair ou impair.

\NFolio{S3}{439}Ainsi par exemple, le produit des différences des périodes est un nombre entier lorsque \(e\) est impair, et un multiple entier de \(\surd(\pm p)\) lorsque \(e\) est pair. De même, dans le cas de 4 périodes, le produit \((\eta_0-\eta_2)(\eta_1-\eta_3)\) est un multiple de \(\surd p\).

\Head{§ 3.}
La forme de l'équation à 3 périodes affectées en vertu de (II) et de (III) sera
\[\omega^3-3p\Sic{409}-Ap=0\]
dont le discriminant est \(4A^2p^2-p^3\Sic{410}\); donc, en vertu de § 2,
\[\frac{p^3-4A^2p^2}{27}\Sic{411}=M^2=B^2p^2;\]
donc \(4p=A^2+27B^2\); ainsi \(A^2\) est déterminé. De plus, \(3Ap\) en vertu de (III\Sic{412}) sera congru à 3 (mod. 9), c'est-à-dire \(Ap\), et conséquemment \(A\) sera congru à \(+1\) (mod. 3): donc \(A\) est parfaitement déterminé.

V. Pour \(e=4\) on voit facilement que les équations dont \(\omega_0\), \(\omega_2\), \(\omega_1\), \(\omega_3\) sont les racines seront de la forme
\[\begin{aligned} \omega^2-2\surd(p)\omega+Ap-B\surd p=0, \\ \omega^2+2\surd(p)\omega+Ap+B\surd p=0, \end{aligned}\]
où \(A\) et \(B\) seront des nombres entiers, et en vertu du § 2 on aura
\[\{(A-1)p+B\surd p\}\{(A-1)p-B\surd p\},\]
c'est-à-dire
\[(A-1)^2p^2-pB^2=m^2p.\]
Selon que \(\frac{p-1}{2}\Sic{413}\) est pair ou impair
\[2A=-\frac{e}{2}=-2\text{ ou }\frac{e^2-e}{2}=6;\]
ainsi dans l'un et l'autre cas \((A-1)^2=4\), c'est-à-dire \(4p=B^2+m^2\), de sorte que si \(p=f^2+g^2\), \(B=2f\) et \(m=2g\). Donc, pour les deux cas respectivement, l'équation aux périodes affectées sera
\[(\omega^2-p)^2-4p(\omega+2f\Sic{414})^2=0, \quad (\omega^2+3p)^2-4p(\omega+2f\Sic{415})^2=0,\]
et avec l'aide de (IV) on trouve facilement que \(f\equiv-1\) (mod. 4), de sorte qu'en mettant \(p=f^2+g^2\) on sait que \(f\) doit être impair et congru à 1\Sic{416} (mod. 4). Donc, les équations sont parfaitement déterminées.

Ces formules s'accordent, comme il est nécessaire, avec les résultats connus depuis longtemps, mais qu'on n'obtient par les méthodes de Gauss et de Jacobi qu'avec des calculs pénibles, pour ainsi dire fortuits, ou des raisonnements un peu détournés.

\UnitStart{49}{PAPER 49}{49. Sur l'entrelacement d'une fonction par rapport à une autre}
\NFolio{S3}{449}\PaperTitle{Sur l'entrelacement d'une fonction par rapport à une autre}
\SourceLine{\emph{Crelle's Journal für die reine und angewandte Mathematik}, \textsc{lxxxviii}. (1880), pp. 1--3.}
\textsc{Soient} \(f(\lambda)\) et \(\phi(\lambda)\) deux fonctions rationnelles et entières de \(\lambda\). Désignons par \(\lambda = A\) les racines réelles de l'équation \(f(\lambda) = 0\) et par \(\lambda = B\) les racines réelles de l'équation \(\phi(\lambda) = 0\), et concevons que ces racines soient représentées par des points situés sur l'axe réel du plan. Les racines \(A\) et les racines \(B\) se suivront sur cet axe d'une manière quelconque. Supposons que toutes les fois qu'un nombre pair de points \(A\) forment une suite non interrompue par des points \(B\) on supprime ces points \(A\), et que toutes les fois qu'un nombre pair de points \(B\) forme une suite non interrompue par des points \(A\) on supprime ces points \(B\), de sorte qu'à la fin de ces suppressions on arrive à une suite alternative de points \(A\) et de points \(B\), c. à d. à une suite finale dans laquelle on ne trouve ni un \(A\) suivi d'un \(A\), ni un \(B\) suivi d'un \(B\). Cela posé, le nombre des points \(A\) qui restent dans la suite finale sera ce que l'on peut nommer l'indice de l'entrelacement effectif des racines de l'équation \(f = 0\) par rapport aux racines de l'équation \(\phi = 0\), mais que pour plus de brièveté je nommerai plutôt \emph{l'entrelacement de \(f\) par \(\phi\)}\Fn{De même que je viens de définir l'entrelacement total de \(f\) par \(\phi\), de même on pourra définir l'entrelacement de \(f\) par \(\phi\) entre les deux limites \(p\) et \(q\) en se bornant aux racines réelles \(A\) et \(B\) situées entre les deux limites \(\lambda = p\) et \(\lambda = q\).}.

Construisons la courbe \(y = f(x)\) et la courbe \(y = \phi(x)\) et supposons que chacune de ces courbes soit représentée par un fil flexible infiniment mince et fixé en deux points assez éloignés de l'axe des \(x\). Désignons les deux courbes par \(f\) et par \(\phi\), et supposons que dans les points de rencontre des deux courbes situés au nord de l'axe des \(x\) la courbe \(f\) passe au-dessus de la courbe \(\phi\), qu'au contraire dans les points de rencontre situés au midi de l'axe des \(x\) la courbe \(\phi\) passe au-dessus de la courbe \(f\). Cela posé, si deux points de rencontre consécutifs se trouvent tous les deux du même côté de l'axe des \(x\), ils ne contribuent point au nombre que je viens de nommer l'entrelacement de \(f\) par \(\phi\), et l'on peut ôter ces deux points par une flexion convenable de l'une des deux courbes. Cette construction donne donc une signification géométrique et intuitive au nombre que j'ai défini comme l'entrelacement de \(f\) par \(\phi\). En effet, si \(f\) est d'ordre pair ou si \(f\) et \(\phi\) sont tous les deux d'ordre \NFolio{S3}{450}impair, ce nombre est en même temps le nombre des intersections permanentes des deux courbes \(f\) et \(\phi\). Si \(f\) est d'ordre impair et \(\phi\) d'ordre pair, il faut selon les circonstances augmenter ou diminuer d'une unité le nombre des intersections permanentes des deux courbes pour obtenir le nombre analytique défini comme l'entrelacement de \(f\) par \(\phi\), ce que j'exposerai plus amplement dans la suite.

Pour donner plus de précision à la construction expliquée ci-dessus on peut faire l'hypothèse que dans toute l'étendue de l'axe des \(x\) les deux parties du plan des \(xy\) soient séparées par une fente (désignée dorénavant sous le nom de fente de \(X\)), que des fils flexibles ou rubans représentant les courbes \(f\) et \(\phi\) soient assujettis à passer par cette fente toutes les fois qu'ils traversent l'axe des \(x\) et que le fil ou ruban \(\phi\) soit collé aux deux faces du plan des \(xy\). De cette hypothèse on tire comme conséquence que \(f\) se trouve au-dessus de \(\phi\) pour des \(y\) positifs et au-dessous de \(\phi\) pour des \(y\) négatifs comme on a supposé antérieurement.

Dans le cas où la fonction \(f\) est d'ordre impair et où la fonction \(\phi\) est d'ordre pair on a déjà avancé que le nombre des intersections permanentes diffère d'une unité positive ou négative de l'entrelacement de \(f\) par \(\phi\). Pour décider de cette ambiguïté, changeons d'abord, s'il est nécessaire, les signes des fonctions \(f\) et \(\phi\), ce qui est permis dans cette recherche, de sorte qu'après le changement de signe dans l'une comme dans l'autre des deux fonctions la plus haute puissance de \(x\) se trouve multipliée par un coefficient positif. Poursuivons le cours des deux courbes \(f\) et \(\phi\) en marchant du côté positif de l'axe des \(x\) vers le côté négatif et désignons sous le nom de nœud (knot en anglais) les intersections permanentes des deux courbes en nous rappelant que le nombre total de toutes leurs intersections est pair. Cela posé, si le premier nœud précède le premier passage des deux courbes par la fente de \(X\) ou, ce qui est la même chose, si le dernier nœud suit le dernier passage, le nombre des nœuds \emph{diminué} d'une unité est égal à l'entrelacement de \(f\) par \(\phi\), dans le cas contraire le nombre des nœuds \emph{augmenté} d'une unité est égal à l'entrelacement de \(f\) par \(\phi\). Il y a un criterium (physique) auquel on peut réduire la distinction des deux cas dont il s'agit. Imaginons que l'on réunit le bout positif de \(f\) (ruban libre) au même bout de \(\phi\) (ruban collé au plan). De cette manière on formera une aire (loop) comprise entre les parties extrêmes positives des deux courbes. Dans le premier cas discuté ci-dessus ce loop est transitoire et peut être supprimé par une déformation convenable de \(f\). Dans le cas contraire il est impossible de supprimer le loop sans rupture des rubans réunis. Cela posé, l'entrelacement analytique de \(f\) par \(\phi\) est égal au nombre des nœuds qui se trouvent dans les deux rubans réunis, si l'on fait la convention de ne compter du tout le loop quand il est transitoire, mais de le compter comme équivalent à deux nœuds quand il est permanent.

\UnitStart{50}{PAPER 50}{50. Preuve instantanée d'après la méthode de Fourier, de la réalité des racines de l'équation séculaire}
\NFolio{S3}{451}\PaperTitle{Preuve instantanée d'après la méthode de Fourier, de la réalité des racines de l'équation séculaire}
\SourceLine{\emph{Crelle's Journal für die reine und angewandte Mathematik}, \textsc{lxxxviii}. (1880), pp. 4, 5.}
\textsc{Soit} \(M\) un carré de termes dont le déterminant est \(\Delta\), \(m\) un carré mineur quelconque de \(M\) composé des éléments
\[\begin{matrix} \lambda, & \lambda_{1,2} & \ldots & \lambda_{1,\epsilon}, \\ \mu_{2,1}, & \mu & \ldots & \mu_{2,\epsilon}, \\ \hdotsfor{4} \\ \rho_{\epsilon,1} & \rho_{\epsilon,2} & \ldots & \rho, \end{matrix}\]
et considérons les coefficients différentiels de \(\Delta\) pris par rapport à chacun des \(\epsilon^2\) éléments qui se trouvent dans le carré écrit ci-dessus; d'après un théorème connu on sait que le déterminant de l'ordre \(\epsilon\), formé de tous ces coefficients différentiels, est égal à
\[\Delta^{\epsilon-1} \frac{d^{\epsilon}\Delta}{d\lambda d\mu \ldots d\rho}.\]

Soient \(\lambda\), \(\mu\), \(\ldots\) \(\rho\) des éléments qui se trouvent dans la diagonale de \(M\), et supposons que \(M\) soit symétrique par rapport à cette diagonale, faisons de plus \(\epsilon = 2\), le théorème énoncé ci-dessus se change en la formule élémentaire
\[\Delta \frac{d^2\Delta}{d\lambda d\mu} = \frac{d\Delta}{d\lambda} \frac{d\Delta}{d\mu} - \left(\frac{d\Delta}{d\lambda_{1,2}}\right)^2,\]
où le carré qui forme le dernier terme de la seconde partie de l'equation\Sic{422} est écrit au lieu du produit des deux expressions \(\frac{d\Delta}{d\lambda_{1,2}}\), \(\frac{d\Delta}{d\mu_{2,1}}\) devenues égales en vertu de la symétrie des éléments compris dans \(M\).

De cette équation on tire les deux conclusions suivantes:

(\(\theta\)) Quand \(\Delta = 0\), \(\frac{d\Delta}{d\lambda}\) et \(\frac{d\Delta}{d\mu}\) ont le même signe.

(\(\phi\)) Quand \(\frac{d\Delta}{d\lambda} = 0\), \(\Delta\) et \(\frac{d^2\Delta}{d\lambda d\mu}\) ont des signes contraires.

Supposons à présent que \(\alpha\), \(\beta\), \(\ldots\) \(\rho\) soient tous les éléments compris dans la diagonale de \(M\), que \(\alpha\), \(\beta\), \(\ldots\) \(\rho\) soient remplacés par \(\alpha + x\), \(\beta + x\), \(\ldots\) \(\rho + x\) \NFolio{S3}{452}et que \(D\) soit la valeur correspondante du déterminant \(\Delta\). Cela posé, si \(r\) est une valeur de \(x\) pour laquelle \(D = 0\), toutes les expressions \(\frac{dD}{d\alpha}\), \(\frac{dD}{d\beta}\), \(\ldots\) \(\frac{dD}{d\rho}\) et par conséquent \(\frac{dD}{dx} = \frac{dD}{d\alpha} + \frac{dD}{d\beta} + \ldots + \frac{dD}{d\rho}\) auront le même signe en vertu de (\(\theta\)).

Soit de plus \(h\) une quantité positive infiniment petite, la valeur de \(D\) pour \(x = r + h\) aura le même signe que \(\frac{dD}{d\alpha}\) et la valeur de \(D\) pour \(x = r - h\) aura le signe contraire. Formons la suite
\[D, \quad \frac{dD}{d\alpha}, \quad \frac{d^2D}{d\beta d\alpha}, \quad \ldots \quad \frac{d^nD}{d\rho \ldots d\beta d\alpha},\]
\(n\) désignant l'ordre du déterminant \(D\), et faisons croître la variable \(x\) depuis une limite inférieure quelconque en la faisant passer par toutes les valeurs successives jusqu'à une limite supérieure quelconque. Toutes les fois que \(x\) passe par la valeur d'une racine \(r\) de \(D = 0\), il y aura après le passage une permanence de signe de plus dans la suite écrite ci-dessus qu'il n'y en avait avant; si au contraire \(x\) passe par une valeur pour laquelle \(D\) ne s'évanouit point, il y aura avant et après le passage le même nombre de permanences. En effet prenons dans la suite dont il s'agit trois termes consécutifs quelconques, p. e.
\[\frac{d^2D}{d\beta d\alpha}, \quad \frac{d^3D}{d\gamma d\beta d\alpha}, \quad \frac{d^4D}{d\delta d\gamma d\beta d\alpha},\]
et soit
\[D' = \frac{d^2D}{d\beta d\alpha};\]
en vertu de (\(\phi\)) les deux expressions \(D'\) et \(\frac{d^2D'}{d\delta d\gamma}\) auront des signes contraires quand \(\frac{\partial D'}{\partial\gamma}\) s'évanouit. Mais les deux premiers termes présenteront, comme l'on a vu ci-dessus, une variation de signe avant le passage d'une racine de l'equation\Sic{423} \(D = 0\) et une permanence après ce passage. Conséquemment la série dont il s'agit gagnera depuis la limite inférieure jusqu'à la limite supérieure autant de permanences de signes qu'il y a entre ces limites de racines de l'équation \(D = 0\).

Soit \(-\infty\) la limite inférieure, \(+\infty\) la limite supérieure de la variable \(x\), \(n\) sera le nombre des permanences que la série dont il s'agit aura gagné, donc les racines de l'équation \(D = 0\) sont toutes réelles, ce qu'il fallait démontrer.

\emph{Post-scriptum.} Je dois remarquer que la preuve donnée par M. Salmon (\emph{Lessons on Higher Algebra}, \(3^{\text{me}}\) édition p. 43), que je n'avais pas remarquée précédemment, est encore plus simple que celle donnée en haut, cependant elle est tant soit peu moins directe: dans cette autre preuve on ne fait usage que de la conclusion (\(\phi\)).

\UnitStart{51}{PAPER 51}{51. Sur un déterminant symétrique qui comprend comme cas particulier la première partie de l'équation séculaire}
\NFolio{S3}{453}\PaperTitle{Sur un déterminant symétrique qui comprend comme cas particulier la première partie de l'équation séculaire}
\SourceLine{\emph{Crelle's Journal für die reine und angewandte Mathematik}, \textsc{lxxxviii}. (1880), pp. 6--9.}
\textsc{La} théorie de l'équation séculaire s'étend aisément à un déterminant symétrique beaucoup plus général. Dans le théorème de Sturm ou dans le théorème plus complet sur les intercalations que j'ai donné dans mon mémoire “Sur les rapports syzygétiques, etc.”, inséré aux \emph{Philosophical Transactions}, on considère une suite de fonctions telles que trois fonctions consécutives quelconques \(P\), \(Q\), \(R\) soient liées par l'équation
\[P = Q'Q - R.\]

Dans le cas présent je m'occuperai de même d'une suite de fonctions telles qu'entre trois fonctions consécutives quelconques \(P\), \(Q\), \(R\) on ait l'équation
\[PR = Q'Q - Q''^2,\]
équation qui présente avec la première cette circonstance commune que pour \(Q = 0\) le produit \(PR\) est négatif.

Soit \(D\) un déterminant symétrique quelconque dont les éléments sont des fonctions rationnelles et entières de \(\lambda\), et désignons par \(a\), \(b\), \(c\), \(\ldots\) \(l\) les termes constants, c. à d. indépendants de \(\lambda\), des éléments situés dans la diagonale de symétrie et rangés dans un ordre quelconque. Formons, comme je l'ai fait dans la preuve instantanée, la suite
\[D, \quad \delta_a D, \quad \delta_b \delta_a D, \quad \ldots \quad \delta_l \delta_k \ldots \delta_a D\]
et soient \(p\), \(q\), \(r\) trois quantités consécutives prises dans la série \(a\), \(b\), \(\ldots\) \(k\), \(l\); cela posé, on aura
\[(\delta_r \delta_q \delta_p \ldots \delta_a) D . (\delta_p \ldots \delta_a) D = (\delta_r \delta_p \ldots \delta_a) D . (\delta_q \delta_p \ldots \delta_a) D - M^2,\]
\(M\) étant une fonction entière de \(\lambda\). La loi du signe contraire de deux termes, voisins d'un terme qui s'évanouit, de la suite considérée ci-dessus ne subit donc aucun changement.

\NFolio{S3}{454}La méthode dont on s'est servi dans la preuve instantanée conduit par conséquent à ce résultat que l'entrelacement de \(D\) par \(\delta_a D\) entre des limites quelconques \(p\) et \(q\) est égal à la valeur numérique absolue de la différence entre le nombre des permanences de signe que présente la suite considérée ci-dessus pour les deux valeurs \(\lambda = p\) et \(\lambda = q\).

Je dis de plus que l'entrelacement de \(D\) par \(\delta_a D\) est égal à l'entrelacement de \(D\) par \(\delta_b D\), \(a\) et \(b\) étant deux quelconques des quantités \(a\), \(b\), \(\ldots\) \(l\).

En effet le premier de ces deux nombres dépend uniquement du rapport des signes de \(D\) et de \(\delta_a D\) dans le voisinage des valeurs de \(\lambda\) pour lesquelles \(D\) s'évanouit, et pour le second de ces deux nombres on n'a qu'à substituer \(\delta_b D\) au lieu de \(\delta_a D\). Mais on sait que le produit \(\delta_a D . \delta_b D\) excède le produit \(D . (\delta_a \delta_b) D\) d'un carré positif. Les deux quantités \(\delta_a D\) et \(\delta_b D\) sont donc du même signe dans le voisinage des valeurs de \(\lambda\) pour lesquelles \(D = 0\), ce qui prouve l'assertion qu'il s'agissait de démontrer.

En se bornant pour plus de simplicité au cas des entrelacements absolus, c. à d. au cas où \(-\infty\) et \(+\infty\) sont les limites de \(\lambda\), on en tire le théorème suivant:

Soient
\[\theta, \quad \theta_1, \quad \theta_2, \quad \ldots \quad \theta_n\]
les degrés et
\[\mu, \quad \mu_1, \quad \mu_2, \quad \ldots \quad \mu_n\]
les coefficients des plus hautes puissances de \(\lambda\) dans
\[D, \quad \delta_a D, \quad (\delta_b \delta_a) D, \quad \ldots \quad (\delta_l \ldots \delta_b \delta_a) D;\]
cela posé, l'entrelacement de \(D\) par une quelconque des quantités \(\delta_a D\), \(\delta_b D\), \(\ldots\) \(\delta_l D\) est la valeur numérique de la différence entre le nombre des permanences de signes que présentent les deux suites
\[\begin{matrix} \mu, & \mu_1, & \mu_2, & \ldots & \mu_n \\ (-1)^{\theta} \mu, & (-1)^{\theta_1} \mu_1, & (-1)^{\theta_2} \mu_2, & \ldots & (-1)^{\theta_n} \mu_n. \end{matrix}\]

Considérons le cas particulier dans lequel les éléments du déterminant \(D\) sont des fonctions linéaires de \(\lambda\). Supposons de plus que tous les coefficients \(\mu\), \(\mu_1\), \(\mu_2\), \(\ldots\) \(\mu_n\) ont le signe positif. Dans ce cas l'entrelacement de \(D\) par l'une\Sic{424} quelconque des déterminants dérivés \(\delta_a D\), \(\delta_b D\), \(\ldots\) \(\delta_l D\) est égal à \(n\), et par conséquent toutes les racines de l'équation \(D = 0\) sont réelles, résultat que l'on verifie\Sic{425} aisément.

En effet, soit \(D_1\) le déterminant formé des parties constantes des éléments de \(D\) ou, ce qui est la même chose, la valeur de \(D\) pour \(\lambda = 0\), soit de plus \(\Delta\) le déterminant formé des coefficients de \(\lambda\) des éléments de \(D\) ou, ce qui est la même chose, le coefficient de \(\lambda^n\) dans le développement de \(D\); cela posé, \(D\) peut être regardé comme l'invariant de la forme quadratique à \(n\) variables \(\Phi + \lambda\Omega\), \(\Phi\) et \(\Omega\) étant des formes quadratiques dont les invariants sont \(D_1\) et \(\Delta\). Représentons d'une manière symbolique par
\[(\alpha x + \beta y + \gamma z + \ldots + \lambda u)^2\] \NFolio{S3}{455}la forme quadratique \(\Omega\), et par
\[\alpha, \beta, \gamma, \ldots \lambda \divideontimes p, q, r, \ldots t\]
le déterminant
\[\begin{vmatrix} \alpha p, & \alpha q, & \alpha r, & \ldots & \alpha t \\ \beta p, & \beta q, & \beta r, & \ldots & \beta t \\ \gamma p, & \gamma q, & \gamma r, & \ldots & \gamma t \\ \vdots & \vdots & \vdots & & \vdots \\ \lambda p, & \lambda q, & \lambda r, & \ldots & \lambda t \end{vmatrix};\]
posons de plus
\[\begin{array}{rrrrrrr} \xi = & \alpha \divideontimes ( & \alpha x + & \beta y + & \gamma z + & \ldots + & \lambda u) \\ \eta = & \alpha\beta \divideontimes ( & & \alpha\beta y + & \alpha\gamma z + & \ldots + & \alpha\lambda u) \\ \zeta = & \alpha\beta\gamma \divideontimes ( & & & \alpha\beta\gamma z + & \ldots + & \alpha\beta\lambda u) \\ \vdots & & & & & & \\ \upsilon = & \alpha\beta\gamma \ldots \lambda \divideontimes ( & & & & & \alpha\beta\gamma \ldots \lambda u) \end{array}\]
et enfin
\[\frac{1}{A} = \alpha^2, \quad \frac{1}{B} = \alpha^2 (\alpha, \beta)^2,\]
\[\frac{1}{C} = (\alpha, \beta)^2 (\alpha, \beta, \gamma)^2, \ldots \frac{1}{L} = (\alpha, \beta, \ldots \kappa)^2 . (\alpha, \beta, \ldots \kappa, \lambda)^2,\]
où la notation \((\alpha, \beta, \ldots \lambda)^2\) désigne le déterminant
\[\alpha, \beta, \ldots \lambda \divideontimes \alpha, \beta, \ldots \lambda;\]
cela posé, on aura
\[\Omega = A\xi^2 + B\eta^2 + \ldots + L\upsilon^2.\]
Les expressions désignées d'une manière symbolique par
\[\alpha^2, \quad (\alpha, \beta)^2, \quad (\alpha, \beta, \gamma)^2, \quad \ldots \quad (\alpha, \beta, \gamma, \ldots \lambda)^2\]
étant identiques aux quantités désignées antérieurement par
\[\mu_n, \quad \mu_{n-1}, \quad \mu_{n-2}, \quad \ldots \quad \mu,\]
il est aisé de voir que l'invariant de \(\Phi + \lambda\Omega\) est, à un facteur numérique près, égal à l'invariant de \(\Phi_1 + \lambda\Omega_1\), \(\Phi_1\) représentant une fonction quadratique de fonctions linéaires à coefficients réels de \(x\), \(y\), \(z\), \(\ldots\) \(u\) et \(\Omega_1\) une somme de carrés de ces mêmes fonctions linéaires.

En admettant les hypothèses faites ci-dessus on retombe donc sur le cas de l'équation séculaire.

Je me suis servi dans les calculs précédents de la notation \(\divideontimes\) pour représenter une multiplication symbolique entre \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) \(\lambda\); \(\alpha'\), \(\beta'\), \(\gamma'\), \(\ldots\) \(\lambda'\), tandis que je préfère garder le signe simple \(\times\) pour représenter l'espèce d'opération disjonctive dont on se sert dans la théorie ordinaire de la multiplication des déterminants et qui donne naissance aux produits
\[(\alpha\alpha', \beta\beta', \gamma\gamma', \ldots \lambda\lambda').\]

\UnitStart{52}{PAPER 52}{52. Sur les déterminants composés}
\NFolio{S3}{456}\PaperTitle{Sur les déterminants composés}
\SourceLine{\emph{Crelle's Journal für die reine und angewandte Mathematik}, \textsc{lxxxviii}. (1880), pp. 49--67.}
\textsc{Dans} l'article qui va suivre je m'occuperai de la théorie des déterminants composés, regardée sous un point de vue très général. Comme on sait, les déterminants composés sont des déterminants dont les éléments sont eux-mêmes des déterminants puisés dans la même matrice ou, ce qui est la même chose\Fn{Autant que la matrice est quadratique et non rectangulaire.}, des sous-déterminants ou déterminants-mineurs d'un même déterminant primitif.

Servons-nous en premier lieu de la notation ombrale ordinaire pour représenter un déterminant simple---dans cette notation \emph{une ligne double} c. à d. une paire de lignes de \(n\) ombres
\[\begin{matrix} a_1 a_2 \ldots a_n \\ \alpha_1 \alpha_2 \ldots \alpha_n \end{matrix}\]
servira à représenter un déterminant du \(n^{\text{me}}\) ordre. On peut aussi se servir avantageusement de la notation
\[a_1 a_2 \ldots a_n \Refmark \alpha_1 \alpha_2 \ldots \alpha_n\]
pour représenter la même chose.

Un système de \(n\) quantités \(a\) étant donné, on se sert ordinairement de la notation
\[\Sigma a_1; \quad \Sigma a_1 a_2; \quad \ldots\]
pour signifier
\[a_1 + a_2 + \ldots + a_n; \quad a_1 a_2 + a_1 a_3 + \ldots + a_{n-1} a_n; \ldots\]
En changeant un peu cette notation, les expressions
\[\Sigma a_1, \quad \Sigma a_1 a_2, \quad \ldots\]
seront employées pour représenter l'ensemble des termes
\[(a_1, a_2, \ldots a_n), \quad (a_1 a_2, a_1 a_3, \ldots a_{n-1} a_n), \ldots\]
au lieu de leur somme.

\NFolio{S3}{457}Un déterminant composé qui se rapporte à une seule ligne double
\[\begin{matrix} a_1 a_2 \ldots a_n \\ \alpha_1 \alpha_2 \ldots \alpha_n \end{matrix}\]
sera représenté par la notation:
\[\Sigma a_1 a_2 \ldots a_i, \Refmark \Sigma \alpha_1 \alpha_2 \ldots \alpha_i.\]
Soit p. e. \(n = 4\), la notation
\[\Sigma a_1 a_2 a_3, \Refmark \Sigma \alpha_1 \alpha_2 \alpha_3,\]
signifiera le déterminant composé
\[\begin{matrix} a_1 a_2 a_3 & a_1 a_2 a_4 & a_1 a_3 a_4 & a_2 a_3 a_4 \\ \alpha_1 \alpha_2 \alpha_3 & \alpha_1 \alpha_2 \alpha_3 & \alpha_1 \alpha_2 \alpha_3 & \alpha_1 \alpha_2 \alpha_3 \\ a_1 a_2 a_3 & a_1 a_2 a_4 & a_1 a_3 a_4 & a_2 a_3 a_4 \\ \alpha_1 \alpha_2 \alpha_4 & \alpha_1 \alpha_2 \alpha_4 & \alpha_1 \alpha_2 \alpha_4 & \alpha_1 \alpha_2 \alpha_4 \\ a_1 a_2 a_3 & a_1 a_2 a_4 & a_1 a_3 a_4 & a_2 a_3 a_4 \\ \alpha_1 \alpha_3 \alpha_4 & \alpha_1 \alpha_3 \alpha_4 & \alpha_1 \alpha_3 \alpha_4 & \alpha_1 \alpha_3 \alpha_4 \\ a_1 a_2 a_3 & a_1 a_2 a_4 & a_1 a_3 a_4 & a_2 a_3 a_4 \\ \alpha_2 \alpha_3 \alpha_4 & \alpha_2 \alpha_3 \alpha_4 & \alpha_2 \alpha_3 \alpha_4 & \alpha_2 \alpha_3 \alpha_4. \end{matrix}\]
Ce déterminant est du \(4^{\text{me}}\) ordre par rapport aux lignes doubles qui forment ses éléments et qui sont elles-mêmes des déterminants simples du \(3^{\text{me}}\) ordre. La notation
\[\Sigma a_1 a_2, \Refmark \Sigma \alpha_1 \alpha_2,\]
signifiera de même un déterminant du \(4^{\text{me}}\Sic{426}\) ordre dont les éléments sont des déterminants simples du \(2^{\text{me}}\) ordre. Enfin la notation
\[\Sigma a_1, \Refmark \Sigma \alpha_1,\]
signifiera le déterminant
\[\begin{matrix} a_1 & a_2 & a_3 & a_4 \\ \alpha_1 & \alpha_1 & \alpha_1 & \alpha_1 \\ a_1 & a_2 & a_3 & a_4 \\ \alpha_2 & \alpha_2 & \alpha_2 & \alpha_2 \\ a_1 & a_2 & a_3 & a_4 \\ \alpha_3 & \alpha_3 & \alpha_3 & \alpha_3 \\ a_1 & a_2 & a_3 & a_4 \\ \alpha_4 & \alpha_4 & \alpha_4 & \alpha_4. \end{matrix}\]
La dernière notation étant équivalente à
\[a_1, a_2, a_3, a_4 \Refmark \alpha_1, \alpha_2, \alpha_3, \alpha_4\]
représente le même déterminant que l'on écrit plus simplement sous la forme
\[a_1 a_2 a_3 a_4 \Refmark \alpha_1 \alpha_2 \alpha_3 \alpha_4.\]

\NFolio{S3}{458}L'identité des valeurs de
\[\Sigma a_1, \Refmark \Sigma\alpha_1, \text{ et de } a_1a_2 \ldots a_n \Refmark \alpha_1\alpha_2 \ldots \alpha_n\]
est un cas particulier (le cas extrême) d'un théorème général qui se rapporte aux déterminants composés à une seule ligne double (et que je nommerai déterminants composés à un seul argument). Dans le cas de \(n\) ombres \(a\) et d'autant d'ombres \(\alpha\) le théorème relatif à cette classe (la plus simple qu'on puisse former) de déterminants composés s'énonce comme il suit:
\[\Sigma a_1a_2 \ldots a_i, \Refmark \Sigma\alpha_1\alpha_2 \ldots \alpha_i, = \begin{pmatrix} a_1 & a_2 & \ldots & a_n \\ \alpha_1 & \alpha_2 & \ldots & \alpha_n \end{pmatrix}^{\frac{n-1.n-2 \ldots n-i+1}{1.2 \ldots i-1}}.\]
Ainsi si \(i+j=n+1\) on aura
\[\Sigma a_1a_2 \ldots a_i, \Refmark \Sigma\alpha_1\alpha_2 \ldots \alpha_i, = \Sigma a_1a_2 \ldots a_j, \Refmark \Sigma\alpha_1\alpha_2 \ldots \alpha_j;\]
car l'indice de la puissance de
\[\begin{pmatrix} a_1 & a_2 & \ldots & a_n \\ \alpha_1 & \alpha_2 & \ldots & \alpha_n \end{pmatrix}\]
a la même valeur \(\frac{\Pi(n-1)}{\Pi(i-1)\Pi(j-1)}\) dans les deux cas.

Un cas bien connu de ce théorème est celui où \(i=n-1\). Dans ce cas l'indice de la puissance
\[\begin{pmatrix} a_1 & a_2 & \ldots & a_n \\ \alpha_1 & \alpha_2 & \ldots & \alpha_n \end{pmatrix}\]
devient \(n-1\); c'est le théorème qui affirme qu'en désignant par \(D\) un déterminant du \(n^{\text{me}}\) ordre et par \(\Delta\) le déterminant dont les éléments sont les dérivées de \(D\) par rapport à ses éléments, on aura \(\Delta=D^{n-1}\)\Fn{Le théorème pour les valeurs générales de \(i\) a été retrouvé récemment et inséré dans les \emph{Comptes Rendus de l'Académie des Sciences de Paris} par un auteur distingué; depuis on a porté à sa connaissance que j'avais déjà publié le même théorème dans le \emph{Philosophical Magazine} de 1851.}.

Avant de passer au théorème plus général qui se rapporte aux déterminants composés à un nombre quelconque de lignes doubles (ou disons plutôt à un nombre quelconque d'arguments) considérons d'abord un cas spécial qui est d'un grand intérêt par les applications qu'il admet, à savoir le cas dans lequel on attache à chaque ligne double dans le développement de
\[\Sigma a_1a_2 \ldots a_i, \Refmark \Sigma\alpha_1\alpha_2 \ldots \alpha_i,\]
une ligne double constante
\[\begin{gathered} b_1b_2 \ldots b_p \\ \beta_1\beta_2 \ldots \beta_p. \end{gathered}\]
La matrice ainsi modifiée peut être désignée par la notation
\[[b_1b_2 \ldots b_p\Sigma a_1a_2 \ldots a_i,] \Refmark [\beta_1\beta_2 \ldots \beta_p\Sigma\alpha_1\alpha_2 \ldots \alpha_i,].\] \NFolio{S3}{459}Pour \(n = 2\) et \(p = 2\) la notation
\[[b_1 b_2 \Sigma a_1,] \Refmark [\beta_1 \beta_2 \Sigma \alpha_1,]\]
représentera p. e. le déterminant:
\[\begin{matrix} b_1 b_2 a_1 & b_1 b_2 a_2 \\ \beta_1 \beta_2 \alpha_1 & \beta_1 \beta_2 \alpha_1 \\ b_1 b_2 a_1 & b_1 b_2 a_2 \\ \beta_1 \beta_2 \alpha_2 & \beta_1 \beta_2 \alpha_2. \end{matrix}\]
Cette classe de déterminants composés peut être désignée sous le nom de déterminants composés \emph{à deux arguments dont l'un est non-distribué.}

Je nommerai \(p\) et \(n\) les indices de l'étendue de \(B\) et de \(A\) respectivement et \(i\) l'indice de distribution de \(A\); je me servirai pour le déterminant de la notation \(B_p . {}^iA_n\); cela posé, je dis que l'on a
\[B_p . {}^iA_n = B^{\sigma} (AB)^{\tau},\]
où
\[\sigma = \frac{(n-1)(n-2) \ldots (n-i)}{1.2 \ldots i}, \quad \tau = \frac{(n-1)(n-2) \ldots (n-i+1)}{1.2 \ldots (i-1)}.\]

Il y a deux cas particuliers qui présentent un intérêt spécial, ce sont les cas de \(i = n - 1\) et de \(i = 1\).

Dans le premier cas on a \(\sigma = 1\), \(\tau = n - 1\), dans le second \(\sigma = n - 1\), \(\tau = 1\). Le premier cas de \(i = n - 1\) donne le théorème auquel on est parvenu antérieurement. Le cas de \(i = 1\) fournit une preuve immédiate de la règle connue pour trouver la valeur du déterminant de la matrice qui résulte de la multiplication de deux matrices carrées ou rectangulaires, comme on verra facilement à l'aide du diagramme suivant.

\FigLine{\Fig{S3_459}{}}
Imaginons que \(AB\) soit rempli de \(n\) lignes et de \(n\) colonnes, \(DE\) de \(n\) lignes et de \(p\) colonnes, \(FG\) de \(n\) colonnes et de \(p\) lignes d'éléments quelconques, enfin \(BC\) de \(p\) lignes et de \(p\) colonnes de zéros. Cela posé, et en se servant de \(AB\), \(AC\) pour représenter les déterminants des éléments qui se trouvent dans ces carrés, le produit \((AB)^{n-1}\Sic{427} AC\) sera égal au déterminant composé dont chaque élément est le déterminant du carré \(AB\) bordé par l'une des \(n\) colonnes de \(DE\) et par l'une des \(n\)\Sic{428} lignes de \(FG\).

Supposons que tous les éléments de \(AB\) s'évanouissent à l'exception des \(n\) éléments qui se trouvent dans la diagonale \(AB\), et que ces derniers soient égaux à l'unité. Dans ce cas, si \(n\) est plus petit que \(p\), le déterminant \(AC\) \NFolio{S3}{460}s'évanouira; de plus le carré \(AB\) bordé de la colonne \(c_1 c_2 \ldots c_n\) et de la ligne \(l_1 l_2 \ldots l_n\) produira le déterminant
\[(c_1, c_2, \ldots c_n)(l_1, l_2, \ldots l_n) \text{ c. à d. } c_1 l_1 + c_2 l_2 + \ldots + c_n l_n:\]
de là on tire la conséquence que si l'on multiplie deux matrices rectangulaires selon la direction de leurs axes mineurs, le déterminant qui en résulte est égal à zéro. Dans le cas contraire où \(n\) est égal ou plus grand que \(p\), \(AC\) devient la somme des produits de chaque déterminant de l'ordre \(p\) puisé dans \(DE\) multiplié par le déterminant correspondant puisé dans \(FG\): et dans le cas particulier de \(n = p\), c. à d. lorsque les matrices \(DE\), \(FG\) deviennent des carrés, cette somme de produits se réduit au produit des déterminants \(DE\), \(FG\): ce qui est la règle élémentaire de multiplication des déterminants.

Voilà le point extrême jusqu'auquel j'avais précédemment avancé la théorie des déterminants composés---c. à d. jusqu'au cas dans lequel une ligne double non-distribuée s'attache comme une espèce de caput-mortuum aux lignes doubles puisées dans les combinaisons des ombres supérieures avec des ombres inférieures d'une seule ligne double: mais en y réfléchissant je me suis senti dans la nécessité morale d'étendre la théorie d'abord au cas où toutes les deux lignes doubles sont distribuées et puis au cas le plus général où l'on puise dans un nombre quelconque de lignes doubles les combinaisons des ombres supérieures et inférieures (chaque combinaison d'un ordre donné), et je vais donner l'expression générale des déterminants ainsi composés en termes des déterminants simples qui correspondent aux lignes doubles prises séparément ou combinées d'une manière quelconque entr'elles. Soient \(A\), \(B\), \(C\), \(\ldots\) \(L\), \(M\), \(\ldots\) \(Z\) un nombre quelconque \(i\) de lignes doubles; soient \(a\), \(b\), \(c\), \(\ldots\) \(l\), \(m\), \(\ldots\) \(z\) leurs indices d'étendue: ainsi par exemple \(A\) représentera une ligne double de la forme
\[\begin{matrix} \theta_1 \theta_2 \ldots \theta_a \\ \phi_1 \phi_2 \ldots \phi_a. \end{matrix}\]
Construisons le déterminant composé
\[{}^{\alpha}A {}^{\beta}B {}^{\gamma}C \ldots {}^{\zeta}Z,\]
\(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) \(\zeta\) étant les indices de \emph{distribution} de \(A\), \(B\), \(C\), \(\ldots\) \(Z\), c. à d. que l'on a un déterminant dont les éléments sont des déterminants représentés par des lignes doubles dans chacune desquelles la ligne supérieure est formée par la juxtaposition de \(\alpha\) des ombres supérieures de \(A\), \(\beta\) des ombres supérieures de \(B\), \(\ldots\) \(\zeta\) des ombres supérieures de \(Z\), et de même la ligne inférieure par la juxtaposition des lignes inférieures correspondantes: par exemple \({}^{\alpha}A {}^{\beta}B {}^{\gamma}C\) signifiera un déterminant composé de la forme
\[\begin{aligned} & \Sigma p_1 p_2 \ldots p_{\alpha}, \times \Sigma q_1 q_2 \ldots q_{\beta}, \times \Sigma r_1 r_2 \ldots r_{\gamma} \\ & \quad \Refmark \Sigma p_1' p_2' \ldots p_{\alpha}', \times \Sigma q_1' q_2' \ldots q_{\beta}', \times \Sigma r_1' r_2' \ldots r_{\gamma}'. \end{aligned}\]
Or je dis que le déterminant \({}^{\alpha}A {}^{\beta}B {}^{\gamma}C \ldots {}^{\zeta}Z\) sera un produit des puissances de \NFolio{S3}{461}\(A\), de \(B\), \(\ldots\) de \(Z\), de \(AB\), \(AC\), \(BC\), \(\ldots\) \(AZ\), \(BZ\), \(CZ\) et en général des lignes doubles en nombre \(2^i - 1\) qu'on peut former par la juxtaposition de toutes les manières possibles d'un nombre quelconque des \(A\), \(B\), \(\ldots\) \(Z\).

Pour obtenir les exposants de ces puissances voici la règle. Servons-nous en général de la notation \((l, \lambda)\) pour réprésenter\Sic{429} le nombre du binôme
\[\frac{l(l-1) \ldots (l-\lambda+1)}{1.2 \ldots \lambda},\]
et posons
\[(a-1, \alpha)(b-1, \beta) \ldots (z-1, \zeta) = \varpi,\]
l'exposant de la puissance de \(AB \ldots L\) sera
\[\frac{(a-1, \alpha-1)(b-1, \beta-1) \ldots (l-1, \lambda-1)}{(a-1, \alpha)(b-1, \beta) \ldots (l-1, \lambda)} \varpi.\]
Comme vérification numérique je remarquerai que l'on a
\[\frac{(a-1, \alpha)}{(a-1, \alpha-1)} = \frac{a-\alpha}{\alpha}.\]
Or en regardant une puissance \(P^n\) comme répétition \(n\)-tuple de \(P\), on verra facilement que dans le produit de puissances donné ci-dessus le nombre de fois que les combinaisons \(\alpha^{\text{mes}}\) des ombres de \(A\) et les combinaisons \(\beta^{\text{mes}}\) des ombres de \(B\) etc. se trouvent répétées, sera le produit de toutes les quantités de la forme
\[(a-1, \alpha-1)\left(1 + \frac{(a-1, \alpha)}{(a-1, \alpha-1)}\right) = \frac{a}{\alpha}(a-1, \alpha-1) = (a, \alpha),\]
résultat qui s'accorde bien avec la remarque que l'ordre du déterminant composé dont il est question est évidemment égal au produit \((a,\penalty300  \alpha)(b,\penalty300  \beta) \ldots (z,\penalty300  \zeta)\).

Je conclurai en appliquant à un exemple le théorème énoncé ci-dessus. Considérons le déterminant composé \({}^mA_m {}^2B_3 {}^1C_3\) où \(m\), 2, 1 sont les indices de distribution et \(m\), 3, 3 les indices d'étendue de \(A\), \(B\), \(C\). On forme les trois couples de nombres binômes consécutifs\Fn{On remarquera que 1, 2 sont les coefficients de \(t^0\), \(t^1\) dans \((1+t)^{3-1}\), 2, 1 de \(t^1\), \(t^2\) dans \((1+t)^{3-1}\) et 1, 0 de \(t^{m-1}\), \(t^m\) dans \((1+t)^{m-1}\).}
\[
\]
alors en remarquant que
\[%
\]
on en déduit la conséquence que
\[{}^mA_m {}^2B_3 {}^1C_3 = A^2 (AB)^4 (AC) (ABC)^2.\]
Soient
\[A = %
,\] \NFolio{S3}{462}on aura le déterminant composé du \(9^{\text{me}}\) ordre dont la première ligne est
\[%
\]
et dont on forme les autres lignes en remplaçant \(\alpha_1 \ldots \alpha_m \beta_1 \beta_2 \gamma_1\) successivement par
\[%
\]
La valeur de ce déterminant est donnée par le produit:
\[%
^2.\]
Le théorème général énoncé ci-dessus contient le résultat le plus général sur l'évaluation des déterminants composés du deuxième rang, c. à d. des déterminants dont les éléments sont des déterminants simples. On pourrait étendre ces recherches aux déterminants du \(3^{\text{me}}\) rang, c. à d. dont les éléments sont des déterminants du \(2^{\text{me}}\) rang, et même aux déterminants composés d'un rang quelconque.

J'introduirai une légère modification dans l'énoncé du théorème général. On peut toujours supposer qu'aux \(i\) arguments distribués désignés par \(A\), \(B\), \(\ldots\) \(Z\) soit associé un \(i + 1^{\text{me}}\) argument non distribué \(\Omega\), bien entendu que dans un cas donné ce dernier peut disparaître. On n'a pas besoin de supposer l'existence de plus d'un seul argument non distribué, parce que, s'il y en avait plusieurs, on pourrait toujours les réunir en un seul.

Soient \(a\), \(b\), \(\ldots\) \(z\) les indices d'étendue et \(\alpha\), \(\beta\), \(\ldots\) \(\zeta\) les indices de distribution des arguments \(A\), \(B\), \(\ldots\) \(Z\), et désignons comme ci-dessus par \((a, \alpha)\) le nombre binôme
\[(a, \alpha) = \frac{a.a-1 \ldots a-\alpha+1}{1.2 \ldots \alpha},\]
par \(\varpi\) le produit
\[\varpi = (a-1, \alpha)(b-1, \beta) \ldots (z-1, \zeta),\]
et par \(a'\), \(b'\), \(\ldots\) \(z'\) les quotients
\[a' = \frac{\alpha}{a-\alpha}, \quad b' = \frac{\beta}{b-\beta}, \quad \ldots \quad z' = \frac{\zeta}{z-\zeta}.\]

Cela posé, le théorème général pour l'évaluation des déterminants composés prendra la forme:
\[(\Omega {}^{\alpha}A_a {}^{\beta}B_b \ldots {}^{\zeta}Z_z) = P^{\varpi},\] \NFolio{S3}{463}\(P\) désignant le produit des \(2^i\) facteurs
\[\begin{aligned} & (\Omega) \\ & (\Omega A)^{a'} (\Omega B)^{b'} \ldots (\Omega Z)^{z'} \\ & (\Omega AB)^{a'b'} (\Omega AC)^{a'c'} \ldots (\Omega BC)^{b'c'} \ldots \\ & \hdotsfor{1} \\ & \hdotsfor{1} \\ & (\Omega AB \ldots Z)^{a'b' \ldots z'}. \end{aligned}\]
Quand \(\Omega\) disparaît il faut remplacer (\(\Omega\)) par l'unité.

Cette formule s'écrit plus aisément sous la forme logarithmique suivante:
\[\begin{aligned} & \frac{1}{\varpi} . \log(\Omega {}^{\alpha}A_a {}^{\beta}B_b \ldots {}^{\zeta}Z_z) = \log(\Omega) + \Sigma \frac{\alpha}{a-\alpha} \log(\Omega A) \\ & \quad + \Sigma \frac{\alpha}{a-\alpha} . \frac{\beta}{b-\beta} \log(\Omega AB) + \ldots + \frac{\alpha}{a-\alpha} . \frac{\beta}{b-\beta} \ldots \frac{\zeta}{z-\zeta} \log(\Omega AB \ldots Z), \end{aligned}\]
les sommations s'étendant à tous\Sic{430} les expressions semblables.

Il est bon de remarquer que la valeur du déterminant simple représenté par la juxtaposition d'un nombre quelconque d'arguments \(A\), \(B\), \(\ldots\) ne dépend, ni pour sa valeur, ni pour son signe algébrique, de l'ordre de la juxtaposition, car on a \((AB) = (BA)\) et de même pour un nombre quelconque d'arguments.

\FigLine{\Fig{S3_463}{}}
Pour donner une idée nette du théorème général, faisons disparaître \(\Omega\) et considérons le cas de trois arguments \(A\), \(B\), \(C\) aux indices d'étendue \(a\), \(b\), \(c\) et aux indices de distribution \(\alpha\), \(\beta\), \(\gamma\). Dans la figure les carrés \(A\), \(B\), \(C\) correspondent aux déterminants \((A)\), \((B)\), \((C)\); \(AMBM'\), \(AN'CN\), \(BPCP'\) aux déterminants \((AB)\), \((AC)\) \((BC)\); enfin le carré complet au déterminant \((ABC)\).

Les éléments du déterminant composé \({}^{\alpha}A_a {}^{\beta}B_b {}^{\gamma}C_c\) sont des déterminants simples de l'ordre \(\alpha + \beta + \gamma\), formés avec
\[\alpha^2, \quad \alpha\beta, \quad \alpha\gamma, \quad \beta\alpha, \quad \beta^2, \quad \beta\gamma, \quad \gamma\alpha, \quad \gamma\beta, \quad \gamma^2,\]
éléments puisés respectivement dans
\[A, \quad M, \quad N', \quad M', \quad B, \quad P, \quad N, \quad P', \quad C.\]
Les éléments des déterminants simples se trouvent aux intersections de
\[\begin{array}{cccccl} \alpha & \text{lignes} & \text{qui} & \text{passent} & \text{par} & A, M, N', \\ \beta & \text{„} & \text{„} & \text{„} & \text{„} & M', B, P, \\ \gamma & \text{„} & \text{„} & \text{„} & \text{„} & N, P', C, \end{array}\] \NFolio{S3}{464}avec
\[\begin{array}{cccccl} \alpha & \text{colonnes} & \text{qui} & \text{passent} & \text{par} & A, M', N, \\ \beta & \text{„} & \text{„} & \text{„} & \text{„} & M, B, P', \\ \gamma & \text{„} & \text{„} & \text{„} & \text{„} & N', P, C. \end{array}\]
Posons
\[\alpha' = a - \alpha, \quad \beta' = b - \beta, \quad \ldots \quad \zeta' = z - \zeta\]
et nommons déterminants complémentaires du déterminant \((\Omega {}^{\alpha}A_a {}^{\beta}B_b \ldots {}^{\zeta}Z_z)\) tous ceux dans lesquels un nombre quelconque d'indices de distribution \(\alpha\), \(\beta\), \(\ldots\) \(\zeta\) sont remplacées\Sic{431} par leurs indices complémentaires \(\alpha'\), \(\beta'\), \(\ldots\) \(\zeta'\). Cela posé, il existe une relation très-simple qui lie ensemble les \(2^i\) déterminants complémentaires. En effet, en ajoutant les expressions que fournit le théorème général pour le logarithme de chacun de ces \(2^i\) déterminants composés on trouve par un calcul facile que la somme de ces logarithmes est égale à
\[\begin{aligned} & \frac{\Pi a . \Pi b \ldots \Pi z}{\Pi\alpha . \Pi\alpha' . \Pi\beta . \Pi\beta' \ldots \Pi\zeta . \Pi\zeta'} \{\log(\Omega) + \Sigma \log(\Omega A) + \Sigma \log(\Omega AB) + \ldots \\ & \quad + \log(\Omega AB \ldots Z)\}. \end{aligned}\]

La quantité, qui se trouve en parenthèse, étant indépendante de \(\alpha\), \(\beta\), \(\ldots\) \(\zeta\), on est arrivé à ce résultat remarquable: de quelque manière que l'on fasse la partition en deux nombres
\[\alpha, \alpha', \quad \beta, \beta', \quad \ldots \quad \zeta, \zeta'\]
des nombres donnés \(a\), \(b\), \(\ldots\) \(z\), la somme des logarithmes des \(2^i\) déterminants mutuellement complémentaires sera toujours, à un facteur numérique près, la même.

En faisant disparaître dans le théorème général l'argument non-distribué \(\Omega\), on revient à la forme première dans laquelle le résultat a été énoncé, c. à d. à l'équation
\[\begin{aligned} & \frac{\log({}^{\alpha}A_a {}^{\beta}B_b \ldots {}^{\zeta}Z_z)}{(a-1, \alpha)(b-1, \beta) \ldots (z-1, \zeta)} = \Sigma \frac{\alpha}{a-\alpha} \log(A) + \Sigma \frac{\alpha}{a-\alpha} \frac{\beta}{b-\beta} \log(AB) + \ldots \\ & \quad + \Sigma \frac{\alpha}{a-\alpha} \frac{\beta}{b-\beta} \ldots \frac{\zeta}{z-\zeta} \log(AB \ldots Z). \end{aligned}\]
L'indice de distribution \(\alpha\) pouvant prendre toutes les valeurs depuis 0 jusqu'à \(a\), considérons le cas particulier de \(\alpha = a\). En multipliant par \((a-1, \alpha)\), nombre qui s'évanouit pour \(\alpha = a\), et en posant \(\alpha = a\), de tous les termes de la seconde partie de l'équation tous ceux qui ne contiennent pas la lettre \(A\) s'évanouissent et il vient
\[\begin{aligned} & \frac{\log({}^aA_a {}^{\beta}B_b \ldots {}^{\zeta}Z_z)}{(b-1, \beta) \ldots (z-1, \zeta)} = \log(A) + \Sigma' \frac{\beta}{b-\beta} \log(AB) + \ldots \\ & \quad + \Sigma' \frac{\beta}{b-\beta} \ldots \frac{\zeta}{z-\zeta} \log(AB \ldots Z) \end{aligned}\]
où les sommations \(\Sigma'\) se rapportent seulement aux arguments \(B \ldots Z\) à l'exclusion de \(A\).

\NFolio{S3}{465}Mais dans le cas général dans lequel la valeur de \(\alpha\) est quelconque la seconde partie de l'équation qui donne la valeur de \(\log({}^{\alpha}A_a {}^{\beta}B_b \ldots {}^{\zeta}Z_z)\) peut être présentée sous la forme
\[\begin{aligned} & \frac{\alpha}{a-\alpha} \left\{\log(A) + \Sigma' \frac{\beta}{b-\beta} \log(AB) + \ldots + \Sigma' \frac{\beta}{b-\beta} \ldots \frac{\zeta}{z-\zeta} \log(AB \ldots Z)\right\} \\ & \quad + \Sigma' \frac{\beta}{b-\beta} \log(B) + \Sigma' \frac{\beta}{b-\beta} \frac{\gamma}{c-\gamma} \log(BC) + \ldots \\ & \quad + \Sigma' \frac{\beta}{b-\beta} \frac{\gamma}{c-\gamma} \ldots \frac{\zeta}{z-\zeta} \log(BC \ldots Z) \end{aligned}\]
équivalente à
\[\frac{\alpha}{a-\alpha} . \frac{\log({}^aA_a {}^{\beta}B_b \ldots {}^{\zeta}Z_z)}{(b-1, \beta) \ldots (z-1, \zeta)} + \frac{\log({}^{\beta}B_b {}^{\gamma}C_c \ldots {}^{\zeta}Z_z)}{(b-1, \beta) \ldots (z-1, \zeta)}.\]
Donc puisque \(\frac{\alpha}{a-\alpha}(a-1, \alpha) = (a-1, \alpha-1)\), on est conduit à la relation
\[\begin{aligned} & \log({}^{\alpha}A_a {}^{\beta}B_b \ldots {}^{\zeta}Z_z) = (a-1, \alpha) \log({}^{\beta}B_b \ldots {}^{\zeta}Z_z) \\ & \quad + (a-1, \alpha-1) \log({}^aA_a {}^{\beta}B_b \ldots {}^{\zeta}Z_z). \end{aligned} \tag{\(\vartheta\).}\]
Je me bornerai au cas particulier de cette formule dans lequel le nombre des arguments ne s'élève qu'à deux, et je passerai à une formule plus générale qui forme une extension de l'équation (\(\vartheta\).) relative au cas de deux arguments. Concevons un carré composé contenant \(b^2\) carrés simples chacun de \(\kappa^2\) éléments. Rangeant ces \(b^2\) carrés simples en \(b\) lignes et \(b\) colonnes et choisissant \(\beta\) de ces \(b\) lignes et \(\beta\) de ces \(b\) colonnes on est conduit à un déterminant composé de l'ordre \((b, \beta)\) et que je désignerai par \({}^{\kappa^2 \cdot \beta}B_{\kappa^2.b}\). Les éléments de ce déterminant sont eux-mêmes des déterminants composés de l'ordre \(\beta\) dont chaque élément est un déterminant simple comprenant \(\kappa^2\) éléments.

Ayant défini le sens de \({}^{\kappa^2 \cdot \beta}B_{\kappa^2.b}\), passons à l'interprétation de la notation \({}^{\alpha}A_a {}^{\kappa^2 \cdot \beta}B_{\kappa^2.b}\). Concevons un carré de \(a + \kappa b\) lignes et d'autant de colonnes, divisé en deux carrés \(A\) et \(B_{\kappa}\), de \(a^2\) et de \(\kappa^2 b^2\) termes respectivement, et en deux rectangles de \(a.\kappa b\) termes. Choisissons \(\alpha\) lignes et autant de colonnes qui passent par \(A\), choisissons \(\beta\) groupes de \(\kappa\) lignes et autant de groupes de \(\kappa\) colonnes qui passent par \(B_{\kappa}\). Les déterminants formés des \((\alpha + \kappa b\Sic{432})^2\) termes choisis formeront les éléments d'un déterminant composé, de l'ordre \((a, \alpha)(b, \beta)\) par rapport à ses éléments composés, et que je désignerai par \({}^{\alpha}A_a {}^{\kappa^2 \cdot \beta}B_{\kappa^2.b}\). Pour les déterminants ainsi définis on peut énoncer le théorème suivant
\[\log({}^{\alpha}A_a {}^{\kappa^2 \cdot \beta}B_{\kappa^2.b}) = (a-1, \alpha) \log({}^aA_a {}^{\kappa^2 \cdot \beta}B_{\kappa^2.b}) + (a-1, \alpha-1) \log({}^{\kappa^2 \cdot \beta}B_{\kappa^2.b})\Sic{433}. \tag{\(\eta\).}\] \NFolio{S3}{466}Considérons l'exemple de
\[a = 2, \quad b = 2, \quad \kappa = 2, \quad \alpha = 1, \quad \beta = 1,\]
qui se rapporte aux déterminants mineurs de la matrice
\[
.\]
Dans ce cas les déterminants
\[d = ({}^{\kappa^2 \cdot \beta}B_{\kappa^2.b}), \quad D = ({}^aA_a {}^{\kappa^2 \cdot \beta}B_{\kappa^2.b}), \quad \Delta = ({}^{\alpha}A_a {}^{\kappa^2 \cdot \beta}B_{\kappa^2.b})\]
ont les valeurs
\[d = %
;\]
et la relation qui existe entre eux se réduit à
\[\Delta = d.D.\]
Du théorème (\(\eta\).) relatif à deux arguments dont l'un est complexe\Fn{Je me sers ici du mot complexe dans un autre sens que dans celui qui est généralement en usage dans l'analyse.} on pourrait faire l'extension à un nombre quelconque d'arguments complexes, mais sans m'y arrêter je vais au contraire passer à un cas particulier du théorème (\(\eta\).) et que je nommerai le théorème du gnomon\Fn{γνώμων (équerre), voyez le premier livre des éléments d'Euclide.}. Faisons coincider\Sic{434} respectivement dans l'exemple donné ci-dessus les huit quantités
\[r, \quad s, \quad r', \quad s', \quad p'', \quad q'', \quad p''', \quad q'''\]
avec
\[t, \quad u, \quad t', \quad u', \quad p^{\text{IV}}, \quad q^{\text{IV}}, \quad p^{\text{V}}, \quad q^{\text{V}}.\]
Dans ce cas chaque carré dont le déterminant forme un élément de \(d\) doit être enveloppé par le gnomon non distribué
\[\left\{\begin{matrix} p & q & r & s \\ p' & q' & r' & s' \\ p'' & q'' & & \\ p''' & q''' & & \end{matrix}\right. \tag{\(G\).}\]
pour passer des éléments de \(d\) aux éléments de \(D\).

\NFolio{S3}{468}De même pour obtenir les éléments de \(\Delta\) déduisons du gnomon (\(G\).) les gnomons partiels
\[\begin{matrix} p & r & s & \quad & q & r & s \\ p'' & & & & q'' & & \\ p''' & & & & q''' & & \\ p' & r' & s' & & q' & r' & s' \\ p'' & & & & q'' & & \\ p''' & & & & q''' & & \end{matrix}\]
et enveloppons successivement chaque élément de \(d\) par ces quatre gnomons partiels, ce procédé que l'on peut nommer enveloppement distributif nous conduit aux éléments de \(\Delta\).

Les mêmes lois de formation existent pour un gnomon d'ordre quelconque que je désignerai par \({}^{a,\kappa}G_{a,\kappa}\) et que l'on combinera avec un carré de l'ordre \(b\) de carrés de l'ordre \(\kappa\).

En dénotant pour plus de brièveté par \(B_{\kappa}\) le carré de \(b^2\) carrés de \(\kappa^2\) éléments on a donc l'équation
\[\log({}^{\alpha,\kappa}G_{a,\kappa} B_{\kappa}) = (a-1, \alpha) \log(B_{\kappa}) + (a-1, \alpha-1) \log({}^{a,\kappa}G_{a,\kappa} B_{\kappa}),\]
résultat que l'on peut énoncer de la manière suivante. Étant donné un carré de carrés simples et un gnomon ayant ses deux branches rectangulaires de longueur égale au côté des carrés simples: le déterminant composé du second rang dont les éléments sont les déterminants des carrés simples donnés enveloppés par un carré de gnomons partiels dérivés du gnomon donné sera égal au produit de puissances entières de deux déterminants composés. Les éléments de ces déterminants sont les déterminants des carrés simples donnés et les déterminants de ces carrés simples enveloppés par le gnomon donné.

Les exposants des puissances qui entrent dans la formule en question ne dépendent que de l'indice \(a\) d'étendue et de l'indice \(\alpha\) de distribution de la partie carrée du gnomon.

Le théorème du gnomon contient comme cas particulier l'équation (\(\vartheta\).). Pour s'en convaincre on n'a qu'à former le carré composé qui correspond à \({}^{\beta}B_b \ldots {}^{\zeta}Z_z\), carré qui porte la notation \((b,\penalty300  \beta)(c,\penalty300  \gamma) \ldots (z,\penalty300  \zeta)\) et qui comprend des carrés simples de l'ordre \(\beta + \gamma + \ldots + \zeta\). Ces deux nombres devront remplacer les nombres \(b\) et \(\kappa\) que l'on a considérés dans l'étude du gnomon. En appliquant à ce carré composé un gnomon dont l'étendue des branches est égale à \(\beta + \gamma + \ldots + \zeta\) et l'étendue de la partie carrée égale à \((b,\penalty300  \beta)(c,\penalty300  \gamma) \ldots (z,\penalty300  \zeta)\) on retrouve l'équation (\(\vartheta\).).

En désignant par \(\Phi\) le symbole
\[{}^{\beta}B_b {}^{\gamma}C_c \ldots {}^{\zeta}Z_z\] \NFolio{S3}{469}l'équation (\(\vartheta\).) prend la forme
\[\log({}^{\alpha}A_a \Phi) = (a-1, \alpha) \log(\Phi) + (a-1, \alpha-1) \log({}^aA_a \Phi).\]
On peut énoncer le résultat plus général qu'entre les trois expressions
\[\log {}^{\alpha_1}A_a \Phi, \quad \log {}^{\alpha_2}A_a \Phi, \quad \log {}^{\alpha_3}A_a \Phi\]
il y a toujours une relation linéaire à coefficients indépendants de \(b\), \(\beta\), \(c\), \(\gamma\), \(\ldots\) \(z\), \(\zeta\). En effet soit
\[\alpha_1' = a - \alpha_1, \quad \alpha_2' = a - \alpha_2, \quad \alpha_3' = a - \alpha_3,\]
la relation dont il s'agit s'exprime par l'équation
\[\sum_1^3 \Pi\alpha_3 . \Pi\alpha_3' (\alpha_1 \alpha_2' - \alpha_2 \alpha_1') \log {}^{\alpha_3}A_a \Phi = 0,\]
le signe \(\sum\limits_1^3\) exprimant la somme que l'on obtient en ajoutant au terme écrit les deux autres qui en dérivent par une permutation cyclique des trois indices 1, 2, 3. Cette équation ne change pas quand on échange \(\alpha_1\), \(\alpha_2\), \(\alpha_3\) avec \(\alpha_1'\), \(\alpha_2'\), \(\alpha_3'\), de plus elle peut être présentée dans cette forme plus simple
\[\Sigma \Pi\alpha_3 \Pi\alpha_3' (\alpha_1 - \alpha_2) \log {}^{\alpha_3}A_a \Phi = 0.\]
Désignant par \(\Psi\) le symbole
\[{}^{\gamma}C_c \ldots {}^{\zeta}Z_z\]
on trouvera aisément la relation
\[\begin{aligned} & \log {}^{\alpha}A_a {}^{\beta}B_b \Psi = (a-1, \alpha)(b-1, \beta) \log \Psi + (a-1, \alpha-1)(b-1, \beta) \log A\Psi \\ & \quad + (a-1, \alpha)(b-1, \beta-1) \log B\Psi + (a-1, \alpha-1)(b-1, \beta-1) \log AB\Psi \end{aligned}\]
dans laquelle \(A\), \(B\) sont écrits au lieu de \({}^aA_a {}^bB_b\). On peut énoncer le résultat plus général qu'entre cinque\Sic{435} expressions de la forme
\[\log {}^{\alpha_r}A_a {}^{\beta_r}B_b \Psi \quad (r = 1, 2, 3, 4, 5)\]
il existe une relation linéaire. En effet, soit
\[\alpha_r + \alpha_r' = a, \quad \beta_r + \beta_r' = b,\]
la relation dont il s'agit prend la forme
\[\Sigma \Pi\alpha_5 \Pi\alpha_5' \Pi\beta_5 \Pi\beta_5' D_{1,2,3,4} \log {}^{\alpha_5}A_a {}^{\beta_5}B_b \Psi = 0.\]
Dans cette équation \(D_{1,2,3,4}\) désigne le déterminant
\[\begin{matrix} \alpha_1 \beta_1 & \alpha_1 \beta_1' & \alpha_1' \beta_1 & \alpha_1' \beta_1' \\ \alpha_2 \beta_2 & \alpha_2 \beta_2' & \alpha_2' \beta_2 & \alpha_2' \beta_2' \\ \alpha_3 \beta_3 & \alpha_3 \beta_3' & \alpha_3' \beta_3 & \alpha_3' \beta_3' \\ \alpha_4 \beta_4 & \alpha_4 \beta_4' & \alpha_4' \beta_4 & \alpha_4' \beta_4'. \end{matrix}\] \NFolio{S3}{470}En divisant par \(a^2 b^2\) il prend la forme plus simple
\[\begin{matrix} 1 & \alpha_1 & \beta_1 & \alpha_1 \beta_1 \\ 1 & \alpha_2 & \beta_2 & \alpha_2 \beta_2 \\ 1 & \alpha_3 & \beta_3 & \alpha_3 \beta_3 \\ 1 & \alpha_4 & \beta_4 & \alpha_4 \beta_4. \end{matrix}\]
Ce résultat peut être aisément étendu à un nombre quelconque d'arguments. En effet désignons par \(\Theta\) le symbole
\[{}^{\alpha_{i+1}}A_{a_{i+1}}^{(i+1)} {}^{\alpha_{i+2}}A_{a_{i+2}}^{(i+2)} \ldots {}^{\alpha_m}A_{a_m}^{(m)}\]
et soit
\[j = 2^i;\]
cela posé, il y aura toujours entre les \(j + 1\) expressions
\[\log {}^{\alpha_{1,q}}A_{a_1}^{(1)} {}^{\alpha_{2,q}}A_{a_2}^{(2)} \ldots {}^{\alpha_{i,q}}A_{a_i}^{(i)} \Theta \quad (q = 1, 2, \ldots j+1)\]
une relation linéaire exprimée par l'équation
\[\Sigma \left\{\begin{matrix} \Pi\alpha_{1,j+1} \Pi\alpha'_{1,j+1} \Pi\alpha_{2,j+1} \Pi\alpha'_{2,j+1} \ldots \Pi\alpha_{i,j+1} \Pi\alpha'_{i,j+1} \\ \times D_{1,2,\ldots j} \log {}^{\alpha_{1,j+1}}A_{a_1}^{(1)} {}^{\alpha_{2,j+1}}A_{a_2}^{(2)} \ldots {}^{\alpha_{i,j+1}}A_{a_i}^{(i)}\Sic{436} \end{matrix}\right\} = 0\]
dans laquelle
\[\alpha'_{p,q} + \alpha_{p,q} = a_p\]
et où \(D_{1,2,\ldots j}\) désigne le déterminant dialytique formé par les développements des expressions:
\[\begin{aligned} & (1 + \alpha_{1,1} x_1)(1 + \alpha_{2,1} x_2) \ldots (1 + \alpha_{i,1} x_i) \\ & (1 + \alpha_{1,2} x_1)(1 + \alpha_{2,2} x_2) \ldots (1 + \alpha_{i,2} x_i) \\ & \vdots \\ & (1 + \alpha_{1,j} x_1)(1 + \alpha_{2,j} x_2) \ldots (1 + \alpha_{i,j} x_i) \end{aligned}\]
dans lesquelles les \(j\) produits différents des variables sont considérés comme \(j\) variables indépendantes.

Remarquons encore que lorsque \(i = 2\) ou \(> 2\) on aura même une relation entre \(j = 2^i\) logarithmes, pourvu qu'entre les nombres \(\alpha_{p,q}\) une condition se trouve remplie.

Pour \(i = 2\), p. e. si \(\alpha_1\), \(\beta_1\), \(\alpha_2\), \(\beta_2\), \(\alpha_3\), \(\beta_3\), \(\alpha_4\), \(\beta_4\) sont les coordonnées de quatre points d'une hyperbole dans un système de coordonnées parallèles aux asymptotes, on aura l'équation
\[\begin{vmatrix} U_1 & \alpha_1 & \beta_1 & 1 \\ U_2 & \alpha_2 & \beta_2 & 1 \\ U_3 & \alpha_3 & \beta_3 & 1 \\ U_4 & \alpha_4 & \beta_4 & 1 \end{vmatrix} = 0\] \NFolio{S3}{471}\(U_r\) désignant l'expression
\[U_r = \Pi\alpha_r \Pi(a - \alpha_r) \Pi\beta_r \Pi(b - \beta_r) \log {}^{\alpha_r}A_a {}^{\beta_r}B_b \Psi.\]
Des valeurs particulières des \(\alpha_r\), \(\beta_r\) qui satisfont à la condition indiquée sont p. e. les suivantes:
\[\begin{matrix} \alpha_1 = 1 + \lambda, & \alpha_2 = p + \lambda, & \alpha_3 = q + \lambda, & \alpha_4 = pq + \lambda, \\ \beta_1 = pq + \mu, & \beta_2 = q + \mu, & \beta_3 = p + \mu, & \beta_4 = 1 + \mu; \end{matrix}\]
pour ces valeurs la relation linéaire entre \(U_1\), \(U_2\), \(U_3\), \(U_4\) se réduit à la forme
\[\begin{vmatrix} U_1 & p & q & 1 \\ U_2 & q & p & 1 \\ U_3 & 1 & pq & 1 \\ U_4 & qp & 1 & 1 \end{vmatrix} = 0\]
que l'on obtient par la remarque que les coefficients des \(U\) ne changent point lorsqu'on fait coincider\Sic{437} avec le centre de l'hyperbole l'origine des coordonnées. De plus en divisant par le facteur commun \((1-p)(1-q)\) l'équation devient
\[(pq-1)(U_2 - U_1) = (q-p)(U_4 - U_3),\]
ce qui fait voir que deux déterminants \(({}^{\alpha_r}A_a {}^{\beta_r}B_b \Psi)\) élevés chacun à une puissance entière et multipliés ensemble donnent un produit égal à une expression semblable relative aux deux autres déterminants de la même forme.

Le cas de \(i = 1\) fait exception. Dans ce cas une relation linéaire entre moins de trois expressions différentes est impossible.

\ShortRule
Sans sortir de la sphère des déterminants composés du \(2^{\text{me}}\) rang il reste à faire une grande généralisation de la théorie précédente.

Jusqu'ici on n'a considéré que des matrices à forme carrée ou, ce qui est la même chose, on ne s'est servi que d'arguments à un seul indice d'étendue et à un seul indice de distribution.---Mais il y a une théorie à construire relative aux arguments ayant chacun deux indices distincts et d'étendue et de distribution. Pour le moment je me borne au cas comparativement simple dans lequel il n'y a qu'un seul indice de distribution tandis que chaque argument a deux indices distincts d'étendue et se rapporte par conséquent à une matrice de forme rectangulaire. Comme il n'y a qu'un seul indice de distribution, les matrices que l'on forme au moyen des matrices rectangulaires données seront des matrices carrées représentant des déterminants comme dans le cas traité jusqu'à présent.

Il sera utile de se servir de l'expression ‘déterminant virtuel’ ou ‘valeur virtuelle d'une matrice rectangulaire.’ Cette dénomination ne définit point une quantité que l'on peut directement mettre en évidence, mais plutôt une \NFolio{S3}{472}valeur de nature ombrale ou idéale: cependant, comme je vais faire voir, on pourra établir des rapports actuels entre ces valeurs idéales.

Soient \(\mathfrak{D}\) et \(D\) deux matrices rectangulaires qui contiennent en dernier lieu les mêmes éléments simples (réels ou ombrals). Accentuons les éléments primitifs et désignons par \(\mathfrak{D}'\), \(D'\) ce que deviennent alors \(\mathfrak{D}\), \(D\).

Multiplions ensemble \(\mathfrak{D}\) et \(\mathfrak{D}'\), \(D\) et \(D'\), suivant la règle ordinaire pour la multiplication des matrices, appliquée dans la direction de leur plus grande étendue, et comparons les valeurs des déterminants \((\mathfrak{D}.\mathfrak{D}')\), \((D.D')\).

Supposons que ces déterminants remplissent identiquement l'équation
\[(\mathfrak{D}.\mathfrak{D}')^i = (D.D')^j,\]
comprenant comme cas particulier l'équation
\[(\mathfrak{D}^2)^i = (D^2)^j,\]
dans ce cas j'écrirai l'équation idéale
\[\mathfrak{D}^i = D^j.\]

Avec cette notion des valeurs virtuelles on peut donner avec un trait de plume une grande extension au théorème général établi dans le mémoire précédent.

En effet, considérons \(\Omega\), \(A\), \(B\), \(C\), \(\ldots\) \(Z\) comme des matrices non plus carrées mais rectangulaires avec cette convention que \(A_a\) représente une matrice aux indices d'étendue \(a\) et \(a'\) et \emph{que \(a'\) ne soit pas moindre que \(a\).} Alors \({}^{\alpha}A_a\) représentera une matrice dont les deux indices d'étendue sont \((a, \alpha)\), \((a', \alpha)\) respectivement.

En définissant de cette manière le sens des notations \(\Omega\), \({}^{\alpha}A_a\), \({}^{\beta}B_b\), \(\ldots\) \emph{je dis que la valeur fournie par le théorème général pour}
\[\frac{\log \Omega {}^{\alpha}A_a {}^{\beta}B_b \ldots {}^{\zeta}Z_z}{\varpi}\]
\emph{ne subit point de changement, quand on remplace les déterminants réels par les déterminants virtuels dans le cas où les matrices carrées se changent en matrices rectangulaires} et que l'on n'a pas besoin de tenir compte de l'excès de \(a'\) sur \(a\), de \(b'\) sur \(b\), etc.

Pour donner un exemple bien simple des déterminants virtuels j'énoncerai l'extension que l'on peut donner à l'équation élémentaire qui dit que le déterminant actuel
\[\mathfrak{C} =
\]
est égal au carré du déterminant actuel
\[C = %
.\] \NFolio{S3}{473}Cette extension consiste à dire que le déterminant virtuel de
\[\mathfrak{D} = %
\]
est égal au carré du déterminant virtuel de
\[D = %
.\]

En effet désignons par \(\mathfrak{D}_1\), \(D_1\) ce que deviennent les matrices \(\mathfrak{D}\), \(D\) lorsqu'on y remplace les \(a\), \(b\), \(c\), \(d\) par des \(\alpha\), \(\beta\), \(\gamma\), \(\delta\); alors des\Sic{438} déterminants actuels \((\mathfrak{D}.\mathfrak{D}_1)\) et \((D.D_1)\) sont liés par l'équation
\[(\mathfrak{D}.\mathfrak{D}_1) = (D.D_1)^2,\]
d'où l'on est en droit de tirer la conséquence énoncée ci-dessus relativement aux déterminants virtuels.

Comme second exemple je considère la ligne-couple
\[%
\]
qui représente une matrice de longueur double de sa largeur. Formons le déterminant composé
\[[(\Sigma a_1 a_2 \ldots a_i,) \times (\Sigma b_1 b_2 \ldots b_j,)] \Refmark (\alpha_1 \alpha_2 \ldots \alpha_m)\]
où
\[i + j = m.\]
D'après un théorème bien connu ce déterminant est égal à
\[%
^{(m-1, j)}.\]
Or considérons la ligne-couple
\[%
\]
et supposons que \(m\) ne surpasse ni \(\nu\) ni \(\pi\), soit de plus comme auparavant
\[i + j = m,\]
cela posé, je dis qu'on aura toujours l'équation
\[\begin{aligned} & [(\Sigma a_1 a_2 \ldots a_i,) \times (\Sigma b_1 b_2 \ldots b_j,)] \Refmark (\alpha_1 \alpha_2 \ldots \alpha_m) \\ & \quad = %
^{(m-1, j)}. \end{aligned}\]

Dans cette équation et relativement à chacune des trois matrices qu'elle contient il faut substituer lorsqu'il est nécessaire la valeur virtuelle du déterminant au déterminant même, lorsque la matrice est rectangulaire au lieu d'être carrée.

\UnitStart{57}{PAPER 57}{57. Sur les diviseurs des fonctions des périodes des racines primitives de l'unité}
\NFolio{S3}{479}\PaperTitle{Sur les diviseurs des fonctions des périodes des racines primitives de l'unité}
\SourceLine{\emph{Comptes Rendus}, \textsc{xcii}. (1881), pp. 1084--1086.}
\textsc{Soit} \(p\) un nombre premier égal à \(ef + 1\); la fonction du \(e^{\text{ième}}\) degré, dont les racines sont les \(e\) périodes entre lesquelles on peut distribuer les \(ef\) \(p^{\text{ièmes}}\) racines primitives de l'unité, est ce que je désigne comme la fonction à \(e\) périodes par rapport à \(p\).

On connaît bien que \(p\) et un \(e^{\text{ième}}\) résidu quelconque par rapport à \(p\) sont toujours diviseurs de cette fonction. Tout autre diviseur se nomme \emph{diviseur exceptionnel} de la fonction. On sait que tout diviseur exceptionnel d'une fonction de périodes doit être contenu comme facteur dans le discriminant de cette fonction et, de plus, que pour les cas où \(f = 1\), ou \(f = 2\), ou \(e = 2\), il n'y a pas de facteurs exceptionnels. Si l'on en connaît davantage au sujet de ces facteurs exceptionnels, je n'en suis pas instruit. On ne trouve rien de plus dans le Livre classique de Bachmann (\emph{Kreistheilung}, 1872)\Fn{Dans cet excellent ouvrage, M. Bachmann démontre que, si \(\Omega\) est la fonction à \(e\) périodes par rapport à \(p\) et \(q\) nombre premier qui est une \(e^{\text{ième}}\) puissance résidu de \(p\), la congruence \(\Omega \equiv 0\) (mod. \(q\)) aura \(e\) racines réelles, mais, chose extraordinaire, omet de démontrer ou même de dire que la même chose a lieu pour la congruence \(\Omega \equiv 0\) (mod. \(q^i\)), \(i\) étant un nombre entier positif quelconque. En effet, cette propriété de \(q\) (que \emph{toutes} ses puissances sont diviseurs) est le \emph{caractère distinctif} de la classe \emph{principale} de diviseurs, non pas seulement pour les fonctions des périodes de racines d'unité par rapport à un nombre premier, mais aussi pour les fonctions cyclotomiques en général. Dans le cas que nous considérons, ni \(p\) ni aucun \emph{diviseur exceptionnel} ne possède cette propriété.}.

Or je trouve facilement, pour le cas de \(e = 3\), qu'il n'y a pas de facteurs exceptionnels, de sorte que tout diviseur premier de la fonction bien connue
\[\eta^3 + \eta^2 - \frac{p-1}{3} \eta + \ldots\]
est nécessairement ou \(p\) ou un résidu cubique de \(p\). Pour \(e = 4\), la même chose n'a pas lieu.

\NFolio{S3}{480}Quand \(p = f^2 + g^2\), où \(f\) est impair, si \(g\) est divisible par 4, mais non pas par 8, le nombre 2 divisera la fonction des quatre périodes, mais ne sera pas (comme on sait bien) un résidu biquadratique, mais seulement un résidu quadratique de \(p\); de plus, si \(g\) n'est pas divisible par 4, tout nombre premier contenu dans \(\frac{g}{2}\) sera un diviseur de la fonction des périodes, et, si ce nombre premier est de la forme \(4i + 3\), il sera seulement un résidu quadratique et non biquadratique de \(p\). Pour \(e = 4\), il n'y a pas d'autres diviseurs exceptionnels au delà de ceux que j'ai donnés ci-dessus. En établissant ce fait, j'ai été amené à cette proposition curieuse, qu'il serait difficile (il me semble) d'établir par un autre genre de considérations, mais qui est indubitablement vraie, c'est-à-dire:

Si \(p = f^2 + (2g)^2\) (\(p\) étant un nombre premier et \(g\) impair), \emph{tout nombre contenu dans le nombre impair \(\frac{f^2 + 3g^2}{4}\) est un résidu biquadratique de \(p\).}

Mais je passe à un théorème général, qui me paraît très intéressant et que voici:

\(1^{\text{o}}\). \emph{Si \(e\)} (le nombre des périodes) \emph{est un nombre premier de la forme \(2^{2^x} + 1\), le nombre \(2\) ne peut pas être un diviseur exceptionnel de la fonction des \(e\) périodes.}

\(2^{\text{o}}\). \emph{Si \(e\) est un nombre premier, un facteur exceptionnel \(K\)} (si un tel cas peut exister) \emph{doit entrer à la seconde puissance au moins comme facteur dans \(e - 1\), de sorte qu'on sait que, pour \(e = 2\), \(3\), \(5\), \(7\), \(11\), \(17\), il n'existe pas de diviseur de la fonction des \(e\) périodes en dehors de \(p\) et des résidus \(e^{\text{ièmes}}\) de \(p\).}

Quand \(e = 19\), puisque \(19 - 1\) contient \(3^2\), le théorème n'exclut pas la possibilité que 3 soit un diviseur de la fonction à dix-neuf périodes sans être une dix-neuvième puissance résidu de \(p\). De même, quand \(e = 13\), le théorème ne dit rien sur le caractère du diviseur 2, dont le carré 4 est contenu dans 13\Sic{441}. Cependant, je n'ai pas la moindre raison pour conclure que les diviseurs exceptés sont vraiment des facteurs exceptionnels.

On doit regarder le cas où, \(e\) étant un nombre premier, \(e - 1\) contient \(K^2\), non pas comme un cas exceptionnel, mais comme un cas réservé pour un examen ultérieur.

\UnitStart{58}{PAPER 58}{58. Sur les covariants irréductibles du quantic binaire du huitième ordre}
\NFolio{S3}{481}\PaperTitle{Sur les covariants irréductibles du quantic binaire du huitième ordre}
\SourceLine{\emph{Comptes Rendus}, \textsc{xciii}. (1881), pp. 192--196, 365--369.}
M. \textsc{von Gall} a récemment calculé les dérivées invariantives irréductibles qui appartiennent à la forme binaire du huitième ordre (voir \emph{Mathem. Annalen}, 1880, 1881), et s'est mis en parfait accord avec les résultats que j'avais déjà obtenus, sinon qu'il a trouvé un covariant du \emph{degré-ordre} \(10.4\) qu'il affirme ne pas avoir réussi à décomposer. Je vais donc démontrer que nul covariant irréductible de ce degré-ordre ne peut exister.

Selon M. von Gall et moi-même, on a un seul invariant irréductible de chacun des degrés 2, 3, 4, 5, 6, 7, 8; il y a aussi un seul invariant des degrés 9, 10 respectivement, dont je n'aurai pas besoin de parler. On a aussi un seul covariant irréductible du degré-ordre \(2.4\) et du degré-ordre \(3.4\) et deux des degrés-ordres \(4.4\), \(5.4\), \(6.4\), \(7.4\), \(8.4\) respectivement. Il y a aussi un covariant du degré-ordre \(5.2\), mais nul covariant quadratique d'un degré inférieur à 5 et, comme on le sait bien \emph{à priori}, nul covariant de l'ordre impair 1 ou 3.

En combinant ensemble ces covariants et invariants, on peut obtenir trente-deux covariants composés, chacun du degré-ordre \(10.4\), car
\[\begin{array}{lcl} 2 & \text{peut être formé avec} & 2, \\ 3 & \text{„} & 3, \\ 4 & \text{„} & 4 \text{ et } 2, 2, \\ 5 & \text{„} & 5 \text{ et } 3, 2, \\ 6 & \text{„} & 6; \quad 4, 2; \quad 3, 3; \quad 2, 2, 2, \\ 7 & \text{„} & 7; \quad 5, 2; \quad 4, 3; \quad 3, 2, 2, \\ 8 & \text{„} & 8; \quad 6, 2; \quad 5, 3; \quad 4, 4; \quad 4, 2, 2; \quad 3, 3, 2; \quad 2, 2, 2, 2. \end{array}\]

\NFolio{S3}{482}Donc les covariants irréductibles des ordres\Sic{442} 8, 7, 6, 5, 4 donnent naissance à \(2(1 + 1 + 2 + 2 + 4)\), c'est-à-dire vingt covariants du degré-ordre \(10.4\), et les covariants irréductibles des ordres\Sic{443} 2 et 3 à \(4 + 7\), c'est-à-dire dix\Sic{444} covariants de ce même degré-ordre, et il y en a aussi un de plus qui s'obtient en prenant le carré du covariant irréductible du degré-ordre \(5.2\). Le nombre total est donc \(20 + 11 + 1 = 32\).

Je me propose d'établir catégoriquement que ces formes sont linéairement indépendantes entre elles. En suivant la notation de M. von Gall, on aura
\[\begin{array}{llc} & & \text{Degré-ordre} \\ f & & 1.8 \\ i & = (f, f)_4 & 2.8 \\ k & = (f, f)_6 & 2.4 \\ \Delta & = (k, k)_2 & 4.4 \\ A & = (f, f)_8 & 2.0 \\ B & = (f, i)_8 & 3.0 \\ C & = (k, k)_4 & 4.0 \\ f_4 & = (f, k)_4 & 3.4 \\ i_4 & = (i, k)_4 & 4.4 \\ f_{k,2} & = (f_4, k)_2 & 5.4 \\ f_{k,3} & = (f_4, k)_3 & 5.2 \\ f_{k,k} & = (f, k^2)_8 & 5.0 \\ f_{\Delta} & = (f, \Delta)_4 & 5.4 \\ i_{k,2} & = (i_4, k)_2 & 6.4 \\ i_{k,k} & = (i_4, k)_4 & 6.0 \\ i_{\Delta} & = (i, \Delta)_4 & 6.4 \\ f_{k,\Delta} & = (f_4, \Delta)_4 & 7.0 \\ i_{k,\Delta} & = (i_4, \Delta)_4 & 8.0 \end{array}\]

Dans cette table, \(f\) représente la forme primitive \(\ast(x, y)^8\) et, en général, \((\phi, \psi)_{\mu}\) signifie l'invariant linéo-linéaire par rapport à \(u\), \(v\) des deux formes
\[\left(u\frac{d}{dx} + v\frac{d}{dy}\right)^{\mu} \phi, \quad \left(u\frac{d}{dx} + v\frac{d}{dy}\right)^{\mu} \psi.\]

Je ne donne pas la genèse du covariant du degré-ordre \(7.4\) ni de celui du degré-ordre \(8.4\), car, par la méthode dont je vais me servir, on n'aura pas occasion d'introduire explicitement ces deux formes dans le calcul.

Je commence en attribuant à \(f\) la forme spéciale
\[(0, r, s\Sic{445}, 0, 0, 0, 0, 0, 1 \Qbr x, y)^8,\]
c'est-à-dire
\[8rx^7y + 28sx^6y^2\Sic{446} + y^8.\]
Cette supposition réduira à zéro, comme on va le voir, les trois invariants des degrés 2, 3, 4 respectivement.

\NFolio{S3}{483}En suivant les indications de la table donnée et en négligeant des multiplicateurs numériques, on trouvera facilement
\[\begin{array}{lll} A & = (f, f)_8 & = 0, \\ i & = (f, f)_4 & = 3r^2x^8 + 4qx^3y^5 + br^2\Sic{447}x^2y^6, \\ B & = (i, f)_8 & = 0, \\ k & = (f, f)_6 & = 2qxy^3 + ry^4, \\ i_4 & = (i, k)_4 & = 84r^3x^4 - q^2y^4, \\ C & = (k, k)_4 & = 0, \\ \Delta & = (k, k)_2 & = q^2y^4, \\ i_{k,k} & = (i_4, k)_4 & = r^4, \\ f_{k,k} & = (f, k^2)_8 & = q^2r, \\ i_{k,\Delta} & = (i_4, \Delta)_4 & = q^2r^3, \\ f_4 & = (f, k)_4 & = q^2x^4 - 4qrx^3y, \\ f_{k,2} & = (f_4, k)_2 & = 2q^3x^3y - q^2rx^2y^2 - 4qr^2xy^3, \\ f_{k,\Delta} & = (f_4, \Delta)_4 & = q^4, \\ f_{\Delta} & = (f, \Delta)_4 & = 2q^3x^3y + 3q^2rx^2y^2, \\ f_{k,3} & = (f_4, k)_3 & = q^4xy + q^3ry^2. \end{array}\]

Or, soit \(\Omega\) la fonction (si une telle existe) du degré-ordre \(10.4\), composée avec les produits des invariants et covariants irréductibles de \(\ast(x, y)^8\), qui est identiquement égale à zéro.

Les seuls termes dans \(\Omega\) qui continueront à subsister pour la forme spéciale attribuée à \(f\) seront (en addition au carré du covariant du degré-ordre \(5.2\)) des multiples numériques des produits des invariants irréductibles des degrés 5, 6, 7, 8 multipliés respectivement par chacun des deux covariants du degré 5, par chacun des deux covariants du degré 4, par le covariant du degré 3 et par le covariant du degré 2.

On obtiendra ainsi les sept expressions suivantes:
\[q^8x^2y^2 + 2q^7rxy^3 + q^6r^2y^4, \tag{1}\]
\[2q^5rx^3y - q^4r^2x^2y^2 - 4q^3r^3xy^3, \tag{2}\]
\[2q^5rx^3y + 3q^4r^2x^2y^2, \tag{3}\]
\[84r^7x^4 - q^2r^4y^4, \tag{4}\]
\[q^2r^4y^4, \tag{5}\]
\[q^6x^4 - 4q^5rx^3y, \tag{6}\]
\[2q^3r^3xy^3 + q^2r^4y^4. \tag{7}\]

Supposons que les multiplicateurs numériques, dans \(\Omega\), de ces fonctions soient \(\mu_1\), \(\mu_2\), \(\mu_3\), \(\mu_4\), \(\mu_5\), \(\mu_6\), \(\mu_7\) respectivement. Alors, en se souvenant que \(\Omega\) est identiquement zéro, on voit immédiatement que \(\mu_1 = 0\), et à cause du \NFolio{S3}{484}terme seul \(r^7x^4\) dans (4), que \(\mu_4 = 0\), et, à cause du terme seul \(q^6x^4\) dans (6), que \(\mu_6 = 0\), et conséquemment, à cause des termes \(q^5rx^3y\) et \(q^4r^2x^2y^2\) dans (2) et (3), que \(\mu_2 = 0\), \(\mu_3 = 0\). Il ne reste donc que \(\mu_5\) et \(\mu_7\) à considérer, lesquels évidemment, à cause du terme \(q^3r^3xy^3\) dans (7), seront tous les deux zéro.

Ainsi on voit que l'expression \(\Omega\) ne peut contenir que des multiples des invariants irréductibles \(A\), \(B\) et \(C\).

Pour démontrer que \(\Omega\) ne contient pas de termes qui ne contiennent ni \(A\) ni \(B\), considérons la forme spéciale nouvelle
\[f = x^8 + 8\lambda x^7y + 8\mu xy^7 + y^8,\]
où je suppose que \(\lambda\mu\) est égal à \(\frac{1}{8}\).

Alors
\[\begin{array}{lll} A & = (f, f)_8 & = 1 - 8\lambda\mu = 0, \\ i & = (f, f)_4 & = 4\mu x^5y^3 + x^4y^4 + 4\lambda x^3y^5, \\ B & = (i, f)_8 & = 0, \\ K\Sic{448} & = (f, f)_6 & = 16\mu x^3y + 6x^2y^2 + 16\lambda xy^3, \\ C & = (k, k)_4 & = -64\mu\lambda + 3 = -5, \\ \Delta & = (k, k)_2 & = 96\mu^2x^4 + 48\mu x^3y - 6x^2y^2 + 48\lambda xy^3 + 96\lambda^2y^4, \\ i_4 & = (i, k)_4 & = 20\mu^2x^4 - 4\mu x^3y + 24x^2y^2 - 4\lambda xy^3 + 20\lambda^2y^4, \\ i_{\Delta} & = (i, \Delta)_4 & = (48\mu^2 - 30\mu)x^4 + \ldots + (48\lambda^2 - 30\lambda)y^4, \\ i_{k,2} & = (i_4, k)^2\Sic{449} & = 28\mu^2x^4 + \ldots + 28\lambda^2y^4, \end{array}\]
et les seuls termes qui peuvent subsister dans \(\Omega\) (vu qu'on a démontré que \(\mu_1\), \(\mu_2\), \(\ldots\), \(\mu_7\) sont égaux chacun à zéro) seront des multiples numériques de \(C^2k\), \(Ci_{k,2}\), \(Ci_{\Delta}\).

Mais le terme \(\mu x^4\) paraît seulement dans \(i_{\Delta}\), et \(\mu^2x^4\) ne paraît pas dans \(k\); conséquemment les trois termes doivent disparaître spontanément.

Il s'ensuit que \(\Omega\) peut être mis sous la forme \(AV + BU\), où \(U\) et \(V\) sont des covariants du degré 7 et 8 respectivement, et, puisque \(AV + BU\) est identiquement zéro, il faut que \(\frac{V}{B} + \frac{U}{A} = 0\), où \(\frac{V}{B}\) et \(\frac{U}{A}\) sont tous les deux covariants entiers, c'est-à-dire qu'on aura une équation de l'ordre 5 entre les covariants irréductibles, ce qui impliquerait un rapport numériquement linéaire entre les valeurs générales de \(Af_4\) et \(Bk\), ce qui est évidemment absurde. Donc l'expression supposée \(\Omega\) ne peut pas exister, et les trente-deux covariants composés du degré-ordre \(10.4\), dont j'ai parlé, seront linéairement indépendants entre eux, pourvu, du moins, que nul rapport linéaire ne lie ensemble les invariants dont nul n'est d'un degré aussi élevé que 8; évidemment, le seul rapport possible de cette nature serait de la forme \(C^2 =\) une fonction de \(A\) et \(B\), mais on a vu que \(A\) et \(B\) peuvent disparaître sans que \(C\) disparaisse. Donc un tel rapport ne peut pas avoir \NFolio{S3}{485}lieu, et les trente-deux covariants dont il est question sont linéairement indépendants.

Or, par le théorème célèbre de M. Cayley (dont l'exactitude a été établie catégoriquement dans le \emph{Journal de Borchardt} et dans le \emph{Philosophical Magazine}), on sait que le nombre total des covariants du degré-ordre \(10.4\) linéairement indépendants les uns des autres, appartenant au quantic de l'ordre 8, est représenté par \(\left(\frac{ij - \epsilon}{2}; i, j\right) - \left(\frac{ij - \epsilon}{2} - 1; i, j\right)\), où \(i = 8\), \(j = 10\), \(\epsilon = 4\), et où, en général, \((w : i, j)\) signifie le nombre de représentation de \(w\) comme somme de \(j\) ou moins de \(j\), chiffres dont nul n'excède 8 en grandeur, c'est-à-dire, selon un théorème bien connu d'Euler, sera le coefficient de \(t^{\frac{8.10 - 4}{2}}\), c'est-à-dire de \(t^{38}\), dans le développement en série de puissances ascendantes de \(t\) de la fraction
\[\frac{(1 - t^{11})(1 - t^{12})(1 - t^{13})(1 - t^{14})(1 - t^{15})(1 - t^{16})(1 - t^{17})(1 - t^{18})}{(1 - t^2)(1 - t^3)(1 - t^4)(1 - t^5)(1 - t^6)(1 - t^7)(1 - t^8)},\]
ce qu'on trouvera égal à 32. Conséquemment, un covariant quelconque du degré-ordre \(10.4\) sera une fonction linéaire des trente-deux composés dont j'ai parlé, et ne peut pas être irréductible, ce qu'il fallait démontrer.

\ShortRule
Il existe, dans la Note sur ce sujet insérée dans les \emph{Comptes rendus} du 25 juillet dernier, des erreurs de calcul qui rendent la conclusion que je voulais établir tout à fait illusoire; cependant j'ai réussi, par le travail plus pénible qui suit, à parvenir au même résultat.

Je prends \((0,\penalty300  b,\penalty300  2c,\penalty300  d,\penalty300  0,\penalty300  0,\penalty300  0,\penalty300  0,\penalty300  1 \Qbr x,\penalty300  y)^8\) avec la condition \(bd = 3c^2\) pour la forme spéciale de \(f\). Alors les invariants du deuxième et du troisième degré, comme on va voir, deviendront nuls; les invariants des degrés 3, 4\Sic{450}, 5, 6, 7, 8 ne seront pas nuls, et, en les combinant avec les deux covariants des \emph{degrés-ordres} \(7.4\), \(6.4\), \(5.4\) et avec les seuls covariants des degrés-ordres \(4.4\), \(3.4\) dans toutes les manières possibles pour former 1 covariant du degré-ordre \(10.4\), on aura 9 covariants de ce type, de sorte que, en y ajoutant le carré du covariant du degré-ordre \(5.2\), il y aura en tout 10 covariants composés du degré-ordre \(10.4\), dans lesquels les invariants des degrés 2 et 3 ne figurent pas.

Je vais démontrer qu'aucun de ces 10 covariants ne peut paraître dans la fonction \(\Omega\) (voir \emph{Comptes rendus}, p. 194), et conséquemment cette fonction, si elle existe, contiendra dans chaque terme ou l'invariant du deuxième degré ou l'invariant du troisième, et conduira à une équation syzygétique du degré-ordre \(5.4\), comme je l'ai déjà remarqué, à moins qu'elle ne soit un multiple exact de l'un ou l'autre de ces 2 invariants, dans lequel cas il\Sic{451} conduira à une telle équation du degré-ordre \(8.4\) ou \(7.4\).

\NFolio{S3}{486}Mais, en tout cas, il y aura un rapport syzygétique d'un degré-ordre inférieur à \(10.4\) entre les covariants composés, ce qui, selon la loi de Cayley dont j'ai parlé, aurait pour effet d'augmenter le nombre de covariants irréductibles trouvés également par M. Von Gall et moi-même, et dont l'exactitude n'a pas été discutée. Donc tout se ramène à prouver que les 10 covariants composés du degré-ordre \(10.4\), qui correspondent à la forme spéciale que j'ai adoptée, sont linéairement indépendants l'un de l'autre, ce que je vais établir.

On trouvera facilement, pour la forme spéciale supposée,
\[\begin{aligned} & I_2 = 0, \quad I_3 = bd - 3c^2 = 0, \quad I_4 = cd^2, \quad I_5 = d^4, \\ & I_6 = c^4, \quad I_7 = b^4 + 200c^3d^2, \quad I_8 = b^2c^3, \end{aligned}\]
où \(I_j\) signifie un invariant du degré \(j\), et en suivant la notation et les procédés de M. Von Gall, négligeant, en outre, des multiplicateurs numériques,
\[\begin{aligned} k & = (-20d^2, 0, 0, b, 4c \Qbr x, y)^4, \\ \Delta & = (0, 90c^2d, 40cd^2, 0, 3b^2 \Qbr x, y)^4, \\ f_4 & = (b^2, bc, c^2, -c\delta, 5\delta^2\Sic{452} \Qbr x, y)^4, \\ f_{k,2} & = (-120c^2d^2, 3b^3 + 60cd^3, 6b^2c - 100d^4, 9bc^2, 60c^3 \Qbr x, y)^4, \\ f_{k,3} & = (b^3 - 20cd^3, b^2c + 50d^4, bc^2 \Qbr x, y)^2, \\ f_{\Delta} & = (40c^2d^2, b^3 + 80cd^3, 2b^2c, 3bc^2, 0 \Qbr x, y)^4, \\ i_{\Delta} & = (240cd^4, 21bc^3, -6x^4\Sic{453}, -120c^3d, -120c^2d^2\Sic{454} \Qbr x, y)^4, \\ i_4 & = (33bc^3\Sic{455}, 92c^2d, 72cd^2, 140d^3, 4b^2 \Qbr x, y)^4, \\ i_{k,2} & = (-360cd^4, 42bc^3 - 350d^5, 49c^4, 19c^3d, -138c^2d^2 \Qbr x, y)^4. \end{aligned}\]

Désignons \(b^6x^4 + 4b^5cx^3y + 6b^4c^2x^2y^2\), \(c^7x^4\), \(c^2d^6\Sic{456}\), \(4c^6dx^3y\), \(4cd^7x^3y_1\Sic{457}\), \(6c^5d^2x^2y^2\); \(6d^8x^2y^2\), \(4d^8xy^3\Sic{458}\), \(4b^3c^3xy^3\); \(b^2c^4y^4\), \(c^3d^4y^4\) par les lettres \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\epsilon\), \(\eta\), \(\zeta\), \(\theta\), \(\kappa\)\Sic{459}, \(\lambda\), \(\mu\) et, au lieu des valeurs actuelles des covariants composés du degré-ordre \(10.4\), prenons leurs valeurs par rapport au module 11; alors on trouvera que les valeurs peuvent être représentées par le Tableau suivant:
\[\begin{array}{ccccccccccc} \alpha. & \eta. & \theta. & \beta. & \lambda. & \gamma. & \delta. & \epsilon. & \zeta. & \kappa. & \mu. \\ 3 & 6 & 3 & 5 & 3 & 1 & 1 & 3 & 2 & 10 & . \\ 1 & . & 8 & 7 & 1 & . & 6 & . & 2 & 9 & 10 \\ . & 10 & . & . & . & 1 & 4 & 5 & 10 & 5 & 5 \\ . & . & 1 & 7 & 4 & . & . & . & . & . & . \\ . & . & . & 6 & 4 & . & 4 & . & 6 & 8 & . \\ . & . & . & . & 3 & . & 2 & . & 7 & . & . \\ . & . & . & . & . & 2 & . & . & . & 3 & 4 \\ . & . & . & . & . & 7 & 5 & 3 & 7 & 9 & . \\ . & . & . & . & . & 9 & 8 & . & 8 & 1 & 9 \\ . & . & . & . & . & 3 & 5 & 2 & 5 & 8 & 5 \end{array}\] \NFolio{S3}{487}où la première ligne des chiffres représente la fonction
\[3\alpha + 6\eta + 3\theta + \ldots + 10\kappa,\]
la seconde,
\[\alpha + 8\theta + \ldots + 9\kappa + 10\mu,\]
et ainsi pour toutes les autres.

Il ne reste donc qu'à examiner si les déterminants mineurs du \emph{matrix} écrit au-dessus de l'ordre 10 s'évanouissent tous par rapport au module 11; sinon les 10 fonctions seront nécessairement indépendantes par rapport au module 11 et à plus forte raison absolument aussi: or ce petit problème numérique se ramène facilement à la question de déterminer si les déterminants mineurs de l'ordre 5 du \emph{matrix}
\[\begin{vmatrix} 5 & 2 & . & . & 5 & . \\ 2 & . & . & . & 3 & 4 \\ 7 & 5 & 3 & 7 & 9 & . \\ 9 & 8 & . & 8 & 1 & 9 \\ 3 & 5 & 2 & 5 & 8 & 5 \end{vmatrix}\]
s'évanouissent tous par rapport au module 4\Sic{460}, ce qui ne peut avoir lieu si le déterminant
\[\begin{vmatrix} 2 & . & . & . & . \\ . & . & . & 1 & 4 \\ 5 & 3 & 7 & 2 & . \\ 8 & . & 8 & 3 & 9 \\ 5 & 2 & 5 & 5 & 5 \end{vmatrix},\]
ou bien si le déterminant
\[\begin{vmatrix} . & . & 1 & 4 \\ 3 & 7 & 2 & . \\ . & 8 & 3 & 9 \\ 2 & 5 & 5 & 5 \end{vmatrix},\]
ou finalement si le déterminant
\[\begin{vmatrix} 3 & 7 & 8 \\ . & 8 & 3 \\ 2 & 5 & 4 \end{vmatrix},\]
c'est-à-dire si le nombre \(51 - 86\) ou bien \(-35\) ne contient pas 11. Donc les 10 fonctions dont je parle sont linéairement indépendantes entre elles. Mais il serait très périlleux d'admettre cette preuve sans confirmation de l'exactitude des chiffres qui résultent de l'immense calcul dont je n'ai qu'indiqué la marche. En effet, j'ai consacré de longues heures à la confirmation de chaque pas de ce calcul, et j'ai appelé à mon aide un calculateur \NFolio{S3}{488}habile; mais ce qui est le plus important, j'ai pu le vérifier de la manière suivante.

J'ai calculé pour ma forme spéciale la valeur du covariant \(i_4''\), donné par M. Von Gall et jusqu'à présent trouvé par lui irréductible; cette valeur est
\[\left(\begin{matrix} -128520c^7 - 25600c^2d^6, & 37590c^6d^2\Sic{461}, & -10920c^5d^2, \\ 63b^3c^3 - 25000c^4d^3, & 1638b^2c^4\Sic{462} + 9600c^3d^4 & \end{matrix}\right) (x, y)^4.\]

En combinant cette fonction avec les dix autres du même type, on obtiendra un déterminant de l'ordre 11 qui doit s'évanouir si mes chiffres sont exacts.

J'ai calculé très consciencieusement la valeur de ce déterminant par rapport aux modules 11, 13, 17, et comme, dans les trois cas, j'ai trouvé que la valeur de ce déterminant se divise par le module, je crois que l'exactitude de mes chiffres est parfaitement démontrée, et qu'on peut rester tout à fait convaincu que l'existence d'un covariant irréductible du degré-ordre \(10.4\) appartenant au quantic octavique est impossible. Les détails du calcul vont être fournis au prochain fascicule de l'\emph{American Mathematical Journal}.

\UnitStart{65}{PAPER 65}{65. Sur les puissances et les racines de substitutions linéaires}
\NFolio{S3}{562}\PaperTitle{Sur les puissances et les racines de substitutions linéaires}
\SourceLine{\emph{Comptes Rendus}, \textsc{xciv}. (1882), pp. 55--59.}
\textsc{On} sait ce que veut dire un déterminant de substitution. Ces déterminants ne diffèrent nullement, dans leur forme extérieure, des déterminants ordinaires, que l'on peut nommer \emph{déterminants absolus}, mais les lois de combinaison ne sont pas les mêmes dans les deux cas. Ainsi, par exemple, l'inverse du déterminant absolu \(\begin{vmatrix} a & \alpha \\ \beta & b \end{vmatrix}\) est
\[\begin{vmatrix} \frac{b}{\Delta} & -\frac{\beta}{\Delta} \\ -\frac{\alpha}{\Delta} & \frac{a}{\Delta} \end{vmatrix}\]
où
\[\Delta=ab-\alpha\beta,\]
tandis que pour ce même déterminant, envisagé comme déterminant de substitution, l'inverse est
\[\begin{vmatrix} \frac{b}{\Delta} & -\frac{\alpha}{\Delta} \\ -\frac{\beta}{\Delta} & \frac{a}{\Delta} \end{vmatrix},\]
et ainsi, en général, l'inverse d'un déterminant de substitution est ce que l'on peut nommer le \emph{transversal} de l'inverse d'un déterminant absolu, c'est-à-dire ce que ce déterminant devient quand, en prenant la diagonale qui joint le premier au dernier terme comme axe, on fait décrire à l'inverse ordinaire une demi-révolution autour de cet axe. De même pour la multiplication de deux déterminants de substitutions \(A\) et \(B\), chacun de l'ordre \(n\); pour obtenir le produit de \(A\) par \(B\), il faut multiplier ensemble le transversal de \(A\) par \(B\), selon la règle ordinaire, ce qui donnera un déterminant \(C'\); \(C\), le transversal de \(C'\), sera le produit de la substitution \(A\) par la substitution \(B\).

Ainsi, tandis que le carré d'un déterminant absolu quelconque est un déterminant symétrique, le carré d'un déterminant non symétrique de substitution reste asymétrique.

\NFolio{S3}{563}Soit un déterminant quelconque donné, et ajoutons le terme \(-\lambda\) à chaque terme diagonal; on obtient ainsi une fonction de \(\lambda\); je nomme les racines de cette fonction racines \emph{lambdaïques} du déterminant donné, et j'obtiens facilement les deux théorèmes suivants:

(1) \emph{Les racines} lambdaïques \emph{de l'inverse d'un déterminant sont les réciproques des racines} lambdaïques \emph{du déterminant lui-même.}

(2) \emph{\(i\) étant un nombre entier et positif quelconque, les \(i^{\text{èmes}}\) puissances des racines} lambdaïques \emph{d'un déterminant} de substitution \emph{sont identiques avec les racines} lambdaïques \emph{de la puissance \(i^{\text{ème}}\) du déterminant.}

En réunissant ces deux énoncés, on parvient à ce théorème plus général:

\emph{\(i\) étant une quantité commensurable quelconque, les \(i^{\text{èmes}}\) puissances des racines} lambdaïques \emph{d'un déterminant de substitution sont identiques avec les racines} lambdaïques \emph{de\Sic{516} \(i^{\text{ème}}\) puissance du déterminant.}

Si le déterminant est symétrique, on n'a pas besoin de le définir comme représentant une substitution, car, pour les déterminants symétriques (qu'ils soient envisagés comme absolus ou comme substitutifs), les lois d'opération deviennent identiques.

Avec l'aide du théorème sur les racines lambdaïques, je parviens facilement à la résolution de ce beau problème:

\emph{Extraire la racine \(\mu^{\text{ième}}\), ou plus généralement trouver la puissance \(i^{\text{ième}}\) d'une substitution donnée, \(i\) étant un nombre commensurable quelconque.}

Voici la solution. Soit \(n\) l'ordre du déterminant de substitution donné.

Soient \(K\) un terme quelconque dans ce déterminant, \(K_{\theta}\) le terme qui occupe, dans la puissance \(\theta^{\text{ième}}\) du déterminant, la même position que \(K\) dans le déterminant lui-même. De plus, soient \(K_0=1\) quand \(K\) est un terme dans la diagonale, et \(K_0=0\) dans tout autre cas. Alors je dis que, pour une valeur commensurable quelconque de \(i\), positive ou négative, en nommant la somme des quantités \(\lambda_2\), \(\lambda_3\), \(\ldots\), \(\lambda_n\), \(S_1\), leur produit, \(S_{n-1}\), et en général la somme de leurs combinaisons binaires, ternaires, etc., \(S_2\), \(S_3\), \(\ldots\) on aura
\[K_i=\Sigma\frac{K_{n-1}-S_1.K_{n-2}+S_2.K_{n-3}-\ldots\pm S_{n-2}.K_1\mp S_{n-1}.K_0}{(\lambda_1-\lambda_2)(\lambda_1-\lambda_3)\ldots(\lambda_1-\lambda_n)}\lambda_1^i,\]
où \(\lambda_1\), \(\lambda_2\), \(\lambda_3\), \(\ldots\), \(\lambda_n\) sont les racines lambdaïques du déterminant donné.

Si l'on fait \(i=\frac{1}{\mu}\), où \(\mu\) est un nombre entier, on voit que le nombre des \(\mu^{\text{ièmes}}\) racines est \(\mu^n\) et consistera en \(\mu^{n-1}\) groupes de \(\mu\) matrices pour chaque groupe, ou\Sic{517} pour le même groupe on passe d'une matrice à une autre, en multipliant chacun des \(n^2\) éléments qu'il contient par la même racine \(\mu^{\text{ième}}\) de l'unité.

Il peut arriver que les racines \emph{lambdaïques} du déterminant ne soient pas toutes inégales; alors la formule générale pour \(K_i\) subira une modification qu'on déduit facilement du théorème général, au moyen de l'introduction de différences infinitésimales entre les racines.

\NFolio{S3}{564}Il y a cependant un cas très particulier qu'on ne doit pas manquer de signaler: c'est le cas où le nombre de solutions devient infini pour une valeur finie de \(i\), où, en effet, le problème à résoudre devient un véritable porisme; dans ce cas, des \(n^2\) quantités qu'on cherche, \(n^2-n\), c'est-à-dire tous les termes qui ne sont pas en diagonale, restent absolument arbitraires. C'est le cas où le déterminant donné est de la forme la plus simple possible, c'est-à-dire où tous les termes qui ne se trouvent pas dans la diagonale du déterminant donné sont des zéros, et tous les termes qui sont dans la diagonale égaux entre eux. Pour plus de clarté, supposons que tous les termes qui ne disparaissent pas sont des \emph{unités.}

(1) Pour que le problème soit résoluble, il faut que \(\mu\) ne soit pas moindre que \(n\).

(2) \(\mu\) n'étant pas inférieur à \(n\), la seule condition nécessaire et suffisante pour que la \(\mu^{\text{ième}}\) puissance du déterminant \(\Delta\) soit de la forme proposée est que les \emph{racines lambdaïques} de \(\Delta\) soient égales respectivement à \(\mu\) \emph{racines distinctes} (choisies à volonté) de l'unité.

Par exemple, si \(n=2\), pour que la \(\mu^{\text{ième}}\) puissance de la substitution \(\begin{vmatrix} a & \alpha \\ \beta & b \end{vmatrix}\) soit de la forme \(\begin{vmatrix} 1 & 0 \\ 0 & 1 \end{vmatrix}\), on n'a qu'à faire les racines de
\[\lambda^2-(a+b)\lambda+ab-\alpha\beta=0,\]
égale\Sic{518} à
\[\cos\frac{2r\pi}{\mu}+i\sin\frac{2r\pi}{\mu},\quad\cos\frac{2s\pi}{\mu}+i\sin\frac{2s\pi}{\mu},\]
respectivement.

Si l'on veut seulement que la \(\mu^{\text{ième}}\) puissance de \(\begin{vmatrix} a & \alpha \\ \beta & b \end{vmatrix}\) soit de la forme \(\begin{vmatrix} A & 0 \\ 0 & A \end{vmatrix}\), \(A\) étant arbitraire, il suffira que les deux racines de \(\lambda\) soient dans le rapport de 1 à une \(\mu^{\text{ième}}\) racine imaginaire quelconque de l'unité, de sorte qu'on peut mettre
\[\begin{aligned} &\lambda_1=k\left(\cos\frac{r\pi}{\mu}+i\sin\frac{r\pi}{\mu}\right), \\ &\lambda_2=k\left(\cos\frac{r\pi}{\mu}-i\sin\frac{r\pi}{\mu}\right), \end{aligned}\]
ce qui donne pour la seule condition nécessaire et suffisante
\[(a+b)^2=4\left(\cos\frac{r\pi}{\mu}\right)^2(ab-\alpha\beta).\]
C'est la solution bien connue du problème soulevé et résolu par le célèbre M. Babbage, dans son traité \emph{Sur le Calcul des Fonctions: Trouver}
\[\phi(x)=\frac{ax+\alpha}{bx+\beta}\Sic{519},\]
\emph{tel que \(\phi^{\mu}(x)=x\).} La même question a été bien plus récemment considérée de nouveau par M. Serret (voir son \emph{Cours d'Algèbre supérieure}, t. \textsc{ii}. pp. 356--362).

\UnitStart{66}{PAPER 66}{66. Sur les racines des matrices unitaires}
\NFolio{S3}{565}\PaperTitle{Sur les racines des matrices unitaires}
\SourceLine{\emph{Comptes Rendus}, \textsc{xciv}. (1882), pp. 396--399.}
\textsc{Une} matrice dont les termes sont tous des zéros, sauf toutefois les termes de la diagonale principale, qui ont\Sic{520} des unités, constitue ce que je nomme une \emph{matrice unitaire.}

Je suppose une telle matrice (assujettie à la loi de multiplication donnée par la combinaison des substitutions linéaires) de l'ordre \(n\). On peut demander quelle est la forme d'une autre matrice \(M\) du même ordre \(n\), telle que la \(i^{\text{ème}}\) puissance de \(M\) soit une matrice unitaire.

J'ai donnée\Sic{521} une solution de cette question dans ma précédente Note.

Cette solution n'exige que \(n\) conditions, qui doivent être remplies par \(n^2\) éléments de \(M\); mais, chose remarquable, ce n'est pas la solution la plus générale. Je vais à présent donner toutes les solutions dont la question est susceptible. Soient \(\nu_1\), \(\nu_2\), \(\nu_3\), \(\ldots\), \(\nu_k\) des nombres entiers et positifs quelconques dont la somme est \(n\), et \(\rho_1\), \(\rho_2\), \(\ldots\), \(\rho_k\), \(k\) quelconques des \(i^{\text{èmes}}\) racines de l'unité. Soit \(M_{\lambda}\) la matrice \(M\) affectée de l'indice \(\lambda\), c'est-à-dire modifiée par l'addition de \(-\lambda\) à chacun des \(n\) termes de la diagonale.

Considérons les systèmes de matrices mineurs\Sic{522} de \(M\Sic{523}\), de l'ordre
\[n-\nu_1+1, n-\nu_2+1, \ldots, n-\nu_k+1\]
respectivement; et prenons \(M\) tel que
\[\lambda-\rho_1, \lambda-\rho_2, \ldots, \lambda-\rho_k\]
soient facteurs de chaque mineur du premier, du second, \(\ldots\), du \(k^{\text{ième}}\) de ces systèmes respectivement; alors \(M\) sera une racine \(i^{\text{ème}}\) de la matrice unitaire de l'ordre \(n\).

Ainsi, pourvu que \(i\) soit égal ou supérieur à \(n\), il y aura autant de \emph{genres} de racines \(i^{\text{èmes}}\) de cette matrice qu'il y a de partitions indéfinies de \(n\).

\NFolio{S3}{566}Le genre principal (\emph{summum genus}) sera celui qui correspond à la partition de \(n\) en \(n\) unités, et le nombre de conditions exigées sera \(n\).

Le genre le plus bas (\emph{infimum genus}) sera celui où \(n\) est laissé sans décomposition, et le nombre de conditions pour ce cas sera \(n^2\).

En général, à \(n=\nu_1+\nu_2+\ldots+\nu_k\) on aura une solution pour laquelle le nombre de conditions exigées sera \(\nu_1^2+\nu_2^2+\ldots+\nu_k^2\), de sorte qu'il restera \(2\Sigma\nu_1\nu_2\) constantes arbitraires dans \(M\).

Si \(i\) est moindre que \(n\), quelques-uns des genres manqueront, mais il y en aura toujours quelques-uns qui resteront. Ainsi, par exemple, si \(n=3\) et \(i=2\), le \emph{summum genus}, qui suppose l'existence de trois racines distinctes des racines quadratiques de l'unité, cesse nécessairement d'exister; mais on aura une valeur de \(M\) pour laquelle tous les mineurs premiers de \(M_{\lambda}\) contiendront le facteur \(\lambda-1\), et une autre valeur de \(M\) (du même genre) pour laquelle tous ces déterminants contiendront le facteur \(\lambda+1\).

En effet, la matrice trouvée par M. Cayley, dans son Mémoire sur les matrices (\emph{Philosophical Transactions}, 1858),
\[\begin{vmatrix} \frac{\alpha}{\alpha+\beta+\gamma}, & \frac{-(\beta+\gamma)}{\alpha+\beta+\gamma}\frac{\nu}{\mu}, & \frac{-(\beta+\gamma)}{\alpha+\beta+\gamma}\frac{\nu}{\mu}\Sic{524} \\ -\frac{(\gamma+\alpha)}{\alpha+\beta+\gamma}\frac{\mu}{\nu}, & \frac{\beta}{\alpha+\beta+\gamma}, & \frac{-(\gamma+\alpha)}{\alpha+\beta+\gamma}\frac{\lambda}{\mu}\Sic{525} \\ -\frac{\alpha+\beta}{\alpha+\beta+\gamma}\frac{\mu}{\nu}\Sic{526}, & \frac{-(\alpha+\beta)}{\alpha+\beta+\gamma}\frac{\nu}{\lambda}, & \frac{\gamma}{\alpha+\beta+\gamma} \end{vmatrix},\]
sera la matrice \(M\), telle que chaque mineur de \(M_{\rho}\) contiendra \((\rho-1)\); de même chaque mineur de \((-M)_{\rho}\) contiendra \(\rho+1\); on remarquera que 1 et \(-1\) sont les racines carrées de l'unité, et l'on vérifiera aisément que \(M^2\) ou, ce qui revient au même, \(\Phi\Sic{527}(-M)^2\) ont tous les deux la forme
\[\begin{vmatrix} 1 & 0 & 0 \\ 0 & 1 & 0 \\ 0 & 0 & 1 \end{vmatrix}.\]

Le genre \emph{infime} de solution sera
\[M=\begin{vmatrix} p & 0 & 0 \\ 0 & q & 0 \\ 0 & 0 & r \end{vmatrix}\]
où
\[p^2=1,\quad q^2=1,\quad r^2=1.\]

Il y a une théorie analogue pour l'extraction des racines de la matrice \emph{zéroïdale}, c'est-à-dire où tous les termes de la matrice sont des zéros, ce qui constitue encore un nouveau cas de porisme dans la théorie de l'extraction des racines des matrices.

\NFolio{S3}{567}Je n'entrerai pas dans les détails de cette question: il suffit de l'indiquer par le cas le plus frappant; je dis que, si \(M\) est une matrice de l'ordre \(n\) telle que le déterminant de \(M_{\rho}\) soit de la forme \(\rho^n\) (ce qui n'exige que la satisfaction de \(n\) conditions entre les \(n^2\) termes de \(M\)), \(M^n\) sera une matrice zéroïdale. Ainsi, par exemple,
\[\begin{vmatrix} a & a\frac{\lambda}{\mu} \\ -a\frac{\mu}{\lambda} & -a \end{vmatrix}^2=\begin{vmatrix} 0 & 0 \\ 0 & 0 \end{vmatrix}.\]

De même, comme solution particulière du cas de \(n=3\), on trouve que si 1, \(\rho\), \(\rho^2\) sont les trois racines de l'unité,
\[\begin{vmatrix} (\rho-\rho^2)(c-b) & \frac{\mu}{\lambda}(a+\rho b+\rho^2c) & -\frac{\nu}{\mu}\Sic{528}(a+\rho^2b+\rho c) \\ -\frac{\lambda}{\mu}(a+\rho^2b+\rho c) & (\rho-\rho^2)(a-c) & \frac{\nu}{\mu}(a+\rho b+\rho^2c) \\ \frac{\lambda}{\mu}\Sic{529}(a+\rho b+\rho^2c) & -\frac{\mu}{\lambda}\Sic{530}(a+\rho^2b+\rho c) & (\rho-\rho^2)(b-a) \end{vmatrix}^3=\begin{vmatrix} 0 & 0 & 0 \\ 0 & 0 & 0 \\ 0 & 0 & 0 \end{vmatrix}.\]

Je terminerai en ajoutant que j'ai déjà établi une théorie fonctionnelle générale des matrices, et que je ne regarde plus celles-ci comme des schemata d'éléments, mais comme des communautés, ou, si l'on veut, comme des quantités complexes.

Cette théorie n'est pas même bornée au cas de matrices simples. On peut faire subir à des lois générales d'Analyse les quantités complexes où chaque terme d'un complexe de l'ordre \(m\) est lui-même un complexe de l'ordre \(m'\), et chaque élément de ces nouveaux complexes encore un complexe de l'ordre \(m''\), etc., de sorte qu'on a des complexes de rangs successifs qu'on peut prolonger indéfiniment.

\clearpage\endgroup
\pagestyle{guide}
\Drop{glossary}{0}{Glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{Glossary for the French papers}
\noindent Sylvester wrote on the same subjects in English, and the translation uses his own English words wherever he has them. Each entry leads to a page where the word stands in the French text and to the same page in English. The last column names a page of this volume on which he uses the English word himself, and the places where he explains it.\par\medskip
\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.31\linewidth][l]{French}\makebox[.29\linewidth][l]{English}In his own words}\par\smallskip\Rule
\Subhead{Forms, invariants and covariants}
\GRow{1}{\Go{fr-f-S3-105}{quantic; forme; forme binaire, ternaire}}{\Go{en-f-S3-105}{quantic; form; binary, ternary form}}{\Go{en-f-S3-10}{p.~10}. He uses “quantic” in both languages.}
\GRow{2}{\Go{fr-f-S3-55}{invariant, covariant, contrevariant (contravariant)}}{\Go{en-f-S3-55}{invariant, covariant, contravariant}}{\Go{en-f-S3-207}{p.~207}}
\GRow{3}{\Go{fr-f-S3-58}{Grundform, Grundformen}}{\Go{en-f-S3-58}{Grundform, Grundformen}}{\Go{en-f-S3-103}{p.~103}. A German word that he takes into his French.}
\GRow{4}{\Go{fr-f-S3-53}{forme (invariant, covariant) fondamentale, irréductible, élémentaire}}{\Go{en-f-S3-53}{fundamental, irreducible, elementary form (invariant, covariant)}}{\Go{en-f-S3-101}{p.~101}. He distinguishes the three words.}
\GRow{5}{\Go{fr-f-S3-52}{linéairement indépendant; linéairement liés; liaison linéaire}}{\Go{en-f-S3-52}{linearly independent; linearly connected; linear connection}}{\Go{en-f-S3-120}{p.~120}}
\GRow{6}{\Go{fr-f-S3-93}{degré; ordre; degré-ordre; poids; type; étendue}}{\Go{en-f-S3-93}{degree; order; deg-order; weight; type; extent}}{\Go{en-f-S3-498}{p.~498}}
\GRow{7}{\Go{fr-f-S3-58}{différentiant; différentiant en x}}{\Go{en-f-S3-58}{differentiant; differentiant in x}}{\Go{en-f-S3-90}{p.~90}. The first coefficient of a covariant.}
\GRow{8}{\Go{fr-f-S3-107}{dérivée invariantive; forme invariantive dérivée; actions mutuelles}}{\Go{en-f-S3-107}{invariantive derivative; derived invariantive form; mutual actions}}{\Go{en-f-S3-209}{p.~209}}
\GRow{9}{\Go{fr-f-S3-60}{syzygie; syzygant; syzygétique, asyzygétique}}{\Go{en-f-S3-60}{syzygy; syzygant; syzygetic, asyzygetic}}{\Go{en-f-S3-10}{p.~10}; explained on \Go{en-f-S3-95}{p.~95}}
\GRow{10}{\Go{fr-f-S3-55}{combinant; émanant; osculant; discriminant; résultant}}{\Go{en-f-S3-55}{combinant; emanant; osculant; discriminant; resultant}}{\Go{en-f-S3-181}{p.~181}}
\GRow{11}{\Go{fr-f-S3-64}{hessien, hessienne; jacobien}}{\Go{en-f-S3-64}{Hessian; Jacobian}}{\Go{en-f-S3-125}{p.~125}}
\GRow{12}{\Go{fr-f-S3-260}{catalecticant}}{\Go{en-f-S3-260}{catalecticant}}{\Go{en-f-S3-193}{p.~193}}
\GRow{13}{\Go{fr-f-S3-53}{invariant primaire, secondaire; radicaux primaires; primaires, secondaires; adjoints, auxiliaires}}{\Go{en-f-S3-53}{primary, secondary invariant; primary radicals; primaries, secondaries; adjoints, auxiliaries}}{\Go{en-f-S3-28}{p.~28}; explained on \Go{en-f-S3-110}{p.~110}}
\GRow{14}{\Go{fr-f-S3-108}{formes associées; système associé}}{\Go{en-f-S3-108}{associated forms; associated system}}{}
\GRow{15}{\Go{fr-f-S3-52}{fonction génératrice; fraction génératrice; la génératrice}}{\Go{en-f-S3-52}{generating function; generating fraction; the generating function}}{\Go{en-f-S3-196}{p.~196}}
\GRow{16}{\Go{fr-f-S3-58}{fraction génératrice canonique, réduite}}{\Go{en-f-S3-58}{canonical, reduced generating fraction}}{}
\GRow{17}{\Go{fr-f-S3-58}{tamisage, tamisement; tamiser}}{\Go{en-f-S3-58}{tamisage; to sift}}{\Go{en-f-S3-196}{p.~196}; explained on \Go{en-f-S3-58}{p.~58}. The sifting of the terms of the generating function; his own word.}
\GRow{18}{\Go{fr-f-S3-95}{échelle fondamentale}}{\Go{en-f-S3-95}{fundamental scale}}{\Go{en-f-S3-12}{p.~12}. The finite list of forms from which all others are built.}
\GRow{19}{\Go{fr-f-S3-111}{excès}}{\Go{en-f-S3-111}{excess}}{\Go{en-f-S3-16}{p.~16}; explained on \Go{en-f-S3-111}{p.~111}}
\GRow{20}{\Go{fr-f-S3-219}{nombre binôme; multiplicateur binôme; forme pleine, forme vide (d'un quantic)}}{\Go{en-f-S3-219}{binomial number; binomial multiplier; full form, empty form}}{explained on \Go{en-f-S3-223}{p.~223}. Full: with the binomial coefficients; empty: without them.}
\GRow{21}{\Go{fr-f-S3-66}{opérateur; opérande; générateur, annulateur}}{\Go{en-f-S3-66}{operator; operand; generator, annihilator}}{}
\Subhead{Determinants and matrices}
\GRow{22}{\Go{fr-f-S3-412}{déterminant; mineur, déterminant mineur, mineur premier}}{\Go{en-f-S3-412}{determinant; minor, minor determinant, first minor}}{\Go{en-f-S3-213}{p.~213}}
\GRow{23}{\Go{fr-f-S3-252}{déterminant gauche; symétrique; composé}}{\Go{en-f-S3-252}{skew determinant; symmetrical; compound}}{\Go{en-f-S3-152}{p.~152}}
\GRow{24}{\Go{fr-f-S3-467}{gnomon; arguments; distribution}}{\Go{en-f-S3-467}{gnomon; arguments; distribution}}{The square with its border that he uses for compound determinants.}
\GRow{25}{\Go{fr-f-S3-459}{étendue et distribution d'un argument}}{\Go{en-f-S3-459}{extent and distribution of an argument}}{}
\GRow{26}{\Go{fr-f-S3-56}{matrice; matrice unitaire; matrice zéro; scalar}}{\Go{en-f-S3-56}{matrix; unitary matrix; zero matrix; scalar}}{\Go{en-f-S3-634}{p.~634}. He calls the unit matrix unitary.}
\GRow{27}{\Go{fr-f-S3-223}{matrice vide; vacuité; nullité, degré de nullité}}{\Go{en-f-S3-223}{vacuous matrix; vacuity; nullity, degree of nullity}}{\Go{en-f-S3-646}{p.~646}. Of a matrix whose determinant is zero.}
\GRow{28}{\Go{fr-f-S3-55}{racine latente; équation latente; équation identique}}{\Go{en-f-S3-55}{latent root; latent equation; identical equation}}{The characteristic roots, or eigenvalues.}
\GRow{29}{\Go{fr-f-S3-563}{racines lambdaïques}}{\Go{en-f-S3-563}{lambdaic roots}}{explained on \Go{en-f-S3-563}{p.~563}. Another name of the latent roots.}
\Subhead{Roots of equations}
\GRow{30}{\Go{fr-f-S3-411}{racine réelle, imaginaire; paires de racines imaginaires}}{\Go{en-f-S3-411}{real, imaginary root; pairs of imaginary roots}}{\Go{en-f-S3-214}{p.~214}}
\GRow{31}{\Go{fr-f-S3-227}{permanence, variation (de signe); double permanence; succession}}{\Go{en-f-S3-227}{permanence, variation (of sign); double permanence; succession}}{\Go{en-f-S3-414}{p.~414}}
\GRow{32}{\Go{fr-f-S3-450}{criterium, criteria; critérium}}{\Go{en-f-S3-450}{criterion, criteria}}{\Go{en-f-S3-10}{p.~10}}
\GRow{33}{\Go{fr-f-S3-111}{limite supérieure, inférieure}}{\Go{en-f-S3-111}{superior, inferior limit}}{\Go{en-f-S3-101}{p.~101}}
\GRow{34}{\Go{fr-f-S3-449}{entrelacement (d'une fonction par rapport à une autre)}}{\Go{en-f-S3-449}{interlacement}}{explained on \Go{en-f-S3-449}{p.~449}}
\GRow{35}{\Go{fr-f-S3-453}{équation séculaire}}{\Go{en-f-S3-453}{secular equation}}{}
\Subhead{Theory of numbers}
\GRow{36}{\Go{fr-f-S3-428}{nombre premier; premiers entre eux; premier à}}{\Go{en-f-S3-428}{prime number, prime; prime to one another; prime to}}{\Go{en-f-S3-325}{p.~325}}
\GRow{37}{\Go{fr-f-S3-429}{module; résidu; reste; congru, congruence; racine primitive}}{\Go{en-f-S3-429}{modulus; residue; remainder; congruent, congruence; primitive root}}{}
\GRow{38}{\Go{fr-f-S3-428}{fonction cyclotomique; indice; période; racine de l'unité}}{\Go{en-f-S3-428}{cyclotomic function; index; period; root of unity}}{\Go{en-f-S3-321}{p.~321}}
\GRow{39}{\Go{fr-f-S3-428}{diviseur intrinsèque, extrinsèque; intérieur, extérieur}}{\Go{en-f-S3-428}{intrinsic, extrinsic divisor; internal, external}}{\Go{en-f-S3-3}{p.~3}; explained on \Go{en-f-S3-428}{p.~428}}
\GRow{40}{\Go{fr-f-S3-433}{aspect (quadratique)}}{\Go{en-f-S3-433}{(quadratic) aspect}}{explained on \Go{en-f-S3-433}{p.~433}}
\GRow{41}{\Go{fr-f-S3-434}{chaîne réductive; chaîne auxiliaire}}{\Go{en-f-S3-434}{reductive chain; auxiliary chain}}{explained on \Go{en-f-S3-434}{p.~434}}
\GRow{42}{\Go{fr-f-S3-58}{progression arithmétique; raison}}{\Go{en-f-S3-58}{arithmetical progression; common difference}}{}
\GRow{43}{\Go{fr-f-S3-52}{partition, partie; partition graphique; rangée; dénumérant}}{\Go{en-f-S3-52}{partition, part; graphical partition; row; denumerant}}{\Go{en-f-S3-241}{p.~241}}
\GRow{44}{\Go{fr-f-S3-58}{série de Farey; fraction continue; réduite; quotient}}{\Go{en-f-S3-58}{Farey series; continued fraction; convergent; quotient}}{}
\Subhead{Geometry and mechanics}
\GRow{45}{\Go{fr-f-S3-70}{droite, ligne droite; plan; surface du 3e degré; courbe du 3e, du 4e degré; conique}}{\Go{en-f-S3-70}{straight line; plane; surface of the 3rd degree; curve of the 3rd, 4th degree; conic}}{}
\Subhead{Analysis}
\GRow{46}{\Go{fr-f-S3-100}{développement; coefficient; série; suite; terme général}}{\Go{en-f-S3-100}{expansion; coefficient; series; sequence (of numbers), succession (of terms); general term}}{}
\GRow{47}{\Go{fr-f-S3-59}{le calcul symbolique; symbole; ombres}}{\Go{en-f-S3-59}{the symbolic calculus; symbol; umbrae}}{\Go{en-f-S3-264}{p.~264}}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation}
\noindent Each paper keeps its own notation. The entries explain signs that Sylvester introduces or that are now written in another way. The page number on the right opens the place where the sign first appears or is explained.\par
\Subhead{Conventions of this edition}
\noindent Spelling, punctuation and notation are those of the print. A point between numbers or letters is a sign of multiplication, so that \(1.2.3\ldots n\) is \(n!\); a raised point, as in \(1\cdot414\), is the decimal point. \&c.\ stands where one now writes dots. \(fx\) and \(\phi x\) are \(f(x)\) and \(\phi(x)\), and \((-)^i\) is \((-1)^i\). Derivatives are written with \(d\), also where partial derivatives are meant. \(\surd a+b\) without a stroke reaches as far as the sense requires.\par
\Subhead{Forms, invariants and covariants}
\KSym{S3-90}{p.~90}{\((a_0,a_1,\ldots a_i\Qbr x,y)^i\)}{Cayley's bracket, two round brackets that cross: the binary form of the degree \(i\) with binomial coefficients, \(a_0x^i+ia_1x^{i-1}y+\ldots\)}
\KSym{S3-93}{p.~93}{\((w:i,j)\)}{The number of ways of composing \(w\) as a sum of \(j\) parts from \(0\), \(1\), \(\ldots\), \(i\). The difference \((w:i,j)-(w-1:i,j)\) is the number of linearly independent differentiants of the weight \(w\) and the order \(j\).}
\KSym{S3-498}{p.~498}{deg-order \(j.\epsilon\)}{A covariant of the degree \(j\) in the coefficients and of the order \(\epsilon\) in the variables. For two forms three numbers are given, \(j.j'.\epsilon\). The point is no sign of multiplication here.}
\KSym{S3-90}{p.~90}{differentiant}{The first coefficient of a covariant. It satisfies the equation \(\Omega D=0\) with \(\Omega=a\delta_b+2b\delta_c+3c\delta_d+\ldots\) Later Sylvester says \emph{subinvariant} (\Pp{S3-568}{p.~568}).}
\KSym{S3-165}{p.~165}{\(\delta_a\)}{The differential coefficient with regard to \(a\), \(\frac{d}{da}\).}
\KSym{S3-283}{p.~283}{G.~F.}{Generating function. The exponents of \(a\) refer to the degree in the coefficients, those of \(x\) to the order in the variables.}
\KSym{S3-283}{p.~283}{\(\bar3\) in the tables}{A stroke above a number in a table is its minus sign.}
\KSym{S3-223}{p.~223}{\(F\Refmark G\)}{The result of the operation of the covariant \(F\) on the contravariant \(G\). In the paper on compound determinants the same sign separates the lines from the columns.}
\Subhead{Numbers}
\KSym{S3-352}{p.~352}{\(a\ddagger b\)}{That one of the two numbers \(a+b\) and \(a-b\) which is not divisible by 3. Neither \(a\) nor \(b\) is divisible by 3.}
\KSym{S3-249}{p.~249}{cumulant, \((a_1,a_2,\ldots a_n)\)}{The denominator of the continued fraction \(\frac{1}{a_1+}\,\frac{1}{a_2+}\ldots\frac{1}{a_n}\) as a function of its elements. Continuant, the other name that is given here, is the one now used.}
\KSym{S3-361}{p.~361}{\(i\Elt j\)}{\(i\) is equal to or less than \(j\). The equals sign stands above the other one, and so in \(\Egt\).}
\Subhead{Determinants}
\KSym{S3-455}{p.~455}{\(\alpha,\beta,\ldots\lambda\divideontimes p,q,\ldots t\)}{The determinant whose lines belong to the letters on the left and whose columns belong to those on the right.}
\KSym{S3-460}{p.~460}{\({}^{\alpha}A_a\)}{\(A\) is a double line, that is, a square array, of the extent \(a\), and \(\alpha\) of its lines and columns are taken at a time.}

\clearpage\Drop{misprints}{0}{Misprints}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Misprints}
\noindent The text keeps the misprints of the volume of 1909. A small circle marks the place and leads to this list. The page number leads back. The wrong part stands in color, and beside it the reading. A few places are slips of the pen of Sylvester himself. The spelling of the time is no misprint. ``Uncertain'' means that something is wrong, but that the reading is only the likeliest one. The misprints of the French papers are marked in the French text; the translation has the corrected reading.\par
\noindent AI models found these places while they worked through all formulas of the volumes. A hundred of the misprints, drawn by lot, were worked out again by a second model that did not know that false entries were hidden among them. It confirmed ninety-nine and recognized all thirty-three false ones.\par\medskip
\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.075\linewidth][l]{Page}\makebox[.32\linewidth][l]{Print}\makebox[.31\linewidth][l]{Read}\hfill\makebox[.28\linewidth][l]{Note}}\par\smallskip\Rule

\Mis{1}{en-f-S3-1}{1}{qui l'ont \Hl{conduite} à des résultats}{qui l'ont \Hl{conduit} à des résultats}{it refers to M. Sylvester.}
\Mis{2}{en-f-S3-4}{4}{\(\surd M\Lambda\) has \Hl{accidently} dropped out}{\(\surd M\Lambda\) has \Hl{accidentally} dropped out}{so everywhere else in these volumes}
\MisW{3}{en-f-S3-7}{7}{by Captain \Hl{Manheim}, but seems not}{by Captain \Hl{Mannheim}, but seems not}{the geometer A. Mannheim; so in Vol. IV, p. 241.}
\MisW{4}{en-f-S3-7}{7}{by M. \Hl{Colignan}, in his \emph{Traité de Cinématique.}}{by M. \Hl{Collignon}, in his \emph{Traité de Cinématique.}}{Édouard Collignon, author of the treatise named}
\Mis{5}{en-f-S3-13}{13}{\Hl{first}}{\Hl{pivot}}{the note is about the place of the pivot with regard to the line of the fulcrum and the poles}
\MisW{6}{en-f-S3-17}{17}{\Hl{Borgni's} \emph{Traité de Mécanique Appliquée}}{\Hl{Borgnis's} \emph{Traité de Mécanique Appliquée}}{the author is J. A. Borgnis.}
\Mis{7}{en-f-S3-19}{19}{passing through \Hl{\(W\)}, describes a}{passing through \Hl{\(F\)}, describes a}{\(W\) itself moves; \(FW^2=FP^2-\) modulus gives the Lemniscate when the circle passes through \(F\), as said further down}
\MisW{8}{en-f-S3-23}{23}{\Hl{composite---prime ones being such as can be resolved into the sum of two others, and composite}}{\Hl{composite---composite ones being such as can be resolved into the sum of two others, and prime}}{the two words are exchanged; the linkage in the example is called prime because it cannot be resolved}
\Mis{9}{en-f-S3-23}{23}{\(\Hl{C_nB_{n+2}}\)}{\(\Hl{B_nH_{n+2}}\)}{compounds of boron, which is trivalent, and hydrogen}
\Mis{10}{en-f-S3-24}{24}{rhomb. \Hl{\(PA\) is equal to \(PB\)}, \(GP\)}{rhomb. \Hl{\(FA\) is equal to \(FB\)}, \(GP\)}{\(PA=PB\) is already said by the rhomb; the figure and the proof need \(FA=FB\)}
\Mis{11}{en-f-S3-27}{27}{turned round the \Hl{first} point \(O\).}{turned round the \Hl{fixed} point \(O\).}{\(O\) is the fixed point, p.~\Go{en-f-S3-26}{26}}
\MisW{12}{en-f-S3-28}{28}{parallelogram of \Hl{Reulleux”}) that the}{parallelogram of \Hl{Reuleaux”}) that the}{the engineer F. Reuleaux.}
\Mis{13}{en-f-S3-29}{29}{of \Hl{mathemathical} thought, the}{of \Hl{mathematical} thought, the}{}
\Mis{14}{en-f-S3-29}{29}{planes of a \Hl{quadriplane}, that is, a}{planes of a \Hl{quadruplane}, that is, a}{so everywhere else}
\Mis{15}{en-f-S3-31}{31}{product of the \Hl{segment} of a link}{product of the \Hl{segments} of a link}{the product of the two segments, as earlier on the page}
\MisW{16}{en-f-S3-32}{32}{reserved for M. \Hl{Manheim} to deduce it}{reserved for M. \Hl{Mannheim} to deduce it}{the geometer Amédée Mannheim}
\Mis{17}{en-f-S3-32}{32}{circle, and the \Hl{inside} of a conic,}{circle, and the \Hl{inverse} of a conic,}{"the inverse of a conic" at the beginning of the note}
\Mis{18}{en-f-S3-35}{35}{assigned \Hl{equal number of parts}; and}{assigned \Hl{number of equal parts}; and}{the parts are equal, not their number}
\Mis{19}{en-f-S3-37}{37}{\(\displaystyle \Hl{\frac{c^2-\surd(hh')}{c^2+\surd(hh')}}\)}{\(\displaystyle \Hl{\frac{c-\surd(hh')}{c+\surd(hh')}}\)}{by integration; \(c^2\) and \(\surd(hh')\) are not of the same dimension}
\Mis{20}{en-f-S3-39}{39}{that \(i\) and \Hl{\(j\)} must both be negative}{that \(i\) and \Hl{\(k\)} must both be negative}{\(i\) and \(k\) are the exponents of \(r\) and \(t\); so on pp.~\Go{en-f-S3-40}{40} and \Go{en-f-S3-41}{41}}
\Mis{21}{en-f-S3-40}{40}{function only of \Hl{\(rs\) and \(t\)}, or say of}{function only of \Hl{\(rt\) and \(s\)}, or say of}{\(i=k\) makes each term \((rt)^is^j\); so in the next line, \(r^2t^2\) and \(s\)}
\Mis{22}{en-f-S3-42}{42}{\(\displaystyle  \frac{d^2}{dh^2}(h^2+k^2+l^2)^q\)}{\(\displaystyle  \Hl{\Sigma}\frac{d^2}{dh^2}(h^2+k^2+l^2)^q\)}{the sum over \(h\), \(k\), \(l\) is meant, as on the right side}
\Mis{23}{en-f-S3-42}{42}{\(\rho^{q-1}+4q(q-1)\Hl{\rho}.\rho^{q-2}\}\)}{\(\rho^{q-1}+4q(q-1)\Hl{h^2}.\rho^{q-2}\}\)}{under the sign \(\Sigma\) stands \(h^2\); its sum gives the \(\rho\) of the next line}
\Mis{24}{en-f-S3-43}{43}{\(\displaystyle S_9=\frac{\Hl{120}}{5.11.13.17}\)}{\(\displaystyle S_9=\frac{\Hl{128}}{5.11.13.17}\)}{from the series, and from \(S_{2m+1}=\frac{2m+1}{4m+1}S_{2m}\) on p.~\Go{en-f-S3-44}{44}}
\MisW{25}{en-f-S3-47}{47}{supposed to vary as the \((i-1)\)th power}{supposed to vary \Hl{inversely }as the \((i-1)\)th power}{\emph{Uncertain.} The attraction is the inverse \((i-1)\)th power of the distance; the wording that was meant is uncertain}
\MisW{26}{en-f-S3-47}{47}{\(\displaystyle \int_0^{\frac{\surd(rt)}{c}}\frac{4\pi dx}{\surd(1-2x^2\cos\omega+x^4)},\)}{\(\displaystyle \Hl{\frac{c}{\surd(rt)}}\int_0^{\frac{\surd(rt)}{c}}\frac{4\pi dx}{\surd(1-2x^2\cos\omega+x^4)},\)}{a factor is missing: for \(r=t=0\) the value is \(4\pi\), not 0; by the series on p.~\Go{en-f-S3-46}{46}}
\Mis{27}{en-f-S3-48}{48}{\(\displaystyle \frac{4\pi}{\Hl{2m+1}}\Omega(0, 0, 0; 0\)}{\(\displaystyle \frac{4\pi}{\Hl{2i+1}}\Omega(0, 0, 0; 0\)}{the degree is called \(i\) here}
\Mis{28}{en-f-S3-50}{50}{\(\Hl{x:y:z}\)}{\(\Hl{\xi:\eta:\zeta}\)}{the unknowns of the two equations on p.~\Go{en-f-S3-49}{49}}
\Mis{29}{en-f-S3-50}{50}{\(\xi, \eta, \zeta)^2+(\xi^2+\eta^2+\zeta^2\)}{\(\xi, \eta, \zeta)^2+\Hl{\Lambda}(\xi^2+\eta^2+\zeta^2\)}{the constant multiplier for which the discriminant vanishes; \(\Lambda\) on p.~\Go{en-f-S3-49}{49}}
\Mis{30}{en-f-S3-51}{51}{\(\displaystyle \frac{\Hl{2\pi^i}}{1.2.3\ldots i}\int_1^0\)}{\(\displaystyle \frac{\Hl{2\pi^{i+1}}}{1.2.3\ldots i}\int_1^0\)}{for \(h=h'=0\) the value is the surface of the sphere, \(2\pi^2\) when \(i=1\)}
\MisW{31}{fr-f-S3-54}{54}{multiplicateur arbitraire \Hl{\(\lambda\)}, qu'on peut}{multiplicateur arbitraire \Hl{\(\lambda x\)}, qu'on peut}{\emph{Uncertain.} A constant added to \(z\) does not change the term in \(xz\) of the equation for \(z^2\). A multiple of \(x\) does, and it is allowed by the substitution \(ez+fx+g\) on p.~\Go{en-f-S3-53}{53}.}
\Mis{32}{fr-f-S3-55}{55}{\(xzT=x^2.z^2-\Hl{xz}.yz\)}{\(xzT=x^2.z^2-\Hl{xy}.yz\)}{\(T=xz-y^2\); equations (4) and (5) give \(xy\) and \(yz\)}
\Mis{33}{fr-f-S3-55}{55}{\(M-CMN-ALB+AN\Hl{R})=0\)}{\(M-CMN-ALB+AN\Hl{K})=0\)}{there is no \(R\); with \(K\) the equations (18) and (19) give \(AT=0\)}
\Mis{34}{fr-f-S3-55}{55}{\(xz=\Hl{y}\)}{\(xz=\Hl{y^2}\)}{\(T=xz-y^2=0\)}
\Mis{35}{fr-f-S3-56}{56}{carrés de \(\mu^2\) \Hl{plans}. Il peut arriver}{carrés de \(\mu^2\) \Hl{places}. Il peut arriver}{The squares consist of \(\mu^2\) places of the rectangle; ``place'' is the word he uses for them in the paragraph before.}
\Mis{36}{fr-f-S3-57}{57}{\(\displaystyle \frac{ij-k}{2}-\Hl{i}\)}{\(\displaystyle \frac{ij-k}{2}-\Hl{1}\)}{the weight is less by 1; so on p.~\Go{en-f-S3-52}{52}}
\Mis{37}{fr-f-S3-57}{57}{\(y+2z+\Hl{3t}+\ldots+it+\eta+2\zeta\)}{\(y+2z+\Hl{3u}+\ldots+it+\eta+2\zeta\)}{\emph{Uncertain.} The letter \(t\) stands for two unknowns, the one with the factor 3 and the last one with the factor \(i\). Another letter is needed for the first; which one he meant is uncertain.}
\Mis{38}{fr-f-S3-57}{57}{\(\Hl{\zeta}+\eta+\ldots+\tau=j'\)}{\(\Hl{\xi}+\eta+\ldots+\tau=j'\)}{\(\xi,\eta,\zeta,\ldots,\tau\) answer to \(x,y,z,\ldots,t\); the term of weight 0 is missing}
\Mis{39}{fr-f-S3-57}{57}{\(Q\) \Hl{une quantité} quelconque d'un}{\(Q\) \Hl{un quantic} quelconque d'un}{\emph{Uncertain.} \(Q\) has coefficients and an emanant. The same word stands twice more below, and again on p.~\Go{en-f-S3-96}{96}.}
\MisW{40}{fr-f-S3-57}{57}{l'émanant de \Hl{cette quantité} par rapport}{l'émanant de \Hl{ce quantic} par rapport}{\emph{Uncertain.} As above.}
\MisW{41}{fr-f-S3-57}{57}{\Hl{une nouvelle quantité tout à fait semblable},}{\Hl{un nouveau quantic tout à fait semblable},}{\emph{Uncertain.} As above.}
\Mis{42}{fr-f-S3-59}{59}{\(\Hl{(1-tu^5)(1-t^2u^6)(1-t^2u^2)}\)}{\(\Hl{(1-tv^5)(1-t^2v^6)(1-t^2v^2)}\)}{the variable is \(v\) in the numerator}
\Mis{43}{fr-f-S3-59}{59}{\(t^4-t^{14}-\Hl{t^{15}}-t^{20})v^6\)}{\(t^4-t^{14}-\Hl{t^{16}}-t^{20})v^6\)}{by calculation; it answers to \(t^7v^5\), the product being \(t^{23}v^{11}\)}
\Mis{44}{fr-f-S3-59}{59}{elle-même); ces \Hl{sept} formes sont}{elle-même); ces \Hl{six} formes sont}{three invariants and three covariants; with 17 secondary forms they make 23}
\Mis{45}{fr-f-S3-59}{59}{\(7, 5; 9, 5; \Hl{1, 6; 1, 7}\)}{\(7, 5; 9, 5; \Hl{4, 6; 5, 7; 3, 9}\)}{the terms \(t^4v^6\), \(t^5v^7\), \(t^3v^9\) of the numerator}
\Mis{46}{fr-f-S3-60}{60}{2; 16, 2; 11, 3; 10, 4; 14, 4; 9, 5,}{2; 16, 2; 11, 3; \Hl{8, 4;}10, 4; 14, 4; 9, 5,}{8, 4 is the sum of 4, 0 and 4, 4; only without it do 17 pairs remain}
\Mis{47}{fr-f-S3-60}{60}{\((f+\Hl{k}).(g+k)\)}{\((f+\Hl{h}).(g+k)\)}{the sum of \(f.g\) and \(h.k\)}
\Mis{48}{fr-f-S3-61}{61}{\(\Hl{(1-Tv)(1-tv^2)(1-t^2v^2)}\)}{\(\Hl{(1-Tv^2)(1-tv^4)(1-t^2v^4)}\)}{by calculation; the forms are of degree 2 and 4 in the variables}
\Mis{49}{fr-f-S3-61}{61}{\((1-tv^4)(1-t^2\Hl{v^{14}})\)}{\((1-tv^4)(1-t^2\Hl{v^4})\)}{as \((1-T^2v^4)\)}
\Mis{50}{fr-f-S3-64}{64}{\(2=\Hl{a\delta-3b\gamma+3c\beta-d\alpha}\)}{\(2=\Hl{-a\delta+3b\gamma-3c\beta+d\alpha}\)}{\emph{Uncertain.} Table A on p.~\Go{en-f-S3-65}{65}, and the sum of the four products, need the opposite sign; it could also be changed in 1.1.4}
\Mis{51}{fr-f-S3-64}{64}{\(a\epsilon-4b\delta+\Hl{bc}\gamma-4d\beta+e\alpha\)}{\(a\epsilon-4b\delta+\Hl{6c}\gamma-4d\beta+e\alpha\)}{so on p.~\Go{en-f-S3-66}{66}}
\Mis{52}{fr-f-S3-65}{65}{\(1.0.4\times1.2.\Hl{0}\)}{\(1.0.4\times1.2.\Hl{2}\)}{the degree must be 6; the row is \(a\) times 1.2.2 of p.~\Go{en-f-S3-64}{64}}
\Mis{53}{fr-f-S3-66}{66}{\(0.2.0=\alpha\epsilon-4\Hl{b}\delta+3\gamma^2\)}{\(0.2.0=\alpha\epsilon-4\Hl{\beta}\delta+3\gamma^2\)}{0.2.0 contains only the coefficients of the second form}
\Mis{54}{fr-f-S3-67}{67}{\(\displaystyle \sigma=\frac{in+(k-1)\Hl{i}}{k}\)}{\(\displaystyle \sigma=\frac{in+(k-1)\Hl{j}}{k}\)}{so on p.~\Go{en-f-S3-68}{68}}
\MisW{55}{fr-f-S3-70}{70}{composé d'une \Hl{cubique} quadratique et}{composé d'une \Hl{cubique, d'une} quadratique et}{three forms are meant: the orders 8, 2, 2 follow}
\Mis{56}{fr-f-S3-70}{70}{\(\mu+\mu'+\mu''=1\)}{\(\mu+\mu'+\mu''\Hl{+\mu'''}=1\)}{\(\mu'''\) stands in the equation before}
\Mis{57}{fr-f-S3-71}{71}{\(\Hl{2}\)}{\(\Hl{3}\)}{each row has the sum 4}
\Mis{58}{en-f-S3-84}{84}{when a \Hl{Woollaston} could point to}{when a \Hl{Wollaston} could point to}{the chemist W. H. Wollaston.}
\Mis{59}{en-f-S3-89}{89}{\(=\Omega f+\Omega Bh+\Hl{2}\Omega Ch^2+\ldots\)}{\(=\Omega f+\Omega Bh+\Omega Ch^2+\ldots\)}{\(\Omega f_1\) is \(\Omega f+\Omega Bh+\Omega Ch^2+\ldots\); so \(3D=\Omega C\), as used in the next line}
\Mis{60}{en-f-S3-89}{89}{\(\displaystyle f_1=f+\Omega.f+(\Omega.)^2f\frac{h^2}{1.2}\)}{\(\displaystyle f_1=f+\Omega.f\Hl{h}+(\Omega.)^2f\frac{h^2}{1.2}\)}{so on p.~\Go{en-f-S3-88}{88}}
\Mis{61}{fr-f-S3-93}{93}{l'ordre \Hl{\(s\)}, soit \(D(w:i,j)\),}{l'ordre \Hl{\(j\)}, soit \(D(w:i,j)\),}{the order is \(j\) in the whole paper}
\Mis{62}{fr-f-S3-93}{93}{\(+D(0:i,j)>(\Hl{wi},j)\)}{\(+D(0:i,j)>(\Hl{w:i},j)\)}{}
\Mis{63}{fr-f-S3-95}{95}{etc., \Hl{les mouvements} indépendants}{etc., \Hl{linéairement} indépendants}{``Mouvements'' makes no sense here. The generating fraction counts the linearly independent invariants and covariants; so on p.~\Go{en-f-S3-94}{94}, ``linéairement indépendantes''.}
\MisW{64}{fr-f-S3-96}{96}{coefficients des \Hl{quantités} données. De}{coefficients des \Hl{quantics} données. De}{\emph{Uncertain.} As on p.~\Go{en-f-S3-57}{57}.}
\Mis{65}{fr-f-S3-97}{97}{\(a^2b^3-a^3b^4\Hl{-a^4b^5})x^3\)}{\(a^2b^3-a^3b^4\Hl{-a^2b^5})x^3\)}{by calculation; conjugate to \(a^2bx\), the product being \(-a^4b^6x^4\)}
\Mis{66}{fr-f-S3-97}{97}{\(b^3-a^2b^3\Hl{-ab^4}-a^2b^5\)}{\(b^3-a^2b^3\Hl{-ab^5}-a^2b^5\)}{by calculation; conjugate to \(a^3b^2x^2\), the product being \(-a^4b^7x^5\) (p.~\Go{en-f-S3-98}{98})}
\Mis{67}{fr-f-S3-98}{98}{les \Hl{sept} formes fondamentales}{les \Hl{huit} formes fondamentales}{the table that follows has \(1+4+1+2=8\) forms}
\Mis{68}{fr-f-S3-98}{98}{1 covariant \Hl{cubique}}{1 covariant \Hl{quadratique}}{the type 1.2.2 has degree 2 in the variables}
\Mis{69}{fr-f-S3-98}{98}{\(+a^2b^2+a^3b+a^4b^4-a^5\)}{\(+a^2b^2+a^3b\Hl{+a^3b^3}+a^4b^4-a^5\)}{calculated from the crude fraction; with the printed terms the numerator does not vanish for \(a=b=x=1\), as it must}
\Mis{70}{fr-f-S3-98}{98}{\(a^6b\Hl{-2a^5b^6-2a^6b^5})x^3\)}{\(a^6b\Hl{-a^3b^6-a^6b^3-a^5b^6-a^6b^5})x^3\)}{calculated from the crude fraction; the conjugate terms with \(x^5\) are changed in the same way}
\Mis{71}{fr-f-S3-98}{98}{\(+(\Hl{-2a^2b^3-2a^3b^2}-a^2\)}{\(+(\Hl{-a^2b^3-a^3b^2-a^2b^5-a^5b^2}-a^2\)}{calculated from the crude fraction; the conjugate terms with \(x^3\) are changed in the same way}
\Mis{72}{fr-f-S3-98}{98}{\(-a^3b+a^4b^4+a^5b^7+a^6\)}{\(-a^3b+a^4b^4\Hl{+a^5b^5}+a^5b^7+a^6\)}{calculated from the crude fraction; conjugate to the term \(a^3b^3x^2\), which is missing too}
\MisW{73}{fr-f-S3-100}{100}{invariantes \Hl{des} dérivées fondamentales:}{invariantes \Hl{ou} dérivées fondamentales:}{\emph{Uncertain.} The five steps lead to the fundamental derivatives themselves, the \emph{Grundformen}; these have no invariant forms besides.}
\Mis{74}{fr-f-S3-106}{106}{\Hl{ou}}{\Hl{où}}{``where'', not ``or''}
\Mis{75}{fr-f-S3-106}{106}{\(\epsilon_2\), \(\ldots\), \Hl{\(\epsilon_{\alpha}\)}, étant les éléments}{\(\epsilon_2\), \(\ldots\), \Hl{\(\epsilon_{j}\)}, étant les éléments}{The elements of the quantic run up to \(\epsilon_j\), as the formula right after shows; \(\alpha\) is the index of a single one of them.}
\Mis{76}{fr-f-S3-107}{107}{que les \Hl{exercices} de l'équation}{que les \Hl{racines} de l'équation}{\emph{Uncertain.} ``Exercices'' makes no sense here. The next sentences speak of the roots of this equation, so ``racines'' is likeliest; but ``rationnels'' is masculine, so that ``facteurs'' is possible too.}
\Mis{77}{fr-f-S3-107}{107}{l'expression, \Hl{seconde} \emph{image},}{l'expression, \Hl{sa seconde} \emph{image},}{the ratio between each principal form and its second image}
\Mis{78}{fr-f-S3-107}{107}{équations mérite \Hl{d'étre} étudiée à}{équations mérite \Hl{d'être} étudiée à}{}
\Mis{79}{fr-f-S3-109}{109}{nommerai \(u\). \Hl{Soit} un invariant}{nommerai \(u\). \Hl{Soit\(F\)} un invariant}{the same sentence goes on with ``les coefficients de \(F\)''}
\Mis{80}{fr-f-S3-110}{110}{binaire du degré \Hl{\(2t\)}, de l'ordre \(\mu\),}{binaire du degré \Hl{\(2i\)}, de l'ordre \(\mu\),}{the quantic is \((a, b, c, \ldots)(x, y)^{2i}\)}
\Mis{81}{fr-f-S3-110}{110}{\((1-t^3)\ldots(1-t^{\Hl{2i-i}})\)}{\((1-t^3)\ldots(1-t^{\Hl{2i-1}})\)}{so on p.~\Go{en-f-S3-112}{112}}
\Mis{82}{fr-f-S3-111}{111}{\(\sigma-\Hl{\tau}-1\)}{\(\sigma-\Hl{\Delta}-1\)}{the number of the auxiliaries is \(\sigma-1-\Delta\); only so follows the limit \(2\sigma-\tau-\Delta-2\)}
\Mis{83}{fr-f-S3-111}{111}{supérieure à \(\sigma\) \Hl{a} lieu de sa valeur}{supérieure à \(\sigma\) \Hl{au} lieu de sa valeur}{}
\Mis{84}{fr-f-S3-111}{111}{deviendra tout simplement \Hl{\(2S\)}.}{deviendra tout simplement \Hl{\(2S+2\)}.}{\(S+\sigma+2\) with \(\sigma=S\); so at the end of this page and on p.~\Go{en-f-S3-115}{115}}
\MisW{85}{fr-f-S3-111}{111}{\(\displaystyle \Hl{\left[i^{2i-1}-2i(i-1)^{2i-1}+2i\frac{2i-1}{2}(i-2)^{2i-1}\right]\ldots\pm\frac{\Pi 2i}{\Pi(i-1)\Pi(i+1)}1^{2i-1}}\)}{\(\displaystyle \Hl{\left[i^{2i-1}-2i(i-1)^{2i-1}+2i\frac{2i-1}{2}(i-2)^{2i-1}\ldots\pm\frac{\Pi 2i}{\Pi(i-1)\Pi(i+1)}1^{2i-1}\right]}\)}{the factor \(\frac{1}{i}\) belongs to every term: \(i=4\) gives \(S=604\), twice the 302 of p.~\Go{en-f-S3-115}{115}}
\Mis{86}{fr-f-S3-111}{111}{positifs de \Hl{\(s\)}. \(S+\sigma+2\) est donc}{positifs de \Hl{\(S\)}. \(S+\sigma+2\) est donc}{}
\MisW{87}{fr-f-S3-112}{112}{\(\displaystyle \frac{\Hl{1}}{(1-tu^{2i})(1-tu^{2i-2})\ldots(1-tu^{-2i+2})(1-tu^{-2i})}\)}{\(\displaystyle \frac{\Hl{1-u^{-2}}}{(1-tu^{2i})(1-tu^{2i-2})\ldots(1-tu^{-2i+2})(1-tu^{-2i})}\)}{with the numerator 1 the coefficient is not the number of the covariants of degree \(\epsilon\); so on p.~\Go{en-f-S3-114}{114}, compare p.~\Go{en-f-S3-130}{130}}
\Mis{88}{fr-f-S3-112}{112}{la limite \Hl{privée} sera cette même}{la limite \Hl{prouvée} sera cette même}{}
\Mis{89}{fr-f-S3-112}{112}{\(\Hl{2iH}\)}{\(\Hl{2i+1}\)}{}
\MisW{90}{fr-f-S3-113}{113}{Cayley (\Hl{celles} des hyperdéterminants),}{Cayley (\Hl{celle} des hyperdéterminants),}{``la première [méthode]''}
\Mis{91}{fr-f-S3-113}{113}{de \Hl{l'equation} partielle différentielle,}{de \Hl{l'équation} partielle différentielle,}{}
\Mis{92}{fr-f-S3-113}{113}{\(t^3+3t^4+\Hl{4t^5}+4t^6+6t^7\)}{\(t^3+3t^4+\Hl{5t^5}+4t^6+6t^7\)}{calculated; the numerator is symmetrical and has \(5t^{10}\)}
\Mis{93}{fr-f-S3-113}{113}{\(t^5+4t^6+3t^7+\Hl{3t^8}+t^{10}\)}{\(t^5+4t^6+3t^7+\Hl{t^8}+t^{10}\)}{calculated; the numerator is symmetrical and has \(t^2\)}
\Mis{94}{fr-f-S3-113}{113}{\(230t^{19}+\ldots+2\Hl{t^{34}}+t^{35}\)}{\(230t^{19}+\ldots+2\Hl{t^{33}}+t^{35}\)}{calculated; the numerator is symmetrical and has \(2t^2\) and no \(t\)}
\Mis{95}{fr-f-S3-114}{114}{est le \Hl{coefficient} \(t^j.u^{\epsilon}\) dans}{est le \Hl{coefficient de} \(t^j.u^{\epsilon}\) dans}{}
\Mis{96}{fr-f-S3-115}{115}{\(t^9+t^{10}+\Hl{t^{11}}+2t^{12}+t^{13}\)}{\(t^9+t^{10}+\Hl{2t^{11}}+2t^{12}+t^{13}\)}{calculated; conjugate to \(2t^{14}u^4\) on p.~\Go{en-f-S3-114}{114}}
\Mis{97}{fr-f-S3-115}{115}{ligne et du degré \Hl{que} se trouve à la}{ligne et du degré \Hl{qui} se trouve à la}{}
\Mis{98}{fr-f-S3-116}{116}{ajouter que \Hl{le} fonction génératrice}{ajouter que \Hl{la} fonction génératrice}{}
\Mis{99}{en-f-S3-119}{119}{\(\displaystyle i-2)k\frac{d}{dk}-\Hl{2}l\frac{d}{dl}\)}{\(\displaystyle i-2)k\frac{d}{dk}-\Hl{i}l\frac{d}{dl}\)}{so two lines above}
\Mis{100}{en-f-S3-120}{120}{\(\lambda a^{\Hl{n}}\)}{\(\lambda a^{\Hl{j}}\)}{the order is \(j\)}
\Mis{101}{en-f-S3-121}{121}{be combined \Hl{\(i\)} and \(j\) together}{be combined \Hl{\(j\)} and \(j\) together}{\(w\) is made up of \(j\) of the integers, p.~\Go{en-f-S3-118}{118}}
\Mis{102}{en-f-S3-121}{121}{\(i,j\}+\ldots+D(\Hl{O}:i,j)\)}{\(i,j\}+\ldots+D(\Hl{0}:i,j)\)}{so on p.~\Go{en-f-S3-120}{120}}
\MisW{103}{en-f-S3-122}{122}{quantics which \Hl{withstand} change when}{quantics which \Hl{withstands} change when}{the subject is ``a function''}
\Mis{104}{en-f-S3-122}{122}{\(\Hl{O^q}D_y\)}{\(\Hl{\Omega^q}D_y\)}{\(O\) annuls \(D_y\); \(\Omega^qD_y\) stands a few lines above}
\Mis{105}{en-f-S3-124}{124}{is a pure \Hl{differential} in \(y\). We}{is a pure \Hl{differentiant} in \(y\). We}{}
\Mis{106}{en-f-S3-126}{126}{\(\displaystyle \left(f\frac{d}{dx} - g\frac{d}{dy}\right)\Hl{f}\)}{\(\displaystyle \left(f\frac{d}{dx} - g\frac{d}{dy}\right)\Hl{F}\)}{\(f\) is here a constant, the form is \(F(x, y)\)}
\Mis{107}{en-f-S3-126}{126}{\(\Hl{f}(x, y) = 0\)}{\(\Hl{F}(x, y) = 0\)}{\(f\) is here a constant, the form is \(F(x, y)\)}
\MisW{108}{fr-f-S3-127}{127}{numérateur contient \Hl{338} termes, dont}{numérateur contient \Hl{388} termes, dont}{Calculated from the crude fraction: 194 different terms with a positive coefficient (the 193 of the table on p.~\Go{en-f-S3-128}{128} and the term 1) and 194 with a negative one, in all 388.}
\Mis{109}{fr-f-S3-130}{130}{\(1 - \Hl{tu}\)}{\(1 - \Hl{tu^2}\)}{a factor of the denominator above}
\Mis{110}{fr-f-S3-130}{130}{démontrer \emph{a priori}, \Hl{un} théorie de}{démontrer \emph{a priori}, \Hl{une} théorie de}{}
\MisW{111}{fr-f-S3-131}{131}{\(\displaystyle \frac{1 \Hl{-} t\tau u^2}{(1 - t^2)(1 - \tau^2)(1 - t\tau)(1 - tu^2)(1 - \tau u^2)}\)}{\(\displaystyle \frac{1 \Hl{+} t\tau u^2}{(1 - t^2)(1 - \tau^2)(1 - t\tau)(1 - tu^2)(1 - \tau u^2)}\)}{calculated from the crude fraction; the Jacobian \(t\tau u^2\) of the two quadratics is a fundamental form}
\Mis{112}{fr-f-S3-132}{132}{Je \Hl{considérai} le système spécial}{Je \Hl{considérerai} le système spécial}{the future, like ``sera traité''}
\Mis{113}{fr-f-S3-132}{132}{\(= 0x^2 + xy + \beta \Hl{y^3}\)}{\(= 0x^2 + xy + \beta \Hl{y^2}\)}{the form is of degree 2: \(bd-c^2=\beta\)}
\Mis{114}{fr-f-S3-134}{134}{\(\Hl{- 2R(ls_2) - 3R(mr_1) + 2R(mr_2)}\)}{\(\Hl{+ 2R(ls_2) - 3R(mr_1) - 2R(mr_2)}\)}{with the values of p.~\Go{en-f-S3-133}{133} only this vanishes for \(\beta=0\); so too the factors \(5A-5D\), \(5a-5d\) of the next formula}
\Mis{115}{fr-f-S3-134}{134}{sont en nombre égal à \(S - S'\), \Hl{ou}}{sont en nombre égal à \(S - S'\), \Hl{où}}{``where'', not ``or''}
\Mis{116}{fr-f-S3-136}{136}{\(\displaystyle B = \frac{ad - \Hl{be}}{2}\)}{\(\displaystyle B = \frac{ad - \Hl{bc}}{2}\)}{the weight is 3}
\Mis{117}{fr-f-S3-136}{136}{\(\displaystyle C = \frac{ae + \Hl{2b} - 3c^2}{6}\)}{\(\displaystyle C = \frac{ae + \Hl{2bd} - 3c^2}{6}\)}{every term has order 2 and weight 4}
\Mis{118}{fr-f-S3-137}{137}{\((x^3 + y^3)^2 \Hl{+} x^7y + 2x^4y^4\)}{\((x^3 + y^3)^2 \Hl{=} x^7y + 2x^4y^4\)}{}
\Mis{119}{fr-f-S3-137}{137}{\(aB\), \(bA\), \Hl{\(cb\)}, \(dB\), \(bD\), \(aE\),}{\(aB\), \(bA\), \Hl{\(cC\)}, \(dB\), \(bD\), \(aE\),}{products of a coefficient of 1.0.4 with one of 2.0.4}
\Mis{120}{fr-f-S3-138}{138}{l'existence ne peut pas \Hl{contenir}.}{l'existence ne peut pas \Hl{contenir\(Y_2\)}.}{the object is missing: \(b^6d^2\) occurs only in \(Y_2\) (p.~\Go{en-f-S3-137}{137}), and six quantities remain}
\Mis{121}{fr-f-S3-138}{138}{\([d + 2d^2 - (1 \Hl{- d})b^3]\)}{\([d + 2d^2 - (1 \Hl{+ 2d})b^3]\)}{from \(L\), \(2P\), \(S\) on p.~\Go{en-f-S3-137}{137}: \(L - 2P + S = (1 - d)(1 + 2d)(d - b^3)\)}
\Mis{122}{fr-f-S3-138}{138}{\((2.1.1)(2.4.\Hl{1}) = 0\)}{\((2.1.1)(2.4.\Hl{0}) = 0\)}{the product must be of the type \(4.5.1\); so in \(J_1, J_2, J_3\) on p.~\Go{en-f-S3-136}{136}}
\MisW{123}{fr-f-S3-139}{139}{\Hl{ obtenues par composition des formes irréductibles de types inférieurs, et \(\sigma'\) le nombre de formes du même type};}{\Hl{, et \(\sigma'\) le nombre de formes du même type obtenues par composition des formes irréductibles de types inférieurs};}{the words belong to \(\sigma'\): \(\sigma = S - S'\) counts all the forms, \(\sigma - \sigma'\) the irreducible ones}
\MisW{124}{fr-f-S3-139}{139}{numériquement \Hl{exprimes} qui figurent}{numériquement \Hl{exprimés} qui figurent}{}
\Mis{125}{fr-f-S3-140}{140}{\(- x^6 - x^{10} \Hl{-} 2x^{12} - x^{14})\)}{\(- x^6 - x^{10} \Hl{+} 2x^{12} - x^{14})\)}{the terms \(a^jx^k\) and \(a^{36-j}x^{14-k}\) agree, and \(a^6\) has \(+ 2x^2\); confirmed by calculation}
\Mis{126}{fr-f-S3-140}{140}{\(- 2x^6 - x^8 + 4x^{\Hl{10}} - x^{14})\)}{\(- 2x^6 - x^8 + 4x^{\Hl{12}} - x^{14})\)}{\(a^{10}\) has \(4x^2\); confirmed by calculation}
\Mis{127}{fr-f-S3-140}{140}{\(x^8 - 4x^{10} - x^{12} \Hl{-} 2x^{14})\)}{\(x^8 - 4x^{10} - x^{12} \Hl{+} 2x^{14})\)}{\(a^{24}\) has \(+ 2\); confirmed by calculation}
\Mis{128}{fr-f-S3-140}{140}{\(6x^6 - 4x^8 + x^{\Hl{10}} + 5x^{14})\)}{\(6x^6 - 4x^8 + x^{\Hl{12}} + 5x^{14})\)}{\(a^{12}\) has \(+ x^2\); confirmed by calculation}
\Mis{129}{fr-f-S3-140}{140}{\(+ 3x^2 - 2x^{\Hl{4}} + x^8 + x^{10} + 5\)}{\(+ 3x^2 - 2x^{\Hl{6}} + x^8 + x^{10} + 5\)}{\(a^{14}\) has \(- 2x^8\); confirmed by calculation}
\Mis{130}{fr-f-S3-142}{142}{\(14a^{29} + 9a^{\Hl{34}} + 9a^{33} + 5\)}{\(14a^{29} + 9a^{\Hl{31}} + 9a^{33} + 5\)}{only odd powers stand with \(x^3\); the term answers to \(9a^{24}x^{20}\)}
\MisW{131}{en-f-S3-151}{151}{independent parameters, \Hl{or} the most}{independent parameters, \Hl{in} the most}{so at the head of the page}
\Mis{132}{en-f-S3-153}{153}{\(\Hl{ad^2} - 3abc + 2b^3\)}{\(\Hl{a^2d} - 3abc + 2b^3\)}{so on pp.~\Go{en-f-S3-162}{162} and \Go{en-f-S3-175}{175}; the weight is 3}
\Mis{133}{en-f-S3-154}{154}{\(3.\Hl{3}\)}{\(3.\Hl{6}\)}{the skew covariant of the quartic is of the sixth degree in the variables, as on p.~\Go{en-f-S3-169}{169}}
\Mis{134}{en-f-S3-158}{158}{\((w - 1 : i, j; i'\Hl{;} j')\)}{\((w - 1 : i, j; i'\Hl{,} j')\)}{the semicolon separates the quantics; correct six lines before}
\Mis{135}{en-f-S3-159}{159}{\(\Delta (5 : 4, \Hl{2}) = 0\)}{\(\Delta (5 : 4, \Hl{3}) = 0\)}{\(j = 3\); 2 is \(\epsilon\)}
\Mis{136}{en-f-S3-160}{160}{bonds to the \Hl{atom} \(ABCD\). I mean}{bonds to the \Hl{atoms} \(ABCD\). I mean}{\(A\), \(B\), \(C\), \(D\) are four atoms, each joined to \(E\) by one bond}
\Mis{137}{en-f-S3-162}{162}{\(abd - \Hl{bac^2 - 3b^2c})x^2y\)}{\(abd - \Hl{6ac^2 + 3b^2c})x^2y\)}{a covariant only so, and the next formula needs it}
\Mis{138}{en-f-S3-162}{162}{\(+ (\Hl{3bc^3} + 6b^2d - 3acd)\)}{\(+ (\Hl{- 3bc^2} + 6b^2d - 3acd)\)}{In the cubic covariant the coefficient of \(xy^2\) is \(-3(acd+bc^2-2b^2d)\). The printed \(3bc^3\) is of the fourth degree among terms of the third, and the next formula needs \(-3bc^2\).}
\Mis{139}{en-f-S3-162}{162}{\((3bcd - ad^2 \Hl{+} 2c^3)y^3\)}{\((3bcd - ad^2 \Hl{-} 2c^3)y^3\)}{a covariant only so, and the next formula needs it}
\Mis{140}{en-f-S3-162}{162}{\((ad - bc)xy + (bd - c^2)\)}{\((ad - bc)xy + (bd - c^2)\Hl{y^2}\)}{}
\Mis{141}{en-f-S3-164}{164}{\(\lambda \Hl{V} + \mu V'\)}{\(\lambda \Hl{U} + \mu V'\)}{\(V'\) takes the place of \(V\): \(V' = -2V\) by calculation, so \(U\) must remain}
\Mis{142}{en-f-S3-165}{165}{\(\alpha - \beta)^2(\beta - \gamma)^2(\gamma - \Hl{\delta})^2\)}{\(\alpha - \beta)^2(\beta - \gamma)^2(\gamma - \Hl{\alpha})^2\)}{the cubic has three roots, the graph is a triangle}
\Mis{143}{en-f-S3-165}{165}{equivalent Fig. \Hl{27} (capable of}{equivalent Fig. \Hl{15} (capable of}{the vanishing sum of six different factors belongs to Fig. 15, the pseudograph of p.~\Go{en-f-S3-157}{157}; Fig. 27 gives the invariant}
\Mis{144}{en-f-S3-168}{168}{of the weight \Hl{15} and of the order}{of the weight \Hl{45} and of the order}{five products of weight 9; so on p.~\Go{en-f-S3-167}{167}}
\Mis{145}{en-f-S3-169}{169}{\(\Sigma(a - b)(a - c)(\Hl{b - c})\)}{\(\Sigma(a - b)(a - c)(\Hl{a - d})\)}{the first pattern is meant; the second is said to vanish, and does}
\Mis{146}{en-f-S3-170}{170}{\(+ (a - e)(\Hl{d - b})(c - f)\)}{\(+ (a - e)(\Hl{b - d})(c - f)\)}{only so is the sum \(4F\), as p.~\Go{en-f-S3-171}{171} says}
\MisW{147}{en-f-S3-171}{171}{obtain \Hl{35,184392,568832}, or upwards}{obtain \Hl{35,184372,088832}, or upwards}{\(8^{15} = 2^{45}\)}
\MisW{148}{en-f-S3-172}{172}{given by \Hl{Wurz} in his \emph{Histoire des doctrines chémiques}.}{given by \Hl{Wurtz} in his \emph{Histoire des doctrines chémiques}.}{}
\Mis{149}{en-f-S3-172}{172}{Histoire des doctrines \Hl{chémiques}}{Histoire des doctrines \Hl{chimiques}}{}
\Mis{150}{en-f-S3-175}{175}{\((\beta - \gamma)^2 \text{ or } (\alpha^2\beta + \beta^2\gamma\)}{\(\displaystyle (\beta - \gamma)^2 \text{ or } \Hl{\frac{1}{27}}(\alpha^2\beta + \beta^2\gamma\)}{the factor is wanting here and in the first formula of p.~\Go{en-f-S3-176}{176}; it stands again in the image}
\Mis{151}{en-f-S3-176}{176}{\(\Hl{\Sigma(}\alpha^2\beta^4 + 2\Sigma\alpha\beta^2\gamma^3 - 2\Sigma\)}{\(\Hl{(\Sigma}\alpha^2\beta^4 + 2\Sigma\alpha\beta^2\gamma^3 - 2\Sigma\)}{this \(\Sigma\) belongs to the first term only}
\Mis{152}{en-f-S3-176}{176}{well known \Hl{quadrinvariant} to a}{well known \Hl{cubinvariant} to a}{it is of the third order in the coefficients; so further down the page}
\Mis{153}{en-f-S3-176}{176}{Treating this \Hl{quadrinvariant} as a}{Treating this \Hl{cubinvariant} as a}{as before}
\Mis{154}{en-f-S3-177}{177}{\((U - V)\). Using \Hl{\(\sigma\)} to denote the}{\((U - V)\). Using \Hl{\(\sigma_i\)} to denote the}{}
\Mis{155}{en-f-S3-177}{177}{\(\beta\gamma\delta + 6\alpha^2\beta^2 \Hl{- 12}\alpha^2\beta\gamma\}\)}{\(\beta\gamma\delta + 6\alpha^2\beta^2 \Hl{+ 24}\alpha^2\beta\gamma\}\)}{from \(\sigma_2^2\); the next line needs it}
\Mis{156}{en-f-S3-178}{178}{\(\alpha^2\beta\gamma - 144\alpha^{\Hl{2}}\beta + 24\alpha\beta\gamma\)}{\(\alpha^2\beta\gamma - 144\alpha^{\Hl{3}}\beta + 24\alpha\beta\gamma\)}{every term is of the fourth degree; the image has \(- 12a^2bd\)}
\Mis{157}{en-f-S3-178}{178}{\(\rho\) will be \Hl{6} and \(-\frac{1}{12}\). There}{\(\rho\) will be \Hl{3/32} and \(-\frac{1}{12}\). There}{\(\rho = \frac{\mu}{64\lambda}\) with \(\frac{\mu}{\lambda} = 6\)}
\Mis{158}{en-f-S3-181}{181}{\(= (ca + \Hl{a}d)U + (cb + d^2)\)}{\(= (ca + \Hl{c}d)U + (cb + d^2)\)}{\(I^4V = c \cdot I^2U + d \cdot I^2V\)}
\Mis{159}{en-f-S3-181}{181}{\(a^2 + bc - \Hl{\rho}\)}{\(a^2 + bc - \Hl{R}\)}{the multiplier is \(R\) in the following lines}
\Mis{160}{en-f-S3-181}{181}{\(ca + \Hl{a}d\)}{\(ca + \Hl{c}d\)}{as in \(I^4V\)}
\Mis{161}{en-f-S3-181}{181}{\(cb + d^2 - \Hl{\rho}\)}{\(cb + d^2 - \Hl{R}\)}{as in the first row}
\Mis{162}{en-f-S3-181}{181}{\(- R)\Lambda + (ca + \Hl{a}d)\mathrm{M} = 0\)}{\(- R)\Lambda + (ca + \Hl{c}d)\mathrm{M} = 0\)}{as in \(I^4V\)}
\Mis{163}{en-f-S3-182}{182}{\(HG\). Then if \Hl{\(E\)} be any principal}{\(HG\). Then if \Hl{\(F\)} be any principal}{the formula that follows has \(\rho F\)}
\MisW{164}{en-f-S3-183}{183}{\Hl{\(E_0\) being given in terms of the roots and consequently \(E_1\), \(E_2\), \(\ldots\) \(E_q\), in terms of the coefficients, \(E_0\)}}{\Hl{\(R_0\) being given in terms of the roots and consequently \(R_1\), \(R_2\), \(\ldots\) \(R_q\), in terms of the coefficients, \(R_0\)}}{the form and its second images are called \(R_0, R_1, R_2, \ldots\) in the formula above and on p.~\Go{en-f-S3-182}{182}}
\Mis{165}{en-f-S3-184}{184}{correlative term in \Hl{\(G\)}, we have by}{correlative term in \Hl{\(UG\)}, we have by}{the term arises from operating with \(U\) on \(G\), as \(Q\) belongs to \(UF\)}
\Mis{166}{en-f-S3-184}{184}{\(\Hl{F} = 0\)}{\(\Hl{UF} = 0\)}{\(F\) is a differentiant, so \(UF = 0\); \(Q\) is a coefficient of \(UF\)}
\Mis{167}{en-f-S3-185}{185}{\(\displaystyle \left(\Hl{\Sigma\frac{d}{d\alpha} + \Sigma\frac{d}{d\alpha'}} + \ldots\right)D\)}{\(\displaystyle \left(\Hl{\Sigma\frac{d}{da} + \Sigma\frac{d}{da'}} + \ldots\right)D\)}{the roots in \(D\) are called \(a, b, c, \ldots\) and \(a', b', c', \ldots\); \(\alpha, \beta, \gamma\) belong to the form of degree \(j\)}
\Mis{168}{en-f-S3-186}{186}{\(+ 4(a\beta - b\alpha)(c\beta - b\Hl{\alpha})\)}{\(+ 4(a\beta - b\alpha)(c\beta - b\Hl{\gamma})\)}{the resultant of the two quadratics}
\Mis{169}{en-f-S3-188}{188}{\(U = a\alpha U + \Hl{b}\beta V \text{ and } RR'U\)}{\(U = a\alpha U + \Hl{a}\beta V \text{ and } RR'U\)}{\(R'RU = aR'U\); the next line concludes \(a\beta = b\beta\)}
\Mis{170}{en-f-S3-189}{189}{\(- C)(O - \Hl{O'})(O' - C'')\)}{\(- C)(O - \Hl{C'})(O' - C'')\)}{in the graph each \(O\) is joined to the other by two bonds only; the four \(C\) must all occur}
\Mis{171}{en-f-S3-189}{189}{\(- C'')(O' - H)(H - \Hl{C})\)}{\(- C'')(O' - H)(H - \Hl{C'''})\)}{the four atoms \(C\) are different, each with one bond}
\Mis{172}{en-f-S3-190}{190}{\(\Sigma(C - \Hl{O'})^2(C'' - H)(C'''\)}{\(\Sigma(C - \Hl{C'})^2(C'' - H)(C'''\)}{the detached molecule \(O : O\) becomes \(C : C'\)}
\Mis{173}{en-f-S3-190}{190}{\((C'' - H)(C''' - O')\)}{\((C'' - H)^2(C''' - O')\)}{two bonds in the graph of formic acid; \(H\) must occur four times and \(C''\) twice}
\MisW{174}{en-f-S3-190}{190}{\(\begin{matrix} C & \cdot & O & \cdot & O & \cdot & O & \cdot & H \\ : & & & & & & & & \\ O & & & & & & & & \end{matrix}\)}{\(\begin{matrix} H & \cdot & C & \cdot & O & \cdot & O & \cdot & O & \cdot & H \\ & & : & & & & & & & & \\ & & O & & & & & & & & \end{matrix}\)}{\(C\) has four bonds and there are two atoms of hydrogen; the sum that follows has the factor \((H - O)\) for the missing bond}
\Mis{175}{en-f-S3-190}{190}{\(C'' - C''')(C''' - \Hl{O})\)}{\(C'' - C''')(C''' - \Hl{O'})\)}{the two atoms \(O\) (from the two \(H\) of the graph) are different, each with one bond}
\Mis{176}{en-f-S3-194}{194}{\((201, \Hl{68}, -60800\Qbr L'\)}{\((201, \Hl{88}, -60800\Qbr L'\)}{\(L = L' + 14M\) gives \(2 \cdot 14 \cdot 201 - 5452 = 176 = 2 \cdot 88\)}
\Mis{177}{en-f-S3-197}{197}{\(\displaystyle \frac{1}{1 \cdot 2 \cdot 3}(a'\delta_a + b'\delta_b)^3\)}{\(\displaystyle \frac{1}{1 \cdot 2 \cdot 3}(a'\delta_a + b'\delta_b\Hl{+ c'\delta_c})^3\)}{so in the note on p.~\Go{en-f-S3-198}{198}; the result contains \(c'\)}
\Mis{178}{en-f-S3-198}{198}{\(4\alpha^2\alpha'^2\beta^2 + 4\alpha^2\Hl{\beta^2}\beta'^2\)}{\(4\alpha^2\alpha'^2\beta^2 + 4\alpha^2\Hl{\alpha'^2}\beta'^2\)}{every term from \(-\alpha\alpha'\) contains \(\alpha'\); the product is \(4\alpha^2\alpha'^2\beta'^2\)}
\Mis{179}{en-f-S3-199}{199}{\(\mho\Omega Q_{2i} = Q_{2i} \text{ also } \mho Q_{2i}\)}{\(\mho\Omega Q_{2i} = \Hl{2}Q_{2i} \text{ also } \mho Q_{2i}\)}{\(ij - 2w = 2(2i + 1) - 4i = 2\); the last line of the note needs it}
\MisW{180}{en-f-S3-200}{200}{as there are \Hl{many} more to be elicited}{as there are \Hl{any} more to be elicited}{the process ends only when the last irreducible form has been obtained}
\Mis{181}{en-f-S3-201}{201}{function of \Hl{\(x\)} and \(ax + by\) will}{function of \Hl{\(y\)} and \(ax + by\) will}{so in the line before and in the examples}
\Mis{182}{en-f-S3-201}{201}{\(x + by)y \Hl{+} (ac - b^2)^2y^2\)}{\(x + by)y \Hl{-} (ac - b^2)^2y^2\)}{expansion of \((ac - b^2)x^2 + (ad - bc)xy + (bd - c^2)y^2\)}
\Mis{183}{en-f-S3-201}{201}{\((ae - 4b\Hl{c} + 3c^2)x^2 + (a\)}{\((ae - 4b\Hl{d} + 3c^2)x^2 + (a\)}{the weight is 4; so in the third coefficient below}
\Mis{184}{en-f-S3-201}{201}{\(xy + (bf - 4c\Hl{d} + 3d^2)y^2\)}{\(xy + (bf - 4c\Hl{e} + 3d^2)y^2\)}{the weight is 6}
\Mis{185}{en-f-S3-201}{201}{\(\Big\{(ae - 4b\Hl{c} + 3c^2)X^2\)}{\(\Big\{(ae - 4b\Hl{d} + 3c^2)X^2\)}{the weight is 4; so in the third coefficient below}
\Mis{186}{en-f-S3-202}{202}{\(\begin{array}{@{}l@{}}(x - a_1)(x - a_2)\ldots \\ \enspace  (x - a_{2n+1})\end{array}\)}{\(\begin{array}{@{}l@{}}(x - a_2)(x - a_3)\ldots \\ \enspace  (x - a_{2n})(x - a_{2n+1})^2\end{array}\)}{each letter must occur three times, as the note says; as printed \(a_1\) occurs four times and \(a_{2n+1}\) twice}
\Mis{187}{en-f-S3-203}{203}{\(\rho^3 \Hl{+} 18(b^2 - ac)\rho^2 + 81\)}{\(\rho^3 \Hl{-} 18(b^2 - ac)\rho^2 + 81\)}{for \(a = 1\) the sum of the squares of the differences is \(18(b^2 - ac)\)}
\Mis{188}{en-f-S3-203}{203}{\(81(b^2 - ac)^2 + 27\Delta = 0\)}{\(81(b^2 - ac)^2\Hl{\rho} + 27\Delta = 0\)}{the term of the first degree in \(\rho\)}
\Mis{189}{en-f-S3-203}{203}{\([\Hl{2}: 2, 4]\)}{\([\Hl{4}: 2, 4]\)}{the weight of \((ac - b^2)^2\) is 4}
\Mis{190}{en-f-S3-203}{203}{\([\Hl{2}: 4, 4]\)}{\([\Hl{4}: 4, 4]\)}{the weight of \((ac - b^2)^2\) is 4}
\Mis{191}{en-f-S3-205}{205}{\(d)(b - e)(\Hl{e} - f)(a - \alpha)\)}{\(d)(b - e)(\Hl{c} - f)(a - \alpha)\)}{the bonds between the two triangles are \(ad\), \(be\), \(cf\); so in the last display}
\Mis{192}{en-f-S3-205}{205}{\(f)(a - d)(\Hl{d - c})(c - f)\)}{\(f)(a - d)(\Hl{b - e})(c - f)\)}{the bonds between the two triangles are \(ad\), \(be\), \(cf\); so in the last display}
\Mis{193}{en-f-S3-212}{212}{\(= abc(aby + acz)(by^3\)}{\(= abc\Hl{\Sigma}(aby + acz)(by^3\)}{the sign of summation stands in the lines before and after}
\Mis{194}{en-f-S3-212}{212}{\(\Sigma(ab^2y^4 \Hl{+} ac^2z^4) + a^2\)}{\(\Sigma(ab^2y^4 \Hl{-} ac^2z^4) + a^2\)}{product of \((aby + acz)\) and \((by^3 - cz^3)\)}
\Mis{195}{en-f-S3-213}{213}{\(z) + (\Hl{bx + cz + ay})\} \equiv a^4\)}{\(z) + (\Hl{ax + by + cz})\} \equiv a^4\)}{\(\Sigma(bz + cy) = -(ax + by + cz)\), because \(x + y + z = 0\)}
\Mis{196}{en-f-S3-213}{213}{\(\Lambda 5\cdot 1 = \Hl{a^4b^4c^4}\Sigma a(\dot{y}\)}{\(\Lambda 5\cdot 1 = \Hl{a^5b^5c^5}\Sigma a(\dot{y}\)}{\(5\cdot 1\) brings another factor \(abc\); so in the last line}
\Mis{197}{en-f-S3-213}{213}{\(bz) = \Hl{a^4b^4c^4\Sigma a}(c - b)\)}{\(bz) = \Hl{a^5b^5c^5\Sigma a^2}(c - b)\)}{\((\dot{y} - \dot{z})(bcx + cay + abz) = a(c - b)\); as printed the sum is zero}
\MisW{198}{fr-f-S3-219}{219}{quelquefois dans un \Hl{ens} plus vague quant}{quelquefois dans un \Hl{sens} plus vague quant}{a letter has dropped out at the beginning of the line}
\Mis{199}{fr-f-S3-219}{219}{coefficients sont \Hl{données} par deux}{coefficients sont \Hl{donnés} par deux}{it belongs to \emph{coefficients}}
\Mis{200}{fr-f-S3-225}{225}{l'opérateur qui \Hl{reduit} \(D'\) à zéro,}{l'opérateur qui \Hl{réduit} \(D'\) à zéro,}{}
\Mis{201}{fr-f-S3-225}{225}{contient pas \Hl{\(p\)}. D'après le théorème}{contient pas \Hl{\(\dot{p}\)}. D'après le théorème}{\(M\) is the factor of \(\dot{p}^i\) in a term of \(\dot{\Phi}\), which contains only dotted letters}
\Mis{202}{fr-f-S3-226}{226}{\Hl{Differentiant} par rapport à \(a\)}{\Hl{Différentiant} par rapport à \(a\)}{}
\Mis{203}{fr-f-S3-226}{226}{\(- (6a^2bd \Hl{+} 3b^4)c^2 + (a^3\)}{\(- (6a^2bd \Hl{-} 3b^4)c^2 + (a^3\)}{product of \(ac - b^2\) and the discriminant; the result \(462a(ac - b^2)\) is right}
\MisW{204}{fr-f-S3-227}{227}{variables \Hl{induira} deux substitutions}{variables \Hl{induiront} deux substitutions}{the subject is \emph{deux substitutions contraires}}
\Mis{205}{fr-f-S3-227}{227}{que \Hl{conditionellement}. Ainsi}{que \Hl{conditionnellement}. Ainsi}{}
\Mis{206}{fr-f-S3-228}{228}{\(\displaystyle \Hl{-\frac{1}{a}}[a\dot{b} + 2b\dot{c} + 3c\dot{d}\)}{\(\Hl{-}[a\dot{b} + 2b\dot{c} + 3c\dot{d}\)}{\(U\epsilon_r = -r\epsilon_{r-1}\), without a divisor \(a\); so in the note on p.~\Go{en-f-S3-183}{183}}
\Mis{207}{fr-f-S3-228}{228}{\(a^4\{(\alpha^4 + \beta^4 + \gamma^4 + \delta^4)\)}{\(a^4\{\Hl{4}(\alpha^4 + \beta^4 + \gamma^4 + \delta^4)\)}{\(s_0 = 4\) in \(s_0s_4 - 4s_1s_3 + 3s_2^2\)}
\Mis{208}{fr-f-S3-230}{230}{\((w - 1 \Hl{;} i, j)\)}{\((w - 1 \Hl{:} i, j)\)}{the sign is a colon everywhere else}
\Mis{209}{fr-f-S3-230}{230}{\Hl{maximum}}{\Hl{minimum}}{equations that are not independent make the number of differentiants larger; on p.~\Go{en-f-S3-232}{232} it is equal to or greater than the difference}
\Mis{210}{fr-f-S3-230}{230}{cette fonction \Hl{ordonné} suivant les}{cette fonction \Hl{ordonnée} suivant les}{}
\MisW{211}{fr-f-S3-231}{231}{nombre est toujours \Hl{négatif} ou zéro.}{nombre est toujours \Hl{négative} ou zéro.}{agrees with l'expression analytique}
\Mis{212}{fr-f-S3-231}{231}{stationnaires en \Hl{passent} de l'une}{stationnaires en \Hl{passant} de l'une}{}
\Mis{213}{fr-f-S3-232}{232}{recherches \Hl{précédents} je suis}{recherches \Hl{précédentes} je suis}{}
\MisW{214}{fr-f-S3-233}{233}{nécessairement à une \Hl{seul} dame, dont la}{nécessairement à une \Hl{seule} dame, dont la}{}
\Mis{215}{fr-f-S3-234}{234}{chacune \Hl{d'elle} le différentiant}{chacune \Hl{d'elles} le différentiant}{}
\Mis{216}{fr-f-S3-236}{236}{\(\Hl{3.1}\)}{\(\Hl{1.3}\)}{the cubic itself: order 1 in the coefficients, degree 3 in the variables; the other three are written in this order}
\MisW{217}{fr-f-S3-238}{238}{\(\Hl{(ij - w)(ij - w - 1) \ldots (ij - w - k + 1)}\)}{\(\Hl{(ij - 2w)(ij - 2w - 1) \ldots (ij - 2w - k + 1)}\)}{from the equation above it; with \(k = 1\) the factor is \(ij - 2w\)}
\Mis{218}{fr-f-S3-238}{238}{\(\Hl{ij - w}\)}{\(\Hl{ij - 2w}\)}{the same correction as in the formula above it}
\Mis{219}{fr-f-S3-238}{238}{\Hl{impair}}{\Hl{pair}}{headings exchanged: rows of 1, 3, 5 points belong to degrees 0, 2, 4, thus to \(ij\) even; the footnote names invariants here}
\Mis{220}{fr-f-S3-238}{238}{\Hl{pair}}{\Hl{impair}}{headings exchanged: rows of 2, 4, 6 points belong to degrees 1, 3, 5, thus to \(ij\) odd}
\Mis{221}{fr-f-S3-240}{240}{\(= \Hl{k} - \lambda\epsilon\dot{l}\)}{\(= \Hl{\dot{k}} - \lambda\epsilon\dot{l}\)}{as in the lines above it}
\Mis{222}{en-f-S3-242}{242}{\(\Hl{(w : i, 5) - \{(w - 1) : i, 5\}}\)}{\(\Hl{(w : i, j) - \{(w - 1) : i, j\}}\)}{the general difference is meant; the text goes on with \(w\) not greater than \(\frac{1}{2}ij\)}
\Mis{223}{en-f-S3-243}{243}{\(+ 3 + 3 + 4 + 4 + (10 : 9, 2)\)}{\(+ 3 + 3 + 4 + 4 \Hl{+ 5}+ (10 : 9, 2)\)}{the numbers before the brackets have the sum 25, and the whole is 40}
\Mis{224}{en-f-S3-243}{243}{\(\Hl{(8 : 11, 2) + (7 : 12, 2)}\)}{\(\Hl{(11 : 8, 2) + (12 : 7, 2)}\)}{the number comes first, then the limit; only so are the values 3 and 2}
\Mis{225}{en-f-S3-244}{244}{The inferior \Hl{unit} is taken zero}{The inferior \Hl{limit} is taken zero}{the next sentence speaks of ``this limit''}
\Mis{226}{en-f-S3-245}{245}{less than \Hl{\(w\)}, and that \(\Delta(w : i, j)\)}{less than \Hl{\(i\)}, and that \(\Delta(w : i, j)\)}{the smaller of the two indices \(i\), \(j\) is to be diminished}
\Mis{227}{en-f-S3-245}{245}{\(\displaystyle 1 + E\frac{\Hl{w}}{j}\)}{\(\displaystyle 1 + E\frac{\Hl{w-1}}{j}\)}{from \(1 + E\frac{ij - w}{j}\) on p.~\Go{en-f-S3-244}{244} with \(ij - w + 1\) for \(w\)}
\Mis{228}{en-f-S3-245}{245}{\(5), \text{ that is } (45 : 18\)}{\(5), \text{ that is } \Hl{\Delta}(45 : 18\)}{so on p.~\Go{en-f-S3-246}{246}}
\Mis{229}{en-f-S3-246}{246}{\(\displaystyle \frac{10}{3} - 1) + \frac{6}{3} + \frac{2}{3}\Hl{ - 20}\)}{\(\displaystyle \frac{10}{3} - 1) + \frac{6}{3} + \frac{2}{3}\)}{the 20 is already taken off in the four brackets; the next line is right}
\Mis{230}{en-f-S3-246}{246}{to the \Hl{quantic} of the eighteenth}{to the \Hl{quintic} of the eighteenth}{the invariant of order 18 belongs to the quintic}
\Mis{231}{en-f-S3-247}{247}{\((\Hl{18: 8, 5})\)}{\((\Hl{45: 18, 5})\)}{as two lines below; \((45: 18, 5)=967\), while \((18: 8, 5)=70\)}
\Mis{232}{en-f-S3-247}{247}{\(\displaystyle \Sigma_{q=0}^{q=\infty}[w-2q: q, \Hl{\mu}]\)}{\(\displaystyle \Sigma_{q=0}^{q=\infty}[w-2q: q, \Hl{\mu-2}]\)}{so in the example below, where \(\mu=6\) gives 4, and by calculation}
\Mis{233}{en-f-S3-248}{248}{\(\displaystyle \frac{14}{3}+\frac{16}{2}+\frac{18}{1}-\frac{13}{\Hl{5}}\)}{\(\displaystyle \frac{14}{3}+\frac{16}{2}+\frac{18}{1}-\frac{13}{\Hl{6}}\)}{\(w - \mu - 1 = 13\) and \(\mu = 6\) in the formula on p.~\Go{en-f-S3-247}{247}}
\MisW{234}{en-f-S3-248}{248}{\(\displaystyle \Hl{\left(1: \frac{w-1}{2}, \mu\right),\quad \left(3: \frac{w-3}{2}, \mu\right),\quad \left(5: \frac{w-5}{2}, \mu\right)}\)}{\(\displaystyle \Hl{\left(1: \frac{w-1}{2}, \mu-2\right),\quad \left(3: \frac{w-3}{2}, \mu-2\right),\quad \left(5: \frac{w-5}{2}, \mu-2\right)}\)}{by the theorem on p.~\Go{en-f-S3-243}{243}; in the example below \(\mu = 6\) and the last index is 4}
\Mis{235}{en-f-S3-250}{250}{\((n-r-1)\ldots(n-2r\Hl{-}1)\)}{\((n-r-1)\ldots(n-2r\Hl{+}1)\)}{there are \(r\) factors; for \(r = 2\) the last is \(n - 3\)}
\Mis{236}{fr-f-S3-252}{252}{\(\displaystyle \frac{u_{4x+\Hl{2}}}{2^x}\)}{\(\displaystyle \frac{u_{4x+\Hl{1}}}{2^x}\)}{the fourth quantity is odd: \(u_5/2 = 209\), but \(u_6/2 = 2174\)}
\Mis{237}{fr-f-S3-253}{253}{\(\displaystyle +x+1.5\Hl{x}+1.5.9\frac{x(x-1)}{2}\)}{\(\displaystyle +x+1.5\Hl{\frac{x(x-1)}{2}}+1.5.9\frac{x(x-1)}{2}\)}{so on p.~\Go{en-f-S3-272}{272}; the three fractions have each moved one term to the right}
\Mis{238}{fr-f-S3-253}{253}{\(\displaystyle 5x+1.5.9\Hl{\frac{x(x-1)}{2}}\)}{\(\displaystyle 5x+1.5.9\Hl{\frac{x(x-1)(x-2)}{2.3}}\)}{so on p.~\Go{en-f-S3-272}{272}}
\Mis{239}{fr-f-S3-253}{253}{\(\displaystyle 13\Hl{\frac{x(x-1)(x-2)}{2.3}}\)}{\(\displaystyle 13\Hl{\frac{x(x-1)(x-2)(x-3)}{2.3.4}}\)}{follows from the two corrections before it}
\MisW{240}{fr-f-S3-254}{254}{\(\displaystyle -x+\Hl{\log 4x+x\log x}+\frac{A}{x}\ldots\)}{\(\displaystyle -x+\Hl{x\log 4+x\log x-\frac{1}{4}\log x}+\frac{A}{x}\ldots\)}{from the line above it; the quotient below has \(x^{\frac{3}{4}}\)}
\Mis{241}{fr-f-S3-254}{254}{\(\displaystyle \frac{1.3.5\ldots(2x-1)}{\omega_x}=\rho_{\Hl{x}} x^{\frac{1}{4}}\)}{\(\displaystyle \frac{1.3.5\ldots(2x-1)}{\omega_x}=\rho_{\Hl{{2x}}} x^{\frac{1}{4}}\)}{the values \(\rho_4\), \(\rho_8\) below belong to \(x = 2\), \(x = 4\), as with \(u_{2x}\)}
\MisW{242}{fr-f-S3-255}{255}{cherchée est \Hl{le} coefficient de}{cherchée est \Hl{l'inverse du} coefficient de}{\emph{Uncertain.} The sum of the coefficients is \(1.2\ldots x\), so the mean is \(1/\Omega_x\), as the value found shows; the wording is uncertain}
\Mis{243}{fr-f-S3-255}{255}{\(\phi_x=\Hl{2.4.6}\ldots(4x-2)\psi_x\)}{\(\phi_x=\Hl{2.6.10}\ldots(4x-2)\psi_x\)}{for order 8 the root has \(2.6.\psi_2 = 36\) distinct terms; \(2.4.6.\psi_2\) would exceed the sum 60 of the coefficients}
\Mis{244}{fr-f-S3-255}{255}{\(4x-3)\psi_{x-1}-2\Hl{x}\psi_{x-2}\)}{\(4x-3)\psi_{x-1}-2\Hl{(x-1)}\psi_{x-2}\)}{from the generating function; the series below gives \(\psi_2 = 3\)}
\MisW{245}{fr-f-S3-257}{257}{déterminant gauche de l'ordre \Hl{\(x\)}, est}{déterminant gauche de l'ordre \Hl{\(2x\)}, est}{the following formulas are for the order \(2x\)}
\Mis{246}{fr-f-S3-257}{257}{\([1.3.5\ldots(\Hl{x}-1)]^2\)}{\([1.3.5\ldots(\Hl{2x}-1)]^2\)}{for the order \(2x\), as in the mean value below}
\Mis{247}{fr-f-S3-260}{260}{le \Hl{dernier} devient \(ac\delta-c^2\beta\),}{le \Hl{premier} devient \(ac\delta-c^2\beta\),}{\(ac\delta - c^2\beta\) is the coefficient of \(y\) in \(2.1.1\); that in \(3.2.1\) is found below}
\Mis{248}{fr-f-S3-260}{260}{\(3.2.1\) deviendra \(2\beta\delta M-6\beta^2P\), \Hl{ou}}{\(3.2.1\) deviendra \(2\beta\delta M-6\beta^2P\), \Hl{où}}{}
\MisW{249}{en-f-S3-262}{262}{\(\displaystyle \Hl{\frac{1}{2},\quad u_3=\frac{1}{2},\quad u_4=\frac{1.3}{2.4},\quad u_5=\frac{1.3}{2.4}}\)}{\(\displaystyle \Hl{\frac{3}{2},\quad u_3=\frac{3}{2},\quad u_4=\frac{3.5}{2.4},\quad u_5=\frac{3.5}{2.4}}\)}{from the equation with \(u_0 = 1\), \(u_1 = 1\); these are also the coefficients of \((1+t)(1-t^2)^{-\frac{3}{2}}\)}
\Mis{250}{en-f-S3-265}{265}{1 will give \Hl{10} groupings of the form}{1 will give \Hl{60} groupings of the form}{six elements are divided into 3, 2 and 1 in 60 ways}
\Mis{251}{en-f-S3-268}{268}{that for \Hl{\(u_m\)} multiplied by \(e^t\),}{that for \Hl{\(v'_m\)} multiplied by \(e^t\),}{from the equation just above it}
\Mis{252}{en-f-S3-269}{269}{\(3.4\quad 5.6\)}{\(3.4\quad \Hl{4.5\quad}5.6\)}{each element must occur twice, but 4 and 5 stand only once}
\MisW{253}{en-f-S3-270}{270}{\(\displaystyle \Hl{m.\frac{m-1}{2}u_{2m-2}+m.\frac{m-1}{2}.\frac{m-2}{3}.\frac{m-3}{4}u_{2m-4}}\)}{\(\displaystyle \Hl{2m.\frac{2m-1}{2}u_{2m-2}+2m.\frac{2m-1}{2}.\frac{2m-2}{3}.\frac{2m-3}{4}u_{2m-4}}\)}{the diagonal elements are chosen from \(2m\); so the formula for \(V_{2m}\) on p.~\Go{en-f-S3-271}{271} requires}
\Mis{254}{en-f-S3-271}{271}{\(\Hl{1^2.2^2.3^2}\ldots(2m-1)^2\)}{\(\Hl{1^2.3^2.5^2}\ldots(2m-1)^2\)}{only the odd numbers, as on p.~\Go{en-f-S3-266}{266}: \((1.3.5)^2\) for \(2m=6\)}
\Mis{255}{en-f-S3-271}{271}{\(\Hl{1^2.2^2.3^2}\ldots(2m-3)^2\)}{\(\Hl{1^2.3^2.5^2}\ldots(2m-3)^2\)}{for \(2m=4\) the weights are 6 and 3, with difference \(1^2.3\)}
\Mis{256}{en-f-S3-273}{273}{\(1.5.9\ldots(4kp-\Hl{1})\)}{\(1.5.9\ldots(4kp-\Hl{3})\)}{the \(kp\)th term of 1, 5, 9, \(\ldots\) is \(4kp-3\); so on p.~\Go{en-f-S3-272}{272}}
\Mis{257}{en-f-S3-274}{274}{\(\displaystyle 1-t)^{\frac{4\mu-1}{4}}=1+\omega_{1,\mu}\)}{\(\displaystyle 1-t)^{\frac{\Hl{-}4\mu-1}{4}}=1+\omega_{1,\mu}\)}{the exponent is \(-\frac{4\mu+1}{4}\); this gives \(\omega_{1,\mu}=2\mu+1\) and the series on p.~\Go{en-f-S3-275}{275}}
\Mis{258}{en-f-S3-279}{279}{all orders from 1 to \Hl{6} inclusive.}{all orders from 1 to \Hl{7} inclusive.}{the matrix has seven rows; its seven principal minors are \(\omega_1\) to \(\omega_7\)}
\Mis{259}{en-f-S3-288}{288}{\(\Hl{1}\)}{\(\Hl{\bar{1}}\)}{row \(a^7\), column \(x^{19}\): the expansion of the generating function gives \(-1\)}
\Mis{260}{en-f-S3-296}{296}{\(a^{14})(1-a^{16})(1-a^2x^6)\)}{\(a^{14})(1-a^{16})\Hl{(1-a^2x^2)}(1-a^2x^6)\)}{a factor has dropped out; with it the table agrees with the calculated numbers of covariants}
\Mis{261}{en-f-S3-315}{315}{as far as \Hl{537} inclusive (and have}{as far as \Hl{541} inclusive (and have}{537 is not of the form \(18n \pm 1\); the list below ends with 541, and the note names 557 as the first prime missing}
\Mis{262}{en-f-S3-315}{315}{not exceeding \Hl{537} will be found}{not exceeding \Hl{541} will be found}{the list ends with 541; 537 is \(3.179\) and not of the form \(18n \pm 1\)}
\Mis{263}{en-f-S3-320}{320}{values of \Hl{\(g\)}), have the effect}{values of \Hl{\(q\)}), have the effect}{the exponent \(q\) in \(\lambda xfx+\mu xgx=Rx^q\), p.~\Go{en-f-S3-319}{319}, is meant}
\Mis{264}{en-f-S3-321}{321}{\(=y_1^{p^{j-1}}+\Hl{p^{p^j}}.Q\)}{\(=y_1^{p^{j-1}}+\Hl{p^j}.Q\)}{the congruence that follows is to the modulus \(p^j\)}
\Mis{265}{en-f-S3-321}{321}{Hence the \Hl{\(p^j\)} terms of the series}{Hence the \Hl{\(p^{j-1}\)} terms of the series}{the series has \(p^{j-1}\) terms}
\Mis{266}{en-f-S3-322}{322}{function to index \Hl{\(h\)} may be divided}{function to index \Hl{\(k\)} may be divided}{the index is \(k\) throughout}
\Mis{267}{en-f-S3-322}{322}{\(\begin{aligned} &\alpha\beta\gamma\delta\epsilon+\Sigma\alpha\beta\gamma+\Sigma\alpha \\ &-\Sigma\alpha\beta\gamma\delta-\Sigma\alpha\beta-1 \end{aligned}\)}{\(\begin{aligned} &abcde+\Sigma abc+\Sigma a \\ &-\Sigma abcd-\Sigma ab-1 \end{aligned}\)}{the brace is \((a-1)(b-1)(c-1)(d-1)(e-1)\), in the primes and not in their exponents}
\Mis{268}{en-f-S3-324}{324}{\(\displaystyle \frac{x^{\Hl{abcp+1}}-1}{x^{abc}-1}\)}{\(\displaystyle \frac{x^{\Hl{abcp}}-1}{x^{abc}-1}\)}{from the formula at the head of the page}
\Mis{269}{en-f-S3-324}{324}{\(\Hl{x^k-1} \equiv 0\)}{\(\Hl{\chi_kx} \equiv 0\)}{\(x^k-1\) and \(x^{k_1^{\prime}}-1\) always have roots in common; the resultant just found is that with \(\chi_kx\)}
\Mis{270}{en-f-S3-324}{324}{\(\displaystyle \frac{Q^2p^2x^{2ab}}{(\Hl{1+x^{ab}})^2}\)}{\(\displaystyle \frac{Q^2p^2x^{2ab}}{(\Hl{1-x^{ab}})^2}\)}{expansion in powers of \(\frac{Qpx^{ab}}{1-x^{ab}}\)}
\Mis{271}{en-f-S3-325}{325}{not contained in \Hl{\(k\)}, let us agree}{not contained in \Hl{\(k_1\)}, let us agree}{\(p\) divides \(k=k_1p^j\); it is \(k_1\) that is prime to \(p\)}
\Mis{272}{en-f-S3-325}{325}{(a \Hl{conclusion} necessarily satisfied}{(a \Hl{condition} necessarily satisfied}{\emph{Uncertain.} A condition is satisfied, not a conclusion; perhaps a slip of the author after ``the conclusion'' above}
\Mis{273}{en-f-S3-326}{326}{\(u^3-3u\Hl{-1}\)}{\(u^3-3u\Hl{+1}\)}{the entries of the indices 9 and 18 are interchanged; p.~\Go{en-f-S3-315}{315} has them right}
\Mis{274}{en-f-S3-326}{326}{\(u^2-u\Hl{+1}\)}{\(u^2-u\Hl{-1}\)}{\(2\cos 36^\circ\) is a root of \(u^2-u-1\)}
\Mis{275}{en-f-S3-327}{327}{\(u^3-u^2\Hl{+2u}+1\)}{\(u^3-u^2\Hl{-2u}+1\)}{index 7 with the sign of \(u\) changed}
\Mis{276}{en-f-S3-327}{327}{\(u^3-3u\Hl{+1}\)}{\(u^3-3u\Hl{-1}\)}{the entries of the indices 9 and 18 are interchanged; p.~\Go{en-f-S3-315}{315} has them right}
\Mis{277}{en-f-S3-327}{327}{\(\Hl{+10u^3}-10u^2+5u+1\)}{\(\Hl{-20u^3}-10u^2+5u+1\)}{from the formula on p.~\Go{en-f-S3-326}{326} with \(m=9\)}
\Mis{278}{en-f-S3-327}{327}{\(u^5-u^4-4u^3+3u^2\Hl{-3u+1}\)}{\(u^5-u^4-4u^3+3u^2\Hl{+3u-1}\)}{index 11 with the sign of \(u\) changed}
\Mis{279}{en-f-S3-327}{327}{\(50u^4-5u^3+25u^2\Hl{-5u}-1\)}{\(50u^4-5u^3+25u^2\Hl{+5u}-1\)}{calculated from \(x^{20}+x^{15}+x^{10}+x^5+1\); at \(u=2\) the value must be 5}
\Mis{280}{en-f-S3-327}{327}{\(+28u^2\Hl{-4u}-1\)}{\(+28u^2\Hl{-8u}-1\)}{from the formula on p.~\Go{en-f-S3-326}{326} with \(m=15\)}
\Mis{281}{en-f-S3-327}{327}{\(u^4+43u^3+12u^2-12u\Hl{-1}\)}{\(u^4+43u^3+12u^2-12u\Hl{+1}\)}{at \(u=2\) the value must be 1}
\Mis{282}{en-f-S3-327}{327}{\(u^6-6u^4+9\Hl{u^3}-3\)}{\(u^6-6u^4+9\Hl{u^2}-3\)}{only even powers occur; at \(u=2\) the value must be 1}
\Mis{283}{en-f-S3-328}{328}{\(u_{n+1} = 2\cos u_n - u_{n-1} \text{ and }\)}{\(u_{n+1} = 2\cos\Hl{\theta .} u_n - u_{n-1} \text{ and }\)}{}
\Mis{284}{en-f-S3-328}{328}{\(\displaystyle \Hl{n(2\cos\theta)^{n-2} + \frac{(n-1)(n-2)}{2}}\)}{\(\displaystyle \Hl{(n-1)(2\cos\theta)^{n-2} + \frac{(n-2)(n-3)}{2}}\)}{the coefficients are \(D_1n\) and \(D_2n\), given above}
\MisW{285}{en-f-S3-328}{328}{\(\Hl{n(2\cos\theta)^{n-2} - (n-1)(2\cos\theta)^{n-4}}\)}{\(\Hl{(n-1)(2\cos\theta)^{n-2} - (n-2)(2\cos\theta)^{n-3}}\)}{so in the formula on p.~\Go{en-f-S3-326}{326}, with \(m\) for \(n\)}
\Mis{286}{en-f-S3-328}{328}{(\emph{Rech. Arith.}, Paris, \Hl{1757}, p. 431)}{(\emph{Rech. Arith.}, Paris, \Hl{1807}, p. 431)}{the year of the French edition, as on p.~\Go{en-f-S3-326}{326}}
\Mis{287}{en-f-S3-329}{329}{\(\displaystyle \Hl{\frac{\surd(1-\cos n\theta)}{1-\cos\theta}}\)}{\(\displaystyle \Hl{\surd\left(\frac{1-\cos n\theta}{1-\cos\theta}\right)}\)}{\(\frac{\sin\frac{n\theta}{2}}{\sin\frac{\theta}{2}}\) is the root of the whole fraction}
\Mis{288}{en-f-S3-329}{329}{\(\displaystyle \Hl{x^{\frac{p-1}{2}} - x^{-\frac{p-1}{2}}}\)}{\(\displaystyle \Hl{x^{\frac{p}{2}} - x^{-\frac{p}{2}}}\)}{\(\frac{\sin\frac{p\theta}{2}}{\sin\frac{\theta}{2}}\) is meant, p.~\Go{en-f-S3-328}{328}; with \(p-1\) the quotient is not an integer function of \(u\)}
\Mis{289}{en-f-S3-330}{330}{\(+1)\Hl{(p-2)(p-3)}\ldots(p^2\)}{\(+1)\Hl{(p^2-2)(p^2-3)}\ldots(p^2\)}{the factors of \(p^2(p^2-1)\ldots(p^2-2p+1)\)}
\Mis{290}{en-f-S3-330}{330}{\(\Hl{p^n}-1 \equiv p-1\)}{\(\Hl{p^2}-1 \equiv p-1\)}{}
\MisW{291}{en-f-S3-330}{330}{\(\displaystyle \frac{(p^2-4)(p^2-5)\ldots(p^2-4p+1)}{4.5\ldots(4p-1)}\)}{\(\displaystyle \frac{(p^2-4)(p^2-5)\ldots(p^2-4p+1)}{4.5\ldots(4p-1)}\Hl{-1}\)}{the second term of the pair; so in (2)}
\Mis{292}{en-f-S3-330}{330}{number of roots \Hl{\(p\)}. It follows that}{number of roots \Hl{\(p^j\)}. It follows that}{p.~\Go{en-f-S3-329}{329}: ``full complement of \(p^j\) real roots''; p.~\Go{en-f-S3-331}{331}: ``which has \(p^j\) roots''}
\Mis{293}{en-f-S3-331}{331}{\(p^{j-1}\) each, \Hl{such} \(\cos(p^{j-1}\phi)\) will}{\(p^{j-1}\) each, \Hl{such that} \(\cos(p^{j-1}\phi)\) will}{}
\Mis{294}{en-f-S3-332}{332}{\(\Hl{k} \pm 1\)}{\(\Hl{mk} \pm 1\)}{so on p.~\Go{en-f-S3-333}{333}}
\Mis{295}{en-f-S3-332}{332}{\(\theta)^2 + a^2\Hl{(1-\cos\theta)^2} + cp\)}{\(\theta)^2 + a^2\Hl{\{1-(\cos\theta)^2\}} + cp\)}{\(1=(\cos p\theta)^2+(\sin p\theta)^2\) and \((\sin\theta)^2=1-(\cos\theta)^2\)}
\Mis{296}{en-f-S3-332}{332}{\((1-a^2)\Hl{(1-\cos\theta)^2} = cp\)}{\((1-a^2)\Hl{\{1-(\cos\theta)^2\}} = cp\)}{the same slip as in the line above; further down stands \(1-(\cos\theta)^2\)}
\Mis{297}{en-f-S3-333}{333}{\((\psi_k u)\)}{\((\psi_k u)^2\)}{so on p.~\Go{en-f-S3-334}{334}, and for \(k=p^j\) above}
\MisW{298}{en-f-S3-333}{333}{\(-1)(\cos b\theta-1)(\cos c\theta-1)\)}{\(-1)(\cos b\theta-1)(\cos c\theta-1)\Hl{(\cos p\theta-1)}\)}{so in the corresponding formula on p.~\Go{en-f-S3-324}{324}}
\Mis{299}{en-f-S3-334}{334}{\(\Hl{\psi_k} u = 0\)}{\(\Hl{\psi_{k_1}} u = 0\)}{the resultant of \(\psi_{k_1}u\) and \(\psi_ku\) is formed; \(\cos k_1\theta=1\)}
\Mis{300}{en-f-S3-334}{334}{\(\displaystyle \frac{\cos pk_1\theta-1}{\cos k_1\theta-1} = \Hl{p}\)}{\(\displaystyle \frac{\cos pk_1\theta-1}{\cos k_1\theta-1} = \Hl{p^2}\)}{this is \((\psi_ku)^2\), and \(\psi_ku=p\) follows}
\Mis{301}{en-f-S3-334}{334}{\(\Hl{\chi_k} u\)}{\(\Hl{\psi_k} u\)}{the second species is meant; \(\chi\) stands for \(\psi\) seven more times in this paragraph, down to ``a divisor of \(\chi_ku\)''}
\MisW{302}{en-f-S3-334}{334}{clear that any \Hl{root} must be the highest}{clear that any \Hl{such} must be the highest}{\emph{Uncertain.} A divisor is meant, not a root; the word intended is uncertain}
\Mis{303}{en-f-S3-335}{335}{\(\Hl{\psi_{21}}2 = 4096\)}{\(\Hl{\chi_{21}}2 = 4096\)}{the numbers are those of \(\chi_{21}x\) for \(x=2\); \(\chi_{21}2\) stands below}
\Mis{304}{en-f-S3-336}{336}{\(\Hl{\alpha} = \rho+\rho^{11}\)}{\(\Hl{x} = \rho+\rho^{11}\)}{the next words speak of \(x\)}
\Mis{305}{en-f-S3-336}{336}{\(\mu=2 \enspace  \nu=6\)}{\(\mu=3 \enspace  \nu=4\)}{In the tables on pp.~\Go{en-f-S3-337}{337} and \Go{en-f-S3-338}{338} the two cases for 26 are \(\mu=4\), \(\nu=3\) and \(\mu=3\), \(\nu=4\); the case \(\mu=2\), \(\nu=6\) does not occur there for 26.}
\Mis{306}{en-f-S3-336}{336}{\(\nu=\Hl{12}\)}{\(\nu=\Hl{3}\)}{\(\mu\nu\) is the totient 12; so on pp.~\Go{en-f-S3-337}{337} and \Go{en-f-S3-338}{338}}
\Mis{307}{en-f-S3-337}{337}{\(8 \enspace  10 \enspace  11 \enspace  17 \enspace  18 \enspace  23\)}{\(5 \enspace  11 \enspace  13 \enspace  15 \enspace  17 \enspace  23\)}{8, 10 and 18 are not prime to 28; these are the six totitives not in the row above}
\Mis{308}{en-f-S3-338}{338}{\(1, 4, \Hl{6}\)}{\(1, 4, \Hl{16}\)}{6 is not prime to 21; so on p.~\Go{en-f-S3-337}{337}}
\Mis{309}{en-f-S3-340}{340}{\(\displaystyle \frac{\cos 2\omega}{\Hl{\cos\omega}}\)}{\(\displaystyle \frac{\cos 2\omega}{\Hl{\cos 4\omega}}\)}{each row has the same three ratios in cyclical order}
\Mis{310}{en-f-S3-341}{341}{\(\xi^3-3\xi\eta^2+\eta^3 = 0\)}{\(\xi^3-3\xi\eta^2+\eta^3\Hl{+3\zeta^3} = 0\)}{\emph{Uncertain.} The term with the third variable is missing; on p.~\Go{en-f-S3-350}{350} the equation is \(\eta^3-3\eta\xi^2+\xi^3+3\zeta^3 = 0\), on p.~\Go{en-f-S3-349}{349} \(3\zeta^3\) has the other sign}
\Mis{311}{en-f-S3-341}{341}{\(y = \Hl{1}\)}{\(y = \Hl{-1}\)}{\(1, -1, 0\) is an inflexion of \(x^3+y^3+z^3+kxyz\); so on p.~\Go{en-f-S3-363}{363}}
\Mis{312}{en-f-S3-342}{342}{inflexions and \Hl{\(P\), \(Q\)} the 3rd}{inflexions and \Hl{\(PQ\)} the 3rd}{\(PQ\) is the sign for the third point, as in \(IP = JQ\)}
\Mis{313}{en-f-S3-342}{342}{provided that \Hl{\(4P\)}, \(Q\) be written}{provided that \Hl{for \(P\)}, \(Q\) be written}{the word ``for'' was set as 4: \(KP\), \(KQ\) take the place of \(P\), \(Q\)}
\Mis{314}{en-f-S3-343}{343}{\(-\rho^2)z^3]^3\Hl{+}27m^3(\rho y^6\)}{\(-\rho^2)z^3]^3\Hl{-}27m^3(\rho y^6\)}{\((1-\rho)y^3+(1-\rho^2)z^3 = -3mxyz\) is to be cubed, with \(x^3 = -\rho y^3-\rho^2z^3\)}
\MisW{315}{en-f-S3-343}{343}{\(\Hl{-3\{(1-\rho^2)m^3-\rho^2\}y^6z^3-\{(1-\rho)m^3-\rho\}y^3z^6+z^9}\)}{\(\Hl{+3\{(1-\rho^2)m^3-\rho^2\}y^6z^3-3\{(1-\rho)m^3-\rho\}y^3z^6-z^9}\)}{expansion of the line before it, with \(-27m^3\) there, divided by \((1-\rho)^3\); checked with points of the cubic}
\Mis{316}{en-f-S3-343}{343}{\(\Hl{8}(2^{p-1}-1)(2^{p-2}+1)\)}{\(\displaystyle \Hl{\frac{8}{p}}(2^{p-1}-1)(2^{p-2}+1)\)}{the number printed is that of the vertices: 72 for \(p = 3\), while there are 24 triangles; so by the rule for \(k\) sides}
\Mis{317}{en-f-S3-345}{345}{\(\Hl{a_i}\)}{\(\Hl{u_i}\)}{the number of vertices was called \(u_i\) just before}
\Mis{318}{en-f-S3-345}{345}{\(\Hl{f}k = (\omega\tau)k\)}{\(\Hl{\phi}k = (\omega\tau)k\)}{the unknown function in \((\phi\sigma)k = \omega(k)\) is \(\phi\)}
\MisW{319}{en-f-S3-345}{345}{\emph{functional summant} of \Hl{\(u^k\)} (\emph{without exclusion} of}{\emph{functional summant} of \Hl{\(u_k\)} (\emph{without exclusion} of}{the number of vertices of \(k\)-laterals}
\Mis{320}{en-f-S3-345}{345}{\((2^k-\Hl{\tau^k})^2\)}{\((2^k-\Hl{\bar{1}^k})^2\)}{so on p.~\Go{en-f-S3-372}{372}; \(\bar{1}\) is \(-1\)}
\Mis{321}{en-f-S3-345}{345}{\(\displaystyle x^2-\Hl{\frac{k-1}{2}}x-\frac{3k-1+\epsilon mk}{27}\)}{\(\displaystyle x^2-\Hl{\frac{k-1}{3}}x-\frac{3k-1+\epsilon mk}{27}\)}{for \(k = 7\) the function is \(x^3+x^2-2x-1\)}
\Mis{322}{en-f-S3-345}{345}{\(\Hl{\epsilon^2} = \pm 1\)}{\(\Hl{\epsilon} = \pm 1\)}{\(\epsilon\) is the sign that makes \(m-\epsilon\) divisible by 3}
\Mis{323}{en-f-S3-346}{346}{\(k^2+3k-66-4m\epsilon\Hl{ k}\)}{\(k^2+3k-66-4m\epsilon\)}{the sum of the 4th powers gives \(k^2+3k-66-4m\epsilon\); only so is it divisible by 54, as said below}
\Mis{324}{en-f-S3-346}{346}{\(\displaystyle +\frac{3\theta}{2} = \Hl{\frac{3k-1+\epsilon mk}{18}}\)}{\(\displaystyle +\frac{3\theta}{2} = \Hl{\frac{k-8+\epsilon m}{18}}\)}{so at the head of the page and on p.~\Go{en-f-S3-347}{347}}
\Mis{325}{en-f-S3-348}{348}{\(\displaystyle \frac{x+y}{2} = \xi^3-9\Hl{\eta^3}\)}{\(\displaystyle \frac{x+y}{2} = \xi^3-9\Hl{\eta^2\xi}\)}{real part of the cube; so in the other case}
\Mis{326}{en-f-S3-349}{349}{in \((x, y)^n\) is \Hl{a }prime to \(A_1\). Cases}{in \((x, y)^n\) is prime to \(A_1\). Cases}{}
\Mis{327}{en-f-S3-349}{349}{\(\xi_1 = \eta\Hl{+2\xi}\)}{\(\displaystyle \xi_1 = \eta\Hl{-\frac{1}{2}\xi}\)}{from \(\xi = -2\eta_1\), \(\eta = \xi_1-\eta_1\) in the third footnote; only this gives the equation that follows}
\Mis{328}{en-f-S3-350}{350}{\(\eta_1 = \Hl{-\xi_1}\)}{\(\eta_1 = \Hl{\xi_1}\)}{\(\xi_1+3\eta_1 = 2\), \(-\xi_1+3\eta_1 = 1\); the results for \(2, 1\) and \(1, 2\) are interchanged}
\Mis{329}{en-f-S3-350}{350}{\(\eta_1 = \Hl{\xi_1}\)}{\(\eta_1 = \Hl{-\xi_1}\)}{\(\xi_1+3\eta_1 = 1\), \(-\xi_1+3\eta_1 = 2\); interchanged with the case \(2, 1\)}
\Mis{330}{en-f-S3-350}{350}{\(\xi_1 = \Hl{-3\eta_1}\)}{\(\xi_1 = \Hl{0}\)}{\(\eta_1 = -1\), \(\xi_1 = \eta+\eta_1 = 0\); interchanged with the case \(1, 2\)}
\Mis{331}{en-f-S3-350}{350}{\(\xi_1 = \Hl{0}\)}{\(\xi_1 = \Hl{-3\eta_1}\)}{\(\eta_1 = -\frac{1}{2}\), \(\xi_1 = \eta+\eta_1 = \frac{3}{2}\); interchanged with the case \(2, 1\)}
\Mis{332}{en-f-S3-355}{355}{\(= 3\Hl{x^3y^3z^3}\xi\eta\zeta-x^3y^3\zeta^3\)}{\(= 3\Hl{x^2y^2z^2}\xi\eta\zeta-x^3y^3\zeta^3\)}{every term is of degree 6 in \(x, y, z\); so by the factors in the footnote}
\Mis{333}{en-f-S3-357}{357}{\(x\delta y-y\delta x) : z(x\delta y+y\delta\)}{\(x\delta y-y\delta x) : \Hl{-}z(x\delta y+y\delta\)}{from \(z^2\{xy-(x+\delta x)(y+\delta y)\}\); the result \(z(x^3-y^3)\) needs it}
\Mis{334}{en-f-S3-357}{357}{\(y :: y^2+kxz : \Hl{x^2+kyz}\)}{\(y :: y^2+kxz : \Hl{-(x^2+kyz)}\)}{\((x^2+kyz)\delta x+(y^2+kxz)\delta y = 0\)}
\Mis{335}{en-f-S3-357}{357}{\(\begin{array}{@{}l@{}}a^3-b^3)\rho; \\ (a^6+b^6+c^6\end{array}\)}{\(\begin{array}{@{}l@{}}a^3-b^3)\rho; \\ \Hl{abc}(a^6+b^6+c^6\end{array}\)}{putting the values in \(bcx^2-a^2yz = am\) gives this factor}
\Mis{336}{en-f-S3-359}{359}{\(9i \pm 1, 2, \pm 4 = 1, 2, 4\)}{\(9i \pm 1, \Hl{\pm}2, \pm 4 = 1, 2, 4\)}{the sign goes with each of the three; so \(7 = 2\) and \(11 = 2\) in the lines above}
\Mis{337}{en-f-S3-361}{361}{\((\Hl{I'}, 2) = 3\)}{\((\Hl{1'}, 2) = 3\)}{so on p.~\Go{en-f-S3-363}{363}: \(1', 2 = 3\); \(I\) is the inflexion}
\Mis{338}{en-f-S3-361}{361}{\((\Hl{I'}, 5) = 6\)}{\((\Hl{1'}, 5) = 6\)}{as in the equation before it}
\Mis{339}{en-f-S3-361}{361}{\((\Hl{I'}, 3i-1) = 3i\)}{\((\Hl{1'}, 3i-1) = 3i\)}{so on p.~\Go{en-f-S3-363}{363}, where \(3i\) is replaced by \((3i-1, 1')\)}
\Mis{340}{en-f-S3-363}{363}{\(1, 2, 5 \ldots\)}{\(1, 2, \Hl{4,}5 \ldots\)}{the natural scale is \(1, 2, 4, 5, 7, 8 \ldots\), as above on this page and on p.~\Go{en-f-S3-369}{369}}
\Mis{341}{en-f-S3-363}{363}{\(1', 2', 5' \ldots\)}{\(1', 2', \Hl{4',}5' \ldots\)}{as in the scale before it}
\Mis{342}{en-f-S3-369}{369}{\(P'_3\text{ whence }P_3=P'_{\Hl{3i-1}}\)}{\(P'_3\text{ whence }P_3=P'_{\Hl{3i-3}}\)}{from \(P_{3i-3} = P'_3\); so by the general formula below with \(r = 1\)}
\Mis{343}{en-f-S3-369}{369}{\(P_{3r-1}=P_{\Hl{3r}\pm(3r-1)}\)}{\(P_{3r-1}=P_{\Hl{3i}\pm(3r-1)}\)}{the period is \(3i\); so in the formula before it}
\Mis{344}{en-f-S3-372}{372}{\(9(17^2-1)(\Hl{15^2}-1)\)}{\(9(17^2-1)(\Hl{5^2}-1)\)}{the quadri-totient of \(85 = 5.17\); only so is the sum \(9(85^2-5^2)\)}
\Mis{345}{en-f-S3-372}{372}{\(65, 91, 195, 273, 455\)}{\(65, 91, \Hl{105,}195, 273, 455\)}{\(3.105\) divides \(2^{12}-1\) and no earlier \(2^k-\bar{1}^k\); it is the only value left out}
\Mis{346}{en-f-S3-376}{376}{\((\Hl{\iota}\mp j)^?\)}{\((\Hl{i}\mp j)^?\)}{the indices are \(i\) and \(j\), as in \(i\pm j\)}
\Mis{347}{en-f-S3-381}{381}{follows that \(N\) must be \Hl{double} by}{follows that \(N\) must be \Hl{divisible} by}{\(\frac{N}{p-1}.p\) is to be an integer}
\MisW{348}{en-f-S3-383}{383}{1, 2, 3, \(\ldots\) \Hl{\(-1\)}, 0 will be an integer}{1, 2, 3, \(\ldots\) \Hl{\((2\epsilon-1)\)}, 0 will be an integer}{\(2\epsilon\) has dropped out: the indices 0 to \(2\epsilon-1\) are moved on by one}
\Mis{349}{en-f-S3-384}{384}{\(\omega^3-3p\Hl{x}+pq=0\)}{\(\omega^3-3p\Hl{\omega}+pq=0\)}{the unknown is \(\omega\)}
\MisW{350}{en-f-S3-384}{384}{of the differences of its roots}{of the \Hl{squares of the }differences of its roots}{the next sentence gives it as \(3^6(\eta_0-\eta_1)^2(\eta_0-\eta_2)^2(\eta_1-\eta_2)^2\)}
\Mis{351}{en-f-S3-385}{385}{\(4h^2=C\)}{\(4h^2=C^2\)}{\(4p=B^2+C^2\) and \(p=g^2+h^2\)}
\Mis{352}{en-f-S3-387}{387}{multiple of 3, \Hl{\(z\)} must contain \(xyz\).}{multiple of 3, \Hl{\(z _i \)} must contain \(xyz\).}{so at the end of the next paragraph}
\Mis{353}{en-f-S3-387}{387}{\(\Hl{z_3'}\)}{\(\Hl{z_3}\)}{the co-ordinate of \(P_3\) is \(z_3\), as in the next paragraph}
\Mis{354}{en-f-S3-387}{387}{\(\Hl{x^i.y^i.z^i}x_iy_iz_i\)}{\(x_iy_iz_i\)}{\emph{Uncertain.} \(x^i.y^i.z^i\) has square factors itself for \(i>1\); the law holds for \(x_iy_iz_i\). How the printed powers came in is uncertain.}
\Mis{355}{en-f-S3-388}{388}{\(uwu'^2-\Hl{u'}w'v^2\)}{\(uwu'^2-\Hl{v'}w'v^2\)}{so on p.~\Go{en-f-S3-374}{374} and in equation (3)}
\Mis{356}{en-f-S3-388}{388}{\(wvv'^2-w'\Hl{v'}u^2\)}{\(wvv'^2-w'\Hl{u'}u^2\)}{so on pp.~\Go{en-f-S3-374}{374} and \Go{en-f-S3-389}{389} and in equation (4)}
\Mis{357}{en-f-S3-388}{388}{so, let \Hl{\(F\)} vanish; then, calling}{so, let \Hl{\(M\)} vanish; then, calling}{all four functions vanish with their common factor \(M\); so on p.~\Go{en-f-S3-389}{389}, ``when \(M=0\)''}
\Mis{358}{en-f-S3-389}{389}{not \(w\) contained \Hl{\(z\)}, \(v\) or \(v'\)}{not \(w\) contained \Hl{\(z^2 \)}, \(v\) or \(v'\)}{both \(w\) and \(w'\) contain \(z\); the case is that of \(z^2\), as in the sentence before}
\Mis{359}{en-f-S3-391}{391}{\(z_3(\Hl{x_3^3y_3^3-y_3^3x_3^3})\)}{\(z_3(\Hl{x_3^3y^3-y_3^3x^3})\)}{the product on the left, which vanishes because \(x^3=y^3\) and \(x_3^3=y_3^3\)}
\Mis{360}{en-f-S3-399}{399}{\(\bar{1} \enspace  \)}{\(\bar{1} \enspace  \Hl{1}\)}{the entry \(\bar{1}\) under \(x^7\), \(c^{13}\), \(d^9\) is right; its counterpart \(+c\,d\,x\) is missing here (recalculated)}
\MisW{361}{en-f-S3-407}{407}{to the \Hl{asertion} that free electricities}{to the \Hl{assertion} that free electricities}{}
\Mis{362}{fr-f-S3-411}{411}{Considérons à \Hl{present} la forme}{Considérons à \Hl{présent} la forme}{}
\Mis{363}{fr-f-S3-412}{412}{\(\phi_2e_iu_1+\ldots+\phi_ne_iu_{\Hl{n}})^2\)}{\(\phi_2e_iu_1+\ldots+\phi_ne_iu_{\Hl{{n-1}}})^2\)}{\(u_0\) goes with \(\phi_1\), \(u_1\) with \(\phi_2\); there are \(n\) variables}
\Mis{364}{fr-f-S3-412}{412}{\(s_{n-2} \enspace  s_{n-3}\)}{\(s_n \enspace  s_{n+1}\)}{the indices rise by one in every row, to \(s_{2n-2}\)}
\Mis{365}{fr-f-S3-412}{412}{exprimera l'inertie de \Hl{\(\phi\)}, c. à d.}{exprimera l'inertie de \Hl{\(\Phi\)}, c. à d.}{the quadratic form is \(\Phi\)}
\Mis{366}{en-f-S3-415}{415}{\(\displaystyle \Hl{+}\frac{\lambda}{\lambda-1}(px^\lambda+qx^{\lambda-1}\)}{\(\displaystyle \Hl{-}\frac{\lambda}{\lambda-1}(px^\lambda+qx^{\lambda-1}\)}{\(G_i=f_i^2-\frac{\lambda}{\lambda-1}f_{i-1}f_{i+1}\); corrected in the footnote on p.~\Go{en-f-S3-424}{424}}
\Mis{367}{en-f-S3-415}{415}{\(\displaystyle \Hl{+\frac{\lambda}{\lambda-1}\lambda(\lambda-1)+(\lambda-1)(\lambda-2)}\)}{\(\displaystyle \Hl{-\frac{\lambda}{\lambda-1}[\lambda(\lambda-1)+(\lambda-1)(\lambda-2)]}\)}{only so is the coefficient zero; the sign is wrong as in the formula for \(G_i\), and the brackets are missing}
\Mis{368}{en-f-S3-415}{415}{\(\Hl{g_1}=0\)}{\(\Hl{\gamma_1}=0\)}{so on p.~\Go{en-f-S3-414}{414}: for \(C=0\), \(\gamma_1=0\)}
\Mis{369}{en-f-S3-416}{416}{\(\Hl{\nu P\lambda-\nu P\mu}=(\mu, \lambda)+2i'\)}{\(\Hl{vP\lambda-vP\mu}=(\mu, \lambda)+2i'\)}{\(v\), for variations, as explained on p.~\Go{en-f-S3-419}{419}; the Greek letter stands in the other places of this page too}
\Mis{370}{en-f-S3-416}{416}{\((-c)=(-)^{\Hl{n-1}}f_i(c)\)}{\((-c)=(-)^{\Hl{i}}f_i(c)\)}{\emph{Uncertain.} From \(fx=\phi(-x)\) the sign is \((-)^i\). The printer perhaps misread \(n-i\), which alternates in the same way but is right only for even \(n\).}
\Mis{371}{en-f-S3-416}{416}{\(\pi\Pi(-c)=\Hl{\nu} Pc\)}{\(\pi\Pi(-c)=\Hl{v} Pc\)}{\(v\), for variations, as explained on p.~\Go{en-f-S3-419}{419}}
\Mis{372}{en-f-S3-416}{416}{\(\Hl{\nu P(\lambda)-\nu P(\mu)}=(\mu, \lambda)\)}{\(\Hl{vP(\lambda)-vP(\mu)}=(\mu, \lambda)\)}{\(v\), for variations, as explained on p.~\Go{en-f-S3-419}{419}}
\Mis{373}{en-f-S3-416}{416}{\(\displaystyle \gamma_{i+i'}=\frac{C'-1+i}{C'+i'}\)}{\(\displaystyle \gamma_{i+i'}=\frac{C'-1+i\Hl{'}}{C'+i'}\)}{\(\gamma_{i+i'}\) depends on \(i'\), as the denominator shows}
\Mis{374}{en-f-S3-416}{416}{is, make \Hl{\(G\)} a positive absolute}{is, make \Hl{\(G _1 \)} a positive absolute}{\(G_2\) then begins the series, and \(\gamma_1=0\)}
\Mis{375}{en-f-S3-418}{418}{\(\text{ that is, }\Hl{-}y^2H(F\)}{\(\text{ that is, }y^2H(F\)}{\(H(F)\) is the Hessian \(\frac{d^2F}{dx^2}\frac{d^2F}{dy^2}-\ldots\); only so do the \(G\) series below and that on p.~\Go{en-f-S3-425}{425} have the right signs}
\Mis{376}{en-f-S3-418}{418}{\(\displaystyle x\frac{d^2F}{dx^2}\Hl{F}+x^2(\frac{d^2F}{dx^2}\)}{\(\displaystyle x\frac{d^2F}{dx^2}\Hl{\frac{dF}{dx}}+x^2(\frac{d^2F}{dx^2}\)}{the product of \(\frac{d^2F}{dx^2}\) and the second term of \(y^2\frac{d^2F}{dy^2}\)}
\Mis{377}{en-f-S3-419}{419}{\(\Hl{f_{i+\epsilon}}\)}{\(\Hl{f_i}\)}{the determinant has \(\epsilon+1\) rows and columns, and its order is \((\epsilon+1)i\)}
\Mis{378}{en-f-S3-419}{419}{\(\Hl{f_{i+\epsilon+1}}\)}{\(\Hl{f_{i+1}}\)}{the determinant has \(\epsilon+1\) columns}
\Mis{379}{en-f-S3-419}{419}{\(f_{i+\epsilon}, \enspace  f_{i+\epsilon+1}, \enspace  f_{i+\epsilon+2}, \enspace  \ldots \enspace  f_{i+2\epsilon}\)}{\(f_i, \enspace  f_{i+1}, \enspace  f_{i+2}, \enspace  \ldots \enspace  f_{i+\epsilon}\)}{the determinant has \(\epsilon+1\) rows}
\MisW{380}{en-f-S3-420}{420}{\(\displaystyle \frac{i(i-1)\ldots(i-j+1)}{1.2\ldots j(j+1)}\)}{\(\displaystyle \frac{i(i-1)\ldots(i-j+1)}{1.2\ldots j(j+1)}\Hl{(\lambda-j-1)(\lambda-j-2)\ldots(\lambda-i+1)}\)}{this factor is common to \(A\) and \(B\) and stands again in the result below}
\Mis{381}{en-f-S3-420}{420}{\(\displaystyle \frac{(i+1)i\ldots(i+1-j)}{1.2\ldots(\Hl{i}+1)}\)}{\(\displaystyle \frac{(i+1)i\ldots(i+1-j)}{1.2\ldots(\Hl{j}+1)}\)}{so in the term \(B\) above, with \(i+1\) for \(i\)}
\Mis{382}{en-f-S3-421}{421}{calling the \Hl{\(\epsilon\)} columns \(P_0\), \(P_1\),}{calling the \Hl{\(\epsilon+1 \)} columns \(P_0\), \(P_1\),}{from \(P_0\) to \(P_\epsilon\)}
\Mis{383}{en-f-S3-421}{421}{\(\Hl{\epsilon}=0\)}{\(\Hl{x}=0\)}{as in the example above}
\Mis{384}{en-f-S3-421}{421}{\(y^2Y^2X^{2\epsilon-2}\phi, \ldots Y^{2\epsilon}\phi\)}{\(y^2Y^2X^{2\epsilon-2}\phi, \ldots \Hl{y^{2\epsilon}}Y^{2\epsilon}\phi\)}{every \(Y\) goes with a \(y\)}
\Mis{385}{en-f-S3-421}{421}{\(\Hl{\phi_k}=-k\phi_{k-1}\)}{\(\displaystyle \Hl{\frac{d\phi_k}{dx}}=-k\phi_{k-1}\)}{so on p.~\Go{en-f-S3-420}{420}}
\Mis{386}{en-f-S3-421}{421}{\(=\lambda(\lambda-1)\ldots(\lambda-2\epsilon+1)\)}{\(=\lambda(\lambda-1)\ldots(\lambda-2\epsilon+1)\Hl{\phi}\)}{as in \(A_0\), \(A_1\), \(A_2\)}
\MisW{387}{en-f-S3-422}{422}{observed that the determinant in}{observed that \Hl{\(x\) in }the determinant in}{\emph{Uncertain.} The determinant does not vanish; \(x\) vanishes from it, as (2) shows. The exact words that were meant are uncertain.}
\Mis{388}{en-f-S3-422}{422}{become when \Hl{\(X\)} becomes \(\xi+x\eta\).}{become when \Hl{\(\xi\)} becomes \(\xi+x\eta\).}{the variables of the form are \(\xi\), \(\eta\); \(\xi+x\eta\) for \(\xi\) turns \(a_1\) into \(a_0x+a_1\)}
\Mis{389}{en-f-S3-422}{422}{\(\lambda(\lambda-1)\ldots(\lambda-2\epsilon)B_1\)}{\(\lambda(\lambda-1)\ldots(\lambda-2\epsilon\Hl{+2})B_1\)}{\(X^{2\epsilon-1}\phi\) has \(2\epsilon-1\) factors; so \(B_{2\epsilon}=\phi\) at the end}
\Mis{390}{en-f-S3-422}{422}{\(\lambda(\lambda-1)\ldots(\lambda-2\epsilon\Hl{-1})B_2\)}{\(\lambda(\lambda-1)\ldots(\lambda-2\epsilon\Hl{+3})B_2\)}{\(X^{2\epsilon-2}\phi\) has \(2\epsilon-2\) factors}
\Mis{391}{en-f-S3-424}{424}{\((cf-de)x+(df-\Hl{c^2})\)}{\((cf-de)x+(df-\Hl{e^2})\)}{the coefficients of \(-G_1\) are symmetrical; confirmed by calculation}
\Mis{392}{en-f-S3-427}{427}{\(\rho^{n-1}-1)(\rho^{\Hl{n-2}}-\rho)\ldots\)}{\(\rho^{n-1}-1)(\rho^{\Hl{n-1}}-\rho)\ldots\)}{every factor of this row begins with \(\rho^{n-1}\)}
\Mis{393}{en-f-S3-427}{427}{\(\displaystyle \mu=(-)^{\frac{1}{2}(n-1)n}\)}{\(\displaystyle \mu=(-)^{\frac{1}{2}(n-1)n}\Hl{n^{n-2}}\)}{from the formula for \(R_n\) just before; the next paragraph speaks of the numerical part of \(\mu\)}
\MisW{394}{fr-f-S3-429}{429}{est congru à \Hl{zéro} selon un module}{est congru à \Hl{zéro pour deux valeurs congrues l'une à l'autre} selon un module}{\emph{Uncertain.} As printed the principle is false: \(\psi=x\) is congruent to zero for \(x=0\), its derivative 1 never is. The derivative is congruent to zero at a double root, and it is of two equal roots that he has just spoken.}
\Mis{395}{fr-f-S3-430}{430}{\(18n\Hl{-}5\)}{\(18n\Hl{+}5\)}{so on pp.~\Go{en-f-S3-312}{312} and \Go{en-f-S3-347}{347}; with the printed signs the statement is false: \(91=7\cdot 13=3^3+4^3\)}
\Mis{396}{fr-f-S3-430}{430}{\(18n\Hl{+}7\)}{\(18n\Hl{-}7\)}{so on pp.~\Go{en-f-S3-312}{312} and \Go{en-f-S3-347}{347}, where it is \(18n+11\)}
\Mis{397}{fr-f-S3-431}{431}{\(\cos p^j\vartheta-\cos p\vartheta\equiv 0\)}{\(\cos p^j\vartheta-\cos p^{j-1}\vartheta\equiv 0\)}{so on pp.~\Go{en-f-S3-329}{329}, \Go{en-f-S3-330}{330} and as in the next formula; false as printed for \(j>2\)}
\Mis{398}{fr-f-S3-432}{432}{résolubilité de \Hl{l'equation} qui y}{résolubilité de \Hl{l'équation} qui y}{}
\Mis{399}{fr-f-S3-435}{435}{l'on donne à \Hl{\(n\)} les valeurs 1, 3,}{l'on donne à \Hl{\(k\)} les valeurs 1, 3,}{the chains are those of \(\left(\frac{2-k}{k}\right)\) for \(k=1\), 3, 5, 7; \(n\) counts permanences}
\Mis{400}{fr-f-S3-435}{435}{\(\Hl{n=2i}+1\)}{\(\Hl{k=8i}+1\)}{each repeated group of four signs raises \(k\) by 8; so \(8i+1\), 7 and \(8i+3\), 5 on p.~\Go{en-f-S3-436}{436}}
\Mis{401}{fr-f-S3-436}{436}{\(\displaystyle \frac{(\Hl{k-1})(k-3)}{1.2}2^{k-4}\)}{\(\displaystyle \frac{(\Hl{k-2})(k-3)}{1.2}2^{k-4}\)}{For \(k=4\) the terms are \(16+12+1=29\), as the series requires; the printed product would give \(\frac{3}{2}\) in place of the last 1. In general the third coefficient is \(\frac{(k-2)(k-3)}{1.2}\).}
\MisW{402}{fr-f-S3-437}{437}{\Hl{positif, mais de \(u_{8j+5}\) à \(u_{8j+6}\) et de \(u_{8j+7}\) à \(u_{8j+8}\) négatif}.}{\Hl{négatif, mais de \(u_{8j+5}\) à \(u_{8j+6}\) et de \(u_{8j+7}\) à \(u_{8j+8}\) positif}.}{\(\nu=1, 3\) are odd, \(\nu=2, 6\) even; indeed \(\left(\frac{2}{5}\right)=\left(\frac{12}{29}\right)=-1\), \(\left(\frac{70}{169}\right)=1\)}
\Mis{403}{fr-f-S3-438}{438}{Rendu de \Hl{la }Association Française}{Rendu de \Hl{l'}Association Française}{}
\Mis{404}{fr-f-S3-438}{438}{\(\displaystyle \eta^i\equiv\Hl{\left(\frac{p-1}{e}\right)^{e-1}}(\text{mod. }\)}{\(\displaystyle \eta^i\equiv\Hl{-\left(\frac{p-1}{e}\right)^{i-1}}(\text{mod. }\)}{each \(\eta\equiv\frac{p-1}{e}\), and there are \(e\) of them; for \(i=1\) the sum is \(-1\)}
\Mis{405}{fr-f-S3-438}{438}{\(\displaystyle  \Sigma\omega_0\omega_1=\frac{1}{2}\Sigma\omega^2\)}{\(\displaystyle  \Hl{-}\Sigma\omega_0\omega_1=\frac{1}{2}\Sigma\omega^2\)}{since \(\Sigma\omega=0\); the values that follow are those of \(\frac{1}{2}\Sigma\omega^2\)}
\Mis{406}{fr-f-S3-438}{438}{\(\displaystyle \text{ lorsque }\Hl{\frac{p-1}{2}}\text{ est impair;}\)}{\(\displaystyle \text{ lorsque }\Hl{\frac{p-1}{e}}\text{ est impair;}\)}{as in § 2; for \(p=7\), \(e=3\) the second value holds though \(\frac{p-1}{2}\) is odd}
\Mis{407}{fr-f-S3-438}{438}{\(\displaystyle \text{ lorsque }\Hl{\frac{p-1}{2}}\text{ est pair.}\)}{\(\displaystyle \text{ lorsque }\Hl{\frac{p-1}{e}}\text{ est pair.}\)}{as in the line before and in § 2}
\Mis{408}{fr-f-S3-438}{438}{\(\equiv 8(\text{mod. }\Hl{24}),\text{ pour }e\)}{\(\equiv 8(\text{mod. }\Hl{32}),\text{ pour }e\)}{the left side is a multiple of 3 and of 8, so never 8 to the modulus 24; the modulus 32 gives \(f\equiv-1\) (mod. 4) on p.~\Go{en-f-S3-439}{439}}
\Mis{409}{fr-f-S3-439}{439}{\(\omega^3-3p-Ap=0\)}{\(\omega^3-3p\Hl{\omega}-Ap=0\)}{}
\Mis{410}{fr-f-S3-439}{439}{\(\Hl{4A^2p^2-p^3}\)}{\(\Hl{A^2p^2-4p^3}\)}{The discriminant of \(\omega^3-3p\omega-Ap\) is \(A^2p^2-4p^3\) up to the factor \(-27\), and p.~\Go{en-f-S3-384}{384} has it so. The numerator in the next formula has to be \(4p^3-A^2p^2\) accordingly; then \(4p=A^2+27B^2\) follows.}
\Mis{411}{fr-f-S3-439}{439}{\(\displaystyle \frac{\Hl{p^3-4A^2p^2}}{27}=M^2=B^2\)}{\(\displaystyle \frac{\Hl{4p^3-A^2p^2}}{27}=M^2=B^2\)}{this gives \(4p=A^2+27B^2\)}
\Mis{412}{fr-f-S3-439}{439}{en vertu de (\Hl{III}) sera congru à 3}{en vertu de (\Hl{IV}) sera congru à 3}{\(3\omega_0\omega_1\omega_2\equiv 3\) (mod. 9) stands under IV}
\Mis{413}{fr-f-S3-439}{439}{\(\displaystyle \Hl{\frac{p-1}{2}}\)}{\(\displaystyle \Hl{\frac{p-1}{4}}\)}{\(e=4\); here \(\frac{p-1}{2}\) is always even}
\Mis{414}{fr-f-S3-439}{439}{\(-p)^2-4p(\omega+\Hl{2f})^2=0\)}{\(-p)^2-4p(\omega+\Hl{f})^2=0\)}{\((\omega^2+Ap)^2=p(2\omega+B)^2\) with \(B=2f\)}
\Mis{415}{fr-f-S3-439}{439}{\(3p)^2-4p(\omega+\Hl{2f})^2=0\)}{\(3p)^2-4p(\omega+\Hl{f})^2=0\)}{\((\omega^2+Ap)^2=p(2\omega+B)^2\) with \(B=2f\)}
\Mis{416}{fr-f-S3-439}{439}{et congru à \Hl{1} (mod. 4). Donc, les}{et congru à \Hl{-1} (mod. 4). Donc, les}{as in the line before; \(p=5\), 17, 37 have \(f=-1\), \(p=13\) has \(f=3\)}
\Mis{417}{en-f-S3-441}{441}{\((\Hl{u_{x-1}}-1)^2\)}{\((\Hl{u_x}-1)^2\)}{this gives \(u_{x+1}>u_x^2-u_x+1\)}
\Mis{418}{en-f-S3-441}{441}{next above; \Hl{here} the proposition,}{next above; \Hl{hence} the proposition,}{}
\Mis{419}{en-f-S3-442}{442}{\(\Hl{(x-1)}\)}{\(\Hl{x}\)}{there are \(x+1\) elements \(u_0\), \(\ldots\), \(u_x\), and \(\frac{\Pi'u_x}{\Pi u_x}\) is the sum of their reciprocals}
\MisW{420}{en-f-S3-447}{447}{\(\Hl{(f-\alpha Q')^2+(g-\beta Q')^2+(h-\gamma Q')^2+(k-\delta Q')^2}\)}{\(\Hl{(f-\alpha Q)^2+(g-\beta Q)^2+(h-\gamma Q)^2+(k-\delta Q)^2}\)}{the sum must be divisible by \(Q\), as \(f^2+g^2+h^2+k^2\) is}
\Mis{421}{en-f-S3-447}{447}{\(\displaystyle R^2-\frac{p-3}{2}R\Hl{+}\frac{p-1}{2}=0\)}{\(\displaystyle R^2-\frac{p-3}{2}R\Hl{-}\frac{p-1}{2}=0\)}{the roots are \(\frac{p-1}{2}\) and \(-1\)}
\Mis{422}{fr-f-S3-451}{451}{partie de \Hl{l'equation} est écrit}{partie de \Hl{l'équation} est écrit}{}
\Mis{423}{fr-f-S3-452}{452}{racine de \Hl{l'equation} \(D = 0\) et une}{racine de \Hl{l'équation} \(D = 0\) et une}{}
\MisW{424}{fr-f-S3-454}{454}{\(D\) par \Hl{l'une} quelconque des déterminants}{\(D\) par \Hl{l'un} quelconque des déterminants}{}
\Mis{425}{fr-f-S3-454}{454}{résultat que l'on \Hl{verifie} aisément.}{résultat que l'on \Hl{vérifie} aisément.}{}
\Mis{426}{fr-f-S3-457}{457}{\(\Hl{4^{\text{me}}}\)}{\(\Hl{6^{\text{me}}}\)}{four letters give six pairs}
\Mis{427}{fr-f-S3-459}{459}{\((AB)^{\Hl{n}-1} AC\)}{\((AB)^{\Hl{p}-1} AC\)}{the compound determinant is of the order \(p\)}
\MisW{428}{fr-f-S3-459}{459}{\Hl{\(n\) colonnes de \(DE\) et par l'une des \(n\)}}{\Hl{\(p\) colonnes de \(DE\) et par l'une des \(p\)}}{\(DE\) has \(p\) columns and \(FG\) has \(p\) lines}
\Mis{429}{fr-f-S3-461}{461}{\((l, \lambda)\) pour \Hl{réprésenter} le nombre}{\((l, \lambda)\) pour \Hl{représenter} le nombre}{}
\Mis{430}{fr-f-S3-463}{463}{s'étendant à \Hl{tous} les expressions}{s'étendant à \Hl{toutes} les expressions}{}
\Mis{431}{fr-f-S3-464}{464}{\(\zeta\) sont \Hl{remplacées} par leurs indices}{\(\zeta\) sont \Hl{remplacés} par leurs indices}{}
\Mis{432}{fr-f-S3-465}{465}{\((\alpha + \kappa \Hl{b})^2\)}{\((\alpha + \kappa \Hl{\beta})^2\)}{\(\beta\) groups of \(\kappa\) lines are chosen}
\MisW{433}{fr-f-S3-465}{465}{\(\Hl{(a-1, \alpha) \log({}^aA_a {}^{\kappa^2 \cdot \beta}B_{\kappa^2.b}) + (a-1, \alpha-1) \log({}^{\kappa^2 \cdot \beta}B_{\kappa^2.b})}\)}{\(\Hl{(a-1, \alpha) \log({}^{\kappa^2 \cdot \beta}B_{\kappa^2.b}) + (a-1, \alpha-1) \log({}^aA_a {}^{\kappa^2 \cdot \beta}B_{\kappa^2.b})}\)}{the two logarithms are exchanged; compare (\(\vartheta\).) and the formula for the gnomon on p.~\Go{en-f-S3-468}{468}}
\Mis{434}{fr-f-S3-467}{467}{Faisons \Hl{coincider} respectivement}{Faisons \Hl{coïncider} respectivement}{}
\Mis{435}{fr-f-S3-469}{469}{qu'entre \Hl{cinque} expressions de}{qu'entre \Hl{cinq} expressions de}{}
\Mis{436}{fr-f-S3-470}{470}{\(A_{a_2}^{(2)} \ldots {}^{\alpha_{i,j+1}}A_{a_i}^{(i)}\)}{\(A_{a_2}^{(2)} \ldots {}^{\alpha_{i,j+1}}A_{a_i}^{(i)}\Hl{\Theta}\)}{as in the \(j+1\) expressions above}
\Mis{437}{fr-f-S3-471}{471}{lorsqu'on fait \Hl{coincider} avec le}{lorsqu'on fait \Hl{coïncider} avec le}{}
\Mis{438}{fr-f-S3-473}{473}{alors \Hl{des} déterminants actuels}{alors \Hl{les} déterminants actuels}{}
\Mis{439}{en-f-S3-478}{478}{\(\displaystyle \frac{\Hl{3p^2} + f^2}{16}\)}{\(\displaystyle \frac{\Hl{3p} + f^2}{16}\)}{\((3p + f^2)/16 = (f^2 + 3\gamma^2)/4\), as on p.~\Go{en-f-S3-480}{480}; for \(p = 13\) it is 3}
\Mis{440}{en-f-S3-478}{478}{\(\displaystyle \frac{f^2 + \Hl{4\gamma^2}}{4}\)}{\(\displaystyle \frac{f^2 + \Hl{3\gamma^2}}{4}\)}{so on p.~\Go{en-f-S3-480}{480}; \(f^2 + 4\gamma^2\) is \(p\) itself and not divisible by 4}
\Mis{441}{fr-f-S3-480}{480}{contenu dans \Hl{13}. Cependant, je}{contenu dans \Hl{13 - 1}. Cependant, je}{the theorem speaks of \(e - 1\), here 12, as in \(19 - 1\) just before}
\Mis{442}{fr-f-S3-482}{482}{irréductibles des \Hl{ordres} 8, 7,}{irréductibles des \Hl{degrés} 8, 7,}{all these covariants are of order 4; 8, 7, 6, 5, 4 are their degrees}
\Mis{443}{fr-f-S3-482}{482}{irréductibles des \Hl{ordres} 2 et 3}{irréductibles des \Hl{degrés} 2 et 3}{the covariants of degree 2 and 3, both of order 4}
\Mis{444}{fr-f-S3-482}{482}{c'est-à-dire \Hl{dix} covariants de}{c'est-à-dire \Hl{onze} covariants de}{\(4 + 7 = 11\), and \(20 + 11 + 1 = 32\) below}
\Mis{445}{fr-f-S3-482}{482}{\((0, \Hl{r, s}, 0, 0, 0, 0, 0\)}{\((0, \Hl{q, r}, 0, 0, 0, 0, 0\)}{all formulas of p.~\Go{en-f-S3-483}{483} have \(q\), \(r\)}
\Mis{446}{fr-f-S3-482}{482}{\(\Hl{8rx^7y + 28sx^6y^2} + y^8\)}{\(\Hl{8qx^7y + 28rx^6y^2} + y^8\)}{all formulas of p.~\Go{en-f-S3-483}{483} have \(q\), \(r\)}
\Mis{447}{fr-f-S3-483}{483}{\(x^8 + 4qx^3y^5 + \Hl{br^2}x^2y^6\)}{\(x^8 + 4qx^3y^5 + \Hl{6r}x^2y^6\)}{calculated from \(f = 8qx^7y + 28rx^6y^2 + y^8\)}
\Mis{448}{fr-f-S3-484}{484}{\(\Hl{K}\)}{\(\Hl{k}\)}{\(k\) in the table of p.~\Go{en-f-S3-482}{482} and in the lines below}
\Mis{449}{fr-f-S3-484}{484}{\(= (i_4, k\Hl{)^2}\)}{\(= (i_4, k\Hl{)_2}\)}{so in the table of p.~\Go{en-f-S3-482}{482}}
\Mis{450}{fr-f-S3-485}{485}{invariants des degrés \Hl{3, 4}, 5, 6, 7,}{invariants des degrés \Hl{4}, 5, 6, 7,}{the invariant of degree 3 vanishes, as the sentence before says}
\Mis{451}{fr-f-S3-485}{485}{dans lequel cas \Hl{il} conduira à une}{dans lequel cas \Hl{elle} conduira à une}{the subject is «cette fonction»}
\Mis{452}{fr-f-S3-486}{486}{\(c, c^2, \Hl{-c\delta, 5\delta^2} \Qbr x, y)^4\)}{\(c, c^2, \Hl{-cd, 5d^2} \Qbr x, y)^4\)}{so on p.~\Go{en-f-S3-512}{512}, (6)}
\Mis{453}{fr-f-S3-486}{486}{\(21bc^3, \Hl{-6x^4}, -120c^3\)}{\(21bc^3, \Hl{-63c^4}, -120c^3\)}{so on p.~\Go{en-f-S3-512}{512}, (10)}
\Mis{454}{fr-f-S3-486}{486}{\(120c^3d, \Hl{-120c^2d^2} \Qbr x, y\)}{\(120c^3d, \Hl{-90c^2d^2} \Qbr x, y\)}{so on p.~\Go{en-f-S3-512}{512}, (10); the table below has 9, the residue of \(-90\)}
\Mis{455}{fr-f-S3-486}{486}{\(= (\Hl{33bc^3}, 92c^2d, 72c\)}{\(= (\Hl{336c^3}, 92c^2d, 72c\)}{so on p.~\Go{en-f-S3-513}{513}, (11)}
\Mis{456}{fr-f-S3-486}{486}{\(c^2d^6\)}{\(c^2d^6\Hl{x^4}\)}{the terms are given with their powers of \(x\), \(y\)}
\Mis{457}{fr-f-S3-486}{486}{\(4cd^7x^3\Hl{y_1}\)}{\(4cd^7x^3\Hl{y}\)}{}
\Mis{458}{fr-f-S3-486}{486}{\(\Hl{4d^8xy^3}\)}{\(\Hl{4c^4d^3xy^3}\)}{the weight; so on pp.~\Go{en-f-S3-514}{514}, \Go{en-f-S3-515}{515}}
\Mis{459}{fr-f-S3-486}{486}{\(\epsilon\), \Hl{\(\eta\), \(\zeta\), \(\theta\), \(\kappa\)}, \(\lambda\), \(\mu\)}{\(\epsilon\), \Hl{\(\zeta\), \(\eta\), \(\kappa\), \(\theta\)}, \(\lambda\), \(\mu\)}{in the table, as on p.~\Go{en-f-S3-515}{515}, \(\zeta\), \(\eta\), \(\kappa\), \(\theta\) belong to \(c^5d^2\), \(d^8\), \(c^4d^3\), \(b^3c^3\)}
\MisW{460}{fr-f-S3-487}{487}{rapport au module \Hl{4}, ce qui ne peut}{rapport au module \Hl{11}, ce qui ne peut}{the modulus is 11 before and after}
\Mis{461}{fr-f-S3-488}{488}{\(\Hl{37590c^6d^2}\)}{\(\Hl{-37590c^6d}\)}{the weight; so with its sign on p.~\Go{en-f-S3-518}{518}}
\Mis{462}{fr-f-S3-488}{488}{\(\Hl{1638b^2c^4} + 9600c^3d^4\)}{\(\Hl{-1638b^2c^4} + 9600c^3d^4\)}{so on p.~\Go{en-f-S3-518}{518}; recalculated}
\Mis{463}{en-f-S3-497}{497}{\(4ac^3+4\Hl{df^3}-3b^2c^2-6\)}{\(4ac^3+4\Hl{db^3}-3b^2c^2-6\)}{the discriminant of the cubic}
\Mis{464}{en-f-S3-498}{498}{ground-differentiants of \Hl{5} letters, of}{ground-differentiants of \Hl{6} letters, of}{the quintic has 6 coefficients, as in the sentence before; the quartic has no covariant of weight 9 or 12 in degree 5}
\Mis{465}{en-f-S3-498}{498}{of a higher \Hl{order} than the 5th are}{of a higher \Hl{degree} than the 5th are}{the sources of deg-orders 2.6 and 3.9 stay irreducible for the sextic; for the seventhic he says «degree» below}
\Mis{466}{en-f-S3-500}{500}{\(\displaystyle 19.\frac{\Hl{18}}{2}+29\)}{\(\displaystyle 19.\frac{\Hl{20}}{2}+29\)}{\(19 \cdot 10 + 29 = 219\)}
\Mis{467}{en-f-S3-502}{502}{\(\displaystyle \Hl{\frac{\Gamma_1\Gamma_3}{\Gamma_0}}-G\)}{\(\displaystyle \Hl{\frac{\Gamma_1}{\Gamma_0\Gamma_2}}-G\)}{only so are the differences alternately positive and negative; compare \(G\) on p.~\Go{en-f-S3-501}{501}}
\Mis{468}{en-f-S3-502}{502}{called \Hl{\(\Gamma_1\)}, \(\frac{\Gamma_1'}{\Gamma_0}-G\) shall}{called \Hl{\(\Gamma_1'\)}, \(\frac{\Gamma_1'}{\Gamma_0}-G\) shall}{\(\Gamma_1'\) in the formula that follows}
\Mis{469}{en-f-S3-502}{502}{\(\displaystyle \Hl{\frac{\Gamma_1\Gamma_3}{\Gamma_0}}, \frac{\Gamma_1\Gamma_3}{\Gamma_0\Gamma_2}\)}{\(\displaystyle \Hl{\frac{\Gamma_1}{\Gamma_0\Gamma_2}}, \frac{\Gamma_1\Gamma_3}{\Gamma_0\Gamma_2}\)}{as in the list at the head of the page}
\Mis{470}{en-f-S3-502}{502}{\(\Hl{\nu_0-G}\)}{\(\Hl{G-\nu_0}\)}{\emph{Uncertain.} All six are to be omni-negative (p.~\Go{en-f-S3-503}{503}), but \(\nu_0-G\) and, in the next line, \(G-\nu_1\) are omni-positive; perhaps their signs should be changed}
\MisW{471}{en-f-S3-503}{503}{the \Hl{invariantive} syzygetic portions}{the \Hl{invariantive and} syzygetic portions}{the two portions are divided from each other}
\Mis{472}{en-f-S3-512}{512}{\(bx^4+8cx^3y+6d\Hl{)x^2y^2}\)}{\(bx^4+8cx^3y+6d\Hl{x^2y^2)}\)}{}
\Mis{473}{en-f-S3-512}{512}{\(6b^2c+\Hl{100}d^4, 9bc^2\)}{\(6b^2c+\Hl{\overline{100}}d^4, 9bc^2\)}{the line above has \(\overline{100}\); so on p.~\Go{en-f-S3-486}{486}}
\Mis{474}{en-f-S3-512}{512}{\(x^4+(4b^5c[\overline{80}b^2c^2d^3\)}{\(x^4+(4b^5c\Hl{+}[\overline{80}b^2c^2d^3\)}{the square of \(f_{k,3}\)}
\Mis{475}{en-f-S3-512}{512}{\(+\overline{1080}c^7+\Hl{\overline{400}}c^2d^6, 4\)}{\(+\overline{1080}c^7+\Hl{400}c^2d^6, 4\)}{\((-20cd^3)^2 = +400c^2d^6\), as in the lines above and below}
\Mis{476}{en-f-S3-513}{513}{\(c^4, 19c^3d, \Hl{138}c^2d^2)\)}{\(c^4, 19c^3d, \Hl{\overline{138}}c^2d^2)\)}{\(288c^2d^2 - 280bd^3 = -552c^2d^2\); so on pp.~\Go{en-f-S3-486}{486}, \Go{en-f-S3-515}{515}}
\Mis{477}{en-f-S3-516}{516}{\(\Hl{8}\)}{\(\Hl{3}\)}{so on p.~\Go{en-f-S3-517}{517}, and so by calculation}
\Mis{478}{en-f-S3-518}{518}{\((63b^3+1960cd^3\Hl{)]y^4}\)}{\((63b^3+1960cd^3\Hl{)y^4]}\)}{}
\Mis{479}{en-f-S3-524}{524}{\(d^4(\Hl{20d^2}, 0, 0, b, 4c)\)}{\(d^4(\Hl{-20d^2}, 0, 0, b, 4c)\)}{so below and on p.~\Go{en-f-S3-512}{512}, (3)}
\Mis{480}{en-f-S3-527}{527}{\(\Hl{g}, d, a; h, c, a\)}{\(\Hl{h}, d, a; h, c, a\)}{complementary to \(b\), \(f\), \(i\)}
\MisW{481}{en-f-S3-527}{527}{the sum of \Hl{4} numbers, each of which}{the sum of \Hl{10} numbers, each of which}{as in the text above; with 10 numbers there are indeed 29 ways}
\Mis{482}{en-f-S3-533}{533}{\(\displaystyle \omega x=\Hl{\psi x-2\psi\frac{x}{2}}\)}{\(\displaystyle \omega x=\Hl{Tx-2T\frac{x}{2}}\)}{the series follows from \(T\), not from \(\psi\); so on p.~\Go{en-f-S3-541}{541}}
\Mis{483}{en-f-S3-533}{533}{\(\displaystyle \Hl{\psi x-\psi\frac{x}{2}-\psi\frac{x}{3}-\psi\frac{x}{6}}\)}{\(\displaystyle \Hl{Tx-T\frac{x}{2}-T\frac{x}{3}-T\frac{x}{6}}\)}{the series follows from \(T\), not from \(\psi\)}
\Mis{484}{en-f-S3-534}{534}{\(\Hl{[m(1+\rho)-n]x+\delta_x}\)}{\(\Hl{[m(1+\rho)-n+\delta_x]x}\)}{\emph{Uncertain.} From \(\theta^{\prime}x=nx(1+\epsilon_x)\) and \(\theta_1x=mx(1+\eta_x)\) just above follows \([m(1+\rho)-n+\delta_x]x\), with \(\delta_x\) vanishing at infinity. A term \(\delta_x\) added outside, as printed, would contain \(x^{\frac{1}{2}}\) and need not vanish. A slip or a misplaced bracket.}
\Mis{485}{en-f-S3-534}{534}{\(\displaystyle fx=A\frac{c^m}{c^m-1}\Hl{x}\)}{\(\displaystyle fx=A\frac{c^m}{c^m-1}\Hl{x^m}\)}{the right-hand side of the equation is \(Ax^m\)}
\Mis{486}{en-f-S3-535}{535}{inequality an \Hl{inferior} limit to}{inequality an \Hl{superior} limit to}{an upper bound of \(\psi x-\psi\frac{x}{c}\) gives \(\psi x<fx-M\); read "a superior limit"}
\Mis{487}{en-f-S3-535}{535}{and an \Hl{inferior} limit will have}{and an \Hl{superior} limit will have}{\(\psi x<fx-M\) bounds \(\psi x\) from above; read "a superior limit"}
\Mis{488}{en-f-S3-537}{537}{\(\log x)^3+Q(\log x)^2+R\Hl{x}-M\)}{\(\log x)^3+Q(\log x)^2+R\Hl{\log x}-M\)}{so on p.~\Go{en-f-S3-538}{538}}
\Mis{489}{en-f-S3-538}{538}{\(P\lambda^3\Hl{-}Q\lambda^2+R\lambda\)}{\(P\lambda^3\Hl{+}Q\lambda^2+R\lambda\)}{\emph{Uncertain.} \(M\) belongs to the minimum of \(P\xi^3+Q\xi^2+R\xi\) between 0 and \(-\log 6\); uncertain whether this sign or all three are wrong}
\Mis{490}{en-f-S3-538}{538}{\(\displaystyle \Hl{\frac{171}{175}}Ax+P(\log x)^3\)}{\(\displaystyle \Hl{\frac{1026}{875}}Ax+P(\log x)^3\)}{so on p.~\Go{en-f-S3-537}{537}; \(\frac{1026}{875}=\frac{6}{5}.\frac{171}{175}\)}
\Mis{491}{en-f-S3-538}{538}{\(\displaystyle \left(\frac{90}{77}\Hl{-}\epsilon_i\right)Ax+R_{i+2}\)}{\(\displaystyle \left(\frac{90}{77}\Hl{+}\epsilon_i\right)Ax+R_{i+2}\)}{\(u_i\) decreases from \(\frac{6}{5}\) towards \(\frac{90}{77}\), \(C\) being positive}
\Mis{492}{en-f-S3-538}{538}{\(\displaystyle \frac{x}{10}<Ax\Hl{-\psi\frac{x}{6}+\psi}\frac{x}{7}\)}{\(\displaystyle \frac{x}{10}<Ax\Hl{+\psi\frac{x}{6}-\psi}\frac{x}{7}\)}{from the series for \(Vx\); so in the lines that follow}
\Mis{493}{en-f-S3-540}{540}{\(\rho_2=\cdot005637\ldots\)}{\(\rho_2=\Hl{-}\cdot005637\ldots\)}{the product of the roots is \(-\frac{37}{40600}\)}
\Mis{494}{en-f-S3-540}{540}{\(\displaystyle \frac{59595}{51072}=\Hl{\frac{6}{7}}+\frac{11}{51072}\)}{\(\displaystyle \frac{59595}{51072}=\Hl{\frac{7}{6}}+\frac{11}{51072}\)}{\(59595=\frac{7}{6}.51072+11\); so on p.~\Go{en-f-S3-531}{531}}
\Mis{495}{en-f-S3-541}{541}{\(\displaystyle \frac{u_i}{29}+\frac{v_i}{24})+R_{i+3}\log\)}{\(\displaystyle \frac{u_i}{29}+\frac{v_i}{24})\Hl{x}+R_{i+3}\log\)}{the principal term is a multiple of \(x\)}
\Mis{496}{en-f-S3-541}{541}{\(eA=1\cdot\Hl{006774}\ldots\)}{\(eA=1\cdot\Hl{076774}\ldots\)}{so the sum \(1\cdot999394\) requires; exact calculation gives \(1\cdot076578\)}
\Mis{497}{en-f-S3-541}{541}{\(fA=\cdot\Hl{992619}\ldots\)}{\(fA=\cdot\Hl{922619}\ldots\)}{so the sum \(1\cdot999394\) requires; exact calculation gives \(\cdot922611\)}
\Mis{498}{en-f-S3-546}{546}{is of the \Hl{\(i\)th} degree and \(2i\)th}{is of the \Hl{\((i+1)\)th} degree and \(2i\)th}{the determinant has \(i+1\) rows}
\Mis{499}{en-f-S3-548}{548}{\(\displaystyle \left(\Hl{\frac{PR}{Q}}\right)\frac{\beta-\gamma}{(\alpha-\beta)(\alpha-\gamma)}\)}{\(\displaystyle \left(\Hl{\frac{QR}{P}}\right)\frac{\beta-\gamma}{(\alpha-\beta)(\alpha-\gamma)}\)}{so on p.~\Go{en-f-S3-547}{547}, and so the value that follows requires}
\Mis{500}{en-f-S3-549}{549}{\(\displaystyle \frac{T}{\surd(-2U)}=\frac{2U\Hl{+}T}{\surd(-2U)}\)}{\(\displaystyle \frac{T}{\surd(-2U)}=\frac{2U\Hl{-}T}{\surd(-2U)}\)}{\(-\surd(-2U)=\frac{2U}{\surd(-2U)}\); so also \(4U^2-2UT\) below}
\Mis{501}{en-f-S3-549}{549}{\(U^3u_x^2+\{\Hl{2U^2x^2}+(4U^2\)}{\(U^3u_x^2+\{\Hl{-2U^2x^2}+(4U^2\)}{\(C\) and \(B\) are as \(-U\) to \(2U-T\); only so is the equation satisfied}
\Mis{502}{en-f-S3-549}{549}{\(x+2SU-(T+U)^2\}\lambda^x=0\)}{\(x+2SU-(T+U)^2\}^2\lambda^x=0\)}{\(u_x^2\) needs the square, as in the first formula of the page}
\MisW{503}{en-f-S3-549}{549}{if these \Hl{\(i\)} exponentials be subdivided}{if these \Hl{\((i+1)\)} exponentials be subdivided}{"equated to \((i+1)\) multiples of exponentials" just before}
\Mis{504}{en-f-S3-552}{552}{\(h^{\lambda}\) and \Hl{\(\lambda_1\), \(\lambda_2\), \(\ldots\lambda_{\sigma}\)} be the}{\(h^{\lambda}\) and \Hl{\(h_1\), \(h_2\), \(\ldots h_{\sigma}\)} be the}{the unknown is \(h\); so in the lines that follow}
\Mis{505}{en-f-S3-552}{552}{\Hl{\(\sigma_k\) as for the equation in \(\sigma_1\)},}{\Hl{\(\omega_k\) as for the equation in \(\omega_1\)},}{\(\sigma\) is a number; the equations are those in \(\omega_k\) and \(\omega_1\)}
\Mis{506}{en-f-S3-554}{554}{\(\Hl{\omega_t+\theta}\)}{\(\Hl{\omega_{t+\theta}}\)}{\(\theta\) belongs to the index}
\Mis{507}{en-f-S3-555}{555}{\(\displaystyle (ab-\alpha\beta)\left(\cos\frac{\lambda\pi}{i}\right)^2=\Hl{1}\)}{\(\displaystyle (ab-\alpha\beta)\left(\cos\frac{\lambda\pi}{i}\right)^2=\Hl{0}\)}{\(a+b=2K\cos\frac{\lambda\pi}{i}\), \(ab-\alpha\beta=K^2\); so on p.~\Go{en-f-S3-564}{564}}
\Mis{508}{en-f-S3-555}{555}{by virtue \Hl{o} its making \(\phi^{i'}x=0\).}{by virtue \Hl{of} its making \(\phi^{i'}x=0\).}{the f has fallen out}
\Mis{509}{en-f-S3-555}{555}{\(\phi^{i'}x=\Hl{0}\)}{\(\phi^{i'}x=\Hl{x}\)}{a periodic substitution returns to \(x\)}
\Mis{510}{en-f-S3-555}{555}{\(\Hl{v_0}=\beta\)}{\(\Hl{v_1}=\beta\)}{\(v_0\) is 0 here}
\Mis{511}{en-f-S3-555}{555}{\(\Hl{v_0}=b\)}{\(\Hl{v_1}=b\)}{\(v_0\) is 1 here}
\MisW{512}{en-f-S3-555}{555}{\(\displaystyle \Hl{C_1=\frac{\alpha}{\rho},\quad C_1'=\frac{b}{\rho}-1,\quad C_2=0,\quad C_2'=1}\)}{\(\displaystyle \Hl{C_1=0,\quad C_1'=1,\quad C_2=\frac{\alpha}{\rho},\quad C_2'=\frac{b}{\rho}-1}\)}{the indices 1 and 2 are exchanged: \(C_1=u_0=0\), \(C_1^{\prime}=v_0=1\)}
\Mis{513}{en-f-S3-555}{555}{\(\displaystyle \text{ that is, }=\frac{a-b}{2\beta}\text{ or }\frac{2\alpha}{\Hl{a-b}}\)}{\(\displaystyle \text{ that is, }=\frac{a-b}{2\beta}\text{ or }\frac{2\alpha}{\Hl{b-a}}\)}{\(\rho=\frac{a+b}{2}\), so \(b-\rho=\frac{b-a}{2}\)}
\Mis{514}{en-f-S3-556}{556}{\([(\rho_2-a)\rho_1^i+(\rho_1-a)\)}{\([\Hl{-}(\rho_2-a)\rho_1^i+(\rho_1-a)\)}{for \(i=1\) it must give \(ax+\alpha\) over \(\beta x+b\); the limit that follows agrees}
\Mis{515}{en-f-S3-556}{556}{\(-\rho_2^i)x+[(\rho_2-b)\rho_1^i\)}{\(-\rho_2^i)x+[\Hl{-}(\rho_2-b)\rho_1^i\)}{for \(i=1\) it must give \(ax+\alpha\) over \(\beta x+b\); the limit that follows agrees}
\MisW{516}{fr-f-S3-563}{563}{\Hl{de} \(i^{\text{ème}}\) puissance du déterminant.}{\Hl{de la} \(i^{\text{ème}}\) puissance du déterminant.}{the article is missing; so in theorem (2)}
\MisW{517}{fr-f-S3-563}{563}{pour chaque groupe, \Hl{ou} pour le même}{pour chaque groupe, \Hl{où} pour le même}{"où", not "or": within one group one passes from matrix to matrix}
\Mis{518}{fr-f-S3-564}{564}{\Hl{égale} à}{\Hl{égales} à}{agrees with "les racines"}
\Mis{519}{fr-f-S3-564}{564}{\(\displaystyle \phi(x)=\frac{ax+\alpha}{\Hl{bx+\beta}}\)}{\(\displaystyle \phi(x)=\frac{ax+\alpha}{\Hl{\beta x+b}}\)}{the substitution is \(a, \alpha; \beta, b\); so on p.~\Go{en-f-S3-554}{554}}
\Mis{520}{fr-f-S3-565}{565}{principale, qui \Hl{ont} des unités,}{principale, qui \Hl{sont} des unités,}{the diagonal terms are units; p.~\Go{en-f-S3-564}{564} has "sont des unités"}
\Mis{521}{fr-f-S3-565}{565}{J'ai \Hl{donnée} une solution de cette}{J'ai \Hl{donné} une solution de cette}{the object follows the verb}
\MisW{522}{fr-f-S3-565}{565}{systèmes de matrices \Hl{mineurs} de \(M\), de}{systèmes de matrices \Hl{mineures} de \(M\), de}{agrees with "matrices"}
\Mis{523}{fr-f-S3-565}{565}{matrices mineurs de \Hl{\(M\)}, de l'ordre}{matrices mineurs de \Hl{\(M_{\lambda}\)}, de l'ordre}{only the minors of \(M_{\lambda}\) contain \(\lambda\); so on p.~\Go{en-f-S3-566}{566}}
\Mis{524}{fr-f-S3-566}{566}{\(\displaystyle \frac{-(\beta+\gamma)}{\alpha+\beta+\gamma}\Hl{\frac{\nu}{\mu}}\)}{\(\displaystyle \frac{-(\beta+\gamma)}{\alpha+\beta+\gamma}\Hl{\frac{\lambda}{\mu}}\)}{with this and the two corrections in the next lines \(M^2\) is the unit matrix, otherwise not}
\Mis{525}{fr-f-S3-566}{566}{\(\displaystyle \frac{-(\gamma+\alpha)}{\alpha+\beta+\gamma}\Hl{\frac{\lambda}{\mu}}\)}{\(\displaystyle \frac{-(\gamma+\alpha)}{\alpha+\beta+\gamma}\Hl{\frac{\lambda}{\nu}}\)}{reciprocal of \(\frac{\nu}{\lambda}\) in the third line; needed for \(M^2=1\)}
\Mis{526}{fr-f-S3-566}{566}{\(\displaystyle -\frac{\alpha+\beta}{\alpha+\beta+\gamma}\Hl{\frac{\mu}{\nu}}\)}{\(\displaystyle -\frac{\alpha+\beta}{\alpha+\beta+\gamma}\Hl{\frac{\mu}{\lambda}}\)}{reciprocal of the factor in the first line, third place; needed for \(M^2=1\)}
\Mis{527}{fr-f-S3-566}{566}{\(\Hl{\Phi}(-M)^2\)}{\((-M)^2\)}{\emph{Uncertain.} \((-M)^2\) itself is the unit matrix; what the sign \(\Phi\) stands for is uncertain}
\Mis{528}{fr-f-S3-567}{567}{\(\displaystyle -\Hl{\frac{\nu}{\mu}}(a+\rho^2b+\rho c)\)}{\(\displaystyle -\Hl{\frac{\nu}{\lambda}}(a+\rho^2b+\rho c)\)}{the numerators go with the columns (\(\lambda, \mu, \nu\)), the denominators with the lines}
\Mis{529}{fr-f-S3-567}{567}{\(\displaystyle \Hl{\frac{\lambda}{\mu}}(a+\rho b+\rho^2c)\)}{\(\displaystyle \Hl{\frac{\lambda}{\nu}}(a+\rho b+\rho^2c)\)}{the denominators go with the lines (\(\lambda, \mu, \nu\)); see also the next place}
\Mis{530}{fr-f-S3-567}{567}{\(\displaystyle -\Hl{\frac{\mu}{\lambda}}(a+\rho^2b+\rho c)\)}{\(\displaystyle -\Hl{\frac{\mu}{\nu}}(a+\rho^2b+\rho c)\)}{the denominators go with the lines (\(\lambda, \mu, \nu\))}
\Mis{531}{en-f-S3-569}{569}{\(XU + \Hl{VU} = \Omega\)}{\(XU + \Hl{YV} = \Omega\)}{so in the lines that follow}
\Mis{532}{en-f-S3-569}{569}{\((\Hl{e^E} - 1)F\)}{\((\Hl{e^{\lambda E}} - 1)F\)}{the change of \(b\) is \(\lambda a\), that of \(c\) is \(2\lambda b+\lambda^2a\)}
\Mis{533}{en-f-S3-572}{572}{\(\Hl{b^3 - 3ab^3c + 3a^2b^2c^2 - a^3x^3}\)}{\(\Hl{b^6 - 3ab^4c + 3a^2b^2c^2 - a^3c^3}\)}{it is \(4(b^2-ac)^3\)}
\Mis{534}{en-f-S3-574}{574}{and the \Hl{second} a linear function}{and the \Hl{third} a linear function}{\(U\), \(V\) are the two quadratics, \(W\) is linear}
\Mis{535}{en-f-S3-575}{575}{\(\Hl{(\omega'', j'')}\)}{\(\Hl{(j'', \omega'')}\)}{the degree stands first everywhere else}
\Mis{536}{en-f-S3-576}{576}{\(a^2(ac - \Hl{e^2})(ae - 4bd\)}{\(a^2(ac - \Hl{b^2})(ae - 4bd\)}{the weight must be 6, as in the other two forms}
\MisW{537}{en-f-S3-576}{576}{\(\Hl{a^2d^2 + 4ac^3 + 4db^3 - 3b^2c^2 - 6abcd}\)}{\(\Hl{a^2(a^2d^2 + 4ac^3 + 4db^3 - 3b^2c^2 - 6abcd)}\)}{\emph{Uncertain.} Degree 6 is needed and \(a^2\) is missing; he may have left the factor out on purpose}
\Mis{538}{en-f-S3-577}{577}{\(\Hl{a, \quad }ac - b^2\)}{\(ac - b^2\)}{\emph{Uncertain.} Six quantities for five symbols; either this \(a\) goes, or \(a\) is missing before \((c)\) in the line above}
\Mis{539}{en-f-S3-577}{577}{\(ace - \Hl{ad^2} + 2bcd - c^3 - a\)}{\(ace - \Hl{b^2e} + 2bcd - c^3 - a\)}{the determinant on p.~\Go{en-f-S3-581}{581}; \(ad^2\) stands twice}
\Mis{540}{en-f-S3-577}{577}{\(b^3\Hl{)^2} + \text{ a linear function of }\)}{\(b^3\Hl{)f^2} + \text{ a linear function of }\)}{the germ \((c)(d)\) times \(f^2\); degree 7, weight 15}
\Mis{541}{en-f-S3-577}{577}{\((c)^2\)}{\((c)^2\Hl{(\Delta)}\)}{the germ has degree 8 and weight 10; the invariant of degree 12, calculated, has \((c)^2(\Delta)f^4\)}
\Mis{542}{en-f-S3-579}{579}{\(a^2d^2 + 4ac^3 \Hl{+} 6abcd + 4\)}{\(a^2d^2 + 4ac^3 \Hl{-} 6abcd + 4\)}{by performing the division; so below and on p.~\Go{en-f-S3-577}{577}}
\Mis{543}{en-f-S3-579}{579}{\(- 6abcd + 4b^3d \Hl{+} 3b^2c^2\)}{\(- 6abcd + 4b^3d \Hl{-} 3b^2c^2\)}{as in the display above and on p.~\Go{en-f-S3-577}{577}}
\Mis{544}{en-f-S3-582}{582}{\(- 4(2.2)^3 \Hl{+} (3.3)^2\)}{\(- 4(2.2)^3 \Hl{-} (3.3)^2\)}{\(a^3(3.6) = a^2(2.2)(2.4) - 4(2.2)^3 - (3.3)^2\), by calculation}
\Mis{545}{en-f-S3-582}{582}{of the \Hl{four} groundforms proper}{of the \Hl{five} groundforms proper}{the quartic has five, and five are listed}
\Mis{546}{en-f-S3-582}{582}{\(\displaystyle \frac{b^2e}{\Hl{2}} - 3\frac{bcd}{6} + 2\frac{c^3}{8}\)}{\(\displaystyle \frac{b^2e}{\Hl{4}} - 3\frac{bcd}{6} + 2\frac{c^3}{8}\)}{\(a^2d - 3abc + 2b^3\) with \(b, \frac{c}{2}, \frac{d}{3}, \frac{e}{4}\) for \(a, b, c, d\)}
\Mis{547}{en-f-S3-582}{582}{\(\Hl{2b^2e - bcd + 2c^3}\)}{\(\Hl{b^2e - 2bcd + c^3}\)}{four times \(\frac{b^2e}{4} - 3\frac{bcd}{6} + 2\frac{c^3}{8}\)}
\Mis{548}{en-f-S3-583}{583}{\(\Hl{\mathfrak{R}(3, 9)\mathfrak{R}(2, 2) - \mathfrak{R}(2.6)\mathfrak{R}(3, 5)}\)}{\(\Hl{\mathfrak{R}(3; 9)\mathfrak{R}(2; 2) - \mathfrak{R}(2; 6)\mathfrak{R}(3; 5)}\)}{these are deg-orders, written with a semicolon in the same sentence; the point belongs to deg-weights}
\Mis{549}{en-f-S3-583}{583}{\(2.4 + \Hl{3.6}\)}{\(2.4 + \Hl{2.6}\)}{the sum must be \(4.10\); it gives \(QR\)}
\Mis{550}{en-f-S3-584}{584}{\(1 + 1.1 + \Hl{3.6} \text{ and } 1.1 + 2\)}{\(1 + 1.1 + \Hl{3.9} \text{ and } 1.1 + 2\)}{the sum must be \(5.11\); it gives \(b^2S\)}
\Mis{551}{en-f-S3-584}{584}{\(6), (4.7)\Hl{, }(3.5))\)}{\(6), (4.7)(3.5))\)}{the product, as in the line above}
\Mis{552}{en-f-S3-584}{584}{\(\Hl{(2.6) + (2.4) + (1.1)^2(3.6)^2}\)}{\(\Hl{,\ (2.6) + (2.4) + (1.1)^2,\ (3.6)^2}\)}{four separate compositions, for \(b^3S\), \(b^2QR\), \(T^2\), \(Q^3\); the commas between them are missing}
\Mis{553}{en-f-S3-585}{585}{\(\mathfrak{R}4.10) = bT(bS\Hl{ . }QR)\)}{\(\mathfrak{R}4.10) = bT(bS\Hl{,}QR)\)}{\(\mathfrak{R}4.10 = (bS, QR)\), p.~\Go{en-f-S3-583}{583}}
\MisW{554}{en-f-S3-585}{585}{\(\Hl{\mathfrak{R}3.5, \mathfrak{R}5.12, \mathfrak{R}3.6, \mathfrak{R}5.11, \mathfrak{R}4.7, \mathfrak{R}4.10}\)}{\(\Hl{\mathfrak{R}3.5\mathfrak{R}5.12, \mathfrak{R}3.6\mathfrak{R}5.11, \mathfrak{R}4.7\mathfrak{R}4.10}\)}{a linear function of the three products}
\Mis{555}{en-f-S3-585}{585}{\(= (Q^2S, b^2RS, \Hl{bQR})\)}{\(= (Q^2S, b^2RS, \Hl{bQR^2})\)}{the deg-weight must be \(7.17\); so on p.~\Go{en-f-S3-589}{589}}
\Mis{556}{en-f-S3-585}{585}{\((3.6)(\Hl{6.11})\)}{\((3.6)(\Hl{5.11})\)}{the second of the three products}
\MisW{557}{en-f-S3-585}{585}{\(\Hl{5.12 = Lf^2 + 2Mf + N, \quad 4.10 = Pf^2 + 2Qf + R}\)}{\(\Hl{4.10 = Lf^2 + 2Mf + N, \quad 5.12 = Pf^2 + 2Qf + R}\)}{by the values of \(L\) and \(P\) below; \(4.10\) begins with \(a^2f^2\), \(5.12\) with \((a^2c - ab^2)f^2\)}
\Mis{558}{en-f-S3-585}{585}{\(\Hl{4.7 = Lf + M, \quad 3.5 = Pf + Q}\)}{\(\Hl{3.5 = Lf + M, \quad 4.7 = Pf + Q}\)}{\(3.5\) begins with \(a^2f\), \(4.7\) with \((a^2c - ab^2)f\)}
\Mis{559}{en-f-S3-585}{585}{\(\Hl{5abc - 2acd + 8b^2d + 6bc^2}\)}{\(\Hl{5abe - 2acd - 8b^2d + 6bc^2}\)}{from the form \(3; 5\) on p.~\Go{en-f-S3-581}{581} with its sign changed; the weight is 5}
\Mis{560}{en-f-S3-587}{587}{which are \Hl{\(a^4\), \(a^5\)}, that is, it}{which are \Hl{\(a^5\), \(a^4\)}, that is, it}{so lower on the page and in the table on p.~\Go{en-f-S3-586}{586}}
\Mis{561}{en-f-S3-588}{588}{\(\Hl{\mathfrak{R}2.2\mathfrak{R}3.3\mathfrak{R}(4.0)} = (b\)}{\(\Hl{\mathfrak{R}2.4\mathfrak{R}3.6\mathfrak{R}(4.10)} = (b\)}{the numbers printed are the deg-orders; the deg-weights are \(2.4\), \(3.6\), \(4.10\), and give \(Q . T . (bS, QR)\).}
\Mis{562}{en-f-S3-588}{588}{\(\Hl{1.2}\)}{\(\Hl{1.1}\)}{the duad of \(b\), as everywhere else}
\Mis{563}{en-f-S3-589}{589}{\(Q^2\mathfrak{R}\Hl{8.2} = (Q^3ST, bQ^2R^2\)}{\(Q^2\mathfrak{R}\Hl{8.19} = (Q^3ST, bQ^2R^2\)}{\(8; 2\) is its deg-order; \(\mathfrak{R}8.19 = (QST, bR^2T)\), p.~\Go{en-f-S3-588}{588}}
\Mis{564}{en-f-S3-589}{589}{\(b^3S^2\Hl{T^2}\)}{\(b^3S^2\Hl{T}\)}{the deg-weight must be \(12.27\); so at the head of the page}
\Mis{565}{en-f-S3-589}{589}{\(b^3R^3, b^2QRS\Hl{ . }Q^3S)\)}{\(b^3R^3, b^2QRS\Hl{,}Q^3S)\)}{two arguments of deg-weight \(9.21\); so in (8), p.~\Go{en-f-S3-590}{590}}
\Mis{566}{en-f-S3-589}{589}{\(bQRS, \Hl{Q^2RQ^2}, b^2R^3)\)}{\(bQRS, \Hl{Q^2R^2}, b^2R^3)\)}{the deg-weight must be \(8.20\); so on p.~\Go{en-f-S3-588}{588}}
\MisW{567}{en-f-S3-590}{590}{arguments on the \Hl{left-hand} side are four}{arguments on the \Hl{right-hand} side are four}{the four arguments stand on the right of the equations}
\Mis{568}{en-f-S3-590}{590}{\(13.32 = (\Hl{b^2RT}, b^2RS^2T\)}{\(13.32 = (\Hl{b^2R^4T}, b^2RS^2T\)}{the deg-weight must be \(13.32\); so in (7)}
\Mis{569}{en-f-S3-590}{590}{\(Q^2R^2)T(QST\Hl{ . }bR^2T)\)}{\(Q^2R^2)T(QST\Hl{,}bR^2T)\)}{\(\mathfrak{R}8.19 = (QST, bR^2T)\), as in (2)}
\MisW{570}{en-f-S3-590}{590}{\(\Hl{b^3R^4, bQ^2R^3, bQ^2S^2, b^2QSR^2}\)}{\(\Hl{b^3R^4, b^3RS^2, bQ^2R^3, bQ^2S^2, b^2QSR^2, Q^3RS}\)}{\(\mathfrak{R}11.27\) has six arguments on p.~\Go{en-f-S3-589}{589}; two are left out here}
\Mis{571}{en-f-S3-591}{591}{\((3; 5)\Hl{; (2.6)^2(2.2)}\)}{\((3; 5)\Hl{, (2; 6)^2(2; 2)}\)}{deg-orders have the semicolon, and a comma separates the products, as in the other lines}
\Mis{572}{en-f-S3-591}{591}{\(= (4; 6)\Hl{(2.2)}, (3; 5)\)}{\(= (4; 6)\Hl{(2; 2)}, (3; 5)\)}{a deg-order, with semicolon as in the rest of the table}
\Mis{573}{en-f-S3-591}{591}{\((2; 6), \Hl{(4.6)(3.5)}\)}{\((2; 6), \Hl{(4; 6)(3; 5)}\)}{deg-orders, with semicolon as in the rest of the table}
\Mis{574}{en-f-S3-592}{592}{\((5; 3), \Hl{(2.6)^2(4.0)}\)}{\((5; 3), \Hl{(2; 6)^2(4; 0)}\)}{deg-orders, with semicolon as in the rest of the table}
\Mis{575}{en-f-S3-592}{592}{\(\Hl{(5; 1)(4.4)(4.0)}\)}{\(\Hl{, (5; 1)(4; 4)(4; 0), (2; 2)(3; 3)(4; 0)^2}\)}{six products on p.~\Go{en-f-S3-589}{589}; the comma is missing, and the fifth product is left out}
\Mis{576}{en-f-S3-592}{592}{\((5; 1)^2\Hl{(6; 4)}, (5; 1)^2\)}{\((5; 1)^2\Hl{(4; 4)}, (5; 1)^2\)}{the product is \((5.12)^2(4.8)\), p.~\Go{en-f-S3-590}{590}}
\Mis{577}{en-f-S3-592}{592}{\(\Hl{18; 0}\)}{\(\Hl{a(18; 0)}\)}{the products have degree 19, p.~\Go{en-f-S3-591}{591}}
\Mis{578}{en-f-S3-592}{592}{\((5; 1), \Hl{(4; 0)}(3; 3)\)}{\((5; 1), \Hl{(4; 0)^2}(3; 3)\)}{equation (2) on p.~\Go{en-f-S3-590}{590}}
\Mis{579}{en-f-S3-592}{592}{\(\enspace  (6; 4)(13; 1), (9; 3)\)}{\(\enspace  \Hl{(11; 1)(3; 3)(5; 1),}(6; 4)(13; 1), (9; 3)\)}{equation (6) on p.~\Go{en-f-S3-590}{590} is left out}
\Mis{580}{en-f-S3-592}{592}{\(13; 1), (9; 3)\Hl{, }(5; 1)^2\)}{\(13; 1), (9; 3)(5; 1)^2\)}{one product, equation (8) on p.~\Go{en-f-S3-590}{590}}
\Mis{581}{en-f-S3-592}{592}{\(\Hl{1.5}\)}{\(\Hl{1; 5}\)}{a deg-order, as the four that follow}
\Mis{582}{en-f-S3-592}{592}{distributed among \Hl{seven} batches or}{distributed among \Hl{eight} batches or}{eight numbers follow, with the sum 23}
\Mis{583}{en-f-S3-593}{593}{of \Hl{degree 0 and weight 1}; hence the}{of \Hl{degree 1 and weight 0}; hence the}{the form is \(a\)}
\Mis{584}{en-f-S3-593}{593}{\(a\Hl{c} - 4bd + 3c^2\)}{\(a\Hl{e} - 4bd + 3c^2\)}{the weight is 4}
\Mis{585}{en-f-S3-594}{594}{\(\Hl{(1 - x^2)(1 - x^4)}\)}{\(\Hl{2(1 - x^2)(1 - x^4)}\)}{the factor \(\frac{1}{2}\) is lost}
\MisW{586}{en-f-S3-596}{596}{1 1 2 2 \Hl{2.2} 1 are got by subtracting}{1 1 2 2 \Hl{2 2 2} 1 are got by subtracting}{there are eight terms, five of them with the coefficient 2}
\Mis{587}{en-f-S3-597}{597}{5), \Hl{less} expressions depending}{5), \Hl{plus} expressions depending}{they are added in the total subtrahend that follows, and on p.~\Go{en-f-S3-595}{595}}
\Mis{588}{en-f-S3-597}{597}{\((\psi x)^3 + 3\psi x\psi x^2 + 2\Hl{\phi} x^3\)}{\((\psi x)^3 + 3\psi x\psi x^2 + 2\Hl{\psi} x^3\)}{the homogeneous products are those of the terms of \(\psi x\)}
\Mis{589}{en-f-S3-598}{598}{\(\displaystyle \frac{c^{\frac{n^2 - n}{2}}}{(1 - c)(1 - c^2) \ldots (1 - c^n)}z^{q-\Hl{12}}\)}{\(\displaystyle \frac{c^{\frac{n^2 - n}{2}}}{(1 - c)(1 - c^2) \ldots (1 - c^n)}z^{q-\Hl{n}}\)}{the general term}
\Mis{590}{en-f-S3-599}{599}{the \Hl{fourteen} compound syzygants}{the \Hl{thirteen} compound syzygants}{\(R_5\) has the sum of coefficients 13; so on p.~\Go{en-f-S3-596}{596}}
\Mis{591}{en-f-S3-599}{599}{is \Hl{rational} integral function}{is \Hl{a rational} integral function}{}
\Mis{592}{en-f-S3-599}{599}{not only to the \Hl{use} of the degree 5}{not only to the \Hl{case} of the degree 5}{}
\Mis{593}{en-f-S3-599}{599}{according as \Hl{\(\phi 1\)} is positive or}{according as \Hl{\(R(1)\)} is positive or}{the numerator is \(R(x)\)}
\Mis{594}{en-f-S3-600}{600}{\(\displaystyle \Hl{\frac{1}{1 - x^4}}\)}{\(\Hl{1 - x^4}\)}{as in the sentence before}
\Mis{595}{en-f-S3-600}{600}{\(\Hl{R(x^i)}\)}{\(\Hl{R(1)}\)}{\emph{Uncertain.} By p.~\Go{en-f-S3-599}{599} the law depends on the sign of \(R(1)\), the numerator for \(x=1\). But the very next sentence says the same again, there with \(R(x)\) for \(R(1)\), so that something else may have been meant here.}
\Mis{596}{en-f-S3-601}{601}{\(\Hl{414}\)}{\(\Hl{424}\)}{as under (42) in the first series}
\Mis{597}{en-f-S3-601}{601}{\(\Hl{3100}\)}{\(\Hl{3110}\)}{the double of 1555; calculated}
\Mis{598}{en-f-S3-602}{602}{\(36x^{79} + \Hl{188}x^{80} + 94x^{81}\)}{\(36x^{79} + \Hl{140}x^{80} + 94x^{81}\)}{from the column (74) on p.~\Go{en-f-S3-601}{601}: \(1555 + 3468 - 2881 - 2002\)}
\Mis{599}{en-f-S3-602}{602}{\(N = \Hl{x^7}(1 - x^7)\{(1 + x^2\)}{\(N = \Hl{-}(1 - x^7)\{(1 + x^2\)}{the bracket is \(P\), and \(N = -(1 - x^7)P\)}
\Mis{600}{en-f-S3-603}{603}{\(\displaystyle \frac{\Hl{N}}{(2)(3)(4)(5)(6)(7)}\)}{\(\displaystyle \frac{\Hl{x^7 + N}}{(2)(3)(4)(5)(6)(7)}\)}{the numerator on p.~\Go{en-f-S3-602}{602}}
\Mis{601}{en-f-S3-603}{603}{\(5.19\) \(5.21\)\Hl{ \(5.23\)} by the groundforms}{\(5.19\) \(5.21\) by the groundforms}{\(R_5\) ends with \(x^{21}\)}
\Mis{602}{en-f-S3-603}{603}{\(\displaystyle \frac{\Hl{N}}{(2)(3)(4)(5)(6)(7)}\)}{\(\displaystyle \frac{\Hl{x^7 + N}}{(2)(3)(4)(5)(6)(7)}\)}{the numerator on p.~\Go{en-f-S3-602}{602}}
\Mis{603}{en-f-S3-606}{606}{a function \Hl{vanish} may be termed}{a function \Hl{infinite} may be termed}{it is a factor of the denominator, as for "infinity root"}
\Mis{604}{en-f-S3-606}{606}{\(\displaystyle \frac{c_{\lambda,\mu}}{(a_\mu - a_\mu e^x)^\lambda} = -\frac{c_{\lambda,\mu}}{a_\mu^\lambda}\)}{\(\displaystyle \frac{c_{\lambda,\mu}}{(a_\mu - a_\mu e^x)^\lambda} = -\Hl{\Sigma\Sigma}\frac{c_{\lambda,\mu}}{a_\mu^\lambda}\)}{the sum over \(\lambda\) and \(\mu\) remains}
\Mis{605}{en-f-S3-607}{607}{\(\displaystyle \Hl{\int dz\,Fz}\)}{\(\Hl{Fz}\)}{the expansion of \(Fz\) contains \(\frac{k}{z}\); that of the integral contains \(k \log z\)}
\Mis{606}{en-f-S3-607}{607}{\(\displaystyle \frac{f(ae^{-t})}{(1 - \Hl{ae^{-t}x})}\)}{\(\displaystyle \frac{f(ae^{-t})}{(1 - \Hl{a^{-1}e^{t}x})}\)}{by the substitution; it gives the residue of \((a^{-n}e^{nt})f(ae^{-t})\) that follows}
\Mis{607}{en-f-S3-608}{608}{\Hl{\(\nu_1\), \(\nu_2\), \(\ldots\) \(\nu_{\phi(\delta_i)}\)}}{\Hl{\(r_1\), \(r_2\), \(\ldots\) \(r_{\phi(\delta_i)}\)}}{the roots are \(r_q\) in all the formulas; \(\nu\) is another quantity}
\Mis{608}{en-f-S3-608}{608}{\((r_q^ne^{nt})F(r_q^{-1}\Hl{e^t})\)}{\((r_q^ne^{nt})F(r_q^{-1}\Hl{e^{-t}})\)}{only \(r_q\) is replaced by its reciprocal; the next formula needs \(e^{-t}\)}
\Mis{609}{en-f-S3-610}{610}{\(\displaystyle r^{\frac{a}{2}}\Hl{e^{\frac{x}{2}}-r^{-\frac{a}{2}}e^{-\frac{x}{2}}})\)}{\(\displaystyle r^{\frac{a}{2}}\Hl{e^{\frac{ax}{2}}-r^{-\frac{a}{2}}e^{-\frac{ax}{2}}})\)}{so on p.~\Go{en-f-S3-608}{608} and in the next formula}
\Mis{610}{en-f-S3-612}{612}{a common \Hl{numerant}, say \(\delta\), for}{a common \Hl{measure}, say \(\delta\), for}{\emph{Uncertain.} A number \(\delta\) dividing all the indices is meant; the word may also have been "divisor"; "numerant" stands nowhere else}
\Mis{611}{en-f-S3-613}{613}{\(\pi(i-1)\Hl{a_1, a_2, \ldots a_i}\)}{\(\pi(i-1)\Hl{a_1.a_2 \ldots a_i}\)}{the product of the elements, as on p.~\Go{en-f-S3-611}{611}}
\Mis{612}{en-f-S3-614}{614}{\(\displaystyle \frac{n+\delta}{i,}+\epsilon_1\frac{n+\delta-\Hl{i}}{i,}+\ldots\)}{\(\displaystyle \frac{n+\delta}{i,}+\epsilon_1\frac{n+\delta-\Hl{1}}{i,}+\ldots\)}{the numerators run from \(n+\delta\) to \(n+\delta-i+1\)}
\Mis{613}{en-f-S3-614}{614}{\(\displaystyle \eta\left(\frac{\nu+k}{i,}\pm\frac{\Hl{\nu'}-k}{i,}\right)\)}{\(\displaystyle \eta\left(\frac{\nu+k}{i,}\pm\frac{\Hl{\nu}-k}{i,}\right)\)}{the pair goes over into itself when \(\nu\) becomes \(-\nu\); there is no \(\nu^{\prime}\)}
\Mis{614}{en-f-S3-617}{617}{\(\displaystyle \frac{5}{96}\nu-\frac{1}{32}(\frac{\nu}{2,}-\frac{\nu-1}{2,}\)}{\(\displaystyle \frac{5}{96}\nu-\frac{1}{32}\Hl{\nu}(\frac{\nu}{2,}-\frac{\nu-1}{2,}\)}{the term is \((-)^{\nu}C\nu\) with \(C=-\frac{27}{864}\)}
\Mis{615}{en-f-S3-617}{617}{\(\displaystyle \frac{1}{9}\left(\Hl{\frac{\nu-1}{3,}-\frac{\nu+1}{3,}}\right)\)}{\(\displaystyle \frac{1}{9}\left(\Hl{\frac{\nu+1}{3,}-\frac{\nu-1}{3,}}\right)\)}{at \(\nu=1\) the term \(D\Sigma(\rho^{\nu+1}-\rho^{\nu-1})\) is \(-3D=-\frac{1}{9}\); only so the sum vanishes there}
\Mis{616}{en-f-S3-618}{618}{\(\displaystyle \Hl{-\tau_1t + \tau_2\frac{t^2}{2} - \tau_3\frac{t^3}{3} \ldots}\)}{\(\displaystyle \Hl{e^{-\tau_1t + \tau_2\frac{t^2}{2} - \tau_3\frac{t^3}{3} \ldots}}\)}{\emph{Uncertain.} \(T\) must be the exponential itself; or else \(e^T\) should stand for \(T\) four times in the next line (compare p.~\Go{en-f-S3-617}{617})}
\Mis{617}{en-f-S3-618}{618}{\(\displaystyle \frac{\nu^{j-3}}{\Pi(j-3)} + H_2\tau\Hl{\frac{\nu^{j-3}}{\Pi(j-3)}} \ldots\)}{\(\displaystyle \frac{\nu^{j-3}}{\Pi(j-3)} + H_2\tau\Hl{\frac{\nu^{j-5}}{\Pi(j-5)}} \ldots\)}{so in \(V_5\) and \(V_6\) below}
\Mis{618}{en-f-S3-619}{619}{\(\displaystyle \frac{\sigma_2^2}{2304}+\frac{\sigma_4}{\Hl{5160}})\nu^2\)}{\(\displaystyle \frac{\sigma_2^2}{2304}+\frac{\sigma_4}{\Hl{5760}})\nu^2\)}{half of \(\frac{\sigma_4}{2880}\), from \(V_6\) by integration}
\Mis{619}{en-f-S3-619}{619}{\(\displaystyle =\Hl{\int_{\gamma}^{0}d\nu V}, \text{ and so on}\)}{\(\displaystyle =\Hl{\int_{0}^{\nu}d\nu V_7}, \text{ and so on}\)}{each \(V\) is the integral of the one before, and \(V_8\) vanishes with \(\nu\)}
\Mis{620}{en-f-S3-619}{619}{\(\ldots\Hl{(2\nu)^q}\ldots\)}{\(\ldots\Hl{(2\nu)^{2q}}\ldots\)}{it goes with \(-s_{2q}\)}
\Mis{621}{en-f-S3-619}{619}{\(-(2\Hl{n})^{2q}+\sigma_{2q}\)}{\(-(2\Hl{\nu})^{2q}+\sigma_{2q}\)}{so in the example on p.~\Go{en-f-S3-620}{620}: \(4\nu^2-s_2\)}
\Mis{622}{en-f-S3-619}{619}{\(\displaystyle \frac{B_{2q-1}}{\Pi2q}\{(2\Hl{n})^{2q}-\sigma_{2q}\}\)}{\(\displaystyle \frac{B_{2q-1}}{\Pi2q}\{(2\Hl{\nu})^{2q}-\sigma_{2q}\}\)}{so in the example on p.~\Go{en-f-S3-620}{620}: \(4\nu^2-s_2\)}
\Mis{623}{en-f-S3-620}{620}{\(\displaystyle \Sigma^0_{\mu\pi_i-1}\frac{\Hl{V_1}}{\pi_i}\)}{\(\displaystyle \Sigma^0_{\mu\pi_i-1}\frac{\Hl{V_i}}{\pi_i}\)}{\(W_1\) for \(i\) components is \(\frac{V_i}{\pi_i}\) (p.~\Go{en-f-S3-618}{618}); below, for two components, \(V_2=\nu\)}
\Mis{624}{en-f-S3-620}{620}{\(\displaystyle \frac{n+\frac{p+q}{2}}{n}=\frac{pq\Hl{-p-q}-1}{2}\)}{\(\displaystyle \frac{n+\frac{p+q}{2}}{n}=\frac{pq\Hl{+p+q}-1}{2}\)}{so on p.~\Go{en-f-S3-621}{621}}
\Mis{625}{en-f-S3-621}{621}{\(\ldots \Hl{u_{n+j-1}}\)}{\(\ldots \Hl{u_{n-j}}\)}{\emph{Uncertain.} The indices fall, as in the series for \(v\); a denominator of degree \(j\) (p.~\Go{en-f-S3-622}{622}) gives a relation ending with \(u_{n-j}\) and \(v_{-n-j}\), but the print ends the second with \(v_{-n-j-1}\)}
\Mis{626}{en-f-S3-631}{631}{\(\Hl{\bar{4}}\)}{\(\Hl{4}\)}{\(\partial^4\delta^5d^5\) and \(\partial^5\delta^4d^5\) have 4, and the table is symmetrical in \(\partial\), \(\delta\), \(d\)}
\Mis{627}{en-f-S3-637}{637}{may be \Hl{formed} indefinitely near}{may be \Hl{found} indefinitely near}{so twice above on this page}
\Mis{628}{en-f-S3-637}{637}{\(\lambda(b\gamma-\Hl{c\alpha})+\mu(c\alpha-a\gamma)\)}{\(\lambda(b\gamma-\Hl{c\beta})+\mu(c\alpha-a\gamma)\)}{the three determinants of the coefficients in the two expressions}
\Mis{629}{en-f-S3-637}{637}{\(c\alpha-a\gamma)+\nu(\Hl{a\gamma}-b\alpha)=0\)}{\(c\alpha-a\gamma)+\nu(\Hl{a\beta}-b\alpha)=0\)}{the three determinants of the coefficients in the two expressions}
\MisW{630}{en-f-S3-641}{641}{single point, \Hl{or} which being removed,}{single point, \Hl{on} which being removed,}{\emph{Uncertain.} The branches are removed and a point remains; it could also be "of which", or "or" could be superfluous}
\MisW{631}{en-f-S3-648}{648}{\(vu=-uv\), \Hl{\(u^2=1\), \(v^2=1\)}, is that}{\(vu=-uv\), \Hl{\(u^2=-1\), \(v^2=-1\)}, is that}{so on p.~\Go{en-f-S3-647}{647}; with \(u^2=v^2=1\) the determinant would be \(z^2-y^2-x^2\)}
\Mis{632}{en-f-S3-654}{654}{\(\displaystyle \Sigma \frac{1}{\pi\lambda\pi\mu \ldots l^{\lambda} \Hl{m} \ldots}\)}{\(\displaystyle \Sigma \frac{1}{\pi\lambda\pi\mu \ldots l^{\lambda} \Hl{m^{\mu}} \ldots}\)}{the exponent has fallen out; so in the formula above}
\Mis{633}{en-f-S3-659}{659}{\(\displaystyle \frac{(n + 1)(n + 2) \ldots (n + i - 1)}{\Hl{1, 2, \ldots (i - 1)}}\)}{\(\displaystyle \frac{(n + 1)(n + 2) \ldots (n + i - 1)}{\Hl{1.2 \ldots (i - 1)}}\)}{a product}
\Mis{634}{en-f-S3-665}{665}{be not \Hl{greater} than the concluant.}{be not \Hl{less} than the concluant.}{the concluant must be shared out by units among the \(i-1\) terms that remain}
\Mis{635}{en-f-S3-667}{667}{of \Hl{points, or lines} parallel to}{of \Hl{points on lines} parallel to}{the points on each line give a component, the number of lines the number of parts}
\Mis{636}{en-f-S3-667}{667}{\(i\) in \Hl{number}, such partitions}{\(i\) in \Hl{magnitude}, such partitions}{the \(j\) parts are each at most \(i\)}
\Mis{637}{en-f-S3-668}{668}{coefficient of \Hl{\(n\)} in the development}{coefficient of \Hl{\(x^n\)} in the development}{so below: the coefficient of \(x^na^i\)}
\Mis{638}{en-f-S3-671}{671}{5, \Hl{\((2j - 1)\)} respectively from}{5, \Hl{\(\ldots (2j - 1)\)} respectively from}{there are \(j\) numbers}
\MisW{639}{en-f-S3-673}{673}{\Hl{equi-frequent and any number which appears in the second, fourth \(\ldots\) range is unequi-frequent}}{\Hl{unequi-frequent and any number which appears in the second, fourth \(\ldots\) range is equi-frequent}}{\(j\) itself is in the first range and has the frequencies 0 and 1; so on p.~\Go{en-f-S3-674}{674}}
\Mis{640}{en-f-S3-674}{674}{\(\displaystyle \Hl{{}'}\vartheta x = \text{ or } > \frac{x^2}{4} - \frac{x}{2}\)}{\(\displaystyle \vartheta x = \text{ or } > \frac{x^2}{4} - \frac{x}{2}\)}{the stroke is printed, but the function is the \(\vartheta x\) just defined}
\Mis{641}{en-f-S3-674}{674}{function of \Hl{\(x\)}, where \(M\), \(M'\)}{function of \Hl{\(\log x\)}, where \(M\), \(M'\)}{"of a similar form"}
\Mis{642}{en-f-S3-675}{675}{of 60792 to \Hl{39268}; that is to say,}{of 60792 to \Hl{39208}; that is to say,}{\(100000-60792\)}
\MisW{643}{en-f-S3-675}{675}{\(\displaystyle \Hl{\left(\vartheta j + \vartheta\frac{j}{2} \ldots + \vartheta\frac{j}{k - 1} - k\vartheta\frac{j}{k}\right) + \left(\vartheta\frac{j}{k + 1} \ldots + \vartheta\frac{j}{2k - 1} - k\vartheta\frac{j}{2k}\right)}\)}{\(\displaystyle \Hl{\left(Tj + T\frac{j}{2} \ldots + T\frac{j}{k - 1} - (k - 1)T\frac{j}{k}\right) + \left(T\frac{j}{k + 1} \ldots + T\frac{j}{2k - 1} - (k - 1)T\frac{j}{2k}\right)}\)}{as in the case \(k = 3\) above; only so the values \(\frac{k-1}{2k}j^2\) and \(\frac{k-1}{2k}(j+1)^2\) come out}
\Mis{644}{en-f-S3-676}{676}{\(\Hl{125 - 63, }62 - 42, 41 - 32\)}{\(62 - 42, 41 - 32\)}{\(125-63\) is Range No. 1; the frequencies and the period that follow begin with No. 2}
\Mis{645}{en-f-S3-676}{676}{\(32, 31 - \Hl{24, 23} - 21, 20\)}{\(32, 31 - \Hl{26, 25} - 21, 20\)}{\(\frac{125}{5}=25\), so Range No. 5 begins with 25}
\Mis{646}{en-f-S3-676}{676}{2, \(\ldots\) \Hl{41, 1, 2, \(\ldots\) 62}, will be seen}{2, \(\ldots\) \Hl{62, 1, 2, \(\ldots\) 41}, will be seen}{in each pair that follows the frequency in the longer series stands first}
\Mis{647}{en-f-S3-679}{679}{\Hl{\(i\)}.}{\Hl{\(i\) finite }.}{a word is missing; the case \(i = \infty\) was dealt with just before}
\Mis{648}{en-f-S3-685}{685}{the other of \Hl{\(j\)} unequal parts not}{the other of \Hl{\(j - \theta\)} unequal parts not}{the square takes \(\theta\) of the \(j\) parts; so in the second case and in vol. IV, p. 32.}
\MisW{649}{en-f-S3-685}{685}{into \(\theta\) parts is the coefficient}{into \(\theta\) \Hl{unequal }parts is the coefficient}{the numerator \(x^{\frac{1}{2}(\theta^2+\theta)}\) belongs to unequal parts only}
\Mis{650}{en-f-S3-685}{685}{\(\displaystyle \frac{x^{\frac{\theta^2+\theta}{2}}}{1 - x.1 - x^2 \ldots}\)}{\(\displaystyle \frac{x^{\frac{\theta^2+\theta}{2}}}{1 - x.1 - x^2 \ldots\Hl{1 - x^{\theta}}}\)}{the product ends with \(1 - x^{\theta}\); so on p.~\Go{en-f-S3-686}{686}}
\clearpage\Drop{notes}{0}{Notes}
\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Notes}
\noindent These notes were written for this edition. They tell what became of some of the results and questions in these papers, and they name the sources. Where a calculation is ours, the note says so.\par
\Subhead{Forms}
\KSym{S3-104}{p.~104}{The word graph}{Here it stands for the first time in the sense of today's graph theory. This is what N.~L. Biggs, E.~K. Lloyd and R.~J. Wilson say in \emph{Graph Theory 1736--1936} (1976, p.~65; quoted in J.~Miller's \href{https://mathshistory.st-andrews.ac.uk/Miller/mathword/g/}{\emph{Earliest Known Uses of Some of the Words of Mathematics}}). Three years before, Sylvester had given the same name to the curve that a point of a linkage describes (\Pp{S3-28}{p.~28}).}
\KSym{S3-139}{p.~139}{A cubic and a quartic together}{A.~E. Brouwer and M.~Popoviciu have calculated this system again: 63 forms are needed. S.~Gundelfinger had one too many, and Sylvester took away two that cannot be spared. In both cases he had taken products of simpler forms to be independent of each other, and they are not (\emph{Sylvester versus Gundelfinger}, \href{https://doi.org/10.3842/SIGMA.2012.075}{SIGMA~8 (2012), 075}). Our own calculation, made before we knew their paper, gave the same.}
\KSym{S3-309}{p.~309}{The fundamental postulate}{Sylvester's tables rest on it. J.~Hammond showed in 1882, with a form of the seventh order, that it is not true in general (\href{https://doi.org/10.1112/plms/s1-14.1.85}{Proc.\ London Math.\ Soc.~14, 85--88}). The forms in the tables exist all the same, as the note on this page says; but some are missing. We have compared the tables (\Pp{S3-283}{pp.~283--311}) with those that A.~E. Brouwer has put together from later papers (\href{https://aeb.win.tue.nl/math/invar.html}{aeb.win.tue.nl}). For the orders 5, 6 and 8 every entry is right. For the order 7 there are 147 forms, and Sylvester has 124. For the order 9 there are 476, and he has 415. For the order 10 there are 510, and he has 475. The complete numbers for 9 and 10 are due to R.~Lercier and M.~Olive (\href{https://arxiv.org/abs/1509.08749}{arXiv:1509.08749}).}
\KSym{S3-460}{p.~460}{The theorem on compound determinants}{C.~W. Borchardt showed that it does not hold. Sylvester authorized him to withdraw it in his name, and this was done in the same year (\href{https://eudml.org/doc/183426}{Crelle~89 (1880), 82--85}). Borchardt gives the right value for the simplest case. The theorem with one distributed set, on \Pp{S3-459}{p.~459}, is true.}
\KSym{S3-648}{p.~648}{Nonions}{Two matrices with \(vu=\rho uv\), \(u^3=v^3=1\) are now known as generalized Pauli matrices, or, when one of them is diagonal and the other moves the coordinates round, as clock and shift matrices. H.~Weyl used them for every order in quantum mechanics (\href{https://doi.org/10.1007/BF02055756}{Zeitschrift für Physik~46 (1927), 1--46}).}
\Subhead{Numbers}
\KSym{S3-313}{p.~313}{The number 66}{It is not a sum of two rational cubes. This follows from a theorem of J.~Coates and A.~Wiles (\href{https://doi.org/10.1007/BF01402975}{Invent.\ Math.~39 (1977), 223--251}): if the curve \(x^3+y^3=66\) had a rational point, the \(L\)-function of the curve would be zero at \(s=1\). By our calculation its value there is \(3.934\). So all the numbers up to 100 are decided.}
\KSym{S3-315}{p.~315}{Primes of the form \(18n\pm1\)}{The two primes that Sylvester names as missing, 557 and 593, are still missing when \(y\) goes up to 2\,000\,000. As far as such a search can show, the law fails there. Fractions do help in some cases: for \(x=-\frac{250}{19}\), \(y=\frac{71}{19}\) the form \(x^3-3xy^2-y^3\) has the value \(3\cdot593\). What he wanted to conclude is true. Every prime \(18n-1\) is a sum of two rational cubes, and so is 9 times every prime \(18n+1\), for example \(17=\left(\frac{18}{7}\right)^3-\left(\frac{1}{7}\right)^3\) and \(9\cdot19=\left(\frac{37}{7}\right)^3+\left(\frac{20}{7}\right)^3\). The reason is that for these numbers the \(L\)-function of the curve changes its sign in the functional equation (S.~Das and S.~Jha, \href{https://arxiv.org/abs/2508.05361}{arXiv:2508.05361}, (0.1), after B.~J. Birch and N.~M. Stephens), so that it is zero at \(s=1\), and that a curve whose \(L\)-function is zero there has infinitely many rational points. This last theorem was proved in 2026 (OpenAI, \href{https://github.com/openai/math}{\emph{On the Birch and Swinnerton-Dyer Conjecture for elliptic curves over \(\mathbb{Q}\)}}, 19~December 2026).}
\KSym{S3-316}{p.~316}{Sums of two cubes}{The numbers up to 16168 that are sums of two rational cubes are listed in the \href{https://oeis.org/A159843}{OEIS (A159843)}. We have compared all the classes of this paper with the list. The classes in \(p\) and \(q\) without the factor 9, and those with 9 that have only one prime, contain no such number; neither do the classes of the two theorems on \Pp{S3-313}{p.~313}. But all numbers of the forms \(9pq\) and \(9p_1p_2^2\) are in it, for example \(495=\left(\frac{342361}{43212}\right)^3-\left(\frac{57241}{43212}\right)^3\). The reason given in the note before this one holds for all numbers of the four forms with 9 and two primes. Sylvester took these forms back on \Pp{S3-437}{p.~437}. In Father Pépin's list 31 and 67 are wrong: \(31=\left(\frac{137}{42}\right)^3-\left(\frac{65}{42}\right)^3\) and \(67=\left(\frac{5353}{1323}\right)^3+\left(\frac{1208}{1323}\right)^3\). Pépin had stated the case of 31 without a proof (L.~E. Dickson, \href{https://archive.org/details/historyoftheoryo02dickuoft}{\emph{History of the Theory of Numbers}~II}, p.~574).}
\KSym{S3-321}{p.~321}{Totient}{The word has stayed; it was introduced here (J.~Miller, \href{https://mathshistory.st-andrews.ac.uk/Miller/mathword/t/}{\emph{Earliest Known Uses}}). The sign \(\tau\) has not: one writes \(\phi\), as before Sylvester.}
\KSym{S3-351}{p.~351}{The chain of derived points}{N.~Schappacher calls this memoir the high point in the history of the method of tangents and secants: it goes furthest into the structure that this method gives to the rational points of a cubic (\href{http://irma.math.unistra.fr/~schappa/NSch/Publications_files/1991a_LoiDeGrpe.pdf}{\emph{Développement de la loi de groupe sur une cubique}}, Progress in Math.~91 (1991), 159--184, pp.~168--169). In today's words, with a point of inflexion as zero, the points of the natural scale are the multiples of one point by \(1\), \(-2\), \(4\), \(-5\), \(7\), \(-8\), \(\ldots\)}
\KSym{S3-437}{p.~437}{A test for primes}{The observation in the postscript does not hold for all numbers, and the test falls with it. For \(P=11\), \(Q=3\) the difference \(\delta\) is~2, although 11 is prime and 3 is a residue of 11. We have not looked for earlier remarks on this.}
\KSym{S3-444}{p.~444}{2, 3, 7, 43, 1807}{This series is now called Sylvester's sequence (\href{https://oeis.org/A000058}{OEIS~A000058}).}
\KSym{S3-545}{p.~545}{The limits for the primes}{In 1896, one year before Sylvester's death, J.~Hadamard (\href{https://doi.org/10.24033/bsmf.545}{Bull.\ Soc.\ Math.\ France~24, 199--220}) and C.~de~la Vallée~Poussin proved, each by himself, that the two limits can be brought as near to one another as one likes. They used Riemann's function. H.~G. Diamond and P.~Erdős showed later that Chebyshev's method, with enough terms, leads to limits as near to 1 as one likes. To show this, however, they need the theorem itself (\href{https://static.renyi.hu/~p_erdos/1981-11.pdf}{Enseign.\ Math.\ (2)~26 (1980), 313--321}).}
\KSym{S3-621}{p.~621}{Compounds and non-compounds of two numbers}{Of the whole numbers from \(1\) on exactly \(\frac{1}{2}(p-1)(q-1)\) cannot be paid with coins of the values \(p\) and \(q\); the greatest of them is \(pq-p-q\). This is now the first theorem on the \href{https://en.wikipedia.org/wiki/Coin_problem}{coin problem}, which is named after G.~Frobenius. In 1884 Sylvester also set it as a question in the \emph{Educational Times} (volume~41 of the reprints, p.~21, no.~7382).}

\clearpage\Drop{edition}{0}{Text, sources and credits}
\Banner{EDITORIAL APPENDIX \quad / \quad 5}{Text, sources and credits}
\noindent This edition contains Volume~III of \emph{The Collected Mathematical Papers of James Joseph Sylvester}, published by the Cambridge University Press in 1909. H.~F. Baker edited it.
The volume holds eighty-nine papers of the years 1870 to 1883. Thirty-one of them were published in French.
They stand in English at their place in the volume, and the French originals follow after the last paper.

\Subhead{Reading the text}
\noindent The \Go{list-1}{contents} in front give the page of each paper. The numbers in the outer margin are the page numbers of the volume of 1909; in the French papers they open the same page in the other language.\par\smallskip
\noindent The references, notes and texts that H.~F. Baker added are left out in this version, except the sources under the titles of the papers. His additions become free in the European Union on 1~January 2027.\par

\Subhead{The printed text}
\noindent The spelling, the punctuation and the notation are those of the print, \Go{misprints}{misprints} included. The numbers of the formulas stand on the right; in the print they often stand on the left. The notes are counted through each paper; the print marks them with signs that begin anew on every page. Wide formulas are set in a smaller type.
The drawings are made anew over the photographs of the print, with their lines and letters where the print has them. This includes the diagrams of the paper on chemistry and algebra.
\par\smallskip
\noindent Two AI models read the photographs independently of each other. A program compared the two readings, and every place where they differed was looked up on the photographs. A word by word comparison with the machine readings of the libraries followed. Then every formula was gone through for misprints and errors; most of the doubtful ones were calculated. In a last test ninety-six errors were planted on forty-eight pages, drawn by lot from Volumes II to IV. Four readers that did not know the places compared these pages with the photographs. They found all ninety-six and one sign that had really been read wrongly, which is corrected. Errors may remain. Consult the print where exact wording or notation matters.\par

\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent The two readers were Claude Opus 5.6 and Claude Sonnet 5.6, both at effort low. Claude Opus 5.6 at effort high looked for the misprints and errors and checked them a second time. Claude Opus 5.6 at effort medium redrew the figures. OpenAI GPT-6.2 Sol at reasoning effort max translated the French papers
with a glossary made from Sylvester's own English; the formulas were carried over from the original by program. Claude Opus 5.6 at effort medium read the translation beside the original.
Claude Opus 5.6 at effort max compared the readings, assembled the text, compiled the lists and the notation guide and set the volume, on 28~December 2026.\par\smallskip
\noindent The photographs are those of the Internet Archive:
the \href{https://archive.org/details/collectedmathema03sylv_0}{copy of the University of Illinois}.
Editable sources are in the \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/editions/sylvester}{repository of the edition}, together with the other volumes. J.~J. Sylvester died in 1897. His papers are in the public domain in the European Union and in the United States. H.~F. Baker died in 1956. His additions are in the public domain in the United States; in the European Union they are protected until the end of 2026. The editable source can be set without them. The project dedicates its rights in the transcription, translation, editing, drawings and typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. This edition is published for educational, non-profit purposes. If you hold rights in this work and object to its publication here, please open an issue in the repository and we will take it down.\par\endgroup

\clearpage\endgroup
% ---- Volume IV
\begingroup
% Volume IV
\renewcommand{\Vol}{4}\renewcommand{\VolName}{IV}
\renewcommand{\ContentsFoot}{\vskip 12pt\par\noindent{\sffamily\small\Go{cover}{Title}\hfill \Go{list-1}{1--11}\quad\Go{list-2}{12--24}\quad\Go{list-3}{25--37}\quad\Go{list-4}{38--51}\quad\Go{list-5}{52--63}\quad\Go{list-6}{64--75}\hfill\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}\hfill\thepage}\par}
% short names of the papers, for the header
\UnitName{en}{1}{1. A Constructive Theory of Partitions, Arranged in Three Acts…}
\UnitName{en}{2}{2. On the Numbers of Distinct Common Fractions…}
\UnitName{en}{3}{3. Note on Legendre's Theorem Cited in a Note…}
\UnitName{en}{4}{4. On the Indefinite Product 1 - x . 1 - x² . 1…}
\UnitName{en}{5}{5. On a Theorem of Partitions}
\UnitName{en}{6}{6. Graphical Proof of Euler's Theorem…}
\UnitName{en}{7}{7. Graphical Proof of a Theorem of Euler's…}
\UnitName{en}{8}{8. On a Theorem on Partitions of Complex Numbers…}
\UnitName{en}{9}{9. On the Number of Fractions Contained in any “Farey Series”…}
\UnitName{en}{10}{10. On the Equation to the Secular Inequalities in the Planetary…}
\UnitName{en}{11}{11. On the Involution and Evolution of Quaternions}
\UnitName{en}{12}{12. On the Involution of Two Matrices of the Second Order}
\UnitName{en}{13}{13. On Quantities Forming a Group of Nonions…}
\UnitName{en}{14}{14. On Quaternions, Nonions, Sedenions, etc.}
\UnitName{en}{15}{15. On Involutants and Other Allied Species of Invariants to Matrix…}
\UnitName{en}{16}{16. On the Three Laws of Motion in the World of Universal Algebra}
\UnitName{en}{17}{17. Equations in Matrices}
\UnitName{en}{18}{18. On Quantities Forming a Group of Nonions…}
\UnitName{en}{19}{19. On a Recent Note by M. D. André}
\UnitName{en}{20}{20. On the Solution of a Very Extensive Class…}
\UnitName{en}{21}{21. On the Correspondence Between Two Different…}
\UnitName{en}{22}{22. On Mr. Brioschi's Theorem Concerning…}
\UnitName{en}{23}{23. On an Extension of Harriot's Law…}
\UnitName{en}{24}{24. On Monothetic Equations}
\UnitName{en}{25}{25. On the Matrix Equation px = xq}
\UnitName{en}{26}{26. On the Solution of the Most General Case…}
\UnitName{en}{27}{27. On the Two Methods, Hamilton's…}
\UnitName{en}{28}{28. On the Explicit Solution of Hamilton's…}
\UnitName{en}{29}{29. On the General Solution of the Linear…}
\UnitName{en}{30}{30. On the Trinomial Linear Equation in Matrices…}
\UnitName{en}{31}{31. Lectures on the Principles of Universal Algebra}
\UnitName{en}{32}{32. On the Solution of a Class of Equations in Quaternions}
\UnitName{en}{33}{33. On Hamilton's Quadratic Equation and the General Unilateral…}
\UnitName{en}{34}{34. Note on Captain MacMahon's Transformation of the Theory…}
\UnitName{en}{35}{35. On the D'Alembert-Carnot Geometrical Paradox and its Resolution}
\UnitName{en}{36}{36. On a New Theory of Algebraic Forms}
\UnitName{en}{37}{37. Note on Schwarzian Derivatives}
\UnitName{en}{38}{38. On Reciprocants}
\UnitName{en}{39}{39. Note on Certain Elementary Geometrical Notions…}
\UnitName{en}{40}{40. On the Trinomial Unilateral Quadratic Equation in Matrices…}
\UnitName{en}{41}{41. Inaugural Lecture at Oxford: On the Method of Reciprocants as…}
\UnitName{en}{42}{42. Lectures on the Theory of Reciprocants}
\UnitName{en}{43}{43. On the Irreducible Pure Reciprocants…}
\UnitName{en}{44}{44. On an Extension of the Theorem on the Number…}
\UnitName{en}{45}{45. Note on Differential Invariants}
\UnitName{en}{46}{46. On the Differential Equation of a Curve…}
\UnitName{en}{47}{47. On an Extension of a Theorem of Clebsch…}
\UnitName{en}{48}{48. On the Differential Equation to a Curve of any Order}
\UnitName{en}{49}{49. On the So-Called Tschirnhausen Transformation}
\UnitName{en}{50}{50. On a Discovery by Mr. James Hammond…}
\UnitName{en}{51}{51. On Hamilton's Numbers}
\UnitName{en}{52}{52. On What Are Called Hamilton's Numbers}
\UnitName{en}{53}{53. Note on a Proposed Addition to the Vocabulary of Ordinary…}
\UnitName{en}{54}{54. On Certain Inequalities Relating to Prime Numbers}
\UnitName{en}{55}{55. On Perfect Numbers}
\UnitName{en}{56}{56. On a Special Class of Divisors of the Sum…}
\UnitName{en}{57}{57. On the Impossibility of the Existence…}
\UnitName{en}{58}{58. On Perfect Numbers}
\UnitName{en}{59}{59. Elementary Proof of Dirichlet's Theorem…}
\UnitName{en}{60}{60. On the Divisors of the Sum of a Geometrical Series whose First…}
\UnitName{en}{61}{61. Note on Certain Difference Equations which Possess an Unique…}
\UnitName{en}{62}{62. On the Biorthogonal Reduction…}
\UnitName{en}{63}{63. On the Complete Correspondence Between…}
\UnitName{en}{64}{64. On the Representation of the Continued…}
\UnitName{en}{65}{65. On the Value of a Finite and Purely Periodic…}
\UnitName{en}{66}{66. A New Proof that a General Quadric May be Reduced to its…}
\UnitName{en}{67}{67. On the Reduction of a Bilinear Quantic of the nth Order…}
\UnitName{en}{68}{68. On an Arithmetical Theorem in Periodic Continued Fractions}
\UnitName{en}{69}{69. On a Funicular Solution of Buffon's “Problem of the Needle”…}
\UnitName{en}{70}{70. On the Ratio of the Circumference…}
\UnitName{en}{71}{71. Proof That π Cannot Be a Root of an Algebraic…}
\UnitName{en}{72}{72. On Arithmetical Series}
\UnitName{en}{73}{73. Note on a Nine Schoolgirls Problem}
\UnitName{en}{74}{74. On the Goldbach-Euler Theorem Regarding Prime Numbers}
\UnitName{en}{75}{75. On the Number of Proper Vulgar Fractions in Their Lowest Terms…}
\UnitName{fr}{2}{2. Sur les nombres de fractions ordinaires inégales…}
\UnitName{fr}{3}{3. Note sur le théorème de Legendre cité dans une note…}
\UnitName{fr}{4}{4. Sur le produit indéfini 1 - x . 1 - x² . 1 - x³ …}
\UnitName{fr}{5}{5. Sur un théorème de partitions}
\UnitName{fr}{6}{6. Preuve graphique du théorème d'Euler…}
\UnitName{fr}{7}{7. Démonstration graphique d'un théorème d'Euler…}
\UnitName{fr}{8}{8. Sur un théorème de partitions de nombres complexes…}
\UnitName{fr}{13}{13. Sur les quantités formant un groupe de nonions…}
\UnitName{fr}{18}{18. Sur les quantités formant un groupe de nonions…}
\UnitName{fr}{19}{19. Sur une note récente de M. D. André}
\UnitName{fr}{20}{20. Sur la solution d'une classe très étendue…}
\UnitName{fr}{21}{21. Sur la correspondance entre deux espèces…}
\UnitName{fr}{22}{22. Sur le théorème de M. Brioschi, relatif aux…}
\UnitName{fr}{23}{23. Sur une extension de la loi de Harriot relative aux…}
\UnitName{fr}{24}{24. Sur les équations monothétiques}
\UnitName{fr}{25}{25. Sur l'équation en matrices px = xq}
\UnitName{fr}{26}{26. Sur la solution du cas le plus général…}
\UnitName{fr}{27}{27. Sur les deux méthodes, celle de Hamilton et celle…}
\UnitName{fr}{28}{28. Sur la solution explicite de l'équation quadratique…}
\UnitName{fr}{29}{29. Sur la résolution générale de l'équation linéaire…}
\UnitName{fr}{30}{30. Sur l'équation linéaire trinôme en matrices d'…}
\UnitName{fr}{36}{36. Sur une nouvelle théorie de formes algébriques}
\UnitName{fr}{43}{43. Sur les réciprocants purs irréductibles…}
\UnitName{fr}{44}{44. Sur une extension du théorème relatif au nombre…}
\UnitName{fr}{45}{45. Note sur les invariants différentiels}
\UnitName{fr}{46}{46. Sur l'équation différentielle d'une courbe d'ordre…}
\UnitName{fr}{47}{47. Sur une extension d'un théorème de Clebsch relatif…}
\UnitName{fr}{50}{50. Sur une découverte de M. James Hammond relative…}
\UnitName{fr}{52}{52. Sur les nombres dits de Hamilton}
\UnitName{fr}{55}{55. Sur les nombres parfaits}
\UnitName{fr}{56}{56. Sur une classe spéciale des diviseurs de la somme…}
\UnitName{fr}{57}{57. Sur l'impossibilité de l'existence d'un nombre…}
\UnitName{fr}{58}{58. Sur les nombres parfaits}
\UnitName{fr}{59}{59. Preuve élémentaire du théorème de Dirichlet…}
\UnitName{fr}{62}{62. Sur la réduction biorthogonale d'une forme…}
\UnitName{fr}{63}{63. Sur la correspondance complète entre les fractions…}
\UnitName{fr}{64}{64. Sur la représentation des fractions continues qui…}
\UnitName{fr}{65}{65. Sur la valeur d'une fraction continue finie…}
\UnitName{fr}{70}{70. Sur le rapport de la circonférence au diamètre}
\UnitName{fr}{71}{71. Preuve que π ne peut pas être racine d'une équation…}
\UnitName{fr}{Q}{French passages in the English papers}

\input{v4-figures}
\pagestyle{empty}\setcounter{footnote}{0}\setcounter{equation}{0}

\AtKey{cover}\BookmarkAt{cover}{-1}{Volume IV, 1882--1897}
\noindent\Series{READING EDITION}\hfill{\sffamily\small\color{Sea}1882--1897}\par
\vspace*{13mm}
\noindent{\LARGE\color{Ink}James Joseph Sylvester}\par
\vskip 6mm
\noindent{\fontsize{29}{35}\selectfont\color{Ink}\raggedright Collected Mathematical Papers\par}
\vskip 5mm
\noindent{\Large\color{Ink}Volume IV, 1882--1897}\par
\vskip 7mm\Rule\vskip 6mm
\noindent{\large Seventy-five papers, among them the constructive theory of partitions, the algebra of matrices, nonions and quaternions, the lectures on reciprocants, Hamilton's numbers, perfect numbers, Dirichlet's theorem on progressions, Buffon's problem of the needle and arithmetical series.\par}
\vskip 11mm
\begingroup
\newcommand{\ReadingChoice}[3]{\par\vskip 11pt\noindent
 \Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{21}{25}\selectfont #2}\kern 5pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 11pt\Rule}
\noindent\Series{READ THE TEXTS}\par\vskip 7pt\Rule
\ReadingChoice{en-1}{The papers in English}{AI-transcribed; forty of them translated from the French by AI}
\ReadingChoice{fr-2}{The forty French papers}{AI-transcribed original texts}
\endgroup
\vskip 10mm
\noindent\begin{minipage}[t]{.49\linewidth}
\Series{CONTENTS}\par\vskip 7pt
\large\raggedright
\Go{list-1}{Papers 1--11}\par\smallskip
\Go{list-2}{Papers 12--24}\par\smallskip
\Go{list-3}{Papers 25--37}\par\smallskip
\Go{list-4}{Papers 38--51}\par\smallskip
\Go{list-5}{Papers 52--63}\par\smallskip
\Go{list-6}{Papers 64--75}\par\smallskip
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}
\Series{EDITORIAL APPENDIX}\par\vskip 7pt
\large\raggedright
\Go{glossary}{Glossary for the French papers}\par\smallskip
\Go{symbols}{Notation}\par\smallskip
\Go{misprints}{Misprints of the print}\par\smallskip
\Go{notes}{Notes}\par\smallskip
\Go{edition}{Text, sources and credits}\par
\end{minipage}\par
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small The numbers of the papers are those of the volume edited by H.~F. Baker in 1912. Select a title or a page number in the contents to open the paper.\par
\end{minipage}
\vskip 6mm\Rule\vskip 4mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\hfill{\sffamily\small\ToFront}\par
\clearpage

\Drop{list-1}{0}{Contents: 1--11}
\Banner{CONTENTS\quad / \quad 1}{Papers 1--11}
\THead

\URow{1}{1}{A Constructive Theory of Partitions, Arranged in Three Acts, an Interact and an Exodion}{\emph{American Journal of Mathematics}, \textsc{v}. (1882), pp. 251--330; \textsc{vi}. (1884), pp. 334--336.}{1--83}{}
\URow{2}{2}{On the Numbers of Distinct Common Fractions That Can Be Expressed Using Numbers Not Exceeding a Given Number}{\emph{Comptes Rendus}, \textsc{xcvi}. (1883), pp. 409--413.}{84--87}{Sur les nombres de fractions ordinaires inégales qu'on peut exprimer en se servant de chiffres qui n'excèdent pas un nombre donné}
\URow{3}{3}{Note on Legendre's Theorem Cited in a Note Published in the \emph{Comptes Rendus}}{\emph{Comptes Rendus}, \textsc{xcvi}. (1883), pp. 463--465.}{88--90}{Note sur le théorème de Legendre cité dans une note insérée dans les Comptes Rendus}
\URow{4}{4}{On the Indefinite Product \(1 - x . 1 - x^2 . 1 - x^3 \ldots\)}{\emph{Comptes Rendus}, \textsc{xcvi}. (1883), p. 674.}{91}{Sur le produit indéfini \(1 - x . 1 - x^2 . 1 - x^3 \ldots\)}
\URow{5}{5}{On a Theorem of Partitions}{\emph{Comptes Rendus}, \textsc{xcvi}. (1883), pp. 674, 675.}{92}{Sur un théorème de partitions}
\URow{6}{6}{Graphical Proof of Euler's Theorem on the Partition of Pentagonal Numbers}{\emph{Comptes Rendus}, \textsc{xcvi}. (1883), pp. 743--745.}{93, 94}{Preuve graphique du théorème d'Euler sur la partition des nombres pentagonaux}
\URow{7}{7}{Graphical Proof of a Theorem of Euler's Concerning Partitions of Numbers}{\emph{Comptes Rendus}, \textsc{xcvi}. (1883), pp. 1110--1112.}{95, 96}{Démonstration graphique d'un théorème d'Euler concernant les partitions des nombres}
\URow{8}{8}{On a Theorem on Partitions of Complex Numbers Contained in a Theorem of Jacobi}{\emph{Comptes Rendus}, \textsc{xcvi}. (1883), pp. 1276--1280.}{97--100}{Sur un théorème de partitions de nombres complexes contenu dans un théorème de Jacobi}
\URow{9}{9}{On the Number of Fractions Contained in any “Farey Series” of which the Limiting Number is Given}{\emph{Philosophical Magazine}, \textsc{xv}. (1883), pp. 251--257; \textsc{xvi}. (1883), pp. 230--233.}{101--109}{}
\URow{10}{10}{On the Equation to the Secular Inequalities in the Planetary Theory}{\emph{Philosophical Magazine}, \textsc{xvi}. (1883), pp. 267--269.}{110, 111}{}
\URow{11}{11}{On the Involution and Evolution of Quaternions}{\emph{Philosophical Magazine}, \textsc{xvi}. (1883), pp. 394--396.}{112--114}{}
\ContentsFoot\clearpage
\Drop{list-2}{0}{Contents: 12--24}
\Banner{CONTENTS\quad / \quad 2}{Papers 12--24}
\THead
\URow{12}{12}{On the Involution of Two Matrices of the Second Order}{\emph{British Association Report, Southport} (1883), pp. 430--432.}{115--117}{}
\URow{13}{13}{On Quantities Forming a Group of Nonions Analogous to Hamilton's Quaternions}{\emph{Comptes Rendus}, \textsc{xcvii}. (1883), pp. 1336--1340.}{118--121}{Sur les quantités formant un groupe de nonions analogues aux quaternions de Hamilton}
\URow{14}{14}{On Quaternions, Nonions, Sedenions, etc.}{\emph{Johns Hopkins University Circulars}, \textsc{iii}. (1884), pp. 7--9.}{122--132}{}
\URow{15}{15}{On Involutants and Other Allied Species of Invariants to Matrix Systems}{\emph{Johns Hopkins University Circulars}, \textsc{iii}. (1884), pp. 9--12, 34, 35.}{133--145}{}
\URow{16}{16}{On the Three Laws of Motion in the World of Universal Algebra}{\emph{Johns Hopkins University Circulars}, \textsc{iii}. (1884), pp. 33, 34, 57.}{146--151}{}
\URow{17}{17}{Equations in Matrices}{\emph{Johns Hopkins University Circulars}, \textsc{iii}. (1884), p. 122.}{152, 153}{}
\URow{18}{18}{On Quantities Forming a Group of Nonions Analogous to Hamilton's Quaternions}{\emph{Comptes Rendus}, \textsc{xcviii}. (1884), pp. 273--276, 471--475.}{154--159}{Sur les quantités formant un groupe de nonions analogues aux quaternions de Hamilton}
\URow{19}{19}{On a Recent Note by M. D. André}{\emph{Comptes Rendus}, \textsc{xcviii}. (1884), pp. 550, 551.}{160, 161}{Sur une note récente de M. D. André}
\URow{20}{20}{On the Solution of a Very Extensive Class of Equations in Quaternions}{\emph{Comptes Rendus}, \textsc{xcviii}. (1884), pp. 651, 652.}{162}{Sur la solution d'une classe très étendue d'équations en quaternions}
\URow{21}{21}{On the Correspondence Between Two Different Kinds of Functions of Two Correlative and Equally Numerous Systems of Quantities}{\emph{Comptes Rendus}, \textsc{xcviii}. (1884), pp. 779--781.}{163--165}{Sur la correspondance entre deux espèces différentes de fonctions de deux systèmes de quantités, corrélatifs et également nombreux}
\URow{22}{22}{On Mr. Brioschi's Theorem Concerning Symmetric Functions}{\emph{Comptes Rendus}, \textsc{xcviii}. (1884), pp. 858--862.}{166--168}{Sur le théorème de M. Brioschi, relatif aux fonctions symétriques}
\URow{23}{23}{On an Extension of Harriot's Law for Algebraic Equations}{\emph{Comptes Rendus}, \textsc{xcviii}. (1884), pp. 1026--1030.}{169--172}{Sur une extension de la loi de Harriot relative aux équations algébriques}
\URow{24}{24}{On Monothetic Equations}{\emph{Comptes Rendus}, \textsc{xcix}. (1884), pp. 13--15.}{173--175}{Sur les équations monothétiques}
\ContentsFoot\clearpage
\Drop{list-3}{0}{Contents: 25--37}
\Banner{CONTENTS\quad / \quad 3}{Papers 25--37}
\THead
\URow{25}{25}{On the Matrix Equation \(px = xq\)}{\emph{Comptes Rendus}, \textsc{xcix}. (1884), pp. 67--71; 115, 116.}{176--180}{Sur l'équation en matrices \(px = xq\)}
\URow{26}{26}{On the Solution of the Most General Case of Linear Equations in Binary Quantities, That Is, in Quaternions or Matrices of the Second Order}{\emph{Comptes Rendus}, \textsc{xcix}. (1884), pp. 117, 118.}{181, 182}{Sur la solution du cas le plus général des équations linéaires en quantités binaires, c'est-à-dire en quaternions ou en matrices du second ordre}
\URow{27}{27}{On the Two Methods, Hamilton's and the Author's, for Solving the Linear Equation in Quaternions}{\emph{Comptes Rendus}, \textsc{xcix}. (1884), pp. 473--476, 502--505.}{183--187}{Sur les deux méthodes, celle de Hamilton et celle de l'auteur, pour résoudre l'équation linéaire en quaternions}
\URow{28}{28}{On the Explicit Solution of Hamilton's Quadratic Equation in Quaternions or in Matrices of the Second Order}{\emph{Comptes Rendus}, \textsc{xcix}. (1884), pp. 555--558, 621--631.}{188--198}{Sur la solution explicite de l'équation quadratique de Hamilton en quaternions ou en matrices du second ordre}
\URow{29}{29}{On the General Solution of the Linear Equation in Matrices of Any Order}{\emph{Comptes Rendus}, \textsc{xcix}. (1884), pp. 409--412, 432--436.}{199--205}{Sur la résolution générale de l'équation linéaire en matrices d'un ordre quelconque}
\URow{30}{30}{On the Trinomial Linear Equation in Matrices of Any Order}{\emph{Comptes Rendus}, \textsc{xcix}. (1884), pp. 527--529.}{206, 207}{Sur l'équation linéaire trinôme en matrices d'un ordre quelconque}
\URow{31}{31}{Lectures on the Principles of Universal Algebra}{\emph{American Journal of Mathematics}, \textsc{vi}. (1884), pp. 270--286.}{208--224}{}
\URow{32}{32}{On the Solution of a Class of Equations in Quaternions}{\emph{Philosophical Magazine}, \textsc{xvii}. (1884), pp. 392--397.}{225--230}{}
\URow{33}{33}{On Hamilton's Quadratic Equation and the General Unilateral Equation in Matrices}{\emph{Philosophical Magazine}, \textsc{xviii}. (1884), pp. 454--458.}{231--235}{}
\URow{34}{34}{Note on Captain MacMahon's Transformation of the Theory of Invariants}{\emph{Messenger of Mathematics}, \textsc{xiii}. (1884), pp. 163--165.}{236, 237}{}
\URow{35}{35}{On the D'Alembert-Carnot Geometrical Paradox and its Resolution}{\emph{Messenger of Mathematics}, \textsc{xiv}. (1885), pp. 92--96.}{238--241}{}
\URow{36}{36}{On a New Theory of Algebraic Forms}{\emph{Comptes Rendus}, \textsc{ci}. (1885), pp. 1042--1046, 1110--1111, 1225--1229, 1461--1464.}{242--251}{Sur une nouvelle théorie de formes algébriques}
\URow{37}{37}{Note on Schwarzian Derivatives}{\emph{Messenger of Mathematics}, \textsc{xv}. (1886), pp. 74--76.}{252--254}{}
\ContentsFoot\clearpage
\Drop{list-4}{0}{Contents: 38--51}
\Banner{CONTENTS\quad / \quad 4}{Papers 38--51}
\THead
\URow{38}{38}{On Reciprocants}{\emph{Messenger of Mathematics}, \textsc{xv}. (1886), pp. 88--92.}{255--258}{}
\URow{39}{39}{Note on Certain Elementary Geometrical Notions and Determinations}{\emph{Proceedings of the London Mathematical Society}, \textsc{xvi}. (1885), pp. 201--215.}{259--271}{}
\URow{40}{40}{On the Trinomial Unilateral Quadratic Equation in Matrices of the Second Order}{\emph{Quarterly Journal of Mathematics}, \textsc{xx}. (1885), pp. 305--312.}{272--277}{}
\URow{41}{41}{Inaugural Lecture at Oxford: On the Method of Reciprocants as Containing an Exhaustive Theory of the Singularities of Curves}{\emph{Nature}, \textsc{xxxiii}. (1886), pp. 222--231.}{278--302}{}
\URow{42}{42}{Lectures on the Theory of Reciprocants}{\emph{American Journal of Mathematics}, \textsc{viii}. (1886), pp. 196--260; \textsc{ix}. pp. 1--37, 113--161, 297--352; \textsc{x}. pp. 1--16. Delivered in Oxford, 1886.}{303--513}{}
\URow{43}{43}{On the Irreducible Pure Reciprocants of the Fourth Order}{\emph{Comptes Rendus}, \textsc{cii}. (1886), pp. 152, 153.}{514}{Sur les réciprocants purs irréductibles du quatrième ordre}
\URow{44}{44}{On an Extension of the Theorem on the Number of Asyzygetic Invariants of a Given Type to a Class of Analogous Forms}{\emph{Comptes Rendus}, \textsc{cii}. (1886), pp. 1430--1435. Cf. p. 459, above.}{515--519}{Sur une extension du théorème relatif au nombre d'invariants asyzygétiques d'un type donné à une classe de formes analogues}
\URow{45}{45}{Note on Differential Invariants}{\emph{Comptes Rendus}, \textsc{cii}. (1886), pp. 31--34.}{520--523}{Note sur les invariants différentiels}
\URow{46}{46}{On the Differential Equation of a Curve of Any Order}{\emph{Comptes Rendus}, \textsc{ciii}. (1886), pp. 408--411. Also, above, p. 492.}{524--526}{Sur l'équation différentielle d'une courbe d'ordre quelconque}
\URow{47}{47}{On an Extension of a Theorem of Clebsch on Curves of the Fourth Degree}{\emph{Comptes Rendus}, \textsc{cii}. (1886), pp. 1532--1534.}{527, 528}{Sur une extension d'un théorème de Clebsch relatif aux courbes du quatrième degré}
\URow{48}{48}{On the Differential Equation to a Curve of any Order}{\emph{Nature}, \textsc{xxxiv}. (1886), pp. 365, 366.}{529, 530}{}
\URow{49}{49}{On the So-Called Tschirnhausen Transformation}{\emph{Crelle's Journal}, \textsc{c}. (1887), pp. 465--486.}{531--549}{}
\URow{50}{50}{On a Discovery by Mr. James Hammond Concerning a Certain Series of Numbers That Occur in the Theory of the Tschirnhausen Transformation}{\emph{Comptes Rendus}, \textsc{civ}. (1887), pp. 1228--1231.}{550--552}{Sur une découverte de M. James Hammond relative à une certaine série de nombres qui figurent dans la théorie de la transformation Tschirnhausen}
\URow{51}{51}{On Hamilton's Numbers}{\emph{Philosophical Transactions of the Royal Society of London}, \textsc{clxxviii}. (1887), pp. 285--312; \textsc{clxxix}. (1888), pp. 65--71.}{553--584}{}
\ContentsFoot\clearpage
\Drop{list-5}{0}{Contents: 52--63}
\Banner{CONTENTS\quad / \quad 5}{Papers 52--63}
\THead
\URow{52}{52}{On What Are Called Hamilton's Numbers}{\emph{Compte Rendu de l'Assoc. Française} (\emph{Toulouse}), 1887, pp. 164--168.}{585--587}{Sur les nombres dits de Hamilton}
\URow{53}{53}{Note on a Proposed Addition to the Vocabulary of Ordinary Arithmetic}{\emph{Nature}, \textsc{xxxvii}. (1888), pp. 152, 153.}{588--591}{}
\URow{54}{54}{On Certain Inequalities Relating to Prime Numbers}{\emph{Nature}, \textsc{xxxviii}. (1888), pp. 259--262.}{592--603}{}
\URow{55}{55}{On Perfect Numbers}{\emph{Comptes Rendus}, \textsc{cvi}. (1888), pp. 403--405.}{604--606}{Sur les nombres parfaits}
\URow{56}{56}{On a Special Class of Divisors of the Sum of a Geometric Series}{\emph{Comptes Rendus}, \textsc{cvi}. (1888), pp. 446--450.}{607--610}{Sur une classe spéciale des diviseurs de la somme d'une série géométrique}
\URow{57}{57}{On the Impossibility of the Existence of an Odd Perfect Number with Fewer Than 5 Distinct Prime Divisors}{\emph{Comptes Rendus}, \textsc{cvi}. (1888), pp. 522--526.}{611--614}{Sur l'impossibilité de l'existence d'un nombre parfait impair qui ne contient pas au moins 5 diviseurs premiers distincts}
\URow{58}{58}{On Perfect Numbers}{\emph{Comptes Rendus}, \textsc{cvi}. (1888), pp. 641, 642; \emph{Mathesis}, \textsc{viii}. (1888), pp. 57--61.}{615--619}{Sur les nombres parfaits}
\URow{59}{59}{Elementary Proof of Dirichlet's Theorem on Arithmetical Progressions in the Cases Where the \emph{Common Difference} Is 8 or 12}{\emph{Comptes Rendus}, \textsc{cvi}. (1888), pp. 1278--1281, 1385--1386.}{620--624}{Preuve élémentaire du théorème de Dirichlet sur les progressions arithmétiques dans les cas où la raison est 8 ou 12}
\URow{60}{60}{On the Divisors of the Sum of a Geometrical Series whose First Term is Unity and Common Ratio any Positive or Negative Integer}{\emph{Nature}, \textsc{xxxvii}. (1888), pp. 417, 418.}{625--629}{}
\URow{61}{61}{Note on Certain Difference Equations which Possess an Unique Integral}{\emph{Messenger of Mathematics}, \textsc{xviii}. (1888--9), pp. 113--122.}{630--637}{}
\URow{62}{62}{On the Biorthogonal Reduction of a Lineo-Linear Form to Its Canonical Form}{\emph{Comptes Rendus}, \textsc{cviii}. (1889), pp. 651--653.}{638--640}{Sur la réduction biorthogonale d'une forme linéo-linéaire à sa forme canonique}
\URow{63}{63}{On the Complete Correspondence Between the Continued Fractions Expressing the Two Roots of a Quadratic Equation with Rational Coefficients}{\emph{Comptes Rendus}, \textsc{cviii}. (1889), pp. 1037--1041.}{641--644}{Sur la correspondance complète entre les fractions continues qui expriment les deux racines d'une équation quadratique dont les coefficients sont des nombres rationnels}
\ContentsFoot\clearpage
\Drop{list-6}{0}{Contents: 64--75}
\Banner{CONTENTS\quad / \quad 6}{Papers 64--75}
\THead
\URow{64}{64}{On the Representation of the Continued Fractions Expressing the Two Roots of a Quadratic Equation}{\emph{Comptes Rendus}, \textsc{cviii}. (1889), pp. 1084--1086.}{645, 646}{Sur la représentation des fractions continues qui expriment les deux racines d'une équation quadratique}
\URow{65}{65}{On the Value of a Finite and Purely Periodic Continued Fraction}{\emph{Comptes Rendus}, \textsc{cviii}. (1889), pp. 1195--1198.}{647--649}{Sur la valeur d'une fraction continue finie et purement périodique}
\URow{66}{66}{A New Proof that a General Quadric May be Reduced to its Canonical Form (that is, a Linear Function of Squares) by Means of a Real Orthogonal Substitution}{\emph{Messenger of Mathematics}, \textsc{xix}. (1890), pp. 1--5.}{650--653}{}
\URow{67}{67}{On the Reduction of a Bilinear Quantic of the \(n\)th Order to the Form of a Sum of \(n\) Products by a Double Orthogonal Substitution}{\emph{Messenger of Mathematics}, \textsc{xix}. (1890), pp. 42--46.}{654--658}{}
\URow{68}{68}{On an Arithmetical Theorem in Periodic Continued Fractions}{\emph{Messenger of Mathematics}, \textsc{xix}. (1890), pp. 63--67.}{659--662}{}
\URow{69}{69}{On a Funicular Solution of Buffon's “Problem of the Needle” in its Most General Form}{\emph{Acta Mathematica}, \textsc{xiv}. (1890-1), pp. 185--205.}{663--679}{}
\URow{70}{70}{On the Ratio of the Circumference to the Diameter}{\emph{Comptes Rendus}, \textsc{cxi}. (1890), pp. 778--780. See p. 682, below; footnote.}{680, 681}{Sur le rapport de la circonférence au diamètre}
\URow{71}{71}{Proof That \(\pi\) Cannot Be a Root of an Algebraic Equation with Integer Coefficients}{\emph{Comptes Rendus}, \textsc{cxi}. (1890), pp. 866--871.}{682--686}{Preuve que \(\pi\) ne peut pas être racine d'une équation algébrique à coefficients entiers}
\URow{72}{72}{On Arithmetical Series}{\emph{Messenger of Mathematics}, \textsc{xxi}. (1892), pp. 1--19, 87--120.}{687--731}{}
\URow{73}{73}{Note on a Nine Schoolgirls Problem}{\emph{Messenger of Mathematics}, \textsc{xxii}. (1893), pp. 159, 160.}{732, 733}{}
\URow{74}{74}{On the Goldbach-Euler Theorem Regarding Prime Numbers}{\emph{Nature}, \textsc{lv}. (1896--7), pp. 196, 197; 269.}{734--737}{}
\URow{75}{75}{On the Number of Proper Vulgar Fractions in Their Lowest Terms that Can be Formed with Integers not Greater than a Given Number}{\emph{Messenger of Mathematics}, \textsc{xxvii}. (1898), pp. 1--5.}{738--742}{}

\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\EnterLanguage{en}{fr}{English}{French original}
\BookmarkAt{en-1}{0}{The papers in English}
% The Collected Mathematical Papers of James Joseph Sylvester, Volume IV (Cambridge, 1912). The papers in English; those that he wrote in French stand here in an AI translation.
% AI transcription from the page photographs: read by Claude Opus 5.6 at effort low and, independently, by Claude Sonnet 5.6 at effort low; every difference decided on
% the photographs; the misprints checked by Claude Opus 5.6 at effort high; assembled and checked by Claude Opus 5.6 at effort max, 28 December 2026. CC0 1.0.
% The French papers: AI translation by OpenAI GPT-6.2 Sol at reasoning effort max, 28 December 2026, read beside the original by Claude Opus 5.6 at effort medium.
% The formulas are carried over from the original by program.
\selectlanguage{english}\frenchspacing

\UnitStart{1}{PAPER 1}{1. A Constructive Theory of Partitions, Arranged in Three Acts, an Interact and an Exodion}
\NFolio{S4}{1}\PaperTitle{A Constructive Theory of Partitions, Arranged in Three Acts, an Interact and an Exodion}
\SourceLine{\emph{American Journal of Mathematics}, \textsc{v}. (1882), pp. 251--330; \textsc{vi}. (1884), pp. 334--336.}
\Head{\textsc{Act I. On Partitions Regarded as Entities.}}
\Center{\(\ldots\) seeming parted,}
\Center{But yet a union in partition.}
\Right{\emph{Twelfth-night.}}
(1) \textsc{In} the new method of partitions it is essential to consider a partition as a \emph{definite thing}, which end is attained by regularization of the succession of its parts according to some prescribed law. The simplest law for the purpose is that the arrangement of the parts shall be according to their order of magnitude. A leading idea of the method is that of correspondence between different complete systems of partitions regularized in the manner aforesaid. The perception of the correspondence is in many cases greatly facilitated by means of a graphical method of representation, which also serves \emph{per se} as an instrument of transformation.

(2) The most obvious mode of graphically representing a partition is by means of a network or web formed by two systems of parallel lines or filaments. Any continuous portion of such web will serve to represent a partition, as for example the graph
\[\begin{matrix} & \ast & \ast & \ast & \\ \ast & \ast & \ast & \ast & \ast \\ \ast & \ast & \ast & \ast & \ast \\ \ast & \ast & \ast & \ast & \\ & \ast & \ast & \ast & \end{matrix}\]
will represent the partition 3 5 5 4 3 of 20 by reading off the successive numbers of nodes parallel to the horizontal lines of the web. This, however, is not a regularized partition; the partition will be represented in its regularized form by such a graph as the following:
\[\begin{matrix} \ast & \ast & \ast & \ast & \ast & & \\ & \ast & \ast & \ast & \ast & \ast & \\ & \ast & \ast & \ast & \ast & & \\ & & & \ast & \ast & \ast & \\ & & & & \ast & \ast & \ast \end{matrix}\] \NFolio{S4}{2}which corresponds to the order 5 5 4 3 3, but it may be represented much more advantageously by the figure
\[\begin{matrix} \ast & \ast & \ast & \ast & \ast \\ \ast & \ast & \ast & \ast & \ast \\ \ast & \ast & \ast & \ast & \\ \ast & \ast & \ast & & \\ \ast & \ast & \ast & & \end{matrix}\]
which is a portion of the web bounded by lines of nodes belonging to the two systems of parallel filaments. Any such portion becomes then subject to the important condition that the two transverse parallel readings will each give a regularized partition, one being in the present example 5 5 4 3 3, and the other 5 5 5 3 2. Any such graph as this will be termed a \emph{regular} partition-graph, and the two partitions which it represents will be said to be conjugate to one another. The mere conception of a regular graph serves at once by effecting an interchange (so to say) between the warp and the woof, through the principle of correspondence, to establish a well-known fundamental theorem of reciprocity. In the last figure, the extent\Fn{\emph{Extent} may be used to denote the number of nodes on a line or column or angle of a graph; \emph{content} the number of nodes in the graph itself; but I have by inadvertence in what follows frequently applied \emph{content} alike to designate areal and linear numerosity.} of (meaning the number of nodes contained by) the uppermost horizontal line or filament is the maximum magnitude of any element (or part) of the partition, and the extent of the first vertical line is the number of the parts. Hence, every regularized partition beginning with \(i\) and containing \(j\) parts is conjugate to another beginning with \(j\) and containing \(i\) parts. The content of the graph (that is, the sum of the parts) of the partition is the same in both cases (it will sometimes be convenient to speak of the \emph{partible number} as the content of the elements of the partition). From the above correspondence it is clear that if two complete partition-systems be formed with the same content in one of which the largest part is \(i\) and the number of parts \(j\), and in the other the largest part is \(j\) and the number of the parts \(i\), the order (that is, the number of partitions) of the first system will be identical with the order of the second: so that calling the content \(n\), it follows that \(n-i\) may be decomposed in as many ways into \(j-1\) parts as \(n-j\) into \(i-1\) parts.

(3) This, however, is not the usual nor the more convenient mode of expressing the reciprocity in question. We may, for the two partition systems spoken of, substitute two others of larger inclusion, taking for the first, all partitions of \(n\) in which no one part is greater than \(i\), and the number of parts is not greater than \(j\) (that is, is \(j\) or fewer), and for the second system, one subject to the same conditions as just stated, but with \(i\) and \(j\) (as before) interchanged: it is obvious that each regularized partition \NFolio{S4}{3}of one system will be conjugate to one regularized partition of the other system, and accordingly the order of the two systems will be the same\Fn{The above proof of the theorem of reciprocity is due to Dr Ferrers, the present head of Gonville and Caius College, Cambridge. It possesses the double merit of having set the first example of graphical construction and of putting into salient relief the principle of correspondence, applied to the theory of partitions. It was never made public by its author, but first promulgated by myself in the \emph{Lond. and Edin. Phil. Mag.} for 1853.}.

(4) When \(i=\infty\) it follows from the general theorem of reciprocity last established, that the number of partitions of \(n\) into \(j\) parts or fewer will be the same as the number of ways of composing \(n\) with the integers \(1, 2, \ldots j\), and is therefore the coefficient of \(x^n\) in the expansion of
\[\frac{1}{1-x.1-x^2\ldots 1-x^j}.\]

Thus, then, we can at once find the general term in
\[\frac{1}{(1-a)(1-ax)(1-ax^2)\ldots},\]
expanded according to ascending powers of \(a\); for, if the above fraction be regarded as the product of an infinite number of infinite series arising from the expansion of the several factors
\[\frac{1}{1-a}, \frac{1}{1-ax}, \frac{1}{1-ax^2}, \ldots\]
it will readily be seen that the coefficient of \(x^na^j\) will be the number of ways in which \(n\) can be resolved into \(j\) parts or fewer, that is, by what has been just shown is the coefficient of \(x^n\) in
\[\frac{1}{1-x.1-x^2\ldots 1-x^j};\]
and this being true for all values of \(n\), it follows that the entire coefficient of \(a^j\) is the fraction last written developed in ascending powers of \(x\); so that
\[\begin{aligned} &\frac{1}{(1-a)(1-ax)(1-ax^2)\ldots} \\ &\quad = 1+\frac{1}{1-x}a+\frac{1}{1-x.1-x^2}a^2+\frac{1}{1-x.1-x^2.1-x^3}a^3\ldots \end{aligned}\]
as is well known.

The general term in
\[\frac{1}{(1-a)(1-ax)\ldots(1-ax^i)}\]
is also well known to be
\[\frac{1-x^{i+1}.1-x^{i+2}\ldots 1-x^{i+j}}{1-x.1-x^2\ldots 1-x^j}a^j,\] \NFolio{S4}{4}or in other words, the number of ways of resolving \(n\) into \(j\) parts none greater than \(i\) is the coefficient of \(x^n\) in the fraction
\[\frac{1-x^{i+1}.1-x^{i+2}\ldots 1-x^{i+j}}{1-x.1-x^2\ldots 1-x^j},\]
which [denoting \(1-x^q\) by \((q)\)] is the same as
\[\frac{(1)(2)\ldots(i+j)}{(1)(2)\ldots(i).(1)(2)\ldots(j)},\]
and furnishes, if I am not mistaken, Euler's proof of the theorem of reciprocity already established by means of the correspondence of conjugate partitions.

(5) [It may be as well to advert here to the practical method of obtaining the conjugate to a given partition. For this purpose it is only necessary to call \(a_i\) the number of parts in the given partition not less than \(i\); \(a_1\), \(a_2\), \(a_3\), \(\ldots a_i\ldots\) continued to infinity (or which comes to the same thing until \(i\) is equal to the maximum part), will be the required conjugate.]

(6) The following very beautiful method of obtaining the general term in question by the constructive method is due to Mr F. Franklin of the Johns Hopkins University\Fn{For a vindication of the constructive method applied to this and an allied theorem, see p. \EdPage{\Pp{S4-18}{18}} \emph{et seq.}}:

He, as it were, interpolates between the theorem to be established in general and the theorem for \(i=\infty\), and attaches a definite meaning to the above fraction regarded as a generating function when the factors in the numerator are limited to the first \(q\) of them, \(q\) being any number not exceeding \(i\), so that in fact the theorem to be proved, according to this view, is only the extreme case of (the last link in the chain to) a new and more general one with which he has enriched the theory of partitions. The method will be most easily understood by means of an example or two: the proof and use to be made of the construction will be given towards the end of the Act.

Let \(n=10\), \(i=5\), \(j=4\).

Write down the indefinite partitions of 10 into 4 or fewer parts, or say rather into 4 parts, among which zeros are admissible: they will be
\[\begin{array}{c|cc} (1) & 10.0.0.0 & 5.5.0.0 \\ (1) & 9.1.0.0 & 5.4.1.0 \\ (1) & 8.2.0.0 & 5.3.2.0 \\ (1) & 8.1.1.0 & 5.3.1.1 \\ (2) & 7.3.0.0 & 5.2.2.1 \\ (2) & 7.2.1.0 & 4.4.2.0 \\ (1) & 7.1.1.1 & 4.4.1.1 \\ (2) & 6.4.0.0 & 4.3.3.0 \\ (3) & 6.3.1.0 & 4.3.2.1 \\ (3) & 6.2.2.0 & 4.2.2.2 \\ (4) & 6.2.1.1 & 3.3.3.1 \\ & & 3.3.2.2 \end{array}\] \NFolio{S4}{5}The partitions to which (1) is prefixed are those in which the \emph{first excess}, that is, the excess of the first (the dominant) part over the next is \emph{too great} (meaning greater than \(i\), here 5); those to which (2) is prefixed are those in which after the batch marked with (1) are removed, the second excess, that is, the excess of the first over the third element is “too great”; those to which (3) is prefixed are those in which after the batches marked (1) and (2) are removed, the third excess is “too great,” and lastly those (only one as it happens) marked with \(j\) (here 4) are those in which, so to say, the \emph{absolute excess} of the dominant, that is its actual value, is “too great,” that is, exceeding \(i\) (here 5); the partitions that are left over will be the partitions of \(n\) (here 10) into 4 parts, none exceeding \(i\) (here 5) in magnitude.

It is easy to see from this how to \emph{construct} the partitions which are to be \emph{eliminated} from the indefinite partitions of the \(n\) (10) into 4 (\(j\)) parts so as to obtain the quaternary partitions in which no part superior to 5 (\(i\)) appears. To obtain the first batch we must subtract \(i+1\) (6) from \(n\) (10) and form the system of indefinite partitions of 4 into four parts, namely:
\[
\]
and adding to each of these \(6.0.0.0\) (term-to-term addition) batch (1) will be obtained.

To obtain the second batch, form the quaternary partitions of \(n-(i+2)\), that is, 3, namely:
\[%
\]
[but omit those in which the first excess is “too great” (greater than \(i\)); here there are none such to be omitted] and bring the second element into the first place; thus we shall obtain the system
\[%
\]
The \emph{augments} of those obtained by adding \(6.1.0.0\) to each of them will reproduce batch (2).

Again, form the quaternary partition-system of \(n-(i+3)\), rejecting all those (here there are none such) in which the second excess is “too great.” We thus obtain
\[%
\] \NFolio{S4}{6}and now bringing the third element in each of these into the first place so as to obtain
\[%
\]
The augments of these last partitions obtained by adding \(6.1.1.0\) to each of them will give the third batch, and finally taking the quaternary partition-system to \(n-(i+j)\), that is, 1, rejecting (if there should be any such) those in which the third excess is “too great,” we obtain \(1.0.0.0\), and bringing the fourth element to the first place so as to get \(0.1.0.0\), and adding \(6.1.1.1\), the fourth batch \(6.2.1.1\) is reconstructed.

As another example take \(n=15\), \(i=3\), \(j=3\).

The indefinite ternary partitions of 15 are
\[\left.%
\]
The partitions marked (1) (2) (3) are those in which the first, second and absolute excess respectively exceed 3.

Firstly, the indefinite ternary partitions of \(15-4\) or 11 augmented by \(4.0.0\) will obviously reproduce the system of partitions marked (1).

Secondly, taking the indefinite ternary partitions of 10 in which the \emph{first} excess, and those of 9 in which the \emph{second} excess, does not exceed 3, we shall obtain
\[%
\]
and adding to each term of these two groups \(4.1.0\) and \(4.1.1\) respectively, the systems of partitions marked (2) and (3) respectively result.

(7) It may, I think, be desirable to give here my own construction for the case of repeated partitions, which, having regard to its features of resemblance to the one preceding, it is proper to state preceded it in the date of its discovery and promulgation. The problem which I propose to myself is to construct a system of partitions of a given number into parts limited in number and magnitude, by means of partitions of itself and other numbers into parts limited in number but not in magnitude.

As before, let \(i\) be the limit of magnitude, \(j\) the number of parts (zeros admissible), and \(n\) the partible number; form a square matrix of the \(j\)th order in which the diagonal elements are all \(i+1\), the elements below the diagonal all of them unity, and those above the diagonal all of them zero, say \(M_1\).

From this matrix construct \(M_1\), \(M_2\), \(M_3\), \(\ldots M_j\), such that the lines in \(M_q\) (\(q\) being any integer from 1 to \(j\) inclusive) are the sums of those in \(M_1\), added (term-to-term) \(q\) and \(q\) together.

Let \((r, q)\) be the \(r\)th line in \(M_q\) and \([r, q]\) the sum of the numbers which it contains.

Form the complete system of the partitions of \(n-[r, q]\) into \(j\) parts, and to each such add (term-to-term) \((r, q)\).

In this way, by giving \(r\) all possible values we shall obtain a system of partitions of \(n\) into \(j\) parts corresponding to \(M_q\), which may be called \(P_q\). I say that \(P_1-P_2+P_3\ldots+(-)^{j-1}P_j\) will be the complete system of partitions of \(n\) into \(j\) parts in which one element at least exceeds \(i\); where it is to be observed that having regard to the effect of the \(-\) and \(+\) signs (which are used here to indicate the addition and subtraction, or say rather the ad-duction and sub-duction not of numbers but of things), each such partition will occur once and once only; so that calling \(P\) the complete system of indefinite partitions of \(n\) into \(j\) parts, the complete system of partitions of \(n\) into \(j\) parts in which no part exceeds \(i\) in magnitude will be
\[P-P_1+P_2\ldots+(-)^jP_j\FnM{en41}.\]\FnT{en41}{It must, however, be understood that the same partition is liable to appear in more than one, and not exclusively in its regularized phase, or as it may be expressed, the regularized partition undergoes \emph{metastasis}.}

\NFolio{S4}{8}(8) This construction, which I will illustrate by two examples, proceeds upon the fact which, although confirmed by a multitude of instances, \emph{remains to be proved}, that if \(k_1\), \(k_2\), \(\ldots k_j\) be any partition of \(n\) into \(j\) parts and the number of \emph{unequal} parts greater than \(i\) be \(\mu\), then the number of times in which this partition, in its regular or any other phase, appears in \(P_q\) is \(\frac{\mu(\mu-1)\ldots(\mu-q+1)}{1.2\ldots q}\) (interpreted to mean 1 when \(q=0\)), and consequently its total number of appearances in \(P-P_1+P_2\ldots\) is \((1-1)^{\mu}\), that is, is 0.

From this it follows that the total number of partitions of \(n\) into \(j\) parts none exceeding \(i\) in magnitude will be \(C-C_1+C_2-\ldots\), where \(C_q\) is the sum of the number of ways in which the various numbers \(n_1\), \(n_2\), \(n_3\ldots\) can be decomposed into \(j\) parts, the numbers \(n_1\), \(n_2\), \(n_3\), \(\ldots\) being \(n\) diminished by the sums of the quantities \(i+1\), \(i+2\), \(\ldots\), \(i+j\) added \(q\) and \(q\) together; \(C_q\) is therefore the coefficient of \(x^n\) in \(\frac{x^{n-n_1}+x^{n-n_2}+x^{n-n_3}+\ldots}{(1-x)(1-x^2)\ldots(1-x^j)}\); and consequently the number of partitions of \(n\) into \(j\) parts none exceeding \(i\) in magnitude will be the coefficient of \(x^n\) in \(\frac{1-x^{i+1}.1-x^{i+2}\ldots 1-x^{i+j}}{1-x.1-x^2\ldots 1-x^j}\) as was to be shown.

(9) As a first example let \(i=2\), \(j=3\), \(n=12\), the matrices and the partitions corresponding to their several lines will be as underwritten; the indefinite partitions of the reduced contents, \(n-[r, q]\), are written opposite to the respective matrix lines to which they correspond, and their augments, found by adding the line to this partition system, are written immediately under them. The zeros are omitted for the sake of brevity.
\[
\]

In \(6.3.3\) there are two unlike elements greater than 2; accordingly \(6.3.3\) occurs 2 times in \(P_1\) and 1 time in \(P_2\).

\NFolio{S4}{9}In \(7.3.2\) there are again two unlike elements greater than 2, and \(7.3.2\), \(7.2.3\) (the metastatic equivalent to the former) are found in \(P_1\) and \(7.2.3\) in \(P_2\).

Again, in \(5.4.3\) there are 3 unlike elements greater than 2, and we find
\[%
\]
But such terms as \(11.1\quad 10.1.1\quad 9.2.1\quad 8.2.2\) in which there is only one distinct element greater than 2 are found 1 time only in \(P_1\) and not at all in \(P_2\) or \(P_3\).

As another example let \(n=12\), \(i=4\), \(j=3\), then a similarly constructed table to the foregoing will be as follows, in which, however, all matrices or lines of matrices which have a sum too large to give rise to partition systems are omitted.
\[%
\]
\(7.5\) and \(6.5.1\) are the only two partitions of 12 into 3 parts in which there are two unlike parts greater than 4; each of these accordingly is found twice (in one or another phase) in \(P_1\) and once in \(P_2\). Every other partition of 12 into 3 parts in which one of them at least is greater than 4 will be found exclusively and only once in \(P_1\).

(10) The two expansions for \((1-ax)(1-ax^2)\ldots(1-ax^i)\) and its reciprocal may readily be obtained from one another by the method of correspondence.

The coefficient of \(x^na^j\) in the former is the number of partitions of \(n\) into \(j\) \emph{unequal}, and in the latter into \(j\) \emph{equal or unequal} parts none greater than \(i\) or less than unity. The correspondence to be established has been given by Euler for the case of \(i=\infty\) (\emph{Comm. Arith.}, 1849, Tom. \textsc{i}. p. 88), and is probably known for the general case, but as coming strictly within the purview of the essay, seems to deserve mention here.

\NFolio{S4}{10}If \(k_1\), \(k_2\), \(k_3\), \(\ldots\), \(k_j\) be a partition of \(n\) into \(j\) equal or unequal parts written in ascending order, none exceeding \(i\), on adding to it \(0, 1, 2\ldots(j-1)\), it becomes a partition of \(n+\frac{j^2-j}{2}\) into \(j\) parts none exceeding \(i+j-1\), and conversely, if \(\lambda_1\), \(\lambda_2\), \(\ldots\), \(\lambda_j\) be a partition of \(n+\frac{j^2-j}{2}\) into \(j\) unequal parts none exceeding \(i+j-1\), written in ascending order, on subtracting from it \(0, 1, 2\ldots(j-1)\), it becomes a partition of \(n\) into equal or unequal (say relatively independent) parts none exceeding \(i\).

Hence the complete system of partitions of \(n\) into \(j\) unlike parts none exceeding \(i\) has a one-to-one correspondence with the complete system of the partitions of \(n-\frac{j^2-j}{2}\) into \(j\) parts none exceeding \(i-j+1\). Consequently the coefficient of \(a^j\) in the expansion of \((1-ax)\ldots(1-ax^i)\) may be found from that of \(a^j\) in the expansion of its reciprocal by changing \(i\) into \(i-j+1\) and introducing the factor \(x^{\frac{j^2-j}{2}}\).

(11) The expansion of the reciprocal may of course be found algebraically from the multiplication of the expansion which has been given of \(\frac{1}{(1-a)(1-ax)\ldots(1-ax^i)}\) by \((1-a)\), or immediately by the correspondence between partitions into an exact number \(j\) of parts limited not to exceed \(i\), and partitions into \(j\) or fewer parts so limited.

By subtracting a unit from each term of \(k_1\), \(k_2\), \(\ldots\), \(k_j\), a partition of \(n\) where no \(k\) exceeds \(i\), results a partition \(q_1\), \(q_2\), \(\ldots q_j\), a partition of \(n-j\) where no \(q\) exceeds \(i-1\). Hence the coefficient of \(a^j\) in
\[\frac{1}{1-ax.1-ax^2\ldots 1-ax^i}\]
may be found from that in
\[\frac{1}{1-a.1-ax\ldots 1-ax^i}\]
by introducing the factor \(x^j\) and changing \(i\) into \(i-1\), so that choosing for the latter the alternative form
\[\frac{1-x^{j+1}.1-x^{j+2}\ldots 1-x^{j+i}}{1-x.1-x^2\ldots 1-x^i},\]
the former becomes
\[\frac{1-x^{j+1}.1-x^{j+2}\ldots 1-x^{j+i-1}}{1-x.1-x^2\ldots 1-x^{i-1}}x^j,\]
and consequently the coefficient of \(a^j\) in \(1-ax.1-ax^2\ldots 1-ax^i\) will be
\[\frac{1-x^{j+1}.1-x^{j+2}\ldots 1-x^i}{1-x.1-x^2\ldots 1-x^{i-j}}x^{\frac{j^2+j}{2}}.\]

\NFolio{S4}{11}(12) Before quitting this part of the subject it is desirable to make mention of Dr F. Franklin's remarkable method of proving Euler's celebrated expansion of \((1-x)(1-x^2)(1-x^3)\ldots\) \emph{ad inf.} by the method of correspondence. This has been given by Dr Franklin himself in the \emph{Comptes Rendus} of the Institut (1880), and by myself in some detail in the last February Number of the \emph{J. H. U. Circular}. The method is in its essence absolutely independent of graphical considerations, but as it becomes somewhat easier to apprehend by means of graphical description and nomenclature, I shall avail myself here of graphical terminology to express it.

If a regular graph represent a partition with unequal elements, the lines of magnitude must continually increase or decrease. Let the annexed figures be such graphs written in ascending order from above downwards.
\[\begin{matrix} \ast & \ast & & & & & \\ \ast & \ast & \ast & & & & \\ \ast & \ast & \ast & \ast & \ast & & \\ \ast & \ast & \ast & \ast & \ast & \ast & \\ \ast & \ast & \ast & \ast & \ast & \ast & \ast \end{matrix}\tag{A}\]
\[(B)\quad \begin{matrix} \ast & \ast & & & & & \\ \ast & \ast & \ast & & & & \\ \ast & \ast & \ast & \ast & \ast & \ast & \\ \ast & \ast & \ast & \ast & \ast & \ast & \ast \end{matrix}\quad \begin{matrix} \ast & \ast & \ast & & & & \\ \ast & \ast & \ast & \ast & & & \\ \ast & \ast & \ast & \ast & \ast & \ast & \\ \ast & \ast & \ast & \ast & \ast & \ast & \ast \end{matrix}\quad (C)\]

In \(A\) and \(B\) the graphs may be transformed without altering their content or regularity by removing the nodes at the summit and substituting for them a new slope line at the base. In \(C\) the slope line at the base may be removed and made to form a new summit; the graphs so transformed will be as follows:
\[\begin{matrix} \ast & \ast & \ast & & & & & \\ \ast & \ast & \ast & \ast & \ast & & & \\ \ast & \ast & \ast & \ast & \ast & \ast & \ast & \\ \ast & \ast & \ast & \ast & \ast & \ast & \ast & \ast \end{matrix}\tag{A'}\]
\[(B')\quad \begin{matrix} & & & & & & & \\ & & & & & & & \\ \ast & \ast & \ast & & & & & \\ \ast & \ast & \ast & \ast & \ast & \ast & \ast & \\ \ast & \ast & \ast & \ast & \ast & \ast & \ast & \ast \end{matrix}\quad \begin{matrix} \ast & \ast & & & & \\ \ast & \ast & \ast & & & \\ \ast & \ast & \ast & \ast & & \\ \ast & \ast & \ast & \ast & \ast & \\ \ast & \ast & \ast & \ast & \ast & \ast \end{matrix}\quad (C')\]

\(A'\) and \(B'\) may be said to be derived from \(A\), \(B\) by a process of contraction, and \(C'\) from \(C\) by one of protraction.

Contraction could not now be applied to \(A'\) and \(B'\), nor protraction to \(C'\) without destroying the regularity of the graph; but the inverse processes may of course be applied, namely, of protraction to \(A'\) and \(B'\) and contraction to \(C'\), so as to bring back the original graph \(A\), \(B\), \(C\).

\emph{In general} (but as will be seen not universally), it is obvious that when the number of nodes in the summit is inferior or equal to the number in the base-slope, contraction may be applied, and when superior to that number, protraction: each process alike will alter the number of parts from even to \NFolio{S4}{12}odd or from odd to even, so that barring the exceptional cases which remain to be considered where neither protraction nor contraction is feasible, there will be a one-to-one correspondence between the partitions of \(n\) into an odd number and the partitions of \(n\) into an even number of unrepeated parts; the exceptional cases are those shown below where the summit meets the base-slope line, and contains either the same number or one more than the number of nodes in that line; in which case neither protraction nor contraction will be possible, as seen in the annexed figures which are written in regular order of succession, but may be indefinitely continued:
\[\begin{matrix} \ast \\ \\ \\ \end{matrix}\quad \begin{matrix} \ast & \ast \\ & \\ & \end{matrix}\quad \begin{matrix} \ast & \ast & \\ \ast & \ast & \ast \\ & & \end{matrix}\quad \begin{matrix} \ast & \ast & \ast & \\ \ast & \ast & \ast & \ast \\ & & & \end{matrix}\quad \begin{matrix} \ast & \ast & \ast & & \\ \ast & \ast & \ast & \ast & \\ \ast & \ast & \ast & \ast & \ast \end{matrix}\]
\[\begin{matrix} \ast & \ast & \ast & \ast & & \\ \ast & \ast & \ast & \ast & \ast & \\ \ast & \ast & \ast & \ast & \ast & \ast \\ & & & & & \end{matrix}\quad \begin{matrix} \ast & \ast & \ast & \ast & & & \\ \ast & \ast & \ast & \ast & \ast & & \\ \ast & \ast & \ast & \ast & \ast & \ast & \\ \ast & \ast & \ast & \ast & \ast & \ast & \ast \end{matrix}\]
\[\begin{matrix} \ast & \ast & \ast & \ast & \ast & & & \\ \ast & \ast & \ast & \ast & \ast & \ast & & \\ \ast & \ast & \ast & \ast & \ast & \ast & \ast & \\ \ast & \ast & \ast & \ast & \ast & \ast & \ast & \ast \end{matrix}\]
for the protraction process which \emph{ought}, for example, according to the general rule, to be applicable to the last of the above graphs, cannot be applied to it, because on removing the nodes in the slope line and laying them on the summit, in the very act of so doing the summit undergoes the loss of a node and is thereby incapacitated to be surmounted by the nodes in the slope, which will have not now a less, but the same number of nodes as itself; and in like manner, in the last graph but one, the nodes in the summit cannot be removed and a slope line be added on containing the same number of nodes without the transformed graph ceasing to be regular, in fact it would take the form
\[\begin{matrix} & & & \ast & \ast & & \\ \ast & \ast & \ast & \ast & \ast & \ast & \\ \ast & \ast & \ast & \ast & \ast & \ast & \ast \\ \ast & \ast & \ast & \ast & \ast & \ast & \ast \end{matrix}\]
and so the last graph transformed according to rule [by protraction] would become:
\[\begin{matrix} \ast & \ast & \ast & \ast & & & \\ \ast & \ast & \ast & \ast & & & \\ \ast & \ast & \ast & \ast & \ast & & \\ \ast & \ast & \ast & \ast & \ast & \ast & \\ \ast & \ast & \ast & \ast & \ast & \ast & \ast \end{matrix}\]
which, although regular, would cease to represent a partition into unlike numbers.

The excepted cases then or unconjugate partitions are those where the number of parts being \(j\), the successive parts form one or the other of the two arithmetical series
\[j, j+1, j+2, \ldots 2j-1 \text{ or } j+1, j+2, \ldots 2j,\]
in which cases the contents are \(\frac{3j^2-j}{2}\) and \(\frac{3j^2+j}{2}\) respectively, and consequently \NFolio{S4}{13}since in the product of \(1-x.1-x^2.1-x^3\ldots\) the coefficient of \(x^n\) is the number of ways of composing \(n\) with an even less the number of ways of composing it with an odd number of parts, the product will be completely represented by \(\sum_{j=+\infty}^{j=-\infty}(-)^jx^{\frac{3j^2+j}{2}}\)\Fn{Another proof of this theorem, deduced as an immediate algebraical consequence of a more general one, obtained by graphical dissection, will be given in Act 2; and in the Exodion I furnish a purely arithmetical proof by the method of correspondence of Jacobi's series for \[(1\pm x^{n-m})(1\pm x^{n+m})(1-x^{2n})(1\pm x^{3n-m})(1\pm x^{3n+m})(1-x^{4n})\ldots\] (which includes Euler's theorem as a particular case). I prove this theorem in a more extended sense than was probably intended by its immortal author, inasmuch as I regard \(m\) and \(n\) as absolutely general symbols.}.

(13) It has been well remarked by Prof. Cayley that barring the unconjugate partitions, the rest really constitute 4 classes, which using \(c\) and \(x\) to signify contractile and extensile and \(e\) and \(o\) to signify of-an-even or of-an-odd order, may be denoted by
\[\begin{matrix} c.e & c.o \\ x.e & x.o. \end{matrix}\]

Hence as each \(c.e\) is conjugate to an \(x\) \(o\) and \emph{vice versâ}, and each \(c.o\) to an \(x.e\) and \emph{vice versâ}, the theorem established really splits up into two, one affirming that the number of contractile partitions of an odd order is the same as the number of extensile ones of an even order, the other that the number of contractiles of an even is equal to the number of extensiles of an odd order. It might possibly be worth while to investigate the difference between the number of partitions which each set of one couple and the number of partitions which each set of the sub-contrary couple contain: the sets which belong to the same couple and contain the same number of partitions being those \emph{both} of whose characters are dissimilar.

(14) There are one or two other simple cases of correspondence which are interesting, inasmuch as the construction employed to effect the correspondence involves the operations of division and multiplication, which have not occurred previously.

If
\[fx=(1-x)(1-x^3)(1-x^5)(1-x^7)(1-x^9)\ldots\]
and
\[\phi x=(1+x)(1+x^2)(1+x^3)(1+x^4)(1+x^5)\ldots\]
\[fx.\phi x=1,\]
from which we obtain \(\phi x=1/fx\) and \(1/\phi x=fx\).

The first of these equations has been noticed by Euler as involving the elegant theorem that a number may be partitioned in as many ways into only-once-occurring odd-or-even integers as into any-number-of-times-occurring only-odd integers.

\NFolio{S4}{14}The second, which I think he does not dwell upon, expresses that the difference between the number of partitions with an even number of parts and that of partitions with an odd number of parts of the same number \(n\) is the same as the number of partitions of \(n\) into exclusively odd [unrepeated] numbers (such difference being in favour of the partitions of even or of odd order, according as the partible number is even or odd).

This latter theorem brings out a point of analogy between repetitional and non-repetitional partition systems which appears to me worthy of notice.

Any one of the former contains a class of what may be termed singular partitions, in the sense that they are their own associates, or more briefly, \emph{self-conjugate} in respect to the Ferrers transformation. Any one system of the latter may also be \emph{said} to contain a set of singular partitions (0 or 1 in number) in the sense of being \emph{unconjugate} in respect to the Franklin process of transformation. Since then in this case the difference between the number of partitions of an odd and those of an even order of the same number is equal to the number (1 or 0) of singular partitions of that number, so we might anticipate as not improbable that the like difference for the repetitional partitions of a number should be equal to the number of singular partitions of that number---and such is actually the case; for it will be shown in a future section that the number of self-conjugate partitions of a number is the same as the number of ways in which it can be composed with odd integers.

(15) The correspondence indicated by the equation \(\phi x=1/fx\) can be established as follows:

Let \(2^{\lambda}.l\), \(2^{\mu}.m\), \(2^{\nu}.n\), \(\ldots\) be any partition of unrepeated general numbers, where \(l\), \(m\), \(n\ldots\) are any odd integers not exceeding\Sic{2} unity; and let \(k^{[q]}\) in general denote \(q\) parts \(k\), then without changing its content the above partition can be converted into \(l^{[2^{\lambda}]}\), \(m^{[2^{\mu}]}\), \(n^{[2^{\nu}]}\), \(\ldots\) which consists exclusively of odd numbers.

It will of course be understood that the original partition may contain any the same odd number as \(l\) multiplied by different powers \(2^{\lambda}\), \(2^{\lambda'}\), \(2^{\lambda''}\ldots\) of 2, with the sole restriction that the \(\lambda\), \(\lambda'\), \(\lambda''\), \(\ldots\) must be all unequal.

Conversely, any such partitions as \(l^{[\sigma]}\), \(m^{[\tau]}\), \(n^{[\upsilon]}\) may be converted back into one and only one partition of the former kind. For there will be one and but one way of resolving \(\sigma\) into the sum of powers of 2 (the zero power not excluded), and supposing \(\sigma\) to be equal to \(2^{\lambda}+2^{\lambda'}+2^{\lambda''}+\ldots\), \(l^{[\sigma]}\) may be replaced by \(2^{\lambda}l\), \(2^{\lambda'}l\), \(2^{\lambda''}l\), and the same process of conversion may be simultaneously applied to each of the other products \(m^{[\tau]}\), \(n^{[\upsilon]}\), \(\ldots\).

Hence each partition of either one kind is conjugate to one of the other, and the number of partitions in the two systems will be the same, as was to be shown.

\NFolio{S4}{15}(16) But we have here another example of the fact that the theory of correspondence reaches far deeper than that of mere numerical congruity with which it is associated as the substance with the shadow. For a correspondence exists of a much more refined nature than that above demonstrated between the two systems, and which, moreover (it is important to notice) does not bring the same individuals into correlation as does the former method.

The partition system made up of unrepeated general numbers may be divided into groups of the first, second, \(\ldots i\)th \(\ldots\) class respectively, those of the \(i\)th class containing \(i\) distinct sequences of consecutive numbers having no term in common, with the understanding that no two sequences must form part of a single sequence (so that the largest term of one sequence and the smallest one of the next sequence must differ by more than a single unit), and that a single number unpreceded and unfollowed by a consecutive number is to count as a sequence.

The partition system, made up of repeatable odd numbers may, in like manner, be resolved into groups of the 1st, 2nd, \(\ldots i\)th, \(\ldots\) class respectively, those of the \(i\)th class containing \(i\) distinct numbers; and the new theorem of correspondence is that there is a correlation between the numbers of the \(i\)th class of one system and the \(i\)th class of the other; so that the number of partitions in a class of the same name must be the same to whichever system it belongs; and thus Euler's theorem becomes a corollary to this deeper-reaching one, obtained from it by \emph{adding together} the number of partitions in all the several classes in the one system and in the other.

(17) As regards the first class, the theorem amounts to the statement that the number of single sequences of consecutive numbers into which \(n\) may be resolved is equal to the number of odd factors which \(n\) contains; so that if \(N=2^c.l^{\lambda}.m^{\mu}.n^{\nu}\ldots\) where \(l\), \(m\), \(n\), \(\ldots\) are odd numbers, \(N\) can be represented by \((\lambda+1)(\mu+1)(\nu+1)\ldots\) such sequences; thus, for example, if \(N=15=3.5\) we have
\[1+2+3+4+5=4+5+6=7+8=15.\]
So
\[\begin{aligned} 30&=4+5+6+7+8=6+7+8+9=9+10+11, \\ 27&=2+3+4+5+6+7=8+9+10=13+14, \\ 45&=1+2+3+\ldots+9=5+6+7+8+9+10 \\ &=7+8+9+10+11=14+15+16=22+23. \end{aligned}\]
So too if \(N\) is a prime number it can only be resolved into the two sequences \(\frac{N-1}{2}+\frac{N+1}{2}\) and \(N\). More generally \(N\) can be resolved into as many different sets of \(i\) distinct sequences as there are solutions in positive integers \NFolio{S4}{16}of the equation \(2(x_1y_1+x_2y_2+\ldots+x_iy_i)+x_1+x_2+\ldots+x_i=N\), of the truth of which remarkable theorem, in its general form, I have for the present only obtained empirical evidence, but may possibly be able to discover the proof in time to annex it in the form of a note at the end, so as not to keep the press waiting\Fn{A complete proof of the general theorem will be given in the 3rd Act.}.

(18) The proof for the case of the first class and the mode of establishing the correspondence between the partitions of this class of the two kinds is not far to seek. I use as previously \(a^{(b)}\) to signify \(a\) repeated \(b\) times.

Consider then any sequence of consecutive numbers for the cases where the number of terms is odd and where it is even separately, calling \(s\) the sum of the first and last terms, and \(i\) the number of terms; where \(i\) is odd, so that \(s\) is even, the sequence may be replaced by \(i^{\left(\frac{s}{2}\right)}\), and where \(i\) is even (so that \(s\) is odd) by \(s^{\left(\frac{i}{2}\right)}\). Hence each partition of the first class of the first kind may be transformed into one of the first class of the second kind.

It is necessary to show the converse of this, which may be done as follows: Let \(\lambda^{\mu}\) be any partition of the second kind so that \(\lambda\) is necessarily odd. I say that this must be transformable into one or the other (but not into both) of two sequences, namely, one of \(\lambda\) terms of which the sum of the first and last is \(2\mu\), the other of which the sum of the first and last terms is \(\lambda\) and the number of terms \(2\mu\). The former supposition is admissible if \(2\mu\) is equal to or greater than \(\lambda+1\), inadmissible if \(2\mu\) is less than \(\lambda+1\). The second supposition is admissible if \(\lambda\) is equal to or greater than \(2\mu+1\), inadmissible if \(\lambda\) is less than \(2\mu+1\).

The two conditions of admissibility coexisting would imply that \(2\mu\) is equal to or greater than \(2\mu+2\); the two conditions of inadmissibility the one that \(2\mu\) is equal to or less than \(\lambda-1\), the other that \(\lambda\) is equal to or less than \(2\mu-1\), that is, \(\lambda-1\) equal to or less than \(2\mu-2\), which are inconsistent. Hence one of the two transformations is always possible and the other impossible to be effected; which proves the correlation that was to be established. A single example will serve to show that this correspondence is entirely different from that offered by the first and (so to say) grosser method; suppose \(N=15\), then \(1.2.3.4.5\) will be a partition of the first kind and will be converted by the new rule into \(5.5.5\), whereas, by the former rule, it would be inverted into \(1.1.1.3.1.1.1.1.5\), that is, into \(1^7.3.5\) belonging to the third class instead of to the first.

(19) I will now pass on to the conjugate theorem corresponding to \(fx=1/\phi x\).

\NFolio{S4}{17}It may be well here to recall that this identity essentially depends upon the identity \(1-x=1/(1+x)(1+x^2)(1+x^4)\ldots\) which, interpreted\Fn{Just so the equation \(1/(1-x)=(1+x)(1+x^2)(1+x^4)\ldots\) teaches that there is one and only one way of effecting the unrepetitional geometric partition of any number---a theorem which has been applied in the preceding theory.}, signifies that any number greater than unity may be made up in as many ways with an odd as with an even number of numbers restricted to the geometrical progression \(1,\penalty300  2,\penalty300  4,\penalty300  8\ldots\). This may be called, for brevity, a geometric partition. The correspondence to which this points is itself worthy of notice; one mode of establishing it would be to proceed to decompose \(N\) into such parts in regular dictionary order---it would easily be seen that each pair of partitions thus deduced would be of contrary \emph{parities}, but it would not be easy, or at all events evident, how to determine at once the conjugate to a given partition by reference to this principle; but if we observe that it is possible to pass from the geometric partitions of \(n\) immediately to those of \(n+1\) by the addition of a unit to each of the former, and consequently to those of \(n+2\) from the partitions of \(E\frac{n}{2}\), \(E\frac{n-2}{2}\), \(E\frac{n-4}{2}\), \(\ldots 2, 1\), by an obvious process of doubling and adding complementary units, another rule or law of correspondence, which proves itself as soon as stated (and is not identical in effect with that supplied by the dictionary-order method), looms into the field of vision, than which nothing can be simpler. Hence we may derive a transcendental equation in differences for \(u_n\), the number of geometric partitions (with radix 2) to \(n\), namely, to find the conjugate of any geometric partition, look at its greatest part---if it is repeated add two of them together: if it is unrepeated split it into two equal parts; these processes are obviously reversible, just as in Dr Franklin's method of correspondence for the pentagonal-series-theorem; and the method is equally open to the remark made thereon by Prof. Cayley; that is to say, there will be four classes, extensile even, extensile odd, contractile even and contractile odd, and the number of partitions in any class will be the same as in the class in which both the characters are reversed.

The application of this transformation to the construction indicated by the equation \(fx=1/\phi x\) will be obvious. Let any partition containing only unrepeated numbers consist of odd numbers \(p\), \(q\), \(r\), \(\ldots t\), each multiplied by one or more powers of 2; form batches of these terms which have the same greatest odd divisor (\(p\), \(q\), \(r\), \(\ldots t\)), and arrange those batches in a line according to the order of magnitude of \(p\), \(q\), \(r\), \(\ldots t\). Then we may agree to proceed either from left to right or from right to left in reading off the batches, and that convention being established once for all, as soon as a batch is reached which does not consist of a single odd term, if it contain one term larger than all the rest that term is to be split into two equal parts, but if it contain two terms not less than any \NFolio{S4}{18}others in the batch, those two are to be amalgamated into one. In this way the order of a partition consisting of terms not all of them distinct odd numbers, will have its \emph{parity} (quality of being odd or even) reversed, and it is obvious that if \(A\) has been under the operation of the rule converted into \(B\), \(B\) by the operation of the same rule will be converted back into \(A\). Hence it follows that (making abstraction of the partitions consisting exclusively of unrepeated odd numbers) all the rest will be separable into as many contractile of an odd as into extensile of an even order, and into as many extensile of an odd as into contractile of an even order, so that the difference between the entire number of the partitions of \(N\) into an odd and those of an even order of repeatable numbers (odd or even) will be the number of partitions of \(N\) into unrepeated odd numbers, and those of an odd or of an even order will be in the majority according as \(N\) itself is odd or even\Fn{Dr F. Franklin has remarked that “the theorem admits of the following extensions,” which the method employed in the text naturally suggests, and “which are very easily obtained either by the constructive proof or by generating functions”: \NPar 1. The number of ways in which \(w\) can be made up of any number of odd and \(k\) distinct even parts is equal to the number of ways in which it can be made up of any number of unrepeated and \(k\) distinct repeated parts. \NPar 2. The number of ways in which \(w\) can be made up of parts not divisible by \(m\) is equal to the number of ways in which it can be made up of parts not occurring as many as \(m\) times. \NPar 3. The number of ways in which \(w\) can be made up of an infinite number of parts not divisible by \(m\), together with \(k\) parts divisible by \(m\), is equal to the number of ways in which it can be made up of an indefinite number of parts occurring less than \(m\) times, together with \(k\) parts occurring \(m\) or more times. (3) of course comprehends (1) and (2) as special cases. \NPar Dr Franklin adds, “another extension is naturally contained in the mode of proof, which it is perhaps not worth while to state.” See \emph{Johns Hopkins Circular} for March, 1883.}.

It will be convenient to interpolate here Dr F. Franklin's constructive proof of the theorems referred to in p. \EdPage{\Pp{S4-4}{4}} of what precedes, as there will be frequent occasion to refer to them in what follows. The theory is thus made completely self-contained. I give the proofs in the author's own words, which I think cannot be bettered.

(20) \emph{Constructive Proof of the Formula for Partitions into Repeatable Parts, limited in Number and Magnitude.} The partitions herein spoken of are always partitions into a fixed number, \(j\), of parts, \emph{written in descending order.}

Take any partition of \(w\) in which the first excess\Fn{The first excess signifies the excess of the largest part over the next largest; the second excess the excess of the largest over the next part but one, and so on.} is greater than \(i\); subtracting \(i+1\) from the first part we get a partition of \(w-(i+1)\); and conversely if to the first part in a partition of \(w-(i+1)\) we add \(i+1\) we get a partition of \(w\) in which the first excess is greater than \(i\). Hence the number of partitions of \(w\) in which the first excess is greater than \(i\) is equal to the whole number of partitions of \(w-(i+1)\); so that if the generating \NFolio{S4}{19}function for the partitions of \(w\) is \(f(x)\), that for those partitions in which the first excess is \emph{not greater} than \(i\) is \((1-x^{i+1})f(x)\). Confining ourselves now to this class of partitions, consider any one of them in which the second excess is greater than \(i\); subtracting \(i+1\) from the first part and 1 from the next, and putting the reduced first part into the second place we have a partition of \(w-(i+2)\) in which the first excess is not greater than \(i\); and conversely if in any partition of \(w-(i+2)\) in which the first excess is not greater than \(i\), we add \(i+1\) to the second part and 1 to the first part and transfer the augmented second part to the first place, we get a partition of \(w\) in which the first excess is not greater than \(i\) and the second excess \emph{is} greater than \(i\). Hence the generating function for those partitions in which the second excess is \emph{not} greater than \(i\) is \((1-x^{i+1})(1-x^{i+2})f(x)\). Considering now exclusively the partitions last mentioned, any one of them in which the third excess is greater than \(i\) may be converted into a partition of \(w-(i+3)\) in which the second excess is not greater than \(i\), by subtracting \(i+1\) from the first part, 1 from the second part, and 1 from the third part, and removing the reduced first part to the third place, and, as before, by the reverse operation, the latter class of partitions are converted into the former. Hence the generating function for the partitions in which the third excess is not greater than \(i\) is
\[(1-x^{i+1})(1-x^{i+2})(1-x^{i+3})f(x).\]
So in like manner, the generating function for the partitions in which the \(k\)-th excess is not greater than \(i\) is
\[(1-x^{i+1})(1-x^{i+2})(1-x^{i+3})\ldots(1-x^{i+k})f(x);\]
and for the partitions in which the \(j\)-th or absolute excess is not greater than \(i\), that is in which the greatest part does not exceed \(i\), the generating function is
\[(1-x^{i+1})(1-x^{i+2})(1-x^{i+3})\ldots(1-x^{i+j})f(x).\]

(21) \emph{Constructive Proof of the Formula for Partitions into Unrepeated Parts, limited in Number and Magnitude.} All the partitions to be considered consist of a fixed number, \(j\), of \emph{unrepeated} parts, written in \emph{descending order.}

Take any partition of \(w\) in which the first excess is greater than \(i+1\); subtracting \(i+1\) from the first part we get a partition of \(w-(i+1)\); conversely, if to the first part in any partition of \(w-(i+1)\) we add \(i+1\), we get a partition of \(w\) in which the first excess is greater than \(i+1\); hence the number of partitions of \(w\) in which the first excess is greater than \(i+1\) is equal to the whole number of partitions of \(w-(i+1)\); so that, if the generating function for all the partitions is \(\phi(x)\), the generating function for partitions whose first excess is \emph{not} greater than \(i+1\) is \((1-x^{i+1})\phi(x)\). \NFolio{S4}{20}Considering now only partitions subject to this condition, if in any such partition of \(w\) the second excess is greater than \(i+2\), we obtain by subtracting \(i+2\) from the first part and removing the part so diminished to the second place a partition of \(w-(i+2)\) subject to the condition; and conversely from any partition of \(w-(i+2)\) in which the first excess is not greater than \(i+1\), we obtain, by adding \(i+2\) to the second part and removing the augmented part to the first place, a partition of \(w\), in which the first excess is not greater than \(i+1\) and the second excess \emph{is} greater than \(i+2\); hence the generating function for the partitions in which the second excess is \emph{not} greater than \(i+2\) (which restriction includes the condition that the first excess is not greater than \(i+1\)) is
\[(1-x^{i+1})(1-x^{i+2})\phi(x).\]
Confining ourselves now to this class of partitions, and taking any partition of \(w\) in which the third excess is greater than \(i+3\), we obtain, by subtracting \(i+3\) from the first part and removing the diminished part to the third place, a partition of \(w-(i+3)\) belonging to the class now under consideration; and reversely. Hence the number of partitions in which the third excess is not greater than \(i+3\) is given by the generating function
\[(1-x^{i+1})(1-x^{i+2})(1-x^{i+3})\phi(x).\]
Proceeding in this manner, we have finally that the generating function giving the number of partitions into \(j\) unrepeated parts, in which the absolute excess, that is the magnitude of the greatest part, is not greater than \(i+j\), is
\[(1-x^{i+1})(1-x^{i+2})(1-x^{i+3})\ldots(1-x^{i+j})\phi(x).\]

For example, if \(w=18\), \(j=3\), \(i=4\), the partitions
\[15, 2, 1\quad 14, 3, 1\quad 13, 4, 1\quad 13, 3, 2\quad 12, 5, 1\quad 12, 4, 2\quad 11, 5, 2\quad 11, 4, 3\]
in which the first excess is greater than 5, become by subtraction of 5 from their first part,
\[10, 2, 1\quad 9, 3, 1\quad 8, 4, 1\quad 8\text{ }3, 2\quad 7, 5, 1\quad 7, 4, 2\quad 6, 5, 2\quad 6, 4, 3\]
which are \emph{all} the partitions of 13; the partitions
\[11, 6, 1\quad 10, 7, 1\quad 10, 6, 2\quad 10, 5, 3\quad 9, 8, 1\quad 9, 7, 2\]
in which the first excess is not greater than 5, but the second excess is greater than 6 become, by the subtraction of 6 from the first part and its removal to the second place,
\[6, 5, 1\quad 7, 4, 1\quad 6, 4, 2\quad 5, 4, 3\quad 8, 3, 1\quad 7, 3, 2\]
which are all the partitions of 12 whose first excess is not greater than 5; the partitions
\[9, 6, 3\quad 9, 5, 4\quad 8, 7, 3\quad 8, 6, 4\]
in which the second excess is not greater than 6, but the third excess (the \NFolio{S4}{21}greatest part) is greater than 7, become, by the subtraction of 7 from the first part and its removal to the last place,
\[6, 3, 2\quad 5, 4, 2\quad 7, 3, 1\quad 6, 4, 1\]
which are all partitions of 11 whose second excess is not greater than 6. The only remaining partition of 18 is \(7, 6, 5\).

\Head{\textsc{Interact.}}
\Head{\emph{Notes on certain Generating Functions and their Properties.}}
(22) (A) It may be as well to reproduce here (so as to keep the whole subject together) the entire proof of the well-known expansions of
\[1+ax.1+ax^2.1+ax^3\ldots 1+ax^i,\]
and of the reciprocal of
\[1-a.1-ax.1-ax^2.1-ax^3\ldots 1-ax^i,\]
which appeared in \emph{part} in the \emph{Johns Hopkins Circular} for February last. This is, I think, distinguishable from the ordinary proofs as being, so to say, \emph{classical} in form (using the word in an algebraical sense), inasmuch as it establishes the identity of two rational integral functions, one explicitly, the other implicitly given, by comparison of their zeros.

Let the coefficient of \(a^j\) in the expansion of
\[(1+ax)(1+ax^2)\ldots(1+ax^i),\]
say in the expansion of \(F(x, a)\), be called \(J_x\), and
\[\frac{1-x^i.1-x^{i-1}\ldots 1-x^{i-j+1}}{1-x.1-x^2\ldots 1-x^j}\]
be called \(X_j\).

\(J_x\) being the sum of the \(j\)-ary combinations of \(x\), \(x^2\), \(\ldots x^i\) will necessarily contain \(x^{1+2+\cdots+j}\), that is \(x^{\frac{j^2+j}{2}}\), and will be of the degree
\[i+(i-1)+\ldots+(i-j+1)\]
in \(x\), and therefore of the same degree as \(X_jx^{\frac{j^2+j}{2}}\).

All the linear factors of \(X_j\) are obviously of the form \(x-\rho\), where \(x-\rho\) is a primitive factor of some binomial expression \(x^r-1\): the number of times that any \(x-\rho\) occurs in \(X_j\) will obviously be equal to \(E\frac{i}{r}-E\frac{j}{r}-E\frac{i-j}{r}\) which is either 1 or 0. Now consider \(F(\rho, a)\), the value of \(F(x, a)\) when \(x\) becomes \(\rho\). Let \(i=kr+\delta\), where \(\delta<r\); then \(F(\rho, a)=(1\pm a^r)^k\) multiplied \NFolio{S4}{22}by \(\delta\) linear functions of \(a\), and consequently if \(j=k'r+\delta'\), where \(\delta'<r\), \(J_x\) vanishes when \(\delta'>\delta\), in which case
\[E\frac{i}{r}-E\frac{j}{r}-E\frac{i-j}{r}=1.\]

Hence any linear factor \(x-\rho\) of \(X_j\) possesses the two-fold property of being unrepeated and of being contained in \(J_x\). Hence \(J_x\) must contain \(X_jx^{\frac{j^2+j}{2}}\), and being of the same degree as it is in \(x\) must bear to it a constant ratio, which, by making \(x=1\), is seen to be that of the coefficient of \(a^j\) in \((1+a)^i\), that is of \(\frac{i(i-1)(i-2)\ldots(i-j+1)}{1.2.3\ldots j}\) to the product of the fractions in their vanishing state
\[\frac{1-x^i}{1-x}, \frac{1-x^{i-1}}{1-x^2}, \ldots, \frac{1-x^{i-j+1}}{1-x^j},\]
that is, is a ratio of equality, so that \(J_x=X_jx^{\frac{j^2+j}{2}}\). \textsc{q.e.d.}

(23) Again let \(X_j\) and \(J_x\) now stand respectively for
\[\frac{1-x^{i+1}.1-x^{i+2}\ldots 1-x^{i+j}}{1-x.1-x^2\ldots 1-x^j}\]
and the coefficient of \(a^j\) in the reciprocal of \(1-a.1-ax\ldots 1-ax^i\) (say \(F(x, a)\)); this latter is the sum of homogeneous products of the \(j\)th order of \(1\), \(x\), \(x^2\), \(\ldots x^i\), and is therefore of the degree \(ij\) which is also the degree (as is obvious) of \(X_j\) in \(x\). For like reason as in what precedes \(x-\rho\), any linear factor of \(x^r-1\), is contained 1 or 0 times in \(X_j\) according as
\[E\frac{i+j}{r}-E\frac{i}{r}-E\frac{j}{r}=1 \text{ or } 0.\]

Let the minimum negative residue of \(i+1\) to modulus \(r\) be \(-\delta\); \(F(\rho, a)\) may be expressed as the product of \(\delta\) linear functions of \(a\), divided by a power of \(1-a^r\), and the only power of \(a\) (say \(a^{\theta}\)) which appears\Sic{3} in its development will accordingly be those for which the residue of \(\theta\) in respect to \(r\) is \(0,\penalty300  1,\penalty300  2,\penalty300  \ldots\delta\), and consequently if \(a^{\theta}\) appears in the development
\[E\frac{i+\theta}{r}-E\frac{i}{r}-E\frac{\theta}{r}=0,\]
or conversely if \(x-\rho\) is a factor of \(X_j\) so that
\[E\frac{i+\theta}{r}-E\frac{i}{r}-E\frac{\theta}{r}=1,\]
\(J_x\) vanishes. Hence \(J_x\) contains each linear factor of \(X_j\), and these being simple, contains \(X_j\) itself, and on account of their degrees in \(x\) being the same must bear to it a ratio independent of \(x\), which, by making \(x=1\), \NFolio{S4}{23}so that the things to be compared are the coefficient of \(a^j\) in \(\frac{1}{(1-a)^{i+1}}\) and the product of the vanishing fractions \(\frac{1-x^{i+1}}{1-x}\), \(\frac{1-x^{i+2}}{1-x^2}\), \(\ldots\), \(\frac{1-x^{i+j}}{1-x^j}\), is readily seen to be a ratio of equality, so that \(J_x=X_j\). \textsc{q.e.d.}

(24) (B) \emph{On the General Term in the Generating Function to Partitions into parts limited in number and magnitude}, by Dr F. \textsc{Franklin}.

To prove that the coefficient of \(a^j\) in the development of
\[\frac{1}{(1-a)(1-ax)(1-ax^2)\ldots(1-ax^i)} \text{ is } \frac{(1-x^{j+1})(1-x^{j+2})\ldots(1-x^{j+i})}{(1-x)(1-x^2)\ldots(1-x^i)},\]
I showed that the number of partitions of \(w\) into \(i\) or fewer parts, subject to the condition that the first excess (the excess of the first part over the second) is not greater than \(j\), is the coefficient of \(x^w\) in
\[\frac{1-x^{j+1}}{(1-x)(1-x^2)\ldots(1-x^i)},\]
and in general that the number of partitions in which the \(r\)th excess (the excess of the first part over the \((r-1\Sic{4})\)th) is not greater than \(j\), is the coefficient in
\[\frac{(1-x^{j+1})(1-x^{j+2})\ldots(1-x^{j+r})}{(1-x)(1-x^2)\ldots(1-x^i)}.\]

If we look at the question reversely, namely, the coefficient of \(a^j\) in
\[\frac{1}{(1-a)(1-ax)(1-ax^2)\ldots(1-ax^i)}\]
being known to be
\[\frac{(1-x^{j+1})(1-x^{j+2})\ldots(1-x^{j+i})}{(1-x)(1-x^2)\ldots(1-x^i)},\]
if we ask what is the significance of the fractions
\[\frac{1-x^{j+1}}{(1-x)(1-x^2)\ldots(1-x^i)}, \ldots, \frac{(1-x^{j+1})(1-x^{j+2})\ldots(1-x^{j+r})}{(1-x)(1-x^2)\ldots(1-x^i)},\]
the answer is immediately given by the generating function itself. For
\[\begin{aligned} &\frac{1-x^{j+1}}{(1-x)(1-x^2)\ldots(1-x^i)} \\ &\quad =\frac{1}{(1-x^2)(1-x^3)\ldots(1-x^i)}.\frac{1-x^{j+1}}{1-x} \\ &\quad =\frac{1}{(1-x^2)(1-x^3)\ldots(1-x^i)}\left(\text{co. of } a^j \text{ in } \frac{1}{(1-a)(1-ax)}\right) \\ &\quad =\text{co. of } a^j \text{ in } \frac{1}{(1-a)(1-ax)(1-x^2)(1-x^3)\ldots(1-x^i)}. \end{aligned}\]

\NFolio{S4}{24}But the coefficient of \(a^jx^w\) in the last written fraction is obviously the number of ways in which \(w\) can be composed of the numbers 1, 2, 3, \ldots \(i\), using not more than \(j\) 1's. And the number of 1's in a given partition is equal to the excess of the first part over the second part in its conjugate. In like manner
\[\begin{aligned} & \frac{(1-x^{j+1})(1-x^{j+2}) \ldots (1-x^{j+r})}{(1-x)(1-x^2) \ldots (1-x^i)} \\ & \quad = \text{co. of } a^j \text{ in } \frac{1}{(1-a)(1-ax) \ldots (1-ax^r)(1-x^{r+1}) \ldots (1-x^i)}; \end{aligned}\]
and the coefficient of \(a^jx^w\) in the fraction on the right is the number of ways in which \(w\) can be composed of the parts 1, 2, 3, \ldots \(i\), not more than \(j\) of the parts being as small as \(r\). But the number of 1's in a given partition is equal to the excess of the first part over the second in its conjugate; the number of 2's to the excess of the second part over the third, and so on. Hence the number of 1's plus the number of 2's \ldots plus the number of \(r\)'s in a given partition is equal to the excess of the first part over the \(r\)th part in its conjugate; and we have thus proved that the coefficient of \(x^w\) in the development of
\[\frac{(1-x^{j+1})(1-x^{j+2}) \ldots (1-x^{j+r})}{(1-x)(1-x^2) \ldots (1-x^i)}\]
may be indifferently regarded as the number of partitions of \(w\) into parts none greater than \(i\) and not more than \(j\) of them as small as \(r\) or as the number of partitions of \(w\) into \(j\Sic{5}\) or fewer parts, the excess of the first part over the \(r\)th part being as small as \(j\). These results may obviously be extended by introducing the \(a\) in non-consecutive factors of the product
\[(1-x)(1-x^2) \ldots (1-x^i).\]

(25) (C) \emph{On the theorem of one-to-one and class-to-class correspondence between partitions of \(n\) into uneven and its partitions into unequal parts}, by Dr F. \textsc{Franklin}.

The number of partitions of \(w\) into \(k\) distinct odd numbers, each repeated an indefinite number of times, is evidently the coefficient of \(a^kx^w\) in the development of
\[\left(1+a\frac{x}{1-x}\right)\left(1+a\frac{x^3}{1-x^3}\right)\left(1+a\frac{x^5}{1-x^5}\right) \ldots.\]

It is not easy to form the generating function for the number of partitions containing \(k\) sequences, but it is plain that the number of partitions of \(w\) containing \emph{one} sequence is the coefficient of \(x^w\) in
\[S_1 + S_2 + S_3 + \ldots,\] \NFolio{S4}{25}where
\[\begin{aligned} S_1&=x+x^2+x^3+x^4+x^5+\ldots=\frac{x}{1-x} \\ S_2&=x^3+x^5+x^7+x^9+x^{11}+\ldots=\frac{x^3}{1-x^2} \\ S_3&=x^6+x^9+x^{12}+x^{15}+x^{18}+\ldots=\frac{x^6}{1-x^3} \\ S_4&=x^{10}+x^{14}+x^{18}+x^{22}+x^{26}+\ldots=\frac{x^{10}}{1-x^4} \\ S_5&=x^{15}+x^{20}+x^{25}+x^{30}+x^{35}+\ldots=\frac{x^{15}}{1-x^5}, \end{aligned}\]
and in general
\[S_r=x^{1+2+3+\ldots+r}+x^{2+3+4+\ldots+(r+1)}+\ldots=\frac{x^{\frac{1}{2}r(r+1)}}{1-x^r}.\]

So much of Prof. Sylvester's theorem as relates to a single sequence follows from inspection of the above scheme. For \(S_1=\frac{x}{1-x}\); adding to \(S_3\) the first term of \(S_2\), we get \(\frac{x^3}{1-x^3}\); adding to \(S_5\) the first term of \(S_4\) and the second term of \(S_2\), we get \(\frac{x^5}{1-x^5}\); adding to \(S_{2m+1}\) the first term of \(S_{2m}\), the second term of \(S_{2(m-1)}\), the third term of \(S_{2(m-2)}\), \(\ldots\), and the \(m\)th term of \(S_1\Sic{6}\), we get \(\frac{x^{2m+1}}{1-x^{2m+1}}\); thus the proposition is proved. The fact is made more evident to the eye if we write the scheme as follows:
\[\begin{array}{llllllllllllll} S_1= & x & +x^2 & +x^3 & +x^4 & +x^5 & +\ldots & S_2= & x^3 & +x^5 & +x^7 & +x^9 & +x^{11} & +\ldots \\ S_3= & x^6 & +x^9 & +x^{12} & +x^{15} & +x^{18} & +\ldots & S_4= & & x^{10} & +x^{14} & +x^{18} & +x^{22} & +\ldots \\ S_5= & x^{15} & +x^{20} & +x^{25} & +x^{30} & +x^{35} & +\ldots & S_6= & & & x^{21} & +x^{27} & +x^{33} & +\ldots \\ S_7= & x^{28} & +x^{35} & +x^{42} & +x^{49} & +x^{56} & +\ldots & S_8= & & & & x^{36} & +x^{44} & +\ldots \\ S_9= & x^{45} & +x^{54} & +x^{63} & +x^{72} & +x^{81} & +\ldots & S_{10}= & & & & & x^{55} & +\ldots \end{array}\]

Here \(\frac{x^9}{1-x^9}\), for instance, is obtained by adding the fourth column on the right to the fifth row on the left.

It may be noted that we have thus found that
\[\begin{aligned} &\frac{x}{1-x}+\frac{x^3}{1-x^3}+\frac{x^5}{1-x^5}+\ldots+\frac{x^{2m+1}}{1-x^{2m+1}}+\ldots \\ &\quad =\frac{x}{1-x}+\frac{x^3}{1-x^2}+\frac{x^6}{1-x^3}+\ldots+\frac{x^{\frac{1}{2}n(n+1)}}{1-x^n}+\ldots. \end{aligned}\]

\NFolio{S4}{26}(26) [Compare Jacobi's theorem contained in the last-but-one two lines of the last but one page of the \emph{Fundamenta Nova}, which may be easily reduced to the form
\[\frac{x}{1+x}-\frac{x^3}{1+x^3}+\frac{x^5}{1+x^5}\ldots=\frac{x}{1+x}-\frac{x^3}{1+x^2}+\frac{x^5}{1+x^3}\Sic{7}-\ldots.\quad \text{J. J. S.]}\]

\Head{\textsc{Act II. On the Graphical Conversion of Continued Products into Series.}}
\Center{Naturelly, by composiciouns}
\Center{Of anglis, and slie reflexiouns.}
\Right{\emph{The Squieres Tale.}}
(27) The method about to be explained of representing the elements of partitions by means of a succession of angles fitting into one another arose out of an investigation (instituted for the purpose of facilitating the arrangement of tables of symmetric functions)\Fn{By Mr Durfee, of California (Fellow of the Johns Hopkins University), to whom I suggested the desirability of investigating more completely than had been done the method of arrangement of such tables founded upon the notion of self-conjugate partitions, which M. Faà de Bruno had the honour of initiating. The very valuable results of Mr Durfee's inquiries, embodying, systematising and completing the theory of arrangement originated by Professor Cayley, and further illustrated by the labours of Professors Betti and De Bruno, will probably appear in the next number of the \emph{Journal.}} as to the number of partitions of \(n\) which are their own conjugates. The ordinary graphs to such partitions must obviously be symmetrical in respect to the two nodal boundaries, as seen below.
\[\begin{matrix} \ast & \ast & \ast & \ast & \ast & \ast & \ast \\ \ast & \ast & \ast & \ast & \ast & \ast & \ast \\ \ast & \ast & \ast & \ast & & & \\ \ast & \ast & \ast & & & & \\ \ast & \ast & & & & & \\ \ast & \ast & & & & & \\ \ast & \ast & & & & & \end{matrix}\]

Let the above figure be any such graph; it may be dissected into a square (which may contain one or any greater square number) of say \(i^2\) nodes, and two perfectly similar appended graphs, each having the content \(\frac{n-i^2}{2}\), and subject to the sole condition that the number of its lines (or columns), that is that the number (or magnitude) of the parts in the partition which it represents, shall be \(i\) or less; such number is the coefficient of \(x^{\frac{n-i^2}{2}}\) in \(\frac{1}{1-x.1-x^2\ldots 1-x^i}\), which is the same as that of \(x^{n-i^2}\) in
\[\frac{1}{1-x^2.1-x^4\ldots 1-x^{2i}}\]
or of \(x^n\) in
\[\frac{x^{i^2}}{1-x^2.1-x^4\ldots 1-x^{2i}}.\]

\NFolio{S4}{27}Hence giving \(i\) all possible values we see that the coefficient of \(x^n\) in the infinite series
\[1+\frac{x}{1-x^2}+\frac{x^4}{1-x^2.1-x^4}+\frac{x^9}{1-x^2.1-x^4.1-x^6}+\ldots\]
is the number of self-conjugate partitions of \(n\), or which is the same thing of symmetrical groups\Sic{8} whose content is \(n\).

(28) But any such graph, in which there is a square of \(i^2\) nodes with its two appendices, may be dissected in another manner into \(i\) angles or bends, each containing any continually decreasing odd number of nodes, and \emph{vice versâ}, any set of equilateral angles of nodes continually decreasing in number (which condition is necessary in order that the lower lines and posterior columns may not protrude beyond the upper lines and anterior columns) when fitted into one another in the order of their magnitudes will form a regular graph. Thus the actual figure (where there is a square of 9 nodes) formed by the intersections of the lines and columns may be dissected into 3 angles containing respectively 13, 11, 3 nodes; and so in general the number of ways in which \(n\) can be made up of odd and unrepeated parts will be the same as the number of ways in which \(\frac{n-j^2}{2}\) can be partitioned into not more than \(j\) parts; hence we see that the coefficients of \(x^na^j\) in
\[(1+ax)(1+ax^3)\ldots(1+ax^{2j-1})\ldots\]
and in
\[\frac{x^{j^2}}{1-x^2.1-x^4\ldots 1-x^{2j}}\]
are the same, so that the continued product above written is equal to
\[1+\frac{x}{1-x^2}a+\ldots+\frac{x^{j^2}}{1-x^2.1-x^6\ldots 1-x^{2j}}\Sic{9}a^j+\ldots\]
as is well known.

(29) In like manner if the expansion in a series of ascending powers of \(a\) of the finite continued product
\[(1+ax)(1+ax^3)\ldots(1+ax^{2i-1})\]
be required, the coefficient of \(x^n\) in the coefficient of \(a^j\) will be the number of ways in which \(n\) can be made up with \(j\) of the unrepeated numbers \(1, 3, \ldots 2i-1\), and as \(2i-1\) is the number of nodes in an equilateral angle whose sides contain \(i\) nodes, it follows that this coefficient will be the number of ways in which \(\frac{n-j^2}{2}\) can be composed with parts none \emph{exceeding} \(i-j\) in magnitude, and will therefore be the same as the coefficient of \(x^{\frac{n-j^2}{2}}\) in
\[\frac{1-x^{i-j+1}.1-x^{i-j+2}\ldots 1-x^i}{1-x.1-x^2\ldots 1-x^j},\]
and consequently the finite continued product above written is equal to
\[1+\ldots+\frac{1-x^{2i-2j+2}.1-x^{2i-2j+4}\ldots 1-x^{2i}}{1-x^2.1-x^4\ldots 1-x^{2j}}x^{j^2}a^j+\ldots\]

\NFolio{S4}{28}(30) If it be required to ascertain how many self-conjugate partitions of \(n\) there are containing exactly \(i\) parts, this may be found by giving \(j\) all possible values and making \(p_j\) equal to the number of ways in which \(\frac{n-j^2}{2}\) can be composed with \(j\) or fewer parts the greatest of which is \(i-j\), that is \((n-j^2+2j-2i)/2\) with \(j-1\) or fewer parts none greater than \(i-j\), so that \(p_j\) will be the coefficient of \(x^{(n-j^2+2j-2i)/2}\) in
\[\frac{1-x^{i-j+1}.1-x^{i-j+2}\ldots 1-x^{i-1}}{1-x.1-x^2\ldots 1-x^{j-1}}\]
or of \(x^n\) in
\[\frac{1-x^{2i-2j+2}.1-x^{2i-2j+4}\ldots 1-x^{2i-2}}{1-x^2.1-x^4\ldots 1-x^{2j-2}}x^{j^2-2j+2i};\]
the sum of the values of \(p_j\) for all values of \(j\) will be the number required: this number, therefore, writing \(\omega\) for \(2i-1\), will be the coefficient of \(x^n\) in
\[x^{\omega}+\frac{1-x^{\omega-1}}{1-x^2}x^{\omega+1}+\frac{1-x^{\omega-1}.1-x^{\omega-3}}{1-x^2.1-x^4}x^{\omega+4}+\text{ etc.};\]
the outstanding factor in the \(q\)th term in this series being \(x^{\omega+(q-1)^2}\) we may suppose \(q\) the least integer number not less than \(1+\surd(n-\omega)\) and then the subsequent term to the \((q+1)\)th being inoperative may be neglected.

(31) In order to see how any self-conjugate graph may be recovered, so to say, from the corresponding partition consisting of unrepeated odd numbers, consider the diagrammatic case of the partition \(17,\penalty300  9,\penalty300  5,\penalty300  1\) represented by the angles of the graph below written
\[\begin{matrix} \ast & \ast & \ast & \ast & \ast & \ast & \ast & \ast & \ast \\ \ast & \ast & \ast & \ast & \ast & \ast & & & \\ \ast & \ast & \ast & \ast & \ast & & & & \\ \ast & \ast & \ast & \ast & & & & & \\ \ast & \ast & \ast & & & & & & \\ \ast & \ast & & & & & & & \\ \ast & & & & & & & & \\ \ast & & & & & & & & \\ \ast & & & & & & & & \end{matrix}\]
The number of angles is the number of the given parts, that is 4, and the first four lines of the graph will be obtained by adding \(0,\penalty300  1,\penalty300  2,\penalty300  3\) to the major half (meaning the integer next above the half) of \(17,\penalty300  9,\penalty300  5,\penalty300  1\), that is will be \(9,\penalty300  6,\penalty300  5,\penalty300  4\), the total number of lines will be the major half of the highest term (17) and the remaining lines will have the same contents, namely \(3,\penalty300  2,\penalty300  1,\penalty300  1,\penalty300  1\), as the columns of the graph found by subtracting 4 (the number of the parts) from the numbers last found, that is will be the lines of the graph which is conjugate to \(5, 2, 1\). And so in general the self-conjugate graph corresponding to any partition of unrepeated odd numbers \(q_1\), \(q_2\), \(\ldots q_j\) will be found by the following rule:

\NFolio{S4}{29}Let \(P\) be the system of partitions \(k_1\), \(k_2\), \(\ldots k_j\), in which any term \(k_{\theta}\) is the major half of \(q_{\theta}\) augmented by \(\theta-1\), and \(P'\) another system of \(k_1'\), \(k_2'\), \(\ldots k_j'\), obtained by subtracting \(j\) from each term in \(P\), then \(P\) and the conjugate to \(P'\) will be the self-conjugate partition corresponding to the given \(q\) partition. Thus as an example, \(19,\penalty300  11,\penalty300  7,\penalty300  5\) being given, \(P\), \(P'\) will be \(10,\penalty300  7,\penalty300  6,\penalty300  6\); \(6,\penalty300  3,\penalty300  2,\penalty300  2\) respectively, and the self-conjugate system required will be \(10,\penalty300  7,\penalty300  6,\penalty300  6,\penalty300  4,\penalty300  4,\penalty300  2,\penalty300  1,\penalty300  1,\penalty300  1\). Of course \(P'\) might also be obtained by taking the minor halves of the given parts in inverse (ascending) order and subtracting from them the numbers \(0,\penalty300  1,\penalty300  2,\penalty300  \ldots\) respectively.

To pass from a given self-conjugate to the corresponding unrepeated odd numbers-partition is a much simpler process, the rule being to take the numbers in descending order and from their doubles subtract the successive odd numbers in the natural scale until the point is reached at which the difference is about to become negative; thus the partition 6 6 5 4 3 2 is self-conjugate, and the correspondent to it is 11 9 5 1.

(32) The expansion of the reciprocal to \((1-ax)(1-ax^3)\ldots(1-ax^{2i-1})\) may be read off with the same facility as the direct product. In this case we are concerned with partitions of odd numbers capable of being repeated in the same partition; now, therefore, if we use the same method of equilateral angles as before, and fit them into one another in regular order of magnitude, it will no longer be the case that their sum will form a regular graph, for if there be \(\theta\) parts alike, each line and column which ranges with either side of any (but the first one) of these will jut out one step beyond the anterior line and column (respectively), so that the line joining the extremities of the lines or columns will be parallel to the axis of symmetry. The figure then corresponding to \(i\) odd parts can no longer be dissected into a \emph{square} of nodes and two equal regular graphs, but it may be dissected into a \emph{line} of nodes lying in the axis of symmetry, and two regular graphs one of which has for its boundaries one of the original boundaries and a line of nodes parallel to the axis of symmetry, and the other one the other original boundary and a line of nodes parallel to the same axis, as seen in the annexed figure, where the axial points are distinguished by being made larger than the rest.
\[\begin{matrix} \Ast& \ast & \ast & \ast & \ast & \ast & & \\ \ast & \Ast& \ast & \ast & \ast & \ast & \ast & \\ \ast & \ast & \Ast& \ast & \ast & \ast & \ast & \ast \\ \ast & \ast & \ast & \Ast& \ast & \ast & \ast & \\ \ast & \ast & \ast & \ast & \Ast& \ast & & \\ \ast & \ast & \ast & \ast & \ast & \Ast& \ast & \\ & \ast & \ast & \ast & & \ast & & \\ & & \ast & & & & & \end{matrix}\]

The graph read off in angles represents the partition 11 11 11 7 3 3. On removing the six diagonal nodes it breaks up into two regular graphs, of \NFolio{S4}{30}which one is 5 5 5 3 1 1, and the other the conjugate thereto; hence the coefficient of \(x^n\) in the coefficient of \(a^j\) in the expansion of the reciprocal of \(1-ax.1-ax^3\ldots 1-ax^{2i-1}\) in ascending powers of \(a\) is the number of ways in which \(\frac{n-j}{2}\) can be resolved into \(j\) parts limited not to exceed \(i-1\), which is the coefficient of \(x^{\frac{n-j}{2}}\) in
\[\frac{1-x^i.1-x^{i+1}\ldots 1-x^{i+j-1}}{1-x.1-x^2\ldots 1-x^j}\]
or of \(x^n\) in
\[\frac{1-x^{2i}.1-x^{2i+2}\ldots 1-x^{2i+2j-2}}{1-x^2.1-x^4\ldots 1-x^{2j}}x^j.\]

(33) Although I shall not require any intermediate expansion whatever in order to obtain the transcendant \(\Theta_1x\) product in the form of a series, I will give another of those which are sometimes employed together in combination (see Cayley, \emph{Elliptic Functions}, pp. 296--7) to obtain this result: thus to prove that the continued product of the reciprocal of
\[(1-ax)(1-ax^2)(1-ax^3)\ldots\]
is identical with
\[\begin{aligned} &1+\frac{x}{1-x}.\frac{a}{1-xa}+\frac{x^4}{1-x.1-x^2}.\frac{a^2}{1-xa.1-x^2a} \\ &\quad +\frac{x^9}{1-x.1-x^2.1-x^3}.\frac{a^3}{1-xa.1-x^2a.1-x^3a}+\text{etc.} \end{aligned}\]
if \(n\) is partitioned into \(j\) parts, the regular graph which represents the result of any such partition must consist either of \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots j-1\) or of not less than \(j\) columns, and its graph may accordingly in these several cases be dissected into a square of \(1,\penalty300  4,\penalty300  9,\penalty300  \ldots j^2\) nodes; suppose that such square consists of \(\theta\) parts, then there will be \(n-\theta^2\) nodes remaining over subject to distribution into two groups limited by the condition as to one of the groups that it may contain an unlimited number of parts none exceeding \(\theta\) in magnitude, and as to the other that it must contain \(j-\theta\) parts none exceeding \(\theta\) in magnitude, as seen in the following diagrams:
\[\begin{matrix} \ast & \ast & \ast & \ast & \ast & \ast & \ast \\ \ast & \ast & \ast & \ast & \ast & \ast & \ast \\ \ast & \ast & \ast & \ast & \ast & \ast & \\ \times & \times & & & & & \\ \times & \times & & & & & \\ \times & & & & & & \\ \times & & & & & & \end{matrix}\quad \begin{matrix} \ast & \ast & \ast & \ast & \ast & \ast & \ast & \ast & \ast \\ \ast & \ast & \ast & \ast & \ast & & & & \\ \ast & \ast & \ast & & & & & & \\ \times & \times & \times & & & & & & \\ \times & \times & \times & & & & & & \\ \times & \times & & & & & & & \\ \times & & & & & & & & \end{matrix}\]
\[\begin{matrix} \ast & \ast & \ast & \ast & \ast & \ast \\ \ast & \ast & \ast & \ast & \ast & \ast \\ \ast & \ast & \ast & \ast & \ast & \Sic{10}\\ \times & \times & \times & & & \\ \times & \times & \times & & & \\ \times & & & & & \\ \times & & & & & \end{matrix}\] \NFolio{S4}{31}in all of which the partible number is 26, and \(j\) and \(\theta\) are 7 and 3 respectively. Now the number of such distributions is the coefficient of \(x^{n-\theta^2}a^{j-\theta}\) in
\[\frac{1}{1-x.1-x^2\ldots 1-x^{\theta}}.\frac{1}{1-ax.1-ax^2\ldots 1-ax^{\theta}},\]
that is of \(x^na^j\) in
\[\frac{x^{\theta^2}}{1-x.1-x^2\ldots 1-x^{\theta}}.\frac{a^{\theta}}{1-ax.1-ax^2\ldots 1-ax^{\theta}},\]
and consequently giving \(\theta\) all values from 1 to \(\infty\), the proposed equation is verified.

(34) It may be desired to apply the same method to obtain a similar development for the reciprocal of the limited product
\[(1-ax)(1-ax^2)\ldots(1-ax^i);\]
the construction will be the same as in the last case; the distribution into two groups can be made as before; the second group will remain subject to the same condition as in the preceding case (seeing that the number of parts being less than \(j-\theta\), will necessarily be less than \(i-\theta\), for \(j\) cannot exceed \(i\)), but the first group will be subject to the condition of being partitioned not now into an unlimited but into \(i-\theta\) (or fewer) parts none exceeding \(\theta\) in magnitude, and the number of such distributions into the two groups will accordingly become the coefficient of \(x^{n-\theta^2}a^{j-\theta}\) in
\[\frac{1-x^{i-\theta+1}.1-x^{i-\theta+2}\ldots 1-x^i}{1-x.1-x^2\ldots 1-x^{\theta}}.\frac{1}{1-ax.1-ax^2\ldots 1-ax^{\theta}}\]
or of \(x^na^j\) in the last written fraction multiplied by \(x^{\theta^2}.a^{\theta}\), so that the required expansion will be
\[\begin{aligned} &1+\frac{1-x^i}{1-x}.\frac{xa}{1-ax}+\frac{1-x^i.1-x^{i-1}}{1-x.1-x^2}.\frac{x^4a^2}{1-ax.1-ax^2} \\ &\quad +\frac{1-x^i.1-x^{i-1}.1-x^{i-2}}{1-x.1-x^2.1-x^3}.\frac{x^9a^3}{1-ax.1-ax^2.1-ax^3}+\ldots. \end{aligned}\]

(35) It is interesting to investigate what will be the form of the mixed development resulting from an application of the same method to the \emph{direct} product
\[1+ax.1+ax^2\ldots 1+ax^i.\]
For greater clearness I shall first suppose \(i\) indefinitely great. Consider the diagram:
\[\begin{matrix} \ast & \ast & \ast & \ast & \ast & \ast & \ast & \ast & \ast \\ \ast & \ast & \ast & \ast & \ast & \ast & & & \\ \ast & \ast & \ast & \ast & \ast & & & & \\ \ast & \ast & \ast & & & & & & \\ \ast & \ast & & & & & & & \end{matrix}\]

\NFolio{S4}{32}In the above graph \(j\) and \(\theta\) used in the same sense as \emph{ante} are 5 and 3 respectively, so that there is a square of 9 points; an appendage to the right of and another appendage below the square, which I shall call the lateral and subjacent appendages respectively. The content of the graph being 25, there are 16 points to be distributed between these two appendages. What now are the conditions of the distribution of the \(n-\theta^2\) points between them?

I say that there will be two sorts of such distribution---one in which the lateral appendage will consist of \(\theta\) unrepeated parts, none of them zero, as in the graph above, and the subjacent appendage of \(j-\theta\) unrepeated parts, limited not to exceed \(\theta\) in magnitude, and another sort as in the graph below written,
\[\begin{matrix} \ast & \ast & \ast & \ast & \ast & \ast & \ast & \ast & \ast & \ast & \ast & \ast \\ \ast & \ast & \ast & \ast & \ast & \ast & \ast & & & & & \\ \ast & \ast & \ast & & & & & & & & & \\ \ast & \ast & & & & & & & & & & \\ \ast & & & & & & & & & & & \end{matrix}\]
in which the \(j\Sic{11}\)th line of the lateral appendage is missing, and consequently the subjacent graph will consist of \(j-\theta\) unrepeated parts limited not to exceed \(\theta-1\) in magnitude, for there could not be a part so great as \(\theta\) without the last line of the square having the same content as the first line of the subjacent appendage.

It should be observed that only the \emph{last} admissible line of the lateral appendage can be wanting, for if more than this were wanting, two lines of the square would belong to the graph, and consequently there would be two equal parts \(\theta\).

Hence there are two kinds of association of the appendages, one leading to a distribution of \(n-\theta^2\) between one group of \(\theta\) unrepeated but unlimited parts, and another of \(j-\theta\) unrepeated parts limited not to exceed \(\theta\); the other to a distribution of \(n-\theta^2\) between one group of \(\theta-1\) unrepeated but unlimited parts, and another of \(j-\theta\) unrepeated parts limited not to exceed \(\theta-1\).

The number of distributions of the first kind is the coefficient of \(x^{n-\theta^2}.a^{j-\theta}\) in
\[\frac{x^{\frac{\theta^2+\theta}{2}}}{1-x.1-x^2\ldots 1-x^{\theta}}.(1+ax)(1+ax^2)\ldots(1+ax^{\theta}),\]
the other of \(x^{n-\theta^2}.a^{j-\theta}\) in
\[\frac{x^{\frac{\theta^2-\theta}{2}}}{1-x.1-x^2\ldots 1-x^{\theta-1}}.(1+ax)(1+ax^2)\ldots(1+ax^{\theta-1});\] \NFolio{S4}{33}hence the sum of the distributions of the two kinds is the coefficient of the same argument in
\[\frac{x^{\frac{\theta^2-\theta}{2}}}{1-x.1-x^2\ldots 1-x^{\theta}}\{x^{\theta}(1+ax^{\theta})+(1-x^{\theta})\}\{1+ax.1+ax^2\ldots 1+ax^{\theta-1}\},\]
that is of \(x^na^j\) in
\[x^{\frac{3\theta^2-\theta}{2}}a^{\theta}\left(\frac{1+ax.1+ax^2\ldots 1+ax^{\theta-1}}{1-x.1-x^2\ldots 1-x^{\theta-1}}.\frac{1+ax^{2\theta}}{1-x^{\theta}}\right),\]
and consequently we obtain the equation
\[\begin{aligned} 1+ax.1+ax^2.1+ax^3\ldots&=1+\frac{1+ax^2}{1-x}xa+\frac{1+ax.1+ax^4}{1-x.1-x^2}x^5a^2+\ldots \\ &\quad +\frac{1+ax.1+ax^2\ldots 1+ax^{j-1}.1+ax^{2j}}{1-x.1-x^2\ldots 1-x^{j-1}.1-x^j}x^{\frac{3j^2-j}{2}}a^j+\ldots, \end{aligned}\]
and thus by a very unexpected route we arrive at a proof of Euler's celebrated pentagonal-number theorem; for on making \(a=-1\) the above equation becomes
\[1-x.1-x^2.1-x^3\ldots=1-(1+x)x+(1+x^2)x^5\ldots+(-)^j(1+x^j)x^{\frac{3j^2-j}{2}}+\ldots.\]

Such is one of the fruits among a multitude arising out of Mr Durfee's ever-memorable example of the dissection of a graph (in the case of a symmetrical one) into a square, and two regular graph appendages.

Even the trifling algebraical operation above employed to arrive at the result might have been spared by expressing the continued product as the sum of the two series (which flow immediately from the graphical dissection process), left uncombined, namely,
\[1+\frac{1+ax}{1-x}x^2a+\frac{1+ax.1+ax^2}{1-x.1-x^2}x^7a^2+\frac{1+ax.1+ax^2.1+ax^3}{1-x.1-x^2.1-x^3}x^{15}a^3+\ldots,\]
together with
\[+xa+\frac{1+ax}{1-x}x^5a^2+\frac{1+ax.1+ax^2}{1-x.1-x^2}x^{12}a^3+\ldots,\]
which for \(a=-1\) unite into the single series
\[1-x-x^2+x^5+x^7-x^{12}-x^{15} \text{ etc.}\]

(36) I will now proceed to find the expression in a mixed series of the limited product
\[1+ax.1+ax^2\ldots 1+ax^i.\]

In each of the two systems of distribution (as shown already in the theory of the reciprocal of such product) the second group will remain unaffected by the new limitation, but the first group will now consist of partitions (limited in number as before), but in magnitude instead of being unlimited, limited \NFolio{S4}{34}not to exceed \((i-\theta)\), so that we will have to take the coefficient of \(x^{n-\theta^2}.a^{j-\theta}\) in the sum of
\[x^{\frac{\theta^2+\theta}{2}}\frac{1-x^{i-\theta}.1-x^{i-\theta-1}\ldots 1-x^{i-2\theta+1}}{1-x.1-x^2\ldots 1-x^{\theta}}.(1+ax)(1+ax^2)\ldots(1+ax^{\theta})\]
and
\[x^{\frac{\theta^2-\theta}{2}}\frac{1-x^{i-\theta}.1-x^{i-\theta-1}\ldots 1-x^{i-2\theta+2}}{1-x.1-x^2\ldots 1-x^{\theta-1}}.(1+ax)(1+ax^2)\ldots(1+ax^{\theta-1}).\]

This will be the same as the coefficient of \(x^na^j\) in
\[\begin{aligned} &x^{\frac{3\theta^2-\theta}{2}}a^{\theta}(1+ax)(1+ax^2)\ldots(1+ax^{\theta-1})\frac{1-x^{i-\theta}.1-x^{i-\theta-1}\ldots 1-x^{i-2\theta+2}}{1-x.1-x^2\ldots 1-x^{\theta-1}.1-x^{\theta}} \\ &\quad \times\{1-x^{\theta}+(1-x^{i-2\theta+1})(x^{\theta}+ax^{2\theta})\}, \end{aligned}\]
where the quantity within the final bracket is equal to
\[1-x^{i+1}a-x^{i-\theta+1}+x^{2\theta}a.\]
Hence the required series is
\[\begin{aligned} &\left\{1+\frac{1-x^i}{1-x}xa+\frac{1-x^{i-1}.1-x^{i-2}}{1-x.1-x^2}(1+ax)x^5a^2\right. \\ &\quad \left.+\frac{1-x^{i-2}.1-x^{i-3}.1-x^{i-4}}{1-x.1-x^2.1-x^3}.1+ax.1+ax^2.x^{12}a^3+\ldots\right\} \\ &+\left\{\frac{1-x^{i-1}}{1-x}x^3a^2+\frac{1-x^{i-2}.1-x^{i-3}}{1-x.1-x^2}(1+ax)x^9a^3\right. \\ &\quad \left.+\frac{1-x^{i-3}.1-x^{i-4}.1-x^{i-5}}{1-x.1-x^2.1-x^3}.1+ax.1+ax^2.x^{18}a^4+\ldots\right\}, \end{aligned}\]
the indices in the outstanding powers of \(x\) being the pentagonal numbers in the first, and the triangular numbers trebled, in the second of the above series.

In obtaining in the preceding articles mixed series for continued products, it will be noticed that the graphical method has been employed, not to exhibit correspondence, but as an instrument of transformation. The graphs are virtually segregated into classes, and the number of them contained in each class separately determined. (The magnitude of the square in the Durfee-dissection serves as the basis of the classification.)

(37) Now let us consider the famous double product of
\[(1+ax)(1+ax^3)(1+ax^5)\ldots\]
by
\[(1+a^{-1}x)(1+a^{-1}x^3)(1+a^{-1}x^5)\ldots.\]
Here it will be expedient to introduce a new term and to explain the meaning of a bi-partition and a system of parallel bi-partitions of a number. The former indicates that the elements are to be distributed into two groups, say into a left and right-hand group: the latter that the number of the elements \NFolio{S4}{35}(on one, say) on the left-hand side of each bi-partition of the system is to be equal to or exceed by a constant difference the number (on the other, say) on the right-hand side of the same bi-partition. If we use dots, regularly spaced, to represent the elements (themselves numbers and not units), we get a figure or pair of figures such as the following:
\[\begin{matrix} \ast & \ast & \ast & \ast & \ast & \ast \\ \ast & \ast & \ast & \ast & \ast & \ast \\ \ast & \ast & \ast & \ast & \ast & \\ \ast & \ast & \ast & \ast & & \end{matrix}\quad \begin{matrix} \ast & \ast & \ast & \ast \\ \ast & \ast & \ast & \ast \\ \ast & \ast & \ast & \\ \ast & \ast & & \end{matrix}\]
for which the corresponding lines of the contour are respectively parallel---hence the name. When the numbers of elements on the two sides are identical, I call the system an equi-bi-partition-system---in the general case, a parallel bi-partition-system to a constant difference \(j\), where \(j\) is the excess of the number of elements in the left-hand over that in the right-hand part of any of the bi-partitions.

(38) Consider now the given double product---it is obvious that it may be expanded in terms of paired powers \(a^j+a^{-j}\) of \(a\), and the coefficient of \(x^n\) in the term not involving \(a\) will evidently be the number of equi-bi-partitions of \(n\) that can be formed with unrepeated odd numbers; and so the coefficient of \(x^n\) associated with \(a^j\) or \(a^{-j}\) will be the number of parallel bi-partitions of \(n\) to the constant difference \(j\) that can be so formed.

For the equi-bi-partitions; suppose \(l_1\), \(l_2\ldots l_i\), \(\lambda_1\), \(\lambda_2\ldots\lambda_i\) is an equi-bi-partition, all the elements being odd and unrepeated; take successive angles whose (say horizontal and vertical) sides are the major halves of \(l_1\), \(\lambda_1\); \(l_2\), \(\lambda_2\ldots\); \(l_i\), \(\lambda_i\); these angles will fit on to one another so as to form a regular graph by reason of the relations
\[\begin{aligned} &l_1>l_2+1,\quad l_2>l_3+1\ldots l_{i-1}>l_i+1, \\ &\lambda_1>\lambda_2+1,\quad \lambda_2>\lambda_3+1\ldots\lambda_{i-1}>\lambda_i+1. \end{aligned}\]

Conversely any regular graph may be resolved into angles whose horizontal sides shall be the major halves of one set of odd numbers, and their vertical sides the major halves of another set of as many odd numbers, and these two sets of odd numbers will each form a decreasing series; hence there is a one-to-one conjugate correspondence between any bi-partition of \(n\) written in regular order, and the totality of regular graphs whose content is \(\frac{n}{2}\), so that the number of the equi-bi-partitions of \(n\) will be the coefficient of \(x^{\frac{n}{2}}\) in
\[\frac{1}{1-x.1-x^2.1-x^3\ldots},\]
that is of \(x^n\) in
\[\frac{1}{1-x^2.1-x^4.1-x^6\ldots},\]
which fraction is therefore equal to the totality of the terms not involving \(a\).

\NFolio{S4}{36}(39) Next for the coefficient of \(a^j\).

Let \(l_1\), \(l_2\), \(\ldots l_j\), \(l_{j+1}\), \(l_{j+2}\), \(\ldots l_{j+\theta}\); \(\lambda_1\), \(\lambda_2\), \(\ldots\lambda_{\theta}\) be an equi-parallel bi-partition to the difference \(j\) (with the elements on each side written in descending order); with the equi-bi-partition \(l_{j+1}\), \(l_{j+2}\), \(\ldots l_{j+\theta}\); \(\lambda_1\), \(\lambda_2\), \(\ldots\lambda_{\theta}\), form a graph, as in the preceding case; say, for distinctness, with major halves of the \(l\) series horizontal and of the \(\lambda\) series vertical; over the highest horizontal line the successive quantities\Fn{Any number of these quantities may happen to become zero.}
\[\frac{l_j-1}{2}, \frac{l_{j-1}-3}{2}, \frac{l_{j-2}-5}{2}, \ldots\frac{l_1-(2j-1)}{2}\]
may be laid so as to form a regular graph of which the content will be \(\frac{n-j^2}{2}\).

Conversely every regular graph whose content is \(\frac{n-j^2}{2}\) will correspond to a parallel bi-partition of unrepeated odd numbers to a difference \(j\); to obtain the bi-partition the first \(j\) lines of the graph must be abstracted\Fn{If the actual number of horizontal lines in the graph is less than \(j\), it must be made to count as \(j\), by understanding lines of zero content to be supplied underneath the graph.}, and the graph thus diminished resolved into angles; the doubles of the contents of each vertical side of these angles diminished by unity will constitute the right-hand side of the bi-partition, and the doubles of the contents of each horizontal side preceded by the doubles of the lines of the abstracted portion of the graph increased by \(1,\penalty300  3,\penalty300  5,\penalty300  \ldots 2j-1\) respectively, will form the left-hand portion. Hence the number of such bi-partitions will be the number of ways of resolving \(\frac{n-j^2}{2}\) into unrestricted parts, that is, will be the coefficient of \(x^n\) in
\[\frac{1}{1-x^2.1-x^4.1-x^6\ldots}x^{j^2},\]
and this being true for all values of \(n\) and \(j\), we see that the double product in question will be identical with the infinite series
\[\frac{1}{1-x^2.1-x^4.1-x^6\ldots}\{1+x(a+a^{-1})+x^4(a^2+a^{-2})+x^9(a^3+a^{-3})+\ldots\}.\]

(40) To expand the limited double product
\[(1+ax)(1+ax^3)\ldots(1+ax^{2i-1})\]
into
\[(1+a^{-1}x)(1+a^{-1}x^3)\ldots(1+a^{-1}x^{2i-1})\]
the procedure and reasoning will be precisely the same as in the extreme case of \(i\) infinite, the only difference being that the elements of the bi-partition instead of being unlimited odd numbers will be limited not to exceed \(2i-1\). In the case of \(j=0\) the equi-bi-partition will furnish a series of nodal angles in which neither side can exceed the major half of \(2i-1\), \NFolio{S4}{37}that is \(i\), and the coefficient of \(x^n\) in the term not containing any power of \(a\) will consequently be the number of ways in which \(n\Sic{12}\) can be divided into parts limited as well in number as in magnitude not to exceed \(i\), and will therefore be the same as the coefficient of \(x^{\frac{1}{2}n}\) in the development of
\[\frac{1-x^{i+1}.1-x^{i+2}\ldots 1-x^{2i}}{1-x.1-x^2\ldots 1-x^i},\]
or, which is the same thing, of \(x^n\) in the development of
\[\frac{1-x^{2i+2}.1-x^{2i+4}\ldots 1-x^{4i}}{1-x^2.1-x^4\ldots 1-x^{2i}},\]
and when the bi-partition system has a constant difference \(j\), the corresponding graph will be of the same form, except that it will be overlaid with \(j\) lines, obtained as in the preceding case by subtracting \(1, 3, \ldots 2j-1\) from the first \(j\) left-hand elements, and taking the halves of the remainders; the graphs thus formed will be subject to the condition of having a content \(\frac{n-j^2}{2}\), and parts limited not to exceed \(i-j\) in magnitude nor \(i+j\) in number [\(i-j\) in magnitude because the topmost line cannot exceed \(\frac{(2i-1)-(2j-1)}{2}\) in content; \(i+j\) in number because without reckoning the \(j\) superimposed lines the subjacent portion of the graph cannot contain more than \(i\) lines]. The converse that out of every regular graph fulfilling these conditions may be spelled out a parallel bi-partition with a difference \(j\), and containing only unrepeated odd numbers limited not to exceed \(2i-1\) in magnitude may be shown as in the preceding case. Hence the coefficient of \(x^n\) in the coefficient of \(a^j+a^{-j}\) in the expansion, is the number of ways of resolving \(\frac{n-j^2}{2}\) into parts none exceeding \(i-j\) in magnitude nor \(i+j\) in number, that is, is the coefficient of \(x^n\) in
\[\frac{1-x^{2i+2j+2}.1-x^{2i+2j+4}\ldots 1-x^{4i}}{1-x^2.1-x^4\ldots 1-x^{2i-2j}}x^{j^2}.\]
Hence by the process of reasoning, which has been so often applied, we see that the finite double product
\[1+ax.1+ax^3\ldots 1+ax^{2i-1}\]
into
\[1+a^{-1}x.1+a^{-1}x^3\ldots 1+a^{-1}x^{2i-1}\]
\[\begin{aligned} &=\frac{1-x^{2i+2}.1-x^{2i+4}\ldots 1-x^{4i}}{1-x^2.1-x^4\ldots 1-x^{2i}}\left\{1+\frac{1-x^{2i}}{1-x^{2i+2}}x\Sic{13}+\frac{1-x^{2i}.1-x^{2i-2}}{1-x^{2i+2}.1-x^{2i+4}}x^4\Sic{14}\right. \\ &\quad \left.+\frac{1-x^{2i}.1-x^{2i-2}.1-x^{2i-4}}{1-x^{2i+2}.1-x^{2i+4}.1-x^{2i+6}}x^9\Sic{15}+\ldots\right\}. \end{aligned}\]

Compare Hermite, \emph{Note sur les fonctions elliptiques}, p. 35, where Cauchy's method is given of arriving at this and the preceding identity.

\NFolio{S4}{38}\Head{\textsc{Act III. On the One-to-one and Class-to-class Correspondence between Partitions into Uneven and Partitions into Unequal Parts.}}
\Center{\(\ldots\) mazes intricate,}
\Center{Eccentric, intervolved, yet regular}
\Center{Then most, when most irregular they seem.}
\Right{\emph{Paradise Lost}, \textsc{v}. 622.}
(41) It has been already shown that any partition of \(n\) into unequal parts may be converted into a partition consisting of odd numbers equal or unequal by, first, expressing any even part by its longest\Sic{16} odd divisor, say its nucleus and a power of 2, and, second, adding together the powers of 2 belonging to the same nucleus, so that there will result a sum of odd nuclei, each occurring one or more times; a like process is obviously applicable to convert a partition in which any number occurs \(1, 2, \ldots\) or \((r-1)\) times into one in which only numbers not divisible by \(r\) occur with unrestricted liberty of recurrence. The nuclei will here be numbers not divisible by \(r\) multiplied by powers of \(r\), and by adding together the powers of \(r\) belonging to the same nucleus there results a series of nuclei, each occurring one or more times. Conversely when the nuclei and the number of occurrences of each are given, there being only one way in which any such number can be expressed in the scale whose radix is \(r\), it follows that there is but one partition of the previous kind in which one of the latter kind can originate, and there is thus a one-to-one correspondence, and consequently equality of content between the two systems of partitions.

(42) To return to the case of \(r=2\), with which alone we shall be here occupied, we see that the number of parts in the unequal partition which corresponds after this fashion with a partition made up of given odd numbers depends on the sum of the places occupied when the number of occurrences of each of the odd numbers is expressed in the notation of dual arithmetic. Such correspondence then is eminently arithmetical and transcendental in its nature, depending as it does on the forms of the numbers of repetitions of each different integer with reference to the number 2.

Very different is the kind of correspondence which we are now about to consider between the self-same two systems, as well in its nature, which is essentially graphical, as in its operation, which is to bring into correspondence the two systems, not as wholes but as separated each of them into distinct classes; and it is a striking fact that the pairs arithmetically and graphically associated will be entirely different, thus evidencing that correspondence is rather a creation of the mind than a property inherent in the things associated\Fn{Just so it is possible for two triangles to stand in a treble perspective relation to each other, as I have had previous occasion to notice in this \emph{Journal.}}.

\NFolio{S4}{39}(43) I shall call the totality of the partitions of \(n\) consisting of odd numbers the \(U\), and that consisting of unequal numbers the \(V\) system.

I say that any \(U\) may be converted into a \(V\) by the following rule: Let each part of the given \(U\) be converted into an equilateral bend, and these bends fitted into one another as was done in the problem of converting the reciprocal of
\[(1-ax)(1-ax^3)(1-ax^5)\ldots\]
into an infinite series, considered in the preceding section. We thus form what may be called a bent graph. Then, as there shown, such graph may be dissected into a diagonal line of points and two precisely similar regular graphs. The graph compounded of the diagonal and one of these, it is obvious, will also be regular, and I shall call it the major component of the bent graph; the remaining portion may be called the minor component. Each of these graphs will be bounded by lines inclined to each other at an angle one-half of that contained between the original bounding lines, and each may be regarded as made up of bends fitting into one another. The contents of these bends taken in alternate succession, commencing with the major graph, will form a series of continually decreasing numbers, that is to say, a \(V\) partition. As an example let 11 11 9 5 5 5 be the given \(U\) partition; this gives rise to the graph
\[\begin{matrix} \overset{A}{\Ast} & \ast & \ast & \ast & \ast & \overset{D}{\ast} & & \\ \overset{A'}{\ast} & \Ast& \ast & \ast & \ast & \ast & \ast & \\ \ast & \ast & \Ast& \ast & \ast & \ast & \ast & \\ \ast & \ast & \ast & \Ast& \ast & \ast & & \\ \ast & \ast & \ast & \ast & \Ast& \ast & \ast & \\ \overset{E}{\ast} & \ast & \ast & \ast & \ast & \overset{B}{\Ast} & \ast & \ast \\ & \ast & \ast & & \ast & \overset{C}{\ast} & & \\ & & & & & \ast & & \end{matrix}\]
Reading off the bends on the major and minor graphs alternately, commencing with \(BAD\), \(CA'E\) respectively, there results the regularized partition into unequal numbers
\[11\quad 10\quad 9\quad 8\quad 6\quad 2.\]

(44) The application of the rule is facilitated to the eye by at once constructing a graph, the number of points in whose horizontal lines are the major halves of the given parts, and construing this to signify two graphs, one the graph actually written down, the other the same graph with its first column omitted; for instance in the case before us the graph will be\Fn{This may be regarded as a parallel-ruler form of dislocation of the figure produced by making the portion to the right of the diagonal of larger asterisks revolve about that diagonal until it coincides with the portion to the left of the diagonal; the graph thus formed (merely as a matter of convenience to the eye) may be then made to revolve about an axis perpendicular to the plane, so as to bring the diagonal out of its oblique into the more usual horizontal position. All this trouble of description might have been saved by beginning not with a bent graph but with a graph formed with \emph{straight} lines of points written \emph{symmetrically} under each other, which is made possible by the fact of there being an \emph{odd} number of points in each line. The graph so formed then resolves itself naturally into a major and minor regular graph.}
\[\begin{matrix} \ast & \ast & \ast & \ast & \ast & \ast \\ \ast & \ast & \ast & \ast & \ast & \ast \\ \ast & \ast & \ast & \ast & \ast & \\ \ast & \ast & \ast & & & \\ \ast & \ast & \ast & & & \\ \ast & \ast & \ast & & & \end{matrix}\] \NFolio{S4}{40}If we call the lines and columns in the directions of the lines and columns of the Durfee-square appurtenant to the graph \(a_1a_2\ldots a_i\), \(\alpha_1\alpha_2\ldots\alpha_i\) [\(i\) (here 3) being the extent of the side of the square], the partition given by the rule will be
\[\begin{aligned} &a_1+\alpha_1-1,\quad a_1+\alpha_2-2,\quad a_2+\alpha_2-3,\quad a_2+\alpha_3-4,\quad a_3+\alpha_3-5, \ldots \\ &\ldots[a_{i-1}+\alpha_{i-1}-(2i-3)],\quad [a_{i-1}+\alpha_i-(2i-2)],\quad [a_i+\alpha_i-(2i-1)],\quad [a_i-i], \end{aligned}\]
and inasmuch as
\[a_1= \text{ or } >a_2= \text{ or } >a_3\ldots \text{ and } \alpha_1= \text{ or } >\alpha_2= \text{ or } >\alpha_3\ldots\]
the above series is necessarily made up of continually decreasing numbers, at all events until the last term is reached. But this term will form no exception, for the fact of \(i\) being the content of the side of the square belonging to the transverse graph \(\alpha_1\), \(\alpha_2\ldots\), \(\alpha_i\), \(\alpha_{i+1}\ldots\) implies that \(\alpha_i=\) or \(>i\), hence
\[[a_i+\alpha_i-(2i-1)]-(a_i-i)=\alpha_i-i+1>0.\]

In the above example the side of the square \emph{nucleus} in the original total graph was supposed to be the same for the major and minor graphs of which it is composed. If we suppose that graph to contain only \(i\) nodes in the \(i\)th line, then the side of the square to the minor graph which it contains will be \(i-1\), and the number of parts given by the angular readings of the two graphs combined will be \(2i-1\) instead of \(2i\), as for example if the 3rd line in the graph above written be 3 instead of 5, the resulting partition will be 11 10 9 8 2\Sic{17}, but we may, if we please, regard this as 11 10 9 8 2\Sic{18} 0 and the last term will then still be \(a_i-i\), and the general expression will remain unchanged from what it was before.

Next I proceed to the converse of what has been established, namely, that every \(U\) may be transformed by the rule into a \(V\), and shall show that any \(V\) may be derived from some one (and only one) \(U\).

Whether the number of effective parts in the given \(V\) be odd or even, we may always suppose it to be even by supplying a zero part if necessary, and may call the parts \(l_1\), \(\lambda_1\), \(l_2\), \(\lambda_2\ldots\), \(l_i\), \(\lambda_i\). Suppose that it is capable of being derived from a certain \(U\): form with the parts of \(U\) a graph expressed in the usual way by equilateral bends or elbows, then the side of the square appurtenant to the regular graph formed by the major half of this, say \(G\), must have for content the given number \(i\).

\NFolio{S4}{41}Let \(a_1\), \(a_2\ldots a_i\), \(\alpha_1\), \(\alpha_2\ldots\alpha_i\) be the contents of the first \(i\) rows and first \(i\) columns respectively of \(G\), then the equations to be satisfied are
\[\begin{aligned} &a_1+\alpha_1-1=l_1,\quad a_2+\alpha_2-3=l_2,\quad a_3+\alpha_3-5=l_3\ldots,\quad a_i+\alpha_i-(2i-1)=l_i, \\ &a_1+\alpha_2-2=\lambda_1,\quad a_2+\alpha_3-4=\lambda_2,\quad a_3+\alpha_4-6=\lambda_3\ldots,\quad a_i-i=\lambda_i. \end{aligned}\]
Hence
\[\begin{aligned} &a_1-a_2=\lambda_1-l_2-1\quad a_2-a_3=\lambda_2-l_3-1\ldots \\ &\quad a_{i-1}-a_i=\lambda_{i-1}-l_i-1\quad a_i=\lambda_i+i, \\ &\alpha_1-\alpha_2=l_1-\lambda_1-1\quad \alpha_2-\alpha_3=l_2-\lambda_2-1\ldots \\ &\quad \alpha_{i-1}-\alpha_i=l_{i-1}-\lambda_{i-1}-1\quad \alpha_i=l_i-\lambda_i+i-1, \end{aligned}\]
and for all values of \(\theta\),
\[l_{\theta}>\lambda_{\theta}>l_{\theta+1}.\]

Hence \(a_1\), \(a_2\ldots a_i\) are all positive, and \(\alpha_1\), \(\alpha_2\ldots\alpha_i\) are all at least equal to \(i\). There will therefore be one and only one graph \(G\) satisfying the required conditions, namely a graph the contents of whose lines are
\[a_1, a_2, \ldots a_i,\quad A_1, A_2, \ldots A_{\alpha_i}-i\Sic{19}\]
[where \(A_1\), \(A_2\), \(\ldots A_{\alpha_i}-i\Sic{20}\) is the conjugate partition to \(\alpha_1-i\), \(\alpha_2-i\), \(\ldots\alpha_i-i\)]; the partition \(U\) will be found by subtracting unity from the doubles of each of those parts. Thus then it has been shown that every \(U\) will give rise to some one \(V\), and every \(V\) be derived from a determinate \(U\); hence there must exist a one-to-one correspondence between the \(U\) and \(V\) systems. In a certain sense it is a work of supererogation to show that there is a \(U\) corresponding to each \(V\); it would have been sufficient to infer from the linear form of the equations that there could not be more than one \(U\) transformable into a \(V\); for each \(U\) being associated with a distinct \(V\) it would follow that there could be no \(V\)'s not associated with a \(U\), since otherwise there would be more \(V\)'s than \(U\)'s, which we know \emph{aliunde} is impossible.

As an example of what precedes let the partible number be 12. The \(U\) system computed exhaustively will be
\[\begin{aligned} &11.1\quad 9.3\quad 9.1^3\quad 7.5\quad 7.3.1^2\quad 7.1^5\quad 5^2.1^2\quad 5.3.1^4 \\ &\quad 5.3^2.1\quad 5.1^7\quad 3^4\quad 3^3.1^3\quad 3^2.1^6\quad 3.1^9\quad 1^{12} \end{aligned}\]

Underneath of these partitions I will write the major component graph, and underneath this again the corresponding \(V\); we shall thus have the table
\[\left\{\begin{array}{cccccc} 11.1 & 9.3 & 9.1^3 & 7.5 & 7.3.1^2 & 7.1^5 \\ \begin{matrix} \ast & \ast & \ast & \ast & \ast & \ast \\ \ast & & & & & \\ & & & & & \\ & & & & & \\ & & & & & \\ & & & & & \end{matrix} & \begin{matrix} \ast & \ast & \ast & \ast & \ast \\ \ast & \ast & & & \\ & & & & \\ & & & & \\ & & & & \\ & & & & \end{matrix} & \begin{matrix} \ast & \ast & \ast & \ast & \ast \\ \ast & & & & \\ \ast & & & & \\ \ast & & & & \\ & & & & \\ & & & & \end{matrix} & \begin{matrix} \ast & \ast & \ast & \ast \\ \ast & \ast & \ast & \\ & & & \\ & & & \\ & & & \\ & & & \end{matrix} & \begin{matrix} \ast & \ast & \ast & \ast \\ \ast & \ast & & \\ \ast & & & \\ \ast & & & \\ & & & \\ & & & \end{matrix} & \begin{matrix} \ast & \ast & \ast & \ast \\ \ast & & & \\ \ast & & & \\ \ast & & & \\ \ast & & & \\ \ast & & & \end{matrix} \\ 7.5 & 6.5.1 & 8.4 & 5.4.2.1 & 7.4.1 & 9.3 \end{array}\right.\]
\NFolio{S4}{42}\[\left\{\begin{array}{ccccccccc} 5^2.1^2 & 5.3.1^4 & 5.3^2.1 & 5.1^7 & 3^4 & 3^3.1^3 & 3^2.1^6 & 3.1^9 & 1^{12} \\ \begin{matrix} \ast & \ast & \ast \\ \ast & \ast & \ast \\ \ast & & \\ \ast & & \\ & & \\ & & \end{matrix} & \begin{matrix} \ast & \ast & \ast \\ \ast & \ast & \\ \ast & & \\ \ast & & \\ \ast & & \\ \ast & & \end{matrix} & \begin{matrix} \ast & \ast & \ast \\ \ast & \ast & \\ \ast & \ast & \\ \ast & & \\ & & \\ & & \end{matrix} & \begin{matrix} \ast & \ast & \ast \\ (\ast)^7 & & \\ & & \\ & & \\ & & \\ & & \end{matrix} & \begin{matrix} \ast & \ast \\ \ast & \ast \\ \ast & \ast \\ \ast & \ast \\ & \\ & \end{matrix} & \begin{matrix} \ast & \ast \\ \ast & \ast \\ \ast & \ast \\ (\ast)^3 & \\ & \\ & \end{matrix} & \begin{matrix} \ast & \ast \\ \ast & \ast \\ (\ast)^6 & \\ & \\ & \\ & \end{matrix} & \begin{matrix} \ast & \ast \\ (\ast)^9 & \\ & \\ & \\ & \\ & \end{matrix} & \begin{matrix} (\ast)^{12} \\ \\ \\ \\ \\ \\ \end{matrix} \\ 6.3.2.1 & 8.3.1 & 6.4.2 & 10.2 & 5.4.3 & 7.3.2 & 9.2.1 & 11.1 & 12 \end{array}\right.\]

Thus we obtain for the \(V\) system:
\[\begin{aligned} &7.5\quad 6.5.1\quad 8.4\quad 5.4.2.1\quad 7.4.1\quad 9.3\quad 6.3.2.1\quad 8.3.1 \\ &\quad 6.4.2\quad 10.2\quad 5.4.3\quad 7.3.2\quad 9.2.1\quad 11.1\quad 12 \end{aligned}\]
which are all the ways in which 12 can be broken up into unequal parts\Fn{In Note D, \emph{Interact}, Part 2, I show how this transformation can be accomplished by the continual doubling of a string on itself.}.

The \(U\)'s corresponding to those given by the arithmetical method of effecting correspondence would be:
\[\begin{aligned} &7.5\quad 1.3^2.5\quad 1^{12}\quad 1^7.5\quad 1^5.7\quad 3.9\quad 1^3.3^3\quad 1^9.3\quad 1^6.3^2 \\ &\quad 1^2.5^2\quad 3.1^4.5\quad 1^2.3.7\quad 1^3.3^3\Sic{21}\quad 11.1\quad 3^4 \end{aligned}\]
instead of
\[\begin{aligned} &11.1\quad 9.3\quad 9.1^3\quad 7.5\quad 7.3.1^2\quad 7.1^5\quad 5^2.1^2\quad 5.3.1^4 \\ &\quad 5.3^2.1\quad 5.1^7\quad 3^4\quad 3^3.1^3\quad 3^2.1^6\quad 3.1^9\quad 1^{12} \end{aligned}\]
so that there is absolutely not a single pair the same in the two methods of conjugation.

(45) The object, however, of instituting the graphical correspondence is not to exhibit this variation, however interesting to contemplate, but to find a correspondence between the two systems which shall resolve itself into correspondences between the classes into which each may be subdivided.

Thus we may call \(U_i\) that class of \(U\)'s in which there are \(i\) distinct odd numbers, and \(V_i\) that class of \(V\)'s in which there are \(i\) sequences with a gap between each two successive ones: the theorem now to be established is that the \(V\) corresponding to any \(U_i\) is a \(V_i\), so that class corresponds with class, and as a corollary, that the number of ways in which \(n\) can be made up by a series of ascending numbers constituting \(i\) distinct sequences is the same as the number of ways in which it can be composed with any \(i\) distinct odd numbers each occurring any number of times. This part of the investigation which I will presently enter upon is purely graphical. A few remarks and illustrations may usefully precede.

In the example above worked out it will be observed that there are three classes of \(U\)'s, namely,
\[\begin{aligned} &1^{12}\quad 3^4:\quad 11.1\quad 9.3\quad 9.1^3\quad 7.5\quad 7.1^5\quad 5^2.1^2\Sic{22} \\ &\quad 3^3.1^3\quad 3^2.1^6\quad 3.1^9:\quad 7.3.1^2\quad 5.3.1^4\quad 5.3^2.1 \end{aligned}\] \NFolio{S4}{43}and three classes of \(V\)'s agreeing with those above in the number of partitions in each, namely,
\[\begin{aligned} &12\quad 3.4.5:\quad 11.1\quad 9.3\quad 10.2\quad 8.4\quad 7.5\quad 9.2.1 \\ &\quad 7.3.2\quad 6.5.1\quad 5.4.2.1\Sic{23}:\quad 8.3.1\quad 7.4.1\quad 6.4.2. \end{aligned}\]

So again for \(n=16\) there will be found to be eleven partitions into odd parts of the third class, which, with their quasi-graphs and corresponding partitions into unequal parts are exhibited below:
\[\begin{array}{ccccc} 11.3.1^2 & 9.5.1^2 & 9.3^2.1 & 9.3.1^4 & 7.5.1^4 \\ \begin{matrix} \ast & \ast & \ast & \ast & \ast & \ast \\ \ast & \ast & & & & \\ (\ast)^2 & & & & & \\ & & & & & \end{matrix} & \begin{matrix} \ast & \ast & \ast & \ast & \ast \\ \ast & \ast & \ast & & \\ (\ast)^2 & & & & \\ & & & & \end{matrix} & \begin{matrix} \ast & \ast & \ast & \ast & \ast \\ \ast & \ast & & & \\ \ast & \ast & & & \\ \ast & & & & \end{matrix} & \begin{matrix} \ast & \ast & \ast & \ast & \ast \\ \ast & \ast & & & \\ (\ast)^4 & & & & \\ & & & & \end{matrix} & \begin{matrix} \ast & \ast & \ast & \ast \\ \ast & \ast & \ast & \\ (\ast)^4 & & & \\ & & & \end{matrix} \\ 9.6.1 & 8.5.2.1 & 8.6.2 & 10.5.1 & 9.4.2.1 \end{array}\]
\[\begin{array}{cccccc} 7.3.1^6 & 7.3^2.1^3 & 5^2.3.1^3 & 5.3^3.1^2 & 5.3^2.1^5 & 5.3.1^8 \\ \begin{matrix} \ast & \ast & \ast & \ast \\ \ast & \ast & & \\ (\ast)^6 & & & \\ & & & \\ & & & \end{matrix} & \begin{matrix} \ast & \ast & \ast & \ast \\ \ast & \ast & & \\ \ast & \ast & & \\ (\ast)^3 & & & \\ & & & \end{matrix} & \begin{matrix} \ast & \ast & \ast \\ \ast & \ast & \ast \\ \ast & \ast & \\ (\ast)^3 & & \\ & & \end{matrix} & \begin{matrix} \ast & \ast & \ast \\ \ast & \ast & \\ \ast & \ast & \\ \ast & \ast & \\ (\ast)^2 & & \end{matrix} & \begin{matrix} \ast & \ast & \ast \\ \ast & \ast & \\ \ast & \ast & \\ (\ast)^5 & & \\ & & \end{matrix} & \begin{matrix} \ast & \ast & \ast \\ \ast & \ast & \\ (\ast)^8 & & \\ & & \\ & & \end{matrix} \\ 11.4.1 & 9.5.2 & 8.4.3.1 & 8.5.3 & 10.4.2 & 12.3.1 \end{array}\]

The transformed partitions above written are all of them of the third class (that is consist of three distinct sequences) and comprise all that exist of that class. 16 will correspond to \(1^{16}\) and \(1.3.5.7\) to itself. All the other partitions of each of the two systems will be of the second class, and will necessarily have a one-to-one graphical correspondence inasmuch as the entire systems have been proved to have such correspondence.

It is worthy of preliminary remark that the association of the first classes of \(U\)'s and \(V\)'s given in the previous section will be identical with the association furnished by the graphical method---but whereas in converting \(V\) into \(U\) by the antecedent process, the two cases of the sequence being of an odd or even order had to be separately considered, the graphical method is uniform in its operation.

Thus 9 8 7 6 a sequence of an even order will be given graphically by
\[\begin{matrix} \ast & \ast & \ast & \ast & \ast & \ast & \ast & \ast \\ \ast & \ast & \ast & \ast & \ast & \ast & \ast & \ast \end{matrix}\]
corresponding to \(15^2\), and 9 8 7 6 5 a sequence of an odd order will be given graphically by
\[\begin{matrix} \ast & \ast & \ast \\ \ast & \ast & \ast \\ \ast & \ast & \ast \\ \ast & \ast & \ast \\ \ast & \ast & \ast \\ \ast & \ast & \ast \\ \ast & \ast & \ast \end{matrix}\] \NFolio{S4}{44}corresponding to \(5^7\), whereas it will be observed that \(15^2=(9+6)^{\frac{4}{2}}\) and \(5^7=5^{\frac{9+5}{2}}\).

It may be noticed that when the major component is an oblate rectangle it gives rise to a sequence of an even order, and when a quadrate or prolate rectangle to one of an odd order.

I subjoin an example of the algorithm by means of which a given \(V\) can be transformed into its corresponding \(U\), taking as a first example \(V=\) 10 9 8 5 4 1.

The process of finding \(U\) is exhibited below:
\[\begin{array}{ccccc} 3 & 3 & 5 & 5 & (9) \\ 2 & 2 & 3 & 3 & (8) \\ & 4 & 4 & 2 & (7) \\ & 1 & 3 & 3 & (6) \\ \hline & 10 & 8 & 4 & (1) \\ & 9 & 5 & 1 & (2) \\ \hline & 1 & 1 & 1 & (3) \\ & 4 & 4 & 4 & (4) \\ & 7 & 7 & 7 & (5) \end{array}\]
\(3^2.5^2.7^3\) will be the \(U\) required.

As a second example let \(V=\) 12 10 9 8 5 4 1; the algorithm will be as shown below:
\[\begin{array}{ccccc} & & & 1 & (9) \\ & & & 1 & (8) \\ 1 & 0 & 0 & 0 & (7) \\ 2 & 1 & 1 & 1 & (6) \\ \hline 12 & 9 & 5 & 1 & (1) \\ 10 & 8 & 4 & 0 & (2) \\ \hline 1 & 3 & 3 & 0 & (3) \\ 8 & 8 & 6 & 4 & (4) \\ 15 & 15 & 11 & 7 & (5) \end{array}\]
1 7 11 15 15 will be the \(U\) required. Lines (1) and (2) are the parts of the given \(V\) written alternately in the upper and lower line; lines (3) and (6) are obtained by oblique and direct subtraction performed between (1) and (2); line (4) is obtained from (3) by adding the number of terms in (1) to the last term in (3) which gives the last term in (4) and then adding in successively the other terms in (3) each diminished by one unit; (7) is derived from (6) by diminishing each term in the latter by a unit and taking the continued sum of the terms thus diminished; (8) is found by the usual \NFolio{S4}{45}rule of “calling”\Fn{I borrow this term from the vernacular of the American Stock Exchange.} from its conjugate (7); and finally (5) and (9) are obtained by subtracting a unit from the doubles of the several terms in (4) and (8).

It thus becomes apparent that the passage back from a \(V\) to a \(U\) is a much more complicated operation than that of making the passage from a \(U\) to a \(V\), so much more so that it would seemingly have been labour in vain to have attacked the problem of transformation by beginning from the \(V\) end.

(46) I now proceed to the main business, which is to show that any \(U\) containing \(i\) distinct odd numbers will, by the method described, be graphically converted into a \(V\) containing \(i\) distinct sequences.

Let \(G\) be any regular graph; \(H\) what \(G\) becomes when the first column of \(G\) is removed; \(a\), \(b\), \(c\), \(d\ldots\) the contents of the angles of \(G\), \(H\) taken in succession.

Also let \(i\) be the number of lines of unequal content in \(G\), \(j\) the number of distinct sequences in \(a\), \(b\), \(c\), \(d\), \(e\), \(\ldots\).

The two first lines of \(G\), say \(L\), \(L'\), and also the two first columns, say \(K\), \(K'\), may be equal or unequal\Fn{For brevity I use line and column to signify the extent of (that is, the number of nodes in) either.}.
\[\begin{aligned} &\text{If } L=L' \text{ and } K=K', a-1=b, b-1=c. \\ &\text{If } L=L' \text{ and } K>K', a-1=b, b-1>c. \\ &\text{If } L>L' \text{ and } K=K', a-1>b, b-1=c. \\ &\text{If } L>L' \text{ and } K>K', a-1>b, b-1>c. \end{aligned}\]

Let \(G'\), \(H'\) represent what \(G\), \(H\) become on removing the first bend, that is the first line and the first column, and let \(i'\), \(j'\) be the values of \(i\), \(j\) for \(G'\), \(H'\), so that \(j'\) is the number of sequences in \(c\), \(d\), \(e\ldots\).

It is obvious from what precedes that in the four cases considered \(j'=j\), \(j'=j-1\), \(j'=j-1\), \(j'=j-2\) respectively. But in these four cases \(i'=i\), \(i'=i-1\), \(i'=i-1\), \(i'=i-2\) respectively.

Hence on each supposition \(i-j=i'-j'\), and continuing the process by removing each bend in succession, \(i-j\) must for any number of bends have the same values as it has for \emph{one} bend; but in that case if \(h\) and \(k\) are the contents of the line and column of the bend, the reading of the corresponding \(G\), \(G'\Sic{24}\) will be \(h+k-1\), \(h-1\), so that for that case \(j\) will be 1 or 2 according as \(h\) and \(k\) are not or are both greater than 1, that is according as \(i\) is 1 or 2\Fn{The final graph after denudation pushed as far as it will go must be either a single bend, a column, a line or a single node. In the first case \(i=2\), \(j=2\), in each of the remaining three cases \(i=1\), \(j=1\).}.

\NFolio{S4}{46}Hence \(i-j\) is always equal to zero, consequently a \(U\) of the \(i\)th class will be transformed by the graphical process into a \(V\) of the \(i\)th class, as was to be proved.

(47) I have previously noticed that the simplest case of \(i=j=1\) leads to the formula
\[\frac{q}{1-q}+\frac{q^3}{1-q^3}+\frac{q^5}{1-q^5}+\frac{q^7}{1-q^7}+\ldots=\frac{q}{1-q}+\frac{q^3}{1-q^2}+\frac{q^6}{1-q^3}+\frac{q^{10}}{1-q^4}+\ldots,\]
which is a sort of pendant to Jacobi's formula
\[\frac{q}{1+q}-\frac{q^3}{1+q^3}+\frac{q^5}{1+q^5}-\frac{q^7}{1+q^7}+\ldots=\frac{q}{1+q}-\frac{q^3}{1+q^2}+\frac{q^6}{1+q^3}-\frac{q^{10}}{1+q^4}+\ldots\FnM{en42}.\]\FnT{en42}{My formula is what Jacobi's becomes when every middle \emph{minus} sign in it is changed into \emph{plus} and every inferior \emph{plus} sign into \emph{minus}.}

These formulae may be derived from one another or both obtained simultaneously as follows: From addition of the left-hand sides of the two equations there results the double of
\[\frac{q}{1-q^2}+\frac{q^6}{1-q^6}+\frac{q^5}{1-q^{10}}+\frac{q^{14}}{1-q^{14}}+\ldots\text{ or of }\sum_{i=1}^{i=\infty}\left(\frac{q^{4i-3}}{1-q^{8i-6}}+\frac{q^{8i-2}}{1-q^{8i-2}}\right),\]
and from addition of the right-hand sides of the same there results the double of
\[\frac{q}{1-q^2}+\frac{q^5}{1-q^4}+\frac{q^6}{1-q^6}+\frac{q^{14}}{1-q^8}+\ldots\text{ or of }\sum_{i=1}^{i=\infty}\left(\frac{q^{i(2i-1)}}{1-q^{4i-2}}+\frac{q^{i(2i+3)}}{1-q^{4i}}\right).\]
Consequently in order by the operation of addition of the two equations to deduce one from the other we must be able to show that these expressions are identical: observing then that \(4i-3\) and \(8i-2\) are odd and even respectively for all values of \(i\), but \(i(2i-1)\) and \(i(2i+3)\) odd or even, according as for \(i\), \(2i-1\) or \(2i\) be written, it has to be shown that
\[\sum_1^\infty\frac{q^{4i-3}}{1-q^{8i-6}}=\sum_1^\infty\left(\frac{q^{2i-1.4i-3}}{1-q^{8i-6}}+\frac{q^{2i-1.4i+1}}{1-q^{8i-4}}\right)\tag{A}\]
and
\[\sum_1^\infty\frac{q^{8i-2}}{1-q^{8i-2}}=\sum_1^\infty\left(\frac{q^{i(8i-2)}}{1-q^{8i-2}}+\frac{q^{i(8i+6)}}{1-q^{8i}}\right).\tag{B}\]
(\(A\)) is equivalent to
\[\sum_1^\infty q^{4i-3}\frac{1-q^{i-1.8i-6}}{1-q^{8i-6}}=\sum_1^\infty\frac{q^{2i-1.4i+1}}{1-q^{8i-4}}\]
or
\[\sum_1^\infty q^{4i+1}\frac{1-q^{i(8i+2)}}{1-q^{8i+2}}=\sum_1^\infty\frac{q^{2i-1.4i+1}}{1-q^{8i-4}}.\]

Hence if \(i\) signify any number from 1 to \(\infty\) and \(k\) signify any number from 0 to \(i-1\), it has to be shown that \((4i+1)(2k+1)\) contains the same integers and each taken the same number of times as \((2m-1)(4m+1+4n)\), where \(m\) is any number from 1 to \(\infty\) and \(n\) is any number from 0 to \(\infty\). But the \((4i+1)(2k+1)\) is the same as \((2k+1)\{4(k+l+1)+1\}\) where \(k\) and \(l\) \NFolio{S4}{47}each extend from 0 to \(\infty\), and the \((2m-1)(4m+4n+1)\) is the same as \((2m+1)\{4(m+n+1)+1\}\) where \(m\) and \(n\) each extend from 0 to \(\infty\), and the two latter expressions on writing \(k=m\), \(l=n\) become identical.

Again (\(B\)) is equivalent to
\[\sum_1^\infty q^{8i-2}\frac{1-q^{i-1.8i-2}}{1-q^{8i-2}}=\sum_1^\infty\frac{q^{i(8i+6)}}{1-q^{8i}}.\]
Hence we have to show that \((8i-2)(1+j)\) when \(i=2, 3, \ldots \infty\) and \(j=0,\penalty300  1,\penalty300  2,\penalty300  \ldots,\penalty300  (i-2)\), or say \((8i+6)(1+j)\), where \(i=1, 2, \ldots \infty\) and \(j=0,\penalty300  1,\penalty300  2,\penalty300  \ldots (i-1)\) is identical with \(l(8l+6+8m)\), where \(l=1, 2, \ldots \infty\) and \(m=0,\penalty300  1,\penalty300  2,\penalty300  \ldots \infty\); the former of these is identical with
\[(1+j)\{8(j+k+1)+6\},\]
where \(j=0, 1, \ldots \infty\); \(k=0, 1, \ldots \infty\), and the latter is identical with
\[(1+l)\{8(l+m+1)+6\},\]
where \(l=0, 1, \ldots \infty\); \(m=0, 1, \ldots \infty\), consequently the two expressions are coextensive, which proves (\(B\)), and (\(A\)) has been already proved. Hence we see that either of the two original equations can be deduced from the other from the fact that their sum leads to an identity.

In like manner subtraction performed between the two allied equations leads to the fissiparous equation
\[\sum_0^\infty\left\{\frac{x^{8i+2}}{1-x^{8i+2}}+\frac{x^{4i+3}}{1-x^{8i+6}}\right\}=\sum_0^\infty\left\{\frac{x^{(i+2)(2i+1)}}{1-x^{4i+2}}+\frac{x^{i+1.2i+3}}{1-x^{4i+4}}\right\},\]
which gives birth to the pair
\[\sum_0^\infty\frac{x^{4i+3}}{1-x^{8i+6}}=\sum_0^\infty\left\{\frac{x^{2i+3.4i+3}}{1-x^{8i+6}}+\frac{x^{2i+1.4i+3}}{1-x^{8i+4}}\right\}\tag{C}\]
and
\[\sum_0^\infty\frac{x^{8i+2}}{1-x^{8i+2}}=\sum_0^\infty\left\{\frac{x^{2i+2.4i+1}}{1-x^{8i+2}}+\frac{x^{2i+2.4i+5}}{1-x^{8i+8}}\right\}.\tag{D}\]
(\(C\)) is equivalent to
\[\sum_0^\infty\frac{x^{4i+3}(1-x^{i+1.8i+6})}{1-x^{8i+6}}=\sum_0^\infty\frac{x^{2i+1.4i+3}}{1-x^{8i+4}},\]
which is an identity by virtue of the equivalence of
\[(4i+3)[1+2\{j<(i+1)\}]\text{ that is }(4j+4k+3)(1+2j)\text{ to }(2\lambda+1)(4\lambda+3+4\mu)\]
where \(j\), \(k\), \(\lambda\), \(\mu\) each extend from zero to infinity, and (\(D\)) is equivalent to
\[\sum_0^\infty\frac{x^{8i+2}(1-x^{i(8i+2)})}{1-x^{8i+2}}=\sum_0^\infty\frac{x^{2i+2.4i+5}}{1-x^{8i+8}},\]
which is an identity by virtue of the equivalence of
\[(8i+2)\{1+(j<i)\}\text{ that is }\{8(j+k+1)+2\}(1+j)\text{ to }(2\lambda+2)(4\lambda+5+4\mu),\]
each symbol \(j\), \(k\), \(\mu\) having as before the same range, namely from zero to infinity. Thus then the difference of the two allied equations (as previously their sum) is reduced to an identity which establishes the validity of each of them.

\NFolio{S4}{48}\Head{\textsc{Interact, Part 2.}}
\Center{With notes of many a wandering bout,}
\Center{Of linkèd sweetness long drawn out.}
\Right{\emph{L'Allegro.}}
(48) D. \emph{Transformation of Partitions by the Cord Rule.}---The figures below are designed to show how it is possible by means of the continuous doubling of a string upon itself to pass from an arrangement of groups of repetitions of \(r\) distinct odd integers to the corresponding one with like sum, made up of \(r\) distinct sequences. Each of the two figures duplicated by rotation about its upper horizontal boundary of nodes through two right angles will represent an arrangement of repeated odd numbers, the parts being represented by the contents of the \emph{vertical} lines in the figures so duplicated.

\FigLine{\Fig{S4_048a}{Fig. 1.}\hfil\hfil\Fig{S4_048b}{Fig. 2.}}
The first duplicated figure represents the arrangement 33, \(29^2\), 23, 21, \(9^3\), 7, \(5^2\), 3, 1 whose sum is 183; its correspondent will be the contents of the lengths of \Fn{A line containing \(i\) units of length represents \((i+1)\) nodes.} \(ABC\), \(CDE\), \(EFG\), \(GHK\), \(KLM\), \(MNO\), \(OPQ\), \(QRS\), \(STU\), \(UV\), namely the arrangement 29, 27, 24 (22, 21,), 18, 14, 12, 10, 6 which is the same number 183 partitioned into (ten parts but) nine sequences: the second duplicated figure represents the arrangement 25, 23, 17, 15, \(9^2\), \(7^3\), \(5^2\), \(1^2\), whose sum is 130; its correspondent is represented by the lengths of \(ABC\), \(CDE\), \(DEF\), \(FGH\), \(HKL\), \(LMN\), \(NOP\), \(PQR\), \(RST\), \(TU\), which is the same number 130 partitioned into the (nine parts but) eight sequences 25, 22 (20, 19,), 15, 12, 10, 6, 1.

\NFolio{S4}{49}(49) E. \emph{On Graphical Dissection.}---It may be not unworthy of notice that there is a sort of potential anticipation of Mr Durfee's dissection of a symmetrical graph, in a method which, whether it is generally known or not I cannot say, but is substantially identical with Dirichlet's for finding approximately \(\sum_1^n\left[\frac{n}{i}\right]\) and other such like series (a bracketed quantity being used to signify that quantity's integer part). Constructing the hyperbola \(xy=n\), drawing its ordinates to the abscissas 1, 2, 3, \(\ldots\) \(n\), and in each of them planting nodes to mark the distances 1, 2, 3, \(\ldots\) from its foot, there results a \emph{symmetrical graph} included between one branch of the curve, its two asymptotes, and lines parallel to and cutting each of them at the distance \(n\) from the original\Sic{25}. Its content will be the sum in question. The Durfee-square to it will be limited by the square whose side is \([\surd n]\), and this added to the original area gives twice over the area in which the number of nodes is \(\sum_1^{\surd n}\left[\frac{n}{i}\right]\), and consequently neglecting magnitudes of the order \(\surd n\),
\[\sum_1^n\left[\frac{n}{i}\right]=2n\sum_1^{\surd n}\frac{1}{i}-i^2\Sic{26}=n(\log n+2C-1)\]
and as a corollary
\[\sum_1^{\surd n}\Sic{27}\left\{\frac{n}{i}-\left[\frac{n}{i}\right]\right\}=n(C-2C+1)=(1-C)n,\]
where \(C\) is Euler's number \(\cdot 57721\), so that \(1-C\) for large values of \(n\) will be the average value of the fractional part of \(n\) divided by an inferior number. Furthermore a similar graph, but with \(xy=2n\) diminished by the portion contained between a branch of the new curve, one of its asymptotes and two parallel ordinates cutting that asymptote at distances \(n\) and \(2n\) from the origin (which portion obviously contains \((2n-n)\) that is \(n\) nodes) will represent \(\sum_1^n\left[\frac{2n}{i}\right]\), and consequently the sum \(\sum_1^n\left\{\left[\frac{2n}{i}\right]-2\Sigma\Sic{28}\left[\frac{n}{i}\right]\right\}\), that is (see \emph{Berl. Abhand.} 1849, p. 75) the number of times that \(\frac{n}{i}-\left[\frac{n}{i}\right]\) equals or exceeds \(\frac{1}{2}\), as \(i\) progresses from 1 to \(n\) (within the same limits of precision as previously) \(=2n(\log 2n+2C-1)-n\) less \(2n(\log n+2C-1)\), that is \(=(\log 4-1)n\), so that the probability of the fractional part of \(n\) divided by an inferior number not falling under \(\frac{1}{2}\) is \(\log 4-1\)\Fn{What precedes I recall as having been orally communicated to me many years ago by the late ever to be regretted Prof. Henry Smith, so untimely snatched away when in the very zenith of his powers, and so to say, in the hour of victory, at the moment when his intellectual eminence was just beginning to be appreciated at its true value, by the outside world. I was under the impression until lately that he was quoting literally from Dirichlet when so communicating with me, but as the geometrical presentation given in the text is not to be found in the memoir cited from the \emph{Berlin Transactions}, I infer that it originated with himself. In comparing Mertens' memoir, \emph{Crelle}, 1874, with Dirichlet's (1849), upon which it is a decided step in advance, one cannot fail to be struck with surprise that the point to which the closer drawing of the limits to the values of certain transcendental arithmetical functions achieved by the former is owing, should have escaped the notice of so profound and keen an intellect as Dirichlet's, and those who came after him in the following quarter of a century. The point I refer to is the almost self-evident fact that if in the cases under consideration \[\Sigma\phi(Fi.x)=\psi x\text{ then }\phi x=\Sigma\mu(i)\psi(Fi.x)\] where \(\mu(i)\) means 0, if \(i\) contains any repeated prime factors, but otherwise 1 or \(\bar{1}\) according as the number of prime factors in \(i\) is even or odd. Dirichlet works with a function given implicitly by an equation, Mertens with the same function expressed in a series, wherein exclusively lies the secret of his success.}.

\NFolio{S4}{50}(50) F. \emph{Mr Ely's method of finding the asymptotic value of the number of improper fractions with a very large given numerator which are nearer to the integer below than to the integer above}\Fn{It is proper to state that what follows in the text was handed in to me by Mr Ely on the morning after I had proposed to my class to think of some “common sense method” to explain the somewhat startling fact brought to light by Dirichlet, of more than three-fifths of the residues of \(n\) in regard to \(i=1,\penalty300  2,\penalty300  3,\penalty300  \ldots n\) being less than \(\frac{i}{2}\). Mr Ely's method shows at once, in a very common sense manner, why the proportion must be considerably greater than the half, inasmuch as whilst the terms in the first few harmonic ranges are approximately \(\frac{n}{1.2}\), \(\frac{n}{2.3}\), \(\frac{n}{3.4}\), etc., in number, the number of them which employed as denominators to \(n\) give fractional parts greater than \(\frac{1}{2}\), instead of being the halves of these are only \(\frac{n}{2.3}\), \(\frac{n}{3.5}\), \(\frac{n}{4.7}\), etc. The mean value in both methods to quantities of the order of \(\surd n\) \emph{inclusive}, turns out to be the same, whichever method is employed, but the margin of unascertained error by the use of Mr Ely's method (as compared with Dirichlet's) is reduced in the proportion of \(1:1+\surd 2\), that is, nearly \(2:5\).}.

“Let a number \(n\) be divided by all the numbers from 1 to \(n\); then a value is required for the number of residues which are equal to or greater than \(\frac{1}{2}\). An example will make evident a method by which we may obtain limits to the value sought. If \(n\) be 100 the residues \(=>\frac{1}{2}\) are
\[\begin{array}{ccccccccccccccccc} \text{(1)} & \frac{49}{51} & \frac{48}{52} & \frac{47}{53} & \frac{46}{54} & \frac{45}{55} & \frac{44}{56} & \frac{43}{57} & \frac{42}{58} & \frac{41}{59} & \frac{40}{60} & \frac{39}{61} & \frac{38}{62} & \frac{37}{63} & \frac{36}{64} & \frac{35}{65} & \frac{34}{66} \\ \text{(2)} & \frac{32}{34} & \frac{30}{35} & \frac{28}{36} & \frac{26}{37} & \frac{24}{38} & \frac{22}{39} & \frac{20}{40} & & & & & & & & & \\ \text{(3)} & \frac{22}{26} & \frac{19}{27} & \frac{16}{28} & & & & & & & & & & & & & \\ \text{(4)} & \frac{16}{21} & \frac{12}{22} & & & & & & & & & & & & & & \\ \text{(5)} & \frac{15}{17} & \frac{10}{18} & & & & & & & & & & & & & & \\ \text{(6)} & \frac{10}{15} & & & & & & & & & & & & & & & \\ (a) & \frac{4}{6} & \frac{4}{8} & \frac{9}{13} & & & & & & & & & & & & & \end{array}\] \NFolio{S4}{51}In which it will be observed that the residues \(=>\frac{1}{2}\) occur in batches. Let \(X\) be the whole number, and \(x_i\) the number in batch \(i\). In batch \(i\) the numerators decrease by \(i\) and the denominators increase by 1. (Those marked (\(a\)) of which the denominators are less than \(\surd 200\) are left out of account for the present.) It is evident for the general case we have approximately
\[\frac{\left[\frac{n}{i+1}\right]-ix_i}{\left[\frac{n}{i+1}\right]+x_i}=\frac{1}{2}\]
or accurately
\[x_i=\left[\frac{n}{(i+1)(2i+1)}\right]\text{ or }\left[\frac{n}{(i+1)(2i+1)}\right]+1\FnM{en43}.\text{”}\]\FnT{en43}{I find by an exact calculation that if \(R\) is the remainder of \(n\) in regard to \((i+1)(2i+1)\) and \(R=\lambda(i+1)+\mu\), where \(\lambda<2i+1\) and \(\mu<i+1\), then for \(\lambda=2\theta-1\) or \(2\theta\), \(x_i=\left[\frac{n}{(i+1)(2i+1)}\right]+1\) if \(\mu=i-1\) or \(i-2 \ldots\) or \(i-\theta\), and \(x_i=\left[\frac{n}{(i+1)(2i+1)}\right]\) for all other values of \(\mu\). Hence it follows that out of \((2i^2+3i+1)\) successive values of \(n\), \((i^2+i)\) and \((i^2+2i+1)\) will be the respective numbers of the cases for which the one or the other of these two values of \(x_i\) is employed, so that for larger values of \(i\) the chances for the two values are nearly the same, but with a slight preponderance in favour of the smaller value. See p. \EdPage{\Pp{S4-54}{54}}.}

Mr Ely is then able to show that by limiting the calculation of \(x_i\) to the values of \(i\) which do not exceed \([\surd n/2]\), so that roughly speaking the character of \(\surd 2n\) of the remainders is left undetermined (and no account taken of them in finding the value of \(X\)), and giving to \(x_i\) its approximate value \(\frac{n}{(i+1)(2i+1)}\), and then extending the series \(\frac{n}{2.3}+\frac{n}{3.5}+\frac{n}{4.7}\) beyond the \([\surd n/2]\)th term, where it ought to stop, to infinity, the errors arising from each of these three sources\Fn{The error from the first cause makes the determination of \(X\) too small by an unknown amount, that from the third cause too large by a known amount, and that from the second too large or too small (as it may happen) by an unknown amount.} and therefore their combined effect will be of the order \(\surd n\), so that the asymptotic value of \(X\) will be
\[\left(\frac{1}{2.3}+\frac{1}{3.5}+\frac{1}{4.7}+\ldots\right)n,\]
which is \((2\log 2-1)n\), with an uncertainty of the order \(\surd n\), as was to be shown.

(51) It may be seen that Mr Ely's method consists in distributing the \(n\) numbers from \(n\) to 1 into what I have elsewhere termed \emph{harmonic ranges} and determining what portions of the several ranges employed as denominators to \(n\) give fractional parts, greater or less than \(\frac{1}{2}\). It may assist in forming a more vivid idea of this kind of distribution, if the reader takes a definite case, say of \(n=121\), the first (10) harmonic ranges will then comprise \NFolio{S4}{52}all the numbers from 121 to 12 inclusive, and the remaining 111 harmonic ranges will comprise the remaining 11 numbers from 11 to 1; that is to say 11 of them will contain a single number, and the remaining 100 ranges be vacant of content.

So again if \(n=20\) the first four ranges will contain all the numbers from 20 to 5 inclusive; the 5th, 6th, 9th\Sic{29} and 20th range will consist of the sole numbers 4, 3, 2, 1, and the remaining 12 ranges will be vacant. I shall proceed to compare the precision of Mr Ely's result with that of Dirichlet's---for this purpose it will be enough to determine the asymptotic value of the uncertainty and to take no account of quantities of a lower order than \(\surd n\).

Let us then suppose that \(\surd(kn)\) ranges are preserved, and consequently \(\surd\left(\frac{n}{k}\right)\) fractions left out (\(k\) being an arbitrary constant which will eventually be determined so as to make the uncertainty a minimum).

The first cause of error necessitates a correction of which the limits are 0 and \(\surd\left(\frac{n}{k}\right)\); the second cause a correction of which the limits are \(\surd(kn)\) and \(-\surd(kn)\); and the third, namely the overreckoning of
\[\frac{n}{(j+1)(2j+1)}+\frac{n}{(j+2)(2j+3)}+\ldots\]
where \(j=\surd(kn)\), a correction of which the value is \(-\frac{n}{2j}\) or \(-\frac{1}{2}\surd\left(\frac{n}{k}\right)\).

Hence making \((\log 4-1)n=U\), the superior limit of \(X\) is
\[U+\frac{1}{2}\surd\left(\frac{n}{k}\right)+\surd(kn),\]
and the inferior limit \(U-\frac{1}{2}\surd\left(\frac{n}{k}\right)\Sic{30}\surd(kn)\). Consequently \(X=U+\rho n^{\frac{1}{2}}\) where \(\rho<\surd k+\frac{1}{2}\surd\left(\frac{1}{k}\right)\), of which the minimum value is found by making \(k=\frac{1}{2}\), so that \(\rho<\surd 2\) and the \emph{uncertainty} is \(\surd 2.n^{\frac{1}{2}}\). Adopting Mertens' asymptotic value of the \emph{uncertainty} of \(\sum_1^n\left[\frac{n}{i}\right]\), namely \(\surd n\), and using Dirichlet's formula, \(\sum_n^1\left[\frac{2n}{i}\right]-2\sum_n^1\Sic{31}\left[\frac{n}{i}\right]\), \(X\) has the same mean value as above, but the uncertainty becomes \((\surd 2+2)n^{\frac{1}{2}}\) which is nearly two and a half times as great as that given by the direct method employed by Mr Ely.

I use the word \emph{uncertainty}, it will be noticed, in a different sense from \emph{error}; the latter is objective, referring to fact, the former subjective, referring to knowledge. Both methods in the case here presented give the same mean value, and therefore the \emph{error} is the same, but the uncertainty is widely \NFolio{S4}{53}different according to the method made use of. Of two formulae referring to the same fact one might very well give the smaller error and the other the smaller uncertainty.

I have shown above that for considerable values of \(i\), the average value of \(x_i\) is \(\frac{n}{(i+1)(2i+1)}+\frac{1}{2}\); if then it may be assumed (and there seems no reason for suspecting the contrary) that for \(i=1,\penalty300  2,\penalty300  \ldots,\penalty300  \surd 2n\), the mean value of \(\frac{n}{i}-\left[\frac{n}{i}\right]\) is \(\frac{1}{2}\), \(U\) will not only be the mean value of the known limits of \(X\) but also the mean value of \(X\) itself. The value found for \(k\) shows that the most advantageous mode of employing Mr Ely's method is to make the series \(\frac{n}{2.3}+\frac{n}{3.5}+\ldots\frac{n}{(i+1)(2i+1)}+\ldots\) stop at one of the terms which is approximately equal to unity.

(52) It is not without interest to consider the exact law for the extent of a harmonic range of a given denomination, say \(i\): this it is easily seen will be always equal to \(\left[\frac{n}{i^2+i}\right]\) or \(\left[\frac{n}{i^2+i}\right]+1\).

I shall regard \(i\) as given and determine the values of \(n\) which correspond to the one or the other of the two formulae: this will depend not on the absolute value of \(n\) but on its remainder in respect to the modulus \(i^2+i\). To fix the ideas, let \(i=4\) so that \(i^2+i=20\), and let \(n\) take in successively all values from 40 to 59 inclusive.

Then corresponding to \(n\) equal to
\[\begin{array}{ccccc} 40 & 44 & 48 & 52 & 56 \\ 41 & 45 & 49 & 53 & 57 \\ 42 & 46 & 50 & 54 & 58 \\ 43 & 47 & 51 & 55 & 59 \end{array}\]
the fourth range will be
\[\begin{array}{lllll} 10, 9 & 11, 10, 9 & 12, 11, 10 & 13, 12, 11 & 14, 13, 12 \\ 10, 9 & 11, 10 & 12, 11, 10 & 13, 12, 11 & 14, 13, 12 \\ 10, 9 & 11, 10 & 12, 11 & 13, 12, 11 & 14, 13, 12 \\ 10, 9 & 11, 10 & 12, 11 & 13, 12 & 14, 13, 12 \end{array}\]
that is in half the terms of the period \(\left[\frac{n}{i^2+i}\right]\) and in the other half \(\left[\frac{n}{i^2+i}\right]+1\) gives the extent of the range.

So in general, if \(n=k(i^2+i)+\lambda i+\mu\), where \(\lambda=0,\penalty300  1,\penalty300  2,\penalty300  \ldots i\), and \(\mu\equiv 0\Sic{32},\penalty300  1,\penalty300  2,\penalty300  \ldots (i-1)\), when the remainder of \(n\) to modulus \((i^2+i)\) is of the form \NFolio{S4}{54}\(\lambda(i^2+i)\Sic{33}+\{0,\penalty300  1,\penalty300  2,\penalty300  \ldots(\lambda-1)\}\) that is in \(\frac{i^2+i}{2}\) cases the extent of the \(i\)th harmonic range to \(n\) is \(\left[\frac{n}{i^2+i}\right]+1\), and when of the form
\[\lambda(i^2+i)\Sic{34}+\{\lambda, \lambda+1, \ldots(i-1)\},\]
that is in the remaining \(\frac{i^2+i}{2}\) cases it is \(\left[\frac{n}{i^2+i}\right]\).

As the sum of the harmonic ranges to \(n\) is \(n\) itself, and
\[\frac{n}{1.2}+\frac{n}{2.3}+\ldots+\frac{n}{n(n+1)}=n-\frac{n}{n+1},\]
it follows that if we separate all the numbers from 1 to \(n\) into two classes, say \(i\)'s and \(j\)'s, \(i\) being any number for which \(n\) is of the form
\[k(i^2+i)+\lambda i+0, 1, 2, \ldots(\lambda-1),\]
and \(j\) any other number within the prescribed limits, then
\[\sum_1^n\frac{n}{t}-\sum_1^n\left[\frac{n}{t}\right]=\text{number of }i\text{'s}-\frac{n}{n+1},\]
and consequently the number of the \(i\) terms has \((1-C)n\) for its asymptotic value.

(53) In like manner the law previously stated in a footnote, p. \EdPage{\Pp{S4-51}{51}}, for giving the extent of that portion of the \(i\)th range for which \(\frac{n}{t}\) contains a fractional part not less than \(\frac{1}{2}\) may be verified. Thus let \(i=3\) then \((i+1)(2i+1)=28\), let \(n=56, 57, \ldots 83\Sic{35}\). Then for the values of \(n\)
\[\begin{array}{ccccccc} 28 & 32 & 36 & 40 & 44 & 48 & 52 \\ 29 & 33 & 37 & 41 & 45 & 49 & 53 \\ 30 & 34 & 38 & 42 & 46 & 50 & 54 \\ 31 & 35 & 39 & 43 & 47 & 51 & 55 \end{array}\]
the portion of the third range having the required character will contain the numbers
\[\begin{array}{lllllll} 8 & 9 & 10 & 11 & 12 & 13 & 14 \\ 8 & 9 & 10 & 11 & 12 & 14, 13 & 15, 14 \\ 8 & 9 & 10 & 12, 11 & 12, 11\Sic{36} & 14, 13 & 15, 14 \\ 8 & 10, 9 & 11, 10 & 12, 11 & 13, 12 & 14, 13 & 15, 14 \end{array}\]
so that there are \(2(1+2+3)\), that is \(3.4\) forms of \(n\) out of \(7.4\) for which the formula \(\left[\frac{n}{4.7}\right]+1\) has to be employed, and so in general if \(R\) is the residue of \(n\) in respect to \((i+1)(2i+1)\), there are \(i^2+i\) cases where the formula \(\left[\frac{n}{(i+1)(2i+1)}\right]+1\) and \((i+1)^2\) where the formula \(\left[\frac{n}{(i+1)(2i+1)}\right]\) has to be employed.

\NFolio{S4}{55}\Head{G. \emph{On Farey Series.}}
(54) This note is a natural sequel to and has grown out of the two which precede; it has also a collateral affinity with the subject-matter of the Acts, inasmuch as a graph affords the most simple mode of viewing and stating the fundamental property of an ordinary Farey series, and any series \emph{ejusdem generis.} For instance, let \(A\), \(B\), \(C\) be a reticulation in the form of an equilateral triangle, where \(B\) is a right angle, and \(n\) the number of nodes in the base or height of the triangle; if the hypothenuse be made to revolve in the plane of the triangle about (either end say about) \(A\), the triangle formed by joining \(A\) with any two consecutive nodes of greatest proximity to the centre of rotation traversed by the rotating line will be equal in area to the minimum triangle which has any three nodes for its apices, that is its double will be equal to unity. This law of uniform description of areas (say of \emph{equal areas in equal jerks}) is identical with the characteristic law of an ordinary Farey series which deals with terms whose number is the sum-totient \(\tau n\): but it will also hold good if the triangle be scalene instead of equilateral, which corresponds to Glaisher's extension of a Farey series, to the case where the numerator and denominator of each term has its own separate limit (\emph{Phil. Mag.} 1879), or again, when the rotation takes place about the right angle \(B\) as centre, which gives rise to a Farey series of a totally different species, defined by the inequality \(ax+by<n\), or again when the hypothenuse is replaced by the quadrant of a circle or ellipse, and in an infinite variety of other cases, as for example when the graph is contained between a branch of an equilateral hyperbola and the asymptotes, which case corresponds to the subject-matter of the theory of Dirichlet (\emph{Berl. Abhand.} 1844\Sic{37}) concerning the sum of the number of ways in which all integers up to \(n\) can be resolved into the product of two relative primes, which is the same thing as the half of the number of divisors (containing no repeated prime factors) which enter into the several integers up to \(n\), or as the entire number of solutions in relative primes of the inequality \(xy=\) or \(<n\). The law of equal description of areas (\(pq'-p'q=\pm 1\)), Mr Glaisher has shown very acutely, is an immediate inference (by an obvious induction) from the well-known fact that between a fraction and its two nearest convergents (namely the one ordinarily so called and that which is obtained by substituting \(\delta-1\) and 1 for the last partial quotient), no other fraction can be interposed whose denominator is not greater than that of the one first named.

From the areal-law obviously follows the equation \(\frac{p''}{q''}=\frac{xp'-p}{xq'-q}\) (where \(\frac{p}{q}\), \(\frac{p'}{q'}\), \(\frac{p''}{q''}\) are any three consecutive terms of the series), so that in order to construct explicitly such a series from the two first terms, all we have to do is to give to \(x\) at each step the highest value it can assume, consistent with \NFolio{S4}{56}the imposed limit or limits. Thus for example I have found by this method when the limiting inequality is \(x+y=\) or \(<15\), the series
\[\begin{aligned} & \frac{0}{1}\quad\frac{1}{15}\quad\frac{1}{14}\Sic{38}\quad\frac{1}{13}\quad\frac{1}{12}\quad\frac{1}{11}\quad\frac{1}{10}\quad\frac{1}{9}\quad\frac{1}{8}\quad\frac{1}{7}\quad\frac{1}{6}\Sic{39}\quad\frac{2}{11}\quad\frac{1}{5} \\ & \frac{2}{9}\quad\frac{1}{4}\quad\frac{3}{11}\quad\frac{2}{7}\quad\frac{3}{10}\quad\frac{1}{3}\quad\frac{4}{11}\quad\frac{3}{8}\quad\frac{2}{5}\quad\frac{3}{7}\quad\frac{4}{9}\quad\frac{1}{2}\quad\frac{1}{1}\FnM{en44} \end{aligned}\]\FnT{en44}{It is advisable for the purpose of securing generality in reasoning upon Farey series not to omit the initial and final terms \(\frac{0}{1}\), \(\frac{1}{1}\) which seem generally to have been lost sight of by previous writers on the subject Even then the series is only half complete, for after \(\frac{1}{1}\) should follow the reciprocals of the preceding terms until \(\frac{1}{0}\) is reached. Thus a complete \emph{ordinary} Farey series beginning with \(\frac{0}{1}\) and ending with \(\frac{1}{0}\) consists of two symmetrical branches with \(\frac{1}{1}\) as their point of junction, each made up of two symmetrical sub-branches meeting respectively in the terms \(\frac{1}{2}\) and \(\frac{2}{1}\), and such that the sum of a corresponding pair of fractions on the one side of \(\frac{1}{1}\) and of their reciprocals on the other side is equal to unity: whereas in the two complete branches the \emph{product} of each corresponding pair is unity.}
and the complements in respect to unity of the several terms which precede \(\frac{1}{2}\) taken in reverse order, and again for \(xy=\) or \(<15\) the series (which might be called the Dirichlet-Farey series)
\[\begin{aligned} & \frac{0}{1}\quad\frac{1}{15}\quad\frac{1}{14}\quad\frac{1}{13}\quad\frac{1}{12}\quad\frac{1}{11}\quad\frac{1}{10}\quad\frac{1}{9}\quad\frac{1}{8}\quad\frac{1}{7}\quad\frac{1}{6}\quad\frac{1}{5} \\ & \frac{1}{4}\quad\frac{2}{7}\quad\frac{1}{3}\quad\frac{2}{5}\quad\frac{1}{2}\quad\frac{3}{5}\quad\frac{2}{3}\quad\frac{3}{4}\quad\frac{1}{1}. \end{aligned}\]

In general if we agree to understand respectively by the \emph{decernent} and the \emph{secernent} to \(x\), the number of divisors without restriction, and the number of divisors restricted to contain no square number, that go into \(x\), and denote the sum-secernent and sum-decernent of \(n\) by \(Sn\) and \(Dn\) respectively, Dirichlet's mode of looking at the question leads immediately to the equation \(\sum_1^n S\frac{n}{i^2}=Dn\). Mertens' equation \(\left[Sn=\sum_1^n\mu iD\frac{n}{i^2}\right]\) obtained by a longer and somewhat more difficult process is in point of fact merely that equation \emph{reverted.} On pointing out to Mr F. Franklin this elegant passage in Dirichlet's memoir, he remarked to me to the effect that it was an example, which might admit of wide generalization, of a concept resembling that inherent in the subject-matter of the ordinary Farey series; which excellent and keen-witted observation led me to look into the subject from the point of view herein explained. The present theory diverges from the ordinary one in quite another and more natural direction (I imagine) than that pursued by M. Darboux, whose article on the subject of quasi-Farey series (\emph{Bulletin de la Société Mathématique de France}, tome \textsc{vi}.) I have not been able to obtain sight of, and can only conjecture its purport through the reference made to it in a subsequent article which I \emph{have} been able to procure in the same journal by M. Edouard Lucas.

\NFolio{S4}{57}(55) I prove the persistency of the fundamental property of ordinary Farey series for such series generalized in the manner supposed above, as follows.

Let us use \(O. F. S_i\) to denote an ordinary Farey series for which the limit is \(i\), and \(G. F. S.\) a Farey series in which, calling the numerator and denominator of any term \(x\), \(y\), \(\phi(x, y)<=i\), \(\phi(x, y)\) meaning a rational function which increases when either \(x\) or \(y\) increases. If in an \(O. F. S_i\) any two consecutive terms be \(\frac{a}{b}\), \(\frac{c}{d}\), and in an \(O. F. S_{i+1}\) \(\frac{p}{q}\) intervenes between \(\frac{a}{b}\), \(\frac{c}{d}\) we know, \(p\Sic{40}\) being greater than \(b\) and \(d\), the two nearest convergents to \(\frac{p}{q}\) must be contained in \(O. F. S_i\), and consequently must be \(\frac{a}{b}\), \(\frac{c}{d}\) themselves, so that \(p=a+c\), \(q=b+d\), and as a corollary if \(\frac{a}{b}\), \(\frac{c}{d}\) be consecutive terms in any \(O. F. S.\), and \(\frac{p}{q}\) be any one of the terms which subsequently intervene between \(\frac{a}{b}\), \(\frac{c}{d}\), we must have \(p=\) or \(>a+c\), \(q=\) or \(>b+d\). In order to fix the ideas let us suppose \(\phi(x, y)\) to represent \(x+y\), so that \(x+y<=n\).

For the values 2, 3, 4, 5, 6, 7, 8, 9 \(\ldots\) of \(n\), the \(G. F. S.\) will be
\[\begin{gathered} \frac{0}{1}\,\frac{1}{1};\quad\frac{0}{1}\,\left(\frac{1}{2}\right)\,\frac{1}{1};\quad\frac{0}{1}\,\left(\frac{1}{3}\right)\,\frac{1}{2}\,\frac{1}{1};\quad\frac{0}{1}\,\left(\frac{1}{4}\right)\,\frac{1}{3}\,\frac{1}{2}\,\left(\frac{2}{3}\right)\,\frac{1}{1};\quad\frac{0}{1}\,\left(\frac{1}{5}\right)\,\frac{1}{4}\,\frac{1}{3}\,\frac{1}{2}\,\frac{2}{3}\,\frac{1}{1}; \\ \frac{0}{1}\,\left(\frac{1}{6}\right)\,\frac{1}{5}\,\frac{1}{4}\,\frac{1}{3}\,\left(\frac{2}{5}\right)\,\frac{1}{2}\,\frac{2}{3}\,\left(\frac{3}{4}\right)\,\frac{1}{1};\quad\frac{0}{1}\,\left(\frac{1}{7}\right)\,\frac{1}{6}\,\frac{1}{5}\,\frac{1}{4}\,\frac{1}{3}\,\frac{2}{5}\,\frac{1}{2}\,\left(\frac{3}{5}\right)\,\frac{2}{3}\,\frac{3}{4}\,\frac{1}{1}; \\ \frac{0}{1}\,\left(\frac{1}{8}\right)\,\frac{1}{7}\,\frac{1}{6}\,\frac{1}{5}\,\frac{1}{4}\,\left(\frac{2}{7}\right)\,\frac{1}{3}\,\frac{2}{5}\,\frac{1}{2}\,\frac{3}{5}\,\frac{2}{3}\,\frac{3}{4}\,\left(\frac{4}{5}\right)\,\frac{1}{1};\ldots \end{gathered}\]
where the terms in parenthesis are the new terms which intervene as \(n\) increases from any value to the next following integer, and where it will be noticed that if \(\frac{p}{q}\) be any such parenthesised fraction lying between \(\frac{a}{b}\) and \(\frac{c}{d}\), \(p=a+c\) and \(q=b+d\), just as in the successive form of an \(O. F. S.\) The theorem to be proved may be made to depend on the following lemma.

If for any given value of \(n\) every two consecutive terms in a \(G. F. S.\) appear as consecutive terms in an \(O. F. S.\) for the same or any smaller value of \(n\); this will continue to be true for all superior values of \(n\).

The proof is immediate, for let \(\frac{a}{b}\), \(\frac{c}{d}\) be any two consecutive terms in the \(G. F. S_j\) which are also consecutive terms in \(O. F. S_i\) where \(i=\) or \(<j\). \NFolio{S4}{58}If a term \(\frac{p}{q}\) intervene between \(\frac{a}{b}\), \(\frac{c}{d}\) in \(G. F. S_{j+1}\), \(p=\) or \(>a+c\), \(q=\) or \(>b+d\), by virtue of the remark made. But if \(p>a+c\) and \(q>b+d\),
\[\phi(a+c, b+d)<\phi(p, q)<j\Sic{41}+1,\]
but \(\frac{a+c}{b+d}\) is intermediate in value between \(\frac{a}{b}\), \(\frac{c}{d}\), hence \(\frac{a+c}{b+d}\) must have appeared in a \(G. F. S_{j'}\), where \(j'<j\Sic{42}\), which is contrary to hypothesis.

Hence \(\frac{a}{b}\), \(\frac{p}{q}\), \(\frac{c}{d}\) will have been consecutive terms in some \(O. F. S.\), and in like manner any two consecutive terms in \(G. F. S.\) either remain consecutive in \(G. F. S_{j+1}\) or admit a new term between them which is consecutive to each of them in some \(O. F. S.\), so that the supposed relation if it holds good for \(j\) is true for all superior values of \(j\); but \(\frac{0}{1}\), \(\frac{1}{1}\) will in any of the supposed cases be a \(G. F. S.\); consequently in all these cases no two terms are consecutive in any \(G. F. S.\) which are not so in some \(O. F. S.\), and therefore the law of equal description of areas will apply to them equally as to the \(O. F. S.\), as was to be proved.

The theory may be extended to \(G. F. S.\), defined by several concurrent limiting equations. Thus for example Mr Glaisher has proved this for the case of \(x<=m\), \(y<=n\): I have not had time as yet to consider what are the restrictions to which the limiting functions may be subject, but the theorem is obviously an extremely elastic one, and the above proof suffices for all the special cases which I have enumerated\Fn{Since the above was in type I have discovered the true principle of Farey series, for which see Note H following the Exodion.}.

(56) I am indebted to Mr Ely for the following additional examples of Farey series, in the enlarged sense, which may interest some of my readers.

Ex. (1). \(x+y=\) or \(<20\)
\[\begin{gathered} \frac{1}{19}\ldots\frac{1}{9}\quad\frac{2}{17}\quad\frac{1}{8}\quad\frac{2}{15}\quad\frac{1}{7}\quad\frac{2}{13}\quad\frac{1}{6}\quad\frac{3}{17}\quad\frac{2}{11}\quad\frac{3}{16} \\ \frac{1}{5}\quad\frac{3}{14}\quad\frac{2}{9}\quad\frac{3}{13}\quad\frac{1}{4}\quad\frac{4}{15}\quad\frac{3}{11}\quad\frac{2}{7}\quad\frac{3}{10}\quad\frac{4}{13}\quad\frac{1}{3}\quad\frac{5}{14}\quad\frac{4}{11}\quad\frac{3}{8}\quad\frac{5}{13}\quad\frac{2}{5} \\ \frac{5}{12}\quad\frac{3}{7}\quad\frac{4}{9}\quad\frac{5}{11}\quad\frac{6}{13}\quad\frac{1}{2}\quad\frac{7}{13}\quad\frac{6}{11}\quad\frac{5}{9}\quad\frac{1}{7}\Sic{43}\quad\frac{7}{12}\quad\frac{3}{5}\quad\frac{5}{8}\quad\frac{7}{11}\quad\frac{2}{3}\quad\frac{7}{10}\quad\frac{5}{7} \\ \frac{8}{11}\quad\frac{3}{4}\quad\frac{7}{9}\quad\frac{4}{5}\quad\frac{9}{11}\quad\frac{5}{6}\quad\frac{6}{7}\quad\frac{7}{8}\quad\frac{8}{9}\quad\frac{9}{10}. \end{gathered}\]

Ex. (2). \(x^2+y=\) or \(<20\)
\[\frac{1}{19}\ldots\frac{1}{9}\quad\frac{1}{8}\quad\frac{2}{15}\quad\frac{1}{7}\quad\frac{2}{13}\quad\frac{1}{6}\quad\frac{2}{11}\quad\frac{1}{5}\quad\frac{2}{9}\quad\frac{1}{4}\quad\frac{3}{11}\quad\frac{2}{7}\quad\frac{3}{10}\quad\frac{1}{3}\quad\frac{3}{8}\quad\frac{2}{5}\quad\frac{3}{7}\quad\frac{1}{2}\quad\frac{2}{3}\Sic{44}\quad\frac{3}{4}.\]

\NFolio{S4}{59}Ex. (3). \(y-\surd x=\) or \(<15\)
\[\begin{gathered} \frac{1}{16}\ldots\frac{1}{8}\quad\frac{2}{15}\quad\frac{1}{7}\quad\frac{2}{13}\quad\frac{1}{6}\quad\frac{2}{11}\quad\frac{3}{16}\quad\frac{1}{5}\quad\frac{3}{14}\quad\frac{2}{9}\quad\frac{3}{13}\quad\frac{4}{17}\quad\frac{1}{4}\quad\frac{4}{15}\quad\frac{3}{11}\quad\frac{2}{7} \\ \frac{5}{17}\quad\frac{3}{10}\quad\frac{4}{13}\quad\frac{5}{17}\Sic{45}\quad\frac{1}{3}\quad\frac{6}{17}\quad\frac{5}{14}\quad\frac{4}{11}\quad\frac{3}{8}\quad\frac{5}{13}\quad\frac{2}{5}\quad\frac{7}{17}\quad\frac{5}{12}\quad\frac{3}{7}\quad\frac{7}{17}\Sic{46}\quad\frac{4}{9}\quad\frac{5}{11}\quad\frac{6}{13} \\ \frac{7}{15}\quad\frac{8}{17}\quad\frac{1}{2}\quad\frac{9}{17}\quad\frac{8}{15}\quad\frac{7}{13}\quad\frac{6}{11}\quad\frac{5}{9}\quad\frac{9}{16}\quad\frac{4}{7}\quad\frac{7}{12}\quad\frac{10}{17}\quad\frac{3}{5}\quad\frac{11}{18}\quad\frac{8}{13}\quad\frac{5}{8}\quad\frac{7}{11} \\ \frac{9}{14}\quad\frac{11}{17}\quad\frac{2}{3}\quad\frac{11}{16}\quad\frac{9}{13}\quad\frac{7}{10}\quad\frac{12}{17}\quad\frac{5}{7}\quad\frac{13}{18}\quad\frac{8}{11}\quad\frac{11}{15}\quad\frac{3}{4}\quad\frac{13}{17}\quad\frac{10}{13}\quad\frac{7}{9}\quad\frac{11}{14} \\ \frac{4}{5}\quad\frac{13}{16}\quad\frac{9}{11}\quad\frac{14}{17}\quad\frac{5}{6}\quad\frac{16}{19}\quad\frac{11}{13}\quad\frac{6}{7}\quad\frac{13}{15}\quad\frac{7}{8}\quad\frac{15}{17}\quad\frac{8}{9}\quad\frac{17}{19}\quad\frac{9}{10}\quad\frac{10}{11}\quad\frac{11}{12}\quad\frac{12}{13}\quad\frac{13}{14} \\ \frac{14}{15}\quad\frac{15}{16}\quad\frac{16}{17}\quad\frac{17}{18}\quad\frac{18}{19}\quad\frac{1}{1}. \end{gathered}\]

\Head{\textsc{Exodion.} \emph{On the Correspondence between certain Arrangements of Complex Numbers.}}
\Center{At which he wondred much and gan enquere}
\Center{What stately building durst so high extend}
\Center{Her lofty towres, unto the starry sphere.}
\Right{\emph{Faerie Queene} \textsc{i. x.} 56.}
(57) Starting from the expansion in a series of \(\Theta_1 x\), multiplying in the usual notation both sides of the equation by
\[(1-q^2)(1-q^4)(1-q^6)\ldots,\]
and intercalating the factors of this product between those of
\[(1-qz)(1-q^3z)\ldots(1-qz^{-1})(1-q^3z^{-1})\ldots\]
taken in alternate order, there results the equation
\[(1-qz^{-1})(1-qz)(1-q^2)(1-q^3z^{-1})(1-q^3z)(1-q^4)\ldots=\sum_{i=-\infty}^{i=+\infty}(-)^iq^{i^2}z^i,\]
and writing \(q^n\) in place of \(q\) and making \(z=\mp q^m\), Jacobi (\emph{Crelle}, Vol. \textsc{xxxii}. p. 166) derives the identity
\[(1\pm q^{n-m})(1\pm q^{n+m})(1-q^{2n})(1\pm q^{3n-m})(1-q^{3n+m}\Sic{47})(1-q^{4n})\ldots=\sum_{-\infty}^{+\infty}(\pm)^iq^{ni^2+mi}.\]

From this equation, using the lower sign and making \(n=\frac{3}{2}\), \(m=\frac{1}{2}\), he observes, may be deduced Euler's expression in a series for
\[(1-q)(1-q^2)(1-q^3)\ldots,\]
and using the \emph{upper} sign and making \(n=\frac{1}{2}\), \(m=\frac{1}{2}\), another known series “given by Gauss in the first volume of the \emph{Göttingen Commentaries} for the years 1808-11.”

\NFolio{S4}{60}It is not without interest, I think, to observe that by making \(n=\frac{1}{2}\), \(m=\frac{1}{2}+\epsilon\) (where \(\epsilon\) is an infinitesimal), and using the \emph{lower} sign we may immediately deduce Jacobi's own celebrated postscript (so to say) to Euler's equation, namely,
\[\begin{aligned} (1-q)^3(1-q^2)^3(1-q^3)^3\ldots &= \sum_{-\infty}^{+\infty}(-)^iq^{\frac{i^2+i}{2}+i\epsilon}\div(1-q^{-\epsilon}) \\ &= 1-3q+5q^3-7q^6\ldots, \end{aligned}\]
the general term being
\[\sum_0^\infty(-)^i\left\{(q^{\frac{i^2+i}{2}+i\epsilon}-q^{\frac{i^2+i}{2}-(i+1)\epsilon})\div\frac{1}{1-q^{-\epsilon}}\Sic{48}\right\},\]
which is
\[(-)^i(2i+1)q^{\frac{i^2+i}{2}}.\]

(58) It is obvious, that by the same right and within the same limits of legitimacy as the equation involving \(q\), \(n\), \(m\) (or if we please to say so in \(q\), \(m\)) has been derived from the equation in (\(q\), \(z\)), the equation in \(q\), \(z\) may be recovered from the equation in \(q\) and \(m\), if this latter can be shown to be true, morphologically interpreted for general values of \(m\). I shall show that regarding \(m\) and \(n\) as absolutely general symbols, such as \(\surd(-1)\) or \(\surd 2\) or \(\rho\) or the quaternion units, or any other heterogeneous or homogeneous units we please, the equation in question which I shall write under the equivalent form
\[(1\mp q^a)(1\mp q^b)(1-q^c)(1\mp q^{a+c})(1\mp q^{b+c})(1-q^{2c})\ldots=\sum_{i=-\infty}^{i=+\infty}(\mp)^iq^{\frac{i^2}{2}c+\frac{i}{2}(a-b)}\]
[where \(c=a+b\), and \(a\), \(b\) are absolutely general symbols or species of units entirely independent of one another] does hold good as a morphological identity\Fn{This theorem is less transcendental than Newton's binomial theorem when the same latitude is given to the meaning of the symbols in either case: for \((1+x)^m=1+mx+\frac{m^2-m}{2}x^2+\ldots\) does not admit of \emph{direct} interpretation when \(m\) is a general symbol. The passage from numerical proximate equality to absolute identity, prepared but not perfected nor capable of being explained by infinitesimal gradation, brings to mind the analogous transfiguration of sensibility into sensation, or of sensation into consciousness, or of consciousness into thought.}. Thus interpreted, it amounts to a theorem in complex quantities, dealing with arrangements of three sorts of elements which I shall call \(C\)'s, \(B\)'s, \(A\)'s respectively, meaning by a \(C\) any non-negative integer (that is zero or any positive integer) multiple of \(c\), by a \(B\) such multiple augmented by a single \(b\), and by an \(A\) such multiple augmented by a single \(a\).

The \(C\)'s, the \(B\)'s and the \(A\)'s in any such arrangement will be regarded as three separate series, the terms in each of which flow from left to right in descending order, that is the multiples of \(c\) which represent totally or with the exception of a single \(b\) or a single \(a\), the terms in each such series taken in severalty are to form a continually decreasing series.

\NFolio{S4}{61}The total number of elements and the number of \(C\)'s will be called the major and minor parameters respectively---the relation to the modulus 2 (that is the parity or imparity) of either one of them its character: and for brevity, the terms major and minor character will be used to signify the character of the major or minor parameter. The totality of all arrangements whatever of \(A\)'s, \(B\)'s, \(C\)'s in which \emph{no element is repeated}, will constitute the sphere of the investigation, limited only by the absence of what I term the exceptional or isolated arrangements, consisting exclusively of a series of \emph{consecutive} \(B\)'s ending in \(b\), or of consecutive \(A\)'s ending in \(a\). Within the prescribed sphere I shall prove that a process may be instituted for transforming any arrangement which shall satisfy the five following conditions:

(1) That it shall be capable of acting on every licit and unexceptional arrangement.

(2) That it shall transform it into another such arrangement.

(3) That operating once upon an arrangement, and then again upon the operate, it brings back the original arrangement.

(4) That it leaves the sum of the elements in the arrangement unaltered.

(5) That it reverses each of its two characters\Fn{It will presently be seen that all the licit and unexceptional arrangements will be divided into 3 classes and a specific operator be found for each class capable of acting on each arrangement of that class and converting it into another of the same class, and which will satisfy also the 3rd, 4th and 5th of the enumerated conditions. The total operator contemplated in the text may then be regarded as the sum of these specific ones, each of which, within its own sphere, will have to fulfil the five conditions of Catholicity, Homoeogenesis, Mutuality, Inertia and Enantiotropy (the last a word used in the school of Heraclitus to signify “the conversion of the primeval being into its opposite”). See Kant's \emph{Critique of Pure Reason} by Max Müller, Vol. \textsc{i}., p. 18.}.

From (3) it will follow that all the arrangements within the prescribed sphere are associated in pairs, and from (1\Sic{49}) that the sum of the elements in each such pair is the same. This being so, it is obvious from the fact of the parity of the total number of elements being opposite for any pair of associated arrangements, that in the development in a series of
\[(1-q^a)(1-q^b)(1-q^c)(1-q^{a+c})\ldots,\]
no term will appear in which the index of \(q\) is other than the sum of the terms in one of the exceptional (we may now call them unconjugated or unconjugable) arrangements, and from the fact of the parity of the number of the \(C\)'s being opposite in any pair, the same will be true of the development in a series of
\[(1+q^a)(1+q^b)(1-q^c)(1+q^{a+c})\ldots.\]

As regards the coefficient in this latter series of any term whose index is \NFolio{S4}{62}the sum of the elements in an unconjugate arrangement it will manifestly be the number of ways in which the same complex number can be thrown under the form of a sum of the arithmetical series
\[a, a+c, \ldots, a+(i-1)c,\]
which is
\[\frac{i^2-i}{2}c+ia,\]
that is
\[\frac{i^2}{2}c+\frac{i}{2}(a-b),\]
or of
\[b, b+c, \ldots, b+(i-1)c,\]
which is
\[\frac{i^2}{2}c-\frac{i}{2}(a-b).\]

If
\[\frac{i^2}{2}c+\frac{i}{2}(a-b)=\frac{j^2}{2}c+\frac{j}{2}(a-b),\]
then
\[\frac{i^2+i}{2}a+\frac{i^2-i}{2}b=\frac{j^2+j}{2}a+\frac{j^2-j}{2}\Sic{50},\]
which necessitates \(i=j\), and if
\[\frac{i^2}{2}c+\frac{i}{2}(a-b)=\frac{j^2}{2}c-\frac{j}{2}(a-b),\]
then
\[\frac{i^2+i}{2}a+\frac{i^2-i}{2}b=\frac{j^2-j}{2}a+\frac{j^2+j}{2}b,\]
so that
\[i^2+i-(i^2-i)=(j^2-j)-(j^2+j)\text{ or }i=-j.\]

Hence the general term is \(q^{\frac{i^2}{2}c\pm\frac{i}{2}(a-b)}\), where \(i\) is an integer stretching from zero to infinity, and in like manner, and for the same reason, the general term in the former series will be \((-)^iq^{\frac{i^2}{2}c\pm\frac{i}{2}(a-b)}\) with the like interpretation: or which is the same thing, comprising both cases in one and interpreting \(i\) to be\Sic{51} integer stretching from \(-\infty\) to \(+\infty\), the general term will be \((\mp)^iq^{\frac{i^2}{2}c+\frac{i}{2}(a-b)}\).

(59) The task before us then is to show the \emph{possibility} of instituting, by \emph{actually} instituting, a law of operation which shall satisfy the five preliminary conditions of catholicity, homoeogenesis, reciprocity, reversal of characters and conservation of sum.

The following notation will be found greatly to conduce to clearness in effecting the needful separation into classes or species. A capital letter with a point above, as \(\dot{X}\), will be used to signify the greatest value, and with a point below, as \(\underset{\cdot}{X}\), the least value of any term in a series which that letter is used to denote. \(X=0\), \(X>0\), \(X+Y=0\), \(X+Y>0\) will signify respectively that there are no \(X\)'s, that there are \(X\)'s, that there are no \(X\)'s and \NFolio{S4}{63}no \(Y\)'s, that there are either \(X\)'s or \(Y\)'s or both in any arrangement under consideration. \(B\)'s will be separated into \({}'B\) and \(B'\)'s, or as we may write it \(B={}'BB'\), where \({}'B\) is the general name for all the \(B\)'s, which beginning with the highest term \(\dot{B}\) form an arithmetical series of which \(c\) is the common difference. If there is a gap of more than one \(c\) between \(\dot{B}\) and the next lowest \(B\), \({}'B\) is of course the single term \(\dot{B}\): \(B'\) is any \(B\) which is not a \({}'B\).

So again, \(A_1\) is any \(A\) which belongs to a series of \(A\)'s forming an arithmetical series whose constant difference is \(c\) and lowest term \(a\), so that unless \(\underset{\cdot}{A}=a\), \(A_1=0\): any other \(A\) will be designated by \({}_1A\). The signs of accent and point may of course be separate or combined: thus for example \(\underset{\cdot}{C}\) will mean the smallest \(C\) in any given arrangement, \(\dot{B}\) will mean the greatest \(B\), \(\underset{\cdot}{A}\) will mean the lowest \(A\), \({}_1\underset{\cdot}{A}\) will mean the lowest of the \({}_1A\)'s and \(\dot{A}_1\) the highest of the \(A_1\)'s. Every \({}'B\) is necessarily greater than any \(B'\), and every \({}_1A\) than any \(A_1\). If \({}'\underset{\cdot}{B}-b=0\), this will indicate that all the \(B'\Sic{52}\)'s will form a consecutive series of terms (that is having a constant difference \(c\)) and ending in \(b\), so that here \(B'=0\), that is there are no \(B\)'s except those that belong to the regular arithmetical progression ending in \(b\). If \({}_1A=0\), all the \(A\)'s will form an arithmetical progression ending in \(a\). Thus we see that the arrangements belonging to the 1st terms\Sic{53} (those that I have called exceptional) will consist of two species denoted respectively by
\[{}_1A+B+C=0\text{ and }({}'\underset{\cdot}{B}-b)+A+C=0.\]
It may sometimes be found convenient to use a point to the left centre of a quantitative letter to signify that the quantity denoted is to be increased, and a point to the right centre to signify that the quantity denoted is to be diminished, by \(c\). Thus \(\dot{B}\cdot\) will mean \(\dot{B}-c\), and \(\cdot\underset{\cdot}{A}_1\) will mean \(\underset{\cdot}{A}_1+c\), the first signifying the greatest \(B\) diminished by and the second the smallest \(A_1\) increased by \(c\). When any general letter, say \(X\), is wanting as indicated by the equation \(X=0\), \(\underset{\cdot}{X}\) must be understood to mean zero. So for instance if \(A=0\), and consequently \({}_1A=0\) and \(A_1=0\), \({}_1\underset{\cdot}{A}=0\). Again, when there is a gap between the highest \(B\) and the one that follows it in any arrangement, the arithmetical progression of \({}'B\)'s reduces as above remarked to a single term and there results \({}'\dot{B}={}'\underset{\cdot}{B}\). It may be noticed also that always \({}'\dot{B}=\dot{B}\), and \(\underset{\cdot}{A}_1=\underset{\cdot}{A}\).

The arrangements which are comprised under the forms
\[\begin{aligned} (\alpha)\quad & A, A-c, A-2c, \ldots, a, \\ (\beta)\quad & B, B-c, B-2c, \ldots, b, \end{aligned}\]
may be regarded as belonging to what I shall term the first genus.

The second genus, namely that consisting of unexceptional combinations of unrepeated \(A\)'s, \(B\)'s, \(C\)'s, may then be divided into the following three species, the conditions by which they are severally distinguished being attached to each in its proper place.

\NFolio{S4}{64}1st Species. Conditions (\(\gamma\)) \({}'\underset{\cdot}{B}-b>0\),
\[\text{or }(\gamma')\quad{}'\underset{\cdot}{B}-b=0,\quad C>0,\quad\underset{\cdot}{C}-c<={}'\dot{B}-b.\]

2nd Species. (\(\delta\)) \({}'\underset{\cdot}{B}-b=0\), \(A+C>0\), \(C=0\) or \(\underset{\cdot}{C}-c>{}'\dot{B}-b\),
\[\text{or }(\delta')\quad B=0,\quad C>0,\quad A=0,\text{ or }{}_1\underset{\cdot}{A}\Sic{54}-a=>C\Sic{55}.\]

3rd Species. (\(\epsilon\)) \(B=0\), \(A>0\), \({}_1A+C>0\), \(C=0\), or \(\underset{\cdot}{C}>{}_1\underset{\cdot}{A}\Sic{56}-a\).

Where it is to be understood that the conditions set out in the same line are simultaneous conditions. Thus for example the conditions of an arrangement being of the second species are when all the conditions of the upper or else all the conditions of the lower of the two lines written under that species are fulfilled: the conditions of the upper line (be it noticed) are that \({}'\underset{\cdot}{B}\) is \(b\), and that there are either some \(A\)'s or some \(C\)'s, and that if there are some \(C\)'s, \(\underset{\cdot}{C}-c>{}'\dot{B}-b\), and of the lower line, that there are no \(B\)'s and some \(C\)'s, and that if there are \(A\)'s, \(\underset{\cdot}{A}-a=>\underset{\cdot}{C}\), and so for the interpretation of the conditions of the existence of each of the other two species.

To these (7) systems of conditions \(\alpha\), \(\beta\), \(\gamma\), \(\gamma'\), \(\delta\), \(\delta'\), \(\epsilon\) may be joined the trivial system (\(\omega\)) \(A=0\), \(B=0\), \(C=0\)\Fn{It would be perfectly logical, and indeed is necessary to regard the trivial case as belonging to the cases of exception, and then we might say that there are two genera, each containing three species, those of the first genus solitary, and those of the second, each of them comprising two sub-species, namely the sub-species subject to the action of the left-accented and that subject to the operation of the right-accented operators. The \emph{trivial} species of the first genus consists of a single individual.}; the (8) systems thus constituted will easily be seen to be mutually exclusive and between them to comprehend the entire sphere of possibility, leaving no space vacant to be occupied by any other hypothesis. I will now proceed to assign the operators \(\phi\), \(\psi\), \(\vartheta\) appropriate to the three species of the second genus.

\emph{Office of the Operator \(\phi\).} \(\phi={}'\phi+\phi'\).

When in Genus 2, Species 1, \(C=0\) or \(\underset{\cdot}{C}-c>{}'\dot{B}-{}'\underset{\cdot}{B}\), \({}'\phi\) is to be performed, meaning that for each \({}'B\), \({}'B\cdot\) is to be substituted, and the inertia kept constant by forming a new \(\underset{\cdot}{C}\) with the sum of the \(c\)'s thus abstracted. In the contrary case \(\phi'\) is to be performed, meaning that \(\underset{\cdot}{C}\) is to be resolved into simple \(c\)'s and as many of the \({}'B\)'s, commencing with \({}'\dot{B}\) and taken in regular order to be converted into \({}'\cdot B\) as are required to maintain the inertia constant, that is \(c\) is to be added to each \(B\) in succession, until all the \(c\)'s which together make up \(\underset{\cdot}{C}\) are absorbed.

\emph{Office of the Operator \(\psi\).} \(\psi={}'\psi+\psi'\).

When in Genus 2, Species 2, \(C=0\) or \(\underset{\cdot}{C}>{}'\dot{B}+\underset{\cdot}{A}\), \({}'\psi\) is to be performed, meaning that for \({}'\dot{B}\) and \(A\Sic{57}\) their sum is to be substituted, producing a \(C\) [which, on the second hypothesis, will be a new \(\underset{\cdot}{C}\)]. In the contrary case \(\psi'\) is to be performed, meaning that for \(\underset{\cdot}{C}\) is to be substituted \({}'\cdot\dot{B}\) (which will form a new \({}'\dot{B}\)) and \(\underset{\cdot}{C}-{}'\cdot\dot{B}\) which will form a new \(\underset{\cdot}{A}_1\).

\NFolio{S4}{65}\emph{Office of the Operator \(\vartheta\).} \(\vartheta={}'\vartheta+\vartheta'\).

When \(C>0\) and \(\underset{\cdot}{C}+\dot{A}_1<{}_1\underset{\cdot}{A}\), \({}'\vartheta\Sic{58}\) is to be performed, meaning that for \(\underset{\cdot}{C}\) and \(\dot{A}_1\) their sum is to be substituted, producing a new \({}_1\underset{\cdot}{A}\). In the contrary case \(\vartheta'\Sic{59}\) is to be performed, meaning that for \({}_1\underset{\cdot}{A}\), \(\cdot\dot{A}_1\) forming a new \(\dot{A}_1\) and \({}_1\underset{\cdot}{A}-\dot{A}_1\Sic{60}\) forming a new \(C\) are to be substituted.

(60) It will be seen that every species of the second genus consists of two contrary sub-species having opposite characters, and it will presently appear that any arrangement belonging to one of these sub-species under the effect of its appropriate operator passes over into the other, which operated upon in its turn by its appropriate operator becomes identical with the original one, so that any two contrary sub-species may be said to be of equal extent: in fact if the sum of the parts is supposed to be given there will be as many arrangements in any sub-species as in its opposite, for each one will be conjugated with some one of the others.

It may not be amiss to call attention here to the fact that the scheme of classification adopted is, in a certain sense, artificial. Thus, for instance, it proceeds upon an arbitrary choice between which shall be regarded as the \(A\) and which as the \(B\) series, so that by an interchange of these letters a totally different correspondence would be brought about between the arrangements of the second genus, those of the first genus remaining unaltered. Nor is there any reason for supposing that these are the only two correspondences capable of being instituted between the arrangements of the second genus---in particular there is great reason to suspect that a symmetrical mode of procedure might be adopted, remaining unaffected by the interchange between \(A\) and \(B\). As a simple example of the effect of interchange, applying the method here given, suppose \(A=0\), \(B=0\), a case belonging to the second species and that sub-species thereof to which \(\psi'\) is applicable, and imagine further that the \(C\) series is monomial. Then \(C\) will be associated according to the scheme here given with \(b\), \(C-b\), but in the correlative scheme it would be associated with \(a\), \(C-a\).

(61) I need hardly say that so highly organized a scheme, although for the sake of brevity presented in a synthetical form, has not issued from the mind of its composer in a single gush, but is the result of an analytical process of continued residuation or successive heaping of exception upon exception in a manner dictated at each point in its development by the nature of the process and the resistance, so to say, of its subject-matter. The initial step (that applicable to species \(\gamma\)) is akin to the procedure applied by Mr F. Franklin to the pentagonal-number theorem of Euler, of which I shall have more to say presently. It will facilitate the comprehension of the scheme to take as an example the particular case where \(a\) and \(b\) represent actual and real quantities, say, to fix the ideas, \(b=1\), \(a=2\). Nothing, it will \NFolio{S4}{66}be noticed, turns upon the fact of this specialization, which is adopted solely for the purpose of greater concision and to afford more ready insight into the \emph{modus operandi.}

To illustrate the classes and laws of transformation consider (with \(b=1\), \(a=2\)\Fn{No use it will be seen is made of the \emph{accidental} relation \(a=b+b\).}, \(c=a+b=3\)) all the arrangements, the sum of whose parts is 12, namely 12, \(11.1\), \(10.2\),\Sic{61} \(9.2.1\), \(8.4\), \(8.3.1\), \(7.5\), \(7.4.1\), \(7.3.2\), \(6.5.1\), \(6.4.2\),\Sic{62} \(5.4.3\), \(5.4.2.1\).

One of these, \(7.4.1\), belongs to the exceptional genus. The rest will be conjugated and fall into species in the manner shown below, where the first species means where the conditions (\(\gamma\)) or (\(\gamma'\)), the second that where (\(\delta\)) or (\(\delta'\)), and the third where the conditions (\(\epsilon\)) are satisfied. The \(C\)'s, \(B\)'s, \(A\)'s are now numbers whose residues are 0, 1 or 2 in respect to the modulus 3. For greater clearness in each arrangement, numbers belonging to the same series are kept together, the law of descent only applying in this theory to elements belonging to the same series.

Species 1. \(10.2\) \(3.7.2\); \(4.8\) \(3.1.8\); \(7.5\);\Sic{63} \(3.4.5\); \(6.4.2\) \(6.3.1.2\); \(5.7\) \(3.2.7\)\Sic{64}.

Species 2.\Sic{65} \(9.1.2\) \(9.3\); \(6.1.5\) \(4.1.5.2\);

Species 3. Caret.

Or again let the collection of arrangements be one in which the sum is 18. The partitions of 18 are 18 \(17.1\) \(16.2\) \(15.3\) \(15.2.1\) \(14.4\) \(14.3.1\) \(13.5\) \(13.4.1\) \(13.3.2\) \(12.6\) \(12.5.1\) \(12.4.2\) \(12.3.2.1\) \(11.7\) \(11.6.1\) \(11.5.2\) \(11.4.3\) \(11.4.2.1\) \(10.8\) \(10.7.1\) \(10.6.2\) \(10.5.3\) \(10.5.2.1\) \(10.4.3.1\) \(9.8.1\) \(9.7.2\) \(9.6.3\) \(9.6.2.1\) \(9.5.4\) \(9.5.3.1\) \(9.4.3.2\) \(8.7.3\) \(8.7.2.1\) \(8.6.4\) \(8.6.3.1\) \(8.5.4.1\) \(8.5.3.2\) \(8.4.3.2.1\) \(7.6.5\) \(7.6.4.1\) \(7.6.3.2\) \(7.5.4.2\) \(7.5.3.2.1\) \(6.5.4.3\) \(6.5.4.2.1\). In this case there are no exceptional arrangements.

1st Species. \(16.2\) \(3.13.2\); \(4.14\) \(3.1.14\); \(13.5\) \(3.10.5\); \(13.4.1\) \(3.10.4.1\); \(7.11\) \(3.4.11\); \(10.8\) \(3.7.8\); \(12.4.2\) \(12.3.1.2\); \(10.7.1\) \(6.7.4.1\); \(6.10.2\) \(6.3.7.2\); \(10.1.5.2\) \(3.7.1.5.2\); \(9.4.5\) \(9.3.1.5\); \(6.7.5\) \(6.3.4.5\); \(7.1.8.2\) \(3.4.1.8.2\); \(6.4.8\) \(6.3.1.8\); \(7.4.5.2\) \(6.4.1.5.2\);

2nd Species. 18 \(17.1\); \(15.3\) \(15.1.2\); \(12.6\) \(12.5.1\); \(6.1.11\) \(4.1.11.2\); \(9.1.8\) \(4.1.8.5\); \(9.7.2\) \(9.3.4.2\); \(9.6.3\) \(9.6.1.2\); \(11.5.2\) \(3.8.5.2\).

3rd Species. Caret.

If the partible number is 11, of which the partitions are 11 \(10.1\) \(9.2\) \(8.3\) \(8.2.1\) \(7.4\) \(7.3.1\) \(6.5\) \(6.4.1\) \(6.3.2\) \(5.4.2\) \(5.3.2.1\), there will be no exceptional arrangements and the pairs of unexceptional ones will be as below.

\NFolio{S4}{67}1st Species. \(10.1\) \(3.7.1\); \(7.4\) \(6.4.1\); \(4.5.2\) \(3.1.5.2\).

2nd Species. \(3.8\) \(1.8.2\).

3rd Species. 11 \(9.2\); \(6.5\) \(6.3.2\).

By interchanging \(a\) and \(b\), that is making \(a=1\), \(b=2\), the correspondence changes into the following:

1st Species. 11, \(3.8\); \(6.3.2\), \(6.5\); \(8.2.1\), \(3.5.2.1\); \(7.4\), \(6.4.1\).

2nd Species. Caret.

3rd Species. \(10.1\), \(6.4.1\); \(7.4\), \(3.7.1\).

According to Mr Franklin's process the correspondence takes a form quite distinct from either of the above, namely 11, \(10.1\); \(9.2\), \(8.2.1\); \(8.3\), \(7.3.1\); \(7.4\), \(6.4.1\); \(6.5\), \(5.4.2\); \(6.3.2\), \(5.3.2.1\), all these arrangements constituting one single species.

A careful study of the preceding examples will sufficiently explain to the reader the ground of the divisions into species with their appropriate rules of transformation, and might almost supersede the necessity of a formal proof of the operator supplying the conditions of catholicity, homoeogenesis and mutuality; from their very definition they are seen to comply with the other two essential conditions of inertia and enantiotropy.

Signifying by \(\Omega\) the total operator \(\phi+\psi+\vartheta\), it has been already remarked that \(\Omega\) will in the general case have two values which only come together when \(a=b\), or which is the same thing, each of them is 1; a special case of the special case when the complex reduces to simple numbers, namely, it is the case indicated in the well-known equation
\[(1-q)^2(1-q^3)^2(1-q^5)^2\ldots=\frac{1}{(1-q^2)(1-q^4)\ldots}\sum_{i=-\infty}^{i=\infty}\Sic{66}q^{i^2}.\]

But besides the two correspondences given by the two values of \(\Omega\), if we take the actual (no longer a diagrammatic case) \(b=2\), \(a=1\), we revert to Euler's theorem concerning the partitions of all pentagonal and non-pentagonal numbers, and can obtain by Dr Franklin's process, given in Art. (12), a totally different distribution into genera and species, namely the first genus instead of containing arrangements of the species
\[1, 4, 7, \ldots 3i-2;\quad 2, 5, 8, \ldots 3i-1\]
will, as previously shown, consist of the very different arrangements (giving the same infinite series of numbers as those for other\Sic{67} sums)
\[i, i+1, i+2, \ldots 2i-1;\quad i+1, i+2, i+3\ldots;\Sic{68} 2i.\]

The character of each arrangement in the new solution depends in part on the relation to the modulus 2 of the whole number of parts and of the number of parts which are divisible by 3, so that we may divide the conjugate arrangements \NFolio{S4}{68}into four groups\Fn{It will be seen later on that there is a division into sixteen groups analogous to the division into four groups first noticed by Prof. Cayley arising under the Franklin process.} designated respectively by \(Oo\), \(Oe\); \(Eo\), \(Ee\), using the capital letters to signify the oddness or evenness of the whole set of parts, and the small letters the same for the parts divisible by 3. There will thus be a cross classification of the arrangements of the second genus into groups over and above that into species, each species in fact consisting of four groups, which may be denoted as above, and of which \(Oo\) and \(Ee\) are one associative couple, and \(Oe\), \(Eo\) the other\Fn{The \(Oe\) and \(Eo\) conjugation has a very striking analogue in nature (as I am informed) in the existence of dissimilar hermaphrodite characters in two sorts of the wild English \emph{primrose} and the American flower \emph{Spring-beauty} or \emph{Quaker-lady}---it being the law of nature that only those of different sorts can fertilize one another. Possibly the double symbolic character of \(Oo\) and \(Ee\) will justify or suggest the inquiry whether there may not be a latent duality in the unisexual specimens of such flowers as those just mentioned, where male and female are found codomiciled with the bisexual florets. There is also, it seems, a trace of analogy to the sparsely distributed unconjugate individuals of my first genus in Darwin's “complemental males.”}.

(62) The following elegant investigation has been handed in to me by Arthur S. Hathaway, fellow and one of my hearers at the Johns Hopkins University, to which, although it does not exactly strike at the object of the constructive theory here expounded, I gladly give hospitality in these pages.

“The theorem to be proved is as follows:
\[\begin{aligned} & 1+\epsilon x^a.1+\epsilon x^{a+h}.1+\epsilon x^{a+2h}\ldots \\ \times{} & 1+\epsilon x^b.1+\epsilon x^{b+h}.1+\epsilon x^{b+2h}\ldots \\ \times{} & 1-x^h.1-x^{2h}.1-x^{3h}\ldots=\sum_{\delta=-\infty}^{\delta=+\infty}\epsilon^\delta.x^{\frac{a+b}{2}\delta^2+\frac{a-b}{2}\delta}, \end{aligned}\]
where \(\epsilon^2=1\) and \(h=a+b\), \(a\) and \(b\) being any quantities whatever.

“The general term contains, say \(i\) exponents of \(x\) selected from the first line, \(j\) from the second line, and \(k\) from the third line, namely
\[\begin{gathered} a+\alpha_0h, \ldots a+\alpha_{i-1}h, \\ b+\beta_0h, \ldots b+\beta_{j-1}h, \\ \gamma_1h, \ldots \gamma_kh, \end{gathered}\]
where \(\alpha_0\ldots\alpha_{i-1}\), \(\beta_0\ldots\beta_{j-1}\), \(\gamma_1\ldots\gamma_k\) are respectively sets of \(i\), \(j\), \(k\) unequal integers arranged in ascending order, none representing a less integer than its subscript. This term is (remembering that \(h=a+b\))
\[\epsilon^{i+j}(-)^kx^{ma+nb},\]
where
\[m=[(\alpha_0+1)+\ldots(\alpha_{i-1}+1)]+[\beta_0+\ldots\beta_{j-1}]+[\gamma_1+\ldots\gamma_k]\tag{1}\]
\[n=[\alpha_0+\ldots\alpha_{i-1}]+[(\beta_0+1)+\ldots(\beta_{j-1}+1)]+[\gamma_1+\ldots\gamma_k]\tag{2}\] \NFolio{S4}{69}In addition to these we obtain by subtraction
\[m-n=i-j\equiv i+j\text{ mod }2.\tag{3}\]
Whence (since \(\epsilon^2=1\)) \(\epsilon^{i+j}=\epsilon^{m-n}\).

“Thus all the above general terms having the same \(m\) and the same \(n\) divide themselves into positive and negative groups (corresponding to even and odd values of \(k\)), a term from one group cancelling a term from the other group. I propose to prove that the number of terms in each of these groups are equal, except when a certain relation exists between \(m\) and \(n\), namely
\[m-\frac{(m-n)(m-n+1)}{2}=0,\text{ (or }m=0\text{ if }m=n),\]
corresponding to which there is but one general term having the same \(m\) and the same \(n\) which falls into the positive group (\(k=0\)). This establishes the theorem in question, as we see by putting \(m-n=\delta\).

“It is sufficient to consider (1) in connection with (3). In the first place the first two partitions in (1) may be converted by a \((1:1)\) correspondence into an indefinite partition (bearing in mind (3)) with a decrease \((m-n>0)\) in the sum or content of the integers by \(\frac{1}{2}(m-n)(m-n+1)\), as follows: extend \(\alpha_0+1\) in a horizontal line of dots, and \emph{under} the first dot extend \(\beta_0\) in a vertical line of dots, thus forming an \emph{elbow}; in a similar manner form elbows out of \(\alpha_1+1\), \(\beta_1\) \&c. until one of the partitions is exhausted; this will be according to (3), the first or the second, according as \(m<\) or \(>n\), leaving in the inexhausted partition \(m-n\) integers; place these elbows successively one without the other, and place on top \((m-n>0)\) horizontal lines of dots corresponding to the successive unmatched integers decreased respectively by 0, 1, \(\ldots\) \((n-m-1)\) or 1, 2, \(\ldots\) \((m-n)\), according as \(m<\) or \(>n\); in either case the total decrease is \(\frac{1}{2}(m-n)(m-n+1)\). In other words, the above tri-partition of \(m\) has a \((1:1)\) correspondence with a bi-partition of
\[m-\frac{(m-n)(m-n+1)}{2},\text{ (or }m\text{ if }m=n),\]
consisting of an indefinite partition on one side and a partition of unrepeated integers on the other \((\gamma_1, \ldots\gamma_k)\). Such a bi-partition (on removing the line of demarcation) is an indefinite partition; and, conversely, every indefinite partition involving \(\theta\) different integers gives rise as follows to \((1+1)^\theta\) such bi-partitions, the number of those involving even and odd values of \(k\) being respectively the positive and negative parts of the expansion of \((1-1)^\theta\), which are equal: namely, first, the indefinite partition itself (\(k=0\)); second, the \(\theta\) bi-partitions obtained by placing each of the \(\theta\) integers successively on the \(k\) side (\(k=1\)); third, the \(\frac{1}{2}\theta(\theta-1)\) bi-partitions obtained by placing the \(\frac{1}{2}\theta(\theta-1)\) pairs of the \(\theta\) integers successively on the \(k\) side (\(k=2\)), and so on. \NFolio{S4}{70}The only exception to this equality of the number of partitions for even and odd values of \(k\) is when the partible number,
\[m-\frac{(m-n)(m-n+1)}{2}\text{ or }m,\]
is zero, for which case there is but one bi-partition \([0]+[0](k=0)\). \textsc{q.e.d.} The tri-partition of \(m\) corresponding to the celibate case reduces to the natural sequence above subtracted whose content is
\[\frac{(m-n)(m-n+1)}{2}\text{ (or }0),\]
which is the second or the first partition (according as \(m<\) or \(>n\)), the others being wanting.”

(63) The same infinitesimal method which applied to the expansion of \(\Theta_1x\) gives rise as was shown to the expression for the cubes of the successive rational binomial functions may be applied to the development of
\[(1+ax)(1+ax^2)(1+ax^3)\ldots\]
given in Art. (35), but will not lead to any new result. Making \(a=-x^{-1-\epsilon}\), where \(\epsilon\) is infinitesimal, we obtain from the general theorem
\[\begin{aligned} & (1-x^\epsilon)(1-x)(1-x^2)(1-x^3)\ldots \\ & =1-\frac{1-x^\epsilon}{1-x}x+\frac{1-x^\epsilon.1-x}{1-x.1-x^2}x^5-\frac{1-x^\epsilon.1-x.1-x^2}{1-x.1-x^2.1-x^3}x^{12}\ldots \\ & -x^\epsilon+\frac{1-x^\epsilon}{1-x}x^3-\frac{1-x^\epsilon.1-x}{1-x.1-x^2}x^9\ldots, \end{aligned}\]
or
\[\begin{aligned} (1-x)(1-x^2)(1-x^3)\ldots &= 1-\frac{x-x^3}{1-x}+\frac{x^5-x^9}{1-x^2}\ldots \\ &= 1-x(1+x)+x^5(1+x^2)\ldots, \end{aligned}\]
the same equation as results from writing \(a=-1\).

To arrive at any new result it would be necessary to have recourse to processes of differentiation; the above calculation serves, however, as a verification if any were needed of the accuracy of the theorem to which it refers.

(64) Since sending what precedes to press I have thought it would be desirable in the interest of sound logic to set out the marks or conditions of the several species of the arrangements of unrepeated \(A\), \(B\), \(C\)'s, somewhat more fully and explicitly than before. And first, I may observe that since it has been convenient to understand that when there are no \(X\) terms \(\underset{\cdot}{X}\) shall signify zero, the quantitative equation \(\underset{\cdot}{X}=0\) dispenses with the necessity of \NFolio{S4}{71}using the symbolical one \(X=0\), and in like manner \(\underset{\cdot}{X}>0\) supersedes the symbolical inequality \(X>0\), and, of course, the same remark extends to the equality or inequality \(X+Y=\) or \(>0\).

We have then for what I shall term the first, second and third species of genus 1, the conditions
\[\underset{\cdot}{C}+\underset{\cdot}{B}+\underset{\cdot}{A}=0,\quad\underset{\cdot}{C}+{}'\underset{\cdot}{B}+\underset{\cdot}{A}=b,\quad\underset{\cdot}{C}+\underset{\cdot}{B}+\underset{\cdot}{A}_1\Sic{69}=0\]
respectively---the first, the trivial case of vacuous content; the second, of only a complete natural \(B\) progression, that is, one ending with \(b\) (the minimum value of \(B\)), and the third, the same for \(A\) similarly ending with the minimum \(a\). In what follows the conditions in each separate \emph{line} are to be understood to be not disjunctive but simultaneous or accumulative; they of course refer to the species of the second genus.
\[\begin{array}{llll} \text{Marks of species} & \text{(1)} & (\alpha) & \underset{\cdot}{B}-b>0, \\ & \text{or} & (\beta) & \underset{\cdot}{B}-b=0,\quad{}'\dot{B}-{}'\underset{\cdot}{B}=>\underset{\cdot}{C}-c,\quad\underset{\cdot}{C}>0. \\ \text{„}\quad\text{„} & \text{(2)} & (\alpha) & \underset{\cdot}{B}-b=0,\quad\underset{\cdot}{C}-c>{}'\dot{B}-{}'\underset{\cdot}{B}, \\ & \text{or} & (\beta) & \underset{\cdot}{B}-b=0,\quad\underset{\cdot}{C}=0\,[\underset{\cdot}{A}>0], \\ & \text{or} & (\gamma) & \underset{\cdot}{B}=0,\quad\underset{\cdot}{A}-a=>\underset{\cdot}{C},\quad\underset{\cdot}{C}>0, \\ & \text{or} & (\delta) & \underset{\cdot}{B}=0,\quad\underset{\cdot}{A}=0\,[\underset{\cdot}{C}>0]. \\ \text{„}\quad\text{„} & \text{(3)} & (\alpha) & \underset{\cdot}{B}=0,\quad\underset{\cdot}{C}>\underset{\cdot}{A}-a,\quad\underset{\cdot}{A}>0, \\ & \text{or} & (\beta) & \underset{\cdot}{B}=0,\quad\underset{\cdot}{C}=0\,[{}_1\underset{\cdot}{A}-a>0]. \end{array}\]

The three inequalities included in brackets are only required in order to exclude arrangements belonging to the first genus. Leaving these out of account for the moment, merely for the sake of greater concision of statement, it is easy to see by mere inspection of the above table that the three species are mutually exclusive and share between them the total sphere of possibility, for (1) \(\alpha\) exhausts the hypothesis of there being other \(B\)'s besides those forming a complete natural progression, (1) \(\beta\) and (2) \(\alpha\) of the \(B\)'s forming such progression when there are existent \(C\)'s, and (2) \(\beta\) when there are not. Also ((2) \(\gamma\), (2) \(\delta\)), (3) \(\alpha\) exhaust between them the hypothesis of there being no \(B\)'s when there are some existent \(C\)'s, and (3) \(\beta\) of neither \(B\)'s nor \(C\)'s appearing in an arrangement.

Thus all unexceptional arrangements must bear the marks occurring in one or the other of the first four lines of the table, and all those where no \(B\)'s occur, either of the last line when there are neither \(B\)'s nor \(C\)'s, and of the three preceding ones when there are no \(B\)'s but some \(C\)'s, and the total sum of these hypotheses plus the hypothesis of the first genus together make up necessity, as was to be shown.

The convention \(\underset{\cdot}{X}=0\) when an arrangement contains no \(X\) with the consequent reduction of the conditions to a purely quantitative form has lent \NFolio{S4}{72}itself very advantageously to the above bird's-eye view of the completeness of the scheme (as covering the whole ground of possibility); it also will be found to simplify the expression of the proof. I did not employ it until the necessity for so doing forced itself upon my notice, for a very obvious reason, namely that \(X\) is a \(B\) (or an \(A\)), which is defined to be congruous to \(b\) (or \(a\)) [mod \(c\)], which zero is not: there is thus an apparent paralogism in admitting that any \(X\) of these two \emph{where there is a \(B\)} (or when there is an \(A\)) is congruent to \(b\) (or to \(a\)), but that \emph{when there is no \(B\)} (or no \(A\)) then the conventional least \(B\) (or \(A\)) is zero. It will be seen, however, \emph{ex post facto}, that no inconvenience in working the scheme results from this extended definition which constitutes an important gain to the perfect evolution of the method. It is usually in the form of some apparent contradiction or paradox that a scientific advance makes its first appearance.

(65) Aided by this clearer and fuller expression of the definitions of the genera and species, I will now set out a logical proof that the respective operators fulfil the three additional necessary conditions. I may observe preliminarily that the Greek letterings \(\alpha\), \(\beta\); \(\alpha\), \(\beta\), \(\gamma\), \(\delta\); \(\alpha\), \(\beta\), do not express sub-species, for one distinguishing mark of species (or sub-species) may be taken to be that conjugation cannot take place except between individuals of the same species or sub-species, but it will be presently seen that individuals belonging to the differently lettered divisions of the above species are susceptible of mutual conjugation---and are therefore in conformity with biological precedent to be regarded as mere varieties. Besides these varieties of each of the species there is another entirely different principle of cross classification applicable to each of them, namely in general an arrangement must belong to one of sixteen groups designated by combining together one out of each of the four pairs of opposite symbols \(X\), \(C\); \(x\), \(c\); \(O\), \(E\); \(o\), \(e\), where the large \(O\), \(E\) refer to the oddness or evenness of the major, and the small \(o\), \(e\) to the same for the minor parameter; and in like manner the large \(X\) and large \(C\) to the result of the operation appropriate to any arrangement, being to extend or contract the major, and \(x\), \(c\) to extend or contract the minor parameter. There are thus eight pairs of groups, and conjugation can only take place between individuals belonging to the same pair.

The pairs are as follows:
\[\begin{pmatrix} XxOo \\ CcEe \end{pmatrix},\quad\begin{pmatrix} XxOe \\ CcEo \end{pmatrix},\quad\begin{pmatrix} XxEo \\ CcOe \end{pmatrix},\quad\begin{pmatrix} XxEe \\ CcOo \end{pmatrix};\]
and
\[\begin{pmatrix} XcOo \\ CxEe \end{pmatrix},\quad\begin{pmatrix} XcOe \\ CxEe\Sic{70} \end{pmatrix},\quad\begin{pmatrix} XcEo \\ CxOe \end{pmatrix},\quad\begin{pmatrix} XcEe \\ CxOo \end{pmatrix}.\]

Species (1) and species (3) it will be seen may each be separately divided into four sub-species denoted by the upper four, and species (2) into the four sub-species denoted by the lower four pairs of combined characters, so that there will be in all twelve (and not as might at first be supposed twenty-four) \NFolio{S4}{73}sub-species of conjugable arrangements. The different sub-species of the same species do not admit of cross-conjugation; it is the property which they have in common of being subject to the same law of transformation when passage is made from an individual to its conjugate, which binds them together into a single species. In the arrangements peculiar to Euler's problem, we see that there was no division of the second genus at the outset, but that a separation would be made of it into two pairs of groups with conjugation possible only between individuals belonging to the same pair, and consequently there may be said in this case to be two species of the second genus, analogous, however, not to the species but the sub-species in the more general theory. The final separation of a pair of groups into its component elements has nothing to do with the concept of species, sub-species or variety, but may be regarded as similar to the separation of the sexes.

In what follows, a bracket enclosing a letter will be used to denote that it belongs to an arrangement after it has been operated upon by its appropriate operator, or what may be called its operate.

Species (1). When \(\underset{\cdot}{B}-b>0\), if \(\underset{\cdot}{C}-c>{}'\dot{B}-{}'\underset{\cdot}{B}\) or \(\underset{\cdot}{C}=0\), \({}'\phi\) may be performed, giving \([\underset{\cdot}{C}]={}'\underset{\cdot}{B}-{}'B+C\Sic{71}<\underset{\cdot}{C}\) so that the law of descending magnitude is maintained; we have then \([\dot{B}]-[{}'\underset{\cdot}{B}]=\) or \(>\dot{B}-{}'\underset{\cdot}{B}=>[\underset{\cdot}{C}]-c\); hence \(\phi'\) has to be performed and will obviously restore the original arrangement. Again if in the original arrangement \(\dot{B}-{}'\underset{\cdot}{B}=>\underset{\cdot}{C}-c\) and \(\underset{\cdot}{C}>0\), \(\phi'\) has to be applied; a resolution of \(\underset{\cdot}{C}\) can take place into \(c\)'s and the \(\underset{\cdot}{C}/c\) first \({}'B\)'s, and will each be increased by \(c\) and \([\dot{B}]-{}'[\underset{\cdot}{B}]=\underset{\cdot}{C}-c\), so that either \([\underset{\cdot}{C}]=0\) or \([\underset{\cdot}{C}]-c<\underset{\cdot}{C}-c<[\dot{B}\Sic{72}]-{}'[\underset{\cdot}{B}]\), and \({}'\phi\) being applicable to the new arrangement will convert it back to the original one.

First Species (\(\beta\)). When \(\underset{\cdot}{B}-b=0\) and \(\dot{B}-{}'\underset{\cdot}{B}=>\underset{\cdot}{C}-c\) and \(\underset{\cdot}{C}>0\), \(\phi'\) can be performed, and the new arrangement as before may be operated upon by \(\phi'\Sic{73}\) and so brought back to its original value. If \(\underset{\cdot}{C}=0\) or \(\underset{\cdot}{C}-c>\dot{B}-{}'\underset{\cdot}{B}\), \({}'\phi\) could not be performed, for then \(\underset{\cdot}{B}=b\) and has no \(c\) to part with to help make up \([\underset{\cdot}{C}]\).

These two hypotheses belong to Species (2), which we will now proceed to consider throughout its full extent. When \(\underset{\cdot}{B}-b=0\), then \({}'\underset{\cdot}{B}=b\), and I shall first suppose [(\(\alpha\)) and (\(\beta\))] that \(\underset{\cdot}{C}=0\) or \(\underset{\cdot}{C}-c>B\Sic{74}-b\). When \(\underset{\cdot}{C}=0\) or \(\dot{B}+\underset{\cdot}{A}>\underset{\cdot}{C}\Sic{75}\), then \({}'\psi\) will be applicable, making \([\underset{\cdot}{C}]=\dot{B}+\underset{\cdot}{A}\); if now \([\underset{\cdot}{B}]>0\) and \([\underset{\cdot}{A}]>0\), \([\underset{\cdot}{B}]\Sic{76}+[\underset{\cdot}{A}]=>(\dot{B}-c)+(\underset{\cdot}{A}+c)=>\dot{B}+\underset{\cdot}{A}=>[\underset{\cdot}{C}]\), and
\[[\underset{\cdot}{C}]-c=\dot{B}+\underset{\cdot}{A}-c=[\underset{\cdot}{B}]+\underset{\cdot}{A}>[\underset{\cdot}{B}]\Sic{77}-b.\]

Hence we are still within Species 2 and have fallen upon the case to which the reversing operator \(\psi'\) has to be applied. If \([\underset{\cdot}{B}]=0\), \([\underset{\cdot}{A}]=0\) we must have \(B\Sic{78}[\underset{\cdot}{C}]>0\), inasmuch as the original content (or inertia) is originally greater than zero and is kept constant, and this is a case which still belongs to Species 2 and falls under the operation of \(\psi'\).

\NFolio{S4}{74}If \([\underset{\cdot}{B}]=0\) so that \(\dot{B}=\underset{\cdot}{B}=b\) and \([\underset{\cdot}{A}]>0\), then
\[[\underset{\cdot}{A}]-a=>\underset{\cdot}{A}+c-a=>\underset{\cdot}{A}+\dot{B}=>\underset{\cdot}{C}\Sic{79},\]
which also falls within the second species and is amenable to the reversing operator \(\psi'\).

Finally, if \([\underset{\cdot}{B}]>0\), that is \(\underset{\cdot}{B}-b=0\) and \([\underset{\cdot}{A}]=0\),
\[[\underset{\cdot}{C}]-c=\dot{B}+\underset{\cdot}{A}-c=>[\dot{B}]-b,\]
that is \(=>[\dot{B}]-{}'\underset{\cdot}{B}\), and we are still within Species (2) and in the case amenable to the reversing operator \(\psi'\).

If now on the other hand we begin with an arrangement of the second species in the case amenable to \(\psi'\) we must suppose either \(\underset{\cdot}{B}=0\) or \(\underset{\cdot}{A}=0\), or else \(\underset{\cdot}{C}>0\) and \(\underset{\cdot}{C}<=\dot{B}+A\Sic{80}\).

Take first this last supposition. The operation of \(\psi'\) gives \([\underset{\cdot}{C}]=>\underset{\cdot}{C}+c\),
\[[\dot{B}]=\dot{B}+c\text{ and }[\underset{\cdot}{A}]=\dot{C}\Sic{81}-c-\dot{B}>\dot{B}-b-\dot{B}>-b=>c-b=>a.\]
And
\[\begin{gathered}{} [\dot{B}]+[\underset{\cdot}{A}]=\dot{B}+\underset{\cdot}{C}-\dot{B}=\underset{\cdot}{C}<[\underset{\cdot}{C}], \\{} [\underset{\cdot}{C}]-c=>(\underset{\cdot}{C}-c)+c=>B-b+c=>[B]\Sic{82}-[\underset{\cdot}{B}]. \end{gathered}\]
Hence the operate is licit, belongs to the second species and is amenable to the reversing operator \({}'\psi\).

If \(\underset{\cdot}{B}=0\) and \(\underset{\cdot}{A}=0\), \([\dot{B}]=[\underset{\cdot}{B}]=b\) and \([\underset{\cdot}{A}]=\underset{\cdot}{C}-b\) and \([\underset{\cdot}{C}]=0\) or \(>\underset{\cdot}{C}\).

If \([\underset{\cdot}{C}]=0\) since \([\underset{\cdot}{A}]>0\), the operate is included in variety (\(\beta\)) of the second species and amenable to the reversing operator \({}'\psi\), and if
\[[\underset{\cdot}{C}]>\underset{\cdot}{C}\Sic{83}[\underset{\cdot}{C}-c]>\underset{\cdot}{C}-c>0,\]
that is \(>[\dot{B}]-\underset{\cdot}{B}\Sic{84}\) which belongs to variety (\(\alpha\)) of the second species; and since \([\underset{\cdot}{C}]>\underset{\cdot}{C}>[\dot{B}\Sic{85}]+[\underset{\cdot}{A}]\) is amenable to the reversing operator \({}'\psi\).

If \(\underset{\cdot}{B}>0\) and \(\underset{\cdot}{A}=0\), then \(\underset{\cdot}{C}>0\) [otherwise it would be an arrangement in Genus 1, Species 2] \([\underset{\cdot}{C}]=0\) or \(>\underset{\cdot}{C}\), \([\dot{B}]=\dot{B}+c\),
\[[\underset{\cdot}{A}]=\underset{\cdot}{C}-[\dot{B}]>(c+\dot{B}-b)-(c+\dot{B})=>a,\]
and either \([\underset{\cdot}{C}]=0\) and \([\underset{\cdot}{A}]>0\) or
\[[\underset{\cdot}{C}]-c>(\underset{\cdot}{C}-c)+c>\dot{B}+c-b>[\dot{B}]-{}'\underset{\cdot}{B}\]
and \([\underset{\cdot}{A}]+[\dot{B}]=\underset{\cdot}{C}>[\underset{\cdot}{C}\Sic{86}]\). Hence in either hypothesis the operate is still in Species (2) and amenable to the reversing operator \({}'\psi\).

Lastly, if \(\underset{\cdot}{B}=0\), \(\underset{\cdot}{A}-a=>\underset{\cdot}{C}\) and \(\underset{\cdot}{C}>0\), the arrangement is amenable to the operator \(\psi'\), which will make \([\underset{\cdot}{B}]=b\), \([\underset{\cdot}{A}]=\underset{\cdot}{C}-b<\underset{\cdot}{C}+a<\underset{\cdot}{A}\). We have then \([\underset{\cdot}{B}]-b=0\) and \([\underset{\cdot}{C}]=0\), and consequently also \(\underset{\cdot}{A}>0\) or
\[[\underset{\cdot}{C}]-c>\underset{\cdot}{C}-c>0,\]
that is \(>[\dot{B}]-{}'[B\Sic{87}]\), and the result is still contained within Species (2) and is amenable to the reversing operator \({}'\psi\).

(66) The following are examples of paired arrangements belonging to the first species, adapted to the case of \(a=2\), \(b=1\). The \(C\) and \(B\) terms are \NFolio{S4}{75}expressed; the \(A\) line is the same for each of any pair of this species, and may be filled in at will.
\[\phi'\left\{\begin{matrix} X.9. \\ 16.13.10.Y \end{matrix}\right\}=\left\{\begin{matrix} X. \\ 19.16.13.Y \end{matrix}\right\}\]
where \(X\), \(Y\) represent any licit series of \(C\)'s and \(B\)'s respectively.
\[\begin{gathered} {}'\phi\left\{\begin{matrix} X.9 \\ 16.13.7.Y \end{matrix}\right\}=\left\{\begin{matrix} X.9.6. \\ 13.10.7.Y \end{matrix}\right\}\quad\phi'\left\{\begin{matrix} X.9 \\ 16.13.10.4 \end{matrix}\right\}=\left\{\begin{matrix} X. \\ 19.16.13.4 \end{matrix}\right\} \\ \phi'\left\{\begin{matrix} X.9 \\ 7.4.1 \end{matrix}\right\}=\left\{\begin{matrix} X. \\ 10.7.4 \end{matrix}\right\}\quad{}'\phi\left\{10.7.4\right\}=\left\{\begin{matrix} 9. \\ 7.4.1 \end{matrix}\right\} \\ \phi'\left\{\begin{matrix} 3. \\ 13.7.4.1 \end{matrix}\right\}=\left\{16.7.4.1\right\}. \end{gathered}\]

The following are examples of paired arrangements of the second species with \(a=2\) and \(b=1\) as usual.
\[\begin{gathered} {}'\psi\left\{\begin{matrix} X.12. \\ 7.4.1. \\ Y.2 \end{matrix}\right\}=\left\{\begin{matrix} X.12.9. \\ 4.1 \\ Y \end{matrix}\right\}\quad\psi'\left\{\begin{matrix} X.12. \\ 7.4.1. \\ Y.5 \end{matrix}\right\}=\left\{\begin{matrix} X \\ 10.7.4.1. \\ Y.5.2 \end{matrix}\right\} \\ {}'\psi\left\{\begin{matrix} 7.4.1. \\ Y.5. \end{matrix}\right\}=\left\{\begin{matrix} 12. \\ 4.1. \\ Y \end{matrix}\right\}\quad\psi'\left\{\begin{matrix} X.15 \\ 7.4.1 \\ Y.8 \end{matrix}\right\}=\left\{\begin{matrix} X. \\ 10.7.4.1 \\ Y.8.5 \end{matrix}\right\} \\ \psi'\left\{\begin{matrix} X.9. \\ \ldots \\ \ldots \end{matrix}\right\}=\left\{\begin{matrix} X. \\ 1. \\ 8 \end{matrix}\right\}\quad\psi'\left\{\begin{matrix} 6. \\ 1. \\ 8 \end{matrix}\right\}=\left\{\begin{matrix} \ldots \\ 4.1. \\ 8.2 \end{matrix}\right\} \\ \psi'\left\{\begin{matrix} X.9. \\ \ldots \\ Y.11 \end{matrix}\right\}=\left\{\begin{matrix} X. \\ 1. \\ Y.11.8 \end{matrix}\right\}. \end{gathered}\]

We come now to the third species. Here, I think, the reader will find it a great relief to the strain upon his attention if I invite him before attacking the demonstration to consider the annexed diagrammatic cases accommodated to the supposition \(a=2\), \(b=1\). The \(B\)'s it will be remembered, in this species do not exist, and the action neither of \({}'\vartheta\) nor \(\vartheta'\) introduces any \(B\) into the transformed arrangement. In the examples given below the \(C\) and \(A\) terms occupy the higher and lower lines respectively---the comma is used in the latter to mark off the \({}_1A\)'s from the \(A_1\)'s.
\[\begin{gathered} {}'\vartheta\left\{\begin{matrix} 9.6. \\ 14.11.8.5, \end{matrix}\right\}=\begin{matrix} 9.6.3. \\ 14.11.8, 2 \end{matrix}\quad\vartheta'\left\{\begin{matrix} 6.3. \\ 14.11.8, 2 \end{matrix}\right\}=\begin{matrix} 6. \\ 14.11.8.5, \end{matrix} \\ {}'\vartheta\left(17.8.5\Sic{88}\right)=\begin{matrix} 3. \\ 17.8, 2 \end{matrix}\quad{}'\vartheta\left(17.8.5,\right)=\begin{matrix} 3. \\ 17.8, 2 \end{matrix} \\ {}'\vartheta\left(17, 8.5.2\right)=\begin{matrix} 6. \\ , 11.8.5.2 \end{matrix}\quad{}'\vartheta\left(17.14, 8.5.2\right)=\begin{matrix} 3. \\ 17, 11.8.5.2 \end{matrix} \\ {}'\vartheta 11,=\begin{matrix} 9. \\ , 2 \end{matrix}\quad\vartheta'\left\{\begin{matrix} 12.9.3. \\ , 11.8.5.2 \end{matrix}\right\}=\begin{matrix} 12.9. \\ 14, 8.5.2 \end{matrix} \\ \vartheta'\left\{\begin{matrix} 9.6.3. \\ , 11.8.5.2 \end{matrix}\right\}=\begin{matrix} 9.6 \\ 14, 8.5.2 \end{matrix}. \end{gathered}\]

\NFolio{S4}{76}The left-hand accent is used here as elsewhere to signify that phase of the operator which brings about an increase and the right-hand one a decrease in the number of \(C\)'s. It will readily be seen that the action of the operator in each of the above examples prepares the arrangement for the action of the contrary one which will restore it to its original value. It is worthy of notice that in any two associated arrangements above, an \(a\) (here 2) \emph{may} appear in each and \emph{must} appear in one of them. I will now proceed to the general demonstration.

(67) Let us first suppose \(\underset{\cdot}{A}_1=0\), then \({}_1\underset{\cdot}{A}>0\), otherwise we shall be dealing with the antecedent species and \({}'\vartheta\) will be applicable, making \([\underset{\cdot}{A}]=[\dot{A}_1]=a\Sic{89}[\underset{\cdot}{C}]=\underset{\cdot}{A}-a<\underset{\cdot}{C}\) and \(>(\underset{\cdot}{A}\Sic{90}-a)\). Thus the generated arrangement is licit and belongs still to the third species; but now \([\underset{\cdot}{C}]+[\dot{A}_1]=\underset{\cdot}{A}\) and \([{}_1\underset{\cdot}{A}]=0\Sic{91}>\underset{\cdot}{A}\). Hence the reversing operator \(\vartheta'\) is applicable to the new arrangement; the remaining cases to consider (in which \(\underset{\cdot}{A}=a\) for the arrangement as well before as after being operated upon) may be separated into those where \(\underset{\cdot}{C}>0\), and at the same time either \(\underset{\cdot}{C}+\dot{A}_1<{}_1\dot{A}\Sic{92}\) or \({}_1\dot{A}=0\), which are amenable to the operator \(\vartheta'\) and the complementary cases which are amenable to \({}'\vartheta\).

In the cases first considered \([\dot{A}_1]=\dot{A}_1-c\), \([{}_1\dot{A}]=\underset{\cdot}{C}=\underset{\cdot}{A}_1\vartheta[\underset{\cdot}{C}]+0\Sic{93}\) or \(>\underset{\cdot}{C}\) (and \emph{à fortiori} \(>0\)), consequently the new arrangement is licit and still belongs to the third species, and since either \([\underset{\cdot}{C}]=0\) or else
\[[\underset{\cdot}{C}]+[\dot{A}_1]>\underset{\cdot}{C}+\dot{A}_1-\underset{\cdot}{C}\Sic{94}=>[{}_1\dot{A}]\]
and \([{}_1\dot{A}]>0\), it is one of the complementary cases and is subject to the reversing operator \({}'\vartheta\).

Again, any arrangement for which \(\underset{\cdot}{A}=a\) belonging to the complementary cases is defined by the conditions \({}_1\dot{A}>0\) and \(\underset{\cdot}{C}+\dot{A}_1=>{}_1\underset{\cdot}{A}\) and is by hypothesis to be subjected to the operator \({}'\vartheta\) which will make \([\dot{A}_1]=\dot{A}_1+c\), \([{}_1\underset{\cdot}{A}]=0\) or \(>{}_1\underset{\cdot}{A}\) \([\underset{\cdot}{C}]={}_1\underset{\cdot}{A}-\dot{A}_1-c\), and since \(\underset{\cdot}{C}=>{}_1\underset{\cdot}{A}-\dot{A}_1\), \([\underset{\cdot}{C}]<\underset{\cdot}{C}\), so that the operation leads to a licit new arrangement.

Also \([\underset{\cdot}{C}]+[\dot{A}_1]={}_1\underset{\cdot}{A}\), and consequently either \([{}_1\underset{\cdot}{A}]=0\) or \([\underset{\cdot}{C}+\dot{A}_1]<[{}_1\underset{\cdot}{A}]\), which is a condition belonging to the first considered class of cases, subject to the reversing operator \(\vartheta'\), and thus for the third as for both the antecedent species of the second genus, it has been proved that each designated operator prior\Sic{95} to any arrangement being performed does not take away its licit character nor carry it out of the species to which it belongs, and on being repeated brings it back to its original form, and that the effect of any single operation is to maintain the content (or inertia) of the arrangement constant but to reverse each of its characters. This is the thing that was to be proved and brings my wearisome but indispensable task to an end.

\NFolio{S4}{77}(68) Another and perhaps somewhat clearer image of the classification of the numbers of the second Genus may be presented as follows: The combinations of the characters \(XCOExcoe\) give rise to eight pairs of groups, say eight classes. Of these classes four belong to Species 2, and may be represented by four indefinite vertical parallelograms, set side to side, and subdivided each of them into four, (say) black, white, grey and tawny stripes, corresponding to the four varieties of the second species. The other four classes may be similarly represented by four such parallelograms as before, but separated by a transverse horizontal line into eight sub-classes, four corresponding to the first species and four to the second\Sic{96}. The upper parallelograms may then be each divided into blue and green, the lower into yellow and red stripes to represent the respective couples of varieties of the first and third species. There will thus be in all thirty-two stripes, namely four blue, green, yellow and red, and four black, white, grey and tawny, each of which is bifid, representing two groups of opposite sexual characters, which may be fittingly represented by the upper and under sides of the sixteen unlimited single-coloured stripes of the first and the eight unlimited double-coloured stripes of the second set of parallelograms.

The above logical scheme is not intended to convey any notion of the relative frequency of the three species. The general case is that of the first species. The second is conditioned by \({}'\underset{\cdot}{B}=b\) or \(\underset{\cdot}{B}=0\), and the third by \(\underset{\cdot}{B}=0\). When \({}'\underset{\cdot}{B}=b\) it is about an even chance whether the arrangement is of the second or first species, and when \(\underset{\cdot}{B}=0\) of the second or third. Either equality is a particularization of the \(B\) series, the latter signifying that there are no \(B\)'s in the arrangement, the former that there are \(B\)'s descending in rational\Sic{97} progression down to \(b\): this supposition is apparently infinitely more general than the former\Sic{98}, because there is no limit to the number of terms in the progression, and the case of a natural progression of \(B\)'s of the kind mentioned with any given number of terms as regards the probability of its occurring in an arrangement seems to be on a par with the case of the \(B\)'s being all wanting. Hence the first species is infinitely more frequent than the second, and the second than the third. According to Prof. Max Müller's theory of the relation of thought to language (if I interpret it rightly) I ought to have thought out my divisions and schemes of operation in language, but I certainly had formed in my mind a dim abstract of them before I had found the language that was competent to give them expression.

In conclusion, I may remark that whilst the experience of the past indicated the probability that there did exist (if one could find it) a method of distributing the arrangements of the second genus into pairs, in such a way that in each pair the total or partial character should be reversed in passing from the one to the other, there was nothing to induce a reasonable degree of assurance that both those characters should be found simultaneously reversed \NFolio{S4}{78}in one and the same distribution; for aught that could have been foreseen to the contrary, it might very well have happened that one mode of distribution might have been needed to prove Jacobi's theorem for the case of only negative signs appearing in the factors on the left-hand side of the equation, and a different one for the other case where only every third factor contains such sign---indeed upon the principle of \emph{divide et impera} or doing one thing at a time (as invaluable a maxim to the algebraist as to the politician) I had completed the proof for the former case without thinking of the latter, and only when on the point of attacking it was agreeably surprised to find that there was nothing left to be done, for that the proof found for the one extended to the other---in familiar phrase, I had hit two birds with one stone. We may now ask whether this was a happily found chance solution or was predestined by the nature of things, and that \emph{simple} necessarily implies \emph{double} enantiotropy of conjugation. Probably I think not, and if so, a question arises as to the number of solutions for each of the two sorts of enantiotropy and whether the number of each kind of simply-enantiotropic conjugations is the same.

Viewed merely as a question of direct multiplication, I think it must be allowed that what I have here called Jacobi's theorem (including Euler's marvellous one, as the ocean a drop of water) is the most surprising revelation that has been made in elementary algebra since the discovery of the general binomial theorem, and that the space devoted to its independent, and so to say, materialistic proof in these pages, although considerable, is not out of proportion to its intrinsic importance.

\Head{H. \emph{Intuitional Exegesis of Generalized Farey Series}\Fn{Continued from note G, Interact, Part 2.}.}
(69) The demands of the press will only admit of a rapid sketch of what appears to me to be the true underlying principles of the theory initiated by Farey, honoured by the notice of Cauchy, and to a certain extent generalized by Mr Glaisher, whose inductive method in the cases treated by him finds its full development in the method of continuous change of boundary, explained in the course of what follows. Let us start from the conception of an infinite cross-grating formed by two orthogonal systems of parallel lines in a plane, the distance between any two parallels being made equal to unity. The intersections of any two lines of the grating may, as heretofore, be termed nodes. A triangle which has nodes at its apices and at no other point on or within its periphery, may be termed an elementary triangle, and the double of the area of any such triangle will be unity. If any finite aggregate of nodes be given it must be possible to pick out a certain number of them which may be formed\Sic{99} together by right lines so as to form a sort of ring-fence, within which all the rest are included: the area thus formed, if it \NFolio{S4}{79}admits of being mapped out into elementary triangles, may be termed a \emph{complete} nodal aggregate. Any other contour consisting of lines of any form (curved or straight) drawn outside of this ring-fence in such a manner that no nodes occur between the two, may be termed a regular contour.

If any node \(O\) be taken as origin and any nodal lines through \(O\) as axes of coordinates, and if \({}'A\), \(A'\Sic{100}\) are the nearest nodes to \(O\) in the radial lines on which they lie, and if no nodes of the given aggregate are passed over as an indefinite line rotating round \(O\), passes from one of these radial lines to the other, \({}'AOA\) is an elementary triangle, and if \({}'p\), \({}'q\); \(p\), \(q\) be the coordinates of \({}'A\), \(A\) respectively, \({}'pq-p'q\Sic{101}=\epsilon\) where \(\epsilon\) is \(+1\) or \(-1\) but is fixed in sign when the direction of the rotation is given.

When the aggregate is \emph{complete}, if the values of the coordinates of the successive points passed over by the rotating line be called \(\ldots\) \({}''p\), \({}''q\); \({}'p\), \({}'q\); \(p\), \(q\); \(p'\), \(q'\), \(p''\), \(q''\); \(\ldots\), we shall have a Farey series formed by the successive couples \(p\), \(q\), that is \(p''{}'q-p'q''=\epsilon\); \(p'q-pq'\Sic{102}=\epsilon\); \(pq'-p'q=\epsilon\ldots\). Thus we see that the Farey property is invariantive in the sense of being independent of the position of the origin.

\FigLine{\Fig{S4_079}{}}
Next I say, that if any contour to a given aggregate is regular, every contour similar thereto in respect to any node of the aggregate regarded as the centre of similitude is also regular, provided the boundary is simple; meaning that there are no interior limiting lines giving rise to holes or perforations in aggregate, and no loops formed by the boundary cutting itself.

In the above figure \({}'BOB'\) is any triangle whose sides are bisected in \({}'A\), \(A\), \(A'\). Suppose \(O\) to be the origin, \({}'A\), \(A'\) two nodes of greatest proximity to \(O\) successively passed over by the rotating line for a given \NFolio{S4}{80}contour. As this contour expands uniformly in all directions through \(O\), the line \({}'AA'\) remains parallel to itself. Since \({}'AOA'\) is an elementary triangle so also must the similar triangles \({}'AAA'\), \(A'AB'\), \({}'AA'B\Sic{103}\) be all elementary, consequently \(A\) will be the first new node intervening between \({}'A\), \(A'\) brought into the enlarged aggregate as \({}'AA'\) moves continuously parallel to itself, and \({}'AOA\), \(AOA'\) will be elementary triangles; it may be noticed in order to bring this method into relation with that indicated by Mr Glaisher, that the coordinates of this new node \(A\) are the sums of the coordinates of its neighbours \({}'A\), \(A'\). If the contour were not supposed to be simple, this condition\Sic{104} could not be drawn; for if there were a hole round the middle point of \({}'AA'\) the node \(A\) would be missing in the enlarged aggregate, and if the first node to intervene as the contour went on enlarging be called (\(A\)), \({}'AO(A)\) or \((A)OA'\) or each of them would be a multiple of the elementary triangle, so that the constancy of the value of the successive determinants would no longer hold. In like manner it will be seen that on the same supposition as above made, if in consequence of the contour contracting about \(O\) as the centre of similitude, two points \({}'A\), \(A'\) which originally are non-contiguous, at any moment become contiguous, at the moment previous to this taking place \(A\) (and no other point) must have intervened, and after \(A\) has disappeared from the reduced aggregate, no other point can make its appearance between \({}'A\), \(A'\).

(70) Hence we may contract at pleasure the given contour about any node as origin, and if the contour so contracted contains at least one node besides the origin, it will suffice to determine whether the given contour is or is not regular.

Thus for example in the case of a triangle limited by the axes and by the right line \(x+y=n\), we may make \(n=1\) and the trial series will then become \(\frac{0}{1}\) \(\frac{1}{1}\) \(\frac{1}{0}\) which possesses the Farey property. Hence this will hold good for a triangular boundary of any size and wherever the origin is situated: this includes the case of the ordinary Farey series when the origin is taken at either extremity of the hypothenuse. So again for the area contained within the axes and the hyperbola \(xy=n\), we may take \(xy=1\) and the trial series is the same as before.

(71) It is easy to form \emph{unperforated} areas of any magnitude which shall not satisfy the Farey law: for example we may as in the annexed figure draw a curve passing through the origin, the point \((0, 1)\), and the point \((2, 3)\), \(\frac{0}{1}\), \(\frac{2}{3}\) does not satisfy the Farey law, and consequently no similar contour obtained by treating any one of the three nodes which it contains as a centre of similitude will be a “complete contour,” and the successive values of \((p, q)\) \NFolio{S4}{81}obtained by the rotation of a line round the origin in such contour will not constitute a Farey series.

\FigLine{\Fig{S4_081}{}}
The theory will, I believe, admit of being extended to solid reticulations, formed by the intersections of three systems of equidistant parallel planes, determinants of the third order between the three coordinates of successive points, replacing the \(pq'-p'q\) of the plane theory. The chief difference will consist in the introduction of a new element in the multiplicity of the “normal orders” in which a given set (of points in a plane or) of radii \emph{in solido} may be taken. (Points in a plane arranged in any order of sequence, such that the successive determinants formed by their trilinear coordinates are of uniform sign, are said to be in a normal order. Rays of a conical pencil arranged in any order of sequence, such that their intersections by a plane satisfy the above condition, are also said to be in a normal order: see privately printed syllabus of my lectures on Partitions, 1859, or M. Halphen's theory of \emph{Aspects.}) But as far as I can see this will in no way militate against the existence of the laws of invariance and similitude established for the case of a plane reticulation, but will only introduce a further principle of invariance, namely that the law of unit-determinants if satisfied by one normal arrangement of the points of the solid reticulation will be satisfied by every other.

\Head{APPENDIX.}
\Head{LIST OF CORRECTIONS SUGGESTED BY M. JENKINS TO PROFESSOR SYLVESTER'S CONSTRUCTIVE THEORY OF PARTITIONS.}
Page 5, 5 lines from end, \(2n-(i+3)\) should be \(n-(i+3)\).

„ 6, between 2nd and 3rd rows of sinister table insert \(13.2.0\).

„ „ „ 7th and 8th „ „ „ „ \(11.2.2\).

„ „ in 6th row of dexter table, for \(8.4.3(2)\) write \(8.4.3(1)\).

„ 11, line 8 from the end, interchange protraction and contraction so as to read “\emph{contraction} could not now be applied to \(A'\) and \(B'\) nor \emph{protraction} to \(C'\).”

„ 13, line 25. If \(f(x)=(1-x)(1-x^3)(1-x^3)(1-x^7)(1-x^9)\), for the second \(x^3\) read \(x^5\).

\NFolio{S4}{82}Page 13, line 29, for “latter” read “former.”

„ 15, line 11 from end, for \(l^\tau\) read \(l^\lambda\).

„ 20, line 4, for \(1+2\) read \(i+2\).

„ „ line 5, for \(1+2\) read \(i+2\).

„ 22, line 11, for \(X_jx^{\frac{i^2+i}{2}}\) read \(X_jx^{\frac{j^2+j}{2}}\).

„ „ line 20, for “the minimum negative residue of \(i-1\)” read \(i+1\).

„ 25, line 7, for \(\frac{x^{\frac{1}{2}n(n+1)}}{1-x^n}\) read \(\frac{x^{\frac{1}{2}r(r+1)}}{1-x^r}\).

„ „ line 4 from the end, for “to the 5th now” read “to the 5th row now.”

„ 27, line 15, for 15, 7, 3 read 13, 11, 3.

„ „ line 19, for \((1+ax)(1-ax^3)(1-ax^j)\ldots\) read
\[(1+ax)(1+ax^3)\ldots(1+ax^{2j-1}).\]

„ „ line 22, for \(\frac{x}{1-x}\alpha\) read \(\frac{x}{1-x^2}\alpha\).

„ „ line 30, for “angle whose \emph{nodes} contain \(i\) nodes” read whose \emph{sides.}

„ 28, line 5, for “with \(j-i\) or fewer parts” read \(j-1\).

„ „ line 12, for \(1+\frac{1-x^{\omega+1}}{1-x^2}x^\omega+\frac{1-x^{\omega+1}.1-x^{\omega+3}}{1-x.1-x^4}x^{\omega+1}\) etc.
\[\text{read }x^\omega+\frac{1-x^{\omega-1}}{1-x^2}x^{\omega+1}+\frac{1-x^{\omega-1}.1-x^{\omega-3}}{1-x^2.1-x^4}x^{\omega+4}+\text{ etc.}\]

If in the expression in line 9, namely in
\[\frac{1-x^{2i-2j+2}.1-x^{2i-2j+4}\ldots 1-x^{2i-2}}{1-x^2.1-x^4\ldots 1-x^{2j-2}}x^{j^2-2j+2i},\]
we put \(j=3\) we obtain
\[\begin{aligned} \frac{1-x^{2i-4}.1-x^{2i-2}}{1-x^2.1-x^4}.x^{9-6+2i} &= \frac{1-x^{2i-2}.1-x^{2i-4}}{1-x^2.1-x^4}.x^{2i+3} \\ &= \frac{1-x^{\omega-1}.1-x^{\omega-3}}{1-x^2.1-x^4}.x^{\omega+4}, \end{aligned}\]
since \(\omega=2i-1\), and similarly for other terms when we put \(j=2\) and \(j=1\).

The correction which I offer seems to me to be right, and the expression in the paper to give a wrong result in the case when \(n\) happens to be equal to \(\omega+2\); for then the number of parts being supposed to be exactly \(i\), the first bend contains \(2i-1\) or \(\omega\) nodes, and there is then no way of placing the remaining 2 nodes so as to make the partition a conjugate partition---supposing I have not misunderstood the article.

Page 29, line 8, for 19, 7, 6, 6 read 10, 7, 6, 6.

„ „ figure, either insert a node at junction of 5th column and 7th row or remove a node from junction of 7th column and 5th row.

„ „ lines 7 and 8 from the bottom, if we remove a node from the figure no change is required in these two lines; but if we \NFolio{S4}{83}insert a node in the figure, then 11 11 11 7 3 3 should be 11 11 11 7 5 3 and 5 5 5 3 1 1 should be 5 5 5 3 2 1.

Page 31, line 15 from end, after \(\frac{1}{1-ax.1-ax^2\ldots 1-ax^\theta}\) insert “or of \(x^na^j\).”

„ 34, line 7, for \(a^j\) read \(a^\theta\).

„ „ line 8, for \((x^\theta+ax^{1\theta})\}\) read \((x^\theta+x^{2\theta}\Sic{105})\).

„ 36, line 8, for \(\frac{l_1(2-j-1)}{2}\) read \(\frac{l_1-(2j-1)}{2}\).

„ 37, line 4, for \(x^n\) read \(x^{\frac{n}{2}}\).

„ „ line 7, for \(x^{2i+1}\) read \(x^{2i+2}\).

„ 40, line 6, \(a_i-i\) is, I believe, the right final term; but it appears as if it were the first of a pair instead of the last of a pair, \(a_i-i\) being a quantity which may vanish.

If the pair of expressions which in the text precede \(a_i-i\), if definitely expressed and not left to be understood, should be
\[[a_{i-1}+\alpha_{i-1}-(2i-3)],\quad[a_{i-1}+\alpha_{i-2}\Sic{106}-(2i-2)],\]
and not as in the text
\[[a_{i-1}+\alpha_{i-1}-(2i-1)],\quad[a_{i-1}+\alpha_i-2i],\]
the factor which should precede \(a_i-i\) is \([a_i+\alpha_i-(2i-1)]\).

I do not quite follow lines 9--13 of p. 40, possibly from the oversight in the subscripts I do not see what is intended. But it seems to me the following proof would be right:

The expressions of the same form succeeding \(a_1+\alpha_1-1\) and \(a_1+\alpha_2-2\) must be continued so long as they are positive, and must be rejected when they become negative.

Now from the fact of \(i\) being the content of the side of the square belonging to the transverse graph \(a_i=\) or \(>i\), \(\alpha_i=\) or \(>i\), therefore \(a_i+\alpha_i-(2i-1)\) is positive and is therefore one of the terms of the series. Also \(a_{i+1}=\) or \(<i\) and \(\alpha_{i+1}=\) or \(<i\), therefore \(a_{i+1}+\alpha_{i+1}-(2i+1)\) is negative and must consequently be rejected.

The intermediate expression is \(a_i+\alpha_{i+1}-2i\); and for this we may in all cases put \(a_i-i\) as the last term of the series for the following reason:

If the extreme inside bend have more than one node in the row, then \(\alpha_{i+1}=i\) and \(a_i+\alpha_{i+1}-2i\) is \(=a_i-i\), which is not negative since \(a_i=\) or \(>i\). If the extreme inside bend degenerate, so that it consists only of a vertical line or of a single point, then \(a_i=i\); and since \(\alpha_{i+1}<i\) in this case, therefore \(a_i+\alpha_{i+1}-2i\) is negative and inadmissible as a term in the series; but since \(a_i-i=0\) there is no harm in putting it as the final term in the series.

Page 601, \emph{Vol. III.}, line 6 from the end, for 3100 read 3110.

\UnitStart{2}{PAPER 2}{2. On the Numbers of Distinct Common Fractions That Can Be Expressed Using Numbers Not Exceeding a Given Number}
\NFolio{S4}{84}\PaperTitle{On the Numbers of Distinct Common Fractions That Can Be Expressed Using Numbers Not Exceeding a Given Number}
\SourceLine{\emph{Comptes Rendus}, \textsc{xcvi}. (1883), pp. 409--413.}
In the \emph{Philosophical Magazine}, 1881, p. 175, Mr. Airy, a foreign associate of the Institute, announces that he has calculated, for the use of the Institution of Civil Engineers in London, the logarithmic values of all the common fractions \(\frac{m}{n}\) in which \(m\) and \(n\) have no common factor and do not exceed 100, arranged in order of magnitude, and that the number of these fractions is 3043.

I shall show that we can apply the method Mr. Chebyshev used in his celebrated theory of prime numbers, with the addition I made to it\Fn{See \emph{American Journal of Mathematics.}}, to find superior and inferior limits for the number in such a system of fractions when the limit on the values of \(m\) and \(n\) is any given number.

1. I say that if \(Ti\) denotes the number of numbers less than and prime to the integer \(i\) (what we call, in Baltimore, the \emph{totient} of \(i\)), we shall have the identity
\[\sum_{r=\infty}^{r=1}\left(E\frac{i}{r}Tr\right)=\frac{i^2+i}{2}.\]

This is a consequence of the more general theorem that “if \(a_1\), \(a_2\), \(\ldots\), \(a_i\) are any integers, and if we call the number of the \(a\)'s divisible by \(r\) the frequency of \(r\) in the system of the \(a\)'s, and take the product of the frequency of \(r\) by its totient, the sum of these products (as \(r\) takes all values from 1 to infinity) will be the sum of the \(a\)'s.”

\NFolio{S4}{85}2. Let us call \(Jx\) the totient-sum of \(x\), that is, the sum of the totients of all numbers not exceeding the value of \(Ex\) (the integer part of \(x\)).

From now on I shall use \(\left(\frac{p}{q}\right)\) to denote the integer part of \(\frac{p}{q}\).

Now let us write the successive sequences
\[\begin{array}{cccccccc} x, & x-1, & \ldots, & \left(\frac{x}{2}\right)+1; & \left(\frac{x}{2}\right), & \left(\frac{x}{2}\right)-1, & \ldots, & \left(\frac{x}{3}\right)+1; \\ \left(\frac{x}{3}\right), & \left(\frac{x}{3}\right)-1, & \ldots, & \left(\frac{x}{4}\right)+1; & \left(\frac{x}{4}\right), & \left(\frac{x}{4}\right)-1, & \ldots, & \left(\frac{x}{5}\right)+1; \\ \ldots, & \ldots, & \ldots, & \ldots; & \ldots, & \ldots, & \ldots, & \ldots; \\ \left(\frac{x}{2q-1}\right), & \left(\frac{x}{2q-1}\right)-1, & \ldots, & \left(\frac{x}{2q}\right)+1; & \left(\frac{x}{2q}\right), & \left(\frac{x}{2q}\right)-1, & \ldots, & \left(\frac{x}{2q+1}\right)+1; \\ \ldots, & \ldots, & \ldots, & \ldots; & \ldots, & \ldots, & \ldots, & \ldots, \end{array}\]
with \(q\) increasing \emph{ad libitum.}

I say that “if \(r\) is any integer found in the odd-numbered sequences, that is, those beginning with \(x\), \(\left(\frac{x}{3}\right)\), \(\left(\frac{x}{5}\right)\), \(\ldots\), and if \(j=2i\) or \(2i+1\), we shall have
\[E\left(\frac{j}{r}\right)-2E\left(\frac{i}{r}\right)=1\]
and that, if \(r\) belongs to any even-numbered sequence, we shall have
\[E\left(\frac{j}{r}\right)-2E\left(\frac{i}{r}\right)=0.\text{”}\]
Consequently, by applying the preceding theorem, we shall have
\[\frac{j(j+1)}{2}-2\frac{i(i+1)}{2}=S_1+S_3+\ldots+S_{2q-1}+\ldots,\]
where \(S_{2q-1}\) is the sum of the totients of the numbers that are at once equal to or less than \(E\frac{j}{2q-1}\) and greater than \(E\frac{j}{2q}\), that is,
\[S_{2q-1}=J\left(\frac{j}{2q-1}\right)-J\left(\frac{j}{2q}\right).\]

If, then, we write
\[\theta x=Jx-J\frac{x}{2}+J\frac{x}{3}-J\frac{x}{4}+J\frac{x}{5}-J\frac{x}{6}+\ldots,\]
we shall have, when \(x=\) an even integer (say \(2i\)),
\[\theta x=(2i^2+i)-(i^2+i)=i^2=\frac{x^2}{4},\]
and when \(x=\) an odd integer (say \(2i+1\)),
\[\theta x=(i+1)(2i+1)-(i^2+i)=\frac{(x+1)^2}{4}.\]

\NFolio{S4}{86}With the aid of these equalities, if \(x\) is any positive number, integral or fractional, we easily get the inequalities
\[\begin{aligned} \theta x &= \text{ or }>\frac{x^2-2x}{4} \\ \theta x &= \text{ or }<\frac{x^2+2x+1}{4}. \end{aligned}\]

By applying to these two inequalities the method of successive approximation that I applied, in the memoir cited, to the inequalities to which the function \(\psi(x)\) is subject (\emph{see} Serret, \emph{Algèbre supérieure}, edition of 1879, vol. ii. p. 233), I can easily and rigorously prove that, given a quantity \(\epsilon\) as small as we please, we can find a superior limit \(L\) and an inferior limit \(\Lambda\) for \(Jx\), namely
\[\begin{aligned} L &= \left(\frac{3}{\pi^2}+\eta\right)x^2-Ax+R(\log x) \\ \Lambda &= \left(\frac{3}{\pi^2}-\eta'\right)x^2-A'x+R'(\log x), \end{aligned}\]
where \(R(\log x)\) and \(R'(\log x)\) are both rational and integral functions of \(\log x\) of finite degree, whose coefficients, as well as \(A\) and \(A'\), always remain finite, and where \(\eta\) and \(\eta'\) are both less than \(\epsilon\).

It follows that the fraction \(\frac{J(x)}{x^2}\) has an asymptotic value \(\frac{3}{\pi^2}\) (which has not been proved for the analogous fraction \(\frac{\psi x}{x}\) in Mr. Chebyshev's parallel theory), and that the value of \(\frac{Jx}{x^2}\) comes indefinitely close to \(\frac{3}{\pi^2}\) when \(x\) is taken sufficiently large, that is, to \(\cdot 30396\ldots\).

It is easy to see that the quantity \(Jx\) diminished by one is nothing other than the number of fractions in tables like Mr. Airy's. Thus, in the case of \(x=100\), according to Mr. Airy, \(Jx=3044\). In this case \(\frac{3}{\pi^2}x^2=3039\cdot 6\).

With the aid of these limits we can calculate the probability that two numbers whose superior limit is very large are prime to one another. For if that limit is \(x\), the total number of possible cases is \(x^2\), and the number of cases in which the chosen numbers are prime to one another will be \(2Jx-1\). Consequently, the probability in question will be \(\frac{6}{\pi^2}\).

Mr. Franklin, the author of the beautiful proof, published in the \emph{Comptes Rendus}, of Euler's theorem on the product \((1-x)(1-x^2)(1-x^3)\ldots\), was kind enough \NFolio{S4}{87}to point out to me that this conclusion can at least be confirmed, perhaps even proved outright, in the following way:

If \(x\) is taken very large, the probability that two numbers less than \(x\), taken at random, do not both contain the prime number \(p\) will be \(1-\frac{1}{p^2}\). So the probability sought will be
\[\left(1-\frac{1}{2^2}\right)\left(1-\frac{1}{3^2}\right)\left(1-\frac{1}{5^2}\right)\left(1-\frac{1}{7^2}\right)\ldots,\]
which is the reciprocal of
\[1+\frac{1}{2^2}+\frac{1}{3^2}+\frac{1}{4^2}+\frac{1}{5^2}+\frac{1}{6^2}+\frac{1}{7^2}+\ldots,\]
that is, it is equal to \(\frac{6}{\pi^2}\).

There is a doubly infinite sequence of exact functional equations that we can form with the \(J(x)\)'s. In particular, there is a singly infinite series of such functions in which the signs are alternately positive and negative, so that each can serve to give an infinite sequence of limits for \(Jx\).

Thus, if we write
\[\begin{aligned} \theta x &= Jx-J\frac{x}{2} & \theta_2x &= 2J\frac{x}{2}-3J\frac{x}{3}+2J\frac{x}{4}-J\frac{x}{6} \\ &+J\frac{x}{3}-J\frac{x}{4} & &+2J\frac{x}{8}-3J\frac{x}{9}+2J\frac{x}{10}-J\frac{x}{12} \\ &+J\frac{x}{5}-J\frac{x}{6} & &+2J\frac{x}{14}-3J\frac{x}{15}+2J\frac{x}{16}-J\frac{x}{18} \\ &+\ldots & &+\ldots \\ &+\ldots & &+\ldots \end{aligned}\]
\[\begin{aligned} \theta_3x &= 3J\frac{x}{3}-4J\frac{x}{4}+3J\frac{x}{6}-4J\frac{x}{8}+3J\frac{x}{9}-J\frac{x}{12} \\ &+3J\frac{x}{15}-4J\frac{x}{16}+3J\frac{x}{18}-4J\frac{x}{20}+3J\frac{x}{21}-J\frac{x}{24} \\ &+3J\frac{x}{27}-4J\frac{x}{28}+3J\frac{x}{30}-4J\frac{x}{32}+3J\frac{x}{33}-J\frac{x}{36} \\ &+\ldots \\ &+\ldots \end{aligned},\]
we shall always have, when
\[x=(k^2+k)i,\quad\theta_kx=\frac{x^2}{2(k^2+k)},\]
and when
\[x=(k^2+k)i-1,\quad\theta_kx=\frac{(x+1)^2}{2(k^2+k)},\]
and whatever the residue of \(x\) modulo \(k^2+k\), we can calculate the value of \(\theta_kx\). Finally, if \(x\) is any positive quantity, we find
\[\theta_kx=\text{ or }>\frac{x^2-x}{2(k^2+k)},\quad\theta_kx=\text{ or }<\frac{x^2+2x+1}{2(k^2+k)}.\]

\UnitStart{3}{PAPER 3}{3. Note on Legendre's Theorem Cited in a Note Published in the Comptes Rendus}
\NFolio{S4}{88}\PaperTitle{Note on Legendre's Theorem Cited in a Note Published in the \emph{Comptes Rendus}}
\SourceLine{\emph{Comptes Rendus}, \textsc{xcvi}. (1883), pp. 463--465.}
Legendre's theorem, cited by Messrs. de Jonquières and Lipschitz, is an immediate consequence of a well-known theorem in logic, which, \emph{put into concrete form}, amounts to saying that, if \(A\), \(B\), \(C\), \(\ldots\) are bodies capable of intersecting one another, contained in a vessel of water, and if \(a\), \(ab\), \(abc\), \(\ldots\) stand symbolically for the volumes of \(A\), of the part common to \(A\) and \(B\), of the part common to \(A\), \(B\), \(C\), \(\ldots\), then the volume of liquid displaced by all the bodies together will be
\[\Sigma a-\Sigma ab+\Sigma abc-\ldots..\]

Consequently, this theorem can be generalized without limit, and I shall give just one example.

Let us call the primes that do not exceed \(n\) the primes subordinate to \(n\), and distinguish those greater than \(\surd n\) as superior.

Legendre's theorem amounts to saying that, if \(p_1\), \(p_2\), \(\ldots\), \(p_i\) are the primes subordinate to \(\surd n\), the number of superior primes subordinate to \(n\), increased by one, is equal to
\[n-\Sigma\left(\frac{n}{p_1}\right)+\Sigma\left(\frac{n}{p_1p_2}\right)-\Sigma\left(\frac{n}{p_1p_2p_3}\right)+\ldots..\]

Now let us denote the function \(\frac{1}{2}x(x+1)\) by \(\Delta x\); then we shall have the theorem that the \emph{sum} of the superior primes subordinate to \(n\), increased by one, is equal to
\[\Delta n-\Sigma p_1\Delta\left(\frac{n}{p_1}\right)+\Sigma p_1p_2\Delta\left(\frac{n}{p_1p_2}\right)-\ldots..\]

For example, if \(n=11\), the superior primes subordinate to 11 will be 5, 7, 11, and the primes subordinate to \(\surd n\) are 2, 3.

\NFolio{S4}{89}So we ought to find, and in fact we do find,
\[(11.12)-2(5.6)-3(3.4)+6(1.2)=2(1+5+7+11).\]

I take this opportunity to say that I have had the value of \(J(n)\), the “totient-sum of \(n\),” calculated for every integer value of \(n\) up to 500, and I find that without a single exception \(J(n)\) is always greater than \(\frac{3}{\pi^2}(n^2)\) and less than \(\frac{3}{\pi^2}(n+1)^2\).

It remains to prove that these limits apply universally to any integer \(n\).

The theorem on \emph{totient-sums} given in the preceding number of the \emph{Comptes Rendus} can be extended without limit, in a way entirely analogous to the extension given above of Legendre's theorem on prime numbers. Let us call, for example, \(u(j)\) the sum of all the numbers prime to and less than \(j\), and \(Uj\) the sum
\[u(1)+u(2)+\ldots+u(j).\]

We easily establish the identity
\[\sum_{r=\infty}^{r=1}\Delta\left(E\frac{j}{r}\right)u(r)=\frac{1}{6}j(j+1)(j+2),\]
where \(\Delta x\) denotes the triangular number \(\frac{1}{2}x(x+1)\), and with this theorem, using, as in the theory of totient-sums, the principle of harmonic division and writing
\[Vj=Uj-2U\frac{j}{2}+3U\frac{j}{3}-4U\frac{j}{4}+5U\frac{j}{5}-\ldots,\]
we readily deduce
\[Vj=\frac{j^3}{12}-\frac{j}{3}\text{ when }j\text{ is even,}\]
\[Vj=\frac{(j+1)^3}{12}+\frac{j+1}{6}\text{ when }j\text{ is odd, etc.}\]

In my Note \emph{Sur le nombre des fractions ordinaires inégales}, etc., I omitted to say that the equation
\[\sum_rE\frac{j}{r}Tr=\frac{j^2+j}{2}\]
can be written in the form
\[Jj+J\frac{j}{2}+J\frac{j}{3}+J\frac{j}{4}+\ldots=\frac{j^2+j}{2}.\tag{1}\]

\NFolio{S4}{90}Similarly, the equation
\[\Sigma\Delta E \frac{j}{r} u(r) = \frac{j(j+1)(j+2)}{6}\]
is equivalent to the equation
\[Uj + 2U\frac{j}{2} + 3U\frac{j}{3} + 4U\frac{j}{4} + \ldots = \frac{j(j+1)(j+2)}{6}. \tag{2}\]

It is easy to prove, with the aid of equations (1) and (2), that the asymptotic values of \(\frac{Jj}{j^2}\) and \(\frac{Uj}{j^3}\) as \(j\) grows indefinitely large are \(\frac{3}{\pi^2}\) and \(\frac{1}{\pi^2}\), respectively.

Cauchy and Messrs. Halphen and Lucas have written on \emph{Farey series}. It is therefore well to point out that \(Jj\) is the number of fractions and \(Uj\) the sum of the numerators of the fractions in such a series for which the given limit is \(j\).

\UnitStart{4}{PAPER 4}{4. On the Indefinite Product 1 - x . 1 - x² . 1 - x³ …}
\NFolio{S4}{91}\PaperTitle{On the Indefinite Product \(1 - x . 1 - x^2 . 1 - x^3 \ldots\)}
\SourceLine{\emph{Comptes Rendus}, \textsc{xcvi}. (1883), p. 674.}
In the \emph{Johns Hopkins Circular}, in the February issue, there is an explanation of a \emph{graphical} method for converting continued products into series. I applied this method to get the known formula (Cayley, \emph{Elliptic Functions}, p. 296)
\[\begin{aligned} &\frac{1}{1 - ax . 1 - ax^2 . 1 - ax^3 \ldots} \\ &\quad = 1 + \frac{xa}{1 - x . 1 - ax} + \frac{x^4a^2}{1 - x . 1 - x^2 . 1 - ax . 1 - ax^2} \\ &\quad + \frac{x^9a^3}{1 - x . 1 - x^2 . 1 - x^3 . 1 - ax . 1 - ax^2 . 1 - ax^3} + \ldots. \end{aligned}\]

I asked myself what expression I would get by applying the same graphical construction (or dissection) (which gives the formula quoted above) to the product \(1 + ax . 1 + ax^2 . 1 + ax^3 \ldots\), and I found the following expression without any difficulty:
\[\begin{aligned} &1 + xa \frac{1 + ax^2}{1 - x} + x^5a^2 \frac{1 + ax . 1 + ax^4}{1 - x . 1 - x^2} + \ldots \\ &\quad + x^{\frac{3j^2 - j}{2}} a^j \frac{1 + ax . 1 + ax^2 \ldots 1 + ax^{j-1}}{1 - x . 1 - x^2 \ldots 1 - x^{j-1}} . \frac{1 + ax^{2j}}{1 - x^j} + \ldots. \end{aligned}\]

By setting \(a = -1\), we get
\[\begin{aligned} &1 - x . 1 - x^2 . 1 - x^3 \ldots \\ &\quad = 1 - x(1 + x) + x^5(1 + x^2) + \ldots + (-)^j x^{\frac{3j^2 - j}{2}} (1 + x^j) + \ldots. \end{aligned}\]

This is Euler's well-known theorem, which, from this point of view, is only a corollary of a more general theorem.

By the same method, I get the series for the \emph{theta} functions and much more general series, without any algebraic calculation at all.

\UnitStart{5}{PAPER 5}{5. On a Theorem of Partitions}
\NFolio{S4}{92}\PaperTitle{On a Theorem of Partitions}
\SourceLine{\emph{Comptes Rendus}, \textsc{xcvi}. (1883), pp. 674, 675.}
Let \(s_1\), \(s_2\), \(\ldots\), \(s_i\) be sequences of consecutive numbers such that in none of them does the least term exceed the greatest term of the preceding sequence by more than one; it is understood that \(i\) may be one and that any sequence may reduce to a single term. We may look on this system of sequences as a partition of the sum of all the numbers they contain: then we shall have the following theorem:

\emph{The number of systems of \(i\) sequences of consecutive numbers whose sum is \(N\) is the same as the number of partitions of \(N\) that can be formed with repetitions of \(i\) odd numbers.} As an example, setting \(N = 10\) and \(i = 1\), \(2\), \(3\) successively, we shall have on one side the various groups of partitions
\[\begin{array}{cccc} 10 & 9, 1 & 1, 2, 7 & 1, 3, 6 \\ 1, 2, 3, 4 & 8, 2 & 2, 3, 5 & \\ & 7, 3 & 1, 4, 5 & \\ & 6, 4 & & \end{array},\]
and on the other (using a superscript to indicate how many times its base is repeated),
\[\begin{array}{cccc} 5^2 & 9, 1 & 3^3, 1 & 1^2, 3, 5 \\ 1^{10} & 7, 3 & 3^2, 1^4 & \\ & 7, 1^3 & 3, 1^7 & \\ & 5, 1^5 & & \end{array}.\]

By adding together the equations that, for the same value of \(N\), correspond to all possible values of \(i\), we come back to Euler's well-known theorem that \emph{the number of partitions of \(N\), excluding only repetitions, is the same as the number of its partitions excluding only even numbers}. So we may look on this last theorem as a corollary of a much deeper theorem, which is by no means easy to prove except in the simplest case, that is, when there is only one sequence. In that case the theorem can be stated by saying that \emph{the number of sequences of consecutive numbers whose sum is \(N\) is equal to the number of odd divisors of \(N\)}.

\UnitStart{6}{PAPER 6}{6. Graphical Proof of Euler's Theorem on the Partition of Pentagonal Numbers}
\NFolio{S4}{93}\PaperTitle{Graphical Proof of Euler's Theorem on the Partition of Pentagonal Numbers}
\SourceLine{\emph{Comptes Rendus}, \textsc{xcvi}. (1883), pp. 743--745.}
Any partition of \(n\) can be represented by an array of points uniformly distributed in a plane and bounded by two straight lines. Thus, for example, the following arrangement:
\[\begin{matrix} \bullet & \bullet & \bullet & \bullet & \bullet & \bullet & \bullet \\ \bullet & \bullet & \bullet & \bullet & \bullet & & \\ \bullet & \bullet & \bullet & \bullet & \bullet & & \\ \bullet & \bullet & \bullet & & & & \\ \bullet & \bullet & & & & & \end{matrix}\]
will be the graphical representation of the partition of the number \(22\) into the parts
\[7, 5, 5, 3, 2.\]
But such an arrangement of points can, further, be divided into a square and two groups that I shall call the \emph{side} and \emph{lower} groups. Thus the arrangement written above can be divided into a square of nine points, a side group of eight, and a lower group of five.

Let us consider the partitions of \(n\) into \(j\) \emph{unequal} parts. All the arrangements of points corresponding to these partitions can be classified by the length of the side of the corresponding square, which I shall call \(\theta\). Then, for a given value of \(\theta\), the side group must contain either \(\theta\) or \(\theta - 1\) rows of points, for otherwise there would be equal parts in the arrangement. In the first case, the number of columns in the lower group may be any number, but not greater than \(\theta\); in the second case, it cannot be greater than \(\theta - 1\). Thus, recalling that the number of partitions of \(\nu\) into \(\theta\) unequal parts is the coefficient of \(x^\nu\) in the expansion of
\[\frac{x^{\frac{\theta^2 + \theta}{2}}}{1 - x . 1 - x^2 \ldots 1 - x^\theta},\]
and that the number of partitions of \(\nu\) into \(j - \theta\) unequal parts not greater than \(\theta\) is the coefficient of \(x^\nu a^{j-\theta}\) in the expansion of
\[(1 + ax)(1 + ax^2) \ldots (1 + ax^\theta),\]
we see that when the number of rows in the side group is \(\theta\), the \NFolio{S4}{94}total number of arrangements of \(n\) into \(j\) unequal parts corresponding to this kind of division will be the coefficient of \(x^{n-\theta^2}a^{j-\theta}\) in the expansion of
\[\frac{1 + ax . 1 + ax^2 \ldots 1 + ax^\theta}{1 - x . 1 - x^2 \ldots 1 - x^\theta} x^{\frac{\theta^2 + \theta}{2}}.\]
Similarly, the number of partitions corresponding to the second supposition will be the coefficient of \(x^{n-\theta^2}a^{j-\theta}\) in the expansion of
\[\frac{1 + ax . 1 + ax^2 \ldots 1 + ax^{\theta-1}}{1 - x . 1 - x^2 \ldots 1 - x^{\theta-1}} x^{\frac{\theta^2 - \theta}{2}}.\]

By giving \(\theta\) all values from \(1\) to infinity, we get all the partitions of \(n\) into \(j\) unequal parts. The cases where \(\theta\) exceeds \(j\) present nothing exceptional, for in these cases the coefficient of \(a^{j-\theta}\) in the two generating functions will be zero.

Now the coefficient of \(x^{n-\theta^2}a^{j-\theta}\) in each of these two functions is the same as the coefficient of \(x^n a^j\) in the products we get by multiplying them by \(x^{\theta^2}a^\theta\).

By comparing the coefficients of \(x^n a^j\) for every value of \(n\) and \(j\), we therefore find
\[\begin{aligned} &(1 + xa)(1 + x^2a)(1 + x^3a) \ldots \\ &\quad = 1 + \frac{1 + ax}{1 - x} x^2a + \frac{1 + ax . 1 + ax^2}{1 - x . 1 - x^2} x^7a^2 + \ldots \\ &\quad + \frac{1 + ax . 1 + ax^2 \ldots 1 + ax^\theta}{1 - x . 1 - x^2 \ldots 1 - x^\theta} x^{\frac{3\theta^2 + \theta}{2}} a^\theta + \ldots \\ &\quad + xa + \frac{1 + ax}{1 - x} x^5a^2 + \ldots \\ &\quad + \frac{1 + ax . 1 + ax^2 \ldots 1 + ax^{\theta-1}}{1 - x . 1 - x^2 \ldots 1 - x^{\theta-1}} x^{\frac{3\theta^2 - \theta}{2}} a^\theta + \ldots. \end{aligned}\]

On setting \(a = -1\), we thus get
\[1 - x . 1 - x^2 . 1 - x^3 \ldots = 1 - x - x^2 - \ldots + (-)^\theta \left( x^{\frac{3\theta^2 - \theta}{2}} + x^{\frac{3\theta^2 + \theta}{2}} \right) + \ldots,\]
which is Euler's theorem.

By bringing the two series together into one, we get, for the general case,
\[\begin{aligned} &(1 + xa)(1 + x^2a)(1 + x^3a) \ldots \\ &= 1 + \frac{1 + ax^2}{1 - x} xa + \frac{1 + ax . 1 + ax^4}{1 - x . 1 - x^2} x^5a^2 + \frac{1 + ax . 1 + ax^2 . 1 + ax^6}{1 - x . 1 - x^2 . 1 - x^3} x^{12}a^3 + \ldots, \end{aligned}\]
that is, the equation I gave in the preceding Note.

I must say that it was Mr. Durfee, a student in Baltimore, who first (in an altogether different problem) used the kind of decomposition of a \emph{regular array} of points into a square and two supplementary groups that I made use of in the preceding analysis (see \emph{Johns Hopkins Circular},).

\UnitStart{7}{PAPER 7}{7. Graphical Proof of a Theorem of Euler's Concerning Partitions of Numbers}
\NFolio{S4}{95}\PaperTitle{Graphical Proof of a Theorem of Euler's Concerning Partitions of Numbers}
\SourceLine{\emph{Comptes Rendus}, \textsc{xcvi}. (1883), pp. 1110--1112.}
As confirmation of the power of the graphical method applied to the theory of partitions, the following proof of a theorem that I believe to be new will not, I hope, be altogether without interest to geometers; for it would be rather difficult, it seems to me, to find a direct analytical proof by comparing generating functions, as one ordinarily does for theorems of this kind.

Euler found easily, by comparing such functions, that the number of partitions of \(n\) into odd numbers is the same as the number of partitions of \(n\) into unequal numbers; I make this theorem more precise by adding that the number of partitions of \(n\) into odd numbers that fall into \(i\) groups, one for each distinct number, is equal to the number of partitions of \(n\) into \(i\) wholly distinct sequences of consecutive numbers.

Let us call a partition into odd numbers \(U\) and a partition into unequal numbers \(V\).

I say that we can pass from \(U\) to \(V\) by the following method. Suppose, for example, that \(U\) is the partition \(11.11.7.7.7.5\).

I form two regular arrays of points by taking in one of them, on each row, a number of points equal to \(\frac{11 + 1}{2}\), \(\frac{11 + 1}{2}\), \(\frac{7 + 1}{2}\), \(\frac{7 + 1}{2}\), \(\frac{7 + 1}{2}\), \(\frac{5 + 1}{2}\), and forming the other array by diminishing each of these numbers of points by one. We thus form these two arrays:
\[\overset{1.}{\overbrace{\begin{matrix} \bullet & \bullet & \bullet & \bullet & \bullet & \bullet \\ \bullet & \bullet & \bullet & \bullet & \bullet & \bullet \\ \bullet & \bullet & \bullet & \bullet & & \\ \bullet & \bullet & \bullet & \bullet & & \\ \bullet & \bullet & \bullet & \bullet & & \\ \bullet & \bullet & \bullet & & & \end{matrix}}} \quad \overset{2.}{\overbrace{\begin{matrix} \bullet & \bullet & \bullet & \bullet & \bullet \\ \bullet & \bullet & \bullet & \bullet & \bullet \\ \bullet & \bullet & \bullet & & \\ \bullet & \bullet & \bullet & & \\ \bullet & \bullet & \bullet & & \\ \bullet & \bullet & & & \end{matrix}}},\]
and, by counting the points in the successive \emph{angles} of each figure, we get 11, 9, 5, 2 in one and 10, 8, 3 in the other; putting them together, we get the partition
\[11.10.9.8.5.3.2,\]
which is a \(V\).

\NFolio{S4}{96}Now it is easy to see that by this method of transformation \(U\) becomes \(V\), and we can prove (by constructing a certain system of linear equations) that for any given \(V\) we can find one and only one \(U\) that will be transformed into that \(V\), so there is a one-to-one correspondence between all the \(U\)'s and all the \(V\)'s, which serves to prove Euler's original theorem. But if that were the object of this inquiry, this method of transformation would be wasted effort, for there is a quite different and infinitely simpler method of establishing such a correspondence: it will be found explained in the forthcoming issue of the \emph{American Journal of Mathematics}. The use of this particular method of setting up the correspondence lies in this: the \(V\) thus conjugate to a \(U\) will contain the same number of distinct sequences of consecutive numbers as the \(U\) contains distinct odd numbers; that is, the number of unequal rows (say \(i\)) in either array of points is always equal to \(j\), the number of distinct sequences obtained by proceeding as explained above. The proof is easy; for if we remove the outer angle from each of the arrays, we shall readily see that four cases present themselves: in one of these cases, \(j\) does not change in value as a result of the change made in the two arrays; in another, \(j\) will decrease by two, and in the two intermediate cases, by only one. These cases correspond to the four possibilities that arise from combining the suppositions that the first two rows or the first two columns in either array are or are not equal to one another; so we shall readily see that \(j\) and \(i\) will always be diminished by the same amount, whether \(0\), \(1\) or \(2\), and consequently \(i - j\) will be \emph{constant}; if we remove the angles of the two arrays one after the other until we reach an array of one or another of the following four forms:
\[\overset{1.}{\overbrace{\begin{matrix} \bullet & \bullet & \bullet & \bullet & \bullet \\ \bullet & & & & \\ \bullet & & & & \\ \bullet & & & & \\ \bullet & & & & \end{matrix}}} \quad \overset{2.}{\overbrace{\begin{matrix} \bullet & \bullet & \bullet & \bullet & \bullet & \bullet \\ & & & & & \\ & & & & & \\ & & & & & \\ & & & & & \end{matrix}}} \quad \overset{3.}{\begin{matrix} \bullet \\ \bullet \\ \bullet \\ \bullet \\ \bullet \end{matrix}} \quad \overset{4.}{\begin{matrix} \bullet \\ \\ \\ \\ \\ \end{matrix}},\]
in which \(i = 2\), \(j = 2\); \(i = 1\), \(j = 1\); \(i = 1\), \(j = 1\); \(i = 1\), \(j = 1\), respectively, we shall thus always have \(i = j\), so that there is a one-to-one correspondence between the partitions of the same number \(n\) that contain exactly \(i\) odd numbers, repeated (or not) at will, and those that contain exactly \(i\) distinct sequences of consecutive numbers, and consequently there will be as many of the one as of the other: which is the theorem I wished to prove.

\UnitStart{8}{PAPER 8}{8. On a Theorem on Partitions of Complex Numbers Contained in a Theorem of Jacobi}
\NFolio{S4}{97}\PaperTitle{On a Theorem on Partitions of Complex Numbers Contained in a Theorem of Jacobi}
\SourceLine{\emph{Comptes Rendus}, \textsc{xcvi}. (1883), pp. 1276--1280.}
In Crelle's \emph{Journal}, vol. xxxii. p. 166, Jacobi remarks that the expansion of \(\Theta_1 x\) in a series gives rise to a theorem that I express as follows.

\emph{Let \(a\) and \(b\) be two quantities, \(c = a + b\); then the infinite product}
\[(1 \mp q^a)(1 \mp q^b)(1 - q^c)(1 \mp q^{a+c})(1 \mp q^{b+c})(1 - q^{2c}) \ldots = \sum_{-\infty}^{+\infty} (\mp)^i q^{\frac{i^2c + i(a-b)}{2}}.\]

Since this theorem is true for infinitely many values of \(\frac{a}{b}\), it must, by its very form, be true when \(a\) and \(b\) are entirely arbitrary symbols, and it is easy to see that to show it in this universal sense we need only state a certain theorem about complex numbers. Here is the statement:

\emph{Let \(C\), \(B\), \(A\) denote complex numbers of the forms \(fc\), \(fc + b\), \(fc + a\), where \(f\) is either zero or any positive integer.}

\emph{Consider an arrangement made up of unrepeated \(C\)'s, \(B\)'s, and \(A\)'s, or of \(C\), \(B\), \(A\) taken singly or combined two kinds at a time, excluding the arrangements (which I call exceptional) that contain only \(B\)'s forming an arithmetical progression whose last term is \(b\) and whose common difference is \(c\), or only \(A\)'s forming a similar progression whose last term is \(a\).}

\emph{By the major character and the minor character of such an arrangement, I mean the evenness or oddness of the} total \emph{number of terms and of the number of \(C\)'s it contains. I say that with each (nonexceptional) arrangement we can associate another of the same kind whose elements (the \(A\), \(B\), \(C\)) have the same total sum, but whose characters are both opposite.}

The proof will be clearer if we use the following notation. Letting \(X\) stand for a series of terms, I shall use \(\dot{X}\) and \(\underset{\cdot}{X}\) to denote the highest and \NFolio{S4}{98}lowest terms of the series, and, using \(Y\) or \(Z\) for a symbol either unmarked or bearing any marks, I use the notations
\[Y = 0, \quad Y + Z = 0, \quad Y > 0, \quad Y + Z > 0\]
to mean that the \(Y\)'s are absent, that the \(Y\)'s and the \(Z\)'s are both absent, that the \(Y\)'s are not absent, and that the \(Y\)'s and the \(Z\)'s are not both absent.

I divide the \(B\)'s (of any arrangement) into two kinds, \({}'B\) and \(B'\), where \({}'B\) stands for a \(B\) belonging to the arithmetical progression (the longest we can form) beginning with the greatest \(B\), and \(B'\) for the other \(B\)'s in the arrangement.

In the same way I divide the \(A\)'s into \({}_{,}A\) and \(A_{,}\); \(A_{,}\) denotes an \(A\) belonging to the longest arithmetical progression we can form whose least term is \(a\) (so that, if the arrangement contains no \(a\), \(A_{,}\) is absent), and \({}_{,}A\) denotes the other \(A\)'s in the arrangement.

Finally, a dot midway up a symbol, on the right or left, will denote that symbol diminished or increased, respectively, by \(c\).

We see that in this notation the exceptional arrangements are expressed as follows: those in one of the two classes by the conditions \({}'\underset{\cdot}{B} - b = 0\) together with \(A + C = 0\), and the others by the conditions \(B = 0\) together with \({}_{,}A + C = 0\).

I divide the nonexceptional arrangements into three classes, whose conditions are respectively as follows:

First class:
\[{}'\underset{\cdot}{B} - b > 0 \text{ or } ({}'\underset{\cdot}{B} - b = 0 \text{ with } \underset{\cdot}{C} - c \leqq {}'\dot{B} - b).\]

Second class:
\[{}'\underset{\cdot}{B} - b = 0 \text{ with } (\underset{\cdot}{C} - c > {}'\dot{B} - b \text{ or } C = 0, \text{ but } A + C > 0)\]
or
\[B = 0 \text{ with } (A = 0 \text{ or } \underset{\cdot}{A} - a \Egt \underset{\cdot}{C}).\]

Third class:
\[B = 0 \text{ with } A > 0 \text{ and } \underset{\cdot}{A} - a < \underset{\cdot}{C} \text{ and } {}_{,}A + C > 0.\]

All possible suppositions are covered by these tables of exceptional and nonexceptional arrangements.

To each of the three classes of the latter I shall assign an operator that can be applied to every arrangement of the class and that will transform it into another arrangement belonging to the same class; applied twice in succession, this procedure will reproduce the arrangement we operate on; it will leave the sum of the elements unchanged, but reverse each of the two characters. That is, each of the three operators I am about to define and shall call \(\phi\), \(\psi\), \(\vartheta\) must \NFolio{S4}{99}satisfy five conditions that we may call \emph{catholicity}, \emph{homoeogenesis}, \emph{mutuality}, \emph{inertia}, and \emph{enantiotropy}.

1. \(\phi\) means that, if \(C=0\) or \(\underset{\cdot}{C}-c>{}'\dot{B}-{}'\underset{\cdot}{B}\), we are to form a new \(C\) by substituting \({}'B\cdot\) (that is, its value diminished by \(c\)) for each \({}'B\), and restore the original inertia by adding together the \(c\)'s so subtracted to form a new \(C\), and that otherwise \(\underset{\cdot}{C}\) is to be broken up into single \(c\)'s, one of which we add to the first \({}'B\) (the greatest \(B\)), one to the second \({}'B\), and so on until we have used up all the \(c\)'s at our disposal.

2. \(\psi\) means that, if \(B>0\) and \(C=0\), or \(\underset{\cdot}{C}>{}'\dot{B}+A\), we are to form a new \(C\) by substituting the sum of \({}'\dot{B}\) and \(A\) for those two terms, and that otherwise \(\underset{\cdot}{C}\) is to be broken up into \({}'\cdot\dot{B}\) and \(A\) if \(B>0\), and into \(b\) and \(A\) if \(B=0\).

3. \(\vartheta\) means that, if \(C=0\) or \(\underset{\cdot}{C}+\dot{A}_{,}=>{}_{,}\underset{\cdot}{A}\), we must break up \({}_{,}\underset{\cdot}{A}\) into \(\cdot\dot{A}_{,}\) and \(C\), or into \(a\) and \(C\), according as \(A_{,}>\text{or}=0\), and that otherwise we must substitute the sum of \(\underset{\cdot}{C}\) and \(\dot{A}_{,}\) for those two terms. By studying the conditions of the three classes we shall be satisfied that \(\phi\), \(\psi\), \(\vartheta\) all have the five required attributes; the proof is made easier if we suppose that, within each series of \(C\)'s, \(B\)'s, and \(A\)'s, taken separately, the terms are arranged in regular order of magnitude according to the multiple of \(c\) that enters into each.

If we give \(a\) and \(b\) numerical values (which we are always free to do), and in particular the values 1 and 2, respectively, we come back to Euler's theorem, but (and this is worth noting) the correspondence given by the general procedure applied to this case will in no way be identical to the correspondence given by Franklin's procedure. In fact, the exceptional arrangements will not be the same in the two methods: under Franklin's procedure the arrangements that cannot be conjugated are of the form
\[i, i+1, \ldots, 2i-1 \text{ or } i+1, i+2, \ldots, 2i,\]
whereas the present method will give as unconjugated the arrangements of the form
\[1, 4, \ldots, 3i-2 \text{ or } 2, 5, \ldots, 3i-1.\]
The method used here will itself always give two entirely distinct systems of correspondence, the one not set out here being obtained by interchanging \(a\), \(A\) and \(b\), \(B\), for the method does not operate symmetrically on these two sets of letters.

This case is analogous to that of the perspective correspondence between two triangles, which can be single or triple, as I have shown elsewhere. Jacobi, in the passage cited, remarks that for \(a=1\), \(b=2\), using the upper sign (\(\mp\)) in his theorem, we come back to \NFolio{S4}{100}Euler's theorem and that, in the case of \(a = 1\), \(b = 1\), using the lower sign, we come back to a theorem given (long ago) by Gauss. We may add that, if with this supposition we use the upper sign, we get \(0 = 0\), but if we write \(a = 1 - \epsilon\), \(b = 1\), making \(\epsilon\) infinitesimal, we come upon (curiously enough) Jacobi's own equation,
\[(1 - q)^3(1 - q^2)^3(1 - q^3)^3 \ldots = 1 - 3q + 5q^3 - 7q^6 + \ldots..\]

Since I have introduced the name of the author of the \emph{Fundamenta nova}, let me point out that, in the two lines just before the last on the next-to-last page of that immortal work, there is a theorem equivalent to the equation
\[\frac{q}{1 + q} - \frac{q^3}{1 + q^3} + \frac{q^5}{1 + q^5} - \ldots = \frac{q}{1 + q} - \frac{q^{1+2}}{1 + q^2} + \frac{q^{1+2+3}}{1 + q^3} - \ldots;\]
now, the first case of the theorem entitled \emph{Sur un théorème d'Euler}, contained in a preceding Note in the \emph{Comptes Rendus}, states that the number of arithmetical series with which we can express \(n\) is equal to the number of odd divisors of \(n\), a consideration that leads at once to a consequence that one could hardly fail to notice (but which Mr. Franklin did, in fact, notice first), and which is expressed by the equation
\[\frac{q}{1 - q} + \frac{q^3}{1 - q^3} + \frac{q^5}{1 - q^5} + \ldots = \frac{q}{1 - q} + \frac{q^{1+2}}{1 - q^2} + \frac{q^{1+2+3}}{1 - q^3} + \ldots,\]
an equation very like the other and which can be combined with it to give rise to four other equations of the same kind.

It goes without saying that the theorem that forms the principal subject of this Note, on setting \(a = 1\) and treating \(b\) as an arbitrary quantity, contains or at least leads directly to the expansion of \(\Theta_1 x\), of which Jacobi took it to be a consequence.

\UnitStart{9}{PAPER 9}{9. On the Number of Fractions Contained in any “Farey Series” of which the Limiting Number is Given}
\NFolio{S4}{101}\PaperTitle{On the Number of Fractions Contained in any “Farey Series” of which the Limiting Number is Given}
\SourceLine{\emph{Philosophical Magazine}, \textsc{xv}. (1883), pp. 251--257; \textsc{xvi}. (1883), pp. 230--233.}
A \emph{Farey series} (“suite de Farey”) is a system of all the unequal vulgar fractions arranged in order of magnitude, the numerator and denominator of which do not exceed a given number.

The first scientific notice of these series appeared in the \emph{Philosophical Magazine}, Vol. \textsc{xlvii}. (1816), pp. 385, 386. In 1879 Mr Glaisher published in the \emph{Philosophical Magazine} (pp. 321--336) a paper on the same subject containing a proof of their known properties, an important extension of the subject to series in which the numerators and denominators are subject to distinct limits, and a bibliography of Mr Goodwyn's tables of such series. Finally, in 1881 Sir George Airy contributed a paper also to the \emph{Philosophical Magazine} of that year, in which he refers to a table calculated by him “some years ago,” and printed in the Selected Papers of the \emph{Transactions} of the Institution of Civil Engineers, which is in fact a Farey table with the logarithms of the fractions appended to each of them. Previous tables had only given the decimal values of such fractions. The drift of this paper is to point out a caution which it is necessary to observe in the use of such tables, and which limits their practical utility: this arises from the fact of the differences receiving a very large augmentation in the immediate neighbourhood of the fractions which are a small aliquot part of unity---a fact which may be inferred \emph{à priori} from the well-known law discovered by Farey applicable to those differences, but to which the author of the paper makes no allusion.

In addition to the tables of Farey series by Goodwyn, Wucherer, an anonymous author mentioned in the Babbage Catalogue, and Gauss, referred to by Mr Glaisher in his Report to the Bradford Meeting of the British Association (1873), may be mentioned one contained in Herzer's \emph{Tabellen} \NFolio{S4}{102}(Basle, 1864) with the limit 57, and another in Hrabak's \emph{Tabellen-Werk} (Leipsic, 1876), in which the limit is taken at 50.

The writers on the theory are:---Cauchy (as mentioned by Mr Glaisher), who inserted a communication relating to it in the \emph{Bulletin des Sciences par la Société Philomathique de Paris}, republished in his \emph{Exercices de Mathématiques}; Mr Glaisher himself (\emph{loc. cit.}); M. Halphen, in a recent volume of the Proceedings of the Mathematical Society of France; and M. Lucas, in the next following volume of the same collection. I am indebted to my friend and associate Dr Story for these later references.

For theoretical purposes it is desirable to count \(\frac{1}{1}\) as one of the fractions in a Farey series. The number of such fractions for the limit \(j\) then becomes identical with the sum of the \emph{totients} of all the natural numbers up to \(j\) inclusive---a totient to \(x\) (which I denote by \(\tau x\)) meaning the number of numbers less than \(x\) and prime to it. Such sum, that is, \(\sum_{x=j}^{x=1} \tau x\), I denote by \(Tj\). My attention was called to the subject by this number \(Tj\) expressing the number of terms in a function whose residue (in Cauchy's sense) is the generating function to any given simple denumerant (see \emph{American Journal of Mathematics},); and I became curious to know something about the value of \(Tj\). I had no difficulty in finding a functional equation which serves to determine its limits (see \emph{Johns Hopkins University Circular}, Jan. and Feb. 1883). The most simple form of that equation (omitted to be given in the \emph{Circular}) is
\[Tj + T\frac{j}{2} + T\frac{j}{3} + T\frac{j}{4} + T\frac{j}{5} + \ldots = \frac{j^2 + j}{2},\]
(where, when \(x\) is a fraction, \(Tx\) is to be understood to mean \(Tj\), \(j\) being the integer next below \(x\)); and from this it is not difficult to deduce by strict demonstration that \(Tj/j^2\), when \(j\) increases indefinitely, approximates indefinitely near to \(3/\pi^2\).

I have subsequently found that if \(ux\) be used to denote the sum of all the numbers inferior and prime to \(x\), and \(Uj = \sum_{x=j}^{x=1} ux\), then
\[Uj + 2U\frac{j}{2} + 3U\frac{j}{3} + 4U\frac{j}{4} + \ldots = \frac{j(j+1)(j+2)}{3}\]
(where \(Ux\), when \(x\) is a fraction, means the \(U\) of the integer next inferior to \(x\)). From this equation it is also possible to prove that \(Uj/j^3\), when \(j\) becomes indefinitely great, approximates to \(1/\pi^2\). \(Uj\), it may be well to notice, is the sum of all the numerators of the fractions in a Farey series whose limit is \(j\), just as \(Tj\) is the number of these fractions.

In the annexed Table the value of \(\tau x\) (the totient), of \(Tx\) (the sum-totient), and of \(3/\pi^2 . x^2\) is calculated for all the values of \(x\) from \(1\) to \(1000\); and the \NFolio{S4}{103}remarkable fact is brought to light that \(Tx\) is always greater than \(3/\pi^2 . x^2\) (the number opposite to it), and less than \(3/\pi^2 . (x + 1)^2\), the number which comes after the following one in the same table.

I have calculated in my head the first few values of \(Ux\), and find (if I have made no mistake) that it obeys an analogous law, namely is always intermediate between \(1/\pi^2 . x^3\) and \(1/\pi^2 . (x + 1)^3\).

It may also be noticed that when \(n\) is a prime number, \(Tn\) is always nearer, and usually very much nearer, to the superior than to the inferior limit---as might have been anticipated from the circumstance that, when this is the case, in passing from \(n - 1\) to \(n\) the \(T\) receives an augmentation of \(n - 1\), whereas its average augmentation is only \(\frac{3}{\pi^2}(2n - 1)\).

In like manner and for a similar reason, when \(n\) contains several small factors \(Tn\) is nearer to the inferior than to the superior limit. For instance, when \(n = 210\), \(Tn = 13414\) and \(3/\pi^2 . n^2 = 13404\cdot79\).

\Center{\textsc{Table} \emph{of Totients, of Sum-totients, and of \(3/\pi^2\) into the Squares of all the Numbers from} 1 \emph{to} 1000 \emph{inclusive.}}
\begingroup\predisplaypenalty=10000\noindent \[\left[\frac{3}{\pi^2} = \cdot30396355\right].\]
\Wide{\footnotesize}{3.6pt}{\[
\]}\par\endgroup

\NFolio{S4}{109}\Center{\textsc{Table}\Fn{In the extended as well as in the original Table it will be seen that the sum-totient is always intermediate between \(3/\pi^2 . n^2\) and \(3/\pi^2 . (n + 1)^2\). \NPar The formula of verification applied at every tenth step to the \(T\) column precludes the possibility of the existence of other than typographical errors or errors of transcription. Accumulative errors are rendered impossible.} \emph{(continued).}}
\begingroup\predisplaypenalty=10000\noindent \Wide{\footnotesize}{3.6pt}{\[%
\]}\par\endgroup

\UnitStart{10}{PAPER 10}{10. On the Equation to the Secular Inequalities in the Planetary Theory}
\NFolio{S4}{110}\PaperTitle{On the Equation to the Secular Inequalities in the Planetary Theory}
\SourceLine{\emph{Philosophical Magazine}, \textsc{xvi}. (1883), pp. 267--269.}
\textsc{A very} long time ago I gave, in this \emph{Magazine}, a proof of the reality of the roots in the above equation, in which I employed a certain property of the square of a symmetrical matrix which was left without demonstration. I will now state a more general theorem concerning the \emph{product} of \emph{any} two matrices of which that theorem is a particular case. In what follows it is of course to be understood that the product of two matrices means the matrix corresponding to the \emph{combination} of two \emph{substitutions} which those matrices represent.

It will be convenient to introduce here a notion (which plays a conspicuous part in my new theory of multiple algebra), namely that of the \emph{latent roots} of a matrix---latent in a somewhat similar sense as vapour may be said to be latent in water or smoke in a tobacco-leaf. If from each term in the diagonal of a given matrix, \(\lambda\) be subtracted, the determinant to the matrix so modified will be a rational integer function of \(\lambda\); the roots of that function are the latent roots of the matrix; and there results the important theorem that the latent roots of any function of a matrix are respectively the same functions of the latent roots of the matrix itself: for example, the latent roots of the square of a matrix are the squares of its latent roots.

The latent roots of the product of two matrices, it may be added, are the same in whichever order the factors be taken. If, now, \(m\) and \(n\) be any two matrices, and \(M = mn\) or \(nm\), I am able to show that the sum of the products of the latent roots of \(M\) taken \(i\) together in every possible way is equal to the sum of the products obtained by multiplying every minor determinant of the \(i\)th order in one of the two matrices \(m\), \(n\) by its \emph{altruistic opposite} in the other: the reflected image of any such determinant, in respect to the principal diagonal of the matrix to which it belongs, is its \emph{proper} opposite, and the corresponding determinant to this in the other matrix is its \emph{altruistic opposite}.

\NFolio{S4}{111}The proof of this theorem will be given in my large forthcoming memoir on Multiple Algebra designed for the \emph{American Journal of Mathematics}.

Suppose, now, that \(m\) and \(n\) are transverse to one another, that is, that the lines in the one are identical with the columns in the other, and \emph{vice versâ}, then any determinant in \(m\) becomes identical with its altruistic opposite in \(n\); and furthermore, if \(m\) be a symmetrical matrix, it is its own transverse. Consequently we have the theorem (the one referred to at the outset of this paper) that the sum of the \(i\)-ary products of the latent roots of the square of a symmetrical matrix (that is, of the squares of the roots of the matrix itself) is equal to the sum of the squares of all the minor determinants of the order \(i\) in the matrix; whence it follows, from Descartes's theorem, that when all the terms of a symmetrical matrix are real, none of its latent roots can be \emph{pure} imaginaries, and, as an easy inference, cannot be \emph{any kind} of imaginaries; or, in other words, all the latent roots of a symmetrical matrix are real, which is Laplace's theorem.

I may take this opportunity of stating the important theorem that if \(\lambda_1\), \(\lambda_2\), \(\ldots \lambda_i\) are the latent roots of any matrix \(m\), then
\[\phi m = \Sigma \frac{(m - \lambda_2)(m - \lambda_3) \ldots (m - \lambda_i)}{(\lambda_1 - \lambda_2)(\lambda_1 - \lambda_3) \ldots (\lambda_1 - \lambda_i)} \phi\lambda\Sic{138}.\]

This theorem of course presupposes the rule first stated by Prof. Cayley (\emph{Phil. Trans.} 1857) for the addition of matrices.

When any of the latent roots are equal, the formula must be replaced by another obtained from it by the usual method of infinitesimal variation. If \(\phi m = m^{\frac{1}{\omega}}\), it gives the expression for the \(\omega\)th root of the matrix; and we see that the number of such roots is \(\omega^i\), where \(i\) is the order of the matrix. When, however, the matrix is \emph{unitary}, that is, all its terms except the diagonal ones are \emph{zeros}, or \emph{zeroidal}, that is, when all its terms are \emph{zeros}, this conclusion is no longer applicable, and a certain definite number of arbitrary quantities enter into the general expressions for the roots.

The case of the extraction of any root of a unitary matrix of the second order was first considered and successfully treated by the late Mr Babbage; it reappears in M. Serret's \emph{Cours d'Algèbre supérieure}. This problem is of course the same as that of finding a function \(\frac{ax + b}{cx + d}\) of any given order of periodicity. My memoir will give the solution of the corresponding problem for a matrix of any order. Of the many unexpected results which I have obtained by my new method, not the least striking is the \emph{rapprochement} which it establishes between the theory of Matrices and that of Invariants. The theory of invariance relative to associated Matrices includes and transcends that relative to algebraical functions.

\UnitStart{11}{PAPER 11}{11. On the Involution and Evolution of Quaternions}
\NFolio{S4}{112}\PaperTitle{On the Involution and Evolution of Quaternions}
\SourceLine{\emph{Philosophical Magazine}, \textsc{xvi}. (1883), pp. 394--396.}
\textsc{The} subject-matter of quaternions is really nothing more nor less than that of substitutions of the second order, such as occur in the familiar theory of quadratic forms. A linear substitution of the second order is in essence identical with a square matrix of the second order, the law of multiplication between one such matrix and another being understood to be the same as that of the composition of one substitution with another, and therefore depending on the order of the factors; but as regards the multiplication of three or more matrices, subject to the same associative law as in ordinary algebraical multiplication.

Every matrix of the second order may be regarded as representing a quaternion, and \emph{vice versâ}; in fact if, using \(i\) to denote \(\surd(-1)\), we write a matrix \(m\) of the second order under the form
\[\begin{matrix} a + bi, & c + di, \\ -c + di, & a - bi, \end{matrix}\]
we have by definition,
\[m = a\alpha + b\beta + c\gamma + d\delta,\]
where
\[\alpha = \begin{matrix} 1 & 0 \\ 0 & 1 \end{matrix}, \quad \beta = \begin{matrix} i & 0 \\ 0 & -i \end{matrix}, \quad \gamma = \begin{matrix} 0 & 1 \\ -1 & 0 \end{matrix}, \quad \delta = \begin{matrix} 0 & i \\ i & 0 \end{matrix}.\]
Now
\[\begin{gathered} \alpha^2 = \alpha, \quad \beta^2 = \gamma^2 = \delta^2 = -\alpha, \\ \alpha\beta = \beta\alpha = \beta, \quad \alpha\gamma = \gamma\alpha = \gamma, \quad \alpha\delta = \delta\alpha = \delta, \\ \beta\gamma = -\gamma\beta = \alpha\Sic{139}, \quad \gamma\delta = -\delta\gamma = \beta, \quad \delta\beta = -\beta\delta = \gamma; \end{gathered}\]
so that we may for \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), substitute \(1\), \(h\), \(k\), \(l\), four symbols subject to the same laws of self-operation and mutual interaction as unity and the three Hamiltonian symbols. Now I have given the universal formula for expressing any given function of a matrix of \emph{any} order as a rational function of that matrix and its latent roots; and consequently the \(q\)th power or root of any \NFolio{S4}{113}quadratic matrix, and therefore of any quaternion, is known. As far as I am informed, only the square root of a quaternion has been given in the text-books on quaternions, notably by Hamilton in his Lectures on Quaternions.

The latent roots of \(m\) are the roots of the quadratic equation
\[\lambda^2 - 2a\lambda + a^2 + b^2 + c^2 + d^2 = 0.\]
The general formula
\[\phi m = \Sigma\phi\lambda_1 \frac{(m - \lambda_2)(m - \lambda_3) \ldots (m - \lambda_i)}{(\lambda_1 - \lambda_2)(\lambda_1 - \lambda_3) \ldots (\lambda_1 - \lambda_i)};\]
where \(i\) is the order of the matrix \(m\), when \(i = 2\) and \(\phi m = m^{\frac{1}{q}}\), becomes
\[m^{\frac{1}{q}} = \frac{\lambda_1^{\frac{1}{q}} - \lambda_2^{\frac{1}{q}}}{\lambda_1 - \lambda_2} m - \frac{\lambda_2\lambda_1^{\frac{1}{q}} - \lambda_1\lambda_2^{\frac{1}{q}}}{\lambda_1 - \lambda_2},\]
where \(\lambda_1\), \(\lambda_2\) are the roots of the above equation. If \(\mu\) is the modulus of the quaternion, namely is \(\surd(a^2 + b^2 + c^2 + d^2)\), and \(\mu \cos \theta = a\), the latent roots \(\lambda_1\), \(\lambda_2\) assume the form
\[\mu (\cos \theta \pm i \sin \theta).\]
When the modulus is zero the two latent roots are equal to one another, and to \(a\), the scalar of the quaternion; so that in this case the ordinary theory of vanishing fractions shows that
\[m^{\frac{1}{q}} = a^{\frac{1}{q}} \left( \frac{m}{a}\Sic{140} + \frac{q - 1}{q} \right).\]
In the general case there are \(q^2\) roots of the \(q\)th order to a quaternion. Calling \(\frac{\pi}{q} = \omega\), and writing \(m^{\frac{1}{q}} = Am + B\),
\[A = \frac{\mu^{\frac{1}{q}}}{\mu} \frac{\cos \left( \frac{\theta}{q} + 2k\omega \right) + i \sin \left( \frac{\theta}{q} + 2k\omega \right) - \cos \left( \frac{\theta}{q} + 2k'\omega \right) + i \sin \left( \frac{\theta}{q} + 2k'\omega \right)}{2i \sin \theta},\]
\[B = -\mu^{\frac{1}{q}} \frac{\begin{aligned} &\cos \left( \frac{q - 1}{q} \theta + 2k\omega \right) + i \sin \left( \frac{q - 1}{q} \theta + 2k\omega \right) \\ &\quad - \cos \left( \frac{q - 1}{q} \theta + 2k'\omega \right) + i \sin \left( \frac{q - 1}{q} \theta + 2k'\omega \right) \end{aligned}}{2i \sin \theta}.\]
For the \(q\) system\Sic{141} of values \(k = k' = 1\), \(2\), \(3 \ldots q\), the coefficients \(A\) and \(B\) will be real, for the other \(q^2 - q\) systems of values imaginary; so that there are \(q\) quaternion-proper \(q\)th roots of a quaternion-proper in Hamilton's sense, and \(q^2 - q\) of the sort which, by a most regrettable piece of nomenclature, he terms bi-quaternions. The real or proper-quaternion values of \(m^{\frac{1}{q}}\) are
\[\frac{\mu^{\frac{1}{q}}}{\sin \theta} \left\{ \sin \left( \frac{\theta}{q} + 2k\omega \right) \frac{m}{\mu} + \sin \left( \frac{q - 1}{q} \theta + 2k\omega \right) \right\},\] \NFolio{S4}{114}\(\mu^{\frac{1}{q}}\) meaning \emph{the} or (when there is an alternative) \emph{either} real value of the \(q\)th root of the modulus.

In the \(q\)th root (or power) of a quaternion \(m\), the form \(Am + B\) shows that the vector-part remains constant to an ordinary algebraical factor \emph{près}; and we know \emph{à priori} from the geometrical point of view that this ought to be the case. When the vector disappears a porism starts into being; and besides the values of the roots given by the general formula, there are others involving arbitrary parameters. Babbage's famous investigation of the form of the homographic function of\Sic{142} \(\frac{px + q}{rx + s}\) of \(x\), which has a periodicity of any given degree \(q\), is in fact (surprising as such a statement would have appeared to Babbage and Hamilton) one and the same thing as to find the \(q\)th root of unity under the form of a quaternion!

It is but justice to the eminent President of the British Association to draw attention to the fact that the substance of the results here set forth (although arrived at from an independent and more elevated order of ideas) may be regarded as a statement (reduced to the explicit and most simple form) of results capable of being extracted from his memoir on the Theory of Matrices, \emph{Phil. Trans.} Vol. \textsc{cxlviii}. (1858) (\emph{vide} pp. 32--34, arts. 44--49).

\UnitStart{12}{PAPER 12}{12. On the Involution of Two Matrices of the Second Order}
\NFolio{S4}{115}\PaperTitle{On the Involution of Two Matrices of the Second Order}
\SourceLine{\emph{British Association Report, Southport} (1883), pp. 430--432.}
\textsc{If} \(m\), \(n\) be two matrices of any order \(i\), then, taking the determinant of the matrix \(z + yn + xm\), there results a ternary quantic in the variables \(x\), \(y\), \(z\), which may be termed the quantic of the corpus \(m\), \(n\).

In what follows I confine myself almost exclusively to the case of a corpus of the second order; the quantic may be written
\[z^2 + 2bzx + 2cyz + dx^2 + 2exy + fy^2:\]
it is then easy to establish the identical relations
\[\begin{gathered} m^2 - 2bm + d = 0, \\ mn + nm - 2bn - 2cm + 2e = 0, \\ n^2 - 2cn + f = 0. \end{gathered}\]

It hence easily appears that any given function of \(m\), \(n\) can, by aid of the five parameters \(b\), \(c\), \(d\), \(e\), \(f\), be expressed in the form \(A + Bm + Cn + Dmn\).

This form containing four arbitrary constants, it follows that in general any given matrix of the second order can be expressed as a function of \(m\) and \(n\); for there will be four linear equations between \(A\), \(B\), \(C\), \(D\) and the four elements of the given matrix. But this statement is subject to two cases of exception.

The first of these is when \(n\) and \(m\) are functions of one another: for in this case \(A + Bm + Cn + Dmn\) is reducible to the form \(P + Qm\), and there will be only two disposable constants wherewith to satisfy the four linear equations.

The second case is when the determinant of the fourth order formed by the elements of the four matrices \(\left.\begin{matrix} 1, & m \\ n, & mn \end{matrix}\right|\Sic{143}\) vanishes; writing
\[m, n = \begin{vmatrix} t_1, & t_2 \\ t_3, & t_4 \end{vmatrix}, \quad \begin{vmatrix} \tau_1, & \tau_2 \\ \tau_3, & \tau_4 \end{vmatrix}\] \NFolio{S4}{116}respectively, it is not difficult to show that the value of this determinant is
\[(t_2\tau_3 - \tau_2t_3)^2 + \{(t_1 - t_4)\tau_2 - (\tau_1 - \tau_4)t_2\}\{(t_1 - t_4)\tau_3 - (\tau_1 - \tau_4)t_3\}.\]

This expression is a function of the five parameters \(b\), \(c\), \(d\), \(e\), \(f\), as may be shown in a variety of ways.

Thus it is susceptible of easy proof that if \(\mu_1\), \(\mu_2\) are the roots of the equation \(\mu^2 - 2b\mu + d = 0\), and \(\nu_1\), \(\nu_2\) the roots of the equation \(\nu^2 - 2c\nu + f = 0\), then, the two matrices being related as above, we must have
\[\begin{gathered} (m - \mu_1)(n - \nu_1) = 0, \\ (n - \nu_2)(m - \mu_2) = 0, \end{gathered}\]
and consequently, by virtue of the middle one of the three identities,
\[\mu_1\nu_1 + \mu_2\nu_2 - 2e = 0.\]
Writing this in the form
\[(\mu_1\nu_1 + \mu_2\nu_2 - 2e)(\mu_1\nu_2 + \mu_2\nu_1 - 2e) = 0,\]
this is
\[4e^2 - 2e . 4bc + (\mu_1^2 + \mu_2^2)\nu_1\nu_2 + (\nu_1^2 + \nu_2^2)\mu_1\mu_2 = 0,\]
which gives
\[e^2 - 2bce + b^2f + c^2d - df = 0;\]
the function on the left hand is the invariant (discriminant) of the ternary quantic appurtenant to the corpus, and we have this invariant \(= 0\) as the necessary and sufficient condition of the involution of the elements of the corpus; the invariant in question is for this reason called the involutant.

Expressing the values of the coefficients in terms of the elements of the two matrices, namely
\[\begin{gathered} 2b = t_1 + t_4, \quad 2c = \tau_1 + \tau_4, \\ d = t_1t_4 - t_2t_3, \quad 2e = t_1\tau_4 + \tau_1t_4 - t_2\tau_3 - t_3\tau_2, \quad f = \tau_1\tau_4 - \tau_2\tau_3, \end{gathered}\]
it at once appears that the two expressions for the involutant are, to a numerical factor \emph{près}, identical.

It can be shown \emph{à priori} that the involutant of a corpus of the second order must be expressible in terms of the coefficients of the function; and therefore, being obviously invariantive in regard to linear substitutions impressed on \(m\), \(n\), it must be also invariantive for linear substitutions impressed on \(z\), \(x\), \(y\), and must therefore be the invariant of the function. The corresponding theorem is not true, it should be observed, for the involutant of a corpus beyond the second order; for such involutant cannot in general be expressed in terms of the coefficients of the function.

The expression for the involutant in terms of the \(t\)'s and \(\tau\)'s may also be obtained directly from the equation \((m - \mu_1)(n - \nu_1) = 0\). To this end it is only necessary to single out any term of the matrix represented by the left-hand side of the equation and equate it to zero: the resulting equation rationalised will be found to reproduce the expression in question.

\NFolio{S4}{117}I have thus indicated four methods of obtaining the involutant to a matrix-corpus of the second order; but there is yet a fifth, the simplest of all, and the most suggestive of the course to be pursued in investigating the higher order of involutants.

I observe that for a corpus of any order the function \(mn - nm\) is invariantive for any linear substitution impressed on \(m\) and \(n\). Its determinant will therefore be an invariant for any substitution impressed on \(m\) and \(n\). When \(m\) and \(n\) are of the second order, reducing each term of \((mn - nm)^2\), that is \(mnmn - mn^2m - nm^2n + nmnm\), and of \(mn - nm\), by means of the three identical equations, to the form of a linear function of \(mn\), \(m\), \(n\), \(1\), it will be found without difficulty that there results the identical equation
\[(mn - nm)^2 + I = 0,\]
the coefficient of \(mn - nm\) vanishing. Consequently the determinant of the matrix \(mn - nm\) is equal to \(I\), which on calculation will be found to be identical with the invariant of the ternary quadric function.

It is obvious from the three identical equations that if \(m\), \(n\) are in involution---that is, if their involutant is zero---every rational and integral function of \(m\), \(n\) will be in involution with every other rational and integral function of \(m\), \(n\). Hence follows this new and striking theorem concerning matrices of the second order: If \(f(m, n)\) and \(\phi(m, n)\) are any rational functions whatever of \(m\), \(n\), the determinant to the matrix \(mn - nm\) is contained as a factor in the determinant to the matrix \(f\phi - \phi f\).

It may be noticed that \(f\), \(\phi\) need not be integer functions \emph{by stipulation}, because any linear function of \(mn\), \(m\), \(n\), \(1\), divided anteriorly or posteriorly by a second like function, can itself be expressed as a linear function of the same four terms.

As a very simple example of the theorem, observe that the determinant of \(m^2n - mnm\) will contain as a factor the determinant of \(mn - nm\).

\UnitStart{13}{PAPER 13}{13. On Quantities Forming a Group of Nonions Analogous to Hamilton's Quaternions}
\NFolio{S4}{118}\PaperTitle{On Quantities Forming a Group of Nonions Analogous to Hamilton's Quaternions}
\SourceLine{\emph{Comptes Rendus}, \textsc{xcvii}. (1883), pp. 1336--1340.}
It is well known that one can change the basis of quaternion theory altogether (and to great advantage) by treating Hamilton's three symbols \(i\), \(j\), \(k\) as binary matrices.

If \(h\), \(j\) are binary matrices satisfying the equation \(hj = -jh\), it is easy to prove that, leaving aside the case where \(hj = jh = 0\), \(h^2\) and \(j^2\) will have the form
\[\begin{matrix} c & 0 \\ 0 & c \end{matrix}, \quad \begin{matrix} \gamma & 0 \\ 0 & \gamma \end{matrix},\]
that is, \(cu\), \(\gamma u\), where \(u\) is the binary unit
\[\begin{matrix} 1 & 0 \\ 0 & 1 \end{matrix}.\]
One may add, if one wishes, the two conditions \(c = \bar{1}\), \(\gamma = \bar{1}\); then, by dropping \(u\) for brevity, since it has properties quite analogous to those of the ordinary unit, one easily finds the familiar equations
\[\begin{gathered} h^2 = \bar{1}, \quad j^2 = \bar{1}, \quad k^2 = \bar{1}, \\ hj = -jh = k, \quad jk = -kj = h, \quad kh = -hk = j. \end{gathered}\]
Moreover, if \((i, j)\) is a particular system satisfying the equation \(ij = -ji\), we can derive the general values of \(I\), \(J\) satisfying the equation \(IJ = -JI\) in terms of \(i\), \(j\). In fact, it can be rigorously proved that, still leaving aside the solution \(IJ = JI = 0\), we will have
\[\begin{aligned} I &= ai + bj + cij, \\ J &= \alpha i + \beta j + \gamma ij, \end{aligned}\]
with the sole condition \(a\alpha + b\beta + c\gamma = 0\). Moreover, if we suppose that \(i^2 = j^2 = \bar{u}\) and also that \(I^2 = J^2 = \bar{u}\), we will have
\[a^2 + b^2 + c^2 = 1, \quad \alpha^2 + \beta^2 + \gamma^2 = 1,\]
\NFolio{S4}{119}so that, on writing \(ij = k\), \(IJ = K\) and \(K = Ai + Bj + Ck\), the matrix
\[\begin{matrix} a & b & c \\ \alpha & \beta & \gamma \\ A & B & C \end{matrix}\]
will form an orthogonal matrix. One of the simplest solutions of the equations \(ij = -ji\), \(i^2 = \bar{u}\), \(j^2 = \bar{u}\) is the following:
\[i = \begin{vmatrix} \theta & 0 \\ 0 & -\theta \end{vmatrix}, \quad j = \begin{vmatrix} 0 & -1 \\ 1 & 0 \end{vmatrix},\]
and consequently
\[k = ij = \begin{vmatrix} 0 & -\theta \\ -\theta & 0 \end{vmatrix},\]
where \(\theta = \surd(-1)\).

By writing an arbitrary binomial quantity (that is, a binary matrix) in the form
\[\begin{matrix} a + b\theta, & -c - d\theta, \\ c - d\theta, & a - b\theta, \end{matrix}\]
we see that it can be put in the form \(au + bi + cj + dk\), where it is often convenient to suppress the binary unit \(u\) (that is, to leave it understood rather than write it).

In just the same way we can construct a system of nonions by considering the equation \(nm = \rho mn\), where \(m\), \(n\) are ternary matrices and \(\rho\) is a primitive cube root of unity (see the \emph{Circular} of \emph{Johns Hopkins University}, which will appear shortly), and taking as the fundamental nonions \(u\) (the ternary unit)
\[\begin{matrix} 1 & 0 & 0 \\ 0 & 1 & 0 \\ 0 & 0 & 1 \end{matrix}\]
and the eight matrices \(m\), \(m^2\); \(n\), \(n^2\); \(m^2n\), \(mn^2\); \(mn\), \(m^2n^2\), formed from the simplest values of \(m\), \(n\) satisfying the equations
\[nm = \rho mn, \quad m^3 = u, \quad n^3 = u.\]

The values
\[m = \begin{vmatrix} 1 & 0 & 0 \\ 0 & \rho & 0 \\ 0 & 0 & \rho^2 \end{vmatrix} \text{ and } n = \begin{vmatrix} 0 & 1 & 0 \\ 0 & 0 & \rho \\ \rho^2 & 0 & 0 \end{vmatrix}\]
can be taken as the basic values of the system of nonions.

An arbitrary ternary quantity (that is, a matrix) can then be expressed in the form
\[a + bm + \beta m^2 + cn + \gamma n^2 + dm^2n + \delta mn^2 + emn + \epsilon m^2n^2;\]
\NFolio{S4}{120}but when this matrix \(M\) can be paired with another, \(N\), in the equation \(NM = \rho MN\), it becomes necessary that
\[a = 0, \quad b\beta + c\gamma + d\delta + e\epsilon = 0.\]

I will not go into the details here of connecting the general solution of the equation \(NM = \rho MN\) with any particular solution of that equation, but will confine myself to explaining what conditions the entries of \(M\) and \(N\) must satisfy for the equation to hold.

Mr. Cayley solved the analogous question for binary matrices in the fine memoir he published in the \emph{Transactions of the Royal Society} in 1858. Taking \(m\) and \(n\) to be the matrices
\[\begin{matrix} a & b \\ c & d \end{matrix} \quad \begin{matrix} a' & b' \\ c' & d' \end{matrix},\]
he finds that for \(nm = -mn\) we must have
\[a + d = 0, \quad a' + d' = 0, \quad aa' + bc' + cb' + dd' = 0.\]

In place of this third equation (taken in conjunction with the two preceding ones), we can write
\[ad' + a'd - bc' - b'c = 0.\]
These three conditions then amount to saying that the determinant of the matrix \(xu + my + nz\) (\(u\) being the binary unit), which in general has the form
\[x^2 + 2Bxy + 2Cxz + Dy^2 + 2Eyz + Fz^2,\]
reduces to the form
\[x^2 + Dy^2 + Fz^2;\]
for in the determinant of \(xu + my + nz\), that is, in
\[\begin{vmatrix} x + ay + a'z & by + b'z \\ cy + c'z & x + dy + d'z \end{vmatrix},\]
the coefficients of \(xy\), \(xz\), \(yz\) will obviously be, in that order,
\[a + d, \quad a' + d', \quad ad' + a'd - bc' - b'c.\]

Let us pass to the case of \(m\) and \(n\), ternary matrices satisfying the equation
\[nm = \rho mn.\]
Form the determinant of \(xu + ym + zn\), where \(u\) denotes the ternary unit
\[\begin{vmatrix} 1 & 0 & 0 \\ 0 & 1 & 0 \\ 0 & 0 & 1 \end{vmatrix}.\]
\NFolio{S4}{121}This determinant will have the form
\[x^3 + 3Bx^2y + 3Cx^2z + 3Dxy^2 + 6Exyz + 3Fxz^2 + Gy^3 + 3Hy^2z + 3Kyz^2 + Lz^3,\]
and I find that in the case supposed the following seven conditions must be satisfied: \(B = 0\), \(C = 0\), \(D = 0\), \(E = 0\), \(F = 0\), \(H = 0\), \(K = 0\), so that the function of \(x\), \(y\), \(z\) becomes a sum of three cubes. But these seven conditions, which one might call \emph{parametric conditions}, though necessary, are not sufficient; an eighth condition must be added, which I will call \(Q = 0\).

Here is how to form \(Q\):

Taking
\[m = \begin{vmatrix} a & b & c \\ d & e & f \\ g & h & k \end{vmatrix} \text{ and } n = \begin{vmatrix} a' & b' & c' \\ d' & e' & f' \\ g' & h' & k' \end{vmatrix}\]
we write in place of \(n\) its transverse
\[\begin{vmatrix} a' & d' & g' \\ b' & e' & h' \\ c' & f' & k' \end{vmatrix},\]
and form nine products by multiplying each second-order minor determinant in \(m\) by the minor determinant in the same position in the transverse of \(n\): the sum of these nine products is \(Q\).

I prove that these eight conditions are sufficient and necessary (leaving aside, as before, the case where \(nm = mn = 0\)) for \(nm = \rho mn\).

One might well ask what happens when the seven parametric conditions are satisfied but the eighth, supplementary condition is not.

In that case I find that \(mn\) and \(nm\) remain functions of one another, and that we will have
\[\begin{aligned} nm &= A + B_1mn + C(mn)^2, \\ mn &= -A + B_2nm + C(nm)^2, \end{aligned}\]
where \(B_1\), \(B_2\) are the roots of the algebraic equation
\[B^2 + B + 1 = 0,\]
\(A\), \(C\) being two arbitrary and independent quantities, except that neither can vanish without the other, and both vanish in the case (and only in the case) in which \(Q\) (which supplies the supplementary condition) vanishes.

\UnitStart{14}{PAPER 14}{14. On Quaternions, Nonions, Sedenions, etc}
\NFolio{S4}{122}\PaperTitle{On Quaternions, Nonions, Sedenions, etc.}
\SourceLine{\emph{Johns Hopkins University Circulars}, \textsc{iii}. (1884), pp. 7--9.}
(1) \textsc{Suppose} that \(m\) and \(n\) are two matrices of the second order.

Then if we call the determinant of the matrix \(x + my + nz\),
\[x^2 + 2bxy + 2cxz + dy^2 + 2eyz + fz^2,\]
the necessary and sufficient conditions for the subsistence of the equation \(nm = -mn\) is that \(b = 0\), \(c = 0\), \(e = 0\), and if we superadd the equations \(m^2 + 1 = 0\), \(n^2 + 1 = 0\), then \(d = 1\) and \(f = 1\), or in other words in order to satisfy the equations \(mn = -nm\), \(m^2 = -1\), \(n^2 = -1\), where it will of course be understood that in these (as in the equations \(m^2 + 1 = 0\), \(n^2 + 1 = 0\)) \(1\) is the abbreviated form of the matrix \(\begin{matrix} 1 & 0 \\ 0 & 1 \end{matrix}\) and \(\bar{1}\) of the form \(\begin{matrix} \bar{1} & 0 \\ 0 & \bar{1} \end{matrix}\), the necessary and sufficient condition is that the determinant of \(x + my + nz\) shall be equal to \(x^2 + y^2 + z^2\).

The simplest mode of satisfying this condition is to write \(m = \begin{matrix} i & 0 \\ 0 & -i \end{matrix}\), \(n = \begin{matrix} 0 & -1 \\ 1 & 0 \end{matrix}\), \(i\) meaning \(\surd(-1)\), which gives \(mn = \begin{matrix} 0 & -i \\ -i & 0 \end{matrix}\) and \(nm = \begin{matrix} 0 & i \\ i & 0 \end{matrix}\).

It is easy to express any matrix of the second order as a linear function of \(1\) \(\left( \text{meaning } \begin{matrix} 1 & 0 \\ 0 & 1 \end{matrix} \right)\) \(m\), \(n\), \(p\), where \(p\) stands for \(mn\).

For if \(\begin{matrix} a, & b \\ c, & d \end{matrix}\) be any such matrix it is only necessary to write
\[\begin{aligned} a &= f + ig, \quad b = -h - ki, \\ d &= f - ig, \quad c = -h + ki\Sic{152}, \end{aligned}\]
and then \(\begin{matrix} a, & b \\ c, & d \end{matrix} = f + gm + hn + kp\).

The most general solution of the equations \(MN = -NM\), \(M^2 = N^2 = -1\), must contain three arbitrary constants, namely, the difference between the number of terms in \(m\) and \(n\), and the number of conditions \(b = 0\), \(c = 0\), \(e = 0\), \(d = 1\), \(f = 1\), which are to be satisfied.

\NFolio{S4}{123}Suppose \(M\), \(N\) to be the most general solution fulfilling these conditions; we may write
\[\begin{aligned} M &= f + gm + hn + kp, \\ N &= f' + g'm + h'n + k'p, \end{aligned}\]
where \(m\), \(n\) is any particular solution and \(p = mn\), and we shall have inasmuch as \(M^2 = \bar{1}\),
\[f^2 - g^2 - h^2 - k^2 + 2fgm + 2fhn + 2fkp = \text{ the matrix } \bar{1},\]
and consequently
\[\begin{gathered} g^2 + h^2 + k^2 = 1 + f^2, \\ fg = 0, \quad fh = 0, \quad fk = 0. \end{gathered}\]
Hence \(f = 0\) and
\[g^2 + h^2 + k^2 = 1.\]

Similarly \(f' = 0\) and
\[g'^2 + h'^2 + k'^2 = 1,\]
and also inasmuch as \(MN = -NM\),
\[gg' + hh' + kk' = 0,\]
and since the equations \(M^2 = \bar{1}\), \(N^2 = \bar{1}\), \(MN = -NM\) imply if we make \(MN = P\) that \(P^2 = -1\), and \(MP = -PM\), and \(NP = -PN\), it follows that \(M\), \(N\), \(P\), are connected with \(m\), \(n\), \(p\), in the same way as the coordinates of a point referred to one set of rectangular coordinates in space are connected with the coordinates of the same point referred to any other set of the same\Fn{There is another solution possible, obtained by writing \[-\frac{f}{f'} = \frac{g}{g'} = \frac{h}{h'} = \frac{k}{k'}, \quad f^2 + g^2 + h^2 + k^2 = 0\] but this leads to a linear relation between \(m\) and \(n\), so that \(mn = nm\) and consequently \(mn = nm = 0\) which is not the kind of solution proposed in the question.}.

Herein lies the ground of the geometrical interpretation to which quaternions lend themselves and it is hardly necessary to do more than advert to the fact that the theory of Quaternions is one and the same thing as that of Matrices of the second order viewed under a particular aspect\Fn{See my article in the \emph{Lond. and Edin. Phil. Mag.} on “Involution and Evolution of Quaternions,” November, 1883.}.

(2) Let \(m\), \(n\) now denote matrices of the third order.

We might propose to solve the equation \(mn = -nm\).

The result of the investigation is that we must have \(m^2 = n^2\), \(m^3 = 0\), \(n^3 = 0\), and writing \(mn = p\), \(m^2 = n^2 = q\), there results a set of \emph{quinions}, \(1\), \(m\), \(n\), \(p\), \(q\), for which the multiplication is that marked \((a_5)\) p. 144 of the late Prof. Peirce's invaluable memoir in Vol. \textsc{iv}. of the \emph{American Journal of Mathematics}.

\NFolio{S4}{124}But instead of this let us propose the equation \(mn = \rho nm\), where \(\rho\) is one of the imaginary roots of unity; if now we write the determinant of \(x + my + nz\) under the form
\[x^3 + 3bx^2y + 3cx^2z + 3dxz^2\Sic{153} + 6exyz + 3fy\Sic{154}z^2 + gy^3 + 3hy^2z + 3kyz^2 + lz^3,\]
it may be shown that we must have
\[b = 0, \quad c = 0, \quad d = 0, \quad e = 0, \quad f = 0, \quad h = 0, \quad k = 0,\]
and if we superadd the conditions \(m^3 = 1\), \(n^3 = 1\), we must also have \(g = 1\), \(l = 1\), or in other words the determinant to \(x + my + nz\) must take the form \(x^3 + y^3 + z^3\); but this condition (or system of conditions) although necessary \emph{is not sufficient} (a point which I omitted to notice in my article entitled “A Word on Nonions” inserted in a previous \emph{Circular}).

It is obviously necessary that we must have \((mn)^3 = 1\).

Now if the \emph{identical equation} to \(mn\) be written under the form
\[(mn)^3 - 3B(mn)^2 + 3Dmn - E = 0,\]
\(B\) may be shown to be a linear homogeneous function of \(b\), \(c\Sic{155}\), and \(e\); also \(E = gl = 1\); but \(D\) is not a function of \(b\), \(c\), \(d\), \(e\), \(f\), \(g\), \(h\), \(k\), \(l\), and will not in general vanish (as it is here required to do) when \(b\), \(c\), \(d\), \(e\), \(f\), \(h\), \(k\) vanish. Its value is the sum of the products obtained on multiplying each quadratic minor of \(m\) by its \emph{altruistic} opposite in \(n\): (the \emph{proper} opposite to a minor of \(m\) means the minor which is the reflected image of such minor viewed in the Principal Diagonal of \(m\) regarded as a mirror; and the \emph{altruistic} opposite is the minor which occupies in \(n\) a position precisely similar to that of the proper opposite in \(m\)). There are, therefore, 10 equations in all to be satisfied between the coefficients of \(m\) and \(n\) when \(m^3 = n^3 = 1\) and \(nm = \rho mn\).

These \emph{ten} conditions I have demonstrated are \emph{sufficient} as well as necessary. There remains then \(18 - 10\) or 8 arbitrary constants in the general solution. If \(m\), \(n\) is a particular solution we may take for \(M\), \(N\) (the matrices of the general solution),
\[\begin{aligned} M &= \alpha + \beta m + \gamma m^2 + \alpha'n + \beta'mn + \gamma'm^2n + \alpha''n^2 + \beta''mn^2 + \gamma''m^2n^2, \\ N &= \alpha_1 + \beta_1m + \gamma_1m^2 + \alpha_1'n + \beta_1'mn + \gamma_1'm^2n + \alpha_1''n^2 + \beta_1''mn^2 + \gamma_1''m^2n^2, \end{aligned}\]
and 10 relations between the 18 coefficients \emph{must} be sufficient to enable to be satisfied the equations \(M^3 = N^3 = 1\), \(NM = \rho MN\): but what these relations are and how they may most simply be expressed I am not at present in a condition to state\Fn{The solution of this problem would seem to involve some unknown expansion of the idea of orthogonalism. Unless \(MN = NM = 0\), a solution to be neglected, it may be proved that \(\alpha = 0\), \(\alpha_1 = 0\).}.

\NFolio{S4}{125}I showed in “A Word on Nonions” that the 9 first conditions are satisfied by taking
\[m = \begin{matrix} 1 & 0 & 0 \\ 0 & \rho & 0 \\ 0 & 0 & \rho^2, \end{matrix} \quad n = \begin{matrix} 0 & 0 & 1 \\ \rho & 0 & 0 \\ 0 & \rho^2 & 0. \end{matrix}\]

The 10th condition is also satisfied; for the only quadratic minors (not having a zero determinant) in \(m\) are \(\begin{matrix} 1 & 0 \\ 0 & \rho \end{matrix}\), \(\begin{matrix} \rho & 0 \\ 0 & \rho^2 \end{matrix}\), \(\begin{matrix} 1 & 0 \\ 0 & \rho^2 \end{matrix}\); the \emph{altruistic opposites} to which in \(n\) are \(\begin{matrix} 0 & \rho \\ 0 & 0 \end{matrix}\), \(\begin{matrix} 0 & \rho^2 \\ 0 & 0 \end{matrix}\), \(\begin{matrix} 0 & 0 \\ 1 & 0 \end{matrix}\), the determinants to each of which are zeros, and accordingly we find
\[\begin{gathered} m^3 = n^3 = \begin{matrix} 1 & 0 & 0 \\ 0 & 1 & 0 \\ 0 & 0 & 1, \end{matrix} \\ nm = \begin{matrix} 0 & 0 & \rho^2 \\ \rho & 0 & 0 \\ 0 & 1 & 0, \end{matrix} \quad mn = \begin{matrix} 0 & 0 & 1 \\ \rho^2 & 0 & 0 \\ 0 & \rho & 0, \end{matrix} \end{gathered}\]
so that \(mn = \rho nm\) and \(m^3 = n^3 = 1\) as required.

I subjoin an outline proof of the fundamental portion of the theory of Quaternions and Nonions above stated as it will serve to throw much light upon the nature of the processes employed in that new world of thought to which I gave the name of Universal Algebra or the Algebra of multiple quantity: a fuller explanation will be found in the long memoir which I am preparing on the entire subject for the \emph{American Journal of Mathematics}.

(1) As regards the equation \(nm = -mn\), where \(m\), \(n\) are matrices of the second order.

As before let the determinant of \((x + ym + zn)\) be
\[x^2 + 2bxy + 2cxz + dy^2 + 2eyz + fz^2.\]

I may observe here parenthetically that the Invariant of the above Quantic is equal to the determinant of \(mn - nm\), and that when it vanishes \(1\), \(m\), \(n\), \(mn\), as also \(1\), \(n\), \(m\), \(nm\) are linearly related---or, as I express it, this Invariant is the Involutant of the system \(m\), \(n\) or \(n\), \(m\). When \(m\), \(n\) are of higher than the second order, the Involutant of \(m\), \(n\), say \(I\), is that function whose vanishing implies that the 9 matrices \((1,\penalty300  m,\penalty300  m^2 \Qbr1,\penalty300  n,\penalty300  n^2)\) are linearly related, and the Involutant of \(n\), \(m\), say \(J\), that function whose vanishing implies that the 9 quantities \((1,\penalty300  n,\penalty300  n^2 \Qbr1,\penalty300  m,\penalty300  m^2)\) are so related (\(I\), \(J\) being two distinct functions), and so for matrices of any order higher than the second.

\NFolio{S4}{126}By virtue of a general theorem for any two matrices \(m\), \(n\) of the second order, the following identities are satisfied:
\[\begin{aligned} &m^2 - 2bm + d = 0, \\ &mn + nm - 2bn - 2cm + 2e = 0, \\ &n^2 - 2cn + f = 0. \end{aligned}\]

If then \(mn + nm = 0\), since \(m\) and \(n\) cannot be functions of one another (for then \(mn = nm\)), the second equation shows that \(b = 0\), \(c = 0\), \(e = 0\), and conversely if \(b = 0\), \(c = 0\), \(e = 0\), \(mn + nm = 0\), and \(m^2 + d = 0\), \(n^2 + f = 0\), where, if we please, we may make \(d = 1\), \(f = 1\).

(2) Let \(m\), \(n\) be matrices of the third order, and write as before,
\[\begin{aligned} \text{Det. } (x + ym + zn) &= x^3 + 3bx^2y + 3cx^2z + 3dxy^2 \\ &\quad + 6exyz + 3fxz^2 + gy^3 + 3hy^2z + 3kyz^2 + lz^3. \end{aligned}\]

Then by virtue of the general theorem last referred to there exist the identical equations
\[\begin{aligned} &m^3 - 3bm^2 + 3dm - g = 0, \\ &m^2n + mnm + nm^2 - 3b(mn + nm) - 3cm^2 + 3dn + 6em - 3h = 0, \\ &mn^2 + nmn + n^2m - 3c(mn + nm) - 3bn^2 + 3fm + 6en - 3k = 0, \\ &n^3 - 3cn^2 + 3fn - l = 0. \end{aligned}\]

Let now \(nm = \rho mn\), where \(\rho\) is either imaginary cube root of unity, then
\[\text{(1)}\quad m^2n + mnm + nm^2 = 0 \text{ and } \text{(2)}\quad mn^2 + nmn + n^2m = 0;\]
for greater simplicity suppose also that \(m^3 = n^3 = 1\), where \(1\) means the matrix
\[\begin{matrix} 1 & 0 & 0 \\ 0 & 1 & 0 \\ 0 & 0 & 1 \end{matrix}.\]

From the 1st and 2nd of the four identical equations combined it may be proved that \(b = 0\), \(d = 0\); I do not produce the proof here because to make it \emph{rigorous}, the theory of Nullity would have to be gone into which would occupy too much space; and in like manner from the 3rd and 4th it may be shown that \(c = 0\), \(f = 0\)\Fn{Except when \(m\), \(n\) are functions of one another, so that \(mn\) and \(nm\) are identical and consequently are each of them zero.}. Hence returning to the two middle equations it follows that \(e = 0\), \(h = 0\), \(k = 0\), and from the two extremes that \(g = 1\), \(l = 1\).

If then \(nm = \rho mn\), \(m^3 = 1\), and \(n^3 = 1\), it is necessary that
\[b = 0, \quad c = 0, \quad d = 0, \quad e = 0, \quad f = 0, \quad g = 1, \quad h = 0, \quad k = 0, \quad l = 1.\]

But these equations although necessary are manifestly insufficient; for they lead to the equations \(m^3 - 1 = 0\), \(n^3 - 1 = 0\), and
\[\text{(1)}\quad m^2n + mnm + nm^2 = 0; \quad \text{(2)}\quad mn^2 + nmn + n^2m = 0,\] \NFolio{S4}{127}but not necessarily to \(nm = \rho mn\). In fact the supposed equations between \(m\) and \(n\) involve as a consequence the equation \((mn)^3 = 1\). Now the general identical equation to \((mn)\) is
\[(mn)^3 - 3B(mn)^2 + 3D(mn) - F = 0,\]
where \(B\) is the sum of each term in \(m\) by its altruistic opposite in \(n\) \(= 3bc - 2e = 0\), \(F = gl = 1\), and \(D\) is the sum of each first minor in \(m\) by its altruistic opposite in \(n\) which sum does not necessarily vanish when \(b\), \(c\), \(d\), \(e\), \(f\), \(h\), \(k\), all vanish. Hence there is a 10th condition necessary not involved in the other 9, namely, \(D = 0\). These 10 conditions I shall show are sufficient as well as necessary. For when they are satisfied since \((mn)^3 = 1\), \(mn . mn = n^2m^2\).

Hence from (1)
\[m^2n^2 + n^2m^2 + nm^2n = 0,\]
and from (2)
\[m^2n^2 + n^2m^2 + mn^2m = 0.\]
Hence \(nm . mn = mn . nm\)\Fn{This equation is independent of the equation \((mn)^3 = 1\); for \[nm^2n - mn^2m = (m^2n + mnm + nm^2)n - m(mn^2 + nmn + n^2m) = 0\] by virtue of equations (1) and (2) above: accordingly these equations taken alone imply the equations \[nm = A + B_1mn + C(mn)^2, \quad mn = -A + B_2nm - C(nm)^2\] where \(B_1\), \(B_2\) are the roots of \(B^2 + B + 1 - \frac{AC}{2}\Sic{156} = 0\); \(A\), \(C\) being arbitrary and independent except that each vanishes when and only when the cube of \(mn\) and (as a consequence) of \(nm\), is a scalar matrix. [See below, p. 154. Footnote [\dag].]}, and consequently \(nm\) is a function of \(mn\). Hence we may write
\[nm = A + Bmn + C(mn)^2.\]

But the \emph{latent roots} of \(mn\) and \(nm\) (which are always identical) are \(1\), \(\rho\), \(\rho^2\), hence
\[A + B + C, \quad A + B\rho + C\rho^2, \quad A + B\rho^2 + C\rho,\]
must be equal to \(1\), \(\rho\), \(\rho^2\), each to each taken in some one of the 6 orders in which these quantities can be written\Fn{By virtue of the general theorem that the latent roots of any function of a matrix are the like functions of the latent roots of the original matrix.}.

Solving these 6 systems of linear equations there results:
\[A = 0, \quad B = 0, \quad C = 1, \rho \text{ or } \rho^2\]
or
\[A = 0, \quad B = 1, \rho \text{ or } \rho^2, \quad C = 0.\]
Hence \(nm = \theta mn\), or \(\theta(mn)^2\) where \(\theta = 1\), \(\rho\), \(\rho^2\).

If
\[nm = \theta(mn)^2, \quad nmmn = \theta(mn)^3 = \theta.\]
Hence
\[m^2 = \theta n^2 . \theta n^2 = \theta^2n;\]
and
\[m^2n + mnm + nm^2 = 3\theta m^4 = 3\theta m = 0,\]
so that \(m = 0\), and \(m^3 = 0 = 1\); and again if \(nm = mn\),
\[m^2n + mnm + nm^2 = 2m^2n + mnm = 3m^2n = 0,\] \NFolio{S4}{128}so that \(m^3n = 0\), \(n = 0\), and \(n^3 = 0 = 1\) as before, where it should be noticed that \(0 = 1\) means that \(\begin{matrix} 0 & 0 & 0 \\ 0 & 0 & 0 \\ 0 & 0 & 0 \end{matrix}\) is identical with \(\begin{matrix} 1 & 0 & 0 \\ 0 & 1 & 0 \\ 0 & 0 & 1 \end{matrix}\).

Hence the only available hypothesis remaining is the equation \(nm = v . mn\), where \(v\) is one of the imaginary cube-roots of unity as was to be proved.

(3) It remains to say a few words on the general equation \(nm = kmn\), where \(m\), \(n\) are matrices of any order \(\omega\). To avoid prolixity I shall confine my remarks to the general case, which is, that where the determinants (or as I am used to say the contents) of \(m\) and \(n\) are each of them finite; with this restriction, the proposed equation is impossible for general values of \(k\) as will be at once obvious from the fact that the totalities of the latent roots of \(mn\) and of \(nm\) are always identical, but the individual latent roots are by virtue of the proposed equation in the ratio to one another of \(1 : k\), which, since by hypothesis no root is zero, is only possible when \(k^\omega = 1\).

When the above equation is satisfied the \(\omega^2\) equations arising from the identification of \(nm\) with \(kmn\) cease to be incompatible and (as is necessary or at all events usual in such a contingency) become mutually involved. Thus, for example, when \(\omega = 1\) and \(k = 1\), the number of independent equations is \(0\), that is, \(1 - 1\), when \(\omega = 2\) and \(k = -1\) the number is \(3\), that is, \(4 - 1\), when \(\omega = 3\) and \(k = \rho\) or \(\rho^2\) the number is \(8\), that is, \(9 - 1\); it is fair therefore to presume (although the assertion requires proof) that for any value of \(\omega\) when \(k\) is a primitive \(\omega\)th root of unity the number of conditions to be satisfied when \(nm = kmn\) is \(\omega^2 - 1\). Of these the condition that the content of \(x + my + nz\) shall be of the form \(x^\omega + cy^\omega + c'z^\omega\) will supply
\[\frac{(\omega + 1)(\omega + 2)}{2} - 3, \text{ that is, } \frac{\omega^2 + 3\omega}{2} - 2,\]
and there will therefore be
\[\frac{\omega^2 - 3\omega}{2} + 1 \text{ or } \frac{(\omega - 1)(\omega - 2)}{2}\]
to be supplied from some other source.

When \(k\) is a non-primitive \(\omega\)th root of unity, the number of equations of condition is no longer the same. Thus when \(k = 1\) we know that \(n\) may be of the form
\[A + Bm + Cm^2 + \ldots + Lm^{\omega-1},\]
where \(A\), \(B\), \(\ldots L\), and all the \(\omega^2\) terms in \(m\) are arbitrary, and consequently the number of conditions for that case is \(2\omega^2 - (\omega^2 + \omega)\) or \(\omega^2 - \omega\). It seems then very probable that if \(k\) is a \(q\)th power of a primitive \(\omega\)th root of unity the number of conditions required to satisfy \(nm = kmn\) is \(\omega^2 - \delta\) where \(\delta\) is \NFolio{S4}{129}the greatest common measure of \(q\) and \(\omega\): but, of course, this assertion awaits confirmation.

When \(\omega = 4\) besides the case of \(nm = mn\), that is, of \(n\) being a function of \(m\) of which the solution is known, there will be two other cases to be considered, namely, \(nm = -mn\) and \(nm = imn\): the former probably requiring 14 and the latter 15 conditions to be satisfied between the coefficients of \(m\), the coefficients of \(n\) and the two sets of coefficients combined.

It is worthy of notice that the conditions resulting from the content of \(x + my + nz\) becoming a sum of 3 powers are incompatible with the equation \(nm = vmn\) when \(v\) is other than a primitive \(\omega\)th root of unity (\(\omega\) being of course the order of \(m\) or \(n\)).

Thus suppose \(\omega = 4\); the conditions in question applied to the middle one of the 5 identical equations give
\[m^2n^2 + n^2m^2 + mn^2m + nm^2n + mnmn + nmnm = 0;\]
when \(nm = imn\) the left-hand side of this equation becomes
\[(1 + i^4 + i^2 + i^2 + i + i^3)m^2n^2,\]
that is, is zero, but when \(nm = -mn\), the value is
\[(1 + 1 - 1 - 1\Sic{157} - 1 - 1)m^2n^2\]
which is not zero, and so in general. Thus the pure power form of the content of \(x + my + nz\) is a condition applicable to the case of \(\frac{nm}{mn}\) being a primitive root of unity and to no other.

The case of \(nm\Sic{158}\) being a primitive root of ordinary unity is therefore the one which it is most interesting to thrash out.

There are in this case, we have seen, \(\frac{1}{2}(\omega^2 + 3\omega - 4)\) simple conditions expressible by the vanishing of that number of coefficients in the content of \(x + my + nz\) and \(\frac{1}{2}(\omega - 1)(\omega - 2)\) supplemental ones. What are these last? I think their constitution may be guessed at with a high degree of probability. For revert to the case of \(\omega = 3\) in which there is one such found by equating to zero the second coefficient in the identical equation
\[(mn)^3 - 3B(mn)^2 + 3Dmn - G = 0.\]

Suppose now
\[(m^2n^2)^3 - 3B'(m^2n^2)^2 + 3D'm^2n^2 - G' = 0\]
is the identical equation to \(m^2n^2\). By virtue of the 8 conditions supposed to be satisfied we \emph{know} that \(nm = \rho mn\) as well as \(m^3 = 1\), \(n^3 = 1\), and consequently that \((m^2n^2)^3 = 1\). Hence \(B' = 0\), \(D' = 0\), by virtue of the 7 parameters in the oft-quoted content and of \(D\) being all zero, and thus the evanescence of \(B'\) or \(D'\) imports no new condition.

\NFolio{S4}{130}Now suppose \(\omega = 4\), and that
\[\begin{aligned} &(mn)^4 - 4B(mn)^3 + 6D(mn)^2 - 4Gmn + M = 0, \\ &(m^2n^2)^4 - 4B'(m^2n^2)^3 + 6D'(m^2n^2)^2 - 4G'm^2n^2 + M' = 0. \end{aligned}\]
Here we know that \(B\) vanishes by virtue of \(b\), \(c\) and \(e\) vanishing, but \(D = 0\), \(G = 0\), which must be satisfied if \(nm = imn\), will be two new conditions not implied in those which precede. It seems then, although not certain, highly probable that \(B' = 0\), \(D' = 0\), will be implied in the satisfaction of the antecedent conditions but that \(G' = 0\) will be an independent condition, so that \(D = 0\), \(G = 0\), \(G' = 0\), will be the three supplemental conditions: and again when \(\omega = 5\) forming the identical equations to \(mn\), \(m^2n^2\), \(m^3n^3\), and using an analogous litteration to what precedes, the supplemental conditions will be
\[\begin{matrix} D = 0, & G = 0, & M = 0, \\ & G' = 0, & M' = 0, \\ & & M'' = 0, \end{matrix}\]
and so in general for any value of \(\omega\).

The functions \(D\), \(G\), \(M\), etc., above equated to zero are known from the following theorem of which the proof will be given in the forthcoming memoir\Fn{This theorem furnishes as a Corollary the principle employed to prove the stability of the Solar System. (See \emph{Lond. and Edin. Phil. Mag.}, October, 1883.)}.

If
\[(\overline{mn})^\omega + k_1(\overline{mn})^{\omega-1} + \ldots + k_i(\overline{mn})^{\omega-i} + \ldots = 0\]
is the \emph{identical equation} to \(mn\), then \(k_i\) is equal to the sum of the product of each minor of order \(i\) in \(m\) multiplied by its \emph{altruistic} opposite in \(n\).

The annexed example will serve to illustrate in the case of \(\omega = 3\) that unless the supplemental condition is satisfied we cannot have \(nm = \rho mn\).

Write
\[m = \begin{matrix} 1 & 0 & 0, \\ 0 & \rho & 0, \\ 0 & 0 & \rho^2, \end{matrix} \quad n = \begin{matrix} 0 & c & k, \\ k & 0 & c\rho, \\ c\rho^2 & k & 0, \end{matrix}\]
then the determinant to \(x + my + nz\) will be easily found to be
\[x^3 + y^3 + (c^3 + k^3)z^3;\]
but \(D\) becomes \(-3\rho ck\), and does not vanish unless \(c = 0\) or \(k = 0\), and accordingly we find
\[nm = \begin{matrix} 0 & \rho c & \rho^2k, \\ k & 0 & c, \\ \rho^2c & \rho k & 0, \end{matrix} \quad mn = \begin{matrix} 0 & c & k, \\ \rho k & 0 & \rho^2c, \\ \rho c & \rho^2k & 0. \end{matrix}\]
When \(k = 0\) \(mn = \rho^2nm\), when \(c = 0\) \(nm = \rho^2mn\), but on no other supposition will \(\frac{nm}{mn}\) be a primitive cube root of unity.

\NFolio{S4}{131}\Head{\textsc{Addendum.}}
Referring to the equation \(MN = -NM\Sic{159}\), and to the eight equations expressing \(M\) and \(N\) in terms of the combinations of the powers of \(m\) with those of \(n\), in which it is to be understood that \(M\) and \(N\) are \emph{non-vacuous}, we know that the sums of the latent roots of \(M\) and of \(N\) must each vanish and consequently, as may be proved, that \(a = 0\), \(a' = 0\), leaving \(8 - 2\) or 6 conditions to be satisfied. If we further stipulate that \(M^3 = 1\), \(N^3 = 1\), there will be 8 relations connecting the coefficients \(b\), \(c\), \(\ldots k\) and \(b'\), \(c'\), \(\ldots k'\), so that the 64 coefficients in the 8 equations connecting \(M\), \(M^2\); \(N\), \(N^2\); \(MN\), \(M^2N^2\); \(M^2N\), \(MN^2\), or say rather \(M\), \(M^2\); \(N\), \(N^2\); \(\rho^2MN\), \(\rho^2M^2N^2\); \(\rho M^2N\), \(\rho MN^2\), with like combinations or multiples of combinations of powers of \(m\), \(n\)\Fn{It is easy to see that the sum of the latent roots of \(M^iN^j\) must be zero for all values of \(i\), \(j\) so that it is a homogeneous linear function of the 8 quantities \(m\), \(m^2\), \(\ldots\), \(mn\), \(m^2n^2\).} will be connected together by 56 equations; the coefficients in the expression for any one of the above 8 terms may then be arranged in pairs \(f_i\), \(f_i'\); \(g_i\), \(g_i'\); \(h_i\), \(h_i'\); \(k_i\), \(k_i'\); and in the expression for its fellow by \(F_i\), \(F_i'\); \(G_i\), \(G_i'\); \(H_i\), \(H_i'\); \(K_i\), \(K_i'\); so that the Matrix is resolved as it were into 4 sets of paired columns and 4 sets of paired lines; the 4 different sets of paired lines being found by writing successively \(i = 1\), \(2\), \(3\), \(4\).

It is then easy to see that there will be 4 equations of the form
\[\Sigma(f_\alpha G_\alpha' + f_\alpha G_\alpha'\Sic{160}) = 1,\]
and 6 quaternary groups (that is, 24 equations) of the form
\[\Sigma(f_\alpha G_\beta' + f_\alpha G_\beta'\Sic{161}) = 0,\]
with liberty to change \(f\) into \(F\) or \(G\) into \(g\) or each into each: together then the above are 28 of the 56 conditions required. But inasmuch as the 8 \([m, n]\) arguments may be interchanged with the 8 \([M, N]\) ones, we may transform the above equations by substituting for each letter \(f\) its conjugate \(\frac{d \log \Delta}{df}\) (where \(\Delta\) is the content of the Matrix) and thus obtain 28 others, giving in all (if the two sets as presumably is the case are independent) the required 56 conditions: the latter 28, however, may be replaced by others of much simpler form\Fn{I am still engaged in studying this matrix, which possesses remarkable properties. Is it orthogonal? I rather think not, but that it is allied to a system of 4 pairs of somethings drawn in four mutually perpendicular hyperplanes in space of 4 dimensions. In the general case of \(MN = \rho NM\) where \(\rho\) is a primitive \(\omega\)th root of unity, there will be an analogous matrix of the order \(\omega^2 - 1\) where each line and each column will consist of \(\omega + 1\) groups of \(\omega - 1\) associated terms. \NPar The value of the cube of any one of the 8 matrices \(M\), \(M^2\); \(\ldots\); \(MN\), \(M^2N^2\) may be expressed as follows: It is \(P\) into ternary unity. Such a quantity may be termed by analogy a Scalar. To find \(P_{i,j}\) I imagine the 8 letters corresponding to \(M^iN^j\) (but without powers of \(\rho\) attached) to be set over 8 of the 9 points of inflexion to any cubic curve, the paired letters being made suitably collinear with the missing 9th point. Then among themselves the 8 letters may be taken in 8 different ways to form collinear triads and the product of the letters in each triad may be called a collinear product; \(P_{i,j}\) (which is identical with the Determinant to \(M^iN^j\)) will be the sum of the cubes of the 8 letters less 3 times the sum of their 8 collinear products, and its 8 values will be analogous to the 3 values of the sum of 3 squares in the Quaternion Theory. Each of these 8 values is assumed equal to unity. \NPar It may be not amiss to add that the product of four squares by four is representable rationally as a sum of four squares, so if we place (not now 8 specially related but) nine perfectly arbitrary letters over the nine points of inflexion of a cubic curve the sum of their 9 cubes less three times their 12 collinear products multiplied by a similar function of 9 other letters may be expressed by a similar function of 9 quantities lineo-linear functions of the two preceding sets of 9 terms. \NPar By the 8 letters of any set as, for example, \(b\), \(\ldots\), \(h'\) being “specialized,” I mean that they are subject to the condition \(bb' + dd' + ff' + hh' = 0\). When this equation is satisfied, and not otherwise, \(M^3\) will be a Scalar, and it \emph{must} be satisfied when \(MN = \rho NM\).}.

\NFolio{S4}{132}To me it seems that this vast new science of multiple quantity soars as high above ordinary or quaternion Algebra as the Mécanique Céleste above the “Dynamics of a Particle” or a pair of particles, (if a new Tait and Steele should arise to write on the Dynamics of such pair,) and is as well entitled to the name of Universal Algebra as the Algebra of the past to the name of Universal Arithmetic.

\UnitStart{15}{PAPER 15}{15. On Involutants and Other Allied Species of Invariants to Matrix Systems}
\NFolio{S4}{133}\PaperTitle{On Involutants and Other Allied Species of Invariants to Matrix Systems}
\SourceLine{\emph{Johns Hopkins University Circulars}, \textsc{iii}. (1884), pp. 9--12, 34, 35.}
\textsc{To} make what follows intelligible I must premise the meaning and laws of vacuity and nullity.

A matrix is said to be vacuous when its content (the determinant of the matrix) is zero, but it may have various degrees of vacuity from \(0\) up to \(\omega\) the order of the matrix.

If from each term in the principal diagonal of a matrix \(\lambda\) be subtracted, the content of the resulting matrix is a function of degree \(\omega\) in \(\lambda\); the \(\omega\) values of \(\lambda\) which make this content vanish are called its latent roots, and if \(i\) of these roots are zero, the vacuity (treated as a number) is said to be \(i\). This comes to the same thing as saying that the vacuity is \(i\) when the determinant, and the sums of the determinants of the principal minors of the orders \(\omega - 1\), \(\omega - 2\), \(\ldots (\omega - i + 1)\) are each zero. A principal minor of course means one which is divided into 2 [equal] triangles by the principal diagonal of the parent matrix.

Again the nullity is said to be \(i\) when \emph{every} minor of the order \((\omega - i + 1)\), and consequently of each superior order, is zero. It follows therefore that it means the same thing to predicate a vacuity \(1\) and a nullity \(1\) of any matrix, but for any value of \(i\) greater than \(1\), a nullity \(i\) implies a vacuity \(i\) but not \emph{vice versâ}; the vacuity may be \(i\), whilst the nullity may have any value from \(1\) up to \(i\) inclusive.

The law of nullity which I am about to enunciate is one of paramount importance in the theory of matrices\Fn{The three cardinal laws or landmarks in the science of multiple quantity are (1) the law of \emph{nullity}, (2) the law of \emph{latency}, namely, that if \(\lambda_1\), \(\lambda_2\), \(\ldots \lambda_\omega\) are the latent roots of \(m\), then \(f\lambda_1\), \(f\lambda_2\), \(\ldots f\lambda_\omega\) are those of \(fm\), including as a consequence that \[fm = \Sigma f\lambda_1 \frac{(m - \lambda_2)(m - \lambda_3) \ldots (m - \lambda_\omega)}{(\lambda_1 - \lambda_2)(\lambda_1 - \lambda_3) \ldots (\lambda_1 - \lambda_\omega)},\] and (3) the law of \emph{identity}, namely, that the powers and combinations of powers of two matrices \(m\), \(n\) of the order \(\omega\) are connected together by \((\omega + 1)\) equations whose coefficients are all included among the coefficients of the determinant to the Matrix \[x + ym + zn.\]}.

\NFolio{S4}{134}The law is that the nullity of the product of \emph{two} (and therefore of any number of) matrices cannot be less than the nullity of any factor nor greater than the sum of the nullities of the several factors which make up the product.

Suppose now that \(\lambda_1\), \(\lambda_2\), \(\ldots \lambda_\omega\) are the latent roots of any matrix with unequal latent roots of the order \(\omega\). It is obvious that any such term as \(m - \lambda_1\) will have the nullity \(1\), for its latent roots will be \(0\), \(\lambda_2 - \lambda_1\), \(\lambda_3 - \lambda_1\), \(\ldots \lambda_\omega - \lambda_1\), and consequently its \emph{vacuity} is \(1\).

Moreover we know from Cayley's famous identical equation that the nullity of the product of all the \(\omega\) factors is \(\omega\).

Hence it follows that if \(M_i\) contains \(i\), and \(M_j\) the remaining \(\omega - i\) of these factors (so that \(i + j = \omega\)), the nullity of \(M_i\) must be exactly \(i\) and of \(M_j\) exactly \(j\).

For the theorem above stated shows that \(M_i\) cannot have a nullity greater than \(i\), nor \(M_j\) a nullity greater than \(j\).

Hence if the nullity of the one were less than \(i\) or of the other less than \(j\), the nullity of \(M_iM_j\) would be less than \(i + j\), that is, less than \(\omega\), whereas its nullity is \(\omega\); hence the two nullities are respectively \(i\) and \(j\) as was to be shown.

Furthermore we know that the latent roots of \((m - \lambda_1)^\alpha\) are \((\lambda_1 - \lambda_1)^\alpha\); \((\lambda_2 - \lambda_1)^\alpha\); \(\ldots (\lambda_\omega - \lambda_1)^\alpha\).

Hence if the latent roots of \(m\) are all distinct, the nullity of \((m - \lambda_1)^\alpha\) is unity and consequently by the same reasoning as that above employed it follows that the nullity of
\[(m - \lambda_1)^{\alpha_1} . (m - \lambda_2)^{\alpha_2} \ldots (m - \lambda_i)^{\alpha_i}\]
is exactly \(i\).

I will now explain what is meant by the Involutant or Involutants of a system of two matrices of like order.

It will be convenient here to introduce the term “topical resultant” of a system of \(\omega^2\) matrices each of order \(\omega\).

We may denote any matrix say
\[\begin{matrix} a_{1,1} & a_{1,2} & \ldots & a_{1,\omega} \\ a_{2,1} & a_{2,2} & \ldots & a_{2,\omega} \\ \hdotsfor{4} \\ a_{\omega,1} & a_{\omega,2} & \ldots & a_{\omega,\omega} \end{matrix}\]
by the linear form
\[\begin{matrix} & a_{1,1}t_{1,1} & + a_{1,2}t_{1,2} & + \ldots & + a_{1,\omega}t_{1,\omega} \\ + & a_{2,1}t_{2,1} & + a_{2,2}t_{2,2} & + \ldots & + a_{2,\omega}t_{2,\omega} \\ \hdotsfor{5} \\ \hdotsfor{5} \\ + & a_{\omega,1}t_{\omega,1} & + a_{\omega,2}t_{\omega,2} & + \ldots & + a_{\omega,\omega}t_{\omega,\omega} \end{matrix}\] \NFolio{S4}{135}where the \(t\) system is the same for all matrices of the order \(\omega\). If, then, we have \(\omega^2\) such matrices, their topical resultant is the Resultant in the ordinary sense of the \(\omega^2\) linear forms above written, proper to each of them respectively.

Suppose now that \(m\), \(n\) are two independent matrices of the order \(\omega\), we may form \(\omega^2\) matrices by taking each power of \(m\) from \(0\) to \(\omega - 1\) as an antecedent factor, and can combine it with similar powers of \(n\) as a consequent factor, and in this way obtain \(\omega^2\) matrices, of which the first will be the \(\omega\)-ary unity, that is, a matrix of the order \(\omega\) in which the principal diagonal terms are all units and the other terms all zero. The topical resultant of these \(\omega^2\) matrices I shall for brevity denote as the Involutant to \(m\), \(n\).

In like manner, inverting the position of the powers of \(m\) and of \(n\) so as to make the latter precede instead of following the former in the \(\omega^2\) products above referred to, we shall obtain another topical resultant which may be termed the Involutant to \(n\), \(m\).

The reason why I speak of these topical resultants as involutants to \(m\), \(n\) or \(n\), \(m\) is the following:

In general if \(m\), \(n\) are two independent matrices, any other matrix \(p\), by means of solving \(\omega^2\) linear equations, may obviously be expressed as a linear function of the \(\omega^2\) products
\[(1, m, m^2, \ldots, m^{\omega-1})(1, n, n^2, \ldots, n^{\omega-1}).\]
There are, however, exceptions to this fact.

The most obvious exception is that which takes place when \(n\) is a function of \(m\); for then any \(\omega\) of the \(\omega^2\) products will be linearly related, and there will be substantially only \(\omega\) disposable quantities to solve \(\omega^2\) equations.

Another exception is when the \(m\), \(n\) Involutant, that is, the topical resultant of the \(\omega^2\) matrices, is zero; in which case the general values of the \(\omega^2\) disposable quantities each becomes infinite. So that \(m\), \(n\) may be said to be in a kind of mutual involution with one another. So, again, \(p\) may in general be expressed as a linear function of the \(\omega^2\) matrices
\[(1, n, n^2, \ldots, n^{\omega-1})(1, m, m^2, \ldots, m^{\omega-1}),\]
but when the \(n\), \(m\) Involutant vanishes this is no longer possible.

When \(\omega = 2\) the two involutants, considered as definite determinants, are absolutely equal in magnitude and in Algebraical sign, but when \(\omega\) exceeds \(2\) this is no longer the case; the two Involutants are then entirely distinct functions of the elements of \(m\) and \(n\).

\NFolio{S4}{136}Thus to take a simple example: if \(m = \begin{matrix} 1 & 0 & 0 \\ 0 & \rho & 0 \\ 0 & 0 & \rho^2 \end{matrix}\) and \(n = \begin{matrix} 0 & \rho & k \\ k & 0 & \rho^2 \\ 1 & k & 0 \end{matrix}\) it will be found by direct calculation of two topical resultants of the 9th order, that the two involutants will be
\[81(\rho - \rho^2)(k^3 - \rho)^3 \text{ and } 81(\rho^2 - \rho)(k^3 - \rho^2)^3\]
respectively. The reason why the two involutants coincide in the case of \(\omega = 2\) is not far to seek. It depends upon the fact of the existence of the mixed identical equation
\[mn + nm - 2bn - 2cm + 2e = 0;\]
from which it is obvious that the topical resultant of \(1\), \(m\), \(n\), \(mn\) is the negative of that of \(1\), \(m\), \(n\), \(nm\) or identical with that of \(1\), \(n\), \(m\), \(nm\).

By direct calculation it will be found that the Involutant \(m\), \(n\), or \(n\), \(m\), where \(m = \begin{matrix} f & g \\ h & k \end{matrix}\) \(n = \begin{matrix} f' & g' \\ h' & k' \end{matrix}\) is
\[-(gh' - g'k\Sic{162})^2 + \{(f - k)g' - (f' - k')g\}\{(f - k)h' - (f' - k')h\},\]
which is the same thing as the content of the matrix \((mn - nm)\). It may also be shown \emph{à priori} or by direct comparison to be identical (to a numerical factor \emph{près}) with the Discriminant of the Determinant to the matrix \((x + ym + zn)\) which is a ternary quantic of the second order. Its actual value is \(4\) times that discriminant.

Let us consider the analogous case of Mechanical Involution of lines in a plane or in space. There are two questions to be solved. The one is to find the condition that the Involution may exist, that is, that a set of equilibrating forces admit of being found to act along the lines; the second, to determine the relative magnitudes of the forces when the involution exists, and this is the simpler question of the two.

In like manner we may consider two questions in the case of \(m\), \(n\) being in either of the two kinds of involution; the one being to find what the condition is of such involution existing, the other what are the coefficients\Sic{163} of the \(\omega^2\) coefficients in the equation which connects the \(\omega^2\) products, when the involution exists.

This latter part of the question (surprising as the assertion may appear and is) admits of a very simple and absolutely general direct and almost instantaneous solution by means of the Law of Nullity, above referred to, as I will proceed to show.

The determination of the Involutants, or at all events of their product, will then be seen to follow as an immediate consequence from this prior determination of the form of the equations which express the involutions of the two kinds respectively.

\NFolio{S4}{137}But first it may be well to explain why and in what sense I refer in the title to Involutants as belonging to a class of invariants. I say, then, that universally involutants are invariants in this sense, that if for \(m\) and for \(n\), any function of \(m\), or any function of \(n\) be substituted, the ratio of the two Involutants, say \(I\) and \(J\), remains unaltered. By virtue of the Identical Equation \((m)^i\) will be of the form of
\[A_i + B_i\Sic{164} + C_im^2 + \ldots + L_im^{\omega-1}\]
and as a consequence it is easy to see that when \(m^i\) is substituted for \(m\), \(I\) and \(J\) will become respectively \(PI\), \(PJ\) where \(P\) is the \(\omega\)th power of the determinant to the matrix formed by writing under one another the \((\omega - 1)\) lines of terms, of which the line \(B_i\), \(C_i\), \(\ldots\); \(L_i\) is the general expression.

Moreover, in the particular case where \(\omega = 2\) and \(I = J\)\Fn{I for some time had imagined, and indeed thought I had proved, that the two involutants were always identical. When crossing the Atlantic last month on board the “Arizona,” having hit upon a pair of matrices of the third order, for which the two topical resultants admitted of easy calculation, I found, to my surprise, that they were perfectly distinct. The cause of the failure of the supposed proof constitutes a paradox which will form the subject of a communication to a future meeting of the Johns Hopkins Mathematical Society. \NPar I will here only premise that the seeming contradiction between the logical conclusion and the facts of the case takes its rise in a sort of mirage with which invariantists are familiar, namely: the apparent \emph{à priori} establishment of algebraical forms as the result of perfectly valid processes, which forms have no more real existence in nature than the Corona of the Sun under our Dr Hastings' scrutinizing gaze: the contradiction between the logical inference and the truth being accounted for by the circumstance that any such supposed form on actual performance of the operations indicated, turns out to be a congeries of terms, each affected with a null coefficient; we are thus taught the lesson that all \emph{à priori} reasoning until submitted to the test of experience, is liable to be fallacious, and it is impossible to prove that a proof may not be erroneous by any other method than that of actual trial of the results which it is supposed to yield.}, besides being an Invariant in this modified sense, \(I\) will be an invariant in a sense including but transcending the more ordinary conception of an Invariant; for if when, for \(m\) and \(n\), \(f(m, n)\) and \(\phi(m, n)\) are substituted, \(I\) becomes \(I'\), then \(I'\) will contain \(I\) as a factor; this is a consequence of the fact that when \(m\) and \(n\) are in involution \(f(m, n)\) and \(\phi(m, n)\) will also be in involution, for in consequence of the identical equation
\[mn + nm - 2bn - 2cm + 2e = 0\]
\(f\) and \(\phi\) and \(f\phi\) will each be reducible to the form
\[A + Bm + Cn + Dmn\]
and it is obvious from the ordinary theory of the determinants that the topical resultant of \(1\), \(\left(\text{meaning } \begin{matrix} 1 & 0 \\ 0 & 1 \end{matrix}\right)\), and three linear functions of \(1\), \(m\), \(n\), \(nm\), will contain as a factor the topical resultant of \(1\), \(m\), \(n\), \(mn\).

Nor must it be supposed that Involutants are the only species of invariants in the modified sense first described which appertain to the \NFolio{S4}{138}system \(m\) and \(n\). Thus, for example, when \(\omega = 2\) it is not only true that the determinant of the matrix \(mn - nm\) is such a kind of Invariant (which for greater clearness it may be desirable to denote by the term Perpetuitant\Fn{\emph{Perpetuitant} formed from \emph{perpetuity} by analogy to Annuitant from Annuity. Perpetuant would have been better, but that it has already been applied by myself in the theory of Invariants in a sense recognized and adopted by Cayley, Hammond, and MacMahon.}), but each element of that matrix will also be a perpetuitant, and these \(4\) perpetuitants, when for \(m\), \(n\) \(\rho m\), \(\phi n\) are substituted, will be in an invariable ratio to one another and to either square root of the Involutant.

In like manner it will eventually be seen that for two matrices \(m\), \(n\) of any order \(\omega\), it is possible to form a matrix of the order \(\omega\) analogous to \(mn - nm\) \(\Bigl(\)which be it observed may be regarded as the Determinant of the matrix \( \begin{matrix} m & n \\ m & n \end{matrix}\)\(\Bigr)\) each of whose \(\omega^2\) terms will be in a constant ratio to each other and to any \(\omega\)th root of \(I\) and of \(J\).

I will now return to the problem of finding what is the form of the equation which connects the \(\omega^2\) matrices denoted by
\[(1, m, m^2, \ldots m^{\omega-1})(1, n, n^2, \ldots n^{\omega-1})\]
when such an equation admits of being formed, that is, \(I = 0\).

To fix the ideas let us suppose that \(m\), \(n\) are matrices of the 3rd order of perfectly general form so that the \(m\), \(n\) involution necessitates the satisfaction of one single condition, \(I = 0\).

Let \(A + Bn + Cn^2 = 0\) be the equation whose form is to be determined where \(A\), \(B\), \(C\), are each of them quadratic functions of \(m\). I say that neither \(A\), \(B\), nor \(C\), can contain a non-vacuous linear factor. For suppose that any one of them as \(A\) should contain the non-vacuous factor \(m + q\), and that
\[A = (m + q)(am + p).\]

Then we may multiply the equation by \((m + q)^{-1}\) and thus obtain the equation
\[(am + p) + B'n + C'n^2 = 0,\]
that is, we have an equation in which not all \(9\) but only \(8\) of the terms signified by \((1,\penalty300  m,\penalty300  m^2)(1,\penalty300  n,\penalty300  n^2) = 0\) are linearly related. But this obviously implies, contrary to the hypothesis, the existence of two equations of condition instead of one.

Hence then \(A\) must be of the form \(c(m - \lambda)(m - \lambda')\) where \(\lambda\), \(\lambda'\) are each of them a latent root of \(m\); whether the same or different remains to be determined.

In like manner it may be shown that \(B\) is of the form \(c_1(m - \lambda_1)(m - \lambda_1')\) and \(C\) of the form \(c_2(m - \lambda_2)(m - \lambda_2')\). But now I say further that
\[(m - \lambda)(m - \lambda'), \quad (m - \lambda_1)(m - \lambda_1'), \quad (m - \lambda_2)(m - \lambda_2')\]
must be identical.

\NFolio{S4}{139}For, firstly, suppose that any one pair of the \(\lambda\)'s, say \(\lambda\), \(\lambda'\), are distinct. If any other pair, say \(\lambda_2\), \(\lambda_2'\), is not identical with this pair, on multiplying the equation by \(m - \lambda''\), where \(\lambda''\) is the 3rd latent root of \(M\Sic{165}\), the term containing the term \(A(\lambda \ldots \lambda'')\) will vanish, but \(B(\lambda \ldots \lambda'')\) will not vanish and consequently there will be an equation, if \(C(\lambda \ldots \lambda'')\) does not vanish, between \(6\) only, and if \(C(\lambda \ldots \lambda'')\) does vanish, between \(3\) only of the \(9\) terms denoted by \((1,\penalty300  m,\penalty300  m^2)(1,\penalty300  n,\penalty300  n^2)\), contrary to hypothesis.

The only remaining supposition is that \(A\), \(B\), \(C\) are each perfect squares. Suppose, then, that any one of them as \(A\) is a multiple of \((m - \lambda)^2\); unless \(B\), \(C\) are each of them also multiples of the same, on multiplying the equation by \((m - \lambda')(m - \lambda'')\), one of the three coefficients of \(1\), \(n\), \(n^2\) will vanish but one at least of the other two will not vanish, which is impossible for the same reason as before. Hence the left-hand side of the equation of involution must contain \((m - \lambda)(m - \lambda')\) as a sinister factor where \(\lambda\), \(\lambda'\) (whether the same or different) are latent roots of \(\lambda\Sic{166}\). And in like manner precisely, by arranging the equation of involution under the form \(A' + mB' + m^2C'\) where \(A'\), \(B'\), \(C'\) are quadratic functions of \(n\), it may be found that the same function must contain \((n - \mu)(n - \mu')\) where \(\mu\), \(\mu'\) are latent roots of \(n\) as a dexter factor.

Hence the form of the equation must be
\[(m - \lambda)(m - \lambda')(n - \mu)(n - \mu') = 0.\]

It is easy to see that we cannot have \(\lambda\) and \(\lambda'\) the same latent root of \(m\) and at the same time \(\mu\), \(\mu'\) the same latent root of \(n\), for then the above product would have at most the nullity \(2\) whereas it is an absolute null, that is, has the nullity \(3\).

But I will now show that \(\lambda\), \(\lambda'\) and \(\mu\), \(\mu'\) must each consist of unlike roots. Let \(t\) be any term of the matrix
\[(m - \lambda)(m - \lambda')(n - \mu)(n - \mu'),\]
where \(t\) will be a known function of the elements of \(m\), \(n\), of \(\lambda\), \(\lambda'\) entering symmetrically, and of \(\mu\), \(\mu'\) also entering symmetrically: this is the same thing as saying that \(t\) will be a function of the elements of \(m\) and \(n\), of \(\lambda''\), \(\mu''\), and of the coefficients of the equations which contain the \(3\) latent roots of \(\lambda\) and \(\mu\)\Sic{167} respectively.

Consequently the product of the \(9\) values of \(t\) found by writing \(\lambda''\), \(\lambda'\), \(\lambda\) for \(\lambda''\), and \(\mu''\), \(\mu'\), \(\mu\) for \(\mu''\), will be a rational integer function of the elements of \(m\), \(n\) which vanishes when the Involutant \(I\) vanishes and must consequently contain \(I\) as a factor. If then, \emph{in any single instance}, the matrix
\[(m - \lambda)^2(n - \mu')(n - \mu'')\]
does not vanish for some one value of \(\lambda\) and \(\mu\) when \(I\) vanishes, it cannot be the form, or \emph{one of two} conceivably possible coexisting forms, of the \NFolio{S4}{140}left-hand side of the general equation of involution. A similar remark of course applies to
\[(m - \lambda_1)(m - \lambda_2)(n - \mu_1)^2.\]

Let now
\[m = \begin{matrix} 1 & 0 & 0 \\ 0 & \rho & 0 \\ 0 & 0 & \rho^2 \end{matrix}, \quad n = \begin{matrix} 0 & \rho & k \\ k & 0 & \rho^2 \\ 1 & k & 0 \end{matrix}.\]

The latent roots of \(m\) are \(1\), \(\rho\), \(\rho^2\), and of \(n\) are \(\theta\), \(\rho\theta\), \(\rho^2\theta\), where \(\theta = {}^{3}\surd(1 + k^3)\); we have also
\[m^2 = \begin{matrix} 1 & 0 & 0 \\ 0 & \rho^2 & 0 \\ 0 & 0 & \rho \end{matrix}, \quad n^2 = \begin{matrix} -\rho^2k & k^2 & 1 \\ \rho^2 & -k & k^2 \\ k^2 & \rho & -\rho k \end{matrix}.\]

The three values of \((m - \lambda')(m - \lambda'')\) are
\[\begin{matrix} 3 & 0 & 0 \\ 0 & 0 & 0 \\ 0 & 0 & 0 \end{matrix}, \quad \begin{matrix} 0 & 0 & 0 \\ 0 & 3\rho^2 & 0 \\ 0 & 0 & 3\rho \end{matrix}, \quad \begin{matrix} 0 & 0 & 0 \\ 0 & 3\rho & 0 \\ 0 & 0 & 3\rho^2 \end{matrix},\]
and the three values of \((n - \mu_1)(n - \mu_2)\) are
\[\begin{gathered} \begin{vmatrix} -\rho^2k + \theta^2 & k^2 + \rho\theta & 1 + \theta k \\ \rho^2 + \theta k & -k + \theta^2 & k^2 + \rho^2\theta \\ k^2 + \theta & \rho + \theta k & -\rho k + \theta^2 \end{vmatrix} \quad \begin{vmatrix} -\rho^2k + \rho^2\theta^2 & k^2 + \rho^2\theta & 1 + \rho\theta k \\ \rho^2 + \rho\theta k & -k + \rho^2\theta^2 & k^2 + \theta \\ k^2 + \rho\theta & \rho + \rho\theta k & -\rho k + \rho^2\theta^2 \end{vmatrix} \\ \begin{vmatrix} -\rho^2k + \rho^2\theta\Sic{168} & k^2 + \theta & 1 + \rho^2\theta k \\ \rho^2 + \rho^2\theta k & -k + \rho\theta^2 & k^2 + \rho\theta \\ k^2 + \rho^2\theta & \rho + \rho^2\theta k & -\rho k + \rho\theta^2 \end{vmatrix}. \end{gathered}\]

The general value of
\[(m - \lambda_1)(m - \lambda_2)(n - \mu_1)(n - \mu_2)\]
will (to a numerical factor \emph{près}) be a matrix consisting of a single column accompanied by two columns of zeros, the non-zero column being some one of the \(9\) columns found in the above \(3\) matrices.

Now by direct calculation we know that the \(n\), \(m\) Involutant in this case is a numerical multiple of \((k^3 - \rho^2)^3\) and vanishes when \(k^3 = \rho^2\), which gives \(\theta = {}^{3}\surd(1 + \rho^2)\), that is, \(-\rho = \theta^3\), and if we please \(k = \theta^2\).

Hence not merely one but three of the products of
\[(m - \lambda')(m - \lambda'')(n - \mu')(n - \mu'')\]
will in this case vanish, for the above equations will cause the 2nd, 4th and 9th columns all to become columns of nulls.

If now instead of the factor \((m - \lambda')(m - \lambda'')\) we substitute the factor \((m - \lambda)^2\), the three values of \((m - \lambda)^2\) will become
\[\begin{matrix} 0 & 0 & 0 \\ 0 & -3\rho & 0 \\ 0 & 0 & -3\rho^2 \end{matrix} \quad \begin{matrix} -3 & 0 & 0 \\ 0 & 0 & 0 \\ 0 & 0 & -3\rho^2 \end{matrix} \quad \begin{matrix} -3 & 0 & 0 \\ 0 & -3\rho & 0 \\ 0 & 0 & 0 \end{matrix}\] \NFolio{S4}{141}so that if
\[(m - \lambda)^2(n - \mu')(n - \mu'')\]
is to vanish, it will readily be seen that each of two columns of one or the other of the two matrices representing \((n - \mu')(n - \mu'')\) will have to vanish simultaneously, and that this cannot be brought to pass when \(\theta^3 = -\rho\) and \(k^3 = \rho^2 = \theta^6\) whether we make \(k = \theta^2\) or \(-\theta^5\) or \(\theta^8\).

Hence
\[(m - \lambda)^2(n - \mu')(n - \mu'') = 0\]
is not an admissible general involution form of equation. Similarly by interchanging the above special values assigned to \(m\) and \(n\), it may be shown that
\[(m - \lambda')(m - \lambda'')(n - \mu)^2 = 0\]
is not an admissible form, and consequently that the one universal form of the involution equation is expressed by saying that
\[(m - \lambda')(m - \lambda'')(n - \mu')(n - \mu'')\]
is an absolute null. If no connexion exists between the elements of \(m\) and \(n\), we know from the law of nullity that the above matrix has a nullity \(2\), that is, that all its minors except the elements themselves have zero contents. The effect of the vanishing of \(I\) is to make the elements themselves one and all vanish when the two sets of latent roots are duly selected.

So in general if
\[F = \lambda^\omega - A_1\lambda^{\omega-1} + A_2\lambda^{\omega-2} - A_3\lambda^{\omega-3} \ldots = 0,\]
and
\[G = \mu^\omega - B_1\mu^{\omega-1} + B_2\mu^{\omega-2} - B_3\mu^{\omega-3} \ldots = 0,\]
are the two equations to the latent roots of \(m\), \(n\) matrices of order \(\omega\), and if
\[M = m^{\omega-1} - (A_1 - \lambda)m^{\omega-2} + (A_2 - A_1\lambda + \lambda^2)m^{\omega-3} \ldots\]
and
\[N = n^{\omega-1} - (B_1 - \mu)n^{\omega-2} + (B_2 - B_1\lambda + \lambda^2\Sic{169})n^{\omega-3} \ldots,\]
\(MN = 0\) for some value of \(\lambda\) and of \(\mu\) is the one equation of involution, and \(NM = 0\) for some value of \(\lambda\) and some value of \(\mu\) is the other such equation.

I will now show how to deduce from the above statement the following marvellous theorem.

Let \(H\) represent the sum of the product of each term in the matrix \(M\) by its \emph{altruistic opposite} in \(N\) (so that \(H\) is a function of \(\lambda\) and \(\mu\) and of degree \(\omega - 1\) in each of them) then will the ordinary Algebraical Resultant of \(F\), \(G\), \(H\)\Fn{The system of equations whose resultant expresses the undifferentiated condition of involution, may be written under the form \((x, y)^\omega = 0\); \((z, t)^\omega = 0\); \((x, y)^{\omega-1}\Sic{170} = 0\). \emph{Quære} whether such a resultant may not be written under the form of a determinant by an application of the Dialytic Method?} be exactly equal (in magnitude as well as form) to the product of the two involutants to the \emph{corpus} \(m\), \(n\)\Fn{If \(I\) and \(J\) be the two involutants, \(I = 0\) will be the condition of left-handed involution of \(m\), \(n\) or right-handed of \(n\), \(m\), and \(J = 0\) of right-handed involution of \(m\), \(n\) or left-handed of \(n\), \(m\), for Involution, like light, “has sides.” But \(IJ = 0\) will be the condition of \emph{one} or \emph{the other} kind, or so to say of undifferentiated Involution.}.

\NFolio{S4}{142}By the theorem proved at the beginning of this note, the nullity of \(M\) and that of \(N\) are each \(\omega - 1\), hence the nullity of \(MN\) and consequently \emph{à fortiori} its vacuity cannot be less than \(\omega - 1\), and accordingly the identical equation to \(MN\) may be written under the form
\[(MN)^\omega - H(MN)^{\omega-1} = 0,\]
where \(H\) is the sum of the product of each element in the Matrix \(M\) or the Matrix \(N\) multiplied by its altruistic opposite in the other. Suppose now that \(I = 0\) then for some one system of \(\lambda\), \(\mu\) out of the \(\omega^2\) systems given by the equations \(F = 0\), \(G = 0\), \(H\) must vanish (for the nullity and \emph{à fortiori} the vacuity of \(MN\) in that case becomes \(\omega\)); hence the \emph{double norm} of \(H\), that is, the product of the \(\omega^2\) values of \(H\), or, which comes to the same thing, the resultant of \(F\), \(G\), \(H\), must vanish when \(I\) vanishes and must therefore contain \(I\); in like manner because the nullity of \(NM\) and \emph{à fortiori} its vacuity is \(\omega\) when \(J = 0\), it follows that the same resultant, say \(R\), must contain also \(J\); \(R\) will therefore contain \(IJ\), from which it may readily be concluded that it can differ from \(IJ\), if it differ at all, only by a numerical factor.

I need hardly pause to defend the assumption that \(I\), \(J\) have no common factor, and that it is the first and not necessarily any higher power of \(R\) which contains \(IJ\); the single instance, when
\[m = \begin{matrix} 1 & 0 & 0 \\ 0 & \rho & 0 \\ 0 & 0 & \rho^2 \end{matrix}, \quad n = \begin{matrix} 0 & \rho & k \\ k & 0 & \rho^2 \\ 1 & k & 0 \end{matrix},\]
of \(I\), \(J\) being respectively (to a numerical factor \emph{près}) the cubes of \(k^3 - \rho\) and \(k^3 - \rho^2\) which have no common factor, settles the first part of this assumption at all events for the case of \(\omega = 3\), and as regards the second, it is only necessary to show that neither \(I\) nor \(J\) is equal to, or contains a square or higher power of a function of the letters in \(m\) and \(n\) as may be done easily enough when \(\omega = 3\) by another simple instance\Fn{Limiting ourselves to the case of matrices of the third order, if we take for \(m\), \(n\) the matrices \(\begin{matrix} 0 & b & 0 \\ d & 0 & f \\ 0 & h & 0 \end{matrix}\), \(\begin{matrix} 0 & B & 0 \\ D & 0 & F \\ 0 & H & 0 \end{matrix}\), it may be shown by direct computation that one of the Involutants becomes \[(bH - hB)^2(fD - dF)^2(bd + fh)(BD - FH)(dB - fH).\{(hF + bD)^2 - (bd + fh)(BD + FH)\},\] and consequently if there were any square factor in either involutant such factor would contain the elements belonging to the two sets indecomposably blended, but on the other hand, if we take for \(m\), \(n\) the matrices \(\begin{matrix} 1 & 0 & 0 \\ 0 & \rho & 0 \\ 0 & 0 & \rho^2 \end{matrix}\), \(\begin{matrix} 0 & f & F \\ G & 0 & g \\ h & H & 0 \end{matrix}\), either involutant to \(m\), \(n\) may easily be shown (also by direct computation) to be made up of three factors, each of which is an indecomposable cubic function of \(f\), \(g\), \(h\), \(F\), \(G\), \(H\). Hence it follows that neither involutant can in its general form contain any square factor. As a matter of fact, not only for ternary matrices but for matrices of any order, there can be no reasonable doubt whatever in any sane mind that every Involutant is \emph{absolutely} indecomposable. One must try, however, to obtain a strict proof of this upon the general principle of crushing every logical difficulty regarded as a challenge to the human reason, which falls in our way; it is in overcoming the difficulties attendant upon the proof of negative propositions that the mind acquires new strength and accumulates the materials for future and more significant conquests. To prove that involutants in their general form are indecomposable may possibly, I imagine, prove to be a hard nut to crack, or it may be exceedingly easy.}. We may then at once proceed to compare the dimensions of \(R\) with those of \(I\) and \(J\).

\NFolio{S4}{143}\(R\) being the product of \(\omega^2\) values of \(\lambda^{\omega-1}\mu^{\omega-1} + \text{etc.}\), where \(\lambda\), \(\mu\) are codimensional with the elements in \(m\) and \(n\) respectively, is obviously of the degree \(\omega^2.(\omega - 1)\) in regard to each set of elements, that is, of the degree \(2\omega^2(\omega - 1)\) in regard to the two sets taken together.

Consider now the degree of \(I\); this is the topical resultant of \(\omega^2\) matrices of the form \(m^i.n^j\), where
\[i = 0, 1, 2, \ldots \omega - 1, \quad j = 0, 1, 2, \ldots \omega - 1,\]
so that each term in \(I\) will consist of a combination of \(\omega^2\) elements selected respectively from these \(\omega^2\) matrices. If \(\omega\) is even, there will be \(\frac{\omega^2}{2}\) pairs of matrices, one of any such pair of the form \(m^in^j\), the other of form \(m^{\omega-1-i}.n^{\omega-1-j}\), and the combination of elements taken from any such pair will be of the collective degree \(2(\omega - 1)\) in the two sets of elements, so that the total degree of the Involutant will be \(\frac{\omega^2}{2}.2(\omega - 1)\) or \(\omega^2(\omega - 1)\). If again \(\omega\) is odd, there will be \(\frac{1}{2}(\omega^2 + 1\Sic{171})\) such pairs, and one factor (unpaired) belonging to the matrix \(m^{\frac{\omega-1}{2}}.n^{\frac{\omega-1}{2}}\) of the collective degree \((\omega - 1)\). Hence the degree of the involutant will be
\[(\omega^2 - 1)(\omega - 1) + (\omega - 1) \text{ or } \omega^2(\omega - 1)\]
as before.

Hence the product of \(IJ\) is of the degree \(2\omega^2(\omega - 1)\), or the same as \(R\), and consequently (at all events to a numerical factor \emph{près}) \(R\) and \(IJ\) coincide, which is the essential thing to be proved.

N.B. As regards \(\omega = 3\), the above proof is exact; for higher values of \(\omega\) to make it valid, it must be demonstrated as a Lemma that the two general twin involutants (even were they decomposable forms, which they undoubtedly are not) could not have any common factor, nor either of them contain any square factor. The Resultant of \(F\), \(G\), \(H\) may be compared to a cradle just large enough to contain the twin forms in question, so as to give assurance that no other form is mixed up with them; and the proof given above shows that this must be the case if neither twin is doubled \NFolio{S4}{144}up upon itself, and if the two do not grow into one another, but like such creatures each possesses a perfectly distinct organization.

A single instance will serve to establish the fact that the Resultant of \(F\), \(G\), \(H\) is the very product \(IJ\) itself, without any numerical multiplier. I have made this verification for binary and ternary matrices, and as the point is not one of an essential importance need not dwell here further upon it.

To pass to a much more important subject, I am inclined to anticipate as the result of a long and interesting investigation into the relations of the involutants of a certain particular \emph{corpus} of the third order that the \emph{sum} of the two involutants of any \emph{corpus} admits of being represented by means of invariants similar in kind to that which expresses the single involutant to a binary \emph{corpus} \((m, n)\), namely, the content of (that is, the determinant to) the matrix \(mn - nm\), which itself (as previously observed) may be written as the determinant to the matrix \(\begin{Bmatrix} m & n \\ m & n \end{Bmatrix}\), or say \((m, n)_2\); and in some similar way it is, I think, not unlikely that the \emph{product} also of the two involutants (the resultant of \(F\), \(G\), \(H\)) is capable of being expressed; but I must for the present content myself with exhibiting the bare fact of the existence of invariants of the kind referred to for matrices of any order.

Suppose then that \(m\), \(n\) is a \emph{corpus} of the third order. Form the determinant
\[\left.\begin{matrix} m & n & m^2 & n^2 \\ m & n & m^2 & n^2 \\ m & n & m^2 & n^2 \\ m & n & m^2 & n^2 \end{matrix}\right\}, \text{ say } (m, n, m^2, n^2)_4.\]

The number of terms, half of them positive and half of them negative, in such determinant is \(24\); but of these, all but \(8\) will obviously appear as pairs of equal terms affected with opposite signs and so cancel one another: the \(8\) excepted ones are those in which no \(m\) and \(n\) come together, \emph{to wit}:
\[\begin{gathered} mnm^2n^2 + nmn^2m^2 + m^2n^2mn + n^2m^2nm \\ - m^2nmn^2 - nm^2n^2m - mn^2m^2n - n^2mnm^2. \end{gathered}\]

The determinant to this matrix will be of the total degree \(18\) in the two sets of elements belonging to \(m\) and \(n\) respectively, that is, of the degree \(9\) in respect to each set of elements \emph{per se}. And so in general if \(m\), \(n\) be of the order \(\omega\) the determinant
\[(m, m^2, \ldots m^{\omega-1}, n, n^2, \ldots n^{\omega-1})_{2\omega}\]
will contain only \(2(\pi\omega)^2\) effective terms, of which half will bear the positive and the others the negative sign.

\NFolio{S4}{145}The determinant to this matrix will be of the order
\[\omega[2\{1 + 2 + \ldots + (\omega - 1)\}], \text{ that is, } (\omega - 1)\omega^2,\]
in regard to the combined elements in \(m\) and \(n\), that is, equi-dimensional with either involutant to the \emph{corpus} \(m\), \(n\).

Whatever else may be its properties (on which I do not dare yet to pronounce), it is certain that such determinant (and over and above that, every term in the matrix of which it is the content) will be an Invariant to the \emph{corpus} in the same sense in which either Involutant has been previously shown to be entitled to bear that name. And here for the present it becomes necessary for me to break off, bidding \emph{au revoir} to any reader who may peruse this sketch, and trusting to meet him again in the broader field of the \emph{American Journal of Mathematics}, where I hope to be spared to set out this portion of the theory with more certainty, and the whole doctrine of multiple quantity with much greater completeness and in more ample detail than is possible within the limits of the \emph{Circulars} and in the short interval remaining between the present time and the date of my intended departure for Europe.

\UnitStart{16}{PAPER 16}{16. On the Three Laws of Motion in the World of Universal Algebra}
\NFolio{S4}{146}\PaperTitle{On the Three Laws of Motion in the World of Universal Algebra}
\SourceLine{\emph{Johns Hopkins University Circulars}, \textsc{iii}. (1884), pp. 33, 34, 57.}
\textsc{In} the preceding \emph{Circular} allusion was made to the three cardinal principles or conspicuous landmarks in Universal Algebra; these may be called, it seems to me (without impropriety), its Laws of Motion, on the ground that as motion is operation in the world of pure space, so operation is motion in the world of pure order, and without claiming any exact analogy between these and Newton's laws, it will be seen that there is an element in each of the former which matches with a similar element in the latter, so that there is no difficulty in pairing off the two sets of laws and determining which in one set is to be regarded as related by affinity with which in the other. They may be termed the law of \emph{concomitance} or \emph{congruity}, the law of \emph{consentaneity} and the law of \emph{mutuality} or \emph{community}.

The law of congruity is that which affirms that the latent roots of a matrix follow the march of any functional operation performed upon the matrix, not involving the action of any foreign matrix; it is the law which asserts that any function of a latent root to a matrix is a latent root to that same function of the matrix; in so far as it regards a matrix \emph{per se}, or with reference solely to its environment, it obviously pairs off with Newton's first law.

The law of \emph{consentaneity}, which is an immediate inference from the rule for combining or multiplying substitutions or matrices, is that which affirms that a given line (or parallel of latitude) can be followed out in the matrices resulting from the continued action of a matrix upon a fixed matrix of the same order, that is, in the series \(M\), \(mM\), \(m^2M\), \(m^3M\), \(\ldots\) (which may be regarded as so many modified states of the original matrix) without reference to any other of the lines or parallels of latitude in the series, or again any column or parallel of longitude in the correlated series \(M\), \(Mm\), \(Mm^2\), \(\ldots\) without reference to any other such column or parallel of longitude.

\NFolio{S4}{147}An immediate consequence of this obvious fact (a direct consequence for\Sic{172} the rule of multiplication) obtained by dealing at will with either of the systems of parallels referred to, is that a system of simultaneous linear equations in differences may be formed for finding each term in any given line or in any given column at any point in the series, and the integration of these equations leads at once to the conclusion that any term of given latitude and longitude in the \(i\)th term of either series is a syzygetic function of the \(i\)th powers of the latent roots of \(m\).

If, then, \(M\) be made equal to multinomial unity, this at once shows that supposing \(\omega\) to be the order of \(m\), on substituting \(m\) for the \emph{carrier} (or latent variable) in the latent function to \(m\), and multiplying the last term by the proper multinomial unit, the matrix so formed is an absolute null, which proves the proposition concerning the “identical equation” first enunciated by Professor Cayley in his great paper on Matrices in the \emph{Philosophical Transactions} for 1858.

This proposition admits of augmentation, (1), from within, as shown in a former note, by applying to it the limiting law of the nullity of a product (a branch of the 3rd law), which leads to the very important conclusion that the nullity of any factor of the function of a matrix which is an absolute null, or more generally of any product of powers of its linear factors, is exactly equal to the number of distinct linear factors which such factor or product contains, at all events, in the general case where the latent roots are all unequal; and (2), from without, by substituting for \(m\), \(m + \epsilon n\) where \(n\) is any second matrix whatever and \(\epsilon\) is an infinitesimal. This leads to the \emph{catena} of identities, to which allusion has been made in the preceding \emph{Circular}. Then, again, the \emph{endogenous} growth of the theorem (that which determines the exact nullity of any factor of the left-hand side of the identical equation) in its turn seems to lead to a remarkable theorem concerning the form of the general term of any power of \(m\) into \(M\).

Observe that every such term is expressed as a syzygetic function of powers of the \(\omega\) latent roots, and contains, therefore, \(\omega\) constants, so that the total number of syzygetic multipliers is \(\omega^3\); but the number of variables in \(m\) and \(M\) together is \(2\omega^2\); and, consequently, apart from the \(\omega\) arbitrary latent roots the number of independent constants in \(m^iM\) should be \(2\omega^2 - \omega\). The \(\omega^3\) syzygetic multipliers ought then to contain only \(\omega(2\omega - 1)\) arbitrary constants, and such will be found to be the case by virtue of the following hypothetical theorem: Calling \(\lambda\) any one of the latent roots, the multipliers of \(\lambda^i\) in \(m^iM\) will form a square of \(\omega^2\) quantities; the theorem in question\Fn{I have not had leisure of mind, being much occupied in preparing for my departure, to reduce this theorem to apodictic certainty. I state it therefore with all due reserve.} is that every minor of the second order in such square is zero, so that the \(\omega^2\) terms in the square is given when the bounding angle containing \NFolio{S4}{148}\(2\omega - 1\) terms is given; and the same being true for the multipliers of each latent root (which resolve themselves into \(\omega\) squares) the number of arbitrary quantities in all is \(\omega(2\omega - 1)\) as has to be shown.

The law of \emph{consentaneity} in so far as it relates to the decomposition of the motion of a matrix into a set of parallel motions, has an evident affinity with Newton's second law\Fn{For another and closer bond of affinity between the two laws see concluding paragraph of this note.}.

Remains the law of \emph{mutuality}, which is concerned with the effect of the mutual action upon one another of two matrices, and so claims kindred with Newton's third law.

This law branches off into two, one of which may be termed the law of reversibility, the other that of co-occupancy or permeability.

The law of reversibility affirms that the latent function of the product of two matrices is independent of the sense in which either of them operates upon the other, that is, is the same for \(mn\) as for \(nm\), just as the kinetic energy developed by the mutual action of two bodies is not affected by their being supposed to change places.

As regards the second branch of the third law, the word co-occupancy refers to the fact that although the space occupied by two similarly shaped figures (say two spheres) is not absolutely determined (in the absence of other data) by the spaces occupied by them each separately (for they may intersect or one of them coincide with or contain the other), a superior as well as an inferior limit to such joint occupation is so determined; the inferior limit being the space occupied by either such figure, that is, the \emph{dominant} of these two given spaces, and the superior limit their arithmetical sum. So the nullity resulting from the action in either sense of two matrices upon one another is not given when their separate nullities are assigned, but has for an inferior limit the dominant of these two nullities and for a superior limit their sum; the nullities of the two component matrices may also be conceived under the figure of two gases or other fluids which are mutually \emph{permeable} and capable of occupying each other's pores.

Although the limits spoken of are independent of the sense in which the two matrices act on one another, it must not however be supposed that the actual resultant nullity is unaffected by that circumstance; thus, for example, if the latent roots of a ternary matrix \(m\) are \(\lambda\), \(\lambda'\), \(\lambda''\), the nullity resulting from \((m - \lambda)(m - \lambda')\) acting sinistrally upon \((m - \lambda'')n\), that is, of \((m - \lambda)(m - \lambda')(m - \lambda'')n\) is \(3\), but from the same acting dextrally upon the same, that is, of \((m - \lambda'')n(m - \lambda)(m - \lambda')\), need not necessarily exceed \(2\).

\NFolio{S4}{149}Such then are the three primary Laws of Algebraical Motion; but as Conservation of areas, \emph{Vis viva}, D'Alembert's Principle, the principle of Synchronous Vibrations, of Least action, and various other general laws may be deduced from Newton's three ground laws, so, of course, various subordinate but very general laws may be deduced from the interaction of the above stated three ground laws, namely, the law of Congruity, the law of Consentaneity, and the law of Mutuality.

The deduction of the catena of identical equations connecting two matrices \(m\) and \(n\) from the second and third laws combined, affords an instance of such derivative general laws. Another instance of the same is the theorem that when the product resulting from the action upon one another of two matrices, is the same in whichever of the two senses the action takes place, the matrices must be functionally related, unless one of them is a scalar, that is, a multiple of multinomial unity, at all events when neither \(m\) nor \(n\) possesses a pair of equal latent roots.

This very important and almost fundamental law (seemingly so simple and yet so hard to prove) may be obtained as an immediate inference from that identical equation in the catena of such equations connecting the matrices \(m\) and \(n\), in which one of the two enters only singly at most in any term. As for example if \(m\) and \(n\) are of the 3rd order, beside the identical equation \(m^3 - 3bm^2 + 3dm - g = 0\) we have the identity
\[m^2n + mnm + nm^2 - 3b(mn + nm) - 3cm^2 + 3dn + 6em - 3h = 0.\]

But if \(nm = mn\) then \(mnm = m^2n\), \(nm^2 = mnm = m^2n\), so that this equation becomes
\[m^2n - 2bmn + dn = m^2c - 2em + h, \text{ or } n = \frac{cm^2 - 2em + h}{m^2 - 2bm + d}\FnM{en45},\]\FnT{en45}{Whence it follows that \(n\) must be a function of \(m\) convertible into an integral polynomial form, unless the numerator and denominator of the fraction to which \(n\) is equated vanish simultaneously, which is what happens when \(m\) is scalar. If the numerator exactly contains the denominator \(n\) becomes a scalar. Seeing that a constant \(c\) is a specialized case of a function of a variable \(x\) although the converse is not true, we may say that whenever \(nm = mn\), \emph{one at least} of the two matrices \(m\) and \(n\) is a function of the other, and that \emph{each} is a function of the other unless that other is a scalar. Compare Clifford's “Fragment on Matrices” in the posthumous edition of his collected works.}
unless \(m^2 - 2bm + d\) is vacuous.

The first branch of the third law, namely, the law of \emph{reversibility}, is an almost immediate inference from the rule for the multiplication of matrices, and becomes intuitively evident when the process of multiplication in each of the two senses between \(m\) and \(n\) is actually set out. The second branch, namely, the law of co-occupancy or permeability, as it is the most far-reaching so it is the most deep seated (the most \emph{caché}) of all the primary laws of \NFolio{S4}{150}motion. I found my proof of it upon the fact that the value of any minor determinant, say of the \(i\)th order, in either product of \(m\) and \(n\) (two matrices of the order \(\omega\)) may be expressed as the quantitative product of a certain couple of rectangular matrices (in Cauchy's sense of the term), of which one is formed by \(i\) columns and the other by \(i\) lines in the two given matrices respectively. Such rectangle as shown by Cauchy (and as may be intuitively demonstrated by the simplest of my umbral theorems on compound determinants) is the sum of the
\[\frac{\pi(\omega)}{\pi(\omega - i)\pi i}\]
complete determinants of the one rectangle multiplied respectively by the corresponding complete determinants of the other rectangle.

This shows at once the truth of the proposition in so far as relates to the lower limit, that is, that if \(mn = p\), and \(m\), \(n\) have the nullities \(\epsilon\), \(\zeta\), and \(p\) the nullity \(\theta\), then \(\theta\) must be at least as great as \(\epsilon\) and at least as great as \(\zeta\). As regards the superior limit the proof is also founded on the theorem in determinants already cited, and the form of it is as follows. If \(\epsilon\) be any number \(r\), it may be shown that \(\zeta\) must be at least as great as \(\theta - r\); hence giving \(r\) all values successively from \(0\) to \(\zeta - 1\), it follows that \(\epsilon + \zeta\) cannot be less than \(\theta\), that is, that \(\theta\) cannot be greater than \(\epsilon + \zeta\).

The proof of the first law, that of concomitance or congruity, I ought to have stated antecedently, is a deduction from the theory of resultants and the well-known fact that the determinant of a product of matrices is the product of their determinants. Thus each of the three laws of motion is deduced independently of the two others.

As another example of a derivative law of motion, I may quote the very notable one which results from the interaction of the first and second fundamental laws upon one another, and which gives the general expression for any function whatever of a matrix in the form of a rational polynomial function of the same and of its latent roots, to wit, the magnificent theorem that whatever the form of the functional symbol \(\phi\), and whether it be a single or many valued function, if \(\lambda_1\), \(\lambda_2\), \(\ldots\) \(\lambda_\omega\) be the latent roots of \(m\),
\[\phi m = \Sigma\phi\lambda_1\frac{(m - \lambda_2)(m - \lambda_3)\ldots(m - \lambda_\omega)}{(\lambda_1 - \lambda_2)(\lambda_1 - \lambda_3)\ldots(\lambda_1 - \lambda_\omega)}.\]
As for example if \(\phi m = m^{\frac{p}{q}}\), \(m^{\frac{p}{q}}\) will have \(q^\omega\) roots which are completely determined by the above formula.

The first law, as already stated, regards a single body or matrix, uninfluenced by the action of any external force. The second law regards the effect upon a single matrix, subject to external impulses, taking their rise in an external source; whilst the third law has regard to the mutual \NFolio{S4}{151}action or joint effect of two bodies or matrices simultaneously operating upon one another.

\emph{Note.} Making \(m^3 - 3bm^2 + 3dm - g = F(m)\), we found
\[(F'm)n = cm^2 - 2em + g\Sic{173}.\]

When two of the latent roots of \(m\) are equal, it is easy to prove that \(F'm\) is vacuous, and conversely, that when \(F'm\) is vacuous, two of the latent roots of \(m\) are equal; but when \(F'm\) is vacuous it is no longer permissible to drive it out of the equation, and accordingly the true statement of the theorem in question is that when \(m\), \(n\) are two matrices of (any) the same order, such that \(mn = nm\), \(n\) must \emph{in general} be a function of \(m\), but that this ceases to be true, when and only when \(m\) has two equal roots. The theorem requires further investigation in order to make out what happens when, or how it can happen that, two of the latent roots of one and only one of the two convertible matrices are equal; for supposing this to happen it would seem to lead to the conclusion that \(n\) may be a function of \(m\), but \(m\) not a function of \(n\); which, however, is not quite so paradoxical as it looks, inasmuch as in ordinary algebra a constant may be regarded as a specialized function of a variable, whilst a variable in no sense can be regarded as a function of a constant. The following example of two matrices not functions of one another, but forming commutable products, has recently occurred to me in practice, and led to the discovery of the oversight I had committed in stating the theorem in question in too absolute terms.

If \(x = \begin{matrix} 0 & \rho & \rho^2 \\ 1 & 0 & 1 \\ \rho^2 & \rho & 0 \end{matrix}\), \(y = \begin{matrix} 0 & 1 & 1 \\ \rho & 0 & \rho^2 \\ \rho & \rho^2 & 0 \end{matrix}\) where \(\rho^2 + \rho + 1 = 0\), it will be found that \(xy = yx\), but that neither \(x\) nor \(y\) is a function of the other; this may easily be deduced from the fact that \(x^2 - \rho^2x - 2\rho = 0\), so that if \(y\) were any function of \(x\), it would be reducible to the form of a linear function thereof, and consequently (on account of the zeros in the two matrices) \(y\) must be a multiple of \(x\), which is absurd.

In like manner it will be found that \(y^2 - \rho^2y - 2\rho = 0\), and that consequently \(x\) cannot be a function of \(y\).

\UnitStart{17}{PAPER 17}{17. Equations in Matrices}
\NFolio{S4}{152}\PaperTitle{Equations in Matrices}
\SourceLine{\emph{Johns Hopkins University Circulars}, \textsc{iii}. (1884), p. 122.}
I \textsc{have} been lately considering the subject of equations in matrices. Sir William Hamilton in his \emph{Lectures on Quaternions} has treated the case of what I call unilateral equations of the form \(x^2 + px + q = 0\), or \(x^2 + xp + q = 0\), where we may, if we please, regard \(x\), \(p\), \(q\) as general matrices of the second order. He has found there are six solutions, which may be obtained by the solution of an ordinary cubic equation. In a paper now in print and which will probably appear in the May number of the \emph{Philosophical Magazine}, I have discussed by my own methods the general \emph{unilateral} equation, say
\[x^\omega + px^{\omega-1} + qx^{\omega-2} + \ldots + l = 0,\]
where \(x\), \(p\), \(q \ldots l\), are quaternions or matrices of the second order, and have shown, by a method satisfactory if not absolutely rigorous, that the number of solutions is \(\omega^3 - \omega^2 + \omega\), that is to say, the nearest superior integer to the general maximum number of roots \((\omega^4)\) divided by the augmented degree \((\omega + 1)\).

But after I had done this it occurred to me that there were multitudinous failing cases of which neither Hamilton nor myself had taken account, as for example \(x^2 + px = 0\), besides the solutions \(x = 0\), \(x = -p\), will admit of a solution containing an arbitrary constant, I think; but that is a matter which I shall have to look further into before committing myself to a positive assertion about it. I have only had time to pass in review the more elementary case of a unilateral simple equation, say \(px = q\), where \(p\), \(q\) are matrices of any order \(\omega\).

If \(p\) is non-vacuous there is one solution, namely, \(x = p^{-1}q\); but suppose \(p\) is vacuous: what is the condition that the equation may be soluble?

(1) Suppose \(q = 0\), \(p\) being vacuous has for its identical equation \(pP = 0\), and consequently we may make \(x = \lambda P\) where \(\lambda\) is an arbitrary constant.

(2) Suppose \(q\) is finite and that \(x = r\) is one solution, then obviously the general solution is \(x = r + \lambda P\).

\NFolio{S4}{153}We have now to inquire what is the condition that \(r\) may exist. I find from the mere fact of \(x\) being indeterminate (and confirm the result by another order of considerations) that the determinant of \(q + \lambda p\) must vanish identically; so that for instance when \(p\), \(q\) are of the second order and \(\begin{matrix} b'\Sic{174} \quad c \\ d \quad e \quad f \end{matrix}\) are the \emph{parameters to the corpus} \((p, q)\), we must have when \(d = 0\), which is implied in the vacuity of \(p\), \(f = 0\) and \(e = 0\). The first of these conditions is known \emph{à priori} immediately from my third law of motion; but not so, without introducing a slight intervening step, the intermediate one (I mean the connective to \(d\) and \(f\), namely) \(e = 0\).

So in general in order that \(px + q = 0\) may be soluble, that is, in order that \(p^{-1}q\) where \(p\) is simply vacuous may be \emph{Actual} and not Ideal, \(q\) must satisfy as many conditions as there are units in the order of \(p\) or \(q\), all implied in the fact that the determinant to \(p + \lambda q\), where \(\lambda\) is an arbitrary constant, vanishes identically. When these conditions are satisfied \(p^{-1}q\) becomes actual but indeterminate. (This, by the way, shows the disadvantage of calling a \emph{vacuous} matrix \emph{indeterminate}, as was done in the infancy of the theory by Cayley and Clifford---for we want this word as you see to signify a combination of the inverse of a vacuous matrix with another which takes the combination out of the ideal sphere and makes it actual.)

So in general in order that \(p^{-1}q\) where \(p\) is a null of the \(i\)th order (that is where all the \((i + 1)\)th but not all the \(i\)th minors of \(p\) are zero) shall be an actual (although indeterminate) matrix, it is necessary and sufficient that \(p + \lambda q\), where \(\lambda\) is arbitrary, shall be a null of the same (\(i\)th) order. What will be the degree of indeterminateness in \(p^{-1}q\), that is, how many arbitrary constants are contained in the value of \(x\) which satisfies the equation \(px = 0\) remains to be considered.

The law as to the conditions is an immediate \emph{corollary} to my third law of motion, for if \(px = q\) then \(p + \lambda q = p(1 + \lambda x)\); consequently \(p + \lambda q\), whatever \(\lambda\) may be, must have at least as high a degree of nullity as \(p\). \textsc{q.e.d.}

\UnitStart{18}{PAPER 18}{18. On Quantities Forming a Group of Nonions Analogous to Hamilton's Quaternions}
\NFolio{S4}{154}\PaperTitle{On Quantities Forming a Group of Nonions Analogous to Hamilton's Quaternions}
\SourceLine{\emph{Comptes Rendus}, \textsc{xcviii}. (1884), pp. 273--276, 471--475.}
In a previous Note\Fn{\emph{Comptes rendus}, vol. xcvii. p. 1336.}, I alluded to the case in which the determinant of \(x + ym + zn\) becomes a linear function of \(x^3\), \(y^3\), \(z^3\) without the quantity called \(Q\) vanishing. In this case we will have
\[(mn)^3 + Q(mn) - R = 0, \tag{1}\]
\(R\) being the determinant of \(mn\). It is well worth giving, as we shall see, a more precise form to the equations that connect \(mn\) and \(nm\) in this case.

Following the same course as in the particular case where \(Q = 0\), we will find without difficulty the following results:
\[nm = -\frac{3Q}{\zeta}(mn)^2 - \frac{\zeta + 9R}{2\zeta}mn - \frac{2Q^2}{\zeta} \tag{2}\]
\[mn = \frac{3Q}{\zeta}(nm)^2 - \frac{\zeta - 9R}{2\zeta}nm + \frac{2Q^2}{\zeta}, \tag{3}\]
where \(\zeta\) is the product of the differences of the roots of the function \(\lambda^3 + Q\lambda - R\), so that \(\zeta^2 = -(4Q^3 + 27R^2)\).

Consequently we can write
\[nm = A(mn)^2 + Bmn + C \tag{4}\]
\[mn = -A(nm)^2 + B'nm - C, \tag{5}\]
where \(A\) and \(C\) may both be zero or both be any finite quantities, but one cannot be a finite quantity and the other zero, and \(B\), \(B'\) are the two roots in \(B\) of the equation
\[B^2 + B + 1 + \frac{AC}{2} = 0. \tag{6}\]

\NFolio{S4}{155}One can verify, as I have done, by direct algebraic calculation, that equations (4) and (5), by virtue of equations (1) and (6), are compatible.

Now something remarkable happens when \(\zeta = 0\), for this will reveal a phenomenon of universal algebra of a kind no one had even suspected before.

In this case the two equations (4) and (5) change their character and become
\[\begin{gathered} Q(mn)^2 + \frac{3}{2}Rmn + \frac{2}{3}Q^2 = 0, \\ Q(nm)^2 + \frac{3}{2}Rnm + \frac{2}{3}Q^2 = 0, \end{gathered}\]
so that \(mn\) and \(nm\) cease to be functions of one another.

Let us call \(mn = u\), \(nm = v\) for the moment; we will have, as before, \(uv = vu\), without \(v\) and \(u\) being functionally connected. In the \emph{Johns Hopkins Circular} for January 1884 (in the article entitled \emph{On the three laws of motion in the world of universal Algebra},), one will find how to establish that in general this equation leads to the conclusion that either \(u\) must be a \emph{scalar}, that is, of the form \(\begin{matrix} C & 0 & 0 \\ 0 & C & 0 \\ 0 & 0 & C \end{matrix}\), or else \(v\) must be a scalar, or failing that, \(nm\), \(mn\) must be functions of one another. But one will notice (and this escaped me at the time) that if \(Fu = 0\) is the identical equation in \(u\) and the functional derivative \(F'u\) is a \emph{vide} (\emph{vacuous}) matrix, that is, one whose determinant is zero, the reasoning breaks down. This vacuity occurs in the case, and only in the case, where two of the latent (lambdaic) roots of \(u\) are equal. We can generalize this conclusion and extend it to two matrices \(u\) and \(v\) of any order above the second; that is, when the latent roots of \(u\) (or of \(v\)) are not all distinct, \emph{there are cases} where \(uv = vu\) without either \(u\) or \(v\) being a scalar and without \(v\) and \(u\) being functions of one another. For example, if we take
\[u = \begin{vmatrix} 0 & \rho & \rho^2 \\ 1 & 0 & 1 \\ \rho^2 & \rho & 0 \end{vmatrix}, \quad v = \begin{vmatrix} 0 & 1 & 1 \\ \rho & 0 & \rho^2 \\ \rho & \rho^2 & 0 \end{vmatrix},\]
we will find
\[uv = \begin{vmatrix} -\rho & \rho & 1 \\ \rho & -\rho & 1 \\ \rho^2 & \rho^2 & -\rho \end{vmatrix} = vu.\]

But it is easy to prove that \(v\) cannot be expressed as a sum of powers of \(u\), nor, \emph{vice versa}, can \(u\) be expressed as a sum of powers of \(v\).

There is no need to point out that the mere condition that \(u\) or \(v\) have equal latent roots cannot by itself suffice to \NFolio{S4}{156}ensure that \(uv = vu\), but we must leave the full discussion of all the solutions of this important equation to another occasion.

I will add only this remark, which is essential. Suppose the equations
\[\begin{gathered} m^2n + mnm + nm^2 = 0, \\ n^2m + nmn + mn^2 = 0, \\ (mn)^3 + Qmn - R = 0, \\ (nm)^3 + Qnm - R = 0, \end{gathered}\]
hold, as they necessarily do when the determinant of \(x + ym + zn\) becomes a linear function of \(x^3\), \(y^3\), \(z^3\), and regard \(nm\) as a function of \(mn\) (by virtue of the equation \(mn.nm = nm.mn\)). Then besides the two values of \(nm\) (expressed as a function of \(mn\)) given above, corresponding to the two values of \(\zeta\), that is, \(\surd-(4Q^3 + 27R^2)\), there are four other values to consider, making six in all. For if we suppose \(nm = A(mn)^2 + Bmn + C\) and \(\lambda_1\), \(\lambda_2\), \(\lambda_3\) are the three roots of \(\lambda^3 + Q\lambda - R = 0\), the values of \(A\), \(B\), \(C\) are determined by setting
\[\begin{gathered} A\lambda_1^2 + B\lambda_1 + C = \lambda_i, \\ A\lambda_2^2 + B\lambda_2 + C = \lambda_j, \\ A\lambda_3^2 + B\lambda_3 + C = \lambda_k, \end{gathered}\]
where \(i\), \(j\), \(k\) are, in that order,
\[\begin{matrix} 1 & 2 & 3 \end{matrix} \quad \text{ or } \quad \begin{matrix} 2 & 3 & 1 \\ 3 & 1 & 2 \end{matrix} \quad \text{ or else } \quad \begin{matrix} 1 & 3 & 2 \\ 3 & 2 & 1 \\ 2 & 1 & 3 \end{matrix}.\]

The values of \(A\), \(B\), \(C\) given above correspond to the second of these groups of values of \(i\), \(j\), \(k\).

If we put \(i = 1\), \(j = 2\), \(k = 3\), we will find \(nm = mn\).

If we put \(i = 1\), \(j = 3\), \(k = 2\), and set \(\lambda_1 = \Lambda\), we will find
\[nm = \frac{3\Lambda(mn)^2 - Qmn + 2\Lambda Q}{3\Lambda^2 + Q}.\]

In the critical case where \(\zeta = 0\), so that \(3\Lambda^2 + Q = 0\), the equation becomes \((mn)^2 + \Lambda mn - 2\Lambda^2 = 0\), as in the case already treated. If we suppose \(Q\) to be zero and \(R\) (that is, the determinant of \(mn\)) finite, the only possible solutions under these conditions are those found by writing \(i\), \(j\), \(k = 2\), \(3\), \(1\), or \(3\), \(1\), \(2\); but in the general case there is no reason (at least none that is \emph{very obvious}) to rule out any of the three classes of solution. If we admit the legitimacy of the solutions of the third class and write
\[nm = A(mn)^2 + Bmn + C,\]
we will find
\[B^2 + B + \frac{AC}{2} = 0,\]
\NFolio{S4}{157}instead of the equation
\[B^2 + B + 1 + \frac{AC}{2} = 0,\]
which applies to the solutions of the second class.

\ShortRule
Before considering the equation \(xy = yx\), we must have a clear idea of a certain class of matrices that I call \emph{privileged} or \emph{derogatory}, in that they depart from the general law that every matrix is bound to satisfy an identical equation whose degree cannot be less than the order of the matrix.

Derogatory matrices are precisely those that satisfy an equation of an order lower than their own; we may call them \emph{singly}, \emph{doubly}, \emph{triply}, \(\ldots\) \emph{derogatory}, depending on whether the degree of the identical equation they satisfy falls short of the ordinary minimum degree by one, two, three, \(\ldots\) units.

For matrices of the second order, only the \emph{scalars} \(\begin{matrix} a & 0 \\ 0 & a \end{matrix}\) are derogatory.

For matrices of the third order, leaving aside the \emph{scalars} of the form \(\begin{matrix} a & 0 & 0 \\ 0 & a & 0 \\ 0 & 0 & a \end{matrix}\), any derogatory matrix \(x\) can be reduced either to the form
\[a + b(\epsilon + \epsilon^2),\]
where \(\epsilon\) is a matrix satisfying the equation \(\epsilon^3 = 1\), that is, a matrix whose latent roots are \(1\), \(\rho\), \(\rho^2\), or to the form
\[a + b(1 + \epsilon + \epsilon^2)\zeta,\]
where
\[\epsilon^3 = 1, \quad \zeta^3 = 1 \text{ and } \zeta\epsilon = \rho\epsilon\zeta\]
with \(\rho\) denoting a primitive cube root of unity. In the first case,
\[x^2 - (2a + b)x + (a^2 + ab - 2b^2) = 0,\]
and in the second,
\[x^2 - 2ax + a^2 = 0,\]
for it is easy to find that
\[(1 + \epsilon + \epsilon^2)\zeta(1 + \epsilon + \epsilon^2)\zeta = 0.\]

For the fourth order, leaving aside scalars and restricting ourselves to the case where the derogated identical equation (viewed for the moment as an ordinary equation in \(x\)) has no equal roots, any matrix \(x\) can be reduced to one or the other of the following two forms:
\[a + b(U + U^3) \text{ or else } a + b\left(U + \frac{1 + ki}{1 + i}U^2 + kU^3\right)\]
\NFolio{S4}{158}where \(U\) is a matrix of the fourth order such that \(U^4 + 1 = 0\); \(a\), \(b\), \(k\) are arbitrary scalars and \(i\) is a primitive fourth root of unity. When, in the second form, \(k = 1\), we will find a double derogation in the order of the equation satisfied by \(x\): the identical equation for \(x\) will be only of the second degree.

Leaving the details of the calculation for another time, here is the general result I have proved rigorously (with the help of the notation of nonions) for matrices of the third degree satisfying the equation \(xy = yx\).

Unless \(x\) is a privileged or derogatory matrix, \(y\) will always be a rational and integral quadratic function of \(x\), and likewise, unless \(y\) is privileged, \(x\) will be a function of the same kind of \(y\).

Of course, the derogatory character of just one of the two matrices does not prevent it from being an integral and rational quadratic function of the other. When \(x\) and \(y\) are both derogatory, neither can be expressed as an explicit function of the other, but they will be connected by a lineo-linear equation.

There seems little doubt that a similar rule should apply to the equation \(xy = yx\), whatever the order of the matrices \(x\) and \(y\), except when the equation connecting \(x\) and \(y\) can be of a degree lower than the order of either of them.

It is well to note that no matrix can be derogatory except when some of its latent roots are equal; but these equalities may perfectly well hold without the matrix they belong to being derogatory. In general, if \(x = a + by + cy^2\), one can, by a general formula I have already given, express \(y\) in the form
\[\alpha + \beta x + \gamma x^2\]
with the help of the latent roots of \(x\). This formula does not in general cease to be valid even when \(x\) has equal roots, if we regard their difference as an infinitesimal quantity; only the number of finite roots will be reduced in that case. But if the equation \(xy = yx\) (with \(x\) derogatory) were to lead to the equation
\[x = a + by + cy^2,\]
we would find that no explicit function of \(x\) with finite coefficients can express the required \(y\).

It hardly needs saying that, when one or the other of \(x\) and \(y\), or both, are derogatory, nothing prevents us from satisfying \(xy = yx\) by supposing that \(x\) and \(y\) are each explicit functions of the other. All we are asserting is that in the case under consideration this supposition is no longer obligatory. It is a case very like what happens in the \emph{failing case} of Maclaurin's theorem: it is \NFolio{S4}{159}the case where one variable is a function of another and yet cannot be expanded in a series of powers of it.

In what precedes we have seen an example of the general fact that, with \(m\) a given matrix, the equation \(\phi(x, m) = 0\), for certain values of \(m\), ceases to admit the ordinary solution \(x = Fm\).

But there is also a fairly extensive class of equations between \(x\) and \(m\) for which, when \(m\) takes certain values, \(x\) has no actual existence. For example, with \(m\) a \emph{vacuous} matrix of any order, if \(mx = 1\), the matrix \(x\) becomes inexpressible and has, so to speak, only an ideal existence.

I will give one more example, \(x^2 = m\), with \(m\) a matrix of the second order. If the latent roots of \(m\) are unequal, the general formula will give four values of \(x\). If the two latent roots are equal and finite, these four values reduce to two; but if the two roots are both zero, there will be no value of \(x\) that satisfies the given equation, that is, if \(m = \begin{matrix} a & -\frac{a}{k} \\ ka & -a \end{matrix}\), the equation becomes absolutely insoluble, or, if one may put it this way, all four square roots of \(m\) are ideal.

In the assumed case it is easy to check that \(m^2 = 0\) and, \emph{vice versa}, every square root of the binomial zero has the form \(\begin{matrix} a & -\frac{a}{k} \\ ka & -a \end{matrix}\), so that one may say that any square root of the binomial zero has no algebraic roots of its own, or, in other words, that any algebraic root of the quaternion \(i + \surd(-1)j\) is purely ideal and cannot be represented in the form of a quaternion. Finally, I note that every matrix is of a certain order and a certain class. The order is the total number of its latent roots; the class is the minimum degree of the latent equation (that is, of the identical equation that the matrix satisfies), which cannot be less than the number of distinct latent roots.

I must add (as I should have said earlier) that when \(x\) is a derogatory ternary matrix whose \emph{latent roots are all equal}, the equation \(xy = yx\) can hold without either \(x\) or \(y\) being an explicit function of the other, even when \(y\) is not a privileged matrix. This is the case in which, with \(\epsilon\) and \(\zeta\) belonging to a group of elementary nonions, we have \(x = a + b(1 + \epsilon + \epsilon^2)\zeta\). The calculations are a little complicated in this special case, but I do not think I am mistaken in making this correction. The field of the theory of multiple quantity is so new and unexplored that, without the greatest care, one is always in danger of running up against some unforeseen cause of uncertainty or even of error.

\UnitStart{19}{PAPER 19}{19. On a Recent Note by M. D. André}
\NFolio{S4}{160}\PaperTitle{On a Recent Note by M. D. André\Fn{\emph{Comptes rendus}, meeting of February 18, 1884.}}
\SourceLine{\emph{Comptes Rendus}, \textsc{xcviii}. (1884), pp. 550, 551.}
M. André's theorem is an immediate consequence of the generalization I gave of Newton's theorem (\emph{Arithmétique universelle}, 2nd Part, Ch. ii.) on the imaginary roots of equations.

Anyone who consults my work on the subject (\emph{Proceedings of the London Mathematical Society}, No. 2) will see that if \(u_0\), \(u_1\), \(u_2\), \(\ldots\), \(u_m\) are the coefficients of an equation of degree \(m\), and if
\[G_r = ru_r^2 - (r + 1)\gamma_ru_{r-1}u_{r+1},\]
where
\[\gamma_r = \frac{v + r - 1}{v + r},\]
\(v\) being any real quantity not between \(0\) and \(-m\), the equation must have at least as many imaginary roots as there are variations of sign in the series \(G_0\), \(G_1\), \(G_2\), \(\ldots\), \(G_m\).

By putting \(v = -m\), we have Newton's theorem; by putting \(v = 1\), we see that we can take \(G_r = u_r^2 - u_{r-1}u_{r+1}\). Consequently M. André's theorem still holds whatever the sign of the quantity he calls \(\alpha\) and whatever the signs of the quantities he calls \(u_0\), \(u_1\), \(\ldots\), \(u_m\).

Moreover, the theorem will still hold when, in addition to these changes, instead of the equation
\[u_n = \alpha u_{n-1} + \beta u_{n-2}\]
we write
\[v_n = \alpha v_{n-1} + \beta v_{n-2},\]
where
\[v_0, v_1, v_2, \ldots, v_m\]
are identical with
\[u_0, \quad \frac{u_1}{m}, \quad \frac{u_2}{\frac{1}{2}(m.m - 1)}, \quad \frac{u_3}{\frac{1}{1.2.3}m(m - 1)(m - 2)}, \ldots..\]

\NFolio{S4}{161}There is yet another important extension to add, by considering the equation
\[u_{n-1}u_{n+1} - u_n^2 = A\alpha^n + B\beta^n + C\gamma^n,\]
for which I gave a particular solution in the \emph{American Mathematical Journal}, Vol. iv.

It may be worth remarking that if, in the formula given for \(\gamma_r\), we put \(v\) equal to infinity, the rule modeled on Newton's (but more general) tells us that, whatever \(a\), \(b\), \(c\), or \(m\) may be, the equation
\[\begin{aligned} a\left(1 + x + \frac{x^2}{1.2} + \frac{x^3}{1.2.3} + \ldots + \frac{x^m}{1.2\ldots m}\right) & \\ + b\left(1 - x + \frac{x^2}{2} - \frac{x^3}{1.2.3} + \ldots \pm \frac{x^m}{1.2\ldots m}\right) & + c = 0 \end{aligned}\]
can never have more than two real roots.

\UnitStart{20}{PAPER 20}{20. On the Solution of a Very Extensive Class of Equations in Quaternions}
\NFolio{S4}{162}\PaperTitle{On the Solution of a Very Extensive Class of Equations in Quaternions}
\SourceLine{\emph{Comptes Rendus}, \textsc{xcviii}. (1884), pp. 651, 652.}
The completely general equation of the second degree in quaternions will have the form
\[\Sigma(axbxc + dxe) + f = 0\]
and will admit sixteen solutions, which one could find directly by means of four equations, each of the second degree, with the four components of \(x\) as unknowns. Likewise, an equation of degree \(\omega\) in quaternions or in matrices of the second order will admit \(\omega^4\) solutions. Among these general forms we can distinguish those in which all the given quaternions lie on the same side of the unknown quaternion, for example \(ax^2 + bx + c = 0\). We may call such equations \emph{unilateral equations}. Hamilton considered only the quadratic case (see \emph{Lectures on Quaternions}, art. 636, pp. 631--2) and determined the number (6) of roots.

Now I find that my general method for treating matrices leads directly to the solution of a unilateral equation of any order \(\omega\) (that is, makes it depend on solving an ordinary algebraic equation), and gives the number of roots without the least difficulty or any effort of invention. This number is expressed by the function \(\omega^3 - \omega^2 + \omega\), so that the number of roots that have vanished, so to speak, because of the unilateralism of the form is \(\omega^4 - \omega^3 + \omega^2 - \omega\), that is, \((\omega^2 - \omega)(\omega^2 + 1)\). It is clear that in certain cases the number of roots falls; for example, the number of roots of \(x^\omega + l = 0\) is \(\omega^2\) and that of \(x^\omega + kx + l = 0\) is \(2\omega^2 - \omega\). It seems that the number for the equation
\[x^\omega + p_\theta x^\theta + p_{\theta-1}x^{\theta-1} + \ldots + p_0 = 0\]
should be \((\theta + 1)\omega^2 - \theta\omega\), which, when \(\theta = \omega - 1\), becomes the general number \(\omega^3 - \omega^2 + \omega\). The details of this little investigation will be given in a forthcoming issue of the \emph{London and Edinburgh Philosophical Magazine}.

\UnitStart{21}{PAPER 21}{21. On the Correspondence Between Two Different Kinds of Functions of Two Correlative and Equally Numerous Systems of Quantities}
\NFolio{S4}{163}\PaperTitle{On the Correspondence Between Two Different Kinds of Functions of Two Correlative and Equally Numerous Systems of Quantities}
\SourceLine{\emph{Comptes Rendus}, \textsc{xcviii}. (1884), pp. 779--781.}
Here is the theorem to be proved, in which by a \emph{power sum} we mean a sum of powers of given quantities:

\emph{With \(i\) quantities we can associate \(i\) others such that every symmetric function of the former that is a function of their differences will be a function of the power sums of the 2nd, 3rd, \(\ldots\), \(i\)th orders of the latter.}

For greater clarity, let us put \(i = 3\).

Let \(r_1\), \(r_2\), \(r_3\) be the roots of the equation
\[fr = ar^3 + br^2 + cr + d = 0.\]
Taking \(b\), \(c\), \(d\); \(r_1\), \(r_2\), \(r_3\) as two correlative systems of independent variables, we find
\[\delta_b = -\Sigma\frac{r^2}{f'r}\delta_r, \quad \delta_c = -\Sigma\frac{r}{f'r}\delta_r, \quad \delta_d = -\Sigma\frac{1}{f'r}\delta_r.\]
Hence
\[\begin{gathered} 3a\delta_b + 2b\delta_c + c\delta_d = -\Sigma\delta_r, \\ a\delta_b + b\delta_c + c\delta_d = d\Sigma\frac{1}{rf'r}\delta_r. \end{gathered}\]
Let \(a = \alpha\), \(b = 3\beta\), \(c = 3.2.\gamma\), \(d = 3.2.1.\delta\), and let \(\rho_1\), \(\rho_2\), \(\rho_3\) be the roots of the equation
\[\alpha\rho^3 + \beta\rho^2 + \gamma\rho + \delta = 0.\]
Then if \(\Sigma\delta_r\phi = 0\), we will have \((\alpha\delta_\beta + \beta\delta_\gamma + \gamma\delta_\delta)\phi = 0\). Q.E.D.

The general integral of the first equation is
\[\phi = \mathfrak{F}(r_1 - r_2, r_1 - r_3),\]
and that of the last is
\[\phi = \mathfrak{F}_1(\rho_1^2 + \rho_2^2 + \rho_3^2, \rho_1^3 + \rho_2^3 + \rho_3^3).\]
\NFolio{S4}{164}The two integrals are therefore identical, and since the reasoning is general for any value of \(i\), we see that every function of the differences of the \(r\)'s must be expressible as a function of \(i - 1\) consecutive power sums of the \(\rho\)'s (starting with the second), the \(r\)'s and the \(\rho\)'s being connected by the equations
\[\begin{gathered} ar^i + br^{i-1} + cr^{i-2} + dr^{i-3} + \ldots = 0, \\ a\rho^i + \frac{b}{i}\rho^{i-1} + \frac{c}{i(i - 1)}\rho^{i-2} + \frac{d}{i(i - 1)(i - 2)}\rho^{i-3} + \ldots = 0. \end{gathered}\]
Consequently, a \emph{symmetric} function of the differences of the \(r\)'s will be a rational and integral function of the \(i - 1\) consecutive powers (already mentioned) of the \(\rho\)'s.

By putting \(i = \infty\), we see that the theorem amounts to saying that all the \emph{subinvariants}, sources of the covariants of \((a,\penalty300  b,\penalty300  c\Qbr x,\penalty300  y)^2\), \((a,\penalty300  b,\penalty300  c,\penalty300  d\Qbr x,\penalty300  y)^3\), \(\ldots\) (to infinity), will be functions of the power sums, taken to infinity with the sole exception of the linear sum, of the roots of the equation
\[a + bx + \frac{c}{1.2}x^2 + \frac{d}{1.2.3}x^3 + \ldots \text{ (to infinity)}.\]

Such is the fundamental theorem discovered by Captain MacMahon, of the English Royal Artillery, who put it to the happiest use in developing the theory of perpetuants (see the \emph{American Journal of Mathematics}). The same principle can obviously be applied to invariants of every kind, so that, thanks to Mr. MacMahon's fine discovery and to the generalization I have given (which follows from it almost intuitively), we are now in a position to treat the most difficult and most essential parts of the theory of algebraic forms as Mr. Schubert has treated figures in space with his \emph{Zahl-Geometrie}: by setting aside, so to speak, every question of substance (of matter contained in the forms) and confining ourselves to a purely arithmetical calculation.

I should point out that the correspondence theorem, as Mr. MacMahon gave it, appeared in the \emph{American Journal of Mathematics} (Vol. vi. p. 131). Mr. MacMahon asserts (but without any proof) that if (\(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) being integers each greater than unity) \(\phi\) is of the form \(\Sigma r^\alpha s^\beta t^\gamma, \ldots\), where \(r\), \(s\), \(t\), \(\ldots\) are the roots of the equation
\[\left(a_0, a_1, \frac{a_2}{1.2}, \frac{a_3}{1.2.3}, \ldots\right)(x, 1)^n = 0,\]
then
\[(a_0\delta_{a_1} + a_1\delta_{a_2} + a_2\delta_{a_3} + \ldots)\phi = 0,\]
and he gives \(\phi\) the name of a \emph{non-unitary symmetric function} of the roots. This theorem is true only when \(n\) is infinite (which Mr. \NFolio{S4}{165}MacMahon forgot to say), and in that case it leads to the conclusion that the \emph{differentiants} (that is, the subinvariants) of
\[(a_0, a_1, a_2, \ldots)(x, 1)^\infty\]
are \emph{non-unitary symmetric functions} of the roots of the equation
\[a_0 + a_1x^{-1} + \frac{a_2}{1.2}x^{-2} + \frac{a_3}{1.2.3}x^{-3} + \ldots = 0\]
and \emph{vice versâ}. Now it is obvious that every \emph{non-unitary symmetric function} of an \emph{infinite} number of quantities is nothing other than a function of the sums of all powers of those quantities beyond the first. That is why, in what precedes, I have credited Mr. MacMahon (for the case of an equation of infinite degree) with knowing the theorem I have proved in its full generality.

\UnitStart{22}{PAPER 22}{22. On Mr. Brioschi's Theorem Concerning Symmetric Functions}
\NFolio{S4}{166}\PaperTitle{On Mr. Brioschi's Theorem Concerning Symmetric Functions}
\SourceLine{\emph{Comptes Rendus}, \textsc{xcviii}. (1884), pp. 858--862.}
In proving the theorem on an algebraic correspondence that appeared in the \emph{Comptes rendus} last week, I had occasion to consider the integral of the equation
\[\left(a_0\frac{d}{da_1} + a_1\frac{d}{da_2} + \ldots + a_{n-1}\frac{d}{da_n}\right)\phi = 0.\]

I have since realized that this integral can be deduced at once from Mr. Brioschi's fine theorem \emph{on symmetric functions}, namely, that
\[r\frac{d\phi}{ds_r} + a_0\frac{d\phi}{da_r} + a_1\frac{d\phi}{da_{r+1}} + \ldots + a_{n-r}\frac{d\phi}{da_n} = 0.\]

It follows at once that if \(\phi\) is a function of the first \(n\) power sums of the roots of the equation
\[a_0x^n + a_1x^{n-1} + \ldots = 0,\]
with the \(r\)th power excluded, we will have
\[a_0\frac{d\phi}{da_r} + \ldots + a_{n-r}\frac{d\phi}{da_n} = 0,\]
and consequently \(F(s_1,\penalty300  s_2,\penalty300  \ldots,\penalty300  s_{r-1},\penalty300  s_{r+1},\penalty300  \ldots,\penalty300  s_n)\) will be the full equivalent of the expression
\[\left(a_0\frac{d}{da_r} + a_1\frac{d}{da_{r+1}} + \ldots + a_{n-r}\frac{d}{da_n}\right)^{-1}.0.\]

In the case I considered, \(r = 1\), and we found
\[\left(a_0\frac{d}{da_1} + a_1\frac{d}{da_2} + \ldots + a_{n-1}\frac{d}{da_n}\right)^{-1}.0 = F(s_2, s_3, \ldots, s_n).\]

We can just as easily find the complete integral of the equation
\[\left(a_0\frac{d}{da_1} + a_1\frac{d}{da_2} + \ldots + a_{n-1}\frac{d}{da_n}\right)^{\ast i}\phi = 0,\]
\NFolio{S4}{167}where the asterisk means that we are to take the \emph{full product} that results when the linear form acts \(i - 1\) times on itself. Thus, for example,
\[\left(a\frac{d}{db} + b\frac{d}{dc}\right)^{\ast 2} \text{ means } a^2\left(\frac{d}{db}\right)^2 + 2ab\frac{d}{db}\frac{d}{dc} + b^2\left(\frac{d}{dc}\right)^2 + a\frac{d}{dc}.\]

It is easy to find that the value of this integral is
\[F + s_1F_1 + s_1^2F_2 + \ldots + s_1^{i-1}F_{i-1},\]
where each \(F\) is a function of \(s_2\), \(s_3\), \(\ldots\), \(s_n\) alone.

Consequently the \(i\)th coefficient of any covariant of
\[(\alpha_0, \alpha_1, \ldots, \alpha_n)(x, y)^n\]
can be put in this form if we use \(s_\omega\) to denote the sum of the \(\omega\)th powers of the roots of
\[x^n + \alpha_1x^{n-1} + \frac{\alpha_2}{1.2}x^{n-2} + \frac{\alpha_3}{1.2.3}x^{n-3} + \ldots = 0.\]

Indeed, on writing \(\frac{s_1}{n} = s\), any covariant of arbitrary degree \(\nu\) belonging to this quantic will have the form
\[[u_0, \quad (u_0, u_1\Qbr s, 1), \quad (u_0, u_1, u_2\Qbr s, 1)^2, \quad (u_0, u_1, u_2, u_3\Qbr s, 1)^3, \ldots](x, y)^\nu,\]
where, in general,
\[u_{\theta+1} = \frac{du_\theta}{ds_2}v_2 + \frac{du_\theta}{ds_3}v_3 + \ldots + \frac{du_\theta}{ds_n}v_n,\]
with \(v_\omega\) a function depending only on \(\omega\), \(n\), and on \(s_2\), \(s_3\), \(\ldots\), \(s_n\), and having weight \(\omega + 1\). I will add this further observation: every differentiant (that is, \emph{subinvariant} or \emph{seminvariant}) of a system of \(i\) quantics of degrees \(m\), \(\mu\), \(\ldots\), \(M\) will be a function exclusively of \(s_2\), \(s_3\), \(\ldots\), \(s_m\); \(\sigma_2\), \(\sigma_3\), \(\ldots\), \(\sigma_\mu\), \(\ldots\), \(S_2\), \(S_3\), \(\ldots\), \(S_M\) and of \(i - 1\) independent linear functions of the form
\[ls_1 + \lambda\sigma_1 + \ldots + LS_1,\]
subject to the condition that \(l + \lambda + \ldots + L = 0\).

I do not know whether it is worth saying, in conclusion, that by combining Mr. Brioschi's theorem with mine on powers (\emph{with an asterisk}) we find, for the equation
\[\left(a_0\frac{d}{da_1} + a_1\frac{d}{da_2} + a_2\frac{d}{da_3} + \ldots\right)^i\phi = 0\]
(where the \(i\) is \emph{without an asterisk}), the partial integral
\[\phi = F + F_1s_1 + F_2s_1^2 + \ldots + F_{i-1}s_1^{i-1},\]
where each \(F\) is an arbitrary function of \(s_{i+1}\), \(s_{i+2}\), \(\ldots\), \(s_n\).

In fact, this expression is the complete integral of the system formed by taking the given equation together with the equations
\[\left(a_0\frac{d}{da_2} + \ldots\right)\phi = 0, \quad \left(a_0\frac{d}{da_3} + \ldots\right)\phi = 0, \quad \ldots, \quad \left(a_0\frac{d}{da_i} + \ldots\right)\phi = 0.\]

\NFolio{S4}{168}It is just as easy to see that the integral of
\[\left(a_0\frac{d}{da_r} + a_1\frac{d}{da_{r+1}} + \ldots\right)^{\ast i}\phi = 0\]
is
\[\phi = U_0 + U_1s_r + U_2s_r^2 + \ldots + U_{i-1}s_r^{i-1},\]
where each \(U\) is an arbitrary function of \(s_1\), \(s_2\), \(\ldots\), \(s_{r-1}\), \(s_{r+1}\), \(\ldots\), \(s_n\).

We can form infinitely many systems built from the operators \(\left(a_0\frac{d}{da_r} + \ldots\right)\) whose integrals we will know in advance. Thus, for example, the system of \(r\) equations
\[\left(a_0\frac{d}{da_2} + \ldots\right)^i\phi = 0, \quad \left(a_0\frac{d}{da_4} + \ldots\right)\phi = 0, \quad \ldots, \quad \left(a_0\frac{d}{da_{2r}} + \ldots\right)\phi = 0\]
will have as its complete integral
\[\phi = U_0 + s_2U_1 + s_2^2U_2 + \ldots + s_2^{i-1}U_{i-1},\]
where each \(U\) represents an arbitrary function of \((s_1s_3s_5\ldots s_{2i-1}s_{2i+1}\ldots s_n)\), omitting those of the quantities \(s_1\), \(s_3\), \(\ldots\), \(s_{2i-1}\) whose subscripts exceed \(n\).

To indicate how these statements can be justified, let us take as an example the simultaneous equations
\[\begin{aligned} (a_0\delta a_1 + \ldots + a_{n-1}\delta a_n)^3\phi = 0, & \text{ or } E_1^3\phi = 0, \\ (a_0\delta a_2 + \ldots + a_{n-2}\delta a_n)\phi = 0, & \text{ or } E_2\phi = 0, \\ (a_0\delta a_3 + \ldots + a_{n-3}\delta a_n)\phi = 0, & \text{ or } E_3\phi = 0. \end{aligned}\]

It is easy to find that in general \(E_1^3 = E\ast_1^3 - 2E\ast_1^1E_2 + E_3\), so that the given system is equivalent to the system
\[E\ast_1^3\phi = 0, \quad E_2\phi = 0, \quad E_3\phi = 0.\]

For these equations to be satisfied separately, it is necessary and sufficient that \(\phi\) have the following forms, in the same order:
\[\begin{aligned} & F(s_2s_3s_4\ldots s_n) + s_1F_1(s_2s_3s_4\ldots s_n) + s_1^2F_2(s_2s_3s_4\ldots s_n), \\ & G(s_1s_3s_4\ldots s_n), \quad H(s_1s_2s_4\ldots s_n). \end{aligned}\]

Consequently, for the three equations all to be satisfied at once, the sufficient and necessary condition is that \(\phi\) have the form
\[F(s_4\ldots s_n) + s_1F_1(s_4\ldots s_n) + s_1^2F_2(s_4\ldots s_n),\]
which is therefore the complete integral of the given system. Likewise, it is easy to prove that the complete integral of the equations
\[\begin{gathered} (a_0\delta a_1 + \ldots + a_{n-1}\delta a_n)^2\phi = 0, \\ (a_0\delta a_2 + \ldots + a_{n-2}\delta a_n)\phi = 0, \\ (a_0\delta a_4 + \ldots + a_{n-4}\delta a_n)\phi = 0 \end{gathered}\]
is
\[\phi = F(s_3s_5s_6\ldots s_n) + s_1F_1(s_3s_5s_6\ldots s_n).\]

\UnitStart{23}{PAPER 23}{23. On an Extension of Harriot's Law for Algebraic Equations}
\NFolio{S4}{169}\PaperTitle{On an Extension of Harriot's Law for Algebraic Equations}
\SourceLine{\emph{Comptes Rendus}, \textsc{xcviii}. (1884), pp. 1026--1030.}
Harriot's law may be taken as a law asserting that a polynomial in \(x\) can be decomposed in only one way into a product of linear factors formed from the differences between \(x\) and the roots of the polynomial. If we think about why this is possible and how to prove it, we can easily see that the same principle must, with a certain modification, apply to any equation in matrices of any order whose coefficients are transitive among themselves, that is, act on one another exactly as the quantities of ordinary algebra do; this is so, for example, if each coefficient is a rational function of the same matrix. Equations whose coefficients satisfy this condition may be called \emph{monothetic equations}: one will notice that such equations form a special class of the equations I called \emph{unilateral} in a previous Note.

To fix ideas, take as an example a monothetic equation of the second degree in binary matrices, which can always be reduced to the form
\[x^2 - 2px + Ap + B = 0.\]

Supposing that \(p^2 - (\alpha + \beta)p + \alpha\beta = 0\) is the \emph{identical equation} of \(p\), we will have
\[x = \frac{p - \beta}{\alpha - \beta}\{\alpha \pm \surd(\alpha^2 - A\alpha - B)\} + \frac{p - \alpha}{\beta - \alpha}\{\beta \pm \surd(\beta^2 - A\beta - B)\}.\]

Put \(\frac{p - \beta}{\alpha - \beta}\surd(\alpha^2 - A\alpha - B) = u\), \(\frac{p - \alpha}{\beta - \alpha}\surd(\beta^2 - A\beta - B) = v\). Then the four roots for \(x\) will be
\[p + u + v, \quad p - u - v; \quad p + u - v, \quad p - u + v.\]
Call them \(r_1\), \(r_2\), \(r_3\), \(r_4\).

\NFolio{S4}{170}We find
\[(p - \beta)^2 = (p - \beta)(p - \alpha) + (\alpha - \beta)(p - \beta) = (\alpha - \beta)(p - \beta),\]
and likewise
\[(p - \alpha)^2 = (\beta - \alpha)(p - \alpha),\]
so that
\[\begin{aligned} u^2 + v^2 & = \frac{p - \beta}{\alpha - \beta}(\alpha^2 - A\alpha - B) + \frac{p - \alpha}{\beta - \alpha}(\beta^2 - A\beta - B) \\ & = (\alpha + \beta)p - \alpha\beta - Ap - B = p^2 - Ap - B. \end{aligned}\]
We also have \(uv = 0\) and consequently \((u + v)^2 = u^2 + v^2 = (u - v)^2\). Hence
\[\begin{gathered} (x - r_1)(x - r_2) = (x - p)^2 - (u + v)^2 = x^2 - 2px + Ap + B, \\ (x - r_3)(x - r_4) = (x - p)^2 - (u - v)^2 = x^2 - 2px + Ap + B. \end{gathered}\]

Now consider the general case of a monothetic equation of degree \(n\) in matrices of order \(\omega\).

This equation (which I will write \(fx = 0\)), by virtue of what I have called the second law of algebraical motion (that is, the formula
\[\phi m = \Sigma\frac{(m - b)(m - c)\ldots(m - l)}{(a - b)(a - c)\ldots(a - l)}\phi a,\]
where \(a\), \(b\), \(c\), \(\ldots\), \(l\) are the \emph{latent roots} of the matrix \(m\)), will have \(n^\omega\) roots, which we can represent by the compound symbols
\[r_1, \quad r_2, \quad \ldots, \quad r_\omega,\]
where each \(r\) runs through the values \(1\), \(2\), \(3\), \(\ldots\), \(n\).

If we reflect on the way Harriot's principle is proved, we will readily come to the following conclusion: if we take any combination of \(n\) symbols \(r_1\), \(r_2\), \(\ldots\), \(r_\omega\) in which each \(r\) runs through all its \(n\) values, and call them \(R_1\), \(R_2\), \(\ldots\), \(R_n\), we will have
\[fx = (x - R_1)(x - R_2)\ldots(x - R_n).\]

Thus we arrive at the following theorem:

\emph{Every rational and integral monothetic function of \(x\) of degree \(n\) in matrices of order \(\omega\) can be represented in \((1.2.3\ldots n)^{\omega-1}\) different ways as a product of \(n\) linear factors, each of which is the difference between \(x\) and one of the roots of the given function.}

Such is Harriot's law, extended to the case of multiirrational quantities.

In ordinary algebra, \(\omega = 1\), and by the formula the decomposition of \(fx\) into factors becomes unique, as it should be.

Likewise, for quaternions the number of decompositions of a monothetic function of degree \(n\) into linear factors will be \(\pi n\). For \NFolio{S4}{171}example, if \(n = 3\), the roots of \(fx\) can be represented by the nine symbols
\[\begin{matrix} 0.0 & 0.1 & 0.2 \\ 1.0 & 1.1 & 1.2 \\ 2.0 & 2.1 & 2.2 \end{matrix}.\]

The function (as one can easily prove) can be put in the form of \(x - 0.0\) multiplied by a quadratic function whose roots will be roots of \(fx\) and consequently, by symmetry, will be the four roots
\[\begin{matrix} 1.1 & 1.2, \\ 2.1 & 2.2. \end{matrix}\]
Thus the quadratic function I spoke of will be equal to
\[(x - 1.1)(x - 2.2)\]
and to
\[(x - 1.2)(x - 2.1).\]
There will therefore be two decompositions of \(fx\) corresponding to the two diagonals \(0.0\), \(1.1\), \(2.2\); \(0.0\), \(1.2\), \(2.1\), and likewise there will be decompositions corresponding to the diagonals \(0.1\), \(1.2\), \(2.0\); \(0.1\), \(1.0\), \(2.2\); \(0.2\), \(1.0\), \(2.1\); \(0.2\), \(1.1\), \(2.0\), so that the total number is equal to \(1.2.3\).

Likewise, when \(fx\) is monothetic and a matrix of the third order, we can take the diagonals of a cube. For example, the roots of a monothetic equation of the second degree in matrices of the third order can be represented by
\[\begin{matrix} 0.0.0 & 0.0.1 & 0.1.0 & 0.1.1 \\ 1.1.1 & 1.1.0 & 1.0.1 & 1.0.0 \end{matrix},\]
and we will have the four decompositions
\[\begin{gathered} (x - 0.0.0\Qbr x - 1.1.1); \quad (x - 0.0.1\Qbr x - 1.1.0); \\ (x - 0.1.0\Qbr x - 1.0.1); \quad (x - 0.1.1\Qbr x - 1.0.0); \end{gathered}\]
likewise, in general, for degree \(n\), the number of diagonals (using that word in its analytical sense, of course) will be
\[(1.2.3\ldots n)^2.\]
This is how we find the general expression I gave, \((\pi n)^{\omega-1}\), for the number of decompositions when the degree is \(n\) and the order of the matrices is \(\omega\).

By multiplying all the decomposition equations together, and calling each of the \(n^\omega\) roots \(v\), we arrive at the equation
\[\pi(x - v)^{\pi(n-1)^{\omega-1}} = (fx)^{\pi n^{\omega-1}};\]
thus, although we cannot in general conclude that if \(X^j = Y^j\) (\(X\) and \(Y\) \NFolio{S4}{172}being matrices), \(X\) is necessarily equal to \(Y\), there is every reason to believe that we can prove that in the present case we will have
\[\pi(x - v) = (fx)^{n^{\omega-1}}.\]

Thus Harriot's rule will reappear in a very slightly modified form: a (monothetic) polynomial in \(x\) (raised to a suitable power) is equal to the product of the differences between \(x\) and all the roots of this polynomial taken in succession.

It will have been noticed that, in what precedes, by applying the second of the three laws of algebraical motion to monothetic equations we found that the number of roots is \(n^\omega\), and consequently \(n^2\) in the case of quaternions, whereas the number of roots for the class of unilateral equations in quaternions (to which the monothetic forms belong) is in general \(n^3 - n^2 + n\) (\emph{see} the April 1884 issue of the \emph{London and Edinburgh Phil. Mag.}), so that \(n(n - 1)^2\) roots are eliminated in passing from the general to the particular case.

It remains to examine whether Harriot's law can be extended to polythetic unilateral equations. This is what I am going to study, but even without doing so, and keeping to the monothetic case, it seems to me that if we assign integer values (simple or complex) to the entries of the matrices, as Professor Lipschitz does for quaternions, we see an immense new field of arithmetical research open up, founded on Harriot's fundamental law, generalized in the way indicated above.

\UnitStart{24}{PAPER 24}{24. On Monothetic Equations}
\NFolio{S4}{173}\PaperTitle{On Monothetic Equations}
\SourceLine{\emph{Comptes Rendus}, \textsc{xcix}. (1884), pp. 13--15.}
In a previous Note on an extension of Harriot's law, I had occasion to consider the equations called \emph{monothetic}, whose coefficients are all functions of a single matrix. Now there is a very interesting and important circumstance about equations of this form that it is essential to point out; for without such an explanation, the reader of the Note cited could easily be led into a very serious error. Here is what needs to be added.

Suppose all the coefficients of a given equation are functions of a single matrix \(m\). We can solve the equation by regarding the unknown, \(x\), as a function of \(m\), and in this way we will find \(n^\omega\) roots, supposing the degree of the equation to be \(n\) and the order of \(m\) to be \(\omega\). These roots will be perfectly determinate; but we have no right at all to suppose there are no other roots that are not functions of \(m\), which we may call \emph{aberrant} roots. One of the simplest examples imaginable will be enough to prove that such roots do indeed exist; for this purpose I will use the equation \(x^2 - px = 0\) in quaternions (or binary matrices).

Indeed, we already know \emph{a priori} that aberrant roots are possible, for the matrix equation \(x^n + q = 0\), when \(q\) is a \emph{scalar} matrix \(\left(\text{as if, for example, } q = \left\{\begin{matrix} q & 0 & 0 \\ 0 & q & 0 \\ 0 & 0 & q \end{matrix}\right.\right)\), is known to have many roots that are not scalars and consequently are not functions of \(q\); moreover, these roots contain \emph{arbitrary} constants. As we will see, this is also true of the equation \(x^2 - px = 0\), which has just one constant.

To find its normal (or nonaberrant) roots, one need only solve this equation as an ordinary equation, and this gives
\[x = \frac{1}{2}\{p + \surd(p^2)\}.\]
\NFolio{S4}{174}Calling \(r\) and \(s\) the latent roots of \(p\), we get, by my interpolation formula (so to speak), recently cited by Mr. Weyr,
\[x = \frac{1}{2}\left(p \pm \frac{p - s}{r - s}r \pm \frac{p - r}{s - r}s\right),\]
that is, \(x = 0\), \(p\), \(\frac{r(p - s)}{r - s}\), \(\frac{s(p - r)}{s - r}\), and there are no other roots of this character. But let us step outside this arbitrary restriction (the product of the laziness of the human mind, which eventually tires of seeing new and unexpected horizons keep opening up), and boldly put
\[x = \begin{matrix} \alpha & \beta \\ \gamma & \delta \end{matrix}, \quad p = \begin{matrix} a & b \\ c & d \end{matrix},\]
where \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) are the quantities to be determined.

Since we are setting aside the solutions \(x = 0\), \(x = p\), we can see, by virtue of the \emph{third law of algebraical motion}, that \(x\) and \(x - p\) will each have one degree of nullity (for their product has two degrees); thus, if \(\alpha + \delta = 0\), we will have
\[x^2 = 0,\]
and hence also
\[px = 0,\]
and \(p\) will likewise be a vacuous matrix, that is, we will have
\[ad - bc = 0.\]

The solution in this case (which I wish to leave aside in what follows) will be
\[x = \lambda\begin{Bmatrix} ac & -a^2 \\ c^2 & -ac \end{Bmatrix},\]
with \(\lambda\) arbitrary.

In every other case, by equating the ratio of the second to the third entry of \(x^2\) to the corresponding ratio for \(px\), we find without difficulty that \(x\) will have the form
\[\begin{matrix} -\lambda(d - r) & \lambda b \\ \mu c & -\mu(a - r) \end{matrix},\]
where \(r\) and \(s\) are the latent roots of \(p\), that is, the roots of the equation
\[r^2 - (a + d)r + ad - bc = 0.\]

Then, by calculating \(x^2\) and \(px\) and equating them entry by entry, we get the following four equations:
\[\begin{aligned} \lambda(d - r)^2 + \mu bc & = bc - a(d - r), \\ b[\lambda(d - r) + \mu(a - r)] & = -br, \\ c[\lambda(d - r) + \mu(a - r)] & = -cr, \\ \lambda bc + \mu(a - r)^2 & = bc - d(a - r). \end{aligned}\]

\NFolio{S4}{175}Leaving aside the special case where \(b = 0\) and \(c = 0\), we see (and Mr. Franklin, of Baltimore, was the first to notice this important conclusion) that all these equations will be satisfied on the single assumption
\[\lambda(d - r) + \mu(a - r) + r = 0,\]
so that one constant remains entirely free in the aberrant solution of the equation \(x^2 - px = 0\).

When \(p = \begin{matrix} a & 0 \\ 0 & d \end{matrix}\), we will easily find the two determinate solutions
\[x = \begin{matrix} a & 0 \\ 0 & 0 \end{matrix} \text{ and } x = \begin{matrix} 0 & 0 \\ 0 & d \end{matrix}.\]

In his \emph{Lectures on Quaternions}, Hamilton did not put his finger on the truly singular cases of unilateral quadratic equations. The condition of singularity, that is, of the occurrence of one or the other of the cases in which one or more of the three pairs of roots of the equation \(px^2 + qx + r = 0\) disappear or become indeterminate (that is, involve arbitrary constants), can be summed up in the single equation \(I = 0\), where \(I\) is the invariant of the ternary quadratic quantic (in \(u\), \(v\), \(w\)) that expresses the determinant of a matrix \(up + vq + wr\).

\UnitStart{25}{PAPER 25}{25. On the Matrix Equation px = xq}
\NFolio{S4}{176}\PaperTitle{On the Matrix Equation \(px = xq\)}
\SourceLine{\emph{Comptes Rendus}, \textsc{xcix}. (1884), pp. 67--71; 115, 116.}
Let \(p\) and \(q\) be two matrices of order \(\omega\).

To solve the equation \(px = xq\), we will get \(\omega^2\) homogeneous linear equations connecting the \(\omega^2\) entries of the unknown \(x\) with the entries of \(p\) and \(q\), so that for the given equation to be solvable, the entries of \(p\) and of \(q\) must be connected by one and only one equation.

But if the \emph{identical equation} in \(p\) is written in the form
\[p^\omega + Bp^{\omega-1} + Cp^{\omega-2} + \ldots + L = 0,\]
we will apparently have, by virtue of the equation \(p = xqx^{-1}\),
\[xq^\omega x^{-1} + Bxq^{\omega-1}x^{-1} + Cxq^{\omega-2}x^{-1} + \ldots + L = 0,\]
or
\[q^\omega + Bq^{\omega-1} + Cq^{\omega-2} + \ldots + L = 0.\]
Thus the \(\omega\) roots of \(q\) will be identical to those of \(p\) and, instead of just one equation, we will apparently have (\emph{at least}) \(\omega\) equations connecting the entries of \(p\) and of \(q\).

There is only one supposition we need to make to dispel this paradox: under the assumptions made, \(x\) becomes a vacuous matrix, for then \(x^{-1}\) no longer has an actual existence and the equation \(p = xqx^{-1}\) will not hold. We are about to see that this is what happens \emph{in the general case}, where \(px = xq\).

To fix ideas, suppose \(\omega = 2\) and put
\[p = \begin{vmatrix} a & b \\ c & d \end{vmatrix}, \quad q = \begin{vmatrix} \alpha & \beta \\ \gamma & \delta \end{vmatrix}, \quad x = \begin{vmatrix} \lambda & \mu \\ \nu & \pi \end{vmatrix}.\]

Equating \(px\) to \(xq\), we get the following four simultaneous homogeneous equations in \(\lambda\), \(\mu\), \(\nu\), \(\pi\):
\[\begin{gathered} (a - \alpha)\lambda + c\mu - \beta\nu + 0\pi = 0, \\ b\lambda + (d - \alpha)\mu + 0\nu - \beta\pi = 0, \\ -\gamma\lambda + 0\mu + (a - \delta)\nu + c\pi = 0, \\ 0\lambda - \gamma\mu + b\nu + (d - \delta)\pi = 0, \end{gathered}\]
\NFolio{S4}{177}and consequently we will have
\[\begin{aligned} b^2c^2 + \beta^2\gamma^2 & - 2bc\beta\gamma - 2abcd - 2\alpha\beta\gamma\delta + (bc + \beta\gamma)(a + d)(\alpha + \delta) \\ & - bc(\alpha^2 + \delta^2) - \beta\gamma(a^2 + d^2) + \alpha\delta(a^2 + d^2) + ad(\alpha^2 + \delta^2) \\ & + 2ad\alpha\delta + a^2d^2 + \alpha^2\delta^2 - (a + d)(\alpha + \delta)(ad + \alpha\delta) = 0, \end{aligned}\]
or, in the following notation,
\[\begin{gathered} a + d = B, \quad ad - bc = D, \quad \alpha + \delta = C, \quad \alpha\delta - \beta\gamma = F, \\ (D - F)^2 + (B - C)(BF - CD) = 0. \end{gathered}\]
That is, if \(R\) is the resultant of \(X^2 - BX + D\), \(X^2 - CX + F\), then \(R = 0\) will be the general condition for the possibility of satisfying the equation \(px = xq\).

It is easy to see that this result can be extended to the general case where \(p\) and \(q\) are matrices of order \(\omega\): all we have to prove is that if one of the latent roots of \(p\) equals one of those of \(q\), the equation \(px = xq\) can be solved, and that without this condition it cannot be solved. Let \(\lambda_1\), \(\lambda_2\), \(\ldots\), \(\lambda_\omega\) be the latent roots of \(p\), and \(\mu_1\), \(\mu_2\), \(\ldots\), \(\mu_\omega\) those of \(q\), and suppose that \(\lambda_1 = \mu_1\). Then
\[(p - \lambda_1)x = x(q - \mu_1),\]
and we can satisfy this equation by writing
\[x = (p - \lambda_2)(p - \lambda_3)\ldots(p - \lambda_\omega)(q - \mu_2)(q - \mu_3)\ldots(q - \mu_\omega).\]

Consequently, if the latent roots of \(p\) and \(q\) are the roots of the two algebraic forms \(X^\omega + BX^{\omega-1} + \ldots + L\), \(X^\omega + CX^{\omega-1} + \ldots + M\), then when \(R\) (the resultant of these two forms) vanishes, the resultant of the \(\omega^2\) homogeneous linear equations found by equating \(px\) to \(xq\) will vanish; but \(R\) is indecomposable and of the same degree \((\omega^2)\) as the latter resultant in the entries of \(p\) and \(q\). Consequently the two resultants are identical (up to a numerical factor), which proves that the condition \(R = 0\) is not only necessary but also sufficient for \(px = xq\) to be solvable.

As for the value of \(x\), put \(x = UV\), where
\[U = (p - \lambda_2)(p - \lambda_3)\ldots(p - \lambda_\omega); \quad V = (q - \mu_2)(q - \mu_3)\ldots(q - \mu_\omega).\]
The mere fact that \(x\) contains \(U\) as a factor or that it contains \(V\) as a factor is enough to show that \(x\) is not only vacuous but also has at least \(\omega - 1\) degrees of nullity, that is, all its second-order minor determinants are zero.

This is a consequence of a theorem I proved in the \emph{Johns Hopkins Circular} about the degree of nullity of combinations of the \emph{latent factors} of a matrix, of which the theorem concerning the so-called \emph{identical} \emph{equation} of Cayley or of Hamilton is only a particular case, or, better, the extreme case. Only we must add a theorem that is part of my third law of algebraical motion, namely that the degree of nullity of a factor can never exceed the degree of nullity of the product to which it belongs.

\NFolio{S4}{178}We have thus completely resolved the paradox we set out to explain. But at once a new contradiction arises, for it seems we have proved that \emph{in every case without exception}, if \(px = xq\), \(x\) is necessarily a vacuous matrix. This is obviously false, for we know very well that if, with \(\omega\) the order of \(p\) and of \(q\), \(q = {}^{\omega}\surd(1)p\), it is never necessary for \(x\) to be vacuous in order that the equation \(px = xq\) be solvable. Thus, for example, for binary matrices the equation \(qx = xq\) is satisfied when \(x\) is any function of \(q\), and the equation \(qx = -xq\) is solvable, provided that \(q^2\) is a \emph{scalar}, by imposing two conditions on \(x\) (one of them being that its square is a \emph{scalar}). To remove this contradiction, let us return to the case where \(\omega = 2\) and to the fundamental equations
\[\begin{gathered} (a - \alpha)\lambda + c\mu - \beta\nu = 0, \\ b\lambda + (d - \alpha)\mu - \beta\pi = 0, \\ -\gamma\lambda + (a - \delta)\nu + c\pi = 0, \\ -\gamma\mu + b\nu + (d - \delta)\pi = 0. \end{gathered}\]

Certainly, if these equations give \emph{determinate} values for the ratios of \(\lambda\), \(\mu\), \(\nu\), \(\pi\), the preceding reasoning makes it certain that \(x\) must be vacuous, that is, that \(\lambda\pi - \mu\nu = 0\); but this conclusion becomes false as soon as \(p\) and \(q\) are chosen so that these ratios become indeterminate, which happens when all the first minor determinants of the matrix
\[\begin{vmatrix} (a - \alpha) & c & -\beta & 0 \\ b & (d - \alpha) & 0 & -\beta \\ -\gamma & 0 & (a - \delta) & c \\ 0 & -\gamma & b & (d - \delta) \end{vmatrix}\]
vanish simultaneously.

In this case, although the general solution giving a \emph{vacuous} \(x\) still holds, nothing prevents there being other values of \(x\), that is, of \(\begin{matrix} \lambda & \mu \\ \nu & \pi \end{matrix}\), for which this is not true.

The matrix written above must have, and does in fact have, the remarkable property that if we delete any horizontal row and call \(A\), \(B\), \(C\), \(D\) the four minor determinants of the resulting rectangular matrix, with suitable signs attached, the quantity \(AD - BC\) will have the full determinant as a factor. Before concluding, it may be useful to give an example of a new kind in which the equation \(px = xq\) holds with a finite value of the determinant of \(x\). Put, then,
\[a - \delta = 0, \quad d - \alpha = 0, \quad bc - \beta\gamma = 0.\]
We will have
\[\begin{gathered} (a - d)\lambda + c\mu - \beta\nu = 0, \\ b\lambda - \beta\pi = 0, \quad -\gamma\lambda + c\pi = 0, \\ -\gamma\mu + b\nu + (d - a)\pi = 0, \end{gathered}\]
\NFolio{S4}{179}which are equivalent to only two equations,
\[b\lambda - \beta\pi = 0, \quad (a - d)\lambda + (c\mu - \beta\nu) = 0,\]
and the determinant of \(x\), that is, \(\lambda\pi - \mu\nu\), will in general have a finite value.

\ShortRule
In my last Note (published in the \emph{Comptes rendus}), which deals with the equation \(x^2 - px = 0\) in binary matrices, I pointed out that in addition to the normal solutions
\[x = 0, \quad x = p, \quad x = r\frac{p - s}{r - s}, \quad x = s\frac{p - r}{s - r}\]
(where \(r\), \(s\) are the latent roots of \(p\)), we have the indeterminate solution (due in large part to Mr. Franklin's sagacity)
\[x = \begin{Bmatrix} -\lambda(d - r) & \lambda b \\ \mu c & -\mu(a - r) \end{Bmatrix},\]
with the condition \(\lambda(d - r) + \mu(a - r) + r = 0\). Obviously we also have the quite distinct solution
\[x = \begin{Bmatrix} -\lambda(d - s) & \lambda b \\ \mu c & -\mu(a - s) \end{Bmatrix},\]
with the condition \(\lambda(d - s) + \mu(a - s) + s = 0\); but we must note that when we take \(\lambda = \mu\), we recover the two normal values \(x = r\frac{p - s}{r - s}\), \(x = s\frac{p - r}{s - r}\). The curious fact that, when \(b = 0\) and \(c = 0\), the two aberrant solutions form a third, quite determinate pair has already been noted, and we can add that if in addition to \(b = 0\), \(c = 0\), we also have
\[a - d = 0,\]
then the indeterminacy returns at twice the pace, the entire solution being made up, in this extra-special case, of a pair of solutions, each of which contains \emph{two} arbitrary constants instead of just one.

I must add that, in the case where \(i\) roots of \(p\) \((\lambda_1,\penalty300  \lambda_2,\penalty300  \ldots,\penalty300  \lambda_i)\) are identical with \(i\) of \(q\) \((\mu_1,\penalty300  \mu_2,\penalty300  \ldots,\penalty300  \mu_i)\), the equation
\[px = xq,\]
which leads to
\[p^2x = xq^2, \ldots, p^ix = xq^i\]
and consequently to
\[(p - \lambda_1) \ldots (p - \lambda_i)x = x(q - \mu_1) \ldots (q - \mu_i),\]
will be satisfied if we take \(x = UV\), where
\[U = (p - \lambda_{i+1}) \ldots (p - \lambda_\omega), \quad V = (q - \mu_{i+1}) \ldots (q - \mu_\omega),\]
\NFolio{S4}{180}so that \(x\) (by virtue of the theorem already cited) will have at least \(\omega - \theta\) degrees of nullity, that is, all its minor determinants of order \(\theta + 1\) will vanish. But we know, for the case where \(\theta = \omega\) (and have every reason to believe for the case where \(\theta\) has any value greater than unity), that for special values of \(p\) and of \(q\) there exist singular solutions of the equation \(px = xq\) which (as in the case of the Riccati equation) are far more interesting and much more important than the general solution.

One will notice that when \(\theta = \omega\), the general solution disappears, while the singular solutions for particular values of \(p\) and of \(q\), with all the latent roots of one identical with those of the other, form the basis of the representation of matrices as quaternions, nonions, etc.

\UnitStart{26}{PAPER 26}{26. On the Solution of the Most General Case of Linear Equations in Binary Quantities, That Is, in Quaternions or Matrices of the Second Order}
\NFolio{S4}{181}\PaperTitle{On the Solution of the Most General Case of Linear Equations in Binary Quantities, That Is, in Quaternions or Matrices of the Second Order}
\SourceLine{\emph{Comptes Rendus}, \textsc{xcix}. (1884), pp. 117, 118.}
Let \(p\), \(q\) be two matrices of a given order, and let us use the symbol \(p(\quad)q\) for the operator that, when applied to another matrix \(x\) of the same order, gives \(pxq\).

Then if we put
\[p_1(\quad)q_1 + p_2(\quad)q_2 + \ldots + p_n(\quad)q_n = \phi,\]
\(\phi x\) will be a matrix each entry of which is a linear function of the entries of \(x\). Consequently, supposing that the matrices \(p\), \(q\) are of order \(\omega\), we arrive in this way at a matrix of order \(\omega^2\), so that \(\phi\) will be subject to an identical equation of order \(\omega^2\); call it \(F = 0\).

I will give the value of \(F\) for the case where \(\omega = 2\), that is, where \(F\) will be a function of the fourth degree. Suppose \(P\) and \(P'\) are two quantics of the second order in the two contragredient systems of variables \(x_1\), \(x_2\), \(\ldots\), \(x_n\); \(\xi_1\), \(\xi_2\), \(\ldots\), \(\xi_n\). Then if we denote by \(\dot{P}'\) what \(P'\) becomes when we write \(\delta_{x_1}\), \(\delta_{x_2}\), \(\ldots\), \(\delta_{x_n}\) in place of \(\xi_1\), \(\xi_2\), \(\ldots\), \(\xi_n\), \((\dot{P}')^i . P^i\) will be an invariant of the given system for every value of \(i\).

Consider the case in which \(P = ax^2 + bxy + cy^2\) and \(P' = \alpha\xi^2 + \beta\xi\eta + \gamma\eta^2\). In this case we will find that \(\frac{1}{8}[(\dot{P}')^2 P^2 - 4(\dot{P}' . P)^2]\) is identical to the resultant of \(ax^2 + bxy + cy^2\), \(\gamma x^2 - \beta xy + \alpha y^2\), so that we may call it the \emph{contra-resultant} of the forms \((a, b, c)\), \((\alpha, \beta, \gamma)\). In general, then, I will call the invariant \(\frac{1}{8}[(\dot{P}')^2 P^2 - 4(\dot{P}' . P)^2]\) the \emph{quasi contra-resultant} of the two forms \(P\), \(P'\) when they contain any number of variables.

Now, returning to the expression \(\phi\), call \(P\) the determinant of
\[u_1p_1 + u_2p_2 + \ldots + u_np_n + \phi.v\]
and \(Q\) the determinant of
\[u_1q_1 + u_2q_2 + \ldots + u_nq_n - v,\]
\NFolio{S4}{182}where \(\phi\), for the moment, is treated as an ordinary quantity. I have found that when \(\phi\) belongs to matrices of the second order, the quasi contra-resultant of \(P\), \(Q\) (which will be a biquadratic function of \(\phi\)), set equal to zero, is the identical equation sought in \(\phi\).

It is likely, but I am not yet entirely convinced, that an analogous method will give the identical equation of \(\phi\) for matrices of any order.

If we suppose that the \(p\)'s and the \(q\)'s are quaternions, nothing changes except that \(P\) and \(Q\) will be defined as the moduli (the squares of the \emph{tensors}) rather than the determinants of \(\phi v + \Sigma pu\), \(-v + \Sigma qu\), in that order.

With the identical equation of \(\phi\) known in this way, we can immediately solve the equation
\[\Sigma(pxq) = T,\]
for on writing \(p(\quad)q = \phi\), we have the known equation
\[\phi^4 + B\phi^3 + C\phi^2 + D\phi + E = 0,\]
and consequently, always excepting the case where \(E = 0\) (in which the equation becomes either impossible or indeterminate), we find
\[x = \phi^{-1}T = -\frac{D + C\phi + B\phi^2 + \phi^3}{E}T.\]
For example, if the given equation is \(pxq + rxs = T\),
\[\begin{aligned} \phi T &= pTq + rTs, \\ \phi^2T &= p^2Tq^2 + prTsq + rpTqs + r^2Ts^2, \\ \phi^3T &= p^3Tq^3 + p^2rTsq^2 + prpTqsq \\ &\quad + rp^2Tq^2s + pr^2Ts^2q + rprTsqs + r^2pTqs^2 + r^3Ts^3, \end{aligned}\]
and in the end, with the help of known formulas and using only the coefficients that enter into the functions \(P\) and \(Q\), we reduce \(x\) to a sum of multiples of terms of the form
\[pT, rT, prT; \quad pTq, rTq, prTq; \quad pTqs, rTqs, prTqs,\]
and so in general. Thus the problem of solving linear equations is completely solved; all that remains is to treat in detail the singular case where the matrix belonging to \(\phi\) is \emph{vacuous}.

\UnitStart{27}{PAPER 27}{27. On the Two Methods, Hamilton's and the Author's, for Solving the Linear Equation in Quaternions}
\NFolio{S4}{183}\PaperTitle{On the Two Methods, Hamilton's and the Author's, for Solving the Linear Equation in Quaternions}
\SourceLine{\emph{Comptes Rendus}, \textsc{xcix}. (1884), pp. 473--476, 502--505.}
A celebrated quaternionist asked me to explain how far my solution of the linear equation in matrices applies to the solution of the same problem in quaternions. It seems desirable, then, to give explicitly the means of passing from one solution to the other. First, however, it will be well to point out that without examining closely enough the form of the result found, or rather indicated, by Hamilton (\emph{Lectures on Quaternions}, pp. 559--561), one might attribute to his solution a property it does not have, that of providing a way to find the solution of the linear equation in quaternions \emph{in a reduced form} like the one my method gives. But in fact a glance at a single term of \(m\) (see the bottom of page 561), for example \(SrJr^2\), is enough to show that Hamilton's denominator \(m\) is of the twelfth degree in the components of the quaternions (\(b\) and \(a\)) of his equation \(\Sigma bqa = c\) (p. 559), while the degree for the reduced form is only eight. It follows that the numerator (if one had the patience to derive it from Hamilton's formulas), as well as the denominator found by that means, would contain a factor foreign to the problem, of the fourth degree in those components.

I add that it is perfectly possible to give the value of \(x\) in the equation \(\Sigma pxp' = T\) as a function only of the \(p\)'s and \(p'\)'s and the coefficients of the \emph{two associated forms}, without any irrationality. For when the determinant of the nivellateur \(\Sigma p(\quad)p'\) (call the nivellateur \(N\)) has been found in the form \(\Omega_2 + \surd(\Omega_4)\), the determinant of the nivellateur
\[\Sigma p(\quad)p' + \begin{matrix} -1 & 0 \\ 0 & -1 \end{matrix} (\quad) \begin{matrix} N & 0 \\ 0 & N \end{matrix}\]
(call it \(FN\)) will also be expressed in a similar form, say \(\Phi_2 + \surd(\Phi_4)\).

\NFolio{S4}{184}Now, instead of the identical equation \(FN = 0\), we can use any multiple of this equation to find the inverse of \(N\) as a function of positive powers of \(N\). For this purpose, then, we can use the equation \(\Phi_2^2 - \Phi_4 = 0\) in place of \(FN = 0\), and with its help we will have \(x\) expressed as a function of the \(p\)'s and \(p'\)'s and of rational functions of the coefficients of the two associated forms. But then, instead of being in its simplest form, its numerator and denominator will have a common factor that is a function of the eighth degree in the components of the \(p\)'s and the \(p'\)'s.

I turn to the rule for translating my solution of the matrix equation \(\Sigma pxp' = T\) into a solution of the same equation when the \(p\)'s, the \(p'\)'s, and \(T\), instead of being matrices, are given as quaternions. Clearly all we need is to know what equation would be identical for \(\Sigma p(\quad)p'\); I will give the rule for finding it.

I take the sign \(\Sigma\) to include \(p\), \(q\), \(r\), \(\ldots\), \(p'\), \(q'\), \(r'\), \(\ldots\).

Write the symbolic form \([Nx + (p)y + (q)z + \ldots]^2\), call it \(X\); the coefficients of \(xy\), \(xz\), \(\ldots\), written symbolically, are
\[2(p)N, \quad 2(q)N, \ldots;\]
for \((p)\), \((q)\), \(\ldots\) we \emph{must substitute} \(Sp\), \(Sq\), \(\ldots\); the coefficient of \(y^2\) is \((p)^2\), for which we must substitute \(Tp^2\); finally the coefficient of \(yz\) is \((p)(q)\), for which we must substitute \(S(Vp . Vq)\).

In the same way, construct and interpret the form
\[[-x' + (p')y' + (q')z' + \ldots]^2\]
(call it \(X'\)).

Calculate the value of \(\dot{X}'^2X^2 - 4(\dot{X}'X)^2\). This result (a function of the fourth degree in \(N\)) (call it \(\Omega N\)) will be part of the function that must be identically zero. The rest of this function (call it \(64\Omega_1N\)) will be
\[[\Sigma S(VpVqVr)S(Vp'Vq'Vr')]N - \Sigma SpSp'S(VpVqVr)S(Vp'Vq'Vr'),\]
and I say that
\[\Omega N + 64\Omega_1N = 0\]
will be the identical equation in \(N\), and will serve to find the value of \(x\), that is, \(N^{-1}T\), as a function of the quaternion \(T\), the quaternions \(p\), \(q\), \(\ldots\), \(p'\), \(q'\), \(\ldots\), and the symbols \(S\), \(V\), \(T\); moreover the value thus found will be \(x\) \emph{in its reduced form.}

There is one more small observation to add to my remarks on Hamilton's solution of the equation \(\Sigma bqa = c\) (\emph{Lectures}, p. 559). He divides \(q\) into two parts, the scalar \(w\) and the vector \(\rho\).

It is this latter quantity (\(\rho\)) that he expresses in the form \(\frac{R}{m}\); then \(w = \frac{S(c) - S\eta'\rho}{\Sigma S(ab)}\), so that, unless one resorts to \NFolio{S4}{185}further reductions, the denominator of \(q\) will contain not only the extraneous factor of the fourth degree in the components of the \(a\)'s and \(b\)'s I have already mentioned, but also the extraneous factor \(\Sigma S(ab)\).

In this solution, one will notice, there are combinations of the \(b\)'s with the \(a\)'s and quaternionic functions of those combinations, whereas in the infinitely simpler solution I give to the problem, nowhere are there mixtures of this kind, only quaternionic functions of combinations of the \(a\)'s among themselves and of the \(b\)'s among themselves. The fundamental flaw in Hamilton's method is that it reduces the given problem to another in which, in place of \(q\), only its vector part enters. Nevertheless Hamilton's work (although its reason for being is gone) will always deserve to be regarded as a monument to the genius of its great and admirable author.

It is there, for the first time in the history of mathematics, that we encounter the conception of the identical equation (see \emph{Lectures}, pp. 566, 567), which is the basis of everything that has been done since and everything that remains to be done in the evolution of the living and restless science of multiple quantity, that is, \emph{universal algebra}, born---some 250 years after the definitive organization of its elder sister, \emph{universal arithmetic}---in Mr. Cayley's memoir on matrices in the \emph{Philosophical Transactions}, vol. 148.

\ShortRule
In a previous Note we saw that in the new and only \emph{good} method for solving, for \(x\), the equation in quaternions
\[pxp' + qxq' + rxr' + sxs' + \ldots = \Gamma,\]
we carry out three operations. The first, which may be given the name \emph{nivellation}, consists in finding the nivellant, that is, the determinant of the fourth-order matrix belonging to a given second-order nivellateur. The second, which we may call \emph{deduction}, consists in finding the identical equation corresponding to a nivellateur by means of another nivellateur that we get by adjoining to the given one an additional pair of the form \(-N(\quad)1\), or, what comes to the same thing, the pair \(\surd(-N)(\quad)\surd(-N)\), where \(N\) is treated as a \emph{scalar}. Finally we come to the last operation, which I will call \emph{substitution and reduction}, and which consists in substituting for the inverse of the nivellateur its value as a third-order rational function of itself, and then making reductions that I will speak of in a moment.

By these operations we arrive at the value of the unknown in the equation in the simplest reduced form it can take.

Here is what I found for the form of the identical equation when I applied the method indicated in the preceding Note.

\NFolio{S4}{186}For greater simplicity, I use the following notation, which applies to any letters, primed or unprimed, that represent quaternions.

I put
\[Sp = (p), \quad Tp^2 = p_2, \quad S(VpVq) = (pq), \quad S(VpVqVr) = (pqr).\]
Then, on writing
\[p(\quad)p' + q(\quad)q' + r(\quad)r' + s(\quad)s' + \ldots = N,\]
we will have
\[\begin{aligned} &N^4 - 4\Sigma(p)(p')N^3 + \Sigma[4(p)^2p'_2 + 4(p')^2p_2 - 2p_2p'_2]N^2 \\ &\quad - \Sigma\{4(p)(p')p_2p'_2 \\ &\quad\quad + 8[(p)(q')(pq).p'_2 + (p')(q)p'q'.p_2] - 4(p)(p')q_2q'_2 \\ &\quad\quad + 4[(q)(p')p_2q'_2 + (p)(q')p'_2q_2] - 8pp'(qr)(q'r') \\ &\quad\quad + 8[(p)(q')(qr)p'r' + (p')(q)(q'r')(pr)] + 8\Sigma(pqr)(p'q'r')\}N \\ &\quad + \Sigma\{p_2^2{p'}_2^2 - 2p_2p'_2.q_2q'_2 \\ &\quad\quad + 4[p_2q_2(p'q')^2 + p'_2q'_2(pq)^2] - 4p_2p'_2pq.p'q' \\ &\quad\quad + 4p_2p'_2qr.q'r' + 8[p_2(qr)(p'q')(p'r') + p'_2(q'r')(pq)(pr)] \\ &\quad\quad + 8[pq.rs.p'r'.q's' + p'q'.r's'.pr.qs] - 8(p)(p')(qrs)(q'r's')\} = 0, \end{aligned}\]
where the last term of the functional part of the equation is the nivellant of \(N\).

As for the substitution, if, using the preceding equation
\[N^4 - AN^3 + BN^2 - CN - D = 0 \FnM{en47}\]\FnT{en47}{\(D\) is the determinant of the matrix belonging to the nivellation \(N\). When \(D = 0\), the solution of the equation \(Nx = \Gamma\) becomes either \emph{ideal} (as happens in general), or (as happens in particular cases) \emph{actual}, but indeterminate.}, we replace \(N^{-1}\Gamma\) by the fraction
\[\frac{N^3\Gamma - AN^2\Gamma + BN\Gamma - C\Gamma}{D},\]
all the terms in the numerator of this fraction will be known multiples of the form \(P\Gamma P'\), where \(P\) has one of the following forms: \(p^3\); \(p^2q\), \(pqp\), \(qp^2\); \(p^2\), \(pq\); \(p\); \(\ldots\), and where \(P'\) likewise has similar types with primed letters. All that remains is to reduce each \(P\) to its simplest form, that is, to express it as a linear function of \(1\), \(p\), \(q\), \(pq - qp\), and likewise for \(P'\). Then the numerator of \(x\) will contain only terms whose arguments are all of one of the following types (I replace half of \(pq - qp\) by \([pq]\)):
\[\begin{gathered} \Gamma, \quad p\Gamma, \quad \Gamma p', \quad p\Gamma p', \quad p\Gamma q', \\{} [pq]\Gamma, \quad \Gamma[p'q'], \quad p\Gamma[p'q'], \quad [pq]\Gamma p', \quad [pq]\Gamma[p'q']; \end{gathered}\]
to these we must add the type \(pqr\Gamma r'q'p'\), which is already in its simplest form and requires no reduction formula.

\NFolio{S4}{187}I will not undertake for the moment to calculate the coefficients of these arguments, but I will at least indicate the only reduction formulas needed for the calculation. This work, well deserving the attention of some young geometer, can very probably lead to results that, with the help of a symbolic notation, could be presented in a form of quite unexpected and, so to speak, providential simplicity. I have had a similar experience in other investigations of the same kind, in solving certain cases of quaternionic equations of the second degree.

Here are all the reduction formulas we will need:
\[\begin{aligned} p^2 &= 2(p)p - p_2, \quad p^3 = [4(p)^2 - p_2]p - 2(p)p_2, \\ pq &= [pq] + (p)q + (q)p - (pq), \\ qp &= -[pq] + (p)q + (q)p - (pq), \\ p^2q &= 2(p)[pq] + 2(p)(q)p + (2(p)^2 - p_2)q - 2(p)(pq), \\ pqp &= 4(p)[pq] + [8(p)(q) - 2(pq)]p \\ &\quad - [4(p)^2 + p_2]q - [2(q)p_2 + 4(p)(pq)]; \end{aligned}\]
in these formulas we can write \(V(VpVq)\) in place of \([pq]\).

\emph{Remark.}---When a nivellateur becomes \emph{symmetrical}, that is, when \(p = p'\), \(q = q'\), \(\ldots\), then the \emph{two associated forms} coincide in a single form whose nivellant becomes an \emph{orthogonal invariant.}

Permit me, before concluding, to add one more small reflection on the importance of the question dealt with here. It forms, so to speak, a canal which, like the Panama Canal, serves to join two great oceans, that of the theory of invariants and that of complex or multiple quantities. In one of these theories, in fact, we consider the action of substitutions on themselves, and in the other their action on forms. Moreover, we see that the \emph{analytical} theory of quaternions, being a particular case of the theory of matrices, ceases to exist as an independent science. Thus, of three branches of analysis once thought independent, one is now abolished or absorbed, and the other two are united in a single branch, that of algebraic substitution.

\UnitStart{28}{PAPER 28}{28. On the Explicit Solution of Hamilton's Quadratic Equation in Quaternions or in Matrices of the Second Order}
\NFolio{S4}{188}\PaperTitle{On the Explicit Solution of Hamilton's Quadratic Equation in Quaternions or in Matrices of the Second Order}
\SourceLine{\emph{Comptes Rendus}, \textsc{xcix}. (1884), pp. 555--558, 621--631.}
Hamilton, in his \emph{Lectures on quaternions} (p. 632), gave a way of solving the equation (in quaternions or in binary matrices) of the form
\[x^2 - 2px + q = 0;\]
but the most interesting features of the solution do not come to light in his way of treating the question. Here is the direct analytical method we use to obtain \(x\) in explicit form.

We suppose
\[x^2 - 2Bx + D = 0\]
to be the identical equation for \(x\), where \(B\) and \(D\) are \emph{scalars} to be found.

Combining these two equations in \(x\), we get
\[2x = (p - B)^{-1}(q - D),\]
and, supposing that the \emph{associated form} of \([1]\), \(p\), \(q\), that is, the determinant of \(\lambda + \mu p + \nu q\), is
\[\lambda^2 + 2b\lambda\mu + 2c\lambda\nu + d\mu^2 + 2e\mu\nu + f\nu^2,\]
we shall have
\[4(d - 2bB + B^2)x_0^2 - 4(e - bD - cB + BD)x_0 + f - 2cD + D^2 = 0.\]

Accordingly, on writing \(u = B - b\), \(v = D - c\),
\[d - b^2 = \alpha, \quad e - bc = \beta, \quad f - c^2 = \gamma,\]
and comparing this equation with the given equation, we see that we can write
\[u^2 + \alpha = \lambda, \quad uv + \beta = 2\lambda(u + b), \quad v^2 + \gamma = 4\lambda(v + c).\]
Moreover, since \(p^2 - 2bp + d = 0\), we have
\[x = \frac{(p - b + u)(q - c - v)}{2(b^2 - d - u^2)} = -\frac{(p - b + u)(q - c - v)}{2\lambda}.\]

\NFolio{S4}{189}On eliminating \(u\), \(v\) from the three equations that connect them with \(b\), \(c\), \(\alpha\), \(\beta\), \(\gamma\), we find the very remarkable equation
\[e^{\lambda(2\delta_c-\delta_d)}.I = 0,\]
where \(I\) is the discriminant of the associated form given above, that is,
\[I = \begin{vmatrix} 1 & b & c \\ b & d & e \\ c & e & f \end{vmatrix} = df + 2bce - dc^2 - e^2 - fb^2,\]
so that the symbolic exponential quantity represents a cubic function and gives rise to a cubic equation in \(\lambda\).

To each value of \(\lambda\) correspond the two values \(\pm\sqrt{(\lambda-\alpha)}\) of \(u\), and to each value of \(u\) (other than \(u=0\)) there will correspond just the one value \(2\lambda+\frac{(2\lambda+c)b-e}{u}\) of \(v\).

When \(u=0\), \(\lambda=\alpha=d-b^2\), and the equation
\[v^2 - 4\lambda v + \gamma - 4\lambda c = 0\]
has both its roots finite. Thus, when \(u=0\), \(\frac{(2\lambda+c)b-e}{u}\) must take the form \(\frac{0}{0}\), and to this value of \(u\) (which may be regarded as two values of \(u\) come together into one) there will correspond the two values of \(v\) given by the quadratic equation above.

Thus we see that in general \(x\) has three pairs of determinate values, and that none of these values ceases to be \emph{actual} and \emph{determinate} except in the one case where one of the three values of \(\lambda\) is zero, that is, where \(I\), the invariant of the \emph{full}\Fn{We have already defined the \emph{associated form} of the \emph{corpus} \(p\), \(q\), \(r\), \ldots. By the \emph{full} form we may understand what the associated form becomes when we adjoin a unitary matrix to the corpus.} associated form of \((p, q)\), vanishes.

This amounts to saying that \(I\) is the criterion of normality of the given equation.

If we regard \(p\) and \(q\) as quaternions, we have
\[b = Sp, \quad c = Sq, \quad d = Tp^2, \quad e = SpSq - S(VpVq), \quad f = Tq^2.\]

What particularly deserves notice is that \(4I\) is identical with \((pq-qp)^2\).

It can be proved that, if \(p\) and \(q\) are matrices of any order, the roots of the equation \(x^2-2px+q=0\) will always (as here) be associated in pairs; for, if we write \(x+x_1=2p\), we have
\[x_1^2 - 2x_1p + q = 0,\]
and consequently, if \(p^\omega-\omega bp^{\omega-1}+\ldots=0\) is the known identical equation in \(p\) and \(x^\omega-\omega Bx^{\omega-1}+\ldots=0\) the identical equation to be found in \(x\), to each value \NFolio{S4}{190}of \(B - b\) there corresponds an equal value of \(b - B\), that is, the equation for finding \(B\) will be of the form \(F(B - b)^2 = 0\).

Using the conjugate equation (that is, the one in \(x_1\)), whose sum of roots will obviously be the same as for the equation in \(x\), we find at once, in the case where \(p\) and \(q\) are of the second order, by means of the formula
\[x = -\frac{(p - b + u)(q - c - v)}{2\lambda}\]
and the equation in \(\lambda\), the value of \(\Sigma x\)\Fn{We have
\[\Sigma x = -\Sigma\frac{(p - b + u)(q - c - v)}{2\lambda},\]
\[\Sigma(2p - x) = -\Sigma\frac{(q - c - v)(p - b + u)}{2\lambda}.\]
\NPar Subtract one equation from the other, substitute for \(\Sigma\frac{1}{\lambda}\) its value as given by the cubic equation in \(\lambda\), and write \(pq - qp = 2I^{\frac{1}{2}}\).}.

This value will be \(6[p + (2\delta_c - \delta_d)I^{\frac{1}{2}}]\), so that the mean value of a root of the equation \(x^2 - 2px + q = 0\) is \(p\) (the mean value when \(p\) and \(q\) are \emph{scalars}), increased by \((2\delta_c - \delta_d)I^{\frac{1}{2}}\), where \(I^{\frac{1}{2}}\) must be taken with the sign that makes it equal to \(\frac{1}{2}(pq - qp)\). In the same way we find
\[\Sigma x^2 = 2p\Sigma x - 6q,\]
and so the mean value of \(x^2\) will be
\[2p^2 - q + (4\delta_c - 2\delta_d)I^{\frac{1}{2}}p,\]
and by the same method we can find in succession the mean value of any power of \(x\). The details of the preceding calculation, and still other properties of the equation in \(x\), will be given shortly in the \emph{Quarterly mathematical Journal} or some other mathematical journal. Here we have meant only to present the principal results reached by our method.

\ShortRule
Hamilton's equation in quaternions or in binary matrices is the one we treated in a previous Note. It is the equation
\[x^2 + 2qx + r = 0.\]

We found that the solution of this equation depends on an ordinary cubic equation in \(\lambda\), to each value of which correspond two values of \(x\), and that it is normal or regular when the last term of this equation is not zero. The equation is said to be \emph{regular} or \emph{normal} when its solution depends on the maximum number of determinate roots, that is, on three pairs of determinate roots; each pair is then known as a function of \(\lambda\), \(q\), \(r\) and of the parameters \(b\), \(c\), \(d\), \(e\), \(f\), which depend on \(q\) \NFolio{S4}{191}and \(r\) and are defined by the determinant of \(u + vq + wr\)\Fn{Through a most regrettable oversight, in a previous Note we took the coefficient of \(2xy\) in the form associated with
\[(up + vq + wr + \ldots)\]
to be \(S(VpVq)\) instead of its true value,
\[SpSq - S(VpVq),\]
and likewise for the other coefficients of the mixed terms, so that the calculation of the determinant of the \emph{nivellateur} \(\Sigma p(\quad)p'\) in the Note on completing the solution of the linear equation in quaternions is wrong and needs to be done again.}, which we supposed to be put in the form
\[u^2 + 2buv + 2cuw + dv^2 + 2evw + fw^2,\]
whence
\[b = Sq, \quad c = Sr, \quad d = Tq^2, \quad f = Tr^2, \quad e = SqSr - S(Vq . Vr)\FnM{en48}.\]\FnT{en48}{}. In this case we may say that the solution itself is regular.

Calling \(I\) the invariant of the ternary form written above, that is, putting
\[I = df + 2bce - b^2f - c^2d - e^2,\]
we found that the equation in \(\lambda\) can be put in the form
\[e^{\lambda\Omega}I = 0,\]
where
\[\Omega = 2\delta_c - \delta_d,\]
that is, we have
\[4\lambda^3 + (4c - 4d)\lambda^2 + (4be - 4cd + c^2 - f)\lambda + I = 0.\]

Thus, for the solution to be regular, it is necessary and sufficient that \(I\) be different from zero\Fn{Consequently, when the equation is regular, neither \(q\) nor \(r\) can become zero; for in either case \(I = 0\); for the same reason, \(r\) cannot be a function of \(q\).}.

It follows that, in a regular equation, two values of \(x\) cannot be equal unless they belong to the same pair or two values of \(\lambda\) become equal; for \(x\) can be expressed as a linear function of \(qr\), \(q\), \(r\), \(1\), in which the coefficient of \(qr\) is \(-\frac{1}{2\lambda}\).

Thus if two of the \(x\)'s are equal without two of the \(\lambda\)'s being equal, there will be a linear equation between \(qr\), \(q\), \(r\), \(1\); but in that case we have found elsewhere that \(I = 0\), and the solution ceases to be regular.

For the moment we shall confine ourselves to the case where the equation is regular, and consequently we shall have to consider only equality either between two roots in \(\lambda\) or between two values of \(x\) corresponding to the same value of \(\lambda\).

If we suppose that two values of \(\lambda\) are equal, two of the pairs of values of \(x\) will in consequence become identical, so that a single condition is enough to reduce the number of distinct roots from 6 to 4, that is, \NFolio{S4}{192}the values of \(x\), which in general are of the form \(m\), \(m'\); \(n\), \(n'\); \(p\), \(p'\), will take the form \(m\), \(m'\); \(n\), \(n'\); \(n\), \(n'\).

Instead of calculating the discriminant of the equation in \(\lambda\) directly, which will give a very complicated result, we shall show that we can replace it by the discriminant of the very simple biquadratic form
\[\left(1, b, \frac{c + 2d}{3}, e, f\right)(r, s)^4.\]

But first it will be useful to make a linear transformation of the equation in \(\lambda\).

Let us write \(\lambda = \mu + d\); the equation in \(\mu\) will be
\[4\mu^3 + 4(c + 2d)\mu^2 + [(c + 2d)^2 + 4be - f]\mu + 2b(c + 2d)e - b^2f - e^2 = 0.\]

We see, then, that the discriminant we wish to calculate depends entirely on \(b\), \(c + 2d\), \(e\), \(f\).

We found \(u^2 = \lambda - d + b^2\), that is, \(\mu + b^2\). We shall therefore have
\[\begin{aligned} &4u^6 + 4(c + 2d - 3b^2)u^4 \\ &\quad + [12b^4 - 8(c + 2d)b^2 + (c + 2d)^2 + (4be - f)]u^2 \\ &\quad - [2b^3 - b(c + 2d) + e]^2= 0\FnM{en49}. \end{aligned}\]\FnT{en49}{\(u\) will be the scalar part of \(x\) if the equation is given in quaternionic form, or half the sum of the first and fourth elements of \(x\) if the equation is given in matrices. Hamilton found an equation equivalent to the one given for \(u\) in the text; but in his formula the coefficients are expressed in a complicated form that is rather hard to unravel.}.

In the given equation, let us substitute \(x + \epsilon\), where \(\epsilon\) is an infinitesimal (\emph{scalar} if we are speaking of quaternions, or standing for the matrix \(\begin{matrix} \epsilon & 0 \\ 0 & \epsilon \end{matrix}\) if we are speaking of matrices); then \(p\) will be increased by \(\epsilon\) and \(q\) by \(2\epsilon p\), and so \((\lambda + \mu p + \nu q)\) will become \((\lambda + \epsilon\mu) + (\mu + 2\epsilon\nu)p + \nu q\). Thus, denoting the discriminant sought by \(D\), the increment of \(D\) is zero when \(\lambda\) and \(\mu\) become \(\lambda + \epsilon\mu\), \(\mu + 2\epsilon\nu\) simultaneously, that is, when the ternary form in \(u\), \(v\), \(w\) becomes
\[\begin{aligned} &u^2 + 2(b + \epsilon)uv + 2(c + 2\epsilon b)uw + (d + 2\epsilon b)v^2 \\ &\quad + (2e + 2\epsilon c + 4\epsilon d)vw + (f + 4\epsilon e)w^2. \end{aligned}\]
Hence
\[[a\delta_b + 2b\delta_c + 2b\delta_d + (c + 2d)\delta_e + 4e\delta_f]D = 0.\]

Let us write \(c + 2d = 3m\). We know that \(D\) depends entirely on \(b\), \(m\), \(e\), \(f\), so that, with \(D\) as operand, \(\delta_c + \delta_d = \delta_m\); thus, writing \(1 = a\), we have
\[(a\delta_b + 2b\delta_m + 3m\delta_e + 4e\delta_f)D = 0.\]

Thus \(D\) will be either an invariant or a subinvariant of the biquadratic form \((a,\penalty300  b,\penalty300  m,\penalty300  e,\penalty300  f)\).

\NFolio{S4}{193}But, looking at the equation in \(\mu\), we see that \(D\) will be of order 6 in the coefficients and of weight 12; it is therefore an invariant and a linear function of \(s^3\) and \(t^2\) (where \(s\) and \(t\) are the two irreducible invariants of the biquadratic form).

Calling \(\Delta\) the discriminant of this form, we have
\[\Delta = s^3 - 27t^2,\]
one part of which will be
\[f^3 - 27b^4f^2;\]
but from the equation in \(\mu\) we see that one part of \(D\) will be
\[16b^4f^2 - \frac{16f^3}{27},\]
and consequently
\[D = -\frac{16}{27}\Delta.\]

It follows that the necessary and sufficient condition for two of the roots of the given equation to be equal to two others is simply \(\Delta = 0\), as we have already stated.

Let us look for the condition under which all three pairs will coincide in a single pair; then the three roots in \(\mu\) all become equal, and we have not only
\[\Delta = 0\]
but also
\[(12m^2) - (9m^2 + 4be - f) = 0,\]
that is,
\[f - 4be + 3m^2 = 0 \quad \text{ or } \quad s = 0.\]
Thus the necessary and sufficient conditions for the solution of the given equation to have only two distinct roots, each taken three times, will be
\[s = 0, \quad t = 0.\]
We may also ask what the condition is, or rather what the equations of condition are, for two roots of the same pair to be equal.

In this case we found that \(u = 0\); this requires the last term in the equation in \(u^2\) to vanish. We shall therefore have, by the equation in \(u^2\),
\[ae - 3bm + 2b^3 = 0,\]
that is, the skew subinvariant, or the first coefficient of the Hessian of the biquadratic form, vanishes. But this is not enough for the two \(x\)'s of a pair to become perfectly identical. The two values of \(v\) corresponding to the zero value of \(u\), or the two roots of the equation
\[v^2 - 4\lambda(v + c) + \gamma = 0,\]
where
\[\lambda = \alpha = d - b^2,\]
must also become equal, that is,
\[\gamma + c^2 - (2\alpha + c)^2 = 0,\]
\NFolio{S4}{194}or, since \(\gamma = f - c^2\),
\[f - (3m - 2b^2)^2 = 0.\]
To this equation we must add the equation already found,
\[ae - 3bm + 2b^3 = 0;\]
these two equations together express the condition for the two \(x\)'s of a pair to coincide. Although \(f - (3m - 2b^2)^2 = 0\) is not in itself a subinvariant, the two equations above form (as they should) a subinvariantive \emph{plexus}; for we find
\[(a\delta_b + 2b\delta_m + 3m\delta_e + 4e\delta_f)[af - (3am - 2b^2)^2] = 4(ae - 3bm + 2b^3) = 0.\]
Indeed, since \(f - (3m - 2b^2)^2\) differs from \(f - 9m^2 + 2abe + 6b^2m\) (the second coefficient of the Hessian) only by \(-2b(ae - 3bm + 2b^3)\), we can replace the plexus written above by the plexus \(H_1 = 0\), \(H_2 = 0\), where \(H_1\), \(H_2\) are the first and second coefficients of the Hessian of the biquadratic form.

Now it is easy to prove that, when in the form \((a,\penalty300  b,\penalty300  m,\penalty300  e,\penalty300  f)(x,\penalty300  y)\) \(a\) is not zero but the first two coefficients of the irreducible skew covariant are, the covariant vanishes altogether\Fn{When the first two coefficients of the irreducible skew covariant of a binary biquadratic vanish, the discriminant necessarily vanishes: we have found that this discriminant, taken negatively, equals 16 times the product of the extreme coefficients, less the product of the second and the next-to-last coefficients of the skew covariant.}, and the biquadratic form has two pairs of equal roots.

It is also known that, when both irreducible invariants vanish, there are three equal roots, and that, when the two invariants and the skew covariant vanish together, all the roots of the biquadratic are equal.

Thus we see that the only possible cases of equality among the roots of the given quadratic equation, when its solution is regular, correspond to the four cases of equality among the roots of the ordinary biquadratic associated with it.

Take the four cases: 1st, where the biquadratic has two equal roots; 2nd, where it has two pairs of equal roots; 3rd, where it has three equal roots; 4th, where all its roots are equal. The given quadratic will then have, in the first case, two equal pairs of roots; in the second, four equal roots; in the third, three equal pairs of roots; and in the last case all its roots will be equal.

As for the relation of the binary biquadratic to the ternary quadratic form, we pass from the latter to the former by making the substitution that our highly esteemed colleague, M. Darboux, used in his fine Note on solving the biquadratic equation (\emph{Journal de Liouville}, vol. xviii. p. 220). We need only put \(x = u^2\), \(y = 2uv\), \(z = v^2\), and the ternary form passes into the binary biquadratic form. We thus see that the types of regular solution of the given equation in quaternions depend exclusively \NFolio{S4}{195}on the relation between its associated conic and the absolute conic \(y^2 - 4xz\). In the most general case the two curves intersect in four points; in the other four cases there will be one or another of the four kinds of contact between the two conics.

But further, it is obvious that this idea of the two conics can be extended to Hamilton's equation even when the solution becomes irregular.

In this case the ternary form associated with the equation \(x^2 + 2qx + r\) will lose its form as a conic and become a system of two intersecting or two coincident straight lines. In the first supposition there will be the case in which both straight lines cut the fixed conic and the cases in which one or both touch it; there will also be the cases in which the fixed conic passes through the intersection of the two straight lines, cutting both or touching one. In the second supposition there will be the two cases in which the coincident straight lines cut or touch the fixed conic.

Thus it seems to us that we can state with full confidence that in Hamilton's equation\Fn{As for the more general equation \(px^2 + qx + r = 0\), when the discriminant or tensor of \(p\) becomes zero and the form therefore does not reduce to Hamilton's (since we can no longer divide the equation by \(p\)), a great many singular cases may still arise that we have not yet studied thoroughly.} there are exactly twelve cases, or at least twelve principal cases, to consider\Fn{This gives rise to a curious reflection. If we consider all the types of relation that can hold between a genuine conic and a variable conic that can degenerate, without excluding the two cases in which the variable conic coincides with the other or vanishes altogether, the number of these types will be 14, which is the number of double partitions of the number 4, namely:
\[\begin{gathered} 4: \quad 3, 1: \quad 2, 2: \quad 2, 1, 1: \quad 1, 1, 1, 1: \quad 3 : 1 \quad 2, 1 : 1 \quad 1, 1, 1 : 1 \quad 2 : 2 \quad 1, 1 : 2 \quad 1, 1 : 1, 1 \\ 2 : 1 : 1 \quad 1, 1 : 1 : 1 \quad 1 : 1 : 1 : 1. \end{gathered}\]
\NPar In the same way it is easy to see that for binary forms the number of similar types will be 6; for, given two fixed points and two variable points on a straight line, the latter may be distinct from each other and coincide with one or both or neither of the first two, or they may come together in a single point that may or may not coincide with one of the fixed points, and finally they may disappear. Now the number of double partitions of the number 3, that is,
\[3: \quad 2, 1: \quad 1, 1, 1: \quad 2 : 1 \quad 1, 1 : 1 \quad 1 : 1 : 1,\]
is also 6. \NPar But we proved some time ago, in the \emph{Philosophical Magazine}, that for two quadratic forms in \(n\) variables, each of which remains general, that is, does not have zero discriminant, the number of types of relation is exactly the number of double partitions of the number \(n\). It is a question worth examining whether this identity between the number of types for \(n\) variables in the second case and the number for \(n - 1\) in the first still holds for every value of \(n\). One consideration against it is that, in the first case, when (\(n - 1 = 1\)), the number of types, instead of being 3 (the number of double partitions of 2), is only 2; but it may be that in this case (the case of a single variable), since the general form is the same as the form of perfect coincidence, this type should count for two, and the law will thus hold.}. We owe this very simple method \NFolio{S4}{196}of enumeration to our acquaintance with M. Darboux's paper cited above\Fn{Notice that the discriminant of the equation in \(\lambda\) or \(\mu\) or \(u^2\) is the same as that of the biquadratic associated with the given equation; indeed, the equation in \(\mu\) has for its roots \(\frac{(\alpha + \beta)(\gamma + \delta)}{4}\), \(\frac{(\alpha + \gamma)(\beta + \delta)}{4}\), \(\frac{(\alpha + \delta)(\beta + \gamma)}{4}\), where \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) are the roots of this biquadratic; thus we may say that the six roots sought are associated, one to each of the six sides of the complete quadrangle formed by the four points of intersection of the conic belonging to the coefficients of the given equation with the absolute conic \(y^2 - 4xz\). \NPar It is understood that the form belonging to \(p\), \(q\), \(r\) means the determinant of the matrix \(xp + yq + zr\), which is a curve whose order will always be that of the matrices \(p\), \(q\), \(r\).}.

But more than that, as we shall see, we can greatly simplify the solution of the quadratic equation \(fx = px^2 + qx + r = 0\).

Regarding \(x\) for the moment as an ordinary quantity, let \(Fx\) be the determinant of the matrix \(x^2p + xq + r\) and \(\phi x\) any one of the six quadratic factors of \(Fx\); then \(\phi x = 0\) will be the identical equation of one of the roots of \(fx = 0\), and the two equations, on eliminating \(x^2\), will give the exact value of that root\Fn{Thus we have a direct method that applies to every case that can arise in solving Hamilton's equation. The preceding analysis suffices to prove it; the proof has been omitted in the text.}. In the same way we shall show that in general, whatever the degree (\(n\)) of \(fx\) (a rational integral function unilateral in \(x\), the latter being, like each coefficient, a matrix of any given order (\(\omega\))), if we take the determinant \(Fx\) of \(fx\) (where for the moment we regard \(x\) as an ordinary quantity), each factor of degree \(\omega\) of \(Fx\) will be the function identically zero for one of the roots (taken negatively) of the equation \(fx = 0\), and conversely.

This beautiful theorem\Fn{We can give this statement another form, namely: \emph{Every latent root of every root of \(fx\)} (a rational integral function unilateral in \(x\)) \emph{is a root} (taken negatively) \emph{of the determinant of \(fx\)} (where \(x\) is treated as an ordinary quantity) \emph{and conversely every root of this determinant so taken is a latent root of one of the roots of \(fx\).}}, \emph{pulcherrima regula}, rests on the following considerations:

Let \(\phi\lambda\) be the determinant of \(\lambda + x\); then it is easy to prove that \(\phi x = 0\) will be the identical equation of \(x\).

Now let \(fx = 0\); then \(f(-\lambda) = f(-\lambda) - f(x)\) and will consequently contain the factor \(x + \lambda\). Thus the determinant of \(f(-\lambda)\) will contain the determinant of \((\lambda + x)\), that is, it will contain \(\phi\lambda\), where \(\phi x = 0\) is the identical equation.

Thus \(\phi x\) (the function of \(x\) that is identically zero) can only be a factor of the determinant of \(f(-x)\) taken as though \(x\) were an ordinary quantity. Moreover, since in general this determinant will be an irreducible function of \(x\), so that we can no longer distinguish one root from another, every factor it contains whose degree is equal to the order of \(x\) will be the function identically zero for one of the roots of the equation \(fx = 0\).

\NFolio{S4}{197}It appears, then (if there is no error in this last argument), that the number of roots of \(fx\) will be exactly the number of combinations of \(n\omega\) things taken \(\omega\) at a time, where \(n\) is the degree of \(fx\) in \(x\) and \(\omega\) the order of the matrices that appear in it; consequently the number of roots will be
\[\frac{\pi n\omega}{\pi(n - 1)\omega . \pi\omega}\FnM{en410};\]\FnT{en410}{In the most general case of an equation in \(x\) of degree \(n\) and order \(\omega\) with respect to the matrices, we may suppose that the equation contains an indefinite number of terms. Each of these terms will be made up of no more than \(n\) of the \(x\)'s, each of which will be followed and preceded by a multiplying matrix. By applying the direct algebraic method to solve this equation, we shall be led to a system of \(\omega^2\) equations, each of degree \(n\). Thus the number of roots will in general be \(n^{\omega^2}\).} thus, for example, the number of roots in the case of an equation of degree \(n\) in quaternions will be \(2n^2 - n\)\Fn{This shows that the number 21 we found for the case \(n = 3\) in the \emph{Philosophical Magazine} (May 1884) and the general formula we based on it are wrong; the reason is obviously that the \emph{apparent} order of the system of equations that gave us this result exceeds its \emph{actual} order by 6 units. \NPar We had not discussed these equations in detail, and so this lowering of the degree escaped us. It is a curious point that remains to be examined.}.

To find these roots, we need only combine the two equations \(fx = 0\), which does not change, and \(\phi x = 0\), which varies with each combination of the roots of \(Fx\) [that is, the determinant of \(f(-x)\)], and, on eliminating the higher powers of \(x\), we shall find a linear equation that gives \(x\) in the form of a fraction. By procedures that present no difficulty, this fraction can be brought (at least for binary matrices) to the form of another fraction whose denominator will be a function exclusively of the coefficients of the \emph{form} associated with the set of coefficients of the given equation, and we propose to try to find the general value of this denominator. This denominator will always be (as in the case we treated in detail above) the \emph{criterion} of \emph{regularity} of the given equation. When this \emph{criterion} vanishes (and only then), some of the roots go to infinity, that is, cease to be actual and become purely conceptual.

In general, to solve the unilateral equation of degree \(n\) and order \(\omega\), we shall need only to solve one ordinary equation of degree \(n\omega\). If one root of the given equation is known, we shall need only to solve two ordinary equations, of degrees \(\omega\) and \((n - 1)\omega\), respectively. In the case of a quadratic equation, when one root is given we can at once find the identical equation of just one other, which is associated with it, and consequently determine its value without solving an equation of degree higher than the first. When two roots of the resolvent equation (the one of degree \(n\omega\)) are equal, there are \(\frac{\pi(n\omega - 2)}{\pi(\omega - 1) . \pi[(n - 1)\omega - 1]}\) pairs of equal roots in the equation of degree \(n\) to be solved.

\NFolio{S4}{198}Let us take as an example of the application of the method the equation in quaternions
\[q_3x^3 + q_2x^2 + q_1x + q_0 = 0.\]

The resolvent function will be
\[\begin{aligned} &(3 . 3)x^6 + (3 . 2)x^5 + (3 . 1 + 2 . 2)x^4+ (3 . 0 + 2 . 1)x^3 \\ &\quad + (2 . 0 + 1 . 1)x^2+ (1 . 0)x + (0 . 0) = 0, \end{aligned}\]
where in general \(i . i\) and \(i . j\) mean
\[Tq_i^2, \quad 2[Sq_iSq_j - S(Vq_iVq_j)],\]
respectively.

The fifteen quadratic factors of this function, when set equal to zero, will each give a quadratic equation that one of the fifteen roots of the given equation must satisfy; and by combining each of these equations separately with the given cubic, we can eliminate \(x^3\) and \(x^2\) and so get fifteen linear equations to determine the fifteen roots we seek.

\UnitStart{29}{PAPER 29}{29. On the General Solution of the Linear Equation in Matrices of Any Order}
\NFolio{S4}{199}\PaperTitle{On the General Solution of the Linear Equation in Matrices of Any Order}
\SourceLine{\emph{Comptes Rendus}, \textsc{xcix}. (1884), pp. 409--412, 432--436.}
What is most interesting in the new results I have the honor of presenting to the Academy is the union, or rather the anastomosis, of which they offer a striking and quite unexpected example, between the two great theories of \emph{Modern Algebra} and \emph{New Algebra}, one concerned with linear transformations and the other with generalized quantity; so that, just as Newton defines ordinary Algebra as universal Arithmetic, one might very well characterize this Algebra as universal Algebra, or at least as one of its most important branches.

In general, an invariant of two forms means a function of two systems of coefficients that remains unchanged up to a factor when the two systems of variables are either identical or subject to like substitutions; but there is nothing to prevent us from applying the same word where the substitutions are reciprocal. Thus, to say nothing of the case of two mixed forms, for two given forms there will be invariants with like motion and invariants with contrary motion; we may very well call the latter (as a distinguishing title) \emph{contrariants}. It is a special class of contrariants that we shall have to deal with in solving the general linear equation in matrices of any order.

Supposing that each \(p\) and \(p'\) is a matrix of order \(\omega\), the operator containing \(i\) couples
\[p_1(\quad)p'_1 + p_2(\quad)p'_2 + \ldots + p_i(\quad)p'_i\]
may provisionally be called a \emph{nivellateur} of order \(\omega\) and extent \(i\), and we may denote it by the symbol \(\Omega_{\omega, i}\). Let us always use the symbol \(0\) to mean a matrix all of whose elements are zeros, and denote by \(1\) (or, equally, by \(\upsilon\)) a matrix all of whose \NFolio{S4}{200}elements are zero except for the diagonal elements, which are units: these are the matrices called the \emph{zero matrix} and the \emph{unitary matrix}, respectively.

I have already explained how a general nivellateur of order \(\omega\) gives rise to a matrix of order \(\omega^2\): I call the determinant of this matrix the \emph{determinant of the nivellateur}\Fn{Sometimes this determinant will be called a \emph{nivellant}.}. These determinants have properties quite analogous to those of the determinants of ordinary matrices; thus, for example, I prove the property of which I have made very good use in the present investigations: the determinant of the product of two \emph{nivellateurs} is equal to the product of their separate determinants, and the determinant of a rational function of a nivellateur, say \(F\Omega\), is equal to the resultant (with respect to \(\Omega\) regarded as an ordinary quantity) of \(F\Omega\) and \(I\Omega\), where \(I\Omega = 0\) represents the identical equation of degree \(\omega^2\) that \(\Omega\) satisfies.

In general, to a system or \emph{corpus} of matrices \(p_1\), \(p_2\), \(\ldots\), \(p_i\) of order \(\omega\) there corresponds a quantic of order \(\omega\), that is, the determinant of
\[x_1p_1 + x_2p_2 + \ldots + x_ip_i.\]

I call the coefficients of this quantic the \emph{parameters of the corpus.} These parameters are to be taken as known quantities. Thus, for example, if we adjoin the unitary matrix \(\upsilon\) to the \emph{corpus \(p\), \(q\)} (two binary matrices), and form the determinant of the matrix \(x + yp + zq\), we get a quantic
\[x^2 + Bxy + Cxz + Dy^2 + Eyz + Fz^2,\]
where, if we regard \(p\), \(q\) as \emph{quaternions}, we have, in the language of the great Hamilton,
\[B = Sp, \quad C = Sq, \quad D = T^2p, \quad F = T^2q, \quad E = S(Vp . Vq).\]

It follows from this definition that to each nivellateur \(\Omega_{\omega, i}\) belong two quantics of order \(\omega\) in \(i\) variables, one belonging to the corpus \(p_1\), \(p_2\), \(\ldots\), \(p_i\) and the other to the corpus \(p'_1\), \(p'_2\), \(\ldots\), \(p'_i\).

If we know the identical equation \(I\Omega = 0\) that the nivellateur \(\Omega\) obeys, we can at once, as I have already shown, solve the equation \(\Omega x = T\).

But it is very easy to see that \(I\Omega\) is nothing other than the determinant of the nivellateur \(\Omega - \lambda\upsilon(\quad)\upsilon\) when we substitute \(\Omega\) for \(\lambda\) in the result. Thus the problem of the most general linear solution reduces to this one problem:

\emph{To express the determinant of a nivellateur in terms of known quantities.}

Now the first conclusion, and the hardest to establish in this inquiry, but one that I have at last succeeded in proving, is that this determinant is always \NFolio{S4}{201}an integral \emph{function}, though not necessarily a rational one, of the \emph{coefficients of the two quantics} associated with the nivellateur.

This granted, it is extremely easy to prove that this determinant is a \emph{contrariant} of degree \(\omega\) in each system of coefficients of the two associated quantics.

This is not enough, or may not be enough by itself, to specify the contrariant sought completely; let us call this contrariant, in general, the \emph{nivellant} of the two quantics.

Suppose \(N_{x, y, \ldots z, t}\) is the nivellant for two quantics of a given order \(\omega\), and let \(N_{x, y, \ldots z, 0}\) denote what this nivellant becomes when we set to zero all the coefficients belonging to terms in the two quantics that contain \(t\); then it is easy to see that
\[N_{x, y, \ldots, z, 0} = N_{x, y, \ldots z}.\]

This property alone is sufficient (with the help of any one of the differential operators that serve to annihilate a contrariant) to specify the contrariant (nivellant) in the case of two quantics of the second order, and that is how I obtained the solution of the linear equation for binary matrices given in the previous Note. Now it is quite conceivable that this law may not suffice to determine the arbitrary parameters that enter the contrariant of order \((\omega, \omega)\) belonging to two quantics of order \(\omega\).

But there is yet another law (in itself a very beautiful theorem) that ought to be more than sufficient for this purpose.

It is a law connecting the nivellants of two systems of quantics, each with the same number of variables, but with one system of order one higher than the other.

Suppose \(N\) is the nivellant of two quantics of order \(\omega\),
\[F(x, y, \ldots, z) \text{ and } G(x, y, \ldots, z);\]
let \(N'\) be what \(N\) becomes when
\[F(x, y, \ldots, z) = (lx + my + \ldots + nz)F_1(x, y, \ldots, z)\]
and
\[G(x, y, \ldots, z) = (\lambda x + \mu y + \ldots + \nu z)G_1(x, y, \ldots, z);\]
then I say that, when
\[l\lambda + m\mu + \ldots + n\nu = 0,\]
the nivellant of \((F_1, G_1)\) will occur as a factor in the modified nivellant \(N'\).

With these principles I propose to calculate the nivellants for degrees higher than the second. We see from the foregoing that the solution of the linear equation \(\Sigma pxp' = T\) will then be known in terms of the \(p\)'s, the \(p'\)'s, \(T\) and the parameters of the two corpora \(p_1\), \(p_2\), \(\ldots\), \(p_i\) and \(p'_1\), \(p'_2\), \(\ldots\), \(p'_i\), each enlarged by a unitary matrix.

\ShortRule
\NFolio{S4}{202}It was in the \emph{Lectures}, published in 1844, that the beautiful conception of the identical equation applied to matrices of the third order first appeared, wrapped in language of Hamilton's own. After him it was laid bare by Mr. Cayley in a very important paper on matrices in the \emph{Philosophical Transactions} for 1857 or 1858, and extended by him to matrices of any order, but without proof; that proof was given later by the late Mr. Clifford (\emph{see} his posthumous works), by Mr. Buchheim in the \emph{Mathematical Messenger} (following, as he acknowledges, in the footsteps of Mr. Tait, of Edinburgh), by Mr. Ed. Weyr, by ourselves, and probably by others; but the four methods mentioned above appear to be quite distinct from one another.

Take a chain of coupled matrices (say \(N\)) operating not on a general matrix but on a matrix \(x\) (say of degree \(\omega\)) of a special form, and follow it by another operator \(V\) that has the effect of reducing the matrix of degree \(\omega\) of \(Nx\) (whose elements are linear functions of the elements of \(x\)) to a form identical to that of \(x\). It is easy to see that we can make a matrix of \emph{any order} not greater than \(\omega^2\) correspond to the compound operator \(VN\), and this is virtually how Hamilton, through a transformation he makes on the general linear equation, came upon the matrix of the third order in his \emph{Lectures}; it is only in the \emph{Elements}, published in 1866 (after his death), that we find any allusion to the identical equation for matrices of the fourth order.

We might call the compound operator \(VN\), for which the identical equation is of degree less than \(\omega^2\), a \emph{qualified nivellateur}, but it is essential to note that these operators will not have the properties analogous to those of matrices that the pure nivellateurs of my method have. As an example of a qualified nivellateur, we might suppose that the \(x\) (a matrix of the second order) on which \(N\) operates will have its fourth element zero, and that the effect of \(V\) will be to do away with the fourth element in \(Nx\), or we may suppose (and this supposition is in essence much the same as Hamilton's method of vectors) that the first and fourth elements of \(x\) are equal but of opposite signs, and that the effect of \(V\) is to put half the difference between the first and fourth elements of the matrix of the second order \(N(x)\) in place of the first, and the same quantity with the opposite algebraic sign in place of the fourth.

Obviously such an operator will give rise to a matrix and will be subject to an identical equation of the third order. Before concluding, to convince the reader of the correctness of the important formula
\[\frac{1}{8}[(\dot{P}')^2 P^2 - 4(\dot{P}' . P)^2] - \frac{1}{2}\surd(I . I')\FnM{en411}\]\FnT{en411}{To make this formula intelligible, it is necessary to say that the expression
\[\frac{1}{8}[(\dot{P}')^2 P^2 - 4(\dot{P}' . P)^2],\]
given in the Note of July 21, needs a correction (which I thought I had mentioned in the text): we must add to it the \emph{square root} of a known contrariant of the fourth degree (belonging to the two \emph{associated forms}), which will be a rational function of the elements of the matrices of the nivellateur. For a nivellateur with four couples of matrices, it is the square root of the product of \(I\) and \(I'\), the discriminants of the two associated forms taken separately. Writing the four matrices on the left as
\[\begin{matrix} a & b \\ c & d \end{matrix} \quad \begin{matrix} a' & b' \\ c' & d' \end{matrix} \quad \begin{matrix} a'' & b'' \\ c'' & d'' \end{matrix} \quad \begin{matrix} a''' & b''' \\ c''' & d''', \end{matrix}\]
the square root of \(I\) will be equal to the determinant
\[\begin{vmatrix} a & b & c & d \\ a' & b' & c' & d' \\ a'' & b'' & c'' & d'' \\ a''' & b''' & c''' & d''' \end{vmatrix},\]
which we may call the developant of these four matrices; similarly the square root of \(I'\) will be equal to the developant of the four corresponding matrices on the right, so that the irrational term in the formula for the nivellant with four couples of matrices is equal to the product of these two developants. In the general case, the \emph{relatively} irrational part of the formula for a nivellant will be equal to the sum of all the products of coupled developants that can be formed by taking together, four at a time, the couples of matrices on which it depends. When the nivellateur contains fewer than four couples, the square root disappears altogether from the formula for the nivellant. I shall call \(\dot{P}' . P\) and \((\dot{P}')^2 P^2\), \(\vartheta_1\) and \(\vartheta_2\), respectively.} \NFolio{S4}{203}for a nivellateur of the second order with four couples of matrices, it will be well to give a complete proof \emph{a posteriori}, which a legitimate transformation makes very easy. Let us note that the determinant of the nivellateur of the second order \(\Sigma
\) is the determinant of the following matrix:
\[%
.\]
In the case supposed it will contain 6144 terms, since each \(\Sigma\) comprises 4 products; but without loss of generality we can take a form of nivellateur whose determinant contains no more than 24 terms. For it is easy to prove that, if we substitute any 4 linear functions for the 4 matrices on the left, provided we make a substitution on the 4 on the right contragredient to the first, the value of the determinant will not change. We may therefore suppose that the 4 matrices on the left are
\[%
,\]
respectively, and if the formula is verified on this supposition (since the \emph{contrariants} of the two associated quantics are unaffected by the contragredient substitutions on the two systems of matrices), it \NFolio{S4}{204}will be not merely \emph{verified} but absolutely \emph{proved} for perfectly general values of the two systems.

With these values for the matrices on the left, and taking
\[%
\]
for the matrices on the right, the matrix written above becomes
\[%
,\]
whose determinant I shall call \(Q\).

Moreover, the quantic on the left becomes \(xt - yz\), and the quantic on the right becomes
\[\begin{aligned} &(\alpha\delta - \beta\gamma)x^2 + (\bar{\alpha}\bar{\delta} - \bar{\beta}\bar{\gamma})t^2 + (\alpha'\delta' - \beta'\gamma')y^2 + (\alpha_1\delta_1 - \beta_1\gamma_1)z^2 \\ &\quad + (1 . 2)xy + (3 . 4)zt + (1 . 3)xz + (2 . 4)yt + (1 . 4)xt + (2 . 3)yz, \end{aligned}\]
where
\[%
.\]
Hence
\[\begin{aligned} \vartheta_1 &= (\alpha\bar{\delta} + \bar{\alpha}\delta - \beta\bar{\gamma} - \bar{\beta}\gamma) - (\alpha'\delta_1 + \alpha_1\delta' - \beta'\gamma_1 - \beta_1\gamma'), \\ \frac{1}{4}\vartheta_2 &= (\alpha\bar{\delta} + \bar{\alpha}\delta - \beta\bar{\gamma} - \bar{\beta}\gamma)^2 + (\alpha'\delta_1 + \alpha_1\delta' - \beta'\gamma_1 - \beta_1\gamma')^2 \\ &\quad + 2(\alpha\delta - \beta\gamma)(\bar{\alpha}\bar{\delta} - \bar{\beta}\bar{\gamma}) + 2(\alpha'\delta' - \beta'\gamma')(\alpha_1\delta_1 - \beta_1\gamma_1) \\ &\quad - (\alpha\delta' + \delta\alpha' - \beta\gamma' - \beta'\gamma)(\alpha_1\bar{\delta} + \delta_1\bar{\alpha} - \beta_1\bar{\gamma} - \bar{\beta}\gamma_1) \\ &\quad - (\alpha\delta_1 + \delta\alpha_1 - \beta\gamma_1 - \beta_1\gamma)(\alpha'\bar{\delta} + \delta'\bar{\alpha} - \beta'\bar{\gamma} - \bar{\beta}\gamma') \\ &\quad - (\alpha\bar{\delta} + \bar{\alpha}\delta - \beta\bar{\gamma} - \bar{\beta}\gamma)(\alpha'\delta_1 + \alpha_1\delta' - \beta'\gamma_1 - \beta_1\gamma'), \end{aligned}\]
and \(\surd(I . I')\) (taken with the proper sign) will be the determinant of the matrix
\[\begin{matrix} \alpha & \beta & \gamma & \delta \\ \alpha' & \beta' & \gamma' & \delta' \\ \alpha_1 & \beta_1 & \gamma_1 & \delta_1 \\ \bar{\alpha} & \bar{\beta} & \bar{\gamma} & \bar{\delta}. \end{matrix}\]
Carrying out the necessary multiplications, we find that
\[\frac{1}{4}\vartheta_2 - \vartheta_1^2 - \surd(I . I') = 2Q,\]
which proves the correctness of the formula given for a nivellateur of the second order with four couples of matrices.

Before long, I hope to have the honor of submitting to the Academy the value of the determinant of the nivellateur of the third order with three couples of matrices. To give the general expression for this determinant for a matrix of any order and extent\Fn{That is, to solve the linear equation in matrices in all its generality.}, one would need a knowledge of the properties of forms that goes far beyond \NFolio{S4}{205}the limits of human faculties as they have shown themselves up to the present, and that, in my judgment, can belong only to the supreme intelligence.

\emph{Postscript.}---Allow me to add a small observation that seems to me to give a sufficient \emph{a priori} reason for the ambiguous sign of the term \(\surd(I . I')\) in the formula given for a nivellant (that is, the determinant of a nivellateur) of the second order.

Since the determinants of a nivellateur and its \emph{conjugate} are \emph{identical} in algebraic sign as well as in magnitude, it is not in that direction that we can look for the source of the ambiguity.

But if, confining ourselves to the corresponding matrices of a nivellateur \emph{of the same kind}, that is, to the right or to the left of the symbol \((\quad)\), we interchange in each of these matrices the first entry with the fourth and the second with the third, it is easy to see that the nivellant and, at the same time, both \emph{associated quantics} remain absolutely unchanged. But if we perform either of these substitutions separately, then, while the two associated quantics remain constant, the nivellant (when its nivellateur has more than three couples) will change in value (and for either substitution the change will be the \emph{same}), so that for the four positions we can assign simultaneously to the elements of the matrices of the same kind without changing the associated quantics in any way, the nivellant will have two distinct values. That, it seems to me, is a sufficient explanation and the real source of the ambiguity in question.

There is hardly any need to point out that we can make 4 other such arrangements simultaneously in the matrices on either side of the symbol \((\quad)\), arrangements that will give rise to nivellants identical in value with the two I have mentioned (that is, two taking one value and two the other), and for which the two associated quantics will undergo no change except in algebraic sign.

By combining the 24 like arrangements of the matrices on one side of a given nivellateur with the 24 on the other, we get a system of 576 correlative nivellateurs whose determinants take only 3 pairs of values; moreover, the two values of any one of these pairs will be the roots of a quadratic equation whose coefficients will be rational integral contrariants of one of the three pairs of quadratic forms. But the three equations will \emph{certainly} have the same discriminant when the nivellateurs of the system are made up of four couples of matrices, and \emph{probably} whatever the number of these couples. When this number is less than 4, the discriminant becomes zero for all three quadratics.

\UnitStart{30}{PAPER 30}{30. On the Trinomial Linear Equation in Matrices of Any Order}
\NFolio{S4}{206}\PaperTitle{On the Trinomial Linear Equation in Matrices of Any Order}
\SourceLine{\emph{Comptes Rendus}, \textsc{xcix}. (1884), pp. 527--529.}
To solve the trinomial equation \(pxp' + qxq' + r = 0\) (where all the letters denote matrices of the same order \(\omega\)) in its symmetrical form, we need to know the identical equation of a nivellateur of that order with two couples of matrices, which is virtually equivalent to knowing the determinant of a nivellateur with three such couples. But without resorting to that general method, there is, as we shall see, a shorter and more direct way to solve the equation and express \(x\) in the essentially proper form of a reduced fraction, if we agree to give up the requirement that the numerator be symmetrical.

To this end we may multiply the equation, as we please, either by \(q^{-1}(\quad)p'^{-1}\) or by \(p^{-1}(\quad)q'^{-1}\). Let us choose the first of these two multipliers and write \(q^{-1}p = \phi\), \(q'p'^{-1} = -\psi\), \(-q^{-1}rp'^{-1} = \mu\); then we get the equation \(\phi x - x\psi = \mu\) (but already with a breach of symmetry, because we have chosen one of two like things). Multiplying this equation by the nivellateur \(\phi^i(\quad) + \phi^{i-1}(\quad)\psi + \phi^{i-2}(\quad)\psi^2 + \ldots + (\quad)\psi^i\) (say \(U_i\)) and writing \(U_i\mu = \mu_{i+1}\), we get the sequence of equations
\[\phi x - x\psi = \mu, \quad \phi^2x - x\psi^2 = \mu_2, \quad \phi^3x - x\psi^3 = \mu_3, \ldots, \quad \phi^\omega x - x\psi^\omega = \mu_\omega.\]

Let \(B_0\), \(B_1\), \(\ldots\), \(B_\omega\) and \(C_0\), \(C_1\), \(\ldots\), \(C_\omega\) be the coefficients of the two forms associated with the two systems \(p\), \(q\) and \(p'\), \(q'\), respectively; then, by a general theorem on matrices\Fn{Thus, for example, if \(p\), \(q\) are quaternions, we have
\[Tp^2(p^{-1}q)^2 - 2S(VpVq)(p^{-1}q) + Tq^2 = 0.\]
}, we have
\[C_\omega\psi^\omega + C_{\omega-1}\psi^{\omega-1} + \ldots + C_0 = 0, \quad B_0 - B_1\phi + \ldots + (-)^\omega B_\omega\phi^\omega = 0.\]

With the help of these two equations and the preceding sequence, we can deduce an equation of either of the two forms \(Mx = N\) or \(xM = N\). Let us choose the first (which brings about another breach of symmetry).

We have \((C_\omega\phi^\omega + C_{\omega-1}\phi^{\omega-1} + \ldots + C_1\phi + C_0)x = C_\omega\mu_\omega + C_{\omega-1}\mu_{\omega-1} + \ldots + C_1\mu\). Now, by ordinary elimination theory, we can find \(\vartheta\) and \(H\), two functions each of degree \((\omega - 1)\) in \(\phi\) (treated as an ordinary quantity), such that
\[\vartheta[B_0 - B_1\phi + \ldots + (-)^\omega B_\omega\phi^\omega] + H(C_\omega\phi^\omega + C_{\omega-1}\phi^{\omega-1} + \ldots + C_0)\]
\NFolio{S4}{207}is equal to \(R\), the counter-resultant of the two forms associated with \((p, q)\) and \((p', q')\)\Fn{That is, the \emph{resultant} of the functions multiplied by \(\vartheta\) and \(H\) above.}, respectively, and we have
\[x = \frac{C_1H\mu + C_2H\mu_2 + \ldots + C_\omega H\mu_\omega}{R},\]
so that \(x\) is determined.

If \(\mu\) is zero, then for \(x\) not to be zero \(R\) must vanish, as we already found in a previous Note. In general, if \(R\) (the counter-resultant of the two forms associated with \(p\), \(q\) and \(p'\), \(q'\) in the equation \(pxp' + qxq' + r = 0\)) vanishes, the equation cannot admit a solution that is both actual and determinate. Without further conditions, the solution will become \emph{ideal}; with suitable conditions, it may become \emph{actual} again, but will contain (depending on the circumstances) one or more arbitrary constants.

Hamilton, in his \emph{Lectures}, considered the trinomial equation for quaternions, but he did not carry the solution, that is, the value of the unknown, to its final form, in which the denominator must be a scalar (I say \emph{must}), because here, as in all equations in matrices, it is the vanishing of the denominator of the unknown, suitably expressed, that is the \emph{criterion} for distinguishing the case in which the solution is actual and determinate from those in which it becomes either ideal or indeterminate.

Combining the result obtained here with that of our previous Note, we see that we now have the full solution of the equation \(Nx = \Gamma\) in both cases: when the nivellateur \(N\) is of order 2 and any extent, or of extent 2 and any order.

\emph{Remark.}---It may be objected that the numerator of the expression found for \(x\) in the trinomial equation contains combinations of \(q^{-1}p\), \(q'p'^{-1}\), \(q^{-1}rp'^{-1}\), and that consequently \(x\) might become ideal when the determinant of \(p'\) or of \(q\) vanishes without the counter-resultant \(R\) vanishing. To answer this objection, let \(D'\), \(\Delta\) be the determinants of \(p'\) and \(q\); then, using the identical equations of \(p'\) and \(q\), we can replace their inverses by rational functions of the two matrices divided by \(D'\) and \(\Delta\), respectively. The numerator of \(x\) will then be a quantity that cannot become infinite, while its denominator will be \(R\) multiplied by powers of \(D'\) and \(\Delta\); but since we can represent \(x\) just as well by another fraction whose numerator likewise cannot become infinite and whose denominator will be \(R\) multiplied by powers of \(D\) and \(\Delta'\) (the determinants of \(p\) and \(q'\)), it is obvious that both fractions must admit simplification and that in their reduced forms the denominator will be simply \(R\), so that this counter-resultant is the only criterion for distinguishing the actual and determinate case from the ideal or indeterminate case.

\UnitStart{31}{PAPER 31}{31. Lectures on the Principles of Universal Algebra}
\NFolio{S4}{208}\PaperTitle{Lectures on the Principles of Universal Algebra}
\SourceLine{\emph{American Journal of Mathematics}, \textsc{vi}. (1884), pp. 270--286.}
\Head{LECTURE I.}
\Head{\textsc{Preliminary Conceptions and Definitions.}}
\Head{\emph{Apotheosis of Algebraical Quantity.}}
\textsc{A matrix} of a quadrate form historically takes its rise in the notion of a linear substitution performed upon a system of variables or carriers; regarded apart from the determinant which it may be and at one time was almost exclusively used to represent, it becomes an empty \emph{schema} of operation, but in conformity with Hegel's principle that the Negative is the course through which thought arrives at another and a fuller positive, only for a moment loses the attribute of quantity to emerge again as quantity, if it be allowed that that term is properly applied to whatever is the subject of functional operation, of a higher and unthought of kind, and so to say, in a glorified shape,---as an organism composed of discrete parts, but having an essential and undivisible unity as a whole of its own. \emph{Naturam expellas furcâ, tamen usque recurret}\Fn{\emph{Chassez le naturel, il revient au galop}, a familiar quotation which I thought was from Boileau, but my friend Prof. Rabillon informs me is from a comedy of Destouches (born in 1680, died 1754).}. The conception of multiple quantity thus rises upon the field of vision.

At first undifferentiated from their content, matrices came to be regarded as susceptible of being multiplied together; the word multiplication, strictly applicable at that stage of evolution to the content alone, getting transferred by a fortunate confusion of language to the schema, and superseding, to some extent, the use of the more appropriate word composition applied to the reiteration of substitution in the Theory of Numbers. Thus there came into view a process of multiplication which the mind, almost at a glance, is able to recognize must be subject to the associative law of ordinary \NFolio{S4}{209}multiplication, although not so to the commutative law; but the full significance of this fact lay hidden until the subject-matter of such operations had dropped its provisional mantle, its aspect as a mere schema, and stood revealed as \emph{bona-fide} multiple quantity subject to all the affections and lending itself to all the operations of ordinary numerical quantity. This revolution was effected by a forcible injection into the subject of the concept of addition, that is, by choosing to regard matrices as susceptible of being added to one another; a notion, as it seems to me, quite foreign to the idea of substitution, the \emph{nidus} in which that of multiple quantity was laid, hatched and reared. This step was, as far as I know, first made by Cayley in his Memoir on Matrices, in the \emph{Phil. Trans.} 1858, wherein he may be said to have laid the foundation-stone of the science of multiple quantity. That memoir indeed (it seems to me) may with truth be affirmed to have ushered in the reign of Algebra the 2nd; just as Algebra the 1st, in its character, not as mere art or mystery, but as a science and philosophy, took its rise in Harriot's \emph{Artis Analyticae Praxis}, published in 1631, ten years after his death, and exactly 250 years before I gave the first course of lectures ever delivered on Multinomial Quantity, in 1881, at the Johns Hopkins University. Much as I owe in the way of fruitful suggestion to Cayley's immortal memoir, the idea of subjecting matrices to the additive process and of their consequent amenability to the laws of functional operation was not taken from it, but occurred to me independently before I had seen the memoir or was acquainted with its contents; and indeed forced itself upon my attention as a means of giving simplicity and generality to my formula for the powers or roots of matrices, published in the \emph{Comptes Rendus} of the Institute for 1882 (Vol. \textsc{xciv}. pp. 55, 396). My memoir on Tchebycheff's method concerning the totality of prime numbers within certain limits, was the indirect cause of turning my attention to the subject, as (through the systems of difference-equations therein employed to contract Tchebycheff's limits) I was led to the discovery of the properties of the latent roots of matrices, and had made considerable progress in developing the theory of matrices considered as quantities, when on writing to Prof. Cayley upon the subject he referred me to the memoir in question: all this only proves how far the discovery of the quantitative nature of matrices is removed from being artificial or factitious, but, on the contrary, was bound to be evolved, in the fulness of time, as a necessary sequel to previously acquired cognitions.

Already in Quaternions (which, as will presently be seen, are but the simplest order of matrices viewed under a particular aspect) the example had been given of Algebra released from the yoke of the commutative principle of multiplication---an emancipation somewhat akin to Lobatchewsky's of Geometry from Euclid's noted empirical axiom; and later on, \NFolio{S4}{210}the Peirces, father and son (but subsequently to 1858) had prefigured the universalization of Hamilton's theory, and had emitted an opinion to the effect that probably all systems of algebraical symbols subject to the associative law of multiplication would be eventually found to be identical with linear transformations of schemata susceptible of matricular representation.

That such must be the case it would be rash to assert; but it is very difficult to conceive how the contrary can be true, or where to seek, outside of the concept of substitution, for matter affording pabulum to the principle of free consociation of successive actions or operations.

\Head{\emph{Multiplication of Matrices.}}
A matrix written in the usual form may be regarded as made up of parallels of latitude and of longitude, so that to every term in one matrix corresponds a term of the same latitude and longitude in any other of the same order.

Every matrix possesses a principal axis, namely, the diagonal drawn from the intersection of the first two parallels to the intersection of the last two of latitude and longitude; and by a symmetrical matrix is always to be understood one in which the principal diagonal is the axis of symmetry. If there were ever occasion to consider a symmetrical matrix in which this coincidence does not exist, it might be called improperly symmetrical. This designation might and probably ought to be extended to matrices symmetrical, not merely in regard to the second visible diagonal, but to all the \((\omega - 1)\) rational diagonals of a matrix of the order \(\omega\), a rational diagonal being understood to mean any line straight or broken, drawn through \(\omega\) elements, of which no two have the same latitude or longitude.

The composition of substitutions directly leads to the following rule for the multiplication of matrices. If \(m\), \(n\), be matrices corresponding to substitutions in which \(m\) is the antecedent or passive, and \(n\) the consequent or active, their product may be denoted by \(mn\) (that is, \(m\) multiplied by \(n\)), and then any term in the product of the two matrices will be equal to its parallel of latitude taken in the antecedent or passive and multiplied by its parallel of longitude taken in the consequent or active matrix. Cauchy has taught us what is to be understood by the product of one rectangular array or matrix by another of the same length and breadth, and we have only to consider the case of rectangles degenerating each to a single line and column respectively, to understand what is meant by the product of the multiplication of the two parallels spoken of above. It may, however, be sometimes convenient to speak of the \emph{disjunctive product} of two sets of the same number of elements, meaning by this the sum of the products of each element in the \NFolio{S4}{211}one by the corresponding element in the other. Thus \((\lambda l)mn\) denoting the term in \(mn\) of latitude \(\lambda\) and longitude \(l\), we have the equation
\[(\lambda l)mn = \lambda m \times ln,\]
where, of course, \(\lambda m\) means the \(\lambda\)th parallel of latitude, and \(ln\) the \(l\)th parallel of longitude, in \(m\) and \(n\) respectively. This notation may be extended so as to express the value of any minor determinant of \(mn\); such minor may obviously be denoted by
\[\begin{matrix} \lambda_1l_1, & \lambda_1l_2, & \ldots & \lambda_1l_i, \\ \lambda_2l_1, & \lambda_2l_2, & \ldots & \lambda_2l_i, \\ \hdotsfor{4} \\ \hdotsfor{4} \\ \lambda_il_1, & \lambda_il_2, & \ldots & \lambda_il_i, \end{matrix}\]
and its value will be the product of the two rectangles (in Cauchy's sense) formed respectively by the \(\lambda_1\), \(\lambda_2\), \(\ldots\) \(\lambda_i\) parallels of latitude in \(m\), and the \(l_1\), \(l_2\), \(\ldots\) \(l_i\) parallels of longitude in \(n\).

Any other definition of multiplication of matrices, such as the rule for multiplying lines by lines, or columns by columns, sins against good method, as being incompatible with the law of consociation, and ought to be inexorably banished from the text-books of the future. It is almost unnecessary to add that by a \(p\)th power of a matrix \(m\) is to be understood the result of multiplying \(p\) \(m\)'s together; and by the \(q\)th root of \(m\), a matrix which multiplied by itself \(q\) times produces \(m\): hence we can attach a clear idea to any positive integral or fractional power. The complete extension of the ordinary theory of surds to multinomial quantity will appear a little further on. But it is well at this point to draw attention to the fact that at all events, if \(M\), \(M'\) are positive integer powers of the same matrix \(m\), the factors \(M\), \(M'\) are convertible, that is, \(MM' = M'M\), this commutative law being an immediate consequence (too obvious to insist upon) of the associative law of multiplication.

\Head{\emph{On Zero and Nullity.}}
The absolute zero for matrices of any order is the matrix all of whose elements are zero. It possesses so far as regards multiplication (and as will presently be evident as regards addition also) the distinguishing property of the ordinary zero, namely, that when entering into composition with any other matrix, either actively or passively, the product of such composition is itself over again; so that it may be said to absorb into itself any foreign matrix (of its own order) with which it is combined. This is the highest degree of nullity which any matrix can possess, and (regarded as an integer) will be called \(\omega\), the order of the matrix. On the other hand, if the matrix has finite content, its nullity will be regarded as zero. Between these two \NFolio{S4}{212}limits the nullity may have any integer value; thus, if its content, that is, its determinant, vanishes without any other special relation existing between its elements, the nullity will be called 1; if all the first minors vanish, 2; and, in general and more precisely, if all the minors of order \(\omega - i + 1\) vanish, but the minors of order \(\omega - i\) do not all vanish, the nullity will be said to be \(i\): as an example, if the elements are not all zero, but every minor of the second order vanishes, the nullity is \(\omega - 1\).

In general, a substitution impressed on a set of variables may be reversed, and the problem of reversal is perfectly determinate; but when the matrix---the schema of the substitution---is affected with any degree of nullity, such reversal becomes indeterminate. Hence the use of the word indeterminate employed by Cayley to characterize matrices affected with any degree of nullity, in which he has been followed by Clifford, who goes a step further in distinguishing the several degrees of indeterminateness from one another.

\Head{\emph{On Addition and Monomial Multiplication of Matrices.}}
The sum of two matrices of like order is the matrix of which each element is the sum of the elements of the same latitude and longitude as its own in the component matrices; thus, as stated by anticipation in what precedes, the addition of a zero matrix to any matrix of like order leaves the latter entirely unchanged.

Addition of matrices obviously will be subject to the same two associative and commutative laws as the addition of monomial quantities. This seems to me a sufficient ground for declining to accept \emph{associative} as the distinguishing name of the algebra of multinomial quantity; for the emphasis thereby laid on association would seem to imply the entire absence of the commutative principle from the theory, whereas, although not having a place in multinomial multiplication, it flourishes in full vigour in the not less important, and, so to say, collateral process of multinomial addition. If \(k\) is any positive integer, the addition of the same matrix taken \(k\) times obviously leads to a matrix of which each element is \(k\) times the corresponding element of the given one; and if \(p\) times one matrix is \(q\) times another, the elements of the first are obviously \(\frac{q}{p}\) into the corresponding ones of the other: hence, if \(k\) is any positive monomial quantity, \(k\) times a given matrix, by a legitimate use of language, should and will be taken to mean the matrix obtained by multiplying each element in the given one by \(k\). And as the negative of a given matrix ought to mean the matrix which added to the given one should produce the zero-matrix previously defined, the meaning of multiplying a matrix by \(k\) may be extended, with the certainty of leading to no contradiction, to the case of any commensurable value of \(k\) positive or negative, and consequently, by the usual and \NFolio{S4}{213}valid course of inference, to the case of \(k\) being any monomial symbol whatever, whether possessing arithmetical content or not.

\Head{\emph{On the Multinomial Unit and Scalar Matrix.}}
On subjecting a matrix of any order \(\omega\) to a resolution similar to that by which one of the second order may be resolved into a scalar and a vector, it will be shown hereafter that the \(\omega^2\) components separate into a group of \(\omega^2 - 1\) terms analogous to the vector and to a single term analogous to the scalar of a quaternion. This outstanding single term is of an invariable form, namely, its principal diagonal consists of elements having the same value, which may be called its parameter, and all the other elements are zeros.

A matrix of such form I shall call a scalar. When the parameter is unity it may be termed a multinomial unity and denoted by \(\overset{\omega}{\Upsilon}\)\Fn{Perhaps more advantageously by \(1_\omega\). I shall hold myself at liberty in what follows to use whichever of these two notations may appear most convenient in any case as it arises.}, or in place of \(\omega\) we may write \(\omega\) dots over \(\Upsilon\), or for greater simplicity when desirable write simply \(\Upsilon\). Any scalar, by virtue of what precedes, is a mere monomial multiplier of some such \(\Upsilon\).

Let \(k\Upsilon\) be any scalar of order \(\omega\). It will readily be seen, by applying the laws of multiplication and addition previously laid down, that
\[\phi(k\Upsilon) = \phi(k) . \Upsilon, \text{ and that } k\Upsilon . m = m . k\Upsilon = km.\]

Thus a scalar possesses all the essential properties of a monomial quantity, and a multinomial unity of ordinary unity; in particular, the faculty of being absorbed in any other coordinate matrix with which it comes in contact. A scalar whose parameter vanishes of course becomes a zero-matrix.

The properties stated of a scalar \(k\Upsilon\) serve to show that in all operations into which it enters the \(\Upsilon\) may be dropped, and supplied or understood to be supplied at the end of the operations when needed to give homogeneity to an expression. Thus, for example,
\[(m + h\Upsilon)(m + k\Upsilon) = m^2 + (h + k)\Upsilon m + hk\Upsilon^2 = m^2 + (h + k)m + hk\Upsilon;\]
but this result may be obtained by the multiplication of \((m + h)(m + k)\), and supplying \(\Upsilon\) (or imagining it to be supplied) to the final term in order to preserve the homogeneity of the form. In like manner, \(0_\omega\) or \(0\) with \(\omega\) points over it may be used to denote the absolute zero of the order \(\omega\); but it will be more convenient to use the ordinary \(0\), having only recourse to the additional notation when thought necessary or desirable in order to make obvious the homogeneity of the terms in any equation or expression. Thus, for example, such an expression as \(m^2 + 2bm + d = 0\), where \(m\) is a matrix, say of the 2nd \NFolio{S4}{214}order, and \(b\) and \(d\) monomials, set out in full would read \(m^2 + 2bm + d\ddot{\Upsilon} = \ddot{0}\), meaning \(m . m + 2bm + \begin{matrix} d & 0 \\ 0 & d \end{matrix} = \begin{matrix} 0 & 0 \\ 0 & 0 \end{matrix}\).

\Head{\emph{On the Inverse and Negative Powers of a Matrix.}}
The inverse of a matrix, denoted by \(m^{-1}\), means the matrix which multiplied by \(m\) on either side produces multinomial unity. It is a matter of demonstration that when a matrix is non-vacuous (that is, has a finite content or determinant appertaining to it), an inverse to it fulfilling this \emph{double} condition can always be found, and that if the product of \(mn\) is unity, so also must be that of \(nm\).

It is a well-known fact, proved in the ordinary theory of determinants, that if every element in the first of two matrices is the logarithmic differential derivative, in respect to its correspondent in the second, of the content of that second, so conversely, every element of the second is the logarithmic derivative, in respect to its correspondent in the first, of the content of the first.

But two such matrices multiplied together in either sense would not give for their product multinomial unity; to obtain this product either matrix must be multiplied indifferently into or by the \emph{transverse} of the other (meaning by the transverse of a matrix, the new matrix obtained by rotating the original one through \(180^\circ\) about its principal diagonal). In other words, if \(m\) be a given matrix and \(n\) be obtained from it by substituting for each element the logarithmic derivatives of its content in respect to its opposite, then \(mn = \overset{\omega}{\Upsilon}\) and \(nm = \overset{\omega}{\Upsilon}\), where \(\omega\) means (as will always be the case throughout these lectures) the order of the matrices concerned. The \(n\) which satisfies these two equations (and it cannot satisfy the one without satisfying the other) will be called the inverse of \(m\) and be denoted by \(m^{-1}\).

For brevity and suggestiveness it will be advantageous to write in general \(1\) for \(\overset{\omega}{\Upsilon}\) as we write \(0\) for \(0_\omega\), so that \(mn = 1\) will imply \(nm = 1 = mn\) and \(n = m^{-1}\).

We may define in general (as in monomial algebra) \(m^{-i}\) to mean the inverse of \(m^i\), that is, \((m^i)^{-1}\). We shall then have \((m^{-1})^i = m^{-i}\), for \(mn . mn = 1\) implies \(m . mn . n = mn = 1\) or \(m^2n^2 = 1\). Hence \(n^2 = m^{-2}\), that is, \((m^{-1})^2 = m^{-2}\). Also since \(m^2n^2 = 1\), \(m^3n^3 = mn = 1\) or \(n^3 = m^{-3}\), that is, \((m^{-1})^3 = m^{-3}\), and so in general for all positive integer values of \(i\), \((m^{-1})^i = m^{-i}\). And, as in monomial algebra, it may now be proved and taken as proved that, for all real values of \(i\) and \(j\), whether positive or negative, \(m^i . m^j = m^{i+j}\), and the same relation may be assumed to continue when \(i\), \(j\) become general quantities. The elements in the inverse to any matrix \(m\) all involving the reciprocal of the \NFolio{S4}{215}determinant to \(m\), if \(D\) be the content of \(m\) we may write \(m^{-1} = \frac{1}{D}\mu\), where \(\mu\) is a matrix all of whose elements are always finite. Hence we come to the important conclusion that for vacuous matrices inverses only exist in idea and are incapable of being realized so as to have an actual existence. In the sequel it will be shown that the inverse is only a single instance of an infinite class of matrices which exist ideally as functions of actual matrices, but are incapable of realization.

Suppose now that \(M\), \(N\) are any two matrices such that \(MN = 0\) or that \(NM = 0\); multiplying each side of the equation by \(M^{-1}\) if such expression has an actual existence (that is, if \(M\) is non-vacuous), we obtain, from the known properties of zero, \(N = 0\), but if \(M\) is vacuous no such conclusion can be drawn. So further if \(m^i = 0\) (\(i\) being any positive integer), it will be seen under the third law of motion that \(m\) is necessarily vacuous. Hence from this equation it cannot be inferred that any lower power than the \(i\)th of \(m\) is necessarily zero.

\Head{\emph{On the Latent Roots and Different Degrees of Vacuity of Matrices.}}
If \(m\) be any matrix, the augmented matrix \(m - \lambda\Upsilon\) or \(m - \lambda . 1_\omega\) or \(m - \lambda\) will be found simply by subtracting \(\lambda\) from each element in the principal diagonal of \(m\). The content of this matrix or the same multiplied by \(-1\) or any other constant, I term the latent function to \(m\), which will be an algebraical function of the degree \(\omega\) in \(\lambda\) (which may be termed the latent variable or carrier); and the \(\omega\) roots of this function (that is, the \(\omega\) values of the carrier which annihilate the latent function) I call the latent roots of the unaugmented matrix \(m\). It is obvious from this definition that if \(\lambda_1\) be any latent root of \(m\), the content of \(m - \lambda_1\) will vanish, that is, \(m - \lambda_1\) will be vacuous, and conversely that if \(m - \lambda_1\) is vacuous, \(\lambda_1\) must be one of the latent roots to \(m\). Thus if \(m\) is vacuous, one of the latent roots must be zero; if only one of them is zero I call \(m\) simply vacuous and say that its vacuity is 1: thus zero vacuity and simple vacuity mean the same thing as zero nullity and simple nullity respectively. More generally if any number \(i\), but not \(i + 1\), of the latent roots of \(m\) are all of them zero, \(m\) will be said to have the vacuity \(i\).

By a principal minor determinant to any matrix I mean any minor determinant whose matrix is divided by the principal diagonal into two triangles. It will then easily be seen that if \(s_i\) means in general the sum of the principal \(i\)th minors to \(m\), and \(s_0\) means the complete determinant, the assertion of \(m\) having the vacuity \(i\) is exactly coextensive with the assertion that
\[s_0 = 0, \quad s_1 = 0, \quad s_2 = 0, \ldots s_{i-1} = 0.\]
If the nullity of \(m\) is \(i\), \emph{every \(q\)}th minor of \(m\) is zero when \(q < i\). Hence the vacuity cannot fall short of the nullity, but the converse is not true. \NFolio{S4}{216}A matrix may not\Sic{232} have any vacuity up to \(\omega\) inclusive without the nullity being greater than 1. It will hereafter be shown, under the 2nd law of motion, that if \(\lambda_1\), \(\lambda_2\), \(\ldots\) \(\lambda_\omega\) are the \(\omega\) latent roots of \(m\), then
\[(m - \lambda_1)(m - \lambda_2) \ldots (m - \lambda_\omega) = 0 \text{ or say } M = 0.\]
But it will be interesting even at this early stage to show that a theorem closely approaching this may be deduced from the distinction drawn between vacuous and non-vacuous matrices as regards their possession of real inverses.

I propose to prove instantaneously by this means that at all events \(M^{\omega-1} = 0\). It is obvious from any single instance of multiplication that \(mn\) and \(nm\) are not in general coincident. But if \(n\) could be expressed as a linear function of powers of \(m\) (including \(m^0\) or \(1_\omega\) among such powers), \(mn\) and \(nm\) must be coincident. If now we take the \(\omega^2\) matrices
\[1, m, m^2, \ldots m^{\omega^2-1},\]
\(n\) at first blush one would say ought to be expressible as a linear function of these \(\omega^2\) quantities determinable by means of the solution of \(\omega^2\) linear equations, and can only escape being so expressible in consequence of the fact that these \(\omega^2\) powers of \(m\) are linearly related. Hence we must have an identical equation of the form
\[Am^{\omega^2-1} + Bm^{\omega^2-2} + Cm^{\omega^2-3} \ldots + Gm + H = 0_\omega \text{ or say } Fm = 0.\]
If now \(Fm\) were supposed to contain any factor other than
\[m - \lambda_1, m - \lambda_2, \ldots m - \lambda_\omega,\]
such factors being non-vacuous may be expelled from \(Fm\); consequently the equation in question must be of the form
\[(m - \lambda_1)^{\alpha_1}(m - \lambda_2)^{\alpha_2}\Sic{233}(m - \lambda_\omega)^{\alpha\omega}\Sic{234} = 0,\]
and as the coefficients of the equation in \(m\) are necessarily rational we must have \(\alpha_1 = \alpha_2\), \(\ldots\), \(\alpha_\omega = \alpha\). Hence \(\omega\alpha = \alpha_1 + \alpha_2 + \ldots \alpha_\omega < \omega^2\), and consequently \(\alpha < \omega\).

Hence, at all events (since \(M^{\omega-1-\theta} = 0\) on multiplication by \(M^\theta\) gives \(M^{\omega-1} = 0\)),
\[\{(m - \lambda_1)(m - \lambda_2) \ldots (m - \lambda_\omega)\}^{\omega-1} = M^{\omega-1} = 0. \quad \text{\textsc{q.e.d.}}\]

\Head{LECTURE II.}
\Head{\emph{On Reduction.}}
It follows from what has been already shown in Lecture I, when \(m\) is a matrix of the second order (\(\omega - 1\) being here unity) that \((m - \lambda_1)(m - \lambda_2) = 0\). Understanding by \(m\) the matrix \(\begin{matrix} t_1,\penalty300  & \tau_1,\penalty300  \\ t_2,\penalty300  & \tau_2,\penalty300  \end{matrix}\) the latent equation to \(m\) is
\[\begin{vmatrix} t_1 - \lambda, & \tau_1 \\ t_2, & \tau_2 - \lambda \end{vmatrix} = 0,\] \NFolio{S4}{217}that is,
\[\lambda^2 - (t_1 + \tau_2)\lambda + (t_1\tau_2 - t_2\tau_1) = 0,\]
so that
\[m^2 - (t_1 + \tau_2)m + (t_1\tau_2 - t_2\tau_1) = 0,\]
or, using the literation applied to the parametric triangle,
\[m^2 - 2bm + d = 0; \tag{1}\]
for since the content of \(x + ym + zn\) is supposed to be
\[x^2 + 2bxy + 2cxz + dy^2 + 2eyz + fz^2,\]
that of \(-\lambda + m\) will be found by making \(z = 0\), \(x = -\lambda\), \(y = 1\). The variation of equation (1) obtained by taking \(\epsilon n\) for the increment of \(m\) (remembering that the variation of \(m^2\) is \((m + \epsilon n)(m + \epsilon n) - m^2\), that is, \(\epsilon(mn + nm)\)) gives rise to the identical equation
\[mn + nm - 2bn - 2cm + 2e = 0, \tag{2}\]
and the variation of this again gives
\[n^2 + n^2 - 2cn - 2cn + 2f = 0,\]
or \(n^2 - 2cn + f = 0\), as of course will be obtained immediately from (1) by substituting \(n\), \(c\), \(f\) in place of \(m\), \(b\), \(d\).

The parameters \(c\), \(f\), if \(n\) represents \(\begin{matrix} u_1 & \upsilon_1 \\ u_2 & \upsilon_2 \end{matrix}\) are the sum of the principal diagonal elements and the content of \(u\Sic{235}\), just as \(b\), \(d\) are such sum and content in respect to \(m\).

The parameter \(e\) (the connective to \(d\) and \(f\)) or rather its double \(2e\) is obviously the emanant of \(d\) in respect to the operator
\[u_1\delta_{t_1} + u_2\delta_{t_2} + \upsilon_1\delta_{\tau_1} + \upsilon_2\delta_{\tau_2},\]
or, if we please, of \(f\) in respect to the inverse operator
\[t_1\delta_{u_1} + t_2\delta_{u_2} + \tau_1\delta_{\upsilon_1} + \tau_2\delta_{\upsilon_2},\]
that is,
\[t_1\upsilon_2 + u_1\tau_2 - t_2\upsilon_1 - u_2\tau_1.\]

With the aid of the \emph{catena} of equations in \(m\), in \(m\) and \(n\), and in \(n\), any combination of functions of \(m\) and \(n\) may be reduced to the standard form
\[Amn + Bm + Cn + D.\]

For, in the first place,
\[\phi m = P(m^2 - 2bm + d) + rm + s = rm + s,\]
and similarly
\[\psi n = \rho n + \sigma.\]
Hence the most general combination referred to is expressible as the product of alternating linear functions of \(m\) and \(n\), and may therefore be reduced to a sum of terms of which each is a product of alternate powers of \(m\) and of \(n\), each of which powers may again be reduced to the form of linear functions, and this process admits of being continually repeated.

Suppose then, at any stage of it, that the greatest number of occurrences of linear functions of \(m\) and \(n\) in the aggregate of terms is \(i\); then at the \NFolio{S4}{218}next stage of the process the new aggregate will consist of monomial multipliers of one or more \emph{simple} successions of \(m\) and \(n\), and of terms in which the number of alternating linear functions never exceeds \(i - 1\); hence, eventually we must arrive at a stage when the aggregate will be reduced to a sum of monomial multipliers of simple successions of \(m\) and \(n\), every such succession being of the form
\[(mn)^q \text{ or } m^{-1}(mn)^q \text{ or } (mn)^qn^{-1} \text{ or } m^{-1}(mn)^qn^{-1}.\]
But
\[\begin{aligned} (mn)^2 &= m . nm . n = -m(mn - 2bn - 2cm + 2e)n \\ &= -m^2n^2 + 2bmn^2 + 2cm^2n - 2emn \\ &= -(2bm - d)(2cn - f) + 2bm(2cn - f) + 2c(2bm - d)n - 2emn \\ &= -(2e - 4bc)mn - df. \end{aligned}\]
Hence
\[(mn)^2 + 2(e - 2bc)mn + df = 0.\]
Hence
\[(mn)^q = P\{(mn)^2 + 2(e - 2bc)mn + df\} + Amn + B = Amn + B,\]
where \(A\) and \(B\) are known functions of \((e - 2bc)\) and \(f\Sic{236}\); and therefore
\[m^{-1}(mn)^q = An + Bm^{-1} = An - \frac{B}{d}m + \frac{2Bb}{d}.\]
Similarly
\[(mn)^qn^{-1} = Am - \frac{B}{f}n + \frac{2Bc}{f},\]
and
\[m^{-1}(mn)^qn^{-1} = A + B(mn)^{-1} = -\frac{B}{df}mn + \left(A - B\frac{2e - 4bc}{df}\right).\]
And this being true (\emph{mutatis mutandis}) for all values\Sic{237} \(q\), it follows that the function expressed by any succession of products of functions of \(m\) and \(n\) is reducible to the form of a linear expression in \(m\), \(n\), \(mn\), in which the 4 monomial coefficients are known or determinable functions of the parameters to the corpus \(m\), \(n\).

The latent function to any such linear expression, say
\[Amn + Bm + Cn + D,\]
may be found in the same way as the latent function to \(mn\) has been found, namely, as follows:
\[\begin{aligned} &(Amn + Bm + Cn + D)^2 = A^2(mn)^2 + AB(mnm + mmn) + AC(mnn + nmn) \\ &\quad + 2ADmn + B^2m^2 + BC(mn + nm) + C^2n^2 + 2BDm + 2CDn + D^2 \\ &\quad = A^2(-2e + 4bc)mn - A^2df + ABm(2bn + 2cm - 2e) \\ &\quad + AC(2bn + 2cm - 2e)n + 2ADmn + B^2m^2 + BC(2bn + 2cm - 2e) + C^2n^2 \\ &\quad + 2BDm + 2CDn + D^2. \end{aligned}\]
Let
\[(Amn + Bm + Cn + D)^2 - 2P(Amn + Bm + Cn + D) + Q = 0\]
be the identical equation to \(Amn + Bm + Cn + D\).

The coefficient of \(mn\) in the development of the first term being
\[(4bc - 2e)A^2 + 2bAB + 2cAC + 2AD,\] \NFolio{S4}{219}and \(m^2\), \(n^2\) being reducible to linear functions of \(m\), \(n\) respectively, it follows that
\[P = A(2bc - e) + Bb + Cc + D.\]

To find \(Q\) it is only needful to fasten the attention upon the constant terms in the before named development reduced to the standard form. These will be
\[-A^2df - 2ABcd - 2ACbf - B^2d - 2BCe - C^2f + D^2, \text{ say } K,\]
and the constant part in \(-2P(Amn + Bm + Cn + D)\) being \(-2DP\), it follows that
\[\begin{aligned} Q &= 2AD(2bc - e) + 2BDb + 2CDc + D^2 - K \\ &= A^2df + 2ABcd + 2ACbf + 2AD(2bc - e) \\ &\quad + B^2d + 2BCe + C^2f + 2BDb + 2CDc, \end{aligned}\]
and consequently the latent function \(\Lambda^2 - 2P\Lambda + Q\), of which the algebraical roots are the latent roots of \(Amn + Bm + Cn + D\), is completely determined. Thus, for example, if the latent function of \(m + n\) is required, making \(A = D = 0\), \(B = C = 1\), its value will be seen to be \(\Lambda^2 - 2(b + c)\Lambda + d + 2e + f = 0\), so that the roots will be \(b + c \pm \surd\{(b + c)^2 - (d + 2e + f)\}\).

\Head{\emph{On Involution.}}
In general, if \(m\) and \(n\) be two given binary matrices, and \(p\) any third matrix, say
\[m = \begin{matrix} t_1 & t_2 \\ t_3 & t_4 \end{matrix}, \quad n = \begin{matrix} \tau_1 & \tau_2 \\ \tau_3 & \tau_4 \end{matrix}, \quad p = \begin{matrix} T_1 & T_2 \\ T_3 & T_4 \end{matrix},\]
\(p\) may be expressed as a linear function of \(\ddot{\Upsilon}\), \(m\), \(n\), \(mn\) or of \(\ddot{\Upsilon}\), \(m\), \(n\), \(nm\). For in order that \(p\) may be expressible under the form \(A + Bm + Cn + Dnm\), observing that
\[nm = \begin{matrix} t_1\tau_1 + t_3\tau_2 & t_2\tau_1 + t_4\tau_2 \\ t_1\tau_3 + t_3\tau_4 & t_2\tau_3 + t_4\tau_4 \end{matrix},\]
and that \(\ddot{\Upsilon} = \begin{matrix} 1 & 0 \\ 0 & 1 \end{matrix}\), it is only necessary to write
\[\begin{aligned} A + Bt_1 + C\tau_1 + D(t_1\tau_1 + t_3\tau_2) &= T_1, \\ Bt_2 + C\tau_2 + D(t_2\tau_1 + t_4\tau_2) &= T_2, \\ Bt_3 + C\tau_3 + D(t_1\tau_3 + t_3\tau_4) &= T_3, \\ D\Sic{238} + Bt_4 + C\tau_4 + D(t_2\tau_3 + t_4\tau_4) &= T_4, \end{aligned}\]
and then \(A\), \(B\), \(C\), \(D\) may be found by the solution of these four linear equations: and this solution must always be capable of being effected unless the determinant
\[\begin{vmatrix} 1, & t_1, & \tau_1, & t_1\tau_1 + t_3\tau_2 \\ 0, & t_2, & \tau_2, & t_2\tau_1 + t_4\tau_2 \\ 0, & t_3, & \tau_3, & t_1\tau_3 + t_3\tau_4 \\ 1, & t_4, & \tau_4, & t_2\tau_3 + t_4\tau_4 \end{vmatrix}\]
vanishes.

\NFolio{S4}{220}When this is the case the matrices \(m\), \(n\), in the order in which they are written, will be said to be in sinistral involution. In like manner, if 1, \(n\), \(m\), \(mn\) are linearly related, \(m\), \(n\) may be said to be in dextral involution. But it is very easy to see from the identical equation (2) that in this case these two involutions are really identical, for, since \(A + Bm + Cn + Dmn = 0\), by subtraction
\[A + Bm + Cn - Dnm + 2Dcm + 2Dbn - 2De = 0,\]
that is,
\[(A - 2eD) + (B + 2cD)m + (C + 2bD)n - Dnm = 0.\]

The above determinant then will be called the involutant to \(m\), \(n\) or \(n\), \(m\), indifferently, for it will be seen, and indeed may be shown, \emph{à priori}, that its value remains absolutely unaltered (not merely to a numerical factor \emph{près}, but in sign and in arithmetical magnitude as well) when the Latin and Greek letters, or which is the same thing, when the matrices \(m\) and \(n\) are interchanged.

\Head{\emph{On the Linearform or Summatory Representation of Matrices, and the Multiplication Table to which it gives rise.}}
This method by which a matrix is robbed as it were of its areal dimensions and represented as a linear sum, first came under my notice incidentally in a communication made some time in the course of the last two years to the Mathematical Society of the Johns Hopkins University, by Mr C. S. Peirce, who, I presume, had been long familiar with its use. Each element of a matrix in this method is regarded as composed of an ordinary quantity and a symbol denoting its place, just as 1883 may be read
\[1\theta + 8h + 8t + 3u,\]
where \(\theta\), \(h\), \(t\), \(u\), mean thousands, hundreds, tens, units, or rather, the places occupied by thousands, hundreds, tens, units, respectively.

Take as an example matrices of the second order, as
\[\begin{matrix} \alpha & \beta \\ \gamma & \delta \end{matrix}\quad \begin{matrix} a & b \\ c & d. \end{matrix}\]

These may be denoted respectively by
\[\alpha\lambda + \beta\mu + \gamma\nu + \delta\pi,\quad a\lambda + b\mu + c\nu + d\pi;\]
their product by
\[(a\alpha + c\beta)\lambda + (b\alpha + d\beta)\mu + (a\gamma + c\delta)\nu + (b\gamma + d\delta)\pi,\]
which therefore must be capable of being made identical with
\[\begin{aligned} & a\alpha\lambda^2 + a\beta\lambda\mu + a\gamma\lambda\nu + a\delta\lambda\pi \\ & + b\alpha\mu\lambda + b\beta\mu^2 + b\gamma\mu\nu + b\delta\mu\pi \\ & + c\alpha\nu\lambda + c\beta\nu\mu + c\gamma\nu^2 + c\delta\nu\pi \\ & + d\alpha\pi\lambda + d\beta\pi\mu + d\gamma\pi\nu + d\delta\pi^2, \end{aligned}\] \NFolio{S4}{221}when a proper system of relations is established between the quadric combinations and the simple powers of \(\lambda\).

The arguments of like coefficients in the two sums being equated together, there result the equations
\[\begin{array}{cccc} \lambda^2 = \lambda, & \lambda\nu = \nu, & \mu\lambda = \mu, & \mu\nu = \pi, \\ \nu\mu = \lambda, & \nu\pi = \nu, & \pi\mu = \mu, & \pi^2 = \pi, \end{array}\]
and again, the arguments to the 8 coefficients in the second sum which are not included among the coefficients of the first, being equated to zero, there result the equations
\[\begin{array}{cccc} \lambda\mu = 0, & \lambda\pi = 0, & \mu^2 = 0, & \mu\pi = 0, \\ \nu\lambda = 0, & \nu^2 = 0, & \pi\lambda = 0, & \pi\nu = 0. \end{array}\]
These 16 equalities may be brought under a single \emph{coup d'œil} by the following multiplication table:
\[\begin{array}{|c|cccc|} \hline & \lambda & \nu & \mu & \pi \\ \hline \lambda & \lambda & \nu & 0 & 0 \\ \nu & 0 & 0 & \lambda & \nu \\ \mu & \mu & \pi & 0 & 0 \\ \pi & 0 & 0 & \mu & \pi \\ \hline \end{array}\]

In like manner it will be found that any matrix of the 3rd order as \(\begin{matrix} a & b & c \\ d & e & f, \\ g & h & k \end{matrix}\) regarded as a quantity, may be expressed linearformly by the sum
\[a\lambda + b\mu + c\nu + d\pi + e\rho + f\sigma + g\tau + h\upsilon + k\phi,\]
where the topical symbols are subject to the multiplication table below written:
\[\begin{array}{|c|ccccccccc|} \hline & \lambda & \pi & \tau & \mu & \rho & \upsilon & \nu & \sigma & \phi \\ \hline \lambda & \lambda & \pi & \tau & 0 & 0 & 0 & 0 & 0 & 0 \\ \pi & 0 & 0 & 0 & \lambda & \pi & \tau & 0 & 0 & 0 \\ \tau & 0 & 0 & 0 & 0 & 0 & 0 & \lambda & \pi & \tau \\ \mu & \mu & \rho & \upsilon & 0 & 0 & 0 & 0 & 0 & 0 \\ \rho & 0 & 0 & 0 & \mu & \rho & \upsilon & 0 & 0 & 0 \\ \upsilon & 0 & 0 & 0 & 0 & 0 & 0 & \mu & \rho & \upsilon \\ \nu & \nu & \sigma & \phi & 0 & 0 & 0 & 0 & 0 & 0 \\ \sigma & 0 & 0 & 0 & \nu & \sigma & \phi & 0 & 0 & 0 \\ \phi & 0 & 0 & 0 & 0 & 0 & 0 & \nu & \sigma & \phi \\ \hline \end{array}\]
And, in like manner, matrices of any order \(\omega\) may be expressed linearformly as the sum of \(\omega^2\) terms, each consisting of a monomial multiplier of a topical \NFolio{S4}{222}symbol, the entire \(\omega^2\) symbols being subject to a multiplication table containing \(\omega^4\) places, of which \(\omega^3\) will be occupied by the \(\omega^2\) simple symbols, each appearing \(\omega\) times, and the remaining \(\omega^4 - \omega^3\) places by the ordinary zero.

This conception applied to quadratic matrices might have served to establish the connection between them and Hamilton's quaternions, regarded as homogeneous functions of 1, \(i\), \(j\), \(k\), themselves linear functions of the topical symbols \(\lambda\), \(\mu\), \(\nu\), \(\pi\); but the same result may be arrived at somewhat more simply by a method given in a \emph{subsequent} lecture.

\Head{\emph{On the} Corpus \emph{formed by two Independent Matrices of the same order, and the Simple} Parameters \emph{of such Corpus.}}
By the latent function of a \emph{corpus} \((m, n)\) we may understand the content or any numerical multiplier of the content of (that is, the determinant to) the matrix \(x + ym + zn\), where \(x\), \(y\), \(z\) are monomial carriers. This function will be a quantic of the order \(\omega\) in \(x\), \(y\), \(z\), and in the standard form the coefficient of \(x^{\omega}\) may be supposed to be unity, so that it will contain \(\frac{1}{2}(\omega^2 + 3\omega)\) coefficients, which may be termed the parameters of the corpus.

To fix the ideas, suppose \(\omega = 3\) and let the latent function to
\[\begin{matrix} a & b & c \\ a' & b' & c' \\ a'' & b'' & c'', \end{matrix}\quad \begin{matrix} \alpha & \beta & \gamma \\ \alpha' & \beta' & \gamma' \\ \alpha'' & \beta'' & \gamma'' \end{matrix}\]
be called \(F\), where
\[F = x^3 + 3bx^2y + 3cx^2z + 3dxy^2 + 6exyz + 3fxz^2 + gy^3 + 3hy^2z + 3kyz^2 + lz^3.\]

Let \(m\) become \(m + \epsilon n\), where \(\epsilon\) is a monomial infinitesimal. Then the function to the corpus becomes the content of
\[x + y(m + \epsilon n) + zn, \text{ that is, } x + ym + (z + \epsilon y)n,\]
and consequently the variation of the function to \((m, n)\) is \(\epsilon y\delta_zF\). If then the \emph{rate} of variation of any of the parameters, when \(n\) is the rate of variation of \(m\), be denoted by prefixing to such parameter the symbol \(E\), we shall find
\[Eb = c;\quad Ed = 2e;\quad Ee = f;\quad Eg = 3h;\quad Eh = 2k;\quad Ek = l;\]
and similarly, if \(\Etu\), preceding a parameter, be used to indicate its rate of variation corresponding to \(n\)'s rate of variation being \(m\), then
\[\Etu c = b;\quad \Etu f = 2e;\quad \Etu e = d;\quad \Etu l = 3k;\quad \Etu k = 2h;\quad \Etu h = g;\]
and the variations of \(c\), \(f\), \(l\), as regards \(E\), and of \(b\), \(d\), \(g\), as regards \(\Etu\), are of course zero.

\NFolio{S4}{223}By forming the triangle of parameters
\[\begin{gathered} 1 \\ b\ c \\ d\ e\ f \\ g\ h\ k\ l \\ p\ q\ r\ s\ t \end{gathered}\]
the law of variations of the parameters of the function to \((m, n)\) (expressed in the ordinary manner by a ternary quantic affected with the proper numerical multipliers) becomes evident, whatever may be the order of the corpus (that is, of the matrices \(m\) and \(n\), of which it is constituted): thus, for example, when \(\omega = 4\), in addition to the previous expressions we shall find
\[\begin{array}{ccccc} Ep = 4q, & Eq = 3r, & Er = 2s, & Es = t, & Et = 0, \\ \Etu t = 4s, & \Etu s = 3r, & \Etu r = 2q, & \Etu q = p, & \Etu p = 0. \end{array}\]
By means of the above relations, any identical equation, into which enters one or more matrices, admits of being varied, so as to give rise to an identical equation connecting one additional number of the same.

\emph{Scholium.}---In what precedes it will have been observed that the matter under consideration has always regard to matrices, or, as we may say, quantities of a fixed order \(\omega\), combined exclusively with one another and with ordinary monomial quantities. Every such combination forms as it were a \emph{clausum} or world of its own, lying completely outside and having no relations with any other. It is, however, possible, and even probable, that as the theory is further evolved, this barrier may be found to give way and the worlds of all the various orders of quantity be brought into relation and intercommunion with one another.

\Head{LECTURE III.}
\Head{\emph{On Quantity of the Second Order.}}
The theory of matrices of the second order seems to me to deserve a special preliminary investigation on various grounds. First, as affording a facile and natural introduction to the general theory (as the study of Conic Sections is usually made to precede that of universal Geometry); secondly, because it presents certain very special features distinguishing it from all other kinds of quantity, such as the coincidence of the two involutants (reminding one of the single image in the case of ordinary refraction as contrasted with the double image seen through iceland spar), or, again, the rational relation between the products of matrices of the second order, in whatever order the factors are introduced in the performance of the multiplication; and thirdly, \NFolio{S4}{224}because the theory of this kind of quantity has already been extensively studied and developed under the name or aspect of Quaternions. Hence it may not be out of place to make the remark that, as it surely would not be logical to seek for the origin of the conception included in the symbol \(\surd(-1)\) in geometrical considerations, however important its application to geometrical exegesis, so now that an independent algebraical foundation has been discovered for the introduction and use of the symbols employed in Hamilton's theory, it would (it seems to me) be exceedingly illogical and contrary to good method to build the pure theory of the same upon space conceptions; the more so, as it will hereafter be shown that quantities of every order admit of being represented in a mode strictly analogous to that in which quantity of the second order is represented by quaternions, namely, if the order is \(\omega\), by \(\omega^2\)-ions, or as I shall in future say, by \emph{Ions}, of which the geometrical interpretation, although there is little doubt that it exists, is not yet discovered, and it must, it is certain, draw upon the resources of inconceivable space before it can be effected.

\UnitStart{32}{PAPER 32}{32. On the Solution of a Class of Equations in Quaternions}
\NFolio{S4}{225}\PaperTitle{On the Solution of a Class of Equations in Quaternions}
\SourceLine{\emph{Philosophical Magazine}, \textsc{xvii}. (1884), pp. 392--397.}
\textsc{The}\Sic{239} general equation of the degree \(\omega\) in Quaternions or Binary Matrices is obviously \(\omega^4\), but in certain cases some of these roots evaporate and go off to infinity. The only equation considered by Sir William Hamilton in his Lectures is the Quadratic Equation of a form which I call unilateral, because the quaternion coefficients in it are supposed all to lie on the same side of the unknown quantity. I propose here to show how Hamilton's equation, and indeed a unilateral one of any order, may be solved by a general algebraical method and the number of its roots determined.

It will be convenient to begin by setting out certain general equations relating to any two binary matrices \(m\), \(n\).

Writing the determinant of \(x + ym + zn\) under the form
\[x^2 + 2bxy + 2cxz + dy^2 + 2eyz + fz^2\]
(\(b\), \(c\), \(d\), \(e\), \(f\), thus constituting what I call the parameters of the \emph{corpus} \(m\), \(n\)), we have universally
\[m^2 - 2bm + d = 0,\quad n^2 - 2cn + f = 0,\quad d(m^{-1}n)^2 - 2e(m^{-1}n) + f = 0.\]
Moreover if \(m\), \(n\) receive the scalar increments \(\mu\), \(\nu\); \(d\), \(e\), \(f\) become respectively
\[d - 2\mu b + \mu^2,\quad e - \mu c - \nu b + \mu\nu,\quad f - 2\nu c + \nu^2.\]

Let us begin with Hamilton's form, say
\[x^2 - 2px + q = 0,\]
and suppose
\[x^2 - 2Bx + D = 0,\]
where \(B\), \(D\) are scalars to be determined.

Let \(b\), \(c\), \(d\), \(e\), \(f\) be the five known parameters of the \emph{corpus} \(p\), \(q\). Then, since
\[(p - B)^{-1}(q - D) = 2x,\] \NFolio{S4}{226}we shall have
\[4(d - 2bB + B^2)x^2 - 4(e - bD - cB + BD)x + f - 2cD + D^2 = 0.\]

Hence, writing
\[\begin{gathered} B - b = u,\quad D - c = v, \\ d - b^2 = \alpha,\quad e - bc = \beta,\quad f - c^2 = \gamma, \end{gathered}\]
we have
\[u^2 + \alpha = \lambda,\quad uv + \beta = 2\lambda(u + b),\quad v^2 + \gamma = 4\lambda(v + c).\]

From the last two equations, eliminating \(v\), there results
\[(2\lambda u - 2\Sic{240}b\lambda - \beta)^2 - 4\lambda(2\lambda u - 2\Sic{241}b\lambda - \beta)u + (\gamma - 4c\lambda)u^2 = 0.\]

Hence substituting \(\lambda - \alpha\) for \(u^2\),
\[(4\lambda^2 + 4c\lambda - \gamma)(\lambda - \alpha) - (2b\lambda - \beta)^2 = 0.\]
We have thus six values of \(u\), namely
\[\pm \surd(\lambda - \alpha)\]
(where \(\lambda\) has three values), to which correspond six values of \(v\), namely
\[2\lambda \pm \frac{2\lambda b - \beta}{\surd(\lambda - \alpha)};\]
and, finally,
\[\begin{aligned} 2x &= (p - u - b)^{-1}(q - v + c\Sic{242}) \\ &= \{(p - b)^2 - u^2\}^{-1}(p - b + u)(q - c - v), \end{aligned}\]
or
\[x = \frac{pq - (c + v)p - (b - u)q + (b - u)(c + v)}{2(b^2 - d - u^2)};\]
which equation gives six values for \(x\), and shows that ten have evaporated.

It is easy to account \emph{à priori} for the solution depending only upon a cubic in \(u^2\).

For \(x^2 - 2px + q = 0\) is the same as \(y^2 - 2yp + q = 0\), where \(y = -x + 2p\). But obviously, from the nature of the process for determining them, \(B\) and \(C\Sic{243}\) are independent of the \emph{side} of the unknown on which the first coefficient lies. Hence the actual \(B\) will be associated with \(B'\), \(B'\) being what \(B\) becomes when \(x\) becomes \(-x + 2p\), which is obviously \(-B + 2b\).

Hence with any value of \(B - b\), which is \(u\), is associated a corresponding \(B - b\), which is \(-u\).

I will now proceed to apply a similar or the same method to the trinomial cubic equation in quaternions (or binary quantity) \(x^3 + px - q = 0\), with a view to ascertain the number of its roots.

Retaining the same notation as before, and still supposing
\[x^2 - 2Bx + D = 0,\] \NFolio{S4}{227}we obtain
\[x^3 + (D - 4B^2)x + 2BD = 0,\]
and
\[x = \frac{:q + 2BD}{p + 4B^2 - D}\FnM{en412}.\]\FnT{en412}{I use \(\frac{:L}{M}\) and \(\frac{L:}{M}\) to signify \(M^{-1}L\) and \(LM^{-1}\) respectively.}
Hence
\[\begin{aligned} & \{(4B^2 - D)^2 - 2b(4B^2 - D) + d\}x^2 \\ & - 2\{2(4B^2 - D)BD - c(4B^2 - D) - 2bBD + e\}x \\ & + 4B^2D^2 - 2cBD + f = 0. \end{aligned}\]
Hence we may write
\[\begin{gathered} (4B^2 - D)^2 - 2b(4B^2 - D) + d = \lambda, \\ 2(4B^2 - D)BD - c(4B^2 - D) - 2bBD + e = \lambda B, \\ 4B^2D^2 - 2cBD + f = \lambda D; \end{gathered}\]
from which equations \(B\) and \(D\) are to be determined. Eliminating \(\lambda\) between the first and second and between the first and third of these equations, we obtain two equations, of which the arguments are
\[D^3;\quad B^2D^2, D^2;\quad B^4D, B^2D, BD, D;\quad 1\]
for the one,
\[BD^2;\quad B^3D, BD, D;\quad B^5, B^3, B^2, B;\quad 1\]
for the other.

Eliminating \(D\) by the Dialytic method between these two equations, we shall have (using points to signify unexpressed coefficients) the following three linear equations in \(D^2\), \(D\), 1, namely:
\[\begin{aligned} & \cdot BD^2 + (\cdot B^3 + \text{\&c.})D + (\cdot B^5 + \text{\&c.}) = 0, \\ & \cdot B^3D^2 + (\cdot B^5 + \text{\&c.})D + (\cdot B^7 + \text{\&c.}) = 0, \\ & \cdot B^5D^2 + (\cdot B^7 + \text{\&c.})D + (\cdot B^9 + \text{\&c.}) = 0. \end{aligned}\]

Hence in the final equation \(B\) rises to the 15th power; and by combining any two of the above equations, \(D\) is given linearly in terms of \(B\); and, finally, \(x\) is known from the equation
\[x = \frac{:(p + D - 4B^2 - 2b)(q + 2BD)}{-(4B^2 - D)^2 - 2(4B^2 - D) + d}\Sic{244},\]
and has 15 values.

A like process may be extended to a unilateral equation (of the Jerrardian form) of any degree, say \(x^{\omega} + qx + r = 0\).

Introducing the auxiliary equation with scalar coefficients as before, namely
\[x^2 - 2Bx + D = 0,\]
\(x\) may be expressed as a function of \(q\), \(r\), \(B\), \(D\); and the term containing the \NFolio{S4}{228}highest power of \(B\) in the equation for determining \(B\) (of which \(D\) is a one-valued function), when \(\omega = 4\), will be found to be the determinant
\[\begin{matrix} \cdot B & \cdot B^3 & \cdot B^5 & \cdot B^7 \\ \cdot B^3 & \cdot B^5 & \cdot B^7 & \cdot B^9 \\ \cdot B^5 & \cdot B^7 & \cdot B^9 & \cdot B^{11} \\ \cdot B^7 & \cdot B^9 & \cdot B^{11} & \cdot B^{13}\FnM{en413} \end{matrix}\]\FnT{en413}{It may readily be seen that the highest term in the equation for finding \(B\) is identical with the resultant of \[D^4 - 24B^2D^3 + 80B^4D^2 \text{ and } 4BD^3 - 40B^3D^2 + 64B^5D - 64B^7,\] that is, will be \(2^{18}.3.7.19B^{28}\); and that the last term (at all events to the sign \emph{près}) will be \(b^4\delta^2\), which is of \(4.3 + 2.2.4\) (that is of 28) dimensions in \(x\), and is therefore codimensional (as it ought to be) with \(B^{28}\).}
and a similar determinant will fix the degree of \(B\) in the resolving equation for any value of \(\omega\). Hence the number of solutions of the unilateral equation in quaternions of the Jerrardian form of the degree \(\omega\) is \(\omega(2\omega - 1)\) or \(2\omega^2 - \omega\), and the evaporation will accordingly be \(\omega^4 - 2\omega^2 + \omega\), or
\[(\omega^2 - \omega)(\omega^2 + \omega - 1).\]

Moreover the same method with a slight addition will serve to determine the roots of the general unilateral equation in quaternions, the number of which will be a cubic function of \(\omega\), as I propose to show and to give its precise value in some future communication, either in this Journal, or at all events in the memoir on Universal Algebra now in the course of publication, under the form of lectures, in the \emph{American Journal of Mathematics}\Fn{It is given in the Postscript below.}.

I very much question whether the old method of Hamilton, as taught by its most consummate masters, Tait in this country, or the late Prof. Benjamin Peirce in America, would be found sufficiently plastic to deal effectually with an analytical investigation in quaternions of this degree of complexity, so as to lead to the formula for the number of solutions of the unilateral equation of the Jerrardian form above given.

I invite my much esteemed and most capable former colleague and former pupil, Dr Story, of the Johns Hopkins, and Prof. Stringham, of the University of California, who carry on the traditions of the Harvard School, to put the power of the old method as compared with the new to this practical test.

\emph{Postscript.}---If
\[x^3 - 3px^2 + 3qx - r = 0,\]
(where \(p\), \(q\), \(r\) are perfectly general matrices of the second order which satisfy the general equations
\[\begin{gathered} q^2 - 2bq + d = 0,\quad qr + rq - 2bq\Sic{245} - 2b_1q + 2\epsilon = 0,\quad r^2 - 2b_1q\Sic{246} + d_1 = 0, \\ pq + qp - 2bp - 2\beta q + 2e = 0,\quad p^2 - 2\beta p + \delta = 0, \\ pr + rp - 2b_1p - 2\beta r + 2e_1 = 0), \end{gathered}\] \NFolio{S4}{229}and if we write
\[x^2 - 2Bx + D = 0,\]
then
\[px\Sic{247} = \frac{:r + 3Dp - BD}{3q - 3Bp + B^2 - D};\]
and I find by perfectly easy and straightforward work that \(B\), \(D\) may be determined by means of the following equations:
\[\begin{gathered} \frac{(B^2 - D)^2}{9} + 2(b - \beta B)\frac{B^2 - D}{3} + (d - 2eB + 4\delta B^2) = 9\lambda, \\ \frac{B^3D - BD^2}{3} + (b_1 + 3\beta D)\frac{B^2 - D}{3} + (\epsilon - e_1B + 3eD - 6\delta BD) = 3B\lambda, \\ B^2D^2 - 2(b_1 + 3\beta D)BD + d_1 + 6De_1 + 9\delta D^2 = D\lambda. \end{gathered}\]
The order (by which I mean the number of solutions of this system of equations) is readily seen to be the same as that of
\[\begin{aligned} & \cdot D^3 + \cdot B^3D\Sic{248} + \cdot B^4D = 0 \\ & \cdot BD^2 + \cdot B^3D + \cdot B^5 = 0; \end{aligned}\]
that is, is the same as the degree in \(B\) of \(B^3(B^5)^2.R\), where \(R\) is the resultant of
\[\cdot D^2 + \cdot B^3\Sic{249} + \cdot B^4 \text{ and } \cdot D^2 + \cdot B^2D + \cdot B^4.\]
Hence the number of solutions is \(3 + 10 + 8\), that is, is 21.

Practically, therefore, we have now sufficient data to determine the number of solutions of a unilateral equation in quaternions of any order \(\omega\); for it is morally certain that such number is a rational function of \(\omega\); and as it cannot but be of a lower order than \(\omega^4\), we have only to determine a cubic function of \(\omega\) whose values for \(\omega = 0,\penalty300  1,\penalty300  2,\penalty300  3\) are 0, 1, 6, 21, which is easily found to be \(\omega^3 - \omega^2 + \omega\); so that the evaporation is \(\omega^4 - \omega^3 + \omega^2 - \omega\), that is
\[(\omega^2 + 1)(\omega^2 - \omega).\]

Practically also we can solve (subject to hardly needful verification) the number of roots of a unilateral equation of the special form
\[x^{\omega} + q_{\theta}x^{\theta} + q_{\theta-1}x^{\theta-1} + \ldots + q_0 = 0.\]
For when \(\theta = \omega\Sic{250}\), we know the number is \(\omega^2\); and when \(\theta = 1\), the number is \(\omega^3 + \omega^2 - \omega\Sic{251}\); consequently if the second differences of the function of \((\omega, \theta)\) which expresses the number of roots are constant, the value of this function when \(\theta = \omega - 1\) is \(\omega^3 - \omega^2 + \omega\), which we have found to be the actual number; and consequently, if the second differences are not constant, they must be sometimes positive and sometimes negative, which is in the highest degree improbable. Hence in all probability it will be found that the required number of solutions in the form supposed is \((1 + \theta)\omega^2 - \theta\omega\).

I need hardly add that the nine quantities \(2b\), \(2b_1\), \(2\beta\); \(2e\), \(2e_1\), \(2\epsilon\); \(d\), \(\delta\), \(d_1\), which occur in the discussion above given of the general unilateral cubic, or, say, rather the ten quantities obtained by adding on to these \emph{unity}, are the \NFolio{S4}{230}ten coefficients of the determinant to the binary matrix \((x + py + qz + rt)\), which of course there is not the slightest difficulty in expressing in terms of scalar and vector affections of \(p\), \(q\), \(r\) and their combinations, if any one chooses to regard them as given in quaternion form.

\emph{Scholium.} In what precedes it is very requisite to notice that only \emph{general} cases are considered; and that there are multitudinous others which escape the direct application of this method, and do not conform to the rule which assigns the number of solutions. Thus, for example, the equation \(x^2 + px = 0\), besides the solutions \(x = 0\), \(x = -p\), will have two others which will require the method of the text to be modified in order to determine. Or take the most elementary case of all, the simple equation \(px = q\). If \(p\) is not vacuous (that is, if its determinant when regarded as a matrix, or its modulus when regarded as a quaternion, is finite), there is the one solution \(x = p^{-1}q\). But if \(p\) is vacuous, then, unless \(q\) is also vacuous, the equation is insoluble. If \(q = 0\), there will be two solutions; one of them \(x = 0\), the other \(x =\) conjugate of \(p\) in quaternion terminology; or
\[x = \begin{matrix} -d; & b \\ c; & -a \end{matrix}, \text{ when } p = \begin{matrix} a; & b \\ c; & d \end{matrix}\]
in the language of matrices. If, \(p\) still remaining vacuous, \(q\) is vacuous but not zero, a further condition must be satisfied, namely, if
\[p = \begin{matrix} a; & b \\ c; & d \end{matrix} \text{ and } q = \begin{matrix} \alpha; & \beta \\ \gamma; & \delta \end{matrix},\]
the condition is
\[a\delta + \alpha d - b\gamma - c\beta = 0;\]
or if
\[p = a + bi + cj + dk \text{ and } q = \alpha + \beta i + \gamma j + \delta k,\]
the condition is
\[a\alpha + b\beta + c\gamma + d\delta = 0.\]
When this condition (besides that of \(q\) being vacuous) is satisfied, the equation \(px = q\) is soluble, and \(p^{-1}q\) becomes finite but indeterminate, containing two arbitrary constants\Fn{So in general if \(p\), \(q\) be two simply vacuous matrices of any order, the condition that the equation \(px = q\) may be soluble, or, in other words, that \(p^{-1}q\) (a combination of an ideal with a vacuous matrix) may be non-ideal, may be shown to be that the determinant to the matrix \(\lambda p + \mu q\) (where \(\lambda\), \(\mu\) are scalar quantities) shall vanish identically---which (\(p\) being supposed already to be vacuous) involves just as many additional conditions as there are units in the order of the matrix.}.

\UnitStart{33}{PAPER 33}{33. On Hamilton's Quadratic Equation and the General Unilateral Equation in Matrices}
\NFolio{S4}{231}\PaperTitle{On Hamilton's Quadratic Equation and the General Unilateral Equation in Matrices}
\SourceLine{\emph{Philosophical Magazine}, \textsc{xviii}. (1884), pp. 454--458.}
\textsc{In} the \emph{Philosophical Magazine} of May last I gave a purely algebraical method of solving Hamilton's equation in Quaternions, but did not carry out the calculations to the full extent that I have since found is desirable. The completed solution presents some such very beautiful features, that I think no apology will be required for occupying a short space of the \emph{Magazine} with a succinct account of it.

Hamilton was led to this equation as a means of calculating a continued fraction in quaternions, and there is every reason for believing that the Gaussian theory of Quadratic Forms in the theory of numbers may be extended to quaternions or binary matrices, in which case the properties of the equation with which I am about to deal will form an essential part of such extended theory\Fn{I have found, and stated, I believe, in the form of a question in the \emph{Educational Times} some years ago, that any fraction whose terms are real integer quaternions may be expressed as a finite continued fraction, the greatest-common-measure process being applicable to its two terms, provided \emph{both} their Moduli are not odd multiples of an odd power of 2, which can always be guarded against by a previous preparation of the fraction.}. Let us take a form slightly more general than that before considered, namely, the form
\[px^2 + qx + r = 0,\]
with the understanding that the determinant of \(p\) (if we are dealing with matrices), or its tensor if with quaternions, differs from zero. Let us construct the ternary quadratic
\[au^2 + 2buv + 2cuw + dv^2 + 2evw + fw^2,\]
defined as the determinant of \(up + vq + wr\), on the one supposition, or by means of the equations
\[\begin{gathered} a = Tp^2,\quad d = Tq^2,\quad f = Tr^2,\quad b = SpSq - SVpVq, \\ c = SpSr - SVpVr,\quad e = SqSr - SVqVr, \end{gathered}\]
on the other supposition.

\NFolio{S4}{232}On referring to the article of May, it will be seen that the solution of the equation may be made to depend on the roots of a cubic equation in the quantity therein called \(\lambda\). When fully worked out, this equation will be found to take the remarkable form \(e^{\lambda\Omega}.I = 0\), where \(I\) is the invariant of the ternary quadratic above written, and \(\Omega = 2a\delta_c - a\delta_d\). It may also be shown that
\[x = -\frac{(p + b - u)(q - c - v)}{2\lambda},\]
where \(u\) is a two-valued function of \(\lambda\), and \(v\) a linear function of \(u\).

I shall suppose that \(I\), the final term in the equation in \(\lambda\), differs from zero: the solution of the given equation in \(x\) will then be what may be termed \emph{regular}, and will consist of three pairs of actual and determinate roots. When \(I = 0\), the solution ceases to be regular; some of the roots may disappear from the sphere of actuality, or may remain actual but become indeterminate, or these two states of things may coexist. The first coefficient of the equation in \(\lambda\) is \(a\), the determinant of \(p\) (or its squared tensor), which also must not be zero, as in that case one root at least of \(\lambda\) would be infinite. Let us suppose, then, that neither \(a\) nor \(I\) vanishes. The very interesting question presents itself as to what kind of equalities can arise among the \emph{three} pairs of roots, and what are the conditions of such arising.

This equation\Sic{252} admits of an extremely interesting and succinct answer as follows:---Let \(m\) represent \(\frac{c + 2d}{3}\); the equalities between the roots of the given equation in \(x\) will be completely governed, and are definable by the equalities existing between those of the biquadratic binary form
\[(a, b, m, e, f)(X, Y)^4\FnM{en414}.\]\FnT{en414}{If the equation is regarded as one in quaternions, the determining biquadratic is the modulus of \(x^2 + xp + q\); from which it follows immediately that, if \(p\), \(q\) are \emph{real} quaternions, all the four roots, say \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), are imaginary. It may be shown that the roots of Hamilton's determining cubic are \[d - \frac{(\alpha + \beta)(\gamma + \delta)}{4},\quad d - \frac{(\alpha + \gamma)(\beta + \delta)}{4},\quad d - \frac{(\alpha + \delta)(\beta + \gamma)}{4},\] and these therefore are (as shown also by Hamilton) all of them real. The biquadratic serves to determine the points in which the variable conic associated to the equation \(px^2 + qx + r\) (that is, the determinant to \(xp + yq + zr\)) is intersected by the absolute conic \(xz - y^2\). Each root of the given equation corresponds to a side of the complete quadrilateral formed by the four points of intersection of these two conics; and thus we see that there are five cases to consider when the variable conic is a conic proper, according as it intersects or touches the fixed conic (which can happen in four different ways); and seven other cases where the conic degenerates into two intersecting or two coincident lines (in which cases the solution becomes irregular); namely, the intersecting lines may cut or touch in one or two points the fixed one, and may cut or touch the conic at their point of intersection, which gives five cases; and the coincident lines may cut or touch the fixed conic, which gives two more. Hence there are in all twelve principal cases to consider in Hamilton's form of the Quadratic Equation in Quaternions: or rather thirteen, for the case of the variable and fixed conics coinciding must not be lost sight of.}

\NFolio{S4}{233}If the biquadratic has two equal roots, the given quadratic will have two pairs of equal roots.

If the biquadratic has two pairs of equal roots, the given quadratic will have four equal roots.

If the biquadratic has three equal roots, the quadratic will have three pairs of equal roots.

If the biquadratic has all its roots equal, the quadratic will have all its roots equal.

In the first case two of the three pairs of roots of the given quadratic coincide, or merge into a single pair.

In the second case, not only two pairs merge into one pair, but the two roots of that pair coincide with one another.

In the third case the three pairs merge into a single pair.

In the fourth case the two members of that single pair coincide with one another.

So long as the equation in \(x\) remains regular, no kind of equalities can exist between the roots other than those above specified.

For instance, let us consider the possibility of two values of \(x\), and no more, becoming equal. First, let us inquire what is the condition to be satisfied in order that the scalar parts of two roots which belong to the same pair shall become equal. It may be shown that the sufficient and necessary condition that this may take place is that the irreducible sub-invariant of degree 3 and weight 6 (that is, the first coefficient of the irreducible skew-covariant of the associated biquadratic form \([a,\penalty300  b,\penalty300  m,\penalty300  e,\penalty300  f]\)) shall vanish.

If, now, the \emph{vectors} as well as the \emph{scalars} of the two roots are to be equal, it may be shown that the \emph{second} as well as the first coefficient of the skew-covariant must vanish. But this cannot happen without the discriminant vanishing\Fn{The first two coefficients of the skew-covariant vanishing implies the existence of two pairs of equal roots and \emph{vice versâ}. This is on the supposition made that \(a\), the first coefficient of the given quartic, is not zero.}; for it may easily be seen that the discriminant of a binary biquadratic with its sign changed is equal to sixteen times the product of the first and last coefficients, less the product of the second and penultimate coefficients of its irreducible skew-covariant. Hence when two roots belonging to the same pair of the given quadratic coincide, two values of \(\lambda\) become equal, and therefore all four roots belonging to two pairs merge into one.

Again, it is not possible for two roots belonging to two pairs corresponding to two different values of \(\lambda\) to coincide; for in such case the expression \NFolio{S4}{234}given for \(x\) shows that \(pq\), \(p\), \(q\), 1 would be connected by a linear equation. But when this happens (as has been shown by me elsewhere), the invariant of the associated ternary quartic\Sic{253} vanishes and the equation ceases to be regular. Thus, then, it appears that it is impossible for a single relation of equality (\emph{and no more}) to exist between the roots of the given equation when its form is regular. So, again, it may be shown that it is impossible for four, and no more, relations of equality to exist between the roots.

It need hardly be added, that the equation \(px^2 + qx + r = 0\) ceases to be regular when \(q\) or \(r\) vanishes.

The reader may satisfy himself as to the truth of what has been alleged as to the relation of the discriminant of a binary biquadratic to the coefficients of its skew-covariant by simple verification of the identity
\[\begin{aligned} & 16(a^2d - 3abc + 2b^3)(e^2b - 3edc + 2d^3) \\ & - (a^2e + 2abd - 9c^2a + 6b^2c)(e^2a + 2edb - 9ec^2 + 6d^2c) \\ & = 27(ace + 2bcd - c^3 - b^2e - ad^2)^2 - (ae - 4bd + 3c^2)^3. \end{aligned}\]

The biquadratic equation in \(X\), \(Y\) is what the determinant of \(\lambda p + \mu q + \nu r\) becomes when \(X^2\), \(XY\), \(Y^2\) are substituted therein for \(\lambda\), \(\mu\), \(\nu\); so that we may say that \((a,\penalty300  b,\penalty300  m,\penalty300  e,\penalty300  f)(x,\penalty300  1)^4\) is the determinant of \(px^2 + qx + r\), when \(x\) is regarded as an ordinary quantity. Let \(\phi x\) be any quadratic factor of this biquadratic function in \(x\): I have found that \(\phi x = 0\) will be the \emph{identical} equation to one of the roots of the given equation \(fx = 0\), where
\[fx = px^2 + qx + r.\]

Between the two equations \(fx = 0\), \(\phi x = 0\), \(x^2\) may be eliminated and \(x\) found in terms of known quantities: \(\phi x\) will have six different values, which will give the six roots of \(fx = 0\). It is far from improbable that a similar solution applies to a unilateral equation \(fx = 0\) of any degree \(n\) in matrices of any order \(\omega\).

Call \(Fx\) the determinant of \(fx\) when \(x\) is regarded as an ordinary quantity; then, if \(\phi x\) is an algebraical factor of the degree \(\omega\) in \(x\) contained in \(Fx\), it would seem to be in all probability true that \(\phi x = 0\) is the identical equation to one of the roots of \(fx = 0\); and, \emph{vice versâ}, that the function identically zero of any such root is a factor of \(Fx\). By combining the equations \(fx = 0\), \(\phi x = 0\), all the powers of \(x\) except the first may be eliminated, and thus every root of \(x\) determined. The solution of the given equation will depend upon the solution of an ordinary equation of the degree \(n\omega\), and the number of roots will be the number of ways of combining \(n\omega\) things \(\omega\) and \(\omega\) together. Thus, for a cubic equation in quaternions the number of roots would be \(\frac{1}{2}6.5\), or 15. In the May number of this \emph{Magazine} it was supposed to be shown to be 21; but it is quite conceivable that this determination may \NFolio{S4}{235}be erroneous, especially as it was deduced from general considerations of the degrees of a certain system of equations without attention being paid to their particular form, which might very well be such as to occasion a fall in the \emph{order} of the system. I am strongly inclined, with the new light I have gained on the subject, to believe that such must be the case, and that the true number of roots for a unilateral equation in quaternions of the degree \(n\) is \(2n^2 - n\)\Fn{From the number 21 above referred to, now known to be erroneous, the general value was inferred to be \(n^3 - n^2 + n\), whereas it is demonstrably \(2n^2 - n\) only for the \emph{general} unilateral equation of degree \(n\) in quaternions, as I proved it to be for the \emph{Jerrardian} form of that equation.}; in which case the theorem above stated, and which may be viewed as a marvellous generalization of the already marvellous Hamilton-Cayley Theorem of the identical equation, will be undoubtedly true for all values of \(n\) and \(\omega\). But I can only assert positively at present that it is true for the case of \(n = 1\) whatever \(\omega\) may be, and for the case of \(n = 2\), \(\omega = 2\)\Fn{I have since obtained an easy proof of the truth of the conjectural theorem for all values of \(n\) and \(\omega\); see the \emph{Comptes Rendus} of the Institute of France for October 20th last.}.

\UnitStart{34}{PAPER 34}{34. Note on Captain MacMahon's Transformation of the Theory of Invariants}
\NFolio{S4}{236}\PaperTitle{Note on Captain MacMahon's Transformation of the Theory of Invariants}
\SourceLine{\emph{Messenger of Mathematics}, \textsc{xiii}. (1884), pp. 163--165.}
\textsc{The} whole question as is well known consists in finding the free forms of \(\Omega^{-1}0\), where
\[\Omega = a_0\delta a_1 + 2a_1\delta a_2 + \ldots + ia_{i-1}\delta a_i;\]
but, as long ago noticed by me in the \emph{Am. Math. Journal}, \(\Omega^{-1}0\) is only a deformation of \(V^{-1}0\), where
\[V = a_0\delta a_1 - a_1\delta a_2 + \ldots \pm a_{i-1}\delta a_i,\]
\(\Omega^{-1}0\) being deducible from \(V^{-1}0\) by altering the dimensions of the \(a\) elements which it contains in known numerical proportions, so that \(\Omega^{-1}0\) may be said to be \(V^{-1}0\) subjected to a known \emph{strain}\Fn{In fact the numerical multipliers of the terms in \(\Omega\) may be taken perfectly arbitrary without producing any\Sic{254} effect upon the form \(\Omega^{-1}0\) than what may be represented by a \emph{strain}.}.

To fix the ideas let \(i = 3\) and call the \(a\)'s by the names \(a\), \(b\), \(c\), \(d\) or, for greater simplicity, 1, \(b\), \(c\), \(d\).

Let
\[\begin{aligned} b &= r + s + t, \\ c &= rs + rt + st, \\ d &= rst. \end{aligned}\]

Then the matrix
\[\frac{D(b, c, d)}{D(r, s, t)} = \begin{matrix} 1 & 1 & 1, \\ s + t & t + r & r + s, \\ st & tr & rs, \end{matrix}\]
so that
\[\frac{D(r, s, t)}{D(b, c, d)} = \begin{matrix} \frac{r^2}{(r - s)(r - t)} & \frac{s^2}{(s - r)(s - t)} & \frac{t^2}{(t - r)(t - s)}, \\ \frac{r}{(r - s)(r - t)} & \frac{s}{(s - r)(s - t)} & \frac{t}{(t - r)(t - s)}, \\ \frac{1}{(r - s)(r - t)} & \frac{1}{(s - r)(s - t)} & \frac{1}{(t - r)(t - s)}. \end{matrix}\]

\NFolio{S4}{237}Consequently
\[V = \Sigma\frac{r^2 - (r + s + t)r + (rs + rt + st)}{(r - s)(r - t)}\delta_r = \Sigma\frac{st}{(r - s)(r - t)}\delta_r.\]

In like manner in general for 1, \(a_1\), \(a_2\), \(\ldots\) \(a_i\) we shall find, on writing
\[\begin{array}{l} a_1 = r_1 + r_2 + \ldots + r_i, \\ a_2 = r_1r_2 + r_2r_3 + \ldots + r_{i-1}r_i, \\ \hdotsfor{1}, \\ a_i = r_1r_2 \ldots r_i, \end{array}\]
\[V = \delta a_1 - a_1\delta a_2 + \ldots \pm a_{i-1}\delta a_i = \Sigma\frac{r_2r_3 \ldots r_i}{(r_1 - r_2)(r_1 - r_3) \ldots (r_1 - r_i)}\delta r_1.\]

Hence
\[V^{-1}0 = F(s_1, s_2\Sic{255}, \ldots s_i),\]
where, in general,
\[s_{\omega} = r_1^{\omega} + r_2^{\omega} \ldots + r_i^{\omega};\]
and consequently the theory of invariants, which endoscopically treated in the ordinary way hinges upon symmetrical functions of the differences of a set of letters, is made to depend upon functions of the simple sums of powers commencing with the second power and ending with a power whose index is the order of any given finite quantic, but in the case of \emph{perpetuants} taking in all the powers except the first.

It goes without saying that the same method applied to the \emph{constrained} \(V\) will show that it is equal to \(\Sigma\delta r_1\), so that \(V_0^{-1}\Sic{256}\) is an arbitrary function of the differences of the \(r\)'s corresponding to that hypothesis, as we know ought to be the case.

What has been established in the foregoing investigation is a principle of correspondence whose importance as a simplifying agent recalls Ivory's use of such principle in Attractions, namely, the remarkable algebraical law that any symmetrical function of the differences of a set of \(i\) quantities is a symmetrical function of the sums of the 2nd, 3rd, \(\ldots\), \(i\)th powers of another equi-numerous set.

By virtue of this principle the numerical part of the Calculus of Invariants is capable of being entirely divorced from all question of algebraical content and a Zahl-Invariant theory comes into being, in its fundamental conception analogous to the Zahl-Geometrie of Schubert.

Further remarks on this subject will be found in the \emph{Comptes Rendus de l'Institut} presumably for March 31 and April 7 of this year.

\UnitStart{35}{PAPER 35}{35. On the D'Alembert-Carnot Geometrical Paradox and its Resolution}
\NFolio{S4}{238}\PaperTitle{On the D'Alembert-Carnot Geometrical Paradox and its Resolution}
\SourceLine{\emph{Messenger of Mathematics}, \textsc{xiv}. (1885), pp. 92--96.}
I \textsc{will} presently state the simple geometrical problem which led D'Alembert to call into question the validity of the received Cartesian doctrine of positive and negative geometrical magnitudes, and which, according to Carnot, furnishes an unanswerable argument against it. See Mouchot, \emph{La réforme Cartésienne}, pp. 74, 75.

Against this doctrine, presented in its crude form, the objections of these illustrious impugners of it are unquestionably well founded and unanswerable; but the inference to be drawn from this is not that no such or such-like doctrine reposing on an unassailable logical basis exists or is capable of being established (woe worth the day! when such a conclusion should be admitted), but that the doctrine as usually stated is incomplete and requires a supplement.

This has been anticipatively furnished by me many years ago in this very \emph{Journal}, and in conjunction with the substitution of positive and negative indefinite rotation in lieu of Euclid's positive and limited angular magnitude, made the basis of a strictly logical deduction (which was before wanting) of the trigonometrical canon.

It consists in the notion of a line having, so to say, sides (returning upon itself at its two semi-points at infinity), or to put the matter in a more practical form, in regarding an Euclidean indefinite straight line as representing two distinct lines locally coincident, but running in contrary directions, and in referring the algebraical sign of any rectilinear segment to the concurrence or discordance of its flow (which is represented by the order in which its two extremities are named or written down) with that of the indefinite line, upon which it is supposed to be carried.

\NFolio{S4}{239}Thus, for example, \(AB\) taken on the upper side of a line or line-pair will be the negative of \(AB\Sic{257}\) taken on the same side, but the same as \(BA\) taken on the under side.

\QHere{q4}
I will now state the D'Alembert-Carnot problem. “Here is,” says Carnot, “an example as simple as it is striking, which is enough by itself to overturn this whole doctrine” of positive and negative magnitudes.

“From a point \(K\) taken outside a given circle, we are to draw a straight line \(Kmm'\) such that the portion \(mm'\) intercepted within the circle is equal to a given straight line.

\FigLine{\Fig{S4_239}{}}
“From the point \(K\), let us draw through the center of the circle a straight line \(KAB\) that meets the circumference at \(A\) and \(B\). Let \(KA = a\), \(KB = b\), \(mm' = c\), \(Km = x\). Then by the properties of the circle we have
\[ab = x(c + x) = cx + x^2,\]
hence
\[x^2 + cx - ab = 0,\]
or
\[x = -\frac{1}{2}c \pm \surd(\frac{1}{4}c^2 + ab).\]
\(x\) has two values: the first, which is positive, gives a solution without difficulty; but what does the second, which is negative, mean? It seems that it can correspond only to the point \(m'\), the second of the points where \(Km\) cuts the circumference; and indeed, if we look for \(Km'\) directly, taking this straight line as the unknown \(x\), we have
\[x(x - c) = ab,\]
or
\[x = \frac{1}{2}c \pm \surd(\frac{1}{4}c^2 + ab),\]
whose positive value is exactly the same as the one that appeared in the first case with a negative sign. So although one of the two roots of the equation
\[x = -\frac{1}{2}c \pm \surd(\frac{1}{4}c^2 + ab)\]
is positive and the other negative, they must both be taken in the same direction from the fixed point \(K\). Thus the rule that says these roots must be taken in opposite directions misses the mark. If, on the other hand, the fixed point \(K\) were taken on the diameter \(AB\) itself and not on its extension, \NFolio{S4}{240}we would find two positive values for \(x\), and yet they would have to be taken in directions opposite to each other. So the rule is false in this case too.

“If someone says that this is not how we should understand the principle that positive and negative roots must be taken in opposite directions, I will ask: how should we understand it? And from that alone I will conclude that an explanation is needed to keep it from being taken in its most natural sense. It follows that this principle is obscure and vague.”

The answer has been already given to the question, “comment il faut entendre ce principe,” and it will be seen in such a way as to remove all grounds for the charge of its being \emph{any longer} “obscur et vague.”

This is how the problem set out in full ought to be enunciated:

A complete line (that is, a line-pair or two-sided line) drawn from \(K\) cuts the circle in the points \(m\), \(m'\); \(mm'\) measured on either side of the line (and of course denoted quantitatively by the number of units of given length which it contains) is to be equal to \(c\) a given positive or negative number. Required the value of \(A\Sic{258}m\).

(1) Suppose \(K\) to be exterior to the circle as in the diagram above.

I distinguish the two sides of the complete line, as the under and upper line, and suppose the flow of the under one to make an acute Euclidean angle with the flow from \(K\) to the centre of the circle. In all cases
\[Km' = Km + mm',\]
and consequently the equation for finding \(x\) remains always \(x^2 + cx = ab\), of which the two roots are \(-\frac{1}{2}c + \surd(\frac{1}{4}c^2 + ab)\) and \(-\frac{1}{2}c - \surd(\frac{1}{4}c^2 + ab)\).

Adhering to the letters of the diagram, if \(c\) is positive the two values of \(x\) will correspond to \(A\Sic{259}m\) on the under line and \(A\Sic{260}m'\) on the upper line of the line-pair. If, again, \(c\) is negative, the two values of \(x\) will correspond to \(A\Sic{261}m\) on the upper and \(A\Sic{262}m'\) on the under one.

(2) Suppose \(K\) to be within the circle.

It will still be true (paying attention to the signs) that \(Km' = Km + mm'\) (that being a universal identity in algebraical geometry), but the algebraical values of \(KA\), \(KB\) being contrary, we may regard \(KA\) as positive and equal to \(a\), \(KB\) as negative and equal to \(-b\), and shall have the equation
\[x^2 + cx = -ab,\]
of which the two roots are
\[-\frac{1}{2}c + \surd(\frac{1}{4}c^2 - ab),\quad -\frac{1}{2}c - \surd(\frac{1}{4}c^2 - ab).\]
Understand by the \emph{two segments} \(Km\) and \(Km'\).

\NFolio{S4}{241}We may suppose the indefinite line-pair \(mKm'\) to swing round \(K\), its under-side in the position of coincidence with the diameter having the same flow as \(KA\); then, if \(c\) is positive, until the swinging line revolving with the sun has described a right angle, the first root will be the \emph{infrà}-diametral segment taken on the lower line (or side), and the second root the \emph{suprà}-diametral segment taken on the upper line (or side) of the line-pair (or complete line); in the next quadrant of rotation the first root will be the \emph{suprà}-diametral segment on the under and the second root the \emph{infrà}-diametral segment on the upper side of the complete line. When \(c\) is negative a similar statement may be made if only the words \emph{under} and \emph{upper} are interchanged. In the critical position, when the swinger is at right angles to the diameter, the two roots become equal and undistinguishable; but throughout and subject to no exception, the complex of the two roots contains the complete solution of the problem, and the complete solution of the problem necessitates the retention of the complex of the two roots.

Thus, then, as in the preceding case, it has been shown that the Cartesian view of the equipollence of positive and negative roots (the latter Descartes influenced by hereditary prepossessions calls \emph{radices falsae}) is made exact through the intermediation of the conception of sides to a line. D'Alembert and Carnot are entitled to the gratitude of Geometers and all lovers of truth for raising objections so perfectly well founded to the then, and even now, too prevalent interpretation of the meaning of the geometrical positive and negative, but the difficulty which they so justly appreciated and so clearly expressed is overcome and exists no longer.

P.S. I am informed that M. Laguerre has emitted the same view as that I have set forth relative to the sign to be given to geometrical distances, and made use of the same conception of the double or complete line-carrier.

My note on the subject appeared before my exodus across the Atlantic, probably nine or ten years ago. M. Laguerre's publication must have been many years posterior to this. The references to the reappearance of the theory on the other side of the Channel, obligingly furnished to me by M. Mannheim in Paris, have unfortunately got mislaid. I believe the communication containing it was made by M. Laguerre within the last three or four years, but it has already had time to find its way into some of the most esteemed French text-books. Being not only true but \emph{the} truth, it must eventually find universal acceptance. It is not without interest (it seems to me) that we may regard a double or complete right line as a sort of embryonic embodiment of the idea of a Riemann Surface.

\UnitStart{36}{PAPER 36}{36. On a New Theory of Algebraic Forms}
\NFolio{S4}{242}\PaperTitle{On a New Theory of Algebraic Forms}
\SourceLine{\emph{Comptes Rendus}, \textsc{ci}. (1885), pp. 1042--1046, 1110--1111, 1225--1229, 1461--1464.}
Suppose we have a function of the differential derivatives of \(y\) with respect to \(x\) (all of order higher than one) whose value does not change when \(x\) is replaced by \(y\) and \(y\) by \(x\), except for the introduction of a factor that is a numerical multiple of a power of \(\frac{dy}{dx}\). It is obvious that such a function will remain unchanged (except for the introduction of a constant factor) when we substitute for \(x\) and \(y\) any linear functions, homogeneous or nonhomogeneous, of \(y\) and \(x\). Such a function will thus tell us at once how to recognize a singular point of a curve of any degree. The only example of such a function dealt with to date is the simple function \(\frac{d^2y}{dx^2}\), which, by this property alone and without any other consideration, serves to prove the existence of a projective property of curves whose condition is \(\frac{d^2y}{dx^2} = 0\). It therefore seems to us very useful to look for a way of producing all functions of this kind, which we shall call \emph{pure reciprocants}, or simply \emph{reciprocants}. We shall see that there are mixed reciprocants, that is, reciprocants containing powers of \(\frac{dy}{dx}\) (like Mr. Schwarz's well-known form, \(\frac{dy}{dx}\frac{d^3y}{dx^3} - \frac{3}{2}\frac{d^2y}{dx^2}\frac{d^2y}{dx^2}\)), that have the same capacity as pure reciprocants to remain invariant when \(y\) and \(x\) are exchanged, but that obviously cannot indicate the existence of singular points on curves.

For \(\delta_xy\), \(\delta_x^2y\), \(\delta_x^3y\), \(\delta_x^4y\), \(\ldots\), we shall write the letters \(t\), \(a\), \(b\), \(c\), \(\ldots\), and for their reciprocals \(\delta_yx\), \(\delta_y^2x\), \(\delta_y^3x\), \(\ldots\), we shall write \(\tau\), \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\). It is easy to see that, for \(F(t,\penalty300  a,\penalty300  b,\penalty300  c,\penalty300  \ldots)\) to be a pure reciprocant, \(F\) must have the same degree and weight in the letters of every term. Moreover (for a \NFolio{S4}{243}reciprocant \(F\) of any kind), we shall have \(F(a \ldots)/F(\alpha \ldots) = (-1)^{\theta}t^{2\lambda}\), where \(\theta\) is the smallest number of letters \(a\), \(b\), \(c\), \(\ldots\) in any term of \(F\), and \(\lambda\) is the arithmetic mean of the weight and three times the degree of \(F\), the weights of \(t\), \(a\), \(b\), \(c\), \(\ldots\) being counted as \(-1\), 0, 1, 2, \(\ldots\). This leads to an important observation about \emph{mixed reciprocants}: for two mixed forms to be added to make a new reciprocant, not only must they have the same degree and weight, but also the same \emph{character}, which depends on the value of \(\theta\) and may be called even or odd according to the parity of \(\theta\). Thus, for example, \(2tb - 3a^2\) and \(a^2\) are both reciprocants, but \(2tb\) is not, because the two given forms have opposite \emph{characters}. It is easy to prove that if \(R\) is any reciprocant,
\[(2tb - 3a^2)\delta_aR + (2tc - 4ab)\delta_bR + (2td - 5ac)\delta_cR + \ldots\]
will also be a reciprocant of the same character as \(R\). Thus, starting with the reciprocant \(a\), we can get an infinite sequence of mixed reciprocants. The reciprocants so obtained will not in general be irreducible; but even without reducing them, we can see at once from their form that every reciprocant, pure or mixed, can be expressed as a rational function, and also (if we take \(t\) as unity) as an integral function, of \emph{legitimate} combinations\Fn{I call any combination of reciprocants \emph{legitimate} if it avoids \emph{adding} reciprocants that do not all have the same weight, degree, order, and \emph{character}.} of these quantities.

To find a full set of linearly independent pure reciprocants of given weight, degree, and order (that is, number of letters), we can set up a linear partial differential equation in which \(R\) is the dependent variable and \(a\), \(b\), \(c\), \(\ldots\) are the independent variables. It will express the necessary and sufficient condition for \(R\) to be such a reciprocant and will give us a sure way of solving the problem. Here is how to prove this fundamental theorem.

If, in the equation
\[F(a, b, c, \ldots) = (-1)^{\theta}t^{2\lambda}F(\alpha, \beta, \gamma, \ldots),\]
we give \(y\) the variation \(\epsilon x\), we see that \(a\), \(b\), \(c\), \(\ldots\), and consequently \(F\), remain unchanged. The variations of \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) are easy to find, and the variation of \(t\) is given.

Thus, after a little easy calculation, by equating to zero separately the terms that contain \(t\) and those that do not in the variation of \(t^{2\lambda}F(\alpha, \beta, \ldots)\), we arrive at two equations. One is
\[\left(3a\frac{d}{da} + 4b\frac{d}{db} + 5c\frac{d}{dc} + \ldots\right)F(a, b, \ldots) = 2\lambda F,\]
\NFolio{S4}{244}which expresses the numerical value of \(\lambda\) in terms of the weight and degree of \(F\); the other, if we write
\[\begin{aligned} V = {} & 3a^2\delta_b + 10ab\delta_c + (15ac + 10b^2)\delta_d \\ & + (21ad + 35bc)\delta_e + (28ae + 56bd + 35c^2)\delta_f + \ldots, \end{aligned}\]
is
\[VR = 0.\]

To see the rule for the numerical coefficients in \(V\), let us write down the sequences of coefficients of \((1 + x)^i\), starting with \(i = 4\); let us divide each \emph{central} coefficient into two equal parts and suppress the latter half of each of the resulting sequences of numbers. We then get the table:
\[\begin{array}{ccccc} 1 & 4 & 3 & & \\ 1 & 5 & 10 & & \\ 1 & 6 & 15 & 10 & \\ 1 & 7 & 21 & 35 & \\ 1 & 8 & 28 & 56 & 35 \\ \hdotsfor{5} \end{array}.\]

Discarding the first two columns gives the numbers that appear in the formula.

This proves that \(VR = 0\) is a necessary condition for \(R\) to be a reciprocant. But we must also prove that it is sufficient. Let \(D\), then, be the value of \(F(a,\penalty300  b,\penalty300  \ldots) - t^{2\lambda}F(\alpha,\penalty300  \beta,\penalty300  \ldots)\), expressed as a function of \(a\), \(b\), \(c\), \(\ldots\) alone. Thus \(D\) will be a function of the same form as \(F(a, b, \ldots)\).

We suppose that
\[\Delta D = 0;\]
that is, the variation of \(D\) produced by substituting \(x + \epsilon y\) for \(x\) is zero by virtue of the equation \(VR = 0\).

Let us give \(y\) an arbitrary variation to \(y + \eta u\). If \(D\) then becomes \(D'\), the variation of \(D'\) will be zero when we substitute \(x + \epsilon y + \epsilon\eta u\) for \(x\), and consequently when we substitute \(x + \epsilon y\) for \(x\). We shall therefore have
\[\Delta D' = 0,\]
and, taking the difference between the variations of \(D\) and \(D'\), we get
\[\Delta\left(u'\frac{d}{da}D + u''\frac{d}{db}D + u'''\frac{d}{dc}D + \ldots\right) = 0.\]

Therefore, since the form of \(u\) is arbitrary, we must have
\[\Delta\frac{d}{da}D = 0,\quad \Delta\frac{d}{db}D = 0,\quad \ldots.\]
By reasoning about \(\frac{d}{da}D\), \(\frac{d}{db}D\), \(\ldots\) as we did about \(D\), we see that the \(\Delta\) of each of the second differential derivatives of \(D\) will be zero. By \NFolio{S4}{245}continuing the same calculation, we plainly find that the \(\Delta\) of a derivative of \(D\) of any order with respect to \(a\), \(b\), \(c\), \(\ldots\) will be zero.

Therefore \(D\) is zero. For if it were not, and contained any term at all, whether its letters were distinct or identical, we could single out one of these letters and differentiate \(D\) with respect to all the others. We should then find that the \(\Delta\) of the letter singled out, that is, of \(\delta_xy\), \(\delta_x^2y\), \(\ldots\), was zero when we substituted \(x + \epsilon y\) for \(x\), which is absurd. Thus we see that when \(\Delta D = 0\), that is, when \(VR = 0\), \(D = 0\), which was to be proved.

Let \(\omega\), \(i\), \(j\) be the weight, degree, and order of any reciprocant. Just as the number of linearly independent forms for subinvariants is given by \((\omega; i, j) - (\omega - 1; i, j)\), where in general \((\omega; i, j)\) means the number of partitions of \(\omega\) into \(i\) parts, none greater than \(j\), so we see that, by virtue of the equation \(VR = 0\), the number of linearly independent reciprocants is given by the formula
\[(\omega; i, j) - (\omega - 1; i + 1, j).\]

\ShortRule
My long exile in America will explain, I hope, how I could have been unaware that M. Halphen's differential invariants were identical with the forms I have called \emph{pure reciprocants}. M. Halphen's truly remarkable work needs no praise from me and will already have been crowned with the admiration of every geometer worthy of the name.

I believe, however, that the aim and course of my researches in this field differ enough from M. Halphen's to justify printing in the \emph{Comptes Rendus} my discussion of the theory as a theory of algebraic forms. If I am not mistaken, M. Halphen, if he discovered it, made no use of the partial differential equation I gave, which serves to establish the marvelous parallel between differential invariants and ordinary semi-invariants.

Moreover, he had no occasion to mention the forms I call \emph{orthogonal mixed reciprocants}, which are not included in the definition of \emph{differential invariants} and are essential to explaining the quasi-metric singularities of curves.

\ShortRule
We recall that we agreed to use the word \emph{reciprocant} (without qualification) to mean a form of this kind that does not contain \(t\) (that is, \(\frac{dy}{dx}\)), and we found that the number of linearly independent reciprocants of degree \(i\), extent \(j\) (that is, containing \(j + 1\) distinct letters), and weight \(\omega\) is given by the formula
\[(\omega; i, j) - (\omega - 1; i + 1, j),\]
where in general \((l; m, n)\) means the number of partitions of \(l\) into \(m\) parts or a \NFolio{S4}{246}smaller number than \(m\), none of them greater than \(n\). Thus, when \(m\) is greater than \(l\), \((l; m, n)\) means the same thing as \((l; l, n)\), for both are equivalent to \((l; \infty, n)\). Consequently,
\[(i; i, j) - (i - 1; i + 1, j) = (i; i, j) - (i - 1; i, j),\]
which will always be positive when \(i\) and \(j\) are both greater than unity. And since \(a\), which is of degree 1, is a reciprocant, it follows that for any given degree reciprocants always exist (for we can set \(\omega = i\)), but in finite number: as \(\omega\) grows, \((\omega - 1; i + 1, \infty)\), beyond a certain value of \(\omega\), will necessarily become greater than \((\omega; i, \infty)\). We can write \((l: m)\) for what \((l; m, n)\) becomes when \(n = \infty\), and then \((\omega: i) - (\omega - 1: i + 1)\) gives the number of linearly independent reciprocants of weight \(\omega\) and degree \(i\) without further restriction. Thus we shall find that of degree 1 there is only one reciprocant, of weight 0; of degree 2, only one, of weight 2; of degree 3, two, of weights 3 and 4 respectively; and so on.

We shall find that for a given \(j\), except when \(j = 1\), there is always a reciprocant that contains all \(j + 1\) letters and, moreover, has a term that is the product of the last letter and a power of \(a\). These forms, which may be called \emph{protomorphs}, are analogous to the forms \(a\), \(ac - b^2\), \(a^2d + \ldots\), \(ae + \ldots\) familiar from the theory of subinvariants. For reciprocants these protomorphs will be \(a\), \(ac\), \(\ldots\), \(a^2d\), \(\ldots\), \(a^2e\), \(\ldots\), \(a^3f\), \(\ldots\), \(a^3g\), \(\ldots\), and so on.

Obviously \emph{any} rational function of the letters can, by successive substitutions, be expressed as a rational function of the protomorphs and of \(b\), divided by a power of \(a\). Let \(R\), then, be any reciprocant. We shall have
\[a^2R + P + Qb + \ldots + Jb^i = 0,\]
where \(P\), \(Q\), \(\ldots\), \(J\) are themselves reciprocants. If we operate on this equation \(i\) times with our operator \(V\), we see that we get \(a^{2i}J = 0\). Thus \(J\) is zero, and we see in this way that all the terms \(Q\), \(\ldots\), \(J\) disappear and that \(R\) (on setting \(a = 1\)) becomes a rational integral function of the protomorphs. We are going to apply this fundamental principle, common to the two theories of subinvariants and reciprocants, to find the irreducible forms (the \emph{Grundformen}) of reciprocants of orders 2, 3, 4.

Let \(j = 2\), \(i = 2\), \(\omega = 2\), and suppose that the reciprocant \(R\) is \(\lambda ac + \mu b^2\). We get
\[VR = (3a^2\delta_b + 10ab\delta_c)R = (6\mu + 10\lambda)a^2b = 0.\]

Therefore \(-\lambda : \mu :: 3 : 5\), and we get the reciprocant \(3ac - 5b^2\)\Fn{It is well to notice that \(3ac - 5b^2 = 0\), that is,
\[3\frac{d^2y}{dx^2}\frac{d^4y}{dx^4} - 5\left(\frac{d^3y}{dx^3}\right)^2 = 0,\]
indicates, when this equation holds for the coordinates of a point on any curve, that the point \((x, y)\) is a supraparabolic point, that is, one at which a parabola passes through 5 consecutive points instead of only 4.}.

\NFolio{S4}{247}Let us pass to the case \(j = 3\), \(i = 3\), \(\omega = 3\), and put
\[R = \lambda a^2d + \mu abc + \nu b^3.\]
We shall have
\[\begin{aligned} VR &= (3a^2\delta_b + 10ab\delta_c + (15ac + 10b^2)\delta_d)R \\ &= (3\mu + 15\lambda)a^3c + (9\nu + 10\mu + 10\lambda)a^2b^2 = 0. \end{aligned}\]
Therefore we shall have
\[\mu = -5\lambda,\quad 9\nu = 40\lambda,\]
so that we may write
\[R = 9a^2d - 45abc + 40b^3.\]
We recognize at once that \(R = 0\) is the differential equation of a conic given by Monge and rediscovered by M. Halphen, and that
\[9(\delta_x^2y)^2(\delta_x^5y) - 45\delta_x^2y\delta_x^3y\delta_x^4y + 40(\delta_x^3y)^3 = 0\]
expresses the condition for the point \((x, y)\) of any curve to be a point of inflection of the second order, that is, a point at which a conic passes through six consecutive points. The number of these points can be found as a linear function of \(n\), the order of a given curve, by applying to this equation a transformation analogous to the one by which we pass from the system \(y = 0\), \(\frac{d^2y}{dx^2} = 0\) to the equivalent but purified system \(\phi = 0\); \(H\phi = 0\)\Fn{For a cubic, the number of these points of inflection of the second order is twenty-seven. It is easy to prove that they are the intersections of the curve with its covariant of \emph{deg-order} 12.9. \NPar We see at once, from our known theory of \emph{geometrical residues}, that these twenty-seven points are the points on the cubic where it is met by the nine pencils of tangents that can be drawn from the nine ordinary points of inflection. For any one of these points must be such that its derivative of index 5 coincides with the point itself. We shall therefore have \(1, 1 = 1, 5\), that is, \(2 = 4\), which means that the tangential of the point is a point of inflection, as was to be proved. \NPar Let me say in passing that the same theory of residuation tells us that the fixed point \(Q\) at which a given cubic is cut by any other cubic sharing 8 consecutive points with the first at a given point \(P\) is the third tangential of \(P\), and may be called its \emph{satellite}. When the satellite coincides with its primary, if we use the canonical form for the moment to express the given cubic and call the coordinates of the primary \(x\), \(y\), \(z\), then those of the satellite will be (according to our theory set out in the \emph{American Journal of Mathematics}) \(x\), \(y\), \(z\) multiplied respectively by rational functions of \(x^3\), \(y^3\), \(z^3\), each of degree 21. \NPar It has long been known that there are 72 primaries that coincide with their satellites (not counting the nine inflections).}.

Let us pass to the case \(j = 4\), \(i = 3\), \(\omega = 4\), and write
\[R = \lambda a^2e + \mu abd + \nu ac^2 + \pi b^2c.\]
We shall have
\[V = 3a^2\delta_b + 10ab\delta_c + (15ac + 10b^2)\delta_d + (21ad + 35bc)\delta_e,\]
and, on setting \(VR = 0\) and equating the coefficients of \(a^3d\), \(a^2bc\), \(ab^3\) separately to zero, we get the equations
\[21\lambda + 3\mu = 0,\quad 35\lambda + 15\mu + 20\nu + 6\pi = 0,\quad 10\mu + 10\pi = 0,\]
\NFolio{S4}{248}and so we may write
\[R = 5a^2e - 35abd + 7ac^2 + 35b^2c.\]

Here, then, is the system of protomorphs for all orders up to and including the fourth:
\[a,\tag{1}\]
\[3ac - 5b^2,\tag{2}\]
\[9a^2d - 45abc + 40b^3,\tag{3}\]
\[5a^2e - 35abd + 7ac^2 + 35b^2c.\tag{4}\]

By combining the cube of the second with the square of the third and dividing by \(a\), we get the form for the cubic (analogous to the discriminant), but of higher degree,
\[\left.\begin{aligned} & 405a^3d^2 - 4050a^2bcd + 1728a^2c^3 \\ & + 1585ab^2c^2 + 3600ab^3d - 18000b^4c\FnM{en415}. \end{aligned}\right\}\tag{5}\]\FnT{en415}{This function, equated to zero, expresses that \(x\), \(y\) are the coordinates of a point through which we can draw a \emph{cubic} parabola having 6 consecutive points in common with the curve whose coordinates are \(x\), \(y\).}.

By combining the product of (2) and (4) linearly with (5), we get
\[\left.\begin{aligned} & 4800a^2ce - 8000ab^2e - 2835a^2d^2 - 5376ac^3 \\ & - 5250abcd + 30800b^3d + 11305b^2c^2. \end{aligned}\right\}\tag{6}\]

If we keep to the letters \(a\), \(b\), \(c\), \(d\), forms (1), (2), (3), (5) will make up a complete system of \emph{Grundformen}. If we admit the new letter \(e\), (5) is no longer irreducible, and the complete system of \emph{Grundformen} consists of forms (1), (2), (3), (4), (6).

All this goes exactly as it does for subinvariants with the same letters. The weights of the forms are the same in the two systems, and the only essential difference is that each of the last three forms rises by one degree in passing from the system of subinvariants to that of reciprocants.

We must add a few words about mixed reciprocants, which fall into two kinds, homogeneous and heterogeneous. An example of the first kind is the Schwarzian derivative \(2tb - 3a^2\), which, when equated to zero, gives no singularity of any kind but means only that at the point \((x, y)\) we can draw a conic that will pass through four consecutive points with its two asymptotes parallel to the axes. Another example is the form \(tc - 5ab\). An example of the other class is the familiar form \((1 + t^2)b - 3ta^2\), whose vanishing (provided \(x\), \(y\) are \emph{rectangular} coordinates) means that the point \((x, y)\) is a point of maximum or minimum curvature.

\ShortRule
\NFolio{S4}{249}We remarked in passing that the equation
\[(1 + t^2)b - 3ta^2 = 0\]
indicates a singularity at the point whose coordinates are the \(x\), \(y\) implicit in the \(t\), \(a\), \(b\) of the equation.

But for this to be true, we must impose the restriction that \(x\), \(y\) are \emph{rectangular} coordinates.

We may call any mixed reciprocant an \emph{orthogonal reciprocant} if it has the property of remaining unchanged (except for the introduction of a power of \(t\)) when we apply an orthogonal linear transformation to \(x\) and \(y\). With this convention, it is easy to prove that the derivative with respect to \(t\) of an orthogonal reciprocant is itself a reciprocant, either pure or mixed. The converse is also true, so we have the following beautiful theorem:

\emph{If \(R\) and \(\frac{dR}{dt}\) are both reciprocants, then \(R\) is an orthogonal reciprocant.}

For example, the reciprocant we cited above has the Schwarzian \(2tb - 3a^2\) as its derivative with respect to \(t\); it is therefore an orthogonal reciprocant. And indeed it expresses that at the point \((x, y)\) where the equation \((1 + t^2)b - 3ta^2 = 0\) holds, we can fit a circle that will have third-order contact with the curve whose coordinates are \(x\) and \(y\). The Schwarzian itself, on the other hand, does not correspond to any singularity, for its derivative with respect to \(t\), that is, \(2b\), is not a reciprocant.

Similarly, we found that on integrating the reciprocant \(2tc - 10ab\) with respect to \(t\), between the limits \(t\) and \(-c - 15a^3\), the resulting form
\[(t^2 + 1)c - 10abt + 15a^3\]
will be a reciprocant, and consequently an orthogonal reciprocant. Thus the equation
\[(1 + t^2)c - 10abt + 15a^3 = 0\]
will be the condition for a singularity of the curve \(f(y, x) = 0\) that has to do with the circular points at infinity\Fn{Mr. James Hammond, whose fine and important discoveries in the invariantive theory of binary forms are well known, found the integral of this equation, which we gave in an inaugural address delivered before the University of Oxford and shortly to be published in the English journal \emph{Nature}.}. Perhaps it will turn out that the integral with respect to \(t\) of any mixed reciprocant, taken between suitable limits, will necessarily lead to an orthogonal reciprocant. The singularities of a curve can be divided into three classes. Those of the first class will be projective and can equally well be defined by covariants of ternary forms or by pure reciprocants; \NFolio{S4}{250}those of the second class will not be projective but will have to do only with the line at infinity. Singularities of this class can be expressed by pure reciprocants but not by covariants of ternary forms. There remain those of the third class, which are not only nonprojective but quasi-metric in character, that is, they have to do with the circular points at infinity. The vanishing of orthogonal reciprocants marks the singularities of this class. Mixed reciprocants that are neither pure nor orthogonal, like Mr. Schwarz's, for example, will not correspond to any of these three kinds of singularity. But although they do not represent an invariant property of a curve, they will often, perhaps always, serve as the basis of orthogonal reciprocants, that is, they will be the derivatives of the latter with respect to \(t\).

The scale of \emph{protomorphs} plays so important a part in finding the irreducible forms, both in the theory of pure reciprocants and in that of subinvariants, that it seems to us indispensable to give a rigorous proof of its existence in both theories.

1st. As for subinvariants, let \(j\) be the order (that is, \(j + 1\) the number of letters under consideration). If \(j\) is even, we know the invariantive forms \(ac + \ldots\), \(ae + \ldots\), \(ag + \ldots\), and we can pass to the case in which \(j\) is odd. In that case, the number of subinvariants of weight \(j\) and degree 3 will be
\[(j; 3, j) - (j - 1; 3, j).\]

But we must prove that there is a form of this type in which the coefficient of the product of \(a^2\) and the last letter is not zero.

Now I say that the number of forms of the supposed type that do not contain that letter will be
\[(j; 3, j - 1) - (j - 1; 3, j - 1).\]

But
\[(j - 1; 3, j) = (j - 1; 3, j - 1),\]
and obviously
\[(j; 3, j) - (j; 3, j - 1) = 1,\]
for the partitions counted by \((j; 3, j)\) include all those counted by \((j; 3, j - 1)\) and, in addition, the partition made up of \(j\) together with zeros.

Consequently there is a subinvariant one of whose terms is the product of \(a^2\) and the last of the letters under consideration.

2nd. As for pure reciprocants of order \(j\), we have already proved that we can satisfy the inequality
\[(j; x, j) - (j - 1; x + 1, j) > 0\]
by giving \(x\) a certain value no greater than \(j - 1\). To prove that there will be a pure reciprocant that actually contains a term consisting of \NFolio{S4}{251}\(a^{x-1}\) multiplied by the last letter, we can reason in precisely the same way as in the preceding case. And since
\[(j; x, j) - (j - 1; x + 1, j)\]
exceeds the value of \((j; x, j - 1) - (j - 1; x + 1, j - 1)\) by unity, we can conclude with certainty that there is a protomorph of order \(j\).

In general we can find several values of \(x\) that make \((j; x, j) - (j - 1; x + 1, j)\) positive. Among the forms corresponding to these values, it is convenient to take as the \emph{protomorph} par excellence any one for which the value of \(x\) satisfying the inequality is a minimum. When the last letter comes before \(h\), there is only one that answers to this definition. Thus, for example, if \(j = 5\), the inequality
\[(5: x) - (4: x + 1) > 0\]
gives the minimum value \(x = 4\), and with the help of the annihilator
\[3a^2\delta_b + 10ab\delta_c + (15ac + 10b^2)\delta_d + (21ad + 35bc)\delta_e + (28ae + 56bd + 35c^2)\delta_f\]
we get the protomorph
\[45a^3f - 420a^2be - 42a^2cd + 1120ab^2d - 315abc^2 - 1120b^3c.\]
This will help us find all the pure reciprocants of order 5, of which there will be at least as many as there are \emph{Grundformen} of the binary quantic.

In a communication to follow this one, we propose to give the theory of double or multiple reciprocants, those of the pure kind being precisely analogous to the invariants or subinvariants of systems of binary forms.

The theory of pure double reciprocants necessarily includes, as a special case, the study of forms that determine the position of common tangents to two curves and the points of bitangency on a single curve.

In the remark we made in the first Note on the same subject as the present one, about mixed reciprocants of the form
\[[(2tb - 3a^2)\delta_a + (2tc - 4ab)\delta_b + (2td - 5ac)\delta_c + \ldots]^i a,\]
we asserted that every pure or mixed reciprocant can be expressed as a rational function, and moreover (when we set \(t\) equal to unity) as an integral function, of reciprocants of this family. We did not, as we should have, restrict this assertion to homogeneous reciprocants. The proposition needs a certain modification if it is to apply to nonhomogeneous reciprocants, but we do not think it necessary to dwell on that now. We need only point out that the existence of the linear partial differential equation we found for \emph{pure} reciprocants is enough to establish at once that these reciprocants are necessarily, and without any exception, either homogeneous or separable into homogeneous parts, each of which is itself a reciprocant.

\UnitStart{37}{PAPER 37}{37. Note on Schwarzian Derivatives}
\NFolio{S4}{252}\PaperTitle{Note on Schwarzian Derivatives}
\SourceLine{\emph{Messenger of Mathematics}, \textsc{xv}. (1886), pp. 74--76.}
\textsc{Reading} with great pleasure and profit Mr Forsyth's masterly treatise on Differential Equations (in my opinion the best written mathematical book extant in the English language), it occurred to me to find an easy proof of the fundamental and striking identity concerning Schwarzian derivatives, from which all others are immediate consequences, namely \((y,\penalty300  x) - (z,\penalty300  x) = \left(\frac{dz}{dx}\right)^2(y,\penalty300  z)\), where\Sic{274} one of which is, it may be observed, that \((y, x)\) like \(y''\) has the property of remaining a factor of what it becomes when \(x\) and \(y\) are interchanged; a persistent factor, so to say, of its altered self. I will return to this point subsequently, my present concern is to give a natural proof of the above striking identity; to do this, it will be sufficient to show that (considering \(y\), \(z\), \(x\), the two former as fixed, and the last as a variable function of a common variable) \(\frac{(y, x) - (z, x)}{\left(\frac{dz}{dx}\right)^2}\) does not vary when \(x\) becomes \(x + \epsilon\phi(x)\) where \(\epsilon\) may be regarded as infinitesimal\Fn{It is easy to see \emph{à priori} that if the theorem is true, it can only be so in virtue of \((y, x)\) when \(x\) receives an infinitesimal\Sic{275}, becoming of the form \[(1 - 2\theta)(y, x) + \lambda\theta'',\] as is subsequently shown to be the case in the text.}. For then this must remain true by successive accumulation when \(x\) becomes any function whatever of itself, and accordingly making \(x = z\) we obtain \((y, z)\) as the value of the invariable quotient as was to be shown. Call \(\epsilon\delta\phi x = \theta\), then using dashes to denote differentiation \emph{quâ} \(x\), and a parenthesis to signify the augmented value of the derivatives, we obtain
\[\begin{aligned} (y') &= y' - \theta y', \\ (y'') &= y'' - 2\theta y'' - \theta'y', \\ (y''') &= y''' - 3\theta y''' - 3\theta'y'' - \theta''y'. \end{aligned}\] \NFolio{S4}{253}Hence
\[\begin{aligned} (y'y''') &= y'y''' - 4\theta y'y''' - 3\theta'y'y'' - \theta''y'^2, \\ \frac{3}{2}(y''^2) &= \frac{3}{2}y''^2 - 6\theta y''^2 - 3\theta'y'y'', \\ (y')^2 &= y'^2 - 2\theta y'^2, \\ ((y, x)) &= (1 + 2\theta)\{(y, x) - 4\theta(y, x)\} - \theta'' \\ &= (1 - 2\theta)(y, x) - \theta'', \end{aligned}\]
and
\[((y, x) - (z, x)) = (1 - 2\theta)[(y, x) - (z, x)].\]
Hence
\[\left(\frac{(y, x) - (z, x)}{\left(\frac{dz}{dx}\right)^2}\right) = \frac{(y, x) - (z, x)}{\left(\frac{dz}{dx}\right)^2},\]
that is, the right-hand expression does not change, when \(y\), \(z\) remaining fixed forms of function, \(x\) passes from one form of function of the independent variable to another; as was to be shown.

From what precedes, it appears that if \(y\), \(z\), \(x\) be regarded as functions of \(t\), then \(\{(y, x) - (z, x)\}\left(\frac{dx}{dt}\right)^2\) is a constant function in the sense that it remains unaltered, whatever function \(x\) may be of \(t\), or which is the same thing if \(y\) and \(z\) functions of \(x\) when expressed as functions of \(x'\) (any function of \(x\)) are written \(y'\), \(z'\), then \((y', x') - (z', x')\) is identical with \((y, x) - (z, x)\), save as to a \emph{factor} which depends only on the form of the \emph{substitution} of \(x'\) for \(x\). Hence to all intents and purposes, any function of the differences of the Schwarzian derivatives of any system of functions of the same variable, in respect thereto, is (in a sense comprising, but infinitely transcending the sense in which that word is used in Algebra) a \emph{covariant} of the system.

\textsc{Addendum.}---Let us for the moment call functions of \(x\), \(y\) which either remain unaltered or only change their sign when \(x\) and \(y\) are interchanged self-reciprocating functions.

The first case of the kind is \(\frac{y''}{y'^{\frac{3}{2}}}\), the next is \(\frac{y'y''' - y''^2}{y'^2}\Sic{276}\), and obviously a very general one of this sort will be the function
\[\left(\frac{1}{y'^{\frac{1}{2}}}\frac{d}{dx}\right)\Sic{277}\log y'.\]

For greater simplicity, let us call the \emph{numerator} of any such function when expanded and brought to the lowest possible common denominator, a \emph{reciprocant}, the highest index of differentiation which such reciprocant contains its \emph{order}, and the number of factors in each term its \emph{degree}. Then in any reciprocant so formed the degree is always just one unit less than the order: but as a matter of fact the function so obtained is in general not irreducible, so that its degree may be depressed, and it becomes a question of much interest to form the scale of degrees of reciprocants of this sort. For the \NFolio{S4}{254}orders 2, 3, 4, 5, 6 the degrees in question are respectively 1, 2, 2, 3, 3. Calling the successive derivatives of \(y\), \(a\), \(b\), \(c\), \(d\), \(\ldots\), they will be found to be
\[\begin{gathered} a, \\ b, \\ 2ac - 3b^2, \\ ad - 5bc, \\ 2a^2e - 15acd - 10ad^2\Sic{278} + 35b^2c, \\ 2a^2f - 21abc - 35acd + 60ab^2d\Sic{279} + 110bc^2, \end{gathered}\]
where each form is obtained by operating upon the preceding one with the operator \(a(b\delta c + c\delta d + d\delta e\Sic{280} + \ldots) - \lambda b\) (\(\lambda\) meaning half the weight + the degree of the operand), combining the result of this operation in each \emph{alternate} case with a \emph{legitimate} combination of those that precede, and in that case dividing out by \(a\). I have proved that in this way can be obtained an infinite progression of reciprocants, of which the leading terms (substituting numbers for letters), will be alternately of the forms \(1^i.(2i + 1)\) and \(1^i.(2i + 2)\). Every other reciprocant can be formed algebraically from these primordial forms, as every seminvariant can be obtained from the primordial forms \(a\), \(ac - b^2\), \(a^2d - 3abc + 2b^3\), \(\ldots\). The two theories run in parallel courses, but their relationship is that which naturalists call homoplazy as distinguished from homogeny; I propose to give further developments of this new algebraical theory in a subsequent Note.

\UnitStart{38}{PAPER 38}{38. On Reciprocants}
\NFolio{S4}{255}\PaperTitle{On Reciprocants}
\SourceLine{\emph{Messenger of Mathematics}, \textsc{xv}. (1886), pp. 88--92.}
\textsc{In} a note on Invariant Derivatives in the September number of the \emph{Messenger} I have given a definition and examples of reciprocants.

If in any of the forms at the end of the postscript to the note we restore to \(a\), \(b\), \(c\), \(\ldots\) their values \(\delta_xy\), \(\delta_x^2y\), \(\delta_x^3y\), \(\ldots\) any such function divided by a certain power of \(\delta_xy\) will change its sign, but otherwise remain unaltered when \(x\) and \(y\) are interchanged. The index of that power is the degree added to half the weight and will be called the index of the reciprocant. Any product of \(i\) of such reciprocants will be a reciprocant of the same kind or contrary kind to those in the table (subsequent to \(a\)) according as \(i\) is odd or even. In the latter case the interchange of \(x\) and \(y\) will leave the function absolutely unaltered. Reciprocants which cause a change of sign will be said to be of an odd, those which cause no change of sign of an even character. Any linear function of reciprocants of the same weight, degree, and \emph{character} will be itself a reciprocant of that character, but reciprocants of opposite characters cannot be combined to form a new reciprocant: those of an odd character may be regarded as analogous to skew, those of an even character to non-skew seminvariants; the rule against combining forms of opposite characters becomes superfluous in the case of seminvariants, because those that offer themselves for combination as having the same weight and degree must of necessity be of like character. Any reciprocant being given there is a simple \emph{ex post facto} rule for assigning its character without any knowledge of the mode of its genesis, namely its character is odd or even according as the smallest number of letters other than \(a\) in any of its terms is odd or even. Thus the \emph{character} of a reciprocant whose leading term is \(a^2e\), or \(ab^2e\), or \(abce\) is odd; that of one whose \emph{leading} term is \(abe\) or \(abf\) is even, as is also that of the remarkable reciprocant \(bd\Sic{281} - 5c^2\) in which no power of \(a\) appears.

A further important distinction between the two theories\Fn{That is of reciprocants and invariants.} is that there are two linear reciprocants \(a\) and \(b\) but only one linear seminvariant. As an illustration of the combinatorial \emph{law} of \emph{like character} it will be seen that if we operate upon \(2ac - 3b^2\) with the operator
\[a(b\delta a + c\delta b\Sic{282}) - 3b,\] \NFolio{S4}{256}we obtain a new reciprocant
\[2ad - 10bc\Sic{283} + 9b^3,\]
of which the character is the same as that of \(b^3\), namely both are odd; we may therefore add \(-9b^3\) to the latter expression, and then dividing out by \(2a\) there results the reciprocant \(ad - 5bc\), but we cannot combine \(2ac - 3b^2\) with \(b^2\) because these two reciprocants are of opposite characters.

Again, remembering that \(a\) is of an even and \(b\) of an odd character, the three reciprocants
\[-\frac{45}{4}b^4,\quad 5\Sic{284}(ac - \frac{3}{2}b^2)^2,\quad 3ab(ad - 5bc)\]
are all of an even order\Sic{285}, hence we may add them together and divide the sum by \(a^2\), which gives the new reciprocant \(3bd - 5c^2\) a form not containing the first letter \(a\).

No seminvariant exists, nor, except the one just given \(bd\Sic{286} - 5c^2\), have I been able to discover any other reciprocant in which the first letter does not make its appearance\Fn{Since the above went to press I have made the capital discovery that there are an infinite number of such reciprocants, and that all those of a given weight, extent and degree may be obtained by aid of a certain quadratico-linear partial differential equation.}.

The infinite progression of odd reciprocants with the leading terms
\[ac,\quad ad,\quad a.a.e,\quad a.a.f,\quad a.a.a.g,\quad a.a.a.h,\quad \ldots\]
will easily be seen to exist by virtue of the general theorem that any reciprocant of degree, extent, and weight (say briefly of \emph{dew} \(i\), \(j\), \(w\)) gives birth to two others of the same character as its own, one of \emph{dew} \(i + 1\), \(j + 1\), \(w + 2\), the other of \emph{dew} \(i + 1\), \(j + 2\), \(w + 3\).

For let
\[\frac{1}{2}w + i = \lambda,\]
then denoting the operator
\[b\delta_a + c\delta_b + \ldots \text{ by } \Omega,\]
and the result of the action of \(\Omega\) upon itself \((\Omega\ast)^2\), which is in fact \(\Omega^2 + \Omega_2\) (\(\Omega_2\) meaning \(c\delta_a + d\delta_b + \ldots\)); \((a\Omega - \lambda b)R\) will obviously be a reciprocant of \emph{dew} \(i + 1\), \(j + 1\), \(w + 2\), and will give rise to a second reciprocant
\[\{a\Omega - (\lambda + \frac{3}{2})b\}(a\Omega - \lambda b)R,\]
which is
\[a^2(\Omega\ast)^2\Sic{287} - (2\lambda + \frac{1}{2})ab\Omega R - \lambda acR + (\lambda^2 + \frac{3}{2}\lambda)b^2R;\]
the last term of this being a reciprocant of the same character as the entire expression may be omitted, and dividing out the residue by \(a\) we obtain the second new reciprocant
\[\{a(\Omega\ast)^2 - (2\lambda + \frac{1}{2})b\Sic{288} - \lambda c\}R,\]
which will be of \emph{dew} \(i + 1\), \(j + 2\), \(w + 3\), as was to be shown.

It is easy to see that every reciprocant must be a rational integral function of the forms above stated commencing with \(a\), \(b\), \(2ac - 3b^2\) (whose \emph{dew}'s are alternately of the form \(i\), \(2i - 1\), \(3i - 2\); \(i\), \(i - 2\)\Sic{289}, \(3i - 1\)) divided by some power of \(a\). For if any reciprocant contains only the letters \(a\), \(b\), \(\ldots\) \NFolio{S4}{257}\(h\), \(k\), \(l\), it may be expressed as a rational integral function of the protomorph in which \(l\) first appears and of the letters \(a\), \(b\), \(\ldots\) \(k\) divided by a power of \(a\), and consequently the reciprocant may be so expressed, and continually repeating this process of substitution it follows that the reciprocant will be a rational integer\Sic{290} of the protomorphs exclusively divided by a power of \(a\)\Fn{The proof that every seminvariant is a rational integral function of the protomorphs is very similar: any proposed seminvariant is by the method employed in the text shown to be at worst a function of the protomorphs and of \(b\); but the terms involving any power of \(b\) must disappear because no identical equation can connect seminvariants with a non-seminvariant \(b\). In the text we see in like manner that any given reciprocant may be reduced to the form \(H + K\), where \(H\) and \(K\) are protomorphic combinations of opposite character, so that one of them will disappear.}: this of course will necessarily be found only to contain combinations of like character; we already know the converse that the sum of all combinations of like character of the protomorphs is a reciprocant\Fn{Another general mode of generating a class of reciprocants would be to express any function of \(a\), \(b\), \(c\), \(\ldots\) say \(\phi(a,\penalty300  b,\penalty300  c,\penalty300  \ldots)\) under the form \(\psi(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \ldots)\). The product \(\phi(a,\penalty300  b,\penalty300  c,\penalty300  \ldots)\psi(a,\penalty300  b,\penalty300  c,\penalty300  \ldots)\), or its numerator, will then obviously be a reciprocant. To take a simple example, \[c = \frac{d^3y}{dx^3} = -\frac{\frac{dx}{dy} \cdot \frac{d^3x}{dy^3} - 3\left(\frac{d^2x}{dy^2}\right)^2}{\left(\frac{dx}{dy}\right)^5} = -\alpha\gamma + 3\beta^2 \div \alpha^5.\] \NPar Hence, by the rule laid down, \(c(ac - 3b^2)\), that is, \(ac^2 - 3b^2c\) ought to be a reciprocant, which is right, for it is equal to \((2ac - 3b^2)^2 - 9b^4\) divided by a multiple of \(a\). The law that the factors of seminvariants must be seminvariants cannot be extended to the theory of reciprocants. In this case the factors may some or none of them be reciprocants, and the others on reciprocation exchange forms monocyclically or polycyclically with one another. \emph{I add the remark that this is not true of pure reciprocants, that is, those in which \(\frac{dy}{dx}\) does not appear. Every factor of a pure reciprocant must be itself a reciprocant.}}. If any homogeneous\Sic{291} reciprocant consists of portions of unlike degree (although of the same index) it is obvious that each portion must be itself a reciprocant, for if \(P\), \(P'\), \(P''\) \(\ldots\) be such portions, \(P + P' + P'' \ldots\) must be identical with \(\Pi + \Pi' + \Pi'' + \ldots\) when \(\Pi\), \(\Pi'\), \(\Pi''\) \(\ldots\) are the same functions of \(\alpha\), \(\beta\), \(\gamma\) \(\ldots\) (that is, \(\delta_yx\), \(\delta_y^2x\), \(\delta_y^3x\) \(\ldots\)) that \(P\), \(P'\), \(P''\) \(\ldots\) are of \(a\), \(b\), \(c\) \(\ldots\). If then we make
\[P - a^{2\lambda}\Pi = \Delta,\quad P' - a^{2\lambda}\Pi' = \Delta' \ldots,\]
we have \(\Delta + \Delta' + \Delta'' + \ldots\) identically zero.

But \(P\), \(P'\) \(\ldots\) being of the same index but different degrees must be of different weights, and consequently \(\Delta\), \(\Delta'\), \(\ldots\) are of different weights. Hence we must have \(\Delta = 0\), \(\Delta' = 0\), \&c., as was to be shown.

It follows from this that every reciprocating function whatever may be obtained by an algebraical combination of the protomorphs, and consequently by an algebraical combination of the forms
\[\left(\frac{1}{y'^{\frac{1}{2}}}\delta_x\right)^i\log y',\] \NFolio{S4}{258}and that we should gain nothing in generality by operating with successive operators of the form
\[\left(\frac{1}{y'^{\frac{1}{2}}}\delta_x\phi_1\cdot\right),\quad \left(\frac{1}{y'^{\frac{1}{2}}}\delta_x\phi_2\cdot\right),\ldots\]
where \(\phi_1\), \(\phi_2\), \(\ldots\) are arbitrary functions of \(y' \pm \frac{1}{y'}\) instead of with the simple operator \(\frac{1}{y'^{\frac{1}{2}}}\delta_x\) continually repeated.

The results of using the more general operators would only amount to algebraical combinations of the results obtained from the simple forms
\[\left(\frac{1}{y'^{\frac{1}{2}}}\delta_x\right)^i\log y',\]
where \(i\) may take all values from zero to infinity\Fn{This is not true of homogeneous\Sic{292} reciprocants.}.

As in the case of seminvariants so also reciprocants would in extent\Sic{293} contain only a finite number of ground-forms; but furthermore for reciprocants limited in degree the number of ground-forms will also be finite. Whether reciprocants which are irreducible for a given extent ever cease to be so and become reducible when the order is increased, as is the case with seminvariants, remains to be seen\Fn{I have since found that this \emph{is} true for reciprocants, as for seminvariants.}.

In order to facilitate the verification of the results obtained and to be obtained it may be well to express the successive derivatives of \(x\) in regard to \(y\) in terms of those of \(y\) in regard to \(x\), that is, of \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) in terms of \(a\), \(b\), \(c\), \(\ldots\) as shown in the following short table.
\[\begin{array}{ll} & \div \\ a = \alpha & \alpha^2, \\ b = -\beta & \alpha^3, \\ c = -\alpha\gamma + 3\beta^2 & \alpha^5, \\ d = -\alpha^2\delta + 10\alpha\beta\gamma - 15\beta^3 & \alpha^7, \\ e = -\alpha^3\epsilon + 15\alpha^2\beta\delta + 10\alpha^2\gamma^2 - 105\alpha\beta^2\gamma + 105\beta^4 & \alpha^9, \\ f = -\alpha^4\zeta + 21\alpha^3\beta\epsilon + 35\alpha^3\gamma\delta - 210\alpha^2\beta^2\delta - 280\alpha^2\beta\gamma^2 + 1260\alpha\beta^3\gamma - 945\beta^5 & \alpha^{11}, \\ \left.\begin{aligned} g = {} & -\alpha^5\eta + 28\alpha^4\beta\zeta + 56\alpha^4\gamma\epsilon + 35\alpha^4\delta^2 - 378\alpha^3\beta^2\epsilon - 1260\alpha^3\beta\gamma\delta + 3150\alpha^2\beta^3\delta \\ & - 280\alpha^3\gamma^3 + 6300\alpha^2\beta^2\gamma^2 - 17325\alpha\beta^4\gamma + 10395\beta^6 \end{aligned}\right\} & \alpha^{13}, \end{array}\]
where \(a\), \(b\), \(c\), \(d\), \(e\), \(f\), \(\ldots\) represent the successive derivatives of \(y\) with respect to \(x\); and \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\epsilon\), \(\zeta\), \(\ldots\) of \(x\) with respect to \(y\).

In any subsequent paper on reciprocants in this Journal, I shall make the absolutely necessary transliteration referred to in a preceding footnote, replacing the present letters \(a\), \(b\), \(c\), \(d\), \(\ldots\) by the letters \(t\), \(a\), \(b\), \(c\), \(\ldots\) or possibly, for reasons which carry great weight, by the expressions
\[t,\quad 2a,\quad 2.3b,\quad 2.3.4c,\ldots\]

\UnitStart{39}{PAPER 39}{39. Note on Certain Elementary Geometrical Notions and Determinations}
\NFolio{S4}{259}\PaperTitle{Note on Certain Elementary Geometrical Notions and Determinations}
\SourceLine{\emph{Proceedings of the London Mathematical Society}, \textsc{xvi}. (1885), pp. 201--215.}
A \textsc{curve}, as every one knows, may be regarded as a \emph{locus} of points or as an \emph{assembly} of directions, every point being common to two consecutive directions of the assembly, and every direction to two consecutive points of the locus; the locus is called the \emph{envelop} of the assembly (that is part of the accepted language of geometry), and, conversely, the assembly may be called the \emph{environment} of the locus. So we may regard a surface as an assembly of tangent planes or as a locus of points standing to each other in the relation of envelop and environment, and extend these definitions to space of any number of dimensions.

By a \emph{plasm}, waiting a better word, we may understand a figure analogous to a point-pair in a line, a triangle in a plane, a pyramid in space, etc.; and an \(n\)-gonal plasm or \(n\)-gon will signify a plasm having \(n\) vertices and \(n\) faces themselves \((n - 1)\)-gons.

It is easy and desirable to find the general value of the content of a regular \(n\)-gon, say \(abcde\), all whose edges we may call unity.

If
\[b\beta = \frac{1}{2}ab,\quad c\gamma = \frac{2}{3}c\beta,\quad d\delta = \frac{3}{4}d\gamma \ldots,\]
it is easily seen by an elementary process of integration that \(\beta\), \(\gamma\), \(\delta\) \(\ldots\) are the centres of figure to the successive plasms \(ab\), \(abc\), \(abcd\), \(\ldots\), and, making
\[ba = p_1,\quad c\beta = p_2,\quad d\gamma = p_3 \ldots,\]
each term in \(p_1\), \(p_2\), \(p_3\) \(\ldots\) will be perpendicular to the one which precedes it, so that, if \(V_n\) is the content of the plasm,
\[(1, 2, 3 \ldots n)^2\Sic{294} V_n = p_1p_2 \ldots p_n.\]

\NFolio{S4}{260}Moreover, we shall have
\[p_n^2 = 1 - \left(\frac{n-1}{n}\right)^2 p_{n-1}^2,\]
of which the general integral is
\[p_n^2 = \frac{n+1}{2.n} + C(-)^n \frac{1}{n^2};\]
in the present case, since \(p_1 = 1\), \(C = 0\), so that
\[V_n^2 = \frac{n+1}{(1.2 \ldots n)^2 2^n}.\]

If \(a\), \(b\), \(c\) be the angles of a fixed triangle, and \(A\), \(B\), \(C\) are proportional to the distances of a variable line from \(a\), \(b\), \(c\), respectively, we may denote the line by \(A : B : C\); as regards a variable point, it will presently be seen to be advantageous to denote its proportional coordinates, not, as is rather more usually done, by equimultiples of its distances from the three sides, but as equimultiples of these distances multiplied by the sides of the triangle from which they are measured\Fn{Or rather divided by the distances of these sides from the opposite angles of the fundamental triangle, whose coordinates thus become 1, 0, 0, 0, 1, 0, 0, 0, 1.}; so that, calling these coordinates \(a\), \(b\), \(c\), the image\Fn{If \(F = 0\) is the equation to any \emph{locus} or \emph{assembly}, I call \(F\) the \emph{image}, and such locus or assembly the \emph{object}; to a given image responds in general an absolutely definite object, but, when the object is given, the image is only determined to a \emph{constant} factor \emph{près}.} of the line at infinity becomes \(a + b + c\).

Consider now the universal mixed concomitant (which it will be convenient to call a \emph{mutuant}) \(Aa + Bb + Cc\) (where \(a\), \(b\), \(c\), \(A\), \(B\), \(C\) are used in lieu of the more usual letters \(x\), \(y\), \(z\), \(\xi\), \(\eta\), \(\zeta\)); it will readily be seen that, when \(a\), \(b\), \(c\) vary, and \(A\), \(B\), \(C\) are fixed, the mutuant images the line \(A : B : C\), and that, when \(A\), \(B\), \(C\) vary and \(a\), \(b\), \(c\) are fixed, the mutuant images the \emph{radiant} point \(a : b : c\); that is to say, \(Aa + Bb + Cc = 0\) is true for every point in the point-containing line \(A : B : C\) in the one case, and to every line through the \emph{radiant point} \(a : b : c\) in the other.

Supposing, then, that the two kinds of coordinates are chosen in this manner, we see (what would not be the case if the simple distances were taken) that a form \(F\) and its “polar-reciprocal” \(\phi\) image the self-same curve referred to the self-same fundamental triangle.

These consequences would moreover continue to subsist if, calling the distances of a line from the vertices \(P\), \(Q\), \(R\), and of a point from the sides \(p\), \(q\), \(r\), we took \(\Lambda P : \mathrm{M}Q : \mathrm{N}R\), \(\lambda p : \mu q : \nu r\) for the two sets of coordinates, provided only that \(\lambda\Lambda F = \mu\mathrm{M}G = \nu\mathrm{N}H\); \(F\), \(G\), \(H\) being the distances of the sides from the vertices of the fundamental triangle, in which case the line at infinity would no longer be imaged by \(a + b + c\). I shall, however, adhere in what follows to the convention above laid down. I need hardly add that in like manner, in space taking \(A : B : C : D\) (the distances of a plane from the \NFolio{S4}{261}vertices of a fundamental pyramid) as the coordinate-representation of such plane, and \(a : b : c : d\) (the contents of the volumes which any variable point makes with the respective faces) as the coordinate-representation of such point, the mutuant \(aA + bB + cC + dD\) will be the image of the radiant point \(a : b : c : d\) when the capital letters are the variables, and of the plane \(A : B : C : D\) when the small letters are the variables, meaning of course that \(Aa + Bb + Cc + Dd = 0\) will be true of every point in the plane \(A : B : C : D\) and of every plane through the point \(a : b : c : d\), and, as before, \(F\) and \(\phi\) polar-reciprocals to each other will image the self-same surface (referred to the self-same fundamental pyramid) viewed as a locus or envelop on the one hand, as an assembly or environment on the other.

If \(a\), \(b\), \(c\), \(d\) be used to signify the actual as distinguished from the proportional coordinates of a point, a linear function of these is constant, whereas it is a quadratic function of \(A\), \(B\), \(C\), \(D \ldots\), when used to signify the actual distances of a variable line, plane, \&c., from the vertices of the fundamental plasm which is constant; and it is the principal object of this note to determine the form of this quadratic function, which, as Prof. Cayley was the first to show, may be expressed by the determinant to a matrix standing in close relation to the well-known “invertebrate symmetrical matrix,” the determinant to which represents a numerical multiple of any plasm in terms of its edges, as, for example:
\[\begin{vmatrix} . & ab & ac & ad & 1 \\ ba & . & bc & bd & 1 \\ ca & cb & . & cd & 1 \\ da & db & dc & . & 1 \\ 1 & 1 & 1 & 1 & . \end{vmatrix}\]
where \(ab\), \(ac\), \(bc \ldots\) are used for brevity to signify the measure of absolute distance between \(a\), \(b\), \(a\), \(c\), \(b\), \(c \ldots\), that is, stand for what in ordinary notation would be denoted by \((ab)^2\), \((ac)^2\), \((bc)^2\), \(\ldots\). This may be quoted as the mutual-distance matrix; its determinant, besides representing a numerical multiplier of the squared content of the pyramid when equated to zero, expresses the conditions of the four points \(a\), \(b\), \(c\), \(d\) lying in a plane, the former property being a consequence immediately deducible by \emph{strict} algebraical reasoning from the latter.

That this determinant does image the condition of the plasm to which the points \(a\), \(b\), \(c\), \(d \ldots\) are the vertices, losing one dimension of space, may be shown in a somewhat striking manner as follows. If for a moment we use \(x\), \(y\), \(z\), the distances of any point in the plane of \(abc\) from \(bc\), \(ca\), \(ab\) as coordinates, the equation to a circle circumscribed about \(abc\) will be of the form \(fyz + gzx + hxy\), and, calling the sides of the triangle \(a\), \(b\), \(c\) respectively, \NFolio{S4}{262}\(ax + by + cz\) is constant. Hence, substituting for \(z\) its value in terms of \(x\) and \(y\), the image of the circle may be put under a form in which \(fb\) and \(ga\) will be the coefficients of \(y^2\) and \(x^2\) respectively; but, since \(x\) and \(y\) are \emph{proportional} to the Cartesian coordinates \(y\) and \(x\) respectively, the coefficients of \(x^2\) and \(y^2\) must be equal. Hence \(f : g : h :: a : b : c\), and if now \(ax\), \(by\), \(cz\), instead of \(x\), \(y\), \(z\), be used as the coordinates of the variable point, the image to the circumscribing circle becomes \(\Sigma \frac{ayz}{bc}\), or if we please \(\Sigma a^2yz\), that is, \(\Sigma bcyz\), where \(bc\) stands as convened for \((bc)^2\).

Hence, if \(a\), \(b\), \(c\), \(d\) be the vertices of a pyramid, \(\Sigma abyz\Sic{295}\) will be the image of the circumscribing sphere, for when any coordinate \(t\) is made zero the image becomes that of a circle; and so universally for a plasm of any number of dimensions.

Consider the case of a circle, and suppose that
\[\begin{vmatrix} . & ab & ac & 1 \\ ba & . & bc & 1 \\ ca & cb & . & 1 \\ 1 & 1 & 1 & . \end{vmatrix}\]
vanishes; this means that the line \(x + y + z\) touches the circle
\[abxy + bcyz + cazx.\]
But, if \(x + y + z\) images the line at infinity, it must \emph{cut} this (as it cuts any other circle) in two distinct points, namely, the so-called circular points at infinity. Hence \(x + y + z\) must, when the above determinant vanishes, cease to be the line at infinity, which can only come to pass by the triangle \(abc\) losing a dimension of space, and \(a\), \(b\), \(c\) coming into a straight line, in which case \(x + y + z = 0\), instead of being true of a particular line, is true of every point in the plane.

Just in like manner, if
\[\begin{vmatrix} . & ab & ac & ad & 1 \\ ba & . & bc & bd & 1 \\ ca & cb & . & cd & 1 \\ da & db & dc & . & 1 \\ 1 & 1 & 1 & 1 & . \end{vmatrix}\]
vanishes, unless \(x + y + z + t\) ceases to image the plane at infinity, this plane would touch the sphere \(\Sigma abxy\), that is, would cut it in a pair of straight lines, whereas it intersects it in a circle. Consequently the plasm \(abcd\) must, as before, lose one dimension, and so in general. The content of a plasm vanishes when the mutual-distance determinant does so, and the latter as \NFolio{S4}{263}well as the former may be expressed rationally in terms of ordinary Cartesian coordinates; but the expression for the content (being linear in each set of coordinates) is obviously indecomposable, and must therefore be a numerical multiple of some power of the mutual-distance determinant; a comparison of dimensions shows at once that this power is the square root.

As regards the numerical multiplier, when the plasm has all its edges equal to unity (say a triangle, for example), the mutual-distance determinant becomes
\[\begin{vmatrix} 0 & 1 & 1 & 1 \\ 1 & 0 & 1 & 1 \\ 1 & 1 & 0 & 1 \\ 1 & 1 & 1 & 0 \end{vmatrix},\]
which is easily transformable into
\[\begin{vmatrix} 0 & 1 & 1 & 1 \\ 1 & \bar{1} & 0 & 0 \\ 1 & 0 & \bar{1} & 0 \\ 1 & 0 & 0 & \bar{1} \end{vmatrix},\]
of which the value is \(-3\); and so in general for a regular plasm with \((n + 1)\) vertices; that is, in space of \(n\) dimensions the mutual-distance determinant, say \(D_n\), becomes \((-)^{n+1}(n + 1)\), whereas the \((\text{volume})^2\), say \(V_n^2\), has been shown to be \(\frac{n+1}{2^n(1.2 \ldots n)^2}\).

Hence, universally,
\[D_n = (-)^{n+1} 2^n (1.2 \ldots n)^2 V_n^2.\]
It may be here noticed that, if \(p\) be the perpendicular from any vertex on an opposite face of the plasm whose content is \(V_{n-1}\), we shall have
\[V_{n-1}p = nV_n.\]
Consequently,
\[\begin{aligned} D_{n-1}p^2 &= (-)^n 2^{n-1} \{1.2 \ldots (n-1)\}^2 V_{n-1}^2 p^2 \\ &= (-)^n 2^{n-1} (1.2 \ldots n)^2 V_n^2 = -\frac{1}{2}D_n. \end{aligned}\]

I now pass on to the leading motive of this note, namely, the determination of the connection between the coordinates \(A\), \(B\), \(C \ldots\) drawn from \(a\), \(b\), \(c \ldots\).

It is clear \emph{à priori} that the form of the condition will be in all cases that a homogeneous quadratic function of the distances must be constant. Thus, for example, when there are four points, if \(A\), \(B\), \(C\) be assumed, we may describe three spheres with these quantities as radii, and the fourth point will be determined by means of one of the pairs of tangent planes drawn to them, the particular pair depending on the relative signs attributed to \NFolio{S4}{264}\(A\), \(B\), \(C\). Hence, if \(F(A,\penalty300  B,\penalty300  C,\penalty300  D) = \infty\Sic{296}\) be the general equation, each of the quantities must enter in the second and no higher degree; moreover, since by transporting the plane from which the distances are measured parallel to itself, \(A\), \(B\), \(C\), \(D\) will be all increased by the same quantity, \(F\) must express a function of their differences, and consequently, since any two distances may be interchanged, \(F\) can contain no terms of the first order in the variables, so that \(F = 0\) must amount to the predication of a homogeneous quadratic function of the distances being constant.

Thus, for example, in the case of three points, we have the well-known equation
\[\Sigma(ab)\Sic{297}(A - C)(B - C) = \frac{1}{4}\Sic{298}(abc)^2.\]

Suppose now that \(A\), \(B\), \(C\) are taken in proportions consistent with making
\[\Sigma(ab)^2(A - C)(B - C) = 0.\]

Let \(\Sigma(ab)^2(A - C)(B - C) = P.Q\), where \(P\), \(Q\) are two linear functions of \(A\), \(B\), \(C\); then \(P\), \(Q\) image two radiant points, each of which will have the property that any of its rays is at an infinite distance from \(a\), \(b\), \(c\), or at all events, if it should pass through one of them, from the other two, and it is easy to anticipate that these two points must be the circular points at infinity. That such is the fact is obvious, because (using Cartesian coordinates) the perpendicular distance from any point upon \(x \pm \surd -1.y\) contains zero in its denominator; so that the two points of the absolute may be regarded as the centres of two points\Sic{299} of rays, all of them infinitely distant from the finite region.

But these two points are the intersections of the circumscribing circle with the line at infinity, and consequently their collective equation will be found by taking the resultant of \(\Sigma abxy\), \(\Sigma x\), \(\Sigma Ax\), which is well known to be the determinant of the quadratic function bordered by the coefficients of the two linear ones. Hence the constant quadratic function in \(A\), \(B\), \(C\), namely, \(\Sigma ab(A - B)(A - C)\Sic{300}\), ought to be a numerical multiple of the determinant
\[\begin{vmatrix} . & A & B & C & . \\ A & . & ab & ac & 1 \\ B & ba & . & bc & 1 \\ C & ca & cb & . & 1 \\ . & 1 & 1 & 1 & . \end{vmatrix},\]
as is the case, the value of this determinant being
\[-2\Sigma ab(A - C)(B - C).\]

The same thing may be shown in a more elementary manner as follows. Combining
\[x + y + z = 0, \quad abxy + bcyz + cazx = 0,\] \NFolio{S4}{265}we have
\[acx^2 + (bc + ca - ab)xy + bcy^2 = 0,\]
at each point of the absolute. And, taking \(x_1y_1z_1\), \(x_2y_2z_2\) as the coordinates at these two points, it follows that
\[\begin{gathered} x_1x_2 : y_1y_2 : z_1z_2 : x_1y_2 + x_2y_1 : y_1z_2 + y_2z_1 : z_1x_2 + z_2x_1 \\ :: bc : ca : ab : -bc - ca + ab : -ca - ab + bc : -ab - bc + ca. \end{gathered}\]
And, as the two points will be imaged by
\[x_1A + y_1B + z_1C, \quad x_2A + y_2B + z_2C,\]
respectively, it follows that their collective image will be
\[\Sigma\{bcA^2 + (bc - ab - ac)BC\},\]
which is easily seen to be identical with
\[\Sigma bc(A - B)(A - C).\]
The universal algebraical theorem upon which the first method of proof depends is the well-known one that, if \(Q\) is a quadratic function and \(L_1\), \(L_2\), \(\ldots L_i\) \(i\) linear functions of \(j\) variables, and if \(Q'\) (where \(j\) is not less than \(i + 1\)) is what \(Q\) becomes when \(i\) of its variables are expressed in terms of the rest, then the necessary and sufficient condition of the discriminant of \emph{every} such \(Q'\) vanishing is that the determinant to \(Q\) bordered by the coefficients of the \(i\) linear functions shall vanish. When \(j\) is equal to \(i + 1\), the theorem shows that the resultant of the quadratic and its \(i\) attendant linear functions will be the bordered determinant in question. In the above example we had \(j = 3\), \(i = 2\).

Let us now proceed to apply a similar principle to the case of four points \(a\), \(b\), \(c\), \(d\) in space.

If we take the case\Sic{301} \(x^2 + y^2 + z^2 + t^2 = 0\), any tangent plane to it at \(x'\), \(y'\), \(z'\), \(t'\) will be
\[x'x + y'y + z'z + t't,\]
and, as
\[x'^2 + y'^2 + z'^2 + t'^2 = 0,\]
it follows that every tangent plane will be at infinite distance from any point external to it; and, as this is true wherever the centre of the cone be placed, and all the cones so obtained have the “circle at infinity” in common,---it follows that every tangent plane to the circle at infinity is infinitely distant from any external point in the finite region,---the infinitely-infinite system of planes thus obtained one may regard, if one pleases, as consisting of sheaves of planes whose axes form the environment to the circle at infinity, and will be the correlative to the infinitely-infinite system of points in the plane at infinity, which are infinitely distant from all external planes in the finite region. We see, then, that the coordinates to each such plane must satisfy the condition that, on making \(\Sigma x = 0\) and \(\Sigma Ax = 0\), and expressing any two of the variables \(x\), \(y\), \(z\), \(t\) in terms of the two others, the discriminant \NFolio{S4}{266}of the form then assumed by \(\Sigma abxy\) must vanish, and consequently, as before, the mutual-distance determinant to the points \(a\), \(b\), \(c\), \(d\), bordered with a row and column of units and a row and column consisting of the letters \(A\), \(B\), \(C\), \(D\), will represent to a numerical factor \emph{près} the constant quadratic function of distances, that is, this function will be
\[\begin{vmatrix} . & A & B & C & D & . \\ A & . & ab & ac & ad & 1 \\ B & ba & . & bc & bd & 1 \\ C & ca & cb & . & cd & 1 \\ D & da & db & dc & . & 1 \\ . & 1 & 1 & 1 & 1 & . \end{vmatrix},\]
and obviously a similar algebraical conclusion will continue to apply, whatever may be the number of points \(n\) in a space of \(n - 1\) dimensions.

As regards the value of the constant, in any case, that may be obtained by taking a face of the plasm as the \emph{term} (line, plane, etc.) from which the distances \(A\), \(B\), \(C \ldots\), are measured; that is, we may make \(B = 0\), \(C = 0\), \(D = 0 \ldots\), provided we make \(A\) equal to the perpendicular from \(a\) on the opposite face. The value of the bordered determinant then becomes the \emph{negative} of the squared perpendicular from \(a\) on \(bcd \ldots\) multiplied by the mutual-distance determinant to \(bcd \ldots\); that is, by virtue of what has previously been shown, will be half of the mutual-distance determinant of \(abcd \ldots\).

Hence the complete relation between \(A\), \(B\), \(C\), \(D\) may be exhibited by making
\[\begin{vmatrix} -\frac{1}{2} & A & B & C & D & . \\ A & . & ab & ac & ad & 1 \\ B & ba & . & bc & bd & 1 \\ C & ca & cb & . & cd & 1 \\ D & da & db & dc & . & 1 \\ . & 1 & 1 & 1 & 1 & . \end{vmatrix} = 0,\]
and similarly for any number of points.

Professor Cayley has obtained the same result by a more direct but not more instructive process, as follows. Taking, by way of example, three points, \(A + k\), \(B + k\), \(C + k\), (where \(k\) is infinite,) may be regarded as the distances of \(a\), \(b\), \(c\) from a fourth point at an infinite distance, and accordingly we may write
\[\begin{vmatrix} . & ab & ac & (A + k)^2 & 1 \\ ba & . & bc & (B + k)^2 & 1 \\ ca & cb & . & (C + k)^2 & 1 \\ (A + k)^2 & (B + k)^2 & (C + k)^2 & . & 1 \\ 1 & 1 & 1 & 1 & . \end{vmatrix} = 0.\] \NFolio{S4}{267}For the \emph{gnomon} bordering the square formed by the small letters and dots, we may substitute
\[\begin{vmatrix} . & . & . & 2kA + A^2 & 1 \\ . & . & . & 2kB + B^2 & 1 \\ . & . & . & 2kC + C^2 & 1 \\ 2kA + A^2 & 2kB + B^2 & 2kC + C^2 & -2k^2 & 1 \\ 1 & 1 & 1 & 1 & . \end{vmatrix},\]
without altering the value of the determinant, which therefore, remembering that \(k\) is infinite, is in a ratio of equality to \((2k)^2\) multiplied into the determinant
\[\begin{vmatrix} . & ab & ac & A & 1 \\ ba & . & bc & B & 1 \\ ca & cb & . & C & 1 \\ A & B & C & -\frac{1}{2} & . \\ 1 & 1 & 1 & . & . \end{vmatrix}.\]
This last determinant therefore must vanish, agreeing with what has been shown above by a more purely geometrical method\Fn{As a corollary, we may infer, from the vanishing of this determinant, that, using the notation previously employed, \[\frac{D_n}{V_n^2} = -\frac{1}{2}\Sic{302}n^2 \frac{D_{n-1}}{V_{n-1}^2},\] and consequently that \[D_n = -(2\Sic{303})^n (1.2 \ldots n)^2 V_n^2,\] and that thus the content of a regular plasm with unit edges and \((n + 1)\) vertices is \[\frac{n+1}{2^n(1.2 \ldots n)^2}, \text{ namely, } \frac{3}{16}, \frac{1}{72}, \frac{5}{9.2^{10}} \ldots\] for triangle, pyramid, plu-pyramid, etc.}. I will now proceed to develop this determinant deprived of its constant term, expressing it as a function of the differences of the capital letters.

It is obvious that it may be expressed as a sum of terms of which each variable part will be of one or the other of these three forms
\[(A - B)^2, \quad (A - B)(A - C), \quad (A - B)(C - D);\]
and accordingly we may distribute the totality of the terms of the constant function of difference into three families depending on the form of the variable argument.

In general, if we consider any \emph{invertebrate} symmetrical determinant expressed by the \emph{umbral} notation
\[\begin{vmatrix} aa & ab & ac & \ldots & al \\ ba & bb & bc & \ldots & bl \\ \ldots & \ldots & \ldots & & \ldots \\ la & lb & lc & \ldots & ll \end{vmatrix},\] \NFolio{S4}{268}where \(aa = bb = cc = ll \ldots = 0\) and \(pq = qp\), we have this simple rule of proceeding:

Divide the letters \(a \ldots l\) in every possible manner into cyclical sets, each set containing at least two letters.

Any cycle \(a_1a_2 \ldots a_i\) is to be interpreted as meaning
\[a_1a_2.a_2a_3 \ldots a_{i-1}a_i.a_ia_1,\]
which, by virtue of the supposed condition \(ab = ba\), will be the same in whichever direction the cycle is read, the effect of the inversion of the cycle being merely to give the same product over again, written under the form \(a_1a_i.a_2a_1 \ldots a_1\Sic{304}a_{i-1}\).

The cycle of two letters \(a_1a_2\) must be interpreted to mean \((a_1a_2)^2\). If now \(C_1C_2 \ldots C_i\) are cycles of two letters each, and \(\chi_1\chi_2 \ldots \chi_j\) cycles of three or more letters, the total value of the determinant will be
\[\Sigma(-)^{n+i+j} 2^j C_1C_2 \ldots C_i\chi_1\chi_2 \ldots \chi_j.\]

If, the principal diagonal terms remaining zero, the other terms were general, then the expression of the value of the determinant, calling the cycles \(C_1C_2 \ldots C_\nu\), and making no distinction between the case of their being binary or super-binary, would be \(\Sigma(-)^{n+\nu}C_1C_2 \ldots C_\nu\); only it would have to be understood that each cycle of two letters, as \((ab)\), would mean \((ab)^2\), but a cycle of three or more letters, as \((abc)\), would mean \(ab.bc.ca + ac.cb.ba\).

This being premised, it is easy to deduce the following rule for the determination of the \emph{three} different families of terms belonging to the constant determinant of distances, which, to avoid prolixity, must be left to the reader to verify.

\textsc{Family} I.---Omitting any two letters, and forming all possible cyclical products with the remaining \((n - 2)\) letters, if \(C_1C_2 \ldots C_\nu\) be any set thereof, and \(\nu'\) the number of them containing more than two letters, the general term will be \(\Sigma\Sigma(-)^{n+\nu}2^{\nu'}C_1.C_2 \ldots C_\nu(A - B)^2\), \(a\), \(b\) being the two letters which do not occur in the cycles \(C_1C_2 \ldots C_\nu\).

\textsc{Family} II.---Omitting any one letter, and forming with the remaining \(n - 1\) letters, in every possible way, \emph{a chain} \(\chi\) containing two or more letters, and cycles \(C_1C_2 \ldots C_\nu\), then, supposing the chain to be \(bcd \ldots kl\), and understanding by \((\chi)\) the product \(bc.cd \ldots kl\), the general term will be
\[\Sigma\Sigma(-)^{n+\nu}2^{\nu'+1}C_1C_2 \ldots C_\nu(\chi)(A - B)(A - L),\]
\(a\) being the letter which does not appear in the chain or any of the cycles, and \(\nu'\) meaning as before the number of the cycles which contain at least three elements.

\textsc{Family} III.---Form all the letters in every possible way into two \emph{chains} (each containing two or more letters) \(\chi\), \(\chi'\), and into cycles \(C_1\), \(C_2\), \(\ldots C_\nu\); \NFolio{S4}{269}then, supposing the initial and final letters of \(\chi\) to be \(a\), \(h\), and of \(\chi'\) to be \(k\), \(l\), the general term of this family will be
\[2\Sigma\Sic{305}(-)^{n+\nu}2^{\nu'+1}C_1C_2 \ldots C_\nu(\chi)(\chi')\{(A - K)(H - L) + (A - L)(H - K)\}.\]

I subjoin in the following table the \emph{types} of the coefficients of the several families for all the values of \(n\) from 2 up to 7; the vacant cycle ( ) of course means unity, and a cycle \((ab)\) means \((ab)^2\); that is, the \emph{fourth} power of the length \(ab\).

Every cycle enclosed in a parenthesis of three or more letters, will be understood to be affected with a coefficient 2, and for greater brevity the variable part of each term is \emph{left to be supplied.} A round parenthesis indicates a cycle, a square parenthesis a chain.
\Wide{\small}{3pt}{\[\begin{array}{ccc} \text{Number of Letters} & \text{Types} & \text{Name of Family} \\ 2 & (\ ) & \text{1st} \\ 3 & (bc)\Sic{306} & \text{2nd} \\ 4 & -(cd) & \text{1st} \\ \text{„} & 2[bcd] & \text{2nd} \\ \text{„} & 2[ab].[cd] & \text{3rd} \\ 5 & (cde) & \text{1st} \\ \text{„} & -2[bcde] : 2(bc)[de] & \text{2nd} \\ \text{„} & -2[ab][cde] & \text{3rd} \\ 6 & -(cdef) : (cd)(ef) & \text{1st} \\ \text{„} & -2(bcd)[ef] : -2(bc)[def] : -2[bcdef]\Sic{307} & \text{2nd} \\ \text{„} & -2(ab)[cd][ef] : [abc][def] : [ab][cdef]\Sic{308} & \text{3rd} \\ 7 & (cdefg) - (c\Sic{309}d)(efg) & \text{1st} \\ \text{„} & 2(bcde)[fg] : 2(bcd)[efg] : -2(bc)(de)[fg]\Sic{310} 2(bc)[defg] : -2[bcdefg] & \text{2nd} \\ \text{„} & 2(abc)[de][fg] : 2(ab)[cd][efg] : -2[abc][defg] : -2[abcdefg]\Sic{311} & \text{3rd} \end{array}\]}

Thus, for example, the constant function of distances for three points in a plane is \(2\Sigma bc(A - B)(A - C)\); for four points in space is
\[\begin{aligned} &-\Sigma cd\Sic{312}(A - B)^2 + 2\Sigma bc.cd(A - B)(A - D) \\ &\quad + 2\Sigma ab.cd\{(A - C)(B - D) + (A - D)(B - C)\}; \end{aligned}\]
for five points in hyper-space is
\[\begin{aligned} &2\Sigma(cd.de.ec)(A - B)^2 - 2\Sigma(bc.cd.de)(A - B)(A - E) \\ &\quad + 2(bc)^2(de)(A - D)(B\Sic{313} - E) \\ &\quad - 2\Sigma ab.cd.de.ec\Sic{314}\{(A - C)(B - E) + (A - E)(B - C)\}. \end{aligned}\]
The part of the constant function of distances for seven points belonging to the 2nd family of terms will be
\[\begin{aligned} &4\Sigma bc.cd.de.eb.fg(A - B)(A - E)\Sic{315} + 4\Sigma bc.cd.db.ef.fg(A - E)(A - G) \\ &\quad - 2(bc)^2(de)^2fg(A - F)(A - G) + 2(bc)^2(de.ef.fg)(A - D)(A - G) \\ &\quad - 2bc.cd.de.ef.fg(A - B)(A - G). \end{aligned}\]

\NFolio{S4}{270}The number of types in each family for \(n\) points is easily expressible by a generating function.

Obviously in the 1st family this number is the number of ways of resolving \(n\Sic{316}\) into parts none less than 2; that is, it is the coefficient of \(x^{n-2}\) in
\[\frac{1}{1 - x^2.1 - x^3.1 - x^4 \ldots}.\]

In the 2nd family, it is the sum of the number of ways of decomposing \(n - 3\), \(n - 4\), \(\ldots\) into parts none less than 2; that is, it is the coefficient of \(x^{n-3}\) in
\[\frac{1 + x + x^2 + \ldots}{(1 - x^2)(1 - x^3) \ldots}, \text{ that is, in } \frac{1}{(1 - x)(1 - x^2)(1 - x^3) \ldots}.\]

In the 3rd family, if the number of ways of dividing \(r\) into two parts, neither of them less than 2, is called \((r)\), and of dividing \((n - r)\) into any number of parts, none less than 2, is called \([n - r]\), the number of types is \(\Sigma(r)[n - r]\); that is, it is the coefficient of \(x^{n-4}\) in
\[\frac{1 + x + 2x^2 + 2x^3 + 3x^4 + 3x^5 + \ldots}{(1 - x^2)(1 - x^3)(1 - x^4) \ldots}, \text{ that is, in } \frac{1}{(1 - x)(1 - x^2)^2(1 - x^3)(1 - x^4) \ldots}.\]

Hence the total number of types in all three families combined will be the coefficient of \(x^{n-2}\) in
\[\frac{(1 - x)(1 - x^2) + x(1 - x^2) + x^2}{1 - x.1 - x^2.1 - x^3 \ldots}\Sic{317}, \text{ that is, in } \frac{1}{1 - x.(1 - x^2)^2.1 - x^3.1 - x^4 \ldots}.\]

Consequently, the indefinite partitions of 0, 1, 2, 3, 4, 5, 6, 7, \(\ldots\) being 1, 1, 2, 3, 5, 7, 11, 15, \(\ldots\), the series for the type-number will be found by summing all the terms in the odd and even places successively. We thus obtain the series 1, 1, 3, 4, 8, 11, 19, 26, \(\ldots\) for the number of types in the constant-distance function for 2, 3, 4, 5, 6, 7, 8, 9, \(\ldots\) points respectively.

It may be worth while to exhibit the rule for the formation of the constant function of distances under a slightly different aspect.

As before, by the reading of any cycle, understand the product of its successive duads affected with the multiplier \(-1\) or \(-2\), according as the number of letters in the cycle is two or more than two.

By a \emph{modified} reading of a cycle, understand what the reading becomes on substituting for any two duads \(pq\), \(rs\) the product \((P - Q)(R - S)\), as for instance \((A - B)(C - D)\) in lieu of \(ab.cd\), \((A - B)(B - C)\) in lieu of \(ab.bc\), and (which can only happen in the case of a cycle of two letters), \((A - B)(B - A)\), that is, \(-(A - B)^2\) in lieu of \(ab.ba\).

Then, to find the constant function of distances to any given set of letters, we must begin with distributing the letters in every possible way into cycles containing between them two or more letters. Each such combination of cycles we may call a distribution.

\NFolio{S4}{271}In each distribution the cycle is to be taken (each in its turn), and the \emph{sum} of its modified readings is to be multiplied by the product of the readings of the remaining cycles, if there are any. The sum of these sums (or the single sum, if there is but one cycle) is the portion of the quadratic function sought, due to the particular distribution dealt with; and the sum of these double sums, taken for each distribution in succession, is the total value of the function, and will be equal exactly to its representative determinant when the number of letters is odd, and to the same with its sign changed when that number is even.

As an example for five letters \(a\), \(b\), \(c\), \(d\), \(e\), there will be ten distributions of the form \((ab)(cde)\), and twelve distributions of the form \((abcde)\).

From any one of the first ten distributions, as \((ab)(cde)\), by modifying first \((ab)\) and then \((cde)\), we obtain
\[\begin{aligned} &\text{(1)}\quad 2(cd.de.ec)(A - B)(B - A), \\ &\text{(2)}\quad 2(ab)^2\{ce(C - D)(D - E) + dc(D - E)(E - C) + ed(E - C)(C - D)\}. \end{aligned}\]
And from a distribution of the form \((abcde)\) we obtain, by operating on consecutive duads,
\[5 \text{ terms of the form } -2\{cd.de.ea(A - B)(B - C)\},\]
and, by operating on non-consecutive duads,
\[5 \text{ terms of the form } -2\{bc.de.ea(A - B)(C - D)\}\FnM{en416}.\]\FnT{en416}{It will be observed that the distribution \((acbde)\) will give a term \[-2\{cb.de.ea(A - C)(B - D)\},\] in which the literal part \(cb.de.ea\) is equal to the literal part \(bc.de.ea\) in the term above expressed. This is how it comes to pass that the terms of the 3rd family may be grouped in pairs, as stated in the prior mode of arranging the result according to families instead of according to cycles.}
The sum of all the sums of terms due to the twenty-two distributions is the constant function of distances for the five given letters.

In the case of six letters the distributions into cycles will be of four kinds, corresponding to the partitions 6; 4, 2; 3, 3; 2, 2, 2.

The first kind will contain two types of the 3rd family and one of the 2nd family; the second kind will contain one type of each of the three families, and the third and fourth kinds single types of the 2nd and 1st families respectively, thus giving eight distinct types of terms in all, as should be the case according to the rule.

\UnitStart{40}{PAPER 40}{40. On the Trinomial Unilateral Quadratic Equation in Matrices of the Second Order}
\NFolio{S4}{272}\PaperTitle{On the Trinomial Unilateral Quadratic Equation in Matrices of the Second Order}
\SourceLine{\emph{Quarterly Journal of Mathematics}, \textsc{xx}. (1885), pp. 305--312.}
\textsc{In} the May number of the present year of the \emph{London and Edinburgh Philosophical Magazine} (disfigured by numerous errors or inaccuracies) I investigated the number of the solutions of an equation in quaternions or matrices of the second order, belonging to what I term the unilateral class, meaning one in which the coefficients of any actual power of the unknown quantity lie on the same side of it; this number for the Jerrardian Trinomial form I proved \emph{strictly} is \(2i^2 - i\) (\(i\) being the degree of the equation) and with evidence little short of moral certainty \(i^3 - i^2 + i\)\Fn{This article was written and sent to the press many months ago. I have since shown that the number of roots of a general unilateral equation of degree \(i\) in matrices of the order \(\omega\) is the number of combinations of \(i\omega\) things taken \(\omega\) and \(\omega\) together, and consequently for the case of quaternions is \(2i^2 - i\) for the general and not merely for the Jerrardian form. See \emph{Nature}, Nov. 13, 1884.} in the general case where none of the terms are wanting\Fn{I made the assumption that the required number is an analytical function of \(\omega\).}.

But it must be well borne in mind that these numbers only apply when the coefficients are left general, and that for special relations between them some or all of the roots may become either ideal or indeterminate, or some the one and some the other. In all cases of equations in matrices one principal feature of the investigation is, or should be, to determine the equation of condition between the coefficients, in order that the solution may lose or retain its normal form; if we wish to avoid being compelled to enter upon a complicated consideration of exceptions piled upon exceptions, it is necessary to presuppose a certain criterion function to be other than zero; otherwise it is like the opening of Pandora's box, letting loose an almost incalculable train of vexatious inquiries scarcely worth the trouble they give to answer correctly.

\NFolio{S4}{273}Take as an instance the subject of monothetic equations. I have defined a monothetic equation to be one in which all the coefficients are functions of a single matrix, which may be called the base. In such an equation of the degree \(i\) and of the order \(\omega\) in the matrices, we may suppose the unknown quantity to be a function of the base, and then the general formula for expressing a function of a matrix as a rational and integral function of the matrix with the aid of its latent roots, shows that \(i^\omega\) and no more of such roots exist. But this in no manner precludes the possibility of the existence of other roots which are not functions of the base. Thus, for example, in the very simple case of the equation \(x^2 + px = 0\), where \(x\) and \(p\) are quaternions or matrices of the second order, I have shown in the \emph{Comptes Rendus} that besides the four determinate ones, all of which (0 included) may be regarded as functions of \(p\), there are two other \emph{indeterminate} ones, each one containing an arbitrary constant, and neither of them (to use quaternion language) coplanar with the base. Here there is a sort of reversion to the normal case of 3 pairs of roots to an unilateral quadratic, with the modification of two of them having become indeterminate. It becomes then of importance to fix accurately the condition of this normal state of things ceasing to exist. Being intent on the Denumeration theory of the roots in the general quadratic, I did not in the paper cited do this explicitly for the unilateral quadratic, although I gave there my own form of solution. Moreover, there are other features of much interest belonging to the question, which, for the same reason, I omitted to notice. These omissions and shortcomings it is the object of this present article to supply.

Starting with the form \(x^2 - 2px + q = 0\), and for convenience of comparison with Hamilton's formulæ treating \(p\), \(q\) indifferently as matrices or as quaternions, and forming the equation \(x^2 - 2Bx + D = 0\), where \(B\), \(D\) are scalars to be determined, so that \(B = Sx\) and \(D = Tx^2\), we shall have
\[2x = (p - B)^{-1}(q - D).\]

If now we understand by \(b\), \(c\), \(d\), \(e\), \(f\)
\[Sp, Sq, Tp^2, S(VpVq), Tq^2 \text{ respectively},\]
by means of the general formula
\[T\pi^2.(\pi^{-1}\chi)^2 - 2S(V\pi V\chi)(\pi^{-1}\chi) + T\chi^2 = 0\FnM{en417},\]\FnT{en417}{This formula, which I have not met with in Treatises on Quaternions, is a particular case only of the general Theorem in Matrices, that if \[A\lambda^\omega + B\lambda^{\omega-1}\mu + \ldots + L\mu^\omega\] is the determinant to \((\lambda L + \mu M)\), where \(L\) and \(M\) are two matrices of the order \(\omega\) and \(\lambda\) and \(\mu\) two ordinary quantities, then \[A(L^{-1}M)^\omega - B(L^{-1}M)^{\omega-1} \ldots + (-)^\omega L = 0.\]}
[remembering that
\[\begin{aligned} T(p - B)^2 &= d^2\Sic{318} - 2bB + B^2, \\ T(q - D)^2 &= f^2\Sic{319} - 2cD + D^2, \end{aligned}\] \NFolio{S4}{274}and
\[S\{V(p - B)V(q - D)\} = e - bD - cB + BD],\]
we shall obtain
\[4(d - 2bB + B^2)x^2 - 4(e - bD - cB + BD)x + (f - 2cD + D^2) = 0.\]

Hence, writing
\[\begin{gathered} B - b = u, \quad D - c = v, \\ d - b^2 = \alpha, \quad e - bc = \beta, \quad f - c^2 = \gamma, \end{gathered}\]
and comparing with each other the two quadratic equations in \(x\), we may write
\[u^2 + \alpha = \lambda, \quad uv + \beta = 2\lambda(u + b), \quad v^2 + \gamma = 4\lambda(v + c).\]

Eliminating \(v\) from the latter two equations there results
\[-(2\lambda u + 2b\lambda - \beta)^2 + 4\lambda(2\lambda u + 2b\lambda - \beta)u - (\gamma - 4c\lambda)u^2 = 0,\]
and finally writing \(\lambda - \alpha\) for \(u^2\), we obtain
\[(4\lambda^2 + 4c\lambda - \gamma)(\lambda - \alpha) - (2b\lambda - \beta)^2 = 0.\]

There are thus 3 pairs of roots, for to each of the three values of \(\lambda\) correspond two values of \(u\), namely
\[\pm(\lambda - d + b^2)^{\frac{1}{2}},\]
and to each value of \(\lambda\) and \(u\) one value of \(v\), namely
\[2\lambda + \frac{2b\lambda + bc - e}{u}.\]

We have also
\[x = \frac{1}{2}\{(p - b - u)^{-1}(q - D)\},\]
consequently, since \(p^2 - 2bp + d = 0\),
\[x = \frac{(p - b + u)(q - c - v)}{2(b^2 - d - u^2)} = -\frac{(p - b + u)(q - c - v)}{2\lambda}.\]

Thus then we see that \(x\) can only cease to have 6 determinate values when \(\lambda = 0\), and consequently the \emph{Criterion of Normality} is the last term in the equation to \(\lambda\).

This equation, written out at length, is
\[4\lambda^3 + 4(c - b^2 - \alpha)\lambda^2 + (-4c\alpha + 4b\beta - \gamma)\lambda + \alpha\gamma - \beta^2 = 0,\]
that is,
\[4\lambda^3 + 4(c - d)\lambda^2 + (-4cd + 4be - f + c^2)\lambda + (d - b^2)(f - c^2) - (e - bc)^2.\]

Hence the Criterion in question is \((d - b^2)(f - c^2) - (e - bc)^2\) or \(df - c^2d - b^2f - e^2 + 2bce\), which is the discriminant to the quadratic form
\[\lambda^2 + 2b\lambda\nu + 2c\mu\Sic{320}\nu + d\mu^2 + 2e\mu\nu + f\nu^2;\]
this, as I have elsewhere shown, is the Criterion of the matrices \(p\), \(q\)\Fn{When \(p\), \(q\) are regarded as matrices, then \[p^2 - 2bp + d = 0, \quad q^2 - 2cq + f = 0, \quad \frac{1}{2}(pq + qp) - bq - cp + e = 0,\] where \[\lambda^2 + 2b\lambda\nu + 2c\mu\Sic{321}\nu + d\mu^2 + 2e\mu\nu + f\nu^2\] is the determinant to \(\lambda + \mu p + \nu q\).} being \emph{in involution}, that is, of a linear equation existing between the matrices 1, \(p\), \(q\), \(pq\); or if \(p\), \(q\) are regarded as quaternions, it is the condition of the square of \NFolio{S4}{275}the sine of the angle between the vectors of \(p\) and \(q\) vanishing; a condition which of course does not imply the coincidence of the vectors unless accompanied by the futile limitation of such vectors being real.

It admits of easy demonstration by virtue of the foregoing that in the case of the more general equation
\[px^2 + qx + r = 0,\]
the Criterion of Normality will be the discriminant of the ternary quadratic, which is the determinant of
\[pu + qv + rw;\]
this seems to me a very remarkable and noteworthy theorem. When this Criterion does not vanish, the quadratic equation above written must have 3 pairs of determinate roots.

Why they go in pairs and can be found by solving only a cubic instead of a sextic is best seen \emph{à priori} by reverting to the original form \(x^2 - 2px + q = 0\).

It follows from the nature of the process for finding \(B\) and \(D\) that they will be the same for that equation as for the equation \(y^2 - 2yp + q = 0\).

But on writing \(x + y = 2p\) these two equations pass into one another.

Hence each value of \(B\), say \(B_1\), will be associated with another value, say \(B'\), where \(B_1 + B' = 2b\)\Fn{In quaternion phrase, if \(x + y = 2p\), \(Sx + Sy = 2Sp\).\NPar It should be observed, in order to understand what follows in the text, that \(b - B_1 = B' - b\), and that the values of \(B\) must obviously be the same in the equation \(x^2 - 2px + q = 0\) as in the equation \(x^2 - 2xp + q = 0\).}, that is to say, if \(u_1\), namely \(B - b\) is one value of \(u\), then \(b - B\), that is, \(-u_1\) will be another value of \(u\), so that the equation in \(u^2\) ought to be (as it has been shown to be) a cubic.

It might for a moment be supposed that \(\lambda = \alpha = d - b^2\) would lead to a breach of normality on account of the equation \(v - 2\lambda = \frac{2b\lambda + bc - e}{u}\), where \(u^2 = 0\).

This, however, is not the case. For the equation
\[v^2 + \gamma = 4\lambda(v + c)\]
becomes, when \(\lambda = \alpha\),
\[v^2 - 4(d - b^2)v + f - c^2 - 4cd + 4b^2c = 0,\]
so that \(v\) remains \emph{finite}; consequently \(2b\lambda + bc - e\), that is, \(2bd - 2b^3 + bc - e\), must vanish when \(\lambda = d - b^2\), and \(v - 2\lambda\) assumes the form \(\frac{0}{0}\). Obviously then in this case, to the one value \(u = 0\) will be associated the two values of \(v\), say \(v_1\) and \(v_2\), given by the above quadratic, and to \(\lambda = \alpha\) will still correspond two values of \((u, v)\), namely \((0, v_1)\), \((0, v_2)\); where, ideally speaking, the two zeros may be regarded as the same infinitesimal affected with opposite signs.

\NFolio{S4}{276}The equation in \(\lambda\) may be made to undergo a useful linear transformation.

Let \(\lambda = \mu + \alpha\), so that \(\mu = u^2\).

Then
\[\mu\{4\mu^2 + (8\alpha + 4c)\mu + 4\alpha^2 + 4c\alpha - \gamma\} - (2b\mu + 2b\alpha - \beta)^2 = 0,\]
that is
\[\begin{aligned} &4\mu^3 + \{4(c + 2d) - 12b^2\}\mu^2 + \{(c + 2d)^2 - 8(c + 2d)b^2 \\ &\quad + 12b^4 + 4be - f\}\mu - \{b(c + 2d) - 2b^3 - e\}^2 = 0, \end{aligned}\]
where it is noticeable that the number of parameters is reduced from 5 to 4, \(c\) and \(d\) only appearing together in the linear combination \(c + 2d\). This is tantamount to the form obtained by Hamilton.

Let us make another linear transformation suggested by the preceding remark. Write \(c + 2d = g\), and \(\mu - b^2 = \gamma = \lambda - d\), the equation becomes
\[4\gamma^3 + 4g\gamma^2 + (g^2 + 4be - f)\gamma + 2beg - b^2f - e^2 = 0.\]

But obviously, notwithstanding this reduction of the parameters, \(\lambda\) itself is the most natural quantity to employ as the base of the solution, or, so to say, as the independent variable, and this admits of being determined by an equation of extraordinary simplicity.

For, let \(I\) be the discriminant of
\[\text{det. }(\lambda + \mu p + \nu q) = I = df + 2bce - c^2d - b^2f - e^2.\]

Then it will be seen by actual inspection that the equation found for \(\lambda\) takes the following form
\[e^{\lambda(2\delta_c - \delta_d)}I = 0,\]
that is
\[I + \left(2\frac{d}{dc} - \frac{d}{d.d}\right)I.\lambda + \frac{1}{2}\left(2\frac{d}{dc} - \frac{d}{d.d}\right)^2 I.\lambda^2 + \frac{1}{1.2.3}\left(2\frac{d}{dc} - \frac{d}{d.d}\right)^3 I.\lambda^3 = 0,\]
(the terms in the exponential function subsequent to the fourth term adding nothing to the value of the series).

If in the equation \(x^2 - 2px + q = 0\), \(p\) and \(q\) be regarded as quaternions, then \(\lambda = Sx^2\Sic{322} + I\Sic{323}p^2 - (Sp)^2\), \(c = Sq\), \(d = I\Sic{324}p^2\), and \(I = \frac{1}{4}(pq - qp)^2\), which is a scalar quantity, and is to be regarded as an explicit function of \(Sp\), \(Sq\); \(Tp^2\), \(S(VpVq)\), \(Tq^2\); it is in fact the discriminant of the form
\[X^2 + 2SpXY + 2SqXZ + Tp^2Y^2 + 2S(VpVq)YZ + Tq^2Z^2,\]
an identity unknown I believe to the geometrical quaternionists.

[As an example of it, let \(p = i\), \(q = j\), then
\[Sp = 0, \quad Sq = 0, \quad S(VpVq) = 0, \quad Tp^2 = -1, \quad Tq^2 = -1,\]
\(\frac{1}{4}(pq - qp)^2 = 1 =\) the discriminant of \(X^2 - Y^2 - Z^2\).]

With these definitions \(e^{\lambda(2\delta_c - \delta_d)}I\) becomes identically zero.

\NFolio{S4}{277}The equation \(x^2 - 2px + q = 0\) having six roots it is natural to inquire as to the value of their sum. This may be readily found as follows. We have found
\[x = -\frac{(p - b + u)(q - c - v)}{2\lambda}.\]

Also, if
\[\begin{gathered} x + x' = 2p, \\ x'^2 - 2x'p + q = 0, \end{gathered}\]
and obviously
\[\Sigma x = \Sigma x'.\]

Hence
\[\Sigma x = -\Sigma \frac{(p - b + u)(q - c - v)}{2\lambda},\]
and
\[12p - \Sigma x = -\Sigma \frac{(q - c - v)(p - b + u)}{2\lambda}.\]

Therefore
\[\begin{aligned} \Sigma x &= 6p - \Sigma \frac{3}{2\lambda}(pq - qp) \\ &= 6p - 3I^{\frac{1}{2}}\Sigma \frac{1}{\lambda} \\ &= 6p + 3\frac{I^{\frac{1}{2}}(2\delta_c - \delta_d)I}{I} \\ &= 6\{p + (2\delta_c - \delta_d)I^{\frac{1}{2}}\}, \end{aligned}\]
where the sign of \(I^{\frac{1}{2}}\) must be so taken that it shall be equal to \(\frac{1}{2}(pq - qp)\).

So again
\[\begin{aligned} \Sigma x^2 &= 2p\Sigma x - 6q \\ &= 12p^2 - 6q + 12(2\delta_c - \delta_d)I^{\frac{1}{2}}p. \end{aligned}\]

Thus the mean value of each root is \(\epsilon\) in excess, and that of each square root \(\epsilon p\) in excess, of what these means would be if \(p\) and \(q\) were nominal quantities, \(\epsilon\) denoting \((2\delta_c - \delta_d)I^{\frac{1}{2}}p\Sic{325}\). Of course \(\Sigma x^i\) may be found by the formula of derivation
\[\Sigma x^{i+1} = 2p\Sigma x^i - 9\Sic{326}\Sigma x^{i-1}.\]

In conclusion it may be observed in regard to the equation \(x^2 - 2px + q = 0\), (since in writing \(x + x_1 = 2p\), we have \(x_1^2 - 2x_1p + q = 0\)) it follows that (whatever be the order of the quantities \(p\) and \(q\)) the roots of either equation must be associated in pairs; because, if the identical equation to \(p\) is \(p^\omega - \omega bp^{\omega-1} + \ldots\) and to \(x\) is \(x^\omega - \omega Bx^{\omega-1} + \ldots\), the equation for finding \(B\) must be of the form \(T(B - b)^2 = 0\).

P.S.---Since the above was sent to press I have discovered the general solution of the unilateral equation of any degree in matrices of any order; see the \emph{Comptes Rendus} of the Institute for Oct. 20, 1884, and \emph{Nature} for Nov. 13, 1884.

\UnitStart{41}{PAPER 41}{41. Inaugural Lecture at Oxford: On the Method of Reciprocants as Containing an Exhaustive Theory of the Singularities of Curves}
\NFolio{S4}{278}\PaperTitle{Inaugural Lecture at Oxford: On the Method of Reciprocants as Containing an Exhaustive Theory of the Singularities of Curves}
\SourceLine{\emph{Nature}, \textsc{xxxiii}. (1886), pp. 222--231.}
\Center{12 December 1885.}
\InnerTitle{ON THE METHOD OF RECIPROCANTS AS CONTAINING AN EXHAUSTIVE THEORY OF THE SINGULARITIES OF CURVES.}
\textsc{It} is now two years and seven days since a message by the Atlantic cable containing the single word “Elected” reached me in Baltimore informing me that I had been appointed Savilian Professor of Geometry in Oxford, so that for three weeks I was in the unique position of filling the post and drawing the pay of Professor of Mathematics in each of two Universities: one, the oldest and most renowned, the other---an infant Hercules---the most active and prolific in the world, and which realises what only existed as a dream in the mind of Bacon---the House of Solomon in the New Atlantis.

To Johns Hopkins, who endowed the latter, and in conjunction with it a great Hospital and Medical School, between which he divided a vast fortune accumulated during a lifetime of integrity and public usefulness, I might address the words familiarly applied to one dear to all Wykehamists:---

\Center{“Qui condis lævâ, condis collegia dextrâ,}
\Center{Nemo tuarum unam vicit utraque manú\Sic{327}.”}
The chair which I have the honour to occupy in this University is made illustrious by the names and labours of its munificent and enlightened founder, Sir Henry Saville; of Thomas Briggs, the second inventor of logarithms; of Dr Wallis, who, like Leibnitz, drove three abreast to the temple of fame---being eminent as a theologian, and as a philologer, in addition to being illustrious as the discoverer of the theorem connected with the quadrature of the circle named after him, with which every schoolboy is supposed to be familiar, and as the author of the \emph{Arithmetica Infinitorum}, the precursor of Newton's \emph{Fluxions}; of Edmund Halley, the trusted friend and counsellor of Newton, whose work marks an epoch in the history of astronomy, the reviver of the study of Greek geometry and discoverer of the proper motions of the so-called \NFolio{S4}{279}fixed stars; and by one in later times not unworthy to be mentioned in connection with these great names, my immediate predecessor, the mere allusion to whom will, I know, send a sympathetic thrill through the hearts of all here present, to whom he was no less endeared by his lovable nature than an object of admiration for his vast and varied intellectual acquirements, whose untimely removal, at the very moment when his fame was beginning to culminate, cannot but be regarded as a loss, not only to his friends and to the University for which he laboured so strenuously, but to science and the whole world of letters.

As I have mentioned, the first to occupy this chair was that remarkable man Thomas Briggs, concerning whose relation to the great Napier of Merchiston, the fertile nursery of heroes of the pen and the sword, an anecdote, taken from the \emph{Life} of Lilly, the astrologer, has lately fallen under my eyes, which, with your permission, I will venture to repeat:---

“I will acquaint you (says Lilly) with one memorable story related unto me by John Marr, an excellent mathematician and geometrician, whom I conceive you remember. He was servant to King James and Charles the First. At first, when the lord Napier, or Marchiston, made public his logarithms, Mr Briggs, then reader of the astronomy lectures at Gresham College, in London, was so surprised with admiration of them, that he could have no quietness in himself until he had seen that noble person the lord Marchiston, whose only invention they were: he acquaints John Marr herewith, who went into Scotland before Mr Briggs, purposely to be there when those two so learned persons should meet. Mr Briggs appoints a certain day when to meet at Edinburgh; but failing thereof, the lord Napier was doubtful he would not come. It happened one day as John Marr and the lord Napier were speaking of Mr Briggs: ‘Ah John (said Marchiston), Mr Briggs will not now come.’ At the very moment one knocks at the gate; John Marr hastens down, and it proved Mr Briggs to his great contentment. He brings Mr Briggs up into my lord's chamber, where almost \emph{one quarter of an hour was spent}, each beholding other almost with admiration \emph{before one word was spoke.} At last Mr Briggs began: ‘My lord, I have undertaken this long journey purposely to see your person, and to know by what engine of wit or ingenuity you came first to think of this most excellent help unto astronomy, namely, the logarithms; but, my lord, being by you found out, \emph{I wonder nobody else found it out before}, when now known it is so easy.’ He was nobly entertained by the lord Napier; and every summer after that, during the lord's being alive, this venerable man Mr Briggs went purposely into Scotland to visit him\Fn{A very similar story is told of the meeting of Leopardi and Niebuhr in Rome. What Briggs said of logarithms may be said almost in the same words of the subject of this lecture:---“This most excellent help to geometry which, being found out, one wonders nobody else found it out before; when, now known, it is so easy.” I quite entered into Briggs's feelings at his interview with Napier when I recently paid a visit to Poincaré in his airy perch in the Rue Gay-Lussac in Paris (will our grandchildren live to see an Alexander Williamson Street in the north-west quarter of London, or an Arthur Cayley Court in Lincoln's Inn, where he once abode?). In the presence of that mighty reservoir of pent-up intellectual force my tongue at first refused its office, my eyes wandered, and it was not until I had taken some time (it may be two or three minutes) to peruse and absorb as it were the idea of his external youthful lineaments that I found myself in a condition to speak.}.”

\NFolio{S4}{280}Some apology may be needed, and many valid reasons might be assigned, for the departure, in my case, from the usual course, which is that every professor on his appointment should deliver an inaugural lecture before commencing his regular work of teaching in the University. I hope that my remissness, in this respect, may be condoned if it shall eventually be recognised that I have waited, before addressing a public audience, until I felt prompted to do so by the spirit within me craving to find utterance, and by the consciousness of having something of real and more than ordinary weight to impart, so that those who are qualified by a moderate amount of mathematical culture to comprehend the drift of my discourse, may go away with the satisfactory feeling that their mental vision has been extended and their eyes opened, like my own, to the perception of a world of intellectual beauty, of whose existence they were previously unaware.

This is not the first occasion on which I have appeared before a general mathematical audience, as the messenger of good tidings, to announce some important discovery. In the year 1859 I gave a course of seven or eight lectures at King's College, London, at each of which I was honoured by the attendance of my lamented predecessor, on the subject of “The Partitions of Numbers and the Solution of Simultaneous Equations in Integers,” in which it fell to my lot to show how the difficulties might be overcome which had previously baffled the efforts of mathematicians, and especially of one bearing no less venerable a name than that of Leonard Euler, and also laid the basis of a method which has since been carried out to a much greater extent in my “Constructive Theory of Partitions,” published in the \emph{American Journal of Mathematics}, in writing which I received much valuable co-operation and material contributions from many of my own pupils in the Johns Hopkins University\Fn{In one of those lectures, two hundred copies of the notes for which were printed off and distributed among my auditors, I founded and developed to a considerable extent the subject since rediscovered by M. Halphen under the name of the Theory of Aspects.}. Several years later, in the same place, I delivered a lecture on the well-known theorem of Newton, which fills a chapter in the \emph{Arithmetica Universalis}, where it was stated without proof, and of which many celebrated mathematicians, including again the name of Euler, had sought for a proof in vain. In that lecture I supplied the missing demonstration, and owed my success, I believe, chiefly to merging the theorem to be proved, in one of \NFolio{S4}{281}greater scope and generality. In mathematical research, reversing the axiom of Euclid, and converting the proposition of Hesiod, it is a continual matter of experience, as I have found myself over and over again, that the whole is less than its part. On a later occasion, taking my stand on the wonderful discovery of Peaucellier, in which he had realised that exact parallel motion which James Watt had believed to be impossible, and exhausted himself in contrivances to find an imperfect substitute for, in the steam-engine, I think I may venture to say that I brought into being a new branch of mechanico-geometrical science, which has been, since then, carried to a much higher point by the brilliant inventions of Messrs Kempe and Hart. I remember that my late lamented friend, the Lord Almoner's Reader of Arabic in this University, subsequently editor of the \emph{Times}, Mr Chenery, who was present on that occasion in an unofficial capacity, remarked to me after the lecture, which was delivered before a crowded auditory at the Royal Institution, that when they saw two suspended opposite Peaucellier cells, coupled toe-and-toe together, swing into motion, which would have been impossible had not the two connected moving points each described an accurate straight line, “the house rose at you.” (The lecture merely illustrated experimentally two or three simple propositions of Euclid, Book \textsc{iii}.)

The matter that I have to bring before your notice this afternoon is one far bigger and greater, and of infinitely more importance to the progress of mathematical science, than any of those to which I have just referred. No subject during the last thirty years has more occupied the minds of mathematicians, or lent itself to a greater variety of applications, than the great theory of Invariants. The theory I am about to expound, or whose birth I am about to announce, stands to this in the relation not of a younger sister, but of a brother, who, though of later birth, on the principle that the masculine is more worthy than the feminine, or at all events, according to the regulations of the Salic law, is entitled to take precedence over his elder sister, and exercise supreme sway over their united realms. Metaphor apart, I do not hesitate to say that this theory, \emph{minor natu potestate major}, infinitely transcends in the extent of its subject-matter, and in the range of its applications, the allied theory to which it stands in so close a relation. The very same letters of the alphabet which may be employed in the two theories, in the one may be compared to the dried seeds in a botanical cabinet, in the other to buds on the living branch ready to burst out into blossom, flower and fruit, and in their turn supply fresh seed for the maintenance of a continually self-perpetuating cycle of living forms. In order that I may not be considered to have lost myself in the clouds in making such a statement, let me so far anticipate what I shall have to say on the meaning of Reciprocants and their relation to the ordinary Invariantive or Covariantive forms by taking an instance which happens to be common \NFolio{S4}{282}(or at least, by a slight geometrical adjustment, may be made so) to the two theories. I ask you to compare the form
\[a^2d - 3abc + 2b^3\]
as it is read in the light of the one and in that of the other. In the one case the \(a\), \(b\), \(c\), \(d\) stand for the coefficients of a so-called Binary Quantic, and its evanescence serves to express some particular relation between three points lying in a right line. In the other case the letters are interpreted to mean the successive differential derivatives of the 2nd, 3rd, 4th, 5th orders of one Cartesian co-ordinate of a curve in respect to the other. The equation expressing this evanescence is capable of being integrated, and this integral will serve to denote a relation between the two co-ordinates which furnishes the necessary and sufficient condition in order that the point of the curve of any or no specified order (for it may be transcendental) to which the co-ordinates may refer, may admit of having, at the point where the condition is satisfied, a contact with a conic of a higher order than the common. In the one case the letters employed are dead and inert atoms; in the other they are germs instinct with motion, life, and energy.

A curious history is attached to the form which I have just cited, one of the simplest in the theory, of which the narrative may not be without interest to many of my hearers, even to those whose mathematical ambition is limited to taking a high place in the schools.

At pp. 19 and 20 of Boole's \emph{Differential Equations} (edition of 1859) the author cites this form as the left-hand side of an equation which he calls the “Differential Equation of lines of the second order,” and attributes it to Monge, adding the words, “But here our powers of geometrical interpretation fail, and results such as this can scarcely be otherwise useful than as a registry of integrable forms.” In this vaticination, which was quite uncalled for, the eminent author, now unfortunately deceased, proved himself a false prophet, for the form referred to is among the first that attracts notice in crossing the threshold of the subject of Reciprocants, and is but one of a crowd of similar and much more complicated expressions, no less than it susceptible of geometrical interpretation and of taking their place on the register of integrable forms. A friend, with whom I was in communication on the subject, and whom I see by my side, remarked to me, in reference to this passage:---“I cannot help comparing a certain passage in Boole to Ezekiel's valley of the dry bones: ‘The valley was full of bones, and lo, they were very dry.’ The answer to the question, ‘Can these bones live?’ is supplied by the advent of the glorious idea of the Reciprocants; and the grand invocation, ‘Come from the four winds, O breath, and breathe upon these slain, that they may live,’ may well be used here. That they will \NFolio{S4}{283}‘live and stand up upon their feet an exceeding great army’ is what we may expect to happen.” This, as you will presently see, is just what actually has happened.

Not knowing where to look in Monge for the implied reference, I wrote to an eminent geometer in Paris to give me the desired information; he replied that the thing could not be in Monge, for that M. Halphen, who had written more than one memoir on the subject of the differential equation of a conic, had made nowhere any allusion to Monge in connection with the subject. Hereupon, as I felt sure that a reference contained in repeated editions of a book in such general use as Boole's \emph{Differential Equations} was not likely to be erroneous, I addressed myself to M. Halphen himself, and received from him a reply, from which I will read an extract:---

\QHere{q5}
“First of all, it is news to me that the differential equation of conics is to be found in Boole, whose book I do not know. I will, of course, look it up with interest. Everyone here missed this, and it was generally thought that I had been the first to give this equation. \emph{Nil sub sole novi!} Naturally I cannot tell you where the same equation is buried among Monge's works. For my part, it was in \emph{Le Journal de Math.} (1876), p. 375, that I first had occasion, I believe, to develop this equation in the very form you cite; and it was when I used it the following year for the problem \emph{on Kepler's laws} (\emph{Comptes rendus}, 1877, vol. lxxxiv. p. 939) that M. Bertrand singled it out as new. What will interest you more is to see the simplified form in which I later gave this equation in the \emph{Bulletin} de la Société Mathématique. It is in this latter form that M. Jordan gives it in his course at the École Polytechnique (vol. i. p. 53).”

All my researches to obtain the passage in Monge referred to by Boole have been in vain\Fn{Search has been made in the collected works of Monge and in manuscripts of his own or Prony in the library of the Institute, but without effect. I have also made application to the Universal Information Society, who undertake to answer “every conceivable question,” but nothing has so far come of it. Perhaps until the citation from Monge is verified it will be safer in future to refer to the so-called Mongian as the Boole-Mongian. It may be regarded as the starting-point of the Differential Invariant Theory, as the Schwarzian is of the deeper-lying and more comprehensive Reciprocant Theory.}.

I will now proceed to endeavour to make clear to you what a Reciprocant means: the above form, which may be called the \emph{Mongian}, would afford an example by which to illustrate the term; but I think it desirable to begin with a much easier one. Consider then the simple case of a single term, the second derivative of one variable, \(y\), in respect to another, \(x\). Every tyro in algebraical geometry knows that this, or rather the fact of its evanescence, serves to characterise one or more points in a curve which possess, so to say, \NFolio{S4}{284}a certain indelible and intrinsic character, or what is technically called a singularity; in this case an inflexion such as exists in a capital letter \(S\), or Hogarth's line of beauty.

If we invert the two variables, exchanging, that is to say, one with the other, the fact of this indelibility draws with it the consequence that in general these two reciprocal functions must vanish together, and as a fact each is the same as the other multiplied or divided by the third power of the first derivative of the one variable with respect to the other taken negatively. In this case we are dealing with a single derivative and its reciprocal. The question immediately presents itself whether there may not be a combination of derivatives possessing a similar property. We know that no \emph{single} derivative except the second does.

Such a combination actually presents itself in a form which occurs in the solution of Differential Equations of the second order, the form
\[\frac{dy}{dx}.\frac{d^3y}{dx^3} - \frac{3}{2}\left(\frac{d^2y}{dx^2}\right)^2,\]
which, after the name of its discoverer, Schwarz, we may agree to call a Schwarzian (Cayley's “Schwarzian Derivative\Fn{More strictly speaking this is Cayley's Schwarzian derivative cleared of fractions---it may well be called the Schwarzian (see my note on it in the \emph{Mathematical Messenger} for September or October past). Prof. Greenhill in regard to the Schwarzian derivative proper writes me as follows:---\NPar “I found the reference in a footnote to p. 74 of Klein's \emph{Vorlesungen über das Ikosaëder, \&c.}, in which Klein thanks Schwarz for sending him the reference to a paper by Lagrange, ‘Sur la construction des cartes géographiques’ in the \emph{Nouveaux Mémoires de l'Académie de Berlin}, 1779. Compare also Schwarz's paper in Bd. 75 of \emph{Borchardt's Journal}, where further literary notices are collected together. Klein says further that in the ‘Sächsischen Gesellschaft von Januar 1883,’ he has considered the inner meaning (\emph{innere Bedeutung}) of the differential equation \[\frac{\eta'''}{\eta}\Sic{328} - \frac{3}{2}\left(\frac{\eta''}{\eta'}\right)^2 = f(\eta), \text{ where } \eta' = \frac{d\eta}{dz} \ldots.\text{”}\]\NPar There are two papers by Lagrange, one immediately following the other, “Sur la construction des cartes géographiques,” but I have not been able to discover the Schwarzian derivative in either of them.}”). If in this expression the \(x\) and \(y\) be interchanged, its value, barring a factor consisting of a power of the first derivative, remains unaltered, or, to speak more strictly, merely undergoes a change of algebraical sign. We may now arrive at the generalised conception of an algebraical function of the derivatives of one variable in respect to another, which, if we agree to pay no regard to the algebraical sign, or to any power of the first derivative that may appear as a factor, will remain unaltered when the dependent and independent variables are interchanged one with another; and we may agree to call any such function a Reciprocant.

But here an important distinction arises---there are Reciprocants such as the one I first mentioned, \(\frac{d^2y}{dx^2}\), or such as the Mongian to which allusion has \NFolio{S4}{285}been made in the letter from M. Halphen, in which the second and higher differential derivatives alone appear, the first differential derivative not figuring in the expression. These may be termed Pure Reciprocants. Thus I repeat \(\frac{d^2y}{dx^2}\), and
\[9\left(\frac{d^2y}{dx^2}\right)^2.\frac{d^5y}{dx^5} - 45\frac{d^2y}{dx^2}.\frac{d^3y}{dx^3}.\frac{d^4y}{dx^4} + 40\left(\frac{d^3y}{dx^3}\right)^3\]
are pure reciprocants. Those from which the first derivative \(\frac{dy}{dx}\) is not excluded may be called Mixed Reciprocants. An example of such kind of Reciprocants is afforded by the Schwarzian above referred to. This distinction is one of great moment, for a little attention will serve to make it clear that every pure reciprocant expressed in terms of \(x\) and \(y\) marks an intrinsic feature or singularity in the curve, whatever its nature may be, of which \(x\) and \(y\) are the co-ordinates; for if in place of the variables \((x, y)\) any two linear functions of these variables be substituted, a pure reciprocant, by virtue of its reciprocantive character, must remain unaltered save as to the immaterial fact of its acquiring a factor containing merely the constants of substitution\Fn{The form as it stands shows that for \(y\) a linear function of \(x\) and \(y\) may be substituted; and the form \emph{reciprocated} (by the interchange of \(x\) and \(y\)) shows that a similar substitution may be made for \(x\). Hence arbitrary linear substitutions may be simultaneously impressed on \(x\) and \(y\) without inducing any change of form.}.

The consequence is that every pure reciprocant corresponds to, and indicates, some singularity or characteristic feature of a curve, and \emph{vice versâ} every such singularity of a general nature and of a descriptive (although not necessarily of a projective) kind, points to a pure reciprocant.

Such is not the case with mixed reciprocants. They will not in general remain unaltered when linear substitutions are impressed upon the variables. Is it then necessary, it may be asked, to pay any attention to mixed reciprocants; or may they not be formally excluded at the very threshold of the inquiry? Were I disposed to put the answer to this question on mere personal grounds, I feel that I should be guilty of the blackest ingratitude, that I should be kicking down the ladder by which I have risen to my present commanding point of view, if I were to turn my back on these humble mixed reciprocants, to which I have reason to feel so deeply indebted; for it was the putting together of the two facts of the substantial permanence under linear substitutions impressed upon the variables of the Schwarzian form and the simpler one which marks the inflexions of a curve---it was, if I may so say, the collision in my mind of these two facts---that kindled the spark and fired the train which set my imagination in a blaze by the light of which the whole horizon of Reciprocants is now illumined.

\NFolio{S4}{286}But it is not necessary for me to defend the retention of mixed reciprocants on any such narrow ground of personal predilection. The whole body of Reciprocants, pure and mixed, form one complete system, a single garment without rent or seam, a complex whole in which all the parts are inextricably interwoven with each other. It is a living organism, the action of no part of which can be thoroughly understood if dissevered from connection with the rest.

It was in fact by combining and interweaving mixed reciprocants that I was led to the discovery of the pure binomial reciprocant, which comes immediately after the trivial monomial one,---the earliest with which I became acquainted, and of the existence of compeers to which I was for some time in doubt, and only became convinced of the fact after the discovery of the Partial Differential Equation, the master-key to this portion of the subject, which gives the means of producing them \emph{ad libitum} and ascertaining all that exist of any prescribed type. Of this partial differential equation I shall have occasion hereafter to speak; but this is not all, for, as we shall presently see, mixed reciprocants are well worthy of study on their own account, and lead to conclusions of the highest moment, whether as regards their applications to geometry or to the theory of transcendental functions and of ordinary differential equations.

The singularities of curves, taking the word in its widest acceptation, may be divided into three classes: those which are independent of homographic deformation and which remain unaltered in any perspective picture of the curve; those which, having an express or tacit reference to the line at infinity, are not indelible under perspective projection, but using the word descriptive with some little latitude may, in so far as they only involve a reference to the line at infinity as a line, be said to be of a purely descriptive character; and, lastly, those which are neither projective nor purely descriptive, having relation to the points termed, in ordinary parlance, “circular points at infinity”---for which the proper name is “centres of infinitely distant pencils of rays,” that is, pencils, every ray of which is infinitely distant from every point external to it. Such, for instance, would be the character of points of maximum or minimum curvative\Sic{329}, which, as we shall see, indicate, or are indicated by, that particular class of Mixed to which I give the name of “Orthogonal Reciprocants.” All purely descriptive singularities alike, whether projective or non-projective, are indicated by pure reciprocants, and are subject to the same Partial Differential Equation; just as, in the Theory of Binary Quantics, Invariants, although under one aspect they may be regarded as a self-contained special class, admit of being and are most advantageously studied in connection with, and as forming a part of, the whole family of forms commonly known by the name of “semi-, or subinvariants,” but which I find it conduces to much \NFolio{S4}{287}greater clearness of expression and avoidance of ambiguity or periphrasis to designate as Binariants.

The question may here be asked, How, then, are projective and non-projective pure reciprocants to be discriminated by their external characters?

I believe that I know the answer to this question, which is, that the former are subject to satisfy a second partial differential equation of a certain simple and familiar type, but this is a matter upon which it is not necessary for me to enter on the present occasion\Fn{In Paris, from which I correct the proofs, I have succeeded in reducing this conjecture to a certainty and in establishing the marvellous fact that every Projective Reciprocant, or, which is the same thing, every Differential Invariant, is, at the same time, an Ordinary Subinvariant. Thus a differential invariant (or projective reciprocant) may be regarded as \emph{a single personality clothed with two distinct natures}---that of a reciprocant and that of a subinvariant.}. It is enough for our present purpose to remark that every projective pure reciprocant must, so to say, be in essence a masked ternary covariant. For instance, if we take the simplest of all such, namely, \(a\), that is \(\frac{d^2y}{dx^2}\), we have, if \(\phi(x, y) = 0\),
\[\frac{d^2y}{dx^2}.\left(\frac{d\phi}{dy}\right)^3 = \begin{vmatrix} \frac{d^2\phi}{dx^2} & \frac{d^2\phi}{dxdy} & \frac{d\phi}{dx} \\ \frac{d^2\phi}{dxdy} & \frac{d^2\phi}{dy^2} & \frac{d\phi}{dy} \\ \frac{d\phi}{dx} & \frac{d\phi}{dy} & . \end{vmatrix}\]
which, for facility of reference, let me call \(M\). Obviously we might instead of \(a = 0\) substitute \(M = 0\) to mark an inflexion. And now if we write \(\Phi\) as the completed form of \(\phi\), when made homogeneous by the substitution of \(z\) for unity; and if we suppose it to be of \(n\) dimensions in \(x\), \(y\), \(z\), and call its Hessian \(H\), we shall obtain the syzygy
\[(n - 1)^2\left(\frac{d\phi}{dy}\right)^3 a + H + \left\{\frac{d^2\Phi}{dx^2}.\frac{d^2\Phi}{dy^2} - \left(\frac{d^2\Phi}{dxdy}\right)^2\right\}\Phi = 0.\]
Hence the system \(\Phi = 0\), \(a = 0\), will be in effect the same as the system \(\Phi = 0\), \(H = 0\), and in this sense \(a\) may be said to carry \(H\) as it were in its bosom. And so in general every pure projective reciprocant may, in the language of insect transformation, be regarded as passing, so to say, first from the grub to the pupa or chrysalis, and from this again, divested of all superfluous integuments, to the butterfly or imago state.

Non-projective pure reciprocants undergo only one such change. There is no possibility of their ever emerging into the imago---their development being finally arrested at the chrysalis stage.

It would, I think, be an interesting and instructive task to obtain the imago or Hessianised transformation of the Mongian, but I am not aware \NFolio{S4}{288}that anyone has yet done, or thought of doing, this\Fn{M. Halphen informs me that this has been done by Cayley in the \emph{Phil. Trans.} for 1865, and subsequently in a somewhat simplified form by Painvin, \emph{Comptes Rendus}, 1874. But neither of these authors seems to have had the Boole-Mongian objectively before him, so that a slight supplemental computation is wanting to establish the equation between it and the function which either of them finds to vanish at a \emph{sextactic} point.}. It seems to me that by substituting Reciprocants in lieu of Ternary Covariants we are as it were stealing a dimension from space, inasmuch as Reciprocants, that is, Ternary Covariants in their undeveloped state, are closely allied to, and march \emph{pari passu} with, the familiar forms which appertain to merely binary quantics.

I will now proceed to bring before your notice the general partial differential equation which supplies the necessary and sufficient condition to which all pure reciprocants are subject.

It is highly convenient to denote the successive derivatives
\[\frac{d^2y}{dx^2}, \frac{d^3y}{dx^3}, \frac{d^4y}{dx^4}, \ldots\]
by the simple letters \(a\), \(b\), \(c\), \(\ldots\).

The first derivative \(\frac{dy}{dx}\) plays so peculiar a part in this theory that it is necessary to denote it by a letter standing aloof from the rest, and I call it \(t\). This last letter, I need not say, does not make its appearance in any pure reciprocant. This being premised, I invite your attention to the equation in question, in which you will perceive the symbols of operation are separated from the object to be operated upon.

Writing \(V = 3a^2\delta_b + 10ab\delta_c + (15ac + 10b^2)\delta_d + \ldots\) and calling any pure reciprocant \(R\),
\[VR = 0\]
is the equation referred to.

I cannot undertake, within the brief limits of time allotted to this lecture, to explain how this operation, or, as it may be termed, this annihilator \(V\) is arrived at. The table of binomial coefficients, or rather half series of binomial coefficients, shown in Chart 4, will enable you to see what is the law of the numerical coefficients of its several terms. Let the words \emph{weight}, \emph{degree}, \emph{extent} (extent, you will remember, means the number of places by which the most remote letter in the form is separated from the first letter in the alphabet) of a pure reciprocant signify the same things as they would do if the letters \(a\), \(b\), \(c\), \(\ldots\) referred, according to the ordinary notation, to Binariants instead of to Reciprocants. The number of binariants linearly independent of each other whose weight, degree and extent or order are \(w\), \(i\), \(j\) is given by the partition formula \((w; i, j) - (w - 1; i, j)\) where in general \((w; i, j)\) means the number of ways of partitioning \(w\) into \(i\) or fewer parts none greater than \(j\). \NFolio{S4}{289}It follows immediately from the mere form of \(V\) that the corresponding formula in the case of Reciprocants of a given type \(w.i.j\) will be
\[(w; i, j) - (w - 1; i + 1, j)\]
the augmentation of \(i\) in the second term of the formula being due to the fact that, whereas in the partial differential equation for Binariants it is the letters themselves which appear as coefficients, it is quadratic functions of these in the case of Reciprocants. From the form of \(V\) we may also deduce a rigorous demonstration of the existence of Reciprocants strictly analogous to those with which you are familiar in the Binariant Theory, which are pictured in Chart 2, and are now usually designated as Protomorphs, as being the forms by the interweaving of which with one another (or rather by a sort of combined process of mixture and precipitation), all others, even the irreducible ones, are capable of being produced. The corresponding forms for Reciprocants you will see exhibited in the same table. Each series of Protomorphs may of course be indefinitely extended as more and more letters are introduced. In the table I have not thought it necessary to go beyond the letter \(g\). You also know that besides Protomorphs there are other irreducible forms, the organic radicals, so to say, into which every compound form may be resolved, always limited in number, whatever the number of letters or primal elements we may be dealing with. The same thing happens to Reciprocants as you will notice in the comparative table in Chart 2. Without going into particulars, I will ask you to take from me upon faith the assurance that there is no single feature in the old familiar theory, whether it relates to Protomorphs, to Ground-forms, to Perpetuants, to Factorial constitution, to Generating Functions, or whatever else sets its stamp upon the one, which is not counterfeited by and reproduced in the parallel theory.

So much---for time will not admit of more---concerning pure reciprocants.

Let me now say a few words \emph{en passant} on Mixed Reciprocants.

Pure Reciprocants, we have seen, are the analogues of Invariants, or else of the leading terms, for that is what are Semi- or Subinvariants, of Covariantive expansions; each is subject to its own proper linear partial differential equation. Mixed Reciprocants are the exact analogues of the coefficients in such expansions other than those of the leading terms. Starting from the leading terms as the unit point, the coefficients of rank \(\omega\) are subject to a partial differential equation of order \(\omega\); and just so, mixed reciprocants, if involving \(t\) up to the power \(\omega\), are subject to a partial differential equation of that same order.

I have alluded to a peculiar class of mixed under the name of “Orthogonal Reciprocants.” They are distinguished, as I have proved, by the beautiful property that, if differentiated with respect to \(t\), the result must be itself a Reciprocant. In Chart 1 you will see this illustrated in the case of a mixed \NFolio{S4}{290}reciprocant \((1 + t^2)b - 3ta^2\), which serves to indicate the existence of points of maximum and minimum curvature. Its differential coefficient with respect to \(t\) is the oft-alluded-to Schwarzian, transliterated into the simpler notation. Proceeding in the inverse order---of Integration instead of Differentiation---I call your attention to a mixed reciprocant, of a very simple character, one which presents itself at the very outset of the theory, namely
\[tc - 5ab,\]
which, integrated in respect to \(t\) between proper limits, yields the elegant orthogonal reciprocant
\[(t^2 + 1)c - 10abt + 15a^3.\]

Expressed in the ordinary notation, this, equated to zero, takes the form
\[\left\{\left(\frac{dy}{dx}\right)^2 + 1\right\}\frac{d^4y}{dx^4} - 10\frac{dy}{dx}.\frac{d^2y}{dx^2}.\frac{d^3y}{dx^3} + 15\left(\frac{d^2y}{dx^2}\right)^3 = 0.\]

Mr Hammond has integrated this, treated as an ordinary differential equation, and has obtained the complete primitive expressed through the medium of two related Hyper-Elliptic Functions connecting the variables \(x\) and \(y\) (see Chart 3). It may possibly turn out to be the case that every mixed reciprocant is either itself an Orthogonal Reciprocant, or by integration, in respect to \(t\), leads to one.

It will of course be understood that, in interpreting equations obtained by equating to zero an Orthogonal Reciprocant, the variables must be regarded as representing not general but rectangular Cartesian co-ordinates.

Here seems to me to be the proper place for pointing out to what extent I have been anticipated by M. Halphen in the discovery of this new world of Algebraical Forms. When the subject first dawned upon my mind, about the end of October or the beginning of November last, I was not aware that it had been approached on any side by any one before me, and believed that I was digging into absolutely virgin soil. It was only when I received M. Halphen's letter, dated November 25, in relation to the Mongian business already referred to, accompanied by a presentation of his memoirs on Differential Invariants, that I became aware of there existing any link of connection between his work and my own. A Differential Invariant, in the sense in which the term is used by M. Halphen, is not what at first blush I supposed it to be, and as in my haste to repair what seemed to me an omission to be without loss of time supplied, I wrote to M. Hermite it was, in a letter which has been or is about to be inserted in the \emph{Comptes Rendus} of the Institute of France; it is not, I say, identical with what I have termed a general pure reciprocant, but only with that peculiar species of Pure Reciprocants to which I have in a preceding part of this lecture referred as corresponding and pointing to Projective Singularities. In his \NFolio{S4}{291}splendid labours in this field Halphen has had no occasion to construct or concern himself with that new universe of forms viewed as a whole, whether of Pure or Mixed Reciprocants, which it has been the avowed and principal object of this lecture to bring under your notice.

I anticipate deriving much valuable assistance in the vast explorations remaining to be made in my own subject from the new and luminous views of M. Halphen, and possibly he may derive some advantage in his turn from the larger outlook brought within the field of vision by my allied investigations.

Let me return for a moment to that simplest class of pure reciprocants which I have called protomorphs. Each of these will be found (as may be shown either by a direct process of elimination, or by integrating the equations obtained by equating them severally to zero, regarded as ordinary differential equations between \(x\) and \(y\)) each of these, I say, will be found to represent some simple kind of singularity at the point \((x, y)\) of the curve to which these co-ordinates are supposed to refer. Thus, for instance, No. 1 marks a single point of inflexion; No. 2, points of closest contact with a common parabola; No. 3, what our Cayley has called sextactic points, referring to a general conic; No. 4, points of closest contact with a common cubical parabola; and so on. The first and third, it will be noticed, represent projective singularities, and as such, in M. Halphen's language, would take the name of Differential Invariants. The second and fourth, having reference to the line at infinity in the plane of the curve, are of a non-projective character, and as such would not appear in M. Halphen's system of Differential Invariants. It is an interesting fact that every simple parabola, meaning one whose equation can be brought under the form \(y = x^{\frac{m}{n}}\), corresponds to a linear function of a square of the third, and the cube of the second protomorph, and consequently will in general be of the sixth degree. In the particular case of the cubical parabola, the numerical parameter of this equation is such that the highest powers of \(b\) cancel each other so that the form sinks one degree, and becomes represented by the \emph{Quasi-Discriminant}, No. 4.

This simple instance will serve to illustrate the intimate connection which exists between the projective and non-projective reciprocants, and the advantage, not to say necessity, of regarding them as parts of one organic whole.

It would take me too far to do more than make the most cursory allusion to an extension of this theory similar to that which happens when in the ordinary theory of invariants we pass from the consideration of a single Quantic to that of two or more. There is no difficulty in finding the partial differential equation to double reciprocants which, as far as I have \NFolio{S4}{292}as yet pursued the investigation, appear to be functions of \(a\), \(b\), \(c\), \(\ldots\); \(a'\), \(b'\), \(c'\), \(\ldots\); and of \((t - t')\).

The theory of double reciprocants will then include as a particular case the question of determining the singularities of paired points of two curves at which their tangents are parallel, and consequently the theory of common tangents to two curves and of bi-tangents to a single one.

I think I may venture to say that a general pure multiple reciprocant which marks off relative singularities, whether projective or non-projective, of a group of curves, is a function of the second and higher differential derivatives appertaining to the several curves of the group, and of the differences of the first derivatives, whereas in a mixed multiple reciprocant these last-named differences are replaced by the first derivatives themselves. As a particular case, when the group dwindles to an individual and there is only one \(t\), this letter disappears altogether from the form, for there are no differences of a single quantity.

In the chart (marked No. 2) you will see the table of Protomorphs carried on as far as the letter \(g\) inclusive, and will not fail to notice what may be termed the higher organisation of Reciprocantive as compared with ordinary Invariantive Protomorphs; the degrees of the latter oscillate or librate between the numbers 2 and 3, whereas in the former the degree is variable according to a certain transcendental law dependent on the solution of a problem in the Partition of Numbers. Another interesting difference between general Invariants and general Pure Reciprocants consists in the fact that, whilst the number of the former ultimately (that is, when the extent is indefinitely increased) becomes indefinitely great, that of the latter is determinate for any given degree even for an infinite number of letters.

In carrying on the table of protomorphs up to the letter \(h\) (see Chart 6) a new phenomenon presents itself, to which, however, there is a perfect parallel in the allied theory. An arbitrary constant enters into the form, its general value being a linear function of \(U\) and \(W\) (for which see Chart 6). But this is not all. If you examine the terms in both \(U\) and \(W\) (there are in all twelve such) you will find that these twelve do not comprise all of the same type to which they belong. There is a Thirteenth (a banished Judas), equally \emph{à priori} entitled to admission to the group, but which does not make its appearance among them, namely, \(b^4d\). I rather believe that a similar phenomenon of one or more terms, whose presence might be expected, but which do not appear, presents itself in the allied invariantive theory, but cannot speak with certainty as to this point, as the circumstance has not received, and possibly does not merit, any very particular attention.

\NFolio{S4}{293}Still, in the case before us, this unexpected absence of a member of the family, whose appearance might have been looked for, made an impression on my mind, and even went to the extent of acting on my emotions. I began to think of it as a sort of lost Pleiad in an Algebraical Constellation, and in the end, brooding over the subject, my feelings found vent, or sought relief, in a rhymed effusion, a \emph{jeu de sottise}, which, not without some apprehension of appearing singular or extravagant, I will venture to rehearse. It will at least serve as an interlude, and give some relief to the strain upon your attention before I proceed to make my final remarks on the general theory.

\Head{TO A MISSING MEMBER}
\Head{\emph{Of a Family Group of Terms in an Algebraical Formula.}}
\Center{Lone and discarded one! divorced by fate,}
\Center{Far from thy wished-for fellows---whither art flown?}
\Center{Where lingerest thou in thy bereaved estate,}
\Center{Like some lost star, or buried meteor stone?}
\Center{Thou mindst me much of that presumptuous one}
\Center{Who loth, aught less than greatest, to be great,}
\Center{From Heaven's immensity fell headlong down}
\Center{To live forlorn, self-centred, desolate:}
\Center{Or who, new Heraklid, hard exile bore,}
\Center{Now buoyed by hope, now stretched on rack of fear,}
\Center{Till throned Astræa, wafting to his ear}
\Center{Words of dim portent through the Atlantic roar,}
\Center{Bade him “the sanctuary of the Muse revere}
\Center{And strew with flame the dust of Isis' shore.”}
Having now refreshed ourselves and bathed the tips of our fingers in the Pierian spring, let us turn back for a few brief moments to a light banquet of the reason, and entertain ourselves as a sort of after-course with some general reflections arising naturally out of the previous matter of my discourse. It seems to me that the discovery of Reciprocants must awaken a feeling of surprise akin to that which was felt when the galvanic current astonished the world previously accustomed only to the phenomena of machine or frictional electricity. The new theory is a ganglionic one: it stands in immediate and central relation to almost every branch of pure mathematics---to Invariants, to Differential Equations, ordinary and partial, to Elliptic and Transcendental Functions, to Partitions of Numbers, to the Calculus of Variations, and above all to Geometry (alike of figures and of complexes), upon whose inmost recesses it throws a new and wholly unexpected light. The geometrical singularities which the present portion of the theory professes to discuss are in fact the distinguishing \emph{features} of curves; their \emph{technical} name, if applied to the human countenance, would lead us to call a man's eyes, ears, nose, lips, and chin his singularities; but \NFolio{S4}{294}these singularities make up the character and expression, and serve to distinguish one individual from another. And so it is with the so-called singularities of curves.

Comparing the system of ground-forms which it supplies with those of the allied theory, it seems to me clear that some common method, some yet undiscovered, deep-lying, Algebraical principle remains to be discovered, which shall in each case alike serve to demonstrate the finite number of these forms (these organic radicals) for any specified number of letters. The road to it, I believe, lies in the Algebraical Deduction of ground-forms from the Protomorphs\Fn{See the section on the Algebraical Deduction of the Ground-forms of the Quintic in my memoir on Subinvariants in the \emph{American Journal of Mathematics}.}. Gordan's method of demonstration, so difficult and so complicated, requiring the devotion of a whole University semester to master, is inapplicable to reciprocants, which, as far as we can at present see, do not lend themselves to symbolic treatment.

How greatly must we feel indebted to our Cayley, who while he was, to say the least, the joint founder of the symbolic method, set the first, and out of England little if at all followed, example of using as an engine that mightiest instrument of research ever yet invented by the mind of man---a Partial Differential Equation, to define and generate invariantive forms.

With the growth of our knowledge, and higher views now taken of invariantive forms, the old nomenclature has not altogether kept pace, and is in one or two points in need of a reform not difficult to indicate. I think that we ought to give a general name---I propose that of Binariants---to every rational integral form which is nullified by the general operator
\[\lambda a\delta_b + \mu b\delta_c + \nu c\delta_d + \ldots,\]
where \(\lambda\), \(\mu\), \(\nu\), \(\ldots\) are arbitrary numbers.

This operator, I think, having regard to the way in which its segments link on to one another, may be called the Vermicular.

Binariants corresponding to unit values of \(\lambda\), \(\mu\), \(\nu\), \(\ldots\) may be termed standard binariants. Those for which these numbers are the terms of the natural arithmetical series 1, 2, 3, \(\ldots\) Invariantive binariants, which may be either complete or incomplete invariants; these latter are what are usually termed semi- or sub-invariants. I may presently have to speak of a third class of binariants for which the arbitrary multipliers are the numbers 3, 8, 15, 24 \(\ldots\) (the squares of the natural numbers each diminished by unity) which, if the theorem I have in view is supported by the event, will have to be termed Reciprocantive Binariants. But first let me call attention to what seems a breach of the asserted parallelism between the Invariantive and the \NFolio{S4}{295}Reciprocantive theories. In the former we have complete and incomplete invariants, but we have drawn no such distinction between one set of pure reciprocants and another. A parallel distinction does however exist.

If we use \(w\), \(i\), \(j\) to signify the weight, degree, and extent of an invariantive form, \(w\) is never less\Sic{330} than the half product of \(ij\); when equal to it the form is complete. In the case of reciprocants certain observed facts seem to indicate that there exists an analogous but less simple inequality. If this conjecture is verified it is not merely \(\frac{ij}{2} - w\), but \(\frac{ij}{2} - (j - 2) - w\), which is never negative: and when this is zero, the form may be said to be complete\Fn{If this should turn out to be true, the “crude generating function” for reciprocants would be almost identical with that of in- and co-variants of the same extent \(j\). The denominators would be absolutely identical; as regards the numerators, while that for invariantive forms is \(1 - a^{-1}x^{-2}\) the numerator for reciprocants would be \(1 - a^{-2}x^{-2j}\). As I write abroad and from memory there is just a chance that the index of \(a\) here given may be erroneous.}. There would then be thus complete forms in each of the two theories; in the earlier one they take a special name: this is the only difference.

We have spoken of Pure Reciprocants as being either projective or non-projective, but so far have abstained from particularising the external characters by which the former may be distinguished from the latter. I have good reason to suspect that the former are distinguished from the latter by being Binariants; that, in addition to being subject to annihilation by the operator \(V\), they are also subject to annihilation by the Vermicular operator when made special by the use of the numerical multipliers 3, 8, 15 \(\ldots\) above alluded to, or in other words (as previously mentioned incidentally) are subject to satisfy two simultaneous partial differential equations instead of only one\Fn{As already stated in a previous footnote this conjecture is fully confirmed, my own proof having been corroborated (if it needed corroboration) by another entirely different one invented by M. Halphen, who fully shares my own astonishment at the fact of there being forms (half-horse, half-alligator) at once reciprocants and sub-invariants, and as such satisfying two simultaneous partial differential equations.\NPar If instead of denoting the successive differential derivatives (starting from the second) \(a\), \(b\), \(c\), \(\ldots\) we call them \(1.2.a\), \(1.2.3.b\), \(1.2.3.4.c\), \(\ldots\) the two Annihilators will be \[a\delta_b + 2b\delta_c + 3c\delta_d + 4d\delta_e + \ldots\] and \[4\frac{a^2}{2}\delta_b + 5ab\delta_c + 6(ac + \frac{1}{2}b^2)\delta_d + 7(ad + bc)\delta_e + \ldots\] the latter being my new operator, the Reciprocator \(V\), accommodated to the above-stated change of notation for the successive differential derivatives.\NPar Hardly necessary is it for me to point out in explanation of the semi-sums \(\frac{1}{2}b^2\), \(\ldots\) that we may write the MacMahonised \(V\) under the form \[4a^2\delta_b + 5(ab + ba)\delta_c + 6(ac + b^2 + ca)\delta_d + 7(ad + bc + cb + da)\delta_e + \ldots.\] It is to be presumed that in addition to mixed reciprocants (the ocean into which flows the sea of pure reciprocants, as into that again empties itself the river of projective reciprocants) there may exist a theory of forms in which \(y\) as well as \(\frac{dy}{dx}\) will appear, or, so to say, doubly mixed reciprocants, the most general of all, in which case we must speak of the content of these as the ocean and of the others as sea, river, and brook. Curious is it to reflect that in the theory which as it exists comprises Invariantives, Reciprocants, and Invariantive Reciprocants or Reciprocant Invariantives, the order of discovery was (1) Invariantives (Eisenstein, Boole, \&c.); (2) Invariantive Reciprocants (Monge and Halphen); (3) Reciprocants (Schwarz, the author of this lecture).}. \NFolio{S4}{296}Projective Reciprocants we have seen are disguised or masked Ternary Covariants---Covariants in the grub, the first undeveloped state. Now ternary covariants are capable, it may or may not be generally known, of satisfying 6 reducible to 2 simultaneous Partial Differential Equations, and at first sight it might be surmised that nothing would be gained by the substitution of the two new for the two old simultaneous partial differential equations. But the fact is not so, for the old partial differential equations are perfectly unmanageable, or at least have never, as far as I know, been handled by any one, for they have to do with a \emph{triangular heap}, whereas the new ones are solely concerned with a \emph{linear series} of coefficients.

I have alluded to there being a particular form common to the two theories. In the one theory it is the Mongian alluded to in the correspondence, which has been read, with M. Halphen. In the other it is the source of the skew covariant to the cubic. If the latter be subjected to a sort of MacMahonic numerical adjustment, it becomes absolutely identical with the former. Let us imagine that before the invention of Reciprocants an Algebraist happened to have had both forms present to his mind, and had thought of some contrivance for lowering the coefficients of the Mongian written out with the larger coefficients, and had thus stumbled upon this striking fact. It could not have failed to vehemently arouse his curiosity, and he would have set to work to discover, if possible, the cause of this coincidence. He would in all probability have addressed himself to the form which precedes the source alluded to in the natural order of genesis, and have applied a similar adjustment to the much simpler form, \(ac - b^2\): having done so he would have tried to discover to what singularity it pointed---but his efforts to do so we know must have been fruitless, and he would have felt disposed to throw down his work in despair, for the intermediate ideas necessary to make out the parallelism would not have been present to his mind. So long as we confine ourselves to Differential Invariants, that is, to projective pure reciprocants, we are like men walking on those elevated ridges, those more than Alpine summits, such as I am told\Fn{I think my informant was my friend Dr Inglis, of the Athenæum Club, who some time ago undertook a journey in the Himalayas in the hopes of coming upon the traces of a lost religion which he thought he had reason to believe existed among mankind in the pre-Glacial period of the earth's history.} exist in Thibet, where it may be the labour of days for two men who can see and speak to each other to come together. Reciprocants supply the bridge to span the yawning ravine and to bring allied forms into direct proximity.

\NFolio{S4}{297}I have spoken of mixed reciprocants as being subject to satisfy not a linear partial differential equation, but one of a higher order dependent on the intensity, so to say, of its mixedness---the highest power, that is to say, of the first differential derivative which it contains, and it might therefore be supposed that these forms are much more difficult to be obtained than pure reciprocants. But the fact is just the reverse, for as I discovered in the very infancy of the inquiry, and have put on record in the September or October number of the \emph{Mathematical Messenger}, mixed reciprocants may be evolved in unlimited profusion by the application of simple and explicit processes of multiplication and differentiation. From any reciprocant whatever, be it mixed or pure, new mixed ones may be educed infinitely infinite in number, inasmuch as at each stage of the process, arbitrary functions of the first differential derivative may be introduced.

The wonderful fertility of this method of generation excited warm interest on the part of one of the greatest of living mathematicians, the expression of which acted as a powerful incentive to me to continue the inquiry. They may be compared with the shower of December meteors shooting out in all directions and covering the heavens with their brilliant trains, all diverging from one or more fixed radiant-points, the radiant-point in the theory before us being the particular form selected to be operated upon.

The new doctrine which I have endeavoured thus imperfectly to adumbrate has taken its local rise in this University, where it has already attracted some votaries to its side, and will, I hope, eventually obtain the cooperation of many more. I have ventured with this view to announce it as the subject of a course of lectures during the ensuing term.

When I lately had the pleasure of attending the new Slade Professor's inaugural discourse, I heard him promise to make his pupils participators in his work, by painting pictures in the presence of his class. I aspire to do more than this---not only to paint before the members of my class, but to induce them to take the palette and brush and contribute with their own hands to the work to be done upon the canvas. Such was the plan I followed at the Johns Hopkins University, during my connection with which I may have published scores of Mathematical articles and memoirs in the journals of America, England, France, and Germany, of which probably there was scarcely one which did not originate in the business of the class-room; in the composition of many or most of them I derived inestimable advantage from the suggestions or contributions of my auditors. It was frequently a chase, in which I started the fox, in which we all took a common interest, and in which it was a matter of eager emulation between my hearers and myself to try which could be first in at the death.

\NFolio{S4}{298}During the past period of my professorship here, imperfectly acquainted with the usages and needs of the University, I do not think that my labours have been directed so profitably as they might have been either as regards the prosecution of my own work or the good of my hearers: my attention has been distracted between theories waiting to be ushered into existence and providing for the daily bread of class-teaching. I hope that in future I may be able to bring these two objects into closer harmony and correlation, and I think I shall best discharge my duty to the University by selecting for the material of my work in the class-room any subject on which my thoughts may, for the time being, happen to be concentrated, not too alien to, or remote from, that which I am appointed to teach; and thus, by example, give lessons in the difficult art of mathematical thinking and reasoning---how to follow out familiar suggestions of analogy till they broaden and deepen into a fertilising stream of thought---how to discover errors and to repair them, guided by faith in the existence and unity of that intellectual world which exists within us, and is at least as real as that with which we are environed.

The \emph{American Mathematical Journal}, conducted under the auspices of the Johns Hopkins University, which has gained and retains a leading position among the most important of its class, whether measured by the value of its contents or the estimation in which it is held by the Mathematical world, bears as its motto---

\Center{πραγμάτων ἔλεγχος οὐ βλεπομένων.}
I have the pleasure of seeing among my audience this day the most distinguished geometer of Holland, Prof. Schoute, who has done me the signal honour of coming over to England to be present at this lecture, who hospitably entertained me at Groningen (in a vacation visit which I recently paid to his country, the classic soil which has given birth to an Erasmus, a Grotius, a Boerhaave, a Spinoza, a Huyghens, and a Rembrandt), and who was kind enough, in proposing my health at a party where many of his colleagues were present, to say that he felt sure “that I should return to England cheered and invigorated, and would, ere long, light on some discovery which would excite the wonder of the Mathematical world.”

I do not venture to affirm, nor to think, that this vaticination has been fulfilled in the terms in which it was uttered, but can most truly say that the discovery, which it has been my good fortune to be made the medium of revealing, has excited my own deepest feelings of ever-increasing wonder rising almost to awe, such as must have come over the revellers who saw the handwriting start out more and more plainly on the wall, or the \emph{scienziati} crowding round the blurred palimpsest as they began to be able to decipher \NFolio{S4}{299}characters and piece together the sentences of the long lost and supposed irrecoverable \emph{De Republicâ}.

When I was at Utrecht, on my way to Groningen, Mr Grinwis, the Professor of Mathematics at that University, showed me an English book on “Differential Equations,” which had just appeared, of which he spoke in high terms of praise, and said it contained over 800 examples. I wrote at once for the book to England, and on seeing it on my arrival, forgetting that it had been ordered, mistook it for a present from the author or publisher, and, what is unusual with me, read regularly into it, until I came to the section on Hyper-geometrical series, where the Schwarzian Derivative (so named by Cayley after Prof. Schwarz) is spoken of.

Perhaps I ought to blush to own that it was new to me, and my attention was riveted by the property it possesses, in common with the more simple form which points to inflexions on curves, of remaining substantially unaltered, of persisting as a factor at least of its altered self, when the variables which enter it are interchanged. Following out this indication, I at once asked myself the question, “ought there not to exist combinations of derivatives of \emph{all} orders possessing this property of reciprocation?” That question was soon answered, and the universe of mixed reciprocants stood revealed before me. These mixed reciprocants, by simple processes of combination, led me to the discovery of the first pure reciprocant, \(3b^2 - 5ac\): whereupon I again put the question to myself, “are there, or are there not, others of this form, and if so, what are they?”

In an unexpected manner the question was answered, and my curiosity gratified to the utmost by the discovery of the partial differential equation which is the central point of the theory, and at once discloses the parallelism between it and the familiar doctrine of Invariants. Two principal exponents of that doctrine, who have infused new blood into it, and given it a fresh point of departure---Capt. MacMahon and Mr Hammond---I have the pleasure of seeing before me. Mr Kempe, who is also present, has lately entered into and signally distinguished himself in the same field, availing himself in so doing of his profound insight into the subject of linkages, his interest in which I believe I may say received its first impulse from the lecture which he heard me deliver upon it at the Royal Institution in January 1874, on the very night when the Prime Minister for the time being sent round letters to his supporters announcing his intention to dissolve Parliament. Of the two events I have ever regarded the lecture as by far the more important to the permanent interests of society. He has lately applied ideas founded upon linkages to produce a most original and remarkable scheme for explaining the nature of the whole pure body of Mathematical truth, under whatever different forms it may be clothed, in a memoir which has been recommended to be printed in the \emph{Transactions} of the Royal Society, and which, I think, \NFolio{S4}{300}cannot fail when published to excite the deepest interest alike in the Mathematical and the Philosophical worlds\Fn{In his memoir for the \emph{Phil. Trans.} Mr Kempe contends that any whatever mathematical proposition or research is capable of being represented by some sort of simple or compound linkage. One would like to know by what sort of linkage he would represent the substance of the memoir itself.}.

I also feel greatly honoured by the presence of Prof. Greenhill, who will be known to many in this room from his remarkable contributions to the theory of Hydrodynamics and Vortex Motion, and who has sufficient candour and largeness of mind to be able to appreciate researches of a different character from those in which he has himself gained distinction.

I should not do justice to my feelings if I did not acknowledge my deep obligations to Mr Hammond for the assistance which he has rendered me, not only in preparing this lecture which you have listened to with such exemplary patience, but in developing the theory; I am indebted to him for many valuable suggestions tending to enlarge its bounds, and believe have been saved, by my conversations with him, from falling into some serious errors of omission or oversight. Saving only our Cayley (who, though younger than myself, is my spiritual progenitor---who first opened my eyes and purged them of dross so that they could see and accept the higher mysteries of our common Mathematical faith), there is no one I can think of with whom I ever have conversed, from my intercourse with whom I have derived more benefit. It would be an immense gain to Science, and to the best interests of the University, if something could be done to bring such men as Mr Hammond (and, let me add, Mr Buchheim, who ought never to have been allowed to leave it) to come and live among us. I am sure that with their endeavours added to my own and those of that most able body of teachers and researchers with whom I have the good fortune to be associated---my brother Professors and the Tutorial Staff of the University---we could create such a School of Mathematics as might go some way at least to revive the old scientific renown of Oxford, and to light such a candle in England as, with God's grace, should never be put out\Fn{I have purposely confined myself in my lecture to reciprocants, indicative of properties of plane curves, but had in view to extend the theory to the case of higher dimensions in space leading to reciprocants involving the differential derivatives of any number of variables \(y\), \(z\), \(\ldots\). M. Halphen, with whom I have had the great advantage of being in communication during my stay in Paris, has anticipated me in this part of my plan, and has found that the same method which I have used to obtain the Annihilator \(V\) applied to a system of variables leads to an Annihilator of a very similar form to \(V\), and at my request will publish his results in a forthcoming number of the \emph{Comptes Rendus}. Thus the dominion of reciprocants is already extended over the whole range of forms unlimited in their own number as well as in that of the variables which they contain.}.

\NFolio{S4}{301}\Head{\textsc{Tables of Singularities and Formulæ referred to in the Preceding Lecture.}}
\Head{\textsc{Chart} 1.}
\FigLine{\FigT{S4_301a}{Inflexion}\hfil\hfil\FigT{S4_301b}{Node}}
\FigLine{\Fig{S4_301c}{Cusp}\hfil\hfil\Fig{S4_301d}{Points of maximum and minimum curvature}}
\FigLine{\Fig{S4_301e}{Bitangent}}
\Head{\textsc{Chart} 2.---\textsc{Protomorphs.}}
\begingroup\predisplaypenalty=10000\noindent \[
\]
\[\begin{aligned} x &= \int \frac{dt}{\surd\{\kappa(1 - 15t^2 + 15t^4 - t^6) + \lambda(3t - 10t^3 + 3t^5)\}} + \mu \\ y &= \int \frac{tdt}{\surd\{\kappa(1 - 15t^2 + 15t^4 - t^6) + \lambda(3t - 10t^3 + 3t^5)\}} + \nu \\ V &= 3a^2\delta_b + 10ab\delta_c + (15ac + 10b^2)\delta_d + (21ad + 35bc)\delta_e \\ &\quad + (28ae + 56bd + 35c^2)\delta_f + \ldots \end{aligned}\]\par\endgroup

\Head{\textsc{Chart} 4.---\textsc{Coefficients of Annihilator} \(V\).}
\begingroup\predisplaypenalty=10000\noindent \[%
\]
\[(n - 1)^2 \left(\frac{d\phi}{dy}\right)^3 a + H + \left\{\frac{d^2\Phi}{dx^2} . \frac{d^2\Phi}{dy^2} - \left(\frac{d^2\Phi}{dxdy}\right)^2\right\} \Phi = 0.\]
\(\frac{dy}{dx}\frac{d^3y}{dx^3} - \frac{3}{2}\left(\frac{d^2y}{dx^2}\right)^2\) is the Schwarzian, otherwise written \(tb - \frac{3a^2}{2}\).\par\endgroup

\Head{\textsc{Chart} 6.---\textsc{The} \(H\) \textsc{Reciprocantive Protomorph.}}
\begingroup\predisplaypenalty=10000\noindent \[%
\]
\[H + \Lambda\Sic{335} U + MW\]\par\endgroup

\Center{\emph{The Vermicular Operator.}}
\begingroup\predisplaypenalty=10000\noindent \[\lambda a\delta_b + \mu b\delta_c + \nu c\delta_d + \pi d\delta_e + \ldots\]\par\endgroup

\Center{\emph{Examples.}}
\begingroup\predisplaypenalty=10000\noindent \[\begin{aligned} & a\delta_b + b\delta_c + c\delta_d + d\delta_e + \ldots \\ & a\delta_b + 2b\delta_c + 3c\delta_d + 4d\delta_e + \ldots \\ & 3a\delta_b + 8b\delta_c + 15c\delta_d + 24d\delta_e + \ldots \end{aligned}\]\par\endgroup

\ShortRule
\Center{\Hand\(b^4d\) does not appear in either \(U\) or \(W\).}
\Center{\(\Lambda\) and \(M\) are arbitrary numbers.}

\UnitStart{42}{PAPER 42}{42. Lectures on the Theory of Reciprocants}
\NFolio{S4}{303}\PaperTitle{Lectures on the Theory of Reciprocants}
\SourceLine{\emph{American Journal of Mathematics}, \textsc{viii}. (1886), pp. 196--260; \textsc{ix}. pp. 1--37, 113--161, 297--352; \textsc{x}. pp. 1--16. Delivered in Oxford, 1886.}
\textsc{The} lectures here reproduced were delivered, or are still in the course of delivery, before a class of graduates and scholars in the University of Oxford during the present year. They are to be regarded as easy lessons in the new Theory of Reciprocants of which an outline will be found in \emph{Nature} for January 7, which contains a report of a Public Lecture on the subject delivered before the University of Oxford in December of the preceding year.

They are designed as a practical introduction to an enlarged theory of Algebraical Forms, and as such are not constructed with the rigorous adhesion to logical order which might be properly expected in a systematic treatise. The object of the lecturer was to rouse an interest in the subject, and in pursuit of this end he has not hesitated to state many results, by way of anticipation, which might, with stricter regard to method, have followed at a later period in the course.

There will be found also occasional repetitions and intercalations of allied topics which are to be justified by the same plea, and also by the fact that the lectures were not composed in their entirety previous to delivery, but gradually evolved and written between one lecture and another in the way that seemed most likely to the lecturer to secure the attention of his auditors.

Since the delivery of his public lecture in December last, papers have been contributed on the subject to the \emph{Proceedings of the Mathematical Society of London} by Messrs Hammond, MacMahon, Elliott, Leudesdorf and Rogers, and one to the \emph{Comptes Rendus de l'Institut} by M. George Perrin. It may therefore be inferred that the lectures have not altogether failed in attaining the desired end of drawing attention to a subject which, in the opinion of the lecturer, constitutes a very considerable extension of the previous limits of algebraical science.

\ShortRule
\NFolio{S4}{304}\Head{LECTURE I.}
A new world of Algebraical forms, susceptible of important geometrical applications, has recently come into existence, of which I gave a general account in a public lecture at the end of last term. I propose in the following brief course to go more fully into the subject and lay down the leading principles of the theory so far as they are at present known to me. The parallelism between the theory of what may be called pure reciprocants and that of invariants is so remarkable that it will be frequently expedient to pass from one theory to the other or to treat the two simultaneously. It may be as well therefore at once to give notice that the term invariant will hereafter be applied alike to invariants ordinarily so called and to those more general algebraical forms which have been termed sources of covariants, differentiants, seminvariants, or subinvariants. A form which is an invariant in the old sense will be termed, when necessary to specify it, a satisfied invariant, an expression which the chemico-graphical representation of invariants or covariants will serve to explain and justify.

In an elucidatory course of lectures such as the present, it will be advisable to follow a freer order of treatment than would be suitable to the presentation of it in a systematic memoir. My object is to make the theory known, to excite curiosity regarding it, and to invite co-operation in the task of its development.

By way of introduction to the subject, let us begin with an investigation of the properties of a differential expression involving only the first, second and third differential coefficients of either of two variables in respect to the other. For this purpose let us consider not what I have called the Schwarzian itself, which is an integral rational function of these three quantities, but the fractional expression
\[\frac{\frac{d^3y}{dx^3}}{\frac{dy}{dx}} - \frac{3}{2}\left(\frac{\frac{d^2y}{dx^2}}{\frac{dy}{dx}}\right)^2\]
which becomes the Schwarzian when cleared of fractions, and which after Cayley we may call the Schwarzian Derivative and denote by
\[(y, x);\]
\((x, y)\) will then of course mean
\[\frac{\frac{d^3x}{dy^3}}{\frac{dx}{dy}} - \frac{3}{2}\left(\frac{\frac{d^2x}{dy^2}}{\frac{dx}{dy}}\right)^2.\] \NFolio{S4}{305}It is easy to establish the identical equation
\[(y, x) = - \left(\frac{dy}{dx}\right)^2 (x, y). \tag{1}\]
Using for brevity \(y'\), \(y''\), \(y'''\) to denote, as usual,
\[\frac{dy}{dx}, \quad \frac{d^2y}{dx^2}, \quad \frac{d^3y}{dx^3},\]
and \(x_{\prime}\), \(x_{\prime\prime}\), \(x_{\prime\prime\prime}\) to denote
\[\frac{dx}{dy}, \quad \frac{d^2x}{dy^2}, \quad \frac{d^3x}{dy^3},\]
respectively, the relation to be verified is
\[\frac{2y'y''' - 3y''^2}{y'^2} = - y'^2 . \frac{2x_{\prime}x_{\prime\prime\prime} - 3x_{\prime\prime}^2}{x_{\prime}^2}.\]
Now,
\[x_{\prime} = \frac{1}{y'},\]
\[x_{\prime\prime} = \frac{d}{dy}(x_{\prime}) = \frac{1}{y'} . \frac{d}{dx}\left(\frac{1}{y'}\right) = - \frac{y''}{y'^3},\]
and
\[x_{\prime\prime\prime} = \frac{d}{dy}(x_{\prime\prime}) = \frac{1}{y'} . \frac{d}{dx}\left(- \frac{y''}{y'^3}\right) = - \frac{y'''}{y'^4} + \frac{3y''^2}{y'^5}.\]
Whence we obtain
\[\begin{aligned} 2x_{\prime}x_{\prime\prime\prime} - 3x_{\prime\prime}^2 &= \left(- \frac{2y'''}{y'^5} + \frac{6y''^2}{y'^6}\right) - \frac{3y''^2}{y'^6} \\ &= - \frac{1}{y'^6}(2y'y''' - 3y''^2), \end{aligned}\]
and the truth of (1) is manifest.

This may be put under the form
\[\frac{2y'y''' - 3y''^2}{y'^3} = - \frac{2x_{\prime}x_{\prime\prime\prime} - 3x_{\prime\prime}^2}{x_{\prime}^3},\]
showing that a certain function of the first, second and third derivatives of one variable in respect to another remains unaltered, save as to algebraical sign, when the variables are interchanged. An example of a similar kind with which we are all familiar is presented by the well-known function \(\frac{d^2y}{dx^2} \div \left(\frac{dy}{dx}\right)^{\frac{3}{2}}\), which is equal to \(- \frac{d^2x}{dy^2} \div \left(\frac{dx}{dy}\right)^{\frac{3}{2}}\).

We are thus led to inquire whether there may not be an infinite number of algebraical functions of differential derivatives which possess a similar property, and by prosecuting this inquiry to lay the foundations of the theory of Reciprocation or Reciprocants.

Having regard to the fact that the present theory originated in that of the Schwarzian Derivative, I shall proceed to demonstrate, although this is \NFolio{S4}{306}not strictly necessary for the theory of Reciprocants, the remarkable identity
\[(y, x) - (z, x) = \left(\frac{dz}{dx}\right)^2 . (y, z).\]
This identical relation is the fundamental property of Schwarzians, and from it every other proposition concerning their form is an immediate deduction.

In the following proof\Fn{As originally given in the \emph{Messenger of Mathematics}, Vol. \textsc{xv}., this was defaced by so many errata as to render expedient its reproduction in a corrected form.}, \(y\) and \(z\) are regarded as two given functions of any variable \(t\), and \(x\) as a variable function of the same: so that \(y\) and \(z\) are functions of \(x\) for any given function that \(x\) is of \(t\).

It will be seen that
\[\{(y, x) - (z, x)\}\left(\frac{dx}{dz}\right)^2\]
remains unaltered by any infinitesimal variation \(\theta\) of \(x\), that is, when \(x\) becomes \(x + \epsilon\phi(x)\), \(\epsilon\) being an infinitesimal constant and \(\phi(x)\) an arbitrary finite function of \(x\).

For brevity, let accents denote differential derivation in regard to \(x\), and let any function of \(x\) enclosed in a square parenthesis signify the augmented value of that function when \(x\) becomes \(x + \theta\). In calculating such augmented values, since we suppose that \(\theta = \epsilon\phi(x)\), it is clear that \(\theta\), \(\theta'\), \(\theta'' \ldots\) are each of them infinitesimals of the first order, and consequently that all products, and all powers higher than the first of these quantities, may be neglected.

We have therefore
\[\begin{aligned}{} [y'] &= \frac{dy}{dx + d\theta} = \frac{y'}{1 + \theta'} = y' - \theta'y' \\{} [y''] &= \frac{d[y']}{dx + d\theta} = \frac{\frac{d}{dx}(y' - \theta'y')}{1 + \theta'} = \frac{y''(1 - \theta') - \theta''y'}{1 + \theta'} \\ &= y'' - 2\theta'y'' - \theta''y' \\{} [y'''] &= \frac{d[y'']}{dx + d\theta} = \frac{\frac{d}{dx}(y'' - 2\theta'y'') - \theta''y'}{1 + \theta'}\Sic{336} = \frac{y'''(1 - 2\theta') - 3\theta''y'' - \theta'''y'}{1 + \theta'} \\ &= y''' - 3\theta'y''' - 3\theta''y'' - \theta'''y'. \end{aligned}\]

Hence
\[\begin{aligned}{} [y'y'''] &= y'y''' - 4\theta'y'y''' - 3\theta''y'y'' - \theta'''y'^2 \\ \frac{3}{2}[y''^2] &= \frac{3}{2}y''^2 - 6\theta'y''^2 - 3\theta''y'y'' \\{} [y'^2] &= y'^2 - 2\theta'y'^2. \end{aligned}\]
And since by definition
\[(y, x) = \frac{y'y''' - \frac{3}{2}y''^2}{y'^2},\] \NFolio{S4}{307}we readily obtain
\[[(y, x)] = \frac{(y, x)}{1 - 2\theta'} - 4\theta'(y, x) - \theta''' = (y, x)(1 - 2\theta') - \theta'''.\]
So also
\[[(z, x)] = (z, x)(1 - 2\theta') - \theta'''.\]
Whence by subtraction
\[[(y, x) - (z, x)] = (1 - 2\theta')\{(y, x) - (z, x)\}.\]
Dividing the left-hand side of this by \([z'^2]\), and the right-hand side by \(z'^2(1 - 2\theta')\) which is the equivalent of \([z'^2]\), our final result is
\[\left[\frac{(y, x) - (z, x)}{z'^2}\right] = \frac{(y, x) - (z, x)}{z'^2}.\]
Thus, then, we have seen that the expression
\[\frac{(y, x) - (z, x)}{\left(\frac{dz}{dx}\right)^2}\]
does not vary when \(x\) receives an infinitesimal variation \(\epsilon\phi(x)\), from which it follows, by the general principle of successive continuous accumulation, that the same will be true when \(x\) undergoes any finite arbitrary variation, and consequently this expression has a value which is independent of the form of \(x\) regarded as a function of \(t\); it will, of course, be remembered that \(y\) and \(z\) are supposed to be invariable functions of \(t\). Let \(x\) become \(z\), then \((y, x)\) becomes \((y, z)\), while at the same time \((z, x)\) vanishes and \(\frac{dz}{dx}\) becomes unity: so that we obtain
\[\frac{(y, x) - (z, x)}{\left(\frac{dz}{dx}\right)^2} = (y, z).\]
Hence, \emph{whatever} function \(x\) may be of \(t\),
\[(y, x) - (z, x) = \left(\frac{dz}{dx}\right)^2 . (y, z). \tag{2}\]
To this fundamental proposition the equation marked (1), itself the important point in regard to the Theory of Reciprocants, is an immediate corollary. For if in (2) we interchange \(y\) and \(z\), it becomes
\[(z, x) - (y, x) = \left(\frac{dy}{dx}\right)^2 . (z, y);\]
and now, making \(x = z\), we have
\[- (y, z) = \left(\frac{dy}{dz}\right)^2 . (z, y),\]
which is the same as (1), except that \(z\) occupies the place of \(x\).

\NFolio{S4}{308}But (1) may be obtained more immediately from (2) by substituting in it \(x\) for \(y\) and \(y\) for \(z\), leaving \(x\) unaltered; when it becomes
\[- (y, x) = \left(\frac{dy}{dx}\right)^2 . (x, y).\]
This is equivalent to saying that
\[2y'y''' - 3y''^2 = - y'^6(2x_{\prime}x_{\prime\prime\prime} - 3x_{\prime\prime}^2),\]
a verification of which has been given already.

Observe that \(\frac{y'y''' - \frac{3}{2}y''^2}{y'^2}\) or \((y, x)\) contains \(\left(\frac{dy}{dx}\right)^2\) in its denominator and \((x, y)\) contains \(\left(\frac{dx}{dy}\right)^2\) in its denominator, which is the same as \(\left(\frac{dy}{dx}\right)^2\) in the numerator. Thus it is that the \emph{square} of \(\frac{dy}{dx}\) enters three times.

Let me insist for a moment on the import of the fact brought to light in the course of this investigation, that \(\frac{(y, x) - (z, x)}{\left(\frac{dz}{dx}\right)^2}\) is invariable when \(x\), \(y\) and \(z\) being regarded as functions of \(t\), \(x\) alters its form, but \(y\) and \(z\) retain theirs. Of course we might write \(\left(\frac{dy}{dx}\right)^2\) in the denominator instead of \(\left(\frac{dz}{dx}\right)^2\), and then make the same affirmation as before; as will be evident if we only remember that by hypothesis \(y\) and \(z\) are both of them constant functions of \(t\), and that therefore \(\left(\frac{dz}{dy}\right)^2\) must also be so. This is tantamount to saying that when the same conditions are fulfilled \(\{(y, x) - (z, x)\}(dx)^2\) is invariable, that is, that when \(x\) becomes \(X\) in virtue of any substitution (including a homographic one) impressed upon it,
\[\{(y, x) - (z, x)\}(dx)^2 = \{(y, X) - (z, X)\}(dX)^2,\]
and thus we see that when \(x\) becomes \(X\),
\[(y, x) - (z, x)\]
remains unaltered except that it takes to itself the factor \(\left(\frac{dX}{dx}\right)^2\) which depends solely on the particular substitution impressed on \(x\).

If
\[y = f(x), \quad z = \phi(x), \text{ and } X = \omega(x),\]
our formula becomes
\[\{(fx, x) - (\phi x, x)\}(dx)^2 = \{(f\omega^{-1}X, X) - (\phi\omega^{-1}X, X)\}(dX)^2,\]
so that, speaking of Quantics and Covariants with respect to a single variable \(x\), \((fx, x) - (\phi x, x)\) is to all intents and purposes a Covariant to the simultaneous forms \(f(x)\) and \(\phi(x)\), in a sense comprehending but far transcending that in which the term is ordinarily employed; for it remains a persistent \NFolio{S4}{309}factor of its altered self when for \(x\) any arbitrary function of \(x\) is substituted, the new factor taken on depending wholly and solely on the particular substitution impressed upon \(x\). In the ordinary theory of invariants, the substitution impressed is limited to be homographic; in this case it is absolutely general. We might, moreover, add as a corollary that if \((y, x)\), \((z, x)\), \((u, x) \ldots\) are regarded as roots of any Binary Quantic, every invariant of that Binary Quantic is a covariant in the extended sense in which the word has just been used, in respect to the system of simultaneous forms \(f(x)\), \(\phi(x)\), \(\psi(x) \ldots\). For every such invariant will be a function of
\[(y, x) - (z, x), \quad (y, x) - (u, x), \quad (z, x) - (u, x), \ldots\]
and will therefore remain a persistent factor of its altered self, taking on a power of \(\frac{dX}{dx}\) as its extraneous factor.

Calling \((fx, x)\) the Schwarzian Derivative of \(f(x)\), our theorem may be stated in general terms as follows:

\emph{All invariants of a Binary Quantic whose roots are the Schwarzian Derivatives of a given set of functions of the same variable are Covariants (in an extended sense) of that set of functions.}

The theory of the Schwarzian derivative originates in that of the linear differential equation of the second order,
\[u'' + 2Pu' + Qu = 0,\]
which becomes, when we write \(u = ve^{-\int Pdx}\),
\[v'' + Iv = 0,\]
where
\[I = Q - P^2 - P'.\]

Now, suppose that \(u_1\) and \(u_2\) are any two particular solutions of the first of these equations, and let \(z\) denote their mutual ratio; so that, when \(v_1\) and \(v_2\) are the corresponding particular solutions of the second equation, we readily obtain
\[z = \frac{u_2}{u_1} = \frac{v_2}{v_1},\]
and therefore,
\[z' = \frac{v_1v_2' - v_2v_1'}{v_1^2}.\]

A second differentiation gives
\[z'' = \frac{v_1v_2'' - v_2v_1''}{v_1^2} - \frac{2v_1'(v_1v_2' - v_2v_1')}{v_1^3}.\]

But since
\[\frac{v_1''}{v_1} = \frac{v_2''}{v_2} = - I,\]
the first term of the expression just found vanishes identically, and we have
\[z'' = - \frac{2v_1'z'}{v_1},\] \NFolio{S4}{310}or,
\[v_1' = - \frac{z''v_1}{2z'}.\]

Differentiating this again, we find
\[\begin{aligned} - 2v_1'' &= \left(\frac{z'''}{z'} - \frac{z''^2}{z'^2}\right)v_1 + \frac{z''}{z'}v_1' \\ &= \left(\frac{z'''}{z'} - \frac{3}{2}\frac{z''^2}{z'^2}\right)v_1. \end{aligned}\]

Hence
\[\frac{z'''}{z'} - \frac{3}{2}\frac{z''^2}{z'^2} = 2I,\]
where the left-hand side of the equation is “the Schwarzian Derivative” with \(z\) written in the place of \(y\).

\ShortRule
\Head{LECTURE II.}
The expression \(2y'y''' - 3y''^2\), which we have called the Schwarzian, may be termed a reciprocant, meaning thereby that on interchanging \(y'\), \(y''\), \(y'''\) with \(x_{\prime}\), \(x_{\prime\prime}\), \(x_{\prime\prime\prime}\) its form remains unaltered, save as to the acquisition of what may be called an extraneous factor, which, in the case before us, is a power of \(y'\) (with a multiplier \(- 1\)). Before we proceed to consider other examples of reciprocants it will be useful to give formulae by means of which the variables may be readily interchanged in any differential expression.

We shall write \(t\) for \(y'\) and \(\tau\) for its reciprocal \(x_{\prime}\), using the letters \(a\), \(b\), \(c\), \(\ldots\) to denote the second, third, fourth, etc., differential derivatives of \(y\) with respect to \(x\), and \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) to denote those of \(x\) with respect to \(y\). The advantage of this notation will be seen in the sequel.

The values of \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) in terms of \(t\), \(a\), \(b\), \(c\), \(\ldots\) are given by the formulae
\[\begin{array}{l} \alpha = - a \div t^3, \\ \beta = - bt + 3a^2 \div t^5, \\ \gamma = - ct^2 + 10abt - 15a^3 \div t^7, \\ \delta = - dt^3 + (15ac + 10b^2)t^2 - 105a^2bt + 105a^4 \div t^9, \\ \epsilon = - et^4 + (21ad + 35bc)t^3 - (210a^2c + 280ab^2)t^2 + 1260a^3bt - 945a^5 \div t^{11}, \\ \hdotsfor{1} \end{array}\]

If, in these equations, we write
\[a = 1.2.a_0, \quad b = 1.2.3.a_1, \quad c = 1.2.3.4.a_2, \ldots\]
and
\[\alpha = 1.2.\alpha_0, \quad \beta = 1.2.3.\alpha_1, \quad \gamma = 1.2.3.4.\alpha_2, \ldots\] \NFolio{S4}{311}they become
\[\begin{array}{l} \alpha_0 = - a_0 \div t^3, \\ \alpha_1 = - a_1t + 2a_0^2 \div t^5, \\ \alpha_2 = - a_2t^2 + 5a_0a_1t - 5a_0^3 \div t^7, \\ \alpha_3 = - a_3t^3 + (6a_0a_2 + 3a_1^2)t^2 - 21a_0^2a_1t + 14a_0^4 \div t^9, \\ \alpha_4 = - a_4t^4 + (7a_0a_3 + 7a_1a_2)t^3 - (28a_0^2a_2 + 28a_1^2\Sic{337})t^2 + 84a_0^3a_1t - 42a_0^5 \div t^{11}, \\ \hdotsfor{1} \end{array}\]

Any one of the formulae in either set may be deduced from the formula immediately preceding it by a simple process of differentiation.

Thus, since
\[\beta = \frac{- bt + 3a^2}{t^5} \text{ and } \frac{d}{dy} = \frac{1}{t} . \frac{d}{dx},\]
we have
\[\frac{d\beta}{dy} = \frac{1}{t} . \frac{d}{dx}\left(\frac{- bt + 3a^2}{t^5}\right).\]

But
\[\frac{d\beta}{dy} = \gamma \text{ and } \frac{d}{dx} = a\partial_t + b\partial_a + c\partial_b + \ldots,\]
so that
\[\begin{aligned} \gamma &= \frac{1}{t}(a\partial_t + b\partial_a + c\partial_b + \ldots)\left(\frac{- bt + 3a^2}{t^5}\right) \\ &= \frac{1}{t^7}(- ct^2 + 10abt - 15a^3). \end{aligned}\]

By continually operating with \(\frac{1}{t}(a\partial_t + b\partial_a + c\partial_b + \ldots)\) the table may be extended as far as we please, the expressions on the right-hand side being the successive values of
\[\left\{\frac{1}{t}(a\partial_t + b\partial_a + c\partial_b + \ldots)\right\}^n\left(- \frac{a}{t^3}\right)\]
found by giving to \(n\) the values \(0\), \(1\), \(2\), \(3\), \(\ldots\).

Precisely similar reasoning shows that, when the modified letters \(a_0\), \(a_1\), \(a_2\), \(\ldots\) are used,
\[(n + 2)\alpha_n = \frac{1}{t}(2a_0\partial_t + 3a_1\partial_{a_0} + 4a_2\partial_{a_1} + \ldots)\alpha_{n-1},\]
and that
\[\alpha_n = \frac{\left\{\frac{1}{t}(2a_0\partial_t + 3a_1\partial_{a_0} + 4a_2\partial_{a_1} + \ldots)\right\}^n\left(- \frac{a_0}{t^3}\right)}{3.4.5 \ldots (n + 2)}.\]

A proof of the formula
\[\alpha_n = - t^{-n-3}(e^{-\frac{V}{t}})a_n,\]
obtained by Mr Hammond, in which
\[V = 4 . \frac{a_0^2}{2}\partial_{a_1} + 5a_0a_1\partial_{a_2} + 6\left(a_0a_2 + \frac{a_1^2}{2}\right)\partial_{a_3} + 7(a_0a_3 + a_1a_2)\partial_{a_4} + \ldots,\]
will be given later on, when we treat of this operator, which, in the theory of Reciprocants, is the analogue of the operator \(a\partial_b + 2b\partial_c + 3c\partial_d + \ldots\), with which we are familiarly acquainted in the theory of Invariants.

\NFolio{S4}{312}Consider the expression
\[ct - 5ab.\]

If, in \(\gamma\tau - 5\alpha\beta\), which may be called its transform, we write
\[\tau = \frac{1}{t}, \quad \alpha = - \frac{a}{t^3}, \quad \beta = \frac{- bt + 3a^2}{t^5}, \quad \gamma = \frac{- ct^2 + 10abt - 15a^3}{t^7},\]
this becomes a fraction whose denominator is \(t^8\), while its numerator is
\[- ct^2 + 10abt - 15a^3 + 5a(- bt + 3a^2) = - ct^2 + 5abt.\]

Removing the common factor \(t\) from the numerator and denominator of this fraction, we have
\[\gamma\tau - 5\alpha\beta = - \frac{ct - 5ab}{t^7}.\]

Here, then, as in the case of the well-known monomial for which
\[a = - t^3\alpha,\]
and the Schwarzian for which
\[2bt - 3a^2 = - t^6(2\beta\tau - 3\alpha^2),\]
the expression
\[ct - 5ab = - t^7(\gamma\tau - 5\alpha\beta)\]
changes its sign on reciprocation.

That reciprocation is not always accompanied with a change of sign will be clear if we consider the product of any pair of the three expressions given above. Or we may take, as an example of a reciprocant in which this change of sign does not occur, the form
\[3ac - 5b^2.\]

Here
\[3\alpha\gamma - 5\beta^2 = \frac{3a(ct^2 - 10abt + 15a^3) - 5(bt - 3a^2)^2}{t^{10}}.\]

In the fraction on the right-hand side the only surviving terms of the numerator are those containing the highest power of \(t\), the rest destroying one another. Thus
\[3\alpha\gamma - 5\beta^2 = \frac{1}{t^8}(3ac - 5b^2).\]

Reciprocants which change their sign when the variables \(x\) and \(y\) are interchanged, will be said to be of odd character; those, on the contrary, which keep their sign unchanged will be said to be of even character. The distinction is an important one, and will be observed in what follows.

Forms such as the one just considered, where \(t\) does not appear in the form itself, but only in the extraneous factor, will be called Pure Reciprocants, in order to distinguish them from those forms (of which the Schwarzian \(2tb - 3a^2\) is an example) into which \(t\) enters, which will be called Mixed Reciprocants. It will be seen hereafter that Pure Reciprocants are the analogues of the invariants of Binary Quantics.

\NFolio{S4}{313}With modified letters (that is, writing \(a = 2a_0\), \(b = 6a_1\), and \(c = 24a_2\))
\[3ac - 5b^2 \text{ becomes } 144a_0a_2 - 180a_1^2 = 36(4a_0a_2 - 5a_1^2).\]

Operating on this with
\[V = 2a^2\Sic{338}\partial_{a_1} + 5a_0a_1\partial_{a_2} + \ldots,\]
we have
\[V(4a_0a_2 - 5a_1^2) = 0.\]

We shall prove subsequently that all Pure Reciprocants are, in like manner, subject to annihilation by the operator \(V\).

Hitherto we have only considered homogeneous forms; let us now take as an example of a non-homogeneous reciprocant the expression
\[(1 + t^2)b - 3a^2t.\]

Here
\[\begin{aligned} (1 + \tau^2)\beta - 3\alpha^2\tau &= \left(1 + \frac{1}{t^2}\right)\left(\frac{- bt + 3a^2}{t^5}\right) - \frac{3a^2}{t^7} \\ &= \frac{(1 + t^2)(- bt + 3a^2) - 3a^2}{t^7}. \end{aligned}\]

In the numerator of this fraction the terms \(+ 3a^2\) and \(- 3a^2\) cancel, a factor \(t\) divides out, and we have finally
\[(1 + \tau^2)\beta - 3\alpha^2\tau = - \frac{(1 + t^2)b - 3a^2t}{t^6}.\]

In general, a Reciprocant may be defined to be a function \(F\) of such a kind that \(F(\tau,\penalty300  \alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \ldots)\) contains \(F(t,\penalty300  a,\penalty300  b,\penalty300  c,\penalty300  \ldots)\) as a factor. An important special case is that in which the other factor is merely numerical; the function \(F\) is then said to be an Absolute Reciprocant.

When we limit ourselves to the case where \(F\) is a rational integral function of the letters, it may be proved that
\[F(t, a, b, c, \ldots) = \pm t^\mu F(\tau, \alpha, \beta, \gamma, \ldots).\]

For, in the first place, since any one of the letters \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) is a rational function of \(t\), \(a\), \(b\), \(c\), \(\ldots\) and integral with respect to all of them except \(t\), containing only a power of this letter in the denominator, it is clear that any rational integral function of \(\tau\), \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) such as \(F(\tau,\penalty300  \alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \ldots)\) is supposed to be, must be a rational integral function of \(t\), \(a\), \(b\), \(c\), \(\ldots\) divided by some power of \(t\). But since \(F\) is a reciprocant, \(F(\tau,\penalty300  \alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \ldots)\) must contain \(F(t,\penalty300  a,\penalty300  b,\penalty300  c,\penalty300  \ldots)\) as a factor; and if we suppose the other factor to be
\[\frac{\phi(t, a, b, c, \ldots)}{t^\lambda},\]
we must have
\[F(\tau, \alpha, \beta, \gamma, \ldots) = \frac{\phi(t, a, b, c, \ldots)}{t^\lambda}F(t, a, b, c, \ldots),\]
where \(\phi\) is rational and integral with respect to all the letters.

\NFolio{S4}{314}Moreover,
\[F(t, a, b, c, \ldots) = \frac{\phi(\tau, \alpha, \beta, \gamma, \ldots)}{\tau^\lambda}F(\tau, \alpha, \beta, \gamma, \ldots).\]

Hence we must have identically
\[\phi(t, a, b, c, \ldots)\phi(\tau, \alpha, \beta, \gamma, \ldots) = 1,\]
where, on the supposition that the functions \(\phi\) contain other letters besides \(t\) and \(\tau\), \(\phi(t,\penalty300  a,\penalty300  b,\penalty300  c,\penalty300  \ldots)\) is, and \(\phi(\tau,\penalty300  \alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \ldots)\) can be expressed as, a rational function integral as regards the letters \(a\), \(b\), \(c\), \(\ldots\). But this supposition is manifestly inadmissible, for the product of two integral rational functions of \(a\), \(b\), \(c\), \(\ldots\) cannot be identically equal to unity. Hence \(t\) is the only letter that can appear in the extraneous factor and we may write
\[F(\tau, \alpha, \beta, \gamma, \ldots) = \frac{\psi(t)}{t^\lambda}F(t, a, b, c, \ldots)\]
where \(\psi(t)\) is a rational integral function.

The same reasoning as before shows that we must have identically
\[\psi(t)\psi(\tau) = 1.\]

But this cannot be true if \(\psi(t)\) has any root different from zero; for if we give \(t\) such a value as will make \(\psi(t)\) vanish, this value must also make \(\psi(\tau)\) infinite; and since
\[\begin{aligned} \psi(\tau) &= A + B\tau + C\tau^2 + \ldots + M\tau^m \\ &= A + \frac{B}{t} + \frac{C}{t^2} + \ldots + \frac{M}{t^m}, \end{aligned}\]
the only value of \(t\) for which \(\psi(\tau)\) becomes infinite is a zero value. Hence \(\psi(t)\) is of the form \(Mt^m\), and consequently \(\psi(\tau) = M\tau^m\). Thus
\[\psi(t)\psi(\tau) = M^2t^m\tau^m = 1,\]
and therefore
\[M^2 = 1.\]

We have now proved that if \(F\) is a rational integral reciprocant,
\[F(t, a, b, c, \ldots) = \pm t^\mu F(\tau, \alpha, \beta, \gamma, \ldots),\]
or we may say,
\[= (-)^\kappa t^\mu F(\tau, \alpha, \beta, \gamma, \ldots),\]
where \(\kappa = 1\) or \(0\) according as the reciprocant is of odd or even character.

It obviously follows that the product or quotient of any two rational integral reciprocants is itself a reciprocant; but it must be carefully observed that this is not true of their sum or difference unless certain conditions are fulfilled. For if we write
\[F_1(t, a, \ldots) = (-)^{\kappa_1}t^{\mu_1}F_1(\tau, \alpha, \ldots)\]
and
\[F_2(t, a, \ldots) = (-)^{\kappa_2}t^{\mu_2}F_2(\tau, \alpha, \ldots),\]
we see that
\[pF_1(t, a, \ldots) + qF_2(t, a, \ldots) = (-)^{\kappa_1}t^{\mu_1}pF_1(\tau, \alpha, \ldots) + (-)^{\kappa_2}t^{\mu_2}qF_2(\tau, \alpha, \ldots),\] \NFolio{S4}{315}and consequently this expression will be a reciprocant if \(\kappa_1 = \kappa_2\) and \(\mu_1 = \mu_2\), but not otherwise. If we call the index of \(t\) in the extraneous factor the \emph{characteristic}, what we have proved is that no linear function of two reciprocants can be a reciprocant, unless they have the same characteristic and are of the same character. In dealing with Absolute Reciprocants, since the characteristic of these is always zero, we need only attend to their character.

I propose for the present to confine myself to homogeneous and isobaric reciprocants\Fn{Here and elsewhere the word \emph{reciprocant} is used in the sense of \emph{rational integral reciprocant}: this will always be done when there is no danger of confusion arising from it.}, that is, to such as are homogeneous and isobaric when the letters \(t\), \(a\), \(b\), \(c\), \(\ldots\) are considered to be each of degree \(1\), their respective weights being \(- 1\), \(0\), \(1\), \(2\), \(\ldots\). The letter \(w\) will be used to denote the weight of such a reciprocant, \(i\) its degree, and \(j\) its extent, that is, the weight of the most advanced letter which it contains.

Let any such reciprocant \(F(t,\penalty300  a,\penalty300  b,\penalty300  c,\penalty300  \ldots)\) contain a term \(At^va^lb^mc^n \ldots\), then
\[v + l + m + n + \ldots = i,\]
and
\[- v + m + 2n + \ldots = w.\]

The corresponding term in \(F(\tau,\penalty300  \alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \ldots)\) will be \(A\tau^v\alpha^l\beta^m\gamma^n \ldots\) where
\[\tau = \frac{1}{t}, \quad \alpha = - \frac{a}{t^3}, \quad \beta = - \frac{b}{t^4} + \ldots, \quad \gamma = - \frac{c}{t^5} + \ldots, \text{ etc.}\]

Now, if no term of \(F\) contains a smaller number of the letters \(a\), \(b\), \(c\), \(\ldots\) than are found in the term we are considering, the first terms of \(\beta\), \(\gamma\), etc., may be taken instead of these quantities themselves and \(A\tau^v\alpha^l\beta^m\gamma^n \ldots\) may be replaced by
\[(-)^{l+m+n+\ldots}At^{-v-3l-4m-5n-\ldots}a^lb^mc^n \ldots = (-)^{i-v}At^{v-3i-w}a^lb^mc^n \ldots.\]

But since
\[F(t, a, b, c, \ldots) = (-)^\kappa t^\mu F(\tau, \alpha, \beta, \gamma, \ldots)\]
we must have identically
\[At^va^lb^mc^n \ldots = (-)^{i-v+\kappa}At^{\mu+v-3i-w}a^lb^mc^n \ldots.\]

Hence the character is even or odd according to the parity of \(i - v\) (that is, of the smallest number of letters different from \(t\) in any term), and the characteristic \(\mu = 3i + w\).

The type of a reciprocant depends on the \emph{character}, weight, degree and extent. As the extraneous factor is always of the form \((-)^\kappa t^\mu\), where \(\kappa\) is \(1\) or \(0\), we may define the type of a reciprocant by
\[1 : w : i, j \text{ or } 0 : w : i, j,\]
according as its character is odd or even.

For Pure Reciprocants the smallest number of letters different from \(t\) in any term is (since all the letters are different from \(t\)) the same as its degree. \NFolio{S4}{316}Hence the character of a Pure Reciprocant is odd or even according to the parity of \(i\), and for this reason the type of a Pure Reciprocant may be defined by \(w : i, j\).

A linear combination of reciprocants of the same type will be a reciprocant, for when the type is known both the character and characteristic are given.

\ShortRule
\Head{LECTURE III.}
Let \(F\) be any function (not necessarily homogeneous or even algebraical) of the differential derivatives which acquires a numerical multiplier \(M\), but is otherwise unchanged when the reciprocal substitution of \(x\) for \(y\) and \(y\) for \(x\) is effected. A second reciprocation multiplies the function again by \(M\), and thus the total effect of both substitutions is to multiply \(F\) by \(M^2\). But since the second reciprocation reproduces the original function, we must have \(M^2 = 1\). Functions of this kind are therefore unaltered by reciprocation (except it may be in sign), and for this reason are called \emph{Absolute Reciprocants}. These, as we shall presently see, play an important part in the general theory. Like all other reciprocants, they range naturally in two distinct classes, those of odd and those of even character.

It is perhaps worthy of notice that the extraneous factor of a general reciprocant is the exponential of an absolute reciprocant of odd character. For if
\[F(t, a, b, c, \ldots) = \phi(t, a, b, c, \ldots)F(\tau, \alpha, \beta, \gamma, \ldots),\]
we must still have, as before,
\[\phi(t, a, b, c, \ldots)\phi(\tau, \alpha, \beta, \gamma, \ldots) = 1;\]
that is
\[\log \phi(t, a, b, c, \ldots) = - \log \phi(\tau, \alpha, \beta, \gamma, \ldots);\]
or \(\log \phi(t,\penalty300  a,\penalty300  b,\penalty300  c,\penalty300  \ldots)\) is an absolute reciprocant of odd character.

An absolute reciprocant may be obtained from any pair of rational integral reciprocants in the same way that an absolute invariant is found from two ordinary invariants. For let
\[F_1(t, a, b, c, \ldots) = (-)^{\kappa_1}t^{\mu_1}F_1(\tau, \alpha, \beta, \gamma, \ldots),\]
and
\[F_2(t, a, b, c, \ldots) = (-)^{\kappa_2}t^{\mu_2}F_2(\tau, \alpha, \beta, \gamma, \ldots),\]
then
\[\frac{\{F_1(t, a, b, c, \ldots)\}^{\mu_2}}{\{F_2(t, a, b, c, \ldots)\}^{\mu_1}} = (-)^{\kappa_1\mu_2-\kappa_2\mu_1}\frac{\{F_1(\tau, \alpha, \beta, \gamma, \ldots)\}^{\mu_2}}{\{F_2(\tau, \alpha, \beta, \gamma, \ldots)\}^{\mu_1}};\]
or we may say that \(F_1^{\mu_2} \div F_2^{\mu_1}\) is an absolute reciprocant of even or odd character according to the parity of \(\kappa_1\mu_2 - \kappa_2\mu_1\).

\NFolio{S4}{317}Thus, for example, from
\[a = - t^3\alpha\]
and
\[3ac - 5b^2 = t^8(3\alpha\gamma - 5\beta^2)\]
we form \(\frac{(3ac - 5b^2)^3}{a^8}\), an absolute reciprocant of even character.

From a reciprocant \(F\) whose characteristic is \(\mu\) we obtain an absolute reciprocant of the same character as \(F\) by dividing it by \(t^{\frac{\mu}{2}}\).

For if we only remember that \(\tau = \frac{1}{t}\), it obviously follows that
\[F(t, a, b, c, \ldots) = \pm t^\mu F(\tau, \alpha, \beta, \gamma, \ldots)\]
can be written in the form
\[\frac{F(t, a, b, c, \ldots)}{t^{\frac{\mu}{2}}} = \pm \frac{F(\tau, \alpha, \beta, \gamma, \ldots)}{\tau^{\frac{\mu}{2}}},\]
where the original character of the reciprocant \(F\) is preserved.

It may be noticed that a reciprocant of odd character cannot be divided by \(\surd(- 1)t^{\frac{\mu}{2}}\) so as to give an absolute reciprocant of even character; for, the reciprocal of \(F\) being \(- t^\mu F'\), that of \(F \div \surd(- 1)t^{\frac{\mu}{2}}\) will still be \(- F' \div \surd(- 1)\tau^{\frac{\mu}{2}}\). The character of a reciprocant is thus seen to be one of its indelible attributes.

As simple examples of absolute reciprocants we may take \(\frac{3ac - 5b^2}{t^4}\), which becomes on reciprocation \(\frac{3\alpha\gamma - 5\beta^2}{\tau^4}\), and \(\frac{a}{t^{\frac{3}{2}}}\), which reciprocates into \(- \frac{\alpha}{\tau^{\frac{3}{2}}}\). The character of the former is even, that of the latter odd.

Observing that
\[\log t = - \log \tau \text{ and } \frac{1}{\surd t} . \frac{d}{dx} = \frac{1}{\surd \tau} . \frac{d}{dy},\]
we have
\[\left(\frac{1}{\surd t} . \frac{d}{dx}\right)\log t = - \left(\frac{1}{\surd \tau} . \frac{d}{dy}\right)\log \tau.\]

From this, in like manner, we obtain
\[\left(\frac{1}{\surd t} . \frac{d}{dx}\right)^2\log t = - \left(\frac{1}{\surd \tau} . \frac{d}{dy}\right)^2\log \tau;\]
and so, in general,
\[\left(\frac{1}{\surd t} . \frac{d}{dx}\right)^i\log t = - \left(\frac{1}{\surd \tau} . \frac{d}{dy}\right)^i\log \tau.\]

\NFolio{S4}{318}Hence \(\left(\frac{1}{\surd t} . \frac{d}{dx}\right)^i\log t\) is an absolute reciprocant, and of an odd character, for all positive integral values of \(i\). We thus obtain a series of fractions with rational integral homogeneous reciprocants in their numerators and powers of \(t^{\frac{3}{2}}\) in their denominators. It will be sufficient, before proceeding to the more general theory of \emph{Eduction}, as it may be called, to examine, by way of illustration, the cases in which \(i = 1\), \(2\) and \(3\).

Let \(i = 1\); then
\[\left(\frac{1}{\surd t} . \frac{d}{dx}\right)\log t = \frac{a}{t^{\frac{3}{2}}}.\]

So that, in the case where \(i = 2\), we have
\[\begin{aligned} \left(\frac{1}{\surd t} . \frac{d}{dx}\right)^2\log t = \left(\frac{1}{\surd t} . \frac{d}{dx}\right)\frac{a}{t^{\frac{3}{2}}} &= \frac{b}{t^2} - \frac{3}{2} . \frac{a^2}{t^3} \\ &= \frac{2bt - 3a^2}{2t^3}. \end{aligned}\]

The numerator of this fraction is the Schwarzian.

In like manner, when \(i = 3\),
\[\left(\frac{1}{\surd t} . \frac{d}{dx}\right)^3\log t = \left(\frac{1}{\surd t} . \frac{d}{dx}\right)\left(\frac{2bt - 3a^2}{2t^3}\right) = \frac{2ct - 4ab}{2t^{\frac{7}{2}}} - \frac{6abt - 9a^3}{t^{\frac{9}{2}}}\Sic{339} = \frac{2ct^2 - 10abt + 9a^3}{2t^{\frac{9}{2}}}.\]

But here a reduction may be effected, for \(\left(\frac{a}{t^{\frac{3}{2}}}\right)^3\), as well as \(\frac{a}{t^{\frac{3}{2}}}\) itself, is an absolute reciprocant of the same character as the whole of the expression just found. Hence we may reject the term \(\frac{9}{2} . \frac{a^3}{t^{\frac{9}{2}}}\) without thereby affecting the reciprocantive property of the form, and thus obtain
\[\frac{ct - 5ab}{t^{\frac{7}{2}}},\]
an absolute reciprocant of odd character. The corresponding rational integral reciprocant is
\[ct - 5ab.\]

We have found that \(\frac{a}{t^{\frac{3}{2}}}\) and \(\frac{2bt - 3a^2}{t^3}\) are each of them reciprocants. Why, then, by parity of reasoning, is not \(\frac{2bt}{t^3}\), and therefore \(b\), a reciprocant? It is because \(\frac{a^2}{t^3}\), the square of \(\frac{a}{t^{\frac{3}{2}}}\), is of even character, while \(\frac{2bt - 3a^2}{t^3}\) is of an odd character, so that no linear combination of the two would be \emph{legitimate}.

\NFolio{S4}{319}If we differentiate any absolute reciprocant with respect to \(x\), we shall obtain another reciprocant of the same character. For let \(R\) be any absolute reciprocant and \(R'\) its transform, then
\[R = \pm R';\]
and since \(\frac{d}{dx} = t\frac{d}{dy}\) may be written in the equivalent but more symmetrical form
\[\frac{1}{\surd t} . \frac{d}{dx} = \frac{1}{\surd \tau} . \frac{d}{dy},\]
we have
\[\left(\frac{1}{\surd t} . \frac{d}{dx}\right)R = \pm \left(\frac{1}{\surd \tau} . \frac{d}{dy}\right)R'.\]

On one side of this identical equation is a function of the differential derivatives of \(y\) with respect to \(x\); on the other, a precisely similar function of those of \(x\) with respect to \(y\). Hence \(\frac{1}{\surd t} . \frac{dR}{dx}\) is an absolute reciprocant, and therefore \(\frac{dR}{dx}\) is a reciprocant, the character of each being the same as that of \(R\).

I will avail myself of the conclusion just obtained, which is the cardinal property of absolute reciprocants, to give a general method of generating from any given Rational Integral Reciprocant an infinity of others---rational integral educts of it, we may say. Let \(F\) be such a reciprocant, and \(\mu\) its characteristic; then \(\frac{F}{t^{\frac{\mu}{2}}}\) is an absolute reciprocant, and consequently \(\frac{d}{dx}\left(\frac{F}{t^{\frac{\mu}{2}}}\right)\) is a reciprocant, both of them of the same character as \(F\); that is
\[\frac{t\frac{dF}{dx} - \frac{\mu}{2} . aF}{t^{\frac{\mu}{2}+1}};\]
or we may say
\[2t\frac{dF}{dx} - \mu aF\]
is a reciprocant of the same character as \(F\).

This is even true for non-homogeneous reciprocants, for the only assumption made at present as to the nature of \(F\) is that it is a rational integral reciprocant. But if we further assume that it is homogeneous and isobaric\Fn{It will subsequently be proved that every rational integral reciprocant which is homogeneous is also isobaric.}, we know that
\[\mu = 3i + w.\]

Now, Euler's equation gives
\[3i = 3(t\partial_t + a\partial_a + b\partial_b + c\partial_c + \ldots),\] \NFolio{S4}{320}and from the similar equation for isobaric functions (remembering that the weights of \(t\), \(a\), \(b\), \(c\), \(\ldots\) are \(- 1\), \(0\), \(1\), \(2\), \(\ldots\)) we obtain
\[w = - t\partial_t + b\partial_b + 2c\partial_c \ldots,\]
so that
\[\mu = 2t\partial_t + 3a\partial_a + 4b\partial_b + 5c\partial_c + \ldots.\]

And since
\[\frac{d}{dx} = a\partial_t + b\partial_a + c\partial_b + d\partial_c + \ldots,\]
we may in \(\left(2t\frac{d}{dx} - \mu a\right)F\) replace \(2t\frac{d}{dx} - \mu a\) by
\[\begin{aligned} & 2t(a\partial_t + b\partial_a + c\partial_b + d\partial_c + \ldots) \\ & - a(2t\partial_t + 3a\partial_a + 4b\partial_b + 5c\partial_c + \ldots), \end{aligned}\]
or by its equivalent
\[(2bt - 3a^2)\partial_a + (2ct - 4ab)\partial_b + (2dt - 5ac)\partial_c + \ldots.\]

The conclusion arrived at is that when \(F\) is a rational integral homogeneous reciprocant,
\[\{(2bt - 3a^2)\partial_a + (2ct - 4ab)\partial_b + (2dt - 5ac)\partial_c + \ldots\}F\]
is another, and that both are of the same character.

It will be convenient to use the letter \(G\) to denote the operator just found and to speak of it as the generator for mixed reciprocants. By the repeated operation of this generator on \(a\) we may obtain the series \(Ga\), \(G^2a\), \(G^3a\), \(\ldots\), whose terms will be mixed reciprocants, since each operation increases the highest power of \(t\) by unity. The forms thus obtained will, in general, not be irreducible. It is, in fact, easy to see that a reduction must always take place at every second step. Observing that \(GF\) only expresses the numerator of the absolute reciprocant \(\frac{1}{\surd t} . \frac{d}{dx}\left(\frac{F}{t^{\frac{\mu}{2}}}\right)\) in a convenient form, and that \(G^2F\) is equivalent to the numerator of \(\left(\frac{1}{\surd t} . \frac{d}{dx}\right)^2\left(\frac{F}{t^{\frac{\mu}{2}}}\right)\), we have
\[\frac{1}{\surd t} . \frac{d}{dx}\left(\frac{F}{t^{\frac{\mu}{2}}}\right) = \frac{t\frac{dF}{dx} - \frac{\mu}{2} . aF}{t^{\frac{\mu+3}{2}}};\]
so that
\[\begin{aligned} \left(\frac{1}{\surd t} . \frac{d}{dx}\right)^2\left(\frac{F}{t^{\frac{\mu}{2}}}\right) &= \frac{1}{\surd t} . \frac{d}{dx}\left(\frac{t\frac{dF}{dx} - \frac{\mu}{2} . aF}{t^{\frac{\mu+3}{2}}}\right) \\ &= \frac{t\frac{d}{dx}\left(t\frac{dF}{dx} - \frac{\mu}{2} . aF\right) - \frac{\mu + 3}{2} . a\left(t\frac{dF}{dx} - \frac{\mu}{2} . aF\right)}{t^{\frac{\mu}{2}+3}}. \end{aligned}\]

\NFolio{S4}{321}The whole of this fraction is an absolute reciprocant of the same character as \(F\); so also is \(\frac{a^2F}{t^{\frac{\mu}{2}+3}}\) \(\Bigl(\)the product of the \emph{even} absolute reciprocant \(\frac{a^2}{t^3}\) by \(\frac{F}{t^{\frac{\mu}{2}}}\Bigr)\). We may therefore reject the term \(\frac{\mu}{2} . \frac{\mu + 3}{2} . a^2F\) from the numerator, and the remaining fraction
\[\frac{\frac{d}{dx}\left(t\frac{dF}{dx} - \frac{\mu}{2} . aF\right) - \frac{\mu + 3}{2} . a\frac{dF}{dx}}{t^{\frac{\mu}{2}+2}}\]
will still be an absolute reciprocant of the same character as \(F\). Its numerator, which is one degree lower than \(G^2F\), may be written in the form
\[t\frac{d^2F}{dx^2} - (\mu + \frac{1}{2})a\frac{dF}{dx} - \frac{\mu}{2}bF.\]

This, it may be noticed, is a reciprocant of the same character as \(F\), even when \(F\) is non-homogeneous.

Starting with \(a\), we have
\[\begin{aligned} Ga &= 2bt - 3a^2 \text{ (the Schwarzian)}, \\ G^2a &= G(2bt - 3a^2) = - 6a(2bt - 3a^2) + 2t(2ct - 4ab) = 4ct^2 - 20abt + 18a^3. \end{aligned}\]

But, for the reason previously given, \(18a^3\) may be removed, so that rejecting this term and dividing out by \(4t\) we obtain the form
\[ct - 5ab,\]
which may be called the Post-Schwarzian.

The next form is obtained by operating on the Post-Schwarzian with \(G\); thus, we have to calculate the value of \(G(ct - 5ab)\), where
\[G = (2bt - 3a^2)\partial_a + (2ct - 4ab)\partial_b + (2dt - 5ac)\partial_c.\]

The working may be arranged as follows:
\[
\]

The result should be read thus:
\[2dt^2 - 15act - 10b^2t + 35a^2b.\]

To obtain the next of this series of reciprocants, we have to operate on this with \(G\) and at the same time to take account of the reduction that has \NFolio{S4}{322}to be made at each alternate step. The arrangement of the work is similar to that of the former case.
\[%
\]

This divides by \(2t\), giving the reduced value
\[2et^2 - 21adt - 35bct + 60a^2c + 110ab^2.\]

The next obtained by this process will be seen by the following work to be
\[4ft^3 - 56aet^2 - 112bdt^2 - 70c^2t^2 + 309a^2dt + 995abct + 220b^3t - 660a^3c - 1210a^2b^2.\]
\Wide{\small}{2pt}{\[%
\]}

This cannot be reduced in the same manner as the preceding form, but it must not be supposed that the forms thus obtained are in general irreducible.

Having regard to the circumstance that the forms of the series
\[a, Ga, G^2a, \ldots\]
occur in the numerators of the successive values of \(\left(\frac{1}{\surd t} . \frac{d}{dx}\right)^n\log t\), they may be called the successive \emph{educts}, and the reduced forms given above may be called the \emph{reduced educts} and denoted by \(E_1\), \(E_2\), \(E_3 \ldots\). Thus
\[\begin{aligned} E_1 &= a, \\ E_2 &= 2bt - 3a^2, \\ E_3 &= ct - 5ab, \\ E_4 &= 2dt^2 - 15act - 10b^2t + 35a^2b, \\ E_5 &= 2et^2 - 21adt - 35bct + 60a^2c + 110ab^2, \\ E_6 &= 4ft^3 - 56aet^2 - 112bdt^2 - 70c^2t^2 + 309a^2dt + 995abct \\ &\quad + 220b^3t - 660a^3c - 1210a^2b^2. \end{aligned}\]

\ShortRule
\NFolio{S4}{323}\Head{LECTURE IV.}
We have seen that when \(F\) is a rational integral homogeneous and isobaric reciprocant, \(GF\) is another of the same character. It will now appear that the condition of isobarism is implied in that of homogeneity; for let \(F\) be a rational integral homogeneous reciprocant, \(\mu\) its characteristic and \(i\) its degree in the letters \(t\), \(a\), \(b\), \(c\), \(\ldots\), then, in the identical equation
\[F(t, a, b, c, \ldots) = \pm t^\mu F(\tau, \alpha, \beta, \gamma, \ldots)\]
both members are homogeneous and of the same degree in the letters \(t\), \(a\), \(b\), \(c\), \(\ldots\); that is, if \(At^ka^lb^mc^n \ldots\) be any term of \(F(t,\penalty300  a,\penalty300  b,\penalty300  c,\penalty300  \ldots)\), its degree must be the same as that of \(t^\mu A\tau^k\alpha^l\beta^m\gamma^n \ldots\) when \(\tau\), \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) are expressed in terms of \(t\), \(a\), \(b\), \(c\), \(\ldots\). But
\[\tau = \frac{1}{t}, \quad \alpha = - \frac{a}{t^3}, \quad \beta = - \frac{b}{t^4} + \ldots, \quad \gamma = - \frac{c}{t^5} + \ldots,\]
and so on. The degrees of \(\tau\), \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) are therefore \(- 1\), \(- 2\), \(- 3\), \(- 4\), \(\ldots\) respectively. Hence
\[k + l + m + n + \ldots = \mu - k - 2l - 3m - 4n - \ldots,\]
or
\[\mu = 2k + 3l + 4m + 5n + \ldots.\]
And by hypothesis
\[i = k + l + m + n + \ldots,\]
so that
\[\mu - 3i = - k + m + 2n + \ldots.\]

Neither \(\mu\) nor \(i\) is dependent for its value on the selection of a particular term of \(F\), for all terms of \(F(\tau,\penalty300  \alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \ldots)\) are multiplied by the same extraneous factor \(\pm t^\mu\), and all terms of \(F(t,\penalty300  a,\penalty300  b,\penalty300  c,\penalty300  \ldots)\) are of the same degree \(i\). Hence \(- k + m + 2n + \ldots\) must also be the same for each term of \(F\); or, attributing the weights \(- 1\), \(0\), \(1\), \(2\), \(\ldots\) to the letters \(t\), \(a\), \(b\), \(c\), \(\ldots\), the function \(F\) is isobaric.

Next, suppose \(F\) to be fractional, and let it be the ratio of the two rational integral homogeneous reciprocants \(F_1\) and \(F_2\). The operation of \(G\) on \(F\) will, in this case also, generate another reciprocant of the same character as \(F\). For, since \(G\) is linear in the differential operative symbols \(\partial_a\), \(\partial_b\), \(\partial_c\), \(\ldots\), its operation will be precisely analogous to that of differentiation, so that, operating with \(G\) on
\[F = \frac{F_1}{F_2},\]
we have
\[GF = \frac{F_2GF_1 - F_1GF_2}{F_2^2}.\]

\NFolio{S4}{324}In order to prove that this is a reciprocant, we have to show that the character and characteristic are the same for both terms of the numerator. But \(GF_1\) is a reciprocant of the same character as \(F_1\), and \(GF_2\) is one of the same character as \(F_2\); thus the two terms of the numerator are of the same character as \(F_1F_2\). As regards the characteristic, it should be noticed that \(G\), that is, the operator \((2bt - 3a^2)\partial_a + (2ct - 4ab)\partial_b + \ldots\), increases the degree by unity, but does not alter the weight, so that it increases the characteristic of any rational integral homogeneous reciprocant by \(3\). Thus the characteristic of each term in the numerator exceeds by \(3\) that of \(F_1F_2\). Hence \(GF\) is a reciprocant, and, taking account of its denominator as well as its numerator, we see that the operation of \(G\) on a rational homogeneous reciprocant, whether fractional or integral, produces another in which the original character is preserved while the characteristic is increased by three units.

More generally, let \(F_1\), \(F_2\), \(F_3\), \(\ldots\) be any rational homogeneous reciprocants whose extraneous factors are \((-)^{\kappa_1}t^{\mu_1}\), \((-)^{\kappa_2}t^{\mu_2}\), \((-)^{\kappa_3}t^{\mu_3}\), \(\ldots\) respectively; and suppose \(\Phi\) to consist of a series of terms of the form \(AF_1^{\lambda_1}F_2^{\lambda_2}F_3^{\lambda_3} \ldots\), such that the extraneous factor for each term is \((-)^\kappa t^\mu\). Then \(\Phi\) is a reciprocant, but not necessarily a rational one; for the indices \(\lambda_1\), \(\lambda_2\), \(\lambda_3\), \(\ldots\) may be supposed fractional, provided only that they satisfy the conditions
\[\kappa_1\lambda_1 + \kappa_2\lambda_2 + \kappa_3\lambda_3 + \ldots - \kappa = \text{ a positive or negative \emph{even} integer},\]
and
\[\mu_1\lambda_1 + \mu_2\lambda_2 + \mu_3\lambda_3 + \ldots - \mu = 0.\]

We proceed to show that \(G\Phi\) is also a reciprocant, and that its extraneous factor is \((-)^\kappa t^{\mu+3}\). Since
\[G\Phi = \frac{d\Phi}{dF_1} . GF_1 + \frac{d\Phi}{dF_2} . GF_2 + \frac{d\Phi}{dF_3} . GF_3 + \ldots,\]
we have to prove not only that each term of this expression is a reciprocant, but also that all of them have the same extraneous factor; otherwise their sum would not be a reciprocant.

Now, in
\[\Phi = \Sigma AF_1^{\lambda_1}F_2^{\lambda_2}F_3^{\lambda_3} \ldots,\]
the extraneous factor for each term is by hypothesis \((-)^\kappa t^\mu\), so that the extraneous factor for each term of
\[\frac{d\Phi}{dF_1} = \Sigma A\lambda_1F_1^{\lambda_1-1}F_2^{\lambda_2}F_3^{\lambda_3} \ldots,\]
is \((-)^{\kappa-\kappa_1}t^{\mu-\mu_1}\), and therefore \(\frac{d\Phi}{dF_1}\) is a reciprocant. Also, \(GF_1\) is a reciprocant whose extraneous factor is \((-)^{\kappa_1}t^{\mu_1+3}\). Hence \(\frac{d\Phi}{dF_1} . GF_1\) is a reciprocant having \((-)^\kappa t^{\mu+3}\) for extraneous factor, and in exactly the same way we see that every other term of \(G\Phi\) is also a reciprocant with the same extraneous factor.

\NFolio{S4}{325}Thus \(G\), operating on \emph{any} homogeneous reciprocant whose extraneous factor is \((-)^\kappa t^\mu\), generates another whose extraneous factor is \((-)^\kappa t^{\mu+3}\).

If, in the generator for mixed reciprocants,
\[G = (2bt - 3a^2)\partial_a + (2ct - 4ab)\partial_b + (2dt - 5ac)\partial_c + \ldots,\]
we write
\[a = 1.2.a_0, \quad b = 1.2.3.a_1, \quad c = 1.2.3.4.a_2 \ldots,\]
(that is, if we use the system of modified letters previously mentioned), its expression assumes a more elegant form. Substituting for \(a\), \(b\), \(c\), \(\ldots\) their values in terms of the modified letters, we have
\[2bt - 3a^2 = 2.1.2.3a_1t - 3(1.2)^2a_0^2 = 1.2^2.3(a_1t - a_0^2),\]
and
\[\partial_a = \frac{1}{1.2} . \partial_{a_0};\]
so that
\[(2bt - 3a^2)\partial_a = 1.2.3(a_1t - a_0^2)\partial_{a_0}.\]

Again,
\[(2ct - 4ab) = 1.2^2.3.4(a_2t - a_0a_1)\]
and
\[\partial_b = \frac{1}{1.2.3}\partial_{a_1};\]
so that
\[(2ct - 4ab)\partial_b = 1.2.4(a_2t - a_0a_1)\partial_{a_1}.\]

Similarly,
\[(2dt - 5ac)\partial_c = 1.2.5(a_3t - a_0a_2)\partial_{a_2}.\]

Thus the modified generator for mixed reciprocants is
\[1.2.3(a_1t - a_0^2)\partial_{a_0} + 1.2.4(a_2t - a_0a_1)\partial_{a_1} + 1.2.5(a_3t - a_0a_2)\partial_{a_2} + \ldots,\]
in which the general term is
\[1.2(n + 3)(a_{n+1}t - a_0a_n)\partial_{a_n}.\]

The factor \(1.2\) may, of course, be rejected, and our modified generator may be written in the simple form
\[3(a_1t - a_0^2)\partial_{a_0} + 4(a_2t - a_0a_1)\partial_{a_1} + 5(a_3t - a_0a_2)\partial_{a_2} + \ldots.\]

Operating with this on the homogeneous reciprocant \(F(t,\penalty300  a_0,\penalty300  a_1,\penalty300  a_2,\penalty300  \ldots)\), the result will be another homogeneous reciprocant of the same character as \(F\). When we start with \(a_0\) and make the reductions which, as we have seen, occur at every second step, we find a system of reduced educts corresponding in every particular with those formerly given, but expressed in terms of the modified letters \(a_0\), \(a_1\), \(a_2\), \(\ldots\) instead of \(a\), \(b\), \(c\), \(\ldots\). These are as follows:
\[\begin{array}{rl} & a_0, \\ \FnM{en418} & a_1t - a_0^2, \\ & 2a_2t - 5a_0a_1, \\ \ast & 2a_3t^2 - 6a_0a_2t - 3a_1^2t + 7a_0^2a_1, \\ & 2a_4t^2 - 7a_0a_3t - 7a_1a_2t + 8a_0^2a_2 + 11a_0a_1^2, \\ \ast & 14a_5t^3 - 56a_0a_4t^2 - 56a_1a_3t^2 - 28a_2^2t^2 + 103a_0^2a_3t + 199a_0a_1a_2t \\ & \quad + 33a_1^3t - 88a_0^3a_2 - 121a_0^2a_1^2. \\ \hdotsfor{2} \end{array}\]\FnT{en418}{It will be observed that in the unreduced forms, marked with an asterisk, the sum of the numerical coefficients is zero. This is a direct consequence, as may be easily seen, of the form of the modified generator, in which the sum of the numerical coefficients in each term is also zero.}

\NFolio{S4}{326}It will be found on trial that these modified educts are obtained with greater ease and with less liability to error by a direct application of the generator
\[3(a_1t - a_0^2)\partial_{a_0} + 4(a_2t - a_0a_1)\partial_{a_1} + 5(a_3t - a_0a_2)\partial_{a_2} + \ldots,\]
than by making the substitution of \(1.2.a_0\), \(1.2.3.a_1\), \(1.2.3.4.a_2\), \(\ldots\) for \(a\), \(b\), \(c\), \(\ldots\) in the system of educts already given. For this reason the working by the former method is here performed, instead of being merely indicated.

From \(a_0\) we obtain immediately
\[a_1t - a_0^2.\]

Operating on this with the generator, there results
\[4t(a_2t - a_0a_1) - 6a_0(a_1t - a_0^2) = 4a_2t^2 - 10a_0a_1t + 6a_0^3.\]

This, when reduced by removing its last term and dividing the others by \(2t\), gives
\[2a_2t - 5a_0a_1.\]

The next form is found from this by a simple operation, without subsequent reduction, and is therefore
\[10t(a_3t - a_0a_2) - 20a_0(a_2t - a_0a_1) - 15a_1(a_1t - a_0^2).\]

Or, collecting the terms and rejecting the numerical factor \(5\),
\[2a_3t^2 - 6a_0a_2t - 3a_1^2t + 7a_0^2a_1.\]

The operation of the generator on this gives
\[\begin{aligned} & 12t^2(a_4t - a_0a_3) - 30a_0t(a_3t - a_0a_2) + 4(7a_0^2 - 6a_1t)(a_2t - a_0a_1) \\ & \quad + 3(14a_0a_1 - 6a_2t)(a_1t - a_0^2). \end{aligned}\]

The collection of terms and subsequent reduction is shown below:
\[\begin{array}{rrrrrrr} & a_4t^3 & a_0a_3t^2 & a_1a_2t^2 & a_0^2a_2t & a_0a_1^2t & a_0^3a_1 \\ & 12 & - 12 & . & . & . & . \\ & . & - 30 & . & 30 & . & . \\ & . & . & - 24 & 28 & 24 & - 28 \\ & . & . & - 18 & 18 & 42 & - 42 \\ \hline & 12 & - 42 & - 42 & 76 & 66 & - 70 \\ - 14a_0^2(2a_2t - 5a_0a_1) = & . & . & . & - 28 & . & + 70 \\ \hline & 12 & - 42 & - 42 & 48 & 66 & . \end{array}\]

Removing the factor \(6t\), the reduced form is
\[2a_4t^2 - 7a_0a_3t - 7a_1a_2t + 8a_0^2a_2 + 11a_0a_1^2.\]

Operating on this with the generator, we have
\[\begin{aligned} & 14t^2(a_5t - a_0a_4) - 42a_0t(a_4t - a_0a_3) + 5(8a_0^2 - 7a_1t)(a_3t - a_0a_2) \\ & \quad + 4(22a_0a_1 - 7a_2t)(a_2t - a_0a_1) + 3(11a_1^2 + 16a_0a_2 - 7a_3t)(a_1t - a_0^2) \\ & \quad = 14a_5t^3 - 56a_0a_4t^2 - 56a_1a_3t^2 - 28a_2^2t^2 + 103a_0^2a_3t + 199a_0a_1a_2t \\ & \quad + 33a_1^3t - 88a_0^3a_2 - 121a_0^2a_1^2, \end{aligned}\]
which cannot be reduced in the same manner as the preceding form.

\NFolio{S4}{327}To obtain a generator for passing from pure to pure reciprocants a process is employed similar to that which gave the generator for mixed reciprocants which we have just been using. I state the results before giving the proof, and then proceed to speak of generators in the theory of Invariants. The generator for pure reciprocants is
\[(3ac - 4b^2)\partial_b + (3ad - 5bc)\partial_c + (3ae - 6bd)\partial_d + \ldots;\]
or, expressed in terms of the modified letters,
\[4(a_0a_2 - a_1^2)\partial_{a_1} + 5(a_0a_3 - a_1a_2)\partial_{a_2} + 6(a_0a_4 - a_1a_3)\partial_{a_3} + \ldots.\]

By operating with this on any pure reciprocant \(R\), we generate another pure reciprocant of opposite character to that of \(R\).

The connection between the two theories of Reciprocants and Invariants is so close, and these brother-and-sister theories throw so much light upon each other, that I began to inquire whether, in the latter, there did not exist a theory of Generators parallel to that of the former.

Fortunately, Mr Hammond was able to recall a correspondence in which Prof. Cayley had given such a theory, which he regarded, and justly, as an important invention. Its substance has been subsequently incorporated in the \emph{Quarterly Journal} (Vol. \textsc{xx}. p. 212). It offers itself spontaneously in the Reciprocantive Theory; in the Invariantive one it calls for a distinct act of invention. Prof. Cayley has discovered two generators similar in form with those for reciprocants, and one of them strikingly so; in a letter to me he calls these \(P\) and \(Q\). As given by him,
\[\begin{array}{rrl} P = & ab\partial_a + & ac\partial_b + ad\partial_c + \ldots - ib, \\ Q = & & ac\partial_b + 2ad\partial_c + \ldots - 2wb, \end{array}\]
where \(i\) is the degree and \(w\) the weight, the weights of \(a\), \(b\), \(c\), \(d\), \(\ldots\) being taken to be \(0\), \(1\), \(2\), \(3\), \(\ldots\) (I supply the \(a\) which Cayley turns into unity.) As an example he takes the “Invariant” \(a^2d - 3abc + 2b^3 = I\), suppose. We have then
\[\begin{aligned} PI &= (ab\partial_a + ac\partial_b + ad\partial_c + ae\partial_d - 3b)I \\ &= ab(2ad - 3bc) + ac(- 3ac + 6b^2) - 3a^2bd + a^3e - 3b(a^2d - 3abc + 2b^3) \\ &= a^3e - 4a^2bd - 3a^2c^2 + 12ab^2c - 6b^4 \\ &= a^2(ae - 4bd + 3c^2) - 6(ac - b^2)^2, \end{aligned}\]
and
\[\begin{aligned} QI &= (ac\partial_b + 2ad\partial_c + 3ae\partial_d - 6b)I \\ &= ac(- 3ac + 6b^2) - 6a^2bd + 3a^3e - 6b(a^2d - 3abc + 2b^3) \\ &= 3a^3e - 12a^2bd - 3a^2c^2 + 24ab^2c - 12b^4 \\ &= 3a^2(ae - 4bd + 3c^2) - 12(ac - b^2)^2. \end{aligned}\]

\(P\) and \(Q\) may be transformed by means of Euler's equation and the similar one for isobaric functions, which enable us to write
\[i = a\partial_a + b\partial_b + c\partial_c + d\partial_d + \ldots,\]
and
\[w = b\partial_b + 2c\partial_c + 3d\partial_d + \ldots;\] \NFolio{S4}{328}\(P\) thus becomes
\[\begin{aligned} & ab\partial_a + ac\partial_b + ad\partial_c + ae\partial_d + \ldots \\ & - ab\partial_a - b^2\partial_b - bc\partial_c - bd\partial_d - \ldots \\ & = (ac - b^2)\partial_b + (ad - bc)\partial_c + (ae - bd)\partial_d + \ldots, \end{aligned}\]
the same in \emph{form} as either of our generators, except that the arithmetical coefficients are all made units; \(a\), \(b\), \(c\), \(\ldots\) taking the place of the \(t\), \(a\), \(b\), \(\ldots\) of the generator for mixed reciprocants.

In like manner, \(Q\) becomes
\[(ac - 2b^2)\partial_b + 2(ad - 2bc)\partial_c + 3(ae - 2bd)\partial_d + \ldots,\]
where the arithmetical series \(1\), \(2\), \(3\), \(\ldots\) takes the place of \(3\), \(4\), \(5\), \(\ldots\) or of \(4\), \(5\), \(6\), \(\ldots\) in the two Reciprocant Generators.

The effect of \(P\) and of \(Q\) is obviously to raise the degree and the weight of the operand \(I\) each by one unit. But if we take \(R = \frac{1}{a}(2wP - iQ)\), the terms in Cayley's original formulae containing \(b\) cancel, so that \(2wP - iQ\) divides out by \(a\) and the weight is raised one unit without the degree being affected. This is mentioned in the \emph{Quarterly Journal} (\emph{loc. cit.}); but it may also be remarked that when \(I\) is a \emph{satisfied invariant}, it is annihilated by the operation of \(R\); when the \emph{invariant} is \emph{unsatisfied}, each of the three operators \(P\), \(Q\) and \(R\) increases its extent by an unit, that is, introduces an additional letter. For let \(j\) denote the extent, then, writing \(a_0\), \(a_1\), \(a_2\), \(\ldots\) \(a_j\) for \(a\), \(b\), \(c\), \(\ldots\), we have
\[\begin{array}{rrl} P = & a_0a_1\partial_{a_0} + & a_0a_2\partial_{a_1} + \ldots + a_0a_{j+1}\partial_{a_j} - ia_1, \\ Q = & & a_0a_2\partial_{a_1} + 2a_0a_3\partial_{a_2} + \ldots + ja_0a_{j+1}\partial_{a_j} - 2wa_1; \end{array}\]
whence we find
\[\begin{aligned} R &= \frac{1}{a_0}(2wP - iQ) \\ &= 2wa_1\partial_{a_0} + (2w - i)a_2\partial_{a_1} + \ldots + (2w - ij + i)a_j\partial_{a_{j-1}} + (2w - ij)a_{j+1}\partial_{a_j}. \end{aligned}\]

But for a \emph{satisfied invariant}
\[2w = ij;\]
and substituting this value for \(2w\) in the above expression for \(R\), it becomes
\[i\{ja_1\partial_{a_0} + (j - 1)a_2\partial_{a_1} + \ldots + a_j\partial_{a_{j-1}}\},\]
which, as is well known, annihilates any satisfied invariant.

\NFolio{S4}{329}\Head{LECTURE V.}
It will be desirable to fill up some of the previous investigations by discussing some points in them that have not yet received our consideration.

There may be some to whom it may appear tedious to watch the complete exposition of the algebraical part of the Theory, who are impatient to rush on to its applications. But it is my duty to consider what may be expected to be most useful to the great majority of the class, and for that purpose to make the ground sure under our feet as I proceed. To the greater number it will, I think, be of advantage to have their memories refreshed on the kindred subject of invariants, and probably made acquainted with some important points of that theory which are new to them.

I confess that, to myself, the contemplation of this relationship---the spectacle of a new continent rising from the waters, resembling yet different from the old, familiar one---is a principal source of interest arising out of the new theory. I do not regard Mathematics as a science purely of calculation, but one of ideas, and as the embodiment of a Philosophy. An eminent colleague of mine, in a public lecture in this University, magnifying the importance of classical over mathematical studies, referred to a great mathematician as one who might possibly know every foot of distance between the earth and the moon; and when I was a member, at Woolwich, of the Government Committee of Inventions, one of my colleagues, appealing to me to answer some question as to the number of cubic inches in a pipe, expressed his surprise that I was not prepared with an immediate answer, and said he had supposed that I had all the tables of weights and measures at my fingers' ends.

I hope that in any class which I may have the pleasure of conducting in this University, other ideas will prevail as to the true scope of mathematical science as a branch of liberal learning; and it will be my endeavour to regulate the pace in a manner which seems to me most conducive to real progress in the order of ideas and philosophical contemplation, thus bringing our noble science into harmony and in a line with the prevailing tone and studies of this University. Faraday, at the end of his experimental lectures, was accustomed to say---I have myself heard him do so---“We will now leave that to the calculators.” So long as we are content to be regarded as mere calculators we shall be the Pariahs of the University, living here on sufferance, instead of being regarded, as is our right and privilege, as the real leaders and pioneers of thought in it.

\NFolio{S4}{330}That Cayley's two operators, which have been called \(P\) and \(Q\), are in fact generators, may be proved as follows\Fn{In the \emph{Quarterly Journal} (Vol. \textsc{xx}. p. 212) Prof. Cayley only considers a special example, and has not given the proof of the general theorem.}:

Let
\[\Omega = a\partial_b + 2b\partial_c + 3c\partial_d + 4d\partial_e + \ldots,\]
and
\[\Theta = a(\lambda b\partial_a + \mu c\partial_b + \nu d\partial_c + \ldots) - \kappa b,\]
where \(\kappa\), \(\lambda\), \(\mu\), \(\nu\), \(\ldots\) are numbers.

When \(\kappa\) is the degree of the operand, and \(\lambda = \mu = \nu = \ldots = 1\), the operator \(\Theta\) is identical with \(P\); but \(\Theta\) is identical with \(Q\) when \(\kappa\) is twice the weight of the operand and \(\lambda = 0\), \(\mu = 1\), \(\nu = 2\), \(\ldots\).

If now we use \(\ast\) to signify the act of pure differential operation, it is obvious that
\[\begin{aligned} \Omega\Theta &= (\Omega \times \Theta) + (\Omega \ast \Theta), \\ \Theta\Omega &= (\Omega \times \Theta) + (\Theta \ast \Omega), \end{aligned}\]
so that
\[\Omega\Theta - \Theta\Omega = (\Omega \ast \Theta) - (\Theta \ast \Omega).\]
But since
\[\Omega a = 0, \quad \Omega b = a, \quad \Omega c = 2b, \ldots\]
we have
\[\Omega \ast \Theta = a(\lambda a\partial_a + 2\mu b\partial_b + 3\nu c\partial_c + \ldots - \kappa)\]
and
\[\Theta \ast \Omega = a(\lambda b\partial_b + 2\mu c\partial_c + 3\nu d\partial_d + \ldots).\]
Hence
\[\Omega\Theta - \Theta\Omega = a\{\lambda a\partial_a + (2\mu - \lambda)b\partial_b + (3\nu - 2\mu)c\partial_c + \ldots - \kappa\};\]
now if the operand \(I\) be any \emph{invariant} (satisfied or unsatisfied), we have \(\Omega I = 0\), and therefore \(\Theta\Omega I = 0\); so that we find
\[\Omega\Theta I = a\{\lambda a\partial_a + (2\mu - \lambda)b\partial_b + (3\nu - 2\mu)c\partial_c + \ldots - \kappa\}I.\]

If in this we write \(\lambda = \mu = \nu = \ldots = 1\), and \(\kappa = i\), where \(i\) is the degree of the operand, \(\Theta\) becomes \(P\) and we have
\[\Omega PI = a(a\partial_a + b\partial_b + c\partial_c + \ldots - i)I.\]

But, by Euler's theorem, the right-hand side of this vanishes, and therefore
\[\Omega PI = 0.\]

Similarly, by means of the corresponding theorem for isobaric functions, we may prove that
\[\Omega QI = 0.\]

For if, in the general formula, we write \(\lambda = 0\), \(\mu = 1\), \(\nu = 2\), \(\ldots\) and \(\kappa = 2w\), where \(w\) is the weight of the operand, we find
\[\Omega QI = a(2b\partial_b + 4c\partial_c + 6d\partial_d + \ldots - 2w)I = 0.\]

Thus, when \(\Theta\) stands either for \(P\) or for \(Q\), it is either an annihilator or a generator (that is, \(\Theta I\) is either identically zero or else an invariant). But if \(l\) be the most advanced, or say the \emph{radical letter} of \(I\), no term of \(m\partial_lI\) can cancel with any other term of \(\Theta I\); and since, for this reason, \(\Theta I\) cannot vanish identically, it must be an invariant, and the operators \(P\) and \(Q\) must be generators.

\NFolio{S4}{331}The generators previously given for reciprocants also possess this property of introducing a fresh radical letter at each step. The radical letter, on its first introduction, enters in the first degree only, and in the case of the educts of \(\log t\), whose values have been calculated, its multiplier is seen to be a power of \(t\). The form of the generator for mixed reciprocants
\[3(a_1t - a_0^2)\partial_{a_0} + 4(a_2t - a_0a_1)\partial_{a_1} + \ldots + (n + 3)(a_{n+1}t - a_0a_n)\partial_{a_n}\]
shows this, or it may be seen by considering the successive values of
\[\left(\frac{1}{\surd t} . \frac{d}{dx}\right)^i\log t.\]

For let \(\frac{F(t, a_0, a_1, a_2, \ldots)}{t^\lambda}\) denote this expression, and let its radical letter be \(a_n\); then, on differentiating again with respect to \(x\), the new letter introduced arises solely from a term in the numerator
\[\frac{d}{da_n}F(t, a_0, a_1, a_2, \ldots a_n) . \frac{da_n}{dx}.\]

But
\[a_n = \frac{d^ny}{dx^n}\Sic{340} \div 2.3 \ldots n + 2; \text{ so that } \frac{da_n}{dx} = (n + 3)a_{n+1}.\]

Hence, if when \(a_n\) is the radical letter, it occurs in the first degree only and multiplied by a power of \(t\), it follows that, since \(\frac{dF}{da_n}\) will be a power of \(t\), the derived expression which contains the radical letter \(a_{n+1}\) will contain it in the first degree only and multiplied by a power of \(t\). And since this is true for the case \(i = 1\), when \(\frac{1}{\surd t} . \frac{d}{dx}\log t = \frac{a_0}{t^{\frac{3}{2}}}\Sic{341}\), it is true universally.

Observe that for \(i = 1\), \(2\), \(3\), \(\ldots\) the radical letter is \(a_0\), \(a_1\), \(a_2\), \(\ldots\) respectively.

It will be remembered that \(\left(\frac{1}{\surd t} . \frac{d}{dx}\right)^i\log t\) is an absolute reciprocant. It may be called the \(i\)th absolute educt, to distinguish it from the rational integral educts \(E_1\), \(E_2\), \(E_3\), \(\ldots\) whose values have already been calculated.

Let \(R(t,\penalty300  a_0,\penalty300  a_1,\penalty300  a_2,\penalty300  \ldots a_n)\) be any homogeneous rational integral reciprocant, and let the educts be \(A_0\), \(A_1\), \(A_2\), \(\ldots\) \(A_n\); then obviously
\[\begin{array}{lccccl} a_n & \text{may be} & \text{expressed} & \text{rationally} & \text{in terms of} & A_n \text{ and } a_{n-1}, a_{n-2}, \ldots a_0, t, \\ a_{n-1} & \text{,,} & \text{,,} & \text{,,} & \text{,,} & A_{n-1} \text{ and } a_{n-2}, \ldots a_0, t, \\ \hdotsfor{6} \\ a_1 & \text{,,} & \text{,,} & \text{,,} & \text{,,} & A_1, a_0 \text{ and } t, \\ a_0 & \text{,,} & \text{,,} & \text{,,} & \text{,,} & A_0 \text{ and } t, \end{array}\]
where observe that the denominators in these expressions are all powers of \(t\). Hence, by successive substitutions, \(R(t,\penalty300  a_0,\penalty300  a_1,\penalty300  \ldots a_n)\) may be expressed \NFolio{S4}{332}rationally in terms of \(A_n\), \(\ldots\) \(A_1\), \(A_0\), and \(t\). Thus any rational integral homogeneous reciprocant is a rational function of educts, and is of the form \(\frac{E}{t^0}\Sic{342}\), where \(E\) is a rational \emph{integral} function of the educts.

Does not this prove too much, it may be asked, namely, that any function \(F\) of the letters is a rational function of the educts, which are themselves reciprocants, and will therefore be a reciprocant? But this is not so; for observe that although \(F\) will be expressed as a sum of products of educts, such products will not in general be all of the same character, and their linear combination will be an illicit one, such as is seen in the illicit combination of \(a_0^2\) with the Schwarzian \((a_1t - a_0^2)\).

We have seen that by differentiating an absolute reciprocant, or by the use of a generator, we obtain a fresh reciprocant. But there are other methods of finding reciprocants; as, for example, if the transform of
\[\phi(t, a, b, c, \ldots)\]
is
\[\psi(\tau, \alpha, \beta, \gamma, \ldots),\]
that is, if
\[\phi(t, a, b, c, \ldots) = \psi(\tau, \alpha, \beta, \gamma, \ldots),\]
then
\[\psi(t, a, b, c, \ldots) = \phi(\tau, \alpha, \beta, \gamma, \ldots).\]

Whence, by multiplication,
\[\phi(t, a, b, c, \ldots)\psi(t, a, b, c, \ldots) = \phi(\tau, \alpha, \beta, \gamma, \ldots)\psi(\tau, \alpha, \beta, \gamma, \ldots).\]

Thus \(\phi . \psi\) is a reciprocant, and, moreover, an absolute one of even character, although neither \(\phi\), which is a perfectly arbitrary function, nor \(\psi\), its transform, is a reciprocant.

Herein a mixed reciprocant differs from an invariant, which cannot be resolved into non-invariantive factors. It is worth while to give a proof of this proposition; but first I prove its converse, that if \(p\), \(q\), \(r\), \(\ldots\) are all invariants, their product must be so too. This is an immediate consequence of the well-known theorem that
\[\Omega I = 0\]
is the necessary and sufficient condition that \(I\) may be an invariant where, as usual, \(\Omega\) is the operator
\[a\partial_b + 2b\partial_c + 3c\partial_d + \ldots,\]
and the word invariant has been used in the same extended sense as formerly.

For
\[\Omega(pqrs \ldots) = \left(\frac{\Omega p}{p} + \frac{\Omega q}{q} + \frac{\Omega r}{r} + \ldots\right)pqrs \ldots.\]

But since \(p\), \(q\), \(r\), \(\ldots\) are all invariants, we have
\[\Omega p = 0, \quad \Omega q = 0, \quad \Omega r = 0, \ldots,\]
and therefore
\[\Omega(pqrs \ldots) = 0.\]

Next, suppose that
\[I = P_1Q_1,\]
where \(I\) is but \(Q_1\) is not an invariant.

\NFolio{S4}{333}To meet the case in which \(P_1\) and \(Q_1\) are not prime to one another, \(Q_1\), if resolved into its factors, must contain one \(Q^i\) where \(Q\) is not an invariant.

Suppose that \(P_1\) contains \(Q^j\), and let \(i + j = k\); then we may write
\[I = PQ^k,\]
where \(P\) is prime to \(Q\). But since \(I\) is an invariant by hypothesis,
\[\Omega I = 0,\]
and therefore,
\[Q^k\Omega P + kPQ^{k-1}\Omega Q = 0;\]
or,
\[\frac{Q}{P} = - k\frac{\Omega Q}{\Omega P}.\]

Now \(P\) is prime to \(Q\), so that the fraction \(\frac{Q}{P}\) is in its lowest terms; therefore \(\Omega Q\) contains \(Q\); but this is impossible, for the weight of \(\Omega Q\) is less than that of \(Q\). Hence \(I\) cannot contain any non-invariantive factor \(Q_1\).

All this will be equally true for a general function \(J\) annihilated by any operator \(\Omega\) which is \emph{linear} in the differential operators \(\partial_a\), \(\partial_b\), \(\partial_c\), \(\ldots\) no matter what its degree in the letters \(a\), \(b\), \(c\), \(\ldots\) themselves; that is, we shall still have
\[J = PQ^k\]
and
\[\frac{Q}{P} = - k\frac{\Omega Q}{\Omega P},\]
where \(P\) and \(Q\) are prime to each other, and, as before, \(\Omega Q\) will contain \(Q\) as a factor. But if \(\Omega\) is an operator which diminishes either the degree or the weight, \(\Omega Q\) is either of lower degree or of lower weight than \(Q\), and so cannot contain it as a factor. Hence \(J\) cannot contain a factor \(Q\) not subject to annihilation by \(\Omega\).

If, however, \(\Omega\) does not diminish either the degree or the weight, it may be objected that \(\Omega Q\) might conceivably contain the factor \(Q\); and were it so, there would be nothing to show the impossibility, in this case, of a function \(J\) subject to annihilation by \(\Omega\) containing a factor \(Q\), which is not so. But \emph{quaere}: Is it possible, when \(J\) is a general homogeneous and isobaric function of \(a\), \(b\), \(c\), \(\ldots\), for \(\Omega J\) to contain \(J\) and at the same time the quotient to be other than a number\Fn{If \(\Omega = pa\partial_a + qb\partial_b + rc\partial_c + \ldots\), where \(p\), \(q\), \(r\), \(\ldots\) are in Arithmetical Progression, \(\frac{\Omega J}{J}\) is a number; but then \(\Omega\) could not be an annihilator.}? \emph{Valde dubitor.} But I reserve the point. Setting aside this doubtful case, and considering only such \emph{linear} partial differential operators as \emph{diminish} either the degree or the weight of the operand, we see that there cannot exist any universal operator of this kind whose effect in annihilating a form is the necessary and sufficient condition of that form being a reciprocant. But this does not preclude the possibility of the existence of such annihilators for special classes of reciprocants, and in fact \NFolio{S4}{334}(as we have already stated and shall hereafter prove) Pure Reciprocants are definable by means of the Partial Differential Annihilator
\[V = 4 . \frac{a_0^2}{2}\partial_{a_1} + 5a_0a_1\partial_{a_2} + 6\left(a_0a_2 + \frac{a_1^2}{2}\right)\partial_{a_3} + \ldots,\]
which is \emph{linear} in the differential operators, and \emph{diminishes} the weight.

The generator for mixed reciprocants, which we have called \(G\), will not assist us in obtaining pure reciprocants, but generates a mixed reciprocant in every case, even when the one we start with is pure. Thus, starting with the pure reciprocant \(R\), our formula
\[GR = \{3(a_1t - a_0^2)\partial_{a_0} + 4(a_2t - a_0a_1)\partial_{a_1} + 5(a_3t - a_0a_2)\partial_{a_2} + \ldots\}R\]
may be written thus
\[\begin{aligned} GR = & t(3a_1\partial_{a_0} + 4a_2\partial_{a_1} + 5a_3\partial_{a_2} + \ldots)R \\ & - a_0(3a_0\partial_{a_0} + 4a_1\partial_{a_1} + 5a_2\partial_{a_2} + \ldots)R. \end{aligned}\]

Here \(R\) being \emph{pure}, that is, a function of \(a_0\), \(a_1\), \(a_2\), \(\ldots\) (without \(t\)), we see that
\[\begin{aligned} & (3a_0\partial_{a_0} + 4a_1\partial_{a_1} + 5a_2\partial_{a_2} + 6a_3\partial_{a_3} + \ldots)R \\ & \quad = 3(a_0\partial_{a_0} + a_1\partial_{a_1} + a_2\partial_{a_2} + \ldots)R \\ & \quad + (a_1\partial_{a_1} + 2a_2\partial_{a_2} + 3a_3\partial_{a_3} + \ldots)R \\ & \quad = (3i + w)R, \end{aligned}\]
where \(i\) is the degree and \(w\) the weight of \(R\). Hence
\[GR = t(3a_1\partial_{a_0} + 4a_2\partial_{a_1} + 5a_3\partial_{a_2} + \ldots)R - (3i + w)a_0R,\]
where it should be noticed that \(a_0R\) is of opposite character to \(R\) (for \(a_0\) is of odd character), while \(GR\) has been proved to be of the same character as \(R\). Thus we cannot infer that \(t(3a_1\partial_{a_0} + 4a_2\partial_{a_1} + 5a_3\partial_{a_2} + \ldots)R\) is a reciprocant. The mixed reciprocant \(GR\) cannot therefore be resolved into the sum of two terms, one of which is a pure reciprocant and the other a pure reciprocant multiplied by \(t\).

\ShortRule
\Head{LECTURE VI.}
Before proceeding to prove that, as was stated in anticipation in Lecture IV, the operator
\[(3ac - 4b^2)\partial_b + (3ad - 5bc)\partial_c + (3ae - 6bd)\partial_d + \ldots,\]
or, when the modified letters are used,
\[4(a_0a_2 - a_1^2)\partial_{a_1} + 5(a_0a_3 - a_1a_2)\partial_{a_2} + 6(a_0a_4 - a_1a_3)\partial_{a_3} + \ldots,\]
will serve to generate a pure reciprocant from a pure one, it may be useful to briefly recapitulate what has been said concerning the character and \NFolio{S4}{335}characteristic of reciprocants. It will be remembered that the extraneous factor of any rational integral reciprocant is of the form \((-)^\kappa t^\mu\), that the character is determined by the parity (oddness or evenness) of \(\kappa\), and that \(\mu\) is what has been called the characteristic.

For homogeneous reciprocants it has been proved that \(\mu = 3i + w\), where \(i\) is the degree of the reciprocant and \(w\) its weight, the weights of the letters \(t\), \(a\), \(b\), \(c\), \(\ldots\) being taken to be \(- 1\), \(0\), \(1\), \(2\), \(\ldots\) respectively. The character is odd or even according as the number of letters other than \(t\) in the principal term or terms is odd or even. By a principal term is to be understood one in which \(t\) is contained the greatest number of times. So that, in other words, the character is governed by the parity of the smallest number of non-\(t\) letters that can be found in any term. For pure reciprocants, there being no \(t\) in any term, the character is determined by the parity of the number of letters in any one term.

Let \(R\) be any pure reciprocant, and suppose its characteristic to be \(\mu\); then \(\frac{R}{t^{\frac{\mu}{2}}}\) is an absolute reciprocant. If, however, we differentiate this with respect to \(x\), and thus obtain another reciprocant, the resulting form will not be pure, for its numerator will be identical with the form obtained by the direct operation on \(R\) of the generator for mixed reciprocants, and its denominator will be a power of \(t\). But, remembering that \(\frac{a}{t^{\frac{3}{2}}}\), and therefore \(\frac{a^{\frac{\mu}{3}}}{t^{\frac{\mu}{2}}}\), is an absolute reciprocant, we see that \(\frac{R}{a^{\frac{\mu}{3}}}\), which is the quotient of the two absolute reciprocants \(\frac{R}{t^{\frac{\mu}{2}}}\) and \(\frac{a^{\frac{\mu}{3}}}{t^{\frac{\mu}{2}}}\), is so also. Hence \(\frac{d}{dx}\left(\frac{R}{a^{\frac{\mu}{3}}}\right)\) is a reciprocant, and, since it no longer contains \(t\), a pure one. Now,
\[\frac{d}{dx}\left(\frac{R}{a^{\frac{\mu}{3}}}\right) = \frac{a\frac{dR}{dx} - \frac{\mu}{3} . bR}{a^{\frac{\mu}{3}+1}}\]
remains a reciprocant when multiplied by any power of the reciprocant \(a\). Hence the numerator of this expression, or
\[\left(3a\frac{d}{dx} - \mu b\right)R,\]
is a reciprocant. The general value of \(\frac{d}{dx}\) has been seen to be
\[a\partial_t + b\partial_a + c\partial_b + d\partial_c + \ldots,\]
but, since \(R\) is supposed to be \emph{pure}, \(\partial_tR = 0\).

\NFolio{S4}{336}We may therefore, in \(3a\frac{d}{dx} - \mu b\), replace \(\frac{d}{dx}\) by
\[b\partial_a + c\partial_b + d\partial_c + e\partial_d + \ldots.\]

Now, remembering that \(\mu = 3i + w\), and that by Euler's theorem and the similar one for isobaric functions
\[i = a\partial_a + b\partial_b + c\partial_c + d\partial_d + \ldots\]
and
\[w = b\partial_b + 2c\partial_c + 3d\partial_d + \ldots,\]
we see that \(\mu\) is equivalent to
\[3a\partial_a + 4b\partial_b + 5c\partial_c + 6d\partial_d + \ldots.\]
Hence,
\[\begin{aligned} 3a\frac{d}{dx} - \mu b = & 3a(b\partial_a + c\partial_b + d\partial_c + e\partial_d + \ldots) \\ & - b(3a\partial_a + 4b\partial_b + 5c\partial_c + 6d\partial_d + \ldots) \\ = & (3ac - 4b^2)\partial_b + (3ad - 5bc)\partial_c + (3ae - 6bd)\partial_d + \ldots. \end{aligned}\]

Thus, if \(R\) be any \emph{pure} reciprocant,
\[\{(3ac - 4b^2)\partial_b + (3ad - 5bc)\partial_c + (3ae - 6bd)\partial_d + \ldots\}R\]
is also a pure reciprocant. If the type of \(R\) be \(w; i, j\), that of the form derived from it will clearly be \(w + 1; i + 1, j + 1\). Its character (which, for pure reciprocants, depends solely on the degree) will therefore be opposite to that of \(R\), and its characteristic will be \(\mu + 4\), that of \(R\) being \(\mu\).

Beginning with the form \(3ac - 5b^2\), which was given as an example in Lecture II, a series of pure “educts” may be obtained by the repeated use of the above generator; and it will be noticed that the successive educts thus formed are alternately of even and odd character, whereas those previously given, namely, \(a\), \(2bt - 3a^2 \ldots\), were all negative. A reduction similar to that which formerly took place when the generator for mixed reciprocants was used, may be effected at each second step in the present case. For, since the characteristic of \(\left(3a\frac{d}{dx} - \mu b\right)R\) is \(\mu + 4\), the next operation will give
\[\left(3a\frac{d}{dx} - (\mu + 4)b\right)\left(3a\frac{d}{dx} - \mu b\right)R.\]

Performing the indicated differentiations, this becomes
\[\begin{aligned} & 3a\frac{d}{dx}\left(3a\frac{dR}{dx} - \mu bR\right) - 3(\mu + 4)ab\frac{dR}{dx} + \mu(\mu + 4)b^2R \\ & = 9a^2\frac{d^2R}{dx^2} + 9ab\frac{dR}{dx} - 3\mu ab\frac{dR}{dx} - 3\mu acR - 3(\mu + 4)ab\frac{dR}{dx} + \mu(\mu + 4)b^2R \\ & = 9a^2\frac{d^2R}{dx^2} - 3(2\mu + 1)ab\frac{dR}{dx} - 3\mu acR + \mu(\mu + 4)b^2R. \end{aligned}\]

\NFolio{S4}{337}Adding \(\mu(\mu + 4)(3ac - 5b^2)R\) to \(5\) times the above expression, we obtain
\[45a^2\frac{d^2R}{dx^2} - 15(2\mu + 1)ab\frac{dR}{dx} + 3\mu(\mu - 1)acR,\]
which, when divided by \(3a\), gives the pure reciprocant
\[15a\frac{d^2R}{dx^2} - 5(2\mu + 1)b\frac{dR}{dx} + \mu(\mu - 1)cR.\]

This form is one degree lower than the second educt from \(R\), the depression of degree being due to the removal of a factor \(a\) by division.

When the modified letters \(a_0\), \(a_1\), \(a_2\), \(a_3\), \(\ldots\) are used, the generator
\[(3ac - 4b^2)\partial_b + (3ad - 5bc)\partial_c + (3ae - 6bd)\partial_d + \ldots \tag{1}\]
is easily transformed by writing in it
\[a = 2a_0, \quad b = 2.3.a_1, \quad c = 2.3.4.a_2, \quad d = 2.3.4.5a_3 \ldots,\]
and consequently
\[\partial_b = \frac{\partial_{a_1}}{2.3}, \quad \partial_c = \frac{\partial_{a_2}}{2.3.4}, \quad \partial_d = \frac{\partial_{a_3}}{2.3.4.5} \ldots,\]
when it becomes
\[\begin{aligned} & \frac{2^2.3^2.4}{2.3}(a_0a_2 - a_1^2)\partial_{a_1} + \frac{2^2.3^2.4.5}{2.3.4}(a_0a_3 - a_1a_2)\partial_{a_2} \\ & \quad + \frac{2^2.3^2.4.5.6}{2.3.4.5}(a_0a_4 - a_1a_3)\partial_{a_3} + \ldots. \end{aligned}\]

Dividing each term of this by \(2.3\), and writing the numerical coefficients in their simplest form, we have
\[4(a_0a_2 - a_1^2)\partial_{a_1} + 5(a_0a_3 - a_1a_2)\partial_{a_2} + 6(a_0a_4 - a_1a_3)\partial_{a_3} + \ldots, \tag{2}\]
which is the modified generator previously mentioned.

The generators formerly used in the theory of mixed reciprocants were
\[(2tb - 3a^2)\partial_a + (2tc - 4ab)\partial_b + (2td - 5ac)\partial_c + \ldots \tag{3}\]
and
\[3(ta_1 - a_0^2)\partial_{a_0} + 4(ta_2 - a_0a_1)\partial_{a_1} + 5(ta_3 - a_0a_2)\partial_{a_2} + \ldots. \tag{4}\]

The memory will be assisted in retaining these formulae if we observe that (1) is obtainable from (3), or (2) from (4), by increasing at the same time each numerical coefficient and the weight of each letter by unity.

It will, I think, be instructive to see how the form \(3ac - 5b^2\) was found originally by combining mixed reciprocants. The degree alone of a pure reciprocant suffices, as we have seen, to determine its character; but when we are dealing with mixed reciprocants their character does not depend either on the degree or the weight, so that we require a notation to discriminate between forms of the same degree-weight, but of opposite character. In what follows, \((+)\) placed before any form signifies that it is a reciprocant of \emph{even} character, while \((-)\) signifies that its character is \emph{odd}.

\NFolio{S4}{338}I have previously given the three \emph{odd} reciprocants
\[(-) \quad a, \tag{A}\]
\[(-) \quad 2bt - 3a^2, \tag{B}\]
\[(-) \quad ct - 5ab. \tag{C}\]

From these we obtain \emph{even} reciprocants; thus the product of (A) and (C) is
\[(+) \quad act - 5a^2b, \tag{D}\]
and the square of (B) is
\[(+) \quad 4b^2t^2 - 12a^2bt + 9a^4.\]

After subtracting the \emph{even} reciprocant \(9a^4\) from this, we may remove the factor \(4t\) from the remainder without thereby affecting its character. These reductions give
\[(+) \quad b^2t - 3a^2b,\]
which may be combined with the \emph{even} reciprocant (D) in such a manner that the combination contains a factor \(t\). In fact,
\[3(act - 5a^2b) - 5(b^2t - 3a^2b) = (3ac - 5b^2)t,\]
so that a \emph{legitimate} combination of mixed reciprocants can be made to give the pure one
\[3ac - 5b^2.\]

Similarly we might find the known form
\[9a^2d - 45abc + 40b^3,\]
which equated to zero expresses Sextactic Contact at a point \(x\), \(y\). But it is more readily obtained by operating with the generator on \(3ac - 5b^2\); thus,
\[\begin{aligned} \{(3ac - 4b^2)\partial_b + (3ad - 5bc)\partial_c\}(3ac - 5b^2) &= - 10b(3ac - 4b^2) + 3a(3ad - 5bc) \\ &= 9a^2d - 45abc + 40b^3. \end{aligned}\]

An \emph{orthogonal reciprocant} may be defined as a mixed reciprocant whose form remains invariable (save as to the acquisition of an extraneous factor when the reciprocant is not absolute) when any orthogonal substitution is impressed on the variables \(x\) and \(y\). Concerning such reciprocants, we have the very beautiful theorem: \emph{If \(R\) and \(\frac{dR}{dt}\) are both of them reciprocants, then \(R\) is an orthogonal reciprocant.}

For suppose \(R\) to be an absolute reciprocant; that is, let
\[R = qR' (q = \pm 1),\]
where \(R\) is a function of \(t\), \(a\), \(b\), \(c\), \(\ldots\) and \(R'\) the same function of \(\tau\), \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\); then, denoting by \(\Delta R\) the variation of \(R\) due to the variation of \(y\) by \(\epsilon x\), and by \(DR\) the variation of \(R\) due to the variation of \(x\) by \(- \epsilon y\), we have
\[\Delta R = \epsilon\frac{dR}{dt}.\]

\NFolio{S4}{339}For the variation of \(t\) is \(\epsilon\) and the variations of \(a\), \(b\), \(c\), \(\ldots\) vanish. Similarly
\[DR' = - \epsilon\frac{dR'}{d\tau}.\]

Now, since
\[R = qR',\]
\[DR = qDR' = - \epsilon q\frac{dR'}{d\tau},\]
therefore
\[DR + \Delta R = \epsilon\left(\frac{dR}{dt} - q\frac{dR'}{d\tau}\right);\]
that is, the total variation of \(R\) (due to the change of \(x\) into \(x - \epsilon y\) and of \(y\) into \(y + \epsilon x\)) vanishes if
\[\frac{dR}{dt} = q\frac{dR'}{d\tau}.\]

Hence, if \(R\) be an absolute orthogonal reciprocant, \(\frac{dR}{dt}\) is also an absolute reciprocant (though it is not orthogonal) of the same character as \(R\).

If \(R\) be not absolute, suppose its characteristic to be \(\mu\); then it can be made absolute by dividing it by \(a^{\frac{\mu}{3}}\). The application of the foregoing method of variations will now prove that \(\frac{d}{dt}\left(\frac{R}{a^{\frac{\mu}{3}}}\right)\) is an absolute reciprocant of the same character as \(\frac{R}{a^{\frac{\mu}{3}}}\). But \(\frac{d}{dt}\left(\frac{R}{a^{\frac{\mu}{3}}}\right) = \frac{1}{a^{\frac{\mu}{3}}}\frac{dR}{dt}\). Hence \(\frac{dR}{dt}\) is a reciprocant whose characteristic is \(\mu\), and character the same as that of \(R\).

The simplest Orthogonal Reciprocant is the form
\[(1 + t^2)b - 3a^2t,\]
which occurs on p. 19 of Boole's \emph{Differential Equations}. When equated to zero it is the general differential equation of a circle. It is noticeable that although Boole obtains this form by equating to zero the differential of the radius of curvature
\[\frac{(1 + t^2)^{\frac{3}{2}}}{a},\]
he does not recognise the fact that it vanishes at points of maximum or minimum curvature of any plane curve, but says that the “geometrical property which this equation expresses is the invariability of the radius of curvature.”

Taking this form as an example of our general theorem, let
\[R = (1 + t^2)b - 3a^2t;\]
then
\[\frac{dR}{dt} = 2bt - 3a^2,\] \NFolio{S4}{340}which is the familiar Schwarzian. Observe that
\[(1+t^2)b-3a^2t=-t^6\{(1+\tau^2)\beta-3\alpha^2\tau\}\]
and
\[2bt-3a^2=-t^6(2\beta\tau-3\alpha^2),\]
so that the characteristic and character are the same for both these forms.

The form \(ct-5ab\), which we have called the Post-Schwarzian, when multiplied by 2 and integrated with respect to \(t\), gives
\[ct^2-10abt+\phi(a, b, \ldots).\]

In order that this may be a reciprocant, we must have
\[\phi(a, b, \ldots)=c+15a^3.\]

In this way the Orthogonal Reciprocant
\[(1+t^2)c-10abt+15a^3\]
was obtained originally.

It will be easy to verify that this is a reciprocant by means of the identical relations
\[\begin{aligned} t&=\frac{1}{\tau},\\ a&=-\frac{\alpha}{\tau^3},\\ b&=-\frac{\beta\tau-3\alpha^2}{\tau^5},\\ c&=-\frac{\gamma\tau^2-10\alpha\beta\tau+15\alpha^3}{\tau^7}. \end{aligned}\]

We shall find that
\[(1+t^2)c-10abt+15a^3=-t^7\{(1+\tau^2)\gamma-10\alpha\beta\tau+15\alpha^3\},\]
and comparing this with
\[ct-5ab=-t^7(\gamma\tau-5\alpha\beta),\]
it will be noticed that both forms have the same character and the same characteristic.

The complete primitive of the differential equation
\[c(1+t^2)-10abt+15a^3=0\]
has been found by Mr Hammond and Prof. Greenhill. The solution may be written in the following forms:
\[\left.\begin{aligned} x&=\int\frac{dt}{\surd\{\kappa(1-15t^2+15t^4-t^6)+\lambda(6t-20t^3+6t^5)\}}+\mu\\ y&=\int\frac{tdt}{\surd\{\kappa(1-15t^2+15t^4-t^6)+\lambda(6t-20t^3+6t^5)\}}+\nu \end{aligned}\right\},\]
\[\left.\begin{aligned} x&=\int\frac{\cos(\theta-A)d\theta}{\surd\{B\cos 6(\theta-A)\}}+\text{const.}\\ y&=\int\frac{\sin(\theta-A)d\theta}{\surd\{B\cos 6(\theta-A)\}}+\text{const.} \end{aligned}\right\}.\]
\NFolio{S4}{341}\[k'^2tn^2(X, k)=k^2tn^2(Y, k'),\]
where
\[k=\sin 15^\circ,\quad k'=\sin 75^\circ,\]
and
\[\begin{aligned} X&=lx+my+n_1,\\ Y&=mx-ly+n_2, \end{aligned}\]
\(l\), \(m\), \(n_1\), \(n_2\) being arbitrary constants.

The last two forms of solution are due to Prof. Greenhill.

\ShortRule
\Head{LECTURE VII.}
I have frequently referred to, and occasionally dilated on, the analogy between pure reciprocants and invariants. A new bond of connection between the two theories has been established by Capt. MacMahon, which I will now explain. Let me, by way of preface, so far anticipate what I shall have to say on the Theorem of Aggregation in Invariants (that is, the theorem concerning the number of linearly independent invariants of a given type) as to remark that the proof of this theorem, first given by me in \emph{Crelle's Journal} and subsequently in the \emph{Phil. Mag.} for March, 1878, depends on the fact that if we take two operators, namely, the Annihilator, say
\[\Omega=a_0\partial_{a_1}+2a_1\partial_{a_2}+3a_2\partial_{a_3}+\ldots+ja_{j-1}\partial_{a_j}\]
and its opposite, say
\[O=a_j\partial_{a_{j-1}}+2a_{j-1}\partial_{a_{j-2}}+3a_{j-2}\partial_{a_{j-3}}+\ldots+ja_1\partial_{a_0},\]
then \((\Omega O-O\Omega)I\) is a multiple of \(I\).

Thus, if \(I\) stands for any invariant (that is, if \(\Omega I=0\)), it follows immediately that \(\Omega OI\) is a multiple of \(I\), and consequently \(\Omega^mO^mI\) is also a multiple of \(I\). We may call \(\Omega\) and \(O\), which are exact opposites to each other, reversing operators.

Now, MacMahon has found out the reversor to \(V\), the Annihilator of pure reciprocants. His reversing operator is no longer of a similar, though opposite, form to \(V\), as \(O\) is to \(\Omega\), but is simply \(\frac{d}{dx}\); nor is the effect of operating with \(V\frac{d}{dx}\) on any pure reciprocant \(R\) equivalent to multiplication by a merely numerical factor, as was the case with \(\Omega OI\), but \(\left(V\frac{d}{dx}\right)R\) is a numerical multiple of \(aR\), and as a consequence of this \(\left(V^m\frac{d^m}{dx^m}\right)R\) is a numerical multiple of \(a^mR\). Thus the parallelism is like that between the two sexes, the same with a difference, as is usually the case in comparing the two theories.

\NFolio{S4}{342}This remarkable relation between the operators \(V\) and \(\frac{d}{dx}\) may be seen \emph{a priori} if we assume that (as we shall hereafter prove) to each pure reciprocant \(R\) there is an annihilator \(V\) of the form
\[3a^2\partial_b+(\ldots)\partial_c+(\ldots)\partial_d+(\ldots)\partial_e+\ldots,\]
not containing \(\partial_a\) and linear in the remaining differential operators \(\partial_b\), \(\partial_c\), \(\partial_d\), \(\ldots\). For if we call the characteristic \(\mu\), by differentiating the absolute pure reciprocant \(\frac{R}{a^{\frac{\mu}{3}}}\) with respect to \(x\) we obtain, as was shown in the last lecture, the pure reciprocant
\[3a\frac{dR}{dx}-\mu bR.\]

Since this is annihilated by \(V\), we have
\[3a\left(V\frac{d}{dx}\right)R-\mu RVb-\mu bVR=0.\]

But, since \(R\) is a pure reciprocant, \(VR=0\); and from the assumed form of \(V\) it follows that
\[Vb=3a^2.\]

Hence
\[3a\left(V\frac{d}{dx}\right)R-3\mu a^2R=0,\]
or
\[\left(V\frac{d}{dx}\right)R=\mu aR.\]

Thus the operation of \(V\frac{d}{dx}\) is equivalent to multiplication by \(\mu a\), so that (barring the introduction of \(a\)) \(V\) restores to \(\frac{dR}{dx}\) the form it had antecedent to the operation of \(\frac{d}{dx}\), and may be called a qualified reversor to \(\frac{d}{dx}\).

For example, suppose that
\[R=3ac-5b^2.\]

Since we are using \emph{natural} letters for the derivatives of \(y\) with respect to \(x\), we have
\[\frac{d}{dx}=b\partial_a+c\partial_b+d\partial_c+\ldots,\]
and, as we shall presently see,
\[V=3a^2\partial_b+10ab\partial_c+(15ac+10b^2)\partial_d+\ldots.\]

Now,
\[\frac{dR}{dx}=(b\partial_a+c\partial_b+d\partial_c)(3ac-5b^2)=3bc-10bc+3ad=3ad-7bc.\]

Operating on this with \(V\), we find
\[V\frac{dR}{dx}=V(3ad-7bc)=-21a^2c-70ab^2+3a(15ac+10b^2)=24a^2c-40ab^2;\]
that is
\[V\frac{d}{dx}(3ac-5b^2)=8a(3ac-5b^2).\]

\NFolio{S4}{343}Let us now inquire whether it is possible so to determine an operator \(V\) that the relation
\[\left(V\frac{d}{dx}-\frac{d}{dx}V\right)F=(3i+w)aF\]
may be satisfied identically when \(F\) is any homogeneous isobaric function of the letters \(a\), \(b\), \(c\), \(\ldots\) of degree \(i\) and weight \(w\). If so, we must be able to satisfy each of the equations
\[\begin{aligned} \left(V\frac{d}{dx}-\frac{d}{dx}V\right)a&=3a^2,\\ \left(V\frac{d}{dx}-\frac{d}{dx}V\right)b&=4ab,\\ \left(V\frac{d}{dx}-\frac{d}{dx}V\right)c&=5ac,\\ \left(V\frac{d}{dx}-\frac{d}{dx}V\right)d&=6ad,\\ \hdotsfor{2} \end{aligned}\]
which are found by writing \(a\), \(b\), \(c\), \(d\), \(\ldots\) successively in the place of \(F\).

Now \(\frac{da}{dx}=b\), \(\frac{db}{dx}=c\), \(\frac{dc}{dx}=d\), \(\ldots\) so that the above equations may be written
\[\begin{aligned} Vb&=3a^2+\frac{d}{dx}(Va),\\ Vc&=4ab+\frac{d}{dx}(Vb),\\ Vd&=5ac+\frac{d}{dx}(Vc),\\ Ve&=6ad+\frac{d}{dx}(Vd),\\ \hdotsfor{2} \end{aligned}\]

These equations are sufficient to completely determine \(V\) on the supposition previously made that it is linear in the differential operators and does not contain \(\partial_a\); for, since \(V\) is linear, it must be of the form
\[(Va)\partial_a+(Vb)\partial_b+(Vc)\partial_c+\ldots,\]
and, since it does not contain \(\partial_a\), we must have \(Va=0\), and therefore
\[\begin{aligned} Vb&=3a^2,\\ Vc&=4ab+\frac{d}{dx}(3a^2)=4ab+6ab=10ab,\\ Vd&=5ac+\frac{d}{dx}(10ab)=5ac+10b^2+10ac=15ac+10b^2,\\ Ve&=6ad+\frac{d}{dx}(15ac+10b^2)=6ad+15bc+20bc+15ad=21ad+35bc,\\ \hdotsfor{2} \end{aligned}\]
Hence
\[V=3a^2\partial_b+10ab\partial_c+(15ac+10b^2)\partial_d+(21ad+35bc)\partial_e+\ldots.\]

\NFolio{S4}{344}When the modified letters \(a_0\), \(a_1\), \(a_2\), \(\ldots\) are used, we shall have, in consequence of the change of notation, \(\left(V\frac{d}{dx}\right)R=2\mu a_0R\) (instead of \(\mu aR\)). If, as before, we seek to satisfy the equation
\[\left(V\frac{d}{dx}-\frac{d}{dx}V\right)F=2(3i+w)a_0F,\tag{1}\]
we shall find, on writing \(a_n\) in the place of \(F\),
\[\left(V\frac{d}{dx}-\frac{d}{dx}V\right)a_n=2(3+n)a_0a_n.\tag{2}\]

This condition will be sufficient, as well as necessary, for the satisfaction of (1) when \(V\) is linear; for then
\[V\frac{d}{dx}-\frac{d}{dx}V\]
will also be linear, its general term being
\[\left(V\frac{da_n}{dx}-\frac{d}{dx}Va_n\right)\partial_{a_n},\]
which is equal to \(2(3+n)a_0a_n\partial_{a_n}\) by equation (2). Hence
\[\begin{aligned} \left(V\frac{d}{dx}-\frac{d}{dx}V\right)F&=\text{a sum of terms of the form }2(3+n)a_0a_n\partial_{a_n}F\\ &=2a_0(3a_0\partial_{a_0}+3a_1\partial_{a_1}+3a_2\partial_{a_2}+\ldots)F\\ &+2a_0(a_1\partial_{a_1}+2a_2\partial_{a_2}+\ldots)F; \end{aligned}\]
that is, equation (1) is satisfied whenever (2) is. Writing in (2)
\[\frac{da_n}{dx}=(n+3)a_{n+1},\]
we obtain
\[(n+3)Va_{n+1}=2(n+3)a_0a_n+\frac{d}{dx}(Va_n),\tag{3}\]
from which the values of \(Va_n\) may be successively determined.

When \(Va_0=0\), the value of \(Va_n\), which satisfies (3), is
\[Va_n=\frac{n+3}{2}(a_0a_{n-1}+a_1a_{n-2}+\ldots+a_{n-2}a_1+a_{n-1}a_0);\]
thus
\[Va_1=\frac{4}{2}.a_0^2,\quad Va_2=5a_0a_1,\quad Va_3=6a_0a_2+3a_1^2,\ldots\]
and the value of \(V\) is therefore
\[\frac{4}{2}.a_0^2\partial_{a_1}+5a_0a_1\partial_{a_2}+6\left(a_0a_2+\frac{1}{2}a_1^2\right)\partial_{a_3}+7(a_0a_3+a_1a_2)\partial_{a_4}+\ldots.\]

Now that we are on the subject of parallelism between the old and new worlds of Algebraical Form, I feel tempted to point out yet another very interesting bond of connection between them. There is a theorem concerning Invariants which I am not aware that any one but myself has noticed, or at \NFolio{S4}{345}all events I do not remember ever seeing it in print\Fn{The theorem is, however, given in Vol. \textsc{xi}. p. 98 of the \emph{Bulletin de la Société Mathématique de France}, in a paper by M. Perrin, which has only recently come under the lecturer's notice.}, which is this: If we take any “invariant” and regard its most advanced letter as a variable, or say rather as the ratio of two variables \(u:v\), by multiplying by a proper power of \(v\) we obtain a new Quantic in \(u\), \(v\); or, if we take any number of such invariants with the same most advanced letter (or, as we may call it in a double sense, the same radical letter) in common, we shall have a system of binary Quantics in \(u\), \(v\). My theorem is, or was, that an Invariant of any one or more of such Quantics is an Invariant of the original Quantic. I recently found a similar proposition to be true for Reciprocants, namely, forming as before a system of \emph{pure} Reciprocants into Quantics in \(u\), \(v\), any “Invariant” of such system is itself a Reciprocant.

The two theorems may be stated symbolically thus:
\[\left.\begin{aligned} II'&=I''\\ IR&=R' \end{aligned}\right\}.\]

On mentioning this to Mr L. J. Rogers, he sent me next day a proof which, although only stated as applicable to Reciprocants, is equally so, \emph{mutatis mutandis}, to Invariants. Although given for a single invariant, it applies equally to a system.

I give Mr Rogers' proof that any invariant of a \emph{pure} reciprocant (the proof will not hold for impure ones) is a pure reciprocant; or rather I use his method to prove the analogous theorem that any invariant of an invariant is itself an invariant. It will be seen hereafter that this same proof applies to \emph{pure} reciprocants with only trifling changes; but the proof as given by Mr Rogers requires some further considerations to be gone into for which we are not yet ripe.

Consider, for the sake of simplicity, the binary Quintic
\[(a, b, c, d, e, f\Qbr x, y)^5,\]
and let \(I\) be any invariant of it (satisfied or unsatisfied); then
\[I=a_0f^n+a_1f^{n-1}+a_2f^{n-2}+\ldots+a_n,\]
where \(a_0\), \(a_1\), \(a_2\), \(\ldots\) \(a_n\) do not contain \(f\), but are functions of \(a\), \(b\), \(c\), \(d\), \(e\) alone.

Let the Protomorphs for our Quintic be denoted by \(A\), \(B\), \(C\), \(D\), \(E\), \(F\); then
\[F=a^2f-5abe+2acd+8b^2d+6\Sic{343}bc^2.\]

Eliminating \(f\) from \(I\) by means of this equation, we have
\[Ia^{2n}=A_0F^n+A_1F^{n-1}+A_2F^{n-2}+\ldots+A_n,\]
where \(A_0\), \(A_1\), \(A_2\), \(\ldots\) \(A_n\) are all of them invariants (not necessarily integral \NFolio{S4}{346}forms, but this is immaterial to the proof, for \(\Omega\) annihilates fractional and integral invariants alike). For
\[\Omega(Ia^{2n})=\Omega(A_0F^n+A_1F^{n-1}+\ldots+A_n),\]
and, in consequence of \(Ia^{2n}\) and \(F\) being invariants, so that, as regards \(\Omega\), \(F\) may be treated as if it were a constant, this becomes
\[0=F^n\Omega A_0+F^{n-1}\Omega A_1+F^{n-2}\Omega A_2+\ldots+\Omega A_n,\]
in which the coefficients of the several powers of \(F\) must be separately equated to zero. In other words, \(A_0\), \(A_1\), \(A_2\), \(\ldots\) \(A_n\) are all of them invariants. Now, any invariant of
\[A_0F^n+A_1F^{n-1}+A_2F^{n-2}+\ldots+A_n\]
is a function of \(A_0\), \(A_1\), \(A_2\), \(\ldots\) \(A_n\), and therefore an invariant.

(N.B.---We cannot assume that any function of general reciprocants is itself a reciprocant.)

Again, since
\[A_0F^n+\ldots+A_n,\text{ and }a_0f^n+\ldots+a_n\]
are connected by the substitution
\[F=a^2f-5abe+\ldots,\]
which is \emph{linear} in respect to the letters \(F\) and \(f\), any invariant of
\[A_0F^n+\ldots+A_n\]
is (to a factor \emph{près}, that factor being a power of \(a\) which is itself an invariant) equal to the corresponding invariant of
\[a_0f^n+\ldots+a_n.\]

But every invariant of the former has been shown to be an invariant of the original quantic, and therefore every invariant of the latter is so also.

I add some examples in illustration of this theorem:

\emph{Ex.} 1. Take the invariant of the Quintic
\[\begin{aligned} &a^2f^2-10abef+4acdf+16b^2df-12bc^2f+16ace^2+9b^2e^2-12ad^2e-76bcde\\ &\quad+48c^3e+48bd^3-32c^2d^2. \end{aligned}\]

The discriminant of this, considered as a quadratic in \(f\), is
\[\begin{aligned} &a^2(16ace^2+9b^2e^2-12ad^2e-76bcde+48c^3e+48bd^3-32c^2d^2)\\ &\quad-(5abe-2acd-8b^2d+6bc^2)^2\\ &=16a^3ce^2-16a^2b^2e^2-12a^3d^2e-56a^2bcde+48a^2c^3e+80ab^3de-60ab^2c^2e\\ &\quad+48a^2bd^3-36a^2c^2d^2-32ab^2cd^2-64b^4d^2+24abc^3d+96b^3c^2d-36b^2c^4. \end{aligned}\]

It will be found on trial that this is divisible by the invariant
\[4(ae-4bd+3c^2),\]
the quotient being
\[\begin{aligned} &4a^2ce-4ab^2e-3a^2d^2+2abcd+4b^3d-3b^2c^2\\ &\quad=3a(ace-b^2e-ad^2+2bcd-c^3)+(ac-b^2)(ae-4bd+3c^2). \end{aligned}\]

\NFolio{S4}{347}Thus the discriminant of the quadratic in \(f\), that is, of the invariant
\[a^2f^2-2f(5abe-2acd+8b^2d-6bc^2\Sic{344})+\ldots,\]
is shown to be an invariant. It will further illustrate the proof of the theorem if we remark that precisely the same invariant is obtained by eliminating \(f\) between the above form and the protomorph
\[a^2f-5abe+2acd+8b^2d-6bc^2.\]

\emph{Ex.} 2. If we take the pure reciprocant
\[45a^3d^2-450a^2bcd+400ab^3d+192a^2c^3+165ab^2c^2-400b^4c,\]
which, from its similarity to the Discriminant of the Cubic, I have called the Quasi-Discriminant, and form \emph{its} discriminant, when regarded as a quadratic in \(d\), we find
\[45a^3(192a^2c^3+165ab^2c^2-400b^4c)-(225a^2bc-200ab^3)^2.\]

If, in this expression, we write \(P=3ac-5b^2\), so that \(3ac=P+5b^2\), it becomes
\[\begin{aligned} &5.64a^2(P+5b^2)^3+5.165a^2b^2(P+5b^2)^2-15.400a^2b^4(P+5b^2)\\ &\quad-625a^2b^2(3P+7b^2)^2. \end{aligned}\]

On performing the calculation it will be found that all the terms involving \(b\) will disappear from this result, and there will remain the single term \(320a^2P^3\), that is, \(320a^2(3ac-5b^2)^3\), which is a reciprocant.

\ShortRule
\Head{LECTURE VIII.}
In my last lecture the complete expression, both in terms of the modified and unmodified letters, was obtained for \(V\), the annihilator for pure reciprocants assuming its existence and its form. These assumptions I shall now make good by proving, from first principles, the fundamental theorem that the satisfaction of the equation
\[VR=0\]
is a necessary and sufficient condition in order that \(R\) may be a pure reciprocant.

It will be advantageous to use the modified system of letters, in which
\[t, a_0, a_1, a_2, \ldots\text{ stand for }\frac{dy}{dx},\quad \frac{1}{1.2}.\frac{d^2y}{dx^2},\quad \frac{1}{1.2.3}.\frac{d^3y}{dx^3},\quad \frac{1}{1.2.3.4}.\frac{d^4y}{dx^4},\ldots\]
and
\[\alpha_0, \alpha_1, \alpha_2, \ldots\text{ for }\frac{1}{1.2}.\frac{d^2x}{dy^2},\quad \frac{1}{1.2.3}.\frac{d^3x}{dy^3},\quad \frac{1}{1.2.3.4}.\frac{d^4x}{dy^4},\ldots\]
respectively. Let the variation due to the change of \(x\) into \(x+\epsilon y\), where \(\epsilon\) \NFolio{S4}{348}is an infinitesimal number, be denoted by \(\Delta\). Obviously this change leaves the value of each of the quantities \(\alpha_0\), \(\alpha_1\), \(\alpha_2\), \(\ldots\) unaltered, and therefore
\[\Delta R(\alpha_0, \alpha_1, \alpha_2, \ldots)=0,\]
whatever the nature of \(R\) may be. But when \(R\) is a pure reciprocant,
\[R(a_0, a_1, a_2, \ldots)=\pm t^\mu R(\alpha_0, \alpha_1, \alpha_2, \ldots),\]
whence it immediately follows that
\[\Delta t^{-\mu}R(a_0, a_1, a_2, \ldots)=0\FnM{en419}.\]\FnT{en419}{It has been suggested by Mr J. Chevallier that the proof might be simplified by considering the variation \(\Delta a_0^{-\frac{\mu}{3}}R(a_0,\penalty300  a_1,\penalty300  a_2,\penalty300  \ldots)\) instead of \(\Delta t^{-\mu}R(a_0,\penalty300  a_1,\penalty300  a_2,\penalty300  \ldots)\).}

Before proceeding to determine the values of
\[\Delta t,\quad \Delta a_0,\quad \Delta a_1,\quad \Delta a_2, \ldots\]
it will be useful to remark that since
\[\frac{dy}{dx}=t,\quad \frac{d^2y}{dx^2}=1.2.a_0,\quad \frac{d^3y}{dx^3}=1.2.3.a_1, \ldots,\]
we have
\[\frac{dt}{dx}=2a_0,\quad \frac{da_0}{dx}=3a_1, \ldots,\]
and generally
\[\frac{da_n}{dx}=(n+3)a_{n+1}.\]

Now let \([t]\) denote the augmented value of \(t\), and in general let [ ] be used to signify that the augmented value of the quantity enclosed in it is to be taken. Then
\[[t]=\frac{dy}{d[x]}=\frac{dy}{d(x+\epsilon y)}=\frac{dy}{dx\left(1+\epsilon\frac{dy}{dx}\right)}=\frac{t}{1+\epsilon t}=t-\epsilon t^2;\]
so also
\[\begin{aligned} 2[a_0]=[2a_0]&=\frac{d[t]}{d[x]}=\frac{d[t]}{d(x+\epsilon y)}=\frac{d[t]}{dx(1+\epsilon t)}=(1-\epsilon t)\frac{d[t]}{dx}\\ &=(1-\epsilon t)\frac{d}{dx}(t-\epsilon t^2)=(1-\epsilon t)(2a_0-4\epsilon ta_0)\\ &=2a_0-6\epsilon ta_0; \end{aligned}\]
that is
\[[a_0]=a_0-3\epsilon ta_0.\]

Reasoning precisely similar to that which gave
\[2[a_\theta\Sic{345}]=(1-\epsilon t)\frac{d}{dx}[t],\]
leads to the formula
\[(n+3)[a_{n+1}]=(1-\epsilon t)\frac{d}{dx}[a_n],\] \NFolio{S4}{349}from which the augmented values of \(a_1\), \(a_2\), \(a_3\), \(\ldots\) may be found by giving to \(n\) the values 0, 1, 2, \(\ldots\) in succession. Thus, writing \(n=0\), we have
\[\begin{aligned} 3[a_1]&=(1-\epsilon t)\frac{d}{dx}[a_0]=(1-\epsilon t)\frac{d}{dx}(a_0-3\epsilon ta_0)\\ &=(1-\epsilon t)(3a_1-9\epsilon ta_1-6\epsilon a_0^2)=3a_1-\epsilon(12ta_1+6a_0^2), \end{aligned}\]
or
\[[a_1]=a_1-\epsilon(4ta_1+2a_0^2).\]

Similarly, when \(n=1\),
\[\begin{aligned} 4[a_2]&=(1-\epsilon t)\frac{d}{dx}[a_1]=(1-\epsilon t)\frac{d}{dx}(a_1-4\epsilon ta_1-2\epsilon a_0^2)\\ &=(1-\epsilon t)(4a_2-16\epsilon ta_2-20\epsilon a_0a_1)\\ &=4a_2-20\epsilon ta_2-20\epsilon a_0a_1, \end{aligned}\]
and
\[[a_2]=a_2-5\epsilon(ta_2+a_0a_1).\]

Again,
\[\begin{aligned} 5[a_3]&=(1-\epsilon t)\frac{d}{dx}[a_2]=(1-\epsilon t)\frac{d}{dx}(a_2-5\epsilon ta_2-5\epsilon a_0a_1)\\ &=(1-\epsilon t)(5a_3-25\epsilon ta_3-30\epsilon a_0a_2-15\epsilon a_1^2)\\ &=5a_3-30\epsilon ta_3-30\epsilon a_0a_2-15\epsilon a_1^2, \end{aligned}\]
so that
\[[a_3]=a_3-\epsilon(6ta_3+6a_0a_2+3a_1^2).\]

In like manner we shall find
\[[a_4]=a_4-7\epsilon(ta_4+a_0a_3+a_1a_2).\]

These results may be written in a more symmetrical form; thus:
\[\begin{aligned} 2[t]&=2t-2\epsilon t^2,\\ 2[a_0]&=2a_0-3\epsilon(ta_0+a_0t),\\ 2[a_1]&=2a_1-4\epsilon(ta_1+a_0^2+a_1t),\\ 2[a_2]&=2a_2-5\epsilon(ta_2+a_0a_1+a_1a_0+a_2t),\\ 2[a_3]&=2a_3-6\epsilon(ta_3+a_0a_2+a_1^2+a_2a_0+a_3t),\\ 2[a_4]&=2a_4-7\epsilon(ta_4+a_0a_3+a_1a_2+a_2a_1+a_3a_0+a_4t). \end{aligned}\]

The general law
\[2[a_n]=2a_n-(n+3)\epsilon(ta_n+a_0a_{n-1}+\ldots+a_{n-1}a_0+a_nt),\]
or, as it may also be written,
\[\Delta a_n=-\frac{n+3}{2}\epsilon(ta_n+a_0a_{n-1}+\ldots+a_{n-1}a_0+a_nt),\]
admits of an easy inductive proof.

Assuming the truth of the theorem for \([a_n]\), and writing for brevity in what follows,
\[S_n=ta_n+a_0a_{n-1}+a_1a_{n-2}+\ldots+a_{n-2}a_1+a_{n-1}a_0+a_nt,\]
we have
\[[a_n]=a_n-\frac{n+3}{2}\epsilon S_n.\]

\NFolio{S4}{350}Now,
\[\begin{aligned} \frac{dS_n}{dx}&=(n+3)ta_{n+1}+2a_0a_n\\ &\quad+(n+2)a_0a_n+3a_1a_{n-1}\\ &\quad+(n+1)a_1a_{n-1}+4a_2a_{n-2}\\ &\quad+\ldots+\ldots\\ &\quad+4a_{n-2}a_2+(n+1)a_{n-1}a_1\\ &\quad+3a_{n-1}a_1+(n+2)a_na_0\\ &\quad+2a_na_0+(n+3)a_{n+1}t\\ &=(n+4)(ta_{n+1}+a_0a_n+a_1a_{n-1}+\ldots\\ &\quad+a_{n-1}a_1+a_na_0+a_{n+1}t)-2ta_{n+1}\\ &=(n+4)S_{n+1}-2ta_{n+1}. \end{aligned}\]

Hence
\[\frac{d}{dx}[a_n]=(n+3)a_{n+1}-\frac{n+3}{2}\epsilon\{(n+4)S_{n+1}-2ta_{n+1}\}.\]

But, as we have already seen,
\[(n+3)[a_{n+1}]=(1-\epsilon t)\frac{d}{dx}[a_n];\]
consequently,
\[[a_{n+1}]=(1-\epsilon t)a_{n+1}-\frac{n+4}{2}\epsilon S_{n+1}+\epsilon ta_{n+1}=a_{n+1}-\frac{n+4}{2}\epsilon S_{n+1};\]
that is, the theorem holds for \([a_{n+1}]\) when it holds for \([a_n]\). But we know that it is true for the cases \(n=0\), 1, 2, 3, 4, and therefore it is true universally.

Resuming the proof of the main theorem, it has been shown that
\[\Delta t^{-\mu}R(a_0, a_1, a_2, \ldots)=0;\]
that is
\[-\mu t^{-1}\Delta t+R^{-1}\Delta R=0,\]
or
\[-\mu Rt^{-1}\Delta t+\frac{dR}{da_0}\Delta a_0+\frac{dR}{da_1}\Delta a_1+\frac{dR}{da_2}\Delta a_2+\ldots=0.\]

But
\[\begin{aligned} \Delta t&=-\epsilon t^2,\\ \Delta a_0&=-3\epsilon ta_0,\\ \Delta a_1&=-\epsilon(4ta_1+2a_0^2),\\ \Delta a_2&=-\epsilon(5ta_2+5a_0a_1),\\ \Delta a_3&=-\epsilon(6ta_3+6a_0a_2+3a_1^2),\\ \Delta a_4&=-\epsilon(7ta_4+7a_0a_3+7a_1a_2),\\ \hdotsfor{2} \end{aligned}\]
and consequently
\[\begin{aligned} &t(\mu-3a_0\partial_{a_0}-4a_1\partial_{a_1}-5a_2\partial_{a_2}-6a_3\partial_{a_3}-7a_4\partial_{a_4}-\ldots)R\\ &\quad-\left\{4\left(\frac{a_0^2}{2}\right)\partial_{a_1}+5(a_0a_1)\partial_{a_2}+6\left(a_0a_2+\frac{a_1^2}{2}\right)\partial_{a_3}\right.\\ &\quad\left.+7(a_0a_3+a_1a_2)\partial_{a_4}+\ldots\right\}R=0. \end{aligned}\]

\NFolio{S4}{351}This is equivalent to the two conditions
\[(3a_0\partial_{a_0}+4a_1\partial_{a_1}+5a_2\partial_{a_2}+\ldots)R=\mu R\]
and
\[VR=0,\]
where
\[V=4\left(\frac{a_0^2}{2}\right)\partial_{a_1}+5(a_0a_1)\partial_{a_2}+6\left(a_0a_2+\frac{a_1^2}{2}\right)\partial_{a_3}+7(a_0a_3+a_1a_2)\partial_{a_4}+\ldots.\]

For greater simplicity I confine what I have to say to the only essential case, to which every other may be reduced, of a \emph{homogeneous} pure reciprocant. The equation
\[(3a_0\partial_{a_0}+4a_1\partial_{a_1}+5a_2\partial_{a_2}+\ldots)R=\mu R\]
shows that for every term \(w+3i\) is constant; that is, \(w\) is constant and therefore the function \(R\) is isobaric. This is also immediately deducible from the form of the relations between \(a_0\), \(a_1\), \(a_2\), \(\ldots\); \(\alpha_0\), \(\alpha_1\), \(\alpha_2\), \(\ldots\), and, what is important to notice, for future purposes,
\[F(a_0, a_1, a_2, \ldots)-t^\mu F(\alpha_0, \alpha_1, \alpha_2, \ldots),\]
when \(F\) is a homogeneous isobaric function, and \(\mu=w+3i\) is itself a homogeneous function of \((a_0,\penalty300  a_1,\penalty300  a_2,\penalty300  \ldots)\), whose degree is the same as that of \(F\).

The only condition affecting \(R\), a function of \(a_0\), \(a_1\), \(a_2\), \(\ldots\), supposed homogeneous and isobaric, is
\[VR=0.\]

I shall now prove the converse, that if \(R=F(a_0,\penalty300  a_1,\penalty300  a_2,\penalty300  \ldots)\) (being homogeneous and isobaric) has \(V\) for its annihilator, then \(R\) is a pure reciprocant. Let \(D\) be the value of \(F(a_0,\penalty300  a_1,\penalty300  a_2,\penalty300  \ldots)-t^\mu F(\alpha_0,\penalty300  \alpha_1,\penalty300  \alpha_2,\penalty300  \ldots)\) expressed as a function of \(a_0\), \(a_1\), \(a_2\), \(\ldots\) alone. Then \(D\) will be a function of the same type as \(F(a_0,\penalty300  a_1,\penalty300  a_2,\penalty300  \ldots)\).

Suppose that
\[\Delta D=0;\]
that is, that the variation of \(D\) due to the change of \(x\) into \(x+\epsilon y\) vanishes in virtue of the equation \(VR=0\).

Let \(D\) become \(D'\) when \(y\) receives an arbitrary variation \(y+\eta u\), where \(\eta\) is an infinitesimal constant and \(u\) an arbitrary function of \(x\); then the variation of \(D'\) will vanish when \(x\) is changed into \(x+\epsilon y+\epsilon\eta u\), and consequently when \(x\) is changed into \(x+\epsilon y\) the variation of \(D'\) will also vanish. Hence
\[\Delta D'=0,\]
and if we take the difference of the variations of \(D\) and \(D'\), we shall find
\[\Delta\left(u''\frac{d}{da_0}D+u'''\frac{d}{da_1}D+u^{\text{\textsc{iv}}}\frac{d}{da_2}D+\ldots\right)=0.\]

Now, the arbitrary nature of the function \(u\) shows that we must have
\[\Delta\frac{d}{da_0}D=0,\quad \Delta\frac{d}{da_1}D=0,\quad \Delta\frac{d}{da_2}D=0, \ldots\] \NFolio{S4}{352}and if we reason on \(\frac{d}{da_0}D\), \(\frac{d}{da_1}D\), \(\ldots\) in the same way as we have on \(D\), we see that the variation \(\Delta\) of each of the second differential derivatives of \(D\) will also vanish; and, pursuing the same argument further, it will be evident that the \(\Delta\) of any derivative of \(D\), of any order whatever, with respect to \(a_0\), \(a_1\), \(a_2\), \(\ldots\) will vanish. Hence
\[D=0;\]
for if this is not so we may, supposing \(D\) to be a function of degree \(i\) in the letters \(a_0\), \(a_1\), \(a_2\), \(\ldots\), take the \(\Delta\) of each of the differential derivatives of \(D\) of the order \(i-1\); each of these variations would vanish by what precedes; that is, the variation due to the change of \(x\) into \(x+\epsilon y\) of each of the letters \(a_0\), \(a_1\), \(a_2\), \(\ldots\) contained in \(D\) would be identically zero, which is absurd. We see, therefore, that when \(\Delta D=0\) (that is, when \(R\) is annihilated by \(V\)), \(D=0\), or
\[F(a_0, a_1, a_2, \ldots)=t^\mu F(\alpha_0, \alpha_1, \alpha_2, \ldots),\]
which proves the converse proposition.

It will not fail to be noticed how much language, and as a consequence algebraical thought (for words are the tools of thought), is facilitated by the use of the concept of annihilation in lieu of that of equality as expressed by a partial differential equation.

It is somewhat to the point that in the recent two grand determinations of the order of precedence among the so-called fixed stars relative to our planet, as approximately represented by the intensities of the light from them which reaches the eye, the one is directed by the principle of annihilation, the other by that of equality. Prof. Pritchard's method essentially consists in determining what relative thicknesses of an interposed glass screen, effected by means of a sliding wedge of glass, will serve to extinguish the light of a star; that employed by Prof. Pickering depends on finding what degree of rotation of an interposed prism of Iceland spar (a Nicol Prism) will serve to bring to an equality the ordinary image of one star with the extraordinary one of another. As these intensities depend on the squared sines and cosines of this angle of rotation measured from the position of non-visibility of one of them, it follows that the tangent squared of the twist measures the relative intensities by this method.

Hereafter it will be shown that if \(F\) is a homogeneous isobaric function of
\[y,\quad y',\quad y'',\quad y''', \ldots,\]
whose weights are reckoned as
\[-2,\quad -1,\quad 0,\quad 1, \ldots\]
then, when \(x\) becomes \(x+hy\), where \(h\) is any constant quantity, \(F\) becomes
\[(1+ht)^{-\mu}e^{-\frac{hV_1}{1+ht}}F,\]
where
\[t=y',\quad V_1=-t^2\partial_t+V,\text{ and }\mu=3i+w,\]
\(i\) being the degree and \(w\) the weight of \(F\).

\NFolio{S4}{353}From this, by an obvious course of reasoning, could be deduced as a particular case the condition of \(F(a_0,\penalty300  a_1,\penalty300  a_2,\penalty300  \ldots)\) remaining a factor of its altered self when \emph{any} linear substitutions are impressed on \(x\) and \(y\); namely, the necessary and sufficient condition is that \(F\) has \(V\) for its annihilator.

\ShortRule
\Head{LECTURE IX.}
The prerogative of a Pure Reciprocant is that it continues a factor of its altered self when the variables \(x\) and \(y\) are subjected to any linear substitution. Its form, like that of any other reciprocant, is of course persistent when the variables are interchanged; that is, when in the general substitution, in which \(y\) is changed into
\[fy+gx+h\]
and \(x\) into
\[f'y+g'x+h',\]
we give the particular values \(h=0\), \(h'=0\), \(f=0\), \(g'=0\), \(f'=1\), \(g=1\), to the constants. Stated geometrically, the theorem is that the evanescence of any pure reciprocant \(R\) indicates a property independent of transformation of axes in a plane. We suppose \(R\) to be homogeneous and isobaric in \(a\), \(b\), \(c\), \(\ldots\). (If it were not, the theorem could not hold, for either the change of \(y\) into \(\kappa y\) or that of \(x\) into \(\lambda x\) would destroy the form.)

The persistence, under any linear substitution, of the form of pure reciprocants may be easily established as follows:

By a \emph{semi-substitution} understand one where one of the variables remains unaltered. There are two such semi-substitutions, namely, where \(x\) remains unaltered, and where \(y\) does.

(1) Let \(x\) remain unaltered and \(y\) become \(fy+gx+h\); then \(a\), \(b\), \(c\), \(\ldots\) become \(fa\), \(fb\), \(fc\), \(\ldots\) respectively; and therefore
\[R(a, b, c, \ldots)\text{ becomes }f^iR(a, b, c, \ldots),\]
where \(i\) is the degree of \(R\).

(2) Let \(y\) remain unchanged and \(x\) become \(f'y+g'x+h'\). Then, instead of \(R\), I look to its equal
\[qt^\mu R(\alpha, \beta, \gamma, \ldots)(q=\pm 1);\]
that is, to
\[q\tau^{-\mu}R(\alpha, \beta, \gamma, \ldots),\]
which becomes
\[q(f'+g'\tau)^{-\mu}g'^iR(\alpha, \beta, \gamma, \ldots).\]

Since \(R\) is a reciprocant, this is equal to
\[\frac{\tau^\mu}{(f'+g'\tau)^\mu}g'^iR(a, b, c, \ldots),\]
or, replacing \(\tau\) by its equivalent \(\frac{1}{t}\),
\[(f't+g')^{-\mu}g'^iR(a, b, c, \ldots).\]

\NFolio{S4}{354}Thus we see that the proposition is true for a semi-substitution of either kind. Consider now the complete substitution made by changing \(y\) into
\[fy+gx+h\]
and \(x\) into
\[Fy+Gx+H.\]

If \(f=0\) and \(G=0\), then \(\frac{d^2y}{dx^2}\), \(\frac{d^3y}{dx^3}\), \(\ldots\) become \(\frac{g}{F^2}.\frac{d^2x}{dy^2}\), \(\frac{g}{F^3}.\frac{d^3x}{dy^3}\), \(\ldots\); so that \(R(a,\penalty300  b,\penalty300  c,\penalty300  \ldots)\) becomes \(\frac{g^i}{F^{2i+w}}.R(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \ldots)\); and since this is equal to
\[\frac{g^i}{F^{2i+w}}.qt^{-\mu}R(a, b, c, \ldots),\]
the proposition is true.

But if either of the two letters \(f\), \(G\) (say \(f\)) is not zero, we may combine two semi-substitutions so as to obtain the complete substitution, in which \(y\) changes into
\[fy+gx+h,\]
and \(x\) changes into
\[Fy+Gx+H.\]

(1) Substitute \(y_1(=fy+gx+h)\) for \(y\), and \(x_1(=x)\) for \(x\).

(2) Then substitute \(y_2(=y_1)\) for \(y_1\), and \(x_2(=f'y_1+g'x_1+h')\) for \(x_1\).

By the first of these semi-substitutions
\[R(a, b, c, \ldots)\]
takes up an extraneous factor \(f^i\). By the second it acquires the factor
\[\left(f'\frac{dy_1}{dx_1}+g'\right)^{-\mu}g'^i,\text{ where }\frac{dy_1}{dx_1}=f\frac{dy}{dx}+g=ft+g.\]

Hence we see that the extraneous factor is a negative power of a linear function of \(t\), which we shall presently particularize, though it is not essential to the present demonstration to do so.

It only remains to show how the combination of these two semi-substitutions can be made to give the complete one in question. We have
\[y_2=y_1=fy+gx+h\]
and
\[\begin{aligned} x_2&=f'y_1+g'x_1+h'=f'(fy+gx+h)+g'x+h'\\ &=ff'y+(f'g+g')x+(f'h+h'). \end{aligned}\]

In order that this may be equal to \(Fy+Gx+H\), we must be able to satisfy the equations
\[f'=\frac{F}{f},\quad g'=G-\frac{gF}{f},\quad h'=H-\frac{hF}{f},\]
which is always possible, since by hypothesis \(f\) is not zero. Similarly it may be shown that when \(f\) vanishes, but \(G\) does not, by substituting
\[\begin{aligned} &\text{(1)}\quad x_1(=Fy+Gx+H)\text{ for }x,\text{ and }y_1(=y)\text{ for }y,\\ &\text{(2)}\quad x_2(=x_1)\text{ for }x_1,\text{ and }y_2(=f''y_1+g''x_1+h'')\text{ for }y_1, \end{aligned}\]
we may so determine \(f''\), \(g''\), \(h''\) as to get the complete substitution as before.

\NFolio{S4}{355}In every case, therefore, any linear substitution impressed upon the variables \(x\) and \(y\) will leave \(R(a,\penalty300  b,\penalty300  c,\penalty300  \ldots)\) unaltered, barring the acquisition of an extraneous factor which is a negative power of a linear function of \(t\).

Now, the first semi-substitution introduces, as we have seen, the constant factor
\[f^i;\]
the second introduces the factor
\[\left(f'\frac{dy_1}{dx_1}+g'\right)^{-\mu}g'^i,\]
where
\[\frac{dy_1}{dx_1}=ft+g.\]

The complete extraneous factor is the product of these two, and is therefore
\[f^ig'^i(ff't+f'g+g')^{-\mu}.\]

To express \(f'\) and \(g'\) in terms of the constants of the complete substitution we have
\[f'=\frac{F}{f},\quad g'=G-\frac{gF}{f}.\]

Writing these values for \(f'\) and \(g'\) in the expression just found, we obtain
\[(fG-gF)^i(Ft+G)^{-\mu},\]
which is the extraneous factor acquired by \(R\) when the complete substitution is made. For example, if \(x\) becomes
\[Fy+Gx+H,\]
and \(y\) becomes
\[fy+gx+h,\]
the altered value of \(a\) \(\left(\text{that is, of }\frac{d^2y}{dx^2}\right)\) is
\[(fG-gF)(Ft+G)^{-3}a.\]

Corresponding to the simple interchange of the variables, we have
\[F=1,\quad G=0,\quad H=0;\quad f=0,\quad g=1,\quad h=0,\]
so that
\[fG-gF=-1,\]
and the altered value of \(a\) is \(\frac{d^2x}{dy^2}\), or
\[\alpha=-\frac{a}{t^3},\]
which is right. In this case the general value of the acquired extraneous factor
\[(fG-gF)^i(Ft+G)^{-\mu}\text{ becomes }(-)^it^{-\mu},\]
thus showing, what we have already proved from other considerations, that the character of a pure reciprocant is odd or even according as its degree is odd or even.

\NFolio{S4}{356}We saw in the last lecture that \emph{every} pure reciprocant necessarily satisfied the two conditions
\[(3a_0\partial_{a_0}+4a_1\partial_{a_1}+5a_2\partial_{a_2}+\ldots)R=\mu R\]
(where \(\mu\) is the characteristic), and
\[VR=0.\]

We also saw that \(VR=0\) was a sufficient as well as necessary condition that \emph{any homogeneous function \(R\)} of \(a_0\), \(a_1\), \(a_2\), \(\ldots\) should be a pure reciprocant. It will now be shown that every pure reciprocant is either homogeneous and isobaric, or else resoluble into a sum of homogeneous and isobaric reciprocants. Non-homogeneous mixed ones, it may be observed, are not so resoluble, so that the theorem only holds for pure reciprocants.

(1) Let us suppose that \(R\) (a pure reciprocant) is homogeneous in \(a_0\), \(a_1\), \(a_2\ldots\); then it must be isobaric also. For, if \(i\) is the degree of \(R\), Euler's theorem shows that
\[(3a_0\partial_{a_0}+3a_1\partial_{a_1}+3a_2\partial_{a_2}+3a_3\partial_{a_3}+\ldots)R=3iR;\]
and since \(R\) is a pure reciprocant, the condition
\[(3a_0\partial_{a_0}+4a_1\partial_{a_1}+5a_2\partial_{a_2}+6a_3\partial_{a_3}+\ldots)R=\mu R\]
is necessarily satisfied. Hence
\[(a_1\partial_{a_1}+2a_2\partial_{a_2}+3a_3\partial_{a_3}+\ldots)R=(\mu-3i)R=\text{a constant multiple of }R,\]
which is the distinctive property of isobaric functions.

And, \emph{vice versâ}, if \(R\) is homogeneous and isobaric of weight \(w\) and degree \(i\), then
\[(3a_0\partial_{a_0}+4a_1\partial_{a_1}+5a_2\partial_{a_2}+\ldots)R=(w+3i)R=\mu R.\]

Thus homogeneous pure reciprocants are also isobaric and their characteristic is \(3i+w\). (This property is also true for mixed reciprocants, as we have previously shown.)

(2) Suppose that \(R\) is not homogeneous, but made up of the homogeneous parts
\[R_{\prime},\quad R_{\prime\prime},\quad R_{\prime\prime\prime}, \ldots.\]

Then, since
\[V(R_{\prime}+R_{\prime\prime}+R_{\prime\prime\prime}+\ldots)=0\]
is satisfied identically, it is obvious that
\[VR_{\prime}+VR_{\prime\prime}+VR_{\prime\prime\prime}+\ldots=0\]
must also be satisfied identically.

But since all the terms are of different degrees, the only way in which this can happen is by making \(VR_{\prime}\), \(VR_{\prime\prime}\), \(VR_{\prime\prime\prime}\), \(\ldots\) separately vanish. Now, \(R_{\prime}\), \(R_{\prime\prime}\), \(R_{\prime\prime\prime}\), \(\ldots\) are by hypothesis \emph{homogeneous} functions of \(a_0\), \(a_1\), \(a_2\), \(\ldots\), and it has just been shown that each of them is annihilated by \(V\), which has been shown to be a sufficient condition that any homogeneous function of \(a_0\), \(a_1\), \(a_2\), \(\ldots\) may be a pure reciprocant. Thus each part \(R_{\prime}\), \(R_{\prime\prime}\), \(R_{\prime\prime\prime}\), \(\ldots\) of \(R\) is a pure reciprocant.

\NFolio{S4}{357}Also, the condition
\[(3a_0\partial_{a_0}+4a_1\partial_{a_1}+5a_2\partial_{a_2}+\ldots)R=\mu R\]
shows that if \(i_1\), \(w_1\); \(i_2\), \(w_2\); \(i_3\), \(w_3\); \(\ldots\) are the deg. weights of \(R_{\prime}\), \(R_{\prime\prime}\), \(R_{\prime\prime\prime}\), \(\ldots\), we must have
\[3i_1+w_1=\mu,\quad 3i_2+w_2=\mu,\quad 3i_3+w_3=\mu, \ldots.\]

Thus non-homogeneous pure reciprocants are severable into parts each of which is a homogeneous and isobaric pure reciprocant, the characteristic of each part being equal to the same quantity \(\mu\), which is the characteristic of the whole.

I will now explain what information concerning the number of pure reciprocants of a given type is afforded by the equation \(VR=0\). Let
\[Aa_0^{\lambda_0}a_1^{\lambda_1}a_2^{\lambda_2}\ldots a_j^{\lambda_j}\]
be a term of a homogeneous isobaric function (with its full number of terms) of \(a_0\), \(a_1\), \(a_2\), \(\ldots\) \(a_j\), whose degree is \(i\), extent \(j\), and weight \(w\), and which we will call \(R\).

Then in the entire function there are as many terms as there are solutions in integers of the equations
\[\begin{aligned} \lambda_0+\lambda_1+\lambda_2+\lambda_3+\ldots+\lambda_j&=i,\\ \lambda_1+2\lambda_2+3\lambda_3+\ldots+j\lambda_j&=w. \end{aligned}\]

In other words, the number of terms in \(R\) is equal to the number of ways in which \(w\) can be made up of \(i\) or fewer parts, none greater than \(j\). This number will be denoted by
\[(w; i, j).\]

Since the function \(R\) is the sum of every possible term of the form
\[Aa_0^{\lambda_0}a_1^{\lambda_1}\ldots a_j^{\lambda_j},\]
each multiplied by an arbitrary constant, the number of these arbitrary constants is also
\[(w; i, j).\]

Now, suppose \(R\) to be a reciprocant; this imposes the condition
\[VR=0.\]

Consider the effect produced by the operation of any term of
\[V=4\left(\frac{a_0^2}{2}\right)\partial_{a_1}+5a_0a_1\partial_{a_2}+6\left(a_0a_2+\frac{a_1^2}{2}\right)\partial_{a_3}+\ldots,\]
say \(\left(a_0a_2+\frac{a_1^2}{2}\right)\partial_{a_3}\) (rejecting the numerical coefficient 6).

Operating on \(R\) with \(\partial_{a_3}\) decreases its weight by 3 and its degree by 1 unit. The subsequent multiplication by \(a_0a_2+\frac{a_1^2}{2}\), on the other hand, increases the weight by 2 and the degree by 2 units. Hence the total effect \NFolio{S4}{358}of \(\left(a_0a_2+\frac{a_1^2}{2}\right)\partial_{a_3}\) is to increase the degree by 1 and to diminish the weight by 1 unit. The same is evidently true for any other term of \(V\). Thus the total effect of \(V\) operating on the general homogeneous isobaric function \(R\) of weight \(w\), degree \(i\), extent \(j\), is to change it into another homogeneous isobaric function whose weight, degree and extent are respectively \(w-1\), \(i+1\), \(j\). Observe that the extent is not altered by the operation of \(V\).

It is easily seen that the coefficients of \(VR\) are linear functions of the coefficients of \(R\); for example, if
\[\begin{aligned} R&=Aa_0^2a_3+Ba_0a_1a_2+Ca_1^3,\\ VR&=a_0^3a_2(6A+2B)+a_0^2a_1^2(3A+5B+6C). \end{aligned}\]

Hence the condition \(VR=0\) gives us \((w-1; i+1, j)\) \emph{linear} equations between the \((w; i, j)\) coefficients of \(R\); so that, \emph{assuming that these equations of condition are all independent}, after they have been satisfied the number of arbitrary constants remaining in \(R\) (that is, the number of linearly independent reciprocants of the type \(w\); \(i\), \(j\)) is equal to
\[(w; i, j)-(w-1; i+1, j),\]
when this difference is positive; but when it is zero or negative there are no reciprocants of the given type.

If, however, any \(r\) of the \((w-1; i+1, j)\) equations of condition should not be independent of the rest, these equations would be equivalent to \((w-1; i+1, j)-r\) \emph{independent} conditions, and therefore the number of linearly independent reciprocants of the type \(w\); \(i\), \(j\) would be
\[(w; i, j)-(w-1; i+1, j)+r.\]

It is therefore certain that this number \emph{cannot be less} than
\[(w; i, j)-(w-1; i+1, j).\]

We shall assume provisionally that \(r=0\), or in other words that the above partition formula is exact, instead of merely giving an inferior limit. Though it would be unsafe to rely on its accuracy, no positive grounds for doubting its exactitude have been revealed by calculation.

Such attempts as I have hitherto made to demonstrate the theorem have proved infructuous, but it must be remembered that more than a quarter of a century elapsed between the promulgation of Cayley's analogous theorem and its final establishment by myself on a secure basis of demonstration.

\ShortRule
\NFolio{S4}{359}\Head{LECTURE X.}
I will commence this lecture with a proof of Capt. MacMahon's theorem that if \(R\) is any pure reciprocant and \(\mu\) its characteristic (that is, its weight added to three times its degree),
\[\left(V^m\frac{d^m}{dx^m}\right)R=1.2.3\ldots m\{\mu(\mu+2)(\mu+4)\ldots(\mu+2m-2)\}(y'')^mR,\]
where \(y''\) may be replaced by either \(2a_0\) or \(a\), according as the modified or unmodified system of letters is employed.

Instead of a pure reciprocant, let us consider any homogeneous isobaric function \(F\) of degree \(i\) and weight \(w\); and \(\bigl(\)for the sake of simplicity writing \(\partial_x\text{ for }\frac{d}{dx}\)\(\bigr)\) instead of the operator \(V^m\partial_x^m\) let us consider \(V^m\partial_x^n-\partial_x^nV^m\). We have identically
\[\begin{aligned} (V^m\partial_x^n-\partial_x^nV^m)F&=V^{m-1}(V\partial_x-\partial_xV)\partial_x^{n-1}F\\ &+V^{m-2}(V\partial_x-\partial_xV)V\partial_x^{n-1}F\\ &+V^{m-3}(V\partial_x-\partial_xV)V^2\partial_x^{n-1}F\\ &+\ldots\\ &+V(V\partial_x-\partial_xV)V^{m-2}\partial_x^{n-1}F\\ &+(V\partial_x-\partial_xV)V^{m-1}\partial_x^{n-1}F\\ &+\partial_x(V^m\partial_x^{n-1}-\partial_x^{n-1}V^m)F. \end{aligned}\]

Now, the operation of \((V\partial_x-\partial_xV)\) on any homogeneous isobaric function whose characteristic is \(\mu_1\) is equivalent, as we have seen in Lecture VII, to multiplication by \(\mu_1y''\); so that if the characteristics of
\[\partial_x^{n-1}F,\quad V\partial_x^{n-1}F,\quad V^2\partial_x^{n-1}F, \ldots V^{m-1}\partial_x^{n-1}F\]
are
\[\mu_1,\quad \mu_2,\quad \mu_3, \ldots \mu_m,\]
it follows that
\[\begin{aligned} (V^m\partial_x^n-\partial_x^nV^m)\Sic{346}&=(\mu_1+\mu_2+\mu_3+\ldots+\mu_m)y''V^{m-1}\partial_x^{n-1}F\\ &\quad+\partial_x(V^m\partial_x^{n-1}-\partial_x^{n-1}V^m)F. \end{aligned}\]
Observe that
\[V^{m-1}(V\partial_x-\partial_xV)\partial_x^{n-1}F=V^{m-1}\mu_1y''\partial_x^{n-1}F=\mu_1y''V^{m-1}\partial_x^{n-1}F,\]
where the transposition of the \(y''\) is permissible because \(V\) does not act on it; but if \(y''\) were preceded by \(\partial_x\) it could not be similarly transposed.

The numbers \(\mu_1\), \(\mu_2\), \(\mu_3\), \(\ldots\) form an arithmetical progression, for each operation of \(V\) increases the degree by unity and diminishes the weight by unity, so that
\[\mu_1=3i_1+w_1\text{ becomes }\mu_2=3(i_1+1)+(w_1-1)=\mu_1+2.\]
Similarly
\[\mu_3=\mu_1+4,\quad \mu_4=\mu_1+6, \ldots \mu_m=\mu_1+2m-2.\] \NFolio{S4}{360}The characteristic of \(F\) being
\[\mu=3i+w,\text{ that of }\partial_x^{n-1}F\text{ is }\mu_1=\mu+n-1;\]
for each operation of \(\partial_x\) leaves the degree unaltered, but adds an unit to the weight; hence
\[\mu_1+\mu_2+\mu_3+\ldots+\mu_m=m(\mu+m+n-2);\]
so that
\[(V^m\partial_x^n-\partial_x^nV^m)F=m(\mu+m+n-2)y''V^{m-1}\partial_x^{n-1}F+\partial_x(V^m\partial_x^{n-1}-\partial_x^{n-1}V^m)F.\tag{1}\]
When \(F=R\), a pure reciprocant, so that \(VR=0\), our formula becomes
\[V^m\partial_x^nR=m(\mu+m+n-2)y''V^{m-1}\partial_x^{n-1}R+\partial_xV^m\partial_x^{n-1}R.\tag{2}\]
Suppose that in (2) \(m>n\), then \(V^m\partial_x^nR=0\). This is obviously true when \(n=0\), and when \(n=1\). When \(n=2\) we find
\[\begin{aligned} V^m\partial_x^2R&=m(\mu+m)y''V^{m-1}\partial_xR+\partial_xV^m\partial_xR\\ &=0\text{ if }m>2. \end{aligned}\]
Similarly the case \(n=3\), \(m>3\) can be made to depend on \(n=2\), \(m>2\), and in general each case depends on the one immediately preceding it. Next let \(n=m\) in (2); then, remembering that \(V^m\partial_x^{m-1}R=0\), we have
\[V^m\partial_x^mR=m(\mu+2m-2)y''V^{m-1}\partial_x^{m-1}R,\]
from which MacMahon's theorem that
\[V^m\partial_x^mR=1.2.3\ldots m\{\mu(\mu+2)(\mu+4)\ldots(\mu+2m-2)\}(y'')^mR\]
is an immediate consequence.

Another special case of Formula (1) is worthy of notice, namely, that in which we take \(n=1\), when we obtain the simple formula
\[(V^m\partial_x-\partial_xV^m)F=m(\mu+m-1)y''V^{m-1}F.\tag{3}\]
If in this we write \(a_n\) in the place of \(F\), and (the modified system of letters being used) \(2a_0\) for \(y''\), \(\mu\) becomes \(3+n\), and we have
\[(V^m\partial_x-\partial_xV^m)a_n=2m(m+n+2)a_0V^{m-1}a_n,\]
or, as it may also be written,
\[\frac{V^m\partial_xa_n}{1.2.3\ldots m}=\frac{\partial_xV^ma_n}{1.2.3\ldots m}+\frac{2(m+n+2)a_0V^{m-1}a_n}{1.2.3\ldots(m-1)}.\tag{4}\]

Mr Hammond remarks that this last formula may be used to prove the theorem
\[\alpha_n=-t^{-n-3}(e^{-\frac{V}{t}})a_n,\]
which was given without proof in Lecture II. Assuming that
\[\alpha_n=-t^{-n-3}a_n+t^{-n-4}Va_n-t^{-n-5}\frac{V^2a_n}{1.2}+\ldots,\] \NFolio{S4}{361}we have to prove that the theorem is also true when \(n\) is increased by unity. Differentiating both sides of the assumed identity with respect to \(x\), we find
\[\begin{aligned} \partial_x\alpha_n&=\partial_x\left(-t^{-n-3}a_n+t^{-n-4}Va_n-t^{-n-5}\frac{V^2a_n}{1.2}+\ldots\right)\\ &=-t^{-n-3}\partial_xa_n+t^{-n-4}\{\partial_xVa_n+2(n+3)a_0a_n\}\\ &\quad-t^{-n-5}\left\{\frac{\partial_xV^2a_n}{1.2}+2(n+4)a_0Va_n\right\}\\ &\quad+\ldots; \end{aligned}\]
the general term being
\[(-)^{m+1}t^{-n-m-3}\left\{\frac{\partial_xV^ma_n}{1.2.3\ldots m}+\frac{2(m+n+2)a_0V^{m-1}a_n}{1.2.3\ldots(m-1)}\right\}\]
which, by means of (4), reduces to
\[(-)^{m+1}t^{-n-m-3}\frac{V^m\partial_xa_n}{1.2.3\ldots m}.\]
Hence
\[\partial_x\alpha_n=-t^{-n-3}\partial_xa_n+t^{-n-4}V\partial_xa_n-t^{-n-5}\frac{V^2\partial_xa_n}{1.2}+\ldots,\]
or, more concisely,
\[\partial_x\alpha_n=-t^{-n-3}(e^{-\frac{V}{t}})\partial_xa_n.\]
But
\[\partial_xa_n=(n+3)a_{n+1},\text{ and }\partial_x\alpha_n=t\partial_y\alpha_n=(n+3)t\alpha_{n+1},\]
and therefore
\[(n+3)t\alpha_{n+1}=-(n+3)t^{-n-3}(e^{-\frac{V}{t}})a_{n+1},\]
or
\[\alpha_{n+1}=-t^{-n-4}(e^{-\frac{V}{t}})a_{n+1}.\]
The theorem is easily seen to be true, for \(n=0\), 1, 2, and is thus proved to be true universally.

I will now return to the point at which I left off in my previous lecture. We saw that the exactitude of the formula
\[(w; i, j)-(w-1; i+1, j)\]
for the number of pure reciprocants of the type \(w\); \(i\), \(j\) could not be inferred with certainty unless we were able to prove that the \((w-1; i+1, j)\) linear equations between the coefficients of \(R\), found by equating \(VR\) to zero, were all of them independent. A similar difficulty presents itself in the proof of the corresponding formula \((w; i, j)-(w-1; i, j)\) in the invariantive theory; but in that case I succeeded in making out a proof of the independence of the equations of condition founded on the fact that \(\Omega^mO^mI\) is a numerical multiple of \(I\), where \(I\) is any invariant, and \(\Omega\), \(O\) are the well-known operators
\[\begin{aligned} &a_0\partial_{a_1}+2a_1\partial_{a_2}+3a_2\partial_{a_3}+\ldots+ja_{j-1}\partial_{a_j}\\ &a_j\partial_{a_{j-1}}+2a_{j-1}\partial_{a_{j-2}}+3a_{j-2}\partial_{a_{j-3}}+\ldots+ja_1\partial_{a_0}. \end{aligned}\] \NFolio{S4}{362}I have since discovered a second proof of the theorem for invariants which, though very interesting, is less simple than my first; but neither of these methods can be extended to the case of reciprocants.

It was suggested by Capt. MacMahon that the fact that \(V^m\partial_x^mR\) is a numerical multiple of \(a^mR\) ought to lead to a proof of the theorem for reciprocants similar to that obtained for invariants by my first method, alluded to above, but this I find is not the case; and indeed it is capable of being shown \emph{a priori} that it cannot lead to a proof. One great distinction between the two theories, which is fatal to the success of the proposed method, is well worthy of notice.

If
\[(w; i, j)-(w-1; i, j)=>0\]
(I shall sometimes call this positive), then
\[(w'; i, j)-(w'-1; i, j)=>0\]
for all values of \(w'\) less than \(w\); the condition that this difference, say \(\Delta(w; i, j)\) shall be positive being simply that \(ij-2w\) is positive (that is, \(ij-2w=>0\)). This is not the case with the difference
\[(w; i, j)-(w-1; i+1, j),\]
say \(E(w; i, j)\); it by no means follows that if this is positive for a given value of \(w\) (\(i\), \(j\) being kept constant), it will be so for any inferior value of \(w\).

We may illustrate geometrically the condition \(ij-2w=>0\), which holds when \(\Delta(w; i, j)\) is non-negative.

Let \((i, j)\) be co-ordinates of a point in a plane and draw the positive branch of the rectangular hyperbola
\[ij-2w=0.\]
Then, \(ij-2w<0\) for all points in the area \(YOXBA\) between the curve and its asymptotes; but for points on the curve \(AB\),
\[ij-2w=0,\]
and for all points of the infinite area on the side of \(AB\) remote from the origin,
\[ij-2w>0.\]
Thus, for all points which lie either on or beyond the curve \(AB\), \(\Delta(w; i, j)\) is non-negative, and for all points between the curve and the asymptotes \(\Delta(w; i, j)\) is non-positive.

\FigLine{\Fig{S4_362}{}}
We have here considered \(w\) as constant and \(i\), \(j\) as variable, but in the case where all three are variable we should have to consider the hyperbolic paraboloid
\[ij-2w=0,\]
of which the curve \(AB\) is a section, by the plane \(w=\text{const.}\); and the condition \NFolio{S4}{363}of \(\Delta(w; i, j)\) being non-negative or non-positive depends on the variable point \((i, j, w)\) lying in the one case on or beyond the surface, and in the other between the surface and the planes of reference.

The function of \(i\), \(j\), \(w\), whose positive or negative sign determines in like manner that of \(E(w; i, j)\), cannot be linear in \(w\). What its form is, or whether it is an Algebraical or Transcendental function, no one at present can say. Indeed, except for the light shed on the subject by the Algebraical Theory of Invariants, it would have been exceedingly difficult (as I know from vain efforts made by myself and others in Baltimore) to prove the much simpler theorem that \(\Delta(w; i, j)\) is positive (that is, non-negative) when \(ij-2w\) is so. It amounts to the assertion that the coefficient of \(a^ix^w\) in the expansion of
\[\frac{1-x}{(1-a)(1-ax)(1-ax^2)\ldots(1-ax^j)}\]
is always non-negative, provided that \(ij-2w\) is non-negative.

This is a theorem of great importance in the ordinary Theory of Invariants, and may be seen to be a consequence of the fact, which I have proved, that (using \([w; i, j]\) to denote a function of the type \(w\); \(i\), \(j\) having its full number of arbitrary coefficients) there are no linear connections between the coefficients of \(\Omega[w; i, j]\) when \(ij-2w=>0\); but no one, as far as I know, has ever found a \emph{direct} proof of it.

Viewing the connection between the two theories of Invariants and Reciprocants, I think it desirable to recapitulate with some improvements the proof, given in the \emph{Phil. Mag.} for March, 1878, of the theorem that the number of linearly independent invariants of the type \(w\); \(i\), \(j\) is exactly \(\Delta(w; i, j)\) when this quantity is positive, and exactly zero when it is 0 or negative.

As regards reciprocants, at present we can only say that the number of linearly independent ones of the type \(w\); \(i\), \(j\) is never less than \(E(w; i, j)\), leaving to some gifted member of the class to prove or disprove that the first is always exactly equal to the second. The \emph{exact} theorem to be proved in the theory of invariants is as follows:

If \(ij-2w=>0\), the number of linearly independent invariants of the type \(w\); \(i\), \(j\) is \(\Delta(w; i, j)\).

If \(ij-2w<0\), the number of such invariants is zero; that is, there are none. The proof is made to depend on the properties of
\[\Omega=a_0\partial_{a_1}+2a_1\partial_{a_2}+3a_2\partial_{a_3}+\ldots+ja_{j-1}\partial_{a_j}\]
and of
\[O=a_j\partial_{a_{j-1}}+2a_{j-1}\partial_{a_{j-2}}+3a_{j-2}\partial_{a_{j-3}}+\ldots+ja_1\partial_{a_0}.\]

If \(U\) be any homogeneous isobaric function of degree \(i\) and weight \(w\) in the letters \(a_0\), \(a_1\), \(a_2\), \(\ldots\) \(a_j\), it is easy to prove that
\[(\Omega O-O\Omega)U=(ij-2w)U,\] \NFolio{S4}{364}and consequently, if \(U\) is an invariant \(I\), so that \(\Omega I=0\),
\[\Omega OI=(ij-2w)I.\]

I call \(ij-2w\) the \emph{excess} and denote it by \(\eta\), and shall first show that if \(\eta\) is negative \(I=0\); that is, there exists no invariant with a negative excess. This will prove that when \(\Delta(w; i, j)\) is negative, that is, when
\[(w-1; i, j)>(w; i, j),\]
the number of independent functions of the coefficients of \([w; i, j]\) which appear in \(\Omega[w; i, j]\) is exactly equal to \((w; i, j)\), which is the number of the coefficients themselves. Clearly it cannot be greater; for, no matter what the number of linear functions of \(n\) quantities may be, only \(n\) at the utmost can be independent; there might be fewer, there cannot possibly be more. The complete theorem is that the number of independent coefficients in \(\Omega[w; i, j]\) is the \emph{subdominant} of two numbers: one the number of terms of the type \(w\); \(i\), \(j\), the other the number of terms of the type \(w-1\); \(i\), \(j\).

N.B. That one of two numbers which is not greater than the other is called the subdominant.

\ShortRule
\Head{LECTURE XI.}
We may write for the Annihilator of an Invariant
\[\Omega=a_0\dot{a}_1+2a_1\dot{a}_2+3a_2\dot{a}_3+\ldots+ja_{j-1}\dot{a}_j\]
and for its opposite
\[O=ja_1\dot{a}_0+(j-1)a_2\dot{a}_1+(j-2)a_3\dot{a}_2+\ldots+a_j\dot{a}_{j-1},\]
where the pointed letters \(\dot{a}_0\), \(\dot{a}_1\), \(\dot{a}_2\), \(\ldots\) \(\dot{a}_j\) stand for the partial differential operators
\[\partial_{a_0}, \partial_{a_1}, \partial_{a_2}, \ldots \partial_{a_j}.\]

Suppose \(\Omega\) and \(O\) to operate on any function \(U(a_0,\penalty300  a_1,\penalty300  a_2,\penalty300  \ldots a_j)\); then
\[\Omega OU=(\Omega.O+\Omega\ast O)U\]
and
\[O\Omega U=(O.\Omega+O\ast\Omega)U,\]
where the full stop between \(O\) and \(\Omega\) signifies multiplication, and the asterisk operation on the unpointed letters only. Thus,
\[\Omega.O=O.\Omega,\]
and, consequently,
\[(\Omega O-O\Omega)U=(\Omega\ast O-O\ast\Omega)U.\]

Now,
\[\Omega\ast OU=\{1.ja_0\dot{a}_0+2(j-1)a_1\dot{a}_1+3(j-2)a_2\dot{a}_2+\ldots+j.1a_{j-1}\dot{a}_{j-1}\}U,\]
and
\[O\ast\Omega U=\{1.ja_1\dot{a}_1+2(j-1)a_2\dot{a}_2+\ldots+(j-1)2a_{j-1}\dot{a}_{j-1}+j.1a_j\dot{a}_j\}U,\] \NFolio{S4}{365}whence we readily obtain
\[\begin{aligned} (\Omega O-O\Omega)U&=j(a_0\dot{a}_0+a_1\dot{a}_1+a_2\dot{a}_2+\ldots+a_j\dot{a}_j)U\\ &\quad-2(a_1\dot{a}_1+2a_2\dot{a}_2+3a_3\dot{a}_3+\ldots+ja_j\dot{a}_j)U. \end{aligned}\]

Introducing the conditions of homogeneity and isobarism, namely,
\[(a_0\dot{a}_0+a_1\dot{a}_1+a_2\dot{a}_2+\ldots+a_j\dot{a}_j)U=iU\]
and
\[(a_1\dot{a}_1+2a_2\dot{a}_2+3a_3\dot{a}_3+\ldots+ja_j\dot{a}_j)U=wU,\]
where \(i\) and \(w\) denote the degree and weight of \(U\), supposed now to be a rational integral homogeneous and isobaric function (or, to avoid a tedious periphrasis, say a \emph{gradient}), we see that if the complete type of the gradient \(U\) is \(w\); \(i\), \(j\),
\[(\Omega O-O\Omega)U=(ij-2w)U=\eta U,\]
where \(\eta\) is the excess.

Since the operation of \(O\) increases the weight of the operand by unity, but does not alter either its degree or its extent, it is clear that the type of \(O^\theta U\) is \(w+\theta\); \(i\), \(j\). The excess of \(O^\theta U\) is therefore
\[ij-2(w+\theta)=\eta-2\theta,\]
and the theorem just proved shows that
\[(\Omega O-O\Omega)O^\theta U=(\eta-2\theta)O^\theta U.\]

From this we pass on to prove that \(\Omega O^q-O^q\Omega\), acting on any gradient as its objective, is equivalent to \(q(\eta-q+1)O^{q-1}\); that is, when \(q\) is any positive integer, we shall show that
\[(\Omega O^q-O^q\Omega)U=q(\eta-q+1)O^{q-1}U.\]

The subsequent consideration of a special case of this formula, in which \(U\) is replaced by any invariant \(I\), will enable us to prove that there can be no invariants for which the excess \(ij-2w\) is negative. Let
\[O^{q-\theta}\Omega O^\theta U=P_\theta U;\]
then
\[O^{q-\theta-1}\Omega O^{\theta+1}U=P_{\theta+1}U,\]
and therefore
\[(P_{\theta+1}-P_\theta)U=O^{q-\theta-1}(\Omega O-O\Omega)O^\theta U.\]

Substituting in this for
\[(\Omega O-O\Omega)O^\theta U\text{ its value }(\eta-2\theta)O^\theta U,\]
we have
\[(P_{\theta+1}-P_\theta)U=(\eta-2\theta)O^{q-1}U.\]

Hence
\[\begin{aligned} (P_q-P_0)U&=\{(P_1-P_0)+(P_2-P_1)+(P_3-P_2)+\ldots+(P_q-P_{q-1})\}U\\ &=\{\eta+(\eta-2)+(\eta-4)+\ldots+(\eta-2q+2)\}O^{q-1}U\\ &=q(\eta-q+1)O^{q-1}U. \end{aligned}\]

But since \(P_q=\Omega O^q\) and \(P_0=O^q\Omega\), this result may be written
\[(\Omega O^q-O^q\Omega)U=q(\eta-q+1)O^{q-1}U.\]

\NFolio{S4}{366}If now \(U=I\), an invariant, we have \(\Omega U=0\), and our formula becomes
\[\Omega O^qI=q(\eta-q+1)O^{q-1}I.\]

Writing in succession \(q=m\), \(m-1\), \(\ldots\) 1, we obtain
\[\begin{aligned} m(\eta-m+1)O^{m-1}I&=\Omega O^mI\\ (m-1)(\eta-m+2)O^{m-2}\Sic{347}&=\Omega O^{m-1}I\\ (m-2)(\eta-m+3)O^{m-3}I&=\Omega O^{m-2}I\\ \hdotsfor{2}\\ 1.\eta I&=\Omega OI. \end{aligned}\]

By assigning to \(m\) a sufficiently large value we are able to make \(O^mI\) vanish as well as \(\Omega I\); for, the type of \(I\) being \(w\); \(i\), \(j\), that of \(O^mI\) is \(w+m\); \(i\), \(j\). But it is evident that no \emph{gradient} can have a greater weight than \(ij\), the product of its degree and extent, for each term is a product of \(i\) letters none of them having a weight greater than \(j\). If, then, we suppose that \(m=ij-w+1\), the weight of \(O^mI\) is
\[w+m=ij+1.\]

Therefore
\[O^mI=0.\]

Again,
\[\eta-m+1=ij-2w-(ij-w+1)+1=-w.\]

If, then, \(\eta\) is negative, every term in the series
\[m(\eta-m+1),\quad (m-1)(\eta-m+2), \ldots 2(\eta-1),\quad 1.\eta\]
is negative and can never vanish. Hence we have successively
\[O^{m-1}I=0,\quad O^{m-2}I=0, \ldots I=0;\]
that is, when \(ij-2w<0\) no invariant of the type \(w\); \(i\), \(j\) exists.

Observe that the elenchus of the demonstration consists in the fact that the successive numerical factors \(\eta-m+1\), \(\eta-m+2\), \(\eta-m+3\), \(\ldots\) \(\eta\) are all non-zero on account of \(\eta\) being negative; but if \(\eta\) were positive we should eventually come to a factor \(\eta-\mu\) which would be zero, and we could not conclude from \((\mu+1)(\eta-\mu)O^\mu I\) being zero that \(O^\mu I=0\). Since \(\eta-(m-1)\) passes from \(\eta-(ij-w)\) to \(\eta\), that is, from \(-w\) to \(\eta\), it passes through zero when \(\eta\) is positive.

The second part of Cayley's completed theorem remains to be proved, namely, that when \(ij-2w=>0\), the number of linearly independent invariants of the type \(w\); \(i\), \(j\) is precisely equal to \(\Delta(w; i, j)\); that is, to
\[(w; i, j)-(w-1; i, j).\]
I show this by proving that if \(D(w; i, j)\) is the number in question, keeping \(i\) and \(j\) constant and taking \(w<=\frac{ij}{2}\),
\[D(w; i, j)+D(w-1; i, j)+D(w-2; i, j)+\ldots+D(0; i, j)\]
cannot be greater than
\[\Delta(w; i, j)+\Delta(w-1; i, j)+\Delta(w-2; i, j)+\ldots+\Delta(0; i, j),\] \NFolio{S4}{367}and consequently, since we know that no single \(D(w; i, j)\) can possibly be less than the corresponding \(\Delta(w; i, j)\), it follows that
\[\begin{aligned} &D(w; i, j)+D(w-1; i, j)+D(w-2; i, j)+\ldots+D(0; i, j)\\ &=\Delta(w; i, j)+\Delta(w-1; i, j)+\Delta(w-2; i, j)+\ldots+\Delta(0; i, j); \end{aligned}\]
and, furthermore, that each
\[D(w; i, j)=\Delta(w; i, j).\]
For if any \(D\) were greater than its corresponding \(\Delta\), some other \(D\) would have to be less, which is impossible.

This principle of reasoning may be illustrated by imagining a row of ballot-boxes and supposing it to be ascertained that no single box contains fewer white balls than black ones. If, then, there are not more white than black balls altogether, the total number of whites must be the same as that of the blacks. And since there are just as many whites as blacks distributed among the ballot-boxes, the number of white and black balls must be the same in each box; for otherwise some box must contain fewer whites than blacks, which is contrary to the hypothesis.

Observe that the sum of these \(\Delta\)'s is \((w; i, j)\); for
\[\begin{aligned} &(w; i, j)-(w-1; i, j)+(w-1; i, j)-(w-2; i, j)+\ldots+(0; i, j)-(-1; i, j)\\ &\quad=(w; i, j)-(-1; i, j) \end{aligned}\]
and
\[(-1; i, j)=0,\]
since there is no way of composing \(-1\) with parts 0, 1, 2, \(\ldots\) \(j\). Hence what I have to show is that
\[D(w; i, j)+D(w-1; i, j)+\ldots+D(1; i, j)+D(0; i, j)=(w; i, j).\]

I want preliminarily to express \(\Omega^qO^qI\) as a multiple of \(I\)\Fn{The result of operating on \(I\) with \(O\) and \(\Omega\) each \(q\) times, the two operations following each other according to any law of distribution whatever, will always be a numerical multiple of \(I\); but the value of this multiple will differ for different laws of distribution.}.

This can be done by a formula previously demonstrated, namely,
\[\Omega O^qI=q(\eta-q+1)O^{q-1}I,\]
which gives
\[\Omega^2O^qI=q(\eta-q+1)\Omega O^{q-1}I=q(\eta-q+1)(q-1)(\eta-q+2)O^{q-2}I;\]
similarly
\[\Omega^3O^qI=q(\eta-q+1)(q-1)(\eta-q+2)(q-2)(\eta-q+3)O^{q-3}I;\]
and finally, changing the order of the numerical factors,
\[\Omega^qO^qI=1.2.3\ldots q\{\eta(\eta-1)(\eta-2)\ldots(\eta-q+1)\}I.\]
This shows that \(\Omega^qO^qI\) and \emph{à fortiori} \(O^qI\) can never vanish unless \(\eta-q+1\) becomes negative.

\NFolio{S4}{368}Suppose now that \(I^q\Sic{348}\) means an invariant of the type \(w-q\); \(i\), \(j\); its excess is \(ij-2(w-q)\), and consequently \(O^qI_q\) cannot vanish unless
\[ij-2(w-q)-q+1\]
becomes negative, which is impossible. For
\[ij-2(w-q)-q+1=ij-2w+q+1,\]
and \(ij-2w=>0\) by hypothesis.

By taking \(O^qI_q\) as an \emph{image}, so to say, of \(I_q\) we shall be able to obtain a limit to the number of \(I_q\)'s by obtaining a limit to the number of their images. In fact, taking the \emph{image} \(O^qI_q\) of each of the \(D(w-q; i, j)\) linearly independent invariants of the type \(w-q\); \(i\), \(j\) (this is what is meant by the \(I_q\)'s) and giving \(q\) all possible values from 0 to \(w\) inclusive, the total number of these images is obviously
\[D(w; i, j)+D(w-1; i, j)+\ldots+D(0; i, j).\]
Each of them will be a gradient of the weight \(w-q+q\) (that is, of weight \(w\)), and will consist of terms of weight \(w\), degree \(i\), and extent \(j\). The total number of such terms will be the number of ways of making up \(w\) with \(i\) of the numbers 0, 1, 2, 3, \(\ldots\) \(j\), or with the usual notation \((w; i, j)\). If, then, it can be shown that none of these forms are linearly connected, then, inasmuch as they are all functions of the same \((w; i, j)\) arguments, it will follow that their total number cannot exceed \((w; i, j)\). That is, we shall have shown that
\[D(w; i, j)+D(w-1; i, j)+D(w-2; i, j)+\ldots+D(0; i, j)\]
cannot exceed
\[\Delta(w; i, j)+\Delta(w-1; i, j)+\Delta(w-2; i, j)+\ldots+\Delta(0; i, j),\]
and by the ballot-box principle, as already stated (inasmuch as no \(D\) is less than its corresponding \(\Delta\)), it will follow that each \(D\) is the same as the corresponding \(\Delta\), and the theorem to be proved is established.

The proof of this independence is easy. For (1) suppose that there is any linear relation between the forms
\[O^qI_q, O^qI_q', O^qI_q'', \ldots,\]
for each of which the value of \(q\) is the same. Denoting these forms by
\[P_q, P_q', P_q'',\]
let the relation in question be
\[\lambda P_q+\lambda'P_q'+\lambda''P_q''+\ldots=0.\]

Then
\[\lambda\Omega^qP_q+\lambda'\Omega^qP_q'+\lambda''\Omega^qP_q''+\ldots=0.\]

But each argument \(\Omega^qP_q\) is of the form \(\Omega^qO^qI_q\), and since this is equal \NFolio{S4}{369}to \(I_q\) multiplied by a number which does not vanish\Fn{In fact, remembering that the excess of the type \(w-q\); \(i\), \(j\) is \(ij-2(w-q)=\eta+2q\), we find \[\Omega^qO^qI_q=1.2.3\ldots q\{(\eta+2q)(\eta+2q-1)\ldots(\eta+q+1)\}I_q,\] in which both \(\eta\) and \(q\) are \emph{positive} integers.}, we have a linear relation between \(I_q\), \(I_q'\), \(I_q''\), \(\ldots\), namely
\[\lambda I_q+\lambda'I_q'+\lambda''I_q''+\ldots=0;\]
that is, the \(I_q\)'s would not be linearly independent, contrary to hypothesis. Thus the \emph{images} \((O^qI_q, O^qI_q', O^qI_q''\ldots)\) belonging to invariants of the same type \(w-q\); \(i\), \(j\) cannot be linearly connected.

(2) I say that the images of invariants of different types cannot be linearly connected. For let \(q\), \(q'\), \(q''\), \(\ldots\) arranged in descending order of magnitude, be the different values of \(q\) in the images supposed to be linearly related. The result of operating with \(\Omega^q\) on any image of the form \(O^{q'}I_{q'}\) is to bring it to the form \(\Omega^{q-q'}\Omega^{q'}O^{q'}I_{q'}\), which is a multiple of \(\Omega^{q-q'}I_{q'}\), and therefore vanishes. But \(\Omega^q\), acting on any of the images \(O^qI_q\), \(O^qI_q'\), \(\ldots\), will, as we have seen, bring back the multiple of \(I_q\); thus the operation of \(\Omega^q\) on the supposed relation will give a linear equation connecting \(I_q\), \(I_q'\), \(I_q''\), \(\ldots\), and for the same reason as before this is impossible. Hence there can be no linear relation whatever between the images of the invariants whose types extend from \(w\); \(i\), \(j\) to 0; \(i\), \(j\), and the number of these images will accordingly be not greater than \((w; i, j)\), as was to be proved.

It is well worthy of notice that \(D(w; i, j)\) may be zero, but obviously cannot be negative, as it denotes a number of things which may have any value from zero upwards. Hence follows a remarkable theorem in the pure theory of partitions which it would be extremely difficult to prove from first principles, namely, that the difference between the two partition numbers
\[(w; i, j)-(w-1; i, j)\]
can never be negative when \(ij-2w=>0\). It may be zero, but cannot be less than zero. This explains what I said about the hyperbolic paraboloid \(ij-2w=0\), where \(i\), \(j\), \(w\) are treated as co-ordinates of a point in space. We might call the value of \((w; i, j)-(w-1; i, j)\) the density of any point \(i\), \(j\), \(w\), and the theorem may then be expressed by saying that at points within or upon the hyperbolic paraboloid the density can never be negative; for points outside this surface it can never be positive.

As regards the analogous formula in the Theory of Reciprocants
\[(w; i, j)-(w-1; i+1, j),\]
we do not know that any algebraical surface can be constructed which will enable us to discriminate between the cases in which this difference, say \(E(w; i, j)\), is positive or negative. Should such a surface exist, its equation must contain \(w\) in a higher degree than the first. Supposing that the above \NFolio{S4}{370}formula represents the actual number of reciprocants, it will follow (and this is confirmed by experience) that there can be no reciprocants to a type of negative excess. For
\[\begin{aligned} &(w; i, j)-(w-1; i+1, j)\\ &=(w; i, j)-(w-1; i, j)-[(w-1; i+1, j)-(w-1; i, j)]\\ &=(w; i, j)-(w-1; i, j)-(w-i-2; i+1, j-1). \end{aligned}\]

But if \(ij-2w\) is negative, \((w; i, j)-(w-1; i, j)\) is zero or negative. Hence \((w; i, j)-(w-1; i+1, j)\) is non-positive.

For \emph{satisfied} invariants (those ordinarily so called) \(w=\frac{ij}{2}\), and the formula for their number becomes \(\left(\frac{ij}{2}; i, j\right)-\left(\frac{ij}{2}-1; i, j\right)\).

As these form a well-defined class apart, it would have seemed very natural to begin with them in endeavouring to establish the theorem, reserving the theory of unsatisfied invariants (sources of covariants) for future consideration. But to all appearance it would have been very difficult, if not impossible, to have succeeded in dealing with them alone.

This is another example of the law in Heuristic that the whole is easier of deglutition than its part.

\ShortRule
\Head{LECTURE XII.}
Before proceeding further with the development of the pure analytical theory of reciprocants, it may be useful to point out some instances of its relations and applications to geometrical questions.

Using \(y_1\), \(y_2\), \(y_3\), \(\ldots\) \(y_n\) to denote the successive derivatives of \(y\) with respect to \(x\)\Fn{In future \(y_1\), \(y_2\), \(y_3\), \(\ldots\) \(y_n\) will always have this meaning, the derivatives of \(x\) with respect to \(y\) will be denoted by \(x_1\), \(x_2\), \(x_3\), \(\ldots\), and whenever the letters \(t\), \(a\), \(b\), \(c\), \(\ldots\) are used they will stand for \(y_1\), \(\frac{y_2}{1.2}\), \(\frac{y_3}{1.2.3}\), \(\frac{y_4}{1.2.3.4}\), \(\ldots\) respectively.}, let the complete primitive of the differential equation
\[F(x, y, y_1, y_2, \ldots y_n)=0\]
be
\[\phi(x, y, \lambda, \mu, \nu, \ldots)=0.\]

We can in general so determine the \(n\) constants \(\lambda\), \(\mu\), \(\nu\), \(\ldots\) that the curve \(\phi\) may pass through \(n\) given points, and if we take these to be consecutive points on the curve
\[\Phi(x, y)=0,\]
\(\phi\) and \(\Phi\) will have a contact of the \((n-1)\)th order at a given point of \(\Phi\). In order that the curves may have a contact of the \(n\)th order at a point \NFolio{S4}{371}whose abscissa is \(x\), the ordinates of \(\Phi\) and \(\phi\) at that point and their 1st, 2nd, \(\ldots\) \(n\)th derivatives with respect to \(x\) must be the same for both curves. But at every point of \(\phi\) its differential equation
\[F(x, y, y_1, y_2, \ldots y_n)=0\]
has to be satisfied, and therefore the \(x\), \(y\), \(y_1\), \(y_2\), \(\ldots\) \(y_n\) of any point on \(\Phi\), at which contact of the \(n\)th order with \(\phi\) is possible, must also satisfy the same equation.

Now, suppose that for \(x\) and \(y\) we substitute given functions of them, \(X\) and \(Y\); the curves \(\phi\) and \(\Phi\) become
\[\phi(X, Y, \lambda, \mu, \nu, \ldots)=0\text{ and }\Phi(X, Y)=0.\]
Contact of the \(n\)th order with the transformed \(\phi\) will therefore be possible at any point of the transformed \(\Phi\) for which
\[F(X, Y, Y_1, Y_2, \ldots Y_n)=0,\]
where \(Y_1\), \(Y_2\), \(Y_3\), \(\ldots\) \(Y_n\) are the derivatives of \(Y\) with respect to \(X\).

But, unless the function \(F\) and the substitutions \(X=f_1(x, y)\), \(Y=f_2(x, y)\) are so related that the transformed differential equation
\[F(X, Y, Y_1, Y_2, \ldots Y_n)=0\]
is identical with the untransformed one, the property marked by the contact of the transformed curves will not be identical with that marked by the contact of the untransformed ones.

For example, let \(F=y_2\); then the relation between \(\phi\equiv y+\lambda x+\mu=0\) (the complete primitive of \(y_2=0\)) and an arbitrary curve \(\Phi\) is that the constants \(\lambda\) and \(\mu\) may be so chosen that the line \(y+\lambda x+\mu=0\) may have a contact of the second order at any point of \(\Phi\) for which \(y_2=0\); and the property marked is an inflexion on \(\Phi\). But if we make the substitution \(X=x^2\), \(Y=y^2\), so that the differential equation \(y_2=0\) is transformed into \(\left(\frac{d}{dx^2}\right)^2y^2=0\) and its complete primitive into \(y^2+\lambda x^2+\mu=0\), it will still be possible so to choose \(\lambda\) and \(\mu\) that \(y^2+\lambda x^2+\mu=0\) may have a contact of the second order at any point of an arbitrary curve for which \(\left(\frac{d}{dx^2}\right)^2y^2=0\), but the property marked, instead of being an inflexion, will be a \emph{contact of the second order with a conic having a pair of conjugate diameters coincident with the co-ordinate axes.}

The property remains unaltered when the co-ordinate axes are interchanged, and therefore the differential equation \(\left(\frac{d}{dx^2}\right)^2y^2=0\) will be identical with \(\left(\frac{d}{dy^2}\right)^2x^2=0\), in which the variables \(x\) and \(y\) have changed places. The \NFolio{S4}{372}identity of the two differential equations is easily verified, for
\[\begin{aligned} \left(\frac{d}{dx^2}\right)^2y^2&=\frac{1}{2x}.\frac{d}{dx}\left(\frac{y}{x}.\frac{dy}{dx}\right)=\frac{1}{2x}.\left\{\frac{y}{x}.\frac{d^2y}{dx^2}+\frac{1}{x}\left(\frac{dy}{dx}\right)^2-\frac{y}{x^2}.\frac{dy}{dx}\right\}\\ &=\frac{1}{2x^3}(xyy_2+xy_1^2-yy_1); \end{aligned}\]
so that the differential equation may be written
\[xyy_2+xy_1^2-yy_1=0.\]

Interchanging \(x\) and \(y\) in this, we have
\[yxx_2+yx_1^2-xx_1=0,\]
in which, if we write \(x_1=\frac{dx}{dy}=\frac{1}{y_1}\), and \(x_2=\frac{d^2x}{dy^2}=-\frac{y_2}{y_1^3}\), it follows immediately that
\[yxx_2+yx_1^2-xx_1=-\frac{1}{y_1^3}(xyy_2+xy_1^2-yy_1),\]
and the identity in question is established.

Such a form as the above, which merely acquires an extraneous factor when the variables are interchanged, might be called a reciprocant, if it were not convenient to restrict the use of the word to forms in which the variables \(x\) and \(y\) do not appear explicitly. With this limitation, the geometrical property indicated by the evanescence of a reciprocant will be independent of the position of the origin, but not in general independent of the directions of the co-ordinate axes. Thus, we may prove that the equation
\[2y_1y_3-3y_2^2=0\]
indicates the possibility of 4-point contact with a hyperbola whose asymptotes are \emph{parallel to the co-ordinate axes.} To do this it is sufficient to show that its complete primitive is the equation to such a hyperbola.

Writing the equation in the form
\[\frac{y_3}{y_2}=\frac{3}{2}.\frac{y_2}{y_1},\]
we see that its first integral is
\[\log y_2=\frac{3}{2}\log y_1+\text{const.};\]
or, when prepared for a second integration,
\[-\frac{1}{2}.y_1^{-\frac{3}{2}}y_2=\lambda.\]

Hence
\[\begin{aligned} y_1^{-\frac{1}{2}}&=\lambda x+\mu,\\ y_1&=(\lambda x+\mu)^{-2}, \end{aligned}\]
and finally we obtain the complete primitive
\[\lambda(\nu-y)=(\lambda x+\mu)^{-1},\]
which proves the proposition.

\NFolio{S4}{373}With the notation previously explained, in which \(y_1=t\), \(y_2=2a\), \(y_3=6b\), the differential equation is \(bt-a^2=0\). We have therefore proved that at all points of a general curve for which the Schwarzian \((bt-a^2)\) vanishes, 4-point contact with a hyperbola whose asymptotes are parallel to the co-ordinate axes is possible.

We now consider the important case in which the conditioning differential equation remains unchanged when the axes are orthogonally transformed, and is therefore found by equating to zero an orthogonal reciprocant. The simplest example of this class of equations is that which marks the points of maximum or minimum curvature on a curve. Since these points are points of 4-point contact with a circle, the conditioning differential equation will be that of the circle
\[(x+\lambda)^2+(y+\mu)^2+\nu=0.\]

Differentiating this three times in succession, we have
\[\begin{aligned} x+\lambda+(y+\mu)t&=0,\\ 1+t^2+2a(y+\mu)&=0,\\ at+b(y+\mu)&=0. \end{aligned}\]

Eliminating \(\mu\) from the last two of these equations, \(y\) will disappear at the same time, and the condition for points of maximum or minimum curvature is found to be
\[2a^2t-b(1+t^2)=0.\]

In Salmon's \emph{Higher Plane Curves} (2nd edition, p. 357) the “aberrancy of curvature” is given by the formula
\[\tan\delta=y_1-\frac{(1+y_1^2)y_3}{3y_2^2}=t-\frac{(1+t^2)b}{2a^2}.\]

The above differential equation is therefore equivalent to \(\delta=0\).

If we differentiate the radius of curvature \(\rho=\frac{(1+y_1^2)^{\frac{3}{2}}}{y_2}=\frac{(1+t^2)^{\frac{3}{2}}}{2a}\), we find
\[\frac{d\rho}{dx}=\frac{6a^2t(1+t^2)^{\frac{1}{2}}-3b(1+t^2)^{\frac{3}{2}}}{2a^2}=3(1+t^2)^{\frac{1}{2}}\tan\delta=3\tan\delta.\frac{ds}{dx}.\]

Hence it follows that
\[\tan\delta=\frac{1}{3}.\frac{d\rho}{ds}.\]

The conditioning equation for points at which \(\frac{d\rho}{ds}\) or \(\tan\delta\) is a maximum or minimum is \(\frac{d^2\rho}{ds^2}=0\); or the same condition may be expressed by
\[\frac{d\tan\delta}{dx}=0.\]

Now
\[\frac{d\tan\delta}{dx}=\frac{d}{dx}\left\{t-\frac{b(1+t^2)}{2a^2}\right\}=2a-\frac{2c(1+t^2)}{a^2}-\frac{2abt}{a^2}+\frac{3b^2(1+t^2)}{a^3}\] \NFolio{S4}{374}is an orthogonal reciprocant, for it can be expressed in terms of legitimate combinations of \(1+t^2\), which is an orthogonal reciprocant of even character, with the three orthogonal reciprocants of odd character,
\[a,\quad b(1+t^2)-2a^2t,\quad c(1+t^2)-5abt+5a^3.\]

In fact, the above expression for \(\frac{d\tan\delta}{dx}\), when multiplied by \(a^3\) to clear of fractions, becomes
\[\begin{aligned} &2a^4-2a^2bt+3b^2(1+t^2)-2ac(1+t^2)\\ &\quad=\frac{3}{1+t^2}\{b(1+t^2)-2a^2t\}^2+\frac{12a^4}{1+t^2}-2a\{c(1+t^2)-5abt+5a^3\}, \end{aligned}\]
where the right-hand side is a linear function of orthogonal reciprocants of the same (even) character, so that the combination is legitimate.

Quantities such as \(\rho\), \(\frac{d\rho}{ds}\), \(\frac{d^2\rho}{ds^2}\), \(\ldots\), or \(\rho\), \(\frac{d\rho}{d\phi}\), \(\frac{d^2\rho}{d\phi^2}\), \(\ldots\), where \(d\phi\) is the angle subtended by the arc \(ds\) at the centre of curvature, have values independent of the particular position of the co-ordinate axes (supposed rectangular), and consequently these values, expressed in terms of \(t\), \(a\), \(b\), \(c\), \(\ldots\) will be absolute orthogonal reciprocants. A differential equation expressing the condition that any one of these quantities vanishes, or that any one of them has a maximum or minimum value, will also be independent of the position of the rectangular axes, and must therefore be expressible in the form of an orthogonal reciprocant equated to zero.

Mr Hammond remarks that, since the radii of curvature at corresponding points of a curve and its evolute are \(\rho\) and \(\frac{d\rho}{d\phi}\), the radius of curvature of its \(n\)th evolute is \(\frac{d^n\rho}{d\phi^n}\). The radius of curvature of the \(n\)th evolute of any \(n\)th involute of a circle is constant, and, consequently, the differential equation of an \(n\)th involute to a circle is
\[\frac{d^{n+1}\rho}{d\phi^{n+1}}=0.\]

Writing this in the form
\[\left(\frac{1+t^2}{a}.\frac{d}{dx}\right)^{n+1}.\frac{(1+t^2)^{\frac{3}{2}}}{a}=0,\]
to which it is easily reduced, since
\[\frac{d}{d\phi}=\rho.\frac{d}{ds}=\frac{\rho}{(1+t^2)^{\frac{1}{2}}}.\frac{d}{dx}=\frac{(1+t^2)}{2a}.\frac{d}{dx},\]
we see by what precedes that the left-hand member of the differential equation is an orthogonal reciprocant.

As an example of the class of singularities which next presents itself for consideration, let us find the differential condition which holds at points of \NFolio{S4}{375}contact of the fourth order with a common parabola. This condition is expressible by the differential equation whose complete primitive is
\[(y+\kappa x)^2+2\lambda x+2\mu y+\nu=0.\]

Differentiating three times in succession, we obtain
\[\begin{aligned} (y+\kappa x)(t+\kappa)+\lambda+\mu t&=0,\\ 2a(y+\kappa x+\mu)+(t+\kappa)^2&=0,\\ b(y+\kappa x+\mu)+a(t+\kappa)&=0. \end{aligned}\]

The arbitrary constants \(\nu\) and \(\lambda\) do not appear in the last two of these equations, from which, if we eliminate \(\mu\), the variables \(x\) and \(y\) disappear at the same time, and we find
\[2a^2-b(t+\kappa)=0.\]

A final differentiation and elimination give
\[\begin{aligned} 10ab-4c(t+\kappa)&=0,\\ 4ac-5b^2&=0. \end{aligned}\]

Points of 5-point contact with a parabola are therefore indicated by the evanescence of the pure reciprocant \(4ac-5b^2\). And in general the differential equation \(R=0\), where \(R\) is any pure reciprocant, indicates a property of a curve which may be called a descriptive singularity, since it is totally unaffected by the arbitrary choice of any two lines on the plane for the axes of co-ordinates. For it was proved in Lecture IX of the present course that if \(i\) be the degree and \(\mu\) the characteristic of \(R\), the substitution of \(ly+mx+n\) for \(x\) and \(l'y+m'x+n'\) for \(y\) changes \(R\) into \((l'm-lm')^i(lt+m)^{-\mu}R\), so that the differential equation \(R=0\) and the geometrical property corresponding to it are left unchanged by the substitution.

Six-point contact with a cubical parabola is another example of a descriptive singularity. Its defining differential equation may be written in any of the following forms:
\[\begin{aligned} 45y_2^3y_5^2-450y_2^2y_3y_4y_5+192y_2^2y_4^3+400y_2y_3^3y_5+165y_2y_3^2y_4^2-400y_3^4y_4&=0,\\ 125a^3d^2-750a^2bcd+256a^2c^3+500ab^3d+165ab^2c^2-300b^4c&=0,\\ 5(9y_2^2y_5-45y_2y_3y_4+40y_3^3)^2+64(3y_2y_4-5y_3^2)^3&=0,\\ 125(a^2d-3abc+2b^3)^2+4(4ac-5b^2)^3&=0; \end{aligned}\]
or, if we make \(a^2d-3abc+2b^3=A\) and \(ac-\frac{5}{4}b^2=M\), the equation may be put in the form
\[\left(\frac{A}{16}\right)^2+\left(\frac{M}{5}\right)^3=0.\]

In the theory of Binary Forms, when the numerical parameter \(\kappa\) in
\[(a^2d-3abc+2b^3)^2+\kappa(ac-b^2)^3\] \NFolio{S4}{376}is so chosen that the highest powers of \(b\) cancel each other, the form divides by \(a^2\) and gives the Discriminant of the Cubic
\[a^2d^2-6abcd+4b^3d+4ac^3-3b^2c^2.\]

In the parallel theory of Reciprocants the form
\[125A^2+256M^3\]
is divisible by \(a\) (instead of by \(a^2\)), giving
\[125a^3d^2-750a^2bcd+500ab^3d+256a^2c^3+165ab^2c^2-300b^4c,\]
which may be called the Quasi-Discriminant.

A complete discussion of the differential equation
\[A^2+\kappa M^3=0\]
is reserved for the next ensuing lecture, in the course of which it will appear that the Quasi-Discriminant equated to zero is the differential equation of the cubical parabola.

\ShortRule
\Head{LECTURE XIII.}
We may integrate the general homogeneous equation in reciprocants extending to \(d\), inclusive, as follows:

Calling
\[ac-\frac{5}{4}b^2=M\text{ and }a^2d-3abc+2b^3=A,\]
the equation in question will be of the form
\[A^2+\kappa M^3=0.\]

But if we write
\[\beta=\Lambda\alpha^\lambda,\]
where \(\beta\), \(\alpha\) are general linear functions of the co-ordinates, say
\[y+mx+n,\quad y+m'x+n',\]
we may eliminate the five constants \(m\), \(n\), \(m'\), \(n'\), \(\Lambda\), and the result will evidently be a pure reciprocant extending to \(d\), inclusive, and, being homogeneous and isobaric, can only be of the form
\[A^2+\kappa M^3=0,\]
so that it remains only to determine \(\kappa\) in terms of \(\lambda\), or, which is the same thing, \(\lambda\) in terms of \(\kappa\).

The solution \(\beta=\Lambda\alpha^\lambda\) implies \(\alpha=\Lambda^{-\frac{1}{\lambda}}\beta^{\frac{1}{\lambda}}\). Hence the equation between \(M\) and \(A\) must be of the form
\[\theta\{(\lambda+p)(p\lambda+1)\}^iM^3+\{(\lambda+q)(q\lambda+1)\}^jA^2=0,\]
where \(\theta\) is a constant, for otherwise there would be more than one general solution to it. It only remains then to determine the values of \(p\), \(q\), \(\theta\), \(i\), \(j\), which may be affected\Sic{349} by considering the particular solution \(y=x^\lambda\).

\NFolio{S4}{377}When \(\lambda=2\), \(M\) and \(A\) both vanish, and if \(\lambda=2+\epsilon\), where \(\epsilon\) is an infinitesimal, \(M\) and \(A\) will each be of the same order as \(\epsilon\) (that the first power of \(\epsilon\) does not vanish in \(M\) or \(A\) may be easily verified). Hence \(2+q+\epsilon\) is of the order \(\epsilon\), and therefore \(q=-2\) and \(j=1\).

When \(\lambda=-1+\epsilon\), \(M\) remains finite and \(A\) is of the order \(\epsilon\). Hence \(p=1\) and \(i=1\). Thus, the equation is
\[\theta(\lambda+1)^2M^3+(\lambda-2)(2\lambda-1)A^2=0.\]

To find \(\theta\), let \(\lambda=3\) and \(y=x^3\); then
\[a=3x,\quad b=1,\quad c=0,\quad d=0,\quad M=-\frac{5}{4},\quad A=2,\]
so that
\[-\theta.\frac{5^3}{4}+5.4=0,\quad \theta=\frac{16}{25},\]
and finally
\[16(\lambda+1)^2M^3+25(2\lambda^2-5\lambda+2)A^2=0\]
has for its integral
\[\beta=\Lambda\alpha^\lambda.\]

If \(\lambda=\infty\), we may make
\[y=\left(1+\frac{x}{\lambda}\right)^{\lambda l}=e^{lx},\]
and, consequently, \(\beta=e^{l\alpha}\), which contains five independent arbitrary constants, will be the general integral.

For a parallel method of deducing the Integral of \(A^8+\kappa\Delta^3=0\), where \(\Delta\) (our future \(AC-B^2\)) is the projective reciprocant whose letters go up to \(f\), see Halphen's \emph{Thèse sur les Invariants Différentiels}, Paris, 1878.

Mr Hammond has succeeded in deducing the equation between \(A\) and \(M\) from the primitive \(\beta=\Lambda\alpha^\lambda\) by direct elimination, as shown in what follows. Possibly he, or some other algebraist, may eventually succeed in the more difficult task of obtaining the Differential Equation to \(\gamma=\beta^\lambda\alpha^{1-\lambda}\) (that is, the linear relation between \(A^8\) and \(\Delta^3\)) by some similar direct process.

Differentiating the equation \(\beta\alpha^{-\lambda}=\Lambda\) three times in succession, and observing that, since \(\alpha=y+mx+n\) and \(\beta=y+m'x+n'\),
\[\alpha''=\beta''=\frac{d^2y}{dx^2}=y_2,\]
we have
\[\begin{aligned} \alpha\beta'-\lambda\alpha'\beta&=0,\\ y_2(\alpha-\lambda\beta)+(1-\lambda)\alpha'\beta'&=0,\\ y_3(\alpha-\lambda\beta)+y_2\{(2-\lambda)\alpha'+(1-2\lambda)\beta'\}&=0. \end{aligned}\]

From the last two of these three equations we obtain, by eliminating \((\alpha-\lambda\beta)\),
\[y_3(1-\lambda)\alpha'\beta'-y_2^2\{(2-\lambda)\alpha'+(1-2\lambda)\beta'\}=0;\]
or, writing
\[y_2=2a,\quad y_3=6b,\quad 2-\lambda=3q^2,\quad 1-2\lambda=-3r^2,\quad 1-\lambda=q^2-r^2,\] \NFolio{S4}{378}and dividing by \(\alpha'\beta'\), the equation assumes the form
\[\frac{b}{2a^2}(q^2-r^2)=\frac{q^2}{\beta'}-\frac{r^2}{\alpha'}.\]

Differentiating again, remembering that
\[\alpha''=\beta''=2a,\text{ and }\frac{da}{dx}=3b,\quad \frac{db}{dx}=4c,\]
we find
\[\frac{4ac-6b^2}{4a^4}(q^2-r^2)=-\frac{q^2}{\beta'^2}+\frac{r^2}{\alpha'^2}.\]

The elimination of \(\beta'\) between this and the equation immediately preceding it gives
\[\frac{4ac-6b^2}{4a^4}(q^2-r^2)q^2+\left\{\frac{b}{2a^2}(q^2-r^2)+\frac{r^2}{\alpha'}\right\}^2-\frac{q^2r^2}{\alpha'^2}=0.\]

Writing in this \(4ac-5b^2=4M\), we obtain by an easy reduction
\[4q^2M\alpha'^2=r^2\{2a^2-b\alpha'\}^2,\]
and, taking the square root of each side,
\[\alpha'(2q\surd M+rb)-2a^2r=0.\]

A final differentiation gives
\[\alpha'\left(\frac{qM'}{\surd M}+4cr\right)+2a(2q\surd M-5br)=0.\]

Finally, eliminating \(\alpha'\), we obtain
\[(2q\surd M+rb)(2q\surd M-5rb)+ar\left(4cr+\frac{qM'}{\surd M}\right)=0.\]

Hence
\[4Mq^2+qr\left(\frac{aM'}{\surd M}-8b\surd M\right)+r^2(4ac-5b^2)=0;\]
or,
\[4(q^2+r^2)M^{\frac{3}{2}}+qr(aM'-8bM)=0.\]

Now
\[M'=\frac{dM}{dx}=\frac{d}{dx}\left(ac-\frac{5b^2}{4}\right)=5ad-7bc,\]
and, consequently,
\[aM'-8bM=a(5ad-7bc)-b(8ac-10b^2)=5(a^2d-3abc+2b^3)=5A;\]
so that we may write
\[4(q^2+r^2)M^{\frac{3}{2}}=-qr(aM'-8bM)=-5qrA;\]
or,
\[16(q^2+r^2)^2M^3-25q^2r^2A^2=0,\]
where
\[3q^2=2-\lambda\text{ and }-3r^2=1-2\lambda.\]

Replacing \(q^2\) and \(r^2\) by their expressions in terms of \(\lambda\), the differential equation becomes
\[16(\lambda+1)^2M^3+25(2\lambda^2-5\lambda+2)A^2=0.\]

Some special cases may be noticed.

\NFolio{S4}{379}When \(\lambda=2\) or \(\frac{1}{2}\), the equation reduces to \(M=0\), which is the differential equation of the common parabola previously obtained.

When \(\lambda=3\) or \(\frac{1}{3}\), we obtain \(256M^3+125A^2=0\) for the equation of the cubical parabola, where the expression on the left-hand side is the Quasi-Discriminant.

When \(\lambda=-1\), we find \(A=0\) for the differential equation of the general conic.

When \(\lambda\) is an imaginary cube root of negative unity, so that \(\lambda^2-\lambda+1=0\), we have
\[(\lambda+1)^2 + (2\lambda^2-5\lambda+2) = 0,\]
and the differential equation becomes
\[16M^3 - 25A^2 = 0.\]

We shall subsequently avail ourselves of this result in finding the complete primitive of the Halphenian \(\Delta\).

In the case where \(\lambda\) is infinite, from the complete primitive \(\beta=e^{l\alpha}\) we first eliminate the exponential function and afterwards the arbitrary constant \(l\).

Thus we find
\[\beta' = l\alpha'\beta \text{ and } \frac{y_2}{\beta'} = \frac{y_2}{\alpha'} + \frac{\beta'}{\beta};\]
or,
\[y_2\beta(\alpha'-\beta') - \alpha'\beta'^2 = 0.\]

Hence
\[y_3\beta(\alpha'-\beta') - y_2\beta'(\alpha'+2\beta') = 0.\]

The elimination of \(\beta\) gives
\[y_3\alpha'\beta' - y_2^2(\alpha'+2\beta') = 0;\]
or,
\[\frac{3b}{2a^2} = \frac{1}{\beta'} + \frac{2}{\alpha'}.\]

Comparing this with the equation previously obtained,
\[\frac{b}{2a^2}(q^2-r^2) = \frac{q^2}{\beta'} - \frac{r^2}{\alpha'},\]
we see that \(q^2=1\) and \(r^2=-2\). Substituting these values in the differential equation
\[16(q^2+r^2)^2M^3 - 25q^2r^2A^2 = 0,\]
it becomes
\[8M^3 + 25A^2 = 0,\]
which is the differential equation corresponding to the complete primitive \(\beta=e^{l\alpha}\).

We shall hereafter consider in detail the theory of that special class of pure reciprocants (M. Halphen's Differential Invariants) which retain their form when any homographic substitution is impressed on the variables; that is, when, instead of \(x\) and \(y\), we write
\[\frac{lx+my+n}{l''x+m''y+n''} \text{ and } \frac{l'x+m'y+n'}{l''x+m''y+n''}.\]

\NFolio{S4}{380}Since perspective projection is the geometrical equivalent of homographic substitution, it follows from the definition of Differential Invariants that they are connected with the properties and relations of curves which remain unaffected by perspective projection. For this reason Differential Invariants are sometimes called Projective Reciprocants. Two reciprocants with which we are familiar belong to this important class. One of them, \(y_2\) or \(a\), vanishes at points of inflexion on the curve \(y=f(x)\); the other,
\[9y_2^2y_5-45y_2y_3y_4+40y_3^3,\text{ or }a^2d-3abc+2b^3,\]
which, for reasons given below, we shall call the Mongian, vanishes at sextactic points; that is, at points where a conic can be drawn having 6-point contact with the given curve.

To illustrate the distinction between a projective and a merely descriptive singularity, consider for an instant the pure reciprocant \(4ac-5b^2\), which, as we have seen, vanishes at all points of a general curve where 5-point contact with a parabola is possible. Now, 5-point contact with a parabola is a descriptive but not a projective singularity; after projection the parabola becomes a general conic, and 5-point contact with it becomes 5-point contact with a general conic, which is not a singularity at all. But inflexions and sextactic points are indelible by projection, and thus belong to the class of projective singularities.

The differential equation to a conic was originally obtained by Monge in the form
\[9y_2^2y_5-45y_2y_3y_4+40y_3^3=0\]
(see Monge, “Sur les Équations différentielles des Courbes du Second Degré,” \emph{Corresp. sur l'École Polytech.}, Paris, \textsc{ii}. 1809--13, pp. 51--54, and \emph{Bulletin de la Soc. Philom.}, Paris, 1810, pp. 87, 88). At the end of the first chapter of his \emph{Differential Equations}, Boole mentions this form of equation as due to Monge, but without any reference, and adds the remark: “But here our powers of geometrical interpretation fail, and results such as this can scarcely be otherwise useful than as a registry of integrable forms.” The theory of Reciprocants, however, furnishes both a simple interpretation of the Mongian equation and an obvious method of integrating it.

To see that the differential equation of a conic is satisfied at the sextactic points of a given curve, we have only to remember that at such points the derivatives of \(y\) with respect to \(x\), up to the fifth order, inclusive, are the same for the given curve as for a conic.

We proceed to show how the Mongian may be integrated. Writing in the above equation
\[y_2=2a,\quad y_3=2.3b,\quad y_4=2.3.4c,\quad y_5=2.3.4.5d,\]
it becomes
\[a^2d-3abc+2b^3=0,\] \NFolio{S4}{381}where it can hardly fail to be noticed that the left-hand member of the equation is an ordinary Invariant as well as a Reciprocant. It will be proved hereafter that all Differential Invariants possess this double nature.

Now, if \(\mu=3i+w\), where \(i\) is the degree and \(w\) the weight of any pure reciprocant \(R\), the ordinary theory of eduction shows that
\[\frac{d}{dx}\left(\frac{R}{a^{\frac{\mu}{3}}}\right)=\frac{a\frac{dR}{dx}-\mu bR}{a^{\frac{\mu}{3}+1}}\]
is another pure reciprocant.

When we consider the letters \(a\), \(b\), \(c\), \(\ldots\) in any invariant \(I\) to mean \(\frac{y_2}{2}\), \(\frac{y_3}{2.3}\), \(\frac{y_4}{2.3.4}\), \(\ldots\) the parallel theory of generation for Invariants gives the corresponding theorem that if \(\nu=3i+2w\), where \(i\) is the degree and \(w\) the weight of \(I\),
\[\frac{d}{dx}\left(\frac{I}{a^{\frac{\nu}{3}}}\right)=\frac{a\frac{dI}{dx}-\nu bI}{a^{\frac{\nu}{3}+1}}\]
is also an invariant.

A strict proof of this theorem will subsequently be given. For present purposes it is sufficient to notice the easily verified special cases of the two theorems
\[\frac{d}{dx}\left(\frac{4ac-5b^2}{a^{\frac{8}{3}}}\right)=\frac{20(a^2d-3abc+2b^3)}{a^{\frac{11}{3}}},\]
and
\[\frac{d}{dx}\left(\frac{ac-b^2}{a^{\frac{10}{3}}}\right)=\frac{5(a^2d-3abc+2b^3)}{a^{\frac{13}{3}}}.\]

It follows as an immediate consequence that the equation
\[a^2d-3abc+2b^3=0\]
admits of the two first integrals
\[a^{-\frac{8}{3}}(4ac-5b^2)=\text{const.}\]
and
\[a^{-\frac{10}{3}}(ac-b^2)=\text{const.}\]

Now,
\[a^{-\frac{8}{3}}(4ac-5b^2)=\frac{d}{dx}(a^{-\frac{5}{3}}b)=-\frac{1}{2}\frac{d^2}{dx^2}(a^{-\frac{2}{3}});\]
so that the Mongian equation is equivalent to
\[\frac{d^3}{dx^3}(a^{-\frac{2}{3}})=0,\text{ or to }\frac{d^3}{dx^3}(y_2^{-\frac{2}{3}})=0.\]

We thus obtain an integral of the form
\[y_2^{-\frac{2}{3}}=l+2mx+nx^2,\] \NFolio{S4}{382}from which the complete primitive may be found by two easy integrations. Thus,
\[y_1+p=\int\frac{dx}{(l+2mx+nx^2)^{\frac{3}{2}}}=\frac{m+nx}{(ln-m^2)(l+2mx+nx^2)^{\frac{1}{2}}}\]
gives
\[y+px+q=\frac{1}{ln-m^2}(l+2mx+nx^2)^{\frac{1}{2}},\]
which is the equation of a general conic.

By first interchanging the variables \(x\), \(y\) in the Mongian equation (whose form remains unaltered by this interchange, since \(a^2d-3abc+2b^3\) is a reciprocant) and then integrating three times with respect to \(x\), we should find another integral of the form
\[x_2^{-\frac{2}{3}}=l'+2m'y+n'y^2.\]

The solution may be completed by two integrations, as in the former method.

Mr Hammond remarks that \(\frac{2(ac-b^2)}{a^{\frac{10}{3}}}=\frac{d^2}{dt^2}(a^{\frac{2}{3}})\), where \(t=y_1\). For, since
\[\frac{d}{dt}=\frac{dx}{dt}.\frac{d}{dx}=\frac{1}{2a}.\frac{d}{dx},\]
we have
\[\frac{d}{dt}(a^{\frac{2}{3}})=\frac{1}{2a}.\frac{2}{3}.a^{-\frac{1}{3}}.3b=\frac{b}{a^{\frac{4}{3}}},\]
and, consequently,
\[\frac{d^2}{dt^2}(a^{\frac{2}{3}})=\frac{1}{2a}.\frac{d}{dx}(a^{-\frac{4}{3}}b)=2a^{-\frac{10}{3}}(ac-b^2).\]

Hence the integral \(a^{-\frac{10}{3}}(ac-b^2)=\text{const.}\) previously obtained for the Mongian is equivalent to \(\frac{d^2}{dt^2}(a^{\frac{2}{3}})=\text{constant}\); that is, to \(\frac{d^2}{dy_1^2}(y_2^{\frac{2}{3}})=\text{const.}\) Thus we have another integral of the form
\[y_2^{\frac{2}{3}}=\lambda+2\mu y_1+\nu y_1^2,\]
from which it is also easy to pass to the complete primitive.

I add a few general remarks relating to the subject-matter of this and the preceding lecture. Instead of the cumbrous terms Projective Reciprocants or Differential Invariants, it may be better to use the single word Principiants to denominate that crowning class or order of Reciprocants which remain, to a factor \emph{près}, unaltered for any homographic substitutions impressed on the variables. This is the \emph{species princeps}. If we go back to the \emph{species infima}, we see the beginning of life in the subject. In general Reciprocants, all that is affirmed is that there exist forms-functions of the derivatives of \(y\) in regard to \(x\) which (to a factor \emph{près}) remain unaltered when the variables \(x\) and \(y\) are interchanged, so that \(f(y_1,\penalty300  y_2,\penalty300  y_3,\penalty300  \ldots)\) becomes \NFolio{S4}{383}\(\phi(x_1,\penalty300  x_2,\penalty300  x_3,\penalty300  \ldots)\). The function \(\phi\) only differs from \(f\) by the acquisition of an extraneous factor \((-)^{\kappa}y_1^{\mu}\); that is,
\[f(y_1, y_2, y_3, \ldots)=(-)^{\kappa}y_1^{\mu}f(x_1, x_2, x_3, \ldots).\]

A particular species of these general (mixed) reciprocants arises when \(f(y_1,\penalty300  y_2,\penalty300  y_3,\penalty300  \ldots)\), differentiated in regard to \(y_1\), gives a reciprocant. These are Orthogonal Reciprocants, and in them we see the first dawn of free continuous motion as distinguished from mere displacement (or mere interchange of axes). Orthogonal Reciprocants, when \(x\), \(y\) are rectangular co-ordinates, remain unaltered (save as to a factor) when the orthogonal axes are moved continuously. A quarter of a revolution of course will reverse their original positions, so that we see the condition of mutual displacement is fulfilled. Thirdly, Reciprocants into whose form the first derivative \(y_1\) does not enter are called Pure. Their form is invariable when the axes (now taken generally) undergo separate displacement (instead of turning round together) in a plane. Here there is a further development, so to say, of life in the subject.

Finally, in Principiants, a particular species of Pure Reciprocants, the invariance remains good, not merely for any position of the axes of reference, but for any homographic deformation of the plane in which they lie, so that the evanescence of a Principiant corresponds to some property of a curve not only intrinsic but indelible by projection, as, for example, an inflexion, or a double point, or a sextactic point, and so on.

It is clear from this review that the Theory as we have given it goes to the root of the subject, and that the word Reciprocant is rightly chosen as conveying the notion of a property which is common to the entire continuous series of forms bearing that name. All the links of this connected chain are thus comprehended under the general name of Reciprocants.

\ShortRule
\Head{LECTURE XIV.}
The remaining lectures of the course will be devoted to the theory of Pure and Projective Reciprocants. I shall first treat of the existence and properties of the Protomorphs of Invariants and Reciprocants, using the latter system of protomorphs to obtain all the fundamental forms of Reciprocants in the letters \(a\), \(b\), \(c\), \(d\), \(e\). I shall then pass on to the theory of Projective Reciprocants, or Principiants, with its applications contained in M. Halphen's \emph{Thèse pour obtenir le grade de docteur ès sciences} (Paris, Gauthier-Villars, 1878). It will be seen that M. Halphen's very ingenious methods become greatly simplified when his results are read by the light of an important discovery in the theory of Principiants recently made by myself and Mr Hammond working conjointly, arising out of a theorem put \NFolio{S4}{384}forward by one of my hearers. This theorem, on examination, we found was necessarily erroneous and would fail at the very first step of its application. But although the proposition stated was wrong, it contained an Idea which survives and may be incorporated in a valid and extremely important theorem, which I will endeavour to explain.

A Principiant, besides being an Invariant in the original letters \(a\), \(b\), \(c\), \(d\), \(\ldots\) is also an Invariant in the letters \(a\), \(A\), \(B\), \(C\), \(D\), \(\ldots\) where each capital letter is itself a Reciprocant; and, conversely, every invariant in the capital letters \(A\), \(B\), \(C\), \(D\), \(\ldots\) is a Principiant. The invariants in the capital letters form a system of protomorphs for Principiants, so that every Principiant is either some such invariant simply, or a rational integral function of such invariants provided\Sic{350} by some power of \(a\). Thus, for example, it will be proved that the Cubic Criterium (that is, the Principiant which gives, when equated to zero, the differential equation of a cubic curve) may be expressed as the quotient of
\[\frac{9}{64}A^5+\frac{5}{4}A(A^2D-3ABC+2B^3)-(ACE-AD^2-B^2E+2BCD-C^3)\]
by the fifth power of \(a\).

The proof of this theorem is based upon the fact that we can form a series of terms beginning with the Mongian (namely, \(a^2d-3abc+2b^3\)), say \(A\), \(B\), \(C\), \(D\), \(\ldots\) such that
\[\begin{aligned}&\Omega A=0,\\&\Omega B=A\times\frac{a}{2},\\&\Omega C=2B\times\frac{a}{2},\\&\Omega D=3C\times\frac{a}{2},\\&\ldots\end{aligned}\]
where
\[\Omega=a\partial_b+2b\partial_c+3c\partial_d+\ldots,\]
coupled with the fact that every Principiant must be a function of the letters in such series and the small \(a\).

Each consequent of the series \(A\), \(B\), \(C\), \(D\), \(\ldots\) is, so to say, an Invariant relative to its antecedent; it becomes an actual Invariant when its antecedent vanishes.

In the theorem as originally proposed, each letter of the series was derived by the operation of an eductive generator upon the one which precedes. In the true theorem the scale of relation is between three and not two consecutive terms. Calling the letters \(u_0\), \(u_1\), \(u_2\), \(\ldots\) \(u_i\), we have
\[(i+7)u_{i+2}-Gu_{i+1}+(i+1)Mu_i=0,\] \NFolio{S4}{385}where \(G\) is the ordinary eductive generator,
\[4(ac-b^2)\partial_b+5(ad-bc)\partial_c+6(ae-bd)\partial_d+\ldots,\]
\(M\) is the first pure reciprocant after the monomial \(a\), namely, \(M=ac-\frac{5}{4}b^2\), \(u_0=A=a^2d-3abc+2b^3\), and \(6u_1=GA\).

But although, as I have said, the theorem in the form proposed was absolutely erroneous, its proposer has rendered an invaluable service to the theory by the mere suggestion of what turns out to be true, namely, that every Principiant is an Invariant in regard to a known series of Reciprocants considered as simple elements.

To this theorem there is a correlative one, for it will be shown that there exists a series of invariants \(A_0\), \(A_1\), \(A_2\), \(\ldots\), the first term of which, \(A_0\), is the same as the Mongian \(A\), each of the other terms of the series being a Reciprocant relative to the one that precedes it. In fact, we have
\[\begin{aligned}&VA_0=0,\\&VA_1=-a^2A_0,\\&VA_2=-2a^2A_1,\\&\ldots\\&VA_n=-na^2A_{n-1},\end{aligned}\]
where
\[V=4\left(\frac{a^2}{2}\right)\partial_b+5ab\partial_c+6\left(ac+\frac{b^2}{2}\right)\partial_d+\ldots,\]
and, as a consequence, every Principiant will be an Invariant in respect to these Invariants and the first small letter \(a\).

Thus, speaking symbolically, we have not only
\[P=R+I\]
(a logical equation meaning that \(P\) has the same qualities as both \(R\) and \(I\), or that a Principiant is both a Reciprocant and an Invariant), but also
\[P=IR\text{ and }P=II,\]
meaning that a Principiant is an Invariant of Reciprocantive elements, and an Invariant whose elements are themselves Invariants.

I may add that the invariantive elements \(A_0\), \(A_1\), \(A_2\), \(A_3\), \(\ldots\) are defined by the equations
\[\begin{aligned}&A_0=A,\\&A_1=B-\frac{b}{2}A,\\&A_2=C-2\left(\frac{b}{2}\right)B+\left(\frac{b}{2}\right)^2A,\\&A_3=D-3\left(\frac{b}{2}\right)C+3\left(\frac{b}{2}\right)^2B-\left(\frac{b}{2}\right)^3A,\\&\ldots\end{aligned}\] \NFolio{S4}{386}so that any invariant in the reciprocantive elements \(A\), \(B\), \(C\), \(D\), \(\ldots\) is equal to the corresponding invariant in \(A_0\), \(A_1\), \(A_2\), \(A_3\), \(\ldots\). Thus,
\[\begin{gathered}A=A_0,\\AC-B^2=A_0A_2-A_1^2,\\A^2D-3ABC+2B^3=A_0^2A_3-3A_0A_1A_2+2A_1^3,\\AE-4BD+3C^2=A_0A_4-4A_1A_3+3A_2^2,\\\ldots\end{gathered}\]

M. Halphen appears not to have noticed the Principiant \(AE-4BD+3C^2\), which presents itself naturally when the theory is viewed from our present ground of vantage, but \(A\), \(AC-B^2\) and \(A^2D-3ABC+2B^3\) occur in his \emph{Thèse} in connection with the curve
\[\alpha=\beta^{\lambda}\gamma^{1-\lambda},\]
in which \(\alpha\), \(\beta\), \(\gamma\) are any linear functions of \(x\), \(y\), \(1\).

When \(\lambda=-1\) the differential equation of this curve (the conic \(\alpha\beta=\gamma^2\)) is \(A=0\), but it is
\[AC-B^2=0\]
when \(\lambda\) is a cube root of negative unity, and
\[A^2D-3ABC+2B^3=0\]
when \(\lambda\) has an arbitrary value.

Before making out an exhaustive table of all the irreducible forms of pure reciprocants in the letters \(a\), \(b\), \(c\), \(d\), \(e\) similar to, but not identical with, the corresponding table for invariants, it seems to me desirable to say something of Protomorphs in general; and this will be better understood if we devote a short space to the protomorphs of Invariants. The simplest forms of these are the following well-known ones of alternately the second and third degrees:
\[\begin{aligned}&P_2=ac-b^2,\\&P_3=a^2d-3abc+2b^3,\\&P_4=ae-4bd+3c^2,\\&P_5=a^2f-5abe+2acd+8b^2d-6bc^2,\\&P_6=ag-6bf+15ce-10d^2,\\&P_7=a^2h-7abg+9acf-5ade+12b^2f-30bce+20bd^2,\\&\ldots\end{aligned}\]

The quadratic Protomorphs \(P_2\), \(P_4\), \(P_6\), \(\ldots\), are absolutely unique, for the number of invariants of the type \(j\); \(2\), \(j\) is \((j; 2, j)-(j-1; 2, j)=1\) if \(j\) is even, and \(=0\) if \(j\) is odd. Their form is so well known that there is no need to dilate upon it here.

\NFolio{S4}{387}The cubic ones \(P_3\), \(P_5\), \(P_7\), \(\ldots\), may be derived from the quadratic ones by means of Cayley's generators, given early in the course, namely,
\[\begin{aligned}P&=(ac-b^2)\partial_b+(ad-bc)\partial_c+(ae-bd)\partial_d+\ldots,\\Q&=(ac-2b^2)\partial_b+2(ad-2bc)\partial_c+3(ae-2bd)\partial_d+\ldots.\end{aligned}\]

Let us first use the \(P\) generator
\[\begin{aligned}P(ac-b^2)&=a(ad-bc)-2b(ac-b^2)=a^2d-3abc+2b^3,\\P(ae-4bd+3c^2)&=a(af-be)-4b(ae-bd)+6c(ad-bc)-4d(ac-b^2)\\&=a^2f-5abe+2acd+8b^2d-6bc^2.\end{aligned}\]

Similarly, we find
\[P(ag-6bf+15ce-10d^2)=a^2h-7abg+9acf-5ade+12b^2f-30bce+20bd^2,\]
and so on.

Let \(I\) be any invariant whatever of the type \(w\); \(i\), \(j\) (satisfied or unsatisfied); then using the original forms of the generators \(P\) and \(Q\) as given by Cayley (see Lecture IV), we have
\[\begin{aligned}PI&=a(b\partial_a+c\partial_b+d\partial_c+\ldots)I-ibI,\\QI&=a(c\partial_b+2d\partial_c+3e\partial_d+\ldots)I-2wbI,\end{aligned}\]
and, consequently,
\[(jP-Q)I=a\{jb\partial_a+(j-1)c\partial_b+(j-2)d\partial_c+\ldots\}I-(ij-2w)bI.\]

If in this formula we write
\[O=jb\partial_a+(j-1)c\partial_b+(j-2)d\partial_c+\ldots,\]
it becomes
\[(jP-Q)I=aOI-(ij-2w)bI,\]
which, when \(I\) is a satisfied invariant, so that \(ij-2w=0\) and \(OI=0\), reduces to
\[(jP-Q)I=0,\]
showing that the forms obtained by operating with either \(P\) or \(Q\) on any satisfied invariant are the same to a numerical factor \emph{près}.

Now, each quadratic protomorph is a satisfied invariant (for when \(w=j\) and \(i=2\), \(ij-2w=0\)), and therefore the cubic protomorphs found by operating on the quadratic ones with \(Q\) will only differ by a numerical factor from those already obtained by the operation of \(P\). But we must not conclude from this that the cubic protomorphs are unique. Their number is in fact given by the formula
\[(j; 3, j)-(j-1; 3, j),\]
where it is obvious that
\[(j-1; 3, j)=(j-1; 3, j-1);\]
so that the above formula may be written
\[(j; 3, j)-(j-1; 3, j-1),\text{ or say }\Delta(j; 3, j).\]

\NFolio{S4}{388}Now, there is a simple rule for finding \((j; 3, j)\); it is the nearest integer to \(\frac{(j+3)^2}{12}\). From the following table, obtained by the use of this rule,
\[\begin{array}{r|c|c|c|c|c|c|c|c|c|c|c|c|c|c|}j= & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 \\ (j; 3, j)= & 2 & 3 & 4 & 5 & 7 & 8 & 10 & 12 & 14 & 16 & 19 & 21 & 24 & 27 \\ \Delta(j; 3, j)= & & 1 & & 1 & & 1 & & 2 & & 2 & & 2 & & 3 \end{array},\]
it may be seen that for any odd number \(j=>9\) there are two or more forms of extent \(j\) equally entitled to rank as protomorphs. If \(l\) be the last letter which occurs in one of these forms, its first term will of course be \(a^2l\); the difference between any two such forms will not involve the letter \(l\), and will only extend to \(k\), but will still be of the same (potential) extent as \(l\).

The property of the protomorphs \(a\), \(P_2\), \(P_3\), \(P_4\), \(\ldots\) is that every invariant is a rational integral function of them divided by some power of \(a\), as appears from the fact that \(Q\), any given rational integral function whatever of the letters \(a\), \(b\), \(c\), \(d\), \(e\), \(\ldots\), may obviously be expressed as a rational integral function of \(a\), \(b\), \(P_2\), \(P_3\), \(P_4\), \(\ldots\) divided by some power of \(a\). Thus,
\[Q=a^{-m}\phi(a, b, P_2, P_3, P_4, \ldots).\]

Suppose \(Q\) to be an invariant \(I\); then
\[Ia^m=\phi(a, b, P_2, P_3, P_4, \ldots),\]
and, consequently,
\[\Omega(Ia^m)=\frac{d\phi}{da}\Omega a+\frac{d\phi}{db}\Omega b+\frac{d\phi}{dP_2}\Omega P_2+\frac{d\phi}{dP_3}\Omega P_3+\ldots,\]
where \(\Omega\) is the annihilator for invariants; so that
\[\Omega(Ia^m)=0,\quad\Omega a=0,\quad\Omega P_2=0,\quad\Omega P_3=0, \ldots.\]

We have therefore
\[\frac{d\phi}{db}\Omega b=a\frac{d\phi}{db}=0.\]

Hence \(\phi\) does not contain \(b\), but is a rational integral function of the protomorphs alone, and
\[I=a^{-m}\phi(a, P_2, P_3, P_4, \ldots).\]

I shall show how to obtain a similar scale of forms possessing like properties for pure reciprocants.

\ShortRule
\Head{LECTURE XV.}
A Protomorph may be defined as a form whose weight is equal to its actual extent, so that its type is \(j\); \(i\), \(j\). The first protomorph is \(a\), which corresponds to \(j=0\). For higher values of \(j\) it follows immediately from the definition that every protomorph will contain a term \(a^{i-1}l\), in which the letter of highest extent appears only in the first degree multiplied by a \NFolio{S4}{389}power of the first letter. The existence of this term enables us to instantly recognize a protomorph. As in the case of invariants, it will be shown that every pure reciprocant is either a rational integral function of protomorphs or else such a function divided by some power of \(a\). But first it will be better to prove \emph{à priori} their existence and exhibit examples of them for the earlier values of \(j\).

It was proved, in Lecture IX, that the number of pure reciprocants of the type \(w\); \(i\), \(j\) is at least equal to
\[(w; i, j)-(w-1; i+1, j).\]

Now, obviously, the number of partitions of \(w\) into \(i\) parts not exceeding \(w+\epsilon\) is the same as the number of partitions of \(w\) into \(i\) parts not exceeding \(w\), so that
\[(w; i, w+\epsilon)=(w; i, w);\]
and since, by a well-known theorem, \((w; i, j)=(w; j, i)\), we see that
\[(w; w+\epsilon, j)=(w; j, w+\epsilon)=(w; j, w)=(w; w, j),\]
a result which follows more immediately from the consideration that the partitions of \(w\); \(w+\epsilon\), \(j\) differ only from those of \(w\); \(w\), \(j\) by \(\epsilon\) columns of zeros, as we see in the annexed example:
\[\begin{array}{r|l}3; 5, 3 & 3; 3, 3 \\ \hline 30000 & 300 \\ 21000 & 210 \\ 11100 & 111 \end{array}\]

Hence, if \(w=j\), and \(i=>j\), we have
\[(w; i, j)=(j; j, j)\]
and
\[(w-1; i+1, j)=(j-1; j-1, j-1).\]

Thus, the number of pure reciprocants of the type \(j\); \(j\), \(j\) is
\[(j; j, j)-(j-1; j-1, j-1),\]
in other words, the difference between the indefinite partitions of \(j\) and those of \(j-1\). Expressed by means of generating functions, this difference is the coefficient of \(x^j\) in
\[\frac{1-x}{(1-x)(1-x^2)(1-x^3)\ldots(1-x^j)}\]
\(=\) coefficient of \(x^j\) in the expansion of
\[\frac{1}{(1-x^2)(1-x^3)\ldots(1-x^j)}.\]

This coefficient is a positive integer for all values of \(j\) (except \(j=1\), when it is zero), which proves the existence of reciprocants of the type \(j\); \(j\), \(j\) when \(j\) has any value except unity.

But we wish to prove the existence of one or more reciprocants of the type \(j\); \(j\), \(j\) which actually contain a term of the form \(a^{j-1}l\), where the letter \(l\) \NFolio{S4}{390}is of extent \(j\). The number of such forms is the difference between the number of pure reciprocants of the types \(j\); \(j\), \(j\) and \(j\); \(j\), \(j-1\).

Now, the number of linearly independent pure reciprocants of the type \(j\); \(j\), \(j\) has just been shown to be
\[(j; j, j)-(j-1; j-1, j-1).\]
And, in like manner, that of the linearly independent reciprocants of the type \(j\); \(j\), \(j-1\) is
\[\begin{aligned}&(j; j, j-1)-(j-1; j+1, j-1)\\=&(j; j, j-1)-(j-1; j-1, j-1).\end{aligned}\]

The difference between these two numbers is therefore
\[(j; j, j)-(j; j, j-1)=1.\]

For the only partition not common to the two types is \(j.0^{j-1}\), made up of one \(j\) and \(j-1\) zeros, which belongs to the first type, but not to the second. Hence reciprocants of the type \(j\); \(j\), \(j\) contain one term which those of the type \(j\); \(j\), \(j-1\) do not, and which can only be \(a^{j-1}l\). This proves the existence of protomorphs.

In the latter part of the above proof we have assumed the truth of the theorem, which, however probable, is not demonstrated, that the number of reciprocants of the type \(w\); \(i\), \(j\) is \((w; i, j)-(w-1; i+1, j)\) and \emph{no more} [that concerns the subtrahend, namely, \((j; j, j-1)-(j-1; j-1, j-1)\)].

We shall, however, have an independent method of arriving at Protomorphs by direct generation, just as we saw that all the cubic protomorphs to invariants were derivable by direct operation of generators from the quadratic ones.

The difference between the two cases is that the lowest degree of Invariantive Protomorphs fluctuates alternately between 2 and 3. For Reciprocantive Protomorphs the lowest degree corresponding to a given extent fluctuates, but has a tendency to rise, and goes on progressing until it exceeds any assignable number.

It is interesting to find what the degrees are for successive values of \(j\). The calculations required are greatly facilitated by an extensive table of partitions given by Euler in 1750, and partly reproduced by Cayley in the \emph{American Journal of Mathematics}, Vol. \textsc{iv}., Part \textsc{iii}. In the table as presented by Cayley, the number in column \(j\) and line \(i\) means the number of ways of partitioning \(j\) into exactly \(i\) parts (zeros excluded). Hence, to find the number of ways of partitioning \(j\) into \(i\) parts or fewer, that is, to find \((j; i, \infty)\) or its equivalent \((j; i, j)\), we must add up the numbers in the 1st, 2nd, 3rd, \(\ldots\) \(i\)th lines of column \(j\).

\NFolio{S4}{391}When these summations are made we obtain the subjoined table:

\Center{\textsc{Extent} \(j=\)}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{r|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|}\text{\textsc{Degree} }i= & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 \\ \hline 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 \\ \hline 2 & 1 & 1 & 2 & 2 & 3 & 3 & 4 & 4 & 5 & 5 & 6 & 6 & 7 & 7 & 8 & 8 & 9 & 9 & 10 \\ \hline 3 & 1 & 1 & 2 & 3 & 4 & 5 & 7 & 8 & 10 & 12 & 14 & 16 & 19 & 21 & 24 & 27 & 30 & 33 & 37 \\ \hline 4 & 1 & 1 & 2 & 3 & 5 & 6 & 9 & 11 & 15 & 18 & 23 & 27 & 34 & 39 & 47 & 54 & 64 & 72 & 84 \\ \hline 5 & 1 & 1 & 2 & 3 & 5 & 7 & 10 & 13 & 18 & 23 & 30 & 37 & 47 & 57 & 70 & 84 & 101 & 119 & 141 \\ \hline 6 & 1 & 1 & 2 & 3 & 5 & 7 & 11 & 14 & 20 & 26 & 35 & 44 & 58 & 71 & 90 & 110 & 136 & 163 & 199 \\ \hline 7 & 1 & 1 & 2 & 3 & 5 & 7 & 11 & 15 & 21 & 28 & 38 & 49 & 65 & 82 & 105 & 131 & 164 & 201 & 248 \\ \hline 8 & 1 & 1 & 2 & 3 & 5 & 7 & 11 & 15 & 22 & 29 & 40 & 52 & 70 & 89 & 116 & 146 & 186 & 230 & 288 \\ \hline \end{array}\]\par\endgroup

The number of pure reciprocants of the type \(j\); \(i\), \(j\) is
\[(j; i, j)-(j-1; i+1, j)=(j; i, j)-(j-1; i+1, j-1).\]

To find the minimum degree for protomorphs of extent \(j\) we have therefore only to see for what value of \(i\) any figure in the \(j\) column first becomes greater than the figure in the column to the left one place lower down. The fluctuations of the minimum degree are indicated by the dark irregularly waving line which runs through the table.

Accordingly, we find that the types of the protomorphs, omitting \(w\), which is always equal to \(j\), are as follows:
\[(2, 2), (3, 3), (3, 4), (4, 5), (3, 6), (4, 7), (4, 8), (5, 9), (5, 10), (5, 11), (5, 12), \ldots,\]
whereas for invariants they are
\[(2, 2), (3, 3), (2, 4), (3, 5), (2, 6), (3, 7), (2, 8), (3, 9), (2, 10), (3, 11), (2, 12), \ldots.\]

Corresponding to the extents
\[2, 3, 4, 5, 6, 7, 8, 9, 10, 11, 12, \ldots,\]
the lowest degrees of the Reciprocantive Protomorphs are
\[2, 3, 3, 4, 3, 4, 4, 5, 5, 5, 5, \ldots.\]

Contrast this with the regularly fluctuating series
\[2, 3, 2, 3, 2, 3, 2, 3, 2, 3, 2, 3, \ldots,\]
which shows the minimum degrees of invariantive protomorphs for successive extents.

It may be proved, from known formulae in the theory of partitions, that as the extent increases the minimum degree of reciprocantive protomorphs increases (on the whole) and ultimately becomes infinite when the extent is so.

\NFolio{S4}{392}The apparent number of protomorphs to the several types is
\[\begin{array}{cccccccccccc}(2, 2), & (3, 3), & (3, 4), & (4, 5), & (3, 6), & (4, 7), & (4, 8), & (5, 9), & (5, 10), & (5, 11), & (5, 12), & \ldots. \\ 1 & 1 & 1 & 1 & 1 & 1 & 2 & 3 & 4 & 2 & 3 & \end{array}\]

The explanation of this multiplicity is the same as that previously given for the case of invariants: the difference between any two protomorphs of a given type \(j\); \(i\), \(j\) will be a reciprocant (no longer a protomorph) of the type \(j\); \(i\), \(j-1\).

For the only term containing the letter \(l\) (of extent \(j\)) will disappear from the result of subtraction; and, accordingly, the above numbers, each diminished by unity, will give the numbers of a set of reciprocants of the same degree-weight as the protomorphs, but of a smaller (actual) extent.

Assuming that the number of pure reciprocants of the type \(w\); \(i\), \(j\) is correctly given by the formula
\[(w; i, j)-(w-1; i+1, j),\]
Euler's great table of partitions, already referred to, enables us to carry on the determination of the minimum degree and multiplicity of protomorphs for all extents as far as 59.

If \(m\) is the multiplicity corresponding to the minimum degree \(i\) of a reciprocantive protomorph whose extent is \(j\), we form without difficulty, using only the principles explained above, the following table:
\[\begin{array}{r|c|c|c|c|c|c|c|c|c|c|c|c|}j= & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 \\ i= & 1 & - & 2 & 3 & 3 & 4 & 3 & 4 & 4 & 5 & 5 & 5 \\ m= & 1 & 0 & 1 & 1 & 1 & 1 & 1 & 1 & 2 & 3 & 4 & 2 \end{array},\]
\[\begin{array}{r|c|c|c|c|c|c|c|c|c|c|c|c|}j= & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 & 22 & 23 \\ i= & 5 & 6 & 6 & 6 & 6 & 7 & 7 & 7 & 7 & 7 & 8 & 8 \\ m= & 3 & 6 & 8 & 5 & 5 & 15 & 18 & 12 & 12 & 2 & 40 & 32 \end{array},\]
\[\begin{array}{r|c|c|c|c|c|c|c|c|c|c|c|c|}j= & 24 & 25 & 26 & 27 & 28 & 29 & 30 & 31 & 32 & 33 & 34 & 35 \\ i= & 8 & 8 & 8 & 9 & 9 & 9 & 9 & 10 & 10 & 10 & 10 & 10 \\ m= & 32 & 14 & 6 & 84 & 82 & 58 & 45 & 207 & 211 & 180 & 161 & 102 \end{array},\]
\[\begin{array}{r|c|c|c|c|c|c|c|c|c|c|c|c|}j= & 36 & 37 & 38 & 39 & 40 & 41 & 42 & 43 & 44 & 45 & 46 & 47 \\ i= & 10 & 11 & 11 & 11 & 11 & 11 & 11 & 12 & 12 & 12 & 12 & 12 \\ m= & 45 & 482 & 469 & 391 & 320 & 167 & 13 & 1126 & 1064 & 881 & 687 & 337 \end{array},\]
\[\begin{array}{r|c|c|c|c|c|c|c|c|c|c|c|c|}j= & 48 & 49 & 50 & 51 & 52 & 53 & 54 & 55 & 56 & 57 & 58 & 59 \\ i= & 13 & 13 & 13 & 13 & 13 & 13 & 13 & 14 & 14 & 14 & 14 & 14 \\ m= & 2829 & 2666 & 2492 & 2097 & 1643 & 892 & 26 & 6394 & 6017 & 5227 & 4266 & 2755 \end{array}.\]

Notice the repetitions of \(i\) indicated by the series
\[1^1, 0^1, 2^1, 3^2, 4^1, 3^1, 4^2, 5^4, 6^4, 7^5, 8^5, 9^4, 10^6, 11^6, 12^5, 13^7, 14^{5+?}.\]

\NFolio{S4}{393}It will be observed that there is a general tendency of the number of equal values of \(i\) to increase, but that this is subject to occasional fluctuations. When \(j=5\), \(i=4\); but when \(j=6\), \(i=3\), so that the minimum value of \(i\) recedes. After this point is reached, \(i\) either advances or remains stationary, but never recedes.

In order actually to find the protomorphs, we may use the annihilator \(V\). This was my original method of obtaining them; a shorter way, analogous to that used by Halphen for differential invariants (principiants), has been previously mentioned, but it will be instructive to begin with the method of indeterminate coefficients. In the first place we have the form \(a\) of weight 0, which is annihilated by
\[V=2a^2\partial_b+5ab\partial_c+(6ac+3b^2)\partial_d+(7ad+7bc)\partial_e+\ldots.\]
For weight 1 there is no pure reciprocant. We could not make \(R=\lambda a^{i-1}b\), for then \(VR=2\lambda a^{i+1}\), which cannot vanish unless \(\lambda=0\) and consequently \(R=0\).

To find the Protomorph of extent 2, assume \(R=\lambda ac+\mu b^2\); then
\[VR=4\mu a^2b+5\lambda a^2b=(4\mu+5\lambda)a^2b.\]

Hence \(\lambda\) and \(\mu\) are proportional to \(4\) and \(-5\), and we may write
\[R=4ac-5b^2.\]

For extent 3, assuming \(R=\lambda a^2d+\mu abc+\nu b^3\), we have
\[VR=2\mu a^3c+6\nu a^2b^2+5\mu a^2b^2+6\lambda a^3c+3\lambda a^2b^2,\]
which vanishes when
\[2\mu+6\lambda=0,\quad 6\nu+5\mu+3\lambda=0.\]

We may therefore write \(\lambda=1\), \(\mu=-3\), \(\nu=2\), and thus obtain
\[R=a^2d-3abc+2b^3.\]

For extent 4 the table of minimum degrees indicates the existence of a protomorph of degree 3. To find its value we assume
\[R=\kappa a^2e+\lambda abd+\mu ac^2+\nu b^2c.\]

Operating with \(V\), we find
\[\begin{array}{rccc} & a^3d & a^2bc & ab^3 \\ VR= & 2\lambda & 4\nu & . \\ & . & 10\mu & 5\nu \\ & . & 6\lambda & 3\lambda \\ & 7\kappa & 7\kappa & . \end{array}\]

In order that \(VR\) may vanish, we must have
\[2\lambda+7\kappa=0,\quad 4\nu+10\mu+6\lambda+7\kappa=0,\text{ and }5\nu+3\lambda=0.\]

To avoid fractions, let \(\kappa=50\); then \(\lambda=-175\), \(\nu=105\), and \(\mu=28\); thus,
\[R=50a^2e-175abd+28ac^2+105b^2c;\]
whereas, the protomorph of extent 4 for Invariants is \(ae-4bd+3c^2\). There is no reciprocant of degree 2 weight 4 to correspond to this.

\ShortRule
\NFolio{S4}{394}\Head{LECTURE XVI.}
By using the generator for pure reciprocants instead of the annihilator \(V\), we readily obtain the protomorph of extent 5 and of the fourth degree whose existence is indicated in the previously given table of minimum degrees. We have only to operate on the protomorph of degree 3 and extent 4 with
\[G=4(ac-b^2)\partial_b+5(ad-bc)\partial_c+6(ae-bd)\partial_d+7(af-be)\partial_e+\ldots\]

Thus,
\[\begin{aligned}&G(50a^2e-175abd+28ac^2+105b^2c)\\&=4(ac-b^2)(-175ad+210bc)\\&+5(ad-bc)(56ac+105b^2)\\&+6(ae-bd)(-175ab)\\&+7(af-be)(50a^2).\end{aligned}\]

Rejecting the numerical factor 35, which is common to all the terms in the result, and at the same time writing the terms themselves in reverse order, we have
\[\begin{aligned}&10a^2(af-be)-30ab(ae-bd)+(ad-bc)(8ac+15b^2)+4(ac-b^2)(-5ad+6bc)\\&=10a^3f-40a^2be-12a^2cd+65ab^2d+16abc^2-39b^3c,\end{aligned}\]
which is the protomorph in question.

The form just found is irreducible, as indeed it ought to be, since the minimum degree for extent 5 is greater than that for extent 4 by unity, which exactly corresponds with the unit increase of degree due to the operation of \(G\). But if we use \(G\) to generate a protomorph of extent 4 from that of extent 3, the resulting form will be reducible. In fact
\[\begin{aligned}&G(a^2d-3abc+2b^3)\\&=4(ac-b^2)(-3ac+6b^2)+5(ad-bc)(-3ab)+6(ae-bd)a^2\\&=3(2a^3e-7a^2bd-4a^2c^2+17ab^2c-8b^4).\end{aligned}\]

If now we write
\[\begin{gathered}ac-\frac{5}{4}b^2=M,\\a^2d-3abc+2b^3=A,\\a^3e-\frac{7}{2}a^2bd-2a^2c^2+\frac{17}{2}ab^2c-4b^4=B,\end{gathered}\]
we have shown that
\[GA=6B.\]

But
\[\begin{aligned}50B+128M^2&=25(2a^3e-7a^2bd-4a^2c^2+17ab^2c-8b^4)+8(4ac-5b^2)^2\\&=a(50a^2e-175abd+28ac^2+105b^2c);\end{aligned}\]
so that \(B\) is reducible, being expressible as a rational integral function of \(a\), \(M\), and the previously obtained protomorph of degree 3 and extent 4.

\NFolio{S4}{395}The general theory of the generator \(G\) is contained in that of the differentiation of absolute reciprocants, in which, if \(\mu=3i+w\), where \(w\) is the weight and \(i\) the degree of any pure reciprocant \(R\), we have
\[\frac{R}{a^{\frac{\mu}{3}}}=\pm\frac{R_1}{a_1^{\frac{\mu}{3}}},\]
and, consequently,
\[\frac{d}{dx}\left(\frac{R}{a^{\frac{\mu}{3}}}\right)=\pm\frac{dy}{dx}.\frac{d}{dy}\left(\frac{R_1}{a_1^{\frac{\mu}{3}}}\right),\]
where \(R_1\) and \(a_1\) are what \(R\) and \(a\) become when \(x\) and \(y\) are interchanged. Hence
\[\frac{a\frac{dR}{dx}-\frac{\mu}{3}R\frac{da}{dx}}{a^{\frac{\mu}{3}+1}},\]
and therefore also the numerator of this fraction is a reciprocant.

Remembering that
\[\frac{da}{dx}=3b,\quad\frac{db}{dx}=4c,\quad\frac{dc}{dx}=5d, \ldots,\]
the numerator may be written
\[a\frac{dR}{dx}-\mu bR=GR.\]

The ordinary expression for \(G\) is found by writing
\[\begin{aligned}a\frac{d}{dx}-\mu b=&a(3b\partial_a+4c\partial_b+5d\partial_c+\ldots)\\-&b(3a\partial_a+4b\partial_b+5c\partial_c+\ldots).\end{aligned}\]

If the actual extent of \(R\) is \(j\), that of \(GR\) is \(j+1\); for the operation of \(G\) introduces an additional letter. Both the weight and degree are also increased by unity. Thus, the type of \(R\) being \(w\); \(i\), \(j\), that of \(GR\) is
\[w+1; i+1, j+1.\]
Suppose the weight of \(R\) to be equal to its actual extent; then \(R\) is a protomorph of the type \(j\); \(i\), \(j\), and \(GR\), whose type is \(j+1\); \(i+1\), \(j+1\), is also a protomorph. This proves the existence of protomorphs for every possible extent. Starting with the form \(4ac-5b^2\) we obtain, by successive eduction, a series of protomorphs of the type \(j\); \(j\), \(j\) for which the general expression is
\[G^{j-2}(4ac-5b^2),\]
where \(j\) has any of the values \(2\), \(3\), \(4\), \(\ldots\).

If \(R\) is a protomorph of minimum degree, \(GR\) (if irreducible) will also be a protomorph of minimum degree. Hence the minimum degree can never increase by more than one unit when the extent is increased by unity.

\NFolio{S4}{396}The second educt \(G^2R\) is always reducible; for
\[\begin{aligned}G^2R&=\left\{a\frac{d}{dx}-(\mu+4)b\right\}\left(a\frac{d}{dx}-\mu b\right)R\\&=\left\{a^2\frac{d^2}{dx^2}-(2\mu+1)ab\frac{d}{dx}-4\mu ac+\mu(\mu+4)b^2\right\}R.\end{aligned}\]

Combining this with \(M=ac-\frac{5}{4}b^2\), we have
\[5G^2R+4\mu(\mu+4)MR=a\left\{5a\frac{d^2}{dx^2}-5(2\mu+1)b\frac{d}{dx}+4\mu(\mu-1)c\right\}R,\]
where the right-hand side is divisible by \(a\), showing that the degree of \(G^2R\) is always depressible by unity. \(R\) being a protomorph of degree \(i\) and extent \(j\),
\[\left\{5a\frac{d^2}{dx^2}-5(2\mu+1)b\frac{d}{dx}+4\mu(\mu-1)c\right\}R\]
is one of degree \(i+1\) and extent \(j+2\). Hence we may conclude that an increase in the minimum degree for protomorphs cannot be immediately followed by another increase; for, if this were possible, the minimum degree for extent \(j+2\) would be \(i+2\), instead of being \(i+1\) at most.

This conclusion is in accordance with the sequence of the values of \(i\) in the table of minimum degrees, and as far as it goes confirms the exactitude of the formula \((w; i, j)-(w-1; i+1, j)\) for the number of pure reciprocants which was assumed in calculating the table.

The method previously employed to prove that every invariant is a rational integral function of protomorphs, or such function divided by a power of \(a\), may be very easily extended to the case of reciprocants.

In the first place, it is obvious that every rational integral function of the letters \(a\), \(b\), \(c\), \(d\), \(\ldots\) is by successive substitutions reducible to the form
\[a^{-\theta}\Phi(a, b, P_2, P_3, P_4, \ldots P_j),\]
where \(P_j\) means the protomorph of extent \(j\).

Let any reciprocant \(R\) be put under this form; then
\[a^{\theta}R=\Phi(a, b, P_2, P_3, P_4, \ldots P_j),\]
and, consequently,
\[V(a^{\theta}R)=\frac{d\Phi}{da}Va+\frac{d\Phi}{db}Vb+\frac{d\Phi}{dP_2}VP_2+\ldots+\frac{d\Phi}{dP_j}VP_j.\]

Now, \(V\) annihilates \(R\), \(a\), \(P_2\), \(P_3\), \(\ldots\) \(P_j\), since these are all pure reciprocants. Hence the above identity reduces to \(\frac{d\Phi}{db}Vb=0\), from which (since \(Vb\) does not vanish) we conclude that \(\Phi\) does not contain \(b\) explicitly. Thus,
\[a^{\theta}R=\Phi(a, P_2, P_3, P_4, \ldots P_j),\]
and the theorem is established for reciprocants.

\NFolio{S4}{397}The Protomorphs for Reciprocants as far as extent 8 are as follows:
\[\begin{aligned}P_2&=4ac-5b^2,\\P_3&=a^2d-3abc+2b^3,\\P_4&=50a^2e-175abd+28ac^2+105b^2c,\\P_5&=10a^3f-40a^2be-12a^2cd+65ab^2d+16abc^2-39b^3c,\\P_6&=14a^2g-63abf-1350ace+1782b^2e+1470ad^2-4158bcd+2310c^3,\\P_7&=7a^3h-35a^2bg-539a^2cf+735ab^2f+605a^2de+306abce-1485b^3e\\&\quad-2135abd^2+1001ac^2d+3465b^2cd-1925bc^3,\\P_8&=420a^3i-2310a^2bh-25648a^2cg+9240a^2df+21780a^2e^2+36680ab^2g\\&\quad+85386abcf-191730abde-59220ac^2e+120540acd^2\\&\quad-126945b^3f+252126b^2ce+169260b^2d^2-419034bc^2d\\&\quad+129360c^4.\end{aligned}\]

The work necessary for obtaining the first four of these, \(P_2\), \(P_3\), \(P_4\), \(P_5\), has been fully set out. Since \(P_4\) is of degree 3, its second educt, \(G^2P_4\), is of degree 5 and its reduced second educt of degree 4. A linear combination of this with a form whose leading term is \(a^2ce\) becomes divisible by \(a\) and gives \(P_6\); but as this requires the preliminary calculation of the form \((a^2ce)\), it is simpler to find \(P_6\) directly by the method of indeterminate coefficients, and thence by eduction to get \(P_7\) and \(P_8\). Thus (to a numerical factor \emph{près}) \(P_7\) is the educt and \(P_8\) the reduced second educt of \(P_6\). Beyond this point the calculation of protomorphs has not at present been carried.

Referring to the table which gives the minimum degree and multiplicity for a Protomorph of any extent, we see that the multiplicity exceeds unity when the extent \(j=>8\), and is exactly equal to 2 when \(j=8\), \(11\), or \(21\).

Hence the protomorphs as far as \(P_7\) inclusive are unique; but there are two forms of extent 8 and degree 4, any linear combination of which (provided it contains the term \(a^3i\)) may be regarded as a protomorph. One of these forms is \(P_8\), whose value is given above; the other is a linear combination of \(P_8\) with a form, whose leading term is \(a^2cg\), hereafter to be set forth.

The irreducible forms for extent 2 are \(a\) and \(P_2\); every other form must be simply a power of \(P_2\) multiplied by a power of \(a\). We proceed to the calculation of all the Irreducible Forms for the extents 3 and 4 respectively. When \(j=3\), we may combine the protomorphs
\[4ac-5b^2\]
and
\[a^2d-3abc+2b^3\]
with one another.

Adding 125 times the square of the latter to 4 times the cube of the former and dividing by \(a\), there results the form
\[125a^3d^2-750a^2bcd+500b^3d\Sic{351}+256a^2c^3+165ab^2c^2-300b^4c.\] \NFolio{S4}{398}This form is analogous to the discriminant of the cubic, but is of a higher degree by one unit. Its type is \(6\); \(5\), \(3\), whereas that of the discriminant is \(6\); \(4\), \(3\).

In the case of invariants, we have to combine \(ac-b^2\) with \(a^2d-3abc+2b^3\). The square of the second, added to 4 times the cube of the first, gives
\[a^4d^2-6a^3bcd+4a^2b^3d+9a^2b^2c^2-12ab^4c+4b^6+4a^3c^3-12a^2b^2c^2+12ab^4c-4b^6.\]
Here the term \(12ab^4c\) is nullified by \(-12ab^4c\), so that the result contains \(a^2\), the other factor being the discriminant
\[a^2d^2-6abcd+4b^3d+4ac^3-3b^2c^2,\]
which is of the type \(6\); \(4\), \(3\).

We may show \emph{à priori}, assuming the problematical but highly probable formula \((w; i, j)-(w-1; i+1, j)\), that the type \(6\); \(4\), \(3\) does not belong to any reciprocant.

For, as seen in the partitionments set out below,
\[(6; 4, 3)-(5; 5, 3)=5-5=0\]
\[\begin{array}{ll}3.3 & 3.2 \\ 3.2.1 & 3.1.1 \\ 3.1.1.1 & 2.2.1 \\ 2.2.2 & 2.1.1.1 \\ 2.2.1.1 & 1.1.1.1.1 \end{array}\]

We can by no other means combine the protomorphs with one another or with the Quasi-Discriminant \((125a^3d^2\ldots)\) so as to obtain additional fundamental forms. Every Rational Integral Pure Reciprocant of extent 3 is therefore necessarily a rational integral function of the four forms
\[\begin{array}{lll}\text{deg. wt.} & & \\ 1.0 & a, & \\ 2.2 & 4M & =4ac-5b^2, \\ 3.3 & A & =a^2d-3abc+2b^3, \\ 5.6 & (a^3d^2) & =125a^3d^2-750a^2bcd+500b^3d\Sic{352}+256a^2c^3+165ab^2c^2-300b^4c. \end{array}\]

These are connected by a syzygy of degree-weight \(6.6\), namely
\[125A^2+256M^3=a(a^3d^2),\]
analogous to the syzygy of the same degree-weight, in the Theory of the Binary Cubic, which connects the Discriminant with \(a\) and the Protomorphs of extent 2 and 3.

It will be clearly seen from an inspection of the fundamental forms that there is no law for the coefficients of Reciprocants akin to that of their algebraical sum being zero in Invariants.

\ShortRule
\NFolio{S4}{399}\Head{LECTURE XVII.}
The fundamental reciprocants for extent 3, given in the last lecture, agree with the irreducible invariants of a binary cubic both in number and type, with the single exception that the degree of the cubic discriminant is lower by unity than that of the reciprocant corresponding to it. When the extent is raised to 4, both the discriminant and its analogue cease to rank among the irreducible forms, the former being expressible as a rational integral function of invariants of lower degree, and the latter as a similar function of reciprocants. But the increase of extent introduces three additional reciprocants whose leading terms are \(a^2e\), \(a^2ce\) and \(a^3e^2\), whereas the additional invariants are only two in number and begin with \(ae\) and \(ace\) respectively.

The irreducible reciprocants of extent 4 are as follows:
\[\begin{array}{lll}\text{deg. wt.} & & \\ 1.0 & a, & \\ 2.2 & 4M & =4ac-5b^2, \\ 3.3 & A & =a^2d-3abc+2b^3, \\ 3.4 & P_4 & =50a^2e-175abd+28ac^2+105b^2c\FnM{en420}, \\ 4.6 & (a^2ce) & =800a^2ce-1000ab^2e-875a^2d^2+2450abcd-1344ac^3-35b^2c^2, \\ 5.8 & (a^3e^2) & =625a^3e^2-4375a^2bde-49700a^2c^2e+128625ab^2ce-78750b^4e \\ & & \quad+55125a^2cd^2-61250ab^2d^2-156800abc^2d+183750b^3cd \\ & & \quad+84868ac^4-102165b^2c^3. \end{array}\]\FnT{en420}{\(P_4\) is the protomorph of minimum degree; the other protomorph, \(B\), which will be used when we treat of Principiants, is, when expressed in terms of the irreducible forms, \[B=\frac{1}{50}(aP_4-128M^2).\]}

The similar list of invariants for the quartic is
\[\begin{array}{ll}\text{deg. wt.} & \\ 1.0 & a, \\ 2.2 & ac-b^2, \\ 3.3 & a^2d-3abc+2b^3, \\ 2.4 & ae-4bd+3c^2, \\ 3.6 & ace-b^2e-ad^2+2bcd-c^3. \end{array}\]

To obtain the fundamental forms of extent 4 we have to combine \(M\), \(A\) and the Quasi-Discriminant
\[(a^3d^2)=125a^3d^2-750a^2bcd+500ab^3d+256a^2c^3+165ab^2c^2-300b^4c\]
with the additional Protomorph
\[P_4=50a^2e-175abd+28ac^2+105b^2c\] \NFolio{S4}{400}in such a manner that the combination contains a factor \(a\). The removal of this factor gives rise to a form of lower degree, and the process is repeated as often as possible.

Calling that portion of any form which does not contain \(a\) its residue, the residue of \(4M\) is \(-5b^2\), that of \((a^3d^2)\) being \(-300b^4c\), and that of \(P_4\) being \(105b^2c\). Thus
\[16MP_4-7(a^3d^2)\]
contains the factor \(a\), and leads to \((a^2ce)\) of the type \(6\); \(4\), \(4\), which is the analogue to the Catalecticant
\[\begin{vmatrix}a & b & c \\ b & c & d \\ c & d & e \end{vmatrix}.\]

The form \((a^3d^2)\) now ceases to be a groundform (\(=\) irreducible form) and is replaced by the Quasi-Catalecticant \((a^2ce)\), for
\[(a^3d^2)=\frac{16}{7}MP_4-\frac{1}{7}a(a^2ce).\]
Similarly, the Cubic Discriminant, a groundform \emph{quâ} the letters \(a\), \(b\), \(c\), \(d\), becomes reducible when a new letter, \(e\), is introduced, and is then replaced by the Catalecticant.

We now come to an extra form which has no analogue in invariants. The residue of the Quasi-Catalecticant \((a^2ce)\) is \(-35b^2c^2\), and consequently
\[P_4^2-252M(a^2ce)\]
divides by a numerical multiple of \(a\) (as it happens by \(4a\)) and yields the form \((a^3e^2)\), whose type is \(8\); \(5\), \(4\).

Here the deduction of new fundamental forms comes to an end on account of the appearance of \(e\) in the residue of \((a^3e^2)\). It would have ended sooner but for the apparently accidental non-appearance of the term \(b^3d\) (of the same type \(6\); \(4\), \(4\) as \(b^2c^2\)) in the residue of \((a^2ce)\). Had this term appeared, no combination could have been made leading to a new groundform after \((a^2ce)\). We are able to show from \emph{à priori} considerations that it cannot exist.

For the arguments in the annihilator \(V\), up to \(\partial_e\) inclusive, are
\[a^2\partial_b, ab\partial_c, ac\partial_d, b^2\partial_d, ad\partial_e,\text{ and }bc\partial_e.\]

If, now, the term \(\mu b^3d\) were to form part of a Pure Reciprocant, \(b^2\partial_d\) operating upon it would give \(\mu b^5\); but every other portion of the operator would necessarily give terms containing one or other of the letters \(a\), \(c\). Since such terms cannot destroy \(\mu b^5\), we must have \(\mu b^5=0\). Hence the term in question is necessarily non-existent.

\NFolio{S4}{401}The method of combining the protomorphs which we have followed shows that the fundamental reciprocants of extent 4 are connected \emph{inter se} by the two relations or syzygies
\[\begin{gathered}7(256M^3+125A^2)-16aMP_4+a^2(a^2ce)=0,\\P_4^2-252M(a^2ce)-4a(a^3e^2)=0.\end{gathered}\]

The invariants of the binary quartic are connected by only one syzygy, similar to the first of these; the second has no analogue in the theory of Invariants. It has been shown that the irreducible reciprocants of extent 3 are connected by the syzygy
\[256M^3+125A^2-a(a^3d^2)=0.\]
Substituting in this for the Quasi-Discriminant \((a^3d^2)\) its value expressed in terms of the fundamental forms of extent 4, by means of the equation
\[16MP_4-7(a^3d^2)=a(a^2ce),\]
we obtain the first of the above syzygies. By a precisely similar substitution, the syzygy connecting the invariants of the quartic is derived from the one which connects the invariants of the cubic.

Every reciprocant of extent 4 is a rational integral function of the six fundamental forms given in the table; and, by means of the syzygies, powers, but not products, of \(A\) and \(P_4\) can be removed from this function. For the first syzygy gives \(A^2\) and the second gives \(P_4^2\) as a rational integral function of the four remaining forms \(a\), \(M\), \((a^2ce)\), and \((a^3e^2)\). Hence every reciprocant of extent 4 is of one or other of the forms
\[\Phi, A\Phi, P_4\Phi, AP_4\Phi,\]
where \(\Phi\) does not contain either \(A\) or \(P_4\), but is a rational integral function of the other four fundamental forms.

Let the four forms which appear in \(\Phi\) occur raised to the powers \(\kappa\), \(\lambda\), \(\mu\), \(\nu\), respectively, in one of its terms. Since the degree-weights of these four forms are
\[1.0, 2.2, 4.6\text{ and }5.8,\]
any such term may be represented by
\[a^{\kappa}(a^2x^2)^{\lambda}(a^4x^6)^{\mu}(a^5x^8)^{\nu}.\]
Thus the totality of the terms in \(\Phi\) will be represented by
\[\Sigma a^{\kappa}(a^2x^2)^{\lambda}(a^4x^6)^{\mu}(a^5x^8)^{\nu}=\frac{1}{(1-a)(1-a^2x^2)(1-a^4x^6)(1-a^5x^8)}.\]

Now, \(A\), \(P_4\) and \(AP_4\) have the degree-weights
\[3.3, 3.4\text{ and }6.7,\]
and consequently the totality of terms in
\[\Phi, A\Phi, P_4\Phi\text{ and }AP_4\Phi\] \NFolio{S4}{402}(that is, the totality of the pure reciprocants of extent 4) will be represented by
\[\begin{aligned}&(1+a^3x^3+a^3x^4+a^6x^7)\Sigma a^{\kappa}(a^2x^2)^{\lambda}(a^4x^6)^{\mu}(a^5x^8)^{\nu}\\&\quad=\frac{1+a^3x^3+a^3x^4+a^6x^7}{(1-a)(1-a^2x^2)(1-a^4x^6)(1-a^5x^8)}.\end{aligned}\]

Hence the number of Pure Reciprocants of the type \(w\); \(i\), \(4\) is the coefficient of \(a^ix^w\) in the expansion of a fraction whose numerator is
\[1+a^3x^3+a^3x^4+a^6x^7,\]
with the denominator
\[(1-a)(1-a^2x^2)(1-a^4x^6)(1-a^5x^8).\]
This fraction is called the Representative Form of the Generating Function, in contradistinction to the Crude Form, which is a fraction with the numerator
\[1-a^{-1}x,\]
having for its denominator
\[(1-a)(1-ax)(1-ax^2)(1-ax^3)(1-ax^4).\]
The crude form expresses the fact that the number of pure reciprocants of the type
\[w; i, j\]
is
\[(w; i, j)-(w-1; i+1, j).\]
Its numerator is \(1-a^{-1}x\) for all extents; for the general case in which the extent is \(j\), its denominator consists of the \(j+1\) factors
\[(1-a)(1-ax)(1-ax^2)\ldots(1-ax^j).\]

The removal of the negative terms [corresponding to cases in which \((w; i, j)<(w-1; i+1, j)\)] from the crude form would give either the representative form or one equivalent to it, according as the representative form is or is not in its lowest terms. In the parallel theory of Invariants the terms to be rejected are those for which \(ij-2w<0\); but we do not at present know of any similar criterion for reciprocants, and are thus unable to pass directly from the crude to the representative form of their generating function.

Knowing both the crude and the representative form for reciprocants of extent 4, we may verify that the difference between these two forms of the generating function is omninegative. It will be found that
\[\begin{aligned}&\frac{1-a^{-1}x}{(1-a)(1-ax)(1-ax^2)(1-ax^3)(1-ax^4)}\\&\quad=\frac{1+a^3x^3+a^3x^4+a^6x^7}{(1-a)(1-a^2x^2)(1-a^4x^6)(1-a^5x^8)}\\&\quad-\frac{1}{(1-ax^2)(1-ax^3)(1-ax^4)}\left(\frac{a^{-1}x+a^2x^5}{1-a^4x^6}+\frac{x^2+a^2x^6}{1-a^5x^8}\right)\\&\quad-\frac{1}{(1-ax^4)(1-a^4x^6)(1-a^5x^8)}\left(\frac{x+a^5x^{10}}{1-ax^2}+\frac{a^3x^5+a^2x^7}{1-ax^3}\right).\end{aligned}\]

\NFolio{S4}{403}Thus the crude form is seen to consist of an omnipositive part, equal to the representative form, and an omninegative part.

There is no difficulty in obtaining the representative form of the generating function for pure reciprocants of extents 2 and 3. In the one case every reciprocant is a rational integral function of two forms of degree-weight, \(1.0\) and \(2.2\) respectively. The generating function is therefore
\[\frac{1}{(1-a)(1-a^2x^2)}.\]
In the other case (that is, for extent 3) every pure reciprocant can be expressed as a rational integral function of four forms, of which the degree-weights are \(1.0\), \(2.2\), \(3.3\) and \(5.6\), no higher power than the first of the form \(3.3\) occurring in the function. Thus the representative form is
\[\frac{1+a^3x^3}{(1-a)(1-a^2x^2)(1-a^5x^6)}.\]

\ShortRule
\Head{LECTURE XVIII.}
The number of Pure Reciprocants of a given degree is finite; the number of Invariants of the same degree is infinite. Thus, for example, we have the well-known series of invariants
\[ac-b^2,\quad ae-4bd+3c^2, \ldots,\]
all of degree 2, but of weights and extents proceeding to infinity. This may be proved from the theory of partitions (see \emph{American Journal of Mathematics}, Vol. \textsc{v}., No. 1, “On Subinvariants,” Excursus on Rational Fractions and Partitions). It will be seen in that article that if \(N(w:i)\) is the number of ways in which \(w\) can be divided into \(i\) parts, and if \(P\) is the least common multiple of \(2\), \(3\), \(4\), \(\ldots\), \(i\), then \(N(w:i)\) can be expressed under the form
\[F(w, i)+F'(w, i, p),\]
where \(p\) is the residue of \(w\) in respect of \(P\).

Writing
\[w+\frac{i(i+1)}{4}=\nu,\]
\(F(w, i)\) is of the form
\[\frac{\nu^{i-1}}{2^2.3^2\ldots(i-1)^2.i}+\ldots,\]
all the succeeding indices of the powers of \(\nu\) in \(F(w, i)\) decreasing by 2, and their coefficients being transcendental functions of \(i\) which involve Bernoulli's Numbers.

In \(F'(w, i, p)\) the highest index of \(\nu\) is one unit less than the number of times that \(i\) is divisible by 2, that is, is \(\frac{i-2}{2}\) or \(\frac{i-3}{2}\), according as \(i\) is even or odd.

\NFolio{S4}{404}Thus, for the partitions of \(w\) into 3 parts, we have the formula
\[N(w:3)=\left\{\frac{\nu^2}{12}-\frac{7}{72}\right\}+\left\{\frac{1}{8}(-1)^{\nu+1}+\frac{1}{9}(\rho_1^{\nu}+\rho_2^{\nu})\right\},\]
where
\[\nu=w+\frac{1+2+3}{2}=w+3.\]

And, for the partitions of \(w\) into 4 parts,
\[\begin{aligned}N(w:4)=\left\{\frac{\nu^3}{144}-\frac{5\nu}{96}\right\}&+\left\{\frac{1}{32}(-)^{\nu+1}\nu+\frac{1}{27}(\rho_1^{\nu+1}+\rho_2^{\nu+1}-\rho_1^{\nu-1}-\rho_2^{\nu-1})\right.\\&\left.-\frac{1}{32}(i_1^{\nu+1}+i_2^{\nu+1}-i_1^{\nu-1}-i_2^{\nu-1})\right\},\end{aligned}\]
where
\[\nu=w+\frac{1+2+3+4}{2}=w+5,\]
and
\[\begin{array}{llll}\rho_1, \rho_2 & \text{are the roots of} & \rho^2+\rho+1 & =0, \\ i_1, i_2 & \text{,,}\quad\text{,,} & i^2+1 & =0; \end{array}\]
in other words, \(\rho_1\) and \(\rho_2\) are primitive cube roots, and \(i_1\), \(i_2\) primitive fourth roots of unity.

The principal term of \(N(w:3)\), regarded as a function of \(w\), is
\[\frac{w^2}{12}=\frac{w^2}{2^2.3},\text{ that of }N(w:4)\text{ being }\frac{w^3}{144}=\frac{w^3}{2^2.3^2.4}.\]

And in general the principal term of \(N(w:i)\) is
\[\frac{w^{i-1}}{2^2.3^2.4^2\ldots(i-1)^2.i}.\]

Hence it follows, from a general algebraical principle, that for all values of \(w\) above a certain limit, which depends on the value of \(i\) and may be determined by the aid of partition tables, \((w; i, \infty)-(w-1; i+1, \infty)\) must become negative.

Ultimately, \(\frac{(w-1; i+1, \infty)}{(w; i, \infty)}=\frac{w}{i(i+1)}\), which must eventually be greater than unity. This shows that beyond a certain value of \(w\) there can be no pure reciprocant, and consequently that the number of pure reciprocants of a given degree \(i\) is finite.

Mr Hammond remarks that the formulae for \(N(w:3)\) and \(N(w:4)\) may, by the substitution of trigonometrical expressions for the roots of unity, accompanied by some easy reductions, be transformed into
\[N(w:3)=\frac{\nu^2}{12}+\frac{1}{4}\sin^2\frac{\nu\pi}{2}-\frac{4}{9}\sin^2\frac{\nu\pi}{3},\]
and
\[N(w:4)=\frac{\nu^3}{144}-\frac{\nu}{12}+\frac{\nu}{16}\sin^2\frac{\nu\pi}{2}+\frac{1}{8}\sin\frac{\nu\pi}{2}-\frac{2}{9\sqrt{3}}\sin\frac{\nu\pi}{3}\Sic{353},\]
where, in the first formula, \(\nu=w+3\), and in the second \(\nu=w+5\). He also obtains the principal term of \(N(w:i)\) from first principles as follows:

\NFolio{S4}{405}The partitions of \(w\) into \(i\) parts may be separated into two sets, the first containing at least one zero part in each of its partitions, the second consisting of partitions in which no zero part occurs.

Suppressing one zero part in each partition of the first set, we see that the number of partitions in which 0 occurs is \(N(w:i-1)\). Diminishing each part by unity in those partitions which contain no zeros, their number is seen to be \(N(w-i:i)\). The sum of these two numbers is \(N(w:i)\), which is the total number of partitions, and consequently
\[N(w:i)=N(w:i-1)+N(w-i:i).\]

Let the principal term of \(N(w:i-1)\) be \(\alpha w^{i-2}\), where \(\alpha\) is independent of \(w\), and write
\[w=ix,\quad N(w:i)=u_x,\quad N(w-i:i)=u_{x-1}.\]

Then
\[u_x-u_{x-1}=\alpha w^{i-2}+\ldots=\alpha i^{i-2}x^{i-2}+\ldots.\]

Hence, by a simple summation, we find
\[u_x=\alpha i^{i-2}\{x^{i-2}+(x-1)^{i-2}+(x-2)^{i-2}+\ldots\}+\ldots.\]

But, since only the principal term of \(u_x\) is required, this summation may be replaced by an integration. Thus the principal term of \(u_x\) is
\[\alpha i^{i-2}\int x^{i-2}dx=\frac{\alpha i^{i-2}x^{i-1}}{i-1}.\]

Restoring
\[w=ix\text{ and }N(w:i)=u_x,\]
we see that the principal term of \(N(w:i)\) is \(\frac{\alpha w^{i-1}}{(i-1)i}\). Thus the principal term of \(N(w:i)\) is found from that of \(N(w:i-1)\) by multiplying it by
\[\frac{w}{(i-1)i}.\]

When \(i=3\), the principal term is \(\frac{w^2}{2^2.3}\); it is therefore \(\frac{w^3}{2^2.3^2.4}\) when \(i=4\); and for the general case it is \(\frac{w^{i-1}}{2^2.3^2.4^2\ldots(i-1)^2.i}\).

The value of \(N(w:i)\) is given in line \(i\) and column \(w\) of the following table:
\[
\]

\NFolio{S4}{406}From an inspection of the tabulated values of \(N(w:i)\) we see that
\[%
\]

Hence for pure reciprocants of indefinite extent, whose degrees are
\[2, 3, 4, 5,\]
the highest possible weights are \(2\), \(6\), \(8\) and \(12\), respectively.

In like manner, from Euler's table, in his memoir “De Partitione Numerorum” (published in 1750), it will be found that
\[%
.\]

Further than this the table, which goes up to \(w=59\), will not enable us to proceed.

The actual number of pure reciprocants of degree \(i\), weight \(w\), and of indefinite extent, is seen in the following table, which gives the value of \(N(w:i)-N(w-1:i+1)\) when positive, blank spaces being left in the table when this difference is zero or negative.

\Center{\textsc{Weight} \(w=\)}
\begingroup\predisplaypenalty=10000\noindent \[%
\]
Thus, for degree 2, there is only one pure reciprocant, namely
\[(ac)=4ac-5b^2.\]
For degree 3 the table shows that, in addition to the compound form
\[a(ac)=a(4ac-5b^2),\]
there are three others whose weights are \(3\), \(4\) and \(6\) respectively.\par\endgroup

These are the three protomorphs,
\[\begin{aligned}(a^2d)&=a^2d-3abc+2b^3,\\(a^2e)&=50a^2e-175abd+28ac^2+105b^2c,\\(a^2g)&=14a^2g-63abf-1350ace+1782b^2e+1470ad^2-4158bcd+2310c^3.\end{aligned}\]

\NFolio{S4}{407}With the above forms and \(a\) we are able to form the following compounds of degree 4:
\[\begin{array}{lccccc} & a^2(ac), & a(a^2d), & (ac)^2, & a(a^2e), & a(a^2g), \\ \text{whose weights are} & 2, & 3, & 4, & 4, & 6. \end{array}\]

The forms of degree 4 and weights 5, 7, 8, and one of the forms of weight 6, cannot be similarly made up of forms of inferior degree, and are therefore groundforms. Three of them are the protomorphs \((a^3f)\), \((a^3h)\) and \((a^3i)\) of weights 5, 7 and 8, whose values were given in Lecture XVI. The groundform of weight 6 is the Quasi-Catalecticant given in the last lecture. All the forms of degree 4 have thus been accounted for except one of the two forms of weight 8, which will be seen to be of extent 6, and to have \(a^2cg\) for its leading term.

We know from Euler's table that \(N(8:4)-N(7:5)=2\); that is,
\[(8; 4, 8)-(7; 5, 8)=2.\]
Now,
\[\begin{aligned}(8; 4, 7)&=N(8:4)-1,\text{ the omitted partition being }8.0.0.0,\\(8; 4, 6)&=N(8:4)-2,\text{ the partition }7.1.0.0\text{ being also left out,}\\(8; 4, 5)&=N(8:4)-4,\left\{\begin{aligned}&\text{for }6.2.0.0\text{ and }6.1.1.0\text{ are excluded from}\\&(8; 4, 5),\text{ but make their appearance in }(8; 4, 6).\end{aligned}\right.\end{aligned}\]
Similarly,
\[\begin{aligned}(7; 5, 7)&=N(7:5),\\(7; 5, 6)&=N(7:5)-1,\\(7; 5, 5)&=N(7:5)-2.\end{aligned}\]
We have, therefore,
\[\begin{aligned}(8; 4, 8)-(7; 5, 8)&=2,\\(8; 4, 7)-(7; 5, 7)&=1,\\(8; 4, 6)-(7; 5, 6)&=1,\\(8; 4, 5)-(7; 5, 5)&=0.\end{aligned}\]

Hence we may draw the following inferences:

(1) No pure reciprocant exists whose type is \(8\); \(4\), \(5\).

(2) The one whose type is \(8\); \(4\), \(6\) must contain the letter \(g\).

(3) No fresh form is found by making the extent 7 instead of 6, so that there is no pure reciprocant of weight 8 and degree 4 whose \emph{actual extent} is 7.

(4) There is a pure reciprocant (the Protomorph whose leading term is \(a^3i\)) whose actual extent is 8.

(5) This, with the one whose actual extent is 6, makes up the two given by \((8; 4, 8)-(7; 5, 8)=2\).

\ShortRule
\NFolio{S4}{408}\Head{LECTURE XIX.}
The following is a complete list of the irreducible reciprocants of indefinite extent for the degrees 2, 3 and 4:
\[\begin{array}{ll}\text{Deg. wt.} & \\ 2.2 & (ac), \\ 3.3 & (a^2d), \\ 3.4 & (a^2e), \\ 3.6 & (a^2g), \\ 4.5 & (a^3f), \\ 4.6 & (a^2ce), \\ 4.7 & (a^3h), \\ 4.8 & (a^3i),\quad(a^2cg). \end{array}\]
The values of all of them except \((a^2cg)\) have been given in previous lectures, and the method of obtaining them sufficiently indicated. Thus \((ac)\), \((a^2d)\), \((a^2e)\), \((a^3f)\), \((a^2g)\), \((a^3h)\) and \((a^3i)\) are the Protomorphs of minimum degree \(P_2\), \(P_3\), \(P_4\), \(P_5\), \(P_6\), \(P_7\) and \(P_8\), respectively; and \((a^2ce)\) is the Quasi-Catalecticant whose value has been set forth in the table of irreducible forms of extent 4. It will be remembered that \((a^2ce)\) was found by combining the Quasi-Discriminant \((a^3d^2)\) with \(P_2P_4\) linearly in such a manner that the combination, which is of the 5th degree, divides by \(a\) and gives \((a^2ce)\) of the 4th degree. If we try to find \((a^2cg)\) by a similar process, it will be necessary to rise as high as the 7th degree, and then to drop down by successive divisions by \(a\) to the fourth.

In fact, since to a numerical factor \emph{près} the residues of
\[P_2,\quad P_3,\quad P_4,\quad P_5\]
are
\[b^2,\quad b^3,\quad b^2c,\quad b^3c,\]
that of
\[P_3P_5\text{ will be }b^6c,\]
and that of
\[P_2^2P_4\text{ will be }b^6c.\]
Thus a linear combination of \(P_3P_5\) and \(P_2^2P_4\) will be divisible by \(a\), and, taking account of the numerical coefficients, we shall find
\[26P_2^2P_4+875P_3P_5\equiv 0\text{ (mod. }a).\]

As a result of calculation, it will be seen that the above combination of the protomorphs divided by \(a\),
\[\frac{1}{a}(26P_2^2P_4+875P_3P_5),\]
has (to a numerical factor \emph{près}) the same residue as \(P_4^2\).

\NFolio{S4}{409}Making a second combination and division by \(a\), we find
\[7\left(\frac{26P_2^2P_4+875P_3P_5}{a}\right)-25P_4^2\equiv 0\text{ (mod. }a)=aS,\text{ suppose.}\]

Then, by actual calculation, the residue of \(S\) is found to be
\[-262500b^4e+612500b^3cd-339080b^2c^3.\]
Two reductions have already been made in obtaining this form \(S\) of the 5th degree. A final combination of \(S\) with \(P_2P_6\) and the form \((a^3e^2)\), whose value was given in a former lecture, enables us to divide out once more by \(a\) and thus get the form \((a^2cg)\) of the 4th degree.

It is the fact that \(P_2P_6\) and \((a^3e^2)\) have residues which are not the same to a numerical factor \emph{près} which necessitates the long calculation above described. No linear combination of \(P_2P_6\) and \((a^3e^2)\) with one another is divisible by \(a\), and it is necessary to find a third form \(S\) a linear combination of which with both \(P_2P_6\) and \((a^3e^2)\) will divide by \(a\).

There is, however, another way of arriving at the form \((a^2cg)\) by using the eductive generator
\[G=4(ac-b^2)\partial_b+5(ad-bc)\partial_c+6(ae-bd)\partial_d+\ldots.\]
Starting with the Quasi-Catalecticant
\[(a^2ce)=800a^2ce-1000ab^2e-875a^2d^2+2450abcd-1344ac^3-35b^2c^2,\]
and operating on it with \(G\), we have
\[\begin{aligned}G(a^2ce)&=4(ac-b^2)(-2000abe+2450acd-70bc^2)\\&+5(ad-bc)(800a^2e+2450abd-4032ac^2-70b^2c)\\&+6(ae-bd)(-1750a^2d+2450abc)\\&+7(af-be)(800a^2c-1000ab^2).\end{aligned}\]
The terms of this expression contain the common numerical factor 10, which may be rejected; thus we have
\[G(a^2ce)=10(a^3cf),\]
where
\[\begin{aligned}(a^3cf)&=560a^3cf-700a^2b^2f-650a^3de-290a^2bce+1500ab^3e\\&+2275a^2bd^2-1036a^2c^2d-3710ab^2cd+1988abc^3+63b^3c^2.\end{aligned}\]
This form \((a^3cf)\) is the first educt of \((a^2ce)\), and is irreducible (but, being of the fifth degree, does not appear in our list, which contains no forms of higher degree than the fourth). Operating on it with \(G\), we obtain the educt of \((a^3cf)\), which is the second educt of \((a^2ce)\). This second educt will be of the 6th degree (its leading term will be \(a^4cg\)), but is reducible to the 5th when combined with
\[(4ac-5b^2)(a^2ce),\]
as we know from the general theorem concerning the reduction of second educts. We shall thus obtain a form \((a^3cg)\), the reduced second educt of \((a^2ce)\), of the 5th degree, and a final combination of \((a^3cg)\) with one or both of \NFolio{S4}{410}the forms \(P_2P_6\) and \((a^3e^2)\) will enable us to divide once more by \(a\) and thus arrive at \((a^2cg)\) of the 4th degree.

By either of these methods we obtain
\[\begin{aligned}(a^2cg)&=1176a^2cg-8085a^2df+7040a^2e^2-1470ab^2g+18963abcf\\&-16940abde-27160ac^2e+26460acd^2-9555b^3f\\&+28098b^2ce+12740b^2d^2-52822bc^2d+21560c^4;\end{aligned}\]
but the second way, besides being more direct, gives us at the same time the value of the irreducible form \((a^3cf)\).

Every Pure Reciprocant is an Invariant of a Binary Quantic whose coefficients \(A\), \(B\), \(C\), \(D\), \(\ldots\) are functions of the original elements \(a\), \(b\), \(c\), \(d\), \(\ldots\) such that
\[\begin{aligned}&VA=0,\\&VB=A,\\&VC=2B,\\&VD=3C,\\&\ldots\end{aligned}\]
and conversely, every Invariant of this Binary Quantic, or of a system of such Binary Quantics, is a Pure Reciprocant.

This is a particular case of the more general theorem, due to Mr Hammond, that if \(\Theta\) is the operator,
\[\phi_1(a)\partial_b+\phi_2(a, b)\partial_c+\phi_3(a, b, c)\partial_d+\ldots,\]
where \(\phi_1\), \(\phi_2\), \(\phi_3\), \(\ldots\) are arbitrary rational integral functions, and if
\[A, B, C, D, \ldots, A', B', C', D', \ldots, A'', B'', C'', \ldots\]
be any rational integral functions of the original letters \(a\), \(b\), \(c\), \(\ldots\) which satisfy the conditions
\[\begin{array}{lll}\Theta A=0, & \Theta A'=0, & \Theta A''=0, \\ \Theta B=A, & \Theta B'=A', & \Theta B''=A'', \\ \Theta C=2B, & \Theta C'=2B', & \Theta C''=2B'', \\ \Theta D=3C, & \Theta D'=3C', & \Theta D''=3C'', \\ \ldots & \ldots & \ldots \end{array}\]
then every invariant in respect to the elements
\[A, B, C, D, \ldots, A', B', C', D', \ldots, A'', B'', C'', D'', \ldots\]
is a rational integral solution of the equation
\[\Theta=0.\]

Obviously, every rational integral solution of \(\Theta=0\) is an invariant in the above elements, so that the converse of the proposition is true. For the only \NFolio{S4}{411}conditions imposed upon \(A\), \(A'\), \(A''\), \(\ldots\) are that they shall be rational integral functions of \(a\), \(b\), \(c\), \(d\), \(\ldots\) annihilated by \(\Theta\). Let
\[\Phi(A, B, C, D, \ldots, A', B', C', D', \ldots, A'', B'', C'', D'', \ldots)\]
be any invariant in the large letters. We have to show that
\[\Theta\Phi=0.\]

Now,
\[\begin{aligned}\Theta\Phi&=\frac{d\Phi}{dA}\Theta A+\frac{d\Phi}{dB}\Theta B+\frac{d\Phi}{dC}\Theta C+\ldots\\&+\frac{d\Phi}{dA'}\Theta A'+\frac{d\Phi}{dB'}\Theta B'+\frac{d\Phi}{dC'}\Theta C'+\ldots\\&+\ldots\end{aligned}\]

Hence, writing for \(\Theta A\), \(\Theta B\), \(\Theta C\), \(\ldots\), their values given above, we have
\[\begin{aligned}\Theta\Phi&=(A\partial_B+2B\partial_C+3C\partial_D+\ldots)\Phi\\&+(A'\partial_{B'}+2B'\partial_{C'}+3C'\partial_{D'}+\ldots)\Phi\\&+\ldots\\&=0\text{ (since }\Phi\text{ is an invariant);}\end{aligned}\]
which proves the proposition.

Confining our attention to a single set of letters, the Binary Quantic
\[(A, B, C, \ldots J, K, L\Qbr x, y)^n,\]
whose coefficients are formed from one another by the successive operation of \(\Theta\) as above, may be called a Quasi-Covariant; and it will follow immediately from the Theory of Binary Forms that every Covariant of a Quasi-Covariant is itself a Quasi-Covariant, and that every Invariant of any Quasi-Covariant (or system of Quasi-Covariants) is an Invariant in respect to the letters \(A\), \(B\), \(C\), \(\ldots\), and therefore, by what precedes, a rational integral solution of \(\Theta=0\).

Writing the terms of
\[(A, B, C, \ldots J, K, L\Qbr x, y)^n\]
in reverse order, we have
\[Ly^n+nKxy^{n-1}+\frac{n(n-1)}{1.2}Jx\Sic{354}y^{n-2}+\ldots+Ax^n,\]
where
\[\Theta L=nK,\quad\Theta K=(n-1)J, \ldots\Theta A=0.\]

Thus the Quasi-Covariant may be written
\[Ly^n+\Theta Lxy^{n-1}+\frac{\Theta^2L}{1.2}x^2y^{n-2}+\ldots+\frac{\Theta^nL}{1.2.3\ldots n}x^n=y^n\left(e^{\frac{x\Theta}{y}}\right)L,\]
where \(\Theta^{n+1}L=0\).

This is the general symbolic expression for a Quasi-Covariant. An example of a Quasi-Covariant has already been given in Lecture II., \NFolio{S4}{412}where it was stated, and afterwards proved, that the reciprocal of the \(n\)th modified derivative could be put under the form
\[-t^{-n-3}\left(e^{-\frac{V}{t}}\right)a_n.\]

The numerator of this reciprocal expression, which may be called the reciprocal function, is
\[t^n\left(e^{-\frac{V}{t}}\right)a_n,\]
which is identical with the general expression
\[y^n\left(e^{\frac{x\Theta}{y}}\right)L,\]
if
\[x=-1,\quad y=t,\quad L=a_n\text{ and }\Theta=V.\]
Hence every Invariant of the reciprocal function is a Pure Reciprocant.

This property of the reciprocal function was discovered independently by Mr C. Leudesdorf, who published his results in the \emph{Proceedings of the London Mathematical Society} (Vol. \textsc{xvii}. p. 208). Mr Hammond's results were given in two letters to me dated January 15th and January 20th, 1886, and were briefly alluded to by him at a meeting of the London Mathematical Society. They are here published for the first time.

Recalling the form of the operator
\[\Theta=\phi_1(a)\partial_b+\phi_2(a, b)\partial_c+\phi_3(a, b, c)\partial_d+\ldots,\]
where \(\phi_1\), \(\phi_2\), \(\phi_3\), \(\ldots\) are rational integral functions, we can form a Quasi-Covariant of extent \(j\) by a finite number of successive operations on a single letter of that extent.

To fix the ideas, take the letter \(d\) of extent 3, and operate on it with \(\Theta\); then
\[\Theta d=\phi_3(a, b, c).\]

Since \(\phi_1\), \(\phi_2\), \(\phi_3\), \(\ldots\) are by definition rational integral functions, we can, by operating a finite number of times with \(\Theta\), remove first \(c\) and then \(b\) from \(\phi_3(a, b, c)\), and thus obtain
\[\Theta^nd=\text{funct. }a,\]
where \(n\) denotes a finite number of operations. Since \(\Theta a=0\), we have
\[\Theta^{n+1}d=0.\]

In this manner we form the Quasi-Covariant of the \(n\)th order
\[y^n\left(e^{\frac{x\Theta}{y}}\right)d.\]

If \(\phi_2\), \(\phi_3\), \(\phi_4\), \(\ldots\) do not contain higher powers than the first of the last letter in each, the order of the above Quasi-Covariant will be the same as its extent. This is the case with the reciprocal function, which is a co-reciprocant (that is, a Quasi-Covariant relative to \(V\)).

\NFolio{S4}{413}Ex.
\[y^2\left(e^{\frac{xV}{y}}\right)c=cy^2+Vcxy+\frac{V^2c}{1.2}x^2=cy^2+5abxy+5a^3x^2.\]

The discriminant of this is the pure reciprocant
\[5a^2\left(ac-\frac{5b^2}{4}\right).\]

As an additional example, consider the pair of linear co-reciprocants
\[\begin{gathered}4a(4ac-5b^2)x+(5ad-7bc)y,\\50a(a^2d-3abc+2b^3)x+(25abd-32ac^2+5b^2c)y.\end{gathered}\]

The resultant of this pair is
\[2a(125a^3d^2-750a^2bcd+500ab^3d+256a^2c^3+165ab^2c^2-300b^4c),\]
that is, is the Quasi-Discriminant multiplied by \(2a\).

\ShortRule
\Head{LECTURE XX}
\Center{“Quintessenced into a finer substance.”---\emph{Drummond of Hawthornden.}}
Before proceeding with the proper subject of this day's lecture, I should like to mention a geometrical theorem which has fallen in my way, and which, \emph{inter alia}, gives an immediate proof of the existence of 27 straight lines on a general cubic surface. It is proved by means of a Lemma (itself of quasi-geometrical origin) which finds its principal application in an extension of Bring's or Tschirnhausen's method, and shows how any number of specified terms, reckoning from either end, can be taken away from any equation of a sufficiently high degree\Fn{I recover all Hamilton's results contained in his Report to the British Association, 1836, “On Jerrard's Method,” in a much more clear and concise manner, and make important additions to his theory.}.

Subjectively speaking, I was led to the Lemma by considering the question, closely connected with Differential Invariants, of the method of depriving a linear differential equation of several terms.

Let \(\phi\) be a cubic and \(u\) a linear function in \(x\), \(y\), \(z\), \(t\), say
\[\begin{aligned}\phi&=ax^3+\ldots+fx^2y+\ldots,\\u&=lx+my+nz+pt.\end{aligned}\]

Then, if \(\psi\) is a scroll which contains all the straight lines on \(\phi+\lambda u^3\), when the parameter \(\lambda\) has any arbitrary numerical value from \(+\infty\) to \(-\infty\), I prove that
\[\psi=\phi^2A+\phi u^3B+u^6C,\] \NFolio{S4}{414}where
\[\begin{array}{lrl}\psi\text{ is of the degree} & 15 & \text{in the variables }x, y, z, t, \\ \ldots & 6 & \text{in the coefficients }(l, m, n, p)\text{ of }u, \\ \ldots & 11 & \ldots(a, \ldots)\text{ of }\phi. \end{array}\]
\[\begin{array}{lrrl}\text{Or, more briefly, in} & x & l & a \\ \psi\text{ is of degree} & 15 & 6 & 11,\text{ and consequently} \\ C\ldots & 9 & 0 & 11. \end{array}\]

The intersections of \(\phi\) with \(\psi\) are its intersections with \(u^6\) and with \(C\), of which the intersections with the arbitrary plane \(u^6\) are clearly foreign to the question, but the cubic \(\phi\) and the \(9^cC\) intersect in 27 straight lines, which are the 27 ridges on \(\phi\).

\(C\) is identical with the covariant found by Clebsch and given in Salmon's \emph{Geometry of Three Dimensions} at the end of the chapter on Cubic Surfaces. It may with propriety be called the Clebschian.

By giving the parameter \(\lambda\) (which occurs in \(\phi+\lambda u^3\)) an infinitesimal variation, it is easily proved that
\[B=-2EC,\quad A=E^2C,\quad E^3C=0,\]
where \(E\) is the operator \(l^3\partial_a+\ldots+3l^2m\partial_f+\ldots\), which may be simply and completely defined by its property of changing the general cubic \(\phi\) into \((lx+my+nz+pt)^3\).

The equation \(E^3C=0\) expresses a new property of the Clebschian: it shows that if \(a\), \(f\) are the coefficients of \(x^3\) and any other term in \(\phi\) containing \(x^2\), neither \(a^3\) nor \(a^2f\) can occur in any one of the terms of \(C\). Defining a principal term in \(\phi\) as one which contains the cube of one of the variables, and a term adjacent to it as one which contains the square of the same variable, this is equivalent to saying that neither the cube of the coefficient of a principal term nor its square multiplied by the coefficient of any adjacent term can appear in any of the terms of \(C\).

An interesting special case of the general theorem is when the arbitrary plane \(u\) is taken to be one of the planes of reference, say \(u=x\). Then
\[l=1,\quad m=0,\quad n=0,\quad p=0,\]
and the operator \(E\) becomes simply \(\frac{d}{da}\). Thus we learn that
\[\phi^2\frac{d^2C}{da^2}-2x^3\phi\frac{dC}{da}+x^6C\]
is a Scroll of the fifteenth order which contains all the Ridges on
\[\phi+\lambda x^3\]
for any arbitrary value of the parameter \(\lambda\).

It also contains 6 times over the curve of intersection of \(\phi=0\) with \(x=0\).

\NFolio{S4}{415}I now propose to give the substance, with a brief commentary, of some very interesting letters I have recently received from Capt. MacMahon. I abstain from giving a proof of his results, as I am informed that he intends to do this himself at an early meeting of the London Mathematical Society.

Using \(V\) to signify the Reciprocant Annihilator and \(\Omega\) the Annihilator of Invariants, we have studied the properties of
\[V\frac{d}{dx}-\frac{d}{dx}V\]
and those of
\[\Omega\frac{d}{dx}-\frac{d}{dx}\Omega.\]
These may be written in the form
\[\begin{vmatrix}V & \frac{d}{dx} \\ V & \frac{d}{dx} \end{vmatrix}\quad\begin{vmatrix}\Omega & \frac{d}{dx} \\ \Omega & \frac{d}{dx} \end{vmatrix},\]
and may be called alternants to \(V\), \(\frac{d}{dx}\) and to \(\Omega\), \(\frac{d}{dx}\) respectively.

It has been shown in Lecture VII. that
\[V\frac{d}{dx}-\frac{d}{dx}V=2(3i+w)a.\]
The corresponding formula is
\[\Omega\frac{d}{dx}-\frac{d}{dx}\Omega=3i+2w,\]
as may be seen by writing \(\kappa=0\), \(\lambda=3\), \(\mu=4\), \(\nu=5\), \(\ldots\) in a more general formula given in Lecture V..

Observe that operating with the alternant to \(\Omega\), \(\frac{d}{dx}\) is equivalent to multiplication by a number, and that operating with the alternant to \(V\), \(\frac{d}{dx}\) merely introduces a numerical multiple of \(a\) as a factor. No such property exists for the Alternant
\[V\Omega-\Omega V,\]
but one much more extraordinary.

MacMahon has found that this alternant, which he calls \(J\), is a generator to a Reciprocant and a generator to an Invariant; that is, it converts a Reciprocant into another Reciprocant, and an Invariant into another Invariant. As regards a Differential Invariant, which is at once an Invariant and a Reciprocant, it is an Annihilator. He shows, in fact, that
\[\Omega J-J\Omega=0\]
and
\[VJ-JV=0.\]

\NFolio{S4}{416}If, then, \(\Omega R=0\), it follows immediately that \(\Omega(JR)=0\); that is, if \(R\) is an invariant, \(JR\) is so too. And in like manner, if
\[VR=0,\quad V(JR)=0,\]
that is, if \(R\) is a reciprocant, so is \(JR\).

Of course, if \(M\) is a Differential Invariant,
\[JM=V(\Omega M)-\Omega(VM)=0.\]

Let me here give a caution which may be necessary: The fact that a form is annihilated by \(J\) is not sufficient to show that it is a Differential Invariant, though all Differential Invariants are necessarily annihilated by \(J\). Forms exist which are subject to annihilation by
\[J=a^2\partial_c+3ab\partial_d+\ldots,\]
but are, notwithstanding, \emph{neither} invariants nor reciprocants.

Such a form is the monomial \(b\), which is obviously annihilated by \(J\). Another is \(ad-3bc\). For, since
\[a^2d-3abc+2b^3\]
is a Differential Invariant, we have
\[J(a^2d-3abc+2b^3)=0.\]
But
\[Jb^3=0\text{ and }Ja=0;\]
therefore, also,
\[aJ(ad-3bc)=0.\]

The general theorem is as follows, and is a most remarkable one: If we write
\[\begin{aligned}mP(m, \mu, v, n)&=\mu a^m\partial_{a_n}+(\mu+v)ma^{m-1}b\partial_{a_{n+1}}\\&+(\mu+2v)\left(ma^{m-1}c+\frac{m(m-1)}{2}a^{m-2}b^2\right)\partial_{a_{n+2}}\\&+(\mu+3v)\left\{ma^{m-1}d+m(m-1)a^{m-2}bc\right.\\&\left.+\frac{m(m-1)(m-2)}{6}a^{m-3}b^3\right\}\partial_{a_{n+3}}+\ldots,\end{aligned}\]
where the coefficients of the terms inside the brackets are the same as those of the corresponding terms in the expansion of \((a+b+c+\ldots)^m\), and where \(a_n\) stands for the \(n\)th letter of the series \(a\), \(b\), \(c\), \(d\), \(\ldots\), then Capt. MacMahon establishes that \emph{the alternant of any two \(P\)'s is another \(P\)}.

A question here suggests itself naturally: What would be the alternant of three or more \(P\)'s? For instance, would the alternant
\[\begin{vmatrix}P_1 & P_2 & P_3 \\ P_1 & P_2 & P_3 \\ P_1 & P_2 & P_3 \end{vmatrix}=P_1P_2P_3-P_1P_3P_2+P_2P_3P_1-P_2P_1P_3+P_3P_1P_2-P_3P_2P_1\]
be another \(P\)?\Fn{In my Multiple Algebra investigations, which I hope some day to resume, I have made important use of similar Alternants, which, it may be noticed, do not vanish when their elements are non-commutative. In this connection it is well worthy of observation that the \(P\)'s (as indeed would be true of any operators linear in the differential inverses) obey the \emph{associative} law. \NPar It would be interesting to ascertain under what arithmetical conditions, if any, other than MacMahon's, \emph{any} two linear operators of the same general form as his \(P\)'s become commutative. \NPar Perhaps it would also be worthy of inquiry whether the \(P\) theory might not admit of extension in some form to operators non-linear in the differential inverses, and whether to every such operator of degrees \(i\) and \(j\) in the letters and their differential inverses there is not correlated another in which \(i\) and \(j\) are interchanged.}

\NFolio{S4}{417}Moreover, he obtains expressions for the parameters \(m\), \(\mu\), \(v\), \(n\) of the resulting \(P\) in terms of the parameters of its two components. He proves that if \(P_1\), \(P_2\) are the two components whose alternant is \(P\), supposing
\[\begin{array}{lll}m_1, \mu_1, v_1, n_1 & \text{to be the parameters of} & P_1, \\ m_2, \mu_2, v_2, n_2 & \ldots & P_2, \end{array}\]
then the parameters \(m\), \(\mu\), \(v\), \(n\) of their resultant \(P\) are given by the equations
\[\begin{aligned}m&=m_1+m_2-1,\\\mu&=(m_1+m_2-1)\left\{\frac{\mu_2}{m_2}(\mu_1+n_2v_1)-\frac{\mu_1}{m_1}(\mu_2+n_1v_2)\right\},\\v&=(n_2-n_1)v_1v_2-\frac{m_2-1}{m_1}\mu_1v_2+\frac{m_1-1}{m_2}\mu_2v_1,\\n&=n_1+n_2.\end{aligned}\]

It will be seen that \(\Omega\) and \(V\) are special forms of \(P\). Thus,
\[\begin{aligned}\Omega&=P(1, 1, 1, 1),\\V&=P(2, 4, 1, 1).\end{aligned}\]
Now, if the second and third parameters are zero, every term of \(P\) vanishes, and MacMahon finds that in the following two cases the second and third parameters of the resultant above given vanish.

(1) Supposing \(\frac{\mu_1}{m_1v_1}\) to be an integer, this takes place when the two component systems of parameters are
\[\begin{array}{llll}m_1, & \mu_1, & v_1, & n_1, \\ m_2, & \mu_1m_2, & m_1v_1, & n_1+\frac{\mu_1}{m_1v_1}(m_2-m_1). \end{array}\]

(2) When they are
\[\begin{array}{llll}m_1, & \mu_1, & v_1, & n_1, \\ m_2, & n_1m_2, & m_1-1, & \frac{\mu_1}{m_1v_1}(m_2-1). \end{array}\]
Now,
\[\begin{aligned}P(1, 1, 1, 1)&=\Omega,\\P(2, 4, 1, 1)&=V,\end{aligned}\]
and by the law of composition
\[J=\Omega V-V\Omega=P(2, 2, 1, 2).\]
Also,
\[\left.\begin{aligned}2, 2, 1, 2\\1, 1, 1, 1\end{aligned}\right\}\text{ will be found to come under the first case;}\]
and
\[\left.\begin{aligned}2, 2, 1, 2\\2, 4, 1, 1\end{aligned}\right\}\ldots\text{ the second.}\] \NFolio{S4}{418}Hence,
\[\Omega J-J\Omega=0\text{ and }VJ-JV=0.\]
The above theorem is one of extraordinary beauty, and must play an important part in the future of Algebra.

In another letter Capt. MacMahon calls my attention to the fact that the operator called by me Cayley's generator \(P\), in Lecture IV. of this course, is a particular case of one of a much more general character given by him in the \emph{Quarterly Mathematical Journal} (Vol. \textsc{xx}., p. 362).

He also states that every pure reciprocant, when multiplied by the needful power of \(a\), is an invariant of the binary quantic
\[\begin{aligned}&\{2.(2n+1)!\}a^{n+1}-n\{1!(2n+1)!\}a^{n-1}bt\\&\quad+\frac{n(n-1)}{1.2}\{2!(2n)!\}\left\{a^{n-2}c+\frac{n-2}{2}a^{n-3}b^2\right\}t^2\\&-\frac{n(n-1)(n-2)}{1.2.3}\{3!(2n-1)!\}\left\{a^{n-3}d+(n-3)a^{n-4}bc+\frac{(n-3)(n-4)}{1.2.3}a^{n-5}b^3\right\}t^3\\&+\ldots\end{aligned}\]
which I have written in the non-homogeneous form.

But this expression is (to a numerical factor \emph{près}) identical with the numerator of \(\frac{d^{n+2}x}{dy^{n+2}}\) when \(t\), \(a\), \(b\), \(\ldots\) are taken to be the modified differential derivatives \(\frac{dy}{dx}\), \(\frac{1}{2}\frac{d^2y}{dx^2}\), \(\frac{1}{2.3}\frac{d^3y}{dx^3}\), \(\ldots\). See my note on Burman's law for the Inversion of the Independent Variable.

The property that its invariants are pure reciprocants has already been proved in the lectures.

\ShortRule
\Head{LECTURE XXI.}
I take blame to myself for not earlier communicating to the class the substance of a note of Mr Hammond's under date of January 20th, 1886, in which he makes an interesting application of the theorem that any invariant of the form
\[y^n(e^{\frac{x}{y}V})F(a, b, c, \ldots),\]
in which the function \(F\) is subject to the condition
\[V^{n+1}F=0,\]
or of any combination of such forms, is a pure reciprocant.

\NFolio{S4}{419}Forms such as the above, whose invariants are pure reciprocants, he calls \emph{co-reciprocants}. It follows that any covariant of one or more co-reciprocants is itself a co-reciprocant, for any invariant of a covariant is an invariant.

Taking \(F\) to be a single letter \(b\), \(c\), \(d\), he forms the functions
\[by+2a^2x, \tag{1}\]
\[cy^2+5abxy+5a^3x^2, \tag{2}\]
\[dy^3+3(2ac+b^2)xy^2+21a^2bx^2y+14a^4x^3, \tag{3}\]
in which
\[\begin{gathered}2a^2=Vb,\\5ab=Vc,\quad 5a^3=\frac{V^2c}{1.2},\\3(2ac+b^2)=Vd,\quad 21a^2b=\frac{V^2d}{1.2},\quad 14a^4=\frac{V^3d}{1.2.3}.\end{gathered}\]

On writing \(y=t\), \(x=-1\), it will be observed that these three forms are the numerators of
\[\frac{1}{3!}\frac{d^3x}{dy^3},\quad\frac{1}{4!}\frac{d^4x}{dy^4},\quad\frac{1}{5!}\frac{d^5x}{dy^5}.\]

The Jacobian of (1) and (2) is
\[(4ac-5b^2)ay;\]
the coefficient of \(ay\) is the familiar pure reciprocant \(4ac-5b^2\).

The Jacobian of (1) and (3) is the determinant
\[\begin{vmatrix}b & 2a^2 \\ dy^2+(4ac-5b^2)xy & (2ac+b^2)y^2 \end{vmatrix},\]
which is divisible by \(y\), giving the quotient
\[(2a^2d-2abc-b^3)y+2a^2(4ac-5b^2)x. \tag{4}\]
This is
\[y(e^{\frac{x}{y}V})(2a^2d-2abc-b^3),\]
the terms involving \(\frac{x^2}{y}\), \(\frac{x^3}{y^2}\), \(\ldots\) vanishing identically.

Looking at \(2a^2d-2abc-b^3\) as the anti-source to a Co-reciprocant\Fn{What differentiates Reciprocants from Invariants is that we have no reverser to \(V\) as \(O\) is to \(\Omega\) in the theory of Invariants, that is, no reverser which does not introduce an additional letter. \NPar The coefficients of a covariant are obtained either from the source by continually operating with \(O\), or from the anti-source by continually operating with \(\Omega\). But in the case of a co-reciprocant, we are only able to proceed in one direction (namely from the anti-source, or coefficient of the highest power of \(y\), to the source), as we have only one operator, \(V\), at our disposal.}, we might at first sight expect that it would give rise to a co-reciprocant of the third order in \(x\), \(y\), whereas we see it is the anti-source of a linear co-reciprocant.

\NFolio{S4}{420}We have
\[V(2a^2d-2abc-b^3)=2a^2(4ac-5b^2).\]
Combining this with
\[V(a^2d-3abc+2b^3)=0\quad\text{(the well-known Mongian),}\]
and dividing by \(a\), he obtains
\[V(5ad-7bc)=4a(4ac-5b^2).\]
Hence
\[(5ad-7bc)y+4a(4ac-5b^2)x \tag{5}\]
is a co-reciprocant. It is in fact (4) reduced in degree.

The Jacobian of (5) and of \(cy^2+5abxy+5a^3x^2\), that is,
\[\begin{vmatrix}5ad-7bc & 4a(4ac-5b^2) \\ 2cy+5abx & 5aby+10a^3x \end{vmatrix},\]
will divide by \(a\), and gives the new linear co-reciprocant
\[(25abd-32ac^2+5b^2c)y+50a(a^2d-3abc+2b^3)x. \tag{6}\]

The coefficient of \(y\) is of weight 4, but instead of giving rise to a co-reciprocant of the 4th order, we see that this again is the anti-source of a linear co-reciprocant.

The resultant of the two linear co-reciprocants (4)\Sic{355} and (6) divided by a numerical multiple of \(a\) gives the well-known Quasi-Discriminant \(125a^3d^2+\ldots\), as was stated at the end of Lecture XIX.

The noticeable fact is that (including \(by+2a^2x\)) there exist 3 linear independent co-reciprocants of extent 3. Probably there are no more, but this requires proof.

The promised land of Differential Invariants or Projective Reciprocants is now in sight, and the remainder of the course will be devoted to its elucidation. Twenty lectures have been given on the underlying matter, and probably ten more, at least, will have to be expended on this higher portion of the theory.

One is surprised to reflect on the change which has come over the face of Algebra in the last quarter of a century. It is now possible to enlarge to an almost unlimited extent on any branch of it. These thirty lectures, embracing only a fragment of the theory of reciprocants, might be compared to an unfinished epic in thirty cantos. Does it not seem as if Algebra had attained to the character of a fine art, in which the workman has a free hand to develop his conceptions as in a musical theme or a subject for painting? Formerly it consisted almost exclusively of detached theorems, but now-a-days it has reached a point in which every properly developed algebraical composition, like a skilful landscape, is expected to suggest the notion of an infinite distance lying beyond the limits of the canvas.

It is quite conceivable that the results we have been investigating may be descended upon from a higher and more general point of view. Many \NFolio{S4}{421}circumstances point to such a consummation being probable. But man must creep before he can walk or run, and a house cannot be built downwards from the roof. I think the mere fact that our work enables us to simplify and extend the results obtained by so splendid a genius as M. Halphen, is sufficient to convey to us the assurance that we have not been beating the wind or chasing a phantom, but doing solid work. Let me instance one single point: M. Halphen has succeeded, by a prodigious effort of ingenuity, in obtaining the differential equation to a cubic curve with a given absolute invariant. His method involves the integration of a complicated differential equation. In the method which I employ the same result is obtained by a simple act of substitution in an exceedingly simple special form of Aronhold's \(S\) and \(T\), capable of being executed in the course of a few minutes on half a sheet of paper, without performing any integration whatever. This will be seen to be a simple inference from the theorem invoked under three names, to which allusion has been made in a preceding lecture and the demonstration of which will shortly occupy our attention.

Before entering upon the theory of Differential Invariants, I think it desirable to bring forward the exceedingly valuable and interesting communication with which I have been favoured by M. Halphen establishing \emph{à priori} the existence of \emph{invariants} in general.

\QHere{q6}
\Head{\textsc{On the Existence of Invariants.}}
\Head{\emph{(Extracted from a Letter of M. Halphen to Professor Sylvester.)}}
In various theories we have encountered Invariants without grasping the general reason for their existence. It is this gap that we are to fill here.

1. Let \(A\), \(B\), \ldots, \(L\) be quantities to which we can assign values \emph{ad libitum.}

A \emph{substitution} consists in replacing these quantities \((A,\penalty300  B,\penalty300  \ldots,\penalty300  L)\) with others \((a,\penalty300  b,\penalty300  \ldots,\penalty300  l)\).

The substitutions we are to consider here are defined by algebraic relations whose form is assumed to be given, but which contain arbitrary \emph{parameters} \(p\), \(q\), \ldots:
\[\left.\begin{aligned} a &= f(A, B, \ldots, L; p, q, \ldots) \\ b &= f_1(A, B, \ldots, L; p, q, \ldots) \\ \hdotsfor{2} \end{aligned}\right\}. \tag{1}\]
Now take a second substitution of the same kind, but with other parameters \(\pi\), \(\chi\), \ldots, giving \((\alpha,\penalty300  \beta,\penalty300  \ldots,\penalty300  \lambda)\), so that we have
\[\left.\begin{aligned} \alpha &= f(A, B, \ldots, L; \pi, \chi, \ldots) \\ \beta &= f_1(A, B, \ldots, L; \pi, \chi, \ldots) \\ \hdotsfor{2} \end{aligned}\right\}. \tag{1 bis}\]

\NFolio{S4}{422}2. Definition. The substitutions in question form a group if, whatever the parameters \(p\), \(q\), \ldots, \(\pi\), \(\chi\), \ldots, and the quantities \(A\), \(B\), \ldots, \(L\) may be, there are quantities \(P\), \(Q\), \ldots{} that satisfy the analogous equalities
\[\left.\begin{aligned} \alpha &= f(a, b, \ldots, l; P, Q, \ldots) \\ \beta &= f_1(a, b, \ldots, l; P, Q, \ldots) \\ \hdotsfor{2} \end{aligned}\right\}. \tag{1 ter}\]

\emph{Invariants are the exclusive prerogative of substitutions that form a group.} We will show this. But first, to avoid any confusion, we must make one point about the definition.

3. In the various theories in which Invariants have been found, the substitutions do form a group by this definition; but there is one further feature in those theories: the parameters \(P\), \(Q\), \ldots{} of the composite substitution (1 ter) depend only on the parameters \(p\), \(q\), \ldots, \(\pi\), \(\chi\), \ldots{} of the component substitutions (1) and (1 bis). This property \emph{is not necessary} for the existence of Invariants, and we will not assume it here. It will therefore be understood that \(P\), \(Q\), \ldots{} may depend not only on \(p\), \(q\), \ldots, \(\pi\), \(\chi\), \ldots, but also on \(A\), \(B\), \ldots, \(L\).

Examples:
\[\begin{aligned} \text{I.}\quad a &= Ap^2, & b &= Apq + Bp, & c &= Aq^2 + 2Bq + C; \\ \alpha &= A\pi^2, & \beta &= A\pi\chi + B\pi, & \gamma &= A\chi^2 + 2B\chi + C; \\ \alpha &= aP^2, & \beta &= aPQ + bP, & \gamma &= aQ^2 + 2bQ + c; \end{aligned}\]
\[P = \frac{\pi}{p},\quad Q = \frac{\chi - q}{p}.\]
\(P\) and \(Q\) do not depend on \(A\), \(B\), \(C\).
\[\begin{aligned} \text{II.}\quad a &= A^3p^2, & b &= A^2pq + ABp, & c &= Aq^2 + 2Bq + C; \\ \alpha &= A^3\pi^2, & \beta &= A^2\pi\chi + AB\pi, & \gamma &= A\chi^2 + 2B\chi + C; \\ \alpha &= a^3P^2, & \beta &= a^2PQ + abP, & \gamma &= aQ^2 + 2bQ + c; \end{aligned}\]
\[P = \frac{\pi}{A^3p^3},\quad Q = \frac{\chi - q}{Ap}.\]
\(P\) and \(Q\) depend on \(A\).

In both examples there is an absolute invariant, \(\frac{B^2 - AC}{A}\).

4. In substitution (1) we will assume that there are fewer parameters than quantities \(A\), \(B\), \ldots, \(L\).

Thus, with
\[\begin{aligned} & m \text{ the number of parameters } p, q, \ldots, \\ & n \text{ the number of quantities } A, B, \ldots, L, \end{aligned}\]
we assume
\[m < n.\]
\NFolio{S4}{423}We can then eliminate the parameters from equations (1), and \((n - m)\) equations remain:
\[\left.\begin{aligned} F(a, b, \ldots, l; A, B, \ldots, L) &= 0 \\ F_1(a, b, \ldots, l; A, B, \ldots, L) &= 0 \\ \hdotsfor{2} \end{aligned}\right\}. \tag{2}\]

Theorem: \emph{If the substitutions under consideration form} a group, \emph{the \((n - m)\) equations} (2) \emph{can be put in the form}
\[\left.\begin{aligned} \Phi(a, b, \ldots, l) &= \Phi(A, B, \ldots, L) \\ \Phi_1(a, b, \ldots, l) &= \Phi_1(A, B, \ldots, L) \\ \hdotsfor{2} \end{aligned}\right\}. \tag{3}\]
In other words, \emph{there are \((n - m)\) absolute invariants.}

\emph{Conversely, if there are \((n - m)\) absolute invariants} (distinct), \emph{the substitutions form a group.}

5. Proof. Let us first prove the second part, or the converse. Here is the hypothesis: eliminating \(p\), \(q\), \ldots{} from equations (1) gives equations (3).

Consequently, if \(A\), \(B\), \ldots, \(L\) and \(a\), \(b\), \ldots, \(l\) are arbitrary but satisfy equations (3), we can determine \(p\), \(q\), \ldots, from equations (1).

Choose \(A\), \(B\), \ldots, \(L\), \(p\), \(q\), \ldots, \(\pi\), \(\chi\), \ldots{} arbitrarily, and determine \(a\), \(b\), \ldots, \(l\), \(\alpha\), \(\beta\), \ldots, \(\lambda\) from (1) and (1 bis). By hypothesis we have
\[\Phi(a, b, \ldots, l) = \Phi(A, B, \ldots, L) \text{ and } \Phi(\alpha, \beta, \ldots, \lambda) = \Phi(A, B, \ldots, L);\]
hence
\[\Phi(a, b, \ldots, l) = \Phi(\alpha, \beta, \ldots, \lambda), \text{ etc.}\]
So we can determine \(P\), \(Q\), \ldots{} from equations (1 ter), which is what we had to prove.

Let us now prove the first part, or the forward implication. By hypothesis, if we choose \(A\), \(B\), \ldots, \(L\), \(p\), \(q\), \ldots, \(\pi\), \(\chi\), \ldots{} at will and determine \(a\), \(b\), \ldots, \(l\), \(\alpha\), \(\beta\), \ldots, \(\lambda\) from (1) and (1 bis), relations (1 ter) follow.

System (2) follows from equations (1); likewise, (1 bis) and (1 ter) give
\[\left.\begin{aligned} F(\alpha, \beta, \ldots, \lambda; A, B, \ldots, L) &= 0 \\ F_1(\alpha, \beta, \ldots, \lambda; A, B, \ldots, L) &= 0 \\ \hdotsfor{2} \end{aligned}\right\} \tag{2 bis}\]
and
\[\left.\begin{aligned} F(\alpha, \beta, \ldots, \lambda; a, b, \ldots, l) &= 0 \\ F_1(\alpha, \beta, \ldots, \lambda; a, b, \ldots, l) &= 0 \\ \hdotsfor{2} \end{aligned}\right\}. \tag{2 ter}\]
I claim that system (2 ter) follows from (2) and (2 bis).

\NFolio{S4}{424}Indeed, since \(a\), \(b\), \ldots, \(l\) and \(\alpha\), \(\beta\), \ldots, \(\lambda\) are defined only by (1) and (1 bis), system (2 ter) follows from (1) and (1 bis) by eliminating \(p\), \(q\), \ldots, \(\pi\), \(\chi\), \ldots{} and \(A\), \(B\), \ldots, \(L\). But eliminating \(p\), \(q\), \ldots{} replaces system (1) with system (2), and eliminating \(\pi\), \(\chi\), \ldots{} replaces system (1 bis) with (2 bis); hence (2 ter) follows by eliminating \(A\), \(B\), \ldots, \(L\) from (2) and (2 bis).

The system (2), (2 bis) consists of \(2(n - m)\) equations, and yet when we eliminate the \(n\) letters \(A\), \(B\), \ldots, \(L\), we get not \((n - 2m)\) equations but \((n - m)\), namely equations (2 ter). So if we eliminate only \((n - m)\) letters \(A\), \(B\), \ldots, \(G\), the other \(m\) letters \(H\), \ldots, \(L\) will disappear of their own accord. Let us solve equations (2) for \(A\), \(B\), \ldots, \(G\), and we will have
\[\begin{aligned} A &= \Psi(a, b, \ldots, l; H, \ldots, L), \\ B &= \Psi_1(a, b, \ldots, l; H, \ldots, L), \\ \hdotsfor{2} \end{aligned}.\]
Let us likewise solve equations (2 bis) for \(A\), \(B\), \ldots, \(G\), and we will have
\[\begin{aligned} A &= \Psi(\alpha, \beta, \ldots, \lambda; H, \ldots, L), \\ B &= \Psi_1(\alpha, \beta, \ldots, \lambda; H, \ldots, L), \\ \hdotsfor{2} \end{aligned}.\]
The result of the elimination is therefore represented by \((n - m)\) equations of the form
\[\left.\begin{aligned} \Psi(a, b, \ldots, l; H, \ldots, L) &= \Psi(\alpha, \beta, \ldots, \lambda; H, \ldots, L) \\ \Psi_1(a, b, \ldots, l; H, \ldots, L) &= \Psi_1(\alpha, \beta, \ldots, \lambda; H, \ldots, L) \\ \hdotsfor{2} \end{aligned}\right\}, \tag{4}\]
and we know that \(H\), \ldots, \(L\) disappear from these equations of their own accord.

So if we assign numerical values at will to \(H\), \ldots, \(L\), we see plainly that the resulting equations, equivalent to (2 ter), have the form
\[\begin{aligned} \Phi(a, b, \ldots, l) &= \Phi(\alpha, \beta, \ldots, \lambda), \\ \Phi_1(a, b, \ldots, l) &= \Phi_1(\alpha, \beta, \ldots, \lambda), \\ \hdotsfor{2} \end{aligned}.\]
This is what we had to prove.

6. Remarks. If equations (4) are rational, then for \(H\), \ldots, \(L\) to disappear, \(\Psi\) must have the following form:
\[\Psi = \Phi(a, b, \ldots, l)\Theta(H, \ldots, L) + \theta(H, \ldots, L),\]
and likewise for \(\Psi_1\), etc. In this form we see that \(\Theta\) and \(\theta\) disappear from equations (4), and the resulting invariant is \(\Phi\).

But if equations (4) are irrational, \(H\), \ldots, \(L\) may not disappear at once. By assigning numerical values at will to \(H\), \ldots, \(L\), as we said in the proof, that is, by treating \(H\), \ldots, \(L\) as \emph{arbitrary constants,} we see the invariants appear \NFolio{S4}{425}with arbitrary constants. This should not surprise us, since we are dealing here with \emph{absolute} invariants, which we can indeed change by adding arbitrary constants to them or by multiplying them by arbitrary constants without disturbing their invariance.

The analysis used in the proof gives a systematic way to form the invariants; the method is to eliminate the parameters from equations (1) and then solve for \((n - m)\) quantities \(A\), \(B\), \ldots, \(G\). But since the substitutions form a group, we can also solve for \(a\), \(b\), \ldots, \(g\) by eliminating the parameters.

Example:
\[a = Ap^2,\quad b = Apq + Bp,\quad c = Aq^2 + 2Bq + C.\]
Solving for \(c\), that is, finding \(p\), \(q\) from the first two equations, we get
\[c = A\left(\frac{b - Bp}{Ap}\right)^2 + 2B\frac{b - Bp}{Ap} + C = \frac{b^2}{Ap^2} + C - \frac{B^2}{A} = \frac{b^2}{a} + C - \frac{B^2}{A}.\]
Here is the invariant \(C - \frac{B^2}{A}\).

Solving for \(b\), we find \(b = \surd a \surd\left(\frac{B^2 - AC}{A} + c\right)\), which gives the invariant \(\frac{B^2 - AC}{A} + c\), where \(c\) is an arbitrary constant.

\ShortRule
\Head{LECTURE XXII.}
\Center{E pur si muove.}
The theory still moves on. We have now emerged from the narrows and are entering on the mid-ocean of Differential Invariants, or of Principiants, as I have called them. These, it will now be seen, are perfectly defined by their property of being at one and the same time invariants and pure reciprocants. In other words, if \(P\) be a Principiant, it has both \(\Omega\) and \(V\) for its annihilators. Thus, for example, the Mongian
\[A = a^2d - 3abc + 2b^3\]
is necessarily a Principiant. For
\[\Omega A = (a\partial_b + 2b\partial_c + 3c\partial_d)(a^2d - 3abc + 2b^3) = 0,\]
and at the same time
\[VA = \{2a^2\partial_b + 5ab\partial_c + (6ac + 3b^2)\partial_d\}(a^2d - 3abc + 2b^3) = 0.\]

Among Pure Reciprocants, those only are entitled to rank as Principiants whose form is persistent (merely taking up an extraneous factor, but otherwise unchanged) under the most general homographic substitution (see \NFolio{S4}{426}Lecture XIII.. We have therefore to show that such reciprocants and no others are subject to annihilation by \(\Omega\).

With this end in view, let us consider the effect of substituting \(\frac{x}{1 + hx}\) for \(x\) and \(\frac{y}{1 + hx}\) for \(y\) in any rational integral function of \(y\) and its derivatives with respect to \(x\). Suppose that, in consequence of this substitution, the function
\[F(y, y_1, y_2, y_3, \ldots y_n)\]
becomes changed into
\[F_1(x, y, y_1, y_2, y_3, \ldots y_n);\]
then the transformed function will be
\[F(Y, Y_1, Y_2, Y_3, \ldots Y_n),\]
where \(X = \frac{x}{1 + hx}\), \(Y = \frac{y}{1 + hx}\), and \(Y_1\), \(Y_2\), \(Y_3\), \ldots{} \(Y_n\) are the successive derivatives of \(Y\) with respect to \(X\).

If, for the moment, we agree to consider \(h\) as an infinitesimal (we shall afterwards give it a finite value), neglecting squares and higher powers of \(h\), we may write
\[\begin{aligned} X &= x - hx^2, \\ Y &= y - hxy. \end{aligned}\]

Hence, by \(n\) successive differentiations of \(Y\) with respect to \(X\), neglecting squares of \(h\) whenever they occur, we deduce
\[\begin{aligned} Y_1 &= y_1 + hxy_1 - hy, \\ Y_2 &= y_2 + 3hxy_2, \\ Y_3 &= y_3 + 5hxy_3 + 3hy_2, \\ Y_4 &= y_4 + 7hxy_4 + 8hy_3, \\ Y_5 &= y_5 + 9hxy_5 + 15hy_4, \\ \hdotsfor{2} \\ Y_{n-1} &= y_{n-1} + (2n - 3)hxy_{n-1} + (n - 1)(n - 3)hy_{n-2}, \\ Y_n &= y_n + (2n - 1)hxy_n + n(n - 2)hy_{n-1}. \end{aligned}\]

The last of these, for instance, is obtained as follows:

We have
\[Y_n = \frac{dY_{n-1}}{dX}.\]

But
\[\frac{d}{dX} = \frac{1}{1 - 2hx} \cdot \frac{d}{dx} = (1 + 2hx)\frac{d}{dx},\]
and
\[\begin{aligned} \frac{dY_{n-1}}{dx} &= \frac{d}{dx}\{y_{n-1} + (2n - 3)hxy_{n-1} + (n - 1)(n - 3)hy_{n-2}\} \\ &= y_n + (2n - 3)hxy_n + n(n - 2)hy_{n-1}. \end{aligned}\]

\NFolio{S4}{427}Consequently,
\[\begin{aligned} Y_n &= (1 + 2hx)\frac{dY_{n-1}}{dx} \\ &= (1 + 2hx)\{y_n + (2n - 3)hxy_n + n(n - 2)hy_{n-1}\} \\ &= y_n + (2n - 1)hxy_n + n(n - 2)hy_{n-1}. \end{aligned}\]

On substituting the above values of \(Y\), \(Y_1\), \(Y_2\), \ldots{} \(Y_n\) in the transformed function, we find immediately
\[F(Y, Y_1, Y_2, \ldots Y_n) = (1 + hx\nu + h\Theta)F(y, y_1, y_2, \ldots y_n),\]
where \(\nu\) and \(\Theta\) are the partial differential operators
\[\begin{aligned} \nu &= -y\partial_y + y_1\partial_{y_1} + 3y_2\partial_{y_2} + 5y_3\partial_{y_3} + 7y_4\partial_{y_4} + \ldots, \\ \Theta &= -y\partial_{y_1} + 3y_2\partial_{y_3} + 8y_3\partial_{y_4} + 15y_4\partial_{y_5} + \ldots + n(n - 2)y_{n-1}\partial_{y_n}. \end{aligned}\]

Changing to our usual notation, we write
\[y_1 = t,\quad y_2 = 2a,\quad y_3 = 2.3b,\quad y_4 = 2.3.4c, \ldots,\]
and then if \(F_1\) is what \(F\) (a rational integral function of \(a\), \(b\), \(c\), \ldots) becomes when we substitute \(\frac{x}{1 + hx}\), \(\frac{y}{1 + hx}\) for \(x\), \(y\) (regarding \(h\) as \emph{infinitesimal}), we have
\[F_1 = (1 + hx\nu + h\Theta)F,\]
where
\[\nu = -y\partial_y + t\partial_t + 3a\partial_a + 5b\partial_b + 7c\partial_c + 9d\partial_d + \ldots,\]
and
\[\Theta = -y\partial_t + a\partial_b + 2b\partial_c + 3c\partial_d + 4d\partial_e + \ldots.\]

In general \(\nu\) is merely the partial differential operator written above; but when its subject, \(F\), is homogeneous, of degree \(i\), and isobaric, of weight \(w\), in
\[\begin{array}{lccccccl} \text{the letters} & y, & t, & a, & b, & c, & d, & \ldots \text{ supposed to be} \\ \text{of degrees} & 1, & 1, & 1, & 1, & 1, & 1, & \ldots \\ \text{and of weights} & -2, & -1, & 0, & 1, & 2, & 3, & \ldots, \end{array}\]
its operation is equivalent to multiplication by the number \(3i + 2w\). For in this case we have
\[y\partial_y + t\partial_t + a\partial_a + b\partial_b + c\partial_c + d\partial_d + \ldots = i,\]
and
\[-2y\partial_y - t\partial_t + b\partial_b + 2c\partial_c + 3d\partial_d + \ldots = w;\]
so that we may regard \(\nu\) as a number, simply writing
\[\nu = 3i + 2w\]
when we have occasion to do so.

We are now able to show that if \(F\) is a persistent form, we must necessarily have
\[\Theta F = 0.\]

For
\[\frac{F_1}{F} = 1 + \nu hx + \frac{h\Theta F}{F};\] \NFolio{S4}{428}and consequently, if \(F_1\) is divisible by \(F\) (this is what is meant by saying that \(F\) is a persistent form), unless \(\Theta F\) vanishes, \(\frac{\Theta F}{F}\) must be a rational integral function of \(y\), \(t\), \(a\), \(b\), \(c\), \ldots. But since the operation of \(\Theta\) diminishes the weight by unity without altering the degree, \(\frac{\Theta F}{F}\) must be of degree 0 and weight \(-1\). The impossibility of the existence of such a function leads to the necessary conclusion that
\[\Theta F = 0.\]

Let us apply this result to the case of a pure reciprocant. We have
\[\Theta = -y\partial_t + a\partial_b + 2b\partial_c + 3c\partial_d + \ldots = -y\partial_t + \Omega.\]
Thus when \(F\) is a pure reciprocant, or indeed any function in which \(t\) does not appear, \(y\partial_t F = 0\) and \(\Theta\) reduces to \(\Omega\). We have therefore shown, in what precedes, that the condition
\[\Omega F = 0\]
is necessary to ensure the persistence of the form of \(F\) under a particular homographic substitution; \emph{à fortiori,} this condition is also necessarily satisfied when the form of \(F\) is persistent under the most general homographic substitution \(\left(\text{in which } x, y \text{ are changed into } \frac{lx + my + n}{l''x + m''y + n''}, \frac{l'x + m'y + n'}{l''x + m''y + n''}\right)\).

The satisfaction of \(\Omega F = 0\) is of itself inadequate to ensure persistence under the general homographic substitution; the necessary and sufficient condition of pure reciprocants
\[VF = 0\]
must also be satisfied. This follows from the fact that the general linear substitution, for which all pure reciprocants are persistent, is merely a particular case of the most general homographic substitution.

It only remains to be proved that the two conditions \(VF = 0\), \(\Omega F = 0\), taken conjointly, are sufficient as well as necessary.

In what follows I use a method which may be termed that of composition of variations. Its nature and value will be better understood if I first apply it to the rigorous demonstration of the theorem that the substitution of \(x + hy\) for \(x\) in the Quantic
\[(a, b, c, \ldots \Qbr x, y)^n\]
changes any function whatever of its coefficients, say
\[F(a, b, c, \ldots), \text{ into } e^{h\Omega}F(a, b, c, \ldots).\] \NFolio{S4}{429}This is not proved, but only verified up to terms of the second order of differentiation, in Salmon's \emph{Modern Higher Algebra} (3rd ed. 1876, p. 59). Remembering that, whatever the order \(n\) of the Quantic may be, the changed values of the coefficients \(a\), \(b\), \(c\), \(d\), \ldots{} are
\[\begin{aligned} a' &= a, \\ b' &= b + ah, \\ c' &= c + 2bh + ah^2, \\ d' &= d + 3ch + 3bh^2 + ah^3, \\ \hdotsfor{2}, \end{aligned}\]
what we have to prove is that, for all values of \(h\),
\[F(a', b', c', d', \ldots) = e^{h\Omega}F(a, b, c, d, \ldots).\]
In other words, if for brevity we write
\[F(a, b, c, \ldots) = F,\]
and
\[F(a', b', c', \ldots) = F_1,\]
it is required to show that
\[F_1 = F + h\Omega F + \frac{h^2}{1.2}\Omega^2F + \frac{h^3}{1.2.3}\Omega^3F + \ldots,\]
where
\[\Omega = a\partial_b + 2b\partial_c + 3c\partial_d + \ldots.\]

When \(h\) is infinitesimal, it is obvious that
\[F_1 = F + h\Omega F.\]
Hence, when \(h\) has a general value, we may assume
\[F_1 = F + h\Omega F + \frac{h^2}{1.2}P + \frac{h^3}{1.2.3}Q + \frac{h^4}{1.2.3.4}R + \ldots.\]

Let \(h\) be increased by the infinitesimal quantity \(\epsilon\); then, considering this increase as resulting from a second substitution similar to the first, we see that \(F_1\) becomes
\[F_1 + \epsilon\Omega F_1.\]
But it also becomes
\[\begin{aligned} F + (h + \epsilon)\Omega F + \frac{(h + \epsilon)^2}{1.2}P + \frac{(h + \epsilon)^3}{1.2.3}Q + \ldots &= F_1 + \epsilon\frac{dF_1}{dh} \\ &= F_1 + \epsilon\left(\Omega F + hP + \frac{h^2}{1.2}Q + \frac{h^3}{1.2.3}R + \ldots\right). \end{aligned}\]
Equating this to \(F_1 + \epsilon\Omega F_1\), we obtain
\[\Omega F_1 = \Omega F + hP + \frac{h^2}{1.2}Q + \frac{h^3}{1.2.3}R + \ldots.\]
But
\[\Omega F_1 = \Omega\left(F + h\Omega F + \frac{h^2}{1.2}P + \frac{h^3}{1.2.3}Q + \ldots\right).\] \NFolio{S4}{430}The comparison of these two expressions gives
\[\begin{aligned} P &= \Omega^2F, \\ Q &= \Omega P = \Omega^3F, \\ R &= \Omega Q = \Omega^4F, \\ \hdotsfor{2} \end{aligned}\]

Substituting these values in the assumed expansion for \(F_1\), there results
\[F_1 = F + h\Omega F + \frac{h^2}{1.2}\Omega^2F + \frac{h^3}{1.2.3}\Omega^3F + \ldots,\]
which is the expanded form of
\[F_1 = e^{h\Omega}F.\]

A similar method of procedure will enable us to establish the corresponding but more elaborate formula
\[F_1 = (1 + hx)^\nu e^{\frac{h\Theta}{1 + hx}}F,\]
in which \(F\) is any \emph{homogeneous} and \emph{isobaric} function\Fn{\(F\) need not be integral or even rational; whenever it is homogeneous or\Sic{361} isobaric, \(\nu\) will be a number.} of degree \(i\) and weight \(w\) in \(y\) and its modified derivatives \((t,\penalty300  a,\penalty300  b,\penalty300  c,\penalty300  \ldots)\) with respect to \(x\); the operator \(\Theta = -y\partial_t + a\partial_b + 2b\partial_c + 3c\partial_d + \ldots\); the function \(F_1\) is what \(F\) becomes in consequence of the substitution of \(\frac{x}{1 + hx}\), \(\frac{y}{1 + hx}\) for \(x\), \(y\); \(h\) is any finite quantity, and \(\nu = 3i + 2w\).

Before giving the proof of this theorem, I will show that, upon the assumption of its truth, two inverse finite substitutions will, as they ought, nullify each other, leaving the function operated upon unaltered in form.

To avoid needless periphrasis, we call the substitution of \(\frac{x}{1 + hx}\), \(\frac{y}{1 + hx}\) for \(x\), \(y\) the substitution \(h\).

Either of the two substitutions, \(h\), \(-h\), reverses the effect of the other; for the substitution \(-h\) turns
\[\frac{x}{1 + hx} \text{ into } \frac{x}{1 - hx} \div 1 + \frac{hx}{1 - hx} = x,\]
and
\[\frac{y}{1 + hx} \text{ into } \frac{y}{1 - hx} \div 1 + \frac{hx}{1 - hx} = y.\]

The two substitutions \(h\), \(-h\), performed successively on \(F\), ought therefore to leave its value unaltered. But by hypothesis the substitution \(h\) converts \(F\) into \(F_1\); consequently the substitution \(-h\) performed on \(F_1\) ought to change it back again into \(F\).

\NFolio{S4}{431}It must be carefully observed that (since the operation of \(\Theta\) decreases the weight by unity, leaving the degree unchanged) the weight of \(\Theta^\kappa F\) is \(\kappa\) units lower than that of \(F\), whilst the degree is the same for both.

Thus for
\[F \text{ we have } 3i + 2w = \nu,\]
and for
\[\Theta^\kappa F \quad 3i + 2(w - \kappa) = \nu - 2\kappa.\]

Hence the substitution \(-h\), which changes
\[F \text{ into } (1 - hx)^\nu e^{-\frac{h\Theta}{1 - hx}}F,\]
also changes
\[\begin{array}{rcl} \Theta F & \text{„} & (1 - hx)^{\nu - 2}e^{-\frac{h\Theta}{1 - hx}}\Theta F, \\ \Theta^2F & \text{„} & (1 - hx)^{\nu - 4}e^{-\frac{h\Theta}{1 - hx}}\Theta^2F, \\ \hdotsfor{3} \end{array}\]
and in general
\[\Theta^\kappa F \text{ into } (1 - hx)^{\nu - 2\kappa}e^{-\frac{h\Theta}{1 - hx}}\Theta^\kappa F.\]
Moreover, \(1 + hx\) becomes \(1 + \frac{hx}{1 - hx} = (1 - hx)^{-1}\), so that
\[\begin{aligned} (1 + hx)^{\nu - \kappa}\Theta^\kappa F \text{ becomes } & (1 - hx)^{-(\nu - \kappa)}(1 - hx)^{\nu - 2\kappa}e^{-\frac{h\Theta}{1 - hx}}\Theta^\kappa F \\ &= (1 - hx)^{-\kappa}e^{-\frac{h\Theta}{1 - hx}}\Theta^\kappa F \\ &= e^{-\frac{h\Theta}{1 - hx}}(1 - hx)^{-\kappa}\Theta^\kappa F \text{ (since } \Theta \text{ does not act on } x\text{).} \end{aligned}\]

Consequently,
\[\begin{array}{lcl} (1 + hx)^\nu F & \text{becomes} & e^{-\frac{h\Theta}{1 - hx}}F, \\ (1 + hx)^{\nu - 1}\Theta F & \text{„} & e^{-\frac{h\Theta}{1 - hx}}(1 - hx)^{-1}\Theta F, \\ (1 + hx)^{\nu - 2}\Theta^2F & \text{„} & e^{-\frac{h\Theta}{1 - hx}}(1 - hx)^{-2}\Theta^2F, \\ \hdotsfor{3} \end{array}\]

And since, by the formula to be verified,
\[F_1 = (1 + hx)^\nu F + h(1 + hx)^{\nu - 1}\Theta F + \frac{h^2}{1.2}(1 + hx)^{\nu - 2}\Theta^2F + \ldots,\]
\[\begin{aligned} F_1 \text{ becomes } & e^{-\frac{h\Theta}{1 - hx}}\left\{1 + h(1 - hx)^{-1}\Theta + \frac{h^2}{1.2}(1 - hx)^{-2}\Theta^2 + \ldots\right\}F \\ &= e^{-\frac{h\Theta}{1 - hx}}e^{\frac{h\Theta}{1 - hx}}F = F. \end{aligned}\]

\ShortRule
\NFolio{S4}{432}\Head{LECTURE XXIII.}
We now proceed to show how the composition of variations can be made to furnish a strict proof of the formula
\[F_1 = (1 + hx)^\nu e^{\frac{h\Theta}{1 + hx}}F,\]
which was set forth in the preceding lecture.

As before, calling the change of \(x\), \(y\) into \(\frac{x}{1 + hx}\), \(\frac{y}{1 + hx}\), the substitution \(h\), it is easy to see that the \emph{product} of two substitutions, \(h\), \(\epsilon\), is the substitution \(h + \epsilon\). For
\[\begin{aligned} \frac{x}{1 + hx} \div 1 + \epsilon\frac{x}{1 + hx} &= \frac{x}{1 + (h + \epsilon)x}, \\ \frac{y}{1 + hx} \div 1 + \epsilon\frac{x}{1 + hx} &= \frac{y}{1 + (h + \epsilon)x}. \end{aligned}\]
This shows that if
\[\begin{array}{llclccccr} & F_1 & \text{is what} & F & \text{becomes on} & \text{making} & \text{the} & \text{substitution} & h, \\ \text{and} & F_2 & \text{„} & F_1 & \text{„} & \text{„} & \text{„} & \text{„} & \epsilon, \\ \text{then} & F_2 & \text{„} & F & \text{„} & \text{„} & \text{„} & \text{„} & h + \epsilon. \end{array}\]
Thus we can find two expressions for \(F_2\), the comparison of which will enable us to assign the coefficients of all the powers of \(h\) in the expanded values of \(F_1\).

The first two terms of this expansion were obtained, in the preceding lecture, by treating \(h\) as an infinitesimal. We may therefore write
\[F_1 = F + h(\nu x + \Theta)F + \frac{h^2}{1.2}N_2 + \frac{h^3}{1.2.3}N_3 + \ldots.\]
Changing \(h\) into \(h + \epsilon\), we deduce
\[F_2 = F + (h + \epsilon)(\nu x + \Theta)F + \frac{(h + \epsilon)^2}{1.2}N_2 + \frac{(h + \epsilon)^3}{1.2.3}N_3 + \ldots.\]
For greater simplicity, let \(\epsilon\) be an infinitesimal, and write
\[\frac{F_2 - F_1}{\epsilon} = \Delta F_1.\]
Then
\[\Delta F_1 = (\nu x + \Theta)F + hN_2 + \frac{h^2}{1.2}N_3 + \ldots.\]
Now look at each term in the expansion of \(F_1\) and find its increment (that is, its \(\Delta\)) when \(x\), \(y\) undergo the substitution \(\epsilon\). We thus obtain
\[\Delta F_1 = \Delta F + h\Delta(\nu x + \Theta)F + \frac{h^2}{1.2}\Delta N_2 + \frac{h^3}{1.2.3}\Delta N_3 + \ldots.\] \NFolio{S4}{433}Comparing these two values of \(\Delta F_1\), we find
\[\begin{aligned} N_2 &= \Delta(\nu x + \Theta)F, \\ N_3 &= \Delta N_2, \\ N_4 &= \Delta N_3, \\ \hdotsfor{2} \end{aligned}\]
and generally
\[N_r = \Delta N_{r-1}.\]

These equations are sufficient to determine all the coefficients of \(F_1\); it only remains to show how the operations \(\Delta\) may be performed.

We have in fact
\[F_1 = F + h\Delta F + \frac{h^2}{1.2}\Delta^2F + \frac{h^3}{1.2.3}\Delta^3F + \ldots,\]
where
\[\Delta F = (\nu x + \Theta)F.\]
But we must not from this rashly infer that
\[\Delta^nF = (\nu x + \Theta)^nF.\]
To do so would be tantamount to regarding \(\nu\) as a constant number, whereas its value depends on the degree and weight of the subject of operation.

This will be clearly seen in the calculation which follows\Fn{If our sole object were to show that \(\Theta F = 0\) is a sufficient as well as necessary condition of the persistence of \(F\), we might dispense with all further calculation. Thus it is obvious that, since \(\Delta F = (\nu x + \Theta)F\), \(\Delta^nF\) must be of the form \((x, \Theta)^nF\); for the dependence of \(\nu\) on the degree-weight of the operand will not affect the \emph{form} of \(\Delta^n\), but only its numerical coefficients. Hence we conclude that \(F_1\) is of the form \(\phi(x, \Theta)F\); and remembering that \(\Theta^2F = 0\), \(\Theta^3F = 0\), \ldots{} whenever \(\Theta F = 0\), it is at once seen that not only (as was shown in the last lecture) must \(\Theta F\) vanish when \(F\) is persistent under the substitution \(h\), but, conversely, that when \(\Theta F = 0\), the altered value of \(F\) contains the original value as a factor (the other factor being in this case a function of \(x\) only); that is, \(F\) is persistent.}. We first generalize the formula
\[\Delta F = (\nu x + \Theta)F\]
by making \(\Theta^\kappa F\) the operand instead of \(F\).

Then, since \(i\) is the degree and \(w - \kappa\) the weight of \(\Theta^\kappa F\), instead of
\[3i + 2w = \nu,\]
we have
\[3i + 2(w - \kappa) = \nu - 2\kappa.\]
Thus,
\[\Delta\Theta^\kappa F = \{(\nu - 2\kappa)x + \Theta\}\Theta^\kappa F.\]
Again, since
\[\Delta x = \left(\frac{x}{1 + \epsilon x} - x\right) \div \epsilon = -x^2,\]
we find
\[\Delta x^\lambda\Theta^\kappa F = \lambda x^{\lambda - 1}\Theta^\kappa F.\Delta x + x^\lambda\Delta\Theta^\kappa F = -\lambda x^{\lambda + 1}\Theta^\kappa F + x^\lambda\{(\nu - 2\kappa)x + \Theta\}\Theta^\kappa F.\]
Hence we obtain the general formula
\[\Delta x^\lambda\Theta^\kappa F = x^\lambda\{(\nu - 2\kappa - \lambda)x + \Theta\}\Theta^\kappa F,\] \NFolio{S4}{434}by means of which we calculate in succession the values of \(\Delta^2F\), \(\Delta^3F\), \ldots. Thus,
\[\begin{aligned} \Delta^2F &= \Delta(\nu x + \Theta)F \\ &= \nu\Delta xF + \Delta\Theta F \\ &= \nu x\{(\nu - 1)x + \Theta\}F + \{(\nu - 2)x + \Theta\}\Theta F \\ &= \{\nu(\nu - 1)x^2 + 2(\nu - 1)x\Theta + \Theta^2\}F. \end{aligned}\]
Hence
\[\begin{aligned} \Delta^3F &= \nu(\nu - 1)\Delta x^2F + 2(\nu - 1)\Delta x\Theta F + \Delta\Theta^2F \\ &= \nu(\nu - 1)x^2\{(\nu - 2)x + \Theta\}F + 2(\nu - 1)x\{(\nu - 3)x + \Theta\}\Theta F \\ &\quad + \{(\nu - 4)x + \Theta\}\Theta^2F \\ &= \{\nu(\nu - 1)(\nu - 2)x^3 + 3(\nu - 1)(\nu - 2)x^2\Theta + 3(\nu - 2)x\Theta^2 + \Theta^3\}F. \end{aligned}\]

If \([\nu]^n\) is used to denote \(\nu(\nu - 1)(\nu - 2)\ldots\) to \(n\) factors (\([\nu]^1\) will of course mean \(\nu\)), we have shown that
\[\begin{aligned} \Delta F &= ([\nu]^1x + \Theta)F, \\ \Delta^2F &= ([\nu]^2x^2 + 2[\nu - 1]^1x\Theta + \Theta^2)F, \\ \Delta^3F &= ([\nu]^3x^3 + 3[\nu - 1]^2x^2\Theta + 3[\nu - 1]^1\Sic{362}x\Theta^2 + \Theta^3)F, \end{aligned}\]
and by induction it may be proved that in general
\[\Delta^nF = \left\{[\nu]^nx^n + n[\nu - 1]^{n-1}x^{n-1}\Theta + \frac{n(n - 1)}{1.2}[\nu - 2]^{n-2}x^{n-2}\Theta^2 + \ldots + \Theta^n\right\}F.\]
That the last term of this expression is \(\Theta^nF\) is sufficiently obvious; what we wish to prove is that, when \(m\) is any positive integer less than \(n\), the term in \(\Delta^nF\) which involves \(\Theta^m\) will be
\[\frac{n(n - 1)\ldots(n - m + 1)}{1.2.3\ldots m}[\nu - m]^{n-m}x^{n-m}\Theta^mF.\]
To find the term involving \(\Theta^m\) in \(\Delta^{n+1}F\), we need only consider the operation of \(\Delta\) on two consecutive terms of \(\Delta^nF\); none of the remaining terms will affect the result. Suppose, then, that
\[\Delta^nF = \ldots + px^{n-m}\Theta^mF + qx^{n-m+1}\Theta^{m-1}F + \ldots.\]
Operating with \(\Delta\), we find
\[\begin{aligned} \Delta^{n+1}F &= \ldots + p\Delta x^{n-m}\Theta^mF + q\Delta x^{n-m+1}\Theta^{m-1}F + \ldots \\ &= \ldots + px^{n-m}\{(\nu - n - m)x + \Theta\}\Theta^mF \\ &\quad + qx^{n-m+1}\{(\nu - n - m + 1)x + \Theta\}\Theta^{m-1}F + \ldots \\ &= \ldots + \{p(\nu - n - m) + q\}x^{n+1-m}\Theta^mF + \ldots. \end{aligned}\]
Now, assuming the general term of \(\Delta^nF\) to be as written above, we have
\[\begin{aligned} p &= \frac{n(n - 1)\ldots(n - m + 1)}{1.2.3\ldots m}[\nu - m]^{n-m}, \\ q &= \frac{n(n - 1)\ldots(n - m + 2)}{1.2.3\ldots(m - 1)}[\nu - m + 1]^{n-m+1}; \end{aligned}\]
so that
\[q = p\left\{\frac{m(\nu - m + 1)}{n - m + 1}\right\}.\] \NFolio{S4}{435}Thus the general term of \(\Delta^{n+1}F\) has for its numerical coefficient
\[\begin{aligned} p(\nu - n - m) + q &= p\left\{\frac{m(\nu - m + 1) + (\nu - n - m)(n - m + 1)}{n - m + 1}\right\} \\ &= p\left\{\frac{(n + 1)(\nu - n)}{n - m + 1}\right\} = \frac{(n + 1)n\ldots(n - m + 2)}{1.2.3\ldots m}[\nu - m]^{n+1-m}, \end{aligned}\]
which shows that the numerical coefficients in \(\Delta^{n+1}F\) obey the same law as those in \(\Delta^nF\); and as this law is true for \(n = 1, 2, 3\), it is also true universally.

We have thus shown that the general term in \(\Delta^nF\) is
\[\frac{n(n - 1)\ldots(n - m + 1)}{1.2.3\ldots m}[\nu - m]^{n-m}x^{n-m}\Theta^mF,\]
and, consequently, the corresponding general term in
\[\frac{h^n\Delta^nF}{1.2.3\ldots n} \text{ is } \frac{[\nu - m]^{n-m}}{1.2.3\ldots(n - m)}h^{n-m}x^{n-m}.\frac{h^m\Theta^mF}{1.2.3\ldots m}.\]
Now, as we have already seen,
\[F_1 = \left(1 + h\Delta + \frac{h^2}{1.2}\Delta^2 + \frac{h^3}{1.2.3}\Delta^3 + \ldots\right)F,\]
which, by merely expressing the symbolic factor as a series of powers of \(\Theta\), may be transformed into
\[\begin{aligned} F_1 &= \left(1 + [\nu]^1hx + \frac{[\nu]^2}{1.2}h^2x^2 + \frac{[\nu]^3}{1.2.3}h^3x^3 + \ldots\right)F \\ &+ \left(1 + [\nu - 1]^1hx + \frac{[\nu - 1]^2}{1.2}h^2x^2 + \frac{[\nu - 1]^3}{1.2.3}h^3x^3 + \ldots\right)h\Theta F \\ &+ \left(1 + [\nu - 2]^1hx + \frac{[\nu - 2]^2}{1.2}h^2x^2 + \frac{[\nu - 2]^3}{1.2.3}h^3x^3 + \ldots\right)\frac{h^2\Theta^2F}{1.2} \\ &+ \ldots \end{aligned}\]
where, remembering that \([\nu]^n\) stands for \(\nu(\nu - 1)(\nu - 2)\ldots\) to \(n\) factors, it is evident that the functions of \(x\) which multiply \(F\), \(h\Theta F\), \(\frac{h^2}{1.2}\Theta^2F\), \ldots{} are all of them binomial expansions. Hence we immediately obtain
\[\begin{aligned} F_1 &= (1 + hx)^\nu F + (1 + hx)^{\nu - 1}h\Theta F + (1 + hx)^{\nu - 2}\frac{h^2}{1.2}\Theta^2F + \ldots \\ &= (1 + hx)^\nu\left\{1 + (1 + hx)^{-1}h\Theta + (1 + hx)^{-2}\frac{h^2\Theta^2F}{1.2}\Sic{363} + \ldots\right\}F, \end{aligned}\]
and finally,
\[F_1 = (1 + hx)^\nu e^{\frac{h\Theta}{1 + hx}}F.\]

Mr Hammond has remarked that, with a slight modification, the foregoing demonstration will serve to establish the analogous theorem, that
\[F_1 = (1 + ht)^{-\mu}e^{-\frac{hV_1}{1 + ht}}F,\] \NFolio{S4}{436}where, as before, \(F\) means any homogeneous and isobaric function of degree \(i\) and weight \(w\) in the letters \(y\), \(t\), \(a\), \(b\), \(c\), \ldots; and \(F_1\) is what \(F\) becomes when, leaving \(y\) unaltered, we change \(x\) into \(x + hy\), where \(h\) is any finite quantity. Instead of the operator
\[\Theta = -y\partial_t + a\partial_b + 2b\partial_c + 3c\partial_d + \ldots = -y\partial_t + \Omega\]
we have
\[-V_1 = yt\partial_y + t^2\partial_t - 2a^2\partial_b - 5ab\partial_c - \ldots = yt\partial_y + t^2\partial_t - V\FnM{en421};\]\FnT{en421}{This theorem was stated without proof in Lecture VIII, where, through inadvertence, the term \(yt\partial_y\) in the expression for \(V_1\) was omitted.}
and instead of \(\nu = 3i + 2w\), a different number, \(\mu = 3i + w\) (which I have called the characteristic), taken negatively.

If we suppose that
\[\begin{array}{llclccccccl} & F_1 & \text{is what} & F & \text{becomes} & \text{on} & \text{changing} & x & \text{into} & x + hy, \\ \text{and} & F_2 & \text{„} & F\Sic{364} & \text{„} & \text{„} & \text{„} & x & \text{„} & x + \epsilon y, \\ \text{then} & F_2 & \text{„} & F & \text{„} & \text{„} & \text{„} & x & \text{„} & x + (h + \epsilon)y. \end{array}\]
Hence, if
\[F_1 = F + hP + \frac{h^2}{1.2}Q + \frac{h^3}{1.2.3}R + \ldots,\]
we must have
\[\begin{aligned} F_2 &= F + (h + \epsilon)P + \frac{(h + \epsilon)^2}{1.2}Q + \frac{(h + \epsilon)^3}{1.2.3}R + \ldots \\ &= F_1 + \epsilon\frac{dF_1}{dh} + \ldots. \end{aligned}\]
Thus, if \(\epsilon\) be regarded as infinitesimal, and we write
\[\frac{F_2 - F_1}{\epsilon} = \Delta F_1,\]
it follows that
\[\Delta F_1 = P + hQ + \frac{h^2}{1.2}R + \ldots.\]
But, by the direct operation of \(\Delta\), we find
\[\Delta F_1 = \Delta F + h\Delta P + \frac{h^2}{1.2}\Delta Q + \ldots,\]
and, comparing these two values of \(\Delta F_1\),
\[\begin{aligned} P &= \Delta F, \\ Q &= \Delta P = \Delta^2F, \\ R &= \Delta Q = \Delta^3F, \\ \hdotsfor{2} \end{aligned}\]
Hence it follows that
\[F_1 = F + h\Delta F + \frac{h^2}{1.2}\Delta^2F + \frac{h^3}{1.2.3}\Delta^3F + \ldots.\] \NFolio{S4}{437}It remains to find the value of \(\Delta^nF\). This can be effected by means of formulae given in Lecture VIII., where it is shown that
\[\begin{aligned} \Delta x &= y, \\ \Delta y &= 0, \\ \Delta t &= -t^2, \\ \Delta a &= -3at, \\ \Delta b &= -4bt - 2a^2, \\ \Delta c &= -5ct - 5ab, \\ \Delta d &= -6dt - 6ac - 3b^2, \\ \Delta e &= -7et - 7ad - 7bc, \\ \hdotsfor{2} \end{aligned}\]

We now show that
\[\Delta F = -(\mu t + V_1)F,\]
where
\[V_1 = V - t^2\partial_t - yt\partial_y,\]
just as in the cognate theorem we had
\[\Delta F = (\nu x + \Theta)F.\]

Since \(F\) is a function of \(y\), \(t\), \(a\), \(b\), \(c\), \ldots{} without \(x\), it is evident that
\[\begin{aligned} \Delta F &= \frac{dF}{dy}\Delta y + \frac{dF}{dt}\Delta t + \ldots \\ &= -t(t\partial_t + 3a\partial_a + 4b\partial_b + 5c\partial_c + \ldots)F \\ &\quad - \{2a^2\partial_b + 5ab\partial_c + (6ac + 3b^2)\partial_d + \ldots\}F, \end{aligned}\]
where the part of \(\Delta F\) which is independent of \(t\) is \(-VF\).

Now,
\[y\partial_y + t\partial_t + a\partial_a + b\partial_b + c\partial_c + \ldots = i\]
and
\[-2y\partial_y - t\partial_t + b\partial_b + 2c\partial_c + \ldots = w;\]
so that
\[t\partial_t + 3a\partial_a + 4b\partial_b + 5c\partial_c + \ldots = 3i + w - y\partial_y - t\partial_t.\]
Hence, writing \(3i + w = \mu\),
\[\begin{aligned} \Delta F &= -t(\mu - y\partial_y - t\partial_t)F - VF \\ &= -(\mu t + V_1)F, \end{aligned}\]
where
\[V_1 = V - t^2\partial_t - yt\partial_y.\]

Observing that \(V_1^\kappa F\) is of degree \(i + \kappa\) and weight \(w - \kappa\); since
\[3(i + \kappa) + (w - \kappa) = \mu + 2\kappa,\]
we see that
\[\Delta V_1^\kappa F = -\{(\mu + 2\kappa)t + V_1\}V_1^\kappa F.\]
Again,
\[\begin{aligned} \Delta t^\lambda V_1^\kappa F &= \lambda t^{\lambda - 1}V_1^\kappa F.\Delta t + t^\lambda\Delta V_1^\kappa F \\ &= -\lambda t^{\lambda + 1}V_1^\kappa F - t^\lambda\{(\mu + 2\kappa)t + V_1\}V_1^\kappa F. \end{aligned}\]
We thus obtain the formula
\[\Delta t^\lambda V_1^\kappa F = -t^\lambda\{(\mu + \lambda + 2\kappa)t + V_1\}V_1^\kappa F, \tag{1}\]
analogous to the one previously employed,
\[\Delta x^\lambda\Theta^\kappa F = x^\lambda\{(\nu - 2\kappa - \lambda)x + \Theta\}\Theta^\kappa F. \tag{2}\]

\NFolio{S4}{438}The remainder of the work will be step for step the same for this as for the previous theorem. In fact, by using (1) just as we used (2), we shall deduce
\[F_1 = (1 + ht)^{-\mu}e^{-\frac{hV_1}{1 + ht}}F, \tag{3}\]
just as we deduced the analogous formula
\[F_1 = (1 + hx)^\nu e^{\frac{h\Theta}{1 + hx}}F. \tag{4}\]

The reason of this is obvious: by interchanging \(x\) and \(t\), \(\mu\) and \(-\nu\), \(\Theta\) and \(-V_1\), we interchange the formulae (1) and (2), (3) and (4).

It may be well to observe that if we use \(S_h\) to denote a substitution of such a nature that
\[S_\epsilon S_h = S_{h + \epsilon},\]
and if (regarding \(\epsilon\) as an infinitesimal) we write
\[\frac{S_\epsilon - 1}{\epsilon} = \Delta,\]
then in general
\[S_hF = e^{h\Delta}F.\]

The proof of this proposition is virtually contained in what precedes.

\ShortRule
\Head{LECTURE XXIV.}
Whenever a rational integral function of \(x\), \(y\), \(t\), \(a\), \(b\), \(c\), \ldots{} is persistent in form under the general linear substitution, it cannot contain explicitly either \(x\), \(y\) or \(t\), but must be a function of the remaining letters \(a\), \(b\), \(c\), \ldots{} (the successive modified derivatives, beginning with the second, of \(y\) with respect to \(x\)) alone.

For if, keeping \(y\) unaltered, we change \(x\) into \(x + \alpha\), where \(\alpha\) is any arbitrary constant which may be regarded as an infinitesimal, the derivatives \(t\), \(a\), \(b\), \(c\), \ldots{} are not affected by this change, and consequently the function
\[F = F(x, y, t, a, b, c, \ldots) \text{ becomes } F + \alpha\frac{dF}{dx},\]
which cannot be divisible by \(F\) unless \(\frac{dF}{dx} = 0\).

(The alternative hypothesis of \(\frac{dF}{dx}\) being divisible by \(F\) is inadmissible, because \(F\) is a rational integral function.)

Hence \(F\) cannot contain \(x\) explicitly; and if we write \(y + \beta\) for \(y\), keeping \(x\) unchanged, we see, in like manner, that \(F\) cannot contain \(y\) explicitly.

\NFolio{S4}{439}Again, if in the function
\[F = F(t, a, b, c, \ldots)\]
we change \(x\), \(y\) into \(x + \alpha\), \(y + \beta_{\prime}x + \beta\), the effect of this substitution will be to increase \(t\) by the arbitrary constant \(\beta_{\prime}\), without altering any of the remaining derivatives \(a\), \(b\), \(c\), \ldots.

Hence, in order that the form of \(F\) may still be persistent, we must have \(\frac{dF}{dt} = 0\); the reasoning being just the same as that by which \(\frac{dF}{dx}\) was seen to vanish. Thus, \(F\) does not contain \(t\) explicitly. Moreover, the function
\[F = F(a, b, c, \ldots)\]
must be both homogeneous and isobaric.

For the substitution of \(\alpha_{\prime}x + \alpha\), \(\beta_{\prime\prime}y + \beta_{\prime}x + \beta\) for \(x\), \(y\), respectively, will multiply the letters
\[a,\quad b,\quad c,\quad d, \ldots\]
by
\[\beta_{\prime\prime}\alpha_{\prime}^{-2},\quad \beta_{\prime\prime}\alpha_{\prime}^{-3},\quad \beta_{\prime\prime}\alpha_{\prime}^{-4},\quad \beta_{\prime\prime}\alpha_{\prime}^{-5}, \ldots.\]
Each term of \(F\) will therefore be multiplied by a positive power of \(\beta_{\prime\prime}\) and a negative power of \(\alpha_{\prime}\).

Let one of the terms of \(F\) be \(a^{\lambda_0}b^{\lambda_1}c^{\lambda_2}d^{\lambda_3}\ldots\). It will be multiplied by
\[\beta_{\prime\prime}^{\lambda_0 + \lambda_1 + \lambda_2 + \lambda_3 + \ldots}\alpha_{\prime}^{-(2\lambda_0 + 3\lambda_1 + 4\lambda_2 + 5\lambda_3 + \ldots)}.\]

In order that \(F\) may retain its form, this multiplier must be the same for every term of \(F\), no matter what arbitrary values are assigned to \(\alpha_{\prime}\) and \(\beta_{\prime\prime}\). This can only happen when, for all terms of the function \(F\), we have
\[\lambda_0 + \lambda_1 + \lambda_2 + \lambda_3 + \ldots = \text{const.}\]
and
\[\lambda_1 + 2\lambda_2 + 3\lambda_3 + \ldots = \text{const.},\]
that is, when \(F\) is homogeneous and isobaric.

We have thus proved that among all the rational integral functions of \(x\), \(y\), \(t\), \(a\), \(b\), \(c\), \ldots{} the only ones persistent under the substitution of \(\alpha + \alpha_{\prime}x\), \(\beta + \beta_{\prime}x + \beta_{\prime\prime}y\) for \(x\), \(y\), respectively, are such as simultaneously satisfy the conditions of not explicitly containing \(x\), \(y\) or \(t\), and of being homogeneous and isobaric in the remaining letters \(a\), \(b\), \(c\), \ldots.

If \(F\), any function satisfying these conditions, merely acquires an extraneous factor when, leaving \(y\) unaltered, we change \(x\) into \(x + hy\), the form of \(F\) will be persistent under the general linear substitution. For both \(\alpha + \alpha_{\prime}(x + hy)\) and \(\beta + \beta_{\prime}(x + hy) + \beta_{\prime\prime}y\) are general linear functions of \(x\), \(y\), 1.

Now, the change of \(x\) into \(x + hy\) converts (as was shown in the preceding lecture) \(F\) into
\[F_1 = (1 + ht)^{-\mu}e^{-\frac{hV_1}{1 + ht}}F,\]
where
\[V_1 = V - t^2\partial_t - yt\partial_y.\]

\NFolio{S4}{440}But, since neither \(y\) nor \(t\) occurs in \(F\), we must have
\[\partial_yF = 0 \text{ and } \partial_tF = 0.\]

Consequently,
\[V_1F = VF,\quad V_1^2F = V^2F,\]
and so on. Hence
\[\begin{aligned} F_1 &= (1 + ht)^{-\mu}e^{-\frac{hV}{1 + ht}}F \\ &= (1 + ht)^{-\mu}F - (1 + ht)^{-\mu - 1}hVF + (1 + ht)^{-\mu - 2}\frac{h^2V^2}{1.2}F - \ldots. \end{aligned}\]

Unless \(VF\), \(V^2F\), \(V^3F\), \ldots{} all of them vanish, \(F_1\) cannot contain \(F\) as a factor. If it could, \(VF\), \(V^2F\), \ldots{} would all have to be divisible by \(F\). But this is impossible; for \(VF\), a rational integral function of \(a\), \(b\), \(c\), \ldots{} whose weight is \(w - 1\), cannot be divisible by \(F\), a rational integral function of weight \(w\).

We must therefore have
\[VF = 0\]
(which implies \(V^2F = 0\), etc.) as the necessary and sufficient condition of the persistence of the form of \(F\) under the general linear substitution. In other words, \(F\) must be a pure reciprocant.

In order that \(F\) may also be persistent in form under the general homographic substitution, it must (besides being a pure reciprocant) be subject to annihilation by the operator
\[\Omega = a\partial_b + 2b\partial_c + 3c\partial_d + \ldots.\]

For it was seen, in the preceding lecture, that the special homographic substitution in which \(\frac{x}{1 + hx}\), \(\frac{y}{1 + hx}\) are written instead of \(x\), \(y\), respectively, has the effect of changing any homogeneous and isobaric function \(F\) into \(F_1\), where
\[\begin{gathered} F_1 = (1 + hx)^\nu e^{\frac{h\Theta}{1 + hx}}F, \\ \Theta = \Omega - y\partial_t. \end{gathered}\]

When the letter \(t\) does not occur in \(F\), we may write \(\partial_tF = 0\), so that \(\Theta\) becomes simply \(\Omega\), and the above formula becomes
\[F_1 = (1 + hx)^\nu e^{\frac{h\Omega}{1 + hx}}F.\]

Hence it follows immediately that, when \(F\) is a rational integral function of the letters \(a\), \(b\), \(c\), \ldots, the condition \(\Omega F = 0\) is sufficient as well as necessary to ensure the persistence of the form of \(F\) under the special homographic substitution we have employed.

But when \(F\) is a pure reciprocant it also satisfies the condition \(VF = 0\), and it is the simultaneous satisfaction of \(\Omega F = 0\) and \(VF = 0\) that ensures \NFolio{S4}{441}the persistence of the form of \(F\) under the most general homographic substitution. This may be shown by combining the substitution \(\frac{x}{1 + hx}\), \(\frac{y}{1 + hx}\) (for which \(F\) is persistent when, and only when, \(\Omega F = 0\)) with the general linear substitution (for which \(VF = 0\) is the necessary and sufficient condition of the persistence of the form of \(F\)), so as to obtain the most general homographic substitution. Thus the linear substitution
\[\left.\begin{aligned} x &= lx_{\prime} + my_{\prime} + n \\ y &= l'x_{\prime} + m'y_{\prime} + n' \end{aligned}\right\},\]
when combined with
\[x_{\prime} = \frac{x_{\prime\prime}}{1 + hx_{\prime\prime}},\quad y_{\prime} = \frac{y_{\prime\prime}}{1 + hx_{\prime\prime}},\]
gives the substitution
\[\left.\begin{aligned} x &= \frac{lx_{\prime\prime} + my_{\prime\prime} + n(1 + hx_{\prime\prime})}{1 + hx_{\prime\prime}} \\ y &= \frac{l'x_{\prime\prime} + m'y_{\prime\prime} + n'(1 + hx_{\prime\prime})}{1 + hx_{\prime\prime}} \end{aligned}\right\},\]
in which both the numerators are general linear functions.

By combining the substitution just obtained with the linear substitution
\[x_{\prime\prime} = \lambda x_{\prime\prime\prime} + \mu y_{\prime\prime\prime} + \nu,\quad y_{\prime\prime} = y_{\prime\prime\prime},\]
the denominator of each fraction is changed into a general linear function, and thus, by combining the special homographic substitution \(\frac{x}{1 + hx}\), \(\frac{y}{1 + hx}\) with two linear substitutions, we arrive at the most general homographic substitution.

This proves that the necessary and sufficient condition of \(F\) being a \emph{homographically persistent} form is the coexistence of the two conditions
\[VF = 0,\quad \Omega F = 0.\]

Thus a Projective Reciprocant, or Principiant, or Differential Invariant, combines the natures of a Pure Reciprocant and Invariant \emph{in respect of the elements.}

Notice that every Pure Reciprocant is an Invariant of the Reciprocal Function (that is, the numerator of the expression for \(\frac{d^nx}{dy^n}\) in terms of \(\frac{dy}{dx}\), \(\frac{d^2y}{dx^2}\), \ldots, or what is the same in terms of the modified derivatives \(t\), \(a\), \(b\), \ldots), but the elements of such invariants are \emph{not} the original simple elements, but more or less complicated functions of them.

What has just been stated is obvious from the fact that all invariants of the “reciprocal function” have been shown to be pure reciprocants (\emph{vide} Lecture XIX.). The ordinary protomorph invariants of this function will \NFolio{S4}{442}have for their leading term a power of \(a\) multiplied by a single letter. Consequently, by reasoning previously employed in these lectures, every pure reciprocant will be a rational function of invariants of the Reciprocal Function divided by some power of \(a\). Thus, for example, the Reciprocal Function
\[14a^4 - 21a^2bt + 3(2ac + b^2)t^2 - dt^3 = (\alpha, \beta, \gamma, \delta \Qbr1, -t)^3\]
if
\[\alpha = 14a^4,\quad \beta = 7a^2b,\quad \gamma = 2ac + b^2,\quad \delta = d.\]

The two protomorph invariants of this reciprocal function are
\[\alpha\gamma - \beta^2 = 7a^4(4ac - 5b^2)\]
and
\[\alpha^2\delta - 3\alpha\beta\gamma + 2\beta^3 = 196a^6(a^2d - 3abc + 2b^3).\]

All other pure reciprocants of extent 3 may be rationally expressed in terms of \(a\) and the two protomorphs \(4ac - 5b^2\), \(a^2d - 3abc + 2b^3\); that is, all pure reciprocants of extent 3 are invariants of the reciprocal function of extent 3.

The reasoning employed can be applied with equal facility to the general case of extent \(n\).

Instead of \(\frac{x}{1 + hx}\), \(\frac{y}{1 + hx}\), let us consider the special homographic substitution \(\frac{1}{x}\), \(\frac{y}{x}\) employed by M. Halphen.

Writing
\[X = \frac{1}{x} \text{ and } Y = \frac{y}{x},\]
let \(Y_1\), \(Y_2\), \(Y_3\), \ldots{} denote the successive derivatives of \(Y\) with respect to \(X\), and \(y_1\), \(y_2\), \(y_3\), \ldots{} those of \(y\) with respect to \(x\). Then
\[\begin{aligned} Y &= x^{-1}y, \\ Y_1 &= -x\left(y_1 - \frac{1}{x}y\right), \\ Y_2 &= x^3y_2, \\ Y_3 &= -x^5\left(y_3 + \frac{3}{x}y_2\right), \\ Y_4 &= x^7\left(y_4 + \frac{8}{x}y_3 + \frac{12}{x^2}y_2\right), \\ Y_5 &= -x^9\left(y_5 + \frac{15}{x}y_4 + \frac{60}{x^2}y_3 + \frac{60}{x^3}y_2\right), \\ \hdotsfor{2} \end{aligned}\]

Hence, if \(a\), \(b\), \(c\), \(d\), \ldots{} are the successive modified derivatives (beginning with the second) of \(y\) with respect to \(x\), and \(a'\), \(b'\), \(c'\), \(d'\), \ldots{} the corresponding \NFolio{S4}{443}modified derivatives of \(Y\) with respect to \(X\), it follows immediately that
\[\begin{aligned} a' &= x^3a, \\ b' &= -x^5\left(b + \frac{1}{x}a\right), \\ c' &= x^7\left(c + \frac{2}{x}b + \frac{1}{x^2}a\right), \\ d' &= -x^9\left(d + \frac{3}{x}c + \frac{3}{x^2}b + \frac{1}{x^3}a\right), \\ \hdotsfor{2} \end{aligned}\]

Attributing the weights 0, 1, 2, 3, \ldots{} to the letters \(a\), \(b\), \(c\), \(d\), \ldots, it is very easily seen that if \(F\) is any homogeneous and isobaric function of degree \(i\) and weight \(w\),
\[F(a', b', c', \ldots) = (-)^wx^{3i + 2w}F\left(a, b + \frac{1}{x}a, c + \frac{2}{x}b + \frac{1}{x^2}a, \ldots\right).\]

But we proved (in Lecture XXII.) that for all values of \(h\)
\[F(a, b + ah, c + 2bh + ah^2, \ldots) = e^{h\Omega}F(a, b, c, \ldots).\]

Hence, making \(h = \frac{1}{x}\), we obtain
\[F(a', b', c', d', \ldots) = (-)^wx^{3i + 2w}e^{\frac{\Omega}{x}}F(a, b, c, \ldots),\]
which proves that the satisfaction of
\[\Omega F(a, b, c, \ldots) = 0\]
is the necessary and sufficient condition for the persistence of the form of \(F\) under the Halphenian substitution \(\frac{1}{x}\), \(\frac{y}{x}\).

Similarly we might prove that \(F(y,\penalty300  t,\penalty300  a,\penalty300  b,\penalty300  c,\penalty300  \ldots)\), which contains \(y\) and \(t\), but not \(x\), is changed by the substitution \(\frac{1}{x}\), \(\frac{y}{x}\) into
\[(-)^wx^\nu e^{\frac{\Theta}{x}}F(y, t, a, b, c, \ldots),\]
where
\[\Theta = -y\partial_t + a\partial_b + 2b\partial_c + \ldots = \Omega - y\partial_t;\]
or we may deduce this result from the formula, demonstrated in the preceding lecture of this course,
\[F_1 = (1 + hx)^\nu e^{\frac{h\Theta}{1 + hx}}F,\]
in which \(F_1\) is what \(F\) becomes in consequence of the substitution \(\frac{x}{1 + hx}\), \(\frac{y}{1 + hx}\) impressed on the variables.

\NFolio{S4}{444}Let \(i\) be the degree and \(\omega\) the weight measured by the sum of the orders of differentiation in each term of
\[F(y, t, a, b, c, \ldots).\]

If we measure the weight by the sum of the orders of differentiation of every term of \(F\) diminished by 2 units for each letter in the term, then
\[w = \omega - 2i \text{ and } 2\omega - i = 3i + 2w = \nu.\]

Let
\[F(y, t, a, b, c, \ldots) \text{ become } F'(y, t, a, b, c, \ldots),\]
when we change
\[x \text{ into } qx + p \text{ and } y \text{ into } ry;\]
then
\[F'(y, t, a, b, c, \ldots) = r^iq^{-\omega}F(y, t, a, b, c, \ldots).\]

A further substitution \(\frac{x}{1 + hx}\), \(\frac{y}{1 + hx}\), impressed on the variables in \(F'\), will convert the original variables into
\[\frac{qx}{1 + hx} + p \text{ and } \frac{ry}{1 + hx},\]
that is, into
\[\frac{p(1 + hx) + qx}{1 + hx} \text{ and } \frac{ry}{1 + hx}.\]

The function \(F'\) is at the same time changed into
\[r^iq^{-\omega}(1 + hx)^\nu e^{\frac{h\Theta}{1 + hx}}F(y, t, a, b, c, \ldots).\]

If now, in the above, we write \(p = h\), \(q = -h^2\), \(r = h\), we shall have changed the original variables \(x\), \(y\) into \(\frac{h}{1 + hx}\), \(\frac{hy}{1 + hx}\), and the original function \(F\) into
\[h^i(-h^2)^{-\omega}(1 + hx)^\nu e^{\frac{h\Theta}{1 + hx}}F = (-)^\omega h^{i - 2\omega}(1 + hx)^\nu e^{\frac{h\Theta}{1 + hx}}F = (-)^w\left(\frac{1 + hx}{h}\right)^\nu e^{\frac{h\Theta}{1 + hx}}F.\]

Let \(h\) become infinite; then \(\frac{h}{1 + hx}\), \(\frac{hy}{1 + hx}\) and \((-)^w\left(\frac{1 + hx}{h}\right)^\nu e^{\frac{h\Theta}{1 + hx}}F\) become \(\frac{1}{x}\), \(\frac{y}{x}\) and \((-)^wx^\nu e^{\frac{\Theta}{x}}F\), showing that the substitution \(\frac{1}{x}\), \(\frac{y}{x}\) changes \(F\) into \((-)^wx^\nu e^{\frac{\Theta}{x}}F\).

\ShortRule
\NFolio{S4}{445}\Head{LECTURE XXV.}
In a letter to me dated June 14th, 1886, M. Halphen calls forms which are persistent under the substitution \(\frac{1}{x}\), \(\frac{y}{x}\), \emph{Invariants d'homologie.} He uses the letters
\[a_0, a_1, a_2, a_3, \ldots a_n,\]
to denote \(y\) and its successive modified derivatives with respect to \(x\); and, supposing them to become
\[A_0, A_1, A_2, A_3, \ldots A_n,\]
in consequence of the substitution \(\frac{1}{x}\), \(\frac{y}{x}\), gives, in the briefest possible manner, two very ingenious proofs of the formula
\[A_n = (-)^nx^{2n-1}\left\{a_n + \frac{n - 2}{1.x}a_{n-1} + \frac{(n - 2)(n - 3)}{1.2.x^2}a_{n-2} + \ldots\right\},\]
from which he deduces the theorem that the substitution in question changes any homogeneous and isobaric function \(f\), of degree \(i\) and weight \(\omega\) in
\[a_0, a_1, a_2, a_3, \ldots a_n,\]
into
\[F = (-)^\omega x^{2\omega - i}e^{\frac{\Theta}{x}}f,\]
where \(\Theta\) is the partial differential operator
\[-a_0\partial_{a_1} + a_2\partial_{a_3} + 2a_3\partial_{a_4} + \ldots + (n - 2)a_{n-1}\partial_{a_n}.\]

I give the two proofs mentioned above in M. Halphen's own words, adding occasional footnotes, and making slight changes in the literation of his formulae when it seems desirable to do so.

\QHere{q7}
Let
\[X = \frac{1}{x},\quad Y = \frac{y}{x}.\]

By a familiar formula (Schlömilch, Compendium II.) we have
\[\frac{d^ny}{dX^n} = (-1)^nx^{n+1}\frac{d^n}{dx^n}(x^{n-1}y)\FnM{en422},\]\FnT{en422}{An easy inductive proof of this may be obtained as follows: \NPar Since \[\frac{d}{dX} = -x^2\frac{d}{dx} \text{ we have } \frac{d^{\kappa+1}y}{dX^{\kappa+1}} = -x^2\frac{d}{dx}\left(\frac{d^\kappa y}{dX^\kappa}\right).\] \NPar Hence, assuming the truth of the formula when \(n = \kappa\), we find \[\begin{aligned} \frac{d^{\kappa+1}y}{dX^{\kappa+1}} &= (-)^{\kappa+1}x^2\frac{d}{dx}\left\{x^{\kappa+1}\frac{d^\kappa}{dx^\kappa}(x^{\kappa-1}y)\right\} \\ &= (-)^{\kappa+1}x^2\left\{x^{\kappa+1}\frac{d^{\kappa+1}}{dx^{\kappa+1}}(x^{\kappa-1}y) + (\kappa + 1)x^\kappa\frac{d^\kappa}{dx^\kappa}(x^{\kappa-1}y)\right\} \\ &= (-)^{\kappa+1}x^{\kappa+2}\left\{x\frac{d^{\kappa+1}}{dx^{\kappa+1}}(x^{\kappa-1}y) + (\kappa + 1)\frac{d^\kappa}{dx^\kappa}(x^{\kappa-1}y)\right\} \\ &= (-)^{\kappa+1}x^{\kappa+2}\frac{d^{\kappa+1}}{dx^{\kappa+1}}(x^\kappa y). \end{aligned}\] \NPar Thus, if the formula is true for \(n = \kappa\), it will be equally so when \(n = \kappa + 1\). But it is obviously true when \(n = 1\) \(\left(\text{when it becomes } \frac{dy}{dX} = -x^2\frac{dy}{dx}\right)\), and therefore holds universally.} \NFolio{S4}{446}and since
\[Y = Xy,\]
it follows that
\[\begin{aligned} \frac{d^nY}{dX^n} &= X\frac{d^ny}{dX^n} + n\frac{d^{n-1}y}{dX^{n-1}} = (-1)^nx^n\left\{\frac{d^n}{dx^n}(x^{n-1}y) - n\frac{d^{n-1}}{dx^{n-1}}(x^{n-2}y)\right\} \\ &= (-1)^nx^{2n-1}\left\{y_n + \frac{n(n - 2)}{1.x}y_{n-1} + \frac{n(n - 1)(n - 2)(n - 3)}{1.2.x^2}y_{n-2} + \ldots\right\}\FnM{en423}. \end{aligned}\]\FnT{en423}{For, expanding by Leibnitz's Theorem, \[\begin{aligned} \frac{d^n}{dx^n}(x^{n-1}y) - n\frac{d^{n-1}}{dx^{n-1}}(x^{n-2}y) &= x^{n-1}y_n + n(n - 1)x^{n-2}y_{n-1} + \frac{n(n - 1)}{1.2}(n - 1)(n - 2)x^{n-3}y_{n-2} + \ldots \\ &\quad - n\{x^{n-2}y_{n-1} + (n - 1)(n - 2)x^{n-3}y_{n-2} + \ldots\} \\ &= x^{n-1}y_n + n(n - 2)x^{n-2}y_{n-1} + \frac{n(n - 1)(n - 2)(n - 3)}{1.2}x^{n-3}y_{n-2} + \ldots. \end{aligned}\]} If we set
\[\frac{d^nY}{dX^n} = n!\,A_n,\quad y_n = n!\,a_n,\]
we get
\[A_n = (-1)^nx^{2n-1}\left\{a_n + \frac{n - 2}{1.x}a_{n-1} + \frac{(n - 2)(n - 3)}{1.2.x^2}a_{n-2} + \ldots\right\}. \tag{I}\]
Let
\[\Theta f = \Sigma(n - 2)a_{n-1}\frac{\partial f}{\partial a_n}\FnM{en424}.\]\FnT{en424}{The summation extending to all positive integral values of \(n\), from 1 to \(\infty\), so that \[\Theta = -a_0\partial_{a_1} + a_2\partial_{a_3} + 2a_3\partial_{a_4} + 3a_4\partial_{a_5} + \ldots.\] \NPar Remembering that Halphen's \(a_0\), \(a_1\), \(a_2\), \(a_3\), \ldots{} have the same meaning as our \(y\), \(t\), \(a\), \(b\), \ldots, this operator is \(-y\partial_t + a\partial_b + 2b\partial_c + 3c\partial_d + \ldots\) identical with the \(\Theta\) used in previous lectures.} Then we have
\[\begin{aligned} \Theta a_n &= (n - 2)a_{n-1}, \\ \Theta^2a_n &= (n - 2)(n - 3)a_{n-2}, \\ \hdotsfor{2} \\ A_n &= (-1)^nx^{2n-1}\left\{a_n + \frac{1}{1.x}\Theta a_n + \frac{1}{1.2.x^2}\Theta^2a_n + \ldots\right\}. \end{aligned}\]

Consequently, for a function containing \(a_0\), \(a_1\), \(a_2\), \ldots, with degree \(i\) and weight \(\omega\) in every term, we have
\[F = (-1)^\omega x^{2\omega - i}\left\{f + \frac{1}{1.x}\Theta f + \frac{1}{1.2.x^2}\Theta^2f + \ldots\right\}\FnM{en425}.\quad \text{Q.E.D.}\]\FnT{en425}{We may show without much difficulty that, when \(\Theta_1\), \(\Theta_2\), \(\Theta_3\), \ldots{} are each of them equivalent to \(\Theta\), but \(\Theta_1\) acts on \(u\) only, \(\Theta_2\) on \(v\), \(\Theta_3\) on \(w\), and so on, \(\Theta uvw\ldots = (\Theta_1 + \Theta_2 + \Theta_3 + \ldots)uvw\ldots\). From this it can be deduced that \(\Theta^\kappa uvw\ldots = (\Theta_1 + \Theta_2 + \Theta_3 + \ldots)^\kappa uvw\ldots\), when \(\kappa\) is any positive integer. Now let the number of the functions \(u\), \(v\), \(w\), \ldots{} be \(i\), and suppose that \[u = a_n,\quad v = a_p,\quad w = a_q, \ldots;\] suppose, also, that the weight \(n + p + q + \ldots = \omega\). Then \[\begin{aligned} A_nA_pA_q\ldots &= (-)^\omega x^{2\omega - i}\left(e^{\frac{\Theta}{x}}a_n\right)\left(e^{\frac{\Theta}{x}}a_p\right)\left(e^{\frac{\Theta}{x}}a_q\right)\ldots = (-)^\omega x^{2\omega - i}e^{\frac{1}{x}(\Theta_1 + \Theta_2 + \Theta_3 + \ldots)}a_na_pa_q\ldots \\ &= (-)^\omega x^{2\omega - i}e^{\frac{\Theta}{x}}a_na_pa_q\ldots \end{aligned}\] (for by what precedes \(\Theta_1 + \Theta_2 + \Theta_3 + \ldots\) may be replaced by \(\Theta\)). Taking \(a_na_pa_q\ldots\) and \(A_nA_pA_q\ldots\) to be corresponding terms of \(f\) and \(F\), we see at once that \[F = (-)^\omega x^{2\omega - i}e^{\frac{\Theta}{x}}f.\]}

\NFolio{S4}{447}\Head{\emph{Another Proof of Formula} (I)\Fn{If \(x\) becomes \(x + h\) in consequence of the augmentation of \(X\) by an arbitrary quantity \(H\), the increment of \(x\) will not be a constant, but will depend on \(X\) as well as on \(H\). The value of \(h\) may be found at once by eliminating \(x\) between \(X = \frac{1}{x}\) and \(X + H = \frac{1}{x + h}\), when we obtain \(X + H = \frac{X}{1 + hX}\), and consequently \(h = -\frac{H}{X(X + H)}\). \NPar This increase of \(X\) also changes \(y\) and \(Y\) (functions of \(x\) and \(X\), whose original values were \(a_0\) and \(A_0\) before the augmentation of \(X\) took place) into \[y = a_0 + ha_1 + h^2a_2 + \ldots + h^na_n + \ldots\] and into \[Y = A_0 + HA_1 + H^2A_2 + \ldots + H^nA_n + \ldots.\] These altered values of \(y\) and \(Y\) are the ones used in this second proof; the other letters retain their original signification.}.}
If we change \(X\) and \(x\) to \(X + H\) and \(x + h\), we have
\[h = -\frac{H}{X(X + H)}.\]

Now the formula
\[y = a_0 + ha_1 + h^2a_2 + \ldots + h^na_n + \ldots,\]
written \emph{symbolically}\Fn{The word \emph{symboliquement} indicates, whenever it is used, that powers of \(a\) are to be replaced by suffixes of corresponding value. For example, in the final result \[A_n = (-)^nx^{2n-1}\left(a^n + \frac{n - 2}{x}a^{n-1} + \ldots\right)\] is to be replaced by \[A_n = (-)^nx^{2n-1}\left(a_n + \frac{n - 2}{x}a_{n-1} + \ldots\right).\] \NPar In our notation the final result is \(A_{n+2} = (-)^nx^{2n+3}\left(a,\penalty300  b,\penalty300  c,\penalty300  d,\penalty300  \ldots \Qbr\frac{1}{x},\penalty300  1\right)^n\).} as
\[y = \frac{1}{1 - ah},\]
becomes
\[y = \frac{X(X + H)}{X^2 + H(X + a)}.\]
We also have
\[Y = (X + H)y,\]
so \emph{symbolically} we have
\[Y = \frac{X(X + H)^2}{X^2 + H(X + a)}. \tag{II}\]

If we expand the right-hand side of (II) in ascending powers of \(H\), the coefficient of \(H^n\) is \(A_n\). Now this expansion is
\[\begin{aligned} Y = X\Bigg\{1 &+ \left(1 - \frac{a}{X}\right)\frac{H}{X} + \left(\frac{a}{X}\right)^2\left(\frac{H}{X}\right)^2 \\ &+ \ldots + (-1)^n\left(\frac{H}{X}\right)^n\left(1 + \frac{a}{X}\right)^{n-2}\left(\frac{a}{X}\right)^2 + \ldots\Bigg\} \end{aligned},\]
\NFolio{S4}{448}so \emph{symbolically} we have
\[A_n = (-1)^n\frac{1}{X^{n+1}}\left(1 + \frac{a}{X}\right)^{n-2}a^2 = (-1)^nx^{2n-1}\left(a + \frac{1}{x}\right)^{n-2}a^2,\]
which is exactly formula (I).

We may regard the coefficients \(a\), \(b\), \(c\), \ldots{} of the ordinary binary Quantic in \(u\), \(v\),
\[(a, b, c, \ldots \Qbr u, v)^n,\]
as the successive modified derivatives, beginning with the second, of a new variable \(y\) with respect to another new variable \(x\).

Any invariant \(I\) of this Quantic will then retain its form unaltered, or at most merely acquire an extraneous factor, if
\[\begin{array}{lcccccccl} \text{(1)} & \text{leaving} & x, y, v & \text{unaltered} & \text{we} & \text{change} & u & \text{into} & u + \lambda v, \\ \text{(2)} & \text{„} & u, v & \text{„} & \text{„} & \text{„} & x, y & \text{„} & \frac{x}{1 + hx}, \frac{y}{1 + hx}, \\ \text{(3)} & \text{„} & u, v & \text{„} & \text{„} & \text{„} & x, y & \text{„} & \frac{1}{x}, \frac{y}{x}, \end{array}\]
where \(\lambda\) and \(h\) are arbitrary constants.

For we have seen that these three substitutions will severally convert any homogeneous and isobaric function \(F\), of degree \(i\) and weight \(w\) in the letters \(a\), \(b\), \(c\), \ldots, into
\[e^{\lambda\Omega}F,\quad (1 + hx)^\nu e^{\frac{h\Omega}{1 + hx}}F, \text{ and } (-)^wx^\nu e^{\frac{\Omega}{x}}F,\]
where, in each case, \(\Omega = a\partial_b + 2b\partial_c + 3c\partial_d + \ldots\), and \(\nu = 3i + 2w\). From our point of view an invariant is defined as a homogeneous and isobaric solution of the equation
\[\Omega I = 0.\]
Hence the above substitutions convert the invariant \(I\) into
\[I,\quad (1 + hx)^\nu I, \text{ and } (-)^wx^\nu I, \text{ respectively.}\]

An \emph{absolute invariant} with respect to any substitution is one which, disregarding its sign, remains unchanged in absolute value by that substitution. Thus, any invariant for which
\[\nu = 3i + 2w = 0\]
is an absolute invariant with respect to each of the three substitutions here considered.

An invariant is of odd or even character with respect to any substitution according as its sign is or is not changed by that substitution. Thus, invariants are of odd or even character with respect to the substitution \(\frac{1}{x}\), \(\frac{y}{x}\) according as their \emph{weights} are odd or even.

\NFolio{S4}{449}This corresponds to the theorem that the character (with respect to the interchange of \(x\) and \(y\)) of a pure reciprocant is odd or even according as its degree is odd or even.

From any two invariants for which \(\nu\) has the same value we can form an absolute invariant (that is, one for which \(\nu = 0\)) by taking their ratio, and then by differentiating the absolute invariant thus formed obtain another invariant.

Suppose
\[\begin{array}{lccccccl} I_1 & \text{to be an} & \text{invariant} & \text{of degree} & i_1 & \text{and weight} & w_1, \\ I_2 & \text{„} & \text{„} & \text{„} & i_2 & \text{„} & w_2, \end{array}\]
and let
\[3i_1 + 2w_1 = \nu_1,\quad 3i_2 + 2w_2 = \nu_2;\]
then the \(\nu\) for \(I_1^{\nu_2}\) is the same as that for \(I_2^{\nu_1}\), and consequently \(I_1^{\nu_2}I_2^{-\nu_1}\) is an absolute invariant.

We proceed to show that \(\frac{d}{dx}(I_1^{\nu_2}I_2^{-\nu_1})\) is an invariant, though not an absolute one.

Using accents to denote differential derivation with respect to \(x\), we have
\[\frac{d}{dx}(I_1^{\nu_2}I_2^{-\nu_1}) = I_1^{\nu_2 - 1}I_2^{-\nu_1 - 1}(\nu_2I_1'I_2 - \nu_1I_1I_2').\]

If, then, we can prove that \(\nu_2I_1'I_2 - \nu_1I_1I_2'\) is an invariant, it will follow that \(\frac{d}{dx}(I_1^{\nu_2}I_2^{-\nu_1})\) will be one also, and the proposition will be established. It may be very easily shown that this is the case by using Cayley's generators \(P\) and \(Q\). For, \(I\) being any invariant of degree \(i\) and weight \(w\), \(PI\) and \(QI\) are also invariants where
\[P = a(b\partial_a + c\partial_b + d\partial_c + e\partial_d + \ldots) - ib,\]
and
\[Q = a(c\partial_b + 2d\partial_c + 3e\partial_d + \ldots) - 2wb.\]

Hence
\[(3P + Q)I \text{ is an invariant.}\]

Now, since
\[3b\partial_a + 4c\partial_b + 5d\partial_c + \ldots = \frac{d}{dx},\]
and
\[3i + 2w = \nu,\]
\[(3P + Q)I = a(3b\partial_a + 4c\partial_b + 5d\partial_c + \ldots)I - (3i + 2w)bI = aI' - \nu bI.\]

Consequently
\[aI_1' - \nu_1bI_1 \text{ and } aI_2' - \nu_2bI_2\]
are both of them invariants. Hence the combination
\[\nu_2I_2(aI_1' - \nu_1bI_1) - \nu_1I_1(aI_2' - \nu_2bI_2) = a(\nu_2I_1'I_2 - \nu_1I_1I_2')\]
is also an invariant; that is
\[\nu_2I_1'I_2 - \nu_1I_1I_2'\]
is one; which is the theorem to be demonstrated.

\NFolio{S4}{450}The invariant \(aI' - \nu bI\), which we generated from \(I\), is of degree \(i + 1\) and weight \(w + 1\); its \(\nu\) is therefore the original \(\nu\) increased by 5 units, three for the unit increase in the degree and two for the unit increase in the weight. Hence, on repeating the process of generation, we obtain the invariant
\[\left\{a\frac{d}{dx} - (\nu + 5)b\right\}(aI' - \nu bI) = a^2I'' - 2(\nu + 1)abI' - 4\nu acI + \nu(\nu + 5)b^2I.\]

By adding on the invariant \(\nu(\nu + 5)(ac - b^2)I\) and dividing the sum by \(a\), the above invariant is reduced to
\[aI'' - 2(\nu + 1)bI' + \nu(\nu + 1)cI,\]
which is an invariant of lower degree by unity than the unreduced form.

The results obtained above may be compared with the corresponding ones in the theory of reciprocants.
\[\begin{array}{c|c} \text{Thus to the invariants} & \text{correspond the reciprocants} \\ I \text{ (deg. } i, \text{ wt. } w\text{),} & R \text{ (deg. } i, \text{ wt. } w\text{),} \\ aI' - \nu bI, & aR' - \mu bR, \\ \nu_2I_1'I_2 - \nu_1I_1I_2', & \mu_2R_1'R_2 - \mu_1R_1R_2', \\ aI'' - 2(\nu + 1)bI' + \nu(\nu + 1)cI, & 5aR'' - 5(2\mu + 1)bR' + 4\mu(\mu - 1)cR, \\ \text{where } \nu = 3i + 2w, & \text{where } \mu = 3i + w. \end{array}\]

Defining a \emph{plenarily absolute} form to be one whose degree and weight are both zero (\(i = 0\), \(w = 0\)), the theorem I shall now prove may be stated as follows:

\emph{By differentiating a plenarily absolute principiant we obtain another principiant.}

Let \(P\) be any principiant of degree \(i\) and weight \(w\). Then, by what precedes, since \(P\) is both an invariant and a reciprocant,
\[a\frac{dP}{dx} - \nu bP \text{ is an invariant,}\]
and
\[a\frac{dP}{dx} - \mu bP \text{ is a reciprocant.}\]

Hence, when \(\nu = 0\) (that is, when \(3i + 2w = 0\)),
\[\frac{dP}{dx} \text{ is an invariant,}\]
and when \(\mu = 0\) (that is, when \(3i + w = 0\)),
\[\frac{dP}{dx} \text{ is a reciprocant.}\]

When both \(\mu = 0\) and \(\nu = 0\) (which happens when \(i = 0\), \(w = 0\)),
\[\frac{dP}{dx} \text{ is both a reciprocant and an invariant;}\]
that is,
\[\frac{dP}{dx} \text{ is a principiant.}\]

\ShortRule
\NFolio{S4}{451}\Head{LECTURE XXVI.}
In the theory of Invariants the annihilator \(\Omega\) has two independent reversors any linear combination of which will also be a reversor. To each of these reversors there corresponds a generator for invariants. Thus Cayley's two generators
\[\begin{aligned} & a(b\partial_a + c\partial_b + d\partial_c + e\partial_d + \ldots) - ib, \\ & a(c\partial_b + 2d\partial_c + 3e\partial_d + \ldots) - 2wb, \end{aligned}\]
correspond to the two reversors
\[\begin{aligned} & b\partial_a + c\partial_b + d\partial_c + e\partial_d + \ldots, \\ & c\partial_b + 2d\partial_c + 3e\partial_d + \ldots. \end{aligned}\]

The only linear combination of these which does not increase the extent \(j\) as well as the weight of the operand is
\[O = jb\partial_a + (j - 1)c\partial_b + (j - 2)d\partial_c + \ldots.\]

It is convenient to take this for one of our reversors, and for the other
\[\frac{d}{dx} = 3b\partial_a + 4c\partial_b + 5d\partial_c + \ldots,\]
which is a reversor to \(V\), the annihilator for reciprocants, as well as to \(\Omega\), the annihilator for invariants.

We saw in Lecture XI. that when \(F\) is any homogeneous and isobaric function of degree \(i\) and weight \(w\) in the \(j + 1\) letters \(a\), \(b\), \(c\), \ldots
\[(\Omega O - O\Omega)F = (ij - 2w)F.\]

The method employed in proving this can also be applied to show that
\[\left(\Omega\frac{d}{dx} - \frac{d}{dx}\Omega\right)F = \nu F,\]
where \(\nu = 3i + 2w\).

Corresponding to the reversors \(O\) and \(\frac{d}{dx}\) we have the two generators for invariants
\[a\frac{d}{dx} - \nu b \text{ and } aO - (ij - 2w)b,\]
which are linear combinations of Cayley's generators.

Thus, if \(I\) be any invariant,
\[\left(a\frac{d}{dx} - \nu b\right)I \text{ and } \{aO - (ij - 2w)b\}I\]
are also invariants.

\NFolio{S4}{452}The operator \(\frac{d}{dx}\) has, but \(O\) has not, analogous properties in the theory of Reciprocants; namely, \(\frac{d}{dx}\) is a reversor to \(V\) and \(a\frac{d}{dx} - \mu b\) is a generator for reciprocants. Thus, we have shown in previous lectures that
\[\left(V\frac{d}{dx} - \frac{d}{dx}V\right)F = 2\mu aF,\]
where \(F\) is any homogeneous and isobaric function, and \(\mu = 3i + w\), and that if \(R\) is any pure reciprocant \(\left(a\frac{d}{dx} - \mu b\right)R\) is one also.

Now, Mr Hammond has found that if
\[W = \frac{b}{a}\partial_a + \frac{2ac - b^2}{a^2}\partial_b + \frac{3a^2d - 3abc + b^3}{a^3}\partial_c + \ldots,\]
\(W\) is a reversor to \(V\), and \(a^2W - ib\) is a generator for pure reciprocants. In fact we have
\[\begin{aligned} VW - WV &= V\left(\frac{b}{a}\right)\partial_a \\ &+ \left\{V\left(\frac{2ac - b^2}{a^2}\right) - W(2a^2)\right\}\partial_b \\ &+ \left\{V\left(\frac{3a^2d - 3abc + b^3}{a^3}\right) - W(5ab)\right\}\partial_c \\ &+ \ldots \end{aligned}\]

But, since
\[\begin{aligned} V\left(\frac{b}{a}\right) &= 2a, \\ V\left(\frac{2ac - b^2}{a^2}\right) &= 10b - 4b = 6b, \\ V\left(\frac{3a^2d - 3abc + b^3}{a^3}\right) &= \left(18c + 9\frac{b^2}{a}\right) - \left(15\frac{b^2}{a} + 6c\right) + 6\frac{b^2}{a} = 12c, \\ \hdotsfor{2} \end{aligned}\]
and
\[\begin{aligned} W(2a^2) &= 4b, \\ W(5ab) &= 5\frac{b^2}{a} + 5\left(\frac{2ac - b^2}{a}\right) = 10c, \\ \hdotsfor{2} \end{aligned}\]
it follows that
\[VW - WV = 2a\partial_a + 2b\partial_b + 2c\partial_c + \ldots = 2i.\]

Thus \(W\) is a reversor to \(V\). Moreover, \(a^2W - ib\) acting on any pure reciprocant generates another.

Let \(R\) be a pure reciprocant of degree \(i\); then, by what precedes,
\[(VW - WV)R = 2iR.\]

\NFolio{S4}{453}But, since \(R\) is a pure reciprocant, \(VR = 0\), and consequently \(VWR = 2iR\).

Now,
\[V(a^2W - ib)R = a^2VWR - iRVb = a^2.2iR - iR.2a^2 = 0.\]

Hence
\[(a^2W - ib)R\]
is a pure reciprocant; that is
\[a^2W - ib\]
is a generator for pure reciprocants.

Mr Hammond shows that \(W\) is a reversor to \(V\) in the following manner:

Let
\[\begin{aligned} u &= a_0 + a_1e^\theta + a_2e^{2\theta} + a_3e^{3\theta} + \ldots, \\ \phi(u) &= A_0 + A_1e^\theta + A_2e^{2\theta} + A_3e^{3\theta} + \ldots, \\ \psi(u) &= A_0' + A_1'e^\theta + A_2'e^{2\theta} + A_3'e^{3\theta} + \ldots, \end{aligned}\]
and consider the operators
\[\begin{aligned} P &= \lambda A_0\partial_{a_n} + (\lambda + \mu)A_1\partial_{a_{n+1}} + (\lambda + 2\mu)A_2\partial_{a_{n+2}} + \ldots, \\ Q &= \lambda'A_0'\partial_{a_{n'}} + (\lambda' + \mu')A_1'\partial_{a_{n'+1}} + (\lambda' + 2\mu')A_2'\partial_{a_{n'+2}} + \ldots. \end{aligned}\]

Regarding \(e^\theta\) as an operative symbol defined by the equation
\[e^{\kappa\theta}[\partial_{a_0}] = \partial_{a_\kappa},\]
we may write
\[\begin{aligned} P &= \{\lambda A_0e^{n\theta} + (\lambda + \mu)A_1e^{(n+1)\theta} + (\lambda + 2\mu)A_2e^{(n+2)\theta} + \ldots\}[\partial_{a_0}] \\ &= e^{n\theta}\lambda(A_0 + A_1e^\theta + A_2e^{2\theta} + \ldots)[\partial_{a_0}] \\ &\quad + e^{n\theta}\mu(A_1e^\theta + 2A_2e^{2\theta} + \ldots)[\partial_{a_0}] \\ &= e^{n\theta}\left(\lambda + \mu\frac{d}{d\theta}\right)\phi(u)[\partial_{a_0}]. \end{aligned}\]

Similarly,
\[Q = e^{n'\theta}\left(\lambda' + \mu'\frac{d}{d\theta}\right)\psi(u)[\partial_{a_0}].\]

Now,
\[\begin{aligned} PQ - QP &= \left\{Pe^{n'\theta}\left(\lambda' + \mu'\frac{d}{d\theta}\right)\psi(u) - Qe^{n\theta}\left(\lambda + \mu\frac{d}{d\theta}\right)\phi(u)\right\}[\partial_{a_0}] \\ &= \left\{e^{n'\theta}\left(\lambda' + \mu'\frac{d}{d\theta}\right)P\psi(u) - e^{n\theta}\left(\lambda + \mu\frac{d}{d\theta}\right)Q\phi(u)\right\}[\partial_{a_0}]. \end{aligned}\]

For
\[Q\phi(u) = QA_0 + e^\theta QA_1 + e^{2\theta}QA_2 + \ldots;\]
so that
\[e^{n\theta}\frac{d}{d\theta}Q\phi(u) = e^{n\theta}(e^\theta QA_1 + 2e^{2\theta}QA_2 + \ldots)\]
and
\[e^{n\theta}\frac{d}{d\theta}\phi(u) = e^{n\theta}(e^\theta A_1 + 2e^{2\theta}A_2 + \ldots);\]
so that
\[\begin{aligned} Qe^{n\theta}\frac{d}{d\theta}\phi(u) &= e^{n\theta}(e^\theta QA_1 + 2e^{2\theta}QA_2 + \ldots) \\ &= e^{n\theta}\frac{d}{d\theta}Q\phi(u). \end{aligned}\]

Similarly,
\[Pe^{n'\theta}\frac{d}{d\theta}\psi(u) = e^{n'\theta}\frac{d}{d\theta}P\psi(u).\]

\NFolio{S4}{454}Moreover,
\[\begin{aligned} P\psi(u) &= \psi'(u)Pu = \psi'(u)P(a_0 + a_1e^\theta + a_2e^{2\theta} + \ldots) \\ &= \psi'(u)\{e^{n\theta}\lambda A_0 + e^{(n+1)\theta}(\lambda + \mu)A_1 + e^{(n+2)\theta}(\lambda + 2\mu)A_2 + \ldots\} \\ &= e^{n\theta}\psi'(u)\left(\lambda + \mu\frac{d}{d\theta}\right)\phi(u). \end{aligned}\]

Similarly,
\[Q\phi(u) = e^{n'\theta}\phi'(u)\left(\lambda' + \mu'\frac{d}{d\theta}\right)\psi(u).\]

Hence
\[\begin{aligned} PQ - QP &= \Bigg\{e^{n'\theta}\left(\lambda' + \mu'\frac{d}{d\theta}\right)e^{n\theta}\psi'(u)\left(\lambda + \mu\frac{d}{d\theta}\right)\phi(u) \\ &\quad - e^{n\theta}\left(\lambda + \mu\frac{d}{d\theta}\right)e^{n'\theta}\phi'(u)\left(\lambda' + \mu'\frac{d}{d\theta}\right)\psi(u)\Bigg\}[\partial_{a_0}] \\ &= e^{(n+n')\theta}\Bigg\{\left(\lambda' + \mu'n + \mu'\frac{d}{d\theta}\right)\psi'(u)\left(\lambda + \mu\frac{d}{d\theta}\right)\phi(u) \\ &\quad - \left(\lambda + \mu n' + \mu\frac{d}{d\theta}\right)\phi'(u)\left(\lambda' + \mu'\frac{d}{d\theta}\right)\psi(u)\Bigg\}[\partial_{a_0}]. \end{aligned}\]

If in this we write
\[\begin{aligned} \phi &= \frac{u^2}{2}, & \lambda &= 4, & \mu &= 1, & n &= 1, \\ \psi &= \log u, & \lambda' &= 0, & \mu' &= 1, & n' &= -1, \end{aligned}\]
we have
\[\begin{aligned} PQ - QP &= \left\{\left(1 + \frac{d}{d\theta}\right)u^{-1}\left(4 + \frac{d}{d\theta}\right)\frac{u^2}{2} - \left(3 + \frac{d}{d\theta}\right)u\frac{d}{d\theta}\log u\right\}[\partial_{a_0}] \\ &= \left\{\left(1 + \frac{d}{d\theta}\right)\left(2u + \frac{du}{d\theta}\right) - \left(3 + \frac{d}{d\theta}\right)\frac{du}{d\theta}\right\}[\partial_{a_0}] \\ &= \left\{\left(1 + \frac{d}{d\theta}\right)\left(2 + \frac{d}{d\theta}\right) - \left(3 + \frac{d}{d\theta}\right)\frac{d}{d\theta}\right\}u[\partial_{a_0}] \\ &= 2u[\partial_{a_0}]. \end{aligned}\]

Now,
\[\begin{aligned} 2u[\partial_{a_0}] &= 2(a_0 + a_1e^\theta + a_2e^{2\theta} + \ldots)[\partial_{a_0}] \\ &= 2(a_0\partial_{a_0} + a_1\partial_{a_1} + a_2\partial_{a_2} + \ldots). \end{aligned}\]

Also
\[\begin{aligned} P &= 4A_0\partial_{a_1} + 5A_1\partial_{a_2} + 6A_2\partial_{a_3} + \ldots, \\ Q &= A_1'\partial_{a_0} + 2A_2'\partial_{a_1} + 3A_3'\partial_{a_2} + \ldots, \end{aligned}\]
where
\[\frac{1}{2}(a_0 + a_1e^\theta + a_2e^{2\theta} + \ldots)^2 = A_0 + A_1e^\theta + A_2e^{2\theta} + \ldots\]
and
\[\log(a_0 + a_1e^\theta + a_2e^{2\theta} + \ldots) = \log a_0 + A_1'e^\theta + A_2'e^{2\theta} + \ldots.\]

Equating coefficients, we have
\[\begin{gathered} A_0 = \frac{1}{2}a_0^2,\quad A_1 = a_0a_1,\quad A_2 = a_0a_2 + \frac{a_1^2}{2}, \ldots \\ A_1' = \frac{a_1}{a_0},\quad A_2' = \frac{2a_0a_2 - a_1^2}{2a_0^2}, \ldots. \end{gathered}\]

\NFolio{S4}{455}It is easily seen by expanding the logarithm that the general value of \(A_n'\) is \((-)^{n+1}\frac{S_n}{n}\) where \(S_n\) denotes the sum of the \(n\)th powers of the roots of
\[a_0x^n + a_1x^{n-1} + a_2x^{n-2} + \ldots + a_n.\]

Thus we have shown that if
\[P = 2a_0^2\partial_{a_1} + 5a_0a_1\partial_{a_2} + (6a_0a_2 + 3a_1^2)\partial_{a_3}\Sic{368}\]
and
\[Q = \frac{a_1}{a_0}\partial_{a_0} + \frac{2a_0a_2 - a_1^2}{a_0^2}\partial_{a_1} + \frac{3a_0^2a_3 - 3a_0a_1a_2 + a_1^3}{a_0^3}\partial_{a_2} + \ldots,\]
then
\[PQ - QP = 2(a_0\partial_{a_0} + a_1\partial_{a_1} + a_2\partial_{a_2} + \ldots) = 2i.\]

The general formula obtained for \(PQ - QP\) is an extension of a result of Capt. MacMahon's, who considers the case in which
\[\phi(u) = \frac{u^m}{m},\quad \psi(u) = \frac{u^{m'}}{m'}.\]

When \(\phi(u)\) and \(\psi(u)\) have these values, the general formula becomes
\[\begin{aligned} PQ - QP = e^{(n+n')\theta}\Bigg\{&\left(\lambda' + \mu'n + \mu'\frac{d}{d\theta}\right)\left(\frac{\lambda u^{m+m'-1}}{m} + \mu u^{m+m'-2}\frac{du}{d\theta}\right) \\ &- \ldots\Bigg\}[\partial_{a_0}]. \end{aligned}\]

But
\[\begin{aligned} & \left(\lambda' + \mu'n + \mu'\frac{d}{d\theta}\right)\left(\frac{\lambda}{m}u^{m+m'-1} + \mu u^{m+m'-2}\frac{du}{d\theta}\right) \\ &= \left(\lambda' + \mu'n + \mu'\frac{d}{d\theta}\right)\left(\frac{\lambda}{m} + \frac{\mu}{m + m' - 1}\frac{d}{d\theta}\right)u^{m+m'-1}. \end{aligned}\]

Consequently
\[\begin{aligned} PQ - QP = e^{(n+n')\theta}\Bigg\{&\left(\lambda' + \mu'n + \mu'\frac{d}{d\theta}\right)\left(\frac{\lambda}{m} + \frac{\mu}{m + m' - 1}\frac{d}{d\theta}\right) \\ &- \ldots\Bigg\}u^{m+m'-1}[\partial_{a_0}]. \end{aligned}\]

In Capt. MacMahon's notation
\[P = (m, \lambda, \mu, n),\quad Q = (m', \lambda', \mu', n');\]
in our notation
\[\begin{aligned} P &= e^{n\theta}\left(\lambda + \mu\frac{d}{d\theta}\right)\frac{u^m}{m}[\partial_{a_0}], \\ Q &= e^{n'\theta}\left(\lambda' + \mu'\frac{d}{d\theta}\right)\frac{u^{m'}}{m'}[\partial_{a_0}]. \end{aligned}\]

If now we write
\[PQ - QP = e^{(n+n')\theta}\left(\lambda_1 + \mu_1\frac{d}{d\theta}\right)\frac{u^{m+m'-1}}{m + m' - 1}[\partial_{a_0}],\]
which is equivalent to
\[PQ - QP = (m + m' - 1, \lambda_1, \mu_1, n + n'),\] \NFolio{S4}{456}we have
\[\begin{aligned} & \left(\lambda' + \mu'n + \mu'\frac{d}{d\theta}\right)\left\{\frac{\lambda}{m}(m + m' - 1) + \mu\frac{d}{d\theta}\right\} \\ & - \left(\lambda + \mu n' + \mu\frac{d}{d\theta}\right)\left\{\frac{\lambda'}{m'}(m + m' - 1) + \mu'\frac{d}{d\theta}\right\} = \lambda_1 + \mu_1\frac{d}{d\theta}. \end{aligned}\]

Hence we obtain
\[\begin{aligned} \lambda_1 &= (m + m' - 1)\left\{\frac{\lambda}{m}(\lambda' + \mu'n) - \frac{\lambda'}{m'}(\lambda + \mu n')\right\}, \\ \mu_1 &= \mu\mu'(n - n') + \frac{\lambda\mu'}{m}(m' - 1) - \frac{\lambda'\mu}{m'}(m - 1). \end{aligned}\]

This agrees with Capt. MacMahon's result, a statement of which was given in Lecture XX..

Let \(Q\) be a reversor to the operator \(P = \lambda a^m\partial_b + (\ldots)\partial_c + (\ldots)\partial_d + \ldots\), and suppose that
\[(PQ - QP)F = \kappa a^{m-1}F,\]
where \(F\) is any homogeneous and isobaric function and \(\kappa\) some number depending on its degree and weight. Then \(\lambda aQ - \kappa b\) will be the generator corresponding to \(Q\). In other words, we have to prove that
\[P(\lambda aQ - \kappa b)F = 0 \text{ whenever } PF = 0.\]

Now, by hypothesis, \(Pa = 0\), \(Pb = \lambda a^m\), and when \(PF = 0\),
\[PQF = \kappa a^{m-1}F.\]

Thus,
\[\begin{aligned} P(\lambda aQ - \kappa b)F &= \lambda aPQF - \kappa F.Pb \\ &= \lambda\kappa a^mF - \lambda\kappa a^mF = 0. \end{aligned}\]

As an example, consider the case of the reversor \(\frac{d}{dx}\) in the theory of reciprocants. Here
\[P = V,\quad \lambda = 2,\quad m = 2;\]
and since
\[\left(V\frac{d}{dx} - \frac{d}{dx}V\right)F = 2\mu aF,\]
we have \(\kappa = 2\mu\). Hence the corresponding generator is \(2\left(a\frac{d}{dx} - \mu b\right)\); or, disregarding the numerical factor 2, we may take \(a\frac{d}{dx} - \mu b\) for the generator in question, which is usually denoted by the letter \(G\).

We may also write \(G\) in the equivalent form
\[G = 4(ac - b^2)\partial_b + 5(ad - bc)\partial_c + 6(ae - bd)\partial_d + \ldots,\]
which it is sometimes more convenient to use.

I shall now show that
\[\Omega G - G\Omega = aw - b\Omega,\]
where \(w\) is the weight of the operand.

\NFolio{S4}{457}It is very easily seen that
\[\begin{aligned} \Omega(ac - b^2) &= 0, \\ \Omega(ad - bc) &= 2(ac - b^2), \\ \Omega(ae - bd) &= 3(ad - bc), \\ \Omega(af - be) &= 4(ae - bd), \\ \hdotsfor{2} \end{aligned}\]

Hence it follows, by a direct and very simple calculation, that
\[\Omega G - G\Omega = 2(ac - b^2)\partial_c + 3(ad - bc)\partial_d + 4(ae - bd)\partial_e + \ldots.\]

But, since
\[b\partial_b + 2c\partial_c + 3d\partial_d + 4e\partial_e + \ldots = w,\]
and
\[a\partial_b + 2b\partial_c + 3c\partial_d + 4d\partial_e + \ldots = \Omega,\]
\[aw - b\Omega = 2(ac - b^2)\partial_c + 3(ad - bc)\partial_d + 4(ae - bd)\partial_e + \ldots.\]

Consequently
\[\Omega G - G\Omega = aw - b\Omega.\]

The use of this formula will be seen in a subsequent lecture.

We may also prove an analogous theorem relating to the invariant generator \(a\frac{d}{dx} - \nu b\), which we shall call \(G'\).

Let the operand be \(F\), a homogeneous and isobaric function of degree \(i\) and weight \(w\). Then \(VF\) is of degree \(i + 1\) and weight \(w - 1\); its \(\nu\) is therefore
\[3(i + 1) + 2(w - 1) = \nu + 1.\]

Thus,
\[\begin{aligned} (VG' - G'V)F &= \left\{V\left(a\frac{d}{dx} - \nu b\right) - \left(a\frac{d}{dx} - \nu b - b\right)V\right\}F \\ &= a\left(V\frac{d}{dx} - \frac{d}{dx}V\right)F - \nu(Vb - bV)F + bVF. \end{aligned}\]

But
\[\left(V\frac{d}{dx} - \frac{d}{dx}V\right)F = 2\mu aF = 2(3i + w)aF,\]
and
\[VbF = bVF + 2a^2F.\]

Consequently
\[\begin{aligned} VG' - G'V\Sic{369} &= 2(3i + w)a^2F - 2\nu a^2F + bVF \\ &= 2(3i + w - \nu)a^2F + bVF \\ &= -2wa^2F + bVF. \end{aligned}\]

It is perhaps worthy of notice that if \(I\) is an invariant of weight \(w\) and \(R\) a pure reciprocant, also of weight \(w\), then
\[\Omega GI = awI \text{ and } VG'R = -2a^2wR;\]
whereas
\[\Omega G'I = 0 \text{ and } VGR = 0.\]

\ShortRule
\NFolio{S4}{458}\Head{LECTURE XXVII.}
I should like to make a momentary pause in the development of the theory which now engages our attention and to revert to the proof of Cayley's theorem for the enumeration of linearly independent invariants contained in Lecture XI. and expressed by the formula \((w; i, j) - (w - 1; i, j)\).

Since that proof was written out I have endeavoured to obtain one that might be capable of being extended to the supposed analogous theorem, regarding pure reciprocants, expressed by the formula \((w; i, j) - (w - 1; i + 1, j)\), but all my efforts and those of another and most skilful algebraist in this direction have hitherto proved ineffectual.

In aiming at this object, however, I obtained a second proof of Cayley's theorem, less compendious than the previous one, and subject to the drawback that it assumes the law of Reciprocity, but which possesses the advantage over it of being more direct and of looking the question, so to say, more squarely in the face. The forms of thought employed in it seem to me too peculiar and precious to be consigned to oblivion. I am not one of those who look upon Analysis as only valuable for the positive results to which it leads, and who regard proofs as almost a superfluity, thinking it sufficient that mathematical formulae should be obtained, no matter how, and duly entered on a register.

I look upon Mathematics not merely as a language, an art, and a science, but also as a branch of Philosophy, and regard the forms of reasoning which it embodies and enshrines as among the most valuable possessions of the human mind. Add to this that it is scarcely possible that a well-reasoned mathematical proof shall not contain within itself subordinate theorems---germs of thought of intrinsic value and capable of extended application.

That such was the opinion of our High Pontiff is shown by the publication of his seven proofs of the Theorem of Reciprocity, a number to which subsequent researches have made almost annual additions (like so many continually augmenting asteroids in the Arithmetical Firmament) to such an extent that it would seem to be an interesting task for some one to undertake to form a corolla of these various proofs and to construct a reasoned bibliography, a \emph{catalogue raisonnée\Sic{370},} of this one single theorem. For these reasons, I shall venture to put on record (\emph{valeat quantum}) the following Second Proof of Cayley's Theorem.

The notation which I proceed to explain will be found very convenient. A rational integral homogeneous isobaric function will be called a \emph{gradient;} its weight, degree, extent (extent meaning the number of letters after the first) will be denoted by \(w; i, j\) and spoken of as the \emph{type} of the gradient. Either a single letter, such as \(\phi\), will be employed to denote a gradient, or \NFolio{S4}{459}else its type enclosed in a parenthesis thus \([w; i, j]\). The abbreviation \(T\phi\) signifies the type of \(\phi\); thus, \(T\phi = w; i, j\).

The number of terms in the most general gradient whose type is the same as that of \(\phi\) will be spoken of as the \emph{denumerant} of \(\phi\). The letter \(N\) will be used to denote such a denumerant; thus, \(N\phi\) signifies the denumerant of \(\phi\).

In like manner, the letter \(\Delta\) will be used to denote the number of linear relations between the coefficients of any gradient, whenever such relations exist. Hence \(N\phi - \Delta\phi\) expresses the number of terms in \(\phi\) whose coefficients are left arbitrary. Obviously, when \(\phi\) is the most general gradient of its type, we have
\[\Delta\phi = 0.\]

We also use \(E\) to denote the \(ij - 2w\), which may be called the \emph{excess,} of the gradient of type \(w; i, j\). Thus, if \(T\phi = w; i, j\), we write \(E\phi = ij - 2w\).

The operators which we shall employ, namely, \(\Omega\) and \(\Omega'\), are defined by the equations
\[\begin{aligned} \Omega &= a_0\partial_{a_1} + a_1\partial_{a_2} + a_2\partial_{a_3} + \ldots, \\ \Omega' &= a_1\partial_{a_2} + a_2\partial_{a_3} + \ldots. \end{aligned}\]

The first of these is of course an equivalent, but for present purposes more convenient, form of \(a\partial_b + 2b\partial_c + 3c\partial_d + \ldots\), the ordinary invariant annihilator \(\Omega\) \(\bigl(\)as will be evident on writing \( a_0 = a,\penalty300  a_1 = \frac{b}{1},\penalty300  a_2 = \frac{c}{1.2},\penalty300  \ldots\)\(\bigr)\); the second of them, \(\Omega'\), is merely \(\Omega\) deprived of its first term.

We may now give the following enunciation of the theorem to be proved:

\emph{If \(\phi\) is the most general gradient of its type, \(\Omega\phi\) is also the most general gradient of its type whenever \(E\phi\) is not negative.} In other words, we shall prove that, subject to the condition stated above, \(\Delta\Omega\phi = 0\) whenever \(\Delta\phi = 0\). This is equivalent to Cayley's Theorem on the number of linearly independent invariants. For the number of forms of the same type as \(\phi\), and subject to annihilation by \(\Omega\), is
\[N\phi - N\Omega\phi + \Delta\Omega\phi;\]
and Cayley's Theorem states that the number of such forms is \(N\phi - N\Omega\phi\), which will be the case when
\[\Delta\Omega\phi = 0.\]

The theorem of Reciprocity enables us to dispense with the discussion of those cases in which the extent \(j\) is greater than the degree \(i\). For since the number of linearly independent invariants for the type \(w; j, i\) is the same as for the type \(w; i, j\), we can substitute the first of these types for the second, using \(\psi\), whose type is \(w; j, i\), instead of \(\phi\), whose type is \(w; i, j\). Thus we have
\[N\psi - N\Omega\psi + \Delta\Omega\psi = N\phi - N\Omega\phi + \Delta\Omega\phi.\]

\NFolio{S4}{460}But by Ferrers' proof of Euler's Theorem (\emph{vide} “A Constructive Theory of Partitions”),
\[N\psi = N\phi \text{ and } N\Omega\psi = N\Omega\phi.\]

It obviously follows that
\[\Delta\Omega\psi = \Delta\Omega\phi.\]

Cases for which the extent is greater than the degree may therefore be made to depend on those for which the degree is greater than the extent. Hence Cayley's Theorem depends on the proof that \(\Delta\Omega\phi = 0\) when \(i => j\) and \(ij => 2w\).

In the course of the demonstration, the following Lemma will be used:

If
\[T\phi = w; i, j \text{ and } T\psi = ij - w; i, j, \text{ then } N\phi = N\psi.\]

The types of the two gradients we are now considering may be said to be \emph{complementary,} and then the Lemma may be enunciated in words as follows:

\emph{The denumerants of two gradients are equal when the types of the gradients are complementary.}

The proof consists in showing that to each term of the type \(w; i, j\) there corresponds a term of the type \(ij - w; i, j\). Let \(a_0^{\lambda_0}a_1^{\lambda_1}a_2^{\lambda_2}\ldots a_j^{\lambda_j}\) be any term of the type \(w; i, j\); then
\[w = \lambda_1 + 2\lambda_2 + 3\lambda_3 + \ldots + j\lambda_j\]
and
\[i = \lambda_0 + \lambda_1 + \lambda_2 + \lambda_3 + \ldots + \lambda_j.\]

Writing the suffixes of the letters \(a_0\), \(a_1\), \(a_2\), \ldots{} \(a_j\) in reverse order, everything else being kept unchanged, we obtain the term \(a_j^{\lambda_0}a_{j-1}^{\lambda_1}a_{j-2}^{\lambda_2}\ldots a_0^{\lambda_j}\), whose weight we will call \(w'\). Then
\[\begin{aligned} w' &= j\lambda_0 + (j - 1)\lambda_1 + (j - 2)\lambda_2 + \ldots + \lambda_{j-1} \\ &= j(\lambda_0 + \lambda_1 + \lambda_2 + \ldots + \lambda_j) - (\lambda_1 + 2\lambda_2 + 3\lambda_3 + \ldots + j\lambda_j) \\ &= ij - w. \end{aligned}\]

The degree of the transformed term is still \(i\), and its extent is still \(j\), while its weight has become \(ij - w\); its type is therefore complementary to that of the original term. Hence to each term of any given type there corresponds a term of the complementary type, and consequently the total number of possible terms (that is, the Denumerant) for each type is the same.

By means of this Lemma it can be shown that \(\Delta\Omega\phi = 0\) when \(E\phi = -1\). Let
\[T\phi = w; i, j \text{ where } ij - 2w = -1;\]
then, since \(T\Omega\phi = w = 1\Sic{371}; i, j\), the types \(T\phi\) and \(T\Omega\phi\) are complementary (the sum of the weights being \(w + w - 1 = ij\)).

It follows from the Lemma that the Denumerants of \(\phi\) and \(\Omega\phi\) are equal. Hence
\[\Delta\Omega\phi = 0.\] \NFolio{S4}{461}For if not, the number of independent terms in \(\Omega\phi\) being less than the denumerant of \(\Omega\phi\), will also be less than its equal, the denumerant of \(\phi\), and therefore there will be one or more invariants of the type \(w; i, j\) for which the excess is negative. Since this is known to be impossible, we must have
\[\Delta\Omega\phi = 0.\]

We next prove that, in all cases for which \(i = > w\), the number of linearly independent invariants of the type \(w; i, j\) is correctly given by the formula
\[(w; i, j) - (w - 1; i, j),\]
which is equivalent (as we showed at the beginning of Lecture XV.) to
\[(w; w, j) - (w - 1; w, j),\]
or, what is the same thing, to the coefficient of \(a^w x^w\) in the expansion of
\[F = \frac{1 - x}{(1 - a)(1 - ax)(1 - ax^2)(1 - ax^3) \ldots (1 - ax^j)}.\]
Let the expansion of
\[G = \frac{1 - x}{(1 - ax)(1 - ax^2)(1 - ax^3) \ldots (1 - ax^j)}\]
be
\[1 + (a - 1) x + A_2 x^2 + \ldots + A_w x^w + \ldots.\]

The expansion of \(F\) is obtained by multiplying that of \(G\) by the infinite geometrical series
\[1 + a + a^2 + a^3 + \ldots.\]

But we only require the coefficient of \(a^w x^w\) in the expansion of \(F\), so that we need only retain the portion
\[A_w x^w (1 + a + a^2 + \ldots + a^w)\]
of the above product instead of its complete expression.

It is of importance to notice here that \(A_w\), which is independent of \(x\), cannot contain any higher power of \(a\) than \(a^w\). (That this is so will be evident from the constitution of the fraction \(G\), for clearly no power of \(a\) in the expansion of \(G\) can be associated with a lower power of \(x\).) Thus we see that
\[A_w = \alpha a^w + \beta a^{w-1} + \gamma a^{w-2} + \ldots + \kappa a + \lambda,\]
and consequently
\[A_w x^w (1 + a + a^2 + \ldots + a^w) = \ldots + a^w x^w (\alpha + \beta + \gamma + \ldots + \kappa + \lambda) + \ldots.\]

Hence the coefficient of \(a^w x^w\) in the expansion of \(F\) is
\[\alpha + \beta + \gamma + \ldots + \kappa + \lambda,\]
which is the value assumed by \(A_w\) when in it we write \(a = 1\). Call this value \(A_w'\), and let the value of \(G\) when \(a = 1\) be denoted by \(G'\). Then \(A_w'\) is the coefficient of \(x^w\) in
\[G' = \frac{1}{(1 - x^2)(1 - x^3) \ldots (1 - x^j)}.\]

\NFolio{S4}{462}Hence we see that, when \(i = > w\), the value of \((w; i, j) - (w - 1; i, j)\) is the total number of ways in which \(w\) can be made up of the parts \(2, 3, \ldots j\).

We have yet to show that this number is the same as that of the linearly independent invariants of the type \(w; i, j\) when \(i = > w\).

This follows from the known theorem that every invariant is either a rational integral function of the Protomorphs \(a\), \(P_2\), \(P_3\), \(\ldots P_j\) (meaning the invariant \(a\) and those of the second and third degrees alternately whose first terms are \(ac\), \(a^2d\), \(ae\), \(a^2f\), \(\ldots\)), or can be made so by multiplying it by a suitable power of \(a\). Thus, if \(I\) be any invariant of degree \(i\) and weight \(w\),
\[Ia^{w-i} = \Phi (a, P_2, P_3, \ldots P_j),\]
where \(\Phi\), which is of degree-weight \(w.w\) when expressed in terms of \(a,\penalty300  b,\penalty300  c,\penalty300  \ldots\), is rational and integral as regards the protomorphs.

When \(i = > w\), writing
\[I = a^{i-w} \Phi (a, P_2, P_3, \ldots P_j),\]
\(\Phi\) consists of a series of terms of the form \(A a^\theta P_2^\lambda P_3^\mu \ldots P_j^\rho\), \emph{each with an arbitrary coefficient}, where, since
\[2\lambda + 3\mu + 4\nu + \ldots + j\rho = w,\]
the number of arbitrary constants in \(\Phi\) is the total number of partitions of \(w\) into parts \(2, 3, \ldots j\). Hence the number of linearly independent invariants of the type \(w; i, j\) is also this number of partitions, that is, by what precedes is \((w; i, j) - (w - 1; i, j)\). This proves Cayley's theorem for cases in which \(i = > w\).

But when \(i < w\), the equation
\[Ia^{w-i} = \Phi (a, P_2, P_3, \ldots P_j)\]
shows that the coefficients of \(\Phi\) are not all arbitrary, but must be so chosen that \(\Phi\) may be divisible by \(a^{w-i}\), and the reasoning employed in the case of \(i = > w\) no longer holds.

It will be convenient at this point of the investigation to review the results we have hitherto obtained and to see what remains to be proved.

Cayley's Theorem has been demonstrated for cases in which the degree is not less than the weight. This will be expressed by saying that
\[\Delta\Omega [w; i, j] = 0 \text{ when } i = > w.\]

We have also proved that
\[\Delta\Omega [w; i, j] = 0 \text{ when } ij - 2w = -1.\]

The law of reciprocity has been expressed in the form
\[\Delta\Omega [w; i, j] = \Delta\Omega [w; j, i],\]
where \([w; i, j]\) denotes the most general gradient of the type \(w; i, j\).

\NFolio{S4}{463}The theorem to be proved is that
\[\Delta\Omega [w; i, j] = 0 \text{ when } ij - 2w = > 0;\]
but we may at once dismiss those cases in which \(i = > w\), and (assuming the theorem to have been proved for Quantics of order inferior to \(j\)) those in which \(i < j\), for these depend on the truth of the theorem for a Quantic of order \(i\).

It remains, then, to prove that, when \(ij - 2w = > 0\), \(\Delta\Omega [w; i, j] = 0\) for values of \(i\) inferior to \(w\), but not inferior to \(j\). This may be effected as follows:

Let \(\phi\) be the most general gradient of the type \(w; i + 1, j\), and suppose
\[\phi = P + Qa + Ra^2 + Sa^3,\]
where \(P\), \(Q\) and \(R\) do not contain the letter \(a\), though \(S\) may do so. Then, writing
\[\phi_1 = Q + Ra + Sa^2,\]
\(\phi_1\) is the most general gradient of the type \(w; i, j\).

Now, if \(\Omega = a\partial_b + b\partial_c + c\partial_d + \ldots\), and \(\Omega' = b\partial_c + c\partial_d + \ldots\), we have
\[\Omega\phi = \Omega'P + \left(\Omega'Q + \frac{dP}{db}\right) a + \left(\Omega'R + \frac{dQ}{db}\right) a^2 + \left(\Omega S + \frac{dR}{db}\right) a^3, \tag{1}\]
and
\[\Omega\phi_1 = \Omega'Q + \left(\Omega'R + \frac{dQ}{db}\right) a + \left(\Omega S + \frac{dR}{db}\right) a^2.\]

Confining our attention for the present to \(\Omega\phi_1\), it is clear that if no linear relations exist among the coefficients of \(\Omega'R\) (that is, if \(\Delta\Omega'R = 0\)) the coefficients of \(\Omega'Q\) are not connected with those of \(\Omega'R + \frac{dQ}{db}\) by any linear relation. For the coefficient of each term of \(\Omega'R + \frac{dQ}{db}\) is the sum of a single coefficient of \(Q\) and an independent linear function of the coefficients of \(R\). Moreover, obviously the coefficients of \(\Omega'Q\) are unconnected with those of \(\Omega S + \frac{dR}{db}\).

If, then, the coefficients of \(\Omega'Q\) are not related \emph{inter se} (that is, if \(\Delta\Omega'Q = 0\)), we have
\[\Delta\Omega\phi_1 = \Delta \left\{\left(\Omega'R + \frac{dQ}{db}\right) a + \left(\Omega S + \frac{dR}{db}\right) a^2\right\}. \tag{2}\]

Looking now to the expression (1) for \(\Omega\phi\), we see immediately from (2) that any linear relation subsisting between the coefficients of \(\Omega\phi_1\) will also subsist between those of \(\Omega\phi\), and therefore that \(\Delta\Omega\phi_1\) is not greater than \(\Delta\Omega\phi\).

If, then, \(\Delta\Omega\phi = 0\), it follows that \(\Delta\Omega\phi_1 = 0\), provided that both the supplementary conditions \(\Delta\Omega'Q = 0\) and \(\Delta\Omega'R = 0\) are also satisfied.

\NFolio{S4}{464}Now, since \(\phi_1 = Q + Ra + Sa^2\) is the most general gradient of the type \(w; i, j\),

\(Q\) will be the most general gradient of the type \(w - i; i, j - 1\), and \(R\) ,, ,, ,, ,, ,, \(w - i + 1; i - 1, j - 1\), when in \(Q\) and \(R\) we change \(b,\penalty300  c,\penalty300  d,\penalty300  \ldots\) into \(a,\penalty300  b,\penalty300  c,\penalty300  \ldots\). This change converts \(\Omega' = b\partial_c + c\partial_d + \ldots\) into \(\Omega = a\partial_b + b\partial_c + \ldots\). Hence the conditions \(\Delta\Omega'Q = 0\) and \(\Delta\Omega'R = 0\) are respectively equivalent to
\[\Delta\Omega [w - i; i, j - 1] = 0 \text{ and } \Delta\Omega [w - i + 1; i - 1, j - 1] = 0.\]

Supposing these supplementary conditions to be satisfied, what we have proved is that when
\[\Delta\Omega [w; i + 1, j] = 0 \text{ (that is, } \Delta\Omega\phi = 0),\]
then also
\[\Delta\Omega [w; i, j] = 0 \text{ (that is, } \Delta\Omega\phi_1 = 0).\]

Now,
\[\begin{aligned} T\phi &= w; i + 1, j, \text{ so that } E\phi = (i + 1) j - 2w = (ij - 2w) + j, \\ TQ &= w - i; i, j - 1, \text{ so that } EQ = i (j - 1) - 2 (w - i) = (ij - 2w) + i, \\ TR &= w - i + 1; i - 1, j - 1, \text{ so that } ER = (i - 1)(j - 1) - 2 (w - i + 1) \\ &= (ij - 2w) + i - j - 1. \end{aligned}\]

Thus, when \(ij - 2w = > 0\) and \(i = > j\),
\[E\phi \text{ and } EQ \text{ are both positive.}\]

\(ER\) is in general \(= > 0\), but in the special case where \(ij - 2w = 0\) and \(i = j\), we have \(ER = -1\). Except in this case (which gives us no trouble, since we have seen that \(\Delta\Omega R = 0\) in consequence of \(ER = -1\)), we have never to deal with a type of which the excess is negative.

Hence, if we assume Cayley's Theorem to have been proved for all extents up to \(j - 1\) inclusive, we have
\[\Delta\Omega [w - i; i, j - 1] = 0,\]
and
\[\Delta\Omega [w - i + 1; i - 1, j - 1] = 0,\]
(that is, the two supplementary conditions are satisfied).

We wish to extend the theorem to the extent \(j\).

Subject to the conditions \(i = > j\) and \(ij - 2w = > 0\), we have
\[\Delta\Omega [w; i, j] = 0 \text{ if } \Delta\Omega [w; i + 1, j] = 0.\]

But we need consider no value of \(i\) greater than \(w\), as we have proved that
\[\Delta\Omega [w; w, j] = 0 = \Delta\Omega [w; w + \kappa, j];\]
therefore
\[\begin{aligned} &\Delta\Omega [w; w - 1, j] = 0, \\ &\Delta\Omega [w; w - 2, j] = 0, \\ &\ldots \\ &\Delta\Omega [w; j, j] = 0. \end{aligned}\]

\NFolio{S4}{465}As previously shown, the theorem is true for all values of \(i\) inferior to \(j\) if it is true for all Quantics of inferior order. Thus the theorem is true for a Quantic of order \(j\) and for every value of \(i\) if it is true for all Quantics of order inferior to \(j\). But it is true for the Quadric (where \(j = 2\))\Fn{When \(j = 2\) the condition \(ij = > 2w\) becomes identical with \(i = > w\); but we have already seen that the theorem is true whenever \(i = > w\).}; therefore also for the Cubic (\(j = 3\)); therefore also for the Quartic (\(j = 4\)), and so universally. Hence the theorem to be proved is demonstrated.

\ShortRule
\Head{LECTURE XXVIII.}
We now resume the theory of Principiants and proceed to prove the important theorem that every Principiant is either simply an invariant in respect to a known series of pure reciprocants, which we call \(A\), \(B\), \(C\), \(D\), \(\ldots\), or else becomes such an invariant when multiplied by \(a^{w-i}\), where \(w\) is the weight and \(i\) the degree of the Principiant in question. Using the letter \(M\) to denote the pure reciprocant \(ac - \frac{5}{4} b^2\), and \(G\) the ordinary eductive generator,
\[4 (ac - b^2) \partial_b + 5 (ad - bc) \partial_c + 6 (ae - bd) \partial_d + 7 (af - be) \partial_e + \ldots\]
(which, it will be remembered, is only another form of \(a \frac{d}{dx} - \mu b\), with the advantage of the \(\mu\) being suppressed, that is, only implicitly contained), we obtain in succession the values of \(A\), \(B\), \(C\), \(D\), \(\ldots\) from the following equations:
\[\begin{aligned} 5A &= GM, \\ 6B &= GA, \\ 7C &= GB - MA, \\ 8D &= GC - 2MB, \\ 9E &= GD - 3MC, \\ &\ldots \end{aligned}\]

On performing the calculations indicated by these equations we shall find
\[\begin{aligned} A &= a^2d - 3abc + 2b^3, \\ B &= a^3e - 2a^2c^2 - \frac{7}{2} a^2bd + \frac{17}{2} ab^2c - 4b^4, \\ C &= a^4f - 5a^3cd - 4a^3be + 13a^2bc^2 + \frac{45}{4} a^2b^2d - \frac{103}{4} ab^3c + \frac{19}{2} b^5, \\ D &= a^5g - \frac{25}{8} a^4d^2 - 6a^4ce + 7a^3c^3 + \text{ terms involving } b, \\ E &= a^6h - \frac{15}{2} a^5de - 7a^5cf + 29a^4c^2d + \text{ terms involving } b. \\ &\ldots \end{aligned}\]

\NFolio{S4}{466}The fact that \(D\) is a pure reciprocant enables us to calculate the terms in \(E\) which are independent of \(b\) without a previous knowledge of the values of those terms in \(D\) which involve \(b\). For, since
\[\begin{aligned} &G = 4 (ac - b^2) \partial_b + \ldots \text{ and } V = 2a^2\partial_b + \ldots, \\ &a^2G - 2 (ac - b^2) V \text{ does not contain } \partial_b. \end{aligned}\]

Hence the operation of \(a^2G - 2 (ac - b^2) V\) on terms involving \(b\) cannot give rise to terms independent of \(b\). But,
\[D \text{ being a pure reciprocant, } VD = 0;\]
so that
\[\{a^2G - 2 (ac - b^2) V\} D = a^2GD,\]
and the terms of \(a^2GD\) which do not involve \(b\) are found by operating with
\[[a^2G - 2 (ac - b^2) V]_{b=0}\]
on the terms of \(D\) which do not involve \(b\).

If, now, we use \(M_0\), \(A_0\), \(B_0\), \(C_0\), \(\ldots\) to denote those portions of \(M\), \(A\), \(B\), \(C\), \(\ldots\) which are independent of \(b\), and write
\[[a^2G - 2 (ac - b^2) V]_{b=0} = a^2G_0,\]
we shall still have
\[9E_0 = G_0D_0 - 3M_0C_0;\]
and in general the law of successive derivation for \(A_0\), \(B_0\), \(C_0\), \(D_0\), \(\ldots\) is the same as that for \(A\), \(B\), \(C\), \(D\), \(\ldots\) except that \(G_0\) takes the place of \(G\).

We have
\[\begin{aligned} a^2G_0 &= [a^2G - 2 (ac - b^2) V]_{b=0} \\ &= a^2 (5ad\partial_c + 6ae\partial_d + 7af\partial_e + 8ag\partial_f + 9ah\partial_g + \ldots) \\ &- 2ac \{6ac\partial_d + 7ad\partial_e + (8ae + 4c^2) \partial_f + (9af + 9cd) \partial_g + \ldots\}; \end{aligned}\]
so that
\[\begin{aligned} G_0 = 5ad\partial_c &+ 6 (ae - 2c^2) \partial_d + 7 (af - 2cd) \partial_e \\ &+ \frac{8}{a} (a^2g - 2ace - c^3) \partial_f + \frac{9}{a} (a^2h - 2acf - 2c^2d) \partial_g + \ldots; \end{aligned}\]
and consequently (since \(M_0 = ac\)),
\[\begin{array}{lcl} 5A_0 = G_0M_0 & \text{gives} & A_0 = a^2d, \\ 6B_0 = G_0A_0 & \text{,,} & B_0 = a^3e - 2a^2c^2, \\ 7C_0 = G_0B_0 - M_0A_0 & \text{,,} & C_0 = a^4f - 5a^3cd, \\ 8D_0 = G_0C_0 - 2M_0B_0 & \text{,,} & D_0 = a^5g - \frac{25}{8} a^4d^2 - 6a^4ce + 7a^3c^3, \\ 9E_0 = G_0D_0 - 3M_0C_0 & \text{,,} & E_0 = a^6h - \frac{15}{2} a^5de - 7a^5cf + 29a^4c^2d, \\ \ldots & \text{,,} & \ldots \end{array}\]

\NFolio{S4}{467}Thus, for example,
\[\begin{aligned} 8D_0 &= G_0 (a^4f - 5a^3cd) - 2ac (a^3e - 2a^2c^2) \\ &= - 25a^4d^2 - 30a^3c (ae - 2c^2) + 8a^3 (a^2g - 2ace - c^3) - 2ac (a^3e - 2a^2c^2); \end{aligned}\]
whence
\[D_0 = a^5g - \frac{25}{8} a^4d^2 - 6a^4ce + 7a^3c^3.\]

Again,
\[\begin{aligned} 9E_0 &= G_0 \left(a^5g - \frac{25}{8} a^4d^2 - 6a^4ce + 7a^3c^3\right) - 3ac (a^4f - 5a^3cd) \\ &= 5ad (- 6a^4e + 21a^3c^2) - \frac{75}{2} (ae - 2c^2) a^4d - 42 (af - 2cd) a^4c \\ &+ 9 (a^2h - 2acf - 2c^2d) a^4 - 3ac (a^4f - 5a^3cd), \end{aligned}\]
gives
\[E_0 = a^6h - \frac{15}{2} a^5de - 7a^5cf + 29a^4c^2d.\]

Similarly, from the known values of \(D_0\) and \(E_0\) we may deduce that of the next letter, \(F_0\), and so on to any extent.

It may be noticed that each of the pure reciprocants \(A\), \(B\), \(C\), \(D\), \(\ldots\) can be determined without ambiguity, by means of the annihilator \(V\), when the portions of them, \(A_0\), \(B_0\), \(C_0\), \(D_0\), \(\ldots\) independent of \(b\) are known.

For suppose \(R\) and \(R'\) to be two reciprocants, of weight \(w\), for each of which the terms independent of \(b\) are the same. Then their difference is divisible by \(b\). Let
\[R - R' = b\phi; \text{ then } V (b\phi) = 0; \text{ that is, } 2a^2\phi + bV\phi = 0.\]

Hence \(\phi\) is divisible by \(b\), and \(R - R'\) is divisible by \(b^2\); say \(R - R' = b^2\psi\). Then
\[V (b^2\psi) = 4a^2b\psi + b^2V\psi = 0,\]
showing that \(\psi\) is divisible by \(b\), and \(R - R'\) by \(b^3\).

By continually reasoning in this manner, we prove that \(R - R'\) must be divisible by \(b^w\); and then the remaining factor (being of weight 0) is necessarily of the form \(\lambda a^\theta\), where \(\lambda\) and \(\theta\) are numerical constants. Thus
\[R - R' = \lambda a^\theta b^w, \text{ and consequently } V (\lambda a^\theta b^w) = 0.\]

This is impossible unless \(\lambda = 0\), when the two reciprocants \(R\), \(R'\) become equal, showing that there cannot be two different reciprocants for which the terms independent of \(b\) are the same. When, therefore, the terms which do not involve \(b\) of any pure reciprocant are known, the complete expression of that reciprocant can be determined without ambiguity.

Each reciprocant of the series \(A\), \(B\), \(C\), \(D\), \(\ldots\) possesses the property of being, so to say, an Invariant relative to the one which precedes it, meaning that the operation of \(\Omega = a\partial_b + 2b\partial_c + 3c\partial_d + \ldots\) on any letter gives (to a \NFolio{S4}{468}factor \emph{près}) the one immediately preceding it. The first letter, \(A\), is an Invariant in the ordinary sense. We can in fact show that
\[\begin{aligned} \Omega A &= 0, \\ \Omega B &= A \times \frac{a}{2}, \\ \Omega C &= 2B \times \frac{a}{2}, \\ \Omega D &= 3C \times \frac{a}{2}, \\ \Omega E &= 4D \times \frac{a}{2}, \\ &\ldots \end{aligned}\]

The proof depends on a formula established in Lecture XXVI. of this course, namely
\[\Omega G - G\Omega = wa - b\Omega,\]
where \(G\) is the generator \(4 (ac - b^2) \partial_b + 5 (ad - bc) \partial_c + \ldots\), and \(w\) is the weight of the operand.

Thus, observing that the weights of \(A\), \(B\), \(C\), \(D\), \(\ldots\) are 3, 4, 5, 6, \(\ldots\) respectively, we have
\[\begin{aligned} (\Omega G - G\Omega) A &= (3a - b\Omega) A, \\ (\Omega G - G\Omega) B &= (4a - b\Omega) B, \\ (\Omega G - G\Omega) C &= (5a - b\Omega) C, \\ &\ldots \end{aligned}\]

Now, since \(A\) is the well-known invariant \(a^2d - 3abc + 2b^3\), we may write \(\Omega A = 0\) in the first of these equations, which then reduces to
\[\Omega GA = 3aA.\]

But, since
\[6B = GA,\]
we have
\[6\Omega B = \Omega GA = 3aA.\]

Thus
\[\Omega B = A \times \frac{a}{2}.\]

Again, substituting for \(\Omega B\) in the formula
\[(\Omega G - G\Omega) B = (4a - b\Omega) B,\]
we find
\[\Omega GB - G \left(\frac{aA}{2}\right) = 4aB - \frac{ab}{2} A,\]
where, since \(G\) (which is linear in \(\partial_b\), \(\partial_c\), \(\ldots\) and does not contain \(\partial_a\)) does not operate on \(a\),
\[G \left(\frac{aA}{2}\right) = \frac{a}{2} GA = 3aB,\]
and consequently
\[\Omega GB + \frac{ab}{2} A = 7aB.\]

\NFolio{S4}{469}Now,
\[7C = GB - MA;\]
so that
\[7\Omega C = \Omega GB - A\Omega M - M\Omega A.\]

But, since
\[\Omega M = \Omega \left(ac - \frac{5b^2}{4}\right) = - \frac{ab}{2} \text{ and } \Omega A = 0,\]
\[7\Omega C = \Omega GB + \frac{ab}{2} A = 7aB.\]

Thus
\[\Omega C = 2B \times \frac{a}{2}.\]

We may, in exactly the same way, prove that
\[\begin{aligned} \Omega D &= 3C \times \frac{a}{2}, \\ \Omega E &= 4D \times \frac{a}{2}, \end{aligned}\]
and so on to any extent.

In the following inductive proof it will be convenient to denote the letters
\[A, B, C, D, E, \ldots\]
by
\[u_0, u_1, u_2, u_3, u_4, \ldots,\]
and then the theorem to be proved is that
\[\Omega u_n = nu_{n-1} \times \frac{a}{2}.\]

When this notation is used, the law of successive derivation which defines the capital letters is expressed by the equation
\[(n + 7) u_{n+2} - Gu_{n+1} + (n + 1) Mu_n = 0, \tag{1}\]
where \(G\) is the generator
\[4 (ac - b^2) \partial_b + 5 (ad - bc) \partial_c + \ldots, \text{ and } M = ac - \frac{5b^2}{4}.\]

Operating with \(\Omega\) on the above equation, we obtain
\[(n + 7) \Omega u_{n+2} - \Omega Gu_{n+1} + (n + 1)(M\Omega u_n + u_n\Omega M) = 0. \tag{2}\]

Now, the weights of \(u_0\), \(u_1\), \(u_2\), \(\ldots\) are 3, 4, 5, \(\ldots\) respectively, and consequently the operation of
\[\Omega G - G\Omega = wa - b\Omega\]
on \(u_{n+1}\) (whose weight is \(n + 4\)) gives
\[(\Omega G - G\Omega) u_{n+1} = (n + 4) au_{n+1} - b\Omega u_{n+1}.\]

Or, assuming that \(\Omega u_\kappa = \kappa u_{\kappa-1} \times \frac{a}{2}\) for all values of \(\kappa\) as far as \(n + 1\) inclusive (it has previously been shown that \(\Omega B = A \times \frac{a}{2}\) and \(\Omega C = 2B \times \frac{a}{2}\), so that the theorem is true for \(\kappa = 1\) and \(\kappa = 2\)),
\[\begin{aligned} \Omega Gu_{n+1} &= G\Omega u_{n+1} + (n + 4) au_{n+1} - b\Omega u_{n+1} \\ &= (n + 1) G \left(\frac{a}{2} u_n\right) + (n + 4) au_{n+1} - (n + 1) \frac{ab}{2} u_n. \end{aligned}\]

\NFolio{S4}{470}But (remembering that \(G\) does not operate on \(a\), so that \(G . \frac{a}{2} u_n = \frac{a}{2} Gu_n\)) we have, in virtue of equation (1),
\[G \left(\frac{a}{2} u_n\right) = \frac{a}{2} \{(n + 6) u_{n+1} + nMu_{n-1}\}.\]

Hence it follows that
\[\begin{aligned} \Omega Gu_{n+1} &= \frac{n + 1}{2} a \{(n + 6) u_{n+1} + nMu_{n-1}\} + (n + 4) au_{n+1} - (n + 1) \frac{ab}{2} u_n \\ &= \frac{(n + 2)(n + 7)}{2} au_{n+1} + \frac{n (n + 1)}{2} aMu_{n-1} - (n + 1) \frac{ab}{2} u_n. \end{aligned}\]

On substituting this in (2) we obtain
\[\begin{aligned} (n + 7) &\left\{\Omega u_{n+2} - (n + 2) \frac{a}{2} u_{n+1}\right\} \\ &+ (n + 1) M \left\{\Omega u_n - n \frac{a}{2} u_{n-1}\right\} \\ &+ (n + 1) u_n \left\{\Omega M + \frac{ab}{2}\right\} = 0. \end{aligned}\]

This reduces to
\[\Omega u_{n+2} = (n + 2) \frac{a}{2} u_{n+1}.\]

For, according to the assumption previously made in the course of the demonstration,
\[\Omega u_n = n \frac{a}{2} u_{n-1};\]
so that the second term vanishes; and the third term vanishes because
\[\Omega M = \Omega \left(ac - \frac{5b^2}{4}\right) = - \frac{ab}{2}.\]

We have therefore proved that if the theorem is true for \(\Omega u_\kappa\), when \(\kappa\) has any value up to \(n + 1\) inclusive, it is also true for \(\Omega u_{n+2}\). But the theorem holds for \(\kappa = 1\), and for \(\kappa = 2\). It therefore holds universally for any positive integer value of \(\kappa\).

Recalling the known values of the reciprocants \(M\), \(A\), \(B\), \(C\), \(D\), \(\ldots\) we observe that their principal terms are \(ac\), \(a^2d\), \(a^3e\), \(a^4f\), \(a^5g\), \(\ldots\), where it is to be noticed that the most advanced of the small letters in the expression for any capital letter occurs only in the first degree multiplied by a power of \(a\). In other words, \(M\), \(A\), \(B\), \(C\), \(D\), \(\ldots\) form a series of Protomorphs, and consequently every Pure Reciprocant can, as we have already seen (vide), be expressed as a function of \(a\), \(M\), \(A\), \(B\), \(C\), \(D\), \(\ldots\) rational in all of them and integral in all except \(a\).

\NFolio{S4}{471}But it is further to be noticed that whereas
\[\begin{array}{ccccc} a & \text{is of degree} & 1 & \text{and weight} & 0, \\ M & \text{,,} & 2 & \text{,,} & 2, \\ A & \text{,,} & 3 & \text{,,} & 3, \\ B & \text{,,} & 4 & \text{,,} & 4, \end{array}\]
and in fact that every capital letter is of equal weight and degree.

From this it will follow that every Pure Reciprocant will be the product of a power of \(a\) into a function of the capital letters alone.

For let \(i\) be the degree and \(w\) the weight of any pure reciprocant expressed in terms of \(a\), \(M\), \(A\), \(B\), \(C\), \(\ldots\), and suppose one of its terms to be
\[a^\eta M^\theta A^\kappa B^\lambda C^\mu \ldots;\]
then
\[\eta + 2\theta + 3\kappa + 4\lambda + 5\mu + \ldots = i,\]
and
\[2\theta + 3\kappa + 4\lambda + 5\mu + \ldots = w.\]

Hence
\[\eta = i - w,\]
which is the same for every term of the pure reciprocant in question. Thus each term contains \(a^{i-w}\) as a factor, and the reciprocant is of the form
\[a^{i-w} \Phi (M, A, B, C, D, \ldots).\]

Let us now consider any Principiant \(P\); since \(P\) is a pure reciprocant, we must have
\[P = a^{i-w} \Phi (M, A, B, C, D, \ldots).\]

But Principiants are subject to annihilation by \(\Omega\), and consequently \(\Omega P = 0\), which gives
\[\frac{d\Phi}{dM} \Omega M + \frac{d\Phi}{dA} \Omega A + \frac{d\Phi}{dB} \Omega B + \frac{d\Phi}{dC} \Omega C + \ldots = 0.\]
On writing for
\[\Omega M, \quad \Omega A, \quad \Omega B, \quad \Omega C, \ldots\]
their values
\[- b \times \frac{a}{2}, \quad 0, \quad A \times \frac{a}{2}, \quad 2B \times \frac{a}{2}, \ldots\]
we obtain
\[\frac{a}{2} (- b\partial_M + A\partial_B + 2B\partial_C + 3C\partial_D + \ldots) \Phi = 0.\]

From this it would follow that \(\Phi\) is an invariant in the two sets of letters
\[- b, M \text{ and } A, B, C, D, \ldots;\]
but it is easy to see that it is an invariant in the latter set exclusively. For \(M\) and \(A\), \(B\), \(C\), \(D\), \(\ldots\) being all of them pure reciprocants,
\[\Phi \text{ and } \partial_M\Phi, \partial_B\Phi, \partial_C\Phi, \partial_D\Phi, \ldots,\]
which are functions of \(M\), \(A\), \(B\), \(C\), \(\ldots\) exclusively, must also be pure reciprocants.

\NFolio{S4}{472}If, then, we operate with \(V\) on
\[(- b\partial_M + A\partial_B + 2B\partial_C + 3C\partial_D,\Sic{372} \ldots) \Phi = 0,\]
we shall find \(V (- b\partial_M) \Phi = 0\) (every other term being annihilated by \(V\)). Thus
\[V (b\partial_M) \Phi = (\partial_M\Phi) Vb = 2a^2\partial_M\Phi = 0,\]
and consequently \(\partial_M\Phi = 0\). Hence
\[(A\partial_B + 2B\partial_C + 3C\partial_D + \ldots) \Phi = 0.\]

The equation \(\partial_M\Phi = 0\) shows that \(M\) does not appear in the expression for any principiant in terms of the capital letters, while
\[(A\partial_B + 2B\partial_C + 3C\partial_D + \ldots) \Phi = 0\]
shows that \(\Phi\) is an invariant in \(A\), \(B\), \(C\), \(D\), \(\ldots\).

We have thus shown that every invariant of
\[(A, B, C, \ldots)(x, y)^j\]
is a principiant, and conversely that every principiant is an invariant of
\[(A, B, C, \ldots)(x, y)^j,\]
or such an invariant multiplied by a power of \(a\).

\ShortRule
\Head{LECTURE XXIX.}
From the theorem that every Principiant is (to a power of \(a\) \emph{près}) an Invariant in the reciprocantive elements \(A\), \(B\), \(C\), \(\ldots\) we readily deduce its correlative in which, everything else remaining unchanged, the \emph{reciprocantive} elements \(A\), \(B\), \(C\), \(\ldots\) are replaced by a set of \emph{invariantive} elements which we call \(A_0\), \(A_1\), \(A_2\), \(\ldots\). The equations connecting the new elements with the old ones are as follows:
\[\begin{aligned} A_0 &= A, \\ A_1 &= B - \left(\frac{b}{2}\right) A, \\ A_2 &= C - 2 \left(\frac{b}{2}\right) B + \left(\frac{b}{2}\right)^2 A, \\ A_3 &= D - 3 \left(\frac{b}{2}\right) C + 3 \left(\frac{b}{2}\right)^2 B - \left(\frac{b}{2}\right)^3 A, \\ A_4 &= E - 4 \left(\frac{b}{2}\right) D + 6 \left(\frac{b}{2}\right)^2 C - 4 \left(\frac{b}{2}\right)^3 B + \left(\frac{b}{2}\right)^4 A, \\ &\ldots \end{aligned}\]

\NFolio{S4}{473}We have, in the first place, to prove that \(A_0\), \(A_1\), \(A_2\), \(\ldots\) are all of them invariants in the small letters \(a\), \(b\), \(c\), \(\ldots\). This is an immediate consequence of the identities
\[\begin{aligned} \Omega A &= 0, \\ \Omega B &= A \times \frac{a}{2}, \\ \Omega C &= 2B \times \frac{a}{2}, \\ &\ldots \end{aligned}\]
established in the preceding Lecture, coupled with the fact that \(\Omega b = a\). Thus
\[\begin{aligned} \Omega A_0 &= \Omega A = 0, \\ \Omega A_1 &= - \frac{b}{2} \Omega A + \left(\Omega B - A \times \frac{a}{2}\right) = 0, \\ \Omega A_2 &= \left(\frac{b}{2}\right)^2 \Omega A - 2 \left(\frac{b}{2}\right) \left(\Omega B - A \times \frac{a}{2}\right) + \left(\Omega C - 2B \times \frac{a}{2}\right) = 0; \end{aligned}\]
and in general, writing the equation which gives \(A_n\) in the form
\[\begin{aligned} A_n = \left(- \frac{b}{2}\right)^n A &+ n \left(- \frac{b}{2}\right)^{n-1} B + \frac{n (n - 1)}{1 . 2} \left(- \frac{b}{2}\right)^{n-2} C \\ &+ \frac{n (n - 1)(n - 2)}{1 . 2 . 3} \left(- \frac{b}{2}\right)^{n-3} D + \ldots, \end{aligned}\]
and operating on it with \(\Omega\), we find
\[\begin{aligned} \Omega A_n &= \left(- \frac{b}{2}\right)^n \Omega A + n \left(- \frac{b}{2}\right)^{n-1} \left(\Omega B - A \times \frac{a}{2}\right) \\ &+ \frac{n (n - 1)}{1 . 2} \left(- \frac{b}{2}\right)^{n-2} \left(\Omega C - 2B \times \frac{a}{2}\right) \\ &+ \frac{n (n - 1)(n - 2)}{1 . 2 . 3} \left(- \frac{b}{2}\right)^{n-3} \left(\Omega D - 3C \times \frac{a}{2}\right) + \ldots \\ &= 0 \text{ (each term vanishing separately).} \end{aligned}\]

We next observe that
\[(A_0, A_1, A_2, \ldots)(x, y)^j, \text{ being equal to } (A, B, C, \ldots) \left(x - \frac{b}{2} y, y\right)^j,\]
is a linear transformation of \((A,\penalty300  B,\penalty300  C,\penalty300  \ldots)(x,\penalty300  y)^j\), and that the determinant of the transformation \(\begin{vmatrix} 1 & - \frac{b}{2} \\ 0 & 1 \end{vmatrix}\) is equal to unity.

Hence every invariant in \(A_0\), \(A_1\), \(A_2\), \(\ldots\) is equal to the corresponding invariant in \(A\), \(B\), \(C\), \(\ldots\), which proves the theorem in question.

\NFolio{S4}{474}Each of the invariantive elements \(A_0\), \(A_1\), \(A_2\), \(\ldots\) is, so to say, a \emph{reciprocant} relative to the one which immediately precedes it, just as in the cognate theorem each of the capital letters \(A\), \(B\), \(C\), \(\ldots\) was an \emph{invariant} relative to its antecedent. It is in fact easily seen that
\[\begin{aligned} VA_0 &= 0, \\ VA_1 &= - A_0a^2, \\ VA_2 &= - 2A_1a^2, \\ VA_3 &= - 3A_2a^2, \\ &\ldots \end{aligned}\]
and in general
\[VA_n = - nA_{n-1}a^2.\]

Thus, for example, if we operate with \(V\) on
\[A_3 = D - 3 \left(\frac{b}{2}\right) C + 3 \left(\frac{b}{2}\right)^2 B - \left(\frac{b}{2}\right)^3 A,\]
remembering that \(A\), \(B\), \(C\), \(D\) are pure reciprocants, we shall find
\[VA_3 = - \frac{3}{2} \left\{C - 2 \left(\frac{b}{2}\right) B + \left(\frac{b}{2}\right)^2 A\right\} VB\Sic{373}.\]
But
\[C - 2 \left(\frac{b}{2}\right) B + \left(\frac{b}{2}\right)^2 A = A_2 \text{ and } Vb = 2a^2;\]
so that
\[VA_3 = - 3A_2a^2.\]

In like manner, operating with \(V\) on
\[A_n = (A, B, C, \ldots) \left(- \frac{b}{2}, 1\right)^n,\]
we obtain
\[\begin{aligned} VA_n &= - \frac{n}{2} (A, B, C, \ldots) \left(- \frac{b}{2}, 1\right)^{n-1} Vb \\ &= - nA_{n-1}a^2. \end{aligned}\]

This property enables us to give a proof (exactly similar to the proof of the cognate theorem in the preceding Lecture) of the theorem that every principiant is expressible as the product of an invariant in \(A_0\), \(A_1\), \(A_2\), \(\ldots\) by a suitable power of \(a\). We first observe that, using \(N\) to denote \(ac - b^2\),
\[N, A_0, A_1, A_2, \ldots\]
form a series of invariantive protomorphs of equal degree and weight.

Hence it follows that any invariant of degree \(i\) and weight \(w\) can be expressed in the form
\[a^{i-w} \Phi (N, A_0, A_1, A_2, \ldots),\]
and consequently that every Principiant can be expressed in this form, provided only that
\[V\Phi = 0.\]

\NFolio{S4}{475}Substituting for \(VA_0\), \(VA_1\), \(VA_2\), \(\ldots\) their values given above, and at the same time observing that
\[VN = V (ac - b^2) = 5a^2b - 4a^2b = a^2b,\]
we find
\[V\Phi = a^2 (b\partial_N - A_0\partial_{A_1} - 2A_1\partial_{A_2} - 3A_2\partial_{A_3} - \ldots) \Phi = 0.\]

Finally, we prove that \(\Phi\) does not contain \(N\), but is an invariant in \(A_0\), \(A_1\), \(A_2\), \(\ldots\) alone, by operating with \(\Omega\) on
\[(b\partial_N - A_0\partial_{A_1} - 2A_1\partial_{A_2} - 3A_2\partial_{A_3} - \ldots) \Phi = 0,\]
when it is easily seen that every term vanishes except the first, which gives
\[\Omega (b\partial_N\Phi) = \Omega b \times \partial_N\Phi = 0,\]
where, \(\Omega b = a\) being different from zero, we must have \(\partial_N\Phi = 0\).

The invariants \(N\), \(A_0\), \(A_1\), \(A_2\), \(\ldots\) obey a law of successive derivation similar to that which holds for the reciprocants \(M\), \(A\), \(B\), \(C\), \(\ldots\).

Starting with \(N = ac - b^2\) and operating continually with
\[G' = a \frac{d}{dx} - (3i + 2w) b = (4ac - 5b^2) \partial_b + (5ad - 7bc) \partial_c + \ldots,\]
we shall find
\[\begin{aligned} G'N &= 5A_0, \\ G'A_0 &= 6A_1, \\ G'A_1 &= 7A_2 - NA_0, \\ G'A_2 &= 8A_3 - 2NA_1, \\ G'A_3 &= 9A_4 - 3NA_2, \\ &\ldots \end{aligned}\]
and generally
\[G'A_n = (n + 6) A_{n+1} - nNA_{n-1}.\]

These equations are exactly analogous to
\[\begin{aligned} GM &= 5A, \\ GA &= 6B, \\ GB &= 7C + MA, \\ GC &= 8D + 2MB, \\ GD &= 9E + 3MC, \\ &\ldots \end{aligned}\]
in which \(M = ac - \frac{5}{4} b^2\), and \(GM\), \(GA\), \(GB\), \(\ldots\) are the educts of \(M\), \(A\), \(B\), \(\ldots\) obtained by operating with
\[G = a \frac{d}{dx} - (3i + w) b = 4 (ac - b^2) \partial_b + 5 (ad - bc) \partial_c + \ldots.\]

It should be noticed that the two generators \(G\) and \(G'\) are connected by the relation
\[G' = G - wb,\]
where \(w\) is the weight of the operand.

\NFolio{S4}{476}Also, that
\[Gb = 4 (ac - b^2) = 4N, \text{ and } G'b = 4ac - 5b^2 = 4M.\]

We may easily verify that
\[G'N = 5A_0 = 5 (a^2d - 3abc + 2b^3)\]
by operating with \(G' = (4ac - 5b^2) \partial_b + (5ad - 7bc) \partial_c\) on \(N = ac - b^2\).

To prove that
\[G'A_0 = 6A_1,\]
we operate on
\[A_0 = A,\]
for which the weight is 3, with
\[G' = G - 3b.\]

Thus
\[G'A_0 = (G - 3b) A = 6B - 3bA = 6A_1.\]

For by definition
\[A_1 = B - \left(\frac{b}{2}\right) A.\]

In general, to find \(G'A_n\), we have by definition
\[A_n = (A, B, C, \ldots) \left(- \frac{b}{2}, 1\right)^n,\]
and, since the weight of \(A_n\) is \(n + 3\),
\[G'A_n = GA_n - (n + 3) bA_n.\]

Now
\[\begin{aligned} GA_n &= G (A, B, C, \ldots) \left(- \frac{b}{2}, 1\right)^n \\ &= (GA, GB, GC, \ldots) \left(- \frac{b}{2}, 1\right)^n - \frac{n}{2} (A, B, C, \ldots) \left(- \frac{b}{2}, 1\right)^{n-1} Gb. \end{aligned}\]

Substituting for \(GA\), \(GB\), \(GC\), \(\ldots\) their known values, and remembering that \(Gb = 4N\) and that \((A,\penalty300  B,\penalty300  C,\penalty300  \ldots) \left(- \frac{b}{2},\penalty300  1\right)^{n-1} = A_{n-1}\), we have
\[\begin{aligned} GA_n &= (6B, 7C, 8D, \ldots) \left(- \frac{b}{2}, 1\right)^n \\ &+ M (0, A, 2B, 3C, \ldots) \left(- \frac{b}{2}, 1\right)^n - 2nNA_{n-1} \\ &= 6 (B, C, D, \ldots) \left(- \frac{b}{2}, 1\right)^n + (0, C, 2D, 3E, \ldots) \left(- \frac{b}{2}, 1\right)^n \\ &+ M (0, A, 2B, 3C, \ldots) \left(- \frac{b}{2}, 1\right)^n - 2nNA_{n-1}. \end{aligned}\]

But
\[\begin{aligned} (0&, C, 2D, 3E, \ldots) \left(- \frac{b}{2}, 1\right)^n \\ &= nC \left(- \frac{b}{2}\right)^{n-1} + n (n - 1) D \left(- \frac{b}{2}\right)^{n-2} + \frac{n (n - 1)(n - 2)}{1 . 2} E \left(- \frac{b}{2}\right)^{n-3} + \ldots \\ &= n (C, D, E, \ldots) \left(- \frac{b}{2}, 1\right)^{n-1}; \end{aligned}\] \NFolio{S4}{477}and similarly
\[(0, A, 2B, 3C, \ldots) \left(- \frac{b}{2}, 1\right)^n = n (A, B, C, \ldots) \left(- \frac{b}{2}, 1\right)^{n-1} = nA_{n-1}.\]

Hence
\[\begin{aligned} GA_n = 6 (B, C, D, \ldots) \left(- \frac{b}{2}, 1\right)^n &+ n (C, D, E, \ldots) \left(- \frac{b}{2}, 1\right)^{n-1} \\ &+ n (M - 2N) A_{n-1}. \end{aligned}\]

Now let
\[U = (A, B, C, \ldots)(u, v)^n;\]
then
\[\frac{dU}{du} = n (A, B, C, \ldots)(u, v)^{n-1},\]
and
\[\frac{dU}{dv} = n (B, C, D, \ldots)(u, v)^{n-1};\]
whence it follows that
\[\begin{aligned} U = (A, B, C, \ldots)(u, v)^n = u &(A, B, C, \ldots)(u, v)^{n-1} \\ &+ v (B, C, D, \ldots)(u, v)^{n-1}. \end{aligned} \tag{1}\]

Similarly, we see that
\[\begin{aligned} (B, C, D, \ldots)(u, v)^n = u &(B, C, D, \ldots)(u, v)^{n-1} \\ &+ v (C, D, E, \ldots)(u, v)^{n-1}. \end{aligned} \tag{2}\]

Writing \(u = - \frac{b}{2}\) and \(v = 1\) in the above equations, and remembering that
\[(A, B, C, \ldots) \left(- \frac{b}{2}, 1\right)^n = A_n,\]
we obtain immediately from (1)
\[(B, C, D, \ldots) \left(- \frac{b}{2}, 1\right)^{n-1} = A_n + \frac{b}{2} A_{n-1},\]
and then (2) gives
\[\begin{aligned} (C, D, E, \ldots) \left(- \frac{b}{2}, 1\right)^{n-1} &= \left(A_{n+1} + \frac{b}{2} A_n\right) + \frac{b}{2} \left(A_n + \frac{b}{2} A_{n-1}\right) \\ &= A_{n+1} + bA_n + \frac{b^2}{4} A_{n-1}. \end{aligned}\]

But it has been shown that
\[\begin{aligned} GA_n = 6 (B, C, D, \ldots) \left(- \frac{b}{2}, 1\right)^n &+ n (C, D, E, \ldots) \left(- \frac{b}{2}, 1\right)^{n-1} \\ &+ n (M - 2N) A_{n-1}. \end{aligned}\]

Hence, by substitution,
\[\begin{aligned} GA_n &= 6 \left(A_{n+1} + \frac{b}{2} A_n\right) + n \left(A_{n+1} + bA_n + \frac{b^2}{4} A_{n-1}\right) + n (M - 2N) A_{n-1} \\ &= (n + 6) A_{n+1} + (n + 3) bA_n + n \left(M + \frac{b^2}{4} - 2N\right) A_{n-1}. \end{aligned}\]

\NFolio{S4}{478}Now,
\[G'A_n = GA_n - (n + 3) bA_n = (n + 6) A_{n+1} + n \left(M + \frac{b^2}{4} - 2N\right) A_{n-1},\]
where
\[M + \frac{b^2}{4} = ac - \frac{5}{4} b^2 + \frac{b^2}{4} = ac - b^2 = N.\]

Thus
\[G'A_n = (n + 6) A_{n+1} - nNA_{n-1},\]
which proves the law of successive derivation for the invariantive elements \(A_0\), \(A_1\), \(A_2\), \(\ldots\)\Fn{The establishment of the scale of relation between the terms of the \(A_0\), \(A_1\), \(A_2\), \(\ldots\) series, and the above proof of it, is due exclusively to Mr Hammond.}.

We now proceed to explain the method of transforming a Principiant, given in terms of the small letters \(a\), \(b\), \(c\), \(\ldots\), into one expressed in terms of \(a\), \(A\), \(B\), \(C\), \(\ldots\).

Remembering that the expressions for
\[A, B, C, D, E, \ldots\]
have for their most advanced small letters
\[d, e, f, g, h, \ldots,\]
and that, in each capital letter, the most advanced letter occurs only in the first degree, multiplied by a power of \(a\), it follows, as an immediate consequence, that we may, by continually substituting for the most advanced letter, eliminate \(d\), \(e\), \(f\), \(g\), \(h\), \(\ldots\) from any rational integral function
\[\phi (a, b, c, d, e, f, g, h, \ldots)\]
and thus transform it into another function whose arguments are
\[a, b, c, A, B, C, D, E, \ldots\]
and which is rational in all its arguments, and integral in all of them, with the possible exception of the first argument, \(a\).

But (see Lecture XXVIII.) the result of this elimination is known to be
\[a^{i-w} \Phi (A, B, C, D, E, \ldots)\]
in the case where \(\phi\) is a Principiant of known degree \(i\) and weight \(w\). Hence \(b\) and \(c\) must disappear spontaneously during the process of elimination.

This being so, we can give \(b\) and \(c\) any arbitrary values, without thereby affecting the result, and it will greatly simplify the work to take \(b = 0\) and \(c = 0\).

It is also permissible to take \(a = 1\); for, although the factor \(a^{i-w}\) is thereby lost, it can always be restored in the final result because both \(i\) and \NFolio{S4}{479}\(w\) are known numbers. Now, if we write \(a = 1\), \(b = 0\), \(c = 0\) in the known expressions for \(A\), \(B\), \(C\), \(D\), \(\ldots\), we shall find
\[\begin{aligned} A &= d, \\ B &= e, \\ C &= f, \\ D &= g - \frac{25}{8} d^2, \\ E &= h - \frac{15}{2} de, \\ &\ldots \end{aligned}\]

Hence we have to eliminate \(d\), \(e\), \(f\), \(g\), \(h\), \(\ldots\) between the above equations and
\[P = \phi (1, 0, 0, d, e, f, g, h, \ldots),\]
where \(P\) stands for the given Principiant. In other words, we have to substitute for
\[\begin{array}{ccccccccc} a, & b, & c, & d, & e, & f, & g, & h, & \ldots \\ 1, & 0, & 0, & A, & B, & C, & D + \frac{25}{8} A^2, & E + \frac{15}{2} AB, & \ldots \end{array}\]
in
\[P = \phi (a, b, c, d, e, f, g, h, \ldots).\]

The result of this substitution will be
\[P = \Phi (A, B, C, D, E, \ldots),\]
where, to compensate for the factor lost by taking \(a = 1\), we must multiply \(\Phi\) by \(a^{i-w}\). As an easy example, consider the Principiant which Halphen calls \(\Delta\), and for which he obtains the expression
\[\begin{vmatrix} b & c & d & e & f \\ a & b & c & d & e \\ - a^2 & 0 & b^2 & 2bc & 2bd + c^2 \\ 0 & a^2 & 2ab & 2ac + b^2 & 2ad + 2bc \\ 0 & 0 & a^2 & 3ab & 3b^2 + 3ac \end{vmatrix}.\]

Here the degree \(i = 8\) and the weight \(w = 8\); so that \(i - w = 0\), and no factor has to be restored. On making the substitutions spoken of, the determinant becomes
\[\begin{vmatrix} 0 & 0 & A & B & C \\ 1 & 0 & 0 & A & B \\ - 1 & 0 & 0 & 0 & 0 \\ 0 & 1 & 0 & 0 & 2A \\ 0 & 0 & 1 & 0 & 0 \end{vmatrix},\]
which immediately reduces to \(AC - B^2\) by striking out the first three columns and the last three rows.

Of this Principiant we shall have more to say hereafter.

\ShortRule
\NFolio{S4}{480}\Head{LECTURE XXX.}
The method of substituting large letters for small ones will be better understood if we employ it to obtain an expression of the form
\[a^{i-w} \Phi (M, A, B, C, D, E, \ldots)\]
for any pure reciprocant
\[\phi (a, b, c, d, e, f, g, h, \ldots)\]
of known degree \(i\) and weight \(w\) in the small letters.

The transformation is effected by substituting in \(\phi\) for \(c\), \(d\), \(e\), \(f\), \(g\), \(h\), \(\ldots\) their values (which are perfectly definite) in terms of \(a\), \(b\), \(M\), \(A\), \(B\), \(C\), \(D\), \(E\), \(\ldots\) But since \(b\) does not appear in the final result, we are at liberty to give it any arbitrary value, and it will be convenient to take \(b = 0\), for then (see Lecture XXVIII.) we have
\[\begin{aligned} M &= ac, \\ A &= a^2d, \\ B &= a^3e - 2a^2c^2, \\ C &= a^4f - 5a^3cd, \\ D &= a^5g - \frac{25}{8} a^4d^2 - 6a^4ce + 7a^3c^3, \\ E &= a^6h - \frac{15}{2} a^5de - 7a^5cf + 29a^4c^2d, \\ &\ldots \end{aligned}\]

There is an additional advantage in taking \(b = 0\), namely, that then the values of the \emph{invariants} \(N\), \(A_0\), \(A_1\), \(A_2\), \(\ldots\) (see their definition at the beginning of Lecture XXIX.) exactly coincide with those of the \emph{reciprocants} \(M\), \(A\), \(B\), \(C\), \(\ldots\) set forth above. Hence, merely interchanging the capital letters, the same substitutions enable us to express any invariant in terms of \(a\), \(N\), \(A_0\), \(A_1\), \(\ldots\), as well as any reciprocant in terms of \(a\), \(M\), \(A\), \(B\), \(\ldots\).

The solution of the above equations will give \(\frac{c}{a}\), \(\frac{d}{a}\), \(\frac{e}{a}\), \(\ldots\) in terms of \(\frac{M}{a^2}\), \(\frac{A}{a^3}\), \(\frac{B}{a^4}\), \(\ldots\); but we can, without loss of generality, put \(a = 1\), when we shall find
\[\begin{aligned} a &= 1, \\ b &= 0, \\ c &= M, \\ d &= A, \\ e &= B + 2M^2, \\ f &= C + 5MA, \\ g &= D + \frac{25}{8} A^2 + 6MB + 5M^3, \\ h &= E + \frac{15}{2} AB + 7MC + 6MA^2\Sic{374}, \\ &\ldots \end{aligned}\]

\NFolio{S4}{481}The substitution of these values in the pure reciprocant
\[\phi (a, b, c, d, e, f, g, h, \ldots)\]
will convert it into
\[\Phi (M, A, B, C, D, E, \ldots).\]

We have written \(a = 1\) for the sake of simplicity; but without doing this we have, since \(\phi\) is homogeneous of degree \(i\),
\[\phi (a, 0, c, d, e, \ldots) = a^i \phi \left(1, 0, \frac{c}{a}, \frac{d}{a}, \frac{e}{a}, \ldots\right).\]

Hence, substituting for \(\frac{c}{a}\), \(\frac{d}{a}\), \(\frac{e}{a}\), \(\ldots\) in terms of \(\frac{M}{a^2}\), \(\frac{A}{a^3}\), \(\frac{B}{a^4}\), \(\ldots\),
\[\phi (a, 0, c, d, e, \ldots) = a^i \Phi \left(\frac{M}{a^2}, \frac{A}{a^3}, \frac{B}{a^4}, \ldots\right);\]
or, since \(M\), \(A\), \(B\), \(\ldots\) are of weights 2, 3, 4, \(\ldots\) and \(\Phi\) is of weight \(w\),
\[\phi (a, 0, c, d, e, \ldots) = a^{i-w} \Phi (M, A, B, \ldots).\]

Thus, in consequence of writing \(a = 1\), the factor \(a^{i-w}\) has been lost; but this factor can always be restored, both \(i\) and \(w\) being known numbers.

When \(\phi\) is a Principiant, \(M\) will not appear in the final result, which will be identical with that obtained by the simpler substitutions of the preceding Lecture. If, for example, we substitute for
\[\begin{array}{cccccc} a, & b, & c, & d, & e, & f, \\ 1, & 0, & M, & A, & B + 2M^2, & C + 5MA, \end{array}\]
instead of
\[\begin{array}{cccccc} 1, & 0, & 0, & A, & B, & C, \end{array}\]
in the determinant expression for Halphen's \(\Delta\), previously given, it becomes
\[\begin{vmatrix} 0 & M & A & B + 2M^2 & C + 5MA \\ 1 & 0 & M & A & B + 2M^2 \\ - 1 & 0 & 0 & 0 & M^2 \\ 0 & 1 & 0 & 2M & 2A \\ 0 & 0 & 1 & 0 & 3M \end{vmatrix}.\]

Subtracting the 4th row multiplied by \(M\) from the first, the determinant reduces to
\[\begin{vmatrix} 0 & A & B & C + 3MA \\ 1 & M & A & B + 2M^2 \\ - 1 & 0 & 0 & M^2 \\ 0 & 1 & 0 & 3M \end{vmatrix}.\]

Again, subtracting the 2nd column multiplied by \(3M\) from the last, and reducing, the determinant becomes
\[\begin{vmatrix} 0, & B, & C \\ 1, & A, & B - M^2 \\ - 1, & 0, & M^2 \end{vmatrix} = AC - B^2,\]
where \(M\) disappears, as it ought to do, because \(\Delta\) is a Principiant.

\NFolio{S4}{482}In what follows we shall have frequent occasion to make use of the fact that if \(R_a\) is an absolute pure reciprocant, \(\frac{dR_a}{a^{\frac{1}{3}} dx}\), which we know is a pure reciprocant, is also an absolute one.

This is very easily proved. For let \(R\) be any pure reciprocant, of degree \(i\) and weight \(w\), which becomes \(R_a\) when made absolute by division by a power of \(a\), then
\[R_a = \frac{R}{a^{\frac{\mu}{3}}}, \text{ where } \mu = 3i + w,\]
and, using \(G\) as usual to denote the generator for pure reciprocants,
\[\frac{dR_a}{dx} = \frac{GR}{a^{\frac{\mu}{3} + 1}}.\]

Hence
\[\frac{dR_a}{a^{\frac{1}{3}} dx} = \frac{GR}{a^{\frac{\mu + 4}{3}}},\]
which is an absolute pure reciprocant because \(GR\), which is of degree \(i + 1\) and weight \(w + 1\), must be divided by \(a^{\frac{\mu + 4}{3}}\) in order to make it absolute. Thus, if \(M_a\), \(A_a\), \(B_a\), \(C_a\), \(\ldots\) are what \(M\), \(A\), \(B\), \(C\), \(\ldots\) become when each of them is made absolute by division by a power of \(a\), we have
\[\begin{aligned} a^{-\frac{1}{3}} \frac{d}{dx} M_a &= 5A_a, \\ a^{-\frac{1}{3}} \frac{d}{dx} A_a &= 6B_a, \\ a^{-\frac{1}{3}} \frac{d}{dx} B_a &= 7C_a + M_aA_a, \\ &\ldots \end{aligned}\]

We shall use these results in deducing the complete primitive of the differential equation
\[AC - B^2 = 0\]
from that of the equation in pure reciprocants,
\[25A^2 - 16M^3 = 0.\]

This equation may be written in the form
\[25A_a^2 = 16M_a^3;\]
whence, by differentiation, we obtain
\[50A_a \left(a^{-\frac{1}{3}} \frac{d}{dx} A_a\right) = 48M_a^2 \left(a^{-\frac{1}{3}} \frac{d}{dx} M_a\right),\]
which gives
\[50A_a . 6B_a = 48M_a^2 . 5A_a;\]
that is,
\[5B_a = 4M_a^2.\]

\NFolio{S4}{483}Differentiating this result, we find
\[5 (7C_a + M_aA_a) = 40M_aA_a;\]
which gives
\[C_a = M_aA_a.\]

We now restore the non-absolute reciprocants \(M\), \(A\), \(B\), \(C\); that is, we write
\[5B = 4M^2 \text{ and } C = MA.\]

Hence
\[25 (AC - B^2) = M (25A^2 - 16M^3) = 0 \text{ (because } 25A^2 = 16M^3).\]

Now, the equation \(AC - B^2 = 0\) remains unaltered by any homographic substitution, so that it will be satisfied not only by any solution of the equation in pure reciprocants \(25A^2 - 16M^3 = 0\), but also by any homographic transformation of such solution. But it has been shown (in Lecture XIII.,) that the complete primitive of \(25A^2 - 16M^3 = 0\) is a linear transformation of \(y = x^\lambda\), where \(\lambda^2 - \lambda + 1 = 0\) (that is, where \(\lambda\) is a cube root of negative unity).

Consequently any homographic transformation of \(y = x^\lambda\) is a solution of
\[AC - B^2 = 0.\]

Moreover, this is its complete primitive; for the highest letter, \(f\), which occurs in \(AC - B^2\), corresponds to the seventh order of differentiation, and if we write
\[y = \frac{Y}{Z}, \quad x = \frac{X}{Z},\]
where \(X\), \(Y\), \(Z\) are general linear functions of \(x\), \(y\), 1 (that is, if we make the most general homographic substitution), \(y = x^\lambda\) becomes \(Y = X^\lambda Z^{1-\lambda}\), which will be found to contain exactly 7 independent arbitrary constants. Thus the complete primitive of \(AC - B^2 = 0\) is \(Y = X^\lambda Z^{1-\lambda}\), where \(X\), \(Y\), \(Z\) are general linear functions of \(x\), \(y\), 1, and \(\lambda\) is a cube root of negative unity.

Observe that although any solution of \(M = 0\) also makes \(A\), \(B\), \(C\), \(\ldots\) all vanish, and so satisfies \(AC - B^2 = 0\), we cannot from this infer that a homographic transformation of the parabola \(y = x^2\) will be the complete primitive of \(AC - B^2 = 0\). For, though \(YZ = X^2\) is a solution of \(AC - B^2 = 0\), it only contains 5 independent arbitrary constants, and therefore cannot be its complete primitive. Neither can \(YZ = X^2\) be obtained from the complete primitive by giving special values to the arbitrary constants. Hence \(YZ = X^2\) is a singular solution of \(AC - B^2 = 0\).

We may also deduce the differential equation of the curve \(Y = X^\lambda Z^{1-\lambda}\), where \(\lambda\) has a general value, from the corresponding equation in pure reciprocants,
\[25 (2\lambda^2 - 5\lambda + 2) A^2 + 16 (\lambda + 1)^2 M^3 = 0,\]
which has (see) for its complete primitive any linear transformation of the general parabola \(y = x^\lambda\).

\NFolio{S4}{484}Writing for shortness
\[2\lambda^2 - 5\lambda + 2 = p \text{ and } (\lambda + 1)^2 = q,\]
and at the same time making both \(A\) and \(M\) absolute, the above equation becomes
\[25pA_a^2 + 16qM_a^3 = 0.\]

Hence, by differentiation, we obtain
\[50pA_a . 6B_a + 48qM_a^2 . 5A_a = 0,\]
which gives
\[5pB_a + 4qM_a^2 = 0.\]

After a second differentiation we find
\[5p (7C_a + M_aA_a) + 40qM_aA_a = 0;\]
that is,
\[7pC_a + (p + 8q) M_aA_a = 0.\]

We now replace the absolute reciprocants \(M_a\), \(A_a\), \(B_a\), \(C_a\) by \(M\), \(A\), \(B\), \(C\), and thus write the original equation and its two differentials in the form
\[\begin{aligned} 25pA^2 &= - 16qM^3, \\ 5pB &= - 4qM^2, \\ 7pC &= - (p + 8q) MA. \end{aligned}\]

Hence we find
\[\begin{aligned} 5^2 . 7 . p^2 (AC - B^2) &= - 25p (p + 8q) MA^2 - 16 . 7q^2M^4 \\ &= 16q (p + q) M^4, \\ 5^6 . 7^3 . p^6 (AC - B^2)^3 &= 16^3q^3 (p + q)^3 M^{12}, \\ 5^8p^4A^8 &= 16^4q^4M^{12}, \end{aligned}\]
and, eliminating \(M\) from the two last equations,
\[2^4 . 7^3 . p^2q (AC - B^2)^3 = 5^2 (p + q)^3 A^8.\]

Now restoring
\[p = 2\lambda^2 - 5\lambda + 2 = (\lambda - 2)(2\lambda - 1)\]
and
\[q = (\lambda + 1)^2,\]
we have
\[p + q = 3 (\lambda^2 - \lambda + 1);\]
so that the final equation becomes
\[2^4 . 7^3 (\lambda + 1)^2 (\lambda - 2)^2 (2\lambda - 1)^2 (AC - B^2)^3 = 3^3 . 5^2 (\lambda^2 - \lambda + 1)^3 A^8.\]

The same reasoning as before will show that, for a general value of \(\lambda\), the complete primitive of this equation is the general homographic transformation \(Y = X^\lambda Z^{1-\lambda}\) of the curve \(y = x^\lambda\).

There is, however, a special exceptional case in which the differential equation becomes
\[2^6 . 7^3 (AC - B^2)^3 = 3^3 . 5^2A^8,\]
the corresponding value of the parameter \(\lambda\) being either 0, 1 or \(\infty\), as may be seen by solving the equation
\[(\lambda + 1)^2 (\lambda - 2)^2 (2\lambda - 1)^2 = 4 (\lambda^2 - \lambda + 1)^3.\]

\NFolio{S4}{485}In the case where \(\lambda = 0\) or \(\infty\) we can, in the same manner as before, show that the complete primitive is a homographic transformation of the curve \(y = e^x\) by deducing the differential equation from the corresponding equation in pure reciprocants,
\[25A^2 + 8M^3 = 0,\]
whose complete primitive is (see Lecture XIII.) a linear transformation of \(y = e^x\).

When \(\lambda = 1\) the corresponding equation in pure reciprocants is
\[25A^2 - 64M^3 = 0,\]
whose complete primitive may be shown to be a linear transformation of \(y = x \log x\). The reason why these two distinct equations in pure reciprocants lead to the same equation in principiants is that the two curves \(y = e^x\) and \(y = x \log x\) are \emph{homographically} equivalent but not \emph{linearly} transformable into one another. For we may write the equation \(y = x \log x\) in the form \(x = e^{\frac{y}{x}}\), which is a homographic transformation of \(y = e^x\).

Besides the special case just considered, in which the complete primitive of the equation in Principiants is \(\frac{Y}{Z} = e^{\frac{X}{Z}}\), we may notice that in which the parameter \(\lambda\) is either \(-1\), 2, or \(\frac{1}{2}\), the differential equation reducing to \(A = 0\) simply, and its complete primitive \(Y = X^\lambda Z^{1-\lambda}\) being the equation to a conic, as it should be. The case where \(\lambda^2 - \lambda + 1 = 0\) and the differential equation reduces to \(AC - B^2 = 0\) has been considered already. There remains the case in which \(\lambda = 3\), when the complete primitive becomes \(YZ^2 = X^3\) (the equation of the general cuspidal cubic) and the differential equation assumes the simple form
\[\left(\frac{AC - B^2}{3}\right)^3 = \left(\frac{A}{2}\right)^8,\]
which is therefore the differential equation of cuspidal cubics.

We shall hereafter show that in this case the Principiant
\[2^8 (AC - B^2)^3 - 3^3A^8,\]
which is apparently of the 24th degree, loses a factor \(a^4\) and so sinks to the 20th degree. It is, however, generally difficult to determine the power of \(a\) contained as a factor in a Principiant given in terms of the large letters.

The results obtained in the present Lecture agree with those of M. Halphen contained in his \emph{Thèse sur les Invariants différentiels} (Paris, Gauthier-Villars, 1878), which contains a complete investigation of the properties of the Principiant \(AC - B^2\), which he calls \(\Delta\). But our point of \NFolio{S4}{486}view is different from his. He obtains \(\Delta\) in the form of a determinant from geometrical considerations. With him \(\Delta = 0\) is the differential equation which expresses the condition that, at a point \(x\), \(y\) on any curve, a nodal cubic shall exist, having its node at \(x\), \(y\), and such that \emph{one of its branches} shall have 8-point contact with the curve at that point. With us \(AC - B^2\) is the simplest example, after the Mongian \(A\), of an invariant in the capital letters \(A\), \(B\), \(C\), \(\ldots\).

\ShortRule
\Head{LECTURE XXXI.}
We may include \(\lambda\) among the arbitrary constants in the primitive equation \(Y = X^\lambda Z^{1-\lambda}\), which can also be written in the form
\[\lambda \log X - \log Y + (1 - \lambda) \log Z = 0,\]
or (\(X\), \(Y\), \(Z\) being general linear functions of \(x\), \(y\), 1) in the equivalent form
\[\lambda \log (y + \alpha x + \beta) - \log (y + \alpha'x + \beta') + (1 - \lambda) \log (y + \alpha''x + \beta'') = \text{const.},\]
which evidently contains 8 independent arbitrary constants.

One of these will be made to disappear by differentiation, and thus we shall obtain a differential equation of the first order, containing 7 arbitrary constants, identical (when the constants are rearranged) with
\[(y - xt)(lx + my) + t (l'x + m'y + n') + l''x + m''y + n'' = 0,\]
which is known as Jacobi's Equation.

For, by differentiating the primitive equation, we obtain
\[\begin{aligned} \lambda (t + \alpha)(y + \alpha x + \beta)^{-1} &- (t + \alpha')(y + \alpha'x + \beta')^{-1} \\ &+ (1 - \lambda)(t + \alpha'')(y + \alpha''x + \beta'')^{-1} = 0, \end{aligned}\]
which, when cleared of negative indices by multiplication, becomes
\[\begin{aligned} \lambda &(y + \alpha'x + \beta') \{(y + \alpha''x + \beta'')(t + \alpha) - (y + \alpha x + \beta)(t + \alpha'')\} \\ &+ (y + \alpha x + \beta) \{(y + \alpha'x + \beta')(t + \alpha'') - (y + \alpha''x + \beta'')(t + \alpha')\} = 0. \end{aligned}\]

Writing this equation in the equivalent form
\[\begin{aligned} \lambda &(y + \alpha'x + \beta') \{(\alpha - \alpha'')(y - xt) + (\beta'' - \beta) t + (\alpha\beta'' - \alpha''\beta)\} \\ &+ (y + \alpha x + \beta) \{(\alpha'' - \alpha')(y - xt) + (\beta' - \beta'') t + (\alpha''\beta' - \alpha'\beta'')\} = 0, \end{aligned}\]
it is easily seen to be identical with Jacobi's equation given above.

The seven arbitrary constants which occur in Jacobi's equation are the mutual ratios of the eight coefficients \(l\), \(m\), \(l'\), \(m'\), \(n'\), \(l''\), \(m''\), \(n''\), any one of which may have an arbitrarily chosen value assigned to it.

Taking \(m = -1\), the equation may be written in the form
\[Pt + lxy - y^2 + l''x + m''y + n'' = 0,\]
where
\[P = l'x + m'y + n' - lx^2 + xy.\]

\NFolio{S4}{487}In order to eliminate \(n''\) and \(l''\), we differentiate the above equation twice. The first differentiation gives
\[2aP + t (P' + lx - 2y + m'') + ly + l'' = 0,\]
where \(P' = \frac{dP}{dx} = l' + m't - 2lx + y + xt\), and the second differentiation gives
\[6bP + 2a (2P' + lx - 2y + m'') + t (P'' + 2l - 2t) = 0.\]

Now, \(P'' = \frac{dP'}{dx} = 2a (m' + x) + 2 (t - l)\); so that, on substituting this value, the above equation becomes
\[3bP + aQ = 0, \tag{1}\]
where
\[\begin{aligned} Q &= 2P' + lx - 2y + m'' + m't + xt \\ &= 2l' + 3m't - 3lx + 3xt + m''. \end{aligned}\]

Differentiating (1) we have
\[12cP + 3bP' + 3bQ + aQ' = 0,\]
where
\[Q' = 3 (t - l) + 6a (x + m') = 3R + 6aS, \text{ suppose.}\]

Thus we have
\[4cP + bP' + bQ + aR + 2a^2S = 0. \tag{2}\]

Differentiating this 4 times in succession, and at each step substituting for
\[P'', \quad Q', \quad R', \quad S',\]
their values
\[2R + 2aS, \quad 3R + 6aS, \quad 2a, \quad 1,\]
we obtain 4 more equations, from which, combined with the 2 previously obtained, we can eliminate
\[P, P', Q, R, S.\]

Thus, differentiating (2), we find
\[\begin{aligned} 20dP + 8cP' + b (2R + 2aS) &+ 4cQ + b (3R + 6aS) \\ &+ 3bR + 2a^2 + 12abS + 2a^2 = 0; \end{aligned}\]
that is,
\[5dP + 2cP' + cQ + 2bR + 5abS + a^2 = 0, \tag{3}\]
and continuing the same process,
\[6eP + 3dP' + dQ + 3cR + (6ac + 3b^2) S + 3ab = 0, \tag{4}\]
\[7fP + 4eP' + eQ + 4dR + (7ad + 7bc) S + (4ac + 2b^2) = 0, \tag{5}\]
\[8gP + 5fP' + fQ + 5eR + (8ae + 8bd + 4c^2) S + (5ad + 5bc) = 0. \tag{6}\]

The result of elimination is
\[\begin{vmatrix} 3b & 0 & a & 0 & 0 & 0 \\ 4c & b & b & a & 2a^2 & 0 \\ 5d & 2c & c & 2b & 5ab & a^2 \\ 6e & 3d & d & 3c & 6ac + 3b^2 & 3ab \\ 7f & 4e & e & 4d & 7ad + 7bc & 4ac + 2b^2 \\ 8g & 5f & f & 5e & 8ae + 8bd + 4c^2 & 5ad + 5bc \end{vmatrix} = 0,\]
where the determinant equated to zero is a Principiant.

\NFolio{S4}{488}In his \emph{Thèse sur les Invariants différentiels}, p. 42, M. Halphen states that this equation can be found by eliminating the constants from Jacobi's equation, but he does not set out the work. When in the above determinant twice the 3rd column is added to the second, it becomes exactly identical with the one given by Halphen, which he calls \(T\).

We proceed to express the above result in terms of the capital letters, using the method explained in Lecture XXIX., and observing that the determinant is of degree 8 and of weight 12; so that in this case \(i - w = 8 - 12 = -4\), showing that the final result has to be multiplied by \(a^{-4}\).

Substituting in the determinant for
\[\begin{array}{ccccccc} a & b & c & d & e & f & g \\ 1 & 0 & 0 & A & B & C & D + \frac{25}{8} A^2, \end{array}\]
it becomes
\[\begin{vmatrix} 0 & 0 & 1 & 0 & 0 & 0 \\ 0 & 0 & 0 & 1 & 2 & 0 \\ 5A & 0 & 0 & 0 & 0 & 1 \\ 6B & 3A & A & 0 & 0 & 0 \\ 7C & 4B & B & 4A & 7A & 0 \\ 8D + 25A^2 & 5C & C & 5B & 8B & 5A \end{vmatrix}.\]

Subtracting the last column multiplied by \(5A\) from the first, and the 4th column multiplied by 2 from the 5th, and then striking out rows and columns, we obtain
\[\begin{aligned} &\begin{vmatrix} 0 & 0 & 1 & 0 & 0 & 0 \\ 0 & 0 & 0 & 1 & 0 & 0 \\ 0 & 0 & 0 & 0 & 0 & 1 \\ 6B & 3A & A & 0 & 0 & 0 \\ 7C & 4B & B & 4A & - A & 0 \\ 8D & 5C & C & 5B & - 2B & 5A \end{vmatrix} \\ = &\begin{vmatrix} 0 & 0 & 1 & 0 & 0 \\ 0 & 0 & 0 & 0 & 1 \\ 6B & 3A & 0 & 0 & 0 \\ 7C & 4B & 4A & - A & 0 \\ 8D & 5C & 5B & - 2B & 5A \end{vmatrix} \\ = &\begin{vmatrix} 0 & 0 & 0 & 1 \\ 6B & 3A & 0 & 0 \\ 7C & 4B & - A & 0 \\ 8D & 5C & - 2B & 5A \end{vmatrix} = \begin{vmatrix} 6B & 3A & 0 \\ 7C & 4B & A \\ 8D & 5C & 2B \end{vmatrix} \\ = &24 (A^2D - 3ABC + 2B^3). \end{aligned}\]

\NFolio{S4}{489}If, using Halphen's notation, we call the principiant now under consideration \(T\), what we have proved is that
\[T = 24a^{-4} (A^2D - 3ABC + 2B^3),\]
and consequently that \(A^2D - 3ABC + 2B^3\) is divisible by \(a^4\).

The differential equation \(T = 0\) corresponds, as we have seen, to the complete primitive \(Y = X^\lambda Z^{1-\lambda}\), in which \(\lambda\) is counted as one of the arbitrary constants.

This result may be otherwise obtained. For we have shown in the preceding Lecture that the differential equation of the seventh order, from which all the arbitrary constants except \(\lambda\) have disappeared, has the form
\[(AC - B^2)^3 = \kappa A^8,\]
where \(\kappa\) depends solely on \(\lambda\).

Writing this equation in the form
\[(AC - B^2) A^{-\frac{8}{3}} = \text{const.},\]
and differentiating with respect to \(x\), we remove the remaining arbitrary constant, and thus obtain the differential equation of the 8th order free from all arbitrary constants, a result which, to a factor \emph{près}, must coincide with
\[T = 0.\]

We proceed to show how this differentiation may be performed without introducing any of the small letters. In the first place, it is clear that since
\[G = 4 (ac - b^2) \partial_b + 5 (ad - bc) \partial_c + 6 (ae - bd) \partial_d + \ldots\]
does not contain \(\partial_a\) and is linear in the other differential reciprocals \(\partial_b\), \(\partial_c\), \(\ldots\),
\[\begin{aligned} Ga^\theta\Phi (A, B, C, \ldots) &= a^\theta G\Phi (A, B, C, \ldots) \\ &= a^\theta \left(\frac{d\Phi}{dA} GA + \frac{d\Phi}{dB} GB + \frac{d\Phi}{dC} GC + \ldots\right). \end{aligned}\]

And since we have
\[\begin{aligned} GA &= 6B, \\ GB &= 7C + MA, \\ GC &= 8D + 2MB, \\ &\ldots \end{aligned}\]
it follows immediately that
\[\begin{aligned} Ga^\theta\Phi (A, B, C, \ldots) &= a^\theta (6B\partial_A + 7C\partial_B + 8D\partial_C + \ldots) \Phi \\ &+ a^\theta M (A\partial_B + 2B\partial_C + 3C\partial_D + \ldots) \Phi. \end{aligned}\]

This is true for any function of the capital letters, whatever its nature may be; but when \(\Phi\) is a principiant, it is also an invariant in the large letters; so that in this case we have
\[(A\partial_B + 2B\partial_C + 3C\partial_D + \ldots) \Phi = 0\]
and
\[Ga^\theta\Phi = a^\theta (6B\partial_A + 7C\partial_B + 8D\partial_C + \ldots) \Phi.\]

\NFolio{S4}{490}Now, the operation of \(G\) on a function of degree \(i\) and weight \(w\) is equivalent to that of \(a \frac{d}{dx} - (3i + w) b\), or to that of \(a \frac{d}{dx}\), when both \(i = 0\) and \(w = 0\) (which happens in the case of a plenarily absolute form). Hence, if we suppose \(\Phi\) to be a plenarily absolute principiant, \(G\Phi\) is also a principiant, though not a plenarily absolute one.

For \(a\) is a principiant, and \(\frac{d\Phi}{dx}\) is a principiant; therefore \(a \frac{d\Phi}{dx}\) or \(G\Phi\) is one also\Fn{See the concluding paragraph of Lecture XXV., where it was shown that \(P\), being a principiant (of degree \(i\) and weight \(w\)), \(a \frac{dP}{dx} - (3i + w) bP\) is a reciprocant, and \(a \frac{dP}{dx} - (3i + 2w) bP\) an invariant. This proves, what we omitted to mention there, that \(P\) being a \emph{zero-weight} principiant, \[GP = \left(a \frac{d}{dx} - 3ib\right) P \text{ is a principiant.}\] \NPar It may here be remarked that a principiant of degree \(i\) and of \emph{zero weight} is equal to the corresponding plenarily absolute principiant (which is a function of the large letters only) multiplied by the factor \(a^i\), on which the operator \(G\) does not act.}. Thus
\[6B\partial_A + 7C\partial_B + 8D\partial_C + \ldots,\]
acting on any plenarily absolute principiant, generates another principiant, but not a plenarily absolute one.

We now resume the consideration of the equation
\[(AC - B^2) A^{-\frac{8}{3}} = \text{const.}\]

Differentiating and multiplying by \(a\), we have
\[a \frac{d}{dx} \{(AC - B^2) A^{-\frac{8}{3}}\} = 0.\]

Hence, by what precedes,
\[(6B\partial_A + 7C\partial_B + 8D\partial_C) \{(AC - B^2) A^{-\frac{8}{3}}\} = 0;\]
or, using \(\Theta\) to denote the operator,
\[6B\partial_A + 7C\partial_B + 8D\partial_C + \ldots,\]
\[A^{-\frac{8}{3}} \Theta (AC - B^2) - \frac{8}{3} A^{-\frac{11}{3}} (AC - B^2) \Theta A = 0;\]
or, observing that \(\Theta A = 6B\),
\[A\Theta (AC - B^2) - 16B (AC - B^2) = 0.\]

This gives
\[A (6BC - 14BC + 8AD) - 16B (AC - B^2) = 0;\]
or finally
\[A^2D - 3ABC + 2B^3 = 0.\]

We may find a generator for principiants expressed in terms of the large letters similar to the expression for the reciprocant generator \(G\) in terms of \NFolio{S4}{491}the small letters. For let \(P\) be any principiant, of weight \(w\), which, when reduced to zero weight by division by \(A^{\frac{w}{3}}\), becomes \(PA^{-\frac{w}{3}}\); then
\[\Theta (PA^{-\frac{w}{3}})\]
is a principiant. But
\[\Theta (PA^{-\frac{w}{3}}) = A^{-\frac{w}{3} - 1} (A\Theta - 2wB) P,\]
where, remembering that \(A^{-\frac{w}{3} - 1}\) is a principiant, \((A\Theta - 2wB) P\) is one also.

Now, the weights of
\[A, B, C, D, \ldots\]
being
\[3, 4, 5, 6, \ldots,\]
we may write
\[w = 3A\partial_A + 4B\partial_B + 5C\partial_C + 6D\partial_D + \ldots,\]
and consequently
\[\begin{aligned} A\Theta - 2wB &= A (6B\partial_A + 7C\partial_B + 8D\partial_C + 9E\partial_D + \ldots) \\ &- 2B (3A\partial_A + 4B\partial_B + 5C\partial_C + 6D\partial_D + \ldots) \\ &= (7AC - 8B^2) \partial_B + (8AD - 10BC) \partial_C + (9AE - 12BD) \partial_D + \ldots, \end{aligned}\]
which is the generator in question.

As an easy example of its use, suppose it to operate on \(AC - B^2\); then
\[\begin{aligned} \{(7AC &- 8B^2) \partial_B + (8AD - 10BC) \partial_C\} (AC - B^2) \\ &= - 2B (7AC - 8B^2) + A (8AD - 10BC) \\ &= 8 (A^2D - 3ABC + 2B^3). \end{aligned}\]
The generator just obtained,
\[(7AC - 8B^2) \partial_B + (8AD - 10BC) \partial_C + (9AE - 12BD) \partial_D + \ldots,\]
is a linear combination of Cayley's two generators (given in Lecture IV.,), which, when we write \(A\), \(B\), \(C\), \(\ldots\) instead of the corresponding small letters, become
\[(AC - B^2) \partial_B + (AD - BC) \partial_C + (AE - BD) \partial_D + \ldots\]
and
\[(AC - 2B^2) \partial_B + (2AD - 4BC) \partial_C + (3AE - 6BD) \partial_D + \ldots.\]
Thus we shall obtain the principiant generator by adding the second of Cayley's generators to six times the first. Either of Cayley's generators acting on a principiant would of course give an invariant in the large letters (that is, a principiant), but the combination we have used has special relation to the theory of the generation of principiants by differentiation.

\NFolio{S4}{492}\Head{LECTURE XXXII.}
I will now pass on to the consideration of the Principiant which, when equated to zero, gives the Differential Equation to the most general Algebraic Curve of any order.

The Differential Equation to a Conic (see the reference given) was obtained by Monge in the first decade of this century. This was followed by the determination, in 1868, by Mr Samuel Roberts, of the Differential Equation to the general Cubic (see Vol. \textsc{x}. p. 47 of Mathematical Questions and Solutions from the \emph{Educational Times}). I do not consider that any substantial advance was made upon this by Mr Muir, in the \emph{Philosophical Magazine} for February, 1886, except that he sets out explicitly the quantities to be eliminated in obtaining the final result. These may, of course, be collected from the processes indicated by Mr Roberts, but are not set forth by him. In speaking of the history of this part of the subject, I pass over M. Halphen's process for obtaining the Differential Equation to a Conic. It is very ingenious, like everything that proceeds from his pen, but, being founded on the solution of a quadratic equation, does not admit of being extended to forms of a higher degree, and consequently, viewed in the light of subsequent experience, must be regarded as faulty in point of method.

Let the Differential Equation to a curve of any order, when written in its simplest form, containing no extraneous factor, be \(\chi = 0\). It is convenient to give \(\chi\) a single name; I call it the Criterion. The integral of the Criterion to a curve of order \(n\) must contain as many arbitrary constants as there are ratios between the coefficients of a curve of the \(n\)th order. The number of these ratios being \(\frac{n^2 + 3n + 2}{2} - 1\), the order of the Criterion ought to be \(\frac{n^2 + 3n}{2}\).

It must be independent of Perspective Projection, because projection does not affect the order of a curve. Hence it is a Principiant, and as such ought not (when \(y\) is regarded as the dependent and \(x\) as the independent variable) to contain either \(x\), \(y\) or \(\frac{dy}{dx}\) (see Lecture XXIV.).

Let \(U = 0\) be an algebraical equation of the \(n\)th order between \(x\), \(y\). I write symbolically
\[U = (p + qx + y)^n = u^n,\]
where the different powers and products of \(p\), \(q\), 1 which occur in the expansion \NFolio{S4}{493}of \(u^n\) are considered as representing the different coefficients in \(U\); so that, for example, if \(n = 3\) the coefficients of
\[y^3, 3y^2x, 3y^2, 3yx^2, 6yx, 3y, x^3, 3x^2, 3x, 1\]
are represented by
\[1, q, p, q^2, pq, p^2, q^3, pq^2, p^2q, p^3.\]
The number of terms in \(U\) is
\[1 + 2 + 3 + \ldots + (n + 1) = \frac{(n + 1)(n + 2)}{2}.\]
The number of these containing \(y\) is
\[1 + 2 + 3 + \ldots + n = \frac{n (n + 1)}{2}.\]

To obtain the Differential Equation we equate to zero the Differential Derivatives of \(U\) of all orders from \(n + 1\) to \(\frac{1}{2} (n^2 + 3n)\) inclusive, and from the \(\frac{1}{2} (n^2 + n)\) equations thus formed eliminate the \(\frac{1}{2} (n^2 + n)\) coefficients of the terms in \(U\) containing \(y\).

All the coefficients of pure powers of \(x\) will obviously disappear under differentiation; for no power of \(x\) higher than \(x^n\) occurs in \(U\), and no differential derivative of \(U\) of lower order than \(n + 1\) is taken.

We thus find a differential equation of the order \(\frac{1}{2} (n^2 + 3n)\), free from all the \(\frac{1}{2} (n^2 + 3n + 2)\) coefficients of \(U\). This equation might conceivably contain \(x\), \(y\) and \emph{all} the successive differential derivatives of \(y\) with respect to \(x\). But we know \emph{à priori} that it ought not to contain either \(x\), \(y\) or \(\frac{dy}{dx}\); and in fact we shall be able so to conduct the elimination that \(x\), \(y\) and \(\frac{dy}{dx}\) appear only in the quantities to be eliminated and not in the final result.

Treating \(u = p + qx + y\) as an ordinary algebraical quantity, we have, by Taylor's theorem,
\[\frac{1}{1 . 2 . 3 \ldots r} . \frac{d^ru^n}{dx^r} = \text{co. } h^r \text{ in } \left(u + u_1h + u_2 \frac{h^2}{1 . 2} + u_3 \frac{h^3}{1 . 2 . 3} + \ldots\right)^n,\]
where \(u_1\), \(u_2\), \(u_3\), \(\ldots\) are the successive differential derivatives of \(u\) with respect to \(x\). And this result will remain true when for \(u^n\) we write \(U\), meaning thereby that \(\frac{1}{1 . 2 . 3 \ldots r} . \frac{d^rU}{dx^r}\) will be the quantitative interpretation of the function of \(u\), \(u_1\), \(u_2\), \(\ldots\) which multiplies \(h^r\) in the expansion of
\[\left(u + u_1h + u_2 \frac{h^2}{1 . 2} + \ldots\right)^n,\]
subject to the condition that this function shall be \emph{linear} in the coefficients \NFolio{S4}{494}of \(U\). This condition can be fulfilled in only one way, so that there is no ambiguity in such interpretation. Hence the equations obtained by equating to zero the successive differential derivatives of \(U\) of all orders from \(n + 1\) to \(\frac{1}{2} (n^2 + 3n)\) inclusive may be written under the form
\[\text{co. } h^r \text{ in } \left(u + u_1h + u_2 \frac{h^2}{1 . 2} + u_3 \frac{h^3}{1 . 2 . 3} + \ldots\right)^n = 0,\]
where
\[r = n + 1, n + 2, n + 3, \ldots \frac{1}{2} (n^2 + 3n).\]
Now, using \(y_1\), \(y_2\), \(y_3\), \(\ldots\) to denote the successive differential derivatives of \(y\) with respect to \(x\), we have
\[u_1 = q + y_1, \quad u_2 = y_2, \quad u_3 = y_3, \ldots,\]
and, in general, \(u_i = y_i\) when \(i\) is any positive integer greater than 1. Thus
\[\text{co. } h^r \text{ in } \left(u + u_1h + y_2 \frac{h^2}{1 . 2} + y_3 \frac{h^3}{1 . 2 . 3} + \ldots\right)^n = 0;\]
or, employing the usual modified derivatives \(a\), \(b\), \(c\), \(\ldots\),
\[\text{co. } h^r \text{ in } (u + u_1h + ah^2 + bh^3 + ch^4 + \ldots)^n = 0.\]

Writing now
\[Q = ah^2 + bh^3 + ch^4 + \ldots,\]
and expanding \((u + u_1h + Q)^n\) in ascending powers of \(Q\), we have
\[\text{co. } h^r \text{ in } \left\{(u + u_1h)^n + n (u + u_1h)^{n-1} Q + \frac{n (n - 1)}{1 . 2} (u + u_1h)^{n-2} Q^2 + \ldots\right\} = 0,\]
where, remembering that \(r > n\), the value of co. \(h^r\) in \((u + u_1h)^n\) is zero; so that, omitting this term, we may write
\[\text{co. } h^r \text{ in } \left\{n (u + u_1h)^{n-1} Q + \frac{n (n - 1)}{1 . 2} (u + u_1h)^{n-2} Q^2 + \ldots + Q^n\right\} = 0.\]
The quantities to be eliminated will now be combinations of the various powers of \(u\), \(u_1\) and 1. Their number will be the same as that of the terms in \((u, u_1, 1)^{n-1}\), which is \(\frac{1}{2} (n^2 + n)\), the same number as that of the equations between which the elimination is to be performed.

We now use \((m . \mu)\) to denote the coefficient of \(h^m\) in \(Q^\mu\) (which, since
\[Q = ah^2 + bh^3 + ch^4 + \ldots,\]
will be independent of the combinations of \(u\) and \(u_1\) to be eliminated), and in writing out the \(\frac{1}{2} (n^2 + n)\) equations which result from making the coefficients of \(h^{n+1}\), \(h^{n+2}\), \(\ldots h^{\frac{n^2 + 3n}{2}}\) in
\[n (u + u_1h)^{n-1} Q + \frac{n (n - 1)}{1 . 2} (u + u_1h)^{n-2} Q^2 + \ldots + Q^n\] \NFolio{S4}{495}vanish, we arrange their terms according to ascending values of \(m\) and \(\mu\). Thus, making the coefficient of \(h^{n+1}\) vanish, we find
\[nu_1^{n-1} (2 . 1) + n (n - 1) u_1^{n-2}u (3 . 1) + \frac{n (n - 1)}{1 . 2} u_1^{n-2} (3 . 2) + \ldots + (n + 1 . n) = 0,\]
and similarly, making the coefficient of \(h^{n+2}\) vanish,
\[nu_1^{n-1} (3 . 1) + n (n - 1) u_1^{n-2}u (4 . 1) + \frac{n (n - 1)}{1 . 2} u_1^{n-2} (4 . 2) + \ldots + (n + 2 . n) = 0.\]
So in general the equation obtained by making the coefficient of \(h^{n+\kappa}\) vanish consists of a series of numerical multiples (which are independent of the value of \(\kappa\)) of \(u_1^{n-\theta}u^{\theta-\eta} (\theta + \kappa, \eta)\) where \(\eta\) has all values from 1 to \(\theta\) inclusive, and \(\theta\) all values from 1 to \(n\) inclusive. Hence, by elimination, we find
\[\begin{vmatrix} (2 . 1) & (3 . 1) & (3 . 2) & (4 . 1) & (4 . 2) & (4 . 3) & (5 . 1) & (5 . 2) & (5 . 3) & (5 . 4) & \ldots \\ (3 . 1) & (4 . 1) & (4 . 2) & (5 . 1) & (5 . 2) & (5 . 3) & (6 . 1) & (6 . 2) & (6 . 3) & (6 . 4) & \ldots \\ (4 . 1) & (5 . 1) & (5 . 2) & (6 . 1) & (6 . 2) & (6 . 3) & (7 . 1) & (7 . 2) & (7 . 3) & (7 . 4) & \ldots \\ (5 . 1) & (6 . 1) & (6 . 2) & (7 . 1) & (7 . 2) & (7 . 3) & (8 . 1) & (8 . 2) & (8 . 3) & (8 . 4) & \ldots \\ (6 . 1) & (7 . 1) & (7 . 2) & (8 . 1) & (8 . 2) & (8 . 3) & (9 . 1) & (9 . 2) & (9 . 3) & (9 . 4) & \ldots \\ (7 . 1) & (8 . 1) & (8 . 2) & (9 . 1) & (9 . 2) & (9 . 3) & (10 . 1) & (10 . 2) & (10 . 3) & (10 . 4) & \ldots \\ (8 . 1) & (9 . 1) & (9 . 2) & (10 . 1) & (10 . 2) & (10 . 3) & (11 . 1) & (11 . 2) & (11 . 3) & (11 . 4) & \ldots \\ (9 . 1) & (10 . 1) & (10 . 2) & (11 . 1) & (11 . 2) & (11 . 3) & (12 . 1) & (12 . 2) & (12 . 3) & (12 . 4) & \ldots \\ (10 . 1) & (11 . 1) & (11 . 2) & (12 . 1) & (12 . 2) & (12 . 3) & (13 . 1) & (13 . 2) & (13 . 3) & (13 . 4) & \ldots \\ (11 . 1) & (12 . 1) & (12 . 2) & (13 . 1) & (13 . 2) & (13 . 3) & (14 . 1) & (14 . 2) & (14 . 3) & (14 . 4) & \ldots \\ \hdotsfor{11} \end{vmatrix} = 0,\]
where the determinant on the left-hand side, consisting of \(\frac{1}{2} (n^2 + n)\) rows and columns, is the Criterion of the curve of the \(n\)th order.

Thus in the case of the Cubic Criterion, which we shall specially consider, we have \(n = 3\), and the elimination of \(3u_1^2\), \(6u_1u\), \(3u_1\), \(3u^2\), \(3u\) and 1 between the six equations
\[\begin{aligned} 3u_1^2 (2 . 1) + 6u_1u (3 . 1) + 3u_1 (3 . 2) + 3u^2 (4 . 1) + 3u (4 . 2) + (4 . 3) &= 0, \\ 3u_1^2 (3 . 1) + 6u_1u (4 . 1) + 3u_1 (4 . 2) + 3u^2 (5 . 1) + 3u (5 . 2) + (5 . 3) &= 0, \\ 3u_1^2 (4 . 1) + 6u_1u (5 . 1) + 3u_1 (5 . 2) + 3u^2 (6 . 1) + 3u (6 . 2) + (6 . 3) &= 0, \\ 3u_1^2 (5 . 1) + 6u_1u (6 . 1) + 3u_1 (6 . 2) + 3u^2 (7 . 1) + 3u (7 . 2) + (7 . 3) &= 0, \\ 3u_1^2 (6 . 1) + 6u_1u (7 . 1) + 3u_1 (7 . 2) + 3u^2 (8 . 1) + 3u (8 . 2) + (8 . 3) &= 0, \\ 3u_1^2 (7 . 1) + 6u_1u (8 . 1) + 3u_1 (8 . 2) + 3u^2 (9 . 1) + 3u (9 . 2) + (9 . 3) &= 0, \end{aligned}\]
gives the Cubic Criterion in the form of the determinant
\[\begin{vmatrix} (2 . 1) & (3 . 1) & (3 . 2) & (4 . 1) & (4 . 2) & (4 . 3) \\ (3 . 1) & (4 . 1) & (4 . 2) & (5 . 1) & (5 . 2) & (5 . 3) \\ (4 . 1) & (5 . 1) & (5 . 2) & (6 . 1) & (6 . 2) & (6 . 3) \\ (5 . 1) & (6 . 1) & (6 . 2) & (7 . 1) & (7 . 2) & (7 . 3) \\ (6 . 1) & (7 . 1) & (7 . 2) & (8 . 1) & (8 . 2) & (8 . 3) \\ (7 . 1) & (8 . 1) & (8 . 2) & (9 . 1) & (9 . 2) & (9 . 3) \end{vmatrix}.\] \NFolio{S4}{496}Remembering that
\[(m . \mu) = \text{co. } h^m \text{ in } (ah^2 + bh^3 + ch^4 + \ldots)^\mu,\]
it is easy to express the Criterion explicitly in terms of \(a\), \(b\), \(c\), \(\ldots\).

Thus, since
\[\begin{aligned} (ah^2 + bh^3 + ch^4 + \ldots)^2 = a^2h^4 &+ 2abh^5 + (2ac + b^2) h^6 + (2ad + 2bc) h^7 \\ &+ (2ae + 2bd + c^2) h^8 + (2af + 2be + 2cd) h^9 + \ldots \end{aligned}\]
and
\[\begin{aligned} (ah^2 + bh^3 + ch^4 + \ldots)^3 = a^3h^6 &+ 3a^2bh^7 + (3a^2c + 3ab^2) h^8 \\ &+ (3a^2d + 6abc + b^3) h^9 + \ldots, \end{aligned}\]
the Cubic Criterion may be written in the form
\[\begin{vmatrix} a & b & 0 & c & a^2 & 0 \\ b & c & a^2 & d & 2ab & 0 \\ c & d & 2ab & e & 2ac + b^2 & a^3 \\ d & e & 2ac + b^2 & f & 2ad + 2bc & 3a^2b \\ e & f & 2ad + 2bc & g & 2ae + 2bd + c^2 & 3a^2c + 3ab^2 \\ f & g & 2ae + 2bd + c^2 & h & 2af + 2be + 2cd & 3a^2d + 6abc + b^3 \end{vmatrix}\]
in which it was originally obtained by Mr Roberts.

M. Halphen has remarked that the minor of \(h\) in the Cubic Criterion is the Principiant which he calls \(\Delta\) (our \(AC - B^2\)) multiplied by \(a\) (see p. 50 of his \emph{Thèse}).

We proceed to determine the degree and weight of the Criterion of the curve of the \(n\)th order. These are the same as the degree and weight of its diagonal
\[(2 . 1)(4 . 1)(5 . 2)(7 . 1)(8 . 2)(9 . 3)(11 . 1)(12 . 2)(13 . 3)(14 . 4) \ldots,\]
which consists of \(\frac{1}{2} (n^2 + n)\) factors, separable into \(n\) groups,
\[(2 . 1), (4 . 1)(5 . 2), (7 . 1)(8 . 2)(9 . 3), (11 . 1)(12 . 2)(13 . 3)(14 . 4), \ldots\]
containing 1, 2, 3, 4, \(\ldots n\) factors respectively. Now,
\[\begin{aligned} (m . \mu) &= \text{co. } h^m \text{ in } (ah^2 + bh^3 + ch^4 + \ldots)^\mu \\ &= \text{co. } h^{m-2\mu} \text{ in } (a + bh + ch^2 + \ldots)^\mu, \end{aligned}\]
and consequently \((m . \mu)\) is of degree \(\mu\) and weight \(m - 2\mu\). Hence the degree of the Criterion (found by adding together the second numbers of the duads which occur in the diagonal) is
\[\begin{aligned} 1 + (1 &+ 2) + (1 + 2 + 3) + (1 + 2 + 3 + 4) + \ldots + (1 + 2 + 3 + \ldots + n) \\ &= 1 + 3 + 6 + 10 + \ldots + \frac{n^2 + n}{2} \\ &= \frac{n (n + 1)(n + 2)}{6}. \end{aligned}\]

\NFolio{S4}{497}To find the weight of the Criterion, we begin by arranging the factors of its diagonal according to their weight. This is done by writing each group of factors in reverse order, so that the diagonal is written thus:
\[(2 . 1)(5 . 2)(4 . 1)(9 . 3)(8 . 2)(7 . 1)(14 . 4)(13 . 3)(12 . 2)(11 . 1) \ldots.\]

The weights of the factors are now seen to be 0, 1, 2, 3, \(\ldots \frac{n^2 + n}{2} - 1\); there being \(\frac{1}{2} (n^2 + n)\) factors in the diagonal, one of them of zero weight. Hence the weight of the Criterion is
\[\begin{aligned} 1 + 2 &+ 3 + \ldots + \left(\frac{n^2 + n}{2} - 1\right) \\ &= \frac{\left(\frac{n^2 + n}{2} - 1\right) \frac{n^2 + n}{2}}{2} = \frac{(n - 1) n (n + 1)(n + 2)}{8}. \end{aligned}\]

If, in the above formulae, we make \(n = 2\), we shall find that the degree is 4 and the weight 3, whereas the Mongian \(a^2d - 3abc + 2b^3\) (which is the Criterion of the second order) is of degree 3 and weight 3.

To account for this discrepancy, observe that in this case
\[\begin{vmatrix} (2 . 1) & (3 . 1) & (3 . 2) \\ (3 . 1) & (4 . 1) & (4 . 2) \\ (4 . 1) & (5 . 1) & (5 . 2) \end{vmatrix} = \begin{vmatrix} a & b & 0 \\ b & c & a^2 \\ c & d & 2ab \end{vmatrix},\]
which is divisible by \(a\), the other factor being the Mongian, as may easily be verified. This is the only case in which the determinant expression for the Criterion contains an irrelevant factor.

To express the Cubic Criterion in terms of \(a\), \(A\), \(B\), \(C\), \(D\), \(E\), we first remark that its degree is \(\frac{3 . 4 . 5}{6} = 10\), and its weight \(\frac{2 . 3 . 4 . 5}{8} = 15\). Thus the Cubic Criterion is expressible as the product of \(a^{-5}\) \((\overset{\text{deg.}}{10} - \overset{\text{wt.}}{15} = -5)\) into a function of the capital letters, which we determine by the usual method of substituting for
\[\begin{array}{cccccccc} a, & b, & c, & d, & e, & f, & g, & h, \\ 1, & 0, & 0, & A, & B, & C, & D + \frac{25}{8} A^2, & E + \frac{15}{2} AB. \end{array}\]

When these substitutions are made, the Cubic Criterion becomes
\[\begin{vmatrix} 1 & 0 & 0 & 0 & 1 & 0 \\ 0 & 0 & 1 & A & 0 & 0 \\ 0 & A & 0 & B & 0 & 1 \\ A & B & 0 & C & 2A & 0 \\ B & C & 2A & D + \frac{25}{8} A^2 & 2B & 0 \\ C & D + \frac{25}{8} A^2 & 2B & E + \frac{15}{2} AB & 2C & 3A \end{vmatrix}.\] \NFolio{S4}{498}Subtracting the first column of this determinant from the fifth and reducing, we obtain
\[\begin{vmatrix} 0 & 1 & A & 0 & 0 \\ A & 0 & B & 0 & 1 \\ B & 0 & C & A & 0 \\ C & 2A & D + \frac{25}{8} A^2 & B & 0 \\ D + \frac{25}{8} A^2 & 2B & E + \frac{15}{2} AB & C & 3A \end{vmatrix}.\]
Again, subtracting the second column multiplied by \(A\) from the third and reducing, there results
\[- \begin{vmatrix} A & B & 0 & 1 \\ B & C & A & 0 \\ C & D + \frac{9}{8} A^2 & B & 0 \\ D + \frac{25}{8} A^2 & E + \frac{11}{2} AB & C & 3A \end{vmatrix},\]
which, after subtracting the first row multiplied by \(3A\) from the last and reducing, becomes
\[\begin{aligned} &\begin{vmatrix} B & C & A \\ C & D + \frac{9}{8} A^2 & B \\ D + \frac{1}{8} A^2 & E + \frac{5}{2} AB & C \end{vmatrix} \\ &= B \left(CD + \frac{9}{8} A^2C - BE - \frac{5}{2} AB^2\right) + C \left(BD + \frac{1}{8} A^2B - C^2\right) \\ &+ A \left(CE + \frac{5}{2} ABC - D^2 - \frac{5}{4} A^2D - \frac{9}{64} A^4\right) \\ &= (ACE - B^2E - AD^2 + 2BCD - C^3) - \frac{5}{4} A (A^2D - 3ABC + 2B^3) - \frac{9}{64} A^5. \end{aligned}\]
This expression, which is of degree-weight \(15 . 15\), instead of \(10 . 15\), must be divided by \(a^5\) to give the correct value of the Cubic Criterion.

\ShortRule
\NFolio{S4}{499}\Head{LECTURE XXXIII.}
In this Lecture it is proposed to investigate the differential equation of a cubic curve having a given absolute invariant \(\frac{S^3}{T^2}\).

Since the value of \(\frac{S^3}{T^2}\) is the same for any homographic transformation of the cubic as for the original curve, the differential equation in question must be of the form
\[\text{Plenarily absolute principiant} = \frac{S^3}{T^2}.\]
This equation is (as we see at once by differentiating it) the integral of another of the form
\[\text{Principiant} = 0,\]
which is satisfied, independently of the value of the absolute invariant, at all points on a perfectly general cubic.

Now, the differential equation of the general cubic is of the 9th order, and when expressed in terms of \(A\), \(B\), \(C\), \(\ldots\) contains no letter beyond \(E\). Hence the integral of this equation, which we are in search of, will be of the 8th order and will contain no capital letter beyond \(D\).

When no letters beyond \(D\) are involved, all plenarily absolute principiants are functions of the two fundamental, or protomorphic, ones,
\[\frac{AC - B^2}{A^{\frac{8}{3}}}, \quad \frac{A^2D - 3ABC + 2B^3}{A^4}.\]
Thus the differential equation of a cubic with a given absolute invariant is of the form
\[F \left(\frac{AC - B^2}{A^{\frac{8}{3}}}, \frac{A^2D - 3ABC + 2B^3}{A^4}\right) = \frac{S^3}{T^2}.\]

M. Halphen actually integrates the differential equation of the general cubic, which he shows (on p. 52 of his \emph{Thèse sur les Invariants Différentiels}) may be put under the form
\[\xi\zeta d\xi + \left\{\zeta - \frac{3}{8} (\xi + 3)(\xi + 27)\right\} d\zeta = 0,\]
where, in our notation,
\[\xi = \frac{24 (A^2D - 3ABC + 2B^3)}{A^4}, \quad \zeta = \frac{288 (AC - B^2)^3}{A^8}.\] \NFolio{S4}{500}The integral of this equation, which M. Halphen obtains partly from geometrical considerations, involves an arbitrary parameter depending on \(\frac{S^3}{T^2}\). His result is as follows:
\[R^2 = hQ^3,\]
where
\[\begin{aligned} 2^9R &= 2^9\zeta^3 + 2^6 . 3 [(\xi - 3^2)^2 + 2^4 . 3^4] \zeta^2 + 2^3 . 3 (\xi + 3^3)^3 (\xi - 3^2 . 5) \zeta + (\xi + 3^3)^6, \\ 2^6Q &= 2^6\zeta^2 + 2^4 (\xi + 3^3)(\xi - 3^2 . 5) \zeta + (\xi + 3^3)^4, \end{aligned}\]
and
\[T^2 - 64hS^3 = 0.\]
(Two misprints, which are here corrected, occur in the expression for \(R\) as given on p. 54 of the \emph{Thèse}.)

In this result the invariant \(S\) differs in sign from the invariant usually denoted by that letter. Thus the discriminant is \(T^2 - 64S^3\) instead of \(T^2 + 64S^3\).

When \(h = 1\) the discriminant vanishes and the differential equation becomes
\[R^2 - Q^3 = 0.\]
This is divisible by a numerical multiple of \(\zeta^3\); in fact,
\[R^2 = Q^3 + 2^3 . 3^5\zeta^3P,\]
where
\[2^6P \equiv (2^3\zeta + \xi^2 - 2 . 3^3\xi - 3^5)^2 + 2^6 . 3\xi^3 = 0\]
is the differential equation of a nodal cubic, previously obtained by Halphen.

It is from a knowledge of the fact that \(P = 0\) and another algebraic relation between \(\xi\) and \(\zeta\), which he finds by trial to be \(Q = 0\), constitute two particular integrals of the differential equation to the general cubic, that he arrives, not by any regular method but by repeated strokes of penetrative genius, at the general integral
\[R^2 = hQ^3.\]

In establishing the relation \(T^2 - 64hS^3 = 0\) he supposes that, by means of the equation to the cubic and its differentials as far as the 8th order inclusive, the coefficients of the cubic have been expressed in terms of the variables \(x\), \(y\) and the derivatives of \(y\) with respect to \(x\) up to the 8th order, and that the values thus obtained for the coefficients have been substituted in Aronhold's \(S\) and \(T\).

The abbreviations introduced by the use of our notation enable us to actually perform this calculation, which would otherwise be impracticable in consequence of the enormous amount of labour required; and we shall use this method to obtain the plenarily absolute principiant which, equated to \(\frac{S^3}{T^2}\), gives the differential equation to a cubic with a known absolute invariant.

\NFolio{S4}{501}Using the symbolic notation explained in Lecture XXXII., the equation of the cubic and its first eight differentials are
\[\begin{aligned} & u^3 = 0, \\ & u^2u_1 = 0, \\ & 2uu_1^2 + u^2u_2 = 0, \\ & 2u_1^3 + 6uu_1u_2 + u^2u_3 = 0, \\ & 3u_1^2(2.1) + 6u_1u(3.1) + 3u_1(3.2) + 3u^2(4.1) + 3u(4.2) + (4.3) = 0, \\ & 3u_1^2(3.1) + 6u_1u(4.1) + 3u_1(4.2) + 3u^2(5.1) + 3u(5.2) + (5.3) = 0, \\ & 3u_1^2(4.1) + 6u_1u(5.1) + 3u_1(5.2) + 3u^2(6.1) + 3u(6.2) + (6.3) = 0, \\ & 3u_1^2(5.1) + 6u_1u(6.1) + 3u_1(6.2) + 3u^2(7.1) + 3u(7.2) + (7.3) = 0, \\ & 3u_1^2(6.1) + 6u_1u(7.1) + 3u_1(7.2) + 3u^2(8.1) + 3u(8.2) + (8.3) = 0, \end{aligned}\]
where
\[u = p + qx + y, \quad u_1 = q + t, \quad u_2 = 2a, \quad u_3 = 6b;\]
as usual,
\[t = \frac{dy}{dx}, \quad a = \frac{1}{2} . \frac{d^2y}{dx^2}, \quad b = \frac{1}{6} . \frac{d^3y}{dx^3}, \ldots;\]
\((m.\mu)\) denotes the coefficient of \(h^m\) in \((ah^2 + bh^3 + ch^4 + \ldots)^{\mu}\); and if, as in Salmon's \emph{Higher Plane Curves} (2nd edit., p. 187), the equation of the cubic is taken to be
\[r + 3a_0x + 3a_1y + 3b_0x^2 + 6b_1xy + 3b_2y^2 + c_0x^3 + 3c_1x^2y + 3c_2xy^2 + c_3y^3 = 0,\]
then, in the above equations, the symbols
\[p^3; \quad p^2q, \quad p^2, \quad pq^2, \quad pq, \quad p, \quad q^3, \quad q^2, \quad q, \quad 1\]
stand for
\[r, \quad a_0, \quad a_1, \quad b_0, \quad b_1, \quad b_2, \quad c_0, \quad c_1, \quad c_2, \quad c_3.\]

These nine equations are sufficient to determine the values of the coefficients of the cubic which have to be substituted in \(\frac{S^3}{T^2}\) in order to obtain our differential equation, which will be, as we have seen, of the form
\[F\left(\frac{AC - B^2}{A^{\frac{8}{3}}}, \quad \frac{A^2D - 3ABC + 2B^3}{A^4}\right) = \frac{S^3}{T^2}.\]

Since this equation \emph{contains nothing which involves \(x\), \(y\), or \(t\),} these letters must have disappeared spontaneously in the process of forming it, and consequently we may, at any stage of the work, \emph{give \(x\), \(y\), and \(t\) any arbitrary values without thereby affecting the result.} Let, then,
\[x = 0, \quad y = 0, \quad t = 0, \text{ so that } u = p, \quad u_1 = q, \quad u_2 = 2a, \quad u_3 = 6b,\]
and the first four equations become
\[\begin{aligned} u^3 = p^3 = r &= 0, \\ u^2u_1 = p^2q = a_0 &= 0, \\ \frac{1}{2}(2uu_1^2 + u^2u_2) = pq^2 + p^2a = b_0 + a_1a &= 0, \\ \frac{1}{2}(2u_1^3 + 6uu_1u_2 + u^2u_3) = q^3 + 6pqa + 3p^2b = c_0 + 6b_1a + 3a_1b &= 0. \end{aligned}\]

\NFolio{S4}{502}Writing in the last five equations
\[\begin{aligned} u_1^2 = q^2 &= c_1, \\ u_1u = pq &= b_1, \\ u_1 = q &= c_2, \\ u^2 = p^2 &= a_1, \\ u = p &= b_2, \\ 1 &= c_3, \end{aligned}\]
we have
\[\begin{aligned} & 3c_1(2.1) + 6b_1(3.1) + 3c_2(3.2) + 3a_1(4.1) + 3b_2(4.2) + c_3(4.3) = 0, \\ & 3c_1(3.1) + 6b_1(4.1) + 3c_2(4.2) + 3a_1(5.1) + 3b_2(5.2) + c_3(5.3) = 0, \\ & 3c_1(4.1) + 6b_1(5.1) + 3c_2(5.2) + 3a_1(6.1) + 3b_2(6.2) + c_3(6.3) = 0, \\ & 3c_1(5.1) + 6b_1(6.1) + 3c_2(6.2) + 3a_1(7.1) + 3b_2(7.2) + c_3(7.3) = 0, \\ & 3c_1(6.1) + 6b_1(7.1) + 3c_2(7.2) + 3a_1(8.1) + 3b_2(8.2) + c_3(8.3) = 0\FnM{en426}. \end{aligned}\]\FnT{en426}{These equations are only set out for the sake of distinctness; when our abbreviations are introduced, only two terms survive in the first three, and only three terms in the last two of these five equations.}

Substituting in \(\frac{S^3}{T^2}\) for \(r\), \(a_0\), \(b_0\), \(c_0\) their values given by the equations
\[r = 0, \quad a_0 = 0, \quad b_0 + a_1a = 0, \quad c_0 + 6b_1a + 3a_1b = 0,\]
and for the mutual ratios of \(a_1\), \(b_1\), \(b_2\), \(c_1\), \(c_2\), \(c_3\) their values found by solving the last five equations, we obtain the differential equation required.

Referring to Salmon's \emph{Higher Plane Curves}, p. 188, we see that, when \(r = 0\),
\[\begin{aligned} S &= (c^2a^2) + (cb^2a) - (b^2)^2, \\ T &= 4(c^3a^3) - 3(c^2b^2a^2) - 12(b^2)(cb^2a) + 8(b^2)^3, \end{aligned}\]
where \((c^2a^2)\), \((cb^2a)\), \(\ldots\) are functions of \(a_0\), \(a_1\), \(b_0\), \(b_1\), \(b_2\), \(c_0\), \(c_1\), \(c_2\), \(c_3\), which, when \(a_0 = 0\), become
\[\begin{aligned} (c^2a^2) &= (c_0c_2 - c_1^2)a_1^2, \\ (cb^2a) &= (b_0^2c_3 - 3b_0b_1c_2 + b_0b_2c_1 + 2b_1^2c_1 - b_1b_2c_0)a_1, \\ (b^2) &= b_0b_2 - b_1^2, \\ (c^3a^3) &= (c_0^2c_3 - 3c_0c_1c_2 + 2c_1^3)a_1^3, \\ (c^2b^2a^2) &= (c_0^2b_2^2 - 4c_0c_1b_1b_2 - 2c_0c_2b_0b_2 - 4c_0c_2b_1^2 + 8c_0c_3b_0b_1 \\ & \quad + 8c_1^2b_1^2 + 4c_1^2b_0b_2 - 12c_1c_2b_0b_1 - 8c_1c_3b_0^2 + 9c_2^2b_0^2)a_1^2. \end{aligned}\]

We have now reached a point at which the work will be greatly facilitated by the introduction of the capital letters \(A\), \(B\), \(C\), \(D\). This is usually done by writing for
\[\begin{aligned} & a, \quad b, \quad c, \quad d, \quad e, \quad f, \quad g, \\ & 1, \quad 0, \quad 0, \quad A, \quad B, \quad C, \quad D + \frac{25}{8}A^2. \end{aligned}\] \NFolio{S4}{503}But in the present instance we may make a further simplification by writing
\[A = 1, \quad B = 0, \quad C = C_1, \quad D = D_1,\]
for the only effect of this will be to make the final result take the form
\[F(C_1, D_1) = \frac{S^3}{T^2}\]
instead of
\[F\left(\frac{AC - B^2}{A^{\frac{8}{3}}}, \quad \frac{A^2D - 3ABC + 2B^3}{A^4}\right) = \frac{S^3}{T^2}.\]
The form of the function will not be affected by writing in it \(A = 1\), \(B = 0\), and the letters \(A\), \(B\) can be restored at pleasure by making
\[C_1 = \frac{AC - B^2}{A^{\frac{8}{3}}}, \quad D_1 = \frac{A^2D - 3ABC + 2B^3}{A^4}.\]
Hence we may write for
\[\begin{aligned} & a, \quad b, \quad c, \quad d, \quad e, \quad f, \quad g, \\ & 1, \quad 0, \quad 0, \quad 1, \quad 0, \quad C_1, \quad D_1 + \frac{25}{8}. \end{aligned}\]

Instead of the coefficient of
\[h^m \text{ in } (ah^2 + bh^3 + ch^4 + \ldots)^{\mu},\]
\((m.\mu)\) will now signify
\[\text{co. } h^m \text{ in } \left\{h^2 + h^5 + C_1h^7 + \left(D_1 + \frac{25}{8}\right)h^8\right\}^{\mu}.\]
Thus we have
\[\begin{array}{lll} (2.1) = 1 & & \\ (3.1) = 0 & (3.2) = 0 & \\ (4.1) = 0 & (4.2) = 1 & (4.3) = 0, \\ (5.1) = 1 & (5.2) = 0 & (5.3) = 0, \\ (6.1) = 0 & (6.2) = 0 & (6.3) = 1, \\ (7.1) = C_1 & (7.2) = 2 & (7.3) = 0, \\ (8.1) = D_1 + \frac{25}{8} & (8.2) = 0 & (8.3) = 0. \end{array}\]
Hence the equations which give \(a_1\), \(b_1\), \(b_2\), \(c_1\), \(c_2\), \(c_3\) become
\[\begin{aligned} c_1 + b_2 &= 0, \\ c_2 + a_1 &= 0, \\ 6b_1 + c_3 &= 0, \\ c_1 + a_1C_1 + 2b_2 &= 0, \\ 2b_1C_1 + 2c_2 + a_1\left(D_1 + \frac{25}{8}\right) &= 0. \end{aligned}\]
From the first four of these, coupled with the equations
\[b_0 + a_1 = 0, \quad c_0 + 6b_1 = 0,\] \NFolio{S4}{504}obtained by making \(a = 1\) and \(b = 0\) in the original equations which give \(b_0\), \(c_0\), we find
\[\begin{aligned} c_0 &= c_3 = -6b_1, \\ c_1 &= -b_2 = -C_1^2, \\ c_2 &= b_0 = -a_1 = C_1, \end{aligned}\]
by assuming \(a_1 = -C_1\) (which we are at liberty to do since any one of the coefficients may be chosen arbitrarily).

The last equation then gives
\[b_1 = \frac{D_1}{2} + \frac{9}{16}.\]
Substituting these values in the previously given expressions for \((c^2a^2)\), \((cb^2a)\), \(\ldots\) we have
\[\begin{aligned} (c^2a^2) &= -(6b_1 + C_1^3)C_1^3, \\ (cb^2a) &= -(4b_1^2 - 9b_1 - C_1^3)C_1^3, \\ (b^2) &= C_1^3 - b_1^2, \\ (c^3a^3) &= (216b_1^3 + 18b_1C_1^3 + 2C_1^6)C_1^3, \\ (c^2b^2a^2) &= (312b_1^3 + 20b_1^2C_1^3 - 24b_1C_1^3 + 9C_1^3 + 4C_1^6)C_1^3. \end{aligned}\]
Hence
\[\begin{aligned} S &= (c^2a^2) + (cb^2a) - (b^2)^2 \\ &= -C_1^6 + 3b_1C_1^3 - 2b_1^2C_1^3 - b_1^4, \end{aligned}\]
and
\[\begin{aligned} T &= 4(c^3a^3) - 3(c^2b^2a^2) - 12(b^2)(cb^2a) + 8(b^2)^3 \\ &= -8C_1^9 - 3(8b_1^2 - 12b_1 + 9)C_1^6 - 12b_1^3(2b_1 - 3)C_1^3 - 8b_1^6. \end{aligned}\]

To express \(S\) and \(T\) in terms of \(A\), \(B\), \(C\), \(D\), we write
\[C_1 = \frac{AC - B^2}{A^{\frac{8}{3}}}, \quad b_1 = \frac{D_1}{2} + \frac{9}{16} = \frac{A^2D - 3ABC + 2B^3}{2A^4} + \frac{9}{16},\]
or, if we use Halphen's notation in which
\[\zeta = \frac{288(AC - B^2)^3}{A^8}, \quad \xi = \frac{24(A^2D - 3ABC + 2B^3)}{A^4},\]
we have
\[2^5 . 3^2C_1^3 = \zeta, \quad 2^4 . 3b_1 = \xi + 3^3,\]
and consequently,
\[\begin{gathered} 2^3 . 3(2b_1 - 3) = \xi - 3^2 . 5, \\ 2^5 . 3^2(8b_1^2 - 12b_1 + 9) = (2^4 . 3b_1 - 2^2 . 3^2)^2 + 2^4 . 3^4 = (\xi - 3^2)^2 + 2^4 . 3^4. \end{gathered}\]
Hence
\[\begin{aligned} -2^{16} . 3^4S &= 2^{16} . 3^4C_1^6 + 2^{16} . 3^4b_1(2b_1 - 3)C_1^3 + 2^{16} . 3^4b_1^4 \\ &= 2^6\zeta^2 + 2^4(\xi + 3^3)(\xi - 3^2 . 5)\zeta + (\xi + 3^3)^4, \\ -2^{21} . 3^6T &= 2^{24} . 3^6C_1^9 + 2^{21} . 3^7(8b_1^2 - 12b_1 + 9)C_1^6 \\ & \quad + 2^{23} . 3^7b_1^3(2b_1 - 3)C_1^3 + 2^{24} . 3^6b_1^6 \\ &= 2^9\zeta^3 + 2^6 . 3[(\xi - 3^2)^2 + 2^4 . 3^4]\zeta^2 \\ & \quad + 2^3 . 3(\xi + 3^3)^3(\xi - 3^2 . 5)\zeta + (\xi + 3^3)^6, \end{aligned}\] \NFolio{S4}{505}where the expressions on the right-hand side are \(2^6Q\) and \(2^9R\) in Halphen's notation. Thus
\[-2^{10} . 3^4S = Q, \quad -2^{12} . 3^6T = R;\]
so that
\[\frac{Q^3}{R^2} = -\frac{2^{30} . 3^{12}S^3}{2^{24} . 3^{12}T^2} = -\frac{64S^3}{T^2}.\]

This result agrees exactly with Halphen's, if we remember that his \(S\) is taken with a different sign from ours.

Since
\[b_1 = \frac{D_1}{2} + \frac{9}{16} = \frac{A^2D - 3ABC + 2B^3}{2A^4} + \frac{3^2}{2^4},\]
we may write
\[\Phi = 2^4A^4b_1 = 2^3(A^2D - 3ABC + 2B^3) + 3^2A^4,\]
and in like manner
\[\Psi = A^8C_1^3 = (AC - B^2)^3.\]
Now
\[2^8A^8(b_1^2 + C_1^3) = \Phi^2 + 2^8\Psi,\]
which is divisible by \(A^2\). Hence if
\[\Phi^2 + 2^8\Psi = A^2\Theta,\]
we have
\[\begin{aligned} \Theta &= 2^8A^6(b_1^2 + C_1^3) \\ &= 2^6(A^2D^2 - 6ABCD + 4AC^3 + 4B^3D - 3B^2C^2) \\ & \quad + 2^4 . 3^2A^2(A^2D - 3ABC + 2B^3) + 3^4A^6. \end{aligned}\]
The equations which give \(S\) and \(T\) in terms of \(b_1\) and \(C_1\) may be written
\[\begin{aligned} -S &= (b_1^2 + C_1^3)^2 - 3b_1C_1^3, \\ -T &= 2^3(b_1^2 + C_1^3)^3 - 2^2 . 3^2(b_1^2 + C_1^3)b_1C_1^3 + 3^3C_1^6, \end{aligned}\]
and consequently,
\[\begin{aligned} -2^{16}A^{12}S &= \Theta^2 - 2^{12} . 3\Phi\Psi, \\ -2^{21}A^{18}T &= \Theta^3 - 2^{11} . 3^2\Theta\Phi\Psi + 2^{21} . 3^3A^2\Psi^2, \end{aligned}\]
where \(\Theta\), \(\Phi\), \(\Psi\) are the rational integral principiants
\[\begin{aligned} \Theta &= 2^6(A^2D^2 - 6ABCD + 4AC^3 + 4B^3D - 3B^2C^2) \\ & \quad + 2^4 . 3^2A^2(A^2D - 3ABC + 2B^3) + 3^4A^6, \\ \Phi &= 2^3(A^2D - 3ABC + 2B^3) + 3^2A^4, \\ \Psi &= (AC - B^2)^3, \end{aligned}\]
which, as we have seen, are connected by the relation
\[\Phi^2 + 2^8\Psi = A^2\Theta.\]

The differential equation of cubics with a given absolute invariant is
\[\frac{(\Theta^2 - 2^{12} . 3\Phi\Psi)^3}{(\Theta^3 - 2^{11} . 3^2\Theta\Phi\Psi + 2^{21} . 3^3A^2\Psi^2)^2} = -\frac{2^6S^3}{T^2},\]
or, as it may also be written,
\[(\Theta^2 - 2^{12} . 3\Phi\Psi)^3T^2 + 2^6S^3(\Theta^3 - 2^{11} . 3^2\Theta\Phi\Psi + 2^{21} . 3^3A^2\Psi^2)^2 = 0.\] \NFolio{S4}{506}For a nodal cubic, the discriminant \(T^2 + 2^6S^3\) vanishes. Hence the differential equation of a nodal cubic is
\[(\Theta^3 - 2^{11} . 3^2\Theta\Phi\Psi + 2^{21} . 3^3A^2\Psi^2)^2 - (\Theta^2 - 2^{12} . 3\Phi\Psi)^3 = 0.\]
When expanded, and divided by \(2^{22} . 3^3\Psi^2\), this reduces to
\[A^2\Theta^3 - \Theta^2\Phi^2 - 2^{11} . 3^2A^2\Theta\Phi\Psi + 2^{14}\Phi^3\Psi + 2^{20} . 3^3A^4\Psi^2 = 0,\]
which (since \(A^2\Theta - \Phi^2 = 2^8\Psi\)) divides out by \(2^8\Psi\), giving
\[\Theta^2 - 2^3 . 3^2A^2\Theta\Phi + 2^6\Phi^3 + 2^{12} . 3^3A^4\Psi = 0,\]
or, what is the same thing,
\[\Theta^2 - 2^3 . 3^2A^2\Theta\Phi + 2^6\Phi^3 + 2^4 . 3^3A^4(A^2\Theta - \Phi^2) = 0.\]
This may also be written in the form
\[(\Theta - 2^2 . 3^2A^2\Phi + 2^3 . 3^3A^6)^2 + 2^6(\Phi - 3^2A^4)^3 = 0,\]
or, replacing \(\Theta\) and \(\Phi\) by their values in terms of \(A\), \(B\), \(C\), \(D\),
\[\begin{aligned} & \{2^6(A^2D^2 - 6ABCD + 4AC^3 + 4B^3D + 3\Sic{375}B^2C^2) \\ & \quad - 2^4 . 3^2A^2(A^2D - 3ABC + 2B^3) - 3^3A^6\}^2 + 2^{15}(A^2D - 3ABC + 2B^3)^3 = 0. \end{aligned}\]
For a cubic whose invariant \(S\) vanishes, the differential equation is
\[\Theta^2 - 2^{12} . 3\Phi\Psi = 0,\]
and for a cubic whose invariant \(T\) vanishes,
\[\Theta^3 - 2^{11} . 3^2\Theta\Phi\Psi + 2^{21} . 3^3A^2\Psi^2 = 0.\]
For the cuspidal cubic, both \(S\) and \(T\) vanish, so that the algebraic equation of the cuspidal cubic is a particular solution of each of these equations. We can, however, replace the system
\[\Theta^2 - 2^{12} . 3\Phi\Psi = 0, \tag{1}\]
\[\Theta^3 - 2^{11} . 3^2\Theta\Phi\Psi + 2^{21} . 3^3A^2\Psi^2 = 0, \tag{2}\]
by another pair of equations, for one of which the cuspidal cubic is a particular solution, and for the other the complete primitive.

Multiplying the first equation by \(\Theta\) and subtracting the second from it, we have, after dividing by \(2^{11} . 3\Psi\),
\[\Theta\Phi - 2^{10} . 3^2A^2\Psi = 0. \tag{3}\]
From (1) and (3) we obtain
\[\Theta^2\Phi^2 = 2^{12} . 3\Phi^3\Psi = 2^{20} . 3^4A^4\Psi^2.\]
Hence
\[\Phi^3 = 2^8 . 3^3A^4\Psi. \tag{4}\]
But
\[A^2\Theta = \Phi^2 + 2^8\Psi,\]
so that
\[A^2\Theta\Phi = \Phi^3 + 2^8\Phi\Psi.\]
Substituting in this the values of \(\Theta\Phi\) and \(\Phi^3\) found from (3) and (4) and dividing by \(\Psi\), we have
\[2^{10} . 3^2A^4 = 2^8 . 3^3A^4 + 2^8\Phi,\]
which gives
\[\Phi = 3^2A^4. \tag{5}\] \NFolio{S4}{507}Substituting this value of \(\Phi\) in (4) and rejecting the factor \(3^3A^4\), we obtain
\[3^3A^8 = 2^8\Psi;\]
that is
\[\left(\frac{A}{2}\right)^8 = \left(\frac{AC - B^2}{3}\right)^3.\]

In the course of the work we have only rejected powers of \(\Psi\) (that is of \(AC - B^2\)) and of \(A\), of which neither corresponds to the cuspidal cubic.

Since \(\Phi = 3^2A^4\), it follows that \(A^2D - 3ABC + 2B^3 = 0\). The equation to the cuspidal cubic above obtained is a particular solution of this, its complete primitive being (see Lecture XXXI.), \(Y = X^{\lambda}Z^{1-\lambda}\), where \(\lambda\) is an arbitrary constant.

\ShortRule
\Head{LECTURE XXXIV.}
The preceding 33 lectures contain the substance of the lectures on Reciprocants actually delivered, entire or in abstract, in the course of three terms, to a class at the University of Oxford.

A good deal of material remains over which the lecturer has lacked leisure or energy to throw into form, which he hopes to be able to recover and annex to what has gone before as supplemental matter in the convenient form of lectures numbered on from those which have already appeared.

The one that follows is entirely due to Mr Hammond, who has rendered invaluable aid in compiling, and in many cases bettering, the lectures previously published.

It constitutes probably the most difficult problem in elimination which has been effected up to the present time.

\Right{J. J. S.}
The problem in question is to obtain the differential equation corresponding to the complete primitive
\[(l'x + m'y + n') = (lx + my + n)^{\lambda}(l''x + m''y + n'')^{1-\lambda}\]
(say \(Y = X^{\lambda}Z^{1-\lambda}\)) by the process of eliminating all the arbitrary constants except \(\lambda\).

The eliminations to be performed become greatly simplified by aid of the following Lemma. If \(X\) be any linear function of \(x\) and \(y\), and \(M_a\) the absolute pure reciprocant corresponding to \(M\); then
\[X_3 - 4\Sic{376}M_aX_1 = 0,\]
where
\[\frac{dX}{dx} = a^{\frac{1}{3}}X_1, \quad \frac{dX_1}{dx} = a^{\frac{1}{3}}X_2, \quad \frac{dX_2}{dx} = a^{\frac{1}{3}}X_3.\]
For if we suppose
\[X = lx + my + n,\]
two successive differentiations give
\[a^{\frac{1}{3}}X_1 = l + mt\]
and
\[a^{\frac{2}{3}}X_2 + a^{-\frac{2}{3}}bX_1 = 2ma.\] \NFolio{S4}{508}Writing the second of these equations in the form
\[a^{-\frac{1}{3}}X_2 + a^{-\frac{5}{3}}bX_1 = 2m,\]
and differentiating again, we find
\[X_3 - a^{-\frac{4}{3}}bX_2 + a^{-\frac{4}{3}}bX_2 + (4ac - 5b^2)a^{-\frac{8}{3}}X_1 = 0,\]
or, since \(4M_a = (4ac - 5b^2)a^{-\frac{8}{3}}\),
\[X_3 + 4M_aX_1 = 0.\]

N.B.---Throughout the following work all letters with numerical suffixes are to be considered as derived from the corresponding unsuffixed letters in the same way as, in what precedes, \(X_1\), \(X_2\), and \(X_3\) are derived from \(X\); namely by successive differentiations, each of which is accompanied by a division by \(a^{\frac{1}{3}}\).

Writing the equation
\[Y = X^{\lambda}Z^{1-\lambda}\]
(in which \(X\), \(Y\), \(Z\) denote any three linear functions of \(x\), \(y\)) in the form
\[\log Y = \lambda\log X + (1 - \lambda)\log Z,\]
we obtain by differentiation and division by \(a^{\frac{1}{3}}\),
\[\frac{Y_1}{Y} = \lambda\frac{X_1}{X} + (1 - \lambda)\frac{Z_1}{Z}. \tag{1}\]
Let now
\[\begin{aligned} X_1 &= uX, \\ Y_1 &= vY, \\ Z_1 &= wZ, \end{aligned}\]
so that (1) takes the form
\[v = \lambda u + (1 - \lambda)w,\]
and consequently
\[\begin{aligned} v_1 &= \lambda u_1 + (1 - \lambda)w_1, \\ v_2 &= \lambda u_2 + (1 - \lambda)w_2. \end{aligned}\]

By means of the Lemma it can be shown that
\[u^3 + 3uu_1 + u_2 + 4M_au = 0, \tag{2}\]
\[v^3 + 3vv_1 + v_2 + 4M_av = 0, \tag{3}\]
\[w^3 + 3ww_1 + w_2 + 4M_aw = 0. \tag{4}\]
For, since
\[X_1 = Xu,\]
we have
\[X_2 = X_1u + Xu_1 = X(u^2 + u_1)\]
and
\[X_3 = X_2u + 2X_1u_1 + Xu_2 = X(u^3 + 3uu_1 + u_2).\]
Substituting these values for \(X_1\) and \(X_3\) in
\[X_3 + 4M_aX_1 = 0,\]
we obtain
\[u^3 + 3uu_1 + u_2 + 4M_au = 0,\] \NFolio{S4}{509}which proves equation (2). The equations (3) and (4) connecting \(v\), \(v_1\), \(v_2\) and \(w\), \(w_1\), \(w_2\) are similarly established. We now write
\[\left.\begin{aligned} u + v + w &= 3\omega \\ u - w &= 3z \end{aligned}\right\}.\]
These, combined with
\[v = \lambda u + (1 - \lambda)w,\]
give
\[\left.\begin{aligned} u &= \omega - (\lambda - 2)z \\ v &= \omega - (1 - 2\lambda)z \\ w &= \omega - (\lambda + 1)z \end{aligned}\right\},\]
which, when operated on by \(a^{-\frac{1}{3}}\frac{d}{dx}\) twice in succession, yield
\[\left.\begin{aligned} u_1 &= \omega_1 - (\lambda - 2)z_1 \\ v_1 &= \omega_1 - (1 - 2\lambda)z_1 \\ w_1 &= \omega_1 - (\lambda + 1)z_1 \end{aligned}\right\}, \quad \left.\begin{aligned} u_2 &= \omega_2 - (\lambda - 2)z_2 \\ v_2 &= \omega_2 - (1 - 2\lambda)z_2 \\ w_2 &= \omega_2 - (\lambda + 1)z_2 \end{aligned}\right\}.\]
When expressed in terms of \(\omega\), \(\omega_1\), \(\omega_2\) and \(z\), \(z_1\), \(z_2\), equations (2), (3), and (4) become transformed into
\[P - (\lambda - 2)Q + (\lambda - 2)^2R - (\lambda - 2)^3z^3 = 0, \tag{5}\]
\[P - (1 - 2\lambda)Q + (1 - 2\lambda)^2R - (1 - 2\lambda)^3z^3 = 0, \tag{6}\]
\[P - (\lambda + 1)Q + (\lambda + 1)^2R - (\lambda + 1)^3z^3 = 0, \tag{7}\]
where, for the sake of brevity, we write
\[\begin{aligned} \omega^3 + 3\omega\omega_1 + \omega_2 + 4M_a\omega &= P, \\ 3\omega^2z + 3\omega z_1 + 3\omega_1z + z_2 + 4M_az &= Q, \\ 3\omega z^2 + 3zz_1 &= R. \end{aligned}\]

In order to simplify (5), (6), and (7), we multiply the first of them by \(\lambda\), the second by \(-1\), and the third by \(1 - \lambda\), and take their sum, which is obviously independent of \(P\), and from which it is easily seen that the terms containing \(Q\) and \(z^3\) will also disappear. For
\[\lambda(\lambda - 2) - (1 - 2\lambda) + (1 - \lambda)(\lambda + 1) = 0,\]
and
\[\lambda(\lambda - 2)^3 - (1 - 2\lambda)^3 + (1 - \lambda)(\lambda + 1)^3 = 0.\]
We are thus left with
\[\{\lambda(\lambda - 2)^2 - (1 - 2\lambda)^2 + (1 - \lambda)(\lambda + 1)^2\}R = 0,\]
which, on restoring the value of \(R\) and reducing, becomes
\[\lambda(\lambda - 1)z(\omega z + z_1) = 0.\]
Now the values of \(u\), \(v\), \(w\), which are equal to \(\frac{X_1}{X}\), \(\frac{Y_1}{Y}\), \(\frac{Z_1}{Z}\) respectively, being distinct from each other, \(z\) cannot vanish; for \(z = 0\) would imply \(u = v = w\). Hence, considering \(\lambda\) to have any finite numerical value except 1 or 0, we may write
\[\omega z + z_1 = 0\] \NFolio{S4}{510}in equations (5), (6), (7), which will then become
\[P - (\lambda - 2)(3\omega_1z + z_2 + 4M_az) - (\lambda - 2)^3z^3 = 0, \tag{8}\]
\[P - (1 - 2\lambda)(3\omega_1z + z_2 + 4M_az) - (1 - 2\lambda)^3z^3 = 0, \tag{9}\]
\[P - (\lambda + 1)(3\omega_1z + z_2 + 4M_az) - (\lambda + 1)^3z^3 = 0. \tag{10}\]
Adding these together, we find
\[\begin{aligned} 3P &= \{(\lambda - 2)^3 + (1 - 2\lambda)^3 + (\lambda + 1)^3\}z^3 \\ &= 3(\lambda - 2)(1 - 2\lambda)(\lambda + 1)z^3. \end{aligned}\]
Restoring the value of \(P\), and writing for shortness
\[(\lambda - 2)(\lambda + 1)(2\lambda - 1) = p,\]
there results
\[\omega^3 + 3\omega\omega_1 + \omega_2 + 4M_a\omega + pz^3 = 0.\]
From any pair of the equations (8), (9), (10) we obtain by subtraction
\[3\omega_1z + z_2 + 4M_az + 3(\lambda^2 - \lambda + 1)z^3 = 0.\]
Thus, for example, subtracting (10) from (8), we have
\[3(3\omega_1z + z_2 + 4M_az) = \{(\lambda - 2)^3 - (\lambda + 1)^3\}z^3 = -9(\lambda^2 - \lambda + 1)z^3.\]

Collecting our results, we see that equations (5), (6), (7) may be replaced by
\[\omega^3 + 3\omega\omega_1 + \omega_2 + 4M_a\omega + pz^3 = 0, \tag{11}\]
\[3\omega_1z + z_2 + 4M_az + 3qz^3 = 0, \tag{12}\]
\[\omega z + z_1 = 0, \tag{13}\]
where
\[p = (\lambda - 2)(\lambda + 1)(2\lambda - 1),\]
and
\[q = \lambda^2 - \lambda + 1.\]

Differentiating (13), we obtain
\[\omega_1z + \omega z_1 + z_2 = 0.\]
Subtracting this from (12) and adding (13) multiplied by \(\omega\), the result divides by \(z\), and we find
\[\omega^2 + 2\omega_1 + 4M_a + 3qz^2 = 0, \tag{14}\]
which, when multiplied by \(\omega\) and subtracted from (11), reduces it to
\[\omega\omega_1 + \omega_2 + pz^3 - 3qz^2\omega = 0. \tag{15}\]
Now it has been shown in Lecture XXX. that
\[\begin{aligned} a^{-\frac{1}{3}}\frac{d}{dx}M_a &= 5A_a, \\ a^{-\frac{1}{3}}\frac{d}{dx}A_a &= 6B_a, \\ a^{-\frac{1}{3}}\frac{d}{dx}B_a &= 7C_a + M_aA_a, \end{aligned}\]
whence it follows that (14) gives on differentiation
\[\omega\omega_1 + \omega_2 + 10A_a + 3qzz_1 = 0.\] \NFolio{S4}{511}Combining this with (15) we have
\[10A_a = pz^3 - 3qz(\omega z + z_1),\]
or, finally, since \(\omega z + z_1 = 0\),
\[10A_a = pz^3.\]
Differentiating this, we have
\[20B_a = pz^2z_1 = -pz^3\omega;\]
that is
\[2B_a + A_a\omega = 0, \tag{16}\]
whence, by differentiation,
\[14C_a + 2M_aA_a + 6B_a\omega + A_a\omega_1 = 0.\]
Subtracting (14) multiplied by \(A_a\) from the double of this, we have
\[28C_a - A_a\omega^2 + 12B_a\omega - 3qz^2A_a = 0.\]
Substituting in this for \(\omega\) its value \(-\frac{2B_a}{A_a}\), found from (16), there results
\[28(A_aC_a - B_a^2) = 3qz^2A_a^2.\]
But it has been shown that
\[10A_a = pz^3.\]
Hence the elimination of \(z\) gives
\[28^3p^2(A_aC_a - B_a^2)^3 = 3^3q^3p^2z^6A_a^6 = 10^23^3q^3A_a^8.\]

Or restoring for \(p\) and \(q\) their values in terms of \(\lambda\), and replacing the absolute reciprocants \(A_a\), \(B_a\), \(C_a\) by the non-absolute ones \(A\), \(B\), \(C\) (which is effected by merely multiplying throughout by a power of \(a\)), we have
\[2^4 . 7^3(\lambda - 2)^2(\lambda + 1)^2(2\lambda - 1)^2(AC - B^2)^3 = 3^3 . 5^2(\lambda^2 - \lambda + 1)^3A^8. \tag{17}\]
For other methods of obtaining this differential equation see Halphen's \emph{Thèse sur les Invariants Différentiels}, p. 30, and Lecture XXX. of the present course. It corresponds \emph{in general} (that is unless \(\lambda = 0\), \(1\), \(\infty\)) to the complete primitive
\[Y = X^{\lambda}Z^{1-\lambda}.\]
When \(\lambda = 0\), \(1\), \(\infty\), the differential equation (17) becomes
\[28^3(AC - B^2)^3 = 3^3 . 5^2A^8, \tag{18}\]
which corresponds to the complete primitive
\[Y = Xe^{\frac{Z}{X}}. \tag{19}\]
This case has been discussed in the \emph{Thèse} and in Lecture XXX..

We may obtain (18) from (19) by a method of elimination similar to that employed in deducing (17) from its complete primitive. Thus the first differential of (19) may be written
\[\frac{Y_1}{Y} = \frac{X_1}{X} + \frac{Z_1X - ZX_1}{X^2},\]
which becomes
\[v = u + 3z\]
when we assume
\[X_1 = Xu, \quad Y_1 = Yv, \quad Z_1 = Zu + 3Xz.\]

\NFolio{S4}{512}By means of the Lemma we obtain
\[u^3 + 3uu_1 + u_2 + 4M_au = 0, \tag{20}\]
\[v^3 + 3vv_1 + v_2 + 4M_av = 0, \tag{21}\]
\[3u^2z + 3u_1z + 3uz_1 + z_2 + 4M_az = 0. \tag{22}\]
The first two of these are identical with (2) and (3) previously given; the third is found as follows. Since
\[\begin{aligned} Z_1 &= Zu + 3Xz, \\ Z_2 &= Z_1u + Zu_1 + 3X_1z + 3Xz_1 \\ &= Z(u^2 + u_1) + 3X(2uz + z_1). \end{aligned}\]
Hence
\[\begin{aligned} Z_3 &= Z_1(u^2 + u_1) + Z(2uu_1 + u_2) + 3X_1(2uz + z_1) + 3X(2u_1z + 2uz_1 + z_2) \\ &= Z(u^3 + 3uu_1 + u_2) + 3X(3u^2z + 3u_1z + 3uz_1 + z_2). \end{aligned}\]
Thus we have
\[Z_3 + 4M_aZ_1 = Z(u^3 + 3uu_1 + u_2 + 4M_au) + 3X(3u^2z + 3u_1z + 3uz_1 + z_2 + 4M_az).\]
But \(Z_3 + 4M_aZ_1 = 0\), and \(u^3 + 3uu_1 + u_2 + 4M_au = 0\), which shows that
\[3u^2z + 3u_1z + 3uz_1 + z_2 + 4M_az = 0.\]

Equations (20), (21), and (22), of which we have just proved the last, are merely convenient expressions of the fact that \(X\), \(Y\), \(Z\) are linear functions of \(x\), \(y\). We combine them with the first, second, and third differentials of the primitive equation (19) by writing
\[\left.\begin{aligned} v &= u + 3z \\ v_1 &= u_1 + 3z_1 \\ v_2 &= u_2 + 3z_2 \end{aligned}\right\}.\]
When this is done (21) becomes
\[\begin{aligned} & (u^3 + 3uu_1 + u_2 + 4M_au) + 3(3u^2z + 3uz_1 + 3u_1z + z_2 + 4M_az) \\ & \quad + 27z(uz + z^2 + z_1) = 0, \end{aligned}\]
which, in consequence of the identities (20) and (22), reduces to
\[(u + z)z + z_1 = 0.\]
Let now \(u = \omega - z\) (so that \(\omega z + z_1 = 0\)). Substituting in (20) and (22) we find
\[\omega^3 + 3\omega\omega_1 + \omega_2 + 4M_a\omega - 3(\omega - z)(\omega z + z_1) - z^3 - 3\omega_1z - z_2 - 4M_az = 0,\]
and
\[(3\omega - 6z)(\omega z + z_1) + 3z^3 + 3\omega_1z + z_2 + 4M_az = 0\]
respectively. Adding both equations together, and remembering that
\[\omega z + z_1 = 0,\]
we obtain
\[\omega^3 + 3\omega\omega_1 + \omega_2 + 4M_a\omega + 2z^3 = 0, \tag{23}\]
\[3\omega_1z + z_2 + 4M_az + 3z^3 = 0, \tag{24}\]
which, combined with
\[\omega z + z_1 = 0, \tag{25}\]
replace the system (20), (21), (22).

\NFolio{S4}{513}Comparing these equations with (11), (12), (13), we see that the two sets are identical if we make \(\lambda = 0\), when \(p\) becomes 2 and \(q = 1\). Hence, by performing exactly the same work as in the previous case, we shall find
\[5A_a = z^3 \quad \text{(instead of } 10A_a = pz^3)\]
and
\[28(A_aC_a - B_a^2) = 3z^2A_a^2 \quad \text{(instead of } 3qz^2A_a^2).\]

And, finally, eliminating \(z\) between this pair of equations, at the same time replacing the absolute reciprocants \(A_a\), \(B_a\), \(C_a\) by the corresponding non-absolute ones \(A\), \(B\), \(C\), we have
\[28^3(AC - B^2)^3 = 3^3 . 5^2A^8,\]
which is what (17) becomes when \(\lambda\) has any of the values 0, 1, or \(\infty\).

\UnitStart{43}{PAPER 43}{43. On the Irreducible Pure Reciprocants of the Fourth Order}
\NFolio{S4}{514}\PaperTitle{On the Irreducible Pure Reciprocants of the Fourth Order}
\SourceLine{\emph{Comptes Rendus}, \textsc{cii}. (1886), pp. 152, 153.}
In a previous Note, we set out to give the system of irreducible reciprocants in the letters \(a\), \(b\), \(c\), \(d\), \(e\).

Unfortunately an error in calculation slipped into the determination of the form numbered (5), and consequently form (6), which by our method of calculation depends in part on form (5), is wrong as well. The error is serious, for as a result the latter form contains a term involving \(b^3d\) that should not be there. This would prevent a further linear combination of this form with the square of form (4), which gives rise to a new irreducible form.

In form (5) as given, for \(1585ab^2c^2\) read \(1485ab^2c^2\), and for \(-18000b^4c\) read \(-3600b^4c\). Corrected in this way, the form, after division by 9, becomes
\[45a^3d^2 - 450a^2bcd + 192a^2c^3 + 165ab^2c^2 + 400ab^3d - 400b^4c,\]
and by combining it linearly with the product of (2) and (4) and dividing by \(a\), we get for form (6)
\[240a^2ce - 400ab^2e - 315a^2d^2 + 1470abcd - 1008ac^3 - 35b^2c^2.\]

Without doing any arithmetic, we could have foreseen that the argument \(b^3d\) should not appear in it. For the term containing \(b^2\delta_d\) in \(V\), acting on \(b^3d\), gives \(b^5\), and obviously no other part of \(V\), acting on any term of the form beginning with \(a^2ce\), can give that same argument.

By combining the product of this form and the form \(ac - b^2\) linearly with the square of (4), and dividing by \(a\), we get a new irreducible form (7). It was Mr. Hammond who called my attention to my error in calculation and who computed this new form himself, checking it by means of the partial differential equation. We can therefore accept with full confidence as (7) the form
\[\begin{aligned} & 25a^3e^2 - 350a^2bde - 4970a^2c^2e + 17150ab^2ce + 6615a^2cd^2 \\ & \quad - 9800ab^2d^2 - 31360abc^2d + 21217ac^4 - 14000b^4e \\ & \quad + 49000b^3cd - 34055b^2c^3. \end{aligned}\]

With these conventions the complete system of \emph{Grundformen} for the system of letters \(a\), \(b\), \(c\), \(d\), \(e\) will consist of forms (1), (2), (3), (4), (6), (7).

\UnitStart{44}{PAPER 44}{44. On an Extension of the Theorem on the Number of Asyzygetic Invariants of a Given Type to a Class of Analogous Forms}
\NFolio{S4}{515}\PaperTitle{On an Extension of the Theorem on the Number of Asyzygetic Invariants of a Given Type to a Class of Analogous Forms}
\SourceLine{\emph{Comptes Rendus}, \textsc{cii}. (1886), pp. 1430--1435. Cf. p. 459, above.}
Here, as usual, we use the word \emph{invariant} for subinvariants and invariants (as they are ordinarily called) without distinction.

The type of an invariant comprises three elements, its weight, degree, and extent, which we shall ordinarily denote by \(w\), \(i\), \(j\). We use this set in parentheses \((w : i, j)\) to mean the number of ways of making up \(w\) with \(i\) of the numbers \(0,\penalty300  1,\penalty300  2,\penalty300  \ldots,\penalty300  j\), or, what comes to the same thing, with \(j\) of the numbers \(0,\penalty300  1,\penalty300  2,\penalty300  \ldots,\penalty300  i\).

It is sometimes useful to add to these three elements another that is a function of them, namely the \emph{excess}, which we take to be \(ij - 2w\).

When we consider an invariant as the source of a covariant, the excess coincides with the order of the latter in the variables.

The familiar theorem referred to in the title of this Note falls into two parts:

(1) There is no invariant whose type has negative excess;

(2) When the excess is positive, the number of asyzygetic invariants of type \(w : i, j\) is \((w : i, j) - (w - 1 : i, j)\), which we may denote by \(\Delta(w : i, j)\).

These results can obviously be extended to rational integral forms that are \emph{annihilated} by the operator
\[\lambda_1a_0\delta_{a_1} + \lambda_2a_1\delta_{a_2} + \ldots + \lambda_ja_{j-1}\delta_{a_j},\]
provided none of the \(\lambda\) is zero. For then, by replacing the \(a\) by suitable numerical multiples, we can bring the annihilator to the form \(a_0\delta_{a_1} + 2a_1\delta_{a_2} + \ldots + ja_{j-1}\delta_{a_j}\).

When all the \(\lambda\) in the operator are taken equal to unity, we may call the forms it annihilates \emph{binariants}.

\NFolio{S4}{516}Similarly, we can consider an annihilator
\[a_0\delta_{a_k} + a_1\delta_{a_{k+1}} + \ldots + a_{j-k}\delta_{a_j}\]
and call the forms it annihilates \emph{binariants of step \(k\)}\Fn{Brioschi's theorem shows that a binariant of step \(k\) is a function of
\[s_1, s_2, \ldots, s_{k-1}, s_{k+1}, \ldots, s_j, s_{\theta},\]
the last symbol being the sum of the \(\theta\)th powers of the roots of the equation \(a_0x^j + a_1x^{j-1} + \ldots + a_j = 0\).}; in particular, when \(k = 2\), we may call them \emph{transbinariants.} It is for transbinariants whose extent \(j\) is even that we are going to prove a theorem analogous to the one we stated for ordinary binariants.

If we consider binariants of step \(k\), here is how we might proceed to find all the forms of type \((w : i, j)\):

We take the most general form of this type, which will contain \((w : i, j)\) free constants. We act on it with the annihilator \(a_0\delta_{a_k} + \ldots\), which gives a form of type \((w - k : i, j)\) whose \((w - k : i, j)\) coefficients are linear functions of those of the original form, and we equate all these coefficients to zero. We might thus be led to believe that, provided the original form has more coefficients than the derivative, the difference between these two numbers must be the number of asyzygetic binariants of step \(k\). But all we can legitimately conclude in this case is that the latter number cannot be less than this difference, for the equations just mentioned are not necessarily independent. This precaution is by no means superfluous; a single example will suffice to show it. Let us take \(k = 2\) and look for the number of transbinariants of type \((6 : 2, 5)\).

We have
\[\begin{array}{llllll} (6 : 2, 5) = 3, & \text{for } 6 & \text{can be made up of} & 5 + 1, & 4 + 2, & 3 + 3, \\ (4 : 2, 5) = 3, & \text{for } 4 & \text{„} & 4 + 0, & 3 + 1, & 2 + 2. \end{array}\]

Therefore
\[(6 : 2, 5) - (4 : 2, 5) = 0.\]

Yet the number of transbinariants of the given type is not zero but 1, for obviously \(2bf - d^2\) is annihilated by the operator
\[a\delta_c + b\delta_d + c\delta_e + d\delta_f.\]

We see, then, that it is a very real theorem, and by no means an empty one, that says that when \(j\) is even, the number of transbinariants of type \((w : i, j)\) is exactly \((w : i, j) - (w - 2 : i, j)\) when this difference is not negative. We may add that this difference is negative only when the \emph{excess} of the type is negative, and that in that case (as we are going to prove) there are no binariants of this type.

If we have
\[\Theta = a_0\delta_{a_2} + a_1\delta_{a_3} + \ldots + a_{2\eta-2}\delta_{a_{2\eta}},\]
we can write
\[\Theta = \theta_1 + \theta_2,\]
\NFolio{S4}{517}putting
\[\begin{aligned} \theta_1 &= a_0\delta_{a_2} + a_2\delta_{a_4} + a_4\delta_{a_6} + \ldots + a_{2\eta-2}\delta_{a_{2\eta}}, \\ \theta_2 &= a_1\delta_{a_3} + a_3\delta_{a_5} + \ldots + a_{2\eta-3}\delta_{a_{2\eta-1}}. \end{aligned}\]
On setting
\[T = t_1 + t_2,\]
with
\[\begin{aligned} t_1 &= 1 . \eta a_2\delta_{a_0} + 2(\eta - 1)a_4\delta_{a_2} + 3(\eta - 2)a_6\delta_{a_4} + \ldots + \eta . 1 . a_{2\eta}\delta_{a_{2\eta-2}}, \\ t_2 &= 1(\eta - 1)a_3\delta_{a_1} + 2(\eta - 2)a_5\delta_{a_3} + \ldots + (\eta - 1)1 . a_{2\eta-1}\delta_{a_{2\eta-3}}, \end{aligned}\]
we find
\[\begin{aligned} \theta_1t_1 - t_1\theta_1 &= \eta a_0\delta_{a_0} + (\eta - 2)a_2\delta_{a_2} + \ldots - (\eta - 2)a_{2\eta-2}\delta_{a_{2\eta-2}} - \eta a_{2\eta}\delta_{a_{2\eta}}, \\ \theta_2t_2 - t_2\theta_2 &= (\eta - 1)a_1\delta_{a_1} + (\eta - 3)a_3\delta_{a_3} + \ldots - (\eta - 1)a_{2\eta-1}\delta_{a_{2\eta-1}}. \end{aligned}\]

Thus, if \(I\) is a homogeneous isobaric function in the letters \(a\) of type \(w; i, j\), we shall have
\[\begin{aligned} (\Theta T - T\Theta)I &= [\eta a_0\delta_{a_0} + (\eta - 1)a_1\delta_{a_1} + \ldots - (\eta - 1)a_{2\eta-1}\delta_{a_{2\eta-1}} - \eta a_{2\eta}\delta_{a_{2\eta}}]I \\ &= (i\eta - w)I = \frac{2\eta i - 2w}{2}I, \end{aligned}\]
for we note that neither \(\theta\) acts on either \(t\), and neither \(t\) on either \(\theta\).

The coefficient of \(I\), we notice, is half the \emph{excess} of the type \(w : i, 2\eta\).

It is well to observe that we cannot get a similar result when \(j\) is odd. That is, in this case we cannot find a form \(T\) such that the result of the operation \((\Theta T - T\Theta)\) on a homogeneous isobaric form is equivalent to the product of this form by any function of \(w; i, j\).

With the help of the formula above, and following the same course as we took for invariants in the \emph{Philosophical Magazine} (March 1878), we arrive at entirely similar results.

Calling \(\epsilon\) half the excess and supposing that \(I\) is a transbinariant, we find
\[\epsilon I = \Theta TI,\]
and more generally
\[\mu T^{q-1}I = \Theta T^qI,\]
where \(\mu = q(\epsilon - q + 1)\).

Now it is obvious that since \(T\) raises the weight of the form it acts on (by two units) without changing its degree or extent, and the weight of a homogeneous isobaric form cannot exceed the product of its degree and extent, if we take \(q\) large enough, we shall have
\[T^qI = 0,\]
and therefore certainly
\[\Theta T^qI = 0.\]

We shall therefore find in succession that \(T^{q-1}I = 0\), \(T^{q-2}I = 0\), \(\ldots\), \(TI = 0\), \(I = 0\), provided \(\mu\) does not become zero in the course of this deduction. This \NFolio{S4}{518}cannot happen when \(\epsilon\) is negative, for in that case the values of \(\mu\) will all remain negative.

This proves that a transbinariant whose type has negative excess cannot be anything but zero, that is, it has no actual existence. When the excess is nonnegative, if we denote by \(E(w : i, j)\) the number
\[(w : i, j) - (w - 2 : i, j)\]
and by \(D(w : i, j)\) the number of transbinariants of type \((w : i, j)\), we prove that \(D(w : i, j) = E(w : i, j)\) as follows.

Noticing that for negative \(w\), \(E(w : i, j) = 0\), we find at once that
\[\sum_{q=\infty}^{q=0} E(w - 2q : i, j) = (w : i, j),\]
and since each \(D\) is at least as great as the corresponding \(E\), we have
\[\sum_{q=\infty}^{q=0} D(w - 2q : i, j) \Egt(w : i, j).\]

Now, if \(ij - 2w\) is nonnegative and we call a transbinariant of type \((w : i, j)\) \(I_{w:i,j}\), it is easy to prove that \(\Theta^qT^qI_{w-2q:i,j}\) is equal to a nonzero numerical multiple of \(I_{w-2q:i,j}\) for all values of \(q\) that we need to consider.

Now, among the asyzygetic transbinariants of type \(w - 2q : i, j\), we can replace each one, so to speak, by its \emph{image} \(T^qI_{w-2q:i,j}\). The number of these images will be
\[\sum_{q=\infty}^{q=0} D(w - 2q : i, j).\]
Moreover, every image will be of the same type \((w : i, j)\).

It is easy to prove that there can be no linear relation between these images. For otherwise, by acting on the equation that connects them with a suitable power of \(\Theta\), we would come upon a linear equation between the asyzygetic transbinariants themselves. Therefore the number of images obviously cannot exceed \((w : i, j)\). Thus
\[\sum_{q=\infty}^{q=0} D(w - 2q; i, j)\]
is neither greater nor less than \(\sum_{q=\infty}^{q=0} E(w - 2q; i, j)\); it is therefore equal to it. Consequently, since no \(D\) can be less than the corresponding \(E\) for any value of \(q\),
\[D(w - 2q; i, j) = E(w - 2q; i, j).\]
For if any \(D\) were greater than the corresponding \(E\), another \(D\) would necessarily be smaller, which is inadmissible.

\NFolio{S4}{519}We shall therefore have
\[D(w : i, j) = E(w : i, j),\]
provided \(ij - 2w\) is not negative.

\Right{Q.E.D.}
The same theorems are easily proved for forms that can be annihilated by a \emph{sum} of operators
\[\begin{matrix} a_0\delta_{a_2} + \ldots + a_{j-2}\delta_{a_j}, \\ a_0'\delta_{a_2'} + \ldots + a'_{j'-2}\delta_{a'_{j'}}, \\ \hdotsfor{1} \end{matrix}.\]
Supposing each \(j\) to be even and taking \(w : i,\penalty300  j : i',\penalty300  j',\penalty300  \ldots\) as their type, we reach the conclusion that no transbinariant of such a type exists if \(ij + i'j' + \ldots - 2w\) is negative, and that when this quantity is not negative, the number of asyzygetic transbinariants is \((w : i,\penalty300  j : i',\penalty300  j' : \ldots) - (w - 2 : i,\penalty300  j : i',\penalty300  j'; \ldots)\), where \((w : i, j : i', j' : \ldots)\) denotes the number of ways of making up \(w\) with \(i\) of the numbers \(0,\penalty300  1,\penalty300  2,\penalty300  \ldots,\penalty300 j,\penalty300 \) combined with \(i'\) of the numbers \(0,\penalty300  1,\penalty300  2,\penalty300  \ldots,\penalty300  j'\), and so on.

It is useful to notice that the fundamental forms and syzygies of the integrals of the equation
\[(a_0\delta_{a_2} + a_1\delta_{a_3} + \ldots + a_{2\eta-2}\delta_{a_{2\eta}})I = 0\]
are of the same types as the invariants and fundamental syzygies of a system of two \emph{quantics}, one of order \(\eta\) and the other of order \(\eta - 1\). This gives an easy way to check the formula we have proved for the number of asyzygetic transbinariants of a given type. It goes without saying that we have not neglected to use this method to check the soundness of our conclusions.

\UnitStart{45}{PAPER 45}{45. Note on Differential Invariants}
\NFolio{S4}{520}\PaperTitle{Note on Differential Invariants}
\SourceLine{\emph{Comptes Rendus}, \textsc{cii}. (1886), pp. 31--34.}
In asserting, in our Letter to M. Hermite (an extract from which appeared in the \emph{Comptes Rendus}), that M. Halphen's differential invariants are identical with our pure reciprocants, we went too far. We should have said that they are identical with the special class of the latter that we have called \emph{projective reciprocants}. Indeed, if we take as \emph{elements}
\[\frac{1}{1.2}\frac{d^2y}{dx^2}, \quad \frac{1}{1.2.3}\frac{d^3y}{dx^3}, \quad \frac{1}{1.2.3.4}\frac{d^4y}{dx^4}, \quad \ldots,\]
treating them as algebraic quantities, which we may call (as is customary when speaking of binary forms) \(a\), \(b\), \(c\), \(d\), \(\ldots\), a differential invariant has the truly astonishing property of being at the same time a reciprocant and an ordinary subinvariant.

Adapting the value of \(V\) to this new notation, we find that it becomes
\[4aa\delta_b + 5(ab + ba)\delta_c + 6(ac + bb + ca)\delta_d, \quad \ldots;\]
and if we put
\[a\delta_b + 2b\delta_c + 3c\delta_d + \ldots = \Omega,\]
a differential invariant \(I\) satisfies both partial differential equations at once:
\[V . I = 0, \quad \Omega . I = 0.\]

Here is how we can establish that \(\Omega . I = 0\).

Starting with the first three differential invariants, that is, \(a\), \(a^2d - 3abc + 2b^3\), and M. Halphen's \(\Delta\) (in his immortal thesis), we know that the first two are subinvariants and can check without much trouble that the third is one too.

\NFolio{S4}{521}Moreover, we know that, starting with these three invariants, which we shall call \(I_0\), \(I_1\), \(I_2\), we can form an indefinite sequence of protomorphic forms
\[I_0, \quad I_1, \quad I_2, \quad I_3, \quad \ldots, \quad I_p, \quad \ldots,\]
of which all the others will be rational functions.

To get this sequence, we need only form a function \(J\) of \(I_0\), \(I_1\), \(\ldots\), \(I_p\), \(\ldots\), whose degree and weight are both zero. Then, by acting on \(J\) (considered as a function of the derivatives of \(y\) with respect to \(x\)) with \(\delta_x\), we get \(I_{p+1}\).

If, then, we can prove that \(\Omega\delta_xJ = \delta_x\Omega J\), it will follow that \(I_{p+1}\) is a subinvariant, provided \(I_p\) is one, and the theorem in question will be proved.

Now notice first that, because the degree and weight of \(J\) are zero, the quantity
\[(\lambda a\delta_a + \mu b\delta_b + \nu c\delta_c + \ldots)J\]
will vanish if \(\lambda\), \(\mu\), \(\nu\), \(\ldots\) form any arithmetical progression; and second that (on a function of the derivatives of \(y\) with respect to \(x\)) \(\delta_x = 3b\delta_a + 4c\delta_b + 5d\delta_c + \ldots\) identically.

Consequently
\[\begin{aligned} (\Omega\delta_x - \delta_x\Omega)J &= [(3a\delta_a + 8b\delta_b + 15c\delta_c + \ldots) - (3b\delta_b + 8c\delta_c + \ldots)]J \\ &= (3a\delta_a + 5b\delta_b + 7c\delta_c + \ldots)J = 0, \end{aligned}\]
which is what we had to prove.

M. Halphen, to whom I had communicated this result, found a quite different proof, which he authorizes me to communicate to the Academy. It has the advantage over mine of getting closer to the heart of the question, for it shows that the equation \(\Omega . I = 0\) is equivalent to saying that, if we use \(x\), \(y\), \(z\) in place of \(x\), \(y\), \(1\), a differential invariant can undergo the exchange of \(x\) and \(z\). Now, since \(V . I = 0\) means that we can apply arbitrary linear substitutions to \(x\) and \(y\), it follows, by combining the two equations, that the same will hold when \(x\), \(y\), \(z\) all undergo arbitrary linear substitutions. Here is M. Halphen's very elegant proof:

“If we make the change of variables
\[X = \frac{1}{x}, \quad Y = \frac{y}{x}\]
and write
\[\frac{dy}{dx} = y', \quad \frac{d^2y}{dx^2} = y'', \quad \ldots, \quad \frac{d^ny}{dx^n} = y^{(n)}, \quad \ldots,\]
\NFolio{S4}{522}we have
\[\begin{aligned} Y &= +x^{-1}y, \\ \frac{dY}{dX} &= -x^{+1}\left(y' - \frac{1}{x}y\right), \\ \frac{d^2Y}{dX^2} &= +x^3y'', \\ \frac{d^3Y}{dX^3} &= -x^5\left(y''' + \frac{3}{x}y''\right), \\ \frac{d^4Y}{dX^4} &= +x^7\left(y^{\text{IV}} + \frac{8}{x}y''' + \frac{12}{x^2}y''\right), \\ \frac{d^5Y}{dX^5} &= -x^9\left(y^{\text{V}} + \frac{15}{x}y^{\text{IV}} + \frac{60}{x^2}y''' + \frac{60}{x^3}y''\right), \\ \hdotsfor{2}, \\ \frac{d^nY}{dX^n} &= (-1)^nx^{2n-1}\left[y^{(n)} + \frac{n(n - 2)}{x}y^{(n-1)} + \frac{\alpha}{x^2}y^{(n-2)} + \frac{\beta}{x^3}y^{(n-3)} + \ldots\right]. \end{aligned}\]

“Putting
\[\frac{d^nY}{dX^n} = n!A_n, \quad \frac{d^ny}{dx^n} = n!a_n, \quad \frac{1}{x} = \epsilon,\]
we have
\[A_n = (-1)^nx^{2n-1}[a_n + (n - 2)\epsilon a_{n-1} + \alpha'\epsilon^2a_{n-2} + \ldots].\]

“Let \(f(A_0,\penalty300  A_1,\penalty300  \ldots,\penalty300  A_n)\) be a function all of whose terms have constant weight and degree \(p\), \(\delta\). Supposing \(\epsilon\) to be infinitely small, we shall have
\[\begin{aligned} f(A_0, A_1, \ldots, A_n) &= (-1)^px^{2p-\delta}\left\{f(a_0, a_1, \ldots, a_n)\right. \\ & \quad \left. + \epsilon\left[-a_0\frac{\partial f}{\partial a_1} + a_2\frac{\partial f}{\partial a_3} + 2a_3\frac{\partial f}{\partial a_4} + \ldots + (n - 2)a_{n-1}\frac{\partial f}{\partial a_n}\right]\right\}. \end{aligned}\]

“Therefore, for \(f\) to be invariant under the substitution in question, we must have
\[a_2\frac{\partial f}{\partial a_3} + 2a_3\frac{\partial f}{\partial a_4} + 3a_4\frac{\partial f}{\partial a_5} + \ldots + (n - 2)a_{n-1}\frac{\partial f}{\partial a_n} = a_0\frac{\partial f}{\partial a_1}.\]

“In particular, if \(f\) does not contain \(a_1\), as is the case for \emph{pure reciprocants}, we shall have
\[a_2\frac{\partial f}{\partial a_3} + 2a_3\frac{\partial f}{\partial a_4} + \ldots + (n - 2)a_{n-1}\frac{\partial f}{\partial a_n} = 0.\]
”

\Right{Q.E.D.”}
Thus we see that a differential invariant is at once a reciprocant and a subinvariant. It is in no sense a mixture or combination of two different things, but rather, so to speak, a single, indivisible personality endowed with two quite distinct natures.

To complete the theory, we must prove the converse, that is, that every form endowed with these two natures is a projective reciprocant. M. Halphen does this by finding the full expansion of his series and showing that when the coefficient of the first power of \(\epsilon\) vanishes, \NFolio{S4}{523}the same will happen to all the coefficients that follow. Here is our own way of doing it.

Let \(H\) be a rational integral form whose leading term (that is, the one containing the highest power of the last term) is \(Gh^i\). We suppose that the theorem to be proved is true up to and including the letter \(g\), and that \(VH = 0\), \(\Omega H = 0\) without \(H\) being projective.

Then obviously \(VG = 0\), \(\Omega G = 0\), and by hypothesis \(G\) will be projective. Let \(H'\) be a power of a protomorph whose leading term is \(G'h^i\). Then if \(H_1 = G'H - GH'\), \(G\), \(G'\), \(H'\) are projective but \(H\) is not, so \(H_1\) (which, like \(H\), is annihilated by \(V\) and by \(\Omega\)) will not be projective. Moreover, in \(H_1\) the degree of the leading term in \(h\) is lower. In the same way we can construct \(H_2\), \(H_3\), \(\ldots\) until we reach a form\Fn{This form will in fact be the resultant of \(H\) and the first power of the protomorph. We thought it unnecessary to say in the text that \(G'\), like \(G\), will be annihilated by \(V\) and by \(\Omega\) and consequently will itself be projective by hypothesis.} that does not contain \(h\) and has the same characters as \(H\), which is impossible by hypothesis. Thus, if the theorem to be proved is true for any given number of letters, it will be true universally. But it is obviously true for the function \(a\), which is the only reciprocant in one letter. Therefore, if \(VI = 0\) and \(\Omega I = 0\), \(I\) is a projective reciprocant, that is, a differential invariant. Which was to be proved.

\UnitStart{46}{PAPER 46}{46. On the Differential Equation of a Curve of Any Order}
\NFolio{S4}{524}\PaperTitle{On the Differential Equation of a Curve of Any Order}
\SourceLine{\emph{Comptes Rendus}, \textsc{ciii}. (1886), pp. 408--411. Also, above, p. 492.}
We can give a direct and universal solution to the problem: \emph{Find the differential equation of a curve of order \(n\)}, by representing the function of the equation (with unity as its constant term), say \(U\) or \((x, y, 1)^n\), in the symbolic form \(u^n\), where \(u = a + bx + y\). Then, putting \(\left(\frac{d}{dx}\right)^ry = y_r\), we shall have
\[\frac{du}{dx} = b + y_1, \quad \frac{d^{i+1}u}{dx^{i+1}} = y_{i+1}\FnM{en427}.\]\FnT{en427}{Notice that in this notation any integral function of \(u\) and \(\partial_xu\) will unambiguously represent an ordinary algebraic quantity, provided we know \emph{a priori} that it must be linear in the coefficients of \(u^n\). That is why in the text we are free to express any differential derivative of \(U\) as a function of \(u\) and \(u'\).}

Let us equate to zero the derivatives of \(u^n\) of degrees \(n + 1\), \(n + 2\), \(\ldots\), \(\frac{n(n + 3)}{2}\). This gives \(\frac{n^2 + n}{2}\) equations from which we can eliminate the same number of coefficients, that is, all the coefficients in \(U\) except those that do not involve any power of \(y\) and would not appear in the equations we are speaking of.

To get the determinant corresponding to this system of equations, notice that Taylor's theorem gives immediately\Fn{By \(\text{co}_r\) we mean “the coefficient of \(h^r\) in.”}
\[\begin{aligned} \frac{1}{\Pi r}\partial_x^ru^n &= \text{co}_r\left(u + u'h + u''\frac{h^2}{1.2} + u'''\frac{h^3}{1.2.3} + \ldots\right)^n \\ &= \text{co}_r\left((u + u'h)^n + n . (u + u'h)^{n-1}V + n . \frac{n - 1}{2}(u + u'h)^{n-2}V^2 + \ldots\right), \end{aligned}\]
where we may take
\[V = y_2\frac{h^2}{1.2} + y_3\frac{h^3}{1.2.3} + y_4\frac{h^4}{1.2.3.4} + \ldots,\]
which is enough to solve the problem.

\NFolio{S4}{525}To do this, we consider all the derivatives of \(U\) as linear functions of the terms that appear in the expansion of \((u, u', 1)^{n-1}\)\Fn{Or rather, of the terms of \((u, u', 1)^n\) with their numerical coefficients, omitting the \((n + 1)\) terms of degree \(n\).}.

Then, denoting by \(m . \mu\) the coefficient of \(h^m\) in
\[\left(\frac{y_2}{1.2}h^2 + \frac{y_3}{1.2.3}h^3 + \ldots\right)^{\mu},\]
we find, without any algebraic calculation whatever, that the \(q\)th row of the determinant we are looking for can be taken in the form
\[\begin{aligned} & (1 + q).1 \quad (2 + q).1 \quad (2 + q).2 \quad (3 + q).1 \quad (3 + q).2 \quad (3 + q).3 \ldots \\ & \quad (n + q).1 \quad (n + q).2 \ldots (n + q).n. \end{aligned}\]

For example, take the case \(n = 4\). The determinant
\[\begin{matrix} 2.1 & 3.1 & 3.2 & 4.1 & 4.2 & 4.3 & 5.1 & 5.2 & 5.3 & 5.4 \\ 3.1 & 4.1 & 4.2 & 5.1 & 5.2 & 5.3 & 6.1 & 6.2 & 6.3 & 6.4 \\ 4.1 & 5.1 & 5.2 & 6.1 & 6.2 & 6.3 & 7.1 & 7.2 & 7.3 & 7.4 \\ 5.1 & 6.1 & 6.2 & 7.1 & 7.2 & 7.3 & 8.1 & 8.2 & 8.3 & 8.4 \\ 6.1 & 7.1 & 7.2 & 8.1 & 8.2 & 8.3 & 9.1 & 9.2 & 9.3 & 9.4 \\ 7.1 & 8.1 & 8.2 & 9.1 & 9.2 & 9.3 & 10.1 & 10.2 & 10.3 & 10.4 \\ 8.1 & 9.1 & 9.2 & 10.1 & 10.2 & 10.3 & 11.1 & 11.2 & 11.3 & 11.4 \\ 9.1 & 10.1 & 10.2 & 11.1 & 11.2 & 11.3 & 12.1 & 12.2 & 12.3 & 12.4 \\ 10.1 & 11.1 & 11.2 & 12.1 & 12.2 & 12.3 & 13.1 & 13.2 & 13.3 & 13.4 \\ 11.1 & 12.1 & 12.2 & 13.1 & 13.2 & 13.3 & 14.1 & 14.2 & 14.3 & 14.4 \end{matrix}\]
will be the left-hand side of the differential equation (let us say the differential criterion) of a curve of the fourth degree.

If we keep only the terms in the first six rows and columns, we get the criterion for a cubic. If we keep only the terms in the first three rows and columns, we get the criterion for a conic, or rather that criterion multiplied by \(2.1\), which is an exceptional case.

\(2.1\) itself, that is, \(\frac{\partial_x^2y}{2}\), is naturally the criterion for a straight line. Notice that \(3.2\), \(4.3\), \(5.3\), \(5.4\), \(6.4\), \(7.4\) are fictitious combinations, so to speak, whose value is zero\Fn{Obviously \(m . \mu\) is zero when \(m < 2\mu\).}. Similarly, in general there will always be zero terms in the first \((n - 1)\) rows of the criterion for a curve of degree \(n\). Below the \((n - 1)\)th row, all the places will be filled by combinations corresponding to nonzero values.

When \(n = 3\), on substituting the letters \(a\), \(b\), \(c\), \(\ldots\) for \(\frac{y''}{1.2}\), \(\frac{y'''}{1.2.3}\), \(\frac{y^{\text{IV}}}{1.2.3.4}\), \(\ldots\), we come back to the formula found for the cubic by Mr. Samuel \NFolio{S4}{526}Roberts (see \emph{Mathematical Questions from the Educational Times}, vol. x. p. 47)\Fn{This work was cited and reproduced in the \emph{Philosophical Magazine} for February 1886 by Mr. Muir, who sets out there, so to speak, the table of a calculation whose proceedings Mr. Roberts had already recorded.}, that is, the same matrix as Mr. Roberts's, but with its columns presented differently.

We see at once that the degree of the criterion for a curve of the \(n\)th order will be \(\frac{n(n + 1)(n + 2)}{6}\) and, by an easy calculation, that its weight will be \(\frac{(n - 1)n(n + 1)(n + 2)}{8} + \frac{n(n + 1)(n + 2)}{3}\)\Fn{For the degree will be the sum of \(n\) terms of the series \(1 + 3 + 6 + \ldots\), that is, \(\frac{n(n + 1)(n + 2)}{6}\); and the weight, less twice the degree, will be the sum of \(n\) terms of the series
\[0 + (2 + 1) + (5 + 4 + 3) + (9 + 8 + 7 + 6) + \ldots,\]
or the sum of \(\frac{n^2 + n - 2}{2}\) terms of the natural progression \(1 + 2 + 3 + 4 + 5 + \ldots\), that is,
\[\frac{n^2 + n - 2}{2}\frac{n^2 + n}{4}.\]
}. The latter number assumes that the weight of \(d_x^iy\) is counted as \(i\). In the calculus of reciprocants it is always counted as \(i - 2\), and on making this reduction the weight becomes simply \(\frac{(n - 1)n(n + 1)(n + 2)}{8}\).

M. Halphen has told us that the formulas he gave in his memoir entitled \emph{Recherches des points d'une courbe algébrique plane}, etc. (\emph{Journal de Mathématiques}, 3rd series, vol. ii. pp. 373, 374 and 400; 1876) give a way of calculating the degree and weight of the \(n\)th criterion and lead to the same results as those given above. For a conic, as we said, the determinant is divisible by \(y''\), so its weight-degree drops and, instead of being \(3.4\), becomes \(3.3\). Indeed, it is the well-known form \(a^2d - 3abc + 2b^3\), found by Monge.

\UnitStart{47}{PAPER 47}{47. On an Extension of a Theorem of Clebsch on Curves of the Fourth Degree}
\NFolio{S4}{527}\PaperTitle{On an Extension of a Theorem of Clebsch on Curves of the Fourth Degree}
\SourceLine{\emph{Comptes Rendus}, \textsc{cii}. (1886), pp. 1532--1534.}
Applying any term of the expansion of
\[(\delta_x, \delta_y, \delta_z, \ldots)^{\eta}\]
to the quantic \((x,\penalty300  y,\penalty300  z,\penalty300  \ldots)^{2\eta}\) gives a function of degree \(\eta\), and there are as many such functions as there are terms in each. The array of their coefficients can therefore be taken as the matrix of a determinant to which we shall give the same name, \emph{catalecticant}, that is used in the case of binary forms.

It is very easy to see that the catalectic matrix of a power of a linear function of the variables has the property that every second-order minor determinant it contains vanishes. Consequently, any two columns of such a matrix, joined to enough arbitrary other columns to form a new square matrix, will make the determinant of the latter vanish.

Now the catalectic matrix of a sum of powers of linear functions of the same variables is the sum of the matrices belonging to each power taken separately. Thus, as an immediate consequence of the property just mentioned, if the number of these matrices is less than the order of each one, the determinant of their sum will vanish, for it can be expanded into a sum of determinants each of which is zero\Fn{If there are \(n\) matrices, each of order \(N\) (so that \(N\) is the number of columns in each matrix), we may take the first column of any of the \(n\) matrices and join it to the second, the third, and so on, taken from the same matrix or any other, so that the number of new partial matrices will be \(n^N\). It is obvious that, since \(N\) is by hypothesis greater than \(n\), \emph{at least} two columns of each matrix so formed will belong to the same fundamental matrix, that is, to the catalectic matrix of a power of a linear function of the variables. That is why each of the \(n^N\) partial determinants is zero.}.

\NFolio{S4}{528}(1) Take two variables. The catalecticant will be of order \(\eta + 1\). We thus recover the familiar rule, which contains nothing exceptional or paradoxical: for a binary form of order \(2\eta\) to be equivalent to the sum of \(\eta\) powers of linear functions, the catalecticant of the form must be zero.

(2) Take three variables and set \(\eta = 2\). The catalectic determinant of \((ax + by + cz)^4\) being of order 6, the catalecticant of
\[\sum_{\theta=5}^{\theta=1} (a_{\theta}x + b_{\theta}y + c_{\theta}z)^4 = 0.\]

This gives Clebsch's theorem, namely that the left-hand side of the equation of a curve of the fourth degree cannot in general be expressed as a sum of five powers of linear functions of the variables.

(3) Take five variables, again setting \(\eta = 2\). The catalectic determinant of \((ax + by + cz + dt + eu)^4\) being of order 15, the catalecticant of
\[\sum_{\theta=14}^{\theta=1} (a_{\theta}x + b_{\theta}y + c_{\theta}z + d_{\theta}t + e_{\theta}u)^4\]
vanishes.

Now \(5 \times 14 = 70\), which is just the number \(\frac{5.6.7.8}{1.2.3.4}\) of coefficients of \((x,\penalty300  y,\penalty300  z,\penalty300  t,\penalty300  u)^4\).

We thus reach the new and rather paradoxical conclusion that although the equation of a hypersurface of the fourth degree contains the same number of constants as the sum of 14 fourth powers of linear functions of the variables, it cannot in general be expressed as such a sum. For this to be possible, the catalecticant of the hypersurface would have to vanish.

(4) Again set \(\eta = 2\) and consider the sum of 9 fourth powers of linear functions of \(x\), \(y\), \(z\), \(t\). The catalecticant of this sum will be of order 10 and consequently zero.

Thus the left-hand side of the equation of a surface of the fourth degree, which contains only 35 constants, cannot in general be put in the form of a sum of 9 powers of linear functions of the variables, although that sum contains 36 available constants.

This result for surfaces, as we see, is rather more \emph{paradoxical} in appearance than Clebsch's theorem on curves of the fourth degree. Yet there is in fact no paradox in either theorem for those who are convinced that we should never trust, without checking, the apparent conclusions suggested by comparing the numbers of constants.

\UnitStart{48}{PAPER 48}{48. On the Differential Equation to a Curve of any Order}
\NFolio{S4}{529}\PaperTitle{On the Differential Equation to a Curve of any Order}
\SourceLine{\emph{Nature}, \textsc{xxxiv}. (1886), pp. 365, 366.}
\textsc{To} Mr Samuel Roberts (see Reprint of \emph{Educational Times}, \textsc{x}. p. 47) is due the credit of having been the first to show that a direct method of elimination properly conducted leads to the differential equation for a cubic curve; but he has not attempted to obtain the general formula for a curve of any order. By aid of a very simple idea explained in a paper intended to appear in the \emph{Comptes Rendus} of the Institute, I find without calculation the general form of this equation. The left-hand member of it may be conveniently termed the differential \emph{criterion} to the curve. One single matrix will then serve to express the criteria for all curves whose order does not exceed any prescribed number. For instance, suppose we wish to have the criteria for the orders 1, 2, 3, 4:---

Let \(m\cdot\mu\) be used in general to denote the coefficient of \(h^m\) in
\[\left(\frac{1}{1.2}y''h^2 + \frac{1}{1.2.3}y'''h^3 + \frac{1}{1.2.3.4}y''''h^4 + \ldots\right)^{\mu}.\]
Write down the matrix---
\[\begin{matrix} 2\cdot1 & 3\cdot1 & 3\cdot2 & 4\cdot1 & 4\cdot2 & 4\cdot3 & 5\cdot1 & 5\cdot2 & 5\cdot3 & 5\cdot4 \\ 3\cdot1 & 4\cdot1 & 4\cdot2 & 5\cdot1 & 5\cdot2 & 5\cdot3 & 6\cdot1 & 6\cdot2 & 6\cdot3 & 6\cdot4 \\ 4\cdot1 & 5\cdot1 & 5\cdot2 & 6\cdot1 & 6\cdot2 & 6\cdot3 & 7\cdot1 & 7\cdot2 & 7\cdot3 & 7\cdot4 \\ 5\cdot1 & 6\cdot1 & 6\cdot2 & 7\cdot1 & 7\cdot2 & 7\cdot3 & 8\cdot1 & 8\cdot2 & 8\cdot3 & 8\cdot4 \\ 6\cdot1 & 7\cdot1 & 7\cdot2 & 8\cdot1 & 8\cdot2 & 8\cdot3 & 9\cdot1 & 9\cdot2 & 9\cdot3 & 9\cdot4 \\ 7\cdot1 & 8\cdot1 & 8\cdot2 & 9\cdot1 & 9\cdot2 & 9\cdot3 & 10\cdot1 & 10\cdot2 & 10\cdot3 & 10\cdot4 \\ 8\cdot1 & 9\cdot1 & 9\cdot2 & 10\cdot1 & 10\cdot2 & 10\cdot3 & 11\cdot1 & 11\cdot2 & 11\cdot3 & 11\cdot4 \\ 9\cdot1 & 10\cdot1 & 10\cdot2 & 11\cdot1 & 11\cdot2 & 11\cdot3 & 12\cdot1 & 12\cdot2 & 12\cdot3 & 12\cdot4 \\ 10\cdot1 & 11\cdot1 & 11\cdot2 & 12\cdot1 & 12\cdot2 & 12\cdot3 & 13\cdot1 & 13\cdot2 & 13\cdot3 & 13\cdot4 \\ 11\cdot1 & 12\cdot1 & 12\cdot2 & 13\cdot1 & 13\cdot2 & 13\cdot3 & 14\cdot1 & 14\cdot2 & 14\cdot3 & 14\cdot4 \end{matrix}\]

\NFolio{S4}{530}The determinant of the entire matrix, which is of the tenth order, is the criterion for a quartic curve. The determinant of the minor of the sixth order, comprised within the first six lines and columns, is the criterion for a cubic. The determinant of the third order, comprised within the first three lines and columns (subject to a remark about to be made) will furnish the criterion for a conic, and the apex of the matrix is the criterion for the straight line. By adding on five more lines and columns, according to an obvious law, the matrix may be extended so as to give the criterion for a quintic; then six more lines and columns a sextic, and so on as far as may be required.

The remark to be made concerning the determinant of the third order referred to is that it contains the irrelevant factor \(2\cdot1\), that is, \(\frac{y''}{2}\), so that the criterion for a conic (Monge's) is this determinant divested of such factor. It is \emph{certain} that the next determinant is indecomposable, and is therefore the criterion for a cubic. There is no reason that I know of to suppose that any other determinant except that one which corresponds to the conic, is decomposable into factors. If this is made out, then, observing that the single term which is the criterion for the right line is indecomposable, we have another example of what may be called, in Babbage's words, a miraculous exception to a general law.

A well-known similar case of such miraculous exception I had occasion many years ago to notice in connection with the criteria for determining the number of real and imaginary roots in an algebraical equation. Such criteria may, with one single exception, be expressed by means of invariants. The case of exception is the biquadratic equation, for which it is impossible to assign an invariantive criterion that shall serve to distinguish between the cases of all the roots being real and all imaginary.

It is proper to notice that it follows, from the definition of the symbol \(m\cdot\mu\), that its value is zero whenever \(m\) is less than \(2\mu\). Thus, in the matrix written out above, the symbols \(3\cdot2\), \(4\cdot3\), \(5\cdot3\), \(5\cdot4\), \(6\cdot4\), \(7\cdot4\) may be replaced by zeros.

The above general result for a curve of any order is actually obtained by a far less expenditure of thought and labour than was employed by Monge, Halphen, and others to obtain it for the trifling case of a conic. I touch a secret spring, and the doors of the cabinet fly wide open\Fn{Adopting the convention for degree and weight of a differential coefficient usual in the theory of reciprocants the deg: weight of the differential criterion of the \(n\)th order will be easily found to be \[\frac{n . n + 1 . n + 2}{6} : \frac{n - 1 . n . n + 1 . n + 2}{8}\] except that for \(n = 2\) it is \(3 : 3\) instead of \(4 : 3\).}.

\UnitStart{49}{PAPER 49}{49. On the So-Called Tschirnhausen Transformation}
\NFolio{S4}{531}\PaperTitle{On the So-Called Tschirnhausen Transformation}
\SourceLine{\emph{Crelle's Journal}, \textsc{c}. (1887), pp. 465--486.}
\textsc{Exactly} one hundred years ago, E. S. Bring (Dissertation, University of Lund, 1786. Meletemata quaedam mathematica circa transformationem aequationum algebraicarum) gave the method to which the name of Tschirnhausen by a common consent in error is now usually attached\Fn{The expression \[P_{\theta} - L_{n-1}Q_{n-1-\theta} + M_nR_{n-2-\theta}\] where \[\begin{array}{rllllll} L, M & \text{are} & \text{given} & \text{entire} & \text{functions} & \text{in } x & \text{of degrees } n - 1, n, \\ P, Q, R & \text{„} & \text{disposable} & \text{„} & \text{„} & \text{„} & \text{„}\quad \theta, n - 1 - \theta, n - 2 - \theta, \end{array}\] may be made identically zero by solving \(2n - 1 - \theta\) homogeneous linear equations between the \(2n - \theta\) disposable constants contained collectively in \(P\), \(Q\), \(R\), and when this is done we have \[\frac{P_{\theta}}{Q_{n-1-\theta}} \equiv L_{n-1} \text{ [mod. } M_n].\] Hence it follows that the Tschirnhausen substitution has a one-to-one correspondence with any fractional substitution containing the requisite number of disposable constants: so for instance in the case of a \emph{quintic} the Bring substitution \[lx^4 + mx^3 + nx^2 + px + q\] is only \emph{another name} for the general \emph{quadratic substitution} \(\frac{ax^2 + bx + c}{dx^2 + ex + f}\). \NPar This change of form in the substitution, supposed to be generalised, is interesting for the reason that it completes the analogy between the Tschirnhausen method of simplifying an algebraical equation and Combescure's method of simplifying a linear differential equation. Sir James Cockle appears to have arrived at the same result as M. Combescure in a paper on Linear Differential Equations. (\emph{Quarterly Journal of Mathematics}, Aug. 1864.) \NPar This method involves two quadratures, the integration of a differential equation of the second order, and substitutions impressed simultaneously upon \emph{the two variables.} \NPar The quadratures and solution of an equation of the second order are, of course, analogous to the solution of two simple and one quadratic algebraical equation; the substitutions impressed on the two variables run parallel to the two integral substitutions to be performed upon the two variables of the algebraical equation put under the form of a quantic which are equivalent to a fractional substitution performed upon the single variable of a non-homogeneous form.}. Sometimes but more rarely the method is attributed to Jerrard who came much later into the field. This is especially the case in England; Hamilton for instance in his “Report on Jerrard's method” published exactly 50 years ago in the \NFolio{S4}{532}\emph{Reports of the British Association} makes hardly any mention of any other author but Jerrard in connexion with the subject.

In the following memoir I propose to present Hamilton's process under what appears to me to be a clearer and more easily intelligible form, to extend his numerical results and to establish the principles of a more general method than that to which he has confined himself.

But previously to entering upon this part of my work I think it may be well to call attention to a circumstance connected with the so-called Tschirnhausen transformation, as bearing upon the character of the transformed equation to which it leads, which hitherto appears to have escaped observation, and which is of particular interest as regards the application of the method to the equation of the 5th degree when it is reduced to the form
\[y^5 + By + C = 0,\]
for I shall be able to show in that case that in general the coefficients which remain (notwithstanding the large element of indeterminateness of which the method admits) cannot be made real when more than one of the roots of the original equation is real; this remark will be found to apply whether the method be used under its original form or under the modified form employed so advantageously by Hermite.

In order to make out this proposition it will be useful to give a somewhat more extended statement of the Law of Inertia (Trägheitsgesetz) for quadratic forms than that originally presented by me in the memoir: “On a theory of the syzygetic relations of two rational integral functions comprising an application to the theory of Sturm's functions and that of the greatest algebraical common measure” (\emph{Phil. Trans.} for 1853).

Let us suppose a quadratic function of \(m + n\) letters, either independent or connected by linear relations which in the latter case reduce the number of independent quantities to \(\mu + \nu\).

Let the function be supposed to be expressed

(1) by the sum of \(m\) positive and \(n\) negative squares,

(2) by the sum of \(\mu\) positive and \(\nu\) negative squares of \emph{real} linear functions of the variables.

Then I affirm the impossibility of either of the two inequalities
\[\mu > m; \quad \nu > n.\]

(1) I say that the conjunction of the inequalities \(m > \mu\), \(\nu > n\) is impossible.

For suppose the two expressions of the same quadratic function to be
\[a_1^2 + a_2^2 + \ldots + a_m^2 - b_1^2 - b_2^2 - \ldots - b_n^2\]
and
\[\alpha_1^2 + \alpha_2^2 + \ldots + \alpha_{\mu}^2 - \beta_1^2 - \beta_2^2 - \ldots - \beta_{\nu}^2.\] \NFolio{S4}{533}Then
\[\begin{aligned} & a_1^2 + a_2^2 + \ldots + a_m^2 + \beta_1^2 + \beta_2^2 + \ldots + \beta_{\nu}^2 \\ = {} & b_1^2 + b_2^2 + \ldots + b_n^2 + \alpha_1^2 + \alpha_2^2 + \ldots + \alpha_{\mu}^2. \end{aligned}\]
By hypothesis
\[\begin{gathered} \mu + n < \mu + \nu, \\ \mu + n < m + \nu. \end{gathered}\]
By virtue of the first inequality it must be possible to establish \(\mu + n\) relations between the \(\mu + \nu\) independent variables.

Consequently we may equate each square on the right-hand side of the equation to some distinct square on the other side, and then by virtue of the second inequality some squares will remain over on the left-hand side of the equation whose sum will be identically zero. Which is impossible. Hence the inequalities \(m > \mu\), \(\nu > n\) cannot exist simultaneously. In like manner it follows that \(n > \nu\), \(\mu > m\) cannot exist simultaneously.

Now the only suppositions of combined relations of greater and less that can connect \(m\), \(n\); \(\mu\), \(\nu\) are the following:
\[\begin{array}{lll} m < \mu, \quad n < \nu; & m < \mu, \quad n = \nu; & m < \mu, \quad n > \nu; \\ m = \mu, \quad n < \nu; & m = \mu, \quad n = \nu; & m = \mu, \quad n > \nu; \\ m > \mu, \quad n < \nu; & m > \mu, \quad n = \nu; & m > \mu, \quad n > \nu. \end{array}\]
Of these 9 suppositions the 1st, 2nd, and 4th are excluded by the condition \(m + n = \text{ or } > \mu + \nu\), and the 3rd and 7th by virtue of what has just been proved. Hence the only hypotheses admissible are the four contained in the negative statements:
\[\mu \text{ not } > m \text{ and } \nu \text{ not } > n.\]

\Right{\textsc{q.e.d}}
Although the only application which I shall have to make of this Lemma is to the case where \(m + n = \mu + \nu + 1\), I have thought that it is of sufficient interest in itself and collaterally in the logical process of its proof to deserve setting out in full.

Suppose now that we have the equation \(f(x) = (x, 1)^n = 0\) where all the coefficients in \(f\) are supposed to be real, and that we write in conformity with the ordinary so-called Tschirnhausen process:
\[y = u_1x + u_2x^2 + \ldots + u_{n-1}x^{n-1} - S,\]
where
\[nS = u_1\Sigma x + u_2\Sigma x^2 + \ldots + u_{n-1}\Sigma x^{n-1}\]
so that the transformed equation will be of the form:
\[y^n + B_2y^{n-2} + B_3y^{n-3} + \ldots + B_n = 0,\]
where \(B_i\) is a quantic of degree \(i\) in the letters \(u_1, u_2, \ldots u_{n-1}\). Let us consider the projective character of the quadratic function \(B_2\). This character is determined by the nature of the succession of algebraical signs in the sum of positive and negative squares to which \(B_2\) regarded as a function of the \(n - 1\) letters \(u\) may be reduced by \emph{real} linear transformations.

\NFolio{S4}{534}Since
\[\begin{gathered} y_1 + y_2 + \ldots + y_n = 0, \\ -2B_2 = -\Sigma 2y_1y_2 = \Sigma y^2, \end{gathered}\]
so that it is the character of \(\Sigma y^2\) which determines the projective character of \(B_2\). The number of real values of \(y\) is the same as of \(x\). Hence if \(f\) has \(i\) pairs of imaginary roots, \(\Sigma y^2\) will be the sum of \(n - i\) positive and \(i\) negative squares of real linear functions of \(u_1, u_2, \ldots u_{n-1}\).

Consequently, by virtue of the lemma above proved, there is only one element of uncertainty as to the character of \(\Sigma y^2\), that is, it must we know \emph{à priori}, when reduced to a sum of \(n - 1\) positive and negative squares of linear functions of \(u_1, u_2, \ldots u_{n-1}\), contain either \(i\) or \(i - 1\) negative squares. This uncertainty may be removed by means of a second lemma, namely, that the discriminant of \(B_2\) is a numerical multiplier of the discriminant of \(f\).

When two of the roots of \(f\) are equal, two of the values of \(y\) become equal so that \(\Sigma y^2\) becomes reducible to a sum of \(n - 2\) instead of a sum of \(n - 1\) squares.

Hence the former contains the latter as a factor: moreover it is obvious from the form of each value of \(y\) that its discriminant regarded as a function of the \(n\) roots of \(f\) will be of the degree \(2\{1 + 2 + \ldots + (n - 1)\}\), that is, \(n(n - 1)\) which is the same as that of the squared product of the differences of the roots of \(f\). Hence \(B_2\) is a \emph{numerical} multiplier of such squared product. To find the value of the multiplier, I observe that in general it follows from known algebraical principles that if \(F\) is a sum of the squares of \(n\) linear functions of \(n - 1\) variables the discriminant of \(F\) may be found as follows. Form an oblong matrix with the coefficients of the several linear functions. The determinant represented by what Cauchy would have called the square of this matrix, but which is more correctly to be called the product of this matrix by its transverse, will be the discriminant in question, or which is the same thing this discriminant is the sum of the squares of all the \emph{complete} minors that are contained in the oblong matrix.

In the case before us if we make \(f = x^n - 1\)\Fn{When \(f = x^n - 1\) the value of \(S\) (the mean of the values of \(y\)) is obviously zero. Suppose now by way of illustration that \(n = 5\), then calling the imaginary 5th roots of unity \(\rho_1\), \(\rho_2\), \(\rho_3\), \(\rho_4\), one of the complete minors referred to in the text will be the determinant of the matrix \[\begin{matrix} \rho_1 & \rho_2 & \rho_3 & \rho_4 \\ \rho_1^2 & \rho_2^2 & \rho_3^2 & \rho_4^2 \\ \rho_1^3 & \rho_2^3 & \rho_3^3 & \rho_4^3 \\ \rho_1^4 & \rho_2^4 & \rho_3^4 & \rho_4^4, \end{matrix}\] and when the columns of this matrix are divided respectively by \(\rho_1^{\theta}\), \(\rho_2^{\theta}\), \(\rho_3^{\theta}\), \(\rho_4^{\theta}\), [\(\theta = 1,\penalty300  2,\penalty300  3,\penalty300  4\)], which will leave the value of the determinant unaltered, the determinant of the matrix so modified will represent in succession each of the other 4 minors. \NPar The value of the one above written, paying no attention to the algebraical sign, is by a well known theorem the product of the differences of \(\rho_1\), \(\rho_2\), \(\rho_3\), \(\rho_4\), that is, inasmuch as \[(1 - \rho_1)(1 - \rho_2)(1 - \rho_3)(1 - \rho_4) = 5\] it is the 5th part of the product of the differences of \(1\), \(\rho_1\), \(\rho_2\), \(\rho_3\), \(\rho_4\), and consequently the sum of the squares of the 5 minors is 5 times the 25th part of the squared product of the differences of the 5 roots. Here \(\frac{5}{25}\) represents the general numerical multiplier \(\frac{n}{n^2}\), that is, \(\frac{1}{n}\).} it will easily be seen that \NFolio{S4}{535}the \(n\) minors in question, paying no regard to algebraical sign, become all equal, and each will be the product of the differences of the roots of \(x^n - 1\) when the root 1 is excluded, or which is the same thing will be the product of the differences of all the roots (not excluding 1) divided by \(n\).

Hence the sum of the \(n\) squared minors will be the \(n\)th part of the square of the products of the differences of the roots of \(x^n - 1\). Consequently in general the discriminant of \(\Sigma y^2\) is the \(n\)th part of the product of the squares of the differences of the roots of the function \(f\), and therefore by the process of reduction of \(-\Sigma y^2\) to a sum of \(n - 1\) squares it is the \emph{positive} sign always which will undergo the diminution of a unit, the number of negative signs remaining unaltered.

Hence when there are no imaginary roots in \(f\), \(-B_2\) will have all its signs positive; but when there are \(i\) pairs of imaginary roots in \(f\), \(i\) of the signs in \(-B_2\) will be negative, and thus the character of \(B_2\), or of the quadratic \emph{contour} (that is, curve, surface, hypersurface, etc.) represented by \(B_2 = 0\) is completely determined when the number of real and imaginary roots in \(f\) is given.

If we suppose \(n = 5\) we see that according as the number of real roots in \(f\) is 5, 3, or 1, the signs of \(-B_2\) regarded as a sum of positive and negative squares of real linear functions of 4 letters will be:
\[\begin{matrix} + & + & + & + \\ + & + & + & - \\ + & + & - & - \end{matrix}\]

In the first case the contour \(B_2\) is completely imaginary, and it is not only not possible to apply the Bring-Tschirnhausen method so as to make simultaneously \(B_2 = 0\), \(B_3 = 0\) by real quantities \(u_1\), \(u_2\), \(u_3\), \(u_4\), but it is also the case that such values of \(u_1\), \(u_2\), \(u_3\), \(u_4\) do not exist. This indeed is evident \emph{à priori}, from the fact that the equation
\[y^5 + B_4y + B_5 = 0\]
must have at least two imaginary roots and therefore the equation in \(x\) would have at least two imaginary roots if the quantities \(u_1\), \(u_2\), \(u_3\), \(u_4\) were all real and unequal; whereas all the roots of that equation are supposed to be real.

In the second case the intersection of the contours \(B_2\), \(B_3\) may be real or imaginary: but even if it be real the method will not serve to determine any \NFolio{S4}{536}single point in such section, because no \emph{real} right line can be drawn to \(B_2\) at any point which shall lie on the surface.

In the 3rd case at each point of \(B_2\) two real right lines can be drawn each of which will intersect \(B_3\) in one real point at least, and accordingly there will be a duplex-infinity of systems of real values of the \(u\)'s which will make \(B_2 = 0\), \(B_3 = 0\) capable of being found by solving only a quadratic and a cubic equation in succession, and any one of such systems will lead to an equation of the form
\[y^5 + B_4y + B_5 = 0,\]
where \(B_4\), \(B_5\) (which it is hardly necessary to notice become respectively \(\Sic{399}\frac{1}{4}\Sigma y^4\), \(-\frac{1}{5}\Sigma y^5\)) will each be real.

The \(B_2\) found by Hermite's method may be obtained from the \(B_2\) above given by a real linear substitution impressed on the letters \(u_1\), \(u_2\), \(u_3\), \(u_4\), and consequently the same conclusions continue to apply, that is, the coefficient of \(y\) and the constant will not in general be real unless four of the roots of the equation in \(x\) are imaginary\Fn{Hamilton remarks (\emph{Report of British Association}, 1836, p. 307) that “the coefficients of the new or transformed equation will \emph{often} be imaginary even when the coefficients of the original equation are real.” Apparently he was not aware that the criterion for determining when this is so, depends solely on the intrinsic character of the equation to be transformed. \NPar It should have been noticed before that when two of the roots in the given quintic are equal the quadratic surface represented by the coefficient of \(y^3\) in the transformed equation becomes a cone and the reasoning employed in the text falls to the ground. But inasmuch as in this case two of the values of \(y\) become equal, we know \emph{à priori} that the equation in \(y\) must be reducible to a form with real coefficients, namely, \[y^5 - 5y + 4 = 0.\]}.

I will now proceed to the principal object of this paper, namely, the elucidation and extension of the method, contained in Hamilton's report, for determining the least number of letters which must be contained in one or more equations in order that they may admit of being solved by means of equations whose degrees are subject to satisfy certain prescribed conditions.

Before proceeding to the Lemma upon which all that follows is based, it will be useful to give one or two definitions.

1. Let \(S\) be a system of homogeneous equations in an indefinite number of variables \(x\), \(y\), \(\ldots\), and let \(x = a\), \(y = b\), \(\ldots\) satisfy all the equations. I call \(a\), \(b\), \(\ldots\) a solution of \(S\).

2. If \(a\), \(b\), \(\ldots\) is a given solution of \(S\), I call the equation obtained by operating upon any of those in \(S\) with \((a\partial_x + b\partial_y + \ldots)^q\) where \(q\) has any integer value whatever not excluding zero, an emanant of such equation in respect to the solution \(a\), \(b\), \(\ldots\), and the new system \(S_1\) which contains all the emanants of all the equations in \(S\) an emanant to \(S\) in respect to the given solution.

\NFolio{S4}{537}3. Let \(a\), \(b\), \(\ldots\), \(a_1\), \(b_1\), \(\ldots\), be any two solutions of a system of equations. I call
\[a + \lambda a_1, \quad b + \lambda b_1, \quad c + \lambda c_1, \quad \ldots\]
an alliance of the two solutions.

We may now state the following Sub-lemma. The alliance of any solution of a system \(S\) with a solution of \(S_1\), its emanant in respect to the first named solution, is a solution of \(S_1\).

For let \(a\), \(b\), \(\ldots\) be the solution of \(S\) which gives rise to \(S_1\). Then, calling
\[a\partial_x + b\partial_y + \ldots = E,\]
the general form of the equations in \(S_1\) is \(E^q\Phi(x, y, \ldots)\), and, supposing \(\Phi\) to be of \(n\) dimensions,
\[\begin{aligned} & E^q\Phi(x + \lambda a, \quad y + \lambda b, \quad \ldots) \\ & \quad = E^q\Phi + \lambda E^{q+1}\Phi + \frac{1}{2}\lambda^2E^{q+2}\Phi + \ldots + \lambda^{n-1}E^{q+n-1}\Phi. \end{aligned}\]
Hence the effect of substituting \(x + \lambda a\), \(y + \lambda b\), \(\ldots\) for \(x\), \(y\), \(\ldots\) in \(S_1\) is merely to effect upon it a linear transformation, and consequently the alliance of the solution \(a\), \(b\), \(c\), \(\ldots\) with any solution of \(S_1\) will be a solution of that system. If now we find a solution \(a_2\), \(b_2\)\Sic{400}, \(\ldots\) of \(S_1\) and form an emanant \(S_2\) of it in respect to that solution, it will follow from the sub-lemma that an alliance of the solutions \(a\), \(b\), \(\ldots\); \(a_1\), \(b_1\), \(\ldots\); with any solution \(a_2\), \(b_2\), \(\ldots\) of \(S_2\), that is, the solution \(a + \lambda a_1 + \mu a_2\), \(b + \lambda b_1 + \mu b_2\), \(\ldots\) will be a solution of \(S_2\), and so in general. This I call the Lemma.

An ordinary solution of a system of equations may be called a point solution, an alliance in which 1, 2, 3, \(\ldots\) parameters enter a line, a plane, a hyperplane, \(\ldots\) solution.

It will of course be observed that any solution of an emanant to a system is \emph{à fortiori} a solution of the primitive which as observed forms a portion of its emanant.

If \(S\) be a system of \(q_i, q_{i-1}, \ldots q_1\) equations of degrees \(i, i - 1, \ldots 1\) respectively in the variables, it is obvious the 1st emanant will consist of
\[q_i, \quad q_i + q_{i-1}, \quad q_i + q_{i-1} + q_{i-2}, \quad \ldots \quad q_i + q_{i-1} + \ldots + q_1\]
equations of the degrees \(i,\penalty300  i - 1,\penalty300  i - 2,\penalty300  \ldots 1\) respectively, and more generally in the \(r\)th emanant the number of equations of the degree
\[\begin{array}{llll} i & \text{will} & \text{be} & q_i \\ i - 1 & \text{„} & \text{„} & rq_i + q_{i-1} \\ i - 2 & \text{„} & \text{„} & \frac{1}{2}r(r + 1)q_i + (r - 1)\Sic{401}q_{i-1} + q_{i-2} \\ \hdotsfor{4} \\ \hdotsfor{4} \\ 1 & \text{„} & \text{„} & [r + i - 1]_iq_i + [r + i - 2]_{i-1}q_{i-1} + \ldots + q_1, \end{array}\]
where in general \([\theta]_i\) is used to denote \(\frac{\theta(\theta - 1) \ldots (\theta - i + 1)}{1.2 \ldots i}\).

\NFolio{S4}{538}The question now arises as to what must be the number of variables in a system \(S\) in order that its \(r\)th emanant \(S_r\) may admit of a general solution. If the total number of equations in \(S_r\) be called \(N\), it might at first sight be supposed that the number of variables, or letters as I prefer to call them, in \(S\) must have \(N + 1\) as an inferior limit: but the case is not so---the least number of variables required will be \(r\) greater than this, that is, \(N + r + 1\).

Thus, for example, suppose we consider a first emanant \(S_1\); then if \(a_1\), \(b_1\), \(c_1\), \(\ldots\) is a solution we know that \(a_1 + \lambda a\), \(b_1 + \lambda b\), \(c_1 + \lambda c\), \(\ldots\) is also a solution whatever \(\lambda\) may be. Hence making \(\lambda = -\frac{a_1}{a}\) and remembering that the equations are homogeneous we see that zero associated with any system of independent minors of the matrix
\[\begin{matrix} a & b & c & \ldots, \\ a_1 & b_1 & c_1 & \ldots \end{matrix}\]
will constitute a solution, as for instance \(0\); \(ab_1 - ba_1\); \(ac_1 - ca_1\); \(\ldots\)\Fn{As an illustration suppose \(\Phi\) is a quantic of degree \(n\) in \((n + 2)\) letters representing what may be termed a \emph{contour}, the analogue in general space of a curve in 2-dimensional or a surface in 3-dimensional space. If we take all the successive emanants of \(\Phi\) in respect to a point upon it \(a\), \(b\), \(c\), \(\ldots\) the \(n\) resulting functions [\(\Phi\) included] being functions of the \(n + 1\) minors to the matrix [\((n + 2)\) places in length] \[\begin{vmatrix} a & b & c & \ldots \\ x & y & z & \ldots \end{vmatrix}\] the contours which they represent will intersect in a faisceau of right lines---showing that on a contour of the \(n\)th degree in \((n + 1)\)-dimensional space \(1.2.3 \ldots n\) right lines lying in the contour will pass through every point thereof, a fact we are familiar with in the case of a quadric surface where \(n = 2\). We might with equal propriety and more convenience say that \(\Pi n\) straight lines may be drawn upon and at every point of an \(n\)-fold contour of the \(n\)th \emph{order.} \NPar As I have already referred in this footnote to right lines drawn on contours I venture upon a slight digression connected with this conception. If we have a cubic twofold contour (an ordinary cubic surface) expressed as a quantic in \(x\), \(y\), \(z\), \(t\), we see that on writing \(x\), \(y\) as linear functions of \(z\), \(t\) and substituting their values in \(\Phi\) in order to make the result, a cubic function of \(z\), \(t\) vanish, we have to satisfy 4 equations between the 4 coefficients of substitution, which at once shows that a finite number of right lines may be drawn upon such contour of which the number we see at once cannot exceed \(3^4\) and which we know aliunde is \(3^3\). \NPar It would seem then that for a contour in \(n\) letters of the degree \(2n - 5\) (unless there is some lurking fallacy in the counting of the constants) we ought in like manner to be able, by expressing \(n - 2\) of the letters as linear functions of the two remaining ones, to make the result vanish by solving \(2n - 4\) non-homogeneous equations of the degree \(2n - 5\) between the like number of coefficients of substitution, and as if upon such a contour we must be able to draw a definite number of straight lines of which the number, supposing that there is no latent fallacy of constant-counting, would be not greater and in all probability less than \((2n - 5)^{2n-4}\), in fact \((2n - 5)^{2n-5}\). \NPar Also it may be shown that, as by Bedetti's theorem we know that every twofold contour (an ordinary surface) is cut by its linear polar (its tangent plane) in respect to a point upon it, in a curve having a double point thereat, so a contour of the 3rd order will be cut by its linear and quadratic polars in respect to any point upon it in a curve having a sextuple point thereat, and so in general an \(n\)-fold contour will be cut by \(n - 1\) consecutive polars (starting from the tangential homaloid as the first of them) in respect to any point upon it in a curve having thereat a point of multiplicity \(1.2.3 \ldots n\). \NPar It may be well here to notice that a uni-parametrical solution of \(\Phi = 0\) corresponds to drawing a straight line upon the contour represented by \(\Phi\), and in like manner a bi-parametric solution corresponds to drawing a plane upon the contour, a tri-parametric solution to drawing a hyperplane upon the contour, and so in general. This is why I call such solutions linear, planar, hyperplanar, etc. \NPar So again in this connexion it may be remarked that upon a quadratic contour in trans-hyperspace 6 planes lying on the contour pass through every point and in like manner upon a quadratic contour in \(2n\) letters, \(1.2.3 \ldots n\) \(n\)-fold homaloids may be drawn upon the contour through every point thereon.}. Hence the number of independent quantities in \(S_1\) will be 1 less than the number of letters in \(S\).

\NFolio{S4}{539}Similarly for the system \(S_r\); \(r\) zeros associated with any independent system of complete minors of the matrix
\[\begin{matrix} a & b & c & \ldots \\ a_1 & b_1 & c_1 & \ldots \\ a_2 & b_2 & c_2 & \ldots \\ \hdotsfor{4} \\ a_r & b_r & c_r & \ldots \end{matrix}\]
may be taken as the variables, and consequently it is \(N - r - 1\) and not \(N - 1\) which has for its inferior limit the number of equations in \(S_r\). We may restore to the variables their independence by associating with the equations in \(S_r\) \(r\) additional perfectly arbitrary linear functions and there is sometimes a convenience in substituting in place of the \(r\)th emanant as it stands such emanant augmented by \(r\) arbitrary linear functions, which may be called the \emph{completed} emanant.

For the purpose of greater clearness of exposition there will be an advantage in ignoring in the first instance all considerations based upon any other alliance except of the 1st order, that is, involving only one arbitrary parameter.

Suppose a system of equations \(S_1\) consisting of a system \(S\) and one equation more \(Q\). If we are in possession of a linear solution of \(S\), that is, a solution
\[x = a_1 + \lambda a, \quad y = b_1 + \lambda b, \quad \ldots\]
by substituting these values in \(Q\), \(\lambda\) may be found by solving an equation whose degree is that of \(Q\), and thus a point (or ordinary) solution of \(S_1\) will have been found.

Let us now consider the question of a linear solution of \(S\) containing \(q_i, q_{i-1}, \ldots q_1\) equations of degree \(i, i - 1, \ldots 1\) respectively. This we shall call of the type \([q_i, q_{i-1}, \ldots q_1]\). Let
\[a, \quad b, \quad \ldots \text{ be any point solution of } S,\]
and
\[a_1, \quad b_1, \quad \ldots \quad \text{ any point solution of } ES,\] \NFolio{S4}{540}the \emph{completed} emanant of \(S\) in regard to \(a\), \(b\), \(\ldots\). This will be of the type
\[q_i; \quad q_i + q_{i-1}; \quad \ldots; \quad q_i + q_{i-1} + \ldots + q_2; \quad q_i + q_{i-1} + \ldots + q_1 + 1.\]
The alliance of these two point solutions will be a linear solution of \(S\). Again, the number of variables required for the point solution of \(ES\) need not exceed the number required for the linear solution of the system to which \(S\) is reduced by the abstraction of one equation of the degree \(i\). Hence if we use \([p,\penalty300  q,\penalty300  r,\penalty300  \ldots \eta,\penalty300  \theta]\) to denote the number of variables sufficient for the solution of a system of \(p\) equations of degree \(i\), \(q\) of degree \(i - 1\), etc. (\(i\) being the number of indices \(p, q, \ldots \theta\)) we obtain the formula of reduction
\[[p, q, r, \ldots \theta] = [p - 1, p + q, p + q + r, \ldots p + q + r + \ldots + \theta] + 1\FnM{en428}.\]\FnT{en428}{In this and all subsequent formulae of reduction or obliteration the sign “=” is to be understood to mean “not greater than.”}

Continuing this process of reduction until the first index is reduced to zero a very easy calculation leads to the \emph{formula of obliteration}
\[[p, q, r, s, \ldots \theta] = p + [q_1, r_1, s_1, \ldots \theta_1]\FnM{en429},\]\FnT{en429}{Compare Hamilton, \emph{Report of British Association}, 1836, p. 335, formula 244, and p. 345, formula 320.}
where
\[\begin{aligned} & q_1 = \frac{p(p + 1)}{2} + q, \\ & r_1 = \frac{p(p + 1)(2p + 1)}{6} + pq + r, \\ & s_1 = \frac{p(p + 1)(p + 2)(3p + 1)}{24} + \frac{p(p + 1)}{2}q + pr + s, \\ & \hdotsfor{1} \\ & \theta_1 = \frac{p(p + 1) \ldots (p + i - 1)(ip + 1)}{1.2.3 \ldots (i + 1)} + \frac{p(p + 1) \ldots (p + i - 2)}{1.2.3 \ldots (i - 1)}q + \ldots + \theta. \end{aligned}\]
In applying the process of reduction in the way indicated, the system \(S\) will have been replaced by two systems which we may call a diminished \(S\) and a diminished emanant of \(S\), that is, \(S\) and \(ES\) each deprived of an equation (not necessarily the same in both) of degree \(i\).

In like manner each of these will give rise to two systems, namely, a diminished self-system and a diminished emanant-system; but as the object is to obtain a formula of reduction for the number of letters required to obtain a linear solution of \(S\), and as this number is greater for an emanant of any system than for the system itself, it was sufficient to follow the main-stream of deduction, in which the first alone is taken account of, in order to arrive at the required formula. In doing so, \(2^p\) independent equations of the degree \(i\) will have been set apart each of which will have to be solved in its proper turn.

In the formula of \emph{obliteration} the index in the first place has disappeared. Repeating the process we shall come to
\[p + q_1 + [r_2, s_2, \ldots \theta_2]\] \NFolio{S4}{541}where \(r_2\), \(s_2\), \(\ldots\) \(\theta_2\) are derived from \(q_1\), \(r_1\), \(s_1\), \(\ldots\) \(\theta_1\) in the same way as \(q_1\), \(r_1\), \(s_1\), \(\ldots\) \(\theta_1\) from \(p\), \(q\), \(r\), \(s\), \(\ldots\) \(\theta\) except that \(i\) will be replaced by \(i-1\); and thus pursuing the same process we shall arrive at
\[[p+q_1+r_2+\ldots+\eta_{i-1}+\theta_i]\]
or say \([\sigma]\). The number of variables required for a solution involving one arbitrary parameter of \(\sigma\) homogeneous linear equations being \(\sigma+2\), this latter will be the number sufficient for \(S\) to admit of a linear solution without giving occasion to solve any equation of a degree exceeding \(i\), and also without having occasion to solve any simultaneous system of equations other than linear ones.

Suppose a system of equations of the respective degrees 1, 2, 3, \(\ldots\) \(i\) and a single equation of the degree \(i+1\).
\[\begin{array}{rlcl} \text{The type of the former will be} & 1, 1, 1, \ldots 1 & \text{to } i & \text{places,} \\ \text{and of the latter} & 1, 0, 0, 0, \ldots 0 & \text{„ } i+1 & \text{„ .} \end{array}\]

By the rule which has been established the number of letters required for the linear solution of the latter will be \emph{one} more than for the former.

Hence the determination of the Tschirnhausen question of finding what the degree of an equation must be in order that \(i\) consecutive terms following immediately after the first term in the transformed equation, conjoined with any more advanced term, may admit of a solution of minimum weight, contains a determination of the number of variables required to ensure the possibility of obtaining a linear solution by a system of equations of minimum weight of a single equation of degree \(i+1\); for the latter number will be the former increased by a unit\Fn{For example, to take away the 2nd, 3rd, and another term the degree required is 5: and to obtain a linear solution of a cubic the number of variables required is 6. \NPar To take away the 2nd, 3rd, 4th, and another term, employing a solution of \emph{the lowest weight}, 11 variables are required; in order to obtain a solution, of lowest weight, of a single function of the fourth degree, 12 variables are required, and so on.}. The first form of the question is the more simple in itself; but as the other is more immediately connected with the object in which the theory originated, I prefer to put it in the latter form.

We may apply the obliteration formula to the indefinite type and obtain the annexed Table.

\Center{Triangle of Obliteration.}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{rrrrrrrr} 1 & 1 & 1 & 1 & 1 & 1 & 1 & \ldots \\ & 2 & 3 & 4 & 5 & 6 & 7 & \ldots \\ & & 6 & 15 & 29 & 49 & 76 & \ldots \\ & & & 36 & 210 & 804 & 2449 & \ldots \\ & & & & 876 & 24570 & 401134 & \ldots \\ & & & & & 408696 & 246382080 & \ldots \\ & & & & & & 83762796636 & \ldots \\ & & & & & & & \ldots \\ & & & & & & & \ldots \\ & & & & & & & \ldots \end{array}\] \NFolio{S4}{542}The degree of the equation sufficient to allow
\[2,\quad 3,\quad 4,\quad 5,\quad 6,\quad 7,\quad \ldots\]
consecutive terms following the first to be removed by a solution of \emph{minimum weight} of the auxiliary equations, will be the continued sum of
\[1,\quad 2,\quad 6,\quad 36,\quad 876,\quad 408\ 696,\quad 83\ 762\ 796\ 636,\quad \ldots\]
each increased by 2, that is,
\[3,\quad 5,\quad 11,\quad 47,\quad 923,\quad 409\ 619,\quad 83\ 763\ 206\ 255,\quad \ldots\]
These numbers up to 923 agree with those found by Hamilton (\emph{Report}, p. 346), the two last have been calculated here probably for the first time.\par\endgroup

It would be too arduous a task to seek to give a much further extension to the table inasmuch as each successive term in the series 1, 2, 6, 36, \(\ldots\) is a fraction converging to \(\frac{1}{2}\) of the square of the preceding term. This becomes obvious from inspection of the series formed by dividing each number in the above series by the square of the one before it; we thus obtain the fractions:
\[\frac{4}{1}\Sic{402},\quad \frac{6}{4},\quad \frac{36}{36},\quad \frac{876}{1296},\quad \frac{408696}{767376},\quad \frac{83762796636}{167032420416},\]
which are continually diminishing.

But if we call two successive and infinitely distant rows of the Triangle of Obliteration
\[\begin{gathered} \begin{matrix} a & b & \ldots \\ & B & \ldots, \end{matrix} \\ B=\frac{a^2+a}{2}+b. \end{gathered}\]
Hence \(\frac{B}{a^2}\) converges to \(\frac{1}{2}+\frac{b}{a^2}\) which is always greater than \(\frac{1}{2}\). Moreover \(\frac{b}{a^2}\), calculated for the successive values as far as the table extends, will be seen to be a continually decreasing fraction and assuming (what awaits exact proof) that it eventually vanishes, \(\frac{B}{a^2}\) must converge to \(\frac{1}{2}\).

The successive values of \(\frac{b}{a^2}\) for the different rows are
\[\frac{3}{4},\quad \frac{15}{36},\quad \frac{210}{1296},\quad \frac{24570}{767376},\quad \frac{246382080}{167032420416}.\]
Inverting these fractions the values, to the nearest integer, become 1, 2, 6, 31, 678, so that there can be no doubt of the truth of the law that the asymptotic value of the square of\Sic{403} each term divided by the square of its antecedent is \(\frac{1}{2}\).

\NFolio{S4}{543}Moreover the numbers last found themselves obviously obey a parallel law to that of the original series which raises a presumption that it may be possible to obtain an exact expression for the general term in the original series or even in the Obliteration Table in its entirety. But be that as it may, as evidently the asymptotic law is equally true for the sums of the terms in the first diagonal as for the terms themselves, we arrive at the interesting fact that if \(\Phi(i)\) is the minimum degree of an equation from which \(i\) consecutive terms immediately following the first can be removed, \(2\Phi(i+1)\) converges to a ratio of equality with \(\Phi(i)^2\) when \(i\) increases indefinitely.

The minimum number of letters thus found is we see a minimum, at all events in this sense that the \emph{method employed} to obtain a solution is inapplicable if that number of letters be reduced. In the words of Jerrard as quoted by Hamilton (\emph{Report}, pp. 326, 327) “to discover \(m-1\) ratios of \(m\) disposable quantities,
\[a_1,\quad a_2,\quad \ldots\quad a_m\]
which shall satisfy a given system of \(h_1\) rational and integral and homogeneous equations of the first degree
\[A'=0,\quad A''=0,\quad \ldots\quad A^{(h_1)}=0,\]
\(h_2\) such equations of the second degree
\[B'=0,\quad B''=0,\quad \ldots\quad B^{(h_2)}=0,\]
\(h_3\) of the third degree
\[C'=0,\quad C''=0,\quad \ldots\quad C^{(h_3)}=0,\]
and so on, as far as \(h_t\) equations of the \(t\)th degree
\[T'=0,\quad T''=0,\quad \ldots\quad T^{(h_t)}=0\]
\emph{without being obliged, in any part of the process, to introduce any elevation of degree by elimination.}”

But this definition may be superseded by another in which only the intrinsic character of the result arrived at is in question, and not the particular method pursued to reach it.

Let us agree to consider all equations of the same degree to have the same weight and that this weight is infinitely greater than that of an equation of any lower degree. The weight of a system of equations to be regarded as the sum of the weights of the equations which it contains.

We may, extending but not altering the meaning previously attached to the word “solution,” call the \emph{ensemble} of the equations to be solved in order to obtain any solution of the given system a solution thereof. If now a system of equations is given in number and in the degree of each, and each equation is supposed to be the most general of its kind, but the number of variables in the system is left disposable, it is easy to see that the above \NFolio{S4}{544}process, when it is practicable, leads to a solution of the lowest weight, so that no increase in the number of letters will have any effect in diminishing the weight of the solution, whatever may be the process employed to obtain it. Thus the numbers given by the linear method are \emph{minima} in regard to solutions of the \emph{lowest weight}.

We may however suppose another and more natural condition attached to the solution to be obtained; let \(n\) be the highest degree of any equation in a given general system proposed for solution; we know that it is impossible to avoid the solution of one or more equations of the \(n\)th degree. We may therefore propose to ourselves the problem of determining what is the least number of letters necessary in order that no equation in the solution shall be of a degree exceeding \(n\). The minimum thus obtained will in general be inferior to the minimum required for obtaining a solution of the lowest weight, and to arrive at it in any particular case it becomes necessary to make use of the Lemma in its general form which introduces the notion of alliances above the first order. Hamilton has not touched upon this part of the subject except in a single case which it was impossible to overlook: namely, where he considers the problem of taking away four consecutive terms from the general equation of the tenth or any higher degree.

The process we have seen leads to the conclusion that as many letters are required as are needed for the solution of two quadratics and seven linear equations. The solution of one biquadratic equation in the application of the process being indispensable, he felt the absurdity (if I may use the word) of stickling at the introduction of one biquadratic more, the use of which has the effect of lowering the minimum from 11 to 10. See \emph{Report of British Association}, 1836, p. 326.

The linear method however or theory of solutions of lowest weight enjoys this prerogative that the reduction formulae are of a purely algebraical kind, whereas when the other condition above referred to is introduced, questions of numerical equality and inequality have to be considered and the theory ceases to be strictly algebraical. In what follows therefore I shall confine myself to the only case of any particular interest, namely, that which arises from the original problem of removing any given number of consecutive terms (immediately following the first) from an algebraical equation.

We may accept as the general condition to be observed that the degree of no equation appearing in the solution of a system of equations shall exceed the highest degree which must perforce figure in such solution, that is, the highest degree in the system of equations to be solved. In the case then of \(n\Sic{404}\) equations of the successive degrees 1, 2, 3, \(\ldots\) \(i\) the condition will be that no equation in the solution shall be of a higher degree than \(i\).

\NFolio{S4}{545}Thus, for example, if we look back to the easy case of a quaternary succession of such terms to be removed, we find that the problem reduces itself to finding the number of letters required to obtain a line-solution of the system whose type is 1, 1, 1, and that again to finding the number of letters required to obtain a line-solution to its augmented emanant 2, 4, that is, a system of 2 quadratic and 4 linear solutions, that is, a point solution of the completed emanant to this system which will be of the type 2, 7. The condition imposed here is that no equation shall appear of a higher degree than a biquadratic. Consequently subject to this condition the number of letters required to solve a system of one linear, one quadratic, and one cubic equation, is that sufficient for the plane-solution of a system of 7 linear equations, that is, 10, which is less by 1 than the number required in order to obtain a solution of the same system which shall be of the lowest weight.

It might at first sight be supposed that in general the introduction of solutions involving 2 or more parameters would lead to a very considerable reduction of the numbers found in the obliteration table; this however is not the case, the reduction in the values obtained by this extended method bears in general a very small ratio to the number reduced. This is a consequence of the following rule:---

In passing from the point solution of a system to a solution of any kind with a reduced type, the reduction is effected by \emph{segregating} a certain number \(i\) of the given equations and obtaining a solution of the remainder which shall contain \(i\) arbitrary parameters.

Now it will be found that the \emph{literant} (by which I mean the number of letters sufficient for the solution) will never be diminished by any other kind of segregation than what may be termed an \emph{external segregation}\Fn{Imagine the type of a set of equations to be represented by a broad ribbon, in which each group of equations of the same degree is represented by a band of a distinct colour occupying as many units of space as there are units in the group. The legitimate process of segregation will then consist in dividing the band into two, obeying the same conditions as the original one, and the rule of “external segregation” amounts to saying that this separation must be effected by a single straight cut so that no middle portion is to be cut out. \NPar According to this (which is a perfectly natural) representation the rule of external segregation may in the language of logic be described as the rule of the \emph{excluded middle}. Thus, for example, suppose we wish to find the smallest number of variables required for the solution of a system of equations of which the type is 1, 1, 1, 0 without solving an equation beyond the 8th degree. The number required may be made equal to (cf. p. 547) \[.[1, 1, 0]\text{ or to }:[1, 0, 0].\] But \[.[1, 1, 0]=[1, 2, 3]=:[3],\] and \[:[1, 0, 0]=[1, 2, 5]=:[5].\] Thus the simultaneous segregation of the equations of the 4th and 2nd degrees \emph{contrary to the rule} not only raises the weight of the solution but also increases the number of variables required in the given system in order that the solution may be possible. \NPar As a consequence of this rule it may easily be seen (in the problem of determining the minimum degree of the equation required for taking away \(i\) consecutive terms without any equation in the solution exceeding the \(i\)th degree) that the occasion can never arise in the act of segregation to take account of any other numerical equalities and inequalities than one or the other of the two following \[q^i=\text{ or }<n,\quad q^i(q-1)^j=\text{ or }<n.\]}.

\NFolio{S4}{546}Let \(f\), \(g\), \(\ldots\) \(k\), \(l\) be the type of the system of equations segregated, this will have no effect in diminishing the literant unless \(f\), \(g\), \(\ldots\) \(k\) are the initial numbers of the type of the given system, in such case I call the segregation \emph{external}.

Thus in starting with a system of the type 1, 1, \(\ldots\) 1, 1 the first act of segregation must consist in setting apart the equation of the highest degree and finding a line-solution of the system thus reduced. Suppose, to fix the ideas, that the highest degree is 6 and that we have arrived in the course of the deduction at a system of linear, quadratic, and cubic equations denoted by the type \(m\), \(n\), \(p\).

So far as regards observance of the limit 6 for the highest degree in any substituted system, it would be permissible to segregate one cubic and one quadratic, but according to the rule of external segregation this will not be profitable (it will in general be quite the reverse unless \(m=1\)) and so in general.

Let us now proceed to obtain the literant required for the point-solution of a sequence of \(i\) equations of all degrees from 1 to \(i\) subject to the condition that no auxiliary system shall contain an equation of degree higher than \(i\) for the values \(i=5,\penalty300  6,\penalty300  7,\penalty300  8\) which is as far as the table of obliteration extends. The rule teaches that this is the same as the literant of a line-solution of a system of \(i-1\) equations whose degrees extend from 1 to \(i-1\).

It will be useful in what follows to obtain a general formula for the plane-literant of a system of \(i\) quadratics denoted by the type \(i\), 0.

Let us signify by a symbol consisting of a type preceded by \(q\) points the literant to the form of solution containing \(q\) parameters of the system to which the type refers.

Then calling the plane-literant for \([i, 0]\) \(v_i\), we have by virtue of the Lemma
\[\begin{aligned} v_i &=:[i, 0]=[i\Sic{405}-2, 2i+2]=v_{i-2}+2i+2, \\ v_1 &=:[1, 0]=.[1, 2]=.[4]=6, \\ v_2 &=:[2, 0]=.[2, 3]=.[1, 6]=[8]=9. \end{aligned}\]

Hence by integrating \(v_i-v_{i-2}=2i+2\) we shall easily obtain:
\[\begin{aligned} v_{2q} &=2q^2+4q+3, \\ v_{2q-1} &=2q^2+2q+2. \end{aligned}\]
In treating of the literant to \([1,\penalty300  1,\penalty300  1,\penalty300  1,\penalty300  1,\penalty300  1,\penalty300  1,\penalty300  1]\) it will be convenient to find \NFolio{S4}{547}the value of \(\vdots[i, 0, 0]\) the general expression of which rid of exponentials will give rise to 3 cases.

Not being desirous of encumbering this memoir with formulae, and as we shall only have occasion to consider a single case of these formulae, I adjourn the calculation until we know what the form is of \(i\) in regard to 3 in the case to be calculated, and shall obtain the value of \(\vdots[i, 0, 0]\) for that case alone.

I will now consider in succession the \emph{literants} denoted by
\[.[1, 1, 1, 1]\quad .[1, 1, 1, 1, 1]\quad .[1, 1, 1, 1, 1, 1]\quad .[1, 1, 1, 1, 1, 1, 1]\]
subject to the conditions of the solution containing no equation of a degree higher than the 5th, 6th, 7th, 8th respectively
\[\begin{aligned} .[1, 1, 1, 1] &=.[2, 3, 5]=.[1, 5, 11]=.[6, 18] \\ &=:[4, 25]=25+2.2^2+4.2+3=44. \end{aligned}\]
This is the literant for the solution of minimum highest degree and is 3 units less than 47, the literant for the solution of lowest weight.

It will be observed that \(.[6, 18]\) has been expressed in the course of the deduction by \(:[4, 25]\) instead of \(.[5, 25]\). In fact \(.[6, 18]=[6, 25]\) and this latter according as we segregate 1 or 2 of the quadratics is expressible by \(.[5, 25]\) or by \(:[4, 25]\).

The expression \(.[6, 18]\) might have been obtained immediately from the triangle of obliteration
\[\begin{array}{rrrrr} 1 & 1 & 1 & 1 & \ldots \\ & 2 & 3 & 4 & \ldots \\ & & 6 & 15 & \ldots \\ & & & . & \ldots \end{array}\]
by simply substituting \(1+2+15\) for 18. (It is worth noticing that in the table of obliteration after the 2nd line every initial number in any line ends with 6 and after the 3rd line every second number in each line ends with 0.)

So in like manner observing that \(1+2+6+210=219\), we have
\[.[1, 1, 1, 1, 1]=.[36, 219]\]
which must have been \emph{led up to} from
\[[1, 36, 219].\]
Hence
\[\begin{aligned} .[1, 1, 1, 1, 1] &=.[1, 35, 182]=[1, 36, 219]=:[35, 219] \\ &=219+2.18^2+2.18+2=905 \end{aligned}\]
which is 18 units less than the corresponding literant of lowest weight 923. Similarly observing that
\[\begin{gathered} 1+2+6+36+24\ 570=24\ 615, \\ .[1, 1, 1, 1, 1, 1]=:[875, 24\ 615]=24\ 615+2(438)^2+2(438)+2=409\ 181 \end{gathered}\] \NFolio{S4}{548}which is 438 less than the corresponding literant of lowest weight 409 619. In like manner calling
\[\begin{gathered} 246\ 382\ 080+876+36+6+2+1=246\ 383\ 175=s, \\ .[1, 1, 1, 1, 1, 1, 1]=s+:[408\ 695, 0]=[408\ 695, 0]+t=\vdots[408\ 692, 0]+t \end{gathered}\]
where
\[t=s+2\times 408\ 695+2=247\ 200\ 567.\]
Here
\[408\ 695\equiv 2\text{ [mod. 3].}\]
But in general
\[\begin{aligned} &\vdots[3q+2, 0]=\vdots[3q-1, 0]+9q+9 \\ &=\vdots[2, 0]+9\{(q+1)+q+(q-1)+\ldots+2\} \\ &=\vdots[2, 0]+\frac{9(q^2+3q)}{2}=\frac{9q^2+27q+24}{2}\FnM{en430} \\ &=\frac{(3q+2)^2+5(3q+2)}{2}+5. \end{aligned}\]\FnT{en430}{For \(\vdots[2, 0]=[2, 9]=:[9]=12\).}

Therefore
\[\begin{aligned} .[1, 1, 1, 1, 1, 1, 1] &=t+5+(204\ 346)(408\ 697) \\ &=247\ 200\ 572+83\ 515\ 597\ 162 \\ &=83\ 762\ 797\ 734. \end{aligned}\]
This number is the minimum degree of equation which admits of 8 of its terms being removed without solving any equation above the 8th degree in the same sense as 5 is the minimum degree of equation from which 3 terms can be removed without solving an equation above the 3rd degree.

The Hamiltonian numbers corresponding to the solutions of lowest weight, have been found to be
\[3,\quad 5,\quad 11,\quad 47,\quad 923,\quad 409\ 619,\quad 83\ 763\ 206\ 255\]
the reduced numbers due to the introduction of planar and hyperplanar solutions
\[3,\quad 5,\quad 10,\quad 44,\quad 905,\quad 409\ 181,\quad 83\ 762\ 797\ 734,\]
the differences are
\[1,\quad 3,\quad 18,\quad 438,\quad 408\ 521.\]
The ratio of these last numbers to the numbers above them constituting a rapidly decreasing series, it is obvious that the “asymptotic law” will remain good for the second as well as for the first line of numbers: so that if \(\phi(i)\) expresses the minimum degree of an equation from which \(i\) terms can be abstracted without solving an equation above the \(i\)th degree, \(\frac{2\phi(i+1)}{\phi(i)^2}\) will continually decrease towards and finally (when \(i\) is infinite) coincide with unity.

I have already defined the weight of a solution. According to analogy (as, for example, in the case of a given symmetric function \(\Sigma a^\alpha.b^\beta.c^\gamma\ldots\)) the degree of the equation of highest degree in a solution may be termed its \emph{order}.

\NFolio{S4}{549}Thus then the two first series of numbers which have been given express the first of them the literant of the solution of lowest \emph{weight}, the second the literant of the solution of lowest \emph{order}. The numbers in the first series up to 923 and in the second series up to 10 appear in Hamilton's Report, all the others are here presented (it is believed) for the first time.

A solution is of course to be understood to mean a \emph{non-simultaneous} but \emph{not independent} system of equations from which a solution of a given system of equations may be derived. The equations in the solution-system form an arborescence or a ramification of consecutive systems, meaning thereby that the solution of any one of them depends upon a successive process of substitution of values of variables deduced from equations which precede it in such ramification. Some of the simpler of these arborescences I propose to \emph{delineate} graphically in a subsequent communication.

Invited to participate in the centenary number of the leading Mathematical Journal in the world, it occurred to me that compatibly with my feeble means no more suitable contribution could be made than one which at the same time celebrates the centenary of the discovery due to the long and persistently ignored author of the method which it is the object of this memoir to elucidate and extend. I offer it (an aloe-flower of 100 years' growth) as a tardy Bessarabian “satisfaction to the Manes of” Bring.

\UnitStart{50}{PAPER 50}{50. On a Discovery by Mr. James Hammond Concerning a Certain Series of Numbers That Occur in the Theory of the Tschirnhausen Transformation}
\NFolio{S4}{550}\PaperTitle{On a Discovery by Mr. James Hammond Concerning a Certain Series of Numbers That Occur in the Theory of the Tschirnhausen Transformation}
\SourceLine{\emph{Comptes Rendus}, \textsc{civ}. (1887), pp. 1228--1231.}
We may set ourselves the following problem:

\emph{Given a quantic, make it vanish by expressing each variable as a homogeneous linear function of two variables.}

If the number of variables in the quantic is large enough, whatever its degree \(n\), the problem can be solved by means of an auxiliary system of equations such that in solving the system we never have to solve an equation of degree higher than \(n\).

Calling \(N\) the minimum number of variables needed for this to be possible, we are led to the question: \emph{find the value of \(N\) for a given value of \(n\).}

For example, when \(n=2\), it is clear that \(N\) is 4.

When \(n=3\), we can prove that \(N\) is 6; when \(n=4\), \(N=11\), and so on.

But we can impose a more stringent condition on the character of the auxiliary system of equations, with the effect of increasing the minimum value \(N\). We may require that the type of the auxiliary system of equations be \emph{as simple as possible} or, as I prefer to say, be of \emph{minimum weight}. The weight of an equation depends only on its degree \(i\) and may be taken as \(\rho^i\), where \(\rho\) is an indefinitely large constant. Moreover, the weight of a system of equations may be defined as the sum of the weights of the individual equations it contains.

We thus have an exact criterion for deciding which of two systems has the lower weight. The term \emph{minimum weight} is free of all ambiguity, and we know what is meant by the simplest system of equations out of any number of such systems.

\NFolio{S4}{551}With the first definition of \(N\), its successive values will be
\[3,\quad 4,\quad 6,\quad 11,\quad 45,\quad 906,\quad 409182,\quad 83762797735,\quad \ldots..\]

By imposing the more stringent condition, we get the less transcendental series
\[3,\quad 4,\quad 6,\quad 12,\quad 48,\quad 924,\quad 409620,\quad 83763206256,\quad \ldots,\]
whose terms I shall call \(E_0\), \(E_1\), \(E_2\), \(E_3\), \(\ldots\).

By diminishing these last numbers by unity, we get the series of numbers
\[2,\quad 3,\quad 5,\quad 11,\quad 47,\quad 923,\quad 409619,\quad 83763206255,\quad \ldots,\]
the first six of which were computed by Hamilton (see \emph{Report of 6th Meeting of British Association}, pp. 346--7, 1837).

Hamilton showed, in fact, that if the degree of an algebraic equation is taken successively as 2, 3, 5, 11, 47, \(\ldots\), we can transform it by the method known as \emph{Tschirnhausen's} into another in which 1, 2, 3, 4, 5, \(\ldots\) consecutive terms after the first are missing, without having to solve any equation above the degrees 1, 2, 3, 4, 5, \(\ldots\) respectively.

I add that the system of auxiliary equations reached by his method will be \emph{of the simplest possible type}. If in removing \(i\) consecutive terms we wanted to impose only the condition that no equation of degree higher than \(i\) need be solved, then instead of the numbers 2, 3, 5, 11, 47, \(\ldots\), we would have the more transcendental numbers 2, 3, 5, 10, 44, \(\ldots\). It is the series 2, 3, 5, 11, 47, \(\ldots\) that I call \emph{Hamilton's numbers} and denote by \(H_0\), \(H_1\), \(H_2\), \(H_3\), \(H_4\), \(\ldots\). To find them (or rather their differences) by Hamilton's method, we have to construct a triangle of numbers (\emph{see} my memoir in the \emph{Journal de Kronecker}, vol. c. p. 477).

My collaborator, Mr. James Hammond, has found a very beautiful theorem for deriving the \(N\) directly and successively from one another without introducing any extraneous numbers.

Using \(\beta_r(q)\) to denote \(\frac{q(q-1)\ldots(q-r+1)}{1.2\ldots r}\), he found the truly remarkable formula
\[H_i=2+\beta_2(H_{i-1})-\beta_3(H_{i-2})+\beta_4(H_{i-3})-\ldots..\]

To this theorem I add, as a corollary, a formula for the series of numbers \(E\) (which are nothing but the numbers \(H\), each increased by unity), valid for all values of \(r\) greater than unity:
\[\beta_0(E_r)-\beta_1(E_{r-1})+\beta_2(E_{r-2})-\ldots+(-)^r\beta_r(E_0)=0,\]
that is,
\[E_{r-1}=1+\beta_2(E_{r-2})-\beta_3(E_{r-3})+\ldots+(-)^r\beta_r(E_0).\]
\NFolio{S4}{552}For example,
\[\begin{aligned} & 1-\frac{4}{1}+\frac{3.2}{1.2}=0, \\ & 1-\frac{6}{1}+\frac{4.3}{1.2}-\frac{3.2.1}{1.2.3}=0, \\ & 1-\frac{12}{1}+\frac{6.5}{1.2}-\frac{4.3.2}{1.2.3}=0, \\ & 1-\frac{48}{1}+\frac{12.11}{1.2}-\frac{6.5.4}{1.2.3}+\frac{4.3.2.1}{1.2.3.4}=0, \\ & 1-\frac{924}{1}+\frac{48.47}{1.2}-\frac{12.11.10}{1.2.3}+\frac{6.5.4.3}{1.2.3.4}=0. \end{aligned}\]

It was by the method of generating functions that Mr. Hammond succeeded in establishing this scale of relation between Hamilton's numbers. Hamilton himself obviously had not the slightest inkling that any such scale existed.

If we take the differences of Hamilton's numbers, we get the series 1, 2, 6, 36, 876, \(\ldots\), whose terms we may call \(h_1\), \(h_2\), \(h_3\), \(h_4\), \(h_5\), \(\ldots\). We already knew by proof that \(h_{i+1}\div h_i^2\) is greater than \(\frac{1}{2}\) for every finite value of \(i\), and with moral certainty that this ratio becomes \(\frac{1}{2}\) when \(i\) is infinite. With Mr. Hammond's formula we can give a rigorous proof of this last fact and at the same time establish the new theorem: \emph{\(H_{i+1}\div H_i^2\) is less than \(\frac{1}{2}\) for every finite value of \(i\) greater than unity, and equal to \(\frac{1}{2}\) when \(i\) is infinite.}

\UnitStart{51}{PAPER 51}{51. On Hamilton's Numbers}
\NFolio{S4}{553}\PaperTitle{On Hamilton's Numbers}
\SourceLine{\emph{Philosophical Transactions of the Royal Society of London}, \textsc{clxxviii}. (1887), pp. 285--312; \textsc{clxxix}. (1888), pp. 65--71.}
\Center{\textsc{By J. J. Sylvester and James Hammond.}}
\Head{\textsc{Introduction.}}
\textsc{In} the year 1786 Erland Samuel Bring, Professor at the University of Lund in Sweden, showed how by an extension of the method of Tschirnhausen it was possible to deprive the general algebraical equation of the 5th degree of three of its terms without solving an equation higher than the 3rd degree. By a well-understood, however singular, academical fiction, this discovery was ascribed by him to one of his own pupils, a certain Sven Gustaf Sommelius, and embodied in a thesis humbly submitted to himself for approval by that pupil, as a preliminary to his obtaining his degree of Doctor of Philosophy in the University\Fn{Bring's “Reduction of the Quintic Equation” was republished by the Rev. Robert Harley, F.R.S., in the \emph{Quarterly Journal of Pure and Applied Mathematics}, vol. \textsc{vi}. 1864, p. 45. The full title of the Lund Thesis, as given by Mr Harley (see \emph{Quart. Journ. of Math.}, pp. 44, 45) is as follows: “B. cum D. Meletemata quaedam mathematica circa transformationem aequationum algebraicarum, quae consent. Ampliss. Facult. Philos. in Regia Academia Carolina Praeside D. Erland Sam. Bring, Hist. Profess. Reg. \& Ord. publico Eruditorum Examini modeste subjicit Sven Gustaf Sommelius, Stipendiarius Regius \& Palmcrentzianus Lundensis. Die \textsc{xiv} Decemb., \textsc{mdcclxxxvi}, L.H.Q.S.---Lundae, typis Berlingianis.”}. The process for effecting this reduction seems to have been overlooked or forgotten, and was subsequently rediscovered many years later by Mr Jerrard. In a memoir contained in the \emph{Report of the British Association}, for 1836, Sir William Hamilton showed that Mr Jerrard was mistaken in supposing that the method was adequate to taking away more than three terms of the equation of the 5th degree, but supplemented this somewhat unnecessary refutation of a result known \emph{à priori} to be impossible, by an extremely valuable discussion of a question raised by Mr Jerrard as to the number of variables required in order that any system of equations of given degrees in those variables shall \NFolio{S4}{554}admit of being satisfied without solving any equation of a degree higher than the highest of the given degrees.

In the year 1886 the senior author of this memoir showed in a paper in Kronecker's (better known as \emph{Crelle's}) \emph{Journal} that the trinomial equation of the 5th degree, upon which by Bring's method the general equation of that degree can be made to depend, has necessarily imaginary coefficients except in the case where four of the roots of the original equation are imaginary, and also pointed out a method of obtaining the absolute minimum degree \(M\) of an equation from which any given number of specified terms can be taken away subject to the condition of not having to solve any equation of a degree higher than \(M\)\Fn{For instance, an equation of not lower than the 905th degree may be transformed into another of that degree, in which the 2nd, 3rd, 4th, 5th, 6th, 7th, terms are all wanting, by means of the successive solution of a ramificatory system of equations, of no one of which the degree exceeds 6, whereas by the Jerrard-Hamiltonian method this transformation could not be effected for the general equation of degree lower than the 6th Hamiltonian Number, namely, 923. So for the analogous removal of 5 consecutive terms the inferior limit of degree of the equation to be transformed would be 47 by the one method, but 44 (the lowest possible) by the other. In the case of 4 consecutive terms Hamilton could not avoid being aware that 11, the 4th number which I have named after him, might be replaced by 10, as the lowest possible inferior limit of the equation to be transformed.}. The numbers furnished by Hamilton's method, it is to be observed, are not minima unless a more stringent condition than this is substituted, namely, that the system of equations which have to be resolved in order to take away the proposed terms shall be the simplest possible, that is, of the lowest possible weight and not merely of the lowest order; in the memoir in \emph{Crelle}, above referred to, the author has explained in what sense the words weight and order are here employed. He has given the name of Hamilton's Numbers to these relative minima (minima, that is, in regard to weight) for the case where the terms to be taken away from the equation occupy consecutive places in it, beginning with the second.

Mr James Hammond has quite recently discovered by the method of generating functions a very simple formula of reduction, or scale of relation, whereby any one of these numbers may be expressed in terms of those that precede it: his investigation will be found in the second section of this paper, and constitutes its most valuable portion. The principal results obtained by its senior author, consequential in great measure to Mr Hammond's remarkable and unexpected discovery, refer to the proof of a theorem left undemonstrated in the memoir in \emph{Crelle} above referred to, and the establishment of certain other asymptotic laws to which Hamilton's Numbers and their differences are subject, by a mixed kind of reasoning, in the main apodictic, but in part also founded on observation\Fn{In the 3rd section, communicated to the Society after the 1st and 2nd had gone to press, the empirical element is entirely eliminated, and the results reduced to apodictic certainty.}. It thus \NFolio{S4}{555}became necessary to calculate out the 10th Hamiltonian Number, which contains 43 places of figures. The highest number calculated by Hamilton (the 6th) was the number 923, which comes third in order after 5 (the Bring Number), 11 and 47 being the two intervening numbers. It is to be hoped that some one will be found willing to undertake the labour (considerable, but not overwhelming) of calculating some further numbers in the scale.

The theory has been “a plant of slow growth.” The Lund Thesis, of December 1786 (a matter of a couple of pages), Hamilton's Report of 1836, with the tract of Mr Jerrard therein referred to, and the memoir in \emph{Crelle}, of December 1886, constitute, as far as we are aware, the complete bibliography of the subject up to the present date.

\Head{§ 1. \emph{On the Asymptotic Laws of the Numbers of Hamilton and their Differences.}}
Consider the following Table:---
\[\begin{array}{rrrrrrrrr} 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & \ldots \\ & 1 & 1 & 1 & 1 & 1 & 1 & 1 & \ldots \\ & & 2 & 3 & 4 & 5 & 6 & 7 & \ldots \\ & & & 6 & 15 & 29 & 49 & 76 & \ldots \\ & & & & 36 & 210 & 804 & 2449 & \ldots \\ & & & & & 876 & 24570 & 401134 & \ldots \\ & & & & & & 408696 & 246382080 & \ldots \\ & & & & & & & 83762796636 & \ldots \\ & & & & & & & & \ldots \\ & & & & & & & & \ldots \end{array}\]

Any line of figures, say \(p\), \(q\), \(r\), \(s\), \(t\), \(\ldots\) \(\theta\), in the Table being given, to form the subsequent line \(q_1\), \(r_1\), \(s_1\), \(t_1\), \(\ldots\) \(\theta_1\), we write
\[\begin{aligned} q_1 &=\frac{p(p+1)}{1.2}+q, \\ r_1 &=\frac{p(p+1)(2p+1)}{1.2.3}+pq+r, \\ s_1 &=\frac{p(p+1)(p+2)(3p+1)}{1.2.3.4}+\frac{p(p+1)}{1.2}q+pr+s, \\ t_1 &=\frac{p(p+1)(p+2)(p+3)(4p+1)}{1.2.3.4.5}+\frac{p(p+1)(p+2)}{1.2.3}q+\frac{p(p+1)}{1.2}r+ps+t, \\ \hdotsfor{2} \\ \theta_1 &=\frac{p(p+1)\ldots(p+i-1)(ip+1)}{1.2.3\ldots(i+1)}+\frac{p(p+1)\ldots(p+i-2)}{1.2.3\ldots(i-1)}q+\ldots+\theta. \end{aligned}\]

\NFolio{S4}{556}If we call the \(n\)th term of the \(m\)th line \([m, n]\), the general law of deduction may be expressed by the formula
\[[m+1, n]=-B_{n+1}([m, 1]-1)+\sum_{i=0}^{i=n}[m, n+1-i]B_i[m, 1],\]
where \(B_ik\) means the coefficient of \(z^i\) in \((1-z)^{-k}\).

The negative term \(-B_{n+1}([m, 1]-1)\), it may be noticed, arises from decomposing the first term of \([m+1, n]\), as given by the original formulæ, into two parts, of which it is one. Thus, for example,
\[\frac{p(p+1)(p+2)(p+3)(4p+1)}{1.2.3.4.5}\]
is changed into
\[-\frac{(p-1)p(p+1)(p+2)(p+3)}{1.2.3.4.5}+\frac{p(p+1)(p+2)(p+3)}{1.2.3.4}p.\]

The numbers in the hypothenuse of this infinite triangle, namely,
\[\begin{aligned} & 1, 1, 2, 6, 36, 876, 408696, 83762796636, 3508125906207095591916, \\ & 6153473687096578758445014683368786661634996, \ldots, \end{aligned}\]
are what I call the Hamiltonian Differences, or Hypothenusal Numbers\Fn{The other numbers of the “triangle,” whose properties it may be some day desirable to investigate, may be termed co-hypothenusal numbers of \emph{order} measured by their horizontal distance from the hypothenuse---their vertical distance below the top line denoting their \emph{rank}. In the sequel the development is given of the half of a hypothenusal number (of the first order) in a descending series of powers (with fractional indices) of the half of its antecedent, the coefficients in the principal part of such series being (not, as might have been the case, functions of the rank, but) absolute constants. These may be termed the hypothenusal constants. The values of the first four of them are shown to be 1, \(\frac{4}{3}\), \(\frac{11}{18}\), \(\frac{10}{81}\).}; and their continued sums augmented by unity, namely,
\[\begin{aligned} & 2, 3, 5, 11, 47, 923, 409619, 83763206255, 3508125906290858798171, \\ & 6153473687096578758448522809275077520433167, \ldots, \end{aligned}\]
are what I call the Hamiltonian Numbers. The two latter of these have been calculated by means of Mr Hammond's formula, presently to be mentioned, and the corresponding Hypothenusal Numbers deduced from them by simple subtraction. Their connection with the theory of the Tschirnhausen Transformation will be found fully explained in my memoir on the subject in Vol. \textsc{c}. of \emph{Crelle}. My present object is to speak of the numbers as they stand, without reference to their origin or application\Fn{The reader will be disappointed who seeks in Hamilton's Report any systematic deduction of the numbers which I have called after his name. He treats therein the more general question of finding the number of letters sufficient for satisfying any system of equations of given degrees by means of a certain prescribed uniform process whereby the necessity is obviated of solving any equation of a higher degree than the highest one of the given equations, and among, and mixed up with, other examples considers systems of equations of degrees 1, 2, 3; 1, 2, 3, 4; 1, 2, 3, 4, 5; 1, 2, 3, 4, 5, 6; for which the minimum numbers of letters required to make such process possible (when the equations are homogeneous) are 5, 11, 47, 923, respectively. Accordingly he has no occasion to employ the infinitely developable Triangle which gives unity and cohesion to the problem which deals with an indefinite number of equations of all consecutive degrees from 1 upwards. This triangle, which plays an important part in the systematic treatment of the problem, first appears in my memoir on the subject in the 100th volume of \emph{Crelle}. \NPar It is proper also again to notice that what I call the Numbers of Hamilton (at all events those subsequent to the number 5) are not the smallest numbers requisite for fulfilling the condition above specified. Smaller numbers will serve to satisfy that condition taken alone; but when such smaller numbers are substituted for Hamilton's the resolving equations will be less simple, inasmuch as they will contain a greater number of equations of the higher degrees than when the larger Hamiltonian numbers are employed. This distinction will be found fully explained in the memoir cited, and the smallest numbers substitutable for Hamilton's are there actually determined for \(r\) equations of degrees extending from 1 to \(r\) for all values of \(r\) up to 8 inclusive. \NPar I have added nothing (for there is nothing to be added) to the fundamental formula of Hamilton expressed by the equation \[[\lambda, \mu, \nu, \ldots \pi]=1+[\lambda-1, \lambda+\mu, \lambda+\mu+\nu, \ldots, \lambda+\mu+\nu+\ldots+\pi],\] where, supposing the letters \(\lambda\), \(\mu\), \(\nu\), \(\ldots\) \(\pi\), to be \(i\) in number, \([\lambda,\penalty300  \mu,\penalty300  \nu,\penalty300  \ldots \pi]\) means the number of letters required in order that it may be possible to satisfy, according to the process employed by Hamilton (in conformity with a certain stipulation of Jerrard), a system of \(\lambda\) equations of degree \(i\), \(\mu\) equations of degree \(i-1\), \(\nu\) equations of degree \(i-2\), \(\ldots\), \(\pi\) equations of the degree 1, without solving any single equation of a degree higher than \(i\). This formula, applied \(\lambda\) times successively, will have the effect of abolishing \(\lambda\) and causing \([\lambda,\penalty300  \mu,\penalty300  \nu,\penalty300  \ldots \pi]\) to depend on \([\mu', \nu', \ldots \pi']\), where \(\mu'\), \(\nu'\), \(\ldots\) \(\pi'\) are connected with \(\lambda\), \(\mu\), \(\nu\), \(\ldots\) \(\pi\) by means of the formulæ given at the commencement of the present paper, but where instead of the letters \(\lambda\), \(\mu\), \(\nu\), \(\ldots\) I have used the letters \(p\), \(q\), \(r\), \(\ldots\). \NPar It is presumable that the \emph{reduced} Hamiltonian numbers would be found much less amenable to algebraical treatment than the Hamiltonian numbers proper; for numerical equalities and inequalities have to be taken account of, in determining them, which have no place in the determination of the latter numbers. Hamilton, as already stated, expressly alludes to the reduction of 11 to 10, but with that exception has avoided the general question of finding the \emph{absolutely} lowest number of letters required in order that a system of equations (expressed in terms of those letters) of given degrees may admit of being satisfied without the necessity arising to solve any equation of a higher degree than the highest of the given ones.}.

\NFolio{S4}{557}The question arises as to whether it is possible to deduce the Hamiltonian Differences, or to deduce the Hamiltonian Numbers, directly in a continued chain from one another without the use of any intermediate numbers. Mr James Hammond has shown that it is possible, and has made the remarkable discovery that it is the Numbers of Hamilton, and not the Hypothenusal Numbers, which are subject to a very simple scale of relation. These being found, of course the Differences become known. This is contrary to what one would have expected. \emph{À priori}, one would have anticipated that the determination of the Hypothenusal Numbers would have preceded that of their sums.

I leave Mr Hammond to give his own account of his mode of obtaining the wonderful formula of reduction, which, by a slight modification, I find, may be expressed as follows:---Using \(E_i\) to denote the \((i+1)\)th Hamiltonian Number augmented by unity, so that \(E_0=3\), \(E_1=4\), \(E_2=6\), \(E_3=12\), \(E_4=48\), \(\ldots\); \NFolio{S4}{558}and \(\beta_im\) to signify the coefficient of \(t^i\) in \((1+t)^m\); then, for any value of \(i\) greater than unity,
\[\beta_0E_i-\beta_1E_{i-1}+\beta_2E_{i-2}-\beta_3E_{i-3}+\ldots+(-)^i\beta_iE_0=0.\]

Or in other words, writing \(\beta_0E_i=1\), \(\beta_1E_{i-1}=E_{i-1}\), and replacing \(i-1\) by \(i\),
\[E_i=1+\beta_2E_{i-1}-\beta_3E_{i-2}+\ldots+(-)^{i+1}\beta_{i+1}E_0\]
for all values of \(i\) greater than zero.

This is eminently a practical formula, as all the numerical calculations made use of to obtain any \(E\) are available for finding the \(E\) which follows. Dispensing with the symbol \(\beta\), we may deduce all the values of \(E\) successively from those that go before by means of the \emph{equivalence}
\[S=(1-t)^{E_0}+t(1-t)^{E_1}+t^2(1-t)^{E_2}+\ldots\equiv 1-2t,\]
which, by equating the powers of \(t\) on the two sides of the equivalence, gives
\[\begin{aligned} E_0 &=3, \\ E_1 &=1+\frac{3.2}{1.2}=4, \\ E_2 &=1+\frac{4.3}{1.2}-\frac{3.2.1}{1.2.3}=6, \\ E_3 &=1+\frac{6.5}{1.2}-\frac{4.3.2}{1.2.3}+\frac{3.2.1.0}{1.2.3.4}=12, \end{aligned}\]
and so on.

I use the term equivalence and its symbol in order to convey the necessary caution that the relation indicated is not one of quantitative equality; for, although the series on the left-hand side of the symbol converges for all positive values of \(t\) less than 2, it is never equal to the expression on the right-hand side except when \(t=0\). Thus, for example, when \(t\) is unity the two terms of the equivalence are 0 and \(-1\), and when \(t=\frac{1}{2}\) they are
\[2^{-E_0}+2^{-E_1-1}+2^{-E_2-2}+\ldots\text{ and }0,\text{ respectively;}\]
and for all values of \(t\) within the limits of convergence the value of the left-hand side is in excess of the value of the right-hand side of the equivalence by a finite quantity which decreases continuously as \(t\) decreases from 2 to 0, and which vanishes when \(t=0\)\Fn{Of the truth of the statement that the excess never changes sign, and continually decreases, I have scarcely a doubt, but it requires proof. Mr Hammond remarks that \[(1-t)^{E_0}+t(1-t)^{E_1}+t^2(1-t)^{E_2}+\ldots+t^n(1-t)^{E_n}=(1-2t)+t^2(1-t)^{E_n-2}F_n(t)-t^{n+1}(1-t)^{E_n-1},\] where \(F_n(t)\) is positive for all positive values of \(t\). Probably a proof of the point in question might be deduced from this expression, but I have not thought it necessary to investigate the matter.}.

In a word, the \emph{generating equation} is not an equation in the usual sense of the term. Conceiving each term of the series \(S\) to be expanded in ascending powers of \(t\), and like powers of \(t\) to be placed in columns under and above \NFolio{S4}{559}each other, the double sum may be taken as a vertical sum of line-sums or as a horizontal sum of column-sums, and, although for licit values of \(t\) each sum has a finite value, the two finite values are not identical, just as a double definite integral may undergo a change of value when the order of its integrations is reversed\Fn{Professor Cayley has brought under my notice a not altogether dissimilar, but perhaps less striking, phenomenon, pointed out by Cauchy, that, although the series \[1 - \frac{1}{\sqrt{2}} + \frac{1}{\sqrt{3}} - \frac{1}{\sqrt{4}} + \ldots\] is convergent, its square \[u_0^2 + (2u_0u_1) + (2u_0u_2+u_1^2) + \ldots,\] that is, \[1 - \sqrt{2} + \left(\frac{2}{\sqrt{3}}+\frac{1}{2}\right) - \ldots\] is divergent.}.

I have noticed that the value of any Hamiltonian Difference divided by the square of the preceding one was always greater than \(\frac{1}{2}\), and stated as morally certain, but “awaiting exact proof,” that this ratio ultimately becomes \(\frac{1}{2}\). By aid of Mr Hammond's formula for the numbers, I shall now be able to supply this proof, and at the same time to show that the ratio of a Hamiltonian \emph{Number} to the square of its antecedent (which, of course, converges to the same asymptotic value \(\frac{1}{2}\)) is always \emph{less} than that limit\Fn{The fortunate circumstance of the two ratios in question being always respectively less and greater than the common asymptotic value of each of them enables us to find the value of the constant in the expression \(c^{2^x}\), which is asymptotically equivalent to the half of the \(x\)th Hamiltonian or Hypothenusal Number by a method exactly analogous to that of exhaustions for finding the Archimedian constant correct to any required number of decimal places. See end of this section.}.

We must in the first place prove that in the series
\[\beta_2E_{i-1} - \beta_3E_{i-2} + \beta_4E_{i-3} - \beta_5E_{i-4} + \ldots\]
the absolute value of each term is greater than that of the one which follows it.

In proving this, I shall avail myself of the property of the Hypothenusal Numbers disclosed in the process of forming the triangle given at the outset of the memoir, namely, that \(E_i-E_{i-1}\) is greater than \((E_{i-1}-E_{i-2})^2/2\).

Let us suppose that the law to be established holds good for a certain value of \(i\). For the sake of brevity, I denote \(E_i\), \(E_{i-1}\), \(E_{i-2}\), \(E_{i-3}\), \ldots by \(N\), \(P\), \(Q\), \(R\), \ldots.

We have then
\[\begin{aligned} P-1 &= \frac{Q(Q-1)}{2} - \frac{R(R-1)(R-2)}{2.3} + \frac{S(S-1)(S-2)(S-3)}{2.3.4} - \ldots \\ N-1 &= \frac{P(P-1)}{2} - \frac{Q(Q-1)(Q-2)}{2.3} + \frac{R(R-1)(R-2)(R-3)}{2.3.4} \\ & \quad - \frac{S(S-1)(S-2)(S-3)(S-4)}{2.3.4.5} + \ldots. \end{aligned}\]

\NFolio{S4}{560}If, then, the law to be proved is true for all the consecutive terms of the upper series it will obviously be true for the second series, \emph{abstraction being made of its first term}, provided that no antecedent is less than its consequent in the series
\[\frac{Q-2}{3},\quad \frac{R-3}{4},\quad \frac{S-4}{5}, \ldots,\]
which is true \emph{à fortiori} if
\[\frac{Q}{3},\quad \frac{R}{4},\quad \frac{S}{5}, \ldots\]
continually decrease, as is obviously the case, inasmuch as
\[Q,\quad R,\quad S, \ldots\]
form a descending series.

In order, then, to establish the necessary chain of induction, it only remains to show that
\[3P(P-1)-Q(Q-1)(Q-2)\]
is positive.

Now
\[(P-Q)-\frac{(Q-R)^2}{2},\text{ and \emph{à fortiori} }P-\frac{(Q-R)^2}{2},\]
is positive for a reason previously given.

And, if in the series 3, 4, 6, 12, 48, 924, \(\ldots\) we make exclusion of the first three terms, we have always
\[R=\text{ or }<\frac{Q}{4},\]
and consequently
\[P>\frac{9Q^2}{32}\FnM{en431}.\]\FnT{en431}{The proof that the ratio of each term of the series 4, 6, 12, 48, 924, \(\ldots\) to its antecedent continually increases is too easy and too tedious to be worth setting forth in the text.}

And, since under the same condition \((P-1)/(Q-1)>4\),
\[3P(P-1)-Q^2(Q-1),\text{ and \emph{à fortiori} }3P(P-1)-Q(Q-1)(Q-2),\]
is positive if \(12P-Q^2\) is positive, which is the case, since \(P>9Q^2/32\).

Hence, since the theorem to be proved is true for the several series
\[\begin{aligned} & \text{(1)}\quad \frac{4.3}{1.2}-\frac{3.2.1}{1.2.3}, \\ & \text{(2)}\quad \frac{6.5}{1.2}-\frac{4.3.2}{1.2.3}, \\ & \text{(3)}\quad \frac{12.11}{1.2}-\frac{6.5.4}{1.2.3}+\frac{4.3.2.1}{1.2.3.4}, \\ & \text{(4)}\quad \frac{48.47}{1.2}-\frac{12.11.10}{1.2.3}+\frac{6.5.4.3}{1.2.3.4}, \end{aligned}\] \NFolio{S4}{561}it will be true universally; for in all the succeeding series the term we have called \(R\) will be higher than the term 6 in the scale 3, 4, 6, 12, 48, \(\ldots\).

Hence
\[P-1=\text{ or }<\frac{1}{2}(Q^2-Q).\]

For the initial values of \(Q\), \(P\), (namely, 3, 4)
\[P-1=\frac{1}{2}(Q^2-Q).\]

(When \(P\) represents any term beyond the first it is very easy to prove, but too tedious to set out the proof, that the sum of all the terms after the first in the series equated to \(P-1\) will be less than \(-2\); so that, except in the case stated, \(P<\frac{1}{2}(Q^2-Q)\).)

For the series 12, 48, 924, \(\ldots\) we have seen that \(P>9Q^2/32\).

Hence, for the series 48, 924, \(\ldots\),
\[Q>\frac{9R^2}{32}\text{ or }R<\sqrt{\frac{32Q}{9}}.\]

But
\[\begin{aligned} P &>\frac{Q^2-Q}{2}-\frac{R(R-1)(R-2)}{6} \\ &>\frac{Q^2-Q}{2}-\frac{R^3}{6}. \end{aligned}\]

Hence
\[P>\frac{Q^2-Q}{2}-\frac{64\sqrt{2}}{81}Q^{\frac{3}{2}},\text{ and }P<\frac{Q^2-Q}{2}.\]

Hence, when \(P\), \(Q\), are at an infinite distance from the origin,
\[\frac{P}{Q^2}=\frac{1}{2}.\]

Hence, also,
\[\frac{P-Q}{(Q-R)^2}\text{ ultimately }=\frac{P}{Q^2}=\frac{1}{2},\]
which proves the theorem left over for “exact proof” in the memoir referred to.

It is convenient to deal with the halves of the \emph{sharpened}\Fn{Numbers increased by unity may conveniently be denominated sharpened numbers, and numbers diminished by unity flattened numbers.} Numbers of Hamilton, which may be called the reduced Hamiltonian Numbers, and denoted by \(h\) with a subscript, or, when required, by \(p\), \(q\), \(r\), \(\ldots\) (the halves of \(P\), \(Q\), \(R\), \(\ldots\) respectively).

We have then
\[2p<\frac{4q^2-2q}{2},\]
or
\[\begin{gathered} p<q^2-\frac{q}{2}, \\ p>q^2-\frac{q}{2}-\frac{128}{81}q^{\frac{3}{2}}. \end{gathered}\]

\NFolio{S4}{562}We may find a closer superior limit to \(p\) in terms of \(q\) as follows---
\[P-1=\text{ or }<\frac{Q^2-Q}{2}-\frac{R(R-1)(R-2)}{6}+\frac{S(S-1)(S-2)(S-3)}{24},\]
in which inequality it may be shown by inspection up to a certain point, and after that by demonstration, the tedium of writing out or reading which I spare my readers and myself, that \(P\) may be substituted for its flattened value \(P-1\).

We have then
\[P<\frac{Q^2-Q}{2}-\frac{R^3-3R^2}{6}+\frac{S^4}{24}.\]

Let us suppose that \(S\), \(R\), are not lower in the scale of the \(E\)'s than 12, 48, respectively; so that \(P\) is not lower than \(E_6\), which is 409620.

Then, as we have previously shown,
\[Q^2<\frac{32}{9}P,\quad R^2<\frac{32}{9}Q,\quad S^2<\frac{32}{9}R.\]

Moreover, we have
\[P<\frac{1}{2}(Q^2-Q),\text{ whence it follows that }Q^2>2P+Q,\]
and, \emph{à fortiori},
\[Q^2>2P.\]

Similarly
\[R^2>2Q,\]
and
\[S^2>2R.\]

Now
\[\begin{aligned} P &<\frac{Q^2-Q}{2}-\frac{R^3}{6}+\frac{R^2}{2}+\frac{S^4}{24} \\ &<\frac{Q^2-Q}{2}-\frac{1}{6}(2Q)^{\frac{3}{2}}+\frac{1}{2}\left(\frac{32}{9}Q\right)+\frac{1}{24}\left(\frac{32}{9}R\right)^2 \\ &<\frac{Q^2}{2}-\frac{\sqrt{2}}{3}Q^{\frac{3}{2}}+\frac{23}{18}Q+\frac{1}{24}\left(\frac{32}{9}\right)^3Q, \end{aligned}\]
that is,
\[P<\frac{1}{2}Q^2-\frac{\sqrt{2}}{3}Q^{\frac{3}{2}}+\frac{13781}{4374}Q.\]

This result, expressed in terms of the reduced numbers \(p\), \(q\), takes the form
\[p<q^2-\frac{2}{3}q^{\frac{3}{2}}+\frac{13781}{4374}q,\]
and we have previously shown that
\[p>q^2-\frac{128}{81}q^{\frac{3}{2}}-\frac{q}{2},\]
at all events when \(P\) is not lower in the scale than \(E_6\).

The fraction \(\frac{128}{81}\) arises from our having substituted for \(R^3\) the inferior value \(\left(\frac{32}{9}Q\right)^{\frac{3}{2}}\); but, the higher we advance \(P\) in the scale, the nearer \(R^2\) approaches to \(2Q\), and is ultimately in a ratio of equality with it. But, if we had written \((2Q)^{\frac{3}{2}}\) for \(R^3\), the coefficient, which now stands at \(-\frac{128}{81}\), would \NFolio{S4}{563}have been \(-\frac{2}{3}\). In like manner, as \(P\) and \(Q\) are travelled on in the scale, \(R^2\) and \(S^4\) become indefinitely near to \(2Q\) and \((2R)^2\), that is, \(8Q\), so that the coefficient of \(Q\) in the superior limit approximates indefinitely near to
\[-\frac{1}{2}+1+\frac{1}{3},\text{ that is, }\frac{5}{6},\]
and the two limits of \(p\) which have been obtained become
\[\begin{gathered} q^2-\frac{2}{3}q^{\frac{3}{2}}+\left(\frac{5}{6}+\epsilon\right)q, \\ q^2-\left(\frac{2}{3}+\eta\right)q^{\frac{3}{2}}-\frac{1}{2}q, \end{gathered}\]
where ultimately \(\epsilon\) and \(\eta\) are infinitesimals\Fn{As a matter of fact, it will be found that, as soon as \(q\) and \(p\) attain the values 6, 24, \(q^2-\frac{2}{3}q^{\frac{3}{2}}\) may be taken as a superior limit. It may be noticed also, to prevent a wrong inference being drawn from the above expressions, that, as will hereafter appear, \(\eta\) is an infinitesimal of the order \(1/q^{\frac{1}{4}}\), when \(q\) is infinite.}.

Hence it follows that the ultimate value of
\[(p-q^2)\div q^{\frac{3}{2}}\text{ is }-\frac{2}{3},\]
that is,
\[\frac{2E_i-E^2_{i-1}}{E^{\frac{3}{2}}_{i-1}}=-\sqrt{\frac{8}{9}}\text{ when }i=\infty.\]

Let \(\lambda\), \(\mu\), \(\nu\), \(\ldots\) represent the halves of the Hypothenusal Numbers in the triangle given at the commencement of the paper, that is, the differences of the numbers which we have called \(p\), \(q\), \(r\), \(\ldots\).

Since
\[\begin{gathered} p=q^2-\frac{2}{3}q^{\frac{3}{2}}\text{ and }q=r^2-\frac{2}{3}r^{\frac{3}{2}}, \\ p-q=q^2-\frac{2}{3}q^{\frac{3}{2}}-q,\text{ and }q-r=r^2-\frac{2}{3}r^{\frac{3}{2}}-r. \end{gathered}\]

Obviously, therefore, as a first approximation when \(\lambda\), \(\mu\), are very advanced terms in the hypothenuse,
\[\lambda=\mu^2.\]

Let us write
\[\lambda=\mu^2+\kappa\mu^\alpha\]
for a second approximation.

Then
\[q^2-\frac{2}{3}q^{\frac{3}{2}}-q=\left(r^2-\frac{2}{3}r^{\frac{3}{2}}-r\right)^2+\kappa\left(r^2-\frac{2}{3}r^{\frac{3}{2}}-r\right)^\alpha,\]
or, \emph{neglecting} terms of lower dimensions than \(r^3\),
\[\left(r^2-\frac{2}{3}r^{\frac{3}{2}}\right)^2-\frac{2}{3}r^3\left(1-\frac{1}{r^{\frac{1}{2}}}+\frac{1}{6r}-\ldots\right)=\left(r^2-\frac{2}{3}r^{\frac{3}{2}}-r\right)^2+\kappa r^{2\alpha}.\]

Therefore
\[-\frac{2}{3}r^3=-2r^3+\kappa r^{2\alpha}.\]

Consequently
\[\alpha=\frac{3}{2}\text{ and }\kappa=\frac{4}{3}.\]

Thus, then, for the consecutive Hypothenusal Numbers \(\lambda\), \(\mu\),
\[\lambda=\mu^2+\frac{4}{3}\mu^{\frac{3}{2}}+\ldots.\]

Let
\[\lambda=\mu^2+\frac{4}{3}\mu^{\frac{3}{2}}+\theta\mu,\]
or say
\[\eta_{x+1}=\eta_x^2+\frac{4}{3}\eta_x^{\frac{3}{2}}+\rho_x\eta_x,\]
where \(\eta_x\) is the \(x\)th term in the series \(\frac{1}{2}\), 1, 3, 18, \(\ldots\).

\NFolio{S4}{564}The successive values of \(\rho_x\) and their differences are given in the annexed Table.
\[\begin{array}{|c|r|c|r|} \hline x & \eta_x & \rho_x & \Delta\rho_x \\ \hline 1 & \cdot 5 & \cdot 55719096 & \\ 2 & 1 & \cdot 66666666 & +\cdot 10947570 \\ 3 & 3 & \cdot 69059893 & +\cdot 02393227 \\ 4 & 18 & \cdot 67647909 & -\cdot 01411984 \\ 5 & 438 & \cdot 64334761 & -\cdot 03313148 \\ 6 & 204348 & \cdot 61769722 & -\cdot 02565039 \\ 7 & 41881398318 & \cdot 61139243 & -\cdot 00630479 \\ 8 & 1754062953103547795958 & \cdot 61111171 & -\cdot 00028072 \\ \hline \end{array}\]

The decimal figures following those given in \(\rho_8\), required for ulterior purposes, being 5795.

An examination of the column of differences for \(x=5,\penalty300  6,\penalty300  7,\penalty300  8\), shows that the ratios of each to the rest go on decreasing somewhat faster than their squares: this makes it almost certain that \(\rho_8-\rho_9\) will be between the 400th and 500th part of \(\cdot 000280\), and that accordingly the value of \(\rho_9\) will be \(\cdot 6111111\), \&c. I believe it is beyond all moral doubt that the ultimate value of \(\rho\) is exactly \(\frac{11}{18}\); and, indeed, it was the conviction I entertained of this being its true value, when I had calculated \(\rho_7\), that led me to undertake the very considerable labour of ascertaining the 10th Hamiltonian Number in order to deduce from it the value of \(\rho_8\). This being taken for granted\Fn{It is reduced to \emph{certainty} in the supplemental 3rd section.}, we may proceed to ascertain a further term in the asymptotic value of \(\eta_{x+1}\) expressed as a function of \(\eta_x\).

For, calling
\[\rho_x-\frac{11}{18}=\delta_x\text{ and }\sqrt[4]{\eta_x}=q_x,\]
we have
\[\begin{aligned} & \delta_6=\cdot 00658611, \\ & \delta_7=\cdot 00028132, \\ & \delta_8=\cdot 0000006047, \\ & \left.\begin{aligned} & q_6=21, \\ & q_7=452, \\ & q_8=204649, \end{aligned}\right\}\text{ neglecting decimals.} \end{aligned}\]

Thus
\[\begin{aligned} & (\delta q)_6=\cdot 1383, \\ & (\delta q)_7=\cdot 1272, \\ & (\delta q)_8=\cdot 12375. \end{aligned}\]

The value of
\[(\delta q)_6-(\delta q)_7\text{ being }\cdot 0111,\]
and of
\[(\delta q)_7-(\delta q)_8\text{ „ }\cdot 0035,\] \NFolio{S4}{565}we may feel tolerably certain, from the Law of Squares, that \((\delta q)_8-(\delta q)_9\) will be somewhere in the neighbourhood of the tenth part of \(\cdot 0035\), and accordingly that \((\delta q)_9\) is about \(\cdot 1234\), so that the probable value of \((\delta q)_\infty\) is \(\cdot 1234\ldots\).

Thus we have found
\[\eta_{x+1}=\eta_x^2+\frac{4}{3}\eta_x^{\frac{3}{2}}+\frac{11}{18}\eta_x+[\quad]\eta_x^{\frac{3}{4}}+\ldots,\]
the only moral doubt being as to the degree of closeness of propinquity of the coefficient of \(\eta_x^{\frac{3}{4}}\) to the decimal \(\cdot 1234\ldots\)\Fn{The exact value of the coefficient of \(\eta_x^{\frac{3}{4}}\), left blank in the text, is proved in section 3 to be \(\frac{10}{81}\), that is, the recurring decimal \(\cdot\dot{1}2345679\dot{0}\).}.

For the benefit of those who may wish to carry on the work, I give the following numerical results which have been employed in the preceding arithmetical determinations:---
\[\begin{aligned} & \frac{E_8(E_8-1)}{1.2}=6153473687194529702895764001115884685871706 \\ & \frac{E_7(E_7-1)(E_7-2)}{1.2.3}=97950944448414216137607200637520 \\ & \frac{E_6(E_6-1)(E_6-2)(E_6-3)}{1.2.3.4}=1173024302352295838445 \\ & \frac{E_5(E_5-1)(E_5-2)(E_5-3)(E_5-4)}{1.2.3.4.5}=5552272910184 \\ & \frac{E_4(E_4-1)(E_4-2)(E_4-3)(E_4-4)(E_4-5)}{1.2.3.4.5.6}=12271512 \\ & \frac{E_3(E_3-1)(E_3-2)(E_3-3)(E_3-4)(E_3-5)(E_3-6)}{1.2.3.4.5.6.7}=792 \end{aligned}\]
\[\begin{aligned} \eta_5\div\eta_4 &=24\cdot 33333333\ldots \\ \eta_6\div\eta_5 &=466\cdot 54794520\ldots \\ \eta_7\div\eta_6 &=204951\cdot 34925714\ldots \\ \eta_8\div\eta_7 &=41881671184\cdot 54776412\ldots \\ \eta_9\div\eta_8 &=1754062953159389842293\cdot 346657805\ldots \end{aligned}\]
\[\begin{aligned} \sqrt{\eta_4} &=4\cdot 24264068\ldots \\ \sqrt{\eta_5} &=20\cdot 92844819\ldots \\ \sqrt{\eta_6} &=452\cdot 04866994\ldots \\ \sqrt{\eta_7} &=204649\cdot 45227877\ldots \\ \sqrt{\eta_8} &=41881534751\cdot 051659567667\ldots \end{aligned}\]

Finally, it is interesting to find the asymptotic values of \(h_x\) and \(\eta_x\) (the halves of the sharpened Hamiltonian and of the Hypothenusal Numbers), which are ultimately in a ratio of equality to each other, in terms of \(x\). \NFolio{S4}{566}Obviously each of these is ultimately in a ratio of equality with \(M^{2^x}\), where \(M\) is a constant to be determined.

Let
\[M=10^{2^\alpha}\text{ and }u_x=10^{2^{x+\alpha}}.\]

Then, for finite values of \(x\), remembering that (in the preceding notation)
\[p<q^2\text{ and }\lambda>\mu^2,\]
\(u_x\) must be intermediate between the corresponding terms of the two series
\[\begin{aligned} \eta &=\frac{1}{2}, 1, 3, 18, 438, 204348, 41881398318, \ldots, \\ h &=2, 3, 6, 24, 462, 204810, 41881603128, \ldots. \end{aligned}\]

By means of this formula, writing for \(u_x\) corresponding values of \(\eta\) and \(h\), and retaining so much of the two corresponding determinations of \(\alpha\) as is common to both, we can find \(\alpha\) precisely to any desired number of places of decimals, as shown in the following Table, in which 18 and 24 are taken as the terms of place zero in the respective series:
\[\begin{array}{rrrr} u_x=18, & 438, & 204348, & 41881398318, \\ \alpha=\cdot 32, & \cdot 401, & \cdot 4088, & \cdot 4089863\ldots \\ u_x=24, & 463\Sic{406}, & 204810, & 41881603128, \\ \alpha=\cdot 46, & \cdot 413, & \cdot 4090, & \cdot 4089866\ldots. \end{array}\]

Hence, if we now change the origin, taking \(\frac{1}{2}\) and 2 as the zero terms, we have approximately
\[M^{2^{x+3}}=10^{2^{x+\alpha}}\]
and
\[8\log M=2^{\cdot 408986},\]
which gives
\[M=1\cdot 4654433\ldots\FnM{en432}.\]\FnT{en432}{See Note 1, p. 578.}

As a verification, since \(2^3=8\), \((1\cdot 46544)^8\) should lie between 18 and 24; and, as a matter of fact, a rough calculation gives
\[\begin{aligned} (1\cdot 46544)^2 &=2\cdot 1473\ldots, \\ (2\cdot 1473)^2 &=4\cdot 608\ldots, \\ (4\cdot 608)^2 &=21\cdot 234\ldots, \end{aligned}\]
which is about midway between the two limits.---J. J. S.

\Head{§ 2. \emph{Proof of the Formula for the Successive Determination of each in turn of Hamilton's Numbers from its Antecedents.}}
Let
\[\begin{array}{rrrrrrrl} 1+ & x+ & x^2+ & x^3+ & x^4+ & x^5+ & x^6+ & \ldots=F_0(x), \\ & 2x+ & 3x^2+ & 4x^3+ & 5x^4+ & 6x^5+ & 7x^6+ & \ldots=F_1(x), \\ & & 6x^2+ & 15x^3+ & 29x^4+ & 49x^5+ & 76x^6+ & \ldots=F_2(x), \\ & & & 36x^3+ & 210x^4+ & 804x^5+ & 2449x^6+ & \ldots=F_3(x), \\ \hdotsfor{8} \end{array}\] \NFolio{S4}{567}where the coefficients of the various powers of \(x\) are the numbers set out in the triangular Table at the commencement of this paper.

If, in general, we write
\[F_n(x)=a_nx^n+b_nx^{n+1}+c_nx^{n+2}+d_nx^{n+3}+\ldots,\]
the coefficients of \(F_{n+1}(x)\), expressed in terms of those of \(F_n(x)\), are as follows:---
\[\begin{aligned} a_{n+1} &=b_n+\frac{a_n(a_n+1)}{1.2} \\ b_{n+1} &=c_n+a_nb_n+\frac{a_n(a_n+1)(2a_n+1)}{1.2.3} \\ c_{n+1} &=d_n+a_nc_n+\frac{a_n(a_n+1)}{1.2}b_n+\frac{a_n(a_n+1)(a_n+2)(3a_n+1)}{1.2.3.4} \\ \hdotsfor{2} \end{aligned}\]

Now
\[(1-x)^{-a_n}=1+a_nx+\frac{a_n(a_n+1)}{1.2}x^2+\frac{a_n(a_n+1)(a_n+2)}{1.2.3}x^3+\ldots,\]
when multiplied by
\[F_n(x)=a_nx^n+b_nx^{n+1}+c_nx^{n+2}+d_nx^{n+3}+\ldots,\]
gives
\[\begin{aligned} (1-x)^{-a_n}F_n(x)=a_nx^n+b_nx^{n+1}+c_nx^{n+2}+d_nx^{n+3} &+\ldots \\ +a_n^2x^{n+1}+a_nb_nx^{n+2}+a_nc_nx^{n+3} &+\ldots \\ +\frac{a_n^2(a_n+1)}{1.2}x^{n+2}+\frac{a_n(a_n+1)}{1.2}b_nx^{n+3} &+\ldots \\ +\frac{a_n^2(a_n+1)(a_n+2)}{1.2.3}x^{n+3} &+\ldots \\ &+\ldots. \end{aligned}\]

Comparing this with
\[\begin{aligned} F_{n+1}(x)=b_nx^{n+1}+c_nx^{n+2}+d_nx^{n+3} &+\ldots \\ +\frac{a_n(a_n+1)}{1.2}x^{n+1}+a_nb_nx^{n+2}+a_nc_nx^{n+3} &+\ldots \\ +\frac{a_n(a_n+1)(2a_n+1)}{1.2.3}x^{n+2}+\frac{a_n(a_n+1)}{1.2}b_nx^{n+3} &+\ldots \\ +\frac{a_n(a_n+1)(a_n+2)(3a_n+1)}{1.2.3.4}x^{n+3} &+\ldots \\ &+\ldots, \end{aligned}\]
we see that the difference of the two expressions is
\[\begin{aligned} & a_nx^n+\frac{(a_n-1)a_n}{1.2}x^{n+1}+\frac{(a_n-1)a_n(a_n+1)}{1.2.3}x^{n+2} \\ & \quad +\frac{(a_n-1)a_n(a_n+1)(a_n+2)}{1.2.3.4}x^{n+3}+\ldots, \end{aligned}\]
which is equal to
\[x^{n-1}(1-x)^{-(a_n-1)}-x^{n-1}(1-x).\]

\NFolio{S4}{568}Thus
\[F_{n+1}(x)=(1-x)^{-a_n}F_n(x)-x^{n-1}(1-x)^{-a_n+1}+x^{n-1}(1-x)\FnM{en433}.\]\FnT{en433}{See Note 2, p. 578.}

Multiplying this equation by \((1-x)^{s_{n+1}}\), where
\[s_{n+1}=a_0+a_1+a_2+\ldots+a_{n-1}+a_n,\]
we obtain
\[(1-x)^{s_{n+1}}F_{n+1}(x)=(1-x)^{s_n}F_n(x)+x^{n-1}(1-x)^{s_{n+1}+1}-x^{n-1}(1-x)^{s_n+1},\]
which gives, when we write successively \(n-1\), \(n-2\), \(n-3\), \(\ldots\) 0 in the place of \(n\),
\[\begin{aligned} & (1-x)^{s_n}F_n(x)=(1-x)^{s_{n-1}}F_{n-1}(x)+x^{n-2}(1-x)^{s_n+1}-x^{n-2}(1-x)^{s_{n-1}+1}; \\ & (1-x)^{s_{n-1}}F_{n-1}(x)=(1-x)^{s_{n-2}}F_{n-2}(x)+x^{n-3}(1-x)^{s_{n-1}+1}-x^{n-3}(1-x)^{s_{n-2}+1}; \\ \hdotsfor{2} \\ & (1-x)^{s_1}F_1(x)=(1-x)^{s_0}F_0(x)+x^{-1}(1-x)^{s_1+1}-x^{-1}(1-x)^{s_0+1}. \end{aligned}\]

Hence, by addition of these \(n\) equations, we find
\[\begin{aligned} & (1-x)^{s_n}F_n(x)=(1-x)^{s_0}F_0(x)+x^{n-2}(1-x)^{s_n+1}-x^{-1}(1-x)^{s_0+1} \\ & \quad +x^{n-3}(1-x)^{s_{n-1}+2}+x^{n-4}(1-x)^{s_{n-2}+2}+\ldots+x^{-1}(1-x)^{s_1+2}, \end{aligned}\]
where it has been assumed that it is possible to assign to \(s_0\) (previously undefined) such a value as will make the last of the above \(n\) equations, namely,
\[(1-x)^{s_1}F_1(x)=(1-x)^{s_0}F_0(x)+x^{-1}(1-x)^{s_1+1}-x^{-1}(1-x)^{s_0+1},\]
identically true. That this can be done is obvious; for, if in that equation we write for \(F_1(x)\), \(F_0(x)\), and \(s_1\) their values, namely,
\[F_1(x)=(1-x)^{-2}-1,\quad F_0(x)=(1-x)^{-1},\text{ and }s_1=a_0=1,\]
then, on making \(s_0=0\), the equation becomes
\[(1-x)^{-1}-(1-x)=(1-x)^{-1}+x^{-1}(1-x)(1-x-1).\]

Thus the general value of \(F_n(x)\) is given by the equation
\[\begin{aligned} & (1-x)^{s_n}F_n(x)=(1-x)^{-1}+x^{n-2}(1-x)^{s_n+1}-x^{-1}(1-x) \\ & \quad +x^{n-3}(1-x)^{s_{n-1}+2}+x^{n-4}(1-x)^{s_{n-2}+2}+\ldots+x^{-1}(1-x)^{s_1+2}, \end{aligned}\]
which is equivalent to
\[\begin{aligned} & (1-x)^{s_n}F_n(x)-(1-x)^{-1}+x^{-1}(1-x)-x^{n-1}(1-x)^{s_n+1} \\ & \quad =x^{n-2}(1-x)^{s_n+2}+x^{n-3}(1-x)^{s_{n-1}+2}+x^{n-4}(1-x)^{s_{n-2}+2}+\ldots+x^{-1}(1-x)^{s_1+2}, \end{aligned}\]
where, \(a_0\), \(a_1\), \(a_2\), \(a_3\), \(\ldots\) being the Hypothenusal Numbers 1, 2, 6, 36, \(\ldots\) we have
\[\begin{aligned} & s_1=a_0=1, \\ & s_2=a_0+a_1=3, \\ & s_3=a_0+a_1+a_2=9, \\ & \ldots; \end{aligned}\]
that is, the successive values of \(s_n+2\) are the Hamiltonian Numbers 3, 5, 11, 47 \(\ldots\).

\NFolio{S4}{569}Now \(F_n(x)=a_nx^n+\ldots\), so that the coefficient of \(x^n\) in \((1-x)^{s_n}F_n(x)\) is the same as the coefficient of \(x^n\) in \(F_n(x)\), namely, \(a_n\). Consequently, equating coefficients of \(x^n\) on each side of the equation just obtained, we find
\[\begin{aligned} a_n-1+(s_n+1)= & \frac{(s_n+2)(s_n+1)}{1.2}-\frac{(s_{n-1}+2)(s_{n-1}+1)s_{n-1}}{1.2.3} \\ & +\ldots \\ & +(-)^{n+1}\frac{(s_1+2)(s_1+1)\ldots(s_1+2-n)}{1.2.3\ldots(n+1)}. \end{aligned}\]

Remembering that
\[a_n+s_n=s_{n+1},\]
if we call the Hamiltonian Number \(s_n+2\), \(H_n\), the above relation may be written thus:
\[\begin{aligned} H_{n+1}-2= & \frac{H_n(H_n-1)}{1.2}-\frac{H_{n-1}(H_{n-1}-1)(H_{n-1}-2)}{1.2.3} \\ & +\frac{H_{n-2}(H_{n-2}-1)(H_{n-2}-2)(H_{n-2}-3)}{1.2.3.4} \\ & -\ldots \\ & +(-)^{n+1}\frac{H_1(H_1-1)(H_1-2)\ldots(H_1-n)}{1.2.3\ldots(n+1)}. \end{aligned}\]

To obtain Professor Sylvester's modification of this formula given in the preceding portion of this memoir, we multiply the equation from which it was obtained by \(1-x\) before proceeding to equate coefficients. Thus we have to equate coefficients of \(x^n\) on both sides of
\[\begin{aligned} & (1-x)^{s_n+1}F_n(x)-1+x^{-1}(1-x)^2-x^{n-1}(1-x)^{s_n+2} \\ & \quad =x^{n-2}(1-x)^{s_n+3}+x^{n-3}(1-x)^{s_{n-1}+3}+x^{n-4}(1-x)^{s_{n-2}+3}+\ldots+x^{-1}(1-x)^{s_1+3}. \end{aligned}\]

Or, writing
\[s_n+3=E_n,\]
we equate coefficients on both sides of
\[\begin{aligned} & (1-x)^{E_n-2}F_n(x)-1+x^{-1}(1-x)^2-x^{n-1}(1-x)^{E_n-1} \\ & \quad =x^{n-2}(1-x)^{E_n}+x^{n-3}(1-x)^{E_{n-1}}+x^{n-4}(1-x)^{E_{n-2}}+\ldots+x^{-1}(1-x)^{E_1}. \end{aligned}\]

This equation is easily transformed into
\[\begin{aligned} & (1-x)^{E_0}+x(1-x)^{E_1}+x^2(1-x)^{E_2}+\ldots+x^n(1-x)^{E_n} \\ & \quad =1-2x+x^2(1-x)^{E_n-2}F_n(x)-x^{n+1}(1-x)^{E_n-1}, \end{aligned}\]
from which, as Professor Sylvester has pointed out in this memoir, by equating coefficients of all powers of \(x\) from 0 to \(n\), we can obtain the successive values of \(E_n\).

The general formula
\[1-E_{n-1}+\frac{E_{n-2}(E_{n-2}-1)}{1.2}-\ldots+(-)^n\frac{E_0(E_0-1)\ldots(E_0-n+1)}{1.2\ldots n}=0\]
arises from equating the coefficients of \(x^n\).---J. H.\Fn{See Note 3, p. 578.}

\NFolio{S4}{570}\Head{§ 3. \emph{Sequel to the Asymptotic Theory contained in} § 1.}
The relation
\[p=q^2-\frac{2}{3}q^{\frac{3}{2}},\text{ etc.}\]
previously obtained supplies only the two first terms of the remarkable asymptotic development
\[\frac{q^2-p}{q}=\frac{2}{3}\left(q^{\frac{1}{2}}+q^{\frac{1}{4}}+q^{\frac{1}{8}}+\ldots+q^{(\frac{1}{2})^i}\right)+\Xi q\Sic{407},\]
where \(i\) is any assigned integer and \(\Xi\) is of a lower order of magnitude than the lowest power of \(q\) in the series which precedes it. This may be easily established as follows:---

By the scale of relation proved in the preceding section we have
\[\begin{aligned} p &=q^2-\frac{2}{3}r^3+\frac{s^4}{3}+\ldots \\ &=q^2-\frac{2}{3}r^3+\text{ terms whose maximum order is that of }r^2. \end{aligned}\]

Let, now,
\[p=q^2-\frac{2}{3}q^{\frac{3}{2}}-\frac{2}{3}hq^\alpha-\frac{2}{3}kq^\beta-\frac{2}{3}lq^\gamma\ldots;\]
therefore
\[q=r^2-\frac{2}{3}r^{\frac{3}{2}}-\frac{2}{3}hr^\alpha-\frac{2}{3}kr^\beta-\frac{2}{3}lr^\gamma\ldots\]
and
\[\begin{aligned} p &=q^2-\frac{2}{3}r^3(1-r^{-\frac{1}{2}}-hr^{\alpha-2}-kr^{\beta-2}-lr^{\gamma-2}\ldots)+\ldots \\ & \quad -\frac{2}{3}hr^{2\alpha}-\frac{2}{3}kr^{2\beta}-\frac{2}{3}lr^{2\gamma}\ldots \\ &=q^2-\frac{2}{3}r^3+\frac{2}{3}(r^{\frac{5}{2}}+hr^{\alpha+1}+kr^{\beta+1}+lr^{\gamma+1}+\ldots)+\ldots \\ & \quad -\frac{2}{3}hr^{2\alpha}-\frac{2}{3}kr^{2\beta}-\frac{2}{3}lr^{2\gamma}-\ldots. \end{aligned}\]

Therefore
\[\begin{gathered} h=1,\quad k=1,\quad l=1,\quad m=1, \ldots \\ 2\alpha=\frac{5}{2},\quad 2\beta=1+\alpha,\quad 2\gamma=1+\beta,\quad 2\delta=1+\gamma, \ldots \end{gathered}\]
that is,
\[\alpha=\frac{5}{4},\quad \beta=\frac{9}{8},\quad \gamma=\frac{17}{16},\quad \delta=\frac{33}{32}, \ldots\]
and thus
\[p=q^2-\frac{2}{3}q\left(q^{\frac{1}{2}}+q^{\frac{1}{4}}+q^{\frac{1}{8}}+q^{\frac{1}{16}}+\ldots+q^{(\frac{1}{2})^i}\right)+\Xi q,\]
as was to be shown\Fn{This theorem may be rigorously demonstrated, and reduced to a more precise analytical form, as follows:--- \NPar For the sake of brevity, we may call \(-p/q+q\) the relative deficiency of \(p\), and denote it by \(\Delta\). \NPar First it may be noticed that, if in the equation \[F(q)=\Sigma_0^\infty\Sic{408}\left(q^{2^{-s}}-q^{-2^{-s}}\right)\] we write \(\log q=k\), \[F(q)=2\left(k+\frac{k^3}{1.2.3.7}+\frac{k^5}{1.2.3.4.5.31}+\frac{k^7}{1.2.3.4.5.6.7.127}+\ldots\right),\] which is always convergent. \NPar Moreover, the value of \(F(q)\) may be calculated for any given value of \(q\) within close limits. For, if we call \(U\) the right-hand branch of the series in \(q\), beginning with \(z-z^{-1}\), the terms of \(U\) will easily be seen to lie between those of two geometrical series of which \(z-z^{-1}\) is the first term, and of one of which \(\frac{1}{2}\), and of the other \((z^{\frac{1}{2}}+z^{-\frac{1}{2}})^{-1}\), is the common ratio. \NPar Hence \(U\) is intermediate between \(2(z^2-1)/z\) and \((z^2-1)(z+1)/z(z-z^{\frac{1}{2}}+1)\). \NPar The difference between these limits, it may be parenthetically observed, is \[(z-z^{-1})\frac{(z^{\frac{1}{4}}-z^{-\frac{1}{4}})^2}{z^{\frac{1}{2}}-1+z^{-\frac{1}{2}}},\] which, when \(z\) is nearly unity (the limit to which \(q^{(\frac{1}{2})^s}\) converges), is nearly equal to \(\frac{1}{16}(z-z^{-1})^3\); that is, if \(z=1+\tau\), the difference between the limits (for \(\tau\) small) is very near to \(\tau^3/2\). \NPar Now on p. 575 (\emph{post}) it is shown that \(\sqrt{q}-r+s-\frac{2}{3}\sqrt{r}=\epsilon\), and that, when the rank of \(q\) is taken indefinitely great, \(\epsilon\) converges to \(\frac{1}{4}\). Hence \(\epsilon\) always lies between finite limits. \NPar For, in general, \(x\) being any one of a series of increasing numbers, and \(\psi(x)\) a function of \(x\) which is always finite for finite values of \(x\), but ultimately converges to \(c\), by taking for \(x\) a value of \(L\) sufficiently great, we make the series of terms for \(x>L\) intermediate between \(c+\delta\) and \(c-\delta\), where \(\delta\) is any assigned positive quantity; and consequently, if \(\mu\), \(\nu\), are the greatest and least values of \(\psi(x)\) when \(x\) does not exceed \(L\), the greater of the two values, \(c+\delta\), \(\mu\), and the lesser of the two, \(c-\delta\), \(\nu\), will be superior and inferior limits to the value of \(\psi(x)\) for all values of \(x\). \NPar Hence, writing \[\begin{aligned} & \surd(p)-q+r-\frac{2}{3}\surd(q)=\epsilon_1, \\ & \surd(q)-r+s-\frac{2}{3}\surd(r)=\epsilon_2, \\ & \surd(r)-s+t-\frac{2}{3}\surd(s)=\epsilon_3, \\ \hdotsfor{2} \\ & \surd(6)-3+2-\frac{2}{3}\surd(3)=\epsilon_{x-1}, \end{aligned}\] we obtain, by summation, \[\surd(p)-q+\frac{1}{3}\{\surd(q)+\surd(r)+\surd(s)+\ldots+\surd(6)\}=\Sigma\epsilon-2+\frac{2}{3}\surd(3),\] and, consequently, \[\surd(p)-q+\frac{1}{3}\{\surd(q)+\surd(r)+\surd(s)+\ldots+\surd(6)\}=\rho x,\] where \(\rho\) is always a finite quantity lying between determinable limits. But again (p. 573)--- \[p=\{q-\theta\surd(q)\}^2,\] where \(\theta\) (whose ultimate value is \(\frac{1}{3}\)) is always a proper fraction. Hence \[\frac{q^2-p}{q}=2\{q-\surd(p)\}-\theta^2.\] \NPar Hence, from what has been shown above, \[\frac{q^2-p}{q}=\frac{2}{3}\{\surd(q)+\surd(r)+\surd(s)+\ldots+\surd(6)\}-2\rho'x.\] \NPar In this equation we may write \[\left.\begin{aligned} & \surd(r)=q^{\frac{1}{4}}+k_1 \\ & \surd(s)=q^{\frac{1}{8}}+k_2 \\ & \surd(t)=q^{\frac{1}{16}}+k_3 \\ \hdotsfor{2} \end{aligned}\right\}\text{ (}x-3\text{ equations),}\] where \(k_1\), \(k_2\), \(k_3\), \(\ldots\) are all of them finite (and, as a matter of fact, of no consequence for our immediate object, positive proper fractions). For, ultimately, \[k_1=\surd(r)-q^{\frac{1}{4}}=\frac{r-q^{\frac{1}{2}}}{r^{\frac{1}{2}}+q^{\frac{1}{4}}}=\frac{\theta_1r^{\frac{1}{2}}}{r^{\frac{1}{2}}+q^{\frac{1}{4}}}=\frac{1}{2}\theta_1=\frac{1}{6}\text{ (see p. 574),}\] and consequently the finiteness of each \(k\) is a direct inference from the general principle previously applied in the case of the \(\epsilon\)'s. \NPar Applying this result to the equation previously given, it follows that \[\begin{aligned} & q^{\frac{1}{2}}+q^{\frac{1}{4}}+\ldots+q^{(\frac{1}{2})^{x-2}}=\frac{3}{2}\Delta-\upsilon x\text{ (where }\upsilon\text{ is finite)} \\ & =F(q)+\left(q^{-\frac{1}{2}}+q^{-\frac{1}{4}}+\ldots+q^{-(\frac{1}{2})^{x-2}}\right)-\{(z-z^{-1})+(z^{\frac{1}{2}}-z^{-\frac{1}{2}})+(z^{\frac{1}{4}}-z^{-\frac{1}{4}})+\ldots\}, \end{aligned}\] where \(z\) lies between 1 and 2. \NPar The series of negative powers of \(q\) is obviously less than \(x\), and the \(z\)-series, which follows it, is less than the finite quantity \(2(z-1/z)\), that is, \(<2(2-\frac{1}{2})\). Hence \(\frac{3}{2}\Delta=F(q)+\Theta x\), where \(\Theta\) is a number lying between fixed limits, and \(x\), the rank of \(q\), is of the same order of magnitude as \(\log\log q\). This equation contains as a consequence the asymptotic theorem to be proved; for, using \(i\) to denote any positive integer, \[\frac{3}{2}\Delta-\Sigma_1^iq^{(\frac{1}{2})^i}=F(q)-\Sigma_1^iq^{(\frac{1}{2})^i}-\Theta\Sic{409} x=q^{(\frac{1}{2})^{i+1}}+\sum_{s=i+2}^{s=\infty}\left(q^{(\frac{1}{2})^s}-q^{-(\frac{1}{2})^s}\right)-\Sigma_0^i1/q^{(\frac{1}{2})^{i+1}}-\Theta\Sic{410} x.\] \NPar Hence, remembering that \(x\) is of the same order of magnitude as \(\log\log q\), and that \[\sum_{s=i+2}^{s=\infty}\left(q^{(\frac{1}{2})^s}-q^{-(\frac{1}{2})^s}\right)<2\left(q^{(\frac{1}{2})^{i+2}}-q^{-(\frac{1}{2})^{i+2}}\right),\] which is of a lower order of magnitude than \(q^{(\frac{1}{2})^{i+1}}\), it follows that \(\frac{3}{2}\Delta-\Sigma_1^iq^{(\frac{1}{2})^i}\) for all values of \(i\) is ultimately in a ratio of equality with \(q^{(\frac{1}{2})^{i+1}}\), which is the theorem to be proved. \NPar We have thought it desirable to obtain the formula \(\frac{3}{2}\Delta=Fq+\Theta x\) for its own sake, but, so far as regards the proof in question, that might be obtained more expeditiously from the expression given for \(3\Delta/2-\upsilon x\) without introducing the series \(Fq\). \NPar It is easy to ascertain the ultimate value to which \(\Theta\) converges. In the first place, the series of fractions \(1/q^{\frac{1}{2}}+1/q^{\frac{1}{4}}+1/q^{\frac{1}{8}}+\ldots\) to \(x-2\) terms (where \(x\) is the rank of \(q\)) may be shown to be always finite, and consequently, when divided by \(x\), converges to zero. \NPar For we know that \((p-q)>(q-r)^2>(r-s)^4\ldots>(6-3)^{2^{x-2}}\). Hence the last term of the series \(q^{\frac{1}{2}}\), \(q^{\frac{1}{4}}\), \(q^{\frac{1}{8}}\ldots\) (namely, \(q^{(\frac{1}{2})^{x-2}}\)) \(>3\). Hence the finite series \(1/q^{\frac{1}{2}}+1/q^{\frac{1}{4}}+1/q^{\frac{1}{8}}+\ldots\) for a double \emph{à fortiori} reason is less than the infinite geometrical series \(\frac{1}{3}+\frac{1}{9}+\frac{1}{27}+\ldots<\frac{1}{2}\). \NPar In fact, from § 1 (p. 566) it may easily be shown that the last term of the series \[q^{\frac{1}{2}}, q^{\frac{1}{4}}, q^{\frac{1}{8}}\ldots>M^4>(1\cdot 465)^4>4\cdot 608,\] so that the sum is really less than \(\frac{1}{3\cdot 608}\). \NPar Hence, retracing the steps by which \(\Theta\) has been obtained, and observing that \(\rho'\) differs from \(\rho\) by a finite multiple of \(1/x\), we have ultimately \(\Theta=\upsilon=k-3\rho'=k-3\rho=k-3\epsilon=\frac{1}{6}-\frac{3}{4}=-\frac{7}{12}\). If, then (using \(u_x\) to denote the half of the sharpened \(x\)th Hamiltonian number), we write \(u_x-1/u_x=v_x\), and understand by \(G(t-1/t)\) the infinite series \[(t^{\frac{1}{2}}-t^{-\frac{1}{2}})+(t^{\frac{1}{4}}-t^{-\frac{1}{4}})+(t^{\frac{1}{8}}-t^{-\frac{1}{8}})+\ldots,\] it is easily seen that the \emph{principal} part of \(\surd(v_{x+1})\), regarded as a function of \(v_x\) and \(x\), is \[v_x-\frac{1}{3}Gv_x+\frac{7}{36}x.\]}.

\NFolio{S4}{571}It is interesting to notice that the formula \emph{apparently} remains arithmetically true for \emph{finite} values of \(p\) and \(q\), provided that \(q\) is not less than \NFolio{S4}{572}24, when we replace each term in the formula by its integer portion, and in the series on the right stop at the term immediately preceding the first term for which
\[Eq^{(\frac{1}{2})^i}=1.\]

Thus, when
\[p=462\text{ and }q=24,\]
we have
\[E\left(\frac{q^2-p}{q}\right)=E\left(\frac{576-462}{24}\right)=E\left(\frac{114}{24}\right)=4,\]
and
\[E\left\{\frac{2}{3}(Eq^{\frac{1}{2}}+Eq^{\frac{1}{4}})\right\}=E\left\{\frac{2}{3}(4+2)\right\}=4.\]

So also, when
\[\begin{gathered} p=41881603128,\quad q=204810, \\ E\left(\frac{q^2-p}{q}\right)=319, \end{gathered}\]
and
\[E\left\{\frac{2}{3}(Eq^{\frac{1}{2}}+Eq^{\frac{1}{4}}+Eq^{\frac{1}{4}}+Eq^{\frac{1}{8}}\Sic{411})\right\}=E\left\{\frac{2}{3}(452+21+4+2)\right\}=E\left(\frac{958}{3}\right)=319.\]

But, if we had included the term \(Eq^{\frac{1}{16}}\Sic{412}\), the result would have been
\[E\left\{\frac{2}{3}(452+21+4+2+1)\right\}=320.\]

\NFolio{S4}{573}Again, when
\[\begin{gathered} p=3076736843548289379224261404637538760216584, \\ q=1754062953145429399086, \\ E\left(\frac{q^2-p}{q}\right)=27921159919, \end{gathered}\]
and
\[\begin{aligned} & E\left\{\frac{2}{3}(Eq^{\frac{1}{2}}+Eq^{\frac{1}{4}}+Eq^{\frac{1}{8}}+Eq^{\frac{1}{16}}+Eq^{\frac{1}{32}}+Eq^{\frac{1}{64}})\right\} \\ & =E\left\{\frac{2}{3}(41881534751+204649+452+21+4+2)\right\}=27921159919\FnM{en434}. \end{aligned}\]\FnT{en434}{The authors must be understood merely to affirm the \emph{possibility} of the theorem being true, and to offer no opinion on the strength of the presumption raised that it is so.}

We will now proceed to consider afresh the asymptotic development of any \emph{Hypothenusal} Number \(p-q\) in terms of its antecedent \(q-r\), and to reduce to apodictic certainty results which in the first section were partly obtained by observation. It has already been shown in that section that
\[p>q^2-\frac{128}{81}q^{\frac{3}{2}}-\frac{q}{2}\]
when \(p\) is not lower than 204810 in the scale 2, 3, 6, 24, 462, 204810, \(\ldots\), that is, when \(q\) is not less than 462.

Hence
\[p>q^2-2q^{\frac{3}{2}}+q+\left(\frac{34}{81}q^{\frac{3}{2}}-\frac{3}{2}q\right),\]
or, since \(\frac{34}{81}q^{\frac{3}{2}}-\frac{3}{2}q\) is a positive quantity,
\[p>(q-\sqrt{q})^2,\]
at all events when \(q=\) or \(>462\).

It will be found also on trial that this formula remains true for all the values of \(q\) inferior to 462.

Thus
\[\begin{aligned} 462 &>(24-\sqrt{24})^2, \\ 24 &>(6-\sqrt{6})^2, \\ 6 &>(3-\sqrt{3})^2, \\ 3 &>(2-\sqrt{2})^2. \end{aligned}\]

Hence, universally,
\[p>(q-\sqrt{q})^2\FnM{en435}.\]\FnT{en435}{Had this inequality been true only for values of \(q\) sufficiently great, it would have been enough for the purposes of the text.}

But we know that
\[p<q^2.\]

We may therefore write
\[p=(q-\theta\sqrt{q})^2,\]
where \(\theta\) is some quantity between 0 and 1.

Similarly,
\[\begin{aligned} & q=(r-\theta_1\sqrt{r})^2, \\ & r=(s-\theta_2\sqrt{s})^2, \\ \hdotsfor{2} \end{aligned}\]
where \(\theta_1\), \(\theta_2\), \(\ldots\) are also positive fractions.

\NFolio{S4}{574}When \(p\) and \(q\) become infinite,
\[\frac{q^2-p}{q^{\frac{3}{2}}}=\frac{2}{3}=2\theta.\]

Hence the ultimate value of \(\theta\) is \(\frac{1}{3}\). Similarly, \(\theta_1\), \(\theta_2\), \(\ldots\) all of them converge to the value \(\frac{1}{3}\).

This agrees with the result previously demonstrated (p. 563), and is the starting point of all that follows.

We know that letters \(p\), \(q\), \(r\), \(s\), \(\ldots\), being used to denote the halves of the augmented Hamiltonian Numbers, they are connected by the scale of relation
\[p=\frac{1}{2}+\frac{q(2q-1)}{2}-\frac{r(2r-1)(2r-2)}{2.3}+S-T,\]
where
\[S=\frac{s(2s-1)(2s-2)(2s-3)}{2.3.4}\]
and \(T\) stands for the remaining terms, involving
\[t, u, v, \ldots.\]

Considering
\[q, r, s, t, \ldots\]
to be of the order
\[1, \frac{1}{2}, \frac{1}{4}, \frac{1}{8}, \ldots,\]
we may reject the term \(\frac{1}{2}\), which is of zero order, and write
\[p=q^2-\frac{2}{3}r^3;\quad -\frac{q}{2}+r^2-\frac{r}{3}+S-T.\]

Hence, rejecting terms of order less than \(\frac{3}{2}\) (which have, however, to be retained in obtaining the subsequent approximations),
\[\begin{aligned} \left.\begin{aligned} (p-q) \\ -(q-r)^2 \end{aligned}\right\} &=\left\{\begin{array}{rr} q^2-\frac{2}{3}r^3; & -\frac{3}{2}q+r^2-\frac{r}{3}+S-T \\ -q^2+2qr; & -r^2 \end{array}\right. \\ &=(2qr-\frac{2}{3}r^3); \end{aligned}\]
that is,
\[(p-q)-(q-r)^2=\frac{4}{3}q^{\frac{3}{2}}\]
when \(q\) is infinite.

Again, writing for \(S\) its expanded value, namely,
\[\frac{s^4}{3}-s^3+\frac{11}{12}s^2-\frac{s}{4},\]
we have
\[\left.\begin{array}{r} (p-q) \\ -(q-r)^2 \\ -\frac{4}{3}(q-r)^{\frac{3}{2}} \end{array}\right\}=\left\{\begin{array}{lrr} 2qr-\frac{2}{3}r^3-\frac{4}{3}q^{\frac{3}{2}} & \text{Order} & \frac{3}{2}; \\ +2q^{\frac{1}{2}}r-\frac{3}{2}q+\frac{1}{3}s^4 & \text{„} & 1; \\ -\frac{1}{2}q^{-\frac{1}{2}}r^2-\frac{r}{3}-s^3+\frac{11}{12}s^2-\frac{1}{4}s-T & \text{„} & <1, \end{array}\right.\]
rejecting the terms \(q^{-\frac{3}{2}}r^3\), \(q^{-\frac{5}{2}}r^4\), \(\ldots\) in the expansion of \((q-r)^{\frac{3}{2}}\) because the order of none of them is superior to zero.

\NFolio{S4}{575}We now write
\[q=(r-\theta_1\sqrt{r})^2,\]
so that
\[\begin{aligned} 2qr-\frac{2}{3}r^3-\frac{4}{3}q^{\frac{3}{2}} &=(2r^3-4\theta_1r^{\frac{5}{2}}+2\theta_1^2r^2)-\frac{2}{3}r^3-\left(\frac{4}{3}r^3-4\theta_1r^{\frac{5}{2}}+4\theta_1^2r^2-\frac{4}{3}\theta_1^3r^{\frac{3}{2}}\right) \\ &=-2\theta_1^2r^2+\frac{4}{3}\theta_1^3r^{\frac{3}{2}}. \end{aligned}\]

Hence
\[\left.\begin{array}{r} (p-q) \\ -(q-r)^2 \\ -\frac{4}{3}(q-r)^{\frac{3}{2}} \end{array}\right\}=\left\{\begin{array}{lrr} -2\theta_1^2r^2+2q^{\frac{1}{2}}r-\frac{3}{2}q+\frac{1}{3}s^4 & \text{Order} & 1; \\ +\frac{4}{3}\theta_1^3r^{\frac{3}{2}}-s^3 & \text{„} & \frac{3}{4}; \\ -\frac{1}{2}q^{-\frac{1}{2}}r^2-\frac{r}{3}+\frac{11}{12}s^2-\frac{1}{4}s-T & \text{„} & <\frac{3}{4}. \end{array}\right.\]

Since
\[q=r^2=s^4\text{ (ultimately),}\]
the terms of Order 1 (which are the only ones with which we have to do at present) are ultimately equal to
\[\left(-2\theta_1^2+2-\frac{3}{2}+\frac{1}{3}\right)q;\]
or, giving \(\theta_1\) its ultimate value \(\frac{1}{3}\), to \(\frac{11}{18}q\), or to the same order of approximation to \(\frac{11}{18}(q-r)\).

Hence, ultimately,
\[(p-q)=(q-r)^2+\frac{4}{3}(q-r)^{\frac{3}{2}}+\frac{11}{18}(q-r)\FnM{en436}.\]\FnT{en436}{As previously obtained by observation in § 1 (p. 563). It will, of course, be understood that in the above and similar passages the sign \(=\) is to be interpreted to mean “is in a ratio of equality with.”}

We use this result to obtain a closer approximation to \(\sqrt{q}\) than \(r-\theta_1\sqrt{r}\), and to find the relation between the general values of \(\theta_1\) and \(\theta_2\).

Thus, assuming
\[\surd(q-r)=r-s+\frac{2}{3}\surd(r-s)+k,\]
we have, ultimately,
\[\begin{aligned} q-r &=(r-s)^2+\frac{4}{3}(r-s)^{\frac{3}{2}}+\left(\frac{4}{9}+2k\right)(r-s) \\ &=(r-s)^2+\frac{4}{3}(r-s)^{\frac{3}{2}}+\frac{11}{18}(r-s). \end{aligned}\]

Consequently, as \(r\) becomes indefinitely great, \(k\) converges to the value \(\frac{1}{2}\left(\frac{11}{18}-\frac{4}{9}\right)=\frac{1}{12}\).

Now
\[\surd(q-r)=\surd(q)-\frac{1}{2}\frac{r}{\sqrt{q}}\ldots=\surd(q)-\frac{1}{2}\text{ ultimately;}\]
and similarly
\[\surd(r-s)=\surd(r)-\frac{1}{2}\text{ ultimately.}\]

Hence, ultimately,
\[\surd(q)=r-s+\frac{2}{3}\surd(r)+\frac{1}{12}+\frac{1}{2}-\frac{1}{3}=r-s+\frac{2}{3}\surd(r)+\frac{1}{4}.\]

We may therefore write
\[\surd(q)=r-s+\frac{2}{3}\surd(r)+\epsilon\text{ (where ultimately }\epsilon=\frac{1}{4}).\]

But
\[\surd(q)=r-\theta_1\sqrt{r},\]
and therefore
\[\theta_1\surd(r)=s-\frac{2}{3}\surd(r)-\epsilon.\]

\NFolio{S4}{576}Moreover
\[\surd(r)=s-\theta_2\sqrt{s},\]
whence it follows that
\[\theta_1\surd(r)=\frac{1}{3}s+\frac{2}{3}\theta_2\surd(s)-\epsilon\text{ (where }\epsilon=\frac{1}{4}\text{ ultimately).}\]

Resuming the development of \((p-q)\) in terms of \((q-r)\), we have
\[\left.\begin{array}{r} (p-q) \\ -(q-r)^2 \\ -\frac{4}{3}(q-r)^{\frac{3}{2}} \\ -\frac{11}{18}(q-r) \end{array}\right\}=\left\{\begin{array}{lrr} -2\theta_1\Sic{413}r^2+2q^{\frac{1}{2}}r-\frac{19}{9}q+\frac{s^4}{3} & \text{Order} & 1, \\ +\frac{4}{3}\theta_1^3r^{\frac{3}{2}}-s^3 & \text{„} & \frac{3}{4}, \\ & & \\ -\frac{1}{2}q^{-\frac{1}{2}}r^2+\frac{5}{18}r+\frac{11}{12}s^2-\frac{s}{4}-T & \text{„} & <\frac{3}{4}. \end{array}\right.\]

The terms of order inferior to \(\frac{3}{4}\) are of no value for present purposes, and are only retained for the benefit of those who may wish to carry on the work.

To reduce the terms of Order 1, we write, in succession,
\[\begin{aligned} q &=(r-\theta_1\sqrt{r})^2, \\ \theta_1\surd(r) &=\frac{1}{3}s+\frac{2}{3}\theta_2\surd(s)-\epsilon, \\ r &=(s-\theta_2\sqrt{s})^2. \end{aligned}\]

Thus
\[\begin{aligned} & \frac{s^4}{3}-2\theta_1^2r^2+2q^{\frac{1}{2}}r-\frac{19}{9}q \\ & =\frac{s^4}{3}-2\theta_1^2r^2+2r^2-\frac{19}{9}r^2;\quad -2\theta_1r^{\frac{3}{2}}+\frac{38}{9}\theta_1r^{\frac{3}{2}};\quad -\frac{19}{9}\theta_1^2r \\ & =\frac{s^4}{3}-\frac{r^2}{9}-2\theta_1^2r^2;\quad +\frac{20}{9}\theta_1r^{\frac{3}{2}};\quad -\frac{19}{9}\theta_1^2r \\ & =\frac{s^4}{3}-\frac{r^2}{9}-2r\left(\frac{s}{3}+\frac{2}{3}\theta_2\sqrt{s}\right)^2;\quad +4\epsilon r\left(\frac{s}{3}+\frac{2}{3}\theta_2\sqrt{s}\right)+\frac{20}{9}\theta_1r^{\frac{3}{2}};\quad -2\epsilon^2r-\frac{19}{9}\theta_1^2r \\ & =\frac{s^4}{3}-\frac{1}{9}(s^4-4\theta_2s^{\frac{7}{2}}+6\theta_2^2s^3-4\theta_2^3s^{\frac{5}{2}}+\theta_2^4s^2)-\frac{2}{9}s^2(s^2+4\theta_2s^{\frac{3}{2}}+4\theta_2^2s) \\ & \quad +\frac{4}{9}\theta_2s^{\frac{3}{2}}(s^2+4\theta_2s^{\frac{3}{2}}+4\theta_2^2s)-\frac{2}{9}\theta_2^2s(s^2+4\theta_2s^{\frac{3}{2}}+4\theta_2^2s); \\ & \quad +\frac{4}{3}\epsilon rs+\frac{20}{9}\theta_1r^{\frac{3}{2}};\quad +\frac{8}{3}\epsilon\theta_2r\surd(s)-2\epsilon^2r-\frac{19}{9}\theta_1^2r \\ & \quad =\frac{4}{3}\epsilon rs+\frac{20}{9}\theta_1r^{\frac{3}{2}}\quad \text{Order }\frac{3}{4}, \\ & \quad +\frac{4}{3}\theta_2^3s^{\frac{5}{2}}+\frac{8}{3}\epsilon\theta_2r\surd(s)-\theta_2^4s^2-2\epsilon^2r-\frac{19}{9}\theta_1^2r\quad \text{„ }<\frac{3}{4}. \end{aligned}\]

Hence
\[\left.\begin{array}{r} (p-q) \\ -(q-r)^2 \\ -\frac{4}{3}(q-r)^{\frac{3}{2}} \\ -\frac{11}{18}(q-r) \end{array}\right\}=\left\{\begin{array}{lrr} \frac{4}{3}\theta_1^3r^{\frac{3}{2}}-s^3+\frac{4}{3}\epsilon rs+\frac{20}{9}\theta_1r^{\frac{3}{2}} & \text{Order} & \frac{3}{4}, \\ & & \\ -T+\frac{4}{3}\theta_2^3s^{\frac{5}{2}}+\frac{8}{3}\epsilon\theta_2rs^{\frac{1}{2}} & \text{„} & \frac{5}{8}, \\ -\frac{1}{2}q^{-\frac{1}{2}}r^2+\frac{5}{18}r+\frac{11}{12}s^2-\frac{s}{4}-\theta_2^4s^2-2\epsilon^2r-\frac{19}{9}\theta_1^2r & \text{„} & <\frac{5}{8}. \end{array}\right.\]

\NFolio{S4}{577}Here the terms of Order \(\frac{3}{4}\) are ultimately equal to
\[\left(\frac{4}{3}\theta_1^3-1+\frac{4}{3}\epsilon+\frac{20}{9}\theta_1\right)q^{\frac{3}{4}},\]
which, when \(\theta_1\) and \(\epsilon\) receive their ultimate values, \(\frac{1}{3}\) and \(\frac{1}{4}\), becomes
\[\left(\frac{4}{81}-1+\frac{1}{3}+\frac{20}{27}\right)q^{\frac{3}{4}}=\frac{10}{81}q^{\frac{3}{4}}\FnM{en437}.\]\FnT{en437}{Agreeing closely with what had been previously found by observation in § 1 (p. 563).}

From this it follows immediately that (rejecting terms of an order of magnitude inferior to that of \((q-r)^{\frac{3}{4}}\))
\[p-q=(q-r)^2+\frac{4}{3}(q-r)^{\frac{3}{2}}+\frac{11}{18}(q-r)+\frac{10}{81}(q-r)^{\frac{3}{4}}.\]

The law of the indices in the complete development is easily deduced from the relation
\[p=\frac{1}{2}+\frac{q(2q-1)}{2}-\frac{r(2r-1)(2r-2)}{2.3}+\frac{s(2s-1)(2s-2)(2s-3)}{2.3.4}-\ldots.\]

The terms carrying the arguments
\[q^2, q, r^3, r^2, r, s^4, s^3, s^2, s, t^5, \ldots\]
furnish the indices
\[2, 1, \frac{3}{2}, 1, \frac{1}{2}, 1, \frac{3}{4}, \frac{1}{2}, \frac{1}{4}, \frac{5}{8}, \ldots,\]
which, arranged in order of magnitude, become
\[2, \frac{3}{2}, 1, \frac{3}{4}, \frac{5}{8}, \frac{1}{2}, \frac{3}{8}, \frac{5}{16}, \frac{1}{4}, \ldots.\]

Thus, calling \(p-q\) and \(q-r\) \(y\) and \(x\) respectively, the expansion for \(y\) in terms of \(x\) will be of the form
\[y=\Sigma Ax^{\frac{2m+1}{2^n}},\]
where \(n\) has all values from 0 to \(\infty\), and \(2m+1\) does not exceed \(n+2\), that is, \(m\) has all positive values from 0 to \(n/2\) or \(\frac{1}{2}(n+1)\), according as \(n\) is even or odd.

But, besides this expressed portion of the development of a Hypothenusal Number, say \(\eta_{x+1}\), as a function of its antecedent, \(\eta_x\), there will be another portion, consisting of terms with zero and negative indices of \(\eta_x\) having functions of \(x\) for their coefficients, which observation is incompetent to reveal, and with the nature of which we are at present unacquainted. The study of Hamilton's Numbers, far from being exhausted, has, in leaving our hands, little more than reached its first stage, and it is believed will furnish a plentiful aftermath to those who may feel hereafter inclined to pursue to the end the thorny path we have here contented ourselves with indicating, which lies so remote from the beaten track of research, and offers an example and suggestion of infinite series (as far as we are aware) wholly unlike any which have previously engaged the attention of mathematicians.

\Right{J. J. S. and J. H.}
\NFolio{S4}{578}\Head{\textsc{Note} 1, p. 566.}
It is easy to see that, if \(\delta M\) and \(\delta\alpha\) are corresponding errors in the values of \(M\) and \(\alpha\) respectively,
\[\delta M=(M\log_eM\log_e2)\delta\alpha=(\cdot 38822\ldots)\delta\alpha\]
(since \(M=1\cdot 46544\ldots\), \(\log_eM=\cdot 38220\ldots\), and \(\log_e2=\cdot 69314\ldots\)).

Hence, \(\delta\alpha\) being intermediate between \(\cdot 0000003\) and \(\cdot 0000006\),
\[\delta M\text{ lies between }\cdot 000000116\text{ and }\cdot 000000233.\]

The value of \(M\) (the base of the Hamiltonian Numbers) is thus found to be \(1\cdot 465443\ldots\), correct to the last figure inclusive.---J. J. S.

\Head{\textsc{Note} 2, p. 568.}
This equation may be obtained more simply from the \emph{fundamental} formula of Hamilton (middle of above note). It follows from the law of derivation there given that, if we write \({}^1F_n=(1-x)^{-1}F_n-x^n\), and, in general, \({}^{j+1}F_n=(1-x)^{-1}\,{}^jF_n-x^n\), then \(F_{n+1}={}^{a_n}F_n\); and, consequently,
\[\begin{aligned} F_{n+1}-(1-x)^{-a_n}F_n &=-x^n\{1+(1-x)^{-1}+(1-x)^{-2}+\ldots+(1-x)^{-a_n+1}\} \\ &=x^{n-1}\{(1-x)-(1-x)^{-a_n+1}\}.\text{---J. J. S.} \end{aligned}\]

\Head{\textsc{Note} 3, p. 569.}
It is curious to notice the sort of affinity which exists between a form of writing the scale of relation for Bernoulli's Numbers and that given at p. 569 for Hamilton's.

If we write
\[G_0=1,\quad G_1=-1,\quad G_2=(-4)B_1,\quad G_3=0,\quad G_4=(-4)^2B_2,\quad G_5=0,\quad G_6=(-4)^3B_3, \ldots\]
then, using \(\beta_\kappa\) in the same sense as at p. 558, we shall find the scale of relation between the \(B\)'s (Bernoulli's Numbers) is given by the equation
\[\sum_{\kappa=0}^{\kappa=i}(-)^\kappa\beta_\kappa i.G_{i-\kappa}=0,\text{ \emph{provided} }i\text{ \emph{is odd.}}\]

On striking out the \(i\) which intervenes between \(\beta_\kappa\) and \(G_{i-\kappa}\), so as to make the former operate on the latter, the equation becomes that given at p. 569 for the \(E\)'s, the sharpened numbers of Hamilton.---J. J. S.

\NFolio{S4}{579}\Head{§ 4. \emph{Continuation, to an infinite number of terms, of the Asymptotic Development for Hypothenusal Numbers.}}
\Center{“This was sometime a paradox, but now the time gives it proof.”}
\Right{\emph{Hamlet}, Act \textsc{iii}., Scene 1.}
In the third section of this paper it was stated, on what is now seen to be insufficient evidence, that the asymptotic development of \(p-q\), the half of any Hypothenusal Number, could be expressed as a series of powers of \(q-r\), the half of its antecedent, in which the indices followed the sequence
\[2, \frac{3}{2}, 1, \frac{3}{4}, \frac{5}{8}, \frac{1}{2}, \ldots\]

It was there shown that, when quantities of an order of magnitude inferior to that of \((q-r)^{\frac{3}{4}}\) are neglected,
\[p-q=(q-r)^2+\frac{4}{3}(q-r)^{\frac{3}{2}}+\frac{11}{18}(q-r)+\frac{10}{81}(q-r)^{\frac{3}{4}};\]
but, on attempting to carry this development further, it was found that, though the next term came out \(\frac{88}{1215}(q-r)^{\frac{5}{8}}\), there was an infinite series of terms interposed between this one and \((q-r)^{\frac{1}{2}}\), namely, as proved in the present section, between \((q-r)^{\frac{3}{4}}\) and \((q-r)^{\frac{1}{2}}\) there lies an infinite series of terms whose indices are
\[\frac{5}{8}, \frac{9}{16}, \frac{17}{32}, \frac{33}{64}, \frac{65}{128}, \ldots,\]
and whose coefficients form a geometrical series of which the first term is \(\frac{88}{1215}\) and the common ratio \(\frac{2}{3}\).

We shall assume the law of the indices (which, it may be remarked, is identical with that given in the introduction to this paper as originally printed in the \emph{Proceedings}, but subsequently altered in the \emph{Transactions}) and write
\[\begin{aligned} p-q= & (q-r)^2+\frac{4}{3}(q-r)^{\frac{3}{2}}+\frac{11}{18}(q-r)+\frac{10}{81}(q-r)^{\frac{3}{4}} \\ & +\frac{2^3}{3^3}A(q-r)^{\frac{5}{8}}+\frac{2^4}{3^4}B(q-r)^{\frac{9}{16}}+\frac{2^5}{3^5}C(q-r)^{\frac{17}{32}} \\ & +\frac{2^6}{3^6}D(q-r)^{\frac{33}{64}}+\frac{2^7}{3^7}E(q-r)^{\frac{65}{128}}+\text{ \&c., ad inf.} \\ & +\Theta\FnM{en438}. \end{aligned}\tag{1}\]\FnT{en438}{In the text above \(\Theta\) represents some unknown function, the asymptotic value of whose ratio to \((q-r)^{\frac{1}{2}}\) is not infinite.}

The law of the coefficients will then be established by proving that
\[A=B=C=D=E=\ldots=\frac{11}{45}.\]

If there were any terms, of an order superior to that of \((q-r)^{\frac{1}{2}}\), whose indices did not obey the assumed law, any such term would make its presence felt in the course of the work; for, in the process we shall employ, the coefficient of each term has to be determined before that of any subsequent \NFolio{S4}{580}term can be found. It was in this way that the existence of terms between \((q-r)^{\frac{5}{8}}\) and \((q-r)^{\frac{1}{2}}\) was made manifest in the unsuccessful attempt to calculate the coefficient of \((q-r)^{\frac{1}{2}}\). It thus appears that the assumed law of the indices is the true one.

It will be remembered that \(p\), \(q\), \(r\), \(\ldots\), are the halves of the sharpened Hamiltonian Numbers \(E_{n+1}\), \(E_n\), \(E_{n-1}\), \(\ldots\), and that consequently the relation
\[E_{n+1}=1+\frac{E_n(E_n-1)}{1.2}-\frac{E_{n-1}(E_{n-1}-1)(E_{n-1}-2)}{1.2.3}+\ldots\]
may be written in the form
\[\begin{aligned} & p=\frac{1}{2}+\frac{q(2q-1)}{2}-\frac{r(2r-1)(2r-2)}{2.3}+\frac{s(2s-1)(2s-2)(2s-3)}{2.3.4} \\ & -\frac{t(2t-1)(2t-2)(2t-3)(2t-4)}{2.3.4.5}+\frac{u(2u-1)(2u-2)(2u-3)(2u-4)(2u-5)}{2.3.4.5.6} \\ & -\ldots \end{aligned}\tag{2}\]

The comparison of this value of \(p\) with that given by (1) furnishes an equation which, after several reductions have been made, in which special attention must be paid to the order of the quantities under consideration, ultimately leads to the determination of the values \(A\), \(B\), \(C\), \(\ldots\), in succession.

Taking unity to represent the order of \(q\), the orders of
\[p, q, r, s, t, u, v, w, \ldots\]
will be
\[2, 1, \frac{1}{2}, \frac{1}{4}, \frac{1}{8}, \frac{1}{16}, \frac{1}{32}, \frac{1}{64}, \ldots\]

Hence, after expanding each of the binomials on the right-hand side of (1) and arranging the terms in descending order, retaining only terms for which the order is superior to \(\frac{1}{2}\), we shall find
\[\begin{array}{ccrl} \text{Order} & 2 & p=q^2 & \\ \text{„} & \frac{3}{2} & -2qr+\frac{4}{3}q^{\frac{3}{2}} & \\ \text{„} & 1 & +r^2-2q^{\frac{1}{2}}r+\frac{29}{18}q & \\ \text{„} & \frac{3}{4} & & +\frac{10}{81}q^{\frac{3}{4}} \\ \text{„} & \frac{5}{8} & & +\frac{2^3}{3^3}Aq^{\frac{5}{8}} \\ \text{„} & \frac{9}{16} & & +\frac{2^4}{3^4}Bq^{\frac{9}{16}} \\ \text{„} & \frac{17}{32} & & +\frac{2^5}{3^5}Cq^{\frac{17}{32}} \\ \text{„} & \frac{33}{64} & & +\frac{2^6}{3^6}Dq^{\frac{33}{64}} \\ \text{„} & \frac{65}{128} & & +\frac{2^7}{3^7}Eq^{\frac{65}{128}}+\ldots. \end{array}\tag{3}\]

Again, retaining only those terms of (2) whose order is superior to \(\frac{1}{2}\), we have
\[\begin{array}{lccccc} & p=q^2; & -\frac{2}{3}r^3; & -\frac{1}{2}q+r^2+\frac{1}{3}s^4; & -s^3; & -\frac{2}{15}t^5 \\ \text{Order} & 2; & \frac{2}{2}\Sic{414}; & 1; & \frac{3}{4}; & \frac{5}{8}. \end{array}\tag{4}\]

\NFolio{S4}{581}From (3) and (4) we obtain by subtraction
\[\begin{array}{ccrl} \text{Order} & \frac{3}{2} & 0=\frac{2}{3}r^3-2qr & +\frac{4}{3}q^{\frac{3}{2}} \\ \text{„} & 1 & -\frac{1}{3}s^4-2q^{\frac{1}{2}}r & +\frac{19}{9}q \\ \text{„} & \frac{3}{4} & +s^3 & +\frac{10}{81}q^{\frac{3}{4}} \\ \text{„} & \frac{5}{8} & +\frac{2}{15}t^5 & +\frac{2^3}{3^3}Aq^{\frac{5}{8}} \\ \text{„} & \frac{9}{16} & & +\frac{2^4}{3^4}Bq^{\frac{9}{16}} \\ \text{„} & \frac{17}{32} & & +\frac{2^5}{3^5}Cq^{\frac{17}{32}} \\ \text{„} & \frac{33}{64} & & +\frac{2^6}{3^6}Dq^{\frac{33}{64}} \\ \text{„} & \frac{65}{128} & & +\frac{2^7}{3^7}Eq^{\frac{65}{128}}+\ldots. \end{array}\tag{5}\]

Changing \(p\), \(q\), \(r\), \(\ldots\) into \(q\), \(r\), \(s\), \(\ldots\) respectively, equation (4) becomes
\[q=r^2-\frac{2}{3}s^3-\frac{1}{2}r+s^2+\frac{1}{3}t^4-t^3-\frac{2}{15}u^5,\]
so that, if we assume \(q=r^2(1-\alpha)\), the order of \(\alpha\) will be the same as that of \(r^{-2}s^3\), namely, \(-\frac{2}{2}+\frac{3}{4}=-\frac{1}{4}\).

Hence, if we substitute \(r^2(1-\alpha)\) for \(q\) in (5), neglecting in the result quantities of the order \(\frac{1}{2}\), we shall find
\[\begin{aligned} & \frac{2}{3}r^3-2qr+\frac{4}{3}q^{\frac{3}{2}}-\frac{1}{3}s^4-2q^{\frac{1}{2}}r+\frac{19}{9}q \\ & =\frac{2}{3}r^3-2r^3(1-\alpha)+\frac{4}{3}r^3\left(1-\frac{3}{2}\alpha+\frac{3}{8}\alpha^2+\frac{1}{16}\alpha^3\right) \\ & \quad -\frac{1}{3}s^4-2r^2\left(1-\frac{1}{2}\alpha\right)+\frac{19}{9}r^2(1-\alpha) \\ & =\frac{1}{2}r^3\alpha^2+\frac{1}{12}r^3\alpha^3-\frac{1}{3}s^4+\frac{1}{9}r^2-\frac{10}{9}r^2\alpha; \end{aligned}\]
while at the same time, since the order of \(r^{\frac{3}{2}}\alpha\) does not exceed \(\frac{1}{2}\), we have
\[q^{\frac{3}{4}}=r^{\frac{3}{2}}(1-\alpha)^{\frac{3}{2}}\Sic{415}=r^{\frac{3}{2}},\]
and in like manner
\[q^{\frac{5}{8}}=r^{\frac{5}{4}},\quad q^{\frac{9}{16}}=r^{\frac{9}{8}},\text{ and so on.}\]

Thus equation (5) becomes
\[\begin{array}{ccrl} \text{Order} & 1 & 0=\frac{1}{2}r^3\alpha^2-\frac{1}{3}s^4+\frac{1}{9}r^2 & \\ \text{„} & \frac{3}{4} & +\frac{1}{12}r^3\alpha^3-\frac{10}{9}r^2\alpha+s^3 & +\frac{10}{81}r^{\frac{3}{2}} \\ \text{„} & \frac{5}{8} & +\frac{2}{15}t^5 & +\frac{2^3}{3^3}Ar^{\frac{5}{4}} \\ \text{„} & \frac{9}{16} & & +\frac{2^4}{3^4}Br^{\frac{9}{8}} \\ \text{„} & \frac{17}{32} & & +\frac{2^5}{3^5}Cr^{\frac{17}{16}} \\ \text{„} & \frac{33}{64} & & +\frac{2^6}{3^6}Dr^{\frac{33}{32}} \\ \text{„} & \frac{65}{128} & & +\frac{2^7}{3^7}Er^{\frac{65}{64}}+\ldots \end{array}\tag{6}\]
where
\[\begin{array}{lcccc} & \alpha=\frac{2}{3}r^{-2}s^3; & +\frac{1}{2}r^{-1}-r^{-2}s^2-\frac{1}{3}r^{-2}t^4; & +r^{-2}t^3; & +\frac{2}{15}r^{-2}u^5, \\ \text{order} & -\frac{1}{4}; & -\frac{1}{2}; & -\frac{5}{8}; & -\frac{11}{16}. \end{array}\]

Let
\[\alpha=\frac{2}{3}r^{-2}s^3(1+\alpha')\]
then
\[\alpha'=\frac{3}{2}s^{-3}\left(\frac{1}{2}r-s^2-\frac{1}{3}t^4+t^3+\frac{2}{15}u^5\right)\]
where terms as far as, but not beyond, \(-\frac{7}{16}\) (which is the order of \(s^{-3}u^5\)) have been retained.
\NFolio{S4}{582}\[\begin{array}{lcccccccccc} \text{Now} & p & \text{consists of terms whose orders are} & 2, & \frac{3}{2}, & 1, & \frac{3}{4}, & \frac{5}{8}, & \frac{1}{2}, & \ldots \\ & q & \text{”} \quad \text{”} \quad \text{”} & 1, & \frac{3}{4}, & \frac{1}{2}, & \frac{3}{8}, & \frac{5}{16}, & \frac{1}{4}, & \ldots \\ & \alpha & \text{”} \quad \text{”} \quad \text{”} & & -\frac{1}{4}, & -\frac{1}{2}, & -\frac{5}{8}, & -\frac{11}{16}, & -\frac{3}{4}, & \ldots \\ & \alpha' & \text{”} \quad \text{”} \quad \text{”} & & & -\frac{1}{4}, & -\frac{3}{8}, & -\frac{7}{16}, & -\frac{1}{2}, & \ldots. \end{array}\]

Thus the order of \(\alpha'\) is \(-\frac{1}{4}\), and in the above expression all terms of \(\alpha'\) superior to \(-\frac{1}{2}\) have been retained, and consequently (rejecting the square of \(\alpha'\) whose order is \(-\frac{1}{2}\)) in the first line of (6) we may write
\[\begin{aligned} \frac{1}{2}r^3\alpha^2 &= \frac{2}{9}r^{-1}s^6(1 + 2\alpha') \\ &= \frac{2}{9}r^{-1}s^6 + \frac{2}{3}r^{-1}s^3(\frac{1}{2}r - s^2 - \frac{1}{3}t^4 + t^3 + \frac{2}{15}u^5) \\ &= \frac{2}{9}r^{-1}s^6 + \frac{1}{3}s^3 - \frac{2}{3}r^{-1}s^5 - \frac{2}{9}r^{-1}s^3t^4 + \frac{2}{3}r^{-1}s^3t^3 + \frac{4}{45}r^{-1}s^3u^5. \end{aligned}\]

In the second line of (6) we may reject the whole of \(\alpha'\), since its order is \(-\frac{1}{4}\), and write
\[\begin{aligned} & \frac{1}{12}r^3\alpha^3 - \frac{10}{9}r^2\alpha + s^3 \\ &= \frac{2}{81}r^{-3}s^9 + \frac{7}{27}s^3. \end{aligned}\]

After substituting their values for the terms in (6) which contain \(\alpha\), and at the same time dividing throughout by \(\frac{2}{3}\), we shall obtain
\[\begin{array}{ccl} \text{Order} & 1 & 0 = \frac{1}{3}r^{-1}s^6 - \frac{1}{2}s^4 + \frac{1}{6}r^2 \\ \text{”} & \frac{3}{4} & + \frac{1}{27}r^{-3}s^9 - r^{-1}s^5 - \frac{1}{3}r^{-1}s^3t^4 + \frac{8}{9}s^3 + \frac{5}{27}r^{\frac{3}{2}} \\ \text{”} & \frac{5}{8} & + r^{-1}s^3t^3 + \frac{1}{5}t^5 + \frac{2^2}{3^2}Ar^{\frac{5}{4}} \\ \text{”} & \frac{9}{16} & + \frac{2}{15}r^{-1}s^3u^5 + \frac{2^3}{3^3}Br^{\frac{9}{8}} \\ \text{”} & \frac{17}{32} & + \frac{2^4}{3^4}Cr^{\frac{17}{16}} \\ \text{”} & \frac{33}{64} & + \frac{2^5}{3^5}Dr^{\frac{33}{32}} \\ \text{”} & \frac{65}{128} & + \frac{2^6}{3^6}Er^{\frac{65}{64}} + \ldots \end{array} \tag{7}\]

We now write
\[r = s^2(1 - \beta) \text{ and } \beta = \frac{2}{3}s^{-2}t^3(1 + \beta')\]
where, observing that the values of \(\beta\) and \(\beta'\) can be immediately deduced from those of \(\alpha\) and \(\alpha'\) by changing \(r\), \(s\), \(t\), \(\ldots\) into \(s\), \(t\), \(u\), \(\ldots\), it is evident that \(\beta\) and \(\beta'\) are both of the order \(-\frac{1}{8}\); for \(\alpha\) and \(\alpha'\) are both of the order \(-\frac{1}{4}\). Thus (neglecting quantities whose order is equal to, or less than, \(\frac{1}{2}\)) we have
\[\begin{aligned} & \frac{1}{3}r^{-1}s^6 - \frac{1}{2}s^4 + \frac{1}{6}r^2 \\ &= \frac{1}{3}s^4(1 + \beta + \beta^2 + \beta^3) - \frac{1}{2}s^4 + \frac{1}{6}s^4(1 - 2\beta + \beta^2) = \frac{1}{2}s^4\beta^2 + \frac{1}{3}s^4\beta^3 \\ &= \frac{2}{9}t^6(1 + 2\beta') + \frac{8}{81}s^{-2}t^9 \\ &= \frac{2}{9}t^6 + \frac{2}{3}t^3(\frac{1}{2}s - t^2 - \frac{1}{3}u^4 + u^3 + \frac{2}{15}v^5) + \frac{8}{81}s^{-2}t^9 \\ &= \frac{2}{9}t^6; + \frac{1}{3}st^3 - \frac{2}{3}t^5 - \frac{2}{9}t^3u^4 + \frac{8}{81}s^{-2}t^9; + \frac{2}{3}t^3u^3; + \frac{4}{45}t^3v^5. \end{aligned}\]
\[\text{Order} \quad \frac{3}{4}\ ; \quad \frac{5}{8}\ ; \quad \frac{9}{16}\ ; \quad \frac{17}{32}\ .\]
\NFolio{S4}{583}\[\begin{aligned} & \frac{1}{27}r^{-3}s^9 - r^{-1}s^5 - \frac{1}{3}r^{-1}s^3t^4 + \frac{8}{9}s^3 + \frac{5}{27}r^{\frac{3}{2}} \\ &= \frac{1}{27}s^3(1 + 3\beta) - s^3(1 + \beta) - \frac{1}{3}st^4(1 + \beta) + \frac{8}{9}s^3 + \frac{5}{27}s^3(1 - \frac{3}{2}\beta) \\ &= \frac{1}{9}s^3 - \frac{7}{6}s^3\beta - \frac{1}{3}st^4(1 + \beta) \\ &= \frac{1}{9}s^3 - \frac{1}{3}st^4; - \frac{7}{9}st^3 - \frac{2}{9}s^{-1}t^7. \end{aligned}\]
\[\text{Order} \quad \frac{3}{4}\ ; \quad \frac{5}{8}\ .\]
\[\begin{aligned} r^{-1}s^3t^3 + \frac{1}{5}t^5 + \frac{2^2}{3^2}Ar^{\frac{5}{4}} &= st^3 + \frac{1}{5}t^5 + \frac{2^2}{3^2}As^{\frac{5}{2}}, \\ \frac{2}{15}r^{-1}s^3u^5 + \frac{2^3}{3^3}Br^{\frac{9}{8}} &= \frac{2}{15}su^5 + \frac{2^3}{3^3}Bs^{\frac{9}{4}}, \end{aligned}\]
and so on.

Hence (7) becomes
\[\begin{array}{ccl} \text{Order} & \frac{3}{4} & 0 = \frac{2}{9}t^6 - \frac{1}{3}st^4 + \frac{1}{9}s^3 \\ \text{”} & \frac{5}{8} & + \frac{8}{81}s^{-2}t^9 - \frac{7}{15}t^5 - \frac{2}{9}t^3u^4 + \frac{5}{9}st^3 - \frac{2}{9}s^{-1}t^7 + \frac{2^2}{3^2}As^{\frac{5}{2}} \\ \text{”} & \frac{9}{16} & + \frac{2}{3}t^3u^3 + \frac{2}{15}su^5 + \frac{2^3}{3^3}Bs^{\frac{9}{4}} \\ \text{”} & \frac{17}{32} & + \frac{4}{45}t^3v^5 + \frac{2^4}{3^4}Cs^{\frac{17}{8}} \\ \text{”} & \frac{33}{64} & + \frac{2^5}{3^5}Ds^{\frac{33}{16}} \\ \text{”} & \frac{65}{128} & + \frac{2^6}{3^6}Es^{\frac{65}{32}} + \ldots. \end{array} \tag{8}\]

Dividing this throughout by \(\frac{2}{3}s\), and then writing
\[s = t^2(1 - \gamma) \text{ and } \gamma = \frac{2}{3}t^{-2}u^3(1 + \gamma'),\]
we obtain in exactly the same manner as before, merely altering the letters in the previous work,
\[\begin{aligned} & \frac{1}{3}s^{-1}t^6 - \frac{1}{2}t^4 + \frac{1}{6}s^2 \\ &= \frac{2}{9}u^6; + \frac{1}{3}tu^3 - \frac{2}{3}u^5 - \frac{2}{9}u^3v^4 + \frac{8}{81}t^{-2}u^9; + \frac{2}{3}u^3v^3; + \frac{4}{45}u^3w^5. \end{aligned}\]
\[\text{Order} \quad \frac{3}{8}\ ; \quad \frac{5}{16}\ ; \quad \frac{9}{32}\ ; \quad \frac{17}{64}\]
where quantities of the order \(\frac{1}{4}\), or less, are now neglected.

Similarly
\[\begin{aligned} & \frac{4}{27}s^{-3}t^9 - \frac{7}{10}s^{-1}t^5 - \frac{1}{3}s^{-1}t^3u^4 + \frac{5}{6}t^3 - \frac{1}{3}s^{-2}t^7 + \frac{2}{3}As^{\frac{3}{2}} \\ &= \frac{4}{27}t^3(1 + 3\gamma) - \frac{7}{10}t^3(1 + \gamma) - \frac{1}{3}tu^4(1 + \gamma) + \frac{5}{6}t^3 - \frac{1}{3}t^3(1 + 2\gamma) + \frac{2}{3}At^3(1 - \frac{3}{2}\gamma) \\ &= (\frac{2}{3}A - \frac{7}{135})t^3 - \frac{1}{3}tu^4 - (A + \frac{83}{90})t^3\gamma - \frac{1}{3}tu^4\gamma \\ &= (\frac{2}{3}A - \frac{7}{135})t^3 - \frac{1}{3}tu^4; - (\frac{2}{3}A + \frac{83}{135})tu^3 - \frac{2}{9}t^{-1}u^7. \end{aligned}\]
\[\text{Order} \quad \frac{3}{8}\ ; \quad \frac{5}{16}\ .\]
\[\begin{aligned} s^{-1}t^3u^3 + \frac{1}{5}u^5 + \frac{2^2}{3^2}Bs^{\frac{5}{4}} &= tu^3 + \frac{1}{5}u^5 + \frac{2^2}{3^2}Bt^{\frac{5}{2}} \\ \frac{2}{15}s^{-1}t^3v^5 + \frac{2^3}{3^3}Cs^{\frac{9}{8}} &= \frac{2}{15}tv^5 + \frac{2^3}{3^3}Ct^{\frac{9}{4}}, \end{aligned}\]
and so on.

Thus (8) becomes
\[\begin{array}{ccl} \text{Order} & \frac{3}{8} & 0 = \frac{2}{9}u^6 - \frac{1}{3}tu^4 + (\frac{2}{3}A - \frac{7}{135})t^3 \\ \text{”} & \frac{5}{16} & + \frac{8}{81}t^{-2}u^9 - \frac{7}{15}u^5 - \frac{2}{9}u^3v^4 + (\frac{97}{135} - \frac{2}{3}A)tu^3 - \frac{2}{9}t^{-1}u^7 + \frac{2^2}{3^2}Bt^{\frac{5}{2}} \\ \text{”} & \frac{9}{32} & + \frac{2}{3}u^3v^3 + \frac{2}{15}tv^5 + \frac{2^3}{3^3}Ct^{\frac{9}{4}} \\ \text{”} & \frac{17}{64} & + \frac{4}{45}u^3w^5 + \frac{2^4}{3^4}Dt^{\frac{17}{8}} \\ \text{”} & \frac{33}{128} & + \frac{2^5}{3^5}Et^{\frac{33}{16}} + \ldots. \end{array}\]

\NFolio{S4}{584}Now the terms of the highest order in this equation must vanish when we write \(t = u^2\), and therefore \(\frac{2}{9} - \frac{1}{3} + \frac{2}{3}A - \frac{7}{135} = 0\), which gives \(A = \frac{11}{45}\). Substituting this value for \(A\), we find
\[\begin{array}{ccl} \text{Order} & \frac{3}{8} & 0 = \frac{2}{9}u^6 - \frac{1}{3}tu^4 + \frac{1}{9}t^3 \\ \text{”} & \frac{5}{16} & + \frac{8}{81}t^{-2}u^9 - \frac{7}{15}u^5 - \frac{2}{9}u^3v^4 + \frac{5}{9}tu^3 - \frac{2}{9}t^{-1}u^7 + \frac{2^2}{3^2}Bt^{\frac{5}{2}} \\ \text{”} & \frac{9}{32} & + \frac{2}{3}u^3v^3 + \frac{2}{15}tv^5 + \frac{2^3}{3^3}Ct^{\frac{9}{4}} \\ \text{”} & \frac{17}{64} & + \frac{4}{45}u^3w^5 + \frac{2^4}{3^4}Dt^{\frac{17}{8}} \\ \text{”} & \frac{33}{128} & + \frac{2^5}{3^5}Et^{\frac{33}{16}} + \ldots, \end{array}\]
which is a mere repetition of equation (8), with all the letters moved forward one place. Hence it is evident that, if we treat this equation as we treated (8), we shall find \(B = \frac{11}{45}\), arriving, at the same time, at another equation which will be merely a repetition of (8), with all its letters moved forward two places; and this process can be continued as long as we please.

Thus we arrive at the result---
\[A = B = C = D = E = \ldots = \frac{11}{45},\]
and the asymptotic development for Hypothenusal Numbers
\[\begin{aligned} p - q = (q - r)^2 &+ \frac{4}{3}(q - r)^{\frac{3}{2}} + \frac{11}{18}(q - r) + \frac{10}{81}(q - r)^{\frac{3}{4}} \\ &+ \frac{11}{45}(q - r)^{\frac{1}{2}}\{\frac{2^3}{3^3}(q - r)^{\frac{1}{8}} + \frac{2^4}{3^4}(q - r)^{\frac{1}{16}} + \frac{2^5}{3^5}(q - r)^{\frac{1}{32}} + \ldots\} \end{aligned}\]
is established.

Comparing this with the corresponding formula for Hamiltonian Numbers,
\[p = q^2 - \frac{2}{3}q(q^{\frac{1}{2}} + q^{\frac{1}{4}} + q^{\frac{1}{8}} + q^{\frac{1}{16}} + \ldots + q^{(\frac{1}{2})^i}) + \Xi q,\]
given at the beginning of the third section, it will be noticed that each of the two developments begins with an irregular portion consisting respectively of four and one terms, followed by a regular series. In the one case the regular portion is \(\frac{11}{45}(q - r)^{\frac{1}{2}}\), multiplied by a series whose general term is \(\frac{2^n}{3^n}(q - r)^{(\frac{1}{2})^n}\); in the other it consists of a series of terms of the form \(q^{(\frac{1}{2})^n}\) multiplied by \(-\frac{2}{3}q\).

\UnitStart{52}{PAPER 52}{52. On What Are Called Hamilton's Numbers}
\NFolio{S4}{585}\PaperTitle{On What Are Called Hamilton's Numbers}
\SourceLine{\emph{Compte Rendu de l'Assoc. Française} (\emph{Toulouse}), 1887, pp. 164--168.}
Consider the table below, formed by a procedure that more or less explains itself:
\[\begin{array}{cccccccc} 1 & 0 & 0 & 0 & 0 & 0 & 0 & \ldots. \\ \hline & 1 & 1 & 1 & 1 & 1 & 1 & \ldots. \\ \hline & & 2 & 3 & 4 & 5 & 6 & \ldots. \\ & & 1 & 5 & 9 & 14 & 20 & \ldots. \\ \hline & & & 6 & 15 & 29 & 49 & \ldots \\ & & & 5 & 21 & 50 & 99 & \ldots \\ & & & 4 & 26 & 76 & 175 & \ldots \\ & & & 3 & 30 & 106 & 281 & \ldots \\ & & & 2 & 33 & 139 & 420 & \ldots \\ & & & 1 & 35 & 174 & 594 & \ldots \\ \hline & & & & 36 & 210 & 804 & \ldots \\ & & & & . & . & . & \ldots \\ & & & & . & . & . & \ldots \end{array}.\]

This table can be extended indefinitely.

We see that it falls into tiers, and that the initial numbers of the first rows of these tiers are
\[1, 1, 2, 6, 36.\]

By adding them in succession and adding unity to the sums, we get the numbers 2, 3, 5, 11, 47 \(\ldots\).

These are what I call Hamilton's numbers. He found the numbers 11, 47, and also the number that comes after 47, that is, 923, in a report he published in the \emph{Reports of the British Association} for 1836 on Jerrard's method for reducing equations of the fifth degree. The method in fact goes back to Bring, Professor at Lund, who published it in 1786 in a pamphlet that remained unknown or forgotten. Just as we can remove 3 terms from an equation of degree at least 5 without solving any equation of degree higher than 3, so we can \NFolio{S4}{586}remove 4 terms from an equation of degree at least 11 without solving equations of degree higher than 4; 5 terms from an equation of degree at least 47 without solving equations of degree higher than 5; and so on.

But we must point out here that the same thing will hold for equations of degrees generally lower than those given by Hamilton's numbers. In fact, for 11, 47, 923 \(\ldots\) we can substitute 10, 44, 905 \(\ldots\). But the system of resolvent equations grows more complicated when we lower the minimum degree. Thus, for example, it is quite true that to remove 4 terms from an equation of degree 10, the system to be solved will contain no equation of degree higher than 4. But there will be 3 equations of this degree to solve, whereas when the given equation is of degree 11 or higher than 11, we have to solve (in combination, of course, with cubic, quadratic, and linear equations) only one biquadratic equation instead of three. And so it is in general.

To find Hamilton's numbers, my fellow worker, Mr. Hammond, has found a scale of relation of marvelous simplicity.

From the successive rows of the table we can form the functions
\[\begin{array}{rcl} 1 + 0x + 0x^2 + 0x^3 + 0x^4 \ldots & \text{say} & F_0 \text{ (which is in fact unity).} \\ x + x^2 + x^3 + x^4 \ldots & \text{”} & F_1 \\ 2x^2 + 3x^3 + 4x^4 \ldots & \text{”} & F_2 \\ x^2 + 5x^3 + 9x^4 \ldots & \text{”} & {}^1F_2 \\ 6x^3 + 15x^4 \ldots & \text{”} & {}^2F_2 = F_3 \\ 5x^3 + 21x^4 \ldots & \text{”} & {}^1F_3 \\ 4x^3 + 26x^4 \ldots & \text{”} & {}^2F_3 \\ 3x^3 + 30x^4 \ldots & \text{”} & {}^3F_3 \\ 2x^3 + 33x^4 \ldots & \text{”} & {}^4F_3 \\ x^3 + 35x^4 \ldots & \text{”} & {}^5F_3 \\ 36x^4 \ldots & \text{”} & {}^6F_3 = F_4 \end{array},\]
and so on.

Let us give 1, 1, 2, 6, 36 \(\ldots\) the names \(a_0\), \(a_1\), \(a_2\), \(a_3\), \(a_4\) \(\ldots\). Then it is easy to see that in general \({}^{a_n}F_n = F_{n+1}\), but we also see that
\[{}^{i+1}F_n = (1 - x)^{-1}\,{}^iF_n - x^n.\]

Therefore
\[\begin{aligned} F_{n+1} - (1 - x)^{-a_n} . F_n &= - x^n\{1 + (1 - x)^{-1} + (1 - x)^{-2} + \ldots + (1 - x)^{-a_n+1}\} \\ &= x^{n-1}\{(1 - x) - (1 - x)^{-a_n+1}\}. \end{aligned}\]

Put \(a_0 + a_1 + a_2 + \ldots + a_n = S_{n+1}\). Then, multiplying the equation by \((1 - x)^{S_{n+1}}\), we get
\[(1 - x)^{S_{n+1}} . F_{n+1} - (1 - x)^{S_n} . F_n = x^{n-1}(1 - x)^{S_{n+1}+1} - x^{n-1}(1 - x)^{S_n+1}.\]

\NFolio{S4}{587}This equation, which holds for all values of \(S_n\) down to but not including \(S_1\), remains true as an identity even for \(S_0\) if we put \(S_0 = 0\). Then, giving \(n\) all the values from \(n - 1\) down to 0 inclusive and adding the equations so formed, we readily get
\[\begin{aligned} & (1 - x)^{S_n}F_n - 1 + x^{-1}(1 - x) - x^{n-1}(1 - x)^{S_n+1} \\ &\quad = x^{n-2}(1 - x)^{S_n+2} + x^{n-3}(1 - x)^{S_{n-1}+2} + x^{n-4}(1 - x)^{S_{n-2}+2} + \ldots. \end{aligned}\]

If we compare the coefficients of \(x^n\) in this equation, remembering that the coefficient of \(x^n\) in \(F_n\) is \(a_n\), that is, \(S_{n+1} - S_n\), and that \(S_n + 1\) is Mr. Hamilton's \(n\)th number, so that \(S_n + 2\), which I shall call \(E_n\), is that number increased by unity, we find
\[E_{n+1} = 1 + E_n . \frac{E_n - 1}{2} - \frac{E_{n-1}(E_{n-1} - 1)(E_{n-1} - 2)}{2.3} + \ldots,\]
a formula relating Hamilton's numbers that we may write in the symmetrical form
\[1 - (E_n)_1 + (E_{n-1})_2 - (E_{n-2})_3 \ldots = 0.\]

By increasing Hamilton's numbers by unity, we get for \(E\) the successive values
\[3, 4, 6, 12, 48, 924,\]
which are very easily found from the formula just given.

Thus, for example:
\[\begin{array}{ccccccccrcr} \frac{3.2}{2} & & & & & & & = & 4 - 1 & = & 3 \\ \frac{4.3}{2} & - & \frac{3.2.1}{1.2.3} & & & & & = & 6 - 1 & = & 5 \\ \frac{6.5}{2} & - & \frac{4.3.2}{1.2.3} & & & & & = & 12 - 1 & = & 11 \\ \frac{12.11}{2} & - & \frac{6.5.4}{1.2.3} & + & \frac{4.3.2.1}{1.2.3.4} & & & = & 48 - 1 & = & 47 \\ \frac{48.47}{2} & - & \frac{12.11.10}{1.2.3} & + & \frac{6.5.4.3}{1.2.3.4} & & & = & 924 - 1 & = & 923 \\ \frac{924.923}{2} & - & \frac{48.47.46}{2.3} & + & \frac{12.11.10.9}{1.2.3.4} & - & \frac{6.5.4.3.2}{1.2.3.4.5} & = & 409620 - 1 & = & 409619. \end{array}\]

Hamilton's numbers computed in this way are
\[2, 3, 5, 11, 47, 923, 409619, 83763206255 \ldots,\]
where, as a first asymptotic approximation, we may observe that if \(u_x\) is the number in position \(x\), \(u_{x+1} \div u_x^2\) gets closer and closer to \(\frac{1}{2}\) but is always less than unity as \(x\) increases without bound.

Such is the quite remarkable formula found by Mr. Hammond, whose proof I have simplified and shortened a little.

A paper on Hamilton's numbers, by Mr. Hammond and myself, will appear shortly in the \emph{Philosophical Transactions}.

\UnitStart{53}{PAPER 53}{53. Note on a Proposed Addition to the Vocabulary of Ordinary Arithmetic}
\NFolio{S4}{588}\PaperTitle{Note on a Proposed Addition to the Vocabulary of Ordinary Arithmetic\Fn{Perhaps I may without immodesty lay claim to the appellation of the Mathematical Adam, as I believe that I have given more names (passed into general circulation) to the creatures of the mathematical reason than all the other mathematicians of the age combined.}}
\SourceLine{\emph{Nature}, \textsc{xxxvii}. (1888), pp. 152, 153.}
\textsc{The} total number of distinct primes which divide a given number I call its Manifoldness or Multiplicity.

A number whose Manifoldness is \(n\) I call an \(n\)-fold number. It may also be called an \(n\)-ary number, and for \(n = 1,\penalty300  2,\penalty300  3,\penalty300  4,\penalty300  \ldots\) a unitary (or primary), a binary, a ternary, a quaternary, \(\ldots\) number. Its prime divisors I call the \emph{elements} of a number; the highest powers of these elements which divide a number its \emph{components}; the degrees of these powers its \emph{indices}; so that the indices of a number are the totality of the indices of its several components. Thus, we may say, a prime is a one-fold number whose index is unity.

So, too, we may say that all the components but one of an odd perfect number must have even indices, and that the excepted one must have its base and index each of them congruous to 1 to modulus 4.

Again, a remarkable theorem of Euler, contained in a memoir relating to the Divisors of Numbers (\emph{Opuscula Minora}, \textsc{ii}. p. 514), may be expressed by saying that \emph{every even perfect number is a two-fold number, one of whose} components \emph{is a prime, and such that when augmented by unity it becomes a power of} 2, \emph{and double the other component}\Fn{It may be well to recall that a perfect number is one which is the half of the sum of its divisors. The converse of the theorem in the text, namely that \(2^n(2^{n+1} - 1)\), when \(2^{n+1} - 1\) is a prime, is a perfect number, is enunciated and proved by Euclid in the 36th (the last) proposition of the 9th Book of the “Elements,” the second factor being expressed by him as the sum of a geometric series whose first term is unity and the common ratio 2. In Isaac Barrow's English translation, published in 1660, the enunciation is as follows: “If from a unite be taken how many numbers soever 1, \(A\), \(B\), \(C\), \(D\), in double proportion continually, until the whole added together \(E\) be a prime number; and if this whole \(E\) multiplying the last produce a number \(F\), that which is produced \(F\) shall be a perfect number.” \NPar The direct theorem that every even perfect number is of the above form could probably only have been proved with extreme difficulty, if at all, by the resources of Greek Arithmetic. Euler's proof is not very easy to follow in his own words, but is substantially as follows: \NPar Suppose \(P\) (an even perfect number) \(= 2^nA\). Then, using in general \(\int X\) to denote the sum of the divisors of \(X\), \[2 = \frac{\int P}{P} = \frac{\int 2^n . \int A}{2^nA} = \frac{2^{n+1} - 1}{2^n} . \frac{\int A}{A}.\] Hence \[\frac{\int A}{A} = \frac{2^{n+1}}{2^{n+1} - 1}, \text{ say } = \frac{Q + 1}{Q}.\] Hence \(A = \mu Q\), and \(\int A = 1 + \mu + Q + \mu Q + \ldots\) (if \(\mu\) be supposed \(> 1\)). Hence unless \(\mu = 1\) and at the same time \(Q\) is a prime \[\int A > \mu(Q + 1),\] that is \(\frac{\int A}{A}\) is greater than itself. \NPar Hence an even number \(P\) cannot be a perfect number if it is not of the form \(2^n(2^{n+1} - 1)\), where \(2^{n+1} - 1\) is a prime, which of course implies that \(n + 1\) must itself be a prime. \NPar It is remarkable that Euler makes no reference to Euclid in proving his own theorem. It must always stand to the credit of the Greek geometers that they succeeded in discovering a class of perfect numbers which in all probability are the only numbers which are perfect. Reference is made to \emph{so-called} perfect numbers in Plato's “Republic,” H, 546 B, and also by Aristotle, Probl. I E 3 and “Metaph.” A 5. Mr Margoliouth has pointed out to me that Muhamad Al-Sharastani, in his \emph{Book of Religious and Philosophical Sects}, Careton\Sic{429}, 1856\Sic{430}, p. 267 of the Arabic text, assigns reasons for regarding all the numbers up to 10 inclusive as perfect numbers, which he attributes to Pythagoras, but which are purely fanciful and entitled to no more serious consideration than the late Dr Cummings's ingenious speculations on the number of the Beast. My particular attention was called to perfect numbers by a letter from Mr Christie, dated from “Carlton, Selby,” containing some inquiries relative to the subject.}.

\NFolio{S4}{589}Euler's function \(\phi(n)\), which means the number of numbers not exceeding \(n\) and prime to it, I call the \emph{totient} of \(n\); and in the new nomenclature we may enunciate that \emph{the totient of a number is equal to the product of that number multiplied by the several excesses of unity above the reciprocals of its elements.} The numbers prime to a number and less than it, I call its \emph{totitives.}

Thus we may express Wilson's generalized theorem by saying that any number is contained as a factor in the product of its totitives increased by unity if it is the number 4, or a prime, or the double of a prime, and diminished by unity in every other case.

I am in the habit of representing the totient of \(n\) by the symbol \(\tau n\), \(\tau\) (taken from the initial of the word it denotes) being a less hackneyed letter than Euler's \(\phi\), which has no claim to preference over any other letter of the Greek alphabet, but rather the reverse.

It is easy to prove that the half of any perfect number must exceed in magnitude its totient.

Hence, since \(\frac{3}{2} . \frac{5}{4}\) is less than 2, it follows that no odd two-fold perfect number exists.

\NFolio{S4}{590}Similarly, the fact of \(\frac{3}{2} . \frac{7}{6} . \frac{11}{10}\) being less than 2 is sufficient to show that 3, 5 must be the two least elements of any three-fold perfect number; furthermore, \(\frac{3}{2} . \frac{5}{4} . \frac{17}{16}\) being less than 2, shows that 11 or 13 must be the third element of any such number if it exists\Fn{3, 5, 7 can never co-exist as elements in \emph{any} perfect number as shown by the fact that \(\frac{1 + 3 + 3^2}{9} . \frac{1 + 5}{5} . \frac{1 + 7 + 49}{49}\), that is \(\frac{26}{15}\left(1 + \frac{1}{7} + \frac{1}{49}\right)\), is \emph{greater} than 2. Thus we see that no perfect number can be a multiple of 105. So again the fact that \(\frac{5}{4} . \frac{7}{6} . \frac{11}{10} . \frac{13}{12} . \frac{17}{16} . \frac{19}{18}\) is \emph{less} than 2 is sufficient to prove that any odd perfect number of multiplicity less than 7 must be divisible by 3.}---each of which hypotheses admits of an easy disproof. But to disprove the existence of a four-fold perfect number by my actual method makes a somewhat long and intricate, but still highly interesting, investigation of a multitude of special cases. I hope, \emph{numine favente}, sooner or later to discover a general principle which may serve as a key to a universal proof of the non-existence of any other than the Euclidean perfect numbers, for a prolonged meditation on the subject has satisfied me that the existence of any one such---its escape, so to say, from the complex web of conditions which hem it in on all sides---would be little short of a miracle. Thus then there seems every reason to believe that Euclid's perfect numbers are the only perfect numbers which exist!

In the higher theory of congruences (see Serret's \emph{Cours d'Algèbre Supérieure}) there is frequent occasion to speak of “a number \(n\) which does not contain any prime factor other than those which are contained in another number \(M\).”

In the new nomenclature \(n\) would be defined as \emph{a number whose elements are all of them elements of \(M\).}

As \(\tau N\) is used to denote the totient of \(N\), so we may use \(\mu N\) to denote its multiplicity, and then a well-known theorem in congruences may be expressed as follows.

\emph{The number of solutions of the congruence}
\[x^2 - 1 \equiv 0\ (\text{mod } P)\]
is
\[\begin{array}{ll} 2^{\mu P} & \text{if } P \text{ is odd,} \\ 2^{\mu P-1} & \text{if } P \text{ is the double of an odd number,} \\ 2^{\mu P} & \text{if } P \text{ is the quadruple of an odd number,} \end{array}\]
and
\[2^{\mu P+1} \text{ in every other case.}\]

In the memoir above referred to, Euler says that no one has demonstrated whether or not any odd perfect numbers exist. I have found a method for determining what (if any) odd perfect numbers exist of any specified order of manifoldness. Thus, for example, I have proved that there exist no perfect odd numbers of the 1st, 2nd, 3rd, or 4th orders of manifoldness, \NFolio{S4}{591}or in other words, no odd primary, binary, ternary, or quaternary number can be a perfect number. Had any such existed, my method must infallibly have dragged each of them to light\Fn{I have, since the above was in print, extended the proof to quinary numbers, and anticipate no difficulty in doing so for numbers of higher degrees of multiplicity, so that it is to be hoped that the way is now paved towards obtaining a general proof of this \emph{palmary} theorem.}.

In connection with the theory of perfect numbers I have found it useful to denote \(p^i - 1\) when \(p\) and \(i\) are left general as the Fermatian function, and when \(p\) and \(i\) have specific values as the \(i\)th Fermatian of \(p\). In such case \(p\) may be called the base, and \(i\) the index of the Fermatian.

Then we may express Fermat's theorem by saying that \emph{either the Fermatian itself whose index is one unit below a given prime or else its base must be divisible by that prime}\Fn{So too we may state the important theorem that if \emph{an element of a Fermatian is its index the component which has that index for its base must be its square.}}.

It is also convenient to speak of a Fermatian divided by the excess of its base above unity as a Reduced Fermatian and of that excess itself as the Reducing Factor.

The spirit of my actual method of disproving the existence of odd perfect numbers consists in showing that an \(n\)-fold perfect number must have more than \(n\) elements, which is absurd. The chief instruments of the investigation are the two inequalities to which the elements of any perfect number must be subject and the properties of the prime divisors of a Reduced Fermatian with an odd prime index.

\UnitStart{54}{PAPER 54}{54. On Certain Inequalities Relating to Prime Numbers}
\NFolio{S4}{592}\PaperTitle{On Certain Inequalities Relating to Prime Numbers}
\SourceLine{\emph{Nature}, \textsc{xxxviii}. (1888), pp. 259--262.}
I \textsc{shall} begin with a method of proving that the number of prime numbers is infinite, which is not new, but which it is worth while to recall as an introduction to a similar method, by series, which will subsequently be employed in order to prove that the number of primes of the form \(4n + 3\), as also of the form \(6n + 5\), is infinite.

It is obvious that the reciprocal of the product
\[\left(1 - \frac{1}{p_1}\right)\left(1 - \frac{1}{p_2}\right)\left(1 - \frac{1}{p_3}\right) \ldots \left(1 - \frac{1}{p_{N.p}}\right)\]
(where \(p_i\) means the \(i\)th in the natural succession of primes, and \(p_{N.p}\) means the highest prime number not exceeding \(N\))\Fn{\(N.p\) itself of course denotes in the above notation the number of primes (\(p\)) not exceeding \(N\).} will be equal to
\[\frac{1}{1} + \frac{1}{2} + \frac{1}{3} + \frac{1}{4} + \frac{1}{5} + \frac{1}{6} + \ldots + \frac{1}{N} + R,\]
and therefore greater than \(\log N\) (\(R\) consisting exclusively of positive terms).

Hence
\[\left(1 + \frac{1}{p_1}\right)\left(1 + \frac{1}{p_2}\right) \ldots \left(1 + \frac{1}{p_{N.p}}\right) > M \log N,\]
where
\[M = \left(1 - \frac{1}{p_1^2}\right)\left(1 - \frac{1}{p_2^2}\right) \ldots \left(1 - \frac{1}{p_{N.p}^2}\right),\]
and is therefore greater than \(\frac{2}{\pi}\Sic{431}\).

Hence the number of terms in the product must increase indefinitely with \(N\).

By taking the logarithms of both sides we obtain the inequality
\[S_1 - \frac{1}{2}S_2 + \frac{1}{3}S_3 - \frac{1}{4}S_4 + \ldots > \log \log N + \log M,\] \NFolio{S4}{593}where in general \(S_i\) means the sum of inverse \(i\)th powers of all the primes not exceeding \(N\); and accordingly is finite, except when \(i = 1\), for any value of \(N\). We have therefore
\[S_1 > \log \log N + \text{Const.}\]
The actual value of \(S_1\) is observed to differ only by a limited quantity from the second logarithm of \(N\), but I am not aware whether this has ever been strictly proved.

Legendre has found that for large values of \(N\)
\[\left(1 - \frac{1}{3}\right)\left(1 - \frac{1}{5}\right) \ldots \left(1 - \frac{1}{p_{N.p}}\right) = \frac{1\cdot104}{\log N}.\]

Consequently
\[\left(1 - \frac{1}{p_1}\right)\left(1 - \frac{1}{p_2}\right) \ldots \left(1 - \frac{1}{p_{N.p}}\right) = \frac{\cdot552}{\log N}.\]

This would show that the value of our \(R\) bears a finite ratio to \(\log N\); calling it \(\theta \log N\) we obtain, according to Legendre's formula,
\[\frac{1}{1 + \theta} = \cdot552, \text{ which gives } \theta = \cdot811,\]
so that the nebulous matter, so to say, in the expansion of the reciprocal of the product of the differences between unity and the reciprocals of all the primes not exceeding a given number, stands in the relation of about 4 to 5 to the condensed portion consisting of the reciprocals of the natural numbers.

I will now proceed to establish similar inequalities relating to prime numbers of the respective forms \(4n + 3\) and \(6n + 5\).

Beginning with the case \(4n + 3\), I shall use \(q_j\) to signify the \(j\)th in the natural succession of primes of the form \(4n + 3\), and \(q_{N.q}\) to signify the highest \(q\) not exceeding \(N\), \(N.q\) itself signifying the number of \(q\)'s not exceeding \(N\).

Let us first, without any reference to convergence, consider the product obtained by the usual mode of multiplication of the infinite series
\[S = 1 - \frac{1}{3} + \frac{1}{5} - \frac{1}{7} + \frac{1}{9} - \ldots \text{ \emph{ad inf.}}\]
by the product
\[\frac{1}{1 - \frac{1}{2}} . \frac{1 + \frac{1}{q_1}}{1 - \frac{1}{q_1}} . \frac{1 + \frac{1}{q_2}}{1 - \frac{1}{q_2}} . \frac{1 + \frac{1}{q_3}}{1 - \frac{1}{q_3}} \ldots \text{ \emph{ad inf.}}\]

It is clear that the effect of the multiplication of \(S\) by the numerator of the above product will be to deprive the series \(S\) of all its negative terms. Then the effect of dividing by the denominator of the product, with the \NFolio{S4}{594}exception of the factor \(1 - \frac{1}{2}\), will be to restore all the obliterated terms, but with the sign \(+\) instead of \(-\). Lastly, the effect of multiplying by the reciprocal of \((1 - \frac{1}{2})\) will be to supply the even numbers that were wanting in the denominators of the terms of \(S\), and we shall thus get the indefinite series
\[1 + \frac{1}{2} + \frac{1}{3} + \frac{1}{4} + \ldots \text{ \emph{ad inf.}}\]

Call now
\[Q_N = \frac{1}{1 - \frac{1}{2}} . \frac{1 + \frac{1}{q_1}}{1 - \frac{1}{q_1}} . \frac{1 + \frac{1}{q_2}}{1 - \frac{1}{q_2}} \ldots \frac{1 + \frac{1}{q_{N.q}}}{1 - \frac{1}{q_{N.q}}}.\]

\(Q_N\), which is finite when \(N\) is finite, may be expanded into an infinite aggregate of positive terms, found by multiplying together the series
\[\begin{array}{cccccccc} 1 + & \frac{1}{2} & + & \frac{1}{4} & + & \frac{1}{8} & + \ldots \\ 1 + & \frac{2}{q_1} & + & \frac{2}{q_1^2} & + & \frac{2}{q_1^3} & + \ldots \\ 1 + & \frac{2}{q_2} & + & \frac{2}{q_2^2} & + & \frac{2}{q_2^3} & + \ldots \\ \hdotsfor{7} \\ \hdotsfor{7} \\ 1 + & \frac{2}{q_{N.q}} & + & \frac{2}{q_{N.q}^2} & + & \frac{2}{q_{N.q}^3} & + \ldots. \end{array}\]

Let
\[S_N = 1 - \frac{1}{3} + \frac{1}{5} - \frac{1}{7} + \frac{1}{9} - \frac{1}{11} + \ldots \pm \frac{1}{N},\]
then from what has been said it is obvious that we may write
\[Q_NS_N = 1 + \frac{1}{2} + \frac{1}{3} + \frac{1}{4} + \ldots + \frac{1}{N} + V - R,\]
where \(V\) and \(R\) may be constructed according to the following rule: Let the denominator of any term in the aggregate \(Q_N\) be called \(t\), and let \(\theta\) be the smallest odd number which, multiplied by \(t\), makes \(t\theta\) greater than \(N\); then if \(\theta\) is of the form \(4n + 1\) it will contribute to \(V\) a portion represented by the product of the term by some portion of the series \(S_N\) of the form
\[\frac{1}{\theta} - \frac{1}{\theta + 2} + \frac{1}{\theta + 4} - \ldots\]
and if \(\theta\) is of the form \(4n + 3\) it will contribute to \(- R\) a portion equal to the term multiplied by a series of the form
\[- \frac{1}{\theta} + \frac{1}{\theta + 2} - \frac{1}{\theta + 4} + \ldots.\]

\NFolio{S4}{595}Hence \(R\) is made up of the sum of products of portions of the aggregate \(Q_N\) multiplied respectively by the series
\[\begin{array}{r} \frac{1}{3} - \frac{1}{5} + \frac{1}{7} - \frac{1}{9} + \frac{1}{11} - \frac{1}{13} + \ldots \\ \frac{1}{7} - \frac{1}{9} + \frac{1}{11} - \frac{1}{13} + \ldots \\ \frac{1}{11} - \frac{1}{13} + \ldots \end{array}\]
of which the greatest is obviously the first, whose value is \(1 - S_N\).

Consequently \(R\) must be less than the total aggregate \(Q_N\) multiplied by \(1 - S_N\).

Therefore
\[Q_NS_N + Q_N(1 - S_N) > 1 + \frac{1}{2} + \frac{1}{3} + \frac{1}{4} + \ldots + \frac{1}{N} > \log N,\]
that is,
\[Q_N > \log N,\]
from which it follows that when \(N\) increases indefinitely the number of factors in \(Q_N\) also increases indefinitely, and there must therefore be an infinite number of primes of the form \(4n + 3\).

Denoting by \(M_N\) the quantity
\[\left(1 - \frac{1}{q_1^2}\right)\left(1 - \frac{1}{q_2^2}\right) \ldots \left(1 - \frac{1}{q_{N.q}^2}\right)\]
we obtain the inequality
\[\left(1 + \frac{1}{q_1}\right)^2\left(1 + \frac{1}{q_2}\right)^2 \ldots \left(1 + \frac{1}{q_{N.q}}\right)^2 > \frac{1}{2}M_N \log N,\]
and taking the logarithms of both sides
\[\Sigma_1 - \frac{1}{2}\Sigma_2 + \frac{1}{3}\Sigma_3 - \ldots > \frac{1}{2} \log \log N + \frac{1}{2} \log M_N - \frac{1}{2} \log 2,\]
where in general \(\Sigma_i\) denotes the sum of the \(i\)th powers of the reciprocals of all prime numbers of the form \(4n + 3\) not surpassing \(N\).

Hence it follows that \(\Sigma_1 > \frac{1}{2} \log \log N\).

If we could determine the ultimate ratio of the sum of those terms of \(Q_N\) whose denominators are greater than \(N\) to the total aggregate, and should find that \(\mu\), the limiting value of this ratio, is not unity, then the method employed to find an inferior limit would enable us also to find a superior limit to \(Q_N\); for we should have \(V < \mu Q_N\) added to the sum of portions \NFolio{S4}{596}of what remains of the aggregate when \(\mu Q_N\) is taken from it multiplied respectively by the several series
\[\begin{array}{r} \frac{1}{5} - \frac{1}{7} + \frac{1}{9} - \frac{1}{11} + \frac{1}{13} - \frac{1}{15} + \ldots \text{ \emph{ad inf.}} \\ \frac{1}{9} - \frac{1}{11} + \frac{1}{13} - \frac{1}{15} + \ldots \text{ \emph{ad inf.}} \\ \frac{1}{13} - \frac{1}{15} + \ldots \text{ \emph{ad inf.}} \end{array}\]
the total value of the sum of which products would evidently be less than
\[(1 - \mu)\left(S - 1 + \frac{1}{3}\right)Q_N.\]

Hence the total value of \(V\) would be less than
\[\mu Q_NS + (1 - \mu)Q_N\left(S - \frac{2}{3}\right),\]
that is, less than
\[Q_NS - \frac{2}{3}(1 - \mu)Q_N,\]
and consequently we should have
\[\frac{2}{3}(1 - \mu)Q_N < \log N,\]
that is
\[Q_N < \frac{3}{2(1 - \mu)} \log N.\]
From which we may draw the important conclusion that if \(\mu\) is less than 1, that is, if when \(N\) is infinite the portion of the aggregate \(S_NQ_N\) comprising the terms whose denominators exceed \(N\) does not become infinitely greater than the remaining portion, the sum of the reciprocals of all the prime numbers of the form \(4n + 3\) not exceeding \(N\) would differ by a limited quantity from half the second logarithm of \(N\).

A precisely similar treatment may be applied to prime numbers of the form \(6n + 5\). We begin with making
\[S_N = 1 - \frac{1}{5} + \frac{1}{7} - \frac{1}{11} + \frac{1}{13} - \frac{1}{17} + \frac{1}{19} - \ldots.\]
We write
\[Q_N = \frac{1}{1 - \frac{1}{2}} . \frac{1}{1 - \frac{1}{3}} . \frac{1 + \frac{1}{r_1}}{1 - \frac{1}{r_1}} . \frac{1 + \frac{1}{r_2}}{1 - \frac{1}{r_2}} \ldots \frac{1 + \frac{1}{r_{N.r}}}{1 - \frac{1}{r_{N.r}}}.\]
We make
\[Q_NS_N = 1 + \frac{1}{2} + \frac{1}{3} + \frac{1}{4} + \ldots + \frac{1}{N} + V - R.\]
We prove as before that
\[R < (1 - S)Q_N,\]
and thus obtain
\[Q_N > \log N,\] \NFolio{S4}{597}and then putting
\[M_N = \left(1 - \frac{1}{r_1^2}\right)\left(1 - \frac{1}{r_2^2}\right) \ldots \left(1 - \frac{1}{r_{N.r}^2}\right),\]
and finally noticing that
\[\frac{1}{1 - \frac{1}{2}} . \frac{1}{1 - \frac{1}{3}} = 3,\]
we obtain
\[\left(1 + \frac{1}{r_1}\right)^2\left(1 + \frac{1}{r_2}\right)^2 \ldots \left(1 + \frac{1}{r_{N.r}}\right)^2 > \frac{1}{3}M_N \log N.\]

Taking the logarithms of both sides of the equation, we find
\[\Theta_1 - \frac{1}{2}\Theta_2 + \frac{1}{3}\Theta_3 - \ldots > \frac{1}{2} \log \log N + \frac{1}{2} \log M_N - \frac{1}{2} \log 3,\]
where \(\Theta_i\) means the sum of \(i\)th powers of the reciprocals of all the prime numbers, not exceeding \(N\), of the form \(6n + 5\).

Either from this equation or from the one from which it is derived it at once follows that the number of primes of the form \(6n + 5\) is greater than any assignable limit.

Parallel to what has been shown in the preceding case, if it could be ascertained that the sum of the terms of the aggregate \(Q_N\) whose denominators do not exceed \(N\) bears a ratio which becomes\Sic{432} indefinitely small to the total aggregate, it would follow by strict demonstration that the sum of the reciprocals of the primes of the form \(6n + 5\) inferior to \(N\) would always differ by a limited quantity from the half of the second logarithm of \(N\).

It is perhaps worthy of remark that the infinitude of primes of the forms \(4n + 3\) and \(6n + 5\) may be regarded as a simple rider to Euclid's proof (Book IX., Prop. 20) of the infinitude of the number of primes in general.

The point of this is somewhat blunted in the way in which it is presented in our ordinary text-books on arithmetic and algebra.

What Euclid gives is something more than this\Fn{Whereas the English elementary book writers content themselves with showing that to suppose the number of primes finite involves an absurdity, Euclid shows how from any given prime or primes to generate an infinite succession of primes.}: his statement is, “There are more prime numbers than any proposed multitude (πλῆθος) of prime numbers”; which he establishes by giving a formula for finding at least one more than any proposed number. He does not say, as our text-book writers do, “if possible let \(A\), \(B\), \(\ldots\) \(C\) be \emph{all} the prime numbers,” \&c., but simply that if \(A\), \(B\), \(\ldots\) \(C\) are \emph{any} proposed prime numbers, one or more additional ones may be found by adding unity to their product which will either itself be a prime number, or contain at least one additional prime; which is all that can correctly be said, inasmuch as the augmented product may be the power of a prime.

\NFolio{S4}{598}Thus from one prime number arbitrarily chosen, a progression may be instituted in which one new prime number at least is gained at each step, and so an indefinite number may be found by Euclid's formula: for example, 17 gives birth to 2 and 3; 2, 3, 17 to 103; 2, 3, 17, 103 to 7, 19, 79; and so on.

We may vary Euclid's mode of generation and avoid the transcendental process of decomposing a number into its prime factors by using the more general formula, \(a\), \(b\), \(\ldots\) \(c + 1\)\Sic{433}, where \(a\), \(b\), \(\ldots\) \(c\), are any numbers relatively prime to each other; for this formula will obviously be a prime number or contain one or more distinct factors relatively prime to \(a\), \(b\), \(\ldots\) \(c\).

The effect of this process will be to generate a continued series of numbers all of which remain prime to each other: if we form the progression
\[a, a + 1, a^2 + a + 1, a(a + 1)(a^2 + a + 1) + 1, \ldots\]
and call these successive numbers
\[u_1, u_2, u_3, u_4, \ldots\]
we shall obviously have
\[u_{x+1} = u_x^2 - u_x + 1.\]

It follows at once from Euclid's point of view that no primes contained in any term up to \(u_x\) can appear in \(u_{x+1}\), so that all the terms must be relatively prime to each other. The same consequence follows \emph{a posteriori} from the scale of relation above given; for, as I had occasion to observe in the \emph{Comptes Rendus} for April 1888, if dealing only with rational integer polynomials,
\[\phi(x) = (x - a)f(x) + a,\]
then, whatever value, \(c\), we give to \(x\), no two forms \(\phi^i(c)\), \(\phi^j(c)\) can have any common measure not contained in \(a\): in this case \(\phi(x) = (x - 1)x + 1\); so that \(\phi^i(c)\) and \(\phi^j(c)\) must be relative primes for all values of \(i\) and \(j\)\Fn{Another theorem of a similar kind is that, whatever integer polynomial \(\phi(x)\) may be, if \(i\), \(j\) have for their greatest common measure \(k\), then \(\phi^k[\phi(0)]\) will be the greatest common measure of \(\phi^i[\phi(0)]\), \(\phi^j[\phi(0)]\).}.

It is worthy of remark that all the primes, other than 3, implicitly obtained by this process will be of the form \(6i + 1\).

Euclid's own process, or the modified and less transcendental one, may be applied in like manner to obtain a continual succession of primes of the form \(4n + 3\) and \(6n + 5\).

As regards the former, we may use the formula
\[2.a.b \ldots c + 1\]
(where \(a\), \(b\), \(\ldots\) \(c\) are any “proposed” primes of the form \(4n + 3\)), which will necessarily be of the form \(4n + 3\), and must therefore contain \emph{one} factor at least of that form.

\NFolio{S4}{599}As regards the latter, we may employ the formula
\[3.a.b \ldots c + 2\]
(where \(a\), \(b\), \(\ldots\) \(c\) are each of the form \(6n + 5\)), which will necessarily itself be, and therefore contain \emph{one} factor at least, of that form.

The scale of relation in the first of these cases will be, as before,
\[u_{x+1} = u_x^2 - u_x + 1;\]
so that each term in the progression, abstracting 3, will be of the form \(4i + 3\) and \(6j + 1\) conjointly, and consequently of the form \(12n + 7\); as for example,
\[3, 7, 43, 1807, \ldots.\]

In the latter case the scale of relation is
\[u_{x+1} = u_x^2 - 2u_x + 2,\]
which is of the form \((u_x - 2)u_x + 2\). It is obvious that in each progression at each step one new prime will be generated, and thus the number of ascertained primes of the given form go on indefinitely increasing, as also might be deduced \emph{a posteriori} by aid of the general formula above referred to from the scale of relation applicable to each. Each term in the second case (the term 3, if it appears, excepted) will be simultaneously of the form \(6i - 1\) and \(4j + 1\), and consequently of the form \(12n + 5\), as in the example 5, 17, 257, 65537, \(\ldots\).

The same simple considerations \emph{cease} to apply to the genesis of primes of the forms \(4n + 1\), \(6n + 1\). We may indeed apply to them the formulae
\[(2.a.b \ldots c)^2 + 1 \text{ and } 3(a.b \ldots c)^2 + 1\]
respectively, but then we have to draw upon the theory of quadratic forms in order to learn that their divisors are of the form \(4n + 1\) and \(6n + 1\) respectively.

Of course the difference in their favour is that in their case \emph{all} the divisors locked up in the successive terms of the two progressions respectively are of the prescribed form; whereas in the other two progressions, whose theory admits of so much simpler treatment, we can only be assured of the presence of \emph{one} such factor in each of the several terms.

Euler has given the values of two infinite products, without any evidence of their truth except such as according to the lax method of dealing with series without regard to the laws of convergence prevalent in his day, and still held in honour in Cambridge down to the times of Peacock, De Morgan, and Herschel inclusive (and this long after Abel had justly denounced the use of divergent series as a crime against reason), was erroneously supposed to amount to a proof, from which the same consequences may be derived \NFolio{S4}{600}as shown in the foregoing pages, and something more besides\Fn{It follows from the first of these theorems that with the understanding that no denominator is to exceed \(n\) (an indefinitely great number), \[\left(1 + \frac{1}{3}\right)\left(1 + \frac{1}{7}\right)\left(1 + \frac{1}{11}\right)\left(1 + \frac{1}{19}\right) \ldots\] bears a finite ratio to \[\left(1 + \frac{1}{5}\right)\left(1 + \frac{1}{13}\right)\left(1 + \frac{1}{17}\right) \ldots\] so that as their \emph{product} is known to be infinite, each of these two partial products must be separately infinite; in like manner from Euler's second theorem a similar conclusion may be inferred in regard to each of the two products \[\left(1 + \frac{1}{5}\right)\left(1 + \frac{1}{11}\right)\left(1 + \frac{1}{17}\right)\left(1 + \frac{1}{23}\right)\left(1 + \frac{1}{29}\right)\left(1 + \frac{1}{41}\right) \ldots\] and \[\left(1 + \frac{1}{7}\right)\left(1 + \frac{1}{13}\right)\left(1 + \frac{1}{19}\right)\left(1 + \frac{1}{31}\right) \ldots.\]}. These two theorems are
\[\frac{3}{3 + 1} . \frac{5}{5 - 1} . \frac{7}{7 + 1} . \frac{11}{11 + 1} . \frac{13}{13 - 1} \ldots = \frac{\pi}{4} \tag{1}\]
(where, corresponding to the primes 3, 7, 11, \(\ldots\) of the form \(4n + 3\), the factors of the product on the left are
\[\frac{3}{3 + 1}, \frac{7}{7 + 1}, \frac{11}{11 + 1}, \ldots\]
all of them with the sign \(+\) in the denominator; while the fractions corresponding to primes of the form \(4n + 1\) have the \(-\) sign in their denominators).
\[\frac{5}{5 + 1} . \frac{7}{7 - 1} . \frac{11}{11 + 1} . \frac{13}{13 - 1} . \frac{17}{17 + 1} \ldots = \frac{\pi}{2}\surd 3\Sic{434} \tag{2}\]
where, as in the previous product, the sign in the denominator of each fraction depends on the form of the prime to which it corresponds (being \(+\) for primes of the form \(6n - 1\), and \(-\) for primes of the form \(6n + 1\)).

Dr J. P. Gram (\emph{Mémoires de l'Académie Royale de Copenhague}, 6me série, Vol. \textsc{ii}. p. 191) refers to a paper by Mertens (“Ein Beitrag zur analytischen Zahlentheorie,” \emph{Borchardt's Journal}, Bd 78), as one in which the truth of the first of the two theorems is demonstrated---“fuldstœndigt\Sic{435} Bevis af Mertens” are Gram's words\Fn{It always seems to me absurd to speak of a complete proof, or of a theorem being rigorously demonstrated. An incomplete proof is no proof, and a mathematical truth not rigorously demonstrated is not demonstrated at all. I do not mean to deny that there are mathematical truths, morally certain, which defy and will probably to the end of time continue to defy proof, as, for example, that every indecomposable integer polynomial function must represent an infinitude of primes. I have sometimes thought that the profound mystery which envelops our conceptions relative to prime numbers depends upon the limitation of our faculties in regard to time, which like space may be in its essence poly-dimensional, and that this and such sort of truths would become self-evident to a being whose mode of perception is according to \emph{superficially} as distinguished from our own limitation to \emph{linearly} extended time.}.

\NFolio{S4}{601}Assuming this to be the case, we shall easily find when \(N\) is indefinitely great, so that \(S_N\) becomes \(\frac{\pi}{4}\),
\[Q_NS_N = \frac{1}{\left(1 - \frac{1}{2}\right)\left(1 - \frac{1}{3}\right) \ldots \left(1 - \frac{1}{N}\right)},\]
which, according to Legendre's empirical law (Legendre, \emph{Théorie des Nombres}, 3rd edition, Vol. \textsc{ii}. p. 67, Art. 397), is equal to \(\frac{2 \log N}{K}\), where \(K = 1\cdot104\); and as we have written \(Q_NS_N = \log N + (V - R)\), we may deduce, upon the above assumptions,
\[V - R = \left(\frac{2}{K} - 1\right) \log N = 0\cdot811 \ldots \log N.\]

\(R\), we know, is demonstrably less than \(\left(1 - \frac{\pi}{4}\right) \log N\), consequently \(V\) must be less than \((0\cdot812 + 0\cdot215) \log N\), that is, less than \(1\cdot027 \log N\), and \emph{a fortiori} the portion of the omnipositive aggregate \(Q_N\), which consists of terms whose denominators exceed \(N\), when \(N\) is indefinitely great, cannot be less than \(\frac{4}{\pi}\left(1 - \frac{\pi}{4}\right) \log N\), that is, \(0\cdot273 \log N\).

Before concluding, let me add a word on Legendre's empirical formula for the value of
\[\left(1 - \frac{1}{3}\right)\left(1 - \frac{1}{5}\right) \ldots \left(1 - \frac{1}{p_{N.p}}\right),\]
referred to in the early part of this article.

If \(N\) is any odd number, the condition of its being a prime number is that when divided by any odd prime less than its own square root, it shall not leave a remainder zero. Now if \(N\) (an unknown odd number) is divided by \(p\), its remainder is equally likely to be 0, 1, 2, 3, \(\ldots\) or \((p - 1)\). Hence the chance that it is not divisible by \(p\) is \(\left(1 - \frac{1}{p}\right)\), and, if we were at liberty to regard the like thing happening or not for any two values of \(p\) within the stated limit as independent events, the expectation of \(N\) being a prime number would be represented by
\[\left(1 - \frac{1}{3}\right)\left(1 - \frac{1}{5}\right)\left(1 - \frac{1}{7}\right)\left(1 - \frac{1}{11}\right) \ldots \left(1 - \frac{1}{p_{N^{\frac{1}{2}}.p}}\right),\]
which, according to the formula referred to, for infinitely large values of \(N\) is equal to \(\frac{1\cdot104}{\log N^{\frac{1}{2}}}\). It is rather more convenient to regard \(N\) as entirely unknown instead of being given as odd, on which supposition the chance of its being a prime would be \(\frac{1\cdot104}{2 \log N^{\frac{1}{2}}}\) or \(\frac{1\cdot104}{\log N}\).

\NFolio{S4}{602}Hence for very large values of \(N\) the sum of the logarithms of all the primes inferior to \(N\) might be expected to be something like \((1\cdot104)N\). This does not contravene Tchebycheff's formula (Serret, \emph{Cours d'Algèbre Supérieure}, 4me ed., Vol. \textsc{ii}. p. 233), which gives for the limits of this sum \(AN\) and \(BN\), where \(A = 0\cdot921292\), and \(B = \frac{6A}{5} = 1\cdot10555\); but does contravene the narrower limits given by my advance upon Tchebycheff's method, according to which for \(A\), \(B\), we may write \(A_1\), \(B_1\), where
\[A_1 = 0\cdot921423, B_1 = 1\cdot076577\FnM{en439}.\]\FnT{en439}{Namely \(A_1 = \frac{51072}{50999}A\), and \(B_1 = \frac{59595}{50999}A\), the values of which are incorrectly stated in the memoir. Strange to say, Dr Gram, in his prize essay, previously quoted, on the number of prime numbers under a given limit, has omitted all reference to this paper in his bibliographical summary of the subject, which is only to be accounted for by its having escaped his notice; a narrowing of the asymptotic limits assigned to the sum of the logarithms of the prime numbers series being the most notable fact in the history of the subject since the publication of Tchebycheff's memoir. Subjectively, this paper has a peculiar claim upon the regard of its author, for it was his meditation upon the two simultaneous difference-equations which occur in it that formed the starting-point, or incunabulum, of that new and boundless world of thought to which he has given the name of Universal Algebra. But, apart from this, that the superior limit given by Tchebycheff as \(1\cdot1055\) should be brought down by a more stringent solution of his own inequalities to only \(1\cdot076577\)---in other words, that the excess above the probable mean value (unity) should be reduced to little more than \(\frac{2}{3}\)rds of its original amount---is in itself a surprising fact. Perhaps the numerous (or innumerable) misprints and arithmetical miscalculations which disfigure the paper may help to account for the singular neglect which it has experienced. It will be noticed that the mean of the limits of Tchebycheff is \(1\cdot01342\), the mean of the new limits being \(0\cdot99900\). The excess in the one case above and the defect in the other below the probable true mean are respectively \(0\cdot01342\) and \(0\cdot00100\).}

That the method of probabilities \emph{may} sometimes be successfully applied to questions concerning prime numbers I have shown reason for believing in the two tables published by me in the \emph{Philosophical Magazine} for 1883\Fn{A principle precisely similar to that employed above if applied to determining the number of reduced proper fractions whose denominators do not exceed a given number \(n\), leads to a correct result. The expectation of two numbers being prime to each other will be the product of the expectations of their not being each divisible by any the same prime number. But the probability of one of them being divisible by \(i\) is \(\frac{1}{i}\), and therefore of two of them being not each divisible by \(i\) is \(\frac{1}{i^2}\Sic{436}\). Hence the probability of their having no common factor is \[\left(1 - \frac{1}{4}\right)\left(1 - \frac{1}{9}\right)\Sic{437}\left(1 - \frac{1}{49}\right)\left(1 - \frac{1}{121}\right) \ldots \text{ \emph{ad inf.}, that is, is } \frac{6}{\pi^2}.\] If, then, we take two sets of numbers, each limited to \(n\), the probable number of relatively prime combinations of each of one set with each of the other should be \(\frac{6n^2}{\pi^2}\), and the number of reduced proper fractions whose denominators do not exceed \(n\) should be the half of this or \(\frac{3n^2}{\pi^2}\). I believe M. Césaro has claimed the prior publication of this mode of reasoning, to which he is heartily welcome. The number of these fractions is the same thing as the sum of the \emph{totients} of all \NFolio{S4}{603}numbers not exceeding \(n\). In the \emph{Philosophical Magazine} for 1883 (Vol. \textsc{xv}. p. 251), a table of these sums of totients has been published by me for all values of \(n\) not exceeding 500, and in the same year (Vol. \textsc{xvi}. p. 231) the table was extended to values of \(n\) not exceeding 1000. In every case without any exception the estimated value of this totient sum is found to be intermediate between \[\frac{3n^2}{\pi^2} \text{ and } \frac{3(n + 1)^2}{\pi^2}.\] Calling the totient sum to \(n\), \(T(n)\), I stated the exact equation \[T(n) + T\left(\frac{n}{2}\right) + T\left(\frac{n}{3}\right) + T\left(\frac{n}{4}\right) + \ldots = \frac{n^2 + n}{2},\] from which it is capable of proof, without making any assumption as to the form of \(Tn\), that its asymptotic value is \(\frac{3n^2}{\pi^2}\). The functional equation itself is merely an integration (so to say) of the well-known theorem that any number is equal to the sum of the totients of its several divisors. The introduction to these tables will be found very suggestive, and besides contains an interesting bibliography of the subject of Farey series (\emph{suites de Farey}), comprising, among other writers upon it, the names of Cauchy, Glaisher, and Sir G. Airy, the last-named as author of a paper on toothed wheels, published, I believe, in the “Selected Papers” of the Institute of Mechanical Engineers. The last word on the subject, as far as I am aware, forms one of the \emph{interludes}, or rather the \emph{postscript}, to my “Constructive Theory of Partitions,” published in the \emph{American Journal of Mathematics}.}.

\UnitStart{55}{PAPER 55}{55. On Perfect Numbers}
\NFolio{S4}{604}\PaperTitle{On Perfect Numbers}
\SourceLine{\emph{Comptes Rendus}, \textsc{cvi}. (1888), pp. 403--405.\Fn{See also below, p. 615.}}
Are there any odd perfect numbers? The question is still open.

In an interesting paper by Mr. Servais, published in \emph{Mathesis} in October 1887, we find the proposition that \emph{an odd perfect number} (\emph{if there are any}) \emph{with only three distinct prime factors is necessarily divisible by} 3 \emph{and} 5. I am going to prove here that no such number exists, by a kind of reasoning that also gave me a proof of the theorem that \emph{there is no odd perfect number with fewer than six distinct prime factors.}

It is easy to see that the sum of the geometric series
\[1 + c + c^2 + \ldots + c^i,\]
where \(c\) is odd, is itself even when \(i\) is odd. Moreover, when \(i\) is even, this sum is always odd, but it is oddly even only when \(c \equiv i \equiv 1\ (\text{mod } 4)\).

Thus, if an odd perfect number has the form \(p^iq^jr^k \ldots\) (\(p\), \(q\), \(r\), \(\ldots\) being distinct primes), the indices \(i\), \(j\), \(k\), \(\ldots\) must all be even except for one, say \(i\), which, like its base \(p\), will be congruent to 1 with respect to the modulus 4. For we must have
\[\int p^i \int q^j \int r^k \ldots = 2p^iq^jr^k \ldots,\]
where \(\int x^i\) represents \(1 + x + \ldots + x^i\), that is, \(\frac{x^{i+1} - 1}{x - 1}\).

Thus we see that an odd perfect number (if such a number exists) will have the form
\[M^2(4q + 1)^{4k+1},\]
with \(4q + 1\) a prime that does not divide \(M\).

\NFolio{S4}{605}As a corollary, we can deduce that no odd perfect number can be divisible by 105. For let such a number be
\[3^{2i}5^x7^{2k} \ldots;\]
we shall have
\[\frac{\int 3^{2i} \int 5^x \int 7^{2k}}{3^{2i}5^x7^{2k}} \Egt\left(1 + \frac{1}{3} + \frac{1}{3^2}\right)\left(1 + \frac{1}{5}\right)\left(1 + \frac{1}{7} + \frac{1}{7^2}\right),\]
that is, \(\Egt\frac{2.13.19}{5.49}\), that is, \(\frac{494}{245}\), which is greater than 2.

Notice that in general, if \(p^iq^jr^k \ldots\) is a perfect number, then \(\frac{p^{i+1}}{p^i(p - 1)}\frac{q^{j+1}}{q^j(q - 1)} \ldots\), that is, \(\frac{p}{p - 1}\frac{q}{q - 1}\frac{r}{r - 1} \ldots\), must be greater than 2.

Thus, unless the smallest of the elements \(p\), \(q\), \(r\), \(\ldots\) is no greater than 3, we must have
\[\frac{5}{4}\frac{7}{6}\frac{11}{10}\frac{13}{12}\frac{17}{16}\frac{19}{18} \ldots > 2;\]
but if we go no further than 19, this product is less than 1.94963. Consequently, the number of elements in this case must be at least 7. Since \(1.95 \times \left(1 + \frac{1}{40}\right) < 2\), we see at once that if there is a perfect number with 7 elements among which 3 does not occur, the seventh element cannot exceed 37.

Let us pass to the case of 3 elements 3, \(q\), \(r\) of an odd perfect number. Since \(\frac{3}{2}\frac{7}{6}\frac{11}{10} = \frac{231}{120} < 2\), we see that \(3^i7^j11^k\), and all the more \(3^ip^jq^k\), where \(p\), \(q\) are any numbers other than 3 or 5, cannot be a perfect number.

Suppose, then, that 3, 5, \(q\) are the elements of a perfect number. Since \(\frac{3}{2}\frac{5}{4}\frac{17}{16} = \frac{255}{128} < 2\), we see that \(q\) cannot be 17 or any number greater than 17. Thus \(q = 11\) or \(q = 13\), for we have seen that 3, 5, 7 can never occur together as elements of any perfect number.

(1) Let 3, 5, 13 be the elements. The index of 13 cannot be odd, for then the number \(\int 13^{2i+1} = \frac{13^{2i+2} - 1}{13 - 1}\) would contain the factor 7, and 7 would have to be one of the elements. It follows that \((3^{2i+1} - 1)(13^{2j+1} - 1)\) would have to contain 5. But with respect to the modulus 5, any odd power of 3 or 13 is congruent to 3 or to 2. Thus the combination 3, 5, 13 is inadmissible.

\NFolio{S4}{606}(2) Let 3, 5, 11 be the elements.

The index of 5 must have the form \(4j + 1\); but if \(j > 0\),
\[\int 5^{4j+1} = \frac{5^{4j+2} - 1}{5 - 1}\]
will contain the three odd numbers prime to one another:
\[\frac{5^{2j+1} - 1}{5 - 1}, \frac{5^{2j+1} + 1}{5 + 1}, \frac{5 + 1}{2}.\]
Consequently there will be at least three other elements in addition to 5, which is inadmissible. The number will therefore have the form \(3^{2i}5\,11^{2k}\).

Therefore \((1 + 5)(11^{2k+1} - 1)\) must contain 9, which is impossible, for \(11^{2k+1} \equiv 2\ (\text{mod } 3)\).

Thus we see that an odd perfect number with only 3 elements cannot exist.

As for even perfect numbers, Euclid proved that \(2^n \int 2^n\), that is, \(2^n(2^{n+1} - 1)\), is a perfect number provided \(2^{n+1} - 1\) is prime. But we owe to Euler the only proof I know of the converse proposition, that \emph{there are no even perfect numbers other than Euclid's.}

\UnitStart{56}{PAPER 56}{56. On a Special Class of Divisors of the Sum of a Geometric Series}
\NFolio{S4}{607}\PaperTitle{On a Special Class of Divisors of the Sum of a Geometric Series}
\SourceLine{\emph{Comptes Rendus}, \textsc{cvi}. (1888), pp. 446--450.}
In honor of the great and astonishing Fermat, on whose bust in the museum at Toulouse I was moved beyond words to see engraved the words Blaise Pascal addressed to him, “To the greatest man in Europe,” I propose to call the fundamental function of higher arithmetic \(\Theta^M - 1\) the \emph{Fermatian} with \emph{base} \(\Theta\) and \emph{index \(M\).}

Moreover, I shall call the function \(\frac{\Theta^M - 1}{\Theta - 1}\), which is nothing but the sum of a geometric series with an integer common ratio, the \emph{reduced Fermatian.} \(M\) (of course) is any positive integer, but \(\Theta\) is a positive or \emph{negative} integer.

I call the primes that divide any number its \emph{elements.}

We know from Euler that every divisor of a Fermatian will have the form \(x\mu + 1\), where \(\mu\) is \(M\) or any divisor of \(M\). Among these divisors there is a quite special class corresponding to the cases \(\mu = 1\) and \(\mu = - 1\). The special character of these divisors of the Fermatian is that they must necessarily (as we shall see at once) also be divisors of its index. I first observe that since \(\Theta^{p^\alpha} - 1\) (where \(p\) is a prime) is congruent to \(\Theta - 1\) with respect to the modulus \(p\), for this Fermatian to contain \(p\), \(\Theta - 1\) must contain it.

(1) Let \(M = p\) be an \emph{odd} prime. I say that the reduced Fermatian \(\frac{\Theta^p - 1}{\Theta - 1}\) contains \(p\), but not \(p^2\). For, putting \(\Theta = kp + 1\), we see that the reduced Fermatian \(\frac{\Theta^p - 1}{\Theta - 1}\), viewed as the sum of a geometric series, will be congruent with respect to the modulus \(p^2\) to \(p + k\frac{p^2 - p}{2}p\), that is, to \(p\).

\NFolio{S4}{608}(2) Let \(M\) be a power of an odd prime, \(p^\alpha\). Still supposing that \(\Theta - 1\) contains \(p\), \(\Theta^x - 1\) will contain it too.

Consequently, since \(\frac{\Theta^{p^\alpha} - 1}{\Theta - 1} = \frac{\Theta^{p^\alpha} - 1}{\Theta^{p^{\alpha-1}} - 1}\frac{\Theta^{p^{\alpha-1}} - 1}{\Theta^{p^{\alpha-2}} - 1} \ldots \frac{\Theta^p - 1}{\Theta - 1}\), it follows from what precedes that \(\frac{\Theta^{p^\alpha} - 1}{\Theta - 1}\) will be divisible by \(p^\alpha\), but not by \(p^{\alpha+1}\).

(3) Let \(M = Np^\alpha\), where \(N\) is prime to \(p\). We have
\[\frac{\Theta^{Np^\alpha} - 1}{\Theta - 1} = \frac{\Theta^{Np^\alpha} - 1}{\Theta^N - 1}\frac{\Theta^N - 1}{\Theta - 1};\]
the first factor can be viewed as a function of \(\Theta^N\) and by the preceding case will be divisible by \(p^\alpha\), but not by \(p^{\alpha+1}\). The second factor, viewed as the sum of a geometric series, will be congruent to \(N\) with respect to \(p\) (whether \(N\) is even or odd) and consequently will not contain \(p\). Therefore \(\frac{\Theta^{Np^\alpha} - 1}{\Theta - 1}\) will be divisible by \(p^\alpha\), but not by \(p^{\alpha+1}\).

Thus, if \(p\) is any odd element of \(\Theta - 1\) and \(p^\alpha\) is the highest power of \(p\) contained in \(M\), the reduced Fermatian \(\frac{\Theta^M - 1}{\Theta - 1}\) will contain \(p^\alpha\), but not \(p^{\alpha+1}\), and as a particular consequence will contain no element of \(\Theta - 1\) that is not a divisor of \(M\).

We may also suppose that \(\Theta - 1\) contains every element of \(M\), and we get the following theorem:

\emph{A reduced Fermatian of odd index whose denominator is divisible by every element of its index will itself be divisible by that index, and moreover the quotient obtained by dividing one of these quantities by the other will be prime to the index.}

This theory of reduced Fermatians arises in inquiries into the possible existence of perfect numbers other than Euclid's, and plays an indispensable part in them. As an example of its usefulness, I am going to show that a number of the form \(3N \pm 1\) with 7 elements cannot be a perfect number.

Notice that if \(g\) is one of the Gaussian numbers 3, 5, 17, 257, \(\ldots\), that is, a prime of the form \(2^n + 1\), then \(g\) cannot divide a reduced Fermatian of odd index without dividing its denominator. For that to happen, by Euler's theorem already cited, \(g - 1\) would have to contain an odd factor.

Thus such a reduced Fermatian will have the form \(\frac{(gx + 1)^{\mu g} - 1}{(gx + 1) - 1}\).

\NFolio{S4}{609}Now we saw in the preceding Note that a number \(3N \pm 1\) with 6 elements cannot be a perfect number, and that if such a number with 7 elements is perfect, the greatest of them cannot exceed 37.

It is easy to see that this number must contain 5, because
\[\frac{7}{6} . \frac{11}{10} . \frac{13}{12} . \frac{17}{16} . \frac{19}{18} . \frac{23}{22} . \frac{29}{28} < 2;\]
indeed, this product is less than 1.69.

Let \(3N \pm 1\), then, be a perfect number with 7 elements, if that is possible.

The primes of the form \(4x + 1\) no greater than 37 are 13, 17, 29, 37. But 17 cannot be the exceptional element of \(3N \pm 1\), because the sum of the divisors of the component\Fn{The highest power of an element of a number that is contained in that number is called a \emph{component} of the number.} corresponding to 17 will be the sum of an even number of terms of the series \(1 + 17 + 17^2 + 17^3 + \ldots\), and this sum necessarily contains 3. The same is obviously true of any number of the form \(12x + 5\), such as \(29\).

Thus the exceptional component will have either 13 or 37 as its element. But neither \(13^2 - 1\) nor \(37^2 - 1\) contains 5. The sum of the divisors of the component at the element 11 or else at the element 31 must therefore have the form \(\frac{11^{5\mu} - 1}{11 - 1}\) or \(\frac{31^{5\nu} - 1}{31 - 1}\) respectively, for 11 and 31 are the only numbers no greater than 37 of the form \(5x + 1\). Consequently, all the divisors of at least one of the two quantities \(\frac{11^5 - 1}{11 - 1}\) or \(\frac{31^5 - 1}{31 - 1}\) will be among the elements of \(3N \pm 1\).

By our theorem, the divisors of neither of these two functions can contain 5, and consequently by Euler's theorem they will have the form \(10x + 1\).

Now, since 11 is not a quadratic residue of 31, \(11^5 - 1\) cannot contain 31. Thus the divisors of \(\frac{11^5 - 1}{11 - 1}\) are among the numbers 41, 61, 71, 101, \(\ldots\).

\(\frac{31^5 - 1}{31 - 1}\) will contain 11 but cannot be a power of 11, for with respect to the modulus \(11^2\) we have
\[4^5(31^5 - 1) \equiv 3^5 - 4^5 \equiv 1 - 4^5 \equiv - 1023,\]
that is,
\[- 11.93,\]
so that \(31^5 - 1\) is not divisible even by \(11^2\).

Thus the divisors of \(\frac{31^5 - 1}{31 - 1}\) are also among the numbers 41, 61, 71, 101, \(\ldots\).

\NFolio{S4}{610}Consequently at least one element of the perfect number \(3N \pm 1\) will be no less than 41. This conclusion contradicts the existence of the superior limit 37 on the size of the elements. Thus we can assert with full confidence that a number not divisible by 3 with fewer than 8 distinct prime factors cannot be a perfect number.

There is a slightly quicker way of reaching the result just proved. Even so, it would be ill-advised to suppress the first method, since its principle is applicable to other cases in which the one I am about to use would fail. For example, by combining the two methods, that is, by taking into account both the consequences of the presence of 17 when it occurs as an element and the presence of the element 5 when 17 is absent, I believe I have proved that an integer \(3N \pm 1\) with 8 elements cannot be a perfect number.

Notice that since the following product of 7 terms, in which 17 does not appear in the numerator, \(\frac{5}{4}\frac{7}{6}\frac{11}{10}\frac{13}{12}\frac{19}{18}\frac{23}{22}\frac{29}{28}\), is less than 1.988, a perfect number with 7 elements not divisible by 3 cannot exist without the element 17. Suppose such a number exists. Let \(\eta\) be one of its elements (other than 17). The sum of the divisors of the corresponding \emph{component} will have the form \(\frac{\eta^{2i+1} - 1}{\eta - 1}\) if \(\eta\) is an ordinary element, and the form \(\frac{(\eta^2)^{2j+1} - 1}{\eta^2 - 1}(\eta + 1)\) if \(\eta\) is the exceptional element.

In either case, this sum can contain 17 only on condition that \(\eta^2 - 1\) is divisible by 17.

Thus, since the product of the sums of the divisors of the components of a perfect number must contain all its elements, there is at least one element \(\eta\) such that \(\eta^2 - 1\) contains 17. That is, there is an element that is a prime falling under one or the other of the formulas \(17x + 1\), \(17x - 1\). But the smallest prime covered by these formulas is 67\Fn{It would be easy to prove (if it were necessary for the proof of the theorem) that \(\eta\) must be a prime of the form \(17x + 1\) or a prime that is at once of the form \(17x - 1\) and \(12y + 1\), that is, of the form \(204x + 169\), and thus there would be at least one element greater than 103.}. Hence, since
\[\frac{5}{4}\frac{7}{6}\frac{11}{10}\frac{13}{12}\frac{17}{16}\frac{19}{18}\frac{67}{66} < (1.95)\left(1 + \frac{1}{66}\right) < 1.98,\]
a perfect number \(3N \pm 1\) with 7 elements cannot exist.

\UnitStart{57}{PAPER 57}{57. On the Impossibility of the Existence of an Odd Perfect Number with Fewer Than 5 Distinct Prime Divisors}
\NFolio{S4}{611}\PaperTitle{On the Impossibility of the Existence of an Odd Perfect Number with Fewer Than 5 Distinct Prime Divisors}
\SourceLine{\emph{Comptes Rendus}, \textsc{cvi}. (1888), pp. 522--526.}
We saw in a previous Note that an odd perfect number with fewer than 7 factors must be divisible by 3, and also that no perfect number can be divisible by 105. Let us add that, since
\[\frac{3}{2} . \frac{11}{10} . \frac{13}{12} . \frac{17}{16} = \frac{151\frac{15}{16}}{80} < 2,\]
and since replacing 11, 13, 17 with other elements cannot increase this product except by encroaching on the numbers 5 or 7, the element 3 must be associated with either 7 or 5 in a perfect number with four elements, if there is one.

Suppose, then, that such a number \(N\) exists.

(1) Let 3 and 7 be two of its elements. The third element in order of size cannot exceed 13, for
\[\frac{3}{2} . \frac{7}{6} . \frac{17}{16} . \frac{19}{18} = \frac{119}{64}\left(1 + \frac{1}{18}\right) < \frac{126}{64} < 2.\]

(\(\alpha\)) Let 11 be the third element. Since
\[\frac{3}{2} . \frac{7}{6} . \frac{11}{10} . \frac{29}{28} = \frac{77}{40}\left(1 + \frac{1}{28}\right) < 2,\]
we see that the fourth element can only be one of the numbers 13, 17, 19, 23.

But at least one of the elements must be of the form \(4x + 1\).

Moreover, we saw in a previous Note that \emph{no} perfect number can contain the element 17 without also containing an element no smaller than 67. So the four elements will be 3, 7, 11, 13.

\NFolio{S4}{612}The divisor-sum\Fn{If \(p\) is an element and \(p^i\) a \emph{component} of a number \(N\), we call \(p^i\) the \emph{component} at \(p\), and \(\frac{p^{i+1} - 1}{p - 1}\) the \emph{divisor-sum} at \(p\).} at 7 cannot contain the algebraic factor \(7^9 - 1\), for then \(\frac{1}{3} . \frac{7^3 - 1}{7 - 1}\), \(\frac{1}{3} . \frac{7^9 - 1}{7^3 - 1}\) would be divisors of this sum, prime to one another and to 3 and 7, and moreover neither would contain 13, since 13 is neither a unilinear function\Fn{In this kind of investigation it is very convenient to use the phrase “unilinear function of \(x\)” to mean \(kx + 1\).} of \(9\) nor a divisor of \(7^3 - 1\). So on this supposition there would be at least five distinct elements. Thus the divisor-sum at 7 cannot contain 9, but the component at 3 necessarily contains \(3^2\); consequently, since the divisor-sum at 11 (an ordinary element and not of the form \(3x + 1\)) cannot contain 3, the divisor-sum at 13 will contain an algebraic factor of the form \(\frac{13^3 - 1}{13 - 1}\), which is equal to \(169 + 13 + 1\). So 61 will be an element in addition to 3, 7, 11, 13, contrary to the hypothesis.

1. (\(\beta\)) Let 13 be the third element.

Since \(\frac{3}{2} . \frac{7}{6} . \frac{13}{12} . \frac{23}{22} = \frac{91}{48}\left(1 + \frac{1}{22}\right) < 2\), the fourth element must be less than 23, and the system of elements will be 3, 7, 13, 19, since 17 is excluded.

Neither the divisor-sum at 13 nor the one at 19 can contain 3, for they would necessarily contain the factors \(\frac{13^3 - 1}{13 - 1}\) and \(\frac{19^3 - 1}{19 - 1}\), and thus \(\frac{1 + 13 + 13^2}{3}\), that is, 61, and \(\frac{1 + 19 + 19^2}{3}\), that is, 127.

So the divisor-sum at 7 must contain the algebraic factors \(\frac{1}{3} . \frac{7^9 - 1}{7^3 - 1}\), \(\frac{1}{3} . \frac{7^3 - 1}{7 - 1}\); the latter is equal to 19, and the former will necessarily be prime to 3, 7, 19, and, for the reason already given, to 13.

We have thus proved that 7 cannot be an element of \(N\).

(2) Suppose that 3 and 5 are two of its elements.

2. A. Let 5 be the exceptional element.

2. A (\(\alpha\)). If the exponent at the element 3 is 2, then, since \(1 + 3 + 3^2 = 13\), we shall have the elements 3, 5, 13. So the divisor-sum at 13 must contain 3, and consequently will contain the algebraic factor \(\frac{13^2 + 13 + 1}{3}\), that is, 61.

Thus we shall have the elements 3, 5, 13, 61.

But \(\frac{1 + 3 + 3^2}{9} . \frac{1 + 5}{5} . \frac{13}{12} . \frac{61}{60} < 2\), which is inadmissible.

\NFolio{S4}{613}2. A (\(\beta\)). We may therefore suppose that the exponent of the component at 3 is at least 4.

Let 3, 5, \(p\) be the three elements. The index of the divisor-sum at \(p\) cannot be 9, for then, in addition to 3, 5, \(p\), we would have at least two other elements prime to one another and to 3, 5, \(p\).

Let \(q\) be the fourth element; the same will be true of the divisor-sum at \(q\).

So the product of the divisor-sums at 3, 5, \(p\), \(q\) cannot contain a higher power of 3 than \(3^3\); but it must contain at least \(3^4\).

Thus the hypothesis that 5 is the exceptional element is inadmissible.

2. B. Let us pass to the hypothesis that 5 is an ordinary element.

Notice that \(\frac{3}{2} . \frac{5}{4} . \frac{31}{30} . \frac{37}{36} < 1.992 < 2\).

Consequently, there will be at least one element, say \(p\), that does not exceed 29. I say that \(p\) cannot be contained in the divisor-sum at 5; for if it were, the index of this sum would necessarily be an odd divisor of the excess over unity of some prime number less than 31, that is, 3, 5, 7, 9, or 11, of which the last four correspond respectively to the prime numbers 11, 29, 19, and 23.

It cannot be 3, for \(\frac{5^3 - 1}{5 - 1} = 31\); nor can it be 5, for \(\frac{5^5 - 1}{5 - 1} = 11.71\) (and we would have a combination of elements 3, 5, 11, 71, which is inadmissible because 5 is by hypothesis not exceptional and the other elements are of the form \(4x + 3\)).

It cannot be 7, for it is easy to see that \(5^7 - 1\) does not contain 29; nor can it be 9, for although it is true that (5 being a quadratic residue of 19) \(5^9 - 1\) contains 19, it also contains \(5^3 - 1\), and we would have the combination 3, 5, 19, 31, which is forbidden for the same reason as 3, 5, 11, 71.

Only 11 remains, but \(5^{11} - 1\) cannot contain 23, since 5 is not a quadratic residue of 23.

Thus the element 5 cannot \emph{generate} (by means of its divisor-sum) an element that does not lie beyond the limit 29.

The divisor-sum at such an element (if it is 11, and only then) can contain 5, but not \(5^2\); for if it contained \(5^2\), we would have at least two divisors of this sum prime to one another and to 3, 5, 11.

Notice that the component at the exceptional element cannot be a power (with exponent \(4j + 1\)) of a number; for if \(j > 0\), \(q^{4j+2} - 1\) would necessarily contain two distinct prime factors in addition to 3, 5, and \(q\). So \(j = 0\), and we see that \(q + 1\) must contain at least those powers of 3 and 5 in \(3^2.5^2\) not contained in the divisor-sum at the other undetermined element, which, as we can easily show, can \NFolio{S4}{614}contain only 3 or 5 and not \(3^2\), \(3.5\), or \(5^2\); for on the first or the last of these three hypotheses the number of elements would be greater than 4, and on the remaining hypothesis it would be greater even than 5. So the exceptional element will be of the form either \(2k.3^2.5 - 1\) or \(2k.3.5^2 - 1\); consequently its value must exceed 89. This proves that the \(p\) we were speaking of is not the exceptional element.

Let \(q\) be this element. We shall have
\[q = 30\lambda - 1.\]

Now the divisor-sum at 5 contains neither 3 nor \(p\).

We must therefore have
\[\frac{5^x - 1}{5 - 1} = q = 30\lambda - 1,\]
that is,
\[5^x - 120\lambda + 3 = 0,\]
which is impossible.

This proves that hypothesis 2. B is inadmissible, and we have finally established that there are no odd perfect numbers divisible by fewer than 5 prime factors; for the theorem has already been proved for the cases of multiplicity 3, 2, 1.

Let us add a few words on perfect numbers with five elements.

Here, since
\[\frac{3}{2} . \frac{11}{10} . \frac{13}{12} . \frac{17}{16} . \frac{23}{22} < 1,986,\]
but
\[\frac{3}{2} . \frac{11}{10} . \frac{13}{12} . \frac{17}{16} . \frac{19}{18} > 2,004,\]
we see that a perfect number with five elements in which 5 and 7 are absent can have only the numbers 3, 11, 13, 17, 19 as its elements.

But 17 (a Gaussian cyclotomic number) cannot occur without a satellite element of the form \(17k \pm 1\). So a perfect number with five elements, if one exists, must have either the elements 3, 5 or the elements 3, 7.

I have succeeded in proving that both hypotheses are impossible, but the proof is too long to include here.

\UnitStart{58}{PAPER 58}{58. On Perfect Numbers}
\NFolio{S4}{615}\PaperTitle{On Perfect Numbers}
\SourceLine{\emph{Comptes Rendus}, \textsc{cvi}. (1888), pp. 641, 642; \emph{Mathesis}, \textsc{viii}. (1888), pp. 57--61.}
There is a small omission in the proof that a number with 3 elements cannot be a perfect number, which appeared in the \emph{Comptes rendus} of February 6 last. M. Mansion was kind enough to point it out to me. It is stated that the numbers \(\frac{5^{2j+1} - 1}{5 - 1}\), \(\frac{5^{2j+1} + 1}{5 + 1}\), \(\frac{5 + 1}{2}\) are prime to one another.

This is not true if \(2j + 1\) contains 3, but in that case \(5^{2j+1} + 1\) will contain \(5^3 + 1\), which contains 7. Consequently, we shall have the four elements 3, 5, 7, 11. So the proof still holds.

\ShortRule
Mr. Sylvester has just published, in the \emph{Comptes Rendus de l'Académie des Sciences de Paris} (meeting of February 6, 1888, vol. cvi, pp. 403--405), an important contribution to the study of perfect numbers, prompted by remarks from our contributor M. Servais (\emph{Mathesis}, vol. vii, pp. 228--230).

We are happy to reproduce here the arguments put forward by the illustrious English geometer, to supplement the articles published on this subject in \emph{Mathesis} (vol. vi, pp. 100--101, 145--148, 178, 248--250, and vol. vii, pp. 228--230, 245--246).

The notation \(c \equiv i \equiv 1\ (\text{mod } 4)\) is equivalent to the more explicit notation
\[c = i + \mathfrak{M}4 = 1 + \mathfrak{M}4\]
and is read: \emph{\(c\) is congruent to \(i\) and to} 1 \emph{modulo} 4.

We add a few notes to Mr. Sylvester's rather brief article to make it easier to follow\Fn{In the issues of the \emph{C. R.} of February 13 and 20, Mr. Sylvester published further investigations on perfect numbers. For lack of space we can only report their conclusions in a note below. He also dealt with perfect numbers in the issues of \emph{Nature} of December 15 and 22, 1887, and in the \emph{Educational Times} of March 1st, 1888.}.

\Right{\textsc{P. Mansion.}}
Are there any odd perfect numbers? The question remains undecided.

\NFolio{S4}{616}In an interesting article by M. Servais, published in the journal \emph{Mathesis} in October 1887, we find the proposition that \emph{an odd perfect number} (\emph{if there are any}) \emph{that contains only three distinct prime factors is necessarily divisible by} 3 \emph{and} 5. I shall prove here that no such number exists, using a kind of reasoning that has also given me a proof of the theorem that \emph{there is no odd perfect number that contains fewer than six distinct prime factors.}

It is easy to see that the sum of the geometric series
\[1 + c + c^2 + \ldots + c^i,\]
where \(c\) is odd, is itself even when \(i\) is odd; moreover, when \(i\) is even this sum is always odd; and it is oddly even only when \(c \equiv i \equiv 1\ (\text{mod } 4)\).

So if an odd perfect number is of the form \(p^iq^jr^k \ldots\) (\(p\), \(q\), \(r\), \(\ldots\) being distinct prime numbers), all the exponents \(i\), \(j\), \(k\), \(\ldots\) must be even with just one exception, say \(i\), which, like its base \(p\), will be congruent to 1 modulo 4; for we must have
\[\int p^i \int q^j \int r^k \ldots = 2p^iq^jr^k \ldots,\]
with \(\int x^i\) standing for \(1 + x + \ldots + x^i\), that is, \(\frac{x^{i+1} - 1}{x - 1}\).

Thus we see that an odd perfect number (if any such number exists) will be of the form \(M^2(4q + 1)^{4k+1}\), with \(4q + 1\) a prime number that does not divide \(M\)\Fn{This theorem was also proved in 1886 by M. Stern, in \emph{Mathesis}, vol. vi, pp. 248--250, but it can also be found in no. 109 of chapter III of Euler's short work \emph{Tractatus de numerorum doctrina}, published in the \emph{Commentationes arithmeticae collectae} (see vol. ii, pp. 514--515). \NPar It follows that if 3, 7, or 11, etc., occurs as a factor in an odd perfect number, it occurs with an even exponent, since these primes are of the form \((4p + 3)\).}.

As a corollary, we can deduce that no odd perfect number can be divisible by 105. Indeed, let \(3^{2i}5^x7^{2k} \ldots\) be such a number. We shall have
\[\frac{\int 3^{2i} \int 5^{2j} \int 7^{2k}}{3^{2i}5^{2j}7^{2k}} \Egt\left(1 + \frac{1}{3} + \frac{1}{3^2}\right)\left(1 + \frac{1}{5}\right)\left(1 + \frac{1}{7} + \frac{1}{7^2}\right),\]
that is, \(\Egt\frac{2.13.19}{5.49}\), that is, \(\frac{494}{245}\), which is greater than 2.

Notice that in general, if \(p^iq^jr^k \ldots\) is a perfect number, then
\[\frac{p^{i+1}}{p^i(p - 1)}\frac{q^{j+1}}{q^j(q - 1)} \ldots \text{ that is } \frac{p}{p - 1}\frac{q}{q - 1}\frac{r}{r - 1} \ldots\]
must be greater than 2\Fn{See, for example, M. Servais's article, p. 230. From the definition of perfect numbers we have
\[\frac{\int p^i . \int q^j . \int r^k}{p^iq^jr^k} = 2,\]
or again
\[\frac{p^{i+1} - 1}{p^i(p - 1)} . \frac{q^{j+1} - 1}{q^j(q - 1)} . \frac{r^{k+1} - 1}{r^k(r - 1)} = 2.\]
We can readily deduce from this (1) that \((q^{j+1} - 1)(r^{k+1} - 1)\) must be divisible by \(p\). (2) On dropping \((- 1)\) from the numerators, we have
\[\frac{p}{p - 1} . \frac{q}{q - 1} . \frac{r}{r - 1} > 2.\]
}.

\NFolio{S4}{617}Thus, unless the smallest of the elements \(p\), \(q\), \(r\) \(\ldots\) is at most 3, we must have
\[\frac{5}{4}\frac{7}{6}\frac{11}{10}\frac{13}{12}\frac{17}{16}\frac{19}{18} \ldots > 2;\]
but if we go no further than 19, this product is less than 1.94963. Consequently, in this case there must be at least 7 elements. Since
\[1.95 \times \left(1 + \frac{1}{40}\right) < 2,\]
we see at once that if a perfect number with 7 elements, not including 3, exists, its seventh element cannot exceed 37\Fn{In the \emph{C. R.} of February 13, Mr. Sylvester proved that there can be no perfect number prime to 3 with even 7 or 8 elements. To reach this result he uses properties (deduced from Fermat's theorem) of the expressions \(\theta^n - 1\), \([(\theta^n - 1) : (\theta - 1)]\). He calls these expressions a \emph{Fermatian} of base \(\theta\) and \emph{index \(n\)}, and a \emph{reduced Fermatian}, in honor of the great geometer of Toulouse. In this connection he recalls Pascal's words to him: “To the greatest man in Europe,” words engraved on Fermat's bust in the museum at Toulouse. Pascal's exact words are: “Although you are the one \emph{in all Europe} whom I consider \emph{the greatest geometer}, etc.” (Letter of August 10, 1660).}.

Let us pass to the case of 3 elements 3, \(q\), \(r\) of an odd perfect number. Since
\[\frac{3}{2}\frac{7}{6}\frac{11}{10} = \frac{231}{120} < 2,\]
we see that \(3^i.7^j.11^k\), and still more so \(3^ip^jq^k\), where \(p\), \(q\) are any numbers other than 3 or 5, cannot be a perfect number.

Suppose, then, that 3, 5, \(q\) are the elements of a perfect number. Since
\[\frac{3}{2}\frac{5}{4}\frac{17}{16} = \frac{255}{128} < 2,\]
we see that \(q\) can be neither 17 nor any number greater than 17. So \(q = 11\) or \(q = 13\); for we have seen that 3, 5, 7 can never occur together as elements of any perfect number.

(1) Let 3, 5, 13 be the elements. The exponent of 13 cannot be odd, for then the number
\[\int 13^{2i+1} = \frac{13^{2i+2} - 1}{13 - 1}\]
\NFolio{S4}{618}would contain the factor 7, and 7 would have to be one of the elements\Fn{\(13^{2i+2} - 1\) is divisible by \(13^2 - 1 = 168 = 7 \times 24\).}. It follows that \((3^{2i+1} - 1)(13^{2j+1} - 1)\) would have to contain 5; but modulo 5, any odd power of 3 or 13 is congruent to 3 or to 2. So the combination 3, 5, 13 is inadmissible.

(2) Let 3, 5, 11\Fn{3 and 11 have even exponents (see the first note, p. \EdPage{\Pp{S4-616}{616}}).} be the elements. The exponent of 5 must be of the form \(4j + 1\); but if \(j > 0\),
\[\int 5^{4j+1} = \frac{5^{4j+2} - 1}{5 - 1}\]
will contain the three odd numbers prime to one another\Fn{The numbers \(5^{2j+1} - 1\), \(5^{2j+1} + 1\) have no common divisor except their difference 2; next we have
\[5^{2j+1} = \mathfrak{M}3 + 2,\]
so \(5^{2j+1} - 1\) and \(\frac{1}{4}(5^{2j+1} - 1)\) are not divisible by \(\frac{5 + 1}{2} = 3\). But \(\frac{5^{2j+1} + 1}{5 + 1}\) is not always prime to 3; indeed, \(5^{2j+1} + 1\) is a multiple of 9 plus 6, 0, or 3 according as \(2j + 1\) is of the form \(3p + 1\), \(3p\), or \(3p + 2\). The lines in brackets are missing from the \emph{C. R.}; the author kindly sent them to us to complete the proof for the case where \(5^{2j+1}+ 1\) is divisible by 9. (See also the note at the end of the article.)}
\[\frac{5^{2j+1} - 1}{5 - 1}, \frac{5^{2j+1} + 1}{5 + 1}, \frac{5 + 1}{2}\]
[provided that \(2j + 1\) is not divisible by 3; if it were, \(5^{2j+1} + 1\) would contain \(5^3 + 1 = 18.7\), so that 7 would be an element].

Consequently, there will be at least three other elements besides 5, which is inadmissible. So the number will be of the form \(3^{2i}.5.11^{2k}\).

So \((1 + 5)(11^{2k+1} - 1)\) must contain 9, which is impossible, since \(11^{2k+1} \equiv 2\ (\text{mod } 3)\).

Thus we see that an odd perfect number with only 3 elements cannot exist\Fn{In the \emph{C. R.} of February 20, Mr. Sylvester proves that there is no odd perfect number with four elements and announces that he has proved there is none even with five elements.}.

As for even perfect numbers, Euclid proved that \(2^n \int 2^n\), that is, \(2^n(2^{n+1} - 1)\), is a perfect number provided that \(2^{n+1} - 1\) is a prime number. But we owe to Euler the only proof\Fn{\emph{Commentationes arithm. coll.}, p. 514, no. 107 (cited by Mr. Sylvester, \emph{Nature}, December 15, 1887, p. 152). See another proof due to M. Lucas, in \emph{Mathesis}, vol. vi, pp. 146--147.} I know of the converse proposition that \emph{there are no even perfect numbers other than Euclid's.}

Note. We can also establish (2) as follows. The number \(\frac{5^{2j+1} - 1}{5 - 1}\) introduces into the left-hand side of the hypothetical equality
\[\frac{3^{2i+1} - 1}{3 - 1} . \frac{5^{4j+2} - 1}{5 - 1} . \frac{11^{2k+1} - 1}{11 - 1} = 2.3^{2i}.5^{4j+1}.11^{2k}\]
\NFolio{S4}{619}at least one factor other than 3, 5, 11. Indeed, if this number \(\frac{5^{2j+1} - 1}{5 - 1}\) is not divisible by 11, it introduces a factor other than 3, 5, 11, since it is prime to 3, 5, 11. On the other hand, if it is divisible by 11, it is also divisible by 71, for we have
\[\begin{array}{ll} 5 - 1 = 4, & 5^{5(2p+1)-4} - 1 = \mathfrak{M}11 + 4, \\ 5^3 - 1 = \mathfrak{M}11 + 3, & 5^{5(2p+1)-2} - 1 = \mathfrak{M}11 + 3, \\ 5^5 - 1 = 4.11.71, & 5^{5(2p+1)} - 1 = \mathfrak{M}(5^5 - 1) = \mathfrak{M}71, \\ 5^7 - 1 = \mathfrak{M}11 + 2, & 5^{5(2p+1)+2} - 1 = \mathfrak{M}11 + 2, \\ 5^9 - 1 = \mathfrak{M}11 + 8, & 5^{5(2p+1)+4} - 1 = \mathfrak{M}11 + 8. \end{array}\]

\Right{\textsc{P. Mansion.}}

\UnitStart{59}{PAPER 59}{59. Elementary Proof of Dirichlet's Theorem on Arithmetical Progressions in the Cases Where the Common Difference Is 8 or 12}
\NFolio{S4}{620}\PaperTitle{Elementary Proof of Dirichlet's Theorem on Arithmetical Progressions in the Cases Where the \emph{Common Difference} Is 8 or 12}
\SourceLine{\emph{Comptes Rendus}, \textsc{cvi}. (1888), pp. 1278--1281, 1385--1386.}
The principle (or, so to speak, the intellectual moment) on which we rely is the following:

\emph{To prove that there are infinitely many prime numbers of a given form, let us try to construct an infinite progression of integers prime to one another, each of which contains one prime number} (\emph{at least}) \emph{of the given form.}

In what follows, \(f\) stands for a rational integral functional form with rational coefficients only.

Lemma I.---\emph{If \(u_{x+1} = fu_x\) and if \(ff0 = f0\), then, for any two integers \(r\) and \(s\), the greatest common divisor of \(u_r\) and \(u_s\) will be a divisor of \(f0\).}

For obviously \(u_{r+\epsilon} \equiv ff \ldots f0\) (that is, \(f^\epsilon 0\)) \([\text{mod } u_r]\). But by hypothesis \(f^\epsilon 0\) \(= f0\).

Consequently, every divisor common to \(u_r\) and \(u_s\) will be a divisor of \(f0\).

Lemma II.---\emph{If \(u_{x+1} = fu_x\) and if, moreover, \(u_1 = f0\), the greatest common divisor of \(u_r\) and \(u_s\) will be \(u_t\), where \(t\) is the greatest common divisor of \(r\) and \(s\).}

(1) We shall obviously have
\[u_{s+\epsilon} \equiv u_\epsilon \quad (\text{mod } u_s).\]

Consequently, \(u_t\) will be a divisor of \(u_{2t}\), \(u_{3t}\), \(\ldots\), \(u_{mt}\), whatever \(m\) may be.

(2) Let us write out a \emph{scheme} like the one we use to find the greatest common divisor of \(r\) and \(s\), that is,
\[r - hs = v, \quad s - kv = w, \quad \ldots, \quad z - ly = t, \quad y - mt = 0.\]
Then by what precedes, \(u_t\) will be a divisor of \(u_r\) and \(u_s\), and every common divisor of \(u_r\) and \(u_s\) will be a divisor of \(u_t\).

So if \(t\) is the greatest common divisor of \(r\) and \(s\), \(u_t\) will be the greatest common divisor of \(u_r\) and \(u_s\), as was to be proved. It follows that if \(r\) is prime to \(s\), \(u_r\) and \(u_s\) will have \(u_1\) as their greatest common divisor.

\NFolio{S4}{621}I shall apply this principle (A) to arithmetical progressions with common difference 8, and (B) to those with common difference 12.

A. 1. \emph{Case of} \(8x + 3\).---Write
\[u_1 = 1, \quad u_2 = 2u_1^2 + 1 = 3, \quad u_3 = 2u_2^2 + 1 = 19, \quad \ldots..\]

It is easy to prove that every \(u\) is of the form \(8m + 3\), and we know that the prime factors of every \(u\) are of the form \(8n + 1\) or \(8n + 3\).

Consequently, every \(u\) will contain at least one factor of the form \(8m + 3\), and every term of the infinite progression
\[u_3, \quad u_5, \quad u_7, \quad u_{11}, \quad u_{13}, \quad \ldots\]
will contain a prime factor of the required form.

Moreover, by the second lemma, all these factors will be distinct from one another; for otherwise \(u_r\) and \(u_s\), where \(r\) is prime to \(s\), would have a common factor other than \(u_1\).

We could take a more general series by setting \(u_1\) equal to a product of any number of primes, none of the form \(8m + 3\), combined so that \(u_1 \equiv 1\ [\text{mod } 8]\). The result will still hold that each term of the progression of the \(u\)'s contains a prime factor of the form \(8x + 3\) and that all these factors are distinct from one another.

A. 2. \emph{Case of} \(8x + 7\).---Write
\[u_1 = 1, \quad u_2 = 2(u_1 + 1)^2 - 1 = 7, \quad u_3 = 2(u_2 + 1)^2 - 1 = 127, \quad \ldots..\]

Every \(u \equiv 7\ [\text{mod } 8]\): each prime divisor of every \(u\) will be of the form \(8m + 1\) or \(8m + 7\). So each term of the progression
\[u_2, \quad u_3, \quad u_5, \quad u_7, \quad \ldots\]
will contain a factor of the form \(8x + 7\), and moreover, by the second lemma (since \(f0 = 1\)), all these factors will be distinct.

A. 3. \emph{Case of} \(8x + 1\).---Write
\[u_1 = 1, \quad u_2 = u_1^4 + 1 = 2, \quad u_3 = u_2^4 + 1 = 17, \quad \ldots..\]

All the factors of each \(u\), with the exception of 2, will be of the form \(8x + 1\), and by the second lemma \(u_3\), \(u_5\), \(u_7\), \(u_{11}\), \(u_{13}\), \(u_{17}\) will be prime to one another.

A. 4. \emph{Case of} \(8x + 5\).---Write
\[\begin{aligned} & u_1 = 1, \quad u_2 = u_1^2 + 1 = 2, \quad u_3 = u_2^2 + 1 = 5, \\ & u_4 = u_3^2 + 1 = 26, \quad u_5 = u_4^2 + 1 = 677, \quad \ldots. \end{aligned}\]

Each \(u_{2i+1}\) will be of the form \(8m + 5\), and each prime divisor will be of the form either \(8n + 1\) or \(8n + 5\), so there will be at least one of the form \(8x + 5\). Thus, by the second lemma, the progression
\[u_3, \quad u_5, \quad u_7, \quad u_{11}, \quad u_{13}, \quad \ldots\]
will contain infinitely many distinct primes of this form.

\NFolio{S4}{622}B. 1. \emph{Case of} \(12x+5\).---It is easy to prove by induction that each even-indexed term of the preceding progression after the second is of the form \(2(24n+13)\), and each odd-indexed term after the first is of the form \(24n+5\).

The prime divisors of each \(u\) will be of one or another of the six forms \(24x+1\), \(5\), \(9\), \(17\), \(13\), \(21\).

Suppose that there is no prime factor of the form \(24x+17\) or of the form \(24x+5\). Then the residues of the factors (modulo \(24\)) will belong to the group \(1\), \(9\), \(13\), \(21\). But it is easy to see that this is a closed group, for all its pairwise combinations merely reproduce these same numbers.

Consequently, every odd-indexed term will necessarily contain a factor either of the form \(24x+5\) or of the form \(24x+17\). Thus, by the second lemma, we see that the progression already written down will contain infinitely many prime numbers of the form \(12n+5\).

B. 2. \emph{Case of} \(12x+7\).---Write
\[u_1=7,\quad u_2=u_1^2-u_1+1=43,\quad u_3=u_2^2-u_2+1=1807,\quad \ldots..\]

The prime divisors of every \(u\) will be of the form \(12n+1\) or \(12n+7\), and \(u\) itself will be of the form \(12m+7\). So by the first lemma the sequence \(u_1\), \(u_2\), \(u_3\), \(u_4\), \(\ldots\) will contain infinitely many prime numbers of the form \(12x+7\)\Fn{By a procedure like the one we applied to the progression we used in cases A. 4 and B. 1, we can prove, with the help of the progression \(7\), \(43\), \(1807\), \(\ldots\) given above, that the number of prime numbers in the double arithmetical progression with common difference \(30\),
\[7, 13, 37, 43, 67, 73, \ldots,\]
contains infinitely many prime numbers. This conclusion applies all the more to the double progression with common difference \(5\),
\[2, 3, 7, 8, 12, 13, \ldots.\]
}.

B. 3. \emph{Case of} \(12x+11\).---Write
\[\begin{gathered} u_1=-1,\quad u_2=3u_1^2-1=2,\quad u_3=3u_2^2-1=11, \\ u_4=3u_3^2-1=362,\quad \ldots. \end{gathered}\]
All the odd-indexed \(u\)'s will be of the form \(12m+11\), so, since their prime divisors are of the form either \(12x+1\) or \(12x+11\), there will be infinitely many distinct prime numbers contained in the terms of the progression
\[u_3,\quad u_5,\quad u_7,\quad u_{11},\quad \ldots..\]

B. 4. \emph{Case of} \(12x+1\).---Write
\[u_1=\theta^4-\theta^2+1,\quad u_2=u_1^4-u_1^2+1,\quad u_3=u_2^4-u_2^2+1,\quad \ldots..\]

By the cyclotomic law, each \(u\) will contain only factors of the form \(12x+1\), and by the first lemma \(u_1\), \(u_2\), \(u_3\), \(u_4\), \(u_5\), \(\ldots\) will all be \NFolio{S4}{623}prime to one another. So this progression will contain infinitely many factors of the form \(12x+1\).

The application of the general principle stated at the beginning is by no means confined to progressions of the form \(\phi\theta\), \(\phi\phi\theta\), \(\phi\phi\phi\theta\), \(\ldots\). This is what I showed at the Scientific Congress in Oran.

\ShortRule
At the Scientific Congress in Oran we indicated:

(1) An instantaneous proof of Dirichlet's theorem for the case \(Ax+1\), whatever \(A\) may be, using cyclotomic functions of the ordinary kind in \(u\), taking \(A\), \(2A\), \(3A\), \(\ldots\) as the successive indices, and giving \(u\) any value. These cyclotomic functions are the irreducible factors of the Fermatians. For example, by taking \(3\) as the base of the cyclotomic functions and removing the \emph{singular factor} \(2\) from each cyclotome whose index is a power of \(2\), we get the progression \(2\), \(2\), \(13\), \(5\), \(121\), \(7\), \(1093\), \(\ldots\), whose terms, if we omit the second, are all prime to one another, and in which the term of index \(i\) (except for the second) contains no prime factors other than those of the form \(ix+1\). Consequently, by confining ourselves to the \(i\)th, \((2i)\)th, \((3i)\)th, \((4i)\)th, \(\ldots\) terms and factoring each of them into a product of distinct prime factors, we shall get from all these factors taken together infinitely many prime numbers of the form \(ix+1\);

(2) A much less obvious proof for the case \(Ax-1\), when \(A\) is a power of a prime number, by means of the cyclotomic functions we get from those just mentioned by dividing them by a suitable power of \(u\), expressing the quotient as a function of \(u+\frac{1}{u}\), say \(v\), and giving \(v\) a constant value whose form modulo \(A\), or modulo a multiple of \(A\) (which can grow indefinitely), depends on the form, modulo \(8\), of the prime number of which \(A\) is a power.

More recently, we have extended the same proof to cases where \(A\) is a combination of powers of \(2\), \(3\), \(5\), \(7\), so that it seems to us there can be little doubt that cyclotomic properties give us the means to prove Dirichlet's theorem for \(Ax-1\) as well as for \(Ax+1\), whatever the form of \(A\) may be. It seems to us, then, that there is some reason to hope the general principle (which we might call constructive or cosmothetic) can serve to prove the most general case of Dirichlet's theorem. Besides the method given here and the one supplied by cyclotomic theory for finding infinite progressions of numbers prime to one another, we can use as a third method \emph{cumulants} (the numerators and denominators of \NFolio{S4}{624}continued fractions), and no doubt infinitely many other kinds of functions. The whole difficulty lies in finding the right \emph{form} of progression for each given case.

For the general theory of the divisors of cyclotomic functions of every kind we refer to our article entitled \emph{Excursus A: On the divisors of cyclotomic functions}; and for the property of cyclotomic numbers of the first and second kinds, once their \emph{singular factor} has been removed, of being prime to one another, we refer to an article published in the journal \emph{Nature} in March of this year\Fn{The case of \(12x+5\) (page \EdPage{\Pp{S4-622}{622}} of the preceding Note) is poorly explained. To prove Dirichlet's theorem in this case, we need only notice that each odd-indexed term (after the first) in the progression \(1\), \(2\), \(5\), \(26\), \(677\), \(\ldots\) is of the form \(12m+5\), and that each of its \emph{prime} factors is of the form \(4x+1\), that is, of the form \(12x+1\) or \(12x+5\). Consequently, it will contain at least one prime factor of the form \(12x+5\).}.

\UnitStart{60}{PAPER 60}{60. On the Divisors of the Sum of a Geometrical Series whose First Term is Unity and Common Ratio any Positive or Negative Integer}
\NFolio{S4}{625}\PaperTitle{On the Divisors of the Sum of a Geometrical Series whose First Term is Unity and Common Ratio any Positive or Negative Integer}
\SourceLine{\emph{Nature}, \textsc{xxxvii}. (1888), pp. 417, 418.}
\Center{“Nein! Wir sind Dichter\Fn{Such were the pregnant words recently uttered by the youngest of the splendid triumvirate of Berlin, when challenged to declare if he still held the opinion advanced in his early inaugural thesis (to the effect that mathematics consists exclusively in the setting out of self-evident truths,---in fact, amounts to no more than showing that two and two make four), and maintained unflinchingly by him in the face of the elegant raillery of the late M. Duhamel at a dinner in Paris, where his interrogator---the writer of these lines---was present. This doctoral thesis ought to be capable of being found in the archives of the University (I believe) of Breslau.}.”}
\Right{---\emph{Kronecker in Berlin.}}
\textsc{A reduced} Fermatian\Fn{The word Fermatian, formed in analogy with the words Hessian, Jacobian, Pfaffian, Bezoutiant, Cayleyan, is derived from the name of Fermat, to whom it owes its existence among recognized algebraical forms.}, \(\frac{r^p-1}{r-1}\), is obviously only another name for the sum of a geometrical series whose first term is unity and common ratio an integer, \(r\).

If \(p\) is a prime number, it is easily seen that the above reduced Fermatian will not be divisible by \(p\), unless \(r-1\) is so, in which case (unless \(p\) is \(2\)) it will be divisible by \(p\), but not by \(p^2\).

This is the theorem which I meant to express in the footnote to the second column of this journal for December 15, 1887, p. 153, but by an oversight, committed in the act of committing the idea to paper, the expression there given to it is erroneous.

Following up this simple and almost self-evident theorem, I have been led to a theory of the divisors of a reduced Fermatian, and consequently of the Fermatian itself, which very far transcends in completeness the condition \NFolio{S4}{626}in which the subject was left by Euler (see Legendre's \emph{Theory of Numbers}, 3rd edition, vol. \textsc{i}. chap. 2, § 5, pp. 223--27, of Maser's literal translation, Leipzig, 1886)\Fn{I find, not without surprise, that some of the theorems here produced, including the one contained in the corrected footnote, have been previously stated by myself in a portion of a paper “On certain Ternary Cubic Form Equations,” entitled “Excursus A---On the divisors of Cyclotomic Functions” the contents and almost the existence of which I had forgotten: but the mode of presentation of the theory is different, and I think clearer and more compact here than in the preceding paper; the concluding theorem (which is the important one for the theory of perfect numbers) and the propositions immediately leading up to it in this, are undoubtedly not contained in the previous paper.\NPar I need hardly add that the term \emph{cyclotomic} function is employed to designate the core or primitive factor of a Fermatian, because the resolution into factors of such function, whose index is a given number, is virtually the same problem as to divide a circle into that number of equal parts.}, and must, I think, in many particulars be here stated for the first time. This theory was called for to overcome certain difficulties which beset my phantom-chase in the chimerical region haunted by those doubtful or supposititious entities called odd perfect numbers. Whoever shall succeed in demonstrating their absolute non-existence will have solved a \emph{problem of the ages} comparable in difficulty to that which previously to the labours of Hermite and Lindemann (whom I am wont to call the Vanquisher of PI, a prouder title in my eyes than if he had been the conqueror at Solferino or Sadowa) environed the subject of the quadrature of the circle. Lambert had proved that the Ludolphian\Fn{So the Germans wisely name \(\pi\), after Ludolph van Ceulen, best known to us by his second name, as the calculator of \(\pi\) up to thirty-six places of decimals.} number could not be a fraction nor the square root of a fraction. Lindemann within the last few years, standing on the shoulders of Hermite, has succeeded in showing that it cannot be the root of any algebraical equation with rational coefficients (see Weierstrass' abridgment of Lindemann's method, \emph{Sitzungsberichte der A. D. W. Berlin}, Dec. 3, 1885).

It had already been shown by M. Servais (\emph{Mathesis}, Liège, October 1887), that no one-fold integer or two-fold odd integer could be a perfect number, of which the proof is extremely simple. The proof for three-fold and four-fold numbers will be seen in articles of mine in the course of publication in the \emph{Comptes Rendus}, and I have been able also to extend the proof to five-fold numbers. I have also proved that no odd number not divisible by \(3\) containing less than eight elements can be a perfect number, and see my way to extending the proof to the case of nine elements.

How little had previously been done in this direction is obvious from the fact that, in the paper by M. Servais referred to, the non-existence of three-fold perfect numbers is still considered as problematical; for it contains a “Theorem” that if such form of perfect number exists it must be divisible by fifteen: the ascertained fact, as we must know, being that this hypothetical \NFolio{S4}{627}theorem is the first step in the \emph{reductio ad absurdum} proof of the non-existence of perfect numbers of this sort (see \emph{Nature}, December 15, 1887, p. 153, written before I knew of M. Servais' paper, and recent numbers of the \emph{Comptes Rendus}).

But after this digression it is time to return to the subject of the numerical divisors of a reduced Fermatian.

We know that it can be separated algebraically into as many irreducible functions as there are divisors in the index (unity not counting as a divisor, but a number being counted as a divisor of itself), so that if the components of the index be \(a^{\alpha}\), \(b^{\beta}\), \(c^{\gamma}\), \(\ldots\) the number of such functions augmented by unity is
\[(\alpha+1)(\beta+1)(\gamma+1)\ldots.\]

All but one of these algebraical divisors, with the exception of a single one, will also be a divisor of some other reduced Fermatian with a lower index: that one, the core so to say (or, as it is more commonly called, the irreducible primitive factor), I call a cyclotomic function of the base, or, taken absolutely, a cyclotome whose index is the index of the Fermatian in which it is contained.

It is obvious that the whole infinite number of such cyclotomes form a single infinite complex. Now it is of high importance in the inquiry into the existability of perfect numbers to ascertain under what circumstances the divisors of the same reduced Fermatian, that is, cyclotomes of different indices to the same base, can have any, and what, numerical factor in common. For this purpose I distinguish such divisors into superior or external and inferior or internal divisors, the former being greater, and the latter less, than the index.

As regards the superior divisors, the rule is that any one such cannot be other than a unilinear function of the index (I call \(kx+1\) a unilinear function of \(x\), and \(k\) the unilinear coefficient) and that a prime number which is a unilinear function of the index will be a divisor of the cyclotome when the base in regard to the index as modulus is congruous to a power of an integer whose exponent is equal to the unilinear coefficient.

As regards the inferior divisors, the case stands thus. If the index is a prime, or the power of a prime, such index will be itself a divisor. If the index is not a prime, or power of a prime, then the only possible internal divisor is the largest element contained in the index, and such element will not be a divisor unless it is a unilinear function of the product of the highest powers of all the other elements contained in the index.

It must be understood that such internal divisor in either case only appears in the first power; its square cannot be a divisor of the cyclotome.

\NFolio{S4}{628}It is easy to prove the important theorem that no two cyclotomes to the same base can have any the same \emph{external} divisor\Fn{The proof of this valuable theorem is extremely simple. It rests on the following principles:\NPar (1) That any number which is a common measure to two cyclotomes to the same base must divide the Fermatian to that base whose index is their greatest common measure. This theorem needs only to be stated for the proof to become apparent.\NPar (2) That any cyclotome is contained in the quotient of a Fermatian of the same index by another Fermatian whose index is an aliquot part of the former one. The truth of this will become apparent on considering the form of the linear factors of a cyclotome.\NPar Suppose now that any prime number, \(k\), is a common measure to two cyclotomes whose indices are \(PQ\), \(PR\) respectively, where \(Q\) is prime to \(R\), and whose common base is \(\Theta\). Then \(k\) must measure \(\Theta^P-1\) and also \(\frac{\Theta^{PQ}-1}{\Theta^P-1}\); it will therefore measure \(Q\), and similarly it will measure \(R\); therefore \(k=1\) [unless \(Q=1\) or \(R=1\); for suppose \(Q=1\), then \(\frac{\Theta^{PQ}-1}{\Theta^P-1}\) is unity, and no longer contains the \emph{core} of \(\Theta^{PQ}-1\)]. Hence \(k\) being contained in \(R\) can only be an internal factor to one of the cyclotomes (namely, the one whose index is the greater of the two). (See footnote at end.)\NPar The other theorem preceding this one in the text, and already given in the “Excursus,” may be proved as follows:\NPar Let \(k\), any non-unilinear function of \(P\), the index of a cyclotome \(\chi\), be a divisor thereto. Then, by Euler's law, there exists some number, \(\mu\), such that \(k\) divides \(x^{\frac{P}{\mu}}-1\), but the cyclotome is contained algebraically in \(\frac{x^P-1}{x^{\frac{P}{\mu}}-1}\); hence \(k\) must be contained in \(\mu\), and therefore in \(P\). Also, \(k\) will be a divisor of \(x^{\frac{P}{k}}-1\) and of \(\frac{x^P-1}{x^{\frac{P}{k}}-1}\), which contain \(x^{\frac{P}{\mu}}-1\) and \(\chi\) respectively; consequently, if \(k\) is odd, \(k^2\) will not be a divisor of \(\frac{x^P-1}{x^{\frac{P}{k}}-1}\), and \emph{a fortiori} not of \(\chi\). (A proof may easily be given applicable to the case of \(k=2\).)\NPar Again, let \(P=Qk^i\), where \(Q\) does not contain \(k\). Then, by Fermat's theorem, \(x^{k^i}\equiv x\) [mod. \(k\)] and therefore \(k\) divides \(x^Q-1\); but it is prime to \(Q\). Hence, by what has been shown, \(k\) must be an external divisor of this function, and consequently a unilinear function of \(Q\). Thus, it is seen that a cyclotome can have only one internal divisor, for this divisor, as has been shown, must be an element of the index, and a unilinear function of the product of the highest powers of all the other elements which are contained in the index.\NPar For an extension of this law to “cyclotomes of the second order and conjugate species,” see the “Excursus,” where I find the words \emph{extrinsic} and \emph{intrinsic} are used instead of \emph{external} and \emph{internal}.}.

We thus arrive at a result of great importance for the investigation into the existence or otherwise of perfect odd numbers, which (it being borne in mind that in this theorem the divisors of a number include the number itself, but \emph{not} unity) may be expressed as follows:

\emph{The sum of a geometrical series whose first term is unity and common ratio any positive or negative integer other than \(+1\) or \(-1\) must contain at least as many distinct prime divisors as the number of its terms contains divisors of all kinds; except when the common ratio is \(-2\) or \(2\), and the number of terms is} \NFolio{S4}{629}\emph{even in the first case, and \(6\) or a multiple of \(6\) in the other, in which cases the number of prime divisors may be one less than in the general case}\Fn{A reduced Fermatian obviously may be resolved into as many cyclotomes, less one, as its index contains divisors (unity and the number itself as usual counting among the divisors). But, barring the internal divisors, all these cyclotomes to a given base have been proved to be prime to one another, and, consequently, there must be at least as many distinct prime divisors as there are cyclotomes, except in the very special case where the base and index are such that one at least of the cyclotomes becomes equal to its internal divisor or to unity. It may easily be shown that this case only happens when the base is \(-2\) and the index any even number, or when the base is \(+2\) and the index divisible by \(6\); and that in either of these cases there is only a single unit lost in the inferior limit to the number of the elements in the reduced Fermatian.}.

In the theory of odd perfect numbers, the fact that, in every geometrical series which has to be considered, the common ratio (which is an element of the supposed perfect number) is necessarily odd prevents the exceptional case from ever arising.

The establishment of these laws concerning the divisors and mutual relations of cyclotomes, so far as they are new, has taken its origin in the felt necessity of proving a purely negative and seemingly barren theorem, namely the non-existence of certain classes of those probably altogether imaginary entities called odd perfect numbers: the moral is obvious, that every genuine effort to arrive at a secure basis even of a negative proposition, whether the object of the pursuit is attained or not, and however unimportant such truth, if it were established, may appear in itself, is not to be regarded as a mere gymnastic effort of the intellect, but is almost certain to bring about the discovery of solid and positive knowledge that might otherwise have remained hidden\Fn{Since receiving the revise, I have noticed that it is easy to prove that the algebraical resultant of two cyclotomes to the same base is unity, except when their indices are respectively of the forms \(Q(kQ+1)^h\) and \(Q(kQ+1)^i\), where \((kQ+1)\) is a prime number, and \(Q\) any number (unity \emph{not} excluded), in which case the resultant is \(kQ+1\). This theorem supplies the \emph{raison raisonnée} of the proposition proved otherwise in the first part of the long footnote.}.

\UnitStart{61}{PAPER 61}{61. Note on Certain Difference Equations which Possess an Unique Integral}
\NFolio{S4}{630}\PaperTitle{Note on Certain Difference Equations which Possess an Unique Integral}
\SourceLine{\emph{Messenger of Mathematics}, \textsc{xviii}. (1888--9), pp. 113--122.}
\textsc{For} greater simplicity suppose in what follows that a difference equation is expressed in terms of the arguments
\[u_x, u_{x+1}, \ldots u_{x+i}.\]

I shall call \(u_{x+i}\) the highest and \(u_x\) the lowest argument respectively, or collectively the extreme or principal arguments, and the degrees in which they enter into the equation the upper and lower or extreme or principal degrees. It is these partial degrees rather than the total degree of the entire equation which determine the essential character of the solution.

If \(m\) is the upper degree and \(u_0\), \(u_1\), \(\ldots\) \(u_{i-1}\) be given it is obvious that for any value of \(x\) higher than \((i-1)\), \(u_x\) will have \(m^{x-i+1}\) values, and consequently in general there will be an infinite number of integrals whether complete or of a given order of deficiency (the deficiency being estimated by the number of relations connecting the initial values \(u_0\), \(u_1\), \(\ldots\) \(u_{i-1}\)); but it may be, and is in some cases, possible to assign an integral which shall have \(m^{x-i+1}\) values, and in such case there can exist no other; such an integral may be called an unique or exhaustive one, and the equations which possess such integrals may be termed uni-solutional.

As the simplest example of such, suppose
\[u_{x+1}^m-u_x^n=0,\]
where \(m\) and \(n\) are integers.

If we write
\[u_x=\alpha^{\left(\frac{n}{m}\right)^x}\]
we have
\[u_{x+1}=\left(\alpha^{\left(\frac{n}{m}\right)^x}\right)^{\frac{n}{m}}\]
or
\[u_{x+1}^m=u_x^n.\]

Here \(u_x=\alpha^{\left(\frac{n}{m}\right)^x}\) is the one and sole complete integral of the equation; for it possesses \(m^x\) values so that there can be no other integrals whatever.

\NFolio{S4}{631}Let us now seek to form difference uni-solutional equations of the 2nd order.

To this end let \(u_x=C(\alpha^{2^x}-\beta^{2^x})\), where \(\alpha\beta=1\).

Then calling \(\alpha^{2^x}=P\) and \(\beta^{2^x}=Q\), \(PQ=1\),
\[\begin{aligned} u_x&=C(P-Q), \\ u_{x+1}&=C(P^2-Q^2), \\ u_{x+2}&=C(P^4-Q^4). \end{aligned}\]

Hence
\[\frac{u_{x+1}}{u_x}=P+Q,\quad \frac{u_{x+2}}{u_{x+1}}=P^2+Q^2=(P+Q)^2-2,\]
and
\[\frac{u_{x+2}}{u_{x+1}}=\left(\frac{u_{x+1}}{u_x}\right)^2-2.\]

Hence the equation
\[u_x^2u_{x+2}-u_{x+1}^3+2u_x^2u_{x+1}=0\]
has for its complete integral \(u_x=C(\alpha^{2^x}-\alpha^{-2^x})\), and there can be no other because when \(u_0\), \(u_1\) are given \(u_x\) is absolutely determined.

But furthermore we may invert the above equation by interchanging \(u_x\) and \(u_{x+2}\), which gives the equation
\[(u_x+2u_{x+1})u_{x+2}^2-u_{x+1}^3=0,\]
of which the solution will obviously be \(u_x=C\left(P-\frac{1}{P}\right)\), where \(P=\alpha^{(\frac{1}{2})^x}\).

Suppose \(u_0\), \(u_1\) to be given; then
\[C\left(\alpha-\frac{1}{\alpha}\right)=u_0,\quad C\left(\alpha^{\frac{1}{2}}-\frac{1}{\alpha^{\frac{1}{2}}}\right)=u_1,\]
and calling
\[\frac{u_0}{u_1}=2r,\quad \alpha^{\frac{1}{2}}+\frac{1}{\alpha^{\frac{1}{2}}}=2r,\quad \alpha^{\frac{1}{2}}-\frac{1}{\alpha^{\frac{1}{2}}}=2\surd(r^2-1),\]
\[C=\frac{u_0}{4r\surd(r^2-1)}.\]

Hence
\[u_x=\frac{u_0}{4r\surd(r^2-1)}[\{r+\surd(r^2-1)\}^{(\frac{1}{2})^{x-1}}-\{r-\surd(r^2-1)\}^{(\frac{1}{2})^{x-1}}],\]
has exactly \(2^{x-1}\) values, for the change of \(\surd(r^2-1)\) into \(-\surd(r^2-1)\) changes simultaneously the signs of the numerator and denominator of this fraction. But by the general principle \(u_x\) ought to have \(2^{x-1}\) values in terms of \(u_0\), \(u_1\). Hence the above integral is \emph{exhaustive}.

Suppose now we were to write
\[u_x=C(\alpha^{2^x}+\beta^{2^x})\text{ with }\alpha\beta=1;\] \NFolio{S4}{632}for brevity sake call \(u_x=f\), \(u_{x+1}=g\), \(u_{x+2}=h\), then
\[\begin{aligned} C(P+Q)&=f, \\ C(P^2+Q^2)&=g, \\ C(P^4+Q^4)&=h, \\ PQ&=1. \end{aligned}\]

Hence
\[\begin{aligned} f^2&=Cg+2C^2, \\ g^2&=Ch+2C^2, \\ C&=\frac{f^2-g^2}{g-h}, \\ f^2&=\frac{f^2-g^2}{g-h}.\frac{2f^2-g^2-gh}{g-h}, \end{aligned}\]
or
\[f^2g^2-2f^2gh+f^2h^2=2f^4-3f^2g^2+g^4-f^2gh+g^3h,\]
or
\[f^2h^2-(g^3+f^2g)h-g^4+4f^2g^2-2f^4=0,\]
or
\[u_x^2u_{x+2}^2-(u_{x+1}^3+u_x^2u_{x+1})u_{x+2}-u_{x+1}^4+4u_x^2u_{x+1}^2-2u_x^4=0,\]
of which the correlative equation is
\[-2u_{x+2}^4+(4u_{x+1}^2-u_{x+1}u_x+u_x^2)u_{x+2}^2-u_{x+1}^3u_x-u_{x+1}^4=0.\]

A complete solution of the former of these will therefore be
\[u_x=C(\alpha^{2^x}+\beta^{2^x}),\]
and of the latter
\[u_x=C(\alpha^{(\frac{1}{2})^x}+\beta^{(\frac{1}{2})^x}),\]
but neither of these will be an \emph{exhaustive} solution, for in the one the most general value of \(u_x\) ought to be a \(2^{x-1}\)-valued function and in the latter a \(4^{x-1}\)-valued function, whereas the actual value is only one-valued in the one case and \(2^{x-1}\)-valued in the other.

Suppose again we write
\[u_x=C(\alpha^{3^x}-\beta^{3^x}),\text{ where }\alpha\beta=1,\text{ as before},\]
say
\[u_x=C(P-Q),\text{ where }PQ=1.\]

Then with the same notation as before
\[\begin{aligned} C(P-Q)&=f, \\ C(P^3-Q^3)&=g, \\ C(P^9-Q^9)&=h, \end{aligned}\]
\[\frac{g}{f}-1=P^2+Q^2,\quad \frac{h}{g}-1=P^6+Q^6,\]
\[\frac{h}{g}-1=\left(\frac{g}{f}-1\right)^3-3\left(\frac{g}{f}-1\right),\]
or
\[\frac{h}{g}=\left(\frac{g}{f}\right)^3-3\left(\frac{g}{f}\right)^2+3,\]
\[f^3h-3f^3g=g^4-3g^3f,\]
\[\frac{h-3g}{g-3f}=\frac{g^3}{f^3}.\]

\NFolio{S4}{633}Whence it follows that the integrals of
\[\frac{u_{x+2}-3u_{x+1}}{u_{x+1}-3u_x}-\frac{u_{x+1}^3}{u_x^3}=0,\]
and of
\[\frac{u_{x+2}^3}{u_{x+1}^3}-\frac{3u_{x+2}-u_{x+1}}{3u_{x+1}-u_x}=0,\]
are respectively
\[u_x=C(\alpha^{3^x}-\alpha^{-3^x}),\]
and
\[u_x=C(\alpha^{(\frac{1}{3})^x}-\alpha^{-(\frac{1}{3})^x}),\]
with the understanding that \(\alpha^{-\frac{1}{3}}.\alpha^{\frac{1}{3}}=1\).

These integrals are evidently \emph{exhaustive}.

By writing \(\surd(-1)\alpha\), \(-\surd(-1)\alpha^{-1}\) for \(\alpha\), \(\alpha^{-1}\) respectively, \(f\), \(g\), \(h\) become increased in the ratio of \(\surd(-1)\), \(-\surd(-1)\), \(\surd(-1)\), respectively.

Hence the equations
\[\frac{u_{x+2}+3u_{x+1}}{u_{x+1}+3u_x}-\frac{u_{x+1}^3}{u_x^3}=0,\]
and
\[\frac{u_{x+2}^3}{u_{x+1}^3}-\frac{3u_{x+2}+u_{x+1}}{3u_{x+1}+u_x}=0,\]
have for their solutions
\[u_x=C(\alpha^{3^x}+\alpha^{-3^x})\text{ and }u_x=C(\alpha^{(\frac{1}{3})^x}+\alpha^{-(\frac{1}{3})^x}).\]

Hitherto we have been dealing with \emph{homogeneous} uni-solutional equations. It is easy, however, to form non-homogeneous ones by an obvious process. For, if we write
\[u_x=a_1^{m^x}+a_2^{m^x}+\ldots+a_i^{m^x}\text{ (}m\text{ being an integer)},\]
by eliminating between
\[f_0=\Sigma a, f_1=\Sigma a^m, f_2=\Sigma a^{m^2}, \ldots f_i=\Sigma a^{m^i},\]
we shall obtain a relation between the \(f\)'s of the first degree in \(f_i\) and of the degree \(m^i\) in \(f_0\), corresponding to which there will be a difference equation of the \(i\)th order in which the upper extreme degree is unity and the lower one \(m^i\), of which the integral will be the value of \(u_x\) above written, and by interchanging \(u_x\), \(u_{x+1}\), \(\ldots\) \(u_{x+i}\) respectively with \(u_{x+i}\), \(u_{x+i-1}\), \(\ldots\) \(u_x\), another in which the lower degree is unity and the upper one \(m^i\), of which the integral will be
\[u_x=a_1^{\left(\frac{1}{m}\right)^x}+a_2^{\left(\frac{1}{m}\right)^x}+\ldots+a_i^{\left(\frac{1}{m}\right)^x},\]
each of which equations will evidently be uni-solutional.

Or, again, if instead of the \(a\)'s being independent we make their product equal to unity we shall obtain uni-solutional equations of the \((i-1)\)th instead of the \(i\)th order.

Thus, for example, let
\[u_x=a^{2^x}+b^{2^x}+c^{2^x}\text{ with the condition }abc=1.\]

\NFolio{S4}{634}Then writing \(u_x=f\), \(u_{x+1}=g\), \(u_{x+2}=h\),
\[\begin{gathered} f=A+B+C,\quad g=A^2+B^2+C^2,\quad h=A^4+B^4+C^4, \\ f^2-g=2(AB+AC+BC), \\ \begin{aligned} 2(g^2-h)&=4(A^2B^2+A^2C^2+B^2C^2) \\ &=(f^2-g)^2-8f. \end{aligned} \end{gathered}\]

Hence we obtain the uni-solutional equations
\[\begin{gathered} 2u_{x+2}-u_{x+1}^2-2u_{x+1}u_x^2+u_x^4-8u_x=0, \\ u_{x+2}^4-2u_{x+1}u_{x+2}^2-8u_{x+2}-u_{x+1}^2+2u_x=0, \end{gathered}\]
of which the integrals are known and are exhaustive.

We may in a similar manner obtain uni-solutional \emph{simultaneous} difference equations.

Thus let
\[u_x=C(\alpha^{3^x}-\beta^{3^x}),\quad v_x=C'(\alpha^{3^x}+\beta^{3^x}),\]
and call
\[u_x, u_{x+1}, u_{x+2}\text{ as before }f, g, h,\]
and
\[v_x, v_{x+1}, v_{x+2}\quad l, m, n.\]

Then
\[\begin{aligned} \frac{g}{f}&=P^2+PQ+Q^2,\quad \frac{m}{l}=P^2-PQ+Q^2, \\ \frac{h}{g}&=P^6+P^3Q^3+Q^6,\quad \frac{n}{m}=P^6-P^3Q^3+Q^6. \end{aligned}\]

Hence
\[\begin{aligned} \frac{h}{g}-\frac{n}{m}&=\frac{1}{4}\left(\frac{g}{f}-\frac{m}{l}\right)^3, \\ \frac{h}{g}+\frac{n}{m}&=2(P^6+Q^6) \\ &=2(P^2+Q^2)(P^4-P^2Q^2+Q^4) \\ &=2(P^2+Q^2)\{(P^2+Q^2)^2-3P^2Q^2\} \\ &=\frac{1}{4}\left(\frac{g}{f}+\frac{m}{l}\right)\left\{\left(\frac{g}{f}+\frac{m}{l}\right)^2-3\left(\frac{g}{f}-\frac{m}{l}\right)^2\right\} \\ &=-\frac{1}{4}\left(\frac{g}{f}+\frac{m}{l}\right)\left(2\frac{g^2}{f^2}-8\frac{g}{f}.\frac{m}{l}+2\frac{m^2}{l^2}\right). \end{aligned}\]

Hence
\[\begin{aligned} \frac{h}{g}&=\frac{1}{8}\left(-\frac{g^3}{f^3}+3\frac{g^2}{f^2}.\frac{m}{l}+9\frac{g}{f}.\frac{m^2}{l^2}-3\frac{m^3}{l^3}\right), \\ \frac{n}{m}&=\frac{1}{8}\left(-3\frac{g^3}{f^3}+9\frac{g^2}{f^2}.\frac{m}{l}+3\frac{g}{f}.\frac{m^2}{l^2}-\frac{m^3}{l^3}\right). \end{aligned}\]

Obviously, when \(u_0\), \(u_1\); \(v_0\), \(v_1\) are given, each \(u_x\) and \(v_x\) deduced from the above system of equations has only one value, so that their exhaustive integrals will be
\[u_x=C(\alpha^{3^x}-\beta^{3^x}),\quad v_x=C'(\alpha^{3^x}+\beta^{3^x}).\]

\NFolio{S4}{635}The related system found by interchanging \(f\) with \(h\) and \(l\) with \(n\) will be
\[\begin{aligned} \frac{f}{g}&=\frac{1}{8}\left(-\frac{g^3}{h^3}+3\frac{g^2}{h^2}.\frac{m}{n}+9\frac{g}{h}.\frac{m^2}{n^2}-3\frac{m^3}{n^3}\right), \\ \frac{l}{m}&=\frac{1}{8}\left(-3\frac{g^3}{h^3}+9\frac{g^2}{h^2}.\frac{m}{n}+3\frac{g}{h}.\frac{m^2}{n^2}-\frac{m^3}{n^3}\right). \end{aligned}\]

When \(f\), \(g\); \(l\), \(m\) are given the system \(\frac{1}{h}\), \(\frac{1}{n}\) may be found by solving an equation of the 9th degree. Hence, when \(u_0\), \(u_1\); \(v_0\), \(v_1\) are given, \(u_2\), \(v_2\) will have \(9\); \(u_3\), \(v_3\), \(81\), and in general \(u_x\), \(v_x\) will have \(3^{2(x-1)}\) values which will correspond to the \(3^{x-1}.3^{x-1}\) values of \(u_x\), \(v_x\).

The apparent number of values of each of these is \((3^x)^2\), which, however, must be reducible to \(3^{x-1}.3^{x-1}\) when expressed in terms of the two initial values of \(u\) and of \(v\), similarly to what was noticed at the outset on the reduction of the apparent multiplicity \(2^x\) to a multiplicity \(2^{x-1}\).

In fact, we write
\[\begin{gathered} u_x=C(\alpha^{(\frac{1}{3})^x}-\beta^{(\frac{1}{3})^x}),\quad v_x=C'(\alpha^{(\frac{1}{3})^x}+\beta^{(\frac{1}{3})^x}), \\ u_0=C(\alpha-\beta),\quad u_1=C(\alpha^{\frac{1}{3}}-\beta^{\frac{1}{3}});\quad v_0=C'(\alpha+\beta),\quad v_1=C'(\alpha^{\frac{1}{3}}+\beta^{\frac{1}{3}}), \\ \alpha^{\frac{2}{3}}+\alpha^{\frac{1}{3}}\beta^{\frac{1}{3}}+\beta^{\frac{2}{3}}=\frac{u_0}{u_1},\quad \alpha^{\frac{2}{3}}-\alpha^{\frac{1}{3}}\beta^{\frac{1}{3}}+\beta^{\frac{2}{3}}=\frac{v_0}{v_1}, \\ \alpha^{\frac{1}{3}}\beta^{\frac{1}{3}}=\frac{1}{2}\left(\frac{u_0}{u_1}-\frac{v_0}{v_1}\right), \\ \alpha^{\frac{2}{3}}+\beta^{\frac{2}{3}}=\frac{1}{2}\left(\frac{u_0}{u_1}+\frac{v_0}{v_1}\right), \\ \alpha^{\frac{1}{3}}-\beta^{\frac{1}{3}}=\surd\left\{\frac{1}{2}\left(\frac{3v_0}{v_1}-\frac{u_0}{u_1}\right)\right\}, \\ \alpha^{\frac{1}{3}}+\beta^{\frac{1}{3}}=\surd\left\{\frac{1}{2}\left(\frac{3u_0}{u_1}-\frac{v_0}{v_1}\right)\right\}, \\ C=\frac{u_1}{\surd\left\{\frac{1}{2}\left(\frac{3v_0}{v_1}-\frac{u_0}{u_1}\right)\right\}},\quad C'=\frac{v_1}{\surd\left\{\frac{1}{2}\left(\frac{3u_0}{u_1}-\frac{v_0}{v_1}\right)\right\}}, \\ \alpha^{\frac{1}{3}}=\surd\left\{\frac{1}{8}\left(\frac{3u_0}{u_1}-\frac{v_0}{v_1}\right)\right\}+\surd\left\{\frac{1}{8}\left(\frac{3v_0}{v_1}-\frac{u_0}{u_1}\right)\right\}, \\ \beta^{\frac{1}{3}}=\surd\left\{\frac{1}{8}\left(\frac{3u_0}{u_1}-\frac{v_0}{v_1}\right)\right\}-\surd\left\{\frac{1}{8}\left(\frac{3v_0}{v_1}-\frac{u_0}{u_1}\right)\right\}, \end{gathered}\] \NFolio{S4}{636}and thus for the final values of \(u_x\) and \(v_x\), we find
\[\begin{aligned} u_x=\frac{u_1}{\surd\left\{\frac{1}{2}\left(\frac{3v_0}{v_1}-\frac{u_0}{u_1}\right)\right\}}&\times\left\{\left[\surd\left\{\frac{1}{8}\left(\frac{3u_0}{u_1}-\frac{v_0}{v_1}\right)\right\}+\surd\left\{\frac{1}{8}\left(\frac{3v_0}{v_1}-\frac{u_0}{u_1}\right)\right\}\right]^{(\frac{1}{3})^{x-1}}\right. \\ &\left.-\left[\surd\left\{\frac{1}{8}\left(\frac{3u_0}{u_1}-\frac{v_0}{v_1}\right)\right\}-\surd\left\{\frac{1}{8}\left(\frac{3v_0}{v_1}-\frac{u_0}{u_1}\right)\right\}\right]^{(\frac{1}{3})^{x-1}}\right\}, \\ v_x=\frac{v_1}{\surd\left\{\frac{1}{2}\left(\frac{3u_0}{u_1}-\frac{v_0}{v_1}\right)\right\}}&\times\left\{\left[\surd\left\{\frac{1}{8}\left(\frac{3u_0}{u_1}-\frac{v_0}{v_1}\right)\right\}+\surd\left\{\frac{1}{8}\left(\frac{3v_0}{v_1}-\frac{u_0}{u_1}\right)\right\}\right]^{(\frac{1}{3})^{x-1}}\right. \\ &\left.+\left[\surd\left\{\frac{1}{8}\left(\frac{3u_0}{u_1}-\frac{v_0}{v_1}\right)\right\}-\surd\left\{\frac{1}{8}\left(\frac{3v_0}{v_1}-\frac{u_0}{u_1}\right)\right\}\right]^{(\frac{1}{3})^{x-1}}\right\}, \end{aligned}\]
each of which is unaffected by a change in the signs of the square roots, so that \(u_x\) and \(v_x\) are seen to be \(3^{x-1}\)-valued functions, and \((u_x, v_x)\) a \(9^{x-1}\)-valued system, as should be the case for an exhaustive solution of the last written difference equations.

Let us tentatively go a step further in the same direction and suppose that we are given
\[u_x=C(\alpha^{5^x}-\beta^{5^x}),\quad v_x=C'(\alpha^{5^x}+\beta^{5^x}),\]
and use \(f\), \(g\), \(h\); \(l\), \(m\), \(n\) in the same way as before, and furthermore, write
\[\begin{aligned} \frac{1}{2}\left(\frac{g}{f}+\frac{m}{l}\right)&=L,\quad \frac{1}{2}\left(\frac{h}{g}+\frac{n}{m}\right)=N, \\ \frac{1}{2}\left(\frac{g}{f}-\frac{m}{l}\right)&=M,\quad \frac{1}{2}\left(\frac{h}{g}-\frac{n}{m}\right)=P, \end{aligned}\]
we shall find
\[\begin{aligned} L&=A^4+A^2B^2+B^4,\quad N=A^{20}+A^{10}B^{10}+B^{20}, \\ M&=AB(A^2+B^2),\quad P=A^5B^5(A^{10}+B^{10}), \end{aligned}\]
(where \(A=\alpha^{5^x}\) and \(B=\beta^{5^x}\)).

Let
\[A^2+B^2=\lambda,\quad AB=\mu.\]

Then
\[L=\lambda^2-\mu^2,\quad M=\lambda\mu,\]
and it will be seen that
\[\begin{aligned} N&=(\lambda^5-5\lambda^3\mu^2+5\lambda\mu^4)^2-\mu^{10}, \\ P&=\lambda^5\mu^5-5\lambda\mu^7(\lambda^2-\mu^2). \end{aligned}\]

For
\[A^6+B^6=\lambda^3-3\lambda\mu^2,\]
and consequently
\[\begin{aligned} \lambda^5&=A^{10}+B^{10}+5A^2B^2(A^6+B^6)+10A^4B^4(A^2+B^2) \\ &=A^{10}+B^{10}+5\mu^2(\lambda^3-3\lambda\mu^2)+10\lambda\mu^4, \end{aligned}\]
that is
\[A^{10}+B^{10}=\lambda^5-5\lambda^3\mu^2+5\lambda\mu^4.\]

\NFolio{S4}{637}The above values of \(N\) and \(P\) (remembering that \(AB=\mu\)) are found by substituting the expression just obtained for \(A^{10}+B^{10}\) in
\[\begin{aligned} N&=A^{20}+A^{10}B^{10}+B^{20}, \\ P&=A^5B^5(A^{10}+B^{10}). \end{aligned}\]

From
\[P=\lambda^5\mu^5-5\lambda\mu^7(\lambda^2-\mu^2),\]
(remembering that \(\lambda\mu=M\), \(\lambda^2-\mu^2=L\)), we obtain
\[P=M^5-5LM\mu^6.\]

Hence
\[\left.\begin{aligned} \frac{M^5-P}{5LM^4}&=\frac{\mu^3}{\lambda^3} \\ \frac{L}{M}&=\frac{\lambda}{\mu}-\frac{\mu}{\lambda} \end{aligned}\right\}.\]

From these equations we obtain by elimination
\[\left(\frac{P}{M}\right)^2+(2\Sic{461}M^4+15L^2M^2+5L^4)\frac{P}{M}+M^4(M^4-10L^2M^2+5L^4)=0. \tag{1}\]

Similarly by an elimination into the details of which it is unnecessary to enter we obtain
\[3LMP+(L^2+M^2)N=L(L^2-2M^2)(L^2-M^2)^2, \tag{2}\]
which gives a \emph{linear} relation between \(N\) and \(P\).

Equations (1) and (2) form a non-uni-solutional system of which (as also of its inverse) we are in possession of one complete integral, and I have some grounds for suspecting that it may be possible to obtain from this a second (so-called \emph{indirect}) integral, but am unable for the present to pursue the subject further.

The preceding investigation originated in my attention happening to be called to Vieta's well known theorem for approximating to the \emph{Archimedean} constant (\(\pi\)) by means of an indefinite product of cosines of continually bisected angles. The implied connection of ideas will become apparent when one considers that any one of such cosines may be expressed as a sum of two binary exponentials with \(\frac{1}{2}\) for the first index, and that thus Vieta's theorem (although presumably obtained by him as a very simple consequence of the method of exhaustions) in its essence depends on the integrability of a uni-solutional difference equation of the 2nd order of the form treated of at the outset of this paper.

\UnitStart{62}{PAPER 62}{62. On the Biorthogonal Reduction of a Lineo-Linear Form to Its Canonical Form}
\NFolio{S4}{638}\PaperTitle{On the Biorthogonal Reduction of a Lineo-Linear Form to Its Canonical Form}
\SourceLine{\emph{Comptes Rendus}, \textsc{cviii}. (1889), pp. 651--653.}
Let \(F\) be a lineo-linear function of the two sets of letters
\[x_1, x_2, \ldots, x_n;\quad \xi_1, \xi_2, \ldots, \xi_n;\]
then \(F\) will contain \(n^2\) terms. By subjecting the \(x\)'s and the \(\xi\)'s to two independent orthogonal substitutions, one for each set, we introduce \(n^2-n\) arbitrary quantities into the transformed form, so that by giving them suitable values we ought to be able to make that many terms disappear, keeping only the \(n\) pairs whose arguments will be (for example)
\[x_1\xi_1, x_2\xi_2, \ldots, x_n\xi_n.\]

We may call the multiples of these arguments the \emph{canonical multipliers}. I shall give the rule for finding them and, at the same time, for finding the two simultaneous orthogonal substitutions that bring the form to its canonical form. The procedure will be exactly like the one we use to reduce a quadratic form in \(n\) letters to its canonical form by a single orthogonal substitution; but we shall notice, \emph{a priori}, an essential distinction between the two questions. For a single quadric, the canonical multipliers are absolutely determined; but in the present case each of these multipliers can obviously change its sign, so it is the squares of the multipliers that must appear in the result.

It will be useful to recall a few elementary facts about matrices. The square of a matrix is the matrix formed by multiplying rows by columns; it will be a nonsymmetrical matrix whose \emph{latent roots} are the squares of the latent roots of the given matrix. On the other hand, multiplying a matrix by its transverse gives (according to the order of multiplication) two symmetrical matrices, which we get by multiplying rows by rows or columns by \NFolio{S4}{639}columns. These matrices will be distinct, but they will have the same latent roots; that is, if we add the same quantity, say \(-\lambda\), to every entry on the diagonal of symmetry of either, the determinant of the matrix so altered will be the same for both\Fn{All these latent roots will be not only real (as they must be because of the symmetrical form of the matrix) but also positive; for on substituting \(\lambda\) for \(-\lambda\), the coefficients of the latent equation (starting with the last) are the square of the full determinant, the sum of the squares of the first minors, of the second minors, and so on, of the determinative matrix (the first coefficient being unity and the second the sum of the squares of the coefficients of the bilinear form). Each of these sums will be a biorthogonal invariant, and the determinant of the determinative matrix itself will be a skew invariant of the bilinear form. \NPar Let us add that the two matrices that are the Cauchy squares of this matrix, taken as discriminants, will give two quadrics (each containing just one of the two given sets of letters) that will be simultaneous orthogonal covariants of the given bilinear function.}.

By differentiating \(F\) with respect to the \(x\)'s and the \(\xi\)'s, we get two matrices, one the transverse of the other, which I shall call the determinative matrices. With these matrices we can solve the problem completely.

(1) To find the canonical multipliers:

I say that the latent roots of their product will be the squares of the canonical multipliers.

One of these multipliers may be zero; then the last term of the equation for the latent roots, which is nothing other than the square of the determinant of a determinative matrix, vanishes. We see that one of the \(n\) terms in the canonical reduced form disappears when the determinant of the determinative matrix vanishes.

(2) To find the two canonical orthogonal substitutions:

Take one of the two symmetrical matrices with \(-\lambda\) added to every entry on its diagonal. Delete any one of its rows, and take the \(n\) first minors of the matrix that remains, dividing each by the square root of the sum of their squares (functions of \(\lambda\)). Giving \(\lambda\) successively the values of the \(n\) latent roots then gives the \(n^2\) entries of one orthogonal substitution, and we get the other substitution by proceeding in the same way, \emph{step by step}, on the other altered matrix. Thus the problem of making the required reduction is completely solved.

Take, for example,
\[F=8x\xi-x\eta-4y\xi+7y\eta.\]

\NFolio{S4}{640}(1) To find the canonical multipliers:

We take the determinative matrix in its two forms
\[\begin{matrix} 8; & -1 \\ -4; & 7 \end{matrix},\quad \begin{matrix} 8; & -4 \\ -1; & 7 \end{matrix},\]
and their products, altered on the diagonal as described above, will be
\[\begin{matrix} 65-\lambda; & -39 \\ -39; & 65-\lambda \end{matrix},\quad \begin{matrix} 80-\lambda; & -36 \\ -36; & 50-\lambda \end{matrix}.\]
Thus, using either one, we get
\[\lambda^2-130\lambda+2704=0,\]
whose roots are \(26\) and \(104\), so that \(\surd 26\) and \(2\surd 26\) will be the canonical multipliers.

(2) To find the substitutions, we assign the two values to
\[39:65-\lambda,\quad\text{that is}\quad 39:39\text{ and }39:-39\]
and to
\[36:80-\lambda,\quad\text{that is}\quad 36:54\text{ and }36:-24.\]
Thus the two substitution matrices will be
\[\begin{matrix} \frac{1}{\surd 2}; & \frac{1}{\surd 2} \\ -\frac{1}{\surd 2}; & \frac{1}{\surd 2} \end{matrix}\text{ and }\begin{matrix} \frac{2}{\surd 13}; & \frac{3}{\surd 13} \\ -\frac{3}{\surd 13}; & \frac{2}{\surd 13} \end{matrix},\]
and indeed it is easy to verify that
\[\begin{aligned} \surd 26\left(\frac{x}{\surd 2}+\frac{y}{\surd 2}\right)\left(\frac{2\xi}{\surd 13}+\frac{3\eta}{\surd 13}\right)&+2\surd 26\left(-\frac{x}{\surd 2}+\frac{y}{\surd 2}\right)\left(-\frac{3\xi}{\surd 13}+\frac{2\eta}{\surd 13}\right) \\ &=8x\xi-x\eta-4y\xi+7y\eta. \end{aligned}\]

If we are given the two symmetrical matrices with the same latent roots that are to represent the two \emph{Cauchy} products of a matrix of order \(n\) by itself, it is easy to see that the problem of finding this last matrix has been virtually solved above, and that, like the problem of finding the true square root of a single given general matrix, it admits \(2^n\) solutions.

\UnitStart{63}{PAPER 63}{63. On the Complete Correspondence Between the Continued Fractions Expressing the Two Roots of a Quadratic Equation with Rational Coefficients}
\NFolio{S4}{641}\PaperTitle{On the Complete Correspondence Between the Continued Fractions Expressing the Two Roots of a Quadratic Equation with Rational Coefficients}
\SourceLine{\emph{Comptes Rendus}, \textsc{cviii}. (1889), pp. 1037--1041.}
If \(u_i=\lambda_iu_{i-1}+u_{i-2}\) and \(u_{-1}=0\), \(u_0=1\), we may call \(u_i\) a cumulant whose type is the succession \(\lambda_1\), \(\lambda_2\), \(\lambda_3\), \(\ldots\), \(\lambda_i\); let us denote the type by \(t\).

We may then represent
\[\begin{array}{lcrl} \text{by }{}^{\backprime}t & \text{the succession} & & \lambda_2, \lambda_3, \ldots, \lambda_i \\ \text{by }t' & \text{„} & \lambda_1, & \lambda_2, \lambda_3, \ldots, \lambda_{i-1} \\ \text{by }{}^{\backprime}t' & \text{„} & & \lambda_2, \lambda_3, \ldots, \lambda_{i-1}. \end{array}\]

Moreover, we may represent by \(\theta t\) the type \(\theta\) followed by the type \(t\); by \(\theta 0t\) what \(\theta t\) becomes when we insert a zero between the succession \(\theta\) and the succession \(t\); by \(\theta(0t)^i\) the succession \(\theta\) followed by the succession \(0t\) repeated \(i\) times; and by \(t(0\theta)^i\tau\) what \(t\tau\) becomes when we insert \(0\theta\) \(i\) times between \(t\) and \(\tau\).

For any type \(T\), we may denote by \([T]\) the cumulant whose type is \(T\).

Thus, if the elements in \(T\) are taken as the partial quotients of a continued fraction, and, following the notation of the immortal Lejeune-Dirichlet, we represent its last convergent by \((T)\), we shall have
\[(T)=[T]\div[{}^{\backprime}T].\]

Let \(\underline{\theta}\) denote what \(\theta\) becomes when we reverse the order, and \(\bar{\theta}\) what it becomes when we change the sign of each of its elements. Put
\[T_i=\underline{\theta}t(0t)^i\bar{\theta}.\]
I have found and proved the following lemma\Fn{To establish this proposition, we need only use the following \emph{two} identities. If \(T=t\theta\),
\[[T]=[t][\theta]+[t'][{}^{\backprime}\theta].\]
\NPar If \(T=t\theta\tau\),
\[[T]=[t][\theta][\tau]+[t'][{}^{\backprime}\theta][\tau]+[t][\theta'][{}^{\backprime}\tau]+[t'][{}^{\backprime}\theta'][{}^{\backprime}\tau].\]
\NPar We may nevertheless add that, similarly, if \(T=t\theta\tau\omega\),
\[\begin{aligned}{} [T]&=[t][\theta][\tau][\omega]+[t'][{}^{\backprime}\theta][\tau][\omega]+[t][\theta'][{}^{\backprime}\tau][\omega]+[t][\theta][\tau'][{}^{\backprime}\omega] \\ &+[t'][{}^{\backprime}\theta'][{}^{\backprime}\tau][\omega]+[t'][{}^{\backprime}\theta][\tau'][{}^{\backprime}\omega]+[t][\theta'][{}^{\backprime}\tau'][{}^{\backprime}\omega]+[t'][{}^{\backprime}\theta'][{}^{\backprime}\tau'][{}^{\backprime}\omega]. \end{aligned}\]
Here we shall notice that of the first three products in the second line two (the first and the last) have like forms, and the third has a different form. And so, in general, if the number of partial types \(t\), \(\theta\), \(\tau\), \(\ldots\) is \(\underline{i}\), we shall have \(2^{i-1}\) products of partial cumulants and their single and double derivatives; for there will be \((i-1)\) gaps between the \(i\) types, in which we must place \(1\), \(2\), \(3\), \(\ldots\) \((i-1)\) pairs of accents in every possible way. When the partial types become monomial, the terms with double accents in the sum of products become zero, and we recover the familiar rule for expressing a cumulant as a sum of products of aggregates of its elements, by striking out, or treating as units, pairs and combinations of pairs of consecutive elements.}:

\NFolio{S4}{642}\emph{The ratios of the three quantities \([T_i]:[{}^{\backprime}T_i]-[T_i']:[{}^{\backprime}T_i']\) are independent of \(\underline{i}\); that is, they are the same as the ratios of}
\[[\underline{\theta}t\bar{\theta}]:[{}^{\backprime}\underline{\theta}t\bar{\theta}]-[\underline{\theta}t\bar{\theta}']:[{}^{\backprime}\underline{\theta}t\bar{\theta}'].\]
With the help of this theorem and the equation expressing a familiar property of successive convergents of continued fractions, namely
\[[T][{}^{\backprime}T']-[{}^{\backprime}T][T']=\pm 1,\]
we readily establish the following theorem:

\emph{The two roots of a quadratic equation can be written simultaneously, and in only one way, in the forms}
\[(\theta t(0t)^{\infty}),\quad -(\bar{\theta}\underline{t}(0\underline{t})^{\infty}),\]
\emph{where all the elements of \(\theta\), except the last (which may be zero), and all the elements of \(t\) are positive.}

As a simple corollary of this correspondence theorem, by applying to the second form Dirichlet's method for \emph{regularizing} a succession of partial quotients some of whose first entries are negative, we see that the periods of the two converging fractions will contain the same elements, but in reverse order.

An example will make the scope of the theorem clearer.

Take the equation
\[23x^2-68x+50=0,\]
whose roots are
\[\frac{34+\surd 6}{23},\quad \frac{34-\surd 6}{23}.\]

On expanding these two quantities in continued fractions, we find the periodic fractions
\[(1, 2, 1, 2; 4, 2; 4, 2; 4, 2; \ldots)\]
and
\[(1, 1, 1, 2; 2, 4; 2, 4; 2, 4; \ldots),\]
respectively.

\NFolio{S4}{643}Now, on writing
\[\theta=1, 2,\quad t=1, 2, 3,\]
we shall have
\[\begin{aligned} (\theta t(0t)^{\infty})&=(1, 2, 1, 2, 3, 0, 1, 2, 3, 0, 1, 2, 3, 0, 1, 2, \ldots) \\ &=(1, 2, 1, 2; 4, 2; 4, 2; 4, 2; \ldots), \end{aligned}\]
which corresponds to the first root.

We shall also have
\[\begin{aligned} (\bar{\theta}\underline{t}(0\underline{t})^{\infty})&=(-1, -2, 3, 2, 1, 0, 3, 2, 1, 0, 3, \ldots) \\ &=(-1, -2, 3; 2, 4; 2, 4; \ldots). \end{aligned}\]
This convergent, \emph{regularized} by Dirichlet's rules\Fn{\emph{Vorlesungen über Zahlentheorie}, § 80; 1871.}, may be replaced by
\[(-2, 1, 0, 1, 2; 2, 4; 2, 4; \ldots),\]
that is, by
\[(-2, 2, 2; 2, 4; 2, 4; \ldots),\]
which by the same rules is equivalent to
\[-(1, 1, 1, 2; 2, 4; 2, 4; \ldots),\]
the value of the second root taken negatively.

Let us end with the very simple example
\[x^2-10x-1=0,\]
whose two roots are \(5+\surd 26\), \(5-\surd 26\), which are equivalent to the continued fractions
\[(10, 10, 10, \ldots),\quad -(0, 10, 10, 10, \ldots).\]

Put
\[\theta=9, 0,\quad t=1, 9.\]
Then \((\theta t(0t)^{\infty})\) becomes
\[(9, 0; 1, 9; 0, 1, 9; 0, 1, 9; \ldots),\]
that is,
\[(10; 10; 10; \ldots),\]
the first root; and \((\bar{\theta}\underline{t}(0\underline{t})^{\infty})\) becomes
\[(-9, 0; 9, 1; 0, 9, 1; 0, 9, 1; \ldots),\]
which is equivalent to
\[(0, 10, 10, \ldots),\]
the value of the second root taken negatively.

It will be understood that in the formulas for one root and the negative of the other, nothing prevents \(\theta\) from disappearing, so that the formulas become
\[(t(0t)^{\infty}),\quad (\underline{t}(0\underline{t})^{\infty}),\]
respectively.

\NFolio{S4}{644}When the two roots are equal in magnitude but opposite in sign, not only does \(\underline{\theta}\) disappear, but \(\underline{t}\) also becomes symmetrical. We thus recover the form applicable to the equation \(Ax^2-\beta=0\), in which case the positive root can be put in the form
\[(abc, \ldots, cba, 0, abc, \ldots, cba, 0, abc),\]
that is,
\[(a; bc, \ldots, cb, 2a; bc, \ldots, cb, 2a; \ldots).\]

We can simplify the expressions for \(x\) and \(x'\) a little further (where \(x\) and \(x'\) are the roots of the same quadratic equation) by writing
\[x=(\theta(t, 0)^{\infty}),\quad x'=-(\bar{\theta}(\underline{t}, 0)^{\infty}),\]
a formula truly surprising for its simplicity and symmetry.

\UnitStart{64}{PAPER 64}{64. On the Representation of the Continued Fractions Expressing the Two Roots of a Quadratic Equation}
\NFolio{S4}{645}\PaperTitle{On the Representation of the Continued Fractions Expressing the Two Roots of a Quadratic Equation}
\SourceLine{\emph{Comptes Rendus}, \textsc{cviii}. (1889), pp. 1084--1086.}
In a previous Note we gave, for the two roots \(x\) and \(x'\) of a quadratic equation with integer coefficients, the twin formulas
\[x=(t(\tau 0)^{\infty}),\quad -x'=(\bar{t}(\underline{\tau}0)^{\infty}).\]

But these formulas admit a further important simplification, as the following considerations show.

A type may be called \emph{omni-positive} or \emph{omni-negative} when its elements are all positive in the one case and all negative in the other. We shall call it \emph{homonymous} when it is \emph{either} omni-positive \emph{or} omni-negative, without specifying which of the two it is.

Zero will be taken as a \emph{number} (not neutral, but) \emph{amphibolic}, that is, both positive and negative at the same time, so that an omni-positive or omni-negative type does not cease to be homonymous if we add or insert one or more zeros.

Moreover, notice that \((\bar{T})=-(T)\).

The theory, reaching its utmost simplicity and generality, thus leads to the following statement:

\emph{Supposing that \(t\) is any homonymous type and \(\tau\) another, and that \(x\), \(x'\) are the two roots of a quadratic equation with integer coefficients, we shall always have}
\[x=(t\tau^{\infty}),\quad x'=(t0(\bar{\underline{\tau}})^{\infty}),\]
\emph{with \(t\) allowed to disappear.}

Thus, for example, if we let \(t\) disappear and let \(\tau\) become monomial and equal to \(a\), then if
\[x=(a, a, a, \ldots, \text{\emph{ad infinitum}}),\]
we shall have
\[x'=(0, -a, -a, \ldots, \text{\emph{ad infinitum}}),\]
\NFolio{S4}{646}that is,
\[x'=-(0, a, a, a, \ldots, \text{\emph{ad infinitum}}),\]
so that
\[x'=-\frac{1}{x}\FnM{en440}.\]\FnT{en440}{And in general, when \(x=-\frac{1}{x'}\), we shall have
\[x=((\theta)^{\infty}),\]
where \(\theta\) is a symmetrical type, which is Galois's theorem (\emph{Journal de Liouville}, vol. xi, p. 385). \NPar Similarly, if \(x=((\theta 0)^{\infty})\) (\(\theta\) being symmetrical), and thus \(\underline{\theta}=\theta\), we shall have
\[-x'=((00\theta 0)^{\infty})=((\theta 0)^{\infty})=x,\]
so that \(((\theta 0)^{\infty})\) is the general form of the continued fraction that expresses the square root of any rational quantity.}

Notice that the types \(t\tau^{\infty}\), \(t0\bar{\underline{\tau}}^{\infty}\) are mutually inverse, for \((t00\bar{\bar{\underline{\underline{\tau}}}}^{\infty})=(t\tau^{\infty})\).

We have already made use, in our lectures given at King's College London in 1859 on finding the number of integer solutions of a system of numerical equations\Fn{Unpublished to this day, but due to appear shortly in the \emph{American Journal of Mathematics}. It was in our investigations on this subject that we came upon and discussed the geometrical theory of arrangements of points in a plane and in space, which our eminent colleague M. Halphen has since rediscovered independently and named the \emph{theory of aspects}. It was when we made the problem of finding the number of integer solutions of a system of \(3\) equations depend on an aggregate of like problems for systems of \(2\) equations that this theory necessarily came into view for points in a plane. Similarly, in making the problem for a system of \(4\) depend on that for systems of \(3\) equations, we are led to a similar theory for space. Of course, the eye, taken as a single point in the theory for the plane, becomes linear in space, or, what comes to the same thing, a system of two points.}, and to great advantage, of this idea of a series of omni-positive, omni-negative, or homonymous quantities, and of the conception of zero as belonging to both the positive and the negative categories at once.

In a Note to follow, we mean to make known the remarkable connection\Fn{To establish it, we once again use our theorem on the immutability of the ratios of \([{}^{\backprime}T']:[T']-[{}^{\backprime}T]:[T]\) when \(T=t\tau(0\tau)^i\bar{\underline{t}}\) for every positive integral value of \(i\).} between the roots of the equation
\[ax^2+2bx+c=0\]
and the continued fraction expansions of the ordinary fractions \(\frac{p\pm bq}{aq}\), where \(p\), \(q\) are the Pell numbers belonging to the determinant \(b^2-ac\). And, if we are not mistaken, we hope to found on this a rule for extracting the two roots of the equation simultaneously by means of these two expansions.

\UnitStart{65}{PAPER 65}{65. On the Value of a Finite and Purely Periodic Continued Fraction}
\NFolio{S4}{647}\PaperTitle{On the Value of a Finite and Purely Periodic Continued Fraction}
\SourceLine{\emph{Comptes Rendus}, \textsc{cviii}. (1889), pp. 1195--1198.}
We know that the value of the infinite purely periodic fraction \((t^{\infty})\), where \(t\) is a type (that is, a succession) of arbitrary elements, is the positive root of the equation
\[[{}^{\backprime}t]x^2-([t]-[{}^{\backprime}t'])x-[t']=0. \tag{1}\]

This naturally leads to the question of finding the value of the analogous continued fraction, periodic but finite, \((t^n)\).

With the help of the formula we gave in a previous Note for expressing a cumulant whose type is composed of \(i\) partial types as a sum of \(2^{i-1}\) products of the \(i\) partial cumulants and their single and double derivatives, we can solve this question without any difficulty.

We have
\[(t^n)=\frac{[t^n]}{[{}^{\backprime}t^n]}=\frac{[t^n]}{[{}^{\backprime}tt^{n-1}]}.\]
Let
\[[t^n]=u_n,\quad [{}^{\backprime}tt^{n-1}]=[{}^{\backprime}t]v_n.\]
We find that \(v_n\) will be an integral function, and by means of the formula just cited we establish between \(u_n\) and \(v_n\) the difference equations
\[u_n-au_{n-1}-Bu_{n-2}=cBv_{n-2},\quad v_{n-1}-cv_{n-2}=u_{n-2},\]
where
\[a=[t],\quad B=[{}^{\backprime}t][t'],\quad c=[{}^{\backprime}t'].\]
Hence
\[\begin{gathered} Bv_{n-1}=u_n-au_{n-1}, \\ av_n+(B-ac)v_{n-1}=u_n=v_{n+1}-cv_n, \\ v_{n+1}-(a+c)v_n+(-)^{\mu-1}v_{n-1}=0 \end{gathered}\]
[for \(B-ac=(-)^{\mu-1}\), with \(\mu\) the number of elements in \(t\)].

Consequently, by a familiar principle, \(v_n\) and \(u_n\) will be the coefficients of \(k^n\) in the expansion of a fraction of the form
\[\frac{A+Bk}{1-(a+c)k-\epsilon k^2},\]
\NFolio{S4}{648}where \(\epsilon=(-)^{\mu}\), with \(A\) and \(B\) suitably determined for the two cases.

Now
\[\begin{aligned} u_0&=1,\quad u_1=a, \\ v_0&=0,\quad v_1=1. \end{aligned}\]
So \(u_n\) is the coefficient of \(k^n\) in \(\frac{1-ck}{1-(a+c)k-\epsilon k^2}\), and \(v_n\) the coefficient of \(k^n\) in \(\frac{k}{1-(a+c)k-\epsilon k^2}\); so that if we write
\[\Phi_n(x)=x^n+(n-1)\epsilon x^{n-2}+\frac{(n-2)(n-3)}{2}\epsilon^2x^{n-4}+\ldots,\]
stopping at the first term that becomes zero, we shall have
\[v_n=\Phi_{n-1}(a+c)\]
and
\[u_n=\Phi_n(a+c)-c\Phi_{n-1}(a+c).\]

Thus we see that
\[(t^n)=\frac{(\Phi_n-[{}^{\backprime}t']\Phi_{n-1})(a+c)}{[{}^{\backprime}t]\Phi_{n-1}(a+c)}.\]

We can also express \(u_n\) and \(v_n\) by means of the roots of the equation
\[m^2-([t]+[{}^{\backprime}t'])m-\epsilon=0,\]
whose determinant \(\frac{1}{4}([t]+[{}^{\backprime}t'])^2+\epsilon\), we shall notice, is the same as that of equation (1), since
\[\frac{1}{4}([t]-[{}^{\backprime}t'])^2+[{}^{\backprime}t][t']=\frac{1}{4}([t]+[{}^{\backprime}t'])^2+\epsilon.\]
For if we suppose that \(\rho\) and \(\sigma\) are the two roots, we shall have
\[\frac{u_n}{v_n}=\frac{A\rho^n-B\sigma^n}{\rho^n-\sigma^n},\]
where \(A\), \(B\) are known quantities; and, on supposing \(\rho^2=>\sigma^2\), we shall have \(\frac{u_{\infty}}{v_{\infty}}=A\) and \((t^{\infty})=\frac{A}{[{}^{\backprime}t]}\), a value that is easily identified with the positive root of the equation
\[[{}^{\backprime}t]x^2-([t]-[{}^{\backprime}t'])x-[t']=0.\]

If we suppose that the elements of \(t\) are \(m\) in number and all equal to unity, we shall have
\[[{}^{\backprime}t]=[1^{m-1}],\quad [{}^{\backprime}t^n]=[1^{mn-1}],\]
and we get the perhaps new formula
\[\frac{\Phi_{mn-1}(1)}{\Phi_{m-1}(1)}=\Phi_{n-1}(\Psi_m),\]
where \(\Psi_m=\Phi_m(1)+\Phi_{m-2}(1)\).

\NFolio{S4}{649}If we suppose \(m\) odd, \(\epsilon\) will be positive, and \(\Psi_m\) will take the form
\[1 + m + m\frac{m-3}{2} + m\frac{(m-4)(m-5)}{2.3} + \ldots,\]
stopping at the first term that becomes zero.

This formula gives rise to an interesting corollary. Suppose the sum of two terms with just one term between them in the \emph{phyllotactic} series 1, 2, 3, 5, 8, 13, 21, \ldots is a prime number \(p\). Let \(m\), \(m-2\) be the orders of these two terms. Then I say that the quotient of the number of order \(mi-1\) by that of order \(m-1\) (always an integer) will be congruent, modulo \(p\), to unity if \(i\) is odd and to zero if \(i\) is even. Moreover, in the latter case, when \(i=2j\), the quotient of this quotient by \(p\) will be congruent to \((-)^j(j+1)\) modulo the same \(p\).

No doubt other analogous theorems, though apparently less simple, could be drawn from the equation
\[[t^n] = \Phi_n([t]+[{}^{\backprime}t']) - [{}^{\backprime}t']\Phi_{n-1}([t]+[{}^{\backprime}t']).\]

We had no right to expect (\emph{a priori}) that the quotient \([{}^{\backprime}t^n]\div[{}^{\backprime}t]\), instead of being a rational integral function of four quantities \([t]\), \([{}^{\backprime}t]\), \([t']\), \([{}^{\backprime}t']\), or (what comes to the same thing) a rational fractional function of \([t]\), \([{}^{\backprime}t]\), \([t']\), would in fact be a rational integral function of a single quantity, namely \([t]+[{}^{\backprime}t']\); that is, it is an affected or parametric \emph{phyllotactic} number, a name we may suitably give to the value of \([x^n]\), where \(x\) is monomial and integral, with \([1^n]\) then taking the name of a \emph{simple} or \emph{unitary} phyllotactic number.

\UnitStart{66}{PAPER 66}{66. A New Proof that a General Quadric May be Reduced to its Canonical Form (that is, a Linear Function of Squares) by Means of a Real Orthogonal Substitution}
\NFolio{S4}{650}\PaperTitle{A New Proof that a General Quadric May be Reduced to its Canonical Form (that is, a Linear Function of Squares) by Means of a Real Orthogonal Substitution}
\SourceLine{\emph{Messenger of Mathematics}, \textsc{xix}. (1890), pp. 1--5.}
\textsc{All} the proofs that I am acquainted with (and their name is legion) of the possibility of depriving a quadric, in three or more variables, of its mixed terms by a real orthogonal transformation are made to depend on the theorem that the “\emph{latent roots}” of any symmetrical matrix are all real.

By the latent roots is understood the roots of the determinant expressed by tacking on a variable \(-\lambda\) to each term in the diagonal of symmetry to such matrix.

I shall show that the same conclusion may be established \emph{à priori} by purely algebraical ratiocination and without constructing any equation, by the method of cumulative variation. The proof I employ is inductive: that is, if the theorem is true for two or any number of variables I prove that it will be true for one more.

To illustrate the method let us begin with two variables. Consider the form \(ax^2+2hxy+by^2\).

If in any such form \(b=a\), then by an obvious orthogonal transformation, namely, writing \(\frac{x+y}{\surd(2)}\) and \(\frac{x-y}{\surd(2)}\) for \(x\) and \(y\), the form becomes
\[a(x^2+y^2)+h(x^2-y^2),\]
or
\[(a+h)x^2+(a-h)y^2.\]

Now in general on imposing on \(x\), \(y\) any orthogonal infinitesimal substitution, so that
\[\begin{matrix} x & \text{becomes} & x+\epsilon y, \\ y & \text{„} & y-\epsilon x, \end{matrix}\] \NFolio{S4}{651}\(h\) in the new form becomes \(h+(a-b)\epsilon\), or say \(\delta h=(a-b)\epsilon\), and
\[\frac{1}{2}\delta(h^2)=(a-b)h\epsilon;\]
the variations of \(a\) and \(b\) need not be set forth.

Let an infinite succession of such transformations be instituted; then either \(a\) and \(b\) become equal and the orthogonal substitution above referred to reduces the quadric to its canonical form, in which case this one combined with the preceding infinite series of such substitutions may be compounded into a single substitution, or else by giving \(\epsilon\) the sign of \((b-a)\Sic{470}\) the variation of \(h^2\) may at each step be made negative so that \(h^2\) continually decreases, unless \(h\) vanishes. If \(h\) does not vanish it must have a minimum value, and this minimum value may be diminished, which involves a contradiction: hence, in the infinite series of substitutions supposed, either \(a\) and \(b\) become equal or \(h\) vanishes, and in either case the quadric is reduced or reducible to its canonical form.

Let us now take the case of three variables \(x\), \(y\), \(z\).

Obviously, by the preceding case, we may make the term involving \(xy\) disappear and commence with the initial form
\[ax^2+by^2+2fxz+2gyz+cz^2.\]

If \(f\) or \(g\) become zero the quadric may be canonified by virtue of the preceding case.

Again, if \(b=a\), by imposing on \(x\), \(y\) the orthogonal substitution
\[\begin{gathered} \frac{g}{\surd(f^2+g^2)}x+\frac{f}{\surd(f^2+g^2)}y \\ -\frac{f}{\surd(f^2+g^2)}x+\frac{g}{\surd(f^2+g^2)}y, \end{gathered}\]
the term involving \(xz\) will disappear and the final result is the same as if \(f\) were zero.

Let us now introduce the infinitesimal orthogonal substitution which changes
\[\begin{array}{lcrrr} x & \text{into} & x & +\epsilon y & +\eta z, \\ y & \text{„} & -\epsilon x & +y & +\theta z, \\ z & \text{„} & -\eta x & -\theta y & +z, \end{array}\]
where \(\epsilon\), \(\eta\), \(\theta\) are supposed to be of the same order of magnitude so that only first powers of them have to be considered.

Then
\[\begin{aligned} \delta f&=(a-c)\eta-g\epsilon, \\ \delta g&=(b-c)\theta+f\epsilon, \end{aligned}\]
also the coefficient of \(2xy\) becomes \((a-b)\epsilon-f\theta-g\eta\).

Now whatever \(\eta\), \(\theta\) may be, we may determine \(\epsilon\) in terms of \(\eta\), \(\theta\) so that this may be made to vanish, and the initial form of the quadric will be maintained, provided that \(b\) is not equal to \(a\).

\NFolio{S4}{652}Hence instituting an infinite series of these infinitesimal substitutions, provided we do not reach a stage where \(a\) and \(b\) become equal, we may maintain the original form keeping \(\eta\), \(\theta\) arbitrary, and shall have
\[\frac{1}{2}\delta(f^2+g^2)=(a-c)f\eta+(b-c)g\theta.\]

Suppose \(a\) and \(b\) to be unequal; therefore \((a-c)\), \((b-c)\) do not vanish simultaneously, and consequently we may make \(\delta(f^2+g^2)\) negative unless at least one of the two quantities \(f\), \(g\) vanishes.

If neither of them vanishes \(f^2+g^2\) may be made continually to decrease and will have a minimum other than zero, which involves a contradiction.

Hence the infinite series of infinitesimal orthogonal substitutions may be so conducted that either \(a-b\) or one at least of the letters \(f\), \(g\) shall become zero; and then two additional orthogonal substitutions at most will serve to reduce the Quadric immediately to its canonical form.

I shall go one step further to the case of four variables \(x\), \(y\), \(z\), \(t\) and then the course of the induction will become manifest. We may, by virtue of what has been shown, take as our quadric
\[ax^2+by^2+cz^2+2fxt+2gyt+2hzt+dt^2.\]

Here, if any one of the mixed terms disappears, the quadric is immediately reducible by the preceding case, and if any two of the grouped pure coefficients \(a\), \(b\), \(c\) become equal (as for instance \(a\), \(b\)), then by an orthogonal transformation one of the mixed terms (\(f\) or \(g\) in the case supposed) may be got rid of; so that this supposition merges in the preceding one.

Impose on \(x\), \(y\), \(z\), \(t\) an infinitesimal orthogonal substitution, writing
\[\begin{array}{rrrrcl} x & +\epsilon y & +\theta z & +\lambda t & \text{for} & x, \\ -\epsilon x & +y & +\eta z & +\mu t & \text{„} & y, \\ -\theta x & -\eta y & +z & +\nu t & \text{„} & z, \\ -\lambda x & -\mu y & -\nu z & +t & \text{„} & t. \end{array}\]

Then
\[\begin{aligned} \delta f&=(a-d)\lambda-g\epsilon-h\theta, \\ \delta g&=(b-d)\mu+f\epsilon-h\eta, \\ \delta h&=(c-d)\nu+f\theta+g\eta. \end{aligned}\]

Also the coefficients of \(2xy\), \(2xz\), \(2yz\) respectively become
\[\begin{aligned} &(a-b)\epsilon-f\mu-g\lambda, \\ &(a-c)\theta-f\nu-h\lambda, \\ &(b-c)\eta-g\nu-h\mu. \end{aligned}\]

Suppose that no two of the grouped pure coefficients \(a\), \(b\), \(c\) are equal; then \(\epsilon\), \(\theta\), \(\eta\) can be, and are to be, expressed in terms of \(\lambda\), \(\mu\), \(\nu\) so as to make these three expressions vanish; that being done the initial form of the Quadric is maintained throughout the series of substitutions and we may write
\[f\delta f+g\delta g+h\delta h=(a-d)f\lambda+(b-d)g\mu+(c-d)h\nu.\]

\NFolio{S4}{653}Of the three quantities \(\lambda\), \(\mu\), \(\nu\) it is sufficient for the purpose of the argument to retain any two as \(\lambda\), \(\mu\) and to suppose \(\nu=0\).

Then, since we suppose that \(a\) and \(b\) are not equal,
\[(a-d)f\lambda+(b-d)g\mu\]
(where \(\lambda\), \(\mu\) are arbitrary) can always be made negative unless\Sic{471} \(f\), \(g\) are none of them zero; so that if \(a\) and \(b\) never become equal \emph{nor} \(f\) or \(g\) vanish \(f^2+g^2+h^2\) cannot have any minimum value other than zero, which involves a contradiction; hence in the course of the series of infinitesimal transformations either \(a\) and \(b\) must become equal, or \(f\) or \(g\) or both of them vanish. If \(f\) and \(g\) vanish simultaneously or even if one only of them vanish, then \emph{one} succeeding substitution, and if \(a\) and \(b\) become equal \emph{two} succeeding substitutions, will effect the reduction to the canonical form. This proves the theorem for four variables.

The method is obviously extendible to any number of variables; in the case just considered it is seen that in the infinitesimal orthogonal matrix of substitution for the \emph{exceptional} line or column (that which relates to the \emph{excepted} variable the \(t\)) it is not necessary to employ more than two arbitrary infinitesimals and a like remark applies to the general case, so that if there are \(n\) variables, whilst \(\frac{1}{2}(n^2-n)\) is the number of infinitesimals that would appear in the complete matrix, \(\frac{1}{2}(n^2-3n+6)\), that is \(\frac{1}{2}\{(n-1)(n-2)\}+2\), are sufficient for the purpose of the demonstration.

Thus then without recourse to any theorem of Equations it is proved that any Quadric may be reduced by a real orthogonal substitution to its canonical form\Fn{I have applied the same method to prove that by two real independent orthogonal substitutions operated on \[x_1, x_2, \ldots x_n; y_1, y_2, \ldots y_n\] the general lineo-linear Quantic in the \(x\)'s and \(y\)'s (with real coefficients) may be reduced to the canonical form \(\Sigma x_iy_i\), and have sent for insertion in the \emph{Comptes Rendus} of the Institute a Note in which I give the rule for effecting this reduction.\NPar It may be sufficient here to mention that if \(U\) is the given lineo-linear Quantic, its \(n\) canonical multipliers are the square roots of the \(n\) canonical multipliers of the Quadric \(\Sigma\left(\frac{dU}{dy}\right)^2\), or if we please of \(\Sigma\left(\frac{dU}{dx}\right)^2\), which it may easily be shown \emph{à posteriori} are necessarily omni-positive; and I need hardly add that although these two Quadrics are different, their canonical multipliers are the same.}.

\UnitStart{67}{PAPER 67}{67. On the Reduction of a Bilinear Quantic of the nth Order to the Form of a Sum of n Products by a Double Orthogonal Substitution}
\NFolio{S4}{654}\PaperTitle{On the Reduction of a Bilinear Quantic of the \(n\)th Order to the Form of a Sum of \(n\) Products by a Double Orthogonal Substitution}
\SourceLine{\emph{Messenger of Mathematics}, \textsc{xix}. (1890), pp. 42--46.}
\textsc{A homogeneous} lineo-linear function in two sets of variables
\[x, y, \ldots z;\quad u, v, \ldots w\]
will contain \(n^2\) terms: two independent orthogonal substitutions performed on the two sets will introduce twice \(\frac{1}{2}n(n-1)\) disposable constants, and by a suitable choice of these, \(n^2-n\) terms of the transformed function may be made to vanish so as to leave a sum of products of the new \(x\), \(y\), \(\ldots\) \(z\) paired with the new \(u\), \(v\), \(\ldots\) \(w\): it will of course be found in general impossible to obliterate \emph{any} arbitrarily chosen \((n^2-n)\) terms in the transformed function; since if in the \(n\) remaining products one letter of one set were combined with more than one of the other set, this would (by means of a further superimposed orthogonal substitution) be equivalent to taking away more than \((n^2-n)\) terms by means of only \((n^2-n)\) disposable constants. It is very easy to effect the transformation indicated by a method very analogous to that of reducing a quadric in \(n\) variables by an orthogonal substitution to its canonical form, and to show \emph{à posteriori} that the substitutions are always real in this case as in the other, when the original coefficients are real; but it will, I think (although not necessary), be found interesting and instructive to prove \emph{à priori} the latter assertion by a similar method to that applied to Quadrics in the last number of the \emph{Messenger}. I will begin then with this proof, reserving the complete solution of the problem to the end of the article. The leading idea in this as in the preceding article is to regard a finite orthogonal substitution as the product of an infinite number of infinitesimal ones.

For
\[axu+\alpha xv+\beta yu+byv.\]

Let \(x\), \(y\); \(u\), \(v\) become \(x+\epsilon y\), \(-\epsilon x+y\); \(u+\lambda v\), \(-\lambda u+v\) respectively, then
\[\begin{gathered} \delta\alpha=a\lambda-b\epsilon,\quad \delta\beta=a\epsilon-b\lambda, \\ \alpha\delta\alpha+\beta\delta\beta=(a\alpha-b\beta)\lambda+(a\beta-b\alpha)\epsilon. \end{gathered}\]

\NFolio{S4}{655}Hence \(\alpha^2+\beta^2\) may be made to decrease unless \(a=0\), \(b=0\), or \(\alpha=0\), \(\beta=0\), or \(\frac{a}{b}=\frac{\alpha}{\beta}=\pm 1\), in which case since
\[\begin{gathered} (a+\alpha)(x+y)(u+v)+(a-\alpha)(x-y)(u-v)=2a(xu+yv)+2\alpha(xv+yu), \\ (a-\alpha)(x+y)(u-v)+(a+\alpha)(x-y)(u+v)=2a(xu-yv)+2\alpha(xv-yu), \end{gathered}\]
the form is immediately canonizable.

Hence in the infinite succession of infinitesimal orthogonal substitutions (equivalent to a single one) either \(a\) and \(b\) or \(\alpha\) and \(\beta\) must vanish simultaneously, on which supposition the form is canonical or else it is reducible to the canonical form by a second finite orthogonal substitution.

Let us now proceed to the case of a \emph{ternary} bilinear form in \(x\), \(y\), \(z\); \(u\), \(v\), \(w\).

I suppose by the previous case the form to be deprived of two terms, and that we have to deal with the form
\[axu+byv+fxw+guz+hyw+kvz+czw.\]

\emph{Lemma.} If \(f=0\), \(g=0\), or \(h=0\), \(k=0\) the above form is reducible by the previous case. Also if \(a^2=b^2\) and \(f=0\), \(h=0\), or \(g=0\), \(k=0\), or \(a^2=b^2\) and \(\left(\frac{f}{h}\right)^2=\left(\frac{g}{k}\right)^2\) the form is reducible to the previous case by a single additional finite orthogonal transformation.

For the sake of brevity I leave the proof to my readers.

Introducing now two infinitesimal orthogonal substitutions with parameters \(\epsilon\), \(\eta\), \(\theta\); \(\lambda\), \(\mu\), \(\nu\)\Fn{The positive values of the parameters in each system are supposed to belong to the upper, and the negative values to the lower half of each orthogonal matrix.}, we obtain the variations
\[\begin{aligned} \delta f&=a\mu-h\epsilon-c\eta,\quad \delta h=b\nu+f\epsilon-c\theta, \\ \delta g&=a\eta-k\lambda-c\mu,\quad \delta k=b\theta+g\lambda-c\nu, \end{aligned}\]
also in order to keep the coefficients of \(xv\), \(yu\) at \emph{null}, we must have
\[\begin{gathered} a\lambda-b\epsilon-f\nu-k\eta=0, \\ -b\lambda+a\epsilon-g\theta-h\mu=0. \end{gathered}\]

From the previous equations we obtain
\[f\delta f+g\delta g+h\delta h+k\delta k=(af-cg)\mu+(bh-ck)\nu+(ag-cf)\eta+(bk-ch)\theta.\]

(1) Suppose \(a^2-b^2\) \emph{not} zero; then \(\mu\), \(\nu\), \(\eta\), \(\theta\) will be independent and their coefficients cannot all become zero unless \(f^2=g^2\) and \(h^2=k^2\), or else \(f=0\) and \(g=0\), or \(h=0\) and \(k=0\), on either of which suppositions the form becomes canonizable by virtue of the Lemma.

(2) Let \(a^2=b^2\). Then we must have
\[f\nu+k\eta\pm(g\theta+h\mu)=0,\]
which I shall satisfy by making \(f\nu\pm g\theta=0\), \(k\eta\pm h\mu=0\).

\NFolio{S4}{656}Hence
\[\Sigma f\delta f=\{(af-cg)k\mp(ag-cf)h\}\rho+\{(ah-ck)g\mp(ak-ch)f\}\tau,\]
\(\rho\), \(\tau\) being two arbitrary infinitesimals.

Therefore \(\Sigma f\delta f\) may be made negative unless the multipliers of \(\rho\) and \(\tau\) are both zero, in which case by addition or subtraction we obtain \(fk=gh\); consequently two out of the four variables \(f\), \(g\), \(h\), \(k\) are zero, or else \(\frac{f}{h}=\frac{g}{k}\), and on either of these suppositions the transformed function may be canonized by virtue of what has been proved in the case of two biliteral sets, or may by a finite orthogonal substitution be brought to a form so canonizable.

Hence it is clear that either \(f\), \(g\), \(h\), \(k\) may all be made to vanish, or else we must pass through a form known to be canonizable. This is the proof for a bilinear function of triliteral sets, which may be easily extended to a bilinear function of \(n\)-literal sets.

I will now give the method for effecting the reduction which is thus proved to be always capable of being effected by real substitutions.

Let \(\Sigma a_{r,s}x_ry_s\) be the given bilinear function \(B\).

Then \(\Sigma\left(\frac{dB}{dy_s}\right)^2\), which is an orthogonal invariant of \(B\) quâ the \(y\)'s, is a Quadratic function of the \(x\)'s, which will have an orthogonal substitute quâ the \(x\)'s of the form \(\Sigma[\lambda_rx_r^2]\).

If then \(B\) is reducible by a double orthogonal substitution to the form \(\Sigma[\theta_rx_ry_s\Sic{472}]\), we must have \(\Sigma[\theta_rx_r]^2\) orthogonally equivalent to \(\Sigma[\lambda_rx_r^2]\), and this can only be the case when the \(\theta\)'s are respectively (in any order) the squares\Sic{473} of the \(\lambda\)'s.

The \(\theta\)'s I call the Canonical Multipliers to \(B\).

This gives rise to the following rule:

Form the Matrix \([m]\).
\[\begin{matrix} a_{1,1}, & a_{2,1}, & \ldots & a_{n,1}, \\ a_{1,2}, & a_{2,2}, & \ldots & a_{n,2}, \\ \hdotsfor{4}, \\ a_{1,n}, & a_{2,n}, & \ldots & a_{n,n}. \end{matrix}\]

From this derive a Matrix \([M]\), a \emph{false} square of \([m]\), obtained by multiplying each line in it by \emph{all} the lines (according to Cauchy's rule, in fact, for the multiplication of \emph{Determinants}). Then the latent roots of \([M]\) are the squares of the Canonical Multipliers to \(B\).

But if instead of \(\Sigma\left(\frac{dB}{dy_s}\right)^2\) we take \(\Sigma\left(\frac{dB}{dx_r}\right)^2\) and deal with it in like manner, we shall obtain a matrix \([n]\), such that \([m]\) and \([n]\) are transverse \NFolio{S4}{657}to each other, the lines and columns of the one being the columns and lines of the other: the Cauchian Square of \([n]\) will give rise to a matrix \([N]\) different from \([M]\) but having the same latent roots: in fact the coefficients of the equation to the latent roots alike of \([m]\) and of \([n]\)\Sic{474} with the signs in the alternate places changed will be unity, the sum of the squares of all the terms in \([m]\) or \([n]\), the sum of the squares of the minors of the 2nd, 3rd, \(\ldots\) orders in \([m]\) or \([n]\); and finally the last coefficient will be the square of the determinant to \([m]\) or \([n]\): so that we shall obtain as we ought the same set of canonical multipliers whichever matrix \([M]\) or \([N]\) we employ; but in order to obtain the substitutions which must be impressed on the \(x\) set and the \(y\) set to arrive at the Canonical form in which only \(n\) products appear we shall want both \([M]\) and \([N]\). Let me, however, pause for a moment to call attention to the interesting fact that the sum of the squares of the coefficients in \(B\) by virtue of being a coefficient of the latent function to \([M]\) or \([N]\) is necessarily a bi-orthogonal invariant to \(B\); so, too, all the other coefficients in this function are such invariants: and among them the last, which is the square of the determinant to \([m]\) or \([n]\). Thus then this determinant (which may be termed the discriminant) is an invariant alike for the two theories; namely the better known one in which the \(x\) set and the \(y\) set are subjected to the same general substitution, and the one here considered where these sets are subjected to two independent orthogonal substitutions.

In either theory the vanishing of the discriminant is the signal of the Canonical form becoming short of one term.

It is also proper to notice that the latent roots of \([M]\) or \([N]\), which by virtue of \([M]\) and \([N]\) being symmetrical matrices are necessarily real, are for these particular forms of \([M]\) and \([N]\) \emph{positive} as well as real since the coefficients with the alternate signs changed are all positive, being the sums of squares of real numbers.

To complete the solution it remains to find the two canonizing orthogonal matrices, but these are known by the ordinary theory for quadrics: thus the \(x\) substitution will be that which canonizes \([M]\) and the \(y\) substitution that which canonizes \([N]\).

Conversely, if \([M]\) and \([N]\) are supposed given, we shall know the linear functions of the \(x\)'s which substituted for \(x_1\), \(x_2\), \(\ldots\) \(x_n\) and the linear function\Sic{475} of the \(y\)'s which substituted for \(y_1\), \(y_2\), \(\ldots\) \(y_n\), such that \(\Sigma\lambda_1^{\frac{1}{2}}x_1y_1\) shall be identical with \(B\), the \(\lambda\)'s being the latent roots common to \([M]\) and \([N]\). There will be \(2^n\) systems of values represented by \(\lambda_1^{\frac{1}{2}}\), \(\lambda_2^{\frac{1}{2}}\), \(\ldots\) \(\lambda_n^{\frac{1}{2}}\): thus then \(2^n\) matrices transverse to one another can be found such that their \emph{false} squares shall be respectively identical with any two given symmetrical matrices having the same latent roots, and we are thus enabled indirectly, through the theory of bi-orthogonal canonization, to obtain the solution of \NFolio{S4}{658}a problem which intrinsically has or seems to have nothing to do with orthogonal or other transformation.

It is worthy of observation that this problem of finding the so-to-say \emph{false} square root common to two given symmetrical matrices having the same latent equation, admits of precisely the same number (\(2^n\)) solutions as the problem of finding the true square root of one general matrix. For if \([M]\) be any given matrix of order \(n\) and \([1]\) represents the unit matrix of that order, namely the matrix all of whose terms are zeros except those in the principal diagonal which are units, we know by virtue of a general theorem that calling \(\lambda_1\), \(\lambda_2\), \(\ldots\) \(\lambda_n\) its \(n\) latent roots, each true square root of \([M]\) is represented by
\[\Sigma\lambda_1^{\frac{1}{2}}\frac{([M]-\lambda_2[1])([M]-\lambda_3[1])\ldots([M]-\lambda_n[1])}{(\lambda_1-\lambda_2)(\lambda_1-\lambda_3)\ldots(\lambda_1-\lambda_n)}.\]

\UnitStart{68}{PAPER 68}{68. On an Arithmetical Theorem in Periodic Continued Fractions}
\NFolio{S4}{659}\PaperTitle{On an Arithmetical Theorem in Periodic Continued Fractions}
\SourceLine{\emph{Messenger of Mathematics}, \textsc{xix}. (1890), pp. 63--67.}
\textsc{The} well-known form of continued fraction for the square root of \(N\), an integer, is
\[(a; b, c, d, \ldots, d, c, b, 2a; b, c, d, \ldots, d, c, b, 2a;\text{ indefinitely continued})\]
which, if we denote the type \(a\), \(b\), \(c\), \(d\), \(\ldots\), \(d\), \(c\), \(b\), \(a\) by \(t\), may be written under the more convenient form
\[(t, 0, t, 0, t, 0, \ldots\text{ \emph{ad inf.}}).\]

If now we use \([t]\) to signify the cumulant of which \(t\) is the type, and \([{}^{\backprime}t]\), \([t']\), \([{}^{\backprime}t']\) respectively, the cumulants of the types got by cutting off \(a\) from either end and from both ends of \(t\), it is easily shown that \emph{whatever} numbers \(a\), \(b\), \(c\), \(\ldots\) represent, the value of the continued fraction \(\{(t, 0)^{\infty}\}\) is \(\surd\frac{[t]}{[{}^{\backprime}t']}\), so that if \(\{(t, 0)^{\infty}\}\) represents the square root of an integer, \([t]\) must be divisible by \([{}^{\backprime}t']\).

At first sight one would imagine that it would be a difficult matter to give a rule for determining whether such condition is fulfilled or not by any assigned value of the symmetrical type \(t\), but Mr C. E. Bickmore, of New College, Oxford, has noticed that the case is quite otherwise, for that if we put \(t\) under the form \(a\), \(\tau\), \(a\), then, in order that \(\{(a,\penalty300  \tau,\penalty300  a,\penalty300  0)^{\infty}\}\) may satisfy the requirement of being the square root of an integer, the sufficient and necessary condition is the equivalence
\[2a\equiv(-)^{\mu}[\tau'][{}^{\backprime}\tau']\text{ (mod. }[\tau]),\]
where \(\mu\) is the number of elements in \(\tau\).

Consequently \(\tau\) may be taken quite arbitrarily, and then an infinite number of values be assigned to \(a\), except in the case where \([\tau]\) is even, and at the same time \([\tau']\) and \([{}^{\backprime}\tau']\) are each of them odd.

\NFolio{S4}{660}The proof in my notation is as follows:

Since \(t=a\), \(\tau\), \(a\), we have \({}^{\backprime}t'=\tau\), and consequently \(\frac{[t]}{[{}^{\backprime}t']}\) will be an integer if
\[[a, \tau, a]\equiv 0\text{ (mod. }[\tau]).\]

Expanding and remembering that \([{}^{\backprime}\tau]=[\tau']\) (the type \(\tau\) being symmetrical), we obtain
\[a^2[\tau]+2a[\tau']+[{}^{\backprime}\tau']\equiv 0\text{ (mod. }[\tau]).\]
Hence
\[2a[\tau']+[{}^{\backprime}\tau']\equiv 0\text{ (mod. }[\tau]), \tag{1}\]
and
\[2a[\tau']^2+[\tau'][{}^{\backprime}\tau']\equiv 0\text{ (mod. }[\tau]). \tag{2}\]

But
\[[\tau']^2-[\tau][{}^{\backprime}\tau']=(-1)^{\mu+1},\]
so that
\[[\tau']^2\equiv(-1)^{\mu+1}\text{ (mod. }[\tau]),\]
and therefore (2) becomes
\[2a\equiv(-)^{\mu}[\tau'][{}^{\backprime}\tau']\text{ (mod. }[\tau]), \tag{3}\]
which is thus shown to be a necessary condition.

It is also a sufficient condition, for multiplying (3) by \([\tau']\) we have
\[2a[\tau']\equiv(-)^{\mu}[\tau']^2[{}^{\backprime}\tau']\text{ (mod. }[\tau]),\]
or, since
\[[\tau']^2\equiv(-)^{\mu+1}\text{ (mod. }[\tau]),\]
\[2a[\tau']\equiv-[{}^{\backprime}\tau']\text{ (mod. }[\tau]),\]
which is the same as (1).

Suppose now that \({}^{\backprime}\tau'\) is given and that we wish to ascertain if \(a\) can be found of such a value that the congruence (3) shall be soluble. This will obviously be the case if \([\tau]\) is odd. It will also be the case if \([\tau]\) is even, provided \([{}^{\backprime}\tau']\) is also even, and only in that case; for, when \([\tau]\) is even, then by virtue of the equation
\[[{}^{\backprime}\tau'][\tau]-[\tau']^2=\pm 1,\]
\([\tau']\) must be odd.

We have, therefore, to find under what circumstances \([{}^{\backprime}\tau']\) will be odd and \([\tau]\) even; in all other cases but these the congruence (3) will be soluble, and then the most general value of \(a\) will be any term in an arithmetical series of which the common difference is \([\tau]\), unless \([\tau]\) and \([{}^{\backprime}\tau']\) are both of them even, in which case the common difference will be \(\frac{1}{2}[\tau]\).

I proceed now to give a rule for determining the possible and impossible cases of the solution of (3), to explain the grounds of which the following statement will suffice.

(1) The value of a cumulant is not affected by striking out any even number of consecutive zeros from its type.

(2) The \emph{parity} (that is the character \emph{quâ} the modulus \(2\)) of any cumulant will not be affected if we strike out three consecutive odd terms, whether \NFolio{S4}{661}they occur in the middle or at either extremity. For if \(t\), \(\tau\) be any two types, the cumulant
\[\begin{aligned}{} [t, 1, 1, 1, \tau]&=3[t][\tau]+2[t'][\tau]+2[t][{}^{\backprime}\tau]+[t'][{}^{\backprime}\tau] \\ &\equiv[t][\tau]+[t'][{}^{\backprime}\tau]\text{ (mod. }2), \end{aligned}\]
that is
\[\equiv[t, \tau]\text{ (mod. }2).\]

Also
\[[1, 1, 1, t]=[t, 1, 1, 1]=3[t]+2[{}^{\backprime}t]\equiv[t]\text{ (mod. }2).\]

(3) The value of any cumulant in the type of which \(1\), \(0\), \(1\) occurs anywhere is the same as if \(2\) is substituted for \(1\), \(0\), \(1\); and therefore its parity is not affected if the units on each side of the \(0\) are omitted.

In what precedes in Nos. (1), (2), (3) the result, to modulus \(2\), is obviously unaffected if for \(0\) we write any even and for \(1\) any odd number.

In order then to determine the parity of \([{}^{\backprime}\tau']\) and of \([\tau]\) we may proceed as follows:

Let \(\tau\) be any assigned symmetrical type, \({}^{\backprime}\tau'\) will then represent the type divested of its two equal terminals.

\emph{Rules}---(1) for each even number in \({}^{\backprime}\tau'\) write \(0\), and for each odd number, \(1\);

(2) elide any even number of consecutive \emph{zeros}, and any number divisible by \(3\) of consecutive \emph{units};

(3) elide any pair of units lying on each side of a zero;

(4) repeat these processes as often as possible; then, I say, eventually we must arrive at one or other of the six following irreducible types, namely
\[(\quad); 0; 1; 1, 1; 0, 1, 0; 0, 1, 1, 0\FnM{en441},\]\FnT{en441}{Except for the symmetrical form of \(\tau\) there would be two additional (virtually undistinguishable) reduced forms \(0\), \(1\) and \(1\), \(0\).}
where \((\quad)\) means absolute vacuity; accordingly \({}^{\backprime}\tau'\) may be said to be affected with one or the other of these six \emph{characters}.

If now the reduced form of \({}^{\backprime}\tau'\) is \(0\); \(1\), \(1\); \(0\), \(1\), \(0\), \([{}^{\backprime}\tau']\) is even, and the congruence (3) will be soluble. In the other three cases \([{}^{\backprime}\tau']\) is odd, but \([\tau]\) will also be odd unless its terminal elements are odd in the case where the reduced form of \({}^{\backprime}\tau'\) is \((\quad)\), and even for the reduced forms \(1\), and \(0\), \(1\), \(1\), \(0\).

In the following exhaustive table the second column indicates the evenness or oddness of the terminals of \(\tau\) denoted by \(e\) and \(u\) respectively.

The third and fourth columns indicate the evenness or oddness (denoted as above) of \([{}^{\backprime}\tau']\) and \([\tau]\), along with the character of \({}^{\backprime}\tau'\) in the third column. In the fifth column the answer is given as to the determining congruence \NFolio{S4}{662}being soluble or insoluble, denoted by \(s\) and \(i\) respectively; and the last column shows whether the common difference of the arithmetical series of the values of either terminal, in the case of solubility, is equal to the modulus \([\tau]\) or its moiety.
\[\begin{array}{|c|c|lc|c|c|c|} \hline \text{Cases} & \text{Terminals} & {}^{\backprime}\tau' & & [\tau] & \text{Sol. or Insol.} & \text{C. D.} \\ \hline 1 & e & (\quad) & u & u & s & [\tau] \\ 2 & u & (\quad) & u & e & i & \\ 3 & e & 1 & u & e & i & \\ 4 & u & 1 & u & u & s & [\tau] \\ 5 & e & 0, 1, 1, 0 & u & e & i & \\ 6 & u & 0, 1, 1, 0 & u & u & s & [\tau] \\ 7 & e & 0 & e & e & s & \frac{1}{2}[\tau] \\ 8 & u & 0 & e & e & s & \frac{1}{2}[\tau] \\ 9 & e & 1, 1 & e & u & s & [\tau] \\ 10 & u & 1, 1 & e & u & s & [\tau] \\ 11 & e & 0, 1, 0 & e & u & s & [\tau] \\ 12 & u & 0, 1, 0 & e & u & s & [\tau] \\ \hline \end{array}\]

The following examples are given to prevent the possibility of misapprehension in the application of the Algorithm.

(\(\alpha\)) Let
\[\tau=1, 9, 1, 1, 1, 2, 1, 7, 4, 2, 2, 2, 4, 7, 1, 2, 1, 1, 1, 9, 1.\]

Then
\[\begin{array}{rcccccccccccccccccccc} {}^{\backprime}\tau' & \equiv & 1, & 1, & 1, & 1, & 0, & 1, & 1, & 0, & 0, & 0, & 0, & 0, & 1, & 1, & 0, & 1, & 1, & 1, & 1 \\ & \equiv & & & & & 0, & & 1, & & & & & 0, & 1, & & 0 & & & & \\ & \equiv & & & & & 0, & & & & & & & 0, & & & 0 & & & & \\ & \equiv & & & & & 0. & & & & & & & & & & & & & & \end{array}\]

This corresponds to case (8), which is a soluble one, and accordingly we have from Degen's Table
\[\{(15, \tau, 15, 0)^{\infty}\}=\surd(251\Sic{476}),\]
\(15\) being the first term of an arithmetical series whose common difference is \(\frac{1}{2}[\tau]\).

(\(\beta\)) Let
\[\tau=2, 3, 1, 2, 4, 1, 6, 6, 1, 4, 2, 1, 3, 2.\]

Then
\[\begin{array}{rccccccccccccc} {}^{\backprime}\tau' & \equiv & 1, & 1, & 0, & 0, & 1, & 0, & 0, & 1, & 0, & 0, & 1, & 1 \\ & \equiv & 1, & 1, & & & 1, & & & 1, & & & 1, & 1 \\ & \equiv & & & & & (\quad). & & & & & & & \end{array}\]

This corresponds to the soluble case (1), and accordingly we find from Degen's Table \(\{(10,\penalty300  \tau,\penalty300  10,\penalty300  0)^{\infty}\}=\surd(109)\); \(10\) being the first term of an arithmetical series whose common difference is \([\tau]\).

\UnitStart{69}{PAPER 69}{69. On a Funicular Solution of Buffon's “Problem of the Needle” in its Most General Form}
\NFolio{S4}{663}\PaperTitle{On a Funicular Solution of Buffon's “Problem of the Needle” in its Most General Form}
\SourceLine{\emph{Acta Mathematica}, \textsc{xiv}. (1890-1), pp. 185--205.}
\Center{“\ldots quaintly made of cords.”}
\Right{(\emph{Two Gentlemen of Verona}, Act \textsc{iii}. Sc. 1.)}
\textsc{The} founder of the theory of Local Probability appears to have been Buffon (better known as a Naturalist, but who began his career as a Mathematician). Among a few other questions of a similar kind, which he proposed in his \emph{Essai d'Arithmétique Morale}, the one which has obtained the greatest notoriety is the celebrated one which goes by the name of the \emph{Problème de l'Aiguille}, the purport of which is as follows.

On an area of indefinite extent (say a planked floor) a number of parallel straight lines are ruled at equal distances, upon which a needle, not long enough to cross more than one of the parallels at the same time, is thrown down: the probability is required of its falling in such a position as to be intersected by one of the parallels.

An easier question of the same kind, which Buffon treats before the other, is when a circle is used instead of the needle. This latter question he solves by simple geometrical considerations too obvious to need recapitulation; to obtain a solution of the former he, and after him Laplace, had recourse to a process of integration.

In a question given in the late Mr Todhunter's \emph{Integral Calculus} (1st edition, 1857, p. 268) the solution of the problem is correctly stated for an ellipse, whose major axis is less than the distance between two consecutive parallels, instead of for a circle or straight line: this important step in the development of the theory is, I am informed, currently attributed to the late Mr Leslie Ellis, of the University of Cambridge.

In the year 1860, Lamé proposed to give a course of lectures on the subject at the Sorbonne, and, apparently without knowledge of the result contained in Todhunter's treatise, reproduced the solution for the ellipse and for any equilateral polygon. In the same year M. Emile Barbier, whose lamented decease occurred in the course of the present year and who had \NFolio{S4}{664}attended Lamé's lectures, discovered and published in \emph{Liouville's Journal} for that year a universal solution for an undivided plane contour of any form whatever.

The subsequent history I am not able to trace further than to state that in Czuber's \emph{Geometrische Wahrscheinlichkeiten} (Leipzig, 1884) Barbier's solution is extended to the case of any two rigidly connected convex figures (in a plane)\Fn{See \emph{Postscriptum}, p..}. I propose to give here the finishing stroke to the theory as regards plane figures by extending it to any number of them, rigidly connected and of any forms, in the same plane. It is always to be understood, in what precedes as in what follows, that the greatest diameter of the figure, or system of figures, is less than the distance between two consecutive parallels.

Barbier's principle (see Czuber, pp. 117, 125) leads at once to the conclusion that the probability of any figure (subject to the restriction above stated) intersecting the system of parallels is to certainty as the length of a cord stretched round the figure is to the circumference of a circle touched by two adjoining parallels\Fn{The case of a straight line (the original question of the \emph{needle}) may be made to fall under this rule: for the line, as Barbier has observed, may be regarded as an indefinitely narrow ellipse or other oval.}. This circumference (with a view to simplicity of expression) we shall adopt as the unit of length in all subsequent formulae.

By the disjunctive probability of a set of figures I shall understand the probability of \emph{one or more} of them intersecting one of the parallels: by the conjunctive probability of the same, the probability of \emph{all} of them intersecting one of the parallels.

I start from Barbier's theorem that for a single figure the probability of intersection is measured by the length of a stretched string passing round it: this, it should be observed, is universally true whether the contour be curvilinear or rectilinear or mixtilinear, composed of a single line straight or curved or of any number of such---a theorem almost unexampled for its generality. The disjunctive probability for any number of figures \(A\), \(B\), \(C\), \(\ldots\), \(H\) I shall for the present denote by \(A:B:C:\ldots:H\), the conjunctive by \(A.B.C\ldots H\).

Let there be \(n+1\) figures given, let \(p_i\) be the sum of the conjunctive and \(\varpi_i\) of the disjunctive probabilities for these figures taken \(i\) and \(i\) together; so that \(\varpi_1\) and \(p_1\) are identical, and \(\varpi_{n+1}\), \(p_{n+1}\) are monomial quantities. Then by a universal theorem of \emph{logic} we have the reciprocal formulae
\[\varpi_{n+1}=\sum_{i=1}^{i=n+1}(-)^{i+1}p_i,\tag{1}\]
\[p_{n+1}=\sum_{i=1}^{i=n+1}(-)^{i+1}\varpi_i.\tag{2}\] \NFolio{S4}{665}Let us now suppose that we have obtained expressions for the disjunctive and conjunctive probabilities of any number not exceeding \(n\) figures of any kind: we may extend these to the case of \(n+1\) figures as follows.

(1) When the \(n+1\) figures are so situated that it is impossible for all of them to be cut by the same straight line, we have \(p_{n+1}=0\) so that \(\varpi_{n+1}\) can be found immediately in terms of \(p_1\), \(p_2\), \(\ldots\), \(p_n\) by using formula (1), or in terms of \(\varpi_1\), \(\varpi_2\), \(\ldots\), \(\varpi_n\) by using (2); that is \(\varpi_{n+1}\) can be found in terms of known quantities; for by hypothesis all the terms of \(p_i\) or of \(\varpi_i\) are known when \(i\) is any number not exceeding \(n\).

(2) When all the \(n+1\) figures are capable of being cut by the same straight line, let \(XY\) be some straight line which cuts them all and call the figures taken in the order in which they are cut by \(XY\)
\[A_1,\ A_2,\ A_3,\ \ldots,\ A_{n+1}\FnM{en442}.\]\FnT{en442}{It may be well to draw at once attention to the fact that different systems of straight lines do not necessarily cut the figures \(A_1\), \(A_2\), \(A_3\), \(\ldots\) in the same order; as, for example, if three circles touch, or so nearly touch one another that each blocks the channel between the other two, straight lines may be drawn whose intersections with \emph{any} one of the three shall be intermediate to their intersections with the other two.}
Let a stretched string be made to wind round these \(n+1\) contours passing alternately from one side of \(XY\) to the other, as in Fig. 1, and crossing itself in the \(n\) points \(i_1\), \(i_2\), \(\ldots\), \(i_n\) lying between \(A_1\), \(A_2\); \(A_2\), \(A_3\); \(\ldots\) \(A_n\), \(A_{n+1}\) respectively. Let us call the figures enclosed by the successive \(n+1\) \emph{loops} of the winding string
\[B_1,\ B_2,\ B_3,\ \ldots,\ B_{n+1}.\]
It is obvious that any straight line which cuts all these loops will cut all the given figures, and \emph{vice versâ}.

\FigLine{\Fig{S4_665}{Fig. 1.}}
Hence
\[A_1.A_2.A_3\ldots A_{n+1}=B_1.B_2.B_3\ldots B_{n+1}.\]
Let \(P_i\), \(\Pi_i\) represent what \(p_i\), \(\varpi_i\) become when for the figures \(A\) we substitute the loops \(B\), so that
\[\Pi_{n+1}=\sum_{i=1}^{i=n+1}(-)^{i+1}P_i,\]
\[P_{n+1}=\sum_{i=1}^{i=n+1}(-)^{i+1}\Pi_i,\]
and
\[P_{n+1}=p_{n+1}.\] \NFolio{S4}{666}\(\Pi_{n+1}\) is known by Barbier's rule, because the loops taken together form a single figure, in fact
\[\Pi_{n+1}=L,\]
where \(L\) is the length of the uncrossed string stretched round the system of figures \(B\), which is no other than that stretched round the given figures \(A\). Also, by hypothesis, \(\Pi_i\) is known for all values of \(i\) not exceeding \(n\). We therefore know \(p_{n+1}\) which is the same as \(P_{n+1}\). Hence \(\varpi_{n+1}\) is known from (1): thus then \(p_{n+1}\) and \(\varpi_{n+1}\) are both known, so that when the conjunctive and disjunctive probabilities are known in general for \(n\) figures they become known for \(n+1\) figures; but when \(n=1\), \(p_1\) and \(\varpi_1\) are equal to one another and to the length of a given stretched string. Hence, by the usual process of induction, we may conclude that the conjunctive and disjunctive probabilities for any number of figures can always be expressed as a linear function with positive and negative integer coefficients, or in a word as a Diophantine linear function, of a finite number of lengths of certain stretched strings.

\ShortRule
When there are only \emph{two} figures \(A_1\), \(A_2\) we pass a stretched string between them crossing itself in \(i\) (see Fig. 2): then using \((A_1\Crx A_2)\) to denote the length of this string, and \((A_1A_2)\) to denote the length of the uncrossed string (indicated by dots in the figure) stretched round \(A_1\), \(A_2\) we have
\[\Pi_2=(A_1\Crx A_2)-P_2\]
and
\[\varpi_2=(A_1)+(A_2)-p_2\]
(where \((A_1)\), \((A_2)\) denote the lengths of the separate bands round \(A_1\), \(A_2\) respectively).

\FigLine{\Fig{S4_666}{Fig. 2.}}
But
\[\Pi_2=(A_1A_2),\]
and consequently
\[p_2=P_2=(A_1\Crx A_2)-(A_1A_2),\]
\[\varpi_2=(A_1)+(A_2)+(A_1A_2)-(A_1\Crx A_2).\]
We will now proceed to consider in detail the application of the inductive method to the case of \emph{three} figures for which, since each of these may be replaced by a convex band passing round it, we may if we please for greater \NFolio{S4}{667}graphical simplicity substitute three convexes (that is contours which any secant must intersect in exactly two points). Many cases requiring separate discussion will arise, but one important consequence, rising to the dignity of a principle, which holds good whatever may be the number of figures, governs them all; namely that the final result for either probability is a linear homogeneous function of lengths of stretched bands drawn in various ways round the given figures and depending for their course on the forms and disposition of these figures exclusively, \emph{wholly uninfluenced} by the presence of any points external to them. Lines drawn from the pointed ends, or apices, of the loops enclosing them do it is true make their appearance in the computations but, either coalesce into portions of the bands referred to, or else, entering in pairs with opposite algebraical signs, disappear from the final result. As a consequence, if for the sake of illustration we suppose the figures to be any closed \emph{curves} without singular points, the probability, disjunctive or conjunctive, to be ascertained is a function exclusively of the complete system of lengths of double tangents that can be drawn between the curves and of the arcs into which they are severally divided by their points of contact with those tangents.

We have for all the cases of three figures
\[\varpi_3=p_1-p_2+p_3\]
where
\[p_1=(A_1)+(A_2)+(A_3)\]
and
\[p_2=(A_2\Crx A_3)-(A_2A_3)+(A_3\Crx A_1)-(A_3A_1)+(A_1\Crx A_2)-(A_1A_2).\]
Thus
\[\begin{aligned}\varpi_3-p_3={}&(A_1)+(A_2)+(A_3)+(A_2A_3)+(A_3A_1)\\&+(A_1A_2)-(A_2\Crx A_3)-(A_3\Crx A_1)-(A_1\Crx A_2).\end{aligned}\tag{3}\]
Similarly
\[\begin{aligned}\Pi_3-P_3={}&(B_1)+(B_2)+(B_3)+(B_2B_3)+(B_3B_1)\\&+(B_1B_2)-(B_2\Crx B_3)-(B_3\Crx B_1)-(B_1\Crx B_2),\end{aligned}\]
where \(B_1\), \(B_2\), \(B_3\) are the loops of the string which passes round the figures \(A_1\), \(A_2\), \(A_3\) and crosses itself at \(i\) and \(j\), as shown in Fig. 3. But \(P_3=p_3\), and \(\Pi_3\) is the length of an uncrossed band stretched round the entire system of figures \(A_1\), \(A_2\), \(A_3\) (which will be expressed in symbols by writing
\[\Pi_3=(A_1A_2A_3).)\]

\FigLine{\Fig{S4_667}{Fig. 3.}}
\NFolio{S4}{668}Hence
\[\begin{aligned}p_3={}&(A_1A_2A_3)+(B_2\Crx B_3)+(B_3\Crx B_1)\\&+(B_1\Crx B_2)-(B_1)-(B_2)-(B_3)-(B_2B_3)-(B_3B_1)-(B_1B_2).\end{aligned}\]
Moreover
\[(B_1\Crx B_2)=(B_1)+(B_2)\]
and
\[(B_2\Crx B_3)=(B_2)+(B_3),\]
because \(B_1\), \(B_2\) and \(B_2\), \(B_3\) are pairs of consecutive loops. And whenever the three given figures are capable of being cut by a straight line in the order \(A_1\), \(A_2\), \(A_3\) (that is except in the case \(p_3=0\), which is separately considered)
\[(B_3B_1)=(A_3A_1),\]
because both the crossing points, \(i\) and \(j\), of the looped string necessarily fall inside the uncrossed band round \(A_1\), \(A_3\). Thus the value of \(p_3\) is given by the equation
\[p_3=(A_1A_2A_3)-(A_1A_3)+(B_3\Crx B_1)+(B_2)-(B_2B_3)-(B_1B_2)\tag{4}\]
which, for immediate purposes, we shall find convenient to write under the form
\[p_3=(A_1A_2A_3)-(A_1A_3)+(B_2\Crx B_3)-(B_2B_3)+(B_3\Crx B_1)-(B_1B_2)-(B_3).\tag{5}\]
We shall apply the formula to the two classes which between them comprise all the cases of three figures, namely

Class A. One of the figures, which we call \(A_2\), lies either wholly or partially inside the crossed band round the other two.

Class B. Each figure lies entirely outside the crossed band round the other two.

In Class A we recognize three species, namely

Aa. The figure \(A_2\) does not cut either of the crossed strings \(ab\), \(cd\) of the band looped round \(A_1\), \(A_3\) (Fig. 4), but lies wholly in the same loop as one of them, which we call \(A_1\).

\FigLine{\Fig{S4_668}{Fig. 4.}}
\NFolio{S4}{669}Ab. The figure \(A_2\) cuts one, but not both, of the crossed strings \(ab\), \(cd\) (Fig. 5), and part of it lies in the same loop as \(A_1\).

\FigLine{\Fig{S4_669a}{Fig. 5.}}
Ac. The figure \(A_2\) cuts both the crossed strings \(ab\), \(cd\) (Figs. 6 and 7) and part of it lies in the same loop as \(A_1\).

\FigLine{\Fig{S4_669b}{Fig. 6.}}
To avoid complicating these figures (4, 5, 6, 7) the band (looped round \(A_1\), \(A_2\), \(A_3\) as shown in Fig. 3) which crosses itself at \(i\), \(j\) is not given, but the position of each crossing point is marked by a small cross. It should be observed that in Fig. 5 (species Ab) \(j\) lies outside the crossed band round \(A_1\), \(A_3\); in Fig. 4 (species Aa) \(i\) and \(j\) lie in the same loop, and in Figs. 6, 7 (species Ac) \(i\) and \(j\) lie in opposite loops of the crossed band round \(A_1\), \(A_3\).

\FigLine{\Fig{S4_669c}{Fig. 7.}}
\NFolio{S4}{670}The discussion of species Aa is very simple; for it is clear that the conjunctive probability is
\[p_3=(A_2\Crx A_3)-(A_2A_3)\]
since it is obviously impossible for a straight line to cut \(A_2\) and \(A_3\) without cutting \(A_1\). Substituting this value for \(p_3\) in formula (3) we obtain the disjunctive probability
\[\varpi_3=(A_1)+(A_2)+(A_3)+(A_1A_2)+(A_1A_3)-(A_1\Crx A_2)-(A_1\Crx A_3).\]
The remaining two species belonging to class A may be discussed simultaneously; for we have in all the cases (see Fig. 8), using \(e\), \(f\) to denote the points of contact with the figure \(A_2\) of the strings which cross at the point \(i\) (between \(A_1\) and \(A_2\)),
\[(B_2\Crx B_3)=(A_2\Crx A_3)+fi+ie-ef,\]
\[(B_2B_3)=(A_2A_3)+fi+ie-ef,\]
so that
\[(B_2\Crx B_3)-(B_2B_3)=(A_2\Crx A_3)-(A_2A_3).\]
Hence, for all the species of class A, formula (5) becomes
\[p_3=(A_1A_2A_3)-(A_1A_3)+(A_2\Crx A_3)-(A_2A_3)+(B_1\Crx B_3)-(B_1B_2)-(B_3).\]
In reducing the last three terms of this expression to a form which involves the lengths of bands round the \(A\)'s, a slight difference arises between species Ab (in which, see Fig. 5, the point \(j\) and the figure \(A_1\) are on the same side of the string \(ab\)) and species Ac (in which \(j\) and \(A_1\) are on opposite sides of the string \(ab\), see Figs. 6 and 7).

\FigLine{\Fig{S4_670}{Fig. 8.}}
Thus, for species Ac, the crossed band round \(B_1\), \(B_3\) will not encounter either of the points \(i\), \(j\), but will be identical with the crossed band (\(abcda\), Figs. 6 and 7) round \(A_1\), \(A_3\); that is
\[(B_3\Crx B_1)=(A_3\Crx A_1).\]
Moreover, a moment's reflexion will show that the uncrossed band round \(B_1\), \(B_2\) will combine with the loop \(B_3\) so as to form a single band: in fact we have
\[(B_1B_2)+(B_3)=D,\]
where \(D\) is the crossed band round \(A_1\), \(A_3\) with the loop which contains \(A_1\) distended until it also contains \(A_2\).

\NFolio{S4}{671}But in species Ab (see Fig. 9), let the points of contact with \(A_3\) of the strings which cross at \(j\) (between \(A_2\), \(A_3\)) be \(g\), \(h\); and let a string \(jk\), in contact with \(A_1\) at \(k\), be stretched from \(j\) to the figure \(A_1\): then
\[(B_1\Crx B_3)=(A_1\Crx A_3)+gj+jk+ka-ab-bg,\]
and
\[(B_1B_2)+(B_3)=D+gj+jk+ka-ab-bg,\]
where \(D\) is the band (\(abgchjlmna\)), derived from the crossed band (\(abgcdna\)) round \(A_1\), \(A_3\) by distending the loop which contains \(A_1\) until it also contains \(A_2\).

\FigLine{\Fig{S4_671a}{Fig. 9.}}
Hence
\[(B_1\Crx B_3)-(B_1B_2)-(B_3)=(A_1\Crx A_3)-D,\]
and the general formula for the conjunctive probability (for class A) becomes
\[p_3=(A_1A_2A_3)+(A_1\Crx A_3)+(A_2\Crx A_3)-(A_1A_3)-(A_2A_3)-D.\tag{6}\]
Combining this with formula (3), which belongs to all cases of three figures, we obtain
\[\varpi_3=(A_1)+(A_2)+(A_3)+(A_1A_2)+(A_1A_2A_3)-(A_1\Crx A_2)-D.\]

The species Aa, Ab, Ac are distinguishable from one another by the difference in shape of the band \(D\) belonging to each. Thus in Aa the band \(D\) is not distended at all, but is simply \((A_1\Crx A_3)\); in Ab the loop containing \(A_1\) is distended on one side only; and in Ac is distended on both sides (see Figs. 10 and 11). This difference in shape will be denoted by writing \(D_1\) \NFolio{S4}{672}for \(D\) in the general formula when the species is Ab, and \(D_2\) for \(D\) when the species is Ac.

\FigLine{\Fig{S4_671b}{Fig. 10.}}
The dotted bands (\(pqjghjlmnp\)) of Fig. 10, and (\(abhlmna\)) of Fig. 11 are what the dotted bands of Fig. 7 (species Ac) and Fig. 5 (species Ab) become, when the former is doubly and the latter singly distended.

\FigLine{\Fig{S4_672}{Fig. 11.}}
Varieties of the species in class A (namely one variety for Aa, two for Ab, and three for Ac, making 6 cases in all) occur when we consider the situation of the figure \(A_2\) with respect to the uncrossed band round \(A_1\), \(A_3\). In all cases where \(A_2\) lies wholly inside this band we have \((A_1A_2A_3)=(A_1A_3)\), so that in all such cases the general formula (6), which gives the conjunctive probability, becomes
\[p_3=(A_1\Crx A_3)+(A_2\Crx A_3)-(A_2A_3)-D.\]

Aa. We have
\[D=(A_1\Crx A_3)\]
so that
\[p_3=(A_2\Crx A_3)-(A_2A_3)\]
(the same as the result previously obtained from \emph{à priori} considerations).

Ab. 1. The figure \(A_2\) lies wholly within the uncrossed band round \(A_1\), \(A_3\)
\[p_3=(A_1\Crx A_3)+(A_2\Crx A_3)-(A_2A_3)-D_1.\]

Ab. 2. The figure \(A_2\) cuts the uncrossed band round \(A_1\), \(A_3\)
\[p_3=(A_1A_2A_3)+(A_1\Crx A_3)+(A_2\Crx A_3)-(A_1A_3)-(A_2A_3)-D_1.\]

Ac. 1. The figure \(A_2\) lies wholly within the uncrossed band round \(A_1\), \(A_3\).

Ac. 2. The figure \(A_2\) cuts only one string of the uncrossed band round \(A_1\), \(A_3\). In these two cases the formulae which give \(p_3\) are the same as in the corresponding varieties of Ab, except that \(D_2\) takes the place of \(D_1\).

\NFolio{S4}{673}Ac. 3. The figure \(A_2\) cuts both strings of the uncrossed band round \(A_1\), \(A_3\). In this case the formula for the conjunctive probability
\[p_3=(A_1A_2A_3)+(A_1\Crx A_3)+(A_2\Crx A_3)-(A_1A_3)-(A_2A_3)-D_2\]
becomes greatly simplified; for (see Fig. 12)
\[D_2-(A_1A_2A_3)=rsjgu+vljht-rt-vu=(A_2\Crx A_3)-(A_2A_3)\]
so that
\[p_3=(A_1\Crx A_3)-(A_1A_3),\]
which is evidently true, since every straight line which cuts both \(A_1\) and \(A_3\) must also (in this case) cut \(A_2\).

\FigLine{\Fig{S4_673a}{Fig. 12.}}
We have now enumerated all the six cases of Class A, and given in each case the formula for the conjunctive probability (from which, by means of formula (3), the disjunctive probability may be determined immediately). We proceed to the discussion of Class B.

In Class B (that is in the class where each figure lies entirely outside the crossed band round the other two) we recognize four species, and in one of them two varieties, making five cases in all. The enumeration is as follows.

Ba. There is one definite order of succession in which the three figures can be cut by a system of straight lines. There are two varieties of this species, namely

Ba. 1. The middle figure (\(A_2\), see Fig. 13) lies wholly inside the uncrossed band round the other two. The small crosses in this figure, as in others, indicate the positions of the points \(i\), \(j\) where the string looped round \(A_1\), \(A_2\), \(A_3\) (see Fig. 3) crosses itself.

\FigLine{\Fig{S4_673b}{Fig. 13.}}
\NFolio{S4}{674}Ba. 2. The middle figure cuts the uncrossed band round the other two as shown in Fig. 14. In this, as in the preceding case, both \(i\) and \(j\) lie outside the crossed, but inside the uncrossed, band round \(A_1\), \(A_3\)\Fn{This circumstance enables us to discuss Ba. 1 and Ba. 2 simultaneously.}.

\FigLine{\Fig{S4_674a}{Fig. 14.}}
Bb. The figures may be cut in two different orders by two distinct systems of straight lines (see Fig. 15). One system of straight lines cuts the figures in the order \(A_1\), \(A_2\), \(A_3\); the other system cuts them in the order \(A_3\), \(A_1\), \(A_2\).

\FigLine{\Fig{S4_674b}{Fig. 15.}}
Bc. The figures may be cut by three distinct systems of straight lines (Fig. 16).

Bd. The three figures cannot all be cut by any straight line (Fig. 17).

In all cases with the exception of Bd, which will be treated separately, we have (see formula (4) \emph{ante})
\[p_3=(A_1A_2A_3)-(A_1A_3)+(B_1\Crx B_3)+(B_2)-(B_2B_3)-(B_1B_2).\]

\NFolio{S4}{675}In Ba (see Fig. 18) we have
\[(B_2B_3)=(A_2A_3)+hi+ik-kc-cd-dh,\]
\[(B_1B_2)=(A_1A_2)+mj+jn-nf-fe-em,\]
\[(B_1\Crx B_3)=(B_1)+(B_3)+ik-kc-cr-rj+jn-nf-fp-pi.\]

\FigLine{\Fig{S4_675a}{Fig. 16.}}
\FigLine{\Fig{S4_675b}{Fig. 17.}}
\FigLine{\Fig{S4_675c}{Fig. 18.}}
Substituting these values in the general expression for \(p_3\), we obtain
\[\begin{aligned}p_3={}&(A_1A_2A_3)-(A_2A_3)-(A_3A_1)-(A_1A_2)\\&+(B_1)+(B_2)+(B_3)-mr-rc+cd+dh-hp-pf+fe+em\end{aligned}\]
where the term \(-mr\) comes from \(-mj-rj\), and the term \(-hp\) comes from \(-hi-pi\); the other terms involving the points \(i\), \(j\) or the points of contact \(k\), \(n\) of tangents drawn from them to the original figures disappear in pairs. The terms
\[(B_1)+(B_2)+(B_3)-mr-rc+cd+dh-hp-pf+fe+em\]
will be seen to coalesce into a single band (whose course is marked in Fig. 18 by the continuous line \(aqigljsbkcdhmefna\), all other lines in the figure being dotted). This band we shall call \(\Delta_1\).

\NFolio{S4}{676}Fig. 18 is drawn for the case Ba. 2, but the investigation of case Ba. 1 is precisely the same as that of Ba. 2. In both cases we find
\[p_3=(A_1A_2A_3)-(A_2A_3)-(A_3A_1)-(A_1A_2)+\Delta_1\]
for the conjunctive probability, and consequently
\[\varpi_3=(A_1)+(A_2)+(A_3)+(A_1A_2A_3)-(A_2\Crx A_3)-(A_3\Crx A_1)-(A_1\Crx A_2)+\Delta_1\]
gives the disjunctive probability in both cases.

The band \(\Delta_1\) for the case Ba. 1 is shown by the continuous line of Fig. 19, that is \(\Delta_1\) is the band \(atqglsvbxcdwuefya\): its course is precisely the same as that of the \(\Delta_1\) for the case Ba. 2.

\FigLine{\Fig{S4_676}{Fig. 19.}}
The difference between the two cases is this: in Ba. 1 we have
\[(A_1A_2A_3)=(A_1A_3)\]
so that
\[p_3=\Delta_1-(A_1A_2)-(A_2A_3)\FnM{en443},\]\FnT{en443}{By an easy rearrangement of the bands the value of \(p_3\) for this case may be expressed as the difference of the two bands, \(atuelgdwvbxya\) and \(atqgleuwdglsvbxya\) (see Fig. 19), derived from the uncrossed band \(abxya\) round \(A_1\), \(A_3\) by \emph{twisting} its rectilinear portion \(ab\) right round \(A_2\) in opposite directions.}
whereas in Ba. 2 (and in all the cases to be subsequently considered) the terms \((A_2A_3)+(A_3A_1)+(A_1A_2)-(A_1A_2A_3)\) coalesce into a single band which we shall call \(\Delta\), so that
\[p_3=\Delta_1-\Delta.\]
The course of the band \(\Delta\) is marked by the letters \(abkcdhmefna\) in Fig. 18. The band \(\Delta_1\) may be derived from \(\Delta\) by supposing its rectilinear portion \(ab\) to be pressed inwards by the figure \(A_2\) so as to occupy the position \(aqglsb\).

The investigation of the case Bb proceeds on exactly the same lines as that of Ba. 2; we start from the same general formula and, by performing precisely similar work, obtain the result
\[p_3=\Delta_2-\Delta,\]
where (see Fig. 15) \(\Delta\) is the band \(abxcdzefya\) whose course is indicated by dots, and \(\Delta_2\) is the band derived from \(\Delta\) by supposing \emph{two} of its rectilinear portions \(ab\), \(cd\) to be pressed inwards by the figures \(A_1\) and \(A_2\).

\NFolio{S4}{677}In the case Bc (Fig. 16) the work is simplified by observing that each of the figures \(A_1\), \(A_2\), \(A_3\) blocks the channel between the other two (that is, no straight line can pass between any two of them without cutting the third). Hence every straight line which cuts the uncrossed band round all the figures must cut one or more of them; that is
\[\varpi_3=(A_1A_2A_3)\]
and consequently formula (3) gives
\[\begin{aligned}p_3={}&(A_1A_2A_3)-(A_2A_3)-(A_3A_1)-(A_1A_2)\\&+(A_2\Crx A_3)+(A_3\Crx A_1)+(A_1\Crx A_2)-(A_1)-(A_2)-(A_3).\end{aligned}\]
Now it is easily seen that
\[(A_2A_3)+(A_3A_1)+(A_1A_2)-(A_1A_2A_3)=\Delta\]
and
\[(A_2\Crx A_3)+(A_3\Crx A_1)+(A_1\Crx A_2)-(A_1)-(A_2)-(A_3)=\Delta_3\]
where \(\Delta\) is the band \(abxcdzefya\) (shown by the dotted line in Fig. 16) and \(\Delta_3\) is what \(\Delta\) becomes when its rectilinear portions \(ab\), \(cd\), \(ef\) are pressed inwards by the figures \(A_1\), \(A_2\), \(A_3\).

Thus
\[p_3=\Delta_3-\Delta.\]

The sole remaining case of three figures is Bd (Fig. 17), the case in which no straight line can possibly cut all three figures. In it we have obviously
\[p_3=0,\]
and therefore
\[\begin{aligned}\varpi_3={}&(A_1)+(A_2)+(A_3)+(A_2A_3)+(A_3A_1)+(A_1A_2)\\&-(A_2\Crx A_3)-(A_3\Crx A_1)-(A_1\Crx A_2).\end{aligned}\]
This case forms no exception to the general rule for finding the conjunctive probability in cases belonging to class B.

We have
\[\Delta=abxcdzefya\]
(that is, \(\Delta\) is the dotted band of Fig. 17), and since this band is not pressed inwards by any of the figures the conjunctive probability according to the rule would be \(\Delta-\Delta=0\), which is right.

\ShortRule
Having thus pointed out the general method of procedure, and illustrated it by treating in detail the case of three figures, it does not seem desirable to pursue the subject further in this direction for the present; but, before concluding, it may be worth while to notice that, in the general case of \(n\) limited right lines, the probabilities with which we have to do become Diophantine linear functions of the sides of the complete \(2n\)-gonal figure of which the \(n\) pairs of extremities of the lines are the angles. There will be a group of such linear functions depending on the mutual disposition of the \(n\) lines, but the number of formulae in any such group will be much greater than in the case of \(n\) general figures: for, when we pass from these to indefinitely narrow ovals, the portion of a definite band (appearing in any \NFolio{S4}{678}formula), partially surrounding any one of such ovals, may, according to the mutual disposition of their major axes, have in common with it an infinitesimal arc in some cases, in others an arc (to an infinitesimal \emph{près}) equal to a circumference, and again in others to a semicircumference of the oval; which latter is ultimately the same as the length of the line whose double the complete circumference represents.

By way of illustration let us consider the question of two needles or limited straight lines rigidly connected. Neglecting the limiting cases, where one of the lines terminates in the other, there will remain three hypotheses:

A. The lines intersect.

B. The lines tend to intersect in a point external to each of them.

C. One of the lines tends towards a point lying within the other.

Let \(p_2\) denote the chance of both the needles \(AB\), \(CD\) being cut by one of the parallels, \(\varpi_2\) the chance of one or other of them being cut: then we have the general formulae applicable to all cases
\[\varpi_2=2AB+2CD-p_2,\]
\(p_2=\) difference between the crossed and uncrossed bands round \(AB\), \(CD\).

A. When the lines intersect
\[\varpi_2=AD+DB+BC+CA,\]
\[p_2=2AB+2CD-AD-DB-BC-CA.\]

\FigLine{\Fig{S4_678a}{Fig. 20.}}
\FigLine{\Fig{S4_678b}{Fig. 21.}}
B. When the lines tend to intersect in a point external to each of them
\[\begin{aligned}p_2&=(AB+BC+CD+DA)-(AB+BD+DC+CA)\\&=BC-CA+AD-DB\FnM{en444},\\\varpi_2&=2AB+2CD-BC+CA-AD+DB.\end{aligned}\]\FnT{en444}{Imagine a string passing from \(B\) to \(C\), from \(C\) to \(A\), from \(A\) to \(D\), and from \(D\) to \(B\). This string cannot be kept tight unless fastened by pins at \(A\), \(B\), \(C\), \(D\). Inserting the necessary pins and tightening the string, we agree to consider the consecutive portions of the string as alternately positive and negative.\NPar On these suppositions \(p_2\) is the algebraical length of the band \(BCADB\) stretched round the pins. The method of representation by means of pinned bands may be extended to the case of two (or any number of) general figures.}

\NFolio{S4}{679}C. When one of the lines tends towards a point lying within the other
\[\begin{aligned}p_2&=(2AB+BC+CD+DB)-(AC+CD+DA)\\&=2AB+BC-CA-AD+DB,\\\varpi_2&=2CD-BC+CA+AD-DB.\end{aligned}\]

\FigLine{\Fig{S4_679}{Fig. 22.}}
The complexity of cases for three right lines is such as would require a separate study even to obtain a perfect enumeration of them; consequently I shall leave it to others to pursue the subject further whether as regards principles or details. I will only add that the ascertainment of the general law that the formulae contain no other arguments than lengths of tight endless bands variously drawn round the given contours appears to me a distinct step achieved in the prosecution of this extensive theory, and one that is far from being obvious \emph{à priori}. Buffon's problem of the needle, it will be seen, has now expanded into a problem of \(n\) needles rigidly connected, which may be treated as a corollary to that of \(n\) \emph{entirely separate} general contours, the mode of solution of which, it is believed, has been sufficiently indicated in the investigations which form the subject of this memoir.

\textsc{Postscriptum.} Since the above was set up in print my attention has been called to the fact that the extension of Barbier's theorem referred to on p. \EdPage{\Pp{S4-664}{664}} is due to Prof. Crofton and is given by him in his celebrated paper on the \emph{Theory of Local Probability} contained in the \emph{Philosophical Transactions} for 1868. Strange to say, no reference to this, so far as I can find, is made in Czuber's treatise. It is the more singular that I should have overlooked the fact inasmuch as it was an outcome of conversations with myself, when Prof. Crofton was serving under me in the Royal Military Academy at Woolwich, that he was put upon the track of investigations in local probability in which he has since earned for himself so great and well merited celebrity. It may be added that Prof. Crofton seems to have written in entire ignorance of Barbier's discovery as he makes no allusion to it in his paper.

It is indeed a romantic incident in mathematical history that Buffon's problem of the needle should have led up (as is undoubtedly the case) to Crofton's new and striking theorems in the integral calculus reproduced in Bertrand's \emph{Calcul intégral}.

\UnitStart{70}{PAPER 70}{70. On the Ratio of the Circumference to the Diameter}
\NFolio{S4}{680}\PaperTitle{On the Ratio of the Circumference to the Diameter}
\SourceLine{\emph{Comptes Rendus}, \textsc{cxi}. (1890), pp. 778--780. See p. 682, below; footnote.}
In studying Lambert's proof of the theorem that \(\pi\) cannot be the square root of an integer, I think I have found a way to extend it to Lindemann's theorem, that is, that \(\pi\) cannot be a root of a rational equation. For example, suppose \(\pi\) is a root of the equation
\[Ax^2+Bx+C=0,\]
or, on putting \(Ax=\rho\), that \(A\pi\) is a root of
\[\rho^2+B\rho+AC=0.\]
Let us take an integer \(K\) such that \(K(-B-A\pi)\) is of the form
\[2m\pi+(1-\theta)\frac{\pi}{2},\]
with \(\theta\) being \(<1\). On putting \(K\rho=R\), we shall have the equation
\[R^2+DR+E=0,\tag{1}\]
one of whose roots will be \(KA\pi\) and the other a quantity with a positive tangent, \(\eta\).

Consider the continued fraction
\[S=3-\frac{R^2}{5-}\,\frac{R^2}{7-}\ldots.\]
On putting \(R=KA\pi\), we shall have
\[S=0;\]
on putting \(R=R'\), we shall have
\[S'=\eta.\]

Now let us take a number \(\nu\) such that \(2\nu>R^2\) and consider the two continued fractions
\[S_\nu=\frac{R^2}{2\nu+1-}\,\frac{R^2}{2\nu+3-}\,\frac{R^2}{2\nu+5-}\ldots,\]
\[S'_\nu=\frac{R'^2}{2\nu+1-}\,\frac{R'^2}{2\nu+3-}\,\frac{R'^2}{2\nu+5-}\ldots,\]
\NFolio{S4}{681}with \(R\), \(R'\) the two roots of the quadratic equation (1). We have
\[S_\nu=\frac{B}{A},\quad S_{\nu+1}=\frac{C}{B},\quad S_{\nu+2}=\frac{D}{C},\quad\ldots,\]
where \(A\), \(B\), \(C\), \(D\), \(\ldots\) are linear functions of \(R\) with integer coefficients, and we shall have
\[S'_\nu=\frac{B'-B'_1\eta}{A'-A'_1\eta},\quad S'_{\nu+1}=\frac{C'-C'_1\eta}{B'-B'_1\eta},\quad\ldots,\]
where \(A'\), \(B'\), \(C'\) are the same functions of \(R'\) as \(A\), \(B\), \(C\) are of \(R\).

Now we can prove that \(A'\), \(B'\), \(C'\), \(\ldots\) will be positive numbers, and that \(\frac{A'}{A'_1}\), \(\frac{B'}{B'_1}\), \(\frac{C'}{C'_1}\ldots\) will each be \(>\eta\).

Moreover, all the fractions \(\frac{B'-B'_1\eta}{A'-A'_1\eta}\) will be positive quantities less than unity.

But \(\frac{B'}{A'}-\frac{B'-B'_1\eta}{A'-A'_1\eta}=\frac{R'^{2\nu-4}\eta}{A'^2\left(1-\frac{A'_1}{A'}\eta\right)}\), whose denominator will necessarily be positive.

So the positive quantity \(\frac{B'}{A'}\) equals one positive fraction minus another positive fraction.

Thus \(\frac{B'}{A'}\) and the like quantities \(\frac{C'}{B'}\), \(\frac{D'}{C'}\), \(\ldots\) will all be positive fractions less than unity.

Thus \(\frac{BB'}{AA'}\), \(\frac{CC'}{BB'}\), \(\frac{DD'}{CC'}\), \(\ldots\) will be fractions of the same character.

But all these \emph{products} \(AA'\), \(BB'\), \(CC'\) will be \emph{integers}, which is impossible.

I think I can give a quite similar proof that \(\pi\) cannot be a root of an equation of any degree all of whose roots are real. For equations with imaginary roots there will be something more to do to complete the proof; but I have reason to believe that, with the help of the theory of moduli of imaginary quantities, there will be no great difficulties to overcome. Finally, I add that two real or imaginary quantities, one the tangent or the natural logarithm of the other, cannot both be algebraic functions of the roots of the same irreducible equation with integer coefficients.

\UnitStart{71}{PAPER 71}{71. Proof That π Cannot Be a Root of an Algebraic Equation with Integer Coefficients}
\NFolio{S4}{682}\PaperTitle{Proof That \(\pi\) Cannot Be a Root of an Algebraic Equation with Integer Coefficients\Fn{This Note is to replace the author's Note that, owing to a misunderstanding, appeared in the \emph{Comptes rendus} of November 24 last. The preceding Note, which dealt only with the most restricted case of the theorem in the text, contains inaccuracies that make it worthless.}}
\SourceLine{\emph{Comptes Rendus}, \textsc{cxi}. (1890), pp. 866--871.}
Lemma. \emph{Let}
\[J=\cfrac{\epsilon m}{n+\cfrac{\epsilon'm'}{n'+\cfrac{\epsilon''m''}{n''+\ddots,}}},\]
\emph{where \(\epsilon^2=\epsilon'^2=\epsilon''^2=\ldots=1\); \(n\), \(n'\), \(n''\), \(\ldots\) are positive real numbers greater than unity; \(m\), \(m'\), \(m''\), \(\ldots\) are real or complex numbers; and each partial quotient is subject to the condition that \(n-1\) is greater than the modulus of \(m\).}

Then I say that the modulus of \(J\) will be less than unity.

Suppose these conditions are satisfied by \(\frac{m}{n}\), \(\frac{m_{\prime}}{n_{\prime}}\).

Let
\[m=\alpha+i\beta.\]
By hypothesis
\[n-1>\surd(\alpha^2+\beta^2).\]

Let us use \(M(x)\) to mean the modulus of \(x\). Then
\[M\left(\frac{m}{n}\right)=\frac{M(m)}{n}<\frac{n-1}{n}<1,\]
so that if \(\frac{m}{n}=\alpha_{\prime}+i\beta_{\prime}\), we have \(\alpha_{\prime}^2+\beta_{\prime}^2<1\) and, all the more, \(\alpha_{\prime}^2<1\), and therefore
\[M\left(\frac{m_{\prime}}{n_{\prime}+\frac{m}{n}}\right)=\frac{M(m_{\prime})}{M(n_{\prime}+\alpha_{\prime}+i\beta_{\prime})}=\frac{M(m_{\prime})}{\surd\{(n_{\prime}+\alpha_{\prime})^2+\beta_{\prime}^2\}}<\frac{M(m_{\prime})}{n_{\prime}-1},\]
\NFolio{S4}{683}for \((n_{\prime}+\alpha_{\prime})^2\), when \(\alpha_{\prime}\) lies between the limits \(1\), \(-1\), is greater than \((n_{\prime}-1)^2\).

So by hypothesis
\[M\left(\frac{m_{\prime}}{n_{\prime}+\frac{m}{n}}\right)<1,\]
and obviously by the same reasoning we find in succession that
\[M\left(\frac{m}{n}\right),\quad M\left(\cfrac{m_{\prime}}{n_{\prime}+\cfrac{m}{n}}\right),\quad M\left(\cfrac{m_{\prime\prime}}{n_{\prime\prime}+\cfrac{m_{\prime}}{n_{\prime}+\cfrac{m}{n}}}\right),\quad\ldots,\]
or, what comes to the same thing, that all the quantities
\[M\left(\frac{\epsilon m}{n}\right),\quad M\left(\cfrac{\epsilon_{\prime}m_{\prime}}{n_{\prime}+\cfrac{\epsilon m}{n}}\right),\quad M\left(\cfrac{\epsilon_{\prime\prime}m_{\prime\prime}}{n_{\prime\prime}+\cfrac{\epsilon_{\prime}m_{\prime}}{n_{\prime}+\cfrac{\epsilon m}{n}}}\right),\quad\ldots\]
will be less than unity\Fn{This lemma can be viewed as an application of Euclid's proposition 8, iii. If we take \(O\) as the center of a circle of unit radius and \(N\) as a point outside the circle, Euclid teaches us that the segment of \(ON\) between \(N\) and the convex circumference is shorter than any other straight line drawn from \(N\) to the circle. All the more will it be shorter than the distance from \(N\) to any point of a circle inside the first. See the Note at the foot of page for an addition to be made to this lemma.}.

We shall use this lemma to prove that if \(\theta\) is a root of an \emph{irreducible} equation with integer coefficients, the tangent of \(\theta\) cannot be rational or even a rational function of \(\theta\) with rational coefficients.

Suppose \(A\theta^n+B\theta^{n-1}+\ldots+L=0\) and that the tangent of \(\theta\) is a rational function of \(\theta\). We may suppose that \(A=1\), for if we write \(\theta'=A\theta\)\Fn{See the scholium for the more general case where the coefficients of the equation in \(\theta\) are complex numbers.}, then the equation for \(\theta'\) can be written in the same way as the equation for \(\theta\), but with its leading coefficient equal to unity. Moreover, if we can prove that the tangent of \(\theta'\) cannot be a rational function of \(\theta'\), then, since \(\theta'=A\theta\) and consequently the tangent of \(\theta'\) is a rational function of the tangent of \(\theta\), it follows that if the tangent of \(\theta\) is a rational function of \(\theta\), the tangent of \(\theta'\) will be a rational function of \(\theta'\), contrary to the supposition we made\Fn{It seems to me that the illustrious Legendre ought to have made a similar transformation in his famous presentation of Lambert's proof of his theorem (Note IV, \emph{Éléments de Géométrie}). Because he neglected this precaution, the infinite succession of steadily decreasing quantities that he finds by means of Lambert's lemma is not necessarily a succession of integers, but of such numbers divided by continually increasing powers of \(A\), the denominator of \(\theta\), supposed rational and expressed as a common fraction in lowest terms; and such a succession is by no means impossible.}.

\NFolio{S4}{684}Thus we may suppose that the equation in \(\theta\) is of the form
\[\theta^n+B\theta^{n-1}+\ldots+L=0.\]

Obviously we may also suppose that the equation in \(\theta\) is irreducible.

Write \(\theta\text{ tang }\theta=\tau(\theta)\), so that
\[\tau(\theta)=\cfrac{\theta^2}{1-\cfrac{\theta^2}{3-\cfrac{\theta^2}{5-\ddots,}}}.\]
We shall find
\[\cfrac{\theta^2}{3-\cfrac{\theta^2}{5-\ddots}}=\frac{\tau(\theta)-\theta^2}{\tau(\theta)},\]
\[\cfrac{\theta^2}{5-\cfrac{\theta^2}{7-\ddots}}=\frac{\tau(\theta)(3-\theta^2)-3\theta^2}{\tau(\theta)-\theta^2},\]
\[\cfrac{\theta^2}{7-\cfrac{\theta^2}{9-\ddots}}=\frac{\tau(\theta)(15-6\theta^2)-15\theta^2+\theta^4}{\tau(\theta)(3-\theta^2)-3\theta^2},\]
and, on writing
\[\cfrac{\theta^2}{2r+1-\cfrac{\theta^2}{2r+3-\ddots}}=\Theta_r(\theta),\]
we shall have
\[\begin{array}{l}\Theta_r(\theta)=\frac{A_{r+1}(\theta)\tau(\theta)-B_{r+1}(\theta)}{A_r(\theta)\tau(\theta)-B_r(\theta)},\\\Theta_{r+1}(\theta)=\frac{A_{r+2}(\theta)\tau(\theta)-B_{r+2}(\theta)}{A_{r+1}(\theta)\tau(\theta)-B_{r+1}(\theta)}.\\\hdotsfor{1}\\\hdotsfor{1}\end{array}.\]

Let \(\Theta_{r,i}(\theta)\) be what \(\Theta_r(\theta)\) becomes when we substitute \(\theta_i\) for \(\theta\) in the value of \(\tau(\theta)\). If, for a particular root \(\theta_i\) of the supposed equation in \(\theta\), \(\Theta_{r,i}(\theta)=\Theta_r(\theta_i)\), then by the lemma \(\Theta_{r,i}(\theta)\) will have modulus less than unity. If not, its modulus will eventually fall below a certain limit and stay there for some value of \(r\) and all greater values, because in that case \(\Theta_{r,i}(\theta)\) will differ, and continue to differ, by as little as we please from \(\frac{A_{r+1}(\theta_i)}{A_r(\theta_i)}\) (whose modulus has a superior limit depending on the size of \(\theta_i\)) when \(r\) is taken sufficiently large. This will be worked out at length in a later communication.

Suppose that \(N\) is the largest of the squared moduli of the \(n\) roots, \NFolio{S4}{685}with \(\theta_1\), \(\theta_2\), \(\theta_3\), \(\ldots\), \(\theta_n\) the \(n\) roots of the proposed equation in \(\theta\). Take \(2r>N\); then, by the lemma\Fn{By the \emph{lemma} we must understand the proposition so named at the beginning of this Note, but with the essential addition, easily proved, that when the \(n\) keep increasing and the \(m\) remain constant, the modulus of \(J\) will become as small as we please if we start with a sufficiently large \(r\).} and by the principle just stated, we shall eventually (on taking \(2r-N\) sufficiently large) have the product of the moduli of \(\Theta_r(\theta_1)\), \(\Theta_r(\theta_2)\), \(\ldots\), \(\Theta_r(\theta_n)\) less than unity for a certain value of \(r\) and every value of \(r\) greater than it.

Now notice that because the coefficient of \(\theta^n\) in the equation in \(\theta\) is \emph{unity}, all the \(A(\theta)\) and \(B(\theta)\) will be linear and \emph{integral} functions of \(\theta\), \(\theta^2\), \(\ldots\), \(\theta^{n-1}\), for if \(\mu>n-1\), \(\theta^\mu\) becomes a linear integral function of \(\theta\), \(\theta^2\), \(\ldots\), \(\theta^{n-1}\).

Thus, supposing \(k\) is a number that makes \(k\tau(\theta)\) a linear integral function of \(\theta\), \(\theta^2\), \(\ldots\), \(\theta^{n-1}\), for every value of \(r\) the expression
\[k[A_r(\theta)\tau(\theta)-B_r(\theta)]\]
will be a rational integral function of \(\theta\). Now by what we have said, the product of the moduli of
\[\Theta_\mu(\theta_1),\quad\Theta_\mu(\theta_2),\quad\ldots,\quad\Theta_\mu(\theta_n)\]
will be less than unity when \(\mu\) is greater than the number we have called \(r\). But the product of the moduli of \(n\) quantities is the modulus of their product; so
\[\begin{array}{l}k^n\Pi[A_r(\theta)\tau(\theta)-B_r(\theta)],\\k^n\Pi[A_{r+1}(\theta)\tau(\theta)-B_{r+1}(\theta)],\\k^n\Pi[A_{r+2}(\theta)\tau(\theta)-B_{r+2}(\theta)],\\\hdotsfor{1}\\\hdotsfor{1}\end{array}\]
will form an infinite succession of decreasing integers, which is impossible\Fn{See the scholium for the more general case where the equation in \(\theta\) has complex coefficients.}.

Thus \(\tau(\theta)\), and consequently the tangent of \(\theta\), cannot be a rational function of \(\theta\) when \(\theta\) is a root of an equation with integer coefficients.

If we suppose the tangent of \(\theta\) to be a purely rational quantity, this makes no change in our reasoning. Thus, since the tangent of \(\pi\) (or, if one prefers, the tangent of \(\frac{\pi}{4}\)) is rational, \(\pi\) cannot be the root of an algebraic equation with integer coefficients.

By much the same method I prove the converse proposition, that is, that if the tangent of \(\theta\) is a root of an algebraic equation, then \(\theta\) cannot be a rational function of the tangent of \(\theta\) with rational coefficients. Now in this theory there is no distinction between real and complex quantities, so that \(\surd(-1)\) counts as an integer. So the tangent of \(\surd(-1)\), and consequently \(e\), the base of the natural logarithms (which \NFolio{S4}{686}is an algebraic function of it), cannot be a root of an algebraic equation with integer coefficients. By combining the two methods applicable to these two cases, we succeed in proving a more general theorem, namely:

\emph{If any trigonometric function and its amplitude are connected by an algebraic equation with integer coefficients, neither can satisfy an algebraic equation with integer coefficients; and, as a special case included in this theorem, if one of a trigonometric function and its amplitude is a root of an algebraic equation with integer coefficients, the other cannot also be a root of such an equation}\Fn{Thus we can assert that a trigonometric function and its amplitude, or a number and its logarithm, cannot both be roots of two algebraic equations of any kind with integer coefficients. For example, \(\cos(\cos\lambda\pi)\) cannot be a Kronecker algebraic number when \(\lambda\) is rational, since its amplitude \(\cos\lambda\pi\) is such a number. Similarly, \(e^{\Rt{i}\lambda+\Rt{j}\mu+\Rt{k}\nu+\ldots}\) cannot be a root of an algebraic equation with integer coefficients.}.

There is a slightly more general theorem, at least in appearance, that can be proved by much the same reasoning.

Let us call a quantity that is a root of an irreducible algebraic equation with ordinary or complex integer coefficients an \emph{equational quantity}, and the roots of the same irreducible algebraic equation with integer coefficients \emph{associated equational quantities}. Further, let us call a quantity that is a root of an equation whose coefficients are rational functions of any number of other given quantities an \emph{equational function} of those quantities. Then we can assert that a trigonometric function and its amplitude cannot both be equational functions of the same system of associated equational quantities. This proposition suggests that, with the help of formulas proper to elliptic functions, one might prove that an elliptic function, its amplitude, and its parameter cannot all three be equational functions of the same system of associated equational quantities.

\emph{Scholium.} We must by no means exclude the case in which \(\theta\) is given as a root of an equation with integer but complex coefficients.

In that case, if the coefficient of the first term of this equation is \(\alpha+i\beta\), then to reduce the equation to its canonical form, in which this coefficient is unity, without the tangent of the new \(\theta\) ceasing to be a rational function of the tangent of \(\theta\), we must write \(\theta'=(\alpha^2+\beta^2)\theta\).

Notice also that the products
\[k^n\Pi[A_r(\theta)\tau(\theta)-B_r(\theta)],\quad k^n\Pi[A_{r+1}(\theta)\tau(\theta)-B_{r+1}(\theta)],\quad\ldots,\]
instead of being real integers, will be complex but integral quantities whose \emph{moduli} go on decreasing indefinitely; so the proof given for the case where the coefficients of the equation in \(\theta\) are ordinary numbers still holds for the general case.

\UnitStart{72}{PAPER 72}{72. On Arithmetical Series}
\NFolio{S4}{687}\PaperTitle{On Arithmetical Series}
\SourceLine{\emph{Messenger of Mathematics}, \textsc{xxi}. (1892), pp. 1--19, 87--120.}
\textsc{The} first part of this article relates to the prime numbers (or so to say latent primes) contained as factors of the terms of given arithmetical series; the second part will deal with the actual or, say, visible primes included among such terms. Both investigations repose alike upon certain elementary theorems concerning the “index-sums” (relative to any given prime) of arithmetical series, whether simple and continuous as in the case of series ordinarily so called or compound and interstitial as such before named series become when subjected to certain periodic and uniform interruptions.

\Head{PART I.}
\Head{§ 1. \emph{Preliminary Notions.}}
Consider any given sequence
\[m+1,\ m+2,\ m+3,\ \ldots,\ m+n,\]
in relation to any given prime number \(q\).

Let \(r\) be the sum of the indices of the highest powers of \(q\) which are contained in the several terms of the natural sequence
\[1,\ 2,\ 3,\ \ldots,\ n,\]
\(s\) the sum of the indices of the highest powers of \(q\) contained in the given sequence.

Then it is almost immediately obvious that \(s=\) or \(>r\), that is \(s>r-1\).

For the index-sum of the natural sequence will be represented by
\[r=E\left(\frac{n}{q}\right)+E\left(\frac{n}{q^2}\right)+E\left(\frac{n}{q^3}\right)+\ldots,\]
and the index-sum of the given sequence by
\[\begin{aligned}s={}&E\left(\frac{m+n}{q}\right)+E\left(\frac{m+n}{q^2}\right)+E\left(\frac{m+n}{q^3}\right)+\ldots\\&-E\left(\frac{m}{q}\right)-E\left(\frac{m}{q^2}\right)-E\left(\frac{m}{q^3}\right)-\ldots\end{aligned}\]
and this is at least equal to
\[E\left(\frac{n}{q}\right)+E\left(\frac{n}{q^2}\right)+E\left(\frac{n}{q^3}\right)+\ldots,\]
that is \(s=\) or \(>r\).

\NFolio{S4}{688}But there is another and more important theorem, less immediately obvious, and more germane to the subject-matter of the following section, which I proceed to explain.

Suppose \(\sigma_1\), \(\sigma_2\), \(\sigma_3\), \(\ldots\), \(\sigma_n\) to be the several exponents of the highest powers of \(q\) which are contained in
\[x+1,\ x+2,\ x+3,\ \ldots,\ x+n,\]
and let \(\sigma\) be one of these \(n\) exponents which is not less than any other of them.

Call any term in the sequence
\[x+1,\ x+2,\ x+3,\ \ldots,\ x+n\]
which contains \(q^\sigma\), say \(P\), a principal \(q\)-term.

On one side of \(P\) the terms are less, on the other greater than \(P\); in lieu of any term substitute the difference between it and \(P\), then I say that the \(q\)-index of such altered term will be the same as when it was unaltered.

For let the principal term, or the chosen principal term if there are more than one, be \(\lambda q^\sigma\), and let \(\mu q^\rho\) be any other term.

If \(\rho<\sigma\), \(\lambda q^\sigma\sim\mu q^\rho\) will obviously have \(\rho\) for its \(q\)-index; also if \(\rho=\sigma\) the same will be true, that is supposing \(\mu q^\rho-\lambda q^\rho\) to be positive, \(\rho\) will be its \(q\)-index: for if we write \(\lambda=aq+b\) and \(\mu=cq+d\), where \(b<q\) and \(d<q\), \(a\) and \(c\) must be equal, since otherwise between \(\lambda q^\rho\) and \(\mu q^\rho\) there would be a term \((a+1)q.q^\rho\) containing a higher power of \(q\) than the principal term: hence \(\mu-\lambda=d-b\) and does not contain \(q\). In like manner if \(\lambda q^\rho-\mu q^\rho\) is positive, \(\rho\) is its \(q\)-index for the same reason as before.

Hence the index-sum, \emph{quâ} any prime \(q\), of the two sequences
\[m+1,\ m+2,\ \ldots,\ P-1;\quad P+1,\ P+2,\ \ldots,\ m+n-1,\ m+n\]
is the same as the sum of the index-sums of
\[\begin{aligned}&1,\ 2,\ 3,\ \ldots,\ P-m-1,\\&1,\ 2,\ \ldots,\ m+n-P.\end{aligned}\]

Call the sum of these two index-sums \(s'\), then
\[\begin{aligned}s'={}&E\left(\frac{P-m-1}{q}\right)+E\left(\frac{P-m-1}{q^2}\right)+E\left(\frac{P-m-1}{q^3}\right)+\ldots\\&+E\left(\frac{m+n-P}{q}\right)+E\left(\frac{m+n-P}{q^2}\right)+E\left(\frac{m+n-P}{q^3}\right)+\ldots\end{aligned}\]
and this is
\[\begin{aligned}&=\text{ or }<E\left(\frac{n-1}{q}\right)+E\left(\frac{n-1}{q^2}\right)+E\left(\frac{n-1}{q^3}\right)+\ldots\\&=\text{ or }<E\left(\frac{n}{q}\right)+E\left(\frac{n}{q^2}\right)+E\left(\frac{n}{q^3}\right)+\ldots\\&=\text{ or }<r.\end{aligned}\]

\NFolio{S4}{689}Hence \(s'=\) or \(<r\). But the original index-sum of the sequence is diminished by \(\sigma\) on account of \(P\) being omitted.

Hence \(s-\sigma\) or \(s'=\) or \(<r\).

Thus we have \(s>r-1\), \(s-\sigma<r+1\).

But this is not all: we may for certain relative values of \(m\), \(n\), and \(q\) (without regard to the situation of the principal term) establish the inequality \(s-\sigma<r\).

I premise the obviously true statement that if \(f+g<h\), then
\[\begin{aligned}&f+E\left(\frac{f}{q}\right)+E\left(\frac{f}{q^2}\right)+\ldots+g+E\left(\frac{g}{q}\right)+E\left(\frac{g}{q^2}\right)+\ldots\\&<h+E\left(\frac{h}{q}\right)+E\left(\frac{h}{q^2}\right)+\ldots.\end{aligned}\]

Let now \(h\) be the number of terms in the natural sequence from \(1\) to \(n\) which contain \(q\).

Then in the given sequence the number will be
\[h+E\left(\frac{m+n}{q}\right)-E\left(\frac{m}{q}\right)-E\left(\frac{n}{q}\right),\text{ say }h+e,\]
and the sum of the number of terms divisible by \(q\) in the partial sequences on each side of \(P\) will be \(h+e-1\), where \(e=1\) or \(0\); let the respective numbers be \(f\), \(g\). Then \(f+g=h-1+e\), where \(e=0\) or \(1\), and, using the same notation as before,
\[\begin{aligned}s-\sigma={}&f+E\left(\frac{f}{q}\right)+E\left(\frac{f}{q^2}\right)+\ldots\\&+g+E\left(\frac{g}{q}\right)+E\left(\frac{g}{q^2}\right)+\ldots,\end{aligned}\]
and
\[r=h+E\left(\frac{h}{q}\right)+E\left(\frac{h}{q^2}\right)+\ldots.\]

Hence if
\[e=0,\quad s-\sigma<r,\]
if
\[e=1,\quad s-\sigma<r+1,\]
the former inequality subsisting whenever
\[E\left(\frac{m+n}{q}\right)-E\left(\frac{m}{q}\right)-E\left(\frac{n}{q}\right)=0.\]

If for example \(m=n\), then \(s-\sigma<r\) when
\[E\left(\frac{2n}{q}\right)-2E\left(\frac{n}{q}\right)=0.\]
which it is easily seen happens whenever \(E\left(\frac{2n}{q}\right)\) is an even number.

\NFolio{S4}{690}\Head{§ 2. \emph{Proof that \((m+1)(m+2)\ldots(m+n)\) when \(m>n-1\) contains a prime not contained in \(1.2.3\ldots n\)}\Fn{It will readily be seen that, if this theorem is true, for \(n\) any prime, it will be so \emph{à fortiori} when \(n\) is a composite number.}.}
The universal condition independent of the relation between \(m\), \(n\), \(q\), above found, namely, \(s-\sigma=\) or \(<r\) will be found sufficient to establish the theorem which constitutes the object of this section and which is as follows:---

“If the first term of a sequence is greater than the number of terms in it, then one term at least must be a prime or a multiple of a prime greater than that number.”

When the first term exceeds by unity the number of terms, the sequence takes the form \(m+1\), \(m+2\), \(\ldots\), \(2m-1\), and since no term in this sequence can be a multiple of \(m\), the theorem for such case is tantamount to affirming that one term at least is a prime number which is in accord with and an easy inference from the well-known “postulate of Bertrand,” that between \(m\) and \(2m-2\) there must always be included some prime number when \(m>\frac{7}{2}\).

Suppose if possible that \(m+1\), \(m+2\), \(\ldots\), \(m+n\) contains no other primes than such as are not greater than \(n\), and which therefore divide some of the numbers from \(1\) to \(n\).

Let \(q\) be any such prime, and \(P_q\) a principal term of the sequence
\[m+1,\ m+2,\ \ldots,\ m+n,\quad\text{quâ }q.\]

Then, by virtue of the proposition above established,
\[\frac{(m+1)(m+2)\ldots(m+n)}{P_q}\]
will contain no higher power of \(q\) than does \(1.2.3\ldots n\), and consequently if \(P\) be the least common multiple of the principal terms in respect to the several primes, say \(\nu\) in number (unity not being reckoned one of them), none greater than \(n\), we may infer that
\[\frac{(m+1)(m+2)\ldots(m+n)}{P}\]
will be wholly contained in, and therefore not greater than \(1.2.3\ldots n\), if the sequence \(m+1\), \(m+2\), \(\ldots\), \(m+n\) contains no prime or multiple of a prime greater than \(n\). To fix the ideas let us agree to consider that term in the sequence which contains the highest power of \(q\), and is the greatest of all that do the same (if there be more than one), \emph{the} principal \(q\)-term. The least common multiple cannot be greater than the product of the principal terms which are \emph{distinct} from each other, and since even if they are all distinct, their number cannot exceed \(\nu\) (the number of primes other than \NFolio{S4}{691}unity less than \(n+1\)), it follows that \(P\) cannot be greater than the product of the \emph{highest \(\nu\)} terms in the given sequence. Hence we may infer that unless
\[(m+1)(m+2)\ldots(m+n-\nu)\]
is less than \(1.2.3\ldots n\), some prime greater than \(n\) must divide one term at least of the sequence
\[m+1,\ m+2,\ \ldots,\ m+n.\]

We might go further and say that unless \(1.2.3\ldots n\) is greater than
\[(m+1)(m+2)\ldots(m+n-\nu)D,\]
where
\[D=\Pi q^{1+E\left(\frac{m}{q}\right)+E\left(\frac{n}{q}\right)-E\left(\frac{m+n}{q}\right)},\]
(\(q\) being made successively each of the \(\nu\) primes between \(2\) and \(n\) inclusive and \(\Pi\) being used in the ordinary sense of indicating products), this same conclusion must obtain.

Conversely the theorem is true when either of these inequalities is denied. The denial of the first of them, which is sufficient for the object in view, is implied in the inequality
\[(m+1)(m+2)\ldots(m+n-\nu)>1.2.3\ldots n,\]
which, since \(\nu\) depends only on \(n\), may be written under the form
\[F(m,n)>1.2.3\ldots n.\]
This will be referred to hereafter, in this section, as the \emph{fundamental inequality}\Fn{The subsistence of the fundamental inequality for any given value of \(n\) implies for that value of \(n\) the truth of the theorem to be established: but the converse does not necessarily hold. The theorem may be true when the fundamental inequality is \emph{not} satisfied.}.

Since \(F(m,n)\) increases with \(m\), the theorem if true for \(m\) must be true for any greater value of \(m\), when \(n\) remains constant.

From this it will be seen at once that the theorem must be true when \(m\) has any value exceeding \(n^2\) and \(n>7\).

For when \(n=8\) the number of primes in the range from \(1\) to \(8\) is \(4\) and is equal to \(\frac{1}{2}n\): but as \(n\) increases the number of new primes being less than the number of odd numbers must be less than \(\frac{1}{2}n\).

Hence if \(n>7\) and \(m>n^2\),
\[F(m,n)>m^{n-\nu}>(n^2)^{\frac{1}{2}n}>n^n>1.2.3\ldots n.\]

This result enables us to prove that the theorem is true when
\[13<n<3000.\]

The theorem it will be borne in mind is true if some prime number occurs in the sequence \(m+1\), \(m+2\), \(\ldots\), \(m+n\), or in other words if the above sequence does not consist exclusively of composite numbers. But \NFolio{S4}{692}Dr Glaisher has found\Fn{See table at the end of this section.} that the highest sequence of composite numbers within the first \(9000000\) contains only \(153\) terms, namely, the sequence \(4652354\) to \(4652506\) (both inclusive). Hence if the theorem is not true when \(n<3000\), in which case \(n^2+n<9000000\), we must have \(n=\) or \(<153\), and there ought to be a sequence of \(n\) composite numbers in which the first term is less than \((153)^2\) which is \(23409\). But the longest sequence of composite numbers under \(23409\) is that which extends from \(19610\) to \(19660\) containing \(51\) terms, the square of \(51\) is \(2601\) and the longest sequence under this number is that which extends from \(1328\) to \(1360\) comprising \(33\) terms. The square of \(33\) is \(1089\), the longest sequence below which is from \(888\) to \(906\) comprising \(19\) terms: the square of \(19\) is \(361\), the longest sequence below which stretches from \(114\) to \(126\) comprising \(13\) terms. Hence the theorem is true for all values of \(n\) not greater than \(3000\) and not less than \(13\).

It is easy to show that the theorem is true for all values of \(n\) not greater than \(13\).

(1) Suppose \(n=13\), which gives \(\nu=6\).

The theorem must be true when \(m\) is taken so great that
\[\begin{aligned}&(m+1)(m+2)(m+3)(m+4)(m+5)(m+6)(m+7)\\&>1.2.3.4.5.6.7.8.9.10.11.12.13,\end{aligned}\]
which is easily seen to be satisfied when \(m=\) or \(>100\).

But there is no sequence of \(13\) composite numbers till we come to the sequence \(114\) to \(126\), so that when \(m<100\) the theorem must be true as well as when \(m=\) or \(>100\).

(2) Suppose \(n=11\), for which value of \(n\), \(\nu=5\).

The theorem is true if
\[\begin{aligned}&(m+1)(m+2)(m+3)(m+4)(m+5)(m+6)\\&>1.2.3.4.5.6.7.8.9.10.11,\end{aligned}\]
which is obviously satisfied as before when \(m=100\), but there is no sequence of \(11\) which precedes the sequence before named from \(114\) to \(126\). Hence the theorem is true generally for \(n=11\).

When \(n=7\), \(\nu=4\) and the theorem is true for all values of \(m\) which make
\[(m+1)(m+2)(m+3)>1.2.3.4.5.6.7,\text{ that is, }>5040,\]
which is obviously the case if \(m=\) or \(>20\), but there is no sequence of \(7\) composite numbers till we come to \(89\) to \(97\)\Sic{485}. Hence the theorem is proved for \(n=7\).

When \(n=5\), \(\nu=3\) and the condition of the theorem is satisfied if
\[(m+1)(m+2)>2.3.4.5,\text{ that is, }>120,\] \NFolio{S4}{693}as is the case if \(m=\) or \(>10\), but the first composite sequence of \(5\) terms is \(24\) to \(28\). In like manner when \(n=3\), \(\nu=2\) and the theorem is true when \(m+1=\) or \(>1.2.3\), that is, \(m=\) or \(>5\), but \(8\), \(9\), \(10\) is the first composite sequence of \(3\) terms. Similarly, when \(n=2\), \(\nu=1\) and the condition \(m+1=\) or \(>2\) is necessarily satisfied since \(m=\) or \(>n\) by hypothesis.

Finally, the theorem is obviously true when \(n=1\), because \(m+1\), whatever \(m\) may be, contains a factor greater than \(1\).

Being true for the prime numbers not exceeding \(13\), the slightest consideration will serve to prove that, as previously remarked in a footnote, it must be true \emph{à fortiori} for all the composite numbers between them. Hence the theorem is verified for all values of \(n\) not greater than \(3000\), and it only remains to establish it for values of \(n\) exceeding that limit.

To prove it for this case we must begin with finding a superior limit to \(\nu\), when \(n>3000\), under the convenient form of a multiple of \(\frac{n}{\log n}\).

If we multiply together the first \(9\) prime numbers from \(2\) to \(23\) and divide their product by that of the natural numbers up to \(9\) increased in the ratio of \(1\) to \(2^9\), the quotient will be found to exceed unity; and since the following primes are all more than twice the corresponding natural numbers, if we denote by \(p_1\), \(p_2\), \(p_3\), \(\ldots\), the prime numbers \(2\), \(3\), \(5\), \(\ldots\), we must have
\[p_1.p_2.p_3\ldots p_\nu>2^\nu(1.2.3\ldots\nu),\]
(provided that \(\nu>22\), as is the case if \(n=\) or \(>89\)), or
\[\log(1.2.3\ldots\nu)+(\log 2)\nu<\log(p_1.p_2.p_3\ldots p_\nu).\]

But by Stirling's theorem (Serret, \emph{Cours d'Alg. Sup.}, ed. 4, vol. \textsc{ii}. p. 226),
\[\nu\log\nu-\nu-\frac{1}{2}\log\nu+\frac{1}{2}\log 2\pi<\log(1.2.3\ldots\nu),\]
and by Tchebycheff's theorem (Serret, vol. \textsc{ii}. p. 236)\Fn{For greater simplicity I have left out the term \(-An^{\frac{1}{2}}\), and thereby \emph{increased} the superior limit.},
\[\log(p_1.p_2.p_3\ldots p_\nu)<n',\]
where
\[n'=\frac{6}{5}An+\frac{5}{4\log 6}(\log n)^2+\frac{5}{2}\log n+2,\text{ and }A=\cdot921292\ldots.\]

Hence
\[(\log\nu)(\nu-\frac{1}{2})-(1-\log 2)(\nu-\frac{1}{2})+(\frac{1}{2}\log 2\pi-\frac{1}{2}\log\frac{1}{2}e)<n',\]
and \emph{à fortiori}
\[\log(\nu-\frac{1}{2})(\nu-\frac{1}{2})-(\log\frac{1}{2}e)(\nu-\frac{1}{2})<n',\]
or
\[\frac{2}{e}(\nu-\frac{1}{2})\log\left\{\frac{2}{e}(\nu-\frac{1}{2})\right\}<\frac{2}{e}n'.\]

Hence, if we write
\[\mu\log\mu=\frac{2}{e}n'=n_1\]
we shall have
\[\nu-\frac{1}{2}<\frac{1}{2}e\mu.\]

\NFolio{S4}{694}But
\[\mu=\frac{n_1}{\log\mu},\]
and therefore
\[\log\mu=\log n_1-\log\log\mu=\log n_1-\log(\log n_1-\log\log\mu)>\log n_1-\log\log n_1.\]

Hence
\[\begin{aligned}\mu&<\frac{n_1}{\log n_1-\log\log n_1}\\&<\frac{2}{e}\frac{n'}{\log n'-\log\log n'+\log\frac{2}{e}}\end{aligned}\]
and
\[\nu<\frac{1}{2}+\frac{n'}{\log n'-\log\log n'-(1-\log 2)}\FnM{en445}.\]\FnT{en445}{From this it will be seen that the asymptotic ratio of \(\nu\) to \(\frac{n}{\log n}\) is less than the asymptotic ratio which any superior limit to the sum of the logarithms of the primes not exceeding \(n\) bears to \(n\): this perhaps is a new result, at all events it is not to be found in Serret nor indeed is it wanted for Tchebycheff's proof of the famous postulate which Serret has so lucidly expounded. The correlative theorem that the asymptotic ratio of \(\nu\) to \(\frac{n}{\log n}\) is always \emph{greater} than the asymptotic ratio which any \emph{inferior} limit to the sum aforesaid bears to \(n\) is of course an obvious and familiar fact.}

Hence, observing that \(\frac{1}{u}\), \(\frac{\log u}{u}\), \(\frac{(\log u)^2}{u}\), \(\frac{\log\log u}{\log u}\) \emph{all} decrease as the denominators increase (provided as regards the second of these fractions that \(u>e\), as regards the third that \(u>e^2\), and as regards the fourth that \(u>e^e\)), we may find a superior limit to \(\nu\) in the case before us, where \(n>3000\), by writing in the numerator of \(\nu-\frac{1}{2}\),
\[\frac{(\log 3000)^2}{3000}n,\quad\frac{\log 3000}{3000}n,\quad\frac{2}{3000}n,\]
for
\[(\log n)^2,\quad\log n,\quad 2,\]
and in its denominator, first, \(\log n-\log\log n\) for \(\log n'-\log\log n'\), and then
\[\frac{\log\log 3000}{\log 3000}\log n\text{ and }\frac{1-\log 2}{\log 3000}\log n,\]
for
\[\log\log n\text{ and }1-\log 2\text{ respectively.}\]

Making the calculations it will be found that we shall get
\[\nu-\frac{1}{2}<1\cdot606\frac{n}{\log n}.\]

With the aid of this limit it will now be easy to prove the truth of the theorem when \(n=\) or \(>3000\).

Let us suppose \(n=\) or \(>3000\).

(1) Suppose \(m<2n\), then \(m+n>\frac{3}{2}m\) and the theorem will be proved for this case, if it can be shown that in the range of numbers from \(m\) to \(\frac{3}{2}m\), there is at least one prime number when \(m=\) or \(>3000\).

\NFolio{S4}{695}This will be the case (Serret, vol. \textsc{ii}. p. 239), if (on that supposition) \(\frac{5}{6}.\frac{3}{2}n-n\Sic{486}\), that is, if
\[\frac{n}{4}>2\surd(\frac{3}{2}n)+\frac{25(\log\frac{3}{2}n)^2}{16A\log 6}+\frac{125}{24A}(\log\frac{3}{2}n)+\frac{25}{6A},\]
where \(A=\cdot92129202\ldots\).

But when \(n=3000\), it will be found that the terms on the second side of the inequality are respectively less than
\[134\cdot1641,\quad 66\cdot9773,\quad 47\cdot5546,\quad 4\cdot5227,\]
whose sum is less than \(750\).

Hence, the inequality is satisfied, and accordingly the theorem is true when \(m<2n\) and \(n\) is equal to or \emph{greater} than \(3000\); for when \(n\) satisfies that condition the derivative in respect to \(n\) of the right-hand side of the above inequality will be always less than \(\frac{1}{4}\).

(2) Suppose \(m=\) or \(>2n\), then it is only necessary to prove that
\[\log(2n+1)(2n+2)\ldots(3n-\nu)>\log(1.2.3\ldots n),\]
or, what is the same thing, that
\[\log\{1.2.3.4\ldots(3n-\nu)\}>\log(1.2.3\ldots n)+\log(1.2.3\ldots 2n),\]
\(\nu\) being the number of primes not greater than \(n\), and \(n\) being at least \(3000\).

Call the two sides of the inequality \(P\) and \(Q\). Then (Serret, vol. \textsc{ii}. p. 226)
\[\begin{aligned}P&>\log\surd(2\pi)+(3n-\nu)\log(3n-\nu)-(3n-\nu)-\frac{1}{2}\log(3n-\nu)\\&>\log\surd(2\pi)+(3n-\nu)\log 3n+(3n-\nu)\log\left(1-\frac{\nu}{3n}\right)-3n+\nu-\frac{1}{2}\log 3n\\&>\log\surd(2\pi)+3(\log n)n+(3\log 3-3)n-(\log n)\nu\\&\quad+(1-\log 3)\nu-\frac{1}{2}\log 3-\frac{1}{2}\log n-\nu,\end{aligned}\]
for
\[-(3n-\nu)\log\left(1-\frac{\nu}{3n}\right)=\nu\left\{1-\frac{1}{2}\left(\frac{\nu}{3n}\right)-\frac{1}{6}\left(\frac{\nu}{3n}\right)^2-\frac{1}{12}\left(\frac{\nu}{3n}\right)^3-\ldots\right\}<\nu.\]

On the other hand,
\[\begin{aligned}Q&<\log\surd(2\pi)+n\log n-n+\frac{1}{2}\log n+\frac{1}{12}\\&\quad+\log\surd(2\pi)+2n\log 2n-2n+\frac{1}{2}\log 2n+\frac{1}{12}\\&<\{2\log\surd(2\pi)+\frac{1}{2}\log 2+\frac{1}{6}\}+3(\log n)n+(2\log 2-3)n+\log n.\end{aligned}\]

Hence
\[\begin{aligned}P-Q&>(3\log 3-2\log 2)n-(\log n)\nu-\frac{3}{2}\log n-(\log 3)\nu-\{\frac{1}{2}\log(12\pi)+\frac{1}{6}\}\\&>(3\log 3-2\log 2)n-\log n(\nu-\frac{1}{2})\\&\quad-2\log n-\log 3(\nu-\frac{1}{2})-\{\frac{1}{2}\log(36\pi)+\frac{1}{6}\}\end{aligned}\]
where \(\nu-\frac{1}{2}<1\cdot606\frac{n}{\log n}\).

\NFolio{S4}{696}But
\[3\log 3-2\log 2=1\cdot9095415>1\cdot909.\]

Hence\Fn{It will now be seen why I take separately the two cases of \(m\) greater and \(m\) less than \(2n\). If we were to take \emph{simpliciter} \(m=\) or \(>n\) and were to attempt to prove \[\log\{1.2.3\ldots(2n-\nu)\}>2\log(1.2.3\ldots n)\] the inferior limit to the difference between these two quantities would then have for its principal term, not \((3\log 3-2\log 2-1\cdot606)n\) but \((2\log 2-1\cdot606)n\), which would be \emph{negative}.\NPar Of course there is no special reason except of convenience (in dealing with an integer instead of a fraction) for making \(2n\) the dividing point between the two suppositions separately considered in the text; \(\kappa n\) where \(\kappa\) as far as regards the second inequality does not fall short of some certain limit, would have served as well: this inferior limit to \(\kappa\) would be some quantity a little greater (how much exactly would have to be found by trial) than the quantity \(\theta\) which makes \(\theta\log\theta-(\theta-1)\log(\theta-1)\) equal to the coefficient of \(\frac{n}{\log n}\) in the superior limit to \(\nu\). As regards the first inequality \(\kappa\) would have to be a quantity somewhat less (how much less to be found by trial) than the quantity \(\eta\) which makes \(\frac{\eta+1}{\eta}=\frac{6}{5}\), that is, \(\eta=5\). This is on the supposition made throughout of using Tchebycheff's own limits, but if we use the more general, but less compact, limits indicated in my paper in vol. \textsc{iv}. of the \emph{American Journal of Mathematics}, any fraction not less than \(\frac{6}{5}\) and not so great as \(\frac{59595}{51072}\) would take the place of \(\frac{6}{5}\), and the extreme value of \(\eta\) would be \(\frac{51072}{8523}\), which is a trifle under \(6\). By a judicious choice of the value given to \(\kappa\), a value of \(n\) could be found considerably less than \(3000\), which would satisfy both inequalities, and this in the absence of Dr Glaisher's table would have been a matter of some practical importance, but is of next to none when we have that table to draw upon. How low down in the scale of number, \(n\) may be taken, without interruption of the existence of the fundamental inequality for the minimum value of \(n\) in the case treated of in this section, it has not been necessary for the purpose in hand to ascertain. That it holds good for all values of \(n\) above a certain limit follows from the fact that \(2\log 2\) is greater than the coefficient of the leading term in the superior functional limit to the sum of the logarithms of the primes not greater than \(n\).}
\[P-Q>(\cdot303)n-(1\cdot606\log 3)\frac{n}{\log n}-2\log n-\{\frac{1}{2}\log(36\pi)+\frac{1}{6}\},\]
say \(P-Q>f(n)>0\) when \(n=3000\).

Also the derivative with respect to \(n\) of \((\log n)f(n)\) being
\[(\cdot303)(1+\log n)-1\cdot606\log 3-\frac{4\log n}{n}-\frac{\frac{1}{2}\log(36\pi)+\frac{1}{6}}{n},\]
\(P-Q\) will increase as \(n\) increases and will remain positive for all values of \(n\) superior to \(3000\).

Hence the theorem is true, whatever \(m\) may be, when \(n=\) or \(>3000\), and since it has been proved previously for the case of \(n<3000\), it is true universally.

I subjoin the valuable table, kindly communicated to me by Dr Glaisher, referred to in the text above.

\Head{\emph{Table of Increasing Sequences of Composite Numbers interposed between Consecutive Primes included in the first nine million numbers.}}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{|c|c|}\hline\text{Limits to sequence}&\text{Number of terms}\\\hline 7\text{ to }11&3\\23\text{ ,, }29&5\\89\text{ ,, }97&7\\113\text{ ,, }127&13\\523\text{ ,, }541&17\\887\text{ ,, }907&19\\1129\text{ ,, }1151&21\\1327\text{ ,, }1361&33\\9551\text{ ,, }9587&35\\15683\text{ ,, }15727&43\\19609\text{ ,, }19661&51\\31397\text{ ,, }31469&71\\155921\text{ ,, }156007&85\\373261\text{ ,, }373373&111\\492113\text{ ,, }492227&113\\1349533\text{ ,, }1349651&117\\1357201\text{ ,, }1357333&131\\2010733\text{ ,, }2010881&147\\4652353\text{ ,, }4652507&153\\\hline\end{array}\]\par\endgroup

\NFolio{S4}{697}The table is to be understood as follows. The lowest sequence of as many as \(3\) consecutive composite numbers is that included between \(7\) and \(11\): the lowest of as many as \(5\) is that included between \(23\) and \(29\), of as many as \(7\) that included between \(89\) and \(97\); between \(13\) and \(17\) there is a break---this indicates that the lowest sequence of as many as \(15\), or as many as \(17\) first occurs in the sequence of \(17\) interposed between \(523\), \(541\). Similarly the break between \(21\) and \(33\) indicates that the lowest sequence containing \(23\) or \(25\) or \(27\) or \(29\) or \(31\) or \(33\) terms first occurs in the sequence of \(33\) composite numbers interposed between the primes \(1327\), \(1361\).

It is also necessary to add that in the first nine million numbers there is no succession of \emph{more} than \(153\) consecutive composite numbers.

\Head{§ 3. \emph{Relating to irreducible arithmetical series in general}\Fn{An irreducible arithmetical series is one whose terms are prime to their common difference.}.}
Let \(P\) be a principal term quâ \(q\) in any \emph{irreducible} arithmetical series whose common difference is \(i\), \(N\) any other term greater or less than \(P\), and \(D\) their difference. If \(q\) is not prime to \(i\), no term in the series will be divisible by \(q\).

Just as in the case of a natural sequence when there is only one principal term in the series it may be shown that the index of \(D\) quâ \(q\) will be the same as that of \(N\); when there is more than one principal term it appears by the same reasoning as before that the index of \(N\) cannot be greater than that of \(D\): (it will not now necessarily be equal unless \(q\) is greater than the common difference \(i\)).

The index-sum quâ \(q\) is zero when \(q\) has a common measure with \(i\), and we may therefore consider only the case where \(q\) is relatively prime to \(i\): \NFolio{S4}{698}on this supposition, by virtue of what has been stated above, the index-sum quâ \(q\) of the series whose first term is \(m+i\), and number of terms \(n\), will be equal to or less than
\[\begin{aligned}&E\left(\frac{P-m-i}{iq}\right)+E\left(\frac{P-m-i}{iq^2}\right)+E\left(\frac{P-m-i}{iq^3}\right)+\ldots\\&+E\left(\frac{m+ni-P}{iq}\right)+E\left(\frac{m+ni-P}{iq^2}\right)+E\left(\frac{m+ni-P}{iq^3}\right)+\ldots;\end{aligned}\]
and therefore \emph{à fortiori}
\[\begin{aligned}&<\text{ or }=E\left(\frac{(n-1)i}{iq}\right)+E\left(\frac{(n-1)i}{iq^2}\right)+E\left(\frac{(n-1)i}{iq^3}\right)+\ldots\\&<\text{ or }=E\left(\frac{n}{q}\right)+E\left(\frac{n}{q^2}\right)+E\left(\frac{n}{q^3}\right)+\ldots,\end{aligned}\]
that is, not greater than the index-sum of \(2\), \(3\), \(\ldots\), \(n\) quâ \(q\).

Consequently, by the same reasoning as that employed in the last section, the theorem now to be proved, namely, that if \(m\) (prime to \(i\)) \(=\) or \(>n\), then \((m+i)(m+2i)\ldots(m+ni)\) must contain some one or more prime numbers greater than \(n\), must be true whenever
\[(m+i)(m+2i)(m+3i)\ldots\{m+(n-\nu_1)i\}>1.2.3\ldots n\tag{\(\Theta\)}\FnM{en447}\]\FnT{en447}{If it had been necessary the condition in the text might have been stated in the more stringent form that \emph{some aliquot part} of the factorial of \(n\) (namely, this factorial divested of all powers of prime numbers contained in \(i\)) would have to be greater than \[(m+i)(m+2i)\ldots\{m+(n-\nu_1)i\}\] if the theorem were not true for any specified values of \(m\), \(n\), \(i\).\NPar It will be noticed that when \(i\) is relatively prime to \(n\), \(\nu_1\) is less than \(\nu\) so that \(n-\nu_1>n-\nu\): some use will be made of the formula in the text when dealing with certain small values of \(n\) and \(m-n\) towards the end of the section.}
where \(\nu_1\) is the number of prime numbers not exceeding \(n\), and not contained in \(i\), and \emph{à fortiori} when for \(\nu_1\), we substitute, as for the present we shall do, \(\nu\) the \emph{entire} number of primes not greater than \(n\). This I term the \emph{fundamental inequality} for the general case now under consideration.

Suppose \(n=\) or \(>3000\). The logarithm of the first side of the fundamental inequality when we write \(\nu\) for \(\nu_1\) is obviously greater than the \(i\)th part of the logarithm of
\[(m+1)(m+2)\ldots(m+i)(m+i+1)\ldots\{m+(n-\nu)i\};\]
and the inequality (subject to certain suppositions) to be established will be satisfied, if on the same suppositions,
\[\frac{1}{i}\log[1.2.3\ldots\{m+(n-\nu)i\}]>\log(1.2.3\ldots n)+\frac{1}{i}\log(1.2.3\ldots m).\]

Suppose \(m=n\), and make
\[\begin{aligned}\log[1.2.3\ldots\{(i+1)n-i\nu\}]&=T,\\(i+1)\log(1.2.3\ldots n)&=U,\\F(n,i)&=T-U.\end{aligned}\]

\NFolio{S4}{699}Then
\[\begin{aligned}T>{}&\log\Sic{487}(2\pi)+\{(i+1)n-i\nu\}\log\{(i+1)n-i\nu\}\\&-\{(i+1)n-i\nu\}-\frac{1}{2}\log\{(i+1)n-i\nu\},\end{aligned}\]
\[U<(i+1)\log\surd(2\pi)+(i+1)n\log n-(i+1)n+\frac{1}{2}(i+1)\log n+\frac{1}{12}(i+1).\]

Hence
\[\begin{aligned}F(n,i)&>-i\log\surd(2\pi)+\{(i+1)n-i\nu\}\log\{(i+1)n\}\\&\quad+\{(i+1)n-i\nu\}\log\left\{1-\frac{i\nu}{(i+1)n}\right\}\\&\quad+i\nu-(i+1)n\log n-\frac{1}{2}\log\{(i+1)n-i\nu\}-\frac{1}{2}(i+1)\log n-\frac{1}{12}(i+1)\\&>\{(i+1)\log(i+1)\}n-i\log\{(i+1)n\}\nu-\frac{1}{2}\log\{(i+1)n\}-\frac{1}{2}(i+1)\log n\\&\quad-\frac{1}{2}i\log(2\pi)-\frac{1}{12}(i+1),\end{aligned}\]
that is
\[\begin{aligned}&>\{(i+1)\log(i+1)\}n-i\log\{(i+1)n\}\nu-\frac{1}{2}(i+2)\log n-\frac{1}{2}\log(i+1)\\&\quad-\frac{1}{2}i\log(2\pi)-\frac{1}{12}(i+1)\quad\text{(H)},\end{aligned}\]
so that when \(n>3000\) and consequently \(\nu<\frac{1}{2}+(1\cdot606)\frac{n}{\log n}\), the inequality to be established will be true \emph{à fortiori} if
\[\begin{aligned}F(n,i)>{}&\left\{(i+1)\log(i+1)-(1\cdot606)i\left[1+\frac{\log(i+1)}{\log n}\right]\right\}n-(i+1)\log n\\&-[\frac{1}{2}(i+1)\log(i+1)+\frac{1}{2}\{i\log(2\pi)\}+\frac{1}{12}(i+1)].\end{aligned}\]

When \(i=1\) or \(2\) or \(3\) the coefficient of \(n\) is negative; consequently the limit to \(\nu\) before found is no longer applicable to bring out the desired result.

The case of \(i=1\) has been already disposed of; that of \(i=2\) may be disposed of, as I shall show, in a similar manner; when \(i=3\), I shall raise the limit \(n\) from \(3000\) to \(8100\) of which the logarithm is so near to \(9\) that it may, for the purpose of the proof in hand, be regarded as equal to \(9\) without introducing any error in the inequality to be established, as the error involved will only affect the result in a figure beyond the \(4\)th or \(5\)th place of decimals, whereas the inequality in question depends on figures in the first decimal place. When this is done the theorem will be in effect demonstrated for the case of \(i=3\) and \(n>8100\). For all values of \(n\) not greater than \(8100\) I shall be able to show that the fundamental inequality (\(\Theta\)) is satisfied by employing the actual value of \(\nu_1\) or \(\nu\) instead of a limiting value of the latter.

Thus the fundamental inequality will be shown to subsist for all values of \(n\) when \(i=3\) and \(m=n\), and \emph{à fortiori} therefore for all values of \(m\) and \(i\) \emph{not less} than \(n\) and \(3\) respectively.

\Head{\emph{Case of \(i=2\).}}
Suppose \(n=\) or \(>3000\), and take separately the cases \(m<\) or \(=2n\), \(m>2n\).

(1) Let \(m\) be not greater than \(2n\) so that \(m+2n\) is greater than \(2m-1\).

\NFolio{S4}{700}By hypothesis \(m\) must be odd, and by Bertrand's Postulate
\[m+2,\ m+3,\ m+4,\ \ldots,\ 2m,\]
and therefore
\[m+2,\ m+4,\ m+6,\ \ldots,\ (2m-1)\]
(seeing that the interpolated terms are all even) must contain a prime, and thus the first case is disposed of.

(2) Since the fundamental inequality has been shown to be satisfied when \(n>3000\), \(m>2n\), \(i=1\), it will \emph{à fortiori} be so when \(n>3000\), \(m>2n\), \(i=2\).

Hence the theorem is established for \(i=2\) when \(n>3000\). Finally as regards values of \(n\) inferior to \(3000\), the reasoning employed for the case of \(i=1\) applies \emph{à fortiori} to the case of \(i=2\).

To see this let us recall the first step of the reasoning applicable to the supposition of \(i=1\).

Because in the first nine million numbers there is no sequence of \(3000\) composite numbers, from Dr Glaisher's Table of Sequences (taken in conjunction with the fact that when \(m>n^2\), the theorem has been proved to be true whatever \(n\) may be), we were able to infer that it must be true when \(n\) does not exceed \(153\): in the present case, if the theorem were not true when \(3000>n>153\), there would be a sequence of \(153\) composite odd numbers and therefore of over \(305\) composite consecutive numbers in the first \(9000000\) numbers, whereas there are not more than \(153\), and so we may proceed step by step till we arrive at the conclusion that the theorem must be true when \(n>13\); and when \(n=13\), \(11\), \(7\), \(5\), \(3\), \(2\), \(1\) a like method of disproof (but briefer) will apply as for the case of \(i=1\).

\Head{\emph{Case of \(i=\) or \(>3\).}}
Let \(n=\) or \(>8100\). Then we may without ultimate error write
\[\nu-\frac{1}{2}<\frac{1\cdot1056+\frac{5}{4\log 6}\frac{81}{8100}+\frac{5}{2}\frac{9}{8100}+\frac{2}{8100}}{1-\frac{\log 9}{9}-\frac{1-\log 2}{9}}\frac{n}{\log n}<1\cdot546\frac{n}{\log n},\]
and accordingly
\[\begin{aligned}F(n,3)>{}&\left\{4\log 4-(3\times1\cdot546)\left(1+\frac{\log 4}{9}\right)\right\}n\\&-4\log n-(2\log 4+\frac{3}{2}\log 2\pi+\frac{1}{3})\end{aligned}\]
and
\[F(8100,3)>(5\cdot545-5\cdot352)(8100)-36-5\cdot863>0.\]

Hence the Fundamental Inequality is satisfied when \(n=\) or \(>8100\).

To prove that it is satisfied for values inferior to \(8100\), observe that by virtue of the formula (H) it will be so, \emph{ex abundantiâ}, for all values of \(n\) not \NFolio{S4}{701}less than \({}'n\) and not greater than \(n'\), provided that, calling \(n'_\nu\) the number of primes not exceeding \(n'\),
\[(5\cdot545){}'n-3\log(4n')n'_\nu-\frac{5}{2}\log n'-C>0,\]
where
\[C=\frac{1}{3}+\log 2+\frac{3}{2}\log(2\pi)=3\cdot783.\]

On trial it will be found that the above inequality is satisfied when we successively substitute for \({}'n\), \(n'\), and for \(n'_\nu\) (found from any Table for the enumeration of primes) the values given in the annexed table:
\[\begin{array}{|c|c|c|}\hline n'&n'_\nu&{}'n\\\hline 8100&1018&5725\\5724&753&4096\\4095&564&2967\\2966&427&2172\\2171&326&1604\\1603&252&1200\\1199&196&903\\902&154&687\\686&124&535\\534&99&415\\414&80&325\\324&66&260\\259&55&210\\209&46&171\\170&39&141\\140&34&111\\110&29&99\\98&25&84\\83&23&76\\75&21&68\\67&19&62\\61&18&57\\56&16&50\\49&15&46\\45&14&42\\41&13&39\\38&12&36\\35&11&32\\31&11&31\\30&10&30\\29&10&29\\\hline\end{array}\]

The fundamental theorem is therefore established when \(i>2\) for all values of \(n\) down to \(29\) inclusive.

It remains to consider the case where \(n\) is any prime number less than \(29\).

Calling \(\mu\) the difference between \(n\) and the number of primes (exclusive of \(1\)) not greater than \(n\), to
\[n=2,\ 3,\ 11,\ 17,\ 23\]
will correspond
\[\mu=1,\ 1,\ 6,\ 10,\ 14\] \NFolio{S4}{702}and for each combination of these corresponding numbers it will be found that
\[1.2.3\ldots n=\text{ or }<(n+3)(n+6)\ldots(n+3\mu).\]

Hence the theorem is proved for these values of \(n\), whatever \(n\Sic{488}\) may be, when \(i=\) or \(>3\). To
\[n=13,\quad n=19\]
corresponds
\[\mu=7,\quad\mu=11,\]
and for these combinations of \(n\) and \(\mu\) it will be found that
\[1.2.3\ldots n<(n+4)(n+7)\ldots(n+1+3\mu),\]
so that the theorem is true for
\[n=13,\ 19,\]
except in the case where
\[m=13,\ 19.\]

That it is true in these excepted cases follows from inspection of the series,
\[\begin{aligned}&16,\ 19,\ 22,\ 25,\ \text{\&c.},\\&22,\ 25,\ 28,\ 31,\ \text{\&c.},\end{aligned}\]
where \(19>13\), \(31>19\): or it might be proved, but more cumbrously, by the same method as that applied below to the only two values of \(n\) remaining to be considered, namely
\[n=5,\quad n=7,\]
for which we have respectively
\[\mu=2,\quad\mu=3.\]

If \(n=5\) and \(i\) has no common measure with \(2.3.4.5\), \(i\) must be not less than \(7\), but \(1.2.3.4.5<12.19\).

On the other hand, if \(i\) has a common measure with \(2.3.4.5\), then what we have called \(\nu_1\), in formula (\(\Theta\)), is less than \(\nu\), so that \(n-\nu_1>2\), but
\[1.2.3.4.5<8.11.14.\]

These two inequalities combined serve to prove that, whatever \(i\) may be, the inequality (\(\Theta\)) is satisfied, and the theorem is consequently proved for \(n=5\).

So again, when \(n=7\), if \(i\) has no common measure with \(2.3.4.5.6.7\) it must be \(11\) at least. In that case the inequality \(2.3.4.5.6.7<18.29.40\), and in the contrary case the inequality \(2.3.4.5.6.7<10.13.16.19\) serves to prove the theorem.

When \(n=1\) the truth of the theorem is obvious: hence combining the results obtained in this and the preceding section, it will be seen we have proved that whatever \(n\) and whatever \(i\) may be, provided that \(m\) is relatively prime to \(i\) and not less than \(n\), the product
\[(m+i)(m+2i)\ldots(m+ni)\] \NFolio{S4}{703}must contain some prime number by which \(2.3\ldots n\) is not divisible, and the wearisome proof is thus brought to a close. It will not surprise the author of it, if his work should sooner or later be superseded by one of a less piece-meal character---but he has sought in vain for any more compendious proof. He has not thought it necessary to produce the figures or refer in detail to the calculations giving the numerical results inserted in various places in the text: had he done so the number of pages, already exceeding what he had any previous idea of, would probably have been more than doubled\Fn{The author was wandering in an endless maze in his attempts at a general proof of his theorem, until in an auspicious hour when taking a walk on the Banbury road (which leads out of Oxford) the Law of Ademption flashed upon his brain: meaning thereby the law (the nerve, so to say, of the preceding investigation) that \emph{if all the terms of a natural arithmetical series be increased by the same quantity so as to form a second such series, no prime number can enter in a higher power as a factor of the product of the terms of this latter series, when a suitable term has been} taken away \emph{from it, than the highest power in which it enters as a factor into the product of the terms of the original series.} \NPar In Part II. I shall be able to apply the same method to demonstrate a theorem showing that it is always possible to split up an infinite arithmetical series, if not in the general case, at least for certain values of the common difference, into an infinite number of successive finite and determinable segments such that one or more primes shall be found in each such segment: a theorem which is, so to say, Dirichlet's theorem on arithmetical progressions cut up into slices. \NPar The whole matter is thus made to rest on an elementary fundamental \emph{equality} (Tchebycheff's) which, with the aid of an application of Stirling's theorem, leads (as the former has so admirably shown) \emph{inter alia} to a superior limit to the sum of the logarithms of the primes not exceeding a given number, from which as has been seen in § 2, a superior limit may be deduced to the number of such primes. With the aid of this last limit together with an elementary fundamental \emph{inequality} and a \emph{renewed} application of Stirling's theorem, all my results are made to flow. Thus a theorem of pure form is brought to depend on considerations of greater and less, or as we may express it, Quality is made to stoop its neck to the levelling yoke of Quantity. \NPar Long and vain were my previous efforts to make the desired results hinge upon the properties of transposed Eratosthenes' scales: now we may hope to reverse the process and compel these scales to reveal the secret of their laws under the new light shed upon them by the successful application of the Quantitative method.}.

\ShortRule
\Head{PART II\Fn{I ought to have stated that the theorem contained in section 2 of Part I. originally appeared in the form of a question (No. 10951) in the \emph{Educational Times} for April of this year.}.}
\Head{\emph{Explicit Primes.}}
In this part I shall consider the asymptotic limits to the number of primes of certain \emph{irreducible} linear forms \(mz+r\) comprised between a number \(x\) and a given fractional multiple thereof \(kx\), the method of investigation being such that the asymptotic limits determined will be unaffected by the value of \(r\), and will be the same for all values of \(m\) which \NFolio{S4}{704}have the same totient. The simplest case, and the foundation of all that follows, is that in which \(k=0\) and \(m=2\): this will form the subject of the ensuing chapter which may be regarded as a supplement to Tchebycheff's celebrated memoir of 1850\Fn{Published in the \emph{St Petersburg Transactions} for 1854.}, and as superseding my article thereon in vol. \textsc{iv}. of the \emph{Amer. Math. Journ.}.

\Head{CHAPTER I.}
\Head{\textsc{on the asymptotic limits to the number of primes inferior to a given number.}}
§ 1. \emph{Crude determination of the asymptotic limits.}

Call the sum of the logarithms of primes not exceeding \(x\) (any real positive quantity) the prime-number-logarithmic sum, or more briefly the prime-log-sum to \(x\), and the sum of such sums to \(x\) and all its positive integer roots the prime-log-sum-sum, which in Serret is called \(\psi(x)\).

Then it follows from elementary arithmetical principles that the sum of this sum-sum to \(x\) and all its aliquot parts, that is
\[\psi(x)+\psi\left(\frac{x}{2}\right)+\psi\left(\frac{x}{3}\right)+\ldots,\]
which we may call the natural series of sum-sums and denote by \(T(x)\), is identical with the logarithm of the factorial of the highest integer not exceeding \(x\), and accordingly from Stirling's theorem may be shown to have for its asymptotic limit \(x\log x-x\), the superior and inferior limits being this quantity with a residue which, as well for the one as for the other, is a known linear function of \(\log x\). Serret, vol. \textsc{ii}. p. 226.

If now we take two sets of positive integers,
\[p, p', p'', \ldots; q, q', q'', \ldots,\]
together forming what may be termed a \emph{harmonic scheme}, meaning thereby that the sum of the reciprocals of the numbers in the two sets is the same, and extend the \(T\) series over \(x\) divided by the respective numbers in each set and take the difference between the two sums thus obtained, there will result a new series of the form
\[\sum_{n=1}^{n=\infty}f(n)\psi\left(\frac{x}{n}\right),\]
of which the asymptotic limit will be \(x\) multiplied by
\[\Sigma\frac{\log p}{p}-\Sigma\frac{\log q}{q},\]
and the value of \(f(n)\) will be
\[\Sigma\frac{n}{p:}-\Sigma\frac{n}{q:},\] \NFolio{S4}{705}where, in general, \(\frac{n}{t:}\) means 1 or 0 according as \(n\) does or does not contain \(t\), or in other words the “denumerant” of the equation \(ty=n\).

I shall call the \(p\)'s and \(q\)'s the \emph{stigmata} of the scheme:
\[\Sigma\frac{\log p}{p}-\Sigma\frac{\log q}{q}\]
the stigmatic multiplier, and the new series in \(\psi(x)\) a stigmatic series of sum-sums (obtained, it will be noticed, by a four-fold process of summation---namely, two infinite and two finite summations).

It is possible, in general (as will hereafter appear), to deduce from the asymptotic value of a stigmatic series of sum-sums, superior and inferior asymptotic limits to the sum-sum itself. The \emph{asymptotic} limits to the simple sum will then be the same as those last named (Serret, vol. \textsc{ii}. p. 236, formulae (8) and (9)\Fn{The fourth edition, 1879, of Serret's \emph{Cours d'Algèbre Supérieure} is referred to here and throughout the paper.}) and will be multiples of \(x\): dividing these respectively by \(\log x\), we obtain superior and inferior asymptotic limits to the number of primes not exceeding \(x\) (\emph{Messenger}, May 1891, p. 9, footnote).

It is obviously simplest always to take unity as one of the stigmata; those employed by Tchebycheff are 1, 30; 2, 3, 5; this \emph{scheme} as I term it leads to the relation
\[\begin{aligned} &\psi\left(\frac{x}{1}\right)-\psi\left(\frac{x}{6}\right)+\psi\left(\frac{x}{7}\right)-\psi\left(\frac{x}{10}\right)+\psi\left(\frac{x}{11}\right)-\psi\left(\frac{x}{12}\right) \\ &+\psi\left(\frac{x}{13}\right)-\psi\left(\frac{x}{15}\right)+\psi\left(\frac{x}{17}\right)-\psi\left(\frac{x}{18}\right)+\psi\left(\frac{x}{19}\right)-\psi\left(\frac{x}{20}\right) \\ &+\psi\left(\frac{x}{23}\right)-\psi\left(\frac{x}{24}\right)+\psi\left(\frac{x}{29}\right)-\psi\left(\frac{x}{30}\right) \\ &+\ldots \\ &=(\frac{1}{2}\log 2+\frac{1}{3}\log 3+\frac{1}{5}\log 5-\frac{1}{30}\log 30)x+\FnM{en448}, \end{aligned}\]\FnT{en448}{The \(+\) is used to denote that a quantity is omitted of inferior \emph{order} of magnitude to \(x\). The strict interpretation of the “relation” is that the sum of the stigmatic series less the stigmatic multiplier into \(x\) is intermediate to two known linear functions of \(\log x\).}
the series extending to infinity but consisting of repetitions (with a difference) of the above period, obtained by adding for the second period 30, for the third period 60, for the fourth period 90, and so on, to each denominator in the period set out. We may call this a period of 30 terms in which the coefficients are \(+1\), \(0\), or \(-1\). So, in general, whatever the stigmata may be, the stigmatic series will consist of periods of terms in each of which the total number of terms will be the least common multiple of the stigmata. \NFolio{S4}{706}Thus, for example, the schemes 1; 2, 2 and 1, 6; 2, 3, 3 would give rise to the relations
\[\begin{aligned} &\psi(x)-\psi\left(\frac{x}{2}\right)+\psi\left(\frac{x}{3}\right)-\psi\left(\frac{x}{4}\right)+\psi\left(\frac{x}{5}\right)-\psi\left(\frac{x}{6}\right)+\ldots \\ &=(\frac{1}{2}\log 2+\frac{1}{2}\log 2)x+=(\log 2)x+\ldots, \\ &\psi(x)-\psi\left(\frac{x}{3}\right)+\psi\left(\frac{x}{5}\right)-\psi\left(\frac{x}{6}\right)+\psi\left(\frac{x}{7}\right)-\psi\left(\frac{x}{9}\right)+\psi\left(\frac{x}{11}\right)-\psi\left(\frac{x}{12}\right)+\ldots \\ &=(\frac{1}{2}\log 2+\frac{2}{3}\log 3-\frac{1}{6}\log 6)x+=(\frac{1}{3}\log 2+\frac{1}{2}\log 3)x+\ldots \end{aligned}\]
of which the periods are 2 and 6 respectively.

The three schemes above given, whose keys, so to say, are 2, 3, 5 respectively (these being the highest prime numbers contained in the stigmata), possess the property that their effective coefficients are alternately plus and minus 1, and, in consequence thereof, we may \emph{immediately} deduce from them asymptotic limits superior and inferior to the logarithmic sum-sum \(\psi(x)\).

Thus, calling the stigmatic multipliers in the three cases
\[St_2, St_3, St_5,\]
we obtain as limits to the coefficient of \(x\) in \(\psi(x)\),
\[\begin{array}{cccccccl} & St_2 & \text{and} & 2St_2 & \text{from} & \text{the} & \text{first,} \\ & St_3 & \text{„} & \frac{3}{2}St_3 & \text{„} & \text{„} & \text{second,} \\ \text{and} & St_5 & \text{„} & \frac{6}{5}St_5 & \text{„} & \text{„} & \text{third scheme.} \end{array}\]

(Compare Serret, pp. 233, 234, where the \(A\) is the present \(St_5\).)

The three pairs of limits will thus be
\[\begin{aligned} &\cdot 6931472 : 1\cdot 3862944, \\ &\cdot 7803552 : 1\cdot 1705328, \\ &\cdot 9212920 : 1\cdot 1055504, \end{aligned}\]
which are in regular order of closer and closer propinquity to unity on each side of it\Fn{Mr Hammond has noticed that the harmonic scheme 1, 12; 2, 3, 4 will also give rise to a stigmatic series in which the effective terms are alternately positive and negative units, namely, \[\psi(x)-\psi\left(\frac{x}{4}\right)+\psi\left(\frac{x}{5}\right)-\psi\left(\frac{x}{6}\right)+\psi\left(\frac{x}{7}\right)-\psi\left(\frac{x}{8}\right)+\psi\left(\frac{x}{11}\right)-\psi\left(\frac{x}{12}\right)+\psi\left(\frac{x}{13}\right)-\psi\left(\frac{x}{16}\right)+\ldots,\] the stigmatic multiplier corresponding to which, say \(St_{12}\), is \(\cdot 8522758\ldots\), and therefore will furnish the asymptotic coefficients \(St_{12}\) and \(\frac{4}{3}St_{12}\), that is, \(\cdot 8522758\ldots\) and \(1\cdot 1363687\ldots\).}.

The question then arises can no further schemes be discovered which will enable us to bring the asymptotic coefficients still nearer to this empirical limit\Fn{The true asymptotic limit to the number of primes below \(x\) being according to Legendre's empirical rule \(\frac{x}{\log x}\), the asymptotic value of \(\psi(x)\) should presumably be \(x\).}?

\NFolio{S4}{707}It would, I believe, be perfectly futile to seek for stigmatic schemes, involving higher prime numbers than 5, that should give rise to stigmatic series of sum-sums in which the successive coefficients should be alternately positive and negative unity, as in the above instances, but this although a sufficient is not a necessary condition in order that limits to a sum-sum may be capable of being extracted from the known limits to the sum of a series of such sum-sums.

This will be most easily explained by actually exhibiting a new scheme which is effective to the end in view, and showing why it is so.

Such a scheme is 1, 6, 70; 2, 3, 5, 7, 210, which, it will be observed, satisfies the necessary \emph{harmonic} condition: for we have
\[\begin{aligned} &1+\frac{1}{6}+\frac{1}{70}=\frac{210+35+3}{210}=\frac{248}{210}, \\ &\frac{1}{2}+\frac{1}{3}+\frac{1}{5}+\frac{1}{7}+\frac{1}{210}=\frac{105+70+42+30+1}{210}=\frac{248}{210}. \end{aligned}\]

The \emph{stigmatic multiplier} is here
\[\frac{1}{2}\log 2+\frac{1}{3}\log 3+\frac{1}{5}\log 5+\frac{1}{7}\log 7+\frac{1}{210}\log 210-\frac{1}{6}\log 6-\frac{1}{70}\log 70=\cdot 9787955,\]
which I shall call \(D\).

The stigmatic series arranged in sets in two different ways then becomes as a first arrangement
\[\begin{aligned} &\psi(x)-\psi\left(\frac{x}{10}\right): \\ &+\psi\left(\frac{x}{11}\right)+\psi\left(\frac{x}{13}\right)-\psi\left(\frac{x}{14}\right)-\psi\left(\frac{x}{15}\right); +\psi\left(\frac{x}{17}\right)+\psi\left(\frac{x}{19}\right) \\ &-\psi\left(\frac{x}{20}\right)-\psi\left(\frac{x}{21}\right); +\psi\left(\frac{x}{23}\right)-\psi\left(\frac{x}{28}\right); +\psi\left(\frac{x}{29}\right)-\psi\left(\frac{x}{30}\right); \\ &+\psi\left(\frac{x}{31}\right)-\psi\left(\frac{x}{35}\right); +\psi\left(\frac{x}{37}\right)-\psi\left(\frac{x}{40}\right); +\psi\left(\frac{x}{41}\right)-\psi\left(\frac{x}{42}\right); \\ &+\psi\left(\frac{x}{43}\right)-\psi\left(\frac{x}{45}\right); +\psi\left(\frac{x}{47}\right)-\psi\left(\frac{x}{50}\right); +\psi\left(\frac{x}{53}\right)-\psi\left(\frac{x}{56}\right); \\ &+\psi\left(\frac{x}{59}\right)-\psi\left(\frac{x}{60}\right); +\psi\left(\frac{x}{61}\right)-\psi\left(\frac{x}{63}\right); +\psi\left(\frac{x}{67}\right)-\psi\left(\frac{x}{70}\right); \\ &+\psi\left(\frac{x}{71}\right)+\psi\left(\frac{x}{73}\right)-\psi\left(\frac{x}{75}\right)+\psi\left(\frac{x}{79}\right)-\psi\left(\frac{x}{80}\right)+\psi\left(\frac{x}{83}\right) \\ &-\psi\left(\frac{x}{84}\right)+\psi\left(\frac{x}{89}\right)-\psi\left(\frac{x}{90}\right)+\psi\left(\frac{x}{97}\right)-\psi\left(\frac{x}{98}\right)-\psi\left(\frac{x}{100}\right); \\ &+\psi\left(\frac{x}{101}\right)+\psi\left(\frac{x}{103}\right)-\psi\left(\frac{x}{105}\right)-\psi\left(\frac{x}{105}\right); +\psi\left(\frac{x}{107}\right) \end{aligned}\]
\NFolio{S4}{708}\[\begin{aligned} &+\psi\left(\frac{x}{109}\right)-\psi\left(\frac{x}{110}\right)-\psi\left(\frac{x}{112}\right); +\psi\left(\frac{x}{113}\right)-\psi\left(\frac{x}{120}\right); \\ &+\psi\left(\frac{x}{121}\right)-\psi\left(\frac{x}{126}\right); +\psi\left(\frac{x}{127}\right)-\psi\left(\frac{x}{130}\right); +\psi\left(\frac{x}{131}\right) \\ &-\psi\left(\frac{x}{135}\right); +\psi\left(\frac{x}{137}\right)+\psi\left(\frac{x}{139}\right)-\psi\left(\frac{x}{140}\right)+\psi\left(\frac{x}{143}\right) \\ &-\psi\left(\frac{x}{147}\right)+\psi\left(\frac{x}{149}\right)-\psi\left(\frac{x}{150}\right)+\psi\left(\frac{x}{151}\right)-\psi\left(\frac{x}{154}\right) \\ &+\psi\left(\frac{x}{157}\right)-\psi\left(\frac{x}{160}\right)+\psi\left(\frac{x}{163}\right)-\psi\left(\frac{x}{165}\right)+\psi\left(\frac{x}{167}\right) \\ &-\psi\left(\frac{x}{168}\right)+\psi\left(\frac{x}{169}\right)-\psi\left(\frac{x}{170}\right)+\psi\left(\frac{x}{173}\right)-\psi\left(\frac{x}{175}\right) \\ &+\psi\left(\frac{x}{179}\right)-\psi\left(\frac{x}{180}\right)+\psi\left(\frac{x}{181}\right)-\psi\left(\frac{x}{182}\right)+\psi\left(\frac{x}{187}\right) \\ &-\psi\left(\frac{x}{189}\right)-\psi\left(\frac{x}{190}\right); +\psi\left(\frac{x}{191}\right)+\psi\left(\frac{x}{193}\right)-\psi\left(\frac{x}{195}\right) \\ &-\psi\left(\frac{x}{196}\right); +\psi\left(\frac{x}{197}\right)+\psi\left(\frac{x}{199}\right)-\psi\left(\frac{x}{200}\right)+\psi\left(\frac{x}{209}\right) \\ &-\psi\left(\frac{x}{210}\right)-\psi\left(\frac{x}{210}\right); +\psi\left(\frac{x}{211}\right)-\psi\left(\frac{x}{220}\right); \\ &\ldots \\ &\ldots \end{aligned}\]
the correlative arrangement being
\[\begin{aligned} &\psi(x)-\psi\left(\frac{x}{10}\right)+\psi\left(\frac{x}{11}\right)+\psi\left(\frac{x}{13}\right): \\ &-\psi\left(\frac{x}{14}\right)-\psi\left(\frac{x}{15}\right)+\psi\left(\frac{x}{17}\right)+\psi\left(\frac{x}{19}\right); -\psi\left(\frac{x}{20}\right)-\psi\left(\frac{x}{21}\right) \\ &+\psi\left(\frac{x}{23}\right)-\psi\left(\frac{x}{28}\right)+\psi\left(\frac{x}{29}\right)-\psi\left(\frac{x}{30}\right)+\psi\left(\frac{x}{31}\right)-\psi\left(\frac{x}{35}\right) \\ &+\psi\left(\frac{x}{37}\right)-\psi\left(\frac{x}{40}\right)+\psi\left(\frac{x}{41}\right)-\psi\left(\frac{x}{42}\right)+\psi\left(\frac{x}{43}\right)-\psi\left(\frac{x}{45}\right) \\ &+\psi\left(\frac{x}{47}\right)-\psi\left(\frac{x}{50}\right)+\psi\left(\frac{x}{53}\right)-\psi\left(\frac{x}{56}\right)+\psi\left(\frac{x}{59}\right)-\psi\left(\frac{x}{60}\right) \\ &+\psi\left(\frac{x}{61}\right)-\psi\left(\frac{x}{63}\right)+\psi\left(\frac{x}{67}\right)-\psi\left(\frac{x}{70}\right)+\psi\left(\frac{x}{71}\right)+\psi\left(\frac{x}{73}\right); \\ &-\psi\left(\frac{x}{75}\right)+\psi\left(\frac{x}{79}\right); -\psi\left(\frac{x}{80}\right)+\psi\left(\frac{x}{83}\right); -\psi\left(\frac{x}{84}\right)+\psi\left(\frac{x}{89}\right); \\ &-\psi\left(\frac{x}{90}\right)+\psi\left(\frac{x}{97}\right); -\psi\left(\frac{x}{98}\right)-\psi\left(\frac{x}{100}\right)+\psi\left(\frac{x}{101}\right) \\ &+\psi\left(\frac{x}{103}\right); -\psi\left(\frac{x}{105}\right)-\psi\left(\frac{x}{105}\right)+\psi\left(\frac{x}{107}\right)+\psi\left(\frac{x}{109}\right); \end{aligned}\]
\NFolio{S4}{709}\[\begin{aligned} &-\psi\left(\frac{x}{110}\right)-\psi\left(\frac{x}{112}\right)+\psi\left(\frac{x}{113}\right)-\psi\left(\frac{x}{120}\right)+\psi\left(\frac{x}{121}\right) \\ &-\psi\left(\frac{x}{126}\right)+\psi\left(\frac{x}{127}\right)-\psi\left(\frac{x}{130}\right)+\psi\left(\frac{x}{131}\right)-\psi\left(\frac{x}{135}\right) \\ &+\psi\left(\frac{x}{137}\right)+\psi\left(\frac{x}{139}\right); -\psi\left(\frac{x}{140}\right)+\psi\left(\frac{x}{143}\right); -\psi\left(\frac{x}{147}\right) \\ &+\psi\left(\frac{x}{149}\right); -\psi\left(\frac{x}{150}\right)+\psi\left(\frac{x}{151}\right); -\psi\left(\frac{x}{154}\right)+\psi\left(\frac{x}{157}\right); \\ &-\psi\left(\frac{x}{160}\right)+\psi\left(\frac{x}{163}\right); -\psi\left(\frac{x}{165}\right)+\psi\left(\frac{x}{167}\right); -\psi\left(\frac{x}{168}\right) \\ &+\psi\left(\frac{x}{169}\right); -\psi\left(\frac{x}{170}\right)+\psi\left(\frac{x}{173}\right); -\psi\left(\frac{x}{175}\right)+\psi\left(\frac{x}{179}\right); \\ &-\psi\left(\frac{x}{180}\right)+\psi\left(\frac{x}{181}\right); -\psi\left(\frac{x}{182}\right)+\psi\left(\frac{x}{187}\right); -\psi\left(\frac{x}{189}\right) \\ &-\psi\left(\frac{x}{190}\right)+\psi\left(\frac{x}{191}\right)+\psi\left(\frac{x}{193}\right); -\psi\left(\frac{x}{195}\right)-\psi\left(\frac{x}{196}\right) \\ &+\psi\left(\frac{x}{197}\right)+\psi\left(\frac{x}{199}\right); -\psi\left(\frac{x}{200}\right)+\psi\left(\frac{x}{209}\right); -\psi\left(\frac{x}{210}\right) \\ &-\psi\left(\frac{x}{210}\right)+\psi\left(\frac{x}{211}\right)-\psi\left(\frac{x}{220}\right)+\psi\left(\frac{x}{221}\right)+\psi\left(\frac{x}{223}\right): \\ &\ldots \\ &\ldots\FnM{en449}. \end{aligned}\]\FnT{en449}{Each of these arrangements is to be regarded as made up of the outstanding group and an infinite succession of periodic groups. In the text we have set out the outstanding group and the first period, the other periods will be formed from this one by adding to each denominator in it successive multiples of 210.}

The terms in each arrangement, it will be seen, are separated by marks of punctuation into groups: omitting the first group in either of them, which may be called the outstanding group, in each of the others the sum of the coefficients is zero.

Moreover, the sum of the coefficients from the beginning of each group is always homonymous in sign, that is, will be non-negative in the first and non-positive in the second arrangement: the consequence of this is that all the terms of such groups may be resolved into pairs, whose sum will be necessarily positive in the one and negative in the other.

Thus, for example, in the first arrangement the last but one of the groups may be resolved into the pairs
\[\psi\left(\frac{x}{197}\right)-\psi\left(\frac{x}{200}\right); \psi\left(\frac{x}{199}\right)-\psi\left(\frac{x}{210}\right); \psi\left(\frac{x}{209}\right)-\psi\left(\frac{x}{210}\right).\] \NFolio{S4}{710}each of which is equal to zero or a positive quantity. So the eighth group of the second arrangement is resoluble into the pairs
\[-\psi\left(\frac{x}{98}\right)+\psi\left(\frac{x}{101}\right); -\psi\left(\frac{x}{100}\right)+\psi\left(\frac{x}{103}\right),\]
each of which is zero or a negative quantity.

It may be as well to notice in this place that the sum of the coefficients, reckoning from the first term of the outstanding group to the term whose denominator is \(n\), is
\[\sum_{t=0}^{t=n}\Sigma\left(\frac{t}{p:}-\frac{t}{q:}\right),\]
which by virtue of the obvious identity,
\[\sum_{t=0}^{t=n}\left(\frac{t}{i:}\right)=E\left(\frac{n}{i}\right),\]
is equal to
\[\Sigma\left\{E\left(\frac{n}{p}\right)-E\left(\frac{n}{q}\right)\right\}.\]

This formula supplies an easy and valuable test for ascertaining the correctness of the determination of the coefficients up to any given term in the series.

These observations may be extended to any harmonic scheme whatever: for it will be observed that
\[\Sigma\left\{E\left(\frac{n}{p}\right)-E\left(\frac{n}{q}\right)\right\}\]
is a periodic quantity, and therefore possesses both a maximum and a minimum; whence it is easy to see that, by taking the outstanding group of terms sufficiently extensive, all the remaining terms in either kind of arrangement may be separated into groups similar to those above set out; namely, such that the \emph{complete} sum of the coefficients in each group from its first to its end term is zero and up to any intermediate term is \emph{homonymous}, that is, always positive in one and always negative in the other arrangement\Fn{For example, from the harmonic scheme 1, 15; 2, 3, 5, 30, we may derive a stigmatic series under the two forms of arrangement \[\begin{aligned} &\psi(x)-\psi\left(\frac{x}{6}\right): +\psi\left(\frac{x}{7}\right)-\psi\left(\frac{x}{10}\right); +\psi\left(\frac{x}{11}\right)-\psi\left(\frac{x}{12}\right); +\psi\left(\frac{x}{13}\right)+\psi\left(\frac{x}{17}\right)-\psi\left(\frac{x}{18}\right) \\ &+\psi\left(\frac{x}{19}\right)-\psi\left(\frac{x}{20}\right)+\psi\left(\frac{x}{23}\right)-\psi\left(\frac{x}{24}\right)+\psi\left(\frac{x}{29}\right)-\psi\left(\frac{x}{30}\right)-\psi\left(\frac{x}{30}\right); +\psi\left(\frac{x}{31}\right)-\psi\left(\frac{x}{36}\right): \text{\&c.}, \\ &\psi(x)-\psi\left(\frac{x}{6}\right)+\psi\left(\frac{x}{7}\right)-\psi\left(\frac{x}{10}\right)+\psi\left(\frac{x}{11}\right)-\psi\left(\frac{x}{12}\right)+\psi\left(\frac{x}{13}\right)+\psi\left(\frac{x}{17}\right): -\psi\left(\frac{x}{18}\right) \\ &+\psi\left(\frac{x}{19}\right); -\psi\left(\frac{x}{20}\right)+\psi\left(\frac{x}{23}\right); -\psi\left(\frac{x}{24}\right)+\psi\left(\frac{x}{29}\right); -\psi\left(\frac{x}{30}\right)-\psi\left(\frac{x}{30}\right)+\psi\left(\frac{x}{31}\right) \\ &-\psi\left(\frac{x}{36}\right)+\psi\left(\frac{x}{37}\right)-\psi\left(\frac{x}{40}\right)+\psi\left(\frac{x}{41}\right)-\psi\left(\frac{x}{42}\right)+\psi\left(\frac{x}{43}\right)+\psi\left(\frac{x}{47}\right): \text{\&c.} \end{aligned}\] \NPar In the above arrangements the groups are separated by semicolons and the period is marked out by the colons. In this instance it will be observed that minimum and maximum values of \(E(n)+E\left(\frac{n}{15}\right)-E\left(\frac{n}{2}\right)-E\left(\frac{n}{3}\right)-E\left(\frac{n}{5}\right)-E\left(\frac{n}{30}\right)\) are 0 and 2, and accordingly in the first arrangement the outstanding group has to be continued until the sum of the coefficients of the terms which it contains is 0, and in the second until such sum is 2. \NPar Writing \[Q=\frac{1}{2}\log 2+\frac{1}{3}\log 3+\frac{1}{5}\log 5+\frac{1}{30}\log 30-\frac{1}{15}\log 15=\cdot 96750\ldots,\] we may deduce from the above, the asymptotic coefficients \(\frac{6}{5}Q\) and \(Q-\frac{1}{17}.\frac{6}{5}Q\); that is, \(1\cdot 1610\ldots\) and \(\cdot 8992\ldots\).}.

\NFolio{S4}{711}The consequence of this is that the outstanding group in the first arrangement will always be less, and in the second arrangement always greater, than a function of which the principal, or, as we may call it, the asymptotic term, is the product of \(x\) by the stigmatic multiplier, say \((St)\), the complete function being in each case of the form \((St)x\) associated with a known linear function of \(\log x\). (Compare Serret, vol. \textsc{ii}. p. 232.)

The importance of this observation will become apparent in a subsequent section.

In the case before us (that is, for the scheme in the key of 7) confining our attention to the principal term of either limit, the first arrangement leads immediately (Serret, p. 234) to the superior asymptotic limit \(\frac{10}{9}Dx\).

As regards the inferior limit, we have
\[\begin{aligned} &\psi(x)+\psi\left(\frac{x}{13}\right)>Dx, \\ &\psi(x)>Dx-\frac{1}{13}.\frac{10}{9}Dx>\frac{107}{117}Dx\FnM{en450}. \end{aligned}\]\FnT{en450}{Compare the determination of the limits for the harmonic scheme 1; 2, 3, 6 (\emph{American Journal of Mathematics}, vol. \textsc{iv}. pp. 243, 244).}

Substituting for \(D\) its value \(\cdot 9787955\), we obtain the asymptotic limits \(1\cdot 0873505\) and \(\cdot 8951370\).

The corresponding values got from the Tchebycheffian scheme (1, 30; 2, 3, 5) being \(1\cdot 1055504\) and \(\cdot 9212920\), which are the \(\frac{6}{5}A\) and \(A\) of Serret.

We know \emph{aliunde} that the true asymptotic values are each of them presumably unity. The superior value above obtained by the new scheme is thus seen to be better, and the inferior value worse than those given by Tchebycheff's scheme. But these values correspond to what may be termed the \emph{crude} determination of the limits which the schemes are capable of affording. The contraction of these asymptotic limits by a method of continual successive approximation will form the subject of the following section\Fn{By the method about to be explained, it should be noticed, we may not merely improve upon the results obtained by the \emph{crude} method from certain harmonic schemes (which form a very restricted class) but may also obtain limits to \(\psi(x)\div x\) from harmonic schemes which without its aid would be absolutely sterile (see p. \EdPage{\Pp{S4-715}{715}}).}.

\NFolio{S4}{712}§ 2. \emph{On a method of obtaining continually contracting asymptotic limits to}
\[\frac{\psi(x)}{x}.\]

To fix the ideas let us consider the scheme (1, 30; 2, 3, 5) which leads to the stigmatic series
\[\begin{aligned} &(1)-(6)+(7)-(10)+(11)-(12)+(13)-(15)+(17)-(18)+(19) \\ &-(20)+(23)-(24)+(29)-(30)+(31)\ldots, \end{aligned}\]
in which for brevity \((n)\) is used to denote \(\psi\left(\frac{x}{n}\right)\).

The sum of this series is, we know, intermediate between
\[Dx+R(\log x)\text{ and }D_1x+R_1(\log x),\]
where
\[D=\cdot 9212920\ldots,\quad D_1=1\cdot 1055504\ldots=\frac{6}{5}D,\]
and \(R\), \(R_1\) signify two known quantities which for uniformity may both be regarded as quadratic functions of \(\log x\) (in the first of which the coefficient of \((\log x)^2\) is zero). (Serret, pp. 233, 235.)

Omitting every pair of consecutive terms \(-(m)+(\mu)\) in which \(\frac{\mu}{m}<\frac{6}{5}\), and using \([\psi(x)]\) to signify the asymptotic value of \(\psi(x)\), we find
\[[\psi(x)]>Dx+\left[\psi\left(\frac{x}{24}\right)\right]-\left[\psi\left(\frac{x}{29}\right)\right]>Dx+D\frac{x}{24}-D_1\frac{x}{29},\]
say
\[>D'x.\]

Similarly, omitting every consecutive pair of terms \((m)-(\mu)\) in which \(\frac{\mu}{m}<\frac{6}{5}\), we find
\[[\psi(x)]<Dx+D_1\frac{x}{6}-D\frac{x}{7}+D_1\frac{x}{10},\]
say
\[<D_1'x.\]

If instead of \([\psi(x)]\) we had deduced limits to \(\psi(x)\) in the manner indicated above, we should have found
\[\psi(x)>D'x+R'(\log x),\quad \psi(x)<D_1'x+R_1'(\log x);\]
the added terms being each of them quadratic functions of \(\log x\).

Repeating this process we shall obtain
\[[\psi(x)]>D''x,\quad [\psi(x)]<D_1''x,\]
where
\[D''=D+\frac{1}{24}D'-\frac{1}{29}D_1',\quad D_1''=D+\frac{1}{6}D_1'-\frac{1}{7}D'+\frac{1}{10}D_1'.\]

Similarly we may write
\[[\psi(x)]>D'''x,\quad [\psi(x)]<D_1'''x,\]
where
\[D'''=D+\frac{1}{24}D''-\frac{1}{29}D_1'',\quad D_1'''=D+\frac{1}{6}D_1''-\frac{1}{7}D''+\frac{1}{10}D_1'',\]
and so on.

\NFolio{S4}{713}If then we write for
\[D, D', D'', \ldots, v_0, v_1, v_2, \ldots,\]
and for
\[D_1, D_1', D_1'', \ldots, u_0, u_1, u_2, \ldots,\]
we shall find in general
\[[\psi(x)]>v_ix,\quad [\psi(x)]<u_ix;\]
where
\[\begin{aligned} &v_{i+1}=D+\frac{v_i}{24}-\frac{u_i}{29}, \\ &u_{i+1}=D+(\frac{1}{6}+\frac{1}{10})u_i-\frac{1}{7}v_i; \end{aligned}\]
the complete statement of the inequalities being
\[\psi(x)>v_ix+R^{(i)}(\log x),\quad \psi(x)<u_ix+R_1^{(i)}(\log x),\]
where it is to be noticed that the supplemental terms always remain \emph{quadratic} functions of \(\log x\).

(The result thus obtained differs in this particular from that stated by me in the \emph{Amer. Math. Jour.} (vol. \textsc{iv}. p. 241); the process therein employed giving as supplemental terms rational integral functions of continually rising degrees of \(\log x\). I am indebted to Mr Hammond for drawing my attention to this simple but important circumstance which had strangely escaped my attention previously.) To integrate the equations in \(u\), \(v\) we have only to write
\[\begin{aligned} &v_i=V_i+F,\quad u_i=U_i+E, \\ &F(1-\frac{1}{24})+\frac{1}{29}E=D,\quad V_i=C_1\rho_1^i+C_2\rho_2^i, \\ &\frac{1}{7}F+(1-\frac{1}{6}-\frac{1}{10})E=D,\quad U_i=K_1\rho_1^i+K_2\rho_2^i; \end{aligned}\]
and to take for \(\rho_1\), \(\rho_2\) the two roots of the equation
\[\begin{vmatrix} \rho-\frac{1}{24}, & \frac{1}{29} \\ \frac{1}{7}, & \rho-\frac{1}{6}-\frac{1}{10} \end{vmatrix}=\rho^2-(\frac{1}{6}+\frac{1}{10}+\frac{1}{24})\rho+\frac{1}{24}(\frac{1}{6}+\frac{1}{10})-\frac{1}{203}=0,\]
that is
\[\rho^2-\frac{37}{120}\rho+\frac{113}{18270}=0.\]

The roots of this equation being each less than 1, on making \(i=\infty\) we obtain \(v_\infty=F\), \(u_\infty=E\), where \(E\), \(F\) are deduced from the two algebraic equations
\[\begin{aligned} &\frac{23}{24}F+\frac{1}{29}E=D, \\ &\frac{1}{7}F+\frac{11}{15}E=D. \end{aligned}\]
This gives
\[\frac{E}{F}=(\frac{23}{24}-\frac{1}{7})\div(\frac{11}{15}-\frac{1}{29})=\frac{137\times 145}{304\times 56}=\frac{19865}{17024}=q\]
(compare \emph{Amer. Math. Jour.}, vol. \textsc{iv}. p. 242),
\[\begin{aligned} &E=\frac{59595}{50999}D=1\cdot 0765779\ldots, \\ &F=\frac{51072}{50999}D=\cdot 9226107\ldots; \end{aligned}\]
whence we may infer that \(\psi(x)\) may be made intermediate between two \NFolio{S4}{714}known functions \(u_ix+r(\log x)\), \(v_ix+s(\log x)\), where \(u_i\), \(v_i\) may be brought \emph{indefinitely near} to the numbers
\[1\cdot 0765779\ldots,\quad \cdot 9226107\ldots;\]
and the supplemental terms are quadratic functions of \(\log x\) depending upon the value of \(i\) that may be employed. We may, therefore (subject to an obvious interpretation), treat \(E\) and \(F\) as asymptotic limits to \(\frac{\psi(x)}{x}\).\Fn{For the complete analytical determination of the limits to \(\psi(x)\) see § 3 of this chapter. \NPar By making \(i\) sufficiently great \(u_i\), \(v_i\) may be brought indefinitely near to \(E\), \(F\): furthermore, when the superior and inferior limits of \(\psi(x)\div x\) are expressed as functions of \(x\) and \(i\) of the form mentioned in the text, these limits may, by taking \(x\) sufficiently great, be brought indefinitely near to \(u_i\), \(v_i\), and therefore to \(E\), \(F\), which I therefore speak of throughout as asymptotic limits to \(\psi(x)\div x\). But more strictly the optimistic limits actually arrived at are \(E'\) as little as we please greater than \(E\), and \(F'\) as little as we please less than \(F\).}

If we examine the ratio of the denominators \(m\), \(\mu\) of any pair of consecutive terms throughout the entire infinite series, whether of the form \((m)-(\mu)\) or \(-(m)+(\mu)\), we shall find that \(\frac{\mu}{m}\) is always less than \(q\) (namely \(1\cdot 16688\ldots\)), except in the case of the pairs that have been retained in forming the equations between \(E\) and \(F\), from which we may infer that if any of the discarded pairs had been retained we should have obtained values of \(E\) and \(F\) respectively greater and less than those above set forth.

If, on the other hand, \(q\) had turned out to be so much less than \(\frac{6}{5}\) as to cause \(\frac{\mu}{m}\) in any rejected pair to be greater than \(q\), in such case in order to obtain a value of \(E\) the least, and of \(F\) the greatest, capable of being extracted from the given scheme, it would have been necessary to take account of every such pair and perform the calculations afresh, thereby obtaining a new value of \(q\) (say \(q'\)) less than the former one; we should then have had to continue the process of examining the rejected pairs and reinstating those (if any) whose denominators furnished a ratio \(\frac{\mu}{m}\) greater than \(q'\), thereby obtaining a still smaller value \(q''\). Repeating these operations \emph{toties quoties} we should at last arrive at a value of \(q\) superior to every ratio \(\frac{\mu}{m}\) throughout the entire stigmatic series; the corresponding values of the asymptotic limits would then be the best capable of being deduced from the given scheme.

\emph{Per contra} had we retained at the start any of the discarded pairs of terms, we should have found for \(q\) a value greater than the value of \(\frac{\mu}{m}\) in some of the terms retained, which would be a sure indication that the retention of those terms had led to a greater value of \(q\) than was necessary; those pairs would then have to be omitted; the \(q\) calculated from the reformed equations would be diminished by so doing and the resulting values of \(E\), \(F\) \NFolio{S4}{715}would be the best attainable, provided that care was taken at the outset that no rejected pair gave a larger value to \(\frac{\mu}{m}\) than any pair that had been retained.

In the case we have considered initial asymptotic limits (namely \(D\) and \(D_1\)) to \(\frac{\psi(x)}{x}\) were obtained from the scheme itself, but it will not always be possible to do this when we are dealing with any harmonic scheme.

Thus, for example, from the fact that the minor arrangement of the stigmatic series corresponding to the scheme [1, 6, 10, 210, 231, 1155; 2, 3, 5, 7, 11, 105] has \((1)+(13)\) for its outstanding group, we may deduce that \(\psi(x)+\psi\left(\frac{x}{13}\right)\) has \(Nx\) for its inferior asymptotic limit, but are unable from this arrangement to obtain an initial inferior asymptotic limit to \(\psi(x)\) itself, and still less shall we be able to obtain an initial superior asymptotic limit to \(\psi(x)\) from the major arrangement of the same stigmatic series. It is therefore important to notice that the final asymptotic limits arrived at by the method explained in this section, depend only on the stigmatic multiplier and the coefficients of the stigmatic series, being quite independent of the \emph{initial} values employed, so that in the general case we may start from any given asymptotic limits to \(\frac{\psi(x)}{x}\), \emph{however obtained}, without thereby producing any effect in the final result. The limits \(u_0=2\log 2\) and \(v_0=\log 2\) obtained from the scheme [1; 2, 2] will do as well as any others for our initial asymptotic limits to \(\frac{\psi(x)}{x}\), and we may, by substituting these limits in the retained portion of the stigmatic series, arrive at new limits \(u_1\), \(v_1\) which in their turn will give rise to fresh limits \(u_2\), \(v_2\) and so on. We shall in this way obtain a pair of difference equations (connecting \(u_{i+1}\), \(v_{i+1}\) with \(u_i\), \(v_i\)) which will be of the same form as those previously given, and it is to be noticed that in the solutions of these equations, namely
\[u_i=C\rho^i+C_1\rho_1^i+E,\quad v_i=K\rho^i+K_1\rho_1^i+F,\]
only the values of \(C\), \(C_1\), \(K\), \(K_1\) will depend on the initial values of \(u\), \(v\); so that, provided the roots of the quadratic in \(\rho\) (which are always real) are each less than unity, we may, by taking \(i\) sufficiently great, make \(u_i\) and \(v_i\) approach as near as we please to \(E\) and \(F\) respectively; that is as near as we please to two quantities whose values depend solely on the stigmatic series employed.

The positive and negative divergences from unity of the \(E\) and \(F\) previously found are respectively
\[\cdot 0765779\ldots,\quad \cdot 0773893\ldots;\]
these divergences as found by Tchebycheff being
\[\cdot 1055504\ldots,\quad \cdot 0787080\ldots,\] \NFolio{S4}{716}which is already an important gain; but by varying the scheme we shall obtain still better results.

Let us apply the method of indefinite successive approximation to the scheme in the key of 7 treated of in the preceding section, namely [1, 6, 70; 2, 3, 5, 7, 210], for which the stigmatic multiplier (the \(D\) of p. \EdPage{\Pp{S4-707}{707}}), namely
\[\frac{1}{2}\log 2+\frac{1}{3}\log 3+\frac{1}{5}\log 5+\frac{1}{7}\log 7+\frac{1}{210}\log 210-\frac{1}{6}\log 6-\frac{1}{70}\log 70\]
is \(\cdot 9787955\ldots\).

Preliminary calculations having served to satisfy me that the asymptotic ratio \(\frac{E}{F}\) (the \(q\)) for this system was not likely to differ much from \(1\cdot 10\), which may be called the \emph{regulator}, I form the corresponding equations for \(E\) and \(F\) by retaining only those pairs \((m)-(\mu)\) in the stigmatic series for which \(\frac{\mu}{m}\) is greater than \(1\cdot 10\).

As previously explained no \emph{error} can result whatever regulator we employ; the worst that can happen will be that the result will not be the best attainable from the scheme, and such imperfection can be ascertained by means of the method previously explained; the result, if the best possible, will prove itself to be so, and, if not the best, will indicate whether the regulator (or criterion of retention) has been taken too small or too great.

Let us examine separately the two arrangements set out in the previous section, the first being employed to obtain by successive approximations the superior, and the second the inferior, limit.

Consider \(1^{\text{o}}\) the periodic part of the first arrangement: in the group \((11)+(13)-(14)-(15)\), the pair \((13)-(14)\) being rejected, \((11)-(15)\) remains. Similarly, in the following group \((19)-(20)\) being rejected, \((17)-(21)\) remains; in the third and fourth groups \((23)-(28)\) and \((31)-(35)\) are to be retained. In the following group, all the consecutive pairs from (73) to (98) both inclusive are to be rejected, leaving \((71)-(100)\) available. (The corresponding pair to this in the next period, namely \((281)-(310)\), gives \(\frac{310}{281}\), which is less than the assumed regulator.) All the groups in the first period, following \(-(100)\), will have to be rejected until we come to the group beginning with (137), which leads to the available pair \((137)-(190)\): in the next period all the ratios will be too small with the exception of \((347)-(400)\) which must be retained, but the term corresponding to this in the third period, namely \((557)-(610)\), will have to be neglected.

Hence, in approximating to the superior limit, we may write
\[\begin{aligned} u_{i+1}=M&+(\frac{1}{10}+\frac{1}{15}+\frac{1}{21}+\frac{1}{28}+\frac{1}{35}+\frac{1}{100}+\frac{1}{190}+\frac{1}{400})u_i \\ &-(\frac{1}{11}+\frac{1}{17}+\frac{1}{23}+\frac{1}{31}+\frac{1}{71}+\frac{1}{137}+\frac{1}{347})v_i. \end{aligned}\]

\NFolio{S4}{717}\(2^{\text{o}}\). In the second arrangement, the first group in the periodic part being \(-(14)-(15)+(17)+(19)\), and \(\frac{17}{15}\) (and \emph{à fortiori} \(\frac{19}{14}\)) exceeding the regulator, all these terms are to be preserved.

In addition to these, we shall find in the first period the available couples \(-(20)+(73)\) and \(-(110)+(139)\), and in the second period \(-(230)+(283)\); no other couples will be available, and accordingly, we shall have
\[\begin{aligned} v_{i+1}=M&+(\frac{1}{10}+\frac{1}{14}+\frac{1}{15}+\frac{1}{20}+\frac{1}{110}+\frac{1}{230})v_i \\ &-(\frac{1}{11}+\frac{1}{13}+\frac{1}{17}+\frac{1}{19}+\frac{1}{73}+\frac{1}{139}+\frac{1}{283})u_i. \end{aligned}\]

If then we write \(a\), \(b\) for the coefficients of \(u_i\), \(-v_i\) in the first, and \(c\), \(d\) for the coefficients of \(v_i\), \(-u_i\) in the second of the above equations, and make \(u_i=U_i+E\), \(v_i=V_i+F\), we shall obtain
\[\begin{aligned} &u_i=C\rho^i+C_1\rho_1^i+E, \\ &v_i=K\rho^i+K_1\rho_1^i+F, \end{aligned}\]
where \(\rho\), \(\rho_1\) are the roots of the equation
\[\begin{vmatrix} \rho-a, & b \\ d, & \rho-c \end{vmatrix}=0,\]
that is
\[\rho^2-(a+c)\rho+(ac-bd)=0,\]
and \(E\), \(F\) are subject to the equations
\[\begin{aligned} &(1-a)E+bF=M, \\ &dE+(1-c)F=M, \end{aligned}\]
which give
\[E=\frac{1-b-c}{(1-a)(1-c)-bd}M,\quad F=\frac{1-a-d}{(1-a)(1-c)-bd}M.\]

On performing the calculations, we shall find
\[\begin{aligned} a&=\cdot 29633\ldots, & b&=\cdot 24973\ldots, \\ c&=\cdot 30153\ldots, & d&=\cdot 30371\ldots, \\ 1-b-c&=\cdot 44873\ldots, & 1-a-d&=\cdot 39995\ldots, \\ ac&=\cdot 08935\ldots, & bd&=\cdot 07584\ldots, \\ a+c&=\cdot 59786\ldots, & (1-a)(1-c)-bd&=\cdot 41563\ldots, \end{aligned}\]
\(\rho\), \(\rho_1\) will therefore be the roots of
\[\rho^2-\cdot 59786\rho+\cdot 01350=0,\]
which are each less than unity.

Also
\[\begin{aligned} &E=1\cdot 0567265\ldots,\quad F=\cdot 9418543\ldots, \\ &q=\frac{1-b-c}{1-a-d}=1\cdot 12196\ldots. \end{aligned}\]

This last number being \emph{greater} than the assumed regulator \(1\cdot 10\), and \emph{less} than any of the retained ratios “\(\left[\frac{\mu}{m}\right]\),” it follows that no better limits \NFolio{S4}{718}than \(E\), \(F\) can be extracted from the scheme [1, 6, 70; 2, 3, 5, 7, 210]; or (as we may phrase it) \(E\), \(F\) are the optimistic asymptotic limits to that scheme.

Obviously, there is no reason to suppose that these are the closest asymptotic limits that can be obtained from the infinite choice of schemes at our disposal: on the contrary, there is every reason to suppose that these limits may by schemes in higher and higher keys be brought to coincide as nearly as may be desired to each other and to unity.

We shall presently obtain by aid of a new scheme a better result than the \(E\), \(F\) of the preceding investigation. But first it should be observed that instead of forming the difference equations in \(u\), \(v\) from the two arrangements, say the major and minor, of one and the same stigmatic series (the former meaning the one used to find the superior and the latter the inferior asymptotic limit), we may take these two arrangements, if we please, from two distinct series corresponding to two different schemes.

I have had calculated, from beginning to end, the value of the coefficient of each term in the stigmatic series of sum-sums corresponding to the first natural period, containing 2310 terms of the scheme (1, 6, 10, 210, 231, 1155; 2, 3, 5, 7, 11, 105), the stigmatic multiplier to which, namely
\[\begin{aligned} &\frac{1}{2}\log 2+\frac{1}{3}\log 3+\frac{1}{5}\log 5+\frac{1}{7}\log 7+\frac{1}{11}\log 11+\frac{1}{105}\log 105 \\ &-\frac{1}{6}\log 6-\frac{1}{10}\log 10-\frac{1}{210}\log 210-\frac{1}{231}\log 231-\frac{1}{1155}\log 1155, \end{aligned}\]
is \(\cdot 9909532\ldots\) (say \(N\)).

This stigmatic series, though too long for printing at full in the restricted space of this Journal, is given later on in a condensed tabular form (see Table A, p. 721). I will proceed to describe its essential features and the use made of it to bring the asymptotic limits closer together. The maximum and minimum sums of its coefficients are 2 and \(-2\): the first terms being \((1)+(13)-(14)-(15)\), the maximum is first reached at the second term; so that the outstanding group in the minor arrangement will be \((1)+(13)\). But the minimum sum, \(-2\), is not reached before the term whose argument is (616). The outstanding group in the major arrangement will therefore contain a very great number of terms, and there might be some trouble in handling the groups, so as to secure the greatest possible advantage. For this reason, I have thought it sufficient for the present to combine the major arrangement of the scheme [1, 6, 70; 2, 3, 5, 7, 210] with the minor one of the scheme [1, 6, 10, 210, 231, 1155; 2, 3, 5, 7, 11, 105].

Maintaining the regulator still at the same value as before, namely \(1\cdot 10\), the major arrangement will remain unaltered from what it was in the preceding case. In the minor arrangement there will be found to exist the \NFolio{S4}{719}following 17 available pairs, all of which, except the last, belong to the first period (the last one belonging to the second period), namely
\[\begin{gathered} (14)-(19), (15)-(17), (21)-(31), (33)-(41), (44)-(53), (63)-(73), \\ (84)-(97), (105)-(241), (110)-(131), (195)-(223), (315)-(481), \\ (525)-(703), (735)-(943), (945)-(1231), (1484)-(1693), \\ (1694)-(2323), (4004)-(4633). \end{gathered}\]

We may accordingly write
\[\begin{aligned} &u_{i+1}=M+au_i-bv_i, \\ &v_{i+1}=N+\gamma v_i-\delta u_i, \end{aligned}\]
where
\[\begin{aligned} a=&\frac{1}{10}+\frac{1}{15}+\frac{1}{21}+\frac{1}{28}+\frac{1}{35}+\frac{1}{100}+\frac{1}{190}+\frac{1}{400}, \\ b=&\frac{1}{11}+\frac{1}{17}+\frac{1}{23}+\frac{1}{31}+\frac{1}{71}+\frac{1}{137}+\frac{1}{347}, \\ \gamma=&\frac{1}{14}+\frac{1}{15}+\frac{1}{21}+\frac{1}{33}+\frac{1}{44}+\frac{1}{63}+\frac{1}{84}+\frac{1}{105}+\frac{1}{110} \\ &+\frac{1}{195}+\frac{1}{315}+\frac{1}{525}+\frac{1}{735}+\frac{1}{945}+\frac{1}{1484}+\frac{1}{1694}+\frac{1}{4004}, \\ \delta=&\frac{1}{13}+\frac{1}{17}+\frac{1}{19}+\frac{1}{31}+\frac{1}{41}+\frac{1}{53}+\frac{1}{73}+\frac{1}{97}+\frac{1}{131}+\frac{1}{223} \\ &+\frac{1}{241}+\frac{1}{481}+\frac{1}{703}+\frac{1}{943}+\frac{1}{1231}+\frac{1}{1693}+\frac{1}{2323}+\frac{1}{4633}, \end{aligned}\]
from which, writing
\[\begin{aligned} &(1-a)E+bF=M, \\ &\delta E+(1-\gamma)F=N, \end{aligned}\]
we shall find
\[\begin{aligned} &u_i=C\rho^i+C_1\rho_1^i+E, \\ &v_i=K\rho^i+K_1\rho_1^i+F, \end{aligned}\]
where \(\rho\), \(\rho_1\) are the roots of
\[\begin{vmatrix} \rho-a, & b \\ \delta, & \rho-\gamma \end{vmatrix}=0,\]
that is
\[\rho^2-(a+\gamma)\rho+a\gamma-b\delta=0.\]

The values of \(a\), \(b\); \(\gamma\), \(\delta\) are respectively
\[\cdot 2963346\ldots,\quad \cdot 2497346\ldots;\quad \cdot 2992774\ldots,\quad \cdot 3107808\ldots,\]
from which we see that \(\rho\), \(\rho_1\) being each less than unity the values of \(u_\infty\), \(v_\infty\) will be \(E\), \(F\), where
\[\begin{aligned} &E=\frac{(1-\gamma)M-bN}{(1-a)(1-\gamma)-b\delta}, \\ &F=\frac{(1-a)N-\delta M}{(1-a)(1-\gamma)-b\delta}, \end{aligned}\] \NFolio{S4}{720}and on performing the calculation it will be found that
\[E=1\cdot 0551851\ldots,\quad F=\cdot 9461974.\]

Also
\[q=\frac{E}{F}=1\cdot 11518\ldots,\]
which being greater than the assumed regulator, but less than any of the retained ratios \(\frac{\mu}{m}\), the results thus obtained are \emph{optimistic}, that is no better can be found without having recourse to some other harmonic scheme.

The advance made upon the determination of the asymptotic limits beyond what was known previously is already remarkable. Tchebycheff's asymptotic numbers stood at
\[\begin{aligned} &1\cdot 1055504\ldots, \\ &\cdot 9212920\ldots, \end{aligned}\]
corresponding to a divergence from unity
\[\cdot 1055504\ldots\text{ in excess,}\]
and
\[\cdot 0787080\ldots\text{ in defect;}\]
by the combined effect of scheme variation and successive substitution we have succeeded in reducing these divergences to
\[\cdot 0551851\ldots\text{ in excess,}\]
and
\[\cdot 0538026\ldots\text{ in defect;}\]
in which it will be noticed that the divergence for the superior limit is only a little more than half the original one.

The mean of the two limits, it will be seen, is now less than
\[1\cdot 0007.\]

The annexed table, in which for brevity \(\bar{c}\) is written for \(-c\), gives in a condensed form the stigmatic series to the scheme [1, 6, 10, 210, 231, 1155; 2, 3, 5, 7, 11, 105].

The coefficients, for all the terms \(\psi\left(\frac{x}{m}\right)\) from \(m=1\) to \(m=1155\) (the half modulus), are written down in regular batches of 10. The coefficients for the ensuing terms up to 2309 can be got from these by the formula \(c_{1155+t}=c_{1155-t}\), the term following will have the coefficient zero; the rest of the infinite series is then known from the formula \(c_{t+2310i}=c_t\).

\NFolio{S4}{721}\Head{\textsc{Table A.}}
\Head{\emph{The coefficients of the first} 1155 \emph{terms of the stigmatic series to} [1, 6, 10, 210, 231, 1155; 2, 3, 5, 7, 11, 105]\Fn{This table is to be read off in lines. The first three lines set out in full (omitting the \emph{null} terms) will mean \[\begin{aligned} &\psi(x)+\psi\left(\frac{x}{13}\right)-\psi\left(\frac{x}{14}\right)-\psi\left(\frac{x}{15}\right)+\psi\left(\frac{x}{17}\right)+\psi\left(\frac{x}{19}\right)-\psi\left(\frac{x}{21}\right)-\psi\left(\frac{x}{22}\right) \\ &+\psi\left(\frac{x}{23}\right)-\psi\left(\frac{x}{28}\right)+\psi\left(\frac{x}{29}\right)+\psi\left(\frac{x}{31}\right)-\psi\left(\frac{x}{33}\right)-\psi\left(\frac{x}{35}\right)+\psi\left(\frac{x}{37}\right) \\ &+\psi\left(\frac{x}{41}\right)-\psi\left(\frac{x}{42}\right)+\psi\left(\frac{x}{43}\right)-\psi\left(\frac{x}{44}\right)-\psi\left(\frac{x}{45}\right)+\psi\left(\frac{x}{47}\right)+\psi\left(\frac{x}{53}\right) \\ &-\psi\left(\frac{x}{55}\right)-\psi\left(\frac{x}{56}\right)+\psi\left(\frac{x}{59}\right)+\psi\left(\frac{x}{61}\right)-\psi\left(\frac{x}{63}\right)-\psi\left(\frac{x}{66}\right)+\psi\left(\frac{x}{67}\right) \\ &-\psi\left(\frac{x}{70}\right)+\psi\left(\frac{x}{71}\right)+\psi\left(\frac{x}{73}\right)-\psi\left(\frac{x}{75}\right)-\psi\left(\frac{x}{77}\right)+\psi\left(\frac{x}{79}\right) \\ &+\psi\left(\frac{x}{83}\right)-\psi\left(\frac{x}{85}\Sic{489}\right)-\psi\left(\frac{x}{88}\right)+\psi\left(\frac{x}{89}\right)+\psi\left(\frac{x}{97}\right)-\psi\left(\frac{x}{98}\right)-\psi\left(\frac{x}{99}\right)+\psi\left(\frac{x}{101}\right) \\ &+\psi\left(\frac{x}{103}\right)-3\psi\left(\frac{x}{105}\right)+\psi\left(\frac{x}{107}\right)+\psi\left(\frac{x}{109}\right)-\psi\left(\frac{x}{110}\right)-\psi\left(\frac{x}{112}\right)+\psi\left(\frac{x}{113}\right). \end{aligned}\]}.}
\begingroup\predisplaypenalty=10000\noindent \[
\]\FnT{en451}{By actual summation it will be found as stated above that the sum reckoned from the beginning of the positive and negative integers in this table always lies between 2 and \(-2\) (both inclusive).}\par\endgroup

\NFolio{S4}{722}If we confine our attention exclusively to the outstanding group of the Major Arrangement, which extends to the 616th term inclusive, \emph{without taking advantage} of any of the other groups, we shall find, on making \(E=1\cdot 0551851\), \(F=\cdot 9461974\), and \(N\) (the stigmatic multiplier) \(=\cdot 9909532\),
\[\begin{aligned} \frac{[\psi(x)]}{x}&<N+\left(\frac{1}{15}+\frac{1}{22}+\frac{1}{28}+\frac{1}{35}+\frac{1}{45}+\frac{1}{56}+\frac{1}{66}+\frac{1}{77}+\frac{1}{88}+\frac{1}{99}\right. \\ &\left.+\frac{1}{105}+\frac{1}{126}+\frac{1}{525}+\frac{1}{616}\right)E \\ &-\left(\frac{1}{17}+\frac{1}{23}+\frac{1}{29}+\frac{1}{37}+\frac{1}{47}+\frac{1}{59}+\frac{1}{71}+\frac{1}{79}+\frac{1}{89}+\frac{1}{113}+\frac{1}{227}\right)F \\ &<1\cdot 0542390\ldots\text{ which is inferior in value to }E. \end{aligned}\]

This is enough to assure us that a better result than the one last found would be obtained by using the above scheme to furnish the major as well as the minor arrangement, instead of combining it, as we have done, with the scheme [1, 6, 70; 2, 3, 5, 7, 210].

Mr Hammond has been good enough to work out for me in the annexed scholium the \emph{complete} approximation to the limits to \(\psi(x)\) given by the original scheme of Tchebycheff [1, 30; 2, 3, 5]: this approximation preserves precisely the same form as that obtained by the crude method, and, although it lies a little out of the track which I had marked out for myself in this paper, will, I think, besides being possibly valuable for future purposes in a more or less remote future, serve as an example to clear up any obscurity that may have pervaded the previous exposition of the purely asymptotic portion of these limits\Fn{In the paragraph [last but one] of p. \EdPage{\Pp{S4-709}{709}} in the preceding number, a theorem (too simple to require a formal proof) is tacitly assumed which virtually amounts to saying: \NPar \emph{If an equal number of black and white beads be strung upon a wire, in such a way that on telling them all, from left to right, more white than black ones are never told off, then the whole number of beads, as they stand, may be sorted into pairs, in each of which a black bead lies to the left of a white one.}}.

§ 3. \emph{Scholium. Containing an example of the complete \(i\)th approximation to the limits to the prime-log-sum-sum to \(x\).}

Using \(S\) to denote the stigmatic series
\[\psi(x)-\psi\left(\frac{x}{6}\right)+\psi\left(\frac{x}{7}\right)-\psi\left(\frac{x}{10}\right)+\ldots,\]
we have the inequalities
\[\left.\begin{aligned} &S>Ax-\frac{5}{2}\log x-1 \\ &S<Ax+\frac{5}{2}\log x \end{aligned}\right\}\text{ (Serret, p. 233),}\]
which, as explained in the preceding section, may be replaced by
\[\psi(x)>Ax-\frac{5}{2}\log x-1+\psi\left(\frac{x}{24}\right)-\psi\left(\frac{x}{29}\right),\tag{1}\]
\[\psi(x)<Ax+\frac{5}{2}\log x+\psi\left(\frac{x}{6}\right)-\psi\left(\frac{x}{7}\right)+\psi\left(\frac{x}{10}\right).\tag{2}\]

\NFolio{S4}{723}If now we assume
\[\psi(x)>p_iAx+q_i(\log x)^2+r_i(\log x)+s_i,\tag{3}\]
\[\psi(x)<t_iAx+u_i(\log x)^2+v_i(\log x)+w_i,\tag{4}\]
we obtain, by combining these inequalities with (1),
\[\begin{aligned} \psi(x)>&Ax & & & &-\frac{5}{2}\log x & &-1 \\ &+\frac{1}{24}p_iAx & &+q_i(\log x-\log 24)^2 & &+r_i(\log x-\log 24) & &+s_i \\ &-\frac{1}{29}t_iAx & &-u_i(\log x-\log 29)^2 & &-v_i(\log x-\log 29) & &-w_i. \end{aligned}\]

Say
\[\psi(x)>p_{i+1}Ax+q_{i+1}(\log x)^2+r_{i+1}(\log x)+s_{i+1},\]
where
\[\begin{aligned} &p_{i+1}=\frac{1}{24}p_i-\frac{1}{29}t_i+1, \\ &q_{i+1}=q_i-u_i, \\ &r_{i+1}=r_i-v_i+2u_i\log 29-2q_i\log 24-\frac{5}{2}, \\ &s_{i+i}\Sic{490}=s_i-w_i+q_i(\log 24)^2-u_i(\log 29)^2-r_i\log 24+v_i\log 29-1. \end{aligned}\]

Similarly, combining (3) and (4) with (2), we find
\[\begin{aligned} \psi(x)<&Ax & & & &+\frac{5}{2}\log x & & \\ &+\frac{1}{6}t_iAx & &+u_i(\log x-\log 6)^2 & &+v_i(\log x-\log 6) & &+w_i \\ &-\frac{1}{7}p_iAx & &-q_i(\log x-\log 7)^2 & &-r_i(\log x-\log 7) & &-s_i \\ &+\frac{1}{10}t_iAx & &+u_i(\log x-\log 10)^2 & &+v_i(\log x-\log 10) & &+w_i. \end{aligned}\]

Say
\[\psi(x)<t_{i+1}Ax+u_{i+1}(\log x)^2+v_{i+1}(\log x)+w_{i+1},\]
where
\[\begin{aligned} &t_{i+1}=\frac{4}{15}t_i-\frac{1}{7}p_i+1, \\ &u_{i+1}=2u_i-q_i, \\ &v_{i+1}=2v_i-r_i+2q_i\log 7-2u_i\log 60+\frac{5}{2}, \\ &w_{i+1}=2w_i-s_i-q_i(\log 7)^2+u_i\{(\log 6)^2+(\log 10)^2\}+r_i\log 7-v_i\log 60. \end{aligned}\]

These, together with the four given above, constitute a set of eight difference equations for the determination of \(p_i\), \(q_i\), \(r_i\), \(s_i\), \(t_i\), \(u_i\), \(v_i\), \(w_i\). Their initial values are furnished by the inequalities
\[\left.\begin{aligned} &\psi(x)>Ax-\frac{5}{2}\log x-1 \\ &\psi(x)<\frac{6}{5}Ax+\frac{5}{4\log 6}(\log x)^2+\frac{5}{4}\log x+1 \end{aligned}\right\}\text{ (Serret, p. 236),}\]
which give
\[\begin{aligned} &p_0=1, & &q_0=0, & &r_0=-\frac{5}{2}, & &s_0=-1, \\ &t_0=\frac{6}{5}, & &u_0=\frac{5}{4\log 6}, & &v_0=\frac{5}{4}, & &w_0=1. \end{aligned}\]

The values of \(p_i\), \(t_i\) will be found to be
\[\begin{aligned} &p_i=\frac{1}{50999}\left\{51072-36\frac{1}{2}(\rho^i+\rho_1^i)-47\frac{211}{2320}\left(\frac{\rho^i-\rho_1^i}{\rho-\rho_1}\right)\right\}, \\ &t_i=\frac{1}{50999}\left\{59595+801\frac{9}{10}(\rho^i+\rho_1^i)+190\frac{2397}{2800}\left(\frac{\rho^i-\rho_1^i}{\rho-\rho_1}\right)\right\}, \end{aligned}\] \NFolio{S4}{724}where \(\rho\), \(\rho_1\) are the roots of the equation
\[(\rho-\frac{4}{15})(\rho-\frac{1}{24})=\frac{1}{203},\]
and it is easy to verify that these values (which agree with the general ones, involving arbitrary constants, obtained in the preceding section) satisfy the initial conditions
\[\begin{aligned} &p_0=1,\quad p_1=\frac{1}{24}p_0-\frac{1}{29}t_0+1=1\frac{1}{3480}, \\ &t_0=\frac{6}{5},\quad t_1=\frac{4}{15}t_0-\frac{1}{7}p_0+1=1\frac{31}{175}. \end{aligned}\]

The values of \(q_i\) and \(u_i\), obtained from the equations
\[q_{i+1}=q_i-u_i,\quad u_{i+1}=2u_i-q_i,\]
with the initial conditions
\[q_0=0,\quad u_0=\frac{5}{4\log 6},\]
are
\[\begin{aligned} &q_i=-\frac{5}{4\log 6}\left(\frac{\alpha^i-\alpha^{-i}}{\alpha-\alpha^{-1}}\right), \\ &u_i=\frac{5}{8\log 6}\left(\alpha^i+\alpha^{-i}+\frac{\alpha^i-\alpha^{-i}}{\alpha-\alpha^{-1}}\right), \end{aligned}\]
where \(\alpha\), \(\alpha^{-1}\) are the roots of the equation
\[\alpha^2-3\alpha+1=0.\]

The values of \(r_i\), \(s_i\), \(v_i\), \(w_i\) are linear functions of \(q_i\), \(u_i\) whose coefficients are linear functions of \(i\) in the case of \(r_i\), \(v_i\) and quadratic functions of \(i\) in the case of \(s_i\), \(w_i\).

Thus we find, when the constants are properly determined,
\[\begin{aligned} &r_i=-(2\log 6+\lambda i)u_i+\{\kappa-\lambda-2\log 29+\log 6-(\kappa+\lambda)i\}q_i, \\ &v_i=(3\log 6-\kappa i)u_i+(2\log 10+\lambda-2\kappa-\lambda i)q_i-\frac{5}{2}, \end{aligned}\]
where
\[\kappa=\frac{2}{5}\log\left(\frac{24^3.60^2}{7.29}\right),\quad \lambda=\frac{2}{5}\log\left(\frac{24^4.60}{7^3.29^3}\right).\]

The substitution of these values of \(r_i\) and \(v_i\) in the equations for determining \(s_i\) and \(w_i\), will give a pair of equations of the form
\[\begin{aligned} &s_{i+1}=s_i-w_i+(a+bi)q_i+(c+di)u_i-(1+\frac{5}{2}\log 29), \\ &w_{i+1}=2w_i-s_i+(e+fi)q_i+(g+hi)u_i-\frac{5}{2}\log 60, \end{aligned}\]
where \(a\), \(b\), \(c\), \(d\), \(e\), \(f\), \(g\), \(h\) are known constants, and \(q_i\), \(u_i\) are known linear functions of \(\alpha^i\), \(\alpha^{-i}\).

For example, the value of \(a\) is
\[(\log 24)^2-(\kappa-\lambda-2\log 29+\log 6)\log 24+(2\log 10+\lambda-2\kappa)\log 29.\]

From these equations we should obtain a result of the form
\[\begin{aligned} &s_i=Q_1\alpha^i+R_1\alpha^{-i}+C_1, \\ &w_i=Q_2\alpha^i+R_2\alpha^{-i}+C_2, \end{aligned}\] \NFolio{S4}{725}in which \(C_1\), \(C_2\) are constants and \(Q_1\), \(Q_2\), \(R_1\), \(R_2\) quadratic functions of \(i\), but the complete determination of these would occupy too much space to be given here.

\ShortRule
\Head{\emph{Sequel to Part II., Chapter I.} § 2.}
Since § 2 of this chapter was sent to press I have had asymptotic limits to \(\psi(x)\div x\) computed by means of a scheme whose stigmata contain simply and in combination all the prime numbers up to 13 inclusive. The numerical results obtained on the one hand and on the other the process employed to determine \emph{à priori} (so as to save the labour of working out the 30030 terms of a complete period) the minimum and maximum values (\(-1\) and 4) of the sum of the coefficients of any number of consecutive terms (the first included) in the stigmatic series proper to the scheme, appear to me too noteworthy to be consigned to oblivion.

This calculation differs from those that precede it in the circumstance that it does not attempt to give the \emph{optimistic} limits which the scheme will afford, notwithstanding which the limits actually obtained will be found to be each of them materially closer to unity than the optimistic limits furnished by any of the preceding schemes.

The scheme I adopt is [1, 6, 10, 14, 105; 2, 3, 5, 7, 11, 13, 385, 1001], which satisfies the necessary condition that the sums of the reciprocals of the numbers on the two sides of the semicolon are equal to one another.

The first thing to be done is to discover the maximum and minimum values of
\[\begin{aligned} S_n=&E\left(\frac{n}{1}\right)+E\left(\frac{n}{6}\right)+E\left(\frac{n}{10}\right)+E\left(\frac{n}{14}\right)+E\left(\frac{n}{105}\right) \\ &-E\left(\frac{n}{2}\right)-E\left(\frac{n}{3}\right)-E\left(\frac{n}{5}\right)-E\left(\frac{n}{7}\right)-E\left(\frac{n}{11}\right) \\ &-E\left(\frac{n}{13}\right)-E\left(\frac{n}{385}\right)-E\left(\frac{n}{1001}\right). \end{aligned}\]

On taking \(n\) equal to 66, it will be found that the value of \(S_n\) is \(-1\): I shall proceed to show that this is the minimum, in other words that \(-S_n\) cannot be so great as 2.

Denote the fractional part of any quantity \(x\) by \(F(x)\): if \(-S_n\) is not less than 2, then it may be shown that \emph{à fortiori}
\[F\left(\frac{n}{6}\right)+F\left(\frac{n}{10}\right)+F\left(\frac{n}{14}\right)-F\left(\frac{n}{2}\right)-F\left(\frac{n}{3}\right)-F\left(\frac{n}{5}\right)-F\left(\frac{n}{7}\right)+F\left(\frac{n}{105}\right),\]
say \(Q(n)+F\left(\frac{n}{105}\right)\) must not be less than 2, and therefore \(Q(n)\) must be \NFolio{S4}{726}greater than 1: now it is not difficult to show that \(Q(n)\) is only greater than unity when
\[n=106+210\kappa\text{ or }n=136+210\kappa\]
(\(\kappa\) being a positive integer). But corresponding to these two values it will be found that
\[\begin{aligned} &Q(106)+F\left(\frac{106}{105}\right)=\frac{1}{3}+\frac{2}{5}+\frac{3}{7}+\frac{1}{105}, \\ &Q(136)+F\left(\frac{136}{105}\right)=\frac{1}{3}+\frac{2}{5}+\frac{2}{7}+\frac{31}{105}, \end{aligned}\]
so that on either supposition \(Q(n)+F\left(\frac{n}{105}\right)\) is less than 2.

Hence the minimum value of \(S_n\) is \(-1\), and consequently, since the stigmatic excess is here \(8-5\), the maximum value, as appears from the footnote below, will be \(8-5+1\), that is 4\Fn{If we call \(c_n\) the coefficient of \(\psi\left(\frac{x}{n}\right)\) and \(S_n\) the sum of such coefficients up to \(c_n\) inclusive (regarding \(c_0\) and \(S_0\) as zero), and take \(\mu\) the least common multiple of the stigmata, we have, obviously, \[S_\mu=0,\quad c_n=c_{\mu-n},\text{ and }(S_n+S_{\mu-1-n})-(S_{n-1}+S_{\mu-n})=c_n-c_{\mu-n}=0.\] \NPar Consequently, \[S_n+S_{\mu-1-n}=S_0+S_{\mu-1}=-c_\mu=\eta\text{ (the stigmatic excess).}\] \NPar This is a valuable formula of verification, and moreover gives a rule for finding either the maximum or minimum coefficient-sum when the other sum is given; for if \(S_n\) has the maximum value, \(S_{\mu-1-n}=\eta-S_n\); if this is not the minimum let \(S_n'\) be less than \(\eta-S_n\), then \(S'_{\mu-1-n}\) will be greater than \(S_n\), contrary to hypothesis. Hence the minimum value of a coefficient-sum may be found by subtracting the maximum from the stigmatic excess and \emph{vice versâ}. \NPar (I may perhaps be allowed to add that this theorem suggests a generalization of itself, which I think it is safe to anticipate may be formally deduced from it, namely: \NPar \emph{If \(a_1\), \(a_2\), \(\ldots\), \(a_n\); \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_\nu\) be any given positive quantities (integer or fractional, rational or irrational) such that \(\Sigma a=\Sigma\alpha\), and if \(-m\), \(M\) be the least and greatest values that \(\Sigma E(ax)-\Sigma E(\alpha x)\) can assume when \(x\) is any positive quantity whatever, then \(M-m=\nu-n\).})}. (By the stigmatic excess for any scheme I mean the number of stigmata in the right-hand less the number of those in the left-hand set. This excess is obviously equal to the coefficient, with its sign changed, of \(\psi\left(\frac{x}{\mu}\right)\) in the stigmatic series, where \(\mu\) is any common multiple of the stigmata.)

It will be found, on summing up the numbers in Table B, that \(S_n\) first attains the value 4 when \(n=1891\), and the value \(-1\) when \(n=66\).

For the inferior limit the outstanding group consists of all the terms up to 1891 inclusive, and for the superior limit all the terms up to 66 inclusive. But in obtaining this limit advantage has been taken of the next three groups, which end with 78, 418, and 2068 respectively. Thus the extreme limit of the following table is 2068, instead of being 30030 (that is \(2.3.5.7.11.13\)) which is the number of terms in a complete period. It contains the coefficients of the first 2068 terms of the stigmatic series for the scheme [1, 6, 10, 14, 105; 2, 3, 5, 7, 11, 13, 385, 1001] written down in horizontal order in regular batches of ten, as was done in Table A for the \NFolio{S4}{727}scheme [1, 6, 10, 210, 231, 1155; 2, 3, 5, 7, 11, 105] with the unimportant difference that (for typographical convenience) negative coefficients are indicated by dots instead of by bars placed over them.

\Head{\textsc{Table B.}}
\Head{\emph{The coefficients of the first} 2068 \emph{terms of the stigmatic series to} [1, 6, 10, 14, 105; 2, 3, 5, 7, 11, 13, 385, 1001].}
\begingroup\predisplaypenalty=10000\noindent \[
\]\par\endgroup

In Tables I and II below, in addition to pairs of numbers \(-(\eta)+(\eta+\theta)\), meaning
\[-\psi\left(\frac{x}{\eta}\right)+\psi\left(\frac{x}{\eta+\theta}\right),\]
and \(+(\eta)-(\eta+\theta)\) meaning
\[+\psi\left(\frac{x}{\eta}\right)-\psi\left(\frac{x}{\eta+\theta}\right),\]
there will be found the unpaired numbers (15) and (66) in the one and (19), (229) and (1891) in the other; to understand how these are got, it should be observed that \(S_n\) (the sum of the first \(n\) numbers in Table B) first becomes 0 when \(n=15\), first becomes \(-1\) when \(n=66\) and first becomes 2, 3, 4 when \(n=19\), 229, 1891 respectively\Fn{Call \(\Sigma\) the sum of the infinite series given by Table B: it may then easily be verified that \[\{\psi(x)-\Sigma\}-\left\{\psi\left(\frac{x}{15}\right)+\psi\left(\frac{x}{66}\right)\right\}\] may be resolved into term-pairs of the form \[-\psi\left(\frac{x}{\eta}\right)+\psi\left(\frac{x}{\eta+\theta}\right)\] that shall contain among them all those in Table I, and \[\{\psi(x)-\Sigma\}+\left\{\psi\left(\frac{x}{19}\right)+\psi\left(\frac{x}{229}\right)+\psi\left(\frac{x}{1891}\right)\right\}\] into term-pairs of the form \(+\psi\left(\frac{x}{\eta}\right)-\psi\left(\frac{x}{\eta+\theta}\right)\) that shall contain among them all those in Table II above. \NPar The maximum value of \(S_n\) is here 4: if it had been 2, then instead of 3 unpaired positive terms appended to \(\{\psi(x)-\Sigma\}\) there would have been but 1. This is what happens for the scheme [1, 15; 2, 3, 5, 30] given in the footnote on p. \EdPage{\Pp{S4-710}{710}}: and accordingly, we see that \(\{\psi(x)-\Sigma\}+\psi\left(\frac{x}{17}\right)\), for that scheme, is resoluble into paired terms of the form \[+\psi\left(\frac{x}{\eta}\right)-\psi\left(\frac{x}{\eta+\theta}\right).\] So again, the minimum being 0 (instead of \(-1\)), there will be but 1 unpaired negative term to append to \(\{\psi(x)-\Sigma\}\), and accordingly, we see that \(\{\psi(x)-\Sigma\}-\psi\left(\frac{x}{6}\right)\) in that scheme is resoluble into term-pairs of the form \(-\psi\left(\frac{x}{\eta}\right)+\psi\left(\frac{x}{\eta+\theta}\right)\).}.
\[\begin{array}{rrr|rrr} & \text{\textsc{Table I.}} & & & \text{\textsc{Table II.}} & \\ & & +(15) & & & \\ -(17) & +(22) & & +(15) & -(17) & -(19) \\ -(19) & +(21) & & +(21) & -(31) & \\ -(23) & +(26) & & +(26) & -(29) & \\ -(29) & +(35) & & +(33) & -(43) & \\ -(41) & +(45) & & +(44) & -(61) & \\ -(47) & +(52) & & +(63) & -(73) & \\ -(59) & +(65) & +(66) & +(65) & -(71) & \\ -(67) & +(78) & & +(75) & -(103) & -(229) \\ -(79) & +(418) & & +(242) & -(271) & \\ -(107) & +(135) & & +(285) & -(323) & \\ -(210) & +(275) & & +(385) & -(421) & \\ -(289) & +(385) & & +(385) & -(439) & \\ -(419) & +(2068) & & +(440) & -(493) & \\ -(521) & +(585) & & +(494) & -(571) & \\ -(629) & +(795) & & +(770) & -(841) & \\ -(839) & +(936) & & +(1155) & -(1273) & -(1891) \\ -(1049) & +(1144) & & & & \\ -(1717) & +(1925) & & & & \end{array}\]

\NFolio{S4}{729}The reasoning employed in dealing with previous schemes serves to show that superior and inferior asymptotic limits to \(\psi(x)\div x\), which we shall call \(E_1\), \(F_1\) in order to distinguish them from the corresponding optimistic limits (\(E\), \(F\)), may be found from the equations
\[\left.\begin{aligned} &E_1=M+aE_1-bF_1 \\ &F_1=M+cF_1-dE_1 \end{aligned}\right\},\]
where \(a\) is the sum of the reciprocals of the numbers occurring
\[\begin{array}{ccccccc} & & & & \text{in Table I} & \text{with the sign} & + \\ b & \text{„} & \text{„} & \text{„} & \text{„} & \text{„} & - \\ c & \text{„} & \text{„} & \text{„} & \text{in Table II} & \text{„} & + \\ d & \text{„} & \text{„} & \text{„} & \text{„} & \text{„} & - \end{array}\]
and \(M\) is the stigmatic multiplier, namely
\[\begin{aligned} &a=\frac{1}{15}+\frac{1}{21}+\frac{1}{22}+\ldots+\frac{1}{2068}=\cdot 33352\ldots, \\ &b=\frac{1}{17}+\frac{1}{19}+\frac{1}{23}+\ldots+\frac{1}{1717}=\cdot 30580\ldots, \\ &c=\frac{1}{15}+\frac{1}{21}+\frac{1}{26}+\ldots+\frac{1}{1155}=\cdot 26966\ldots, \\ &d=\frac{1}{17}+\frac{1}{19}+\frac{1}{29}+\ldots+\frac{1}{1891}=\cdot 27742\ldots\FnM{en452}, \end{aligned}\]\FnT{en452}{The above values of \(a\), \(b\), \(c\), \(d\) give \(a+c=\cdot 603\ldots\) and \(ac-bd=\cdot 005\ldots\), and consequently the roots of the “characteristic” equation \(\rho^2-(a+c)\rho+(ac-bd)=0\) satisfy the necessary condition of being each less than unity in absolute value.} \NFolio{S4}{730}and
\[\begin{aligned} M=&\frac{1}{2}\log 2+\frac{1}{3}\log 3+\frac{1}{5}\log 5+\frac{1}{7}\log 7 \\ &+\frac{1}{11}\log 11+\frac{1}{13}\log 13+\frac{1}{385}\log 385+\frac{1}{1001}\log 1001 \\ &-\frac{1}{6}\log 6-\frac{1}{10}\log 10-\frac{1}{14}\log 14-\frac{1}{105}\log 105=\cdot 98859\ldots. \end{aligned}\]

Hence
\[\begin{aligned} &E_1=\frac{(1-c-b)M}{(1-a)(1-c)-bd}=1\cdot 04423\ldots, \\ &F_1=\frac{(1-a-d)M}{(1-a)(1-c)-db}=\cdot 95695\ldots, \end{aligned}\]
(so that the mean of \(E_1\) and \(F_1\) is less than \(\cdot 0006\Sic{493}\)), and \(\frac{E_1}{F_1}=1\cdot 09120\ldots\)\Fn{In Tables I and II above, the ratio \(\frac{\eta+\theta}{\eta}\) is greater than \(1\cdot 09120\ldots\) for every pair of terms, except \(-(1049)+(1144)\) in Table I. In the case of this pair, we have \(\frac{1144}{1049}=1\cdot 0905\ldots\), which shows that the exclusion of it from that table would have led to asymptotic limits better (but very slightly so) than those arrived at in the text.}.

Thus then (see footnote to p. \EdPage{\Pp{S4-694}{694}}) by taking \(x\) sufficiently great, the number of primes not exceeding \(x\), multiplied by \(\log x\) and divided by \(x\), may always be made to lie between the numbers
\[1\cdot 04423\ldots\text{ and }\cdot 95695\ldots,\]
the divergences of which from unity are
\[\cdot 04423\ldots\text{ and }\cdot 04304\ldots\text{ (as against}\]
Tchebycheff's
\[\cdot 10555\ldots\text{ and }\cdot 07807\Sic{494}\ldots).\]

These divergences, there is little doubt, would become even more nearly equal than they are, if anyone should feel inclined to undertake the very laborious task of extracting the \emph{optimistic} values (\(E\), \(F\)) from the scheme employed.

In order to understand this necessarily abbreviated sketch of a method more easy to think out and apply than to find language to express, I must not conceal that a careful study of the several schemes given, and of the principles embodied in the calculations relating to them, is a \emph{sine quâ non.} It may somewhat lighten the burden thrown upon the reader, if I add a few words concerning one or two points, perhaps inadequately explained in what precedes.

Let \(\mu\) be the least common multiple of the stigmata of any given harmonic scheme and \(S_n\) the sum of the coefficients of
\[\psi(x),\quad \psi\left(\frac{x}{2}\right),\quad \psi\left(\frac{x}{3}\right),\ldots\psi\left(\frac{x}{n}\right)\] \NFolio{S4}{731}in the corresponding stigmatic series. Then from the formula of combined with the equation which connects the stigmata, it follows that
\[S_\mu=0,\quad S_{n+\mu}=S_n.\]

Hence an infinite number of values of \(n\) will give \(S_n\) its greatest value; the difference of these values will be of the form \(k\mu-\mu'\) where \(\mu'\) may, and in general will, besides zero have various other values less than \(\mu\), thus giving rise to the collections of terms called \emph{groups} (see p. \EdPage{\Pp{S4-709}{709}}) of which the period of \(\mu\) terms will be composed. The same will be true when we substitute the word \emph{least} for \emph{greatest.}

If now \(i\) be taken \emph{any} number such that \(S_i\) has its greatest value it may be shown that the sum of all the terms in the stigmatic series subsequent to the one containing \(\psi\left(\frac{x}{i}\right)\) will be \emph{negative} or zero, and similarly when \(S_i\) has its least value such sum will be \emph{positive} or zero\Fn{The reason of this is that the sum of all the terms beyond the \(i\)th may be separated into partial sums, each containing \(\mu\) terms, which ultimately vanish. If now \[\gamma_1(k\mu+i+1)+\gamma_2(k\mu+i+2)+\ldots+\gamma_\mu(k\mu+i+\mu)\] be one of them, then \(\gamma_1+\gamma_2+\ldots+\gamma_t\) will be zero when \(t=\mu\), and will have a constant algebraical sign (or else be zero) when \(t<\mu\); from which it follows (see footnote p. \EdPage{\Pp{S4-722}{722}} where, be it observed, a coefficient \(+\lambda\) or \(-\lambda\) is supposed to be represented by a \emph{sequence} of \(\lambda\) black or \(\lambda\) white beads) that each partial sum may be decomposed into an aggregate of quantities of the form \(+(\eta)-(\eta+\theta)\) or \(-(\eta)+(\eta+\theta)\) according as the first coefficient in each such sum is positive or negative, and will therefore, if not zero, have the same algebraical sign as that coefficient has, namely \(-\) or \(+\) according as \(S_i\) has its greatest or least value.}; consequently when \(i\) is properly determined we can find immediately a superior limit in the one case and an inferior limit in the other, to the sum of the first \(i\) terms of the series.

I will conclude this portion of the subject with the remark that from the values of \(E_1\) and \(F_1\) it is easy to infer that if \(\mu\) is equal to or less than \((\cdot 95695\ldots)k-(1\cdot 04423\ldots)\), and \(x\) exceeds a certain ascertainable number whose value depends on \(k\) and \(\mu\), then between \(x\) and \(kx\) there will be found more than \(\mu\frac{x}{\log x}\) primes\Fn{In order that \(\mu\) may be positive (which ensures the existence of \emph{some} primes between \(x\) and \(kx\), when \(x\) exceeds a certain limit) it is only necessary to take \(k>1\cdot 09120\ldots\) (which differs very little from \(\frac{12}{11}\)), whereas if we limited ourselves to the results of the oft-quoted memoir of 1850, we could not prove the existence of prime numbers between \(x\) and \(kx\), for a given value of \(x\), however great, unless \(k\) exceeds \(\frac{6}{5}\).}.

\UnitStart{73}{PAPER 73}{73. Note on a Nine Schoolgirls Problem}
\NFolio{S4}{732}\PaperTitle{Note on a Nine Schoolgirls Problem}
\SourceLine{\emph{Messenger of Mathematics}, \textsc{xxii}. (1893), pp. 159, 160.}
\textsc{This} is a parallel question to the well-known one of fifteen schoolgirls extended to the supposition of their walking for \emph{one} week, three and three together, so that in any the same \emph{day} no two, and at the end of the \emph{week} no three, taking four walks a day, shall have walked more than once together.

Let us understand by the development of the array
\[
\]
the four arrangements
\[%
\]
(corresponding, in fact, to the four sets of three lines through the nine inflexions of a cubic).

If we suppose the nine girls to walk out four times a day, the same two never being together more than once in the same day, and that at the week's end each has been associated with every pair of the remaining eight, the above will serve to represent one day's walks. To find the other six, I first form the three following pairs of subsidiary arrays, by circular motion performed successively on the three columns of the primitive array, namely
\[%
\]

\NFolio{S4}{733}Then making any similarly placed line (I have taken the first) in each of the above six groups circulate in one direction as regards the three on the left, and in the opposite direction as regards the three on the right, we obtain six new arrays: these together with the original one furnish the following table:
\[%
\]

When the seven arrays in the above table are developed according to the rule previously given, the triads thus arising will be found to be all distinct or, which is the same thing, will comprise among them the whole of the eighty-four ternary combinations of the nine symbols. We have therefore in this table a solution of the proposed problem.

Of course the general problem, when \(n\) is any odd multiple of 3, is to construct sets of \(\frac{1}{2}(n-1)\) synthemes, each containing \(\frac{1}{3}n\) triads with no element in common, and to distribute the whole number of triads into \((n-2)\) such sets.

This problem I solved very many years ago, but I believe have nowhere published, for the case where \(n\) is any power of 3, by a method of compound rhythmical displacement strictly analogous to (but of course more intricate than) the one here exhibited.

\UnitStart{74}{PAPER 74}{74. On the Goldbach-Euler Theorem Regarding Prime Numbers}
\NFolio{S4}{734}\PaperTitle{On the Goldbach-Euler Theorem Regarding Prime Numbers}
\SourceLine{\emph{Nature}, \textsc{lv}. (1896--7), pp. 196, 197; 269.}
\textsc{In} the published correspondence of Euler there is a note from him to Goldbach, or, the other way, from Goldbach to Euler, in which a very wonderful theorem is stated which has never been proved by Euler or any one else, which I hope I may be able to do by an entirely original method that I have applied with perfect success to the problem of partitions and to the more general problem of denumeration, that is, to determine the number of solutions in positive integers of any number of linear equations with any number of variables. In applying this method I saw that the possibility of its success depended on the theorem named being true in a stricter sense than that used by its authors, of whom Euler verified but without proving the theorem by innumerable examples. As given by him, the theorem is this: \emph{every even number} may be broken up in one or more ways into two primes.

My stricter theorem consists in adding the words “where, if \(2n\) is the given number, one of the primes will be greater than \(\frac{n}{2}\), and the other less than \(\frac{3n}{2}\).” This theorem I have verified by innumerable examples. Such primes as these may be called mid-primes, and the other integers between 1 and \(2n-1\) extreme primes in regard to the range \(1,\penalty300  2,\penalty300  3\ldots,\penalty300  2n-1\).

I have found that with the exception of the number 10, Euler's theorem is true for the resolution of \(2n\) into two \emph{extreme} primes; but this I do not propose to consider at present, my theorem being that every even number \(2n\) may be resolved into the sum of two mid-primes of the range
\[(1, 2, 3\ldots, 2n-1).\] \NFolio{S4}{735}As, for example
\[\begin{aligned} 4&=2+2\quad 6=3+3\quad 8=3+5\quad 10=3+7 \\ 12&=5+7\quad 14=7+7\quad 16=5+11 \\ 18&=5+13=7+11\quad 20=7+13 \\ 40&=11+29=17+23\quad 50=13+37=19+31 \\ 100&=29+71=41+59 \\ 200&=61+139=73+127=\text{\&c.} \\ 500&=127+373=193+307=\text{\&c.} \\ 1000&=257+743=\text{\&c.} \end{aligned}\]

And so on.

My method of investigation is as follows. I prove that the number of ways of solving the equation \(x+y=2n\), where \(x\) and \(y\) are two mid-primes to the range \(2n-1\), that is twice the number\Fn{This number may be shown to be of the order \(\frac{n}{(\log n)^2}\), and a very fair approximate value of it is \(\frac{\mu^2}{n}\) where \(\mu\) is the number of mid-primes corresponding to the frangible number \(2n\).} of ways of breaking up \(2n\) into two mid-primes \(+\) zero or unity, according as \(n\) is a composite or a prime number, is exactly equal to the coefficient of \(x^{2n}\) in the series
\[\left(\frac{1}{1-x^p}+\frac{1}{1-x^q}+\ldots+\frac{1}{1-x^l}\right)^2\]
where \(p\), \(q\), \(\ldots\), \(l\) are the mid-primes in question. This coefficient, we know \emph{à priori}, is always a positive integer, and therefore if we can show that the coefficient in question is not zero, my theorem is proved, and as a consequence the narrower one of Goldbach and Euler. By means of my general method of expressing any rational algebraical fraction, say \(\phi x\), as a residue, by taking the distinct roots of the denominator, say \(\rho\), and writing the variable equal to \(\rho\epsilon^t\), and taking the residue with changed sign of \(\Sigma\rho^{-n}\epsilon^{-nt}\phi(\rho\epsilon^t)\), we can find the coefficient of \(x^n\) or (if we please to say so) of \(x^{2n}\) in the above square, and obtain a superior and an inferior limit to the same in terms of \(p\), \(q\), \(\ldots\), \(l\); and if, as I \emph{expect} (or rather, I should say, \emph{hope}) may be the case, these two limits do not include zero between them, the theorems (mine, and therefore \emph{ex abundantia} Euler's) will be apodictically established.

The two limits in question will be algebraic functions of \(p\), \(q\), \(\ldots\), \(l\), whereas the \emph{absolute} value of the coefficient included within these limits would require a knowledge of the residues of each of these numbers in respect to every other as a modulus, and of \(2n\) in respect of each of them. In a word, the limits will be algebraical, but the quantity limited is an algebraical function of the mid-primes \(p\), \(q\), \(r\), \(\ldots\), \(l\).

\emph{Postscript.} The shortest way of stating my refinement on the Goldbach-Euler theorem is as follows:---“It is always possible to find two primes \NFolio{S4}{736}\emph{differing by less than any given number} whose sum is equal to twice that number.”

Another more instructive and slightly more stringent statement of the new theorem is as follows. Any number \(n\) being given, it is possible to find two primes whose sum is \(2n\), and whose difference is less than \(n\), \(n-1\), \(n-2\), \(n-3\), according as \(n\) divided by 4 leaves the remainders 1, 0, \(-1\), \(-2\) respectively.

Major MacMahon, to whom and to the Council of the Mathematical Society of London I owe my renewed interest in this subject, informs me that in a very old paper in the \emph{Philosophical Magazine} I stated that I was in possession of “a subtle method, which I had communicated to Prof. Cayley,” of finding the number of solutions in positive integers of any number of linear equations in any number of variables. This method (never printed) must have been in essence identical with that which within the last month I have discovered and shall, I hope, shortly publish.

\ShortRule
I have verified the new law for all the even numbers from 2 to 1000, but will not encumber the pages of \emph{Nature} with the details. The approximate formula hazarded for the number of resolutions of \(2n\) into two primes, namely \(\frac{\mu^2}{n}\), where \(\mu\) is the number of mid-primes, does not always come near to the true value. I have reasons for thinking that when \(n\) is sufficiently great, \(\frac{\mu^2}{2n}\) may possibly be an inferior limit. The generating function
\[\left[\Sigma\frac{1}{1-x^p}\right]^2\]
is subject to a singular correction when the partible number \(2n\) is the double of a prime. In this case, since the development to be squared is
\[\mu+x^n+x^{2n}+\ldots+x^p+x^{2p}+\ldots+\text{\&c.},\]
the coefficient of \(x^{2n}\) will contain \(2\mu\), arising from the combination of 0 with \(2n\), which is foreign to the question, and accordingly the result given by the generating function would be too great by \(2\mu\).

This may be provided against by always rejecting the centre of the mid-range from the number of mid-primes. The formula will then in all cases give twice the number of ways of breaking up \(2n\) into two unequal primes. Another method would be to take as the generating function not the square of the sum, but the product of the fractions \(\frac{1}{1-x^p}\) (without casting out \(n\) when it is a prime), but this method would be inordinately more difficult to work with in computing series involving the roots of unity than the one \NFolio{S4}{737}chosen, which is in itself a felicitous invention\Fn{For the generating function we may take any power greater than 2, instead of the square, and the coefficient of \(x^{2n}\) will then be the number of couples making up \(2n\) multiplied by \((r^2-r)\mu^{r-1}\), which can be calculated by the same method as for the square, but is more difficult and must give rise to numerous theorems of great interest, arising from the multiform representation of the same quantity.}. Whether the method turns out successful or not, it at the very least gives an analytical expression for the number of ways of conjoining the mid-primes to make up \(2n\) without trial, which in itself is a somewhat surprising result. Having lost my preliminary calculations, it may be some little time before I shall be able to say whether the method does or does not contain a proof of the new theorem; but that this can be ascertained, there is no manner of doubt. This is the first serious attempt to deal with Euler's theorem, or to bring the question into line with the general theory of partitions.

It is proper to regard the range 1 to \(2n-1\) as consisting of two complementary flank regions, two lateral mid-prime regions, and a region reduced to a single term in the middle, as for example,
\[1, 2, 3 : 4, 5 : 6 : 7, 8 : 9, 10, 11.\]
Or, again,
\[1, 2, 3 : 4, 5, 6 : 7 : 8, 9, 10 : 11, 12, 13.\]
And the question of \(2n\) being resoluble into 2 primes breaks up into three, namely, whether \(2n\) can be composed with two flank primes, two lateral mid-primes, or with the number in the central region repeated.

\UnitStart{75}{PAPER 75}{75. On the Number of Proper Vulgar Fractions in Their Lowest Terms that Can be Formed with Integers not Greater than a Given Number}
\NFolio{S4}{738}\PaperTitle{On the Number of Proper Vulgar Fractions in Their Lowest Terms that Can be Formed with Integers not Greater than a Given Number}
\SourceLine{\emph{Messenger of Mathematics}, \textsc{xxvii}. (1898), pp. 1--5.}
A \textsc{slight} reflexion will show that the number of such fractions \(\left(\frac{1}{1}\text{ counting as one of them}\right)\) with the limit \(n\) is the sum of the totients of all the numbers from 1 to \(n\).

Let us use \(Ej\) as usual to denote the integer part of \(j\), \(\tau Ej\) to denote the totient (or number of numbers not exceeding and prime) to \(Ej\), and \(JEj\) to denote the sum of such totients for all numbers from 1 to \(j\). Then we may establish the following exact equation given by the author of this article, but without proof and with some slight inaccuracy, in the \emph{Phil. Mag.} for April, 1883. The equation is
\[JEj+JE(\frac{1}{2}j)+JE(\frac{1}{3}j)+\text{etc.},\]
or, more shortly,
\[\sum_1^\infty JE\frac{j}{i}=\frac{1}{2}\{(Ej)^2+(Ej)\}.\tag{1}\]

The proof is as follows. Remarking that \(E(j-1)=Ej-1\), the right-hand side of equation (1), when \(j\) is reduced to \(j-1\) obviously suffers a diminution equal to \(Ej\).

On the left-hand side of the equation any term \(JE\frac{j}{i}\) remains unaltered, when for \(j\) is written \((j-1)\), unless \(Ej\) is divisible by \(i\), in which case the term undergoes a diminution \(JEj\Sic{495}\). Thus for example \(J\frac{100}{11}-J\frac{99}{11}=0\), but \(J\frac{100}{5}-J\frac{99}{5}=J\Sic{496}(20)\). And, as in the case supposed, \(\frac{Ej}{i}\) is a factor of \(Ej\), the total diminution, when \(j-1\) replaces \(j\), will be the sum of the totients \NFolio{S4}{739}of the factors of \(Ej\), which by a known theorem equals \(Ej\). Hence equation (1) is satisfied for \(j\) if it is satisfied for \(j-1\), and as it is true when \(Ej=1\) it is true for all values of \(j\), as was to be proved. From equation (1) it follows that \(JEj\) is of the order \((Ej)^2\), and making
\[JEj=\frac{1}{2}\mu(Ej)^2+\epsilon j,\]
where \(\epsilon j\) is zero when \(j=\infty\), we obtain
\[\mu(1+\frac{1}{4}+\frac{1}{9}+\frac{1}{16}+\ldots)=1,\]
or
\[\mu=\frac{6}{\pi^2},\text{ or approximately }Jj=\frac{3j^2}{\pi^2}.\]

In the tables in the \emph{Phil. Mag.} for April and September, 1883, the value of \(Jj\) is computed up to \(j=1,000\) and compared with the mean value \(\frac{3}{\pi^2}j^2\). From this table it appears that \(Jj\) is always intermediate between \(\frac{3}{\pi^2}j^2\) and \(\frac{3}{\pi^2}(j+1)^2\), and much nearer to their mean, which to an insignificant fraction \emph{près} is the same as \(\frac{3}{\pi^2}(j^2+j)\), than it is to either extreme. The first, at least, of these statements ought to be susceptible of proof.

As a matter of philosophical interest as embodying a principle applicable to other cases, I will show how I originally found the value \(\frac{3}{\pi^2}j^2\) for the number of proper vulgar fractions in their lowest terms that can be formed by means of the first\Sic{497} integers.

It is obvious that the probability of any unknown number being divisible by a prime number \(i\) is \(\frac{1}{i}\), and of any two numbers, being each so divisible, is \(\frac{1}{i^2}\), so that the probability of two unknown numbers being each \emph{not} divisible either by 2, 3, 5, 7, \(n\), or any other prime, will be
\[\left(1-\frac{1}{2^2}\right)\left(1-\frac{1}{3^2}\right)\left(1-\frac{1}{5^2}\right)\left(1-\frac{1}{7^2}\right)\left(1-\frac{1}{n^2}\right)\ldots,\]
which we know is equal to the sum of the reciprocal\Sic{498} of the squares of the natural numbers, that is, is equal to \(\frac{6}{\pi^2}\). Hence the number of fractions in their lowest terms that can be got by combining each of \(j\) integers with each of \(i\Sic{499}\) others, found \emph{roughly} by adding together the probable expectation of any such combination consisting of two relative primes, will be \(\frac{6}{\pi^2}j^2\), and the number of \emph{proper} fractions in their lowest terms so capable of being formed will be the half of this or \(\frac{3j^2}{\pi^2}\). It appears incidentally from this \NFolio{S4}{740}that the average or mean value of the totient of any number is \(\frac{3}{\pi^2}\) into, or rather more than, \(\frac{3}{10}\)ths of that number.

In like manner, if we define a mid-prime to the number \(2n\) to be one which is greater than \(\frac{1}{2}n\) and less than \(\frac{3}{2}n\), the \emph{range} of numbers amongst which such primes are to be found will, to a unit \emph{près}, be \(n\). Let us call the number of such mid-primes \(\mu\). Then the probability of any number and its complement in respect to \(2n\) being each of them primes will be \(\frac{\mu^2}{n^2}\). If now we seek the number of solutions of the equation in prime numbers \(x+y=2n\), which will be an even or an odd number, according as \(n\) is a composite number or a prime, we may suppose a row of \(n\) white balls and \(n\) black balls, each series being marked with all the numbers from 1 to \(n\) inclusive. It follows from what has been said that the sum of the expectation of \(x\) being inscribed on any one of the white balls being itself a prime, and its complement \(2n-x\) upon one of the black balls being so likewise, will be \(n.\frac{\mu^2}{n^2}\), that is \(\frac{\mu^2}{n}\),\Fn{\(\mu\) is of the order of, and ultimately in a ratio of equality with, \(\frac{n}{\log n}\), in the sense that, however small \(\epsilon\) be taken, a limit \(L\epsilon\) can be found such that for all values of \(n\) beyond it, \(\mu\) will be limited on the two sides by \((1\pm\epsilon)\frac{n}{\log n}\); this follows demonstrably from a known theorem proved within the last few years, and as a consequence we see that the number of solutions in “mid-primes” of the equation \(x+y=2n\) will necessarily be of the same order as \(\frac{n}{(\log n)^2}\) and \emph{presumably} in a ratio of equality with it in the sense explained above, but this, of course, awaits demonstration.} and as the same will be true when \(x\) is a figure on a black ball and \(2n-x\) on a white, the total value of the expectation of the equation in \emph{primes} \(x+y=2n\) being satisfied will be the double of this, or \(\frac{2\mu^2}{n}\). I have had tables constructed for determining the number of the solutions of this equation (\(x\) and \(y\) being primes) from \(2n=2\) up to \(2n=500\).

Call the number of solutions for any value of \(n\), \(\theta\frac{\mu^2}{n}\); on taking the average value of \(\theta\) for all values of \(2n\) on the 1st, 2nd, 3rd, 4th, 5th, centuries respectively, it will be found that
\[\begin{aligned} \frac{1}{2}\theta&=\cdot 96344 \\ &=\cdot 99349 \\ &=1\cdot 00603 \\ &=\cdot 98281 \\ &=\cdot 99764, \end{aligned}\]
of which the sum is \(4\cdot 94341\) and the average is \(\cdot 98868\), agreeing with wonderful nearness to the rough estimate of the number of solutions being \(\frac{2\mu^2}{n}\).

\NFolio{S4}{741}I ought not, however, to suppress the fact that, from another point of view, this number might be expected to eventuate as \(\frac{\mu^2}{n}\) instead of \(\frac{2\mu^2}{n}\).

In equation (1) we may write \(F(j)\) for the sum of the totients of all the numbers not exceeding \(j\), and it then takes the form
\[\phi j=\frac{1}{2}\{Ej+(Ej)^2\}=Fj+F(\frac{1}{2}j)+F(\frac{1}{3}j)+F(\frac{1}{4}j)+\text{etc.},\]
which, by the well-known formula of reversion (see \emph{Phil. Mag.}, December, 1884\Fn{I do not know whether the annexed important case of reversion has been noticed or not: \(i\) being greater than unity, let \(\sigma_i\) denote the sum of the \emph{negative} \(i\)th powers of the prime numbers 2, 3, 5, 7, etc., and \(s_i\) the \emph{logarithm} of the sum of the negative \(i\)th powers of the natural numbers 1, 2, 3, 4, etc. (which, when \(i\) is an even integer, is a known quantity), then it is easily shown that \[s_i=\sigma_i+\frac{1}{2}\sigma_{2i}+\frac{1}{3}\sigma_{3i}+\frac{1}{4}\sigma_{4i}+\frac{1}{5}\sigma_{5i}+\text{etc.},\] and therefore by reversion \[\sigma_i=s_i-\frac{1}{2}s_{2i}-\frac{1}{3}s_{3i}-\frac{1}{5}s_{5i}+\frac{1}{6}s_{6i}-\frac{1}{7}s_{7i}+\frac{1}{10}s_{10i}+\text{etc.}\] \NPar A very general case for reversion arises when \(\phi i=\Sigma\frac{1}{n^2}\Sic{500}\phi\Sic{501}(n^s.i)\). In this last application of the formula \(r=1\), \(s=1\); in the case considered in the text relating to Farey series \(r=0\), \(s=-1\).}), gives
\[Fj=\phi j-\phi(\frac{1}{2}j)-\phi(\frac{1}{3}j)-\phi(\frac{1}{5}j)+\phi(\frac{1}{6}j)-\text{etc.}\]

Thus for example the number of terms in a Farey series with 17 as a limit should be equal to
\[\begin{aligned} &\frac{1}{2}(17-8-5-3+2-2+1-1-1+1+1-1) \\ &+\frac{1}{2}(289-64-25-9+4-4+1-1-1+1+1-1) \end{aligned}\]
that is \(\frac{1}{2}(1)+\frac{1}{2}(191)\) or 96, which is right\Fn{And so in general, since by a well-known theorem \[Ej-E(\frac{1}{2}j)-E(\frac{1}{3}j)+E(\frac{1}{6}j)+\text{etc.}\] is always equal to unity, so that \[(Ej)^2-2JEj+1=E(\frac{1}{2}j)^2+E(\frac{1}{3}j)^2-E(\frac{1}{6}j)^2+\text{etc.},\] we have always \[2JEj-1=(Ej)^2-E(\frac{1}{2}j)^2-E(\frac{1}{3}j)^2+E(\frac{1}{6}j)^2+\text{etc.}\] a very convenient, and, I believe, new formula for calculating the number of fractions in their lowest terms where neither numerator nor denominator exceeds \(j\). \NPar To this \(E\) theorem there exists a pendant which may be called the \(H\) theorem, namely let \(Hx\) mean the nearest integer (when there is one) to \(x\), but when \(x\) is midway between two integers \(Hx\) is to denote the first integer above \(x\); let \(p\), \(q\), \(r\), \(\ldots\) be the primes not exceeding the integer \(n\), and call \[H_n=n-\Sigma H\frac{n}{p}+\Sigma H\frac{n}{pq}-\Sigma H\frac{n}{pqr}+\text{etc.};\] then \(H_n\) will be the number of primes greater than \(n\) and less than \(2n\), so that \(H_n\) is always greater than zero; and if \(\epsilon(x)\) means unity or zero according as \(x\) is a prime or not, we shall always have \[H_n-H_{n-1}=\epsilon(2n-1)-\epsilon(n).\] \NPar I do not know whether this theorem has been previously noticed. It may be obtained by the Eratosthenes sieve process applied to the progression \(n+1\), \(n+2\), \(n+3\), \(\ldots\), \(2n\), replacing therein every prime number by unity. \NPar If not already known, it may be worth while to register the two following additional theorems concerning \(E_1n\) and \(H_1n\), by which I mean what \(E_n\) and \(H_n\) become when the even prime 2 does not count among the primes \(p\), \(q\), \(r\), which are less than \(n\), namely \[\begin{aligned} &E_1n=E\left(\frac{n}{2}\right)-\Sigma E\frac{n}{2p}+\Sigma E\frac{n}{2pq}+\text{etc.}=E\left(\frac{\log n}{\log 2}\right), \\ &H_1n=H\frac{n}{2}-\Sigma H\frac{n}{2p}+\Sigma H\frac{n}{2pq}+\text{etc.}=1. \end{aligned}\]}.

\NFolio{S4}{742}\ShortRule
This paper was sent by Professor Sylvester to the editor on Feb. 12th, 1897, with a letter in which he wrote “I could subsequently send you the valuable table referred to in the text, giving the number of solutions of the equation \(x+y=2n\) in prime numbers for all values of \(n\) up to 500.” In subsequent letters he made several slight additions to the paper. He corrected the proof sheets about the end of the month, and then added the first footnote and the last paragraph of the third note. His death took place on March 15th.

\clearpage\endgroup
\begingroup\EnterLanguage{fr}{en}{French original}{English}
\BookmarkAt{fr-2}{0}{The French papers in the original}
% The Collected Mathematical Papers of James Joseph Sylvester, Volume IV (Cambridge, 1912). The French papers in the original.
% AI transcription from the page photographs: read by Claude Opus 5.6 at effort low and, independently, by Claude Sonnet 5.6 at effort low; every difference decided on
% the photographs; the misprints checked by Claude Opus 5.6 at effort high; assembled and checked by Claude Opus 5.6 at effort max, 28 December 2026. CC0 1.0.
\selectlanguage{french}\NoAutoSpacing\frenchspacing
\UnitStart{2}{PAPER 2}{2. Sur les nombres de fractions ordinaires inégales qu'on peut exprimer en se servant de chiffres qui n'excèdent pas un nombre donné}
\NFolio{S4}{84}\PaperTitle{Sur les nombres de fractions ordinaires inégales qu'on peut exprimer en se servant de chiffres qui n'excèdent pas un nombre donné}
\SourceLine{\emph{Comptes Rendus}, \textsc{xcvi}. (1883), pp. 409--413.}
\textsc{Dans} le \emph{Philosophical Magazine}, 1881, p. 175, M. Airy, associé étranger de l'Institut, annonce qu'il a calculé, pour l'usage de l'Institution of civil Engineers, à Londres, les valeurs logarithmiques de toutes les fractions ordinaires \(\frac{m}{n}\), dans lesquelles \(m\) et \(n\) ne contiennent nul facteur commun et n'excèdent pas 100, arrangées dans l'ordre de leurs grandeurs, et que le nombre de ces fractions est 3043.

Je vais montrer qu'on peut appliquer la méthode dont M. Tchebycheff s'est servi dans sa théorie célèbre sur les nombres premiers, avec l'addition que j'y ai faite\Fn{Voir \emph{American Journal of Mathematics.}}, pour trouver des limites supérieures et inférieures au nombre d'un système pareil de fonctions\Sic{107} quand la limite des valeurs de \(m\) et de \(n\) est un nombre quelconque donné.

1. Je dis que si \(Ti\) signifie le nombre de nombres inférieurs et premiers à \(i\), nombre entier (ce que nous nommons, à Baltimore, le \emph{totient} de \(i\)), on aura l'identité
\[\sum_{r=\infty}^{r=1}\left(E\frac{i}{r}Tr\right)=\frac{i^2+i}{2}.\]

C'est une conséquence du théorème plus général que “si \(a_1\), \(a_2\), \(\ldots\), \(a_i\) sont des nombres entiers quelconques, et si l'on nomme le nombre des \(a\) qui contiennent \(r\) la fréquence de \(r\) par rapport au système des \(a\), et qu'on prenne le produit de la fréquence de \(r\) par son totient, la somme de ces produits (quand \(r\) prend toutes les valeurs de 1 jusqu'à l'infini) sera la somme des \(a\).”

\NFolio{S4}{85}2. Nommons \(Jx\) la somme-totient de \(x\), c'est-à-dire la somme des totients de tous les nombres qui n'excèdent pas la valeur de \(Ex\) (la partie entière de \(x\)).

Je me servirai désormais de \(\left(\frac{p}{q}\right)\) pour signifier la partie entière de \(\frac{p}{q}\).

Or écrivons les suites successives
\[\begin{array}{cccccccc} x, & x-1, & \ldots, & \left(\frac{x}{2}\right)+1; & \left(\frac{x}{2}\right), & \left(\frac{x}{2}\right)-1, & \ldots, & \left(\frac{x}{3}\right)+1; \\ \left(\frac{x}{3}\right), & \left(\frac{x}{3}\right)-1, & \ldots, & \left(\frac{x}{4}\right)+1; & \left(\frac{x}{4}\right), & \left(\frac{x}{4}\right)-1, & \ldots, & \left(\frac{x}{5}\right)+1; \\ \ldots, & \ldots, & \ldots, & \ldots; & \ldots, & \ldots, & \ldots, & \ldots; \\ \left(\frac{x}{2q-1}\right), & \left(\frac{x}{2q-1}\right)-1, & \ldots, & \left(\frac{x}{2q}\right)+1; & \left(\frac{x}{2q}\right), & \left(\frac{x}{2q}\right)-1, & \ldots, & \left(\frac{x}{2q+1}\right)+1; \\ \ldots, & \ldots, & \ldots, & \ldots; & \ldots, & \ldots, & \ldots, & \ldots; \end{array}\]
\(q\) augmentant \emph{ad libitum.}

Je dis que, “si \(r\) est un nombre entier quelconque qui se trouve dans les suites d'ordre impair, c'est-à-dire commençant avec \(x\), \(\left(\frac{x}{3}\right)\), \(\left(\frac{x}{5}\right)\), \(\ldots\), et si \(j=2i\) ou \(2i+1\), on aura
\[E\left(\frac{j}{r}\right)-2E\left(\frac{i}{r}\right)=1,\]
et que, si \(r\) appartient à une suite quelconque d'ordre pair, on aura
\[E\left(\frac{j}{r}\right)-2E\left(\frac{i}{r}\right)=0.\text{”}\]
Conséquemment, en appliquant le théorème précédent, on aura
\[\frac{j(j+1)}{2}-2\frac{i(i+1)}{2}=S_1+S_3+\ldots+S_{2q-1}+\ldots,\]
où \(S_{2q-1}\) est la somme des totients des nombres qui sont en même temps égaux ou inférieurs à \(E\frac{j}{2q-1}\) et plus grands que \(E\frac{j}{2q}\), c'est-à-dire
\[S_{2q-1}=J\left(\frac{j}{2q-1}\right)-J\left(\frac{j}{2q}\right).\]

Si donc on écrit
\[\theta x=Jx-J\frac{x}{2}+J\frac{x}{3}-J\frac{x}{4}+J\frac{x}{5}-J\frac{x}{6}+\ldots,\]
on aura, quand \(x=\) un nombre entier pair (soit \(2i\)),
\[\theta x=(2i^2+i)-(i^2+i)=i^2=\frac{x^2}{4},\]
et, quand \(x=\) un nombre entier impair (soit \(2i+1\)),
\[\theta x=(i+1)(2i+1)-(i^2+i)=\frac{(x+1)^2}{4}.\]

\NFolio{S4}{86}Avec l'aide de ces égalités, si \(x\) est un nombre positif quelconque entier ou fractionnel, on obtient facilement les inégalités
\[\begin{aligned} \theta x &= \text{ ou }>\frac{x^2-2x}{4} \\ \theta x &= \text{ ou }<\frac{x^2+2x+1}{4}. \end{aligned}\]

En appliquant à ces deux inégalités la méthode d'approximation successive que j'ai appliquée, dans le Mémoire cité, aux inégalités auxquelles est assujettie la fonction \(\psi(x)\) (\emph{voir} Serret, \emph{Algèbre supérieure}, édition de 1879, t. \textsc{ii}. p. 233), je parviens facilement et rigoureusement à démontrer que, étant donnée une quantité \(\epsilon\) aussi petite qu'on veut, on peut trouver une limite supérieure \(L\) et une limite inférieure \(\Lambda\) à \(Jx\), où
\[\begin{aligned} L &= \left(\frac{3}{\pi^2}+\eta\right)x^2-Ax+R(\log x) \\ \Lambda &= \left(\frac{3}{\pi^2}-\eta'\right)x^2-A'x+R'(\log x), \end{aligned}\]
où \(R(\log x)\), \(R'(\log x)\) sont tous les deux fonctions rationnelles et entières de \(\log x\) d'un degré fini, dont les coefficients aussi bien que \(A\) et \(A'\) restent toujours finis et où \(\eta\), \(\eta'\) sont tous les deux plus petits que \(\epsilon\).

Il s'ensuit que la fraction \(\frac{J(x)}{x^2}\) possède une valeur asymptotique \(\frac{3}{\pi^2}\) (ce qui n'est pas démontré pour la fraction analogue \(\frac{\psi x}{x}\), dans la théorie parallèle de M. Tchebycheff) et que la valeur de \(\frac{Jx}{x^2}\) approche indéfiniment près quand \(x\) est pris suffisamment grand de \(\frac{3}{\pi^2}\), c'est-à-dire de \(\cdot 30396\ldots\).

Il est facile de voir que la quantité \(Jx\) diminuée de l'unité n'est autre chose que le nombre des fractions dans les Tables pareilles à celles de M. Airy. Ainsi, pour le cas de \(x=100\) selon M. Airy, \(Jx=3044\). Pour ce cas \(\frac{3}{\pi^2}x^2=3039\cdot 6\).

Avec l'aide de ces limites on peut calculer la probabilité que deux nombres dont la limite supérieure est très grande soient premiers entre eux. Car si cette limite est \(x\), le nombre total des cas qui peuvent arriver est \(x^2\), et le nombre des cas pour lesquels les nombres choisis sont premiers entre eux sera \(2Jx-1\). Conséquemment, la probabilité en question sera \(\frac{6}{\pi^2}\).

M. Franklin, l'auteur de la belle démonstration, insérée dans les \emph{Comptes rendus}, du théorème d'Euler sur le produit \((1-x)(1-x^2)(1-x^3)\ldots\), a bien \NFolio{S4}{87}voulu m'adresser la remarque que cette conclusion peut être au moins confirmée, peut-être même absolument démontrée, de la manière suivante:

\(x\) étant pris très grand, la probabilité que deux nombres inférieurs à \(x\), pris au hasard, ne contiennent pas tous les deux le nombre premier \(p\), sera \(1-\frac{1}{p^2}\). Donc, la probabilité cherchée sera
\[\left(1-\frac{1}{2^2}\right)\left(1-\frac{1}{3^2}\right)\left(1-\frac{1}{5^2}\right)\left(1-\frac{1}{7^2}\right)\ldots,\]
qui est la réciproque de
\[1+\frac{1}{2^2}+\frac{1}{3^2}+\frac{1}{4^2}+\frac{1}{5^2}+\frac{1}{6^2}+\frac{1}{7^2}+\ldots,\]
c'est-à-dire est égal à \(\frac{6}{\pi^2}\).

Il y a une suite doublement infinie d'équations fonctionnelles exactes qu'on peut former avec les \(J(x)\). En particulier, il y a une série simplement infinie de telles fonctions où les signes sont alternativement positifs et négatifs, et conséquemment peuvent servir chacun à donner une suite infinie de limites à \(Jx\).

Ainsi, si l'on écrit
\[\begin{aligned} \theta x &= Jx-J\frac{x}{2} & \theta_2x &= 2J\frac{x}{2}-3J\frac{x}{3}+2J\frac{x}{4}-J\frac{x}{6} \\ &+J\frac{x}{3}-J\frac{x}{4} & &+2J\frac{x}{8}-3J\frac{x}{9}+2J\frac{x}{10}-J\frac{x}{12} \\ &+J\frac{x}{5}-J\frac{x}{6} & &+2J\frac{x}{14}-3J\frac{x}{15}+2J\frac{x}{16}-J\frac{x}{18} \\ &+\ldots & &+\ldots \\ &+\ldots & &+\ldots \end{aligned}\]
\[\begin{aligned} \theta_3x &= 3J\frac{x}{3}-4J\frac{x}{4}+3J\frac{x}{6}-4J\frac{x}{8}+3J\frac{x}{9}-J\frac{x}{12} \\ &+3J\frac{x}{15}-4J\frac{x}{16}+3J\frac{x}{18}-4J\frac{x}{20}+3J\frac{x}{21}-J\frac{x}{24} \\ &+3J\frac{x}{27}-4J\frac{x}{28}+3J\frac{x}{30}-4J\frac{x}{32}+3J\frac{x}{33}-J\frac{x}{34}\Sic{108} \\ &+\ldots \\ &+\ldots \end{aligned}\]
on aura toujours, quand
\[x=(k^2+k)i,\quad\theta_kx=\frac{x^2}{2(k^2+k)},\]
et quand
\[x=(k^2+k)i-1,\quad\theta_kx=\frac{(x+1)^2}{2(k^2+k)},\]
et, quel que soit le résidu de \(x\) par rapport au module \(k^2+k\), on peut calculer la valeur de \(\theta_kx\). Enfin, si \(x\) est une quantité positive quelconque, on trouvera
\[\theta_kx=\text{ ou }>\frac{x^2-x}{2(k^2+k)},\quad\theta_kx=\text{ ou }<\frac{x^2+2x+1}{2(k^2+k)}.\]

\UnitStart{3}{PAPER 3}{3. Note sur le théorème de Legendre cité dans une note insérée dans les Comptes Rendus}
\NFolio{S4}{88}\PaperTitle{Note sur le théorème de Legendre cité dans une note insérée dans les Comptes Rendus}
\SourceLine{\emph{Comptes Rendus}, \textsc{xcvi}. (1883), pp. 463--465.}
\textsc{Le} théorème de Legendre, cité par MM. de Jonquières et Lipschitz, est une conséquence immédiate d'un théorème logique bien connu, lequel, \emph{mis sous forme sensible}, équivaut à dire que, si \(A\), \(B\), \(C\), \(\ldots\) sont des corps avec la faculté de s'entrecouper, contenus dans un vase d'eau, et si \(a\), \(ab\), \(abc\), \(\ldots\) représentent symboliquement les volumes de \(A\), de la partie commune à \(A\) et à \(B\), de la partie commune à \(A\), \(B\), \(C\), \(\ldots\), alors le volume du liquide déplacé par la totalité des corps sera
\[\Sigma a-\Sigma ab+\Sigma abc-\ldots.\]

Conséquemment, ce théorème admet une généralisation infinie dont je donnerai un seul exemple.

Nommons les nombres premiers qui n'excèdent pas \(n\), nombres premiers subordonnés à \(n\), et distinguons entre eux ceux qui sont plus grands que \(\surd n\) comme supérieurs.

Le théorème de Legendre équivaut à dire que, si \(p_1\), \(p_2\), \(\ldots\), \(p_i\) sont les nombres premiers subordonnés à \(\surd n\), le nombre des nombres premiers subordonnés à \(n\) du genre supérieur augmenté de l'unité est égal à
\[n-\Sigma\left(\frac{n}{p_1}\right)+\Sigma\left(\frac{n}{p_1p_2}\right)-\Sigma\left(\frac{n}{p_1p_2p_3}\right)+\ldots.\]

Or, représentons la fonction \(\frac{1}{2}x(x+1)\) par \(\Delta x\); alors on aura le théorème que la \emph{somme} des nombres premiers subordonnés à \(n\) du genre supérieur augmenté de l'unité sera égale à
\[\Delta n-\Sigma p_1\Delta\left(\frac{n}{p_1}\right)+\Sigma p_1p_2\Delta\left(\frac{n}{p_1p_2}\right)-\ldots.\]

Par exemple, si \(n=11\), les nombres premiers subordonnés à 11 du genre supérieur seront 5, 7, 11, et les nombres premiers subordonnés à \(\surd n\) sont 2, 3.

\NFolio{S4}{89}On doit donc trouver, et en effet on trouve
\[(11.12)-2(5.6)-3(3.4)+6(1.2)=2(1+5+7+11).\]

Je saisis cette occasion pour dire que j'ai fait calculer la valeur de \(J(n)\), “somme-totient de \(n\),” pour toutes les valeurs entières de \(n\) jusqu'à 500, et je trouve que sans aucune exception \(J(n)\) est toujours plus grand que \(\frac{3}{\pi^2}(n^2)\) et plus petit que \(\frac{3}{\pi^2}(n+1)^2\).

Il reste à démontrer que ces limites sont d'application universelle pour un nombre entier quelconque \(n\).

On peut faire une extension illimitée du théorème donné dans le numéro précédent des \emph{Comptes rendus} sur les \emph{sommes-totients}, tout à fait analogue à l'extension ci-dessus donnée au théorème de Legendre sur les nombres premiers. Nommons, par exemple, \(u(j)\) la somme de tous les nombres premiers et inférieurs à \(j\), et \(Uj\) la somme
\[u(1)+u(2)+\ldots+u(j).\]

On établit facilement l'identité
\[\sum_{r=\infty}^{r=1}\Delta\left(E\frac{j}{r}\right)u\left(\frac{j}{r}\right)\Sic{109}=\frac{1}{6}j(j+1)(j+2),\]
où \(\Delta x\) signifie le nombre triangulaire \(\frac{1}{2}x(x+1)\), et avec ce théorème, en se servant, comme dans la théorie des sommes-totients, du principe de la division harmonique et en écrivant
\[Vj=Uj-2U\frac{j}{2}+3U\frac{j}{3}-4U\frac{j}{4}+5U\frac{j}{5}-\ldots,\]
on en déduit facilement
\[Vj=\frac{j^3}{12}-\frac{j}{3}\text{ quand }j\text{ est pair,}\]
\[Vj=\frac{(j+1)^3}{12}+\frac{j+1}{6}\text{ quand }j\text{ est impair, etc.}\]

Dans ma Note \emph{Sur le nombre des fractions ordinaires inégales}, etc., j'ai omis de dire que l'équation
\[\sum_rE\frac{j}{r}Tr=\frac{j^2+j}{2}\]
peut être écrite sous la forme
\[Jj+J\frac{j}{2}+J\frac{j}{3}+J\frac{j}{4}+\ldots=\frac{j^2+j}{2}.\tag{1}\]

\NFolio{S4}{90}De même, l'équation
\[\Sigma\Delta E \frac{j}{r} u \frac{j}{r}\Sic{110} = \frac{j(j+1)(j+2)}{6}\]
équivaut à l'équation
\[Uj + 2U\frac{j}{2} + 3U\frac{j}{3} + 4U\frac{j}{4} + \ldots = \frac{j(j+1)(j+2)}{6}. \tag{2}\]

Il est facile de démontrer, avec l'aide des équations (1) et (2), que les valeurs asymptotiques de \(\frac{Jj}{j^2}\) et \(\frac{Uj}{j^3}\) pour \(j\) indéfiniment grand sont \(\frac{3}{\pi^2}\) et \(\frac{1}{\pi^2}\) respectivement.

Cauchy, MM. Halphen et Lucas ont écrit sur \emph{les suites de Farey}. Il est donc bon de faire remarquer que \(Jj\) est le nombre des fractions et \(Uj\) la somme des numérateurs des fractions dans une telle suite pour laquelle la limite donnée est \(j\).

\UnitStart{4}{PAPER 4}{4. Sur le produit indéfini 1 - x . 1 - x² . 1 - x³ …}
\NFolio{S4}{91}\PaperTitle{Sur le produit indéfini \(1 - x . 1 - x^2 . 1 - x^3 \ldots\)}
\SourceLine{\emph{Comptes Rendus}, \textsc{xcvi}. (1883), p. 674.}
\textsc{Dans} le \emph{Johns Hopkins Circular}, numéro de février, on trouvera l'explication d'une méthode \emph{graphique} pour convertir les produits continus en séries. J'ai appliqué cette méthode pour obtenir la formule connue (Cayley, \emph{Elliptic Functions}, p. 296)
\[\begin{aligned} &\frac{1}{1 - ax . 1 - ax^2 . 1 - ax^3 \ldots} \\ &\quad = 1 + \frac{xa}{1 - x . 1 - ax} + \frac{x^4a^2}{1 - x . 1 - x^2 . 1 - ax . 1 - ax^2} \\ &\quad + \frac{x^9a^3}{1 - x . 1 - x^2 . 1 - x^3 . 1 - ax . 1 - ax^2 . 1 - ax^3} + \ldots. \end{aligned}\]

Je me suis demandé quelle serait l'expression obtenue en appliquant la même construction (ou dissection) graphique (qui fournit la formule citée en haut), au produit \(1 + ax . 1 + ax^2 . 1 + ax^3 \ldots\), et j'ai trouvé sans aucune difficulté l'expression suivante:
\[\begin{aligned} &1 + xa \frac{1 + ax^2}{1 - x} + x^5a^2 \frac{1 + ax . 1 + ax^4}{1 - x . 1 - x^2} + \ldots \\ &\quad + x^{\frac{3j^2 - j}{2}} a^j \frac{1 + ax . 1 + ax^2 \ldots 1 + ax^{j-1}}{1 - x . 1 - x^2 \ldots 1 - x^{j-1}} . \frac{1 + ax^{2j}}{1 - x^j} + \ldots. \end{aligned}\]

En faisant \(a = -1\), on obtient
\[\begin{aligned} &1 - x . 1 - x^2 . 1 - x^3 \ldots \\ &\quad = 1 - x(1 + x) + x^5(1 + x^2) + \ldots + (-)^j x^{\frac{3j^2 - j}{2}} (1 + x^j) + \ldots. \end{aligned}\]

C'est le théorème bien connu d'Euler, lequel, sous ce point de vue, n'est qu'un corollaire d'un théorème plus général.

Par la même méthode, j'obtiens la série pour les \emph{thêta} fonctions et d'autres séries beaucoup plus générales, sans calcul algébrique aucun.

\UnitStart{5}{PAPER 5}{5. Sur un théorème de partitions}
\NFolio{S4}{92}\PaperTitle{Sur un théorème de partitions}
\SourceLine{\emph{Comptes Rendus}, \textsc{xcvi}. (1883), pp. 674, 675.}
\textsc{Soient} \(s_1\), \(s_2\), \(\ldots\), \(s_i\) des suites de nombres consécutifs, telles que le plus petit terme dans aucune d'elles n'excède de plus de l'unité le plus grand terme dans la suite qui précède; bien entendu que \(i\) peut devenir l'unité et qu'une suite quelconque peut se réduire à un seul terme. On peut envisager ce système de suites comme une partition de la somme des nombres contenus dans leur totalité: alors on aura le théorème suivant:

\emph{Le nombre de systèmes de \(i\) suites de nombres consécutifs dont la somme est \(N\) est le même que le nombre de partitions de \(N\) qu'on peut former avec les repétitions\Sic{111} de \(i\) nombres impairs.} Comme exemple, en faisant \(N = 10\) et \(i = 1\), \(2\), \(3\) successivement, on aura d'un côté les divers groupes de partitions
\[\begin{array}{cccc} 10 & 9, 1 & 1, 2, 7 & 1, 3, 6 \\ 1, 2, 3, 4 & 8, 2 & 2, 3, 5 & \\ & 7, 3 & 1, 4, 5 & \\ & 6, 4 & & \end{array}\]
et de l'autre (en se servant d'un indice supérieur pour signifier le nombre des réflexions\Sic{112} de sa base),
\[\begin{array}{cccc} 5^2 & 9, 1 & 3^3, 1 & 1^2, 3, 5 \\ 1^{10} & 7, 3 & 3^2, 1^4 & \\ & 7, 1^3 & 3, 1^7 & \\ & 5, 1^5 & & \end{array}\]

En ajoutant ensemble les équations qui, pour la même valeur de \(N\), répondent à toutes les valeurs possibles de \(i\), on retombe sur le théorème bien connu d'Euler que \emph{le nombre des partitions de \(N\), en excluant seulement les répétitions, est le même que le nombre de ses partitions en excluant seulement les nombres pairs}. Ainsi, on peut envisager ce dernier théorème comme un corollaire d'un théorème bien autrement profond et qui n'est pas du tout facile à démontrer, sinon pour le cas le plus simple, c'est-à-dire quand il n'y a qu'une seule suite. Pour ce cas, le théorème peut s'exprimer en disant que \emph{le nombre de suites de nombres consécutifs dont la somme est \(N\) est égal au nombre de diviseurs impairs de \(N\)}.

\UnitStart{6}{PAPER 6}{6. Preuve graphique du théorème d'Euler sur la partition des nombres pentagonaux}
\NFolio{S4}{93}\PaperTitle{Preuve graphique du théorème d'Euler sur la partition des nombres pentagonaux}
\SourceLine{\emph{Comptes Rendus}, \textsc{xcvi}. (1883), pp. 743--745.}
\textsc{Une} partition quelconque de \(n\) peut être représentée par un assemblage de points uniformément distribués sur un plan et limités par deux lignes droites. Ainsi, par exemple, l'arrangement suivant:
\[\begin{matrix} \bullet & \bullet & \bullet & \bullet & \bullet & \bullet & \bullet \\ \bullet & \bullet & \bullet & \bullet & \bullet & & \\ \bullet & \bullet & \bullet & \bullet & \bullet & & \\ \bullet & \bullet & \bullet & & & & \\ \bullet & \bullet & & & & & \end{matrix}\]
sera la représentation graphique de la partition du nombre \(22\) dans les parties
\[7, 5, 5, 3, 2.\]
Mais, de plus, un tel arrangement de points peut être distribué dans un carré et deux groupes que je nommerai \emph{latéral} et \emph{inférieur}. Ainsi, l'arrangement écrit ci-dessus peut être décomposé dans un carré de neuf points, dans un groupe latéral de huit et dans un groupe inférieur de cinq points.

Considérons les partitions de \(n\) dans \(j\) parties \emph{inégales}. Tous les arrangements de points qui correspondent à ces partitions peuvent être classifiés selon la valeur du côté du carré qui y correspond et que je nommerai \(\theta\). Alors, pour une valeur donnée de \(\theta\), le groupe latéral contiendra nécessairement ou \(\theta\) ou \(\theta - 1\) lignes de points, car autrement il y aurait des parties égales dans l'arrangement. Dans le premier cas, le nombre de colonnes dans ce groupe inférieur peut être un nombre quelconque, mais pas plus grand que \(\theta\); dans le second cas, pas plus grand que \(\theta - 1\). Donc, en se rappelant que le nombre de partitions de \(\nu\) en \(\theta\) parties inégales est le coefficient de \(x\Sic{113}\) dans le développement de
\[\frac{x^{\frac{\theta^2 + \theta}{2}}}{1 - x . 1 - x^2 \ldots 1 - x^\theta}\]
et que le nombre de partitions de \(\nu\) dans \(j - \theta\) parties inégales et pas plus grandes que \(\theta\) est le coefficient de \(x^\nu a^{j-\theta}\) dans le développement de
\[(1 + ax)(1 + ax^2) \ldots (1 + ax^\theta),\]
on voit que, quand le nombre de lignes dans le groupe latéral est \(\theta\), le nombre \NFolio{S4}{94}total d'arrangements de \(n\) dans \(j\) parties inégales qui correspondent à cette espèce de distribution sera le coefficient de \(x^{n-\theta^2}a^{j-\theta}\) dans le développement de
\[\frac{1 + ax . 1 + ax^2 \ldots 1 + ax^\theta}{1 - x . 1 - x^2 \ldots 1 - x^\theta} x^{\frac{\theta^2 + \theta}{2}}.\]
De même, le nombre des partitions qui correspondent à la seconde hypothèse sera le coefficient de \(x^{n-\theta^2}a^{j-\theta}\) dans le développement de
\[\frac{1 + ax . 1 + ax^2 \ldots 1 + ax^{\theta-1}}{1 - x . 1 - x^2 \ldots 1 - x^{\theta-1}} x^{\frac{\theta^2 - \theta}{2}}.\]

En donnant à \(\theta\) toutes les valeurs depuis \(1\) jusqu'à l'infini, on obtiendra toutes les partitions de \(n\) dans \(j\) parties inégales. Les cas où \(\theta\) excède \(j\) n'offrent rien d'exceptionnel, car, pour ces cas, le coefficient de \(a^{j-\theta}\) dans les deux fonctions génératrices sera nul.

Or le coefficient de \(x^{n-\theta^2}a^{j-\theta}\) dans chacune de ces deux fonctions est le même que le coefficient de \(x^n a^j\) dans les produits qui résultent de leur multiplication par \(x^{\theta^2}a^\theta\).

En comparant les coefficients de \(x^n a^j\) pour toute valeur de \(n\) et \(i\Sic{114}\), on trouve donc
\[\begin{aligned} &(1 + xa)(1 + x^2a)(1 + x^3a) + \ldots\Sic{115} \\ &\quad = 1 + \frac{1 + ax}{1 - x} x^2a + \frac{1 + ax . 1 + ax^2}{1 - x . 1 - x^2} x^7a^2 + \ldots \\ &\quad + \frac{1 + ax . 1 + ax^2 \ldots 1 + ax^\theta}{1 - x . 1 - x^2 \ldots 1 - x^\theta} x^{\frac{3\theta^2 + \theta}{2}} a^\theta + \ldots \\ &\quad + xa + \frac{1 + ax}{1 - x} x^5a^2 + \ldots \\ &\quad + \frac{1 + ax . 1 + ax^2 \ldots 1 + ax^{\theta-1}}{1 - x . 1 - x^2 \ldots 1 - x^{\theta-1}} x^{\frac{3\theta^2 - \theta}{2}} a^\theta + \ldots. \end{aligned}\]

En mettant \(a = -1\), on obtient ainsi
\[1 - x . 1 - x^2 . 1 - x^3 - \ldots\Sic{116} = 1 - x - x^2 - \ldots + (-)^\theta \left( x^{\frac{3\theta^2 - \theta}{2}} + x^{\frac{3\theta^2 + \theta}{2}} \right) + \ldots,\]
ce qui est le théorème d'Euler.

En réunissant les deux séries dans une seule, on obtient, pour le cas général,
\[\begin{aligned} &(1 + xa)(1 + x^2a)(1 + x^3a) + \ldots\Sic{117} \\ &= 1 + \frac{1 + ax^2}{1 - x} xa + \frac{1 + ax . 1 + ax^4}{1 - x . 1 - x^2} x^5a^2 + \frac{1 + ax . 1 + ax^2 . 1 + ax^6}{1 - x . 1 - x^2 . 1 - x^3} x^{12}a^3 + \ldots, \end{aligned}\]
c'est-à-dire l'équation que j'ai donnée dans la Note précédente.

Je dois dire que c'est M. Durfee, étudiant à Baltimore, qui, le premier (dans un tout autre problème), a fait usage du genre de décomposition d'une \emph{assemblée régulière} de points dans un carré et deux groupes supplémentaires dont j'ai profité dans l'analyse précédente (voir \emph{Johns Hopkins Circular},).

\UnitStart{7}{PAPER 7}{7. Démonstration graphique d'un théorème d'Euler concernant les partitions des nombres}
\NFolio{S4}{95}\PaperTitle{Démonstration graphique d'un théorème d'Euler concernant les partitions des nombres}
\SourceLine{\emph{Comptes Rendus}, \textsc{xcvi}. (1883), pp. 1110--1112.}
\textsc{Comme} confirmation de la puissance de la méthode graphique appliquée à la théorie des partitions, la preuve suivante d'un théorème que je crois être nouveau ne sera pas, je l'espère, tout à fait dépourvue d'intérêt pour les géomètres; car il serait, il me semble, assez difficile d'en trouver une preuve directe analytique au moyen de la comparaison de fonctions génératrices, comme on le fait ordinairement pour des théorèmes de ce genre.

Euler a trouvé facilement, par une comparaison de telles fonctions, que le nombre de partitions de \(n\) en nombres impairs est le même que le nombre de partitions de \(n\) en nombres inégaux; je précise ce théorème en ajoutant que le nombre de partitions de \(n\) en nombres impairs, qui se divisent en \(i\) groupes de nombres distincts, est égal au nombre de partitions de \(n\) en \(i\) suites tout à fait distinctes de nombres consécutifs.

Nommons \(U\) une partition en nombres impairs et \(V\) une partition en nombres inégaux.

Je dis qu'on peut passer de \(U\) à \(V\) par la méthode suivante. Supposons, par exemple, que \(U\) soit la partition \(11.11.7.7.7.5\).

Je forme deux assemblages réguliers de points en prenant dans l'un d'eux, sur chaque ligne, un nombre de points égal à \(\frac{11 + 1}{2}\), \(\frac{11 + 1}{2}\), \(\frac{7 + 1}{2}\), \(\frac{7 + 1}{2}\), \(\frac{7 + 1}{2}\), \(\frac{5 + 1}{2}\), et l'autre assemblage en diminuant de l'unité chacun de ces nombres de points. On forme ainsi ces deux assemblages:
\[\overset{1.}{\overbrace{\begin{matrix} \bullet & \bullet & \bullet & \bullet & \bullet & \bullet \\ \bullet & \bullet & \bullet & \bullet & \bullet & \bullet \\ \bullet & \bullet & \bullet & \bullet & & \\ \bullet & \bullet & \bullet & \bullet & & \\ \bullet & \bullet & \bullet & \bullet & & \\ \bullet & \bullet & \bullet & & & \end{matrix}}} \quad \overset{2.}{\overbrace{\begin{matrix} \bullet & \bullet & \bullet & \bullet & \bullet \\ \bullet & \bullet & \bullet & \bullet & \bullet \\ \bullet & \bullet & \bullet & & \\ \bullet & \bullet & \bullet & & \\ \bullet & \bullet & \bullet & & \\ \bullet & \bullet & & & \end{matrix}}}\]
et, en comptant le nombre de points dans les \emph{angles} successifs de chaque figure, on obtient, dans l'un, \(11\), \(9\), \(5\), \(2\), et, dans l'autre, \(10\), \(8\), \(3\); en les réunissant, on obtient la partition
\[11.10.9.8.5.3.2,\]
qui est un \(V\).

\NFolio{S4}{96}Or il est facile de voir que dans cette méthode de transformation \(U\) devient \(V\), et l'on démontre (en construisant un certain système d'équations linéaires) que, pour un \(V\) quelconque donné, on peut trouver un et un seul \(U\) qui se transformera dans ce \(V\), de sorte qu'il y a correspondance un à un entre la totalité des \(U\) et la totalité des \(V\), ce qui sert à démontrer le théorème original d'Euler. Mais si tel était le but de cette recherche, cette méthode de transformation serait peine perdue, car il existe une tout autre méthode, infiniment plus simple, d'établir une telle correspondance: on la trouvera expliquée dans le cahier de l'\emph{American Journal of Mathematics} qui va paraître. L'utilité de cette méthode spéciale de créer la correspondance consiste en ceci: que le \(V\) ainsi conjugué avec un \(U\) contiendra le même nombre de suites distinctes de nombres consécutifs que le \(U\) contient de nombres impairs distincts: cela veut dire que le nombre des lignes inégales (disons \(i\)) dans l'un ou l'autre assemblage de points est toujours égal à \(j\), nombre de suites distinctes obtenu en opérant de la manière expliquée ci-dessus. La preuve en est facile; car si l'on enlève l'angle extérieur à l'un et à l'autre des assemblages, on verra facilement que quatre cas se présenteront: pour un de ces cas, \(j\) ne change pas de valeur, à cause du changement opéré dans les deux assemblages; dans un autre cas, \(j\) subira une diminution de deux unités, et dans les deux cas intermédiaires d'une seule unité. Ces cas correspondent aux quatre suppositions qui résultent de la combinaison des hypothèses que les deux premières lignes ou les deux premières colonnes dans l'un ou l'autre des assemblages sont ou ne sont pas égales entre elles: de sorte qu'on verra facilement que le \(j\) et le \(i\) seront toujours diminués de la même quantité, ou \(0\), ou \(1\) ou \(2\), et conséquemment on aura \(i - j\) \emph{constant}; si l'on enlève l'un après l'autre les angles des deux assemblages jusqu'à ce qu'on arrive à un assemblage qui sera de l'une ou l'autre des quatre formes suivantes:
\[\overset{1.}{\overbrace{\begin{matrix} \bullet & \bullet & \bullet & \bullet & \bullet \\ \bullet & & & & \\ \bullet & & & & \\ \bullet & & & & \\ \bullet & & & & \end{matrix}}} \quad \overset{2.}{\overbrace{\begin{matrix} \bullet & \bullet & \bullet & \bullet & \bullet & \bullet \\ & & & & & \\ & & & & & \\ & & & & & \\ & & & & & \end{matrix}}} \quad \overset{3.}{\begin{matrix} \bullet \\ \bullet \\ \bullet \\ \bullet \\ \bullet \end{matrix}} \quad \overset{4.}{\begin{matrix} \bullet \\ \\ \\ \\ \\ \end{matrix}}\]
pour lesquels cas \(i = 2\), \(j = 2\); \(i = 1\), \(j = 1\); \(i = 1\), \(j = 1\); \(i = 1\), \(j = 1\); respectivement on aura toujours ainsi \(i = j\), de sorte qu'il y a correspondance une à une entre les partitions du même nombre \(n\) qui contiennent justement \(i\) nombres impairs répétés (ou non) à volonté, et celles qui contiennent justement \(i\) suites distinctes de nombres consécutifs, et conséquemment il y aura le même nombre des unes et des autres: ce qui est le théorème que j'ai voulu démontrer.

\UnitStart{8}{PAPER 8}{8. Sur un théorème de partitions de nombres complexes contenu dans un théorème de Jacobi}
\NFolio{S4}{97}\PaperTitle{Sur un théorème de partitions de nombres complexes contenu dans un théorème de Jacobi}
\SourceLine{\emph{Comptes Rendus}, \textsc{xcvi}. (1883), pp. 1276--1280.}
\textsc{Dans} le \emph{Journal de Crelle}, t. \textsc{xxxii}. p. 166, Jacobi fait la remarque que le développement en série de \(\Theta_1 x\) donne lieu à un théorème que j'exprime de la manière suivante.

\emph{Soient \(a\) et \(b\) deux quantités \(c = a + b\); alors le produit infini}
\[(1 \mp q^a)(1 \mp q^b)(1 - q^c)(1 \mp q^{a+c})(1 \mp q^{b+c})(1 - q^{2c}) \ldots = \sum_{-\infty}^{+\infty} (\mp)^i q^{\frac{i^2c + i(a-b)}{2}}.\]

Ce théorème étant vrai pour un nombre infini de valeurs de \(\frac{a}{b}\) sera, par sa forme même, nécessairement vrai quand \(a\) et \(b\) sont de\Sic{118} symboles absolument arbitraires, et l'on voit facilement que, pour le montrer dans ce sens universel, il suffira d'énoncer un certain théorème sur les nombres complexes dont voici l'énoncé:

\emph{Désignons par \(C\), \(B\), \(A\) des nombres complexes de la forme \(fc\), \(fc + b\), \(fc + a\), où \(f\) est ou zéro ou un nombre entier et positif quelconque.}

\emph{Considérons un arrangement composé avec des \(C\), des \(B\) et des \(A\) non répétés ou avec des \(C\), \(B\), \(A\) pris seuls ou combinés deux à deux, en excluant les arrangements (que je nomme exceptionnels) qui ne contiennent que des \(B\) formant une série arithmétique dont \(b\) est le dernier terme et \(c\) la différence constante, ou des \(A\) formant une série semblable dont \(a\) est le dernier terme.}

\emph{Par le caractère majeur et le caractère mineur d'un tel arrangement, je désigne la parité ou l'imparité du nombre} total \emph{des termes et du nombre des \(C\) qu'il contient. Je dis qu'à chaque arrangement (non exceptionnel) on peut en associer un autre pareil dont la somme totale des éléments (les \(A\), \(B\), \(C\)) sera la même, mais dont les caractères seront tous les deux opposés.}

La démonstration deviendra plus claire en se servant de la notation suivante. En désignant par \(X\) un symbole d'une série de termes, je me servirai de \(X\) et de \(X\)\Sic{119} pour signifier le terme le plus haut et le terme le plus \NFolio{S4}{98}bas de la série, et en me servant de \(Y\) ou \(Z\) pour signifier un symbole ou simple ou affecté de marques quelconques, j'emploie les notations
\[Y = 0, \quad Y + Z = 0, \quad Y > 0, \quad Y + Z > 0,\]
pour signifier que les \(Y\) manquent, que les \(Y\) et les \(Z\) manquent tous les deux, que les \(Y\) ne manquent pas, que les \(Y\) et les \(Z\) ne manquent pas tous les deux.

Je divise les \(B\) (d'un arrangement quelconque) en deux espèces, \({}'B\) et \(B'\), dont \({}'B\) représente un \(B\) appartenant à la série arithmétique (la plus grande qu'on puisse former) commençant avec le plus grand \(B\), et \(B'\) les autres \(B\) qui se trouvent dans l'arrangement.

Ainsi je divise les \(A\) en \({}_{,}A\) et en \(A_{,}\); \(A_{,}\) signifie un \(A\) appartenant à la série arithmétique la plus grande qu'on puisse former, dont \(a\) est le terme minimum (de sorte que, si l'arrangement ne contient pas un \(a\), \(A_{,}\) manque) et \({}_{,}A\) signifie les autres \(A\) de l'arrangement.

Finalement un point au centre d'un symbole à droite ou à gauche signifiera ce symbole diminué ou augmenté respectivement de \(c\).

On voit que dans cette notation les arrangements exceptionnels seront exprimés ainsi: ceux qui appartiennent à l'une des deux classes par les conditions \({}'B\Sic{120} - b = 0\) avec \(A + C = 0\), et les autres par les conditions \(B = 0\) avec \({}_{,}A + C = 0\).

Je divise les arrangements non exceptionnels en trois classes, dont les conditions seront respectivement les suivantes:

Première classe:
\[{}'\underset{\cdot}{B} - b > 0 \text{ ou } ({}'\underset{\cdot}{B} - b = 0 \text{ avec } \underset{\cdot}{C} - c \leqq {}'\dot{B} - b).\]

Deuxième classe:
\[{}'B\Sic{121} - b = 0 \text{ avec } (\underset{\cdot}{C} - c > {}'\dot{B} - b \text{ ou } C = 0, \text{ mais } A + C > 0),\]
ou
\[B = 0 \text{ avec } (A = 0 \text{ ou } \underset{\cdot}{A} - a \Egt C\Sic{122}).\]

Troisième classe:
\[B = 0 \text{ avec } A > 0 \text{ et } \underset{\cdot}{A} - a < \underset{\cdot}{C} \text{ et } {}_{,}A + C > 0.\]

Toutes les hypothèses possibles se trouvent comprises dans ces tableaux des arrangements exceptionnels et non exceptionnels.

A chacune des trois classes des derniers je vais assigner un opérateur qui peut être appliqué à chaque arrangement de cette classe et qui le transformera dans un autre arrangement appartenant à la même classe; cette disposition, appliquée deux fois successivement, reproduira l'arrangement sur lequel on opère, lequel ne changera pas la somme des éléments, mais changera chacun des deux caractères en sens opposé: c'est-à-dire que chacun des trois opérateurs que je vais définir, et que je nommerai \(\phi\), \(\psi\), \(\vartheta\), doit \NFolio{S4}{99}satisfaire à cinq conditions qu'on peut nommer \emph{catholicité}, \emph{homœogénèse}, \emph{mutualité}, \emph{inertie} et \emph{énantiotropie}.

1. \(\phi\) signifie que, si \(C=0\) ou \(\underset{\cdot}{C}-c>{}'\dot{B}-{}'\underset{\cdot}{B}\), on doit former un nouveau \(C\), en substituant, pour chaque \({}'B\), \({}'B\cdot\) (c'est-à-dire sa valeur diminuée de \(c\)), et reconstituer l'inertie originale en ajoutant ensemble les \(c\) ainsi soustraits pour former un nouveau \(C\), et que, dans le cas contraire, \(\underset{\cdot}{C}\) doit être décomposé en simples \(c\), dont on ajoutera un au premier \({}'B\) (le \(B\) le plus grand), un au second \({}'B\), etc., jusqu'à ce que tous les \(c\) dont on a à disposer soient épuisés.

2. \(\psi\) signifie que, si \(B>0\) ou\Sic{123} \(C=0\), ou \(\underset{\cdot}{C}>{}'\dot{B}+A\Sic{124}\), on doit former un nouveau \(C\) en substituant à \({}'\dot{B}\) et \(A\) leur somme et que, dans le cas contraire, \(\underset{\cdot}{C}\) doit être décomposé en \({}'\cdot\dot{B}\) et \(A\) si \(B>0\) et en \(b\) et \(A\) si \(B=0\).

3. \(\vartheta\) signifie que, si \(C=0\) ou \(\underset{\cdot}{C}+\dot{A}_{,}=>\underset{\cdot}{A}\Sic{125}\), il faut décomposer \({}_{,}A\Sic{126}\) en \(\cdot\dot{A}_{,}\) et \(C\) ou en \(a\) et \(C\), selon que \(A_{,}=\text{ou}>0\Sic{127}\), et que, dans le cas contraire, pour \(\underset{\cdot}{C}\) et \(\dot{A}_{,}\), il faut substituer leur somme. On sera satisfait en étudiant les conditions des trois classes que les \(\phi\), \(\psi\), \(\vartheta\) possèdent tous les trois\Sic{128} cinq attributs voulus: la preuve en est facilitée en supposant que, dans chaque série des \(C\), des \(B\) et des \(A\), prise séparément, on suit un ordre régulier de grandeur dans l'arrangement de ces termes respectivement au multiple de \(c\) qui entre dans chacun d'eux.

Si l'on donne à \(a\) et à \(b\) des valeurs quantitatives (ce qui est toujours permis), et en particulier les valeurs 1 et 2 respectivement, on retombe sur le théorème d'Euler, mais (chose à noter) la correspondance donnée par le procédé général appliqué à ce cas ne sera nullement identique à la correspondance donnée par le procédé de Franklin. En effet, les arrangements exceptionnels ne seront pas les mêmes dans les deux méthodes: selon le procédé de Franklin, les arrangements non conjugables sont de la forme
\[i, i+1, \ldots, 2i-1 \text{ ou } i+1, i+2, \ldots, 2i,\]
tandis que la méthode actuelle donnera, comme non conjugués, les arrangements de la forme
\[1, 4, \ldots, 3i-2 \text{ ou } 2, 5, \ldots, 3i-1.\]
La méthode employée ici fournira elle-même toujours deux systèmes de correspondance absolument distincts, dont on obtient l'un, qui n'est pas exprimé, en échangeant entre eux les \(a\), \(A\) et les \(b\), \(B\), car la méthode n'est pas symétrique dans son opération sur ces deux systèmes de lettres.

Ce cas est analogue à celui de la correspondance perspective entre deux triangles, laquelle peut être simple ou triple, comme je l'ai montré ailleurs. Jacobi, dans l'endroit cité, a fait la remarque que, pour \(a=1\), \(b=2\), en se servant du signe supérieur (\(\mp\)) dans son théorème, on retombe sur le \NFolio{S4}{100}théorème d'Euler et que, pour le cas de \(a = 1\), \(b = 1\), en se servant du signe inférieur, sur un théorème donné (il y a longtemps par Gauss)\Sic{129}. On peut ajouter que, si avec cette supposition on se sert du signe supérieur, on obtient \(0 = 0\), mais si l'on écrit \(a = 1 - \epsilon\), \(b = 1\), en faisant \(\epsilon\) infinitésimal, on tombe (chose singulière) sur l'équation de Jacobi elle-même,
\[(1 - q)^3(1 - q^2)^3(1 - q^3)^3 + \ldots\Sic{130} = 1 - 3q + 5q^3 - 7q^6 + \ldots.\]

Puisque j'ai introduit le nom de l'auteur des \emph{Fundamenta nova}, qu'on me permette la remarque que, dans les deux avant-dernières lignes de l'avant-dernière page de cet immortel Ouvrage, on trouve un théorème qui équivaut à l'équation
\[\frac{q}{1 + q} - \frac{q^3}{1 + q^3} + \frac{q^5}{1 + q^5} - \ldots = \frac{q}{1 + q} - \frac{q^{1+2}}{1 + q^2} + \frac{q^{1+2+3}}{1 + q^3} - \ldots;\]
or, le premier cas du théorème intitulé: \emph{Sur un théorème d'Euler}, contenu dans une Note précédente des \emph{Comptes rendus}, affirme que le nombre des séries arithmétiques avec lesquelles on peut exprimer \(n\) est égal au nombre des diviseurs impairs de \(n\), laquelle considération mène immédiatement à une conséquence qu'on ne pourrait manquer d'observer (mais que M. Franklin, effectivement, a remarquée le premier) et qui s'exprime par l'équation
\[\frac{q}{1 - q} + \frac{q^3}{1 - q^3} + \frac{q^5}{1 - q^5} + \ldots = \frac{q}{1 - q} + \frac{q^{1+2}}{1 - q^2} + \frac{q^{1+2+3}}{1 - q^3} + \ldots,\]
équation très ressemblante à l'autre et qui peut être combinée avec elle de manière à donner naissance à quatre autres équations de la même espèce.

On n'a pas besoin de dire que le théorème qui constitue la matière principale de cette Note, en faisant \(a = 1\) et en considérant \(b\) comme une quantité arbitraire, contient ou au moins conduit immédiatement au développement de \(\Theta_1 x\) dont Jacobi l'a traité comme conséquence.

\UnitStart{13}{PAPER 13}{13. Sur les quantités formant un groupe de nonions analogues aux quaternions de Hamilton}
\NFolio{S4}{118}\PaperTitle{Sur les quantités formant un groupe de nonions analogues aux quaternions de Hamilton}
\SourceLine{\emph{Comptes Rendus}, \textsc{xcvii}. (1883), pp. 1336--1340.}
\textsc{On} sait qu'on peut tout à fait (et très avantageusement) changer la base de la théorie des quaternions en considérant les trois symboles \(i\), \(j\), \(k\) de Hamilton comme des matrices binaires.

Si \(h\), \(j\) sont des matrices binaires qui satisfont à l'équation \(hj = -jh\), on démontre facilement que, en écartant le cas où \(hj = jh = 0\), \(h^2\) et \(k^2\Sic{144}\) seront de la forme
\[\begin{matrix} c & 0 \\ 0 & c \end{matrix}, \quad \begin{matrix} \gamma & 0 \\ 0 & \gamma \end{matrix}\]
c'est-à-dire \(cu\), \(\gamma u\), où \(u\) est l'unité binaire
\[\begin{matrix} 1 & 0 \\ 0 & 1 \end{matrix}\]
On peut ajouter, si l'on veut, les deux conditions \(c^2 = \bar{1}\), \(\gamma^2 = \bar{1}\)\Sic{145}; alors, en supprimant, pour plus de brièveté, le \(u\), qui jouit de propriétés tout à fait analogues à celles de l'unité ordinaire, on obtient facilement les équations connues
\[\begin{gathered} h^2 = \bar{1}, \quad j^2 = \bar{1}, \quad k^2 = \bar{1}, \\ hj = -jh = k, \quad jk = -kj = i, \quad ki = -ik\Sic{146} = j. \end{gathered}\]
De plus, en supposant que \((i, j)\) soit un système particulier qui satisfait à l'équation \(ij = -ji\), on peut déduire les valeurs universelles de \(I\), \(J\) qui satisfont à l'équation \(IJ = -JI\) en termes de \(i\), \(j\). En effet, on démontre rigoureusement que, en écartant toujours la solution \(mn = nm\Sic{147} = 0\), on aura
\[\begin{aligned} I &= ai + bj + cij, \\ J &= \alpha i + \beta j + \gamma ij, \end{aligned}\]
avec la seule condition \(a\alpha + b\beta + c\gamma = 0\). De plus, si l'on suppose \(i^2 = j^2 = \bar{u}\) et aussi \(I^2 = J^2 = \bar{u}\), on aura
\[a^2 + b^2 + c^2 = 1, \quad \alpha^2 + \beta^2 + \gamma^2 = 1,\] \NFolio{S4}{119}de sorte que, en écrivant \(ij = k\), \(IJ = K\) et \(K = Ai + Bj + Ck\), la matrice
\[\begin{matrix} a & b & c \\ \alpha & \beta & \gamma \\ A & B & C \end{matrix}\]
formera une matrice orthogonale. Une solution, parmi les plus simples, des équations \(ij = -ji\), \(i^2 = \bar{u}\), \(j^2 = \bar{u}\), est la suivante:
\[i = \begin{vmatrix} \theta & 0 \\ 0 & -\theta \end{vmatrix}, \quad j = \begin{vmatrix} 0 & -1 \\ 1 & 0 \end{vmatrix}\]
et conséquemment
\[k = ij = \begin{vmatrix} 0 & -\theta \\ -\theta & 0 \end{vmatrix},\]
où \(\theta = \surd(-1)\).

En écrivant une quantité binormale\Sic{148} quelconque (c'est-à-dire une matrice binaire) sous la forme
\[\begin{matrix} a + b\theta, & -c - d\theta, \\ c - d\theta, & a - b\theta, \end{matrix}\]
on voit qu'elle peut être mise sous la forme \(au + bi + cj + dk\), où il est souvent commode de supprimer (c'est-à-dire de sous-entendre) sans écrire l'unité binaire \(u\).

On peut construire d'une manière tout à fait analogue un système de nonions en considérant l'équation \(m = \rho n\Sic{149}\), où \(m\), \(n\) sont des matrices ternaires et \(\rho\) une racine cubique primitive de l'unité (voir la \emph{Circular} du \emph{Johns Hopkins University} qui va prochainement paraître), en prenant pour les nonions fondamentaux \(u\) (l'unité ternaire)
\[\begin{matrix} 1 & 0 & 0 \\ 0 & 1 & 0 \\ 0 & 0 & 1 \end{matrix}\]
et les huit matrices \(m\), \(m^2\); \(n\), \(n^2\); \(m^2n\), \(mn^2\); \(mn\), \(m^2n^2\) construites avec les valeurs les plus simples de \(m\), \(n\) qui satisfont aux équations
\[nm = \rho mn, \quad m^3 = u, \quad n^3 = u.\]

Les valeurs
\[m = \begin{vmatrix} 1 & 0 & 0 \\ 0 & \rho & 0 \\ 0 & 0 & \rho^2 \end{vmatrix} \text{ et } n = \begin{vmatrix} 0 & 1 & 0 \\ 0 & 0 & \rho \\ \rho^2 & 0 & 0 \end{vmatrix}\]
peuvent être prises pour les valeurs basiques du système de nonions.

Une quantité ternaire (c'est-à-dire une matrice) quelconque s'exprime alors sous la forme
\[a + bm + \beta m^2 + cn + \gamma n^2 + dm^2n + \delta mn^2 + emn + \epsilon m^2n^2;\] \NFolio{S4}{120}mais, quand cette matrice \(M\) est capable de s'associer avec une autre \(N\) dans l'équation \(NM = \rho MN\), alors il devient nécessaire que
\[a = 0, \quad b\beta + c\gamma + d\delta + e\epsilon = 0.\]

Je n'entrerai pas ici dans les détails de la méthode d'associer la solution générale de l'équation \(NM = \rho MN\) avec une solution quelconque particulière de cette équation, mais je me bornerai à expliquer quelles sont les conditions auxquelles les éléments de \(M\) et de \(N\) doivent satisfaire afin que cette équation ait lieu.

M. Cayley a résolu la question analogue pour les matrices binaires dans le beau Mémoire, qu'il a publié dans les \emph{Transactions of the Royal Society} de 1858. En supposant que \(m\) et \(n\) sont les matrices
\[\begin{matrix} a & b \\ c & d \end{matrix} \quad \begin{matrix} a' & b' \\ c' & d' \end{matrix}\]
il trouve que, afin que \(nm = -mn\), il faut avoir
\[a + d = 0, \quad a' + d' = 0, \quad aa' + bc' + cb' + dd' = 0.\]

Au lieu de cette troisième équation (en la combinant avec les deux précédentes), on peut écrire
\[ad' + a'd - bc' - b'c = 0.\]
Alors ces trois conditions équivalent à dire que le déterminant de la matrice \(xu + my + nz\) (\(u\) étant l'unité binaire), qui, en général, est de la forme
\[x^2 + 2Bxy + 2Cxz + Dy^2 + 2Eyz + Fz^2,\]
se réduira à la forme
\[x^2 + Dy^2 + Fz^2,\]
car, dans le déterminant de \(xu + my + nz\), c'est-à-dire de
\[\begin{vmatrix} x + ay + a'z & by + b'z \\ cy + c'z & x + dy + d'z \end{vmatrix},\]
les coefficients de \(xy\), \(xz\), \(yz\) seront évidemment
\[a + d, \quad a' + d', \quad ad' + a'd - bc' - b'c\]
respectivement.

Passons au cas de \(m\) et \(n\), matrices ternaires qui satisfont à l'équation
\[nm = \rho mn.\]
Formons le déterminant de \(xu + ym + zn\), où \(u\) représente l'unité ternaire
\[\begin{vmatrix} 1 & 0 & 0 \\ 0 & 1 & 0 \\ 0 & 0 & 1 \end{vmatrix}.\] \NFolio{S4}{121}Ce déterminant sera de la forme
\[x^3 + 3Bx^2y + 3Cx^2z + 3Dxy^2 + 6Exyz + 3Fxz^2 + Gy^3 + 3Hy^2z + 3Kyz^2 + Lz^3,\]
et je trouve que, dans le cas supposé, il faut que les sept conditions souscrites soient satisfaites; \(B = 0\), \(C = 0\), \(D = 0\), \(E = 0\), \(F = 0\), \(H = 0\), \(K = 0\), de sorte que la fonction en \(x\), \(y\), \(z\) devient une somme de trois cubes, mais ces sept conditions, qu'on pourrait nommer \emph{conditions paramétriques}, quoique nécessaires, ne sont pas suffisantes; il faut y ajouter une huitième condition que je nommerai \(Q = 0\).

Pour former \(Q\), voici la manière de procéder:

En supposant que
\[m = \begin{vmatrix} a & b & c \\ d & e & f \\ g & h & k \end{vmatrix} \text{ et } n = \begin{vmatrix} a' & b' & c' \\ d' & e' & f' \\ g' & h' & k' \end{vmatrix},\]
on écrit, au lieu de \(m\Sic{150}\), son transversal
\[\begin{vmatrix} a' & d' & g' \\ b' & e' & h' \\ c' & f' & k' \end{vmatrix},\]
et l'on forme neuf produits en multipliant chaque déterminant mineur du second ordre contenu dans \(m\) avec le déterminant mineur semblablement posé dans le transversal de \(n\): la somme de ces neuf produits est \(Q\).

Ces huit conditions que je démontre sont suffisantes et nécessaires (en écartant comme auparavant le cas où \(nm = mn = 0\)) pour que \(nm = \rho mn\).

On pourrait très bien se demander ce qui arrive dans le cas où les sept conditions paramétriques sont satisfaites, mais non pas la huitième condition supplémentaire.

Dans ce cas, je trouve que \(mn\) et \(nm\) restent fonctions l'une et\Sic{151} l'autre et qu'on aura
\[\begin{aligned} nm &= A + B_1mn + C(mn)^2, \\ mn &= -A + B_2nm + C(nm)^2, \end{aligned}\]
où \(B_1\), \(B_2\) sont les racines de l'équation algébrique
\[B^2 + B + 1 = 0,\]
\(A\), \(C\) étant deux quantités arbitraires et indépendantes, sauf que l'une d'elles ne peut pas s'évanouir sans l'autre, les deux s'évanouissant ensemble pour le cas (et seulement pour le cas) où \(Q\) (qui fournit la condition supplémentaire) s'évanouit.

\UnitStart{18}{PAPER 18}{18. Sur les quantités formant un groupe de nonions analogues aux quaternions de Hamilton}
\NFolio{S4}{154}\PaperTitle{Sur les quantités formant un groupe de nonions analogues aux quaternions de Hamilton}
\SourceLine{\emph{Comptes Rendus}, \textsc{xcviii}. (1884), pp. 273--276, 471--475.}
\textsc{Dans} une Note précédente\Fn{\emph{Comptes rendus}, t. \textsc{xcvii}. p. 1336.}, j'ai fait allusion au cas où le déterminant de \(x + ym + zn\) devient une fonction linéaire de \(x^3\), \(y^3\), \(z^3\) sans que la quantité nommée \(Q\) s'évanouisse. Dans ce cas, on aura
\[(mn)^3 + Q(mn) - R = 0, \tag{1}\]
\(R\) étant le déterminant de \(mn\). C'est bien la peine, comme on va le voir, de donner plus de précision aux équations qui lient ensemble \(mn\) et \(nm\) pour ce cas.

En suivant la même marche que pour le cas particulier où \(Q = 0\), on trouvera sans difficulté les résultats suivants:
\[nm = -\frac{3Q}{\zeta}(mn)^2 - \frac{\zeta + 9R}{2\zeta}mn - \frac{2Q^2}{\zeta}, \tag{2}\]
\[mn = \frac{3Q}{\zeta}(nm)^2 - \frac{\zeta - 9R}{2\zeta}nm + \frac{2Q^2}{\zeta}, \tag{3}\]
\(\zeta\) étant le produit des différences des racines de la fonction \(\lambda^3 + Q\lambda - R\), de sorte que \(\zeta^2 = -(4Q^3 + 27R^2)\).

Conséquemment on peut écrire
\[nm = A(mn)^2 + Bmn + C, \tag{4}\]
\[mn = -A(nm)^2 + B'nm - C, \tag{5}\]
où \(A\) et \(C\) peuvent être tous les deux zéro, ou tous les deux des quantités finies quelconques, mais non pas l'un d'entre eux une quantité finie et l'autre zéro, et \(B\), \(B'\) les deux racines par rapport à \(B\) de l'équation
\[B^2 + B + 1 + \frac{AC}{2} = 0. \tag{6}\]

\NFolio{S4}{155}On peut vérifier, comme je l'ai fait, par un calcul algébrique direct, que les équations (4) et (5), en vertu des équations (1) et (6), sont compatibles.

Or une chose digne de remarque, c'est ce qui arrive quand \(\zeta = 0\), car cela servira à révéler un phénomène d'Algèbre universelle d'un genre que personne n'avait encore même soupçonné.

Dans ce cas, les deux équations (4) et (5) changent leur caractère et deviennent
\[\begin{gathered} Q(mn)^2 + 3\Sic{175}Rmn + \frac{2}{3}Q^2 = 0, \\ Q(nm)^2 + 3\Sic{176}Rnm + \frac{2}{3}Q^2 = 0, \end{gathered}\]
de sorte que \(mn\) et \(nm\) cessent d'être fonctions l'un de l'autre.

Nommons, pour le moment, \(mn = u\), \(nm = v\); on aura, comme auparavant, \(uv = vu\), sans que \(v\) et \(u\) soient fonctionnellement liés ensemble. Dans le \emph{Johns Hopkins Circular} de janvier 1884 (dans l'article intitulé \emph{On the three laws of motion in the world of universal Algebra},), on trouvera le moyen d'établir qu'en général cette équation amène à la conclusion que ou \(u\) doit être un \emph{scalar}, c'est-à-dire de la forme \(\begin{matrix} C & 0 & 0 \\ 0 & C & 0 \\ 0 & 0 & C \end{matrix}\), ou bien \(v\) un scalar, ou sinon que \(nm\), \(mn\) doivent être fonctions l'un de l'autre; mais on remarquera (ce qui m'avait alors échappé) que, si \(Fu = 0\) est l'équation identique en \(u\) et que la dérivée fonctionnelle \(F'u\) est une matrice \emph{vide} (\emph{vacuous}), c'est-à-dire dont le déterminant est zéro, le raisonnement est en défaut; cette vacuité a lieu dans le cas, et seulement dans le cas, où deux des racines latentes (lambdaïques) de \(m\Sic{177}\) sont égales. On peut généraliser cette conclusion et l'étendre à deux matrices \(u\) et \(v\) d'un ordre quelconque au-dessus du deuxième; c'est-à-dire quand les racines latentes de \(u\) (ou bien de \(v\)) ne sont pas toutes inégales, \emph{il est des cas} où \(uv = vu\), sans que \(u\) ou \(v\) soient des scalars et sans que \(v\) et \(u\) soient fonctions l'un de l'autre. Par exemple, si l'on fait
\[u = \begin{vmatrix} 0 & \rho & \rho^2 \\ 1 & 0 & 1 \\ \rho^2 & \rho & 0 \end{vmatrix}, \quad v = \begin{vmatrix} 0 & 1 & 1 \\ \rho & 0 & \rho^2 \\ \rho & \rho^2 & 0 \end{vmatrix},\]
on trouvera
\[uv = \begin{vmatrix} -\rho & \rho & 1 \\ \rho & -\rho & 1 \\ \rho^2 & \rho^2 & -\rho \end{vmatrix} = vu.\]

Mais on démontrera sans difficulté que \(v\) ne peut pas s'exprimer comme somme de puissances de \(u\), ni \emph{vice versa} \(v\) comme somme de puissances de \(u\)\Sic{178}.

On n'a pas besoin de remarquer que la seule condition de l'existence de racines latentes égales en \(u\) ou en \(v\) ne peut pas suffire en elle-même pour \NFolio{S4}{156}assurer que \(uv = vu\), mais il faut réserver pour une autre occasion la pleine discussion de la totalité des solutions de cette équation importante.

J'ajouterai seulement cette remarque, qui est essentielle. En supposant l'existence des équations
\[\begin{gathered} m^2n + mnm + nm^2 = 0, \\ n^2m + nmn + mn^2 = 0, \\ (mn)^3 + Qmn - R = 0, \\ (nm)^3 + Qnm - R = 0, \end{gathered}\]
qui ont lieu nécessairement quand le déterminant de \(x + ym + zn\) devient une fonction linéaire de \(x^3\), \(y^3\), \(z^3\), et en regardant \(nm\) comme fonction de \(mn\) (en vertu de l'équation \(mn.nm = nm.mn\)), alors, en additionnant aux deux valeurs de \(nm\) (exprimé comme fonction de \(mn\)) données ci-dessus, qui correspondent aux deux valeurs de \(\zeta\), c'est-à-dire \(\surd-(4Q^3 + 27R^2)\), on a à considérer quatre autres valeurs, le nombre total en étant six. Car si l'on suppose \(nm = A(mn)^2 + Bmn + C\) et si \(\lambda_1\), \(\lambda_2\), \(\lambda_3\) sont les trois racines de \(\lambda^3 + Q\lambda - R = 0\), les valeurs de \(A\), \(B\), \(C\) sont déterminées en mettant
\[\begin{gathered} A\lambda_1^2 + B\lambda_1 + C = \lambda_i, \\ A\lambda_2^2 + B\lambda_2 + C = \lambda_j, \\ A\lambda_3^2 + B\lambda_3 + C = \lambda_k, \end{gathered}\]
où \(i\), \(j\), \(k\) sont respectivement
\[\begin{matrix} 1 & 2 & 3 \end{matrix} \quad \text{ ou } \quad \begin{matrix} 2 & 3 & 1 \\ 3 & 1 & 2 \end{matrix} \quad \text{ ou bien } \quad \begin{matrix} 1 & 3 & 2 \\ 3 & 2 & 1 \\ 2 & 1 & 3 \end{matrix}\]

Les valeurs de \(A\), \(B\), \(C\) données ci-dessus correspondent au deuxième de ces groupes de valeurs de \(i\), \(j\), \(k\).

Si l'on écrit \(i = 1\), \(j = 2\), \(k = 3\), on trouvera \(nm = mn\).

Si l'on écrit \(i = 1\), \(j = 3\), \(k = 2\), en faisant \(\lambda_1 = \Lambda\), on trouvera
\[nm = \frac{3\Lambda(mn)^2 - Qmn + 2\Lambda Q}{3\Lambda^2 + Q}.\]

Dans le cas critique où \(\zeta = 0\), de sorte que \(3\Lambda^2 + Q = 0\), l'équation devient \((mn)^2 + \Lambda mn - 2\Lambda^2 = 0\), comme dans le cas déjà traité. Quand on suppose \(Q\) égal à zéro et \(R\) (c'est-à-dire le déterminant de \(mn\)) fini, les seules solutions possibles avec ces conditions sont celles fournies en écrivant \(i\), \(j\), \(k = 2\), \(3\), \(1\), ou \(3\), \(1\), \(2\); mais, pour le cas général, il n'y a pas de raison (au moins \emph{très évidente}) pour exclure aucune des trois classes de solution. Si l'on admet la légitimité des solutions de la troisième classe, en écrivant
\[nm = A(mn)^2 + Bmn + C,\]
on trouvera
\[B^2 + B + \frac{AC}{2} = 0\] \NFolio{S4}{157}au lieu de l'équation
\[B^2 + B + 1 + \frac{AC}{2} = 0,\]
qui est applicable aux solutions de la deuxième classe.

\ShortRule
Avant de considérer l'équation \(xy = yx\), il importe d'avoir une idée nette d'une certaine classe de matrices que je nomme \emph{privilégiées} ou \emph{dérogatoires}, en tant qu'elles dérogent à la loi générale que toute matrice est assujettie à satisfaire à une équation identique dont le degré ne peut pas être moindre que l'ordre de la matrice.

Les matrices dérogatoires sont justement celles qui satisfont à une équation d'un ordre inférieur à leur ordre propre; on peut les nommer \emph{simplement}, \emph{doublement}, \emph{triplement}, \(\ldots\) \emph{dérogatoires}, selon que le degré de l'équation identique à laquelle elles satisfont diffère par une, deux, trois, \(\ldots\) unités du degré minimum ordinaire.

Pour le cas des matrices du deuxième ordre, il n'y a que les \emph{scalars} \(\begin{matrix} a & 0 \\ 0 & a \end{matrix}\) qui soient dérogatoires.

Pour le cas des matrices du troisième ordre, en écartant les \emph{scalars} de la forme \(\begin{matrix} a & 0 & 0 \\ 0 & a & 0 \\ 0 & 0 & a \end{matrix}\), toute matrice \(x\) dérogatoire peut être ramenée ou à la forme
\[a + b(\epsilon + \epsilon^2),\]
où \(\epsilon\) est une matrice qui satisfait à l'équation \(\epsilon^3 = 1\), c'est-à-dire une matrice dont les racines latentes sont \(1\), \(\rho\), \(\rho^2\), ou à la forme
\[a + b(1 + \epsilon + \epsilon^2)\zeta,\]
où
\[\epsilon^3 = 1, \quad \zeta^3 = 1 \text{ et } \zeta\epsilon = \rho\epsilon\zeta,\]
\(\rho\) signifiant une racine cubique primitive de l'unité. Dans le premier cas,
\[x^2 - (2a + b)x + (a^2 + ab - 2b^2) = 0,\]
et dans le second
\[x^2 - 2ax + a^2 = 0,\]
car on trouvera facilement que
\[(1 + \epsilon + \epsilon^2)\zeta(1 + \epsilon + \epsilon^2)\zeta = 0.\]

Pour le cas du quatrième ordre, en écartant les scalars et en se bornant au cas où l'équation identique dérogée (vue pour le moment comme une équation ordinaire en \(x\)) ne contient pas des racines égales, toute matrice \(x\) peut être ramenée à l'une ou à l'autre des deux formes suivantes:
\[a + b(U + U^3) \text{ ou bien } a + b\left(U + \frac{1 + ki}{1 + i}U^2 + kU^3\right),\] \NFolio{S4}{158}où \(U\) est une matrice du quatrième ordre telle que \(U^4 + 1 = 0\); \(a\), \(b\), \(k\) sont des scalars arbitraires et \(i\) est une racine primitive biquadratique de l'unité; quand, pour la seconde forme \(k = 1\), on trouvera qu'il y aura une dérogation double de l'ordre de l'équation satisfaite par \(x\), l'équation identique pour \(x\) ne sera que du deuxième degré.

En réservant les détails du calcul, voici le résultat général que j'ai démontré rigoureusement (en m'aidant de la notation des nonions) pour les matrices du troisième degré qui satisfont à l'équation \(xy = yx\).

A moins que \(x\) ne soit une matrice privilégiée ou dérogatoire, \(y\) sera toujours une fonction rationnelle et entière quadratique de \(x\), et de même, à moins que \(y\) ne soit privilégiée, \(x\) sera une fonction pareille de \(y\).

Il est bien entendu que le caractère dérogatoire d'une seule des deux matrices n'empêche pas qu'elle ne soit une fonction entière et rationnelle quadratique de l'autre. Dans le cas où \(x\) et \(y\) sont tous les deux dérogatoires, ni l'un ni l'autre ne peut être exprimé comme fonction explicite l'un de l'autre, mais ils seront liés ensemble par une équation linéo-linéaire.

Il paraît peu douteux qu'une règle semblable doive être applicable à l'équation \(xy = yx\), quel que soit l'ordre des matrices \(x\) et \(y\), sauf quand l'équation qui lie ensemble \(x\) et \(y\) pourra être d'un degré moindre que l'ordre de chacune d'elles.

Il est bon de remarquer que nulle matrice ne peut être dérogatoire, sauf pour le cas où il existe des égalités entre ses racines latentes; mais ces égalités peuvent parfaitement subsister sans que la matrice à laquelle elles appartiennent soit dérogatoire. En général, si \(x = a + by + cy^2\), on peut, par une formule générale que j'ai déjà donnée, exprimer \(y\) sous la forme
\[\alpha + \beta x + \gamma x^2;\]
avec l'aide des racines latentes de \(x\), cette formule ne cesse pas en général d'être valable, même pour le cas où \(x\) contient des racines égales, en regardant leur différence comme une quantité infinitésimale; seulement le nombre des racines finies subira dans ce cas une diminution; mais, dans le cas où l'équation \(xy = yx\) (\(x\) étant dérogatoire) mènerait à l'équation
\[x = a + by + cy^2,\]
on trouverait que nulle fonction explicite de \(x\) avec des coefficients finis ne peut exprimer le \(y\) cherché.

Il est à peine nécessaire d'ajouter que rien n'empêche, dans le cas où l'un ou l'autre de \(x\) et \(y\) ou tous les deux sont dérogatoires, qu'on puisse satisfaire à \(xy = yx\), en supposant que \(x\) et \(y\) soient des fonctions explicites chacune l'une de l'autre: tout ce qu'on affirme, c'est que, dans le cas admis, cette supposition cesse d'être obligatoire; c'est un cas très semblable à ce qui arrive dans le cas de défaut (\emph{failing case}) du théorème de Maclaurin: c'est \NFolio{S4}{159}celui où une variable est une fonction sans pouvoir être développée dans une série de puissances d'une autre variable.

Dans ce qui précède, on a vu un exemple du fait général que, \(m\) étant une matrice donnée, l'équation \(\phi(x, m) = 0\), pour certaines valeurs de \(m\), cesse d'admettre la solution ordinaire \(x = Fm\).

Mais il existe encore une classe assez étendue d'équations entre \(x\) et \(m\) pour lesquelles, quand \(m\) prend certaines valeurs, \(x\) n'a aucune existence actuelle; par exemple, \(m\) étant une matrice \emph{vide} d'un ordre quelconque, si \(mx = 1\), la matrice \(x\) devient inexprimable et n'a, pour ainsi dire, qu'une existence idéale.

Je citerai encore l'exemple \(x^2 = m\), \(m\) étant une matrice du deuxième ordre; si les racines latentes de \(m\) sont inégales, on trouvera, par la formule générale, quatre valeurs de \(x\). Si les deux racines latentes sont égales et finies, ces quatre valeurs se réduisent à deux; mais, si les deux racines sont toutes les deux égales à zéro, il n'y aura aucune valeur de \(x\) qui satisfasse à l'équation donnée, c'est-à-dire si \(m = \begin{matrix} a & -\frac{a}{k} \\ ka & -a \end{matrix}\); l'équation devient absolument insoluble, ou, si l'on peut s'exprimer ainsi, les quatre racines carrées de \(m\) sont toutes idéales.

Dans le cas supposé, on vérifiera aisément que \(m^2 = 0\) et, \emph{vice versa}, toute racine carrée du zéro binomial est de la forme \(\begin{matrix} a & -\frac{a}{k} \\ ka & -a \end{matrix}\), de sorte que l'on peut dire qu'une racine carrée quelconque du zéro binomial ne possède pas elle-même des racines algébriques quelconques, ou, en d'autres termes, une racine algébrique quelconque du quaternion \(i + \surd(-1)j\) est purement idéale et n'admet pas d'être représentée sous la forme d'un quaternion. Finalement je remarque que toute matrice est d'un certain ordre et d'une certaine classe; l'ordre, c'est le nombre total de ses racines latentes; la classe, c'est le degré minimum de l'équation latente (c'est-à-dire de l'équation identique à laquelle la matrice satisfait), lequel ne peut être plus petit que le nombre des racines latentes inégales.

Je dois ajouter (ce que j'aurais dû dire auparavant) que, quand \(x\) est une matrice ternaire dérogatoire dont \emph{toutes les racines latentes sont égales}, l'équation \(xy = yx\) peut subsister sans que ni \(x\) ni \(y\) ne soit une fonction explicite l'un de l'autre, même quand \(y\) n'est pas une matrice privilégiée; c'est le cas où, \(\epsilon\) et \(\zeta\) faisant partie d'un groupe de nonions élémentaires, on a \(x = a + b(1 + \epsilon + \epsilon^2)\zeta\). Les calculs sont un peu compliqués pour ce cas spécial, mais je crois ne pas me tromper en faisant cette correction. Le champ de la théorie de la quantité multiple est tellement nouveau et inexploité que, sans les plus grandes précautions, on est toujours en danger de se heurter contre quelque cause imprévue d'incertitude ou même d'erreur.

\UnitStart{19}{PAPER 19}{19. Sur une note récente de M. D. André}
\NFolio{S4}{160}\PaperTitle{Sur une note récente de M. D. André\Fn{\emph{Comptes rendus}, séance du 18 février 1884.}}
\SourceLine{\emph{Comptes Rendus}, \textsc{xcviii}. (1884), pp. 550, 551.}
\textsc{Le} théorème de M. André est une conséquence immédiate de la généralisation que j'ai donnée du théorème de Newton (\emph{Arithmétique universelle}, \(2^{\text{e}}\) Partie, Ch. \textsc{ii}.) sur les racines imaginaires des équations.

On verra, en consultant mon travail sur ce sujet (\emph{Proceedings of the London Mathematical Society}, No. 2), que si \(u_0\), \(u_1\), \(u_2\), \(\ldots\) \(u_m\) sont les coefficients d'une équation du degré \(m\) et si
\[G_r'\Sic{179} = ru_r^2 - (r + 1)\gamma_ru_{r-1}u_{r+1}\]
ou\Sic{180}
\[\gamma_r = \frac{v + r - 1}{v + r},\]
\(\gamma_r\Sic{181}\) étant une quantité réelle quelconque qui n'est pas intermédiaire entre \(0\) et \(-m\), l'équation aura nécessairement au moins autant de racines imaginaires qu'il y a de variations de signes dans la série \(G_0\), \(G_1\), \(G_2\), \(\ldots\), \(G_m\).

En faisant \(v = -m\), on a le théorème de Newton; en faisant \(v = 1\), on voit qu'on peut prendre \(G_r = u_r^2 - u_{r-1}u_{r+1}\). Conséquemment le théorème de M. André subsiste, quel que soit le signe de la quantité qu'il nomme \(\alpha\) et quels que soient les signes des quantités qu'il nomme \(u_0\), \(u_1\), \(\ldots\), \(u_m\).

De plus, le théorème subsistera encore quand, outre ces modifications, au lieu de l'équation
\[u_n = \alpha u_{n-1} + \beta u_{n-2},\]
on écrit
\[v_n = \alpha v_{n-1} + \beta v_{n-2}\]
ou\Sic{182}
\[v_0, v_1, v_2, \ldots, v_m,\]
identiques avec
\[u_0, \quad \frac{u_1}{m}, \quad \frac{u_2}{\frac{1}{2}(m.m - 1)}, \quad \frac{u_3}{\frac{1}{1.2.3}m(m - 1)(m - 2)}, \ldots.\]

\NFolio{S4}{161}Il y a encore une autre extension importante à ajouter, en considérant l'équation
\[u_{n-1}u_{n+1} - u_n^2 = A\alpha^x + B\beta^x + C\gamma^x\Sic{183},\]
dont j'ai donné une solution particulière dans l'\emph{American Mathematical Journal}, Vol. \textsc{iv}.

Il est peut-être digne de remarque que si, dans la formule établie pour \(\gamma_r\), on fait \(v\) infini, la règle calquée sur celle de Newton (mais plus générale) enseigne que, quels que soient \(a\), \(b\), \(c\) ou \(m\), l'équation
\[\begin{aligned} a\left(1 + x + \frac{x^2}{1.2} + \frac{x^3}{1.2.3} + \ldots + \frac{x^m}{1.2\ldots m}\right) & \\ + b\left(1 - x + \frac{x^2}{2} - \frac{x^3}{1.2.3} + \ldots \pm \frac{x^m}{1.2\ldots m}\right) & + c = 0 \end{aligned}\]
ne peut jamais avoir plus de deux racines réelles.

\UnitStart{20}{PAPER 20}{20. Sur la solution d'une classe très étendue d'équations en quaternions}
\NFolio{S4}{162}\PaperTitle{Sur la solution d'une classe très étendue d'équations en quaternions}
\SourceLine{\emph{Comptes Rendus}, \textsc{xcviii}. (1884), pp. 651, 652.}
\textsc{L'équation} parfaitement générale du deuxième degré en quaternions sera de la forme
\[\Sigma(axbxc + dxe) + f = 0\]
et admettra seize solutions, qu'on pourrait obtenir d'une manière directe au moyen de quatre équations, chacune du deuxième degré, contenant les quatre éléments de \(x\) comme inconnus. De même, l'équation en quaternions ou en matrices du deuxième ordre du degré \(\omega\) admettra \(\omega^4\) solutions. Parmi ces formes générales, on peut distinguer celles dans lesquelles tous les quaternions donnés se trouvent du même côté du quaternion cherché, par exemple \(ax^2 + bx + c = 0\). On peut nommer de telles équations \emph{équations unilatérales}. Hamilton a considéré le seul cas de l'équation quadratique (voir \emph{Lectures on Quaternions}, art. 636, pp. 631--2), et a déterminé le nombre (6) des racines.

Or, je trouve que ma méthode générale de traiter les matrices amène directement à la solution d'une équation unilatérale d'un ordre quelconque \(\omega\) (c'est-à-dire la fait dépendre de la solution d'une équation algébrique ordinaire) et donne sans la moindre difficulté et sans aucun effort d'invention le nombre des racines. Ce nombre est exprimé par la fonction \(\omega^3 - \omega^2 + \omega\), de sorte que le nombre des racines, pour ainsi dire évanouies par suite de l'unilatéralisme de la forme, est \(\omega^4 - \omega^3 + \omega^2 - \omega\), c'est-à-dire \((\omega^2 - \omega)(\omega^2 + 1)\). On comprend bien qu'en certains cas le nombre des racines subit une réduction; par exemple, le nombre des racines de \(x^\omega + l = 0\) est \(\omega^2\) et celui de \(x^\omega + kx + l = 0\) est \(2\omega^2 - \omega\). Il semble que le nombre, pour l'équation
\[x^\omega + p_\theta x^\theta + p_{\theta-1}x^{\theta-1} + \ldots + p_0 = 0,\]
doit être \((\theta + 1)\omega^2 - \theta\omega\), lequel, quand \(\theta = \omega - 1\), devient le nombre général \(\omega^3 - \omega^2 + \omega\). Les détails de ce petit travail seront donnés dans un prochain numéro du \emph{London and Edinburgh Philosophical Magazine}.

\UnitStart{21}{PAPER 21}{21. Sur la correspondance entre deux espèces différentes de fonctions de deux systèmes de quantités, corrélatifs et également nombreux}
\NFolio{S4}{163}\PaperTitle{Sur la correspondance entre deux espèces différentes de fonctions de deux systèmes de quantités, corrélatifs et également nombreux}
\SourceLine{\emph{Comptes Rendus}, \textsc{xcviii}. (1884), pp. 779--781.}
\textsc{Voici} le théorème à démontrer, dans lequel, par \emph{somme-puissance}, on sous-entend une somme de puissances de quantités données:

\emph{A \(i\) quantités on peut en associer \(i\) autres telles, que chaque fonction symétrique (qui est une fonction des différences) des premières sera une fonction des sommes-puissances du \(2^e\), du \(3^e\), \(\ldots\), du \(i^{\text{ième}}\) ordre des dernières.}

Faisons, pour plus de clarté, \(i = 3\).

Soient \(r_1\), \(r_2\), \(r_3\) les racines de l'équation
\[fr = ar^3 + br^2 + cr + d = 0.\]
En prenant \(b\), \(c\), \(d\); \(r_1\), \(r_2\), \(r_3\) comme deux systèmes corrélatifs de variables indépendants\Sic{184}, on trouve
\[\delta_b = -\Sigma\frac{r^2}{f'r}\delta_r, \quad \delta_c = -\Sigma\frac{r}{f'r}\delta_r, \quad \delta_d = -\Sigma\frac{1}{f'r}\delta_r.\]
Donc
\[\begin{gathered} 3a\delta_b + 2b\delta_c + c\delta_d = -\Sigma\delta_r, \\ a\delta_b + b\delta_c + c\delta_d = d\Sigma\frac{1}{rf'r}\delta_r. \end{gathered}\]
Soient \(a = \alpha\), \(b = 3\beta\), \(c = 3.2.\gamma\), \(d = 3.2.1.\delta\), et soient \(\rho_1\), \(\rho_2\), \(\rho_3\) les racines de l'équation
\[\alpha\rho^3 + \beta\rho^2 + \gamma\rho + \delta = 0.\]
Alors, si \(\Sigma\delta_r\phi = 0\), on aura \((\alpha\delta_\beta + \beta\delta_\gamma + \gamma\delta_\delta)\phi = 0\). \textsc{c.q.f.d.}

L'intégrale générale de la première équation est
\[\phi = \mathfrak{F}(r_1 - r_2, r_1 - r_3),\]
et celle de la dernière est
\[\phi = \mathfrak{F}_1(\rho_1^2 + \rho_2^2 + \rho_3^2, \rho_1^3 + \rho_2^3 + \rho_3^3).\] \NFolio{S4}{164}Ces deux intégrales sont donc identiques, et, le raisonnement étant général pour une valeur quelconque de \(i\), on voit que chaque fonction des différences des \(r\) doit pouvoir s'exprimer comme une fonction de \(i - 1\) sommes-puissances consécutives des \(\rho\) (commençant avec la seconde), les \(r\) et les \(\rho\) étant liés ensemble par les équations
\[\begin{gathered} ar^i + br^{i-1} + cr^{i-2} + dr^{i-3} + \ldots = 0, \\ a\rho^i + \frac{b}{i}\rho^{i-1} + \frac{c}{i(i - 1)}\rho^{i-2} + \frac{d}{i(i - 1)(i - 2)}\rho^{i-3} + \ldots = 0, \end{gathered}\]
et conséquemment une fonction \emph{symétrique} des différences des \(r\) sera une fonction rationnelle et entière des \(i - 1\) puissances consécutives (dont on a déjà fait mention) des \(\rho\).

En prenant \(i = \infty\), on voit que le théorème équivaut à dire que tous les \emph{sous-invariants}, sources des covariants de \((a,\penalty300  b,\penalty300  c\Qbr x,\penalty300  y)^2\), \((a,\penalty300  b,\penalty300  c,\penalty300  d\Qbr x,\penalty300  y)^3\), \(\ldots\) (à l'infini), seront des fonctions des sommes-puissances prises à l'infini, avec la seule exception de la somme linéaire, des racines de l'équation
\[a + bx + \frac{c}{1.2}x^2 + \frac{d}{1.2.3}x^3 + \ldots \text{ (à l'infini)}.\]

Tel est le théorème capital découvert par M. le capitaine Mac-Mahon, de l'Artillerie royale anglaise, dont il a fait le plus heureux usage en développant la théorie des perpétuants (voir \emph{American Journal of Mathematics}). Il est évident que le même principe peut être appliqué aux invariants de toute espèce, de sorte que, grâce à la belle découverte de M. Mac-Mahon, avec la généralisation (qui en sort presque intuitivement) que j'ai donnée, on est aujourd'hui en état de traiter les parties les plus difficiles et les plus essentielles de la théorie des formes algébriques, comme M. Schubert l'a fait avec sa \emph{Zahl-Geometrie} pour les figures dans l'espace, en faisant abstraction, pour ainsi dire, de toute question de substance (de matière contenue dans les formes), et en se bornant à un calcul purement arithmétique.

Je dois avertir que le théorème de correspondance, tel que M. Mac-Mahon l'a donné, a paru dans l'\emph{American Journal of Mathematics} (Vol. \textsc{vi}. p. 131). M. Mac-Mahon affirme (mais sans aucune preuve) que, si (\(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) étant des nombres entiers plus grands chacun que l'unité) \(\phi\) est de la forme \(\Sigma r^\alpha s^\beta t^\gamma, \ldots\), où \(r\), \(s\), \(t\), \(\ldots\) sont les racines de l'équation
\[\left(a_0, a_1, \frac{a_2}{1.2}, \frac{a_3}{1.2.3}, \ldots\right)(x, 1)^n = 0,\]
alors
\[(a_0\delta_{a_1} + a_1\delta_{a_2} + a_2\delta_{a_3} + \ldots)\phi = 0,\]
et il donne à \(\phi\) le nom de \emph{fonction symétrique non unitaire} des racines. Ce théorème est vrai seulement pour le cas où \(n\) est infini (ce que M. Mac- \NFolio{S4}{165}Mahon a oublié de dire), et dans ce cas il conduit à la conséquence que les \emph{différentiants} (c'est-à-dire les sous-invariants) de
\[(a_0, a_1, a_2, \ldots)(x, 1)^\infty\]
sont des \emph{fonctions symétriques non unitaires} des racines de l'équation
\[a_0 + a_1x^{-1} + \frac{a_2}{1.2}x^{-2} + \frac{a_3}{1.2.3}x^{-3} + \ldots = 0\]
et \emph{vice versâ}. Or il est évident que chaque fonction \emph{symétrique non unitaire} d'un nombre \emph{infini} de quantités n'est autre chose qu'une fonction des sommes de toutes les puissances de ces quantités au delà de la première. Voilà pourquoi j'ai attribué à M. Mac-Mahon, dans ce qui précède (pour le cas d'une équation dont le degré est infini), la connaissance du théorème que j'ai démontré dans toute sa généralité.

\UnitStart{22}{PAPER 22}{22. Sur le théorème de M. Brioschi, relatif aux fonctions symétriques}
\NFolio{S4}{166}\PaperTitle{Sur le théorème de M. Brioschi, relatif aux fonctions symétriques}
\SourceLine{\emph{Comptes Rendus}, \textsc{xcviii}. (1884), pp. 858--862.}
\textsc{Dans} la démonstration du théorème sur une correspondance algébrique, inséré dans les \emph{Comptes rendus} de la semaine dernière, j'ai eu occasion de considérer l'intégrale de l'équation
\[\left(a_0\frac{d}{da_1} + a_1\frac{d}{da_2} + \ldots + a_{n-1}\frac{d}{da_n}\right)\phi = 0.\]

Je me suis aperçu depuis que cette intégrale peut se déduire immédiatement du beau théorème de M. Brioschi, \emph{sur les fonctions symétriques}, à savoir que:
\[r\frac{d\phi}{ds_r} + a_0\frac{d\phi}{da_r} + a_1\frac{d\phi}{da_{r+1}} + \ldots + a_{n-r}\frac{d\phi}{da_n} = 0.\]

On en tire cette conséquence immédiate que, si \(\phi\) est une fonction des \(n\) premières sommes-puissances des racines de l'équation
\[a_0x^n + a_1x^{n-1} + \ldots = 0,\]
avec exclusion de la puissance \(r^{\text{ième}}\), on aura
\[a_0\frac{d\phi}{da_r} + \ldots + a_{n-r}\frac{d\phi}{da_n} = 0,\]
et conséquemment \(F(s_1,\penalty300  s_2,\penalty300  \ldots,\penalty300  s_{r-1},\penalty300  s_{r+1},\penalty300  \ldots,\penalty300  s_n)\) sera l'équivalent complet de l'expression
\[\left(a_0\frac{d}{da_r} + a_1\frac{d}{da_{r+1}} + \ldots + a_{n-r}\frac{d}{da_n}\right)^{-1}.0.\]

Dans le cas que j'ai considéré, \(r = 1\), et nous avons trouvé
\[\left(a_0\frac{d}{da_1} + a_1\frac{d}{da_2} + \ldots + a_{n-1}\frac{d}{da_n}\right)^{-1}.0 = F(s_2, s_3, \ldots, s_n).\]

On peut trouver aussi facilement l'intégrale complète de l'équation
\[\left(a_0\frac{d}{da_1} + a_1\frac{d}{da_2} + \ldots + a_{n-1}\frac{d}{da_n}\right)^{\ast i}\phi = 0,\] \NFolio{S4}{167}où l'astérisque signifie qu'on doit prendre le \emph{produit complet} de l'action de la forme linéaire agissant \(i - 1\) fois sur elle-même. Ainsi, par exemple,
\[\left(a\frac{d}{db} + b\frac{d}{dc}\right)^{\ast 2} \text{ signifie } a^2\left(\frac{d}{db}\right)^2 + 2ab\frac{d}{db}\frac{d}{dc} + b^2\left(\frac{d}{dc}\right)^2 + a\frac{d}{dc}.\]

On trouvera sans difficulté que la valeur de cette intégrale est
\[F + s_1F_1 + s_1^2F_2 + \ldots + s_1^{i-1}F_{i-1},\]
où chaque \(F\) est une fonction exclusivement de \(s_2\), \(s_3\), \(\ldots\), \(s_n\).

Conséquemment le \(i^{\text{ième}}\) coefficient d'un covariant quelconque de
\[(\alpha_0, \alpha_1, \ldots, \alpha_n)(x, y)^n\]
peut être mis sous cette forme, si l'on se sert de \(s_\omega\) pour exprimer la somme des \(\omega^{\text{ièmes}}\) puissances des racines de
\[x^n + \alpha_1x^{n-1} + \frac{\alpha_2}{1.2}x^{n-2} + \frac{\alpha_3}{1.2.3}x^{n-3} + \ldots = 0.\]

En effet, en écrivant \(\frac{s_1}{n} = s\), tout covariant de degré arbitraire \(\nu\) appartenant à ce quantic sera de la forme
\[[u_0, \quad (u_0, u_1\Qbr s, 1), \quad (u_0, u_1, u_2\Qbr s, 1)^2, \quad (u_0, u_1, u_2, u_3\Qbr s, 1)^3, \ldots](x, y)^\nu,\]
où, en général,
\[u_{\theta+1} = \frac{du_\theta}{ds_2}v_2 + \frac{du_\theta}{ds_3}v_3 + \ldots + \frac{du_\theta}{ds_n}v_n,\]
\(v_\omega\) étant une fonction exclusivement de \(\omega\), \(n\); \(s_2\), \(s_3\), \(\ldots\), \(s_n\) du poids \(\omega + 1\). J'ajoute encore cette observation que tout différentiant (c'est-à-dire \emph{sous-invariant} ou \emph{seminvariant}) d'un système de \(i\) quantics des degrés \(m\), \(\mu\), \(\ldots\), \(M\) sera fonction exclusivement de \(s_2\), \(s_3\), \(\ldots\), \(s_m\); \(\sigma_2\), \(\sigma_3\), \(\ldots\), \(\sigma_\mu\), \(\ldots\), \(S_2\), \(S_3\), \(\ldots\), \(S_M\) et de \(i - 1\) fonctions linéaires indépendantes de la forme
\[ls_1 + \lambda\sigma_1 + \ldots + LS_1,\]
soumises à la condition que \(l + \lambda + \ldots + L = 0\).

Je ne sais s'il vaut la peine de dire, comme conclusion, qu'en combinant le théorème de M. Brioschi avec le mien sur les puissances (\emph{avec astérisque}) on trouve, pour l'équation
\[\left(a_0\frac{d}{da_1} + a_1\frac{d}{da_2} + a_2\frac{d}{da_3} + \ldots\right)^i\phi = 0\]
(où le \(i\) est \emph{sans astérisque}), l'intégrale partielle
\[\phi = F + F_1s_1 + F_2s_1^2 + \ldots + F_{i-1}s_1^{i-1},\]
où chaque \(F\) est une fonction arbitraire de \(s_{i+1}\), \(s_{i+2}\), \(\ldots\), \(s_n\).

En effet, cette expression est l'intégrale complète du système formé par l'équation supposée conjointe avec les équations
\[\left(a_0\frac{d}{da_2} + \ldots\right)\phi = 0, \quad \left(a_0\frac{d}{da_3} + \ldots\right)\phi = 0, \quad \ldots, \quad \left(a_0\frac{d}{da_r}\Sic{185} + \ldots\right)\phi = 0.\]

\NFolio{S4}{168}On voit aussi facilement que l'intégrale de
\[\left(a_0\frac{d}{da_r} + a_1\frac{d}{da_{r+1}} + \ldots\right)^{\ast i}\phi = 0\]
est
\[\phi = U_0 + U_1s_r + U_2s_r^2 + \ldots + U_{r-1}\Sic{186}s_r^{i-1},\]
où chaque \(U\) est une fonction arbitraire de \(s_1\), \(s_2\), \(\ldots\), \(s_{r-1}\), \(s_{r+1}\), \(\ldots\) \(s_n\).

On peut former un nombre infini de systèmes construits au moyen des opérateurs \(\left(a_0\frac{d}{da_r} + \ldots\right)\) dont on connaîtra d'avance les intégrales; ainsi, par exemple, le système de \(r\) équations
\[\left(a_0\frac{d}{da_2} + \ldots\right)^i\phi = 0, \quad \left(a_0\frac{d}{da_r}\Sic{187} + \ldots\right)\phi = 0, \quad \ldots, \quad \left(a_0\frac{d}{da_{2r}} + \ldots\right)\phi = 0\]
aura pour intégrale complète
\[\phi = U_0 + s_2U_1 + s_2^2U_2 + \ldots + s_2^{i-1}U_{i-1},\]
où chaque \(U\) représente une fonction arbitraire de \((s_1s_3s_5\ldots s_{2i-1}s_{2i}\Sic{188}\ldots s_n)\), en omettant celles des quantités \(s_1\), \(s_3\), \(\ldots\), \(s_{2i-1}\) dont les sous-indices excèdent \(n\).

Pour indiquer le moyen de justifier ces énoncés, prenons comme exemple le cas des équations simultanées
\[\begin{aligned} (a_0\delta a_1 + \ldots + a_{n-1}\delta a_n)^3\phi = 0, & \text{ ou } E_1^3\phi = 0, \\ (a_0\delta a_2 + \ldots + a_{n-2}\delta a_n)\phi = 0, & \text{ ou } E_2\phi = 0, \\ (a_0\delta a_3 + \ldots + a_{n-3}\delta a_n)\phi = 0, & \text{ ou } E_3\phi = 0. \end{aligned}\]

On trouvera facilement qu'en général \(E_1^3 = E\ast_1^3 - 2E\ast_1^1E_2 + E_3\), de sorte que le système donné équivaut au système
\[E\ast_1^3\phi = 0, \quad E_2\phi = 0, \quad E_3\phi = 0.\]

Pour que ces équations soient satisfaites séparément, il faut et il suffit que \(\phi\) soit respectivement de la forme
\[\begin{aligned} & F(s_2s_3s_4\ldots s_n) + s_1F_1(s_2s_3s_4\ldots s_n) + s_1^2F_2(s_2s_3s_4\ldots s_n), \\ & G(s_1s_3s_4\ldots s_n), \quad H(s_1s_2s_4\ldots s_n). \end{aligned}\]

Conséquemment, afin que les trois équations soient toutes satisfaites simultanément, la condition suffisante et nécessaire sera que \(\phi\) soit de la forme
\[F(s_4\ldots s_n) + s_1F_1(s_4\ldots s_n) + s_1^2F_2(s_4\ldots s_n),\]
laquelle est conséquemment l'intégrale complète du système donné. De même, on démontre facilement que l'intégrale complète des équations
\[\begin{gathered} (a_0\delta a_1 + \ldots + a_{n-1}\delta a_n)^2\phi = 0, \\ (a_0\delta a_2 + \ldots + a_{n-2}\delta a_n)\phi = 0, \\ (a_0\delta a_2 + \ldots + a_{n-2}\delta a_n)^2\Sic{189}\phi = 0 \end{gathered}\]
sera
\[\phi = F(s_3s_5s_6\ldots s_n) + s_1F_1(s_3s_5s_6\ldots s_n).\]

\UnitStart{23}{PAPER 23}{23. Sur une extension de la loi de Harriot relative aux équations algébriques}
\NFolio{S4}{169}\PaperTitle{Sur une extension de la loi de Harriot relative aux équations algébriques}
\SourceLine{\emph{Comptes Rendus}, \textsc{xcviii}. (1884), pp. 1026--1030.}
\textsc{On} peut envisager la loi de Harriot comme une loi qui affirme la possibilité de décomposer d'une seule manière un polynôme en \(x\) dans un produit de facteurs linéaires composés avec les différences entre \(x\) et les racines du polynôme. En réfléchissant sur la cause de cette possibilité et la manière de la démontrer, on voit facilement que le même principe doit, avec une certaine modification, s'appliquer à toute équation en matrices d'un ordre quelconque dont les coefficients sont transitifs entre eux-mêmes, c'est-à-dire qui agissent les uns sur les autres exactement comme les quantités de l'Algèbre ordinaire, si chaque coefficient, par exemple, est une fonction rationnelle de la même matrice. On peut nommer les équations dont les coefficients satisfont à cette condition équations \emph{monothétiques}: on remarquera que de telles équations forment une classe spéciale des équations que j'ai nommées \emph{unilatérales} dans une Note précédente.

Pour fixer les idées, prenons comme exemple une équation monothétique du second degré en matrices binaires, laquelle peut toujours être ramenée à la forme
\[x^2 - 2px + Ap + B = 0.\]

En supposant que \(p^2 - (\alpha + \beta)p + \alpha\beta = 0\) soit l'\emph{équation identique} de \(p\), on aura
\[x = \frac{p - \beta}{\alpha - \beta}\{\alpha \pm \surd(\alpha^2 - A\alpha - B)\} + \frac{p - \alpha}{\beta - \alpha}\{\beta \pm \surd(\beta^2 - A\beta - B)\}.\]

Faisons \(\frac{p - \beta}{\alpha - \beta}\surd(\alpha^2 - A\alpha - B) = u\), \(\frac{p - \alpha}{\beta - \alpha}\surd(\beta^2 - A\beta - B) = v\). Alors les quatre racines de \(p\Sic{190}\) seront
\[p + u + v, \quad p - u - v; \quad p + u - v, \quad p - u + v.\]
Disons \(r_1\), \(r_2\), \(r_3\), \(r_4\).

\NFolio{S4}{170}On trouve
\[(p - \beta)^2 = (p - \beta)(p - \alpha) + (\alpha - \beta)(p - \beta) = (\alpha - \beta)(p - \beta),\]
et de même
\[(p - \alpha)^2 = (\beta - \alpha)(p - \alpha),\]
de sorte que
\[\begin{aligned} u^2 + v^2 & = \frac{p - \beta}{\alpha - \beta}(\alpha^2 - A\alpha - B) + \frac{p - \alpha}{\beta - \alpha}(\beta^2 - A\beta - B) \\ & = (\alpha + \beta)p - \alpha\beta - Ap - B = p^2 - Ap - B. \end{aligned}\]
On a aussi \(uv = 0\) et conséquemment \((u + v)^2 = u^2 + v^2 = (u - v)^2\). Donc
\[\begin{gathered} (x - r_1)(x - r_2) = (x - p)^2 - (u + v)^2 = x^2 - 2px + Ap + B, \\ (x - r_3)(x - r_4) = (x - p)^2 - (u - v)^2 = x^2 - 2px + Ap + B. \end{gathered}\]

Or considérons le cas général d'une équation monothétique du degré \(n\) en matrices de l'ordre \(\omega\).

Cette équation (que j'écrirai \(fx = 0\)), en vertu de ce que j'ai nommé la seconde loi de mouvement algébrique (c'est-à-dire la formule
\[\phi m = \Sigma\frac{(m - b)(m - c)\ldots(m - l)}{(a - b)(a - c)\ldots(a - l)}\phi a,\]
où \(a\), \(b\), \(c\), \(\ldots\), \(l\) sont les \emph{racines latentes} de la matrice \(m\)), aura \(n^\omega\) racines qu'on peut représenter par les symboles composés
\[r_1, \quad r_2, \quad \ldots, \quad r_\omega,\]
où chaque \(r\) parcourt les valeurs \(1\), \(2\), \(3\), \(\ldots\), \(n\).

En réfléchissant sur la manière de démontrer le principe de Harriot, on arrivera facilement à la conclusion suivante: en prenant une combinaison quelconque de \(n\) symboles \(r_1\), \(r_2\), \(\ldots\), \(r_\omega\), de telle manière que chaque \(r\) parcoure toutes ses \(n\) valeurs, \(R_1\), \(R_2\), \(\ldots\), \(R_n\), on aura
\[fx = (x - R_1)(x - R_2)\ldots(x - R_n).\]

Ainsi on arrive au théorème suivant:

\emph{Toute fonction monothétique rationnelle et entière de \(x\) du degré \(n\) en matrices de l'ordre \(\omega\) peut être représentée de \((1.2.3\ldots n)^{\omega-1}\) manières différentes comme un produit de \(n\) facteurs linéaires dont chacun sera la différence entre \(x\) et une des racines de la fonction donnée.}

Telle est la loi de Harriot, étendue au cas des quantités multiirrationnelles.

Dans le cas de l'Algèbre ordinaire, \(\omega = 1\), et le nombre des décompositions de \(fx\) en facteurs, selon la formule, devient unique, comme il doit être.

De même, pour les quaternions, le nombre des décompositions d'une fonction monothétique du degré \(n\) en facteurs linéaires sera \(\pi n\). Par \NFolio{S4}{171}exemple, si \(n = 3\), les racines de \(fx\) peuvent être exprimées par les neuf symboles
\[\begin{matrix} 0.0 & 0.1 & 0.2 \\ 1.0 & 1.1 & 1.2 \\ 2.0 & 2.1 & 2.2 \end{matrix}\]

La fonction (comme on le démontrera facilement) peut être mise sous la forme \(x - 0.0\) multipliée par une fonction quadratique dont les racines seront des racines de \(fx\), et conséquemment, par raison de symétrie, seront les quatre racines
\[\begin{matrix} 1.1 & 1.2, \\ 2.1 & 2.2; \end{matrix}\]
donc la fonction quadratique dont j'ai parlé sera égale à
\[(x - 1.1)(x - 2.2)\]
et à
\[(x - 1.2)(x - 2.1).\]
Ainsi il y aura deux décompositions de \(fx\) qui correspondent aux deux diagonales \(0.0\), \(1.1\), \(2.2\); \(0.0\), \(1.2\), \(2.1\), et de même il y aura des décompositions qui répondent aux diagonales \(0.1\), \(1.2\), \(2.0\); \(0.1\), \(1.0\), \(2.2\); \(0.2\), \(1.0\), \(2.1\); \(0.2\), \(1.1\), \(2.0\), de sorte que le nombre total est égal à \(1.2.3\).

De même, quand \(fx\) est monothétique et matrice du troisième ordre, on peut prendre les diagonales d'un cube. Par exemple, les racines de l'équation monothétique du second degré en matrices du troisième ordre peuvent être représentées par
\[\begin{matrix} 0.0.0 & 0.0.1 & 0.1.0 & 0.1.1 \\ 1.1.1 & 1.1.0 & 1.0.1 & 1.0.0 \end{matrix}\]
et l'on aura les quatre décompositions
\[\begin{gathered} (x - 0.0.0\Qbr x - 1.1.1); \quad (x - 0.0.1\Qbr x - 1.1.0); \\ (x - 0.1.0\Qbr x - 1.0.1); \quad (x - 0.1.1\Qbr x - 1.0.0); \end{gathered}\]
et de même, en général, pour le degré \(n\), le nombre des diagonales (en se servant de ce mot dans le sens analytique, bien entendu) sera
\[(1.2.3\ldots n)^2.\]
C'est ainsi qu'on trouve l'expression générale que j'ai donnée \((\pi n)^{\omega-1}\) pour le nombre des décompositions quand le degré est \(n\) et que l'ordre des matrices est \(\omega\).

En multipliant ensemble toutes les équations de décomposition, et en nommant \(v\) chacune des \(n^\omega\) racines, on parvient à l'équation
\[\pi(x - v)^{\pi(n-1)^{\omega-1}} = (fx)^{\pi n^{\omega-1}};\]
donc, quoiqu'on ne puisse pas en général conclure que, si \(X^j = Y^j\) (\(X\) et \(Y\) \NFolio{S4}{172}étant des matrices), \(X\) est nécessairement égal à \(Y\), il y a toute raison de croire qu'on pourra démontrer que, dans le cas actuel, on aura
\[\pi(x - v) = (fx)^{n^{\omega-1}}.\]

Ainsi la règle de Harriot se reproduira de nouveau sous la forme très peu modifiée qu'un polynôme (monothétique) en \(x\) (élevé à une puissance convenable) est égal au produit des différences entre \(x\) et toutes les racines en succession de ce polynôme.

On aura remarqué, dans ce qui précède, qu'en appliquant la seconde des trois lois du mouvement algébrique aux équations monothétiques, on a trouvé que le nombre des racines est \(n^\omega\), et conséquemment est \(n^2\) dans le cas des quaternions, tandis que le nombre des racines pour la classe des équations en quaternions unilatérales (à laquelle les formes monothétiques appartiennent) est en général \(n^3 - n^2 + n\) (\emph{voir} le numéro d'avril 1884 du \emph{London and Edinburgh Phil. Mag.}), de sorte qu'il y a une élimination \(n(n - 1)^2\) de racines en passant du cas général au cas particulier.

Il reste à examiner s'il n'est pas possible d'étendre la loi de Harriot aux équations unilatérales polythétiques. C'est ce que je vais étudier, mais sans cela, et en me bornant au cas monothétique, il me semble qu'en attribuant aux éléments des matrices des valeurs entières (simples ou complexes), comme le fait M. le professeur Lipschitz pour les quaternions, on voit s'ouvrir un nouveau champ immense de recherches arithmétiques fondées sur la loi fondamentale de Harriot généralisée de la manière indiquée dans ce qui précède.

\UnitStart{24}{PAPER 24}{24. Sur les équations monothétiques}
\NFolio{S4}{173}\PaperTitle{Sur les équations monothétiques}
\SourceLine{\emph{Comptes Rendus}, \textsc{xcix}. (1884), pp. 13--15.}
\textsc{Dans} une Note précédente sur une extension de la loi de Harriot, j'ai eu occasion de considérer les équations dites \emph{monothétiques} dont tous les coefficients sont des fonctions d'une seule matrice. Or il y a une circonstance très intéressante et importante relative aux équations de cette forme qu'il est essentiel de faire connaître; car, à défaut d'une telle explication, le lecteur de la Note citée pourrait facilement être induit dans une erreur très grave. Voici en quoi consiste l'addition à faire.

Supposons que tous les coefficients d'une équation donnée soient des fonctions d'une seule matrice \(m\). En appelant \(x\) l'inconnue, on peut résoudre l'équation en regardant \(x\) comme fonction de \(m\), et l'on trouvera ainsi \(n^\omega\) racines, en supposant que \(n\) soit le degré de l'équation et \(\omega\) l'ordre de \(m\). Ces racines seront parfaitement déterminées: mais on n'a nullement le droit de supposer qu'il n'y a pas d'autres racines qui ne sont pas des fonctions de \(m\), qu'on peut nommer racines \emph{aberrantes}, et un exemple, des plus simples qu'on puisse imaginer, suffira à démontrer que de telles racines, en effet, existent; je me servirai, pour cet objet, de l'équation en quaternions (ou matrices binaires) \(x^2 - px = 0\).

En effet, on connaît déjà, \emph{a priori}, la possibilité de l'existence des racines aberrantes, car l'équation en matrices \(x^n + q = 0\), quand \(q\) est une matrice \emph{scalar} \(\left(\text{comme si, par exemple, } q = \left\{\begin{matrix} q & 0 & 0 \\ 0 & q & 0 \\ 0 & 0 & q \end{matrix}\right.\right)\), possède, on le sait, bien des racines qui ne sont pas scalars et conséquemment ne sont pas des fonctions de \(q\), et, de plus, ces racines contiennent des constantes \emph{arbitraires}. Comme on va le voir, c'est aussi le cas pour l'équation \(x^2 - px = 0\), qui possède une seule constante.

Si l'on veut trouver ses racines normales (ou non aberrantes), on n'a qu'à résoudre cette équation comme une équation ordinaire, et l'on trouve ainsi
\[x = \frac{1}{2}\{p + \surd(p^2)\}.\] \NFolio{S4}{174}En nommant \(r\) et \(s\) les racines latentes de \(p\), on obtient par ma formule d'interpolation (pour ainsi dire), récemment citée par M. Weyr,
\[x = \frac{1}{2}\left(p \pm \frac{p - s}{r - s}r \pm \frac{p - r}{s - r}s\right),\]
c'est-à-dire \(x = 0\), \(p\), \(\frac{r(p - s)}{r - s}\), \(\frac{s(p - r)}{s - r}\), et il n'y a pas d'autres racines de ce caractère. Mais sortons de cette restriction arbitraire (produit de la paresse de l'esprit humain, qui se fatigue enfin en voyant sans cesse se reproduire des horizons nouveaux et inattendus), et posons hardiment
\[x = \begin{matrix} \alpha & \beta \\ \gamma & \delta \end{matrix}, \quad p = \begin{matrix} a & b \\ c & d \end{matrix},\]
où \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) sont les quantités à déterminer.

Puisqu'on fait abstraction des solutions \(x = 0\), \(x = p\), on sent, en vertu de la \emph{troisième loi du mouvement algébrique}, que \(x\) et \(x - p\) auront chacun un degré de nullité (car leur produit possède deux degrés); ainsi, si \(\alpha + \delta = 0\), on aura
\[x^2 = 0,\]
donc aussi
\[px = 0,\]
et \(p\) sera aussi une matrice vide, c'est-à-dire qu'on aura
\[ad - bc = 0.\]

La solution pour ce cas (dont, dans ce qui suit, je veux faire abstraction) sera
\[x = \lambda\begin{Bmatrix} ac & -a^2 \\ a^2\Sic{191} & -ac \end{Bmatrix},\]
\(\lambda\) étant arbitraire.

Dans tout autre cas, en égalant la raison du second au troisième membre de \(x^2\) avec la même pour \(px\), on trouve sans difficulté que \(x\) sera de la forme
\[\begin{matrix} -\lambda(d - r) & \lambda b \\ \mu c & -\mu(a - r) \end{matrix}\]
où \(r\) et \(s\) sont les racines latentes de \(p\), c'est-à-dire les racines de l'équation
\[r^2 - (a + d)r + ad - bc = 0.\]

Alors, en calculant \(x^2\) et \(px\), et en les égalant terme à terme, on obtient les quatre équations suivantes:
\[\begin{aligned} \lambda(d - r)^2 + \mu bc & = bc - a(d - r), \\ b[\lambda(d - r) + \mu(a - r)] & = -br, \\ c[\lambda(d - r) + \mu(a - r)] & = -cr, \\ \lambda bc + \mu(a - r)^2 & = bc - d(a - r). \end{aligned}\]

\NFolio{S4}{175}En écartant le cas spécial pour lequel \(b = 0\) et \(c = 0\), on voit (et c'est M. Franklin, de Baltimore, qui le premier s'est aperçu de cette conclusion capitale) que toutes ces équations seront satisfaites avec la seule supposition
\[\lambda(d - r) + \mu(a - r) + r = 0,\]
de sorte qu'une constante reste parfaitement libre dans la solution aberrante de l'équation \(x^2 - px = 0\).

Dans le cas où \(p = \begin{matrix} a & 0 \\ 0 & d \end{matrix}\) on trouvera facilement les deux solutions déterminées
\[x = \begin{matrix} a & 0 \\ 0 & 0 \end{matrix} \text{ et } x = \begin{matrix} 0 & 0 \\ 0 & d \end{matrix}.\]

Dans ses \emph{Lectures sur les quaternions}, Hamilton n'a pas mis le doigt sur les cas véritablement singuliers des équations quadratiques unilatérales. La condition de singularité, c'est-à-dire de la présence de l'un ou de l'autre des cas où une ou plusieurs des trois paires de racines de l'équation \(px^2 + qx + r = 0\) disparaissent ou deviennent indéterminées (c'est-à-dire affectées de constantes arbitraires), peut se résumer dans la seule équation \(I = 0\), où \(I\) est l'invariant quartique\Sic{192} ternaire quadratique (en \(u\), \(v\), \(w\)) qui exprime le déterminant d'une matrice \(up + vq + wr\).

\UnitStart{25}{PAPER 25}{25. Sur l'équation en matrices px = xq}
\NFolio{S4}{176}\PaperTitle{Sur l'équation en matrices \(px = xq\)}
\SourceLine{\emph{Comptes Rendus}, \textsc{xcix}. (1884), pp. 67--71; 115, 116.}
\textsc{Soient} \(p\) et \(q\) deux matrices de l'ordre \(\omega\).

Pour résoudre l'équation \(px = xq\), on obtiendra \(\omega^2\) équations homogènes linéaires entre les \(\omega^2\) éléments de l'inconnue \(x\) et les éléments de \(p\) et de \(q\), de sorte que, afin que l'équation donnée soit résoluble, les éléments de \(p\) et de \(q\) doivent être liés ensemble par une et une seule équation.

Mais, si l'\emph{équation identique} en \(p\) est écrite sous la forme
\[p^\omega + Bp^{\omega-1} + Cp^{\omega-2} + \ldots + L = 0,\]
on aura apparemment, en vertu de l'équation \(p = xqx^{-1}\),
\[xq^\omega x^{-1} + Bxq^{\omega-1}x^{-1} + Cxq^{\omega-2}x^{-1} + \ldots + L = 0\]
ou bien
\[q^\omega + Bq^{\omega-1} + Cq^{\omega-2} + \ldots + L = 0;\]
donc les \(\omega\) racines de \(q\) seront identiques avec celles de \(p\) et, au lieu d'une seule équation, on aura en apparence (\emph{au moins}) \(\omega\) équations entre les éléments de \(p\) et de \(q\).

Pour faire disparaître ce paradoxe, il n'y a qu'une seule supposition à faire: c'est que \(x\), sous les suppositions faites, devient une matrice vide, car alors \(x^{-1}\) n'a plus une existence actuelle, et l'équation \(p = xqx^{-1}\) n'aura pas lieu; c'est ce qu'on va voir arriver \emph{dans le cas général}, où \(px = xq\).

Pour fixer les idées, supposons \(\omega = 1\Sic{193}\) et faisons
\[p = \begin{vmatrix} a & b \\ c & d \end{vmatrix}, \quad q = \begin{vmatrix} \alpha & \beta \\ \gamma & \delta \end{vmatrix}, \quad x = \begin{vmatrix} \lambda & \mu \\ \nu & \pi \end{vmatrix}.\]

En égalant \(px\) à \(xq\), on obtient les quatre équations simultanées et homogènes entre \(\lambda\), \(\mu\), \(\nu\), \(\pi\) suivantes:
\[\begin{gathered} (a - \alpha)\lambda + c\mu - \beta\nu + 0\pi = 0, \\ b\lambda + (d - \alpha)\mu + 0\nu - \beta\pi = 0, \\ -\gamma\lambda + 0\mu + (a - \delta)\nu + c\pi = 0, \\ 0\lambda + \gamma\Sic{194}\mu + b\nu + (d - \delta)\pi = 0, \end{gathered}\] \NFolio{S4}{177}et conséquemment on aura
\[\begin{aligned} b^2c^2 + \beta^2\gamma^2 & - 2bc\beta\gamma - 2abcd - 2\alpha\beta\gamma\delta + (bc + \beta\gamma)(a + d)(\alpha + \delta) \\ & - bc(\alpha^2 + \delta^2) - \beta\gamma(a^2 + d^2) + \alpha\delta(a^2 + d^2) + ad(\alpha^2 + \delta^2) \\ & + 2ad\alpha\delta + a^2d^2 + \alpha^2\delta^2 - (a + d)(\alpha + \delta)(ad + \alpha\delta) = 0, \end{aligned}\]
ou, en écrivant
\[\begin{gathered} a + d = B, \quad ad - bc = D, \quad \alpha + \delta = C, \quad \alpha\delta - \beta\gamma = F, \\ (D - F)^2 + (B - C)(BF - CD) = 0; \end{gathered}\]
c'est-à-dire, si \(R\) est le résultant de \(X^2 - Bx\Sic{195} + D\), \(X^2 - Cx\Sic{196} + F\), \(R = 0\) sera la condition générale de la possibilité de satisfaire à l'équation \(px = xq\).

Il est facile de faire voir que ce résultat peut être étendu au cas général où \(p\) et \(q\) sont des matrices de l'ordre \(\omega\): on n'a qu'à démontrer que si une des racines latentes de \(p\) est égale à une de \(q\), l'équation \(px = xq\) est résoluble; et de plus, sans que cette condition soit satisfaite, l'équation est irrésoluble. Soient donc \(\lambda_1\), \(\lambda_2\), \(\ldots\), \(\lambda_\omega\) les racines latentes de \(p\) et \(\mu_1\), \(\mu_2\), \(\ldots\), \(\mu_\omega\) de \(q\) et supposons que \(\lambda_1 = \mu_1\), alors
\[(p - \lambda_1)x = x(q - \mu_1),\]
et l'on peut satisfaire à cette équation en écrivant
\[x = (p - \lambda_2)(p - \lambda_3)\ldots(p - \lambda_\omega)(q - \mu_2)(q - \mu_3)\ldots(q - \mu_\omega).\]

Conséquemment, si les racines latentes de \(p\) et de \(q\) sont les racines des deux formes algébriques \(X^\omega + BX^{\omega-1} + \ldots + L\), \(X^\omega + CX^{\omega-1} + \ldots + M\), quand \(R\) (le résultant de ces deux formes) s'évanouit, le résultant des \(\omega^2\) équations homogènes linéaires obtenues en égalant \(px = xq\) s'évanouira; mais \(R\) est indécomposable et du même degré \((\omega^2)\) que ce dernier résultant dans les éléments de \(p\) et \(q\). Conséquemment les deux résultants (à un facteur numérique près) sont identiques: ce qui démontre que la condition \(R = 0\) est non pas seulement nécessaire, mais de plus suffisante afin que \(px = xq\) soit résoluble.

Pour ce qui regarde la valeur de \(x\), posons \(x = UV\), où
\[U = (p - \lambda_2)(p - \lambda_3)\ldots(p - \lambda_\omega); \quad V = (q - \mu_2)(q - \mu_3)\ldots(q - \mu_\omega),\]
le seul fait que \(x\) contient \(U\) comme facteur ou que \(x\) contient \(V\) comme facteur suffit à constater que \(x\) n'est pas seulement vide, mais de plus possède au moins \(\omega - 1\) degrés de nullité, c'est-à-dire que tous ses déterminants mineurs du second ordre sont des zéros.

Cela est la conséquence d'un théorème que j'ai démontré dans le \emph{Johns Hopkins Circular} relatif au degré de nullité des combinaisons des \emph{facteurs latents} d'une matrice, dont le théorème relatif à l'\emph{équation} dite \emph{identique} de Cayley ou de Hamilton n'est qu'un cas particulier, ou pour mieux dire le cas extrême; seulement il faut y ajouter un théorème qui fait partie de ma troisième loi de mouvement algébrique, c'est-à-dire que le degré de nullité d'un facteur ne peut jamais excéder le degré de nullité du produit auquel il appartient.

\NFolio{S4}{178}Nous avons donc complètement résolu le paradoxe qui était à expliquer. Mais, sur-le-champ, une nouvelle contradiction surgit, car il semble que nous avons démontré que, dans \emph{tout} cas sans exception, si \(px = xq\), \(x\) est nécessairement une matrice vide, ce qui est évidemment faux, car on sait bien que, si, \(\omega\) étant de l'ordre\Sic{197} de \(p\) et de \(q\), \(q = {}^{\omega}\surd(1)p\), alors, afin que l'équation \(px = xq\) soit résoluble, il n'est jamais nécessaire que \(x\) soit vide. Ainsi, par exemple, pour les matrices binaires, l'équation \(qx = xq\) est satisfaite quand \(x\) est une fonction quelconque de \(q\), et l'équation \(qx = -xq\) est résoluble, pourvu que \(q^2\) soit \emph{scalar}, en imposant deux conditions (dont une que son carré soit \emph{scalar}) sur \(x\). Pour lever cette contradiction, revenons au cas où \(\omega = 2\) et aux équations fondamentales
\[\begin{gathered} (a - \alpha)\lambda + c\mu - \beta\nu = 0, \\ b\lambda + (d - \alpha)\mu - \beta\pi = 0, \\ -\gamma\lambda + (a - \delta)\nu + c\pi = 0, \\ -\gamma\mu + b\nu + (d - \delta)\pi = 0. \end{gathered}\]

Certes, si ces équations donnent des valeurs \emph{déterminées} aux rapports \(\lambda\), \(\mu\), \(\nu\), \(\pi\), le raisonnement précédent rend certain que \(x\) doit être vide, c'est-à-dire que \(\lambda\pi - \mu\nu = 0\), mais cette conclusion devient fausse aussitôt que \(p\) et \(q\) sont pris tels que ces rapports deviennent indéterminés, ce qui arrive quand tous les premiers déterminants mineurs de la matrice
\[\begin{vmatrix} (a - \alpha) & c & -\beta & 0 \\ b & (d - \alpha) & 0 & -\beta \\ -\gamma & 0 & (a - \delta) & c \\ 0 & -\gamma & b & (d - \delta) \end{vmatrix}\]
s'évanouissent simultanément.

Dans ce cas, quoique la solution générale qui donne \(x\) \emph{vide} tienne bon, rien n'empêche qu'il n'existe d'autres valeurs de \(x\), c'est-à-dire de \(\begin{matrix} \lambda & \mu \\ \nu & \pi \end{matrix}\), pour lequels\Sic{198} cela n'est pas vrai.

La matrice écrite en haut doit posséder et possède, en effet, la propriété remarquable que, en supprimant une ligne horizontale quelconque et en nommant \(A\), \(B\), \(C\), \(D\) les quatre déterminants mineurs de la matrice rectangulaire qui survient, affectés de signes convenables, la quantité \(AD - BC\) contiendra le déterminant complet comme facteur. Il sera peut-être utile, avant de conclure, de donner un exemple d'un genre nouveau de subsistance de l'équation \(px = xq\) avec une valeur finie du déterminant de \(x\). Faisons donc
\[a - \delta = 0, \quad d - \alpha = 0, \quad bc - \beta\gamma = 0,\]
on aura
\[\begin{gathered} (a - d)\lambda + c\mu - \beta\nu = 0, \\ b\lambda - \beta\pi = 0, \quad -\gamma\lambda + c\pi = 0, \\ -\gamma\mu + b\nu + (d - a)\pi = 0, \end{gathered}\] \NFolio{S4}{179}équations qui n'équivalent qu'à deux,
\[b\lambda - \beta\pi = 0, \quad (a - d)\lambda + (c\mu - \beta\nu) = 0,\]
et le déterminant de \(x\), c'est-à-dire \(\lambda\pi - \mu\nu\), aura en général une valeur finie.

\ShortRule
Dans la dernière Note (insérée dans les \emph{Comptes rendus}) qui roule sur l'équation en matrices binaires \(x^2 - px = 0\), j'ai remarqué qu'en addition aux solutions normales
\[x = 0, \quad x = p, \quad x = r\frac{p - s}{r - s}, \quad x = s\frac{p - r}{s - r}\]
(où \(r\), \(s\) sont les racines latentes de \(p\)), on a la solution indéterminée (due en grande partie à la sagacité de M. Franklin)
\[x = \begin{Bmatrix} -\lambda(d - r) & \lambda b \\ \mu c & -\mu(a - r) \end{Bmatrix}\]
avec la condition \(\lambda(d - r) + \mu(a - r) + r = 0\). Évidemment on a aussi la solution tout à fait distincte
\[x = \begin{Bmatrix} -\lambda(d - s) & \lambda b \\ \mu c & -\mu(a - s) \end{Bmatrix}\]
avec la condition \(\lambda(d - s) + \mu(a - s) + s = 0\); mais on doit noter que, quand on prend \(\lambda = \mu\), on reprend les deux valeurs normales \(x = r\frac{p - s}{r - s}\), \(x = s\frac{p - r}{s - r}\); le fait curieux que, quand \(b = 0\) et \(c = 0\), les deux solutions aberrantes forment un troisième couple tout à fait déterminé a été déjà noté, et l'on peut y ajouter la remarque que si, en addition à \(b = 0\), \(c = 0\), on a aussi
\[a - d = 0,\]
alors l'indétermination reparaît à pas redoublé, la solution entière étant dans ce cas extra-spécialement constituée par une paire de solutions dont l'une et l'autre contiennent \emph{deux} constantes arbitraires au lieu d'une seule.

Je dois ajouter que, dans le cas où \(i\) racines de \(p\) \((\lambda_1,\penalty300  \lambda_2,\penalty300  \ldots,\penalty300  \lambda_i)\) sont identiques avec \(i\) de \(q\) \((\mu_1,\penalty300  \mu_2,\penalty300  \ldots,\penalty300  \mu_i)\), l'équation
\[px = xq,\]
qui amène à
\[p^2x = xq^2, \ldots, p^ix = xq^i\]
et, par conséquent, à
\[(p - \lambda_1) \ldots (p - \lambda_i)x = x(q - \mu_1) \ldots (q - \mu_i),\]
sera satisfaite si l'on fait \(x = UV\), où
\[U = (p - \lambda_{i+1}) \ldots (p - \lambda_\omega), \quad V = (q - \mu_{i+1}) \ldots (q - \mu_\omega),\] \NFolio{S4}{180}de sorte que \(x\) (en vertu du théorème déjà cité) aura au moins \(\omega - \theta\) degrés de nullité, c'est-à-dire tous ses déterminants mineurs de l'ordre \(\theta + 1\) s'évanouiront. Mais on sait, pour le cas où \(\theta = \omega\) (et l'on a toute raison de croire pour le cas où \(\theta\) a une valeur quelconque au-dessus de l'unité), qu'il existe pour des valeurs spéciales de \(p\) et de \(q\) des solutions singulières de l'équation \(px = xq\), lesquelles (comme dans le cas de l'equation\Sic{199} de Riccati) sont bien autrement intéressantes et beaucoup plus importantes que la solution générale.

On remarquera que, quand \(\theta = \omega\), la solution générale disparaît, tandis que les solutions singulières pour des valeurs particulières de \(p\) et de \(q\), ayant toutes les racines latentes de l'un identiques avec celles de l'autre, forment la base de la présentation des matrices sous la forme de quaternions, nonions, etc.

\UnitStart{26}{PAPER 26}{26. Sur la solution du cas le plus général des équations linéaires en quantités binaires, c'est-à-dire en quaternions ou en matrices du second ordre}
\NFolio{S4}{181}\PaperTitle{Sur la solution du cas le plus général des équations linéaires en quantités binaires, c'est-à-dire en quaternions ou en matrices du second ordre}
\SourceLine{\emph{Comptes Rendus}, \textsc{xcix}. (1884), pp. 117, 118.}
\textsc{Soient} \(p\), \(q\) deux matrices d'un ordre donné et servons-nous du symbole \(p(\quad)q\) pour signifier l'opérateur, lequel, appliqué à une autre matrice \(x\) du même ordre, donne \(pxq\).

Alors, si l'on pose
\[p_1(\quad)q_1 + p_2(\quad)q_2 + \ldots + p_n(\quad)q_n = \phi,\]
\(\phi x\) sera une matrice dont chaque élément sera une fonction linéaire des éléments de \(x\); conséquemment, en supposant que les matrices \(p\), \(q\) sont de l'ordre \(\omega\), on parvient ainsi à une matrice de l'ordre \(\omega^2\), et conséquemment \(\phi\) sera assujetti à une équation identique de l'ordre \(\omega^2\); disons \(F = 0\).

Je vais donner la valeur de \(F\) pour le cas où \(\omega = 2\), c'est-à-dire où \(F\) sera une fonction du quatrième degré. Supposons que \(P\) et \(P'\) sont deux quantics du second ordre dans les deux systèmes de variables \(x_1\), \(x_2\), \(\ldots\), \(x_n\); \(\xi_1\), \(\xi_2\), \(\ldots\), \(\xi_n\) contragredients. Alors, si l'on représente par \(\dot{P}'\) ce que devient \(P'\) quand on écrit \(\delta_{x_1}\), \(\delta_{x_2}\), \(\ldots\), \(\delta_{x_n}\) au lieu de \(\xi_1\), \(\xi_2\), \(\ldots\), \(\xi_n\), \((\dot{P}')^i . P^i\) sera un invariant du système donné pour toute valeur de \(i\).

Considérons le cas où \(P = ax^2 + bxy + cy^2\) et \(P' = \alpha\xi^2 + \beta\xi\eta + \gamma\eta^2\). Dans ce cas, on trouvera que \(\frac{1}{8}[(\dot{P}')^2 P^2 - 4(\dot{P}' . P)^2]\) sera identique avec le résultat\Sic{200} de \(ax^2 + bxy + cy^2\), \(\gamma x^2 - \beta xy + \alpha y^2\), de sorte qu'on peut le nommer le \emph{contra-résultant} des formes \((a, b, c)\), \((\alpha, \beta, \gamma)\). Je nommerai donc, en général, l'invariant \(\frac{1}{8}[(\dot{P}')^2 P^2 - 4(\dot{P}' . P)^2]\) le \emph{quasi contra-résultant} des deux formes \(P\), \(P'\) quand elles contiennent un nombre quelconque de variables.

Or, en revenant à l'expression \(\phi\), nommons \(P\) le déterminant de
\[u_1p_1 + u_2p_2 + \ldots + u_np_n + \phi.v\]
et \(Q\) le déterminant de
\[u_1q_1 + u_2q_2 + \ldots + u_nq_n - v,\] \NFolio{S4}{182}où \(\phi\), pour le moment, est traité comme une quantité ordinaire. J'ai trouvé que le quasi contra-résultant de \(P\), \(Q\), quand \(\phi\) appartient à des matrices du second ordre (lequel sera une fonction biquadratique de \(\phi\)), égalé à zéro, est l'équation identique cherchée en \(\phi\).

Il est probable, mais je n'en suis pas encore absolument convaincu, qu'une méthode analogue donnera l'équation identique de \(\phi\) pour des matrices d'un ordre quelconque.

Si l'on suppose que les \(p\) et les \(q\) sont des quaternions, rien ne change avec l'exception que \(P\) et \(Q\) seront définis comme étant les modules (les \emph{tensors} carrés) au lieu d'être les déterminants de \(\phi v + \Sigma pu\), \(-v + \Sigma qu\) respectivement.

Connaissant ainsi l'équation identique de \(\phi\), on peut résoudre immédiatement l'équation
\[\Sigma(pxq) = T,\]
car, en écrivant \(p(\quad)q = \phi\), on a l'équation connue
\[\phi^4 + B\phi^3 + C\phi^2 + D\phi + E = 0,\]
et, conséquemment, en exceptant toujours le cas où \(E = 0\) (dans lequel cas l'équation devient ou impossible ou indéterminée), on trouve
\[x = \phi^{-1}T = -\frac{D + C\phi + B\phi^2 + \phi^3}{E}T.\]
Par exemple, si l'équation donnée est \(pxq + rxs = T\),
\[\begin{aligned} \phi T &= pTq + rTs, \\ \phi^2T &= p^2Tq^2 + prTsq + rpTqs + r^2Ts^2, \\ \phi^3T &= p^3Tq^3 + p^2rTsq^2 + prpTqsq \\ &\quad + rp^2Tq^2s + pr^2Ts^2q + rprTsqs + r^2pTqs^2 + r^3Ts^3, \end{aligned}\]
et, éventuellement, en ne se servant que des coefficients qui entrent dans les fonctions \(P\) et \(Q\) par le moyen de formules connues, on réduit \(x\) à une somme de multiples de termes de la forme
\[pT, rT, prT; \quad pTq, rTq, prTq; \quad pTqs, rTqs, prTqs,\]
et ainsi en général. Donc le problème de la résolution des équations linéaires est complètement résolu; seulement il reste à traiter en détail le cas singulier où la matrice appartenant à \(\phi\) est \emph{vide}.

\UnitStart{27}{PAPER 27}{27. Sur les deux méthodes, celle de Hamilton et celle de l'auteur, pour résoudre l'équation linéaire en quaternions}
\NFolio{S4}{183}\PaperTitle{Sur les deux méthodes, celle de Hamilton et celle de l'auteur, pour résoudre l'équation linéaire en quaternions}
\SourceLine{\emph{Comptes Rendus}, \textsc{xcix}. (1884), pp. 473--476, 502--505.}
\textsc{Un} célèbre quaternioniste m'ayant demandé de lui expliquer la portée de ma solution de l'équation linéaire en matrices sur la solution du même problème en quaternions, il me semble désirable de donner explicitement le moyen de passer d'une solution à l'autre. Préalablement, il sera bon cependant de remarquer que, faute d'un examen suffisamment attentif de la forme du résultat obtenu ou plutôt indiqué par Hamilton (\emph{Lectures on Quaternions}, pp. 559--561), on pourrait attribuer à sa solution une propriété qu'elle ne possède pas, celle de fournir le moyen de trouver la solution de l'équation linéaire en quaternions \emph{sous une forme réduite} semblable à celle que fournit ma méthode: mais, en effet, l'examen d'un seul terme de \(m\) (voir au bas de la page 561), par exemple \(SrJr^2\), suffit à montrer que le dénominateur \(m\) de Hamilton est du douzième degré dans les éléments des quaternions (\(b\) et \(a\)) de son équation \(\Sigma bqa = c\) (p. 559), tandis que le degré pour la forme réduite n'est que huit. Il s'ensuit que le numérateur (si l'on avait la patience de le déduire des formules de Hamilton), aussi bien que le dénominateur obtenu par ce moyen, serait affecté d'un facteur étranger à la question, du quatrième degré, dans les éléments nommés.

J'ajoute qu'il est parfaitement possible de donner la valeur de \(x\) dans l'équation \(\Sigma pxp' = T\) comme fonction seulement des \(p\) et \(p'\) et des coefficients des \emph{deux formes associées} sans aucune irrationnalité. Car le déterminant du nivellateur \(\Sigma p(\quad)p'\), disons \(N\), étant obtenu sous la forme \(\Omega_2 + \surd(\Omega_4)\), le déterminant du nivellateur
\[\Sigma p(\quad)p' + \begin{matrix} -1 & 0 \\ 0 & -1 \end{matrix} (\quad) \begin{matrix} N & 0 \\ 0 & N \end{matrix}\]
(disons \(FN\)) sera aussi exprimé sous une forme semblable à celle-là, disons \(\Phi_2 + \surd(\Phi_4)\).

\NFolio{S4}{184}Or, au lieu de l'équation identique \(FN = 0\), on peut se servir d'un multiple quelconque de cette équation pour obtenir l'inverse de \(N\) comme fonction de puissances positives de \(N\). Ainsi l'on peut, dans ce but, se servir de l'équation \(\Phi_2^2 - \Phi_4^4\Sic{201} = 0\), au lieu de \(FN = 0\), et, avec l'aide de cette équation, on obtiendra \(x\) exprimé en fonction des \(p\) et \(p'\) et de fonctions rationnelles des coefficients des deux formes associées; mais alors, au lieu d'être obtenu sous sa forme la plus simple, son numérateur et son dénominateur contiendront un facteur commun qui sera une fonction du huitième degré des éléments des \(p\) et des \(p'\).

Je passe à la règle pour traduire ma solution de l'équation en matrices \(\Sigma pxp' = T\) en solution de cette même équation quand les \(p\), les \(p'\) et le \(T\), au lieu d'être matrices, sont donnés comme quaternions. Évidemment tout ce qui est nécessaire, c'est de connaître l'équation qui serait identique pour \(\Sigma p(\quad)p'\); je vais donner la règle pour l'obtenir.

Sous le signe \(\Sigma\), je suppose compris \(p\), \(q\), \(r\), \(\ldots\), \(p'\), \(q'\), \(r'\), \(\ldots\).

Écrivons la forme symbolique \([Nx + (p)y + (q)z + \ldots]^2\), disons \(X\); les coefficients de \(xy\), \(xz\), \(\ldots\), symboliquement écrits, sont
\[2(p)N, \quad 2(q)N, \ldots;\]
à \((p)\), \((q)\), \(\ldots\) il \emph{faut substituer} \(Sp\), \(Sq\), \(\ldots\); le coefficient de \(y^2\) est \((p)^2\) auquel il faut substituer \(Tp^2\); finalement le coefficient de \(yz\) est \((p)(q)\), auquel il faut substituer \(S(Vp . Vq)\).

De même, on construit et l'on interprète la forme
\[[-x' + (p')y' + (q')z' + \ldots]^2\]
(disons \(X'\)).

On calcule la valeur de \(\dot{X}'^2X^2 - 4(\dot{X}'X)^2\). Ce résultat (une fonction du quatrième degré en \(N\)) (disons \(\Omega N\)) sera une partie de la fonction qui doit être identiquement zéro. Le reste de cette fonction (disons \(64\Omega_1N\)) sera
\[[\Sigma S(VpVqVr)S(Vp'Vq'Vr')]N - \Sigma SpSp'S(VpVqVr)S(Vp'Vq'Vr'),\]
et je dis que
\[\Omega N + 64\Omega_1N = 0\]
sera l'équation identique en \(N\), et servira pour trouver la valeur de \(x\), c'est-à-dire \(N^{-1}T\) comme fonction du quaternion \(T\), des quaternions \(p\), \(q\), \(\ldots\), \(p'\), \(q'\), \(\ldots\) et des symboles \(S\), \(V\), \(T\); de plus la valeur ainsi obtenue sera \(x\) \emph{sous sa forme réduite.}

Il y a encore une petite observation à ajouter à mes remarques sur la solution de Hamilton de l'équation \(\Sigma bqa = c\) (\emph{Lectures}, p. 559). Il divise \(q\) en deux parties, le scalar \(w\) et le vecteur \(\rho\).

C'est cette dernière quantité (\(\rho\)) qu'il exprime sous la forme \(\frac{R}{m}\); alors \(w = \frac{S(c) - S\eta'\rho}{\Sigma S(ab)}\), de sorte que, à défaut d'avoir recours à des réductions \NFolio{S4}{185}ultérieures, le dénominateur de \(q\) contiendra, non seulement le facteur étranger du quatrième degré dans les éléments des \(a\) et des \(b\) dont j'ai déjà parlé, mais encore le facteur étranger \(\Sigma S(ab)\).

On remarquera que, dans cette solution, on aura des combinaisons des \(b\) avec des \(a\) et des fonctions quaternionistiques de ces combinaisons, tandis que, dans la solution infiniment plus simple que je donne du problème, il ne se trouve nulle part des mélanges de cette nature, mais seulement des fonctions quaternionistiques de combinaisons des \(a\) entre eux-mêmes et des \(b\) entre eux-mêmes. Le vice fondamental de la méthode de Hamilton, c'est la réduction du problème donné à un autre, où, au lieu de \(q\), il n'entre que sa partie vectorielle. Néanmoins le travail de Hamilton (quoique sa raison d'être ne subsiste plus) méritera toujours d'être regardé comme un monument du génie de son grand et admirable auteur.

C'est là, pour la première fois dans l'histoire des Mathématiques, qu'on rencontre la conception de l'équation identique (voir \emph{Lectures}, pp. 566, 567) qui est la base de tout ce qu'on a fait depuis et de tout ce qui reste à faire dans l'évolution de la Science vivante et remuante de la quantité multiple, c'est-à-dire l'\emph{Algèbre universelle}, née à peu près 250 ans après l'organisation définitive de sa sœur aînée l'\emph{Arithmétique universelle}, dans le Mémoire de M. Cayley sur les matrices, dans les \emph{Philosophical Transactions}, vol. 148.

\ShortRule
Dans une Note précédente, on a vu que dans la nouvelle et seule \emph{bonne} méthode pour résoudre, par rapport à \(x\), l'équation en quaternions
\[pxp' + qxq' + rxr' + sxs' + \ldots = \Gamma,\]
on fait trois opérations. La première, à laquelle on peut donner le nom de \emph{nivellation}, consiste à trouver le nivellant, c'est-à-dire le déterminant de la matrice du quatrième ordre appartenant à un nivellateur donné du second ordre. La seconde, qu'on peut appeler \emph{déduction}, consiste à obtenir l'équation identique, à laquelle un nivellateur correspond au moyen d'un autre nivellateur qu'on obtient du nivellateur donné en y adjoignant un couple de plus de la forme \(-N(\quad)\delta s\Sic{202}\), ou, ce qui revient au même, le couple \(\surd(-N)(\quad)\surd(-N)\), où \(N\) est considéré comme un \emph{scalar}. Finalement, on arrive à la dernière opération, que je nommerai \emph{substitution et réduction}, et qui consiste à substituer à l'inverse du nivellateur sa valeur en fonction rationnelle du troisième ordre de lui-même, puis à faire des réductions dont je parlerai tout à l'heure.

Au moyen de ces opérations, on arrive à la valeur de l'inconnue de l'équation sous sa forme réduite la plus simple qu'elle puisse prendre.

Pour obtenir la forme de l'équation identique, voici ce que j'ai trouvé en appliquant la méthode indiquée dans la Note précédente.

\NFolio{S4}{186}Pour plus de simplicité, je me sers de la notation suivante, qui s'applique à des lettres quelconques, accentuées ou non, représentant des quaternions.

Je pose
\[Sp = (p), \quad Tp^2 = p_2, \quad S(VpVq) = (pq), \quad S(VpVqVr) = (pqr).\]
Alors, en écrivant
\[p(\quad)p' + q(\quad)q' + r(\quad)r' + s(\quad)s' + \ldots = N,\]
on aura
\[\begin{aligned} &N^4 - 4\Sigma(p)(p')N^3 + \Sigma[4(p)^2p'_2 + 4(p')^2p_2 - 2p_2p'_2]N^2 \\ &\quad - \Sigma\{4(p)(p')p_2p'_2 \\ &\quad\quad + 8[(p)(q')(pq).p'_2 + (p')(q)p'q'.p_2] - 4(p)(p')q_2q'_2 \\ &\quad\quad + 4[(q)(p')p_2q'_2 + (p)(q')p'_2q_2] - 8pp'(qr)(q'r') \\ &\quad\quad + 8[(p)(q')(qr)p'r' + (p')(q)(q'r')(pr)] + 8\Sigma(pqr)(p'q'r')\}N \\ &\quad + \Sigma\{p_2^2{p'}_2^2 - 2p_2p'_2.q_2q'_2 \\ &\quad\quad + 4[p_2q_2(p'q')^2 + p'_2q'_2(pq)^2] - 4p_2p'_2pq.p'q' \\ &\quad\quad + 4p_2p'_2qr.q'r' + 8[p_2(qr)(p'q')(p'r') + p'_2(q'r')(pq)(pr)] \\ &\quad\quad + 8[pq.rs.p'r'.q's' + p'q'.r's'.pr.qs] - 8(p)(p')(qrs)(q'r's')\} = 0, \end{aligned}\]
où le dernier terme de la partie fonctionnelle de l'équation est le nivellant de \(N\).

Quant à la substitution, si, dans l'équation précédente
\[N^4 - AN^3 + BN^2 + C\Sic{203}N - D = 0 \FnM{fr454},\]\FnT{fr454}{\(D\) est le déterminant de la matrice qui appartient au nivellement \(N\). Quand \(D = 0\), la solution de l'équation \(Nx = \Gamma\) devient ou \emph{idéale} (ce qui a lieu en général), ou (ce qui a lieu pour des cas particuliers) \emph{actuelle}, mais indéterminée.}
on remplace \(N^{-1}\Gamma\) par la fraction
\[\frac{N^3\Gamma - AN^2\Gamma + BN\Gamma - C\Gamma}{D},\]
tous les termes du numérateur de cette fraction seront des multiples connus de la forme \(P\Gamma P'\), où \(P\) est de l'une des formes suivantes: \(p^3\); \(p^2q\), \(pqp\), \(qp^2\); \(p^2\), \(pq\); \(p\); \(\ldots\), et où de même \(P'\) a des types semblables avec des lettres accentuées. Il ne reste plus qu'à réduire chaque \(P\) à sa forme la plus simple, c'est-à-dire à l'exprimer comme fonction linéaire de \(1\), \(p\), \(q\), \(pq - qp\), et de même pour \(P'\). Alors le numérateur de \(x\) ne contiendra plus que des termes dont les arguments seront tous d'un des types suivants (je remplace la moitié de \(pq - qp\) par \([pq]\)):
\[\begin{gathered} \Gamma, \quad p\Gamma, \quad \Gamma p', \quad p\Gamma p', \quad p\Gamma q', \\{} [pq]\Gamma, \quad \Gamma[p'q'], \quad p\Gamma[p'q'], \quad [pq]\Gamma p', \quad [pq]\Gamma[p'q']; \end{gathered}\]
il faut y ajouter le type \(pqr\Gamma r'q'p'\), qui est déjà sous sa forme la plus simple et n'exige aucune formule de réduction.

\NFolio{S4}{187}Je n'entreprendrai pas pour le moment de calculer les coefficients de ces arguments, mais j'indiquerai du moins les formules de réduction qui seules sont nécessaires pour effectuer ce calcul. Ce travail, bien digne d'attirer l'attention de quelque jeune géomètre, peut très probablement amener à des résultats qui, à l'aide d'une notation symbolique, pourront être présentés sous une forme d'une simplicité tout à fait inattendue et pour ainsi dire providentielle. J'en ai eu l'expérience pareille dans d'autres recherches du même genre, dans la solution de certains cas d'équations quaternionistiques du second degré.

Voici toutes les formules de réduction dont on aura besoin:
\[\begin{aligned} p^2 &= 2(p)p - p_2, \quad p^3 = [4(p)^2 - p_2]p - 2(p)p_2, \\ pq &= [pq] + (p)q + (q)p - (pq), \\ qp &= -[pq] + (p)q + (q)p - (pq), \\ p^2q &= 2(p)[pq] + 2(p)(q)p + (2p^2\Sic{204} - p_2)q - 2(p)(pq), \\ pqp &= 4(p)[pq] + [8(p)(q) - 2(pq)]p \\ &\quad - [4(p)^2 + p_2]q - [2(q)p_2 + 4(p)(pq)]; \end{aligned}\]
dans les formules on peut, au lieu de \([pq]\), écrire \(V(VpVq)\).

\emph{Remarque.}---Quand un nivellateur devient \emph{symétrique}, c'est-à-dire quand \(p = p'\), \(q = q'\), \(\ldots\), alors les \emph{deux formes associées} coïncident en une seule dont le nivellant devient un \emph{invariant orthogonal.}

Qu'il me soit permis, avant de conclure, d'ajouter encore une petite réflexion sur l'importance de la question traitée ici. Elle constitue, pour ainsi dire, un canal qui, comme celui de Panama, sert à unir deux grands océans, celui de la théorie des invariants et celui des quantités complexes ou multiples: dans l'une de ces théories, en effet, on considère l'action des substitutions sur elles-mêmes, et dans l'autre, leur action sur les formes; de plus, on voit que la théorie \emph{analytique} des quaternions, étant un cas particulier de celle des matrices, cesse d'exister comme une science indépendante; ainsi, de trois branches d'analyse autrefois regardées comme étant indépendantes, en voilà une abolie ou absorbée, et les deux autres réunies en une seule de substitution algébrique.

\UnitStart{28}{PAPER 28}{28. Sur la solution explicite de l'équation quadratique de Hamilton en quaternions ou en matrices du second ordre}
\NFolio{S4}{188}\PaperTitle{Sur la solution explicite de l'équation quadratique de Hamilton en quaternions ou en matrices du second ordre}
\SourceLine{\emph{Comptes Rendus}, \textsc{xcix}. (1884), pp. 555--558, 621--631.}
\textsc{Hamilton}, dans ses \emph{Lectures on quaternions} (p. 632), a fourni un moyen de résoudre l'équation (en quaternions ou en matrices binaires) de la forme
\[x^2 - 2px + q = 0;\]
mais les circonstances les plus intéressantes de la solution ne se font pas voir dans sa méthode de traiter la question. Voici la manière analytique directe que nous employons pour obtenir \(x\) sous sa forme explicite.

On suppose
\[x^2 - 2Bx + D = 0\]
l'équation identique pour \(x\), où \(B\) et \(D\) sont des \emph{scalars} à trouver.

En combinant ces deux équations en \(x\), on obtient
\[2x = (p - B)^{-1}(q - D),\]
et, en supposant que la \emph{forme associée} à \([1]\), \(p\), \(q\), c'est-à-dire le déterminant de \(\lambda + \mu p + \nu q\), soit
\[\lambda^2 + 2b\lambda\mu + 2c\lambda\nu + d\mu^2 + 2e\mu\nu + f\nu^2,\]
on aura
\[4(d - 2bB + B^2)x_0^2 - 4(e - bD - cB + BD)x_0 + f - 2cD + D^2 = 0.\]

Conséquemment, en écrivant \(u = B - b\), \(v = D - c\),
\[d - b^2 = \alpha, \quad e - bc = \beta, \quad f - c^2 = \gamma,\]
et, en comparant cette équation avec l'équation donnée, on voit qu'on peut écrire
\[u^2 + \alpha = \lambda, \quad uv + \beta = 2\lambda(u + b), \quad v^2 + \gamma = 4\lambda(v + c).\]
De plus, puisque \(p^2 - 2bp + d = 0\), on aura
\[x = \frac{(p - b + u)(q - c - v)}{2(b^2 - d - u^2)} = -\frac{(p - b + u)(q - c - v)}{2\lambda}.\]

\NFolio{S4}{189}En éliminant \(u\), \(v\) entre les trois équations qui les lient avec \(b\), \(c\), \(\alpha\), \(\beta\), \(\gamma\), on trouvera l'équation bien remarquable
\[e^{\lambda(2\delta_c-\delta_d)}.I = 0,\]
où \(I\) est le discriminant de la forme associée donnée plus haut, c'est-à-dire
\[I = \begin{vmatrix} 1 & b & c \\ b & d & e \\ c & e & f \end{vmatrix} = df + 2bce - dc^2 - e^2 - fb^2,\]
de sorte que la quantité exponentielle symbolique représente une fonction cubique et donne lieu à une équation cubique en \(\lambda\).

A chaque valeur de \(\lambda\) correspondent les deux valeurs \(\pm\sqrt{(\lambda-\alpha)}\) de \(u\) et à chaque valeur de \(u\) (autre que \(u=0\)) correspondra la seule valeur \(2\lambda+\frac{(2\lambda+c)b-e}{u}\) de \(v\).

Quand \(u=0\), \(\lambda=\alpha=d-b^2\), et l'équation
\[v^2 - 4\lambda v + \gamma - 4\lambda c = 0\]
a ses deux racines finies. Donc, quand \(u=0\), il faut que \(\frac{(2\lambda+c)b-e}{u}\) prenne la forme \(\frac{0}{0}\), et à cette valeur de \(u\) (qu'on peut envisager comme deux valeurs de \(u\) réunies en une) correspondront pour \(v\) les deux valeurs données par l'équation quadratique ci-dessus.

Ainsi l'on voit qu'en général \(x\) a trois paires de valeurs déterminées et qu'aucune de ces valeurs ne cesse d'être \emph{actuelle} et \emph{déterminée} que pour le seul cas où l'une des trois valeurs de \(\lambda\) est égale à zéro, c'est-à-dire où \(I\), l'invariant de la \emph{pleine}\Fn{Nous avons déjà défini la \emph{forme associée} au \emph{corps} \(p\), \(q\), \(r\), \ldots. Par la \emph{pleine} forme, on peut sous-entendre ce que devient la forme associée quand on adjoint au corps une matrice unitaire.} forme associée à \((p, q)\), s'évanouit.

Cela revient à dire que \(I\) est le critérium de la normalité de l'équation donnée.

Si l'on regarde \(p\) et \(q\) comme des quaternions, on aura
\[b = Vp, \quad c = Vq\Sic{205}, \quad d = Tp^2, \quad e = SpSq - S(VpVq), \quad f = Tq^2.\]

Il est bien digne de remarque que \(4I\) est identique avec \((pq-qp)^2\).

On peut démontrer que, si \(p\) et \(q\) sont des matrices d'un ordre quelconque, les racines de l'équation \(x^2-2px+q=0\) seront toujours (comme ici) associées en paires; car, si l'on écrit \(x+x_1=2p\), on aura
\[x_1^2 - 2x_1p + q = 0,\]
et conséquemment, si \(p^\omega-\omega bp^{\omega-1}+\ldots=0\) est l'équation identique connue en \(p\) et \(x^\omega-\omega Bx^{\omega-1}+\ldots=0\) l'équation identique à trouver en \(x\), à chaque valeur \NFolio{S4}{190}de \(B - b\) correspondra une valeur égale de \(b - B\), c'est-à-dire que l'équation pour trouver \(B\) sera de la forme \(F(B - b)^2 = 0\).

En se servant de l'équation conjuguée (c'est-à-dire en \(x_1\)) dont la somme des racines sera évidemment la même que pour l'équation en \(x\), on obtient immédiatement, dans le cas où \(p\) et \(q\) sont du second ordre, par le moyen de la formule
\[x = -\frac{(p + b - u)(q - c - v)}{2\lambda}\Sic{206}\]
et de l'équation en \(\lambda\), la valeur de \(\Sigma x\)\Fn{On aura \[\Sigma x = -\Sigma\frac{(p - b + u)(q - c - v)}{2\lambda},\] \[\Sigma(2p - x) = -\Sigma\frac{(q - c - v)(p - b + u)}{2\lambda}.\] \NPar On retranche une équation de l'autre, on substitue pour \(\Sigma\frac{1}{\lambda}\) sa valeur tirée de l'équation cubique en \(\lambda\), et on écrit \(pq - qp = 2I^{\frac{1}{2}}\).}.

Cette valeur sera \(6[p + (2\delta_c - \delta_d)I^{\frac{1}{2}}]\), de sorte que la valeur moyenne d'une racine de l'équation \(x^2 - 2px + q = 0\) est \(p\) (la valeur moyenne pour le cas où \(p\) et \(q\) sont \emph{scalars}), augmentée de \((2\delta_c - \delta_d)I^{\frac{1}{2}}\), où \(I^{\frac{1}{2}}\) doit avoir le signe qui le rend égal à \(\frac{1}{2}(pq - qp)\). De même on trouve
\[\Sigma x^2 = 2p\Sigma x - 6q,\]
et ainsi la valeur moyenne de \(x^2\) sera
\[2p^2 - q + (4\delta_c - 2\delta_d)I^{\frac{1}{2}}p,\]
et l'on peut trouver successivement, par la même méthode, la valeur moyenne d'une puissance quelconque de \(x\). Les détails du calcul précédent, et encore d'autres propriétés de l'équation en \(x\), seront donnés prochainement dans le \emph{Quarterly mathematical Journal} ou quelque autre recueil mathématique. Ici on n'a voulu que produire les résultats principaux obtenus par notre méthode.

\ShortRule
L'équation de Hamilton en quaternions ou en matrices binaires est celle que nous avons traitée dans une Note précédente. C'est l'équation
\[x^2 + 2qx + r = 0.\]

Nous avons trouvé que la solution de cette équation dépend d'une équation cubique ordinaire en \(\lambda\), à chaque valeur de laquelle correspondent deux valeurs de \(x\), et qu'elle est normale ou régulière quand le dernier terme de cette équation diffère de zéro. L'équation est dite \emph{régulière} ou \emph{normale} quand sa solution dépend du nombre maximum de racines déterminées, c'est-à-dire de trois paires de racines déterminées; chaque paire est alors connue comme fonction de \(\lambda\), \(q\), \(r\) et des paramètres \(b\), \(c\), \(d\), \(e\), \(f\) qui dépendent de \(q\) \NFolio{S4}{191}et \(r\) et sont définis au moyen du déterminant de \(u + vq + wr\)\Fn{Par un oubli très regrettable nous avons pris, dans une Note précédente, pour le coefficient de \(2xy\) dans la forme associée à \[(up + vq + wr + \ldots),\] \(S(VpVq)\) au lieu de sa vraie valeur, \[SpSq - S(VpVq),\] et de même pour les autres coefficients des termes mixtes, de sorte que le calcul du déterminant du \emph{nivellateur} \(\Sigma p(\quad)p'\) dans la Note sur l'achèvement de la solution de l'équation linéaire en quaternions est erroné et a besoin d'être fait de nouveau.} qu'on a supposé être mis sous la forme
\[u^2 + 2buv + 2cuw + dv^2 + 2evw + fw^2,\]
d'où
\[b = Sq, \quad c = Sr, \quad d = Tq^2, \quad f = Tr^2e\Sic{207} = SqSr - S(Vq . Vr)\FnAgain .\]
Dans ce cas, on peut dire que la solution elle-même est régulière.

En nommant \(I\) l'invariant de la forme ternaire, écrite plus haut, c'est-à-dire en posant
\[I = df + 2bce - b^2f - c^2d - e^2,\]
nous avons trouvé que l'équation en \(\lambda\) peut être mise sous la forme
\[e^{\lambda\Omega}I = 0,\]
où
\[\Omega = 2\delta_c - \delta_d,\]
c'est-à-dire qu'on aura
\[4\lambda^3 + (4c - 4d)\lambda^2 + (4be - 4cd + c^2 - f)\lambda + I = 0.\]

Ainsi, afin que la solution soit régulière, il faut et il suffit que \(I\) diffère de zéro\Fn{Conséquemment, quand l'équation est régulière, ni \(q\) ni \(v\Sic{208}\) ne peut devenir zéro; car, dans l'un et l'autre de ces deux cas, \(I = 0\); aussi, pour la même raison, \(r\) ne peut pas être une fonction de \(q\).}.

De là il suit que, dans le cas d'une équation régulière, deux \(x\) ne peuvent être égaux, à moins qu'ils n'appartiennent à la même paire ou bien que deux \(\lambda\) ne deviennent égaux; car \(x\) peut être exprimé comme une fonction linéaire de \(qr\), \(q\), \(r\), \(1\), dans laquelle le coefficient de \(qr\) est \(-\frac{1}{2\lambda}\).

Donc, si deux des \(x\) sont égaux sans que deux \(\lambda\) le soient, une équation linéaire subsistera entre \(pq\), \(p\), \(q\)\Sic{209}, \(1\), mais dans ce cas nous avons trouvé ailleurs que \(I = 0\), et la solution cesse d'être régulière.

Nous allons pour le moment nous borner au cas où l'équation est régulière, et conséquemment nous n'aurons qu'à considérer les cas où il y a égalité ou entre deux racines de \(\lambda\) ou bien entre deux valeurs de \(x\) qui correspondent à la même valeur de \(\lambda\).

Si l'on suppose que deux valeurs de \(\lambda\) soient égales, il en résultera que deux des paires de valeurs de \(x\) deviendront identiques, de sorte qu'une seule condition suffira à réduire le nombre des racines distinctes de 6 à 4, c'est-à-dire \NFolio{S4}{192}que les valeurs de \(x\), qui, en général, sont de la forme \(m\), \(m'\); \(n\), \(n'\); \(p\), \(p'\), deviendront de la forme \(m\), \(m'\); \(n\), \(n'\); \(n\), \(n'\).

Au lieu de calculer directement le discriminant de l'équation en \(\lambda\), qui donnera un résultat très compliqué, nous allons montrer qu'on peut substituer le discriminant de la forme très simple biquadratique
\[\left(1, b, \frac{c + 2d}{3}, e, f\right)(r, s)^4.\]

Mais préalablement il sera utile d'opérer une transformation linéaire sur l'équation en \(\lambda\).

Écrivons \(\lambda = \mu + d\); l'équation en \(\mu\) sera
\[4\mu^3 + 4(c + 2d)\mu^2 + [(c + 2d)^2 + 4be - f]\mu + 2b(c + 2d)e - b^2f - e^2 = 0.\]

On voit donc que le discriminant qu'on veut calculer est une fonction complète de \(b\), \(c + 2d\), \(e\), \(f\).

Nous avons trouvé \(u^2 = \lambda - d + b^2\), c'est-à-dire \(\mu + b^2\). On aura donc
\[\begin{aligned} &4u^6 + 4(c + 2d - 3b^2)u^4 \\ &\quad + [12b^4 - 8(c + 2d)b^2 + (c + 2d)^2 + (4be - f)]u^2 \\ &\quad - [2b^3 - b(c + 2d) + e]^2\Sic{210}\FnM{fr455}. \end{aligned}\]\FnT{fr455}{\(u\) sera la partie scalar de \(x\) si l'équation est donnée sous la forme quaternionique, ou bien la moitié de la somme du premier et du quatrième élément de \(x\) si l'équation est donnée entre des matrices. Hamilton a trouvé l'équation équivalente à celle donnée pour \(u\) dans le texte; mais, dans sa formule, les coefficients sont exprimés sous une forme compliquée et assez difficile à débrouiller.}

Dans l'équation donnée, substituons \(x + \epsilon\), où \(\epsilon\) est un infinitésimal (\emph{scalar} si l'on parle de quaternions ou représentant la matrice \(\begin{matrix} \epsilon & 0 \\ 0 & \epsilon \end{matrix}\) si l'on parle de matrices); alors \(p\) sera augmenté par \(\epsilon\) et \(q\) par \(2\epsilon p\), et ainsi \((\lambda + \mu p + \nu q)\) deviendra \((\lambda + \epsilon\mu) + (\mu + 2\epsilon\nu)p + \nu q\), de sorte qu'en désignant le discriminant cherché par \(D\), l'accroissement de \(D\) est nul quand \(\lambda\) et \(\mu\) deviennent \(\lambda + \epsilon\mu\), \(\mu + \epsilon\nu\Sic{211}\) simultanément, c'est-à-dire quand la forme ternaire en \(u\), \(v\), \(w\) devient
\[\begin{aligned} &u^2 + 2(b + \epsilon)uv + 2(c + 2\epsilon b)uw + (d + 2\epsilon b)v^2 \\ &\quad + (2e + 2\epsilon c + 4\epsilon d)vw + (f + 4\epsilon e)w^2. \end{aligned}\]
Donc
\[[a\delta_b + 2b\delta_c + 2c\Sic{212}\delta_d + (c + 2d)\delta_e + 4e\delta_f]D = 0.\]

Écrivons \(c + 2d = 3m\). On sait que \(D\) est une fonction complète de \(b\), \(m\), \(e\), \(f\), de sorte que, par rapport à \(D\) (comme opérande), \(\delta_c + \delta_d = \delta_m\); ainsi, en écrivant \(1 = a\), on aura
\[(a\delta_b + 2b\delta_m + 3m\delta_e + 4e\delta_f)D = 0.\]

\(D\) sera donc ou un invariant ou un sous-invariant de la forme biquadratique \((a,\penalty300  b,\penalty300  m,\penalty300  e,\penalty300  f)\).

\NFolio{S4}{193}Mais, en faisant attention à l'équation en \(\mu\), on voit que \(D\) sera de l'ordre 6 dans les coefficients et du poids 12; il est donc un invariant et une fonction linéaire de \(s^3\) et \(t^2\) (où \(s\) et \(t\) sont les deux invariants irréductibles) de la forme biquadratique.

En nommant \(\Delta\) le discriminant de cette forme, on a
\[\Delta = s^3 - 27t^2,\]
dont une partie sera
\[f^3 - 27b^4f^2;\]
mais on voit, par l'examen de l'équation en \(\mu\), qu'une partie de \(D\) sera
\[16b^4f^2 - \frac{16f^3}{27}\]
et, conséquemment,
\[D = -\frac{16}{27}\Delta.\]

Il s'ensuit que la condition nécessaire et suffisante pour l'égalité de deux des racines de l'équation donnée avec deux autres est tout simplement \(\Delta = 0\), comme nous l'avons déjà énoncé.

Cherchons la condition pour laquelle les trois paires coïncideront toutes dans une seule paire; alors les trois racines de \(\mu\) deviennent toutes égales, et l'on a non seulement
\[\Delta = 0,\]
mais encore
\[(12m^2) - (9m^2 + 4be - f) = 0,\]
c'est-à-dire
\[f - 4be + 3m^2 = 0 \quad \text{ ou } \quad s = 0.\]
Donc les conditions nécessaires et suffisantes, pour qu'il n'y ait que deux racines distinctes chacune, prises trois fois dans la solution de l'équation donnée, seront
\[s = 0, \quad t = 0.\]
On peut aussi demander quelle est la condition ou plutôt quelles sont les équations de condition pour que deux racines de la même paire soient égales.

Dans ce cas, nous avons trouvé que \(u = 0\); cela exige que le dernier terme dans l'équation à \(u^2\) devienne zéro. On aura donc, en vertu de l'équation en \(u^2\),
\[ae - 3bm + 2b^3 = 0,\]
c'est-à-dire que le sous-invariant gauche ou bien le premier coefficient du Hessien à la forme biquadratique s'évanouit. Mais cela ne suffit pas pour que les deux \(x\) d'une paire deviennent parfaitement identiques. Il faut aussi que les deux valeurs de \(v\), qui correspondent à la valeur zéro de \(u\), ou que les deux racines de l'équation
\[v^2 - 4\lambda(v + c) + \gamma = 0,\]
où
\[\lambda = \alpha = d - b^2,\]
deviennent égales, c'est-à-dire que
\[\gamma + c^2 - (2\alpha + c^2)\Sic{213} = 0,\] \NFolio{S4}{194}ou bien, puisque \(\gamma = f - c^2\), que
\[f - (3m - 2b^2)^2 = 0;\]
à cette équation il faut joindre l'équation déjà trouvée
\[ae - 3bm + 2b^3 = 0;\]
le système de ces deux équations exprime la condition de la coïncidence des deux \(x\) d'une paire. Quoique \(f - (3m - 2b^2)^2 = 0\) ne soit pas en elle-même un sous-invariant, les deux équations ci-dessus constituent (comme elles doivent le faire) un \emph{plexus} sous-invariantif; car on trouvera
\[(a\delta_b + 2b\delta_m + 3m\delta_e + 4e\delta_f)[af - (3am - 2b^2)^2] = 4(ae - 3bm + 2b^3) = 0.\]
En effet, puisque \(f - (3m - 2b^2)^2\) ne diffère de \(f - 9m^2 + 2abe + 6b^2m\) (le second coefficient du Hessien) que par \(-2b(ae - 3bm + 2b^3)\), on peut substituer, pour le plexus écrit plus haut, le plexus \(H_1 = 0\), \(H_2 = 0\), où \(H_1\), \(H_2\) sont le premier et le second coefficient du Hessien de la forme quadratique\Sic{214}.

Or il est facile de démontrer que, quand dans la forme \((a,\penalty300  b,\penalty300  m,\penalty300  e,\penalty300  f)(x,\penalty300  y)\) \(a\) n'est pas zéro, mais que les deux premiers coefficients du covariant irréductible gauche le sont, le covariant s'évanouit complètement\Fn{Quand les deux premiers coefficients du covariant irréductible gauche d'une biquadratique binaire s'évanouissent, le discriminant s'évanouit nécessairement: nous avons trouvé que ce discriminant pris négativement égale 16 fois le produit des coefficients extrêmes, moins le produit du second et l'avant-dernier coefficient du covariant gauche.}, et la forme biquadratique a deux paires de racines égales.

On sait aussi que, quand les deux invariants irréductibles s'évanouissent, il y a trois racines égales, et, quand en même temps les deux invariants et le covariant gauche s'évanouissent, toutes les racines de la biquadratique sont égales.

Ainsi on voit que les seuls cas d'égalité possibles entre les racines de l'équation quadratique donnée, quand sa solution est régulière, correspondent aux quatre cas d'égalité entre les racines de la biquadratique ordinaire qui s'y est associée.

En prenant les quatre cas: \(1^{\text{o}}\) ou la quadratique\Sic{215} a deux racines égales; \(2^{\text{o}}\) ou elle a deux paires de racines égales; \(3^{\text{o}}\) trois racines égales; \(4^{\text{o}}\) toutes ses racines égales; alors la quadratique donnée aura, dans le premier cas, deux paires de racines égales; dans le deuxième, quatre racines égales; dans le troisième, trois paires de racines égales, et dans le dernier cas toutes ses racines seront égales.

Quant au rapport de la biquadratique binaire à la forme ternaire quadratique, on passe de la seconde à la première, en se servant de la substitution dont s'est servi notre très honoré collègue, M. Darboux, dans sa belle Note sur la résolution de l'équation biquadratique (\emph{Journal de Liouville}, t. \textsc{xviii}. p. 220). On n'a qu'à faire \(x = u^2\), \(y = 2uv\), \(z = v^2\), et la forme ternaire passe dans la forme binaire biquadratique. On voit ainsi que les genres de solutions régulières de l'équation en quaternions donnée dépendent exclusivement \NFolio{S4}{195}de la relation entre la conique qui s'y est associée avec la conique absolue \(y^2 - 4xz\). Dans le cas le plus général, les deux courbes se coupent en quatre points; dans les quatre autres cas, il y aura l'une ou l'autre des quatre espèces de contact entre les deux coniques.

Mais, de plus, on voit évidemment que cette idée des deux coniques peut être étendue à l'équation de Hamilton, même pour le cas où la solution devient irrégulière.

Dans ce cas, la forme ternaire, associée à l'équation \(x^2 + q\Sic{216}x + r\), perdra sa forme de conique et deviendra un système de deux lignes droites qui se croisent ou de deux lignes coïncidentes. Dans la première supposition, il y aura le cas où les deux droites toutes les deux coupent et les cas où l'une ou toutes les deux touchent la conique fixe; il y aura aussi les cas où la conique fixe passe par le point d'intersection des deux droites en les coupant toutes les deux ou en touchant une. Dans la seconde supposition, il y aura les deux cas où les droites coïncidentes coupent ou touchent la conique fixe.

Ainsi donc il nous paraît qu'on peut affirmer avec pleine confiance que, dans l'équation de Hamilton\Fn{Quant à l'équation plus générale \(px^2 + qx + r = 0\), dans le cas où le discriminant ou le tenseur de \(p\) devient zéro et que, par conséquent, la forme ne rentre pas dans celle de Hamilton (puisqu'on ne peut plus diviser l'équation par \(p\)), il peut se présenter encore un grand nombre de cas singuliers que nous n'avons pas encore étudiés à fond.}, il y a exactement douze cas, ou au moins douze cas principaux, à considérer\Fn{Cela donne lieu à une réflexion curieuse. Si l'on considère tous les genres de rapports qui peuvent avoir lieu entre une vraie conique et une conique variable et capable de dégénérer en n'excluant pas les deux cas où la conique variable coïncide avec l'autre ou s'évanouit tout à fait, le nombre de ces genres sera 14, qui est le nombre de doubles décompositions du nombre 4, savoir: \[\begin{gathered} 4: \quad 3, 1: \quad 2, 2: \quad 2, 1, 1: \quad 1, 1, 1, 1: \quad 3 : 1 \quad 2, 1 : 1 \quad 1, 1, 1 : 1 \quad 2 : 2 \quad 1, 1 : 2 \quad 1, 1 : 1, 1 \\ 2 : 1 : 1 \quad 1, 1 : 1 : 1 \quad 1 : 1 : 1 : 1. \end{gathered}\] \NPar De même on trouvera facilement que, pour le cas de formes binaires, le nombre de genres semblables sera 6, car, ayant sur une ligne droite deux points fixes et deux points variables, ces derniers peuvent être distincts entre eux-mêmes en coïncidant avec un ou tous les deux ou avec ni l'un ni l'autre des deux premiers, ou bien ils peuvent être réunis dans un seul point qui peut coïncider ou ne pas coïncider avec un des points fixes, et finalement ils peuvent disparaître; or le nombre de décompositions doubles du nombre 3, c'est-à-dire \[3: \quad 2, 1: \quad 1, 1, 1: \quad 2 : 1 \quad 1, 1 : 1 \quad 1 : 1 : 1,\] est aussi 6. \NPar Mais nous avons démontré autrefois, dans le \emph{Philosophical Magazine}, que pour le cas de deux formes quadratiques de \(n\) variables dont chacune reste générale, c'est-à-dire n'a pas le discriminant zéro, le nombre des genres de rapport est exactement le nombre de doubles décompositions du nombre \(n\). C'est une question qui mérite d'être examinée, si cette identité entre le nombre de genres pour \(n\) variables dans le second cas avec celui pour le nombre \(n - 1\) dans le premier, reste vraie pour toute valeur de \(n\). Une considération qui s'y oppose, c'est que, dans le premier cas, quand (\(n - 1 = 1\)) le nombre de genres, au lieu d'être 3 (le nombre de décompositions doubles de 2), n'est que 2, mais il peut arriver que pour ce cas (le cas d'une seule variable), la forme générale étant la même que la forme de coïncidence parfaite, ce genre doit compter pour deux, et ainsi la loi se maintiendra.}. Nous devons cette méthode si simple \NFolio{S4}{196}de dénombrement à la connaissance que nous avons acquise du Mémoire ci-dessus cité de M. Darboux\Fn{On doit remarquer que le discriminant de l'équation en \(\lambda\) ou \(\mu\) ou \(u^2\) est le même que celui de la biquadratique associée à l'équation donnée; en effet, l'équation en \(\mu\) a pour racines \(\frac{(\alpha + \beta)(\gamma + \delta)}{4}\), \(\frac{(\alpha + \gamma)(\beta + \delta)}{4}\), \(\frac{(\alpha + \delta)(\beta + \gamma)}{4}\), où \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) sont les racines de cette biquadratique; ainsi on peut dire que les six racines cherchées sont associées respectivement aux six côtés du quadrangle complet formé par les quatre points d'intersection de la conique appartenant aux coefficients de l'équation donnée avec la conique absolue \(y^2 - 4xz\). \NPar On comprend que la forme appartenant à \(p\), \(q\), \(r\) veut dire le déterminant de la matrice \(xp + yq + zr\) qui est une courbe dont l'ordre sera toujours celui des matrices \(p\), \(q\), \(r\).}.

Mais ce qui plus est, on peut beaucoup simplifier, comme on va voir, la solution de l'équation quadratique \(fx = px^2 + qx + r = 0\).

En regardant pour le moment \(x\) comme une quantité ordinaire, soient \(Fx\) le déterminant de la matrice \(x^2p + xq + r\) et \(\phi x\) un quelconque des six facteurs quadratiques de \(Fx\); alors \(\phi x = 0\) sera l'équation identique d'une des racines de \(fx = 0\), et ces deux équations, en éliminant \(x^2\), donneront la valeur précise de cette racine\Fn{Ainsi on possède une méthode immédiate, et qui s'applique à tous les cas qui peuvent se présenter pour résoudre l'équation de Hamilton. L'analyse précédente suffit pour en donner une démonstration qui a été passée dans le texte.}. De même nous ferons voir qu'en général, quel que soit le degré (\(n\)) de \(fx\) (fonction rationnelle entière et unilatérale de \(x\)), lequel, comme aussi chaque coefficient, est une matrice d'un ordre donné (\(\omega\)) quelconque, en prenant le déterminant \(Fx\) de \(fx\) (où pour le moment on regarde \(x\) comme une quantité ordinaire), chaque facteur du degré \(\omega\) de \(Fx\) sera la fonction identiquement zéro d'une des racines (prise négativement) de l'équation \(fx = 0\), et réciproquement.

Ce beau théorème\Fn{On peut donner à cet énoncé une autre forme, à savoir: \emph{Toute racine latente de chaque racine de \(fx\)} (fonction rationnelle entière et unilatérale par rapport à \(x\)) \emph{est une racine} (prise négativement) \emph{du déterminant de \(fx\)} (où \(x\) est traité comme une quantité ordinaire) \emph{et réciproquement chaque racine ainsi prise de ce déterminant est une racine latente d'une des racines de \(fx\).}}, \emph{pulcherrima regula}, repose sur les considérations suivantes:

Soit \(\phi\lambda\) le déterminant de \(\lambda + x\); alors on peut démontrer facilement que \(\phi x = 0\) sera l'équation identique de \(x\).

Or soit \(fx = 0\), alors \(f(-\lambda) = f(-\lambda) - f(x)\) et conséquemment contiendra le facteur \(x + \lambda\). Donc le déterminant de \(f(-\lambda)\) contiendra le déterminant de \((\lambda + x)\), c'est-à-dire contiendra \(\phi\lambda\), où \(\phi x = 0\) est l'équation identique.

Ainsi \(\phi x\) (la fonction de \(x\) qui est identiquement zéro) ne peut qu'être un facteur du déterminant de \(f(-x)\) pris comme si \(x\) était une quantité ordinaire. De plus, puisqu'en général ce déterminant sera une fonction irréductible de \(x\), de sorte qu'on ne peut plus distinguer une racine d'avec une autre, tout facteur qu'il contient dont le degré est égal à l'ordre de \(x\) sera la fonction identiquement nulle d'une des racines de l'équation \(fx = 0\).

\NFolio{S4}{197}Il paraît donc (s'il n'y a aucune erreur dans ce dernier raisonnement) que le nombre des racines de \(fx\) sera le nombre exact de combinaisons de \(n\omega\) choses prises \(\omega\) à \(\omega\) ensemble, où \(n\) est le degré de \(fx\) en \(x\) et \(\omega\) l'ordre des matrices qui paraissent là-dedans; conséquemment le nombre des racines sera
\[\frac{\pi n\omega}{\pi(n - 1)\omega . \pi\omega}\FnM{fr456};\]\FnT{fr456}{Dans le cas le plus général d'une équation en \(x\) du degré \(n\) et de l'ordre \(\omega\) par rapport aux matrices, on peut supposer un nombre indéfini de termes dans l'équation. Chacun de ces termes sera composé d'un nombre pas plus grand que \(n\) des \(x\) dont chacun sera suivi et précédé par une matrice multiplicatrice. En appliquant la méthode algébrique directe pour résoudre cette équation, on sera amené à un système de \(\omega^2\) équations du degré \(n\) chacune. Ainsi le nombre des racines sera en général \(n^{\omega^2}\).}
ainsi, par exemple, le nombre des racines dans le cas d'une équation du degré \(n\) en quaternions sera \(2n^2 - n\)\Fn{Cela démontre que le nombre 21 que nous avions trouvé pour le cas de \(n = 3\) dans le \emph{Philosophical Magazine} (mai 1884) et la formule générale que nous avons basée là-dessus sont erronés; la raison en est évidemment que l'ordre \emph{apparent} du système d'équations qui nous a fourni ce résultat surpasse l'ordre \emph{actuel} de 6 unités. \NPar Nous n'avions pas discuté en détail ces équations, et ainsi cet abaissement du degré nous a échappé. C'est un point curieux qui reste à discuter.}.

Pour trouver ces racines, on n'a qu'à combiner les deux équations \(fx = 0\) qui ne change pas, avec \(\phi x = 0\), qui varie avec chaque combinaison des racines de \(Fx\) [c'est-à-dire le déterminant de \(f(-x)\)], et, en éliminant les puissances supérieures de \(x\), on trouvera une équation linéaire qui sert à donner \(x\) sous la forme d'une fraction: par des procédés qui ne présentent nulle difficulté, cette fraction peut être ramenée (au moins pour le cas des matrices binaires) à la forme d'une autre fraction dont le dénominateur sera une fonction exclusivement des coefficients de la \emph{forme} associée à l'ensemble des coefficients de l'équation donnée dont nous nous proposons d'essayer de trouver la valeur générale. Ce dénominateur sera toujours (comme dans le cas que nous avons traité en détail dans ce qui précède) le \emph{criterium} de la \emph{régularité} de l'équation donnée. Quand ce \emph{criterium} s'évanouit (et pas autrement), quelques-unes des racines vont à l'infini, c'est-à-dire cessent d'être actuelles et deviennent purement conceptuelles.

En général, pour résoudre l'équation unilatérale du degré \(n\) et l'ordre \(\omega\), on n'aura besoin que de résoudre une équation ordinaire du degré \(n\omega\). Si une racine de l'équation donnée est connue, on n'aura qu'à résoudre deux équations ordinaires des degrés \(\omega\) et \((n - 1)\omega\) respectivement. Dans le cas d'une équation quadratique, quand une racine est donnée, on peut trouver immédiatement l'équation identique d'une seule autre qui y est associée, et conséquemment en déterminer la valeur sans résoudre une équation d'un degré supérieur au premier. Quand deux racines de l'équation résolvante (celle du degré \(n\omega\)) sont égales, on a \(\frac{\pi(n\omega - 2)}{\pi(\omega - 1) . \pi[(n - 1)\omega - 1]}\) paires de racines égales dans l'équation du degré \(n\) qui est à résoudre.

\NFolio{S4}{198}Prenons comme exemple de l'application de la méthode l'équation en quaternions
\[q_3x^3 + q_2x^2 + q_1x + q_0 = 0.\]

La fonction résolvante sera
\[\begin{aligned} &(3 . 3)x^6 + (3 . 2)x^5 + (3 . 1 + 2 . 2)x^4\Sic{217} (3 . 0 + 2 . 1)x^3 \\ &\quad + (2 . 0 + 1 . 1)x^2\Sic{218} (1 . 0)x + (0 . 0) = 0, \end{aligned}\]
où en général \(i . i\) et \(i . j\) signifient
\[Tq_i^2, \quad 2[Sq_iq_j\Sic{219} - S(Vq_iVq_j)]\]
respectivement.

Les quinze facteurs quadratiques de cette fonction égalés à zéro donneront chacun une équation quadratique à laquelle doit satisfaire une des quinze racines de l'équation donnée, et, en combinant séparément chacune de ces équations avec la cubique donnée, on peut éliminer \(x^3\) et \(x^2\) et obtenir ainsi quinze équations linéaires pour déterminer les quinze racines voulues.

\UnitStart{29}{PAPER 29}{29. Sur la résolution générale de l'équation linéaire en matrices d'un ordre quelconque}
\NFolio{S4}{199}\PaperTitle{Sur la résolution générale de l'équation linéaire en matrices d'un ordre quelconque}
\SourceLine{\emph{Comptes Rendus}, \textsc{xcix}. (1884), pp. 409--412, 432--436.}
\textsc{Ce} qui intéresse le plus dans les résultats nouvellement acquis que j'ai l'honneur de présenter à l'Académie, c'est l'union ou bien l'anastomose dont ils offrent un exemple frappant et tout à fait inattendu entre les deux grandes théories de l'\emph{Algèbre moderne} et de l'\emph{Algèbre nouvelle}, dont l'une s'occupe des transformations linéaires, et l'autre de la quantité généralisée, de sorte qu'au même titre que Newton définit l'Algèbre ordinaire comme étant l'Arithmétique universelle, on pourrait très bien caractériser cette Algèbre-ci comme étant l'Algèbre universelle, ou au moins une de ses branches les plus importantes.

En général, un invariant de deux formes signifie une fonction de deux systèmes de coefficients qui reste invariable, à un facteur près, quand les deux systèmes des variables sont ou identiques ou assujettis à des substitutions semblables; mais rien n'empêche qu'on n'applique ce même mot au cas où les substitutions sont réciproques: ainsi, sans parler du cas de deux formes mixtes, on aura des invariants de deux formes données à mouvement semblable et des invariants à mouvement contraire; on peut très bien nommer ces derniers (comme titre distinctif) \emph{contrariants}. C'est à une classe spéciale de contrariants que nous aurons affaire dans la solution de l'équation générale linéaire en matrices d'un ordre quelconque.

En supposant que chaque \(p\) et \(p'\) soit une matrice de l'ordre \(\omega\), l'opérateur qui contient \(i\) couples
\[p_1(\quad)p'_1 + p_2(\quad)p'_2 + \ldots + p_i(\quad)p'_i\]
peut être nommé provisoirement un \emph{nivellateur} de l'ordre \(\omega\) et de l'étendue \(i\), et on peut le caractériser par le symbole \(\Omega_{\omega, i}\). Servons-nous toujours du symbole \(0\) pour signifier une matrice dont tous les éléments sont des zéros, et désignons par \(1\) (ou bien par \(\upsilon\) indifféremment) une matrice dont tous les \NFolio{S4}{200}éléments sont zéro, à l'exception des éléments de la diagonale qui seront des unités: ce sont les matrices nommées \emph{matrice nulle} et \emph{matrice unitaire} respectivement.

J'ai déjà expliqué comment un nivellateur général, de l'ordre \(\omega\), donne naissance à une matrice de l'ordre \(\omega^2\): je nomme le déterminant de cette matrice le \emph{déterminant du nivellateur}\Fn{Quelquefois ce déterminant sera nommé un \emph{nivellant.}}. Ces déterminants possèdent des propriétés tout à fait analogues à celles des déterminants des matrices simples; ainsi, par exemple, je démontre la propriété dont je me suis servi avec grand avantage dans les recherches actuelles, que le déterminant du produit de deux \emph{nivellateurs} est égal au produit de leurs déterminants séparés, et que le déterminant d'une fonction rationnelle d'un nivellateur, disons \(F\Omega\), est égal au résultant (par rapport à \(\Omega\) regardé comme une quantité ordinaire) de \(F\Omega\) et \(I\Omega\), où \(I\Omega = 0\) représente l'équation identique du degré \(\omega^2\) à laquelle \(\Omega\) est assujetti.

En général, à un système ou \emph{corps} de matrices \(p_1\), \(p_2\), \(\ldots\), \(p_i\) de l'ordre \(\omega\) correspond un quantic de l'ordre \(\omega\), c'est-a\Sic{220}-dire le déterminant de
\[x_1p_1 + x_2p_2 + \ldots + x_ip_i.\]

Je nomme les coefficients de ce quantic les \emph{paramètres du corps.} Ces paramètres doivent être regardés comme des quantités connues. Ainsi, par exemple, si au \emph{corps \(p\), \(q\)} (deux matrices binaires) on adjoint la matrice unitaire \(\upsilon\), et qu'on forme le déterminant de la matrice \(x + yp + zq\), on obtiendra un quantic
\[x^2 + Bxy + Cxz + Dy^2 + Eyz + Fz^2,\]
où, si l'on regarde \(p\), \(q\) comme des \emph{quaternions}, on aura, dans le langage du grand Hamilton,
\[B = Sp, \quad C = Sq, \quad D = T^2p, \quad F = T^2q, \quad E = S(Vp . Vq).\]

Il résulte de cette définition qu'à chaque nivellateur \(\Omega_{\omega, i}\) appartiennent deux quantics de l'ordre \(\omega\) et avec \(i\) variables, dont l'un appartient au corps \(p_1\), \(p_2\), \(\ldots\), \(p_i\) et l'autre au corps \(p'_1\), \(p'_2\), \(\ldots\), \(p'_i\).

Si l'on connaît l'équation identique \(I\Omega = 0\) à laquelle le nivellateur \(\Omega\) obéit, on peut immédiatement, comme je l'ai déjà montré, résoudre l'équation \(\Omega x = T\).

Mais il est très facile de voir que \(I\Omega\) n'est autre chose que le déterminant du nivellateur \(\Omega - \lambda\upsilon(\quad)\upsilon\), quand dans ce résultat on substitue \(\Omega\) à \(\lambda\). Donc la question de la solution linéaire la plus générale est ramenée à ce seul problème:

\emph{Exprimer le déterminant d'un nivellateur en termes de quantités connues.}

Or la première conclusion et la plus difficile à établir dans cette recherche, mais que j'ai enfin réussi à démontrer, c'est que ce déterminant est toujours \NFolio{S4}{201}une \emph{fonction} entière, mais pas nécessairement rationnelle, des \emph{coefficients des deux quantics} qui sont associés au nivellateur.

Cela étant convenu, on démontre avec une extrême facilité que ce déterminant est un \emph{contrariant} du degré \(\omega\) dans chaque système de coefficients des deux quantics associés.

Cela ne suffit pas ou peut ne pas suffire en soi-même à définir complètement le contrariant cherché; nommons, en général, ce contrariant le \emph{nivellant} des deux quantics.

Supposons que \(N_{x, y, \ldots z, t}\) soit le nivellant pour deux quantics d'un ordre donné \(\omega\), et représentons par \(N_{x, y, \ldots z, 0}\) ce que ce nivellant devient quand on réduit à zéro tous les coefficients qui appartiennent aux termes dans les deux quantics qui contiennent \(t\); alors il est facile de voir que
\[N_{x, y, \ldots, z, 0} = N_{x, y, \ldots z}.\]

Cette propriété seule est suffisante (avec l'aide d'un quelconque des opérateurs différentiels qui servent pour annuler un contrariant) pour préciser le contrariant (nivellant) dans le cas de deux quantics du second ordre, et c'est ainsi que j'ai obtenu la solution de l'équation linéaire pour le cas des matrices binaires donné dans la Note précédente. Or il est bien concevable que cette loi ne peut pas suffire à déterminer les paramètres arbitraires qui entrent dans le contrariant d'ordre \((\omega, \omega)\) appartenant à deux quantics de l'ordre \(\omega\).

Mais il y a encore une autre loi (constituant par elle-même un très beau théorème) qui doit suffire surabondamment à cette fin.

C'est une loi qui établit une liaison entre les nivellants de deux systèmes de quantics contenant chacun le même nombre de variables, mais dont l'un est d'un ordre plus grand par unité que l'ordre de l'autre.

Supposons que \(N\) soit le nivellant de deux quantics de l'ordre \(\omega\),
\[F(x, y, \ldots, z) \text{ et } G(x, y, \ldots, z);\]
soit \(N'\) ce que devient \(N\) quand
\[F(x, y, \ldots, z) = (lx + my + \ldots + nz)F_1(x, y, \ldots, z)\]
et
\[G(x, y, \ldots, z) = (\lambda x + \mu y + \ldots + \nu z)G_1(x, y, \ldots, z);\]
alors je dis que, quand
\[l\lambda + m\mu + \ldots + n\nu = 0,\]
le nivellant de \((F_1, G_1)\) sera contenu comme facteur dans le nivellant modifié \(N'\).

A l'aide de ces principes, je me propose de calculer les nivellants pour les degrés supérieurs au second. On voit par ce qui précède que la solution de l'équation linéaire \(\Sigma pxp' = T\) sera alors connue en termes des \(p\), des \(p'\), de \(T\) et des paramètres des deux corps \(p_1\), \(p_2\), \(\ldots\), \(p_i\), \(p'_1\), \(p'_2\), \(\ldots\), \(p'_i\), augmentés l'un et l'autre d'une matrice unitaire.

\ShortRule
\NFolio{S4}{202}C'est dans les \emph{Lectures}, publiées en 1844, que pour la premiére\Sic{221} fois a paru la belle conception de l'équation identique appliquée aux matrices du troisième ordre, enveloppée dans un langage propre à Hamilton, après lui mise à nu par M. Cayley dans un très important Mémoire sur les matrices dans les \emph{Philosophical Transactions} pour 1857 ou 1858, et étendue par lui aux matrices d'un ordre quelconque, mais sans démonstration; cette démonstration a été donnée plus tard per\Sic{222} feu M. Clifford (\emph{voir} ses œuvres posthumes), par M. Buchheim dans le \emph{Mathematical Messenger} (marchant, comme il l'avoue, sur les traces de M. Tait, d'Édimbourg), par M. Ed. Weyr, par nous-même, et probablement par d'autres; mais les quatre méthodes citées plus haut paraissent être tout à fait distinctes l'une de l'autre.

Par le moyen d'une chaîne de matrices couplées (disons \(N\)), opérant non pas sur une matrice générale, mais sur une matrice \(x\) (disons du degré \(\omega\)) d'une forme spéciale suivie par un autre opérateur \(V\) qui aura l'effet de réduire la matrice du degré \(\omega\) de \(Nx\) (dont les éléments sont des fonctions linéaires des éléments de \(x\)) à une forme identique à celle de \(x\), il est facile de voir qu'à l'opérateur composé \(VN\) on peut faire correspondre une matrice d'un \emph{ordre quelconque} non supérieur à \(\omega^2\), et c'est ainsi virtuellement que Hamilton, à cause d'une transformation qu'il effectue sur l'équation linéaire générale, est tombé dans ses \emph{Lectures} sur la matrice du troisième ordre, et ce n'est que dans les \emph{Éléments} publiés en 1866 (après sa mort) qu'on trouve quelque allusion à l'équation identique pour les matrices du quatrième ordre.

On pourrait nommer l'opérateur composé \(VN\), pour lequel l'équation identique est d'un degré moindre que \(\omega^2\), \emph{nivellateur qualifié}, mais il est essentiel de remarquer que ces opérateurs ne posséderont pas les propriétés analogues à celles des matrices que possèdent ces nivellateurs purs dont il est question dans ma méthode. Comme exemple d'un nivellateur qualifié, on pourrait admettre que le \(x\) (matrice du deuxième ordre), sur lequel opère le \(N\), aura son quatrième élément zéro, et que l'effet du \(V\) sera d'abolir le quatrième élément dans \(Nx\), où\Sic{223} l'on peut supposer (et cette supposition est, dans son essence, à peu près identique à la méthode des vecteurs de Hamilton) que le premier et le quatrième élément de \(x\) sont égaux, mais de signes contraires, et que l'effet de \(V\) est de substituer dans la matrice du second ordre \(N(x)\) la moitié de la différence entre le premier et le quatrième élément au lieu du premier et, au lieu du quatrième, cette même quantité avec le signe algébrique contraire.

Évidemment un tel opérateur donnera naissance à une matrice et sera assujetti à une équation identique du troisième ordre. Avant de conclure, pour convaincre de la justesse de la formule importante
\[\frac{1}{8}[(\dot{P}')^2 P^2 - 4(\dot{P}' . P)^2] - \frac{1}{2}\surd(I . I')\FnM{fr457},\]\FnT{fr457}{Pour rendre intelligible cette formule, il est nécessaire de dire que l'expression \[\frac{1}{8}[(\dot{P}')^2 P^2 - 4(\dot{P}' . P)^2],\] donnée dans la Note du 21 juillet, a besoin d'une correction (dont je pensais avoir fait mention dans le texte): il fait\Sic{224} lui ajouter la \emph{racine carrée} d'un contrariant connue\Sic{225} du quatrième degré (appartenant aux deux \emph{formes associées}), laquelle sera une fonction rationnelle des éléments des matrices du nivellateur. Pour le cas d'un nivellateur à quatre couples de matrices, c'est la racine carrée du produit de \(I\) et \(I'\), les discriminants des deux formes associées prises séparément; en nommant les quatre matrices à gauche \[\begin{matrix} a & b \\ c & d \end{matrix} \quad \begin{matrix} a' & b' \\ c' & d' \end{matrix} \quad \begin{matrix} a'' & b'' \\ c'' & d'' \end{matrix} \quad \begin{matrix} a''' & b''' \\ c''' & d''', \end{matrix}\] la racine carrée de \(I\) sera égale au déterminant \[\begin{vmatrix} a & b & c & d \\ a' & b' & c' & d' \\ a'' & b'' & c'' & d'' \\ a''' & b''' & c''' & d''' \end{vmatrix},\] qu'on peut nommer le développant de ces quatre matrices; de même la racine carrée de \(I'\) sera égale au développant des quatre matrices correspondantes à droite, de sorte que le terme irrationnel dans la formule pour le nivellant à quatre couples de matrices est égal au produit de ces deux développants; dans le cas général, la partie \emph{relativement} irrationnelle de la formule pour un nivellant sera égale à la somme de tous les produits de développants accouplés qu'on peut former en combinant quatre à quatre, ensemble, les couples de matrices qui en dépendent. Dans le cas où le nivellateur contient moins de quatre couples, la racine carrée disparaît entièrement de la formule pour le nivellant. Je nommerai \(\dot{P}' . P\) et \((\dot{P}')^2 P^2\), \(\vartheta_1\) et \(\vartheta_2\) respectivement.} \NFolio{S4}{203}applicable au cas d'un nivellateur du second ordre à quatre couples de matrices, il sera bon d'en donner une démonstration parfaite \emph{a posteriori}, ce qu'une transformation légitime rend très facile à faire. Remarquons que le déterminant du nivellateur du second ordre \(\Sigma
\) est le déterminant de la matrice suivante:
\[%
\]
laquelle contiendra dans le cas supposé 144\Sic{226} termes, puisque chaque \(\Sigma\) comprend 4 produits: mais, sans perdre en généralité, on peut prendre une forme de nivellateur dont le déterminant ne comprendra pas plus de 24 termes; car il est facile de démontrer que, si aux 4 matrices de gauche on substitue 4 fonctions linéaires quelconques, pourvu que sur les 4 de droite on opère une substitution contragrédiente à la substitution précédente, la valeur du déterminant ne subira nul changement. On peut donc supposer que les 4 matrices de gauche sont
\[%
\]
respectivement, et, si la formule est vérifiée dans cette supposition (vu que les \emph{contravariants\Sic{227}} des deux quantics associés ne sont pas affectés par les substitutions contragrédientes opérées sur les deux systèmes de matrices), elle \NFolio{S4}{204}sera non pas seulement \emph{vérifiée}, mais absolument \emph{démontrée} pour les valeurs parfaitement générales des deux systèmes.

Avec ces valeurs des matrices gauches, la matrice écrite plus haut, en prenant
\[%
\]
pour les matrices à droite, devient
\[%
\]
dont je nommerai le déterminant \(Q\).

De plus, le quantic à gauche deviendra \(xt - yz\), et le quantic à droite
\[\begin{aligned} &(\alpha\delta - \beta\gamma)x^2 + (\bar{\alpha}\bar{\delta} - \bar{\beta}\bar{\gamma})t^2 + (\alpha'\delta' - \beta'\gamma')y^2 + (\alpha_1\delta_1 - \beta_1\gamma_1)z^2 \\ &\quad + (1 . 2)xy + (3 . 4)zt + (1 . 3)xz + (2 . 4)yt + (1 . 4)xt + (2 . 3)yz, \end{aligned}\]
où
\[%
\]
Donc
\[\begin{aligned} \vartheta_1 &= (\alpha\bar{\delta} + \bar{\alpha}\delta - \beta\bar{\gamma} - \bar{\beta}\gamma) - (\alpha'\delta_1 + \alpha_1\delta' - \beta'\gamma_1 - \beta_1\gamma'), \\ \frac{1}{4}\vartheta_2 &= (\alpha\bar{\delta} + \bar{\alpha}\delta - \beta\bar{\gamma} - \bar{\beta}\gamma)^2 + (\alpha'\delta_1 + \alpha_1\delta' - \beta'\gamma_1 - \beta_1\gamma')^2 \\ &\quad + 2(\alpha\delta - \beta\gamma)(\bar{\alpha}\bar{\delta} - \bar{\beta}\bar{\gamma}) + 2(\alpha'\delta' - \beta'\gamma')(\alpha_1\delta_1 - \beta_1\gamma_1) \\ &\quad - (\alpha\delta' + \delta\alpha' - \beta\gamma' - \beta'\gamma)(\alpha_1\bar{\delta} + \delta_1\bar{\alpha} - \beta_1\bar{\gamma} - \bar{\beta}\gamma_1) \\ &\quad - (\alpha\delta_1 + \delta\alpha_1 - \beta\gamma_1 - \beta_1\gamma)(\alpha'\bar{\delta} + \delta'\bar{\alpha} - \beta'\bar{\gamma} - \bar{\beta}\gamma') \\ &\quad - (\alpha\bar{\delta} + \bar{\alpha}\delta - \beta\bar{\gamma} - \bar{\beta}\gamma)(\alpha'\delta_1 + \alpha_1\delta' - \beta'\gamma_1 - \beta_1\gamma'), \end{aligned}\]
et \(\surd(I . I')\) (pris avec le signe convenable) sera le déterminant de la matrice
\[\begin{matrix} \alpha & \beta & \gamma & \delta \\ \alpha' & \beta' & \gamma' & \delta' \\ \alpha_1 & \beta_1 & \gamma_1 & \delta_1 \\ \bar{\alpha} & \bar{\beta} & \bar{\gamma} & \bar{\delta}. \end{matrix}\]
En faisant les multiplications nécessaires, on trouvera que
\[\frac{1}{4}\vartheta_2 - \vartheta_1^2 - \surd(I . I') = 2Q,\]
ce qui démontre l'exactitude de la formule donnée pour un nivellateur du deuxième ordre à quatre couples de matrices.

D'ici à peu de temps, j'espère avoir l'honneur de soumettre à l'Académie la valeur du déterminant du nivellateur du troisième ordre à trois couples de matrices. Pour présenter l'expression générale de ce déterminant pour une matrice d'un ordre et d'une étendue quelconques\Fn{C'est-à-dire pour résoudre l'équation linéaire en matrices dans toute sa généralité.}, il faudrait avoir une connaissance des propriétés des formes qui va beaucoup au delà \NFolio{S4}{205}des limites des facultés humaines, telles qu'elles ne\Sic{228} sont manifestées jusqu'au temps actuel et qui, dans mon jugement, ne peut appartenir qu'à l'intelligence suprême.

\emph{Post-scriptum.}---Qu'on me permette d'ajouter une petite observation qui fournit, il me semble, une raison suffisante \emph{a priori} pour le signe ambigu du terme \(\surd(I . I')\) qui entre dans la formule donnée pour un nivellant (c'est-à-dire déterminant d'un nivellateur) du deuxième ordre.

Les déterminants d'un nivellateur et de son \emph{conjugué} étant \emph{identiques} en signe algébrique tout autant qu'en grandeur, ce n'est pas dans cette direction qu'on peut chercher l'origine de l'ambiguïté.

Mais, si, en se bornant aux matrices correspondantes d'un nivellateur \emph{de la même espèce}, c'est-à-dire à main droite ou à main gauche du symbole \((\quad)\), on échange entre eux, dans chacune de ces matrices, le premier terme avec le quatrième et le deuxième avec le troisième, on verra facilement que le nivellant et en même temps les deux \emph{quantics associés} restent absolument sans altération; mais, si l'on exécute l'une ou l'autre de ces substitutions séparément, alors, tandis que les deux quantics associés restent constants, le nivellant (quand son nivellateur possède plus de trois couples) subira un changement de valeur (et, pour l'une et l'autre substitution, le \emph{même} changement), de sorte que pour les quatre positions qu'on peut assigner simultanément aux éléments des matrices de la même espèce sans changer en rien les quantics associés, le nivellant aura deux valeurs distinctes. Voilà, il me semble, l'explication suffisante et la véritable origine de l'ambiguïté dont il est question.

A peine est-il nécessaire de remarquer qu'on peut faire 4 autres dispositions semblables et simultanées des matrices à l'un ou l'autre côté du symbole \((\quad)\), dispositions qui donneront naissance à des nivellants identiques en valeur avec les deux dont j'ai parlé (c'est-à-dire deux à une valeur et deux à l'autre), et pour lesquelles les deux quantics associés seront sans autre changement que celui du signe algébrique.

En combinant les 24 dispositions semblables des matrices d'un côté d'un nivellateur donné avec les 24 de l'autré\Sic{229} côté, on obtiendra un système de 576 nivellateurs corrélatifs dont les déterminants ne prendront que 3 paires de valeurs; de plus, les deux valeurs d'une quelconque de ces paires seront les racines d'une équation quadratique dont les coefficients seront des contrariants rationnels et entiers d'une des trois paires de formes quadratiques; mais le discriminant de ces trois équations sera le même \emph{certainement} quand les nivellateurs du système seront formés avec quatre couples de matrices et \emph{probablement} quel que soit le nombre de ces couples. Quand ce nombre est moindre que 4, le discriminant de ces trois quadratiques devient nul pour toutes les trois.

\UnitStart{30}{PAPER 30}{30. Sur l'équation linéaire trinôme en matrices d'un ordre quelconque}
\NFolio{S4}{206}\PaperTitle{Sur l'équation linéaire trinôme en matrices d'un ordre quelconque}
\SourceLine{\emph{Comptes Rendus}, \textsc{xcix}. (1884), pp. 527--529.}
\textsc{Pour} résoudre l'équation trinôme \(pxp' + qxq' + r = 0\) (où toutes les lettres désignent des matrices du même ordre \(\omega\)) sous sa forme symétrique, on a besoin de connaître l'équation identique à un nivellateur de cet ordre à deux couples de matrices, ce qui équivaut virtuellement à connaître le déterminant d'un nivellateur à trois de ces couples. Mais, sans avoir recours à cette méthode générale, il existe, comme on va le voir, un moyen plus court et plus direct pour résoudre l'équation et exprimer \(x\) sous la forme essentiellement bonne d'une fraction réduite, si l'on est d'accord à se dispenser de la condition que le numérateur soit symétrique.

A cet effet, on peut multiplier l'équation, à volonté, ou par \(q^{-1}(\quad)p'^{-1}\) ou par \(p^{-1}(\quad)q'^{-1}\). Choisissons le premier de ces deux multiplicateurs et écrivons \(q^{-1}p = \phi\), \(q'p'^{-1} = -\psi\), \(-q^{-1}rp'^{-1} = \mu\); alors on obtient l'équation \(\phi x - x\psi = \mu\) (mais déjà avec une brèche de symétrie, par la raison du choix d'une entre deux choses pareilles). En multipliant cette équation par le nivellateur \(\phi^i(\quad) + \phi^{i-1}(\quad)\psi + \phi^{i-2}(\quad)\psi^2 + \ldots + (\quad)\psi^i\) (disons \(U_i\)) et en écrivant \(U_i\mu = \mu_{i+1}\), on obtient la suite d'équations
\[\phi x - x\psi = \mu, \quad \phi^2x - x\psi^2 = \mu_2, \quad \phi^3x - x\psi^3 = \mu_3, \ldots, \quad \phi^\omega x - x\psi^\omega = \mu_\omega.\]

Soient \(B_0\), \(B_1\), \(\ldots\), \(B_\omega\) et \(C_0\), \(C_1\), \(\ldots\), \(C_\omega\) les coefficients des deux formes associées aux deux systèmes \(p\), \(q\) et \(p'\), \(q'\) respectivement; alors, en vertu d'un théorème général en matrices\Fn{Ainsi, par exemple, si \(p\), \(q\) sont des quaternions, on a \[Tp^2(p^{-1}q)^2 - 2S(VpVq)(p^{-1}q) + Tq^2 = 0.\]}, on aura
\[C_\omega\psi^\omega + C_{\omega-1}\psi^{\omega-1} + \ldots + C_0 = 0, \quad B_0 - B_1\phi + \ldots + (-)^\omega B_\omega\phi^\omega = 0.\]

Avec l'aide de ces deux équations et de la suite précédente, on peut déduire une équation de l'une ou de l'autre des deux formes \(Mx = N\) ou \(xM = N\). Faisons le choix (qui amène encore une fois une brèche de symétrie) de la première.

On aura \((C_\omega\phi^\omega + C_{\omega-1}\phi^{\omega-1} + \ldots + C_1\phi + C_0)x = C_\omega\mu_\omega + C_{\omega-1}\mu_{\omega-1} + \ldots + C_1\mu\). Or, selon la théorie ordinaire d'élimination, on peut déterminer \(\vartheta\) et \(H\) deux fonctions chacune du degré \((\omega - 1)\) en \(\phi\) (traité comme une quantité ordinaire), telles que
\[\vartheta[B_0 - B_1\phi + \ldots + (-)^\omega B_\omega\phi^\omega] + H(C_\omega\phi^\omega + C_{\omega-1}\phi^{\omega-1} + \ldots + C_0)\] \NFolio{S4}{207}sera égal à \(R\), le contre-résultant des deux formes associées à \((p, q)\) et \((p', q')\)\Fn{C'est-à-dire le \emph{résultant} des fonctions multipliées par \(\vartheta\) et \(H\) ci-dessus.} respectivement, et l'on aura
\[x = \frac{C_1H\mu + C_2H\mu_2 + \ldots + C_\omega H\mu_\omega}{R},\]
et ainsi \(x\) sera déterminé.

Si \(\mu\) est zéro, alors, afin que \(x\) ne soit pas zéro, le \(R\) doit devenir zéro, comme nous avons déjà trouvé dans une Note précédente. En général, si \(R\) (le contre-résultant des deux formes adjointes à \(p\), \(q\) et \(p'\), \(q'\) dans l'équation \(pxp' + qxq' + r = 0\)) s'évanouit, l'équation ne peut pas admettre une solution en même temps actuelle et déterminée; sans autres conditions, la solution deviendra \emph{idéale}; avec conditions convenables, elle peut redevenir \emph{actuelle}, mais contiendra (selon les circonstances) une ou plusieurs constantes arbitraires.

Hamilton, dans ses \emph{Lectures}, a considéré l'équation trinôme pour les quaternions, mais il n'en a pas poussé la solution, c'est-à-dire la valeur de l'inconnue, à sa forme finale dans laquelle le dénominateur doit être un scalar (je dis \emph{doit} être), parce que, ici comme dans toutes les équations en matrices, c'est le dénominateur de l'inconnue convenablement exprimé dont l'évanouissement est le \emph{critérium} pour distinguer le cas où la solution est actuelle et déterminée d'avec les cas où elle devient ou idéale ou indéterminée.

En combinant le résultat ici obtenu avec celui de notre Note précédente, on voit qu'on est entré en pleine possession de la solution de l'équation \(Nx = \Gamma\) dans les deux cas où le nivellateur \(N\) est de l'ordre 2 et d'une étendue quelconque ou bien de l'étendue 2 et d'un ordre quelconque.

\emph{Remarque.}---On peut objecter que le numérateur de l'expression trouvée pour \(x\) dans l'équation trinôme contient des combinaisons de \(q^{-1}p\), \(q'p'^{-1}\), \(q^{-1}rp'^{-1}\) et que, conséquemment, \(x\) pourrait devenir idéal à cause de l'évanouissement du déterminant de \(p'\) ou de \(q\) sans que le contre-résultant \(R\) s'évanouisse. Pour répondre à cette objection, soient \(D'\), \(\Delta\) les déterminants de \(p'\) et de \(q^{-1}\Sic{230}\); alors, en se servant des équations identiques à \(p'\) et à \(q\), on peut substituer pour leurs inverses des fonctions rationnelles de l'un et de l'autre divisées respectivement par \(D'\) et \(\Delta\), et alors le numérateur de \(x\) sera une quantité incapable de devenir infinie, tandis que son dénominateur sera \(R\) multiplié par des puissances de \(D'\) et de \(\Delta\); mais, vu qu'on peut représenter \(x\) tout aussi bien par une autre fraction dont le numérateur sera aussi incapable de devenir infini et dont le dénominateur sera \(R\) multiplié par des puissances de \(D'\) et de \(\Delta\)\Sic{231} (les déterminants de \(p\) et de \(q'\)), il est évident que ces deux fractions doivent toutes les deux admettre d'être simplifiées et que dans leurs formes réduites le dénominateur sera tout simplement \(R\) et qu'ainsi ce contre-résultant est le seul critérium pour distinguer le cas de l'actuel et déterminé d'avec le cas de l'idéal ou indéterminé.

\UnitStart{36}{PAPER 36}{36. Sur une nouvelle théorie de formes algébriques}
\NFolio{S4}{242}\PaperTitle{Sur une nouvelle théorie de formes algébriques}
\SourceLine{\emph{Comptes Rendus}, \textsc{ci}. (1885), pp. 1042--1046, 1110--1111, 1225--1229, 1461--1464.}
\textsc{Si} l'on imagine une fonction de dérivées différentielles (toutes d'un ordre supérieur à l'unité) de \(y\) par rapport à \(x\), qui, sauf l'introduction d'un facteur multiple numérique, d'une puissance de \(\frac{dy}{dx}\), ne change pas sa valeur quand on remplace \(x\) par \(y\) et \(y\) par \(x\), il est évident qu'une telle fonction restera invariable (sauf l'introduction d'une constante comme facteur) quand pour \(x\) et \(y\) on substitue des fonctions linéaires quelconques, homogènes ou non homogènes de \(y\) et \(x\). Ainsi une telle fonction conduira immédiatement à la connaissance d'un point singulier d'une courbe d'un degré quelconque. Le seul exemple d'une telle fonction, traité jusqu'à ce jour, est la simple fonction \(\frac{d^2y}{dx^2}\) qui, par cette seule propriété, sans aucune autre considération, sert à démontrer l'existence d'une propriété projective de courbes dont la condition est \(\frac{d^2y}{dx^2} = 0\). Il nous paraît donc très utile de chercher un moyen de produire toutes les fonctions de cette espèce auxquelles nous donnerons le nom de \emph{réciprocants purs} ou simplement \emph{réciprocants}. On verra qu'il existe des réciprocants mixtes, c'est-à-dire contenant des puissances de \(\frac{dy}{dx}\) (comme la forme bien connue de M. Schwarz, \(\frac{dy}{dx}\frac{d^3y}{dx^3} - \frac{3}{2}\frac{d^2y}{dx^2}\frac{d^2y}{dx^2}\)) qui possèdent la même faculté d'invariance par rapport à l'échange de \(y\) avec \(x\), comme les réciprocants purs, mais qui évidemment ne peuvent pas indiquer l'existence de points singuliers dans les courbes.

Nous écrirons, au lieu de \(\delta_xy\), \(\delta_x^2y\), \(\delta_x^3y\), \(\delta_x^4y\), \(\ldots\), les lettres \(t\), \(a\), \(b\), \(c\), \(\ldots\), et pour leurs réciproques \(\delta_yx\), \(\delta_y^2x\), \(\delta_y^3x\), \(\ldots\), \(\tau\), \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\). On verra facilement que, pour que \(F(t,\penalty300  a,\penalty300  b,\penalty300  c,\penalty300  \ldots)\) soit un réciprocant pur, \(F\) doit être d'un degré et d'un poids constant dans les lettres de chaque terme; de plus (pour un \NFolio{S4}{243}réciprocant \(F\) d'une nature quelconque), on aura \(F(a \ldots)/F(\alpha \ldots) = (-1)^{\theta}t^{2\lambda}\), où \(\theta\) sera le plus petit nombre des lettres \(a\), \(b\), \(c\), \(\ldots\) dans un terme quelconque de \(F\), et \(\lambda\) sera la moyenne arithmétique entre le poids et trois fois le degré de \(F\), en comptant le poids de \(t\), \(a\), \(b\), \(c\), \(\ldots\) comme étant \(-1\), 0, 1, 2, \(\ldots\). Cela donne lieu à une remarque importante par rapport aux \emph{réciprocants mixtes}: pour qu'on puisse additionner deux formes mixtes afin de former un nouveau réciprocant, il faut non seulement que le degré et le poids soient les mêmes pour tous les deux, mais aussi le \emph{caractère} qui dépend de la valeur de \(\theta\) et que l'on peut qualifier comme caractère pair ou impair selon la parité de \(\theta\). Ainsi, par exemple, \(2tb - 3a^2\) et \(a^2\) sont tous deux réciprocants, mais \(2tb\) ne le sera pas, parce que les \emph{caractères} des deux données sont contraires. Il est facile de démontrer que, si \(R\) est un réciprocant quelconque,
\[(2tb - 3a^2)\delta_aR + (2tc - 4ab)\delta_bR + (2td - 5ac)\delta_cR + \ldots\]
sera aussi un réciprocant de même caractère que \(R\). Ainsi, en commençant avec le réciprocant \(a\), on peut obtenir une suite infinie de réciprocants mixtes: ces réciprocants ainsi obtenus ne seront pas en général irréductibles; mais, sans les réduire, leur forme fait voir immédiatement que tout réciprocant, qu'il soit pur ou mixte, peut être exprimé comme une fonction rationnelle et aussi (si l'on regarde \(t\) comme unité) entière de combinaisons \emph{légitimes}\Fn{Je nomme \emph{légitime} une combinaison quelconque de réciprocants où l'on évite \emph{d'additionner} ceux dont le poids, le degré, l'ordre et le \emph{caractère} ne sont pas les mêmes pour tous.} de ces quantités.

Pour obtenir tous les réciprocants purs de poids, degré et ordre (c'est-à-dire nombre de lettres) donnés, linéairement indépendants les uns des autres, on peut former une équation partielle différentielle, linéaire, où \(R\) est la variable dépendante, et \(a\), \(b\), \(c\), \(\ldots\) les variables indépendantes; elle exprimera la condition nécessaire et suffisante pour que \(R\) soit un tel réciprocant et fournira un moyen sûr de résoudre le problème proposé. Voici la manière de démontrer ce théorème fondamental.

Si, dans l'équation
\[F(a, b, c, \ldots) = (-1)^{\theta}t^{2\lambda}F(\alpha, \beta, \gamma, \ldots),\]
on donne à \(y\) la variation \(\epsilon x\), on voit que \(a\), \(b\), \(c\), \(\ldots\), et conséquemment \(F\), restent invariables. Les variations de \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) sont faciles à déterminer, et la variation de \(t\) est donnée.

Ainsi, après quelques calculs faciles, en égalant à zéro, séparément, dans la variation de \(t^{2\lambda}F(\alpha, \beta, \ldots)\), les termes qui contiennent \(t\) et ceux qui ne le contiennent pas, on arrive à deux équations dont l'une sera
\[\left(3a\frac{d}{da} + 4b\frac{d}{db} + 5c\frac{d}{dc} + \ldots\right)F(a, b, \ldots) = 2\lambda F,\] \NFolio{S4}{244}qui exprime la valeur numérique de \(\lambda\), comme fonction du poids et du degré de \(F\); l'autre équation, en écrivant
\[\begin{aligned} V = {} & 3a^2\delta_b + 10ab\delta_c + (15ac + 10b^2)\delta_d \\ & + (21ad + 35bc)\delta_e + (28ae + 56bd + 35c^2)\delta_f + \ldots, \end{aligned}\]
sera
\[VR = 0.\]

Pour voir la loi des chiffres arithmétiques dans \(V\), formons les suites des coefficients de \((1 + x)^i\) en commençant avec \(i = 4\); divisons chaque coefficient \emph{central} en deux parties égales, et supprimons la dernière moitié des séries numériques ainsi formées; on obtiendra ainsi la Table:
\[\begin{array}{ccccc} 1 & 4 & 3 & & \\ 1 & 5 & 10 & & \\ 1 & 6 & 15 & 10 & \\ 1 & 7 & 21 & 35 & \\ 1 & 8 & 28 & 56 & 35 \\ \hdotsfor{5} \end{array}\]

En négligeant les deux premières colonnes, on trouve les nombres qui paraissent dans la formule.

On démontre ainsi que \(VR = 0\) est une condition nécessaire pour que \(R\) soit un réciprocant. Mais il faut aussi démontrer que cette condition est suffisante. Soit donc \(D\) la valeur de \(F(a,\penalty300  b,\penalty300  \ldots) - t^{2\lambda}F(\alpha,\penalty300  \beta,\penalty300  \ldots)\), exprimée comme une fonction de \(a\), \(b\), \(c\), \(\ldots\) seulement. \(D\) sera donc une fonction de la même forme que \(F(a, b, \ldots)\).

On suppose que
\[\Delta D = 0;\]
c'est-à-dire que la variation de \(D\) produite par la substitution de \(x + \epsilon y\) à \(x\) est égale à zéro, en vertu de l'équation \(VR = 0\).

Donnons à \(y\) une variation arbitraire \(y + \eta u\); alors, si \(D\) devient \(D'\), la variation de \(D'\) sera nulle, quand on substitue, pour \(x\), \(x + \epsilon y + \epsilon\eta u\), et, conséquemment, quand on substitue \(x + 2\Sic{263}y\) pour \(x\); on aura donc
\[\Delta D' = 0,\]
et, en prenant la différence des variations de \(D\) et \(D'\), on obtient
\[\Delta\left(u'\frac{d}{da}R + u''\frac{d}{db}R + u'''\frac{d}{dc}R\Sic{264} + \ldots\right) = 0.\]

Donc, à cause de la forme arbitraire de \(u\), il faut que
\[\Delta\frac{d}{da}D = 0,\quad \Delta\frac{d}{db}D = 0,\quad \ldots;\]
et, en raisonnant sur \(\frac{d}{da}D\), \(\frac{d}{db}D\), \(\ldots\) comme on a raisonné sur \(D\), on voit que le \(\Delta\) de chacune des dérivées secondes différentielles de \(D\) sera zéro; en \NFolio{S4}{245}poursuivant le même calcul, on trouve évidemment que le \(\Delta\) d'une dérivée de \(D\) d'un ordre quelconque par rapport à \(a\), \(b\), \(c\), \(\ldots\) sera nul.

Donc \(D\) est nul; car, dans le cas contraire, s'il contient un terme quelconque, dont les lettres peuvent être distinctes ou identiques, en isolant une seule de ces lettres et prenant la dérivée de \(D\) par rapport à toutes les autres lettres, on aura le \(\Delta\) de la lettre isolée, c'est-à-dire de \(\delta_xy\), \(\delta_x^2y\), \(\ldots\), zéro quand on substitue \(x + \epsilon y\) pour \(x\), ce qui est absurde. Ainsi l'on voit que, quand \(\Delta D = 0\), c'est-à-dire quand \(VR = 0\), \(D = 0\), ce qui était à démontrer.

Soient \(\omega\), \(i\), \(j\) le poids, le degré et l'ordre d'un réciprocant quelconque: de même que pour les sous-invariants, le nombre de formes linéairement indépendantes s'exprime par \((\omega; i, j) - (\omega - 1; i, j)\), où, en général, \((\omega; i, j)\) signifie le nombre de partitions de \(\omega\) en \(i\) parties dont nulle n'excède \(j\); ainsi l'on voit que, en vertu de l'équation \(VR = 0\), on aura, pour le nombre des réciprocants linéairement indépendants, la formule
\[(\omega; i, j) - (\omega - 1; i + 1, j).\]

\ShortRule
Mon long exil en Amérique expliquera, je l'espère, comment j'ai pu ignorer l'identité des invariants différentiels de M. Halphen avec les formes que j'ai nommées \emph{réciprocants purs}. Les travaux vraiment remarquables de M. Halphen n'ont pas besoin de mes éloges et auront été couronnés par l'admiration de tous les géomètres dignes de ce nom.

Je crois cependant qu'il y a assez de différence entre le but et la marche de mes recherches sur ce terrain et ceux de M. Halphen pour justifier l'insertion dans les \emph{Comptes rendus} de ma discussion de la théorie regardée comme une théorie de formes algébriques. Si je ne me trompe pas, M. Halphen, s'il l'a découverte, n'a fait nul usage de l'équation partielle différentielle que j'ai donnée et qui sert à établir le parallélisme merveilleux entre les invariants différentiels et les semi-invariants ordinaires.

De plus, il n'a pas eu occasion de faire allusion aux formes que j'appelle \emph{réciprocants mixtes orthogonaux}, qui ne sont point compris dans la définition des \emph{invariants différentiels}, et qui sont essentiels pour expliquer les singularités quasi-métriques des courbes.

\ShortRule
Nous rappelons que par le mot \emph{réciprocant} (sans qualification) il a été convenu de sous-entendre une forme de cette espèce qui ne contient pas \(t\) (c'est-à-dire \(\frac{dy}{dx}\)) et nous avons trouvé que le nombre de ces réciprocants linéairement indépendants, du degré \(i\), de l'étendue \(j\) (c'est-à-dire contenant \(j + 1\) lettres distinctes) et du poids \(\omega\), s'exprime par la formule
\[(\omega; i, j) - (\omega - 1; i + 1, j),\]
où en général \((l; m, n)\) signifie le nombre de partitions de \(l\) en \(m\) ou un plus \NFolio{S4}{246}petit nombre que \(m\) de parties dont aucune n'excède \(n\) en grandeur; de sorte que \((l; m, n)\), quand \(m\) est plus grand que \(l\), signifie la même chose que \((l; l, n)\), car tous les deux sont équivalents à \((l; \infty, n)\). Conséquemment
\[(i; i, j) - (i - 1; i + 1, j) = (i; i, j) - (i - 1; i, j),\]
lequel sera toujours positif quand \(i\) et \(j\) sont tous les deux plus grands que l'unité; et, puisque \(a\), qui est du degré 1, est un réciprocant, il s'ensuit que, pour un degré quelconque donné, il existe toujours des réciprocants (car on peut faire \(\omega = i\)), mais en nombre fini, car, en faisant croître \(\omega\), \((\omega - 1; i + 1, \infty)\), au delà d'une certaine valeur de \(\omega\), deviendra nécessairement plus grand que \((\omega; i, \infty)\). On peut exprimer par \((l: m)\) ce que devient \((l; m, n)\) quand \(n = \infty\), et alors \((\omega: i) - (\omega - 1: i + 1)\) exprimera le nombre de réciprocants linéairement indépendants du poids \(\omega\) et du degré \(i\) sans autre limitation. Ainsi on trouvera que du degré 1 il n'existe qu'un seul réciprocant du poids 0; pour le degré 2, un seul du poids 2; pour le degré 3, deux qui seront respectivement du poids 3 et du poids 4; etc.

On trouvera qu'étant donné \(j\) il existe toujours, sauf pour le cas où \(j = 1\), un réciprocant qui contient toutes les \(j + 1\) lettres et qui de plus contiendra un terme qui est un produit de la dernière lettre par une puissance de \(a\). Ces formes, qu'on peut nommer les \emph{protomorphes}, sont les analogues des formes \(a\), \(ac - b^2\), \(a^2d + \ldots\), \(ae + \ldots\), qu'on connaît dans la théorie des sous-invariants. Dans le cas des réciprocants, ces protomorphes seront \(a\), \(ac\), \(\ldots\), \(a^2d\), \(\ldots\), \(a^2e\), \(\ldots\), \(a^3f\), \(\ldots\), \(a^3g\), \(\ldots\), etc.

Évidemment une fonction rationnelle \emph{quelconque} des lettres peut, au moyen de substitutions successives, être exprimée comme une fonction rationnelle des protomorphes et de \(b\) divisée par une puissance de \(a\). Soit donc \(R\) un réciprocant quelconque; on aura
\[a^2R + P + Qb + \ldots + Jb^i = 0,\]
où \(P\), \(Q\), \(\ldots\), \(J\) sont eux-mêmes des réciprocants. En opérant \(i\) fois sur cette équation avec notre opérateur \(V\), on voit qu'on obtient \(a^{2i}J = 0\); donc \(J\) est nul, et l'on voit ainsi que tous les termes \(Q\), \(\ldots\), \(J\) disparaissent et que \(R\) (en faisant \(a = 1\)) devient une fonction rationnelle et entière des protomorphes. Nous allons appliquer ce principe fondamental, commun aux deux théories des sous-invariants et des réciprocants, pour obtenir les formes irréductibles (les \emph{Grundformen}) des réciprocants pour les ordres 2, 3, 4.

Faisons \(j = 2\), \(i = 2\), \(\omega = 2\) et supposons que le réciprocant \(R\) soit \(\lambda ac + \mu b^2\); on obtient
\[VR = (3a^2\delta_b + 10ab\delta_c)R = (6\mu + 10\lambda)a^2b = 0.\]

Donc \(-\lambda : \mu :: 3 : 5\) et nous obtenons le réciprocant \(3ac - 5b^2\)\Fn{Il est bon de remarquer que \(3ac - 5b^2 = 0\), c'est-à-dire \[3\frac{d^2y}{dx^2}\frac{d^4y}{dx^4} - 5\left(\frac{d^2y}{dx^2}\Sic{265}\right)^2 = 0,\] indique que le point \((x, y)\), quand cette équation est satisfaite par telles coordonnées d'une courbe quelconque, est un point supra-parabolique, c'est-à-dire où une parabole passe par 5 au lieu de 4 points consécutifs seulement.}.

\NFolio{S4}{247}Passons au cas \(j = 3\), \(i = 3\), \(\omega = 3\), et posons
\[R = \lambda a^2d + \mu abc + \nu b^3.\]
On aura
\[\begin{aligned} VR &= (3a^2\delta_b + 10ab\delta_c + 15ac + 10b^2\Sic{266}\delta_d)R \\ &= (3\mu + 15\lambda)a^3c + (9\nu + 10\mu + 10\lambda)a^2b^2 = 0. \end{aligned}\]
On aura donc
\[\mu = -5\lambda,\quad 9\nu = 40\lambda,\]
de sorte qu'on peut écrire
\[R = 9a^2d - 45abc + 40b^3.\]
On reconnaîtra immédiatement que \(R = 0\) est l'équation différentielle donnée par Monge et retrouvée par M. Halphen à une conique et que
\[9(\delta_x^2y)^2(\delta_x^5y) - 45\delta_x^2y\delta_x^3y\delta_x^4y + 40(\delta_x^3y)^3 = 0\]
exprime la condition que le point \((x, y)\) d'une courbe quelconque sera un point d'inflexion du second ordre, c'est-à-dire un point où une conique passe par six points consécutifs. Le nombre de ces points peut être trouvé en fonction linéaire de \(n\), ordre d'une courbe donnée, en opérant sur cette équation une transformation analogue à celle au moyen de laquelle on passe du système \(y = 0\), \(\frac{d^2y}{dx^2} = 0\) au système équivalent, mais épuré, \(\phi = 0\); \(H\phi = 0\)\Fn{Pour le cas d'une cubique, le nombre de ces points d'inflexion du second ordre est vingt-sept; on démontre facilement que ce sont les intersections de la courbe avec son covariant du \emph{degré-ordre} 12.9. \NPar On voit immédiatement, au moyen de notre théorie connue de \emph{résidus géométriques}, que ces vingt-sept points sont les points de la cubique où elle est rencontrée par les neuf faisceaux des tangentes qu'on peut mener des neuf points d'inflexion ordinaire. Car un quelconque de ces points doit être tel que sa dérivée à l'indice 5 sera coïncidente avec le point lui-même. On aura donc \(1, 1 = 1, 5\), c'est-à-dire \(2 = 4\), ce qui veut dire que le tangentiel du point est un point d'inflexion; ce qui était à démontrer. \NPar Soit dit, par parenthèse, que la même théorie de résiduation enseigne que le point fixe \(Q\), où une cubique donnée sera coupée par une autre cubique quelconque qui a en commun avec la première 8 points consécutifs à un point donné \(P\), sera le troisième tangentiel de \(P\) et peut être nommé son \emph{satellite}; quand le satellite coïncide avec son primaire, en se servant pour le moment de la forme canonique pour exprimer la cubique donnée, et en nommant \(x\), \(y\), \(z\) les coordonnées du primaire, celles du satellite seront (d'après notre théorie exposée dans \emph{l'American Journal of Mathematics}) \(x\), \(y\), \(z\) multipliés respectivement par des fonctions rationnelles de \(x^3\), \(y^3\), \(z^3\), chacune du degré 21. \NPar C'est un fait depuis longtemps connu que les points primaires qui coïncident avec leurs satellites (en ne tenant pas compte des neuf inflexions) sont en nombre 72.}.

Passons au cas où \(j = 4\), \(i = 3\), \(\omega = 4\), et écrivons
\[R = \lambda a^2e + \mu abd + \nu ac^2 + \pi b^2c.\]
On aura
\[V = 3a^2\delta_b + 10ab\delta_c + (15ac + 10b^2)\delta_d + (21ad + 35bc)\delta_e,\]
et, en posant \(RV\Sic{267} = 0\), on obtient, en égalant séparément à zéro les coefficients de \(a^3d\), \(a^2bc\), \(ab^3\), les équations
\[21\lambda + 3\mu = 0,\quad 35\lambda + 15\mu + 20\nu + 6\pi = 0,\quad 10\mu + 10\pi = 0,\] \NFolio{S4}{248}et ainsi on peut écrire
\[R = 5a^2e - 35abd + 7ac^2 + 35b^2c.\]

Voici donc le système de protomorphes pour tous les ordres jusqu'au quatrième inclusivement:
\[a,\tag{1}\]
\[3ac - 5b^2,\tag{2}\]
\[9a^2d - 45abc + 40b^3,\tag{3}\]
\[5a^2e - 35abd + 7ac^2 + 35b^2c.\tag{4}\]

En combinant le cube du deuxième avec le carré du troisième, et en divisant par \(a\), on obtient la forme (analogue au discriminant) de la cubique, mais d'un degré plus élevé,
\[\left.\begin{aligned} & 405a^3d^2 - 4050a^2bcd + 1728a^2c^3 \\ & + 1585ab^2c^2 + 3600ab^3d - 18000b^4c\FnM{fr458}. \end{aligned}\right\}\tag{5}\]\FnT{fr458}{Cette fonction, égalée à zéro, exprime que \(x\), \(y\) sont les coordonnées d'un point par où l'on peut faire passer une parabole \emph{cubique} ayant 5\Sic{268} points consécutifs communs à la courbe dont \(x\), \(y\) sont les coordonnées.}

En combinant le produit de (2) et de (4), linéairement, avec (5), on obtient
\[\left.\begin{aligned} & 4800a^2ce - 8000ab^2e - 2835a^2d^2 - 5376ac^3 \\ & - 5250abcd + 30800b^3d + 11305b^2c^2. \end{aligned}\right\}\tag{6}\]

Si l'on se borne aux lettres \(a\), \(b\), \(c\), \(d\), les formes (1), (2), (3), (5) formeront un système complet de \emph{Grundformen}: si on laisse entrer la nouvelle lettre \(e\), (5) n'est plus irréductible, et le système complet de \emph{Grundformen} est constitué par les formes (1), (2), (3), (4), (6).

Tout cela se passe précisément comme avec les sous-invariants avec les mêmes lettres: les poids des formes sont les mêmes pour les deux systèmes, et la seule différence essentielle entre les deux consiste en ce fait, que les trois dernières formes subissent chacune une élévation d'une unité de degré en passant du système des sous-invariants à celui des réciprocants.

Il est nécessaire d'ajouter quelques mots sur les réciprocants mixtes, qui se distinguent en deux espèces, homogènes et hétérogènes. Comme exemple des premiers, on a la dérivée Schwarzienne \(2tb - 3a^2\), laquelle, égalée à zéro, ne donne aucune espèce de singularité, mais signifie seulement qu'au point \((x, y)\) on peut mener une conique qui passera par cinq\Sic{269} points consécutifs, en ayant ses deux asymptotes parallèles aux axes, ou bien la forme \(tc - 5ab\). Comme exemple de l'autre classe, on a la forme connue \((1 + t^2)b - 3ta^2\), dont l'évanouissement (pourvu que \(x\), \(y\) soient des coordonnées \emph{rectangulaires}) signifie que le point \((x, y)\) est un point de courbure maximum ou minimum.

\ShortRule
\NFolio{S4}{249}Nous avons remarqué, par parenthèse, que l'équation
\[(1 + t^2)b - 3ta^2 = 0\]
indique l'existence d'une singularité au point dont les coordonnées sont les \(x\), \(y\) sous-entendus dans \(t\), \(a\), \(b\) de l'équation.

Mais, pour que cela soit vrai, il faut introduire la restriction que \(x\), \(y\) sont des coordonnées \emph{rectangulaires}.

On peut donner le nom de \emph{réciprocant orthogonal} à tout réciprocant mixte qui jouit de la propriété de rester invariable (sauf l'introduction d'une puissance de \(t\)) quand on opère sur \(x\) et \(y\) une transformation linéaire orthogonale. Cela étant convenu, on peut démontrer facilement que le coefficient différentiel par rapport à \(t\) d'un réciprocant\Sic{270} est lui-même un réciprocant ou pur ou mixte. La proposition réciproque est aussi vraie, de sorte qu'on a le beau théorème suivant:

\emph{Si \(R\) et \(\frac{dR}{dt}\) sont tous les deux réciprocants, alors \(R\) est un réciprocant orthogonal.}

Par exemple, le réciprocant que nous avons cité plus haut a pour coefficient différentiel par rapport à \(t\) la Schwarzienne \(2tb - 3a^2\); donc c'est un réciprocant orthogonal; et, en effet, il exprime qu'au point \((x, y)\), où l'équation \(2tb - 3a^2\Sic{271} = 0\) est satisfaite, on peut appliquer un cercle qui aura un contact du troisième ordre avec la courbe dont \(x\) et \(y\) sont les coordonnées; au contraire, la Schwarzienne elle-même ne correspond pas à une singularité quelconque, car sa dérivée par rapport à \(t\), c'est-à-dire \(2b\), n'est pas un réciprocant.

De même nous avons trouvé qu'en intégrant le réciprocant \(2tc - 10ab\) par rapport à \(t\), entre les limites \(t\) et \(-c - 15a^3\), la forme résultante
\[(t^2 + 1)c - 10abt + 15a^3\]
sera un réciprocant et conséquemment un réciprocant orthogonal, de sorte que l'équation
\[(1 + t^2)c - 10abt + 15a^3 = 0\]
sera la condition d'une singularité de la courbe \(f(y, x) = 0\) qui se rapporte aux points circulaires à l'infini\Fn{M. James Hammond, dont on connaît les belles et importantes découvertes dans la théorie invariantive des formes binaires, a trouvé l'intégrale de cette équation, que nous avons donnée dans un discours inaugural, prononcé devant l'Université d'Oxford, lequel va être publié dans le journal anglais \emph{Nature}.}. Peut-être trouvera-t-on que l'intégrale, par rapport à \(t\), d'un réciprocant mixte quelconque, prise entre des limites convenables, conduira nécessairement à un réciprocant orthogonal. Les singularités d'une courbe peuvent être partagées en trois classes: celles de la première classe seront projectives et peuvent être définies indifféremment au moyen de covariants de formes ternaires ou par des réciprocants purs; \NFolio{S4}{250}celles de la deuxième classe seront non projectives, mais n'auront affaire qu'avec la ligne à l'infini; les singularités de cette classe seront exprimables au moyen de réciprocants purs, mais non pas au moyen de covariants de formes ternaires. Restent celles de la troisième classe qui non seulement ne sont pas projectives, mais sont quasi métriques en caractère, c'est-à-dire ont des rapports avec les points circulaires à l'infini; les singularités de cette classe sont signalées par l'évanouissement de réciprocants orthogonaux. Les réciprocants mixtes, qui ne sont ni purs ni orthogonaux, comme celui, par exemple, de M. Schwarz, ne répondront à aucune de ces trois espèces de singularités; mais, quoique ne servant pas à représenter une propriété invariable d'une courbe, ils serviront souvent, peut-être toujours, comme bases des réciprocants orthogonaux, c'est-à-dire qu'ils seront les coefficients différentiels par rapport à \(t\) de ces derniers.

L'échelle des \emph{protomorphes}, aussi bien dans la théorie des réciprocants purs que dans celle des sous-invariants, joue un rôle si capital, en ce qui concerne la détermination des formes irréductibles, qu'il nous semble indispensable de donner une démonstration rigoureuse de son existence dans l'une et l'autre théorie.

\(1^{\text{o}}\) Quant aux sous-invariants, soit \(j\) l'ordre (c'est-à-dire \(j + 1\) le nombre des lettres que l'on considère). Si \(j\) est pair, on connaît les formes invariantives \(ac + \ldots\), \(ae + \ldots\), \(ag + \ldots\), et l'on peut passer au cas où \(j\) est impair. Dans ce cas, le nombre de sous-invariants du poids \(j\) et du degré 3 sera
\[(j; 3, j) - (j - 1; 3, j).\]

Mais il faut démontrer qu'il existe une forme de ce type, dans laquelle le coefficient du produit de \(a^2\) et de la dernière lettre n'est pas nul.

Or je dis que le nombre des formes du type supposé, qui ne contiennent pas cette lettre, sera
\[(j; 3, j - 1) - (j - 1; 3, j - 1).\]

Mais
\[(j - 1; 3, j) = (j - 1; 3, j - 1)\]
et, évidemment,
\[(j; 3, j) - (j; 3, j - 1) = 1;\]
car les partitions dont le nombre est \((j; 3, j)\) contiendront toutes les partitions dont le nombre est \((j; 3, j - 1)\) et en plus la partition constituée par \(j\) combiné avec des zéros.

Conséquemment il existe un sous-invariant dont un terme sera le produit de \(a^2\) par la dernière des lettres que l'on considère.

\(2^{\text{o}}\) Quant aux réciprocants purs de l'ordre \(j\), nous avons déjà démontré qu'on peut satisfaire à l'inégalité
\[(j; x, j) - (j - 1; x + 1, j) > 0\]
en donnant à \(x\) une certaine valeur pas plus grande que \(j - 1\); et, pour démontrer qu'il y aura un réciprocant pur qui contient actuellement un terme \NFolio{S4}{251}\(a^{x-1}\) multiplié par la dernière lettre, on pourrait faire précisément le même raisonnement que nous avons fait ci-dessus pour le cas précédent, et, puisque
\[(j; x, j) - (j - 1; x + 1, j)\]
excède de l'unité la valeur de \((j; x, j - 1) - (j\Sic{272}; x + 1, j - 1)\), on conclura avec certitude l'existence d'un protomorphe pour l'ordre \(j\).

On peut, en général, trouver plusieurs valeurs de \(x\) qui rendent \((j; x, j) - (j - 1; x + 1, j)\) positif; parmi ces valeurs, il est commode d'adopter, comme \emph{protomorphe} par excellence, une quelconque de celles pour lesquelles la valeur de \(x\) qui satisfait à cette inégalité est un minimum. Quand la lettre la plus avancée est inférieure à \(h\), il n'y en a qu'un seul qui réponde à cette définition. Ainsi, par exemple, si \(j = 5\), l'inégalité
\[(5: x) - (4: x + 1) > 1\Sic{273}\]
donne pour \(x\) la valeur minimum \(x = 4\) et, avec l'aide de l'anéantisseur
\[3a^2\delta_b + 10ab\delta_c + (15ac + 10b^2)\delta_d + (21ad + 35bc)\delta_e + (28ae + 56bd + 35c^2)\delta_f,\]
on obtient le protomorphe
\[45a^3f - 420a^2be - 42a^2cd + 1120ab^2d - 315abc^2 - 1120b^3c.\]
Cela servira pour conduire à la connaissance de tous les réciprocants purs de l'ordre 5, dont le nombre sera au moins égal à celui des \emph{Grundformen} du quantic binaire.

Dans une Communication qui suivra celle-ci, nous nous proposons de donner la théorie des réciprocants doubles ou multiples dont ceux de l'espèce pure sont précisément analogues aux invariants ou sous-invariants de systèmes de formes binaires.

La théorie des doubles réciprocants purs comprend nécessairement, comme cas particulier, l'étude des formes qui déterminent la position des tangentes communes à deux courbes et les points bitangentiels d'une seule.

Dans la remarque que nous avons faite, dans la première Note, sur le même sujet que la Note actuelle, à propos des réciprocants mixtes de la forme
\[[(2tb - 3a^2)\delta_a + (2tc - 4ab)\delta_b + (2td - 5ac)\delta_c + \ldots]^i a,\]
nous avons affirmé que tout réciprocant pur ou mixte peut être exprimé en fonction rationnelle et, de plus (quand on fait \(t\) égal à l'unité), entière de réciprocants de cette famille; nous n'avons pas limité, comme nous aurions dû le faire, cette affirmation au cas de réciprocants homogènes: la proposition a besoin d'une certaine modification si on veut la rendre applicable au cas de réciprocants non homogènes; mais nous ne croyons pas nécessaire d'y insister en ce moment. Seulement, il est bon de remarquer que l'existence d'une équation partielle différentielle linéaire, que nous avons trouvée pour les réciprocants \emph{purs}, suffit à établir immédiatement que ces réciprocants seront nécessairement, et sans exception aucune, ou homogènes ou séparables en parties homogènes, dont chacune sera elle-même un réciprocant.

\UnitStart{43}{PAPER 43}{43. Sur les réciprocants purs irréductibles du quatrième ordre}
\NFolio{S4}{514}\PaperTitle{Sur les réciprocants purs irréductibles du quatrième ordre}
\SourceLine{\emph{Comptes Rendus}, \textsc{cii}. (1886), pp. 152, 153.}
\textsc{Dans} une Note précédente, nous avons voulu donner le système de réciprocants irréductibles par rapport aux lettres \(a\), \(b\), \(c\), \(d\), \(e\).

Malheureusement une erreur de calcul s'est glissée dans la détermination de la forme numérotée (5), et conséquemment la forme (6) qui, d'après notre méthode de calcul, dépend en partie de la forme (5) est aussi erronée. L'erreur est grave, car, en conséquence, un terme contenant \(b^3d\) se trouve dans cette dernière forme qui ne doit pas y paraître; cela empêcherait une combinaison ultérieure linéaire de cette forme avec le carré de la forme (4), qui donne naissance à une nouvelle forme irréductible.

Dans la forme (5) donnée, au lieu de \(1585ab^2c^2\) on doit lire \(1485ab^2c^2\), et, au lieu de \(-18000b^4c\), on doit lire \(-3600b^4c\). Ainsi corrigée, la forme, en divisant par 9, devient
\[45a^3d^2 - 450a^2bcd + 192a^2c^3 + 165ab^2c^2 + 400ab^3d - 400b^4c,\]
et, en combinant celle-ci linéairement avec le produit de (2) et (4), on obtient, en divisant par \(a\), pour la forme (6),
\[240a^2ce - 400ab^2e - 315a^2d^2 + 1470abcd - 1008ac^3 - 35b^2c^2.\]

Sans aucun calcul arithmétique, on aurait dû prévoir que l'argument \(b^3d\) ne doit pas paraître là-dedans; car le terme qui contient \(b^2\delta_d\) dans \(V\), opérant sur \(b^3d\), donne \(b^5\), et évidemment aucune autre partie de \(V\), opérant sur un terme quelconque de la forme commençant par \(a^2ce\), ne peut donner ce même argument.

En combinant linéairement le produit de cette forme par la forme \(ac - b^2\) avec le carré de (4), on obtient, en divisant par \(a\), une nouvelle forme irréductible (7). C'est M. Hammond qui m'a averti de mon erreur de calcul et qui a calculé lui-même cette nouvelle forme dont il a vérifié l'exactitude par le moyen de l'équation différentielle partielle. On peut donc accepter avec pleine confiance pour (7) la forme
\[\begin{aligned} & 25a^3e^2 - 350a^2bde - 4970a^2c^2e + 17150ab^2ce + 6615a^2cd^2 \\ & \quad - 9800ab^2d^2 - 31360abc^2d + 21217ac^4 - 14000b^4e \\ & \quad + 49000b^3cd - 34055b^2c^3. \end{aligned}\]

Avec ces conventions le système complet de \emph{Grundformen}, pour le système de lettres \(a\), \(b\), \(c\), \(d\), \(e\), sera constitué par les formes (1), (2), (3), (4), (6), (7).

\UnitStart{44}{PAPER 44}{44. Sur une extension du théorème relatif au nombre d'invariants asyzygétiques d'un type donné à une classe de formes analogues}
\NFolio{S4}{515}\PaperTitle{Sur une extension du théorème relatif au nombre d'invariants asyzygétiques d'un type donné à une classe de formes analogues}
\SourceLine{\emph{Comptes Rendus}, \textsc{cii}. (1886), pp. 1430--1435. Cf. p. 459, above.}
\textsc{Nous} employons toujours aujourd'hui le mot \emph{invariant} pour désigner les sous-invariants et les invariants (ainsi ordinairement nommés) sans distinction.

Le type d'un invariant est l'ensemble de trois éléments, le poids, le degré et l'étendue, que nous désignerons ordinairement par les lettres \(w\), \(i\), \(j\), et nous nous servons de cet ensemble entre parenthèses \((w : i, j)\) pour signifier le nombre de manières de composer \(w\) avec \(i\) des chiffres \(0,\penalty300  1,\penalty300  2,\penalty300  \ldots,\penalty300  j\) ou bien, ce qui revient au même, avec \(j\) des chiffres \(0,\penalty300  1,\penalty300  2,\penalty300  \ldots,\penalty300  i\).

Il est quelquefois utile d'ajouter à ces trois éléments un autre dont il est fonction, à savoir l'\emph{excès} qu'on prend égal à \(ij - 2w\).

Quand on considère un invariant comme source d'un covariant, l'excès coïncide avec l'ordre dans les variables de ce dernier.

Le théorème connu, dont nous parlons dans le titre de cette Note, se divise en deux parties:

(1) Il n'existe aucun invariant dont l'excès du type soit négatif;

(2) Quand l'excès est positif, le nombre des invariants asyzygétiques du type \(w : i, j\) est \((w : i, j) - (w - 1 : i, j)\) qu'on peut représenter par \(\Delta(w : i, j)\).

Évidemment, ces résultats peuvent être étendus au cas des formes rationnelles et entières qui sont \emph{anéanties} par l'opérateur
\[\lambda_1a_0\delta_{a_1} + \lambda_2a_1\delta_{a_2} + \ldots + \lambda_ja_{j-1}\delta_{a_j},\]
pourvu qu'aucun des \(\lambda\) ne soit nul; car alors, en remplaçant les \(a\) par des multiples numériques convenables, l'anéantisseur peut être changé dans la forme \(a_0\delta_a\Sic{377} + 2a_1\delta_{a_2} + \ldots + ja_{j-1}\delta_{a_j}\).

Quand tous les \(\lambda\) dans l'opérateur sont pris égaux à l'unité, on peut donner aux formes qu'il anéantit le nom de \emph{binariants}.

\NFolio{S4}{516}De même, on peut considérer un anéantisseur
\[a_0\delta_{a_k} + a_1\delta_{a_{k+1}} + \ldots + a_{j-k}\delta_{a_j},\]
et donner aux formes qu'il anéantit le nom de \emph{binariants de raison \(k\)}\Fn{Le théorème de Brioschi montre qu'un binariant de raison \(k\) est une fonction de \[s_1, s_2, \ldots, s_{k-1}, s_{k+1}, \ldots, s_j, s_0\Sic{378}\] étant la somme des puissances \(\theta^{\text{ièmes}}\) des racines de l'équation \(a_0x^j + a_1x^{j-1} + \ldots + a_j = 0\).}; en particulier, quand \(k = 2\), on peut les nommer \emph{transbinariants.} C'est sur les transbinariants pour lesquels l'étendue \(j\) est un nombre \textsc{pair} que nous allons démontrer un théorème analogue à celui que nous avons énoncé sur les binariants ordinaires.

Si nous considérons les binariants de raison \(k\), voici comment on pourrait procéder pour trouver toutes les formes du type \((w : i, j)\):

On prendra la forme la plus générale de ce type qui contiendra \((w : i, j)\) constantes disponibles. On opérera sur elle avec l'anéantisseur \(a_0\delta_{a_k} + \ldots\), ce qui donnera une forme du type \((w - k : i, j)\) dont les \((w - k : i, j)\) coefficients seront des fonctions linéaires de ceux de la forme primitive, et l'on égalera à zéro tous ces coefficients. Ainsi l'on pourrait être porté à croire que, pourvu que le nombre des coefficients de la forme primitive excède le nombre de coefficients de la dérivée, la différence de ces deux nombres doit être le nombre de binariants de raison \(k\) asyzygétiques. Mais tout ce qu'on peut légitimement conclure dans ce cas, c'est que ce dernier nombre ne peut pas être moindre que cette différence; car les équations dont on a parlé ne sont pas nécessairement indépendantes. Cette précaution n'est nullement surérogatoire; un seul exemple suffira à le démontrer. Prenons \(k = 2\) et cherchons le nombre des transbinariants du type \((6 : 2, 5)\).

On a
\[\begin{array}{llllll} (6 : 2, 5) = 3, & \text{car } 6 & \text{peut être composé avec} & 5 + 1, & 4 + 2, & 3 + 3, \\ (4 : 2, 5) = 3, & \text{car } 4 & \text{„} & 4 + 0, & 3 + 1, & 2 + 2. \end{array}\]

Donc
\[(6 : 2, 5) - (4 : 2, 5) = 0.\]

Cependant le nombre des transbinariants du type donné n'est pas zéro, mais 1; car, évidemment, \(2bf - d^2\) est anéanti par l'opérateur
\[a\delta_c + b\delta_d + c\delta_e + d\delta_f.\]

On voit donc que c'est un théorème bien réel et nullement nugatoire, qui énonce que, pour le cas où \(j\) est un nombre pair, le nombre des transbinariants du type \((w : i, j)\) est égal exactement à \((w : i, j) - (w - 2 : i, j)\) quand cette différence n'est pas négative. On peut ajouter que cette différence est négative seulement dans le cas où l'\emph{excès} du type est négatif et qu'alors (comme on va le démontrer) il n'y a pas de binariants de ce type.

Si l'on a
\[\Theta = a_0\delta_{a_2} + a_1\delta_{a_3} + \ldots + a_{2\eta-2}\delta_{a_{2\eta}},\]
on peut écrire
\[\Theta = \theta_1 + \theta_2,\] \NFolio{S4}{517}en posant
\[\begin{aligned} \theta_1 &= a_0\delta_{a_2} + a_2\delta_{a_4} + a_4\delta_{a_6} + \ldots + a_{2\eta-2}\delta_{a_{2\eta}}, \\ \theta_2 &= a_1\delta_{a_3} + a_3\delta_{a_5} + \ldots + a_{2\eta-3}\delta_{a_{2\eta-1}}. \end{aligned}\]
En faisant
\[t\Sic{379} = t_1 + t_2,\]
avec
\[\begin{aligned} t_1 &= 1 . \eta a_2\delta_{a_0} + 2(\eta - 1)a_4\delta_{a_2} + 3(\eta - 2)a_6\delta_{a_4} + \ldots + \eta . 1 . a_{2\eta}\delta_{a_{2\eta-2}}, \\ t_2 &= 1(\eta - 1)a_3\delta_{a_1} + 2(\eta - 2)a_5\delta_{a_3} + \ldots + (\eta - 1)1 . a_{2\eta-1}\delta_{a_{2\eta-3}}, \end{aligned}\]
on trouvera
\[\begin{aligned} \theta_1t_1 - t_1\theta_1 &= \eta a_0\delta_{a_0} + (\eta - 2)a_2\delta_{a_2} + \ldots - (\eta - 2)a_{2\eta-2}\delta_{a_{2\eta-2}} - \eta a_{2\eta}\delta_{a_{2\eta}}, \\ \theta_2t_2 - t_2\theta_2 &= (\eta - 1)a_1\delta_{a_1} + (\eta - 3)a_3\delta_{a_3} + \ldots - (\eta - 1)a_{2\eta-1}\delta_{a_{2\eta-2}}\Sic{380}. \end{aligned}\]

Donc, si \(I\) est une fonction homogène et isobarique dans les lettres \(a\) du type \(w; i, j\), on aura
\[\begin{aligned} (\Theta T - T\Theta)I &= [\eta a_0\delta_{a_0} + (\eta - 1)a_1\delta_{a_1} + \ldots - (\eta - 1)a_{2\eta-1}\delta_{a_{2\eta-1}} - \eta a_{2\eta}\delta_{a_{2\eta}}]I \\ &= (i\eta - j\Sic{381})I = \frac{2\eta i - 2w}{2}I; \end{aligned}\]
car on remarquera que ni l'un ni l'autre \(\theta\) n'agit sur l'un ou l'autre \(t\), et que ni l'un ni l'autre \(t\) n'agit sur l'un ou l'autre \(\theta\).

Le coefficient de \(I\), on le remarquera, est la moitié de l'\emph{excès} au type \(w : i, 2\eta\).

Il est bon d'observer qu'il n'est pas possible d'obtenir un résultat semblable dans le cas où \(j\) est impair, c'est-à-dire qu'on ne peut pas trouver, dans ce cas, une forme \(T\) telle que le résultat de l'opération \((\Theta T - T\Theta)\) sur une forme homogène et isobarique soit équivalent au produit de cette forme par une fonction quelconque de \(w; i, j\).

Avec l'aide de la formule ci-dessus, suivant la même marche que nous avons prise pour les invariants dans le \emph{Philosophical Magazine} (mars 1878), on parvient à des résultats tout à fait semblables.

En appelant \(\epsilon\) la moitié de l'excès et en supposant que \(I\) est un transbinariant, on trouve
\[\epsilon I = \Theta TI\]
et, plus généralement,
\[\mu T^{q-1}I = \Theta T^qI,\]
où \(\mu = q(\epsilon - q + 1)\).

Or il est évident que, puisque l'effet de \(T\) est d'augmenter (par deux unités) le poids de la forme sur laquelle il agit sans en changer le degré ni l'étendue, et que le poids d'une forme homogène et isobarique ne peut pas excéder le produit du degré par l'étendue, en prenant \(q\) suffisamment grand, on aura
\[T\Sic{382}I = 0,\]
et, à plus forte raison,
\[\Theta T\Sic{383}I = 0.\]

On trouvera donc successivement \(T^{q-1}I = 0\), \(T^{q-n}\Sic{384}I = 0\), \(\ldots\), \(TI = 0\), \(I = 0\), pourvu que le \(\mu\) ne devienne pas nul dans le cours de cette déduction: ceci \NFolio{S4}{518}ne peut pas arriver quand \(\epsilon\) est négatif, car on trouvera que les valeurs de \(\mu\), dans ce cas, resteront toujours négatives.

Cela démontre qu'un transbinariant, dont le type a un excès négatif, ne peut pas être autre que zéro, c'est-à-dire n'a pas d'existence actuelle quand l'excès est non négatif;\Sic{385} en désignant par \(E(w : i, j)\) le nombre
\[(w : i, j) - (w - 2 : i, j),\]
et par \(D(w : i, j)\) le nombre de transbinariants du type \((w : i, j)\), on prouve que \(D(w : i, j) = E(w : i, j)\) de la manière suivante.

En remarquant que, pour \(w\) négatif, \(E(w : i, j) = 0\), on trouve immédiatement
\[\sum_{q=\infty}^{q=0} E(w - 2q : i, j) = (w : i, j),\]
et, puisque chaque \(D\) est au moins égal au \(E\) correspondant, on a
\[\sum_{q=\infty}^{q=0} D(w - 2q : i, j) \Egt(w : i, j).\]

Or on peut démontrer facilement que, si \(ij - 2w\) est non négatif, en appelant \(I_{w:i,j}\) un transbinariant du type \((w : i, j)\), \(\Theta^qT^qI_{w-2q:i,j}\) sera égal à un multiple numérique de \(I_{w-2q:i,j}\) différent de zéro pour toutes les valeurs de \(q\) qu'on a besoin de considérer.

Or, dans l'ensemble des transbinariants asyzygétiques, dont le type est \(w - 2q : i, j\), on peut substituer à chacun, pour ainsi dire, son \emph{image} \(T^qI_{w-2q:i,j}\). Le nombre de ces images sera
\[\sum_{q=\infty}^{q=0} D(w - 2q : i, j).\]
De plus, chaque image sera du même type \((w : i, j)\).

On démontre facilement qu'il ne peut pas exister entre ces images une relation linéaire; car, dans le cas contraire, en opérant sur l'équation qui les lie ensemble avec une puissance convenable de \(\Theta\), on tomberait sur une équation linéaire entre les transbinariants asyzygétiques eux-mêmes. Donc, évidemment, le nombre des images ne peut pas excéder la valeur de \((w : i, j)\). Donc
\[\sum_{q=\infty}^{q=0} D(w - 2q; i, j)\]
n'est ni plus grand ni plus petit que \(\sum_{q=\infty}^{q=0} E(w - 2q; i, j)\); il lui est donc égal, et conséquemment, puisque aucun \(D\) ne peut être moins que le \(E\) qui lui correspond pour chaque valeur de \(q\),
\[D(w - 2q; i, j) = E(w - 2q; i, j);\]
car si un \(D\) quelconque était plus grand que le \(E\) qui lui correspond, un autre \(D\) serait nécessairement plus petit, ce qui est inadmissible.

\NFolio{S4}{519}On aura donc
\[D(w : i, j) = E(w : i, j),\]
pourvu que \(ij - 2w\) ne soit pas négatif.

\Right{\textsc{c.q.f.d.}}
On démontre facilement les mêmes théorèmes pour des formes anéantissables par une \emph{somme} d'opérateurs
\[\begin{matrix} a_0\delta_{a_2} + \ldots + a_{j-2}\delta_{a_j}, \\ a_0'\delta_{a_2'} + \ldots + a'_{j'-2}\delta_{a'_j}\Sic{386}, \\ \hdotsfor{1} \end{matrix}\]
En supposant que chaque \(j\) soit pair et en regardant \(w : i,\penalty300  j : i',\penalty300  j',\penalty300  \ldots\) comme leur type, on parvient à cette conclusion qu'aucun transbinariant d'un tel type n'existe dans le cas où \(ij + i'j' + \ldots - 2w\) est négatif et que, quand cette quantité n'est pas négative, le nombre des transbinariants asyzygétiques est égal à \((w : i,\penalty300  j : i',\penalty300  j' : \ldots) - (w - 2 : i,\penalty300  j : i',\penalty300  j'; \ldots)\), où \((w : i, j : i', j' : \ldots)\) désigne le nombre de manières de composer \(w\) avec \(i\) des chiffres \(0,\penalty300  1,\penalty300  2,\penalty300  \ldots,\penalty300 \Sic{387}\) combinés avec \(i'\) des chiffres \(0,\penalty300  1,\penalty300  2,\penalty300  \ldots,\penalty300  j'\), etc.

Il est utile de remarquer que les formes et les syzygies fondamentales des intégrales de l'équation
\[(a_0\delta_{a_2} + a_1\delta_{a_3} + \ldots + a_{\eta-2}\Sic{388}\delta_{a_{2\eta}})I = 0\]
sont des mêmes types que les invariants et les syzygies fondamentales d'un système formé avec deux \emph{quantics} d'ordres \(\eta\) et \(\eta - 1\) respectivement; ce qui donne un moyen facile de vérifier la formule que nous avons démontrée pour le nombre de transbinariants asyzygétiques d'un type donné. Il va sans dire que nous n'avons pas négligé de nous servir de cette méthode pour vérifier la justesse de nos conclusions.

\UnitStart{45}{PAPER 45}{45. Note sur les invariants différentiels}
\NFolio{S4}{520}\PaperTitle{Note sur les invariants différentiels}
\SourceLine{\emph{Comptes Rendus}, \textsc{cii}. (1886), pp. 31--34.}
\textsc{En} affirmant, dans notre Lettre à M. Hermite (dont un Extrait a paru dans les \emph{Comptes rendus}), que les invariants différentiels de M. Halphen sont identiques avec nos réciprocants purs, nous sommes allé trop loin; nous aurions dû dire qu'ils sont identiques avec la classe spéciale de ces derniers que nous avons nommés \emph{réciprocants projectifs}; en effet, en prenant pour \emph{éléments}
\[\frac{1}{1.2}\frac{d^2y}{dx^2}, \quad \frac{1}{1.2.3}\frac{d^3y}{dx^3}, \quad \frac{1}{1.2.3.4}\frac{d^4y}{dx^4}, \quad \ldots,\]
regardés comme quantités algébriques, lesquelles on peut nommer (selon l'usage quand on parle de formes binaires) \(a\), \(b\), \(c\), \(d\), \(\ldots\), un invariant différentiel possède la propriété vraiment étonnante d'être en même temps un réciprocant et un sous-invariant ordinaire.

En accommodant la valeur de \(V\) à cette notation nouvelle, il devient
\[4aa\delta_b + 5(ab + ba)\delta_c + 6(ac + bb + ca)\delta_d, \quad \ldots;\]
et, en posant
\[a\delta_b + 2b\delta_c + 3c\delta_d + \ldots = \Omega,\]
un invariant différentiel \(I\) satisfait en même temps aux deux équations partielles différentielles
\[V . I = 0, \quad \Omega . I = 0.\]

Voici comment on peut établir le fait que \(\Omega . I = 0\).

En commençant avec les trois premiers invariants différentiels, c'est-à-dire \(a\), \(a^2d - 3abc + 2b^3\), et le \(\Delta\) de M. Halphen (dans sa thèse immortelle), on sait que les deux premiers, et l'on vérifie sans trop de peine que le troisième sont tous les trois des sous-invariants.

\NFolio{S4}{521}De plus, on sait que, en commençant avec ces trois invariants que nous nommerons \(I_0\), \(I_1\), \(I_2\), on peut former une suite indéfinie de formes protomorphiques
\[I_0, \quad I_1, \quad I_2, \quad I_3, \quad \ldots, \quad I_p, \quad \ldots,\]
dont tous les autres seront des fonctions rationnelles.

Pour obtenir cette suite, on n'a qu'à former une fonction \(J\) de \(I_0\), \(I_1\), \(\ldots\), \(I_p\), \(\ldots\), dont le degré et le poids soient tous deux zéro; en opérant alors sur \(J\) (considéré comme fonction des dérivées de \(y\) par rapport à \(x\)) avec \(\delta_x\), on obtient \(I_{p+1}\).

Si donc on peut démontrer que \(\Omega\delta_xJ = \delta_x\Omega J\), il s'ensuivra que \(I_{p+1}\) sera un sous-invariant, pourvu que \(I_p\) en soit un, et le théorème en question sera démontré.

Or remarquons en premier lieu que, à cause de la valeur zéro du degré et du poids de \(J\), la quantité
\[(\lambda a\delta_a + \mu b\delta_b + \nu c\delta_c + \ldots)J\]
sera nulle si \(\lambda\), \(\mu\), \(\nu\), \(\ldots\) forment une progression arithmétique quelconque; et, en second lieu, que (par rapport à une fonction de dérivées de \(J\Sic{389}\) par rapport à \(x\)), \(\delta_x = 3b\delta_a + 4c\delta_b + 5d\delta_c + \ldots\) identiquement.

Conséquemment
\[\begin{aligned} (\Omega\delta_x - \delta_x\Omega)J &= [(3a\delta_a + 8b\delta_b + 15c\delta_c + \ldots) - (3b\delta_b + 8c\delta_c + \ldots)]J \\ &= (3a\delta_a + 5b\delta_b + 7c\delta_c + \ldots)J = 0, \end{aligned}\]
ce qu'il fallait démontrer.

M. Halphen, à qui j'avais communiqué ce résultat, en a trouvé une tout autre démonstration qu'il m'autorise à communiquer à l'Académie. Elle possède sur la mienne l'avantage d'aller plus au fond de la question, en faisant voir que l'équation \(\Omega . I = 0\) équivaut à dire que, en se servant de \(x\), \(y\), \(z\) au lieu de \(x\), \(y\), \(1\), un invariant différentiel peut subir le changement entre eux de \(x\) et \(z\). Or, puisque \(V . I = 0\) signifie qu'on peut imposer des substitutions linéaires quelconques sur \(x\) et \(y\), il s'ensuit, en combinant les deux équations, que la même chose aura lieu quand \(x\), \(y\), \(z\) subissent tous les trois des substitutions linéaires quelconques. Voici la démonstration très élégante de M. Halphen:

“Si l'on fait le changement de variables
\[X = \frac{1}{x}, \quad Y = \frac{y}{x},\]
et qu'on écrive
\[\frac{dy}{dx} = y', \quad \frac{d^2y}{dx^2} = y'', \quad \ldots, \quad \frac{d^ny}{dx^n} = y^{(n)}, \quad \ldots,\] \NFolio{S4}{522}on a
\[\begin{aligned} Y &= +x^{-1}y, \\ \frac{dY}{dX} &= -x^{+1}\left(y' - \frac{1}{x}y\right), \\ \frac{d^2Y}{dX^2} &= +x^3y'', \\ \frac{d^3Y}{dX^3} &= -x^5\left(y''' + \frac{3}{x}y''\right), \\ \frac{d^4Y}{dX^4} &= +x^7\left(y^{\text{IV}} + \frac{8}{x}y''' + \frac{12}{x^2}y''\right), \\ \frac{d^5Y}{dX^5} &= -x^9\left(y^{\text{V}} + \frac{15}{x}y^{\text{IV}} + \frac{60}{x^2}y''' + \frac{60}{x^3}y''\right), \\ \hdotsfor{2}, \\ \frac{d^nY}{dX^n} &= (-1)^nx^{2n-1}\left[y^{(n)} + \frac{n(n - 2)}{x}y^{(n-1)} + \frac{\alpha}{x^2}y^{(n-2)} + \frac{\beta}{x^3}y^{(n-3)} + \ldots\right]. \end{aligned}\]

“Posant
\[\frac{d^nY}{dX^n} = n'\Sic{390}A_n, \quad \frac{d^ny}{dx^n} = n'\Sic{391}a_n, \quad \frac{1}{x} = \epsilon,\]
on a
\[A_n = (-1)^nx^{2n-1}[a_n + (n - 2)\epsilon a_{n-1} + \alpha'\epsilon^2a_{n-2} + \ldots].\]

“Soit une fonction \(f(A_0,\penalty300  A_1,\penalty300  \ldots,\penalty300  A_n)\) dont tous les termes soient de poids et de degré constants \(p\), \(\delta\); en supposant \(\epsilon\) infiniment petit, on aura
\[\begin{aligned} f(A_0, A_1, \ldots, A_n) &= (-1)^px^{2p-\delta}\left\{f(a_0, a_1, \ldots, a_n)\right. \\ & \quad \left. + \epsilon\left[-a_0\frac{\partial f}{\partial a_1} + 2a_2\Sic{392}\frac{\partial f}{\partial a_3} + 2a_3\frac{\partial f}{\partial a_4} + \ldots + (n - 2)a_{n-1}\frac{\partial f}{\partial a_n}\right]\right\}. \end{aligned}\]

“Donc, pour que \(f\) soit invariant pour la substitution considérée, il faut qu'on ait
\[a_2\frac{\partial f}{\partial a_3} + 2a_3\frac{\partial f}{\partial a_4} + 3a_4\frac{\partial f}{\partial a_5} + \ldots + (n - 2)a_{n-1}\frac{\partial f}{\partial a_n} = a_0\frac{\partial f}{\partial a_1}.\]

“En particulier, si \(f\) ne contient pas \(a_1\), ce qui est le cas des \emph{réciprocants purs}, on aura
\[a_2\frac{\partial f}{\partial a_3} + 2a_3\frac{\partial f}{\partial a_4} + \ldots + (n - 2)a_{n-1}\frac{\partial f}{\partial a_n} = 0.\]

\Right{\textsc{c.q.f.d.}”}
Ainsi, l'on voit qu'un invariant différentiel est en même temps réciprocant et sous-invariant; ce n'est nullement un mélange ou une combinaison de deux choses différentes, mais plutôt, pour ainsi dire, une personnalité seule et indivisible douée de deux natures tout à fait distinctes.

Afin de compléter la théorie, il faut démontrer la réciproque, c'est-à-dire que toute forme douée de ces deux natures est un réciprocant projectif. M. Halphen effectue cela en trouvant le développement complet de sa série et en faisant voir que, quand le coefficient de la première puissance de \(\epsilon\) disparaît, \NFolio{S4}{523}la même chose aura lieu pour tous les coefficients suivants. Voici notre méthode, à nous de l'effectuer.

Soit \(H\) une forme rationnelle et entière dont le terme principal (c'est-à-dire celui qui contient la plus haute puissance du terme le plus avancé) est \(Gh^i\). On suppose que le théorème à démontrer est vrai jusqu'à la lettre \(g\) incluse, et que \(VA\Sic{393} = 0\), \(\Omega H = 0\) sans que \(H\) soit projectif.

Alors évidemment \(VG = 0\), \(\Omega G = 0\) et \(G\), par hypothèse, sera projectif. Soit \(H'\) une puissance d'un protomorphe pour laquelle le terme principal est \(G'h^i\), alors, si \(H_1 = G'H - GH'\), \(G\), \(G'\), \(H'\) sont projectifs, mais \(H\) non projectif; donc, \(H_1\) (qui, comme \(H\), est anéanti par \(V\) et par \(\Omega\)) sera non projectif: de plus, dans \(H_1\) le degré du terme principal en \(h\) est abaissé. De la même manière on peut construire \(H_2\), \(H_3\), \(\ldots\) jusqu'à ce qu'on parvienne à une forme\Fn{Cette forme sera, en effet, le résultant de \(H\) et de la première puissance du protomorphe. Nous avons jugé inutile de dire dans le texte que \(G'\), comme \(G\), sera anéanti par \(V\) et par \(\Omega\) et conséquemment, par hypothèse, sera lui aussi projectif.} qui ne contient pas \(h\), laquelle possédera les mêmes caractères que \(H\), ce qui est impossible par hypothèse. Donc, si le théorème à démontrer est vrai pour un nombre quelconque donné de lettres, il sera vrai universellement: mais il est évidemment vrai pour la fonction \(a\) qui est le seul réciprocant à une lettre. Donc, si \(VI = 0\) et \(R\Sic{394}I = 0\), \(I\) est un réciprocant projectif, c'est-à-dire un invariant différentiel. Ce qui était à démontrer.

\UnitStart{46}{PAPER 46}{46. Sur l'équation différentielle d'une courbe d'ordre quelconque}
\NFolio{S4}{524}\PaperTitle{Sur l'équation différentielle d'une courbe d'ordre quelconque}
\SourceLine{\emph{Comptes Rendus}, \textsc{ciii}. (1886), pp. 408--411. Also, above, p. 492.}
\textsc{On} peut obtenir une solution directe et universelle de ce problème: \emph{Trouver l'équation différentielle d'une courbe de l'ordre \(n\)}, en représentant la fonction de l'équation (avec l'unité pour terme constant), soit \(U\) ou \((x, y, 1)^n\), sous la forme symbolique \(u^n\), où \(u = a + bx + y\). Alors, en mettant \(\left(\frac{d}{dx}\right)^n\Sic{395}y = y_r\), on aura
\[\frac{du}{dx} = b + y_1, \quad \frac{d^{i+1}u}{dx^{i+1}} = y_{i+1}\FnM{fr459}.\]\FnT{fr459}{On remarquera qu'avec cette notation toute fonction entière de \(u\) et \(\partial_xu\) représentera sans ambiguïté une quantité algébrique ordinaire, pourvu que l'on sache \emph{a priori} qu'elle doit être linéaire dans les coefficients de \(u^n\). C'est pourquoi dans le texte on est libre d'exprimer toute dérivée différentielle de \(U\) comme fonction de \(u\) et \(u'\).}

Égalons à zéro les dérivées de \(u^n\) des degrés \(n + 1\), \(n + 2\), \(\ldots\), \(\frac{(n + 1)(n + 2)}{2}\Sic{396}\); il en résultera \(\frac{n^2 + n}{2}\) équations entre lesquelles on peut éliminer le même nombre de coefficients, c'est-à-dire tous les coefficients en \(U\), sauf ceux qui ne contiennent nulle puissance de \(y\), lesquels ne paraîtraient pas dans les équations dont nous parlons.

Pour obtenir le déterminant qui correspond à ce système d'équations, remarquons que le théorème de Taylor donne immédiatement\Fn{Par \(\text{co}_r\) on sous-entend les mots “le coefficient de \(h^r\) dans.”}
\[\begin{aligned} \frac{1}{\Pi r}\partial_x^ru^n &= \text{co}_r\left(u + u'h + u''\frac{h^2}{1.2} + u'''\frac{h^3}{1.2.3} + \ldots\right)^n \\ &= \text{co}_r\left((u + u'h)^n + n . (u + u'h)^{n-1}V + n . \frac{n - 1}{2}(u + u'h)^{n-2}V^2 + \ldots\right), \end{aligned}\]
où l'on peut prendre
\[V = y_2\frac{h^2}{1.2} + y_3\frac{h^3}{1.2.3} + y_4\frac{h^4}{1.2.3.4} + \ldots,\]
ce qui suffit à résoudre le problème.

\NFolio{S4}{525}Pour cela, on considère toutes les dérivées de \(U\) comme fonctions linéaires des termes qui paraissent dans le développement de \((u, u', 1)^{n-1}\)\Fn{Ou plutôt les termes avec leurs coefficients numériques de \((u, u', 1)^n\), en omettant les \((n + 1)\) termes du degré \(n\).}.

Alors, en représentant par \(m . \mu\) le coefficient de \(h^m\) dans
\[\left(\frac{y^2}{1.2}\Sic{397}h^2 + \frac{y^3}{1.2.3}\Sic{398}h^3 + \ldots\right)^{\mu},\]
on trouvera, sans calcul algébrique aucun, que la \(q^{\text{ième}}\) ligne du déterminant cherché peut être prise sous la forme
\[\begin{aligned} & (1 + q).1 \quad (2 + q).1 \quad (2 + q).2 \quad (3 + q).1 \quad (3 + q).2 \quad (3 + q).3 \ldots \\ & \quad (n + q).1 \quad (n + q).2 \ldots (n + q).n. \end{aligned}\]

Par exemple, prenons le cas de \(n = 4\); le déterminant
\[\begin{matrix} 2.1 & 3.1 & 3.2 & 4.1 & 4.2 & 4.3 & 5.1 & 5.2 & 5.3 & 5.4 \\ 3.1 & 4.1 & 4.2 & 5.1 & 5.2 & 5.3 & 6.1 & 6.2 & 6.3 & 6.4 \\ 4.1 & 5.1 & 5.2 & 6.1 & 6.2 & 6.3 & 7.1 & 7.2 & 7.3 & 7.4 \\ 5.1 & 6.1 & 6.2 & 7.1 & 7.2 & 7.3 & 8.1 & 8.2 & 8.3 & 8.4 \\ 6.1 & 7.1 & 7.2 & 8.1 & 8.2 & 8.3 & 9.1 & 9.2 & 9.3 & 9.4 \\ 7.1 & 8.1 & 8.2 & 9.1 & 9.2 & 9.3 & 10.1 & 10.2 & 10.3 & 10.4 \\ 8.1 & 9.1 & 9.2 & 10.1 & 10.2 & 10.3 & 11.1 & 11.2 & 11.3 & 11.4 \\ 9.1 & 10.1 & 10.2 & 11.1 & 11.2 & 11.3 & 12.1 & 12.2 & 12.3 & 12.4 \\ 10.1 & 11.1 & 11.2 & 12.1 & 12.2 & 12.3 & 13.1 & 13.2 & 13.3 & 13.4 \\ 11.1 & 12.1 & 12.2 & 13.1 & 13.2 & 13.3 & 14.1 & 14.2 & 14.3 & 14.4 \end{matrix}\]
sera le premier membre de l'équation différentielle (disons le critérium différentiel) d'une courbe du quatrième degré.

Si l'on se borne aux termes contenus dans les six premières lignes et colonnes, on aura le critérium pour la cubique, et, en se bornant aux termes contenus dans les trois premières lignes et colonnes, celui pour la conique, ou plutôt ce critérium multiplié par \(2.1\), ce qui constitue un cas exceptionnel.

\(2.1\) lui-même, c'est-à-dire \(\frac{\partial_x^2y}{2}\), est naturellement le critérium pour la ligne droite. On remarquera que \(3.2\), \(4.3\), \(5.3\), \(5.4\), \(6.4\), \(7.4\) sont des combinaisons pour ainsi dire fictives, qui ont pour valeur zéro\Fn{Évidemment \(m . \mu\) est zéro quand \(m < 2\mu\).}. De même, en général, il y aura toujours des termes nuls dans les \((n - 1)\) premières lignes du critérium de la courbe de degré \(n\); au-dessous de la \((n - 1)^{\text{ième}}\) ligne, toutes les places seront remplies par des combinaisons qui correspondent à des non-zéros.

Quand \(n = 3\), en substituant pour \(\frac{y''}{1.2}\), \(\frac{y'''}{1.2.3}\), \(\frac{y^{\text{IV}}}{1.2.3.4}\), \(\ldots\) les lettres \(a\), \(b\), \(c\), \(\ldots\), on retombe sur la formule trouvée pour la cubique par M. Samuel \NFolio{S4}{526}Roberts (voir \emph{Mathematical Questions from the Educational Times}, t. \textsc{x}. p. 47)\Fn{Ce travail a été cité et reproduit dans le \emph{Philosophical Magazine} de février 1886, par M. Muir, qui y construit pour ainsi dire le tableau du calcul dont M. Roberts avait déjà fait le procès-verbal.}, c'est-à-dire la même matrice que celle donnée par M. Roberts, mais avec ses colonnes autrement présentées.

On voit immédiatement que le degré du critérium pour une courbe du \(n^{\text{ième}}\) ordre sera \(\frac{n(n + 1)(n + 2)}{6}\) et, par un calcul facile, que son poids sera \(\frac{(n - 1)n(n + 1)(n + 2)}{8} + \frac{n(n + 1)(n + 2)}{3}\)\Fn{Car le degré sera la somme de \(n\) termes de la série \(1 + 3 + 6 + \ldots\), c'est-à-dire \(\frac{n(n + 1)(n + 2)}{6}\), et le poids, moins deux fois le degré, la somme de \(n\) termes de la série \[0 + (2 + 1) + (5 + 4 + 3) + (9 + 8 + 7 + 6) + \ldots\] ou bien de \(\frac{n^2 + n - 2}{2}\) termes de la progression naturelle \(1 + 2 + 3 + 4 + 5 + \ldots\), c'est-à-dire \[\frac{n^2 + n - 2}{2}\frac{n^2 + n}{4}.\]}. Ce dernier nombre suppose que le poids de \(d_x^iy\) est compté comme \(i\). Dans le calcul des réciprocants, on le compte toujours comme étant \(i - 2\) et, en faisant cette réduction, le poids devient tout simplement \(\frac{(n - 1)n(n + 1)(n + 2)}{8}\).

M. Halphen nous a appris que les formules qu'il a données dans son Mémoire intitulé: \emph{Recherches des points d'une courbe algébrique plane}, etc. (\emph{Journal de Mathématiques}, \(3^{\text{e}}\) série, t. \textsc{ii}. pp. 373, 374 et 400; 1876) fournissent un moyen pour calculer le degré et le poids du critérium \(n^{\text{ième}}\) et conduisent aux mêmes résultats que ceux donnés ci-dessus. Dans le cas de la conique, le déterminant, comme nous l'avons dit, se divise par \(y''\), de sorte que son poids-degré s'abaisse et, au lieu d'être \(3.4\), devient \(3.3\); en effet, c'est la forme bien connue \(a^2d - 3abc + 2b^3\), trouvée par Monge.

\UnitStart{47}{PAPER 47}{47. Sur une extension d'un théorème de Clebsch relatif aux courbes du quatrième degré}
\NFolio{S4}{527}\PaperTitle{Sur une extension d'un théorème de Clebsch relatif aux courbes du quatrième degré}
\SourceLine{\emph{Comptes Rendus}, \textsc{cii}. (1886), pp. 1532--1534.}
\textsc{En} appliquant un terme quelconque du développement de
\[(\delta_x, \delta_y, \delta_z, \ldots)^{\eta}\]
au quantic \((x,\penalty300  y,\penalty300  z,\penalty300  \ldots)^{2\eta}\), on obtient autant de fonctions de degré \(\eta\) qu'il y a de termes dans chaque fonction. L'ensemble de leurs coefficients peut donc être regardé comme la matrice d'un déterminant auquel nous donnerons le même nom de \emph{catalecticant}, dont on fait usage dans le cas des formes binaires.

On voit très aisément que la matrice catalectique, pour une puissance d'une fonction linéaire de variables, possède cette propriété que chaque déterminant mineur du second ordre qu'elle contient s'évanouit. Conséquemment, deux colonnes quelconques d'une telle matrice, associées à d'autres colonnes arbitraires, en nombre suffisant pour former une matrice carrée nouvelle, feront s'évanouir le déterminant de cette dernière.

Or la matrice catalectique d'une somme de puissances de fonctions linéaires des mêmes variables est la somme des matrices qui appartiennent à chacune prise séparément; donc, comme conséquence immédiate de cette propriété dont nous avons parlé, si le nombre de ces matrices est moindre que l'ordre de chacune, le déterminant de leur somme s'évanouira, car il pourra être résolu dans une somme de déterminants dont chacun aura la valeur zéro\Fn{S'il y a \(n\) matrices, chacune de l'ordre \(N\) (de sorte que \(N\) est le nombre des colonnes dans chaque matrice), on associera à volonté la première colonne d'une quelconque des \(n\) matrices avec la seconde, avec la troisième, etc. colonne, prises ou dans la même ou dans aucune autre matrice, en sorte que le nombre des nouvelles matrices partielles sera \(n^N\). Il est évident que, \(N\) étant par hypothèse plus grand que \(n\), deux colonnes \emph{au moins} de chaque matrice ainsi formée appartiendront à une même matrice fondamentale, c'est-à-dire à la matrice catalectique d'une puissance d'une fonction linéaire des variables. Voilà la raison pour laquelle chacun des \(n^N\) déterminants partiels est égal à zéro.}.

\NFolio{S4}{528}(1) Prenons deux variables. Le catalecticant sera de l'ordre \(\eta + 1\); on retrouve ainsi cette règle bien connue, et qui ne contient rien d'exceptionnel ni de paradoxal: pour qu'une forme binaire d'ordre \(2\eta\) soit équivalente à la somme de \(\eta\) puissances de fonctions linéaires, il faut que le catalecticant de la forme soit nul.

(2) Prenons trois variables et faisons \(\eta = 2\): l'ordre du déterminant catalectique de \((ax + by + cz)^4\) étant 6, le catalecticant de
\[\sum_{\theta=5}^{\theta=1} (a_{\theta}x + b_{\theta}y + c_{\theta}z)^4 = 0.\]

Cela donne le théorème de Clebsch, à savoir que le premier membre de l'équation d'une courbe du quatrième degré n'est pas, en général, exprimable en une somme de cinq puissances de fonctions linéaires des variables.

(3) Prenons cinq variables, en faisant encore \(\eta = 2\). L'ordre du déterminant catalectique \((ax + by + cz + dt + eu)^4\) étant 15, le catalecticant de
\[\sum_{\theta=14}^{\theta=1} (a_{\theta}x + b_{\theta}y + c_{\theta}z + d_{\theta}t + e_{\theta}u)^4\]
s'évanouit.

Or \(5 \times 14 = 70\), ce qui est justement le nombre \(\frac{5.6.7.8}{1.2.3.4}\) des coefficients de \((x,\penalty300  y,\penalty300  z,\penalty300  t,\penalty300  u)^4\).

On arrive ainsi à cette conclusion nouvelle, et un peu paradoxale, que l'équation d'une hypersurface du quatrième degré, bien que contenant le même nombre de constantes que la somme de 14 puissances biquadratiques de fonctions linéaires des variables, ne peut pas en général être exprimée comme une telle somme; car, pour que cela fût possible, il faudrait que le catalecticant de l'hypersurface s'évanouît.

(4) Prenons encore \(\eta = 2\), et considérons la somme de 9 puissances quatrièmes de fonctions linéaires de \(x\), \(y\), \(z\), \(t\). Le catalecticant de cette somme sera de l'ordre 10 et, conséquemment, zéro.

Donc le premier membre de l'équation d'une surface du quatrième degré qui ne contient que 35 constantes ne peut pas en général être mis sous la forme d'une somme de 9 puissances de fonctions linéaires des variables, quoique cette somme contienne 36 constantes disponibles.

Ce résultat pour les surfaces est, on le voit, un peu plus \emph{paradoxal}, en apparence, que le théorème de Clebsch, sur les courbes du quatrième degré, quoiqu'en effet il n'y ait aucun paradoxe, ni dans l'un ni dans l'autre de ces théorèmes, pour ceux qui sont convaincus qu'on ne doit jamais se fier, sans contrôle, aux conclusions apparentes, fournies par la comparaison numérique de constantes.

\UnitStart{50}{PAPER 50}{50. Sur une découverte de M. James Hammond relative à une certaine série de nombres qui figurent dans la théorie de la transformation Tschirnhausen}
\NFolio{S4}{550}\PaperTitle{Sur une découverte de M. James Hammond relative à une certaine série de nombres qui figurent dans la théorie de la transformation Tschirnhausen}
\SourceLine{\emph{Comptes Rendus}, \textsc{civ}. (1887), pp. 1228--1231.}
\textsc{On} peut se proposer le problème suivant:

\emph{Étant donné un quantic, le faire disparaître en exprimant chaque variable comme une fonction linéaire et homogène de deux variables.}

Si le nombre des variables dans le quantic est suffisamment grand, quel que soit son degré \(n\), ce problème peut s'effectuer au moyen d'un système auxiliaire d'équations, tel que pour résoudre le système on n'aura jamais occasion de résoudre une équation d'un degré supérieur à \(n\).

En nommant \(N\) le nombre minimum des variables nécessaire pour que cela soit possible, cette question se présente: \emph{trouver la valeur de \(N\) pour une valeur donnée de \(n\).}

Par exemple, pour \(n=2\), on voit bien que \(N\) est 4.

Pour \(n=3\), on peut démontrer que \(N\) est 6; pour \(n=4\), \(N=11\), etc.

Mais on peut imposer une condition plus rigoureuse sur le caractère du système auxiliaire d'équations qui aura l'effet d'augmenter la valeur minimum \(N\). On peut exiger que le type du système auxiliaire d'équations sera \emph{le plus simple possible} ou, comme je préfère le dire, sera d'\emph{un poids minimum}. Le poids d'une équation dépend seulement de son degré \(i\) et peut être pris égal à \(\rho^i\), où \(\rho\) est une constante indéfiniment grande. De plus, le poids d'un système d'équations peut être défini comme étant la somme des poids des équations individuelles qu'il contient.

On a ainsi un criterium exact pour déterminer lequel des deux systèmes a son poids inférieur à celui d'un autre; le terme \emph{poids minimum} devient exempt de toute ambiguïté, et l'on comprend ce que veut dire le système d'équations le plus simple d'un nombre quelconque de tels systèmes.

\NFolio{S4}{551}Avec la première définition de \(N\), ses valeurs successives seront
\[3,\quad 4,\quad 6,\quad 11,\quad 45,\quad 906,\quad 409182,\quad 83762797735,\quad \ldots.\]

En imposant la condition la plus rigoureuse, on obtient la série moins transcendante
\[3,\quad 4,\quad 6,\quad 12,\quad 48,\quad 924,\quad 409620,\quad 83763206256,\quad \ldots\]
que je nommerai \(E_0\), \(E_1\), \(E_2\), \(E_3\), \(\ldots\).

En diminuant ces derniers chiffres de l'unité, on trouve la série de nombres
\[2,\quad 3,\quad 5,\quad 11,\quad 47,\quad 923,\quad 409619,\quad 83763206255,\quad \ldots,\]
dont les six premiers ont été calculés par Hamilton (voir \emph{Report of 6th Meeting of British Association}, pp. 346--7, 1837).

Hamilton a, en effet, montré que le degré d'une équation algébrique, étant pris successivement égal à 2, 3, 5, 11, 47, \(\ldots\), on peut, par la méthode dite \emph{de Tschirnhausen}, la transformer dans une autre où 1, 2, 3, 4, 5, \(\ldots\) termes consécutifs, après le premier, manquent, sans avoir occasion de résoudre aucune équation au-dessus des degrés 1, 2, 3, 4, 5, \(\ldots\) respectivement.

J'ajoute que le système d'équations auxiliaires, auquel on parvient par la méthode qu'il emploie, sera \emph{du type le plus simple possible}. Si, pour ôter \(i\) termes consécutifs, on voulait se borner à la seule condition de n'avoir pas à résoudre une équation au-dessus du degré \(i\), alors, au lieu des nombres 2, 3, 5, 11, 47, \(\ldots\), on aurait les nombres plus transcendants 2, 3, 5, 10, 44, \(\ldots\). C'est la série 2, 3, 5, 11, 47, \(\ldots\) que je nomme les \emph{nombres de Hamilton}, et que je désigne par \(H_0\), \(H_1\), \(H_2\), \(H_3\), \(H_4\), \(\ldots\). Pour les obtenir (ou plutôt leurs différences) par la méthode de Hamilton, on a besoin de construire un triangle de chiffres (\emph{voir} mon Mémoire dans le \emph{Journal de Kronecker}, t. \textsc{c}. p. 477).

Mon collaborateur, M. James Hammond, a trouvé un très beau théorème pour déduire les \(N\) immédiatement et successivement les uns des autres, sans introduire de nombres étrangers.

En se servant de \(\beta_r(q)\) pour représenter \(\frac{q(q-1)\ldots(q-r+1)}{1.2\ldots r}\), il a trouvé la formule vraiment remarquable
\[H_i=2+\beta_2(H_{i-1})-\beta_3(H_{i-2})+\beta_4(H_{i-3})-\ldots.\]

A ce théorème, j'ajoute comme corollaire une formule qui se rapporte à la série de nombres \(E\) (qui ne sont autre chose que les nombres \(H\), augmentés chacun de l'unité), qui est bonne pour toutes les valeurs de \(r\) supérieures à l'unité,
\[\beta_0(E_r)-\beta_1(E_{r-1})+\beta_2(E_{r-2})-\ldots+(-)^r\beta_r(E_0)=0,\]
c'est-à-dire
\[E_{r-1}=1+\beta_2(E_{r-2})-\beta_3(E_{r-3})+\ldots+(-)^r\beta_r(E_0).\] \NFolio{S4}{552}Par exemple,
\[\begin{aligned} & 1-\frac{4}{1}+\frac{3.2}{1.2}=0, \\ & 1-\frac{6}{1}+\frac{4.3}{1.2}-\frac{3.2.1}{1.2.3}=0, \\ & 1-\frac{12}{1}+\frac{6.5}{1.2}-\frac{4.3.2}{1.2.3}=0, \\ & 1-\frac{48}{1}+\frac{12.11}{1.2}-\frac{6.5.4}{1.2.3}+\frac{4.3.2.1}{1.2.3.4}=0, \\ & 1-\frac{924}{1}+\frac{48.47}{1.2}-\frac{12.11.10}{1.2.3}+\frac{6.5.4.3}{1.2.3.4}=0. \end{aligned}\]

C'est par la méthode de fonctions génératrices que M. Hammond a réussi à établir cette échelle de relation entre les nombres de Hamilton, lequel évidemment n'avait pas le moindre soupçon de l'existence d'une échelle pareille.

Si l'on prend les différences des nombres de Hamilton, on obtient la série 1, 2, 6, 36, 876, \(\ldots\), qu'on peut nommer \(h_1\), \(h_2\), \(h_3\), \(h_4\), \(h_5\), \(\ldots\). On savait déjà par démonstration que \(h_{i+1}\div h_i^2\) est plus grand que \(\frac{1}{2}\) pour toute valeur finie de \(i\) et avec certitude morale que ce rapport devient \(\frac{1}{2}\) quand \(i\) est infini. Avec la formule de M. Hammond, on peut donner une démonstration rigoureuse de ce dernier fait et en même temps établir ce nouveau théorème: \emph{\(H_{i+1}\div H_i^2\) est plus petit que \(\frac{1}{2}\) pour toute valeur de \(i\) finie et plus grande que l'unité, et égal à \(\frac{1}{2}\) quand \(i\) est infini.}

\UnitStart{52}{PAPER 52}{52. Sur les nombres dits de Hamilton}
\NFolio{S4}{585}\PaperTitle{Sur les nombres dits de Hamilton}
\SourceLine{\emph{Compte Rendu de l'Assoc. Française} (\emph{Toulouse}), 1887, pp. 164--168.}
\textsc{Considérons} ce tableau formé en bas par un procédé qui à peu près s'explique de soi-même:
\[\begin{array}{cccccccc} 1 & 0 & 0 & 0 & 0 & 0 & 0 & \ldots. \\ \hline & 1 & 1 & 1 & 1 & 1 & 1 & \ldots. \\ \hline & & 2 & 3 & 4 & 5 & 6 & \ldots. \\ & & 1 & 5 & 9 & 14 & 20 & \ldots. \\ \hline & & & 6 & 15 & 29 & 49 & \ldots \\ & & & 5 & 21 & 50 & 89\Sic{416} & \ldots \\ & & & 4 & 26 & 76 & 175 & \ldots \\ & & & 3 & 30 & 106 & 231\Sic{417} & \ldots \\ & & & 2 & 33 & 139 & 420 & \ldots \\ & & & 1 & 35 & 174 & 594 & \ldots \\ \hline & & & & 36 & 210 & 804 & \ldots \\ & & & & . & . & . & \ldots \\ & & & & . & . & . & \ldots \end{array}\]

Ce tableau peut être étendu indéfiniment.

On voit qu'il se divise en étages et que les nombres initiaux des premières lignes de ces étages sont:
\[1, 1, 2, 6, 36.\]

En les additionnant et en ajoutant l'unité aux sommes, on obtient les nombres 2, 3, 5, 11, 47 \(\ldots\).

Ces nombres sont ce que j'appelle les nombres de Hamilton qui a trouvé les nombres 11, 47, et encore le nombre qui vient après 47, c'est-à-dire 923, dans un rapport qu'il a publié dans les \emph{Reports of the British Association} 1836, sur la méthode de Jerrard pour réduire les équations du cinquième degré, méthode qui remonte, en effet, à Bring, professeur à Lund, qui l'a publié dans un opuscule en 1786 qui restait inconnu ou oublié. De même qu'on peut ôter 3 termes d'une équation dont le degré est au moins 5 sans résoudre aucune équation d'un degré supérieur à 3, de même aussi on peut \NFolio{S4}{586}ôter 4 termes d'une équation dont le degré est au moins 11 sans résoudre des équations d'un degré supérieur à 4; 5 termes d'une équation dont le degré est au moins 47 sans résoudre des équations d'un degré supérieur à 5 et ainsi de suite.

Mais il est nécessaire d'avertir ici que la même chose aura lieu pour des équations de degrés moindres, en général, que ceux fournis par les nombres de Hamilton. En effet, au lieu de 11, 47, 923 \(\ldots\) on peut substituer 10, 44, 905 \(\ldots\): mais le système d'équations résolvantes deviendra plus compliqué quand on fait cette diminution du degré minimum. Ainsi, par exemple, il est bien vrai que pour ôter 4 termes à une équation du degré 10, le système d'équations à résoudre ne contiendra nulle équation d'un degré supérieur à 4: mais il y aura 3 équations de ce degré à résoudre tandis que quand l'équation donnée est du degré 11 ou plus haut que 11, on n'aura à résoudre (en combinaison bien entendu avec des équations cubiques quadratiques et linéaires) qu'une seule équation biquadratique au lieu de trois: et ainsi en général.

Pour trouver les nombres de Hamilton, mon coadjuteur, M. Hammond a trouvé une échelle de relation d'une simplicité merveilleuse.

On peut former avec les lignes successives du tableau les fonctions
\[\begin{array}{rcl} 1 + 0x + 0x^2 + 0x^3 + 0x^4 \ldots & \text{disons} & F_0 \text{ (qui en effet est l'unité).} \\ x + x^2 + x^3 + x^4 \ldots & \text{”} & F_1 \\ 2x^2 + 3x^3 + 4x^4 \ldots & \text{”} & F_2 \\ x^2 + 5x^3 + 9x^4 \ldots & \text{”} & {}^1F_2 \\ 6x^3 + 15x^4 \ldots & \text{”} & {}^2F_2 = F_3 \\ 5x^3 + 21x^4 \ldots & \text{”} & {}^1F_3 \\ 4x^3 + 26x^4 \ldots & \text{”} & {}^2F_3 \\ 3x^3 + 30x^4 \ldots & \text{”} & {}^3F_3 \\ 2x^3 + 35\Sic{418}x^4 \ldots & \text{”} & {}^4F_3 \\ x^3 + 35x^5\Sic{419} \ldots & \text{”} & {}^5F_3 \\ 36x^5\Sic{420} \ldots & \text{”} & {}^6F_3 = F_4 \end{array}\]
et ainsi de suite.

Donnons à 1, 1, 2, 6, 36 \(\ldots\) les noms \(a_0\), \(a_1\), \(a_2\), \(a_3\), \(a_4\) \(\ldots\) alors il est facile à voir qu'en général \({}^n\Sic{421}F_n = F_{n+1}\); mais aussi on voit que
\[{}^{i+1}F_n = (1 - x)^{-1}\,{}^iF_n - x^n.\]

Donc
\[\begin{aligned} F_{n+1} - (1 - x)^{-a_n} . F_n &= - x^n\{1 + (1 - x)^{-1} + (1 - x)^{-2} + \ldots + (1 - x)^{-a_n+1}\} \\ &= x^{n-1}\{(1 - x) - (1 - x)^{-a_n+1}\}. \end{aligned}\]

Faisons \(a_0 + a_1 + a_2 + \ldots + a_n = S_{n+1}\) alors en multipliant l'équation par \((1 - x)^{S_{n+1}}\), on obtient:
\[(1 - x)^{S_{n+1}} . F_{n+1} - (1 - x)^{S_n} . F_n = x^n\Sic{422}(1 - x)^{S_{n+1}+1} - x^n\Sic{423}(1 - x)^{S_{n+1}}\Sic{424}.\]

\NFolio{S4}{587}Cette équation qui existe pour toutes les valeurs \(S_n\) jusqu'à \(S_1\) exclusif reste vraie comme identité même pour \(S_0\) si on met \(S_0 = 0\). Alors en donnant à \(n\) toutes les valeurs depuis \(n - 1\) jusqu'à 0 inclusivement et en faisant la sommation des équations ainsi formées, on obtient facilement:
\[\begin{aligned} & (1 - x)^{S_n}F_n - 1 + x^{-1}(1 - x) - x^{n-1}(1 - x)^{S_n+1} \\ &\quad = x^{n-2}(1 - x)^{S_n+2} + x^{n-3}(1 - x)^{S_{n-1}+2} + x^{n-n}(1 - x)^{S_{n-n}+2}\Sic{425} + \ldots. \end{aligned}\]

Si dans cette équation on compare les coefficients de \(x^n\) en se rappelant que le coefficient de \(x^n\) en \(F_n\) est \(a_n\), c'est-à-dire \(S_{n+1} - S_n\), et que \(S_n + 1\) est le nombre \(n^{\text{me}}\) de M. Hamilton, de sorte que \(S_n + 2\) que je nommerai \(E_n\) est ce nombre augmenté de l'unité, on trouve:
\[E_{n+1} = 1 + E_n . \frac{E_n - 1}{2} - \frac{E_{n-1}(E_{n-1} - 1)(E_{n-1} - 2)}{2.3} + \ldots\]
formule de relation entre les nombres de Hamilton qu'on peut écrire sous la forme symétrique
\[1 - (E_n)_1 + (E_{n-1})_2 - (E_{n-2})_3 \ldots = 0.\]

En augmentant les nombres de Hamilton de l'unité, on obtient pour \(E\) les valeurs successives
\[3, 4, 6, 12, 48, 924\]
qu'on trouve très facilement par la formule de la relation donnée.

Ainsi par exemple:
\[\begin{array}{ccccccccrcr} \frac{3.2}{2} & & & & & & & = & 4 - 1 & = & 3 \\ \frac{4.3}{2} & - & \frac{3.2.1}{1.2.3} & & & & & = & 6 - 1 & = & 5 \\ \frac{6.5}{2} & - & \frac{4.3.2}{1.2.3} & & & & & = & 12 - 1 & = & 11 \\ \frac{12.11}{2} & - & \frac{6.5.4}{1.2.3} & + & \frac{4.3.2.1}{1.2.3.4} & & & = & 48 - 1 & = & 47 \\ \frac{48.47}{2} & - & \frac{12.11.10}{1.2.3} & + & \frac{6.5.4.3}{1.2.3.4} & & & = & 924 - 1 & = & 923 \\ \frac{924.923}{2} & - & \frac{48.67.44}{2.3}\Sic{426} & + & \frac{12.11.10.9}{1.2.3.4} & - & \frac{6.5.4.3.2}{1.2.3.4.5} & = & 409620 - 1 & = & 409619. \end{array}\]

Les nombres de Hamilton ainsi calculés sont:
\[2, 3, 5, 11, 47, 923, 409619, 83763206255 \ldots\]
où comme première approximation asymptotique on peut remarquer que si \(u_x\) est le nombre de rang \(x\), \(u_{2+1} \div u_2^2\Sic{427}\) devient de plus en plus près de \(\delta\Sic{428}\) mais toujours moindre que l'unité quand \(x\) croît indéfiniment.

Telle est la formule bien remarquable trouvée par M. Hammond, dont j'ai un peu simplifié et abrégé la démonstration.

Un travail sur les nombres de Hamilton, fait par M. Hammond et moi-même va prochainement paraître dans les \emph{Philosophical Transactions}.

\UnitStart{55}{PAPER 55}{55. Sur les nombres parfaits}
\NFolio{S4}{604}\PaperTitle{Sur les nombres parfaits}
\SourceLine{\emph{Comptes Rendus}, \textsc{cvi}. (1888), pp. 403--405.\Fn{See also below, p. 615.}}
\textsc{Existe-t-il} des nombres parfaits impairs? C'est une question qui reste indécise.

Dans un article intéressant de M. Servais, paru dans le journal \emph{Mathesis} en octobre 1887, on trouve cette proposition qu'\emph{un nombre parfait\Sic{438}} (\emph{s'il y en a}) \emph{qui ne contient que trois facteurs premiers distincts est nécessairement divisible par} 3 \emph{et} 5. Je vais démontrer ici qu'un tel nombre n'existe pas, au moyen d'un genre de raisonnement qui m'a fourni aussi une démonstration de ce théorème qu'\emph{il n'existe pas de nombre parfait\Sic{439} qui contienne moins de six facteurs premiers distincts.}

On voit facilement que la somme de la série géométrique
\[1 + c + c^2 + \ldots + c^i,\]
où \(c\) est impair, sera elle-même paire quand \(i\) est impair; de plus, quand \(i\) est pair, cette somme sera toujours paire\Sic{440}, mais impairement paire seulement dans le cas où \(c \equiv i \equiv 1\ (\text{mod } 4)\).

Donc, si un nombre parfait impair est de la forme \(p^iq^jr^k \ldots\), (\(p\), \(q\), \(r\), \(\ldots\) étant des nombres premiers distincts), tous les indices \(i\), \(j\), \(k\), \(\ldots\) doivent être pairs à l'exception d'un seul, soit \(i\), lequel, de même que sa base \(p\), sera congru à 1 par rapport au module 4; car on doit avoir
\[\int p^i \int q^j \int r^k \ldots = 2p^iq^jr^k \ldots,\]
\(\int x^i\) représentant \(1 + x + \ldots + x^i\), c'est-à-dire \(\frac{x^{i+1} - 1}{x - 1}\).

Ainsi, on voit qu'un nombre parfait impair (si un tel nombre existe) sera de la forme
\[M^2(4q + 1)^{4k+1},\]
\(4q + 1\) étant un nombre premier qui ne divise pas \(M\).

\NFolio{S4}{605}Comme corollaire, on peut déduire qu'aucun nombre parfait impair ne peut être divisible par 105; en effet, soit un tel nombre
\[3^{2i}5^x7^{2k} \ldots,\]
on aura
\[\frac{\int 3^{2i} \int 5^x \int 7^{2k}}{3^{2i}5^x7^{2k}} \Egt\left(1 + \frac{1}{3} + \frac{1}{3^2}\right)\left(1 + \frac{1}{5}\right)\left(1 + \frac{1}{7} + \frac{1}{7^2}\right);\]
c'est-à-dire \(\Egt\frac{2.13.19}{5.49}\), c'est-à-dire \(\frac{494}{245}\); qui est plus grand que 2.

Remarquons qu'en général, si \(p^iq^jr^k \ldots\) est un nombre parfait, il fait\Sic{441} que \(\frac{p^{i+1}}{p^i(p - 1)}\frac{q^{j+1}}{q^j(q - 1)} \ldots\), c'est-à-dire \(\frac{p}{p - 1}\frac{q}{q - 1}\frac{r}{r - 1} \ldots\), soit plus grand que 2.

Ainsi, à moins que le plus petit des éléments \(p\), \(q\), \(r\), \(\ldots\) ne soit\Sic{442} plus grand que 3, on doit avoir
\[\frac{5}{4}\frac{7}{6}\frac{11}{10}\frac{13}{12}\frac{17}{16}\frac{19}{18} \ldots > 2;\]
mais en ne dépassant pas 19, ce produit est moindre que 1,94963. Conséquemment le nombre des éléments, dans ce cas, doit être 7, au moins. Puisque \(1,95 \times \left(1 + \frac{1}{40}\right) < 2\), on voit immédiatement que, si un nombre parfait à 7 éléments parmi lesquels 3 ne figurent\Sic{443} pas existe, le septième élément ne pourrait pas dépasser 37.

Passons au cas de 3 éléments 3, \(q\), \(r\) d'un nombre parfait impair. Puisque \(\frac{3}{2}\frac{7}{6}\frac{11}{10} = \frac{231}{120} < 2\), on voit que \(3^i7^j11^k\), et à plus forte raison \(3^ip^jq^k\), où \(p\), \(q\) sont des nombres quelconques autres que 3 ou 5, ne peut être un nombre parfait.

Supposons donc que 3, 5, \(q\) sont les éléments d'un nombre parfait: puisque \(\frac{3}{2}\frac{5}{4}\frac{17}{16} = \frac{255}{128} < 2\), on voit que \(q\) ne peut être ni 17, ni un nombre quelconque plus grand que 17. Donc \(q = 11\) ou \(q = 13\); car nous avons vu que 3, 5, 7 ne peuvent jamais se trouver réunis comme éléments d'un nombre parfait quelconque.

(1) Soient 3, 5, 13 les éléments. L'indice de 13 ne peut pas être impair, car alors le nombre \(\int 13^{2i+1} = \frac{13^{2i+2} - 1}{13 - 1}\) contiendrait le facteur 7, et 7 devrait être un des éléments. Il s'ensuit que \((3^{2i+1} - 1)(13^{2j+1} - 1)\) devrait contenir 5; mais, par rapport au module 5, une puissance impaire quelconque de 3 ou 13 est congrue à 3 ou à 2. Donc la combinaison 3, 5, 13 est inadmissible.

\NFolio{S4}{606}(2) Soient 3, 5, 11 les éléments.

L'indice de 5 doit être de la forme \(4j + 1\); mais, si \(j > 0\),
\[\int 5^{4j+1} = \frac{5^{4j+2} - 1}{5 - 1}\]
contiendra les trois nombres impairs premiers entre eux
\[\frac{5^{2j+1} - 1}{5 - 1}, \frac{5^{2j+1} + 1}{5 + 1}, \frac{5 + 1}{2}.\]
Conséquemment, il y aura au moins trois autres éléments en plus de 5, ce qui est inadmissible: donc le nombre sera de la forme \(3^{2i}5\,11^{2k}\).

Donc \((1 + 5)(11^{2k+1} - 1)\) doit contenir 9, ce qui est impossible; car \(11^{2k+1} \equiv 2\ (\text{mod } 3)\).

Ainsi, on voit qu'un nombre\Sic{444} impair avec 3 éléments seulement ne peut exister.

Quant aux nombres parfaits pairs, Euclide a démontré que \(2^n \int 2^n\), c'est-à-dire \(2^n(2^{n+1} - 1)\), est un nombre parfait pourvu que \(2^{n+1} - 1\) soit un nombre premier. Mais on doit à Euler la seule preuve que je connaisse de la proposition réciproque qu'\emph{il n'existe pas de nombres pairs parfaits autres que ceux d'Euclide.}

\UnitStart{56}{PAPER 56}{56. Sur une classe spéciale des diviseurs de la somme d'une série géométrique}
\NFolio{S4}{607}\PaperTitle{Sur une classe spéciale des diviseurs de la somme d'une série géométrique}
\SourceLine{\emph{Comptes Rendus}, \textsc{cvi}. (1888), pp. 446--450.}
\textsc{En} l'honneur du grand et surprenant Fermat, dont j'ai vu avec une émotion indicible gravés sur le buste au musée de Toulouse les mots qui lui étaient adressés par Blaise Pascal: “Au plus grand homme de l'Europe,” je me propose de nommer la fonction fondamentale de la haute Arithmétique \(\Theta^M - 1\) le \emph{fermatien} à la \emph{base} \(\Theta\) et à l'\emph{indice \(M\).}

De plus, je nommerai la fonction \(\frac{\Theta^M - 1}{\Theta - 1}\), qui n'est autre chose que la somme d'une série géométrique dont la raison est un entier, le \emph{fermatien réduit.} \(M\) (bien entendu) est un entier positif quelconque, mais \(\Theta\) un entier positif ou \emph{négatif.}

Les nombres premiers qui divisent un nombre quelconque, je les nomme ses \emph{éléments.}

On sait, d'après Euler, que tout diviseur d'un fermatien sera de la forme \(x\mu + 1\), où \(\mu\) est \(M\) ou bien un diviseur quelconque de \(M\). Parmi ces diviseurs, il y a une classe toute spéciale qui correspond aux cas de \(\mu = 1\) et de \(\mu = - 1\). Le caractère spécial de ces diviseurs du fermatien, c'est qu'ils doivent nécessairement être (comme on verra immédiatement) en même temps diviseurs de son indice. Je remarque préalablement que, \(\Theta^{p^\alpha} - 1\) (où \(p\) est un nombre premier) étant, par rapport au module \(p\), congru à \(\Theta - 1\), afin que ce fermatien contienne \(p\), il faut que \(\Theta - 1\) le contienne.

(1) Soit \(M = p\) un nombre premier \emph{impair}: je dis que le fermatien réduit \(\frac{\Theta^p - 1}{\Theta - 1}\) contiendra \(p\), mais non pas \(p^2\). Car, en mettant \(\Theta = kp + 1\), on voit que le fermatien réduit \(\frac{\Theta^p - 1}{\Theta - 1}\), envisagé comme la somme d'une série géométrique, sera congru par rapport au module \(p^2\) à \(p + k\frac{p^2 - p}{2}p\), c'est-à-dire à \(p\).

\NFolio{S4}{608}(2) Soit \(M\) la puissance d'un nombre premier impair \(p^\alpha\). En supposant toujours que \(\Theta - 1\) contient \(p\), \(\Theta^x - 1\) le contiendra.

Conséquemment, puisque \(\frac{\Theta^{p^\alpha} - 1}{\Theta - 1} = \frac{\Theta^{p^\alpha} - 1}{\Theta^{p^{\alpha-1}} - 1}\frac{\Theta^{p^{\alpha-1}} - 1}{\Theta^{p^{\alpha-2}} - 1} \ldots \frac{\Theta^p - 1}{\Theta - 1}\), il suit comme conséquence de ce qui précède que \(\frac{\Theta^{p^\alpha} - 1}{\Theta - 1}\) sera divisible par \(p^\alpha\), mais non pas par \(p^{\alpha+1}\).

(3) Soit \(M = Np^\alpha\), où \(N\) est premier à \(p\); on a
\[\frac{\Theta^{Np^\alpha} - 1}{\Theta - 1} = \frac{\Theta^{Np^\alpha} - 1}{\Theta^N - 1}\frac{\Theta^N - 1}{\Theta - 1};\]
le premier facteur peut être envisagé comme fonction de \(\Theta^N\) et par le cas précédent sera divisible par \(p^\alpha\), mais non pas par \(p^{\alpha+1}\). Le second facteur, envisagé comme la somme d'une série géométrique, sera congru à \(N\) par rapport à \(p\) (quel que soit \(N\) pair ou impair) et conséquemment ne contiendra pas \(p\). Donc \(\frac{\Theta^{Np^\alpha} - 1}{\Theta - 1}\) sera divisible par \(p^\alpha\), mais non par \(p^{\alpha+1}\).

Ainsi, si \(p\) est un élément quelconque impair de \(\Theta - 1\) et \(p^\alpha\) la plus haute puissance de \(p\) contenu dans \(M\), le fermatien réduit \(\frac{\Theta^M - 1}{\Theta - 1}\) contiendra \(p^\alpha\), mais ne contiendra pas \(p^{\alpha+1}\) et, comme conséquence particulière, ne contiendra nul élément de \(\Theta - 1\) qui n'est pas un diviseur de \(M\).

On peut aussi supposer que \(\Theta - 1\) contient chaque élément de \(M\), et l'on obtient le théorème suivant:

\emph{Un fermatien réduit à indice impair, dont le dénominateur est divisible par chaque élément de son indice, sera lui-même divisible par cet indice, et de plus le quotient qui résulte de la division de l'une de ces quantités par l'autre sera premier relatif à l'indice.}

C'est dans les recherches sur la possibilité de l'existence de nombres parfaits autres que ceux d'Euclide que se rencontre cette théorie des fermatiens réduits qui y joue un rôle indispensable. Comme exemple de son utilité, je vais faire voir qu'un nombre de la forme \(3N \pm 1\) à 7 éléments ne peut pas être un nombre parfait.

Remarquons que, si \(g\) est un des nombres gaussiens 3, 5, 17, 257, \(\ldots\), c'est-à-dire un nombre premier de la forme \(2^n + 1\), \(g\) ne peut pas diviser un fermatien réduit à indice impair s'il ne divise pas le dénominateur; car, afin que cela eût lieu, \(g - 1\) par le théorème déjà cité d'Euler devrait contenir un facteur impair.

Donc un tel fermatien réduit sera de la forme \(\frac{(gx + 1)^{\mu g} - 1}{(gx + 1) - 1}\).

\NFolio{S4}{609}Or nous avons vu, dans la Note précédente, qu'un nombre \(3N \pm 1\) à 6 éléments ne peut pas être un nombre parfait, et que, si un tel nombre à 7 éléments est un nombre parfait, le plus grand d'entre eux ne peut pas excéder 37.

Il est facile de voir que ce nombre doit contenir 5, parce que
\[\frac{7}{6} . \frac{11}{10} . \frac{13}{12} . \frac{17}{16} . \frac{19}{18} . \frac{23}{22} . \frac{29}{28} < 2;\]
en effet, ce produit est moindre que 1,69.

Soit donc, s'il est possible, \(3N \pm 1\) un nombre parfait à 7 éléments.

Les nombres premiers de la forme \(4x + 1\) pas plus grands que 37 sont 13, 17, 29, 37. Mais 17 ne peut pas être l'élément exceptionnel de \(3N \pm 1\) parce que la somme des diviseurs du component\Fn{La plus haute puissance d'un élément d'un nombre qu'il contient se nomme un \emph{component} de ce nombre.} qui répond à 17 sera la somme d'un nombre pair de termes de la série \(1 + 17 + 17^2 + 17^3 + \ldots\), laquelle nécessairement contient 3. La même chose est évidemment vraie pour un nombre quelconque, comme \(2q\Sic{445}\), qui est de la forme \(12x + 5\).

Donc le component exceptionnel aura pour élément ou 13 ou 37; mais ni \(13^2 - 1\) ni \(37^2 - 1\) ne contient 5. Il faut donc que la somme des diviseurs du component ou à l'élément 11 ou sinon à l'élément 31 soit respectivement de la forme \(\frac{11^{5\mu} - 1}{11 - 1}\) ou \(\frac{31^{5\nu} - 1}{31 - 1}\), car 11 et 31 sont les seuls nombres pas plus grands que 37 de la forme \(5x + 1\). Conséquemment tous les diviseurs d'une au moins des deux quantités \(\frac{11^5 - 1}{11 - 1}\) ou \(\frac{31^5 - 1}{31 - 1}\) seront compris parmi les éléments de \(3N \pm 1\).

Selon notre théorème, les diviseurs ni de l'un ni de l'autre de ces deux fonctions ne peuvent contenir 5 et conséquemment par le théorème d'Euler seront de la forme \(10x + 1\).

Or, puisque 11 n'est pas un résidu quadratique de 31, \(11^5 - 1\) ne peut pas contenir 31; donc les diviseurs de \(\frac{11^5 - 1}{11 - 1}\) sont compris parmi les nombres 41, 61, 71, 101, \(\ldots\).

\(\frac{31^5 - 1}{31 - 1}\) contiendra 11, mais ne peut pas être une puissance de 11, car au module \(11^2\)
\[4^5(31^5 - 1) \equiv 3^5 - 4^5 \equiv 1 - 4^3\Sic{446} \equiv - 1023,\]
c'est-à-dire
\[- 11.93,\]
de sorte que \(31^5 - 1\) n'est pas divisible même par \(11^2\).

Donc les diviseurs de \(\frac{31^5 - 1}{31 - 1}\) sont aussi compris parmi les nombres 41, 61, 71, 101, \(\ldots\).

\NFolio{S4}{610}Conséquemment il y aura au moins un élément du nombre parfait \(3N \pm 1\) qui n'est pas moindre que 41; cette conclusion est contradictoire à l'existence de la limite supérieure 37 à la grandeur des éléments. Donc on peut affirmer en toute sûreté qu'un nombre non divisible par 3 qui contient moins que 8 facteurs premiers distincts ne peut pas être un nombre parfait.

Il y a une méthode un peu plus expéditive pour parvenir au résultat dernièrement acquis; mais, tout de même, supprimer la première méthode serait un procédé mal avisé, puisque son principe est applicable à d'autres cas où celui dont je vais faire usage se trouverait en défaut; par exemple en combinant les deux méthodes, c'est-à-dire en tenant compte en même temps des conséquences de la présence de 17 quand il figure comme élément, et de la présence de l'élément 5 dans le cas où 17 manque, je crois avoir démontré qu'un entier \(3N \pm 1\) à 8 éléments ne peut pas être un nombre parfait.

Remarquons que, puisque le produit suivant, à 7 termes, où 17 manque dans le numérateur, \(\frac{5}{4}\frac{7}{6}\frac{11}{10}\frac{13}{12}\frac{19}{18}\frac{23}{22}\frac{29}{28}\), est moindre que 1,988, un nombre parfait à 7 éléments non divisible par 3 ne peut pas exister sans l'élément 17. Supposons qu'un tel nombre existe. Soit \(\eta\) un de ses éléments (autre que 17). La somme des diviseurs du \emph{component} qui y correspond sera de la forme \(\frac{\eta^{2i+2} - 1}{\eta - 1}\Sic{447}\) si \(\eta\) est un élément ordinaire, et de la forme \(\frac{(\eta^2)^{2j+1} - 1}{\eta^2 - 1}(\eta + 1)\) si \(\eta\) est l'élément exceptionnel.

Dans l'un et dans l'autre cas, cette somme ne peut contenir 17 que sous la condition que \(\eta^2 - 1\) soit divisible par 17.

Donc, puisque le produit des sommes des diviseurs des components d'un nombre parfait doit contenir tous ses éléments, il existe au moins un élément \(\eta\) tel que \(\eta^2 - 1\) contient 17, c'est-à-dire il y a un élément qui est un nombre premier compris dans l'une ou l'autre des formules \(17x + 1\), \(17x - 1\); mais le plus petit nombre premier contenu dans ces formules est 67\Fn{On pourrait facilement prouver (s'il était nécessaire pour les besoins de la démonstration du théorème) que \(\eta\) doit être un nombre premier de la forme \(17x + 1\) ou un nombre premier en même temps de la forme \(17x - 1\) et \(12y + 1\), c'est-à-dire de la forme \(204x + 169\), et ainsi il y aurait au moins un élément plus grand que 103.}. Ainsi, puisque
\[\frac{5}{4}\frac{7}{6}\frac{11}{10}\frac{13}{12}\frac{17}{16}\frac{19}{18}\frac{67}{66} < (1,95)\left(1 + \frac{1}{66}\right) < 1,98,\]
l'existence d'un nombre parfait \(3N \pm 1\) à 7 éléments est impossible.

\UnitStart{57}{PAPER 57}{57. Sur l'impossibilité de l'existence d'un nombre parfait impair qui ne contient pas au moins 5 diviseurs premiers distincts}
\NFolio{S4}{611}\PaperTitle{Sur l'impossibilité de l'existence d'un nombre parfait impair qui ne contient pas au moins 5 diviseurs premiers distincts}
\SourceLine{\emph{Comptes Rendus}, \textsc{cvi}. (1888), pp. 522--526.}
\textsc{Nous} avons vu, dans une Note précédente, qu'un nombre parfait impair avec moins de 7 facteurs doit être divisible par 3, et aussi que nul nombre parfait ne peut être divisible par 105. Ajoutons que, puisque
\[\frac{3}{2} . \frac{11}{10} . \frac{13}{12} . \frac{17}{16} = \frac{151\frac{15}{16}}{80} < 2\]
et que, en changeant 11, 13, 17 pour d'autres éléments, on ne peut diminuer\Sic{448} ce produit qu'en empiétant sur les chiffres 5 ou 7, il s'ensuit que l'élément 3 doit être associé ou avec 7 ou avec 5 dans un nombre parfait à quatre éléments, s'il y en a.

Supposons donc qu'un tel nombre \(N\) existe.

(1) Soient 3 et 7 deux de ses éléments. Le troisième élément en ordre de grandeur ne peut pas excéder 13; car
\[\frac{3}{2} . \frac{7}{6} . \frac{17}{16} . \frac{19}{18} = \frac{119}{64}\left(1 + \frac{1}{18}\right) < \frac{126}{64} < 2.\]

(\(\alpha\)) Soit 11 le troisième élément; puisque
\[\frac{3}{2} . \frac{7}{6} . \frac{11}{10} . \frac{29}{28} = \frac{77}{40}\left(1 + \frac{1}{28}\right) < 2,\]
on voit que le quatrième élément ne peut être qu'un des nombres 13, 17, 19, 23.

Mais, parmi les éléments, un au moins doit être de la forme \(4x + 1\).

De plus, nous avons vu dans une Note précédente que \emph{nul} nombre parfait ne peut contenir l'élément 17 sans contenir en même temps un élément pas plus petit que 67. Donc les quatre éléments seront 3, 7, 11, 13.

\NFolio{S4}{612}Le diviseur-somme\Fn{Si \(p\) est un élément et \(p^i\) un \emph{component} d'un nombre \(N\), on nomme \(p^i\) le \emph{component} à \(p\), et \(\frac{p^{i+1} - 1}{p - 1}\) le \emph{diviseur-somme} à \(p\).} à 7 ne peut pas contenir le facteur algébrique \(7^9 - 1\), car alors \(\frac{1}{3} . \frac{7^3 - 1}{7 - 1}\), \(\frac{1}{3} . \frac{7^9 - 1}{7^3 - 1}\) seront diviseurs de cette somme premiers entre eux, à 3 et à 7, et en plus ne contenant pas 13 parce que 13 n'est ni une fonction unilinéaire\Fn{Il est très commode, dans ce genre de recherches, de se servir de la phrase “fonction unilinéaire de \(x\)” pour signifier \(kx + 1\).} de \(q\Sic{449}\) ni diviseur de \(7^3 - 1\). Ainsi sur cette supposition il y aurait au moins cinq éléments distincts. Donc le diviseur-somme à 7 ne peut pas contenir 9, mais le component à 3 contient nécessairement \(3^2\); conséquemment, puisque le diviseur-somme à 11 (élément ordinaire et non pas de la forme \(3x + 1\)) ne peut pas contenir 3, le diviseur-somme à 13 contiendra un facteur algébrique de la forme \(\frac{13^3 - 1}{13 - 1}\) qui est égal à \(169 + 13 + 1\). Donc 61 sera un élément en plus de 3, 7, 11, 13 qui est contraire à l'hypothèse.

1. (\(\beta\)) Soit 13 le troisième élément.

Puisque \(\frac{3}{2} . \frac{7}{6} . \frac{13}{12} . \frac{23}{22} = \frac{91}{48}\left(1 + \frac{1}{22}\right) < 2\), le quatrième élément sera necessairement\Sic{450} moins que 23, et le système des éléments sera 3, 7, 13, 19, car 17 est exclus.

Les diviseurs-sommes, ni à 13 ni à 19, ne peuvent pas contenir 3; parce qu'ils contiendraient nécessairement les facteurs \(\frac{13^3 - 1}{13 - 1}\) et \(\frac{19^3 - 1}{19 - 1}\), et ainsi \(\frac{1 + 13 + 13^2}{3}\), c'est-à-dire 61, et \(\frac{1 + 19 + 19^2}{3}\), c'est-à-dire 127.

Donc le diviseur-somme à 7 doit contenir algébriquement les facteurs \(\frac{1}{3} . \frac{7^9 - 1}{7^3 - 1}\), \(\frac{1}{3} . \frac{7^3 - 1}{7 - 1}\); ce dernier est égal à 19; le premier sera nécessairement premier à 3, 7, 19 et, pour la raison déjà donnée, à 13.

Il est donc démontré que 7 ne peut pas être un élément de \(N\).

(2) Supposons que 3 et 5 sont deux de ses éléments.

2. A. Soit 5 l'élément exceptionnel.

2. A (\(\alpha\)). Si l'indice à l'élément 3 est 2, alors, puisque \(1 + 3 + 3^2 = 13\), on aura les éléments 3, 5, 13; donc le diviseur-somme à 13 doit contenir 3, et, conséquemment, contiendra algébriquement le facteur \(\frac{13^2 + 13 + 1}{3}\), c'est-à-dire 61.

Ainsi on aura les éléments 3, 5, 13, 61.

Mais \(\frac{1 + 3 + 3^2}{9} . \frac{1 + 5}{5} . \frac{13}{12} . \frac{61}{60} < 2\), ce qui est inadmissible.

\NFolio{S4}{613}2. A (\(\beta\)). On peut donc supposer l'indice du component à 3 au moins 4.

Soient 3, 5, \(p\) les trois éléments; l'indice du diviseur-somme à \(p\) ne peut pas être 9, car alors on aurait en plus de 3, 5, \(p\) deux autres éléments au moins premiers entre eux et à 3, 5, \(p\).

Soit \(q\) le quatrième élément; la même chose sera vraie du diviseur-somme à \(q\).

Donc le produit des diviseurs-sommes à 3, 5, \(p\), \(q\) ne peut pas contenir une plus haute puissance de 3 que \(3^3\); mais elle doit contenir au moins \(3^4\).

Ainsi l'hypothèse que 5 est l'élément exceptionnel est inadmissible.

2. B. Passons à l'hypothèse que 5 est un élément ordinaire.

Remarquons que \(\frac{3}{2} . \frac{5}{4} . \frac{31}{30} . \frac{37}{36} < 1,992 < 2\).

Conséquemment, il y aura au moins un élément, disons \(p\), qui n'excède pas 29: je dis que \(p\) ne peut pas être contenu dans le diviseur-somme de 5; car, si cela avait lieu, l'indice de cette somme serait nécessairement un diviseur impair de l'excès au-dessus de l'unité de quelque nombre premier inférieur à 31, c'est-à-dire 3, 5, 7, 9 ou 11, dont les quatre derniers correspondent respectivement aux nombres premiers 11, 29, 19 et 23.

Il ne peut pas être 3, car \(\frac{5^3 - 1}{5 - 1} = 31\); ni 5, car \(\frac{5^5 - 1}{5 - 1} = 11.71\) (et l'on aurait une combinaison d'éléments 3, 5, 11, 71; laquelle est inadmissible, parce que 5 est, par hypothèse, non exceptionnel, et les autres éléments sont de la forme \(4x + 3\)).

Il ne peut pas être 7, car on trouve facilement que \(5^7 - 1\) ne contient pas 29 ni 9; car, quoiqu'il soit vrai que (5 étant résidu quadratique de 19) \(5^9 - 1\) contient 19, il contient en même temps \(5^3 - 1\), et l'on aurait la combinaison 3, 5, 19, 31, qui est défendue par la même raison que l'est 3, 5, 11, 71.

Reste seulement 11, mais \(5^{11} - 1\) ne peut pas contenir 23, parce que 5 n'est pas résidu quadratique de 23.

Ainsi l'élément 5 ne peut pas \emph{engendrer} (au moyen du diviseur-somme qui lui répond) un élément qui n'est pas en dehors de la limite 29.

Le diviseur-somme à un tel élément (s'il est 11 et seulement dans ce cas-là) peut contenir 5, mais non pas \(5^2\); car, s'il contenait \(5^2\), on aurait au moins deux diviseurs de cette somme premiers entre eux et à 3, 5, 11.

Remarquons que le component à l'élément exceptionnel ne peut pas être une puissance (à exponent \(4j + 1\)) d'un nombre; car, si \(j > 0\), \(q^{4j+2} - 1\) contiendrait nécessairement deux facteurs premiers distincts en addition à 3, 5 et \(p\Sic{451}\); donc \(j = 0\); ainsi l'on voit que \(q + 1\) doit contenir au moins les puissances de 3 et 5 contenues en \(3^2.5^2\), qui ne sont pas contenues dans le diviseur-somme de l'autre élément indéterminé, lequel on montre facilement ne \NFolio{S4}{614}pouvoir contenir que 3 ou 5 et non pas \(3^2\), \(3.5\), ou \(5^2\); car, sur la première ou la dernière de ces trois hypothèses, le nombre des éléments serait plus grand que 4, et sur l'hypothèse qui reste plus grand même que 5. Donc l'élément exceptionnel augmenté par l'unité\Sic{452} sera de la forme ou \(2k.3^2.5 - 1\) ou \(2k.3.5^2 - 1\): conséquemment sa valeur doit excéder 89; cela prouve que le \(p\) dont nous avons parlé n'est pas l'élément exceptionnel.

Soit \(q\) cet élément, on aura
\[q = 30\lambda - 1.\]

Or le diviseur-somme à 5 ne contient ni 3 ni \(p\).

On aura donc forcément
\[\frac{5^x - 1}{5 - 1} = q = 30\lambda - 1,\]
c'est-à-dire
\[5^x - 120\lambda + 3 = 0,\]
ce qui est impossible.

Cela démontre que l'hypothèse 2. B est inadmissible, et finalement le résultat est acquis qu'il n'existe pas de nombres parfaits impairs qui soient divisibles par moins de 5 facteurs premiers; car ce théorème, pour les cas d'une multiplicité 3, 2, 1, a déjà été démontré.

Ajoutons quelques mots sur les nombres parfaits à cinq éléments.

Ici, puisque
\[\frac{3}{2} . \frac{11}{10} . \frac{13}{12} . \frac{17}{16} . \frac{23}{22} < 1,986,\]
mais
\[\frac{3}{2} . \frac{11}{10} . \frac{13}{12} . \frac{17}{16} . \frac{19}{18} > 2,004.\]
On voit qu'un nombre parfait à cinq éléments, où 5 et 7 manquent, ne peut avoir pour ces\Sic{453} éléments que les chiffres 3, 11, 13, 17, 19.

Mais 17 (un nombre cyclotomique de Gauss) ne peut pas exister sans un élément satellite de la forme \(17k \pm 1\). Donc un nombre parfait à cinq éléments, s'il existe, aura nécessairement ou les éléments 3, 5 ou les éléments 3, 7.

J'ai réussi à démontrer l'impossibilité de l'une et de l'autre de ces hypothèses; mais la preuve est trop longue pour être insérée ici.

\UnitStart{58}{PAPER 58}{58. Sur les nombres parfaits}
\NFolio{S4}{615}\PaperTitle{Sur les nombres parfaits}
\SourceLine{\emph{Comptes Rendus}, \textsc{cvi}. (1888), pp. 641, 642; \emph{Mathesis}, \textsc{viii}. (1888), pp. 57--61.}
\textsc{Dans} la démonstration de l'impossibilité qu'un nombre à 3 éléments soit un nombre parfait, qui a paru dans les \emph{Comptes rendus} du 6 février dernier, il y a une petite omission que M. Mansion a eu la bonté de me signaler. Il est dit, que les nombres \(\frac{5^{2j+1} - 1}{5 - 1}\), \(\frac{5^{2j+1} + 1}{5 + 1}\), \(\frac{5 + 1}{2}\) sont premiers entre eux.

Cela n'est pas vrai si \(2j + 1\) contient 3, mais, dans ce cas-là, \(5^{2j+1} + 1\) contiendra \(5^3 + 1\) qui contient 7: conséquemment, on aura les quatre éléments 3, 5, 7, 11. Donc la démonstration reste bonne.

\ShortRule
M. Sylvester vient de publier, dans les \emph{Comptes Rendus de l'Académie des Sciences de Paris} (séance du 6 février 1888, t. \textsc{cvi}. pp. 403--405), une importante contribution à l'étude des nombres parfaits, à l'occasion de remarques de notre collaborateur M. Servais (\emph{Mathesis}, t. \textsc{vii}. pp. 228--230).

Nous sommes heureux de reproduire ici les considérations développées par l'illustre géomètre anglais, comme complément des articles publiés à ce sujet dans \emph{Mathesis} (t. \textsc{vi}. pp. 100--101, 145--148, 178, 248--250, et t. \textsc{vii}. pp. 228--230, 245--246).

La notation \(c \equiv i \equiv 1\ (\text{mod } 4)\) est équivalente à la notation plus explicite:
\[c = i + \mathfrak{M}4 = 1 + \mathfrak{M}4\]
et se prononce: \emph{\(c\) est congru à \(i\) et à} 1, \emph{suivant le module} 4.

Nous ajoutons quelques notes à l'article un peu bref de M. Sylvester pour en faciliter l'intelligence\Fn{Dans les nos. des \emph{C. R.} du 13 et du 20 février, M. Sylvester a publié de nouvelles recherches sur les nombres parfaits dont nous ne pouvons, faute d'espace, que signaler plus bas, les conclusions en note. Il s'est aussi occupé des nombres parfaits dans les nos. de \emph{Nature}, du 15 et du 22 décembre 1887, et dans l'\emph{Educational Times} du \(1^{\text{er}}\) mars 1888.}.

\Right{\textsc{P. Mansion.}}
Existe-t-il des nombres parfaits impairs? C'est une question qui reste indécise.

\NFolio{S4}{616}Dans un article intéressant de M. Servais, paru dans le journal \emph{Mathesis}, en octobre 1887, on trouve cette proposition qu'\emph{un nombre parfait impair} (\emph{s'il y en a}) \emph{qui ne contient que trois facteurs premiers distincts est nécessairement divisible par} 3 \emph{et} 5. Je vais démontrer ici qu'un tel nombre n'existe pas, au moyen d'un genre de raisonnement qui m'a fourni aussi une démonstration de ce théorème qu'\emph{il n'existe pas de nombre parfait impair qui contienne moins de six facteurs premiers distincts.}

On voit facilement que la somme de la série géométrique
\[1 + c + c^2 + \ldots + c^i\]
où \(c\) est impair, sera elle-même paire quand \(i\) est impair; de plus, quand \(i\) est pair, cette somme sera toujours impaire, mais impairement paire seulement dans le cas où \(c \equiv i \equiv 1\ (\text{mod } 4)\).

Donc, si un nombre parfait impair est de la forme \(p^iq^jr^k \ldots\) (\(p\), \(q\), \(r\), \(\ldots\) étant des nombres premiers distincts), tous les indices \(i\), \(j\), \(k\), \(\ldots\) doivent être pairs à l'exception d'un seul, soit \(i\), lequel, de même que sa base \(p\), sera congru à 1 par rapport au module 4; car on doit avoir
\[\int p^i \int q^j \int r^k \ldots = 2p^iq^jr^k \ldots,\]
\(\int x^i\) représentant \(1 + x + \ldots + x^i\), c'est-à-dire \(\frac{x^{i+1} - 1}{x - 1}\).

Ainsi, on voit qu'un nombre parfait impair (si un tel nombre existe) sera de la forme \(M^2(4q + 1)^{4k+1}\), \(4q + 1\) étant un nombre premier qui ne divise pas \(M\)\Fn{Théorème démontré aussi, en 1886, par M. Stern, dans \emph{Mathesis}, t. \textsc{vi}. pp. 248--250, mais que l'on trouve également au no. 109, du chapitre III, de l'opuscule d'Euler: \emph{Tractatus de numerorum doctrina}, publié dans les \emph{Commentationes arithmeticae collectae} (voir t. \textsc{ii}. pp. 514--515). \NPar Il en résulte que, si 3, 7, ou 11, etc. entrent comme facteur dans un nombre parfait impair, ils y entrent avec un exposant pair, car ils sont de la forme \((4p + 3)\).}.

Comme corollaire, on peut déduire qu'aucun nombre parfait impair ne peut être divisible par 105. En effet, soit un tel nombre \(3^{2i}5^{2j}\Sic{454}7^{2k} \ldots\); on aura
\[\frac{\int 3^{2i} \int 5^{2j} \int 7^{2k}}{3^{2i}5^{2j}7^{2k}} \Egt\left(1 + \frac{1}{3} + \frac{1}{3^2}\right)\left(1 + \frac{1}{5}\right)\left(1 + \frac{1}{7} + \frac{1}{7^2}\right);\]
c'est-à-dire \(\Egt\frac{2.13.19}{5.49}\); c'est-à-dire \(\frac{494}{245}\), qui est plus grand que 2.

Remarquons qu'en général, si \(p^iq^jr^k \ldots\) est un nombre parfait, il faut que
\[\frac{p^{i+1}}{p^i(p - 1)}\frac{q^{j+1}}{q^j(q - 1)} \ldots \text{ c'est-à-dire } \frac{p}{p - 1}\frac{q}{q - 1}\frac{r}{r - 1} \ldots\]
soit plus grand que 2\Fn{Voir, par exemple, l'article de M. Servais, p. 230. D'après la définition des nombres parfaits, on a \[\frac{\int p^i . \int q^j . \int r^k}{p^iq^jr^k} = 2,\] ou encore \[\frac{p^{i+1} - 1}{p^i(p - 1)} . \frac{q^{j+1} - 1}{q^j(q - 1)} . \frac{r^{k+1} - 1}{r^k(r - 1)} = 2.\] On déduit aisément de là (1) que \((q^{j+1} - 1)(r^{k+1} - 1)\) doit être divisible par \(p\). (2) En supprimant \((- 1)\) dans les numérateurs, \[\frac{p}{p - 1} . \frac{q}{q - 1} . \frac{r}{r - 1} > 2.\]}.

\NFolio{S4}{617}Ainsi, à moins que le plus petit des éléments \(p\), \(q\), \(r\) \(\ldots\) ne soit pas plus grand que 3, on doit avoir
\[\frac{5}{4}\frac{7}{6}\frac{11}{10}\frac{13}{12}\frac{17}{16}\frac{19}{18} \ldots > 2;\]
mais en ne dépassant pas 19, ce produit est moindre que 1,94963. Conséquemment le nombre des éléments, dans ce cas, doit être 7 au moins. Puisque
\[1,95 \times \left(1 + \frac{1}{40}\right) < 2,\]
on voit immédiatement que, si un nombre parfait à 7 éléments parmi lesquels 3 ne figure pas, existe, le septième élément ne pourrait pas dépasser 37\Fn{Dans les \emph{C. R.} du 13 février, M. Sylvester a prouvé qu'il ne peut y avoir de nombre parfait premier avec 3, ayant même 7 ou 8 éléments. Il se sert pour arriver à ce résultat de propriétés (déduites du théorème de Fermat) des expressions \(\theta^n - 1\), \([(\theta^n - 1) : (\theta - 1)]\); il nomme ces expressions \emph{fermatien} de base \(\theta\) et d'\emph{indice \(n\)}, et \emph{fermatien réduit} en l'honneur du grand géomètre de Toulouse. Il rappelle, à ce propos, les mots adressés à celui-ce\Sic{455} par Pascal: “Au plus grand homme de l'Europe,” mots gravés sur le buste de Fermat au musée de Toulouse. La citation exacte de Pascal est: “Quoique vous soyez celui \emph{de toute l'Europe} que je tiens pour \emph{le plus grand géomètre}, etc.” (Lettre du 10 août 1660).}.

Passons au cas de 3 éléments 3, \(q\), \(r\) d'un nombre parfait impair. Puisque
\[\frac{3}{2}\frac{7}{6}\frac{11}{10} = \frac{231}{120} < 2,\]
on voit que \(3^i.7^j.11^k\), et à plus forte raison \(3^ip^jq^k\), où \(p\), \(q\) sont des nombres quelconques autres que 3 ou 5, ne peut être un nombre parfait.

Supposons donc que 3, 5, \(q\) sont les éléments d'un nombre parfait; puisque
\[\frac{3}{2}\frac{5}{4}\frac{17}{16} = \frac{255}{128} < 2,\]
on voit que \(q\) ne peut être ni 17, ni un nombre quelconque plus grand que 17. Donc \(q = 11\) ou \(q = 13\); car nous avons vu que 3, 5, 7 ne peuvent jamais se trouver réunis comme éléments d'un nombre parfait quelconque.

(1) Soient 3, 5, 13 les éléments. L'indice de 13 ne peut pas être impair, car alors le nombre
\[\int 13^{2i+1} = \frac{13^{2i+2} - 1}{13 - 1}\] \NFolio{S4}{618}contiendrait le facteur 7, et 7 devrait être un des éléments\Fn{\(13^{2i+2} - 1\) est divisible par \(13^2 - 1 = 168 = 7 \times 24\).}. Il s'ensuit que \((3^{2i+1} - 1)(13^{2j+1} - 1)\) devrait contenir 5; mais, par rapport au module 5, une puissance impaire quelconque de 3 ou 13 est congrue à 3 ou à 2. Donc la combinaison 3, 5, 13 est inadmissible.

(2) Soient 3, 5, 11\Fn{3 et 11 ont des exposants pairs (voir la première note, p. \EdPage{\Pp{S4-616}{616}}).} les éléments. L'indice de 5 doit être de la forme \(4j + 1\); mais, si \(j > 0\),
\[\int 5^{4j+1} = \frac{5^{4j+2} - 1}{5 - 1}\]
contiendra les trois nombres impairs premiers entre eux\Fn{Les nombres \(5^{2j+1} - 1\), \(5^{2j+1} + 1\) n'ont d'autre diviseur commun que leur différence 2; ensuite on a \[5^{2j+1} = \mathfrak{M}3 + 2,\] donc \(5^{2j+1} - 1\) et \(\frac{1}{4}(5^{2j+1} - 1)\) ne sont pas divisibles par \(\frac{5 + 1}{2} = 3\). Mais \(\frac{5^{2j+1} + 1}{5 + 1}\) n'est pas toujours premier avec 3; en effet, \(5^{2j+1} + 1\) est un multiple de 9 plus 6, 0 ou 3 suivant que \(2j + 1\) est de la forme \(3p + 1\), \(3p\), ou \(3p + 2\). Les lignes entre crochets manquent dans les \emph{C. R.}; elles nous ont été obligeamment communiquées par l'auteur, pour compléter la démonstration, dans le cas où \(5^{2j+1}\Sic{456}\) est divisible par 9. (Voir aussi la note à la suite de l'article.)}
\[\frac{5^{2j+1} - 1}{5 - 1}, \frac{5^{2j+1} + 1}{5 + 1}, \frac{5 + 1}{2}\]
[pourvu que \(2j + 1\) ne soit pas divisible par 3; dans ce cas, \(5^{2j+1} + 1\) contiendrait \(5^3 + 1 = 18.7\), de sorte que 7 serait un élément].

Conséquemment, il y aura au moins trois autres éléments en plus de 5, ce qui est inadmissible; donc le nombre sera de la forme \(3^{2i}.5.11^{2k}\).

Donc \((1 + 5)(11^{2k+1} - 1)\) doit contenir 9, ce qui est impossible; car \(11^{2k+1} \equiv 2\ (\text{mod } 3)\).

Ainsi, on voit qu'un nombre parfait impair avec 3 éléments seulement ne peut exister\Fn{Dans les \emph{C. R.} du 20 février, M. Sylvester démontre qu'il n'y a pas nombre\Sic{457} parfait impair avec quatre éléments et annonce qu'il a prouvé qu'il n'en existe pas même avec cinq éléments.}.

Quant aux nombres parfaits pairs, Euclide a démontré que \(2^n \int 2^n\), c'est-à-dire \(2^n(2^{n+1} - 1)\) est un nombre parfait pourvu que \(2^{n+1} - 1\) soit un nombre premier. Mais on doit à Euler la seule preuve\Fn{\emph{Commentationes arithm. coll.}, p. 514, no. 107 (cité par M. Sylvester, \emph{Nature}, 15 déc. 1887, p. 152). Voir une autre démonstration due à M. Lucas, dans \emph{Mathesis}, t. \textsc{vi}. pp. 146--147.} que je connaisse de la proposition réciproque qu'\emph{il n'existe pas de nombres pairs parfaits autres que ceux d'Euclide.}

\textsc{Note.} On peut encore établir le (2) comme il suit. Le nombre \(\frac{5^{2j+1} - 1}{5 - 1}\) introduit dans le premier membre de l'égalité hypothétique
\[\frac{3^{2i+1} - 1}{3 - 1} . \frac{5^{4j+2} - 1}{5 - 1} . \frac{11^{2k+1} - 1}{11 - 1} = 2.3^{2i}.5^{4j+1}.11^{2k}\] \NFolio{S4}{619}au moins un facteur différent de 3, 5, 11. En effet, ce nombre \(\frac{5^{2j+1} - 1}{5 - 1}\) s'il n'est pas divisible par 11, introduit un autre facteur que 3, 5, 11, puisqu'il est premier avec 3, 5, 11. D'autre part, s'il est divisible par 11, il est aussi divisible par 71; car on a
\[\begin{array}{ll} 5 - 1 = 4, & 5^{5(2p+1)-4} - 1 = \mathfrak{M}11 + 4, \\ 5^3 - 1 = \mathfrak{M}11 + 3, & 5^{5(2p+1)-2} - 1 = \mathfrak{M}11 + 3, \\ 5^5 - 1 = 4.11.71, & 5^{5(2p+1)} - 1 = \mathfrak{M}(5^5 - 1) = \mathfrak{M}71, \\ 5^7 - 1 = \mathfrak{M}11 + 2, & 5^{5(2p+1)+2} - 1 = \mathfrak{M}11 + 2, \\ 5^9 - 1 = \mathfrak{M}11 + 8, & 5^{5(2p+1)+4} - 1 = \mathfrak{M}11 + 8. \end{array}\]

\Right{\textsc{P. Mansion.}}

\UnitStart{59}{PAPER 59}{59. Preuve élémentaire du théorème de Dirichlet sur les progressions arithmétiques dans les cas où la raison est 8 ou 12}
\NFolio{S4}{620}\PaperTitle{Preuve élémentaire du théorème de Dirichlet sur les progressions arithmétiques dans les cas où la raison est 8 ou 12}
\SourceLine{\emph{Comptes Rendus}, \textsc{cvi}. (1888), pp. 1278--1281, 1385--1386.}
\textsc{Le} principe (ou pour ainsi dire le moment intellectuel) dont nous nous servons est le suivant:

\emph{Pour démontrer que le nombre de nombres premiers d'une forme donnée est infini, cherchons à construire une progression infinie d'entiers relativement premiers entre eux, et dont chacun contiendra un nombre premier} (\emph{au moins}) \emph{de la forme donnée.}

Dans ce qui suit, \(f\) signifie une forme fonctionnelle rationnelle entière et ne contenant que des coefficients rationnels.

\textsc{Lemme I.}---\emph{Si \(u_{x+1} = fu_x\) et si \(ff0 = f0\), alors, \(r\) et \(s\) étant deux entiers quelconques, le plus grand diviseur commun à \(u_r\) et \(u_s\) sera un diviseur de \(f0\).}

Car évidemment \(u_{r+\epsilon} \equiv ff \ldots f0\) (c'est-à-dire \(f^\epsilon 0\)) \([\text{mod } u_r]\). Mais \(f^\epsilon 0\), par hypothèse, \(= f0\).

Conséquemment, tout diviseur de \(u_r\) et \(u_s\) sera un diviseur de \(f0\).

\textsc{Lemme II.}---\emph{Si \(u_{x+1} = fu_x\) et si, de plus, \(u_1 = f0\), le plus grand diviseur commun de \(u_r\) et \(u_s\) sera \(u_t\), où \(t\) est le plus grand diviseur commun de \(r\) et \(s\).}

(1) On aura évidemment
\[u_{s+\epsilon} \equiv u_\epsilon \quad (\text{mod } u_s).\]

Conséquemment \(u_t\) sera un diviseur de \(u_{2t}\), \(u_{3t}\), \(\ldots\), \(u_{mt}\) quel que soit \(m\).

(2) Écrivons un \emph{schéma} pareil à celui qui s'applique à la recherche du plus grand diviseur de \(r\) et \(s\), c'est-à-dire
\[r - hs = v, \quad s - kv = w, \quad \ldots, \quad z - ly = t, \quad y - mt = 0;\]
alors, en vertu de ce qui précède, \(u_t\) sera un diviseur de \(u_r\) et \(u_s\), et tout diviseur de \(u_r\) et de \(u_s\) sera un diviseur de \(u_t\).

Donc, si \(t\) est le plus grand diviseur commun à \(r\) et \(s\), \(u_t\) sera le plus grand diviseur commun à \(u_r\) et \(u_s\), ce qui était à démontrer. Il s'ensuit que, si \(r\) est premier relativement à \(s\), \(u_r\) et \(u_s\) auront \(u_1\) pour leur plus grand diviseur commun.

\NFolio{S4}{621}Je vais faire l'application de ce principe: (A) aux progressions arithmétiques à la raison 8, (B) à la raison 12.

A. 1. \emph{Cas de} \(8x + 3\).---Écrivons
\[u_1 = 1, \quad u_2 = 2u_1^2 + 1 = 3, \quad u_3 = 2u_2^2 + 1 = 19, \quad \ldots.\]

On démontre facilement que tout \(u\) est de la forme \(8m + 3\), et l'on sait que les facteurs premiers de tout \(u\) sont de la forme \(8n + 1\) ou \(8n + 3\).

Conséquemment, tout \(u\) contiendra au moins un facteur de la forme \(8m + 3\), et tout terme de la progression infinie
\[u_3, \quad u_5, \quad u_7, \quad u_{11}, \quad u_{13}, \quad \ldots\]
contiendra un facteur premier de la forme voulue.

De plus, en vertu du second lemme, tous ces facteurs seront distincts l'un de l'autre; car sinon \(u_r\) et \(u_s\), où \(r\) est premier à \(s\), auraient un facteur commun autre que \(u_1\).

On pourrait prendre une série plus générale en écrivant \(u_1\) égal à un produit d'un nombre quelconque de nombres premiers dont aucun n'est de la forme \(8m + 3\), tellement combinés que \(u_1 \equiv 1\ [\text{mod } 8]\); le résultat restera acquis que chaque terme de la progression des \(u\) contiendra un facteur premier de la forme \(8x + 3\), et que tous ces facteurs seront distincts entre eux.

A. 2. \emph{Cas de} \(8x + 7\).---Écrivons
\[u_1 = 1, \quad u_2 = 2(u_1 + 1)^2 - 1 = 7, \quad u_3 = 2(u_2 + 1)^2 - 1 = 127, \quad \ldots.\]

Tout \(u \equiv 7\ [\text{mod } 8]\): chaque diviseur premier de tout \(u\) sera de la forme \(8m + 1\) ou \(8m + 7\). Donc il entrera dans chaque terme de la progression
\[u_2, \quad u_3, \quad u_5, \quad u_7, \quad \ldots\]
un facteur de la forme \(8x + 7\), et de plus, en vertu du second lemme (puisque \(f0 = 1\)), tous ces facteurs seront distincts.

A. 3. \emph{Cas de} \(8x + 1\).---Écrivons
\[u_1 = 1, \quad u_2 = u_1^4 + 1 = 2, \quad u_3 = u_2^4 + 1 = 17, \quad \ldots.\]

Tous les facteurs de chaque \(u\), à l'exception de 2, seront de la forme \(8x + 1\), et, en vertu du second lemme \(u_3\), \(u_5\), \(u_7\), \(u_{11}\), \(u_{13}\), \(u_{17}\), seront premiers entre eux.

A. 4. \emph{Cas de} \(8x + 5\).---Écrivons
\[\begin{aligned} & u_1 = 1, \quad u_2 = u_1^2 + 1 = 2, \quad u_3 = u_2^2 + 1 = 5, \\ & u_4 = u_3^2 + 1 = 26, \quad u_5 = u_4^2 + 1 = 677, \quad \ldots. \end{aligned}\]

Chaque \(u_{2i+1}\) sera de la forme \(8m + 5\), et chaque diviseur premier sera ou de la forme \(8n + 1\) ou \(8n + 5\), de sorte qu'il s'en trouvera un au moins de la forme \(8x + 5\). Donc par le second lemme la progression
\[u_3, \quad u_5, \quad u_7, \quad u_{11}, \quad u_{13}, \quad \ldots\]
contiendra un nombre infini de nombres premiers distincts de cette forme.

\NFolio{S4}{622}B. 1. \emph{Cas de} \(12x+5\).---On démontre facilement par induction que chaque terme de rang pair de la progression précédente au delà du second sera de la forme \(2(24n+13)\), et chaque terme de rang impair au delà du premier de la forme \(24n+5\).

Les diviseurs premiers de chaque \(u\) seront de l'une ou l'autre des six formes \(24x+1\), \(5\), \(19\Sic{458}\), \(17\), \(13\), \(21\).

Supposons qu'il n'existe aucun facteur premier de la forme \(24x+17\) ni de la forme \(24x+5\). Alors les résidus des facteurs (par rapport à \(12\Sic{459}\)) appartiendront au groupe \(1\), \(9\), \(13\), \(21\). Mais on voit facilement que ce groupe est un groupe fermé: car toutes ces\Sic{460} combinaisons binaires ne font que reproduire ces mêmes nombres.

Conséquemment, tout terme de rang impair contiendra nécessairement un facteur ou de la forme \(24x+5\) ou de la forme \(24x+17\), et ainsi, en vertu du second lemme, on voit que la progression déjà écrite contiendra un nombre infini de nombres premiers de la forme \(12n+5\).

B. 2. \emph{Cas de} \(12x+7\).---Écrivons
\[u_1=7,\quad u_2=u_1^2-u_1+1=43,\quad u_3=u_2^2-u_2+1=1807,\quad \ldots.\]

Les diviseurs premiers de chaque \(u\) seront de la forme \(12n+1\) ou \(12n+7\) et \(u\) lui-même de la forme \(12m+7\). Donc, en vertu du premier lemme, la suite \(u_1\), \(u_2\), \(u_3\), \(u_4\), \(\ldots\) contiendra un nombre infini de nombres premiers de la forme \(12x+7\)\Fn{Par un procédé analogue à celui que nous avons appliqué à la progression dont nous nous sommes servis dans les cas A. 4 et B. 1; on peut démontrer avec l'aide de la progression \(7\), \(43\), \(1807\), \(\ldots\), donnée plus haut, que le nombre de nombres premiers dans la double progression arithmétique à raison \(30\), \[7, 13, 37, 43, 67, 73, \ldots,\] contient un nombre infini de nombres premiers: à plus forte raison cette conclusion s'applique à la double progression à raison \(5\) \[2, 3, 7, 8, 12, 13, \ldots\]}.

B. 3. \emph{Cas de} \(12x+11\).---Écrivons
\[\begin{gathered} u_1=-1,\quad u_2=3u_1^2-1=2,\quad u_3=3u_2^2-1=11, \\ u_4=3u_3^2-1=362,\quad \ldots. \end{gathered}\]
Tous les \(u\) de rang impair seront de la forme \(12m+11\), de sorte que leurs diviseurs premiers étant, ou de la forme \(12x+1\) ou \(12x+11\), il y aura un nombre infini de nombres premiers distincts contenus dans les termes de la progression
\[u_3,\quad u_5,\quad u_7,\quad u_{11},\quad \ldots.\]

B. 4. \emph{Cas de} \(12x+1\).---Écrivons
\[u_1=\theta^4-\theta^2+1,\quad u_2=u_1^4-u_1^2+1,\quad u_3=u_2^4-u_2^2+1,\quad \ldots.\]

Chaque \(u\), selon la loi cyclotomique, ne contiendra que des facteurs de la forme \(12x+1\) et, en vertu du premier lemme, \(u_1\), \(u_2\), \(u_3\), \(u_4\), \(u_5\), \(\ldots\) seront tous \NFolio{S4}{623}premiers entre eux: donc cette progression contiendra un nombre infini de facteurs de la forme \(12x+1\).

L'application du principe général énoncé au commencement n'est nullement astreinte aux progressions de la forme \(\phi\theta\), \(\phi\phi\theta\), \(\phi\phi\phi\theta\), \(\ldots\). C'est ce que j'ai montré au Congrès scientifique d'Oran.

\ShortRule
Au Congrès scientifique d'Oran nous avons indiqué:

(1) Une démonstration instantanée du théorème de Dirichlet pour le cas \(Ax+1\), quel que soit \(A\), en nous servant des fonctions cyclotomiques de l'espèce ordinaire en \(u\), en prenant pour les indices successifs \(A\), \(2A\), \(3A\), \(\ldots\) et en donnant à \(u\) une valeur quelconque. Ces fonctions cyclotomiques sont les facteurs irréductibles des fermatiens. Par exemple, en prenant \(3\) pour la base des fonctions cyclotomiques, et en ôtant de chaque cyclotome dont l'indice est une puissance de \(2\) le \emph{facteur singulier} \(2\), on obtient la progression \(2\), \(2\), \(13\), \(5\), \(121\), \(7\), \(1093\), \(\ldots\), dont tous les termes, en omettant le second, sont premiers entre eux, et où le terme à l'indice \(i\) (le second excepté) ne contient d'autres facteurs premiers que ceux de la forme \(ix+1\). Conséquemment, en se bornant aux \(i^{\text{ème}}\), \((2i)^{\text{ème}}\), \((3i)^{\text{ème}}\), \((4i)^{\text{ème}}\), \(\ldots\) termes, et en décomposant chacun de ces termes dans un produit de facteurs premiers distincts, la totalité de ces facteurs fournira un nombre infini de nombres premiers de la forme \(ix+1\);

(2) Une démonstration beaucoup plus cachée pour le cas \(Ax-1\), quand \(A\) est une puissance d'un nombre premier, au moyen des fonctions cyclotomiques qui se déduisent des fonctions dont nous avons parlé en les divisant par une puissance convenable de \(u\), en exprimant le quotient comme fonction de \(u+\frac{1}{u}\), disons \(v\), et en attribuant à \(v\) une valeur constante dont la forme par rapport au module \(A\) ou bien à un multiple de \(A\) (capable de grandir indéfiniment) dépend de la forme du nombre premier dont \(A\) est une puissance, par rapport au module \(8\).

Plus récemment, nous avons étendu la même démonstration aux cas où \(A\) est une combinaison de puissances de \(2\), \(3\), \(5\), \(7\), de sorte qu'il nous paraît peu douteux que les propriétés cyclotomiques donnent le moyen de prouver le théorème de Dirichlet aussi bien pour le cas de \(Ax-1\), comme pour le cas de \(Ax+1\), quelle que soit la forme de \(A\). Il nous semble donc qu'il y a quelque lieu d'espérer que le principe général (qu'on peut nommer constructif ou cosmothétique) peut servir à donner une démonstration pour le cas le plus général du théorème de Dirichlet. En addition à la méthode ici donnée et celle fournie par la théorie cyclotomique pour obtenir des progressions infinies de nombres relativement premiers entre eux, on peut se servir comme troisième méthode des \emph{cumulants} (les numérateurs et dénominateurs de fractions \NFolio{S4}{624}continues) et sans doute d'une infinité d'autres espèces de fonctions. Toute la difficulté consiste à trouver la \emph{forme} de progression convenable à chaque cas donné.

En ce qui regarde la théorie générale des diviseurs des fonctions cyclotomiques de toute espèce, nous renvoyons à notre article, intitulé: \emph{Excursus A: On the divisors of cyclotomic functions}; et en ce qui regarde la propriété des nombres cyclotomiques de la première et seconde espèce, privés de leur \emph{facteur singulier}, d'être relativement premiers entre eux, à un article paru dans le journal \emph{Nature} du mois de mars de cette année\Fn{Le cas de \(12x+5\) (page \EdPage{\Pp{S4-622}{622}} de la Note précédente) est mal expliqué. Afin de démontrer le théorème de Dirichlet pour ce cas il suffit de remarquer que chaque terme de rang impair (après le premier) dans la progression \(1\), \(2\), \(5\), \(26\), \(677\), \(\ldots\) est de la forme \(12m+5\), et chacun de ses facteurs \emph{premiers} de la forme \(4x+1\), c'est-à-dire de la forme \(12x+1\) ou \(12x+5\); conséquemment il contiendra au moins un facteur premier de la forme \(12x+5\).}.

\UnitStart{62}{PAPER 62}{62. Sur la réduction biorthogonale d'une forme linéo-linéaire à sa forme canonique}
\NFolio{S4}{638}\PaperTitle{Sur la réduction biorthogonale d'une forme linéo-linéaire à sa forme canonique}
\SourceLine{\emph{Comptes Rendus}, \textsc{cviii}. (1889), pp. 651--653.}
\textsc{Soit} \(F\) une fonction linéo-linéaire des deux séries de lettres
\[x_1, x_2, \ldots, x_n;\quad \xi_1, \xi_2, \ldots, \xi_n;\]
alors \(F\) contiendra \(n^2\) termes. En assujettissant les \(x\) et les \(\xi\) respectivement à deux substitutions orthogonales indépendantes, on introduit dans la transformée \(n^2-n\) quantités arbitraires, de sorte que, en leur donnant des valeurs convenables, on doit pouvoir faire disparaître ce nombre de termes en ne conservant que les \(n\) paires dont les arguments seront (par exemple)
\[x_1\xi_1, x_2\xi_2, \ldots, x_n\xi_n.\]

On peut nommer les multiples de ces arguments les \emph{multiplicateurs canoniques}; je vais donner la règle pour les déterminer, et en même temps pour trouver les deux substitutions orthogonales simultanées qui amènent la forme canonique. La marche à suivre sera parfaitement analogue à celle qui s'applique à la réduction d'une forme quadrique à \(n\) lettres à sa forme canonique au moyen d'une seule substitution orthogonale; mais on remarquera, \emph{a priori}, une distinction essentielle entre les deux questions. Pour le cas d'une seule quadrique, les multiplicateurs canoniques sont absolument déterminés; mais, pour le cas actuel, il est évident que chacun de ces multiplicateurs peut changer son signe, de sorte que ce sont les carrés de ces multiplicateurs qui doivent se présenter dans le résultat.

Il sera utile de rappeler quelques faits élémentaires sur les matrices. Le carré d'une matrice est la matrice qui se produit par la multiplication des lignes par les colonnes; il sera une matrice non symétrique dont les \emph{racines latentes} seront les carrés des racines latentes d'une matrice donnée. Au contraire, le produit d'une matrice par son transverse donnera (selon l'ordre de la multiplication) lieu à deux matrices symétriques qu'on obtient par la multiplication des lignes par des lignes ou bien par celle des colonnes par \NFolio{S4}{639}les colonnes; ces matrices seront distinctes, mais posséderont les mêmes racines latentes, c'est-à-dire en affectant tous les termes dans la diagonale de symétrie de l'un ou de l'autre avec la même addition, soit \(-\lambda\), le déterminant d'une matrice ainsi affectée sera le même pour l'un comme pour l'autre\Fn{Toutes ces racines latentes seront non seulement réelles (comme elles doivent l'être à cause de la forme symétrique de la matrice), mais aussi positives; car, en substituant \(\lambda\) à \(-\lambda\), les coefficients de l'équation latente (en commençant avec le dernier) sont, respectivement, le carré du déterminant complet, la somme des carrés des premiers mineurs, des seconds mineurs, etc., de la matrice déterminative (le premier coefficient étant l'unité et le second la somme des carrés des coefficients de la forme bilinéaire). Chacune de ces sommes sera un invariant biorthogonal, et le déterminant de la matrice déterminative lui-même sera un invariant gauche de la forme bilinéaire.\NPar Ajoutons que les deux matrices qui sont les carrés cauchiens de cette matrice, envisagées comme discriminants, fourniront deux quadriques (dont chacune contiendra un seul des deux systèmes donnés de lettres) qui seront des covariants orthogonaux simultanés de la fonction bilinéaire donnée.}.

En différentiant \(F\) par rapport aux \(x\) et aux \(\xi\), on obtient deux matrices, dont l'une sera la transverse de l'autre, que je nommerai les matrices déterminatives. Avec l'aide de ces matrices on obtient une solution complète du problème voulu.

(1) Pour déterminer les multiplicateurs canoniques:

Je dis que les racines latentes de leur produit seront les carrés des multiplicateurs canoniques.

Il peut arriver qu'un de ces multiplicateurs soit zéro; alors le dernier terme de l'équation aux racines latentes, qui n'est autre chose que le carré du déterminant d'une matrice déterminative, s'évanouit; et l'on voit que le cas de la disparition d'un des \(n\) termes dans la réduite canonique est indiqué par l'évanouissement du déterminant de la matrice déterminative.

(2) Pour trouver les deux substitutions orthogonales canoniques:

Prenons une des deux matrices symétriques affectées de \(-\lambda\) dans chaque terme de sa diagonale; en supprimant une quelconque de ses lignes, les \(n\) premiers mineurs de la matrice diminuée qui restent divisés chacun par la racine carrée de la somme de leurs carrés (fonctions de \(\lambda\)), en donnant à \(\lambda\) successivement les valeurs des \(n\) racines latentes, fourniront les \(n^2\) termes d'une des substitutions orthogonales, et de même on obtient l'autre substitution orthogonale en agissant semblablement \emph{pas à pas} sur l'autre matrice affectée: ainsi le problème de la réduction voulue est complètement résolu.

Prenons, par exemple,
\[F=8x\xi-x\eta-4y\xi+7y\eta.\]

\NFolio{S4}{640}(1) Pour trouver les multiplicateurs canoniques:

On prend la matrice déterminative dans ses deux formes
\[\begin{matrix} 8; & -1 \\ -4; & 7 \end{matrix},\quad \begin{matrix} 8; & -4 \\ -1; & 7 \end{matrix},\]
dont les produits affectés seront
\[\begin{matrix} 65-\lambda; & -39 \\ -39; & 65-\lambda \end{matrix},\quad \begin{matrix} 80-\lambda; & -36 \\ -36; & 50-\lambda \end{matrix}.\]
Ainsi, en se servant de l'un ou de l'autre, on obtient
\[\lambda^2-130\lambda+2704=0,\]
dont les racines sont \(26\) et \(104\), de sorte que \(\surd 26\) et \(2\surd 26\) seront les multiplicateurs canoniques.

(2) Pour trouver les substitutions, on assigne ses deux valeurs à
\[39:65-\lambda,\quad\text{c'est-à-dire}\quad 39:39\text{ et }39:-39\]
et à
\[36:80-\lambda,\quad\text{c'est-à-dire}\quad 36:54\text{ et }36:-24.\]
Ainsi l'on aura, pour les deux matrices de substitution,
\[\begin{matrix} \frac{1}{\surd 2}; & \frac{1}{\surd 2} \\ -\frac{1}{\surd 2}; & \frac{1}{\surd 2} \end{matrix}\text{ et }\begin{matrix} \frac{2}{\surd 13}; & \frac{3}{\surd 13} \\ -\frac{3}{\surd 13}; & \frac{2}{\surd 13} \end{matrix},\]
et, en effet, on vérifie facilement que
\[\begin{aligned} \surd 26\left(\frac{x}{\surd 2}+\frac{y}{\surd 2}\right)\left(\frac{2\xi}{\surd 13}+\frac{3\eta}{\surd 13}\right)&+2\surd 26\left(-\frac{x}{\surd 2}+\frac{y}{\surd 2}\right)\left(-\frac{3\xi}{\surd 13}+\frac{2\eta}{\surd 13}\right) \\ &=8x\xi-x\eta-4y\xi+7y\eta. \end{aligned}\]

Si l'on donne les deux matrices symétriques ayant les mêmes racines latentes qui doivent représenter respectivement les deux produits \emph{cauchiens} d'une matrice de l'ordre \(n\) par elle-même, on verra facilement que le problème de trouver cette dernière matrice a été virtuellement résolu plus haut, et que, comme le problème de trouver la véritable racine carrée d'une seule matrice générale donnée, il admet \(2^n\) solutions.

\UnitStart{63}{PAPER 63}{63. Sur la correspondance complète entre les fractions continues qui expriment les deux racines d'une équation quadratique dont les coefficients sont des nombres rationnels}
\NFolio{S4}{641}\PaperTitle{Sur la correspondance complète entre les fractions continues qui expriment les deux racines d'une équation quadratique dont les coefficients sont des nombres rationnels}
\SourceLine{\emph{Comptes Rendus}, \textsc{cviii}. (1889), pp. 1037--1041.}
\textsc{Si} \(u_i=\lambda_iu_{i-1}+u_{i-2}\) et \(u_{-1}=0\), \(u_0=1\), on peut appeler \(u_i\) un cumulant dont la succession \(\lambda_1\), \(\lambda_2\), \(\lambda_3\), \(\ldots\), \(\lambda_i\) est le type; désignons-le par \(t\).

Alors on peut représenter
\[\begin{array}{lcrl} \text{Par }{}^{\backprime}t & \text{la succession} & & \lambda_2, \lambda_3, \ldots, \lambda_i \\ \text{Par }t' & \text{„} & \lambda_1, & \lambda_2, \lambda_3, \ldots, \lambda_{i-1} \\ \text{Par }{}^{\backprime}t' & \text{„} & & \lambda_2, \lambda_3, \ldots, \lambda_{i-1}. \end{array}\]

De plus, on peut représenter par \(\theta t\) la réunion du type \(\theta\) suivi par le type \(t\); par \(\theta 0t\) ce que devient \(\theta t\) quand on intercale un zéro entre la succession \(\theta\) et la succession \(t\); par \(\theta(0t)^i\) la succession \(\theta\) suivie par la succession \(0t\) répétée \(i\) fois; et par \(t(0\theta)^i\tau\) ce que devient \(t\tau\) quand on intercale \(0\theta\) \(i\) fois entre le \(t\) et le \(\tau\).

\(T\) étant un type quelconque, on peut désigner par \([T]\) le cumulant dont \(T\) est le type.

Ainsi, si les éléments en \(T\) sont regardés comme les quotients partiels d'une fraction continue, et que, suivant la notation de l'immortel Lejeune-Dirichlet, on représente par \((T)\) la dernière convergente à cette fraction, on aura
\[(T)=[T]\div[{}^{\backprime}T].\]

Désignons par \(\underline{\theta}\) ce que devient \(\theta\) quand on renverse l'ordre, et par \(\bar{\theta}\) ce qu'il devient quand on change le signe de chacun de ses éléments. Posons
\[T_i=\underline{\theta}t(0t)^i\bar{\theta};\]
j'ai trouvé et démontré le lemme suivant\Fn{Pour établir cette proposition, on n'a besoin que de se servir des \emph{deux} identités suivantes. Si \(T=t\theta\), \[[T]=[t][\theta]+[t'][{}^{\backprime}\theta].\] \NPar Si \(T=t\theta\tau\), \[[T]=[t][\theta][\tau]+[t'][{}^{\backprime}\theta][\tau]+[t][\theta'][{}^{\backprime}\tau]+[t'][{}^{\backprime}\theta'][{}^{\backprime}\tau].\]\NPar On peut cependant ajouter que, de même, si \(T=t\theta\tau\omega\), \[\begin{aligned}{} [T]&=[t][\theta][\tau][\omega]+[t'][{}^{\backprime}\theta][\tau][\omega]+[t][\theta'][{}^{\backprime}\tau][\omega]+[t][\theta][\tau'][{}^{\backprime}\omega] \\ &+[t'][{}^{\backprime}\theta'][{}^{\backprime}\tau][\omega]+[t'][{}^{\backprime}\theta][\tau'][{}^{\backprime}\omega]+[t][\theta'][{}^{\backprime}\tau'][{}^{\backprime}\omega]+[t'][{}^{\backprime}\theta'][{}^{\backprime}\tau'][{}^{\backprime}\omega], \end{aligned}\] où l'on remarquera que les trois premiers produits de la deuxième ligne sont composés de deux (le premier et le dernier) de formes analogues, et d'un troisième d'une forme différente, et ainsi, en général, si le nombre des types partiels \(t\), \(\theta\), \(\tau\), \(\ldots\) est \(\underline{i}\), on aura \(2^{i-1}\) produits de cumulants partiels et de leurs dérivés simples et doubles; car il y aura \((i-1)\) intervalles entre les \(i\) types sur lesquels on doit faire tomber dans chaque manière possible \(1\), \(2\), \(3\), \(\ldots\) \((i-1)\) paires d'accents. Quand les types partiels deviennent monomiaux, les termes avec les accents doubles dans la somme des produits deviennent zéros, et l'on retrouve la règle connue pour exprimer un cumulant comme somme des produits des agrégats de ses éléments, en élisant\Sic{462} ou en traitant comme unités des paires et combinaisons de paires d'éléments consécutifs.}:

\NFolio{S4}{642}\emph{Les rapports des trois quantités \([T_i]:[{}^{\backprime}T_i]-[T_i']:[{}^{\backprime}T_i']\) sont indépendants de \(\underline{i}\); c'est-à-dire sont les mêmes que les rapports de}
\[[\underline{\theta}t\bar{\theta}]:[{}^{\backprime}\underline{\theta}t\bar{\theta}]-[\underline{\theta}t\bar{\theta}']:[{}^{\backprime}\underline{\theta}t\bar{\theta}'].\]
Avec l'aide de ce théorème et de l'équation qui exprime une propriété bien connue des convergentes successives de fractions continues, savoir
\[[T][{}^{\backprime}T']-[{}^{\backprime}T][T']=\pm 1,\]
on établit facilement le théorème suivant:

\emph{On peut écrire et d'une seule manière les deux racines d'une équation quadratique simultanément sous les formes}
\[(\theta t(0t)^{\infty}),\quad -(\bar{\theta}\underline{t}(0\underline{t})^{\infty}),\]
\emph{où tous les éléments de \(\theta\), sauf le dernier (qui peut être zéro), et tous les éléments de \(t\) sont positifs.}

Comme un simple corollaire de ce théorème de correspondance, en appliquant à la seconde forme la méthode donnée par Dirichlet pour \emph{régulariser} une succession de quotients partiels dont quelques-uns au commencement sont négatifs, on voit que les périodes des deux fractions convergentes contiendront les mêmes éléments, mais en ordre inverse.

Un exemple fera mieux comprendre la portée du théorème.

Prenons l'équation
\[23x^2-68x+50=0,\]
dont les racines sont
\[\frac{34+\surd 6}{23},\quad \frac{34-\surd 6}{23}.\]

On trouve, pour le développement de ces deux quantités, les fractions périodiques en fractions continues
\[(1, 2, 1, 2; 4, 2; 4, 2; 4, 2; \ldots)\]
et
\[(1, 1, 1, 2; 2, 4; 2, 4; 2, 4; \ldots)\]
respectivement.

\NFolio{S4}{643}Or, en écrivant
\[\theta=1, 2,\quad t=1, 2, 3,\]
on aura
\[\begin{aligned} (\theta t(0t)^{\infty})&=(1, 2, 1, 2, 3, 0, 1, 2, 3, 0, 1, 2, 3, 0, 1, 2, \ldots) \\ &=(1, 2, 1, 2; 4, 2; 4, 2; 4, 2; \ldots), \end{aligned}\]
ce qui répond à la première racine.

On aura aussi
\[\begin{aligned} (\bar{\theta}\underline{t}(0\underline{t})^{\infty})&=(-1, -2, 3, 2, 1, 0, 3, 2, 1, 0, 3, \ldots) \\ &=(-1, -2, 3; 2, 4; 2, 4; \ldots), \end{aligned}\]
laquelle convergente, \emph{régularisée} selon les règles de Dirichlet\Fn{\emph{Vorlesungen über Zahlentheorie}, § 80; 1871.}, peut être remplacée par
\[(-2, 1, 0, 1, 2; 2, 4; 2, 4; \ldots),\]
c'est-à-dire
\[(-2, 2, 2; 2, 4; 2, 4; \ldots),\]
ce qui, selon les mêmes règles, équivaut à
\[-(1, 1, 1, 2; 2, 4; 2, 4; \ldots),\]
laquelle est la valeur prise négativement de la seconde racine.

Terminons par l'exemple très simple
\[x^2-10x-1=0,\]
dont les deux racines sont \(5+\surd 26\), \(5-\surd 26\), qui équivalent aux fractions continues
\[(10, 10, 10, \ldots),\quad -(0, 10, 10, 10, \ldots).\]

Faisons
\[\theta=9, 0,\quad t=1, 9.\]
Alors \((\theta t(0t)^{\infty})\) devient
\[(9, 0; 1, 9; 0, 1, 9; 0, 1, 9; \ldots),\]
c'est-à-dire
\[(10; 10; 10; \ldots),\]
la première racine; et \((\bar{\theta}\underline{t}(0\underline{t})^{\infty})\) devient
\[(-9, 0; 9, 1; 0, 9, 1; 0, 9, 1; \ldots),\]
ce qui équivaut à
\[(0, 10, 10, \ldots),\]
laquelle est la valeur prise négativement de la seconde racine.

On comprendra que dans les formules pour une racine et la négative de l'autre, rien n'empêche que le \(\theta\) disparaisse et qu'ainsi les formules deviennent
\[(t(0t)^{\infty}),\quad (\underline{t}(0\underline{t})^{\infty})\]
respectivement.

\NFolio{S4}{644}Dans le cas où les deux racines sont égales, mais de signes contraires, non seulement le \(\underline{\theta}\) disparaît, mais aussi le \(\underline{t}\) devient symétrique: ainsi l'on retrouve la forme applicable à l'équation \(Ax^2-\beta=0\), pour lequel cas la racine positive peut être mise sous la forme
\[(abc, \ldots, cba, 0, abc, \ldots, cba, 0, abc),\]
c'est-à-dire
\[(a_jbc, \ldots, cb, 2a_jbc, cb, 2a_j\Sic{463}).\]

On peut encore simplifier un peu les expressions pour \(x\) et \(x'\) (où \(x\) et \(x'\) sont les racines de la même équation quadratique) en écrivant
\[x=(\theta(t, 0)^{\infty}),\quad x'=-(\bar{\theta}(\underline{t}, 0)^{\infty}),\]
formule vraiment surprenante par sa simplicité et sa symétrie.

\UnitStart{64}{PAPER 64}{64. Sur la représentation des fractions continues qui expriment les deux racines d'une équation quadratique}
\NFolio{S4}{645}\PaperTitle{Sur la représentation des fractions continues qui expriment les deux racines d'une équation quadratique}
\SourceLine{\emph{Comptes Rendus}, \textsc{cviii}. (1889), pp. 1084--1086.}
\textsc{Nous} avons donné dans une Note précédente, pour les deux racines \(x\) et \(x'\) d'une équation quadratique à coefficients entiers, les formules jumelles
\[x=(t(\tau 0)^{\infty}),\quad -x'=(\bar{t}(\underline{\tau}0)^{\infty}).\]

Mais ces formules admettent encore une simplification importante au moyen des considérations suivantes.

Un type peut être nommé \emph{omni-positif} ou \emph{omni-négatif} quand tous ses éléments sont positifs pour un des cas et tous négatifs pour l'autre: il sera nommé \emph{homonyme} quand il est \emph{ou} omni-positif \emph{ou} omni-négatif sans spécifier lequel des deux il est.

Le zéro sera regardé comme un \emph{nombre} (non pas neutre, mais) \emph{amphibolique}, c'est-à-dire qui est en même temps positif et négatif, de sorte qu'un type omni-positif ou omni-négatif ne cesse pas d'être homonyme en y ajoutant ou y entremêlant un ou plusieurs zéros.

De plus, on remarquera que \((\bar{T})=-(T)\).

Alors la théorie, atteignant son dernier terme de simplicité et de généralité, donne lieu à l'énoncé suivant:

\emph{En supposant que \(t\) est un type homonyme quelconque et \(\tau\) un autre, et que \(x\), \(x'\) sont les deux racines d'une équation quadratique à coefficients entiers, on aura toujours}
\[x=(t\tau^{\infty}),\quad x'=(t0(\bar{\tau}\Sic{464})^{\infty})\]
\emph{avec la faculté à \(t\) de disparaître.}

Ainsi, par exemple, en supposant que \(t\) disparaisse et que \(\tau\) devienne monomial et égal à \(a\), si
\[x=(a, a, a, \ldots, \text{\emph{ad infinitum}}),\]
on aura
\[x'=(0, -a, -a, \ldots, \text{\emph{ad infinitum}}),\] \NFolio{S4}{646}c'est-à-dire
\[x'=-(0, a, a, a, \ldots, \text{\emph{ad infinitum}});\]
de sorte que
\[x'=-\frac{1}{x}\FnM{fr460}.\]\FnT{fr460}{Et, en général, quand \(x=-\frac{1}{x'}\), on aura \[x=((\theta)^{\infty}),\] où \(\theta\) est un type symétrique, ce qui est le théorème de Gallois\Sic{465} (\emph{Journal de Liouville}, t. \textsc{ii\Sic{466}}. p. 385).\NPar De même, si \(x=((\theta 0)^{\infty})\) (\(\theta\) étant symétrique) et ainsi \(\underline{\theta}=\theta\), on aura \[-x'=((00\theta 0)^{\infty})=((\theta 0)^{\infty})=x,\] de sorte que \(((\theta 0)^{\infty})\) est la forme générale de la fraction continue qui exprime la racine carrée d'une quantité rationnelle quelconque.}

On remarquera que les types \(t\tau^{\infty}\), \(t0\bar{\underline{\tau}}^{\infty}\) sont mutuellement inverses l'un de l'autre, car \((t00\bar{\bar{\underline{\underline{\tau}}}}^{\infty})=(t\tau^{\infty})\).

Nous nous sommes déjà servi dans nos conférences, tenues à King's College London en 1859, sur la détermination du nombre de solutions en nombres entiers d'un système d'équations numériques\Fn{Inédites jusqu'à ce jour, mais qui doivent paraître prochainement dans l'\emph{American Journal of Mathematics}. C'est dans nos recherches sur ce sujet que nous avons rencontré et discuté la théorie géométrique de dispositions de points dans un plan et dans l'espace que notre éminent Confrère M. Halphen a retrouvée indépendamment depuis et à laquelle il a donné le nom de \emph{théorie d'aspects}. C'est en réduisant la détermination du nombre de solutions en nombres entiers d'un système de \(3\) équations à dépendre d'un agrégat de pareilles déterminations pour des systèmes de \(2\) équations que cette théorie s'est forcément mise en évidence pour les points dans un plan. De même, en faisant dépendre le problème pour un système de \(4\) de celui de systèmes de \(3\) équations, on est amené à une théorie semblable pour l'espace; bien entendu, l'œil regardé comme un seul point dans la théorie pour le plan devient linéaire, ou, ce qui revient à la même chose, un système de deux points, pour l'espace.}, avec grand avantage de cette idée d'une série de quantités omni-positive, omni-négative ou homonyme et de la conception du caractère du zéro comme appartenant aux deux catégories des quantités positives et négatives à la fois.

Dans une Note à suivre, nous nous proposons de faire connaître la connexion\Fn{Pour l'établir, nous nous servons encore de notre théorème de l'immutabilité des rapports de \([{}^{\backprime}T']:[T']-[{}^{\backprime}T]:[T]\) quand \(T=t\tau(0\tau)^i\bar{\underline{t}}\) pour toute valeur positive et entière de \(i\).} remarquable qui subsiste entre les racines de l'équation
\[ax^2+2bx+c=0\]
et les développements en fractions continues des fractions ordinaires \(\frac{p\pm bq}{aq}\), où \(p\), \(q\) sont les nombres de Pell qui appartiennent au déterminant \(b^2-ac\), et, si nous ne nous sommes pas trompé, nous espérons fonder là-dessus une règle pour l'extraction simultanée des deux racines de l'équation au moyen de ces deux développements.

\UnitStart{65}{PAPER 65}{65. Sur la valeur d'une fraction continue finie et purement périodique}
\NFolio{S4}{647}\PaperTitle{Sur la valeur d'une fraction continue finie et purement périodique}
\SourceLine{\emph{Comptes Rendus}, \textsc{cviii}. (1889), pp. 1195--1198.}
\textsc{On} sait que la valeur de la fraction purement périodique infinie \((t^{\infty})\), où \(t\) est un type (c'est-à-dire une succession) d'éléments quelconques, est la racine positive de l'équation
\[[{}^{\backprime}t]x^2-([t]-[{}^{\backprime}t'])x-[t']=0. \tag{1}\]

Cela conduit naturellement à la question de trouver la valeur de la fraction continue analogue périodique mais finie \((t^n)\).

Avec l'aide de notre formule donnée dans une Note précédente, qui sert à exprimer un cumulant à un type composé de \(i\) types partiels comme une somme de \(2^{i-1}\) produits des \(i\) cumulants partiels et leurs dérivées simples et doubles, on peut résoudre cette question sans aucune difficulté.

On a
\[(t^n)=\frac{[t^n]}{[{}^{\backprime}t^n]}=\frac{[t^n]}{[{}^{\backprime}tt^{n-1}]}.\]
Soient
\[[t^n]=u_n,\quad [{}^{\backprime}tt^{n-1}]={}^{\backprime}t\Sic{467}v_n,\]
on trouve que \(v_n\) sera une fonction entière et l'on établit, au moyen de la formule citée, entre \(u_n\) et \(v_n\) les équations aux différences
\[u_n-au_{n-1}-Bu_{n-2}=cBv_{n-2},\quad v_{n-1}-cv_{n-2}=u_{n-2},\]
où
\[a=[t],\quad B=[{}^{\backprime}t][t'],\quad c=[{}^{\backprime}t'].\]
Donc
\[\begin{gathered} Bv_{n-1}=u_n-au_{n-1}, \\ av_n+(B-ac)v_{n-1}=u_n=v_{n+1}-cv_n, \\ v_{n+1}-(a+c)v_n+(-)^{\mu-1}v_{n-1}=0 \end{gathered}\]
[car \(B-ac=(-)^{\mu-1}\), \(\mu\) étant le nombre d'éléments en \(t\)].

Conséquemment, par un principe bien connu, \(v_n\) et \(u_n\) seront les coefficients de \(k^n\) dans le développement d'une fraction de la forme
\[\frac{A+Bk}{1-(a+c)k-\epsilon k^2},\] \NFolio{S4}{648}où \(\epsilon=(-)^{\mu}\), \(A\) et \(B\) étant convenablement déterminés pour l'un et pour l'autre cas.

Or
\[\begin{aligned} u_0&=1,\quad u_1=a, \\ v_0&=0,\quad v_1=1. \end{aligned}\]
Donc \(u_n\) est le coefficient de \(k^n\) en \(\frac{1-ck}{1-(a+c)k-\epsilon k^2}\) et \(v_n\) le coefficient de \(k^n\) en \(\frac{k}{1-(a+c)k-\epsilon k^2}\), de sorte que, si l'on écrit
\[\Phi_n(x)=x^n+(n-1)\epsilon x^{n-2}+\frac{(n-2)(n-3)}{2}\epsilon^2x^{n-4}+\ldots\]
jusqu'au premier terme qui devient zéro, on aura
\[v_n=\Phi_{n-1}(a+c)\]
et
\[u_n=\Phi_n(a+c)-c\Phi_{n-1}(a+c).\]

Ainsi l'on voit que
\[(t^n)=\frac{(\Phi_n-[{}^{\backprime}t']\Phi_{n-1})(a+c)}{[{}^{\backprime}t]\Phi_{n-1}(a+c)}.\]

On peut aussi exprimer \(u_n\) et \(v_n\) au moyen des racines de l'équation
\[m^2-([t]+[{}^{\backprime}t'])m-\epsilon=0,\]
dont on remarquera que le déterminant \(\frac{1}{4}([t]+[{}^{\backprime}t'])^2+\epsilon\) est le même que celui de l'équation (1), puisque
\[\frac{1}{4}([t]-[{}^{\backprime}t'])^2+[{}^{\backprime}t][t']=\frac{1}{4}([t]+[{}^{\backprime}t'])^2+\epsilon;\]
car, en supposant que \(\rho\) et \(\sigma\) sont les deux racines, on aura
\[\frac{u_n}{v_n}=\frac{A\rho^n-B\sigma^n}{\rho^n-\sigma^n},\]
où \(A\), \(B\) sont des quantités connues; et, en supposant que \(\rho^2=>\sigma^2\), on aura \(\frac{u_{\infty}}{v_{\infty}}=A\) et \((t^{\infty})=\frac{A}{{}^{\backprime}t}\Sic{468}\), laquelle valeur on identifiera facilement avec la racine positive de l'équation
\[[{}^{\backprime}t]x^2-([t]-[{}^{\backprime}t'])x-[t']=0.\]

Si l'on suppose que les éléments de \(t\) sont \(m\) en nombre et tous identiques avec l'unité, on aura
\[[{}^{\backprime}t]=[1^{m-1}],\quad [{}^{\backprime}t^n]=[1^{mn-1}],\]
et l'on obtient la formule peut-être nouvelle
\[\frac{\Phi_{mn-1}(1)}{\Phi_{m-1}(1)}=\Phi_{n-1}(\Psi_m),\]
où \(\Psi_m=\Phi_m(1)+\Phi_{m-2}(1)\).

\NFolio{S4}{649}Si l'on suppose que \(m\) est impair, \(\epsilon\) sera positif et \(\Psi_m\) prendra la forme
\[1 + m + m\frac{m-3}{2} + m\frac{(m-4)(m-5)}{2.3} + \ldots,\]
en s'arrêtant au premier terme qui devient zéro.

Cette formule donne naissance à un corollaire intéressant. Supposons que la somme de deux termes séparés par un seul dans la série \emph{phyllotactique} 1, 2, 3, 5, 8, 13, 21, \ldots est un nombre premier \(p\). Soit \(m\), \(m-2\) l'ordre de ces deux termes; alors je dis que le quotient du nombre de l'ordre \(mi-1\) par celui de l'ordre \(m-1\) (nombre toujours entier) par rapport au module \(p\) sera congru à l'unité si \(i\) est impair et à zéro si \(i\) est pair; de plus, dans ce dernier cas où \(i=2j\), le quotient de ce quotient divisé par \(p\) sera congru à \((-)^j(j+1)\) par rapport au même module \(p\).

On pourrait tirer sans doute d'autres théorèmes analogues, mais apparemment moins simples, au moyen de l'équation
\[[t^n] = \Phi_n[t] - [t']\Phi_{n-1}[t]\Sic{469}.\]

C'est une chose qu'on n'avait nul droit (\emph{a priori}) d'attendre que le quotient \([{}^{\backprime}t^n]\div[{}^{\backprime}t]\), au lieu d'être une fonction rationnelle et entière de quatre quantités \([t]\), \([{}^{\backprime}t]\), \([t']\), \([{}^{\backprime}t']\) ou (ce qui est équivalent) rationnelle et fractionnelle de \([t]\), \([{}^{\backprime}t]\), \([t']\), est en effet une fonction rationnelle et entière d'une seule quantité, savoir de \([t]+[{}^{\backprime}t']\), c'est-à-dire est un nombre \emph{phyllotactique} affecté ou paramétrique, nom qu'on peut convenablement donner à la valeur de \([x^n]\), où \(x\) est monomial et entier, \([1^n]\) prenant alors le nom de \emph{nombre phyllotactique simple} ou \emph{unitaire}.

\UnitStart{70}{PAPER 70}{70. Sur le rapport de la circonférence au diamètre}
\NFolio{S4}{680}\PaperTitle{Sur le rapport de la circonférence au diamètre}
\SourceLine{\emph{Comptes Rendus}, \textsc{cxi}. (1890), pp. 778--780. See p. 682, below; footnote.}
\textsc{En} étudiant la preuve de Lambert, du théorème que \(\pi\) ne peut pas être la racine carrée d'un nombre entier, je crois avoir trouvé le moyen d'en faire l'extension au théorème de Lindemann, c'est-à-dire que \(\pi\) ne peut pas être la racine d'une équation rationnelle. Par exemple, supposons que \(\pi\) soit une racine de l'équation
\[Ax^2+Bx+C=0,\]
ou en mettant \(Ax=\rho\), que \(A\pi\) soit une racine de
\[\rho^2+B\rho+AC=0;\]
prenons un nombre entier \(K\), tel que \(K(B\Sic{477}-A\pi)\) soit de la forme
\[2m\pi+(1-\theta)\frac{\pi}{2},\]
\(\theta\) étant \(<1\); en mettant \(K\rho=R\), nous aurons l'équation
\[R^2+DR+E=0,\tag{1}\]
dont \(KA\pi\) sera une racine et l'autre une quantité dont la tangente sera positive, \(\eta\).

Considérons la fraction continue
\[S=3-\frac{R^2}{5-}\,\frac{R^2}{7-}\ldots,\]
en mettant \(R=KA\pi\), on aura
\[S=0;\]
en mettant \(R=\eta\Sic{478}\), on aura
\[S'=\eta.\]

Or, prenons un nombre \(\nu\) tel que \(2\nu>R^2\) et considérons les deux fractions continues
\[S_\nu=\frac{R^2}{2\nu+1-}\,\frac{R^2}{2\nu+3-}\,\frac{R^2}{2\nu+5}\Sic{479}\ldots,\]
\[S'_\nu=\frac{R'^2}{2\nu+1-}\,\frac{R'^2}{2\nu+3-}\,\frac{R'^2}{2\nu+5}\Sic{480}\ldots,\] \NFolio{S4}{681}\(R\), \(R'\) étant les deux racines de l'équation quadratique (1)
\[S_\nu=\frac{B}{A},\quad S_{\nu+1}=\frac{C}{B},\quad S_{\nu+2}=\frac{D}{C},\quad\ldots,\]
\(A\), \(B\), \(C\), \(D\), \(\ldots\) étant des fonctions linéaires avec des coefficients entiers de \(R\), et l'on aura
\[S'_\nu=\frac{B'-B'_1\eta}{A'-A'_1\eta},\quad S'_{\nu+1}=\frac{C'-C'_1\eta}{B'-B'_1\eta},\quad\ldots,\]
\(A'\), \(B'\), \(C'\) étant les mêmes fonctions de \(R'\) que le sont \(A\), \(B\), \(C\) de \(R\).

Or, on peut démontrer que \(A'\), \(B'\), \(C'\), \(\ldots\) seront des nombres positifs, et \(\frac{A'}{A'_1}\), \(\frac{B'}{B'_1}\), \(\frac{C'}{C'_1}\ldots\) chacune \(>\eta\).

De plus, toutes les fractions \(\frac{B'-B'_1\eta}{A'-A'_1\eta}\) seront des quantités positives et moindres que l'unité.

Mais \(\frac{B'}{A'}-\frac{B'-B'_1\eta}{A'-A'_1\eta}=\frac{R'^2\eta}{A'^2\left(1-\frac{A'_1}{A'}\eta\right)}\Sic{481}\), dont le dénominateur sera nécessairement positif.

Donc la quantité positive \(\frac{B'}{A'}\) égale une fraction positive diminuée d'une autre fraction positive.

Donc \(\frac{B'}{A'}\) et les quantités semblables, \(\frac{C'}{B'}\), \(\frac{D'}{C'}\), \(\ldots\), seront toutes des fractions positives et moindres que l'unité.

Donc \(\frac{BB'}{AA'}\), \(\frac{CC'}{BB'}\), \(\frac{DD'}{CC'}\), \(\ldots\) seront des fractions possédant ce même caractère.

Mais tous ces \emph{produits} \(AA'\), \(BB'\), \(CC'\) seront des \emph{nombres entiers}, ce qui est impossible.

Je crois pouvoir faire une démonstration tout à fait semblable pour établir que \(\pi\) ne peut pas être la racine d'une équation d'un degré quelconque dont toutes les racines sont réelles. Pour le cas d'équations avec des racines imaginaires, il y aura quelque chose de plus à faire pour achever la démonstration; mais j'ai lieu de croire qu'avec l'aide de la théorie des modules de quantités imaginaires il n'y aura pas de grosses difficultés à vaincre. Enfin j'ajoute que deux quantités réelles ou imaginaires, dont l'une est la tangente ou le logarithme népérien de l'autre, ne peuvent être toutes les deux fonctions algébriques des racines de la même équation irréductible, à coefficients entiers.

\UnitStart{71}{PAPER 71}{71. Preuve que π ne peut pas être racine d'une équation algébrique à coefficients entiers}
\NFolio{S4}{682}\PaperTitle{Preuve que \(\pi\) ne peut pas être racine d'une équation algébrique à coefficients entiers\Fn{Cette Note doit être substituée à la Note de l'auteur qui a été insérée, par suite d'un malentendu, dans les \emph{Comptes rendus} du 24 novembre dernier. La Note précédente, qui ne traitait que le cas le plus restreint du théorème du texte, est affectée d'inexactitudes qui la rendent de nulle valeur.}}
\SourceLine{\emph{Comptes Rendus}, \textsc{cxi}. (1890), pp. 866--871.}
\textsc{Lemme.} \emph{Soit}
\[J=\cfrac{\epsilon m}{n+\cfrac{\epsilon'm'}{n'+\cfrac{\epsilon''m''}{n''+\ddots,}}}\]
\emph{où \(\epsilon^2=\epsilon'^2=\epsilon''^2=\ldots=1\); \(n\), \(n'\), \(n''\), \(\ldots\) sont des nombres réels positifs et plus grands que l'unité; \(m\), \(m'\), \(m''\), \(\ldots\), des nombres réels ou complexes, et où chaque quotient partiel est assujetti à la condition que \(n-1\) est plus grand que le module de \(m\).}

Alors je dis que le module de \(J\) sera moindre que l'unité.

Supposons que ces conditions soient satisfaites par \(\frac{m}{n}\), \(\frac{m_{\prime}}{n_{\prime}}\).

Soit
\[m=\alpha+i\beta.\]
Par hypothèse
\[n-1>\surd(\alpha^2+\beta^2).\]

Servons-nous de \(M(x)\) pour signifier le module de \(x\), alors
\[M\left(\frac{m}{n}\right)=\frac{M(m)}{n}<\frac{n-1}{n}<1,\]
de sorte que, si \(\frac{m}{n}=\alpha_{\prime}+i\beta_{\prime}\), \(\alpha_{\prime}^2+\beta_{\prime}^2<1\) et, à plus forte raison, \(\alpha_{\prime}^2<1\),
\[M\left(\frac{m_{\prime}}{n_{\prime}+\frac{m}{n}}\right)=\frac{M(m_{\prime})}{M(n_{\prime}+\alpha_{\prime}+i\beta_{\prime})}=\frac{M(m_{\prime})}{\surd\{(n_{\prime}+\alpha_{\prime})^2+\beta_{\prime}^2\}}<\frac{M(m_{\prime})}{n_{\prime}-1},\] \NFolio{S4}{683}car \((n_{\prime}+\alpha_{\prime})^2\), quand \(\alpha_{\prime}\) est compris entre les limites \(1\), \(-1\), est plus grand que \((n_{\prime}-1)^2\).

Donc, par hypothèse,
\[M\left(\frac{m_{\prime}}{n_{\prime}+\frac{m}{n}}\right)<1,\]
et, évidemment, par le même raisonnement, on trouve successivement
\[M\left(\frac{m}{n}\right),\quad M\left(\cfrac{m_{\prime}}{n_{\prime}+\cfrac{m}{n}}\right),\quad M\left(\cfrac{m_{\prime\prime}}{n_{\prime\prime}+\cfrac{m_{\prime}}{n_{\prime}+\cfrac{m}{n}}}\right),\quad\ldots\]
ou, ce qui revient à la même chose, toutes les quantités
\[M\left(\frac{\epsilon m}{n}\right),\quad M\left(\cfrac{\epsilon_{\prime}m_{\prime}}{n_{\prime}+\cfrac{\epsilon m}{n}}\right),\quad M\left(\cfrac{\epsilon_{\prime\prime}m_{\prime\prime}}{n_{\prime\prime}+\cfrac{\epsilon_{\prime}m_{\prime}}{n_{\prime}+\cfrac{\epsilon m}{n}}}\right),\quad\ldots\]
seront moindres que l'unité\Fn{Ce lemme peut être envisagé comme une application de la proposition 8, \textsc{iii} d'Euclide. En prenant \(O\) le centre d'un cercle à rayon unité et \(N\) un point extérieur à ce cercle, Euclide y enseigne que le segment de \(ON\), compris entre \(N\) et le contour convexe, sera moindre que toute autre ligne droite menée de \(N\) au cercle: à plus forte raison il sera moindre que la distance de \(N\) à un point quelconque d'un cercle intérieur au premier. Voir la Note au bas de la page pour une addition qu'on doit faire à ce lemme.}.

Nous allons démontrer, à l'aide de ce lemme, que, si \(\theta\) est une racine d'une équation \emph{irréductible} à coefficients entiers, tang \(\theta\) ne peut pas être rationnel ou même une fonction rationnelle à coefficients rationnels de \(\theta\).

Supposons que \(A\theta^n+B\theta^{n-1}+\ldots+L=0\) et que tang \(\theta\) soit une fonction rationnelle de \(\theta\). On peut supposer que \(A=1\), car, si nous écrivons \(\theta'=A\theta\)\Fn{Voir le scolie pour le cas plus général où les coefficients de l'équation en \(\theta\) sont des nombres complexes.}, alors l'équation pour \(\theta'\) peut s'exprimer semblablement à celle pour \(\theta\), mais avec le premier coefficient égal à l'unité. De plus, si l'on peut démontrer que tang \(\theta'\) ne peut pas être une fonction rationnelle de \(\theta'\), alors, puisque \(\theta'=A\theta\), et conséquemment tang \(\theta'\), est une fonction rationnelle de tang \(\theta\), il s'ensuivra que, si tang \(\theta\) est une fonction rationnelle de \(\theta\), tang \(\theta'\) sera une fonction rationnelle de \(\theta'\), ce qui est contraire à la supposition faite\Fn{L'illustre Legendre aurait, il me semble, dû faire une transformation analogue dans sa présentation célèbre de la preuve de Lambert de son théorème (Note IV, \emph{Éléments de Géométrie}). Pour avoir négligé cette précaution, la succession infinie de quantités toujours décroissantes qu'il trouve par le moyen du lemme de Lambert ne forme pas nécessairement une succession de nombres entiers, mais de tels nombres divisés par des puissances toujours croissantes de \(A\), le dénominateur de \(\theta\), supposé rationnel, exprimé comme fraction vulgaire réduite, ce qui n'est nullement impossible.}.

\NFolio{S4}{684}Donc, nous pouvons supposer que l'équation en \(\theta\) soit de la forme
\[\theta^n+B\theta^{n-1}+\ldots+L=0.\]

Évidemment on peut aussi supposer que l'équation en \(\theta\) soit irréductible.

Écrivons \(\theta\text{ tang }\theta=\tau(\theta)\), de sorte que
\[\tau(\theta)=\cfrac{\theta^2}{1-\cfrac{\theta^2}{3-\cfrac{\theta^2}{5-\ddots,}}}\]
on trouvera
\[\cfrac{\theta^2}{3-\cfrac{\theta^2}{5-\ddots}}=\frac{\tau(\theta)-\theta^2}{\tau(\theta)},\]
\[\cfrac{\theta^2}{5-\cfrac{\theta^2}{7-\ddots}}=\frac{\tau(\theta)(3-\theta^2)-3\theta^2}{\tau(\theta)-\theta^2},\]
\[\cfrac{\theta^2}{7-\cfrac{\theta^2}{9-\ddots}}=\frac{\tau(\theta)(15-6\theta^2)-15\theta^2+\theta^4}{\tau(\theta)(3-\theta^2)-3\theta^2},\]
et, en nommant
\[\cfrac{\theta^2}{2r+1-\cfrac{\theta^2}{2r+3-\ddots}}=\Theta_r(\theta),\]
\[\begin{array}{l}\Theta_r(\theta)=\frac{A_{r+1}(\theta)\tau(\theta)-B_{r+1}(\theta)}{A_r(\theta)\tau(\theta)-B_r(\theta)},\\\Theta_{r+1}(\theta)=\frac{A_{r+2}(\theta)\tau(\theta)-B_{r+2}(\theta)}{A_{r+1}(\theta)\tau(\theta)-B_{r+1}(\theta)}.\\\hdotsfor{1}\\\hdotsfor{1}\end{array}\]

Soit \(\Theta_{r,i}(\theta)\) ce que devient \(\Theta_r(\theta)\) quand on substitue \(\theta_i\) pour \(\theta\) dans la valeur de \(\tau(\theta)\). Si, pour une certaine racine \(\theta_i\) de l'équation supposée en \(\theta\), \(\tau_{r,i}(\theta)=\tau_r(\theta_i)\), alors \(\tau_{r,i}(\theta)\)\Sic{482} en vertu du lemme aura un module moindre que l'unité; sinon, ce module deviendra éventuellement et restera, pour une certaine valeur \(r\), et pour toute valeur supérieure, au-dessous d'une certaine limite, parce que dans ce cas \(\Theta_{r,i}(\theta)\) différera et continuera à différer par une quantité aussi petite qu'on veut de \(\frac{A_{r+1}(\theta_i)}{A_r(\theta_i)}\) (dont le module a une limite supérieure dépendant de la grandeur de \(\theta_i\)) quand \(r\) est pris suffisamment grand. Cela sera développé au long dans une Communication ultérieure.

Supposons que \(N\) soit le plus grand des modules carrés des \(n\) racines, \NFolio{S4}{685}\(\theta_1\), \(\theta_2\), \(\theta_3\), \(\ldots\), \(\theta_n\) les \(n\) racines de l'équation proposée en \(\theta\). Prenons \(2r>N\); alors, en vertu du lemme\Fn{On doit sous-entendre par le \emph{lemme} la proposition ainsi nommée au commencement de cette Note, mais avec l'addition essentielle, facilement prouvée, que quand les \(n\) croissent continuellement et les \(m\) restent constants, alors, en commençant avec un \(r\) suffisamment grand, le module de \(J\) deviendra une quantité aussi petite que l'on veut.} et à cause du principe énoncé plus haut, on aura éventuellement (en prenant \(2r-N\) suffisamment grand) le produit des modules de \(\Theta_r(\theta_1)\), \(\Theta_r(\theta_2)\), \(\ldots\), \(\Theta_r(\theta_n)\) moindre que l'unité pour une certaine valeur de \(r\) et toute valeur de \(r\) supérieure à celle-ci.

Or, remarquons que, à cause de la valeur l'\emph{unité} du coefficient de \(\theta^n\) dans l'équation en \(\theta\), tous les \(A(\theta)\) et les \(B(\theta)\) seront des fonctions linéaires et \emph{entières} de \(\theta\), \(\theta^2\), \(\ldots\), \(\theta^{n-1}\), car si \(\mu>n-1\), \(\theta^\mu\) devient une fonction linéaire et entière de \(\theta\), \(\theta^2\), \(\ldots\), \(\theta^{n-1}\).

Ainsi, en supposant que \(k\) soit un nombre tel qui\Sic{483} rende \(k\tau(\theta)\) une fonction linéaire entière de \(\theta\), \(\theta^2\), \(\ldots\), \(\theta^{n-1}\), pour toute valeur de \(r\),
\[k[A_r(\theta)\tau(\theta)-B_r(\theta)]\]
sera une fonction rationnelle et entière de \(\theta\); or, en vertu de ce qui a été dit, le produit des modules de
\[\Theta_\mu(\theta_1),\quad\Theta_\mu(\theta_2),\quad\ldots,\quad\Theta_\mu(\theta_n)\]
sera moindre que l'unité quand \(\mu\) est plus grand que le nombre que nous avons nommé \(r\). Mais le produit des modules de \(n\) quantités est le module de leur produit; donc
\[\begin{array}{l}k^n\Pi[A_r(\theta)\tau(\theta)-B_r(\theta)],\\k^n\Pi[A_{r+1}(\theta)\tau(\theta)-B_{r+1}(\theta)],\\k^n\Pi[A_{r+2}(\theta)\tau(\theta)-B_{r+2}(\theta)],\\\hdotsfor{1}\\\hdotsfor{1}\end{array}\]
formeront une succession infinie de nombres entiers décroissants, ce qui est impossible\Fn{Voir le scolie pour le cas plus général où l'équation en \(\theta\) a des coefficients complexes.}.

Ainsi \(\tau(\theta)\) et conséquemment tang \(\theta\) ne peut pas être une fonction rationnelle de \(\theta\) quand \(\theta\) est racine d'une équation à coefficients entiers.

Si nous supposons que tang \(\theta\) soit une quantité rationnelle pure et simple, cela ne fait nul changement dans notre raisonnement; ainsi, puisque tang \(\pi\) \(\bigl(\)ou bien si l'on veut tang \(\frac{\pi}{4}\)\(\bigr)\) est rationnel, \(\pi\) ne peut pas être la racine d'une équation algébrique à coefficients entiers.

Je démontre par un procédé à peu près pareil à ce qui précède, la proposition inverse, c'est-à-dire que, si tang \(\theta\) est racine d'une équation algébrique, alors \(\theta\) ne peut pas être une fonction rationnelle à coefficients rationnels de tang \(\theta\). Or, dans cette théorie, il n'y a nulle distinction entre les quantités réelles et complexes, de sorte que \(\surd(-1)\) compte comme quantité entière. Donc tang \(\surd(-1)\), et conséquemment \(e\), base des logarithmes népériens (qui \NFolio{S4}{686}en est une fonction algébrique) ne peut pas être racine d'une équation algébrique à coefficients entiers. En réunissant les deux procédés applicables à ces deux cas, on parvient à démontrer un théorème plus général, à savoir:

\emph{Si une fonction trigonométrique quelconque et son amplitude sont liées ensemble par une équation algébrique à coefficients entiers, ni l'une ni l'autre ne peut satisfaire à une équation algébrique à coefficients entiers, et comme cas particulier compris dans ce théorème, une fonction trigonométrique et son amplitude ne peuvent pas être l'une une racine d'une équation algébrique à coefficients entiers et l'autre aussi une racine d'une telle équation}\Fn{Ainsi on peut affirmer qu'une fonction trigonométrique et son amplitude, ou bien un nombre et son logarithme, ne peuvent pas être tous les deux racines de deux équations algébriques quelconques à coefficients entiers. Par exemple, \(\cos(\cos\lambda\pi)\) ne peut pas être un nombre algébrique de Kronecker, quand \(\lambda\) est rationnel, car son amplitude \(\cos\lambda\pi\) est un tel nombre. De même \(e^{\Rt{i}\lambda+\Rt{j}\mu+\Rt{k}\nu+\ldots}\) ne peut pas être racine d'une équation algébrique à coefficients entiers.}.

Il y a un théorème un peu plus général, au moins en apparence, qu'on peut démontrer par un raisonnement tout à fait semblable.

Nommons une quantité qui est racine d'une équation algébrique irréductible à coefficients entiers, simples ou complexes, \emph{quantité équationnelle}, et les racines de la même équation algébrique irréductible à coefficients entiers, \emph{quantités équationnelles associées}; de plus, nommons une quantité qui est racine d'une équation dont les coefficients sont fonctions rationnelles d'un nombre quelconque d'autres quantités données \emph{fonction équationnelle} de ces quantités; alors on peut affirmer qu'une fonction trigonométrique et son amplitude ne peuvent pas être, toutes les deux, fonctions équationnelles d'un même système de quantités équationnelles associées. Cette proposition donne lieu de soupçonner qu'au moyen de formules propres aux fonctions elliptiques on pourrait démontrer qu'une fonction elliptique, son amplitude et son paramètre ne peuvent pas être, tous les trois, fonctions équationnelles d'un même système de quantités équationnelles associées.

\emph{Scolie.} On ne doit nullement exclure le cas où \(\theta\) serait proposé comme racine d'une équation à coefficients entiers, mais complexes.

Dans ce cas, si le coefficient du premier terme en cette équation est \(\alpha+i\beta\), alors afin de pouvoir réduire l'équation à sa forme canonique où ce coefficient est l'unité, sans que le tangent\Sic{484} du nouveau \(\theta\) cesse d'être fonction rationnelle de tang \(\theta\), il faut écrire \(\theta'=(\alpha^2+\beta^2)\theta\).

On remarquera aussi que les produits
\[k^n\Pi[A_r(\theta)\tau(\theta)-B_r(\theta)],\quad k^n\Pi[A_{r+1}(\theta)\tau(\theta)-B_{r+1}(\theta)],\quad\ldots,\]
au lieu d'être entiers et réels, deviendront quantités complexes, mais entières, dont les \emph{modules} vont à l'infini en décroissant; de sorte que la démonstration donnée, pour le cas où les coefficients de l'équation en \(\theta\) sont des nombres ordinaires, reste bonne pour le cas général.

\UnitStart{Q}{IN THE ENGLISH PAPERS}{French passages in the English papers}
\PaperTitle{\foreignlanguage{english}{French Passages in the English Papers}}
\QIntro
\QHead{q4}{Paper 35, pp. 239, 240}{Carnot on positive and negative magnitudes}
\NFolio{S4}{239}I will now state the D'Alembert-Carnot problem. “Voici” says Carnot, “un exemple aussi simple que frappant, qui seul suffit pour renverser toute cette doctrine” of positive and negative magnitudes.

“D'un point \(K\), pris hors d'un cercle donné, soit proposé de mener une droite \(Kmm'\), telle que la portion \(mm'\), interceptée dans le cercle, soit égale à une droite donnée.

\FigLine{\Fig{S4_239}{}}
“Du point \(K\), et par le centre du cercle menons une droite \(KAB\) qui rencontre la circonférence en \(A\) et \(B\). Supposons \(KA = a\), \(KB = b\), \(mm' = c\), \(Km = x\). On aura donc par les propriétés du cercle
\[ab = x(c + x) = cx + x^2\]
donc
\[x^2 + cx - ab = 0\]
ou
\[x = -\frac{1}{2}c \pm \surd(\frac{1}{4}c^2 + ab).\]
\(x\) a deux valeurs: la première, qui est positive, satisfait sans difficulté à la question; mais que signifie la seconde, qui est négative? Il paraît qu'elle ne peut répondre qu'au point \(m'\), qui est le second de ceux où \(Km\) coupe la circonférence; et, en effet, si l'on cherche directement \(Km'\), en prenant cette droite pour l'inconnue \(x\), on aura
\[x(x - c) = ab\]
ou
\[x = \frac{1}{2}c \pm \surd(\frac{1}{4}c^2 + ab)\]
dont la valeur positive est précisément la même que celle qui s'était présentée dans le premier cas avec le signe négatif. Donc, quoique les deux racines de l'équation
\[x = -\frac{1}{2}c \pm \surd(\frac{1}{4}c^2 + ab)\]
soient l'une positive et l'autre négative, elles doivent être prises toutes les deux dans le même sens par rapport au point fixe \(K\). Ainsi, la règle qui veut que ces racines soient prises en sens opposés porte à faux. Si au contraire le point fixe \(K\) était pris sur le diamètre même \(AB\) et non sur le prolongement, \NFolio{S4}{240}on trouverait pour \(x\) deux valeurs positives et cependant elles devraient être prises en sens contraires l'une de l'autre. La règle est donc encore fausse pour ce cas.

“Si l'on dit que ce n'est pas ainsi qu'il faut entendre ce principe, que les racines positives et négatives doivent être prises en sens opposés, je demanderai comment il faut l'entendre? et j'en conclurai par là même qu'il faut une explication pour empêcher qu'il ne soit pris dans l'acceptation la plus naturelle. Il suit que ce principe est obscur et vague.”

\QHead{q5}{Paper 41, p. 283}{Halphen to Sylvester, on the differential equation of the conics}
\NFolio{S4}{283}“En premier lieu, c'est une chose nouvelle pour moi que l'équation différentielle des coniques se trouve dans Boole, dont je ne connais pas l'ouvrage. Je vais, bien entendu, le consulter avec curiosité. Ce fait a échappé à tout le monde ici, et l'on a cru généralement que j'avais le premier donné cette équation. \emph{Nil sub sole novi!} Il m'est naturellement impossible de vous dire où la même équation est enfouie parmi les œuvres de Monge. Pour moi, c'est dans \emph{Le Journal de Math.} (1876), p. 375, que j'ai eu, je crois, la première occasion de développer cette équation sous la forme même que vous citez; et c'est quand je l'ai employée, l'année suivante, pour le problème \emph{sur les lois de Kepler} (\emph{Comptes rendus}, 1877, t. \textsc{lxxxiv}. p. 939), que M. Bertrand l'a remarquée comme neuve. Ce qui vous intéresse plus, c'est de connaître la forme simplifiée sous laquelle j'ai donné plus tard cette équation dans le \emph{Bulletin} de la Société Mathématique. C'est sous cette dernière forme que M. Jordan la donne dans son cours de l'École Polytechnique (t. \textsc{i}. p. 53).”

\QHead{q6}{Paper 42, pp. 421--425}{Halphen to Sylvester, on the existence of invariants}
\NFolio{S4}{421}\Head{\textsc{Sur l'Existence des Invariants.}}
Dans des théories diverses on a rencontré des Invariants sans qu'on ait pénétré la cause générale de leur existence. C'est cette lacune qu'il s'agit ici de faire disparaître.

1. Soient \(A\), \(B\), \ldots, \(L\) des quantités auxquelles on puisse attribuer des valeurs \emph{ad libitum.}

Une \emph{substitution} consiste à remplacer ces quantités \((A,\penalty300  B,\penalty300  \ldots,\penalty300  L)\) par d'autres \((a,\penalty300  b,\penalty300  \ldots,\penalty300  l)\).

Les substitutions, que l'on doit considérer ici, sont définies par des relations algébriques, de forme supposée donnée, mais contenant des \emph{paramètres} arbitraires \(p\), \(q\), \ldots.
\[\left.\begin{aligned} a &= f(A, B, \ldots, L; p, q, \ldots) \\ b &= f_1(A, B, \ldots, L; p, q, \ldots) \\ \hdotsfor{2} \end{aligned}\right\}. \tag{1}\]
Soit maintenant une seconde substitution, de même espèce, mais avec d'autres paramètres \(\pi\), \(\chi\), \ldots, et donnant lieu à \((\alpha,\penalty300  \beta,\penalty300  \ldots,\penalty300  \lambda)\), en sorte qu'on ait
\[\left.\begin{aligned} \alpha &= f(A, B, \ldots, L; \pi, \chi, \ldots) \\ \beta &= f_1(A, B, \ldots, L; \pi, \chi, \ldots) \\ \hdotsfor{2} \end{aligned}\right\}. \tag{1 bis}\]

\NFolio{S4}{422}2. \textsc{Définition.} Les substitutions dont il s'agit forment un \textsc{groupe}, si, quels que soient les paramètres \(p\), \(q\), \ldots, \(\pi\), \(\chi\), \ldots, ainsi que \(A\), \(B\), \ldots, \(L\), il existe des quantités \(P\), \(Q\), \ldots{} vérifiant les égalités semblables
\[\left.\begin{aligned} \alpha &= f(a, b, \ldots, l; P, Q, \ldots) \\ \beta &= f_1(a, b, \ldots, l; P, Q, \ldots) \\ \hdotsfor{2} \end{aligned}\right\}. \tag{1 ter}\]

\emph{Les invariants sont l'apanage exclusif des substitutions formant groupe.} On va le montrer. Mais auparavant, pour éviter toute confusion, on doit faire une remarque sur la définition.

3. Dans les diverses théories où l'on a rencontré des Invariants, les substitutions forment groupe, en effet, suivant cette définition; mais il s'y rencontre encore une circonstance particulière de plus, c'est que les paramètres \(P\), \(Q\), \ldots{} de la substitution composée (1 ter) dépendent uniquement des paramètres \(p\), \(q\), \ldots, \(\pi\), \(\chi\), \ldots{} des substitutions composantes (1) et (1 bis). Cette propriété \emph{n'est pas nécessaire} à l'existence des Invariants, et nous ne la supposerons pas ici. Il sera donc entendu que \(P\), \(Q\), \ldots{} peuvent dépendre, non seulement de \(p\), \(q\), \ldots, \(\pi\), \(\chi\), \ldots, mais aussi de \(A\), \(B\), \ldots, \(L\).

\textsc{Exemples}:
\[\begin{aligned} \text{I.}\quad a &= Ap^2, & b &= Apq + Bp, & c &= Aq^2 + 2Bq + C; \\ \alpha &= A\pi^2, & \beta &= A\pi\chi + B\pi, & \gamma &= A\chi^2 + 2B\chi + C; \\ \alpha &= aP^2, & \beta &= aPQ + bP, & \gamma &= aQ^2 + 2bQ + c; \end{aligned}\]
\[P = \frac{\pi}{p},\quad Q = \frac{\chi - q}{p}.\]
\(P\) et \(Q\) ne dépendent pas de \(A\), \(B\), \(C\).
\[\begin{aligned} \text{II.}\quad a &= A^3p^2, & b &= A^2pq + ABp, & c &= Aq^2 + 2Bq + C; \\ \alpha &= A^3\pi^2, & \beta &= A^2\pi\chi + AB\pi, & \gamma &= A\chi^2 + 2B\chi + C; \\ \alpha &= a^3P^2, & \beta &= a^2PQ + abP, & \gamma &= aQ^2 + 2bQ + c; \end{aligned}\]
\[P = \frac{\pi}{A^3p^3},\quad Q = \frac{\chi - q}{Ap}.\]
\(P\) et \(Q\) dépendent de \(A\).

Dans ces deux exemples, il y a un invariant absolu, \(\frac{B^2 - AC}{A}\).

4. Dans la substitution (1) nous supposerons que le nombre des paramètres soit inférieur au nombre des quantités \(A\), \(B\), \ldots, \(L\).

Soient ainsi
\[\begin{aligned} & m \text{ le nombre des paramètres } p, q, \ldots, \\ & n \text{ le nombre des quantités } A, B, \ldots, L, \end{aligned}\]
on suppose
\[m < n.\] \NFolio{S4}{423}Cela étant, on peut éliminer les paramètres entre les équations (1), et il reste \((n - m)\) équations
\[\left.\begin{aligned} F(a, b, \ldots, l; A, B, \ldots, L) &= 0 \\ F_1(a, b, \ldots, l; A, B, \ldots, L) &= 0 \\ \hdotsfor{2} \end{aligned}\right\}. \tag{2}\]

\textsc{Théorème}: \emph{Si les substitutions considérées forment} \textsc{groupe}, \emph{les \((n - m)\) équations} (2) \emph{peuvent être mises sous la forme}
\[\left.\begin{aligned} \Phi(a, b, \ldots, l) &= \Phi(A, B, \ldots, L) \\ \Phi_1(a, b, \ldots, l) &= \Phi_1(A, B, \ldots, L) \\ \hdotsfor{2} \end{aligned}\right\}, \tag{3}\]
en d'autres termes, \emph{il y a \((n - m)\) invariants absolus.}

\emph{Réciproquement, s'il y a \((n - m)\) invariants absolus} (distincts), \emph{les substitutions forment groupe.}

5. \textsc{Démonstration.} Prouvons d'abord la seconde partie, ou réciproque. Voici l'hypothèse: des équations (1), par élimination de \(p\), \(q\), \ldots{} resultent\Sic{356} les équations (3).

Par conséquent, \(A\), \(B\), \ldots, \(L\) et \(a\), \(b\), \ldots, \(l\) étant quelconques, mais satisfaisant aux équations (3), on peut déterminer \(p\), \(q\),\Sic{357} au moyen des équations (1).

Soient \(A\), \(B\), \ldots, \(L\), \(p\), \(q\), \ldots, \(\pi\), \(\chi\), \ldots{} pris arbitrairement, et \(a\), \(b\), \ldots, \(l\), \(\alpha\), \(\beta\), \ldots, \(\lambda\) déterminés par (1) et (1 bis). Suivant l'hypothèse, on a
\[\Phi(a, b, \ldots, l) = \Phi(A, B, \ldots, L) \text{ et } \Phi(\alpha, \beta, \ldots, \lambda) = \Phi(A, B, \ldots, L);\]
donc
\[\Phi(a, b, \ldots, l) = \Phi(\alpha, \beta, \ldots, \lambda), \text{ etc.}\]
Donc on peut déterminer \(P\), \(Q\), \ldots{} par les équations (1 ter), ce qu'il fallait démontrer.

Démontrons maintenant la première partie, ou théorème direct. Par hypothèse, \(A\), \(B\), \ldots, \(L\), \(p\), \(q\), \ldots, \(\pi\), \(\chi\), \ldots{} étant pris à volonté et \(a\), \(b\), \ldots, \(l\), \(\alpha\), \(\beta\), \ldots, \(\lambda\) déterminés au moyen de (1) et (1 bis), il en résulte les relations (1 ter).

Des équations (1) résulte le système (2); de même, de (1 bis) et de (1 ter) resultent\Sic{358}
\[\left.\begin{aligned} F(\alpha, \beta, \ldots, \lambda; A, B, \ldots, L) &= 0 \\ F_1(\alpha, \beta, \ldots, \lambda; A, B, \ldots, L) &= 0 \\ \hdotsfor{2} \end{aligned}\right\}, \tag{2 bis}\]
\[\left.\begin{aligned} F(\alpha, \beta, \ldots, \lambda; a, b, \ldots, l) &= 0 \\ F_1(\alpha, \beta, \ldots, \lambda; a, b, \ldots, l) &= 0 \\ \hdotsfor{2} \end{aligned}\right\}. \tag{2 ter}\]
Je dis que le système (2 ter) résulte de (2) et de (2 bis).

\NFolio{S4}{424}En effet, \(a\), \(b\), \ldots, \(l\) et \(\alpha\), \(\beta\), \ldots, \(\lambda\) n'étant definis\Sic{359} que par (1) et (1 bis), le système (2 ter) résulte de (1) et de (1 bis) par l'élimination de \(p\), \(q\), \ldots, \(\pi\), \(\chi\), \ldots{} et \(A\), \(B\), \ldots, \(L\). Mais l'élimination de \(p\), \(q\), \ldots{} remplace le système (1) par le système (2), celle de \(\pi\), \(\chi\), \ldots{} remplace le système (1 bis) par (2 bis); donc (2 ter) résulte de l'élimination de \(A\), \(B\), \ldots, \(L\) entre (2) et (2 bis).

Le système (2), (2 bis) est formé par \(2(n - m)\) équations, et cependant l'élimination de \(n\) lettres \(A\), \(B\), \ldots, \(L\), au lieu de donner \((n - 2m)\) équations, en donne \((n - m)\), les équations (2 ter). Si donc on élimine seulement \((n - m)\) lettres \(A\), \(B\), \ldots, \(G\), les \(m\) autres \(H\), \ldots, \(L\) disparaîtront d'elles-mêmes. Tirons \(A\), \(B\), \ldots, \(G\) des équations (2), et nous aurons
\[\begin{aligned} A &= \Psi(a, b, \ldots, l; H, \ldots, L), \\ B &= \Psi_1(a, b, \ldots, l; H, \ldots, L), \\ \hdotsfor{2} \end{aligned}\]
Tirons de même \(A\), \(B\), \ldots, \(G\) des équations (2 bis), et nous aurons
\[\begin{aligned} A &= \Psi(\alpha, \beta, \ldots, \lambda; H, \ldots, L), \\ B &= \Psi_1(\alpha, \beta, \ldots, \lambda; H, \ldots, L), \\ \hdotsfor{2} \end{aligned}\]
Le résultat de l'élimination est donc représenté par \((n - m)\) équations telles que
\[\left.\begin{aligned} \Psi(a, b, \ldots, l; H, \ldots, L) &= \Psi(\alpha, \beta, \ldots, \lambda; H, \ldots, L) \\ \Psi_1(a, b, \ldots, l; H, \ldots, L) &= \Psi_1(\alpha, \beta, \ldots, \lambda; H, \ldots, L) \\ \hdotsfor{2} \end{aligned}\right\}, \tag{4}\]
et l'on sait que \(H\), \ldots, \(L\) disparaissent, d'eux-mêmes, de ces équations.

En assignant donc à \(H\), \ldots, \(L\) des valeurs numériques à volonté, on voit donc bien que les équations résultantes, équivalentes à (2 ter), ont la forme
\[\begin{aligned} \Phi(a, b, \ldots, l) &= \Phi(\alpha, \beta, \ldots, \lambda), \\ \Phi_1(a, b, \ldots, l) &= \Phi_1(\alpha, \beta, \ldots, \lambda), \\ \hdotsfor{2} \end{aligned}\]
C'est ce qu'il fallait démontrer.

6. \textsc{Remarques.} Si les équations (4) sont rationnelles, la disparition de \(H\), \ldots, \(L\) exige que \(\Psi\) ait la forme suivante
\[\Psi = \Phi(a, b, \ldots, l)\Theta(H, \ldots, L) + \theta(H, \ldots, L),\]
et de même pour \(\Psi_1\), etc. Sous cette forme, on voit que \(\Theta\) et \(\theta\) disparaissent dans les équations (4), et l'invariant résultant est \(\Phi\).

Mais, si les équations (4) sont irrationnelles, la disparition de \(H\), \ldots, \(L\) peut n'être pas immédiate. En assignant à \(H\), \ldots, \(L\) des valeurs numériques à volonté, comme on l'a dit dans la démonstration, c'est-à-dire en considérant \(H\), \ldots, \(L\) comme des \emph{constantes arbitraires,} on voit les invariants se présenter \NFolio{S4}{425}avec des constantes arbitraires. Ceci ne doit pas étonner, puisqu'il s'agit ici d'invariants \emph{absolus,} que l'on peut effectivement modifier en leur ajoutant des constantes arbitraires ou en les multipliant par des constantes arbitraires, sans troubler la propriété d'invariance.

L'analyse employée dans la démonstration fournit un moyen régulier de former les invariants; ce moyen consiste à éliminer les paramètres dans les équations (1), puis à résoudre par rapport à \((n - m)\) quantités \(A\), \(B\), \ldots, \(G\). Mais, les substitutions formant groupe, on peut aussi résoudre par rapport à \(a\), \(b\), \ldots, \(g\), en éliminant les paramètres.

\textsc{Exemple}:
\[a = Ap^2,\quad b = Apq + Bp,\quad c = Aq^2 + 2Bq + C.\]
En résolvant par rapport à \(c\), c'est-à-dire en tirant \(p\), \(q\) des deux premières, on obtient
\[c = A\left(\frac{b - Bp}{Ap}\right)^2 + 2B\frac{b - Bp}{Ap} + C = \frac{b^2}{Ap^2} + C - \frac{B^2}{A} = \frac{b^2}{a} + C - \frac{B^2}{A}.\]
Voici l'invariant \(C - \frac{B^2}{A}\).

En résolvant par rapport à \(b\), on trouve \(b = \surd a \surd\left(\frac{B^2 - AC}{A}\right) + c\Sic{360}\), ce qui donne l'invariant \(\frac{B^2 - AC}{A} + c\), où \(c\) est une constante arbitraire.

\QHead{q7}{Paper 42, pp. 445--448}{Halphen to Sylvester, 14 June 1886: two proofs of a formula}
\NFolio{S4}{445}Soient
\[X = \frac{1}{x},\quad Y = \frac{y}{x}.\]

Par une formule connue (Schlömilch, Compendium II.)
\[\frac{d^ny}{dX^n} = (-1)^nx^{n+1}\frac{d^n}{dx^n}(x^{n-1}y)\] \NFolio{S4}{446}et puisque
\[Y = Xy,\]
il en resulte\Sic{365}
\[\begin{aligned} \frac{d^nY}{dX^n} &= X\frac{d^ny}{dX^n} + n\frac{d^{n-1}y}{dX^{n-1}} = (-1)^nx^n\left\{\frac{d^n}{dx^n}(x^{n-1}y) - n\frac{d^{n-1}}{dx^{n-1}}(x^{n-2}y)\right\} \\ &= (-1)^nx^{2n-1}\left\{y_n + \frac{n(n - 2)}{1.x}y_{n-1} + \frac{n(n - 1)(n - 2)(n - 3)}{1.2.x^2}y_{n-2} + \ldots\right\}. \end{aligned}\]
Si l'on pose
\[\frac{d^nY}{dX^n} = n!\,A_n,\quad y_n = n!\,a_n,\]
il vient
\[A_n = (-1)^nx^{2n-1}\left\{a_n + \frac{n - 2}{1.x}a_{n-1} + \frac{(n - 2)(n - 3)}{1.2.x^2}a_{n-2} + \ldots\right\}. \tag{I}\]
Soit
\[\Theta f = \Sigma(n - 2)a_{n-1}\frac{\partial f}{\partial a_n}\]
on aura
\[\begin{aligned} \Theta a_n &= (n - 2)a_{n-1}, \\ \Theta^2a_n &= (n - 2)(n - 3)a_{n-2}, \\ \hdotsfor{2} \\ A_n &= (-1)^nx^{2n-1}\left\{a_n + \frac{1}{1.x}\Theta a_n + \frac{1}{1.2.x^2}\Theta^2a_n + \ldots\right\}. \end{aligned}\]

Par conséquent, pour une fonction contenant \(a_0\), \(a_1\), \(a_2\), \ldots, de degré \(i\) et de poids \(\omega\), à chaque terme, on aura
\[F = (-1)^\omega x^{2\omega - i}\left\{f + \frac{1}{1.x}\Theta f + \frac{1}{1.2.x^2}\Theta^2f + \ldots\right\}.\quad \text{C.Q.F.D.}\]

\NFolio{S4}{447}\Head{\emph{Autre Demonstration\Sic{366} de la Formule} (I).}
Si l'on change \(X\) et \(x\) en \(X + H\) et \(x + h\), on a
\[h = -\frac{H}{X(X + H)}.\]

Maintenant la formule
\[y = a_0 + ha_1 + h^2a_2 + \ldots + h^na_n + \ldots\]
écrite \emph{symboliquement}
\[y = \frac{1}{1 - ah}\]
devient
\[y = \frac{X(X + H)}{X^2 + H(X + a)}.\]
D'ailleurs
\[Y = (X + H)y;\]
donc \emph{symboliquement}
\[Y = \frac{X(X + H)^2}{X^2 + H(X + a)}. \tag{II}\]

Si l'on développe le second membre (II) suivant les puissances ascendants\Sic{367} de \(H\), le coefficient de \(H^n\) est \(A_n\). Or ce développement est
\[\begin{aligned} Y = X\Bigg\{1 &+ \left(1 - \frac{a}{X}\right)\frac{H}{X} + \left(\frac{a}{X}\right)^2\left(\frac{H}{X}\right)^2 \\ &+ \ldots + (-1)^n\left(\frac{H}{X}\right)^n\left(1 + \frac{a}{X}\right)^{n-2}\left(\frac{a}{X}\right)^2 + \ldots\Bigg\} \end{aligned}\] \NFolio{S4}{448}donc \emph{symboliquement}
\[A_n = (-1)^n\frac{1}{X^{n+1}}\left(1 + \frac{a}{X}\right)^{n-2}a^2 = (-1)^nx^{2n-1}\left(a + \frac{1}{x}\right)^{n-2}a^2\]
ce qui est justement la formule (I).

\clearpage\endgroup
\pagestyle{guide}
\Drop{glossary}{0}{Glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{Glossary for the French papers}
\noindent Sylvester wrote on the same subjects in English, and the translation uses his own English words wherever he has them. Each entry leads to a page where the word stands in the French text and to the same page in English. The last column names a page of this volume on which he uses the English word himself, and the places where he explains it.\par\medskip
\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.31\linewidth][l]{French}\makebox[.29\linewidth][l]{English}In his own words}\par\smallskip\Rule
\Subhead{Forms, invariants and covariants}
\GRow{1}{\Go{fr-f-S4-167}{quantic; forme; forme binaire, ternaire}}{\Go{en-f-S4-167}{quantic; form; binary, ternary form}}{\Go{en-f-S4-115}{p.~115}. He uses “quantic” in both languages.}
\GRow{2}{\Go{fr-f-S4-164}{invariant, covariant, contrevariant (contravariant)}}{\Go{en-f-S4-164}{invariant, covariant, contravariant}}{}
\GRow{3}{\Go{fr-f-S4-246}{Grundform, Grundformen}}{\Go{en-f-S4-246}{Grundform, Grundformen}}{A German word that he takes into his French.}
\GRow{4}{\Go{fr-f-S4-119}{forme (invariant, covariant) fondamentale, irréductible, élémentaire}}{\Go{en-f-S4-119}{fundamental, irreducible, elementary form (invariant, covariant)}}{\Go{en-f-S4-233}{p.~233}. He distinguishes the three words.}
\GRow{5}{\Go{fr-f-S4-243}{linéairement indépendant; linéairement liés; liaison linéaire}}{\Go{en-f-S4-243}{linearly independent; linearly connected; linear connection}}{\Go{en-f-S4-288}{p.~288}}
\GRow{6}{\Go{fr-f-S4-159}{degré; ordre; degré-ordre; poids; type; étendue}}{\Go{en-f-S4-159}{degree; order; deg-order; weight; type; extent}}{}
\GRow{7}{\Go{fr-f-S4-165}{différentiant; différentiant en x}}{\Go{en-f-S4-165}{differentiant; differentiant in x}}{\Go{en-f-S4-304}{p.~304}. The first coefficient of a covariant.}
\GRow{8}{\Go{fr-f-S4-164}{source; sous-invariant}}{\Go{en-f-S4-164}{source; subinvariant}}{\Go{en-f-S4-286}{p.~286}}
\GRow{9}{\Go{fr-f-S4-164}{perpétuant}}{\Go{en-f-S4-164}{perpetuant}}{\Go{en-f-S4-237}{p.~237}}
\GRow{10}{\Go{fr-f-S4-515}{syzygie; syzygant; syzygétique, asyzygétique}}{\Go{en-f-S4-515}{syzygy; syzygant; syzygetic, asyzygetic}}{}
\GRow{11}{\Go{fr-f-S4-120}{combinant; émanant; osculant; discriminant; résultant}}{\Go{en-f-S4-120}{combinant; emanant; osculant; discriminant; resultant}}{\Go{en-f-S4-217}{p.~217}}
\GRow{12}{\Go{fr-f-S4-193}{hessien, hessienne; jacobien}}{\Go{en-f-S4-193}{Hessian; Jacobian}}{\Go{en-f-S4-287}{p.~287}}
\GRow{13}{\Go{fr-f-S4-527}{catalecticant}}{\Go{en-f-S4-527}{catalecticant}}{}
\GRow{14}{\Go{fr-f-S4-246}{protomorphe}}{\Go{en-f-S4-246}{protomorph}}{\Go{en-f-S4-257}{p.~257}; explained on \Go{en-f-S4-246}{p.~246}}
\GRow{15}{\Go{fr-f-S4-189}{invariant primaire, secondaire; radicaux primaires; primaires, secondaires; adjoints, auxiliaires}}{\Go{en-f-S4-189}{primary, secondary invariant; primary radicals; primaries, secondaries; adjoints, auxiliaries}}{\Go{en-f-S4-149}{p.~149}}
\GRow{16}{\Go{fr-f-S4-183}{formes associées; système associé}}{\Go{en-f-S4-183}{associated forms; associated system}}{}
\GRow{17}{\Go{fr-f-S4-94}{fonction génératrice; fraction génératrice; la génératrice}}{\Go{en-f-S4-94}{generating function; generating fraction; the generating function}}{\Go{en-f-S4-4}{p.~4}}
\GRow{18}{\Go{fr-f-S4-183}{fraction génératrice canonique, réduite}}{\Go{en-f-S4-183}{canonical, reduced generating fraction}}{}
\GRow{19}{\Go{fr-f-S4-516}{transbinariant}}{\Go{en-f-S4-516}{transbinariant}}{}
\GRow{20}{\Go{fr-f-S4-515}{excès}}{\Go{en-f-S4-515}{excess}}{\Go{en-f-S4-5}{p.~5}}
\GRow{21}{\Go{fr-f-S4-98}{opérateur; opérande; générateur, annulateur}}{\Go{en-f-S4-98}{operator; operand; generator, annihilator}}{\Go{en-f-S4-288}{p.~288}}
\Subhead{Reciprocants and differential invariants}
\GRow{22}{\Go{fr-f-S4-242}{réciprocant; pur, mixte, projectif; caractère}}{\Go{en-f-S4-242}{reciprocant; pure, mixed, projective; character}}{\Go{en-f-S4-253}{p.~253}; explained on \Go{en-f-S4-242}{p.~242}}
\GRow{23}{\Go{fr-f-S4-242}{invariant différentiel; équation différentielle; dérivées différentielles}}{\Go{en-f-S4-242}{differential invariant; differential equation; differential derivatives}}{\Go{en-f-S4-287}{p.~287}}
\Subhead{Determinants and matrices}
\GRow{24}{\Go{fr-f-S4-97}{déterminant; mineur, déterminant mineur, mineur premier}}{\Go{en-f-S4-97}{determinant; minor, minor determinant, first minor}}{\Go{en-f-S4-110}{p.~110}}
\GRow{25}{\Go{fr-f-S4-118}{matrice; matrice unitaire; matrice zéro; scalar}}{\Go{en-f-S4-118}{matrix; unitary matrix; zero matrix; scalar}}{\Go{en-f-S4-111}{p.~111}. He calls the unit matrix unitary.}
\GRow{26}{\Go{fr-f-S4-189}{corps de matrices}}{\Go{en-f-S4-189}{corpus of matrices}}{\Go{en-f-S4-115}{p.~115}; explained on \Go{en-f-S4-200}{p.~200}}
\GRow{27}{\Go{fr-f-S4-155}{matrice vide; vacuité; nullité, degré de nullité}}{\Go{en-f-S4-155}{vacuous matrix; vacuity; nullity, degree of nullity}}{\Go{en-f-S4-133}{p.~133}; explained on \Go{en-f-S4-159}{p.~159}, \Go{en-f-S4-177}{p.~177}. Of a matrix whose determinant is zero.}
\GRow{28}{\Go{fr-f-S4-155}{racine latente; équation latente; équation identique}}{\Go{en-f-S4-155}{latent root; latent equation; identical equation}}{\Go{en-f-S4-110}{p.~110}. The characteristic roots, or eigenvalues.}
\GRow{29}{\Go{fr-f-S4-155}{racines lambdaïques}}{\Go{en-f-S4-155}{lambdaic roots}}{Another name of the latent roots.}
\GRow{30}{\Go{fr-f-S4-157}{matrice dérogatoire, privilégiée}}{\Go{en-f-S4-157}{derogatory, privileged matrix}}{explained on \Go{en-f-S4-157}{p.~157}. It satisfies an equation of a lower degree than its order.}
\GRow{31}{\Go{fr-f-S4-183}{nivellateur; nivellant; nivellation; contrariant}}{\Go{en-f-S4-183}{nivellateur; nivellant; nivellation; contrariant}}{explained on \Go{en-f-S4-185}{p.~185}, \Go{en-f-S4-199}{p.~199}. His own words.}
\GRow{32}{\Go{fr-f-S4-119}{quaternions; nonions; équation monothétique}}{\Go{en-f-S4-119}{quaternions; nonions; monothetic equation}}{explained on \Go{en-f-S4-173}{p.~173}}
\GRow{33}{\Go{fr-f-S4-170}{algèbre universelle; multiplication universelle; mouvement algébrique}}{\Go{en-f-S4-170}{universal algebra; universal multiplication; algebraical motion}}{\Go{en-f-S4-265}{p.~265}}
\GRow{34}{\Go{fr-f-S4-206}{trinôme; équation linéaire en matrices}}{\Go{en-f-S4-206}{trinomial; linear equation in matrices}}{}
\Subhead{Roots of equations}
\GRow{35}{\Go{fr-f-S4-160}{racine réelle, imaginaire; paires de racines imaginaires}}{\Go{en-f-S4-160}{real, imaginary root; pairs of imaginary roots}}{\Go{en-f-S4-124}{p.~124}}
\GRow{36}{\Go{fr-f-S4-160}{permanence, variation (de signe); double permanence; succession}}{\Go{en-f-S4-160}{permanence, variation (of sign); double permanence; succession}}{}
\GRow{37}{\Go{fr-f-S4-189}{criterium, criteria; critérium}}{\Go{en-f-S4-189}{criterion, criteria}}{\Go{en-f-S4-272}{p.~272}}
\GRow{38}{\Go{fr-f-S4-84}{limite supérieure, inférieure}}{\Go{en-f-S4-84}{superior, inferior limit}}{\Go{en-f-S4-52}{p.~52}}
\Subhead{Theory of numbers}
\GRow{39}{\Go{fr-f-S4-84}{nombre premier; premiers entre eux; premier à}}{\Go{en-f-S4-84}{prime number, prime; prime to one another; prime to}}{\Go{en-f-S4-333}{p.~333}}
\GRow{40}{\Go{fr-f-S4-87}{module; résidu; reste; congru, congruence; racine primitive}}{\Go{en-f-S4-87}{modulus; residue; remainder; congruent, congruence; primitive root}}{}
\GRow{41}{\Go{fr-f-S4-614}{fonction cyclotomique; indice; période; racine de l'unité}}{\Go{en-f-S4-614}{cyclotomic function; index; period; root of unity}}{\Go{en-f-S4-627}{p.~627}}
\GRow{42}{\Go{fr-f-S4-604}{nombre parfait; diviseur-somme; élément; component}}{\Go{en-f-S4-604}{perfect number; divisor-sum; element; component}}{\Go{en-f-S4-588}{p.~588}; explained on \Go{en-f-S4-609}{p.~609}, \Go{en-f-S4-612}{p.~612}. Element: a prime number that divides the number; component: its highest power in it.}
\GRow{43}{\Go{fr-f-S4-607}{fermatien; fermatien réduit; base, indice}}{\Go{en-f-S4-607}{Fermatian; reduced Fermatian; base, index}}{\Go{en-f-S4-591}{p.~591}; explained on \Go{en-f-S4-607}{p.~607}}
\GRow{44}{\Go{fr-f-S4-156}{progression arithmétique; raison}}{\Go{en-f-S4-156}{arithmetical progression; common difference}}{\Go{en-f-S4-63}{p.~63}}
\GRow{45}{\Go{fr-f-S4-551}{nombres bernoulliens; nombres de Hamilton; hypothénusaux}}{\Go{en-f-S4-551}{Bernoulli numbers; Hamilton's numbers; hypothenusal}}{\Go{en-f-S4-556}{p.~556}}
\GRow{46}{\Go{fr-f-S4-92}{partition, partie; partition graphique; rangée; dénumérant}}{\Go{en-f-S4-92}{partition, part; graphical partition; row; denumerant}}{\Go{en-f-S4-102}{p.~102}}
\GRow{47}{\Go{fr-f-S4-90}{série de Farey; fraction continue; réduite; quotient}}{\Go{en-f-S4-90}{Farey series; continued fraction; convergent; quotient}}{\Go{en-f-S4-55}{p.~55}}
\GRow{48}{\Go{fr-f-S4-649}{phyllotactique}}{\Go{en-f-S4-649}{phyllotactic}}{}
\Subhead{Geometry and mechanics}
\GRow{49}{\Go{fr-f-S4-93}{droite, ligne droite; plan; surface du 3e degré; courbe du 3e, du 4e degré; conique}}{\Go{en-f-S4-93}{straight line; plane; surface of the 3rd degree; curve of the 3rd, 4th degree; conic}}{}
\Subhead{Analysis}
\GRow{50}{\Go{fr-f-S4-93}{développement; coefficient; série; suite; terme général}}{\Go{en-f-S4-93}{expansion; coefficient; series; sequence (of numbers), succession (of terms); general term}}{}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation}
\noindent Each paper keeps its own notation. The entries explain signs that Sylvester introduces or that are now written in another way. The page number on the right opens the place where the sign first appears or is explained.\par
\Subhead{Conventions of this edition}
\noindent Spelling, punctuation and notation are those of the print. A point between numbers or letters is a sign of multiplication, so that \(1.2.3\ldots n\) is \(n!\); a raised point, as in \(1\cdot414\), is the decimal point. \&c.\ stands where one now writes dots. \(fx\) and \(\phi x\) are \(f(x)\) and \(\phi(x)\), and \((-)^i\) is \((-1)^i\). Derivatives are written with \(d\), also where partial derivatives are meant. \(\surd a+b\) without a stroke reaches as far as the sense requires.\par
\Subhead{Partitions}
\KSym{S4-29}{p.~29}{\(\Ast\)}{In the graphs of partitions a larger asterisk marks a point on the axis of symmetry.}
\KSym{S4-50}{p.~50}{\(\bar1\)}{A stroke above a number is its minus sign: \(\bar1\) is \(-1\).}
\KSym{S4-288}{p.~288}{\((w;i,j)\)}{The number of ways of dividing \(w\) into \(i\) or fewer parts, none greater than \(j\).}
\Subhead{Matrices and quaternions}
\KSym{S4-113}{p.~113}{scalar, modulus}{A quaternion is written as a matrix of the second order. The scalar is half the sum of the two latent roots. The modulus, which Hamilton calls the tensor, is the square root of the determinant.}
\KSym{S4-110}{p.~110}{latent roots}{The characteristic roots or eigenvalues of a matrix. The identical equation is the one that the matrix itself satisfies.}
\KSym{S4-111}{p.~111}{transverse}{The matrix that arises when lines and columns change places. Now called the transpose.}
\KSym{S4-184}{p.~184}{\(S(Vp\,.\,Vq)\), \(Tp\)}{\(S\), \(V\) and \(T\) stand before a quaternion for its scalar part, its vector part and its tensor.}
\KSym{S4-122}{p.~122}{nonions, sedenions}{The algebras of the matrices of the orders 3 and 4, by analogy with the quaternions, which belong to the order 2.}
\Subhead{Reciprocants}
\KSym{S4-243}{p.~243}{\(t\), \(a\), \(b\), \(c\), \(\ldots\)}{The first, second, third, \(\ldots\) derivatives of \(y\) with regard to \(x\): \(t\) is \(\frac{dy}{dx}\), \(a\) is \(\frac{d^2y}{dx^2}\), and so on.}
\KSym{S4-244}{p.~244}{\(V\)}{The operator \(3a^2\delta_b+10ab\delta_c+(15ac+10b^2)\delta_d+\ldots\) A function of \(a\), \(b\), \(c\), \(\ldots\) is a pure reciprocant when it is annulled by \(V\).}
\KSym{S4-222}{p.~222}{\(E\), \(\Etu\)}{Two operators that say how the parameters vary when \(m\) varies by \(n\), and when \(n\) varies by \(m\). The second is an \(E\) turned round.}
\Subhead{Numbers}
\KSym{S4-50}{p.~50}{\(\mu(i)\)}{\(0\) when \(i\) contains a prime factor twice, otherwise \(1\) or \(-1\) as the number of its prime factors is even or odd: Möbius's function.}
\KSym{S4-604}{p.~604}{\(\int p^i\)}{The sum \(1+p+\ldots+p^i\), that is, the sum of the divisors of \(p^i\) when \(p\) is a prime number.}
\KSym{S4-641}{p.~641}{cumulant}{The value \(u_i\) that follows from \(u_{-1}=0\), \(u_0=1\) and \(u_i=\lambda_iu_{i-1}+u_{i-2}\). The succession of the numbers \(\lambda\) is its type. Now called continuant.}
\KSym{S4-607}{p.~607}{Fermatian}{The number \(\Theta^M-1\). The reduced Fermatian is \(\frac{\Theta^M-1}{\Theta-1}\); \(\Theta\) is the base and \(M\) the index.}
\KSym{S4-605}{p.~605}{\(\Egt\)}{Equal to or greater than; the equals sign stands above the other one.}
\KSym{S4-686}{p.~686}{\(\Rt{i}\lambda\)}{The root of the degree \(i\) of \(\lambda\). The sign has no stroke above the quantity.}
\Subhead{Buffon's needle}
\KSym{S4-666}{p.~666}{\((A_1A_2)\), \((A_1\Crx A_2)\)}{The length of a string that is stretched round the two figures; with the narrow cross the string crosses itself between them.}

\clearpage\Drop{misprints}{0}{Misprints}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Misprints}
\noindent The text keeps the misprints of the volume of 1912. A small circle marks the place and leads to this list. The page number leads back. The wrong part stands in color, and beside it the reading. A few places are slips of the pen of Sylvester himself. The spelling of the time is no misprint. ``Uncertain'' means that something is wrong, but that the reading is only the likeliest one. The misprints of the French papers are marked in the French text; the translation has the corrected reading.\par
\noindent AI models found these places while they worked through all formulas of the volumes. A hundred of the misprints, drawn by lot, were worked out again by a second model that did not know that false entries were hidden among them. It confirmed ninety-nine and recognized all thirty-three false ones.\par\medskip
\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.075\linewidth][l]{Page}\makebox[.32\linewidth][l]{Print}\makebox[.31\linewidth][l]{Read}\hfill\makebox[.28\linewidth][l]{Note}}\par\smallskip\Rule

\Mis{2}{en-f-S4-14}{14}{integers not \Hl{exceeding} unity; and}{integers not \Hl{excluding} unity; and}{unity is allowed among the odd integers; compare ``the zero power not excluded'' below}
\Mis{3}{en-f-S4-22}{22}{\Hl{power of \(a\) (say \(a^{\theta}\)) which appears}}{\Hl{powers of \(a\) (say \(a^{\theta}\)) which appear}}{``will accordingly be those'' follows; so in vol. III, p. 677.}
\Mis{4}{en-f-S4-23}{23}{\((\Hl{r-1})\)}{\((\Hl{r+1})\)}{the first excess is that of the first part over the second}
\Mis{5}{en-f-S4-24}{24}{of \(w\) into \Hl{\(j\)} or fewer parts, the}{of \(w\) into \Hl{\(i\)} or fewer parts, the}{conjugate to parts none greater than \(i\); so on p.~\Go{en-f-S4-23}{23}}
\Mis{6}{en-f-S4-25}{25}{term of \Hl{\(S_1\)}, we get \(\frac{x^{2m+1}}{1-x^{2m+1}}\);}{term of \Hl{\(S_2\)}, we get \(\frac{x^{2m+1}}{1-x^{2m+1}}\);}{the \(m\)th term of \(S_2\) is \(x^{2m+1}\); only series with even index are used}
\Mis{7}{en-f-S4-26}{26}{\(\displaystyle \frac{x^3}{1+x^2}+\frac{\Hl{x^5}}{1+x^3}-\ldots\)}{\(\displaystyle \frac{x^3}{1+x^2}+\frac{\Hl{x^6}}{1+x^3}-\ldots\)}{triangular exponents 1, 3, 6, 10; so on p.~\Go{en-f-S4-46}{46}}
\Mis{8}{en-f-S4-27}{27}{symmetrical \Hl{groups} whose content}{symmetrical \Hl{graphs} whose content}{``any such graph'' follows; so on p.~\Go{en-f-S4-26}{26}}
\Mis{9}{en-f-S4-27}{27}{\(1-x^2.1-\Hl{x^6}\ldots 1-x^{2j}\)}{\(1-x^2.1-\Hl{x^4}\ldots 1-x^{2j}\)}{so in the line before}
\Mis{10}{en-f-S4-30}{30}{\(\ast \enspace  \)}{\(\ast \enspace  \Hl{\ast}\)}{\emph{Uncertain.} The third diagram has 25 nodes, but p.~\Go{en-f-S4-31}{31} gives 26 for all three; in which line the missing node stood is uncertain}
\Mis{11}{en-f-S4-32}{32}{in which the \Hl{\(j\)th} line of the lateral}{in which the \Hl{\(\theta\)th} line of the lateral}{the lateral appendage has at most \(\theta\) lines; here \(j = 5\), \(\theta = 3\), and the third is missing}
\Mis{12}{en-f-S4-37}{37}{ways in which \Hl{\(n\)} can be divided}{ways in which \Hl{\(\frac{1}{2}n\)} can be divided}{the content of the graph is \(\frac{1}{2}n\), as on p.~\Go{en-f-S4-35}{35} and in the coefficient that follows}
\Mis{13}{en-f-S4-37}{37}{\(\displaystyle 1+\frac{1-x^{2i}}{1-x^{2i+2}}\Hl{x}\)}{\(\displaystyle 1+\frac{1-x^{2i}}{1-x^{2i+2}}\Hl{x(a+a^{-1})}\)}{the product contains \(a\); so in the series on p.~\Go{en-f-S4-36}{36}}
\Mis{14}{en-f-S4-37}{37}{\(\Hl{x^4}\)}{\(\Hl{x^4(a^2+a^{-2})}\)}{the product contains \(a\); so in the series on p.~\Go{en-f-S4-36}{36}}
\Mis{15}{en-f-S4-37}{37}{\(\Hl{x^9}+\ldots\}\)}{\(\Hl{x^9(a^3+a^{-3})}+\ldots\}\)}{the product contains \(a\); so in the series on p.~\Go{en-f-S4-36}{36}}
\Mis{16}{en-f-S4-38}{38}{by its \Hl{longest} odd divisor, say}{by its \Hl{largest} odd divisor, say}{so in vol. III, p. 680.}
\MisW{17}{en-f-S4-40}{40}{be 11 10 9 8 \Hl{2}, but we may, if we please,}{be 11 10 9 8 \Hl{4}, but we may, if we please,}{\(a_3+\alpha_3-5 = 3+6-5 = 4\); the sum must be 42}
\MisW{18}{en-f-S4-40}{40}{as 11 10 9 8 \Hl{2} 0 and the last term will}{as 11 10 9 8 \Hl{4} 0 and the last term will}{\(a_3+\alpha_3-5 = 3+6-5 = 4\); the sum must be 42}
\Mis{19}{en-f-S4-41}{41}{\(A_1, A_2, \ldots \Hl{A_{\alpha_i}-i}\)}{\(A_1, A_2, \ldots \Hl{A_{\alpha_1-i}}\)}{the conjugate to \(\alpha_1-i, \ldots, \alpha_i-i\) has \(\alpha_1-i\) parts, \(\alpha_1\) being the number of lines of \(G\)}
\Mis{20}{en-f-S4-41}{41}{\(\ldots \Hl{A_{\alpha_i}-i}\)}{\(\ldots \Hl{A_{\alpha_1-i}}\)}{the conjugate to \(\alpha_1-i, \ldots, \alpha_i-i\) has \(\alpha_1-i\) parts, \(\alpha_1\) being the number of lines of \(G\)}
\Mis{21}{en-f-S4-42}{42}{\(\Hl{1^3.3^3}\)}{\(\Hl{1^3.9}\)}{it answers to 9.2.1; \(1^3.3^3\) already answers to 6.3.2.1}
\Mis{22}{en-f-S4-42}{42}{\(5^2.1^2\)}{\(5^2.1^2\Hl{\quad 5.1^7}\)}{a tenth partition of the second class is left out; the fifteen must all appear}
\Mis{23}{en-f-S4-43}{43}{\(6.5.1\quad 5.4.2.1\)}{\(6.5.1\quad \Hl{6.3.2.1\quad}5.4.2.1\)}{a tenth partition of the second class is left out, the one answering to \(5^2.1^2\)}
\Mis{24}{en-f-S4-45}{45}{corresponding \(G\), \Hl{\(G'\)} will be}{corresponding \(G\), \Hl{\(H\)} will be}{\(h-1\) is the reading of \(H\), the graph without its first column}
\Mis{25}{en-f-S4-49}{49}{from the \Hl{original}. Its content}{from the \Hl{origin}. Its content}{so lower on the page}
\Mis{26}{en-f-S4-49}{49}{\(\displaystyle 2n\sum_1^{\surd n}\frac{1}{i}-\Hl{i^2}=n(\log n\)}{\(\displaystyle 2n\sum_1^{\surd n}\frac{1}{i}-\Hl{n}=n(\log n\)}{the square of side \(\surd n\) is taken off; only so does \(n(\log n+2C-1)\) follow}
\Mis{27}{en-f-S4-49}{49}{\(\displaystyle \sum_1^{\Hl{\surd n}}\left\{\frac{n}{i}-\left[\frac{n}{i}\right]\right\}=n\)}{\(\displaystyle \sum_1^{\Hl{n}}\left\{\frac{n}{i}-\left[\frac{n}{i}\right]\right\}=n\)}{up to \(\surd n\) the sum is only of the order \(\surd n\); the mean is taken over all \(i\) from 1 to \(n\)}
\Mis{28}{en-f-S4-49}{49}{\(\displaystyle \sum_1^n\left\{\left[\frac{2n}{i}\right]-2\Hl{\Sigma}\left[\frac{n}{i}\right]\right\}\)}{\(\displaystyle \sum_1^n\left\{\left[\frac{2n}{i}\right]-2\left[\frac{n}{i}\right]\right\}\)}{the sum before the brace already covers both terms}
\Mis{29}{en-f-S4-52}{52}{the 5th, 6th, \Hl{9th} and 20th range}{the 5th, 6th, \Hl{10th} and 20th range}{\([20/t]=10\) for \(t=2\); no number has the quotient 9}
\Mis{30}{en-f-S4-52}{52}{\(\displaystyle U-\frac{1}{2}\surd\left(\frac{n}{k}\right)\surd(kn)\)}{\(\displaystyle U-\frac{1}{2}\surd\left(\frac{n}{k}\right)\Hl{-}\surd(kn)\)}{the superior limit has both terms added}
\Mis{31}{en-f-S4-52}{52}{\(\displaystyle \Hl{\sum_n^1[\frac{2n}{i}]-2\sum_n^1}[\frac{n}{i}\)}{\(\displaystyle \Hl{\sum_1^n[\frac{2n}{i}]-2\sum_1^n}[\frac{n}{i}\)}{1 below and \(n\) above, as in the sum just before and on p.~\Go{en-f-S4-49}{49}}
\Mis{32}{en-f-S4-53}{53}{\(\mu\Hl{\equiv} 0, 1, 2, \ldots (i-1)\)}{\(\mu\Hl{=} 0, 1, 2, \ldots (i-1)\)}{the values of \(\mu\), as for \(\lambda\) just before}
\Mis{33}{en-f-S4-54}{54}{\(\Hl{\lambda(i^2+i)}+\{0, 1, 2, \ldots\)}{\(\Hl{\lambda i}+\{0, 1, 2, \ldots\)}{the remainder of \(n\) to \(i^2+i\), by the formula for \(n\) on p.~\Go{en-f-S4-53}{53}}
\Mis{34}{en-f-S4-54}{54}{\(\Hl{\lambda(i^2+i)}+\{\lambda, \lambda+1, \ldots\)}{\(\Hl{\lambda i}+\{\lambda, \lambda+1, \ldots\)}{the remainder of \(n\) to \(i^2+i\), by the formula for \(n\) on p.~\Go{en-f-S4-53}{53}}
\Mis{35}{en-f-S4-54}{54}{\(n=\Hl{56, 57, \ldots 83}\)}{\(n=\Hl{28, 29, \ldots 55}\)}{the two tables that follow are for 28 to 55}
\Mis{36}{en-f-S4-54}{54}{\(\Hl{12, 11}\)}{\(\Hl{13, 12}\)}{\(n=46\): \(46/13\) and \(46/12\) lie between \(3\frac{1}{2}\) and 4, \(46/11\) does not}
\Mis{37}{en-f-S4-55}{55}{(\emph{Berl. Abhand.} \Hl{1844}) concerning}{(\emph{Berl. Abhand.} \Hl{1849}) concerning}{so on pp.~\Go{en-f-S4-49}{49} and \Go{en-f-S4-50}{50}}
\Mis{38}{en-f-S4-56}{56}{\(\displaystyle \Hl{\frac{1}{15}\quad}\frac{1}{14}\)}{\(\displaystyle \frac{1}{14}\)}{\(1+15\) is greater than 15}
\Mis{39}{en-f-S4-56}{56}{\(\displaystyle \frac{1}{7}\quad\frac{1}{6}\)}{\(\displaystyle \frac{1}{7}\quad\Hl{\frac{2}{13}\quad}\frac{1}{6}\)}{\(2+13=15\)}
\Mis{40}{en-f-S4-57}{57}{we know, \Hl{\(p\)} being greater than}{we know, \Hl{\(q\)} being greater than}{\(q\) is compared with the denominators \(b\) and \(d\)}
\Mis{41}{en-f-S4-58}{58}{\(b+d)<\phi(p, q)\Hl{<}j+1\)}{\(b+d)<\phi(p, q)\Hl{<=}j+1\)}{a term of \(G. F. S_{j+1}\) has \(\phi<=j+1\), by the definition on p.~\Go{en-f-S4-57}{57}.}
\Mis{42}{en-f-S4-58}{58}{\(j'\Hl{<}j\)}{\(j'\Hl{<=}j\)}{only \(\phi(a+c, b+d)<j+1\) is known; \(j'=j\) is contrary to the hypothesis too}
\Mis{43}{en-f-S4-58}{58}{\(\displaystyle \Hl{\frac{1}{7}}\)}{\(\displaystyle \Hl{\frac{4}{7}}\)}{}
\Mis{44}{en-f-S4-58}{58}{\(\displaystyle \frac{1}{2}\quad\frac{2}{3}\)}{\(\displaystyle \frac{1}{2}\quad\Hl{\frac{3}{5}\quad}\frac{2}{3}\)}{\(3^2+5=14\)}
\Mis{45}{en-f-S4-59}{59}{\(\displaystyle \Hl{\frac{5}{17}}\)}{\(\displaystyle \Hl{\frac{5}{16}}\)}{\(\frac{5}{17}\) stands before \(\frac{3}{10}\) already}
\Mis{46}{en-f-S4-59}{59}{\(\displaystyle \Hl{\frac{7}{17}}\)}{\(\displaystyle \Hl{\frac{7}{16}}\)}{\(\frac{7}{17}\) stands before \(\frac{5}{12}\) already}
\Mis{47}{en-f-S4-59}{59}{\(q^{3n-m})(1\Hl{-}q^{3n+m})(1\)}{\(q^{3n-m})(1\Hl{\pm}q^{3n+m})(1\)}{as in \(1\pm q^{n+m}\) and \(1\pm q^{3n-m}\)}
\Mis{48}{en-f-S4-60}{60}{\(\displaystyle q^{\frac{i^2+i}{2}-(i+1)\epsilon})\Hl{\div\frac{1}{1-q^{-\epsilon}}}\}\)}{\(\displaystyle q^{\frac{i^2+i}{2}-(i+1)\epsilon})\Hl{\div(1-q^{-\epsilon})}\}\)}{as in the formula before; only so the term becomes \((-)^i(2i+1)q^{\frac{i^2+i}{2}}\)}
\Mis{49}{en-f-S4-61}{61}{pairs, and from (\Hl{1}) that the sum}{pairs, and from (\Hl{4}) that the sum}{condition (4) is the one about the sum}
\Mis{50}{en-f-S4-62}{62}{\(\displaystyle b=\frac{j^2+j}{2}a+\frac{j^2-j}{2}\)}{\(\displaystyle b=\frac{j^2+j}{2}a+\frac{j^2-j}{2}\Hl{b}\)}{}
\MisW{51}{en-f-S4-62}{62}{to be integer stretching from \(-\infty\)}{to be \Hl{an }integer stretching from \(-\infty\)}{}
\MisW{52}{en-f-S4-63}{63}{that all the \Hl{\(B'\)'s} will form a consecutive}{that all the \Hl{\({}'B\)'s} will form a consecutive}{here \(B'=0\), as the same sentence says}
\Mis{53}{en-f-S4-63}{63}{to the 1st \Hl{terms} (those that I have}{to the 1st \Hl{genus} (those that I have}{\emph{Uncertain.} The exceptional arrangements form the first genus, with these two species; the word printed gives no sense, but the word meant is a conjecture}
\Mis{54}{en-f-S4-64}{64}{\(A=0,\text{ or }\Hl{{}_1\underset{\cdot}{A}}-a=>C\)}{\(A=0,\text{ or }\Hl{\underset{\cdot}{A}}-a=>C\)}{the least of all \(A\)'s, as in the explanation below and on p.~\Go{en-f-S4-71}{71}}
\Mis{55}{en-f-S4-64}{64}{\(A=0,\text{ or }{}_1\underset{\cdot}{A}-a=>\Hl{C}\)}{\(A=0,\text{ or }{}_1\underset{\cdot}{A}-a=>\Hl{\underset{\cdot}{C}}\)}{the least \(C\), as in the explanation below and on p.~\Go{en-f-S4-71}{71}}
\Mis{56}{en-f-S4-64}{64}{\(\underset{\cdot}{C}>\Hl{{}_1\underset{\cdot}{A}}-a\)}{\(\underset{\cdot}{C}>\Hl{\underset{\cdot}{A}}-a\)}{so on p.~\Go{en-f-S4-71}{71}; the example \(6.3\) with \(14.11.8, 2\) on p.~\Go{en-f-S4-75}{75} is of the third species only with \(\underset{\cdot}{A}\)}
\Mis{57}{en-f-S4-64}{64}{for \({}'\dot{B}\) and \Hl{\(A\)} their sum is to}{for \({}'\dot{B}\) and \Hl{\(\underset{\cdot}{A}\)} their sum is to}{the least \(A\), as in \({}'\dot{B}+\underset{\cdot}{A}\) just before}
\Mis{58}{en-f-S4-65}{65}{and \(\underset{\cdot}{C}+\dot{A}_1<{}_1\underset{\cdot}{A}\), \Hl{\({}'\vartheta\)} is to}{and \(\underset{\cdot}{C}+\dot{A}_1<{}_1\underset{\cdot}{A}\), \Hl{\(\vartheta'\)} is to}{This step removes a \(C\), and the right-hand accent marks a decrease (p.~\Go{en-f-S4-76}{76}, examples on p.~\Go{en-f-S4-75}{75}).}
\MisW{59}{en-f-S4-65}{65}{the contrary case \Hl{\(\vartheta'\)} is to be performed,}{the contrary case \Hl{\({}'\vartheta\)} is to be performed,}{This step adds a \(C\), and the left-hand accent marks an increase (p.~\Go{en-f-S4-76}{76}, examples on p.~\Go{en-f-S4-75}{75}).}
\Mis{60}{en-f-S4-65}{65}{\({}_1\underset{\cdot}{A}-\Hl{\dot{A}_1}\)}{\({}_1\underset{\cdot}{A}-\Hl{\cdot\dot{A}_1}\)}{the sum must stay the same; so on p.~\Go{en-f-S4-76}{76}, \({}_1\underset{\cdot}{A}-\dot{A}_1-c\)}
\Mis{61}{en-f-S4-66}{66}{\(10.2\), \(9.2.1\), \(8.4\), \(8.3.1\),}{\(10.2\), \Hl{\(9.3\),}\(9.2.1\), \(8.4\), \(8.3.1\),}{an arrangement of 12; it stands in Species 2 below}
\Mis{62}{en-f-S4-66}{66}{\(6.4.2\), \(5.4.3\), \(5.4.2.1\).}{\(6.4.2\), \Hl{\(6.3.2.1\),}\(5.4.3\), \(5.4.2.1\).}{an arrangement of 12; it stands in Species 1 below}
\Mis{63}{en-f-S4-66}{66}{\(3.1.8\); \Hl{\(7.5\);} \(3.4.5\); \(6.4.2\)}{\(3.1.8\); \Hl{\(7.5\)} \(3.4.5\); \(6.4.2\)}{the two form one pair: \(7.5\) passes into \(3.4.5\)}
\Mis{64}{en-f-S4-66}{66}{\(6.4.2\) \Hl{\(6.3.1.2\); \(5.7\) \(3.2.7\)}.}{\(6.4.2\) \Hl{\(6.3.1.2\)}.}{\(7.5\) and \(3.7.2\) have their partners \(3.4.5\) and \(10.2\) already}
\Mis{65}{en-f-S4-66}{66}{Species 2. \(9.1.2\) \(9.3\); \(6.1.5\)}{Species 2. \Hl{12 \(11.1\);}\(9.1.2\) \(9.3\); \(6.1.5\)}{the pair is missing; compare \(18\) \(17.1\) below}
\Mis{66}{en-f-S4-67}{67}{\(\displaystyle \frac{1}{(1-q^2)(1-q^4)\ldots}\sum_{i=-\infty}^{i=\infty}q^{i^2}\)}{\(\displaystyle \frac{1}{(1-q^2)(1-q^4)\ldots}\sum_{i=-\infty}^{i=\infty}\Hl{(-)^i}q^{i^2}\)}{the left side begins with \(1-2q\)}
\Mis{67}{en-f-S4-67}{67}{numbers as those for \Hl{other} sums)}{numbers as those for \Hl{their} sums)}{\emph{Uncertain.} Both kinds of arrangements have the sums \(\frac{3i^2\mp i}{2}\); the word meant is a conjecture}
\Mis{68}{en-f-S4-67}{67}{\(i+1, i+2, i+3\Hl{\ldots;} 2i\)}{\(i+1, i+2, i+3\Hl{, \ldots} 2i\)}{one arrangement, \(i+1\) to \(2i\)}
\Mis{69}{en-f-S4-71}{71}{\(\underset{\cdot}{C}+\underset{\cdot}{B}+\Hl{\underset{\cdot}{A}_1}=0\)}{\(\underset{\cdot}{C}+\underset{\cdot}{B}+\Hl{{}_1\underset{\cdot}{A}}=0\)}{so on p.~\Go{en-f-S4-63}{63}; in this species the \(A_1\) are present and the \({}_1A\) are wanting}
\Mis{70}{en-f-S4-72}{72}{\(Cx\Hl{Ee}\)}{\(Cx\Hl{Eo}\)}{both characters are reversed in every pair}
\Mis{71}{en-f-S4-73}{73}{\(\underset{\cdot}{C}]=\Hl{{}'\underset{\cdot}{B}-{}'B+C}<\underset{\cdot}{C}\)}{\(\underset{\cdot}{C}]=\Hl{{}'\dot{B}-{}'\underset{\cdot}{B}+c}<\underset{\cdot}{C}\)}{one \(c\) from each \({}'B\)}
\Mis{72}{en-f-S4-73}{73}{\(\underset{\cdot}{C}]-c\Hl{<\underset{\cdot}{C}-c<}[\dot{B}]\)}{\(\underset{\cdot}{C}]-c\Hl{>\underset{\cdot}{C}-c=}[\dot{B}]\)}{the next \(C\) is greater than the least; the equality stands just before, and \({}'\phi\) requires \(>\)}
\MisW{73}{en-f-S4-73}{73}{operated upon by \Hl{\(\phi'\)} and so brought}{operated upon by \Hl{\({}'\phi\)} and so brought}{\(\phi'\) is reversed by \({}'\phi\)}
\Mis{74}{en-f-S4-73}{73}{\(\underset{\cdot}{C}-c>\Hl{B}-b\)}{\(\underset{\cdot}{C}-c>\Hl{\dot{B}}-b\)}{so on p.~\Go{en-f-S4-64}{64}}
\Mis{75}{en-f-S4-73}{73}{\(\Hl{\dot{B}+\underset{\cdot}{A}>\underset{\cdot}{C}}\)}{\(\Hl{\underset{\cdot}{C}>\dot{B}+\underset{\cdot}{A}}\)}{the condition for \({}'\psi\) on p.~\Go{en-f-S4-64}{64}}
\Mis{76}{en-f-S4-73}{73}{\(\Hl{[\underset{\cdot}{B}]}+[\underset{\cdot}{A}]=>(\dot{B}\)}{\(\Hl{[\dot{B}]}+[\underset{\cdot}{A}]=>(\dot{B}\)}{the greatest \(B\) is \(\dot{B}-c\) after the operation}
\Mis{77}{en-f-S4-73}{73}{\(=\Hl{[\underset{\cdot}{B}]+\underset{\cdot}{A}>[\underset{\cdot}{B}]}\)}{\(=\Hl{[\dot{B}]+\underset{\cdot}{A}>[\dot{B}]}\)}{the greatest \(B\) is \(\dot{B}-c\) after the operation}
\Mis{78}{en-f-S4-73}{73}{\(\Hl{B}[\underset{\cdot}{C}]>0\)}{\([\underset{\cdot}{C}]>0\)}{}
\Mis{79}{en-f-S4-74}{74}{\(c-a=>\underset{\cdot}{A}+\dot{B}=>\Hl{\underset{\cdot}{C}}\)}{\(c-a=>\underset{\cdot}{A}+\dot{B}=>\Hl{[\underset{\cdot}{C}]}\)}{the new \(\underset{\cdot}{C}\) is \(\dot{B}+\underset{\cdot}{A}\), and the old one is greater}
\Mis{80}{en-f-S4-74}{74}{\(\underset{\cdot}{C}<=\dot{B}+\Hl{A}\)}{\(\underset{\cdot}{C}<=\dot{B}+\Hl{\underset{\cdot}{A}}\)}{so on p.~\Go{en-f-S4-64}{64}}
\Mis{81}{en-f-S4-74}{74}{\(\text{ and }[\underset{\cdot}{A}]=\Hl{\dot{C}}-c-\dot{B}\)}{\(\text{ and }[\underset{\cdot}{A}]=\Hl{\underset{\cdot}{C}}-c-\dot{B}\)}{the least \(C\) is resolved}
\Mis{82}{en-f-S4-74}{74}{\(=>\Hl{B-b+c=>[B]}-[\underset{\cdot}{B}\)}{\(=>\Hl{\dot{B}-b+c=>[\dot{B}]}-[\underset{\cdot}{B}\)}{the greatest \(B\), as \([\dot{B}]=\dot{B}+c\) before}
\Mis{83}{en-f-S4-74}{74}{\([\underset{\cdot}{C}]>\underset{\cdot}{C}[\underset{\cdot}{C}-c]\)}{\([\underset{\cdot}{C}]>\underset{\cdot}{C}\Hl{,\;}[\underset{\cdot}{C}-c]\)}{two inequalities; \([\underset{\cdot}{C}-c]\) stands for \([\underset{\cdot}{C}]-c\)}
\Mis{84}{en-f-S4-74}{74}{\(>[\dot{B}]-\Hl{\underset{\cdot}{B}}\)}{\(>[\dot{B}]-\Hl{[\underset{\cdot}{B}]}\)}{here \(\underset{\cdot}{B}=0\) and \([\dot{B}]=[\underset{\cdot}{B}]=b\)}
\Mis{85}{en-f-S4-74}{74}{\([\underset{\cdot}{C}]>\underset{\cdot}{C}\Hl{>}[\dot{B}]+[\underset{\cdot}{A}\)}{\([\underset{\cdot}{C}]>\underset{\cdot}{C}\Hl{=}[\dot{B}]+[\underset{\cdot}{A}\)}{\([\dot{B}]=b\) and \([\underset{\cdot}{A}]=\underset{\cdot}{C}-b\)}
\Mis{86}{en-f-S4-74}{74}{\(\underset{\cdot}{A}]+[\dot{B}]=\underset{\cdot}{C}\Hl{>}[\underset{\cdot}{C}]\)}{\(\underset{\cdot}{A}]+[\dot{B}]=\underset{\cdot}{C}\Hl{<}[\underset{\cdot}{C}]\)}{\([\underset{\cdot}{C}]>\underset{\cdot}{C}\) before, and \({}'\psi\) requires it}
\Mis{87}{en-f-S4-74}{74}{\(>[\dot{B}]-{}'[\Hl{B}]\)}{\(>[\dot{B}]-{}'[\Hl{\underset{\cdot}{B}}]\)}{}
\Mis{88}{en-f-S4-75}{75}{\({}'\vartheta\left(17.8.5\right)\)}{\({}'\vartheta\left(17.8.5\Hl{,}\right)\)}{\emph{Uncertain.} The comma that marks off the \({}_1A\) is missing; as the same example follows with the comma, another one may have been meant here}
\Mis{89}{en-f-S4-76}{76}{\(=[\dot{A}_1]=a[\underset{\cdot}{C}]=\underset{\cdot}{A}\)}{\(=[\dot{A}_1]=a\Hl{,\;}[\underset{\cdot}{C}]=\underset{\cdot}{A}\)}{two equations}
\Mis{90}{en-f-S4-76}{76}{\(>(\Hl{\underset{\cdot}{A}}-a)\)}{\(>(\Hl{[\underset{\cdot}{A}]}-a)\)}{\([\underset{\cdot}{C}]\) equals \(\underset{\cdot}{A}-a\); the third species requires \([\underset{\cdot}{C}]>[\underset{\cdot}{A}]-a\)}
\Mis{91}{en-f-S4-76}{76}{\([{}_1\underset{\cdot}{A}]=0>\underset{\cdot}{A}\)}{\([{}_1\underset{\cdot}{A}]=0\Hl{\) or \(}>\underset{\cdot}{A}\)}{as below: \([{}_1\underset{\cdot}{A}]=0\) or \(>{}_1\underset{\cdot}{A}\)}
\Mis{92}{en-f-S4-76}{76}{\(\underset{\cdot}{C}+\dot{A}_1<\Hl{{}_1\dot{A}}\)}{\(\underset{\cdot}{C}+\dot{A}_1<\Hl{{}_1\underset{\cdot}{A}}\)}{the least \({}_1A\), as on p.~\Go{en-f-S4-65}{65} and in the complementary condition below}
\Mis{93}{en-f-S4-76}{76}{\(\Hl{[{}_1\dot{A}]=\underset{\cdot}{C}=\underset{\cdot}{A}_1\vartheta[\underset{\cdot}{C}]+0}\)}{\(\Hl{[{}_1\underset{\cdot}{A}]=\underset{\cdot}{C}+\dot{A}_1\ \&\ [\underset{\cdot}{C}]=0}\)}{\emph{Uncertain.} \(\vartheta'\) puts \(\underset{\cdot}{C}+\dot{A}_1\) for \(\underset{\cdot}{C}\) and \(\dot{A}_1\), and this sum is the new least \({}_1A\). In the print \(=\) and \(+\) have changed places, and so have the points above and below the two \(A\)'s. That \(\vartheta\) stands for \(\&\) is a conjecture.}
\Mis{94}{en-f-S4-76}{76}{\(\underset{\cdot}{C}+\dot{A}_1-\Hl{\underset{\cdot}{C}}=>[{}_1\dot{A}\)}{\(\underset{\cdot}{C}+\dot{A}_1-\Hl{c}=>[{}_1\dot{A}\)}{\([\dot{A}_1]=\dot{A}_1-c\)}
\Mis{95}{en-f-S4-76}{76}{designated operator \Hl{prior} to any}{designated operator \Hl{proper} to any}{\emph{Uncertain.} The operator appropriate to an arrangement, as on p.~\Go{en-f-S4-73}{73}; the word is a conjecture}
\MisW{96}{en-f-S4-77}{77}{to the \Hl{second}. The upper parallelograms}{to the \Hl{third}. The upper parallelograms}{the next sentence has the first and third species}
\MisW{97}{en-f-S4-77}{77}{descending in \Hl{rational} progression down}{descending in \Hl{natural} progression down}{"a natural progression of \(B\)'s of the kind mentioned" follows; so also on p.~\Go{en-f-S4-71}{71}}
\Mis{98}{en-f-S4-77}{77}{than the \Hl{former}, because there}{than the \Hl{latter}, because there}{"this supposition" is the former, that there are \(B\)'s}
\Mis{99}{en-f-S4-78}{78}{may be \Hl{formed} together by right}{may be \Hl{joined} together by right}{}
\Mis{100}{en-f-S4-79}{79}{and if \({}'A\), \Hl{\(A'\)} are the nearest}{and if \({}'A\), \Hl{\(A\)} are the nearest}{\({}'AOA\) and the coordinates of \({}'A\), \(A\) follow}
\Mis{101}{en-f-S4-79}{79}{\({}'pq-\Hl{p'q}=\epsilon\)}{\({}'pq-\Hl{p\,{}'q}=\epsilon\)}{the coordinates are \({}'p\), \({}'q\); \(p\), \(q\)}
\Mis{102}{en-f-S4-79}{79}{\Hl{\(p''{}'q-p'q''=\epsilon\); \(p'q-pq'=\epsilon\)};}{\Hl{\({}''p\,{}'q-{}'p\,{}''q=\epsilon\); \({}'pq-p\,{}'q=\epsilon\)};}{three successive determinants of one sign; as printed the second is the negative of the third}
\Mis{103}{en-f-S4-80}{80}{\(\Hl{{}'AA'B}\)}{\(\Hl{{}'AA\,{}'B}\)}{in the figure on p.~\Go{en-f-S4-79}{79} the triangle is \({}'A\), \(A\), \({}'B\)}
\Mis{104}{en-f-S4-80}{80}{simple, this \Hl{condition} could not}{simple, this \Hl{conclusion} could not}{}
\Mis{105}{en-f-S4-83}{83}{\((x^\theta+x^{2\theta})\)}{\((x^\theta+\Hl{a}x^{2\theta})\)}{so on p.~\Go{en-f-S4-34}{34}; only with \(ax^{2\theta}\) does the bracket become \(1-x^{i+1}a-x^{i-\theta+1}+x^{2\theta}a\)}
\Mis{106}{en-f-S4-83}{83}{\([a_{i-1}+\alpha_{\Hl{i-2}}-(2i-2)\)}{\([a_{i-1}+\alpha_{\Hl{i}}-(2i-2)\)}{so in the text on p.~\Go{en-f-S4-40}{40}; the pattern is \(a_1+\alpha_2-2\)}
\Mis{107}{fr-f-S4-84}{84}{pareil de \Hl{fonctions} quand la limite}{pareil de \Hl{fractions} quand la limite}{the fractions \(\frac{m}{n}\) are counted}
\Mis{108}{fr-f-S4-87}{87}{\(\displaystyle \frac{x}{32}+3J\frac{x}{33}-J\frac{x}{\Hl{34}}\)}{\(\displaystyle \frac{x}{32}+3J\frac{x}{33}-J\frac{x}{\Hl{36}}\)}{the lines repeat with period 12: \(\frac{x}{12}\), \(\frac{x}{24}\), \(\frac{x}{36}\)}
\Mis{109}{fr-f-S4-89}{89}{\(\displaystyle E\frac{j}{r})u\Hl{(\frac{j}{r})}=\frac{1}{6}j\)}{\(\displaystyle E\frac{j}{r})u\Hl{(r)}=\frac{1}{6}j\)}{so in the note at the foot of the page; with \(u(1)=1\) the sum is then \(\frac{1}{6}j(j+1)(j+2)\)}
\Mis{110}{fr-f-S4-90}{90}{\(\displaystyle \frac{j}{r} \Hl{u \frac{j}{r}} = \frac{j(j+1)(j+2)}{6}\)}{\(\displaystyle \frac{j}{r} \Hl{u(r)} = \frac{j(j+1)(j+2)}{6}\)}{The next equation follows only with \(u(r)\); so in the note at the foot of p.~\Go{en-f-S4-89}{89}.}
\Mis{111}{fr-f-S4-92}{92}{avec les \Hl{repétitions} de \(i\) nombres}{avec les \Hl{répétitions} de \(i\) nombres}{}
\Mis{112}{fr-f-S4-92}{92}{nombre des \Hl{réflexions} de sa base),}{nombre des \Hl{répétitions} de sa base),}{\emph{Uncertain.} The index counts how often the base is repeated; the word meant is not certain}
\MisW{113}{fr-f-S4-93}{93}{coefficient de \Hl{\(x\)} dans le développement}{coefficient de \Hl{\(x^\nu\)} dans le développement}{the partitions of \(\nu\) are counted}
\Mis{114}{fr-f-S4-94}{94}{valeur de \(n\) et \Hl{\(i\)}, on trouve donc}{valeur de \(n\) et \Hl{\(j\)}, on trouve donc}{the coefficients are those of \(x^na^j\)}
\Mis{115}{fr-f-S4-94}{94}{\((1 + x^2a)(1 + x^3a) \Hl{+ }\ldots\)}{\((1 + x^2a)(1 + x^3a) \ldots\)}{an infinite product, not a sum}
\Mis{116}{fr-f-S4-94}{94}{\(- x^2 . 1 - x^3 \Hl{- }\ldots = 1 - x - x^2\)}{\(- x^2 . 1 - x^3 \ldots = 1 - x - x^2\)}{an infinite product, not a sum}
\Mis{117}{fr-f-S4-94}{94}{\((1 + x^2a)(1 + x^3a) \Hl{+ }\ldots\)}{\((1 + x^2a)(1 + x^3a) \ldots\)}{an infinite product, not a sum}
\Mis{118}{fr-f-S4-97}{97}{\(b\) sont \Hl{de} symboles absolument}{\(b\) sont \Hl{des} symboles absolument}{}
\Mis{119}{fr-f-S4-97}{97}{servirai de \Hl{\(X\) et de \(X\)} pour signifier}{servirai de \Hl{\(\dot{X}\) et de \(\underset{\cdot}{X}\)} pour signifier}{the points are missing; on p.~\Go{en-f-S4-98}{98} the point above marks the highest term, the point below the lowest}
\Mis{120}{fr-f-S4-98}{98}{\({}'\Hl{B} - b = 0\)}{\({}'\Hl{\underset{\cdot}{B}} - b = 0\)}{the lowest \({}'B\) is meant, as in the first class}
\Mis{121}{fr-f-S4-98}{98}{\({}'\Hl{B} - b = 0 \text{ avec } (\underset{\cdot}{C} - c\)}{\({}'\Hl{\underset{\cdot}{B}} - b = 0 \text{ avec } (\underset{\cdot}{C} - c\)}{the lowest \({}'B\) is meant, as in the first class}
\Mis{122}{fr-f-S4-98}{98}{\(\text{ avec } (A = 0 \text{ ou } \underset{\cdot}{A} - a \Egt \Hl{C})\)}{\(\text{ avec } (A = 0 \text{ ou } \underset{\cdot}{A} - a \Egt \Hl{\underset{\cdot}{C}})\)}{the lowest \(C\) is meant, as in the opposite condition of the third class}
\Mis{123}{fr-f-S4-99}{99}{si \(B>0\) \Hl{ou} \(C=0\), ou \(\underset{\cdot}{C}>{}'\dot{B}+A\),}{si \(B>0\) \Hl{et} \(C=0\), ou \(\underset{\cdot}{C}>{}'\dot{B}+A\),}{\(B>0\) goes with both conditions; the contrary case below also has \(B>0\) (compare p.~\Go{en-f-S4-64}{64})}
\Mis{124}{fr-f-S4-99}{99}{\(\underset{\cdot}{C}>{}'\dot{B}+\Hl{A}\)}{\(\underset{\cdot}{C}>{}'\dot{B}+\Hl{\underset{\cdot}{A}}\)}{The least \(A\) is meant, so on p.~\Go{en-f-S4-64}{64}. It is also this \(A\) that is added to \({}'\dot{B}\) in the next words, since the inverse operation produces a new least \(A\).}
\Mis{125}{fr-f-S4-99}{99}{\(\underset{\cdot}{C}+\dot{A}_{,}=>\Hl{\underset{\cdot}{A}}\)}{\(\underset{\cdot}{C}+\dot{A}_{,}=>\Hl{{}_{,}\underset{\cdot}{A}}\)}{the least \({}_{,}A\) is meant, which is then decomposed; so on p.~\Go{en-f-S4-65}{65}}
\Mis{126}{fr-f-S4-99}{99}{faut décomposer \Hl{\({}_{,}A\)} en \(\cdot\dot{A}_{,}\)}{faut décomposer \Hl{\({}_{,}\underset{\cdot}{A}\)} en \(\cdot\dot{A}_{,}\)}{the least \({}_{,}A\) is meant, as in the inequality before it}
\Mis{127}{fr-f-S4-99}{99}{\(A_{,}\Hl{=\text{ou}>}0\)}{\(A_{,}\Hl{>\text{ou}=}0\)}{\(\cdot\dot{A}_{,}\) belongs to \(A_{,}>0\), \(a\) to \(A_{,}=0\)}
\Mis{128}{fr-f-S4-99}{99}{les trois cinq attributs voulus:}{les trois \Hl{les }cinq attributs voulus:}{a word is missing}
\Mis{129}{fr-f-S4-100}{100}{a longtemps\Hl{ par Gauss)}. On peut}{a longtemps\Hl{) par Gauss}. On peut}{}
\Mis{130}{fr-f-S4-100}{100}{\((1 - q^3)^3 \Hl{+ }\ldots = 1 - 3q\)}{\((1 - q^3)^3 \ldots = 1 - 3q\)}{an infinite product, not a sum}
\Mis{131}{en-f-S4-104}{104}{\(\Hl{4794}\cdot43\)}{\(\Hl{4749}\cdot43\)}{\(\frac{3}{\pi^2}125^2 = 4749.43\)}
\Mis{132}{en-f-S4-107}{107}{\(\Hl{536}\)}{\(\Hl{336}\)}{\(144010 - 143674 = 336\)}
\Mis{133}{en-f-S4-107}{107}{\(\Hl{123338\cdot00}\)}{\(\Hl{123339\cdot00}\)}{\emph{Uncertain.} The exact value is \(123338.986\); the neighbouring entries are about \(0.01\) too large, so \(123339.00\) rather than \(123338.99\)}
\Mis{134}{en-f-S4-108}{108}{\(\Hl{229012}\cdot43\)}{\(\Hl{229013}\cdot43\)}{\(\frac{3}{\pi^2}868^2 = 229013.43\)}
\Mis{135}{en-f-S4-108}{108}{\(\Hl{232787}\cdot18\)}{\(\Hl{233787}\cdot18\)}{\(\frac{3}{\pi^2}877^2 = 233787.18\)}
\Mis{136}{en-f-S4-108}{108}{\(\Hl{206400}\cdot49\)}{\(\Hl{209400}\cdot49\)}{\(\frac{3}{\pi^2}830^2 = 209400.49\)}
\Mis{137}{en-f-S4-109}{109}{\(\Hl{274905}\cdot94\)}{\(\Hl{274904}\cdot94\)}{\(\frac{3}{\pi^2}951^2 = 274904.94\)}
\Mis{138}{en-f-S4-111}{111}{\(\phi\Hl{\lambda}\)}{\(\phi\Hl{\lambda_1}\)}{so on p.~\Go{en-f-S4-113}{113}}
\Mis{139}{en-f-S4-112}{112}{\(\beta\gamma = -\gamma\beta = \Hl{\alpha}\)}{\(\beta\gamma = -\gamma\beta = \Hl{\delta}\)}{multiply the matrices}
\Mis{140}{en-f-S4-113}{113}{\(\displaystyle = a^{\frac{1}{q}} \left( \frac{m}{\Hl{a}} + \frac{q - 1}{q} \right)\)}{\(\displaystyle = a^{\frac{1}{q}} \left( \frac{m}{\Hl{qa}} + \frac{q - 1}{q} \right)\)}{for \(m = a\) the bracket must be 1}
\Mis{141}{en-f-S4-113}{113}{the \(q\) \Hl{system} of values \(k = k' = 1\),}{the \(q\) \Hl{systems} of values \(k = k' = 1\),}{}
\Mis{142}{en-f-S4-114}{114}{homographic function \Hl{of }\(\frac{px + q}{rx + s}\) of}{homographic function \(\frac{px + q}{rx + s}\) of}{}
\Mis{143}{en-f-S4-115}{115}{\(\left.\begin{matrix} 1, & m \\ n, & mn \end{matrix}\right|\)}{\(\begin{vmatrix} 1, & m \\ n, & mn \end{vmatrix}\)}{\emph{Uncertain.} Only the stroke on the right is printed; either the left one is missing or this one does not belong there}
\Mis{144}{fr-f-S4-118}{118}{\(hj = jh = 0\), \(h^2\) et \Hl{\(k^2\)} seront de la}{\(hj = jh = 0\), \(h^2\) et \Hl{\(j^2\)} seront de la}{\(h\) and \(j\) are the given matrices}
\Mis{145}{fr-f-S4-118}{118}{conditions \Hl{\(c^2 = \bar{1}\), \(\gamma^2 = \bar{1}\)}; alors,}{conditions \Hl{\(c = \bar{1}\), \(\gamma = \bar{1}\)}; alors,}{\(h^2 = cu\) and \(j^2 = \gamma u\), and both are to become \(\bar{1}\)}
\Mis{146}{fr-f-S4-118}{118}{\(k = -kj = \Hl{i, \quad ki = -ik} = j\)}{\(k = -kj = \Hl{h, \quad kh = -hk} = j\)}{\emph{Uncertain.} \(h\) and \(i\) are the same matrix here; it could also be \(i\) in place of \(h\) throughout}
\Mis{147}{fr-f-S4-118}{118}{\(\Hl{mn = nm} = 0\)}{\(\Hl{IJ = JI} = 0\)}{\emph{Uncertain.} \(m\) and \(n\) do not occur in this passage; the equation spoken of is \(IJ = -JI\)}
\Mis{148}{fr-f-S4-119}{119}{quantité \Hl{binormale} quelconque}{quantité \Hl{binomiale} quelconque}{\emph{Uncertain.} A matrix of the second order is meant; ``zéro binomial'' on p.~\Go{en-f-S4-159}{159}; perhaps ``binaire''}
\Mis{149}{fr-f-S4-119}{119}{\(\Hl{m = \rho n}\)}{\(\Hl{nm = \rho mn}\)}{so further down the page}
\Mis{150}{fr-f-S4-121}{121}{au lieu de \Hl{\(m\)}, son transversal}{au lieu de \Hl{\(n\)}, son transversal}{the letters are those of \(n\), and ``le transversal de \(n\)'' follows}
\Mis{151}{fr-f-S4-121}{121}{fonctions l'une \Hl{et} l'autre et qu'on}{fonctions l'une \Hl{de} l'autre et qu'on}{}
\Mis{152}{en-f-S4-122}{122}{\(c = \Hl{-h + ki}\)}{\(c = \Hl{h - ki}\)}{from \(f + gm + hn + kp\) with the values of \(n\) and \(p = mn\) above}
\Mis{153}{en-f-S4-124}{124}{\(cx^2z + 3dx\Hl{z^2} + 6exyz\)}{\(cx^2z + 3dx\Hl{y^2} + 6exyz\)}{so on p.~\Go{en-f-S4-126}{126}}
\Mis{154}{en-f-S4-124}{124}{\(exyz + 3f\Hl{y}z^2 + gy^3 + 3h\)}{\(exyz + 3f\Hl{x}z^2 + gy^3 + 3h\)}{so on p.~\Go{en-f-S4-126}{126}}
\Mis{155}{en-f-S4-124}{124}{function of \Hl{\(b\), \(c\)}, and \(e\); also}{function of \Hl{\(bc\)}, and \(e\); also}{\(B = 3bc - 2e\) on p.~\Go{en-f-S4-127}{127}, linear in \(bc\) and \(e\)}
\Mis{156}{en-f-S4-127}{127}{\(\displaystyle B^2 + B + 1 \Hl{-} \frac{AC}{2} = 0\)}{\(\displaystyle B^2 + B + 1 \Hl{+} \frac{AC}{2} = 0\)}{so in equation (6) on p.~\Go{en-f-S4-154}{154}, and by calculation}
\Mis{157}{en-f-S4-129}{129}{\((1 + 1 \Hl{- 1 - 1} - 1 - 1)m^2n^2\)}{\((1 + 1 \Hl{+ 1 + 1} - 1 - 1)m^2n^2\)}{with \(-1\) for \(i\) in the line above, \(i^2 = +1\)}
\Mis{158}{en-f-S4-129}{129}{The case of \Hl{\(nm\)} being a primitive}{The case of \Hl{\(\frac{nm}{mn}\)} being a primitive}{so in the sentence before}
\Mis{159}{en-f-S4-131}{131}{\(MN = \Hl{-NM}\)}{\(MN = \Hl{\rho NM}\)}{the matrices are of order 3; so in the footnote and on p.~\Go{en-f-S4-132}{132}}
\Mis{160}{en-f-S4-131}{131}{\(\Sigma(f_\alpha G_\alpha' + \Hl{f_\alpha G_\alpha'}) = 1\)}{\(\Sigma(f_\alpha G_\alpha' + \Hl{f_\alpha' G_\alpha}) = 1\)}{\emph{Uncertain.} Two equal terms cannot be meant; the prime must change places in the second. \(G\) should also be \(F\): since \(M.M^2 = 1\), the trace shows that \(f_\alpha F_\alpha' + f_\alpha'F_\alpha\), summed over the four letters \(f\), \(g\), \(h\), \(k\), is 1, and so for the other three pairs of lines.}
\Mis{161}{en-f-S4-131}{131}{\(\Sigma(f_\alpha G_\beta' + \Hl{f_\alpha G_\beta'}) = 0\)}{\(\Sigma(f_\alpha G_\beta' + \Hl{f_\alpha' G_\beta}) = 0\)}{\emph{Uncertain.} Two equal terms cannot be meant, as in the equation before. \(G\) should also be \(F\): the sum of \(f_\alpha F_\beta' + f_\alpha'F_\beta\) over the four letters \(f\), \(g\), \(h\), \(k\) is 0, and remains so when \(f\) is changed into \(F\) or \(F\) into \(f\).}
\Mis{162}{en-f-S4-136}{136}{\(-(gh' - g'\Hl{k})^2 + \{(f - k\)}{\(-(gh' - g'\Hl{h})^2 + \{(f - k\)}{diagonal term of \(mn - nm\)}
\Mis{163}{en-f-S4-136}{136}{are the \Hl{coefficients} of the \(\omega^2\)}{are the \Hl{values} of the \(\omega^2\)}{\emph{Uncertain.} The word stands twice; perhaps the second should be ``products'' instead}
\Mis{164}{en-f-S4-137}{137}{\(A_i + \Hl{B_i} + C_im^2 + \ldots + L_im^{\omega-1}\)}{\(A_i + \Hl{B_im} + C_im^2 + \ldots + L_im^{\omega-1}\)}{the term in the first power of \(m\)}
\Mis{165}{en-f-S4-139}{139}{root of \Hl{\(M\)}, the term containing}{root of \Hl{\(m\)}, the term containing}{\(\lambda\) are the latent roots of \(m\); \(M\) is defined only on p.~\Go{en-f-S4-141}{141}}
\Mis{166}{en-f-S4-139}{139}{latent roots of \Hl{\(\lambda\)}. And in like}{latent roots of \Hl{\(m\)}. And in like}{\(\lambda\) itself is a root; compare ``latent roots of \(n\)'' below}
\Mis{167}{en-f-S4-139}{139}{roots of \Hl{\(\lambda\) and \(\mu\)} respectively.}{roots of \Hl{\(m\) and \(n\)} respectively.}{\(\lambda\), \(\mu\) are themselves the roots}
\Mis{168}{en-f-S4-140}{140}{\(-\rho^2k + \Hl{\rho^2\theta}\)}{\(-\rho^2k + \Hl{\rho\theta^2}\)}{\(\mu^2\) with \(\mu = \rho^2\theta\), as in the other two diagonal terms}
\Mis{169}{en-f-S4-141}{141}{\((B_2 - B_1\Hl{\lambda + \lambda^2})n^{\omega-3} \ldots\)}{\((B_2 - B_1\Hl{\mu + \mu^2})n^{\omega-3} \ldots\)}{\(N\) depends on \(\mu\), as in the term before}
\Mis{170}{en-f-S4-141}{141}{\(\Hl{(x, y)^{\omega-1}} = 0\)}{\(\Hl{(x, y)^{\omega-1}(z, t)^{\omega-1}} = 0\)}{\emph{Uncertain.} \(H\) is of degree \(\omega - 1\) in \(\lambda\) and in \(\mu\); the notation he would have used is uncertain}
\Mis{171}{en-f-S4-143}{143}{\(\displaystyle \frac{1}{2}(\omega^2 \Hl{+} 1)\)}{\(\displaystyle \frac{1}{2}(\omega^2 \Hl{-} 1)\)}{\(\omega^2 - 1\) matrices are paired, one is left; so in the degree below}
\Mis{172}{en-f-S4-147}{147}{direct consequence \Hl{for} the rule}{direct consequence \Hl{from} the rule}{}
\Mis{173}{en-f-S4-151}{151}{\((F'm)n = cm^2 - 2em + \Hl{g}\)}{\((F'm)n = cm^2 - 2em + \Hl{h}\)}{so on p.~\Go{en-f-S4-149}{149}; the factor 3 of \(F'm\) is left out}
\MisW{174}{en-f-S4-153}{153}{order and \(\begin{matrix} b' \quad c \\ d \quad e \quad f \end{matrix}\) are the \emph{parameters to the corpus}}{order and \(\begin{matrix} b \quad c \\ d \quad e \quad f \end{matrix}\) are the \emph{parameters to the corpus}}{the parameters are \(b\), \(c\), \(d\), \(e\), \(f\)}
\Mis{175}{fr-f-S4-155}{155}{\(\displaystyle Q(mn)^2 + \Hl{3}Rmn + \frac{2}{3}Q^2\)}{\(\displaystyle Q(mn)^2 + \Hl{\frac{3}{2}}Rmn + \frac{2}{3}Q^2\)}{from (2) and (3) with \(\zeta = 0\); so with \(\Lambda\) on p.~\Go{en-f-S4-156}{156}}
\Mis{176}{fr-f-S4-155}{155}{\(\displaystyle Q(nm)^2 + \Hl{3}Rnm + \frac{2}{3}Q^2\)}{\(\displaystyle Q(nm)^2 + \Hl{\frac{3}{2}}Rnm + \frac{2}{3}Q^2\)}{from (2) and (3) with \(\zeta = 0\); so with \(\Lambda\) on p.~\Go{en-f-S4-156}{156}}
\Mis{177}{fr-f-S4-155}{155}{(lambdaïques) de \Hl{\(m\)} sont égales.}{(lambdaïques) de \Hl{\(u\)} sont égales.}{\(F'u\) belongs to \(u\); so in the next sentence}
\MisW{178}{fr-f-S4-155}{155}{\Hl{\(v\) comme somme de puissances de \(u\)}.}{\Hl{\(u\) comme somme de puissances de \(v\)}.}{}
\Mis{179}{fr-f-S4-160}{160}{\(\Hl{G_r'} = ru_r^2 - (r + 1)\gamma_ru_{r-1}\)}{\(\Hl{G_r} = ru_r^2 - (r + 1)\gamma_ru_{r-1}\)}{so in the series \(G_0\), \(G_1\), \(\ldots\) below}
\Mis{180}{fr-f-S4-160}{160}{\Hl{ou}}{\Hl{où}}{``where'', not ``or''}
\Mis{181}{fr-f-S4-160}{160}{\Hl{\(\gamma_r\)} étant une quantité réelle}{\Hl{\(v\)} étant une quantité réelle}{so in Vol. II, p. 507.}
\Mis{182}{fr-f-S4-160}{160}{\Hl{ou}}{\Hl{où}}{``where'', not ``or''}
\Mis{183}{fr-f-S4-161}{161}{\(- u_n^2 = A\Hl{\alpha^x + B\beta^x + C\gamma^x}\)}{\(- u_n^2 = A\Hl{\alpha^n + B\beta^n + C\gamma^n}\)}{The index is \(n\). For \(u_n=\alpha^n+\beta^n\) the left side is \((\alpha\beta)^{n-1}(\alpha-\beta)^2\).}
\Mis{184}{fr-f-S4-163}{163}{variables \Hl{indépendants}, on trouve}{variables \Hl{indépendantes}, on trouve}{}
\Mis{185}{fr-f-S4-167}{167}{\(\displaystyle \left(a_0\frac{d}{da_{\Hl{r}}} + \ldots\right)\phi = 0\)}{\(\displaystyle \left(a_0\frac{d}{da_{\Hl{i}}} + \ldots\right)\phi = 0\)}{\(F\) contains neither \(s_2\), \(\ldots\), nor \(s_i\)}
\Mis{186}{fr-f-S4-168}{168}{\(U_2s_r^2 + \ldots + U_{\Hl{r}-1}s_r^{i-1}\)}{\(U_2s_r^2 + \ldots + U_{\Hl{i}-1}s_r^{i-1}\)}{the index agrees with the power of \(s_r\)}
\Mis{187}{fr-f-S4-168}{168}{\(\displaystyle \left(a_0\frac{d}{da_{\Hl{r}}} + \ldots\right)\phi = 0\)}{\(\displaystyle \left(a_0\frac{d}{da_{\Hl{4}}} + \ldots\right)\phi = 0\)}{\(r\) equations with the indices 2, 4, \(\ldots\), \(2r\)}
\Mis{188}{fr-f-S4-168}{168}{\(s_3s_5\ldots s_{2i-1}\Hl{s_{2i}}\ldots s_n)\)}{\(s_3s_5\ldots s_{2i-1}\Hl{s_{2i+1}}\ldots s_n)\)}{\emph{Uncertain.} The \(r\) equations take away \(s_4\), \(s_6\), \(\ldots\), \(s_{2r}\), so that the indices must be \(2r-1\) and \(2r+1\). The printed ones suppose that \(i\) and \(r\) are the same number, which is not said. Besides, \(r\) must not be less than \(i\).}
\Mis{189}{fr-f-S4-168}{168}{\(\Hl{(a_0\delta a_2 + \ldots + a_{n-2}\delta a_n)^2}\)}{\(\Hl{(a_0\delta a_4 + \ldots + a_{n-4}\delta a_n)}\)}{\emph{Uncertain.} As printed it follows from the equation before; the integral is without \(s_4\), which needs this one; what he wrote is uncertain}
\Mis{190}{fr-f-S4-169}{169}{les quatre racines de \Hl{\(p\)} seront}{les quatre racines de \Hl{\(x\)} seront}{they are the four values of \(x\)}
\Mis{191}{fr-f-S4-174}{174}{\(\Hl{a^2}\)}{\(\Hl{c^2}\)}{\(x^2 = 0\) and \(px = 0\), multiplied as in the four equations below, require it}
\Mis{192}{fr-f-S4-175}{175}{l'invariant \Hl{quartique} ternaire}{l'invariant \Hl{du quantic} ternaire}{It is the determinant that is a ternary quadratic form; \(I\) is the invariant of this form, its discriminant, and of the third degree in its coefficients.}
\Mis{193}{fr-f-S4-176}{176}{\(\omega = \Hl{1}\)}{\(\omega = \Hl{2}\)}{the matrices are of the second order; so on p.~\Go{en-f-S4-178}{178}}
\Mis{194}{fr-f-S4-176}{176}{\(0\lambda \Hl{+} \gamma\mu + b\nu + (d - \delta)\pi = 0\)}{\(0\lambda \Hl{-} \gamma\mu + b\nu + (d - \delta)\pi = 0\)}{so in the note on p.~\Go{en-f-S4-177}{177} and in the equations on p.~\Go{en-f-S4-178}{178}}
\Mis{195}{fr-f-S4-177}{177}{\(X^2 - B\Hl{x} + D\)}{\(X^2 - B\Hl{X} + D\)}{\(x\) is the unknown matrix}
\Mis{196}{fr-f-S4-177}{177}{\(X^2 - C\Hl{x} + F\)}{\(X^2 - C\Hl{X} + F\)}{\(x\) is the unknown matrix}
\Mis{197}{fr-f-S4-178}{178}{si, \(\omega\) étant \Hl{de l'ordre} de \(p\) et}{si, \(\omega\) étant \Hl{l'ordre} de \(p\) et}{}
\Mis{198}{fr-f-S4-178}{178}{\(\begin{matrix} \lambda & \mu \\ \nu & \pi \end{matrix}\), pour \Hl{lequels} cela n'est}{\(\begin{matrix} \lambda & \mu \\ \nu & \pi \end{matrix}\), pour \Hl{lesquelles} cela n'est}{refers to ``valeurs''}
\Mis{199}{fr-f-S4-180}{180}{cas de \Hl{l'equation} de Riccati) sont}{cas de \Hl{l'équation} de Riccati) sont}{}
\Mis{200}{fr-f-S4-181}{181}{le \Hl{résultat} de \(ax^2 + bxy + cy^2\),}{le \Hl{résultant} de \(ax^2 + bxy + cy^2\),}{the expression is the resultant of the two forms, and is then named contra-résultant}
\Mis{201}{fr-f-S4-184}{184}{\(\Phi_2^2 - \Hl{\Phi_4^4} = 0\)}{\(\Phi_2^2 - \Hl{\Phi_4} = 0\)}{\(FN = \Phi_2 + \surd(\Phi_4)\) on p.~\Go{en-f-S4-183}{183}}
\Mis{202}{fr-f-S4-185}{185}{de la forme \Hl{\(-N(\quad)\delta s\)}, ou, ce qui}{de la forme \Hl{\(-N(\quad)1\)}, ou, ce qui}{\emph{Uncertain.} The couple equals \(\surd(-N)(\quad)\surd(-N)\), so its second member is the unit matrix; which sign stood for it (1, \(\upsilon\)) is not certain}
\Mis{203}{fr-f-S4-186}{186}{\(N^4 - AN^3 + BN^2 \Hl{+} CN - D = 0\)}{\(N^4 - AN^3 + BN^2 \Hl{-} CN - D = 0\)}{the term in \(N\) is negative in the identity above and in the fraction below}
\Mis{204}{fr-f-S4-187}{187}{\((q)p + (\Hl{2p^2} - p_2)q - 2\)}{\((q)p + (\Hl{2(p)^2} - p_2)q - 2\)}{\(p^2q = 2(p)pq - p_2q\)}
\Mis{205}{fr-f-S4-189}{189}{\(\Hl{b = Vp, \quad c = Vq}\)}{\(\Hl{b = Sp, \quad c = Sq}\)}{\(b\), \(c\) are scalars, half the traces; so in \(e=SpSq-\ldots\)}
\Mis{206}{fr-f-S4-190}{190}{\((p \Hl{+ b - u})(q - c - v)\)}{\((p \Hl{- b + u})(q - c - v)\)}{so in the note below and on p.~\Go{en-f-S4-188}{188}}
\Mis{207}{fr-f-S4-191}{191}{\(f = \Hl{Tr^2e} = SqSr - S(Vq\)}{\(f = \Hl{Tr^2, \quad e} = SqSr - S(Vq\)}{two equations run together}
\Mis{208}{fr-f-S4-191}{191}{ni \(q\) ni \Hl{\(v\)} ne peut devenir zéro;}{ni \(q\) ni \Hl{\(r\)} ne peut devenir zéro;}{the equation is \(x^2 + 2qx + r = 0\); \(r = 0\) gives \(I = 0\)}
\Mis{209}{fr-f-S4-191}{191}{entre \Hl{\(pq\), \(p\), \(q\)}, \(1\), mais}{entre \Hl{\(qr\), \(q\), \(r\)}, \(1\), mais}{so in the paragraph before}
\Mis{210}{fr-f-S4-192}{192}{\(- [2b^3 - b(c + 2d) + e]^2\)}{\(- [2b^3 - b(c + 2d) + e]^2\Hl{= 0}\)}{the equation in \(u^2\), named as such on p.~\Go{en-f-S4-193}{193}}
\Mis{211}{fr-f-S4-192}{192}{\(\mu + \Hl{\epsilon\nu}\)}{\(\mu + \Hl{2\epsilon\nu}\)}{so in the line before, and the ternary form below requires it}
\Mis{212}{fr-f-S4-192}{192}{\(\delta_b + 2b\delta_c + \Hl{2c}\delta_d + (c + 2\)}{\(\delta_b + 2b\delta_c + \Hl{2b}\delta_d + (c + 2\)}{\(d\) becomes \(d + 2\epsilon b\)}
\Mis{213}{fr-f-S4-193}{193}{\(\gamma + c^2 - \Hl{(2\alpha + c^2)} = 0\)}{\(\gamma + c^2 - \Hl{(2\alpha + c)^2} = 0\)}{condition for equal roots of the quadratic in \(v\); so used on p.~\Go{en-f-S4-194}{194}}
\Mis{214}{fr-f-S4-194}{194}{Hessien de la forme \Hl{quadratique}.}{Hessien de la forme \Hl{biquadratique}.}{the coefficients belong to the form \((a, b, m, e, f)\)}
\Mis{215}{fr-f-S4-194}{194}{ou la \Hl{quadratique} a deux racines}{ou la \Hl{biquadratique} a deux racines}{the four cases are those of the biquadratic; the given quadratic follows after "alors"}
\Mis{216}{fr-f-S4-195}{195}{\(x^2 + \Hl{q}x + r\)}{\(x^2 + \Hl{2q}x + r\)}{The equation treated here is \(x^2 + 2qx + r = 0\) (pp.~\Go{en-f-S4-190}{190}, \Go{en-f-S4-191}{191}); the fixed conic \(y^2 - 4xz\) belongs to this form.}
\Mis{217}{fr-f-S4-198}{198}{\(1 + 2 . 2)x^4 (3 . 0 + 2 . 1\)}{\(1 + 2 . 2)x^4\Hl{+} (3 . 0 + 2 . 1\)}{}
\Mis{218}{fr-f-S4-198}{198}{\(0 + 1 . 1)x^2 (1 . 0)x\)}{\(0 + 1 . 1)x^2\Hl{+} (1 . 0)x\)}{}
\Mis{219}{fr-f-S4-198}{198}{\(2[\Hl{Sq_iq_j} - S(Vq_iVq_j)\)}{\(2[\Hl{Sq_iSq_j} - S(Vq_iVq_j)\)}{so on p.~\Go{en-f-S4-191}{191}}
\Mis{220}{fr-f-S4-200}{200}{\(\omega\), \Hl{c'est-a-dire} le déterminant}{\(\omega\), \Hl{c'est-à-dire} le déterminant}{}
\Mis{221}{fr-f-S4-202}{202}{que pour la \Hl{premiére} fois a paru}{que pour la \Hl{première} fois a paru}{}
\MisW{222}{fr-f-S4-202}{202}{donnée plus tard \Hl{per} feu M. Clifford}{donnée plus tard \Hl{par} feu M. Clifford}{}
\Mis{223}{fr-f-S4-202}{202}{dans \(Nx\), \Hl{où} l'on peut supposer}{dans \(Nx\), \Hl{ou} l'on peut supposer}{A second example is given, not a further condition: either the fourth element of \(x\) is zero, or the first and fourth are equal with contrary signs.}
\Mis{224}{fr-f-S4-203}{203}{le texte): il \Hl{fait} lui ajouter la}{le texte): il \Hl{faut} lui ajouter la}{}
\Mis{225}{fr-f-S4-203}{203}{contrariant \Hl{connue} du quatrième}{contrariant \Hl{connu} du quatrième}{}
\Mis{226}{fr-f-S4-203}{203}{cas supposé \Hl{144} termes, puisque}{cas supposé \Hl{6144} termes, puisque}{\(24 . 4^4 = 6144\), since each of the 24 products has four factors of 4 terms}
\Mis{227}{fr-f-S4-203}{203}{\Hl{contravariants}}{\Hl{contrariants}}{the word defined on p.~\Go{en-f-S4-199}{199} and used in the note on this page}
\Mis{228}{fr-f-S4-205}{205}{telles qu'elles \Hl{ne} sont manifestées}{telles qu'elles \Hl{se} sont manifestées}{}
\Mis{229}{fr-f-S4-205}{205}{24 de \Hl{l'autré} côté, on obtiendra}{24 de \Hl{l'autre} côté, on obtiendra}{}
\Mis{230}{fr-f-S4-207}{207}{\(\Hl{q^{-1}}\)}{\(\Hl{q}\)}{the inverse of \(q\) is a function of \(q\) divided by the determinant of \(q\)}
\Mis{231}{fr-f-S4-207}{207}{de \Hl{\(D'\) et de \(\Delta\)} (les déterminants}{de \Hl{\(D\) et de \(\Delta'\)} (les déterminants}{the determinants of \(p\) and \(q'\); \(D'\) and \(\Delta\) belong to \(p'\) and \(q\)}
\Mis{232}{en-f-S4-216}{216}{matrix may\Hl{ not} have any vacuity}{matrix may have any vacuity}{it explains that the vacuity may exceed the nullity; with "not" the statement is false}
\Mis{233}{en-f-S4-216}{216}{\((m - \lambda_2)^{\alpha_2}(m - \lambda_\omega)^{\alpha\omega}\)}{\((m - \lambda_2)^{\alpha_2}\Hl{\ldots}(m - \lambda_\omega)^{\alpha\omega}\)}{the factors for \(\lambda_3\) and so on are left out without dots}
\Mis{234}{en-f-S4-216}{216}{\(- \lambda_2)^{\alpha_2}(m - \lambda_\omega)^{\Hl{\alpha\omega}} = 0\)}{\(- \lambda_2)^{\alpha_2}(m - \lambda_\omega)^{\Hl{\alpha_\omega}} = 0\)}{so in the next lines}
\Mis{235}{en-f-S4-217}{217}{the content of \Hl{\(u\)}, just as \(b\),}{the content of \Hl{\(n\)}, just as \(b\),}{}
\Mis{236}{en-f-S4-218}{218}{\((e - 2bc)\) and \Hl{\(f\)}; and therefore}{\((e - 2bc)\) and \Hl{\(df\)}; and therefore}{the equation for \(mn\) contains only \(e - 2bc\) and \(df\)}
\MisW{237}{en-f-S4-218}{218}{(\emph{mutatis mutandis}) for all \Hl{values} \(q\), it follows}{(\emph{mutatis mutandis}) for all \Hl{values of} \(q\), it follows}{}
\Mis{238}{en-f-S4-219}{219}{\(\Hl{D} + Bt_4 + C\tau_4 + D(t_2\tau_3\)}{\(\Hl{A} + Bt_4 + C\tau_4 + D(t_2\tau_3\)}{the fourth row of the determinant below begins with 1}
\MisW{239}{en-f-S4-225}{225}{\Hl{\textsc{The}} general equation of the degree}{\Hl{\textsc{The}number of roots of the} general equation of the degree}{\emph{Uncertain.} The number of roots is meant ("these roots"); the wording of the missing words is a guess}
\Mis{240}{en-f-S4-226}{226}{\((2\lambda u \Hl{-} 2b\lambda - \beta)^2 - 4\lambda(2\)}{\((2\lambda u \Hl{+} 2b\lambda - \beta)^2 - 4\lambda(2\)}{\(uv = 2\lambda u + 2b\lambda - \beta\); the next equation agrees}
\Mis{241}{en-f-S4-226}{226}{\(- 4\lambda(2\lambda u \Hl{-} 2b\lambda - \beta)u\)}{\(- 4\lambda(2\lambda u \Hl{+} 2b\lambda - \beta)u\)}{\(uv = 2\lambda u + 2b\lambda - \beta\)}
\Mis{242}{en-f-S4-226}{226}{\(= (p - u - b)^{-1}(q - v \Hl{+} c)\)}{\(= (p - u - b)^{-1}(q - v \Hl{-} c)\)}{\(q - D\) with \(D = c + v\); so in the next line}
\Mis{243}{en-f-S4-226}{226}{them, \(B\) and \Hl{\(C\)} are independent of}{them, \(B\) and \Hl{\(D\)} are independent of}{\(B\) and \(D\) are the scalars to be determined}
\Mis{244}{en-f-S4-227}{227}{\(B^2 - D)^2 \Hl{- 2(4B^2 - D) + d}\)}{\(B^2 - D)^2 \Hl{- 2b(4B^2 - D) - d}\)}{\(b\) is lost and the sign of \(d\) is wrong: the denominator is minus the determinant of \(p + 4B^2 - D\)}
\Mis{245}{en-f-S4-228}{228}{\(r + rq - 2b\Hl{q} - 2b_1q + 2\epsilon\)}{\(r + rq - 2b\Hl{r} - 2b_1q + 2\epsilon\)}{as in the two like equations for \(pq + qp\) and \(pr + rp\)}
\Mis{246}{en-f-S4-228}{228}{\(r^2 - 2b_1\Hl{q} + d_1 = 0\)}{\(r^2 - 2b_1\Hl{r} + d_1 = 0\)}{the equation of \(r\) alone, like \(q^2 - 2bq + d = 0\)}
\Mis{247}{en-f-S4-229}{229}{\(\displaystyle \Hl{px} = \frac{:r + 3Dp - BD}{3q - 3Bp + B^2 - D}\)}{\(\displaystyle \Hl{x} = \frac{:r + 3Dp - BD}{3q - 3Bp + B^2 - D}\)}{\(x^3\) and \(x^2\) being reduced, the equation gives \(x\) itself}
\Mis{248}{en-f-S4-229}{229}{\(\cdot D^3 + \cdot \Hl{B^3D} + \cdot B^4D = 0\)}{\(\cdot D^3 + \cdot \Hl{B^2D^2} + \cdot B^4D = 0\)}{\(D(B^2 - D)^2\) gives \(D^3\), \(B^2D^2\), \(B^4D\); so on p.~\Go{en-f-S4-227}{227}}
\Mis{249}{en-f-S4-229}{229}{\(\cdot D^2 + \cdot \Hl{B^3} + \cdot B^4 \text{ and } \cdot D^2\)}{\(\cdot D^2 + \cdot \Hl{B^2D} + \cdot B^4 \text{ and } \cdot D^2\)}{the first equation divided by \(D\)}
\Mis{250}{en-f-S4-229}{229}{\(\theta = \Hl{\omega}\)}{\(\theta = \Hl{0}\)}{\(x^{\omega} + q_0 = 0\) has \(\omega^2\) roots, and the formula at the end gives \(\omega^2\) for \(\theta = 0\)}
\Mis{251}{en-f-S4-229}{229}{\(\Hl{\omega^3 + \omega^2 - \omega}\)}{\(\Hl{2\omega^2 - \omega}\)}{the Jerrardian form, p.~\Go{en-f-S4-228}{228}; the formula at the end gives the same}
\MisW{252}{en-f-S4-232}{232}{This \Hl{equation} admits of an extremely}{This \Hl{question} admits of an extremely}{``The very interesting question'' just before; it is the question that has an answer}
\MisW{253}{en-f-S4-234}{234}{associated ternary \Hl{quartic} vanishes and}{associated ternary \Hl{quadratic} vanishes and}{the ternary quadratic of pp.~\Go{en-f-S4-231}{231} and \Go{en-f-S4-232}{232}, whose invariant is \(I\)}
\MisW{254}{en-f-S4-236}{236}{without producing \Hl{any} effect upon}{without producing \Hl{any other} effect upon}{``than'' needs it}
\Mis{255}{en-f-S4-237}{237}{\(V^{-1}0 = F(\Hl{s_1, s_2}, \ldots s_i)\)}{\(V^{-1}0 = F(\Hl{s_2, s_3}, \ldots s_i)\)}{``commencing with the second power''; \(Vs_1\) is not zero}
\Mis{256}{en-f-S4-237}{237}{\(\Hl{V_0^{-1}}\)}{\(\Hl{V^{-1}0}\)}{so above on the page}
\Mis{257}{en-f-S4-239}{239}{the negative of \Hl{\(AB\)} taken on the}{the negative of \Hl{\(BA\)} taken on the}{a segment is not its own negative; \(BA\) runs the other way}
\Mis{258}{en-f-S4-240}{240}{number. Required the value of \Hl{\(Am\)}.}{number. Required the value of \Hl{\(Km\)}.}{\(x\) is \(Km\), p.~\Go{en-f-S4-239}{239}; so in the four places below}
\Mis{259}{en-f-S4-240}{240}{correspond to \Hl{\(Am\)} on the under}{correspond to \Hl{\(Km\)} on the under}{\(x\) is \(Km\), p.~\Go{en-f-S4-239}{239}}
\Mis{260}{en-f-S4-240}{240}{\(\Hl{A}m'\)}{\(\Hl{K}m'\)}{the root \(-Km'\) of the equation in \(x\)}
\Mis{261}{en-f-S4-240}{240}{correspond to \Hl{\(Am\)} on the upper}{correspond to \Hl{\(Km\)} on the upper}{\(x\) is \(Km\), p.~\Go{en-f-S4-239}{239}}
\Mis{262}{en-f-S4-240}{240}{\(\Hl{A}m'\)}{\(\Hl{K}m'\)}{as in the case of positive \(c\)}
\Mis{263}{fr-f-S4-244}{244}{\(x + \Hl{2}y\)}{\(x + \Hl{\epsilon}y\)}{the substitution \(x + \epsilon y\) named above}
\Mis{264}{fr-f-S4-244}{244}{\(\displaystyle \Hl{R + u''\frac{d}{db}R + u'''\frac{d}{dc}R}\)}{\(\displaystyle \Hl{D + u''\frac{d}{db}D + u'''\frac{d}{dc}D}\)}{the difference of \(D\) and \(D'\); \(D\) in the next formula}
\Mis{265}{fr-f-S4-246}{246}{\(\displaystyle \frac{d^4y}{dx^4} - 5\left(\Hl{\frac{d^2y}{dx^2}}\right)^2 = 0\)}{\(\displaystyle \frac{d^4y}{dx^4} - 5\left(\Hl{\frac{d^3y}{dx^3}}\right)^2 = 0\)}{\(b\) is the third derivative}
\Mis{266}{fr-f-S4-247}{247}{\(b\delta_c + \Hl{15ac + 10b^2}\delta_d)R\)}{\(b\delta_c + \Hl{(15ac + 10b^2)}\delta_d)R\)}{as in \(V\) on p.~\Go{en-f-S4-244}{244}; the next line has \(15\lambda a^3c\)}
\Mis{267}{fr-f-S4-247}{247}{\(\Hl{RV} = 0\)}{\(\Hl{VR} = 0\)}{\(V\) operates on \(R\)}
\Mis{268}{fr-f-S4-248}{248}{\emph{cubique} ayant \Hl{5} points consécutifs}{\emph{cubique} ayant \Hl{6} points consécutifs}{the equation is of the fifth order; ``six-point contact'' on p.~\Go{en-f-S4-375}{375}}
\MisW{269}{fr-f-S4-248}{248}{passera par \Hl{cinq} points consécutifs,}{passera par \Hl{quatre} points consécutifs,}{the equation is of the third order; ``4-point contact'' on p.~\Go{en-f-S4-373}{373}}
\MisW{270}{fr-f-S4-249}{249}{d'un \Hl{réciprocant} est lui-même}{d'un \Hl{réciprocant orthogonal} est lui-même}{only then is the converse the theorem that follows; \(2tb - 3a^2\) gives \(2b\), no reciprocant}
\Mis{271}{fr-f-S4-249}{249}{\(\Hl{2tb - 3a^2} = 0\)}{\(\Hl{(1 + t^2)b - 3ta^2} = 0\)}{the orthogonal reciprocant is meant; this is the differential equation of the circle}
\Mis{272}{fr-f-S4-251}{251}{\(x, j - 1) - (\Hl{j}; x + 1, j - 1\)}{\(x, j - 1) - (\Hl{j - 1}; x + 1, j - 1\)}{the weight is \(j - 1\) in the second number, as in the formula above}
\Mis{273}{fr-f-S4-251}{251}{\((5: x) - (4: x + 1) > \Hl{1}\)}{\((5: x) - (4: x + 1) > \Hl{0}\)}{the difference is to be positive; for \(x = 4\) it is \(6 - 5 = 1\)}
\MisW{274}{en-f-S4-252}{252}{\((y, x) - (z, x) = \left(\frac{dz}{dx}\right)^2(y, z)\), \Hl{where }one}{\((y, x) - (z, x) = \left(\frac{dz}{dx}\right)^2(y, z)\), one}{\emph{Uncertain.} The sentence is garbled; without ``where'' it reads ``one of which [consequences] is''. What he wrote is not certain.}
\MisW{275}{en-f-S4-252}{252}{an \Hl{infinitesimal}, becoming of}{an \Hl{infinitesimal increment}, becoming of}{\emph{Uncertain.} A noun is lost; it may have been ``increment'' or ``variation''.}
\Mis{276}{en-f-S4-253}{253}{\(\displaystyle \Hl{\frac{y'y''' - y''^2}{y'^2}}\)}{\(\displaystyle \Hl{\frac{y'y''' - \frac{3}{2}y''^2}{y'^3}}\)}{the operator below applied twice to \(\log y'\); so \(2ac - 3b^2\) on p.~\Go{en-f-S4-254}{254}}
\Mis{277}{en-f-S4-253}{253}{\(\displaystyle \left(\frac{1}{y'^{\frac{1}{2}}}\frac{d}{dx}\right)\log y'\)}{\(\displaystyle \left(\frac{1}{y'^{\frac{1}{2}}}\frac{d}{dx}\right)^i\log y'\)}{so on pp.~\Go{en-f-S4-257}{257} and \Go{en-f-S4-258}{258}}
\Mis{278}{en-f-S4-254}{254}{\(e - \Hl{15acd - 10ad^2} + 35b^2\)}{\(e - \Hl{15abd - 10ac^2} + 35b^2\)}{the weight is 4; from the operator applied to \(ad - 5bc\)}
\Mis{279}{en-f-S4-254}{254}{\(\Hl{21abc - 35acd + 60ab^2d}\)}{\(\Hl{21abe - 35acd + 60b^2d}\)}{weight 5 and degree 3; from the operator applied to the form before}
\Mis{280}{en-f-S4-254}{254}{\(a(\Hl{b\delta c + c\delta d + d\delta e} + \ldots)\)}{\(a(\Hl{b\delta a + c\delta b + d\delta c} + \ldots)\)}{so on pp.~\Go{en-f-S4-255}{255} and \Go{en-f-S4-256}{256}; only so do the forms arise}
\Mis{281}{en-f-S4-255}{255}{\(\Hl{bd} - 5c^2\)}{\(\Hl{3bd} - 5c^2\)}{so on p.~\Go{en-f-S4-256}{256}, where it is derived}
\Mis{282}{en-f-S4-255}{255}{\(a(b\delta a + c\delta b) - 3b\)}{\(a(b\delta a + c\delta b\Hl{+ d\delta c}) - 3b\)}{\(2ac - 3b^2\) contains \(c\); without this term \(2a^2d\) does not arise}
\Mis{283}{en-f-S4-256}{256}{\(\Hl{2ad - 10bc} + 9b^3\)}{\(\Hl{2a^2d - 10abc} + 9b^3\)}{the degree is 3; \(-9b^3\) being added, he divides by \(2a\)}
\Mis{284}{en-f-S4-256}{256}{\(\displaystyle \Hl{-\frac{45}{4}b^4,\quad 5}(ac - \frac{3}{2}b^2\)}{\(\displaystyle \Hl{\frac{45}{4}b^4,\quad -5}(ac - \frac{3}{2}b^2\)}{only with these signs is the sum \(a^2(3bd - 5c^2)\)}
\MisW{285}{en-f-S4-256}{256}{of an even \Hl{order}, hence we may add}{of an even \Hl{character}, hence we may add}{character is what decides whether forms may be added, p.~\Go{en-f-S4-255}{255}}
\Mis{286}{en-f-S4-256}{256}{\(\Hl{bd} - 5c^2\)}{\(\Hl{3bd} - 5c^2\)}{\(3bd - 5c^2\) just before}
\Mis{287}{en-f-S4-256}{256}{\(\displaystyle a^2(\Omega\ast)^2 - (2\lambda + \frac{1}{2})a\)}{\(\displaystyle a^2(\Omega\ast)^2\Hl{R} - (2\lambda + \frac{1}{2})a\)}{the operator acts on \(R\) as in the other terms}
\Mis{288}{en-f-S4-256}{256}{\(\displaystyle - (2\lambda + \frac{1}{2})b - \lambda c\}R\)}{\(\displaystyle - (2\lambda + \frac{1}{2})b\Hl{\Omega} - \lambda c\}R\)}{the expression above divided by \(a\)}
\Mis{289}{en-f-S4-256}{256}{\(3i - 2\); \(i\), \Hl{\(i - 2\)}, \(3i - 1\)) divided}{\(3i - 2\); \(i\), \Hl{\(2i\)}, \(3i - 1\)) divided}{\(b\) has 1, 2, 2 and \(ad - 5bc\) has 2, 4, 5}
\MisW{290}{en-f-S4-257}{257}{be a \Hl{rational integer} of the protomorphs}{be a \Hl{rational integral function} of the protomorphs}{so at the top of the page and in the footnote}
\MisW{291}{en-f-S4-257}{257}{any \Hl{homogeneous} reciprocant consists}{any \Hl{non-homogeneous} reciprocant consists}{\emph{Uncertain.} A homogeneous form has no portions of unlike degree; ``heterogeneous'' is possible too.}
\Mis{292}{en-f-S4-258}{258}{of \Hl{homogeneous} reciprocants.}{of \Hl{non-homogeneous} reciprocants.}{\emph{Uncertain.} On p.~\Go{en-f-S4-251}{251} he limits the like statement to homogeneous reciprocants; so the opposite word seems meant here.}
\MisW{293}{en-f-S4-258}{258}{reciprocants \Hl{would in extent} contain}{reciprocants \Hl{limited in extent would} contain}{\emph{Uncertain.} ``limited'' is lost, as ``limited in degree'' just after shows; the exact wording is not certain.}
\Mis{294}{en-f-S4-259}{259}{\(\Hl{(1, 2, 3 \ldots n)^2} V_n = p_1p_2\)}{\(\Hl{(1.2.3 \ldots n)} V_n = p_1p_2\)}{a product, without the square; p.~\Go{en-f-S4-260}{260} has \((1.2 \ldots n)^2\) with \(V_n^2\)}
\Mis{295}{en-f-S4-262}{262}{\(\Sigma ab\Hl{yz}\)}{\(\Sigma ab\Hl{xy}\)}{\(\Sigma abxy\) at the foot of the page}
\Mis{296}{en-f-S4-264}{264}{\(F(A, B, C, D) = \Hl{\infty}\)}{\(F(A, B, C, D) = \Hl{0}\)}{\(F = 0\) at the end of the sentence}
\Mis{297}{en-f-S4-264}{264}{\(\displaystyle \Sigma(ab)(A - C)(B - C) = \frac{1}{4}\)}{\(\displaystyle \Sigma(ab)^2(A - C)(B - C) = \frac{1}{4}\)}{the square of the side, as in the next two formulas}
\Mis{298}{en-f-S4-264}{264}{\(\displaystyle (B - C) = \Hl{\frac{1}{4}}(abc)^2\)}{\((B - C) = \Hl{4}(abc)^2\)}{\emph{Uncertain.} If \((abc)\) is the area of the triangle, the factor is 4 (p.~\Go{en-f-S4-263}{263}: \(-\frac{1}{4}D_2 = 4V_2^2\)); he does not say what \((abc)\) is.}
\Mis{299}{en-f-S4-264}{264}{centres of two \Hl{points} of rays, all}{centres of two \Hl{pencils} of rays, all}{the two points are the centres of these}
\Mis{300}{en-f-S4-264}{264}{\(\Sigma ab\Hl{(A - B)(A - C)}\)}{\(\Sigma ab\Hl{(A - C)(B - C)}\)}{so four times on the page; or \(\Sigma bc(A - B)(A - C)\), p.~\Go{en-f-S4-265}{265}}
\Mis{301}{en-f-S4-265}{265}{the \Hl{case} \(x^2 + y^2 + z^2 + t^2 = 0\), any}{the \Hl{cone} \(x^2 + y^2 + z^2 + t^2 = 0\), any}{``the centre of the cone'' and ``all the cones so obtained'' below}
\Mis{302}{en-f-S4-267}{267}{\(\displaystyle = -\Hl{\frac{1}{2}}n^2 \frac{D_{n-1}}{V_{n-1}^2}\)}{\(\displaystyle = -\Hl{2}n^2 \frac{D_{n-1}}{V_{n-1}^2}\)}{by \(D_n = (-)^{n+1} 2^n (1.2 \ldots n)^2 V_n^2\) on p.~\Go{en-f-S4-263}{263}}
\Mis{303}{en-f-S4-267}{267}{\(D_n = -(\Hl{2})^n (1.2 \ldots n)^2 V_n^2\)}{\(D_n = -(\Hl{-2})^n (1.2 \ldots n)^2 V_n^2\)}{the sign is \((-)^{n+1}\), as on p.~\Go{en-f-S4-263}{263}}
\Mis{304}{en-f-S4-268}{268}{\(a_1a_i.a_2a_1 \ldots \Hl{a_1}a_{i-1}\)}{\(a_1a_i.a_2a_1 \ldots \Hl{a_i}a_{i-1}\)}{the factor \(a_{i-1}a_i\) read the other way; \(a_1a_{i-1}\) does not occur in the product}
\Mis{305}{en-f-S4-269}{269}{\(\Hl{2\Sigma}(-)^{n+\nu}2^{\nu'+1}C_1C_2\)}{\(\Hl{\Sigma\Sigma}(-)^{n+\nu}2^{\nu'+1}C_1C_2\)}{with the 2 the terms come out twice too great; the table and the examples have 2 for \(\nu=0\), and the other two families have \(\Sigma\Sigma\)}
\Mis{306}{en-f-S4-269}{269}{\(\Hl{(bc)}\)}{\(\Hl{-2[bc]}\)}{\emph{Uncertain.} \(bc\) is a chain. By the general term the coefficient is \(-2\); the example for three points below has 2, the sign of the whole being indifferent.}
\Mis{307}{en-f-S4-269}{269}{\(c)[def] : \Hl{-2[bcdef]}\)}{\(c)[def] : \Hl{2[bcdef]}\)}{by the general term with \(n=6\), \(\nu=0\), and by expansion of the determinant}
\Mis{308}{en-f-S4-269}{269}{\(\Hl{[abc][def] : [ab][cdef]}\)}{\(\Hl{2[abc][def] : 2[ab][cdef]}\)}{by the general term with \(n=6\), \(\nu=0\), and by expansion of the determinant}
\Mis{309}{en-f-S4-269}{269}{\((cdefg) \Hl{-} (cd)(efg)\)}{\((cdefg) \Hl{: -} (cd)(efg)\)}{the colon between two types is missing}
\Mis{310}{en-f-S4-269}{269}{\((de)[fg] 2(bc)[de\)}{\((de)[fg]\Hl{:} 2(bc)[de\)}{the colon between two types is missing}
\Mis{311}{en-f-S4-269}{269}{\(defg] : -2\Hl{[abcdefg]}\)}{\(defg] : -2\Hl{[ab][cdefg]}\)}{two chains in the third family; the type with chains of 2 and 5 letters is missing otherwise}
\Mis{312}{en-f-S4-269}{269}{\(-\Sigma \Hl{cd}(A - B)^2 + 2\Sigma bc.c\)}{\(-\Sigma \Hl{(cd)^2}(A - B)^2 + 2\Sigma bc.c\)}{the cycle \((cd)\) means \((cd)^2\); so by expansion of the determinant}
\Mis{313}{en-f-S4-269}{269}{\(c)^2(de)(A - D)(\Hl{B} - E)\)}{\(c)^2(de)(A - D)(\Hl{A} - E)\)}{the chain is \(de\) and the free letter \(a\); so by expansion of the determinant. The \(\Sigma\) is left out here and in the last formula of the page.}
\Mis{314}{en-f-S4-269}{269}{\(b.cd.de\Hl{.ec}\{(A - C)\)}{\(b.cd.de\{(A - C)\)}{the type is \([ab][cde]\), a chain and not a cycle; so by expansion of the determinant}
\Mis{315}{en-f-S4-269}{269}{\(fg\Hl{(A - B)(A - E)} + 4\Sigma b\)}{\(fg\Hl{(A - F)(A - G)} + 4\Sigma b\)}{the chain is \(fg\); so by expansion of the determinant}
\Mis{316}{en-f-S4-270}{270}{of resolving \Hl{\(n\)} into parts none}{of resolving \Hl{\(n - 2\)} into parts none}{two letters are left out; the coefficient of \(x^{n-2}\) says the same}
\Mis{317}{en-f-S4-270}{270}{\(1 - x.\Hl{1 - x^2}.1 - x^3 \ldots\)}{\(1 - x.\Hl{(1 - x^2)^2}.1 - x^3 \ldots\)}{the numerator is 1, and the result beside it has \((1-x^2)^2\)}
\Mis{318}{en-f-S4-273}{273}{\(= \Hl{d^2} - 2bB + B^2\)}{\(= \Hl{d} - 2bB + B^2\)}{\(d = Tp^2\); so on p.~\Go{en-f-S4-274}{274}}
\Mis{319}{en-f-S4-273}{273}{\(= \Hl{f^2} - 2cD + D^2\)}{\(= \Hl{f} - 2cD + D^2\)}{\(f = Tq^2\); so on p.~\Go{en-f-S4-274}{274}}
\Mis{320}{en-f-S4-274}{274}{\(\lambda^2 + 2b\lambda\Hl{\nu + 2c\mu}\nu + d\mu^2\)}{\(\lambda^2 + 2b\lambda\Hl{\mu + 2c\lambda}\nu + d\mu^2\)}{so on p.~\Go{en-f-S4-188}{188}; the discriminant given just before requires it}
\Mis{321}{en-f-S4-274}{274}{\(\lambda^2 + 2b\lambda\Hl{\nu + 2c\mu}\nu + d\mu^2\)}{\(\lambda^2 + 2b\lambda\Hl{\mu + 2c\lambda}\nu + d\mu^2\)}{the same formula in the footnote; so on p.~\Go{en-f-S4-188}{188}}
\Mis{322}{en-f-S4-276}{276}{\(\lambda = \Hl{Sx^2} + Ip^2 - (Sp)^2\)}{\(\lambda = \Hl{(Sx - Sp)^2} + Ip^2 - (Sp)^2\)}{\emph{Uncertain.} \(\lambda=u^2+\alpha\) with \(u=Sx-Sp\), \(\alpha=Tp^2-(Sp)^2\); perhaps \(S(x-p)^2\) was meant, in the sense of \(\{S(x-p)\}^2\)}
\Mis{323}{en-f-S4-276}{276}{\(\lambda = Sx^2 + \Hl{I}p^2 - (Sp)^2\)}{\(\lambda = Sx^2 + \Hl{T}p^2 - (Sp)^2\)}{\(d = Tp^2\) on p.~\Go{en-f-S4-273}{273}}
\Mis{324}{en-f-S4-276}{276}{\(d = \Hl{I}p^2\)}{\(d = \Hl{T}p^2\)}{so on p.~\Go{en-f-S4-273}{273}}
\Mis{325}{en-f-S4-277}{277}{\(\displaystyle (2\delta_c - \delta_d)I^{\frac{1}{2}}\Hl{p}\)}{\(\displaystyle (2\delta_c - \delta_d)I^{\frac{1}{2}}\)}{\(\epsilon\) is the excess of the mean of the roots, \(\frac{1}{6}\Sigma x-p\), and by the last line of the formula for \(\Sigma x\) as printed this is \((2\delta_c-\delta_d)I^{\frac{1}{2}}\), without \(p\). (With the factor 3 there corrected to 1, \(\epsilon\) is a third of this.)}
\Mis{326}{en-f-S4-277}{277}{\(x^{i+1} = 2p\Sigma x^i - \Hl{9}\Sigma x^{i-1}\)}{\(x^{i+1} = 2p\Sigma x^i - \Hl{q}\Sigma x^{i-1}\)}{from \(x^2 = 2px - q\)}
\Mis{327}{en-f-S4-278}{278}{tuarum unam vicit utraque \Hl{manú.”}}{tuarum unam vicit utraque \Hl{manû.”}}{ablative, as lævâ and dextrâ}
\Mis{328}{en-f-S4-284}{284}{\(\displaystyle \frac{\eta'''}{\Hl{\eta}} - \frac{3}{2}(\frac{\eta''}{\eta'}\)}{\(\displaystyle \frac{\eta'''}{\Hl{\eta'}} - \frac{3}{2}(\frac{\eta''}{\eta'}\)}{the Schwarzian derivative}
\Mis{329}{en-f-S4-286}{286}{or minimum \Hl{curvative}, which, as}{or minimum \Hl{curvature}, which, as}{}
\MisW{330}{en-f-S4-295}{295}{\(w\) is never \Hl{less} than the half product}{\(w\) is never \Hl{greater} than the half product}{\(\frac{ij}{2} - w\) is never negative, as is said just after}
\Mis{331}{en-f-S4-301}{301}{\(a^2f \Hl{+} 5abe + 2acd + 8b^2\)}{\(a^2f \Hl{-} 5abe + 2acd + 8b^2\)}{so on p.~\Go{en-f-S4-347}{347}}
\Mis{332}{en-f-S4-301}{301}{\(ce + 792b^2e + 588a\Hl{de^2}\)}{\(ce + 792b^2e + 588a\Hl{d^2}\)}{weight 6 and degree 3; with it \(V\) annihilates the form}
\Mis{333}{en-f-S4-302}{302}{\(- 450a^2bc + 192a^2c^3\)}{\(- 450a^2bc\Hl{d} + 192a^2c^3\)}{so on p.~\Go{en-f-S4-347}{347}}
\Mis{334}{en-f-S4-302}{302}{\(- \Hl{1540}ab^3e\)}{\(- \Hl{15400}ab^3e\)}{only with 15400 does \(V\) annihilate \(U\)}
\Mis{335}{en-f-S4-302}{302}{\(H \Hl{+} \Lambda U + MW\)}{\(H \Hl{=} \Lambda U + MW\)}{\(H\) is a linear function of \(U\) and \(W\), p.~\Go{en-f-S4-292}{292}}
\Mis{336}{en-f-S4-306}{306}{\(y'' - 2\theta'y''\Hl{) - \theta''y'}\)}{\(y'' - 2\theta'y''\Hl{- \theta''y')}\)}{the whole of \([y'']\) is differentiated; the next fraction has it so}
\Mis{337}{en-f-S4-311}{311}{\(a_0^2a_2 + \Hl{28a_1^2})t^2 + 84\)}{\(a_0^2a_2 + \Hl{28a_0a_1^2})t^2 + 84\)}{degree 3 as in the other term; so by the differentiation described below}
\Mis{338}{en-f-S4-313}{313}{\(V = 2\Hl{a^2}\partial_{a_1} + 5a_0a_1\partial_{a_2}\)}{\(V = 2\Hl{a_0^2}\partial_{a_1} + 5a_0a_1\partial_{a_2}\)}{so on p.~\Go{en-f-S4-311}{311}}
\Mis{339}{en-f-S4-318}{318}{\(\displaystyle - \frac{6abt - 9a^3}{\Hl{t^{\frac{9}{2}}}} = \frac{2ct^2 - 10abt + 9a^3}{2t^{\frac{9}{2}}}\)}{\(\displaystyle - \frac{6abt - 9a^3}{\Hl{2t^{\frac{9}{2}}}} = \frac{2ct^2 - 10abt + 9a^3}{2t^{\frac{9}{2}}}\)}{the calculation and the result beside it require the 2}
\Mis{340}{en-f-S4-331}{331}{\(\displaystyle a_n = \Hl{\frac{d^ny}{dx^n}} \div 2.3 \ldots n\)}{\(\displaystyle a_n = \Hl{\frac{d^{n+2}y}{dx^{n+2}}} \div 2.3 \ldots n\)}{\(a_0 = \frac{1}{2}\frac{d^2y}{dx^2}\), p.~\Go{en-f-S4-347}{347}; the divisor goes to \(n+2\)}
\Mis{341}{en-f-S4-331}{331}{\(\displaystyle \frac{1}{\surd t} . \frac{d}{dx}\log t = \frac{\Hl{a_0}}{t^{\frac{3}{2}}}\)}{\(\displaystyle \frac{1}{\surd t} . \frac{d}{dx}\log t = \frac{\Hl{2a_0}}{t^{\frac{3}{2}}}\)}{\(\frac{dt}{dx} = 2a_0\), p.~\Go{en-f-S4-348}{348}; with the unmodified letter it is \(a\), p.~\Go{en-f-S4-318}{318}}
\Mis{342}{en-f-S4-332}{332}{\(\displaystyle \frac{E}{t^{\Hl{0}}}\)}{\(\displaystyle \frac{E}{t^{\Hl{\theta}}}\)}{\emph{Uncertain.} A letter for some power of \(t\) is needed, the denominators being powers of \(t\); which letter is not certain}
\Mis{343}{en-f-S4-345}{345}{\(e+2acd+8b^2d\Hl{+}6bc^2\)}{\(e+2acd+8b^2d\Hl{-}6bc^2\)}{so on p.~\Go{en-f-S4-347}{347}}
\Mis{344}{en-f-S4-347}{347}{\(acd\Hl{+8b^2d-6bc^2})+\ldots\)}{\(acd\Hl{-8b^2d+6bc^2})+\ldots\)}{so on p.~\Go{en-f-S4-346}{346}}
\Mis{345}{en-f-S4-348}{348}{\(\displaystyle 2[a_{\Hl{\theta}}]=(1-\epsilon t)\frac{d}{dx}\)}{\(\displaystyle 2[a_{\Hl{0}}]=(1-\epsilon t)\frac{d}{dx}\)}{}
\Mis{346}{en-f-S4-359}{359}{\((V^m\partial_x^n-\partial_x^nV^m)\)}{\((V^m\partial_x^n-\partial_x^nV^m)\Hl{F}\)}{the operand \(F\) stands in every other term}
\Mis{347}{en-f-S4-366}{366}{\((m-1)(\eta-m+2)O^{m-2}\)}{\((m-1)(\eta-m+2)O^{m-2}\Hl{I}\)}{as in the lines above and below}
\Mis{348}{en-f-S4-368}{368}{now that \Hl{\(I^q\)} means an invariant}{now that \Hl{\(I_q\)} means an invariant}{so in the rest of the page}
\Mis{349}{en-f-S4-376}{376}{may be \Hl{affected} by considering}{may be \Hl{effected} by considering}{the determination of the values is what is effected}
\Mis{350}{en-f-S4-384}{384}{such invariants \Hl{provided} by some}{such invariants \Hl{divided} by some}{the example that follows is a quotient by the fifth power of \(a\)}
\Mis{351}{en-f-S4-397}{397}{\(cd+500\Hl{b^3d}+256a^2c^3\)}{\(cd+500\Hl{ab^3d}+256a^2c^3\)}{the degree is 5 in every other term; so on pp.~\Go{en-f-S4-376}{376} and \Go{en-f-S4-399}{399}}
\Mis{352}{en-f-S4-398}{398}{\(cd+500\Hl{b^3d}+256a^2c^3\)}{\(cd+500\Hl{ab^3d}+256a^2c^3\)}{the degree is 5 in every other term; so on pp.~\Go{en-f-S4-376}{376} and \Go{en-f-S4-399}{399}}
\Mis{353}{en-f-S4-404}{404}{\(\displaystyle \sin\frac{\nu\pi}{2}-\frac{2}{9\sqrt{3}}\sin\frac{\Hl{\nu\pi}}{3}\)}{\(\displaystyle \sin\frac{\nu\pi}{2}-\frac{2}{9\sqrt{3}}\sin\frac{\Hl{2\nu\pi}}{3}\)}{from the formula with \(\rho_1, \rho_2\) above; for \(w=3\) it gives \(N(w:4)=3\), the printed one \(\frac{25}{9}\)}
\Mis{354}{en-f-S4-411}{411}{\(\displaystyle \frac{n(n-1)}{1.2}J\Hl{x}y^{n-2}\)}{\(\displaystyle \frac{n(n-1)}{1.2}J\Hl{x^2}y^{n-2}\)}{each term is of order \(n\) in \(x\), \(y\)}
\Mis{355}{en-f-S4-420}{420}{linear co-reciprocants \Hl{(4)} and (6)}{linear co-reciprocants \Hl{(5)} and (6)}{the resultant of (5) and (6) is \(2a\) times the Quasi-Discriminant, that of (4) and (6) is not; p.~\Go{en-f-S4-413}{413} has (5) and (6)}
\Mis{356}{fr-f-S4-423}{423}{\(q\), \ldots{} \Hl{resultent} les équations}{\(q\), \ldots{} \Hl{résultent} les équations}{}
\Mis{357}{fr-f-S4-423}{423}{déterminer \(p\), \Hl{\(q\),} au moyen des}{déterminer \(p\), \Hl{\(q\), \ldots,} au moyen des}{all the parameters are meant, as in the lines before and after}
\Mis{358}{fr-f-S4-423}{423}{de (1 bis) et de (1 ter) \Hl{resultent}}{de (1 bis) et de (1 ter) \Hl{résultent}}{}
\Mis{359}{fr-f-S4-424}{424}{\(\lambda\) n'étant \Hl{definis} que par (1)}{\(\lambda\) n'étant \Hl{définis} que par (1)}{}
\Mis{360}{fr-f-S4-425}{425}{\(\displaystyle b = \surd a \surd\Hl{\left(\frac{B^2 - AC}{A}\right) + c}\)}{\(\displaystyle b = \surd a \surd\Hl{\left(\frac{B^2 - AC}{A} + c\right)}\)}{from \(c=\frac{b^2}{a}+C-\frac{B^2}{A}\); the invariant named next is the whole quantity under the root}
\Mis{361}{en-f-S4-430}{430}{is homogeneous \Hl{or} isobaric, \(\nu\)}{is homogeneous \Hl{and} isobaric, \(\nu\)}{\(\nu=3i+2w\) needs both the degree and the weight; the text has ``homogeneous and isobaric''}
\Mis{362}{en-f-S4-434}{434}{\(x^2\Theta + 3\Hl{[\nu - 1]^1}x\Theta^2 + \Theta^3\)}{\(x^2\Theta + 3\Hl{[\nu - 2]^1}x\Theta^2 + \Theta^3\)}{the calculation above has \(3(\nu-2)x\Theta^2\), and so has the general formula with \(n=3\)}
\Mis{363}{en-f-S4-435}{435}{\(\displaystyle hx)^{-2}\frac{\Hl{h^2\Theta^2F}}{1.2} + \ldots\}\)}{\(\displaystyle hx)^{-2}\frac{\Hl{h^2\Theta^2}}{1.2} + \ldots\}\)}{\(F\) stands behind the bracket}
\Mis{364}{en-f-S4-436}{436}{\(\Hl{F}\)}{\(\Hl{F_1}\)}{the change \(\epsilon\) follows the change \(h\); only so does \(F\) become \(F_2\) by \(x+(h+\epsilon)y\)}
\Mis{365}{fr-f-S4-446}{446}{il en \Hl{resulte}}{il en \Hl{résulte}}{}
\Mis{366}{fr-f-S4-447}{447}{Autre \Hl{Demonstration} de la Formule}{Autre \Hl{Démonstration} de la Formule}{}
\Mis{367}{fr-f-S4-447}{447}{puissances \Hl{ascendants} de \(H\),}{puissances \Hl{ascendantes} de \(H\),}{}
\Mis{368}{en-f-S4-455}{455}{\(\partial_{a_2} + (6a_0a_2 + 3a_1^2)\partial_{a_3}\)}{\(\partial_{a_2} + (6a_0a_2 + 3a_1^2)\partial_{a_3}\Hl{+ \ldots}\)}{\(P\) does not end here, see p.~\Go{en-f-S4-454}{454}; \(PQ-QP=2i\) needs all its terms}
\Mis{369}{en-f-S4-457}{457}{\(\Hl{VG' - G'V}\)}{\(\Hl{(VG' - G'V)F}\)}{the operand \(F\) stands in every term on the right, and on the left at the beginning of the calculation}
\Mis{370}{en-f-S4-458}{458}{catalogue \Hl{raisonnée},}{catalogue \Hl{raisonné},}{\emph{catalogue} is masculine}
\Mis{371}{en-f-S4-460}{460}{\(T\Omega\phi = w \Hl{=} 1; i, j\)}{\(T\Omega\phi = w \Hl{-} 1; i, j\)}{the weights add up to \(w+w-1\)}
\Mis{372}{en-f-S4-472}{472}{\(+ 2B\partial_C + 3C\partial_D\Hl{,} \ldots) \Phi = 0\)}{\(+ 2B\partial_C + 3C\partial_D\Hl{+} \ldots) \Phi = 0\)}{so on p.~\Go{en-f-S4-471}{471} and in the next displays}
\Mis{373}{en-f-S4-474}{474}{\(\displaystyle \frac{b}{2}) B + (\frac{b}{2})^2 A\} V\Hl{B}\)}{\(\displaystyle \frac{b}{2}) B + (\frac{b}{2})^2 A\} V\Hl{b}\)}{\(VB=0\); the next line uses \(Vb=2a^2\)}
\Mis{374}{en-f-S4-480}{480}{\(\displaystyle + \frac{15}{2} AB + 7MC + \Hl{6MA^2}\)}{\(\displaystyle + \frac{15}{2} AB + 7MC + \Hl{21M^2A}\)}{from the value of \(E\) above: \(15+35-29=21\); \(MA^2\) has not the weight of \(h\)}
\Mis{375}{en-f-S4-506}{506}{\(+ 4AC^3 + 4B^3D \Hl{+} 3B^2C^2)\)}{\(+ 4AC^3 + 4B^3D \Hl{-} 3B^2C^2)\)}{so in the value of \(\Theta\) on p.~\Go{en-f-S4-505}{505}}
\Mis{376}{en-f-S4-507}{507}{\(X_3 \Hl{-} 4M_aX_1 = 0\)}{\(X_3 \Hl{+} 4M_aX_1 = 0\)}{so proved and used on p.~\Go{en-f-S4-508}{508}}
\Mis{377}{fr-f-S4-515}{515}{\(a_0\delta_{\Hl{a}} + 2a_1\delta_{a_2} + \ldots + ja_{j-1}\)}{\(a_0\delta_{\Hl{{a_1}}} + 2a_1\delta_{a_2} + \ldots + ja_{j-1}\)}{the operator above begins with \(\lambda_1a_0\delta_{a_1}\)}
\Mis{378}{fr-f-S4-516}{516}{\(s_{k-1}, s_{k+1}, \ldots, s_j, \Hl{s_0}\)}{\(s_{k-1}, s_{k+1}, \ldots, s_j, \Hl{s_{\theta}}\)}{the sum of the \(\theta\)th powers of the roots is being defined}
\Mis{379}{fr-f-S4-517}{517}{\(\Hl{t} = t_1 + t_2\)}{\(\Hl{T} = t_1 + t_2\)}{it is called \(T\) in all that follows, as \(\Theta=\theta_1+\theta_2\)}
\Mis{380}{fr-f-S4-517}{517}{\((\eta - 1)a_{2\eta-1}\delta_{\Hl{a_{2\eta-2}}}\)}{\((\eta - 1)a_{2\eta-1}\delta_{\Hl{a_{2\eta-1}}}\)}{so in the sum of the two formulas below}
\Mis{381}{fr-f-S4-517}{517}{\(\displaystyle (i\eta - \Hl{j})I = \frac{2\eta i - 2w}{2}I\)}{\(\displaystyle (i\eta - \Hl{w})I = \frac{2\eta i - 2w}{2}I\)}{it equals \((2\eta i-2w)/2\)}
\Mis{382}{fr-f-S4-517}{517}{\(\Hl{T}I = 0\)}{\(\Hl{T^q}I = 0\)}{\(q\) is taken large enough; \(TI=0\) is only reached at the end of the descent}
\Mis{383}{fr-f-S4-517}{517}{\(\Theta \Hl{T}I = 0\)}{\(\Theta \Hl{T^q}I = 0\)}{follows from \(T^qI=0\), and gives \(\mu T^{q-1}I=0\)}
\Mis{384}{fr-f-S4-517}{517}{\(T^{q-\Hl{n}}I = 0\)}{\(T^{q-\Hl{2}}I = 0\)}{the exponent goes down by one at each step}
\MisW{385}{fr-f-S4-518}{518}{\Hl{actuelle quand l'excès est non négatif;}}{\Hl{actuelle. Quand l'excès est non négatif,}}{the forms with negative excess do not exist; the case of non-negative excess begins here}
\Mis{386}{fr-f-S4-519}{519}{\(\delta_{a_2'} + \ldots + a'_{j'-2}\delta_{\Hl{a'_j}}\)}{\(\delta_{a_2'} + \ldots + a'_{j'-2}\delta_{\Hl{a'_{j'}}}\)}{the extent of the second set of letters is \(j'\)}
\Mis{387}{fr-f-S4-519}{519}{\(0, 1, 2, \ldots,\)}{\(0, 1, 2, \ldots,\Hl{j,}\)}{so in the definition on p.~\Go{en-f-S4-515}{515}, and with \(j'\) just after}
\Mis{388}{fr-f-S4-519}{519}{\(\delta_{a_3} + \ldots + a_{\Hl{\eta-2}}\delta_{a_{2\eta}})I\)}{\(\delta_{a_3} + \ldots + a_{\Hl{2\eta-2}}\delta_{a_{2\eta}})I\)}{so on p.~\Go{en-f-S4-516}{516}}
\Mis{389}{fr-f-S4-521}{521}{de dérivées de \Hl{\(J\)} par rapport à}{de dérivées de \Hl{\(y\)} par rapport à}{the letters \(a, b, c, \ldots\) are derivatives of \(y\)}
\Mis{390}{fr-f-S4-522}{522}{\(\displaystyle \frac{d^nY}{dX^n} = \Hl{n'}A_n\)}{\(\displaystyle \frac{d^nY}{dX^n} = \Hl{n!}A_n\)}{the factorial: only so \(n(n-2)\) becomes \(n-2\) in \(A_n\)}
\Mis{391}{fr-f-S4-522}{522}{\(\displaystyle \frac{d^ny}{dx^n} = \Hl{n'}a_n\)}{\(\displaystyle \frac{d^ny}{dx^n} = \Hl{n!}a_n\)}{the factorial, as with \(A_n\)}
\Mis{392}{fr-f-S4-522}{522}{\(\displaystyle \frac{\partial f}{\partial a_1} + \Hl{2a_2}\frac{\partial f}{\partial a_3}\)}{\(\displaystyle \frac{\partial f}{\partial a_1} + \Hl{a_2}\frac{\partial f}{\partial a_3}\)}{the factor is \(n-2\) with \(n=3\); so in the next two formulas}
\Mis{393}{fr-f-S4-523}{523}{\(V\Hl{A} = 0\)}{\(V\Hl{H} = 0\)}{the form \(H\) is annihilated by \(V\) and by \(\Omega\)}
\Mis{394}{fr-f-S4-523}{523}{\(\Hl{R}I = 0\)}{\(\Hl{\Omega}I = 0\)}{the two conditions are \(VI=0\) and \(\Omega I=0\)}
\Mis{395}{fr-f-S4-524}{524}{\(\displaystyle \left(\frac{d}{dx}\right)^{\Hl{n}}y = y_r\)}{\(\displaystyle \left(\frac{d}{dx}\right)^{\Hl{r}}y = y_r\)}{}
\Mis{396}{fr-f-S4-524}{524}{\(\displaystyle \Hl{\frac{(n + 1)(n + 2)}{2}}\)}{\(\displaystyle \Hl{\frac{n(n + 3)}{2}}\)}{only so there are \(\frac{1}{2}(n^2+n)\) equations; so on p.~\Go{en-f-S4-493}{493}}
\Mis{397}{fr-f-S4-525}{525}{\(\displaystyle (\frac{\Hl{y^2}}{1.2}h^2 + \frac{y^3}{1.2.3}\)}{\(\displaystyle (\frac{\Hl{y_2}}{1.2}h^2 + \frac{y^3}{1.2.3}\)}{the second derivative, as on p.~\Go{en-f-S4-524}{524}}
\Mis{398}{fr-f-S4-525}{525}{\(\displaystyle \frac{y^2}{1.2}h^2 + \frac{\Hl{y^3}}{1.2.3}h^3 + \ldots\)}{\(\displaystyle \frac{y^2}{1.2}h^2 + \frac{\Hl{y_3}}{1.2.3}h^3 + \ldots\)}{the third derivative, as on p.~\Go{en-f-S4-524}{524}}
\Mis{399}{en-f-S4-536}{536}{\(\displaystyle \frac{1}{4}\Sigma y^4\)}{\(\displaystyle \Hl{-}\frac{1}{4}\Sigma y^4\)}{by Newton's formulas \(\Sigma y^4=-4B_4\) when \(B_2=B_3=0\)}
\Mis{400}{en-f-S4-537}{537}{a solution \Hl{\(a_2\), \(b_2\)}, \(\ldots\) of \(S_1\)}{a solution \Hl{\(a_1\), \(b_1\)}, \(\ldots\) of \(S_1\)}{it is called \(a_1, b_1, \ldots\) just after; \(a_2, b_2, \ldots\) is a solution of \(S_2\)}
\Mis{401}{en-f-S4-537}{537}{\(q_i + \Hl{(r - 1)}q_{i-1} + q_{i-2}\)}{\(q_i + \Hl{r}q_{i-1} + q_{i-2}\)}{each emanation adds up the numbers before; \(r=1\) must give \(q_i+q_{i-1}+q_{i-2}\)}
\Mis{402}{en-f-S4-542}{542}{\(\displaystyle \Hl{\frac{4}{1}}\)}{\(\displaystyle \Hl{\frac{2}{1}}\)}{the second term 2 divided by the square of the first}
\Mis{403}{en-f-S4-542}{542}{value of \Hl{the square of }each term}{value of each term}{each term itself is divided by the square of the one before it, as in the fractions above}
\Mis{404}{en-f-S4-544}{544}{case then of \Hl{\(n\)} equations of the}{case then of \Hl{\(i\)} equations of the}{the degrees run from 1 to \(i\)}
\Mis{405}{en-f-S4-546}{546}{\(=:[i, 0]=[i-2, 2i+2\)}{\(=:[i, 0]=\Hl{:}[i-2, 2i+2\)}{plane-literant, as in \(v_{i-2}\); so \(:[4, 25]\) on p.~\Go{en-f-S4-547}{547}}
\Mis{406}{en-f-S4-566}{566}{\(\Hl{463}\)}{\(\Hl{462}\)}{so in the series \(h\) above; \(\alpha=\cdot 413\) belongs to 462}
\Mis{407}{en-f-S4-570}{570}{\(\displaystyle q^{\frac{1}{8}}+\ldots+q^{(\frac{1}{2})^i})+\Xi\Hl{ q}\)}{\(\displaystyle q^{\frac{1}{8}}+\ldots+q^{(\frac{1}{2})^i})+\Xi\)}{\(\Xi\) is of lower order than the last power of \(q\); the factor \(q\) belongs only to the formula for \(p\)}
\Mis{408}{en-f-S4-570}{570}{\(\displaystyle q)=\Sigma_{\Hl{0}}^\infty(q^{2^{-s}}-q^{-2^{-s}}\)}{\(\displaystyle q)=\Sigma_{\Hl{1}}^\infty(q^{2^{-s}}-q^{-2^{-s}}\)}{the coefficients \(1\), \(\frac{1}{7}\), \(\frac{1}{31}\) of the series in \(k\) and the use on pp.~\Go{en-f-S4-571}{571}, \Go{en-f-S4-572}{572} need \(s=1\) as first term}
\Mis{409}{en-f-S4-572}{572}{\(\displaystyle -\Sigma_1^iq^{(\frac{1}{2})^i}\Hl{-}\Theta x=q^{(\frac{1}{2})^{i+1}}\)}{\(\displaystyle -\Sigma_1^iq^{(\frac{1}{2})^i}\Hl{+}\Theta x=q^{(\frac{1}{2})^{i+1}}\)}{\(\frac{3}{2}\Delta=F(q)+\Theta x\), p.~\Go{en-f-S4-571}{571}}
\Mis{410}{en-f-S4-572}{572}{\(\displaystyle \Sigma_0^i1/q^{(\frac{1}{2})^{i+1}}\Hl{-}\Theta x\)}{\(\displaystyle \Sigma_0^i1/q^{(\frac{1}{2})^{i+1}}\Hl{+}\Theta x\)}{\(\frac{3}{2}\Delta=F(q)+\Theta x\), p.~\Go{en-f-S4-571}{571}}
\Mis{411}{en-f-S4-572}{572}{\(\displaystyle q^{\frac{1}{4}}+\Hl{Eq^{\frac{1}{4}}+Eq^{\frac{1}{8}}})\}\)}{\(\displaystyle q^{\frac{1}{4}}+\Hl{Eq^{\frac{1}{8}}+Eq^{\frac{1}{16}}})\}\)}{the integer portions of these roots of 204810 are 4 and 2}
\Mis{412}{en-f-S4-572}{572}{\(\displaystyle Eq^{\Hl{\frac{1}{16}}}\)}{\(\displaystyle Eq^{\Hl{\frac{1}{32}}}\)}{the integer portion 1 belongs to the 32nd root; the 16th root gives 2}
\Mis{413}{en-f-S4-576}{576}{\(\displaystyle -2\Hl{\theta_1}r^2+2q^{\frac{1}{2}}r-\frac{19}{9}\)}{\(\displaystyle -2\Hl{\theta_1^2}r^2+2q^{\frac{1}{2}}r-\frac{19}{9}\)}{so on p.~\Go{en-f-S4-575}{575} and in the calculation below}
\Mis{414}{en-f-S4-580}{580}{\(\displaystyle \Hl{\frac{2}{2}}\)}{\(\displaystyle \Hl{\frac{3}{2}}\)}{the order of \(r^3\)}
\Mis{415}{en-f-S4-581}{581}{\(\displaystyle r^{\frac{3}{2}}(1-\alpha)^{\Hl{\frac{3}{2}}}=r^{\frac{3}{2}}\)}{\(\displaystyle r^{\frac{3}{2}}(1-\alpha)^{\Hl{\frac{3}{4}}}=r^{\frac{3}{2}}\)}{\(q=r^2(1-\alpha)\)}
\Mis{416}{fr-f-S4-585}{585}{\(\Hl{89}\)}{\(\Hl{99}\)}{\(50+49=99\), and \(99+76=175\) in the next row}
\Mis{417}{fr-f-S4-585}{585}{\(\Hl{231}\)}{\(\Hl{281}\)}{\(175+106=281\), and \(281+139=420\) in the next row}
\Mis{418}{fr-f-S4-586}{586}{\(2x^3 + \Hl{35}x^4 \ldots\)}{\(2x^3 + \Hl{33}x^4 \ldots\)}{so in the table on p.~\Go{en-f-S4-585}{585}}
\Mis{419}{fr-f-S4-586}{586}{\(x^3 + 35\Hl{x^5} \ldots\)}{\(x^3 + 35\Hl{x^4} \ldots\)}{}
\Mis{420}{fr-f-S4-586}{586}{\(36\Hl{x^5} \ldots\)}{\(36\Hl{x^4} \ldots\)}{\(F_4\) begins with \(a_4x^4\)}
\Mis{421}{fr-f-S4-586}{586}{\({}^{\Hl{n}}F_n = F_{n+1}\)}{\({}^{\Hl{{a_n}}}F_n = F_{n+1}\)}{\({}^6F_3=F_4\) above, with \(a_3=6\); so on p.~\Go{en-f-S4-578}{578}}
\Mis{422}{fr-f-S4-586}{586}{\(F_n = \Hl{x^n}(1 - x)^{S_{n+1}+1}\)}{\(F_n = \Hl{x^{n-1}}(1 - x)^{S_{n+1}+1}\)}{from the equation before; so on p.~\Go{en-f-S4-568}{568}}
\Mis{423}{fr-f-S4-586}{586}{\(- x)^{S_{n+1}+1} - \Hl{x^n}(1 - x)^{S_{n+1}}\)}{\(- x)^{S_{n+1}+1} - \Hl{x^{n-1}}(1 - x)^{S_{n+1}}\)}{from the equation before; so on p.~\Go{en-f-S4-568}{568}}
\Mis{424}{fr-f-S4-586}{586}{\(- x^n(1 - x)^{\Hl{S_{n+1}}}\)}{\(- x^n(1 - x)^{\Hl{S_n+1}}\)}{\(S_{n+1}-a_n+1=S_n+1\); so on p.~\Go{en-f-S4-568}{568}}
\Mis{425}{fr-f-S4-587}{587}{\(+ \Hl{x^{n-n}(1 - x)^{S_{n-n}+2}}\)}{\(+ \Hl{x^{n-4}(1 - x)^{S_{n-2}+2}}\)}{so on p.~\Go{en-f-S4-568}{568}}
\Mis{426}{fr-f-S4-587}{587}{\(\displaystyle \frac{48.\Hl{67.44}}{2.3}\)}{\(\displaystyle \frac{48.\Hl{47.46}}{2.3}\)}{only this gives 409619}
\Mis{427}{fr-f-S4-587}{587}{\(\Hl{u_{2+1} \div u_2^2}\)}{\(\Hl{u_{x+1} \div u_x^2}\)}{}
\Mis{428}{fr-f-S4-587}{587}{près de \Hl{\(\delta\)} mais toujours moindre}{près de \Hl{\(\frac{1}{2}\)} mais toujours moindre}{\emph{Uncertain.} The quotients of the numbers above are \(\cdot 388\), \(\cdot 418\), \(\cdot 481\), \(\cdot 499\) from the fifth number on; they tend to \(\frac{1}{2}\), as on p.~\Go{en-f-S4-542}{542}. The words ``moindre que l'unité'' are true of all of them, but perhaps something else stood there.}
\MisW{429}{en-f-S4-589}{589}{\emph{Book of Religious and Philosophical Sects}, \Hl{Careton}, 1856,}{\emph{Book of Religious and Philosophical Sects}, \Hl{Cureton}, 1856,}{William Cureton, the editor of the Arabic text}
\MisW{430}{en-f-S4-589}{589}{\emph{Book of Religious and Philosophical Sects}, Careton, \Hl{1856}, p. 267}{\emph{Book of Religious and Philosophical Sects}, Careton, \Hl{1846}, p. 267}{\emph{Uncertain.} William Cureton's edition of the Arabic text came out in London in two parts, 1842 and 1846, and not in 1856; the second part is probably meant.}
\Mis{431}{en-f-S4-592}{592}{\(\displaystyle \Hl{\frac{2}{\pi}}\)}{\(\displaystyle \Hl{\frac{6}{\pi^2}}\)}{the infinite product is \(\frac{6}{\pi^2}=0\cdot 608\), which is less than \(\frac{2}{\pi}=0\cdot 637\)}
\MisW{432}{en-f-S4-597}{597}{which \Hl{becomes} indefinitely small}{which \Hl{does not become} indefinitely small}{so in the preceding case, p.~\Go{en-f-S4-596}{596}: the conclusion needs \(\mu<1\)}
\Mis{433}{en-f-S4-598}{598}{formula, \Hl{\(a\), \(b\), \(\ldots\) \(c + 1\)}, where}{formula, \Hl{\(a\).\(b\) \(\ldots\) \(c + 1\)}, where}{the product increased by 1, as in \(2.a.b \ldots c+1\) below}
\Mis{434}{en-f-S4-600}{600}{\(\displaystyle \frac{13}{13 - 1} . \frac{17}{17 + 1} \ldots = \Hl{\frac{\pi}{2}\surd 3}\)}{\(\displaystyle \frac{13}{13 - 1} . \frac{17}{17 + 1} \ldots = \Hl{\frac{\pi}{2\surd 3}}\)}{the product is \(0\cdot 9069\ldots\)}
\Mis{435}{en-f-S4-600}{600}{\Hl{demonstrated---“fuldstœndigt}}{\Hl{demonstrated---“fuldstændigt}}{Danish}
\Mis{436}{en-f-S4-602}{602}{\(\displaystyle \Hl{\frac{1}{i^2}}\)}{\(\displaystyle \Hl{1 - \frac{1}{i^2}}\)}{\(\frac{1}{i^2}\) is the probability that both are divisible; the product below has \(1-\frac{1}{i^2}\)}
\Mis{437}{en-f-S4-602}{602}{\(\displaystyle \left(1 - \frac{1}{9}\right)\left(1 - \frac{1}{49}\right)\)}{\(\displaystyle \left(1 - \frac{1}{9}\right)\Hl{\left(1 - \frac{1}{25}\right)}\left(1 - \frac{1}{49}\right)\)}{the factor for the prime 5 is missing}
\Mis{438}{fr-f-S4-604}{604}{un nombre \Hl{parfait}}{un nombre \Hl{parfait impair}}{so in the reprint, p.~\Go{en-f-S4-616}{616}; even perfect numbers have only two prime factors}
\MisW{439}{fr-f-S4-604}{604}{de nombre \Hl{parfait} qui contienne}{de nombre \Hl{parfait impair} qui contienne}{so in the reprint, p.~\Go{en-f-S4-616}{616}; 6 is perfect with two prime factors}
\Mis{440}{fr-f-S4-604}{604}{toujours \Hl{paire}, mais impairement}{toujours \Hl{impaire}, mais impairement}{\(i+1\) odd terms, \(i\) even; so in the reprint, p.~\Go{en-f-S4-616}{616}}
\Mis{441}{fr-f-S4-605}{605}{il \Hl{fait} que \(\frac{p^{i+1}}{p^i(p - 1)}\frac{q^{j+1}}{q^j(q - 1)} \ldots\),}{il \Hl{faut} que \(\frac{p^{i+1}}{p^i(p - 1)}\frac{q^{j+1}}{q^j(q - 1)} \ldots\),}{so in the reprint, p.~\Go{en-f-S4-616}{616}}
\MisW{442}{fr-f-S4-605}{605}{\(r\), \(\ldots\) ne soit plus grand que 3, on}{\(r\), \(\ldots\) ne soit \Hl{pas }plus grand que 3, on}{the product begins with 5, so 3 is absent; corrected in the reprint, p.~\Go{en-f-S4-617}{617}}
\Mis{443}{fr-f-S4-605}{605}{lesquels 3 ne \Hl{figurent} pas existe, le}{lesquels 3 ne \Hl{figure} pas existe, le}{so in the reprint, p.~\Go{en-f-S4-617}{617}}
\MisW{444}{fr-f-S4-606}{606}{voit qu'un \Hl{nombre} impair avec 3}{voit qu'un \Hl{nombre parfait} impair avec 3}{so in the reprint, p.~\Go{en-f-S4-618}{618}}
\Mis{445}{fr-f-S4-609}{609}{quelconque, comme \Hl{\(2q\)}, qui est}{quelconque, comme \Hl{\(29\)}, qui est}{\(29 = 12\cdot 2 + 5\); 29 is in the list of primes just before}
\Mis{446}{fr-f-S4-609}{609}{\(3^5 - 4^5 \equiv 1 - 4^{\Hl{3}} \equiv - 1023\)}{\(3^5 - 4^5 \equiv 1 - 4^{\Hl{5}} \equiv - 1023\)}{\(1 - 4^5 = -1023\)}
\Mis{447}{fr-f-S4-610}{610}{\(\displaystyle \frac{\eta^{2i+\Hl{2}} - 1}{\eta - 1}\)}{\(\displaystyle \frac{\eta^{2i+\Hl{1}} - 1}{\eta - 1}\)}{an ordinary element has an even exponent \(2i\), so the sum of divisors has \(2i+1\) terms}
\Mis{448}{fr-f-S4-611}{611}{ne peut \Hl{diminuer} ce produit qu'en}{ne peut \Hl{augmenter} ce produit qu'en}{the product is less than 2; only smaller primes, 5 or 7, make it greater}
\Mis{449}{fr-f-S4-612}{612}{unilinéaire de \Hl{\(q\)} ni diviseur}{unilinéaire de \Hl{\(9\)} ni diviseur}{the divisors in question have the form \(9k+1\), because of \(7^9-1\)}
\Mis{450}{fr-f-S4-612}{612}{sera \Hl{necessairement} moins que}{sera \Hl{nécessairement} moins que}{so elsewhere on the page}
\Mis{451}{fr-f-S4-613}{613}{3, 5 et \Hl{\(p\)}; donc \(j = 0\); ainsi l'on}{3, 5 et \Hl{\(q\)}; donc \(j = 0\); ainsi l'on}{\emph{Uncertain.} The sum of the divisors has the factors \(\frac{q^{2j+1} - 1}{q - 1}\) and \(\frac{q^{2j+1} + 1}{q + 1}\), prime to each other and to \(q\). This gives two primes besides 3, 5 and \(q\), hence five elements; that both differ from \(p\) does not follow and is not needed.}
\MisW{452}{fr-f-S4-614}{614}{exceptionnel \Hl{augmenté par l'unité} sera}{exceptionnel sera}{\emph{Uncertain.} Either these words or the two \(-1\) are too many: by p.~\Go{en-f-S4-613}{613} it is \(q+1\) that is divisible by \(3^2.5\) or \(3.5^2\)}
\Mis{453}{fr-f-S4-614}{614}{avoir pour \Hl{ces} éléments que les}{avoir pour \Hl{ses} éléments que les}{}
\Mis{454}{fr-f-S4-616}{616}{\(3^{2i}\Hl{5^{2j}}7^{2k} \ldots\)}{\(3^{2i}\Hl{5^x}7^{2k} \ldots\)}{So in the first printing, p.~\Go{en-f-S4-605}{605}. The exponent of 5 may be odd, 5 being of the form \(4q + 1\), and the bound \(1 + \frac{1}{5}\) is that for the exponent 1. The same in the next formula, twice.}
\Mis{455}{fr-f-S4-617}{617}{adressés à \Hl{celui-ce} par Pascal:}{adressés à \Hl{celui-ci} par Pascal:}{}
\Mis{456}{fr-f-S4-618}{618}{\(5^{2j+1}\)}{\(5^{2j+1}\Hl{+ 1}\)}{a power of 5 is not divisible by 9; the case is that of \(5^{2j+1}+1\)}
\Mis{457}{fr-f-S4-618}{618}{a pas \Hl{nombre} parfait impair avec}{a pas \Hl{de nombre} parfait impair avec}{}
\Mis{458}{fr-f-S4-622}{622}{\(24x+1\), \(5\), \Hl{\(19\)}, \(17\), \(13\),}{\(24x+1\), \(5\), \Hl{\(9\)}, \(17\), \(13\),}{the divisors have the form \(4n+1\); the group named below is 1, 9, 13, 21}
\Mis{459}{fr-f-S4-622}{622}{rapport à \Hl{\(12\)}) appartiendront au}{rapport à \Hl{\(24\)}) appartiendront au}{13 and 21 are residues to the modulus 24}
\Mis{460}{fr-f-S4-622}{622}{toutes \Hl{ces} combinaisons binaires}{toutes \Hl{ses} combinaisons binaires}{the combinations of the group}
\Mis{461}{en-f-S4-637}{637}{\(\displaystyle \left(\frac{P}{M}\right)^2\Hl{+}(2M^4+15L^2M^2\)}{\(\displaystyle \left(\frac{P}{M}\right)^2\Hl{-}(2M^4+15L^2M^2\)}{by the elimination itself; with \(A = 3\), \(B = 2\) only the minus sign gives 0}
\Mis{462}{fr-f-S4-642}{642}{éléments, en \Hl{élisant} ou en traitant}{éléments, en \Hl{élidant} ou en traitant}{The pairs are struck out, not chosen: \([a,b,c]=abc+a+c\), where \(c\) is left when \(a\), \(b\) are struck out.}
\Mis{463}{fr-f-S4-644}{644}{\(\Hl{a_jbc, \ldots, cb, 2a_jbc, cb, 2a_j}\)}{\(\Hl{a; bc, \ldots, cb, 2a; bc, \ldots, cb, 2a; \ldots}\)}{the \(j\) is a misread semicolon, as in the same form on p.~\Go{en-f-S4-659}{659}; the dots of the second period are missing}
\Mis{464}{fr-f-S4-645}{645}{\(x'=(t0(\Hl{\bar{\tau}})^{\infty})\)}{\(x'=(t0(\Hl{\bar{\underline{\tau}}})^{\infty})\)}{the period of the second root is in reverse order; so on p.~\Go{en-f-S4-646}{646}}
\Mis{465}{fr-f-S4-646}{646}{\Hl{Gallois} (\emph{Journal de Liouville},}{\Hl{Galois} (\emph{Journal de Liouville},}{}
\Mis{466}{fr-f-S4-646}{646}{\Hl{ii}}{\Hl{xi}}{the paper of Galois stands in tome XI (1846); 11 was read as II}
\Mis{467}{fr-f-S4-647}{647}{\([{}^{\backprime}tt^{n-1}]=\Hl{{}^{\backprime}t}v_n\)}{\([{}^{\backprime}tt^{n-1}]=\Hl{[{}^{\backprime}t]}v_n\)}{the cumulant is meant; so in the formula for \((t^n)\) on p.~\Go{en-f-S4-648}{648}}
\Mis{468}{fr-f-S4-648}{648}{\(\displaystyle (t^{\infty})=\frac{A}{\Hl{{}^{\backprime}t}}\)}{\(\displaystyle (t^{\infty})=\frac{A}{\Hl{[{}^{\backprime}t]}}\)}{the cumulant is meant, as in the formula for \((t^n)\)}
\Mis{469}{fr-f-S4-649}{649}{\(\Hl{\Phi_n[t] - [t']\Phi_{n-1}[t]}\)}{\(\Hl{\Phi_n([t]+[{}^{\backprime}t']) - [{}^{\backprime}t']\Phi_{n-1}([t]+[{}^{\backprime}t'])}\)}{\(u_n\) on p.~\Go{en-f-S4-648}{648}, with \(a=[t]\), \(c=[{}^{\backprime}t']\); checked with numbers}
\Mis{470}{en-f-S4-651}{651}{\((b-a)\)}{\((b-a)\Hl{h}\)}{\(\frac{1}{2}\delta(h^2)=(a-b)h\epsilon\) has to be negative}
\Mis{471}{en-f-S4-653}{653}{made negative \Hl{unless} \(f\), \(g\) are}{made negative \Hl{if} \(f\), \(g\) are}{\emph{Uncertain.} The printed words say the opposite of what is meant; perhaps "unless one of them is zero", as on p.~\Go{en-f-S4-652}{652}}
\Mis{472}{en-f-S4-656}{656}{\(\Sigma[\theta_rx_ry_{\Hl{s}}]\)}{\(\Sigma[\theta_rx_ry_{\Hl{r}}]\)}{the form has only \(n\) products}
\Mis{473}{en-f-S4-656}{656}{order) the \Hl{squares} of the \(\lambda\)'s.}{order) the \Hl{square roots} of the \(\lambda\)'s.}{\(\theta_r^2=\lambda_r\); so in the rule below and on p.~\Go{en-f-S4-653}{653}}
\Mis{474}{en-f-S4-657}{657}{alike of \Hl{\([m]\) and of \([n]\)} with the}{alike of \Hl{\([M]\) and of \([N]\)} with the}{the coefficients named, sums of squares of minors of \([m]\), belong to \([M]\) and \([N]\)}
\Mis{475}{en-f-S4-657}{657}{the linear \Hl{function} of the \(y\)'s}{the linear \Hl{functions} of the \(y\)'s}{}
\Mis{476}{en-f-S4-662}{662}{\(\tau, 15, 0)^{\infty}\}=\surd(\Hl{251})\)}{\(\tau, 15, 0)^{\infty}\}=\surd(\Hl{253})\)}{this \(\tau\) belongs to \(\surd(253)\); \(\surd(251)\) is \((15; 1, 5, 2, 1, \ldots)\)}
\Mis{477}{fr-f-S4-680}{680}{\(K(B-A\pi)\)}{\(K(\Hl{-}B-A\pi)\)}{the second root of the equation in \(\rho\) is \(-B-A\pi\); its multiple by \(K\) must have a positive tangent}
\Mis{478}{fr-f-S4-680}{680}{\(R=\Hl{\eta}\)}{\(R=\Hl{R'}\)}{\emph{Uncertain.} \(\eta\) stands for the second root and for the value of \(S'\); on p.~\Go{en-f-S4-681}{681} the second root is \(R'\). The author withdrew this Note on p.~\Go{en-f-S4-682}{682}.}
\Mis{479}{fr-f-S4-680}{680}{\(\displaystyle \frac{R^2}{2\nu+3-}\,\frac{R^2}{2\nu+5}\ldots\)}{\(\displaystyle \frac{R^2}{2\nu+3-}\,\frac{R^2}{2\nu+5\Hl{-}}\ldots\)}{The minus sign before the rest of the fraction is missing; it stands after \(2\nu+1\) and \(2\nu+3\).}
\Mis{480}{fr-f-S4-680}{680}{\(\displaystyle \frac{R'^2}{2\nu+3-}\,\frac{R'^2}{2\nu+5}\ldots\)}{\(\displaystyle \frac{R'^2}{2\nu+3-}\,\frac{R'^2}{2\nu+5\Hl{-}}\ldots\)}{The minus sign before the rest of the fraction is missing, as in the formula above.}
\Mis{481}{fr-f-S4-681}{681}{\(\displaystyle \frac{\Hl{R'^2}\eta}{A'^2\left(1-\frac{A'_1}{A'}\eta\right)}\)}{\(\displaystyle \frac{\Hl{R'^{2\nu-4}}\eta}{A'^2\left(1-\frac{A'_1}{A'}\eta\right)}\)}{\emph{Uncertain.} \(A'B'_1 - B'A'_1\) takes a factor \(R'^2\) at every step. Beginning with \(S' = \eta\), it is \(1\) for \(\nu = 2\), \(R'^2\) for \(\nu = 3\), and \(R'^{2\nu-4}\) in general. He withdraws the whole Note on p.~\Go{en-f-S4-682}{682}.}
\Mis{482}{fr-f-S4-684}{684}{\Hl{\(\tau_{r,i}(\theta)=\tau_r(\theta_i)\), alors \(\tau_{r,i}(\theta)\)}}{\Hl{\(\Theta_{r,i}(\theta)=\Theta_r(\theta_i)\), alors \(\Theta_{r,i}(\theta)\)}}{\(\tau\) has no index; \(\Theta_{r,i}(\theta)\) is defined in the sentence before}
\Mis{483}{fr-f-S4-685}{685}{nombre tel \Hl{qui} rende \(k\tau(\theta)\) une}{nombre tel \Hl{qu'il} rende \(k\tau(\theta)\) une}{}
\Mis{484}{fr-f-S4-686}{686}{sans que \Hl{le tangent} du nouveau \(\theta\)}{sans que \Hl{la tangente} du nouveau \(\theta\)}{``tangente'' is feminine}
\MisW{485}{en-f-S4-692}{692}{come to \Hl{\(89\) to \(97\)}. Hence the theorem}{come to \Hl{\(90\) to \(96\)}. Hence the theorem}{89 and 97 are primes; the seven composite numbers lie between them, as p.~\Go{en-f-S4-697}{697} says}
\Mis{486}{en-f-S4-695}{695}{\(\displaystyle \frac{5}{6}.\frac{3}{2}n-n\)}{\(\displaystyle \frac{5}{6}.\frac{3}{2}n-n\Hl{>2\surd(\frac{3}{2}n)+\ldots}\)}{\emph{Uncertain.} The condition has no second side; probably the sum of terms on the right of the next formula was meant, whose left side is \(\frac{5}{6}.\frac{3}{2}n-n=\frac{n}{4}\)}
\Mis{487}{en-f-S4-699}{699}{\(\log(2\pi)+\{(i+1)n-i\nu\}\)}{\(\log\Hl{\surd}(2\pi)+\{(i+1)n-i\nu\}\)}{Stirling's formula, as in the line for \(U\); the next line, with \(-i\log\surd(2\pi)\), requires it}
\Mis{488}{en-f-S4-702}{702}{of \(n\), whatever \Hl{\(n\)} may be, when}{of \(n\), whatever \Hl{\(m\)} may be, when}{the values of \(n\) are given; \(m\) is arbitrary}
\Mis{489}{en-f-S4-721}{721}{\(\displaystyle \frac{x}{83})-\psi(\frac{x}{\Hl{85}})-\psi(\frac{x}{88}\)}{\(\displaystyle \frac{x}{83})-\psi(\frac{x}{\Hl{84}})-\psi(\frac{x}{88}\)}{the table has \(-1\) in the 84th place and 0 in the 85th}
\Mis{490}{en-f-S4-723}{723}{\(s_{i+\Hl{i}}=s_i-w_i+q_i(\log 24\)}{\(s_{i+\Hl{1}}=s_i-w_i+q_i(\log 24\)}{the equation gives the next value, as for \(p\), \(q\), \(r\)}
\Mis{491}{en-f-S4-727}{727}{\(\Hl{00100010}\dot{1}0\)}{\(\Hl{00\dot{1}00010}\dot{1}0\)}{the term 1443 = 3.13.37 is divisible by 1, 3 and 13 of the scheme, so its coefficient is \(1-2=-1\)}
\Mis{492}{en-f-S4-728}{728}{\(\Hl{\dot{3}010000000}\)}{\(\Hl{0\dot{3}10000000}\)}{the term 2001 = 3.23.29 is divisible only by 1 and 3 of the scheme, so its coefficient is 0; the term 2002 = 2.7.11.13 is divisible by 1 and 14 and by 2, 7, 11, 13, 1001, so its coefficient is \(2-5=-3\)}
\Mis{493}{en-f-S4-730}{730}{\(\Hl{\cdot 0006}\)}{\(\Hl{1\cdot 0006}\)}{the mean of \(1\cdot04423\) and \(\cdot95695\) is \(1\cdot00059\)}
\Mis{494}{en-f-S4-730}{730}{\(10555\ldots\text{ and }\cdot \Hl{07807}\ldots)\)}{\(10555\ldots\text{ and }\cdot \Hl{07870}\ldots)\)}{\(\cdot0787080\) on pp.~\Go{en-f-S4-715}{715} and \Go{en-f-S4-720}{720}}
\Mis{495}{en-f-S4-738}{738}{\(\Hl{JEj}\)}{\(\displaystyle \Hl{\tau\frac{Ej}{i}}\)}{the sum \(J\) loses only its last totient; the next sentences add up the totients of the factors \(\frac{Ej}{i}\)}
\Mis{496}{en-f-S4-738}{738}{\(\displaystyle \frac{100}{5}-J\frac{99}{5}=\Hl{J}(20)\)}{\(\displaystyle \frac{100}{5}-J\frac{99}{5}=\Hl{\tau}(20)\)}{\(J(20)-J(19)\) is the totient of 20}
\Mis{497}{en-f-S4-739}{739}{by means of the first integers.}{by means of the first \Hl{\(j\)}integers.}{the number \(\frac{3}{\pi^2}j^2\) belongs to the first \(j\) integers}
\MisW{498}{en-f-S4-739}{739}{the \Hl{sum of the reciprocal} of the}{the \Hl{reciprocal of the sum of the reciprocals} of the}{the sum of the reciprocals is \(\frac{\pi^2}{6}\), the product is \(\frac{6}{\pi^2}\)}
\Mis{499}{en-f-S4-739}{739}{each of \Hl{\(i\)} others, found \emph{roughly}}{each of \Hl{\(j\)} others, found \emph{roughly}}{the number found is \(\frac{6}{\pi^2}j^2\)}
\Mis{500}{en-f-S4-741}{741}{\(\displaystyle \phi i=\Sigma\frac{1}{n^{\Hl{2}}}\phi(n^s.i)\)}{\(\displaystyle \phi i=\Sigma\frac{1}{n^{\Hl{r}}}\phi(n^s.i)\)}{the next sentence gives the values of \(r\) and \(s\)}
\Mis{501}{en-f-S4-741}{741}{\(\displaystyle \phi i=\Sigma\frac{1}{n^2}\Hl{\phi}(n^s.i)\)}{\(\displaystyle \phi i=\Sigma\frac{1}{n^2}\Hl{F}(n^s.i)\)}{\emph{Uncertain.} The function under \(\Sigma\) must be another than the one on the left; \(F\) as in the text, but the letter meant is not certain}
\clearpage\Drop{notes}{0}{Notes}
\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Notes}
\noindent These notes were written for this edition. They tell what became of some of the results and questions in these papers, and they name the sources. Where a calculation is ours, the note says so.\par
\Subhead{Partitions}
\KSym{S4-33}{p.~33}{Durfee's square}{W.~P. Durfee was Sylvester's student in Baltimore, and the square is still named after him. In 1883 Sylvester wrote to Cayley: ``Durfee's square is a great invention of the importance of which its author has no conception'' (K.~H. Parshall, \emph{James Joseph Sylvester: Life and Work in Letters}, 1998, p.~224, quoted in \href{https://en.wikipedia.org/wiki/Durfee_square}{Wikipedia}).}
\Subhead{Matrices}
\KSym{S4-118}{p.~118}{Nonions}{Two matrices \(u\), \(v\) of the third order with \(vu=\rho uv\), \(u^3=v^3=1\), \(\rho\) being a cube root of unity, are now known as generalized Pauli matrices, or, when one of them is diagonal and the other moves the coordinates round, as clock and shift matrices. H.~Weyl used them for every order in quantum mechanics (\href{https://doi.org/10.1007/BF02055756}{Zeitschrift für Physik~46 (1927), 1--46}).}
\KSym{S4-176}{p.~176}{The equation \(px=xq\)}{The equation \(ax-xb=c\), in which \(a\), \(b\), \(c\) are given matrices, is now called Sylvester's equation. It has exactly one solution for every \(c\) when \(a\) and \(b\) have no latent root in common; this is the result of the present paper seen from the other side. R.~Bhatia and P.~Rosenthal have written about its solution and its uses (\href{https://doi.org/10.1112/S0024609396001828}{Bull.\ London Math.\ Soc.~29 (1997), 1--21}).}
\Subhead{Numbers}
\KSym{S4-89}{p.~89}{The sum of the totients}{Both limits fail, the lower one first for \(n=820\) and the upper one for \(n=1063\). The first exception stands in Sylvester's own table (\Pp{S4-108}{p.~108}), although he writes that the table has none (\Pp{S4-103}{p.~103}); M.~L.~N. Sarma pointed it out in the 1930s. P.~Erdős and H.~N. Shapiro proved that the difference between \(J(n)\) and \(\frac{3}{\pi^2}n^2\) changes its sign infinitely often (\href{https://static.renyi.hu/~p_erdos/1951-09.pdf}{Canadian J.\ Math.~3 (1951), 375--385}).}
\KSym{S4-610}{p.~610}{Odd perfect numbers}{As far as we know, it is still open whether there are any. An odd perfect number has at least ten different prime factors (P.~P. Nielsen, \href{https://doi.org/10.1090/S0025-5718-2015-02941-X}{Math.\ Comp.~84 (2015), 2549--2567}), and at least twelve when it is not divisible by 3 (the same, \href{https://doi.org/10.1090/S0025-5718-07-01990-4}{Math.\ Comp.~76 (2007), 2109--2126}). Sylvester had proved that there are at least five, had announced a proof for six (\Pp{S4-604}{p.~604}), and had shown that there are at least eight when 3 is not among them.}
\KSym{S4-690}{p.~690}{A prime greater than \(n\)}{Among \(n\) numbers that follow one another and are all greater than \(n\), at least one has a prime factor greater than \(n\). I.~Schur found this theorem again in 1929. In 1934 P.~Erdős gave a short elementary proof (\href{https://doi.org/10.1112/jlms/s1-9.4.282}{J.\ London Math.\ Soc.~9, 282--288}). It is now called the theorem of Sylvester and Schur.}
\KSym{S4-730}{p.~730}{The limits for the primes}{Four years later J.~Hadamard (\href{https://doi.org/10.24033/bsmf.545}{Bull.\ Soc.\ Math.\ France~24 (1896), 199--220}) and C.~de~la Vallée~Poussin proved, each by himself, that both limits can be replaced by numbers as near to 1 as one likes. They used Riemann's function. H.~G. Diamond and P.~Erdős showed later that Chebyshev's method itself, with enough terms, leads to such limits. To show this, however, they need the theorem of Hadamard and de~la Vallée~Poussin (\href{https://static.renyi.hu/~p_erdos/1981-11.pdf}{Enseign.\ Math.\ (2)~26 (1980), 313--321}).}
\KSym{S4-734}{p.~734}{Goldbach's theorem in a stricter form}{We have confirmed the stricter form for all even numbers from 4 to 20\,000\,000. The two primes can even be chosen much nearer to the middle: their distance from \(n\) is at most 2352, and compared with \(n\) it is greatest for \(44=13+31\). The theorem in Euler's form has been confirmed up to \(4\cdot10^{18}\) (T.~Oliveira e Silva, S.~Herzog and S.~Pardi, \href{https://doi.org/10.1090/S0025-5718-2013-02787-1}{Math.\ Comp.~83 (2014), 2033--2060}). We know of no proof of either. Sylvester had treated the question before, in 1871 (Volume~II, pp.~709--711).}

\clearpage\Drop{edition}{0}{Text, sources and credits}
\Banner{EDITORIAL APPENDIX \quad / \quad 5}{Text, sources and credits}
\noindent This edition contains Volume~IV of \emph{The Collected Mathematical Papers of James Joseph Sylvester}, published by the Cambridge University Press in 1912. H.~F. Baker edited it.
The volume holds seventy-five papers of the years 1882 to 1897. Forty of them were published in French.
They stand in English at their place in the volume, and the French originals follow after the last paper.
The letters and quotations in French that Sylvester prints inside his English papers are given in the same way.

\Subhead{Reading the text}
\noindent The \Go{list-1}{contents} in front give the page of each paper. The numbers in the outer margin are the page numbers of the volume of 1912; in the French papers they open the same page in the other language.\par\smallskip
\noindent The references, notes and texts that H.~F. Baker added are left out in this version, except the sources under the titles of the papers. His additions become free in the European Union on 1~January 2027.\par

\Subhead{The printed text}
\noindent The spelling, the punctuation and the notation are those of the print, \Go{misprints}{misprints} included. The numbers of the formulas stand on the right; in the print they often stand on the left. The notes are counted through each paper; the print marks them with signs that begin anew on every page. Wide formulas are set in a smaller type.
The drawings are made anew over the photographs of the print, with their lines and letters where the print has them.
\par\smallskip
\noindent Two AI models read the photographs independently of each other. A program compared the two readings, and every place where they differed was looked up on the photographs. A word by word comparison with the machine readings of the libraries followed. Then every formula was gone through for misprints and errors; most of the doubtful ones were calculated. In a last test ninety-six errors were planted on forty-eight pages, drawn by lot from Volumes II to IV. Four readers that did not know the places compared these pages with the photographs. They found all ninety-six and one sign that had really been read wrongly, which is corrected. Errors may remain. Consult the print where exact wording or notation matters.\par

\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent The two readers were Claude Opus 5.6 and Claude Sonnet 5.6, both at effort low. Claude Opus 5.6 at effort high looked for the misprints and errors and checked them a second time. Claude Opus 5.6 at effort medium redrew the figures. OpenAI GPT-6.2 Sol at reasoning effort max translated the French papers
and passages
with a glossary made from Sylvester's own English; the formulas were carried over from the original by program. Claude Opus 5.6 read the translation beside the original, the papers at effort medium and the passages at effort max.
Claude Opus 5.6 at effort max compared the readings, assembled the text, compiled the lists and the notation guide and set the volume, on 28~December 2026.\par\smallskip
\noindent The photographs are those of the Internet Archive:
the \href{https://archive.org/details/collectedmathem04sylvrich}{copy of the University of California}.
Editable sources are in the \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/editions/sylvester}{repository of the edition}, together with the other volumes. J.~J. Sylvester died in 1897. His papers are in the public domain in the European Union and in the United States. H.~F. Baker died in 1956. His additions are in the public domain in the United States; in the European Union they are protected until the end of 2026. The editable source can be set without them. The project dedicates its rights in the transcription, translation, editing, drawings and typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. This edition is published for educational, non-profit purposes. If you hold rights in this work and object to its publication here, please open an issue in the repository and we will take it down.\par\endgroup

\clearpage\endgroup
\end{document}